\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,graphicx,etoolbox}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{liinput}{Lemma}
\renewcommand{\theliinput}{L\arabic{liinput}}
\newtheorem{lithm}[liinput]{Theorem}
\newtheorem{liprop}[liinput]{Proposition}
\newtheorem{licor}[liinput]{Corollary}

\theoremstyle{definition}\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\disc}{disc}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\cC}{\mathcal C}\newcommand{\cB}{\mathcal B}\newcommand{\cD}{\mathcal D}\newcommand{\cE}{\mathcal E}
\newcommand{\cA}{\mathcal A}\newcommand{\cM}{\mathcal M}\newcommand{\one}{\mathbf1}
\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\FPdim}{FPdim}\DeclareMathOperator{\Rep}{Rep}\renewcommand{\Vec}{\operatorname{Vec}}
\DeclareMathOperator{\Irr}{Irr}\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Gal}{Gal}\DeclareMathOperator{\Inv}{Inv}
\DeclareMathOperator{\Aut}{Aut}\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\SU}{SU}\DeclareMathOperator{\TY}{TY}
\DeclareMathOperator{\Fib}{Fib}
\makeatletter
\renewcommand{\@pnumwidth}{2.3em}
\renewcommand{\@tocrmarg}{3.3em}
\makeatother
\numberwithin{equation}{section}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\newcommand{\rankfile}[2]{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank8/#1}{#2}}
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 8},pdfauthor={Sébastien Palcoux and Kai Wang}}
\title{Grothendieck rings of complex fusion categories:\\rank 8}
\author{S\'ebastien Palcoux \and Kai Wang}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\makeatletter
\newcounter{chapter}
\renewcommand\thechapter{\Roman{chapter}}

\providecommand\toclevel@chapter{0}
\newcount\rk@ch
\newcount\rk@sec
\newcount\rk@first
\let\rk@row\relax
\newcommand\rk@close{%
  \ifnum\rk@ch>0
    \rk@row
  \fi
  \let\rk@row\relax}
\newcommand\rk@group[1]{%
  \rk@close
  \par\addvspace{7pt}\noindent
  {\color{MidnightBlue}\bfseries #1}\par\nobreak\vspace{1.5pt}}
\newcommand\rk@chapter[3]{%
  \rk@close
  \advance\rk@ch\@ne
  \rk@first=\numexpr\rk@sec+1\relax
  \def\rk@row{\noindent\hbox to\linewidth{%
    \hyperlink{#3}{#1}\hfil
    \hyperlink{#3}{\makebox[5.9em][r]{\the\rk@first
      \ifnum\rk@first<\rk@sec--\the\rk@sec\fi}}%
    \hyperlink{#3}{\makebox[4em][r]{#2}}}\par}}
\newcommand\rk@section[3]{%
  \ifnum\rk@ch>0
    \in@{section*.}{#3}\ifin@\else\advance\rk@sec\@ne\fi
    \csxdef{rk@size@\the\rk@ch}{\the\numexpr\rk@sec-\rk@first+1\relax}%
    \csgappto{rk@list@\the\rk@ch}{\rk@entry{#1}{#2}{#3}}%
  \fi}
\newcommand\rk@entry[3]{%
  \@dottedtocline{1}{0pt}{2.65em}{\hyperlink{#3}{#1}}{\hyperlink{#3}{#2}}}
\newcommand\rankoverview{%
  \clearpage\thispagestyle{plain}\markboth{Chapters}{}%
  \pdfbookmark[0]{Chapters}{rank.chapters}%
  \hypertarget{rank.map}{}%
  \begingroup
  \parindent\z@\parskip\z@
  {\LARGE\bfseries Chapters}\hfill
  \hyperref[tab:realized]{Rings and models}\qquad
  \hyperref[sec:completion]{Conclusion}\par
  \medskip
  {\small Select a chapter for its sections. The chapter numeral in the
  running head returns here.\par}
  \medskip
  \fontsize{10}{12.7}\selectfont
  \hbox to\linewidth{\textsc{Chapter}\hfil\textsc{Sections}%
    \makebox[4em][r]{\textsc{Page}}}\par
  \vspace{2pt}\hrule
  \begingroup
  \renewcommand*\numberline[1]{\makebox[4.5em][l]{##1}}%
  \def\contentsline##1##2##3##4{%
    \ifcsdef{rk@##1}{\csuse{rk@##1}{##2}{##3}{##4}}{}}%
  \@starttoc{toc}%
  \endgroup
  \endgroup}
\newcommand\rankgroup[1]{%
  \addtocontents{toc}{\protect\rk@group{#1}}}
\newcommand\rankchapter[3]{%
  \clearpage
  \refstepcounter{chapter}\label{ch:#1}%
  \addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#2}%
  \hypertarget{rank.head.\arabic{chapter}}{}%
  \markboth{#2}{}\thispagestyle{plain}%
  \noindent\hyperlink{rank.map}{\large\scshape Chapter \thechapter}%
  \hfill\hyperlink{rank.map}{\small\itshape All chapters}\par
  \vspace{4pt}{\color{MidnightBlue}\hrule height .55pt}\vspace{9pt}%
  {\raggedright\LARGE\bfseries #2\par}%
  \vspace{8pt}\noindent #3\par
  \ifcsdef{rk@list@\arabic{chapter}}{%
    \begingroup
    \vspace{11pt}\parindent\z@\parskip\z@
    \noindent{\small\scshape Sections}\hfill{\small\scshape Page}\par
    \vspace{3pt}%
    \ifnum\csuse{rk@size@\arabic{chapter}}>43\relax
      \fontsize{9.5}{11.5}\selectfont
    \else
      \fontsize{10}{12.8}\selectfont
    \fi
    \csuse{rk@list@\arabic{chapter}}%
    \endgroup
    \vspace{8pt}{\color{MidnightBlue}\hrule height .35pt}\vspace{6pt}%
  }{}}
\newcommand\rankendchapters{\addtocontents{toc}{\protect\rk@close}}
\newsavebox{\rk@running}
\newcommand\rk@header{%
  \small
  \ifnum\value{chapter}>0
    \hyperlink{rank.map}{\textsc{\thechapter}}%
    \enspace{\color{MidnightBlue}\textbar}\enspace
    \sbox\rk@running{\itshape\nouppercase{\leftmark}}%
    \hyperlink{rank.head.\arabic{chapter}}{%
      \ifdim\wd\rk@running>\dimexpr\headwidth-9em\relax
        \resizebox{\dimexpr\headwidth-9em\relax}{!}{\usebox\rk@running}%
      \else\usebox\rk@running\fi}%
  \else\itshape\nouppercase{\leftmark}\fi}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We classify the Grothendieck rings of complex fusion categories
of rank eight up to based isomorphism. There are exactly
$134$ rings, of which $99$ are commutative and $35$ are
noncommutative. Table~\ref{tab:realized} gives a construction
for each ring.
The largest fusion multiplicity is $42$, attained only by
the near-group ring $C_7+42$.

Of the $134$ rings, $116$ have a proper nontrivial fusion
subcategory, $105$ have a nonidentity invertible object
and $54$ admit a nontrivial faithful grading.
There are $39$ integral and seven strictly weakly integral
rings. The numbers of rings for which the global
Frobenius--Perron dimension $D$ has degree one through
eight are $46,62,6,17,0,2,0,1$, respectively.
The field norm of $D$ is odd in exactly $17$ cases.

The proof uses no rank-eight census, multiplicity cutoff or
pivotality assumption. We compare the two character orders of
the sphericalization and use the modular action on induction.
Local integrality separates the prime-power factors of the
twist and controls the support of the resulting columns. The structural reductions lead to
exact finite calculations. In degree eight, for example,
we exclude $\Q(\sqrt2,\sqrt3,\sqrt5)$ at even norm by
combining congruences at three and five with a bound on
a sum of four squares. A separate proof of finiteness
uses common divisors of differences of units.

The even part of Liu's fixed point construction at $N=4$
and an equivariantization from the symmetric square embedding
$\SU(4)_6\subset\SU(10)_1$ realize the same ring of dimension
$100+40\sqrt5$. We construct the near-group categories
$C_7+14$ and $C_7+42$ and identify two rank-eight duals
of the Fibonacci Hecke category of type $A_3$.
We also construct a unitary category with two regular orbits
over the product of Fibonacci and semion. Its global dimension
generates the cyclic quartic field of conductor $40$.
A stability estimate for the pentagon equation yields
unitary categorifications of the quaternion ring and a
commutative ring of maximum multiplicity $15$. A unitary
Morita dual of the latter category contains a Fibonacci
object and has maximum multiplicity $21$.

Seven subfactors realize eight of the rings as even parts.
At discriminant thirteen we determine the modular data of
the common rank-$26$ center of three Morita equivalent
categories with maximum multiplicities $10$, $16$ and $17$.
We locate the three Lagrangian algebras in a single ordering
of the simple objects. In cubic degree the category of
maximum multiplicity $27$ has a center of rank $42$ with
uniquely determined modular data.
\end{abstract}
\rankoverview

\rankgroup{The classification and the first families}
\rankchapter{opening}{Results, constructions and local integrality}{%
We state the classification, list all the rings with
their constructions and reduce exhaustiveness to one
dimension field. Section~\ref{sec:localintegral} collects
the consequences of local integrality used in the proof.}
\section{The rank-eight problem}\label{sec:opening}
Let $\cC$ be a complex fusion category of rank eight. We consider
$K_0(\cC)$ up to isomorphism preserving its simple basis, with
\[
         N_{XY}^Z=[XY:Z],\qquad d_X=\FPdim(X),\qquad
         D=\sum_X d_X^2,\qquad K=\Q(D).
\]
We call an invertible simple a line. Write $\mu=\max N_{XY}^Z$,
$\phi=(1+\sqrt5)/2$ and $D_n$ for the dihedral group of order $n$.
The category is integral when all $d_X$ are integers, weakly integral
when $D$ is an integer, and strictly weakly integral in the latter
case if some $d_X$ is irrational.

By \cite{R2,R3,R4,R5,R6,R7} and Theorem~\ref{thm:classification},
the counts up to based isomorphism are
\[
 \begin{array}{l|rrrrrrr}
 \text{rank}&2&3&4&5&6&7&8\\\hline
 \#\text{ rings}&2&5&15&17&61&33&134
 \end{array}
\]

Kai Wang \cite[Theorem~1.1]{WangG} classified the $54$
rank-eight rings with a nontrivial faithful group grading.
Of these, $36$ are commutative and $18$ noncommutative.
We give an independent proof of the graded case.

For the near-group rings over $C_7$,
Zhang \cite[Theorems~1.1 and~1.2]{Zhang7}
also obtains the necessary list $m=0,6,7,14,42$.
At $m=14,42$ he determines the modular data of
the center of a pseudo-unitary conjugate, up to
relabeling and complex conjugation.
In particular, combining \cite[\S9]{Zhang7}
with the unitary construction at $m=14$ in
Theorem~\ref{thm:seven} realizes the rank-$13$
factor predicted by Grossman and Izumi
\cite[Conjecture~7.6 and \S7.1.7(3)]{GIPotential}.

The largest multiplicities at $C_3,C_5,C_7$ are $6,40,42$.
In Section~\ref{sec:extremal} we ask whether the least positive
solution of $v^2-pu^2=1$ gives the upper bound $m\le 2pu$
for categorifiable near-group rings over $C_p$ at every odd prime $p$,
and for which primes equality is attained.
For $C_{13}$ we prove that any categorifiable multiplicity
above $13$ is either $4680$ or a multiple of $4680$ at least
$6\,074\,640$ (Proposition~\ref{prop:extremalthirteen}).

Section~\ref{sec:sfmatch} identifies eight rings in the
list with even parts of the seven subfactors of \cite{SF}.
The identifications compare ordered products in the given
bases, including those in the noncommutative ring No.~129.
The proof of exhaustiveness uses the \hyperref[sec:localintegral]{local
modular action} and its \hyperref[li:induction]{induction formulas}.
We recall the results of \emph{Local integrality and Brauer theory
for modular categories} at their first use. The labels L1, L2, \ldots\
distinguish the \rankfile{Local-integrality.md}{supplementary statements}.

\subsection{Results and scope}\label{sec:guide}
Write $U$ for the universal grading group. We call
a ring ungraded when $U=1$.

\begin{theorem}[Classification in rank eight]\label{thm:classification}
The Grothendieck rings of complex fusion categories of
rank eight are precisely the $134$ rings in
Table~\ref{tab:realized}, each occurring once up to
based isomorphism. Of these, $99$ are commutative and
$35$ are noncommutative. The distribution is
\[
\begin{array}{l|rr|r}
 & U\ne1 & U=1 & \text{total}\\\hline
 \text{integral}&18&21&39\\
 \text{strictly weakly integral}&7&0&7\\
 D\notin\Q&29&59&88\\\hline
 \text{total}&54&80&134
\end{array}
\]
The maximum fusion multiplicity satisfies $\mu\le42$,
with equality only for $C_7+42$.
\end{theorem}

This section gives the models and summarizes the reductions
by dimension field. Section~\ref{sec:completion}
completes the proof. Table~\ref{tab:evenoctic} lists
the exclusions in degree eight at even norm.
The count concerns multiplication rules. A given rule
can admit more than one tensor equivalence class of
categorifications.

\begin{theorem}[Graded and weakly integral cases]\label{thm:overview}
Every ring with $U\ne1$ or $D\in\Q$ occurs in
Table~\ref{tab:realized}. There are $54$ rings with
$U\ne1$ and $46$ weakly integral rings, with $25$ in common.
\end{theorem}
\begin{proof}
Use Theorems~\ref{thm:weak}, \ref{thm:intgraded},
\ref{thm:irrgraded} and~\ref{thm:integralcount}.
\end{proof}

In the graded column the commutative counts are
$13,5,18$ from top to bottom, in agreement with
\cite[Theorem~1.1]{WangG}. For comparison with
\cite[Appendix~C]{WangG}, the universal groups of
the $54$ rings have types $C_2,C_4,C_2^2$ or order
eight with counts $44,2,3,5$, respectively.
Counting a ring once per possible neutral rank
$4,5,6,7$ of a faithful $C_2$-grading gives
$39,4,11,2$. Nos.~$6,8$ of Table~\ref{tab:realized}
each contribute at both four and six.
These checks use the products in our list.
Indeed the supports of $\mathcal C_{\rm ad}X$
must be homogeneous. They partition the basis
and multiplication of parts gives the universal
group, as can also be checked directly in
\rankfile{checks/inventory.py}{\nolinkurl{checks/inventory.py}}.

\begin{theorem}\label{thm:oddtotal}
Exactly seventeen rank-eight rings have odd field
norm of $D$. They are ungraded, have irrational
dimension and are distributed as follows.
\[
\begin{array}{c|rrrrrrr}
 [K:\Q]&2&3&4&5&6&7&8\\\hline
 \#&7&3&4&0&2&0&1
\end{array}
\]
\end{theorem}
\begin{proof}
In degree one odd dimension would exclude all nonunit
self-duals by \cite[Lemma~5.2]{R7}, impossible in
even rank. In the irrational case use the grading
theorem, since each nontrivial grading group there
has even order. The counts in increasing degree
are Theorems~\ref{thm:quadraticodd}, \ref{thm:oddcubic},
\ref{thm:oddquartic}, \ref{thm:q5odd},
\ref{thm:oddsextic}, \ref{thm:septic} and
\ref{thm:octodd}.
\end{proof}

\begin{theorem}\label{thm:finintro}
The Grothendieck rings of complex fusion categories
of rank eight form a finite set up to based isomorphism.
There are only finitely many such categories up to
tensor equivalence.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:overview} gives finiteness in degree one.
For degrees at least three, Theorem~\ref{thm:highfinite}
uses a common divisor estimate for units.
In quadratic degree Corollary~\ref{cor:unitgcd}
reduces a putative infinite family to $\Q(\sqrt2)$
and $\Q(\sqrt5)$. Theorems~\ref{thm:silverratio}
and~\ref{thm:silverfinite} leave just the latter
field with positive realizations.
Corollary~\ref{cor:goldstatic} and
Proposition~\ref{prop:goldcolumns} then give
three lists, excluded in Theorem~\ref{thm:rankfinite}.
The categorical statement follows by
Corollary~\ref{cor:rank8categories}.
\end{proof}
This proof of finiteness does not require the full
classification. It gives no numerical cutoff.
The sharp bound on $\mu$ follows from the complete list.

We use the lower-rank theorems and the local and global
induction results of the preceding papers. For the
finite calculations in those papers see the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6-reproduction.zip}{rank-six} and
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7-reproduction.zip}{rank-seven} reproduction packages.
For rank eight we derive the reductions and their ranges
in the text. No rank-eight census or assumed bound on
multiplicities or dimensions enters an exhaustiveness argument.

\paragraph{Tables and finite calculations.}
The file \rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}}
gives all $134$ multiplication tables in the order of
Table~\ref{tab:realized}. The unique ring with dimension
field of degree eight is No.~48, the adjoint ring of
$\SU(2)_{15}$.

For the \rankfile{evenparts/README.md}{comparison with the even parts} see the
\rankfile{evenparts/match_subfactors.py}{character calculation} and the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/rank8-subfactors/verification/README.md}{construction data} of \cite{SF}.
The other calculations use the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank8-reproduction.zip}{reproduction archive}
with the \rankfile{checks/index.md}{programs}, input data,
\rankfile{checks/index.md}{certificates} and \rankfile{checks/expected.txt}{expected output} for the exact calculations.
See the \rankfile{README.md}{instructions} and
Section~\ref{sec:checks} for a complete or selective replay.

For comparison with the \href{https://github.com/sebastienpalcoux/fusion-ring-census/blob/1b8494093de41c3ca23bb8e4b836fe5be649944e/results/rank8/tables.txt.gz}{rank-eight census through multiplicity three}
and its \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/304f04f6e7c2c1071755376e9f62802caae6c91e/supplements/rank8}{verification files},
the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/compare_rank8.py}{comparison program}
checks the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank8-atlas.json}{changes of basis}
for all $96$ Atlas entries. In particular
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R8_3_928}{\texttt{R8\_3\_928}} and \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R8_3_1154}{\texttt{R8\_3\_1154}}
correspond to Nos.~94 and~96. This comparison uses the
completed tables and is independent of the proofs.

\paragraph{How to read the proofs.}
The adjoint subcategory, generated by the $XX^*$ for
simple $X$, is proper exactly when the universal grading
is nontrivial. Sections~\ref{sec:weak}--\ref{sec:irrlarge}
use its actions on homogeneous components and the
dualities between them to study the products. More generally,
any proper fusion subcategory decomposes the remaining
basis into indecomposable modules. In corank one the
dimension identity \eqref{eq:avgtrace} gives a divisibility
condition (Section~\ref{sec:corank}).

For integral rings the action of the lines and the
matrix summand of the complex algebra give the cases in
Theorem~\ref{thm:integralcount}. In irrational dimension
we use the number of lines, the largest rank of a proper
fusion subcategory and $[K:\Q]$. These arguments overlap.
A rank-four near-group subcategory with three lines gives
five rings in Theorem~\ref{thm:threebase}. Starting with
the three lines alone recovers those five and forces
three more by equivariantization.

\subsection{The list of realized rings}\label{sec:listirr}
As in \cite{R6,R7}, Table~\ref{tab:realized} is ordered by
increasing maximum multiplicity $\mu$, then by increasing
Frobenius--Perron dimension $D$. Within ties we group related
constructions. A dagger marks a noncommutative ring.
The pair $(\ell,b)$ gives the number of lines and the
rank of the adjoint subcategory, so $b=8$ characterizes
ungraded rings. The last column gives references for
the constructions.

\paragraph{Reading the dimensions.}
Put
\[
\begin{gathered}
 n=2+\phi,\qquad L_j=\frac{j}{4\sin^2(\pi/j)},\qquad
 B_m=3+\left(\frac{m+\sqrt{m^2+12}}2\right)^2,\\
 h=\frac{39+9\sqrt{13}}2,\qquad e=n(1+t^2),\quad
 t^2=1+\phi^2t,\quad t>0,\qquad r=1+2\cos(2\pi/7),\\
 D_*=144+96\sqrt2+80\sqrt3+56\sqrt6,\qquad x=\phi^6+3\sqrt2\,\phi^3,\\
 y=\phi^3+\phi\sqrt{2n}.
\end{gathered}
\]
Here $D_{\rm EH}$ is the largest root of
$z^3-585z^2+8450z-21125$ and $D_{56}$ is the
largest root of $z^3-4648z^2+59584z-175616$.
The dimensions of $\Fib$,
$\mathcal P_j=\Ad(\SU(2)_j)$, the near-group ring $C_3+m$,
the four-object Haagerup category $\mathcal H_1$ and the even
part $\mathcal E$ of $E_8$ are respectively $n,L_{j+2},B_m,h,e$.

\paragraph{Reading the models.}
We write $\Fib$ for $f^2=1+f$ and $G+m$ for the
near-group rule $X^2=\sum_{g\in G}g+mX$ with a single
nonline $X$. The symbols $\mathcal P_6,S',2D2$ are
distinguished by \eqref{eq:three-pairs}. In a regular
extension $\cB[\alpha,z]$ the basis is that of $\cB$
and its translate by a line $u$ with $u^2=z$ and
$uYu^{-1}=\alpha(Y)$. The letter $g$ denotes the unique
involution of $\cB$ when used for $z$. The automorphism
$\sigma$ interchanges the two factors for $\Fib^{\boxtimes2}$,
inverts the three lines for $\Rep(A_4)$ and $C_3+6$,
and interchanges the two nonlines otherwise.
For extensions without an odd line, $(a,\pm)$ refers to
$(a,\delta)$ in \eqref{eq:near-odd}.

In the Tambara--Yamagami constructions, the subscript
$\mathrm{gr}$ on a product keeps pairs of matching parity.
The action of $C_2$ is inversion on the lines.
The modification of an equivariantization multiplies
the odd products by the central sign line as
in Section~\ref{sec:weak}. This turns the two self-dual
odd objects of equal dimension into a dual pair.
For the orbifolds, $h$ in the model column is the line
in \eqref{eq:gen4}. In the dual in row~83, $r_0$ is the
nonline defining the $2D2$ subfactor. The symbols $H_j$
refer to duals of the Fibonacci Hecke category of type
$A_3$ on modules of rank $j$. For Nos.~$37,67,96,130$
Theorem~\ref{thm:ade} gives all algebra presentations
over labelled positive ADE sources, using \cite{HeADE}.
We use $\cC(G,H)$ for
the Morita dual of $\Vec_G$ at the subgroup $H$,
adding cocycles as in the indicated constructions.
For a left module category presented by right $A$-modules,
the Morita dual acts on the right. Its tensor product is
$F\otimes G=G\circ F$, so that $B\mapsto -\otimes_A B$
uses the usual tensor product of $A$-bimodules
\cite[\S2.5]{ENOW}. At the level of based rings,
$X\mapsto X^*$ identifies the opposite ring with the
original one.

\paragraph{Recognizing an entry.}
In the based ring let $W_j=\sum_X X^j$,
$S=\sum_{X=X^*}X$ and take the simple basis orthonormal.
Define
\begin{equation}\label{eq:recognition}
 \kappa=\langle W_2,W_2\rangle+
                3\langle W_3,S\rangle+4\langle W_4,S\rangle .
\end{equation}
For a group of order eight, the first term counts ordered
pairs with equal squares. The other inner products count
elements with trivial sixth and eighth powers, respectively.
Thus $\kappa=90$ for $D_8$ and $78$ for $Q_8$.

\begingroup
\makeatletter
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{}
\makeatother
\setlength{\LTcapwidth}{.97\linewidth}
\small\setlength{\tabcolsep}{4.5pt}\renewcommand{\arraystretch}{.978}
\begin{longtable}{@{}r r l r c >{\raggedright\arraybackslash}p{.32\linewidth}
                                     >{\raggedright\arraybackslash}p{.225\linewidth}@{}}
\caption{Realized Grothendieck rings of rank eight. A dagger marks
a noncommutative ring.}\label{tab:realized}\\
\toprule
No.&$\mu$&$D$&$\kappa$&$\ell,b$&Model or construction&Reference\\\midrule
\endfirsthead
\multicolumn{7}{@{}l}{\emph{Table~\thetable\ continued. Realized rings of rank eight}}\\[3pt]
\toprule
No.&$\mu$&$D$&$\kappa$&$\ell,b$&Model or construction&Reference\\\midrule
\endhead
\midrule
\multicolumn{7}{r@{}}{\footnotesize Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
1 & 1 & $8$ & 120 & $8,1$ & $\Vec_{C_2^3}$ & Thm.~\ref{thm:intgraded}\\ 
2 & 1 & $8$ & 76 & $8,1$ & $\Vec_{C_4\times C_2}$ & Thm.~\ref{thm:intgraded}\\ 
3 & 1 & $8$ & 54 & $8,1$ & $\Vec_{C_8}$ & Thm.~\ref{thm:intgraded}\\ 
4$^\dagger$ & 1 & $8$ & 90 & $8,1$ & $\Vec_{D_8}$ & Thm.~\ref{thm:intgraded}\\ 
5$^\dagger$ & 1 & $8$ & 78 & $8,1$ & $\Vec_{Q_8}$ & Thm.~\ref{thm:intgraded}\\ 
6 & 1 & $12$ & 116 & $6,3$ & $\TY(C_3)\boxtimes\Vec_{C_2}$ & Thm.~\ref{thm:weak}, \cite{TY}\\ 
7 & 1 & $12$ & 74 & $6,3$ & $\TY(C_3)\boxtimes_{\rm gr}\Vec_{C_4}$ & Thm.~\ref{thm:weak}\\ 
8$^\dagger$ & 1 & $12$ & 130 & $6,3$ & $\TY(C_3)\rtimes C_2$ & Thm.~\ref{thm:weak}, \cite{GNN}\\ 
9 & 1 & $14$ & 84 & $7,7$ & $\TY(C_7)$ & \cite[Thm.~3.2]{TY}\\ 
10 & 1 & $4n$ & 160 & $4,2$ & $\Fib\boxtimes\Vec_{C_4}$ & Prop.~\ref{prop:irrregular}\\ 
11 & 1 & $4n$ & 224 & $4,2$ & $\Fib\boxtimes\Vec_{C_2^2}$ & Prop.~\ref{prop:irrregular}\\ 
12 & 1 & $20$ & 340 & $4,4$ & $\Rep(D_{10})[1,1]$ & Thm.~\ref{thm:intgraded}\\ 
13 & 1 & $20$ & 326 & $4,4$ & $\Rep(D_{10})[1,g]$ & Thm.~\ref{thm:intgraded}\\ 
14$^\dagger$ & 1 & $20$ & 290 & $4,4$ & $\Rep(D_{10})[\sigma,1]$ & Thm.~\ref{thm:intgraded}\\ 
15$^\dagger$ & 1 & $20$ & 264 & $4,4$ & $\Rep(D_{10})[\sigma,g]$ & Thm.~\ref{thm:intgraded}\\ 
16 & 1 & $6n$ & 228 & $3,6$ & $\Fib\boxtimes\TY(C_3)$ & Prop.~\ref{prop:irrsix}, \cite{TY}\\ 
17 & 1 & $24$ & 126 & $6,8$ & $\Vec_{Q_8}^{C_3}$, cycling $i,j,k$ & Prop.~\ref{prop:twoout}\\ 
18 & 1 & $24$ & 466 & $4,6$ & $\TY(C_6)^{C_2}$ & Thm.~\ref{thm:weak}\\ 
19 & 1 & $24$ & 414 & $4,6$ & $\TY(C_6)^{C_2}$ modified & Thm.~\ref{thm:weak}\\ 
20 & 1 & $26$ & 456 & $2,8$ & $\Rep(D_{26})$ & Prop.~\ref{prop:cyclicfixed}\\ 
21 & 1 & $2n^2$ & 484 & $2,4$ & $(\Fib^{\boxtimes2})[1,1]$ & Prop.~\ref{prop:irrregular}\\ 
22$^\dagger$ & 1 & $2n^2$ & 422 & $2,4$ & $(\Fib^{\boxtimes2})[\sigma,1]$ & Prop.~\ref{prop:irrregular}\\ 
23 & 1 & $2L_8$ & 480 & $4,4$ & $\mathcal P_6[1,1]$ & Prop.~\ref{prop:irrregular}, \cite{EdieBP}\\ 
24 & 1 & $2L_8$ & 400 & $4,4$ & $\mathcal P_6[1,g]$ & Prop.~\ref{prop:irrregular}, \cite{EdieBP}\\ 
25$^\dagger$ & 1 & $2L_8$ & 426 & $4,4$ & $\mathcal P_6[\sigma,1]$ & Prop.~\ref{prop:irrregular}, \cite{EdieBP}\\ 
26$^\dagger$ & 1 & $2L_8$ & 438 & $4,4$ & $\mathcal P_6[\sigma,g]$ & Prop.~\ref{prop:irrregular}, \cite{EdieBP}\\ 
27 & 1 & $2L_8$ & 196 & $4,4$ & $S'[1,1]$ & Prop.~\ref{prop:irrregular}\\ 
28 & 1 & $2L_8$ & 208 & $4,4$ & $S'[1,g]$ & Prop.~\ref{prop:irrregular}\\ 
29$^\dagger$ & 1 & $2L_8$ & 234 & $4,4$ & $S'[\sigma,1]$ & Prop.~\ref{prop:irrregular}\\ 
30$^\dagger$ & 1 & $2L_8$ & 186 & $4,4$ & $S'[\sigma,g]$ & Prop.~\ref{prop:irrregular}\\ 
31 & 1 & $36$ & 771 & $2,6$ & $\TY(C_9)^{C_2}$ & Thm.~\ref{thm:intgraded}\\ 
32 & 1 & $36$ & 709 & $2,6$ & $\TY(C_9)^{C_2}$ modified & Thm.~\ref{thm:intgraded}\\ 
33 & 1 & $36$ & 780 & $2,6$ & $\TY(C_3^2)^{C_2}$ & Thm.~\ref{thm:intgraded}\\ 
34 & 1 & $36$ & 718 & $2,6$ & $\TY(C_3^2)^{C_2}$ modified & Thm.~\ref{thm:intgraded}\\ 
35 & 1 & $10n$ & 806 & $2,8$ & $\Fib\boxtimes\Rep(D_{10})$ & Prop.~\ref{prop:fibfixed}\\ 
36 & 1 & $2L_9$ & 686 & $2,4$ & $\mathcal P_7\boxtimes\Vec_{C_2}$ & Prop.~\ref{prop:irrregular}\\ 
37 & 1 & $n^3$ & 1181 & $1,8$ & $\Fib^{\boxtimes3}$ & Prop.~\ref{prop:fibsquarereg}\\ 
38 & 1 & $nL_8$ & 1176 & $2,8$ & $\Fib\boxtimes\mathcal P_6$ & Thm.~\ref{thm:pairfinish}\\ 
39 & 1 & $nL_8$ & 440 & $2,8$ & $\Fib\boxtimes S'$ & Thm.~\ref{thm:pairfinish}\\ 
40 & 1 & $nL_9$ & 1722 & $1,8$ & $\Fib\boxtimes\mathcal P_7$ & Thm.~\ref{thm:pnine}\\ 
41 & 1 & $72$ & 1708 & $2,8$ & Triality, $b=0$ & Thm.~\ref{thm:twos}, \cite{Gauging}\\ 
42 & 1 & $72$ & 1717 & $2,8$ & Triality, $b=1$ & Thm.~\ref{thm:twos}, \cite{Gauging}\\ 
43$^\dagger$ & 1 & $40+16\sqrt5$ & 1650 & $4,8$ & $3^{C_4}$, $h=0$ & Prop.~\ref{prop:orbitmodels}, \cite{Izumi3n}\\ 
44$^\dagger$ & 1 & $40+16\sqrt5$ & 294 & $4,8$ & Orbifold on $C_{16}$, $h=2$ & Prop.~\ref{prop:orbitmodels}, \cite{IzumiNear}\\ 
45 & 1 & $40+16\sqrt5$ & 1832 & $4,8$ & $3^{C_2^2}$, $h=0$ & Prop.~\ref{prop:orbitmodels}, \cite{Izumi3n}\\ 
46 & 1 & $40+16\sqrt5$ & 444 & $4,8$ & Orbifold on $C_4^2$, $h\ne0$ & Prop.~\ref{prop:orbitmodels}, \cite{IzumiNear}\\ 
47 & 1 & $L_{16}$ & 2636 & $2,8$ & $\mathcal P_{14}$ & Prop.~\ref{prop:aderings}\\ 
48 & 1 & $L_{17}$ & 3282 & $1,8$ & $\mathcal P_{15}$ & Thm.~\ref{thm:octodd}\\ 
\addlinespace[2pt]
49 & 2 & $24$ & 360 & $6,4$ & $\Rep(A_4)[1,1]$ & Thm.~\ref{thm:intgraded}\\ 
50$^\dagger$ & 2 & $24$ & 386 & $6,4$ & $\Rep(A_4)[\sigma,1]$ & Thm.~\ref{thm:intgraded}\\ 
51 & 2 & $32$ & 1024 & $4,7$ & Extension of $\Rep H_{C:\sigma_1}$ & \S\ref{sec:hopf16}, \cite{DavydovRunkel}\\ 
52$^\dagger$ & 2 & $42$ & 246 & $3,5$ & Dual at $C_3$ of an $S_3$-extension of $\Vec_{C_7}$ & Thm.~\ref{thm:weak}, \cite{ENOHomotopy}\\ 
53 & 2 & $12n$ & 896 & $3,8$ & $\Fib\boxtimes\Rep(A_4)$ & Thm.~\ref{thm:deck}\\ 
54 & 2 & $48$ & 1112 & $2,5$ & $\TY(C_2^2)^{S_3}$ & Thm.~\ref{thm:intgraded}\\ 
55 & 2 & $48$ & 1054 & $2,5$ & $\TY(C_2^2)^{S_3}$ modified & Thm.~\ref{thm:intgraded}\\ 
56 & 2 & $48$ & 816 & $3,8$ & $\Rep(C_2^4\rtimes C_3)$ & Prop.~\ref{prop:cyclicfixed}\\ 
57 & 2 & $48$ & 348 & $3,8$ & $\Rep(C_4^2\rtimes C_3)$ & Prop.~\ref{prop:cyclicfixed}\\ 
58 & 2 & $68$ & 1522 & $4,8$ & $\Rep(C_{17}\rtimes C_4)$ & Prop.~\ref{prop:cyclicfixed}\\ 
59 & 2 & $14r^2$ & 1214 & $1,5$ & Charge-conjugation extension of $\Ad(\SU(3)_4)$ & Prop.~\ref{prop:irrfive}, \cite{R5}\\ 
60 & 2 & $2h$ & 1636 & $2,4$ & $\mathcal H_1\boxtimes\Vec_{C_2}$ & Prop.~\ref{prop:irrregular}, \cite{R4}\\ 
61 & 2 & $40+16\sqrt5$ & 1896 & $4,4$ & $2D2[1,1]$ & Prop.~\ref{prop:irrregular}, \cite{GISGraded}\\ 
62$^\dagger$ & 2 & $40+16\sqrt5$ & 1842 & $4,4$ & $2D2[\sigma,g]$ & Prop.~\ref{prop:irrregular}, \cite{GISGraded}\\ 
63 & 2 & $80$ & 1860 & $5,8$ & $\Rep(C_2^4\rtimes C_5)$ & Prop.~\ref{prop:cyclicfixed}\\ 
64 & 2 & $L_8^2/2$ & 3136 & $2,8$ & Two $\mathcal P_6$ sharing $g$ & Thm.~\ref{thm:pairfinish}\\ 
65 & 2 & $L_8^2/2$ & 1772 & $2,8$ & Two $S'$ sharing $g$ & Thm.~\ref{thm:pairfinish}\\ 
66 & 2 & $nh$ & 4353 & $1,8$ & $\Fib\boxtimes\mathcal H_1$ & Thm.~\ref{thm:hfour}\\ 
67 & 2 & $n(20+8\sqrt5)$ & 5088 & $2,8$ & $\Fib\boxtimes 2D2$ & Thm.~\ref{thm:pairfinish}\\ 
68 & 2 & $168$ & 1774 & $3,8$ & $\Rep(\mathrm A\Gamma\mathrm L(1,8))$ & Prop.~\ref{prop:movethree}\\ 
69$^\dagger$ & 2 & $168$ & 4440 & $3,8$ & $\cC(\mathrm{PSL}_2(7),C_7\rtimes C_3)$ & Prop.~\ref{prop:nci3}\\ 
70 & 2 & $96+64\sqrt2$ & 5500 & $2,8$ & $\mathcal L_4$ from $C_4+4$ & Thm.~\ref{thm:ngcenter}, \cite{IzumiNear}\\ 
71 & 2 & $L_{26}/2$ & 7891 & $1,8$ & $\mathcal D_{14}$, local $\SU(2)_{24}$ modules & Prop.~\ref{prop:aderings}, \cite{KO}\\ 
72 & 2 & $120+36\sqrt{10}$ & 7432 & $2,8$ & $\mathcal J_6$, dual of $3^{C_6}$ & Thm.~\ref{thm:hidual}, \cite{GID}\\ 
73$^\dagger$ & 2 & $136+32\sqrt{17}$ & 10122 & $4,8$ & $\mathcal{AH}_4$ on $C_4$ & Prop.~\ref{prop:orbitmodels}, \cite{AH}\\ 
74 & 2 & $136+32\sqrt{17}$ & 10712 & $4,8$ & $\mathcal{AH}_5$ on $C_2^2$ & Prop.~\ref{prop:orbitmodels}, \cite{AH}\\ 
75 & 2 & $5(3n-3)^2$ & 10205 & $1,8$ & $\mathcal L_{3,3}$ from $C_5+5$ & Thm.~\ref{thm:ngcenter}\\ 
76 & 2 & $5(3n-3)^2$ & 10214 & $1,8$ & $\mathcal L_9$ from $C_5+5$ & Thm.~\ref{thm:ngcenter}\\ 
77 & 2 & $7(53+7\sqrt{53})/2$ & 12821 & $1,8$ & $\mathcal J_7$, dual of $3^{C_7}$ & Thm.~\ref{thm:hidual}, \cite{GSY}\\ 
\addlinespace[2pt]
78 & 3 & $2B_3$ & 656 & $6,4$ & $(C_3+3)\boxtimes\Vec_{C_2}$ & Prop.~\ref{prop:irrregular}, \cite{R4}\\ 
79$^\dagger$ & 3 & $2B_3$ & 526 & $3,4$ & $(C_3+3)$ extension, $(0,-)$ & Prop.~\ref{prop:oddthree}\\ 
80 & 3 & $nB_3$ & 1713 & $3,8$ & $\Fib\boxtimes(C_3+3)$ & Thm.~\ref{thm:threebase}\\ 
81 & 3 & $2e$ & 1626 & $1,4$ & $E_8$ with its parity grading & \S\ref{sec:irrgraded}, \cite[\S3]{EdieBP}\\ 
82 & 3 & $2e$ & 1908 & $2,4$ & $\mathcal E\boxtimes\Vec_{C_2}$ & Prop.~\ref{prop:irrregular}, \cite{R4}\\ 
83$^\dagger$ & 3 & $40+16\sqrt5$ & 1574 & $1,6$ & $2D2$ extension dual at $1+r_0$ & Prop.~\ref{prop:irrsix}, \cite{Grossman2D2}\\ 
84 & 3 & $78$ & 2244 & $6,8$ & $\Rep(C_{13}\rtimes C_6)$ & Prop.~\ref{prop:cyclicfixed}\\ 
85 & 3 & $2B_6$ & 2744 & $6,8$ & $(C_3+6)^{C_2}$, self-dual & Prop.~\ref{prop:sixmodels}, \cite{IzumiNear}\\ 
86 & 3 & $2B_6$ & 470 & $6,8$ & $(C_3+6)^{C_2}$, dual pair & Prop.~\ref{prop:sixmodels}, \cite{IzumiNear}\\ 
87$^\dagger$ & 3 & $B_3^2/3$ & 2389 & $3,8$ & Shared $C_3$, levels $3,3$ & Thm.~\ref{thm:threebase}\\ 
88 & 3 & $ne$ & 5145 & $1,8$ & $\Fib\boxtimes\mathcal E$ & Thm.~\ref{thm:e8extension}\\ 
89 & 3 & $3n^3$ & 3253 & $3,8$ & $(\Fib^{\boxtimes3})^{C_3}$ & Thm.~\ref{thm:deck}\\ 
90$^\dagger$ & 3 & $136+32\sqrt{17}$ & 8888 & $1,8$ & $\mathcal J'_8$ from $3^{C_8}$ & Thm.~\ref{thm:hideeq}, \cite{GID}\\ 
91 & 3 & $360$ & 18324 & $1,8$ & $\cC(A_6,\omega,A_5,\psi)$ & Thm.~\ref{thm:perfect}\\ 
92 & 3 & $D_*$ & 8304 & $2,8$ & $R_{\rm ex}$ from $\SU(3)_{21}\subset (E_7)_1$ & Thm.~\ref{thm:q24}, \cite{Gan21}\\ 
93$^\dagger$ & 3 & $D_*$ & 18806 & $2,8$ & $R_{\rm mat}$, half-$E_6$ extension dual & Thm.~\ref{thm:q24}, \cite[\S22]{R6}\\ 
94$^\dagger$ & 3 & $D_*$ & 1514 & $2,8$ & $R_{\rm quat}$, unitary associator & Thm.~\ref{thm:quaternionconstruction}\\ 
95 & 3 & $660$ & 28776 & $1,8$ & $\Rep(\mathrm{PSL}_2(11))$ & Thm.~\ref{thm:perfect}\\ 
96$^\dagger$ & 3 & $540+240\sqrt5$ & 42802 & $2,8$ & $H_4$, Hecke dual on four simples & Thm.~\ref{thm:hecke}, \cite{HLP}\\ 
\addlinespace[2pt]
97 & 4 & $120$ & 5026 & $2,8$ & $\cC(S_5,S_4)$ & Prop.~\ref{prop:threetrans}\\ 
98 & 4 & $100+40\sqrt5$ & 6256 & $2,8$ & $R_{\mathrm{sym}}$, Liu's fixed point model & Thm.~\ref{thm:symfour}, \cite{CoqSch,LiuYL,XuCFT}\\ 
99 & 4 & $200$ & 8754 & $4,8$ & $\Rep(\F_5^2\rtimes Q_8)$ & Prop.~\ref{prop:klein}\\ 
100$^\dagger$ & 4 & $D_{\rm EH}$ & 30389 & $1,8$ & Extended Haagerup $\mathcal{EH}_2$ & Thm.~\ref{thm:eh}, \cite[\S2]{EH8}\\ 
101$^\dagger$ & 4 & $D_{\rm EH}$ & 23069 & $1,8$ & Extended Haagerup $\mathcal{EH}_4$ & Thm.~\ref{thm:eh}, \cite[\S2]{EH8}\\ 
102 & 4 & $560+392\sqrt2$ & 47512 & $1,8$ & $\mathcal S_1$, first even part & Thm.~\ref{thm:silverpair}, \cite[Thm.~5.1]{SF}\\ 
\addlinespace[2pt]
103 & 5 & $2n(1+y^2)$ & 4136 & $2,8$ & $\mathcal H_{40}$, Fibonacci and semion & Thm.~\ref{thm:heforty}\\ 
104 & 5 & $720$ & 30274 & $2,8$ & $\Rep(M_{10})$ & Prop.~\ref{prop:threetrans}, \cite{AtlasM}\\ 
\addlinespace[2pt]
105 & 6 & $56$ & 1590 & $7,8$ & $\Rep(\F_8\rtimes\F_8^\times)$ & Thm.~\ref{thm:integralone}\\ 
106 & 6 & $2B_6$ & 2816 & $6,4$ & $(C_3+6)[1,1]$ & Prop.~\ref{prop:irrregular}, \cite{IzumiNear}\\ 
107$^\dagger$ & 6 & $2B_6$ & 2866 & $6,4$ & $(C_3+6)[\sigma,1]$ & Prop.~\ref{prop:irrregular}, \cite{IzumiNear}\\ 
108$^\dagger$ & 6 & $2B_6$ & 2062 & $3,4$ & $(C_3+6)$ extension, $(0,-)$ & Prop.~\ref{prop:oddthree}\\ 
109 & 6 & $2B_6$ & 1976 & $3,4$ & $(C_3+6)$ extension, $(0,+)$ & Prop.~\ref{prop:oddthree}\\ 
110$^\dagger$ & 6 & $2B_6$ & 2110 & $3,4$ & $(C_3+6)$ extension, $(3,-)$ & Prop.~\ref{prop:oddsix}\\ 
111 & 6 & $2B_6$ & 2042 & $3,4$ & $(C_3+6)$ extension, $(3,+)$ & Prop.~\ref{prop:oddsix}\\ 
112 & 6 & $nB_6$ & 7824 & $3,8$ & $\Fib\boxtimes(C_3+6)$ & Thm.~\ref{thm:threebase}\\ 
113$^\dagger$ & 6 & $B_3B_6/3$ & 9982 & $3,8$ & Shared $C_3$, levels $3,6$ & Thm.~\ref{thm:threebase}\\ 
114 & 6 & $300$ & 18266 & $4,8$ & $\Rep(\F_5^2\rtimes\mathrm{Dic}_3)$ & Prop.~\ref{prop:onepairfour}\\ 
115$^\dagger$ & 6 & $B_6^2/3$ & 43054 & $3,8$ & Shared $C_3$, levels $6,6$ & Thm.~\ref{thm:threebase}\\ 
\addlinespace[2pt]
116 & 7 & $(77+7\sqrt{77})/2$ & 2261 & $7,8$ & Near-group $C_7+7$ & Thm.~\ref{thm:seven}, \cite{IzumiNear}\\ 
117$^\dagger$ & 7 & $D_{\rm EH}$ & 37895 & $1,8$ & Extended Haagerup $\mathcal{EH}_3$ & Thm.~\ref{thm:eh}, \cite[\S2]{EH8}\\ 
\addlinespace[2pt]
118 & 8 & $e^2/n$ & 25290 & $1,8$ & Two $\mathcal E$ sharing Fibonacci & Thm.~\ref{thm:e8extension}\\ 
\addlinespace[2pt]
119 & 9 & $120+48\sqrt5$ & 11020 & $3,8$ & $4442$ even part & Thm.~\ref{thm:deck}, \cite{Grossman2D2}\\ 
\addlinespace[2pt]
120$^\dagger$ & 10 & $168$ & 12038 & $3,8$ & $\cC(\mathrm{GL}_3(2),\omega,A_4)$ & Thm.~\ref{thm:integralone}\\ 
121 & 10 & $560+392\sqrt2$ & 85784 & $1,8$ & $\mathcal S_3$, dual at $8+5\sqrt2$ & Thm.~\ref{thm:silverthird}, \cite[Thm.~7.1(c)]{SF}\\ 
122 & 10 & $560+392\sqrt2$ & 52312 & $1,8$ & $\mathcal S_4$, signed cup & Thm.~\ref{thm:silverfourth}, \cite[Thm.~6.1]{SF}\\ 
123 & 10 & $560+392\sqrt2$ & 52504 & $1,8$ & $\mathcal S_5$, second even part & Thm.~\ref{thm:silverpair}, \cite[Thm.~5.1]{SF}\\ 
124 & 10 & $2340+648\sqrt{13}$ & 644376 & $1,8$ & $\mathcal Q_{10,\mathrm R}$, dual at $12+3\sqrt{13}$ & Thm.~\ref{thm:q2}, \cite[Thm.~7.1(a)]{SF}\\ 
\addlinespace[2pt]
125 & 12 & $660$ & 65748 & $1,8$ & $\cC(\mathrm{PSL}_2(11),A_5)$ & Thm.~\ref{thm:perfect}\\ 
\addlinespace[2pt]
126 & 14 & $112+28\sqrt{14}$ & 13454 & $7,8$ & Near-group $C_7+14$ & Thm.~\ref{thm:seven}, \cite{IzumiNear}\\ 
\addlinespace[2pt]
127 & 15 & $2n(1+x^2)$ & 285984 & $2,8$ & $\mathcal R_{15}$, graph construction & Thm.~\ref{thm:a2}\\ 
\addlinespace[2pt]
128 & 16 & $2340+648\sqrt{13}$ & 868996 & $1,8$ & $\mathcal Q_{16,\mathrm R}$, even part at $4+\sqrt{13}$ & Thm.~\ref{thm:q4}, \cite[Thm.~4.1]{SF}\\ 
\addlinespace[2pt]
129$^\dagger$ & 17 & $2340+648\sqrt{13}$ & 653058 & $1,8$ & $\mathcal Q_{17,\mathrm N}$, dual at $19+5\sqrt{13}$ & Thm.~\ref{thm:q17}, \cite[Thm.~7.1(b)]{SF}\\ 
\addlinespace[2pt]
130$^\dagger$ & 19 & $540+240\sqrt5$ & 132481 & $1,8$ & $H_8$, Hecke dual on eight simples & Thm.~\ref{thm:hecke}, \cite{HLP}\\ 
\addlinespace[2pt]
131 & 21 & $2n(1+x^2)$ & 68856 & $2,8$ & $\mathcal R$, Morita dual of $\mathcal R_{15}$ & Thm.~\ref{thm:a3}\\ 
\addlinespace[2pt]
132 & 23 & $600$ & 69312 & $3,8$ & $\Rep(\F_5^2\rtimes\mathrm{SL}_2(3))$ & Thm.~\ref{thm:integralone}\\ 
\addlinespace[2pt]
133 & 27 & $D_{56}$ & 894582 & $1,8$ & $\mathcal B_{27}$, even part at $8\cos^2(\pi/7)$ & Thm.~\ref{thm:b27}, \cite[Thm.~3.1]{SF}\\ 
\addlinespace[2pt]
134 & 42 & $896+336\sqrt7$ & 313026 & $7,8$ & Near-group $C_7+42$ & Thm.~\ref{thm:a4}\\ 
\end{longtable}
\endgroup

\clearpage
\subsection{Selected constructions and exclusions in degree eight}\label{sec:pending}
For No.~98 let $A=K_0(\Rep(D_{10}))$. Write $g$ for
its nonidentity line and $X,Y$ for its two-dimensional
classes. The ring is
\[
 R_{\mathrm{sym}}=A[P]/(P^2-g-(X+Y)P),\qquad P^*=gP.
\]
Theorem~\ref{thm:symfour} identifies this ring in the
unitary even part of Liu's fixed point planar algebra at
$N=4$ directly from the principal graph \cite[Theorem~9.8]{LiuYL}.
A second construction uses the symmetric square embedding
$\SU(4)_6\subset\SU(10)_1$ studied in \cite{CoqSch}.
Xu \cite[\S3.2]{XuCFT}
obtained the rank-ten fusion rules and pointed out the
relation to equivariantization by complex conjugation.
We construct the action on the neutral component of
the modules over the extension algebra and determine
the products and duality after equivariantization.
Besides the lines and the two simples of dimension two
there are a dual pair $P,gP$ of dimension $2+\sqrt5$
and the two simples $PX,PY$ of twice this dimension.

Theorems~\ref{thm:quaternionconstruction}, \ref{thm:a2},
\ref{thm:a3} and~\ref{thm:a4} give
categorifications of Nos.~94, 127, 131 and~134, respectively.
In particular No.~134 realizes the modular data of
rank $22$ with the connected \'etale algebra $\one+y$
of Theorem~\ref{thm:fortytwo}.
Theorem~\ref{thm:candidateactions} restricts the
module categories in all four cases.

Nos.~127 and~131 have the same
dimension. By Theorems~\ref{thm:a2} and~\ref{thm:a3}
they occur in the same Morita class. In the rank-$36$
centralizer of the semion the sum $B$ of the four vacuum
translates admits connected \'etale algebras both with
and without a proper nontrivial connected \'etale
subalgebra, by Theorem~\ref{thm:rot36}.
Theorem~\ref{thm:rotdata} determines the common
modular data and the two restriction maps.

At discriminant thirteen the two rational triples
give Nos.~124 and~128. The same Morita class contains
the noncommutative ring No.~129. Theorem~\ref{thm:ncqs4}
determines its products and Theorem~\ref{thm:q17}
identifies its subfactor realization.
The four possibilities at discriminant eight in
Theorem~\ref{thm:pusilverend} are Nos.~102, 121, 122 and~123.
Section~\ref{sec:status}
describes the scope of the reduction for simple rings.

\begin{center}
\begin{minipage}{\linewidth}
\makeatletter\def\@captype{table}\makeatother
\caption{Exclusions in degree eight at even field norm.
Theorems~\ref{thm:octthird} and~\ref{thm:octenergy}
give the list. Write $F_m=\Q(\zeta_m)^+$ and let
$F_{17,4}$ be the quartic subfield of $F_{17}$.
The last three rows distinguish the fields of
conductor $120$.}\label{tab:evenoctic}
\centering\small
\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}cll@{}}
\toprule
Conductor&Dimension field $K$&Exclusion\\\midrule
$17$  & $F_{17}$ & Theorem~\ref{thm:oct17}\\
$32$  & $F_{32}$ & Theorem~\ref{thm:octcyclic}\\
$40$  & $F_{40}$ & Theorem~\ref{thm:oct40end}\\
$48$  & $F_{48}$ & Theorem~\ref{thm:oct48}\\
$60$  & $F_{60}$ & Propositions~\ref{prop:oct60split} and~\ref{prop:oct60unitary}\\
$80$  & $F_{16}(\sqrt5)$ & Theorem~\ref{thm:oct80}\\
$85$  & $F_{17,4}(\sqrt5)$ & Theorem~\ref{thm:oct85}\\
$105$ & $F_{15}(\sqrt{21})$ & Theorem~\ref{thm:oct105165}\\
$140$ & $F_{20}(\sqrt7)$ & Theorem~\ref{thm:oct140seven}\\
$165$ & $F_{15}(\sqrt{33})$ & Theorem~\ref{thm:oct105165}\\
$120$ & $F_{15}(\sqrt2)$ & Theorem~\ref{thm:octpair120}\\
$120$ & $F_{15}(\sqrt6)$ & Theorem~\ref{thm:octpair120}\\
$120$ & $\Q(\sqrt2,\sqrt3,\sqrt5)$ & Corollaries~\ref{cor:octmultiseven} and~\ref{cor:octmultiendseven}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\paragraph{What the finite lists count.}
In the last row of Table~\ref{tab:evenoctic} consider
the eight summands of induction of the unit in the
center. Their signed sums, indexed by Galois characters,
give vectors on which we study the part of the modular
representation at two. We often keep only some coordinates
and a lattice restricting the central dimensions.
For example, a row of Section~\ref{sec:octmultilow}
may admit several choices of the ten signed coefficients
$X_d,Y_d$ at $d=12,24,40,60,120$ omitted from the projection.
Each such choice over a row counts as one signed lift.
A rejected lift excludes all rings giving those data.
The same necessary data could come from several rings,
and a surviving lift need not come from any ring.
For a concrete example, Section~\ref{sec:octmultipairsquare}
writes the last $108$ lifts as two products of small sets.
The proof of Corollary~\ref{cor:octmultiendseven} explains
how the earlier lists overlap.
Proposition~\ref{prop:octmultifamilies} groups the
$1\,596\,662$ lifts into $54\,517$ families by means
of at most two equations over $\F_2$ on their signs.

\begin{proposition}\label{prop:recognition}
The integer $\kappa$ separates the $134$ entries of
Table~\ref{tab:realized}.
Of these rings, $99$ are commutative and
$35$ are noncommutative.
\end{proposition}
\begin{proof}
A based isomorphism intertwines duality and preserves
the inner product, hence preserves \eqref{eq:recognition}.
Using the products in the indicated constructions gives
the column headed $\kappa$, whose entries are pairwise
distinct. The dagger count follows by comparing $XY$ and
$YX$ on the basis. The files \rankfile{checks/model_rules.py}{\nolinkurl{checks/model_rules.py}}
and \rankfile{checks/inventory.py}{\nolinkurl{checks/inventory.py}} perform the multiplications
and the comparisons as explained in Section~\ref{sec:checks}.
The file \rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}} gives all the products
in the order of Table~\ref{tab:realized}.
\end{proof}%

\subsection{Noncommutative rings in irrational dimension}
\begin{theorem}\label{thm:noncommoverview}
Suppose $U=1$, $D$ is irrational and the Grothendieck
ring is noncommutative. With only the unit invertible
there are exactly six rings. In all there are
exactly fifteen rings, as follows.
\[
\begin{array}{c|c|l}
 \#\text{ lines}&\#\text{ rings}&\text{models}\\\hline
 1&6&H_8,\ \mathcal J'_8,\ \mathcal Q_{17,\mathrm N},\ \mathcal{EH}_2,\ \mathcal{EH}_3,\
                 \mathcal{EH}_4\\
 2&3&H_4,\ R_{\rm mat},\ R_{\rm quat}\\
 3&3&\text{the pairs of \eqref{eq:twins}}\\
 4&3&\text{\eqref{eq:gen4} for }C_4
\end{array}
\]
In particular, with all gradings and all dimensions
included, the total number of noncommutative rings
in rank eight is exactly $35$.
\end{theorem}
\begin{proof}
A matrix summand leaves at most four scalar positions,
so the degree of $D$ is at most four. At one line use
Corollary~\ref{cor:ncquadratic} and
Theorems~\ref{thm:nccubic}, \ref{thm:ncquartic}.
At two lines use Theorem~\ref{thm:paulicomplete}
and the unitary realization in
Theorem~\ref{thm:quaternionconstruction}.
For the latter we apply a stability estimate for the
pentagon equation (Lemma~\ref{lem:smallpentagon})
to a family of rational matrices. This also realizes
the rank-twenty modular data of
Theorem~\ref{thm:qcompletion}.
In this case Proposition~\ref{prop:pdiscrete} bounds
two rational Fourier coefficients by using a single
label at each of several dyadic twists. Their denominators
in the last possible fields are small enough for a
comparison of three Pell sequences modulo ten primes.
At three and four use Theorems~\ref{thm:gthree}
and~\ref{thm:fourirr}, observing that inversion in
\eqref{eq:gen4} is trivial on the Klein group.
Five lines are impossible, six give a cyclic group
and a commutative ring by Theorem~\ref{thm:sixcomplete}
and \eqref{eq:sixrule},
and seven give a cyclic near-group ring.
Use Theorem~\ref{thm:overview} and
Proposition~\ref{prop:recognition} to include the
weakly integral and graded cases.
\end{proof}

\subsection{Proper subcategories with a nonintegral simple}
The construction of No.~131 uses two restrictions on possible
fusion rules. We prove each restriction separately from
the existence results.

\begin{lemma}\label{lem:subupper}
If a rank-eight fusion category has a proper fusion subcategory
with a nonintegral simple, its ring is among the fifty-one entries
listed in the proof below. Among these only No.~131 has
dimension greater than $4700$.
\end{lemma}
\begin{proof}
For the graded column use the complete classification
above. The Fibonacci entries are Nos.~$10,11,16,21,22$ and
$81$--$83$ in Table~\ref{tab:realized}. Of the other
graded rings, Nos.~$6,8,23$--$30,36,59$--$62,78,79$ and
$106$--$111$ admit such a subcategory. A direct test is
to close each nonintegral simple and its dual under
taking constituents of products.

In the ungraded case without a Fibonacci object,
Proposition~\ref{prop:shortbase} gives the two rings
sharing an involution and the three sharing the lines
of order three, Nos.~$64,65,87,113,115$.
Indeed the other possibility $H_8$ contains Fibonacci.
With a Fibonacci object, the only noncommutative
entry is $H_8$ by Theorem~\ref{thm:fibmatrix}.
For commutative rings with only the unit invertible
Theorem~\ref{thm:fibunits} gives Nos.~$37,40,66,88,118$.
With three lines use Theorem~\ref{thm:sixbase},
giving Nos.~$53,80,112$. With two use
Section~\ref{sec:fibline}. In addition to Nos.~$35,38,39,67$,
the cyclic quartic case in Proposition~\ref{prop:frforty}
gives $\mathcal H_{40}$, No.~103, and the biquadratic
case in Proposition~\ref{prop:frpell} gives $\mathcal R$
of \eqref{eq:frcandidate}, No.~131.
Four lines would give a grading and there is no room
for more since the lines and their products with $f$
are disjoint. The dimension bound follows by comparing
the expressions in the table. In the entire table the only
dimensions above $4700$ are those of Nos.~127 and~131.
\end{proof}

\begin{theorem}\label{thm:suboverview}
There are exactly $51$ rank-eight Grothendieck
rings admitting a proper fusion subcategory containing a
nonintegral simple. Of these, $23$
contain a Fibonacci object, a simple $f$ with $f^2=1+f$.
The distribution is
\[
\begin{array}{l|cc}
 &U\ne1&U=1\\\hline
 \text{with a Fibonacci object}&8&15\\
 \text{without a Fibonacci object}&23&5 .
\end{array}
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:subupper}. Each of its entries occurs
by the construction in Table~\ref{tab:realized}, including
No.~103 by Theorem~\ref{thm:heforty} and No.~131 by
Theorem~\ref{thm:a3}. Closing each nonintegral
simple and its dual under products gives the asserted counts.
\end{proof}

In particular for the remaining exhaustiveness problem
we can assume every proper fusion subcategory integral.
Among the rings in Table~\ref{tab:realized}, those
with no proper nontrivial fusion subcategory are
Nos.~$48,71,75,76,77,90,95,100,101,102,117,121,122,123,124,128,129,133$, by the
same closure test.

\subsection{Commutative rings with a nonidentity line}
\begin{lemma}\label{lem:lineupper}
Every commutative rank-eight Grothendieck ring with a
nonidentity line has the fusion rules of some entry of
Table~\ref{tab:realized}. If $D>4700$, these rules are
$\mathcal R_{15}$ or $\mathcal R$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:overview} and Lemma~\ref{lem:subupper}
it remains to prove exhaustiveness for ungraded rings
of irrational dimension with all proper subcategories
integral. For seven lines use Theorem~\ref{thm:seven}.
For six lines use Theorem~\ref{thm:sixcomplete}.
Five lines fixing the three nonlines and two lines
fixing all six nonlines are excluded by
\cite[Theorem~3.9]{R7}. For four lines use
Theorem~\ref{thm:fourirr}. For three lines the
noncommutative case is Theorem~\ref{thm:gthree}.
In the commutative case use
Proposition~\ref{prop:gridlift} and Theorem~\ref{thm:deck}
for two zero forms and Theorem~\ref{thm:gequal}
for two equal nonzero forms. Propositions~\ref{prop:mixedthree}
and~\ref{prop:gopposite} exclude the remaining possibilities.

With two lines and four fixed simples,
Theorem~\ref{thm:twoallfixed} gives
$\Fib\boxtimes\Rep(D_{10})$ and $R_{\mathrm{sym}}$.
Only the latter has all proper subcategories integral.
Theorem~\ref{thm:symfour} constructs it.
With two fixed simples
Theorem~\ref{thm:triall} gives precisely $\mathcal L_4$.
For a free involution Theorem~\ref{thm:freecubic}
leaves the quadratic and quartic dimension fields.
In degree two, under the integral proper subcategory
hypothesis, Theorem~\ref{thm:freeqall} gives
precisely $\mathcal J_6$.
In the quartic case $D/2$ has even norm by
Theorem~\ref{thm:freefourodd}. Outside
the cases of Lemma~\ref{lem:subupper},
Theorem~\ref{thm:freefourplus} gives just
$\mathcal P_{14}$ when the pointed associator is trivial.
For the other associator
Theorem~\ref{thm:freedescent} gives a positive spherical
conjugate. Propositions~\ref{prop:freeH}--\ref{prop:freeN}
and Theorem~\ref{thm:free8} leave $R_{\rm ex}$ or
negative quotient lengths $4$ four times or
$5\pm\sqrt5$ twice each.
Theorem~\ref{thm:freestatic} excludes the constant list.
For the last list Proposition~\ref{prop:free5all}
verifies the hypothesis of Lemma~\ref{lem:freefibfield}
on the positive quotient. This gives a rational
Fibonacci element. Theorem~\ref{thm:freepowers}
forces a central lift, giving $\mathcal R_{15}$
by \eqref{eq:rot15}. This proves the restriction on the rules.
For the dimension bound use the same comparison
as in Lemma~\ref{lem:subupper}.
\end{proof}

\begin{theorem}\label{thm:commlines}
Every commutative rank-eight Grothendieck ring with
at least two lines occurs in Table~\ref{tab:realized}.
There are exactly $77$ such rings, distributed as follows.
\[
\begin{array}{c|rrrrrrr}
 \#\text{ lines}&2&3&4&5&6&7&8\\\hline
 \#\text{ rings}&29&12&18&1&9&5&3
\end{array}
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:lineupper} and the constructions in
Table~\ref{tab:realized}. In particular
Theorem~\ref{thm:a4} gives the last seven-line case.
For $\mathcal R_{15}$, Theorem~\ref{thm:a2}
constructs it on a graph with eight vertices
of each parity. This realizes the modular data of
rank $36$ in Theorem~\ref{thm:rotdata} with the
first algebra condition of Theorem~\ref{thm:rot36}.
Theorem~\ref{thm:a3} gives the other condition
in the same modular category.
Counting by the line column and omitting the daggers
gives the stated distribution.
\end{proof}

\subsection{Reduction to simple commutative rings}\label{sec:status}

Call a Grothendieck ring simple if it has no proper
nontrivial fusion subring. This is equivalent to
every nonunit basis element generating the ring under
products, duals and taking constituents.

\begin{theorem}\label{thm:nonsimple}
Every nonsimple rank-eight Grothendieck ring occurs
in Table~\ref{tab:realized}.
There are exactly $116$ nonsimple rings, of which $105$
have a nonidentity line. Any ring outside the table
is simple, commutative, ungraded and of irrational
dimension with even field norm.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:overview} for a nontrivial grading
or rational $D$, and Theorem~\ref{thm:oddtotal} for
odd norm. In the remaining case
Theorems~\ref{thm:noncommoverview} and
\ref{thm:commlines} account for every noncommutative
ring and every ring with a nonidentity line.
With the unit as the only line,
Corollary~\ref{cor:simpleleft} accounts for every
proper nontrivial subcategory. The eighteen simple entries of Table~\ref{tab:realized}
are listed after Theorem~\ref{thm:suboverview}.
Counting the entries with $\ell>1$ gives the number
of rings with a nonidentity line.
\end{proof}

\begin{corollary}\label{cor:outside}
Every rank-eight Grothendieck ring outside
Table~\ref{tab:realized} is
simple and commutative with even field norm and
\[
                        [K:\Q]=8.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:nonsimple}. Degrees five
and seven are excluded by Theorems~\ref{thm:quintic}
and~\ref{thm:septic}. In degree three
Theorem~\ref{thm:cubicend} leaves only No.~133.
Theorem~\ref{thm:sixjoint} excludes degree six.
Corollary~\ref{cor:quadraticend} excludes degree two.
Theorem~\ref{thm:quarticlongcube} excludes degree four.
\end{proof}

The degree distribution in Table~\ref{tab:realized}
is as follows. Corollary~\ref{cor:outside} proves
exhaustiveness for the first seven columns.
Theorem~\ref{thm:octfull} below proves it for the last.
\[
\begin{array}{l|rrrrrrrr}
 [K:\Q]&1&2&3&4&5&6&7&8\\\hline
 \#\text{ rings}&46&62&6&17&0&2&0&1
\end{array}
\]
The minimal polynomial of $D$ in each case is
included in \rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}}. Its degree
and absolute norm are checked directly from
the \rankfile{rank8-rings.json}{multiplication table} as explained in
Section~\ref{sec:checks}.

\paragraph{Degree three.}
Theorem~\ref{thm:b27} identifies No.~133, the simple
ring $\mathcal B_{27}$ of cubic degree and even norm,
with the ring of an even part of the subfactor of
index $8\cos^2(\pi/7)$ in \cite[Theorem~3.1]{SF}. Theorem~\ref{thm:cubiccenter}
determines the modular data of the positive
center, of rank $42$ and exponent $14$.
This completes the cubic classification.
For a \rankfile{checks/compare_anyon.py}{comparison} of these modular data and
the other existence problems with the
\emph{Anyon Atlas} see Section~\ref{sec:anyoncomparison}.

\paragraph{Reduction to the last octic field.}
The odd-norm case in full degree gives No.~48 by
Theorem~\ref{thm:octodd}. In the even-norm case
the next reduction isolates a single field and
a single dyadic valuation.
\begin{corollary}\label{cor:octonly120}
Every ring outside Table~\ref{tab:realized} has
\[
 K=\Q(\sqrt2,\sqrt3,\sqrt5),\qquad
               v_2(D)=7.
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:outside} we are in degree eight.
Theorems~\ref{thm:octeven}, \ref{thm:octthird}
and~\ref{thm:octenergy} give a positive conjugate
and the thirteen possibilities of
Table~\ref{tab:evenoctic}. The results in its first
twelve rows leave just the multiquadratic field of
conductor $120$. Apply Corollary~\ref{cor:octmultiseven}.
\end{proof}

For the exclusion at valuation seven, the final two
pairs of half masses require different arguments.
One leads to a square sum equal to $32$ modulo $64$
when integrality forces zero. In the other, unit
residues separate eight positions from induction at
both odd primes. This makes two local operators
vanish there on the same vector. We can then estimate
one linear combination of four squared errors and
obtain incompatible bounds for a single real number.
See Propositions~\ref{prop:octmultipairsquare},
\ref{prop:octmultipaircodes} and~\ref{prop:octmultipairlastangle}.

\paragraph{Degree four.}
Theorem~\ref{thm:quarticlongcube} excludes simple
commutative rings with $[K:\Q]=4$ and $N_K(D)$ even.
Simplicity is essential. For example, No.~47 has two lines and
$D=L_{16}=8/(1-\cos(\pi/8))$. Its field is cyclic
quartic and $N_K(D)=2^{15}$.

First Theorem~\ref{thm:quarticsmallend}
excludes every spherical realization under these
hypotheses. Put $s=\Tr_K(1/D)$,
$t=\Tr_K(1/E)$, $q_i=1/i(E)$ for
$i\in\operatorname{Gal}(K/\Q)$, with $E$
the largest conjugate of the intrinsic dimension.
Without a positive conjugate,
a matrix block in the signed complement would force
$t\ge3/4$ by Lemma~\ref{thm:quarticsignedmatrix},
contradicting Theorem~\ref{thm:quarticsignedgrid}.
If the signed complementary lengths or the evaluations
of the forgotten Perron label on the complement are rational,
Theorem~\ref{thm:quarticsignedgrid} shows that some
nonprincipal reciprocal on the dimension orbit
is less than $1.4\%$ of the sum on that orbit.
If those evaluations are all one,
Proposition~\ref{prop:quarticsignedvariance}
bounds all three conductors by $140$.
Theorems~\ref{thm:qsignedcycle}
and~\ref{thm:quartictracedual} then force the least
nonprincipal reciprocal to occur at an involution
$j$ with $q_0+q_j<10^{-20}$, by a test on cyclic
generators and a trace dual for $1/D-1/E$.
In the other direction, if all four signed lengths
are rational, $q_0+q_j\ge10^{-820}$ at every
involution. For this use Theorem~\ref{thm:qsignedsame},
Proposition~\ref{prop:qsignedratio} and
Theorem~\ref{thm:qsignedpair} according as
$q_j/q_0$ has degree one, two or four.
Theorem~\ref{thm:qsignedrange} sharpens the upper
bound in the case of four evaluations one to
$10^{-1600}$ by using the ordinary induction units.
For irrational complementary codegrees,
Theorems~\ref{thm:qmovingratio} and~\ref{thm:qsignedescape}
give incompatible bounds on a trace denominator and
the largest conjugate of a quartic codegree.
Thus some evaluation differs from one, and either
rationality hypothesis above forces $s<t$
by Corollary~\ref{cor:qsignedbeta}.

When all four signed complementary codegrees are
rational, Theorem~\ref{thm:qsignedunits} raises the
lower bound at every involution to $10^{-20}$
by a calculation with the quadratic and relative units.
Theorem~\ref{thm:qsignedgenerator} completes this
bound for all $q_0+q_i$ with $i\ne0$.
This leaves $336$ lists for quartic $E$ and
$314$ for quadratic $E$ in
Proposition~\ref{prop:qsignedfinite}.
Theorem~\ref{thm:qsignedfinish} excludes them
all. Thus the signed complement has at least
two distinct irrational codegrees.

In Proposition~\ref{prop:qsignedmatching} comparison
of the two Vandermonde matrices bounds the quotient
$N_K(E)/\prod f_i$ by a discriminant.
For $s\ge t$ and $E\ge10^9$, if the four supplementary
characters are conjugate, Proposition~\ref{prop:qsignedsecond}
allows at most one of their codegrees above $10^7$.
If $N_K(E)=\prod f_i$ then $N_K(E)<10^{64}$ by
Theorems~\ref{thm:qsignedequalnorm} and~\ref{thm:qsignedbalance}.
A supplementary codegree of degree four forces
$E>10^{16}$ and middle conductor at most $624$
by Theorem~\ref{thm:qsignedbounded}. Assume that
the largest supplementary codegree reaches $10^{16}$.
Proposition~\ref{prop:qsignedjoint}
and Theorem~\ref{thm:qsignedpaired} leave only six
choices of field and involution. Using the ordinary
codegrees, Proposition~\ref{prop:quarticordinarylarge}
leaves just $(5,8,40)$ and four lists of lengths.
The character rows and forgotten classes exclude all
four in Proposition~\ref{prop:quarticordinaryfields}
and Theorem~\ref{thm:quarticordinaryend}.
Thus every signed supplementary codegree of degree
four is below $10^{16}$. In this case two positions
in the orbit of $E$ are above $10^{20}$ by
Corollary~\ref{cor:quarticordinaryend}.
For $s<t$ and $E\ge10^{16}$, if every supplementary
codegree has a conjugate at least $10^{16}$ then
the four are distinct conjugates and only one is
at least $334$ by Proposition~\ref{prop:qsignedspread}
and Theorem~\ref{thm:qsignedbalance}.
For a quartic signed supplementary codegree below
$10^{16}$, Proposition~\ref{prop:quartictransitive}
forces $s=t=1/2$ and $Q=0$.
Proposition~\ref{prop:quartictransitivehalf}
then leaves two fields. The ordinary rows exclude
both in Theorem~\ref{thm:quartictransitiveend}.
Thus every signed supplementary codegree is
rational or quadratic.

If $E$ has degree four, Theorems~\ref{thm:qsignedmixed}
and~\ref{thm:quarticplus} force $q_0+q_j<10^{-20}$
at some nonprincipal position.
If this position generates the group, only
the cyclic fields of conductors $16,20$ remain,
and every signed complementary codegree is below
$10^5$ by Theorem~\ref{thm:quarticgeneratorlarge}.
If $E$ has degree at most two,
Theorem~\ref{thm:quarticlowerdegree} forces it to be
quadratic of conductor $5,8$ or $12$, with $E>10^9$.
Thus $E>10^9$ throughout.
For quadratic $E$, Theorem~\ref{thm:quarticbounded}
uses a second source for the indicator estimate
and an identity among four quadratic unit powers.
Theorems~\ref{thm:quarticfar} and~\ref{thm:quarticfarpair}
then leave just one length at least $10^5$, with
quadratic conductor in $\{5,8,12\}$ different
from that of $E$. Here five and seven cannot occur
as lengths by Corollary~\ref{cor:quarticfarpair}.
Theorem~\ref{thm:quarticfarplaces} leaves just
$(5,8),(8,5),(5,12)$ for the two conductors
in that order, starting with the conductor of $E$.
Comparison of individual ordinary columns with the
signed groups in Lemma~\ref{lem:quarticlongcuts}
and Theorem~\ref{thm:quarticlong60} excludes
$(5,12)$. Two norm calculations on the same
difference of induction classes in
Theorem~\ref{thm:quarticlong85} exclude $(8,5)$.
Thus for quadratic $E$ only $(5,8)$ remains.

For quartic $E$, Theorem~\ref{thm:quarticinvolutionfixed}
shows that any involution at a pair with
$q_0+q_j\le10^{-20}$ moves a signed complementary
codegree. Theorem~\ref{thm:quarticinvolutionfar}
then gives the same ordered pair $(5,8)$ whenever
a signed complementary length reaches $10^5$.
Theorem~\ref{thm:quarticgeneratorunits} excludes
a generator by comparing two units simultaneously.
Thus $K$ is biquadratic in the simple commutative
case under consideration by
Corollary~\ref{cor:quarticbiquadratic}.

When a signed complementary length reaches $10^5$,
Theorem~\ref{thm:quarticordinaryfour} uses an
ordinary second rotation to restrict the ordinary
complement in the presence of a four.
Under common dyadic reduction the only rational
ordinary list with a four is then of the form
$(4,8,8,36n^2)$ by Theorem~\ref{thm:quarticordinarythree}.
It is excluded by a second rotation on the
ordinary plus space in Proposition~\ref{prop:quarticordinaryplus}.
Theorem~\ref{thm:quarticlongresidue} establishes
common dyadic reduction whenever such a long
pair occurs. Corollary~\ref{cor:quarticlongresidue}
leaves $40$ choices of short lengths and grouped
indicators. Propositions~\ref{prop:quarticinvolutionlists}
and~\ref{prop:quarticinvolutionheight} lead to
Theorem~\ref{thm:quarticinvolutionratios}, which
excludes four bounded signed lengths at a moving
involution. Hence $K=\Q(\sqrt5,\sqrt2)$ in this
case by Corollary~\ref{cor:quarticlongordinary}.
Theorem~\ref{thm:quarticlongordinary} reduces
the short data to fourteen choices and the ordinary
supplement to at most one pair of irrational lengths.
By Proposition~\ref{prop:quarticlongfour} an
ordinary four is accompanied by an eight.
Proposition~\ref{prop:quarticlongcross}
then gives an identity of forgotten classes
and leaves three short signed patterns.
Proposition~\ref{prop:quarticlongeights} excludes
four ordinary eights by comparing the two
expansions of differences of forgotten classes.
If there is a quadratic pair without a four,
Propositions~\ref{prop:quarticlongtwo}
and~\ref{prop:quarticlonggrid} force the
ordinary lengths $8,8,8(2\pm\sqrt2)$ and two
short signed eights. Theorem~\ref{thm:quarticlongtrace}
excludes this last list by the trace form
and the two projected orders at two.
Lemma~\ref{lem:quarticlongunits} and
Theorem~\ref{thm:quarticlongend} exclude the
ordinary four. All remaining ordinary lengths
are rational. Proposition~\ref{prop:quarticlongrational}
leaves only $8,8,8,h$ with $h\ge16$ and
$8,8,16,16$. By Propositions~\ref{prop:quarticlongsixteen},
\ref{prop:quarticlongtriple} and~\ref{prop:quarticlongshort}
both require conjugate signed eights. In the first
case $h=4n^2$ with $5\nmid n$ by
Lemma~\ref{lem:quarticlongboth}, and two of the three
ordinary eights are conjugate. For two sixteens
Proposition~\ref{prop:quarticlongproducts} gives
conjugate pairs at both eight and sixteen.
The four ordinary and signed labels of length
eight then give a single forgotten class by
Proposition~\ref{prop:quarticlongmatch}.
Proposition~\ref{prop:quarticlongone} determines
the second rotation on both ordinary sets of
orbit sums after projection.
Theorem~\ref{thm:quarticlonginsert} excludes the
two sixteens by comparing the second rotation
with insertion at sixteen to its prescribed
parity on the residue kernel. Thus in degree
four only $8,8,8,4n^2$ remains.

At the ordinary pair of length eight,
Proposition~\ref{prop:quarticlongmode} forces
equality in the second rotation bound for the
difference of the two labels.
Theorem~\ref{thm:quarticlonglast} leaves
$4n^2=16,64$ by excluding three from $n$
and bounding the second rotation on orbit sums.
Proposition~\ref{prop:quarticlongfourth} excludes
$64$ by parity in the ordinary order. At $16$,
Corollary~\ref{cor:quarticlongsixteen} determines
the Perron weight of the last label.
The last step, Theorem~\ref{thm:quarticlongcube},
uses the common reduction of the two orders.
On the kernel of the character of length sixteen,
the unit coefficients of a square and a cube force
each dimension contribution to the cube to be even.
The two expressions for the same parity then
contradict the squared length of a difference
of rational rows.

For an involution $j$ with $q_j/q_0$ of degree four,
Theorem~\ref{thm:qprojectedgram} uses a projected Gram
determinant to study small values of $q_j$. When $s\le t$
and all signed complementary codegrees have degree at most
two, Corollary~\ref{cor:qprojectedsmall} gives a lower
bound in terms of a common trace denominator, a conductor
and the other entries.
Without restrictions on the complement,
Theorem~\ref{thm:quarticsignedfields} bounds the
middle conductor by $4095$ using the relative
discriminant of the quotient of the two dimensions.

\paragraph{The spherical quartic exclusion.}
In the spherical case Theorem~\ref{thm:quarticdouble}
gives a positive conjugate. The proof uses
the two orbits of four characters simultaneously
in the second rotation estimate.
In the positive case Theorem~\ref{thm:quarticpositive}
excludes a second character orbit over $K$ of
length four. Every formal codegree outside the
Perron orbit then has degree at most two.
Proposition~\ref{prop:quarticbound} bounds the
middle conductor by $1024$. For a spherical
realization Theorem~\ref{thm:quarticlow} now gives
$D>10^{200}$ by recovering the multiplication in
three free variables per product.
By Theorem~\ref{thm:quarticthird} at most one
supplementary codegree can reach $10^8$, or
$10^4$ when all four are rational.
Theorems~\ref{thm:quarticrepeat} and
\ref{thm:quarticprime} exclude repeated fours
and rational characters of codegree seven.
Theorem~\ref{thm:quarticnofive} excludes five
altogether. A key step in the exclusion of five is
Theorem~\ref{thm:quarticplane}, which identifies
the twenty-five labels of the principal block
of the center in the presence of a five.
Its two axes furnish two sets of conjugates
generating the same fractional ideal as $1/D$.
We use both in the indicator and norm estimates.

Theorem~\ref{thm:quarticfour} excludes four
when all four supplementary characters are
rational. Here the scalar products among
forgotten objects and second indicators with
insertions must all give compatible congruences
on the same trace $\Tr_K D$.
If four occurs, Theorem~\ref{thm:quarticconjugate} forces
two of the other three codegrees to be distinct quadratic
conjugates.
The remaining rational codegree $h$ cannot have dyadic valuation
one by Theorem~\ref{thm:quarticdyadic}. More
generally the same theorem pairs the two
rational characters at two when one of their
codegrees has this valuation and the other
two codegrees are distinct quadratic conjugates.
Theorem~\ref{thm:quarticsix} excludes six,
by comparing the two local columns at two
and three.
Theorem~\ref{thm:quarticrat} restricts the
three smallest supplementary codegrees to
$8,8,8$ or $8,8,9$ when all supplementary
characters are rational-valued.
In fact Theorem~\ref{thm:quarticeightnine}
removes the second triple using the sum
of the two eights and the local action at
three on the dimension labels.
For three eights with two inert,
Theorem~\ref{thm:quarticinert} uses reduction
modulo four to control the number of extra
twist-one labels in the center.
By Theorem~\ref{thm:quarticthreeeight} the
fourth length must then be eight as well.
Theorem~\ref{thm:quarticequal} excludes four
eights, so at least one supplementary character
must take nonrational values. The final step
uses two orthogonal bases of four columns each
to give a bound on the third indicator.

Theorem~\ref{thm:quarticseven} excludes seven
also for nonrational characters, by using the
first twist moment on the entire orbit.
If all supplementary codegrees are rational,
Theorem~\ref{thm:quarticlong} leaves only the
orbit sizes $2,1,1$ and $2,2$ for their characters.
Theorem~\ref{thm:quartictwopairs} excludes
$2,2$. At the last field the matching of local
orders forces a Fourier coefficient of the local
Weyl element at two to vanish.
For $2,1,1$, Theorem~\ref{thm:quarticonepair}
forces a conjugate pair of eights, with the
two rational characters of lengths $8,8$ or
$9,9$ at conductor sixteen, or $8,16$ in one
of four other fields.
Theorem~\ref{thm:quarticpaircyclic} removes
the two cases of conductor sixteen by a trace
calculation in the local order and a vanishing
on the faithful Fourier modes.
Finally Theorem~\ref{thm:quarticrationalend}
excludes all rational supplementary lists in
the spherical case. A joint estimate of the
three rotations bounds the norm of the second
indicator away from the vacuum. The sole
remaining arrangement would force a difference
of two columns of the center to have a single
label at each of four twists, contrary to
the vanishing of its first four moments
against the vacuum column.

For a four beside a quadratic pair,
Theorem~\ref{thm:quartictwenty} excludes twenty
at the remaining position. The two local columns
at two and five must have opposite entries at
twist one outside induction.
When there is only one place above two in $K$,
the same projections bound the second evaluation
at $36$ and $100$ in Theorem~\ref{thm:quarticsquarefour}.
By Theorem~\ref{thm:quarticlarger}, beside
a four, a quadratic member of size at least
$10^6$ leaves just two possibilities for
the fields and the rational lengths.
For a four the rational companion
always has length less than $10^4$ by
Theorem~\ref{thm:quarticbigpole}.
At $h=9$ in conductor fifteen, the larger
quadratic length is at least $10^8$ by
Theorem~\ref{thm:quarticninepole}. Here the
local column on the quadratic pair at five
precludes valuation one on its content.

At $d=h=8$ in conductor forty,
Theorem~\ref{thm:quarticeightpole} gives
$\nu_2^H=F(A)$. A signed central label would
otherwise force an incompatible local column
at an odd prime at most eleven.
In the same case Theorem~\ref{thm:quarticforty}
excludes valuation one at five on the content.
An insertion at twist $-1$ forces $S_{H,C_\pm}=0$.
Theorem~\ref{thm:quarticdiff} gives $16\mid m$
by separating the two local levels on the
difference of the quadratic labels.
The norm of a forgotten quadratic label then
forces $32\mid m$ and $v_2(D)=1+v_2(m)$ by
Theorem~\ref{thm:quarticfortynorm}.
Theorem~\ref{thm:quarticthreepole} gives
$h\mid 2m$ for a pole of order one at three
on the quadratic sum when $3\nmid h$ and
$3\parallel m$. It excludes two pairs of
lengths by matching all four remaining squares
at twist one in two local columns.
At a four and an eight with $t=2$ and
common dyadic residue, Theorem~\ref{thm:quartictraceeight}
gives restrictions on the primitive norm and
indicator values by taking traces against the eight.
In the same setting
Theorem~\ref{thm:quartictwelvepole} forces
$v_2(m)=2$ at discriminant twelve and primitive
norm six, using a simultaneous unit.
Theorem~\ref{thm:quarticfourbound} leaves
seventeen sets of lengths and two families
at conductors fifteen and forty when four occurs.
Theorem~\ref{thm:quarticfifteen} excludes
the family at conductor fifteen by retaining
the third rotation on the quadratic pair and
using both parts of its trace at the nine.
Corollary~\ref{cor:qfortythree} removes
the first Pell solution at conductor forty.
Theorem~\ref{thm:quarticfortybound} then
excludes this family altogether.

In the finite list the same joint estimate
with a square leaves just one line at conductor
sixteen by Theorem~\ref{thm:quarticlastfour}.
Theorem~\ref{thm:quarticeightsixteen} excludes this last
possibility by subtracting local entries. Thus no
formal codegree is four.

With two genuine quadratic pairs, both have
largest member less than $2000$ by
Theorem~\ref{thm:quartictwogenuine}.
Theorem~\ref{thm:quarticotherorbit} also excludes
a single orbit on these four labels.
Theorem~\ref{thm:quarticboth} excludes the two pairs
by comparing local fixed spaces with the bounds
for three rotations. Combining this with
Theorem~\ref{thm:quarticrationalend}, the only
possibility has two rational lengths and one
pair of distinct quadratic conjugates.
In that case
Theorem~\ref{thm:quarticonegenuine} bounds the
two rational lengths by $499$ and $9999$.
Both quadratic lengths are strictly below $2000$
by Theorem~\ref{thm:quarticlargesingle}.
At two rational eights, Section~\ref{sec:quarticdyadpair}
excludes several short lists using the local orders
and the dyadic compression.
Theorem~\ref{thm:quarticsmallend} completes
the spherical exclusion by combining the three
matrices with short integral rows and six joint
spectral inequalities.

\paragraph{Degree eight.}

In degree eight with $N_K(D)$ even,
Theorem~\ref{thm:octeven} requires a positive
conjugate and $\mu>2^{507}$. Moreover
Theorem~\ref{thm:octthird} gives $N_{XY}^Z>2^{503}$
whenever all three simples are different from the
unit. The comparison of the second and third
indicators in Theorem~\ref{thm:octenergy} leaves
at most thirteen fields. Theorems~\ref{thm:octcyclic},
\ref{thm:oct85}, \ref{thm:oct48}, \ref{thm:oct17},
\ref{thm:oct80} and~\ref{thm:oct105165} exclude
the fields of conductors $32$, $85$, $48$, $17$,
$80$, $105$ and $165$. At conductor $120$,
Theorem~\ref{thm:octpair120} excludes the two fields
containing $\Q(\zeta_{15})^+$ by comparing the
spectra at three with the second and fourth rotations
at two. Theorem~\ref{thm:oct140seven} excludes
conductor $140$ and Theorem~\ref{thm:oct40end} excludes
conductor $40$. The nontrivial characters of the
two remaining fields have the following conductors,
listed with multiplicities.
\[
\begin{array}{c|c|rrrrrrr}
 G&\text{field conductor}&\multicolumn{7}{c}{d_\eta,\quad\eta\ne1}\\\hline
 C_4\times C_2 &60 & 5&12&15&15&20&20&60\\
 C_2^3         &120& 5&8&12&24&40&60&120
\end{array}
\]
In both fields the second rotation $y$
has eight distinct conjugates. This follows from the
integrality argument of Proposition~\ref{prop:octsignpair}
and the inequalities in Proposition~\ref{prop:octfortyfield}.

At conductor $40$ the trace form and the center
moments through degree four give
$5/2\le v_2(D)\le11/2$ in Proposition~\ref{prop:octforty}.
Lemma~\ref{lem:octlastdiag} compares the highest
dyadic level with all center dimensions.
In particular Corollary~\ref{cor:octlastdiag}
restricts the modes at conductor forty when
$v_2(D)$ is a half-integer at least $7/2$.
The rotation and sign tests in
Proposition~\ref{prop:oct40lower} require
$v_2(D)=11/2$ and leave only forty-eight
choices in four rows of \eqref{eq:o40rows}.
Proposition~\ref{prop:oct40local} reduces these
to twenty-two choices on two Galois-stable orders.
Propositions~\ref{prop:oct40angles} and~\ref{prop:oct40two}
exclude lines $10$ and $2$ of the same table.
Proposition~\ref{prop:oct40eight} excludes line $8$.
For the nine choices in line $12$,
Proposition~\ref{prop:oct40joint} restricts the
support in Lemma~\ref{lem:oct40frames} to one
or two orbits of size four.
In Theorem~\ref{thm:oct40end} a difference of
two local characters excludes both supports
by a single congruence modulo sixteen.

At conductor $120$ Proposition~\ref{prop:octmultibase}
gives $v_2(D)>4$ by enumerating the orders at
two from a generator of the trace dual.
Proposition~\ref{prop:octmultiunits} further
restricts $v_2(D)$ to half-integers or integers
from $9/2$ to nine using global unit classes.
Proposition~\ref{prop:octmultinext} then excludes
the entire first level, giving $v_2(D)>5$.
The simultaneous test at two, three and five in
Proposition~\ref{prop:octmultianti} also excludes
$17/2$ and restricts the unit class at nine.
Proposition~\ref{prop:octmultiseven} excludes nine
using the sum of squares in the center.
Proposition~\ref{prop:octmultisix} excludes eight
by induction parity and Verlinde sums.
At precision sixteen Proposition~\ref{prop:octmultifour}
excludes $11/2$ by local rows and unit equations.
It follows that $6\le v_2(D)\le15/2$.

At the lower endpoint,
Proposition~\ref{prop:octmultifivecase} forces positive
mass at eight and leaves at most $345$ orders.
Lemma~\ref{lem:octmultifiveplusone} excludes the
single active modes, leaving at most $47730$ assignments.
Proposition~\ref{prop:octmultifivepair} uses the order
containing the central dimensions and compares the
two active columns. At most $14092$ assignments on
$194$ orders remain. Requiring some of the supports
to meet induction at three and testing a product on
primitive sixteenth roots leaves at most $5030$ assignments
on $69$ orders (Proposition~\ref{prop:octmultifivecontact}).
Saturation at eight and twenty-four, parity on the active
supports and two further tests at order sixteen reduce
this to $728$ assignments in seven profiles on $33$ orders
(Propositions~\ref{prop:octmultifiveodd},
\ref{prop:octmultifivephase} and~\ref{prop:octmultifiveblocks}).
The joint angular cost at twelve and eight leaves at
most $632$ assignments in these seven profiles
(Proposition~\ref{prop:octmultifiveangular}).
The ratio of the two vacuum columns cuts this number
to $232$ (Proposition~\ref{prop:octmultifivenorm}).
Considering three columns at the eighth rotation
leaves $208$ assignments in three profiles on $21$ orders
(Proposition~\ref{prop:octmultifivetriple}).
Four equal masses at level sixteen are impossible,
leaving $196$ assignments in two profiles on $18$ orders
(Proposition~\ref{prop:octmultifiveseven}).
At $24,120$ a primitive phase and the common support
exclude another sixteen assignments. Only one mass profile
remains, with $180$ assignments on $17$ orders
(Proposition~\ref{prop:octmultifiveequal}).
In this last profile, the costs at three and five from
the different orbits cannot fit within the available
squared norms. This excludes $v_2(D)=6$
(Proposition~\ref{prop:octmultifiveend}).

At the upper endpoint
Proposition~\ref{prop:octmultisecond} leaves forty
orders in two square classes and forces a signed
stabilizer for thirty-three of the orders.
An odd label off induction must satisfy a trace equation
in seven quadratic units. Testing it simultaneously
at twenty-four odd primes and repeating the moments
leaves at most nine local orders
(Proposition~\ref{prop:octmultiunittrace}).
On those nine orders the dyadic twist order divides
sixteen by Proposition~\ref{prop:octmultitop}.
Proposition~\ref{prop:octmultispectral} then forces
order sixteen, seven positive signs and one of
five local orders. Corollary~\ref{cor:octmultiadj}
shows that the primitive mass is concentrated in two
equal parts. Lemmas~\ref{lem:octmultislope} and~\ref{lem:octmultishift}
exclude a common regular orbit and an entry of modulus two
in the half-sum. Lemma~\ref{lem:octmultipair} leaves only
the pairs $(2,3)$ and $(2,7)$, each with two signed
orbits of size four. Lemmas~\ref{lem:octmulticross}
and~\ref{lem:octmultisignpair} force index $1120$ for
the first pair and exclude intersection with the
vacuum block at five for both pairs. Lemma~\ref{lem:rotationparity}
gives a bilinear form for which rotation is self-adjoint.
Using its parity consequence for the eight support labels,
Proposition~\ref{prop:octmultiparity} excludes $(2,3)$.
For $(2,7)$ the adjoint test at the two support valuations
leaves at most nine projections on four orders
(Lemma~\ref{lem:octmultigamma}). Lemma~\ref{lem:octmultirows}
tests the interaction of these two orbits with the
columns of conductor twelve. Only one projected tuple
remains after the Gram bounds and the test on primitive
sixteenth roots (Proposition~\ref{prop:octmultiangles}).
The trace of a diagonal entry then forces equality
in a compression bound. The local character and its
squared modulus give incompatible congruences,
excluding $15/2$ and leaving only $13/2,7$
(Proposition~\ref{prop:octmulticlose}).

For $13/2$ and $7$, Lemma~\ref{lem:octmultigrid}
forces equality of the seven second indicators and
$z_0>.0944$. The vacuum congruences at $6$ and the extra
factor of two in the center moments at $7$ complete the
exclusion of seven negative signs for the multiquadratic
field (Proposition~\ref{prop:octmultipositive}).
At three a column with only three nonzero entries
would contradict the indicator bounds. This gives
$v_3(D)\ge1$ (Proposition~\ref{prop:octmultithree}).
At equality the four induction labels in each block
force two further labels of twist one. A quadratic
unit and the formal codegree exclude these labels,
so $v_3(D)\ge3/2$ (Proposition~\ref{prop:octmultithreeone}).
At five the sum of the three unramified expectations
excludes $v_5(D)=1$ (Proposition~\ref{prop:octmultifiveone}).
At $13/2$, the masses on the last dyadic level
and the stable subspaces of the rotations force
the order of $T_2$ to divide sixteen
(Proposition~\ref{prop:octmultihigh}).
If the mass at order sixteen consists of two halves
on conductors divisible by eight, the corresponding
columns of the last rotation must have a common
support of size eight (Proposition~\ref{prop:octmulticommon}).
The odd trace conditions exclude vanishing of
the vacuum coefficients at $8,12,40,120$
(Proposition~\ref{prop:octmultinonzero}).
For the remaining three coefficients a block at five
and the norm in $\Q(\sqrt2,\sqrt3)$ finish the proof
that the conjugates of $1/D$ form a normal basis
(Proposition~\ref{prop:octmultiallcoeff}).

At valuation seven two profiles above order sixteen
require a further analysis of the primitive phases
and of their intersections with the blocks at
three and five. The same upper bound of sixteen
holds (Proposition~\ref{prop:octmultiupper}).
Here also the conjugates of $1/D$ form a normal basis
(Proposition~\ref{prop:octmultinormal}). At both valuations
$13/2$ and $7$ the order is exactly sixteen
(Corollary~\ref{cor:octmultisixteen}).
A common calculation at order sixteen gives
the projections and their signed lifts
(Proposition~\ref{prop:octmultilow}).
The energy inequality leaves at most $400$ distinct
sets of real data at $13/2$ and $2064$ at seven
(Lemma~\ref{lem:octmultilight}).
The moment test on the lattices leaves at most
$14151$ and $58045$ projections, respectively
(Lemma~\ref{lem:octmultisparse}).

At seven the coefficient at three forces a nonunit
dimension at two on the support of a rotation.
Compare the local and global characters there
(Sections~\ref{sec:octmultiedge} and~\ref{sec:octmultisection}).
After restoring the omitted coordinates, we use adjacent
rotations and the action on the primitive phases to index
the projections in Section~\ref{sec:octmultisplit}.
The indices identify lifts that occur in several lists,
so each such lift is counted only once.

The main distinction for two half masses is the denominator
of the vacuum column of the involution $V$
(Sections~\ref{sec:octmulticlip} and~\ref{sec:octmultipairsieve}).
A denominator of four can force the supports of two columns
to coincide. In the other case we can restrict the lattice
of possible dimensions before completing the two columns.
The common input to these calculations is the list of
$1596662$ signed lifts on $9208$ projections in
Proposition~\ref{prop:octmultiproper}.

Rationality of $V$ gives a congruence modulo two
on its columns, even when two ramifies in the field
of values (Lemma~\ref{lem:octmulticoordinate}).
Combined with a test on six coordinates, it excludes
three half masses at conductors divisible by eight
(Proposition~\ref{prop:octmultithreefinish}).
For the pairs of Section~\ref{sec:octmulticlip}
the common support is impossible
(Proposition~\ref{prop:octmultimatchend}).
In the second case the columns $U_2,U_3$ have
disjoint supports whenever $l=3$
(Propositions~\ref{prop:octmultiscalar}
and~\ref{prop:octmultiexception}).
In the further pairs another difference of conjugates
and a refinement of the energy bound leave only
denominator eight (Proposition~\ref{prop:octmultipairregular}).
On a disjoint support the sum of a local character
with the squared weights of either column is rational.
This rules out two groups of two
(Proposition~\ref{prop:octmultirational}). Under the hypotheses of Section~\ref{sec:octmultilosspair},
with $L_5>0$, subtracting the fourth rotation in a signed
estimate excludes both possible supports of the two half masses
(Proposition~\ref{prop:octmultilossq}). The mixed
moments of Sections~\ref{sec:octmultipairnine}
and~\ref{sec:octmultiintegralpair} exclude two more
integral alternatives. On disjoint supports we use
the remaining squared norm at five and the vanishing
of odd block entries (Propositions~\ref{prop:octmultidisjoint}
and~\ref{prop:octmultidisjointangle}). A further test
uses the action at five on the primitive sixteenth roots.
If it fixes the relevant labels, a Galois quotient
would be invariant modulo eight, contrary to the
calculation on the two groups of four
(Lemma~\ref{lem:octmultifixedphase}). The shift by
four then forces movement on two phases and rules
out $|Y_{24}|=1/2$ on these disjoint supports
(Proposition~\ref{prop:octmultipairedshift}).
The first two powers of a character quotient on the
primitive positions yield a bound involving both
inner products (Proposition~\ref{prop:octmultiphaseangle}).
Comparing the two phases over the rationals strengthens
this bound (Proposition~\ref{prop:octmultiphaseorbits}).
A divisibility by eight separates the two primitive
columns, forcing equality in one inner product
(Proposition~\ref{prop:octmultiphasesplit}).
This equality forces an isolated orbit to be fixed
at five and excludes the last disjoint lifts
(Proposition~\ref{prop:octmultiphaseclose}).

For the pair with binary labels $3,7$,
Proposition~\ref{prop:octmultipairpeak} uses the
lengths of the two primitive columns.
At $2,7$, the action of two integral operators on
the primitive parts excludes both balanced profiles
closest to the bound (Proposition~\ref{prop:octmultipairbalanced}).
The upper unipotent exchanges two spectral projections
on each of these modes. Applying this identity to a
single discrepancy excludes another profile
(Proposition~\ref{prop:octmultipairtransport}).
The remaining discrepancies at $120$ must occur in
pairs on the same phase (Proposition~\ref{prop:octmultipairdefects}).
These discrepancies give integral columns of small norm
(Lemma~\ref{lem:octmultipairlines}).
For the pair $(3,7)$ a diagonal at five separates supports
at three (Proposition~\ref{prop:octmultipairisolate}).
Contact at five then excludes the pair
(Proposition~\ref{prop:octmultipairfive}).
For the integral supports at $(2,3)$ the shift at five
and two signatures leave three profiles
(Proposition~\ref{prop:octmultipairtwoshift}).
Two independent types in the negative space at five
then exclude all three
(Proposition~\ref{prop:octmultipairtworanks}).
For the pair $(2,7)$ a quadratic moment distinguishes
the two second rotations modulo two
(Proposition~\ref{prop:octmultipairtrace}).
On primitive positions a permutation at the second rotation
preserves the local ratio by a congruence modulo four.
It controls transport between phases modulo two
(Lemma~\ref{lem:octmultipairselect}
and Proposition~\ref{prop:octmultipairmove}).

For $336$ of the $444$ lifts at $(2,3)$, simultaneous
bounds leave just nine pairs of error patterns on the high
phases (Proposition~\ref{prop:octmultipairbudget}).
Nonintegral columns then require just one mixed pair
on each high phase (Proposition~\ref{prop:octmultipairmatched}).
Transport of a minimum on the low phases contradicts
the two integral vacuum entries, forcing integral columns
(Proposition~\ref{prop:octmultipairminimum}). The shift
at five reduces the first three profiles to $36$ lifts
(Proposition~\ref{prop:octmultipairhigh}).
A coordinate at the primitive twists has constant parity
on the eight remaining positions. Their required mean
is impossible (Proposition~\ref{prop:octmultipairfinaleight}).

In the last profile at $(2,3)$ the two columns have
nonintegral entries (Proposition~\ref{prop:octmultipairweak}).
The estimates of Lemmas~\ref{lem:octmultipairlimits}
and~\ref{lem:octmultipaircorrelation} restrict the signs on both supports.
Three coordinates of the shifted local ratios vanish
modulo four (Proposition~\ref{prop:octmultipairresidue}).
The possible local rows determine the sizes and
entries on each support
(Proposition~\ref{prop:octmultipairlocalsets}).
For a regular group with signature index two or three
the indicator sum forces $n=4$
(Lemma~\ref{lem:octmultipairshared}).
Two joint bounds on the errors then relate the
signature to the sign of the local column
(Proposition~\ref{prop:octmultipairquartercost}).
The global ratios force a single orbit of sixteen
non-self-dual positions. Using its two equal groups
together leaves thirteen lists
(Propositions~\ref{prop:octmultipairglobal}
and~\ref{prop:octmultipairdoubleglobal}).
Two angular bounds require exactly one regular group
with signature index one
(Proposition~\ref{prop:octmultipairtwocost}).
There are four possible combinations of the common index
of the repeated group and the size of the groups
on the last eight positions. In every case these
positions have signature index four and miss induction
at both odd primes (Proposition~\ref{prop:octmultipaircodes}).
The same bound on four squared errors now excludes
all four possibilities (Proposition~\ref{prop:octmultipairlastangle}).

For $(2,7)$ with $Y_{120}=0$ one discrepancy denominator
is exactly three. The other gives a common bound for
six first-level errors (Lemmas~\ref{lem:octmultipairforced}
and~\ref{lem:octmultipairforcedangle}).
For both lists at $(2,7)$ the squared masses of $D_2,G_2$
agree in every block at three. For $Y_{120}=0$ this forces
contact and evenness in the classes of normalized cubes
(Proposition~\ref{prop:octmultipaircontact} and
Lemma~\ref{lem:octmultipaircontact}).
At $Y_{120}\ne0$ a mixed product of two coordinates
rules out a repeated orbit. One angular inequality then
excludes the entire list
(Proposition~\ref{prop:octmultipairhalf}).
At $Y_{120}=0$ a single collection of $63$ lists of groups
covers all $180$ lifts (Proposition~\ref{prop:octmultipairshapes}).
Squaring a coordinate of the difference of the two
discrepancy columns forces $n=4$ at every nonintegral entry,
leaving $14$ lists (Proposition~\ref{prop:octmultipairweights}).
One discrepancy also determines the indicator at
self-dual positions with $a+b=2$
(Lemma~\ref{lem:octmultipairindicators}).
The angular estimates leave three signed lists
(Proposition~\ref{prop:octmultipairsigncost}), of
which duality excludes the third
(Lemma~\ref{lem:octmultipairduals}).
For each of the first two the squared coefficient of
$\zeta_8$ in a single character has weighted sum
$32$ modulo $64$, contradicting integrality
(Proposition~\ref{prop:octmultipairsquare}).

When $b_8,b_{24},b_{40},b_{120}$ are all positive,
we use parity to restrict
the overlaps of the two columns at half mass
(Propositions~\ref{prop:octmultifourmodes}
and~\ref{prop:octmultifourparity}).
A bound on three relative units supplies a primitive
label fixed by the odd groups and rules out a regular
common support (Proposition~\ref{prop:octmultifourpure}).
For unequal parities, three identities on each residue
class restrict the supports further
(Proposition~\ref{prop:octmultifourjoint}).
A difference of the two groups, tested against
a further coordinate, rules out unequal parities
(Proposition~\ref{prop:octmultifouravoid}).
On a common support two groups of four remain
(Proposition~\ref{prop:octmultifourgroups}).
Taking two signed sums on each group finishes
this case (Proposition~\ref{prop:octmultifourfinish}).
For four odd quarter masses the primitive entries
give five lists. One forces an excluded equality
at twenty-four (Proposition~\ref{prop:octmultifourmesh}).
On three further profiles the loss is too small to
avoid equality at $120$
(Proposition~\ref{prop:octmultiquarterloss}).
A balance of squared masses between phases then
forces a pair of quarters for $m=1$
(Proposition~\ref{prop:octmultiquarterframe}).
With $b_{60}=1/2$ the losses on two phases are too small
for the required changes of sign at fourfold positions
(Proposition~\ref{prop:octmultiquarterthird}).
A separate energy estimate and a dyadic integrality test
exclude $m=3$ (Proposition~\ref{prop:octmultiquarterlarge}).
For $m=1$ simultaneous transport and a sign condition
exclude all fourfold positions
(Proposition~\ref{prop:octmultiquarterwalls}).

On the list permitting pairs of quarters at $14,23$,
the action of all odd local groups fixes a difference
of two columns (Proposition~\ref{prop:octmultiquarterdiagonal}).
The column at eight is then pure on every primitive
phase (Proposition~\ref{prop:octmultiquarterpure}).
So is the column at one hundred twenty, where
the two inner products satisfy congruences modulo
four and eight (Proposition~\ref{prop:octmultiquarterouter}).
The two remaining columns must be paired throughout
(Proposition~\ref{prop:octmultiquartermiddle}).
An isolated discrepancy at thirteen would violate a
congruence modulo sixteen
(Proposition~\ref{prop:octmultiquarterthirteen}).
Each of the two middle columns has eight quarter
entries on every phase
(Proposition~\ref{prop:octmultiquartereighth}).
Only the third global column can accompany the fourth
on its two positions
(Proposition~\ref{prop:octmultiquartercompanion}).
A signed permutation at the second rotation then gives
individual transport of the two positions with a
companion (Propositions~\ref{prop:octmultiquarterpermutation}
and~\ref{prop:octmultiquartertwo}).
The two difference columns satisfy a congruence modulo
eight, and their parity separates the two outer
second rotations from the short columns
(Propositions~\ref{prop:octmultiquarterdifference}
and~\ref{prop:octmultiquarterapart}).
On the other list the first and third columns are
paired throughout, again in quarters with a further
global entry required on at least one phase
(Propositions~\ref{prop:octmultiquarterfirst}
and~\ref{prop:octmultiquarterorbit}).

On both lists three of the second rotations meet
induction at three or five
(Lemma~\ref{lem:octmultiquartertouch}).
The four short columns have a common parity and the second
rotations vanish on their support
(Proposition~\ref{prop:octmultiquartercommon}).
For three groups of eight odd entries, a primitive
position would require a group of valuation zero
(Corollary~\ref{cor:octmultiquarterlocal}).
An estimate on the signs of the conjugates and the
indicator sum at twelve exclude this
(Lemmas~\ref{lem:octmultiquarterfifth}
and~\ref{lem:octmultiquartereight}).
With two such groups the same primitive position
distinguishes the valuations on the smaller groups
(Lemma~\ref{lem:octmultiquartereven}).
One of the smaller groups would exhaust a squared norm
on sixty-four primitive positions. The nonzero projection
on induction after rotation excludes this case
(Proposition~\ref{prop:octmultiquarterbudget}).

When every entry is even, two local moments and the leading
coefficient at three exclude all the partitions into groups
of two and four (Proposition~\ref{prop:octmultiquarterzero}).
Thus there is exactly one group of eight.
The rows at negative indicators show that any group at
valuation zero has size four and signature $\pm\chi_5$
(Corollary~\ref{cor:octmultiquarterminus}).
Weighted bounds for the two columns at eight and twenty-four
exclude that signature wherever either column is present
(Proposition~\ref{prop:octmultiquartercost} and
Lemma~\ref{lem:octmultiquarterfifth}).
A mixed product separates the two residues on the smaller
groups. When both columns in a pair avoid valuation zero,
at least three of the four remaining pairs of positions
must have the same residue (Lemma~\ref{lem:octmultiquarterresidue}).
The sign of the group of eight is then forced by the
indicator balance and the first-level estimates. It is
$\chi_1$ in the positive basis
(Proposition~\ref{prop:octmultiquarterreal}).
The bound on the residual contribution at forty restricts the
small groups (Proposition~\ref{prop:octmultiquartercharge}).
Matching all four supports against the same vacuum equations
then excludes the last four quarter masses
(Proposition~\ref{prop:octmultiquarterclose}).

When at least one of $b_8,b_{24},b_{40},b_{120}$ vanishes,
contact at three can be necessary
by the angular bound and impossible by the congruences
on the same rows (Proposition~\ref{prop:octmultisevencontact}).
The leading coefficient at three then excludes the
remaining half mass at eight when $L_{12}=L_{60}=H_5=0$
on this list (Proposition~\ref{prop:octmultisevenlead}).
A shift of primitive phases and a coordinate at five
restrict the quarter mass at eight
(Proposition~\ref{prop:octmultisevenshift}).
Joint coordinate tests then exclude it under the
same hypotheses (Proposition~\ref{prop:octmultisevenbits}).
At mass $3/4$ a half-integral entry forces two
discrepancies on a primitive column
(Proposition~\ref{prop:octmultisevenpeak}).
On one profile the low phases then force contact at
three (Proposition~\ref{prop:octmultisevenlow}).
For two further profiles the high phases force the
same contact (Proposition~\ref{prop:octmultisevenhigh}).
Splitting a Weyl column by contact at three excludes
another profile (Proposition~\ref{prop:octmultisevenpieces})
and single labels on this column exclude three more
(Proposition~\ref{prop:octmultisevenlastx}).
A half unit at forty eliminates the last profile with
all three losses zero (Proposition~\ref{prop:octmultisevenforty}).
For half masses at $8,60,120$, contact and the
indicator condition force a repetition which two moments exclude
(Proposition~\ref{prop:octmultisevenloss}).
The parity of a single local ratio excludes the last
profile on this list (Proposition~\ref{prop:octmultisevenend}).

For four odd quarter masses a congruence propagates from
induction to all active positions
(Proposition~\ref{prop:octmultiquarterpropagate}).
At denominator four, Proposition~\ref{prop:octmultiquarterfour}
leaves just two shapes for these supports. The primitive
ratios have a uniform distribution
(Proposition~\ref{prop:octmultiquartercoset}) and
each short column meets a unit off induction
(Lemma~\ref{lem:octmultiquarterunit}). These units
miss induction at three
(Proposition~\ref{prop:octmultiquartermatch}).
The three orbits have valuations $(0,4,4)$
by Propositions~\ref{prop:octmultiquarterequal}
and~\ref{prop:octmultiquartervalue}. Compressions on these
groups leave at most $1556$ lifts at denominator four
(Proposition~\ref{prop:octmultiquartergram}).
The odd coefficients on two opposite entries reduce
this to $704$ (Proposition~\ref{prop:octmultiquarterfull}).
Two external positions with opposite values of a
local ratio exclude the entire denominator-four case
(Proposition~\ref{prop:octmultiquarterdouble}).
At denominator
eight, a change of residue would split each column into
three parts of equal squared norm. Matching their mixed
products excludes every such change in the local ratios
(Proposition~\ref{prop:octmultiquarterlink}). The relative
norm to $\Q(\sqrt2,\sqrt3)$ gives the same congruences
for the global ratios
(Proposition~\ref{prop:octmultiquarterglobal}).
This completes the exclusions at valuation seven
(Corollary~\ref{cor:octmultiendseven}).

At $13/2$, when the two halves occur at $24,120$,
only nine profiles remain. On the common support
every label of dimension a unit at two misses
induction at three (Proposition~\ref{prop:octmultiwave}).
At the primitive sixteenth roots two coefficients are
determined in one profile and two other profiles are excluded.
This leaves at most $581258$ signed assignments on
$380$ orders in this case (Proposition~\ref{prop:octmultiwavepeak}).
Congruences on the eight rows and their signatures
exclude three more profiles. Matching the local
and global entries on a single orbit then leaves
$84132$ assignments on $63$ orders in three profiles
(Propositions~\ref{prop:octmultiwaverows}
and~\ref{prop:octmultiwavefull}).
Induction must lie in a single geometric block at three,
and the two coefficients at twenty-four have nonpositive
product. This leaves $21864$ assignments on $24$ orders
(Corollary~\ref{cor:octmultiwaveblock}).
The columns at eight and forty then force a common
set of labels to meet induction at both three and five.
Their signs contradict a lower bound on the sum of
two coefficients. Thus the pair $24,120$ is impossible
(Proposition~\ref{prop:octmultiwaveend}).

For four other pairs, tests on the diagonal orbits
exclude the pair $24,40$ and bound the possibilities
for the pairs involving eight
(Proposition~\ref{prop:octmultiregular}).
At the last three pairs, if all the orbits are short,
the eight dimensions are units at two and the two
groups of four have the same allowed characters
(Proposition~\ref{prop:octmultishortgroups}).
The weighted sums of character values also exclude
every regular orbit of nonunits. Thus all eight
dimensions are units at two
(Proposition~\ref{prop:octmultieightgroup}).
Proposition~\ref{prop:octmultieightunit} excludes
the regular case for units as well, leaving only
two groups of four.
Proposition~\ref{prop:octmultieightshort} eliminates
the pair $8,40$. There are at most $11512$ signed
lifts at $8,24$ and $2137$ at $8,120$ among the
$562$ projections admitting the two groups.
Three simultaneous coefficient equations
then exclude $8,120$. The lifts at $8,24$
use just $43$ projections
(Proposition~\ref{prop:octmultieightthree}).
The projections onto the fixed space of $V$ and
the resulting angular bounds leave at most
$3736$ lifts on $17$ projections
(Proposition~\ref{prop:octmultieightangle}).
The leading characters at five exclude row five
(Proposition~\ref{prop:octmultieightprime}).
Splitting the energy interval gives two inequalities
excluding the last row for eight and twenty-four
(Proposition~\ref{prop:octmultieightfinish}).

With positive mass at sixty, the blocks at three
leave $77544$ signed lifts on $592$ projections
(Proposition~\ref{prop:octmultiextra}).
At primitive masses $3/4,1/4$ at eight and sixty
the indicator and character equations followed by
a real bound leave at most $40$ lifts. Thus for positive
mass at sixty there remain at most $59488$ lifts
on $327$ projections (Proposition~\ref{prop:octmultiquarter}).
For two quarter masses contact at three excludes all
but $240$ lifts. This leaves at most $36872$ lifts
on $213$ projections in total with positive mass
at sixty (Proposition~\ref{prop:octmultiquarters}).
For the two half masses at eight and sixty, the ratio
of the vacuum columns and contact at three exclude
a further $17532$ lifts. For positive mass at sixty
there remain at most $19340$ lifts in total
(Proposition~\ref{prop:octmultihalfpair}).
At first minimum fourteen the minima for individual rows and
the projective test at three reduce this last bound
to $2908$ (Proposition~\ref{prop:octmultihalfentry}).
The second indicators and the centered estimate at eight
exclude the last forty lifts with masses $3/4,1/4$
(Proposition~\ref{prop:octmultiunequal}).
An integral row test and the scalar obstruction on disjoint
supports exclude all $240$ remaining lifts with two quarter
masses (Proposition~\ref{prop:octmultiquartersigned}).
The two half masses are excluded using joint projections
at eight. For positive primitive mass at sixty, only
cases with at least three active modes remain, with at most
$2140$ lifts on $77$ projections
(Proposition~\ref{prop:octmultihalfjoint}).

The two cases at conductor twenty-four when $L_{12}>0$
exclude another $432$ lifts
(Proposition~\ref{prop:octmultifourmasses}).
Simultaneous moment tests and the character at three
exclude $188$ further lifts, leaving at most $1520$ on
$36$ projections (Proposition~\ref{prop:octmultimixed}).
The two remaining patterns involving twenty-four
are impossible. Only three half masses at eight,
sixty and one hundred twenty can remain, with at most
$200$ lifts on twelve projections
(Proposition~\ref{prop:octmultithreecontact}).
The first coordinates lie so close to their minima
that very few groups can meet induction at three.
The required second indicators are impossible on
the remaining groups (Proposition~\ref{prop:octmultithreehalves}).
This excludes $13/2$. The remaining valuation
$v_2(D)=7$ of Corollary~\ref{cor:octmultiseven}
is impossible by Corollary~\ref{cor:octmultiendseven}.

The exclusion at conductor $17$ uses the full support
of a local vacuum column on its geometric block
(Lemma~\ref{lem:localentry}). At conductor $60$
Proposition~\ref{prop:oct60base} bounds $v_2(D)$ by seven
and gives a list of $1131$ local orders at two.
Proposition~\ref{prop:oct60low} leaves only
$v_2(D)\in\{4,9/2,5,6\}$ by comparing the local
Weyl entry with the second rotation. The fourth
rotation and a parity constraint on an isolated
Fourier mode then exclude $9/2$ in
Proposition~\ref{prop:oct60half}. The integral local
Verlinde coefficients of Lemma~\ref{lem:localverlinde}
exclude two further configurations in
Proposition~\ref{prop:oct60polar}.
Rotating the local multiplication matrices in
Lemma~\ref{lem:localrotation} gives a restriction on
the support of two columns. It rules out five
more rows in Proposition~\ref{prop:oct60axis}
by the indicator in the center.
At twenty, three orthogonal rotation columns
lead to the six further exclusions of
Proposition~\ref{prop:oct60three}. A related
fourth rotation test in Lemma~\ref{lem:octrootfour}
forces vanishing of three Fourier coefficients
if a specified square root belongs to the local
order at two.
Proposition~\ref{prop:oct60gram} then excludes
$v_2(D)=4$. For each of the $490$ local orders
at this valuation, it uses the Gram matrices
of three rotations and congruences on the
induction rows. Thus $v_2(D)\in\{5,6\}$
at conductor $60$. At valuation five a
fourth rotation with an insertion rules out the
saturated parameters of Proposition~\ref{prop:oct60saturated}.

For square class $1791$, Proposition~\ref{prop:oct60gain}
uses the vacuum block at three to exclude $304$ of the
$379$ initial choices at valuation five and $66$ of
the $78$ at valuation six.
Proposition~\ref{prop:oct60pack} excludes the two
orders $H(0,0),H(1,1)$ at valuation six using
two integral columns of squared norm four.
Proposition~\ref{prop:oct60cross} excludes the
two orders $H(0,1),H(1,0)$ at this valuation.
Three trace congruences force at least twenty-four
additional unit entries in the scaled dyadic
vacuum column, contrary to the second rotation.
For the other eight orders in class $1791$ at
valuation six, Proposition~\ref{prop:oct60moments}
separates the positive orbit by a polynomial of
degree at most four. In the same class at
valuation five, Proposition~\ref{prop:oct60fixed}
excludes eight more orders and shows that the
modes of conductor fifteen cannot be fixed at two.
In classes $1201,1224$, Proposition~\ref{prop:oct60pairs}
excludes valuation five and all but one order at
valuation six. For the last order,
Theorem~\ref{thm:oct60sixend} uses a negative
sign in a stabilizer at three. Thus at conductor
$60$ only valuation five in classes $1670,1791$
remains. Proposition~\ref{prop:oct60seven}
leaves seven orders in the first of these classes.
All five nonconstant types have positive phase-one
mass, reducing the bound to six orders by
Proposition~\ref{prop:oct60nonzero}.
The local character products and three rotations
leave a single possible local order with at most
$181$ tuples (Proposition~\ref{prop:oct60res}).
Comparing sums on the different phases, using the seven
signs and including products of degree five excludes
this last order (Theorem~\ref{thm:oct60quint}).
In the second class $\sqrt5$ cannot belong to the
global order by Proposition~\ref{prop:oct60root}.
Applying the vacuum and signed row tests together with
the bounds of Lemma~\ref{lem:oct60angle} leaves at most
$48$ orders in this class (Proposition~\ref{prop:oct60wide}).
Proposition~\ref{prop:oct60span} reduces this to $47$.
The indicator test in Proposition~\ref{prop:oct60energy}
then gives equality of the seven signs, full mass
through $E_2$ on both even modes, and at most
$46$ local orders. A parity argument in the center,
combined with the orbit calculation at three, makes
all seven signs positive (Proposition~\ref{prop:oct60positive}).
Theorem~\ref{thm:oct60top}
forces the dyadic twist to have order exactly eight.
This leaves $2880$ tuples. Imposing the separation test
in two profiles gives at most $2086$ tuples in $43$
orders (Proposition~\ref{prop:oct60separate}).
The gap for valuations of formal codegrees in a center
(Lemma~\ref{lem:localinertia}) enters the angular
bound in Proposition~\ref{prop:oct60eighth}, leaving
at most $1926$ tuples in $42$ orders. The second
direction of Proposition~\ref{prop:oct60direction}
reduces this to $1820$ tuples.

Lemma~\ref{lem:oct60contact} locates the
support of the fourth rotation relative to the
blocks at three. The resulting joint estimate
in Proposition~\ref{prop:oct60miss} leaves at most
$1524$ tuples in $39$ orders. For the conjugate
pair at twenty, Lemma~\ref{lem:oct60twosupport}
gives two disjoint supports of size four. The
signs and separation at five in
Propositions~\ref{prop:oct60twobound} and~\ref{prop:oct60twofive}
reduce the bound to $1162$ tuples in $31$ orders.
Propositions~\ref{prop:oct60realpair} and~\ref{prop:oct60squaremix}
use the common sign at sixty and the square of the
odd inverse to leave $1094$ tuples in $29$ orders.
Four entries at twist $-1$ give a bound on
$\widehat p_5+\widehat y_5$ in Proposition~\ref{prop:oct60fiveorbit},
reducing the count to $998$ tuples in the same orders.
Comparing the two phases at five leaves at most $740$
(Proposition~\ref{prop:oct60pairedcost}). In
Proposition~\ref{prop:oct60tilt} a further angle bound
reduces this to $716$. The separation at three and
the comparison of the two imaginary phases at five
leave at most $594$ tuples in $28$ orders
(Propositions~\ref{prop:oct60absorb} and~\ref{prop:oct60quarter}).
Proposition~\ref{prop:oct60shared} eliminates the two remaining
tuples with level eight on the conductor-twenty pair alone,
leaving at most $592$ in those orders.

Applying separation at five to the joint list for
the modes at five and fifteen, followed by the
degree-four multiset test, leaves at most $458$ tuples
in $26$ orders (Proposition~\ref{prop:oct60fifthcontact}).
The regular orbit for the fourth rotation excludes
the last eight tuples of the first profile, reducing
the bound to $450$ (Proposition~\ref{prop:oct60fourth}).
Imposing the congruences simultaneously on the four
phases of order dividing four leaves at most $260$
tuples in $22$ orders (Proposition~\ref{prop:oct60fourphase}).
The second parity and the four columns of squared norm
six reduce this to $220$ tuples in $21$ orders
(Proposition~\ref{prop:oct60sixnorm}).
The four labels for the remaining half mass reduce
this to $204$ tuples in the same $21$ orders
(Proposition~\ref{prop:oct60secondpair}).
The parity of a period-two row excludes the last
two possibilities in this profile, leaving $202$
tuples in $21$ orders (Proposition~\ref{prop:oct60period}).

Two further profiles have four entries on each support.
The joint bounds on the two angles leave $190$ tuples
in $19$ orders (Proposition~\ref{prop:oct60twoangles}).
A support dichotomy at three and the simultaneous
cost at five remove two more tuples, leaving $188$
in $19$ orders (Proposition~\ref{prop:oct60dichotomy}).
A parity calculation for the second rotation at twelve
then excludes eight orders, leaving $172$ tuples
in $11$ orders (Proposition~\ref{prop:oct60ynorm}).
The three pairs in a column of squared norm six exclude
six more tuples, leaving $166$ in ten orders
(Proposition~\ref{prop:oct60contactpair}).
For a further order, a full orbit at fifteen gives
a parity obstruction or violates integrality of the
second rotation. This leaves $160$ tuples in nine orders
(Proposition~\ref{prop:oct60fullorbit}).
Restricting two orthogonal columns to such
an orbit excludes another eight tuples, leaving
$152$ in nine orders (Proposition~\ref{prop:oct60transitive}).
At the same order index, comparison of two scales
of the last involution excludes four more tuples,
leaving at most $148$ tuples in nine orders
(Proposition~\ref{prop:oct60doublebudget}).

At order index $59$, the two compressed columns at three
exclude ten of the twelve tuples there, leaving $138$
in the nine orders (Proposition~\ref{prop:oct60contactcost}).
At order index $38$, two vanishing projections and
the step size of two squared norms exclude six more tuples
(Proposition~\ref{prop:oct60quantum}).
When the mass at fifteen is one half, equality in
Bessel's inequality on four positions would force
a squared norm $1/16$ that must be a multiple of $1/8$.
The resulting contact bounds leave $118$ tuples in nine
orders (Proposition~\ref{prop:oct60halfstep}).
The two imaginary phases at five and proportionality
on an orbit at twenty exclude all thirty tuples with
$t_5=0$, leaving at most $88$ tuples in the same nine
orders (Proposition~\ref{prop:oct60imaginary}).
Applying the odd Weyl product after the dyadic
character test restricts one of the supports at five.
The resulting bounds leave $50$ tuples in five orders
(Proposition~\ref{prop:oct60twopure}).
When both supports have four entries, a common
character gives a further congruence. It excludes
thirty tuples, leaving at most $20$ in four orders
(Proposition~\ref{prop:oct60twotype}).

At order index thirty-two the bounds from three
and five apply together. This leaves at most $12$
tuples in three orders
(Proposition~\ref{prop:oct60jointsecond}).
The geometric blocks at three and five prescribe
the same proportions on both signs of the last
involution. Their spectral bounds leave six tuples
in three orders (Proposition~\ref{prop:oct60project}).
The second indicators exclude one of these orders,
leaving four tuples in two orders
(Proposition~\ref{prop:oct60indicator}).
The cost at fifteen then excludes order index $38$,
leaving just two tuples at index $59$
(Proposition~\ref{prop:oct60split}).
In the last two tuples sixteen labels miss the blocks
of induction at five. This sharpens the bound for the
mode at twenty and gives the contradiction
in Proposition~\ref{prop:oct60unitary}. This excludes
conductor $60$.

At conductor $140$
Propositions~\ref{prop:oct140base}
and~\ref{prop:oct140sign} leave a single square class
up to the factors indicated there, with $v_2(D)\in\{6,7,8\}$.
Proposition~\ref{prop:oct140real} excludes eight
and leaves just three pairs of expectations for
the local Weyl operator at two.
Proposition~\ref{prop:oct140pair} excludes one
of these pairs and shows that the second rotation
fixes the sum over each inertia orbit.
Theorem~\ref{thm:oct140seven} excludes the field.
A signed orbit at seven forces a quartic norm
congruence which contradicts the second rotation
at two. Lemma~\ref{lem:octunram} gives a support
condition at unramified primes for the fields under consideration.

\paragraph{Degree six.}
There are exactly two rings in this degree,
$\Fib\boxtimes\mathcal P_7$ and $\mathcal D_{14}$
(Nos.~40 and 71). Both have odd field norm by
Theorem~\ref{thm:oddsextic} and
Corollary~\ref{cor:outside} together with the counts above.
In even norm Theorem~\ref{thm:sixequal} gives a
positive conjugate. The last field is
$\Q(\sqrt5,\zeta_7+\zeta_7^{-1})$. The two
triples at seven in the induction of the unit
give a relation between the Fourier coefficients
of orders three and six of a local Weyl matrix.
It gives the effective upper bound in
Section~\ref{sec:sixjoint}.

\paragraph{The quadratic classification.}
Corollary~\ref{cor:quadraticend} gives exactly
$62$ rings. For $C_7+42$ we use the spectrum of a
half-braiding to find an approximate associator.
Lemma~\ref{lem:smallpentagon} gives a unitary
associator within an explicit distance of it.
Exactly nine of the $62$ are simple and commutative.
In odd norm they are Nos.~75 and~76 at discriminant
five and No.~77 at discriminant fifty-three, by
Theorems~\ref{thm:quadraticodd} and~\ref{thm:oneorbit}.
In even norm there are four at discriminant eight
and two at thirteen. All nine have unitary models
by Corollary~\ref{cor:quadraticspherical}, and
every realization has a pseudo-unitary Galois conjugate.

For the simple commutative rings of even norm we first
consider spherical realizations. Theorem~\ref{thm:sphgold}
gives a pseudo-unitary Galois conjugate.
The proof compares the two dimension characters on
columns of codegree four and five. By Theorem~\ref{thm:pufinal}
there must then be at least four rational
formal codegrees, counting multiplicities.
At most one equals four and at most two equal
five by Theorems~\ref{thm:pucommon} and~\ref{thm:pufives}.
The latter theorem also distinguishes the
splitting types at five.
By Theorem~\ref{thm:puhigh},
Corollary~\ref{cor:pumid} and
Theorems~\ref{thm:pudozenstatic}, \ref{thm:pusilverstatic}
and~\ref{thm:pusilverend}, only $c=5$ with $N(D)$ even
requires further analysis. The number of rational
formal codegrees is then four or six. In the case of six, Theorems~\ref{thm:goldenprefix}
and~\ref{thm:goldenlast} give $f_5<2000$ and $f_6<10^6$.
Theorem~\ref{thm:goldenfinite} then leaves one
spectrum under the multiplication test and excludes
it by integrality of a central character.

With four rational formal codegrees,
Theorem~\ref{thm:goldenjoin} treats the joint
columns of a four and a five. If the largest
rational codegree reaches $10^6$, the third is
less than $400$ and the larger member of the
supplementary irrational pair is less than
$4000$ by Theorem~\ref{thm:goldenhead}.
Theorem~\ref{thm:goldenproduct} rules this out
by the norm product on $155$ orthogonal frames.
When five occurs, primitive divisors of Fibonacci
numbers bound the remaining pair by $H<10^8$
in Theorem~\ref{thm:goldenfivebound}.
Theorem~\ref{thm:goldenplain} gives the same
bound without five, by an effective version
of the column calculation with four static
positions. The divisor calculation of
Section~\ref{sec:goldenend} produces $6931$
spectra before applying the dimension constraints.
Only three spectra give products. Two violate
the dyadic indicator identity and the third
has the obstruction at five already encountered
with six rational formal codegrees.

At twelve the proof first bounds a possible
second pair of irrational formal codegrees
in Theorem~\ref{thm:pudozen}, then treats
the six rational codegrees by a product
inequality for dimensions. By
Theorem~\ref{thm:pusilverstatic}, at eight
there must be four rational codegrees.
Theorem~\ref{thm:pusilverlong} excludes five
there and bounds all four by $20999$.
Theorem~\ref{thm:pusilverbound} bounds
both supplementary irrational codegrees by $10^8$.
Theorems~\ref{thm:pusilverend} and~\ref{thm:silverdescent}
then leave the four rings
$\mathcal S_1,\mathcal S_3,\mathcal S_4,\mathcal S_5$.
Theorem~\ref{thm:silverpair} identifies the first and last
with the even parts at index $4+\sqrt2$ in
\cite[Theorem~5.1]{SF}.
These are Nos.~102 and~123 of Table~\ref{tab:realized}.
Theorem~\ref{thm:silverthird} identifies $\mathcal S_3$,
No.~121, with the dual at index $8+5\sqrt2$ in
\cite[Theorem~7.1(c)]{SF}, in the same Morita class.
Theorem~\ref{thm:silverfourth} applies the signed cup
construction of \cite[Theorem~6.1]{SF} to $\mathcal S_4$,
No.~122. Thus all four occur.

With six rational formal codegrees and $13\le c\le37$,
Theorem~\ref{thm:pumidsymbol} bounds the last two by
$999$ and $999999$.
Theorem~\ref{thm:pumidfinite} and
Proposition~\ref{prop:pumid24} then give the
four based rings in \eqref{eq:pumid13}.
Theorem~\ref{thm:thirteenorbit} excludes the cubic
triples. Theorem~\ref{thm:q4} identifies Q4,
No.~128, with the rank-eight even part at index
$4+\sqrt{13}$ in \cite[Theorem~4.1]{SF}.
Theorems~\ref{thm:q2} and~\ref{thm:q17} identify Q2,
No.~124, and the noncommutative ring No.~129 with the
dual even parts in \cite[Theorem~7.1(a),(b)]{SF}.
Theorem~\ref{thm:q4tube}
determines the modular data of the common center of
rank twenty-six and places the three inductions in
a single ordering.

Theorem~\ref{thm:golden} treats the case
with no rational codegrees. With two, Theorems~\ref{thm:putwelve}
and~\ref{thm:pueight} reduce the question
to $\Q(\sqrt5)$. Theorems~\ref{thm:pularge}
and~\ref{thm:pumoving} bound all six
supplementary codegrees using divisibility
of Fibonacci and Lucas numbers. The bound
on the Perron index in Lemma~\ref{lem:puplane}
then makes the final exclusion effective.

Theorem~\ref{thm:fourfinite} proves finiteness
when all four pairs move, without a spherical
hypothesis. Corollary~\ref{cor:fixedgeneral}
proves finiteness when the codegrees outside
$D,D'$ are bounded. For spherical realizations
Theorem~\ref{thm:fixedplane} allows one more
rational codegree of arbitrary size, in any fixed
rank. For a positive conjugate in degree two,
Theorem~\ref{thm:pufour} bounds at least four
of the six remaining codegrees with all their
conjugates. Thus any infinite sequence of distinct
rings in this case has a subsequence with four
fixed supplementary positions and either one
further moving pair or two unbounded rational
codegrees, by Theorem~\ref{thm:fixedplane}.
With the further moving pair, Corollaries~\ref{cor:longgap}
and~\ref{cor:fixedmassrank} force both the gap of
indices and the denominators of the two reciprocal
sums to tend to infinity. Theorem~\ref{thm:fourblocks}
also gives finiteness with two formal codegrees
four. Theorem~\ref{thm:threecolumn} excludes a
formal codegree three for any spherical realization
in the simple quadratic problem, including
noncommutative rings.
Theorem~\ref{thm:threeup} gives finiteness at
three without a spherical hypothesis, and
Theorem~\ref{thm:threeexact} excludes three
in both orders by solving the local unit equation.

For discriminant at least thirteen,
Theorems~\ref{thm:signedhigh} and~\ref{thm:signedone}
prove spherical descent. At twelve,
Theorem~\ref{thm:12end} excludes the ring
altogether, using a quantitative estimate
at three, two scale congruences and the
integrality of two central classes. At eight,
Theorem~\ref{thm:silverone} leaves exactly two
supplementary signed pairs of irrational codegrees.
Theorem~\ref{thm:silvertwoodd} gives the $27$ possible
static records, and Theorem~\ref{thm:silvertwogcd}
forces two moving ordinary pairs and five choices
for the dimension gap and multiplier ratio.
Theorem~\ref{thm:silvertwoeights} leaves only
$4,8,8,8$ as ordinary static lengths.
In Theorem~\ref{thm:silvertwoparity} the products
of the ordinary rows modulo two force two orthogonal
coefficient vectors to have inner product four
modulo eight.

At five in the nonspherical case,
Theorem~\ref{thm:goldsignfourend} leaves
two supplementary signed pairs. Propositions~\ref{prop:goldsignsmall}
and~\ref{prop:goldsignmid} bound the dimension
mass from below, and Proposition~\ref{prop:goldsigntwolarge}
bounds the smaller of the two large members.
From these estimates we get a short divisor
calculation. A single signed list survives.
Its indicator sum is incompatible with Parseval
by Theorem~\ref{thm:goldsignlarge}.

\paragraph{Finiteness for the signed order.}
Theorems~\ref{thm:signedfour} and~\ref{thm:signedfive}
treat the corresponding finiteness problem when every
signed formal codegree is irrational. In the other
direction, Theorem~\ref{thm:signedthreepairs} shows that
outside a finite set a realization without a spherical
structure must have exactly three pairs of irrational
signed formal codegrees. The proof uses an extra
divisibility by two for a generalized indicator
at a character of codegree four. By
Theorems~\ref{thm:goldgap} and~\ref{thm:silvergap},
in any infinite sequence of distinct rings with a
nonspherical realization we need only consider
$\Q(\sqrt2)$ and three signed pairs whose larger
members all tend to infinity. Theorem~\ref{thm:silverorder}
also requires at least two ordinary pairs with
unbounded larger member, by comparing the orders
of the same unit in the two character tables.
By Theorems~\ref{thm:silverscale}--\ref{thm:silveraffine}
the problem then reduces to two unbounded ordinary
pairs with four fixed positions and proportional
indices. In Section~\ref{sec:silverratio} we
separate one member of each signed pair by
interpolation. The sum of their three reciprocal
codegrees is fixed after passage to a subsequence.
The resulting equations in a single unit imply
a descent on two monic polynomials, proving
finiteness for this last case without a positive
conjugate.

At discriminant eight, Theorem~\ref{thm:silverstatic}
bounds every rational formal codegree and
Theorem~\ref{thm:silvermoving} forces exactly
four such codegrees outside a finite set,
including a single four with indicator evaluation
zero. Theorem~\ref{thm:silvercolumns} leaves
just the four lists
\[
  (4,6,8,48),\quad(4,7,8,14),\quad
  (4,8,8,8),\quad(4,8,8,16)
\]
for such a sequence at discriminant eight.
All four attain equality in the same projection
estimate. The dyadic Weyl matrix then gives
a contradiction in Theorem~\ref{thm:silverfinite}.
This leaves the two configurations over
$\Q(\sqrt5)$.

For the configuration with two unbounded
rational codegrees, Theorem~\ref{thm:goldtails}
excludes the case where all four fixed positions
have rational codegree. Here the local operator
at five is useful even away from equality in a
norm bound. Parity makes it interchange two
differences of labels in Lemma~\ref{lem:goldswap}.
The other cases with unbounded rational
codegrees are excluded in Theorem~\ref{thm:goldfixed}.
This reduces the argument
to two unbounded moving pairs with
four fixed supplementary positions, as stated
in Corollary~\ref{cor:goldtwomove}.

In Sections~\ref{sec:golddivisor}
and~\ref{sec:goldfiveblock} we exclude a five
in this last configuration. In the case of a
common block the primitive twists give two
units. Proportionality of their exponents and
the two moving indices follows from elementary
gcd estimates. Divisibility of polynomials
then makes the two reciprocal sums constant.

In Section~\ref{sec:goldthird} a short moving
pair and a four give two consecutive divisors
in the center. Their ratios with their conjugates
are powers of $-u^2$, where $u=(3+\sqrt5)/2$.
The resulting divisibility contradicts the
odd index of the dimension. With this case
removed, Theorem~\ref{thm:goldmoving} reduces
the four fixed positions to rational codegrees.

The four rational codegrees are then bounded
above by $9,18,120,1024$ in order.
Proposition~\ref{prop:goldcolumns} leaves
\[
                    (4,8,8,16),\qquad
                   (4,9,9,9),\qquad
                   (4,9,9,16).
\]
The last two give incompatible projections
perpendicular to the direction summing the
two moving pairs. For the first list we use
the signed coordinates of four perpendicular
integral vectors. At either of the last two
positions in these coordinates the second
rotation with an insertion of codegree eight
has trace and space dimension of different
parities. This completes the proof of
Theorem~\ref{thm:rankfinite}.%

\subsection{Conventions on characters and dimensions}
The unit coefficient $\tau$ is a trace. In either the ordinary or
the signed order of the sphericalization write
\[
 \tau(x)=\sum_V\frac{\tr_V(x)}{f_V},\qquad
 \sum_V(\dim V)^2=8,\qquad\sum_V\frac{\dim V}{f_V}=1 ,
\]
where $V$ ranges over the simple complex representations of the
order and $f_V$ is its formal codegree. The orders are the quotients
by $\varepsilon=1,-1$, respectively, for the negative lift of the
unit. In each the simple basis is orthonormal for $\tau(xy^*)$,
and a scalar character $\chi$ has $f_\chi=\sum_X|\chi(X)|^2$.
The intrinsic dimension $E$ is the sum of the squared norms of the
simples, so the signed spherical dimension row has codegree $E$.
Positive spherical dimensions will only be used after descent or
when pseudo-unitarity follows independently.
We make no general pivotality assumption. Lin and Zheng
\cite[Theorem~1.1]{LinZheng} exhibit a rank-$48$ complex fusion category
without a pivotal structure.

The divisibility theorem of Burciu, Palcoux and Shen
\cite[Theorem~1.1]{BSP} gives $E/|X|$ integral over $\Z$,
where $|X|$ denotes the positive square root of the squared
norm of $X$. In a positive conjugate this gives $d_X\mid D$
in the algebraic integers.

A block of an order over a complete discrete valuation ring
is a summand cut out by a primitive central idempotent. We also
use the term for its set of simple modules over a splitting
field of characteristic zero. In a commutative order over
the completed splitting integers these are the geometric
character blocks.

\begin{liprop}[Conductor and index, {\cite[Proposition~6.1 and its proof]{LI}}]
\label{li:conductor}
Let $A$ be a commutative finite free order over a complete discrete
valuation ring $\mathfrak o$ of characteristic zero, with fraction
field $F$ and separable generic algebra $\prod_i L_i$.
Write $\mathcal O'=\prod_i\mathcal O_i$ for its normalization and
$\mathfrak D_i$ for the different of $L_i/F$. Suppose $A$ is
self-dual for $\tau(xy)$, where $\tau(x)=\sum_i\Tr_{L_i/F}(x_i/f_i)$.
With $\sharp$ denoting this duality and the index taken as an ideal,
\[
 (A:\mathcal O')=\{z:z\mathcal O'\subset A\}
   =(\mathcal O')^\sharp=\prod_i f_i\mathfrak D_i^{-1},\qquad
 \disc(\mathcal O'/\mathfrak o)[\mathcal O':A]^2
   =\prod_i N_{L_i/F}(f_i)\mathfrak o .
\]
For complementary sets of factors with projections $A_1,A_2$ the
intersections with $A$ are $A_1^\sharp,A_2^\sharp$. The two
quotients $A_i/A_i^\sharp$ are identified by $A$, which is the
fiber product over this common quotient.
If a local block projects onto $\mathcal O_i$ and
$f_i\mathfrak D_i^{-1}$ is its maximal ideal, exactly one other
factor occurs in that block. It satisfies the same conditions and
the two rings of integers are glued over their common residue field.
\end{liprop}

The perfect pairing above supplies the hypothesis for either
commutative order. Multiplying the local index identities gives the
absolute discriminant formula over $\Z$. In a finite Galois
splitting field over $\Q_p$, inertia is the subgroup acting
trivially on the residue field. To separate its orbits we extend
the base to the integers of the maximal unramified subfield.
Write $\kappa$ for the resulting residue field and normalize $v(p)=1$.

\begin{liinput}[Small conductors, {\cite[Lemma~6.2]{LI}}]
\label{li:smallorder}
After this base change each factor is totally ramified
of degree $e_i$ and represents one inertia orbit of characters.
Write $d'_i$ for its different exponent and $c_i=e_i v(f_i)-d'_i$.
If $c_i=0$ the block is $\mathcal O_i$ alone. If $c_i=1$ it is
$\mathcal O_i\times_\kappa\mathcal O_j$ with $c_j=1$.
For $v(f_i)<1$ one has $c_i=0$, $p\nmid e_i$,
$v(f_i)=1-1/e_i$ and reduction $\kappa[z]/(z^{e_i})$.
For $v(f_i)=1$ one has $c_i=1$ in the tame case and $c_i=0$
in the wild case.
\end{liinput}

We use the simultaneous induction formulas of \cite[\S2]{R7}.
In particular $K$ is totally real abelian, all codegrees of both
orders belong to $K$, the two dimension character fields contain
$K$, and $E/D$ is a totally positive algebraic integer. The usual
Perron bound gives $E\le D$. These facts hold before spherical
descent. For a spherical category, $F$ denotes forgetting from the
Drinfeld center and $I$ its right adjoint. We use the convention
$S_{1,1}=1/\dim\cC$ and write $T$ for the diagonal twist. The
induction label $A_V$ has multiplicity $\dim V$ in $I(1)$,
twist one, and dimension $\dim\cC/f_V$
\cite[Theorems~2.5 and~2.13]{Ostrik}. If $\cC$ is
weakly integral we use its positive spherical structure
\cite[Propositions~8.23--8.24]{ENO}.

For the comparison at two, write $A_\pm$ for the ordinary
and signed orders. Their reductions modulo two agree. Work over
a complete splitting discrete valuation ring $\mathcal O$ in a
finite extension of $\Q_p$, with splitting residue field. For a
simple module $V$ in characteristic zero and a simple residue module
$B$, let $d_{VB}$ be the multiplicity of $B$ in the reduction of
a stable lattice in $V$. At $p=2$ the two decomposition matrices
$D_\pm=(d_{VB})_{V\pm,B}$ thus have the same column labels.
Here $V\pm$ means a simple module of $A_\pm$.

\begin{lithm}[Dyadic transfer, {\cite[Theorem~5.15, (5.17) and the observations before and after the theorem]{LI}}]
\label{li:transfer}
At two the decomposition matrix of the sphericalization is
obtained by stacking $D_+$ and $D_-$. For a commutative order
each decomposition column is the indicator of a geometric block.
The full codegree of $V$ upstairs is $2f_V$, where $f_V$ is
the quotient codegree.
Write $[\,\cdot\,]_-$ for signed projection.
Then $D_+^{\mathsf t}D_+=D_-^{\mathsf t}D_-$ and
\[
 Q_B:=\sum_{V+}\frac{d_{VB}}{f_V}
       =\sum_{V-}\frac{d_{VB}}{f_V},\qquad
 \sum_{V+}d_{VB}[FA_V]_-=\sum_{V-}d_{VB}[FA_V]_- .
 \tag{\theliinput a}\label{li:mass}
\]
Reduction pairs the dyadic-unit codegrees on the two sides,
preserving the codegree and the dimension of the simple module.

More generally, let two orders over the same complete discrete
valuation ring have perfect symmetrizing traces, split semisimple
generic algebras and isomorphic split residue algebras.
Their Cartan matrices $D^{\mathsf t}D$ agree under this
identification. Unit codegrees correspond to decomposition
columns with a single $1$ and otherwise zeros, orthogonal to
every other column. These columns pair modules of equal dimension.
If the traces agree in residue, the paired unit codegrees are
congruent.
\end{lithm}

\paragraph{Positive dimensions for modules.}
\label{para:localpositive}
Let $A$ be a connected \'etale algebra in a pseudo-unitary
braided fusion category $\cD$ with its positive structure.
Then $\theta_A=1$ by \cite[Lemma~2.2.4]{SchTw}.
The regular module $A$ is simple by connectedness and
semisimplicity, so the algebra is rigid by
\cite[Lemma~1.20]{KO}. Thus the local modules inherit
the twist, and the dimension of a module with underlying
object $V$ is $d_V/d_A$ \cite[Theorems~1.17--1.18]{KO}.
In particular these dimensions are positive. They give
the Frobenius--Perron dimensions.
For nondegenerate $\cD$, the local module category is
Witt equivalent to $\cD$ and hence has the same
multiplicative central charge
\cite[Proposition~5.4 and Lemma~5.27]{DMNO}.%

\section{Local integrality of the modular action}
\label{sec:localintegral}
We separate a prime power in a rotation to control the support
of induction. Write $e_i$ for the coordinate vector of a simple
label and $0$ for the vacuum index, also denoted by $1$.
For a modular category let $T$ be the twist, $N$ its order
and $S$ the normalized matrix with one input dualized.
Thus $S^2$ is duality, $SL_X=H_X S$ for multiplication
$L_X$ and $H_X=\operatorname{diag}(S_{iX}/S_{i0})_i$.
A geometric block at $p$ groups characters with the same
reduction at a fixed place over $p$, with $v(p)=1$.
Taking duals in all the characters gives the same partition.
In a linear lift $\rho$ of level $n$ the generators
$\mathsf s=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
and $\mathsf t=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
act by $S$ and $t=\xi T$ for a root of unity $\xi$.
The Chinese remainder decomposition of $\mathrm{SL}_2(\Z/n)$
defines the local factor at $n_p=p^{v_p(n)}$ and the complementary
factor, with matrices $S_p,t_p$ and $S_*,t_*$ respectively.
Thus $S=S_p S_*$ and $t=t_p t_*$. Write $N_p=p^{v_p(N)}$ and
$T_p$ for the diagonal of the $p$-parts of the twists, so that
$t_p$ is a scalar multiple of $T_p$. For a spherical center the
canonical lift has $t=T$ and $n=N$.

\begin{theorem}[\protect\cite{LI}, Theorem~2.3]\label{thm:localintegral}
If the $p$-part of $N$ divides $b$, then $ST^bS^{-1}$
is integral at $p$. Equivalently, the prime-to-$p$ part
of the twist is constant on each geometric $p$-block.
In a linear congruence lift the complementary factor acts
by integral matrices with integral inverses at $p$.
\end{theorem}

\begin{corollary}[\protect\cite{LI}, Corollary~2.4]\label{cor:localgraph}
The geometric blocks are the connected components of
the support graph of the local Weyl matrix $S_p$.
Their projections commute with the entire local action.
\end{corollary}

\begin{liinput}[Induction and insertion, {\cite[(5.1)--(5.2), (5.13)]{LI}}]
\label{li:induction}
Let $\cD$ be spherical and use the canonical matrices of its center.
For a simple $K_0(\cD)_\C$-module $V$ write $f_V$ for its full
codegree and $\varphi_V$ for the scalar action of the center of
this algebra. For a central simple
$Y$ and $m\ge1$, let $\nu_m^Y(X)$ be the trace of rotation on
$\Hom(FY,X^{\otimes m})$, with $m$th power $\theta_Y^{-1}$,
and put $\nu_m^Y=\sum_X\nu_m^Y(X)X$. Omit $Y$ at the vacuum.
Then $\nu_m^Y$ is central and
\begin{align*}
 S_{Y,A_V}&=\varphi_V([FY])/f_V,\qquad
 S I(x)=\sum_V\Tr_V(x)e_{A_V},\\
 \nu_m^Y&=\sum_Z S_{Y,Z}\theta_Z^m[FZ],\qquad
 \frac{\varphi_V(\nu_m^Y)}{f_V}=(ST^m S)_{Y,A_V}.
 \tag{\theliinput a}\label{li:insertion}
\end{align*}
No commutativity of the Grothendieck ring is required.
\end{liinput}

\begin{corollary}\label{cor:localindicator}
If the $p$-part of $N$ divides $b>0$, then
\[
 \frac{\varphi_V(\nu_b^Y)}{f_V}=(ST^b S)_{Y,A_V}
\]
is integral at $p$ for every central simple $Y$, where
$\nu_b^Y=\sum_X\nu_b^Y(X)X$ is the inserted indicator.
In particular $\sum_X\dim(X)\nu_b(X)/\dim(\cD)$ is integral there.
\end{corollary}
\begin{proof}
Use \eqref{li:insertion} and Theorem~\ref{thm:localintegral},
since $S^2$ is duality. At the vacuum
take $V$ to be the dimension character.
\end{proof}

\subsection{Columns, inertia and induction}

\begin{lemma}[Local columns, {\cite[\S2, Lemma~2.6 and its proof]{LI}}]
\label{lem:localcolumns}
The symmetric matrix $S_p$ has entries in $\Q(\zeta_{n_p})$.
All its conjugates are unitary. The matrices $S_p^{\pm1}$ are
integral away from $p$, and $S_*^{\pm1}$ are integral at $p$.
If $a$ is prime to $n$ and $\sigma_a(\zeta_n)=\zeta_n^a$, then
\[
 \sigma_a(S_p)=\rho(D_p(a))S_p=S_p\rho(D_p(a))^{-1},
\]
where $D_p(a)$ has component $\operatorname{diag}(a,a^{-1})$
at $p$ and identity elsewhere. Its matrix is a signed
permutation preserving each block.

If $uS_{0Y}$ is integral at $p$, so is the column $uS_p e_Y$.
In a spherical center this applies to $Y=A_V$, $u=f_V$.
\end{lemma}

Indeed $S_{iY}/S_{0Y}$ is an algebraic integer by Verlinde,
and $S_p=S_*^{-1}S$. For an induction label we have
$S_{0,A_V}=1/f_V$ by Lemma~\ref{li:induction}.

\begin{lemma}[Defects and residues, {\cite[Theorem~3.2 and (3.3)]{LI}}]
\label{lem:localentry}
The defect of label $i$ is $\delta_i=-v(S_{0i})$. In a block $B$
put $d_B=\max_{i\in B}\delta_i$, $h_i=d_B-\delta_i$ and
$B^0=\{i\in B:h_i=0\}$, the height-zero labels.
Then $w_{ij}=(S_p)_{ij}$ satisfies
\[
 v(w_{ij})\ge-\min(\delta_i,\delta_j)\quad(i,j\in B),
\]
with equality precisely when $i$ or $j$ belongs to $B^0$.
The rows $(w_{ij}/S_{0j})_{j\in B}$, $i\in B$, form an
$\mathcal O$-basis of the block of the modular fusion order
in evaluation coordinates. The columns of this array have
the same residue vector, supported exactly on $B^0$.
\end{lemma}

In a spherical center the vacuum has maximum defect since
$S_{0Y}=d_Y/D$ for $D=\dim\cD$ and $d_Y=\dim Y$ an algebraic integer.
Hence $S_p e_0$ has support the whole vacuum block and,
by symmetry, throughout that block
\[
 D(S_p)_{Y,0}/d_Y\equiv D(S_p)_{0,0}\ne0
               \quad\text{in the residue field}.
\]

\begin{licor}[Singletons and the half-defect boundary,
{\cite[Corollaries~3.3, 3.11, 6.5 and Theorem~6.6]{LI}}]
\label{li:boundary}
A block is a singleton exactly when it contains a label of
defect zero. Every block has a height-zero label with twist
order prime to $p$. If $(t_p)_{00}=1$, then
\begin{itemize}
\item[(i)] each positive defect is at least $1/2$, and at
$p=2$ it is at least one,
\item[(ii)] at odd $p$, a label of defect $1/2$ lies in a block
of constant defect $1/2$ with two tame inertia orbits.
On one $t_p=1$. On the other its entries are a primitive
$p$th root raised to the nonzero squares modulo $p$, each
occurring once or twice.
\end{itemize}
\end{licor}

\begin{lemma}\label{lem:localinertia}
For a character of a commutative fusion ring of formal
codegree $f$ with $v(f)<1$, its geometric block is its inertia
orbit of size $e$ prime to $p$, with $v(f)=1-1/e$.
In a spherical center the local group fixes $e_i$ exactly
when $\delta_i=0$. Otherwise the character codegree
$S_{0i}^{-2}$ has valuation at least one, and at two at least two.
\end{lemma}
\begin{proof}
The unit trace pairing is perfect by duality, so
Lemma~\ref{li:smallorder} applies. In the center a singleton
has trivial local twist by Corollary~\ref{li:boundary}.
Its line is stable by Corollary~\ref{cor:localgraph}, hence
fixed by both unipotent subgroups, which generate the local group.
Conversely a fixed coordinate gives a singleton by the block
graph. Now apply Corollary~\ref{li:boundary}(i).
\end{proof}

\begin{proposition}[Integral splitting, {\cite[Proposition~5.14 and the paragraph following it]{LI}}]
\label{prop:localsplit}
In the setting of Lemma~\ref{li:induction},
suppose $X$ is self-dual and $I(X)$ is multiplicity-free
with twists of $p$-power order. For each block $B$ of the
Grothendieck ring over the completed splitting integers put
\[
 v_B=\sum_{V\in B}\Tr_V(X)e_{A_V}.
\]
The vectors $S_p v_B$ partition $I(X)$ into zero-one
subvectors, with $\sum_{V\in B}|\Tr_V(X)|^2$ constituents
in the part indexed by $B$.
\end{proposition}

\rankchapter{weak}{Gradings and near-group rings}{%
The universal grading separates the weakly integral rings from
the graded rings of irrational dimension. With seven invertibles
the problem reduces to near-group categories, including the two
multiplicities $14$ and $42$.}
\section{Strict weak integrality}\label{sec:weak}
\begin{theorem}\label{thm:weak}
There are exactly seven strictly weakly integral Grothendieck rings
of rank eight. All have dimension grading $C_2$. Write $\cB$ for
the integral part, $N=\FPdim(\cB)$ and $\mathcal M$ for the other
component. The following table gives the number of rings for each
neutral ring and the dimensions outside it.
\[
\begin{array}{c l c c c}
 D&K_0(\cB)\text{ as in}& d_X\ (X\in\mathcal M)&
             \#\text{ rings}&\#\text{ commutative}\\ \hline
 12&\Vec_{C_6}&\sqrt3,\sqrt3&2&2\\
 12&\Vec_{S_3}&\sqrt3,\sqrt3&1&0\\
 14&\Vec_{C_7}&\sqrt7&1&1\\
 24&\Rep(S_3\times C_2)&\sqrt6,\sqrt6&2&2\\
 42&\Rep(C_7\rtimes C_3)&\sqrt7,\sqrt7,\sqrt7&1&0
\end{array}
\]
The last action is faithful. The fusion coefficients are at most
two, and the bound is attained in the last row.
\end{theorem}

\subsection{The sizes of the components}
The square classes of $d_X^2$ give a faithful grading by an elementary
abelian two-group \cite[Theorem~3.10]{GN}. Indeed Galois conjugation
preserves $\sum d_X^2$, so equality in Perron domination gives
$\sigma(d_X)=\pm d_X$ for every $X$. The signs are multiplicative on
every constituent of a product. The dimension $N$ of each component
therefore has the form
\[
                        N=s\sum_{i=1}^m a_i^2
\]
with $s>1$ squarefree in a nonneutral component and $a_i$ positive
integers. At most one component can be a singleton outside $\cB$.
A grading of order eight would have neutral dimension one. At
order four the neutral rank is at most three, since the other ranks
sum to at least five. Only $N=6$ has three nontrivial square classes
among its divisors. The three ranks would have to be $3,2,1$,
giving total rank nine. This proves the assertion about the grading.

Set $b=\operatorname{rank}\cB$. The inequality $N\ge2(8-b)$
gives $b\ge4$. Here and below a ring named by a category specifies
only its based isomorphism type. For $b=4,5,6$, the integral parts
of the lower-rank theorems \cite{R4,R5,R6} give the following
complete arithmetic check. We include the discarded values of $N$.
\[
\begin{array}{c|l|l}
 b&N\text{ to consider}&(N\,;\ s\,;\ (a_i))\\\hline
 4&4,10,12&(12\,;\ 3\,;\ 1111)\\
 5&5,8,14,20,21,24,60&
 (21\,;\ 7\,;\ 111),\ (24\,;\ 2\,;\ 222)\\
 && (60\,;\ 2\,;\ 125),\ (60\,;\ 5\,;\ 222),\
       (60\,;\ 10\,;\ 112)\\
 6&6,12,18,24,36,60,72,168&
 (6\,;\ 3\,;\ 11),\ (12\,;\ 6\,;\ 11),\ (24\,;\ 3\,;\ 22)\\
 && (36\,;\ 2\,;\ 33),\ (60\,;\ 3\,;\ 24),\
 (60\,;\ 6\,;\ 13),\ (60\,;\ 30\,;\ 11)\\
 && (168\,;\ 21\,;\ 22)
\end{array}
\]
For clarity, at $b=5$ the possible quotients $N/s\ge3$ are,
in the order of the second column with empty lists omitted,
$4$ at $8$, $7$ at $14$, $4,10$ at $20$, $3,7$ at $21$,
$4,8,12$ at $24$ and $4,6,10,12,20,30$ at $60$.
Subtract a largest square between $N/(3s)$ and $N/s-2$ and keep
two positive squares at most that large. For $b=6$ the distinct quotients $N/s\ge2$ are
\[
  2,3,4,6,8,9,10,12,18,20,24,28,30,36,56,84 .
\]
The prime factor criterion for sums of two squares leaves
$2,4,8,9,10,18,20,36$. The three squares $4,9,36$ have no
representation with both terms positive.
For $b=7$ one has $s a_1^2=N$, so $N$ is nonsquare.
The rank-seven theorem \cite[Table~1]{R7} leaves
\begin{equation}\label{eq:seven-neutral}
                 7,22,24,39,42,48,52,55,60,120,360 .
\end{equation}
We shall use the lower-rank results for the neutral category only.
In particular we must allow every associator on the indicated ring.

\subsection{Transport of a grading}\label{sec:transport}
We record two ways of using the invertibility of $\mathcal M$
as a neutral bimodule \cite[Theorem~6.1]{ENOHomotopy}.

\begin{lemma}\label{lem:transgrade}
Suppose $\mathcal L$ is an invertible $\mathcal A$--$\mathcal B$
bimodule category.
\begin{enumerate}
\item If $\mathcal A$ has a faithful $C_p$-grading for a prime $p$
and $p\nmid|\Inv(\mathcal B)|$, and the simple objects of
$\mathcal L$ have equal module dimensions, then $p$ divides
$\operatorname{rank}\mathcal L$.
\item Suppose a central $\Rep(C_p)$ on the left embeds on
forgetting and its transport to the right does also. The category
of modules in $\mathcal L$ over the regular function algebra is
an invertible bimodule between the two de-equivariantizations.
For $p=2$ its rank is the number of two-element orbits of the
central line on $\Irr\mathcal L$ plus twice the number of fixed
points.
\end{enumerate}
\end{lemma}
\begin{proof}
The grading supplies a central object of order $p$ over the unit,
with half-braiding $\zeta_p^j$ in degree $j$. Its transport under
the equivalence of centers is over a line of order dividing $p$,
hence over the unit. The resulting identification of the two
actions on $\mathcal L$ is given by nonzero scalars on simple
objects. Left tensoring by an object of degree one multiplies the
scalars by a primitive $p$th root on every constituent, by
compatibility with the half-braiding. The left action is indecomposable, so the scalars have exactly
$p$ values. The matrix $\sum_{a\in\Irr\mathcal A_j}d_a M_a$ has
all row and column sums $\FPdim(\mathcal A_0)$ by the constant
dimension vector and rigidity. Its block from one value to the
value translated by $j$ therefore has equal numbers of rows and
columns.

For the second assertion take the linking multifusion category with
diagonal corners $\mathcal A,\mathcal B$ and off-diagonal corners
$\mathcal L,\mathcal L^{\rm op}$. The transported central structures
give a central function algebra in this category. Its modules
under relative tensor product have the two stated diagonal corners.
The corner units are simple by connectedness and the off-diagonal
corner is nonzero by free induction. Hence it gives a Morita
equivalence, by the description of the corners of an indecomposable
multifusion category \cite[\S\S4.3,7.12]{EGNO}. Alternatively the
linking category is the category of module endofunctors of the sum
of two indecomposable modules presenting the equivalence.
For an involution, free induction on a free orbit gives one
simple. A fixed simple admits two actions on its underlying object
by rescaling the identification with its translate. This proves
the rank formula. In the all-fixed case equality of the original
module dimensions persists, since dimensions of underlying objects
give a module dimension vector up to a common factor. Indeed tensoring
over the function algebra with a free module is ordinary tensoring
with its generator, and the free modules dominate. Equivalently use
the Perron vector for the sum of free modules with positive regular
weights.
\end{proof}

\begin{lemma}\label{lem:gtsquare}
Suppose $\cB$ is group-theoretical and the square class of
$\mathcal M$ is $s$. There are subcategories of $\cB$ tensor
equivalent to group representation categories of dimensions $h,l$
at least the largest simple dimension of $\cB$, with $shl$ a square.
If $\mathcal M$ has rank one, then $hl/N$ is the order of a subgroup
of each of the two groups with a twisted group algebra which is a
full matrix algebra.
\end{lemma}
\begin{proof}
This is the double coset argument of \cite[Lemma~6.1]{R7}.
Present $\cB$ as a dual of $\Vec_G^\omega$. The two modules
for $\Vec_G^\omega$ linked by $\mathcal M$ correspond to subgroups
$H,L$ of orders $h,l$ with cochains. Both duals have the prescribed
neutral ring. Each identity coset contains the representation
category of the subgroup. A simple in the first dual over $HxH$
has dimension $[H:J]\dim\pi\le h$ for a projective irreducible
of $J=H\cap xHx^{-1}$. Between the two modules the corresponding
formula over $HxL$ is $\sqrt{hl}\dim\pi/|H\cap xLx^{-1}|$.
It follows by dividing the underlying vector space dimension by
$\sqrt{hl}$, the normalization for which the squared dimensions
sum to $N$ \cite{OstrikDouble,EGNO}. A singleton requires $G=HL$
and just one projective irreducible of $H\cap L$. In particular a
nontrivial cyclic intersection is impossible.
\end{proof}

We will use the following elementary consequence of solvability
\cite[Theorem~1.6 and Proposition~4.4]{ENOW}. At dimension
$p^a q^b$, if the adjoint subcategory is full, there is an
equivariantization by a cyclic group of prime order. Its character
lines lift to a central Tannakian subcategory. When the universal
grading is trivial there is at most one central lift of any line,
since the ratio of two lifts lies over the unit. The quotient
remains integral by dominance \cite[Corollary~8.36]{ENO}. Under
an equivariantization of prime order $p$, a free orbit gives one
simple of $p$ times the underlying dimension. A fixed point gives
$p$ lifts, permuted regularly by the character lines.

In particular one can iterate the argument when the next central
Tannakian subcategory is preserved by the acting group. Its
equivariantization is central Tannakian in the original category,
since the half-braidings are equivariant and forgetting the action
gives a symmetric fiber functor. The quotient is the successive
quotient. This also follows by first taking modules over the
function algebra of the deck group, then over the remaining
function algebra \cite{DGNOaction}. A pointed final quotient proves
group-theoreticity by Morita equivalence with its crossed product.

\subsection{The neutral ranks four, five and six}\label{sec:smallneutral}
The following table records exclusions by Lemma~\ref{lem:gtsquare}.
In the last column the same list applies to either subgroup.
\[
\begin{array}{cc|l|l|l}
 b&N& \text{simple dimensions in }\cB&s& h,l\\\hline
 4&12&1^3,3&3&3,12\\
 5&24&1^2,2,3^2&2&6,24\\
 5&60&1,3^2,4,5&2,5,10&60\\
 6&36&1^4,4^2&2&4,36\\
 6&60&1^2,2^2,5^2&3,6,30&10\\
 6&60&1^2,2,3^2,6&3,6,30&6,60\\
 6&168&1,3^2,6,7,8&21&168
\end{array}
\]
Superscripts on a dimension denote its multiplicity in this
and subsequent type tables. No displayed $shl$ is a square.

Here are details justifying this table. At $N=12$ the square of
the three-dimensional simple contains every simple. Equivariantizing
by $C_3$ is forced, with pointed quotient of dimension four.
We adapt \cite[proof of Theorem~6.2]{R7}, treating the two
rank-six rings at $60$ separately.
At $24$ the two-dimensional simple generates the six-dimensional
subcategory, and a three-dimensional simple times its dual must
contain another three-dimensional constituent, since the multiplicity
of the two is at most two. Thus the adjoint category has dimension
at least $6+9>12$. The quotient by the central $C_2$ has type
$(1^3,3)$ and its canonical central $C_3$ is preserved. The rank-five
ring at $60$ and that at $168$ are simple, so
\cite[Proposition~16.3]{R6} gives representation categories.

For the ring $(2,105)$ of \cite[Table~1]{R6} at $60$, the
subcategory of dimension ten has the ring of $\Rep(D_{10})$.
Write $T,T'$ for its twos and $U,U'=gU$ for the two fives.
In $\mathcal C(A_5,D_{10})$ the nonidentity double coset has
stabilizer of order two. Its two representations are self-dual
under inversion. Restriction gives $TU=T'U=U+U'$, and
\[
          U^2=1+T+T'+2(U+U').
\]
Indeed reciprocity gives the first three summands, and the
remaining multiplicities sum to four and are at most two by
\cite[Table~1]{R6}. Over the dimension character of the
subcategory, $U$ takes the values $5,-1$. The other two
characters with $g=1$ vanish on both fives, and at $g=-1$
one has $U=-U'=\pm1$. The codegrees are thus
$60,12,5,5,4,4$. The only nonunit induction label $A$
of dimension below $\sqrt{60}$ has dimension five and its
character agrees with dimension on that subcategory.
Since $FA$ contains the unit, it belongs to this
subcategory. Thus $S_{A,A}=d_A^2/60$ by induction. The subcategory
generated by $A$ is symmetric with trivial twist, hence Tannakian.
Its forgetting is restriction $\Rep(G)\to\Rep(K)$ onto its image
by the connected algebra description \cite[Lemma~3.5]{DMNO}.
Here $|G|\mid60$ by the dimension of local modules. In the
permutation representation on $G/K$ only $1,A$ occur, once each,
since all irreducibles have dimension at most $\sqrt{60}$ and
induction of the unit is multiplicity free. Thus the action is
doubly transitive of degree six and $5\mid |K|$. The image is
contained in the ten-dimensional subcategory, which has only two
lines. Hence $|K|=10$ and $|G|=60$. This Lagrangian subcategory
gives group-theoreticity \cite{LagDGNO}. The whole ring cannot be
a group representation ring. The subcategory of dimension ten
would give a normal subgroup of order six, whose characteristic
subgroup of order three would be normal as well. A quotient of
order twenty cannot have its irreducibles among $1^2,2^2,5^2$.

For the other ring $(3,141)$ at $60$, write $1,g,P,X,X',Z$
in order of increasing dimension, with $X'=gX$. Here $1,g,P$
span the subcategory of dimension six, with $P^2=1+g+P$.
The ring of $\mathcal C(A_5,S_3)$ has
\[
  PX=X+X',\qquad X^2=1+P+Z,\qquad XZ=X+X'+2Z .
\]
Indeed the two nonidentity double cosets correspond to the
orbits of sizes three and six on two-element subsets, with
stabilizers of orders two and one. Restriction gives the
formula for $PX$. With the base pair $\{1,2\}$ the first
orbit has representative $(13)(24)$, an involution acting
trivially on its stabilizer of order two, so both threes
are self-dual.
Then $X^2$ contains $1+P$ and must contain $Z$, since
otherwise the first five simples would be closed under products
and $24\nmid60$. The last product follows by reciprocity.
In particular the only proper nontrivial subcategory dimensions
are two and six.

On setting $g=1$, $P=2$, the three orbits of this subcategory
give a quotient of dimension three, spanned by $1,X,Z$.
Indeed multiplication by $(1+g+2P)/6$ projects onto this
quotient and has rank one on each orbit. Now
$(X-3)(X+2)(X-1)=0$. Thus two characters agree with
dimension on $1,g,P$ and have values $(-2,-2,1)$ and
$(1,1,-2)$ on $X,X',Z$. Their codegrees are $15,12$,
so their induction labels $A,B$ have dimensions $4,5$.
For later use the other nondimension codegrees are three
at $P=-1$ and four twice at $g=-1$.
Neither $FA$ nor $FB$ contains $Z$. Let $a,b$ count
their threes with multiplicity. By symmetry of $S$,
\[
     \frac{5-5b}{15}=S_{A,B}=S_{B,A}=\frac{4-2a}{12}.
\]
Hence $a=2b$, and $a,b\le1$ give $a=b=0$.
It follows that $S_{U,V}=d_Ud_V/60$ for all $U,V$ in
$\{A,B\}$. They centralize each other and themselves
and have trivial twist. The Tannakian subcategory they
generate has dimension dividing $60$ and at least
$1+4^2+5^2=42$, hence is Lagrangian. This proves
group-theoreticity here too.

At $36$ the four lines fix both fours. The adjoint subcategory
contains the lines and at least one four, hence has dimension
greater than $18$. A central $C_2$ gives a quotient of type
$(1^2,2^4)$. In this quotient every two is fixed by the line,
since its product with its dual has even dimension. The adjoint
subcategory contains both lines and a two. Its dimension is
$2\bmod4$, so it can only be six or eighteen. At six a component
without lines would have dimension six, impossible. Another
central $C_2$ is therefore forced and is unique. The quotient is
pointed of dimension nine. This proves group-theoreticity. The
possible subgroup dimensions in all the rows follow by closure
and divisibility, using the lower bound in Lemma~\ref{lem:gtsquare}.

\begin{lemma}\label{lem:weak24}
Neutral rank six and $N=24$ are impossible.
\end{lemma}
\begin{proof}
The rank-six ring has four lines, a two $P$ and a four $Q$.
The lines fix both, $P^2$ is the sum of the lines and $PQ=2Q$.
Hence $Q^2=\sum_g g+2P+2Q$, so the adjoint subcategory is full.
There is a central $\Rep(C_2)$, and its transport across $\mathcal M$
embeds on forgetting as well since no nonidentity central line
lies over the unit.

On either side the quotient has type $(1^4,2^2)$. The two twos
are exchanged by the deck involution since they come from $Q$.
There are three such integral rings in rank six. In the two rings
of $\Rep(D_{12})$ and $\Rep(\mathrm{Dic}_3)$ exactly one two
generates a rank-three subring. Indeed that two $P_0$ has
$P_0^2=1+g+P_0$ and the other is $hP_0$ for a line outside its
stabilizer. Hence the quotient must be the third ring. Its four
lines form the neutral component of a $C_3$-grading, with the
other components singletons $P_1,P_2$ satisfying
$P_i^2=2P_{3-i}$ and $P_1P_2=\sum_g g$.

The original exterior dimensions are $2\sqrt3,2\sqrt3$.
By Lemma~\ref{lem:transgrade}(2) the transported bimodule has
rank one or four with equal module dimensions. Its rank must be
divisible by three by part (1), a contradiction.
\end{proof}

At $b=6,N=12$ the same grading argument excludes the third
rank-six ring directly, since $3\nmid2$. We return to the
other two below.

\subsection{One exterior simple}\label{sec:oneweak}
Let $b=7$. The unique exterior simple $X$ has
\begin{equation}\label{eq:singleton}
 b_0X=Xb_0=d_{b_0}X,\qquad X^2=\sum_{b_0\in\Irr\cB}d_{b_0} b_0
\end{equation}
by dimensions and rigidity. At $N=7$ we obtain
$\operatorname{TY}(C_7)$, realized by \cite{TY}. At $24$ both
neutral rings have a faithful $C_2$-grading on three lines and
one three in degree zero and three twos in degree one. This
contradicts Lemma~\ref{lem:transgrade}(1).

At $60$ the neutral ring contains three lines $\langle g\rangle$,
a three $T$ and three self-dual fours $V_i$, with
$g V_i=V_{i+1}=V_i g^{-1}$ \cite[\S5]{R7}. Restrict right
module functoriality on $X$ to $\langle g\rangle$. This gives a
dominant tensor functor
\[
  \cB\longrightarrow
  \operatorname{Fun}_{\langle g\rangle}(\mathcal M,\mathcal M)
        \simeq\Rep(C_3).
\]
Indeed the rank-one module trivializes the pointed associator.
If the image were trivial, the right action of $g$ would be
isomorphic to the identity as a left $\cB$-module functor. In
detail, identify the underlying functor with the identity on
vector spaces. Its commutation maps with the left actions are
exactly the matrices representing the generator in the displayed
functor. Triviality would make all these matrices identities,
contradicting invertibility of the bimodule.
A character of dimension four at a generator of $C_3$ cannot
vanish, as a vanishing sum of third roots has length divisible by
three. The relation $gV_i=V_i g^{-1}$ forces the image of $g$
to be trivial. All $V_i$ thus have the same image. The coefficient
of the trivial character in the image of the regular element is
divisible by three, whereas dominance makes it $60/3=20$.

For the remaining dimensions we give the subgroup argument in full.
\[
\begin{array}{c|l|l}
 N&\text{type}& \text{possible }h,l\\\hline
 22&1^2,2^5&2,22\\
 39&1^3,3^4&3,39\\
 42&1^6,6&6,42\\
 48&1^4,2^2,6&6,12,48\\
 52&1^4,4^3&4,52\\
 55&1^5,5^2&5,55\\
 120&1^2,4^2,5^2,6&120\\
 360&1,5^2,8^2,9,10&360
\end{array}
\]
The third column follows from the lower bound on $h,l$,
the subrings and Lagrange divisibility. For the Frobenius groups
in the first, second, third, fifth and sixth rows every irreducible
of degree greater than one is faithful on the whole group, since
its kernel meets the prime-order Frobenius kernel trivially.
The subrings of a group representation ring are the quotient
rings in this sense. At $48$ a proper subcategory containing the
six is too large and the twos together with the lines have
dimension twelve.

The last two rows and the row at $48$ fail the square condition.
In the five Frobenius cases the only possible unequal orders
are the full order and the number of lines. The former gives
the full group as one subgroup and the latter is cyclic, since
its representation ring is pointed on a cyclic group. Their
intersection is cyclic nontrivial. Equal orders are ruled out
since $N$ is nonsquare. This excludes all rows once
group-theoreticity is verified.

At $22,39,55$ the adjoint category is full. Indeed the lines fix
the remaining objects and some noninvertible occurs in a product
with its dual. The number of lines is prime, so the quotient by
the forced central cyclic group is pointed. At $42$ use the
$pqr$ theorem \cite[Theorem~9.2]{ENOW}. At $52$ the same adjoint
argument gives a central $C_2$ with quotient of type $(1^2,2^6)$.
Its two lines lie in its adjoint subcategory, as at dimension
eighteen above. A proper adjoint dimension would divide $26$ and
be even and greater than two. Thus the second canonical $C_2$
gives a pointed quotient.

At $360$ the ring is simple and \cite[Proposition~16.3]{R6}
applies. At $120$ the ring is that of $S_5$. The center contains
a nontrivial Tannakian subcategory by the dimension theorem of
Burciu, Dong and Palcoux \cite[Theorem~17.1]{BDP} and \cite[Proposition~4.2]{ENOW}.
If its image generates $\cB$, forgetting is an equivalence on it
by dimension. If its image is trivial there is a nontrivial
grading, impossible since the adjoint ring of $\Rep(S_5)$ is full.
The only remaining image is the two lines. No nonunit simple of
the Tannakian subcategory can then forget to an object containing
the unit. Indeed every nonunit label in $I_{\cB}(1)$ has dimension
at least ten, the least nontrivial conjugacy class size of $S_5$.
Its unit multiplicity is one, and the other line has multiplicity
at most two since $\|I_{\cB}(g)\|^2=7$ by commutativity. Thus
the central subcategory embeds on forgetting and is $\Rep(C_2)$.
Its quotient has dimensions $1,3,3,4,5$, by the sign action on the
irreducibles of $S_5$. It is the representation category of a
nonabelian simple group by \cite[Proposition~16.3]{R6}.
Every tensor autoequivalence preserves its symmetry. Indeed the
two legs of any universal $R$-matrix of the group algebra span
normal commutative Hopf subalgebras. They are images of the
commutative function algebra by the hexagons, and are invariant
under conjugation since $R$ commutes with $g\otimes g$. Both
are therefore trivial. Equivariantization preserves this symmetry
and gives a group representation category, using the composite
fiber functor.

\begin{lemma}\label{lem:48neutral}
Every categorification of either neutral ring of dimension $48$
in the preceding table is group-theoretical.
\end{lemma}
\begin{proof}
Denote the six by $W$. It is fixed by the lines and the two twos
act on it by dimension. Thus $W^2$ contains the regular element of
the subcategory of dimension twelve and four copies of $W$. There
is a central $C_2$ by solvability. It either swaps the twos or fixes
both. The quotient $\mathcal A$ has respective types
\[
                    (1^2,2,3^2),\qquad(1^6,3^2),
\]
with the two threes exchanged by the deck involution.
In the first case the argument at dimension $24$ in
Section~\ref{sec:smallneutral} shows that the adjoint category is
full and the successive quotients of dimensions twelve and four
are canonical. They are preserved by the deck involution. More
explicitly, its transport to the first quotient preserves the
unique central $C_3$ there. Equivariantizing that subcategory
therefore gives an invariant central Tannakian subcategory of
dimension six in $\mathcal A$, with pointed quotient.

Consider the second case. The group of six lines acts transitively
on the two threes. Otherwise a three times its dual contains all
six lines and one three. A dual pair would require equal
multiplicities of the latter two. If both are self-dual, their
product has no line and each three can occur at most once by
reciprocity with the squares, which is insufficient. Thus each
three times its dual contains three lines and some threes.
The adjoint subcategory is preserved by the deck involution, so
it contains both threes and has dimension greater than twelve.
It is full. The next central group has order two or three.
At three the quotient is pointed, since the central lines fix
both threes. Its subgroup of order three is unique among the six
lines, and the lift is unique. At two the central line must
exchange the threes, since their dimensions are odd. The
quotient has type $(1^3,3)$, with the unique central $C_3$.
The central involution used here is unique, since it is central
in a group of order six. Thus in either case the deck action
preserves the successive central subcategories and the final
quotient is pointed. This proves the lemma.
\end{proof}

\subsection{Reconstruction and existence}

\emph{Six lines.}
Here $N=6$. The two exterior objects $X,Y$ have dimension $\sqrt3$.
The group of lines acts transitively on either side, with stabilizer
the unique subgroup $A$ of order three, by reciprocity in $XX^*$.
Both actions are the transposition off $A$. The product $XX^*$
is the sum of $A$ and $XY^*$ is the sum of the other coset.
Duality therefore determines the ring.

If $X^*=Y$ there is a faithful $C_4$-grading with components
$A,X,G\setminus A,Y$ in that order. The singleton trivializes the
associator on $A$. In
$\operatorname{BrPic}(\Vec_A)=O(A\oplus\widehat A)$
\cite[Corollary~1.2]{ENOHomotopy} every element has square one.
Indeed on the hyperbolic plane over $\F_3$ the isometries are
diagonal or antidiagonal with entries $u,u^{-1}$. Hence the
degree-two component is the regular bimodule. A representative
of its coset must act on $A$ by an inner automorphism, excluding
$S_3$.

For $C_6$ use $\operatorname{TY}(C_3)\boxtimes\Vec_{C_2}$, or
take pairs of matching parity in
$\operatorname{TY}(C_3)\boxtimes\Vec_{C_4}$ for the non-self-dual
choice. For $S_3$ use the crossed product of $\operatorname{TY}(C_3)$
by inversion, fixing the noninvertible. Inversion preserves the
symmetric bicharacter and acts coherently by relabeling in the
Tambara--Yamagami formulas \cite[Proposition~4.8]{GNN}.

\emph{Four lines.}
Here $N=12$. Write $1,g,h,gh$ for the lines, $g^2=1$ and
$h^2\in\{1,g\}$. Write $P,hP$ for the twos, with
$gP=P$ and $P^2=1+g+P$. Each neutral action matrix on the two
exterior objects $X,Y$ has all row and column sums equal to the
dimension of its label. Its eigenvalue on the difference is
therefore an integer of the same parity as the dimension.

Suppose first that $g$ fixes $X,Y$. The difference eigenvalue of
$P$ is then two, since $-1$ has the wrong parity. Thus $P$ acts
by $2I$ and $h$ must transpose $X,Y$ by indecomposability.
The subcategory $\mathcal A$ on $1,g,P$ acts on either side of $X$
by the dimension character. The four pieces
$\mathcal A,h\mathcal A,X,Y$ form a grading by a group of order
four. Indeed $XX^*$ is the regular element of $\mathcal A$ and
$XY^*$ its translate, by reciprocity. A singleton would give an
invertible rank-one $\mathcal A$-bimodule. But $\mathcal A$ is
group-theoretical, by solvability and the central $C_2$ with
pointed quotient of dimension three. In Lemma~\ref{lem:gtsquare}
the subgroup orders can only be $2,6$, whose product divided
by six is never an integral square.

Hence $g$ transposes the pair. It cannot be a square, so the lines
form $C_2^2$. Choose $h$ to fix the pair. Then $P,hP$ both act
by the all-ones matrix. The right actions are the same by duality.
This determines both rings, for either duality on $X,Y$, since
\begin{equation}\label{eq:oddproduct}
                     [UV:b_0]=[b_0 V^*:U]
                    \qquad(U,V\text{ exterior}).
\end{equation}
Use the inversion equivariantization of $\operatorname{TY}(C_6)$.
On the pointed part its ring is that of
$\Rep(C_6\rtimes C_2)=\Rep(S_3\times C_2)$, by the Fourier
identification with representations of the dual cyclic group.
The odd simple is fixed and has two lifts. The character line $g$
interchanges them and is a central boson. To change duality take
the product with $\Vec_{C_4}$, keep pairs of matching parity,
and take modules over $1+(g,2)$ with its central commutative
algebra structure. Here the second factor has its ordinary
symmetric structure. Tensoring by $(g,2)$ is free on simples, so
the free modules on orbit representatives give all the simples
by adjunction. With representatives at $0,1$ the odd products
acquire the factor $g$, reversing the duality choice.

\emph{Three lines.}
At $N=21$ write $a$ for a generator of the lines and $T,T^*$ for
the threes. The exterior has three objects of dimension $\sqrt7$.
The left and right actions of $a$ are free, since $7-3$ is not
divisible by three. Write the exterior objects $X_i=a^iX_0$ with
$i\in\Z/3$. The right action has the form $X_i a=X_{i+\epsilon}$
with $\epsilon=\pm1$. Both threes act on either side by the
all-ones matrix, since the lines fix each three. In particular
\[
                X_i X_j^*=a^{i-j}+T+T^* .
\]
We prove that $\epsilon=-1$. Then $X_i^*=X_{b+i}$ forces $b=0$
and gives the asserted ring.

The neutral category is an equivariantization of a pointed
category on $C_7$ by $C_3$, by the same argument as at $39$.
The action on the seven simples is nontrivial, since otherwise
all lifts would be invertible. Thus $\cB$ is Morita equivalent
to $\Vec_G^\omega$, with $G=C_7\rtimes C_3$ nonabelian. The
equivalence is given by the algebra on the subgroup
$H=C_3$ of the crossed product. Pass across the equivalence
in the whole graded category. Concretely one takes bimodules
over a connected separable algebra in the neutral component.
The resulting category $\mathcal D$ retains the grading, with
the indicated pointed neutral component, and one recovers the
original by taking bimodules over the subgroup algebra of $H$
with the chosen trivialization. This is the usual Morita
transport of extensions \cite[\S\S7.12--7.13]{EGNO}.

The new odd component is transitive under $G$ on each side.
For a simple $Y$ the stabilizers on the two sides are normal,
since the actions commute and are transitive. They are in
perfect duality. To see this, compare the two identifications
$uYv\to Y$ for elements in the stabilizers. The resulting
scalars form a bicharacter, by composing the identifications
on each side. If $v$ lies in its right radical, the isomorphism
$Yv\simeq Y$ extends to a left module isomorphism
$(-)v\simeq\mathrm{Id}$ by transport along all left translates.
Independence of the translate is precisely the radical condition.
Bimodule invertibility forces $v=1$. The other side is identical.
In particular the stabilizers are abelian. They cannot be trivial,
since then $\mathcal D$ would be pointed and its dual integral.
Thus both are $A=C_7$.

Choose $h$ generating $H$ and let $h$ act by the scalar $r$ of
order three on $A$. For some $\delta=\pm1$ one has $hY=Yh^\delta$.
The stabilizer pairing is preserved by simultaneous conjugation
by $h,h^\delta$, by transporting it along $hYh^{-\delta}\simeq Y$.
Thus $r^{1+\delta}=1$ and $\delta=-1$.
The $H$-bimodules on the odd orbit are indexed by the characters
of the stabilizer acting by $Y\mapsto hYh$. A projective
multiplier here can be trivialized since $H$ is cyclic.
A line over $H$ is the regular bimodule with right action twisted
by a character $\lambda$. Tensoring by it on the left multiplies
the stabilizer eigenvalue by $\lambda(h)^{-1}$ and on the right by
$\lambda(h)$. Indeed moving the left $h$ across the balanced product
uses the inverse right action, while the final right action is
twisted directly. This proves $\epsilon=-1$.

For existence start with $\Vec_{C_7}$. The matrices
\[
       \begin{pmatrix}2&0\\0&4\end{pmatrix},\qquad
       \begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
in its hyperbolic orthogonal group generate $S_3$.
They give an $S_3$-extension by \cite[Theorem~1.3]{ENOHomotopy}.
Indeed $H^3(S_3,\F_7^2)=0$ by averaging, and
$H^4(S_3,\C^\times)=0$ by restriction and transfer to the cyclic
Sylow subgroups. Over the subgroup of order three the components
are regular on one side, so the category is pointed with group
$C_7\rtimes C_3$. The off-diagonal matrices give rank-one
components. For example a generator of the pointed group
interchanging the two isotropic axes would have to preserve the
character axis under conjugation, which is impossible. The
component rank divides seven, so it is one.
Twist the graded associator to make its restriction to the
order-three complement trivial. Restriction of
$H^3(S_3,\C^\times)$ onto $H^3(C_3,\C^\times)$ is surjective,
since inversion acts by its square on $H^4(C_3,\Z)$ and restriction
after transfer is multiplication by two. Now take bimodules over
the complement. In the even part the identity coset gives three
lines and the other two double cosets give two threes. In the odd
part the one orbit of length three has cyclic stabilizer of order
three and gives three simples. Each has underlying dimension
$3\sqrt7$ before division by the algebra dimension. This realizes
the last row and completes the proof of Theorem~\ref{thm:weak}.%

\section{Integral categories with a grading}\label{sec:intgraded}
\begin{theorem}\label{thm:intgraded}
Exactly eighteen integral Grothendieck rings of rank eight admit
a nontrivial faithful grading. Five are pointed. For each
nonpointed ring the universal grading is $C_2$. Its neutral ring
and its exterior dimensions are as follows, with
$A=C_9$ or $C_3^2$ and inversion in the semidirect product.
\[
\begin{array}{clccr}
 D&\text{neutral ring as in}&\text{exterior dimensions}&
       \#\text{ rings}&\#\text{ commutative}\\ \hline
 20&\Rep(D_{10})&1,1,2,2&4&2\\
 24&\Rep(A_4)&1,1,1,3&2&1\\
 32&\Rep(D_{16})&4&1&1\\
 36&\Rep(A\rtimes C_2)&3,3&4&4\\
 48&\Rep(S_4)&2,2,4&2&2
\end{array}
\]
\end{theorem}
\subsection{Reduction by rank and dimension}
Take the universal grading. Write $\cB$ for its neutral category
and $b,N$ for the rank and dimension of $\cB$. Each component
containing a line is a translate of $\cB$. Each other component
expresses $N$ as a sum of squares at least four.

First suppose $\cB$ pointed. Each component is transitive under the
neutral lines, so a simple dimension $m$ in it satisfies $m^2\mid b$.
An exterior noninvertible is possible only at $b=4$, where it gives
a singleton and trivializes the pointed associator. To reach rank
eight in this case one needs four singletons, giving a group of
order five. Yet the Brauer--Picard group of the neutral category
has no element of order five. Indeed, for $C_4$ the split
orthogonal group embeds in $\mathrm{GL}_2(\Z/4)$, of order
$16\cdot6$. For $C_2^2$ the nine nonzero isotropic vectors in
the hyperbolic space identify with the rank-one binary two by
two matrices under the determinant form. Their maximal isotropic
planes are the three fixed-image and three fixed-kernel families,
so the action embeds into $(S_3\times S_3)\rtimes C_2$.
Thus a homomorphism from $C_5$ would give regular components
\cite[Corollary~1.2 and Theorem~1.3]{ENOHomotopy}. The pointed
answers are exactly the group rings on $C_8,C_4\times C_2,C_2^3,
D_8,Q_8$.

At $b=3$ the only remaining $N$ is six and every component is
regular as a one-sided module, impossible by rank. At $b=4$
one has $N=10,12$. The sole line-free sum of squares is
$12=4+4+4$, which leaves one place. Hence $b=4$ gives a single
regular exterior. At $b=5,6,7$ use the same lists of neutral
dimensions as in Section~\ref{sec:weak}, restoring the square $16$
at rank seven. The only exterior profiles are
\[
\begin{array}{cc|c|l}
 b&N&\text{component ranks}&\text{dimensions}\\\hline
5&24&3&2,2,4\\
6&18&2&3,3\\
6&36&1,1&6\,|\,6\\
6&72&2&6,6\\
7&16&1&4
\end{array}
\]
Indeed, $24$ is the only sum of three squares of integers at least
two in $5,8,14,20,21,24,60$, as seen by subtracting the largest
square. None is a square. Among the six-object dimensions, a prime
$3\bmod4$ to odd exponent eliminates $6,12,24,60,168$ for two
squares. At $36$ only separate singleton components work.

\subsection{Two neutral rings with four lines}
Both dimensions $36,72$ in the last reduction are impossible.
At $36$ the neutral ring has type $(1^4,4^2)$ and line group
$C_4$. This neutral category is group-theoretical by
Section~\ref{sec:smallneutral}.
The proof of Lemma~\ref{lem:gtsquare} applies to a singleton of
any grading, with the same subgroup options $4,36$. Both orders
four are too small for a single double coset. With unequal orders
the intersection is cyclic of order four. With both orders $36$
a twisted group algebra of that order would be a matrix algebra
of size six. The group has a quotient $C_4$ from the lines and
hence a cyclic subgroup of order four. Restriction of its twisted
regular representation to that subgroup is nine copies of the
regular representation up to trivialization. Each multiplicity
would be divisible by six, a contradiction.

At $72$ the neutral ring is that of
$\Rep(C_3^2\rtimes Q_8)$, of type $(1^4,2,8)$. The eight is fixed
by the lines, acted on by the two by dimension, and generates
the full ring through its square. The quotient by a central $C_2$
has type $(1^4,4^2)$, since the two splits into lines and the
eight into fours. The successive central subcategories in the
dimension-$36$ argument give a central Tannakian subcategory of
dimension four in this quotient. It is carried by precisely the
four lines, since a group of order four is abelian. It is therefore
invariant under the deck involution by uniqueness of the lifts.
Thus the dimension-$72$ category is group-theoretical too.

The subgroup options for either presentation are $8,72$, since
the eight alone contributes $64$ to the dimension and generates.
Two orders eight give only powers of two as simple dimensions
between the two modules, by the double coset formula. Here
projective degrees of a two-group are powers of two, by passing
to a central extension by a cyclic two-group.
If one order is $72$, the full group $G$ has a quotient of
order eight corresponding to the subcategory on $1^4,2$.
Its kernel $A$ has order nine. Every nontrivial character of $A$
occurs in the restriction of the single eight. Hence the group
of order eight acts regularly on them. It follows that $A=C_3^2$,
and that a Sylow two-group is $Q_8$. Indeed each involution
has to act by $-I$ and the quotient is nonabelian.

Every projective multiplier on $Q_8$ is trivial up to rescaling.
For lifts $R,S$ of its two generators rescale $R$ to have
$SRS^{-1}=R^{-1}$, then $S$ to have $S^2=R^2$. This gives
$R^4=1$. Thus for subgroup orders $8,72$ the intersection
already gives five simples. For two full orders consider a
multiplier on $G$. On $A$ its alternating form is zero or
nondegenerate. In the first case the multiplier is trivial since
its restrictions to both Sylow groups are trivial, by transfer.
In the second case the twisted algebra on $A$ is $M_3(\C)$.
Each homogeneous part of the twisted algebra over $G/A$ has
an invertible generator commuting with this matrix algebra,
by innerness of matrix algebra automorphisms. These generators
multiply up to a multiplier on $Q_8$, which is trivial as just
proved. Again there are five simples. None of these choices gives
two sixes.

\subsection{A line in the other component}
We recall a consequence of the extension theorem that will also
be useful for irrational dimension. Suppose a $C_2$-extension of
$\cB$ exists. Its invertible bimodule acts on the center.
If an invertible $z\in Z(\cB)$ is fixed up to isomorphism by this
action, one may insert $Fz$ in every odd--odd product, keeping
the other products. Indeed the normalized two-cochain with sole
nonidentity value $z$ at the pair of nontrivial degrees is a
two-cocycle. It modifies the product equivalences and the last
obstruction lies in $H^4(C_2,\C^\times)=0$
\cite[Theorem~1.3]{ENOHomotopy}. We call this the odd-product
modification.

At neutral rank four take an exterior line $t$. The ring is
determined by its neutral part, conjugation by $t$, and $t^2$.
For $A_4$ there is a single noninvertible. Conjugation acts on
$C_3$ by identity or inversion. In the first case we can arrange
$t^2=1$ by changing $t$, and in the second $t^2$ is a fixed line,
hence one. Take the direct product or the crossed product by
conjugation by a transposition in $S_4$.

For $D_{10}$ the choices are identity or exchange of the two
twos, independently of $t^2=1,g$ for the sign line $g$. They
give distinct rings by commutativity and the line group.
To realize the exchange, present $D_{10}$ by a rotation $a$
and a reflection $b$. Pull back along $a\mapsto a^2,b\mapsto b$.
Its square is conjugation by $b$ and the automorphism fixes $b$,
so the isomorphism to the identity given by $b$ satisfies the
action coherence. Use the crossed product. In both actions the
symmetric lift of $g$ is fixed, so the odd-product modification
realizes the other square.

\subsection{The components of ranks two and three}
At $N=18$ write $P_a$ for the two indexed by the pair $\{\pm a\}$
of nonzero characters of $A$. Every neutral matrix on the exterior
has row and column sums equal to its dimension. The difference
line thus carries an integral character, with even values at the
twos. The dimension character cannot occur twice by
indecomposability. A nonidentity element of $A$ has some
character value a primitive third root, giving a two with value
$-1$. The difference character is therefore evaluation at a
reflection. The sign line exchanges the exterior objects and
each two acts by the all-ones matrix. Right actions agree by
duality. Either duality determines all products by
\eqref{eq:oddproduct}. Use the inversion equivariantization of
$\TY(\widehat A)$ for a nondegenerate symmetric bicharacter,
and its modification by the character line. The inequivalent
neutral rings are distinguished by whether a two generates the
whole neutral ring.

At $N=24$ write $X,Y,Z$ for the exterior of dimensions $2,2,4$
and $g,P$ for the neutral sign and two. If $g$ fixes $X$, then
$XX^*=1+g+P$ and likewise for $Y$. The matrix of $P$ is symmetric,
has diagonal one at $X,Y$, and so $PX=X+Y$. But $XY^*$ then
contains $P$ once, no line and no way to fill the remaining two
dimensions. Hence $g$ exchanges $X,Y$. It follows that $XX^*=1+B$
with $B$ a self-dual three, leaving only the $S_4$ neutral ring.
Write $B'=gB$. From $gP=P$, $[PX:X]=0$ and the two dimensions we
get $PX=PY=Z$, and reciprocity gives $PZ=X+Y+Z$. Also
\[
             BX=X+Z,\qquad BY=Y+Z,\qquad BZ=X+Y+2Z .
\]
Indeed $[BX:X]=1$ and $XY^*=g+B'$ since $Y=gX$.
All these matrices commute with interchanging $X,Y$, so the
right action agrees with the left for either duality.
Both choices occur. Use $\TY(C_2^2)$ with its nondegenerate
alternating bicharacter, invariant under $\mathrm{GL}_2(\F_2)=S_3$.
Relabeling gives a strict action in the usual skeletal formulas.
Its equivariantization has even part
$\Rep(\widehat{C_2^2}\rtimes S_3)=\Rep(S_4)$.
The odd simple has a trivial equivariant structure and its lifts
are indexed by the irreducibles of $S_3$. The modification by the
central sign line exchanges the two possible dualities.

\subsection{A symmetric pairing in dimension sixteen}\label{sec:hopf16}
At neutral rank seven we have $N=16$. The singleton $X$ gives a
fiber functor on $\cB$, hence $\cB\simeq\Rep H$ with $H$ a
semisimple Hopf algebra of dimension sixteen. Since $\mathcal M$
is invertible, its one-sided dual has the same ring up to opposite.
This dual is the category of comodules of $H$, up to convention.
The four rank-seven rings of dimension sixteen each have four
lines. Thus both $H$ and $H^*$ have exactly four grouplikes.
By Kashina's classification \cite[Theorem~1.2 and Table~1, No.~16]{Kashina}
this leaves $H_{C:\sigma_1}$, with ring that of $\Rep(D_{16})$.
Formula~\eqref{eq:singleton} forces all the remaining products.

To prove existence we exhibit the symmetry needed for the
Davydov--Runkel construction. This step matters because an abstract
self-duality alone does not specify a symmetric Hopf isomorphism.
Write $\omega=\exp(\pi i/4)$, $\mathrm i=\omega^2$,
$\lambda^2=\omega$ and use
\[
 (p,q)(r,s)=(p+(-1)^q r,q+s),\qquad
       p,r\in\Z/4,\quad q,s\in\Z/2
\]
on the group of order eight. In Kashina's function algebra
presentation \cite[\S3, Case C]{Kashina} take the point masses
$e_{p,q}$ and an element $t$ with
\begin{align*}
 te_{p,q}&=e_{-p+q,q}t,\qquad t^2=\sum_{p,q}\omega^q e_{p,q},\\
 \Delta t&=\sum_{p,q,r,s}\mathrm i^{-qr}e_{p,q}t\otimes e_{r,s}t .
\end{align*}
The point masses have the ordinary function coproduct.
Exponents $q,s$ in scalar expressions use representatives zero and
one. Define $U,V\in H^*$ on $e_{p,q}t^j$, $j=0,1$, by
\[
 U(e_{p,q}t^j)=\delta_{p,1}\delta_{q,0}\omega^j,\qquad
 V(e_{p,q}t^j)=\delta_{p,0}\delta_{q,1}.
\]
The convolution products have
\[
  (U^aV^b)(e_{p,q}t^j)=
   \delta_{p,a\bmod4}\delta_{q,b}\,\omega^{aj}
    \qquad (0\le a<8,\ 0\le b<2).
\]
These sixteen elements form a basis and
$U^8=V^2=1$, $VUV=U^{-1}$. With $E_\pm=(1\pm U^4)/2$,
duality with multiplication gives
\[
  \Delta U=E_+U\otimes U+E_-U\otimes U^{-1},\qquad
  \Delta V=E_+V\otimes V+E_-V\otimes UV .
\]
Here the first power $t^j$ selects the summand by $j=0,1$.

Define $\Gamma:H^*\to H$ by
\[
        U\longmapsto u=\sum_{p,q}\mathrm i^p\omega^{-q} e_{p,q},
 \qquad V\longmapsto v=\sum_{p,q}\mathrm i^{-p}\lambda^q e_{p,q}t .
\]
The eight values of $u$ are distinct, and $v$ is an invertible
function times $t$. The relation for $te_{p,q}$ gives
$v^2=1$ and $vuv=u^{-1}$. For the coproducts,
$u^4(p,q)=(-1)^q$ and
$u((p,q)(r,s))=u(p,q)u(r,s)^{(-1)^q}$. Writing
$w(p,q)=\mathrm i^{-p}\lambda^q$, one has
\[
 w((p,q)(r,s))\,\mathrm i^{-qr}
       =w(p,q)w(r,s)u(r,s)^q
\]
because $\lambda^2=\omega$. These are precisely the two coproduct
identities, proving that $\Gamma$ is a Hopf isomorphism. Finally
\[
 (U^aV^b)\bigl(\Gamma(U^cV^d)\bigr)
       =\mathrm i^{ac}\omega^{-ad-bc}\lambda^{bd}.
\]
This symmetric formula follows by evaluating $u^c v^d$ on the
single supported point $(a\bmod4,b)$, retaining the factor
$\omega^{ad}$ from evaluation on $t^d$.

The antipode squares to one and the distinguished grouplike is
trivial by semisimplicity. A nonzero cointegral $\ell$ can be
rescaled so that $\ell(\Gamma(\ell))=1$, since $\Gamma(\ell)$
is a nonzero integral and the integral--cointegral pairing is
nonzero. These are the hypotheses of \cite[Theorem~2.5 and
Remark~2.6(v)]{DavydovRunkel} in vector spaces. The resulting
rigid category is semisimple with even part $\Rep H$, odd part
$\Vec$, and square of the odd simple the regular representation.
This proves existence and completes Theorem~\ref{thm:intgraded}.%

\section{Gradings in irrational dimension}\label{sec:irrgraded}
Write $\mathcal P_j=\Ad(\SU(2)_j)$, with the even labels
$0,2,\ldots$ and the usual truncated tensor product. Write
$\mathcal E$ for the even part of $E_8$ and $\mathcal H_1$ for the
four-object Haagerup category. A near-group ring $G+m$ has basis
$G,X$, with $gX=Xg=X$ and
$X^2=\sum_{g\in G}g+mX$. We always specify the group even if $m=|G|$.

\begin{lemma}\label{lem:corner}
In a grading with commutative neutral ring the complex left
module of any one homogeneous component is multiplicity free.
\end{lemma}
\begin{proof}
Let $A$ be the complexified fusion ring with its orthonormal simple
basis. Let $p$ run through the primitive idempotents of the neutral
algebra. They are self-adjoint. For a nonzero $x\in pA_s$ one
has $xx^*=\lambda p$, $\lambda>0$, by the unit trace. Taking
$x\in pA_sq$ for some primitive $q$, we also have $x^*x=\lambda q$.
Now $x^*y$ lies in $qA_1$ for every $y\in pA_s$, and
$y=\lambda^{-1}x(x^*y)$. This proves the assertion.
\end{proof}

\subsection{Component sizes}
Use the universal grading and suppose it is nontrivial. Let the
neutral category $\cB$ have rank $b$ and dimension $N$. Put
$M_Z(i,j)=[Zi:j]$ on a component. We have
$M_{Z^*}=M_Z^{\mathsf T}$. There is a positive simultaneous
dimension vector, uniquely determined by $\sum_i d_i^2=N$,
since $ji^*$ contains a neutral simple taking $i$ to $j$.
All conjugates of the dimension character occur in this action.
In particular each component has at least two simples, since
$N$ is irrational. Thus $2\le b\le6$.

At rank two the neutral ring is Fibonacci. The matrix of its
nontrivial simple is a disjoint union of
$P=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$
by the equation $P^2=1+P$. Indecomposability leaves one pair,
and normalization supplies a line in each degree. Conjugation
fixes the Fibonacci generator. The two answers are
$\Fib\boxtimes\Vec_{C_4}$ and $\Fib\boxtimes\Vec_{C_2^2}$.

At $b=3$ the field algebra of $\mathcal P_5$ cannot act on
a space of rational dimension eight. For the half-$E_6$ rules
$C_2+2$, the two line-invariant characters have eigenvalues
$1\pm\sqrt3$ at the noninvertible. A two-object component would
need a symmetric integral matrix of trace two and determinant
$-2$, impossible since the off-diagonal square would be two
or three. By Lemma~\ref{lem:corner} the remaining five places
cannot be filled.

At $b=4$ a grading of order three would have two exterior pairs.
The two-object calculation of \cite[Lemma~6.1]{R6} applies to
each separately. It uses only the neutral category and its action
on the pair. For $\Fib\boxtimes\Vec_{C_2},\Fib^{\boxtimes2}$ and
$\mathcal P_6$, respectively, the two dimensions $x,rx$ are given by
\[
      (x,r)=(\sqrt2,\phi),\quad(\sqrt{2+\phi},\phi),\quad
                       (\sqrt2,1+\sqrt2).
\]
In the first two cases $x^2$ must be a sum of $x,rx$ in the other
pair, whereas $x\notin\Q(r)$, using the norm five in the second.
In the third case the same equation requires
$\sqrt2=a+b(1+\sqrt2)$ with $a,b\ge0$ integers.
Consequently for $b=4,5,6$ we need only consider $C_2$.

\subsection{Four neutral and four odd simples}
Here the odd action is isomorphic over $\C$ to the regular one
by Lemma~\ref{lem:corner}. If it is regular in the simple basis,
there is an odd line by normalization. Conversely any odd line
gives such a basis.

\begin{lemma}\label{lem:rankfouractions}
The only possible nonregular odd actions are the following and
one more action over $2D2$ excluded in
Lemma~\ref{lem:nosmall2d2}.
\begin{enumerate}
\item Over $\mathcal E$ write the basis as $1,f,p,fp$, where
$f^2=1+f$ and $p^2=1+(1+f)p$. There are two Fibonacci pairs,
and on them $p$ acts by
$\left(\begin{smallmatrix}1&f\\f&f\end{smallmatrix}\right)$,
with $f$ interpreted as $P$.
\item Over $C_3+m$ let $P_0$ denote a fixed point and $Q_i$ a
three-cycle, $i\in\Z/3$. The action is
\begin{equation}\label{eq:near-four}
 XP_0=aP_0+b_0\sum_i Q_i,\qquad XQ_i=b_0P_0+c\sum_j Q_j.
\end{equation}
The possibilities for $(m,a,b_0,c)$ are
$(3,0,1,1),(6,0,1,2),(6,3,2,1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the ten entries of irrational dimension in
\cite[Table~1]{R4}. In a Fibonacci product,
the other generator commutes with $P$ on each of two pairs.
An involutive line must exchange the pairs. For a second
Fibonacci generator each vertex has one partner, and one of
the two vertices in each pair has a loop. Connectedness forces
the matchings to make a square. On every edge the dimension
increases by $\phi$ towards the loop. Alternating high and low
vertices around the square would give two different matchings
between the same two levels. With the lower vertices first the
off-diagonal blocks of the two matrices would then be the identity
and a swap, and the matrices would not commute. Thus the levels
are $0,1,2,1$ up to a shift, the regular action.

Here are the two remaining cases with no lines except the unit
and no Fibonacci class. For $\mathcal P_7$ take label six and for
$\mathcal H_1$ the simple of dimension $(1+\sqrt{13})/2$.
Each generates its ring. Their characteristic polynomials are
\[
       (t-1)(t^3-3t-1),\qquad t(t-1)(t^2-t-3).
\]
The symmetric matrices have trace $1,2$, squared norm $7,8$
and cubic trace $4,11$, respectively. Connectedness gives a tree
of three simple edges with respectively one or two loops at
distinct vertices. In both cases a nonzero matching term in
the determinant or a principal minor is needed. More explicitly,
the sum of the ordinary degrees of the looped vertices is
$(\Tr M^3-\Tr M)/3=1,3$. The first determinant is one, forcing a
path and an end loop. The second graph must be a path, since two
degrees in a star cannot sum to three. A zero determinant puts the
two loops at adjacent vertices. These are exactly the regular
graphs.

For $\mathcal E$ every block commuting with $P$ has the form
$uI+vP$, $u,v\ge0$. Thus $p$ is a symmetric two by two matrix
over $\Z[f]$ with trace $1+f$ and determinant $-1$ by the regular
character. Its diagonal is $0,1+f$ or $1,f$ up to exchange.
The off-diagonal is respectively $1$ or $f$. Over $C_3+m$
the action of the lines has the asserted orbit sizes. The matrix
of $X$ is constant on each orbit rectangle. The two equations
$a+3c=m$, $ac-b_0^2=-1$ give the displayed cases and the regular
one with $c=0$.

The last three rings have basis $1,g,r,s=gr$, with $g^2=1$ and
\begin{equation}\label{eq:three-pairs}
            r^2=h+j(r+s),\qquad
 (h,j)=(1,1),(g,1),(1,2)
\end{equation}
for $\mathcal P_6,S',2D2$ in that order. There are two $g$-pairs.
On their sums $r$ has a symmetric matrix
$\left(\begin{smallmatrix}u&v\\v&2j-u\end{smallmatrix}\right)$
with $(u-j)^2+v^2=j^2+1$. Thus it is the regular matrix
with $u=0,v=1$ up to exchange, or $j=2,u=1,v=2$.
In the first case a minimal odd $Y$ has $YY^*=1$, so is a line.
In the second, exactly one of $r,s$ occurs in $YY^*$ with
multiplicity one.
\end{proof}

For $\mathcal E$ the two smaller vertices of the Fibonacci
pairs have squares of dimensions $1+d_p,1+\phi d_p$ by
reciprocity. The four dimensions are distinct. Thus duality is
trivial, the two actions agree and reciprocity fixes every odd
product. The $E_8$ fusion category, graded by parity with
neutral part $\mathcal E$, realizes this rule \cite[\S3]{EdieBP}.
Its index graph has no second line, as can also be seen by the
Perron weights of $E_8$.%

\subsection{A relative center obstruction for 2D2}
We give the details because recognizing a principal graph by
its name would require a uniqueness theorem over $\C$. The
following argument uses only one odd vertex and the neutral
indicators.

\begin{lemma}\label{lem:twodsigns}
For a positive conjugate of a $2D2$ categorification the three
indicators at $g,r,s$ are $-1,1,1$.
\end{lemma}
\begin{proof}
There is a positive conjugate by \cite[Lemma~3.4]{R6}. For the
quadratic character of conductor five take the differences of
the two conjugates of $1/N$ and of $\sum d_i\nu_2(i)/N$,
respectively. Here $N=20+8\sqrt5$, $d_r=d_s=2+\sqrt5$. The
differences are
\[
       -\frac1{\sqrt5},\qquad
       \frac{-1-\nu_2(g)+(\nu_2(r)+\nu_2(s))/2}{\sqrt5}.
\]
By \cite[Lemma~5.2]{R6}, for sufficiently small real $t$ the
absolute value of the first plus $t$ times the second is at most
$(1-t)/\sqrt5$. The two signs of $t$ force the second difference
to be $1/\sqrt5$. This gives all three signs.
\end{proof}

We use the relative center with respect to a pointed subcategory
$\mathcal L$. Its objects carry coherent crossings with the lines
of $\mathcal L$. We use crossings $c_u:uZ\longrightarrow Zu$.
If $\mathcal L$ is cyclic and $Z$ is a simple commuting up to
isomorphism with its generator, $Z$ has a lift. Indeed choose
the crossing with the generator. The compatibility with the
relation of order $n$ is one scalar equation solved by an
$n$-th root. The other crossings are its iterates. Equivalently
this is the vanishing of $H^2(C_n,\C^\times)$ for the conjugation
action. Its group law is coherent even for a nontrivial pointed
associator, as the scalar in comparing three line products cancels
against its inverse in conjugation. Two lifts differ by a character.
Characters give central lines in the relative center, supported
on the unit.

\begin{lemma}\label{lem:crosssign}
Let $g$ be an involutive line in a pivotal category. If $Z$
admits a self-dual simple lift to the relative center for
$\langle g\rangle$ and $Z$ is simple downstairs, then
\[
                 \nu_2(gZ)=\nu_2(g)\nu_2(Z).
\]
\end{lemma}
\begin{proof}
Choose self-dualities $p:g\to g^*$ and $q:Z\to Z^*$, taking
$q$ in the relative center. For a relative crossing the dual
of $c_u$ is the crossing of $u^*$ with the dual lift $Z^*$.
Indeed moving the two cups across the crossing uses successively
naturality at $\operatorname{ev}_u$ and the defining equation
for evaluation of the dual lift. Explicitly the latter equation is
\[
 (\operatorname{ev}_Z\otimes u)(Z^*\otimes c_u)
       (c^{Z^*}_u\otimes Z)=u\otimes\operatorname{ev}_Z.
\]
Combining with the same cap equation on $u^*u$ gives
$c_g^*(p\otimes q)=(q\otimes p)c_g$. Thus the pivotal transpose
of the self-duality $(q\otimes p)c_g$ on $gZ$ is itself times
the product of the two signs.
\end{proof}

\begin{lemma}\label{lem:nosmall2d2}
The nonregular four-object action over $2D2$ cannot be an odd
component. Also an odd line $t$ with $t^2=g$ cannot fix $r$ by
conjugation.
\end{lemma}
\begin{proof}
Transport the neutral category to the positive conjugate in
Lemma~\ref{lem:twodsigns}. In the nonregular case, left and right
multiplication by $g$ give the same permutation. Indeed $g$
exchanges the two members of each pair, and the ratio of the
two distinct weights is $\phi$. Choose a minimal vertex $Y$.
Then $YY^*=1+r$ after interchanging $r,s$ if necessary. Lift $Y$
to the relative center for $\langle g\rangle$. The product of
this lift with its dual is self-dual, contains the unit and
has just one other simple, over $r$. Thus the lift of $r$ is
self-dual, contradicting Lemma~\ref{lem:crosssign}. Here $Y$
is isomorphic to its double dual by semisimplicity and rigidity,
and the same holds for its simple lift.

Now let $t^2=g$ and suppose $tr=rt$ in the ring. Take relative
lifts with respect to $\langle t\rangle$ and write $z$ for a
generator of the character lines of order four. Choose a lift
$G$ of $g$ with $G^2=1$. To see that this is possible, restrict
any lift to $\langle g\rangle$. Both lifts of $g$ there square
to one. In a skeletal model of the pointed category of order two
with normalized associator $\omega(g,g,g)=\delta=\pm1$, the
crossing scalar $u$ has $u^2=\delta$, and the square has crossing
$\delta u^2=1$. Thus the original square is an even power of $z$,
removable by a character.

Choose a lift $R$ of $r$. Write $R^*=z^a R$. Then $a$ is odd,
as otherwise restriction to $\langle g\rangle$ contradicts
Lemma~\ref{lem:crosssign}. The crossing of the underlying $g$
with $R$ is a morphism of relative lifts $GR\to RG$. This follows
by naturality of the crossings of $R$ at the morphisms
$ug\to gu$ defining $G$, for $u\in\langle t\rangle$. Put
$S_0=GR$, so $S_0^*=z^a S_0$. Write
\[
            R^2=z^{-a}+(z^i+z^j)R+(z^k+z^l)S_0 .
\]
Duality and $R^{*2}=z^{2a}R^2$ give $i+j=k+l=-a\bmod4$.
Indeed the two pairs are invariant under $b\mapsto-a-b$,
which has no fixed point. In particular the two characters
in each pair are different.

Choose the lifts $G^u,G^uR$ for $u=0,1$ and homogeneous bases
of the fusion spaces of the neutral category by decomposing
with respect to $z$. A vertex $U V\to W$ has charge $b$ if its
lift has output $z^b\widetilde W$. Write $e_U=0,1$ for a line
or a nonline respectively. Give the vertex the corrected charge
\[
            2b+a(e_U+e_V-e_W)\pmod 8 .
\]
It is zero at each one-dimensional vertex. The remaining spaces
are two-dimensional. In the notation $G^uR,G^vR\to G^wR$ their
charges are $\pm A$ or $\pm B$ according as $u+v+w$ is even
or odd, where $A=2i+a$, $B=2k+a$ are both odd.
The correction telescopes under composition. A nonzero entry
of any associator therefore has total weight $(p,q)$ satisfying
\[
       pA+qB=0\bmod 8,\qquad
       p,q\in 2\Z,\qquad |p|+|q|\le4.
\]
Here we have replaced $\pm A,\pm B$ by signed coordinate vectors
and subtracted the two path weights. For the parity assertion,
the four vertices of an associator coefficient use each of its
six edges twice. The parity of the number of nonline incidences
counts precisely the two-dimensional vertices modulo two. The
parity of the sum of the $G$ exponents counts the second type
among these, since at a thin vertex the exponent sum is even.

No nonzero axis weight is possible. Of the two diagonals
$(2,2),(2,-2)$ at most one and its opposite are possible, since
$4A\ne0\bmod 8$. It follows that a one-dimensional torus of
changes of basis fixes the associator. Indeed, assign
$\lambda^{\pm1}$ on the first type and $\lambda^{\pm1}$ or
$\lambda^{\mp1}$ on the second, killing the allowed diagonal,
and fix the thin vertices. In a skeletal realization these
matrices give tensorators of the identity functor, since the
tensor-functor equations say exactly that the two path actions
intertwine the associators. Their projective eigenvalue ratios
on $\Hom(r^2,r)$ take infinitely many values. Monoidal natural
isomorphisms can change the matrix there only by a scalar, in
contradiction to tensor-functor rigidity \cite[Theorem~2.31]{ENO}.
\end{proof}
\subsection{Extensions containing an odd line}
\begin{liinput}[Inversion on $C_3+6$, {\cite[Example~6.23]{LI}}]
\label{li:inversion}
There exists a unitary near-group category on $C_3$ of multiplicity
six with a strict action of $C_2$ fixing the noninvertible
simple and sending $\alpha_i$ to $\alpha_{-i}$ on the lines.
In the model of \cite[Theorem~10.19 and Example~13.10]{IzumiNear}
at $(x,y)=(\sqrt{\sqrt3/24},0)$ the involution is induced by
$S_i\mapsto S_{-i}$ and
$T_i(\xi)\mapsto T_{-i}(M\xi)$ on the Cuntz generators,
where $M=2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
\end{liinput}

\begin{proposition}\label{prop:irrregular}
For irrational $D$ there are twenty rings with an invertible
object of nonidentity universal degree. Two have neutral rank
two. For the others, if $t$ is an odd line, the following table
is a complete parametrization.
\[
\begin{array}{lcll}
  \cB&\text{number}&\Ad(t)&t^2\\\hline
  \Fib\boxtimes\Fib&2&\text{identity or exchange}&1\\
  \mathcal P_7,\ \mathcal H_1,\ \mathcal E&1\ \text{each}
          &\text{identity}&1\\
  \mathcal P_6,\ S'&4\ \text{each}&\text{identity or exchange }r,s&1\text{ or }g\\
  2D2&2&\text{identity, exchange }r,s&1,g\ \text{respectively}\\
  C_3+3&1&\text{identity}&1\\
  C_3+6&2&\text{identity or inversion on }C_3&1
\end{array}
\]
\end{proposition}
\begin{proof}
Only $b=2,4$ are possible. In rank four the Fibonacci product
with a line group has an invariant Fibonacci factor, and the
four lines act by translations on its four copies. This is
the case of neutral rank two. All the neutral rings in the
table are generated by the constituents of products $YY^*$
within them, so the displayed gradings are universal.
Conjugation by $t$ acts on the basis and $t^2$ is a fixed
line. In the $C_3$ case this square can be normalized to the
unit by changing $t$ if needed. In \eqref{eq:three-pairs}
neither the action nor the square changes upon replacing $t$
by $gt$. Dimensions distinguish the nonunit basis elements
of $\mathcal P_7,\mathcal H_1,\mathcal E$.

If $t^2=1$, conjugation gives a coherent $C_2$-action,
including when the pointed associator is nontrivial.
Inversion for $C_3+3$ would give an equivariantization of rank
five with dimensions $1,1,2,d,d$, $d=(3+\sqrt{21})/2$.
The flip for $2D2$ with this square gives rank five with
four lines and a simple of dimension $2(2+\sqrt5)$.
Neither is in \cite[Table~1]{R5}. For the other exclusion at
$2D2$ use Lemma~\ref{lem:nosmall2d2}.

Products give the identity action with trivial square.
For the two Fibonacci factors take the crossed product by
interchange. For $C_3+6$ take the crossed product by the
strict involution of Lemma~\ref{li:inversion}.
For $\mathcal P_6$ the flip is tensorial
\cite[Lemma~4.10]{EdieBP}. Its square comparison is coherent
since the tensor automorphism group of the identity is trivial
by the fusion rules. The line $g$ lifts to the center by the
braiding.

Here is a construction of the corresponding two features for
$S'$. Take a unitary near-group category for $C_4+4$, with
generator $u$ of the lines. Its four lines have unique central
lifts, with self-braidings $q(u^i)=\zeta^{i^2}$ for a primitive
fourth root $\zeta$ by the near-group half-braiding formula
\cite[\S4, (4.49)]{EvansGannon},
\cite[Theorem~13.4 and Corollary~13.5]{IzumiNear}.
The square $u^2$ is a central boson. Take modules for
$1+u^2$. The lines give two free orbits, and the free image
of the single nonline splits into two distinct simples.
Indeed its endomorphisms are the twisted group algebra of
$C_2$ by adjunction, and changing the sign on the second
algebra summand exchanges the two minimal idempotents.
Their common dimension is $1+\sqrt2$. The central lift of
$u$ has trivial double braiding with $u^2$, so descends to
a central lift of the remaining line $g$ with self-braiding
$\zeta$. Concretely the crossings with free modules are
induced from the old ones and commute with the additional
maps through $u^2$ by that double braiding condition.
Thus the pointed associator on $g$ is nontrivial by the
order-two hexagon. The rank-four list leaves $S'$.
Indeed in $\mathcal P_6$ the multiplicity-one constituents
$r,s$ of $r^2$ and $g$ of $r^3$ have positive second indicator
in a positive model. A form on $r$ induces a form of sign
$\nu_2(r)^j$ on $r^j$, and a constituent of odd multiplicity
must have that same sign. The algebra sign change above
is a coherent order-two tensor action giving the flip.

For either $\mathcal P_6$ or $S'$ the central lift of $g$ is
unique since the universal grading is trivial. It is therefore
fixed by the action. Apply the odd-product modification of
Section~\ref{sec:intgraded} to the product and the crossed
product, obtaining both squares for both actions.

It remains to realize the flip with $t^2=g$ over $2D2$.
We describe the construction, as an order-two action on
the neutral category would give the wrong square.
Use the factor model for the extension of the $C_4$
generalized Haagerup category in
\cite[\S3 and Theorem~4.1]{GISGraded}. In the notation there,
with an honest action $\alpha$ of $C_4$, we have
\[
 \begin{gathered}
 \beta\alpha_j=\alpha_j\beta,\qquad
 \beta\rho=\Ad(u)\alpha_1\rho\beta,\\
 \beta^2=\Ad(v)\alpha_{1+z},\quad z=0\text{ or }2,\qquad
 \alpha_2(u)=-u,\quad\alpha_2(v)=-v .
 \end{gathered}
\]
The last two signs follow from the character identities
\cite[Lemma~3.2, (3.10) and (3.18)]{GISGraded}.
Pass to $M\rtimes_{\alpha_2}C_2$ with implementing involution
$\lambda$. The extensions
$\widetilde\alpha_j(\lambda)=(-1)^j\lambda$ and
$\widetilde\rho(\lambda)=\lambda$ give the $2D2$ category
\cite[\S4.1]{Grossman2D2}, with $g=[\widetilde\alpha_1]$ and
$r=[\widetilde\rho]$. Extend $\beta$ by fixing $\lambda$.
The two identities involving $u,v$ hold on the crossed product
because their right sides take $\lambda$ to
$-u\lambda u^*=\lambda$ and $-v\lambda v^*=\lambda$.
Consequently $t=[\widetilde\beta]$ has the required square
and action. Its four powers are distinct and the four $t^i r$
are distinct by $rr^*=1+2r+2s$. These eight sectors are
closed under products and duals.
\end{proof}
\subsection{Three neutral lines}
We next treat \eqref{eq:near-four}. Choose a generator $g$ and
number the $Q_i$ so that $gQ_i=Q_{i+1}$. The fixed point $P_0$
is determined by dimension, on the right as well as the left.
The right action of $g$ is a three-cycle commuting with the
first. Thus
\[
 Q_i g=Q_{i+\delta},\qquad Q_i^*=Q_{-\delta i},
                  \qquad \delta\in\{1,-1\}
\]
after choosing $Q_0$ self-dual. Indeed there must be a fixed
point of the duality involution on three letters. The right
action of $X$ agrees with the left by duality. We get
\begin{equation}\label{eq:near-odd}
 P_0^2=1+g+g^2+aX,\quad P_0Q_i=Q_iP_0=b_0X,\quad
 Q_i Q_j=g^{i+\delta j}+cX
\end{equation}
by reciprocity. The commutative sign is $\delta=1$.

\begin{proposition}\label{prop:oddthree}
If $a=0$, there are exactly three rings. For $m=3$ only
$\delta=-1$ occurs. For $m=6$ both signs occur.
\end{proposition}
\begin{proof}
Write $d=d_X$. We have $d_{P_0}=\sqrt3$ and
$d_{Q_i}=d/\sqrt3$. For $m=3$, take a positive conjugate
of the neutral category by \cite[Lemma~3.4]{R6}. Positivity
passes to the extension as in \cite[proof of Proposition~6.2]{R6}.
Indeed the ordinary and signed positive-lift matrices of a
neutral simple $Y$ differ by a nonnegative matrix. Its pairing
between the Perron dimension row and the positive spherical
dimension column is zero. Hence it vanishes. By reciprocity
every odd simple times its dual lifts with all signs positive,
proving equality of the squared dimensions.

Suppose the ring is commutative. There is a character $\chi$ sending
$g$ to a primitive cube root, $X,P_0$ to zero and $Q_i$ to
$\chi(g)^i$. It has codegree six. Let $J$ be the sign of the
grading, as a central object over the unit. An automorphism
$\sigma$ fixing $\sqrt{21}$ and changing the sign of $\sqrt3$
takes the dimension character to its grading twist. Its induction
label is $J$, since $S_{J,Y}$ is $S_{1,Y}$ times the parity
of $FY$. Simples of the center are homogeneous here because the
grading group is abelian. By the indicator formula
\cite[\S2]{R7},
\[
   (ST^2S)_{A_\chi,1}=\chi(\nu_2)/6,\qquad
   (ST^2S)_{A_\chi,J}=\chi(\nu_2^{\rm ev}-\nu_2^{\rm odd})/6 ,
\]
where superscripts restrict the ordinary indicator vector to
the two components. These entries must be $\sigma$-conjugate.
Indeed on inserting the twist-one $A_\chi$ the rotations square
to the identity. Their traces on $\Hom(FA_\chi,Y^2)$ are
integers, so evaluating that vector at the two dimension rows
and dividing by $D$ gives conjugate entries. But the displayed
values are $(1\pm\nu_2(Q_0))/6$, distinct rationals. This
proves the exclusion.

We give one construction valid for both $m$. Let $\cB$ be a
unitary $C_3+m$ category with the central lifts of the three
lines supplied by \cite[Theorems~10.19 and 13.4,
Corollary~13.5]{IzumiNear}, using the scalar $A(g)$ there.
Existence at $m=3$ is also part of \cite[\S6]{R4}.
The braiding of the lifts is a nondegenerate symmetric
bicharacter $\chi_0$ on $C_3$. Take a Tambara--Yamagami
category $\cD$ on the same group with nonline $L$ and choose
its bicharacter so that the unique order-three subgroup of
lines in $Z(\cD)$ has opposite self-braidings to those lifts.
Both choices occur by \cite[Proposition~4.1 and the twist formula after (35)]{GNN},
or directly from the crossing on the pointed component.
In $\cB\boxtimes\cD$ take modules for the regular algebra
of the diagonal central Tannakian $C_3$. This is a fusion
category and free induction is a tensor functor
\cite[Theorem~8.23.3]{EGNO}.

The neutral category identifies with $\cB$ by free induction on
$(Y,1)$, fully faithful by the orbit formula. In odd degree
$(1,L)$ gives a simple $P_0$ whose square is the sum of the
three lines. The object $(X,L)$ gives three distinct simples.
Indeed the stabilizer algebra is a twisted group algebra of
$C_3$, and its three characters are permuted transitively by
the algebra automorphisms. There are no other simples by
dominance. This is the row $a=0$, and our exclusion has selected
the sign at $m=3$.

For $m=6$ there is an involution of $\cB$ acting by inversion
on the lines, as in Proposition~\ref{prop:irrregular}.
Use it together with inversion of $\cD$, which is a tensor
action by the Tambara--Yamagami formulas \cite{TY}.
The diagonal central subgroup is preserved, by uniqueness of
the lifts on the first side and uniqueness of the order-three
subgroup on the second. Its regular algebra admits a coherent
comparison with its image. Indeed it is unique as a regular
algebra in this Tannakian subcategory, and the square of a
comparison, taken with the action coherence, is fixed in its
automorphism group $C_3$. The induced action there is inversion,
so the square is trivial. Thus an involution $\tau$ descends
to the quotient preserving parity and inverting $g$.
In the crossed product by $\tau$ take the full subcategory of
pairs $(Y,j)$ with $j$ the parity of $Y$. This replaces right
multiplication by $g$ on the odd simples by right multiplication
by $g^{-1}$, reversing $\delta$. The fixed odd simple still
squares to the sum of the lines. This realizes the other sign.
\end{proof}

\begin{proposition}\label{prop:oddsix}
Both signs in \eqref{eq:near-odd} also occur for
$(m,a,b_0,c)=(6,3,2,1)$.
\end{proposition}
\begin{proof}
We use the unitary $C_3+6$ category $\cB$ coming from the conformal
inclusion $\SU(3)_9\subset (E_6)_1$. The center and symmetry
theorems \cite[Theorem~5.2 and Lemma~5.3]{mod:EM},
\cite[Example~13.10]{IzumiNear} give
\[
 \begin{aligned}
 Z(\cB)&\simeq\mathcal C(\mathfrak{sl}_3,9)^0_{\Rep(C_3)}
                       \boxtimes\mathcal P,\\
 \operatorname{BrPic}(\cB)&\simeq
       \Aut^{\rm br} Z(\cB)\simeq S_4\times C_2,\qquad
       |\operatorname{Out}(\cB)|=8 .
 \end{aligned}
\]
Here $\mathcal P$ is a pointed modular category on $C_3$ and
the last factor acts on it by inversion. All central lines are
in this factor, since forgetting is injective on lines by the
trivial universal grading and there are just three lines downstairs.
Write $\epsilon$ for the action on the central lines.

Every element of square one in this product supplies a
$C_2$-extension by \cite[Theorems~1.1 and 1.3]{ENOHomotopy}.
Indeed $H^3(C_2,\Inv Z(\cB))=0$ by coprimality for either
action, and $H^4(C_2,\C^\times)=0$. The odd component necessarily
has four simples. In fact the space of line invariants has
dimension two, since $M_X$ there satisfies $t^2-6t-3=0$
and the Perron root is simple. Two singleton orbits would give
a symmetric integral two by two matrix with discriminant $48$,
impossible as a sum of two squares. Two free orbits give a
determinant divisible by nine. Hence we have the orbit sizes
one and three. By the center description of the Brauer--Picard
action, the left action of $g$ on this module agrees on classes
with the right action of $g^{\epsilon}$. Thus $\delta=\epsilon$.

There are ten choices of square one in $S_4$ (including the
identity), hence ten choices for each sign. Those giving the
regular left module form the subgroup of outer tensor
autoequivalences. Exactly four of them have each sign by the
inversion action on $\cB$, even before imposing the square
condition. The left module with $a=0$ is unique up to equivalence.
Indeed the internal end of $P_0$ is the regular algebra on
$C_3$, unique by $H^2(C_3,\C^\times)=0$. All invertible bimodules
with this left module form one coset of the same subgroup, by
changing the identification of the right category with its
dual. This accounts for at most four more choices per sign.
Since $10>4+4$, each sign occurs on the remaining action.
\end{proof}

\begin{corollary}\label{cor:smallirr}
There are exactly twenty-six rings of irrational dimension with
a nontrivial universal grading of neutral rank at most four.
Two have neutral rank two and twenty-four have neutral rank four.
\end{corollary}
\begin{proof}
Add the twenty of Proposition~\ref{prop:irrregular}, the full
$E_8$ ring and the five rings of Propositions~\ref{prop:oddthree}
and~\ref{prop:oddsix}. In the last five rings the neutral
subcategory equals its own adjoint. Its multiplication, the
square of the fixed odd object and commutativity distinguish the
five possibilities. The other identifications have already
been separated by the neutral ring and the odd line data.
\end{proof}
\section{The two larger neutral ranks}\label{sec:irrlarge}
\subsection{Lines at a tensor product}
For a simple $Y$ fixed on both sides by a finite abelian group
$H$ choose isomorphisms $l_h:hY\to Y$ and $r_h:Yh\to Y$.
The commutation scalars
\[
     l_h(h\otimes r_k)=b_Y(h,k)r_k(l_h\otimes k)
\]
form a bicharacter by composing identifications.

\begin{lemma}\label{lem:gap}
\begin{enumerate}
\item Suppose in a positive spherical category
\[
      Y^*Y=\sum_{h\in H}h+\sum_i m_i Y_i,\qquad
      d_Y=d_{Y_i}=d,\quad d^2=|H|+md,\quad m=\sum_i m_i,
\]
with $d$ irrational, and that $H$ fixes $Y$ on both sides.
Then $b_Y$ is nondegenerate.
\item In a left module take simple objects $P,Q$ fixed by $H$.
If $H$ is cyclic, $[YP:Q]$ is divisible by the order of the image
of $b_Y$. For arbitrary $H$, if $[YP:Q]=1$, then $b_Y$ is trivial.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first statement apply the insertion argument of
\cite[\S6]{R7} to $Y^*Y$. Insert $h\ne1$ between the two
factors using $Y^*\simeq Y^*h$ and $hY\simeq Y$.
A power of this endomorphism is scalar, so normalize it to
have finite order. Its partial trace on the second factor
vanishes, since the corresponding trace of $l_h$ maps $h$
to the unit. If $h$ is in the left radical, right translation
on $Y^*Y$ commutes with the insertion under the identifications
$r_k$. Thus the scalars on the line summands are all the same
root of unity $\xi$. The trace equation is $0=|H|\xi+d s$,
where $s$ is a sum of $m$ roots of unity. This is impossible,
since $s/\xi=-|H|/d$ has conjugate $d>m$.

For the second assertion insert $k$ at the cut in $YP$.
There is also an operator on $\Hom(YP,Q)$ given by left
translation by $h$ and the identifications of $hY,hQ$.
Their commutator is $b_Y(h,k)$ or its inverse by the defining
equation. Taking determinants gives the assertions.
\end{proof}

\begin{lemma}\label{lem:twodihedral}
An odd component of rank three over the rank-five ring of
$(C_3+6)^{C_2}$, or of rank two over the rank-six ring of
$(C_5+5)^{C_2}$, is impossible.
\end{lemma}
\begin{proof}
We do not assume that the given neutral categorification is
an equivariantization. Put $p=3,5$, respectively. The neutral
ring has the character ring of $D_{2p}$ on the lines $1,g$
and the two-dimensional objects. The other objects are
$X,gX$, with common dimension $d$, where
\[
               d^2=p+md,\qquad (p,m)=(3,6),(5,5).
\]
The pointed associator is trivializable since $g$ fixes a simple.
Pass to the Morita dual for $A=1+g$.
Each two-dimensional simple splits into four lines as an
$A$-bimodule. Indeed each occurs as a leg of a multiplicity-one
trivalent invariant of fixed objects, using $[Z^2:Z]=1$ at
$p=3$ and $[Z^2:W]=[W^2:Z]=1$ at $p=5$. The two adjacent
insertions commute on this one-dimensional space. Thus the
left and right stabilizer actions on the leg commute. Their
squares can independently be normalized to one. This gives
the four sign choices \cite[\S19.10]{R6}.

The other bimodules are two lines over $1,g$ and two objects
of dimension $d$ over $X,gX$, by the cyclic stabilizers of the
two free left orbits under the left and right line actions.
The dual thus has $2p$ lines. Its order-$p$ subgroup fixes
both nonlines on both sides, and the stabilizer is exactly
this subgroup since the sign line interchanges the two
bimodules. Lemma~\ref{lem:gap} applies to either nonline
after taking a positive conjugate by \cite[Lemma~3.4]{R6}.

On the original three-object module the line $g$ is a
transposition. If it were trivial, the matrix for $Z$ would be
symmetric with eigenvalues $2,2,-1$ by the quadratic pair of
dimension rows and Lemma~\ref{lem:corner}. A matrix with this
spectrum must split by Perron simplicity. An irreducible
block of size two with eigenvalues $2,-1$ would have diagonal
$0,1$ and off-diagonal square two. On the original two-object
module the dimensions are distinct and $g$ fixes both.
Consequently the left $A$-modules in the two exterior components
have ranks three and four respectively by orbit splitting.
They are indecomposable modules for the dual by Morita
equivalence. The subgroup of order $p$ fixes all these vertices,
since a transitive orbit of size three in the first case would
give equal dimensions and hence integral neutral dimensions.
Therefore all entries of the matrix of either new nonline are
divisible by $p$ by Lemma~\ref{lem:gap}. This would make $d/p$
an algebraic integer, whereas its quadratic norm is $-1/p$.
\end{proof}

\subsection{A central line at order four}
\begin{lemma}\label{lem:fourlift}
In a complex categorification of the near-group ring $H+4$
on $H=C_2^2$, every line lifts uniquely to the center.
\end{lemma}
\begin{proof}
Take a positive conjugate \cite[Lemma~3.4]{R6}, and let $X$ be
the nonline of dimension $d=2+2\sqrt2$. For each central simple
$Y$ let $m_g(Y)=[FY:g]$ and put $a(Y)=\sum_{g\in H}m_g(Y)$.
For its other multiplicity $b=[FY:X]$, the dimension is $a+bd$.
The modular Galois permutation for conjugation on $d$ sends
this dimension to
\[
       \pm\frac{N}{N'}(a+bd')=\pm\big(a+(a-b)d\big).
\]
For $a>0$ the sign must be positive by the line coefficient.
In particular $b\le a$. Each column with $a=1$ gives a central
line, either itself or by this permutation. It lies over the
same line, since the three nonidentity characters of $H$ give
rational induction rows $S_{A_\chi,Y}=\chi(FY)/4$ and determine
which line occurs.

We verify that every line occurs alone in the line part of
some column. Adjunction gives
\[
    \langle m_g,m_h\rangle=4\mathbf1_{g=h}+1 .
\]
The induced unit has five different constituents, including the
unit itself, the Galois mate of dimension $1+d$ and three of
dimension $2+d$. The latter three have line parts $1+g$ for
the three $g\ne1$, once each by the displayed inner products.
Fix such a $g$. In $m_g$ the remaining squared norm is four.
A single two would leave no column to pair $g$ with either
of the other two nonidentity lines. Thus there are four ones.
At most two of these columns can contain another line, as required.
Finally the kernel on central lines is trivial by the universal grading.
\end{proof}

\begin{lemma}\label{lem:nofour}
The rank-five near-group rules $H+4$ cannot be the neutral
part of a rank-eight grading.
\end{lemma}
\begin{proof}
The line orbits on three vertices have sizes $1,2$ because
on their sums $M_X$ satisfies the irreducible equation
$t^2-4t-4=0$. Its matrix has the form
\[
   \begin{pmatrix}a&b&b\\b&c&c\\b&c&c\end{pmatrix},
       \qquad a+2c=4,\qquad b^2=ac+2.
\]
Thus $a=b=2,c=1$. At the singleton $P$ we have
$[XP:P]=2$, excluding $C_4$ by Lemma~\ref{lem:gap}.
For $C_2^2$ write $h$ for the nontrivial element fixing
both paired vertices. On one of them $Q$ we have $[XQ:Q]=1$,
so $b_X(h,h)=1$ by applying the lemma to $\langle h\rangle$.
The unique central lift of $h$ is a boson.
Indeed in the equation defining $b_X$ take the right
identification to be left identification after crossing.
Naturality at $l_h$ and the crossing tensor equation then
give the self-braiding at $h$ or its inverse. The order is
two by uniqueness.

The center equivalence supplied by the odd component transports
this central $\Rep(C_2)$ to one also embedding downstairs.
Apply Lemma~\ref{lem:transgrade}. Since $h$ fixes all three
vertices, the de-equivariantized corner has rank six. The two
neutral corners have rank four, since the four lines give two
orbits and $X$ splits into two. This contradicts the rank
bound for an invertible bimodule between such categories.
Indeed in the complexified linking ring a primitive projection
$p$ of the left diagonal algebra cuts out at most one dimension
in the off-diagonal corner by the argument of
Lemma~\ref{lem:corner}, using commutativity of both diagonal
algebras. Both are commutative by \cite[\S2]{R4}.
\end{proof}

\subsection{The charge-conjugation extension}
\begin{proposition}\label{prop:irrfive}
There is exactly one ring with irrational $D$ and universal
neutral rank five. The neutral ring is that of
$\mathcal U=\Ad(\SU(3)_4)$. Use the basis $1,A,B,X,X^*$ with $A=Y$, $B=Z$ in the
notation of \cite[\S13, final product formulas]{R5}. With
$XX^*=1+B$, $X^2=A+X^*$, put
\[
 M=M_X=M_{X^*}=
 \begin{pmatrix}0&1&0\\1&1&1\\0&1&1\end{pmatrix},\quad
 M_B=M^2-I,\quad M_A=M^2-M.
\]
The three odd simples $U_i$ are self-dual, commute with the
neutral ring and satisfy $U_iU_j=\sum_Z M_Z(i,j)Z$.
\end{proposition}
\begin{proof}
By \cite[Table~1]{R5} and the preceding two exclusions, the
remaining possibilities are $\mathcal P_8,\mathcal P_9,\mathcal U$.
The degree five at level nine exceeds the three available places.
At level eight the regular matrix of label two is
tridiagonal with diagonal $0,1,1,1,0$ and adjacent entries
one. Its characteristic polynomial is
$(t+1)(t^2-3t+1)(t^2-t-1)$. The symmetric matrix $M$
on three odd simples contains the Perron root and its conjugate,
so the remaining eigenvalue is $-1$. Hence
$\Tr M=2$, $\Tr M^2=8$ and $\det M=-1$.
An even diagonal would give even determinant. Thus the diagonal
is $1,1,0$ up to order. All three off-diagonal pairs must then
be ones, giving two equal rows.

In $\mathcal U$, $r=d_X=1+2\cos(2\pi/7)$ has polynomial
$t^3-2t^2-t+1$. Its three conjugates give all three eigenvalues,
so $M_X=M_{X^*}$ by normality and reality of the spectrum.
The polynomial is irreducible, so the matrix is connected.
Trace two and squared norm six force a path with two loops,
one in the middle by the determinant. The dimension vector is
proportional to $(1,r,r/(r-1))$, with distinct entries.
This proves the dualities, and reciprocity gives the products.

For existence, use the modular category $\mathcal U$. In
$\SU(3)_4$ the three simple currents are nondegenerate by
their twists, and their centralizer is the triality-zero
subcategory $\mathcal U$. The diagram involution gives a
braided autoequivalence on it, exchanging $X,X^*$ and fixing
the other three labels. In
$Z(\mathcal U)\simeq\mathcal U\boxtimes\mathcal U^{\rm rev}$
apply this autoequivalence to the first factor. The corresponding
invertible bimodule has rank three. Indeed the induced unit
has constituents $(Y,Y^*)$, each once, so its inner product
with its image is three \cite[Remark~2.19]{Ostrik}.
There is no obstruction to the $C_2$-extension, since the
center has no nonunit line and $H^4(C_2,\C^\times)=0$
\cite[Theorems~1.1 and 1.3]{ENOHomotopy}. Finally the neutral
ring has trivial universal grading, as $B^2$ contains all its
simples.
\end{proof}
\subsection{Two Fibonacci objects and the neutral center}
We recall the projection bound used here at conductor five
and later at other conductors. In a unitary representation
of $\mathrm{SL}_2(\Z/n)$ denote the actions of the upper and lower
unipotents of parameter $b$ by $U(b),L(b)$ and that of
$\operatorname{diag}(a,a^{-1})$ by $D(a)$. Write $S$ for the
Weyl operator, $T=U(1)$ and $R_m=ST^mS=D(-1)L(-m)$.

\begin{liinput}[Unipotent projection, {\cite[Lemma~6.17 and its proof]{LI}}]
\label{li:projection}
Let $\Pi_\ell$ project orthogonally onto the fixed space of $U(\ell)$.
For $\Pi_\ell z=z$ and $D(a)z=\eta(a)z$ with $\eta$ a character
of conductor $c$, put $F(t)=\langle z,L(t)z\rangle$, linear in the
second slot. Then
\[
 \|\Pi_\ell S z\|^2=\operatorname{avg}_{t\in(\ell)}F(t)
        \le \frac{\gcd(c,\ell^2)}c\|z\|^2 .
\]
For $b\in(\ell)$ and $a=1+bt$ a unit,
$U(b)L(t)=L(t/a)D(a)U(b/a)$ and $F(t)=\eta(a)F(t/a)$.
The sum over the unit multiples of $t$ vanishes unless $c\mid\ell t$.
At $\ell=1$ equality in the bound forces $L(c)z=z$.
\end{liinput}

For the projection inequality see also \cite[(5.1)]{R6}.

\begin{proposition}\label{prop:1712}
The ring of $Z_{\Fib}(\mathcal{TT}_3)$, entry $(6,1712)$ in
\cite{R6}, admits no invertible bimodule of rank two in any
complex categorification.
\end{proposition}
\begin{proof}
Write the basis as $1,f,g,Y,C,X$, where $f,g$ commute and are
Fibonacci, $Y=fg$, $fC=gC=X$ and $C^2=1+Y+2C+2X$.
By \cite[Theorem~13.1]{R6} take a positive conjugate.
Put $\phi' =1-\phi$. The characters on the last five entries
and their codegrees are
\[
\begin{array}{c|ccccc|c}
 &f&g&Y&C&X&\text{codegree}\\\hline
 d&\phi&\phi&\phi^2&1+3\phi&3+4\phi&N=20\phi^4\\
 h&\phi&\phi&\phi^2&1-\phi&-1&H=4(2+\phi)\\
 \chi&\phi&\phi'&-1&0&0&5
\end{array}
\]
and their conjugates, denoted with primes. Write $A_i$ for
the corresponding induction labels. Their dimensions are
$N/f_i$ with $f_i$ the indicated codegree.

For a central simple write its restriction as a vector
$v=(s,u,v_1,w,a,b)$ in the above order. The Galois permutation
for the nonidentity automorphism on $\sqrt5$ replaces this vector
up to an overall sign by
\begin{equation}\label{eq:1712gal}
\begin{split}
(s,\ s-u,\ s-v_1,\ &s-u-v_1+w,\ 2s-u-v_1+w-2a+b,\\
                  &3s-2u-2v_1+w-3a+2b).
\end{split}
\end{equation}
Indeed for the character matrix $P$ and diagonal matrix $L$ of
codegrees the new vector is $\pm P^{\mathsf T}(L^{-1}Pv)'$
by $S_{A_i,Z}=i(FZ)/f_i$. The Gram matrix of the six restriction
columns indexed by the simples downstairs is $P^{\mathsf T}P$
by $FI(1)=\sum_U UU^*$. Its $Y,Y$ entry is $16$, so $w\le4$.

\paragraph{The induced unit.}
The sign in \eqref{eq:1712gal} is positive for $s=1$. We obtain
the following restrictions, writing the last two without specifying
their order:
\[
\begin{array}{c|l}
 A_d,\ A_{d'} &1,\quad 1+f+g+Y+2C+3X\\
 A_h,\ A_{h'} &1+Y+C,\quad 1+f+g+2Y+C+X\\
 A_\chi,\ A_{\chi'} &1+f+C+2X,\quad 1+g+C+2X .
\end{array}
\]
Here and below a label in a table of restrictions denotes its
image under $F$. We give the short verification. For $A_h$ use
dimension $3+4\phi$ and $0\le u,v_1\le1$. In addition to
$1+Y+C$ this allows $1+f+g+2Y$. The latter has
\[
    S_{A_h,A_h}-S_{A_h,A_{h'}}=\sqrt5/4>1/\sqrt5 .
\]
This contradicts Lemma~\ref{li:projection} with $\ell=1$,
applied to the normalized difference of the labels, which
is twist-fixed of quadratic diagonal type at conductor five.
For the two labels of codegree five, the $Y$ entry of
$FI(1)$ is four, exhausted by the first four labels. Hence
$w=0$ on both and \eqref{eq:1712gal} gives $u+v_1=1$.
The dimension $8+12\phi$ finishes the check.

Consequently forgetting is fully faithful on the full fusion
subcategory of central objects restricting to the span of
$1,f,g,Y$. Indeed the only constituent of the induced unit in
this subcategory is the unit. Apply adjunction to the product of
the dual of one object and the other. In particular a central
simple supported there restricts to a simple, and such lifts
are unique.

\paragraph{Four pairs of restrictions.}
Outside the induced unit a label with $u+v_1>0$ has negative
sign in \eqref{eq:1712gal}. Its two entries $u,v_1$ are preserved
and $w$ becomes $u+v_1-w$. Subtracting the six displayed
restrictions from the Gram matrix leaves
\[
     \sum u^2=\sum v_1^2=6,\qquad
     \sum uv_1=2,\qquad \sum ua=\sum v_1a=4 .
\]
If $u=2$ then $v_1=0,1$. The latter possibility costs at least
four in $\sum uv_1$ because $w$ changes. In the former case a
second occurrence of $u=2$ is impossible. A single such label
must have $w=1$ and be fixed by the Galois permutation. We
exclude it using the difference of the five-labels. For
$z=(A_\chi-A_{\chi'})/\sqrt2$ we have
\[
        (Sz)_Z=(u-v_1)/\sqrt{10},\qquad
        |\langle z,Sz\rangle|=1/\sqrt5 .
\]
The twist-one projection already attains the bound of
Lemma~\ref{li:projection} with $\ell=1$ and $c=5$ on the
line spanned by $z$. Thus no additional twist-one label
has $u\ne v_1$. Equality also gives $L(5)z=z$, hence
$T^5 Sz=Sz$. The Galois permutation in \eqref{eq:1712gal}
inverts a fifth root of unity, so a fixed label off twist one
is impossible. This excludes $u=2$, and similarly $v_1=2$.

For each of $f,g$ there are therefore four labels containing
it but not the other. They form two pairs with $w=0,1$.
At the $w=0$ member over $f$ write $FZ=f+aC+bX$.
Its mate has coefficients $1+2a-b,2+3a-2b$ at $C,X$.
In particular $1+3a-b\le4$ by the sum of $ua$. Together with
nonnegativity this leaves just the following calculation.
The last column is the absolute norm of $d_Z$.
\[
\begin{array}{cc|cc|r}
 a&b & a'& b' & |\operatorname{Nm}(d_Z)|\\\hline
 0&0&1&2&1\\
 0&1&0&0&1\\
 1&0&3&5&11\\
 1&1&2&3&16\\
 1&2&1&1&11\\
 2&3&2&2&31\\
 2&4&1&0&11
\end{array}
\]
The dimension of a central simple divides $N$ in the algebraic
integers by modular formal codegrees, so the norm divides $400$.
The second row is impossible by full faithfulness, since its
mate restricts to $f+Y$. Thus the possibilities cost one or
three in $\sum ua$. There must be one pair of each kind, since
two of cost three are too expensive and a lift of $f$ is unique.
This holds for $g$ as well. In particular there are unique central
lifts $p,q$ of $f,g$, and precisely one simple over each of
$f+C+X$ and $g+C+X$. 

\paragraph{The two twists.}
By full faithfulness $p^2=1+p$, $q^2=1+q$ and $pq$ is simple.
The two Fibonacci subcategories are nondegenerate. Indeed the
double braiding on the square is nontrivial by the twist, which
is a nontrivial fifth root by the preceding calculation. Also
$p$ centralizes $q$. The double braiding on $pq$ is scalar
and on $p^2 q$ it is its square, so the unit and $p$ summands
force that scalar to be one. Hence the two Fibonacci categories
split off the center by M\"uger decomposition
\cite[Theorem~8.21.4]{EGNO}.
For a central simple $Z$, its factor in the first category is
$p$ precisely when $S_{p,Z}/S_{1,Z}=\phi'$, and similarly for
$q$. Applied to an induction label these two tests just read
off the values of the character at $f,g$.

In particular $A_{h'}=pq\,U$ with $U$ in the centralizer of
both. The restriction of $U$ has unit coefficient one, since
\[
      [ (f-1)(g-1)(1+f+g+2Y+C+X):1]=1.
\]
Thus $U$ has twist one. Balancing gives $\theta_p\theta_q=1$,
so the twists are distinct. Each five-label has exactly one
nontrivial Fibonacci factor. After removing it the two labels
restrict to $f+C+X$ and $g+C+X$, respectively. Indeed removal
of $p$ means multiplication by $f-1$ on restriction, so the
label containing $p$ must restrict to $1+f+C+2X$ to avoid a
negative unit coefficient. The analogous assertion holds for $q$.

\paragraph{Transport of the induced unit.}
Suppose the bimodule in the proposition exists. Its braided
center equivalence $\alpha$ preserves dimensions and twists,
by uniqueness of the positive spherical structure. It fixes
the unit and its Galois mate, and it fixes $p,q$ by their
dimensions and distinct twists. Since the two induced units
have inner product two \cite[Remark~2.19]{Ostrik}, their
remaining constituents are disjoint. Both transported
five-labels therefore have $s=0$, hence $u=v_1=0$ by
\eqref{eq:1712gal} and the positive sign forced by their
positive rational normalized dimension $1/5$. Their dimension
$8+12\phi$ and $w\le4$ give exactly $Y+C+2X$.
Remove the factor $p$ from the transported label containing it.
Its restriction becomes $g+C+X$, while its twist is
$\theta_p^{-1}$. Yet the unique central simple over $g+C+X$
already obtained from the other original five-label has twist
$\theta_q^{-1}$. This contradiction proves the proposition.
\end{proof}
\subsection{The Haagerup action on a pair}
We record the small untwisted case explicitly, since requiring
unitarity here would change the classification problem.

\begin{lemma}\label{lem:hithree}
A complex fusion category with the Haagerup--Izumi ring on $C_3$
and trivializable pointed associator is one of $\mathcal H_2$,
$\mathcal H_3$ or their Galois conjugates. In particular it has
no invertible bimodule of rank two.
\end{lemma}
\begin{proof}
Write $\alpha_i$, $i\in\Z/3$, for the lines and $\rho$ for
a noninvertible, so that
\[
 \rho\alpha_i=\alpha_{-i}\rho,\qquad
 \rho^2=1+\sum_i\alpha_i\rho.
\]
We explain how to apply the coefficient equations of Evans and
Gannon \cite[Theorem~1]{EGHI} to the abstract category. First
choose coherent line multiplication. Identifying $\rho\alpha_i$
with $\alpha_{-i}\rho$ gives a scalar obstruction on two lines,
a $2$-cocycle. Rescale to remove it, since $H^2(C_3,\C^\times)=0$.
One can now work strictly with the words $\alpha_i\rho^n$.
Indeed the two overlaps in reduction to these words are the
associativity of three lines and the just verified condition on
$\rho\alpha_i\alpha_j$. Transporting the morphisms along these
reductions gives the required strict tensor category of words.

Here are details ensuring that the coefficient calculation in
an endomorphism algebra loses no associator information.
Let $U_0$ be the sum of countably many copies of each simple in
the ind-completion and take $U=\bigoplus_i\alpha_i U_0$.
Use the shift to identify $\alpha_i U$ with $U$ and a single
isomorphism $\rho U_0\simeq U_0$ to identify $\rho U$ with $U$,
sending summand $i$ to summand $-i$. These choices respect the
two strict word relations. Thus tensoring on the left gives
endomorphisms of $\operatorname{End}(U)$, and a map of words
is represented faithfully by tensoring on the right with $U$.
Write $s,t_i$ for the inclusions of $1,\alpha_i\rho$ into
$\rho^2$ and $s',t'_i$ for the corresponding projections. The
generated algebra is the Leavitt algebra on four letters, by
the splitting identities and simplicity of that algebra
\cite[\S2]{EGHI}.

The ambient endomorphism algebra need not have scalar center.
In the proof of \cite[Theorem~1]{EGHI} use the morphisms of the
word category throughout its Lemma~3 and the expansions
(4.12)--(4.15). Indeed each coefficient is obtained by a
composition of these maps, with tensor identities on the right,
and hence lies in the indicated morphism space. For instance
$s'\rho(s)$ is the image of an endomorphism of $\rho$, and
$t'_h\rho(t_0)$ comes from $\Hom(\rho^2,\alpha_h\rho^2)$.
This gives exactly the expansions there by splitting $\rho^2$.
The remaining comparisons are identities in the Leavitt algebra.
Conversely the normalized coefficients determine all the
tensor products of maps. Splitting pairs of adjacent $\rho$'s
gives matrix units in every morphism space, and left tensoring
on the four inclusions and projections is precisely (4.3)--(4.6)
of \cite{EGHI}. The sign of the square root in those formulas
can be absorbed into $s,s'$.

To bound the number of categories, we use the quadratic
and cubic identities for the coefficients. Put $a^2+3a=1$, with either choice of root. The
rotation scalar is one by \cite[Theorem~2.4]{GSY}. The cyclic
symmetry of the coefficient matrix, the sum equation and the
quadratic identities \cite[(4.7)--(4.9)]{EGHI} give
\[
 A=\begin{pmatrix}c&u&v\\u&v&w\\v&z&u\end{pmatrix},
 \quad c+u+v=-a,\quad c(u+v)+uv=-a,\quad
 uv+vz+uw=uv+uz+vw=0 .
\]
The cubic identity \cite[Proposition~2, (4.11)]{EGHI} at
$(g,h,k,l)=(0,0,0,0),(0,0,1,2)$ gives
\[
 c^3+u^3+v^3=c^2-a,\qquad 3cuv=wz-a.
\]
The left side of the first equation is $-a+3cuv$. Thus
$3cuv=c^2$. If $c=0$, then $uv=u+v=-a$, so $u\ne v$,
$w=z=-1$ and $wz=a$, impossible. Consequently
\[
             uv=c/3,\qquad c^2+(a-1/3)c-a=0.
\]
For each $c$, the unordered pair $\{u,v\}$ is fixed. If
$u\ne v$, then $w=z$ is determined. If $u=v$, both the sum
and product of $w,z$ are fixed. Inversion on $C_3$ interchanges
$u,v$ and $w,z$ simultaneously. This leaves at most two
categories for each $a$.

Grossman and Snyder \cite[Theorems~1.4 and 1.5]{GrossmanSnyder}
give two distinct such categories, Morita dual along the sum
of the three lines. Both pointed associators are trivializable,
using the original line algebra and its dual character lines.
Both categories have positive intrinsic dimension
$3(1+((3+\sqrt{13})/2)^2)$. Conjugating $\sqrt{13}$ gives
two more, distinct from these by intrinsic dimension. This
exhausts the four places. The same Morita theorem gives trivial
Brauer--Picard group for both positive examples, and scalar
transport preserves this property.
\end{proof}
\subsection{A two-vacuum bound}
\begin{lemma}\label{lem:vacuum}
Let $\cB$ be pseudo-unitary of quadratic dimension $N$. Suppose
the two dimension characters have multiplicity one as characters
of their respective codegrees. Set $s=1/N+1/N'$. If $\cB$ admits
a rank-two invertible bimodule, then
\begin{equation}\label{eq:vacuum}
       2s^2+8\sum_{V:\ f_V\in\Q}\frac1{f_V^2}\ \le\ 1+s.
\end{equation}
\end{lemma}
\begin{proof}
Work in the normalized modular representation of $Z(\cB)$.
Put $z=e_1+e_P$, where $P$ is the Galois image of the vacuum
under conjugation on $N$. This is the induction label of
codegree $N'$ and both twists are one. Indeed the induction
vector is $S$-fixed with integral entries, so the signed
Galois permutation preserves it, with positive signs on its
support. Equivalently this follows from the induction rows.
The center autoequivalence given by the bimodule preserves
the positive ribbon structure, hence fixes $P$ too. The two
induced units have inner product two by
\cite[Remark~2.19]{Ostrik}, so have no further common labels.

The vector $Sz$ is real, since $z$ is self-dual. Its entries
at $1,P$ are both $s$, and at any rational-codegree label
in either induced unit they are $2/f_V$, by Galois symmetry.
As $STS=T^{-1}ST^{-1}$ in a center,
\[
 \sum_Z |(Sz)_Z|^2=2,\qquad
 \sum_Z\theta_Z |(Sz)_Z|^2=2s .
\]
Taking the half sum of the first and the real part of the
second bounds the mass at twist one by $1+s$. Keeping only
the indicated labels proves \eqref{eq:vacuum}.
\end{proof}

This excludes $(2,98)$ and $(6,1764)$ in \cite{R6}. Both have
codegrees $N,N',4,4,8,8$ and admit positive conjugates by
\cite[Theorem~13.1]{R6}. The two sides of \eqref{eq:vacuum}
are $11/8$ and $5/4$.

\subsection{Six neutral and two odd simples}
\begin{proposition}\label{prop:irrsix}
For irrational $D$ and universal neutral rank six there are
exactly two rings,
\[
          \Fib\boxtimes\TY(C_3),\qquad
          T\ \text{extended by \eqref{eq:tt-parameters} with }k=l=0 .
\]
\end{proposition}
\begin{proof}
Write the dimensions of the exterior pair as $x,rx$, $r>1$.
They cannot be equal or rationally proportional since the
neutral dimensions are not all rational. Their ratio generates
the quadratic field of neutral dimensions. Indeed every
neutral dimension is an eigenvalue on this pair with the same
positive eigenvector, and a nonrational one determines the
ratio. Duality fixes each vertex. Every action matrix is
symmetric since it and its transpose have the same dimension
eigenvector with the same eigenvalue. Thus a nonscalar matrix
of trace $t$ and determinant $q$ has
\[
             t^2-4q=(M_{11}-M_{22})^2+4M_{12}^2.
\]
This leaves only the fields of square-free radicand
$2,5,13,17,29$ in the quadratic profiles of \cite{R6}.

We detail the use of that short list. Entries $(1,36),(2,128)$
have dimension fields of degree four, from $\phi$ together
with $\sqrt2$ or $\sqrt{2+\phi}$. For $(2,94)$ a symmetric
matrix of eigenvalue $\sqrt2$ would have zero diagonal and
off-diagonal square two. For $(2,143)$ the matrix of dimension
$(5+\sqrt{29})/2$ must have both diagonal entries positive
because that dimension minus one is also a basis dimension.
But determinant $-1$ then requires off-diagonal square five
or seven. For $(4,155)$ the common dimension $4+3\sqrt2$
of the nonlines forces the two diagonal entries $1,7$ and
off-diagonal three. The common order-two stabilizer fixes
both vertices. Lemma~\ref{lem:gap} forbids those entries.
Likewise for $C_5+5,C_5+40$ that lemma forces all entries
to be divisible by five, contradicting determinant $-5$.
Here the positive conjugates for the use of the lemma exist
by \cite[Theorem~13.1]{R6}.

The case $(3,218)$ was excluded by Lemma~\ref{lem:twodihedral},
$(6,1712)$ by Proposition~\ref{prop:1712} and $(2,98),(6,1764)$
by Lemma~\ref{lem:vacuum}. For $(1,15)$ the three lines fix
each exterior vertex. The pointed associator is therefore
trivializable, and Lemma~\ref{lem:hithree} applies.

In each of $(1,11),(1,37)$ the Fibonacci matrix is $P$.
The other factor is integral of dimension six or three.
Its matrices are the dimension scalars since $1,\phi$ are
rationally independent. Hence for the smaller odd simple $X$,
$X^2$ is the regular object of that integral factor. The
six-dimensional factor would give a rank-four category with
dimensions $1,1,2,\sqrt6$, absent from \cite[Table~1]{R4}.
For the order-three factor this gives precisely the first
ring in the statement, realized by a product.

There remains $(2,34)$. Lemma~\ref{lem:tt-extension} forces
the indicated rules. To construct them start with the nonsplit
extension of $2D2$ in Proposition~\ref{prop:irrregular} and take
the Morita dual at the algebra $A=1+r$ of the $2D2$ subfactor.
Its neutral part is the dual even part with ring $T$ by
\cite[\S4.1, description of $\mathcal Q_2$]{Grossman2D2}.
The odd bimodules are the $A$--$B$ bimodules in $2D2$, by
translating by the odd line, where $B$ is the transported
algebra on $1+s$.

For $Z=1,g,r,s$ take the free objects $A Z B$. Their
multiplicity vectors have Gram matrix
\[
           \begin{pmatrix}1&1&3&3\\1&1&3&3\\
                           3&3&13&13\\3&3&13&13\end{pmatrix},
\]
since $AB=1+g+3r+3s$. Thus the first two are one simple
and the last two are equal, each with multiplicity three at
that simple. The remaining squared norm is four. The free
objects exhaust the support by adjunction, so the rank is two
or five. A Fibonacci object in the neutral component pairs
the vertices, forcing two. In both constructions the products
$ZZ^*$ generate the whole neutral ring.
\end{proof}

\begin{theorem}\label{thm:irrgraded}
There are twenty-nine Grothendieck rings of complex fusion
categories of rank eight with irrational Frobenius--Perron
dimension and nontrivial universal grading.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:irrregular} gives twenty rings with a line
outside the neutral component. Without such a line, two components
of rank four give the $E_8$ case and the five near-group cases
above. Propositions~\ref{prop:irrfive} and~\ref{prop:irrsix} give
one and two further rings, respectively. These counts add to
$20+6+1+2=29$ since the universal grading is intrinsic to the
based ring.
\end{proof}
\section{One object outside a fusion subcategory}\label{sec:corank}
Suppose that $\cB\subset\cC$ has corank one. Write $X$ for
the remaining simple and $N=\FPdim\cB$. By rigidity $X^*=X$,
and by dimensions
\begin{equation}\label{eq:corank}
 bX=Xb=d_bX,\qquad X^2=\sum_{b\in\Irr\cB}d_b b+mX,\qquad
 d^2=N+md,\quad d=d_X .
\end{equation}
In particular $\cB$ is integral. These are the
near-integral categories of \cite{DongNear}. By
\cite[Lemma~4.1]{DongNear} we may pass to a
pseudo-unitary conjugate whenever we use positive
spherical dimensions. We first prove two general
facts in arbitrary rank.

\subsection{An invertible bimodule without a grading}
We first record a dimension identity. We use the ordinary
Frobenius--Perron dimensions throughout, including for the
dual category of a module.

\begin{lemma}\label{lem:mass}
Let $\cM$ be an indecomposable right $\cB$-module summand of
$\cC$, with $\cB\subset\cC$ arbitrary, $N=\FPdim\cB$ and
$M=\sum_{P\in\Irr\cM}d_P^2$. Write $\pi$ for the additive
projection onto $\cM$ and put
\[
 \cD=\operatorname{Fun}_{\mathrm{mod}\text{-}\cB}(\cM,\cM),
 \qquad L_Y=\pi(Y\otimes-)|_{\cM}.
\]
Then
\begin{equation}\label{eq:avgtrace}
 \sum_{Y\in\Irr\cC} d_Y[L_Y:T]=\frac MN d_T
                  \qquad(T\in\Irr\cD).
\end{equation}
If $\cB\cM\subset\cM$ and the image of its left action has
dimension $e$, the contribution of the summands $Y\in\cB$
is $Nd_T/e$ on the image and zero off it.
\end{lemma}

\begin{proof}
Choose $P\in\Irr\cM$. Use the algebra
$A=(P^*P)_{\cB}$ of internal endomorphisms for the right
action. Here the subscript denotes the summand supported
on $\cB$. The usual description by modules over a connected
separable algebra \cite[Chapter~7]{EGNO} identifies $\cM$
with left $A$-modules in $\cB$ via $X\mapsto(P^*X)_{\cB}$,
with inverse $W\mapsto P\otimes_A W$. The dual category
consists of $A$-bimodules in $\cB$. The functor $L_Y$
corresponds to $(P^*YP)_{\cB}$, by evaluation on $A$ with
its right multiplication. Indeed, $P^*X$ has zero projection
to $\cB$ on every other right component.

For a bimodule $T$, the multiplicity in question is
\[
 \dim\Hom_{A\text{-}A}(T,P^*YP)
      =\dim\Hom_{\cC}(P\otimes_A T\otimes_A P^\vee,Y),
\]
where $P^\vee$ denotes the dual carrying the left $A$-action.
To see the equality, move the outer factors across the Hom
by rigidity. Left and right linearity become the two balancing
conditions. In this formula use evaluation $PP^*\to1$ on
the left and $PP^\vee\to1$ on the right, with the action
on $P^\vee$ transposed from that on $P$. Thus the sum in
\eqref{eq:avgtrace} is the dimension of the indicated relative
product. It equals $d_P^2 d_T/d_A$. Indeed the underlying
dimension of $T$ is $d_A d_T$, and each balancing divides
the product of underlying dimensions by $d_A$. For the latter
rule, fix the left module and vary the right module in $\cC$.
Both dimension functions are proportional by Perron uniqueness
on the indecomposable category of right modules, and the free
module $A$ gives the factor. This also gives the normalization
of dimensions in the bimodule category.

Finally the regular element of $\cB$ has matrix
$N(d_Xd_Z)_{X,Z\in\Irr\cM}/M$ on $\cM$, since division by
$N$ gives a symmetric rank-one projection. Its $P,P$ entry
is $d_A$. This proves the first claim. For the second, the
regular element maps to a multiple of the regular element of
the image under a dominant tensor functor. Comparing dimensions
gives the multiplier $N/e$.
\end{proof}

\begin{proposition}\label{prop:corankmorita}
If $d$ in \eqref{eq:corank} is irrational, the one-simple
$\cB$-bimodule category $\cM=\langle X\rangle_{\rm add}$ is
invertible, of square the regular bimodule. Moreover $N\mid m$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:mass} with $\cM$ as stated and $T$ the
identity. Set $t_Y=[L_Y:T]$.
Now $d^2/N=1+(m/N)d$. Comparing the rational and irrational
coordinates gives $t_X=m/N$ and $\sum_{b\in\Irr\cB}d_b t_b=1$.
Since $t_1=1$, the left action
$\cB\to\operatorname{Fun}_{\mathrm{mod}\text{-}\cB}(\cM,\cM)$
is fully faithful by rigidity. It is an equivalence by equality
of dimensions. Apply \cite[Proposition~4.2]{ENOHomotopy}.
Duality identifies the opposite bimodule with $\cM$.
Indeed dualizing a product reverses the actions and
$X^*\simeq X$. On $\cB$ we identify the two dual
functors by its canonical pivotal structure. This proves
the square assertion.
\end{proof}

\begin{lemma}\label{lem:coranklift}
In Proposition~\ref{prop:corankmorita}, suppose $m=N$. Let
$\alpha$ be the braided equivalence of $Z(\cB)$ corresponding to
$\cM$. Every line fixed by $\alpha$ extends to a central line
of $\cC$.
\end{lemma}
\begin{proof}
Multiplication on the two copies of $\cM$ is a bimodule functor
out of $\cM\boxtimes_{\cB}\cM$. Its $\cB$-component
$(U,V)\mapsto(UV)_{\cB}$ is the usual equivalence with the
regular bimodule. In fact this is the internal Hom evaluation,
by
$\Hom(b,UV)=\Hom(bV^*,U)$, and the evaluation is an equivalence
for an invertible module \cite[\S\S3--4]{ENOHomotopy}.
In particular $X\boxtimes_{\cB}X$ corresponds to the regular
object $\sum d_b b$. Its image in $\cM$ under the other component
of multiplication is $NX$. Hence this second bimodule functor,
viewed as a functor from $\cB$, takes $1$ to $X$, as its value
at $b$ is $b$ times its value at $1$. Both component functors
have only scalar bimodule endomorphisms, by evaluating at $1$.

Let $z$ be a fixed central line. The fixed-point condition gives
a bimodule isomorphism $z\otimes-\simeq-\otimes z$ on $\cM$,
by the description of the two center actions on an invertible
bimodule \cite[\S5]{ENOHomotopy}. Together with the original
crossings in $\cB$ these are natural crossings $c$ with all
objects. The tensor equation already holds when at least one
input lies in $\cB$. On $\cM,\cM$ compare passing $z$ through
both factors successively with passing it through the product.
After canceling the line the comparison is a bimodule automorphism
of multiplication. Indeed the mixed tensor equations give the
outer module naturalities and the balancing over the middle copy
of $\cB$. It is therefore given by two scalars, say $u$ at the
$\cB$ outputs and $v$ at the $\cM$ outputs. Rescale $c_X$ to
make $v=1$.

Compare the two associations of $XXX$ at output $X$.
The successive crossings agree before inserting the comparison.
In the left association the multiplier is $u$ on the channels
through $\cB$ and one on the others. The right association has
the corresponding multiplier for the last two factors. These
two channel projections are different. In fact the map
$\operatorname{coev}_X\otimes X:X\to XXX$ factors through
the unit on the left, but its composite with $X\otimes f$ for
any nonzero $f:XX\to X$ is nonzero by rigidity. Thus $u=1$.
This is the remaining crossing equation.
\end{proof}

\subsection{The dimension-sixteen obstruction}
We now use the notation of Lemma~\ref{li:projection}.
Compress from the $T$-fixed space of diagonal character $\eta$
of conductor $c$ to that of $\eta^{-1}$, writing brackets for
restriction followed by orthogonal projection. For odd $c$ the
notation $\eta(2)$ uses the character modulo $c$, regardless of
the parity of $n$. Define
\[
 \sqrt c\,H_\eta(l,m)=
 \begin{cases}
 \max\{|l+\eta(2)m|,|-l/2+\eta(2)m|,|m|\},&2\nmid c,\\
 \max\{|l|,2|m|\},&2\mid c .
 \end{cases}
\]
\begin{liinput}[Local compressions, {\cite[Lemma~6.19, (6.16)--(6.18) and proof]{LI}}]
\label{li:shell}
For $l,m\in\C$, $\|[lS+mR_2]\|\le H_\eta(l,m)$.
On a prime-power factor let $\lambda$ be the diagonal character,
of conductor $p^a$. Inflate to a higher level when necessary.
Let $E_i$ project onto invariants of the kernel of reduction
modulo $p^i$, with $E_0$ projecting onto all invariants.
On source vectors $z$ one has
\[
 E_i z=\operatorname{avg}_{t\in(p^i)}L(t)z,\qquad
 [S]=[S]E_i\qquad (i\ge\max(1,a)).
 \tag{\theliinput a}\label{li:levels}
\]
These two identities still hold with $U(p^i)$-fixed spaces of
the same diagonal types in place of the $T$-fixed spaces.
At $\lambda=1$ on the original spaces,
\[
 [S]=\frac{(p+1)E_0-E_1}p,\qquad
 \frac1{p-1}\sum_{h=1}^{p-1}[R_{ph}]=\frac{pE_1-E_2}{p-1}.
 \tag{\theliinput b}\label{li:trivial}
\]
At two the joint eigenvalue pairs of $[S]$ and $[R_2]$
lie among $(1,1)$, $(-1/2,1)$, $(0,-1)$ and $(0,0)$.

Throughout the following formulas take $p\nmid h$.
Then $[R_h]=\lambda(h)[S]$.
If $v_p(t)=j\ge1$ then $[L(tu)]=\lambda(u)[L(t)]$ for
$u\equiv1\bmod p^j$ or $u$ a square unit. For $1\le j<a$,
\[
 \Pi_1 L(t)z=\operatorname{avg}_{u\equiv1\bmod p^j}
          \overline{\lambda(u)}L(tu)z,\qquad
 \|[R_{p^jh}]\|\le\min(1,p^{j-a/2}).
 \tag{\theliinput c}\label{li:gauss}
\]
Only lower unipotent frequencies of conductor $p^{a+j}$ contribute.
The compression is supported on $E_{a+j}-E_{a+j-1}$.
For $j\ge1$ this support also holds at two if $b=\min(j,3)<a$,
with bound $\min(1,2^{b-a/2})$, and at odd $p$ if $a\ge2$ or
$a=1$ with $\lambda$ nonquadratic, with bound
$\min(1,2p^{1-a/2}/(p-1))$. Finally, for $a>0$,
\[
 \|\Pi_1 S z\|^2=p^{-a}\|E_a z\|^2,\qquad
 \|\Pi_1 R_2 z\|^2=2^{2-a}\|(E_{a+1}-E_a)z\|^2\quad(p=2).
\]
Only the second formula requires $p=2$. Both images have
inverse diagonal type.
\end{liinput}

For a spherical category let $e$ denote its dimension character,
$G=\Gal(K_e/\Q)$ for the abelian field $K_e=\Q(e)$, and $k=|G|$.
A character $\eta$ of $G$ gives a diagonal character by the
cyclotomic action. Put $\mathcal F(x)=\sum_{g\in G}\eta(g)g(x)$.
For a sphericalization take $e$ on the signed order. Write $J$
for the central lift of $\varepsilon$, of dimension and twist
$-1$, and also for tensoring by $J$. Let $\Lambda$ be diagonal
with $\Lambda_{YY}=S_{J,Y}/S_{1,Y}$.

\begin{licor}[Sectors and even rotations,
{\cite[Corollary~5.16 and its proof, proofs of Theorems~5.15 and~6.20]{LI}}]
\label{li:even}
The ordinary and signed sectors are the $+1$ and $-1$ eigenspaces
of $\Lambda$, respectively. One has
\[
 \Lambda_{A_V,A_V}=\varphi_V(\varepsilon),\qquad
 SJ=\Lambda S,\qquad JS=S\Lambda,\qquad
 \theta_{JY}=\Lambda_{YY}\theta_Y .
\]
Within each sector $u_V^\pm=(e_{A_V}\pm e_{JA_V})/\sqrt2$
has $J$-eigenvalue $\pm1$.

For $q=2^j$, $j\ge1$, choose a lift $\widetilde X$ of each
simple $X$ and put $z_q=\sum_X\nu_q(\widetilde X)[\widetilde X]_-$.
This central element is independent of the choices. One has
$\nu_q(\varepsilon\widetilde X)=-\nu_q(\widetilde X)$, and the full
class $\nu_q$ maps to $0$ and $2z_q$ in the ordinary and signed
orders, respectively. For $\sigma$
fixing the dyadic roots of unity at level $N$ and acting by
$q^{-1}$ on the odd part, the masses in \eqref{li:mass} satisfy
\[
 \sum_{V-}d_{VB}\frac{\varphi_V(z_q)}{f_V}
     =\sigma(Q_B)=Q_{B^{(-j)}},\qquad
 \sum_B(\dim B)\frac{\sigma(Q_B)^2}{Q_B}
     \le\sum_X|\nu_q(\widetilde X)|^2 .
\]
Here $B^{(-j)}$ denotes the $j$-fold inverse Frobenius twist.
For $q=2$ the last sum counts the self-dual simples downstairs.
\end{licor}

\begin{lithm}[Fourier bounds, {\cite[Theorem~6.20, (6.20) and proof]{LI}}]
\label{li:fourier}
For a spherical category put $b_V=\varphi_V(\nu_2)/f_V$,
where $\nu_2$ is the vacuum class of Lemma~\ref{li:induction}.
For $l,m\in\C$,
\[
 \frac1k\sum_V|l\mathcal F(1/f_V)+m\mathcal F(b_V)|^2
     \le H_\eta(l,m)^2 .
\]
Each module occurs once. For a sphericalization use quotient
codegrees, $q=1/E$, $b_V=\varphi_V(z_2)/f_V$ for signed modules and
\[
 P=k^{-1}\sum_{V+}|\mathcal F(1/f_V)|^2,\qquad
 Q=k^{-1}\sum_{V-}|\mathcal F(1/f_V)|^2.
\]
Then
\begin{align*}
 \frac{|l|^2}2P+\frac1k\sum_{V-}
  \left|\tfrac l2\mathcal F(1/f_V)+m\mathcal F(b_V)\right|^2
   &\le H_\eta(l,m)^2,\tag{\theliinput a}\label{li:signed}\\
 c(2P+Q)&\le4,\qquad c\max(P,Q)\le\gcd(c,4),\\
 \sqrt c\,|\mathcal F(q)|+cP&\le2 .
\end{align*}
If the Perron character has field $K_e$, then
$P\ge|\mathcal F(1/D)|^2$ and
$\sqrt c\,(2|\mathcal F(1/D)|+|\mathcal F(q)|)\le3$.

In both settings $1/f_V$ and the indicated $b_V$ lie in $K_e$.
They are Galois equivariant in $V$. The diagonal $D(a)$ sends
$e_{A_V}$ to $e_{A_{\sigma_a^{-1}V}}$ and acts by the same
permutation on the $J$-translates in the sphericalization.
Thus $z=k^{-1/2}\sum_g\eta(g)e_{A_{ge}}$ has type $\eta$.
On induction labels the coordinates of
$(lS+mR_2)z$ are the expressions inside the absolute values
divided by $\sqrt k$. In the sphericalization the ordinary
entries are $l\mathcal F(1/f_V)/(2\sqrt k)$, the $S$-entries
change sign on $J$-translates, and the $R_2$-entries there vanish.
The operator $R_2$ commutes with $J$. For
$z_\pm=(z\pm Jz)/\sqrt2$, the projections of $S z_+,S z_-$
onto the ordinary and signed $u_V^-$, respectively, have squared
norms $P,Q$. The ordinary $u_V^-$ span a twist-one space with
zero $S$-compression. If $P>0$, projecting $Sz$ there gives a
vector $b$ of squared norm $P/2$. The $S$-matrix from
$(z,\bar b/\|b\|)$ to $(\bar z,b/\|b\|)$ is
\[
 \begin{pmatrix}\mathcal F(q)/2&\sqrt{P/2}\\
                  \sqrt{P/2}&0\end{pmatrix},
 \qquad\text{of norm at most }1/\sqrt c .
\]
\end{lithm}

\begin{theorem}\label{thm:irrone}
If a complex fusion category of rank eight has a subcategory of
rank seven and an irrational simple dimension, it is near-group
on $C_7$.
\end{theorem}
\begin{proof}
The rank-seven subcategory is integral by \eqref{eq:corank}.
By Proposition~\ref{prop:corankmorita} it admits a rank-one
invertible bimodule. The singleton exclusions of
Section~\ref{sec:oneweak} apply verbatim to every nonsquare
$N$, leaving $N=7$. They use only the neutral ring and the
invertibility of the bimodule. For Lemma~\ref{lem:gtsquare}
the normalized module dimension at the single vertex is
$\sqrt N$. The only square on the integral rank-seven list
is $16$. The argument in Section~\ref{sec:hopf16} then gives
$\cB\simeq\Rep H$ for $H=H_{C:\sigma_1}$. We rule it out.

In this case $\sum_{i\in\Irr\cB}d_i\nu_2(i)=10$.
For a direct computation this sum is the trace of the antipode,
since on a self-dual matrix block the antipode is transposition
relative to its invariant form and has trace the dimension times
its sign. In the presentation of Section~\ref{sec:hopf16} the
function part contributes six, the number of involutive group
elements including the identity. In the other part the antipode
sends $e_{p,q}t$ to a scalar multiple of a basis element with the point
first inverted in the group and then acted on by
$(r,s)\mapsto(-r+s,s)$. More precisely its point is
$\big((-1)^q p+q,q\big)$, and at $q=0$ the scalar is one by
the antipode identity on $\Delta t$. Thus it fixes all four
vectors with $q=0$ and has no fixed point with $q=1$.

Put $m=16k$, $k\ge1$. The discriminant $c$ of
$\Q(\sqrt{4k^2+1})$ is odd and at least five. Let
$D=16+d^2$, $\nu=\nu_2(X)=\pm1$ and $y=(10+\nu d)/D$.
The quadratic compression of $ST^2S$ at odd conductor gives
\[
    \frac{10k-2\nu}{8\sqrt{4k^2+1}}
               =|y-y'|\le1/\sqrt c\le1/\sqrt5
\]
by Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, in the positive conjugate. The left
side with $\nu=1$ is increasing in $k$ and is $1/\sqrt5$
at $k=1$. Thus $m=N$ and Lemma~\ref{lem:coranklift} applies.

Here the group of lines of $Z(\cB)$ is elementary abelian of
order eight and the self-braiding of each is trivial. We give
the calculation. The algebra characters evaluate the functions
at $(2i,0)$ and $t$ at $(-1)^j$, for $i,j\in\F_2$. The four
grouplikes are the functions
$u_{ab}(p,q)=(-1)^{ap+bq}$. For a character $\chi$ a half-braiding
is given by a grouplike $u$ acting on each module. Indeed
naturality on the regular module gives an element of $H$ and
the tensor equation gives the grouplike condition. Linearity
requires the two winding maps
$(\chi\otimes1)\Delta$ and $(1\otimes\chi)\Delta$ to be related
by conjugation by $u$. They agree on functions since $(2i,0)$
is central, and differ on $t$ by $(-1)^{iq}$. Conjugation by
$u_{ab}$ gives $(-1)^{aq}$. Hence $a=i$, with the three
parameters $i,j,b$ adding modulo two. Also $\chi(u_{ab})=1$.

Since $\alpha^2=1$, its fixed space on $\F_2^3$ has dimension
at least two. These lines lift to $Z(\cC)$ and their images
in $\cC$ are distinct. Indeed the universal grading is trivial
by $X^2$, so the forgetful functor is injective on central lines.
Thus all four lines of $\cB$ lift. Take one which interchanges
two of the three twos and fixes the third, as in $\Rep(D_{16})$.
Its lift gives a central $\Rep(C_2)$ by the braiding computation
and uniqueness. On de-equivariantizing, the four lines give two,
the fixed two gives two more lines, the paired twos give one
two, and $X$ gives two simples of dimension $d/2=4+2\sqrt5$.
No such rank-seven category exists by \cite[Table~1]{R7}.
\end{proof}
\subsection{Integral corank one and permutation groups}
We next treat integral $d$ and $m>0$. Put $n=d-m=N/d$.
Divisibility of $D$ by $N$ gives integers
\begin{equation}\label{eq:oneparams}
       k=d/n>1,\qquad N=n^2 k,\qquad D=N(k+1),
                  \qquad m=n(k-1).
\end{equation}
We distinguish the stabilizer of a point, that of its block
and that of an ordered pair of distinct blocks.

\begin{lemma}\label{lem:twotrans}
For \eqref{eq:oneparams} there exists a finite group $G$ acting
faithfully and doubly transitively on $k+1$ blocks of $s$ points
each. It is transitive on ordered pairs of points in distinct
blocks. Let $H$ be a point stabilizer, $J$ its block stabilizer
and $L$ the stabilizer of two distinct blocks, taken in order.
Then
\begin{equation}\label{eq:twotrans}
 |G|=(k+1)k\,|L|,\qquad |H|=k\,|L|/s,\qquad
 s^2\mid |L|,\quad |L|\mid n^2,\qquad \Rep H\subseteq\cB.
\end{equation}
More precisely $\cC$ is the equivariantization by $G$ of a
multifusion category $\mathcal D$ with corners indexed by the
points and diagonal dimensions $n^2/|L|$. The subcategory $\cB$
comes from the within-block corners. For $s=1$ it is the
$H$-equivariantization of one diagonal corner. When in addition
$|L|=n^2$, some twisted group algebra of $L$ is a matrix algebra
of size $n$.
\end{lemma}

\begin{proof}
The character $\xi$ given by $\xi(b)=d_b,\ \xi(X)=-n$ has
codegree $n^2(k+1)$, so its induction label $A$ has dimension
$k$. It lies over $\cB$ since its restriction contains the unit
and $d\ge k$. It centralizes itself. Indeed
\[
             S_{A,A}=\xi(FA)/f_\xi=k^2/D .
\]
As all dimensions are positive, equality means that every
double braiding eigenvalue is one. Thus $A$ generates a symmetric
category with trivial twist, a Tannakian $\Rep G$ in $Z(\cC)$
\cite{DGNOaction}. Its representation $A$ is faithful.

Take modules for the function algebra of $G$ with tensor product
over this central algebra. Equivariantization recovers $\cC$
by \cite[Theorem~4.18 and Proposition~4.19]{DGNOaction}, in
the Karoubian version. The module category $\mathcal D$ is
semisimple by separability, and rigid since free modules have
duals and dominate. Its unit splits into simples indexed by a
transitive $G$-set $\Omega$ by simplicity upstairs. All corners
are nonzero. Indeed a sum of unit projections for a connected
component would act equally on the left and right of all objects,
hence in particular on free modules. Under adjunction the
corresponding map $1\to\operatorname{Fun}(G)$ in $\cC$ would
then commute with the half-braidings. In the center this space
has dimension one. Nonzero corners compose to nonzero corners
by rigidity.

We recall the dimension accounting. Write $a$ for the dimension
of a diagonal corner. The off-diagonal corners are invertible
bimodules, with their simple squared dimensions summing to $a$.
One may normalize dimensions by the positive spherical structure
on a linking category, or directly take
$d_U^2=\FPdim(UU^*)$ in the diagonal corner. This normalization
is multiplicative on composable products. Indeed the Perron
vectors on a corner agree for the left and right action, and
rigidity on $UV$ gives
$\FPdim(UVV^*U^*)=\FPdim(UU^*)\FPdim(VV^*)$ by linearity of
the dimension vector in the middle argument. On equivariant
objects the common row sum is the positive dimension.
On any one orbit of simples, the simples upstairs correspond
to projective representations of a stabilizer, with the
multiplier obtained by composing chosen identifications.
Their squared degrees sum to the stabilizer order. Thus the
dimension supported on any invariant set of $r$ ordered point
pairs is $r a |G|/|\Omega|^2$. In particular $D=a|G|$.
Objects supported on the unit summands give $\Rep H$.

The support in ordered point pairs of a simple upstairs is
one orbit. The union of the supports for $\cB$ is an equivalence
relation by rigidity and multiplication. The support of $X$
cannot be diagonal since $X$ generates and $|\Omega|>1$.
Here $\C[\Omega]$ contains $A$, since the multiplicity of a
$G$-representation $W$ in it is $[FW:1]$, by restricting the
constant bundle to a point. Neither can the support of $X$
coincide with that of any $b\in\cB$, since $Xb^*=d_b X$
would then have diagonal support. Consequently $X$ occupies
all the ordered pairs between different equivalence classes.
By the dimension calculation these classes number
$D/N=k+1$. In particular the action on them is doubly transitive.

The deleted permutation representation on these blocks is an
irreducible of dimension $k$ in $\C[\Omega]$. It must be $A$.
Indeed all induction labels except $1,A$ come from non-Perron
representations of $\cB$, extended by zero at $X$, and have
dimension $D/f\ge k+1$ since $f\le N$. This proves faithfulness
on blocks. Counting points and pairs gives \eqref{eq:twotrans},
where $a=n^2/|L|$ is an integer by algebraic integrality.
If $a=s=1$ there is one simple on a fixed exterior pair and
only one simple above its orbit, giving the matrix algebra
assertion.
\end{proof}

\begin{theorem}\label{thm:integralone}
There are three integral rank-eight rings of the form
\eqref{eq:corank} with $m>0$.
\[
\begin{array}{r l r r l}
 D&\cB\ \text{has the ring of}& d&m&\text{model}\\\hline
 56&\Vec_{C_7}&7&6&\Rep(\F_8\rtimes\F_8^\times)\\
 168&\Rep(H_{24})&12&10&
     \mathcal C(\mathrm{GL}_3(2),\omega,A_4)\\
 600&\Rep(\mathrm{SL}_2(3))&24&23&
      \Rep(\F_5^2\rtimes\mathrm{SL}_2(3))
\end{array}
\]
Here $H_{24}$ denotes the noncommutative ring example in
\cite[Table~1, row 14]{R7}.
\end{theorem}

\subsection{The possible point stabilizers}
Use Lemma~\ref{lem:twotrans} and the seventeen integral entries
of \cite[Table~1]{R7}. We give a few facts about possible group
representation subrings first.

\begin{enumerate}
\item At $N=24$ the only full group ring of characters on the
list is the ring of $\mathrm{SL}_2(3)$. Any group with that
ring has a unique involution. Indeed the subring on the lines
and the three-dimensional object gives the quotient $A_4$
(the order-twelve group with three linear characters). Its
kernel is central of order two. The preimage of the Klein
subgroup has order eight, with an order-three automorphism
cycling the nontrivial cosets. This leaves $Q_8$ or $C_2^3$,
since $D_8$ and $C_4\times C_2$ have no such automorphism and
$C_8$ has no Klein quotient. The elementary abelian case gives
an extra linear character, by splitting the action of order
three. This proves the claim. The proper subrings containing
a nonline are contained in the $A_4$ ring, for both entries,
as follows directly from the products in \cite[\S5]{R7}.

\item Neither ring at $48$ is a group character ring. Suppose
otherwise. The four lines and two twos would give a quotient
$P$ of order twelve with four linear characters. The kernel
$K_0$ has order four and the unique remaining irreducible
over its nontrivial characters forces transitivity on the
three, by restriction of the regular character. Thus $K_0$
is a Klein group and $P$ acts through $S_3$, since its
abelianization has order four. The order-two kernel of this
action on $P$ is central in $P$. Lift its generator to $u$.
It commutes with $K_0$ and its commutators define a $1$-cocycle
of $P$ on $K_0$. Every such cocycle is principal. Restrict
to the normal subgroup of order three, subtract a coboundary
by averaging, and the remaining values must be fixed by this
subgroup, hence zero. Adjusting $u$ gives a nonidentity
central element, impossible since the six-dimensional
representation is faithful and occurs in its own square.
Here the normal subgroup of order three is the unique
Sylow three in the order-six preimage of $A_3$.
\end{enumerate}

When $n=1$ we have $s=1$, $H$ has order $N$ and $G$ is sharply
doubly transitive. Its Frobenius kernel is elementary abelian.
Indeed it is regular by the Frobenius theorem and all its
nonidentity elements are conjugate. Thus $N+1$ is a prime
power. At prime degree $H$ is cyclic, impossible on the list.
The composite prime powers on the list are $8,25,49,121,361$.
The third was just excluded. In odd characteristic an involution
in a fixed-point-free linear group must be $-I$.
The character rings at $120,360$ are centerless, as one sees
from the absence of any second codegree equal to the group
order. This leaves the stated $7,24$.

Both possibilities occur. For order seven use multiplication
in $\F_8$. At $24$ take the binary tetrahedral group in
$\mathrm{SL}_2(5)$. For instance use quaternion generators
\[
 I=\begin{pmatrix}2&0\\0&-2\end{pmatrix},\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 K=IJ,\qquad R=(-1+I+J+K)/2 .
\]
Here $R$ has order three and cycles the quaternion pairs, giving
$Q_8\rtimes C_3\simeq\mathrm{SL}_2(3)$. No nonidentity element
has eigenvalue one by determinant one and coprimality with five.
In each case all nontrivial characters of the additive kernel
form one free orbit, giving just the required additional simple.

\subsection{Larger values of \texorpdfstring{$n$}{n}}
For $n>1$, the possible $(N,n,k)$ are as follows. The last
column gives the point and block possibilities $(|H|,s)$
after using \eqref{eq:twotrans} and subrings.
\[
\begin{array}{rrr|l}
 N&n&k & (|H|,s)\\\hline
 16&2&4 &(4,1),(8,1),(16,1),(8,2)\\
 24&2&6 &(12,1),(24,1),(12,2)\\
 48&2&12&(12,1)\\
 48&4&3 &(6,1)\\
 52&2&13&(52,1)\\
 60&2&15&\varnothing\\
 120&2&30&(120,1)\\
 360&2,3,6&90,40,10 &(360,1)
\end{array}
\]
Indeed $n^2\mid N$ and $s\mid n$, and the subring dimension
must be a multiple of $ks$ dividing $N/s$. At $48$ all proper
subrings have dimension dividing twelve since the six generates.
There is no order-three subgroup of the lines, and
$k=3$ requires $12|L|\mid24$ by the action on four blocks.
At $52,120,360$ the only proper subrings are pointed by the
normal subgroups of the displayed groups of \cite[Table~1]{R7}.
At $60$ the full ring is noncommutative and the proper
nonpointed subring has dimension twelve. It suffices to keep
upper lists, for instance at $16$.

At $16$ the possible orders are $20,40,80$. The last
does not divide $5!$. For the first two, the Sylow counts
force a normal Sylow five, whose normalizer in $S_5$ has
order twenty. Thus $s=1$, $H=C_4$ and the diagonal
corner has dimension four. It is integral since orbit induction
multiplies dimensions by integers. Thus it is pointed. An
order-four action on its three nonunit simples fixes one, which
would produce at least eight lines together with the unit.
At $48,k=12$ we have a sharply doubly transitive group of prime
degree thirteen, so the stabilizer must be cyclic, impossible.

At $24$, $s=1$ would give a group of order $84$ or $168$ on
seven letters. The former has normal Sylow seven, impossible
in the normalizer of order $42$. In the latter case the point
stabilizer has a unique involution. Every two-point stabilizer
in it has order four and would contain that involution, contrary
to faithfulness. We treat $s=2$ below.

At $52,120,360$ the whole rank-seven category is $\Rep H$ and
$|L|=n^2$. At $52$ a Sylow two of $H$ is cyclic, since its
abelianization has order four and is cyclic. This contradicts
the matrix algebra condition. At $120$ or at $360,k=40$ the
degree $p$ is $31$ or $41$. No divisor greater than one of
$120$ or $360$, respectively, is $1\bmod p$. A normal Sylow $p$
is impossible by its normalizer order $p(p-1)$.

For the other two cases at $360$ we give a direct group
argument. The ring of $H$ is that of $A_6$. Hence its nontrivial
conjugacy classes have sizes
\[
                        40,\ 40,\ 45,\ 72,\ 72,\ 90
\]
by the codegrees, or just by counting cycle types in $A_6$.
In particular every element of order three has centralizer of
order nine. Distinct Sylow threes intersect trivially.
At $k=10$ the group $L$ of order $36$ therefore has a normal
Sylow three. Indeed if there were four, the kernel of the
permutation action would have order divisible by three, giving
a normal three-subgroup or a common order-three subgroup in
the four normalizers. More explicitly, any element of order
three in this kernel belongs to every Sylow three, since each
has a normalizer of order nine. The Sylow two of $L$ cannot be
cyclic. Restricting the twisted regular representation to a
cyclic four would give each linear character nine times after
trivialization, whereas every multiplicity must be divisible
by six. Thus a Klein group acts without nonidentity fixed
points for any of its involutions on the abelian Sylow three.
Each such involution must act by inversion, a contradiction.

At $k=90$ the group $L$ must be Klein by the same restriction.
We give details on the involutions of $H$. A Sylow two has
order eight and contains a Klein subgroup. It is not elementary
abelian. Otherwise the class of size $90$ with centralizer of
order four could not occur, since a generator of such a class
is a two-element and would centralize the whole Sylow two.
Thus there are elements of order four. The Sylow two cannot
be abelian by the same argument. It is dihedral. Order-four
elements have centralizer of order four, so there is a single
class of involutions, of size $45$, with centralizers dihedral
of order eight. Each involution belongs to exactly two Klein
subgroups, giving thirty Klein subgroups in total.

For $x\in L\setminus1$ its fixed points on the $91$ blocks
number $1+90\cdot3/45=7$, since the remaining $90$ form $H/L$.
The common fixed points of $L$ number $1+|N_H(L)|/4$, at most
seven and odd by acting on the seven points with the remaining
involution. Conjugacy class size at most thirty gives
$|N_H(L)|\ge12$, and this order divides $24$ since
$C_H(L)=L$. It follows that there are seven common fixed
points. Every ordered pair of these points has stabilizer $L$
in $G$, so $N_G(L)/L$ acts sharply doubly transitively on them.
But its point stabilizer $N_H(L)/L\simeq S_3$ is not cyclic.

\subsection{The two-point blocks at dimension 168}
Here $k=6,n=s=2$, $G$ has order $168$ on seven blocks and
$H\simeq A_4$. Every corner has one simple of dimension one.
The restriction of the equivariant matrices to a block gives
$\cB$. Its diagonal gives $\Rep(A_4)$, and the action between
the two points of the block must give the three twos. The
action of $J$ on $H$ exchanges its two nonidentity linear
characters. To see this, $G\subseteq A_7$, since otherwise an
index-two subgroup of order $84$ normalizes its Sylow seven.
On the other six blocks $H$ acts transitively with stabilizer
of order two. Its centralizer there has order two, by
$|N_H(C_2)/C_2|=2$, and the nonidentity element is a product
of three transpositions. Thus no element of $J\setminus H$
can act by an inner automorphism. The outer automorphism of
$A_4$ inverts the linear characters. The linear characters
act freely on the three twos, by the products of the two rank-seven rings. Hence left
and right actions on those twos differ by inversion. This
gives row 14 of \cite[Table~1]{R7}.

Here is an explicit unitary construction. Take
$G=\mathrm{GL}_3(2)$ on the seven nonzero vectors, $J$ a
stabilizer $S_4$ and $H=A_4$ in $J$. On the fourteen cosets of
$H$, ordered pairs in distinct blocks form one free orbit.
Indeed at the blocks of $e_1,e_2$ the common stabilizer consists
of additions of $a e_1+b e_2$ to $e_3$. Its two signs are
$(-1)^b,(-1)^a$ by passing to the respective two-dimensional
quotients and using $\mathrm{GL}_2(2)\simeq S_3$.

To prescribe the associator, let $\epsilon$ be parity on $S_4$
and let $\beta$ be the mod-two cocycle of the central extension
$\mathrm{GL}_2(3)\to\mathrm{PGL}_2(3)=S_4$. Use the class
\[
   \gamma(x,y,z)=(-1)^{\epsilon(x)\beta(y,z)},\qquad
   [\omega]=\operatorname{cor}_J^G[\gamma].
\]
It is trivial on $H$ before transfer. Its restriction to the
common Klein stabilizer of two blocks is zero in cohomology.
Indeed it restricts trivially to every involution of $S_4$.
For transpositions this uses the order-two lift represented
by $\operatorname{diag}(1,-1)$, and the others are even.
The three cyclic restrictions detect $H^3(C_2^2,\C^\times)$,
as is seen in $H^4(C_2^2,\Z)$ from the two squares and the
product of the two degree-two generators. The restriction
and transfer formula now gives $[\omega]|_J=[\gamma]$,
since there are just two double cosets of $J$. Choose a
representative restricting to $\gamma$ by extending the
correcting cochain.

Take $H$-bimodules in $\Vec_G^\omega$ for the ordinary subgroup
algebra. Over the identity double coset we get $\Rep H$.
For $t\in J\setminus H$ the stabilizer is $H$ with multiplier
$(-1)^{\beta|_H}$ up to conjugation. Indeed in the bimodule
equations on the $t$-fiber the left and mixed associators have
even first argument, and the right one contributes precisely
$\gamma(t,h,h')$. The three projective simples are the spin
twos of $\mathrm{SL}_2(3)$, obtained by extending the
two-dimensional simple of $Q_8$ across $C_3$ and twisting by
its three characters. The remaining coset has trivial stabilizer,
giving one simple of dimension twelve. This realizes the
required ring.

\subsection{The two-object corner at dimension 192}
It remains to rule out $N=48,\ n=4,\ k=3$. In
Lemma~\ref{lem:twotrans} we have $s=1,\ G=S_4,\ H=S_3$,
and $L=C_2$. A diagonal corner $\mathcal A_i$ has dimension
eight, and $\mathcal A_i^{S_3}$ has four lines, two twos and
one six. The two twos and four lines are accounted for by two
fixed lines in $\mathcal A_i$, since the unit alone yields
only two lines and every other line upstairs must come from
a fixed line. We used $H^2(S_3,\C^\times)=0$, as is seen by
normalizing projective lifts of the generators of orders three
and two. There is exactly one orbit left. It is free, as a
nontrivial subgroup of $S_3$ has trivial multiplier group
and more than one representation. It consists of six lines.

Consequently $\mathcal A_i$ is pointed on a group $Q$ of
order eight with an $S_3$-action fixing two elements and
permuting the other six freely. Only $Q_8$ is possible. Among
the other groups only $C_2^3$ admits an automorphism of order
three, and an involution there fixes at least four elements.
The second fixed line is the central element $z_i$ of order two.

Take points $i,j$ and let $t$ be the transposition fixing them.
The corner $\mathcal D_{ij}$ has two simples interchanged by
$t$. Indeed the equivariantization on that ordered pair must
have rank one and $H^2(C_2,\C^\times)=0$. Left and right line
actions are transitive, by indecomposability. Their stabilizers
$P_i,P_j$ have order four, hence are cyclic and normal. The
involution $t$ preserves them, acts by inversion on them, and
fixes no other subgroup of order four on either side.
The pointed associator is trivializable on each $P_i$ by the
fixed module simple.

Form the algebras $B_i=1+z_i$ and $B_j=1+z_j$ in the diagonal
corners. Both can be made equivariant for $t$. In fact on
$\Vec_{P_i}$ the inversion functor can be taken with trivial
tensorator since $H^2(C_4,\C^\times)=0$. Its square comparison
is an inversion-invariant character by coherence. It is
therefore trivial on the square $z_i$. The same argument works
at $j$. Passing to the bimodule corners for these two algebras
now gives an involution on their simple classes.

Both new diagonal corners are pointed of order eight, with a
natural quotient $Q_8/\langle z_i\rangle$ or
$Q_8/\langle z_j\rangle$, respectively. Indeed each free orbit
of the central line has two bimodule structures, since the
stabilizer in the two-sided action is cyclic of order two.
In the off-diagonal corner each of the two original vertices
admits four choices of bimodule structure. To see this, the
commutation scalars of the two stabilizers $P_i,P_j$ form a
bicharacter, as in Lemma~\ref{lem:gap}. Its restriction to their
two square subgroups is trivial. Thus the two involutions at
that vertex commute and can each be normalized independently.
These eight bimodules all have dimension one, since the new
corner has squared dimension eight.

Fix such a simple $p$ and write $t(p)=vp$ for a line $v$ in
the new left corner. Its line action is free since $pp^*=1$.
Thus $t(v)v=1$. The image of $v$ in $Q_8/\langle z_i\rangle$
must be fixed by $t$, and therefore lies in
$P_i/\langle z_i\rangle$. Its action cannot change the
underlying vertex. Indeed multiplication by $v$ over $B_i$
is a summand of multiplication by its underlying object, whose
two constituents lie in $P_i$. This contradicts the required
interchange of the two vertices. It completes the proof of
Theorem~\ref{thm:integralone}.%

\section{Seven invertibles}\label{sec:seven}
\begin{theorem}\label{thm:seven}
The near-group ring $C_7+m$ is categorifiable over $\C$
precisely at the levels
\[
                         m=0,\ 6,\ 7,\ 14,\ 42 .
\]
Each level admits a unitary categorification.
\end{theorem}
\begin{proof}[Reduction to the constructions]
The first two models have already occurred in
Theorems~\ref{thm:weak} and \ref{thm:integralone}. Suppose
$d$ irrational and $m=7k$ with $k\ge2$, using
Proposition~\ref{prop:corankmorita}. Take a positive
conjugate by \cite[Lemma~4.1]{DongNear}, and denote the
quadratic conductor by $c$. Set
$\Delta=7(7k^2+4)$, $p=1/D$, $y=(1+\nu d)/D$,
$\nu=\nu_2(X)=\pm1$. On the difference of the two vacuum
labels the diagonal entries of $S,ST^2S$, in a unit vector,
are respectively
\[
           p-p'=-k/\sqrt\Delta,\qquad y-y'=(2\nu-k)/\sqrt\Delta.
\]
The first compression gives $c\le49+28/k^2\le56$
(Lemma~\ref{li:projection}). The squarefree part of $\Delta$ is
seven times a quadratic residue modulo seven. Of the fundamental
discriminants $21,28,56$ divisible by seven this removes $21$.
For even conductor use $2S+ST^2S$ as in Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}.
We get
\[
                   c(3k-2\nu)^2\le4\Delta .
\]
At $c=56$ this gives $k\le2$ and at $c=28$ it gives $k\le6$.
For $28$ we require $7k^2+4$ square, leaving only $k=6$
in this range. In both cases $\nu=1$. We give constructions at levels
seven and fourteen below. For level forty-two
use Theorem~\ref{thm:a4}.
\end{proof}

\subsection{A common formula for the two unitary categories}
We give explicit solutions of the equations of
\cite[Lemma~7.4 and Theorems~8.6--8.7]{IzumiNear}. In
particular the level fourteen assertion is an associator
construction. The formulas below separate the Fourier
phase from a two-by-two coefficient matrix. The latter
also separates the two Gram equations into scalar tests.

For the calculation put
\[
 s=\sqrt7,\quad w=\exp(2\pi i/7),\quad
 \langle g,h\rangle=w^{gh},\quad a(g)=w^{3g^2},\quad
 c_*=-i,\qquad g,h\in\F_7 .
\]
Take all $\chi_j$ trivial, all $c_j=c_*$, the sign $+1$
and ordinary coordinate conjugation on the multiplicity
space $\C^k$, with indices in the additive group $P$ of
order $k=1,2$. Then $a(g+h)w^{gh}=a(g)a(h)$ and
$\sum a(g)=-is=s c_*^{-3}$. Denote Izumi's
$b_{t,u}^{r,j}(g)$ by $b_{rjtu}(g)$. Set
\begin{equation}\label{eq:c7b}
 b_{rjtu}(g)=
 \begin{cases}
    s^{-1}F_{r+t,r+j}(g)& r+j+t+u=0\text{ in }P,\\
    0&\text{otherwise},
 \end{cases}
 \qquad F_{xy}(g)=w^{2g^2}M_{xy}(g).
\end{equation}

For $g\ne0$ put $u_g=w^{g^2}+w^{-g^2}$,
$v_g=w^{2g^2}+w^{-2g^2}$ and $\chi(g)=(\frac g7)$.
Use $[a,b,c]_g=a+b u_g+c v_g$.
The square roots following $i$ in the definitions of $z$
are positive.

\paragraph{Level seven.}
Here $d=(7+\sqrt{77})/2$, $t=\sqrt{11}$, $z=i\sqrt{(st-7)/56}$.
There is a single entry
\[
 \begin{aligned}
 M_{00}(0)&=(s-t)/2,\\
 M_{00}(g)&=\tfrac1{28}[7t-9s,7t-s,7t-5s]_g
                      +z\chi(g)[3,1,1]_g \qquad(g\ne0).
 \end{aligned}
\]

\paragraph{Level fourteen.}
Here $d=7+2\sqrt{14}$, $t=\sqrt2$,
$z=i\sqrt{(3s-7)(1+t)/112}$. Write
\[
       (M_{00},M_{01},M_{10},M_{11})
         =\left(f,m,\frac{u-iv}2,\frac{u+iv}2\right).
\]
At zero use
\[
     (f,m,u,v)(0)=((s-2t-1)/2,(s-2t+1)/2,1,1).
\]
At nonzero $g$ use the four rows below in order. Each entry
is the indicated linear polynomial in the basis $1,u_g,v_g$
in the first table divided by $56$, plus $z\chi(g)$ times
the corresponding polynomial in the second table.
\[
\begin{array}{c|rrr}
 &1&u_g&v_g\\\hline
 f&14+35t-16s+st&14+7t-8s-3st&14+21t-12s-st\\
 m&-14-7t-st&-14-7t+3st&-14+7t+st\\
 u&-28+42t-16s-2st&-28+14t-8s+6st&-28+14t-12s+2st\\
 v&8st&4st&28-8st
\end{array}
\]
\[
\begin{array}{c|rrr}
 &1&u_g&v_g\\\hline
 f&3&1&1\\
 m&5-3t+2s-st&-1&2-2t+s-st\\
 u&10-6t+4s-2st&6-3t+2s-st&3-t+s\\
 v&0&-4+3t-2s+st&-3+4t-s+st
\end{array}
\]

\subsection{Verification of the formulas}
Conjugation, symmetry and rotation in (8.15)--(8.23) of
\cite{IzumiNear} reduce to
\begin{equation}\label{eq:c7r}
 \overline{M_{xy}(g)}=M_{x,x+y}(-g),\qquad
 \sum_j w^{gj}F_{xy}(j)=-is\, w^{3g^2}F_{y,x+y}(g).
\end{equation}
The two contractions at zero both say
$\sum_y M_{0y}(0)=-s/d$. For the quadratic equations
at level seven the squared moduli are $1$ away from zero
and $7/d^2$ at zero. For level fourteen, the flattening with
rows $(r,t)$ and columns $(j,u)$ splits, after removing
$w^{2g^2}/s$, into the two matrices
\[
  \begin{pmatrix} f&m\\m&f\end{pmatrix},\qquad
  \begin{pmatrix}M_{10}&M_{11}\\M_{11}&M_{10}\end{pmatrix}.
\]
The squared moduli of $f+m,f-m,u,v$ are
$1-14[g=0]/d,1,1,1$, respectively. This verifies the two
Gram equations, since $7/d^2=1-14/d$ in this case.

For the cubic identity write $B_{rjtu}=b_{rjtu}$ as in
\eqref{eq:c7b}. In this notation (8.24) is
\begin{multline}\label{eq:c7cubic}
 \sum_{g\in\F_7,\ q,n,t_0\in P}
 \overline{B_{vlqn}(g)}B_{rut_0n}(g+h)B_{pxqt_0}(g+j)\\
 = w^{-hj}\sum_{y\in P}B_{pyvr}(j)B_{xlyu}(h)
          +\frac{i}{sd}[r=u][l=v][x=p].
\end{multline}
Here $c_*\overline{c_*}=1$ on the left, and the last
term has the sign of $-c_*$. In particular the choice of
a square root in $s$ is used in both terms of the identity.

The script \rankfile{checks/seven.py}{\texttt{checks/seven.py}}
checks (8.15)--(8.23) of \cite{IzumiNear} by exact substitution
and evaluates both sides of
\eqref{eq:c7cubic} for every
$(v,l,r,u,p,x,h,j)\in P^6\times\F_7^2$. All $49k^6$
differences vanish in the quotient with relations
\[
  1+w+\dots+w^6=0,\quad s^2=7,\quad t^2=11\ \text{or }2,\quad
  z^2=\begin{cases}(7-st)/56&k=1,\\(7-3s)(1+t)/112&k=2.\end{cases}
\]
Use $is=1+2(w+w^2+w^4)$, $1/d=(d-7k)/7$,
$\bar w=w^6$, $\bar z=-z$. Thus every equality is an
identity of rational coefficient vectors of length at most
$48$. Evaluation at the displayed complex values preserves
these identities. This proves Theorem~\ref{thm:seven}.%

\subsection{The extremal near-group problem}\label{sec:extremal}

For an odd prime $p$, write $C_p+m$ for the based ring with
group of lines $C_p$ and one further simple $X$, with
\[
       gX=Xg=X,\qquad X^2=\sum_{g\in C_p}g+mX.
\]
How large can $m$ be for a complex fusion category?
Schopieray proposed $m<p^2$ in
\cite[Conjecture~4.7]{SchNear}. The unitary example
$C_5+40$ exceeds this bound. The largest multiplicities at
three, five and seven suggest a bound in terms of a quadratic unit.

Let $\varepsilon_p=v_p+u_p\sqrt p$ be the least real unit
greater than one of norm one in $\Z[\sqrt p]$. Equivalently,
$(v_p,u_p)$ is the least positive integer solution of
\[
                     v^2-pu^2=1.
\]
At five, for example, both coefficients must be integers,
even though the maximal order also has half-integral elements.

\begin{question}\label{que:extremal}
For every odd prime $p$, does a complex categorification
of $C_p+m$ imply
\[
                       m\le 2pu_p\,?
\]
For which primes is equality attained?
\end{question}

For $p=3,5,7$ the proposed bound is sharp.
The last column gives the proofs of existence and maximality.
\[
\begin{array}{rrrrl}\toprule
 p&v_p&u_p&\max m=2pu_p&\text{Proof}\\ \midrule
 3&2&1&6&\text{\cite[Theorem~10.19]{IzumiNear} and the argument below}\\
 5&9&4&40&\text{\cite[Theorems~18.1 and~23.1]{R6}}\\
 7&8&3&42&\text{Theorems~\ref{thm:seven} and~\ref{thm:a4}}\\
 \bottomrule
\end{array}
\]
At five the cited theorems are on
\href{https://raw.githubusercontent.com/sebastienpalcoux/grothendieck-ring-classification/main/manuscripts/revised/rank6.pdf\#page=61}{p.~61}
and \href{https://raw.githubusercontent.com/sebastienpalcoux/grothendieck-ring-classification/main/manuscripts/revised/rank6.pdf\#page=89}{p.~89}
of the rank-six paper. Each maximum in the table is
attained by a unitary category. To check the least solutions,
the lists of $1+pa^2$ for $1\le a\le u_p$ are respectively
$(4)$, $(6,21,46,81)$ and $(8,29,64)$.

\paragraph{The least unit.}
For completeness, such a unit exists for every $p$.
For each integer $N\ge2$, put the $N+1$ fractional parts of
$j\sqrt p$, $0\le j\le N$, in $N$ equal subintervals of
$[0,1)$. Two in the same subinterval give integers $x,y$
with $1\le y\le N$ and $0<|x-y\sqrt p|<1/N$. Thus
$0<|x^2-py^2|<2\sqrt p+1$. Infinitely many distinct pairs
occur, since no fixed pair works for arbitrarily large $N$.
Choose two with the same nonzero norm $h$ and the same two
residues modulo $|h|$. Their quotient, with the larger
$x+y\sqrt p$ in the numerator, belongs to $\Z[\sqrt p]$.
Indeed, writing $z,w$ for these two numbers, we have
$z\bar w\equiv w\bar w=h\equiv0\pmod{|h|}$ and
$z/w=z\bar w/h$. This quotient
has norm one and exceeds one. Bounded intervals in $[1,\infty)$
contain only finitely many such units, since the conjugate is
the reciprocal and the two coefficients are therefore bounded.
This gives the least one. For $z>1$ of norm one the second
coefficient is $(z-z^{-1})/(2\sqrt p)$, increasing with $z$.

\paragraph{Why the Pell equation occurs.}
Suppose $m>p$ and $C_p+m$ is categorifiable. We spell out
the input from Schopieray, Wang and Yu. Their group order $n$
is $p$ and their level $\ell$ is our $m$. A pseudo-unitary
conjugate suffices, since Galois conjugation preserves the
fusion rules \cite[discussion following (5)]{SWY}.
By \cite[Lemma~6.1]{SWY}, $p\mid m$, since the exceptional
level $p-1$ is below our range. Write $m=pk$. As $p$ is odd
and $k>1$, \cite[Corollary~3.10(4)]{SWY} gives $k=2a$ with
$a\in\Z_{>0}$. Hence
\[
 d=\FPdim(X)=pa+\sqrt{p(1+pa^2)},\qquad
 D=p+d^2=2p+md .
\]
Write $1+pa^2=sb^2$ with $s$ squarefree and $b>0$.
Then $p\nmid sb$, so that $\Q(D)=\Q(d)=\Q(\sqrt{ps})$.
In particular
\[
     \Q(D)=\Q(\sqrt p)
     \quad\Longleftrightarrow\quad s=1
     \quad\Longleftrightarrow\quad b^2-pa^2=1 .
\]
In this case $d=\sqrt p\,(b+a\sqrt p)$. The proposed bound uses the first positive Pell solution
in this field and applies to multiplicities in every field.

Let $f$ be the conductor of $\Q(\sqrt{ps})$.
By \cite[Proposition~6.2, equation~(53)]{SWY},
\[
  k^2 f\le \Delta=p(pk^2+4),\qquad
  f=\begin{cases}ps&ps\equiv1\pmod4,\\4ps&\text{otherwise}.\end{cases}
\]
Indeed $ps$ is squarefree, so the displayed conductor is the
fundamental discriminant. Dividing by $4pa^2$ gives
\begin{equation}\label{eq:pellconductor}
 \frac fp\le p+\frac1{a^2}\le p+1,\qquad
                      sb^2\equiv1\pmod p .
\end{equation}
Thus $s$ is a nonzero square modulo $p$. At three we have
$s\le4$, and the only squarefree possibility congruent to
one modulo three is $s=1$. Hence $4\le3+1/a^2$, forcing
$a=1$. This proves the upper bound in the first row.

\begin{proposition}\label{prop:extremalthirteen}
If $C_{13}+m$ is categorifiable over $\C$ and $m>13$, then
\[
             m=26a_j,\qquad
             b_j+a_j\sqrt{13}=(649+180\sqrt{13})^j
             \quad\text{for some }j\ge1 .
\]
In particular $4680\mid m$. Either $m=4680$ or
$m\ge 6\,074\,640$.
\end{proposition}

\begin{proof}
By \eqref{eq:pellconductor}, $s\le14$. The nonzero squares
modulo thirteen are $1,3,4,9,10,12$, obtained by squaring
$1,\ldots,6$. In the interval $[1,14]$, squarefreeness
therefore leaves $1,3,10,14$. For $s=10,14$ we have
$f/13=4s>14$. If $s=3$, the equality $1+13a^2=3b^2$
gives $a^2\equiv-1\pmod3$, which is impossible. Thus $s=1$.

We give the unit calculation to avoid a search up to $180$.
Put $\eta=18+5\sqrt{13}$, of norm $-1$. There is no
unit $\alpha=x+y\sqrt{13}$ in $\Z[\sqrt{13}]$ with
$1<\alpha<\eta$. Indeed its conjugate is $\pm\alpha^{-1}$,
so $x,y>0$ and
\[
       2y\sqrt{13}\le\alpha+\alpha^{-1}
                   <\eta+\eta^{-1}=10\sqrt{13}.
\]
For $y=1,2,3,4$ the numbers $13y^2$ are $13,52,117,208$,
none at distance one from a square. For any unit $\beta>1$
in this order, choose $r\ge0$ with
$\eta^r\le\beta<\eta^{r+1}$. The unit $\beta\eta^{-r}$
lies in $[1,\eta)$ and hence equals one. The norm of
$b+a\sqrt{13}$ is one, so the exponent is even. Now
$\eta^2=649+180\sqrt{13}$, as asserted.

Multiplication gives $a_{j+1}=180b_j+649a_j$.
Since $a_1=180$, induction gives $180\mid a_j$ for every $j$.
The sequence increases strictly, with
\[
 26a_1=4680,\qquad
 26a_2=26\cdot 2\cdot649\cdot180=6\,074\,640 .\qedhere
\]
\end{proof}

At thirteen every positive power in
Proposition~\ref{prop:extremalthirteen} satisfies
\eqref{eq:pellconductor}, since $f=13$. The proposed
bound would leave $4680$ as the only possible multiplicity
above $13$. Proving the bound at this prime amounts to
excluding all powers $j\ge2$, independently of whether
the first power is realized.%

\section{Modular data at level forty-two}\label{sec:fortytwo}

At the last level of Theorem~\ref{thm:seven}, the central
induction argument of \cite{SWY} admits a converse that
requires only a dimension list and failure of complete
anisotropy for a pseudo-unitary modular category.
Theorem~\ref{thm:a4} proves existence independently
of this criterion.
Write
\[
  d=21+8\sqrt7,\qquad r=1+6d,\qquad \alpha=2+6d,\qquad
  D=7+d^2=7\alpha=16\sqrt7\,d.
\]

\begin{theorem}\label{thm:fortytwo}
The ring $C_7+42$ is categorifiable over $\C$ if and only if
there is a pseudo-unitary modular category $\cD$ with the
following simple dimensions and a nontrivial connected
\'etale algebra:
\[
\begin{array}{c|rrrrrr}
\text{dimension}&1&r&\alpha&d&2d&4d\\
\text{number}&1&1&3&6&6&5 .
\end{array}
\]
Every such algebra has object $1+y$, where $d_y=r$.
In the forward direction $\cD$ can be taken as the centralizer
of the lines in the center of a positive conjugate. Its modular
data are determined up to complex conjugation and relabeling.
\end{theorem}

\subsection{The algebra determines the near-group rules}
Suppose first that $\cD$ exists with such an algebra $B$.
The dimension of $\cD$ is $(16d)^2$. Set $x=\FPdim(B)$.
The categories of modules and local modules have dimensions
$(16d)^2/x$ and $H=(16d)^2/x^2$, respectively
\cite[(18), Corollaries~3.30 and~3.32]{DMNO}.
Write $x=a+bd$ with $a,b$ positive integers. If $u,v$ are the
multiplicities at $y$ and at the three $\alpha$'s in total,
then $a=1+u+2v$, $b\ge6(u+v)$. Since $x\le16d$,
we have $b\le15$ and $a\le5$. Use primes for conjugation over
$\Q$. As $H\ge H'$ by the Perron bound applied to the local
simples,
\[
 |a+bd'|\ge -d'(a+bd)/d .
\]
The negative branch is excluded by $a>0$. Thus $b\le3a$.
The norm of $H$ is integral so
\[
           a^2+21ab\le N(x)=a^2+42ab-7b^2\mid256\cdot7 .
\]
In fact $N(x)\mid256$ since $7\nmid a$. If $a\ge3$ then
$b\ge6$, impossible. If $a=2$ we must have $u=1,v=0,b=6$,
as desired. If $a=1$, the norms at $b=1,2,3$ are $36,57,64$,
leaving $x=1+3d$.

In this last case $H=28$. An invertible local module would have
underlying dimension $x$, so would contain the unit since $x<r$.
By free-module adjunction it would be the unit module. Here we used
that the underlying dimension of a module $M$ is $x\FPdim M$,
by the positive eigenvector of the action of the free modules,
normalized at $B$. In particular all local dimensions belong
to $\Q(\sqrt7)$. Their squares are integers dividing $28$ by
weak integrality and the modular codegrees. This leaves
$1,2,\sqrt7$. With one line the only partition is five twos
and one $\sqrt7$, say $P$. Each two times $P$ gives $2P$, so
each occurs twice in $PP^*$, impossible.

We have proved $B=1+y$ as an object. Thus $\cD_B$ has dimension
$D$ and contains the local category of prime dimension seven,
which is pointed \cite[Corollary~8.30]{ENO}. The column of the
conjugate dimension character of $\cD$ has codegree $(16d')^2$,
hence is at $y$ since $-d/d'=r$. By symmetry the eigenvalues
of $N_y$ are
\[
      r\,d_j'/d_j=r,\ r^{-1},\ 1,\ -1
\]
at $1,y$, the three labels $z_h$ of dimension $\alpha$, and
all remaining labels, respectively. For $d_a=d$ one has
$S_{a1}=-S_{ay}=1/16$. Diagonalize $1+N_y$, using
$2+r+r^{-1}=256$. We get
\[
              1+N_{ya}^a=1+2\sum_h|S_{a z_h}|^2 .
\]
The sum of $N_{ya}^a$ over all six $a$ is strictly below six
by the nonzero vacuum entries in these three unit columns.
For some $a$ the free module $X$ on $a$ is therefore simple by
adjunction. Its dimension $d$ and the seven lines exhaust $D$
in squares. This gives $C_7+42$ by rigidity.

\subsection{All seven lines lift}
Conversely, suppose $C_7+42$ is realized, and take a positive
conjugate. By \cite[Proposition~3.1]{SWY} the central simples
forget as follows, writing $X$ for the noninvertible:
\[
\begin{array}{cl}
g+\ell_g X,\quad g+(6-\ell_g)X
      &\text{one pair per line, }0\le\ell_g\le3,\\
g+h+6X &\text{one per unordered pair of distinct lines},\\
m_jX &\text{all remaining labels }W_j.
\end{array}
\]
By \cite[Proposition~18.2]{R6} every line has a unique
invertible lift. Indeed $d$ is irrational and the
multiplicity $42$ is positive. Hence $\ell_g=0$ throughout.
At the unit the two labels are $\one,y$.

\subsection{A sharp twist inequality}
The center now factors as a pointed modular category on $C_7$ and
a modular category $\cD$ \cite[Corollary~3.15 and \S4]{SWY}.
Write $\zeta=e^{2\pi i/7}$, and choose the generator and the
orientation so that the pointed twist is $\zeta^{g^2}$. In the
complement we have $1,y$ of twist one, the three labels $z_h$
above $\{h,-h\}$ of twist $\zeta^{-h^2}$, and a set $J$ of
dimensions $m_j d$ and twists $\eta_j$. The algebra $1+y$
of \cite[Proposition~3.1]{SWY} lies in this full subcategory.
Total dimension and the first two indicators of $X$ give
\[
 \sum_{j\in J}m_j^2=110,\qquad
 \sum_{j\in J}m_j^2\eta_j^n=-18+(48-16\nu_n(X))i,\quad n=1,2.
\]
Indeed in the induction formula multiply by $D$ and divide out
the pointed Gauss sum $i\sqrt7$ at both powers. The terms besides
$d\sum m_j^2\eta_j^n$ are $6r+6\alpha\sum_{h=1}^3\zeta^{-nh^2}$.

The only possible twist primes are two and seven
\cite[Corollary~3.10]{SWY}. Average over cyclotomic automorphisms
fixing $i$, writing $P$ for the average. For every such root
of unity $t$,
\[
       2\Im P(t)+\Re P(t^2)+\Im P(t^2)\le1 .
\]
On the $2$-primary part the expression is one at
$1,-1,i,\lambda,-\lambda$, $\lambda=e^{\pi i/4}$, is $-3$
at $-i$, is $-1$ at the two other primitive eighth roots and
zero at higher orders. The odd part multiplies this by $-1/6$
at order seven and by zero at higher orders. The weighted sum
is $96-18+48-16=110$, since $\nu_2(X)=1$.
Thus every label attains equality. The mass and the two moments
give
\[
\begin{array}{c|ccccc}
 & A&B&C&L&M\\ \hline
 \eta&1&-1&i&\lambda&-\lambda\\
 \sum m_j^2&6&24&48&16&16 .
\end{array}
\]
In particular the exponent is $56$.

\subsection{Recovering the rank}
Use the normalized $S$ of $\cD$. By \cite[(43)]{SWY},
\[
\begin{aligned}
 S_{11}=S_{yy}&=1/(2\sqrt7)-3/16,& S_{1y}&=1/(2\sqrt7)+3/16,\\
 S_{1z_h}=S_{yz_h}&=1/\sqrt7,& S_{z_hz_k}&=(\zeta^{2hk}+\zeta^{-2hk})/\sqrt7,\\
 S_{1j}=-S_{yj}&=m_j/16,& S_{z_hj}&=0\quad(j\in J).
\end{aligned}
\]
The pointed factor has central charge $i$ by its Gauss sum
and the full center has central charge one. Thus $\cD$
has central charge $-i$, so $STS=-iT^{-1}ST^{-1}$ and
$s=S,t=-iT$ give a modular representation of level 56.

Let $u_j$ denote coordinate vectors.
Put $e=(u_1-u_y)/\sqrt2$, $p=(u_1+u_y)/\sqrt2$ and
$v_H=\sum_{j\in H}m_j u_j$ on each of the five parts above,
$v=\sum_H v_H$, $\kappa=1/(8\sqrt2)$. The span $U$ of
$e$ and the $u_j$, $j\in J$, is invariant. Write
\[
 Se=-\tfrac38 e+\kappa v,\qquad
 S v_H=\kappa\|v_H\|^2e+x_H,\qquad x_H\in\C^J .
\]
Each $x_H$ is real since $S^2$ is duality, fixing $v_H$.
Its entries are also fixed by $\sigma_{29}$ on $\Q(\zeta_{56})$.
Indeed this automorphism acts on columns of $S$ by a signed
permutation preserving twists since $29^2\equiv1\bmod56$
\cite[Theorem~II]{nearDLN}. It fixes the positive first row
and thus permutes the labels preserving dimensions with no
sign changes. Hence it fixes each $v_H$ under that permutation.

Taking the $J$-parts in $S^2e=e$ and $STS e=-iT^{-1}Se$ gives
\[
 \sum_H x_H=\tfrac38 v,\qquad
 x_A-x_B+i x_C+\lambda(x_L-x_M)=\tfrac38 v-iT^{-1}v .
\]
Separate the $\sigma_{29}$ signs, since $\sigma_{29}\lambda
=-\lambda$, then real and imaginary parts. Applying $STS$
to $v_C$ gives the last two sums below:
\begin{align*}
 x_A-x_B&=\tfrac38v-v_C,& x_C&=-v_A+v_B,&
 x_L-x_M&=-v_L+v_M,\\
 x_A+x_B&=\tfrac38v-v_A-v_B,&&&
 x_L+x_M&=2v_A .
\end{align*}
Thus $K_0=\langle e,v_H:H=A,B,C,L,M\rangle$ is invariant.

Put $P=ST^2S$. The preceding entries give $P_{ee}=i/4$,
$P_{pp}=-i/\sqrt7$, $P_{ep}=0$ and
\[
                (P_{1j})_{j\in J}=(i v_A-v_B)/8 .
\]
In the modular indicator formula \cite[Theorem~7.5]{NS},
inserting Verlinde yields
$\nu_2(j)=\sum_h(S_{jh}/S_{1h})|P_{1h}|^2$. Hence
\[
 (\nu_2(j))_{j\in J}
   =\left[d\left(\tfrac18-\tfrac1{2\sqrt7}\right)^2+
 d'\left(\tfrac18+\tfrac1{2\sqrt7}\right)^2\right]v+
 \tfrac14(x_A+x_B)=\tfrac14(v_C+v_L+v_M).
\]
In $C,L,M$ all multiplicities are four, giving $3,1,1$
self-duals. In $A,B$ we have dual pairs, so $A$ consists of
three pairs of multiplicity one. On the duality-even part
$W$ of $U\ominus K_0$ the eigenvalues of $t$ are
$-i,i,1$ with multiplicities $2,|B|/2-1,2$ respectively.
Here $s^2=(st)^3=t^4=1$, giving a representation of $S_4$.
As $t$ is conjugate to its inverse in this group, $|B|=6$.
Each multiplicity in $B$ is one or two by $m_j^2\mid256$
and $2m_j^2\le24$. Thus all are two. This proves the dimension
assertion.

\subsection{The residual blocks}
Index the pairs of $A,B$ by $a_j,a_j^*$ and $b_j,b_j^*$ and
the three elements of $C$ by $c_j$. Write $f,g$ for the unique
elements of $L,M$. For $a,b$ use the orthonormal vectors
$a_j^\pm=(u_{a_j}\pm u_{a_j^*})/\sqrt2$, and similarly for $b$.
Write $J_3$ for the all-ones three by three matrix.

The representation on $W$ is twice the sign twist of the standard
representation of $S_4$, by the eigenvalues of a four-cycle.
On one copy take $t=(1234)$ and $s=(12)$. In the sign twist
of the zero-sum permutation space the latter acts by
$-I+2ww^*$ with $w=(1,-1,0,0)/\sqrt2$. The squared lengths
of the $-i,i,1$ components of $w$ are $1/4,1/4,1/2$.
Thus on the zero-sum parts of $a^+,b^+,u_c$ the diagonal
blocks are $-I/2,-I/2,0$ and the first two blocks in the
last column are $1/\sqrt2$ times isometries. Their product
with one transposed gives the first off-diagonal block by
$S^2=I$ there.

Every $c$-column of $S$ is rational. Indeed for $kk'\equiv1
\bmod56$ the signed Galois permutation
$t^k s t^{k'}s t^k s^{-1}$ \cite[Theorem~II]{nearDLN}
is trivial on $W$ by the displayed $S_4$ realization. It
preserves the set of the three $c$'s by the $t$-spectrum and
has positive signs there. As it fixes their differences, it fixes
each. Hence $4S_{h,c_j}$ is an integer by Verlinde. Restrict
a row of type $a$ or $b$ to the three $c$'s. Its sum by $K_0$
is respectively $-1/4$ or $1/2$. Its squared norm is the sum
squared divided by three, plus $1/6$ from $W$. The rows are
therefore permutations of $(1,-1,-1)/4$ or $(2,0,0)/4$.
The column sums over representatives likewise force the
exceptional positions to form permutations. Putting both on
the diagonal gives the following principal block on $a^+,b^+,u_c$:
\[
 \begin{pmatrix}
 J_3/8-I/2&I/2-J_3/4&(I-J_3/2)/\sqrt2\\
 I/2-J_3/4&-I/2&I/\sqrt2\\
 (I-J_3/2)/\sqrt2&I/\sqrt2&0
 \end{pmatrix}.
\]

On $a^-,b^-$ set $R=iS$ and $Q=T$. Here $R,Q$ are real
symmetric involutions with $(RQ)^3=I$. On a one-dimensional
summand $R=Q$ and on a standard $S_3$ summand the two diagonal
entries of $R$, ordered by $Q=1,-1$, are $-1/2,1/2$.
Thus for a matrix $H$ with singular values zero or $\sqrt3$,
\[
 R=\begin{pmatrix} I-HH^{\mathsf T}/2 & H/2\\
      H^{\mathsf T}/2 & -I+H^{\mathsf T}H/2\end{pmatrix}.
\]
Verlinde now gives
$N_{f a_j}^{b_\ell}=(3-\delta_{j\ell}-H_{j\ell})/2$.
Indeed $1,y$ contribute $21/16$ and the columns of $A$
contribute the corresponding entry in
\[
 2\left[(J_3/8-I/2)(I/2-J_3/4)+(I-HH^{\mathsf T}/2)H/2\right]
   =3J_3/16-I/2-H/2 .
\]
The other columns contribute zero. Hence $H$ vanishes on the
diagonal and is $\pm1$ elsewhere, by integrality and the norm
bound. Squared Frobenius norm six gives rank two. The off-diagonal
positions form a six-cycle in the bipartite graph on rows and
columns. Row and column signs, interchanging members of dual pairs,
fix five signs and the zero determinant fixes the last. We obtain
\[
                      H=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
\]
This proves the last assertion of Theorem~\ref{thm:fortytwo}.
Theorem~\ref{thm:a4} constructs the near-group category,
so its center supplies the modular category and the algebra.%

\rankchapter{integralstart}{Integral rings with trivial grading}{%
We use the action of the invertible objects on the other simples
to classify the integral rings with trivial universal grading.
The last case has no nonidentity invertible.}
\section{Integral categories without a grading}\label{sec:intstart}
Throughout this section assume that the universal grading is
trivial and the category is integral. Then $D$ is even by
\cite[Lemma~5.2]{R7}. The formal codegrees divide $D$, since
$D/f_V$ is an integer by induction, and only the Perron row
has codegree $D$. Indeed, an induction label of dimension one
containing the unit on forgetting is a tensor automorphism
of the identity. To handle the indicator calculation we record
the local statements valid in any spherical category, using
Lemma~\ref{li:induction}. Here $f_V$ is the full codegree and
$\mathcal O$ is the splitting valuation ring at $p$.

\begin{lithm}[Decomposition columns, {\cite[Theorem~5.11]{LI}}]
\label{li:invariance}
For every simple residue module $B$ the vector
$h_B=\sum_V d_{VB}e_{A_V}$ is fixed by the local factor.
If $a=v_p(N)$ and $d=v_p(\operatorname{ord}\theta_Y)>0$,
then for $j\ge0$ and $x\in\mathcal O\otimes K_0(\cD)$ one has
$\tau([FY]x^{p^j})\in p^{\max(0,j+d-a)}\mathcal O$.
\end{lithm}

\begin{licor}[Prime support, {\cite[Corollary~5.12 and (5.12)]{LI}}]
\label{li:support}
The following conditions on $V$ are equivalent.
\begin{itemize}
\item[(i)] The codegree $f_V$ is a unit at $p$.
\item[(ii)] Some decomposition column is supported just on $V$.
\item[(iii)] The local factor fixes $e_{A_V}$.
\item[(iv)] Every twist on the support of $S e_{A_V}$ has order prime to $p$.
\end{itemize}
In this case $V$ splits off a full matrix order and reduces
to a simple module. For every $V$ the primes occurring in
the twist orders on the support of $S e_{A_V}$ are exactly
those dividing the absolute norm of $f_V$.
If this norm is a power of $p$, then $A_V$ belongs to the vacuum
block at $p$, and
\[
 S e_{A_V}=S_p e_{A_V},\qquad
 \sum_W d_{WB} S_{A_W,A_V}=d_{VB}.
 \tag{\theliinput a}\label{li:pair}
\]
In particular, by the common residue character of the vacuum
block and Lemma~\ref{li:induction},
\[
 \varphi_V([FY])\equiv \dim Y\pmod{\mathfrak p}
 \quad\text{if } |N_{\Q(f_V)/\Q}(f_V)|\text{ is a power of }p,
 \tag{\theliinput b}\label{li:principal}
\]
where $\mathfrak p$ is the maximal ideal of $\mathcal O$.
\end{licor}

\begin{liprop}[Rotations, {\cite[Proposition~5.13, the formulas through (5.15) and the following paragraph]{LI}}]
\label{li:rotation}
For a power $q=p^j$ and $\ell\ge1$,
\[
 \varphi_V(\nu_{q\ell}^Y)^q\equiv
 f_V^{q-1}\varphi_V(\nu_\ell^Y)\pmod{p\mathcal O},
 \qquad \nu_1^Y=\theta_Y^{-1}[FY].
\]
For a nonzero rational vector $u=\sum_V u_V e_{A_V}$ let $M$
be the least common multiple of twist orders on the support of
$S u$. For $(m,M)=1$ take $l$ prime to $N$ with $l\equiv m\bmod M$
and set $\sigma=\sigma_{l^{-1}}$ on $\Q(\zeta_N)$. Then
\[
 \sum_V u_V\frac{\varphi_V(\nu_m^Y)}{f_V}
       =\sigma\bigl(\theta_Y^{-1}(Su)_Y\bigr).
\]
In particular, if $m$ is prime to the absolute norm of $f_V$,
take $u=e_{A_V}$ to obtain $\varphi_V(\nu_m)=f_V/\sigma(f_V)$.
When $(m,N)=1$, take $l=m$. Writing
$\sigma(S_{Y,Z})=\epsilon_\sigma(Y) S_{\sigma Y,Z}$ gives
$\nu_m^Y=\epsilon_\sigma(Y)\sigma(\theta_Y^{-1})[F(\sigma Y)]$
with positive sign at the vacuum. For $u=h_B$ take $m=q$ and
$l\equiv1\bmod N_p$, $l\equiv q\bmod N/N_p$. Then
\[
 \sum_V d_{VB}\frac{\varphi_V(\nu_q)}{f_V}
    =\sigma\left(\sum_V\frac{d_{VB}}{f_V}\right).
 \tag{\theliinput a}\label{li:moment}
\]
The sum before conjugation on the right is integral at $p$
and lies in $\Q(\zeta_{N/N_p})$. Its conjugate is the same
sum with $B$ replaced by its $j$-fold inverse Frobenius twist,
obtained by applying inverse Frobenius to its matrices $j$ times.
\end{liprop}

In the integral case at hand a scalar character $\chi$ of odd
codegree has odd twist support by Corollary~\ref{li:support}.
The coprime formula of Proposition~\ref{li:rotation} at the vacuum
therefore gives
\begin{equation}\label{eq:oddf}
 \sum_X\chi(X)\nu_2(X)=1
     \qquad(\chi\text{ a scalar character of odd codegree}).
\end{equation}

\subsection{A codegree two}
The following observation includes noncommutative rings.
\begin{lemma}\label{lem:odd13}
An odd-dimensional integral category of rank thirteen has
commutative Grothendieck ring.
\end{lemma}
\begin{proof}
This is a special case of \cite[Theorem~1.8]{ABDP}. We give the
short calculation in the required rank. Write $n$ for the
dimension. As in \cite[Lemma~5.2]{R7}, all nonunits form
dual pairs, the simple dimensions are odd and $n\equiv13\bmod16$.
In detail, the coprime formula on all blocks gives
$\nu_2=1$ in the ring. Pairing the nonunit summands of $XX^*$
then gives oddness. Linear duality has trace one. On a fixed matrix
factor it has trace $\pm l$ in size $l$, positive in odd size.
In a fixed alternating two-dimensional representation duality
would be the adjugate. Thus $\sum_X XX^*$ would act by one
modulo two algebraic integers, contrary to its scalar $2f_V$.
Hence only the Perron factor is fixed.

If the ring is noncommutative there are two exchanged matrix
factors of size two and two more pairs of scalar rows. Write $b$
for the matrix codegree and $f\le h$ for the two scalar
codegrees. The two matrix traces form an imaginary quadratic
pair, and the absolute discriminant $q$ divides $2b$. Indeed
their squared distance $4b$ is a sum of twice $q$ times integer
squares, on taking one column per pair. Thus $q\mid b$, since
$4\nmid2b$. If $f<h$, similarly each of $f,h$ has a divisor
$3\bmod4$. Now
\[
                4/b+2/f+2/h+1/n=1 .
\]
In particular $b\ge7$ and $f\le 5/(1-4/b)\le 35/3$.
Here are details of the small divisor test. With $f$ fixed put
$u=1-2/f$. If $b\le8/u$ take these odd $b>4/u$ with
a divisor $3\bmod4$. For each use $x=u-4/b$ and take
$2<xh\le3$. If $b>8/u$ take instead $2/u<h<6/u$
and $4<(u-2/h)b\le5$. In either order, to avoid a long
interval for the last variable $l$ use
\[
    a/c=k/l+1/n,\quad l\mid n,\quad (a,c)=1
 \quad\Longrightarrow\quad
    al=kc+j,\qquad j\mid c .
\]
Indeed $n/l=c/j$. Keeping $f\le h$, the indicated discriminant
divisibilities, $b,f,h\mid n$ and $n\equiv13\bmod16$ gives
\[
\begin{array}{c|c}
 f &(b,h,n)\\ \hline
 3 &(15,45,45),\ (45,9,45)\\
 5,7,9,11&\varnothing .
\end{array}
\]
At $45$ the six odd squares off the unit, one per pair,
sum to $22$, so there are nine lines. They cannot act on
the four nonlines with a three-cycle since the dual orbit
would be disjoint. Indeed taking duals sends left orbits to
right orbits, and the two actions are the same on this set
if the left action is nontrivial: their images are commuting
groups of order three in $S_4$. The unique orbit of length
three would then be stable under fixed-point-free duality.
Thus the lines fix all four on both sides. Their abelian group
of order nine gives eight nontrivial scalar characters extended
by zero, which is impossible.
\end{proof}

\begin{proposition}\label{prop:inttwo}
A codegree two forces commutativity. The category is an
equivariantization by $C_2$ of an integral category of odd
dimension and rank thirteen, with the involution acting by
duality and fixing only the unit.
\end{proposition}
\begin{proof}
By reciprocal mass this is a single scalar character and it is
rational. Its norm and orthogonality to the Perron row give
$1-g$ in basis coordinates for an involutive line $g$. Its
idempotent $(1-g)/2$ annihilates every other simple, so $g$
fixes them on both sides. The pointed associator is trivialized
by a fixed object and each of the six exterior dimensions is
even. Indeed over the regular algebra $B=1+g$ one has left
and right module structures and the integral dimension
$d_X^2/2$ of $X\otimes_B X$ \cite[Lemma~6.1]{EGO}.

For the associated induction label $A$, the row
$\beta_Z=2S_{A,Z}=[FZ:1]-[FZ:g]$ is integral. Its squared
length is four with $\beta_1=1$, so it has four entries
$\pm1$. The entry $\beta_A$ is odd since $D/2$ is odd and
the exterior dimensions are even. Now
$\sum_Z\theta_Z\beta_Z^2=2\beta_A$ from $STS$.
The two twist-one entries already present force $\beta_A=1$.
The other two twists are opposite. Since
$\sum_Z[FZ:1]\beta_Z=2$, neither of these entries lies on
$ I(1)$. Thus all other induction labels contain $g$ with
the same multiplicity as the unit. They account for twist-one
mass $D/2-1$ in $I(g)$. By \cite[Lemma~3.8]{R7} the remaining
unit of mass gives a central line over $g$ of twist one.

The resulting central $\Rep(C_2)$ gives the asserted
equivariantization, with six free pairs besides the unit downstairs.
Apply Lemma~\ref{lem:odd13} and \cite[Corollary~3.2]{R7Fpf}.
Forgetting determines the products except for the two line
coefficients, which are determined by rigidity. This proves
commutativity.
\end{proof}
\subsection{A full set of fixed points and its quotient}
The following norm argument is convenient for a composite cyclic
group as well. It will also be used at order three.

\begin{lemma}\label{lem:fixedlift}
Let $\cA$ be a spherical fusion category of positive dimensions
and rank $r$, with trivial universal grading. Suppose a cyclic
group $G=\langle g\rangle$ of lines, of order $p>1$, fixes
each of the $r-p\ge2$ remaining simple objects on both sides.
Then $G$ has a twist-one central lift. If $p$ is prime, $\cA$
is integral and the ring commutative, the de-equivariantization
has commutative ring as well.
\end{lemma}
\begin{proof}
Write $n=\FPdim\cA$, $v=I(1)$ and $w=I(g)$ in the central basis.
Then
\[
 \|v\|^2=\|w\|^2=r,\quad (v,w)=r-p .
\]
This follows from $FI(Y)=\sum_X XYX^*$. Every nonidentity
character of $G$ extends by zero, with codegree $p$. Its label
of dimension $n/p$ cannot occur in $w$: this would exhaust the
twist-one mass of $w$ by \cite[Lemma~3.8]{R7}, giving
$(v,w)=1$. Delete these $p-1$ labels and the unit from $v$,
obtaining $v_0$. We get
\[
        \|w-v_0\|^2=p,\qquad \dim v_0=n/p-1 .
\]
Every nonidentity $p$th twist occurs in $w$ by the same induction
lemma. At twist one the difference has dimension one.
The $p$ integral squared lengths are therefore all one. At
twist one the difference is a single line over $g$.
Uniqueness of lifts gives its order, and balancing gives a
Tannakian subcategory.

For the last assertion all exterior dimensions are divisible by
$p$ by the cyclic module argument. Thus $p\parallel n$.
The same proof with each nonunit generator shows that every label
in $v_0$ contains every line once on forgetting. Its dimension
is divisible by $p$, so its codegree is prime to $p$.
Let $R$ be the complexified ring downstairs. The invariants under
a deck generator are the image under forgetting, since every
nonunit orbit is free. This commutative invariant algebra has
characters precisely the Perron row and those of $v_0$, by
identifying the lines. Its unit trace downstairs has weights
$p/f_\chi$ on these characters, by adding the coefficients at
all lines upstairs. A moved matrix factor of $R$ contributes a
whole matrix factor to the invariants and is therefore scalar.
On a fixed factor the action is inner and an implementing matrix
has distinct eigenvalues by commutativity of its centralizer.
Each corresponding diagonal character has weight $1/f$ with
$f$ a formal codegree downstairs. The factor containing the
Perron character is scalar. On any other fixed factor one would
have $f=f_\chi/p$, impossible. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:fp13}
An odd-dimensional integral category $\cA$ of rank thirteen with
a tensor involution $t$ fixing only the unit among simple classes
is pointed.
\end{lemma}
\begin{proof}
Write $n=\FPdim\cA$ and $m=|\Inv\cA|$. By Lemma~\ref{lem:odd13}
and \cite[Corollary~3.2]{R7Fpf}, $t$ acts by duality. Every
proper fusion subcategory is therefore pointed by
\cite[Lemma~5.4]{R7}. If the grading is nontrivial, the neutral
part is pointed, of order $l$. It acts transitively in each
component, so a nonline would require an odd square $>1$
dividing $l$. The only possibility is $l=9$ and four singleton
components. The pointed associator is then trivial and the
Brauer--Picard group of the pointed category has no element
of order five. For the cyclic group this follows by reduction
modulo three in $\mathrm{GL}_2(\Z/9)$, and for the elementary
abelian group by the order $2\cdot 3^2(3^2-1)^2$ of
$O^+_4(3)$ \cite[Corollary~1.2]{ENOHomotopy}. This would
force regular components. Hence we may suppose $n>13$
and the grading trivial.

First, a central $\Rep(C_p)$ on lines, for $p$ odd prime, is
impossible whenever its quotient has commutative ring and a
free deck orbit. Indeed $t$ preserves the central lifts by
uniqueness and inverts the lines. As in \cite[Lemma~5.4]{R7}
it descends on the quotient to a permutation $b$ conjugating
the deck generator $a$ to $a^{-1}$. To see this, transport
modules over the regular function algebra along $t$, choosing
an algebra identification with its image. Different choices
differ by translations, so $b^2$ is a deck transformation.
Since $b$ commutes with its square, $b^2=1$. A $b$-fixed simple
gives a $t$-stable set of one or $p$ lifts over its deck orbit.
There must be a fixed point among those lifts, hence the
simple is the unit. Thus $b$ acts by duality and commutes with
$a$, a contradiction.

An odd-order line orbit off the lines is disjoint from its
dual, since no such object is self-dual. If $m=5,7,11$ all
these orbits are singletons, impossible by
Lemma~\ref{lem:fixedlift}. The same excludes $m=3$ with no
moving exterior orbit. For $m=9$ all four exterior objects
are fixed as well.

\paragraph{The short list of large minimum codegrees.}
Write $l_1\le\cdots\le l_6$ for the codegrees, one per
conjugate pair besides dimension. They are odd proper divisors
of $n$, with $2\sum 1/l_i+1/n=1$, $n\equiv13\bmod16$.
When $l_1\ge9$ we get the following table. Four occurrences of
nine are denoted by $9^4$, and similarly elsewhere.
\[
\begin{array}{l|r@{\qquad}l|r}
 (l_i)&n &(l_i)&n\\\hline
9^4,19,343&58653&9^4,19,351&6669\\
9^4,19,399&1197&9^4,21,133&1197\\
9^4,23,83&17181&9^4,25,65&2925\\
9^4,27,55&1485&9^4,27,63&189\\
9^4,31,43&11997&9^4,37,37&333\\
9^3,13,13,81&1053&9^3,13,19,27&6669\\
9^2,15^4&45&11^5,23&253
\end{array}
\]
For a hand calculation, with $k$ pair slots and residual $u$
take odd $l$ in $2<ul\le2k+1$, subtract $2/l$, and at
the last pair use $l=(2c+j)/a$ for residual $a/c$ in lowest
terms, $j\mid c$, $n=lc/j$ and $j<c$. In the first four
slots the possible prefixes before divisibility are
\[
\begin{array}{c|c}
\text{first three}&\text{range of the fourth, odd}\\\hline
9,9,9&9\text{--}21\\
9,9,11\,;\ 9,9,13\,;\ 9,9,15&11\text{--}17\,;\ 13\text{--}17\,;\ 15\\
9,11,11\,;\ 9,11,13\,;\ 9,11,15&11\text{--}15\,;\ 13\text{--}15\,;\ 15\\
9,13,13&13\\
11,11,11\,;\ 11,11,13\,;\ 11,13,13&11\text{--}15\,;\ 13\,;\ 13
\end{array}
\]
The prefix $9,11,15$ forces all remaining entries to be
fifteen, giving $n=495/31$. The constant prefix $13$
would force $n=13$.

\paragraph{No nontrivial lines.}
Here the category would be simple. In the table each $n$
has at most two prime factors or has three with a prime
occurring just once. This is impossible by solvability or
\cite[Proposition~16.3]{R6} and the odd order theorem. If
$l_1<9$ we use the small prime result of Burciu, Dong and
Palcoux \cite[Theorem~5.15 and Corollary~6.16]{BDPrank}.
Indeed in the braided case a nonpointed simple integral category
is modular or a group representation category
\cite[Corollary~5.4]{LPRinterp}. The former is excluded by the
rank bound of \cite[Corollary~B]{BDPrank}, the latter by odd order. Otherwise
the center is simple \cite[Theorem~5.1]{LPRinterp}. Its
dimension is $n^2$ and $A_\chi$ has dimension $n/l_1$ for a
row with minimal codegree. Such a denominator $3,5$ or $7$ is
excluded in a nonpointed simple integral modular category of
odd square dimension by the cited small prime result.

\paragraph{Three lines.}
There are two free triples outside the lines, dual to one
another, and two fixed pairs. Write $s$ for the dimension in
the triples and $a,b$ for the two other dimensions, multiples
of three. Above each nontrivial character of the lines there
are three rows by the orbit count. Such a row has codegree
$3+6|\chi(X)|^2$ for $X$ in a triple. In particular $\chi(X)$
is nonzero, for the row supported on the lines is impossible
by their free action on a triple. The rational algebraic
integer $|\chi(X)|^2$ is at least one. As the three reciprocal
weights sum to $1/3$, all three codegrees equal nine.

All remaining rows are one on the lines. Codegree three is
impossible by Perron orthogonality. At five the residual norm
two is used on one dual pair, by averaging over Galois
conjugates. The value there is a root of unity, of nonzero
rational trace in the sense $\chi(Y)+\overline{\chi(Y)}=-3/d_Y$.
It must be a primitive cube root, giving a quadratic pair of
discriminant three, which cannot divide five. At seven there
can be just one such pair of rows by reciprocal mass. Its field
is $\Q(\sqrt{-7})$ by the squared distance argument of
Lemma~\ref{lem:odd13}. On one column per pair beyond the lines
the squared moduli sum to two. A nonreal value in this field
costs at least two, so there is just one nonzero pair $Y,Y^*$
and the trace is $-1$ by dimension orthogonality. Thus $d_Y=3$.
In $YY^*$ the lines and one copy each of $Y,Y^*$ exhaust
dimension nine, by this row. No other pair can have dimension
three: on $TT^*$ for such a $T$ the row gives
$[TT^*:Y]$ equal to the number of lines there. This costs too
much for a fixed $T$ and leaves two unfilled for a moving $T$.
Now $Y^2$ contains $Y$ once, has no lines and the remaining six
can use only $Y^*$. This gives a proper nonpointed subcategory.

We are therefore in the table with at least three nines.
A fourth nine would be a single extra quadratic pair, with
field $\Q(\sqrt{-3})$. The remaining squared norm, counted
once per dual pair, is three. If nonzero on a free triple the
row has constant modulus one there and vanishes on both fixed
pairs. This gives $1+s(\chi(X)+\overline{\chi(X)})=0$,
impossible. If zero there, one fixed value has norm three
and the other is zero, since two is not an Eisenstein norm.
The real trace of an Eisenstein integer of norm three is
divisible by three, contradicting orthogonality since the
fixed dimensions are divisible by three.

An isolated pair at thirteen cannot exist by the imaginary
quadratic discriminant condition. Thus $n=1053$ with two pairs
at thirteen. These four characters form one orbit. Their
values lie in a cyclotomic field of $13$-power order:
inertia at every other prime fixes each row, as its primitive
idempotent is integral there and separates its reduction from
all others. For $X$ in a free triple, the projection of the
unit coordinate and that of $X$ onto the rows trivial on the
lines have squared norms $1/3$ and are orthogonal. If nonzero
on $X$, the thirteen-rows contribute at least $4/13$ to the
latter norm and at most $1/3$. The numerator is an integer,
so it is four and the four values are roots of unity.
They must be the same sign by the field and orbit size, giving
inner product of modulus $4/13$, too much to cancel in the
remaining squared lengths $1/3-4/13$. Hence all vanish on $X$.
Trace decomposition now gives $13\mid s$ from the weights
$1/1053$ and $1/81$. This forces $s=13$, $a=b=3$, and the
fixed objects with the lines form a proper subcategory by
dimensions.

\paragraph{Nine lines.}
The eight nontrivial group characters extend by zero and have
codegree nine. Write $a\le b$ for the two exterior dimensions
on dual pairs. Both are multiples of three, and $\gcd(a,b)\mid9$
by taking $YY^*$ for a nonline. From the first ten entries of
the table, $n=9+2a^2+2b^2$ leaves
\[
\begin{array}{r|l@{\qquad}r|l}
n&(a,b)&n&(a,b)\\\hline
58653&(9,171)&6669&(9,57),(27,51)\\
17181&(45,81)&1485&(3,27)\\
189&(3,9)&11997&(45,63)\\
333&(9,9)&&
\end{array}
\]
These follow by writing $(n-9)/18$ as two odd squares.
At $58653,1485$ the smaller pair cannot generate the larger
one. At $6669$ the nineteen-row lies in $\Q(\sqrt{-19})$.
The residual squared moduli on the two representatives sum to
five, all used by a nonreal value of trace $\pm1$. Hence
$a=9$. The product of a nine with its dual cannot contain
both $57$'s, and its square cannot contain a $57$ by reduction
modulo nine. Again we get a proper subcategory.

At $189,333$ solvability supplies a central $C_3$. At $189$
a three gives a free deck orbit of lines downstairs. This is
already impossible: the descended fixed-point-free involution
$b$ in the argument above inverts any finite group of lines.
Indeed $x\mapsto x^{-1}b(x)$ is bijective and its values are
inverted. At $333$ the quotient has three lines and twelve
threes. A proper adjoint dimension dividing $111$ would be
one or prime, so the adjoint category would be pointed of
dimension at most three. This would require at least $37$
homogeneous components in rank fifteen. Thus the quotient
is ungraded. Thus solvability supplies another central $C_3$
with pointed quotient of order $37$. Hence the first quotient
has commutative ring by the orbit rule, again impossible.

At $17181,11997$ let $Y$ have dimension $45$. We recall a
partition of $Y^*Y$ which follows from the same insertion as
Lemma~\ref{lem:gap}. The action of the nine lines on $Y$ on
the left gives an action of their group on $Y^*Y$ by inserting
a line between the factors. The action is genuine since the
two identifications used are dual inverses. Its nonidentity
traces vanish by partial trace. Thus the nine character spaces
all have dimension $45^2/9=225$. The unit line is in the
trivial character space. Every line lies in a single character
space since its multiplicity is one. As all nonlines have
dimensions divisible by nine, all nine lines are in the trivial
space.

At $17181$ each of the other eight spaces requires
$5u+9v=25$, where $v$ counts both $81$'s and $u$ counts both
$45$'s. Hence $v=0$, whereas the trivial space has
$5u+9v=24$, giving $v=1$, impossible by duality.
At $11997$ the corresponding equations use $5u+7v$ and give
$v=0,2$ respectively. Thus a particular $63$ occurs once.
But its coefficient by character inversion exceeds one:
\[
  \frac{45^2\cdot63}{11997}-
     2\left(\frac{11^{3/2}}{31}+\frac{17^{3/2}}{43}\right)>1 .
\]
Indeed only the Perron row and the two pairs at $31,43$
contribute, and after the nine lines each entry has squared
modulus at most $(f-9)/2$. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:dihedral13}
Codegree two in the ungraded integral case gives precisely the
Grothendieck ring of $\Rep(D_{26})$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:inttwo} and Lemma~\ref{lem:fp13}
give $C_{13}$ downstairs with inversion. Multiplication of
the orbit sums and the two line coefficients give the dihedral
rules. The representation category of the centerless group
$D_{26}$ realizes them with trivial grading.
\end{proof}
\section{The integral matrix block}\label{sec:matrix}
A noncommutative rank-eight based ring has complex algebra
$\C^4\oplus M_2(\C)$. Write $M_X$ for the matrix of a simple
$X$ in a star representation, $t_X=\tr M_X$ and $b$ for the
matrix codegree. The trace is integral by Galois invariance,
$\|t\|^2=2b$, and $b$ is an integer at least three.
We first give two observations which do not require integrality
of the simple dimensions.

\begin{lemma}\label{lem:matrix8}
There are three possibilities.
\begin{enumerate}
\item There is one pair of non-self-duals and the scalar
characters are real.
\item There are two pairs and the scalar characters consist of
two real rows and a conjugate pair.
\item There are three pairs and the scalar characters are real.
In this case $b=4n^2$ for an integer $n$.
\end{enumerate}
In the first two cases if $b$ is not a sum of two positive squares
times a positive integer, there is just one pair on which the
matrix representation distinguishes the two simples.
\end{lemma}
\begin{proof}
Duality on the matrix block is transpose with respect to a
symmetric or alternating form. Its trace is $2$ or $-2$. On the
scalar factors duality has trace four or two. Since it fixes the
unit in the simple basis this gives the three cases in order.
For a symmetric form the skew space on the matrix block has
dimension one. On taking one $X_i$ per pair, the matrix
\[
      \frac12\tr\big((M_{X_i}-M_{X_i}^*)
                     (M_{X_j}-M_{X_j}^*)^*\big)_{ij}
\]
is integral by expansion and trace integrality, and is $b$
times a rank-one projection by trace orthogonality. With two
nonzero diagonal entries their product is a square and their
sum is $b$.

For an alternating form the operation is adjugation. The three
differences have no scalar components. Set $P_i=(M_{X_i}-
M_{X_i}^*)/2$. They are traceless, pairwise orthogonal and of
squared Hilbert--Schmidt norm $b/2$. Thus $P_i^2=-(b/4)I$ and
$P_1P_2=\pm(\sqrt b/2)P_3$ by anticommutation. In the ring
$[X_1,X_2]=\pm(\sqrt b/2)(X_3-X_3^*)$. Integrality proves
the assertion.
\end{proof}

\begin{lemma}\label{lem:three}
At $b=3$ there is a line $g$ of order three. With $G=\langle
g\rangle$ the basis is
\[
           G,\ Z,W,\ V_i=g^i V_0\quad(i\in C_3).
\]
The two simples $Z,W$ are fixed by $G$ on both sides, the
$V_i$ are self-dual, and $V_i g=V_{i-1}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:matrix8} the skew matrix direction is
supported on one pair $g,g^*$. Its difference has no scalar
component by equality of norms. With $L=\tr M_g M_g^*$,
projection onto the scalar and skew parts of $M_g$ gives
$2L\ge t_g^2+3$. Also $L<3$ by the nonzero Perron component
and $L\equiv t_g+3\bmod2$ by $\tr M_g^2=L-3$ and integrality
of $\det M_g$. Thus $L=2$, $t_g=\pm1$. With the scalar weights
normalized to sum to one, the values on $g$ have mean $-t_g$
and mean square one by the unit coefficients of $g$ and $gg^*$.
They equal one by Perron positivity. Hence $g$ is a line of
order three by its matrix trace $-1$ and determinant one.
Left multiplication by $g$ has trace $4-2=2$, so we have the
two fixed objects and the other three-cycle indicated above.
The right action on that orbit cannot agree with the left,
since $g$ is not central, and is therefore inverse. Duality
takes the orbit to itself and acts by a translation, necessarily
trivial.
\end{proof}

\subsection{A short divisor calculation}
Now suppose the category is integral and ungraded, and let
$f\le h\le j$ be the three scalar codegrees other than $D$.
Proposition~\ref{prop:inttwo} gives $f\ge3$. Also $D\ge14$,
$j\le D/2$, $b\le D/3$: at most six lines are possible and
the matrix induction label contains the unit twice and some
other simple. For the latter assertion, labels supported over
the unit are representations of the universal grading group
by \cite[\S4]{DGNOaction}, or directly by the tensor equations
on a sum of units. Write
\begin{equation}\label{eq:mass8}
             1=2/b+1/f+1/h+1/j+1/D .
\end{equation}
If $f,h,j$ are distinct, $Dfhj$ is square
\cite[Lemma~2.3]{R7}, whose determinant proof applies unchanged.
In general the same holds except possibly for a quadratic pair of
codegree $l$ equal to a repeated value. In that case $Dfhj$
is square times the absolute quadratic discriminant $q$, with
$q\mid2l$ by the squared distance of the two rows.
A cubic field is cyclic by cyclotomicity, so its discriminant
is a square.

Here is a way to check the following tables by short divisions.
Since $1/f+1/h+1/j\le11/12$, one has $b\le28$.
For each $b$ put $u=1-2/b$ and take
\[
 1<uf\le4,\qquad 1<(u-1/f)h\le3,\qquad
 (u-1/f-1/h)=a/c\quad\text{in lowest terms}.
\]
Then $j=(c+l)/a$ for a positive divisor $l$ of $c$,
$l\le c/2$, with $D=jc/l$. Indeed $D/j=c/l$ by
\eqref{eq:mass8}. Keep $j\ge h$, $D$ even, $b,f,h\mid D$,
the bounds just given and the square condition.
For $b=3$ write $a_1,a_2,s$ for the dimensions of $Z,W,V_0$.
Then $3\mid a_1,a_2$ by the fixed-point module argument
of Proposition~\ref{prop:inttwo}, here over $C_3$.
Since $V_0^2$ commutes with $g$ and has line part the unit,
$s^2\equiv1\bmod3$. Thus $D\equiv6\bmod9$.
The resulting list at $b=3$ is
\[
\begin{array}{c|l}
 f &(h,j)\\ \hline
 4 &(13,159),(13,168),(15,61),(15,64),(16,51),(16,60),\\
   & (19,33),(24,25),(24,28),(30,30)\\
 5 &(8,123),(8,132),(11,24),(15,20)\\
 6 &(7,43),(8,26),(8,32),(10,16),(13,13),(14,14)\\
 7 &(7,24)\\
 8 &(12,12)
\end{array}
\]

\subsection{The three-cycle}
\begin{proposition}\label{prop:nci3}
In the integral ungraded case at $b=3$ without a rank-seven
subcategory the only ring is the dual of $\Vec_{\mathrm{PSL}_2(7)}$
at a point stabilizer on the projective line. Its dimension
is $168$.
\end{proposition}
\begin{proof}
All lines outside $G$, if any, must be the $V_i$, so there
is no nontrivial central line even in the based ring.
In particular $D$ must have at least three prime factors
by solvability \cite{ENOW}. Every scalar row has values
$(1,1,1,z,w,v,v,v)$. A row with a unique codegree $l$ has
integer entries and
\begin{equation}\label{eq:b3}
             3+z^2+w^2+3v^2=l,\qquad
             3+a_1 z+a_2 w+3s v=0 .
\end{equation}

If $f=4$, interchange $Z,W$ to have the four-row
$(-1,0,0)$ in shortened coordinates. Thus $a_1=3$ and
$Z,W$ are self-dual. Evaluating $Z^2$ at this row gives
$Z^2=\sum G+2Z$ by dimensions.
The product $ZV_i$ is constant in $i$ and invariant under $G$.
Here $Z$ and $W$ are central since $M_g$ has no
fixed vector and $M_g M_Z=M_Z$, $M_g M_W=M_W$.
The product $ZV_i$ cannot contain $Z$. Hence either it is
$\sum V_i$ or it is $b_0 W$, in which case
$3s=b_0 a_2$ and $3a_2\ge3b_0 s$, so $b_0=1$.
In the latter case $V_0^2$ misses $Z$ and $a_2=3s$, giving
$s\mid1$ and $D=24$.

In the first case write $L=\sum V_i$ and $a_2=3x$. Rigidity gives
\[
 ZW=3W,\quad V_0^2=1+Z+qW+nL,\qquad WV_0=qL+uW.
\]
One has $q>0$ by the corank assumption. Also $u>0$, for
otherwise $G,Z,W$ form a rank-five subcategory of dimension
$12+9x^2$ divisible by twelve, excluded by \cite{R5}.
Consequently
\[
          s^2=4+3qx+3ns,\quad q/x+u/s=1,\quad
          1<\gcd(x,s)\mid4,\qquad s>2 .
\]
Every other scalar row has $z=3$ by orthogonality, and neither
$w$ nor $v$ vanishes by $WV_0$. This excludes $h=13,15$.
At $h=16$ one has $|w|=|v|=1$, so $x=|s\pm4|$.
Substituting $D=12+9x^2+3s^2=816,240$ gives
$(s\pm3)^2=64,16$ and odd $s$, impossible.
At $h=19$ necessarily $|w|=2$, $|v|=1$, impossible
modulo three in \eqref{eq:oddf}. At $h=24,30$ the dimensions
$600,168,60$ give respectively
$3(x/2)^2+(s/2)^2=49,13,4$. With both variables positive
and $s/2>1$ there is no solution.

If $f=5$ the five-row is $(1,-1,0)$ after ordering,
so $a_2=a_1+3$ and $\nu_2(Z)=\nu_2(W)$ by
\eqref{eq:oddf}. The $h$-row has $w=z+3$.
At $h=8$ it has $v=0$. The two rows vanishing at the $V_i$
then imply $ZV_i,WV_i\in\Z L$: neither product has a line,
and the restrictions of the two rows to $Z,W$ are independent.
Here $Z,W$ are central as above. Thus $G,Z,W$ form a fusion
subcategory. The eight-row gives $a_1=6,a_2=9$ by
\eqref{eq:b3}, impossible in rank five. At $h=11$,
$|z+w|=1$ and $|v|=1$ contradict \eqref{eq:oddf}.
At $h=15$ we have $D=60$, forcing $(a_1,a_2,s)=(3,6,2)$.
Then $V_0^2=1+Z$, $ZV_i=L$ by dimensions and reciprocity,
giving a rank-seven subcategory.

If $f=6$ we have $v=-1$, $z=w=0$ and $s=1$. The lines
form $S_3$. If a transposition exchanges $Z,W$ on the left,
then $a_1=a_2$ and $Z Z^*$ contains exactly three lines.
Thus $a_1\mid3$, giving $D=24$. Otherwise $6\mid a_1,a_2$
by the two cyclic subgroups, so $D\ge78$ and $D\equiv6\bmod36$.
Only $D=1806,78$ remain. At $1806$ the seven-row is trivial
on $S_3$ by orthogonality and takes values $-1,0$ at $Z,W$
in some order. Thus $a_1=6$ and $Z^2=\sum S_3+5Z$,
contradicting the rank-seven list. At $78$ the dimensions are
both six. A thirteen-row has $z+w=-1$ by orthogonality and
$z,w$ are conjugate irrational numbers over $\Q$ since
$D\cdot6$ is nonsquare. The three transpositions have
indicator one by the fixed objects. Hence \eqref{eq:oddf}
would give $z\nu_2(Z)+w\nu_2(W)=-3$, impossible.

At $f=8$ we have $D=24$. This leaves $f=h=7$ and $D=168$.
If a seven-row has $v\ne0$, average the equation
$|z|^2+|w|^2+3|v|^2=4$ over its conjugates. Each nonzero
coordinate contributes at least one. If both $z,w$ vanish
the norm would give $|v|^2=4/3$, impossible. Thus precisely
one vanishes and the two other coordinates have modulus one
at each embedding. The nonzero one among $z,w$ is at a
self-dual object and \eqref{eq:oddf} is impossible. Therefore
both seven-rows vanish on $V_i$.

By trace decomposition on $V_0$ the last row has
$v=-s/7$, so $s=7$ and $a_1=a_2=3$. The two seven-rows
restrict independently to $Z,W$ by orthogonality and
\eqref{eq:b3} with $v=0$. Their values must distinguish $Z,W$
and have sum $-1$ and squared absolute values summing to four.
These rows are nonreal: if the two characters were real, their
values on $Z,W$ would be $(-1\pm\sqrt7)/2$, but the product
of the two values would be $-3/2$, impossible. Thus $W=Z^*$.
They are central also in this case, since
$M_g M_Z=M_Z$ and $M_g$ has no fixed vector.
We get $ZV_i=WV_i=L$ and a rank-five subcategory on $G,Z,W$,
necessarily the ring of the Frobenius group of order $21$.
The last products are
\[
                    V_i V_j=g^{i-j}+Z+W+2L .
\]

For existence take $H=C_7\rtimes C_3$ stabilizing a point in
$\mathrm{PSL}_2(7)$ on the projective line. There are two
double cosets and the intersection at the second is a split
torus $C_3$. Hence the untwisted group-theoretical dual has
the five simples of $\Rep H$ and three sevens. Left and right
translation by a character of $H$ shift the three torus
characters in opposite directions since the Weyl element
inverts the torus. The three sevens are self-dual by the
translation argument of Lemma~\ref{lem:three}. The two threes
restrict to the regular representation of the torus, giving
the stated products by reciprocity and dimensions. These rules
give trivial grading since $V_i^2$ contains both threes and
all sevens. The matrix codegree is three: all scalar rows are
one at $g$, and the eigenvalues of $M_g$ are the two primitive
third roots, so the trace of $g$ gives $1-3/b=0$.
\end{proof}

\subsection{Larger matrix codegrees}
\begin{proposition}\label{prop:nci4}
There is no integral ungraded noncommutative category of rank
eight with $b\ge4$.
\end{proposition}
\begin{proof}
Here is the remainder of the divisor calculation following
\eqref{eq:mass8}. For each $(b,f)$ the entries are $(h,j)$.
\[
\begin{array}{cc|l}
 b&f&(h,j)\\ \hline
4&3&(7,44),(8,25),(8,28),(9,24),(12,15)\\
4&4&(5,21),(5,24),(6,14),(8,9),(8,12),(9,9),(10,10)\\
4&5,6&(5,12)\ \text{at }5,\quad(6,8)\ \text{at }6\\
5&3&(4,65),(4,80),(5,16),(6,15)\\
5&4,5&(5,7),(5,8)\ \text{at }4,\quad(5,6)\ \text{at }5\\
6&3&(4,13),(4,16),(5,8),(6,9)\\
7&3&(3,28)\\
8&3&(3,16),(4,8)\\
9&3,4&(3,10),(3,12)\ \text{at }3,\quad(4,4)\ \text{at }4\\
10&3&(3,10),(4,5)\\
25,27&3&(3,4)\ \text{at both}
\end{array}
\]
For example at $(b,f)=(4,3)$ use $7\le h\le18$ and
$j=(6h+l')/(h-6)$ with $l'$ the divisor $l$ multiplied
by $\gcd(6h,h-6)$. At $b>10$ the only possible $f,h$ are
$3,3$ or $3,4$ by $1/f+1/h+1/j\ge1-7/(3b)$.
The displayed table gives $D\le924$ and $j\le80$.

\paragraph{No lines besides the unit.}
If $\cC$ is simple, the dimension theorem of \cite[Theorem~17.1]{BDP}
and \cite{ENOW} give a group representation
category, impossible. Otherwise a proper nontrivial subcategory
is perfect. At rank seven this contradicts
Theorem~\ref{thm:integralone}. By the lower-rank
classification only the rank-five and rank-six rings of
dimensions $60$ and $168$ are possible.

Let $N$ denote this subcategory dimension. Restrict the trace
decomposition to the subcategory. Each character $\lambda$ there
has reciprocal codegree equal to the sum of the reciprocal codegrees
upstairs counted with its restriction multiplicities. In particular
the dimension character needs weight $1/N>1/D$, so some other
codegree is at least $N$. Thus $N=60$ and only
$(b,f,h,j)=(5,3,4,65),(5,3,4,80)$ remain.
The codegrees of $\Rep(A_5)$ are $60,3,4,5,5$. Its dimension
row takes the weights $1/D+1/j$, the three and four take the
corresponding scalar rows and the matrix restricts to the two
five-rows. This follows also by subtracting successively the
positive reciprocal weights. The three-dimensional space on the
outside simples must therefore carry the dimension row and the
two five-rows, by subtracting the regular representation of the
subring. Its multiplication matrix for the four-dimensional
simple is symmetric with spectrum $4,-1,-1$, by the character
values on five-cycles. Adding $I$ gives an integral rank-one
matrix with strictly positive eigenvector and trace five. It is
an integer multiple of $v v^{\mathsf T}$ for a primitive positive
integer triple $v$, impossible.

\paragraph{Odd-order lines.}
A line of order five or seven acts trivially on every block:
the scalar rows besides dimension have only three slots for its
Galois orbit, and the matrix has rational trace. For a line of
order three the matrix trace is $2$ or $-1$. If all scalars are
one there, the trace decomposition forces $b=3$. Otherwise one
conjugate pair, of codegree $l$, is nontrivial there and
\[
                     1=3/l+(2-t_g)/b.
\]
At $t_g=-1$ the table has no repeated $l=3b/(b-3)$.
At $t_g=2$ we have $f=h=3$ and the two rows are supported on
the three lines, exhausting their norms. Hence these lines fix
all other simples on both sides. All five exterior dimensions
are divisible by three, so $D\ge48$ and $D\equiv3\bmod9$.
This leaves $48,84,300$. At $84$ five positive squares cannot
sum to nine. At $300$ the four-row is supported on the lines and
one other simple. On the remaining four simples trace decomposition
gives $12\mid d_X$ since $b=25$, exceeding the dimension.
At $48$ the exterior dimensions are all three. By solvability
we have a $C_3$-equivariantization with a pointed quotient of
order sixteen and no nonidentity fixed point downstairs. This
group is abelian: its center has order at least four by the action,
and if the center has index four the commutator group has order
two in the nonabelian case. Indeed the commutator pairing on the
Klein quotient then has image of order two. Thus the orbit sums
commute and rigidity determines the line coefficients, a
contradiction.

\paragraph{An involution.}
We now have two or four lines, and the group is abelian. In
particular $D\ge20$. Let $g$ be an involution, $r_-$ the number
of scalar rows taking value $-1$ on it and $m$ its negative
multiplicity on the two-dimensional module. The number of
transpositions and the negative trace mass are respectively
\[
            r_-+2m\le4,\qquad
        \sum_{\chi(g)=-1}1/f_\chi=1/2-m/b .
\]
Each negative row has codegree at least four: fixed points have
zero value, and the entries besides $1,g$ occur in opposite
pairs. If a further entry is nonzero, the Galois average of its
squared modulus is at least one. This also excludes codegree three.

If $m=2$ we have $b=4$ and all scalars are positive on $g$.
It is central and acts freely. Quotienting by $g=1$ gives a
rank-four fusion ring on the orbits, whose codegrees
$D/2,f/2,h/2,j/2$ are integral. In particular $f,h,j$ are even.
At $D=24$ there is no dimension profile with two or four lines,
since the remaining six or four squares are at least four and
$20$ is not a sum of four squares at least four.
This leaves $84,20$ and in both cases $f=4$. In the quotient,
codegree two gives a second line fixing the other two simples.
All scalar rows are real. This is immediate at $84$, and at
$20$ the quotient has dimensions $1,1,2,2$. If the twos were
dual to one another their product would have dimension $2+4a$
for an integer $a$, impossible.

For a representative $X$ of any nonunit orbit the matrix $M_X$
is traceless of squared Hilbert--Schmidt norm two. Indeed the
orbit difference $X-gX$ lies entirely on the matrix block, and
is orthogonal to $1-g$. It is invertible since $X^*$ is in
the same orbit and the matrix is Hermitian or skew-Hermitian.
But a lift $u$ of the second line fixes each nonline orbit, so
$M_u M_X=\pm M_X$ there, contrary to $\tr M_u=0$.

If $m=1$ the mass condition and table leave a single negative
four-row at $b=4$, or the negative four- and eight-rows at
$b=8,D=24$, already excluded. For the single four-row the
two entries outside $1,g$ are opposite signs. Their positions
are transposed by $g$ on both sides. On the remaining four
positions the left and right actions must be distinct commuting
transpositions, hence disjoint. Duality exchanges their supports.
By Lemma~\ref{lem:matrix8} we need two non-self-dual pairs, so
$h=j$. This leaves $D=36,20$, both solvable. We must have
another central line by triviality of the grading, hence four
lines. They occupy the first two orbits since they commute with
$g$. The four other dimensions are equal, forcing $D=20$
and dimension two. But $XX^*$ for such an $X$ has two lines
and would require a self-dual two, impossible.

Finally if $m=0$ the negative mass $1/2$ requires two fours.
Indeed three negative rows would give $1/D+2/b=1/2$, impossible
here. This leaves $b=9,D=36$. With four lines the four fixed
simples have even dimension by the module argument, so their
halved dimensions would give four positive squares summing to
eight. With two lines the second transposition has odd dimension
by reduction modulo four, hence three and all four fixed simples
have dimension two. Solvability now gives a central $C_2$
and quotient of dimension eighteen with nine lines and one
three. In the equivariantization the four twos are free line
orbits, the two threes are the two lifts of the singleton, and
their products commute. In detail a two times a three gives
both threes since the two is fixed by the character line.
Products of twos commute since the nine lines form an abelian
group, and the two threes differ by the central line. This is
the final contradiction.
\end{proof}

\begin{theorem}\label{thm:nci}
There are seven noncommutative integral Grothendieck rings of
rank eight. Five are graded as in Theorem~\ref{thm:intgraded}.
The other two have dimension $168$, with proper subcategories
of ranks seven and five as in Theorem~\ref{thm:integralone}
and Proposition~\ref{prop:nci3}, respectively.
\end{theorem}
\begin{proof}
The preceding propositions leave the noncommutative corank-one
ring of Theorem~\ref{thm:integralone} and the projective-line
ring. They have different dimensions of simples, and both have
trivial grading. In the corank-one case this follows from $X^2$
containing the whole basis.
\end{proof}
\section{Cyclic lines and a fixed-point-free action}\label{sec:cyclic}
We continue with integral ungraded rings. In the commutative
case suppose that the group of lines is cyclic of order $p$
and fixes every nonline. Apart from the corank-one case,
Lemma~\ref{lem:fixedlift} gives a quotient $\cA$ with a cyclic
action of order $p$ free on every nonunit simple. Indeed, any
nontrivial stabilizer, being cyclic, has at least two projective
irreducibles permuted transitively by the characters of the acting
group. Hence the quotient rank is $1+p(8-p)$. Products upstairs
are recovered from products of orbit sums and the line terms,
the latter determined by rigidity.

\subsection{A prime occurring once}
\begin{lemma}\label{lem:deckprime}
Suppose a commutative integral Grothendieck ring of dimension $n$
has a cyclic group of based automorphisms of order $p$ acting
freely off the unit. Then $p\mid(q-1)$ for every prime $q$
with $q\parallel n$. If there are $k$ nonunit orbits, the
codegrees off the Perron row occur in $k$ groups of $p$ equal
entries, with representatives $l_i\mid n$ satisfying
\[
        1/n+p\sum_{i=1}^k1/l_i=1,\qquad n\equiv1\bmod p .
\]
\end{lemma}
\begin{proof}
The character and simple bases have equal fixed counts for
each group element by the trace, so the action on all
non-Perron rows is free. This proves the last assertions.
Over the maximal unramified completion at $q$ consider the block
of the Perron character. By Proposition~\ref{li:conductor} it
has exactly one other local field factor, a totally ramified
field with maximal projected order, whose trace-dual lattice
is the maximal ideal. Write $e$ for its ramification degree.
The codegree has valuation one since it is a rational divisor
of $n$ and cannot be a unit. Thus the different has valuation
$e-1$ upstairs, so the extension is tame. Its orbit has size
$e\mid q-1$ since the character fields are cyclotomic. This
whole orbit is stable under the action fixing the Perron row,
so $p\mid e$.
\end{proof}

\subsection{Order four}
\begin{lemma}\label{lem:freefour}
An integral category of rank seventeen with a tensor action of
$C_4$ free on the nonunit simple classes is pointed.
\end{lemma}
\begin{proof}
Write $t$ for a generator, $n$ for the dimension. By the
free orbits $n$ is odd. First we check commutativity directly.
As in Lemma~\ref{lem:odd13} all nonunits are paired, and the
only irreducible representation fixed by linear duality is the
Perron row. Here the only additional alternating possibility
would have size four, which with the Perron row would give
negative total trace. All exchanged matrix factors are of
size two. If there are two pairs with the same codegree $b$,
then $8/b+1/n=1$, impossible. Otherwise a pair of size-two
factors of codegree $b$ is preserved as a set by $t$ and Galois.
For either matrix trace $\chi$, all $|\chi(X)|^2$ are integers,
constant on $t$-orbits. This gives $2b=\|\chi\|^2\equiv0\bmod4$,
a contradiction.

Thus $t^2$ acts by duality \cite[Corollary~3.2]{R7Fpf}.
All subcategories of rank at most thirteen are pointed by
Lemma~\ref{lem:fp13} and \cite[Lemma~5.4]{R7}. A nonpointed
proper subcategory would have rank fifteen. It cannot be
$t$-stable, so intersects its translate in rank thirteen
and has thirteen lines. These fix the two nonlines.
The grading of this rank-fifteen category must be trivial:
a proper adjoint subcategory is pointed of order one or
thirteen, and transitivity in each component would require
a nontrivial square dividing that order. Lemma~\ref{lem:fixedlift}
and the inversion argument of Lemma~\ref{lem:fp13} now give a
contradiction.

Assume $\cA$ nonpointed. A proper adjoint subcategory is pointed
and must have order nine since its order contains a nontrivial
odd square. Each nonregular component is then a singleton.
The argument of \cite[Lemma~5.4]{R7} applies: a singleton
trivializes the pointed associator. The involution $t^2$ on
this subcategory is inversion with trivial tensorator class,
since inversion fixes alternating bicharacters of odd order.
Its Brauer--Picard element is the central scalar $-1$ on
the group and its character group. Transport by the involution
therefore fixes each component class, whereas duality takes
each class to its inverse. The grading group has odd order,
so each class must be trivial, excluding the singleton.
Hence $\cA$ is ungraded.

The number of lines is $1,5,9$ or $13$. All lines fix every
nonline if there are at least five of them: any moving orbit
would have at least three elements and have four distinct
$t$-translates, since duality cannot preserve an odd orbit.
For five lines such an orbit would have size five. The prime
cases are again excluded by Lemma~\ref{lem:fixedlift} and
inversion. At one line the category is simple, and the same
argument as for rank thirteen excludes codegrees five and
seven. The minimum is then at least nine by reciprocal mass.
At nine lines this lower bound is automatic.

The following table gives all possibilities from
Lemma~\ref{lem:deckprime} with $p=k=4$, $l_i\ge9$ odd and
$n\equiv17\bmod32$ (four orbits of odd dimensions).
\[
\begin{array}{c|r@{\qquad}c|r}
(l_i)&n&(l_i)&n\\\hline
9,9,37,1341&49617&9,9,39,507&1521\\
9,9,45,181&8145&9,9,65,81&5265\\
9,9,73,73&657&9,15,15,181&8145\\
9,15,17,75&3825&9,17,25,25&3825\\
13,13,13,53&689&&
\end{array}
\]
Use sorted odd denominators. With $k'$ slots and residual $x$
use $4<xl\le4k'+1$. For the last slot $x=a/c$ in lowest
terms take $l=(4c+j)/a$, $j\mid c$, $j<c$, $n=cl/j$.
Require all denominators to divide $n$ and each prime occurring
once in $n$ to be $1\bmod4$. Each displayed $n$ has at most
two prime divisors or has three including one of valuation
one, so the simple case is excluded as in Lemma~\ref{lem:fp13}.

With nine lines the eight nontrivial line characters give the
first two nines. The two exterior orbits have dimensions $a\le b$,
odd multiples of three with $\gcd(a,b)\mid9$. Solving
$n=9+4a^2+4b^2$ gives
\[
\begin{array}{c|l}
49617&(9,111),(51,99)\\
8145&(3,45)\\
5265&(15,33)\\
657&(9,9).
\end{array}
\]
The first entry at $49617$ and the row at $8145$ give proper
nonpointed subcategories by $a^2<b$. For $a=51,15$ apply
the nine character spaces of $Y^*Y$ at $d_Y=a$ as in
Lemma~\ref{lem:fp13}. Each has dimension $a^2/9\equiv1\bmod3$,
so contains at least one line and therefore exactly one.
But $288$ is not a nonnegative combination of $51,99$, nor
is $24$ one of $15,33$.

Finally at $657$ solvability gives central $C_3$. Use $t^2$
for inversion. Its quotient of dimension $219$ has three lines
and twenty-four threes. It is ungraded as at $111$ in
Lemma~\ref{lem:fp13}, and a second central $C_3$ gives a
pointed quotient of order $73$. Thus the first quotient has
commutative ring, again impossible by inversion.
\end{proof}

\subsection{Order five}
\begin{lemma}\label{lem:freefive}
An integral category of rank sixteen with commutative ring and
a tensor action of $C_5$ free off the unit is pointed.
\end{lemma}
\begin{proof}
The number of lines is $1,6,11$ or $16$. Six are impossible
by the absence of an automorphism of order five. Eleven would
fix all five remaining objects of common dimension $a$. Then
$11\mid a$ and $a^2=11+ma$ for some integer $m$, so $a=11$.
The grading is trivial: if the adjoint part contains one
nonline it contains all by the action, and a pointed adjoint
part is impossible by the component dimensions. Apply
Lemma~\ref{lem:fixedlift}. The quotient is pointed of order
$56$, with a group automorphism of order eleven free off the
unit. It stabilizes a Sylow seven-subgroup by the Sylow count
and cannot act freely on it.

Suppose only the unit is invertible. Choose a minimal nontrivial
subcategory. It is simple, perfect and has rank at least five.
It must be preserved by the action since five different translates
with pairwise trivial intersection require at least $21$ simples.
Its rank is $6,11$ or $16$. Rank six is impossible since a common
nonunit dimension would divide one.

Write $n$ for the dimension of this subcategory. Its grading
is trivial by simplicity. For $k=2,3$, the divisor calculation
of Lemma~\ref{lem:deckprime} leaves the following values of $n$,
grouped by the least codegree $l$:
\[
\begin{array}{cc|l}
 k&l&n\\\hline
 2&9&36\\
 3&6&216,396,576,1116,1296,2196,6516,7776\\
 3&7&196\\
 3&8&176,216,656,1296\\
 3&9&396,576,1116,2196,6516\\
 3&11,12&176\ \text{at }11,\quad36\ \text{at }12 .
\end{array}
\]
As before use $5<xl\le5k'+1$, skip multiples of five,
and take $(5c+j)/a$ at the last slot with $j\mid c$, $j<c$.
Keep $n$ divisible by all entries, $n\equiv1\bmod5$, and
$q\equiv1\bmod5$ for $q\parallel n$.
Apart from the two-prime dimensions, excluded by solvability,
each $n$ is $36q$ with $q=11,31,61,181$. Thus by
\cite[Proposition~16.3]{R6} we have a finite simple group
representation category. The tensor automorphism preserves
its symmetry since the group has no nontrivial normal abelian
subgroup (as in Section~\ref{sec:oneweak}). It therefore acts
by a group automorphism. Its permutation of the irreducibles
has order five, and we can take a power giving an automorphism
of order five with the same fixed classes: the fifth power
is inner by symmetric reconstruction and $5\nmid n$.
The induced permutation on conjugacy classes has only the
identity fixed by the trace. Yet a Sylow two-subgroup is
preserved since the Sylow count divides $n$. This subgroup
has order four, a contradiction.
\end{proof}

\subsection{Order three and no lines}

\begin{lemma}\label{lem:perfectthree}
There is no nontrivial integral category of rank at most sixteen
with commutative ring, no lines except the unit, and a tensor
action of $C_3$ free on nonunit simple classes.
\end{lemma}
\begin{proof}
Choose a minimal nontrivial fusion subcategory. It is simple
and perfect. If it has three distinct translates, these
intersect pairwise only at the unit. Its rank is then at most
six. The only possibilities have dimensions $60,168$ by
\cite{R2,R3,R4,R5,R6}, whereas the ambient dimension is $1\bmod3$.
Thus it is stable. Work in this subcategory, writing $1+3k$
for its rank and $n$ for its dimension.

If braided it is modular or the representation category of
a nonabelian simple group, by \cite[Corollary~5.4]{LPRinterp}.
The former is excluded by the rank bound of \cite[Corollary~B]{BDPrank}.
In the latter case we obtain a group automorphism of order
three moving every nonidentity class, just as in
Lemma~\ref{lem:freefive}. This contradicts Thompson's theorem
\cite{Thompson}. Thus its center is simple
\cite[Theorem~5.1]{LPRinterp}. In particular each $n/l_i$
of Lemma~\ref{lem:deckprime} has at least two prime divisors
by \cite[Corollary~7.2]{ENOW}. Moreover $n$ has at least four
prime factors, or exactly three all of valuation at least two,
by solvability and \cite[Proposition~16.3]{R6}.

For each orbit of rows let $U_i$ be the vector of sums of one
row on the $k$ exterior triples. Write $a$ for the vector of
simple dimensions, one per triple. Orthogonality gives
\begin{equation}\label{eq:Uthree}
 \langle U_i,U_j\rangle=l_i\delta_{ij}-3,\qquad
 U_i\cdot a=-1,\qquad
 \sum_i U_i/l_i=-a/n.
\end{equation}
Indeed the sum of the three rows has value three at the unit
and value $U_i(X)$ at every member of the triple of $X$.
When $l_i$ occurs just once in the list of representatives,
$U_i$ is integral by Galois symmetry. A four is necessarily
unique and gives a vector of norm one, forcing a line.
At five or seven a triple would give three twist-one labels
of denominator five or seven in the simple integral center,
impossible by \cite[Theorem~5.15 and Corollary~6.16]{BDPrank}.
Thus $l_i\ge8$.

Here is the divisor calculation. The three final columns
are included to make the arithmetic reproducible.
Set $l=l_k$, $M=\operatorname{lcm}(l_1,\ldots,l_{k-1})$,
$g=n/M$.
\[
\begin{array}{c|r|r|r}
(l_1,\ldots,l_k)& n & H=(3n+l)/g^2 & \prod_i l_i/n\\\hline
8,8,13,157,24496&49996336&16&64\\
8,8,16,49,2353&1844752&1&64\\
8,8,16,49,2356&461776&4&256\\
8,8,16,49,2366&132496&14&896\\
8,8,16,50,1204&120400&4&512\\
8,8,16,50,1210&48400&10&1280\\
8,10,10,125,3002&1501000&2&200\\
8,10,10,125,3010&301000&10&1000\\
8,10,10,125,3025&121000&25&2500
\end{array}
\]
For a direct verification, in increasing order at residual
$x=1-3\sum_{\rm taken}1/l_i$ with $b>1$ slots left, take the
nonmultiples of three in $3<xl_i\le3b+1/6$. At the last
slot write $A=Mx$. Take divisors $h$ of $M$ having at
least two prime factors, with $3h+1$ divisible by $A$.
Then $g=(3h+1)/A$, $n=Mg$, $l=Mg/h$. This is exhaustive
since $h=n/l$ and $\gcd(h,g)=1$. Keep $l\ge l_{k-1}$
and require two distinct prime divisors in every $n/l_i$.
Here are intermediate subtotals, first after these divisions,
then on requiring $q\equiv1\bmod3$ for $q\parallel n$,
and finally after the prime count for $n$.
\[
\begin{array}{c|r|r|r}
\text{prefix},\ k=5& & &\\\hline
8,8&117&23&6\\
8,10&204&13&3\\
8,11\text{ or }8,13&53&0&0\\
8,14&13&4&0\\
8,\ge16&3&0&0\\
10&48&1&0\\
11&7&0&0\\
13&1&1&0\\
\ge14&0&0&0
\end{array}
\qquad
\begin{array}{c|rrr}
 k\le4 &&&\\\hline
 1,2,3&0&0&0\\
 4&8&0&0
\end{array}
\]
For example after $8,8$ the third entry runs from $13$
through $36$ omitting multiples of three. After $8,8,13$
the next entry has $156<l_4\le320+2/3$, and
$A=M(l_4-156)/(52l_4)$.

In every row of the first table $l$ is unique. The vector
\[
                       K=(3a-U_k)/g
\]
has strictly positive integral coordinates. Indeed the unit
and the last relation of \eqref{eq:Uthree} give
$1+3h\equiv0$ and $a+hU_k\equiv0$ modulo $g$.
Equality $U_k(X)=3d_X$ would make a non-Perron character
agree with dimension on $X$ and hence on the whole category
by simplicity. Also $\|K\|^2=H$ and $K$ is perpendicular to
all earlier rows. This excludes $H=1,2,4,10$, none of which
is a sum of five positive squares. At $25$ the only possibility
is $(3,2,2,2,2)$. The unique eight gives an integral row of
squared length five, either five signs or a two and a one
up to signs. Neither can be perpendicular to $K$.

At $H=14$ the determinant in \eqref{eq:Uthree} has absolute
square $896=2^7\cdot7$ by the determinant lemma. Inertia
at seven fixes the vectors $U_i$, since the only repeat is
eight and those rows are unramified there by
Proposition~\ref{li:conductor}. The determinant changes at most by
sign under every Galois automorphism. Its square would thus
be $\pm896$, impossible at seven.

Finally at $H=16$, the thirteen-rows form the other inertia
orbit at thirteen by the proof of Lemma~\ref{lem:deckprime}.
They are real by the odd orbit size and cyclotomicity. For
one such row and its translate, the squared distance $26$
splits into terms $(x-y)^2+(y-z)^2+(z-x)^2$ for its entries
on each triple. Each term is an even integer divisible by
thirteen, by cyclic conjugacy and reduction in inertia.
Hence only one triple varies. All other coordinates of
$U_3$ are multiples of three. Its squared norm ten forces
a one and a three up to signs. These two triples are
self-dual term by term, since each of the two absolute
values occurs once and an involution commuting with a
three-cycle is trivial there. The indicators are constant
signs on each triple. This contradicts
\eqref{eq:oddf} on a thirteen-row.
\end{proof}

\subsection{A Klein group calculation}

\begin{lemma}\label{lem:klein2}
Let $H=C_2^2$ be a group of lines in an integral category.
Suppose all other simples have stabilizer on both sides of
order two or four, with the same left and right action. At most
two of the simples fixed by all of $H$ have dimension $2\bmod4$.
\end{lemma}
\begin{proof}
All exterior dimensions are even by the cyclic module argument.
The existence of a full fixed point trivializes the pointed
associator. Take a full fixed point $X$ with $d_X=2a$, $a$ odd.
In the four character spaces of $X^*X$ for the insertion of
$H$ each dimension is $a^2$, as in Lemma~\ref{lem:fp13}.
Each therefore contains one line. The characters on these
four lines differ by $b_X(-,h)$, $h\in H$, by right translation.
Thus $b_X$ is nondegenerate.

Take another such object $Y$, possibly equal to $X$ but with
$Y\ne X^*$. We claim the left projective action classes of
$X^*$ and $Y$ differ. If equal, identify the two cocycles.
Insertion at the cut in $XY$ is now a genuine action of $H$,
the action on $X$ being dual inverse to that on $X^*$.
On $\Hom(XY,Z)$ the left translations by the stabilizer of
$Z$ permute its character spaces by the corresponding characters
of $b_X$, as in Lemma~\ref{lem:gap}. Thus a full fixed point
has multiplicity divisible by four, and each object in a pair
has even multiplicity. The latter multiplicities are equal
within each pair. There are no lines in $XY$, so its dimension
is a multiple of eight, a contradiction.
Replacing $X$ by its dual, we obtain pairwise distinct left
classes. There are only two since a cocycle class is determined
by the commutator of lifts of two generators.
\end{proof}

\begin{lemma}\label{lem:kleinfixed}
Suppose an integral ungraded category with commutative ring
has four lines $H=C_2^2$ fixing every nonline. If there are
at least three nonlines then at least one has dimension $2\bmod4$.
\end{lemma}
\begin{proof}
Assume all nonline dimensions divisible by four. Write
$n=4N$ for the dimension, $e$ for the number of nonlines.
Thus $N\equiv1\bmod4$. Use $v=I(1)$, $w_g=I(g)$,
$1\ne g\in H$. The three nontrivial characters of $H$
give three induction labels of dimension $N$. Each contains
the unit once on forgetting and any other line at most once:
two occurrences would exhaust the twist-one mass $2N$ of
$w_g$, whereas $(v,w_g)=e\ge3$. Hence each contains just
one line by reduction modulo four.

Remove these labels and the vacuum from $v$, leaving $v_0$
of length squared $e$ and dimension $N-1$. Write $w_g^\pm$
for the two twist parts of $w_g$. We have
\[
 (w_g^-,w_h^-)=2\delta_{gh},\qquad
 (w_g^+,w_h^+)=e+2\delta_{gh}.
\]
Indeed $(w_g,w_h)=e+4\delta_{gh}$, and $STw_h=Tw_h$ by
the calculation of \cite[Lemma~3.10]{R7}, since $TSw_h=Sw_h$
and $S^2 w_h=w_h$. Thus $(w_g,Tw_h)=(Sw_g,Tw_h)=e$,
as $Sw_g$ agrees with $v$ on $v_0$ and the deleted labels
do not occur in $w_h$.

We have $\|w_g^+-v_0\|^2=2$, $(w_g^+-v_0,v_0)=0$ and the
difference has dimension $N+1$. A negative entry would have
to be on $v_0$, so by orthogonality the positive entry would
also be there. This is impossible since $\dim v_0=N-1$.
Thus $w_g^+$ is $v_0$ with two further terms, disjoint for
the three $g$. Each of the latter forgets to exactly one
line and some nonlines, and its odd dimension divides $4N$,
hence $N$. The two dimensions sum to $N+1$, so they are
$1,N$. We have central lifts of twist one for all four lines.

In the resulting equivariantization by $\widehat H$, the
category downstairs has odd dimension $N$. All its simple
dimensions are odd and only the unit is self-dual by the
odd-dimensional argument in Lemma~\ref{lem:odd13}. Every
nonunit orbit is free: a cyclic stabilizer of order two would
give a moving pair upstairs. A full stabilizer would require
a single projective irreducible of dimension two, giving
dimension $2\bmod4$ upstairs.

The preceding argument does not require the original ring
to be commutative. Each line is central in that ring and
the three nontrivial characters extend by zero. All other irreducibles are trivial
on the lines and contribute to $v_0$ with their degrees
as multiplicities, by the induction transform.
When the original ring is commutative, so is the invariant
algebra downstairs. As in Lemma~\ref{lem:fixedlift}, each non-Perron character there
has weight $4/f_\chi$ with $\chi$ from $v_0$. Each such
label contains all four lines once, so $f_\chi$ is odd.
On a matrix factor of size $m$ downstairs with orbit of size
$b$, its stabilizer of order $4/b$ acts by a projective
representation with no repeated irreducible. An irreducible
summand of size $a$ gives invariant weight $ba/f$, with $f$
a downstairs codegree. Hence $4\mid ba$ and $a^2\le4/b$,
forcing $b=4$ and $m=1$. The Perron factor is already scalar.
The ring downstairs is commutative, and each nonidentity
deck transformation acts by duality \cite[Corollary~3.2]{R7Fpf}.
This contradicts the free action.
\end{proof}

\subsection{The order-three quotient}

\begin{lemma}\label{lem:freethree}
An integral category of rank at most sixteen with commutative
ring and a tensor action of $C_3$ free off the unit is pointed.
\end{lemma}
\begin{proof}
Induct on rank. Write $t$ for the generator, $m$ for the
number of lines. Assume the category nonpointed. The possible
values $1,4,7,10,13$ reduce to $4,7,13$ by
Lemma~\ref{lem:perfectthree} and the automorphism group at ten.
At four the group is $H=C_2^2$. A free orbit of the lines on
nonlines requires three such orbits, since its size is prime
to three. This uses all twelve available positions at $m=4$.
All nonlines then have the same dimension $d$, and $d\mid1$
by taking $XX^*$, impossible. Thus $m=7,13$ gives only fixed
objects, and at four all exterior line orbits have sizes one
and two. In the latter case Lemma~\ref{lem:klein2} rules out
a full fixed point of dimension $2\bmod4$, by the action of $t$.

The grading is trivial. Otherwise the adjoint category is
pointed by induction and contains all the lines since it
contains the stabilizers, which generate by the action of $t$.
Transitivity on a component now requires a nontrivial square
dividing $m$ and hence a full fixed point of dimension two
at $m=4$, already excluded.

\paragraph{Four lines.}
By Lemma~\ref{lem:kleinfixed} there must be a pair. Let $h$
be the number of pairs with any one of the three given
stabilizers. It is constant by $t$ and is one or two.
Over a nontrivial character of $H$ there are $1+h$
rows, one slot from the lines and one from each pair with
stabilizer its kernel. Their codegrees are even since each is
$4+2\sum |x_i|^2$ on representatives of these pairs. Their
reciprocals sum to $1/4$. The category dimension $4N$ has
$N$ odd, since full fixed points have dimension divisible by
four and all pairs have even dimensions. For $h=1$ write the
two codegrees as $2u,2v$. Then $(u-2)(v-2)=4$, giving
$8,8$ or $6,12$, both impossible since $8,3\nmid4N$.

For $h=2$ write $2u\le2v\le2w$. The equation
$1/u+1/v+1/w=1/2$, with $3,4$ dividing none of $u,v,w$,
forces $u=5$ and $(3v-10)(3w-10)=100$, giving $v=5,w=10$.
In particular $5\mid N$. Here $N=1+6(a^2+b^2)$ for pair
dimensions $2a,2b$. The remaining two triples of non-Perron
rows have codegrees $x\le y$ dividing $4N$ with
\[
                 12/x+12/y+1/N=1 .
\]
For completeness take $13\le x\le26$ prime to three.
Writing $1-12/x=A/B$ in lowest terms, $h'=4N/y$
divides $4B$ since $AN=B(3h'+1)$. Retain $h'>1$,
$y\ge x$, $x\mid4N$, $N$ odd divisible by five.
The results $(x,y,N)=(14,85,595),(25,25,25)$ are both
impossible. The first has $5\parallel4N$ contrary to
Lemma~\ref{lem:deckprime}, and the second requires
$a^2+b^2=4$.

\paragraph{Seven or thirteen lines.}
Use Lemma~\ref{lem:fixedlift}. The quotient has commutative
ring and the group of permutations generated by the deck
group $C_m$ and the descended $t$ is the nonabelian group
$L=C_m\rtimes C_3$. Indeed conjugation on the deck group has
order three and the cube of the descent is a deck transformation
fixed by this conjugation, hence the identity. The action is
free on nonunit simples since the deck orbits themselves are
cycled by $t$.

No nontrivial finite abelian group admits such a free action
by automorphisms. On prime torsion the characteristic cannot
divide $|L|$ by unipotence. Over a splitting field, the
nontrivial eigencharacters of $C_m$ occur in triples permuted
by an element of order three. The sum of the three translates
of an eigenvector is a nonzero fixed vector. Thus the quotient
has no lines except the unit. The same argument on grading
characters shows it is ungraded, since the action on non-Perron
rows is free and the universal grading group is abelian.

The quotient dimension $n$ is square-full. Indeed the other
inertia orbit in the proof of Lemma~\ref{lem:deckprime}
would admit a free $L$ commuting with a transitive cyclic
action, impossible. With $p=|L|$ the reciprocal identity of
that lemma still applies. At $p=39$ there is just one orbit
and $l_1>p$ would give $n\le p+1$, impossible. At $p=21$
there are at most three orbits. The square-full possibilities
are
\[
 (l_1,l_2,l_3\,;\ n)=
 (32,64,1352\,;\ 10816),\
 (34,68,289\,;\ 1156),\
 (40,80,100\,;\ 400).
\]
To check the divisions, at residual $x$ with $b$ slots take
$21<xl_i\le21b+1/2$ prime to $21$ in the sense
$\gcd(l_i,21)=1$. At the final $x=A/B$ take
$h\mid B$, $h>1$, $n=B(21h+1)/A$, $l_i=n/h$.
Impose divisibility by the preceding entries and square-fullness.
Every remaining dimension has only two primes, so solvability
forces a nonidentity line \cite{ENOW}, a contradiction.
\end{proof}

\begin{proposition}\label{prop:cyclicfixed}
Among the commutative integral ungraded rings with a nontrivial
cyclic group of lines fixing each of at least two nonlines there
are precisely six. They are the representation rings of
\[
              \widehat B\rtimes C_p
\]
for the following actions on $B$, taken contragrediently on
its character group.
\[
\begin{array}{cccl}
p &B&D&\text{action on }B\\\hline
2&C_{13}&26&\text{inversion}\\
3&C_2^4&48&\text{two irreducible planes}\\
3&C_4^2&48&\text{companion of }z^2+z+1\\
4&C_{17}&68&\text{order four}\\
5&C_2^4&80&\text{irreducible}\\
6&C_{13}&78&\text{order six}
\end{array}
\]
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:fp13}, \ref{lem:freefour},
\ref{lem:freefive} and \ref{lem:freethree} give pointedness
of the quotients. At four and six their dimensions are odd
by the free action, and at six one uses the deck involution.
The quotient group $B$ is abelian by commutativity downstairs,
including at four and six by the same lemmas.
At order sixteen the successive nonzero factors of the
two-power filtration of $B$ must admit a free action off zero.
Indeed an invariant coset has a fixed point by coprimality.
Their dimensions over $\F_2$ are multiples of two at three
and of four at five. This gives the groups in the table and
the unique indicated representations in characteristic two.
On $C_4^2$, any primitive vector and its translate form a
basis by reduction modulo two, and $t^2+t+1=0$ since $t-1$
is invertible. The other actions are unique up to changing
generators. The orbit rule at the start of the section gives
the stated rings and the semidirect products are centerless.
At $48$ the nonline orbits are all self-dual in the elementary
case and just one is self-dual in the other.
\end{proof}
\section{At least four lines in the integral case}\label{sec:manylines}
We retain the hypotheses of integrality, commutativity and
trivial grading. The corank-one case has already been classified.

\subsection{Six lines}

\begin{proposition}\label{prop:twoout}
With six lines interchanging the two nonlines the answer is the
ring of $\Vec_{Q_8}^{C_3}$ for the action cycling $i,j,k$.
\end{proposition}
\begin{proof}
The stabilizer $H=C_3$ fixes the two nonlines $X,Y$ of
common dimension $d$. Since $d\mid3$ by taking $XX^*$, both
dimensions are three. Write $g$ for the line of order two.
If $X^*=X$, then $X^2=\sum H+aX+(2-a)Y$.
If $a=0$ or $2$ one nonline with $H$ gives a grading
with regular exterior, and if $X^*=Y$ the coefficients in
$XY$ are equal by duality. We distinguish the two remaining
possibilities categorically.

The bimodule commutation bicharacters for $X,Y$ over $H$
are trivial, since otherwise Lemma~\ref{lem:gap} would force
all nonline multiplicities to be multiples of three.
Consequently the dual along the regular algebra of $H$ is
pointed. On each nonline there are nine one-dimensional
bimodules in the dual: the two cyclic actions can be
normalized to commute. The line orbits give the other six
lines by cyclic stabilizers. Present the original category
as a dual of this pointed category on a group $L$ of order
$24$, at a subgroup of order three. The latter order follows
also by restricting to the original pointed subcategory on
$H$, where the one-vertex module dualizes back along
$\widehat H$.

The subgroup is not normal, since cyclic intersections have
trivial multipliers and there are nonlines. The Sylow count
is four. Its normalizer has order six and centralizes it:
on the normalizer coset the left and right character
translations agree by commutativity, and they differ by
conjugation on $C_3$. The permutation image on the four
Sylow subgroups is transitive with order divisible by three.
It is $A_4$, since in $S_4$ a three-cycle has centralizer
of order three. The preimage of the Klein group has order
eight and admits an automorphism cycling the three nontrivial
cosets of a central involution. As in Section~\ref{sec:corank}
it is $C_2^3$ or $Q_8$. In the first case the action splits
as a trivial line and an irreducible plane. The group then
has a quotient $C_2$ killing the Sylow three, so the
double cosets give a grading. In the second case the two
three-element orbits in $Q_8$ are inverse to each other,
so the two corresponding simples are dual regardless of
the associator.

This forces $XY=\sum H+X+Y$ and $X^2=gXY$. These products
are realized by the indicated equivariantization, using
the two orbits of $i$ and $-i$. The adjoint ring is full.
\end{proof}

\subsection{Four lines and two moving pairs}
Write $G$ for the four lines. A single free orbit outside $G$
is impossible by $d\mid1$. Recall that for an orbit $O$,
a character over $\xi\in\widehat G$ can be nonzero on $O$
only if $\xi$ is trivial on its stabilizer. The number of
rows over $\xi$ counts precisely those orbits by the regular
representation, and their reciprocal weights sum to $1/4$
by restriction. All exterior dimensions are even.

\begin{lemma}\label{lem:twopairs}
There is no ungraded example with two exterior pairs.
\end{lemma}
\begin{proof}
Write their dimensions as $2a,2b$. We have
$D=4(1+2a^2+2b^2)\equiv4\bmod8$. Both codegrees $f\le h$
other than $D$ above the trivial character are even by
pairing, since half of each is an algebraic integer.
The equation $1/f+1/h+1/D=1/4$ gives
\[
                 (f,h,D)=(6,14,84),(6,18,36),(10,10,20).
\]
Indeed try even $6\le f\le10$, and for $1/4-1/f=A/B$ take
$D/h\mid B$. At $36$ there is no pair of positive squares.
At $20$ each row over a nontrivial character above a pair
would have even codegree $>4$ properly dividing $20$, hence
ten. Their reciprocals cannot sum to $1/4$.

At $84$ we have $a=1,b=3$ after ordering. The six-row takes
values $-1,0$ on the two pairs by orthogonality with dimension.
Hence the fourteen-row takes values $2,-1$. The lines and
twos therefore form a subcategory of dimension twelve, by
equality with the dimension character. Its six-dimensional
induction label $A$ in the center of the whole category
(the label of the fourteen-row) generates a Tannakian
subcategory $\Rep L$, by the argument of Lemma~\ref{lem:twotrans}.
Indeed $FA$ contains the unit so lies in the rank-six subcategory.
No further nontrivial induction label lies in $\Rep L$:
its dimension would be at least seven, already giving
$1+6^2+7^2>84$. To check the bound, when the two pair
stabilizers differ the two rows over each relevant nontrivial
character have codegrees $6,12$ by reciprocal mass and
$8\nmid D$. When they agree the three even proper divisors
$>4$ of $84$ with reciprocal sum $1/4$ are $12,12,12$.
Thus the permutation representation in Lemma~\ref{lem:twotrans}
is $1+A$, giving a faithful doubly transitive group on seven
letters. Its order divides $84$, so its Sylow seven is normal
and the point stabilizer is cyclic of order six. Its six
characters cannot embed among the four lines.
\end{proof}

\subsection{Four lines, one pair and two fixed points}
Write the pair as $P,P'$ and the fixed points as $X,Y$, with
\[
 d_P=2a,\quad d_X=2b,\quad d_Y=2c,\qquad
       D=4N,\qquad N=1+2a^2+b^2+c^2 .
\]
Write $s$ for the nonidentity element fixing $P$. There are
two rows supported on the lines alone, of codegree four.
Over the nontrivial character trivial on $s$ there are two
rows of even codegrees $u,v$ with $1/u+1/v=1/4$.
Thus
\[
                  (u,v)=(6,12)\quad\text{or}\quad(8,8).
\]
Write $f\le h\le j$ for the remaining codegrees besides $D$.
The rows over the trivial character are given by their three
entries $(x,y,z)$ on $X,Y,P$, with the same value on $P'$.
For a rational row other than dimension of codegree $l$,
\begin{equation}\label{eq:xyz}
   x^2+y^2+2z^2=l-4,\qquad bx+cy+2az=-2.
\end{equation}
The weighted inner product of distinct such triples is $-4$.

\begin{lemma}\label{lem:cyc4parity}
For $G=C_4$ in this case, $N$ is odd.
\end{lemma}
\begin{proof}
The two labels of codegree four are dual. Neither can contain
a generator on forgetting: its induction has twist-one mass
$N$, exhausted by one such label, but overlap two with $I(1)$.
The involution $s$ has overlap four, so its twist-one mass $2N$
cannot be exhausted by the two labels. They contain $s$ equally,
hence neither contains it. All nonlines have even dimension.
\end{proof}

Here are details of the arithmetic used below. We give the
divisions separately so the subsequent arguments can be
checked without reconstructing any fusion tensors. We have
\[
               1/f+1/h+1/j+1/D=1/4 .
\]
Moreover $2Dfhj$ is a square except possibly for a factor
equal to an absolute quadratic discriminant supported on
the repeated codegree. Indeed take the determinant of the
four character rows on the orbits, with columns weighted
by $4,1,1,2$. Its absolute square before weighting is
$Dfhj/8$, and Galois acts by the sign of the row permutation.
For ramification use Proposition~\ref{li:conductor}.

For hand computation take $5\le f\le14$, $x=1/4-1/f$,
$1<xh\le5/2$. At $x-1/h=A/B$ in lowest terms take
$k\mid B$, $k\ge2$, $j=(k+1)B/(Ak)$, $D=kj$. Keep
integral entries $j\ge h$, $f,h,4\mid D$, $8\mid D$ or
$12\mid D$, and the determinant condition (it suffices
to test prime support). The following are the needed parts
of the table. When $f=5,6$ the last column is selected by
$8\nmid D$.
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|l|l}
 f & D\ (8\mid D)&D\ (8\nmid D)\\\hline
5 &12320,7320,1920,5720,240,4320,1120,320,200&
88620,22620,780,420\\
6 &6240,360,2352,624,192,480,216,72&
24492,3612,1260,8364,252,300,156,108,84,60\\
7 &5040,336&19740\\
8 &2664,720,360,1640,440,1320,352,312,96,&\\
  &1064,280,272,80,72,40&\\
9 & &684,252,108,540,36\\
10&120,240&420,60\\
12&48&156,84,60,36
\end{array}
\]}
At dimensions below $5400$ we can also require every simple
dimension to divide $D$, by \cite[Theorem~17.1]{BDP} and
\cite[Theorem~1.5]{ENOW}. In applying this to the table,
for fixed $a$ write $N-1-2a^2=b^2+c^2$ with $2a,2b,2c$
divisors of $D$. We use this extra divisibility only where
specified.

\paragraph{A five.}
The five-row is $(-1,0,0)$ after ordering, with $b=2$.
Evaluating $X^2$ gives $X^2=\sum G+3X$ by dimensions,
forcing cyclic $G$ \cite[Theorem~A.14]{Ostrik}.
Every other row over the trivial character takes value four
at $X$, so $XY=4Y$ and $XP=2(P+P')$. Here one can equally
evaluate $YY^*$ and $PP^*$ at the five-row and use reciprocity.
By Lemma~\ref{lem:cyc4parity} we need only the right column.
At $780,420$ the equations $2a^2+c^2=190,100$ have no
positive solutions by reduction modulo five. At $88620$ the
next row of codegree $21$ gives $c=10$ and $a=105$.
In $PP^*$, after the two lines and $2X$, the dimension
equation gives $105\mid 5+10[PP^*:Y]$. Since
$[PP^*:Y]\le c$ by $YP$, equality forces this multiplicity
to be ten. Then $YP=10(P+P')$ so $G,X,Y$ form a subcategory
of dimension $420$, excluded in rank six.
At $22620$ the two other rows have codegrees $26,87$.
Equation \eqref{eq:xyz} gives $c=40,a=45$ and
$(4,2,-1),(4,-7,3)$ respectively. Indeed at $26$ use
$|y|=2$, $|z|=1$ and $c^2+2a^2=5650$.
Since $\nu_2(X)=1$ by its odd multiplicity in $X^2$, the
last row gives $-7\nu_2(Y)+3(\nu_2(P)+\nu_2(P'))=-5$ by
\eqref{eq:oddf}, impossible.

\paragraph{A six with nonzero fixed-point entries.}
First suppose $z=0$. Then $x,y$ are signs. With both negative
we get $b=c=1$, impossible by evaluating $XX^*=\sum G$ at
this row. Order the fixed points so $x=1,y=-1,c=b+2$.
Both are self-dual. Put $L=P+P'$, $\lambda=[XP:P]$,
$q=[XP:X]$ and $m=[X^2:X]$. Evaluating at the six-row,
using reciprocity and invariance under the lines, gives
\[
 XP=\lambda L+q(X+Y),\quad
 X^2=\sum G+mX+(m+3)Y+qL,\qquad [PP^*:Y]=\lambda+2 .
\]
Consequently
\[
  a(b-\lambda)=(b+1)q,\qquad
  2b^2=2+(2b+2)m+3(b+2)+2a q,\qquad
  2a^2=1+(2b+2)\lambda+2c+a n
\]
for $n$ the total pair coefficient in $PP^*$.
It follows that $b$ is even and $a$ odd. Hence $8\nmid D$,
so $3\mid D$. Reducing $N=3+2a^2+2(b+1)^2$ modulo three
gives $3\mid a,b+1$. The second equation gives
$\gcd(a,b+1)\mid3$. In the right column for $f=6$, writing
$(N-3)/18$ as two squares gives only
\[
      (a,b)=(3,20),(15,14),(21,2)\ \text{at }3612,\qquad
      (3,2)\ \text{at }156 .
\]
The first violates the last equation, the second the gcd,
and $b=2$ is too small in the second equation.

\paragraph{A pair of twos.}
We treat $a=1$ irrespective of $f$. After its two lines
$PP^*$ contains one self-dual two. If this were a full fixed
point $X$, we would have $X^2=\sum G$ and $XP=P+P'$
by reciprocity. Then $G,X,P,P'$ form a rank-seven subcategory
of dimension sixteen, impossible by
Theorem~\ref{thm:integralone}. Otherwise after renaming
$P^2=1+s+P$. Thus $G,P,P'$ form a subcategory $\cB$
of dimension twelve. The action matrix of $P$ on the
remaining two objects must be $2I$, since the other possible
spectrum $2,-1$ has off-diagonal square two.
Thus there is a row $(0,0,-1)$ of codegree six.
Conversely a six with $z\ne0$ forces $a=1$.

The last two rows have $z=2$. Both $b,c$ are multiples
of three since $3\mid N$ and $a=1$.
Put $b=3r,c=3t$ with $r\le t$. Here is the whole calculation
with $N=3+9(r^2+t^2)$, using simple-dimension divisibility
below $5400$:
\[
\begin{array}{c|l@{\quad}c|l}
 D&(r,t)&D&(r,t)\\\hline
24492&(2,26),(14,22)&6240&(2,13)\\
2352&(1,8),(4,7)&624&(1,4)\\
192&(1,2)&8364&(6,14)\\
300&(2,2)&84&(1,1)
\end{array}
\]
For $r<t$, let $p=[X^2:Y]$, $q=[Y^2:X]$. Neither is
zero by the corank-one theorem. We have
\[
 p/t+q/r=6,\qquad p t\le6r^2-2,\quad
 r\mid 2+pt,\quad t\mid 2+qr .
\]
Indeed $XY=pX+qY$ and the part of either square on $\cB$
is its regular element. If $\delta=\gcd(r,t)$, take
$p=(t/\delta)i$, $q=(r/\delta)(6\delta-i)$ for
$1\le i<6\delta$. The bound cuts this to the empty range
at $(2,26),(2,13),(1,8),(1,4)$, and to the first
$4,1,1,2$ values at $(14,22),(4,7),(1,2),(6,14)$.
Also $r\mid 2+pt$ forces $\delta\mid2$.
The divisibilities leave only $(6,14)$, with $h=17,j=41$.
Those two rows have entries $(2,-1,2),(-5,2,2)$ by
\eqref{eq:xyz}. Subtracting their indicator equations gives
$7\nu_2(X)=3\nu_2(Y)$, impossible.

At $84$ the two fixed points have dimension six.
The insertion argument of Lemma~\ref{lem:klein2} gives
multiplicity divisible by four at every full fixed point of
$XX^*$. It applies also for cyclic $G$: the four insertion
spaces have odd dimension and the two inverse cocycles match.
If $Y=X^*$, symmetry requires two copies of each, impossible.
If $X,Y$ are self-dual then $XY$ is a sum of multiples
of four of $X,Y$ by reciprocity, also impossible.

At $300$ the two remaining rows have codegree $25$.
Their $x,y$ satisfy $x+y=-1$, $|x|^2+|y|^2=13$.
The nonreal option makes $xy=13/2$ contrary to integrality.
Thus $x,y=2,-3$ in either order. By \eqref{eq:oddf}
we have $\nu_2(X)=\nu_2(Y)$, and
\[
        |\{g\in G:g^2=1\}|+2(\nu_2(P)+\nu_2(P'))-\nu_2(X)=1 .
\]
Since $\nu_2(P)=1$, $G$ is cyclic. The rules are determined:
$XY=6X+6Y$, $X^2=R+5X+6Y$, $Y^2=R+6X+5Y$, where
$R=\sum G+2P+2P'$.

These rules are realized by the representation category of
$\F_5^2\rtimes\mathrm{Dic}_3$. For the dicyclic subgroup of
$\mathrm{SL}_2(5)$ take
\[
      \begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
      \begin{pmatrix}0&2\\2&0\end{pmatrix}.
\]
The second matrix inverts the first and squares to $-I$.
No nonidentity element has eigenvalue one. The two free
orbits on the nontrivial characters of the kernel give
two twelves, and the classes inside the kernel off zero
have centralizer of order $25$. The quotient gives the
rank-six ring with cyclic lines and a pair of twos.
The group is centerless, as required.

\paragraph{A seven or an eight.}
At seven the row has $|x|=|z|=1,y=0$ up to order.
At $19740,5040$ the next codegree is ten. Its row also has
$y=0$ by the two norm equations and inner product $-4$.
Thus all rows vanish at $Y$ except dimension and the last
row. By orthogonality of the $Y$ column to all others,
the last row agrees with dimension on every other simple.
This gives a rank-seven subcategory, impossible.
At $336$ the other codegrees are $16,24$. Write
$N=84=1+2a^2+b^2+c^2$ with $2a,2b,2c$ divisors of
$336$. The choices are $(3,1,8),(3,4,7)$ up to order.
The first violates \eqref{eq:xyz}. The second gives the rows
$(1,0,-1),(0,-2,2),(-4,2,0)$ and hence
\[
          [X^2:X]=8^3/336+1/7-4^3/24=-1 .
\]

At eight all the dimensions in the table are divisible by
eight. Hence $b,c$ have opposite parity, excluding three
signs in \eqref{eq:xyz}. We have $x=-2$, $b=1$, $y=z=0$.
Thus $X^2=\sum G$ and the remaining two rows take value two
at $X$. Moreover $XP=P+P'$: only $P,P'$ or $Y$ can occur,
the multiplicities at $P,P'$ are equal, and $XP$ has squared
norm two by $X^2$. So $\nu_2(X)=1$ by $PP^*$, and $XY=2Y$.
By Lemma~\ref{lem:cyc4parity} the group is Klein.

The values of $h$ in the order of the table are
\[
         9,9,9,10,10,11,11,12,12,14,14,16,16,18,20 .
\]
At $18,20$ there is no solution of $2a^2+c^2=N-2$.
At $9,11$ we have $y^2+2z^2=h-8$, so the two remaining
entries cannot supply $-5$ in the indicator equation.
At $10,16$ we have $y=0$, again giving a rank-seven
subcategory. At $14$ one has $(|y|,|z|)=(2,1)$.
There is no dimension profile at $1064,280$ with $b=1$
and $2a,2c\mid D$ satisfying $2+bx+cy+2az=0$.

At $h=12$ one gets $y=-2,z=0$ on this row, $c=2$.
By orthogonality the last row agrees with dimension on the
subcategory $\cB$ of dimension $24$ on $G,X,Y$.
Indeed only the last row and dimension are nonzero on the
sum $P+P'$. At $312,96$ respectively $j=26,32$ and
$D/j=12,3$ is at most $d_P$. Thus the label $A_j$
again generates $\Rep L$ with point stabilizer $K$, by the
same argument as in Lemma~\ref{lem:twopairs}. At $312$
the only nontrivial induction label of dimension below $\sqrt D$
is $A_j$. The action has degree thirteen and $|K|\mid24$.
The Sylow thirteen is normal, forcing $K$ cyclic of order
twelve, impossible.

At $96$ any other induction label in $\Rep L$ has dimension
at least eight. But $L$ has a faithful irreducible real
representation of dimension three, namely $A_j$, since the
row is self-dual and its dimension is odd. Such a subgroup
of $O(3)$ has order at most $60$ if its order divides $96$.
For clarity, its image under $U\mapsto(\det U)U$ has kernel
of size at most two. A finite rotation group of order $m=48$
or $96$ has a cyclic subgroup of index at most two. Count
the poles of the nonidentity rotations with multiplicities:
the exceptional orbits with stabilizer orders $n_i>1$ give
$\sum(1-1/n_i)=2-2/m$. Two orbits force a common axis,
and three give $(2,2,m/2)$ for these $m$. The preimage
of such a cyclic subgroup is abelian since the kernel is
scalar, contrary to irreducible degree three. Thus
$1+3^2+8^2$ is too large, and the action has degree four.
Then $3\mid |K|$ and $|K|\mid6$ by double transitivity
and faithfulness. The rank-six ring on $G,X,Y$ has no
subcategory of dimension three or six: $X^2=\sum G$ and
$Y^2=\sum G+2X+2Y$. This finishes the eights.

\paragraph{The range $f\ge9$.}
Simple-dimension divisibility in the table leaves the following
short list, with $b\le c$. We can omit $a=1$ by the earlier
argument.
\[
\begin{array}{r|c|c}
 D&(f,h,j)&(a,b,c)\\\hline
 684&(9,9,38)&(2,9,9),(9,2,2)\\
 108&(9,9,54)&(2,3,3),(3,2,2)\\
 240&(10,12,16)&(3,4,5)\\
 84&(12,12,14)&(3,1,1)
\end{array}
\]
In the last row $X,Y$ have dimension two and $XX^*=YY^*=\sum G$.
Their products with each other cannot involve the sixes.
Thus the lines and twos form the rank-six subcategory of
dimension twelve, with $X^*=Y$ and $X^2=2Y$ as in
Lemma~\ref{lem:weak24}. Its nontrivial grading characters
extended by zero give both twelve-rows: to see this,
$XP=YP=P+P'$ by invariance, and the grading characters
are constant on the lines. Hence the fourteen-row agrees
with dimension on this subcategory and the last argument
of Lemma~\ref{lem:twopairs} applies.

At $684,108$ with $a=2$ equation \eqref{eq:xyz} gives
$(-1,-1,4)$ and $(-3,-3,4)$ respectively for the last row.
Thus the lines and pair form a subcategory of dimension
$36$, contrary to the rank-six list, where the lines fix
each of the two fours. For $b=c=2$ the last rows are
$(4,4,-1)$ and $(4,4,-3)$. This time the lines and fixed
points form the subcategory of dimension $36$ and $G=C_4$.
At $684$ the label of dimension $18$ agrees with dimension
on that subcategory and forgets into it. The next induction
dimension is at least $57$. We obtain a doubly transitive
permutation group of degree $19$ with stabilizer order dividing
$36$. The normal Sylow nineteen would force eighteen lines,
impossible.

\paragraph{Two successive involutions at $108$.}
Solvability gives a central $\Rep(C_2)$ on $1,s$. Its quotient
$\cA$ has dimension $54$ and type $(1^2,2^4,3^4)$.
The subcategory $\cB'$ on the lines and twos has dimension
$18$ and trivial grading by the dimension-$36$ argument of
Section~\ref{sec:weak}. Thus the universal grading of
$\cA$ is trivial or has order three. The nonidentity line
of $\cA$ has a unique twist-one central lift of order two.
In the ungraded case this follows from solvability. In the
graded case the unique nontrivial central line of $\cB'$ is
fixed by the action of the grading group. In the relative
center it is therefore equivariantizable, by the vanishing
of the cyclic Schur multiplier. This gives a lift by
\cite[Theorem~3.5]{GNN}. Taking its cube if necessary gives
an order-two lift, unique since the kernel has order three.
Its twist is inherited from the neutral center.

The deck involution preserves this lift, so equivariantizing
the central subcategory gives central $\Rep(C_4)$ on the
four lines upstairs. In its quotient of dimension $27$ we
have nine lines, on which $C_4$ acts freely off the unit,
and two threes interchanged by the generator. Indeed the two
fours upstairs come from free line orbits and the pair of
sixes from an orbit of length two. The nine lines form
$C_3^2$ since $C_9$ has no order-four automorphism. Each
three is fixed by all the lines, with its product with its
dual equal to their sum.

Here is a direct contradiction. The generator has determinant
one on the plane since its square is inversion. It preserves
each class in $H^2(C_3^2,\C^\times)$, and its own tensorator
class on the lines is zero, since four times that class vanishes.
We have trivialized the pointed associator using a fixed
three-dimensional object. Thus both threes have the same
left projective class. For one of them $T$ consider the
product $T^*U$ with the other $U$. Insertion at the cut gives
an ordinary action of the nine lines as in Lemma~\ref{lem:klein2}.
The commutation form of $T^*$ is nondegenerate, since the
nine insertion spaces of $TT^*$ have dimension one.
Left translations therefore force the multiplicities of
both threes in $T^*U$ to be multiples of nine. This is
impossible by dimension.

\paragraph{The dimension $240$.}
The three rational rows of \eqref{eq:xyz} are respectively
$(-2,0,1)$, $(2,-2,0)$ and $(0,2,-2)$. Here $G$ is Klein by
Lemma~\ref{lem:cyc4parity}. Each nonline generates by
character inversion: the multiplicities of $X,Y,P$
in $X^2$ are $2,2,2$, in $Y^2$ they are $4,4,2$, and
$PP^*$ contains $X$ once. The category is weakly
group-theoretical by \cite[Theorem~17.1]{BDP}. Its center has a nontrivial
Tannakian subcategory by \cite[Proposition~4.2]{ENOW}.
If its image is full we have a group representation category
and hence a central character line. Otherwise its image lies
on the lines, and no nonunit induction label forgets there.
Indeed its dimension is at least fifteen, whereas the sum
of the four line multiplicities is at most eight by their
induction norms. Hence the central subcategory embeds and
again there is a central character line of order two.

A lift of a line different from $1,s$ would give quotient
type $(1^2,4^2,5^2,6)$ at $120$, the ring of $\Rep(S_5)$
by \cite{R7}. Its two fours have different multiplicities
in their own squares (one and zero by the standard
representation and its sign twist). They cannot be interchanged
by the deck involution.

A lift of $s$ gives a category $\cA$ of type
$(1^2,3^4,4^2,5^2)$ with deck involution $t$.
Every proper fusion subcategory is pointed. Indeed a
nonpointed proper subcategory and its translate intersect
only on the lines, since a stable nonpointed subcategory
would equivariantize to a proper nonpointed one.
For a nonline $Z$ there and $W=tZ$, the squared norm of
$Z^*W$ is $(ZZ^*,WW^*)\le2$. At dimension three it equals
one since the line cannot fix a three. A simple of dimension
nine is impossible, as is a sum of at most two simples of
total dimension at least sixteen. Thus the adjoint category is
full: a pointed neutral category of order at most two cannot
support the nonlines.

Apply the same central Tannakian argument at $120$.
If the image is full there is a central line. If the image
is at most the two lines, for a Tannakian group $L$ the
permutation representation in Section~\ref{sec:corank} has
dimension at least $|L|/2$ and squared norm at most
$\|I(1)\|^2=10$. By Cauchy--Schwarz its dimension is at
most $\sqrt{10|L|}$, hence $|L|\le40$. Such a group has
a nontrivial linear character by solvability, which gives
a central line since the grading is trivial. The unique
nontrivial central line is now $t$-invariant. Its two
equivariant structures give twist-one lifts of the other
two lines upstairs, the case just excluded.

\begin{proposition}\label{prop:onepairfour}
With four lines acting nontrivially outside the lines the
only commutative integral ungraded ring is the representation
ring of $\F_5^2\rtimes\mathrm{Dic}_3$ at dimension $300$.
\end{proposition}
\section{Four fixed points for the Klein group}\label{sec:klein}

\begin{proposition}\label{prop:klein}
Assume the ring is commutative, the category integral and
ungraded, and its four lines form a Klein group $H$ fixing
the four remaining simples. There is one ring, that of
$\Rep(\F_5^2\rtimes Q_8)$ for the faithful irreducible action.
\end{proposition}

\subsection{A multiplicity formula}
In this section we shall use the following consequence of
Lemma~\ref{lem:mass}.

\begin{lemma}\label{lem:fullaverage}
If $Pi=d_iP=iP$ for a simple $P$ and every simple $i$ of
$\cB$, take $\cM=\langle P\rangle_{\rm add}$ and use
$N,e$ as in Lemma~\ref{lem:mass}. Then
$\sum_Y d_Y [L_Y:T]=d_P^2 d_T/N$.
The contribution from $\cB$ is $Nd_T/e$ on its image and
zero elsewhere. In the integral case $N\mid d_P^2$.
\end{lemma}
\begin{proof}
The subcategory $\cM$ is a right module with one simple
object and is preserved by the left action. Apply
Lemma~\ref{lem:mass} with $M=d_P^2$, taking $T=\one$
for the divisibility.
\end{proof}

\subsection{The unique dimension twice an odd number}
Put $D=4N$. By Lemmas~\ref{lem:klein2} and
\ref{lem:kleinfixed}, one or two exterior dimensions are
$2\bmod4$. We show there is only one.

If there are two then $N$ is odd. Use the notation
$v,v_0,w_g$ of Lemma~\ref{lem:kleinfixed} and denote by
$A_\alpha$ the three labels of codegree four. Their dimensions
are $N$. As there, a nonidentity line can occur at most once
among all three on forgetting. Each contains the unit and
either zero or two further lines, by parity. If none has
further lines the same proof through the construction of
central lifts works unchanged. Indeed the two additional
labels of $w_g^+$ still have odd dimension. Downstairs, of
odd dimension, a nonunit fixed object $T$ would have
nontrivial stabilizer cocycle, since the lines fix its lifts.
The tensor square of $T$ has trivial cocycle. Its multiplicities
at nonunit fixed objects are even by the projective action
on the multiplicity spaces. Its other summands come in free
orbits, since an orbit of length two would give two lifts
interchanged by a line. The square misses the unit by odd
dimension. This contradicts oddness of $d_T^2$. Thus all
nonunit orbits are free, giving no exterior dimension
$2\bmod4$.

In the remaining case one label $A_\alpha$ has line part
$1+g+k$. Write $l=gk$. Symmetry of $S$ at the other two
labels gives $\alpha(g)=\alpha(k)=-1$. Repeating the
calculation with $STw_i=Tw_i$ in Lemma~\ref{lem:kleinfixed}
gives
\[
     (w_i^-,w_j^-)=2\delta_{ij}
           +\mathbf1_{\{i,j\}\subseteq\{g,k\}} .
\]
The vector $w_l^+$ consists of $v_0$ and two extra terms of
total dimension $N+1$. Each of $w_g^+,w_k^+$ has squared
norm five and contains $A_\alpha$, three of the four terms
of $v_0$ and one extra of dimension one plus the omitted
dimension. Their inner product is three, so the omissions
and the extra terms are distinct. Both extras occur in
$w_l^+$ since each inner product with $w_l^+$ is four.
This makes the two omitted dimensions sum to $N-1$, the
whole dimension of $v_0$, impossible.

Thus we may write
\[
      d=(d_X,d_Y,d_Z,d_W)=(2a,4b,4c,4e),\qquad
      a\text{ odd},\qquad D\equiv8\bmod16 .
\]
The object $X$ is self-dual. The proof of
Lemma~\ref{lem:klein2} shows that $b_X$ is nondegenerate
and all exterior coefficients in $X^2$ are multiples of four.
All exterior coefficients of $XP$ for $P$ exterior are even,
by the determinant argument in Lemma~\ref{lem:gap}.
The matrix of $X/2$ on $\sum H/2,X,Y,Z,W$ is integral,
so all character values on $X$ are twice algebraic integers.

\subsection{The four codegrees}
Write $f\le h\le j\le l$ for the four codegrees left after
the three fours and $D$. The corresponding rows are trivial
on $H$. Let $U_i$ be the sum of the exterior rows for each
distinct value $i$ among these four, of multiplicity $m_i$.
These are integral vectors with even first entry and
\begin{align}
   1/f+1/h+1/j+1/l+1/D&=1/4,\label{eq:klfrac}\\
   U_i\cdot U_k &= m_i i\delta_{ik}-4m_i m_k,\qquad
   U_i\cdot d=-4m_i.\label{eq:klgram}
\end{align}
As in Section~\ref{sec:manylines}, $Dfhjl$ is square up to
primes dividing repeated codegrees, by taking the character
determinant with column weights $4,1,1,1,1$.
The value five would occur just once, force a four-dimensional
object $P$ and give $P^2=\sum H+3P$, impossible for $H$
Klein \cite[Theorem~A.14]{Ostrik}.

We specify the elementary division used in this section.
With $k>1$ slots left at residual $x$, take $1<xi\le k+1/2$,
in increasing order. At $k=1$, $x=A/B$ in lowest terms, use
$l=(B+t)/A$, $t\mid B$, $t<B$, $D=lB/t$. Keep integral
entries, $l\ge j$, $f,h,j\mid D$, $D\equiv8\bmod16$ and
the determinant condition above. In particular a codegree
eight must be first and single. This also follows for
singleness directly from \eqref{eq:klfrac}.

A row of codegree eight has one entry $-2$ at $X$ with
$d_X=2$, by \eqref{eq:klgram}. Then $X^2=\sum H$.
In general when $d_X=2$, $X/2$ acts on $Y,Z,W$ by an
involutive permutation, being integral, nonnegative and
orthogonal. If this permutation is trivial there is the
eight-row. We first exclude the other possibility.

\paragraph{When $X/2$ exchanges $Y,Z$.}
There are two rows with value $-2$ on $X$, of the form
$(-2,t,-t,0)$. Their remaining reciprocal mass is $1/8$,
by projecting onto the negative eigenspace or by orthogonality
to the unit. Their codegrees are thus $(9,72),(10,40),(12,24)$
or $(16,16)$ by factoring $64$. The last is impossible since
$16\nmid D$. At nine and twelve, $|t|^2=1/2,2$ respectively,
impossible for the rational rows. Here the codegrees in a
distinct pair single out the rows on this eigenspace.

For $(10,40)$ the possibilities from \eqref{eq:klfrac} and
the determinant condition are as follows. Keep $d_Y,d_W\mid D$
by \cite{BDP,ENOW} since $D<5400$.
\[
\begin{array}{c|l|l}
 \text{other two codegrees}&D&(d_Y,d_W)\text{ when present}\\\hline
 9,90&360&(12,8)\\
 10,\ 41\text{ or }42\text{ or }44
     &1640,840,440&(4,40),-,(4,20)\\
 10,\ 45\text{ or }50\text{ or }60
     &360,200,120&(12,8),(8,8),-\\
 11,30\ \text{or}\ 14,20&1320,280&-
\end{array}
\]
Use $2d_Y^2+d_W^2=D-8$. A positive-eigenspace ten has
value $-1$ on $Y,Z$ and zero on $W$, so $d_Y=4$.
The lines, $X,Y,Z$ then generate a proper subcategory of
rank seven, since the last row agrees with dimension on
all four orbits other than $W$. This is excluded by
Theorem~\ref{thm:integralone}.

At $360$ in the first row, the nine-row is $(2,0,0,-1)$
and the ninety-row is $(2,-3,-3,8)$. These values follow
from their norms and inner products. The latter agrees
with dimension on $H,X,W$, a subcategory of dimension $72$.
Its induction label $A$ of dimension four forgets there and
generates a Tannakian $\Rep L$ by the saturation argument of
Lemma~\ref{lem:twotrans}. Moreover the forty-row has label
$B$ of dimension nine forgetting there as well: neither $Y$
nor $Z$ fits. Thus $S_{A,B}=36/360$. The forty-row attains
dimension on $FA$ and is strictly smaller on $X,W$, so $FA$
is a sum of lines. The entire $\Rep L$ therefore forgets
onto a pointed subcategory. It cannot contain $B$, since
the unit has multiplicity one in $FB$ and each other line
has multiplicity at most two by its induction norm. The
only other nonunit induction labels have dimension at least
$36$, greater than $\sqrt{360}$. Hence the permutation
character of Lemma~\ref{lem:twotrans} is $1+A$, faithful
of degree five. Its point stabilizer embeds by representations
on the lines, and has order at least four by double transitivity.
Thus $|L|=20$. The normal Sylow five forces a cyclic point
stabilizer of order four, impossible.

\subsection{No two-dimensional simple}
Suppose $a\ge3$. Every exterior simple generates the full
category. Indeed it generates all lines, rank seven is
excluded, and the only smaller integral rings with Klein lines
fixing every nonline have a two-dimensional simple
\cite{R5,R6}. In particular no other row agrees with dimension
at even one exterior column.

Here is another consequence we shall use in the arithmetic.
No linear combination of at most three exterior rows, other
than the zero combination, is supported on just one column.
Otherwise, restoring the common line entries in the combination,
orthogonality to dimension and to a missing row gives equality
at this column. The exterior rows are independent by
\eqref{eq:klgram} applied before summing, or by restoring the
line entries and using orthogonality to dimension.

\paragraph{Repeated codegrees.}
For an odd codegree $i$, \eqref{eq:oddf} gives
\[
         U_i\cdot\nu=-3m_i,\qquad
         \nu=(\nu_2(X),\nu_2(Y),\nu_2(Z),\nu_2(W)).
\]
Thus $i\ge 25m_i/4$ by Cauchy--Schwarz. This removes the
double nines and elevens and the triple thirteens and fifteens.
Double tens give squared length four with even first entry,
so have singleton support, also impossible.

For the remaining repeats the divisions of \eqref{eq:klfrac}
give the following dimensions. The middle column uses no
simple-dimension divisibility.
\[
\begin{array}{c|l|l}
 f&D&d\text{ retained for }D<5400\\\hline
 6&120,216,360,1848&216:(6,4,4,12)\\
 7&1848,71288&-\\
 9&72,360,504,1080,1800,8280&
 \begin{array}{l}
 504:(14,4,12,12),(18,4,4,12)\\
 1080:(6,8,20,24),(30,4,4,12)\\
 1800:(6,4,12,40),(6,8,20,36)
 \end{array}\\
 10&120,840&840:(10,4,12,24)\\
 11&1320&1320:(10,8,24,24)\\
 12&72,120,168,216,312,360,600,1848,2184&
 \begin{array}{l}
 216:(6,4,4,12),\quad312:(6,8,8,12)\\
 600:(6,4,12,20)\\
 2184:(6,24,28,28),(26,12,24,28)
 \end{array}
\end{array}
\]
For the last column choose divisors of $D$ of the specified
parities, ordering the last three, with $\|d\|^2=D-4$.
For these short rows take the first two distinct codegrees
$i,k$. To specify the check entirely, their pairs, with
exponents denoting multiplicity, for the entries in the
last column are
\[
 (6,24),\quad(9,21^2),\quad(9,15^2),\quad(9,15^2),
 \quad(10,14^2),\quad(11,15^2),
 \quad(12^2,24),\quad(12^2,13).
\]
Here $(12^2,24)$ covers $216,312,600$, and at $312$ also
test $(12,13^2)$. Write $m_i(i-4m_i)$ as four squares,
the first even, and take signs to give $U_i\cdot d=-4m_i$.
Do the same for $k$. The only pairs with inner product
$-4m_i m_k$ are, up to equal dimensions,
\[
\begin{array}{c|rr}
 d&U_i&U_k\\\hline
 (6,8,20,24)&(0,2,-1,0)&(0,-3,2,-1)\\
 (30,4,4,12)&(0,-2,1,0)&(0,3,-2,-1)\\
 (26,12,24,28)&(0,0,2,-2)&(0,-1,-2,2).
\end{array}
\]
The first two violate the two odd indicator equations and
the last gives singleton support on adding.

At $71288$ the codegrees are $7,19,19,536$. The seven-row
is supported on $Y,Z,W$ with signs, so \eqref{eq:oddf}
forces all three to be self-dual. But the determinant has
square class $19$ and must be real, requiring ramification
at two, impossible for rows interchanged only at codegree
nineteen (Proposition~\ref{li:conductor}). At $8280$ the codegrees
are $9,15,15,184$. The squared lengths $5,14$ with inner
product $-8$, even first entries and no singleton
combination give up to column signs and permutations of
the last three
\[
           (0,0,1,2),\qquad (0,1,-2,-3).
\]
Indeed the second vector uses $1,2,3$ and both nonzero
coordinates of the first are forced. The indicator equations
are incompatible.

\paragraph{Distinct codegrees.}
Now all entries are rational integers. We include the arithmetic
for the reconstruction to make explicit the size and nature of
the check. A cofactor reduces it to rows of small length.
Put
\[
 P=fhj,\qquad M=P-4(fh+fj+hj),\qquad
 B=-4P(U_f/f+U_h/h+U_j/j)
\]
and let $C$ be the vector of signed maximal minors of the matrix
with rows $U_f,U_h,U_j$. No coordinate of $C$ vanishes, by
the support observation. The last two rows are given by
\begin{equation}\label{eq:cofactor}
       M d=B\pm2\sqrt{PD/l}\,C,\qquad
       M U_l=B\mp2\sqrt{Pl/D}\,C .
\end{equation}
Indeed $B/M$ has scalar product $-4$ with each of the three
rows, and $\|C\|^2=M$ by their Gram determinant. Squared
length and orthogonality give the formula. The sign in each
column can be set at the end, since $d-U_l$ is strictly
positive coordinatewise in the true signs.

Here are division details. The second column lists possible
$h$ after \eqref{eq:klfrac}. For each pair, form $U_f,U_h$
by the sums of four squares in \eqref{eq:klgram}, with even
first entry, and use dot product $-4$. Delete pairs of rank
less than two on omitting any one column. The third column
counts the surviving pairs.
Signs of columns make the first nonzero entry positive, and
the last three columns are in lexicographic order.
\[
\begin{array}{c|l|l}
 f&h&\#\\\hline
 6&13,14,15,17,18,19,20,21,22,24,25,28,30&0,0,1,1,2,1,1,1,1,2,2,1,2\\
 7&10,11,12,13,14,15,18,19,20,21,22,24&0,0,0,0,2,0,2,0,0,0,2,1\\
 9&10,11,12,15&2,0,3,0\\
 10&11,12,14,15&2,2,4,2\\
 12&13&3
\end{array}
\]
For the third row solve the two linear dot products first.
On taking a pair of independent columns this leaves just
two coordinates, say $p,q$ with $p^2+q^2\le j-4$.
For each integer $p$ in this interval the norm is quadratic
in $q$. Keep the column conventions and $C_i\ne0$.
The complete nonempty third-row checks are displayed as
$(h,j,l)$ with the number of choices as a superscript.
\[
\begin{array}{c|l}
 6&(15,120,130)^2,(18,52,120)^4,(20,40,130)^2,(21,46,72)^1,\\
  &(24,34,84)^4,(25,30,120)^2,(28,30,72)^2,
        (30,40,45)^4,(30,40,60)^4\\
 7&(18,24,102)^2,(22,24,50)^1\\
 9&(10,40,90)^1,(12,33,40)^4\\
 10&(11,30,40)^2,(12,24,42)^2,(14,20,40)^4,(15,24,30)^2\\
 12&(13,21,24)^4
\end{array}
\]
For example at $(6,21)$ the pair up to these conventions
is $(0,0,1,1),(0,1,-4,0)$. The third row has the form
$(2p,4q-4,q,-4-q)$. Thus one tests
$4p^2+18q^2-24q+32=j-4$ for $j=30,46$.

Use \eqref{eq:cofactor} with both signs, keeping integer
entries, $d_X\equiv2\bmod4$, $d_X\ge6$, $4\mid d_Y,d_Z,d_W$,
and $-d\le U_i<d$ after column signs. For $D<5400$ keep
$d_T\mid D$ as before. The results are as follows. We give
the first three rows, so that the last can also be read off
from $\sum U_i/i=-d/D$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|c|rrr}
 D&d&U_f&U_h&U_j\\\hline
11592&(42,92,24,28)&(0,0,1,-1)&(0,1,-4,0)&(-4,0,1,5)\\
8568&(42,48,64,20)&(0,-1,1,-1)&(0,3,-2,-1)&(-2,0,0,4)\\
46200&(154,48,120,76)&(0,-1,1,-1)&(0,4,-1,-1)&(-2,0,0,4)\\
3960&(18,36,44,20)&(0,0,-1,2)&(2,0,0,-2)&(-4,3,0,-2)\\
3960&(22,36,24,40)&(-2,0,0,1)&(2,0,-2,0)&(0,3,2,-4)\\
2184&(26,12,24,28)&(2,0,0,-2)&(0,-1,-2,2)&(-2,-2,3,0)
\end{array}
\]}
The last three fail \eqref{eq:oddf} on the two odd codegrees.
At $11592,8568$ respectively character inversion gives
$[Y^2:Y]=199/3$, $[X^2:X]=40/3$. At $46200$ the seven-row
forces $\nu_2(Y)=1$ and $\nu_2(Z)=-1$, whereas
$[Y^2:Z]=5$. A skew self-dual simple has even multiplicity
in the symmetric self-duality of $Y^2$. In this use of
self-duality the form on the square pairs in reverse order
as prescribed by rigidity. This completes the exclusion
when $a\ge3$.

\subsection{The eight-row}
We are left with $d_X=2$, $XP=2P$ for $P=Y,Z,W$.
Write $\cB$ for the subcategory on $H,X$, $D=8M$ and
\[
             (d_Y,d_Z,d_W)=4(r,s,t),\qquad
                   M=1+2(r^2+s^2+t^2).
\]
The other three rows $h,j,l$ restrict to dimension on $\cB$.
The norms on the three exterior coordinates are $i-8$ in
squared length, the mutual scalar products $-8$.

\paragraph{All of $r,s,t$ even.}
Write $A$ for the label of the eight-row.
Each $A_\alpha$ has dimension $2M\equiv2\bmod8$ and thus
contains the unit and at least one further line. Each
nonidentity line can still occur at most once among all
$A_\alpha$, by the saturation of its twist-one mass.
Thus each has line part $1+g_\alpha$ with distinct $g_\alpha$.
Put $b=[FA_\alpha:X]$. Then $4\mid b$ and
$S_{A,A_\alpha}=(1-b)/4$. In fact $b=0$. For any twist-one
self-dual label $V$,
\[
           2\sum_{\theta_T=1}|S_{V,T}|^2\le1+S_{V,V}
\]
by $STS$ and unitarity. Apply this at $V=A_\alpha$
using $S_{V,V}=0$ or $1/2$ and $S_{V,1}=1/4$.
Even $b=4$ is too large. Hence $\alpha(FA)=1$ for every
nonidentity $\alpha$, by symmetry of $S$. Since $FA$ contains
the unit once, it has no other lines.

In $w_g^+$ there is one $A_\alpha$ and overlap three with
the three remaining terms $V_i$ of $v_0-A$. Its squared norm
is at most six by the same $STw_g$ calculation. A double
among the three terms would consume all available squares
and contribute at most $2(M-1)$ to the required $2M$
after $A_\alpha$. Thus each $FV_i$ contains every line once.
The remaining one or two terms have dimension sum $M+1$.
A single such dimension cannot divide $8M$ since $M\ge25$.
Thus for every $g$ the squared norm of $w_g^+$ is six,
i.e. $\alpha(g_\alpha)=1$. The positive parts for distinct
lines have inner product three, so the two extra terms for
each $g$ meet no other line. Their odd dimensions divide
$M$ and sum to $M+1$, forcing $1,M$. We obtain a central
Tannakian lift of $H$.

Write $\cC=\cA^{\widehat H}$. The object $X$ comes from an
invariant line $z\ne1$ with the nontrivial stabilizer cocycle.
Every exterior $P=Y,Z,W$ comes from a free orbit. Indeed
Lemma~\ref{lem:fullaverage} at $P$ with $\cB$ shows that
$8/e$ is divisible by eight. The left action of $\cB$ is
therefore trivial as right $\cB$-module endofunctors. In
particular $b_P=1$. A fixed object with nontrivial multiplier
would have nondegenerate commutation form: the left and right
identifications with character translates act by intertwiners
of the irreducible projective representation of the Klein
group. These form the four eigenlines in its matrix algebra,
with nondegenerate commutator. An orbit of length two or a
fixed point with trivial multiplier would give moving simples
upstairs. This proves freeness.

Moreover $z$ fixes each member $U$ of each free orbit on the
left. Indeed $XP=2P$ forces $zU$ to be a translate of $U$.
Identify $P$ downstairs with the sum of the four translates
$sU$. Its identification with its right translate by a character
$h$ is diagonal with entries $h(s)$ up to a common scalar.
If $zU=tU$, the comparison on the two copies in $XP$ with
this identification has matrix $h(t)I_2$ up to inversion.
It is the identity since $L_X$ is two copies of the unit
module functor. Thus $t=1$, and duality gives the right action
as well.

Now $\cA$ has just two lines and twelve even-dimensional
nonlines. It is ungraded: both lines lie in the adjoint
category, of dimension $2\bmod4$, while any further component
would have dimension divisible by four. By
Lemma~\ref{lem:fixedlift}, $z$ has a unique central lift of
order two and twist one. The deck group preserves it. Lifting
the action to these central lines and equivariantizing gives
a central Tannakian lift of $\cB$, so
\[
                 \cC=\cD^L,\qquad
                 |L|=8,\quad\FPdim\cD=M.
\]
All nonunit orbits in $\cD$ are free. A nontrivial stabilizer
would have just one projective irreducible, since all
representations of $L$ act by dimension on each exterior
simple. To see this last implication, tensor with the regular
representation and restrict to the stabilizer. Thus its order
would be four. Since simple dimensions in $\cD$ are odd this
would give dimension $4\bmod8$ upstairs.

\begin{lemma}\label{lem:freeinduction}
Suppose $\cC=\cD^L$ is a positive spherical equivariantization
with $L$ free on nonunit simple classes. If a nonunit simple
$V$ in $I_{\cC}(1)$ centralizes $\Rep L$, then the part
of $FV$ in $\Rep L$ has dimension $|L|[FV:1]$.
\end{lemma}
\begin{proof}
The centralizer identifies with $Z(\cD)^L$. Concretely the
half-braiding of $V$ with $\Rep L$ is the canonical crossing.
On forgetting equivariance its half-braiding therefore commutes
with arbitrary maps between underlying objects of equivariant
objects. Indeed such a map is a component at the identity of
an equivariant map into the target tensored with
$\operatorname{Fun}(L)$, obtained by taking all translates.
This extends the half-braiding to all summands, hence to
$\cD$. Conversely an equivariant central object gives these
crossings, proving the identification.

For $W$ simple in $Z(\cD)$ put $E_W=\Hom_{\cD}(FW,1)$.
As an $L$-representation
\[
             \bigoplus_W\operatorname{End} E_W
            \simeq\operatorname{End} I_{\cD}(1)
            \simeq\bigoplus_{U\in\Irr\cD}\Hom(UU^*,1).
\]
The last is the permutation representation, by naturality
of evaluation and the induction formula. Each nonidentity
element has trace one, already accounted for by the vacuum.
On any other stable summand its trace is the squared absolute
trace of a projective lift acting on $E_W$, since the action
on the matrix algebra is conjugation. Hence the projective
character of $E_W$ vanishes off the identity of the stabilizer
$K$ of $W$ for $W\ne1$.

Take $W$ below $V$. It is nonunit since a representation
of $L$ with a unit summand would itself be the vacuum.
Write $a$ for the projective degree over $W$. The underlying
unit multiplicity after forgetting to $\cD$ is
$[L:K]a\dim E_W$. The multiplicity before forgetting equals
$a\dim E_W/|K|$, by taking stabilizer invariants with the
opposite projective factor. Their ratio gives the assertion.
\end{proof}

Apply this to the three $V_i$. Their rows restrict to
dimension on $\cB$, so they centralize its lift by the $S$
formula. Thus the part on $\cB$ has dimension eight in each.
All other dimensions are multiples of eight, so $h,j,l$
are odd. Let $R_i$ be the three exterior rows and put
$u=(d_Y,d_Z,d_W)/8$. Then
\[
        R_i\cdot u=-1,\qquad
        R_i\cdot(\nu_2(Y),\nu_2(Z),\nu_2(W))=-3-2\nu_2(X).
\]
The rows are independent. Thus each $u_i=1$, all three
indicators are positive and $\nu_2(X)=-1$. The quotient is
pointed of order $25$. Only $C_5^2$ admits a free action by
a nonabelian group of order eight. Every involution acts by
$-I$, so $L=Q_8$. The action is unique up to conjugacy and
a change of generators: diagonalize an order-four generator
with eigenvalues $2,-2$ and normalize the interchanging
generator to have square $-I$. Multiplication is determined
by free orbit sums and reciprocity with $\cB$. This gives the
claimed ring, realized by the semidirect product with the
dual plane. The group is centerless.

\paragraph{At least one of $r,s,t$ odd.}
Let $P$ have dimension $4u$ for odd $u$. Apply
Lemma~\ref{lem:fullaverage} to this singleton over $\cB$.
The unit equation gives $8/e\equiv2\bmod4$, so $e=4$.
Every simple of $\cD$ outside the image is even-dimensional
by the other equations. The dual is integral, since it has
a fiber functor given by evaluation on the one-vertex module.
It has dimension eight, with four lines in the image and
one two outside. Its line group is Klein. In fact for a
cyclic group of order four the commutation form of the two
is nondegenerate, by insertion as in Lemma~\ref{lem:klein2},
but then Lemma~\ref{lem:gap} applied to the fiber functor
module requires $4\mid2$.

The image of $H$ among the four lines has order two. It cannot
have order four by invariance of $L_X$, or order one since
$L_X^2$ would then be four copies of the unit, generating at
most two lines. Thus $L_X$ is the sum of the two lines outside
the image of $H$. Both are self-dual. Hence $\nu_2(X)=1$:
the tensor functor preserves the pivotal structures by
positivity, and the induced self-duality restricts to each
of the two lines. Each line here has trivial associator by
the fiber functor. In particular an odd codegree $i$ among
$h,j,l$ is at least seventeen, since
\[
            R_i\cdot\nu=-5,\qquad 25\le3(i-8)
\]
for each individual exterior row $R_i$.

For every exterior $V$, $L_V$ is invariant under all four
lines of $\cD$. Indeed $L_b L_V=L_{bV}$ for $b\in\cB$
since the complementary summands are stable under left
multiplication by $\cB$. Use $bV=d_b V$ and the description
of $L_X$. Thus $[VP:P]$ is even. In particular
\begin{equation}\label{eq:fourP}
 PP^*=\sum H+2X+\sum_{V=Y,Z,W}2m_V V,\qquad
           \chi(P)\in2\Z\quad\text{for rational rows }\chi .
\end{equation}
For the last assertion evaluate the product, using the
values $0,\pm2$ of $\chi(X)$.

\paragraph{A four-dimensional simple.}
There cannot be a simple of dimension four. First, if an
exterior $P$ satisfies $P^2=\sum H+2X+2P$, the subcategory of
dimension $24$ thus obtained has no fiber functor, by
\cite[Lemma~6.1.7]{Natale24}. On the remaining pair, $P$
satisfies $M_P^2=8I+2M_P$. The only symmetric nonnegative
integer matrix without singleton components satisfying this
equation has diagonal $1,1$ and off-diagonal three.
Indeed the trace is two and the other diagonal choice
gives off-diagonal square eight. Thus the other two
dimensions are equal and multiples of eight by
\eqref{eq:fourP}. In particular a twelve-row is impossible:
it must be rational and has exterior part $(-2,0,0)$ up to
order, forcing a four $P$ with the displayed square and
$M_P=4I$ on the remaining pair by orthogonality.

For any simple $P$ of dimension four, \eqref{eq:fourP}
gives just twice a self-dual four after the regular element.
With two fours they must both be self-dual. Neither can have
itself as output by the preceding paragraph, and if each has
the other then their product has two copies of each by
reciprocity. This gives a rank-seven subcategory, impossible.
If $P$ is the only simple of dimension four, the other two dimensions must be
equal multiples of eight. Write $8v$ for their common dimension.
The action of $P$ on the
whole ring over the trivial character of $H$, with $X=2$,
has eigenvalues $4,4,-2,-2$. Thus one non-Perron row
agrees with dimension on $P$, taking equal values $z$ on
the pair. Orthogonality gives $24+16vz=0$, impossible
since rational $z$ must be integral.

If all three dimensions are four then $D=56$. Solvability
gives one central involution. Its quotient of dimension
$28$ has four lines and six twos, with the deck involution
interchanging the twos in pairs. Its adjoint dimension
is $4,14$ or $28$. Indeed it contains all constituents
of the product of a two with its dual, hence at least two
lines by parity. Its dimension divides $28$. At fourteen it has two lines and three twos,
impossible by deck invariance. At four it must be pointed:
no nonline of dimension two fits together with the unit.
The other six components would be singletons, impossible
since the Brauer--Picard group used in
Section~\ref{sec:intgraded} has no element of order seven.

Finally suppose the quotient $\cA$ of dimension $28$ is
ungraded. By solvability it is an equivariantization by
a group of prime order, necessarily two since $\cA$ has
four lines. Take any central Tannakian involution $g$ in
$\cA$. If $g$ exchanges $r$ pairs of twos, the further
quotient $\cD$ has $14-4r$ lines and $r$ twos. Indeed
a fixed two gives two lines, and an exchanged pair
gives one two. The number of lines divides $14$, so
$r=0$ or $3$. At $r=0$ the characteristic Sylow
seven-subgroup of the group of lines of $\cD$ gives a
$C_2$-grading preserved by the deck action. This grades
$\cA$ as well, a contradiction.

Thus $r=3$ for every such involution. The category $\cD$
has two lines and three twos. Each two times its dual
contains both lines and a two by parity. The adjoint
dimension is even, at least six and divides fourteen,
so $\cD$ is ungraded. The nontrivial line fixes every
two on both sides and has a unique central lift by
Lemma~\ref{lem:fixedlift} and triviality of the grading.
Its twist is one. The deck action preserves this lift.
Equivariantizing these two central lines gives four
distinct twist-one central lines in $\cA$, since each
has two equivariant structures. They exhaust the four
lines of $\cA$. Hence every involution among the four
lines is Tannakian and acts freely on the six twos.
Any nontrivial stabilizer would contain an involution.
This would give a free action of a group of order four
on six objects, which is impossible.

\paragraph{The last divisions.}
We have $r,s,t\ge2$ and $M\not\equiv1\bmod8$.
For a single ten the exterior vector is supported on two
coordinates with entries $\pm1$. Both corresponding
dimensions are multiples of eight by \eqref{eq:fourP}.
They differ by eight, so $M\equiv11\bmod16$.
For a single fourteen or eighteen the entries up to signs
and order are $(1,1,2)$ or $(1,3,0)$ respectively. Again
there are two multiples of eight, so $M\equiv3\bmod8$.

Here are the results of the same division as
\eqref{eq:klfrac}, starting now at $1/8$ with three slots.
Omit twelve, odd entries below seventeen, and apply the
congruences just given. For distinct entries this gives
\[
\begin{array}{c|r@{\qquad}c|r}
(h,j,l)&D&(h,j,l)&D\\\hline
10,42,844&177240&10,44,442&97240\\
14,22,124&19096&14,28,70&280\\
20,22,34&7480&&
\end{array}
\]
At $7480$ all three of $r,s,t$ are odd by $M\bmod8$, so
the twenty-two-row must be even in all coordinates,
contrary to its squared length fourteen. At $280$ no
profile remains with dimensions dividing $D$.
At ten order the row as $(0,1,-1)$. The next row has form
$(2p,q-4,q+4)$ and $4p^2+2q^2=j-40$.
At $42$ its first coordinate vanishes, making the last row
agree with dimension on all but the first exterior simple
by column orthogonality. This gives a rank-seven subcategory.
At $44$ the first exterior dimension is twenty by
orthogonality to the next row. The last row agrees with
dimension on this twenty by column orthogonality to the
unit, giving a proper subcategory with a twenty, impossible
in ranks six and seven.

At $19096$ order the first row as $(1,1,2)$ up to column
signs. The second is $(-3,-1,-2)$ up to the first two
columns by the norm, parity and inner product. Adding
gives dimension eight on the first column, and the last
row agrees there with dimension. This gives a proper
subcategory of dimension $72$ on $\cB$ and the eight.
Its eight acts on the two remaining simples by a matrix
$A$ satisfying $A^2=8I+7A$. This must be $8I$, since
the alternatives for the squared off-diagonal entry are
$8,14,18,20$. Hence a nine-row extends by zero, impossible.

For repeated entries all remaining $D$ are below $5400$.
Here are the intermediate dimensions by smallest entry,
followed by the possibilities on writing $D-8$ as three
squares of divisors of $D$ divisible by four and at least
eight.
\[
\begin{array}{c|l@{\qquad}c|l}
 h&D&h&D\\\hline
14&280&17&4760,408\\
18&2664,1368,936,504,360,216&19&1976,152,1064\\
20&1640,440,360,120,1080,280&21&504,168\\
22&1320,88&24&600,312,216,168,120\\
26&104&28&56
\end{array}
\]
\[
\begin{array}{r|c|c}
D&(h,j,l)&(d_Y,d_Z,d_W)\\\hline
4760&(17,17,140)&8,8,68\\
2664&(18,18,74)&8,36,36\\
360&(18,18,90),(20,20,45)&8,12,12
\end{array}
\]
The sum of the first two rows on the exterior has squared
length $2(h-16)$ and dot product $-16$ with the dimensions.
At seventeen it is $(-1,-1,0)$ and at eighteen $(-2,0,0)$.
Thus the last row agrees with dimension on the eights, giving
rank seven or the excluded subcategory of dimension $72$.
At twenty a pair of signed twos cannot give the dot product.
This proves Proposition~\ref{prop:klein}.%

\section{Three lines moving a triple}\label{sec:intthree}

\begin{proposition}\label{prop:movethree}
In the commutative integral ungraded case with group of lines
$C_3$ moving some exterior object and no rank-seven
subcategory, the only answer is the
representation ring of $\mathrm A\Gamma\mathrm L(1,8)$.
\end{proposition}
\begin{proof}
Write $G=\langle g\rangle$, $V_i=g^iV_0$ for the free triple
with $V_0$ self-dual, and $Z,W$ for the two fixed objects of
dimensions $3a,3b$ with $a\le b$. These are multiples of
three by the fixed-point module argument. Write $s=d_{V_i}$.

Over either nontrivial character of $G$ there are two rows,
by the eigenspace dimension. Their codegrees are
$3(1+|t|^2)$ for the respective values $t$ on $V_0$.
Each is a multiple of three by integrality of the codegrees
and algebraic integrality of $t$. Their reciprocal sum is
$1/3$, so both are six. Hence $t=1,-1$. Evaluating $V_0^2$
shows it contains all three $V_i$ equally: the line part is
the unit and the other fixed objects are killed. Thus
$s^2\equiv1\bmod3$ and $D\equiv6\bmod9$.

The remaining rows, over the trivial character, satisfy
\eqref{eq:b3} in the rational case, with $a_1=3a,a_2=3b$.
Their codegrees $D,f,h,j$ satisfy precisely the reciprocal
equation at $b_{\rm matrix}=3$ in \eqref{eq:mass8}.
The same determinant test holds by column weights $3,1,1,3$
and the squared distance between conjugate rows. Thus the
table preceding Proposition~\ref{prop:nci3} applies, without
requiring a noncommutative categorification. We include the
remaining divisions to account for the different duality
on the triple.

At $f=6$ the rational row forces $s=1$, and $f=8$ gives
$D=24$, too small. For $f=4$ we have $a=1$ and
$Z^2=\sum G+2Z$. At $h=13$ the next row has $z=3$,
$w=\pm1,v=0$ by orthogonality. Then $b=4$, and the last
row agrees with dimension on both fixed objects by column
orthogonality at the triple. This gives a rank-five
subcategory of dimension $156$, impossible. For the other
values at $f=4$ all dimensions are below $5400$, so require
$3a,3b,s\mid D$ as in Section~\ref{sec:klein}.
The small square check is as follows, including $f=5,7$.
\[
\begin{array}{c|l|l}
 f&D\text{ in the order of the pairs }(h,j)&
          \text{surviving }(a,b,s)\\\hline
 4&3660,960,816,240,2508&
 (1,20,4),(1,10,4),(1,2,16),(1,2,8),-\\
 4&600,168,60&(1,8,2),(1,4,2),(1,2,2)\\
 5&4920,1320,1320,60&-,-,-,(1,2,2)\\
 7&168&(1,1,7),(1,4,2)
\end{array}
\]
Here take $s>1$ with $3(a^2+b^2)=(D-3)/3-s^2$.
At five the row has $(z,w,v)=(1,-1,0)$ up to order
and thus $b=a+1$. At four we have also imposed
$1<\gcd(b,s)$ as follows. The argument in
Proposition~\ref{prop:nci3} uses only the invariance of
$ZV_0,WV_0$ and equality of the three coefficients in
$V_0^2$. It gives $ZV_0=\sum V_i$, $WV_0=q\sum V_i+uW$,
$q/b+u/s=1$ with $q,u>0$, and $s>2$.
At $h=15$ one would need $w^2+3v^2=3$ with both entries
nonzero. At $h=16$ one needs $|w|=|v|=1$, whence
$b=|s\pm4|$, absent from the table.

In every row at $s=2$ we have $V_0^2=1+Z$ and
$ZV_0=\sum V_i$ by dimensions and reciprocity, giving a
rank-seven subcategory. Finally at $s=7$ no product among
$Z,W$ can afford the full triple. Thus $G,Z,W$ form the
rank-five subcategory of dimension $21$, necessarily of
the Frobenius group type by \cite{R5}. Consequently
\[
        ZV_i=WV_i=\sum V_j,\qquad
        V_iV_j=g^{i+j}+Z+W+2\sum V_k .
\]
For existence the semilinear affine group on $\F_8$ has
quotient $C_7\rtimes C_3$ acting transitively on the seven
nontrivial characters of its translation subgroup, with
stabilizer of order three. Inducing the three extensions
to their inertia group gives the moving triple. The group
is centerless.
\end{proof}
\section{An involution with at least three transpositions}\label{sec:twolines}
Continue to assume integrality, commutativity and trivial
universal grading. Suppose there are two lines $1,g$. Call
the rows with value $1$ on $g$ positive rows and those with
value $-1$ negative rows. This terminology refers only to $g$.

\begin{lemma}\label{lem:fourtrans}
The permutation by $g$ cannot have four transpositions.
\end{lemma}
\begin{proof}
Each positive row has even codegree by equality of the two
values on each pair. Halving all four positive codegrees
gives divisors of $N=D/2$ with reciprocal sum one. We have
$N\ge1+3\cdot4=13$ and the second largest divisor is
at most $N/2$. The smallest is two. Indeed at three or more
we would need $3,3,h,N$ with $h\le N/2$, giving $N\le12$
by $(h-3)(N-3)=9$, or $3,k,h,N$ with $k\ge4$,
impossible by $1/3+2/4+1/13<1$. But a two gives a
rational row of norm one off the unit pair in the halved
metric. Orthogonality would require another line.
\end{proof}

\begin{proposition}\label{prop:threetrans}
If $g$ acts by three transpositions there are exactly two
possibilities, the dual of $\Vec_{S_5}$ at the point stabilizer
$S_4$ and the ring of $\Rep(M_{10})$, of dimensions $120$
and $720$ respectively.
\end{proposition}

\subsection{Three negative rows}
Use notation
\[
        1,g,\ X,Y,\ P,P'=gP,\ Q,Q'=gQ,\quad
        d=(d_X,d_Y,p,q),\ d_X\le d_Y,
        \ D=2+d_X^2+d_Y^2+2(p^2+q^2).
\]
The fixed dimensions $d_X,d_Y$ are even. Each negative
codegree is twice an integer since its row vanishes on
$X,Y$. The three halves have reciprocal sum one. In the
negative summand, with basis given by $1,P,Q$, we have
a signed order with orthonormal basis. Its multiplication
records the differences of the two coefficients in each
pair. Up to changes of representatives it has one of the
following tables:
\[
\begin{array}{c|l|l}
 \text{halves}&\text{products in the negative summand}
   &\text{parities of }p,q\\\hline
 3,3,3 &P^2=Q,\ PQ=1,\ Q^2=P&1,1\\
 2,3,6&P^2=1,\ PQ=Q,\ Q^2=1+P+Q&1,0\\
 2,4,4&P^2=1,\ PQ=Q,\ Q^2=\pm(1+P)&1,0
\end{array}
\]
Indeed the three denominator choices follow immediately
by starting at two or three. At three equal codegrees the
regular trace is three times the unit trace. Thus each basis
multiplication has sum of squared entries three. Its unit
column and the single entry in its unit row leave only one
further sign. This gives signed permutations and we take $P$
of positive cube and $Q=P^*$. At two the unique shortest
row may be taken as $(1,-1,0)$. The other two take value
one on $P$. At $3,6$ the remaining values are $-1,2$
up to common sign and at $4,4$ they are opposite, both
real or both imaginary of modulus $\sqrt2$ by duality.
Finally dimensions modulo two define a character of this
signed order, giving the indicated parities. The first row
has $Q=P^*$ also upstairs and $D\equiv2\bmod4$. In the
other rows $4\mid D$ and either $12\mid D$ or $8\mid D$.

Write $f\le h\le j\le l$ for the four non-Perron positive
codegrees. For a positive character record just
$R=(x,y,z,w)$ on $X,Y,P,Q$. Use weights $(1,1,2,2)$, with
corresponding inner product denoted by brackets. Then
\begin{equation}\label{eq:posfour}
 \sum_{i=f,h,j,l}1/i+1/D=1/2,\qquad
 \langle R_i,R_k\rangle=i\delta_{ik}-2,\quad
 \langle R_i,d\rangle=-2 ,
\end{equation}
where the indices in the last two formulas label individual
rows. As in Section~\ref{sec:klein}, we use the sum over a
repeated value $i$ of multiplicity $m$, of squared length
$m(i-2m)$ and bracket $-2m$ with $d$. The determinant test
now requires $2Dfhjl$ square up to prime factors of repeated
positive codegrees, since the column weights including the
unit are $2,1,1,2,2$. All divisions below use
$1<xi\le k+1/2$ at residual $x$ with $k$ slots, finishing
with $l=(B+t)/A$, $D=lB/t$ for $x=A/B$ and $t\mid B$,
$t<B$, as before. Keep integer ordered divisors of $D$
with the indicated determinant and divisibility conditions.
When $D<5400$ require each simple dimension to divide $D$,
by \cite{BDP,ENOW}.

If $f=3$ the row is $(-1,0,0,0)$ up to order, $d_X=2$
and $X^2=1+g+X$. The other positive rows take value two
at $X$, so
\[
            XY=2Y,\quad XP=P+P',\quad XQ=Q+Q'.
\]
By Lemma~\ref{lem:fullaverage} on $Y$ over the subcategory
of dimension six, $6\mid d_Y^2$, so $6\mid d_Y$.
Hence $3\mid p,q$ by $3\mid D$, and $D\equiv6\bmod9$.
A next entry seven is impossible since the row would have
squared length one on $Y,P,Q$, contrary to \eqref{eq:oddf}
with $\nu_2(X)=1$.

\subsection{The two odd pair dimensions}
Assume $p=q$ odd. There must be a repeated even positive
codegree. In fact use the negative row with $P$-value
a primitive cube root and reduce modulo a prime over two.
It must coincide with another row there. Otherwise one
can isolate it by multiplying, for each other row $\psi$,
a factor $(U-\psi(U))/(\chi(U)-\psi(U))$ with unit
denominator. This gives an integral idempotent with unit
coefficient $1/6$, impossible. A row of odd codegree already
has an integral idempotent which separates it, and the
negative rows are distinct in reduction. Thus a positive
row with even codegree has distinct values on $P,Q$,
as does its distinct conjugate.

The divisions from \eqref{eq:posfour} with $D\equiv2\bmod4$
and $6\mid D$, using the preceding observations at three,
give
\[
\begin{array}{c|l}
 f&D\\\hline
3&78,294,1806\\
5&30\\
6&30,42,54,78,90,126,342,630,1806
\end{array}
\]
Requiring $D-2=d_X^2+d_Y^2+4p^2$ on divisors leaves only
\[
      78:(2,6,3),\qquad 1806:(2,6,21),(2,42,3).
\]
At $1806$ the smaller fixed sector in the first case is
closed by dimension, giving a rank-four subcategory of
dimension $42$. In the other case neither the lines, the two
nor the threes can produce the $42$ in any binary product,
giving rank seven. At $78$ both thirteens, or the single
thirteen when $f=3$, give a contradiction. Indeed $X^2=1+g+X$
by dimension. On a positive row $x=2$ or $-1$.
Since the pair orbits are dual, \eqref{eq:oddf} reads
$x+y\nu_2(Y)=-1$. At $x=2$ this contradicts the norm,
and at $x=-1$ it gives $y=0$. But $XY=2Y$ since $Y$
is fixed and, on $Y,P+P',Q+Q'$, the possible coupling of
$Y$ with one pair by $X$ would couple it also to the other
by duality. We give the elementary matrix reason in the
next paragraph. Thus $X$ acts by two on this whole
three-dimensional space and the only row with $x=-1$ is
the three-row.

\subsection{Small simples in the remaining case}
Now $p$ is odd and $q$ even.
Here and above, if $X^2=1+g+X$, then on the objects outside
$1,g,X$ the symmetric matrix $I+M_g+2M_X$ is six times
an orthogonal projection. On each connected component this
projection has rank one and is proportional to the outer
product of the dimension vector. Indeed the matrix has
strictly positive diagonal and is irreducible there.
It cannot couple just two pairs, since on the sums this
would give a symmetric integer $M_X$ of trace one and
determinant $-2$, with impossible off-diagonal square two.
If it couples the fixed $Y$ and both pairs, its trace on
that component is at least $2+2+2=6$, with equality forcing
all diagonal entries of $M_X$ zero. In that case the
projector matrix has diagonal $2,1,1,1,1$, incompatible
with rational dimension ratios. For a component with $Y$
and one pair $T,T'$, the trace forces the diagonal
$4,1,1$ for the matrix since the diagonal entry at $T$ is
odd. Thus $XT=Y,\ XY=Y+T+T'$, and $d_Y=2d_T$.

\paragraph{A moving two.}
We can exclude $q=2$. The negative table shows that
$QQ^*$ contains a member of the odd pair. Thus $p=3$ and
after choice of representative $QQ^*=1+P$.
Hence $PQ=Q+V$ with $V$ a sum of fixed objects of dimension
four, by reciprocity and the negative products.
The squared norm gives $[P^2:P]=\|V\|^2$. The same coefficient
occurs at $P'$, so it is one by dimension. Thus $V$ is a
simple four, and $P^2=1+P+P'+X$ for a fixed two $X$.
Now $X^2=1+g+X$ and $XP=P+P'$. This gives a subcategory
of dimension $24$ in dimension $48$, impossible by trivial
grading. Indeed for a subcategory of half dimension the
square of the complementary regular element is supported
on the subcategory, by subtracting regular elements.

\paragraph{A four-row.}
A repeated four is impossible by \eqref{eq:posfour}.
A single four gives $(1,-1,0,0)$ and $d_Y=d_X+2$. In
particular $8\mid D$. If $d_X=2$ its square $1+g+X$
contradicts this row. Every other positive row has $y=x+2$,
so its codegree is even. The divisions now give
\[
\begin{array}{c|l}
 h&D\\\hline
6&624,192,480,72\\
8&440,312,96,280,80,72,40\\
10&120,240\\
12&48
\end{array}
\]
Writing $D-2$ as the indicated weighted squares with
$2<d_X=d_Y-2$, $q>2$, on divisors gives
$192:(6,8,3,6)$ and $440:(8,10,11,4)$.
The first fails the six-row equations, since
$(x+1)^2+z^2+w^2=1$. At $440$ the eight- and ten-rows
are $(0,2,-1,0),(-2,0,1,-1)$, respectively. The last row
has $w=4$ and no other exterior value equal to dimension,
by column orthogonality. This gives a rank-four subcategory
of dimension $34$.

\paragraph{Two fixed twos.}
Suppose $d_X=d_Y=2$. The product $XX^*$ has the two
lines and a self-dual two, so $X,Y$ are self-dual. Since
$q>2$, the two objects and lines form a subcategory:
any moving orbit in their product would cost at least six.
Thus its ring is that of $\Rep(D_{10})$. On the two
remaining orbit sums each of $X,Y$ acts by twice the
identity. The dimension eigenvalue occurs, and a second
eigenvalue would have to be rational whereas both
nondimension values on the twos over $g=1$ are irrational.
Thus the two five-rows extend by zero. The divisions with
$f=h=5$ give
\[
             D=1860,420,1260,280,240,80,60 .
\]
The divisor square check at $q>2$ leaves
\[
     (D,p,q)=(1860,5,30),(420,3,14),(1260,15,20),(60,3,4).
\]
At $420$ the twelve-row requires $z^2+w^2=1$ and
$3z+14w=-5$. At $60$ the last two codegrees are $20,30$
with $(z,w)=(1,-2),(-3,1)$, giving
$[P^2:P]+[P^2:P']=-4/5$ by inversion, impossible.
The dimension $1860$ will be considered together with
another case below.

At $1260$ the other positive rows have codegrees $14,36$
and $(z,w)=(1,-1),(-3,2)$ respectively.
Every proper subcategory is contained in the dimension-ten
one. For example the product of either moving object with
its dual contains both twos by reciprocity, and
$[P P^*:Q]+[P P^*:Q']=8$,
$[Q Q^*:P]+[Q Q^*:P']=9$ by the two rows.
By \cite[Theorem~17.1]{BDP} and \cite[Proposition~4.2]{ENOW} the center
contains a nontrivial Tannakian category. Its forgetful image
either generates the full category, in which case we have
a group representation category by central dominance as in
\cite[\S4]{R7}, or lies in the subcategory of dimension ten.
In the latter case no nonunit induction label can lie in it.
Indeed all these dimensions are at least $35$, whereas
the part of $FI(1)$ on the subcategory has dimension
$8+2+2\cdot5+2\cdot5=30$ by regular traces.
So the forgetful functor on the Tannakian category is fully
faithful, by rigidity, and any nontrivial subcategory of
$\Rep(D_{10})$ contains $g$. In either case $g$ lifts
centrally with twist one. Its quotient has rank seven
(two objects from each fixed point and one per pair) and
dimension $630$, contrary to \cite{R7}.

\paragraph{Just one fixed two.}
Let $d_X=2<d_Y$. Necessarily $X^2=1+g+X$.
If $X$ couples $Y$ to a pair, the positive rows with
$x=-1$ number two. Their reciprocal sum is $1/3$ by
restriction to the rank-three subcategory. Thus their
codegrees are $(4,12)$ or $(6,6)$, leaving two sixes.
The divisions with two sixes give
\[
  D=924,336,600,312,216,168,120,96,72,180,240,156,84,60,48,36.
\]
Keeping $d_Y=2p$ or $2q$, $q>2$ and using divisors
leaves
\[
 (D,d_Y,p,q)=(120,8,3,4),\quad(240,12,3,6).
\]
In both cases $XQ=Y$. At $240$ a ten-row must have
$x=2$, $y=2w$ and $6w^2+2z^2=4$, impossible.

At $120$ the codegrees are $(6,6,8,30)$ and the four rows are
\[
 (-1,1,0,-1),\quad(-1,-1,0,1),\quad
 (2,0,-1,0),\quad(2,-2,3,-1).
\]
For the sixes use $y=-w$ and $z=0$ by the action of $X$,
and for the others $y=2w$. The signed table must be the
second one since $[Q^2:Q]+[Q^2:Q']=1$ by inversion.
This determines all products.

For existence take equivariant matrices on the five letters
for $S_5$, as in \cite[construction of the integral models]{R7}.
The diagonal gives $\Rep S_4$, the off-diagonal simple
fibers are the representations of $S_3$ and give dimensions
$4,4,8$. The endpoint swap centralizes this $S_3$, so every
simple is self-dual and the ring is commutative.
The sign on the diagonal acts on the off-diagonal fibers
by sign and the diagonal two restricts to the standard two,
so it takes either four to the eight. The product of a
four with its dual on an off-diagonal pair has the permutation
fiber on three intermediate letters. Thus the square
contains a four and the eight, as well as the diagonal
unit and a three. These statements give trivial grading
and the case just determined.

\subsection{The isolated three-row}
Assume still $d_X=2<d_Y$, with no coupling. We have the
three-row and write $d_Y=6u,p=3v,q=3w$ with $v$ odd and
$w$ even. For a rational row of codegree $i=h,j,l$
put $(y,z,t)$ for its entries on $Y,P,Q$. Then
\begin{equation}\label{eq:threeeq}
 y^2+2z^2+2t^2=i-6,\qquad uy+vz+wt=-1 .
\end{equation}
The rows have mutual product $-6$ in these weights and
$D=6+18(2u^2+v^2+w^2)$.

When $h=8$ we get $(0,-1,0)$ and $p=3$.
The last two rows agree with dimension on $P,P'$.
The subcategory on $1,g,X,P,P'$ has dimension $24$:
indeed $P P^*$ contains $1+X$ and has no fixed $Y$ or
pair $Q,Q'$ by evaluation at the eight-row and dimensions.
In more detail, at this row the coefficient sum on $P,P'$
in $P P^*$ must be two, using $[P P^*:X]=1$. This
uses all available dimension. The same holds for $P^2$.
Also $P Y=P'Y=3Y$ by reciprocity or the two remaining
rows. Thus $24\mid d_Y^2$ by Lemma~\ref{lem:fullaverage}
and we set $d_Y=12b$, $q=6c$. The two rows satisfy
\begin{equation}\label{eq:tworemain}
      |y|^2+2|t|^2=i-24,\qquad by+ct=-2,\qquad
      2b^2+c^2=(D-24)/72 .
\end{equation}
For reference these are all divisions with $h=8$:
\[
\begin{array}{r|l@{\qquad}r|l}
 j&D&j&D\\\hline
25&180600,45600,7800,2400&26&97656,24648\\
28&14280,3696&30&4920,1320\\
32&9312,2400,672&41&28536\\
42&3192&48&816,240\\
50,52,56&600,312,168&&
\end{array}
\]
At $j=l$ (last line) the last equation and divisibility
of $12b,6c$ into $D$ are impossible. Otherwise neither
$y$ nor $t$ can vanish on the $j$-row: the last row would
agree with dimension on all but $Y$, or on all but $Q,Q'$.
The first gives rank seven. The second gives the impossible
rank-six dimension $24+144b^2$ with two lines, by \cite{R6}.
Thus $j=30,41,42,48$. At $D<5400$ the only solutions with
divisibility to the last equation are
$1320:(1,4)$ and $240:(1,1)$. At $1320$ the two rows
have $(y,t)=(2,-1),(-10,2)$ so $[Y^2:Y]=-6$.
At $28536$ we have $(|y|,|t|)=(3,2)$ at $41$.
The line and ellipse in \eqref{eq:tworemain} give
$(b,c)=(10,14)$ with $y=-3,t=2$, and the last row has
$(y,t)=(4,-3)$. Here $[Y^2:Y]=61$ and both $P,P'$ occur
three times in $Y^2$, by inversion. These three indicators
are positive. At $41$ equation \eqref{eq:oddf} would give
$2-3+6+2(\nu_2(Q)+\nu_2(Q'))=-1$, impossible.
We return to $240$ below.

For $h>8$ recall $D\equiv6\bmod9$, so $h\ge10$.
The divisions, with all dimensions for each $h$, are
\[
\begin{array}{c|l}
 h&D\\\hline
 10&57840,14640,3840,32640,780,240,600\\
 11&53592,132,1320\\
 12&2436,672,1860,1428,312,96,60\\
 14&924,168,672\\
 15,16,20&60\ ;\ 96,240\ ;\ 60
\end{array}
\]
Below $5400$ the square check followed by
\eqref{eq:threeeq} at $h$ gives only the following, with
the possible $j$-row also included:
\[
\begin{array}{r|rrr|c|rr}
 D&h&j&l&(u,v,w)&(y,z,t)_h&(y,z,t)_j\\\hline
 780&10&20&65&(1,5,4)&(0,-1,1)&(2,1,-2)\\
 240&10&20&80&(2,1,2)&(0,1,-1)&(-2,-1,2)\\
 1860&12&15&62&(1,1,10)&(-2,1,0)&(1,-2,0)
\end{array}
\]
For this check take $6u,3v,3w$ among divisors of $D$,
using $2u^2+v^2+w^2=(D-6)/18$. When $h$ repeats there
is no such triple even before the row test.
By $\sum R_i/i=-d/D$ the first two give respectively
$y=-7$ at dimension six and $z=-5$ at dimension three on
the last row, violating the Perron bound.

For the four larger dimensions, the pairs $(h,j)$ are
$(10,16)$ twice, $(10,17)$ and $(11,14)$ respectively.
At ten the row is $(0,1,-1)$ up to signs, since $y=\pm2$
with $z=t=0$ contradicts the second equation.
At sixteen $y$ also vanishes by the norm. This gives a
rank-seven subcategory as before. For the two remaining
pairs the same two-row calculation gives
\[
\begin{array}{r|c|rr}
 D&(u,v,w)&(y,z,t)_h&(y,z,t)_j\\\hline
32640&(20,23,22)&(0,-1,1)&(1,1,-2)\\
53592&(2,37,40)&(1,1,-1)&(-2,-1,1)
\end{array}
\]
Indeed at seventeen $|y|=1$ or three, and $\{|z|,|t|\}$
is $\{1,2\}$ since the dot product with the ten-row excludes
three. At eleven all three entries are signs, and at fourteen
the absolute entries must be $2,1,1$. Solve the two linear
equations in $u,v,w$ and substitute in the dimension, retaining
$v$ odd and $w$ even. At $53592$ the last row agrees with
dimension on $X,Y$ alone outside the lines, giving rank four
and dimension $150$. At $32640$ the last row is $(-8,5,2)$.
The multiplicities in $Y^2$ at $Y,P,P'$ are $49,33,33$,
making their indicators positive. This contradicts
\eqref{eq:oddf} at seventeen as it did at forty-one.

\paragraph{A bound on the diagonal.}
Here and in Section~\ref{sec:twos} we use the following
observation for $D=1860$ and $240$. Suppose induction
labels generate a Tannakian $\Rep L$ and take its action
on $m$ points as in the proof of Lemma~\ref{lem:twotrans}.
The permutation representation contains all the generators
and is therefore faithful. Its constituents are induction
labels, each of multiplicity one by commutativity. There
are at most six constituents. Indeed the negative labels
have codegree at most twelve here, and four in
Section~\ref{sec:onepair}. Their degrees are therefore
greater than $\sqrt D$, whereas $|L|\le D$.
Cauchy--Schwarz and the dimension of the diagonal give
\begin{equation}\label{eq:diagonalbound}
        m^2\le6|L|\le6D,\qquad
        \FPdim(\cC_{\rm diag})=D/m\ge\sqrt{D/6}.
\end{equation}

In both applications the generators together with the
unit have total degree $D/q$, where $q=60$ at $1860$
and $q=24$ at $240$. The diagonal thus has dimension
at most $q$. It lies in the indicated subcategory $\cB$
of dimension $q$, since every exterior simple has squared
dimension greater than $q$. In fact it equals $\cB$.
At $24$ the lower bound exceeds six and either three
generates the rank-five ring. At $60$ the lower bound
exceeds ten and the only proper divisors of $60$ above
ten are $12,15,20,30$. None is a subcategory dimension in
the two rank-six rings of \cite{R6}. Indeed a six is too
large, and a three or five forces a two in its product
with its dual, hence also $g$ and the other three or
five. The threes with the two and the lines have dimension
$24$, which does not divide $60$. The two fives alone
contribute $50$. This proves $m=D/q$, with no additional
permutation constituents.

\paragraph{Two possibilities at $1860$.}
In both cases $l=62$. By the row equations the last
character agrees with dimension on $1,g,X,Y,P,P'$ and
takes value $-1$ on $Q,Q'$. The corresponding label has
dimension $30$, contains the unit on forgetting and hence
forgets into the indicated
subcategory of dimension $60$. As in
Lemma~\ref{lem:twotrans} it generates a Tannakian category.
By \eqref{eq:diagonalbound} and its consequence the action
has degree $1+30=31$ and is doubly transitive, since the
permutation representation has just two constituents.
The group order divides $1860$, so the Sylow $31$ is normal
and regular. The point stabilizer embeds into its cyclic
automorphism group and is transitive on the other thirty
points. Thus it is cyclic of order $30$, impossible since
its representation category lies in the diagonal.

\paragraph{The possibility at $240$ with $h=8$.}
Both last rows agree with dimension on the rank-five
subcategory $\cB$ of dimension $24$. The labels of
dimensions $5,4$ forget into $\cB$, since the other dimensions
are six and twelve. By saturation of $S$ they generate a
Tannakian $\Rep L$. By \eqref{eq:diagonalbound} and its
consequence the faithful permutation action has degree
$1+5+4=10$ and rank three
(the number of orbits on ordered pairs), and the point
stabilizer $K$ has $\Rep K\subseteq\cB$. Since
$|L|\ge1+5^2+4^2$, the subcategories of the rank-five
ring of $S_4$ give $|K|=6$ or $24$.

Thus the other two subdegrees are three and six. Their
dimension contributions are $24$ times the subdegrees,
partitioning $6^2,6^2,12^2$. The orbital of valency
three is undirected since the subdegrees are distinct.
It gives a graph on ten vertices in which adjacent vertices
have no common neighbor and nonadjacent vertices have one.
Indeed if these two numbers are $a,b$, then
$3(2-a)=6b$ and $a=2$ would give disjoint four-cliques.
An automorphism fixing one vertex and its three neighbors
can act in at most two ways. The remaining six vertices,
two over each neighbor, form a six-cycle by the absence
of triangles and squares, and the two members of each
pair are opposite. Its color-preserving symmetries have
order two. Hence $|K|\le12$.

For $K=S_3$ the diagonal corner has dimension four.
It is integral since the dimensions in $\cB$ are integers
and an equivariant simple has dimension an integer multiple
of its corner dimension. Thus the corner is pointed. The
stabilizer acts faithfully on its lines: the three nonunit
lines must be transitive since their equivariant objects
are the two threes in $\cB$, and an orbit of size one or two would require a
projective representation of its stabilizer of degree
three or $3/2$, both impossible. An action through $C_3$ is impossible for
$S_3$.

There is a homomorphism $L\to\operatorname{BrPic}(\mathcal D_{ii})$
taking $x$ to the corner $\mathcal D_{i,xi}$ with right action
transported by $x$. Multiplication and translation of the
second factor give the product of classes, since the
corners compose by relative tensor product. Its restriction
to $K$ is faithful, since inner automorphisms of a pointed
category on an abelian group fix every simple. Its kernel
has order divisible by five. In fact the pointed associator
is trivialized by the singleton corner over the orbit of
subdegree six: the ordered-pair stabilizer there is trivial
and there is only one object of dimension twelve. Apply the
order-four Brauer--Picard calculation in
Section~\ref{sec:intgraded}.

The kernel acts freely at every point, by normality. If its
order were five, a kernel orbit containing the base point
would be a $K$-stable subset of size five, impossible by
the subdegrees. Thus it acts regularly, of order ten.
Then $K$ embeds in the automorphism group of the regular
kernel, but neither group of order ten has an automorphism
of order three. This excludes $240$.

\subsection{When no simple has dimension two}
We give the last divisions in detail. Here $f\ge5$.
One can omit all $(f,h,j)=(5,6,8)$ immediately:
the three rows in \eqref{eq:posfour}, up to column signs
and separate permutations of fixed and paired columns, are
\[
         (0,1,0,1),\quad(0,0,1,-1),\quad(0,-2,-1,0).
\]
For the first row use $1+2$ in the norm. For the second
use $4$, $1+1+2$ or $2+2$ and keep dot product $-2$,
then for the third use $4+2$ or $1+1+2+2$.
Their common zero yields a rank-seven subcategory.

The dimensions in the remaining divisions are
\[
\begin{array}{r|l}
 f&D\\\hline
5&40,60,80,120,240,280,420,720,1120,1260,1860\\
6&24,36,48,60,72,84,96,120,156,168,180,216,240,312,336,600,924\\
7&56\\
8&24,40,72
\end{array}
\]
The following table supplies intermediate checks. Its two
counts are the number of dimension vectors and the number
of those vectors with a possible first row sum, counting
the choices of that sum, before the other rows. Keep
$d_X,d_Y$ even at least four, $p$ odd at least three,
$q$ even at least four, all divisors of $D$. For multiplicity
$m$ at $i$, write $m(i-2m)=x^2+y^2+2z^2+2w^2$ on the row
sum. Use bracket $-2m$ with $d$, and bracket $-2mn$ between
sums of multiplicities $m,n$. Bound each absolute entry
by the corresponding dimension times the multiplicity.
The last row sum is obtained by the weighted sum identity.
\[
\begin{array}{r|c|rr@{\quad}r|c|rr}
D&(f,h,j,l)&&&D&(f,h,j,l)&&\\\hline
420&(5,5,12,70)&4&1&1260&(5,5,14,36)&5&2\\
240&(5,5,16,30)&1&0&720&(5,6,9,48)&4&4\\
420&(5,6,12,21)&4&4&720&(5,8,9,16)&4&4\\
924&(6,6,7,44)&2&2&600&(6,6,8,25)&1&0\\
240&(6,6,10,16)&1&2&84&(6,6,12,14)&1&0\\
84&(6,7,7,28)&1&2&&&&
\end{array}
\]
For example at $1260$ the first sum must be $(1,-1,0,0)$.
Of the five choices of dimensions, only $(10,14,9,20)$ and
$(14,18,15,12)$ have the required difference. The fourteen-row
has $y=x+4$, so $(x+2)^2+z^2+w^2=2$. None has the required
bracket.

Only four systems of row sums remain. At $(5,5,12,70)$
the last row $(-4,0,5,-1)$ at $(10,14,5,6)$ gives a proper
rank-four subcategory of dimension $52$. The other three
are as follows, with codegrees in the order indicated.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|c|rrrr}
 (f,h,j,l)&d&R_f&R_h&R_j&R_l\\\hline
(5,6,9,48)&(10,16,9,10)&(0,1,-1,0)&(0,0,1,-1)&(1,-2,0,1)&(-6,0,1,2)\\
(5,6,12,21)&(10,14,5,6)&(0,-1,0,1)&(0,0,1,-1)&(-2,2,-1,0)&(3,0,-2,-1)\\
(5,8,9,16)&(10,16,9,10)&(0,1,-1,0)&(-2,0,1,0)&(1,-2,0,1)&(2,0,1,-2)
\end{array}
\]}
The first gives $[X^2:X]=-3$.
In the second, of dimension $420$, every nonline generates.
Indeed $PP^*=1+X+Y$, $QQ^*$ contains $X,Y$, and
$X^2$ contains $Y$ while $Y^2$ contains every simple.
Again the central Tannakian argument at $1260$ forces a
central lift of $g$: the only proper images are pointed and
every nontrivial induction dimension is at least twenty.
The quotient has rank seven and dimension $210$, impossible.

For the last system $[Q^2:Q]+[Q^2:Q']=2$, forcing the
third signed table. Here and in these computations the sum
of the coefficients in a pair is read from the positive
rows alone, by adding the corresponding two character
inversions. The choice of sign is forced. If $Q$ is
self-dual, so is $Q'$. In $X^2$ the coefficients of
$X,Q,Q'$ are one and in $Y^2$ that of $Y$ is five. All
four indicators would be positive, contradicting
\eqref{eq:oddf} at nine. Thus $Q^*=Q'$.

For existence take the subgroup of
$\mathrm P\Gamma\mathrm L_2(9)$ consisting of the linear
classes of square determinant and the Frobenius-semilinear
classes of nonsquare determinant, the group $M_{10}$
\cite{AtlasM}. Its normal subgroup $L=\mathrm{PSL}_2(9)
\simeq A_6$ has seven classes. Besides the identity, the
two unipotent classes have centralizer nine, the split
classes of orders two and four have centralizers eight
and four, and the two nonsplit classes of order five have
centralizer five. These follow from the diagonal and
norm-one tori modulo signs, with inversion by their
normalizers. The outer coset exchanges the unipotent classes
by the nonsquare determinant and the order-five classes by
cubing the eigenvalue ratio. Thus the positive codegrees
in the extension are $720,9,16,8,5$.

By equality of the permutation traces on characters and
classes two pairs of irreducibles of $L$ are exchanged.
The dimensions in $\Rep(A_6)$ are $1,5,5,8,8,9,10$ as in
\cite{R7}, so these are the fives and the eights. The three
fixed characters each have two extensions by cyclicity.
This gives precisely the last system. The group is centerless:
the centralizer of $L$ meets $L$ trivially and the outer
coset acts nontrivially on classes. This proves
Proposition~\ref{prop:threetrans}.%

\section{Two transpositions and the center}\label{sec:onepair}
Assume the hypotheses of Section~\ref{sec:twolines}, with
$g$ interchanging the lines and just one other pair $P,P'$.
Write $X_i$ for the four fixed simples and
\[
       d=(d_1,d_2,d_3,d_4,p),\quad d_i=2a_i,\quad p=d_P.
\]
Use brackets in the weights $(1,1,1,1,2)$. Each negative row
has codegree four. Indeed the signed multiplication on the
pair representatives has $P^2=\pm1$ in the negative summand.
This follows by writing $P^2=\pm1+cP$ there. Both negative
codegrees are rational, so if $P^*=P$ the equation
$t^2=1+ct$ has two roots with rational squares, forcing
$c=0$ (a rational root is an integral unit). If $P^*=P'$
the trace of $P$ is purely imaginary and real.
Reduction modulo two gives $p$ odd. Let $A,B$ be the two
negative induction labels and $n_-=e_A+e_B$.
The five positive codegrees besides $D$ have
\begin{equation}\label{eq:fivepos}
 \sum_{i=1}^5 1/f_i+1/D=1/2,\qquad
 \langle R_i,R_j\rangle=f_i\delta_{ij}-2,\qquad
 \langle R_i,d\rangle=-2,\qquad D=2+\langle d,d\rangle .
\end{equation}
Here $R$ records a positive row on the four $X_i$ and $P$,
and the bracket is Hermitian. A three forces a simple two
by orthogonality. A positive four, necessarily unique, has
entries $1,-1$ on two fixed objects with dimensions differing
by two and zero elsewhere. In particular it is not congruent
to dimension at two.

\begin{proposition}\label{prop:twoneeded}
Under these hypotheses some simple has dimension two.
\end{proposition}
We first explain how to detect a central lift without
assuming that the category is weakly group-theoretical.

\subsection{The two twist spaces}
Write $v=I(1)$ and $w=I(g)$ as vectors in the center. We have
\[
 \|v\|^2=\|w\|^2=8,\qquad (v,w)=4,\qquad
 Sw=v-2n_-,\quad S n_-=(v-w)/2.
\]
As in Lemma~\ref{lem:kleinfixed}, $w=w^++w^-$ is supported
on twists one and minus one with dimension $D/2$ on each,
and $STw=Tw$. Let $u=w_A+w_B$. Then $u\le1$ by the dimension
of $w^+$ and $(v,w)=4$. Taking the inner product of $Sw$
with $Tw$ gives
\begin{equation}\label{eq:wspaces}
 \|w^+\|^2=6-u,\qquad \|w^-\|^2=2+u,\qquad
 2Sw^- = v-w^++w^--2n_- .
\end{equation}

If $u=1$ the norm forces $w^+$ to contain four distinct
induction labels and one other term. Exactly two of the five
positive nonvacuum labels, say $i,j$, are missing. Both are
in the principal dyadic residue block of the source order.
Indeed the two negative rows reduce to dimension there.
On every other block the sum of the coordinates of $v-w$
is zero by $S n_-=(v-w)/2$ and \cite[\S3.2]{R7}.
There is no excess to compensate for a missing term.

Every positive nonvacuum label in the principal block has
codegree at least eight if there is no simple two. An odd
codegree gives a singleton block. For valuation one at two
work over the maximal unramified completion. A ramified
cyclotomic local factor of degree $e$ over this base has
different exponent at least $e$, by wild ramification.
The conductor formula in Proposition~\ref{li:conductor} then separates
that factor by an integral idempotent. On an unramified axis
of codegree valuation one, Proposition~\ref{li:conductor} would force
the only other factor to be the Perron axis with dual lattice
its maximal ideal, whereas $4\mid D$. This leaves four, already
excluded in this block. Consequently the extra term of $w^+$
has dimension
\[
                     1+D(1/f_i+1/f_j-1/4)\le1 .
\]
This is a twist-one lift.

If $u=0$ there are two possibilities for $w^+$. It contains
either four distinct positive labels and two further simples,
or three distinct positive labels, one of them doubled.
In either case $w^-$ consists of two distinct terms. Neither
has dimension one when $D>6$, since $D/2-1$ would divide $D$.
Here we use divisibility of central simple dimensions into $D$
from modularity and integrality.

\subsection{If the central lift is absent}
Assume henceforth that all $a_i\ge2$. In particular $D\ge84$.
The only proper nontrivial fusion subcategory is $\langle g\rangle$.
Indeed a subcategory missing $g$ and nonpointed would have
rank at least five by \cite{R2,R3,R4} and would be disjoint from
its $g$-translate. With two lines use \cite{R3,R4,R5,R6,R7}.
The possible rank-seven subcategories are already excluded by
the corank-one analysis, and every smaller nonpointed integral
example with two lines contains a simple two.

If there is no twist-one lift then there is no central lift at
all, by the two twist spaces above. We claim that the center
is simple. Otherwise, by taking the centralizer if necessary
there is a proper nontrivial subcategory of dimension at most
$D$. Dominance onto $\cC$ would give an equivalence and a
braiding, supplying a lift. Thus its image is pointed. Unless
forgetting is fully faithful some nonunit induction label $V$
lies in it, by adjunction and rigidity. Full faithfulness would
again supply a lift. Now $FV=1+b g$ with $b=1$ or two, by
$\|w\|^2=8$ and absence of central lines. Its row is positive
since the negative labels have dimension $D/4$. Consequently
$S_{V,V}=d_V^2/D$, so $V$ generates a Tannakian subcategory as
in Lemma~\ref{lem:twotrans}. Its forgetful image is pointed.
In the transitive action of that lemma the number of points is
the dimension of the part of $I(1)$ in this subcategory, by
induction of the trivial stabilizer representation. This is
between two and $1+7\cdot3=22$. The diagonal subcategory has
dimension $D$ divided by the number of points. It is proper,
hence has dimension at most two, a contradiction.

In particular $D\ge5400$ by \cite[Theorem~17.1]{BDP} and
\cite[Proposition~4.2]{ENOW}. The two dimensions in $w^-$ must both be $D/4$. Indeed
their reciprocally defined denominators sum in reciprocal
mass to $1/2$, and a denominator two or three is impossible
by \cite[Theorem~5.15]{BDPrank}. With $A,B$ this gives four
central labels of denominator four. Hence, by
\cite[Lemma~6.14]{BDPrank}, $S n_-$ is supported on labels of
denominator divisible by four. In particular
\begin{equation}\label{eq:wfour}
                  w_i=1\quad(4\nmid f_i).
\end{equation}

\subsection{Four differences of modules}
The following parity test is useful precisely because we
have no centrality hypothesis on $g$. Take right modules over
$R=1+g$, which exists since there are fixed simples. The two
free simple modules come from $1,P$. Each $X_j$ yields two
simple modules $m_j^\pm$, exchanged by changing the sign of
the action of $g$. This follows either by splitting the free
modules or by choosing a right action and its negative.
Let $N_Y$ be the matrix of left action by $Y$. The involution
on modules commutes with this action. On the plus space of
dimension six we have the positive characters once each, by
the surjective free module map from the regular representation
with kernel the negative part.

On the four differences $m_j^+-m_j^-$, a positive character
$i$ occurs $w_i$ times. Indeed by \cite[Remark~2.19]{Ostrik}
its total multiplicity is that of $A_i$ in the induced unit
of the dual category, in the common center. By adjunction
this is the dimension of
$\Hom_{R\text{-}R}(F A_i\otimes R,R)$, where the left
action uses the half-braiding. A right module map is given
by a map $FA_i\to1+g$. Left linearity on the $1$-part means
invariance under passage of $g$ across the map. This is the
action of the line $g$ on $\Hom(FA_i,1)$ in the induction
correspondence of \cite[Theorem~2.13]{Ostrik}. Equivalently
the trace on this one-dimensional space is the character
value at $g$, obtained by closing the $g$-strand.
On the $g$-part it is passage of $g$ across a map to $g$,
which acts by the twist or its inverse. To see this last
identity, bend one $g$-strand back using $g^2=1$. Naturality
of evaluation on the output of the map replaces the resulting
crossing by the partial trace of the half-braiding of $A_i$
with its underlying object, the ribbon twist. The cup and cap
give no sign since the pointed associator is trivial and the
structure positive. Both actions are trivial for a positive
induction label. Thus the multiplicity on the whole space is
$1+w_i$. In fact the full dual induction vector is
$(v+Sw+w+Tw)/2$ by the two rotation traces
\cite[\S16.5]{R7}. See also the centrality
condition for maps into $R$ in \cite[\S4]{r6Davydov}.

Suppose $w_i=1$ and $R_i=(x_1,x_2,x_3,x_4,t)$ is rational.
On the four normalized differences write $Q$ for the
restriction of the operator
$\sum_Y i(Y^*)N_Y$. It is $f_i$ times a rank-one orthogonal
projection. Its entries are integers since the four differences
have equal length. The corresponding plus eigenvector in
the simple module coordinates is
\[
               (1,t,x_1/2,x_1/2,\ldots,x_4/2,x_4/2)
\]
by free induction. Its squared norm is $f_i/2$. Thus the
$m_j^+,m_k^+$ entry of the full integral operator gives
\[
 Q_{jk}\equiv x_jx_k\bmod2,\qquad Q=b\,z z^{\mathsf t},
          \quad b\in\Z_{>0},\quad b\|z\|^2=f_i ,
\]
using a primitive integral generator $z$ of the image line.

A positive four must have $w_i=1$. It cannot be missing
by the nonprincipal block argument unless some other
multiplicity is doubled in its block. In the doubled case,
if $i,j$ are omitted and $k$ doubled,
\begin{equation}\label{eq:doublew}
        1/f_i+1/f_j+1/D=1/f_k,\quad
                  2/f_k+1/f_s+1/f_t=1/2
\end{equation}
with $s,t$ the other indices. Thus $f_k>4$ and the two
omitted codegrees exceed $f_k$. Now $Q$ at four would
have two odd diagonal entries, impossible by writing four
as $b$ times four squares. This rules out a positive four.
By \eqref{eq:wfour}, \eqref{eq:doublew} requires all three
of $f_i,f_j,f_k$ divisible by four. With $f_s,f_t\ge5$,
we have $8\le f_k\le20$. Write $c=f_k$, $a=f_i\le f_j=h$.
Then $c+4\le a\le5c/2$, $h\le3ca/(2(a-c))$, and
\[
        D=\frac{cah}{ah-ca-ch}\le \frac{3c^2a^2}{32(a-c)}
                \le 5400 .
\]
Indeed the denominator in the first expression is a positive
multiple of sixteen and the maximum in $a$ is at an endpoint.
Equality at $c=20,a=24$ would require $h=D/2$ and $h\le180$.
This contradiction leaves the two extra terms $V,W$ and
one missing index $i$. By the support assertion and
\cite[Corollary~7.2]{ENOW},
\begin{equation}\label{eq:extraVW}
    4\mid f_i,\qquad 1+D/f_i=d_V+d_W,\qquad
    d_V,d_W\mid D/4 ,
\end{equation}
where each summand has at least two distinct prime divisors.

\subsection{Short positive rows}
We give details of the remaining small divisor calculation.
At five there is at most one positive row, at seven at most
two. Each of these primes if present divides $D$ exactly once
by \cite[Theorem~5.15 and Corollary~6.16]{BDPrank}. For
a rational five, six or eight the possible absolute entries
are as follows, up to permutation of the fixed columns:
\[
 \begin{array}{c|c|c}
 f&(|x_1|,|x_2|,|x_3|,|x_4|)&|t|\\ \hline
 5&(1,0,0,0)&1\\
 6&(1,1,0,0)&1\\
 8&(2,0,0,0)&1 .
 \end{array}
\]
For five and six use $b\|z\|^2=f$ above, so $b=1,5$ or
$b=1,2,3,6$, respectively. Three odd diagonal entries at
five, or four at six, are impossible modulo four.
At six a single entry of absolute value two would force
a line. At eight all diagonal entries of $Q$ are even by
the four-square partitions of eight and its divisors.
If eight is the missing row its entries on the fixed
columns are again even. Indeed for a missing $i$,
\eqref{eq:wspaces} by pairing with $S I(Y)$ gives
\[
 2[Fw^-:Y]=d_Y+i(Y^*)-\chi_A(Y^*)-\chi_B(Y^*) .
\]
In particular $i$ is rational and congruent to dimension at
two. These observations and the norm prove the table.

Consequently $5,6,8$ cannot be the first three
entries with these multiplicities. The first two rows
would have, after choices of signs and order at the
four fixed positions, the forms
\[
           (1,0,0,0,1),\qquad(0,1,1,0,-1).
\]
Indeed the last entries are opposite by the bracket
$-2$, and the supports off the last entry are disjoint.
The eight-row would need last entry opposite to both.
A repeated eight after $5,6$ exceeds the available mass.

\subsection{The last positive codegree}
Write $f\le h\le j\le k\le l$ for the five codegrees and set
\[
        G=D/\operatorname{lcm}(2,f,h,j,k),\qquad
        H=(D+l)/G^2 .
\]
When $l$ is single there is a positive integral vector $K$
satisfying
\begin{equation}\label{eq:Klast}
  K=(d-R_l)/G,\quad \langle K,K\rangle=H,\quad
    \langle K,R_s\rangle=0\quad(s\ne l).
\end{equation}
Indeed the weighted sum of all rows vanishes off the unit
and $g$, so $d+(D/l)R_l$ is divisible by $G$, also in the
presence of repeated rows by summing over them. Moreover
$D/l\equiv-1\bmod G$. Equality with dimension at any nonline
would produce a proper nonpointed subcategory, proving
positivity. Thus $H\ge6$, and $H\ge9$ at $f=5$ since some
fixed coordinate is twice the last coordinate.

\subsection{A finite character calculation}\label{sec:integralcalc}
We give one calculation for both cases of the lift
and the perfect case in Section~\ref{sec:perfect}.
It is reproduced in \rankfile{checks/integral.py}{\texttt{integral.py}}. The inputs for
the three applications are
\[
\begin{array}{l|r|r|r|r|r|cc}
 &\#f_i&1/D+\sum 1/f_i&f_i\ge &D\ge &D\in&
                 \#5\le&\#7\le\\ \hline
\text{no lift}&5&1/2&5&5400&4\Z&1&2\\
\text{lift}&5&1/2&6&10800&4\Z&0&1\\
\text{perfect}&7&1&4&5400&2\Z&1&2
\end{array}
\]
For the second and third applications the input bounds
are justified in their respective proofs. Every $f_i$
is a proper divisor of $D$. Write $x$ for the remaining
sum and $b$ for the number of slots before $D$. In
increasing order the next entry $v$ satisfies
\[
         1<xv\le b+1/2,\qquad (x-1/D_{\min})v\le b.
\]
At $b=1$, writing $x=a/c$ in lowest terms gives
$l=(c+j)/a$, $D=cl/j$, $j\mid c$, $j<c$.

There are four common tests.
\begin{enumerate}
\item An occurring five or seven has valuation one
as a prime divisor of $D$.
\item Each $D/f_i$ has at least two distinct prime factors
by \cite[Corollary~7.2]{ENOW} in the relevant simple
center. In the lift case the dimension there is
$D/f_i$ or $D/(2f_i)$.
\item A prime $q\parallel D$ requires
$1+eD/f\equiv0\bmod q$ for some $q\mid f$ occurring at
least $e$ times. Indeed the Perron character in the original
order has exactly one other local field factor in its
block by Proposition~\ref{li:conductor}. Its $e$ characters have
the same codegree $f$ and the reciprocal sum is locally
integral. In the two-line case $q$ is odd so the negative
rows do not occur.
\item The square-free part of $D\prod f_i$ is supported
on primes dividing repeated codegrees other than four.
This follows from the order discriminant in
Proposition~\ref{li:conductor}. Any ramified character field has
degree greater than one, and the four-rows among
the $f_i$ are rational. In the two-line cases the
negative pair has codegrees $4,4$. The pair is
rational or has field $\Q(i)$ of absolute
discriminant four. Either contributes a square.
\end{enumerate}

In the two-line case keep the possible missing indices
from \eqref{eq:extraVW} and exclude the prefix $5,6,8$
when there is no lift. In all remaining lists $l$ is
single. Write $m_f$ for the multiplicity of $f<l$
and $S_f$ for the sum of its rows on the five nonline
positions. This sum is integral by Galois invariance.
For each positive $K$ in \eqref{eq:Klast} use
\[
 \langle S_f,S_h\rangle
    =[f=h]m_f f-2m_fm_h,\qquad
 \langle S_f,K\rangle=0,\qquad
 (1+D/l)d=(D/l)G K-\sum_{f<l}(D/f)S_f .
\]
The last identity follows by eliminating $R_l$ from
the unit trace. Enumerate each row sum by its squared
length, so at remaining length $b$ a coordinate of
weight $a$ lies between $\pm\lfloor\sqrt{b/a}\rfloor$.
Columns at fixed objects may be sorted lexicographically,
starting with $K$. Require integral $d$ of the stated
norm with four even entries at least four and one odd
entry at least three.

Without a lift impose the last-entry condition of
the short-row table for single fives, sixes and eights.
In particular at five some fixed coordinate of $K$
equals twice its last entry. If only the last row can
be missing, and $G$ is odd, then $K$ is even by
\eqref{eq:wspaces}. The counts are
\[
\begin{array}{l|rrrrr}
 &\text{lists}&\text{common tests}&\text{local tests}&
             (D,(f_i),K)&\text{completed sums}\\\hline
 \text{no lift}&1482&213&51&59&0\\
 \text{lift}&126&75&75&71&3
\end{array}
\]
Here the third column of counts includes the
missing-index and prefix tests in the first row.
This proves the assertion without a lift.

\begin{lemma}\label{lem:lone6}
In an integral commutative fusion ring where the sole
possible nonrational characters are a pair of codegree
six, these two are rational as well.
\end{lemma}
\begin{proof}
Otherwise the difference is $\sqrt{\delta}$ times
an integral vector for a quadratic discriminant
$\delta$. Its squared length twelve gives
$\delta=12,-4,-3$. Support on one column is
impossible by orthogonality to dimension. This
excludes twelve. For an imaginary pair the difference
is supported on dual pairs with opposite values,
so its squared length divided by $|\delta|$ is even.
This excludes $-4$. At $-3$ the vector has squared
length four, hence has an odd entry. The two characters
then have distinct dyadic reductions exchanged by
Frobenius. Neither can meet a rational character and
neither is an integral block by itself, a contradiction.
\end{proof}

\subsection{The quotient at a central lift}
Let $g$ now have a twist-one lift and let $\cA$ be the quotient.
Then $\FPdim\cA=D/2$. The involution fixes precisely the
unit and a simple $Z$ of dimension $p$, and exchanges four
pairs of dimensions $a_i$. All are integral and $\cA$ has no
other line. It is simple. Indeed there is no invariant proper
nonpointed subcategory by equivariantization. If $\cB$ is
a nontrivial proper subcategory, its intersection with its
translate is therefore trivial. Both have rank at least five.
The products of simples from the first with simples from the
second are simple and distinct by rigidity, giving at least
twenty-five simples in rank ten.

If $\cA$ is braided it is modular or the representation
category of a nonabelian simple group $L$
\cite[Corollary~5.4]{LPRinterp}. The modular case is impossible
by \cite[Corollary~B]{BDPrank}. In the group case, as in
Lemma~\ref{lem:freefive}, the tensor involution comes from an
outer automorphism of order two modulo inner automorphisms.
Form its inverse image $E$ in $\Aut(L)$. By Clifford theory
$E$ has six conjugacy classes inside $L$ and two outside, since
there are two invariant irreducibles on $L$ and four pairs.
More explicitly the class count on $L$ is the orbit count
on its irreducibles by equality of permutation traces,
and $E$ has eight irreducibles by cyclic extension.
The two outside centralizer orders are even and have
reciprocal sum $1/2$, so each is four. Either outside
centralizer is thus self-centralizing. By
\cite[Theorems~1--2]{Wong4}, since $E$ has no normal
odd-order subgroup and its derived group is nonabelian
simple of index two, $L=\mathrm{PSL}_2(q)$ for $q$ odd.
The number of classes $(q+5)/2$ would require $q=15$.
Here the class formula counts the identity, the two unipotent
classes and the nonidentity elements of the two tori of orders
$(q\pm1)/2$ up to inversion.

Thus $Z(\cA)$ is simple \cite[Theorem~5.1]{LPRinterp}
and $D\ge10800$ by \cite{BDP,ENOW}. The invariant ring
has the positive rows of $\cC$. On its complexification the
unit trace of $\cA$ has weights $2/f_i$ by forgetting.
As in Lemma~\ref{lem:fixedlift}, a positive row of codegree
$f_i$ comes either from two exchanged scalar characters of
codegree $f_i$, or from a fixed factor with codegree $f_i/2$.
An exchanged factor must be scalar since the invariants are
commutative. Every fixed matrix factor has size at most two.
We again use \cite[Theorem~5.15 and Corollary~6.16]{BDPrank},
now in $Z(\cA)$. There is no positive five. A positive four
would have to come from an exchanged pair. Its sum row
is rational so the unordered pair is Galois stable.
Let $s_j$ be the difference of the two values of a
downstairs character on the $j$th pair of simples. Then
$\sum_j|s_j|^2=4$ by the squared distance of the
characters. If integral the differences have the parities
of $x_j$, two odd, impossible modulo four. In a quadratic
field the absolute discriminant divides four, so all
sums are even, again impossible. A seven would give two
neutral denominator-seven labels downstairs, exhausting
the permitted two. Thus at most one seven occurs
and then $7\parallel D$. This proves all inputs in
the second row of Section~\ref{sec:integralcalc}.

Two \rankfile{checks/integral.py}{outputs} have $D=16536$ and codegrees $6,6,8,26,318$.
In both there is a unique simple $T$ of dimension forty.
At $T$ the six-rows sum to zero, while the eight- and
twenty-six-rows take values zero and one. The last value
is $40-53=-13$ by \eqref{eq:Klast}. The negative rows
vanish at $T$, so character inversion gives
\[
             [T^2:T]=\frac{40^3}{16536}+\frac1{26}
                         -\frac{13^3}{318}=-3 .
\]

The \rankfile{checks/integral.py}{last output}, in the order of the codegrees
$6,7,10,12,141$, is
\[
\begin{gathered}
 D=19740,\quad K=(1,1,1,2,1),\quad d=(56,44,42,90,49),\\
 (-1,-1,0,0,1),\quad (0,2,0,-1,0),\quad
 (1,-1,2,0,-1),\\
 (0,0,-2,2,-1),\qquad (9,-3,-5,-4,2).
\end{gathered}
\]
The second fixed simple $X_2$ is self-dual by its
dimension. Again the negative rows vanish there, giving
\[
 [PP^*:X_2]=\frac{49^2\cdot44}{19740}
                  -\frac16-\frac1{10}-\frac{12}{141}=5 .
\]
Thus $\nu_2(X_2)=1$ by \cite[Lemma~3.6]{R7}, and
$\nu_2(g)=1$ since $g$ fixes $X_2$. But the seven-row
in \eqref{eq:oddf} gives
$2+2\nu_2(X_2)-\nu_2(X_4)=1$, impossible.
This proves Proposition~\ref{prop:twoneeded}.%

\section{The integral rings with two transpositions}\label{sec:twos}
\begin{theorem}\label{thm:twos}
With the hypotheses of Section~\ref{sec:onepair} there are
exactly two rings. Both have dimension $72$. The subcategory
on $1,g,X,P,P'$ has the ring of $\Rep(S_4)$ with $d_X=2$
and $d_P=d_{P'}=3$. The other three simples $Y_i$,
$i\in\Z/3$, have dimension four. With $b=0$ or $1$ the rules are
\[
\begin{aligned}
       gY_i&=Y_i,& XY_i&=\sum_{j\ne i}Y_j,&
       P Y_i=P'Y_i&=\sum_jY_j,\\
       Y_iY_j&=B_{ij}+P+P'+\sum_{i+j+k\ne b}Y_k,&
       B_{ii}&=1+g,& B_{ij}&=X\quad(i\ne j).
\end{aligned}
\]
\end{theorem}

\subsection{The subcategory on twos}
By Proposition~\ref{prop:twoneeded} the number $t$ of
two-dimensional simples is positive. These simples together
with the lines form a subcategory. Indeed the product of
two such simples has squared norm at least two, by taking
the inner product of their two endomorphism objects.
No odd moving pair fits, and a four alone would have norm
one. Write $\cB_0$ for this subcategory. By \cite{R3,R4,R5,R6}
it has the representation ring of $D_{2s}$ with $s=2t+1$,
or for $t=4$ also that of $C_3^2\rtimes C_2$ with inversion.

We use a general fact about restriction to a commutative
subcategory $\cB$ of dimension $q$. Among our rows the
extensions of its dimension character have reciprocal sum
$1/q$, by restricting the unit trace. Their number equals
the number of connected components for the action of $\cB$
on simples. Indeed its regular element divided by $q$ acts
as the projection onto the dimension eigenspace, of rank
one on each component by positivity. In particular if the exterior is connected there is
just one non-Perron extension of codegree $l$, and
\begin{equation}\label{eq:conn}
     D=q(1+k),\qquad l=q+q/k,\qquad k\mid q .
\end{equation}

We also use the following two observations about small
subcategories. A nonpointed subcategory missing $g$ would
use at least five places by \cite{R2,R3,R4}, disjoint from its translate.
A proper nonpointed subcategory containing $g$ has rank at
most six, by corank one. Apart from the subcategories on
twos, \cite{R3,R4,R5,R6} allow precisely the two rank-five rings on the dimensions of $S_4$,
and those of
$\mathcal C(A_5,S_3)$ and $\mathcal C(A_5,D_{10})$.
In the rank-five cases and the first rank-six one, the sole two $X$ has $X^2=1+g+X$
and $XP=P+P'$ on the threes. In the last the two twos
generate the ring of $D_{10}$ and the moving pair consists
of fives.

\paragraph{Four twos.}
Here $s=9$. Each two acts by $P+P'$ on $P$, by dimension
and invariance under $g$. Thus
$p^2=9+2cp$ by reciprocity in $PP^*$ and the negative
multiplication. Hence $p=3$ or nine, with three giving a
grading. At nine $D=180$. The additional character equal
to dimension on $\cB_0$ takes value $-1$ on the pair, so
its codegree is twenty. Its induction label of dimension nine
generates a Tannakian category as in Lemma~\ref{lem:twotrans},
since it lies over $\cB_0$. Every other induction label
apart from the unit has dimension above $\sqrt{180}$,
since the four other positive rows have codegree nine
by the two generalized dihedral tables.
Thus we have a faithful doubly transitive action on ten
points, of order dividing $180$. Its point stabilizer has
order nine or eighteen, with representation category in
$\cB_0$, hence eighteen. This is impossible. Indeed the
Sylow five count is one or six or thirty-six. A normal
subgroup of order five cannot be transitive. In a doubly
transitive group of order $180$ a point stabilizer has
a normal Sylow three of order nine. The Sylow three is regular on the other nine points
because a pair stabilizer has order two. Thus the ten Sylow
three-subgroups intersect trivially in pairs. Counting their
eighty nonidentity elements excludes thirty-six Sylow fives.
The conjugation action on six Sylow fives is faithful. Indeed
a nontrivial kernel must be transitive on ten points and
divide thirty. It contains all twenty-four elements of order
five. This leaves order thirty, but then its ten point
stabilizers already account for twenty more elements.
An embedding in $S_6$ of index four is impossible by
simplicity of $A_6$.

\subsection{A permutation bound}
We isolate a step used for several subcategories below.
If $U(\cC)=1$, a central lift of $g$ is unique and has order
two. It has twist one in our setting whenever the least
positive non-Perron codegree is at least five, or is three
with the others at least seven. Indeed a lift of twist minus
one would occur in $w^-$. In \eqref{eq:wspaces} one has
$u=0$, since for $u=1$ the two omissions would be in the
principal block and have codegrees at least eight by the
valuation-one argument there. The extra term would be a
twist-one lift. At $u=0$ a twist-minus-one lift was excluded.

\begin{lemma}\label{lem:permupper}
Suppose every proper subcategory lies in a subcategory
$\cB$ of dimension $q$, and every nontrivial subcategory
of $\cB$ contains $g$. Assume there exists a nontrivial
central subcategory forgetting into $\cB$. Suppose also
that each induction label with forgetful image in $\cB$
has character equal to dimension on $\cB$. If $g$ has
no central lift, there is a faithful transitive action of
a finite group $L$ on $m$ points, with stabilizer $H$, such
that
\[
 \Rep H\subseteq\cB,\qquad
      D/q\le m\le1+r|H| ,
\]
where $r$ is the number of exterior components for $\cB$.
\end{lemma}
\begin{proof}
Forgetting on the given central subcategory cannot be fully
faithful, since its image would supply a lift. Thus some
nonunit induction label lies in it. The hypothesis and
saturation of $S$ show this label generates a Tannakian
subcategory. In the action of Lemma~\ref{lem:twotrans}
it is a faithful constituent of the permutation
representation, so the action is faithful. Every constituent
is an induction label, with multiplicity one. The rank of
the action is at most $1+r$ by the dimension eigenspace.
The diagonal subcategory has dimension $D/m$, contains
$\Rep H$ and is proper. The upper bound follows by summing
the lengths of the $H$-orbits.
\end{proof}

Here is a criterion for the existence hypothesis. If
$Z(\cC)$ is not simple, one can take a nontrivial
subcategory of dimension at most $D$ by using centralizers.
Unless $g$ lifts, it has proper forgetful image, since
dominance would supply a braiding. To check the hypothesis on
induction labels note the useful bound
\begin{equation}\label{eq:overB}
         F A_i\in\cB\quad\Longrightarrow\quad
                   D/f_i\le q\sqrt{r+1}.
\end{equation}
Indeed $S_{i,j}=d_{A_i}/f_j$ at all $r+1$ extensions of
dimension on $\cB$. Their reciprocal sum is $1/q$.
Use the unit norm and Cauchy--Schwarz.

\subsection{The central labels at three}
We prove a statement also applicable to either rank-five
ring on the dimensions of $S_4$. Assume there is exactly one
two $X$ and
\begin{equation}\label{eq:Sthreeiso}
        XP=P+P',\qquad XY=2Y
\end{equation}
for each other fixed object $Y$. Assume $P$ is the only
moving pair besides the lines. In rank eight
$6\mid d_Y^2$ by Lemma~\ref{lem:fullaverage}, so $6\mid d_Y$.
There is a character taking value $-1$ on $X$ and zero
outside $1,g,X$, with codegree three. Thus $3\mid D$ and
$3\mid p$ in both ranks. Put $N=D/3$, so $N\equiv2\bmod3$.

Write $R$ for this induction label. In this paragraph $v,w$
refer to either rank. We claim that
\begin{equation}\label{eq:beta3}
       3S e_R=v+w-I(X)
        =e_1+2e_R+e_V-e_T-e_{U_1}-e_{U_2}
\end{equation}
for distinct labels, with $V,T$ of twist one and
$d_T=d_V+1$, and $U_1,U_2$ of dimension $N$ with twists the
two primitive cube roots. First the column $\beta=3S e_R$
is integral with squared norm nine, supported on twists
of three-power order by Corollary~\ref{li:support}. We shall
also use $\beta_Z\equiv d_Z\bmod3$. Indeed the ordinary dimension
character and the displayed character agree modulo three on
the basis, so their values agree on $[FZ]$ by
Lemma~\ref{li:induction}. The column is
supported in the principal residue block of the center at
three: the complementary local factors fix $e_R$, so
$S e_R=S_3 e_R$ for the local Weyl operator, and we use
Corollary~\ref{cor:localgraph}. Thus every nonzero coordinate belongs
to that block.

We have $\beta_1=1$, $\beta_R=-1$ or two.
By $STS$, $\sum\theta_Z\beta_Z^2=3\beta_R$. If
$\beta_R=-1$, Galois averaging bounds the sum below by
$x-(9-x)/2$ for twist-one squared mass $x\ge2$, impossible.
Thus $\beta_R=2$. We obtain directly from the vacuum and
twist-weighted vacuum pairings
\[
              \sum d_Z\beta_Z=0,\qquad
              \sum d_Z\theta_Z\beta_Z=D .
\]
There are four squares left. Off twist one all nonzero
coefficients are negative, since $w$ has only signs as
twists. These terms are necessary by the two vacuum
pairings. In particular the four remaining squares are
four signs: one term of size two would force its twist
to be real and hence one. A conjugacy class of primitive
$3^a$-roots, $a>1$, in the rational weighted twist sum
can occur with just three terms, forming a multiple of
$1+\zeta_3+\zeta_3^2$ at a common higher phase. More
explicitly expand over $\Q(\zeta_{3^{a-1}})$ and apply
the same argument to each residue of the exponent. For
$\sum\theta_Z\beta_Z^2=6$ such a packet requires exactly
one additional twist-one term. Its three dimensions must
be equal by the second vacuum pairing and then the extra
twist-one term has signed dimension $N-1$. This cannot
divide $3N$ since $N\ge8$. It follows that there are two
further twist-one terms and one of each primitive cubic
twist. The vacuum identities give \eqref{eq:beta3},
including the dimension claims.

We have $(\beta,v)=3$, so $V,T$ occur either both on $v$
or both off $v$. All the induction labels outside
$1,R,V,T$ have codegree prime to three, by the congruence
and $3\parallel D$. When $g$ lifts at twist one, the lift
is $V$ by the formula for $\beta$. In this case $FT=X$:
the label has dimension two, is off $v$ and has coefficient
$-1$ in $v+w-I(X)$.

In rank five the other codegrees are $4,4,8$, so $V,T$
are off $v$. We have $w_R=1$, for example by adding the
two columns at the negative labels as in Section~\ref{sec:onepair}:
their entries at $R$ vanish since multiplication by both
three and four gives algebraic integers, and the resulting
integral $S$-entry has all conjugates of modulus below one.
Equivalently use the formula $v-w=2 S n_-$ at $R$ and
the coprime divisibilities. Thus $d_V\le12-8=4$ by the
twist-one mass of $w$. As $d_V\equiv1\bmod3$ and $d_V+1$
divides $24$, we obtain $d_V=1$.

In either rank, whenever $d_V=1$, $V$ is the lift of $g$
and $FT=X$. In fact these labels generate a central copy
of $\Rep(S_3)$ mapping fully faithfully onto $\cB_0$.
To see this, the only label over $X$ alone is $T$.
A second one would have coefficient $-1$ in $\beta$ and
dimension two, contrary to \eqref{eq:beta3}. Thus $T$ is
self-dual and $VT=T$. The product $T^2$ contains $1,V$,
and what remains forgets to $X$, giving $T^2=1+V+T$.
All twists are one.

\begin{lemma}\label{lem:S4fiber}
For either rank-five ring on the dimensions of $S_4$, if
a simple $Y$ is a singleton component of the bimodule
action, the dual category of its one-object right module
has more than four lines.
\end{lemma}
\begin{proof}
By the preceding calculation the rank-five category is an
$S_3$-equivariantization of a pointed category of order four.
The three nonunit lines form one orbit, with stabilizer of
order two, by the two threes and their sign action. Thus the
group is the Klein group and the action on it is faithful.
By crossed product duality the category is Morita equivalent
to $\Vec_{S_4}^{\omega}$. The dual at the specified module
therefore has the form $\mathcal C(S_4,\omega,K,\psi)$
\cite{OstrikDouble,EGNO}. Here $K$ has order four and acts
regularly on four letters. Indeed the module for the
equivariantization corresponds to a module for the crossed
product, i.e.\ a module for the pointed category of order
four with compatible $S_3$-action. Its equivariantization has
one simple. The $S_3$-action on the simple classes is transitive
with a stabilizer admitting a projective representation category
of rank one. Its order must be a square, hence one. This gives
a transitive $S_4$-set of size six on which $S_3$ acts freely,
as asserted.

For cyclic $K$ the normalizer has order eight, supplying
eight lines because the multipliers are trivial in cohomology.
For the regular Klein group the normalizer is all of $S_4$.
At least three normalizing cosets have trivial multiplier
class. Indeed transport of the one-object module over $K$
acts on its two possible equivalence classes, a torsor under
$H^2(K,\C^\times)$ of size two. The stabilizer in $S_4$
has index at most two and contains $K$. Each such coset
contributes four lines.
\end{proof}

\begin{lemma}\label{lem:singlarge}
Suppose $\cB$ has one of the two rings of dimension $24$
or one of the two rings of dimension $60$ above. Suppose
all exterior components for $\cB$ are singletons and all
proper subcategories lie in $\cB$. If a nontrivial central
subcategory forgets into $\cB$, then $g$ lifts.
\end{lemma}
\begin{proof}
Put $q=\dim\cB$. By Lemma~\ref{lem:fullaverage}, $q\mid d_Y^2$
for each exterior simple, so $q/2\mid d_Y$. At $q=24$ we
actually have $24\mid d_Y$. For if $d_Y=12a$ with $a$ odd,
the unit in Lemma~\ref{lem:fullaverage} gives
$24/e\equiv6\bmod12$, so the image has dimension four.
Take a line outside that image by Lemma~\ref{lem:S4fiber}
and apply the same congruence with zero contribution.

Consequently $D/q\ge73$ at $24$ and $D/q\ge31$ at $60$.
The nondimension characters of $\cB$ extend by zero on the
exterior. At $24$ their codegrees are $8,4,4,3$ in
both tables. At $60$ their maximum is $12$ or $15$
by Section~\ref{sec:smallneutral}. This checks
\eqref{eq:overB} in the required direction, since
$73/8>2$ and $31/15>\sqrt3$. Each nontrivial subcategory
contains $g$ by the lower ranks. If there is no lift,
Lemma~\ref{lem:permupper} at $24$ forces $m=73$, $|H|=24$.
The Sylow $73$-subgroup is normal and regular, so $H$
embeds into its cyclic automorphism group, impossible.

At $60$, $r=2$ so $|H|\ge15$, forcing $\Rep H=\cB$ by
the subcategory lists. Neither table is a group character
ring. Indeed the quotient of order six or ten would have
kernel of order ten or six respectively. In the first
case a group of order ten is cyclic or dihedral. Its
automorphism group has order prime to three. Thus an
irreducible of the kernel has orbit of size one or two,
with projective degree at most two or one respectively
on the stabilizer in $S_3$. As the kernel degrees are at
most two this excludes a six. In the second case, orbits
on the kernel irreducibles have size one or two since
neither group of order six has an automorphism of order
five. The stabilizer in $D_{10}$ has order ten or five.
None of the possible degrees in Clifford theory is five.
\end{proof}

\subsection{Two or three twos}
For $t=2,3$ each two acts on every exterior fixed simple
$Y$ by $2Y$, and on $P$ by $P+P'$. Indeed on the positive
part of the exterior only $5-t$ dimensions are available.
Nondimension positive eigencharacters of $\cB_0$ would occur
in rationally complete sets of $t$ by the odd prime dihedral
table. The only possibility is $t=2$ with the whole exterior
connected. The regular projection times ten then has two
even diagonal entries at the two fixed simples and two equal
odd entries at the pair. These follow directly from the
regular element $1+g+2X_1+2X_2$. Ratios of diagonals are
rational squares, so the even entries are multiples of four.
They are both four, the odd ones both one by the trace.
This gives fixed dimensions $2p,2p$, contrary to
\eqref{eq:conn} since $p^2\nmid10$.

Thus $d_Y=2s u_Y$ by Lemma~\ref{lem:fullaverage},
$p=s v$ by $2s\mid D$, and $v$ is odd. In particular
\[
            D=2s\bigl(1+s(2\sum u_Y^2+v^2)\bigr).
\]
The $t$ nondimension positive dihedral rows extend by zero,
giving $t$ labels of denominator $s$. This excludes a
simple center by \cite[Corollary~6.16]{BDPrank}.

If the rank-six subcategory of dimension $60$ occurs here,
then $t=2$ and $p=5$. The following argument excludes
a connected exterior action for both rank-six rings at $60$. Write $Y,Z$ for the two exterior
objects. They are fixed. In the case $t=2$ the moving five
has eigenvalues $5,-1$ on this component by
Section~\ref{sec:smallneutral}. Its matrix plus the identity is six
times the dimension projection. The diagonal entries are
positive integers $i,6-i$ with $i(6-i)$ square, forcing
equal dimensions. For $t=1$ the two acts by two on both
objects by the rank-one calculation at dimension six
in Section~\ref{sec:twolines}: two fixed simples alone
cannot be coupled since their diagonal ratio would be two.
In this case the moving three has eigenvalues $3,-2$
or $3,1$ on the connected exterior, by the other table
at $60$. The first choice requires nonnegative integral
diagonals of sum one and off-diagonal square six.
The second gives equal dimensions as before.
Write $d_Y=d_Z=d$. Then $30\mid d$ by $60\mid 2d^2$.
By \eqref{eq:conn} we have $D=1860,d=30$. The label of
dimension thirty for the unique other extension of dimension
on $\cB$ forgets into $\cB$, since it contains the unit
and the exterior dimensions are both thirty. By saturation
of $S$ it generates a Tannakian subcategory. Now
\eqref{eq:diagonalbound} forces the full diagonal of
dimension $60$ and the action of degree $31$ excluded in
Section~\ref{sec:twolines}. For two
singletons use Lemma~\ref{lem:singlarge}, giving a lift.

If there is no such rank-six subcategory use
Lemma~\ref{lem:permupper} at $\cB_0$. The excluded rows
have codegrees at most $s$, so \eqref{eq:overB} applies.
Without a lift it gives
\[
       (s,D/(2s),|H|)=(5,26,10)\quad\text{or}\quad(7,22,14),
\]
since $r=5-t$ and $\Rep H$ lies in the prime dihedral
subcategory. In each case the diagonal equals $\cB_0$,
so $m=26$ or $22$. The Sylow subgroup of order $13$
or $11$ is normal by the group order $260$ or $308$.
It acts freely, and on the orbit of the base point $H$
acts through a cyclic quotient of order at most two.
This alone gives more than $1+r$ stabilizer orbits.

\paragraph{The two successive quotients.}
The lift is Tannakian as above. In the $C_2$-quotient the
dihedral subcategory gives precisely $s$ lines. Each exterior
simple is fixed by all these lines on both sides. Indeed
the sums of inverse pairs of lines act as twice the identity
on each exterior orbit sum, so a group of odd prime order
must fix both members individually. The dimensions are $sv$
and two copies of $su_Y$ for each fixed $Y$. The grading
is trivial. The neutral part contains the lines, so its
dimension is $s\bmod s^2$, whereas any other component
would have dimension divisible by $s^2$.
By Lemma~\ref{lem:fixedlift} we can take a further quotient
$\cD$ by the lines. It has dimension $n=D/(2s)$ and
rank $26$ or $22$ respectively. We have a cyclic action
of order $s$ free off the unit, with one orbit of dimension
$v$ per member and two of dimension $u_Y$ per member for
each $Y$. The original involution inverts the lines and
descends as in Lemma~\ref{lem:fp13}. It interchanges
the two orbits coming from each $Y$ and preserves the
$v$-orbit.

A proper subcategory stable under these symmetries pulls
back by equivariantization to a proper subcategory containing
$\cB_0$. In particular the group of lines downstairs is
trivial. Otherwise the only proper enlargement would be
the one at $60$, giving six lines and an automorphism
of order five. Nor can $\cD$ be pointed: neither group
of order $26$ has an automorphism of order five (use the
characteristic Sylow $13$), and at order $22$ the same
argument excludes seven.

The category $\cD$ is simple. Two distinct minimal nontrivial
subcategories have trivial intersection, so the products
of their simples in that order are pairwise distinct simples.
At rank $22$ this is impossible. At rank $26$ they would
both have the rank-five ring of $A_5$. There cannot be a
third such subcategory, since there is only one position
left after the products and a third would require two new
threes. Thus the cyclic group of order five would preserve
each of the two, impossible since it acts freely on the
four nonunit classes. A unique minimal subcategory is stable.
If proper, it would lift to the enlargement of dimension
$60$ over the base of dimension ten. It would then have
dimension six downstairs, and at least five nonunit
simples by the free action. These would all have to be
lines, contrary to the preceding paragraph.

As in Lemma~\ref{lem:perfectthree}, the group and modular
cases are impossible by Thompson's theorem and the rank
bound \cite[Corollary~B]{BDPrank}. For the group case $n\equiv1\bmod s$
allows an automorphism of order $s$ with the specified
permutation, as in Lemma~\ref{lem:freefive}. Thus
$Z(\cD)$ is simple, $n\ge5400$ and $n$ has at least four
prime divisors or exactly three all of valuation at least
two.

For clarity we give the small divisions. The remaining
positive codegrees $l_i$ of $\cC$ besides $D$ number
$4-t$. They satisfy
\[
                 \sum 1/l_i+1/D=1/(2s),
           \qquad D\equiv 2s\bmod 2s^2 .
\]
For two entries at $s=7$, the larger is obtained by the
last-slot formula of Section~\ref{sec:onepair}, taking
the smaller between $15$ and $35$. The largest dimension
is $22260$, too small. At $s=5$ write $h,j,l$ for the
entries. Restrict the positive character table to rows
of dimension on $\cB_0$. Its column weights are $10,1,1,2$
with the first column recording the common restriction.
Thus $20Dhjl$ is square away from primes dividing repeated
entries. Use the same divisions with lower bound $54000$,
retaining divisibility by $4,h,j,l$. The counts are
\[
\begin{array}{c|rrrrrr}
 h&11&12&13&14&16&17\\\hline
 \#&10&15&5&3&10&1
\end{array}
\]
and there is no repetition within a triple.

Consequently the ring of $\cD$ is commutative. Indeed on
its complex algebra the order-five action has trace one.
On any invariant matrix factor the trace is the squared
absolute trace of an implementing unitary. Besides the
Perron row such a factor would therefore have size at
least five, using vanishing of a sum of fifth roots.
It would use all $25$ remaining places, impossible by
$1/n+5/b=1$ for an integral codegree $b$.
Thus the remaining factors are either five orbits of
scalars or one orbit of size-two factors and one orbit of
scalars. In the latter case the order-five invariants have
a matrix factor on which the involution must act with two
distinct eigenvalues, by commutativity of the final
invariants. Its two diagonal characters have equal trace
weights, giving a repeated entry among $h,j,l$. Here the
trace on the final invariants is obtained by multiplying
the upstairs weights by ten, by adding all coefficients
of the dihedral regular subcategory with their dimensions.

Lemma~\ref{lem:deckprime} now requires $p\equiv1\bmod5$
when $p\parallel n$. Of the preceding divisions this leaves
\[
  (h,j,l)=(11,128,784),\quad
              (16,27,2161),(16,27,2164),(16,27,2169),(16,27,2196).
\]
In the first $n=2^6\cdot7^2\cdot11$. In the others
$n=2^3\cdot3^3\cdot p$ with $p=2161,541,241,61$
respectively. This contradicts the condition on the number
of prime divisors. This finishes $t\ge2$.

\subsection{The three possible actions of a single two}
Now $t=1$ and $X^2=1+g+X$. On a connected exterior
component the matrix $I+M_g+2M_X$ has rank one and trace
six. A component of fixed objects has size one or three.
For two the two even diagonal entries would be $2,4$ with
nonsquare ratio. For three the dimensions are equal and
$M_X$ has ones precisely off the diagonal. A component
containing $P,P'$ can include at most one fixed object.
Two would require diagonal entries $1,1,2,2$. With one
fixed $W$ the diagonals are $1,1,4$ and
\[
        d_W=2p,\qquad XP=W,\qquad XW=P+P'+W .
\]

\paragraph{Coupling to the moving pair.}
Write $6u,6v$ for the two remaining dimensions, divisible
by six by Lemma~\ref{lem:fullaverage}. There are two
positive rows with $x=-1$, where $x$ is the value at $X$.
Their entries on $W,P$ are $-t,t$ respectively, and they
vanish on the two remaining simples. Their reciprocal sum
is $1/3$. Since their squared lengths are $3+3|t|^2$,
the alternatives are $4,12$ and $6,6$. A single four
would be rational, so the latter holds. The three other
positive non-Perron rows have entries $2t,t$ on $W,P$.
With entries $z,w$ on the two singletons and codegree $b$
they satisfy
\begin{equation}\label{eq:coupleX}
 |z|^2+|w|^2+6|t|^2=b-6,\quad
 uz+vw+pt=-1,\quad D=6+36(u^2+v^2)+6p^2.
\end{equation}
The reduced rows have mutual bracket $-6$.

The least remaining codegree is at least nine. At seven
the norm-one entry contradicts \eqref{eq:oddf}. At eight
the two odd fixed entries contradict the four-differences
test in Section~\ref{sec:onepair}. Here are the details
needed to apply it. For $u$ in \eqref{eq:wspaces} equal
to one, the principal-block omissions have codegree at
least eight, giving a twist-one lift. Such a lift forces
$u=0$, since tensoring by it takes negative induction
labels to twist minus one by balancing. At $u=0$ an eight
cannot be doubled by \eqref{eq:doublew}. If it is omitted
in that formula, a six must be doubled, leaving another
six and one further entry with reciprocal sum $1/6$,
impossible. An ordinary omission would give even fixed
entries. This leaves multiplicity one and hence the test
on $Q$.

Write $h\le j\le l$ for the three remaining codegrees.
They have reciprocal sum $1/6-1/D$, and $12\mid D$.
The determinant test uses $36Dhjl$ and the reduced weights
$6,1,1,6$. If $j<l$ use \eqref{eq:Klast} on $(6u,6v,p)$,
with $G=D/\operatorname{lcm}(6,h,j)$ and $H\ge8$. Indeed
any equality at the last row would give a larger proper
subcategory containing $X$, impossible by the tables above.
The divisions give
\[
\begin{array}{r|l}
 h&D\\\hline
 9&6840,3780,1080,504,216,180\\
 10&2640,540,180,2640,2340,120\\
 11&8580\\
 12&360,192,480,72,300,156,108,84,60\\
 15,16&120,48
\end{array}
\]
At nine or ten the least codegree $h$ is single, and
the first equation of \eqref{eq:coupleX} is impossible
in rational entries satisfying the second. The lines $h\ge12$ are
excluded by the last equation with $p\ge3$ odd and
$6u,6v,2p$ divisors of $D$, using \cite{BDP,ENOW}.
At $8580$ we have $h,j,l=11,20,39$. The eleven-row has
absolute entries $1,2,0$ and the twenty-row must have
last entry of modulus one since otherwise the last
character agrees with dimension on $P$. Its other two
entries are of modulus two. The two linear equations and
the dimension now give, up to order,
\[
        (6u,6v,p)=(78,42,11),\qquad
        (z,w,t)=(1,-2,0),\ (-2,2,1),\ (0,3,-2).
\]
Here $PP^*$ contains both singletons once by inversion.
Both signs are positive, contradicting \eqref{eq:oddf}
at eleven.

\paragraph{No coupling.}
Assume \eqref{eq:Sthreeiso} and write $6u_j$ for the three
fixed dimensions outside $\cB_0$, $p=3v'$. We first handle
the possible action on the three fixed objects by a
subcategory $\cB$ on the dimensions of $S_4$. On these
objects $P$ and $P'$ act by the same symmetric matrix.
Its eigenvalues are $3,-1$, so on each component it is
four times the dimension projection minus the identity.
On three connected objects the diagonal entries of
the projection times four would be $1,1,2$, impossible.
On two they are $2,2$, so a coupled pair has equal
dimensions $6a$. Write $12b$ for the dimension of the
remaining singleton, divisible by twelve by
Lemma~\ref{lem:fullaverage}.

There are two extensions of the row with $P$-value $-1$,
and the two nondimension rows equal to dimension on $\cB$
have codegrees $h,l$. They satisfy
\[
 1/h+1/l+1/D=1/24,\qquad D=24+72(a^2+2b^2).
\]
Their entries on the three objects are $y,y,z$ with
$2|y|^2+|z|^2=h-24$, $ay+bz=-2$ at $h$. For $h<l$ these are the $h=8$ two-row divisions of
Section~\ref{sec:twolines} (with $j$ there now $h$ here),
since the determinant with column weights $24,2,1$
requires $48Dhl$ to be square.
At $h=l$ the possible dimensions before the determinant
test are $1176,600,312,168$.
The preceding square equation and divisibility of $6a,12b$
into $D$ leave none. For $h<l$ neither entry at $h$
vanishes: otherwise the last row would give a proper
subcategory of rank six or seven containing $\cB$, impossible.
Hence $h=30,41,42,48$ by the two-square equation. Whenever
one of these is divisible by three the other must be also,
and $|D/h-D/l|=1$, by \eqref{eq:beta3}. The pair $(48,51)$
at $816$ passes this test, but $a^2+2b^2=11$ forces
$(a,b)=(3,1)$ and $18\nmid816$. This leaves
$(41,58)$ at $28536$ and $(48,60)$ at $240$.
At $41$ we get $(a,b)=(14,10)$ and $(y,z)=(2,-3)$.
The two extensions over $-1$ have reciprocal sum $1/8$,
so their codegrees are $9,72$ or $10,40$ or $12,24$ or
$16,16$. The multiples of three again fail \eqref{eq:beta3}.
Thus the forty-one row is single. Its indicator equation
uses the two threes. If they are self-dual both have positive
sign by their common endomorphism object. In fact this
subcategory has the untwisted ring, as proved below, so
the partial contribution from $\cB$ is ten and the remaining
absolute contribution at most seven, impossible.

At $240$ we have $(a,b)=(1,1)$ and exterior dimensions
$6,6,12$. The labels of degrees five and four thus forget
into $\cB$. Their characters agree with dimension there, so
by saturation of $S$ they generate a Tannakian $\Rep L$.
By \eqref{eq:diagonalbound} the diagonal has dimension
at least $\sqrt{40}>6$ and at most $240/(1+5+4)=24$.
It is therefore all of $\cB$ by the argument there, and
the two labels and the unit exhaust the permutation
representation. The rank-three action
with exterior dimensions $6,6,12$ is now excluded by the
subdegree and corner argument at $240$ in
Section~\ref{sec:twolines}.

\paragraph{A test for self-duality of the threes.}
We give the justification just used, which will apply also
to the triangle below. A rank-five subcategory $\cB$ in
question is $(\Vec_{C_2^2}^{\omega})^{S_3}$ as shown in
Lemma~\ref{lem:S4fiber}. Suppose it has either a singleton
module or a module restricting to the triangle for the
central $\Rep S_3$. The corresponding module downstairs
has respectively six or two simple classes permuted
transitively by $S_3$. Indeed the restriction to $\Rep S_3$
is the representation category of the point stabilizer
with its multiplier, by the equivariant orbit formula.
For the triangle this subgroup has order three, since
the regular $S_3$-module has a pair interchanged by sign.
The Klein group acts on this set with all orbits of
the same size, at most two. Some nonunit line therefore
fixes a simple and by conjugation the same is true for
every nonunit line. Hence $\omega$ is trivial on all
cyclic subgroups and thus trivial. For instance
$H^3(C_2^2,\C^\times)=H^4(BC_2^2,\Z)$ has basis the two
squares and the product of degree-two generators, detected
by the three restrictions.

Take a transposition of the coordinates of $C_2^2$ and
write $a=(1,1)$ for its fixed nonzero line. Its tensorator
is, after a cochain change, either trivial or
$\psi(x,y)=(-1)^{x_1y_2}$ by the commutator classification.
In the second case a coherence for its square is
$\eta(x)=(-1)^{x_1x_2}$, since its coboundary is
$\psi(x,y)\psi(tx,ty)$, with $t$ the transposition.
In the first use $\eta=1$. Any other choice differs by
a $t$-invariant character and hence agrees at $a$.
On the tensor square of either equivariant line over $a$
the action on the unit is $\eta(a)/\psi(a,a)=1$.
Thus each three is self-dual. This proves the assertion
also for a singleton without assuming that the
equivariantization is symmetric.

\subsection{The quotient by the central \texorpdfstring{$S_3$}{S3}}
Continue with \eqref{eq:Sthreeiso}. For a larger proper
subcategory, only the singleton actions at $24,60$ remain. If $g$ does not lift, consider $V,T$
of \eqref{eq:beta3}. They are in the same principal block
at three. Hence $S_{V,T}\ne0$ since the character at $V$
takes $T$ to $d_T\bmod3$. Their dimensions are coprime.
The quotient $D S_{V,T}/(d_V d_T)$ is an algebraic integer
by the two character formulas. All conjugates have absolute
value at most one by the fusion Perron bounds. Thus the
monodromy is scalar by equality in the trace bound. In
particular the subcategories generated by $VV^*$ and $TT^*$
centralize one another. Both are nontrivial, so one has
dimension at most $D$. As above its image must be proper.

If there is a larger proper subcategory, this contradicts
Lemma~\ref{lem:singlarge}. Otherwise apply Lemma~\ref{lem:permupper}
at $q=6$, $r=4$. Indeed $D\ge132$ and the only rows not
equal to dimension on $\cB_0$ have codegrees three or four,
so \eqref{eq:overB} suffices. This forces $|H|=6$ and
$m=D/6=22$, since $D=6+18(2\sum u_i^2+v'^2)$.
Here $H=S_3$. A normal Sylow eleven would give at least
six $H$-orbits as before. Twelve Sylow elevens leave just
twelve elements, including the identity. The number of
Sylow threes is then one or four, and one is excluded by
faithfulness since $H$ contains one. This leaves at most
three involutions, so every conjugate of $H$ contains the
same three and is $H$, again impossible.

Thus $g$ lifts, with twist one by the argument preceding
Lemma~\ref{lem:permupper}. At a three-row outside the
principal dyadic block the proof there only needs that
the other positive rows have codegree at least seven,
which follows from their value two at $X$ and their norm.
By \eqref{eq:beta3} we have the central $\Rep S_3$.
Its quotient $\cA$ has an $S_3$-action with the following
orbits:
\[
\begin{array}{c|c|c}
 \text{number}&\text{length}&\text{dimension per member}\\\hline
 1&1&1\\
 1&3&v'\\
 3&6&u_1,u_2,u_3
\end{array}
\]
Indeed restriction of the simple representations of $S_3$
to the stabilizers gives the action on each orbit's lifts.
All stabilizers have trivial Schur multiplier. An orbit
with order-three stabilizer would give the excluded triangle.
In particular $n=\FPdim\cA=D/6$ is prime to three,
the three-cycle acts freely off the unit and each
transposition fixes exactly two classes.

If there is a subcategory of dimension $60$, the lines
downstairs form a group of order ten. They consist of the
unit, the orbit giving the two threes, and the free orbit
giving the six. The other dimensions are multiples of
five. This is impossible since neither group of order ten
has an automorphism of order three.

\paragraph{Four lines downstairs.}
In the case of the rank-five subcategory, the lines of
$\cA$ form the Klein group. All other dimensions are
multiples of four by the proof of Lemma~\ref{lem:singlarge}.
Hence the lines fix all other simples on both sides by
taking dimensions in $YY^*$ and $Y^*Y$ modulo four.
The grading is trivial since its neutral part has dimension
four modulo sixteen and every other component would have
dimension zero modulo sixteen. If the ring were commutative,
Lemma~\ref{lem:kleinfixed} would already give a contradiction.

We give the argument with matrix factors allowed. By the
first part of the proof of Lemma~\ref{lem:kleinfixed} every
induction label except the three characters on the lines
contains the four lines on forgetting, each with its
induction multiplicity, apart from the vacuum. Consequently
the corresponding codegrees are odd, including for matrix
factors other than the Perron factor. Put $M=n/4$,
so $M=1+24\sum (u_i/4)^2$.

In the algebra of $\cA$ the four characters contributed
by the lines (including dimension) already account for
the permutation traces at transpositions and three-cycles.
Every further fixed matrix factor has trace zero for the
corresponding action, since the trace of conjugation is
the absolute square of the trace of an implementing
unitary. A factor fixed by a three-cycle has size a
multiple of three by vanishing of that trace. Its size
is at most four from the remaining dimension eighteen.
It cannot be fixed by all of $S_3$, by the analogous
parity at a transposition. An orbit of two size-three
factors would give three invariant characters of weight
$2/b$ for their codegree $b$, since the implementing
matrix has three distinct eigenvalues. But every invariant
character weight is $6/f$ for a positive row of $\cC$
equal to dimension on $\cB_0$, by the unit trace. No such
non-Perron $f$ is divisible by three, by \eqref{eq:beta3}
and the lift. Thus these factors are excluded.

The only noncommutative option left consists of a
three-orbit of size-two factors of codegree $b$ and a
free orbit of six scalar factors of codegree $c$. Here
a fixed scalar at a transposition would give excess trace,
and moved factors with trivial stabilizer must be scalar
by commutativity of the invariants. Thus
\[
                  1/M+24/b+24/c=1,\qquad b,c\mid M .
\]
Indeed each is odd and divides $4M$. With $x=\min(b,c)$
and $M\ge73$ we have $24<x\le48M/(M-1)<49$.
For each odd $x$ in this range write $1-24/x=a/d$
in lowest terms. Then $y=\max(b,c)=(24d+j)/a$,
$j\mid d$, $M=dy/j$. Keeping $M\equiv1\bmod24$
and divisibility gives
\[
 \begin{aligned}
 (x,y,M)={}&(25,601,15025),(25,605,3025),(25,625,625),\\
           &(29,145,145),(35,77,385).
 \end{aligned}
\]
There is no sum of three positive squares equal to
$(385-1)/24=16$. Each remaining $M$ has at most
two prime divisors. But the quotient by the four
central lines of $\cA$ is of dimension $M$ and has a free
Klein action off the unit by the same first part of
Lemma~\ref{lem:kleinfixed}. By solvability
\cite{ENOW} there is a nontrivial group of lines. An
involution acting freely there acts by inversion: the
map $x\mapsto x^{-1}t(x)$ is bijective. Two distinct
involutions would therefore act identically, a contradiction.

\paragraph{The simple quotient.}
In the remaining case no proper subcategory strictly contains
$\cB_0$. The quotient has no proper nontrivial invariant
subcategory and is not pointed since no order-$22$ group
has an automorphism of order three. As before it is simple,
by the lower bound five on the rank of a nonpointed perfect
subcategory and $25>22$. Its center is simple by the same
argument using the free order-three action. Thus $n\ge5400$,
with the same condition on prime divisors as in the two-twos
case.

Write $h\le j\le k\le l$ for the four codegrees other than
three and $D$ among the positive rows. Their reciprocal sum
is $1/6-1/D$. The smallest cannot be seven, by the indicator
at $X$ as before. At eight the four-differences test rules
out two odd fixed entries. Indeed a lift gives $w=Vv$, so
all its multiplicities are at most one, and a missing eight
has even fixed entries. Thus $|R_8(P)|=1$ and the norm
forces equality $p=3$ by the bracket with dimension, giving
lines downstairs. Consequently $h\ge10$ since all four
entries are prime to three.

The $S_3$-invariants in the algebra downstairs are again
commutative. As above no other factor can be fixed by a
three-cycle. In detail, a size-three factor with full
stabilizer contributes an invariant character of weight
$a/b$, $a=1$ or two, where $b$ is its codegree, by the
multiplicity-free implementing representation of $S_3$.
Thus the corresponding upstairs codegree $6b/a$ would be
divisible by three. The orbit of two is excluded as before.
A transposition must then fix exactly one additional scalar
factor, since its trace is two including the Perron row.
A fixed size-two factor has distinct implementing eigenvalues
and contributes zero to the trace. Thus one distinguished
entry $i$ of $h,j,k,l$ is even and gives a triple of
scalar rows of codegree $i/2$ downstairs. The remaining
three entries give three free orbits of scalar rows, or
one such orbit and an equal pair $2b,2b$ from three
size-two factors of codegree $b$.

Here are the details of the divisions, using the same last
slot and determinant as for \eqref{eq:fivepos}. Start
at $1/6$ with four slots and $D\ge32400$, $D\equiv6\bmod18$,
$4\mid D$. Keep entries prime to three, divisors of $D$,
and take each possible even value of $i$, requiring the other
three entries to divide $n=D/6$ when treated as scalars.
For a matrix pair require only $b\mid n$ in those two
positions. A repeated fourteen cannot give a matrix pair
by \cite[Corollary~6.16]{BDPrank}. Unless there is a
remaining possible matrix pair require $p\equiv1\bmod3$
at $p\parallel n$ by Lemma~\ref{lem:deckprime}. Here are
the intermediate counts, counting equal choices of $i$
just once:
\[
\begin{array}{c|rrrrrr}
 h&10&11&13&14&16&17\\\hline
 \text{divisibility and determinant}&73&27&22&15&4&2\\
 \text{after the congruence}&10&2&3&3&2&1
\end{array}
\]
In the first line no extra case arises with $b\mid n$,
$2b\nmid n$. To shorten the divisions, for residual $x$
with $r$ entries left use $y\le r/(x-1/32400)$ whenever
the denominator is positive, in addition to $xy\le r+1/2$.
Keeping the prime divisor condition on $n$ leaves seven:
\[
\begin{array}{r|c|r}
D&(h,j,k,l)& i\\\hline
294000&(10,16,245,12250),(10,16,250,6125)&16\\
1806000&(10,16,250,6020)&16\\
180600&(10,25,40,602)&40\\
53592&(11,28,28,232),(14,22,22,232)&232\\
342888&(13,14,56,2198)&56
\end{array}
\]

At $294000$ a scalar row gives a simple central dimension
$n/l=4$ or $8$, contrary to \cite[Lemma~3.1]{BDPrank}. At $53592$ the first choice gives six
neutral labels with denominator eleven, more than the
largest proper divisor of ten. For the rest apply
\eqref{eq:Klast}, deleting the coordinate at $X$, with
weights $1,1,1,2$. Positivity holds since there is no
proper enlargement of $\cB_0$. We have $H=4,2$ at the
other $53592$ and at $180600$, both too small. At $1806000$
we have $H=20$ and $K=(1,1,4,1)$ or $(2,2,2,2)$ up to
permutation. Neither admits an integral vector of squared
length ten perpendicular to it, as needed for $16$.

At $342888$ we get $H=14$. Here is the whole short
calculation, up to permutations and simultaneous change
of sign:
\[
\begin{array}{c|c|c|c}
 K&R_{13}&R_{14}&R_{56}\\\hline
 (1,1,2,2)&(-2,0,-1,1)&(1,-1,2,-1)&(5,3,-4,0)\\
 (2,2,2,1)&(-2,0,1,1)&(2,0,-2,0)&(1,-1,4,-4)
\end{array}
\]
Use $a^2+b^2+c^2=7-2t^2$ for the first row and
$8-2t^2$ for the second, with bracket $-6$ between them
and zero with $K$. The last row has brackets $-6,-6,0$
with these three vectors, and squared length $50$.
But the $56$-row comes from a scalar character invariant
under a transposition. Each of its three values on free
orbit sums is twice an algebraic integer and hence even,
a contradiction. This finishes \eqref{eq:Sthreeiso}.

\subsection{The triangle}
It remains that $XP=P+P'$ and $X$ acts by the triangle
on the three fixed objects of dimension $2a$, $a\ge2$.
Write $p=3v$ with $v$ odd, using $6\mid D$. Besides dimension
there are two rows of value two at $X$, with codegrees $h\le l$.
Their values $y,z$ on the common fixed dimension and on
the pair satisfy, for the first row,
\[
 \begin{gathered}
      1/h+1/l+1/D=1/6,\qquad D=6+12a^2+18v^2,\\
         3|y|^2+2|z|^2=h-6,\qquad ay+vz=-1 .
 \end{gathered}
\]
In particular $12\mid D$. For $7\le h\le15$ the last-slot
formula, with $36Dhl$ square for distinct entries (the
reduced weights are $6,3,2$), gives
\[
 (D,h,l)=(336,7,48),(216,8,27),(72,8,36),
                (180,9,20),(156,12,13),(48,12,16).
\]
There are no equal entries. At seven the norm is impossible.
At nine $a=1$ would be required. At twelve the dimension
equation has no solution. At eight the first row is
$(0,-1)$, giving $v=1$, $a=4$ or two. The last row has
$z=3$ by orthogonality. Hence $P,P'$ belong to a proper
subcategory with $1,g,X$, necessarily one of the rank-five
rings on the dimensions of $S_4$. The self-duality test
above identifies it as the ordinary ring. The indicator
of $X$ is one since $X^2$ contains $X$ once, and the
indicators of the threes are positive since their squares
contain both threes once. Here and above we use that a
self-dual summand of multiplicity one in an endomorphism
object has positive sign. At $216$, the $27$-row has
$y=-1$, so the sum in \eqref{eq:oddf} is at least $10-3$,
impossible.

At $72$ we have $PY_i=\sum_jY_j$. Indeed $P$ acts by
zero on the two $(-1)$-eigenspaces of $X$ in the triangle,
by $XP=P+P'$. In particular $Y_iY_j$ contains each of
$P,P'$ once. Set $U_{ijk}=[Y_iY_j:Y_k^*]$. This array
is symmetric, has line sums two by dimension and is
invariant under simultaneous duality. For clarity, the
small associativity test is given here. Use indices
$0,1,2$, with duality either the identity or $i^*=2-i$.
Complete the four entries $U_{000},U_{001},U_{011},U_{111}$
by line sums. On comparing $(Y_iY_i)Y_j$ with $(Y_iY_j)Y_i$
at $Y_j^*$, cancel the common contribution of the threes.
The left and right sides are $B(i,i,j,j)$ and $B(i,j,i,j)$,
where
\[
 B(i,j,k,l)=\sum_s U_{ij s^*}U_{skl}
  +\begin{cases}
      2\delta_{k,l^*}&i=j^*,\\
      1-\delta_{k,l^*}&i\ne j^* .
   \end{cases}
\]
The counts before that comparison and the two sides at
$i=0,j=1$ are as follows. The triple in the middle column
is the sorted diagonal $(U_{iii})$.
\[
\begin{array}{c|c|r|c}
 *&\text{diagonal}&\#&\text{two sides}\\\hline
 \mathrm{id}&000&2&2,5\\
 &000&1&3,3\\
 &012&6&4,3\\
 &111&2&3,3\\
 &222&1&2,5\\\hline
 (02)&000&1&1,2\\
 &222&1&0,1
\end{array}
\]
For example, with the middle two chosen entries $b',c'$
one needs $b'+c'\le2$ and the outside two entries must
belong respectively to $[0,2-b']$ and $[0,2-c']$.
The three surviving arrays have ones precisely at
$i+j+k\ne b$ with $b\in\Z/3$. Negation exchanges the
two nonzero choices. They are distinguished from $b=0$
by the diagonal. This proves necessity in
Theorem~\ref{thm:twos}.

\subsection{Realization by triality}
Use the pointed modular category on the Klein group with
twist $-1$ on all three nonzero elements. Its group of
braided symmetries is $S_3$. There exists a braided
$S_3$-crossed extension realizing this permutation
symmetry, as in \cite[\S6.2]{Gauging}. Indeed the obstruction
groups in \cite{ENOHomotopy,Gauging} vanish:
$H^3(S_3,C_2^2)=0$ by the normal subgroup of order three,
which has no invariants on $C_2^2$, and
$H^4(S_3,\C^\times)=0$ by restriction to cyclic Sylow
subgroups and transfer.

Keep the components over $C_3\lhd S_3$ and equivariantize
by all of $S_3$. Over a generator $r$ there is just one
simple $L$ of dimension two. In fact for each neutral line
$a$ the crossed braidings give
$aL\simeq La\simeq r(a)L$, so all lines fix $L$, exhausting
the component dimension four. Similarly we have $L^*$
over $r^{-1}$. Equivariantizing gives $1,g,X$ over the unit,
the two threes over the three nonunit lines and three
fours $Y_i$ over $L,L^*$, indexed by the three choices of
equivariant structure at $L$ for the stabilizer $C_3$.
Tensoring by $X$ on these fours gives the triangle.
Both threes are self-dual by the earlier test. The ring is
commutative, since equivariantization of the full crossed
extension is braided. Its grading is trivial: a square of
a three contains both threes, $X$ and the unit, the square
of $X$ supplies $g$, and the triangle makes all the fours
homogeneous of the same degree. A product of two fours
contains a four since $L^2=2L^*$. Thus this gives one of
our rings.

To see both, vary the associator by a class of
$H^3(S_3,\C^\times)$ restricting to a generator on $C_3$.
Such a class exists by transfer since inversion acts
trivially on $H^3(C_3,\C^\times)$ and two is a unit modulo
three. In detail take the diagonal graded product with
the canonical crossed category of $\Vec_{S_3}^{\omega}$
(the relative center over $\Vec$). Equivariant lines over
$r$ for its restriction to $C_3$ are the corresponding
lines of $Z(\Vec_{C_3}^{\omega|_{C_3}})$. Each such line
has cube a nontrivial character of $C_3$. To check this
use residues from zero to two and
\[
 \omega(a,b,c)=\zeta_3^{\,a\lfloor(b+c)/3\rfloor}.
\]
The scalar half-braiding for degree $a$ against $b$ can
be taken to be $\zeta_9^{ab}$. The center tensor product
of degrees $a,a'$ multiplies these scalars with the extra
factor $\zeta_3^{\,b\lfloor(a+a')/3\rfloor}$ by the
associator formula. The cube at $a=1$ is thus the
character $b\mapsto\zeta_3^{2b}$.

Now compute $U_{ijk}$ as a unit multiplicity in a triple
tensor product. The only contributions are from the
all-$L$ and all-$L^*$ terms, interchanged by a transposition.
It suffices to take $C_3$-invariants in the first. Replacing
the equivariant structures on the three factors by their
products with the indicated line twists this test by
the same nontrivial character for every triple. It therefore
translates the omitted sum $b$ by a generator of $\Z/3$.
The three powers give all three choices as claimed.%

\section{The integral perfect case}\label{sec:perfect}
Recall that a category is called perfect when its only
line is the unit. We continue to assume integrality, trivial
universal grading and commutativity of the ring.
We first treat the simple case. The difficulty here is that
the three or four smallest codegrees can spend nearly all
the reciprocal mass. We will use the indicator to control
the remaining denominators \emph{within one residue block}.

\begin{lemma}\label{lem:indicatorblock}
Let $\cD$ be an integral fusion category of even dimension
$n$ and rank $r$, with commutative ring. In the geometric
residue character block at two containing dimension, let
$L$ be the least common multiple of the other codegrees
(take $L=1$ for an empty set). Then
\[
                         n<(r-1)L^2.
\]
\end{lemma}
\begin{proof}
Put $a_\chi=\sum_{X\ne1}\nu_2(X)\chi(X)$.
For each block $B$ we have
\[
                     \sum_{\chi\in B}a_\chi/f_\chi=0
\]
by the block formula of \eqref{li:moment} with $p=2$
at the vacuum. Indeed each decomposition multiplicity is
zero or one and $\sum_{\chi\in B}1/f_\chi$ is rational.
For the dimension character $d$ we have
$a_d\equiv n-1\bmod2$ by pairing duals in $\sum_X d_X^2$.
Thus $La_d/n$ is a nonzero rational algebraic integer.
Cauchy--Schwarz gives $n/L\le |a_d|\le\sqrt{(r-1)(n-1)}$.
\end{proof}

\begin{lemma}\label{lem:perfect4}
In a perfect category as above, every character with
codegree four is rational. Distinct such characters lie in
distinct dyadic residue blocks. A block containing a four
has only codegrees divisible by four. If the block has
just one other member, its codegree is at least $28$ and
is $12\bmod16$.
\end{lemma}
\begin{proof}
For the support off the unit, average squares over Galois
conjugates. Each nonzero entry costs at least one by its
norm, so there are at most three. With at most two there
cannot be two conjugate rows. Indeed in the case of two
entries the rows would fill the orthogonal complement
of the restricted dimension vector on those three columns.
At the unit their combined projection has diagonal $1/2$,
forcing the two squared dimensions to sum to one. With
three entries each is a root of unity. A nonreal pair
would have values $z,\bar z$ on a dual pair. Orthogonality
to the conjugate row gives $2+z^2+\bar z^2=0$, so the
third entry must cancel the unit by itself on pairing
with dimension. This is impossible.

Thus there are three signs. Two rows with the same support
would differ on two positions, so their sum again forces
a line. This proves the assertion on distinct residues.
For the divisibility assertion, work over a sufficiently
large unramified dyadic extension, splitting the residue
fields. In a field factor of ramification index $e$
with codegree of valuation one, the conductor on this
axis is $f\mathfrak D^{-1}$ by
Proposition~\ref{li:conductor}. Since the different has valuation
at least $e-1$ in field units, the conductor contains the
maximal ideal. If the block is not a singleton the
conductor is exactly that ideal. The projected order
is then the whole valuation ring, since the base already
supplies the residue field. By Proposition~\ref{li:conductor}
there can be just one complementary factor, a DVR with
trace dual its maximal ideal. The rational four-axis has
dual the ideal generated by four, impossible. Odd codegrees
are singleton blocks.

Finally, in a block of size two with a four, let $f$ be
the partner codegree. Local integrality of $1/4+1/f$ gives
$f\equiv12\bmod16$. At $f=12$ the partner is rational.
Indeed its abelian character field is unramified away from
two and three by Proposition~\ref{li:conductor}, and has just one
dyadic place since two generates $(\Z/3^a)^\times$ for
every $a\ge1$. Thus all conjugates would be in this block.
The block idempotent gives coordinatewise congruence of
the two integral rows modulo four. Their difference divided
by four has squared length one and vanishes at the unit,
impossible by orthogonality to dimension.
\end{proof}

\begin{proposition}\label{prop:perfsimple}
A simple integral fusion category of rank eight is tensor
equivalent to $\Rep(\mathrm{PSL}_2(11))$.
\end{proposition}
\begin{proof}
The matrix case was excluded in Section~\ref{sec:matrix}.
If the category admits a braiding, it is modular or a group
representation category by \cite[Corollary~5.4]{LPRinterp}.
The former is impossible by \cite[Corollary~B]{BDPrank}. In the latter
case the group is nonabelian simple and has eight conjugacy
classes, hence is $\mathrm{PSL}_2(11)$
\cite[Table~I, p.~50]{Landauer}. Conversely this simple
group gives a simple category of the required rank.

Suppose then that $Z(\cC)$ is simple
\cite[Theorem~5.1]{LPRinterp}. Thus $D\ge5400$ by
\cite{BDP,ENOW}. In the square dimension $D^2$ of the center,
an induction label of dimension $D/f$ has denominator $f$.
By \cite[Theorem~5.15 and Corollary~6.16]{BDPrank} we have
$f\ge4$ and among the induction labels there is at most
one five and at most two sevens. An occurring five or seven
divides $D$ exactly once. This gives the third input
row of Section~\ref{sec:integralcalc}.

Use its four common tests. Partition all even codegrees,
including $D$, into blocks with integral dyadic reciprocal
sum. Odd codegrees are isolated by Proposition~\ref{li:conductor}.
Require Lemma~\ref{lem:perfect4} in each block and
Lemma~\ref{lem:indicatorblock} in the one containing $D$.
These are necessary conditions on the geometric partition
and it suffices to test all partitions into parts of size
at least two.

Of $11569$ lists, $1001$ pass the common tests and
sixteen admit a partition. In each the last codegree
$l$ before $D$ is single. As in \eqref{eq:Klast}, with
$G=D/\operatorname{lcm}(f_1,\ldots,f_6)$,
$(D+l)/G^2$ is a sum of seven positive squares.
Here strict positivity follows from simplicity.
The two remaining lists in \rankfile{checks/integral.py}{\texttt{integral.py}} are
\[
\begin{array}{r|c|r|r}
 D&(f_i)&(D+l)/G^2&
    \text{square-free part of }D\prod f_i\\\hline
 73920&(4,5,6,6,8,11,1344)&24&2\\
 26520&(4,5,6,6,8,13,68)&92&3
\end{array}
\]
In both, all characters are rational by
Lemma~\ref{lem:lone6}, contradicting the last column.
\end{proof}

\subsection{A proper perfect subcategory}
\begin{theorem}\label{thm:perfect}
There are exactly three integral perfect rank-eight rings:
\[
\begin{array}{r|l|l}
D&\text{dimensions off the unit}&\text{model}\\\hline
360&3,3,4,5,10,10,10&\mathcal C(A_6,\omega,A_5,\psi)\\
660&3,3,4,5,10,10,20&\mathcal C(\mathrm{PSL}_2(11),1,A_5,1)\\
660&5,5,10,10,11,12,12&\Rep(\mathrm{PSL}_2(11))
\end{array}
\]
In the first line the pair stabilizer $A_4$ has nontrivial
multiplier. The class is constructed below.
\end{theorem}
\begin{proof}
By the graded, corank-one and matrix results above and
Proposition~\ref{prop:perfsimple}, we may assume there is
a proper nontrivial subcategory $\cB$ whose ring is one of
the following:
\[
 (q,G,r)=(60,A_5,3),\qquad(168,\mathrm{PSL}_2(7),2).
\]
Here $\cB\simeq\Rep G$, $q=|G|$ and $r$ counts the exterior
simples. Indeed the lower-rank lists give the rings, and
\cite[Proposition~16.3 and Theorem~16.1]{R6} give the
tensor identifications. The subcategory is unique: two
distinct ones would have trivial intersection and at least
twenty-five distinct simple products.

Use the matrices of the simples of $\cB$ on an exterior
component. Their common dimension vector $v$ is taken
primitive integral. Its eigencharacter has multiplicity
one, the remaining characters being columns of the group
table. Write $P=vv^t/(v^tv)$. For a two-object component
the other character $\lambda$ is rational and the matrices
are
\[
                  M_i=\lambda_i I+(d_i-\lambda_i)P .
\]
Consequently $v^tv$ divides $\gcd_i(d_i-\lambda_i)$.
For $A_5$ the rational nonidentity columns have centralizer
orders three and four, giving gcd three and four. For
$\mathrm{PSL}_2(7)$ they have orders three, four and eight,
giving gcd three, two and four, respectively. For instance
on the three, six, seven and eight of this last group the
columns are $(0,0,1,-1),(1,0,-1,0),(-1,2,-1,0)$.
In particular the two dimensions are equal. For $A_5$ the
second column must be the four-column.

\paragraph{A singleton.}
If a singleton $W$ occurs then $q/2\mid d_W$ by
Lemma~\ref{lem:fullaverage}, since $q\mid d_W^2$. If
there is also a pair component, of common dimension $a$,
$60\mid2a^2$ and $30\mid a$. In fact $q\mid d_W$.
Otherwise, with $e$ as in that lemma and target the unit,
\[
              q/e\equiv q/4\bmod q/2 ,
\]
so $e=4$. But the dual category for this one-object module
has more than four lines. Indeed by Morita duality with
$\Vec_G$ it is $\mathcal C(G,1,K,\eta)$ for a subgroup
with a rank-one projective representation category
\cite{OstrikDouble,EGNO}. Thus $|K|$ is square, so $K$
is trivial or Klein. In the latter case $N_G(K)$ has
order at least twelve. In $A_5$ this is the tetrahedral
subgroup, and in $\mathrm{GL}_3(2)$ the Klein subgroups
are the groups of transvections with a common center or
a common axis, normalized by a point or plane stabilizer.
For this last assertion write commuting transvections as
$1+u f,1+v h$. Their product is an involution of rank
one after subtraction of $1$, forcing $u=v$ or $f=h$.
The cocycle class of $K$ is invariant under its normalizer
since it is the unique nontrivial one. Each normalizing
coset therefore gives $|K|$ lines. The trivial subgroup
gives $q$ lines. Now take a line outside the dimension-four
image in Lemma~\ref{lem:fullaverage}. Its zero contribution
from $\cB$ contradicts the same congruence.

Suppose all $r$ components are singletons. Then
$n=D/q\ge1+rq$, $n\equiv1\bmod q$. The three-column
extends by zero so that the center is not simple by
\cite[Theorem~5.15]{BDPrank}. Some nontrivial central
subcategory has dimension at most $D$. If its forgetful
image were full, the category would be braided. In that
case its subcategory $\cB$ itself has a fully faithful
central lift. Otherwise the image is $\cB$, since the
grading is trivial. A fully faithful lift gives a central
Tannakian $\Rep G$ by \cite[Corollary~5.4]{LPRinterp}
and the modular rank bound \cite[Corollary~B]{BDPrank}.

This last possibility is impossible. Indeed in the quotient
of odd dimension $n$ the $G$-action on each nonunit orbit
has stabilizer of square order, with just one irreducible
projective representation, since its equivariantization
is a singleton for $\Rep G$. If the stabilizer has order
four, the dimension per member is $2d_W/q$, even in odd
dimension. Thus $G$ acts freely off the unit.

The quotient is integral since each dimension is a rational
multiple of a dimension upstairs. We check commutativity
of its ring. Suppose that
a non-Perron irreducible representation $V$ is fixed by
an element of prime order $p$ in $G$. The regular element
$\sum_X d_X X$ acts on $V$ by zero. Taking its trace and
grouping the nonunit terms in free $p$-cycles gives
$p\mid\dim V$, since the character values are algebraic
integers. The induction label $A_V$ is fixed as well.
Indeed the induced action on the center preserves $S$
and commutes with forgetting, so the induction formula
\cite[(2.2)]{R7} permutes the labels with their
representations. In the restriction of $A_V$ the unit
occurs $\dim V$ times and the other summands again occur
in free $p$-cycles. Hence $p\mid d_{A_V}=n/f_V$,
contradicting $n\equiv1\bmod q$.

Thus every non-Perron orbit of matrix factors has size
$q$. The quotient has rank $1+rq$, so the sum of the
squares of their sizes, taking one factor per orbit, is
$r\le3$. All factors are scalar. Each involution of $G$
must now act by duality by \cite[Corollary~3.2]{R7Fpf},
contrary to the free action since $G$ has more than one
involution.

If forgetting is not fully faithful, some nontrivial
induction label lies in the central subcategory. Its
character restricts to dimension on $\cB$ by
\eqref{eq:overB}, since all other codegrees are at most
eight. As in Lemma~\ref{lem:permupper} it generates a
Tannakian category. For the resulting faithful transitive
permutation action the diagonal subcategory equals $\cB$:
it is proper and contains the nontrivial image of the
label. Thus the degree is $n$, with stabilizer of order
at most $q$ and at most $r$ nontrivial suborbits. It
follows that $n=1+rq$ and the stabilizer is $G$. But
$181,337$ are prime and exceed $q$, so the corresponding
Sylow subgroup is normal and regular, forcing a cyclic
stabilizer.

\paragraph{One pair and a singleton.}
Here $q=60$. Write $30v,30v,60u$ for the exterior
dimensions. The two rows besides dimension restricting
to dimension on $\cB$ have codegrees $h\le l$. Their
values off $\cB$ are $x,x,y$ with
\[
 \begin{gathered}
 1/h+1/l+1/D=1/60,\qquad
 D=60+1800(v^2+2u^2),\\
 2|x|^2+|y|^2=h-60,\qquad vx+uy=-1
 \end{gathered}
\]
at the first row. For $61\le h\le150$ the preceding
last-slot division gives, keeping $D\equiv60\bmod1800$,
$D\ge5460$ and $120Dhl$ square for distinct rows,
\[
 (h,l)=(61,3662),(62,1861),(66,663),(69,462),(121,121).
\]
On the three odd first entries \eqref{eq:oddf} is impossible:
the contribution from $\cB$ is sixteen, and
$\sqrt{3(h-60)}<15$. At $62$, $y=0$, $x=-1$, $v=1$,
so the other row has value $30$ on the pair. Its equality
subcategory strictly contains $\cB$, impossible. At $66$
the first row has entries $x,y=\pm1,\pm2$. Solving
$v^2+2u^2=81$ with its linear equation gives
$(v,u,x,y)=(7,4,1,-2)$. The other row has values
$-11,-11,19$. Its indicator equation would give
$15-11(\nu_1'+\nu_2')+19\nu_3'=0$ with the three signs
or zeros on the exterior, impossible.

\paragraph{Connected exteriors.}
We first determine the possible three-object actions at
$60$. The two additional columns cannot be the two
five-columns: on the four we would have $5P-I$, requiring
$v^tv\mid5$. If they coincide at the three- or four-column,
the gcd argument gives only the three-column twice, with
$v=(1,1,1)$. Otherwise use the three- and four-column,
and write $Q$ for the three-column projection. The matrices
on the four and five are $4P+Q$ and $4P+I-2Q$, so $12P$
is integral. Thus $v=(1,1,1)$ or $(1,1,2)$ up to order.
For the former the diagonal of $4P+Q$ is at least two
throughout, contrary to trace five. For the latter
integrality forces the diagonal of $Q$ to be constant
$1/3$ and its direction to be $(1,1,-1)$.

Use \eqref{eq:conn} with exterior dimension vector $av$.
Thus $k=a^2v^tv/q$ is a divisor of $q$. We find
\[
\begin{array}{c|c|c|c}
 q&v&a&k\\\hline
 60&(1,1,1)&10,20&5,20\\
 60&(1,1,2)&10&10\\
 168&(1,1)&42,84&21,84
\end{array}
\]
In each case the additional row equal to dimension on $\cB$
has induction label of dimension $k\le a$, so it forgets
into $\cB$. As in Lemma~\ref{lem:twotrans} this gives a
faithful doubly transitive action of degree $k+1$. Indeed
the diagonal must equal $\cB$ as before, and the only
induction labels of its permutation representation restrict
as characters to dimension on $\cB$. For the latter
assertion all representations of this Tannakian group
centralize the subcategory it generates, with forgetful
image $\cB$. The stabilizer has order at least $k$, hence
is $G$, since its representations embed into $\cB$. The
diagonal corners therefore have dimension one.

Here are short Sylow exclusions. At degree $21$ the
two-point stabilizer has order three. Thus in the whole
group of order $1260$ each involution or element of order
five fixes exactly one point, by conjugating into $A_5$.
The number of Sylow sevens is $1,15$ or $36$. A normal
seven cannot be transitive. The normalizer at fifteen
has order $84$ and has an involution centralizing a
seven. At thirty-six it has order $35$ and an element
of order five centralizing a seven. Both contradict the
unique fixed point. At degrees $22,85$ the two-point
stabilizers have orders eight and two, so the same
argument uses elements of orders three and seven. The
nontrivial Sylow counts for eleven at degree $22$ are
$12,56$ and those for seventeen at degree $85$ are
$35,120$. Each normalizer contains a three or seven,
necessarily centralizing the indicated Sylow subgroup.
This again is impossible.

\paragraph{The action of degree eleven.}
We can read off the remaining rows without classifying
the permutation group. At $660$ and $v=(1,1,2)$ the
extensions of the three-column have values $(t,t,-t)$
on the exterior, those of the four-column $(u,-u,0)$.
Each column has two extensions, whose reciprocal
codegrees sum to $1/3$ and $1/4$ respectively. In the
first case $3+3|t|^2$ gives the pair $6,6$ since $4,12$
would require $1/3$ integral. In the second $4+2|u|^2$
gives $6,12$ since $5,20$ requires $1/2$ integral and
$8\nmid660$. Thus $u=1,-2$ up to interchange of the
first two objects. The rows are rational at these two
distinct codegrees, so all three exterior objects are
self-dual. Hence $t=1,-1$. The extra extension of the
dimension row is determined by orthogonality, giving
a unique table.

For existence use the index-eleven subgroup $A_5$ of
$\mathrm{PSL}_2(11)$. For example take the images of
\[
     \begin{pmatrix}0&-1\\1&0\end{pmatrix},
     \qquad \begin{pmatrix}0&5\\2&1\end{pmatrix}
\]
in the $(2,3,5)$ presentation. The subgroup is
self-normalizing by its prime index and simplicity.
The other ten points cannot form two orbits of five
since an element of order three fixes two points in
the full action: its centralizer has order six and the
subgroup contains twenty such elements. Two five-orbits
would give five fixed points. Thus the action is doubly
transitive, the pair stabilizer is $S_3$, and the untwisted
equivariant matrix construction gives the three exterior
dimensions $10,10,20$. Endpoint reversal preserves their
self-duality since every automorphism of $S_3$ is inner.
All basis elements are self-dual, so the ring is commutative.
The perfect ring has trivial grading also directly from
the products below the diagonal and the connected exterior:
a nontrivial grading with one exterior component would
require equal dimensions of the two components.

\paragraph{The action of degree six.}
Here the permutation group has order $360$, so is $A_6$.
The matrix description from Lemma~\ref{lem:twotrans} has
one invertible simple per corner. We recall why this gives
the usual group-theoretical description. An indecomposable
matrix category with diagonal $\Vec$ is the category of
linear endofunctors of the direct sum of its column
categories $\Vec$, one per point. Concretely choose arrows
from a fixed point and identify each matrix unit with the
product of two such arrows, one reversed. Composition then
uses the evaluations. The group action permutes the
points. Choosing implementing equivalences on this sum
gives coherent compositions up to a common scalar on
triples, since a lift of the identity on the matrix category
commutes with every matrix unit. These scalars give a
three-cocycle $\omega$ on the group. Thus the sum is a
module for $\Vec_{A_6}^{\omega}$ and the equivariant
endomorphisms are its dual. Equivalently one may take
a point corner of the crossed product and use Morita
duality \cite{EGNO,OstrikDouble}. The point stabilizer
is $A_5$ with a trivializing cochain $\psi$.

The off-diagonal stabilizer $A_4$ must have three
projective irreducibles of degree two, so the multiplier
is nontrivial. Such a choice exists. Put
$J=\operatorname{Stab}_{A_6}\{5,6\}\simeq S_4$ and use
the class $\gamma$ of Section~\ref{sec:corank} given by
the product of parity and the double cover
$\mathrm{GL}_2(3)$. Take $\omega=\operatorname{cor}_J^{A_6}\gamma$.
Then $\omega|_J=\gamma$ in cohomology. Indeed the other
intersections in the restriction of transfer correspond
to a pair meeting $\{5,6\}$ in one or zero entries. Their
stabilizers in $J$ have orders three and four respectively,
the latter Klein. The restriction vanishes on both, as
in the construction at $168$. Also $\omega$ vanishes on
the point stabilizer $A_5$, by detection on a Sylow
Klein group for this two-primary class. We can use
a representative equal to $\gamma$ on $J$ and choose
a cochain on $A_5$. On their common $A_4$ its restriction
is a cocycle. That class and its transport under the
endpoint swap cancel, since $H^2(A_4,\C^\times)$ has
order two. The remaining multiplier is the nontrivial
one calculated at $168$.

It remains to show that the fusion coefficients on the
three tens $Y_i$ are determined. Label them by the twists
of a spin two by the three linear characters of $A_4$.
Duality inverts the linear character and endpoint reversal
inverts it again. Thus duality is a translation on three
letters of order at most two, hence trivial. In particular
the model just constructed has commutative ring. On the
three tens the actions of the threes, four and five of
$A_5$ are respectively $J_3,I+J_3,2J_3-I$ with $J_3$
the all-ones matrix. This follows either by restriction
to the spin representations or from the two three-columns
above. It determines all structure constants except
$U_{ijk}=[Y_iY_j:Y_k]$.

For a fixed first point, the ordered triangles of three
different points form one orbit under its stabilizer,
with common stabilizer $C_3$. Thus the unit multiplicity
in $Y_i Y_j Y_k$ is the invariant dimension on a triple
of spin fibers over a triangle. This is the equivariant
matrix formula: the diagonal fiber of the product is the
sum over the two other vertices, and invariants are taken
at one triangle. Each spin fiber on $C_3$ has two distinct
eigencharacters after a scalar correction. Indeed an
element of order three acts nontrivially on the projective
quaternion representation by cycling its three nonscalar
involutions. Increasing any index by one multiplies the
two eigencharacters by a generator on $C_3$, in one
direction or the other. Each fiber therefore omits one
character. Scalar corrections on the triple have product
a character, since the total action is honest. In the
tensor product of three copies of the sum of the two
nontrivial characters, the trivial character has multiplicity
two and the others three. Consequently $U_{ijk}=3$ except
on one affine plane over $\F_3$, where it is two. Symmetry
in the three indices forces the equation to be $i+j+k=b$.

In fact $b=0$. Here it is important to control the relative
cocycle, even for a different categorification. Its
three-primary part vanishes. A Sylow three of $A_6$
is generated by two disjoint three-cycles. In degree
three with coefficients $\C^\times$, its cohomology has
basis $x^2,xy,y^2$ in integral degree four by K\"unneth.
The normalizer contains a quarter turn, interchanging
the two factors and inverting one. Thus the restriction
is a multiple of $x^2+y^2$, detected on one cyclic
factor in $A_5$, where it vanishes. Restriction to the
Sylow subgroup detects the three-part by transfer.
Also $H^2(A_5,\C^\times)$ has no three-part by the cyclic
Sylow subgroup. Hence the relative class can be represented
by cochains with roots of unity of order prime to three:
use the relative cohomology exact sequence and the power
map on $\C^\times$.

Galois conjugation fixing these coefficients and inverting
the cube roots preserves the fusion rules and transposes
two of the three fibers, since twisting by a linear
character is carried to twisting by its inverse. It takes
the omitted sum to $-b$, forcing $b=0$. This proves
uniqueness, and gives the compact formula
\[
                   U_{ijk}=3-\delta_{i+j+k,0}.
\]
As at degree eleven the grading is trivial. This completes
the proof of Theorem~\ref{thm:perfect}.
\end{proof}

\subsection{The integral count}
\begin{theorem}\label{thm:integralcount}
There are exactly $39$ integral Grothendieck rings of rank
eight, including $32$ commutative rings. Thus the total
weakly integral count is $46$.
\end{theorem}
\begin{proof}
For ease of checking disjointness we give the partition.
After the first line the grading is trivial, after the
second there is no rank-seven subcategory, and after the
third the ring is commutative.
\[
\begin{array}{l|r|r}
 &\#&\text{noncommutative}\\\hline
 \text{graded (nontrivially)}&18&5\\
 \text{one outside a subcategory}&3&1\\
 \text{remaining matrix case}&1&1\\
 \text{cyclic, all nonlines fixed}&6&0\\
 \text{six lines, moving a pair}&1&0\\
 \text{four lines, moving a pair}&1&0\\
 \text{Klein, all fixed}&1&0\\
 \text{three lines, moving a triple}&1&0\\
 \text{two lines, moving two exterior pairs}&2&0\\
 \text{two lines, moving one exterior pair}&2&0\\
 \text{perfect}&3&0
\end{array}
\]
The entries are respectively Theorems~\ref{thm:intgraded},
\ref{thm:integralone}, \ref{thm:nci},
Propositions~\ref{prop:cyclicfixed}, \ref{prop:twoout},
\ref{prop:onepairfour}, \ref{prop:klein}, \ref{prop:movethree},
\ref{prop:threetrans}, and Theorems~\ref{thm:twos},
\ref{thm:perfect}. Five lines cannot move a nonline and
Lemma~\ref{lem:fourtrans} treats the only other orbit
partition. The last assertion uses Theorem~\ref{thm:weak}.
\end{proof}

\rankchapter{octodd}{Large orbits and fields of degrees five and seven}{%
The number of characters left outside a large orbit is small. We
first use this for orbits of simples and then for the conjugates
of the dimension character in degrees seven and five.}
\section{An orbit of length eight}\label{sec:oct}
\begin{licor}[Primes of the exponent, {\cite[Corollary~5.17]{LI}}]
\label{li:primeexp}
For any complex fusion category $\cC$ let $D=\FPdim(\cC)$
and let $E$ be its intrinsic global dimension. The absolute
norms of $D$ and $E$ have the same prime divisors, including
all those in the norms of the codegrees of either quotient
order. Odd norm of $D$ implies existence of a spherical
structure. If $\cC$ is spherical, this common set is exactly
the set of primes dividing the Frobenius--Schur exponent,
the order of the twist of its center.
\end{licor}

\begin{theorem}\label{thm:octodd}
If $[K:\Q]=8$ and $N_K(D)$ is odd, the ring is
$\mathcal P_{15}$, the adjoint ring at level fifteen.
\end{theorem}

\subsection{The discriminant and two positions}
In full degree the two rational orders are fields, identified
with $K$ by their dimension characters. In particular all
simples are self-dual and no nontrivial line occurs. Denote
the ordinary order in $K$ by $A$, the index by $h$,
the discriminant of $K$ by $\Delta$ and the Galois group by
$G$. Put $p=1/D$, $p_g=g(p)$. Then
\[
 \Tr p=1,\qquad
 \Tr(p\,d_Xd_Y)=\delta_{X,Y},\qquad
 N_K(D)=\Delta h^2
\]
by the character formulas. In particular the conductor is
odd and hence square-free since $G$ is a two-group. We have
a positive conjugate by \cite[Theorem~3.2]{R7} using the
odd norm descent there. For a nontrivial character $\eta$
of conductor $c_\eta$ use
\[
 |\widehat p_\eta|=\left|\sum_g\eta(g)p_g\right|
 \le 1/\sqrt{c_\eta},\qquad
 \Delta=\prod_{\eta\ne1}c_\eta
\]
by Theorem~\ref{li:fourier} and the conductor-discriminant
formula.

Write $\sigma$ for inverse Frobenius at two. The exponent is
odd by Corollary~\ref{li:primeexp}, so $\nu_2$ is the restriction of a
Galois translate of the vacuum by Proposition~\ref{li:rotation}.
Thus all second indicators are positive. In particular
$\sigma\ne1$ and
\begin{equation}\label{eq:octpair}
 2p+\sqrt{7p}\ \ge\ p+p_\sigma
   \ \ge\ \frac18\left(2-\sum_{\eta\ne1}
            \frac{|1+\eta(\sigma)|}{\sqrt{c_\eta}}\right).
\end{equation}
Indeed $p_\sigma/p=\sum_X d_X$. For the partial sums $S_j$
of the increasing rearrangement of the eight entries,
put $B=\sum_{\eta\ne1}1/c_\eta$. Then
\[
           S_j\ge(j-\sqrt{Bj(8-j)})/8.
\]
We can also use the right side of \eqref{eq:octpair}
for any pair at displacement $\sigma$ replaced by $g\ne1$,
and the same lower bound increased by $1/2$ for a set of
six with such a complementary pair. From lower bounds
$t_j$ for $S_j$, $t_0=0,t_8=1$, we use
$\Delta h^2\prod (t_j-t_{j-1})\le1$. The increments must
be positive but need not be ordered, since sorting only
lowers the partial sums.

\paragraph{The cyclic case.}
The quadratic conductor $a$, the common quartic conductor
$b$ and the faithful conductor $c$ satisfy $a\mid b\mid c$.
A prime $1\bmod8$ occurs in all three. Unless $c=17$,
we have $a,b\ge17$ and $c\ge85$: at $41,73$ an order-eight
character is odd, and at seventeen a further local factor
of conductor three alone would change parity.
Hence $B\le3/17+4/85<.224$. We get $S_2>.045$,
$p>.00028$. Lower bounds for $S_1,\ldots,S_7$ are
\[
      .00028,\ .045,\ .145,\ .263,\ .395,\ .545,\ .718 ,
\]
giving $\Delta<8\cdot10^9$, impossible.

At seventeen the order of $\sigma$ is four. The numerator
sum subtracted in \eqref{eq:octpair} is
$(2+4\sqrt2)/\sqrt{17}$. Over arbitrary displacements it
is at most $8.055/\sqrt{17}$, by using the eight roots
of unity for order eight and the repeated roots for
orders four and two. We get
\[
       .000044,\ .0057,\ .064,\ .179,\ .314,\ .5057,\ .662
\]
as lower bounds, hence $h<33$ since $\Delta=17^7$.
At an unramified prime the index valuation is a multiple
of four by the norm formula and invariance of $(D)$.
Consequently $h=1$ or $17$.

\paragraph{Noncyclic groups.}
For clarity we detail uniform bounds avoiding a conductor
search. We have
\[
        B<.48,\qquad S_2>.009,\qquad p+p_\sigma>.035 .
\]
For $C_2^3$ use the seven least odd quadratic discriminants
$5,13,17,21,29,33,37$ for $B$. For $C_4\times C_2$ the
three quadratic characters have reciprocal conductor sum
less than $.293$: if five is present, pairing the next
with five gives $13,65$ or $17,85$ or $21,105$ or a
smaller sum. Otherwise start at thirteen. There are two
pairs of quartic characters. The only possible odd
conductors below $35$ are $15,17$. There is only one
pair at each, and their squares have different conductors,
whereas the quartic characters in our group have common
square. Thus the bound on $B$ follows from
$.293+2/15+2/39<.48$ except possibly at $15,35$,
where the quadratic conductors are $5,21,105$.

At an involution the sum of inverse square roots for the
three nontrivial characters trivial on it is at most
$1/\sqrt5+2/\sqrt{15}$, by the same list. At order four
just one nontrivial quadratic character is trivial there,
and the four quartics contribute with absolute factor
$\sqrt2$. Without a small quartic conductor the sum in
\eqref{eq:octpair} is at most $2/\sqrt5+4\sqrt{2/35}$.
At conductor fifteen the surviving quadratic conductor
is at least thirteen, since the quadratic of conductor
five is the common square. At seventeen the other quartic
conductor is at least $85$. These bounds give $S_2>.009$.
At $\sigma$, each surviving quadratic conductor is
$1\bmod8$, hence at least seventeen. A quartic at fifteen
or seventeen is nontrivial at two. Thus for an involution
the lower bound $.035$ follows at once, and at order four
use
\[
       2/\sqrt{17}+2\sqrt2(1/\sqrt{15}+1/\sqrt{35})<1.72.
\]
Consequently we may take
\[
        .00016,\ .009,\ .0395,\ .1535,\ .2895,\ .509,\ .645
\]
as the partial sum bounds, giving $\Delta h^2<1.42\cdot10^{11}$.

Write $m$ for the conductor of $K$. In the elementary case
$\Delta=m^4$ and $m$ needs at least three primes. With
just three each is $1\bmod4$, whence $m\ge5\cdot13\cdot17$.
With four use $3\cdot5\cdot7\cdot11$. Both are impossible.
Otherwise write $a$ for the conductor of the square of a
quartic character. Then $\Delta=m^4a^2$. Thus
$m^2a<377000$, with $a\mid m$ a product of primes
$1\bmod4$. In particular $a\le72$. At $a=5$ one needs
two further primes, at least one $3\bmod4$ to cancel
the odd quartic at five. Their product is at most $54$.
The same test at thirteen gives nothing. At seventeen
one may take five, and above seventeen only $a=65$
is possible since a single prime would still need a
second one. We have just
\[
       (a,m)=(5,105),(5,165),(5,195),(5,255),
                               (17,85),(65,65).
\]
In every case $h=1$. Indeed a ramified odd prime of
index two or four has index valuation in $h$ divisible
by two or one respectively, by invariance of
$D\mathfrak D_K^{-1}$ and its norm $h^2$. Thus $h>1$
requires $h\ge5$. Only at $105$ is this still possible.
There the surviving quadratic at $\sigma$ has conductor
$105$, giving $p+p_\sigma>.074$ by \eqref{eq:octpair}.
Replace $.00016$ above by $.00075$ to get $h<4$.

\subsection{Recovery by periods}
For $h=1$ put
\[
        t=\mu_{\rm M}(m)\Tr_{\Q(\zeta_m)/K}\zeta_m
\]
where $\mu_{\rm M}$ denotes the M\"obius function. Then
$b_g=\Tr(p\,g(t))$ are integers by trace duality.
Their sum is one. Since $m$ is square-free,
$|\widehat t_\eta|=\sqrt{c_\eta}$ for every character,
including the trivial one. This follows by separating
the primitive Gauss sum from each omitted prime, whose
nonzero residues sum to $-1$ in the additive character.
Thus every Fourier coefficient of $b$ has modulus at most
one. Parseval forces $b$ to be a single one. By conjugating
we can place it at the identity. It follows that
\begin{equation}\label{eq:octperiod}
        \widehat p_\eta=\widehat t_\eta/c_\eta,\qquad
        p_g=\tfrac18\sum_\eta
                 \overline{\eta(g)}\,\widehat t_\eta/c_\eta .
\end{equation}

Here is the small calculation for the six noncyclic fields.
For a more economical verification we first use the partial
sums again. Put $Y$ equal to the right side of
\eqref{eq:octpair}, $t_1=(\sqrt{7+8Y}-\sqrt7)^2/16$.
Take $t_2=.009$, $t_6=.509$ and
$t_j=(j-\sqrt{Bj(8-j)})/8$ for $j=3,4,5,7$.
At $m=85,65$ we can use respectively $.014,.037$
in place of $.009$, changing $t_6$ accordingly (test the
three involutions and the order-four displacements).
\[
\begin{array}{c|c|c|c|c}
m &\text{quadratics}&\text{quartic pairs}&Y\text{ exceeds}
 &(\Delta\prod(t_j-t_{j-1}))^{-1/2}\text{ below}\\\hline
195&5,13,65&15,195&.102&.60\\
255&5,17,85&15,255&.075&.43\\
85&5,17,85&17,85&.135&.58\\
65&5,13,65&65,65&.156&.15
\end{array}
\]
Thus only $m=15s$ with $s=7,11$ needs the period
calculation. Use $\chi_j$ for the quadratic character
modulo a prime $j$ and $\xi(2)=i$ for the quartic at
five. Take $\theta=\chi_3\xi$ and $\epsilon=\chi_3\chi_s$.
The following entries are $\widehat p$ up to complex
conjugation of both quartic columns, with error less than
$.001$:
\[
\begin{array}{c|rrr|rr}
s&\epsilon&\theta^2&\theta^2\epsilon&\theta&\theta\epsilon\\\hline
7&.218&-.447&-.098& .220+.136i&-.144-.089i\\
11&-.174&.447&-.078&-.136+.220i&-.071+.115i
\end{array}
\]
Indeed for conductor $c$ use
$\mu_{\rm M}(m)\mu_{\rm M}(m/c)\eta(m/c)\tau(\eta)/c$
with the primitive character on the right. The quadratic
Gauss sums are $\sqrt j$ or $i\sqrt j$ according as
$j=1$ or $3\bmod4$, and
$\tau(\xi)=-2\sin(\pi/5)+2i\sin(2\pi/5)$.
In each row Fourier inversion has a negative entry
(less than $-.03,-.02$ respectively). This is impossible.

At $m=17$, $h=1$ the result of \eqref{eq:octperiod} is
$p=(2-\zeta_{17}-\zeta_{17}^{-1})/17$, up to conjugacy.
It is the reciprocal dimension for $\mathcal P_{15}$.
This determines the ring: the lattice $\mathcal O_K$
with form $\Tr(p\,xy)$ has a unique orthonormal integral
basis up to signs and permutation, and the Perron embedding
fixes all signs. The adjoint category has this same
lattice by its dimension and discriminant. Its simple
dimensions are $\sin((2j+1)\pi/17)/\sin(\pi/17)$ for
$0\le j\le7$.

\subsection{The possible index seventeen}
Suppose $h=17$. Write $\pi_j=2-\zeta_{17}^j-\zeta_{17}^{-j}$
for $j\in\F_{17}^\times/\{\pm1\}$. The $\pi_j$ form an
integral basis of the prime ideal above seventeen. Indeed
$\zeta_{17}^j+\zeta_{17}^{-j}$ form an integral basis and
the change has determinant of absolute value seventeen.
In the prime valuation normalized by $v(17)=8$, we have
$v(D)=9$, whence
\[
             17^2p=\sum_j b_j\pi_j,\qquad
             b_j\in\Z,\qquad \sum b_j=17 .
\]
Also $b_j\equiv\lambda j^2\bmod17$ for some nonzero
$\lambda$. To see this, the left side has valuation seven.
In the full cyclotomic field expand modulo
$(\zeta_{17}-1)^{14}$ using the truncated parameter
$z=\log(1+(\zeta_{17}-1))$ through degree thirteen.
The terms of $\pi_j$ are $-2j^{2a}z^{2a}/(2a)!$,
$1\le a\le6$. Thus the six moments vanish modulo seventeen,
and so does the zeroth. The eight $j^2$ form a cyclic
group of order eight, proving the formula by the
Vandermonde determinant. All coefficients divisible by
seventeen would give valuation at least nine.

Every Fourier coefficient of $b$ has modulus at most
seventeen, by the ordinary projection bound and the
Gauss sum at seventeen. Pair $j$ with $4j$. The sums
in the four pairs are divisible by seventeen and their
squares sum to at most $17^2$, by the four even Fourier
coefficients. Thus just one pair has sum seventeen, say
the first for $j=1,2,3,6$. The four differences $a_j$
also have sum of squares at most $17^2$ by the other
four coefficients. They are odd in the first position
and even in the other three. For each $u=1,\ldots,8$
use $a_j\equiv u j^2\bmod17$ with those parities, up
to simultaneous sign. Taking residues between $-17$
and $17$ gives the squared sums
\[
               85,\ 561,\ 289,\ 493,\ 357,\ 561,\ 425,\ 357 .
\]
The two possibilities have differences
$(1,4,-8,2)$ and $(3,12,10,6)$. In the first case all
eight entries of $p$ exceed $.048$ and their product is
too large. For example the entries in order of the
multipliers $1,\ldots,8$ exceed
\[
 .048,\ .149,\ .048,\ .065,\ .166,\ .223,\ .182,\ .114
\]
respectively, whose product exceeds $17^{-9}$. In the
second case the first entry is below $-.05$. These
bounds use only $\pi_j=2-2\cos(2\pi j/17)$, for example
with $3.1415926<\pi<3.1415927$ and the cosine series
through degree eighteen after reduction to $[0,\pi]$.
Changing the simultaneous sign interchanges the entries
in each pair. This excludes the last index and proves
Theorem~\ref{thm:octodd}.%

\section{Six lines and two nonlinear simples}\label{sec:six}
For the rest of this section let $D$ be irrational and the
universal grading trivial. We first handle the possibility
of an orbit of size one. Note also that \emph{five} lines
are impossible by \cite[Theorem~3.9]{R7}, since they fix
all three exterior simples.

\begin{lemma}\label{lem:sixfixed}
If there are six lines, they act transitively on the two
nonlines $X,Y$.
\end{lemma}
\begin{proof}
Otherwise all the lines fix both simples on both sides.
The cyclic case is \cite[Theorem~3.9]{R7}. For $G=S_3$ let
$h$ be a three-cycle. The pointed associator is trivializable
because there is a fixed simple. For either nonline, the
left and right actions of $h$ commute since their mixed
bicharacter on $G$ factors through the abelianization in both
variables. They give a bimodule over $1+h+h^2$ on the simple
itself after scalar normalization. Thus $d_X,d_Y$ are divisible
by three in the algebraic integers.

We use the ordinary sector of central induction upstairs in the
sphericalization, writing the positive lifts of the lines by the
same letters. They form a group and fix each lift of $X,Y$.
Let $P$ denote the ordinary Perron label, $M$ the induction
label of the standard representation of $G$ extended by zero.
It occurs twice in $I(1)$ and has upstairs codegree six. By
\cite[Lemma~3.8]{R7} the only line in $FP$ is the unit
with multiplicity one. Hence $S_{P,M}=1/6$ by evaluating
$FP$ at the standard representation. Thus $\FPdim(FM)=D/3$.

Here are the details forcing $h$ into $FM$. Denote by $m,n$
the ordinary parts of $I(1),I(h)$ respectively. Then
\[
     \|m\|^2=8,\qquad\|n\|^2=5,\qquad (m,n)=2.
\]
Indeed in the full space the last two values are twice
$|C_G(h)|+2$ and twice two by adjunction. The two sector
contributions are equal since the inner products with a
negative lift in one slot vanish. Projecting on the ordinary
sector is averaging with multiplication by the negative
central line $J$ after conjugation by $S$. The vanishing
also follows directly by inspecting $U h U^*$ on the lifts.
Each cube-root twist in $n$ has positive mass. To see this,
apply \cite[Lemma~3.8]{R7} at $P$ and then at the row $JP$
as in the proof of \cite[Theorem~3.9]{R7}. At the latter
row all three Fourier coefficients vanish since $F(JP)$
contains none of $1,h,h^2$.

The ordinary Perron orbit of size at least two misses $n$.
Of the four scalar labels one is the sign representation
extended by zero. For this label the dimension after
forgetting is $D/6$ by the same calculation as for $M$.
For either the sign label or $M$ let $w$ be the multiplicity
of $h$ after forgetting. It is the same at $h^{-1}$ by
conjugacy, and the transpositions have equal multiplicities.
No negative lifts of lines occur by adjunction against
$I(1)$. Reduction at a place over three therefore gives
\[
       1+2w\equiv D/6\equiv1,\qquad
       2+2w\equiv D/3\equiv2
\]
respectively, since $3\mid d_X,d_Y$. Thus $3\mid w$ and
$w=0$ by the norm. Now at most one label remains to supply
the overlap two, impossible since $2^2+1+1>5$.
\end{proof}

\subsection{Orbit parameters}
Write $H=C_3$ for the normal stabilizer and $t$ for an
involution. Then $tX=Xt=Y$ and
\begin{equation}\label{eq:sixrule}
      XX^*=YY^*=\sum_{h\in H}h+aX+bY,\qquad
      d_X=d_Y=d,\qquad d^2=3+md,\qquad m=a+b .
\end{equation}
Either $X,Y$ are self-dual or $Y=X^*$, when $a=b$.
The rest of the products follow by translating. Both
coefficients are positive since otherwise the category
is graded. We use a positive conjugate by
\cite[Lemma~3.4]{R6}. Both $a,b$ are multiples of three
by Lemma~\ref{lem:gap}.

Put
\[
 L=\sqrt{m^2+12},\qquad D=2Ld,\qquad p=1/D,\qquad y=p(B+sd),
\]
\[
 s=\nu_2(X)+\nu_2(Y),\qquad
 B=\sum_{g\in G}\nu_2(g).
\]
Writing $\epsilon=\nu_2(t)$, we have
$B=1+\epsilon$ or $1+3\epsilon$ in the cyclic and the
symmetric case respectively. Write hats for conjugate
differences at the quadratic character of conductor $c$.
Thus
\[
 \widehat p=-\frac m{6L},\qquad
 \widehat y=\frac{s-Bm/6}L,\qquad
 \sqrt c|\widehat p|\le1.
\]
These differences are the entries of $S,ST^2S$ on
the normalized difference of the vacuum and its Galois
mate, by \cite[proof of Lemma~7.1]{R7}. This calculation
uses only the two dimension characters, so it applies
also when $G$ is nonabelian. The compression estimate
in Theorem~\ref{li:fourier} with Lemma~\ref{li:shell} gives
\begin{equation}\label{eq:sixestimate}
 \sqrt c\,|\widehat y|\le1\ \ (c\text{ odd}),\qquad
 \sqrt c\,(2|\widehat p|+|\widehat y|)\le2\ \ (c\text{ even}).
\end{equation}

In particular $c\le36(1+12/m^2)$. The possibilities are
\[
 \begin{array}{c|c|c}
      &c&\text{equation}\\\hline
 \text{either parity of }m&21&m^2+12=21u^2\\
 m=6j&12&3j^2+1=u^2 .
 \end{array}
\]
Indeed the valuation of $m^2+12$ at three is one and the
squarefree factor after removing three is a square modulo
three. At $m=6$ the conductor is twelve. At $m\ge9$
integrality gives $c\le41$, leaving the fundamental
discriminants $12,21,24,33$ divisible by three. The
last two fail the square condition. At odd $m$ the
squarefree part is $5\bmod8$, ruling out twelve.

\subsection{Lifting at three}

Put $n=m/3$, fix a generator $h$ of $H$ and write $U$ for
the Galois mate of the vacuum. For each central label $Z$ let
$a_Z,b_Z$ count the lines and nonlines in $FZ$ with multiplicity.
Thus $q_Z=S_{1,Z}=(a_Z+b_Zd)/D$ and $S_{U,Z}=q'_Z$.
Since $D/D'=1+nd$ and $(1+nd)d'=-d$,
\begin{equation}\label{eq:sixgap}
       q'_Z=\frac{a_Z+(na_Z-b_Z)d}{D}.
\end{equation}
Hereafter call the constituents of $I(1)$ induction labels.

\begin{lithm}[Block mass and maximal size,
{\cite[Theorem~3.5 and Corollary~4.5]{LI}}]
\label{li:blockmass}
For the heights of Lemma~\ref{lem:localentry},
\[
 \sum_{i\in B}p^{-2\delta_i}\le1,\qquad
 |B|\le\sum_{i\in B}p^{2h_i}\le p^{2d_B}.
\]
If $|B|=p^{2d_B}$, then up to a signed permutation and a scalar
on each matrix, the local Weyl and twist matrices on $B$ are
the Fourier and quadratic matrices of a metric group. That is,
for a finite abelian $p$-group $\Gamma$ with nondegenerate
quadratic form $q$, the twists are $q(x)$ and the entries of the
Weyl matrix are $|\Gamma|^{-1/2}q(x)q(y)/q(x+y)$.
\end{lithm}

\begin{proposition}\label{prop:thirdlift}
The group $G$ is cyclic and $H$ lifts to a nondegenerate
pointed subcategory of the center.
\end{proposition}
\begin{proof}
We will use the following elementary consequence of local
integrality. If the modular codegree of a label in a spherical
center is a unit at a prime, its geometric block is a singleton
and its twist has order prime to that prime
(Corollary~\ref{li:boundary}). The local factor preserves
its line (Corollary~\ref{cor:localgraph}), hence fixes it since the
upper unipotents and their conjugates generate. The column of
$S$ therefore vanishes at twists of order divisible by that prime.

Write $S=WV$ for the Weyl matrices at three and away from
three, respectively. The principal geometric block $\mathcal P$ at three has
defect one since $D=6(2+nd)$ and $d$ reduces to zero.
The projection $E$ on it commutes with the local action.
Both Weyl matrices are symmetric, and
$\sigma_a(W)=D_3(a)W=WD_3(a)^{-1}$ for the local diagonal
$D_3(a)$ and local Galois action $\sigma_a$
(Lemma~\ref{lem:localcolumns}). In this canonical linearization the
formula has no scalar factor. On $1,U$ the diagonal acts
by exchange for nonsquares modulo three and by the
identity otherwise. Indeed the field of $d$ ramifies at
three, and the two conjugate vacuum entries $p,p'$ are
positive.
Every column of the local Weyl matrix $W$ indexed by a
height-zero label in $\mathcal P$ has support exactly
$\mathcal P$, with entries of valuation at least $-1$
(Corollary~\ref{cor:localgraph} and Lemma~\ref{lem:localentry}).
For each nontrivial element of $H$ the twists on its
induction are the three cube roots, each of weight $D/3$
by the indicator formula. Indeed $H$ fixes $X$, trivializing
its pointed associator. Inductions of lines of $H$ have no
overlap with those of $tH$ by adjunction.

Take $a\ge b$, put $k=a-b$ and $T_0=\sqrt{k^2+12}$.
Besides the dimension rows there are two more scalar rows
trivial on $H$, with value $-1$ at $t$. Denote their
induction labels by $A_\pm$. In the self-dual case the values
at $X$ are $(k\pm T_0)/2$, with codegrees $T_0(T_0\pm k)$.
For a dual pair $k=0$ and the values are $\pm i\sqrt3$,
both codegrees twelve. In both cases $FA_\pm$ contain just
the unit in their line part, since the dimensions are
$1+(m\mp kL/T_0)d/6$. Here $T_0\in\Q(d)$ when $k>0$,
since $D/f$ belongs to this field for each codegree $f$.
Also $3\mid k$ gives $v_3(T_0^2)=1$. Thus for $k>0$ the
two irrational square roots $L,T_0$ in the same quadratic
field have rational ratio.

\paragraph{The symmetric group.}
Suppose $G=\mathfrak S_3$. The remaining induction label $M$,
of multiplicity two in $I(1)$, comes from the standard
representation extended by zero. Its codegree is three.
The line part of $FM$ is $2\cdot1+h+h^{-1}$ by the dimension
$D/3$, conjugacy and disjointness from $I(t)$. Thus $M$
occurs once in $I(h)$ and uses its twist-one weight.
Since $\|I(h)\|^2=5$, the remaining four squares account
for four distinct labels, as both other twists occur.
Each has line part $h+h^{-1}$ by conjugacy.

By Corollary~\ref{li:support}, $SM=WM$, so $M$ is in
$\mathcal P$ by its nonzero vacuum entry, at height zero.
The entries of $3SM$ are half the standard traces on $FZ$.
They are one on $1,U,A_+,A_-,M$, minus one on the four
further labels, and zero elsewhere. This gives
$|\mathcal P|=9$, the maximum size. By
Theorem~\ref{li:blockmass} the local matrices there are the
signed Fourier and twist matrices of a metric group of
order nine, up to scalars. The real column at $M$ puts
it at zero since the group has odd order. Its diagonal
entry $1/3$ and twist one fix the scalars, and its column
gives positive signs at all five twist-one positions.

These five isotropic positions give two lines in $\F_3^2$.
Indeed a cyclic group of order nine has at most three
isotropic elements, and a nonzero isotropic vector in a
split plane lies on one of its two isotropic axes. Inversion
is $W^2$, which exchanges $1,U$ by inertia and thus
$A_+,A_-$ as well. In the basis
\[
              z=e_1-e_U,\qquad w=e_{A_+}-e_{A_-}
\]
of the twist-one space with $W^2=-1$, the compression of
$W$ is a nonzero scalar times the interchange. Indeed the
diagonal terms vanish and the off-diagonal terms are both
$(\omega-\omega^{-1})/3$ for a primitive cube root $\omega$.
The compression $EVE$ of the complementary factor
commutes with $W$ and the projection to this space.
Thus the compression of $S$ commutes with the interchange
and its two diagonal entries coincide. As $ES$ on the
block preserves the $(-1)$-space of $W^2$, the two entries
on each opposite pair have opposite signs. Thus
\[
       -m/(6L)=(Sz)_1=(Sw)_{A_+}.
\]
For a dual pair the last entry is purely imaginary.
Otherwise put $B_+=[FA_+:X]-[FA_+:Y]$. Evaluating the two
rows above gives $(Sw)_{A_+}=(6B_+-k)/(6T_0)$. Hence
$mT_0/L$ is an integer congruent to $k$ modulo six, so
cannot lie strictly between $k$ and $k+6$. Yet
\[
       0<(mT_0/L)^2-k^2=12(m^2-k^2)/(m^2+12)<12,
\]
impossible.

\paragraph{The cyclic group.}
Let $\eta$ be either nontrivial character of $H$. Denote by
$M_\eta^\pm$ the induction labels for its two extensions
with values $\pm1$ on $t$, zero on the nonlines. They have
codegree six, hence dimension $D/6=2+nd$. Each line part
consists of the unit and one of $h,h^{-1}$ by the overlap
with $I(1)$, which is multiplicity-free. Duality exchanges
$M_\eta^\pm$ and $M_{\bar\eta}^\pm$. Thus two such labels
occur over each of $h,h^{-1}$ and exhaust its twist-one weight.

Put $M=M_\eta^++M_\eta^-$. Then
\[
     (3SM)_Z=\sum_{g\in H}[FZ:g]\eta(g).
\]
Thus $M,SM$ are fixed by upper unipotents away from three
and $SM=WM$. Among induction labels precisely
$1,U,M_\eta^+,M_{\bar\eta}^+$ belong to $\mathcal P$.
Indeed their characters on forgotten classes agree modulo
three. The other four all reduce to the sign on the lines
and zero on the nonlines. If they too belonged to $\mathcal P$,
then $M$ would lie there and so would the support of $SM$,
which includes labels of both primitive cubic twists over
$h$. There is no cancellation
there since both $\eta(h),\eta(h^{-1})$ have negative real
part. This would give at least ten positions, contradicting
$|\mathcal P|\le9$ by Theorem~\ref{li:blockmass}.

Restricting $3SM$ to $\mathcal P$ gives $3W M_\eta^+$.
Since $M_\eta^+$ has height zero, this column has support
exactly $\mathcal P$. Hence all twists there have order
dividing three, with just the four indicated twist-one labels.

As in \cite[Proposition~18.2]{R6}, consider the compression
$EVE$, commuting with the local action. On $\mathcal P$
it preserves the twist-one space. There it preserves the
plane of $1,U$. Indeed away from two and three the two
$M^+$ labels are fixed by Corollary~\ref{li:support},
since they have codegree six. At two their geometric
blocks miss $1,U$, since on the two dual forgotten classes
$FM_\eta^+,FM_{\bar\eta}^+$ the $M^+$ character values
are $1+\eta(h)$ and $1+\eta(h^{-1})$ in some order.
These differ even in residue, whereas each dimension
takes equal values there.
Thus no entry mixes the two planes, by symmetry.
Since the local diagonal at $-1$ exchanges $1,U$,
the compression takes $z=e_1-e_U$ to $\lambda z$.
Consequently
\[
          ESz=\lambda Wz,\qquad
          (ESz)_Z=(2b_Z-na_Z)d/D\quad(Z\in\mathcal P)
\]
by \eqref{eq:sixgap}. In particular $\lambda\ne0$.

The vector $i\sqrt3\,Wz$ has integer entries.
Indeed local Galois acts on $Wz$ by the quadratic character
modulo three, since inertia exchanges $1,U$ at nonsquares.
This cancels the action on $i\sqrt3$. The entries are
integral away from three by Lemma~\ref{lem:localcolumns} and have
valuation at least $-1/2$ at three, since the factor
$i\sqrt3$ adds $1/2$ to the lower bound $-1$ for $Wz$
from Lemma~\ref{lem:localentry}. Rationality therefore gives
integrality also at three. Its squared norm is six.
The coordinates at $1,U$ are opposite nonzero integers, hence
signs. Both $M^+$ coordinates vanish. Off induction the
remaining squared norm four must give four signs.
In fact the signed
permutation $W^2$ negates the column, and any fixed position
here has positive sign. Indeed $W^2=D_3(-1)$
takes $3WM_\eta^+$ to its complex conjugate.
Its noninduction entries $r\eta(h)+s\eta(h^{-1})$,
with $r,s$ the two line
counts, have strictly negative real part.

That column has squared norm nine, four on induction.
Thus on each of the four positions just found
$r^2+s^2-rs=1$, since the positive values of this form
are one or at least three. The possibilities are
$(1,0),(0,1),(1,1)$.
At most two positions can be of the last kind since
$(I(h),I(h^{-1}))=2$. The first two kinds are exchanged
by $W^2$ with positive sign. Hence on such a pair
$2b_Z-n$ takes opposite values of magnitude $n$ by comparison
with the vacuum. One label is an invertible lift of a
generator of $H$. These lifts are unique by triviality
of the universal grading. Their self-braiding is nontrivial
by Lemma~\ref{lem:gap} and the crossing calculation in
the proof of Lemma~\ref{lem:nofour}. At order three this implies
nondegeneracy.
\end{proof}

\subsection{The relative center at the involution}

We use the following calculation both at conductor twenty-one
and for even indices at conductor twelve.
\begin{lemma}\label{lem:sixfour}
Suppose $\nu_2(t)=-1$. In
$\mathcal E=Z_{\langle t\rangle}(\cC)$ the lines form
$H\times V$, with $V=\langle J,z\rangle\simeq C_2^2$
generated by a lift of $t$ and the character line over the
unit. The four nonlines form a regular $V$-orbit.
For one of them, $W$, write
\[
       W^*=\iota W,\qquad
       WW^*=\sum_{h\in H}h+\sum_{g\in V} n_g\,gW ,
       \qquad \iota\in V.
\]
Here $3\mid n_g$, $\sum_g n_g=m$ and $n_{\iota g}=n_g$.
Each character $\psi$ of $V$, extended trivially on $H$,
gives two scalar rows. With $k_\psi=\sum_g n_g\psi(g)$
and $L_\psi=\sqrt{k_\psi^2+12}$ their codegrees are
$2L_\psi(L_\psi\pm k_\psi)$. Every other row has codegree
twelve.
\end{lemma}
\begin{proof}
Each simple has two lifts as in Lemma~\ref{lem:crosssign},
interchanged by $z$. They exhaust the simples since on an
isotypical summand the crossing divided by a fixed one is an
involution on its multiplicity space. The lifts of $1,t$
form the lines of the double semion category and commute
with all relative objects by the relative crossing.
For their squares and commutation see the proof of
Lemma~\ref{lem:nosmall2d2}.
The central lifts of $H$ restrict to order three and fix
each nonline since they permute two choices. Thus we have
the stated orbits and a commutative ring. Apply
Lemma~\ref{lem:gap} in $\mathcal E$ for divisibility,
and duality for invariance under $\iota$.

The summand for $\psi$ has basis the projections of $1,W$.
If $\psi(\iota)=1$ the values on $W$ are
$(k_\psi\pm L_\psi)/2$. Otherwise $k_\psi=0$ and they
are $\pm i\sqrt3$. The codegree is twelve plus four times
the squared modulus. The remaining eight characters are
nontrivial on $H$ and extend by zero on the nonlines.
\end{proof}

Let $\cC\boxtimes\langle t\rangle^{\mathrm{op}}$ act
on $\cC$ by left and right multiplication. Its dual is
$\mathcal E$ up to order of composition. Indeed a left
module endofunctor is right multiplication by its value
on the unit, with remaining module constraint the relative
crossing. The relative center inherits the positive
structure, since the pivotal map respects the crossings
by naturality and monoidality. The Morita equivalence
of centers \cite[\S8.12]{EGNO} preserves positive
dimensions and hence the twists up to reversal, by
uniqueness of the positive pivotal structure. A pair
$(Z,P)$ restricts further to $FZ\otimes g$ in $\cC$,
with $g=1,t$ underlying $P$.
In particular $2D/f$ belongs to the dimension field for
every codegree $f$ of $\mathcal E$.

\subsection{Excluding conductor twenty-one}

Suppose $c=21$. We have $m\ge18$ by testing
$6,9,12,15$ in $m^2+12=21u^2$. The quadratic
character is $-1$ at two. Applying
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} to $2S+ST^2S$ and $4S+ST^2S$
gives, respectively,
\[
 \sqrt{21}\,|(2+B)m/6-s|\le2L,\qquad
 \sqrt{21}\,|(4+B)m/6-s|\le3L .
\]
The first excludes $B=2$, since $s\le2$. Thus $B=0$ and
$\epsilon=-1$ by Proposition~\ref{prop:thirdlift}.
The second inequality gives
\[
                   m^2-168m-72\le0,\qquad m\le168 .
\]

If $m$ is odd the nonlines are self-dual. Lift
$X$ to the relative center at $t$ as in the proof of
Lemma~\ref{lem:nosmall2d2}. The product of this lift
and its dual is self-dual. Since one of $a,b$ is odd,
one nonline admits a self-dual lift. By
Lemma~\ref{lem:crosssign} the indicators of $X,Y$ are
opposite. Thus $s=0$ and the bound for $4S+ST^2S$
gives $m\le18$, impossible at odd $m$.

Write $m=6j$. Then $3j^2+1=7(u/2)^2$, so $j$ is
odd by reduction modulo four and $j\equiv\pm3\bmod7$.
For $3\le j\le28$ this leaves $3,11,17,25$.
The values of $(3j^2+1)/7$ are $4,52,124,268$.
Only $m=18$ remains.

In fact $a=b=9$. Otherwise $k=6,12$ would give
$\sqrt{48}$ or $\sqrt{156}$ in $\Q(\sqrt{21})$ by the
calculation in Proposition~\ref{prop:thirdlift}.
Self-duality would give $s=2$ by odd multiplicity in
$XX^*$ \cite[Lemma~3.6]{R7}, again contrary to the
self-dual lift argument. Thus $X^*=Y$.

Lift $X$ to $W$ in Lemma~\ref{lem:sixfour} and choose $J$
so that $W^*=JW$. Thus $n_1=n_J=A$, $n_z=n_{Jz}=B_1$,
where $A+B_1=9$. For $\psi(J)=1,\psi(z)=-1$ we get
$|k_\psi|=2|A-B_1|=6$ or $18$. The former would give
$\sqrt{48}\in\Q(\sqrt{21})$. Hence one codegree is $2D$,
giving a nonvacuum line in the induction of the unit of
$\mathcal E$. Its pair $(Z,P)$ must have $FZ=t$.
Otherwise $FZ=1$ implies $Z=1$ by the trivial universal
grading, and only the trivial partner over the unit
restricts to the unit of $\mathcal E$, the other giving $z$.

Thus all six lines lift. In the full center let
$v=(e_1-e_U)/\sqrt2$. The squared mass of $Sv$ at twists
of order prime to seven is at most $1/7$ by
Lemma~\ref{li:projection}, using diagonal conductor $21$ and
projecting at the prime-to-seven part of the level.
But the six lines and their translates by $U$ all have
such twists. Indeed each lies over a line of order
dividing six, so its twist raised to that order is
constant on the induction by the indicator formula and
has order dividing the line order. The two entries of $Sv$ on
each such pair are opposite, of modulus $|p-p'|/\sqrt2$,
by \eqref{eq:sixgap}. Thus the twelve positions alone
contribute $6(p-p')^2=9/56$, a contradiction.

\begin{proposition}\label{prop:sixlast}
The line group is cyclic. If $\nu_2(t)=1$ then $m=6$.
\end{proposition}
\begin{proof}
Suppose $m>6$ and $\nu_2(t)=1$.
At $m=6j$ with $B=2$, \eqref{eq:sixestimate} gives
$4j-2\le2u$, so $j\le4$. Only $j=4$ remains with
equality. In this case the normalized difference $v$ of
the vacuum labels attains the norm bound for the compression
of $2S+ST^2S$. Off invariants at seven the local $S$ compression
at the trivial upper triangular type has norm at most $1/7$,
and that of $ST^2S$ equals it there. Thus $v$ must be invariant
at seven, by Lemma~\ref{li:shell}. But
$u=7$, so a central label $W$ of twist order divisible by
seven exists by Corollary~\ref{li:primeexp}. It has no line
in its restriction by the preceding observation, hence
$(Sv)_W=\sqrt2 q_W\ne0$, impossible.
\end{proof}

\begin{proposition}\label{prop:sixmodels}
Both rings in \eqref{eq:sixrule} with $m=6$, $G=C_6$
occur.
\end{proposition}
\begin{proof}
Use the gauge of \cite[Example~13.10]{IzumiNear} with
$y=0$, $x>0$. Keep the action on $C_3$ trivial, and in
\cite[Lemma~13.1]{IzumiNear} take the two choices
\[
  (\omega,u)=\left(1,\begin{pmatrix}1&0\\0&-1\end{pmatrix}\right),
       \qquad
  \left(i,\begin{pmatrix}0&-1\\1&0\end{pmatrix}\right).
\]
In both cases $S_g\mapsto\omega^2 S_g$,
$T_g(\xi)\mapsto\omega T_g(u\xi)$ give actual involutions.
Equivariantize the $C_3+6$ category for the resulting tensor
actions. Each of the three lines has two lifts giving $C_6$,
and the two lifts of the nonline are exchanged by the sign.
Their duality is determined by $\omega^2$ on $S_0$.
On the six-dimensional nonlinear product space the trace
is zero since $\tr u=0$. Hence $a=b=3$ in both models.
The positive multiplicities give trivial universal grading.
\end{proof}

\subsection{A residual Pell equation}
\begin{proposition}\label{prop:sixpell}
A different ring with six lines requires $G=C_6$,
$\nu_2(t)=-1$ and
\[
 m=6j,\qquad u^2=3j^2+1,\qquad j\ge4.
\]
If $a\ge b$ then either $a=b$ or $a-b=6$, $j$ odd,
$\nu_2(X)=1,\nu_2(Y)=-1$. At $a=b$ in the self-dual
case $j$ must be even.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:sixlast} we can take $B=0$.
Write $k=a-b$. A dual pair already has $k=0$.
In the self-dual case write $s_-=\nu_2(X)-\nu_2(Y)$.
At $k>0$ the codegrees $T(T\pm k)$ of the two characters
negative at $t$ imply $T=\sqrt{k^2+12}\in\Q(\sqrt3)$. An odd multiple
of three would give a different field. Thus $k=6r$,
$T=2\sqrt3 v$ with $v^2=3r^2+1$. Include $k=0$ by taking
$r=0,v=1$. The two rows are exchanged by conjugation on
$\sqrt3$ even at $r=0$, since the values at $X$ are then
$\pm\sqrt3$. The normalized differences of the two pairs
of induction labels are orthogonal and of the same diagonal
type. Project $(2S\pm ST^2S)$ applied to the first onto
both. The second pair has indicator values
\[
      \frac{2+s_-(k\pm T)/2}{T(T\pm k)} .
\]
Consequently Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} give
\[
 \left(\frac{2j\mp s}u\right)^2+
 \left(\frac{2r\pm(2r-s_-)}v\right)^2\le4
\]
for either sign. At $r=0$, $|s_-|=2$ is impossible.
Thus the signs agree. For odd $j$ the multiplicities
$a=b=3j$ would be odd, forcing a self-dual lift and
opposite signs by Lemma~\ref{lem:crosssign} as in the
exclusion of conductor twenty-one. At $r>0$ the plus sign
gives $4r-2<2v$ since $j\ge4$. Hence $r<4$, so $r=1$.
Then $s_-=2$ is necessary. Both $a,b$ must be even since
otherwise \cite[Lemma~3.6]{R7} forces both signs
positive. It follows that $j$ is odd.
\end{proof}
\subsection{Even indices and the factor at three}\label{sec:sixeven}

\begin{proposition}\label{prop:sixeven}
In the self-dual case of Proposition~\ref{prop:sixpell},
$j$ is odd.
\end{proposition}
\begin{proof}
If $j$ is even then $u$ is odd, $a=b$ and the indicators
of $X,Y$ agree. In Lemma~\ref{lem:sixfour} any lift $W$
of $X$ has $W^*=zW$, since a self-dual lift would make the
indicators opposite by Lemma~\ref{lem:crosssign}. Thus
$k_\psi=0$ for every nontrivial $\psi$. For $\psi(z)=-1$
use $n_{zg}=n_g$, and for the other character use $a=b$.
The corresponding codegrees are all twenty-four.

Take any prime $r\mid u$. Since $u^2=1+3j^2$, we have
$r>3$. A label $Z$ in the full center has twist order
divisible by $r$ by Corollary~\ref{li:primeexp} applied to
$D=4\sqrt3\,u d$. Then $a_Z=0$. Under Morita equivalence
the pair $(Z,1)$ has twist order still divisible by $r$.
Its $S$-entry at each of the six induction labels just found
is zero by Corollary~\ref{li:support}. Its restriction to
$\mathcal E$ has only nonlines. Evaluating the rows, whose
values on $W$ are nonzero, shows that the four multiplicities
have zero Fourier coefficients at every nontrivial $\psi$.
They are equal, so $4\mid b_Z$.

The integral modular codegree $48u^2/b_Z^2$ of $Z$ is now
odd. Thus the dyadic factor fixes $Z$ as at the start of
Proposition~\ref{prop:thirdlift}. This would put the column
of $Z$ in a cyclotomic field of odd conductor, contrary to
$q_Z=b_Z/(4\sqrt3\,u)$.
\end{proof}

\paragraph{The two vacuum labels.}
For both dualities factor out the nondegenerate pointed
subcategory on $H$ by Proposition~\ref{prop:thirdlift}.
Write $\cB$ for its centralizer and now use $S,T$ in $\cB$.
Its central charge $\xi_0$ is $\pm i$ by the Gauss sum of
the pointed factor. The labels $1,U,A_\pm$ belong to
$\cB$ since their rows are trivial on $H$. Put
\[
    v=(e_1-e_U)/\sqrt2,\qquad h_0=(e_1+e_U)/\sqrt2 .
\]
Counts $a_Z,b_Z$ still refer to the original restriction.
The change in normalization is a factor $\sqrt3$, giving
by \eqref{eq:sixgap}
\begin{equation}\label{eq:sixpure}
    (Sh_0)_Z=\frac{a_Z}{\sqrt{24}},\qquad
    (Sv)_Z=\frac{b_Z-ja_Z}{2\sqrt2\,u}.
\end{equation}
If $a_Z>0$, translate a line in $FZ$ by $H$ to $1$ or $t$.
The translated twist is one or $\pm i$, respectively, by
induction and $\nu_2(t)=-1$. Hence $\theta_Z$ has ternary
part either one or $\omega$, the inverse of the common
twist of the two nonidentity lines of $H$. Its fourth
power is the fourth power of that ternary part.

Use the linear lift $(\xi_0^{-1}S,T)$ for the congruence
action \cite[Theorem~II]{nearDLN}. Denote its local Weyl
operators by $W_r$ and local diagonals by $D_r(b)$.
This lift twists $(S,\xi_0T)$ by a character of order
four, supported at two. Indeed both generators are
multiplied by $\xi_0^{-1}$, and the upper unipotents of
odd order are therefore unchanged. In particular
the block, field and valuation conclusions of Corollary~\ref{cor:localgraph} and Lemmas~\ref{lem:localcolumns} and~\ref{lem:localentry} apply
unchanged. The same holds for the Galois formula on
$W_r$, since at two this character takes the diagonal
of $b$ to $\chi(b)=(-4/b)$, the Galois sign of
$\xi_0^{-1}$. This follows by evaluating
$U_2(b)L_2(-b^{-1})U_2(b)W_2$ for the upper and lower
unipotents $U_2,L_2$.
The Galois action at the vacuum uses
$\xi_0^{-1}\sqrt3\,q_Z$, where $\xi_0^{-1}\sqrt3$ belongs
to $\Q(\sqrt{-3})$. Hence $D_3(-1)$ interchanges $1,U$
with negative signs, while $D_2(-1)$ interchanges them
with positive signs. In general the sign $(-3/b)$ times
the exchange character $(12/b)$ gives $v$ diagonal
type $\chi$.

\begin{lemma}\label{lem:sixthirdblock}
In a geometric block of $\cB$ at three of defect $1/2$,
every vector fixed by $T_3$ and $W_3^2$ is fixed by the
local factor. In particular this holds for $v$.
\end{lemma}
\begin{proof}
By
Corollary~\ref{li:boundary}(ii), applied to $(S,\xi_0T)$ at
three, the ternary twists on the block are one and a
single primitive cube root. For a vector $y$ as in the statement,
\[
     (W_3y,T_3W_3y)=(y,W_3^{-1}y)
\]
is real by the local twist relation and $W_3^2y=y$.
Consequently $W_3y$ has trivial ternary twist. The upper
and lower unipotents therefore fix $y$. For $v$ use
$W_3^2=D_3(-1)$ and note that $1,U$ lie in the principal
block by inertia with defect $v_3(D/\sqrt3)=1/2$.
\end{proof}

\paragraph{The compression at four.}
On the twist-one space of diagonal type $\chi$ write
$A$ for the compression of $2\xi_0W_2$ and $C_0$ for that
of the product of the odd Weyl operators. They commute,
are self-adjoint and
\[
                 J=AC_0=2P_1S
\]
on this space, where $P_1$ projects to twist one.
Indeed the compressions separate by the local factors
and the diagonal type is its own inverse.
The square of $W_2$ acts as $-1$ and $\xi_0$ is imaginary.
Also $A^2=E_2$, the projection onto level dividing four
at two. To see this, for upper invariants $x,y$ of this
type average $(W_2x,T_2^b W_2y)$ over $b$. The shells
of valuations zero and one cancel. Indeed the second
entry of the inner product after moving $W_2$ is
$L_2(-b)y$ for the lower unipotent $L_2$, and
\[
          U_2(c)L_2(-b)=L_2(b)(-I)U_2(-c)\qquad(bc=2)
\]
for the upper unipotent $U_2$, while $\chi(-1)=-1$.
The remaining average is $(x,E_2y)/4$.
Indeed factor each element
of the level-four kernel uniquely as a lower unipotent,
a diagonal and an upper unipotent in that kernel.
The last two factors already fix $y$, so the lower average
is the full kernel average. This proves the assertion and
in particular
$A,C_0,J$ are contractions.
\subsection{The odd Pell indices}

\begin{proposition}\label{prop:sixfifteen}
In the self-dual alternative of Proposition~\ref{prop:sixpell}
one must have $j=15$, so $(a,b)=(48,42)$.
\end{proposition}
\begin{proof}
Write $u+j\sqrt3=(2+\sqrt3)^N$. By
Proposition~\ref{prop:sixeven} the index $N$ is odd and at
least three. Thus $j\ge15$ and $q=u/2$ is odd by reduction
of $u^2=3j^2+1$ modulo eight. Every prime of $q$ is at
least thirteen. Indeed $-3$ is a square there, and $2+\sqrt3$
has order eight modulo seven, incompatible with
$(2+\sqrt3)^{2N}=-1$. Put
\[
        x=j/u,\qquad \delta=4x-2,\qquad
                   4/13\le\delta<.310 .
\]

We have $k=6$, so the induction labels $A_\pm$ come from
the rows with values $3\pm2\sqrt3$ at $X$. Put
$w=(e_{A_+}-e_{A_-})/\sqrt2$. As for $v$, the diagonal type
is $\chi$, since the same conjugation interchanges this
pair with the same signs, by the two induction rows
multiplied by $\xi_0^{-1}\sqrt3$. It is fixed by the local action
at three by Lemma~\ref{lem:sixthirdblock}, using the
modular codegrees $(48\pm24\sqrt3)^2/3$ in $\cB$ and
Corollary~\ref{li:boundary}(ii). All other odd
local factors fix the individual labels by
Corollarys~\ref{cor:localgraph} and~\ref{li:boundary} and twist one.
Consequently $C_0w=w$ and $Jw=Aw$.

Write $B_Z=[FZ:X]-[FZ:Y]$ and let $a_Z^-$ count the
lines in $FZ$ with sign $+1$ on $H$ and $-1$ on $tH$.
The two rows give
\[
       (Sw)_Z=\frac{B_Z-a_Z^-}{4\sqrt2}.
\]
Thus on $v,w$ the compression of $J$ has matrix
\[
        \begin{pmatrix}-x&-1/2\\ -1/2&z\end{pmatrix},
                   \qquad z=(B_{A_+}-1)/2 .
\]
Here the coordinates in each pair are opposite by diagonal
type. Since $b_{A_+}=j-q$ is even, $z$ is a strict
half-integer. The contraction gives
$1\ge z\ge1/(4(1-x))-1>-1/2$, so $z=1/2$.

\paragraph{The mixed term.}
Call $Z$ pure if $a_Z=0$. The only other twist-one positions
are $1,U,A_+,A_-$, since translation to a line over $1,t$
shows that such a position must already lie over the unit.
On a pure label
\[
     S_{1,Z}=b_Z/(4u),\qquad
      S_{A_+,Z}/S_{1,Z}=qB_Z/b_Z\in\Z .
\]
The last quantity is a rational algebraic integer
by the fusion eigenvalue formula.
Put $n=\sum B_Z^2$ over pure labels of twist one, and set
$C=(Jv,Jw)=(Av,Aw)$ since $C_0w=w$. Then
\[
      \|Jw\|^2=(4+n)/8,\qquad
      8C=\delta+\sum b_Z B_Z/q
\]
over the same labels. In particular $n\le4$.
Both $Av$ and $Aw$ have entries integral away from two
by Lemma~\ref{lem:localcolumns} since the compression there
only retains twist-one coordinates. But $8C$ is rational
of odd denominator, so is an integer.

Each nonzero term $b_Z B_Z/q$ is a sum of at most $B_Z^2$
signed unit fractions with denominators dividing $q$.
Indeed $|B_Z|\le2$ and the absolute value is $B_Z^2/d_0$
with $d_0=q|B_Z|/b_Z$ a divisor of $q|B_Z|$. Cancel its
two-part. Each resulting unit fraction either is a
unit in $\Z$ or has absolute value at most $1/13$. The distance of $\delta$ from the nearest integer
is at least $4/13$, so all four possible fractions are
needed. Equality gives $\delta=4/13$, hence $j=15,u=26$.
It also gives $C=0$, $n=4$ and $b_Z=-B_Z$ on the pure
twist-one positions with $B_Z\ne0$.
\end{proof}

\subsection{Excluding the index three}
\begin{theorem}\label{thm:sixsd}
If there are six lines, the universal grading is trivial,
$D$ is irrational and the two nonlines are self-dual,
the ring is the self-dual one of Proposition~\ref{prop:sixmodels}.
\end{theorem}
\begin{proof}
It remains to exclude the case of
Proposition~\ref{prop:sixfifteen}. Retain that notation.
At two the vacuum defect in $\cB$ is three, since
$D/\sqrt3=4ud$. Write $W=W_2$. The dyadic diagonals
at $5,-1$ respectively fix $1$ and take it to $U$ with
positive sign. Thus $W_{11}\in\Q(i)$ and
$W_{1U}=\overline{W_{11}}$ by local Galois symmetry.
By Lemmas~\ref{lem:localcolumns} and~\ref{lem:localentry} we have
$8W_{11}\in\Z[i]$. Consequently
\[
         a_0=(v,Av)=2\xi_0(W_{11}-W_{1U})\in\tfrac12\Z .
\]
Since $Aw=Jw$, positivity of $1+A$ on $v,w$ gives
$(1+a_0)(1+1/2)\ge1/4$. Thus $a_0\ge-5/6$, hence $a_0\ge-1/2$.

The vector $Av$ is supported on the geometric block of the
vacuum at two by inertia and Corollary~\ref{cor:localgraph}.
No pure label with $B_Z=0$ belongs to this block. Indeed
its character vanishes on $A_+$, whereas the vacuum
value $1+2d$ is a dyadic unit. On this block we therefore have
\[
          Jv=-\frac8{13}v-\frac6{13}w-\frac1{13}Aw .
\]
This follows on $v,w$ from the displayed matrix and on
the pure twist-one positions from $b_Z=-B_Z$.
Pairing with $Av$ and using $(Av,Aw)=C=0$ gives
\[
            (Av,C_0 Av)=(Av,Jv)=(3-8a_0)/13\le7/13 .
\]

The only primes in the level are among $2,3,13$ by
Corollary~\ref{li:primeexp} in the full center.
Since $Av$ is fixed at three,
the spectrum of $C_0$ on its cyclic subspace lies in
$\{1,-1/13,0\}$ by the unramified calculation of
\eqref{li:trivial}. Hence
\[
 \frac{197}{338}=x^2+\frac14\le\|Jv\|^2
     =\|C_0 Av\|^2\le\frac{12(Av,C_0 Av)+\|Av\|^2}{13}
     \le\frac{97}{169},
\]
a contradiction.
\end{proof}
\subsection{The dual pair and a fourth rotation}

\begin{theorem}\label{thm:sixcomplete}
With six lines, irrational $D$ and trivial universal
grading there are exactly two rings. Both have
$G=C_6$ and $a=b=3$ in \eqref{eq:sixrule}. They
are distinguished by duality.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:sixmodels} and
Theorem~\ref{thm:sixsd} it remains to exclude $Y=X^*$ in
Proposition~\ref{prop:sixpell}, now for either parity of $j$.

Let $l$ be positive, odd, prime to three, and divisible
by the full $p$-part of the exponent at every prime $p>3$.
Write $M=\nu_{4l}(X)=\nu_{4l}(Y)$ by duality and put
$z=(v,ST^{4l}Sv)$ in the centralizer $\cB$ of $H$.
Since $v$ is fixed at three, $\theta_Z^{4l}$ is a dyadic
root on the support of $Sv$. Its squared coordinates are
rational by \eqref{eq:sixpure}. Thus $z$ belongs to a
cyclotomic field of two-power conductor.

The support of $Sh_0$ consists of labels over lines.
Their ternary twists are one or $\omega$ and the total
squared masses there are $1/3,2/3$, respectively. Indeed
\[
    (Sh_0,T_3Sh_0)=(W_3h_0,T_3W_3h_0)
                       =(h_0,W_3^{-1}h_0)
\]
is purely imaginary since $W_3^2 h_0=-h_0$. On the
common support of $Sh_0,Sv$ the fourth power of the twist
is one. Thus the mixed term vanishes by orthogonality and
the term at $h_0,h_0$ is $(1+2\omega^{4l})/3$, the conjugate
of the pointed vacuum entry $\varepsilon i/\sqrt3$ with
$\varepsilon=\pm1$. The lines in $\cC$ contributing to the
indicator are $1,t$, both with value one. Hence
\begin{equation}\label{eq:sixlastrot}
  2+2dM=D\left(1/6+\frac{\varepsilon i z}{2\sqrt3}\right),
                    \qquad M=j+\varepsilon i u z .
\end{equation}
But $M\in\Z[\zeta_{4l}]$ by the rotation formula.
Intersecting the fields gives $M\in\Z[i]$ and
$z\in\Q(i)$.

\paragraph{Parity and denominators.}
We claim $\Re M\equiv 1+j\bmod2$. Let $R$ denote rotation on
$\Hom(1,X^{4l})$. Write $R=R_2R_o$ with $R_2,R_o$ commuting
powers of $R$ of orders dividing four and $l$,
respectively. Conjugation of the fourth roots keeping
the odd roots fixed gives
\[
       \Re M=\tr(R_2R_o\mid R_2^2=1)
              \equiv \tr(R_o\mid R_2^2=1)
              =\frac{\tr R_o+\tr(R_2^2R_o)}2
\]
in residue at two. In the middle comparison one
replaces the eigenvalue $-1$ by $1$.

The two traces on the right are Galois translates
of $\nu_l(X^4)$ and $\nu_{2l}(X^2)$, respectively.
Indeed rotation by four steps is rotation of $l$
blocks of four, and similarly for steps of two. Each
power used is prime to the order on the corresponding
blocks. With $H$ also denoting the sum of its lines,
\[
    X^2=tH+3j(X+Y),\qquad
    X^4=3H+18j^2(1+t)H+(18j+108j^3)(X+Y).
\]
In $\nu_l(X^4)$ only the unit contributes among the
lines since $(l,6)=1$, and the two nonlinear terms sum
to a multiple of four by duality. Thus
$\tr R_o\equiv3+18j^2\bmod4$. Also $\nu_{2l}(t)=-1$
since $\theta^2=-1$ on $I(t)$ and $l$ is odd.
The second trace is a translate of
$-1+6j\nu_{2l}(X)$, where $\nu_{2l}(X)$ vanishes
in residue at two. In fact its square reduces to
$\nu_l(X^2)=6j\nu_l(X)$ by squaring the rotation.
Since $\Q(\zeta_{2l})=\Q(\zeta_l)$ is unramified at
two, this vanishing gives divisibility by two there.
Consequently $\tr(R_2^2R_o)\equiv-1\bmod4$, giving the claim
after division by two.

Let $q$ be the odd part of $u$. Theorem~\ref{thm:localintegral}
in $\cB$ makes $z$ integral at every prime of $q$. Here
$S^{-1}v=Sv$ by self-duality and the two occurrences of
$1/\sqrt2$ contribute only the dyadic denominator $2$.
Indeed $3\nmid u$ and we included the full prime powers in $l$.
Thus $q\mid\Re M-j$ in $\Z$ by \eqref{eq:sixlastrot}.
The difference is odd and $4\nmid u$ by $u^2=3j^2+1$
modulo eight. Hence
\[
                  |\Im z|=|\Re M-j|/u\ge1/2 .
\]

But the compression at four gives
$\|E_2v\|^2\ge2|(v,Sv)|=j/u>1/2$ since $J=AC_0$
is a contraction supported on $E_2$. The projection
$E_2$ commutes with $S,T$ by normality, and $T^{4l}$
fixes $SE_2v$ since $v$ is fixed at three. Thus
$|\Im z|\le1-\|E_2v\|^2<1/2$, a contradiction.
\end{proof}
\section{A regular orbit of four nonlines}\label{sec:regfour}
\subsection{Six models and two exact near-group inputs}
For an abelian group $G$ of order four write
\begin{equation}\label{eq:gen4}
 \rho g=(-g)\rho,\qquad
 \rho^2=h+n\sum_{g\in G}g\rho ,
 \qquad h\in G[2].
\end{equation}
Here and below an additive group element in a fusion rule
means the associated line, so $h=0$ denotes the unit.

\begin{proposition}\label{prop:orbitmodels}
For $G=C_4$ or $G=C_2^2$, there are unitary models
for $n=1$ and every $h\in G[2]$, and for $(n,h)=(2,0)$.
\end{proposition}
\begin{proof}
The cases $(1,0)$ are generalized Haagerup categories
\cite[\S9]{Izumi3n}. At $(2,0)$ take the Asaeda--Haagerup
categories $AH_4,AH_5$ respectively
\cite[Lemma~3.15, Theorems~3.17 and 4.9, \S4]{AH}.

For the two cases with no self-dual nonline use Izumi's
orbifold construction \cite[Theorem~12.5]{IzumiNear}.
Take a near-group category of type $L+16$, with symmetric
bicharacter $\chi$ and refinement $a$. Write $w=e^{\pi i/16}$.
The inputs are
\[
\begin{array}{c|c|c|c|c}
 L&\chi(x,y)&a(x)&H&x_a\\\hline
 C_{16}&w^{6xy}&w^{-3x^2}&4L&2\\
 C_4^2&i^{x_1 y_1-x_2 y_2}&w^{12(x_1^2-x_2^2)}&2L&(1,1)
\end{array}
\]
In both cases $H=H^\perp$ and $a(x)=\chi(x,x_a)$ on $H$.
The theorem gives \eqref{eq:gen4} for $G=L/H$, $n=1$,
$h=-x_a+H$. Every nonzero $h\in G[2]$ gives the same ring
for the chosen $G$. For $C_{16}$ the phases are given numerically in
\cite[Table~3.1, p.~43, row $J^1_{16}$]{Budinski}.
For $C_4^2$ see \cite[Proposition~3.1]{YZ}.
We give exact formulas for both inputs and verify them
below without using the numerical approximations.
\end{proof}

\subsection{A partial Fourier transform of the near-group equations}
Use the normalization of \cite[Lemma~7.4 and Theorem~9.1]{IzumiNear}
and write
\[
       t=\sqrt5,\qquad \beta=2-t,\qquad d=8+4t,
       \qquad B(x)=4b(x),\qquad
       \widehat B(j)=\sum_x\chi(j,x)B(x).
\]
Thus $B(0)=\beta=-4/d$. In the notation preceding
(7.10) of \cite{IzumiNear} we have
$\widehat B(j)=16\widehat b(-j)$, since our transform uses
$\chi$ in place of its complex conjugate and omits the
normalizing factor. Take $c=w^4,1$ respectively.
The identity $\sum a=4c^{-3}$ follows by summing in
the two coordinates below. We need
\begin{gather}
 \overline{B(x)}=a(x) B(-x),\qquad
 \widehat B(j)=4c\,a(j)B(j),\qquad
 |B(x)|^2=1+4\beta[x=0],\label{eq:lin16}\\
 \sum_x B(x+h)B(x+k)\overline{B(x)}
     =4\chi(h,k)^{-1}B(h)B(k)+4c\beta .
       \label{eq:cub16}
\end{gather}
Use the coordinates $je+k\delta$ for $0\le j,k<4$ with
\[
\begin{array}{c|cc|ccc}
 &e&\delta&\alpha=\chi(e,e)&\xi=\chi(e,\delta)&s\\\hline
 C_{16}&1&4&w^6&-i&2\\
 C_4^2&(1,0)&(1,1)&i&i&0
\end{array}
\]
In particular $a(je+k\delta)=a(je)\xi^{(s-j)k}$.
The cyclic diagonal in the second input is used only
for the transform. The subgroup of the orbifold is $2L$.
Set
\[
 M_{jp}=\sum_{k\bmod4}\xi^{pk}B(je+k\delta),\qquad
 B(je+k\delta)=\tfrac14\sum_p \xi^{-pk}M_{jp}.
\]
Indices $p$ are modulo four. Extend the first index by
$M_{j+4,p}=\xi^{-p}M_{jp}$ in the first input and
periodically in the second.
The first two equations of \eqref{eq:lin16} now read
\begin{equation}\label{eq:zaklinear}
 \bar M_{jp}=a(je)M_{-j,p+j-s},\qquad
 \alpha^{jl}M_{lj}=c\,a(je) M_{jp},\qquad l=s-j-p
\end{equation}
where $l$ can be taken modulo four in the second equation.
These follow by equating coefficients of $\xi^k$.

Here are the matrices. In the cyclic case put
\[
\begin{gathered}
 H_0=\sqrt2,\qquad v=(3-t)(H_0-1)/2,\qquad r=\sqrt{1-v^2},\\
 A=3-t+2iv,\quad P=1-t+2ir,\quad
 C=-r(1+H_0)(t-1)(1-i(H_0-1)),\\
 Q_\pm=-4+3H_0+2t-H_0t\ \pm\ (1-2H_0+t)r,\\[2pt]
 M=\begin{pmatrix}
 A&\bar P&\bar A&P\\
 w^4\bar P&w^{-1}\bar P&w^{-2}Q_+&w^5Q_-\\
 w^4 A&w^{-6}Q_-&C&w^{-14}Q_+\\
 w^4 P&w^{13}Q_+&w^{14}Q_-&w^{-9}P
 \end{pmatrix}.
\end{gathered}
\]
For the square group put
\[
 \begin{gathered}
 r=\sqrt{(t-1)/2},\quad f=1-t,\quad
 X=-2(r+i),\quad Y=w^4 X,\quad Z=-w^4 f,\\
 M=\begin{pmatrix}
  4+f&f&f&f\\
  f&Y&X&Z\\
  f&X&-f&-\bar X\\
  f&Z&-\bar X&-i\bar Y
 \end{pmatrix}.
 \end{gathered}
\]
In both cases the first row sums to $4\beta$.
To check the input we invert the displayed transform
and substitute in the original group. The calculation
in \rankfile{checks/sixteen.py}{\texttt{checks/sixteen.py}} verifies the two subgroup
conditions, the Gauss sum, \eqref{eq:lin16} for all
sixteen arguments and \eqref{eq:cub16} for all $256$
ordered pairs in each group. In particular there is no
assumption that a transformation of the matrix entries
preserves the cubic equation. The reductions are
$w^{16}=-1$, $t^2=5$ and the indicated $r^2$,
using $H_0=w^4+w^{-4}$, $i=w^8$. Conjugation fixes
$t,r$ and inverts $w$. Every difference has all $64$
rational coefficients zero. This completes the two
input constructions.%

\subsection{Fourier parameters for the regular orbit}
Suppose now that a fusion category of trivial universal grading
has four lines acting regularly on the other four simples.
We use the positive conjugate given by \cite[Lemma~3.4]{R6}.
Choose one nonline $X$ and write
\begin{equation}\label{eq:regularparameters}
\begin{gathered}
 Xg=\sigma(g)X,\quad X^*=hX,\quad
 XX^*=1+P X,\quad P=\sum_g a_g g,\\
 m=\sum_g a_g,\quad d=d_X,\quad L=\sqrt{m^2+4}.
\end{gathered}
\end{equation}
Here $d^2=1+md$, $D=4Ld$, $m>0$. Right multiplication is
also regular by duality. Taking duals twice gives
$\sigma^2=1$, $\sigma(h)=h$. The two products $X^* X$ and
$XX^*$ are equal by conjugation by $h$. Commuting $XX^*$
with the lines, and taking duals, gives
\[
    a_g=a_{g+(1-\sigma)t}=a_{h-\sigma g}\qquad(t\in G).
\]
The differences of elements of the support of $P$ generate
$G$. Indeed their subgroup $J$ contains $(1-\sigma)G$ and
is $\sigma$-stable. If the support belongs to $g+J$, then
$h\equiv 2g\bmod J$. The grading by $G/J$ assigning degree
$-g$ to $X$ and natural degrees to lines proves the assertion.

For a $\sigma$-invariant character $\chi$ of $G$ put
\[
       M_\chi=|\chi(P)|^2,\qquad
       \lambda_\chi=\tau\chi(P),\qquad \tau^2=\chi(-h).
\]
Here $\lambda_\chi$ is real since
$\overline{\chi(P)}=\chi(-h)\chi(P)$. The two extensions take
$X$ to $\tau z$, where $z^2=1+\lambda_\chi z$.
Their codegrees are $4(1+z^2)$, and the dimensions of
the corresponding induction labels are
\begin{equation}\label{eq:orbdims}
     1+\frac{m\mp L\sqrt{M_\chi/(M_\chi+4)}}2\,d .
\end{equation}
In particular the coefficient of $d$ is an integer.
A two-element orbit on the characters gives a matrix block
with codegree four. Indeed on this block $X$ exchanges the
two weights and $P$ vanishes, and the trace on the group
algebra has weight $1/4$ at each character. This exhausts
the order by counting squares. These calculations work for a
regular orbit of any finite abelian group, replacing the factor
four in the dimensions of the ring and in the codegrees by
the group order.

Write $U$ for the Galois mate of the vacuum in the center.
We have
\begin{equation}\label{eq:FUreg}
                     FU=XX^* .
\end{equation}
Indeed the central class $FU$ takes value $f/f'$ at every
irreducible representation of codegree $f$ by the Galois
vacuum formula, where the prime denotes the other embedding.
For a scalar row this is $z^2$, including $M_\chi=0$, and
for the matrix block it is one.

Let $c$ be the conductor of $K$ and put
\[
 B=\sum_{g\in G}\nu_2(g),\qquad s=\sum_g\nu_2(gX),\qquad
 \gamma=-\frac m{4L},\qquad \delta=\frac{-Bm+2s}{4L}.
\]
These last two quantities are the diagonal entries of
$S,V=ST^2S$ at $v=(e_1-e_U)/\sqrt2$. For $S$ this is the
difference of the two values of $1/D$ and for $V$ the
difference for $(B+sd)/D$, by the indicator formula.
By Theorem~\ref{li:fourier},
\begin{gather}
    \sum_{\chi=\chi\sigma}\frac{M_\chi}{M_\chi+4}
        \le\frac{16}c,\label{eq:regprojection}\\
 |\delta|\le1/\sqrt c\quad(c\text{ odd}),\qquad
 |4\gamma+\delta|\le3/\sqrt c\quad(c\equiv5\bmod8),\qquad
 2|\gamma|+|\delta|\le2/\sqrt c\quad(c\text{ even}).
 \label{eq:regtwo}
\end{gather}
For the first inequality project $Sv$ onto the induction
labels. A pair contributes $M_\chi/(16(M_\chi+4))$ by
\eqref{eq:orbdims}. We shall also use
$\delta=\gamma$ if $c\equiv1\bmod8$ and
$|\gamma|=1/\sqrt c$. Indeed equality forces the dyadic
component of $v$ to be invariant since at two the other
compressed $S$-eigenvalues have modulus at most $1/2$.
The odd factors give the same compressed entries for $S,V$
since the quadratic character is one at two.

\begin{lemma}\label{lem:orbitconductors}
The first two possible values of $m$ are four and eight.
At either one the coefficients $a_g$ are all equal.
At eight $\sigma(g)=-g$ and $h=0$.
If $m>8$ then $c=5$ or $8$.
\end{lemma}
\begin{proof}
At one the differences cannot generate, and at two they
require two adjacent entries of a cyclic group. The
translation symmetry then gives $\sigma=1$. A faithful
character has $M_\chi=2$, impossible by \eqref{eq:orbdims}.
At three the conductor is thirteen. Since three does not
divide $N_{K/\Q}(D)=16(m^2+4)$ and is a square modulo
thirteen, $\nu_3$ is the unit class by
Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp}. The dimension of
$\Hom(1,(gX)^3)$ is $a_{2h-g-2\sigma g}$. The trace of a
third-order operator on it is zero, so the dimension is a
multiple of three. As $1+2\sigma$ is invertible, this
contradicts the support condition.

For $m\ge4$, \eqref{eq:regprojection} gives
$c\le16(1+4/m^2)$. Since an odd prime dividing $m^2+4$
is one modulo four, this leaves $5,8,13,17$. Seventeen
requires $m\le8$ and occurs only at eight. At thirteen
the next solution after three of $m^2+4=13u^2$ is
$m=36$ (or just test $4\le m\le12$). For $m>12$,
$|B|\ge2$ violates the first bound in \eqref{eq:regtwo}
and $B=0$ violates the second.

The values from four to eight are therefore four and eight.
At eight equality in \eqref{eq:regprojection} forces
$\chi(P)=0$ on every nontrivial character, including the
noninvariant characters by translation. Also
$2s=8(B-1)$, so $|s|=4$ since $B$ is even. Every nonline
is self-dual, giving $\sigma=-1$ and $h=0$.
At four, for any nontrivial invariant character,
$M_\chi<16$ by generation. By \eqref{eq:orbdims},
$20M_\chi/(M_\chi+4)$ is an even square strictly below
sixteen. The only possible nonzero value gives $M_\chi=1$,
whereas $M_\chi$ is even by reducing the four character
values modulo a prime over two. This again gives uniformity.
\end{proof}

\subsection{Two exclusions at multiplicity one}
\begin{lemma}\label{lem:Vminus}
At $m=4$ the nonidentity automorphism of order two of the
Klein group is impossible.
\end{lemma}
\begin{proof}
Write $f$ for the nonzero fixed element and $t$ for one
of the other two. We can replace $X$ so that $h=0$ since
$(1+\sigma)G=\{0,f\}$. The two self-dual nonlines $X,fX$
have positive signs by \cite[Lemma~3.6]{R7} and uniformity.
Also $\nu_2(f)=1$. Indeed lift $X$ to the relative center
for $f$. The product of this lift with its dual contains
a unique summand over $X$, necessarily self-dual, so
Lemma~\ref{lem:crosssign} applies. The two lines $t,t+f$
have the same indicator, since $I(t)=I(t+f)$ by adjunction
(the norms squared and inner product are all four).
The first bound in \eqref{eq:regtwo} excludes $B=4$.
Thus both have negative sign.

Use the two scalar characters extending the nontrivial
invariant character. Both have codegree eight and on the
indicator class $1+f-t-(t+f)+X+fX$ their values are
$4\pm2$. The entries of $V$ from the vacuum are therefore
$3/4,1/4$, and from $U$ they are the same since the entries
are rational \cite[proof of Lemma~7.1]{R7}.
The projection of $V(e_1+e_U)/\sqrt2$ onto these two
coordinates has squared norm $5/4$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:cyclicsection}
At $m=4$ with $G=C_4$, if $\sigma=1$ then all four lines
lift to the center.
\end{lemma}
\begin{proof}
Take the relative center for $G$. Its lines form an abelian
group $\widetilde G$ of order sixteen, a central extension
of $G$ by $\widehat G$. Here conjugation fixes every simple
class, cyclic stabilizers have trivial projective obstruction,
and each simple has four lifts. The nonlines again form
a regular orbit. For a lift $\widetilde X$ of $X$, the four
terms of the polynomial $\widetilde P$ in
\eqref{eq:regularparameters} lie over the four different
elements of $G$. The relative center inherits positive
spherical dimensions. Thus \eqref{eq:orbdims} still applies.
Each invariant character on $\widetilde G$ has $M=0$ or
$16$, since the only intermediate possibility, $M=1$,
is impossible modulo a prime over two as before. For a
noninvariant character $M=0$.

In particular the four terms form a coset of a subgroup
$J$ of order four. Indeed the characters of modulus four
on the sum are the annihilator of the group of differences,
and Parseval gives exactly four such characters. The map
$J\to G$ is an isomorphism. Replace $\widetilde X$ by a
translate so that the sum is supported on $J$. The dual
parameter now belongs to $J$ by the symmetry of the support,
and $(1-\widetilde\sigma)\widetilde G\subset J$.
Consequently the lines in $J$ and their translates of
$\widetilde X$ form a fusion subcategory. Forgetting is
a tensor equivalence on it, being bijective on simples and
fully faithful. A tensor quasi-inverse supplies coherent
crossings of every line with every object. This gives the
asserted central lifts.
\end{proof}

\begin{lemma}\label{lem:nocyclicfull}
At $m=4$ a cyclic group of four central lines is impossible.
\end{lemma}
\begin{proof}
Let $t$ be a generator and $q$ its central twist. Its
powers have twists $q^{j^2}$, with $q^8=1$. We keep the
same letters for the lines in the center and in $\cC$,
since the map on lines is injective by triviality of the
universal grading. For a central simple $Z$ put
\[
 \xi_Z(g)=S_{g,Z}/S_{1,Z},\qquad w_Z=|(Sv)_Z|^2 .
\]
Then $\xi_Z$ is a character and the eight labels $g,gU$
are distinct. The four vectors
$v_g=(e_g-e_{gU})/\sqrt2$ are orthonormal and
$(Sv_g)_Z=\xi_Z(g)(Sv)_Z$.
Also $\xi_U=1$, by Galois translation of the vacuum, and
$\theta_{gU}=\theta_g$. Hence by orthogonality and
$STS=T^{-1}ST^{-1}$,
\begin{equation}\label{eq:phaseweight}
   \sum_{\xi_Z=\xi}w_Z=\frac14,\qquad
   \sum_{\xi_Z=\xi}w_Z\theta_Z
       =\frac\gamma4\sum_{j=0}^3\overline{\xi(jt)}\,q^{-j^2}.
\end{equation}

All labels whose restrictions contain lines occur in
translates of $I(1)$. Apart from $g,gU$ they contribute
zero to $Sv$ since their normalized vacuum entries are
rational by \eqref{eq:orbdims}. The two labels $g,gU$
together have weight $\gamma^2=1/20$. Every other
contributing label has restriction of dimension $b_Zd$
for an integer $b_Z$, so $w_Z=2(b_Z/(4L))^2$ is rational.

Multiply \eqref{eq:phaseweight} by $160$. In each
character the total weight is forty, and the first
moment is
\[
     -4\sqrt5\sum_{j=0}^3\overline{\xi(jt)}q^{-j^2}.
\]
In this identity take the coefficient of $\sqrt5$ by
averaging over the five-primary Galois group with the
quadratic character, then dividing by $\sqrt5$.
A root of unity contributes zero unless its five-part has
order precisely five, in which case its contribution is
$\pm1/4$ times its prime-to-five part by the quadratic
Gauss sum. In particular the eight labels $g,gU$ make
no contribution.

If $q^4=1$, choose $\xi(t)=1$ or $-1$ to maximize the
modulus of $2+2\overline{\xi(t)}q^{-1}$. It is at least
$2\sqrt2$, requiring weight at least $32\sqrt2>40$.
If $q^4=-1$, take the trivial character. The sum is
$2q^{-1}$ and the pairing on the four lines is
nondegenerate. Thus just the vacuum pair, of weight eight
in these units, belongs to this character among $g,gU$.
All remaining weight thirty-two is needed to give the
coefficient $-8q^{-1}$. Equality in the triangle inequality
forces the prime-to-five part at every remaining contributing
label to be $\pm q^{-1}$. Now average without the quadratic
character. The left side belongs to $8+\Q q^{-1}$ while
the right side is zero, impossible.
\end{proof}

\begin{theorem}\label{thm:regular8}
For a regular orbit as in \eqref{eq:regularparameters} at
$m\le8$, the six rings of Proposition~\ref{prop:orbitmodels}
are the full list.
\end{theorem}
\begin{proof}
At $m=4$ the last three lemmas give $\sigma=-1$.
At eight this and $h=0$ follow from
Lemma~\ref{lem:orbitconductors}. In either case $h$ has
order dividing two. The six possibilities are
distinguished by the group, $m$, and the presence of
a self-dual nonline.
\end{proof}

\subsection{Projection on all labels over lines}
Projecting onto all labels over lines strengthens the
estimate from $I(1)$ alone. The relative-center argument
also applies when $m$ is even.

\begin{lemma}\label{lem:relativeCodegrees}
Fix a nontrivial cyclic subgroup $H$ of the $\sigma$-fixed
lines in \eqref{eq:regularparameters}. Put
$\mathcal E=Z_{\Vec_H^\omega}(\cC)$, using the restricted
pointed associator. This category again has a regular
orbit, now over an abelian group of order $4|H|$, with
the same $d,m$. If $FZ$ contains a line of $H$, its
dimension is one of \eqref{eq:orbdims} for $\mathcal E$ or
$2+md$ for a matrix block of $\mathcal E$.
\end{lemma}
\begin{proof}
Every simple has $|H|$ lifts. The lines of $\mathcal E$
are a central extension of $G$ by the characters of $H$.
Lifts of elements of $H$ commute with every relative
object by the crossing, as in Lemma~\ref{lem:nosmall2d2}.
The quotient $G/H$ is cyclic, so the extension is abelian.
The free action on nonlines is immediate, since only a
character can fix the underlying object and the character
action on lifts is free.

For clarity, let $\cB=\Vec_H^\omega$. The category $\cC$
is a module for $\cC\boxtimes\cB^{\mathrm{op}}$ by
left and right multiplication. Its dual is the relative
center up to order of composition. Indeed a left module
endofunctor is right multiplication by its value on the
unit and the right module constraint is exactly the
relative crossing. Under Morita invariance of the center
\cite[\S8.12]{EGNO}, a pair of central objects acts by
left and right multiplication by the forgotten objects.
In particular the central image of $Z$ paired with a
lift of $g^{-1}\in H$ has underlying dimension $\dim Z$.
If $[FZ:g]>0$ some choice of this lift makes the image
an induction constituent in $\mathcal E$. To see this,
the space of maps from the unit into $FZ\otimes g^{-1}$
carries the $H$-action of the relative crossing. Changing
the lift twists this action by all characters, and for
one of them there is an invariant. Apply the dimension
formula for induction in $\mathcal E$ to finish.
\end{proof}

\begin{proposition}\label{prop:regularodd}
There is no regular orbit of four nonlines with $m$ odd
and trivial universal grading.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:orbitconductors}, $c=5$ and $m>8$,
since an odd $m$ gives odd discriminant. Translation
invariance forces $\sigma=1$, and likewise for every
relative center in Lemma~\ref{lem:relativeCodegrees}.
Thus only the scalar alternative occurs. In particular
every central label $Z$ lying over any line has
$\dim Z=1+b_Zd$, including those over the unit by
\eqref{eq:orbdims}. There are thirty-two such labels,
since the inductions of the four lines have squared
norm eight each and each label occurs once over a single
line.

Put $q_Z=S_{1,Z}$. Then $q_Z+q'_Z=1/4$ and
$r=q'_Z/q_Z$ is a totally positive unit. This follows
also from the two reciprocal scalar codegrees in the
relative center. Moreover $r\ne1$ since $m$ is odd and
$b_Z$ is integral. A totally positive nontrivial quadratic
unit has trace at least three. Hence
\[
 |(Sv)_Z|^2=\frac1{32}\left(\frac{r-1}{r+1}\right)^2
       \ge\frac1{160},
\]
strictly at the vacuum. These thirty-two labels all have
twist of two-power order by the line indicator formula.
But the projection of $Sv$ onto the space fixed by the
upper unipotent subgroup at five has squared norm at
most $1/5$, by Lemma~\ref{li:projection}.
Indeed $v$ has the quadratic diagonal type there, and
one need not compress at any other prime. This contradicts
the strict inequality after summation.
\end{proof}
\subsection{The remaining regular orbits at conductor five}
\begin{theorem}\label{thm:orbitfive}
If $c=5$ in \eqref{eq:regularparameters}, then $m=4$.
\end{theorem}
\begin{proof}
Suppose otherwise. By Proposition~\ref{prop:regularodd},
$m$ is even. The units of norm $-1$ in $\Q(\sqrt5)$ are
$\pm\phi^j$ with $j$ odd. For even positive trace the
positive unit bigger than one must have $3\mid j$ by
reduction modulo two. The traces for $j=3,9,15,\ldots$
start at $4,76,1364$ and satisfy
$t_{i+2}=18t_{i+1}-t_i$. In particular
\[
      m=4N\ge76,\qquad N\text{ odd},\qquad
      L=2u\sqrt5,\qquad u\text{ odd}.
\]
By \eqref{eq:regtwo}, $B=0$ since $2m-8>4L/\sqrt5$.
For cyclic $G$ the involution $f$ therefore has sign
$-1$. For the Klein group the indicator function on the
lines is a nontrivial character.

\paragraph{Labels with unequal vacuum entries.}
Write $a_Z,b_Z$ for the total line and nonline counts
of $FZ$, $q_Z=S_{1,Z}$ and $r_Z=q'_Z/q_Z$. Then
\[
   q_Z+q'_Z=a_Z/4,\qquad
   S_{U,Z}=q'_Z,\qquad
   |(Sv)_Z|^2=\tfrac12(q_Z-q'_Z)^2 .
\]
In particular $r_Z=-1$ on the labels with no lines.
Over a $\sigma$-fixed line we have either $r_Z=1$ or
$a_Z=1$ by Lemma~\ref{lem:relativeCodegrees} and the
ordinary induction calculation. In the latter case,
when $r_Z\ne1$, the Galois conjugate pair of normalized
vacuum values is
\begin{equation}\label{eq:kpair}
    q_\pm=\frac18\left(1\mp\frac{k}{\sqrt{k^2+4}}\right),
    \qquad k\in\{4,76,1364,\ldots\}.
\end{equation}
Indeed $M=k^2$ in \eqref{eq:orbdims} is rational, since
$L^2M/(M+4)$ is integral. It is an even algebraic integer
by reduction over two. Also $r_Z$ is a totally positive
unit with $r_Z+r_Z^{-1}=M+2$. Thus $M$ is the square
of $\phi^j-\phi^{-j}$ for some $j>0$. An even $j$
would give five times a nonzero integer square, impossible
since $\lambda_\chi$ lies in a cyclotomic field of
two-power conductor. An odd $j$ gives the claimed list.
This applies also to the original characters.
The pair \eqref{eq:kpair} contributes
$k^2/(16(k^2+4))\ge1/20$ to the squared norm of $Sv$.
We count pairs with their multiplicities. Conjugation
at five pairs these entries and preserves the twist
over a line, since its order is a power of two.

We first dispose of a nonidentity $\sigma$ on the Klein
group. Use $f,t$ as in Lemma~\ref{lem:Vminus}. The line
signs at $t,t+f$ coincide, hence equal $-1$ and the sign
at $f$ is positive. For the nontrivial invariant character
$\chi$ we have $B_\chi=\sum_g\chi(g)\nu_2(g)=4$.
If $M_\chi>0$ choose signs so that $\lambda_\chi=k>0$.
Set $s_\chi=\tau\sum_g\chi(g)\nu_2(gX)$. The normalized
difference of the corresponding induction pair gives the
following further inequality by Lemma~\ref{li:shell},
also valid for any nontrivial invariant character with
$M_\chi>0$:
\begin{equation}\label{eq:orbitcross}
  \left(\frac{4m-2s}{4L}\right)^2+
  \left|\frac{(4+B_\chi)k-2s_\chi}{4\sqrt{k^2+4}}\right|^2
        \le\frac95 .
\end{equation}
For the entries use the indicator values
$(B_\chi+zs_\chi)/(4(1+z^2))$. The second term alone
is at least $9/5$ for $B_\chi=4$, so $M_\chi=0$.
Then the coefficients are uniform and odd. The proof
of Lemma~\ref{lem:Vminus} applies verbatim, using odd
multiplicity to get a self-dual relative summand.
This excludes this automorphism.

\paragraph{A dyadic restriction.}
We claim that a pair \eqref{eq:kpair} cannot have twist
of order four or higher. Let $P$ project onto the space
fixed by all odd upper unipotent groups, and put $x=PSv$.
We have $\|x\|^2\le1/5$ by projection at five. Write
$E_1$ for invariance under the kernel of reduction to
$\mathrm{SL}_2(\F_2)$ at two. For any vector $z$ fixed
by the dyadic upper triangular group, the squared norm
of the projection of $Sz$ on $T_2^2=1$ equals
$\|E_1z\|^2$. Here $T_2$ denotes the dyadic upper
unipotent with parameter one. Indeed conjugating the
projection by $S$ averages the even lower unipotents,
which gives $E_1 z$ by triangular factorization.
Also the twist-one matrix coefficient $\gamma$ comes
entirely from $E_1v$ by the support of the compressed
dyadic $S$ (\eqref{li:levels}). Thus
\[
 \big\|\operatorname{proj}_{T_2^2\ne1}x\big\|^2
     \le\frac15(1-\|E_1v\|^2)
     \le\frac{1-\sqrt5|\gamma|}{5}<\frac1{10}.
\]
Here we applied the odd bound to $(1-E_1)v$ and to the
matrix coefficient at $E_1v$.

On each primitive dyadic order the weights of $x$ are
equal at all twists of that order. Indeed $x$ is fixed
by the lower triangular group at two. Thus
$(x,T_2^j x)$ depends only on the valuation of $j$,
by factoring the product of an upper unipotent of
parameter $j$ with a lower one of parameter $b$,
which replaces $j$ by $j/(1+bj)$ whenever $1+bj$
is odd. Fourier inversion gives the assertion.
Consequently even one pair of weight at least $1/20$
at the same twist of order at least four is impossible.

For cyclic $G$ a generator $t$ sees only twists of
order sixteen. In fact the restriction of a class
$l\in H^3(C_4,\C^\times)=\Z/4$ to the involution is
$l\bmod 2$, and the fourth indicator of $t$ is
$i^{\pm l}$. These formulas follow by using the cocycle
$i^{la\lfloor(b+c)/4\rfloor}$ on representatives
$0,1,2,3$. Here $l$ is odd. If $\sigma=-1$, the two
generators are interchanged, so we spell out the
argument for them. Their two inductions coincide,
of squared norm four, by adjunction. All four fourth
roots of $\nu_4(t)$ occur, with total dimension $D/4$
at each, by the first four indicators. Thus each
constituent has $q_Z=1/4$ and $r_Z=1$.

\paragraph{Counting the remaining pairs.}
Only the unit and the positive involution, if any,
can now support a pair. There are at most three pairs
in total. Indeed at five the vacuum pair costs
$m^2/(16L^2)$ and each further pair at least $1/20$,
against the bound $1/5$.

There is at most one nontrivial invariant character
with $M_\chi>0$, and for this character $k=4$.
Here are details. For cyclic $G$ the faithful characters,
when invariant, have $B_\chi=2$ and $|s_\chi|\le2$
since $\sigma=1$ in this case. They violate
\eqref{eq:orbitcross}. For the Klein group the character
with $B_\chi=4$ was already excluded by that same
bound. All other nontrivial possibilities have
$B_\chi=0$. At $k\ge76$ both squares in
\eqref{eq:orbitcross} are at least $(74/\sqrt{5780})^2$,
which is impossible.
For the Klein group with $\sigma=1$, if two characters
contributed at four, include both squares in
\eqref{eq:orbitcross} by orthogonality. For four equal
signs or no self-duals both $s_\chi$ vanish. With two
signs of each kind at most one has modulus four, the
other vanishes. For three signs of one kind the two
moduli are two. Thus the sum is at least
\[
   \frac{74^2}{5780}+
       \min\{2\cdot 16^2,\ 8^2+16^2,\ 2\cdot12^2\}/320
         >9/5.
\]

Whenever there is a static scalar row, meaning here
$M_\psi=0$, the number of pairs is even. To see this,
let $A$ be its label. In the Verlinde formula subtract
the unit from $U^2$, giving
\begin{equation}\label{eq:orbitalparity}
 [U^2-1:A]=\sum_Z (r_Z^2-1)q_Z\overline{S_{A,Z}}
            =\sum_{\text{pairs}}\frac{k^2}{32}
                                      \overline{\psi(FZ)} .
\end{equation}
For the last equality the $S$-entry is $\psi(FZ)/8$
and is constant across a pair since conjugation at five
fixes the row. Also $(r_Z^2-1)q_Z=(r_Z-1)/4$ at the
two members. The coefficient $b_Z$ is even at each
member, since $m$ and $k$ are four modulo eight and
$L/\sqrt{k^2+4}$ is a ratio of two odd integers.
Consequently $\psi(FZ)$ is one modulo a prime over
two. Double \eqref{eq:orbitalparity} and reduce at
this prime. Since $k/4$ is odd, the assertion follows.

For cyclic $G$ the uniform case would have just the
vacuum pair and a static scalar row, a contradiction.
For the Klein group there is always a static scalar
row. Uniformity there would give just one further
pair, over the positive involution. This is impossible
already on passing to the relative center for a
negative involution $f$. In fact every pair over the
unit or $f$ is counted in relative induction, and any
pair in relative induction comes from these labels by
the Morita description in
Lemma~\ref{lem:relativeCodegrees}. The two members over
the unit in the vacuum pair each admit just one choice
of character for the relative invariant since their
unit multiplicity is one. Thus all Fourier coefficients
of $\widetilde P$ on characters nontrivial on the kernel
are zero, including noninvariant characters by translation.
Hence the two coefficients over each $g$ are equal,
impossible for odd $N$.

We are left with a character $\chi$ at four. In the
cyclic case with $\sigma=1$ both pairs already occur
over the unit, and there is a static scalar row. Pass
to the relative center of the full group. As above,
the rows factoring through $G$ already supply the
two pairs, each member occurring just once. Thus
$\widetilde P$ has constant coefficients on each fiber
of size four. But the coefficients downstairs are
$N+1,N-1$ twice each, which cannot both be divisible
by four. This excludes the case.

\paragraph{Two coupled differences.}
In both remaining cases $G=C_4,\sigma=-1$ and
$G=C_2^2,\sigma=1$, the character $\chi$ is real and
$\chi(h)=1$. We can translate $X$ so that $\chi(P)=4$
and use $z=2+\sqrt5$ for the upper choice. In these
cases either all nonlines are self-dual or none are.
For cyclic $G$, conjugation by a generator pairs the
nonlines with equal indicators. For the Klein group,
three signs of one kind are impossible. Indeed at the
static pair with $B_\psi=4$ the two indicator values
would be $(4\pm2)/8$, contradicting unitarity as in
Lemma~\ref{lem:Vminus}. It follows that
$s_\chi\in\{0,4,-4\}$.

Use the normalized difference $w$ of the two induction
labels $A,A'$ at $\chi$, in the order $z=2+\sqrt5$,
$2-\sqrt5$. On the full twist-one diagonal type of
conductor five, compress $\sqrt5 S,\sqrt5 V$ and call
the resulting operators $J,B_2$. These are commuting
self-adjoint contractions. Indeed on the odd part the
second compression is the negative of the first, and
the dyadic compressions are commuting self-adjoint by
Lemma~\ref{li:shell}. Also $\|4J+B_2\|\le3$.
On $v,w$ the entries satisfy
\[
   J_{11}=-\frac{m\sqrt5}{4L},\quad J_{12}=-\tfrac12,
   \qquad (B_2)_{11}=\frac{s\sqrt5}{2L},\quad
   (B_2)_{12}=\frac{s_\chi}{4},\qquad
   J_{22}\in\tfrac14\Z,\quad (B_2)_{22}\in\tfrac12\Z .
\]
For the last two assertions, evaluate $FA$ and the
second-indicator class with insertion $A$ at the two
rows, as in \cite[proof of Lemma~7.1]{R7}. For a class
with $\chi$-weighted line and nonline sums $a,b$ the
scaled difference of the two evaluations divided by the
respective codegrees is $(-2a+b)/4$. In the indicator
case $b$ is even. Indeed the parity of the trace of the
involution on $\Hom(FA,Y^2)$ is the dimension modulo two.
Summed over nonlines $Y$, the line contribution counts
the self-duals and every nonline occurs with even total
multiplicity since all $a_g$ are even.

If $|s_\chi|=4$ then $B_2v=\pm w$. Commutation and
$B_2^2v=v$ imply $J_{11}=J_{22}$, impossible because
$1/2<|J_{11}|<3/4$. Thus $s_\chi=0$. The two by two
compression of $4J+B_2$ has the form
\[
         \begin{pmatrix}-a&-2\\-2&b\end{pmatrix},
 \qquad a=\frac{\sqrt5(m-s/2)}L,\qquad b\in\tfrac12\Z .
\]
The norm bound requires
\[
          \frac4{3-a}-3\le b\le3-\frac4{3+a}.
\]
At $a>11/5$ the lower bound exceeds two, and the upper
bound is less than $5/2$. This leaves only
$m=76,\ s=4$, when $a=37/17$ and $b=2$.

\paragraph{The prime seventeen.}
Now $L=34\sqrt5$. Let $E$ project onto invariants of the
entire local group at seventeen, and $\alpha=\|(1-E)v\|^2$.
Both labels in $w$ are fixed there, since their codegrees
are units at seventeen (Corollary~\ref{li:support}). On the
orthogonal complement of $E$ the bound for $4J+B_2$
is $3/17$ by the local compression at this unramified
prime. Apply positivity of $3I+4J+B_2$ on $Ev,w$.
Its second diagonal entry is five and its cross entry
is $-2$. Hence
\[
       \frac45\le3-\frac{37}{17}
                         -\left(3-\frac3{17}\right)\alpha ,
               \qquad \alpha\le\frac1{120}.
\]

A central label $W$ with twist order divisible by
seventeen exists by Corollary~\ref{li:primeexp}. It has
$a_W=0$. We show $8\mid b_W$. Both pairs occur over
the unit, and all other labels over lines have
$q_Z=a_Z/8$, with $a_Z$ one or two. Thus among labels
over lines, only the vacuum and $U$ can have nonzero
$S$-entry against $W$. For the others the modular
codegree $1/q_Z^2$ is a unit at seventeen, and the
twist has order prime to seventeen. Use the local
invariance argument of Proposition~\ref{prop:thirdlift}.
Consequently for \emph{every} label $Y$,
\[
    (1+N_U)_{W,Y}
       =q_W\big((1+d^2)q_Y-(1+d^{-2})q'_Y\big)
       =\frac{b_W b_Y}{16}.
\]
This uses $r_Z=-1$ away from lines and $q'_W=-q_W$.
We claim that there is a $Y$ with $b_Y=38$. A static
scalar induction label suffices for the Klein group.
For the cyclic group we use a constituent over $f$.

For cyclic $G$ with $\sigma=-1$, the positive signs of all
four nonlines give $[z_2^2:f]=2$ for
$z_2=\sum_Y\nu_2(Y)Y$. In the center one has
$\sum_Z \nu_2(Z)[FZ:f]=[z_2^2:f]$. Indeed apply the
indicator formula \cite{NS} to the modular category
$Z(\cC)$, whose center is
$Z(\cC)\boxtimes Z(\cC)^{\mathrm{rev}}$. This gives
\[
 \sum_Z\nu_2(Z)FZ=
 \left(\sum_P q_P\theta_P^2 FP\right)
 \left(\sum_Q q_Q\theta_Q^{-2} FQ\right)=z_2^2,
\]
by the same formula for $\cC$ and reality of the signs. If every multiplicity
in $I(f)$ were even, its norm squared eight and the
twists $\pm i$ would force one double at each twist.
Both labels would be self-dual, since duality preserves
twists and $I(f)$ is self-dual. Their total contribution
would be a multiple of four, a contradiction. Thus
$a_Y=1$ occurs and $b_Y=38$ in either case.

It follows that $8\mid b_W$. Squaring units on the
seventeen-part of the twist gives at least eight
distinct Galois translates of $W$. Each has the same
absolute value $|(Sv)_W|$ since $v$ transforms by a
character and $S$ takes one diagonal type to its
inverse. The projection of $Sv$ to twists with nontrivial
seventeen-part has squared norm at most $\alpha$.
This gives the contradiction
\[
          \frac1{120}\ge\alpha
                \ge 8\frac{8^2}{8L^2}>\frac1{120}.
\]
\end{proof}
\subsection{The dyadic field}\label{sec:orbiteight}
In the regular orbit at conductor eight, the equality
cases of the local estimate matter even for the smallest
remaining multiplicity.

We first separate the two characters of conductor eight.
Use the inner product linear in its second variable.
At two write $U(b)=T_2^b$ and $L(t)$ for the upper
and lower unipotents with parameters $b,t$.
For upper invariants $x,y$ of the same quadratic
diagonal type $\chi$ put
\[
 F_\chi(t)=(S_2x,T_2^t S_2y)=(x,L(-t)y).
\]
If $h=1-bt$ is odd, then
\[
 U(b)L(-t)=L(-t/h)\operatorname{diag}(h,h^{-1})U(b/h).
\]
Thus, as in Lemma~\ref{li:projection},
\begin{equation}\label{eq:dyadsign}
 F_\chi(t/h)=\chi(h)F_\chi(t),\qquad
 F_\chi(1)=\chi(-1)(x,S_2y).
\end{equation}
The second identity uses
$S_2^{-1}T_2 S_2=T_2^{-1}S_2^{-1}T_2^{-1}$.
For $\chi_\pm=(\pm8/\cdot)$ the values on $1,3,5,7$
are $(+,-,-,+)$ and $(+,+,-,-)$ respectively.
Consequently, for $\xi=e^{2\pi i/8}$ and $j$ odd,
\begin{equation}\label{eq:dyadgauss}
 \sum_{u=1,3,5,7}\chi(u)\xi^{-ju}
     =\sqrt8\,\chi(j)
     \begin{cases}1&\chi=\chi_+,\\ -i&\chi=\chi_-.\end{cases}
\end{equation}
In particular the local $S_2$ compression is self-adjoint
for $\chi_+$ and skew-adjoint for $\chi_-$.
The following lemma concerns the even type.

\begin{lemma}\label{lem:dyadicweights}
In the unitary congruence representation of a positive
center let $\mathcal L$ be the twist-one space of diagonal
type $\eta=(8/\cdot)$. On it let $A$ be $\sqrt8$ times
the compression of the local $S$ at two and $C$ the
compression of the product of the odd local $S$'s. Put
$J=AC$ and let $P_\theta$ project on twist $\theta$.
Then $A,C$ are commuting self-adjoint contractions, $A^2$
projects onto level dividing eight at two, and $C$ is the
identity on odd local invariants with norm at most $1/p$
on the complement of invariants at an odd prime $p$.
For $x,y\in\mathcal L$ we have
\begin{align}
  \sqrt8 P_1 Sx&=Jx,\label{eq:dyeig}\\
  8(Sx,P_\theta Sy)&=(Jx,Jy)\qquad(\theta^4=1),\label{eq:dyfour}\\
  8(Sx,P_{\xi^l} Sy)&=(Jx,Jy)+\eta(l)(x,AC^2 y)
               \quad(l\text{ odd},\ \xi=e^{2\pi i/8}).
               \label{eq:dyeight}
\end{align}
In particular $1-\|Jx\|^2$ for a unit vector is the
squared mass of $Sx$ on twists of order not dividing eight.
If any odd prime occurs in this last support, it includes
more than eight labels whenever all its odd primes are at
least five.
\end{lemma}
\begin{proof}
The unramified formula of \eqref{li:trivial} gives the assertions
about $C$. The local compression of $S$ is self-adjoint at
each prime since the diagonal character there is even,
and $S$ takes a diagonal type to its inverse.
At two use \eqref{eq:dyadsign} with $\chi=\eta$
and write $F=F_\eta$.
In the full average of $F(t)$ the shells of valuation
zero, one and two therefore cancel. The multiples of
eight contribute $(x,E_3 y)/8$, since the lower
unipotent average at eight projects such vectors onto
invariance under the kernel of reduction modulo eight,
denoted $E_3$. This proves $A^2=E_3$.

Inserting $\theta^{-t}$ for $\theta^4=1$ leaves the
answer unchanged. For $\theta=\xi^l$ primitive, only
the units contribute an extra term. For valuations
one and two use $h=5$ for cancellation. On units
$F(t)=\eta(t)F(1)$, and $F(1)=(x,S_2y)$ by the modular
relation. The Gauss sum is $\eta(l)\sqrt8$ by \eqref{eq:dyadgauss}.
Applying the local calculation with the two sources
$Cx,Cy$ gives \eqref{eq:dyfour} and \eqref{eq:dyeight},
since we have projected onto trivial odd twist. Summing
over the eight roots proves the mass assertion.

Here are details for the support count. Project $Sx$ on
any one specified nontrivial odd part of the twist.
This retains lower-unipotent invariance and diagonal
type $\eta$ at two. The same local calculation shows
that if this part occurs with any dyadic order at most
eight, it occurs at all four fourth roots and at least
two primitive eighth roots. There are at least two
choices of odd part by the action of squares on twists.
For dyadic order $2^e$ with $e\ge5$ there are at least
four choices by the same action. At order sixteen
there are also at least four choices. Indeed the
Fourier formula on the primitive sixteenth roots
has entries of the form
\[
                 a+b\,\eta(j)\qquad (j\bmod16\text{ odd}).
\]
To see this, average $F(t)$ with the additive character
$e^{-2\pi ijt/16}$. At odd $t$ the character sum
cancels under $t\mapsto t+8$, at valuation one it gives
the character $\eta(j)$, at valuations two and three
it cancels by $h=5$ or gives a constant, and the rest
is constant.

Thus eight or fewer would require exactly eight,
all with nontrivial odd part at a single prime five
to the first power, and with dyadic order greater than
eight. Indeed an odd order divisible by $p$ gives at
least $(p-1)/2$ choices, and a factor $25$ gives at
least ten. This would put the entire part above level
eight at two over nontrivial fifth roots. Apply the
dyadic projection $1-E_3$ to $x$. Its $S$-image is
precisely the part of dyadic order above eight, by
the preceding average over multiples of eight. At
five this new source is invariant under the kernel
of reduction modulo five, by the same lower-triangular
factorization since its $S$-image has fifth-power
trivial twist there. But on this invariant space
the compression of the local $S$ to upper triangular
invariants has eigenvalues $1,-1/5$ and no kernel.
Thus the $S$-image also occurs at trivial five-part,
a contradiction.
\end{proof}

\begin{lemma}\label{lem:dyadparameters}
If $c=8$ in \eqref{eq:regularparameters}, write
\[
 m=2M,\quad L=2u\sqrt2,\quad M^2+1=2u^2 .
\]
Then $M\ge7$, and there is a single nontrivial invariant
character $\chi$ not vanishing on $P$. It has order two.
Translating $X$ suitably, we have
\begin{equation}\label{eq:dyadrule}
    a_g=(M+\chi(g)K)/2,\quad
    0<K<M,\qquad K^2+1=2v_0^2,\quad v_0\mid u,
                \qquad \chi(h)=1 .
\end{equation}
The only possibilities left by the second and third
indicators are
\[
  G=C_2^2,\quad \sigma=1,\quad h\ne0,\qquad
  \text{or}\qquad
  G=C_4,\quad \sigma=-1,\quad h\ne0 .
\]
\end{lemma}
\begin{proof}
All positive solutions $M+u\sqrt2$ are odd powers of
$1+\sqrt2$. Thus $M=1,7,41,\ldots$ and $u=1,5,29,\ldots$
are odd, with $u\equiv1\bmod4$. Lemma~\ref{lem:orbitconductors}
excludes $M=1$, which would give $m=2$. If $|B|\ge2$, the last estimate in
\eqref{eq:regtwo} would give $4m-8\le\sqrt8 L$,
impossible. Thus $B=0$.

For a nonzero $M_\psi$ the positive unit ratio in
\eqref{eq:orbdims} gives
$M_\psi=((1+\sqrt2)^j-(1+\sqrt2)^{-j})^2$.
Here $j$ must be odd. Indeed for even $j$ put
$(1+\sqrt2)^j=r+s_0\sqrt2$. Then $r$ is odd,
$M_\psi=8s_0^2$ and integrality in \eqref{eq:orbdims}
requires $r\mid u$. This is impossible since the
odd integers $r,u$ are coprime. Modulo any common
prime, $1+\sqrt2$ would have an even and an odd power
whose square is $-1$, contradicting the two different
two-adic valuations of its order. For odd $j$ we have
$M_\psi=4K^2$ with $K^2+1=2v_0^2$ and
$v_0\mid u$. These arguments also apply to the
relative centers of Lemma~\ref{lem:relativeCodegrees}.

By \eqref{eq:regprojection} at most two nontrivial
characters can contribute, since each costs at least
$1/2$. They cannot be a faithful conjugate pair on
$C_4$. Indeed a Gaussian integer of modulus $2K$ equal
to a real number times an eighth root, as here, is
real or purely imaginary. The sum of the two contributions
to any Fourier inversion numerator is then a multiple
of four. For real characters a nonzero contribution is
two modulo four. Since $m$ is two modulo four, just
one real character contributes. This proves
\eqref{eq:dyadrule}, including the last condition by
duality.

We need an entry between two induction labels. Use the
notation of Lemma~\ref{lem:dyadicweights}. Let $A_+,A_-$
denote the two labels at $\chi$, with $X$-values
$K\pm v_0\sqrt2$, and $w=(e_{A_+}-e_{A_-})/\sqrt2$.
On $v,w$ the compression of $J$ is
\begin{equation}\label{eq:twodyad}
    \begin{pmatrix}-x&-y\\-y&z\end{pmatrix},
\quad x=\frac M{2u},\quad y=\frac K{2v_0},\quad
 z=\frac{B_{A_+}-K}{2v_0},\qquad
 B_Z=\sum_g\chi(g)[FZ:gX].
\end{equation}
Indeed $S_{A_\pm,Z}$ is given by the corresponding
character on $FZ$ divided by its codegree. Galois
translation at two interchanges each of the two pairs.
In particular $B_{A_+}$ is even since
$b_{A_+}=M-Ku/v_0$ is even.
We claim $z=y$, or equivalently $B_{A_+}=2K$.
The contraction bound puts
\[
    \frac{y^2}{1-x}-1\le z\le 1-\frac{y^2}{1+x}.
\]
For $v_0=1$ we have $x>y=1/2$, so the only odd half
integer here is $1/2$. At $v_0\ge5$ both ends lie
strictly between $y-1/v_0$ and $y+1/v_0$. For the
lower end use $x\ge y$ and $1-2y^2=1/(2v_0^2)$.
For the upper end use $x<1/\sqrt2$ and
$1/\sqrt2-y=1/(4v_0^2(1/\sqrt2+y))$.
This proves the claim by the spacing $1/v_0$.

Suppose first that the line indicators give the
character $\chi$. Project $2S+V$ at the vector $v$
onto $v,w$. The second component has modulus
\[
              \frac{|6K-s_\chi|}{4v_0\sqrt2},
        \qquad s_\chi=\sum_g\chi(g)\nu_2(gX).
\]
The norm bound $1/\sqrt2$ and the nonzero first
component exclude $|s_\chi|\le2$ and $K\ge7$.
In particular this excludes the nonidentity automorphism
on the Klein group. Indeed there the two interchanged
lines have equal signs, so the line indicators give
$\chi$, and only two nonlines are self-dual.
It also excludes the equality of the line indicators
with $\chi$ when there are no self-dual nonlines.

Now suppose all four nonlines are self-dual.
On the coset with odd coefficients $a_g$ both signs
are positive. The involution in $\ker\chi$ has positive
sign too. Indeed the product of a relative lift of $X$
with its dual for this involution has a self-dual
summand over either of those two nonlines, by odd
multiplicity, and Lemma~\ref{lem:crosssign} applies.
This excludes cyclic inversion. For the Klein group
it forces the line indicators to give $\chi$. Hence
$K=1$ and $s_\chi=4$, so $\nu_2(gX)=\chi(g)$.
The odd coefficient is $(M+1)/2$, giving
$M\equiv1\bmod4$. But $A_+$ has positive second
indicator. Its row is real so it is self-dual and its
restriction contains the unit once. In a self-duality
of positive sign every negative simple has even
multiplicity. Thus $B_{A_+}\equiv b_{A_+}=M-u\equiv0
\bmod4$, contradicting $B_{A_+}=2$.

There remains a cyclic possibility with $\sigma=1$.
Write $t$ for a generator and $f=2t$. Since
$\chi(h)=1$, translating $X$ if necessary makes $h=0$.
For this paragraph we allow $\chi(P)=\pm2K$. The two
self-dual nonlines are $X,fX$. They have opposite
signs. Indeed otherwise $|s|=|s_\chi|=2$, and one
of the signs in the projection of $\sqrt8(S\pm V/2)$
on $v,w$ would give squared norm at least
\[
      \frac{(M-1)^2}{4u^2}+\frac{(K+1)^2}{4v_0^2}
             =1-\frac M{2u^2}+\frac K{2v_0^2}>1 .
\]
This contradicts Lemma~\ref{li:shell}. Also the
coefficients at $X,fX$ are even since otherwise both
signs are positive. Thus $a_t$ is odd.

Take the full cyclic relative center. In its group of
lines choose a lift $T_0$ of $t$ and a character
generator $z_0$. Then $4T_0=2z_0$ in additive notation.
Indeed the lift centralizes all relative objects by its
crossings, and in the pointed double of $C_4$ the fourth
power evaluates at $t$ as $(-1)^l$ for pointed class
$l$. Equivalently use the polarization of the twist,
whose eighth power on $T_0$ is $(-1)^l$.
Here $l$ is odd since $\nu_2(f)=-1$.
The group is generated by these two lines, so
$\widetilde\sigma=1$. Write the dual parameter of a
lift of $X$ as $\widetilde h=a z_0$. The integer $a$
is even. Indeed on restricting to $f$ the transpose
calculation of Lemma~\ref{lem:crosssign} gives
$\nu_2(fX)=(-1)^a\nu_2(f)\nu_2(X)$. The extra sign is
exactly the character differentiating the crossing of
the dual lift from that of the chosen lift.

The dimension norm of this relative center is prime
to three. The third indicator class equals the
restriction of the conjugate vacuum by
Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp}, since
$\eta(3)=-1$. Formula~\eqref{eq:FUreg} applies here
too. Thus the rotation trace at a nonline indexed
by $g$ is $\widetilde a_g$, whereas the cubic space
has dimension $\widetilde a_{2\widetilde h-3g}$.
As the two lists have equal sums, they agree term
by term. On the fiber over $t$ the displayed index
map translates by $2z_0$, since $a$ is even.
This contradicts oddness of $a_t$.
\end{proof}

\begin{lemma}\label{lem:dyadklein}
The Klein possibility in Lemma~\ref{lem:dyadparameters}
does not occur.
\end{lemma}
\begin{proof}
Now $h$ is the nontrivial element of $\ker\chi$.
The positive involution $t$ is different from $h$,
since the character of line indicators is different
from $\chi$. Take the relative center for $t$. Its
line group is elementary of order eight. For details,
the pointed associator on $G$ is inflated from the
nontrivial class of $C_2$ by the character of line
indicators. Indeed $H^3(C_2^2,\C^\times)$ has order
eight by the K\"unneth formula in integral degree four.
More explicitly the two
squares and the product of the two degree-two integral
generators restrict to $a,b,ab$ on the line indexed
by $(a,b)$, which are independent on the three
nonzero elements. With the inflated representative
all pointed crossings with $t$ can be taken trivial,
giving the asserted group.

Write $z$ for the character over the unit and $\tilde t$
for the trivial lift. Since some $a_g$ are odd we
must have $\widetilde\sigma=1$. Otherwise the nonzero
image of $1-\widetilde\sigma$ would be $\langle z\rangle$
and all the downstairs coefficients would be even.
The relative coefficients are invariant by translation
by $\widetilde h$ over $h$. Their sum over representatives
of those pairs is $M$, odd. Thus every character trivial
on $\widetilde h$ has nonzero Fourier coefficient.

In particular take the character with values $-1,1,1$
on $z,\tilde t,\widetilde h$ respectively. The two
associated induction rows in the relative center give
a further pair of twist-one labels upstairs in $Z(\cC)$
over $t$. Indeed in the Morita description of
Lemma~\ref{lem:relativeCodegrees} the sign at $z$ gives
the underlying line $t$ in the second factor. The sign
at $\tilde t$ gives its character value at $t$, here
one. These assertions also follow by taking the two
monodromies in the pointed double of $C_2$ against
the character and the trivial lift of $t$. The twist
in the first factor is therefore one too. Each
restriction has just one line, so a fixed central
label over $t$ pairs with just one choice of character
as in the proof of Lemma~\ref{lem:relativeCodegrees}.

The vacuum and the two further pairs give, by projection
at twist one,
\[
    \|Jv\|^2\ge\frac12\left(
      1-\frac1{2u^2}+
      1-\frac1{2v_0^2}+1-\frac1{2v_1^2}\right),
\]
where $v_1$ is the analogous parameter of the relative
pair. Thus $v_0=v_1=1$ and the squared mass on twists
of order not dividing eight is at most $1/(4u^2)$.
But an odd prime divides $u$ and occurs in a twist by
Corollary~\ref{li:primeexp}. It is at least five.
At any such label $Z$ there is no line in $FZ$.
All induction columns except the vacuum pair have
two-power codegrees in norm and vanish there.
Evaluation on $FZ$ gives equal multiplicities for all
four nonlines, so $4\mid b_Z$. Even two translates
of this label give at least $2\cdot4^2/(64u^2)$ on
these twists, a contradiction.
\end{proof}

\begin{theorem}\label{thm:regularcomplete}
With four lines acting regularly on the four nonlines
and trivial universal grading, the six rings of
Proposition~\ref{prop:orbitmodels} are the full list.
\end{theorem}
\begin{proof}
It remains by the preceding results to exclude cyclic
inversion with $h=f=2t$ for a generator $t$ at
conductor eight. Keep $v,w,u,v_0,M,K$ and $J$ from
Lemma~\ref{lem:dyadparameters}. The matrix in
\eqref{eq:twodyad} has $z=y$. Commutation of $FZ$
with the lines gives equal multiplicities over $gX$
and $(g+f)X$. Hence
\[
       b_Z,\ B_Z\ \text{are even},\qquad
                    B_Z\equiv b_Z\bmod4 .
\]
In particular $2K=B_{A_+}\equiv M-Ku/v_0\bmod4$.

For a label with no line in its restriction,
\begin{equation}\label{eq:dyadpure}
       (Sv)_Z=\frac{b_Z}{8u},\qquad
       (Sw)_Z=\frac{B_Z}{8v_0},\qquad b_Z\mid8u .
\end{equation}
Indeed use $S_{U,Z}=-q_Z$ and subtract the two
character evaluations. For the divisibility use
$1/q_Z^2=128u^2/b_Z^2\in\Z$. At labels with lines
the formula for $(Sw)_Z$ has numerator
$B_Z-K\sum_g\chi(g)[FZ:g]$ instead. At twists of
order not dividing eight, the only lines possible
are $t$ and $-t$, with equal multiplicities, so this
numerator is even too. As in the proof of
Theorem~\ref{thm:orbitfive}, the \(t\)-induction has
four constituents with $q_Z=1/4$, all of twist order
sixteen and giving zero in $Sv$.

We first show $v_0=1$. By \eqref{eq:twodyad},
\[
        \|Jw\|^2\ge 2y^2=1-\frac1{2v_0^2}.
\]
Thus at most eight labels with twists of order not
dividing eight can contribute to $Sw$, by the even
numerators. If $v_0>1$, any odd prime dividing it
occurs on the column of $A_+$ by
Corollary~\ref{li:support} and Proposition~\ref{li:rotation}. On this support the sum of
the two columns at $A_+,A_-$ vanishes, since the
restriction has no line and the character evaluations
divided by the codegrees cancel. Hence this odd prime
occurs on $Sw$, contrary to Lemma~\ref{lem:dyadicweights}.
Here all odd primes in the exponent are at least five
since $3\nmid u$. Thus $K=v_0=1$.

We next determine $u$. Put $P=P_1$. From
\eqref{eq:twodyad} and \eqref{eq:dyadpure} we have
\begin{equation}\label{eq:wwnorm}
    \|Jw\|^2=\frac12+\frac18
       \sum_{\theta_Z=1,\ a_Z=0} B_Z^2 .
\end{equation}
Indeed the induction label for the matrix block occurs
twice, has $a_Z=2$, and gives zero. To see the last
assertion, the trace at that block of $FA_\pm$ is two,
since every nonline is represented by an off-diagonal
matrix. Thus $S_{A_+,Z}=S_{A_-,Z}$ there.
No other label over a line can contribute at twist one,
since the involution has negative sign.
The displayed sum is zero or four. Both induction
columns forming $w$ are invariant at every odd prime,
since their codegrees have two-power norm. Thus
$J^2 w=A^2w$ with $A^2$ a projection as in
Lemma~\ref{lem:dyadicweights}. If the sum were zero
we would have $(w,Jw)=1/2=\|Jw\|^2$, forcing
$Jw=J^2w$ on this subspace where the eigenvalues
are $0,1,-1$. Yet
\[
      (v,Jw)=-\tfrac12,\qquad
      (Jv,Jw)=xy-y^2>0
\]
by the two pairs. So there is exactly one term with
$B_Z=\pm2$ and $\|Jw\|=1$. Now $(Jv,Jw)=0$, or
\[
             0=\frac{M/u-1}{4}+\frac{b_Z B_Z}{8u}.
\]
Consequently $b_Z=M-u$. It divides $8u$ and is
coprime to $u$, so $M-u\le8$. This leaves just
$M=7,u=5$.

Finally use \eqref{eq:dyeight} at $\xi=e^{2\pi i/8}$.
All terms there are over nonlines alone. We obtain
\begin{equation}\label{eq:eighthinteger}
  \sum_{\theta_Z=\xi} B_Z^2=12,\qquad
  \sum_{\theta_Z=\xi} b_Z B_Z=-20,\qquad
  \sum_{\theta_Z=\xi} b_Z^2\le60 .
\end{equation}
For the first two equalities,
$AC^2w=Jw$, so the right sides of
\eqref{eq:dyeight} are $1+1/2$ and $0-1/2$.
For the last inequality use
\[
             J^2+AC^2\ \preceq\ I+J .
\]
Indeed for the joint eigenvalues $a=0,\pm1$ of $A$
and $c$ of $C$, this says $(a^2+a)c^2\le1+ac$,
true for $c=1$ and $|c|\le1/5$. Thus the relevant
right side is at most $1-7/10=3/10$.
This proves \eqref{eq:eighthinteger} after inserting
\eqref{eq:dyadpure}.

There must be precisely three nonzero $B_Z$, each
of absolute value two. At each one $b_Z$ is two
modulo four, divides forty and has square at most
sixty. It is therefore two. The middle sum has
absolute value at most twelve, a contradiction.
\end{proof}
\section{Four lines with nonregular orbits}\label{sec:fourfixed}
We continue to assume $D$ irrational and the universal grading
trivial. Let the group of lines $G$ have order four. In the
graded cases of Theorem~\ref{thm:irrgraded} the four nonlines
already form a regular orbit. Suppose
there is a fixed simple outside $G$. We treat the actions with
four or two fixed points. A single fixed point is impossible
by the orbit sizes. The pointed associator is trivializable.
The lines are central in the ring, since the only possible
nontrivial orbit is a unique pair and duality preserves it.
The same applies upstairs to the positive lifts of the lines,
by the signs of dimensions. Both orders are commutative.
Indeed the summand for the trivial character of $G$ has
dimension five or four with at least two scalar characters,
and the other summands have dimension at most two. Here
both dimension fields contain $K$. For the signed field
this follows also from the Perron induction label upstairs,
of spherical dimension $E/D$. Thus when both dimension
orbits have size two the two fields coincide.

\subsection{Line multiplicities in the two orders}
Here are the precise overlap formulas we use. In the center
of the sphericalization put $m=I(1)$, $w_g=I(g)$ for the
positive lifts, $P$ the ordinary Perron label, $J$ the
central sign object and
\[
     q_Z=2S_{P,Z}=\FPdim(FZ)/D.
\]
Subscripts $o,s$ on vectors denote ordinary and signed
sectors. For $\delta\in\widehat G$ let $m_\delta$ be the
sum of the induction labels restricting to $\delta$.
Write $n_{i,g}=[F A_i:g]$, with $i$ ranging over induction
labels. Then
\begin{equation}\label{eq:linecount}
\begin{split}
 \sum_{i\in m_{\delta,o}}q_i
    &=\sum_{i\in m_{\delta,s}}q_i=1/4,\\
 M_{\delta,g}:=\sum_{i\in m_{\delta,o}} n_{i,g}
    &=\sum_{i\in m_{\delta,s}} n_{i,g},\qquad
 H_{hg}:=\sum_\delta\delta(h)M_{\delta,g}=H_{gh}.
\end{split}
\end{equation}
For the first identity we use $q_i$ here for the weight of
the corresponding label, on either sector.
Indeed $Sw_g=\sum_\delta\delta(g)m_\delta$ by induction,
so $Sm_\delta$ is the Fourier average of the $w_g$.
Also $S(m_{\delta,o}-m_{\delta,s})=JSm_\delta$, which is
zero on $m$ since $\varepsilon g$ cannot fix any positive
lift. Evaluate at $P$, using \cite[Lemma~3.8]{R7}. For the
second identity, pair $S(m_{\delta,o}-m_{\delta,s})$ with
$m_\eta$ for each $\eta$ and use symmetry of $S$ and Fourier
inversion. The symmetry of $H$ follows by evaluating the
symmetric bilinear form $w_h^{\mathsf t}S w_g$.

In either sector the Gram matrix of the $w_g$ is
$L_{gh}=\#\{U:gh^{-1}U=U\}$ in the original category, by
adjunction and the disjointness just used, as in
\cite[Theorem~3.9]{R7}. Each allowed twist in $w_g$ has
$q$-weight $1/|g|$ in each sector, where $|g|$ denotes the
order. This follows by evaluating the Fourier moments at
$P,JP$ as in Lemma~\ref{lem:sixfixed}. If $g$ is an involution,
the only twists are $1,-1$. Denote by $w_g^+$ the twist-one
part, taking a single sector. For two involutions we have
\begin{equation}\label{eq:lineplus}
              (w_g^+,w_h^+)=(L_{gh}+H_{gh})/2 .
\end{equation}
Indeed $STw_g=Tw_g$ on the full vectors by
$STS=T^{-1}ST^{-1}$ applied to $Sw_g$. In pairing $Tw_g$
against $w_{h,o}$, applying $S$ replaces the latter by
$(1+J)Sw_h/2$, whose $J$-term contributes zero. This gives
$H_{hg}$, and likewise for the other sector.

The entries $n_{i,g}$ for an involution are constant on
character orbits by the rationality of $Sw_g$ and the
Galois symmetry on induction. In particular $w_g$ misses
the entire dimension orbit of either sector. In the ordinary
sector it misses the Perron orbit, and in the signed sector
the vacuum orbit, by \cite[Lemma~3.8]{R7}.
If a line character extends by zero with no other extension,
its label has weight $1/4$ in each sector. Hence at most one
such label occurs in $w_g$ for a nonidentity $g$ with
$L_{1g}=4$, since two exhaust the weight without the
required overlap. For $L_{1g}=2$ and $g$ an involution the
same conclusion holds. Indeed if two such copies exhaust
the weight their squared norm is two or four, whereas
\eqref{eq:lineplus} gives $5-b$ for $b$ copies negative
on $g$. For two distinct copies this is at least three,
and for a double copy it is odd.

\subsection{An exchanged pair}
Let $s$ fix the pair $P_0,P_1$, with $t,u=st$ interchanging
them. Write $X,Y$ for the full fixed points. In either
order there are two labels $B_1,B_2$ negative on $s$,
extended by zero, two labels $C_1,C_2$ restricting to the
character with kernel $\langle s\rangle$, and four over
the trivial character. On $P_0,P_1$ a $C$-row has entries
$z,-z$. Either these are purely imaginary with $z^2=-2$,
or the two values at $P_0$ solve
\[
                        z^2=2+cz,\qquad c\in\Z .
\]
This follows by projecting $P_0^2$ to the character summand.
In the imaginary case the coefficient of $z$ vanishes by
duality. The codegrees are $4+2|z|^2$.

Let $a$ be the number of $B$-copies and $k$ the number of
$C$-copies over $s$ on induction in one sector. Then
\begin{equation}\label{eq:fourak}
           (a,k)=(0,1),\ (1,1),\ (0,2).
\end{equation}
For cyclic $G$, $a=0$ by duality and neither generator
can occur on a $B$ by its twist-one mass. Thus $H_{st}=2$
and $H_{ts}=4-2k$, whence $k=1$. For the Klein group index
$B_t,B_u$ by their kernel generators. Put $x_i=n_{B_i,s}$.
The numbers of $B$-copies over $t,u$ are
\[
                    k+x_u-1,\qquad k+x_t-1
\]
respectively by symmetry of $H$. These are zero or one,
and $x_t+x_u=a\le1$, giving \eqref{eq:fourak}.

\begin{liprop}[Descent, {\cite[Proposition~5.19 and its proof]{LI}}]
\label{li:descent}
For a complex fusion category put $K=\Q(D)$.
All codegrees $f_V$ of both quotient orders belong to this totally
real abelian field. For a cyclotomic automorphism $g$ and the
signed dimension character $e$ put $U_g=F A_{ge}$ in the
sphericalization. In either quotient the central value
$\varphi_V(U_g)=f_V/g(f_V)$ is a unit. The same identity holds
in a spherical category with its own dimension character and
induction labels.
The ratio $\alpha=E/D$ is a totally positive algebraic integer
and $\alpha\le g(\alpha)$, since $E/g(E)\le D/g(D)$.

Suppose the signed codegrees outside the orbit of $e$ are
rational. If $[K:\Q]\le3$ or $D$ is a unit at a dyadic place, there is
a pseudo-unitary Galois conjugate, hence a spherical structure
on the original category. For $[K:\Q]=2$ the inequality
$\Tr_{K/\Q}(1/D)\le\Tr_{K/\Q}(1/E)$ suffices without the
rationality hypothesis.
\end{liprop}

\begin{lemma}\label{lem:fourone}
The case $(a,k)=(0,1)$ is impossible. In particular the
four lines cannot be cyclic in the case of an exchanged pair.
\end{lemma}
\begin{proof}
There are at most two available trivial-character labels in
each sector for the three remaining shared copies over $s$.
By \eqref{eq:lineplus} their multiplicities are two and one,
using up the norm. The two dimension fields are quadratic.
The $C$-rows are rational since just one occurs, hence have
$z=\pm1,\mp2$. Every remaining codegree is rational in
both orders. Pass to a positive conjugate by
Proposition~\ref{li:descent} and use induction in the category
itself. In particular the weights are now reciprocal
codegrees. Let $h,f$ be the
codegrees of the doubled and single trivial-character label,
and write $b$ for the codegree of the shared $C$. Thus
\[
       2/h+1/f=1/2-1/b,\qquad
       \Tr_K(1/D)=1/h+1/b-1/4>0 .
\]
Also $h$ is even since the sum of the two $B$-entries of
the doubled label in $S$ is $(1-2)/2$ and its product by
$h$ is integral. At $b=12$ we need $24/5<h<6$.
At $b=6$ we need $6<h<12$, giving $h=8,f=12$ by
integrality.

A rational row on $X,Y,P_0$ at $f=12$ has squared length
eight with weights $1,1,2$. A last entry $\pm2$ would
force a line by orthogonality to dimension. Thus the row
is $(\pm2,\pm2,0)$. At eight it is either supported on one
fixed point or has three signs. In the latter case its
inner product $-4$ with the twelve-row forces opposite
signs on the first two positions relative to that row.
Consequently $d_{P_0}=3$ by the two inner products with
dimension. The dimensions $d_X,d_Y$ then differ by two
and are irrational. The product $P_0P_0^*$ cannot use
either, but $3\nmid9-2$.

In the first case the two fixed dimensions are two and four.
Together with $G$ they give a subcategory of dimension
$24$, by irrationality of $p=d_{P_0}$. The pair is one
module summand and $p^2=12+mp$ by the regular matrix formula
in Lemma~\ref{lem:mass}, with $m$ odd by the $C$-rows.
Applying \eqref{eq:avgtrace} to the identity gives
$p^2/12\in\Z+\Z p$, impossible.
\end{proof}

\subsection{The line action on differences}
We give a second interpretation of
the counts in \eqref{eq:linecount}. At a simple $U$ fixed
on both sides we use $b_U(h,g)$ for the commutator of the
left and right stabilizer actions, as in Lemma~\ref{lem:gap}.

\begin{lemma}\label{lem:linecomm}
For $G$ Klein, $g\ne1$, the multiplicities $M_{\delta,g}$
are the character multiplicities of a signed permutation
action of $G$ on the $g$-fixed simples. At a vertex $U$
fixed also by $h$, the coefficient of $h$ there is
$b_U(h,g)$. In particular
\[
                H_{hg}=\sum_{U:gU=hU=U} b_U(h,g).
\]
\end{lemma}
\begin{proof}
Take right modules over $1+g$ upstairs. On the differences
of the two right structures on each fixed simple lift,
the multiplicity of the row $i$ is $n_{i,g}$ by the proof
in Section~\ref{sec:onepair}. Explicitly, on maps from
$F A_i$ to $1+g$ the invariant part of maps to the unit
has dimension $\mathbf1_{i(g)=1}$. This is exactly the
contribution of the free module space. The part of maps
to $g$ is fixed since the crossing acts by twist, so gives
$n_{i,g}$. This holds for either value of $i(g)$.
The action of $h$ permutes the differences with signs
and the sign at a fixed point is the change in the
right $g$-structure under left translation. The two lifts
give the same signed action, since the central sign line
interchanges them. Divide the character by two and use
\eqref{eq:linecount}.
\end{proof}

\paragraph{The relative center at the common stabilizer.}
Take the relative center of the sphericalization at the
positive lift of $s$. Its lines are
$G\times\langle\varepsilon,z\rangle$, with the trivial
crossings chosen on $G$ and $z$ the sign on the crossing.
The associator on the lifted pointed group is trivializable,
as is seen from the positive pointed subcategory and the
central sign lift. Every simple has two relative lifts,
interchanged by $z$. We use either of the two values of
$\varepsilon$ and put $z=-1$ in the based algebra. This
gives dimension eight. Use the trace rescaled by four,
so the representatives of the eight original simples are
orthonormal. Call the codegrees for this trace the
normalized codegrees in this calculation.

We recall the identification in Lemma~\ref{lem:relativeCodegrees}.
The modular category for the relative center is the product
of the old modular category and the reversed pointed double
of $\langle s\rangle$. A label $Z$ over $s$ contributes with
the second factor a lift of $s$. Its crossing is chosen
uniquely by $\theta_Z$ and the multiplicity is $[FZ:s]$.
Indeed the two possible characters decompose the maps
to $s$, and the action on these maps is the twist, as
in Lemma~\ref{lem:linecomm}. Equivalently the induction
labels have twist one, so at most one of the characters
can occur. On the corresponding module $z$ acts by $-1$
and the lift of $s$ with trivial crossing by $\theta_Z$.
These are the two monodromies in the pointed double.
The $\varepsilon$-value is the original sector sign, by
the central lift from the first factor. The normalized
codegree is $E/\dim Z$ because the global dimension of
the relative center is $4E$. In particular at a shared
induction label it is the original codegree $f_i$ of
its order. This correspondence respects Galois permutations
on induction, since the pointed double has rational $S$.

\begin{proposition}\label{prop:foursingle}
In the case of an exchanged pair, $(a,k)=(1,1)$ is impossible.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:linecomm} just one $s$-fixed simple has
$b_U(s,s)=-1$. The two members of the exchanged pair have
the same sign by translation, so their sign is positive.
Thus in the algebra above the two-dimensional span of the
pair has $s=1$ and contains both $t$-values under left
multiplication. But the $B$ shared over $s$ gives a
one-dimensional representation with $s=1$ and normalized
codegree four. Its line idempotent already accounts for
its whole row norm. In more detail, if $e$ is the
idempotent for its character of $G$, then the rescaled
trace has $\tau(e)=1/4$, entirely used by this scalar.
So $e$ is the primitive idempotent of this scalar
representation and $e$ times any nonline is zero, a
contradiction on the pair.
\end{proof}

\subsection{Two three-dimensional summands}
\begin{lemma}\label{lem:fourforms}
In the case $(0,2)$ the full fixed points are self-dual.
Up to interchanging them, $b_X$ is nondegenerate and $b_Y$
has $s$ in its radical. On $P_i$ the commutator at $s,s$
is trivial. In either order the dimension entries on
nonlines are divisible by two in the algebraic integers,
and $8\mid D,E$.
\end{lemma}
\begin{proof}
There are no $B$-copies over $s$, so $b_U(s,s)=1$
at all four vertices. Over each of $t,u$ there is one
$B$ and one other row. Thus exactly one of $b_X(s,t)$,
$b_Y(s,t)$ is negative. Duality transposes the commutation
forms, since it exchanges the two sides and the values
are signs. If the fixed points are dual to one another
then two trivial-character rows are nonreal, as these
alone can distinguish them. This uses both available
places, and they cannot occur singly over $t$ or $u$.
Hence a $C$-row occurs over each. The diagonal sign
$b_X(t,t)=b_Y(t,t)$ is therefore negative, as is the
common sign at $u,u$. But $b_X(s,t)b_X(t,s)=-1$
would make these two signs opposite.

Now both forms are symmetric. The nontrivial off-diagonal
entry at $s,t$ gives the stated nondegeneracy. To check
the divisibilities, apply the insertion argument of
Lemma~\ref{lem:klein2} upstairs, using the positive lifts
of the stabilizer. The four character spaces of $U^*U$
for $U=X,Y$ each have spherical dimension $e_U^2/4$,
where $e_U$ denotes the positive spherical dimension of
a lift. Thus $2\mid e_X,e_Y$. For ordinary dimensions
choose a left involution and a right involution with
trivial mutual commutator. This makes the object a
bimodule between the two order-two algebras. Its
dimension divided by two is integral, by taking the
relative product with its dual and using the bimodule
dimension formula of Lemma~\ref{lem:mass}. At $P_i$ the two actions
of $s$ commute, giving ordinary divisibility by two in
the same way. For the signed dimension $p=e_{P_i}$,
one of the insertion spaces has no line and dimension
$p^2/2$. Thus $p^2/2$ is in $2\mathcal O+\Z p$ in the
algebraic integers $\mathcal O$, giving $2\mid p$ by
valuation.

For $X$ the four lines have different insertion
characters and for $Y$ some insertion character has
no line. Consequently $e_X^2/4\equiv1$ and
$e_Y^2/4\equiv0$ modulo two, giving $8\mid E$.
For ordinary dimensions, nondegeneracy makes both
fixed-point coefficients of $X^2$ divisible by four
and each coefficient on the pair even, by translation
of the insertion characters. Thus $d_X^2/4\equiv1$
modulo two. For $Y$ use the left group of order four
and a right radical of order at least two. Choosing the
twisted pointed algebras with the respective action
cocycles makes $Y$ a bimodule, so $8\mid d_Y^2$
by the same dimension calculation. This gives $8\mid D$.
\end{proof}

We consider the $s=1$ part, corresponding to $w_s^+$.
It has dimension six. The two idempotents for $t=1,-1$
support respectively $Y,X$, on both sides, by the
commutators with $s$. More explicitly, on a relative lift
of a fixed point $U$, left translation by $t$ changes
the relative crossing by $b_U(t,s)$, and right translation
by $b_U(s,t)$. This follows by moving the chosen crossing
of $s$ past the left or right identification. The two
lifts of $P_0,P_1$ used as representatives are chosen
to be left translates under $t$.

If the right action of $t$ on the pair differs from the
left, it is its negative. There is then a one-dimensional
space in each off-diagonal corner, with diagonal corners
of dimension two. Thus there is one matrix block and two
scalars, one on each idempotent. Let $B$ be the normalized
matrix codegree. At the $X$ position let $x$ be the
sole potentially nonzero diagonal entry of its matrix.
The diagonal matrix coefficient has norm squared
$B=4+|x|^2$. The trace $x$ is integral by Galois
invariance, and nonzero by orthogonality with the scalar
row on that idempotent. The scalar row has codegree
$4+16/x^2$ by the same orthogonality. The corresponding
statement at $Y$ gives the same scalar codegree.
The double copy on induction cannot be a $C$: the two
$C$-rows would then be individually rational, of codegrees
six and twelve, neither $4+x^2$. Thus the two scalar
rows are the two $C$-labels. Their different rational
$t$-values prohibit Galois exchange, again giving six
and twelve, a contradiction to equal codegrees.

In the remaining case the two summands have dimension
three and are commutative. Thus the four shared labels
over $s$ are distinct and there are two further labels
of twist one. Both dimension fields are quadratic since
two trivial-character rows are shared. In each
three-dimensional summand the three reciprocal normalized
codegrees sum to $1/4$ by the line idempotent. Therefore
the two $C$-labels are separated since their reciprocal
codegrees already sum to $1/4$. They are individually
rational and have codegrees six and twelve.

\paragraph{The two extra labels.}
In one summand write $L$ for its fixed point $X$ or $Y$.
A row there has normalized codegree
\[
                   4+|r|^2+2|p|^2
\]
where $r,p$ are its values on $L,P_0$. The rational
$C$-label at six or twelve therefore has $r=0$ and
$p=p_0$ of absolute value one or two respectively.
The other two rows both have $p=-2/p_0$ by orthogonality.
This is also the coefficient of $L$ in $P_0L$ in this
summand: evaluate the product on the two rows and subtract.
It has the parity of $[P_0 L:L]$ downstairs. For $L=X$
the latter is even by Lemma~\ref{lem:fourforms}, or by
inserting $s$ and translating by $t$. Thus the six goes
with $X$, the twelve with $Y$.

The remaining two $r$-values satisfy $r\overline{r'}=-N$,
with $N=12,6$ for $X,Y$ respectively. They are either a
dual pair $\pm i\sqrt N$ or the roots of
$r^2=N+br$ with $b\in\Z$, by their integral trace. In
the $Y$-summand the normalized codegrees $6+|r|^2$ have
dyadic valuation at most two. Indeed in the real case
they are $12+br$. For $b$ odd the two valuations are
zero and one by the norm $6(b^2+24)$, and otherwise
$v_2(r)=1/2$.

On the other hand, each extra label $Z$ in $w_s^+$
has precisely one line over the sphericalization.
Indeed each of $w_t^+,w_u^+$ shares a $B$ and one of
the other four induction labels used over $s$. Its
overlap with $w_s^+$ is one by \eqref{eq:lineplus}.
Negative lifts of lines are absent by adjunction against
$w_s$. Thus $\dim Z$ is a dyadic unit by
Lemma~\ref{lem:fourforms}, so $E/\dim Z$ has valuation
at least three. Both extra labels belong to the
$X$-summand. The two trivial-character labels off the
dimension orbit are therefore precisely the remaining
$Y$-labels. In either original order, writing $N_0=D$
or $E$ for its dimension codegree and $h,h'$ for the
two other codegrees over the trivial character, we obtain
\begin{equation}\label{eq:fourtraces}
       1/h+1/h'=1/6,\qquad
       1/N_0+1/N_0'=1/12 .
\end{equation}
Here the prime on $N_0$ denotes the other embedding,
including a repeated value.

\begin{lemma}\label{lem:fourratio}
The two $Y$-labels have rational codegrees in both orders.
\end{lemma}
\begin{proof}
Suppose otherwise. Then $r^2=6+br$ as above and $h=6+r^2$.
Since $h/h'=r^2/6$ is an algebraic unit we have
$6\mid b^2$ by its trace. Write $b=6n$, $n\ne0$.
The field $K$ contains the codegrees, so
\[
         K=\Q(\sqrt{3(3n^2+2)}),\qquad
         c=\disc K=12\operatorname{sf}(3n^2+2).
\]
For odd $n$ the squarefree part is five modulo eight,
and for even $n$ it is even. Apply Lemma~\ref{li:projection}
to the normalized difference of the two vacuum translates
upstairs. Projection of its $S$-image onto these two
$Y$-labels alone gives
\[
       \frac14(1/h-1/h')^2
       =\frac1{144}\frac{3n^2}{3n^2+2}<1/c .
\]
The inequality is strict since the ordinary dimension
pair also contributes. For $|n|=1$ the conductor is
sixty. Otherwise $c<168$, and the squarefree part is
two modulo three. This leaves $c=24,60$.

Take the determinant on the four trivial-character rows
at $1,X,Y,P_0$, with column weights $4,1,1,2$. Both pairs are in $K$ and are
interchanged together. Hence $N_0N_0'hh'/8$ is a square.
Since $hh'=6(b^2+24)\sim6c$, we have
\[
             R+R^{-1}+2\sim3c,\qquad R=N_0/N_0',
\]
using \eqref{eq:fourtraces}. For a totally positive unit
$R$ the left side is a square or is in the squareclass
of the same expression on the fundamental totally
positive unit. This follows by factoring $(R+1)^2/R$.
The units at $24,60$ are $5+2\sqrt6,4+\sqrt{15}$
respectively by the elementary Pell equation. They give
classes three and ten, whereas the required classes are
two and five. This proves the lemma.
\end{proof}

\begin{theorem}\label{thm:fourpair}
A rank-eight complex fusion category of irrational dimension
with four lines and one exchanged pair of nonlines does
not exist.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:fourratio} and Proposition~\ref{li:descent}
we can take a positive conjugate. The two $Y$-labels
on the original side have real characters since the
two $C$-rows are rational and all nonlines self-dual.
If they were exchanged by Galois, so would be their
relative labels. Those labels must take real values too:
the field of the relative row equals the field of the
original row, by the pointed double description and
rationality of the second label. Thus $r=\pm\sqrt6$
since the codegrees are rational. In the original ring
the difference of the two integral character rows is
$2\sqrt6$ times an integral vector. Its squared norm
is $24$, so it is supported at one position only,
impossible by orthogonality to dimension.

The two relative values are therefore integers of
product $-6$, giving $(h,h')=(7,42)$ or $(10,15)$.
The six has a unique dyadic partner of even codegree
by Proposition~\ref{li:conductor}. This partner must
belong to the two rows just found, since no other row
has the same residue on $P_0$. Its entries on $X,Y$
are even and that on $P_0$ is odd. Write the two
original triples, even codegree first, and use the
weighted inner product $-4$. The possibilities up to
interchange of fixed points and simultaneous column
signs are
\[
 \begin{array}{c|rrr|rrr}
 10,15&0&2&1&0&-3&1\\
 42,7&0&6&1&0&-1&1\\
 42,7&2&4&3&1&0&-1
 \end{array}
\]
by the norms. In the first two cases the pair dimension
and one fixed dimension are rational. Together with
the lines they give an integral rank-seven subcategory
by positivity. This is impossible by
Theorem~\ref{thm:irrone}.

In the last case write $a$ for the sign of the first
column and $c$ for the sign of the last column. At the
seven-row the value on the second indicator vector is
one by dyadic isolation \cite[\S14.1]{R7}. Thus the
first fixed point has indicator $-a$ and both pair
members have indicator $c$. In $P_0^2$ the coefficients
at the pair differ by one in absolute value, by the
$C$-rows. Hence $c=1$ by \cite[Lemma~3.6]{R7}. For
the first fixed point $W$, evaluating $W^2$ at the
seven-row shows $[W^2:W]$ odd, since the pair contributes
an even number. Thus $a=-1$ by the same lemma. But
orthogonality now gives $d_W+2d_{P_0}=4$, impossible as
$d_W\ge2$ and $d_{P_0}>1$.
\end{proof}

\subsection{Four full fixed points}
\begin{proposition}\label{prop:fourall}
With four lines and $D$ irrational the lines cannot
fix all four remaining simples.
\end{proposition}
\begin{proof}
Only the Klein case remains by \cite[Theorem~3.9]{R7}.
For each nonidentity $g$, exactly one of the three
labels extending nontrivial characters by zero occurs
in $w_g$ in each sector. Indeed at most one can occur.
If none occurs we must place four copies on at most
three trivial-character rows after removing the
dimension orbit. By \eqref{eq:lineplus} they use
the whole norm six with multiplicities $2,1,1$.
Their weight is strictly below $2/4$ by
\eqref{eq:linecount}, a contradiction.

Consequently for each $g\ne1$ precisely one fixed
simple $U$ has $b_U(-,g)$ nontrivial, by
Lemma~\ref{lem:linecomm}. A nonzero form on the
two-dimensional space over $\F_2$ contributes either
two or three such $g$. Hence there is just one
nonzero form. It is nondegenerate and symmetric by
duality. Choose $s\ne1$ with $b_U(s,s)=1$ for this
form, using linearity of the diagonal in characteristic
two. On passing to the relative center at $s$ as
above and setting $z=-1$, the lines act on the four
fixed-point representatives by $b_U(-,s)$ at $U$
and by the trivial character at the other three.
Both characters trivial on $s$ therefore occur.
But the shared codegree-four label over $s$ needs
one of them to be absent, exactly as in
Proposition~\ref{prop:foursingle}.
\end{proof}

\subsection{Two exchanged pairs}
\begin{theorem}\label{thm:fourirr}
Every rank-eight complex fusion category of irrational
dimension with four lines has a regular orbit on its
nonlines. With trivial universal grading the six rings
in Section~\ref{sec:regfour} are therefore exhaustive.
\end{theorem}
\begin{proof}
There remain two left orbits of size two.
We first show that the right orbits are the same.
In the ordinary complex algebra $R$ let $e$ be the
average of the four lines. Then $\dim eR=3$, the
number of left orbits on the whole basis. In a matrix
summand of size $m$ the contribution to this dimension
is $m$ times the rank of $e$ there. The Perron row
and a distinct conjugate each contribute one, since
$D$ is irrational. Thus $e$ vanishes on all matrix
summands of size greater than one and is central.
Comparing the supports of $eP$ and $Pe$ for any
nonline $P$ proves the assertion.

If duality exchanges the two orbits, all four nonlines
have the same dimension $u$. For any line $g$ one has
$[P^2:g]=[P:gP^*]=0$. Thus $u^2$ is a positive
integral multiple of $u$, contrary to the irrationality
of $D=4+4u^2$. Duality therefore preserves each pair.
The actions of the lines on either pair agree, since
duality on the pair commutes with each permutation
of the pair, and every such permutation is its own
inverse. The actions agree also
on positive lifts upstairs, by the signs of dimensions.

Suppose the stabilizers are distinct. Then the line
group is Klein. Write $h,k$ for the stabilizer
generators and $s=hk$. For $g=h,k,s$ denote the
nontrivial character with kernel $\langle g\rangle$
by $\chi_g$. The summands over the trivial character
and $\chi_h,\chi_k,\chi_s$ have dimensions $3,2,2,1$
respectively, so the two orders are commutative.
The overlap formulas \eqref{eq:linecount} and
\eqref{eq:lineplus} apply, the latter being needed
only for $h,k$, whose pointed restrictions are trivializable
by the existence of fixed points.

Use just the ordinary sector. The vectors $w_h,w_k$
have disjoint support
since $L_{hk}=0$. Each shares two copies with induction
at the unit. Since $w_s$ shares none, symmetry gives
$H_{s,h}=H_{s,k}=0$. Thus each shares one row over the
trivial character or $\chi_s$ and one over $\chi_h$ or
$\chi_k$. At most one trivial-character row is available
outside the ordinary dimension orbit since $D$ is irrational. Relabel so that $w_h$ uses
it and $w_k$ uses the $\chi_s$-row. Now
$H_{hk}=H_{kh}=0$ by \eqref{eq:lineplus}, so both use
$\chi_h$, necessarily at its two distinct rows.
As $H_{kk}=-2$, the squared norm of $w_k^+$ is three,
giving just one further label $Z$ with multiplicity one.

Use spherical weights $\dim Z/E$ upstairs. Their total
on $w_k^+$ in this sector is $1/2$. Indeed with weights
$S_{1,Z}=\dim Z/(2E)$ the moments of orders one and two
on the full $w_k$ are $0,1$ by \cite[Lemma~3.8]{R7},
and with $S_{J,Z}$ both vanish since neither $k$ nor
$k^2$ contains $\varepsilon$. Project first to the
ordinary sector and then to twist one. The $\chi_s$-row costs
$1/4$ and the two $\chi_h$-rows together cost $1/4$.
Hence $\dim Z$ equals the dimension of the $\chi_h$-label
shared over $h$. This is impossible modulo any maximal
ideal above two. Indeed the former has only the line $k$
in its restriction, and the latter exactly $1+h$, by
the overlaps and by adjunction excluding negative lifts.
For every nonline lift $X$ insert its stabilizing
involution on $X^*X$ as in Lemma~\ref{lem:gap}.
The insertion has trace zero by taking partial trace
on the second factor, and may be normalized to square
to the identity. Thus both eigenspaces have spherical
dimension $(\dim X)^2/2$, an algebraic integer.
In particular $\dim X$ vanishes in the residue field.

Write $\langle s\rangle$ for the common stabilizer and
$t,u$ for the lines outside it. The lines are central
in the ring. The summands for the two characters trivial
on $s$ have dimension three each and the remaining two
have dimension one, in both orders. Thus both orders
are commutative. We continue to use the ordinary sector.
The argument of \eqref{eq:linecount}
and \eqref{eq:lineplus} applies unchanged to $w_s$.
It uses a fixed object only for the line being projected
onto its twists. Write $B$ for the two labels negative
on $s$ in this sector. At most one copy from them occurs
over $s$. But $H_{ts}=H_{us}=0$ since $t,u$ fix nothing.
Thus the two $B$ counts are equal, by subtraction of
the two identities, and both zero.

Now two shared copies are over each character trivial
on $s$. Over the trivial character only one label is
available outside the dimension orbit, so this label
is doubled, with rational codegree $h>4$. The norm six
in \eqref{eq:lineplus} leaves just two single copies
over the other character. If $j$ is the codegree of
the omitted row over that character, then
\[
                2/h+1/4-1/j=1/2 .
\]
Indeed this time use spherical weight $\dim Z/E$ upstairs.
On induction it is exactly the reciprocal codegree
in the relevant order. Its total on $w_s^+$ in each
sector is $1/2$, by the indicator moments at the vacuum
and at $J$ as in \eqref{eq:linecount}: the moments for
$J$ are zero since the only line under it is
$\varepsilon$. The reciprocal mass of either character
is $1/4$ by the trace of its line idempotent.

It follows that $h<8$. But the upstairs $S$-entry
between the doubled label and either $B$ is $-1/8$,
since the only line terms under the former are $1+2s$.
Multiplication by $2h$ gives an algebraic integer.
Hence $4\mid h$, a contradiction. This proves the
theorem by Proposition~\ref{prop:fourall} and
Theorem~\ref{thm:fourpair}.
\end{proof}
\section{Exclusion of degree seven}\label{sec:septic}

\begin{theorem}\label{thm:septic}
There is no complex fusion category of rank eight for which
$[\Q(D):\Q]=7$.
\end{theorem}

Suppose there is such a category. Put $K=\Q(D)$ and $G=\Gal(K/\Q)$.
The two dimension characters each generate $K$, since their fields
contain $K$ and have degree at most eight. Thus the two rational
algebras are $K\times\Q$. Use $H,h$ for the dimension and the
rational codegree, respectively. For $(H,h)=(D,f)$ or $(E,g)$ put
\[
 p_i=1/i(D),\quad q_i=1/i(E),\quad
 s=\sum p_i=1-1/f,\quad t=\sum q_i=1-1/g .
\]
Here $i\in G$ and $0$ denotes the identity in additive notation.
We have $f,g\ge6$ by \cite[Proposition~2.6]{R7}.
The six nontrivial characters of $G$ have common conductor $c$.
A prime different from seven in $c$ occurs to exponent one and
is $1\bmod 7$. Seven can occur only through $49$. Thus $c$ is
odd, $c\ge29$ and $\disc K=c^6$.

\subsection{Two small reciprocal dimensions}
Let $x$ be either $p$ or $q$, put $s_x=\sum x_i$ and let $S_j(x)$
denote the sum of its $j$ smallest entries. The projection bound
in Theorem~\ref{li:fourier} at odd conductor gives
$|\widehat x(\eta)|\le c^{-1/2}$ for $\eta\ne1$, where
$\widehat x(\eta)=\sum_i\eta(i)x_i$. Hence
\begin{equation}\label{eq:sevenpartial}
 7 S_j(x)\ge j s_x-\sqrt{6j(7-j)/c},\qquad
 7 S_2(x)\ge2s_x-6.990/\sqrt c .
\end{equation}
Indeed Parseval bounds $\sum(x_i-s_x/7)^2$ by $6/(7c)$,
and the centered indicator of $j$ positions has squared norm
$j(7-j)/7$. For the second bound apply Fourier inversion directly
to two positions. The sum of the six absolute factors is
$4\sum_{a=1}^3\cos(a\pi/7)<6.990$. Throughout this section
decimals in bounds denote rationals. For instance the three
cosines are between $.9009,.9010$, between $.6234,.6235$ and
between $.2225,.2226$, respectively, by sign changes of
$8z^3-4z^2-4z+1$ at the first and third pairs and of
$8z^3+4z^2-4z-1$ at the second pair.

Let $I_H$ be the index in $\mathcal O_K$ of the dimension image of
the corresponding order. The kernel is spanned integrally by the
rational character row, viewed in the based metric, because its
unit entry is one. Its squared length is $h$, so the projected
order determinant \cite[Lemma~2.5]{R7} gives
\begin{equation}\label{eq:sevenindex}
 N(H)=h c^6 I_H^2.
\end{equation}
We claim that
\begin{equation}\label{eq:sevenmin}
 \min_i x_i < \frac1{8000 I_H^2}.
\end{equation}
Otherwise lower bounds on the successive partial sums, in
thousandths, are
\[
  1/(8I_H^2),\quad 52,\quad 132,\quad 250,\quad
 389,\quad 555,\quad 833
\]
by \eqref{eq:sevenpartial} at $s_x\ge5/6$. The increments after
rescaling are increasing. Their product is at least
\[
 \frac{51\cdot80\cdot118\cdot139\cdot166\cdot278}
      {8000 I_H^2\,10^{18}}
 >\frac1{6\cdot29^6 I_H^2}.
\]
For an increasing positive list, lower bounds on initial sums with
positive increasing increments $a_i$ give $\prod x_i\ge\prod a_i$.
Indeed sum $\log(x_i/a_i)\ge(x_i-a_i)/x_i$ by parts.
This contradicts \eqref{eq:sevenindex}.

The singleton bound now implies $c<71$, so $c=29,43,49$.
In all three cases two is inert, since $2^4\not\equiv1\bmod29$
and $2^6\not\equiv1$ modulo either $43$ or $49$.

\subsection{Descent}
We have $p_0=\min p_i$. At odd $N(D)$ the odd-norm theorem
\cite[Theorem~3.2]{R7} gives a pseudo-unitary conjugate. Its exponent
is odd by the categorical Cauchy theorem \cite[Theorem~3.9]{Cauchy}.
For inverse Frobenius $\sigma$ at two, the coprime indicator formula
in Proposition~\ref{li:rotation} gives
\[
 .052D < D(p_0+p_\sigma)=1+\sum_X d_X\nu_2(X)
                  \le2+\sqrt{7(D-1)} .
\]
Here $\sigma\ne0$ and we used $|\nu_2(X)|\le1$ and Cauchy--Schwarz
away from the unit. This is impossible for $D>8000$.

Suppose $N(D)$ is even. At the inert prime the image order has
residue field $\F_2$, $v_2(D)\ge2$ and $v_2(s)=-v_2(D)$
by \cite[Lemma~8.1]{R7}. To recall the argument, a full residue
field would separate the seven dimension rows from one another.
At least six would then be singleton residue blocks with nonintegral
reciprocal mass. The only proper subfield is $\F_2$, so
$2^6\mid I_D$. Equation~\eqref{eq:sevenindex} gives $7v_2(D)\ge12$.
The simultaneous induction units $D/i(D)$ have residue one.
Thus $2^{v_2(D)}/D$ has nonzero scalar residue and so does its
trace. In particular $4\mid f$, whence $f\ge8$, and
\begin{equation}\label{eq:sevenlarge}
 D>8000\cdot 2^{12}>32\,000\,000 .
\end{equation}

Transport the category to maximize $E$, so $q_0=\min q_i$. Write
$\alpha=E/D$ and $A=\Tr_{K/\Q}\alpha$. By simultaneous induction
\cite[Lemma~2.1]{R7}, $(\alpha,r)$ belongs to the signed order with
$r$ a positive integer. Its unit coefficient is $s+r/g=1$,
so $r=g/f$ and $t\ge s\ge7/8$. All $(i(\alpha),r)$ also belong
to this order. Thus $(0,7r-A)$ belongs to it. Applying the unit
coefficient yields
\begin{equation}\label{eq:septict}
                 A\equiv 7r\pmod g .
\end{equation}
If $E<D$, strict AM--GM gives $A>7$ by integrality and total
positivity. On the other hand $\alpha_0\le1$ and every $q_i$
with $i\ne0$ exceeds
\[
      b(t)=(2t-6.990/\sqrt{29})/7-1/8000
\]
by \eqref{eq:sevenpartial} and \eqref{eq:sevenmin}. Consequently
\[
 A=\sum_i p_i/q_i < 1+t/b(t).
\]
For $r=1$ this is at most $1+(7/8)/b(7/8)<15$, contrary to
$A\ge7+g$. For $r\ge2$ use $t\ge15/16$ to get $A<14$, contrary
to $A\ge7r$ since $g>7r$. Hence $E=D$ and we can work in the
positive spherical category.

\subsection{The second rotation}
Set $y_i=i(\sum_X d_X\nu_2(X)/D)$ and $Q=\sum_i y_i$.
The constant coefficient estimate \cite[Lemma~7.1]{R7} with
$L=s^2+7/f^2$ yields
\[
  Q\ge1-\frac4f+\frac{2/f^2}{1-L}
    =1-\frac4f+\frac1{f-4}\ge\frac34 .
\]
In the positive center the mixed estimate in Theorem~\ref{li:fourier} with Lemma~\ref{li:shell}
applied to $2S+ST^2S$ reads
\[
 \sqrt c\,|2\widehat p(\eta)+\widehat y(\eta)|
 \le\max\{|2+\eta(2)|,|-1+\eta(2)|,1\},\qquad \eta\ne1 .
\]
The three entries on the right come from the local pairs
$(1,1),(-1/2,1),(0,-1)$ at two. Since two is inert, $\eta(2)$
runs over all six nonidentity seventh roots of unity. In conjugate
pairs of arguments $2\pi j/7$, $j=1,2,3$, the maxima are less than
$2.738,2.028,1.950$, respectively. These follow by squaring and
using the cosine intervals above.

Fourier inversion at zero would now give
\[
 \frac52\le2s+Q
 \le 7\left(\frac2D+\sqrt{\frac8D}\right)
           +\frac{2(2.738+2.028+1.950)}{\sqrt{29}}
 <\frac52 .
\]
Here $|y_0|\le\sqrt{8/D}$ and the last inequality uses
\eqref{eq:sevenlarge}. This proves Theorem~\ref{thm:septic}.%

\section{The three characters beside a quintic field}\label{sec:quint}
Write $[K:\Q]=5$. Both orders are commutative with five
dimension rows, since a matrix block would cost at least four
more dimensions. The other three rows in each order have rational
integer codegrees. Indeed the codegrees lie in $K$, and a nonrational
one would require five rows. Both dimension characters generate
$K$, cyclic of degree five. Use $p_i,q_i,s,t,S_j$ as in
Section~\ref{sec:septic}, now with five positions. The common conductor
$c$ of the four faithful characters is a product of distinct primes
$1\bmod5$ and possibly $25$. We have
\begin{equation}\label{eq:q5start}
 c^4\mid N(D),N(E),\qquad 7/16\le s\le t,
 \qquad
 5S_j(x)\ge j\sum x_i-
 \begin{cases}
  4/\sqrt c&j=1,4,\\
  2\sqrt{5/c}&j=2,3
 \end{cases}
\end{equation}
for $x=p,q$. These are the order determinant, reciprocal mass
and Fourier bounds of Theorem~\ref{li:fourier}, \cite[Lemmas~2.1, 2.5 and~2.8]{R7}.
For two positions the four Fourier multipliers have absolute
sum $4(\cos(\pi/5)+\cos(2\pi/5))=2\sqrt5$.

\begin{lithm}[A scalar codegree three, {\cite[Theorem~6.13]{LI}}]
\label{li:three}
Suppose the rank is at least five, $D$ is irrational and one
quotient order has a one-dimensional character of formal codegree
three. Then each has exactly one such character, necessarily rational.
The Perron and signed dimension characters both generate
$K=\Q(D)$, which is quadratic. Three splits or ramifies in $K$
and $v_3(D)=v_3(E)=1$ at every place over three.
If the category admits a spherical structure, it has a
pseudo-unitary Galois conjugate.
\end{lithm}

\begin{lemma}\label{lem:q5small}
All six complementary codegrees, counting both orders, are at
least four.
\end{lemma}
\begin{proof}
By \cite[Lemma~2.7]{R7} and Theorem~\ref{li:three}, neither
two nor three can occur in this degree.
\end{proof}

\subsection{A prime row and the local dimension block}

\begin{lemma}\label{lem:q5p}
In a positive conjugate, suppose five is inert or totally
ramified in $K$. If a complementary codegree is five then
$c$ is divisible by $25$, and $v_5(N(D))=9$.
\end{lemma}
\begin{proof}
Three fives are impossible by $s\ge7/16$. A five-row is
either rational or in a quadratic pair. In the latter case
the squared distance of the two rows is ten. It is a multiple
of the absolute discriminant of the quadratic field, since
each difference is an integer multiple of a square root of
the discriminant. The field is therefore $\Q(\sqrt5)$ and
the projected order is maximal at five, since the squared
length after division by $\sqrt5$ is two. In both cases the
local factor projects onto a discrete valuation ring with
trace dual the maximal ideal, using the weight $1/5$.
By Proposition~\ref{li:conductor} its block contains exactly
one other local field factor, also with maximal projected order.

The dimension rows have a common residue. At an inert five this
follows from \cite[Lemma~8.1]{R7} since $5\mid D$.
Let $A$ be the five-label in the positive center. The local
pairing \cite[\S3.2]{R7} gives
\[
      \sum_{j\in B}5S_{j,A}=5\mathbf1_{A\in B}
\]
for each geometric residue block $B$ of the fusion ring at five.
Indeed $Se_A$ is supported on twists of five-power order and the
transform of the block sum on twists prime to five. Take $B$ to
contain the dimension rows. These contribute five ones. If
$A\notin B$, at least two of the three complementary labels
are outside $B$ by the local factor description. The one
remaining position cannot cancel five, since the entire column
has squared norm $25$ after scaling. Thus the other local field
is the dimension field. Its residue field must be $\F_5$, so
five is totally ramified. The different has exponent eight
by $\disc K=c^4$. The dual of the full projected order is
the maximal ideal, so $v_5(N(D))-8=1$.
\end{proof}

\begin{theorem}\label{thm:q5odd}
The norm of the Perron dimension cannot be odd at degree five.
\end{theorem}
\begin{proof}
Assume odd norm. Use the positive conjugate of
\cite[Theorem~3.2]{R7}. Write $f\le g\le h$ for its three
other codegrees. They divide $D$, so are odd and at least five.
As three fives are impossible, $s\ge16/35$.
The inverse Frobenius $\sigma$ at two is nontrivial on $K$.
Indeed by Proposition~\ref{li:rotation} at odd exponent, the second
indicator vector is the forgotten $\sigma$-translate of the
vacuum. Were this the unit, all other simples would be non-self-dual,
impossible in even rank. It follows that
\[
       D S_2(p)\le D(p_0+p_\sigma)
        =1+\sum_X d_X\nu_2(X)\le 2+\sqrt{7(D-1)} .
\]

Here are numerical bounds, with the checks included to specify
the rounding. At the indicated lower bounds on $c,s$ put
$m=2(s_0-\sqrt{5/c_0})/5$. Each row has $mH>2+\sqrt{7H}$,
giving $D<H$. The four integers bound $10^4 S_j(p)$ from
below at $j=2,3,4,5$ by \eqref{eq:q5start}. Prefixing $1/H$
to the rescaled list and taking the reciprocal product of its
increments gives an upper bound below the last column, by
the product argument of Section~\ref{sec:septic}.
\[
\begin{array}{c|c|r|c|r}
 c_0&s_0&H&\text{four integers}&N(D)<\\\hline
 31&16/35&15000&(222,1136,2220,4571)&50^5\\
 25&16/35&455000&(39,954,2057,4571)&136^5\\
 25&22/45&26000&(166,1144,2311,4888)&56^5\\
 11&68/99&280000&(50,1424,3082,6868)&92^5\\
 11&8/11&16000&(212,1666,3406,7272)&38^5
\end{array}
\]

For $c\ge275$ the singleton bound gives $5/D\ge16/35-4/\sqrt c$,
inconsistent with $D\ge c^{4/5}$. For $31\le c<275$ there
is a prime factor at least $31$. Any such prime factor $P\ge31$ of $c$ must divide each
of $f,g,h$. Otherwise $N(D)\ge31^4\,5^5>50^5$.
Thus $s\ge28/31$, impossible since
$5/D\ge s-4/\sqrt c$ while $D\ge N(D)^{1/5}\ge31$.

At $c=25$ first consider $(5,5,7)$. The seven-row is rational
and seven splits since $7^4\equiv1\bmod25$.
The two five-rows are singleton residue blocks at seven by
their integral idempotents. The seven-row is in a block with
exactly one other local factor by Proposition~\ref{li:conductor}.
A block of the remaining dimension rows has strictly positive
column sum in the seven-column, contradicting the local pairing.
Otherwise $s\ge22/45$ and $N(D)<56^5$. Since $5^8\mid N(D)$,
the prime-to-five part of each codegree is at most four, hence
at most three. Three is inert, so its occurrence would imply
$3^{10}\mid N(D)$ by \cite[Lemma~8.1]{R7}, impossible.
All codegrees are powers of five. A five forces valuation nine
by Lemma~\ref{lem:q5p}, hence three fives. If all are at least
$25$ then $s\ge22/25$. Already at $s_0=3/5$ and $c=25$ one
can use $H=2000$ and $(610,1810,3190,6000)$ in the table,
giving $N(D)<25^5$.

Finally $c=11$. Five is inert and excluded as a codegree by
Lemma~\ref{lem:q5p}. Three and seven are inert as well. For
either of them dividing a codegree, the valuation of $s$
is $-v_p(D)\le-2$ by \cite[Lemma~8.1]{R7}. Thus a seven
requires a multiple of $49$, and three nines are impossible.
It follows that $s\ge68/99$, including the case of two sevens.
Consequently $N(D)<92^5$. If $11$ divides any codegree, all
three are multiples of $11$, since otherwise
$N(D)\ge(9\cdot11)^5$ for a codegree at least nine prime to
eleven, or $N(D)\ge(49\cdot11)^5$ at a seven.
If $11$ divides none, then $11^4\ell^5\mid N(D)$ with
$\ell=\operatorname{lcm}(f,g,h)$. This gives $\ell\le13$.
Only the three equal values nine or thirteen are possible,
the former excluded above and the latter impossible by the
last row of the table. Thus $11$ divides all three and
$N(D)<38^5$. The possible multiples are $11,33$ and $33$
is excluded by the valuation at three.

It remains to exclude $f=g=h=11$. At eleven the
totally ramified dimension field gives a single local
factor. Its block must contain all three complementary
rows. Indeed the unit coefficient of the block idempotent
is $(8+r)/11$ if it contains $r$ of them, and this must
belong to $\Z_{11}$.

The three rows cannot form a cubic orbit. Its field
would be abelian by cyclotomicity and its discriminant
would divide $11^3$ by Proposition~\ref{li:conductor}. Its conductor
would therefore divide a power of eleven, whose Euler
function is prime to three. Thus one of the three rows
is rational. Since its codegree has valuation one,
Proposition~\ref{li:conductor} allows just one other local factor
in its block. But the dimension field and the remaining
two rows already give at least two.
\end{proof}
\subsection{Pairing before descent}

We continue in degree five. By Theorem~\ref{thm:q5odd} the norm
is even. At $c\ge101$, \eqref{eq:q5start} gives the lower
bounds
\[
         .007,\quad .086,\quad .173,\quad .270,\quad .437
\]
for the five initial sums of $p$. Their increments have product
greater than $101^{-4}$, impossible. Thus
\[
           c\in\{11,25,31,41,61,71\}.
\]
Two is inert in every case. Indeed $2^{\varphi(c)/5}$ gives
$4,16,2,10,9,54$ respectively. Similarly three is inert except
at $41$, with residues $9,6,16,1,9,54$.
Set
\[
 d=v_2(D),\quad e=v_2(E),\quad w=2^e/E.
\]
Both orders have one dimension residue at two, and
\begin{equation}\label{eq:q5dyad}
         e\ge d\ge2,\qquad v_2(s)=-d,\quad v_2(t)=-e,\quad
         w\equiv1\bmod2
\end{equation}
by \cite[Lemma~8.1]{R7}. In either order the complementary
codegrees divide $E$. In the signed order the maximum dyadic
valuation is therefore $e$, attained an odd number of times.
The two residue blocks containing the dimension rows correspond
to one another, since they have size at least five and corresponding
sizes are equal by Theorem~\ref{li:transfer}.

In the next proposition we use the notation of
Theorem~\ref{li:fourier}. In particular $e$ denotes the
dimension character. Put $y=b_e$.

\begin{liprop}[The constant coefficient,
{\cite[Proposition~6.22 and its proof]{LI}}]
\label{li:constant}
Take $\eta=1$, $t=\mathcal F(q)$ and $M=\mathcal F(y)$.
For the sphericalization $r$ is the rank downstairs. In a
single spherical category of rank $r$ use $q=1/\dim\cD$,
$P=k^{-1}\sum_V|\mathcal F(1/f_V)|^2$, $z_\pm=z$ and
$u_V^-=e_{A_V}$. Then
\begin{align*}
 P&\ge k/r,\qquad t+M\ge3P-1,\qquad
  1\ge M\ge2|t-k/r|+2k/r-1,\\
 1-t&\le2(1-P),\qquad 2(1-t)^2\le(1-P)(3+M-4t).
\end{align*}
The second line remains valid when all traces in $P,t,M$ are
replaced by sums over a subgroup of $G$ and $k$ by its order.

For the full Galois group the squared moduli of the coordinates
of $S z_+$ are rational weights of total mass one with mass at
least $P$ at twist one.
The first two twist moments are $t,M$. The Galois mean of
$\theta+\theta^2$ for any root of unity is at least $-1$.
On removing mass $P$ at one, the first two unnormalized moments
of $1-\Re\theta$ are $1-t$ and $(3+M-4t)/2$.
On the common fixed space of $T^2$ and the diagonals one has
the Hermitian form inequalities
\[
 I+\Re R_2\succeq\pm2\Re S,\qquad
 w=r^{-1/2}\sum_V(\dim V)u_V^-,\qquad
 Sw=R_2w=w .
 \tag{\theliinput a}\label{li:forms}
\]
Here and below $\Re$ on an operator denotes its Hermitian part.
The sum for $w$ uses signed modules in the two-order case.
This unit vector belongs to the fixed space. On $z_-$ the
expectations of $S,R_2$ are $t,M$ and
$\langle z_-,w\rangle=\sqrt{k/r}$.
\end{liprop}

We return to the quintic case, using $Q$ for the second moment.

For an induction label $A$ write $A^\pm=(e_A\pm e_{JA})/\sqrt2$,
where $J$ is the central sign in the sphericalization.
On signed minus induction vectors let $C$ denote the compression
of $S$, and $V$ the compression of the Hermitian part of
$ST^2S$. Thus $C_{AB}=2S_{A,B}$. In quadratic form inequalities
we restrict to real vectors constant on character orbits. Write
$x$ for the normalized sum of the five signed dimension minus
vectors. With $z$ the sum in the signed order of the self-dual
simples lifted to have positive second indicator, put
\[
   Q=\Tr_{K/\Q}\big(\dim(z)/E\big),\qquad
   L=s^2+5\sum_{i=1}^3 f_i^{-2},
\]
where the $f_i$ are the ordinary complementary codegrees.
For a signed complementary label $A$ with character $\chi_A$
and codegree $g_A$ we have
\begin{align}
 &C_{xx}=t,\qquad V_{xx}=Q,\qquad C_{Ax}=\sqrt5/g_A,\qquad
       V_{Ax}=\sqrt5\,\chi_A(z)/g_A,\label{eq:q5VC}\\
 &I+V\succeq 2C,\qquad t+Q\ge3L-1,\qquad
 Q\ge\max\{2t-1,3/2-2t\}.\label{eq:q5inv}
\end{align}
These follow from Theorem~\ref{li:fourier},
Proposition~\ref{li:constant} and \cite[proof of Lemma~7.1]{R7}.
The entries $\chi_A(z)$ are rational integers since they
belong to $K$ and to a field of degree at most three. In
particular for a rational character they are congruent to
$g_A$ modulo two, by pairing duals. The sum of all signed
minus induction vectors is fixed by $S$ and $ST^2S$, since
its $S$-transform is itself and its twists have square one.

\begin{lemma}\label{lem:q5local}
On the signed minus space the following hold.
\begin{enumerate}
\item If $g_A$ is a prime power $p^a$, then
\[
             \sum_{B\in\mathcal B} C_{A B}
                 =\mathbf1_{A\in\mathcal B}
\]
for any geometric block $\mathcal B$ of the signed order at $p$.
\item For a rational character with $g_A$ odd the columns of
$C,V$ agree. If $g_A$ is a power of an odd prime $p$, then
$C_{AA}\ge1/8-7/(8p)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $S_p$ for the $p$-factor of the modular transformation.
The odd local groups preserve each of the four sign spaces
(ordinary or signed, plus or minus). Indeed they are generated
by upper and lower transvections of even parameter, and $T^2$
preserves the spaces while $S$ permutes them. Thus $S_2$
preserves the signed minus space since $S$ does. Projection
to this space commutes with each $S_p$.
By Theorem~\ref{li:invariance} the sum on a geometric block
upstairs is fixed by the appropriate local group. Projecting
to signed minus and multiplying by $\sqrt2$ gives the sum on
the signed block. At two use the joint block, and at odd
primes the signs already separate. A row of $p$-unit codegree
is a singleton in its own order by its integral idempotent.
Consequently $A^-$ for a $p$-power row is fixed by all $S_l$
with $l\ne p$, while the block sum at $p$ is fixed by $S_p$.
This proves the pairing.

For odd $g_A$, $S_2$ fixes $A^-$ and the dyadic part of
$T^2$ does also. At odd primes the compression of $ST^{\pm2}S$
equals that of $S$ on diagonal invariants by Bruhat, giving the
column identity for a rational character. More precisely on
the odd upper-unipotent-fixed space the image of such a column
after compression is again diagonal-invariant. At an odd prime
power only the local $S_p$ is needed in its diagonal entry.
On upper triangular invariants its compression has eigenvalues
$1,-1/p,0$ by \eqref{li:trivial}. The normalized sum on all eight
signed minus induction vectors is fixed by $S_p$, by the same
block argument, and accounts for squared projection $1/8$.
\end{proof}

One consequence will be useful. If the three signed codegrees
are $4,B,p$ for distinct integers with $p$ an odd prime, then
$p\nmid B$. Indeed in the contrary case every dimension
block at $p$ must contain the $p$-row or the $B$-row, by the
pairing in the $p$-column, since the four is isolated.
The $p$-axis has exactly one other local factor in its block
by Proposition~\ref{li:conductor}. This cannot be the $B$-axis and hence
is a totally ramified dimension factor with maximal projected
order. In the totally ramified quintic case the $B$-axis would
be alone, impossible by its reciprocal mass. In the split
case $E$ has valuation one on the paired dimension factor
by the dual of this maximal order. Thus it has valuation one
over all five places, so $p\parallel B$. The two rational axes
can then meet only two dimension factors by the same proposition.

\begin{licor}[The dyadic contribution,
{\cite[Corollary~6.21, (6.23) and its proof]{LI}}]
\label{li:dyadic}
For the sphericalization use $e,z,q,P,Q$ as in
Theorem~\ref{li:fourier} and put $y=b_e$. Coordinate conjugation
commutes with each level projection $E_i$ of Lemma~\ref{li:shell}.
At even conductor set $a=v_2(c)\ge2$ and $h=\|E_a z\|^2$ on
the dyadic factor. Then
\begin{align*}
 \max\{\sqrt c\,|\mathcal F(q)|+cP,\ c(P+Q/2)\}&\le2h,\\
 \max\left\{\sqrt c\,|\mathcal F(y)|,\
   \frac c{2k}\sum_{V-}|\mathcal F(b_V)|^2\right\}&\le2(1-h).
\end{align*}
The compressions of $S,R_2$ are supported on $E_a,1-E_a$,
respectively. The projection $E_a$ commutes with both $\Lambda$
and $J$ of Corollary~\ref{li:even}. For $P>0$ and $h>0$ replace
$z$ by $E_a z/\sqrt h$ and $\bar z$ by $E_a\bar z/\sqrt h$ in the
final two-by-two compression of Theorem~\ref{li:fourier}.
This divides the top left entry by $h$ and the other nonzero
entries by $\sqrt h$.

For odd $c$ use $z_-$ and set $A=|l+\eta(2)m|$ and
$B_0=\max\{|l-\eta(2)m|,|m|\}$. There is a common $cP\le h\le1$
such that, for every $l,m\in\C$,
\begin{align*}
 \sqrt c\,|l\mathcal F(q)+m\mathcal F(y)|
   &\le hA+(1-h)B_0,\tag{\theliinput a}\label{li:oddscalar}\\
 \frac c k\sum_{V-}|l\mathcal F(1/f_V)+m\mathcal F(b_V)|^2
   &\le hA^2+(1-h)B_0^2 .
\end{align*}
In fact the coordinates of $(lS+mR_2)z_-$ on signed $u_V^-$
are the expressions in the last sum before taking moduli,
divided by $\sqrt k$. The coefficient against $\bar z_-$ is
$l\mathcal F(q)+m\mathcal F(y)$. At odd primes the two
compressions agree up to the factor $\eta(2)$, with common
norm at most $1/\sqrt c$ on the odd part. At two use invariants
of $U(2)$ and all diagonals. On $E_1$ the local $S$ is an
involution and $R_2$ is the identity. On $1-E_1$ the first
compression vanishes and the second is a contraction.
The projections onto the two local $S$-eigenspaces in $E_1$
and onto $1-E_1$ commute with coordinate conjugation, which
interchanges the odd types $\eta,\bar\eta$. Here $h$ is the
squared norm of the component of $z_-$ on the positive
eigenspace in $E_1$. We have $Tz_-=z_+$, and only this component
of $z_-$ contributes to the twist-one projection of $STz_-$.
\end{licor}

\paragraph{Two positions at conductor eleven.}
We record an estimate used three times below. Write
$y_i=i(\dim(z)/E)$ and $\phi=(1+\sqrt5)/2$.
For $\lambda\ge0$, $v=q_i+q_j$ with $i\ne j$, and $c=11$,
\begin{equation}\label{eq:q5twopos}
 2(t+\lambda Q)\le5v+5\lambda\sqrt{8v}+M(\lambda),
 \qquad
 M(\lambda)=\frac2{\sqrt{11}}\!
 \sum_{h\in\{\phi,\phi^{-1}\}}h\sqrt{1+\lambda^2+h\lambda}.
\end{equation}
Indeed for each nontrivial character $\eta$,
\eqref{li:oddscalar} gives
\[
 \sqrt{11}\,|\widehat q_\eta+\lambda\widehat y_\eta|
 \le\sqrt{1+\lambda^2+2\lambda|\Re\eta(2)|}.
\]
Since two is inert, $2|\Re\eta(2)|$ takes the values
$\phi,\phi^{-1}$ on the two conjugate pairs. The absolute
two-position multipliers have the same two values, possibly
interchanged. Matching the larger terms bounds the nonconstant
part by $M(\lambda)$. Now use Fourier inversion and
$|y_i+y_j|\le\sqrt{8v}$ by character orthogonality.

\subsection{Excluding a signed four}

\begin{proposition}\label{prop:q5four}
The signed complementary codegrees are at least five.
\end{proposition}
\begin{proof}
Suppose first there are two fours and call their sum of
minus vectors $u$. The last codegree $h$ is at least sixteen
by $t\ge7/16$. Writing $r$ for the sum of the two entries
against the $h$-label, row sums give
\[
 \langle u,Su\rangle=-1/2-r,\qquad C_{hh}=1-5/h-r.
\]
The first quantity is at most $-1/2+5/h<0$. On the other
hand, replace the two minus vectors by the corresponding
plus vectors to give $u^+$. The first twist moment on
$Su^+$ equals $\langle u,Su\rangle$ by $STS=T^{-1}ST^{-1}$.
The five ordinary dimension minus positions each have entry
$1/2$, since at codegree four even a common entry $2/4$
would exceed the norm in a single column. This twist-one
mass gives the lower bound $2(5/4)-2>0$.

There is therefore just one four. Its character $A$ is
rational. Put $a=4C_{AA}$, and let $b_i=8S_{A,i}$ on the three
ordinary complementary labels. The $b_i$ are integers with
sum $-1$. The same first moment gives
\begin{equation}\label{eq:q5a}
       8+2a\ge5+\sum b_i^2,\qquad a\ge-1 .
\end{equation}
The row $A$ is in the signed dimension block at two. Otherwise
its own block needs at least two labels by reciprocal mass,
and the dimension block contains at most one complementary
label. In Lemma~\ref{lem:q5local} the five entries $1/4$ could
not be cancelled by a single entry of a contraction.
Consequently
\begin{equation}\label{eq:q5par}
 a\equiv E/4,\qquad b_i\equiv E/f_i,\qquad
          4C_{AB}\equiv E/g_B\pmod{\mathfrak p_2}
\end{equation}
by evaluating $FA,F A_i,F B$ at this residue character.
Here $F B$ abbreviates the forgotten label. The rational
integers on the left are odd exactly at valuation $e$ of
the denominator on the right. In addition $\chi_A(z)=0$ by
parity and $|\chi_A(z)|\le4/\sqrt5$ from \eqref{eq:q5VC}.
Applying \eqref{eq:q5inv} on $x,A^-$ gives
\begin{equation}\label{eq:q5schur}
      (1+Q-2t)(2-a/2)\ge5/4.
\end{equation}
In particular $a\le1$.

\paragraph{Valuation two.}
At $e=2$, we have $d=2$ and $a=\pm1$. In each order either
one or three complementary codegrees have valuation two.
Any row of valuation at most one is outside the dimension
block. For valuation zero this follows from the integral
idempotent. For valuation one, take an unramified local base
change large enough to split residue fields. The field of a
remaining factor is at most quadratic, since a row of valuation
two is present. In a ramified quadratic factor the different has
exponent at least two, so the conductor formula
in Proposition~\ref{li:conductor} makes the factor separate or excludes it.
For a rational axis over the enlarged base its partner would
have to be a discrete valuation ring with dual the maximal
ideal by Proposition~\ref{li:conductor}, impossible for a dimension
axis of codegree valuation two.

If $a=-1$, equality holds in \eqref{eq:q5a}. The sole nonzero
$b_i$ is $-1$, say at codegree $f$, so only this ordinary
complement has valuation two. The dimension blocks have size
six, and
\[
                   s+1/f=t+1/4
\]
by Theorem~\ref{li:transfer}. Thus $s=t$ and $f=4$.
But equality in the first twist bound also gives
$2(s-1/f)=1$. To see this, the Gram form for $1+\Re\theta$
off ordinary induction is positive semidefinite and vanishes
at $SA^+$. Pair with the transform of the sum of the five
signed dimension plus vectors. The unrestricted form gives
$5/4$ by $STS$, and the induction part gives
$2(5/4)(s-1/f)$. This would give $s=3/4$, leaving zero mass
for two more rows.

At $a=1$, if only the four has valuation two then
Lemma~\ref{lem:q5local} on the dimension block gives
$(5+a)/4=1$, impossible. Thus the other codegrees are
multiples of four at least twelve. Now \eqref{eq:q5schur}
gives $t\le7/12$, forcing $12,12$.
If both rows are rational, the rational trace form
\cite[Lemma~2.10]{R7} and cancellation of four unit lines
give
\[
   \langle N(E),4,12,12\rangle\simeq4\langle1\rangle .
\]
Indeed $4\langle N(E)\rangle\simeq4\langle1\rangle$ by the
four-square identity. This is impossible at two by the
Hilbert symbol $(-3,-1)_2=1$, as the determinant makes $N(E)$
a square and the pure ternary form would have to give
Hamilton's algebra.
For a quadratic pair of discriminant $\Delta$, $|\Delta|$
divides $24$ by the row distance and
$N(E)\cdot4\cdot12^2|\Delta|$ is square by the determinant.
Here $N(w)\equiv\Tr w=7/3\equiv1\bmod4$ by $w\equiv1\bmod2$.
Thus $v_2(\Delta)$ is even and the odd part of $|\Delta|$ is
$1\bmod4$, leaving only $-4$. The pair of nonreal rows gives
exactly one non-self-dual pair of columns by the trace of
duality. Their squared row distance would be $2\cdot4m^2=24$
with integral $m$, impossible.

\paragraph{Higher valuation.}
Now $a=0$. One of the other two signed codegrees has valuation
$e$ and the other has lower valuation. In particular both rows
are rational. Write
\[
              B=2^e G,\qquad H_0=2^l H,\qquad G,H\text{ odd}.
\]
In subscripts on $C,V$ use the codegree to identify a label.
By \eqref{eq:q5schur},
\begin{equation}\label{eq:q5cut}
    Q\ge2t-3/8,\qquad 1/B+1/H_0\ge1/16.
\end{equation}

We give the local arithmetic in detail. The rational form
gives $\langle N(E),4,B,H_0\rangle\simeq4\langle1\rangle$.
In particular $l$ is even by determinant, and the quaternion
algebra $(-B,-H_0)$ is Hamilton's algebra, using the ternary
subform with coefficients $4,B,H_0$ and its even Clifford
algebra. We have
\begin{equation}\label{eq:q5mod8}
        H\equiv 3-2^{e-2}G-2^{e-l}GH\pmod8 .
\end{equation}
Indeed $w$ is scalar modulo four. To recall the proof in
\cite[\S8]{R7}, write $w=1+2u$. The simultaneous units
$U_i$ have dimension coordinate $i(w)/w$ and the three
other coordinates one. Reduce the integral unit coefficient
of $(U_i-1)(U_j-1)$ multiplied by $2^{e-2}$ modulo two.
This gives
\[
        \Tr_{\F_{32}/\F_2}
        \big((i(\bar u)-\bar u)(j(\bar u)-\bar u)\big)=0 .
\]
The differences span a stable totally isotropic subspace of
the trace-zero space, which is nondegenerate and irreducible
since $\Phi_5$ is irreducible at two. Hence they vanish.
Expansion at an odd scalar now gives
$N(w)\equiv\Tr w+4\bmod8$. But $N(w)\equiv GH\bmod8$ by
the determinant and
$\Tr w=2^e-2^{e-2}-1/G-2^{e-l}/H$. Multiplication by $G$
gives \eqref{eq:q5mod8}.
If $e$ were even, the Hilbert symbol
$(-G,-H)_2=-1$ would give $G,H\equiv1\bmod4$, whereas
\eqref{eq:q5mod8} gives $H\equiv3\bmod4$.

We use the following two short estimates in completing the
argument:
\begin{equation}\label{eq:q5window}
 \begin{array}{ll}
 c\ge25,\ t\ge5/8&\Longrightarrow Q<.82,\\
 c\ge41,\ t\ge13/24&\Longrightarrow Q<.65 .
 \end{array}
\end{equation}
Maximize $E$ by Galois transport. In both cases
$N(E)\ge8^5c^4$, so the least $q_i$ is below $.01$.
By \eqref{eq:q5start} the successive initial sums of the
remaining four entries exceed $.06,.17,.29,.53$. Thus
$E>.06\cdot.11\cdot.12\cdot.24\cdot8^5 c^4$.
The nonconstant Fourier coefficients of
$y_i=i(\dim(z)/E)$ have modulus at most $1/\sqrt c$ by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. At the identity $|y_0|\le\sqrt{8/E}$
by Cauchy--Schwarz. Fourier inversion gives
$Q\le4/\sqrt c+5\sqrt{8/E}$, proving the estimates.

\paragraph{The eight-row.}
Take $B=8$. The character of $B$ has the same reduction as
$A$, since its reciprocal is the only one of the three of
valuation $-e$ and the dimension mass has valuation $-e$.
For $b=\chi_B(z)$ we have $|b|\le8/\sqrt5$, and
$b\equiv2\bmod4$. Indeed half the difference of the two
rows has integral entries and squared length three, so its
evaluation on $z$ is odd. All rows are real here, hence all
simples self-dual. Write $a_0=\chi_{H_0}(z)$. Then
\begin{equation}\label{eq:q5Vnorm}
     Q=1-b/B-a_0/H_0,\qquad
      Q^2+5b^2/B^2+5a_0^2/H_0^2\le1 .
\end{equation}
The equality uses the invariant induction sum, and the
inequality contraction on $x$. At $b=-2$ even the minimum
of $(5/4-u)^2+5u^2$ exceeds one, so $b=2$.

If $H_0$ is odd, then $C_{A,H_0}=C_{B,H_0}=0$ by
integrality in both directions, since the nonzero dimension
entries force absolute values strictly below one.
Thus $C_{H_0,H_0}=1-5/H_0$ and $a_0=1$ by
Lemma~\ref{lem:q5local}. In $I+V-2C$ the $A,H_0$ positions
are orthogonal, the diagonal entry at $H_0$ is $5/H_0$ and
the cross entry with $x$ is $-\sqrt5/H_0$. This improves the
lower bound in \eqref{eq:q5cut} to
$Q\ge2t-3/8+1/H_0$, contradicting $Q=3/4-1/H_0$.
If $H_0$ is even, \eqref{eq:q5mod8} gives $l=2$,
$H\equiv3\bmod8$. At $H_0\ge44$,
\[
 Q\ge7/8-2/44>\sqrt{11/16},
\]
contrary to \eqref{eq:q5Vnorm}.

\paragraph{The remaining even $H_0$.}
If $B>8$, then $B\ge24$ and $H_0\le48$.
At $l=2$ equation \eqref{eq:q5mod8} gives $H_0=12,44$.
The latter requires $B=24$ by \eqref{eq:q5cut}.
In all cases with $H_0=12$, including $B=8$, or with
$(B,H_0)=(24,44)$, a rational axis has valuation one at
three. At an inert three its only possible partner is the
other non-four rational row by Proposition~\ref{li:conductor}.
The reciprocal sum of this pair would be integral at three,
contradicting $v_3(t)\le-2$ by \cite[Lemma~8.1]{R7}.
At conductor $41$, $t\ge13/24$ gives a contradiction
between \eqref{eq:q5cut} and \eqref{eq:q5window}.

At $l\ge4$ we have $e\ge5$, $H_0\le32$ and $l$ even,
leaving $H_0=16$. For $e\ge7$ this contradicts
\eqref{eq:q5mod8}, so $e=5$. The characters of $B,H_0$
both reduce to $A$, the former by its valuation and the
latter since it cannot be alone. The two half-differences
from $A$ have odd squared lengths $(B+4)/4$ and $5$.
As all simples are self-dual, this gives
$b\equiv a_0\equiv2\bmod4$. By \eqref{eq:q5cut} and
\eqref{eq:q5Vnorm},
\[
       Q\ge1-2/B,\qquad
       (1-2/B)^2+20/B^2+20/16^2\le1 .
\]
The second inequality fails at $B\ge96$, so $B=32$.
Now $5b^2+20a_0^2\le124$, and $15/16\le Q\le1$ forces
\[
     (b,a_0)=(-2,2),\qquad t=21/32,\qquad Q=15/16 .
\]
Thus $c=11$ by \eqref{eq:q5window}.

\paragraph{The spectrum $(4,16,32)$.}
We first show that the ordinary codegrees agree.
By \eqref{eq:q5par} and $\sum b_i=-1$, an odd number of
the $f_i$ have valuation five. As each divides $E$, the
reciprocal mass gives $v_2(s)=-5$, hence $d=e=5$ by
\eqref{eq:q5dyad}.
All three are even by dyadic block matching, and none
is divisible by three, since three is inert and
$v_3(t)\ge0$ by the value of $t$, so $3\nmid E$ by
\cite[Lemma~8.1]{R7}. The signed complementary evaluations
of the simultaneous induction element of \cite[Lemma~2.1]{R7}
are integers, so $32(t-s)\in\Z$. Hence $m=32s$ is one of
$15,17,19,21$. For $f\le g\le h$ of reciprocal sum
$r=1-m/32$, take $4\le f\le3/r$, $f\le g\le2/(r-1/f)$
and recover $h$. Keeping even entries prime to three gives
\[
 (m;f,g,h)=(15;4,4,32),\ (19;4,8,32),\ (21;4,16,32).
\]
The middle case fails the determinant at two since $5d+2+3+5$
is odd. In the first case a quadratic pair has absolute
discriminant dividing eight by the squared row difference.
Its valuation must be even, leaving four. Both here and for
a split pair the determinant makes $N(32/D)$ a square.
But $32/D$ is scalar modulo four by the proof of
\eqref{eq:q5mod8} in the ordinary order, giving
$N(32/D)\equiv15+4\equiv3\bmod8$. Thus $s=t$.

Transport to maximize $E$. Then $p_0/q_0\le1$ at the least
$q_i$, and the masses above are unchanged. Both $w_R=32/D$
and $w_T=32/E$ are scalar modulo eight. Repeat the trace pairing in \eqref{eq:q5mod8}
after writing either quantity as an odd scalar plus $4u$.
The factor $4^2/32=1/2$ in the unit coefficient of the
product again makes the differences of $\bar u$ totally
isotropic. The two scalars agree modulo eight by their
traces. Therefore $\alpha=E/D=w_R/w_T$, an algebraic integer
by \cite[Lemma~2.1]{R7}, satisfies $\alpha\equiv1\bmod8$.

By \eqref{eq:q5twopos} with $\lambda=1$ and $M(1)<2.459$,
every pair has $v>.0025$ since $2(t+Q)=51/16$.
The four $q_i$ after the least, in increasing order, exceed
\[
                .00125,\quad .041,\quad .070,\quad .131
\]
respectively, using also the initial sums in \eqref{eq:q5start}
divided by their lengths. If $\alpha\ne1$, let $j\le4$
count the positions with $p_i/q_i>1$. Then
$|N(\alpha-1)|<3000$ by dividing $(s/j)^j$ by the product
of the first $j$ bounds, with bound one if $j=0$.
This contradicts divisibility by $8^5$. Hence $E=D$.

Use the positive spherical section. It identifies the signed
order with the ordinary one by signs, taking $z$ to the second
indicator element $\nu$. The three distinct rational codegrees
and the evaluations $0,2,-2$ in increasing codegree order
are unchanged. Write $w=32/D=a+8u$ locally at two, with
$a\in\Z_2$, and let $\delta$ be the dimension map.
For the vacuum translate $P_g$ indexed by $g\in\Gal(K/\Q)$,
$F(P_g)-1$ has only dimension coordinate $g(w)/w-1$.
Write $\delta(X)=c_X+2x_X$ with $c_X\in\Z_2$. Integrality
of the unit coefficient of $(F(P_g)-1)X$ gives
$\Tr((g(u)-u)x_X)\equiv0\bmod2$. This also holds with
$x_X^2$ in place of $x_X$, since applying inverse Frobenius
under the residue trace gives a difference of two such traces.
Thus the unit coefficient of $(F(P_g)-1)X^2$ is even, being
\[
              \Tr((g(u)-u)(c_X x_X+x_X^2)).
\]
The generalized second indicator is the trace of an involution
on the corresponding multiplicity space. Hence
$\nu^{P_g}-\nu$ is twice a ring element. By
\cite[(2.5)--(2.6)]{R7}, simultaneous translation of the
two rotation indices gives the following coordinates for the
half-difference
\[
        ((g(b')-b')/w,0,0,0),\qquad b'=w\delta(\nu)/2 .
\]
Indeed translation fixes the rational characters, and on
the dimension coordinate translates $\delta(\nu)/D$.
Here $b'$ is integral at two since $\delta(\nu)$ reduces
to $\chi_A(\nu)=0$. As the half-differences have common
residue zero, $b'$ is scalar modulo two. Pairing them
first for $b'$ written as a scalar plus $2u'$ and then
as a scalar plus $4u'$ gives scalarity modulo eight,
exactly as for $w$ above.

Consequently $\delta(\nu)$ is scalar modulo sixteen, so
$\delta(\nu)-30/21=16v'$ with $\Tr(wv')=0$, since
$\Tr(w\delta(\nu))=32Q=30$ and $\Tr w=21$.
As $\Tr(wv'^2)$ is even by reduction modulo two, this gives
\[
 512\mid\Tr\big(w(\delta(\nu)-30/21)^2\big)
     =32\left(8-\frac4{16}-\frac4{32}\right)-\frac{900}{21}
     =128\cdot\frac{11}{7}
       \quad\text{in }\Z_2 ,
\]
a contradiction. We used self-duality for $\|\nu\|^2=8$.

\paragraph{The remaining odd $H_0$.}
Here $B\ge24$. Integrality gives $C_{A,H_0}=0$, so
$C_{AB}=-1/4$. Put $u=C_{B,H_0}$. Then
\[
     C_{BB}=5/4-5/B-u,\qquad C_{H_0,H_0}=1-5/H_0-u .
\]
In particular $u>0$, so $\gcd(B,H_0)>1$ by integrality.
The consequence of Lemma~\ref{lem:q5local} proved just
after it excludes prime $H_0$.

If $e\ge5$ then $H_0\le32$ and $H_0\equiv3\bmod8$ by
\eqref{eq:q5mod8}, leaving $27$. But $1/B+1/27\ge1/16$
forces $B=32$, coprime to $27$. At $e=3$ we have
$H_0\equiv3-2G\bmod8$. For $G=3,5,7$ the composite odd
multiples sharing a prime with $G$, up to the bound
$H_0\le(1/16-1/(8G))^{-1}$, are respectively
$21,45$ at three, $25$ at five and $21$ at seven.
With $G=3,7$ the obstruction at three used above applies,
and at $41$ we again have \eqref{eq:q5window}.
With $G=5$, the row $B=40$ of valuation one at five
cannot pair with $25$ at an inert five, by the conductor
lemma. For $c\ge25$ use $t\ge5/8$ in \eqref{eq:q5window}
and \eqref{eq:q5cut}.

Finally $G\ge9$ gives $H_0\le20$ and hence $H_0=9$.
Here $3\mid G$, $G\equiv1\bmod4$.
For $c\ge25$ again $t\ge5/8$ is impossible.
At $11$, inertness of three forces $9\mid G$ by the
conductor lemma. The case $G=9$ gives $v_3(t)\ge-1$,
so $G\ge45$, $B\ge360$.
Lemma~\ref{lem:q5local} at nine gives
$4/9-u\ge-1/6$, whence $u\le11/18$.
But the Schur complement of the $A$ position in $I-C$
on the three complementary labels gives
\[
       5/16-5/B\le\frac{(5/9)u}{5/9+u}
                    \le\frac{55}{189}<5/16-5/360 ,
\]
a final contradiction.
\end{proof}
\subsection{Odd prime columns and the lower end of the mass}

\begin{lemma}\label{lem:q5prime}
In the signed order seven cannot occur as a codegree. Five
can occur only once, at conductor $25$, and then
$v_5(N(E))=9$. Six can occur at most once.
\end{lemma}
\begin{proof}
For a row $A$ of codegree $p=5,7$ there is at least one
other, even, codegree. A nonrational $p$-row therefore occurs
in a quadratic pair of discriminant dividing $2p$, giving
$5,-7$ respectively. As in Lemma~\ref{lem:q5p}, the local
axis, rational or quadratic, has maximal projection and its
trace dual is the maximal ideal. Thus it is attached to
exactly one other local factor.

Suppose this partner is complementary. Outside this block
is at most one more complementary label. In the scaled column
$pC_{-,A}$ the dimension labels contribute five ones, which
must be cancelled in their blocks by Lemma~\ref{lem:q5local}.
The remaining label therefore contributes $-5$. In the block
of $A$ at most two entries remain, of sum $p$. This costs
at least $5+25+p^2/2>p^2$ in squared length.
The partner must therefore be a dimension factor, with
residue degree one. In the split case that factor has codegree
valuation one, hence so do all five dimension axes. Each
must have exactly one partner by Proposition~\ref{li:conductor}, and
two cannot pair with one another by the same column sum.
This requires too many complementary axes. We conclude that
$p$ is totally ramified, so $p=5$ and $c=25$. Maximal projection
and trace dual again give exponent nine.

For two fives and a remaining codegree $2^e G$ with $G$ odd,
the two rows cannot both be rational since each must be
paired with the unique dimension factor at five. For the
quadratic pair the determinant gives $N(w)\equiv 5G\bmod4$.
But $N(w)\equiv\Tr w\equiv-1/G\bmod4$, impossible.
For two sixes the remaining codegree again has the form
$2^eG$, and $\Tr w\equiv-1/G\bmod4$. Two rational rows
give the same contradiction with $G$ in place of $5G$.
For a quadratic pair the discriminant divides twelve.
A nonreal pair would give $6=|\Delta|m^2$ from the only
dual pair of simples. A real pair would have discriminant
twelve, so its difference is supported on just one position,
impossible by orthogonality to the nonvanishing dimension row.
\end{proof}

\begin{lemma}\label{lem:q5low}
We have $t\ge 11/20$. At $e=2$ we have $t\ge25/36$.
For $t<2/3$ the only possibilities are
\[
           (8,8,8),\qquad (5,8,h)\quad(c=25,\ h\ge25).
\]
\end{lemma}
\begin{proof}
If a six occurs, it is rational. At two its partner cannot be
a dimension factor. Since another codegree has valuation
$e\ge2$, it must be a rational axis of codegree $b$ with
$v_2(b)=1$. The third row has codegree $B=2^eG$, $G$ odd.
The six and $b$ have combined indicator entry equal to their
reciprocal sum, by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. Thus
\[
 \frac{\chi_6(z)-1}{6}+\frac{\chi_b(z)-1}{b}=0 .
\]
By \eqref{eq:q5VC} and parity the first numerator comes
from $\chi_6(z)=0,\pm2$. The value $-2$ would give
$\chi_b(z)>b/2$, impossible. Hence $6\mid b$, so $b\ge18$.
For $B\ge12$ we get $t\ge25/36$.
At $B=8$ the inequality $t<2/3$ requires $b=18$.
But $(-6\cdot8,-6\cdot18)_2=(-3,-3)_2=1$,
contrary to the trace form as in Proposition~\ref{prop:q5four}.

If a five occurs, write $B=2^e G$, $H_0=2^l H$ for the
two other codegrees, with $l<e$ and $G,H$ odd. Both are
rational. Again $l$ is even by determinant. If $e$ is even
the symbol $(-5B,-5H_0)_2=-1$ forces $G,H\equiv1\bmod4$,
whereas $N(w)\equiv5GH\equiv-1/G\bmod4$. Thus $e$ is odd.
For odd $H_0$ we have $H_0\equiv7\bmod8$ by
$5GH\equiv N(w)\equiv\Tr w+4\bmod8$ as in
\eqref{eq:q5mod8}. If $B\ge24$, the bound $H_0\ge12$
already gives $t>2/3$. At $B=8$, $H_0$ cannot be divisible
by five, since its axis at five would have no partner, the
five-row already being attached to the dimension axis.
The odd value $23$ is excluded by inertness at $25$ and
Proposition~\ref{li:conductor}. For even $H_0$ we have $l=2$ and
$H\equiv5\bmod8$, by
$5H\equiv3-2H\bmod8$, with $H=5$ already excluded.
This gives $H_0\ge25$ in all
remaining cases.

Otherwise all codegrees are at least eight, and at $e=2$
they are at least nine with one at least twelve. For
$t<2/3$ there must be an eight. With two eights the last
codegree must have valuation at least three by parity of the
maximum, and a value at least sixteen would give $t>2/3$.
With just one eight the only smaller-mass possibilities
are $(8,9,9),(8,9,10)$. A nine-pair is rational, since
the only possible quadratic discriminant dividing $18$
is $-3$ and $9=3m^2$ is impossible. But $N(w)\equiv
\Tr w\equiv-1\bmod4$ contradicts the determinant for
$(8,9,9)$, and the same determinant fails at two by
valuation for $(8,9,10)$.
\end{proof}

\subsection{Descent at conductor at least twenty-five}

\begin{lemma}\label{lem:q5desc}
Transport the category to maximize $E$. If $E<D$ then
$A=\Tr_{K/\Q}(E/D)>12$. At $e\ge3$ one even has $A>25$.
In particular $E=D$ at $c\ge25$.
\end{lemma}
\begin{proof}
For the trace bounds we recall the argument in the quintic
section of \cite[\S8]{R7}. Write $\alpha=E/D$ and
$u=\alpha/2^{e-d}$. The latter is integral and $1\bmod2$
by \eqref{eq:q5dyad}. If $u\equiv1\bmod m$ with $m=2,4$,
and $j$ conjugates exceed one, then $1\le j\le4$ since
$u<1$ at the given embedding and its norm is a positive
integer. Therefore
\[
    m^5\le|N(u-1)|<((\Tr u-j)/j)^j .
\]
For $m=2$ this gives $\Tr u>12.5$, and hence $A>25$ when
$e>d$. If $e=d\ge3$, both normalized dyadic reciprocals
are odd scalars modulo four as in \eqref{eq:q5mod8}. At
$\alpha\equiv1\bmod4$ use $m=4$ to get $A>25$.
Otherwise $(\alpha+1)/4$ is a nonrational totally positive
integer of trace at least eight. Indeed
$z|z-1|<((5z+35)/42)^{11}$ for $z>0$, by evaluating
the ratio at its maxima $1/3,7/3$. Take products over the
five embeddings and use AM--GM to obtain this trace bound.
Thus $A\ge27$.

If $c\ge25$ we have $N(E)\ge4^5\cdot25^4$.
Initially $q_0\le N(E)^{-1/5}<.02$.
Subtracting this from the bounds of \eqref{eq:q5start}
at $t\ge11/20$ gives the remaining four initial sums at
least $.02,.12,.23,.46$. Hence
$E>.02\cdot.10\cdot.11\cdot.23\cdot4^5\cdot25^4>20000$.
The next two reciprocals are at least
\[
 b_2=(2t-2/\sqrt5)/5-.00005,\qquad
 b_3=\big((3t-2/\sqrt5)/5-.00005\big)/2 .
\]
The largest $p_i$ is at most $a=(t+.8)/5$ by the singleton
Fourier bound and $s\le t$. As $p_0/q_0\le1$ we obtain
\[
 A=\sum p_i/q_i\le1+a/b_2+(t-a)/b_3<12 .
\]
Both fractions decrease, so substitute $t=11/20$.
\end{proof}

\begin{lemma}\label{lem:q5gen}
At degree five every nonunit simple generates the category.
\end{lemma}
\begin{proof}
A rational dimension is integral and $s d_X^2\le1$ by column
orthogonality, hence gives a line. Suppose there is a line of
prime order $l$. It acts by a permutation with at least five
eigenvalues one since the dimension rows are trivial on it.
A prime cycle can therefore have length only two or three.
In the latter case the unique cycle gives two characters of
codegree three, since projection of the unit on either
nontrivial eigenspace has squared length $1/3$.
For an involution the negative character mass equals $1/2$.
One negative row is impossible by Lemma~\ref{lem:q5small}.
Two require two ordinary fours. The remaining complementary
codegree is then rational as well. By \cite[Lemma~2.8]{R7}
there are real weights $w_i\ge1/f_i$ with
$v^2+5\sum w_i^2\le3v/2$ for $v=\sum w_i$.
But $v^2-3v/2\ge-9/16$ and two fours already give
$5\sum w_i^2\ge5/8$.
Three negative rows give $s=1/2$, impossible by
\eqref{eq:q5dyad}. Thus each nonunit dimension has degree
five. If such an object belonged to a proper subcategory,
its multiplication matrix would act on the subcategory and
on its nonempty complement by rigidity. Each integer block
would have the dimension as an eigenvalue by the positive
dimension vector. This requires ten positions.
\end{proof}

\begin{proposition}\label{prop:q5large}
At quintic degree the conductor is eleven.
\end{proposition}
\begin{proof}
Suppose $c\ge25$. Use the positive conjugate of
Lemma~\ref{lem:q5desc}, so the signed and ordinary orders agree
by the positive section. From the lower bounds on the four
larger reciprocals used for \eqref{eq:q5window}, now valid
at $s\ge5/8$ by Lemma~\ref{lem:q5low}, we have
\[
 D>.06\cdot.11\cdot.12\cdot.24\cdot 2^{5e}c^4.
\]
Indeed $1/D<.01$ already by the descent proof.
In particular $D>76000$ at $e=2$ and $D>2400000$ otherwise.
Apply Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} in the positive center to
$3.2S+ST^2S$. For a nonconstant character $\eta$ of the
quintic group, $\xi=\eta(2)$ is a primitive fifth root.
The upper bound after multiplication by $\sqrt c$ is
\[
    \max\{|3.2+\xi|,|-1.6+\xi|,1\}<
       \begin{cases}3.636&\Re\xi>0,\\2.480&\Re\xi<0.\end{cases}
\]
These follow by squaring with $4\Re\xi=-1\pm\sqrt5$.
Thus Fourier inversion gives
\begin{equation}\label{eq:q5positiveV}
   3.2s+Q < 12.232/\sqrt c+16/D+5\sqrt{8/D}.
\end{equation}
At $s\ge2/3$ the left side is at least $5.2s-1$,
a contradiction, using $s\ge25/36$ at $e=2$.
For $(5,8,h)$ we have $s\ge.635$ and $e=3$. Here
\[
 3.2s+Q\ge2.2s-1+3\big(s^2+5/25+5/64+5(.675-s)^2\big)
                  >2.465
\]
by \eqref{eq:q5inv}, also impossible. This leaves just
$(8,8,8)$. Now $s=5/8$, $Q\ge1/4$, so \eqref{eq:q5positiveV}
requires $c=25$.

\paragraph{Three eights.}
All three rows are rational. A cubic field would be abelian
and unramified away from two by the conductor of the order
(Proposition~\ref{li:conductor}), impossible for an abelian cubic extension.
Here abelianity follows from the cyclotomic character values.
In a quadratic pair $|\Delta|\mid16$ and
$v_2(\Delta)$ is even by the determinant, leaving $-4$.
But this requires $8=4m^2$ by the nonreal pair.
All simples are thus self-dual. The three rows are congruent
modulo two since no nonempty subset has integral reciprocal
mass there, so all join the dimension block.
Also $N(D)$ has even valuation at five by determinant.
We claim
\begin{equation}\label{eq:q5highN}
                  N(D)\ge8^5\cdot5^{10}.
\end{equation}
Otherwise $N(D)=8^5\cdot5^8$, since any other prime contributes
at least a fifth power by invariance of $(D)$, and $e=3$.
The integral element $Y=25w=200/D$ then has norm $25$,
trace $125$, and positive valuation at the prime above five.
Here $w=8/D$ is scalar modulo four by the argument of
\eqref{eq:q5mod8}, hence $w\equiv1\bmod4$ by its trace.
Thus $Y=25+4z_0$ for a trace-zero algebraic integer $z_0$.
Expansion of the norm modulo $32$ shows that its second
elementary symmetric function is even, since
$25^5\equiv25\bmod32$. Therefore $4\mid\Tr(z_0^2)$.
On the other hand Parseval on the four nonconstant modes
at conductor $25$ gives
\[
             \Tr(z_0^2)\le4\cdot50^2/(5\cdot25)=80.
\]

Let $u_i$ be the periods of $\zeta_{25}$ on the five cosets
of the order-four subgroup of $(\Z/25)^\times$. Their sum
is zero and the trace Gram matrix is $25I-5J$, with $J$
all ones. Indeed for a fixed first exponent sum the
Ramanujan sums at its sums with the four exponents in the
other coset. Precisely one is divisible by five and it is
zero modulo $25$ exactly for the same coset. The period
traces are zero, so $1$ and any four periods form an
integral basis by determinant $25^4$. Hence
$z_0=\sum a_i u_i$ for integers $a_i$. Each period reduces
to four at five, while $z_0$ reduces to zero. Thus we can
translate the $a_i$ by a common integer to have sum zero.
This gives $25\mid\Tr(z_0^2)$, impossible with the preceding
bound and divisibility by four. This proves \eqref{eq:q5highN}.

By \eqref{eq:q5start} the four larger reciprocals have
initial sums at least $.07,.19,.33,.61$. Hence
\[
  D>.07\cdot.12\cdot.14\cdot.28\cdot8^5\cdot5^{10}
       >10^8,\qquad
  f_\chi<15\quad(\chi\ne\FPdim).
\]
Three is prime to the exponent. Indeed otherwise
$v_3(s)<0$ at this inert prime by \cite[Lemma~8.1]{R7}
and the categorical Cauchy theorem.
Write $\sigma$ for inverse Frobenius at three, so
$\nu_3(X)$ is the multiplicity of $X$ in the restriction
of the $\sigma$-translate of the vacuum.

\paragraph{The third rotation.}
Put $W=p_\sigma$. We show $W>.110$.
At conductor $25$ the images of $3$ and $2^2$ agree in
the quintic quotient, since $2^7\equiv3\bmod25$.
On the nonconstant vacuum modes apply
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} with coefficients
$2.18+\xi^2,.69$, $\xi=\eta(2)$. Indeed on these
positions $ST^3S$ is the inverse-Frobenius translate
of $S$ by Proposition~\ref{li:rotation}, so that $\xi^2$ is
its Fourier multiplier. The larger of
\[
 |2.18+\xi^2+.69\xi|,\quad
 |-(2.18+\xi^2)/2+.69\xi|,\quad .69
\]
is less than $2.015$ for $\Re\xi>0$ and $2.007$ otherwise,
by squaring. Inverting at the vacuum gives
\[
 W\ge \frac{3.18s+.69Q-2(2.015+2.007)/5}{5}
             -2.18/D-.69\sqrt{8/D}>.110 .
\]
By the coprime formula the trace of third rotation on
any simple $X$ is real. Its upper bound is
$[X^3:1]=N_{XX}^X$ by self-duality. Character inversion
and the coprime formula give
\[
  N_{XX}^X=\sum_\chi\chi(X)^3/f_\chi,\qquad
  \nu_3(X)=\sum_\chi\chi(X)/\sigma(f_\chi).
\]
The errors upon keeping only the Perron terms are bounded by
$\sqrt{15}$ and $\tfrac12\sqrt{15}$ respectively. For the
first use $\sum\chi(X)^2/f_\chi=1$. For the second apply
Cauchy--Schwarz using
$\sum f_\chi^{-2}\le(s^2+4/25)/5+3/64<1/4$.
Consequently
\[
        d_X^3/D-.110d_X+1.5\sqrt{15}\ge0 .
\]
Set $h=\sqrt{.1075D}$. This cubic is negative at
$\sqrt h,h$, by division by the argument and $D>10^8$.
Thus the objects of dimensions below $\sqrt h$ span a
proper subcategory by convexity and $\sqrt h\,\sqrt h=h$.
By Lemma~\ref{lem:q5gen} all seven nonunit dimensions exceed $h$.

An eight-row off the unit consists of seven signs or three
signs and a single entry $\pm2$. All three rows have the
same parity support. In the first case at least four dimensions
on one side of a signed sum are balanced, up to one, by at
most three others. Thus
$D\ge4h^2+(4h-1)^2/3>D$.
In the second case the three signs are on the same three
positions. The doubles are on distinct positions: if two
coincide, orthogonality forces the four signs including the
unit to agree and the doubles to be opposite. Subtraction
contradicts orthogonality to the dimension row.
Thus the four sign entries in the three rows are mutually
orthogonal. In at least one row the three nonunit signs are
mixed. The two dimensions on the majority side must balance
the third and twice a further dimension, up to one, since
placing the double on the majority side would force the
single dimension to exceed $4h-1$.
It follows that $D\ge5h^2+(3h-1)^2/2>D$.
This completes the proof.
\end{proof}
\subsection{Two short spectra at conductor eleven}
We keep the notation of Section~\ref{sec:quint}. Henceforth
$c=11$. Use the periods
\begin{equation}\label{eq:q5periodbasis}
 b_i=\zeta_{11}^{2^i}+\zeta_{11}^{-2^i},\qquad 0\le i<5 .
\end{equation}
Each has trace $-1$. Their trace Gram matrix is
$11I-2J$ with $J$ all ones, by summing the products.
Its determinant $11^4$ equals the field discriminant,
so they form an integral basis.

The primes $3,5,7,13,19$ are inert, by reduction
modulo eleven. In particular a rational row of valuation one
at any of these primes requires a complementary partner
by Proposition~\ref{li:conductor}. If there is just one other rational
factor in its block, that row also has valuation one and
the reciprocal sum of the two is integral there.
At three, if any signed codegree is divisible by three then
$v_3(t)=-v_3(E)\le-2$ by inertness.

\begin{lemma}\label{lem:q5six}
If the signed codegrees include six, then $t\ge29/40$,
and at $e=2$ we have $t\ge3/4$.
\end{lemma}
\begin{proof}
Use the notation $6,b,B$ of Lemma~\ref{lem:q5low}. Thus
$6\mid b$, $v_2(b)=1$, $b\ge18$ and $v_2(B)=e$.
If $b$ is the partner of six at three then $b\ge30$ and
$9\mid B$, giving $B\ge36$ and $t>3/4$. Otherwise the
partner is $B$, so $3\parallel B$, $9\mid b$. At $B>12$
the inequalities follow from $B\ge24$, and $B\ge60$
at $e=2$.

Suppose $B=12$. Write $A,R,H$ for the three minus vectors
in order of codegrees $6,b,12$. The vector $A+R$ is fixed
by $S_2$ and $A+H$ by all odd $S_p$, by their block sums
at two and three and the unit codegrees elsewhere in the
local sense. Consequently
\[
   \langle A+R,S(A+H)\rangle=1,\qquad C_{RH}=5/6 ,
\]
where we subtracted the $A$ row sum on the three labels.
Write $C_{AH}=n/6$. The rows of $6,b$ are congruent modulo
two. Evaluating on the forgotten $12$-label gives
$n\equiv5b/6\equiv1\bmod2$.
Also $C_{HH}=1-5/12-(5+n)/6$. Thus $n\ge-1$, since
$n\le-3$ would give
\[
         \|SH\|^2\ge 5/12^2+1/4+25/36+1/16>1 .
\]

On the same invariant vectors we have $I+V\succeq\pm2C$
by \eqref{li:forms}. Apply these two
inequalities at $R+H$ and $R-H$ and add to get
$V_{RR}+V_{HH}\ge4/3$. But $V_{RR}<1$ since
$\chi_b(z)=1+(1-\chi_6(z))b/6\ne0$.
The $V$ and $C$ columns at $A+R$ agree by the argument
of Lemma~\ref{lem:q5local}, since $S_2$ fixes their sum.
Hence
\[
  V_{HH}=1-(5+n)/6-5\chi_{12}(z)/12 .
\]
Here $\chi_{12}(z)\ge0$. Otherwise parity and
$Q=1-1/6-1/b-\chi_{12}(z)/12$ give $Q\ge17/18$.
If $\chi_6(z)=2$ this contradicts contraction of $V$ on
$x$ by the six-coordinate alone. If $\chi_6(z)=0$, then
$\chi_b(z)/b>1/6$, again impossible since
$(17/18)^2+5/36>1$. Thus $V_{HH}\le1/3$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:q5short}
Unless $t\ge29/40$, and $t\ge3/4$ at $e=2$, the three
signed codegrees are $(8,8,8)$ or $(8,9,11)$.
\end{lemma}
\begin{proof}
We can take them at least eight by Lemmas~\ref{lem:q5prime}
and~\ref{lem:q5six}. We use the determinant of the rational
metric and the Hilbert symbol test of
Proposition~\ref{prop:q5four}. For a singleton $B=2^eG$
and a pair $b,b$ in a quadratic field of discriminant $\Delta$,
the last three diagonal coefficients, up to squares, are
$B,2b,2b|\Delta|$. Thus $v_2(\Delta)$ is even, $|\Delta|\mid2b$
and $(-2Bb,-|\Delta|)_2=-1$. For a rational triple with
single maximum $B$ and other valuations $j,l$ we have
$j\equiv l\bmod2$. In particular two odd rational rows are
impossible at even $e$. Indeed all three odd parts must agree
modulo four by the quaternion symbol, whereas
$N(w)\equiv\Tr w\equiv-1/G\bmod4$ requires the two other
odd parts to have product $-1\bmod4$.

At $e=2$, if all three valuations are two we have $t\ge3/4$.
For just one, say at $B$, the others are both odd or both
twice odd. In the odd case only a quadratic pair remains.
Two nines cannot give a quadratic pair as noted above, and
two values at least thirteen suffice. At two elevens, $t<3/4$
requires $B=12$, impossible at three. In the twice-odd case
both values are at least ten. To have $t<3/4$ requires
$B=12$ and a ten, since otherwise the reciprocal sum is at
most $2/10+1/20$ or $2/14+1/12$. If the second value is
also ten then the twelve is isolated at three, even allowing
a quadratic factor, since its codegree is a unit at three.
If the second is distinct then it must be $14$ by the mass
bound and is impossible at seven.

Let $e\ge3$. If all three numbers are at least nine, one
is at least sixteen, so a mass above $11/40$ is possible
only with two nines: $1/16+1/9+1/10<11/40$.
This forces $B=16$ and violates the even-$e$ test.
If two are eight, the other must be divisible by eight
and less than forty. An eight-pair cannot be quadratic
by the discriminant test ($-4$ would require $8=4m^2$
from the sole dual pair). A value $24$ is excluded at three.
At $B=16,32$ the determinant gives
$N(w)\equiv1\bmod8$, while
$N(w)\equiv2^e t+4\equiv3-2^{e-2}\bmod8$.

Finally suppose just one eight occurs. The two other
reciprocals sum to more than $3/20$. A higher dyadic
valuation would require a number at least sixteen, and the
other at most eleven. Parity of the sum of the two lower
valuations forces this last number to be ten, impossible
at five since the larger one has to be sixteen.
Thus $e=3$. A repeated pair $b,b$ has $9\le b\le13$.
If it is quadratic then the odd part of $|\Delta|$ must
be $3\bmod4$ by $N(w)\equiv\Tr w\bmod4$. For odd $b$
this contradicts the Hilbert symbol, since
$N(w)\equiv3\bmod8$ gives $-|\Delta|$ of unit squareclass
$5\bmod8$ and $2Bb$ has even valuation. At $b=10$ no
discriminant dividing twenty has odd part $3\bmod4$,
and $b=12$ violates $v_3(t)\le-2$.

Write the two remaining rational codegrees as $2^j J,2^l L$
with $j,l<3$. If both are twice odd then one is ten,
requiring another multiple of five of valuation one there.
The only possible value is again ten and their reciprocal
sum is nonintegral at five. If both are odd, $JL\equiv3\bmod8$
by $N(w)\equiv\Tr w+4$. The smaller one is $9,11$ or $13$.
At $11$ the next is at least $17$ and at $13$ at least
$15$, both too large. With nine the only choices are
eleven and nineteen, the latter impossible at nineteen.
If either is divisible by four, then either both are at
least twelve or the other is nine or eleven. A twelve
cannot occur by the three-adic test, also excluding it
beside nine by the lack of a valuation-one partner.
The only remaining multiple of four is $20$ beside nine,
impossible at five.
\end{proof}

\begin{proposition}\label{prop:q5desceleven}
At conductor eleven there is a positive conjugate unless the
signed complementary codegrees are $(8,8,8)$ or $(8,9,11)$.
\end{proposition}
\begin{proof}
Assume the two exceptions absent, maximize $E$ and suppose
$E<D$. We first improve the trace estimate $A=\Tr(E/D)>12$
at $e=2$ to $A\ge19$.
Indeed $\alpha=E/D=1+2u$ with $u$ integral by
\eqref{eq:q5dyad}. If $A<19$ then
$m=\Tr u=4,5,6$. In the period basis of
\eqref{eq:q5periodbasis} write $u=-\sum a_i b_i$ and
$T_0=\sum a_i^2$. By strict AM--GM the sum of the ten
products of two conjugates of $\alpha$ is greater than ten.
Thus
\[
    5+4m+44T_0-8m^2=\Tr(\alpha^2)<(5+2m)^2-20 .
\]
Combining with $T_0\equiv m\bmod2$ and $5T_0\ge m^2$
gives the following possibilities, with the coefficients
given in increasing order:
\[
\begin{array}{c|c|l}
m&T_0&(a_i)\\\hline
4&4&(0,1,1,1,1)\\
5&5,7&(1,1,1,1,1),(0,1,1,1,2)\\
6&8,10&(1,1,1,1,2),(0,1,1,2,2)
\end{array}
\]
For instance $\sum(a_i-1)^2=T_0-2m+5\le3$ gives
the third column. A constant $u$ is impossible since
$\alpha<1$ here. For the other rows the possible $u$ up
to cyclic shift are $1\pm b_0$, $1+b_0-b_i$ and
$1+b_0-b_i-b_j$, with distinct nonzero indices. Each has a
conjugate below $-1/2$. In the last case for
$(i,j)=(1,2),(1,3),(1,4),(2,3),(2,4),(3,4)$ use
shifts $4,2,4,3,4,2$, respectively, and in the penultimate
case use $4,4,2,2$ in order.
For these comparisons the five $b_i$ are within $.002$
of $1.683,.831,-1.310,-.285,-1.919$ by sign changes of
$X^5+X^4-4X^3-3X^2+3X+1$, with their order fixed by
the cosine expression. This proves the improvement.

By Lemma~\ref{lem:q5short}, $t\ge.725$.
We have $q_0<.001$ since otherwise the initial sums of $q$
at least $.001,.020,.165,.338,.725$ would contradict
$N(E)\ge4^5\cdot11^4$ by multiplication of increments.
The next three entries in increasing order are at least
\[
 b_2=(2t-2\sqrt{5/11})/5-.001,\qquad
 b_3=(b_2+t/5)/2,\qquad
 b_4=((4t-4/\sqrt{11})/5-.001)/3 .
\]
The largest singleton and pair of $p$ are bounded by
$a=(t+4/\sqrt{11})/5$ and $b=(2t+2\sqrt{5/11})/5$.
Consequently
\[
     A\le 1+a/b_2+(b-a)/b_3+(t-b)/b_4 .
\]
The right side decreases on the interval. It is below
$25$ at $.725$ and below $18$ at $.75$. These bounds
contradict Lemma~\ref{lem:q5desc} at $e\ge3$ and the
improvement above at $e=2$.
\end{proof}

\subsection{Descent with three coprime denominators}

\begin{proposition}\label{prop:q58911}
At the signed spectrum $(8,9,11)$ there is a positive
conjugate. If $D_i$ denotes any nonprincipal conjugate of
$D$, then $D_i<34000$ and $D>10^7$.
\end{proposition}
\begin{proof}
Odd codegrees match by Theorem~\ref{li:transfer}.
Thus nine and eleven also occur in the ordinary order,
with a third complementary codegree at most eight by
$s\le t$. Its valuation is $d\ge2$, giving four or
eight. At four the ordinary algebra has four factors,
one quintic and three rational. The quaternion symbol
$(-4\cdot9,-4\cdot11)_2=1$ is impossible by the same
rational form argument as for the signed order.
Thus the triples agree and $s=t=533/792$.

Write $y_i=i(\dim(z)/E)$ as before. The odd rows take
value one on $z$ by Lemma~\ref{lem:q5local}. The remaining
value is even of modulus at most $8/\sqrt5$. Hence
$Q=1-1/9-1/11-\chi_8(z)/8\ge434/792$.
We claim that any two positions have
\begin{equation}\label{eq:q5pair}
                    r=q_i+q_j>.00006 .
\end{equation}
The small difference between $s$ and $\sqrt{5/11}$ makes
the second rotation necessary in this estimate.
By \eqref{eq:q5twopos} with $\lambda=1/5$ we have
\[
      2(t+Q/5)<1.542+5r+\sqrt{8r},
\]
since $M(1/5)<1.542$. This proves \eqref{eq:q5pair}.

Maximize $E$ and suppose $\alpha=E/D<1$. We use two
different bounds on $N(\alpha-1)$. First, $d=e=3$ and both
normalized dyadic reciprocals are scalar modulo four.
Their traces agree, so $\alpha-1$ is divisible by four.
The element with coordinates $(\alpha,1,1,1)$ belongs to
the signed order by equality of masses in \cite[Lemma~2.1]{R7}.
The nine-row at three meets the dimension orbit by
reciprocal mass, as the other two rows are isolated there.
Similarly the eleven-row meets the dimension orbit at
eleven. Thus $\alpha-1$ is divisible by the inert prime
over three and the totally ramified prime over eleven.
In particular
\[
                 |N(\alpha-1)|\ge 4^5\cdot3^5\cdot11 .
\]
On the other hand the smallest $q_i$ is $q_0$ and the
other four in increasing order exceed
$.00003,.044,.074,.134$ by \eqref{eq:q5pair} and
\eqref{eq:q5start}, dividing initial sums by their lengths.
Every $p_i$ is at most $.377$. Thus
\[
 |N(\alpha-1)|=\prod_i |p_i/q_i-1|
    <12600\cdot8\cdot5\cdot2 ,
\]
where the smallest position contributes less than one.
This proves descent. In the positive category the same
reciprocal bounds give $D_i<34000$ away from the Perron
position. Since $792\mid D$, we have $p_0\le1/792$.
Apply the product argument with initial sums of the four
nonprincipal reciprocals bounded below by
$.00003,.08,.18,.63$ using \eqref{eq:q5start}. Thus
$D>.00003\cdot.079\cdot.10\cdot.45\cdot792^5>10^7$.
\end{proof}

\subsection{The upper end at eleven}

We now work in a positive conjugate at conductor eleven.
Thus $s=t$, and $f,g,h$ denote the common complementary
codegrees. Set $\ell=\operatorname{lcm}(f,g,h)$.
We first give a dimension estimate which will also be useful
for smaller $s$.

\begin{lemma}\label{lem:q5gap}
In the positive center let $U=ST^3S$, $W=\Re U_{11}$,
$Z=\Re\langle x,Ux\rangle$, where $x$ is the normalized
sum on the vacuum orbit. Then
\begin{align}
 5W &\ge 2.3s+1.25Q+Z-2.595
               -5(2.3/D+1.25\sqrt{8/D}),\label{eq:q5W}\\
 1.25Q+Z &\ge3.8s-1.55.\label{eq:q5mom}
\end{align}
For any upper bound $k$ on all codegrees other than $D$,
and any simple object of dimension $a$, one has
\begin{equation}\label{eq:q5cubic}
                 a^3/D-Wa+1.53\sqrt k\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
We extend the argument of \cite[\S8]{R7} to three complementary
characters, which need not be rational or real. For each
nontrivial character $\eta$ of the quintic group write
$\xi=\eta(2)$. Then $\eta(3)=\xi^3$.
By \cite[Lemma~7.5]{R7}, on the nonconstant Fourier modes
of the vacuum orbit the compression of $2.3S+1.25V+U$
to the opposite mode costs at most
\[
  \frac{1}{\sqrt{11}}
   \max_{(a,b),(c,d)}|2.3ac+1.25bc\xi+ad\xi^3|,
 \quad
 \begin{array}{l}
 (a,b)=(1,1),(-1/2,1),(0,-1),\\
 (c,d)=(1,1),(-1/3,1),(0,1).
 \end{array}
\]
Here $V=ST^2S$. The squared maxima before division by
eleven are $116/25-27\sqrt5/80$ and
$3103/800+111\sqrt5/160$ for $4\Re\xi=-1\pm\sqrt5$
by substitution. The four bounds sum to less than $2.595$.
The entries between $P_i,P_j$ are translates by $ij$
of the vacuum entry. For $U$ use the generalized indicator
identity \cite[Eq.~(2.5)]{R7} with either index as insertion,
lifting the automorphisms to fix $\Q(\zeta_3)$, since the
third rotation at twist one has cube one.
Thus inversion and $|V_{11}|\le\sqrt{8/D}$ give
\eqref{eq:q5W}. By \cite[Lemma~3.11]{R7}, on full upper
triangular invariants, $Z\ge5s-2Q-2$ and $Z\ge s+(Q-1)/2$.
Take weights $.7,.3$ to obtain \eqref{eq:q5mom}.

Projection of $Ue_1$ onto induction has squared norm at most
$(1+4/11)/5=3/11$. Indeed $U$ alone costs $1/\sqrt{11}$
between opposite nonconstant modes. The entries between a
complementary label $B$ and the five $P_i$ are equal. With
$B$ as insertion the first entry belongs to $K(\zeta_3)$,
and with the vacuum as insertion it belongs to the character
field of $B$ extended by $\zeta_3$. Their intersection is
$\Q(\zeta_3)$ by the degrees. Thus only the constant mode
reaches these positions. The five projected images are
orthogonal, with cost at most one for the constant mode.

Now
\[
 \Re\sum_\chi U_{1,\chi}\chi(X)=\Re\nu_3(X)
 \le [X^2:X^*]=\sum_\chi\chi(X)^3/f_\chi
\]
by rotation on $\Hom(1,X^3)$ and character inversion,
using the conjugate convention on the first sum if needed.
Dropping the non-Perron terms costs at most
$\sqrt{3k/11}$ on the left and $\sqrt k$ on the right,
by $\sum|\chi(X)|^2/f_\chi=1$. This proves
\eqref{eq:q5cubic}.
\end{proof}

\begin{proposition}\label{prop:q5high}
At conductor eleven we have $t<4/5$.
\end{proposition}
\begin{proof}
Suppose $t\ge4/5$. Use Proposition~\ref{prop:q5desceleven}
to pass to a positive conjugate. As in its proof,
$1/D<.001$. By \eqref{eq:q5start}, initial sums of the
four remaining reciprocals are at least
$.049,.209,.397,.799$ in increasing order. Thus
\begin{equation}\label{eq:q5highratio}
   D>.00058\,N(D),\qquad
   f_\chi\le k=\max(21,f,g,h)\quad(\chi\ne\FPdim).
\end{equation}
In particular $s<.91$. Otherwise the same four bounds improve
to $.093,.275,.485,.909$, giving $D>.0015\,N(D)$.
Here $\ell\ge34$ by the reciprocal sum, and $4\mid\ell$.
If $11\mid\ell$ then $\ell\ge44$ and otherwise
$11^4\ell^5\mid N(D)$. Hence $D>.0015\cdot44^5$,
inconsistent with \eqref{eq:q5positiveV} since
$3.2s+Q\ge5.2s-1$.

\paragraph{A uniform bound.}
We claim $D<100000k^2$. Otherwise Lemma~\ref{lem:q5gap}
gives
\[
 W\ge(6.1s-4.145)/5-2.3/D-1.25\sqrt{8/D}>.1464.
\]
Put $H=\sqrt{D/7}$. At $\sqrt H,H$ the sum of the positive
terms of \eqref{eq:q5cubic} divided by the argument is
bounded respectively by
\[
    \frac1{\sqrt{7D}}+\frac{1.53\sqrt k}{(D/7)^{1/4}},
     \qquad \frac17+1.53\sqrt{7k/D},
\]
both below $.146$. Convexity excludes the entire interval.
Thus dimensions below $\sqrt H$ give a proper fusion
subcategory by the product bound. By Lemma~\ref{lem:q5gen}
every nonunit dimension exceeds $H$, impossible.

\paragraph{Bounding the denominator.}
We have $\ell^5\mid N(D)$, and $11^4\mid N(D)$. Therefore
\[
 .00058\,N(D)<100000\max(21,\ell)^2
 \quad\Longrightarrow\quad
 \ell\le\begin{cases}
   556&11\mid\ell,\\22&11\nmid\ell .
 \end{cases}
\]
If $3,7$ or $13$ divides $\ell$, its square divides
$\ell$ by inertness and \cite[Lemma~8.1]{R7}, applied to
the valuation of $s$. For five the residue field argument
still gives $v_5(D)\ge2$ if $5\mid\ell$. Thus if
$5\parallel\ell$ one gains a factor $5^5$ in the norm
bound, impossible at $\ell\ge20$ without eleven and
$\ell\ge220$ with eleven. Taking the multiples of four,
or of $44$ in the first case, leaves
\[
            \ell=8,16,44,88,176,352,396,484 .
\]
Here and below recall that each codegree is at least six,
and seven is excluded by Lemma~\ref{lem:q5prime}.

The case $\ell=8$ has $s=5/8$. At $\ell=16$ only three
sixteens have $s\ge.8$. Now $N(D)/(16^5\cdot11^4)<5$,
so it is one by invariance of $(D)$, since outside eleven
the norm has exponents divisible by five. But
$w=16/D$ has trace $13$, so $w\equiv1\bmod4$ as in
\eqref{eq:q5mod8}. Then $N(w)\equiv13-4\bmod16$
contradicts $N(w)=11^{-4}$.

\paragraph{The four larger denominators.}
Put $r=N(D)/\ell^5$, $Y=\ell/D$ and write $a\le b\le d'$
for the three integers $\ell/f,\ell/g,\ell/h$ in increasing
order. Thus
\[
  .09\ell<a+b+d'\le.2\ell,\qquad
  T_0=\Tr Y=\ell-a-b-d'.
\]
The integer $r$ is a power of eleven times a fifth power.
Here are the bounds from \eqref{eq:q5highratio} and the
uniform bound, rounded outwards.
\[
\begin{array}{c|rrrr}
\ell&176&352&396&484\\\hline
 r<&31.63&3.96&2.78&1.53\\
 k/\sqrt r>&31.29&177&237&392
\end{array}
\]
Thus $r=1$, or $r=11$ only at $176$. In the last three
columns $a=1$ and at $176$ we have $a\le5$, with $a=1$
if $r=11$.
Since $Y$ is odd scalar modulo two, $T_0\equiv1/r\bmod4$.
At $e\ge3$ it is scalar $\epsilon=\pm1$ modulo four,
so $1/r=N(Y)\equiv T_0-4\epsilon\bmod16$ by expansion.
Hence $T_0\equiv5,15\bmod16$ for $r=1,11$ respectively.

At $176$ the divisors in range are $1,2,4,8,11,16,22$.
For $r=1$ they must sum to $27$, with $a\le5$.
Only $(1,4,22)$ works, giving codegrees $176,44,8$,
impossible by the dyadic determinant parity. At $r=11$
the sums are $17,33$ with $a=1$, giving $(1,8,8)$
and $(1,16,16)$. At $352$ add $32,44$ to the divisor
list. Neither $43$ nor $59$ is a possible sum with $a=1$.
At $396,484$ we have $b+d'\equiv2\bmod4$. Hence both
are odd, since one divisor twice odd and one divisible by
four would violate determinant parity. All three codegrees
have valuation two. At $484$ the smaller two would both be
at least $44$, impossible by $s<.91$. At $396$ at least
one is $12$, as the next choice is $36$. A single twelve
requires another codegree of valuation one at three by
the local partner rule, necessarily $132$, but
$33+3\not\equiv2\bmod4$.

For $(12,12,396)$ we have $s=329/396$, so the valuation
of $s$ at three does allow this triple. Instead use
$r=1$, hence $N(D)=396^5$. If the twelves form a
quadratic pair of discriminant $\Delta$, the determinant
requires $396^6\cdot12^2|\Delta|$ to be a square.
Thus $\Delta=-4$. There is then just one pair of nonreal
columns by the trace of duality. The squared distance
of the two rows would give $24=2\cdot4m^2$ for an
integer $m$, impossible. The twelves are therefore
rational. At three each must have a unique partner by
Proposition~\ref{li:conductor}. The inert dimension factor
and the $396$-axis both have codegree valuation two,
so neither has trace dual the maximal ideal on its
full order. The twelves must pair with one another,
but their reciprocal sum $1/6$ is not integral at three.

\paragraph{The eleven-parts.}
At $44,88$ take the divisors at least six, respectively
$11,22,44$ and $8,11,22,44,88$. Keeping an odd number at
maximum dyadic valuation, the other two valuations of the
same parity, and $.09<1-s\le.2$ gives
\[
 \begin{array}{c|l}
 44 &(44,22,22)\\
 88 &(88,88,8),\ (44,44,8),\ (88,44,11),\
             (88,22,22),\ (88,11,11).
 \end{array}
\]
There is no cubic orbit among the remaining triples.
If $b,b$ is a nonrational pair here or at $176$, its
discriminant must be $-11$ or $44$. Indeed use
$|\Delta|\mid2b$, even $v_2(\Delta)$ and, for an imaginary
pair, $b=|\Delta|m^2$ from the single pair of dual columns.
For $(8,b,b)$, $b=44,88$, the odd part of $N(w)$ modulo
eight is therefore $1$ or $3$ by determinant, whereas
$\Tr w+4=11-16/b$ is $7$ or $5$, respectively.

In the other triples all three codegrees have valuation
one at eleven. Three rational rows require two to pair
there, since at most one can pair with the dimension field.
This requires two powers of two among $1,2,4,8,16$ to
sum to zero modulo eleven, impossible. In the quadratic
case the pair gives a single ramified factor with maximal
projection at eleven by the discriminant and the squared
distance $2b$ of the rows. Its weighted dual is the maximal
ideal. Thus this factor and the singleton of codegree $B$
must pair with one another, by Proposition~\ref{li:conductor}.
This requires $11^2\mid2B+b$, leaving only
$(B,b)=(176,11)$. But then the eleven-row is separated
from the five dimension positions. Its pairing against
their block in Lemma~\ref{lem:q5local} gives $5/11=0$.
\end{proof}

\subsection{The end of the six-row}

Assume henceforth a positive conjugate at conductor eleven
with $s<4/5$.

\begin{lemma}\label{lem:q5nosix}
There is no six.
\end{lemma}
\begin{proof}
Continue the notation of Lemma~\ref{lem:q5six}, now using
$A,R,H$ for the positive induction labels of codegrees
$6,b,B$. If $R$ is the partner of $A$ at three,
$e_A+e_R$ is fixed by the local groups at two and three,
and $e_A$ by all others. Thus $C_{AA}+C_{AR}=1$ and
$C_{AH}=-5/6$, which costs at least $1/2+25/36>1$
in squared norm.

So $H$ is the partner at three. We have $B/3\equiv1\bmod3$
by the reciprocal mass of their block, and $4\mid B$.
Hence $B\ge48$, since twelve was excluded in
Lemma~\ref{lem:q5six}. This gives $1/b>1/30-1/48=1/80$.
As $9\mid b$ and $v_2(b)=1$, we have $b=18,54$.

Now $e_A+e_R$ is fixed by all local factors except possibly
at three, and $e_A+e_H$ is fixed there. Hence
$C_{RH}=5/6$ as in Lemma~\ref{lem:q5six}. Write
$C_{AH}=n/6$. Again $n$ is odd and $n\ge-1$, since
otherwise $C_{HH}\ge1-5/48-2/6>5/9$ which is incompatible
with $C_{RH}^2+C_{HH}^2\le1$.
The inequalities on $R\pm H$ and the column of $e_A+e_R$
used in that proof give
\[
  V_{RR}+V_{HH}\ge4/3,\qquad
  V_{HH}=1-(5+n)/6-5\chi_B(z)/B .
\]
Thus $\chi_B(z)\le0$ and $Q\ge1-1/6-1/b\ge7/9$.
Contraction at $x$ now excludes $\chi_6(z)=2$ by
$Q^2+5/9>1$. Therefore $\chi_b(z)/b=1/b+1/6$.
But $I-V\succeq0$ on $x,R$ requires
\[
      5(1/b+1/6)^2\le(1-Q)(1-V_{RR})
                       \le(1/b+1/6)\cdot2/3 ,
\]
which is impossible.
\end{proof}

\subsection{Arithmetic of the triples}

\begin{lemma}\label{lem:q5types}
The triples with $s<4/5$ in a positive conjugate are among
the following, with the displayed order of the codegrees.
\[
\begin{array}{c|l}
\text{repetition}&(8,8,8m),\ m\equiv1\bmod4,\quad
                    (11,11,16),\ (11,11,36)\\
\text{short isolated cases}&(8,25,27),\ (9,12,96),\ (9,16,32)\\
\text{three families}&(9,11,h),\ (8,9,h),\ (8,11,h)
\end{array}
\]
In the last row the entries are strictly increasing and
$11\nmid h$ whenever the middle entry is eleven.
In $(9,11,h)$ we have $e=v_2(h)$ odd and at least three.
In $(8,g,h)$ of the last row either $h$ is odd or
$v_2(h)=2$. More precisely
\[
 \begin{array}{c|cc}
     &h\text{ odd}&h\text{ even}\\\hline
 g=9& h\equiv3\bmod8 & h\equiv4\bmod32\\
 g=11& h\equiv1\bmod8 & h\equiv28\bmod32 .
 \end{array}
\]
\end{lemma}
\begin{proof}
We have $8\le f\le g\le h$ and $1/f+2/g>1/5$.
We use the determinant, the dyadic Hilbert symbol and the
norm congruence as in Lemma~\ref{lem:q5short}.

\paragraph{Repetition.}
For equal entries $b,b$ of valuation $j<e$ write the third
entry as $B=2^eG$. Then $N(w)\equiv-1/G\bmod4$, so a
quadratic pair is required and the odd part of $|\Delta|$
is $3\bmod4$. The symbol $(-2Bb,-|\Delta|)_2=-1$ requires
that odd part to be $3\bmod8$ and $j+e$ even. Thus
$j\le e-2$. In the real quadratic case $\Delta$ is divisible
by four, and $2b/\Delta$ is even. Indeed the difference
of the rows divided by $\sqrt\Delta$ is integral and
orthogonal to the sign vector of second indicators, as
both evaluations on $z$ agree. Its squared length is
therefore even. In the nonreal case $b=|\Delta|u^2$.
These observations exclude $j=1$. For $j=0$ we need a
nonreal pair, $B\ge12$ and $b<18$, leaving only $b=11$.
Here $B<55$ and $e$ is even. The isolated valuations at
$3,5,7,13$ exclude $12,20,28,48,52$.
At $44$ the rational and ramified axes would have to pair
at eleven, as at the end of Proposition~\ref{prop:q5high},
but $121\nmid 2\cdot44+11$. This leaves $16,36$.
At $j\ge2$ we have $B\ge16$ and $b\le14$, leaving eight,
which cannot be quadratic, and twelve with $B=16$,
impossible at three.

When all valuations equal $e$, mass gives $e=2,3$.
At $e=2$ only a repeated twelve with third codegree
$12,20,28$ works by size. Each violates $v_3(s)\le-2$.
At $e=3$ a repeated $24$ beside eight likewise fails
at three. This leaves two eights. As in
Proposition~\ref{prop:q5large} the rows are rational,
including at three eights. For $h=8m$ we have
$m\equiv N(w)\equiv2-1/m\bmod8$, hence $m\equiv1\bmod4$.

\paragraph{Distinct entries.}
The rows are rational. If a prime $p=3,7,13,17,19$ occurs
to exponent one in any entry, two entries have this
valuation by the partner rule and the third is divisible
by $p^2$, by inertness. For $p\ge7$ this is impossible
already by $2/14+1/49<1/5$. For three, the entry divisible
by nine must be nine. Indeed otherwise the most favorable
triple is $12,15,18$ and the next possibility already has
reciprocal sum below $1/5$ (the sole valuation one at two
in the first triple is impossible). The other entries with
nine start at $12,15,21$. A fifteen needs a second
valuation one at five, and $1/9+1/15+1/45=1/5$ is too small.
Here $30$ would have the only valuation one at two.
A $21$ is excluded at seven. Thus we have $9,12,h$, where
$h<180$ and $h/3\equiv2\bmod3$ by the local sum.
The odd case for $h$ fails the even-$e$ test in
Lemma~\ref{lem:q5short}. A tie in valuation at two is
impossible, and an even $e>2$ would require the odd parts
of $9,12$ to agree modulo four by the Hilbert symbol.
The multiples of $24$ remaining after the congruence at
three are $24,96,168$. At $24$ the norm would be both
$1$ and $3$ modulo eight by \eqref{eq:q5mod8} and
determinant, and $168$ fails at seven.

Two entries $2r,2l$ of valuation one at two require $e$
even. Indeed $rl\equiv-1\bmod4$ by determinant and trace.
At odd $e\ge3$ the symbol $(-rl,-2^{e+1}rG)_2$ would
be trivial for the third entry $2^eG$. If a ten occurs,
the other twice-odd entry must be divisible by five.
In fact their evaluations $a,b$ on $z$ satisfy
$(a-1)/10+(b-1)/(2l)=0$ by the dyadic block sum.
Here $a=0,\pm2,\pm4$, and $-4$ gives $b/(2l)>1/2$.
Thus $2l\ge30$. The third entry is at least sixteen
since twelve was just treated, and
$1/10+1/30+1/16<1/5$. Without ten both twice-odd entries
are at least $18$, since fourteen is excluded at seven.
Again $2/18+1/16<1/5$.
This disposes of valuation one at two. A remaining
valuation one at five needs two such entries, of sizes
at least $20,40$, by the preceding exclusions, also
impossible since $1/8+1/20+1/40=1/5$.

\paragraph{Last divisors.}
Since $g<27$, the available first two numbers are now
drawn from $8,9,11,16,23,25$. If eleven occurs, another
multiple of eleven is impossible. Indeed its axis either
pairs with the eleven-row, leaving the five dimension
entries uncancelled in that column, or the eleven-row
pairs with the unique dimension factor leaving the other
axis alone.
At $f=8$ the second and third entries $9$ or $11$ and
$h$ satisfy the displayed table: the two lower valuations
are even and $e=3$ is the unique maximum by parity of
the determinant. For $h$ odd we obtain $gh\equiv3\bmod8$,
and for $h=4H$ we get $gH\equiv3-2/H\bmod8$.
For $(8,16,h)$ we need $8\parallel h$ and $h<80$.
The isolated primes leave only $72$, failing the trace
congruence ($9\not\equiv4-1-2-2/9\bmod8$).
At $(8,23,h)$ or $(8,25,h)$ we have $h<32$ or $h<29$,
respectively. The same odd-part congruence leaves
$29,27$ respectively, and $29$ is inert.

At $(9,11,h)$ use the even-$e$ test again.
At $(9,16,h)$ we have $h<38$ and either $h=32$
or $e=4$ with the other two valuations even.
In the latter case the odd parts must agree modulo four,
impossible at odd $h$ by the norm modulo four, leaving
$36$. But then $N(w)\equiv1$ and
$\Tr w+4\equiv4-1-4/9\not\equiv1\bmod8$.
No other first pair has enough mass.
\end{proof}
\subsection{Refinements of the third rotation estimate}

We detail the constants to be used below. Write
$Z_0=\langle x,Ux\rangle$. For $z_0=1$ or $1\pm i\sqrt3$
put $W_{z_0}=\Re(z_0 U_{11})$. For a rational row $A$ put
$\gamma_A=\chi_A(\nu_3)$, using the convention
$U_{1,A}=\gamma_A/f_A$. These are Eisenstein integers.
By Corollary~\ref{li:support} and Proposition~\ref{li:rotation},
\[
 \gamma_A=1\quad (3\nmid f_A),\qquad
 \gamma_A\in(1-\omega)\Z[\omega]\quad(3\mid f_A),
 \quad \omega=e^{2\pi i/3}.
\]
In the second case $\Re\gamma_A\in(3/2)\Z$.
This divisibility holds also with any twist-one insertion.
The induction sum is fixed, so $Z_0=1-\sum\gamma_A/f_A$
for three rational rows.

\begin{lemma}\label{lem:q5refine}
Write $k$ for an upper bound on all non-Perron codegrees.
Each entry of the following table gives
\[
 W_{z_0}\ge
  \frac{a s+bQ+\Re(z_0 Z_0)-c_0}{5}
               -a/D-b\sqrt{8/D}.
\]
\[
\begin{array}{c|ccc}
\text{hypothesis}&a&b&c_0\\\hline
z_0=1&2.3&1.242&2.5874\\
z_0=1\pm i\sqrt3&2.3&1.25&2.613\\
z_0=1,\quad 3\nmid fgh&1.755&1.162&2.043
\end{array}
\]
Inequality \eqref{eq:q5cubic} holds with $W_{z_0}$ and
$(1+|z_0|\sqrt{3/11})\sqrt k$ as the error.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:q5gap} use
$(z_0 U+\bar z_0 ST^{-3}S)/2$, taking real parts on the
diagonal. The sum of its coefficients is one and the sum
of moduli is $|z_0|$. Thus in the bound before division by
$\sqrt{11}$ only the separate term for the norm off the
first ternary level changes, from $1$ to $|z_0|$.
In the last row three is prime to the exponent by inertness,
\cite[Lemma~8.1]{R7} and Corollary~\ref{li:primeexp}, and $s$ integral
at three. So only $(c,d)=(1,1)$ in the proof of
Lemma~\ref{lem:q5gap} is used. The upper bounds for the
two maxima in the three rows are respectively
\[
 (1.9665,2.3238),\quad (2,2.3303),\quad(1.4039,1.9833),
\]
by $4\Re\xi=-1\pm\sqrt5$. Multiply their sums by
$2/\sqrt{11}$.
Finally $\Re(z_0\omega^j)\le1$ in each case, giving
the cubic by the same character estimate.
\end{proof}

For clarity we specify the size conditions for the argument.
For $s\ge.725$, the four remaining reciprocals after deleting
$1/D<.001$ have initial sums at least
$.019,.164,.337,.724$. Consequently
\begin{equation}\label{eq:q5mediumheight}
        k=\max(53,h),\qquad D>.00018\,N(D)
\end{equation}
suffice. In Lemma~\ref{lem:q5types}, apart from
$(8,9,11)$ and repetitions, we have
\begin{equation}\label{eq:q5size}
             D>350000\,k^2 .
\end{equation}
Indeed $\ell\ge72$. If eleven does not divide $\ell$,
use $11^4\ell^5\mid N(D)$. If eleven does divide $\ell$
then $\ell\ge792$ and $\ell\ge2k$: with $9,11$ use
$\ell\ge11h$, with $8,11$ use $\ell\ge22h$, and with
$8,9$ use $v_2(h)\le2$. This proves \eqref{eq:q5size}.
In the same cases with $h\ge900$, $D>4\cdot10^6 k^2$
by the same argument, using $\ell\ge2h$ also in the
absence of eleven for the three families.

\paragraph{Using the gap.}
For $z_0=1$, $D>350000\,k^2$, $k\ge53$, each of the
following is impossible:
\begin{align}
 W&>.145, \label{eq:q5gapall}\\
 W&>.123 \quad\text{in the presence of a rational eight}.
                                                  \label{eq:q5gap8}
\end{align}
In the second line $W>.1215$ suffices if
$D>4\cdot10^6 k^2$ and $k\ge900$.
Indeed choose $\rho=1/7,.1213,.1213$ in the three assertions,
respectively. For $P=\sqrt{\rho D}$ the positive terms
of the cubic divided by the argument are at most
\[
   \sqrt{\rho/D}+1.53\sqrt k/(\rho D)^{1/4},
   \qquad \rho+1.53\sqrt{k/(\rho D)}
\]
at $\sqrt P,P$, respectively. Both are below the stated
thresholds. As before Lemma~\ref{lem:q5gen} now forces
all seven nonunit dimensions above $P$.
For an eight-row with nonunit entries $a_i$ put
$d_i=P+y_i$ there. Then $\sum a_i$ is odd and
$\max|a_i|\le2$. Thus $\sum y_i\ge(P-1)/2$.
Also $\sum y_i^2\ge(P-1)^2/7$, and in fact
\[
               D\ge 7P^2+P(P-1)+(P-1)^2/4 .
\]
To see the strengthening, if the row is seven signs use
$\sum y_i\ge P-1$. Otherwise take the majority side
in the signed sum, using the coefficients as weights.
If the double is on this side, the opposite side has
only unit coefficients and we again have $\sum y_i\ge P-1$.
If the double is on the minority side it is alone there.
Indeed the four absolute values are $2,1,1,1$. Then its
$y_i$ is at least $(P-1)/2$. The displayed bound is
inconsistent with $P^2=.1213D$ under \eqref{eq:q5size}.

The argument for \eqref{eq:q5gap8} at $W_{z_0}>.123$ also
works for $|z_0|=2$ if $D>2\cdot10^6 k^2$:
replace $1.53$ by $2.05$ in the estimates. Likewise the
first line with $W_{z_0}>.145$ holds at this larger height.

\subsection{Odd rows and one even row}

\begin{lemma}\label{lem:q59single}
If nine is a rational codegree and the other two are
prime to three, then for some $z_0=1,1\pm i\sqrt3$ one has
\[
                    \Re(z_0 Z_0)\ge s+1/9 .
\]
\end{lemma}
\begin{proof}
In the nine-column all twists have order a power of three.
Write $B$ for this label. The two other complementary rows
pair to zero with $B$ under $S$ and $U$ if their columns
are fixed by the local group at three. Indeed $B$ is fixed
by all other factors, and in $ST^3S$ the prime-to-three
factors fix $B$, while the three-factor fixes these rows.
Thus $C_{BB}=4/9$, $U_{BB}=1-5\gamma_B/9$.
On upper triangular invariants supported at the single
prime three one has
\[
                  I+2\Re U\succeq3C .
\]
Indeed by \eqref{li:trivial} the joint eigenvalues
of $(C,\Re U)$ at three are
$(1,1)$, $(-1/3,1)$, $(0,-1/2)$ and $(0,0)$.
Thus $\Re\gamma_B\le3/2$. For a multiple of $1-\omega$
in $\Z[\omega]$ this gives $\Re(z_0\gamma_B)\le0$ for
some indicated choice, as required.
\end{proof}

\begin{proposition}\label{prop:q5midfirst}
The triples in Lemma~\ref{lem:q5types} with no eight,
and the triple $(8,25,27)$, are impossible.
\end{proposition}
\begin{proof}
For the three isolated cases use $s\ge.795$ in
\eqref{eq:q5W}--\eqref{eq:q5mom}, obtaining $W>.140$.
Use $\rho=.135$ in the gap argument. There is a rational
even row of codegree at most sixteen. Its seven nonunit
entries have odd sum and modulus at most three, giving
$D\ge7P^2+2P(P-1)/3>D$.

For $(11,11,h)$ the $h$-column is fixed by the eleven-factor
and the eleven-columns by all the others. On the latter
the $V$-pairing with the vacuum is $1/11$ by coprimality,
even if the characters are nonreal. Cross entries of $C,V$
between $h$ and these columns vanish, since the two local
supports are disjoint, as in Lemma~\ref{lem:q59single}.
Thus $C_{hh}=1-5/h$ and $V_{hh}=1-5\chi_h(z)/h$.
In particular $\chi_h(z)\le2$ and $Q\ge s-1/h$.
At $36$ use $Z\ge s+(Q-1)/2$ in \eqref{eq:q5W}, giving
$W>.16$. Here $D>.00018\cdot396^5$ suffices for
\eqref{eq:q5gapall}. At $16$ use the last line of
Lemma~\ref{lem:q5refine}, with $Z=s$ by
\cite[Lemma~7.1]{R7}. The four initial sums in
\eqref{eq:q5mediumheight} can be increased to
$.0315,.182,.361,.754$ by \eqref{eq:q5start}. Hence
$k=32$, $D>.000333\cdot176^5>56\cdot10^6$ and $W>.167$.
These bounds still make the cubic negative at $\sqrt P,P$
for $\rho=1/7$.

Let the triple be $(9,11,h)$, with $B$ the nine-row.
Here $h\ge32$ since $24$ fails at three.
The height satisfies $D>10^7 k^2$ by
$\ell\ge792,\ \ell\ge11h$. If $3\nmid h$, as above
$Q\ge s-1/h$. With $s>.766$ the bound of
Lemma~\ref{lem:q59single} gives $W_{z_0}>.168$ in
Lemma~\ref{lem:q5refine}, impossible.

If $3\mid h$ then $72\mid h$ since there is no valuation
one at three. Both $72,288$ give $v_3(s)>-2$ and $360$
fails at five. Thus $h=216$ or $h\ge432$.
Write $u=9C_{Bh}$. As in Lemma~\ref{lem:q5local},
$C_{BB}=(4-u)/9\ge-1/6$, so $u\le5$.
The eleven-column again pairs to zero with the other
complements, and $V_{Bh}=C_{Bh}$ by oddness of nine.
Evaluating $I+V-2C$ at the $h$-position now gives
\[
         \chi_h(z)/h\le 2/h+u/45,\qquad
         Q\ge s-1/h-u/45 .
\]
At $216$ the nine-row and the last row are congruent
modulo three: both must meet the dimension block since
they cannot stand alone or together. On $FB$ this gives
$4-u\equiv24u\bmod3$, so $u\le4$.
In either case substitution gives
\[
   W\ge(3.3s+1.75Q-3.095)/5-2.3/D-1.25\sqrt{8/D}
       >.1448 .
\]
The height $D>10^7 k^2$ makes the two endpoint estimates
less than $.144$ for $\rho=1/7$, finishing this case.
\end{proof}

\subsection{One eight and two distinct companions}

\begin{proposition}\label{prop:q5single}
In the last two families of Lemma~\ref{lem:q5types} the
only possibility is $(8,9,11)$.
\end{proposition}
\begin{proof}
Denote the three positions by $A,B,H$, of codegrees
$8,g,h$. Put $r=\chi_A(z)$, $t_0=\chi_H(z)/h$ and
$u=gC_{BH}$. Then $V_{B,-}=C_{B,-}$, $C_{AB}=0$,
$C_{BB}=1-(5+u)/g$. We have
\begin{equation}\label{eq:q5u}
   Q=1-r/8-1/g-t_0,\qquad
   Q\ge2s-1+\frac5{g(5+u)}.
\end{equation}
The inequality is the Schur complement at $B$ in $I+V-2C$
on $x,B$. Here $u=0$ if $g=11$ or $3\nmid h$,
by coprimality. Otherwise $u\le5$ by the nine-column
bound $C_{BB}\ge-1/6$. Also $r=0,2$, by parity and
contraction. Indeed $r=-2$ already gives
$Q^2+5t_0^2\ge5(5/4-1/g)^2/6>1$.

Exclude $(8,9,11)$ from the discussion. If $3\nmid h$,
then $h\ge43$ at $g=9$ and $h\ge25$ at $g=11$ by
the residue table and the isolated prime tests.
In both cases $Q\ge s-1/8-1/h$.
At $g=11$ apply the coprime row of
Lemma~\ref{lem:q5refine} with $Z=s$ and $s>.744$,
obtaining $W>.135$. At $g=9$ we have $s>.740$,
and Lemmas~\ref{lem:q59single} and~\ref{lem:q5refine}
give $W_{z_0}>.135$ for some $z_0$.
For $g=9$, $3\nmid h$, the height exceeds $2\cdot10^6 k^2$:
if $11\nmid h$ then $\ell\ge 18h$ and $11^4\ell^5\mid N(D)$,
and otherwise $\ell\ge18h,\ \ell\ge792$.
Thus the eight-row gap excludes both.

Suppose $3\mid h$. Then $9\mid h$. The possibilities are
\[
\begin{array}{c|cc}
 & h\text{ odd}& h\text{ even}\\\hline
 g=11 & h\ge81 &h\ge252\\
 g=9 & h=27\ \text{or}\ h\ge243
 & h=36,324\ \text{or}\ h\ge900 .
\end{array}
\]
For instance at $g=9$ the smaller odd multipliers of nine
are $3,11,19$. The multiplier $11$ gives $v_3(s)>-2$ and
$19$ is excluded at nineteen. The even multipliers are
$4\bmod32$ by the residue table and the multiplier
$68$ fails at seventeen.

\paragraph{The projection at eight.}
We claim that
\begin{equation}\label{eq:q5extra}
        Z\ge s+(Q-1)/2+1/8 \qquad (r=2).
\end{equation}
For odd $h$ we have $C_{AH}=V_{AH}=0$. Consider even $h$.
We first show
\begin{equation}\label{eq:q5ah}
 C_{AH}=1/4,\quad C_{AA}=1/8,\qquad
 V_{AH}=0\quad\text{if } r=2.
\end{equation}
Both even labels are in the dimension block at two by
reciprocal mass. Hence $hC_{HA}$ is odd by evaluation
on $FA$, and $4C_{AH}$ is an odd integer.
If $C_{AH}\ge3/4$, the entries $C_{AA}=3/8-C_{AH}$
and $C_{AH}$ violate $I+C\succeq2C^2$ at $A$
(also count $5/64$ in $C^2$). This inequality follows
by the off-induction first moment as in the proof of
Proposition~\ref{prop:q5four}, now using the same induction
space for both sectors. For the other sign, first improve $u\le5$ to
$u\le4$ when $g=9$. In the nine-column all twists
are powers of three in order. Their weights are constant
on each primitive order after combining conjugates, by
Galois transport and rationality of the column. The
average real part is at least $-1/2$. Hence
$1+2C_{BB}\ge3(C^2)_{BB}$, which at $u=5$ would say
$7/9\ge3(5+1+25)/81$.
If $C_{AH}\le-1/4$, necessarily $C_{AH}=-1/4$
by contraction. Take the Schur complement of $I-C$ at
$A,B$ in the three complementary positions. The remaining
diagonal entry is
\[
         5/h-1/4-1/6+\frac{5u}{g(5+u)}
    \le 5/36-5/12+20/81<0.
\]
Here $5+u>0$ by the $x,B$ minor. This proves the first
two identities of \eqref{eq:q5ah}.

The number $v=V_{AH}$ is a half-integer. Indeed $8v,hv$
are integers by the second indicator formulas and both
are even by Corollary~\ref{li:support} and Proposition~\ref{li:rotation} with the other label
as insertion. Suppose $r=2$. Then $V_{AA}=-1/4-v$,
and contraction of this column with its five entries $1/4$
gives $v=-1/2$ or $0$. For $v=-1/2$ take the analogous
Schur complement in $I-V$. It gives
\[
  5t_0\ge1/2+1/3-\frac{5u}{g(5+u)}\ge5/6-20/81 .
\]
But \eqref{eq:q5u} gives
$t_0\le 3/4-1/g-(2s-1)-5/(g(5+u))$.
For $g=9$ this is at most
$3/4-1/9-(2\cdot53/72-1)-5/81<.106$,
and for $g=11$ it is smaller. Thus $v=0$ as claimed.

Now $U$ agrees with $C$ in the $A$-column by coprimality.
On $x,A$ take the Schur complement of the $A$-entry of
$I-V+2\Re U-2C\succeq0$ from \cite[Lemma~3.11]{R7}.
This entry is $5/4$ and the cross entry is $-\sqrt5/4$,
which proves \eqref{eq:q5extra}.

\paragraph{The estimates away from $27,36$.}
For $g=11$ we have $s>.771$, $Q\ge s-1/8-1/h$.
If $r=2$, \eqref{eq:q5extra} and \eqref{eq:q5W} give
$W>.135$. If $r=0$ the additional Schur term at $A$ in
$I+V-2C$ gives $Q\ge2s-1+1/g+5/32$.
Indeed $A,B$ have zero cross entry and the $A$-diagonal
is at most two, since $C_{AA}>0$.
With $Z\ge s+(Q-1)/2$ the same conclusion follows.
For $g=9$, $h\ge243$, $r=0$ use
$Q\ge8/9-\sqrt{8/h}>.707$ and $s>.7597$.
This gives $W>.129$ by the same weaker estimate for $Z$.

Let $g=9$, $h\ge243$, $r=2$. If $h$ is odd then
$Q=s-1/8$ and \eqref{eq:q5extra} gives $W>.128$.
For even $h$, the nine-row and the last row agree
modulo three, as both meet the dimension block.
Evaluating at $FB$ gives $4-u\equiv (h/9)u\bmod3$.
We can remove $u=4$.
At this value the same Schur complement in $I-V$ gives
$t_0\ge-4/81$ since $v=0$. But the value of $I+V+2C$
on $\sqrt5 x-3e_A-5e_B+3e_H$ is
\[
                 -34/3-40/h-20t_0<0 ,
\]
which is impossible. Hence $u\le2$, and $u\le1$ at
$h=324$. With \eqref{eq:q5extra}, use the first row of
Lemma~\ref{lem:q5refine} to get
\[
 W\ge\frac{3.3s+1.742Q-2.9624}{5}
                   -2.3/D-1.242\sqrt{8/D}.
\]
At $324$ substitute $s>.7608$ and $Q\ge2s-1+5/54$,
giving $W>.123$. Otherwise $h\ge900$, so $s>.76277$
and $Q\ge2s-1+5/63$, giving $W>.1215$.
This is precisely the higher-height case of
\eqref{eq:q5gap8}.

\paragraph{The entry $36$.}
Here $s=53/72$ and $u\le2$ by the same congruence.
For $r=0$ the $A$-diagonal in $I+V-2C$ is at most
$7/4$. The two Schur terms give
\[
   Q\ge2s-1+5/63+5/28>.730 .
\]
As half the row difference of $A,H$ is integral
of squared length eleven, $36t_0\equiv r+2\bmod4$.
At $r=0$ the last bound gives $36t_0<6$, so $36t_0\le2$.
Thus $Q\ge5/6$ and $Z\ge s+(Q-1)/2$ gives $W>.15$ by
\eqref{eq:q5W}.
For $r=2$, \eqref{eq:q5u} and $v=0$ give
\[
    -2/63\le t_0\le 3/4-1/9-(2s-1)-5/63<.088 .
\]
But $36t_0\equiv0\bmod4$ as half the difference of
the rows $A,H$ is integral of odd squared length eleven.
Thus $t_0=0$, $Q=23/36$. Write
$G=\Re\gamma_B$, $J=\Re\gamma_H$.
By \eqref{eq:q5extra}, $4G+J\le7$.
Put $\Gamma=4\gamma_B+\gamma_H$. By the congruence
of the character rows, $\Gamma\equiv\gamma_A=1\bmod2$.
Write $\Gamma=1+2(a+b\omega)$ with $a,b\in\Z$.
Since $1-\omega$ divides $\Gamma$, its real part
$1+2a-b$ is a multiple of three. The only value above
three still allowed is six. Then $b$ is odd, so
$|\Im\Gamma|\ge\sqrt3$. Thus for some $z_0\in\{1,1\pm i\sqrt3\}$
we have $\Re(z_0\Gamma)\le3$ and
$\Re(z_0 Z_0)\ge7/8-3/36$.
Here $\ell=72$ and $D>.00018\cdot11^4\ell^5>5\cdot10^9$
by \eqref{eq:q5mediumheight}. Lemma~\ref{lem:q5refine}
gives $W_{z_0}>.13$. With $k=53$ and $2.05$ in place
of $1.53$, the two endpoint bounds in the proof of
\eqref{eq:q5gap8} are below $.096$ and $.122$,
respectively, again giving a contradiction.

\paragraph{The entry $27$.}
We have $s=157/216$, $Q=s+(1-r)/8$.
The case $r=0$ gives $W>.148$ from
$Z\ge s+(Q-1)/2$. Let $r=2$.
On the span of $B,H$ we have a pure ternary calculation.
Write $G,J$ as above and $Y=9\Re U_{BH}$. The congruence
at three gives $u=1\bmod3$, so $u=-2,1,4$ are enough
to consider by $5+u>0$. In these two positions
\[
 I-C=\frac19
 \begin{pmatrix}5+u&-u\\-u&5/3+u\end{pmatrix},
 \qquad
 I-\Re U=\frac19
 \begin{pmatrix}5G+Y&-Y\\-Y&5J/3+Y\end{pmatrix}.
\]
Thus $u=-2$ is impossible by positivity.
Here $\Re U$ denotes the entrywise real part in this
symmetric matrix. On this span we have
\begin{align}
 0\preceq I-\Re U&\preceq\tfrac32(I-C),\qquad
 I-\Re U\succeq\pm\sqrt3\,\Im U,\label{eq:q5pure}\\
 9(C^2)_{\{B,H\}}&\preceq I+6C+2\Re U .\label{eq:q5pure2}
\end{align}
In the last line the square on the left is taken on all
induction positions before restriction. For the first
upper bound use the ternary eigenvalues of
Lemma~\ref{lem:q59single}. For the imaginary part, on the
transforms by $S$ the weights at primitive third-power
orders are constant within each class of exponents modulo
three by Galois transport (squares modulo $3^a$ are the
units $1\bmod3$). Thus cubing the twists averages to
$1,\omega,\omega^2$ or $0$, proving the assertion.
Finally the function $1+6\Re\theta+2\Re(\theta^3)$
averages to nine at one, zero at orders three and nine,
and one at all higher ternary orders. This proves
\eqref{eq:q5pure2} by keeping the twist-one induction
positions. These averaging arguments apply to all real
linear combinations since the two columns are rational.

Set $m=3G+J$. We show that for a suitable $z_0$ one has
\[
             \Re(z_0(3\gamma_B+\gamma_H))\le3/2.
\]
Assume $m>3/2$, so $m\ge3$. We have $m\le6$ by evaluating
\eqref{eq:q5pure} on $(1,1)$.
Using $(1,0)$ as well gives, by Cauchy--Schwarz for
$\tfrac32(I-C)-(I-\Re U)$,
\[
          5(3/2-G)^2\le
          (2-m/3)\cdot\tfrac32(5+u),
\]
where we discarded the nonnegative $5G+Y$ in the
last factor. At $u=1$ this forces $G=3/2$.
At $u=4$ we have $G=0,3/2,3$. The first diagonal
in \eqref{eq:q5pure2} gives $5G+Y\le3$.
Since $5J/3+Y\ge0$ and $J\le6-3G$, this excludes
$G\ge3/2$. Hence $G=0$, $Y\ge0$ and $J=3$ by the
previous inequalities. But now the difference of the
two sides in \eqref{eq:q5pure2}, right minus left, is
\[
 \begin{pmatrix}2/3&1\\1&28/27\end{pmatrix}
          -\frac{2Y}{9}\begin{pmatrix}1&-1\\-1&1\end{pmatrix},
\]
impossible by its value on $(1,-1)$.

It remains to take $u=1$ and $G=3/2$. Write
$\Im\gamma_B=\sqrt3 j/2$ and
$\Im(3\gamma_B+\gamma_H)=\sqrt3 l/2$, conjugating if
necessary so the odd integer $j$ is positive.
On $B,H$ put $L=9(I-\Re U-\sqrt3\,\Im U)$,
$e=(1,0)^t$, $v=(1,1)^t$. By \eqref{eq:q5pure} we have
$0\preceq L\preceq27(I-C)$ for either sign of the
imaginary term. The fixed induction sum gives
$9\Im(U_{BB}+U_{BH})=-5\Im\gamma_B$ and
$27\Im(U_{HB}+U_{HH})=-5\Im\gamma_H$. Thus with
the displayed minus sign
\[
 e^tLv=5(3/2+3j/2),\quad
 v^tLv=5(m+3l/2)/3,\quad e^tLe\le18 .
\]
Cauchy--Schwarz for $L$ and positivity on $v$ for
both signs give
\[
        5(3/2+3j/2)^2\le 6(m+3l/2),\qquad
                    |3l/2|\le m .
\]
Thus $j=1$ and $m+3l/2\ge7.5$. When $m\le4.5$ this
gives $m-3l/2\le1.5$. At $m=6$ we have $J=3/2$, so
$l$ is even. Since $\gamma_H\equiv\gamma_B\bmod3$
in the Eisenstein integers, $l\equiv1\bmod3$, forcing
$l=4$. This proves the claim by the appropriate choice
of sign. As $\Re(z_0 Z_0)\ge7/8-1.5/27$, the bound of
Lemma~\ref{lem:q5refine} gives $W_{z_0}>.125$.
Here $\ell=216$ and $11^4\ell^5\mid N(D)$, amply
sufficient for the eight-row gap.
\end{proof}

\subsection{Two eights and the final quintic reduction}

\begin{lemma}\label{lem:q5double}
In $(8,8,h)$ with $h>8$, we have $h=72$ or $h\ge648$,
and $11\mid h$ requires $h\ge8712$. Both eight-rows
have value two on $z$.
\end{lemma}
\begin{proof}
Write $h=8m$ and denote the three positions by $A,B,H$.
No prime occurs in $m$ to exponent one. For eleven use
$(-1,-m)_p=1$ at every odd $p$ from the Hamilton symbol,
so primes $3\bmod4$ occur to even exponent. At any other
prime of exponent one the $H$-axis has one partner which
must be totally ramified with maximal projection. This
excludes an inert prime. At a split prime the paired
dimension axis must have valuation one, hence so do all
five. Two of the latter must therefore pair. The sum of
the two reciprocals, also after every simultaneous cyclic
shift by the induction units, is integral at the prime.
The five leading residues would alternate in sign on a
five-cycle, impossible. Thus $m\ge9$.

All three rational rows have the same parity support.
Indeed no nonempty subset of their reciprocal weights
is integral at two since $m\equiv1\bmod4$.
Their evaluations on $z$ are equal modulo four by taking
half-differences, which have even squared length.
For $A,B$ the possible values are $0,\pm2$. If either
is nonzero, both are two by contraction on $x$. For example
in the mixed-sign case $Q=1-\chi_H(z)/h$, and
$Q^2+5(\chi_H(z)/h)^2\ge5/6$ cannot accommodate the
other two squared entries totalling $5/8$.

If they both vanish then $Q\ge1-\sqrt{8/h}$.
In fact $Q\ge2s-1+5/16$: apply $I+V-2C\succeq0$
on $x$ and $e_A+e_B$. The second diagonal is at most
four since the $C$-entry there is nonnegative.
For this last assertion put $k_0=C_{AH}+C_{BH}$,
so that the entry is $3/4-k_0$. Its square times
$1/2$, plus $k_0^2+5/16$, bounds the corresponding
$C^2$-entry below. Thus
$2+3/4-k_0\ge (3/4-k_0)^2+2k_0^2+5/8$
by the first-moment bound, giving $k_0\le3/4$
since $8k_0$ is integral.
Now $s\ge53/72$, so $Z\ge s+(Q-1)/2$ in
\eqref{eq:q5W} gives $W>.14$.
Here $D>.00018 h^5 11^4$ if $11\nmid h$. Otherwise
$h\ge968$, $s>.7489$ and
$D>.00028h^5$ by \eqref{eq:q5start}, using initial
sums $.028,.178,.356,.747$.
Even at this last height the bounds in the gap argument
with $k=h,\rho=.1213$ are below $.14$,
giving a contradiction.

Suppose then that both values are two. There is a
useful strengthening of the dimension gap.
If all nonunit dimensions exceed $P$ then
\begin{equation}\label{eq:q5ten}
                         D\ge10P^2-4P .
\end{equation}
For two rows of seven signs off the unit, orthogonality
makes them agree in three positions there. Their half-sum
therefore has three nonunit signs and unit entry one.
In the other case both have three nonunit signs on the
same support, and a double. Coincident doubles would be
opposite with identical signs, impossible by orthogonality
to the positive row. Thus the doubles are disjoint and
the signs agree in one nonunit position. Again the
half-sum has three nonunit signs. One of the corresponding
dimensions is at least $2P-1$, giving \eqref{eq:q5ten}.

If $3\nmid h$ then $m\ge25$. Take
$Q\ge2s-1$ and $Z=s$ in the last row of
Lemma~\ref{lem:q5refine}. Thus $W>.1157$,
and $W>.1196$ at $h\ge968$. The coprime formula
as in Proposition~\ref{prop:q5large} permits the
constant $1.47$ in the cubic since
\[
     \sum f_\chi^{-2}\le(s^2+4/11)/5+2/64+1/h^2<.47^2 .
\]
For $\rho=.101$ the endpoint bounds with this constant
are below the respective thresholds. Indeed
$D/h^2>.00018\cdot11^4\,200^3$ without eleven and
$D/h^2>.00028\cdot968^3$ otherwise. This contradicts
\eqref{eq:q5ten}.

It follows that $9\mid m$. The odd integer $m/9$
has all prime factors to exponent at least two.
This gives the stated bounds.
\end{proof}

\subsection{The dyadic block of an eight-row}\label{sec:q5dyad}

We use the full modular representation on the center,
writing $\mathcal I$ for the sum of the eight induction
vectors. Throughout this subsection the conjugate is positive.
We denote the second indicator element with twist-one
insertion $Y$ by $\nu^Y$ and put $\nu^1=\nu=z$.
For a simple $X$, with the usual based inner product,
\begin{equation}\label{eq:q5generalized}
 [\nu^Y:X]\equiv [X^2:FY]\pmod2,\qquad
                  \chi_i(\nu^Y)=f_i V_{iY} .
\end{equation}
The trace of the generalized rotation agrees with the
dimension of its space modulo two, since it is an
involution. The second identity is \cite[Eq.~(2.5)]{R7},
using self-duality.

\begin{lemma}\label{lem:q5allodd}
In Lemma~\ref{lem:q5double} put $a=\chi_H(\nu)$.
Then $a\equiv2\bmod8$, and both eight-rows consist of
signs. For any simple central object $Y$ one has
\[
           \dim Y\equiv 8 S_{AY}\equiv 8 S_{BY}
                    \equiv h S_{HY}\pmod4
\]
locally at two.
\end{lemma}
\begin{proof}
Write $O$ for the integers of the unramified quintic
extension of $\Q_2$. Embed the completed ring $R$ by
$(d,\chi_A,\chi_B,\chi_H)$ in $M=O\oplus\Z_2^3$.
All four evaluations have the same residue in $\F_2$,
by \eqref{eq:q5dyad} and the block of
Lemma~\ref{lem:q5double}. For $w=8/D$ the unit coefficient is
\[
 \tau(x)=\big(\Tr(w d(x))+\chi_A(x)+\chi_B(x)+\chi_H(x)/m\big)/8 .
\]
Here $w\equiv1\bmod4$ since it is scalar modulo four
by the argument of \eqref{eq:q5mod8}, of trace $6-1/m$.

We record a consequence of the trace form. If $b\in O$
has $( (g(b)-b)/w,0,0,0)\in R$ for all $g\in\Gal(K/\Q)$,
then $b$ is scalar modulo four. Indeed it is scalar
modulo two by the common residue. Write $b=c+2u$ with
$c\in\Z_2$. Integrality of $\tau$ on pairwise products
makes the differences $g(\bar u)-\bar u$ totally
isotropic for the trace pairing over $\F_2$. As in
\eqref{eq:q5mod8}, the trace-zero module is irreducible
and nondegenerate. Thus $\bar u$ is scalar.

Put $e=d(\nu)$. For $P_g$ on the vacuum orbit,
\[
     F(P_g)-1=(g(w)/w-1,0,0,0),\qquad
     \nu^{P_g}-\nu=((g(we)-we)/w,0,0,0).
\]
Here we used \eqref{eq:q5generalized} and translation
of both second rotation indices. The latter difference
belongs to $2R$. Indeed for any simple $X$ its coefficient
is congruent modulo two to
\[
       \tau((F(P_g)-1)X^2)=\Tr((g(w)-w)d_X^2)/8 ,
\]
which is even since $d_X^2$ is scalar modulo four.
As $e$ is even by its residue, we may apply the preceding
observation to $b=we/2$. Thus $e$ is scalar modulo eight.
In particular $e\equiv Q/s\bmod8$. Write
$e=Q/s+8u$ with $\Tr(wu)=0$. This gives
\begin{align*}
  7-\frac{a^2}{h}-\frac{Q^2}{s}
      &= \Tr\big((e-Q/s)^2/D\big)=8\Tr(wu^2)\in16\Z_2 ,\\
  7-\frac{a^2}{h}-\frac{Q^2}{s}
      &=\frac{40m-7-3a^2/4+a}{6m-1}.
\end{align*}
For the first equality use $\tau(\nu^2)=8$, and for
divisibility use $\Tr(\bar u^2)=\Tr(\bar u)^2$.
Since $a\equiv2\bmod4$ and $m\equiv1\bmod4$, we obtain
$a\equiv2\bmod8$. Now $Q/s=(4m-a)/(6m-1)\equiv2\bmod8$,
so $\nu-2\in8M$.

For every simple $X$ the common residue modulo two
therefore gives
\[
           1\equiv\tau((\nu-2)X)\equiv
           \tau(\nu-2)\chi_A(X)\equiv\chi_A(X)\pmod2 .
\]
The length of each eight-row forces it to consist of
signs. For $v\in R$ with $d(v)\in4O$, all three
complementary coordinates are even, so
$\tau(v^2)\equiv\chi_A(v)\equiv0\bmod2$ by self-duality
and the sign row. Computing $8\tau(v^2)$ modulo sixteen,
the three complementary squares must sum to zero
modulo sixteen since $m\equiv1\bmod4$. They are all
zero modulo sixteen. Thus if $d(v)$ is scalar modulo
four, every other coordinate agrees with it modulo four
by subtracting this scalar.

Finally for $v=FY$, apply the observation on $b$ to
$w d(v)$. The required differences are given by subtracting
$FY$ from the signed Galois translates of $Y$ after
forgetting. Indeed the normalized $S$-column is carried
to a signed column and the three entries
$\chi_i(FY)/f_i$ are rational. Hence $d(v)$ is scalar
modulo four. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:q5trivial}
Under the same hypotheses, the local modular group at
two fixes all differences $e_{P_g}-e_{P_j}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:q5allodd}, $FA-1\in4M$ and
$\tau(FA-1)=0$. All coordinates of $X^2$ are one
modulo four for a simple $X$. Thus $\tau((FA-1)X^2)$
is even and $\nu^A-\nu\in2R$.
As $d(\nu^A)=D/4\equiv2\bmod8$, the element
$(\nu^A-\nu)/2$ has dimension zero modulo four.
The argument in Lemma~\ref{lem:q5allodd} now gives
$\nu^A-\nu\in8M$.
Consequently
\[
              8V_{iA}\equiv2\bmod8
                 \qquad(i=A,B,H).
\]
For $i=H$ use $h=8m$, $m\equiv1\bmod4$.
These entries are rational with denominator dividing
eight by using $i$ as insertion. The five vacuum orbit
entries equal $1/4$, and the eight entries sum to one.
There is room in squared norm one only for seven entries
$1/4$ and one $-3/4$. Hence in the full representation
\[
       Ve_A=\mathcal I/4-e_{A'},\qquad
       T^2 S e_A=\mathcal I/4-S e_{A'}.
\]
For the second identity use charge conjugation on
the induction labels. Evaluating there at the vacuum gives
$f_{A'}=8$, and unitarity gives the same formulas with
$A\mapsto A'$ a permutation of $A,B$.

By \cite[\S3.2]{R7}, $S e_A=S_2 e_A$ is
supported on the principal geometric block of the
center at two. Conversely the whole block occurs since
$S_{AY}/S_{1Y}$ there reduces to $\dim A=D/8$, a unit.
The same holds for $B$. Write $u=e_A+e_B$, $v=e_A-e_B$.
The vector $S u$ off induction is supported at
$\theta=\pm i$. If the permutation is trivial the same
is true of $S v$. If it exchanges the pair, $S v$ is
supported at $\theta=\pm1$.
In this case $8(C_{AA}+C_{AB})=2$ and the two summands
$8C_{AA},8C_{AB}$ are one modulo four. Hence
$\langle v,Sv\rangle/2=C_{AA}-C_{AB}=0,\pm1$.
At either endpoint $Sv$ lies entirely on induction.
At zero, its squared mass at each of $\theta=1,-1$
is one by $STS=T^{-1}ST^{-1}$. At every such position
off induction, $8S_{AY}=-8S_{BY}$ are even nonzero
integers by Lemma~\ref{lem:q5allodd}. The mass there
is at least $1/4$. Thus at either sign there are at
most four such positions off induction.

Let $r$ be a nonconstant Fourier vector on the five
vacuum places. This vector lies on the principal block,
as the entries of $S e_A$ there are nonzero. So does
$S_2 r$ by Corollary~\ref{cor:localgraph}. Choose an order-five
element of the diagonal group at eleven acting
nontrivially on $K$. Its signed permutation commutes
with $S_2$ and acts on $r$ by a nontrivial fifth root.
It preserves twists $1,-1$ separately and preserves
induction. Thus no position off induction at those
twists can contribute, since an orbit of five would
be necessary. On induction the eigenspace is the line
of $r$. We have proved that the projection of $S_2 r$
onto $T_2^2=1$ is a multiple of $r$.

For clarity, let $E_1$ denote projection to the invariants
of the kernel of reduction modulo two. Since $r$ is
fixed by the upper triangular group at two,
\eqref{li:levels} gives
\[
         E_1r=S_2^{-1}\operatorname{proj}_{T_2^2=1}S_2r .
\]
This follows by averaging lower unipotents of even
parameter in the kernel decomposition. Moreover
$E_1r\ne0$. Indeed $S$ compressed between upper
triangular invariants is supported on $E_1$, and
$\widehat p$ at this Fourier character is nonzero.
For the latter assertion $K$ and $\Q(\zeta_5)$ are
linearly disjoint, and a vanishing coefficient would
make the five conjugates of $1/D$ equal. Thus $S_2^{-1}r$
is fixed by $T_2$, since $E_1$ commutes with the local
action. Both upper and lower unipotents fix $r$, proving
the lemma.
\end{proof}

\begin{proposition}\label{prop:q5norepeat}
Two eights with a third codegree strictly larger than
eight are impossible.
\end{proposition}
\begin{proof}
In the proof of Lemma~\ref{lem:q5gap} only the dyadic
pair $(1,1)$ is needed by Lemma~\ref{lem:q5trivial}.
Take multipliers $2.04,1.65,1$ on the three operators.
The maxima of
\[
        \big|c(2.04+1.65\xi)+d\xi^3\big|
\]
over the three ternary pairs in that proof are less
than $1.999,2.173$, respectively. Consequently
\[
 W\ge\frac{2.04s+1.65Q+Z-2.516}5-
                   2.04/D-1.65\sqrt{8/D}.
\]
In addition to $Z\ge5s-2Q-2$, we have
$Z\ge s+(Q-1)/2+5/24$. Indeed the Schur term
of \eqref{eq:q5extra}, now at $u=e_A+e_B$,
uses the diagonal $3$ and cross entry $-\sqrt5/2$
since $Vu=\mathcal I/2-u$.
For $h\ge648$, combine the two estimates with weights
$.86,.14$ to eliminate $Q$, giving $W>.114$.
Here $D/h^2>980000$ throughout, by
\eqref{eq:q5mediumheight}, Lemma~\ref{lem:q5double}
and $11^4 h^5\mid N(D)$ if $11\nmid h$.

At $h=72$ we have $a\le2$ by $Q\ge2s-1$.
If $a\le-6$, use $Q\ge7/12$ and the second estimate
to get $W>.13$. Otherwise $a=2$ by
Lemma~\ref{lem:q5allodd}. Now $Z\ge s$ by the first
estimate, so $\Re\gamma_H\le1$, since
$Z=3/4-\Re\gamma_H/h$. But $\gamma_H$ is one modulo
two by comparison with the eight-row, and is divisible
by $1-\omega$ as in Lemma~\ref{lem:q5refine}. Its real
part is an integer divisible by three, hence nonpositive.
Thus $Z\ge3/4$ and $W>.1028$ at $D>5\cdot10^9$.

In the gap argument take $k=h$ and $\rho=.101$.
The two endpoint bounds are below $.087$ and $.102$,
respectively, using $D/h^2>980000$, $h\ge72$.
Thus all nonunit dimensions exceed $\sqrt{.101D}$,
contradicting \eqref{eq:q5ten}.
\end{proof}
\begin{theorem}\label{thm:q5reduction}
Suppose the global Frobenius--Perron dimension of a
rank-eight complex fusion category has degree five.
Then its field is $\Q(\zeta_{11})^+$, every nonunit
simple generates, and the signed and ordinary
complementary codegrees agree. They are
\[
                    (8,8,8)\quad\text{or}\quad(8,9,11).
\]
Outside the first triple there is a pseudo-unitary
Galois conjugate. In all cases every simple is self-dual.
\end{theorem}
\begin{proof}
Combine Propositions~\ref{prop:q5large},
\ref{prop:q5desceleven}, \ref{prop:q58911},
\ref{prop:q5high}, \ref{prop:q5midfirst} and
\ref{prop:q5single} with Lemmas~\ref{lem:q5gen}
and~\ref{lem:q5double} and Proposition~\ref{prop:q5norepeat}.
For the signed triple of eights
all three rows are rational by the discriminant argument
of Proposition~\ref{prop:q5large}. Thus $t-s\in\frac18\Z$
by the complementary evaluations of the simultaneous
induction element \cite[Lemma~2.1]{R7}. The alternative
$s=1/2$ is impossible by \eqref{eq:q5dyad}, hence $s=t$.
All three ordinary complementary codegrees are even by
dyadic block matching and divide $E$. None can be divisible
by three since $v_3(t)=0$. If one is four the others
$a,b$ satisfy $(a-8)(b-8)=64$. The options are
$(9,72),(10,40),(12,24),(16,16)$, excluded respectively
by oddness, the isolated two-valuation one,
divisibility by three and $v_2(E)=3$.
Thus all three are eight. In every case all character rows
are real, as claimed.
\end{proof}

\subsection{The last two spectra}

\begin{lemma}\label{lem:q5lastsingle}
The triple $(8,9,11)$ cannot occur.
\end{lemma}
\begin{proof}
Pass to the positive conjugate of
Proposition~\ref{prop:q58911}. Set $r=\chi_8(\nu)$.
The other two evaluations are one, and
$r=0,\pm2$ by parity and contraction.
The trace argument of Lemma~\ref{lem:q5allodd} up to
the variance identity still applies. Indeed $w=8/D$
is an odd scalar modulo four, every $d_X$ reduces to
$\F_2$, and $d(\nu)$ is even since the eight-row
lies in the dimension block. The differences
$\nu^{P_g}-\nu$ are zero on all three rational axes,
and their parity uses only the dimension coordinate
of $F(P_g)-1$. The trace argument for elements
supported on the field factor uses the same pairing.
Consequently
\[
        8-\frac19-\frac1{11}-\frac{r^2}8-
        \frac{(1-1/9-1/11-r/8)^2}{533/792}\in16\Z_2.
\]
The left hand side is $3652/533$ at $0,2$ and
$3020/533$ at $-2$, both impossible.
\end{proof}

It remains to treat three eights. All six rational
characters, three in each order, have the same
reduction at two as the dimension characters by
Theorem~\ref{thm:q5reduction} and the reciprocal mass.
For the three signed evaluations on $z$, each is even
of absolute value at most $8/\sqrt5$ and the three
are congruent modulo four by half-differences. Hence
they are either all zero or all two. Indeed in the
second case of nonzero entries $Q^2+15/16\le1$
and $Q$ is one minus the sum of the three entries
divided by eight.

\begin{proposition}\label{prop:q5zero}
The three signed evaluations cannot all vanish.
\end{proposition}
\begin{proof}
Here $Q=1$. Maximize $E$. With $v=q_i+q_j$,
\eqref{eq:q5twopos} gives
$2(5/8+1)<5v+5\sqrt{8v}+2.459$, so $v>.003$.

By determinant, $8^5 11^4\mid N(E)$, so $q_0<.019$.
The four remaining weights in increasing order have
initial sums at least the cumulative sums of
\[
               (.0015,.084,.152,.365)
\]
by the pair bound and \eqref{eq:q5start}. The product
bound gives $E>3300$. Applying the same estimates with
$q_0<1/3300$ gives the stronger cumulative lower bounds
from
\[
               (.0026,.102,.153,.366).
\]
Thus
\begin{equation}\label{eq:q5zeroheight}
             E>7100\,N(E)/(8^5 11^4).
\end{equation}

If $\alpha=E/D<1$ then $4^5\mid N(\alpha-1)$ by
the matching traces and \eqref{eq:q5mod8} as in
Proposition~\ref{prop:q58911}. For the $j$ embeddings
with $\alpha_i=p_i/q_i>1$, the product of the $p_i$
is at most $(5/(8j))^j$. Divide by the product of
the first $j$ increments of the second list to get
$|N(\alpha-1)|<370$ for $1\le j\le4$, impossible.
We can thus work in the positive category.

In particular $Q$ remains one. Indeed in any
spherical section the signed sum of positive-indicator
lifts becomes $\nu$ in the ring of the section.
If $N(D)\ge8^5 11^{10}$, then $D>1.2\cdot10^{10}$
by \eqref{eq:q5zeroheight}. As $3\nmid 8$, use
$Z=s$ and the coprime row of Lemma~\ref{lem:q5refine}
to obtain $W>.168$. With $k=385$ by the improved
list and $\rho=1/7$, both endpoint bounds in the
proof of \eqref{eq:q5gapall} are below $.16$.
All seven nonunit dimensions would exceed $\sqrt{D/7}$,
a contradiction.

Otherwise $N(D)=8^5 11^a$ with $a=4,6,8$. In fact the
valuations at odd primes are even by the discriminant identity,
and each odd prime different from eleven would contribute
at least a tenth power. Three is excluded by inertness
and $s=5/8$ using \cite[Lemma~8.1]{R7}, and $5^{10}>11^6$. For $a=4$, use $e=d(\nu)$.
The argument of Lemma~\ref{lem:q5allodd} gives
$e\equiv Q/s\equiv0\bmod8$. Hence $11y=11e/D$
is integral, of trace eleven. Write it as
$-\sum c_i b_i$ in the integral basis of
\eqref{eq:q5periodbasis}. The second-rotation Fourier
bound $|\widehat y|\le1/\sqrt{11}$ gives
\[
          11\sum c_i^2-242\le 121(1+4/11)/5=33.
\]
As $\sum c_i=11$, the coefficients must be $3,2,2,2,2$.
Thus $11y=2-b_i$. We give the final size check
together with the remaining two cases.

For $l=\lceil a/5\rceil$ set $t_0=11^l$.
The integer $Y=8t_0/D$ has the form
\[
      Y=t_0+4\sum k_i b_i,\qquad
      \sum k_i=0,\quad \sum k_i^2\le16t_0^2/605 ,
             \qquad N(Y)=11^{5l-a}.
\]
Indeed $8/D$ is one modulo four by its trace and
the quadratic bound follows by Parseval on $p$,
using the trace Gram matrix $11I-2J$.
The calculation in \rankfile{checks/quintic.py}{\texttt{quintic.py}} gives, up to
cyclic shift, only $a=4$, $(k_i)=(-1,0,0,1,0)$.
A conjugate of $Y$ is $11+4(b_4-b_1)<.002$,
so the minimum $1/D$ is below $.002/88$.
For the last inequality one can isolate $b_4,b_1$
in $(-1.91900,-1.91898),(.83082,.83084)$
in the polynomial given in
Proposition~\ref{prop:q5desceleven}.
But then $|11y_0|\le11\sqrt{8/D}<.15$,
contrary to $2-b_i>.31$.
\end{proof}

\subsection{Comparing second rotations in the two orders}

Suppose, finally, that the three evaluations are two.
Here $Q=1/4$. We work directly in the sphericalization.
We use the notation of Lemma~\ref{lem:q5local}, including
the distinction between the raw induction vector $e_A$
and the folded vectors $A^\pm$. Write $d_R,d_T$ for
the two dimension functions, ordinary and signed, and put
\[
      w_R=8/D=1+4u_R,\qquad w_T=8/E=1+4u_T
\]
in $O$ by \eqref{eq:q5mod8} and the traces. For both orders
use the same coordinates $M=O\oplus\Z_2^3$ as in
Lemma~\ref{lem:q5allodd}, with $m=1$. Denote by
$X$ the lift with positive second indicator.

For a twist-one signed label $Y$, let $z^Y$ in the
signed order have coefficient $\nu_2^Y(X)$ at $X$.
Thus $z^1=z$. The coefficients on the opposite lifts
are their negatives, since $ST^2S$ preserves the sectors
and hence the projection of the full indicator element
on the ordinary order vanishes. By \cite[Eq.~(2.5)]{R7}
we have for every signed induction label $i$
\begin{equation}\label{eq:q5raw}
       \chi_i(z^Y)=g_i (ST^2S)_{iY},
       \qquad [z^Y:X]\equiv [X^2:FY]_{\rm up}\pmod2 .
\end{equation}
The subscript denotes the based inner product upstairs.
In the first formula both the character evaluation and
the codegree have been divided by two.
In particular the entries are raw entries. For $Y=P_g$
they also equal the signed minus entries by
\cite[Lemma~7.1, proof]{R7}.

\begin{lemma}\label{lem:q5parityup}
We have $z^{P_g}-z\in2T$ for every $g$, where $T$
in this expression is the signed order. Both triples
of rational characters consist of sign rows. For
each signed complementary induction label $A$ one
also has $z^A-z\in2T$.
\end{lemma}
\begin{proof}
For a fixed $X$ write $d_j(X)=c+2x_j$ in $O$, for
$j=R,T$, with $c\in\{0,1\}$ common by dyadic transfer.
The coefficients of the two images of $F(P_g)-1$
agree modulo two in the two orders. By their pure
dimension coordinates this means
\begin{equation}\label{eq:q5keyparity}
 \Tr((g u_R-u_R)x_R)\equiv
 \Tr((g u_T-u_T)x_T)\pmod2 .
\end{equation}
Indeed $d_j(F(P_g))=g(w_j)/w_j$, giving exactly the
two traces by the corresponding unit coefficients.
The same congruence holds with $x_j$ replaced by
$x_j^2$. For inverse Frobenius $\sigma$ the new
trace modulo two is
$\Tr((\sigma g u_j-\sigma u_j)x_j)$, a difference
of two of the preceding traces.

The two inner products with $X^2$ in the quotients
are
\[
 \tau_j((F(P_g)-1)X^2)
     =2\Tr((g u_j-u_j)(c x_j+x_j^2)).
\]
Thus they are even and equal modulo four. Their
half-sum, the inner product upstairs, is even.
Equation \eqref{eq:q5raw} gives the first assertion.

Apply the pure dimension argument of
Lemma~\ref{lem:q5allodd} in the signed order.
The rational coordinates of $z^{P_g}-z$ are zero
and its dimension coordinate is
$(g(w_T e)-w_T e)/w_T$, where $e=d_T(z)$.
Here $e$ is even by the common residue, so the
argument with $b=w_T e/2$ gives
$e\equiv Q/t\equiv2\bmod8$. Hence $z-2\in8M$.
As before every signed simple has odd rational
character entries. By dyadic transfer the same applies
in the ordinary order, so all six rows consist of signs.
In particular the conclusion for a scalar dimension
modulo four in Lemma~\ref{lem:q5allodd} is valid in
both orders.

For $A$ as stated, $d_T(FA)=E/8$ and
$d_R(FA)=D/8$, the latter by equality of masses in
\cite[Lemma~2.1]{R7}. In each quotient the class $FA$
has unit coefficient one, while all three rational
coordinates of $X^2$ are one. Thus
\[
 \tau_j((FA-1)X^2)=\tau_j((FA-1)(X^2-1))
                =-2\Tr\big(u_j(x_j+x_j^2)\big),
\]
using $c=1$. Modulo two the trace on the right equals
$\Tr((\sigma u_j-u_j)x_j)$. By
\eqref{eq:q5keyparity} the half-sum is again even.
This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:q5translate}
In the remaining case $y=\sigma(q)-3/40$,
where $\sigma$ is inverse Frobenius at two.
\end{lemma}
\begin{proof}
Put $V_0=ST^2S$ in the
full representation and let $\mathcal J_T$ be the
sum of the eight raw signed induction vectors.
This sum is fixed by $V_0$, since its transform
under $S$ is
\[
            S\mathcal J_T=
        \frac1{\sqrt2}\left(\sum_{i\ {\rm signed}}i^-
                       +\sum_{i\ {\rm ordinary}}i^-\right)
\]
by folded induction \cite[\S2.3]{R7}.

For each of the three signed complementary labels
$A$ we have $d_T(z^A)=E/4\equiv2\bmod8$ by
\eqref{eq:q5raw} at the vacuum. Hence $(z^A-z)/2$
is integral of dimension zero modulo four, and its
three rational coordinates vanish modulo four as well.
It follows that $8(V_0)_{iA}\equiv2\bmod8$ on these
three positions, and $(V_0)_{P_g,A}=1/4$ on the other
five by translation. As in Lemma~\ref{lem:q5trivial}
we have
\[
                 V_0 e_A=\mathcal J_T/4-e_{A'}
\]
by the sum and squared norm. The map $A\mapsto A'$
is an involution on the three labels by symmetry and
unitarity. Choose a fixed one. Then
\[
                 (1+T^2)S e_A=S\mathcal J_T/4 .
\]
The entire principal geometric block of the center
at two is the support of $S e_A$. Indeed the upstairs
codegree is sixteen, and $\dim A=E/8$ is a dyadic unit,
as in the proof of Lemma~\ref{lem:q5trivial}.
Consequently all its twists are $\pm i$ except on
induction and its $J$-translates.

Take the nonconstant Fourier vector $r^-$ of the signed
vacuum minus labels for a character $\eta$ of the
quintic group. The vector belongs to the principal
block by the nonzero entries at $P_g,JP_g$ in $S e_A$.
The vector $S_2 r^-$ lies there as well, stays in
the signed minus space, and has the same eigenvalue
for the order-five diagonal at eleven. On the induction
positions and their $J$-translates this joint space
is the line of $r^-$. Thus
\[
          \operatorname{proj}_{T_2^2=1} S_2 r^-=c r^- .
\]
The averaging argument in Lemma~\ref{lem:q5trivial}
applies since $r^-$ is fixed by the diagonals at two
and the even upper unipotents. It gives $S_2 E_1 r^-=c r^-$
with $c\ne0$, now using $\widehat q\ne0$.
The projection $E_1$ commutes with $S_2$, so $r^-$
itself belongs to its image. In particular
$S_2 r^-=c r^-$ with $c=\pm1$.

In this representation modulo two the identity
$T_2 S_2 T_2=S_2 T_2 S_2$ gives $T_2$-eigenvalue $c$
on $S_2 T_2 r^-$. The same is true of $S T r^-$,
since odd local factors commute with $T_2$ and
odd twists fix $r^-$. But $T r^-=r^+$, and $S r^+$
has a nonzero projection on the ordinary minus
induction labels, given by $\widehat p\ne0$.
Those labels are $T_2$-fixed. Thus $c=1$.

On these nonconstant modes the dyadic parts of $S$
and $V_0$ now agree, and the odd parts differ after
compression by $\eta(2)$ by Bruhat decomposition.
Hence $\widehat y_\eta=\eta(2)\widehat q_\eta$ for
all four modes. With inverse Frobenius $\sigma$ at two
this gives
\[
          y=\sigma(q)+(Q-t)/5=\sigma(q)-3/40 .
\]
\end{proof}

\subsection{A dimension distinguished by the three signs}

\begin{lemma}\label{lem:q5fivesize}
In the case of Lemma~\ref{lem:q5translate} we have
a positive conjugate. Index the reciprocal dimensions
$p_i$ by $\sigma^i$ with $\sigma$ as there. Then
\begin{equation}\label{eq:q5fourweights}
 |p_1-.075|<.00003,\qquad
 p_2>.061,\qquad p_3>.066,\qquad p_4>.107 .
\end{equation}
All seven nonunit dimensions exceed $P=\sqrt{.065D}$,
and $D>1.4\cdot10^{11}$.
\end{lemma}
\begin{proof}
First $5\mid E$ by the translation formula, as $e=Ey$
is integral and five is inert. Here it matters that
five equals the degree. We use only the assertion
$v_5(E)\ge2$ of \cite[Lemma~8.1]{R7}. Hence
\[
              N(E)\ge8^5 11^4 5^{10}.
\]
Transport to maximize $E$ and write $q_i=\sigma^i(q)$.
By the norm of $z$ in the signed order,
\[
       \sum_{i=0}^4\frac{(q_{i+1}-.075)^2}{q_i}
                     =8-3\cdot4/8=6.5 .
\]
Any pair has sum $v>.0008$. Otherwise the positions
following the pair have sum at most $.15+\sqrt{13v}$.
If the pair is adjacent one of its entries must be
at least $.075-\sqrt{6.5v}>v$. In the nonadjacent
case one remaining entry is at least
$.625-v-.15-\sqrt{13v}>.367$, beyond the singleton
bound of \eqref{eq:q5start}.
We have $q_0<.00074$ by the norm. Thus
\eqref{eq:q5start} and the pair estimate give the
following lower increments for the four remaining
positions in increasing order:
\[
                .0004,\quad .103,\quad .152,\quad .366 .
\]
Their product gives $E>10^{10}$ and thus
$|q_1-.075|<.00003$.

For $j=2,3,4$ take, respectively,
\[
       (a,b)=(1,\phi),\quad(\phi^{-1},\phi^{-1}),
                   \quad(\phi,1).
\]
Writing $\xi=\exp(2\pi i/5)$, Fourier inversion gives
\[
 5(aq_0+bq_1+q_j)\ge
       (a+b+1)\,5/8-\frac2{\sqrt{11}}
            \sum_{k=1}^2|a+b\xi^k+\xi^{jk}|.
\]
The sums of moduli are $\sqrt5,\sqrt5/\phi,\sqrt5$.
This proves \eqref{eq:q5fourweights} for $q$.
Now $\Tr(E/D)\le1+(5/8)/.061<12$, giving descent
by Lemma~\ref{lem:q5desc}. The product of the four
bounds times $N(D)$ gives the stated height.

As three is inert and $s=5/8$, three is prime to the
exponent by \cite[Lemma~8.1]{R7} and Corollary~\ref{li:primeexp}.
Inverse Frobenius there is $\sigma^3$ on $K$.
Thus $W=p_3>.066$ in Lemma~\ref{lem:q5gap}.
At $k=17$ and $\rho=.065$ the two endpoint bounds
of the gap argument are below $.021,.0651$.
Every nonunit generates by Lemma~\ref{lem:q5gen},
so all seven nonunit dimensions exceed $P$.
\end{proof}

\begin{theorem}\label{thm:quintic}
The global Frobenius--Perron dimension of a rank-eight
complex fusion category cannot have degree five.
\end{theorem}
\begin{proof}
Work in the positive category of Lemma~\ref{lem:q5fivesize}.
The three signed rows become ordinary sign rows
$A,B,C$ under the spherical section, and $z$ becomes
$\nu$. For each simple $i$ write $\epsilon_i=\nu_2(i)$,
and group the eight positions by
\[
               (b,c)=(A_i B_i,A_i C_i).
\]
Each of the four pairs of signs occurs twice by row
orthogonality. Orthogonality to the positive row gives
a number $l\in K$ such that
\[
                     \sum_{i\in(b,c)} A_i d_i=bc\,l .
\]
Indeed the four sums are perpendicular to the three
functions $1,b,c$. In the pair $(+,+)$ with the unit
denote the partner by $X$. Thus $l=1+A_Xd_X$.

The signs of $A$ in each of the three other pairs
are equal within that pair. If all three pairs had
opposite signs, then $|l|\ge P-1$ would give
\[
             D\ge P^2+3(P^2+(2P-1)^2)>D.
\]
In a mixed case at least one pair has sum of dimensions
$|l|\ge 2P$, so in the pair with opposite signs the
larger dimension is at least $3P$. Then
$D\ge(2P-1)^2+4P^2+P^2+(3P)^2>D$.
Consequently
\[
     2P\le |l|,\qquad
     (|l|-1)^2+3l^2/2\le D,\qquad |l|<.633\sqrt D.
\]

Put $e=d(\nu)$. Its size is bounded below by
\[
    e^2/D>6.5-3(.292)^2/.061-(.075)^2/.107>2
\]
by the identity in Lemma~\ref{lem:q5fivesize},
\eqref{eq:q5fourweights} and $p_i<.367$.
On the other hand, the four sums of $A_i\epsilon_i$,
in order $++,+-,-+,--$, must be
\[
                 (2,0,0,0)\quad\text{or}\quad(0,2,2,-2).
\]
Indeed the inner products with $1,b,c$ are all two
and the sums lie in $\{0,\pm2\}$. In the first case
the three pairs off the unit pair have opposite
indicators, giving
$|e|\le |l|+3(|l|-2P)<1.1\sqrt D$.
In the second case $\epsilon_i=-A_iB_iC_i$
except at the unit. We obtain
\begin{equation}\label{eq:q5special}
 e=2-4l,\qquad
 -4A_Xd_X=2+e=2+\frac{D}{\sigma D}-\frac{3D}{40}.
\end{equation}
For the four nondistinguished embeddings,
$\sigma^i(e)=(p_{i+1}-.075)/p_i$.
Thus $\left|\sigma^i(d_X)\right|>.44$ for $i=1,2,3$
and $\left|\sigma^4(d_X)\right|>.32$. We have
\begin{equation}\label{eq:q5specialnorm}
        |N(d_X)|>.5\sqrt D\cdot(.44)^3\cdot.32>1 .
\end{equation}

We finish by determining the possible primes of
this norm. By \cite{BSP}, $d_X$ divides $D$ in
the algebraic integers. It is odd by the common
dyadic residue. Five cannot occur, since
$D/\sigma D$ reduces to one there by the proof of
\cite[Lemma~8.1]{R7} and $25\mid D$.
Let $p$ be an odd prime other than five and eleven
dividing $N(d_X)$. Then all five conjugates of $D$
have the same positive $p$-valuation by the $d$-number
property. At a fixed place above $p$ the three
eight-rows are isolated. No dimension row can be
alone, by its reciprocal mass. In particular two
dimension rows agree in residue. Evaluating the
induction units $F(P_g)$ shows that the leading
residues of the five conjugate reciprocals are
proportional to a cyclic character. Explicitly if
$b_i$ are those residues after clearing the common
power of $p$, we have $b_{i+j}/b_i=b_{k+j}/b_k$
for every $j$ and two distinct $i,k$. Thus stepping
by $k-i$ multiplies the sequence by a fixed fifth
root. In particular $D/\sigma D$ reduces to a
fifth root of unity. At a prime dividing $d_X$ it
would also be $-2$ by \eqref{eq:q5special}, forcing
$p\mid33$. But three is excluded in
Lemma~\ref{lem:q5fivesize}.

Hence eleven occurs. Put $a=v_{\mathfrak p}(D)$
at the prime above eleven, with $v_{\mathfrak p}(11)=5$.
It is even by determinant and at least four.
For the uniformizer $\pi=2-b_0$,
$\sigma(\pi)/\pi\equiv6^2\bmod\mathfrak p$
since $6$ is inverse to two modulo eleven.
Consequently $4^a\equiv-2\bmod11$ by
\eqref{eq:q5special}, so $a\ge8$.
But $v_{\mathfrak p}(d_X)\le5$. Otherwise
$D/\sigma D\equiv-2\bmod\mathfrak p^6$.
Multiplying the five conjugates would give
$1\equiv-32\bmod\mathfrak p^6$, impossible.
Thus $|N(d_X)|\le11^5$. The dimension estimate
of Lemma~\ref{lem:q5fivesize} now gives
\[
       D>.074\cdot.061\cdot.066\cdot.107\,
                       8^5 11^8 5^{10}>2\cdot10^{15},
\]
which contradicts \eqref{eq:q5specialnorm}.
\end{proof}

\rankchapter{hecke}{Proper fusion subcategories}{%
A proper subcategory restricts both its complement and the
possible module actions. We work through the larger ranks and
the small subcategories that arise from near-group and Haagerup
examples.}
\section{The two Hecke duals}\label{sec:hecke}

Let $\mathcal H=\mathcal C_0(A_3)$ be the positive Fibonacci Hecke
category of He and Liu \cite{HL}. \hyperlink{cite.R7}{The rank-seven paper} obtains two
different rings by dualizing $\mathcal H$. For the two rank-eight
duals, the subscript on $H$ denotes the rank of the corresponding
module category.

\begin{theorem}\label{thm:hecke}
Up to based isomorphism the rank-eight Grothendieck rings in the
Morita class of $\mathcal H$ are $H_4$ and $H_8$ below. Both have
Frobenius--Perron dimension $540+240\sqrt5$ and both are
noncommutative.
\begin{enumerate}
\item In $H_4$ the basis is
\[
 1,\ g,\ a,\ ga,\ b,\ gb,\ bg,\ gbg.
\]
Here $g^2=1$, $ag=ga$, $a^*=a$, $b^*=gbg$. With $L$ the sum of
the six noninvertibles, the products are
\begin{equation}\label{eq:h4}
\begin{aligned}
 a^2&=1+2L, & ab&=2L+gb, & ba&=2L+bg,\\
 b^2&=2L+gb+bg, && bgb&=g+2L+a+gbg .
\end{aligned}
\end{equation}
The dimensions of $a,b$ are $3+6\phi,4+6\phi$, respectively.
\item In $H_8$ the basis is
\[
  1,\ e,\ f,\ ef,\ fe,\ efe=fef,\ U,\ V .
\]
The first six elements form the Fibonacci Hecke ring of type $A_2$.
Thus $e^2=1+e$, $f^2=1+f$. The elements $U,V$ are central and
self-dual, and
\begin{equation}\label{eq:h8}
 eU=fU=V,\quad eV=fV=U+V,\qquad
 U^2=1+ef+fe+efe+5U+7V .
\end{equation}
Their dimensions are $4\phi^3$ and $4\phi^4$.
\end{enumerate}
\end{theorem}

We use the module existence and Morita theorem of He, Liu and
Palcoux \cite[Theorem~1.1]{HLP}. For the first ring we use also
the twist-one calculation in \cite[proof of Proposition~2.1]{HLP}.
These are external categorical inputs. We give the reconstruction
from them, including the dimension calculation, to separate the
based-ring question from the classification of module categories.

\subsection{The four-vertex module}
The three generators of $\mathcal H$ are self-dual Fibonacci objects
on the diagram $1$--$2$--$3$. The simples are indexed by $w\in S_4$
and have dimension $\phi^{\ell(w)}$. Consequently
\[
 D=\prod_{j=2}^4(1+\phi^2+\cdots+\phi^{2(j-1)})
    =300+480\phi .
\]
By the Morita theorem the modules giving rank eight have ranks four
and eight, and both occur. In the notation of \cite{HLP} the
induced units of the regular and four-vertex modules on the
twist-one labels $0,1,2,3,4,9,10$ have vectors
\[
 h=(1,1,0,0,2,3,3),\qquad v=(1,1,1,2,1,0,0).
\]
Indeed $v=(1,1,i,j,2-i,3-i-j,3-i-j)$ and $h\cdot v=4$
give $4i+3j=10$ with $0\le i\le2$. The first five vacuum entries
of the normalized $S$-matrix are $1/D,1/D',1/4,1/5,1/20$,
where a prime denotes quadratic conjugation \cite[Appendix~B]{R7NC}.
By the induction theorem \cite[Theorem~2.13]{Ostrik}, the degrees are
$v_i$ on its support and the codegrees are $1/S_{0i}$. Write $d,d'$
for the first two characters, $p,q$ for the characters of codegrees
$4,20$, and $M$ for the representation of degree two. Thus
\begin{equation}\label{eq:htrace}
 \tau(z)=\Tr_{\Q(\sqrt5)/\Q}\!\left(\frac{d(z)}D\right)
            +\frac{p(z)}4+\frac{q(z)}{20}+\frac{\tr M_z}5 .
\end{equation}
The last three traces are integer-valued on the ring. Indeed their
degrees and codegrees fix them under Galois, and character values are
algebraic integers. The two dimension characters are the conjugates
because the codegree $D$ has multiplicity one.

\begin{lemma}\label{lem:fourprofile}
The simple dimensions of the four-vertex dual are two copies of $1$,
two of $3+6\phi$ and four of $4+6\phi$.
\end{lemma}
\begin{proof}
A symmetric nonnegative integral matrix $T$ with $T^2=I+T$ is
a disjoint union of
$P=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
Its diagonal equations give one partner per vertex and the
off-diagonal equations give one loop per pair. The common positive
dimension vector increases by $\phi$ towards the loop.

Adjacent colors must differ. Otherwise the third color
commutes and braids with their common matrix, so all three
coincide by invertibility, contradicting connectedness.
The union of two adjacent colors is a square. If there is a unique minimum, the heights around the square
are $0,1,2,1$ in powers of $\phi$. The matrices are then $P\otimes I$
and $I\otimes P$ up to permutation. Commuting invertible matrices
satisfying the length-three braid coincide, which is impossible
here. Hence there are two minima. Order the vertices in two
lower--upper pairs for one color. The other color crosses these
pairs. In the sum and difference of the two copies the matrices
of these colors are respectively
\[
 (P,P),\qquad
 \left(P,\begin{pmatrix}0&-1\\-1&1\end{pmatrix}\right).
\]
On the difference space they have no common eigenline. On the sum
space they agree. Every simple in the dual therefore acts by a
matrix
\[
 \begin{pmatrix}A&B\\B&A\end{pmatrix},\qquad
 A=a_0 I+b_0P,\quad B=c_0 I+d_0P,\quad b_0=d_0 ,
\]
since it commutes with the two colors. All four coefficients are
nonnegative integers by inspection of the blocks. On the common
positive vector its eigenvalue is $u+v\phi$, with $u=a_0+c_0$
and $v=2b_0$. This eigenvalue is its Frobenius--Perron dimension.
Now $20\Tr((u+v\phi)/D)=6u-11v/3$. Equation~\eqref{eq:htrace}
makes $v$ divisible by three. Write $v=6w$.

Summing squares of dimensions and using orthogonality of $d,d'$
gives
\[
 \sum u^2=84,\qquad \sum uw=22,\qquad \sum w^2=6 .
\]
Indeed, the three equations before solving are
$\sum(u^2+36w^2)=300$, $\sum(12uw+36w^2)=480$ and
$\sum(u^2+6uw-36w^2)=0$.
In particular $\sum(6u-22w)^2=120$. Every zero of $w$ costs at
least $36$ in this last sum. Thus $6$ must be the sum of six ones,
with two zeros, and both zeros have $u=1$. On the remaining six
positions $\sum(u-4)^2=2$ and $\sum(u-4)=-2$, giving the assertion.
\end{proof}

\begin{proposition}\label{prop:h4recognition}
Any fusion ring with these dimensions and the character degrees and
codegrees of \eqref{eq:htrace} is isomorphic to $H_4$.
\end{proposition}
\begin{proof}
For the nontrivial invertible $g$, \eqref{eq:htrace} gives
$6+5p(g)+q(g)+4\tr M_g=0$. The first two character signs are both
negative and $\tr M_g=0$. Take $M_g=Z=\operatorname{diag}(1,-1)$.
The regular trace of $g$ is zero and conjugation by $g$ has trace
four, one for each scalar block. Thus left and right multiplication
are free. On the pair of dimension $3+6\phi$ they agree. On the four
remaining elements they generate a transitive action, since a
two-element orbit would also be fixed by conjugation.

The row $p$ has squared norm four. It vanishes on the orbit of
length four and takes opposite unit values on the pair. Choose
$a$ with $p(a)=1$. This makes $a,ga$ self-dual. Orthogonality to
$p$ and the squared norm twenty give $q(a)=-1$ and $|q(b)|=2$ on
the large orbit. The two traces in \eqref{eq:htrace} at $a,ga$
give $M_a=Z$ and $M_{ga}=I$.

The linear extension of duality fixes the scalar blocks and acts on
the matrix block by transposition relative to a nondegenerate
symmetric or skew form. The skew case is impossible since its
self-adjoint space consists of scalars and $Z$ is fixed. The trace
of this involution on the whole algebra is $4+2=6$. Choose $b$ in
the unique non-self-dual pair. Since $q(gb)=q(bg)=-q(b)$, one has
$b^*=gbg$. In a unitary model $M_b^\dagger=ZM_bZ$. Rephasing a
coordinate gives
\[
 M_b=\begin{pmatrix}r&t\\-t&s\end{pmatrix},\qquad t>0 .
\]
The squared norm of $b-b^*$ is two, so $8t^2/5=2$. Applying
\eqref{eq:htrace} to $b,gb$ gives
\[
\begin{array}{c|rr|c}
 q(b)&r&s&[b^2:b]\\ \hline
 2&-1/2&-1/2&5/2\\
 -2&-1/2&1/2&2
\end{array}
\]
For example the last column is
$\Tr((4+6\phi)^3/D)+q(b)^3/20+\tr(M_b^2M_b^\dagger)/5$.
Only the second row is integral. This proves uniqueness. To read
off the products, $L$ has scalar values $22+36\phi$ and its
conjugate on the dimension characters, zero on $p,q$ and matrix
value zero.
Substitution in the five blocks gives \eqref{eq:h4}. These products
suffice by moving each $g$ past each $a$ and using $g^2=1$.
\end{proof}

\subsection{The eight-vertex module}
The other module is induced from the rank-two module of the adjacent
parabolic $\mathcal P$ of type $A_2$ \cite{HLP}. Its dual contains
a copy of the dual of $\mathcal P$ on that module, again of type
$A_2$ \cite[\S4, following Corollary~4.20]{Grossman2D2}. Indeed,
present the module by a connected separable algebra in $\mathcal P$.
Its bimodules in $\mathcal P$ form a full tensor subcategory of its
bimodules in $\mathcal H$.

The following based-ring calculation requires no Morita
equivalence.
\begin{lemma}\label{lem:tt-extension}
Let a rank-eight fusion ring contain the Fibonacci Hecke ring
$T$ of type $A_2$. There are unique integers $k,l\ge0$ such that
the rules are \eqref{eq:h8} with $5U+7V$ replaced by $kU+lV$.
Writing $u=d(U)$, one has
\begin{equation}\label{eq:tt-parameters}
 u^2=4\phi^2+(k+l\phi)u,\qquad
 D=(2+\phi)(4\phi^2+u^2).
\end{equation}
\end{lemma}
\begin{proof}
The two complementary basis elements support both left and right
multiplication by either Fibonacci generator. The matching argument
of Lemma~\ref{lem:fourprofile} orders them by dimension $u,\phi u$,
with all four actions given by $P$. They are self-dual since duality
preserves $T$ and the dimensions are distinct. The coefficient of a
word of length $j$ in the $T$-part of $U^2$ is $(P^j)_{11}$, with
the first coordinate indexed by $1$. These numbers are $1,0,1,1$
for $0\le j\le3$. Thus the $T$-part is $1+ef+fe+efe$.
Multiplication by $e$ now gives $UV$ and $V^2$. Taking dimensions
proves the formulas.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:hecke}]
Insert $D=300+480\phi$ into \eqref{eq:tt-parameters}.
The positive root is $u=4\phi^3$, so $k+l\phi=4\phi^3-\phi^{-1}
=5+7\phi$. The two rings are distinguished by their invertibles.
\end{proof}

\subsection{All positive ADE sources for rank eight}
\label{sec:adehecke}

There are further presentations of the two rings
above. We give the full list of algebra objects,
including sources on disconnected diagrams. We
use the three-colour results of He \cite{HeADE}
for this refinement. The ring count in
Table~\ref{tab:realized} is independent of it.

Fix a labelled finite ADE forest $\Gamma$. Denote
by $\mathcal H_\Gamma$ the positive Fibonacci
Hecke category of \cite{HL}. We take the dual at
a connected separable algebra $A$ to be the category
of $A$-bimodules in this source. We distinguish
algebras up to isomorphism in the fixed source,
before any diagram permutations.

\begin{theorem}\label{thm:ade}
The rank-eight duals of the positive Fibonacci
Hecke categories give four Grothendieck rings.
There are $48$ isomorphism classes of presenting
algebras on $44$ underlying objects. More precisely,
\[
\begin{array}{c|c|c|c|rr}
 \text{source}&\text{ring}&\text{No.}&
 \text{module ranks with multiplicities}&
          \text{objects}&\text{algebras}\\\hline
 A_1^3&\Fib^{\boxtimes3}&37&2^2,4^3,8&22&24\\
 A_2\sqcup A_1&\Fib\boxtimes 2D2&67&8&4&4\\
 A_3&H_4&96&4^2&2&4\\
 A_3&H_8&130&8^2&16&16
\end{array}
\]
Here the category symbols in the second column
denote their based rings. In particular none
of the four-vertex sources has a rank-eight dual.
\end{theorem}

\begin{proof}
We first bound the diagram and then recover the
algebras in the three possible sources.

\paragraph{Bounding the diagram.}
Write $d$ for the length of the longest element
in the Coxeter group and $u=\phi^2$. By the
simple dimensions in \cite{HL} the dimension
common to a source and its Morita partners is
\[
                 D_\Gamma=\sum_{w\in W_\Gamma}u^{\ell(w)},
           \qquad D_\Gamma/D_\Gamma'=u^d.
\]
The second equality pairs lengths summing to $d$.
Apart from the empty diagram the field is
$\Q(\sqrt5)$. All the partners are pseudo-unitary
\cite[Remark~2.19]{Ostrik}. Thus Theorems~\ref{thm:nonsimple},
\ref{thm:noncommoverview}, \ref{thm:quadraticodd}
and~\ref{thm:goldenend}
reduce the dimension comparison to
Table~\ref{tab:realized}. For clarity,
the realized dimensions in this field, written
as $k\phi^d$ for even $d$ and $k\sqrt5\,\phi^d$
for odd $d$, have
\[
 \begin{array}{c|l|l}
 d&k\text{ in the table}& k\text{ for diagrams at this }d\\\hline
 1&4,6,10,12&1\\
 2&10&5\\
 3&5,8,15,20,24&4,5\\
 4&20,45&20,25\\
 6&60&60,80,100,125 .
 \end{array}
\]
Indeed a connected component with at least four
vertices contains $A_4$ or $D_4$, giving $d\ge10$.
The others contribute additively $1,3,6$ to
$d$, with respective dimensions $\sqrt5\,\phi$,
$4\sqrt5\,\phi^3$, $60\phi^6$. This proves the
source and ring restrictions. It also explains why
the module ranks in \cite[Table~4]{HeADE} alone
do not settle the rank question.

\paragraph{The module ranks.}
We use the three-colour lifts of
\cite[Table~2 and Appendix]{HeADE}. On $A_3$
use also \cite[Table~1]{HLP} and
Theorem~\ref{thm:hecke}. The two four-vertex
lifts have the same matching graph. The
eight-vertex lifts are on two graphs interchanged
by the diagram involution.

On $A_1^3$ we have the cube, the three products
of a commuting digon with an edge, and two
lifts of the doublet with all matchings coincident.
The cube gives the regular category. The products
give $Z(\Fib)\boxtimes\Fib$ with the stated
ring. In the last case restrict to two colours.
They give the regular Fibonacci bimodule,
with dual $Z(\Fib)\simeq\Fib\boxtimes\Fib^{\rm rev}$
as a fusion category, using the modular Fibonacci
braiding. The commuting third action embeds
Fibonacci into this dual. Indeed the image of
its generator has dimension $\phi<2$, so it is
simple and generates one of the two factors.
Commuting with this action gives the relative
center, again of ring $\Fib^{\boxtimes3}$.
Here and below a half-braiding with the image
is precisely the extra module-functor structure
for the last colour.

On $A_2\sqcup A_1$ put $\mathcal T=\mathcal H_{A_2}$.
At module ranks $4,8,12$ the graphs are exterior
products with the regular Fibonacci module and
the lifts are unique. The first and last give
dual rank twelve, and the middle one gives
$2D2\boxtimes\Fib$ by \cite[proof of Lemma~8.2]{HeADE}
and \cite{Grossman2D2}. At module ranks two and
six the first two colours act indecomposably,
on the digon and the hexagon respectively.
Both restrictions have dual $\mathcal T$. The
third action again embeds Fibonacci by dimension,
now through one of its two generators. The
relative center has rank six. Indeed, writing
$\cB$ for this Fibonacci subcategory and $b$
for the other generator, as a $\cB$-bimodule
$\mathcal T$ is the sum of $\cB$ and the free
bimodule given by $X\boxtimes Y\mapsto XbY$.
The four images of the simple pairs in this
last formula are distinct simples by reduced
words. The first summand gives rank four.
For the second, take bimodule functors from
$\cB$ to the free bimodule, or equivalently
count their adjoints. Functors out of the free
bimodule are determined by the image of its
generator and give rank two.

\paragraph{Recovering a pointing from an object.}
At a vertex $m$ take the internal end with
multiplication by composition. Write $P_s$ for
the matrix exchanging the matched vertices and
adding a loop at the higher one. For a reduced
word $w=s_1\cdots s_l$ put
\begin{equation}\label{eq:adeobject}
             A_m=\bigoplus_{w\in W_\Gamma}
               (P_{s_1}\cdots P_{s_l})_{mm}\,Y_w .
\end{equation}
The rooted matching graph up to colour-preserving
isomorphism is determined by $A_m$ even as an
object. Indeed the inner product of $U m,V m$
is the multiplicity pairing of $V^*U$ with
$A_m$. Starting with $m$, at any known simple
vertex $v$ we can therefore read off
$\epsilon=(P_s v,v)$ and obtain the neighbour
as $P_s v-\epsilon v$. Inner products identify
it with a previous vertex or give a new one.
Connectivity recovers the graph and the loops
recover the height differences. Conversely the
rooted graph gives the object by \eqref{eq:adeobject}.

The numbers of root orbits on the five graphs
for $A_1^3$ are $2,4,4,4,8$. Each graph has a
unique minimum and hence trivial automorphism
group. The product graph at No.~67 has four
orbits by the half-turn of the alternating square.
The two induced graphs at No.~130 each have
eight orbits, again by the unique minimum.
For No.~96 the two lows and the two highs are
the two orbits, by simultaneous exchange.
This exchange preserves both lifts since the
two fixed-source classes are distinct. Thus
all these orbit counts also hold with one lift
specified. Finally, isomorphism of the internal
ends as algebras is equivalent to equivalence
of the pointed modules by reconstruction.
The graphs with two lifts are the two-vertex
graph for No.~37 and the four-vertex graph for
No.~96. This gives the last two columns.
\end{proof}

\paragraph{Four presentations.}
Write $[w]$ for $Y_w$ in colours $1,2,3$ and
put the edge first on $A_2\sqcup A_1$.
In No.~37 the common matching on two vertices
gives at the low vertex
\[
                 1+[12]+[13]+[23]+[123].
\]
In No.~67 take $1+[121]$ and in No.~130 take
$1+[12]+[21]+[121]$. For No.~96 use vertices
$0,1,2,3$ of heights $0,1,0,1$. The outside
colours exchange $01,23$, the middle colour
$03,12$. Formula~\eqref{eq:adeobject} gives
multiplicity sums by length zero through six
\[
     (1,0,1,4,6,3,3)\quad\text{at }0,\qquad
     (1,3,6,8,11,12,7)\quad\text{at }1 .
\]
In the normalization of \cite[Table~2]{HeADE}
the two multiplications at each of these last
two objects use the primitive cube roots, and
the two at the displayed object of No.~37
use $\exp(\pm3\pi{\rm i}/5)$. The companion
\rankfile{ade-models.json}{\nolinkurl{ade-models.json}} specifies every rooted
graph, lift and object in this theorem.

\section{The Fibonacci Hecke subcategory of type \texorpdfstring{$A_2$}{A2}}
\label{sec:tt}
The two exterior vertices determine much more than the
parametrization in Lemma~\ref{lem:tt-extension}.

\begin{theorem}\label{thm:tt}
The only rank-eight Grothendieck rings containing $T$ are the
graded ring of Proposition~\ref{prop:irrsix} and $H_8$.
\end{theorem}

\subsection{The two images of the action}

\begin{liprop}[Fields and sign gradings, {\cite[Proposition~5.20]{LI}}]
\label{li:fields}
Let $d,e$ be the Perron and signed dimension characters.
The fields $\Q(d),\Q(e)$ generated by their values are abelian
over $\Q$ and contain $K=\Q(D)$. Both $\Gal(\Q(d)/K)$ and
$\Gal(\Q(e)/K)$ embed in the group of sign gradings, i.e.\
functions on simples with values in $\{\pm1\}$ that multiply
on every constituent of a product. Thus both fields equal $K$
if there is no nontrivial sign grading. For a simple module $V$
of either order and a cyclotomic automorphism $g$,
\[
 (\dim V) f_V\le D,\qquad f_V/g(f_V)\le D/g(D).
\]
If there is no nontrivial sign grading, $D$ occurs as a signed
codegree exactly when a spherical structure exists.
With trivial universal grading it occurs just once in the
ordinary order. If $g$ fixes $E/D<1$, the constituents of
$U_g$ in Proposition~\ref{li:descent} project into a proper
fusion subcategory. For any proper fusion subcategory of rank
$b$ in rank $r$, its simple Perron dimensions generate a field
of degree at most $\min(b,r-b)$.
\end{liprop}

Write $\cB$ for the subcategory with ring $T$ and
$\cM=\langle U,V\rangle_{\rm add}$. Put
\[
 F=\Q(\sqrt5),\quad N=4\phi^2(2+\phi),\quad
 \delta=k+l\phi,\qquad x=\frac{u}{2\phi}.
\]
We omit the graded case $\delta=0$. The dimension field is
$K=F(u)$ by Proposition~\ref{li:fields}, since the universal
grading is trivial. In fact the two Fibonacci objects have
trivial degree, $U,V$ have the same degree and their products
force it to be trivial.

\begin{lemma}\label{lem:ttimage}
For the left action of $\cB$ on the right module $\cM$, let
$c$ be $N$ divided by the dimension of the image. Then
\[
 c=1\ \text{or}\ 4\phi^2,\qquad
 \frac{u}{4\phi^2}-\frac{c}{u}=a+b\phi,\quad a,b\in\Z_{\ge0}.
\]
If $K=F$ the ring is $H_8$. Otherwise $c=1$, the bimodule is
invertible and
\[
        x=z+\sqrt{1+z^2},\qquad z=\phi(a+b\phi).
\]
\end{lemma}
\begin{proof}
The images of $e,f$ are simple by dimension. If they coincide
the image is Fibonacci. If distinct, the unit has no additional
preimage summand among the simple objects of $\cB$. For $ef,fe$
this is rigidity, and for $efe$ use $[efe:1]=[f:1+e]=0$
on the images. The action is then fully faithful by rigidity,
hence an equivalence onto the dual by dimension. Apply
Lemma~\ref{lem:mass} at the identity of the dual. It gives
$x^2=c+au+b\phi u$. Since $u^2=4\phi^2+\delta u$, this
settles the case $u\notin F$.

Suppose $u\in F$. Both roots of its quadratic equation over
$F$ are integral. Two is inert in $F$ and its unit group
is generated by $-1,\phi$, so $u=2^j\phi^i$,
$j=0,1,2$. For $c=1$ the integrality of
$\delta/(4\phi^2)$ forces $j=1$ by the valuation at two.
Then $i>1$ and $\delta=2(\phi^i-\phi^{2-i})$.
For $i$ even $k=0$ and for $i$ odd $k=2l$, by conjugating
the difference. Both contradict $k+l\phi=4\phi^2(a+b\phi)$.
For $c=4\phi^2$ the same valuation forces $j=2$, and
$a+b\phi=\phi^{i-2}-\phi^{2-i}$ forces $i\ge2$.
The $d$-number property of $D=N(1+4\phi^{2(i-1)})$
makes $1+4\phi^{2(i-1)}$ divide its conjugate, hence divide
$15$ by multiplying the conjugate by $4\phi^{2(i-1)}$.
The norms from $i=2$ on are $29,45,89,205$ and then
strictly greater than $225$. Only $i=3$ works, giving $H_8$.
\end{proof}

\subsection{Moving the two vertices to the principal side}
\begin{lemma}\label{lem:ttmove}
In the remaining quartic case there is a Morita equivalent
category with eight simples
\[
        1,\ g,\ r,\ s=gr,\ Y,\ gY,\ rY,\ sY .
\]
The first four have the $2D2$ rules, with $d_r=d_s=t=2+\sqrt5$.
The last four have dimensions $x,x,tx,tx$ and
\begin{equation}\label{eq:ttmove}
\begin{gathered}
   Yg=gY,\quad Yr=sY,\quad Y^2=h+(1+g)(m+nr)Y,\quad h\in\{1,g\},\\
   z=m+nt,\quad 0\le m\le n,\quad n>0 .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Take a positive conjugate of $\cB$ by \cite[Theorem~13.1]{R6},
transporting the ambient category as well. The marked
two-generator result \cite[Theorem~1.5 and Corollary~1.7]{HL}
identifies this subcategory with the dual even category
$\mathcal Q_2$ of $2D2$, as in
\cite[proof of Corollary~4.2, p.~9]{HLP}. Grossman's results
\cite[Theorems~4.18--4.19 and Corollary~4.20]{Grossman2D2}
give one indecomposable module of each of ranks two, four and
six, the four-vertex module being the only one with dual the
principal category $\cA$ of rank four. Here one may apply
the unitary result to complex separable algebras by
\cite[Corollary~3.8]{CGGH}. We use no positivity for the
ambient category.

Let $\mathcal N$ be the $\cB$--$\cA$ equivalence bimodule.
Transport the category by dualizing at an algebra of $\cB$
presenting $\mathcal N$. Its two additive parts are $\cA$ and
\[
 \mathcal N^{\rm op}\boxtimes_{\cB}\cM\boxtimes_{\cB}\mathcal N .
\]
Indeed taking algebra bimodules amounts to these two relative
products. Since $\cM$ is invertible, $\cM\boxtimes_{\cB}\mathcal N$
is again a left module with dual $\cA$, hence is $\mathcal N$ as a
left module. The right action differs by a tensor
autoequivalence $\sigma$ of $\cA$. Thus the displayed
component is regular with a twisted right action.

The autoequivalence exchanges $r,s$. Otherwise $\cM$,
recovered by reversing the transport, is the category of
bimodules between two algebras both supported on $1+r$
in $\cA$. Indeed one can use the $2D2$ algebra and its
transport by $\sigma$. The free bimodules on $1,g$ have
squared norms two and inner product zero since
$[(1+r)^2:1]=2$ and $[(1+r)^2:g]=0$. They alone require
at least four simples, whereas $\cM$ has rank two.

Let $Y$ correspond to the unit in the twisted regular
component. The dimension vector there is proportional to
the regular one, and its squared length is $D-N=Nx^2$.
Thus $d_Y=x$ and $Y^*=hY$ for a line $h$.
The neutral part of $Y^2$ is $h$ by rigidity. Commutation
of $Y^2$ with $r$ forces equal coefficients in each of the
two pairs in its exterior part. Indeed multiplication by
$r-s$ on the two differences $1-g,r-s$ is injective since
$(r-s)^2=2(1-g)$. This proves the product formula.
Now $z=m+nt$ by dimensions, whence
$m=(b-a)/2$, $n=(a+b)/2$ by Lemma~\ref{lem:ttimage}.
\end{proof}
\subsection{A third rotation estimate before spherical descent}
We need a small refinement of the estimate at three. We give
the details because the two orders of the sphericalization
need not coincide. Write $\widetilde X,\varepsilon\widetilde X$
for the two lifts of a simple and put
\[
  b_X=\Re\big(\nu_3(\widetilde X)+
                     \nu_3(\varepsilon\widetilde X)\big),\qquad
  p=\frac1D,\qquad y=\frac{\sum_X b_Xd_X}{D}.
\]
In this notation $b_X\le [X^3:1]$. Indeed the two rotation
spaces together have that dimension. Write
$\widehat p_\eta=\sum_{\sigma\in\Gal(K/\Q)}
\eta(\sigma)\sigma(p)$, and similarly for $y$.
If $m_X$ counts the nontrivial rotation eigenvalues on
the two spaces with multiplicity, then
$2b_X=2[X^3:1]-3m_X$, since rotation has order dividing
three. In particular $b_X\in\tfrac12\Z$. In a spherical
category $\nu_3(U^*)=\nu_3(U)$, since dualizing the label
in the center formula \cite[Theorem~4.1]{NS} preserves
dimension and twist. Thus $b_{X^*}=b_X$. Even on a
self-dual simple a third indicator need not be real.

\begin{lemma}\label{lem:third}
Suppose the universal grading is trivial, $K$ is totally
real abelian of degree four, and $d$ is the conductor of a
nontrivial character $\eta$ of $\Gal(K/\Q)$. Then
\[
  |\widehat p_\eta|\le\sqrt{\frac{(2,d)}d},\qquad
  |\widehat y_\eta|\le\sqrt{\frac{(2,d)}d}
           \begin{cases}1&3\nmid d,\\3/2&3\mid d.\end{cases}
\]
If $3\mid d$ one has in addition
\begin{equation}\label{eq:jointthird}
    |\widehat p_\eta|+\tfrac23|\widehat y_\eta|\le\sqrt{2/d}.
\end{equation}
\end{lemma}
\begin{proof}
We use the sign line $J$ and the normalized modular matrices
of the center of the sphericalization as in \cite[\S2]{R7}.
The four vacuum translates in the signed sector and the
four ordinary Perron translates are full orbits by
Proposition~\ref{li:fields}. Index both by $\Gal(K/\Q)$, with
vacuum and Perron label at the identity. Let $A,P$ denote
the respective unit Fourier vectors with weights $\eta$.
For either vector use superscript $\pm$ for the normalized
sum or difference with its $J$-translate. Put
$R_j=ST^jS$ and $U=(R_3+R_{-3})/2$.

Between the two orbits the entries of $S$ and $U$ in the
vacuum column are $\sigma(p)/2$ and $\sigma(y)/2$.
The latter is the indicator formula \cite[(2.5)]{R7},
since the ordinary character takes the same value on the
two lifts. The ordinary rows are real character rows so
$R_{-3}$ gives the conjugate entry. In each case only inverse
diagonal types can pair in the compression. For $S$ this
is immediate. For $R_{\pm3}$ use Bruhat at all primes
different from three, between twist-fixed endpoints. Two
even characters of order dividing four agreeing there
coincide, since a nontrivial character at three of order
dividing four is odd. Thus the matrix coefficients between
$A$ and $\overline P$ are the Fourier coefficients divided
by two, up to conjugation or reversing the character. This
last assertion also follows by expanding the vacuum vector
in the four Fourier vectors.

In the terminology of \cite[\S2.3]{R7}, $S$ maps signed
plus to ordinary minus and preserves signed minus. The
twist exchanges signed plus and minus on the induction
pairs and preserves the ordinary signs. In general it
interchanges the two signed spaces and preserves the two
ordinary spaces. Thus $U$ maps signed minus to ordinary
minus and preserves signed plus. Consequently the absolute
values of the coefficients from $A^+$ and $A^-$ to
$\overline P{}^-$ for $S$ and $U$, respectively, are
$|\widehat p_\eta|,|\widehat y_\eta|$. From $A$ to this
same target they are these quantities divided by $\sqrt2$.
Use the latter pair of vectors for even $d$ and the former
for odd $d$. In the odd case the possible loss of upper
unipotent invariance on the source at two is harmless,
since we use only contraction at two.

At each prime other than three the usual compression bound
is the inverse square root of the local conductor by
Lemma~\ref{li:projection}. The same bound holds for $R_{\pm3}$
there by Bruhat, with a factor given by the local character
on $\pm3$. If we use signed plus and minus at two, the
two Bruhat factors for $R_3,R_{-3}$ still agree on the
pairing at two. Indeed the two source upper unipotents
have odd parameters, hence both exchange the two signs,
and the target is twist-fixed. This proves the estimates
when $3\nmid d$, and the estimate for $S$ in general.

When $3\mid d$, the character at three is odd quadratic.
As in \cite[proof of Lemma~7.5]{R7}, the phases away from
three are opposite. Thus the remaining local factor for
$U$ is the compression of $(R_3-R_{-3})/2$ up to a unit
scalar. We claim its norm is at most $\sqrt3/2$. With
$L$ the lower unipotent and $D(-1)$ the central diagonal,
$R_j=D(-1)L(-j)$. In compression $L(3u)$ has the same
value for every $u\equiv1\bmod3$. Indeed in
\[
 U_+(b)L(t)=L(t/h)D(h)U_+(b/h),\qquad h=1+bt ,
\]
take $t=3$ and $h=u^{-1}$, writing $U_+$ for the upper
unipotent. The character at $h$ is trivial. The same holds
for $t=-3$. We may therefore average each term over the
lower subgroup of parameters divisible by nine. On its
invariants $L(3)$ has order dividing three, giving the
claimed bound by the two nonreal cube roots. This replaces
the $1/\sqrt3$ in the $S$ estimate by $\sqrt3/2$.

For \eqref{eq:jointthird} always take source $A$ and target
$\overline P{}^-$. The compressed $S$ at three is supported
on the invariants of the kernel of reduction modulo three,
by the lower-unipotent average in \eqref{li:levels}. On that
space $R_3-R_{-3}$ vanishes locally. These two estimates
therefore use orthogonal parts of both the source and target.
After multiplying the second by $2/3$, Cauchy--Schwarz gives
the joint bound.
\end{proof}

\begin{lemma}\label{lem:thirdjoint}
In Lemma~\ref{lem:third} put $q=1/E$. If $3\mid d$ then
\[
  \frac49|\widehat y_\eta|^2+
            |\widehat p_\eta|^2+\frac{|\widehat q_\eta|}{\sqrt d}
       \le \frac2d.
\]
In the positive case, still assuming $3\mid d$, one has
$|\widehat p_\eta|+\tfrac23|\widehat y_\eta|\le1/\sqrt d$.
For every $d$ in the positive case, the two separate estimates
of Lemma~\ref{lem:third} hold without the factor $\sqrt{(2,d)}$.
\end{lemma}
\begin{proof}
Let $h$ be the squared projection of $A$ onto the invariants
of the ternary kernel modulo three. This projection commutes
with the sign spaces, with the diagonals, and with the twist.
The intertwining matrix of $\sqrt d S$ between twist-fixed
types $\eta,\bar\eta$ is a contraction. Compress to the
normalized projection of $A$ and to $P^-$, using their
conjugates on the target side. These vectors are orthogonal.
By support at three as above, symmetry gives a matrix
$\left(\begin{smallmatrix}a&b\\b&0\end{smallmatrix}\right)$
with $|a|=\sqrt d|\widehat q_\eta|/(2h)$,
$|b|^2=d|\widehat p_\eta|^2/(2h)$. Thus
$|a|+|b|^2\le1$, as in Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}.
If $h=0$ both entries before normalization vanish.
The third-rotation compression uses only the complement,
so $|\widehat y_\eta|/\sqrt2\le(3/2)\sqrt{(1-h)/d}$.
Adding gives the assertion. In a positive category take
the vacuum Fourier vector in the single center throughout.
This removes the factor $\sqrt2$ in the separate estimates
at even conductor. For $3\mid d$ the two compressions
use orthogonal parts of this vector on both sides,
as in the proof of \eqref{eq:jointthird}.
For $3\nmid d$ the Bruhat calculation gives no such
separation.
\end{proof}

\section{A regular complement over four objects}\label{sec:reg4}
For the three rings in \eqref{eq:three-pairs}, regularity
of the complement forces a second rank-four subring.
This also completes the Hecke calculation.

\begin{theorem}\label{thm:regpair}
Suppose the complement to a subcategory with one of the
rings \eqref{eq:three-pairs} is regular as a based left
module. There is a simple $X$ with
\[
      \Irr(\cC)=\{1,g,r,s,X,gX,rX,sX\}
\]
such that $1,g,X,gX$ span a fusion subring.
\end{theorem}

\subsection{The quadratic equation}
Choose $X$ at the unit vertex and write
\[
    t=j+\sqrt{j^2+1},\quad N=2(1+t^2),\quad
    F=\Q(t),\qquad x=d_X .
\]
We may assume $x>1$. Otherwise there is a grading with
an odd line and the assertion is immediate. Duality gives
$X^*=h' X$ with $h'\in\{1,g\}$. Multiplication by $g$ on
the right permutes the two minimal exterior vertices,
and cannot fix $X$ by duality. The right multiplication
by $r$ on $X$ gives $rX$ or $sX$ by duality applied to
$r^*X^*$, since these are simple. Thus $Xb=\sigma(b)X$
for $\sigma=1$ or the exchange of $r,s$. Write
\[
   XX^*=1+P X,\qquad P=a+bg+c r+e s,\qquad
   m=(a+b)/2,\quad n=(c+e)/2 .
\]
If $\sigma\ne1$ then $a=b,c=e$, by commuting $X^2$ with
$r$ as in Lemma~\ref{lem:ttmove}. We have
\[
  x=z+w,\quad z=m+nt,\quad w=\sqrt{1+z^2},\qquad
  D=N(1+x^2)=2Nwx .
\]
Suppose $n>0$. All four neutral degrees are trivial by
their products, and $X$ has trivial degree by $XX^*$.
Since $x$ is a unit, it is outside $F$. Indeed, for
norm $-1$ in $F$ the difference $x-x^{-1}$ would be
rational, and for norm one of trace zero. Thus
$K=F(w)$ is quartic by Proposition~\ref{li:fields}.

Put primes for conjugation on $F$ and $w'=\sqrt{1+z'^2}>0$.
Then $w/w'\in F$ by commutativity of $\Gal(K/\Q)$,
and it is a unit by the $d$-number properties of $D,N$.
It is bigger than one, so
\[
    \rho=w'/w=\epsilon^{-h},\qquad
    \epsilon=\begin{cases}1+\sqrt2&j=1,\\\phi&j=2,\end{cases}
       \qquad h\in\Z_{>0}.
\]
Conjugating the quotient shows that $h$ is even for
biquadratic $K$ and odd for cyclic $K$.

Pass to a conjugate positive on the subcategory, using
\cite[Lemma~3.4]{R6}. Then the positive lifts over $X$
and its three partners have dimensions $x_s,x_s,tx_s,tx_s$.
Indeed the based action on $X$ is simple at each vertex.
Their signed equation is
\[
  x_s=z_s+\sqrt{1+z_s^2},\qquad
  2z_s=M_s+B_s t,\qquad |M_s|\le2m,\quad |B_s|\le2n,
\]
with congruences to $2m,2n$ modulo two. Put $w_s=\sqrt{1+z_s^2}$.
Both $w_s,w$ change sign under the nontrivial element of $\Gal(K/F)$. Thus
\begin{equation}\label{eq:pairlambda}
     \lambda=w_s/w\in\mathcal O_F,\qquad 0<\lambda\le1 .
\end{equation}
Indeed $x_s$ generates $K$ together with $t$ and
$\lambda^2$ is the relative norm of $E/D$. If $\lambda=1$
then $E$ is $D$ or its conjugate over $F$, so that we can
work in a positive conjugate retaining the given neutral
dimensions.

\subsection{Two differences over the quadratic field}
Set
\[
 h_0=1/N=(1-j/\sqrt{j^2+1})/4,\quad h_1=1/N',
 \quad v=z/w,\quad v'=z'/w'.
\]
For the two characters nontrivial over $F$, the Fourier
coefficients of $p,y$ are
\[
 p_0\pm\iota p_1,\quad y_0\pm\iota y_1,\qquad
 \begin{array}{ll}
 p_0=-h_0 v,&p_1=-h_1 v',\\[2pt]
 y_0=h_0(A+Bt-t^2 z)/w,&
 y_1=h_1(A+Bt'-t'^2 z')/w',
 \end{array}
\]
where $\iota=1$ or $i$ up to sign according to the parity
of $h$. We have used the representative sending $w$ to $w'$.
Here $A,B$ are the averages of the third coefficients $b_i$
on the last two pairs. The neutral coefficients are $1,0,j,j$.
Indeed they can be computed on the positive neutral category.
Three misses the norm of $N$ and is nontrivial on $F$, so the
third indicator is the restriction of the conjugate vacuum
by Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp}. Its dimension is
$N/N'=t^2=1+2jt$. The two cube spaces for $r,s$ each have
dimension $j$, giving the claim. Now the two numerators
are $1,t^2+2(A+Bt)x$ and $x$ goes to $-1/x$ over $F$,
proving the formulas. In particular $A\le m$ by the two
cube spaces, so
\begin{equation}\label{eq:thirdgain}
 |y_0+\rho y_1|\ \ge\ \frac{jn}w
   =\frac{j(v-\rho v')}{2\sqrt{j^2+1}},\qquad
          v\ge\sqrt{1-\rho^2}.
\end{equation}
For $q$ the same difference formulas as for $p$ apply
with $s$ subscripts, allowing independent signs on the
two differences.

We record also a restriction from the remaining characters.
At the base character of conductor $8$ or $5$ we have
$\widehat p=\widehat q=h_0-h_1$, of absolute value
$1/\sqrt8$ or $1/\sqrt5$. No other scalar codegree can
have a nonzero coefficient there. Indeed at eight use
Theorem~\ref{li:fourier}, which gives $8O\le1$ when
$\sqrt8|\widehat q|=1$. At five use the odd part of
Theorem~\ref{li:fourier}, projecting the signed plus vector
onto ordinary minus after $S$ at five. This gives $5O\le1$.
Here $O$ is the squared projection on ordinary minus
induction, already attained by the four Perron rows.
The same bounds hold for a noncommutative ring by retaining
only scalar rows in that projection.

If $\sigma=1$, the remaining characters have $g=-1$ and
$r=\pm1$ or $\pm i$ according as $r^*=r$ or $s$.
Taking $\tau^2=\chi(h')$, the values on $X$ are $\tau u$
with $u^2=1+\tau\chi(P)u$. The number $L=\tau\chi(P)$
is a real integer by self-adjointness of $P X$.
The codegrees $4(1+u^2)$ therefore require
$\sqrt{L^2+4}\in K$, with quadratic field different from
$F$ if $L\ne0$. In particular
\begin{equation}\label{eq:negzero}
  a=b,\quad c=e
   \quad\text{if $K$ is cyclic or if $j=1$ and
             $K=\Q(\sqrt2,\sqrt3)$}.
\end{equation}
For the latter assertion three never divides $L^2+4$.

\subsection{The case \texorpdfstring{$j=2$}{j=2}}
We give the interval details, including the possibility of
half-integral $m,n$. In the biquadratic case the conductors
are $d,5d$, with $5\nmid d$. Except at $d=12$,
Lemma~\ref{lem:third} bounds $|p_1|$ by $.362$ and
$|y_0+\rho y_1|$ by $.362+.139\rho$. Indeed $d\ge8$,
and if $3\mid d$ then $d\ge21$, or $d\ge24$ when even.
Thus the two third bounds are at most $1/2,1/(2\sqrt5)$
respectively. Use weights $(1\pm\rho)/2$ in the order
giving the larger result. Hence $|v'|<.765$.
At $h\ge4$ the lower bound in \eqref{eq:thirdgain}
exceeds $.391$ while the upper bound is below $.383$.

At $d=12$, put $u=h_1|v'|$. By \eqref{eq:jointthird},
\[
 |y_0+\rho y_1|\le\frac32\left(
 \frac{1+\rho}{\sqrt{24}}+\frac{1-\rho}{\sqrt{120}}
       -(1-\rho)\max(h_0v,u)\right).
\]
For $h\ge4$ compare with $(v-\rho u/h_1)/\sqrt5$.
The difference of lower minus upper is minimized in
$u$ at $h_0v$. There the lower bound exceeds $.438$
and the upper is below $.436$, using $\rho<.146$.
Here too $|p_1|<.362$ by the separate estimates.

Thus in either case $h=2$. This gives $w'<1.56$ and
$2n=(z-z')/\sqrt5<2.37$. For use below, put
$M=2m$, $B_*=2n$, $A_*=M+jB_*$ and $l=1+j^2$.
If $w^2$ is proportional over $\Q$ to $\alpha+\beta\sqrt l$,
then
\begin{equation}\label{eq:nearunit}
 (\beta A_*-\alpha B_*)^2
       =(\alpha^2-l\beta^2)B_*^2-4\beta^2 .
\end{equation}
This follows by comparing coefficients in
$4w^2=4+(A_*+B_*\sqrt l)^2$. For $h=2$ we can take
$(\alpha,\beta)=(3,1)$ by the quotient $w/w'$.
Only $(M,B_*)=(1,1)$ works. Then $K=F(\sqrt3)$.
The two differences of coefficients of $P$ are $\pm1$,
so one $|L|=2$, requiring $\sqrt2\in K$, impossible.

In the cyclic case the common conductor $d$ of the two
characters is $15$ or at least $20$. Indeed the factor
at five is quartic and odd. For $d\ge20$ the upper bounds
on $|p_1|$ and on $\|(y_0,y_1)\|$ are both $1/\sqrt{10}$
by Lemma~\ref{lem:third}. If three also divides $d$ then
$d\ge60$ when even, $d\ge45$ when odd. At fifteen the
corresponding bounds are $1/\sqrt{15},\sqrt{3/20}$.
In all cases $|v'|<.669$. For $h\ge5$ we get
$(v-\rho v')/\sqrt5>.417$ whereas
$|y_0+\rho y_1|<.390$. For $h\le3$ we have $|z'|<.901$,
$w'<1.347$ and $2n<3$. By \eqref{eq:negzero} this gives
$n=1,m=0,1$. At $m=0$ the lower bound $2/w>.459$
exceeds $\sqrt{3(1+\rho^2)/20}$, using $\rho=w'/w<.237$.
At $m=1$ the value $|p_1|>.287$ excludes fifteen, and
$2/w>.375$ exceeds $\sqrt{(1+\rho^2)/10}$. This proves
Theorem~\ref{thm:regpair} for $2D2$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:tt}]
The transported complement in Lemma~\ref{lem:ttmove}
would have $n>0$ in the case just excluded.
\end{proof}

\subsection{The case \texorpdfstring{$j=1$}{j=1}}
In the cyclic case the common conductor is sixteen times
an odd number by squaring the characters at two.
If it exceeds sixteen then $\|(y_0,y_1)\|\le\sqrt{3/32}$
even allowing for three. This excludes $h\ge3$, since
$(v-\rho v')/\sqrt8>.327$ and the upper bound is below
$.308$ after multiplying by $\sqrt{1+\rho^2}$.

At sixteen put $C=1/\sqrt8$. By
\cite[Lemma~7.6]{R7}, applied at three to the two
vectors in the proof of Lemma~\ref{lem:third},
\[
    |3a_0+b_0|+3|a_0-b_0|\le4C,\qquad
    a_0=p_0+i p_1,\quad b_0=\pm i(y_0+i y_1).
\]
Apply the estimate separately to the two rotations and
average by convexity. Their Bruhat factors away from
three agree by evenness. At three both rotations act
as the identity on the invariants of the kernel of
reduction modulo three in the trivial diagonal type,
and the proof uses only contraction on the complement. The value $\eta(3)$ of the
character of conductor sixteen is imaginary. Conjugating the second
summand before adding gives
$(3p_0/2-\Re(b_0)/2)^2+y_0^2\le C^2$. Together with
$|b_0|\le C$ this gives $y_0^2+p_0^2\le C^2$.
For $h\ge5$, $\rho<.0122$ and $.0732<|p_0|<.0733$.
The largest possible $|y_0+\rho y_1|$ in the disk cut
by this last strip is
$\sqrt{C^2-p_0^2}+\rho|p_0|<.347$, below the lower
bound $.349$.

For $h=1,3$ we always have $|p_1|\le1/\sqrt8$, so
$|v'|<.829$, $w'<1.79$, and $B_*=(z-z')/\sqrt2$
is at most four or eighteen, respectively. Both $M,B_*$
are even by \eqref{eq:negzero}. Equation~\eqref{eq:nearunit}
now reads as follows. The table retains the pairs before
the test on $p_1$.
\[
 \begin{array}{c|c|c|l}
 h&(\alpha,\beta)&\text{square to test}&(M,B_*)\\\hline
 1&(2,1)&2B_*^2-4&(0,2),(4,2)\\
 3&(10,7)&2B_*^2-196&(4,10),(4,14),(8,14)
 \end{array}
\]
At $h=3$, only $(4,14)$ has conductor sixteen. Indeed
$4w^2$ is respectively $40,72,88$ times
$(2+\sqrt2)t^2$, and $\sqrt{2+\sqrt2}$ generates the
real sixteenth-root field. That pair has
$n/w>.369>\sqrt{(1+\rho^2)/8}$. At $(4,2)$ one has
$|p_1|>.360$. At $(0,2)$ the signed coefficient
$z_s$ can only be $\pm t$ since zero would lose the
quartic field. In a positive conjugate the bound
$\sqrt{1+\rho^2}/4$ is less than $n/w>.382$.

For biquadratic $K$ the conductors are $d_1,8d_0$,
where $d_0\ge3$ is odd square-free and $d_1=d_0$ or
$4d_0$ according to its residue modulo four. Apart from
$d_0=3$ the respective third bounds are at most
$1/\sqrt5,1/\sqrt{20}$ by Lemma~\ref{lem:third}.
Thus $|v'|<.787$ and
$|y_0+\rho y_1|<.3355+.112\rho$. For $h\ge4$ the
lower bound in \eqref{eq:thirdgain} exceeds $.345$.
For $d_0=3$ the separate $p$ bounds give $|v'|<.817$.
Thus for $h=2$ in all cases $w'<1.74$ and $B_*\le8$.
Taking $(\alpha,\beta)=(3,2)$ in \eqref{eq:nearunit}
leaves $B_*^2-16$ a square and gives
\[
 \begin{array}{c|c|c|c}
 (M,B_*)&4w^2/t^2&d_0& |p_0|,\ |p_1|\ \text{to three decimals}\\\hline
 (1,5)&30&15& .072,\ .201\\
 (4,5)&45&5& .073,\ .296\\
 (2,4)&24&3& .072,\ .072
 \end{array}
\]
At fifteen the sum exceeds $\sqrt{2/60}$.
At five the difference is exactly $1/\sqrt{20}$ by
substitution. This saturates the bound at forty (the
sum is larger), so $\widehat q$ must vanish there
by Theorem~\ref{li:fourier}. But the smaller-embedding
difference for $q$ has absolute value at least
$|p_1|$, since $|\lambda'|\ge1$, while the other is at
most $h_0<.074$.

\paragraph{The two conductors twelve and twenty-four.}
We are left with $d_0=3$. If $\lambda\ne1$ in
\eqref{eq:pairlambda} then $|\lambda'|\ge\sqrt2$.
Indeed for a unit this follows from the fundamental
unit and otherwise by the norm. Thus the two differences
$q_0,q_1$ satisfy
\[
    |q_1|\ge h_1/\sqrt2,\qquad |q_0|\le h_0 .
\]
Add the two estimates of Lemma~\ref{lem:thirdjoint}
and apply Cauchy--Schwarz to get
\[
 \frac{8|y_0+\rho y_1|^2}{9(1+\rho^2)}
 \le\frac14-2(p_0^2+p_1^2)
  -\frac{h_1}{\sqrt2}\left(\frac1{\sqrt{12}}+\frac1{\sqrt{24}}\right)
  +h_0\left(\frac1{\sqrt{12}}-\frac1{\sqrt{24}}\right).
\]
For $h\ge4$ use $|p_0|>.073$ to get an upper bound
$.331$ on $|y_0+\rho y_1|$, whereas the lower bound is
above $.344$. At $(M,B_*)=(2,4)$ use
$|p_0|,|p_1|>.072$ to get $.318$, whereas $n/w>.338$.
Hence $\lambda=1$. In a positive conjugate
Lemma~\ref{lem:thirdjoint} gives the upper bound
\[
  \tfrac34\left((1+\rho)/\sqrt{12}+(1-\rho)/\sqrt{24}
                       -2(1-\rho)|p_0|\right)<.30 ,
\]
using $\rho\le t^{-2}$. This finishes the proof of
Theorem~\ref{thm:regpair}.%

\subsection{When the involution fixes exterior objects}
\begin{lemma}\label{lem:pairsregular}
Every complement to a subcategory $\cB$ as in
Theorem~\ref{thm:regpair} is regular.
\end{lemma}
\begin{proof}
Consider first the left action. On the $g$-fixed subspace
of the permutation representation, $r$ satisfies the
irreducible equation $t^2=1+2jt$. Thus $g$ has two or
four orbits. In the two-orbit case its permutation agrees
with that of right multiplication by $g$. Indeed on orbit
sums the two weights have different dimensions by the
calculation at the end of Lemma~\ref{lem:rankfouractions}.
In the exceptional $2D2$ case a minimal $X$ has
$(XX^*)_{\cB}=1+r$, up to exchanging $r,s$. The relative
lift argument of Lemma~\ref{lem:nosmall2d2} applies to
this summand alone. The remaining simple has
$(XX^*)_{\cB}=1$, proving regularity by reciprocity.

If $g$ fixes all four vertices, its pointed associator
is trivial. This leaves only $\mathcal P_6$ by the
indicator calculation in \cite[proof of Lemma~6.1]{R6}
and Lemma~\ref{lem:twodsigns}. On the exterior vertices
the symmetric matrix $R$ of $r$ has $(R-I)^2=2I$.
A vertex with nonzero diagonal in $R-I$ has one neighbor,
which has opposite diagonal by orthogonality. All others
would form cycles of degree two with positive entries,
contradicting the vanishing of every off-diagonal entry of
the square. Thus the action consists of two copies of
$\left(\begin{smallmatrix}0&1\\1&2\end{smallmatrix}\right)$.
The same holds on the right.

If the two matchings agree then the loops agree by
dimensions. On either pair the action by $g$ on the left
is nontrivial as a right module functor. Indeed if it were
trivial, the image of $r$ in the right module dual would
be simple by rigidity, since its square is one plus twice
itself and it has no unit summand by evaluation at the
smaller vertex. This gives the impossible rank-two rule
$z^2=1+2z$ \cite[Theorem~1.1]{R2}. It follows that $b_X(g,g)=-1$
at each smaller vertex $X$. In the description by the
internal end $1+g$ of $X$, a map $gX\to X$ is a right
module transformation precisely when it intertwines the
two actions of this algebra. This is exactly the test
$b_X(g,g)=1$. The same sign holds at the other vertex
$rX$, since $gr=rg$ is simple and the left identification
on $rX$ can be made via $gX$.
By Lemma~\ref{lem:gap}, all exterior triple multiplicities
are even. Now take smaller vertices $X,Y$ in different
pairs. In $(XX^*)Y$ the multiplicity of $Y$ is two
modulo four, whereas in $X(X^*Y)$ it is zero modulo
four, since $(X^*Y)_{\cB}=0$.

If the matchings differ they make a square. From the
commutation of the matrices the positions of the loops
for one matching are constant along the edges of the
other. Thus there is a unique smallest vertex $X=X^*$
and the others are $rX,Xr,rXr$. Their dimensions are
$tu,tu,t^2u$ for $u=d_X$. In the noncommutative algebra
there are two scalar rows at $g=-1$, supported on $\cB$,
and the other two are the dimension row and its conjugate
over $\Q$. In particular $u\in F$. The matrix block has
$r$-eigenvalues $t,t'$ by Galois invariance of its trace.
Evaluate the unit trace on the $t$-idempotent of $\cB$.
With $b$ the matrix codegree this gives
\[
         1/D+1/b=1/N,\qquad b=N+4/u^2,\qquad N=8+4\sqrt2 .
\]
Here $D=N+(1+t^2)^2u^2$ and $u^2\ge2$ by the two lines
in $X^2$. Thus $b=14,15$. At fifteen the norm of
$4/(b-N)$ is $16/17$. At fourteen we have
$u=\sqrt2\,t=2+\sqrt2$. Since $X=X^*$, $gX=X$ and
$rX=sX\not\simeq X$, reciprocity gives $(X^2)_{\cB}=1+g$.
All other constituents of $X^2$ have dimensions
$u,tu$ or $t^2u$. Dividing by $u$ gives
\[
   2\sqrt2=u-2/u=a_0+a_1t+a_2t^2
       \qquad(a_0,a_1,a_2\in\Z_{\ge0}).
\]
As $t=1+\sqrt2$,
the constant coefficient gives $a_0+a_1+3a_2=0$. This
forces $a_0=a_1=a_2=0$, a contradiction.
\end{proof}

\subsection{Two subcategories sharing an involution}
\begin{theorem}\label{thm:pairfinish}
Exactly five ungraded rings in rank eight contain
$\mathcal P_6,S'$ or $2D2$. Three are the products of
these rings with Fibonacci. The other two are given
by two mutually commuting copies of $\mathcal P_6$ or
two of $S'$, respectively, with the lines identified.
\end{theorem}
\begin{proof}
Here and below ungraded means that the universal grading
is trivial. By the preceding results $1,g,X,gX$ span a
rank-four category, with $d_X>1$. \hyperlink{cite.R4}{The rank-four theorem}
gives either a Fibonacci object up to multiplication by
$g$, or a second copy of one of \eqref{eq:three-pairs}.
In the Fibonacci case the exchange of $r,s$ is impossible
by $X^2=1+X$ after the choice of $X$. This gives the three
products.

In the remaining case $X^2=h'+k(X+gX)$, $k=1,2$.
We give a crossing argument to control both the exchange
and the common line. As a bimodule the exterior category
is the regular one with right action twisted by a tensor
autoequivalence $\sigma$. Indeed the left module is
regular by $a\mapsto aX$ (fully faithful by
$(XX^*)_{\cB}=1$). Right multiplication gives the
autoequivalence since it permutes the four simple module
functors by its action at $X$. Multiplication projected
to the exterior is a bimodule functor from the tensor
square of this bimodule, namely the regular module twisted
by $\sigma^2$, to the module twisted by $\sigma$. Its
value at the unit is $Q=k(1+g)$ in regular coordinates.
Its two module structures give coherent isomorphisms
\[
                    b Q\simeq Q\sigma^{-1}(b)
                     \qquad (b\in\cB).
\]
Here we replaced the argument $\sigma^2(a)$ by $b$.
The tensor equation for these isomorphisms is the
bimodule functor equation.

Fix any nonzero inclusion $f\colon r\to r^2$, which
exists by \eqref{eq:three-pairs}. If $\sigma$ exchanges
$r,s$, the crossing at $r$ must exchange the two
isotypic spaces of $Q$. The tensor equation then makes
the crossing at $r^2$ preserve them, contradicting
naturality at $f$.

Thus $\sigma$ fixes both $r$ and $s$. For $h=1,g$
the crossing at $r$ on the $k$ copies of $h$ is
$M_h\otimes c_h$, where $M_h$ is an invertible matrix
on the multiplicity space and
$c_h\colon rh\to h\sigma^{-1}(r)$ is an isomorphism
of simples. By the tensor equation, naturality at $f$
has the form
\[
                      M_h^2\otimes A=M_h\otimes B .
\]
Indeed on the first side one inserts $f$ and crosses
twice, and on the second one crosses once and inserts
$\sigma^{-1}(f)$. The two morphisms $A,B$ are nonzero
since each insertion is a split monomorphism and all
other maps are isomorphisms. Hence $M_h^2$ is
proportional to $M_h$ and $M_h$ is scalar. This works
also when $[r^2:r]=2$.

As $r$ generates, the tensor equation on its powers
and naturality on summands give a separate twisted
crossing on each copy of $1$ and of $g$. On a copy
of $1$ we obtain a monoidal isomorphism
$\lambda\colon\mathrm{Id}_{\cB}\to\sigma^{-1}$.
Composing the crossing $bg\to g\sigma^{-1}(b)$ with
$\mathrm{id}_g\otimes\lambda_b^{-1}$ gives an ordinary
half-braiding. Thus $g$ lifts to $Z(\cB)$. The same
argument applies with the two subcategories exchanged.

Such a lift is impossible in $2D2$. The lift squares
to the unit by trivial universal grading. Its crossings
supply a relative lift of $r$ for $g$, self-dual by
naturality at evaluation, contrary to
Lemmas~\ref{lem:twodsigns} and~\ref{lem:crosssign}.
Of the remaining two rings the line has positive second
sign in $\mathcal P_6$ and negative in $S'$ as above.
Hence the two subcategories have the same ring.
The products are now determined on the basis
$1,g,r,s,X,gX,rX,sX$.

To realize these two possibilities use a model with
central $g$ as in Proposition~\ref{prop:irrregular}.
Take the product with a second copy using the opposite
central self-braiding (complex conjugation suffices).
The diagonal line is a central boson, so take modules
over the sum of this line and the unit. The orbits are
free, giving the eight stated simples and products.
The two rings have different numbers of self-duals.
All five have trivial universal grading by their
generating subcategories.
\end{proof}
\section{Corank two with irrational subcategory dimensions}
\label{sec:sixbase}
\begin{theorem}\label{thm:sixbase}
Suppose a rank-eight category has a rank-six fusion subcategory
with a nonintegral simple dimension. Its Grothendieck ring is
one of the two rings of Theorem~\ref{thm:tt}, or
\[
  \Fib\boxtimes\mathcal A,\qquad
  \mathcal A=\TY(C_3),\ \Rep A_4,\ C_3+3,\ C_3+6 .
\]
All six occur.
\end{theorem}
The appearances of $\Rep A_4$ and of the near-group rings here
concern based rings. Each displayed product contains the
rank-six ring $\Fib\boxtimes\Vec_{C_3}$. Theorem~\ref{thm:tt} supplies the two nonproduct
examples.

\subsection{A divisibility argument for an exterior pair}
Write $\cB$ for the subcategory, $U,V$ for the exterior pair,
$u,ru$ for their dimensions with $r>1$, and $F$ for the
field of the simple dimensions of $\cB$. The initial argument
of Proposition~\ref{prop:irrsix} uses only that action, so
$F=\Q(r)$ is quadratic, the pair is self-dual, and all action
matrices are symmetric. Left and right matrices agree, being
determined over $\Q$ by the dimension equations.
Put
\[
 L=1+r^2,\quad N=\FPdim\cB,\quad
 A=N/L,\quad R=u^2/A,\qquad \cM=\langle U,V\rangle_{\rm add}.
\]
Thus $A$ is the dimension of $(U^2)_{\cB}$, by the regular
matrix in Lemma~\ref{lem:mass}. Let $\cD$ be the right module
dual as there, $\cE$ the image of the left action,
$c=N/\FPdim\cE$. Then
\begin{equation}\label{eq:outside}
 \begin{gathered}
  D=N(1+R),\qquad u-A/u=k+lr,\quad k,l\in\Z_{\ge0},\\
  \frac uA-\frac cu=a+br,\qquad a,b\in\Z_{\ge0}.
 \end{gathered}
\end{equation}
Indeed $k,l$ are the exterior coefficients of $U^2$ and the last
equation is \eqref{eq:avgtrace} at the identity. We may assume
$k+l>0$ by Proposition~\ref{prop:irrsix}. If $U^2$ has no
exterior output then the same is true of all products in $\cM$
by the connected action on $U$.

The image index $c$ is a $d$-number and an algebraic integer.
Indeed $c=\sum_{b\in\Irr\cB} d_b[L_b:1]$, and it is a ratio
of two $d$-numbers. Moreover
\begin{equation}\label{eq:smallalgebra}
 Q=\sum_{b\in\Irr\cB}[L_b:1]b
       \ \subseteq\ (U^2)_{\cB}
\end{equation}
is the restriction of a central object of $\cB$. In fact
$Q$ is the right adjoint at $1$ of the functor to the image.
The projection formulas give the half-braiding (both products
with $b$ identify with the right adjoint at $L_b$).
Evaluation at $U$ gives the inequality in \eqref{eq:smallalgebra},
since evaluation is faithful on module transformations on an
indecomposable module at a generating object. Similarly
$c=1$ is equivalent to invertibility of the bimodule.

If $u\notin F$, \eqref{eq:outside} gives $c=1$ by comparing
constant terms after multiplication by $u$. If $u\in F$,
$R$ is an integral $d$-number. Indeed there is a character with
values $d_b$ on $\cB$ and $-A/u,-rA/u$ outside. To see it,
the normalized regular idempotent of $\cB$ is central, and
cuts out a two-dimensional algebra with basis the idempotent
and its product with $U$. The second row is determined by
orthogonality. Its codegree is $D/R$, so $R$ is a ratio of
$d$-numbers, and $R=D/N-1$ is integral by divisibility
for subcategories \cite[Proposition~8.15]{ENO}.
We have $u\mid A$ in $\mathcal O_F$. In the cases below
$r$ is integral except at $\mathcal{AH}_1$. Even there $u$
divides $A$ in the sense used below, since $A/u$ is the
negative of a character value. At each prime of $F$ write
$i=v(u),j=v(A)$. If $r$ is integral at that prime, then
\begin{equation}\label{eq:ideals}
 0\le 2i-j\le j,\qquad
 v(c)=2i-j\quad(i<j),\qquad v(c)\ge j\quad(i=j).
\end{equation}
This follows by multiplying the last equation in
\eqref{eq:outside} by $u$. In fact $c\mid A$ since the
internal end of $U$ for the $\cE$-action has dimension
$\FPdim\cE/L=A/c$ by the same regular matrix formula.
Finally if $q=\operatorname{Nm}_{F/\Q}(R)$, then
\begin{equation}\label{eq:smallnorm}
            \operatorname{Nm}_{F/\Q}(1+R)\mid(q-1)^2.
\end{equation}
Indeed $1+R$ is a $d$-number and divides $RR'-1$, with
primes denoting conjugation in $F$.

\subsection{The short list of subcategories}
The trace and determinant test of Proposition~\ref{prop:irrsix}
also covers the strictly weakly integral entries.
A simple dimension $a\sqrt n$ with $a$ a positive integer
and $n>1$ squarefree would force the symmetric nonnegative
action matrix to have trace zero. Its diagonal would vanish,
so its integral off-diagonal entry would have square $a^2n$,
which is impossible. Thus we may
use the irrational list of that proof. The exclusions through
$(4,155)$ and the two near-group cases there apply without a
grading. So does Lemma~\ref{lem:twodihedral} at $(3,218)$.
After Theorem~\ref{thm:tt} we are left with
\[
       (1,15),\ (6,1764),\ (6,1712),\ (2,98),\
       (1,37),\ (1,11).
\]
At the first four entries $c>1$, by Lemmas~\ref{lem:hithree}
and~\ref{lem:vacuum} and Proposition~\ref{prop:1712}.
Hence $u\in F$ there.

\paragraph{Haagerup.}
A nonline of dimension $d=(3+\sqrt{13})/2$ has diagonal
entries zero and three with off-diagonal one, by determinant
$-1$. Thus $(U^2)_{\cB}$ is the sum of the lines. The ones
in $Q$ form a subgroup, so $c=3$. All three nonlines then
have identical image, simple since their product with the
dual has just the unit among lines. This would give a
rank-two fusion category with multiplicity three, impossible
by \cite{ostrik2}.

\paragraph{Asaeda--Haagerup.}
Write $t=(3+\sqrt{17})/2$. The basis dimensions are
$1,t,t+2,t+1,3t+1,2t+1$. The $t$ matrix has diagonals
$1,2$ and off-diagonal two by its determinant. Hence
$r=(t-1)/2$ and $A=16+24t$. The prime two splits, and
the valuations of $A$ are three and five since
$\operatorname{Nm}(2+3t)=4$ and $2+3t$ is prime to one
of the two primes. The $d$-number $R$ therefore has equal
odd valuations, one or three, by $u\mid A$.
At the prime where $t$ is odd, $A$ has valuation three
and $r$ is integral. By \eqref{eq:ideals} and $c\mid A$,
$c$ has these same equal valuations. Its ideal is thus
$(2)$ or $(8)$. Being totally positive, $c$ is two or eight
times an even power of $4+\sqrt{17}$, the fundamental unit
of norm $-1$ (the first positive solution of
$x^2-17y^2=\pm4$ with $y>0$ is $(8,2)$).
But $1<c\le A<102$ leaves only two and eight. Neither
is possible by \eqref{eq:smallalgebra}, since all nonunit
dimensions have strictly positive coefficient on $t$.

\paragraph{The relative Fibonacci center.}
Use the notation of Proposition~\ref{prop:1712}. Here
$r=\phi$, $A=4\phi^2(2+\phi)$ and
$(U^2)_{\cB}=1+Y+C+3X$ by the first diagonal entries.
By \eqref{eq:ideals} and total positivity,
\[
 R=2^j\sqrt5\,\phi^{2i+1},\qquad j=0,2,\quad i\in\Z .
\]
At $j=0$ put $q=5$ and at $j=2$ put $q=80$.
Apply \eqref{eq:smallnorm} to $1+q+\Tr(R)$.
For $j=0$ the possible odd exponents at $R>1$ start at $-1,1,3,5$ and the
traces there are $5,5,10,25$. Thus only exponent three
works. For $j=2$ the divisor must be at least $81$,
so must be $79^2$, forcing $\Tr R=6160$. But the positive
traces in increasing order are $20,40,100,260,680,1780,4660,12200$
up to this bound. These follow by the recursion with
coefficients $3,-1$.
Consequently $R=3+4\phi$ and $u=2R$. The possible objects
$Q$ have dimension of norm five by \eqref{eq:ideals}.
In $1+Y+C+3X$ this gives $1+Y$ or $1+Y+C$ by taking norms.
The first fails the last equation of \eqref{eq:outside},
since $(R-c)/u=1/(2\phi)$. In the second case $Y+C$ must
be the restriction of a central object, by removing the
unit of $Q$. The combined vector $Y+C$ is impossible for a simple by
\eqref{eq:1712gal}, since the transformed entries at $Y,C,X$
are $1,-2,-3$ before the common sign. Thus $Q$ splits in the
center as $1+pq+Z$ with $FZ=C$, by the full faithfulness
on the Fibonacci product proved there. Both $pZ,qZ$ are
simple since both restrict to $X$. Neither $p$ nor $q$
therefore occurs as a factor of $Z$ in the M\"uger
decomposition of that proof. Thus $pqZ$ is simple and
admits no map to $Q$. This is impossible for the canonical
algebra structure on $Q$. Its product is central by the
two projection formulas and the adjunction, and its
pairing at the unit is nondegenerate. Indeed on $b,b^*$
the pairing is the composition pairing between the unit
summands of $L_b,L_{b^*}$ under rigidity. Associating
$(pq)(pq)Z$ through the first two factors gives a nonzero
map via the unit, whereas the last two give zero.

\subsection{The dual even part of \texorpdfstring{$3^{C_4}$}{3 to the C4}}
Use $1,g,B,C,X,Y$ with dimensions
$1,1,\phi^3,\phi^3,2\phi,2\phi^2$ as in $(2,98)$ of
\cite{R6}. The dimension $\phi^3$ has matrix with diagonals
$1,3$ and off-diagonal two, since $\phi^3-1$ also occurs.
Thus
\[
   r=\phi,\qquad (U^2)_{\cB}=1+g+B+C+2Y,\qquad A=8\phi^2.
\]
As two is inert, $u=2^j\phi^i$ with $j=2,3$ by
\eqref{eq:ideals}. Write $R=2^{2j-3}\phi^{2i-2}$.
At $j=2$ the norm of $1+R$ divides nine, forcing $i=1$.
At $j=3$ it divides $63^2$. The norms in increasing
$|i-1|$ start at $81,89,121,209,441,1049,2641$ and then
exceed $63^2$. Thus $i=1,5$ since $R>1$.
For $i=1,j=3$, $u=8\phi$ and $u-A/u=7\phi$.
The last equation of \eqref{eq:outside} gives $c\le8$,
and $c$ is eight times a totally positive unit by
\eqref{eq:ideals}. Thus $c=8$ since $8/\phi^2$ is possible
numerically only if it is a sum in \eqref{eq:smallalgebra}.
In fact any negative exponent of $\phi^2$ gives negative
$\phi$-coefficient. Dimension eight cannot be such a sum
either, since the only rational basis dimensions are those
of the two lines.

\paragraph{The index-two image.}
At $j=2$ we have $R=2$, hence $1<c\le2$ and $Q=1+g$.
The image $\cE$ has six simples of dimensions
$1,\phi,\phi,\phi^2,\phi^2,\phi^3$. Indeed $B,C$ give one
simple and each of $X,Y$ gives two distinct summands,
by the inner products $[bQ:b']$ of the images. The two
summands have equal dimension. To see this directly,
identify the image with modules for the adjoint algebra
$Q$ by the tensor functor and its right adjoint
\cite[Chapter~7]{EGNO}. The algebra sign change exchanges
the two summands and preserves their underlying dimensions.
Thus the ring is $T$ by \cite{R6}.

A subcategory of index two gives a grading of order two.
Indeed the mass of each right component outside is at least
the subcategory dimension by the regular matrix formula
and $(PP^*)_{\cE}\subseteq PP^*$. Equality forces every
$P^*P$ into the subcategory, and the single exterior component
is self-dual. In particular $\cD$ has odd component $\mathcal O$
invertible over $\cE$. For a simple $W$ in it,
Lemma~\ref{lem:mass} gives
\[
        [L_U:W]+\phi[L_V:W]=(u/A)d_W=d_W/(2\phi).
\]
Thus $2\mid d_W$ in $\Z[\phi]$. Also, the action on
$\cM$ with dimension vector $(1,\phi)$ puts $d_W$ in
$\Z_{\ge0}+\Z_{\ge0}\phi$, so $d_W\ge2$.
The Fibonacci pairs in $\mathcal O$ have minima whose
squared dimensions sum to $4\phi^2$. The only possibility
is one pair of minimum $2\phi$. Indeed the only smaller
minimum is two, and the sum is not a multiple of four.

As a right $\cE$-module $\mathcal O$ must therefore be
equivalent to $\cM$ with its left action reversed. Both
are indecomposable by the Fibonacci action, and uniqueness
was recalled in Lemma~\ref{lem:ttmove}. Thus
$\mathcal O\boxtimes_{\cE}\cM$ has rank six by the rank-two
dual in that lemma. On the other hand the left action of
$\cD$ on $\cM$ gives an equivalence
$\mathcal O\boxtimes_{\cE}\cM\to\cM$. Indeed its double
application is the equivalence afforded by
$\mathcal O\boxtimes_{\cE}\mathcal O\simeq\cE$, and
tensoring by $\mathcal O$ is invertible. This contradiction
excludes $j=2$.

\paragraph{Descent at the last value.}
We give a descent observation that will also be used below.
If $u\in F$, take a conjugate positive on $\cB$
and choose positive-dimensional lifts of $U,V$ in the
sphericalization. The signed $\cB$ matrices on the pair
coincide with the ordinary ones. Indeed they are bounded
entrywise in absolute value by the ordinary matrices, and
the positive signed dimension vector is an eigenvector
with eigenvalues $d_b$. Sum the matrices with weights
$d_b$ and contract against the positive Perron vector of
the ordinary sum to get equality in every entry.
Consequently the signed dimensions are $u_s,\phi u_s$
in the present case. They belong to $F$ by
Proposition~\ref{li:fields}. Here the universal grading is
trivial since $\cB$ is adjoint and $k+l>0$.
The signed relation is
\[
 u_s-A/u_s=k_s+l_s\phi,\qquad
 |k_s|\le k,\quad |l_s|\le l,\quad (k_s,l_s)\equiv(k,l)\pmod2 .
\]
All lifts over the $\cB$-part of $U^2$ are positive by
reciprocity. We have $u_s\mid A$, and $1+u_s^2/A$ is a
$d$-number by the same property for $E$. Moreover
$(1+u_s^2/A)/(1+R)=E/D$ is integral.

At $i=5,j=3$ we have $(k,l)=(27,38)$.
Taking the valuation at two in this last quotient forces
$u_s=2^{j_s}\phi^{i_s}$ with $j_s=2,3$.
The norm calculation just made, together with integrality
of $E/D$, forces $j_s=3$ and $|i_s-1|=4$.
At $i_s=-3$ we get $k_s+l_s\phi=-27+11\phi$, impossible
modulo two. Thus $E=D$ and we have a positive conjugate.
Every second indicator is one. For the line use its fixed
point, and for $B,C,X,Y$ use odd multiplicity in $B^2$.
The multiplicities at $U,V$ in their own squares are
$27,103$, the latter by $XU=2V$ and associativity
(or by the dimension equations). Apply
\cite[Lemma~3.6]{R7}.
Now the character with exterior values
$-\phi^{-3},-\phi^{-2}$ has odd codegree $f=21(2+\phi)$.
Its value on the indicator class must be $f/f'=\phi^2$
by Proposition~\ref{li:rotation}, whereas
\[
    2+2\phi^3+2\phi+2\phi^2-\phi^{-3}-\phi^{-2}>\phi^2 .
\]
This completes the exclusion of $(2,98)$.%

\subsection{The products with Fibonacci}
The last two subcategories have ring $\Fib\boxtimes\mathcal I$
with $\mathcal I=\Rep S_3,\Vec_{C_3}$ respectively.
Write $f$ for the Fibonacci simple. The actions are the
matrices $P$ for $f$ and dimension scalars for $\mathcal I$,
so $r=\phi$ and $A=\dim\mathcal I=6,3$ respectively.
In particular
\[
       fU=V,\quad fV=U+V,\quad
       U^2=\sum_{i\in\Irr\mathcal I}d_i i+(k+lf)U .
\]
We use $\mathcal I$ for the integral subcategory as well.

First suppose $u\in F$. The squarefree integer $A$ is a
product of inert primes. By $u\mid A$ and $u^2/A$ integral,
$u=A\phi^i$. Thus $R=A\phi^{2i}$ and $c$ has the same
ideal as $A$. As $Q$ lies in the integral subcategory,
$c=A$. At $A=3$ the norms of $1+R$ in increasing $|i|$
start at $16,19,31,64,151$ and must divide $64$.
At $A=6$ they start at $49,55,79,145,319,775,1969$
and must divide $35^2$. Taking $R>1$ leaves $i=0$ or
$(A,i)=(3,3)$. At $i=0$ the subring on $\mathcal I,U$
is integral of rank four. Only $A=3$ is possible, giving
$\Rep A_4$ by \cite[Table~1]{R4}. Its product with Fibonacci
follows from the displayed relations.

\paragraph{The value $u=3\phi^3$.}
Here $k=6,l=4$. We have a positive conjugate by the descent
just used. Indeed $\cB$ is inside the adjoint subcategory
since the lines occur in $U^2$ and $f$ occurs in $f^2$.
The signed root $u_s$ divides three and must be divisible
by three by integrality of $E/D$. Thus the same norm list
and this integrality leave $u_s=3\phi^{\pm3}$.
The negative exponent gives $k_s=-10$, too large in absolute
value.

Write $G=1+g+g^2$ for the line sum. Besides the Perron
character and its conjugate we have the pair over dimension
on $\cB$ with respective $U$-values $v=-\phi^{-3}$ and
$v'$. Write $H,H'$ for their induction labels. Their codegrees
are $h=8\phi^{-2}(2+\phi)$ and $h'$. Hence
\[
                 d_H=3\phi^6,\qquad d_{H'}=3\phi^4 .
\]
Each restriction contains the unit once. Comparing the
constant term in $\Z[\phi]$ modulo three, both contain
three lines counted with multiplicity. Indeed the two
nonidentity lines have total multiplicity only four in
$FI(1)$, since each fixes exactly two simples. The two
restrictions are self-dual, so each contains $G$.
Write the numbers of $U,V$ in them as $a,b$ and $a',b'$.
Counting constant and $\phi$-coefficients gives
\[
          a+2b=4,\quad a'+2b'=1,\qquad
     [FH:fG]=3b,\quad [FH':fG]=3
\]
where the brackets against a sum denote the sum of the
multiplicities. There are just six copies in total over
$fG$ in $FI(1)$, by the three regular traces $4,1,1$.
The conjugate vacuum contributes at least one. Indeed the
projection of its restriction to $\cB$ is $1+f$ by
\cite[(2.4)]{R7} and restriction of the trace to $\cB$.
For detail, the two rows over each fixed dimension row on
$\cB$ have reciprocal sum $1/N$ or $1/N'$. In computing the
coefficient of $b\in\cB$ in the translated vacuum, their
contribution is therefore $d_b/N'$ or $d_b'/N$, just as for
the translated vacuum of $\cB$. The other rows are unchanged
from $\cB$, and the assertion follows also from its dimension
$N/N'=\phi^2$ and \cite[Lemma~3.8]{R7}.
Thus $b=0$ and $FH=G+4U$.
On the normalized difference of $H,H'$ the diagonal of $S$
is
\[
    \frac{3-4\phi^{-3}}{h}
       -\frac{3-4(\phi')^{-3}}{h'}=-\frac9{8\sqrt5}.
\]
Here the conjugate entry follows by Galois symmetry of
the induction labels. This violates Lemma~\ref{li:projection}
at conductor five.

\paragraph{The invertible bimodule.}
Suppose $u\notin F$. The image index is one. The integral
subcategory has a fiber functor by acting on $U$.
The module dual of this one-point action embeds in $\cD$.
Indeed $(U^2)_{\cB}$ lies in $\mathcal I$, so take
bimodules for the same algebra in $\mathcal I$ and in
$\cB$. At dimension six this dual is pointed with six
simples. For example, reconstruct the semisimple Hopf
algebra and use the dimension-$pq$ theorem \cite{EGO}
on it and its dual. The original representation ring
is that of $S_3$. This is impossible since $\cD$ is
equivalent to $\cB$. We have reduced to $\mathcal I$
pointed on $C_3$.

The commutation bicharacter of the lines at $U$ or $V$
is nondegenerate. Indeed $L_g$ is a nonidentity simple
module functor. Restricted to the right Fibonacci action
it is isomorphic to the identity since this module is
regular with generator $U$ and $gU=U$. Its constraint at
the generator of the line group, after this identification,
is scalar on each of $U,V$, given by the corresponding
mixed commutation scalar up to inversion. Those scalars
agree, by transporting through $f$ using $gf\simeq fg$
and the module equations. More explicitly, the constraint
is a transformation for the Fibonacci action between the
two functors of right translation by $g$, twisted by
conjugation on that action. Hence the scalar on $U$
determines it on $Uf$. A trivial bicharacter would give
the identity on the two generating actions, a contradiction.
Thus $k=3a,l=3b$ with $a,b\ge0$, by Lemma~\ref{lem:gap},
also following directly from \eqref{eq:outside} at $c=1$.

We finish by bounding the trace on the $U$-cube. The proof
uses the cyclic action on the three possible cuts.
\begin{lemma}\label{lem:thirdcuts}
Let a simple $P$ be fixed on both sides by a line of
order three and have nontrivial mixed bicharacter for
this line. Then $b_P$ in Lemma~\ref{lem:third} satisfies
\[
                   b_P\le\tfrac12[P^3:1].
\]
\end{lemma}
\begin{proof}
Use either lift of $P$ and the positive lift of the line
in the sphericalization. In the corresponding threefold
invariant space put an insertion $A$ of the line at the
first cut, normalized by a scalar so $A^3=1$. This is
possible since composing the three identifications at
either end of the cut is scalar. Write $B,C$ for the two
rotates by the order-three rotation $R_0$. As in
Lemma~\ref{lem:gap}, $AB=\omega BA$ for a primitive cube
root $\omega$, from the two stabilizer actions at their
common leg. In particular rotation gives $BC=\omega CB$
and $CA=\omega AC$. In pivotal notation one may draw
the three outputs around a disc. Rotation carries the
insertion to the adjacent gap with the same identifications
by naturality of the pivotal structure.

Consequently $ABC$ is central in these operators and
commutes with rotation. On each of its eigenspaces
$A,B$ generate the full matrix algebra of order three,
acting with some multiplicity, since $A$ has three
eigenspaces cyclically permuted by $B$. Here $C$ is
a scalar times $B^{-1}A^{-1}$. Conjugation by rotation
acts on this matrix algebra by an inner automorphism,
permuting the nine monomials $A^iB^j$ up to scalars via
$(i,j)\mapsto(-j,i-j)$. Only three exponent pairs are
fixed. Choose the implementing $3$ by $3$ matrix $J_0$
with $J_0^3=1$. The trace of conjugation is
$|\tr J_0|^2\le3$. The rotation on the eigenspace is the
tensor product of $J_0$ and an order-dividing-three matrix
on the multiplicity space. On each three-dimensional
copy the trace is a sum of three cube roots of modulus
at most $\sqrt3$. Its real part is at most $3/2$.
Summing and using both lifts proves the inequality.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sixbase}]
Put $\delta=a+b\phi$. If $b=0$ the subcategory on the
lines and $U$ is near-group. The rank-four result
\cite[\S4.1]{R4} gives $k=3,6$ (or zero in the graded case),
and the product follows as before. Assume $b>0$.
The dimension field is quartic by Proposition~\ref{li:fields}.
The universal grading is trivial by the two generators
$f,U$ and the products above.

For the threefold indicator the contribution of $\cB$ to
the numerator of $y$ is $3(1+\phi)=3\phi^2$.
Indeed this subcategory is a tensor product.
The pointed associator is trivializable by the action on
$U$, and conjugation by a line on Fibonacci is isomorphic
to the identity in a unique monoidal way. For the latter
assertion a normalized tensorator on the identity has
scalars $a_0,b_0$ on the two outputs of $f^2$.
In the associator at $f^3\to f$ the unit channel mixes
with the other channel by rigidity, so $a_0=b_0^2$.
Rescaling $f$ removes both scalars, with no nontrivial
monoidal automorphism left. Thus the commuting constraints
with the lines are coherent by uniqueness, giving the
product. The third indicator of $f$ is one, for example
by Proposition~\ref{li:rotation} at three in Fibonacci.
The two exterior contributions will be denoted by
$B_0=b_U$, $B_1=b_V$, so $B_0\le 3a/2$.

The quadratic equation for $u$ gives
\[
  \alpha=4+3\delta^2,\qquad u=(3\delta+\sqrt{3\alpha})/2,
       \qquad \operatorname{Nm}_{K/F}(D/N)=\alpha .
\]
Thus $\alpha$ is a $d$-number. The prime above five does
not divide it, since $-3$ is nonsquare there. So its
ideal in $F$ is generated by a rational integer and
$\alpha=e\phi^{2h}$ with $e$ a positive integer.
As $\delta>|\delta'|$ we have $h>0$. Since $\alpha=1$
modulo three and $\phi$ has order eight in $\F_9^\times$,
$h$ is even. Hence $K=F(\sqrt{3e})$ and the two characters
nontrivial over $F$ have conductors $d,5d$, with $3\mid d$
and $d\ge12$ (three and five are prime to $e$).
Write
\[
  w=\sqrt{3e}\phi^h,\qquad w'=\sqrt{3e}\phi^{-h},
      \qquad \rho=w'/w\le\phi^{-4}<.146 .
\]
As in the calculation of \eqref{eq:thirdgain}, the Fourier
coefficients in the order $d,5d$ are $p_0\pm p_1$ and
$y_0\pm y_1$, with
\[
 p_0=-\frac{\delta}{Lw},\qquad
 y_0=\frac{2(B_0+B_1\phi)-3\phi^2\delta}{Lw},
\]
and $p_1,y_1$ obtained by conjugating $F$ and fixing
$\sqrt{3e}$. In particular
\[
     wy_0+w'y_1=2B_0-3(a+b)\le-3b .
\]
The quantity $q=3\delta/w$ satisfies
$q\ge\sqrt{1-\rho^2}>.989$ since $w^2=12+9\delta^2$
and $w'^2\ge12$. Hence
\[
      |y_0+\rho y_1|\ \ge\ \frac{3b}w
                    \ \ge\ \frac{q-\rho}{\sqrt5}>.376.
\]
On the other hand take the weighted sum of the two
inequalities \eqref{eq:jointthird}, with weights
$(1+\rho)/2,(1-\rho)/2$. The weighted $p$ contribution
is at least $(1-\rho)|p_0|$. It follows that
\[
  |y_0+\rho y_1|
   \le \frac32\left(\frac{1+\rho}{\sqrt{24}}+
              \frac{1-\rho}{\sqrt{120}}
            - \frac{(1-\rho)q}{3(2+\phi)}\right)<.352 .
\]
This last contradiction completes the proof.
\end{proof}
\section{A nonintegral subcategory of rank five}
\label{sec:fivebase}
\begin{theorem}\label{thm:fivebase}
If a fusion category of rank eight has a rank-five
subcategory with a nonintegral simple dimension, its ring
is the charge-conjugation extension of
Proposition~\ref{prop:irrfive}.
\end{theorem}
Throughout this section $\cB$ is the given subcategory and
$\cM$ is the exterior triple. It is indecomposable on either
side since a singleton would force integral dimensions.
The left action is multiplicity free. Indeed the dimension
character occurs once by positivity of the regular matrix,
along with its conjugates, leaving at most one position.
The right and left actions coincide. On the dimension
embeddings they agree by the common dimension vector. On
its remaining orthogonal complement, if present, the one
left character is rational and hence self-dual. Reversing
via duality gives the same right character.
In particular the regular idempotent of $\cB$ is central
and cuts out a two-dimensional algebra as before. Thus
$R=(D-N)/N$ is an integral $d$-number, where $N=\FPdim\cB$.
We continue to write $c$ for the image index of the left
action on the right module, and $Q$ for the central algebra
of \eqref{eq:smallalgebra}, using any exterior simple there.

\subsection{The three-vertex actions}
Use the products of \cite[Table~1 and \S\S9--10, 13]{R5}.
The degree-five row at level nine and the equivariantization
of $C_3+6$ are excluded as in Proposition~\ref{prop:irrfive}
and Lemma~\ref{lem:twodihedral}. The latter proof only used
multiplicity freeness of the action and the category of
modules over $1+g$ in the exterior.

In the two strictly weakly integral cases write $g,Z,X,gX$
for the nonunits of dimensions $1,2,\sqrt3,\sqrt3$.
If $g$ acts trivially, $Z$ has eigenvalues $2,2,-1$.
This is impossible by the two-by-two argument of
Lemma~\ref{lem:twodihedral}. Otherwise on the negative line
$X$ has square $1$ or $-1$ according to its duality.
Only the first is rational. Then the matrix of $X$ is
symmetric with eigenvalues $\sqrt3,-\sqrt3,1$ by the
nonnegative trace. There is a single loop and three simple
edges by the squared norm seven. The determinant is one
instead of $-3$.

In $\mathcal P_8$ take a simple of dimension $\phi^2$.
The unique rational character has value $-1$ on it. Indeed
when the line is negative its value satisfies $t^2=1+t$,
and when positive the other possibilities are the two
dimension embeddings. Thus the symmetric action has trace
two, squared norm eight and determinant $-1$. With one
diagonal entry two we get a path and determinant zero or
$-2$. With two loops we get a triangle with two identical
rows. This also explains the rank-five module exclusion
at level eight directly.

The cyclic near-group is excluded by the first part of
Lemma~\ref{lem:nofour}. The Klein near-group and
$\mathcal U$ remain.

\subsection{The Klein near-group}
Use the action in Lemma~\ref{lem:nofour}. Write $P,U,V$
for the singleton and the pair, of dimensions $\sqrt2 u,u,u$,
and $h$ for the nonidentity line fixing all three. Then
\[
 (UU^*)_{\cB}=1+h+X,\qquad
 A=4+2\sqrt2,\qquad R=u^2/A,
 \qquad u^2=A+(m+n\sqrt2)u
\]
with $m,n$ the total pair and singleton coefficients of
$UU^*$. If $c=1$, the final argument of
Lemma~\ref{lem:nofour} gives a contradiction. It used only
invertibility of the bimodule. Hence $c>1$. By
Lemma~\ref{lem:mass}, $(R-c)/u$ is a nonnegative integral
combination of $1,\sqrt2$, so $u\in F=\Q(\sqrt2)$.

The valuations of \eqref{eq:ideals} apply at the prime of
$\sqrt2$, where $A$ has valuation three. Indeed $u\mid A$
by the displayed equation and $c\mid A$ by the regular
matrix of the image on the triple. The valuation of $c$
must be one or three. The dimensions of subobjects in
$1+h+X$ containing the unit are $1,2,3+2\sqrt2,A$.
Thus $c=A$ and $u=A\epsilon^i$ with $\epsilon=1+\sqrt2$.
Now $R=A\epsilon^{2i}$ has norm eight. The norm of $1+R$
divides $49$ and is $9+\Tr R$, with traces beginning at
$8,40,232$ as $|2i+1|$ increases. We get $i=1$ since
$R\ge c$. Consequently $m=9,n=5$.

In particular $U,V$ are self-dual, since $UU^*$ would
otherwise have equal coefficients on them. Take a conjugate
positive on $\cB$. The signed actions agree with the ordinary
ones by the argument in Section~\ref{sec:sixbase}. The
grading is trivial by the constituents of $XX^*$ and the
presence of both $P$ and a pair member in $U^2$.
Thus the signed dimensions are $\sqrt2 u_s,u_s,u_s$
with $u_s\in F$. Write $R_s=u_s^2/A$. As above, $u_s\mid A$,
$R_s$ is integral by $E/D$ integral and $1+R_s$ is a
$d$-number. At valuation one for $R_s$ its norm is two,
impossible by \eqref{eq:smallnorm} since both embeddings
are positive. At valuation three the norm calculation
leaves $u_s=A\epsilon$ or $A\epsilon^{-2}$.
The latter gives $u_s-A/u_s=1-4\sqrt2$, contradicting
$n=5$ modulo two. Hence the category has a positive conjugate.

Let $t$ be the difference of the $U,V$ coefficients in
$U^2$. It is odd and $|t|\le9$. Take the character of the
line group with kernel $\langle h\rangle$. It extends to
two rows taking $X,P$ to zero, $U,V$ to $z,-z$ with
$z^2=2+tz$. Indeed the line idempotent has rank two, with
exterior part spanned by $U-V$. Their codegrees $4+2z^2$
belong to $F$, so $t^2+8$ is a square or twice a square.
Oddness and factorization force $|t|=1$. The codegrees
six and twelve do not divide $D$ since its norm has only
the primes two and seven. This is a contradiction.

\subsection{The cubic action}
Use $1,A,B,X,X^*$ and $M_X$ of
Proposition~\ref{prop:irrfive}. Put
\[
  r=1+2\cos(2\pi/7),\quad s=r/(r-1),\quad
  F=\Q(r),\quad \kappa=2+s,\qquad N=7r^2 .
\]
The exterior vertices $U,V,W$ are self-dual of dimensions
$u,ru,su$. We use the identities
\[
 r^2=1+r+s,\quad s^2=1+r,\quad rs=r+s,\quad
             N=\kappa(1+r^2+s^2).
\]
The dual matrices and near products are thus fixed.
In particular $(U^2)_{\cB}=1+A$ of dimension $\kappa$,
and $R=u^2/\kappa$.

\begin{lemma}\label{lem:AA}
The exterior bimodule is invertible.
\end{lemma}
\begin{proof}
Otherwise the central algebra of \eqref{eq:smallalgebra}
is $1+Z$ with $Z$ restricting to $A$. Its algebra product
is commutative for the central braiding by the projection
formulas. Work in a positive conjugate of $\cB$.
Since $A^2=1+A+B$, the multiplication to $1$ is nonzero
by the unit pairing. The product to $Z$ is also nonzero.
Otherwise on $Z^3\to Z$ associativity identifies the two
contractions through the unit. This forces $Z$ invertible,
since under the rigidity isomorphism with endomorphisms of
$Z^2$ one contraction gives the identity up to scalar and
the other has image the unit.
Consequently the braiding on $Z^2$ acts as one on $1,Z$,
and balancing gives $\theta_Z=1$. The third summand restricts
to $B$ and has a scalar braiding eigenvalue $\xi$ of
modulus one. Closing the crossing now gives
\[
       d_A=\theta_Z d_A=\tr(c_{Z,Z})=1+d_A+\xi d_B ,
\]
impossible since $d_B>1$.
\end{proof}

If the exterior square lies inside $\cB$, we have exactly
Proposition~\ref{prop:irrfive}, by connectedness. Suppose
otherwise. By Lemma~\ref{lem:mass},
\begin{equation}\label{eq:cubext}
 u^2=\kappa+\kappa\delta u,\qquad
 \delta=a+br+cs,\qquad a,b,c\in\Z_{\ge0},\quad\delta>0 ,
\end{equation}
where from now on $c$ is a coefficient.
In fact $u\notin F$. At the unique prime above seven,
$\kappa$ has valuation one since its norm is seven, so
the equation is Eisenstein. The grading is trivial by
adjointness of $\cB$ and the exterior product.
Thus $K=F(u)$ is cyclic of degree six and
\[
 \Delta=4+\kappa\delta^2,\quad K=F(\sqrt{\kappa\Delta}),
 \quad \Delta=\operatorname{Nm}_{K/F}(D/N).
\]
In particular $\Delta$ is a $d$-number. It is prime to
seven, and prime to three because $-\kappa$ has nonsquare
norm $-7$ modulo three, which is inert in $F$.
All prime ideals above any rational prime have equal
valuation, and the only ramified prime of $F$ is seven.
Thus $(\Delta)=(n)$ for a positive integer $n$ prime
to $21$. The quadratic subfield is $\Q(\sqrt{7n})$ by
taking the norm of the radicand and using the odd degree
of $F$. Its conductor $d$ is divisible by seven, hence is
also the conductor of both sextic characters. In particular
$d\ge28$ and if $d$ is odd then $d\ge77$. In the latter
case the squarefree factor multiplying seven must be three
modulo four and prime to $21$.

Here and below use the three real embeddings of $F$ in the
order of exponents $1,2,4$ on the seventh root. For reference
the following table gives their values, within $.000001$.
Write $p_i=1/N_i$.
\[
 \begin{array}{c|rrrr}
 i&r_i&s_i&\kappa_i&p_i\\\hline
 0&2.246980&1.801938&3.801938&.028295\\
 1& .554958&-1.246980&.753020&.463854\\
 2&-.801938& .445042&2.445042&.222137
 \end{array}
\]
For rational bounds one can bracket the three roots of
$r^3-2r^2-r+1$ by the displayed values plus or minus
$.0000006$, using $s=r^2-r-1$ or its cubic and
$p=(1/r)^2/7$.%

\subsection{Descent over the real seventh-root field}
\begin{lemma}\label{lem:pu3descent}
A categorification in \eqref{eq:cubext} has a positive conjugate.
\end{lemma}
\begin{proof}
Take the conjugate positive on $\cB$ and positive lifts
on the exterior triple. By the argument of
Section~\ref{sec:sixbase}, their signed dimensions are
$u_s,r u_s,s u_s$ with the same neutral action matrices.
By Proposition~\ref{li:fields} they generate $K$.
Let $x_s$ be the signed exterior contribution to $U^2$
divided by $u_s$, so
\[
   u_s^2=\kappa+x_s u_s,\quad x_s\in\Z[r],\qquad
   \Delta_s=4+x_s^2/\kappa=\operatorname{Nm}_{K/F}(E/N).
\]
The coefficientwise bound on the signed square gives
$|x_s|\le\kappa\delta$. Moreover
\[
     \lambda=\sqrt{\Delta_s/\Delta}\in\mathcal O_F,\qquad
     0<\lambda_0\le1 .
\]
Indeed both radicands $\kappa\Delta_s,\kappa\Delta$ give
the same quadratic extension and $E/D$ is integral.
It follows also that $\kappa\mid x_s$, since $\Delta_s$
is integral and $\kappa$ generates a prime ideal. Thus
$\lambda^2\equiv1\bmod\kappa$.

We bound the other two conjugates of $\lambda$ by a
second-rotation calculation. Let
\[
       t_i=\sqrt{1-4/\Delta_{s,i}},\qquad
       b_i=\epsilon_0+\epsilon_1 r_i+\epsilon_2 s_i,\qquad
       H_i=2r_i^2-r_i ,
\]
where the $\epsilon_j$ are the three exterior second signs.
The neutral contribution to the signed indicator numerator
is $1+d_A+d_B=2r^2-r$. Indeed $A,B$ have positive sign by
the odd multiplicities in $A^2$ and $X,X^*$ are exchanged.
For every $i$ we have
\begin{equation}\label{eq:pu3sign}
 p_i\left(t_i+
   \left| H_i t_i\ \pm\ \sqrt{\kappa_i}\, b_i
                    \sqrt{1-t_i^2}\right|\right)\le2/\sqrt d .
\end{equation}
Only existence of a choice of sign is asserted.
To see this, take differences within the three pairs over
$F$ of the signed reciprocals $1/E$ and of the signed
indicator numerator divided by $E$. The two absolute values
are $p_i t_i$ and the second summand on the left, by the
quadratic formula. Their three-point Fourier transforms,
using representatives fixing the quadratic subfield, are
the coefficients $\widehat q,\widehat y$ at the three
characters nontrivial over $F$. At each of them
$|\widehat q|+|\widehat y|\le 2/\sqrt d$ by
Corollary~\ref{li:dyadic}. Invert the transforms and use the
triangle inequality.

We give the details of the resulting short unit calculation.
At $i=1$ the first term alone yields $|\lambda_1|<1.731$
since $\Delta_i\ge4$ and
$|\lambda_i|\le(1-t_i^2)^{-1/2}$.
At $i=2$ one has $|\lambda_2|<2.95$. Otherwise the left
side is at least
\[
        (p_2+p_1)\sqrt{1-1/2.95^2}-
              p_2\sqrt{\kappa_2}(1+|r_2|+|s_2|)/2.95
        >.380 ,
\]
using $p_2H_2=p_1$, whereas $2/\sqrt{28}<.378$.
Thus the positive integral norm of $\lambda^2$ is below
$27$. The ideal of $\lambda$ is generated by an integer,
since $\lambda$ is a $d$-number prime to the only ramified
prime. Hence $|\operatorname{Nm}(\lambda)|$ is a cube
less than eight, necessarily one. We have
\[
     3\le\Tr(\lambda^2)<13,\qquad
     \Tr(\lambda^2)\equiv3\bmod7 .
\]
The congruence follows by total ramification. At three
AM--GM gives $\lambda=1$. At ten, $T=\Tr\lambda$ is even,
$T^2\le30$, and $T\equiv\pm3\bmod7$. Thus $T=\pm4$.
The residue of $\lambda$ determines its norm sign.
For trace $-4$ it is one and the polynomial is
$z^3+4z^2+3z-1$, with roots $r_i-2$. For trace four
negate these roots. The condition $0<\lambda_0\le1$
forces $\lambda=r-2$.

In this last case $|\lambda_2|>2.80$. In the preceding
bound for $i=2$, replacing $2.95$ by $2.80$ excludes
$|b_2|\le1.36$. Thus the signs are $\pm(1,-1,1)$.
Now $|\lambda_1|>1.445$ forces $t_1>.72$ and
$p_1\sqrt{\kappa_1}|b_1|>.322$. The left side of
\eqref{eq:pu3sign} at $i=1$ is at least
\[
       (p_1-p_0)t_1+.322\sqrt{1-t_1^2}>.43 ,
\]
by concavity and the two endpoints $.72,1$.
This contradiction leaves $\lambda=1$. Hence
$x_s=\pm\kappa\delta$ and the two possibilities for
$E$ are $D$ and its conjugate over $F$, as desired.
\end{proof}

\subsection{Three small intervals}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:fivebase}]
Work in the positive conjugate and write
\[
    v_i=\frac{\sqrt{\kappa_i}\,\delta_i}{\sqrt{\Delta_i}} .
\]
The reciprocal difference over $i$ has absolute value
$p_i|v_i|$. Fourier projection in the positive center at
the same three characters as above gives by Parseval
\begin{equation}\label{eq:pu3parseval}
                  \sum_{i=0}^2p_i^2 v_i^2\le1/d
\end{equation}
by Theorem~\ref{li:fourier}.
We next use that $3$ misses $\operatorname{Nm}_{K/\Q} D$.
Inverse Frobenius at three acts on $F$ by the shift
$i\mapsto i+1$, since the inverse of three modulo seven
is $-2$. Write $\sigma$ for this inverse Frobenius.
Then the third indicator of $U$ is the $U$ coefficient
of the restriction of the $\sigma$-vacuum, by
Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp}.
Only the six dimension characters contribute to this
coefficient, since the three action eigenvalues at $X$
are distinct and the additional two rows vanish off
$\cB$. Indeed the left action of $\cB$ on the full ring
has multiplicity two at each dimension character, and
one at each of the other two characters which annihilate
the exterior. The latter idempotents are central, and
each dimension idempotent cuts out a two-dimensional
algebra. Thus by the character formula the coefficient is
\[
   \Tr_{K/\Q}\big(u/\sigma(D)\big)
      =\frac12\sum_i p_{i+1}
          \left(\kappa_i\delta_i
                \ \pm\sqrt{\kappa_i\Delta_i}\,v_{i+1}\right).
\]
The signs depend on the chosen representatives, and we
shall not need them. For comparison $[U^3:1]$ is the
coefficient at $1$ of $\kappa\delta$ in the basis
$1,r,s$. This coefficient is
$\sum_i p_i\kappa_i^2\delta_i$ by the trace formula on
this basis, since $p_i\kappa_i=1/(1+r_i^2+s_i^2)$.
Here we used \eqref{eq:cubext} and linear independence.
Using the dimension bound on the rotation trace, and then
Cauchy--Schwarz in \eqref{eq:pu3parseval}, gives
\begin{equation}\label{eq:pu3box}
 \sum_i\left(\frac{p_{i+1}\kappa_i}2-p_i\kappa_i^2\right)
               \delta_i
         \le\frac1{2\sqrt d}
                      \sqrt{\sum_i(4\kappa_i+\kappa_i^2\delta_i^2)} .
\end{equation}

The three coefficients on the left lie in the intervals
$(.472,.473)$, $(-.180,-.179)$ and $(-1.294,-1.293)$,
respectively.
By \eqref{eq:pu3parseval},
$|\delta_i|\le 2/\sqrt{\kappa_i(dp_i^2-1)}$ when the
denominator is real and positive. Substitute the last
two resulting bounds in \eqref{eq:pu3box} and divide by
$\delta_0$. The left lower bound increases with $\delta_0$
and the right upper bound decreases. The last two entries
are bounds on the two sides \emph{before} division at
the indicated endpoint $B$, which is therefore excluded.
\[
 \begin{array}{c|rrr|rr}
 d\ge&|\delta_1|<&|\delta_2|<& B &\text{left}>&\text{right}<\\\hline
 28&1.030&2.072&27&9.87&9.73\\
 77& .585& .766&5&1.26&1.14
 \end{array}
\]

Invert $\delta_i=a+b r_i+c s_i$ by the orthogonal rows
$1,r,s$ for weights $p_i\kappa_i$. At $d\ge77$ this gives
$a,b,c\le1$. The seven nonzero triples of zeros and ones
all fail the second row, since only $(1,1,1)$ passes both
conjugate bounds and its first value exceeds five.
If $d$ is even, the prime two ramifies in $K/F$. Thus
$\delta$ is divisible by two, since otherwise the
discriminant $\kappa\Delta$ of the integral quadratic
equation would be a unit there. The elements $1,r,s$
are an integral basis (their discriminant is $49$).
The first row gives $a\le4,b\le7,c\le6$ and all three
are even. For each $a=0,2,4$ and $b=0,2,4,6$, the interval
$|a+b r_1+c s_1|<1.030$ gives at most one even $c$.
Keeping $|\delta_2|<2.072$ and $\delta_0<27$ leaves
\[
 \begin{array}{c|r|r}
 (a,b,c)&\Delta\text{ in the basis }1,r,s&
            \operatorname{Nm}_{F/\Q}\Delta\\\hline
 (2,2,2)&(48,92,76)&13504\\
 (2,4,4)&(140,304,244)&26944\\
 (2,6,4)&(216,472,380)&52928
 \end{array}
\]
None of the three norms is a cube, contradicting
$(\Delta)=(n)$. This proves the theorem.
\end{proof}
\section{A near-group subcategory on three lines}\label{sec:threebase}
\begin{theorem}\label{thm:threebase}
There are exactly five ungraded rings of rank eight containing
a subcategory of type $C_3+3$ or $C_3+6$. Two are the products
with Fibonacci. Each of the others has two such subcategories
sharing their lines. Their unordered parameters are
$(3,3),(3,6),(6,6)$. More precisely, write $G=1+g+g^2$
for the sum of the lines. For $k,e\in\{1,2\}$ the two
additional generators $Y,P$ and the orbit $Q_i=g^iQ$
satisfy
\begin{equation}\label{eq:twins}
\begin{aligned}
 Y^2&=G+3kY,& P^2&=G+3eP,& YP&=PY=\sum Q_i,\\
 YQ_i&=P+k\sum Q_j,& PQ_i&=Y+e\sum Q_j,&
 Q_iQ_j&=g^{i-j}+kY+eP+ke\sum Q_l .
\end{aligned}
\end{equation}
Here $Y,P$ are central in the ring and are fixed by $g$.
\end{theorem}

\subsection{Three actions and their dimension equations}
Let $\cB$ be the subcategory, $m=3k$, $Y^2=G+mY$,
$t=d_Y$, $N=3+t^2$, $F=\Q(t)$. Thus $tt'=-3$.
The two line-invariant characters of $\cB$ have values
$t,t'$ on $Y$. Each component of the exterior action
contains both. A two-vertex component would have a symmetric
matrix with off-diagonal square $3+i(m-i)$, $0\le i\le m$.
These are never squares. Thus the exterior $\cM$ is
indecomposable on each side. The Perron eigenvalue on the
space of line invariants is simple, so this space has
dimension two. Write $P$ for the fixed vertex, $Q_i$ for
the orbit of length three with $Q_0=Q$. As in
\eqref{eq:near-four} and \eqref{eq:near-odd},
\[
 YP=aP+b\sum Q_i,\qquad YQ_i=bP+c\sum Q_j,\qquad
             (a+3c,ac-b^2)=(m,-1).
\]
The line actions on the two sides have the same fixed
point by dimension. Thus $P=P^*$ and we choose $Q^*=Q$.
We have $Q_i g=Q_{i+\delta}$ for $\delta=\pm1$, and $Y$
commutes with the whole ring.

Write $u=d_P$, $v=d_Q$, $\gamma=u/v=(t-3c)/b$.
By reciprocity put
\[
\begin{aligned}
 P^2 &=G+aY+pP+l\sum Q_i,&
 PQ=QP&=bY+lP+H\sum Q_i,\\
 Q^2 &=1+cY+HP+\sum r_i Q_i,& r&=\sum r_i .
\end{aligned}
\]
The products $Q_i Q_j$ follow by left and right translation.
Multiplication by $Y$ gives
$l=r+(a-3c)H/b$, $p=3H+(a-3c)l/b$.
The three possibilities are tabulated below. The meaning of
the nonnegative integers $f,e$ is proved just after the table.
In the last row $k=2$.
\[
\begin{array}{c|c|c|c|cc|l}
 &(a,b,c)&\gamma&x&r&H&2z=x-1/x\\\hline
 \mathrm{I}&(m,1,0)&t&v& f&e& f+et\\
 \mathrm{II}&(0,1,k)&3/t&u/\sqrt3&(1+mk)f+me& kf+e
           &(3e+ft)/\sqrt3\\
 \mathrm{III}&(3,2,1)&\sqrt3&v/(1+\sqrt3)&4f+6e&2f+4e
           &(1+\sqrt3)(f+e\sqrt3)
\end{array}                                                     \tag{*}
\]
In particular $D=N(1+x^2)$, $p=3e,l=f$ in II,
and $p=3H,l=r$ in III.

For the verification apply Lemma~\ref{lem:mass} at the unit
of the dual, and call the image index $c_0$. We have
\[
     x^2=v^2/(1+ct)=c_0+f v+e u .
\]
In I, II the index is one. Indeed the object in
\eqref{eq:smallalgebra} lies in $1$ or $G$ by evaluating
at $Q$ or $P$ respectively, and the lines act faithfully
on the three-cycle. In III the only other possible index
is $A=1+t=4+2\sqrt3$. If $v\notin F$, comparing the constant
term with $v^2=A+(r+H\sqrt3)v$ gives index one. If $v\in F$,
apply \eqref{eq:ideals} to $v,A,c_0$. At the prime above
two an index $A$ would require $v=A(2+\sqrt3)^j$ for
some integer $j$. But $R=v^2/A$ has norm four and
$1+R$ has norm at least thirteen. This contradicts
\eqref{eq:smallnorm}. Those two divisibility arguments
use only $v\mid A$, $D/N=1+R$ and the displayed mass
identity. This proves $c_0=1$ and hence the table by
equating coefficients in $F$ in $(1+ct)(f+e\gamma)=r+H\gamma$.
In particular $\cM$ is invertible. We have $z>0$ since
otherwise we have a grading.

\subsection{The two factorizations}
If $e=0$ in I, the lines with the $Q_i$ span a rank-six
ring. The dimension $v>1$ is irrational from $v^2=1+fv$.
Theorem~\ref{thm:sixbase} gives the two Fibonacci products,
also directly seen by taking $Q$ to be the Fibonacci
generator over the lines in that rank-six subring.

If $f=0$ in II, $P$ generates another near-group category
with $e=1,2$ by \cite[\S4.1]{R4}.
We prove that $\delta=-1$ in this case.
The two components of multiplication from
$\cM\boxtimes_{\cB}\cM$ are the equivalence onto $\cB$
and a bimodule functor from $\cB$ to $\cM$, as in
Lemma~\ref{lem:coranklift}. The value $W$ of the latter
at the unit is a relative central object, that is, it
has coherent crossings with $\cB$. It lies over $eP$,
since the image at $G=(P^2)_{\cB}$ lies over $3eP$.

The bimodule $\cM$ occurs as an odd component of a
$C_2$-extension $\cD$ of $\cB$. Its square is the regular
bimodule by self-duality, and both obstructions vanish by
\cite[Theorems~1.1 and 1.3]{ENOHomotopy}. Indeed
$\Inv Z(\cB)$ injects into $C_3$ by trivial universal
grading, and $H^4(C_2,\C^\times)=0$.
Use $W$ in the relative center $Z_{\cB}(\cD)$, with this
new multiplication. For a simple constituent $V$ over $jP$,
$VV^*$ is in $Z(\cB)$ over $j^2G$. Every central object
of $\cB$ over lines is a sum of central lines. In fact the
only simple over lines containing the unit downstairs is
the unit, by the four induction dimensions
$1,N/N',N/3,N/3$. Applying this to the square with dual
of any central simple over lines proves the claim.
Consequently $j=1$ by the unit multiplicity, and the three
lines lift and stabilize $V$.

These central lines form a nondegenerate pointed subcategory.
Otherwise their order-three subgroup is Tannakian, and on
taking its regular algebra the free image of $Y$ splits into
three equal simples of dimension $t/3$, impossible by the
norm. Here the three summands are permuted by the dual
action as in Proposition~\ref{prop:oddthree}.
If $\delta=1$ the action of the bimodule on the central
lines fixes them, by comparing the left and right actions
on $Q_i$. They therefore lift to central lines of $\cD$,
choosing the order-three subgroup. Indeed use equivariantization
of the relative center \cite[Theorem~3.5]{GNN}. A fixed line
has two equivariant structures by cyclicity. The same
equivariantization has a simple above the orbit of $V$.
The three central lines stabilize it, since they stabilize
the underlying orbit and act on at most two choices.
In a braided category, lines stabilizing a simple have
trivial mutual double braidings. This follows by computing
monodromy with that simple before and after multiplying it
by a stabilizing line. This contradiction proves the sign.
It also forces the $r_i$ equal, since $Q^2$ commutes with
$g$ and conjugation by $g$ cycles the $Q_i$.

For existence, in the construction of
Proposition~\ref{prop:oddthree} replace the Tambara--Yamagami
category by a second near-group category of parameter $3e$.
Take the complex conjugate model on the second side if
necessary so that the self-braidings are opposite.
The two near-group subcategories embed by free induction.
The pair of nonlines splits into three simples permuted
transitively by the algebra automorphisms. Multiplication
by the remaining line cycles these three. To see this last
point, label the three idempotents by eigenvalues of the
insertion of the diagonal generator on the pair. Left
translation by the line in the first factor multiplies
the insertion by the nontrivial mixed commutation scalar
at $Y$ by Lemma~\ref{lem:gap}. Here one can take left
modules and use right translation instead, interchanging
the two stabilizer identifications. Hence the products
are precisely \eqref{eq:twins}. Both generating subcategories
are adjoint, and the unordered parameters distinguish the
three rings.

\subsection{The quartic field and the complementary characters}
We henceforth have $e>0$ in I and $f>0$ in II. We claim
$K$ is biquadratic. In I and III the unit $x$ cannot be in
$F$ by the trace argument of Section~\ref{sec:reg4}.
In II, if $u\in F$ then $u^2/3$ is a unit by the mass
identity and the equation for $u$. Thus $u$ is an associate
of $t$, as three ramifies. The fields of discriminants
$21,12$ have no units of norm $-1$ by reduction modulo
three. Hence $u$ has norm $-3$ and $u-3/u$ is rational,
contradicting $f>0$. The two conjugate dimension rows over
$F$ now give degree four by Proposition~\ref{li:fields}. A cyclic
quartic extension cannot have this quadratic subfield,
since the quadratic character at three is not a square.

Write $w=\sqrt{1+z^2}$ and let $z',w'$ use the second
embedding of $F$, keeping the denominator $\sqrt3$
in II positive even at $k=2$. In III replace all occurrences
of $\sqrt3$ by $-\sqrt3$ in $z$. Put
\[
   \varepsilon=
   \begin{cases}(5+\sqrt{21})/2& k=1,\\2+\sqrt3& k=2.\end{cases}
\]
The relative norm $4w^2$ of $D/N$ is a $d$-number and
$w/w'$ belongs to $F$. Indeed in II one uses $\sqrt3\,w$
to generate the quadratic extension and takes the ratio of
the two square roots of $3w^2$. Since $|z'|<z$ we have
\[
  w/w'=\varepsilon^j,\quad j\ge1,\qquad
  \rho=w'/w,\quad v_0=z/w,\quad v_1=z'/w',\quad
  v_0\ge\sqrt{1-\rho^2}.
\]
In all these assertions $w'$ denotes the positive square root.

Use a conjugate positive on $\cB$. With positive lifts, the
signed action of $\cB$ on the exterior has the same matrices,
by the Perron argument of Proposition~\ref{prop:oddthree}.
Thus the signed dimension formulas use the same normalizations
in $(*)$. Write $z_s,w_s$ for the corresponding quantities.
Just as in \eqref{eq:pairlambda}, $\lambda=w_s/w$ is integral
in $F$ and $0<\lambda\le1$. For clarity, $2z_s$ comes from
the signed $Q^2$ in I and III, or the signed $P^2$ in II.
The neutral parts of these products are unchanged by
reciprocity. The bounds by absolute multiplicities give
$|z_s|\le z$. If $\lambda\ne1$ then
\begin{equation}\label{eq:quartlambda}
   |\lambda'|\ge
   \begin{cases}(\sqrt{21}+3)/2&k=1,\\
                     1+\sqrt3&k=2 .
   \end{cases}
\end{equation}
For units use the fundamental unit. For a nonunit, at
$k=1$ two is inert and the elements of absolute norm three
are associates of $t$. At $k=2$ the only further check is
norm two, where we use the associates of $1+\sqrt3$.

Set $h_0=1/N$, $h_1=1/N'$. Thus
\[
  h_0+h_1=1/3,\qquad h_0-h_1=-1/\sqrt{c_F},\qquad
             c_F=21,\ 12
\]
respectively. At the two characters nontrivial over $F$
the reciprocal Fourier coefficients are
$p_0\pm p_1$ with $p_i=-h_i v_i$, and similarly for
$q=1/E$ up to signs. In particular when $\lambda\ne1$
the absolute values for $q$ are at least
\[
 h_1\sqrt{1-|\lambda'|^{-2}}-h_0
            > .208\quad(k=1),\qquad >.267\quad(k=2).
\]

If $\delta=-1$, $r_i=r/3$ as before. If $\delta=1$,
$r_1=r_2$ by duality. Put $L=r_0-r_1$.
The four other characters take $g$ to either primitive
cube root and $Q$ to either root $a$ of $a^2=1+La$.
They vanish at $Y,P$ and have codegrees $3(1+a^2)$.
For $L\ne0$, the conductor $d$ of $\Q(\sqrt{L^2+4})$
therefore occurs among our two conductors. It is prime
to three. The contribution to $O$ of Section~\ref{sec:reg4}
at this character is
\[
        4\,\frac{L^2}{9(L^2+4)} .
\]
Indeed each reciprocal transform is twice the difference
of the two reciprocal values. The bound $dO\le(2,d)$
forces $|L|=1$ or $2$, since the least possible odd and
even conductors are five and eight, and $|L|\ge3$ would
give $O>1/4$. At two in absolute value, $d=8$ and
$O\ge2/9$. Thus $\sqrt8|\widehat q|\le 2/9$ by
Theorem~\ref{li:fourier}. This forces $\lambda=1$ and then
$8O\le1$ in a positive conjugate, impossible. At one in
absolute value the second conductor is $105$ or $60$.
The bounds $|\widehat q|\le1/\sqrt{105}$ or
$2/\sqrt{60}$ again force a positive conjugate.

\subsection{Third traces}
The neutral third coefficients are one at each line and
$3k/2$ at $Y$. For the lines use the trivialized associator.
For $Y$, in the positive center of $\cB$ the reciprocal
transform at $c_F$ saturates $1/\sqrt{c_F}$. The
third transform therefore vanishes by the positive version
of Lemma~\ref{lem:thirdjoint}. Its proof works verbatim
for a quadratic dimension orbit. This gives the stated
coefficient, or equivalently
\[
            h_i(3+3k t_i/2)=1/2,\qquad t_0=t,\ t_1=t'.
\]
Write $T=b_P$, $U=\sum b_{Q_i}$ in the notation of
Lemma~\ref{lem:third}. Define $y_i$ by
\[
 y_i=-v_i/2+h_i C_i/w_i,\qquad
 C_i=\begin{cases}
       U+t_i T&\mathrm I,\\
       \sqrt3 (T+t_i U/3)&\mathrm{II},\\
       (1+r_i')(U+r_i'T)&\mathrm{III},
     \end{cases}
\]
where $w_0=w,w_1=w'$ and $r_i'=(-1)^i\sqrt3$ in this
display only. Then the two third transforms are
$y_0\pm y_1$ with the same choices as for $p_0\pm p_1$.

We need an upper bound on a particular linear combination.
In II the internal end at $P$ on the right is $G$.
Since the left action is an equivalence, $g$ acts
nontrivially as a right module functor. Thus the mixed
bicharacter at $P$ is nontrivial, by evaluating on $P$
with its internal end action as in
Lemma~\ref{lem:pairsregular}. Hence $T\le3e/2$ by
Lemma~\ref{lem:thirdcuts}. In I and III use
$U\le r+2L$, taking $L=0$ when $\delta=-1$. Indeed
the three cube spaces have dimension $r_0$ each for
$\delta=1$, and $r/3$ each for $\delta=-1$.
Substitution gives
\begin{equation}\label{eq:thirdthree}
\begin{array}{ll}
 -(y_0+\rho y_1)\ge
     \dfrac{f/6+me/4-2L/3}{w}
     = \dfrac{m}{2\sqrt{m^2+12}}(v_0-\rho v_1)
                           +\dfrac{f-4L}{6w}
        &\mathrm I,\\[6pt]
 -(y_0+\rho y_1)\ge
       \dfrac{mf}{4\sqrt3 w}
     = \dfrac{m}{2\sqrt{m^2+12}}(v_0-\rho v_1)
        &\mathrm {II},\\[6pt]
 -(y_0-\rho y_1/\varepsilon)\ge
     \dfrac{v_0-\rho v_1/\varepsilon}{6}
                      -\dfrac{(\sqrt3-1)L}{3w}
        &\mathrm {III}.
\end{array}
\end{equation}
The last line follows by eliminating $T$ between the two
differences. The estimates use no positivity outside $\cB$.

\paragraph{Unequal coefficients.}
Suppose $|L|=1$ and work in the positive conjugate.
At the four complementary characters the real third
numerator equals $B a$ where
$B=b_Q-b_{Q_1}\in(3/2)\Z$. Here the real third traces on
duals agree, the three dimensions of the cube spaces agree
and the three terms from the lines cancel.
At conductor five the vector of third coefficients on these
four coordinates has norm $4|B|/(3\sqrt5)$ for the
unit vacuum Fourier source. This uses the two reciprocal
differences as for $O$, now with numerators $B a$.
More explicitly the difference of $Ba/(3(1+a^2))$
between the two roots is $2B/(3\sqrt5)$. The target
is the unit vector with equal signs at the conjugate
characters over each root and opposite signs at the two
roots. It has diagonal type five. Applying the compression
to this vector gives $B=0$ by the norm bound $1/\sqrt5$.
In this calculation the vacuum to target coefficient is
read by Fourier expansion of the vacuum, as in
Lemma~\ref{lem:third}. In particular the only contributing
source type is the character of conductor five.

Now use \cite[Lemma~7.6]{R7} at three in this same type,
with $\eta(3)=-1$. The complementary coordinates of
$6S+2(ST^3S+ST^{-3}S)/2$ already have norm $4/\sqrt5$,
the full bound. Thus on the vacuum Fourier target
\[
                    \widehat y_5=-3\widehat p_5 .
\]
Writing $d=105$ or $60$ for the other conductor, we have
$\widehat p_5+\widehat p_d=2p_0$. It follows that for
$\alpha=\rho$ or $-\rho/\varepsilon$ as appropriate,
\begin{equation}\label{eq:fivejoint}
 -(y_0+\alpha y_1)
 \le \tfrac32(1+|\alpha|)(1/\sqrt d-2|p_0|)
 \quad\text{if }1/\sqrt d\ge 2|p_0|.
\end{equation}
Indeed the two terms before weighting are bounded above
by $3(|\widehat p_d|-2|p_0|)$ and
$\tfrac32(1/\sqrt d-|\widehat p_d|)$.
For rigor with unequal weights, the sum is maximal at
$|\widehat p_d|=1/\sqrt d$ if $|\alpha|<1/3$.
If $1/\sqrt d<2|p_0|$ this argument instead gives
a negative bound.

For $k=1$ this negative bound contradicts
\eqref{eq:thirdthree}. For $k=2$, $j\ge2$,
the upper bound is below $.137$, whereas the lower bounds
exceed $.145$ using $w\ge\varepsilon^j$ and $f\ge1$
in I. For $j=1$ in I, II the same two bounds are $.164$
from above and $.167$ from below. In III at $j=1$ the
coefficient comparison \eqref{eq:nearunit} gives
$(f+3e-2(f+e))^2=(f+e)^2-4$, forcing $f=e=1$.
But then $4w^2=16(2+\sqrt3)$, which generates the
extension by $\sqrt2$ upon taking the square root.
This excludes $L\ne0$.

\subsection{Uniform coefficients}
We have $3\mid f$ since $3\mid r$. Of the two quadratic
conductors outside $F$, denote the one prime to three
by $d$ and the other by $d'$. Write $\Delta=4w^2$.
At the prime of $F$ over three, $\Delta$ is one modulo
that prime in all three rows. In II use $3\mid f$.
The field $K/F$ is generated by $\sqrt\Delta$ or
$\sqrt{3\Delta}$, and three is itself a local square
in $F$ since $t^2/3=1+kt$. Consequently
\[
       K=F(\sqrt n),\qquad n>1\text{ square-free},
                     \qquad n\equiv1\bmod3 ,
\]
where $n$ is the radicand of conductor $d$.
The least $n$ are $7,10,13,19,22$.
For $k=2$ we have $\lambda=1$. Otherwise both
$|\widehat q|>.267$ would require $d,d'\le56$,
with odd conductors at most fourteen. This fails already
at $n=7$, with $d=28,d'=21$, and at $n\ge10$ one
conductor is at least $57$.
For $k=1$ the analogous bounds $92$ and $23$ leave
only $n=7$, with $d=28,d'=12$. Indeed if $7\nmid n$
then $d'=21d$, and otherwise the next two
possible radicands after seven are $70$ and $91$, both
giving $d>92$.

\paragraph{Small unit exponents.}
We describe the small checks for $j\le2$ at $k=1$
and $j\le3$ at $k=2$. Write
\[
  2z=(A+B\sqrt l)/(c_1\sqrt\kappa),\quad
  \varepsilon^j=(\alpha+\beta\sqrt l)/c_1 ,
\]
where $(l,c_1)=(21,2),(3,1)$ respectively, and
$\kappa=3$ in II and one otherwise. Then
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{k=1}&\multicolumn{2}{c}{k=2}\\
 &A&B&A&B\\\hline
 \mathrm I&2f+3e&e& f+3e&2e\\
 \mathrm {II}&6e+3f&f&3e+3f&2f\\
 \mathrm {III}&&&f+3e&f+e
\end{array}
\]
Comparison of the coefficients of $w^2$ gives
\[
    B^2-((\beta A-\alpha B)/c_1)^2=4\kappa\beta^2 .
\]
Thus for a factorization $ab=\kappa\beta^2$ we take
$B=a+b$, $\beta A=\alpha B+c_1(a-b)$.
Here the squared rational number is an integer square
and the two factors before division by two are even.
For reproducibility the table gives all the smaller
divisors and the pairs $(f,e)$ after testing integrality,
the stated positivity and $3\mid f$.
\[
\begin{array}{cc|cc|l|l|ccc}
  k&j&\alpha&\beta&a,\ \kappa=1&a,\ \kappa=3
                       &\mathrm I&\mathrm {II}&\mathrm {III}\\\hline
  1&1&5&1&1&1&-&-&\\
  1&2&23&5&1,5&1,3,5&-&-&\\
  2&1&2&1&1&1&-&-&-\\
  2&2&7&4&1,2,4&1,2,3,4,6&-&-&-\\
  2&3&26&15&1,3,5,9,15&1,3,5,9,15,25&
        (9,25)&(42,8)&(33,17)\\
   &&&&&& (9,17)&(30,4)&(21,13)
\end{array}
\]
The two surviving rows give
$\Delta=560\varepsilon^3$ and $272\varepsilon^3$,
respectively. In $F=\Q(\sqrt3)$ the factor $\kappa$
is a square and $2\varepsilon=(1+\sqrt3)^2$.
Thus $\kappa\Delta$ has square class $560/8=70$
and $272/8=34$, respectively. Both representatives
are one modulo three. The conductor pairs $(d,d')$
are $(280,840)$ and $(136,408)$.
In both rows $|v_1|>.485$ gives $|p_1|>.15$, whereas
$(1/\sqrt d+1/\sqrt{d'})/2<.068$ in the positive category.

\paragraph{The pair $12,28$.}
Suppose $k=1$ and $j\ge3$, so $\rho<.0092$.
In a positive conjugate the two bounds on the third
transforms give
\[
      |y_0+\rho y_1|\le
      \frac{1+\rho}2\left(\frac1{\sqrt d}
                                      +\frac{3}{2\sqrt{d'}}\right)
           <.315 .
\]
The largest parenthesis occurs at $n=7$, since for
$7\nmid n$ we have $d\ge13,d'=21d$, while for $7\mid n$
we have $d\ge28,d'\ge12$.
This contradicts the lower bound $.324$ in
\eqref{eq:thirdthree}.

It remains to check $\lambda\ne1$ for $12,28$.
We first prove $w_s\ge\varepsilon$. In I use
$2|z_s'|\le f+e|t'|$ by absolute multiplicities. In II
use $2\sqrt3|z_s'|\le3e+f|t'|$ by the signed $P^2$ formula.
Thus in either case
\[
      |z_s'|/w\le
        \frac{2|t'|}{t-t'}\,v_0+
                     \frac{t+t'}{t-t'}\,\rho v_1<.353,
       \qquad w_s'/w<.354 .
\]
Since $w_s w_s'=|\operatorname{Nm}\lambda|ww'$ the claim
follows if this norm is at least two. For a unit
$w_s/w'$ is a power of $\varepsilon$ bigger than one,
proving it as well.

Write $b_2$ for the signed second-indicator numerator
divided by $E$, as in Theorem~\ref{li:fourier}.
The indicator of $Y$ is positive by its odd multiplicity
in its square. The absolute value of the difference over
the first embedding of $F$ in $b_2$ is therefore at least
\[
  (1+t)h_0\sqrt{1-\varepsilon^{-2}}
                  -.478/\varepsilon>.169 .
\]
Indeed the exterior coefficient in the difference is at
most $h_0(3+t)/w_s$ in I and $h_0\sqrt3(1+t)/w_s$ in II.
Consequently the sum of the absolute transforms of
$q,b_2$ at twelve and twenty-eight is greater than
$2(.266+.169)$, since $|q_1|>.266$ by
\eqref{eq:quartlambda}. At twenty-eight the sum is at
most $2/\sqrt{28}$, so at twelve it exceeds $.492$.

When $12\mid d$ one can add $|\widehat b_2|/\sqrt d$
to the left side of the first inequality in
Lemma~\ref{lem:thirdjoint}.
Indeed in that proof use the intersection of the ternary
invariants with the dyadic level projection of
Corollary~\ref{li:dyadic}. The third word is supported on the
same dyadic level as $S$ by Bruhat. The second word
costs a squared source norm of at least
$\sqrt d|\widehat b_2|/2$ on the orthogonal complement
of that level by Corollary~\ref{li:dyadic}. Thus
\[
 |y_0+\rho y_1|
 \le\frac{1+\rho}2\left(
   \frac32\sqrt{\frac2{12}-\frac{.492}{\sqrt{12}}}
                             +\sqrt{2/28}\right)<.319 .
\]
This again falls short of $.324$.

\paragraph{The larger near-group parameter.}
Let $k=2$ and $j\ge4$. We have a positive conjugate,
$\rho<.0052$ and $v_0>.99998$.
In I and II the lower bound $.430$ contradicts the upper
bound $.260$ from the two third estimates, as the largest
$(1/\sqrt d+3/(2\sqrt{d'}))/2$ is at $(28,21)$.
In III the required lower bound is $.1664$.
For $n\notin\{7,13\}$ the unweighted average is below
$.157$. Indeed $n=10$ gives $(40,120)$, $n=19$ gives
$(76,57)$ and for $n\ge22$ use
\[
   (d,d')=(n,12n),\ (4n,12n),\ (4n,3n)
           \quad\text{for } n\equiv1,\ 2,\ 3\pmod4 ,
\]
respectively, with $n\ge37$ in the first case.
The weight changes the bound by at most a factor $1.002$.

We detail the last two intervals. Put $s_0=\pm1$ so the
reciprocal transform at $d$ is $p_0+s_0p_1$, and write
$u_1=s_0 v_1$. The two reciprocal and second-indicator
transforms are
\[
 \begin{array}{c|cc}
 &d&d'\\\hline
 p &-h_0 v_0-h_1u_1&-h_0 v_0+h_1u_1\\[2pt]
 b_2&-(v_0+u_1)/6+E_0+C\sqrt{1-u_1^2}
     &-(v_0-u_1)/6+E_0-C\sqrt{1-u_1^2}
 \end{array}
\]
where $|E_0|<.0016$ and $|C|\ge1/6$.
In III we have $\nu_2(Y)=1$ by \cite[Lemma~3.6]{R7},
since $Q$ is self-dual and $Y$ occurs once in $Q^2$.
Thus the contribution from the unit and $Y$ uses
$h_i(1+t_i)=1/6$. The sums of the three signs on
the $Q_i$ are $\pm1$ or $\pm3$, by duality or conjugation
by $g$. With $\nu=\nu_2(P)$ and this sum $S_0$ the constants
are $h_0(1+\sqrt3)(S_0+\sqrt3\nu)/w$ and
$s_0h_1(1-\sqrt3)(S_0-\sqrt3\nu)$.

For $(13,156)$ the bound on $|\widehat p_{156}|$ gives
$-.187<u_1<.330$. If $C>0$ the second entry at $156$
has modulus above $.266$, exceeding $2/\sqrt{156}$.
If $C<0$ that at thirteen has modulus above $.290$,
exceeding $1/\sqrt{13}$.

At $(28,21)$ the second and third estimates give
\begin{align*}
 |\widehat p_{28}|+\tfrac12|\widehat b_{2,28}|&\le1/\sqrt{28},
 &|\widehat b_{2,21}|&\le1/\sqrt{21},\\
 |\widehat y_{28}|+\tfrac12|\widehat b_{2,28}|&\le1/\sqrt{28},
 &\tfrac23|\widehat y_{21}|+|\widehat p_{21}|&\le1/\sqrt{21}.
\end{align*}
For the third inequality use the disjoint dyadic supports
of the two words as in the proof at twelve, now with
three unramified. The other bounds are
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} and Lemma~\ref{lem:thirdjoint}.
Consequently
\[
          |\widehat b_{2,28}|/2+1.5|\widehat p_{21}|
                    <.185
\]
since $|\widehat y_{28}|+|\widehat y_{21}|>
2(.1664)/1.002$. It follows first that $-.326<u_1<.469$.
For $C>0$ the second transform at $21$ has absolute
value above $.233$, impossible. For $C<0$ we have
\[
 |\widehat b_{2,28}|/2
       \ge(v_0+u_1+\sqrt{1-u_1^2})/12-.0008 .
\]
By concavity this is greater than $.133$ on the indicated
interval. Hence $-.041<u_1<.184$ by the last bound
on $|\widehat p_{21}|$. Repeating gives
$|\widehat b_{2,28}|/2>.162$, and thus $u_1>.022$.
Now the lower bound on $|\widehat b_{2,28}|/2$
exceeds $.167$, while $|\widehat p_{28}|>.029$.
This contradicts the first inequality, and proves
Theorem~\ref{thm:threebase}.%

\section{The real ninth-root field}\label{sec:pnine}
\begin{theorem}\label{thm:pnine}
The only ungraded ring of rank eight containing $\mathcal P_7$
is $\mathcal P_7\boxtimes\Fib$.
\end{theorem}
\begin{proof}
Use the basis $1,X,Y,Z$ of $\cB=\mathcal P_7$ with $X$ the
label six and $Z=X^2-1$. Write $t=2\cos(\pi/9)$, so
$t^3=3t+1$. The characters are the three embeddings of the
dimension row
\[
  (1,t,1+t,t^2-1)
\]
and $\chi=(1,1,-1,0)$ of codegree three.
Every component of the exterior contains the three dimension
rows on the left, so it is indecomposable. The remaining
weight is $\chi$. By the path calculation in
Lemma~\ref{lem:rankfouractions} the action is regular.
Choose the exterior unit vertex $U$. Since the four
dimensions on the exterior are distinct, duality fixes
them all, the ring is commutative and
\[
  U^2=1+P U,\quad
  P=a+bX+cY+eZ,\quad
  x=d_U,\quad x-1/x=\delta=d_P,\quad L=\chi(P)=a+b-c .
\]
Here $P\ne0$ by the grading assumption.

\paragraph{The extension.}
Put $F=\Q(t)$, $N=\dim_{\rm FP}\cB$. Then $D=N(1+x^2)$.
The relative discriminant expression $\Delta=4+\delta^2$
is a $d$-number. Indeed it is $(D/N)^2/x^2$, and $x$ is a
unit. Its ideal in $F$ is generated by a positive integer,
since only three ramifies, and at three we have
$t\equiv1$, $\delta\equiv L$ and $4+L^2\ne0$ in $\F_3$.
We use that $F$ is the real ninth-root field with integral
basis $1,t,t^2$, and two and five are inert, by their
orders modulo nine up to sign.

If $x\in F$ then the ideal of $1+x^2$ is also generated by
an integer $n$. Reducing $\operatorname{Nm}(x^2)=1$
modulo $n$ gives $1\equiv-1\bmod n$ since the degree is
odd. Thus $n\le2$. But
$\prod_i|x_i+x_i^{-1}|>8$ for the three conjugates,
since $x>1$. Hence $K=F(\sqrt\Delta)$ has degree six.
It has a unique quadratic subfield of conductor $d$.
The totally positive units of $F$ are squares. Indeed $-1,t$
and a conjugate of $t$ generate the eight signatures,
which is the order of the units modulo squares.
Thus
\[
     \Delta=n u^2,\qquad n\in\Z_{>0},\quad
             u\in\mathcal O_F^\times,\quad 3\nmid n ,
\]
with quadratic field $\Q(\sqrt n)$. Each odd prime dividing
$n$ is one modulo four by the equation for $\Delta$ and
the odd residue degrees. The three characters nontrivial
over $F$ have conductors $d,9d,9d$.

Use a positive conjugate on $\cB$ by \cite[Theorem~3.2]{R4}.
In the signed order the lifts of the neutral simples and
their products with the positive lift of $U$ have the same
rules involving at least one neutral factor. Thus write
$P_s,\delta_s,L_s,x_s,\Delta_s$ for the same quantities
in the signed square, with coefficients bounded absolutely
by the corresponding ones of $P$. We have
$\Delta_s=n_s u_s^2$ of the same rational square class as
$\Delta$, by the signed dimension field, and
$\Delta_s/\Delta$ is integral by the relative norm of
$E/D$.

\paragraph{Projection bounds.}
Take $t_0,t_1,t_2$ in the intervals
\[
 (1.8793,1.8794),\quad(-1.5321,-1.5320),\quad
              (-.3473,-.3472)
\]
respectively. Write $h_i=1/N_i$ in this order.
We use the bounds
\[
 .05198<h_0<.052,\quad
 .1836<h_1<.1837,\quad .4310<h_2<.4311 .
\]
They follow from $h_i=(4-t_i^2)/9$. In our ordering
$Y^2=1+X+Y+Z$ by \cite[Table~1, row~9]{R4}. Each neutral
simple is self-dual and occurs once in $YY^*$, so its
second indicator is $+1$ by \cite[Lemma~3.6]{R7}.
Write $w_i=\sqrt{1+\delta_i^2/4}$ and
$v_i=\delta_i/(2w_i)$, using the same notation with
subscript $s$ for the signed square.

As in Section~\ref{sec:reg4}, take differences over each
of the three embeddings. For the reciprocals $p,q$ and
signed second-indicator expression $b_2$, their absolute
values are
\begin{equation}\label{eq:p9diff}
 h_i|v_i|,\quad h_i|v_{s,i}|,\quad
  \left|-h_{i-1}v_{s,i}+h_i B_i/w_{s,i}\right| ,
\end{equation}
where indices are cyclic and $B_i$ is a signed sum of
$1,t_i,1+t_i,t_i^2-1$. Indeed the ordinary sum of these
four entries times $h_i$ is $h_{i-1}$.
The three Fourier coefficients in question are the
three-point transforms of the differences, taking
representatives fixing $\sqrt n$. For odd $d$ each
difference in \eqref{eq:p9diff} is at most $5/(9\sqrt d)$
by inversion and Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}.
For even $d$ one may use twice that bound.

For $d\ne5,8,40$ these bounds are below $.1541$.
Indeed $d\ge13$ if odd and otherwise $d\ge104$.
Thus
\[
 |\delta_{s,0}|<3.42,\qquad
 |\delta_{s,1}|<3.10,\qquad |\delta_{s,2}|<.77 .
\]
For the first bound use
$h_2(|v_{s,0}|-\sqrt{1-v_{s,0}^2})<.1541$
from the last difference. For the others use the second
difference alone. Now $\prod_i(4+\delta_{s,i}^2)<1000$
whereas $n_s^3\ge13^3$. At forty the same argument
with $.176$ gives the bounds $3.8,6.8,.90$.
But here $8\mid n_s$, since $4+\delta_s^2$ has positive
odd valuation at the inert prime two. Thus $n_s\ge40$,
again impossible.

\paragraph{The two small conductors.}
On the extensions of $\chi$ the values on $U$
are the roots of $z^2=1+Lz$. Thus $L\ne0$ requires the
same quadratic subfield, and contributes
\begin{equation}\label{eq:p9price}
             \frac{L^2}{3(L^2+4)}
\end{equation}
to $O$ at $d$, by the two codegrees $3(1+z^2)$.
The same formula gives the contribution of $L_s$ to $T$.

At both five and eight, $L,L_s$ are nonzero. Otherwise
$\Delta$ or $\Delta_s$ would be a square at the prime
over three, whereas two and five are nonsquares there.

At eight, both $|L|,|L_s|$ are at least two since odd
integers give odd discriminant. Hence $O,T\ge1/6$ and
$8(2O+T)\le4$ forces equality. Thus $\widehat q_8=0$
and $|\widehat b_{2,8}|\le(2-8/6)/\sqrt8$ by
Corollary~\ref{li:dyadic}. Inverting the three transforms
bounds the second and third differences in
\eqref{eq:p9diff} by $.1572$ and $.236$ respectively.
As above this gives
\[
   |\delta_{s,0}|<5,\quad|\delta_{s,1}|<3.4,\quad
   |\delta_{s,2}|<.80 .
\]
Write $\delta_s=A+Bt+Ct^2$. For later use the absolute
entries of the inverse evaluation matrix are bounded by
\[
 \begin{pmatrix}
  .071&.162&1.092\\
  .248&.380&.132\\
  .132&.248&.380
 \end{pmatrix}
\]
by interpolation at the three roots. Thus $|A|<2$.
But $\delta_s$ is even, and $\delta_s/2$ reduces to one
modulo two since $8\mid\Delta_s$. In particular
$A\equiv2\bmod4$, a contradiction.

At five we claim that the absolute transforms of $p,q,b_2$
are all at most $\sqrt{2/15}$. For the first two this
follows by \eqref{eq:p9price} and $5O,5T\le1$.
In particular $|L_s|=1$, since larger values giving
the same field violate $5T\le1$.
For the last transform take the signed minus Fourier
source and project its second rotation onto signed minus
induction, as in Corollary~\ref{li:dyadic}. The squared norm
is at most $1/5$ by the local bound at five.
The complementary rows now have numerators $1+sz$ with
$s$ an odd integer, since $\chi$ has three nonzero
entries and all the exterior simples are self-dual.
Their contribution is $(2s-L_s)^2/15\ge1/15$, proving
the claim.

Thus \emph{each} difference in \eqref{eq:p9diff} is at most
$(\sqrt{2/15}+2/\sqrt{45})/3<.2211$. In particular
\[
  |\delta_{s,0}|<4.56,\qquad
  |\delta_{s,2}|,|\delta_2|<1.20,\qquad
                       w_{s,0}w_{s,2}<2.90 .
\]
For the product use the bounds $2.486,1.166$ on the
individual factors from \eqref{eq:p9diff}.
The missing conjugate is controlled by the unit coefficient
of $P$. Indeed $w_{s,1}\le w_0$ since each conjugate
of the signed multiplication is bounded by the ordinary
multiplication at the Perron character. More explicitly
$|\delta_{s,1}|\le\delta_0$ by the coefficient bounds.
Therefore
\[
 w_0w_1w_2\le w_{s,0}w_{s,1}w_{s,2}<2.90 w_{s,1},
 \quad |\delta_1|<5.8,\quad
 \delta_0<2.90(|\delta_{s,1}|+2).
\]
Now $a=\sum h_i\delta_i+L/3$ and the signed analog $a_s$
satisfies $|a_s|\le a$. Also $|L|=1$ as for $L_s$.
Writing $B_*=|\delta_{s,1}|$ gives
\[
 .1836 B_*<
 .052(4.56+2.90(B_*+2))+.4311\cdot2.40
                  +.184\cdot5.8+2/3 ,
\]
whence $B_*<102$. Thus $n_s^3<5^9$.
Now $n_s$ is five times a square prime to three, so
$n_s=5,20$ or $80$. The last is impossible at two.
Indeed if $\delta_s$ is even, write $\delta_s=2z$.
If $1+z^2$ is even, inertness gives $z\equiv1\bmod 2$,
so $1+z^2\equiv2\bmod 4$. Thus $4+\delta_s^2$
always has valuation at most three.

For $n_s=5$ the norm gives $B_*<2$ and for $n_s=20$
it gives $B_*<22.3$. In both cases $B,C$ in
$\delta_s=A+Bt+Ct^2$ are multiples of five, since
$\delta_s^2\equiv1\bmod5$ and five is inert.
At twenty they are also multiples of four. Indeed
$\delta_s=2z$, $1+z^2=5u_s^2$ gives $u_s\equiv1+z$
modulo two, so squaring modulo four gives $2z\equiv0$
modulo four. The interpolation bounds give $B=C=0$
in either case. Hence $\delta_s=\pm1$ by
$|\delta_{s,2}|<1.20$ and the quadratic field. We must have
$n_s=n=5$, giving the same conclusion for $\delta$ directly
by the norm bound $|\delta_i|<2$ and interpolation modulo
five. Positivity gives $\delta=1$, hence $P=1$.
This is exactly the product in the statement.
\end{proof}
\section{The four-object Haagerup subcategory}\label{sec:hfour}
\begin{theorem}\label{thm:hfour}
The only ungraded ring of rank eight containing $\mathcal H_1$
is $\mathcal H_1\boxtimes\Fib$.
\end{theorem}
\begin{proof}
Write $1,X,Y,Z$ with $X^2=1+Z$, $XZ=X+Y+Z$.
The dimensions of the last three are $t,t+1,t+2$ with
$t=(1+\sqrt{13})/2$. Put $F=\Q(t)$, $N=15+9t$.
Besides the two dimension rows the characters are
\[
          \chi=(1,0,1,-1),\quad\psi=(1,1,-1,0),
             \qquad f_\chi=f_\psi=3 .
\]

\paragraph{The action.}
Two vertices are impossible for a component since the
symmetric matrix of $X$ would have off-diagonal square
three. The exterior action is connected and $X$ has
spectrum $t,t'$ and two entries in $\{0,1\}$.
If $s$ of the latter equal one, the trace and squared
norm are $1+s,7+s$. Thus the graph is a tree with
$s+1$ distinct loops. The sum of ordinary degrees at
the loops is three by cubing. When $s=1$ we have
the regular graph by Lemma~\ref{lem:rankfouractions}.
At $s=0,2$ the graph must be a star, with the center
looped at zero and the three leaves at two. In the
latter case three leaves of the tree are required.
The center has dimension $t$ or $t-1$ times that
of a leaf, so it is fixed under duality. Thus the
two actions agree.

We exclude both stars. At a leaf the internal end
is $1+Y$ or $1+X+Z$, respectively, by $Z=X^2-1$
and $Y=XZ-X-Z$. As in \eqref{eq:smallalgebra}, the image
index is the dimension of a subobject containing the unit
once. Its only possible values other than one are
$2+t,1+t,3+t,3+2t$. The second has negative norm.
The others have norms $3,9,3$, respectively, and their
ideals are not invariant. Indeed three splits and $3+t$
is not divisible by three. Thus the index is one,
and the bimodule is invertible. This requires multiplicity
freeness by the corner argument of Lemma~\ref{lem:corner}.
For clarity, in the linking multifusion category of
the equivalence bimodule the two diagonal blocks have
commutative fusion rings and the same corner proof
applies with the two primitive idempotents in those
diagonal blocks. Alternatively, in the endofunctor
description the two diagonal categories are $\cB$
and its module dual, which is again $\cB$. This is
impossible for either repeated eigenvalue.

\paragraph{The field.}
In the regular case, as in Section~\ref{sec:pnine},
the exterior unit vertex $U$ gives, with $P=a+bX+cY+eZ$,
\[
 U^2=1+P U,\qquad x=d_U,\quad \delta=d_P=x-1/x,
                  \quad D=N(1+x^2).
\]
If $P$ is supported at the unit only, the rank-two
theorem gives the Fibonacci product. Otherwise $x$ is
a unit outside $F$, since $x-1/x$ would be rational
or have trace zero within $F$. The latter is impossible
by the positive traces of all four dimensions.
Put $z=\delta/2$, $w=\sqrt{1+z^2}$,
$w'=\sqrt{1+z'^2}$ and $\varepsilon=1+t$.
The field is quartic, and $w/w'=\varepsilon^l$,
$l>0$, with $l$ odd in the cyclic case and even in
the biquadratic case as in Section~\ref{sec:reg4}.

Use a positive conjugate on $\cB$. We again have
$\lambda=w_s/w\in\mathcal O_F$, $0<\lambda\le1$,
as in \eqref{eq:pairlambda}. Set
\[
    h_0=1/N,\qquad h_1=1/N',\qquad
    h_0+h_1=1/3,\qquad h_1-h_0=1/\sqrt{13}.
\]
In particular $h_0<.028$ and $h_1>.305$.
On the two characters nontrivial over $F$ the reciprocals
$q=1/E$ have transforms $q_0\pm\iota q_1$ with
$|q_i|=h_i\sqrt{1-w_{s,i}^{-2}}$, in the notation of
Section~\ref{sec:reg4}. In the cyclic case the common
conductor is at least $39$, and at least $52$ when even.
Indeed a quartic character at thirteen is odd.
Hence $|q_1|\le2/\sqrt{52}$ by
Theorem~\ref{li:fourier}. In the biquadratic case the two
conductors are $d,13d$ with $d\ge5$ and $13\nmid d$.
Use only the bound at $13d$ to obtain
$|q_1|\le .028+2/\sqrt{104}$.
Both estimates imply $w_s'<2.5$. Thus $\lambda=1$.
Otherwise $|\lambda'|\ge3$, since two is inert and
$\varepsilon$ is the fundamental unit.

\paragraph{The second indicators.}
Use the positive conjugate. All three neutral second signs
are positive by the multiplicities one in $Y^2$.
The signed sum on the exterior divided by $x$ has
absolute value at most $4+3t$, and
$(4+3t)h_0=h_1$. Thus the absolute difference $B_0$
over the first embedding in the second-indicator expression
has the lower bound
\[
       B_0\ge h_1\left(\sqrt{1-w^{-2}}-1/w\right).
\]
In the cyclic case $w\ge\varepsilon$ gives $B_0>.198$,
and $w\ge\varepsilon^3$ gives $B_0>.296$.
Since the positive bound on each transform is at most
$2/\sqrt{52}$ when even and $1/\sqrt{39}$ when odd,
we need only consider $l=1$. But
$h_1\sqrt{1-1/w'^2}\le1/\sqrt{39}$ by the reciprocal
bound. Thus $w'<1.18$ and $\delta<7.8$.
On the extensions of $\chi,\psi$ the two pairs of codegrees
are $3(1+u^2)$ with $u^2=1+Lu$, for $L=a+c-e,a+b-c$
respectively. Each nonzero $L$ would require a quadratic
subfield, necessarily $F$. This contradicts saturation
at thirteen by $h_0-h_1$ in the reciprocal projection
(Theorem~\ref{li:fourier}). Hence $c=a+b,e=2a+b$,
so $\delta\ge3(1+t)$, impossible.

In the biquadratic case $w\ge\varepsilon^2$ gives
$B_0>.276$. Three cannot divide $d$ since three splits
in $F$ and does not divide $4+\delta^2$. Hence except for
five and eight we have $d\ge17$ when odd, $d\ge28$
when even. Both contradict
\[
           B_0\le\frac{(2,d)}{2\sqrt d}(1+1/\sqrt{13}).
\]
For five and eight the quadratic extension is nonsplit
at both primes over three. At those primes the residues
of $\delta$ are exactly the two values $L$ modulo three,
so neither is zero. For clarity consider one complementary
pair, with $u^2=1+Lu$ and other root $u'$. For its
quadratic character, the Fourier sum of $1/f$ is
twice the difference of the two reciprocals. Both
rows contribute, and the normalization in
Theorem~\ref{li:fourier} is $1/4$. Thus its
contribution to the squared projection is
\[
 \frac24\left(2\left(\frac1{3(1+u^2)}
             -\frac1{3(1+u'^2)}\right)\right)^2
            =\frac{2L^2}{9(L^2+4)}\ge\frac2{45}.
\]
The mode of conductor thirteen is already saturated
by $h_0-h_1$, and at $13d$ the whole bound is at most
$1/65$. Hence both pairs contribute at $d$, with
sum at most $1/d$. For $d=8$ we have $|L|\ge2$,
which gives a sum at least $2/9>1/8$.
For $d=5$ we must have $|L|=1$ on both pairs.
Indeed the next possible value is four and
$2/45+8/45>1/5$.

On a pair the second numerator is $1+su$, with $s$
odd as in Section~\ref{sec:pnine}. The same difference
calculation for $(1+su)/(3(1+u^2))$ gives the
contribution $2(2s-L)^2/(9(L^2+4))\ge2/45$.
Applying Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} to the second word
on the two modes gives
\[
             B_0\le\tfrac12\left(\sqrt{1/5-4/45}
                                           +1/\sqrt{65}\right)<.229 .
\]
These contradictions prove the theorem.
\end{proof}
\section{The remaining subcategory of irrational simple dimensions in rank four}
\label{sec:tythree}

\begin{theorem}\label{thm:tythree}
A rank-eight category containing a Tambara--Yamagami
subcategory on three lines has a nontrivial universal grading.
\end{theorem}

\subsection{The field and spherical descent}
Suppose the universal grading is trivial. Write $1,g,g^2,Y$
for the subcategory $\cB$, with $Y^2=G=1+g+g^2$ and
$t=d_Y=\sqrt3$. Put $F=\Q(t)$, $\varepsilon=2+t$.
The action calculation in Section~\ref{sec:threebase}
still applies. There is no two-vertex component since
three is not a square, and $a=c=0,b=1$. Retain the
letters $Q_i,Q,P$, with $Q^*=Q$, $P=YQ$, $Q_i=g^iQ$,
$Q_i g=Q_{i+\delta}$. Then
\[
 Q^2=1+\sum r_i Q_i+H P,\qquad
 P^2=G+3H P+r\sum Q_i,\qquad r=\sum r_i,
\]
and $Q_i^*=Q_{-\delta i}$. Put
\[
   x=d_Q,\quad z=(r+Ht)/2,\qquad w=\sqrt{1+z^2}.
\]
Thus $x=z+w$, $D=6(1+x^2)$. We have $H>0$ by
Theorem~\ref{thm:sixbase} applied to the six objects
remaining after deleting $Y,P$, if they form a subring
with $x>1$. Indeed that theorem would require $x=\phi$
and the product with Fibonacci, which is graded in this
case. For $x=1$ we also have a grading. Moreover $r>0$,
since otherwise $P$ generates a near-group subcategory
and Theorem~\ref{thm:threebase} applies. None of its five
rings has a simple of dimension $\sqrt3$.

As before $x\notin F$ by its trace and norm, so
$K=F(w)$ is biquadratic, and
\[
  w/w'=\varepsilon^j,\qquad j>0,\qquad
  z'=(r-Ht)/2,\quad w'=\sqrt{1+z'^2}.
\]
If $\delta=-1$ all $r_i$ are equal. For $\delta=1$ let
$L=r_0-r_1$, where $r_1=r_2$.
We first claim the coefficients are uniform also for this
sign.

\paragraph{The complementary characters.}
If $L\ne0$, the same codegree calculation as in
Section~\ref{sec:threebase} gives $|L|=1,2$ and the
corresponding pair of conductors is $(5,60)$ or $(8,24)$.
At eight the quadratic extension of $F$ is nonsplit at
three, so $r_s$ in the signed square is nonzero modulo
three. Here the neutral action on the signed lifts is
unchanged as before, since $\cB$ is positive. Thus
$L_s\equiv r_s\bmod3$ is nonzero and must also give the
quadratic field of conductor eight. Then $O,T\ge2/9$,
contrary to $8(2O+T)\le4$.

At five we need the identity $\widehat y_5=-3\widehat p_5$
for the third word, now before spherical descent.
The argument of Section~\ref{sec:threebase} applies with
ordinary minus targets. We spell out the combined bound
used here. Use the vacuum Fourier vector $A$ from
Lemma~\ref{lem:third}, taking source $A^+$ for $S$ and
$A^-$ for $(R_3+R_{-3})/2$. These are exchanged by the
local twist at two, with its odd powers having the same
effect. The targets are twist-fixed. In the Bruhat
factorization away from three, the dyadic right upper
unipotent for either third word has odd parameter, so
the same source as for $S$ enters the local $S$-factor.
There is no conductor at two. The eigenvalues at three
now give exactly the bound $4/\sqrt5$ in
\cite[(7.5)]{R7} for the combination with coefficients
$6,2$. The ordinary complementary coordinates for the
third word are zero, since the difference of the real
third traces on $Q_0,Q_1$ is in $(3/2)\Z$, as before.
Those for $6S$ exhaust the bound. Thus
$|\widehat p_5|\le1/(3\sqrt5)$ by the separate third
estimate. Consequently
\[
   \frac{z}{3w}\le\frac1{3\sqrt5}+\frac1{\sqrt{30}},
\]
which fails for $j\ge2$ since
$z/w\ge\sqrt{1-\varepsilon^{-2j}}$.
At $j=1$ comparing $4+(r+Ht)^2$ with a rational
multiple of $\varepsilon$ gives $(r-2H)^2=H^2-4$.
Thus $(r,H)=(4,2)$ and the field contains $\sqrt2$,
not $\sqrt5$. This proves uniformity.

\paragraph{Three candidate fields.}
The prime above three splits in $K/F$ since
$3\mid r$ and $4+(r+Ht)^2$ reduces to one.
Write $K=F(\sqrt n)$ with $n>1$ square-free and prime
to three. Thus $n\equiv1\bmod3$. In addition $3\mid j$.
Indeed $4w^2$ is a rational multiple of $\varepsilon^j$,
and hence an integer multiple since $\varepsilon$ is a unit.
Modulo three in $\Z[t]$ this product is one, whereas
$(2+t)^j\equiv(-1)^j(1-jt)$.

Put $v=z/w$ and $v'=z'/w'$, so $v>.9998$.
Write $d,d'$ for the conductors of $\sqrt n,\sqrt{3n}$.
Then
\[
 \widehat p_d=-(v+s v')/6,\qquad
 \widehat p_{d'}=-(v-s v')/6
\]
for some $s=\pm1$. The bound
$v/3\le\sqrt{(2,d)/d}+\sqrt{(2,d')/d'}$ leaves
\[
       (n,d,d')=(7,28,21),\ (10,40,120),\ (13,13,156).
\]
Indeed for $n\ge19$ use the three residue classes as at
the end of Section~\ref{sec:threebase}.

We next show that there is a positive conjugate.
In the signed square the same splitting forces $3\mid r_s$,
and the ratio of the two positive square roots $w_s,w_s'$
is again a power of $\varepsilon$ with exponent divisible
by three, possibly zero or negative. Let $W\ge w_*$ be
these two roots in decreasing order. The coefficient
bounds give $W\le w$. Also $W w_*\ge ww'$ by the integral
norm of $w_s/w$.
On the two embeddings the neutral terms in the second
differences have absolute coefficients $|1\pm\sqrt3|/6$.
The exterior coefficients are at most $(3+\sqrt3)/6$.
If $w_*\ge\varepsilon^{3/2}$, one of the two absolute
differences is at least
\[
   \frac{1+\sqrt3}{6}\sqrt{1-\varepsilon^{-3}}
         -\frac{3+\sqrt3}{6\varepsilon^{3/2}}>.34 .
\]
But Corollary~\ref{li:dyadic} bounds each by
$\big((2,d)/\sqrt d+(2,d')/\sqrt{d'}\big)/2<.299$.
Hence $w_*<\varepsilon^{3/2}$.
We have $W/w_*\le w/w'$ since $w_*\ge w'$.
Strict inequality would force
$w_*^2\ge\varepsilon^3 w'^2$ by the step of the exponents.
Thus $W=w,w_*=w'$. The intrinsic dimension is a
Galois conjugate of $D$, proving the assertion.

In the positive category $v/3\le1/\sqrt d+1/\sqrt{d'}$
excludes ten. We keep the letters just used and put
$\ell=n=7$ or $13$.

\subsection{Separating the lines and the square root}
Let $Z$ be a central simple. Use the forgetful functor to
$\cC$ and write
\[
 q_Z=S_{1,Z}=\frac{a_Z+b_Z t+(c_Z+e_Zt)x}{6(1+x^2)}
\]
where $a,b,c,e$ count lines, $Y$, orbit objects and $P$,
respectively. Write $\tau$ for the nonidentity automorphism
over $F$ and $U$ for the translated vacuum. Then
\begin{equation}\label{eq:tytau}
      q_Z+\tau q_Z=(a_Z+b_Z t)/6,\qquad
                 S_{U,Z}=\tau q_Z .
\end{equation}

The possible twists over lines are cube roots. Over $Y$
they have dyadic order eight and total order dividing
twenty-four. For details, for each neutral simple $J$
the measure on twists assigning mass $[FZ:J]q_Z$ has the
same moments as in the center of $\cB$, by the indicator
formula. The moments determine the measure. For $Y$, use
\cite[Proposition~4.1 and (35)]{GNN}. The three quadratic
refinements on $C_3$ give a normalized Gauss sum $\pm i$
and two copies of it times the same nontrivial cube root,
up to the overall Tambara--Yamagami sign. Taking the two
square roots gives two twists of order eight of mass
$t/6$ each and two of order twenty-four of mass $2t/6$
each. For a nonidentity line the three masses are $1/3$
by triviality of the pointed associator. In particular
$a_Zb_Z=0$. Galois conjugation preserves each twist
dividing twenty-four since units square to one modulo
twenty-four. Using \eqref{eq:tytau}, at those four twists
over $Y$ the sums of $b_Z^2$ are $2,2,4,4$. At either
primitive cube root the sum of $a_Z^2$ is eight.
Indeed $\tau$ permutes each set without signs by the
nonzero rational or $t$ coefficient in the relative sum.
More generally the full Galois action preserves $a,b$,
and its sign at these labels is the sign on $a+bt$.
This follows by applying the automorphism to the
relative sum, since $\tau$ commutes with it.

For $a+b>0$ set
\[
  A_Z=\frac{q_Z-\tau q_Z}{q_Z+\tau q_Z},\qquad
  M_Z=\frac{4 A_Z^2}{1-A_Z^2}.
\]
The number $M_Z$ is a totally nonnegative algebraic
integer in $F$. Indeed it is $R+R^{-1}-2$ for
$R=\tau q_Z/q_Z$. This is a totally positive unit by
the sign observation, the fusion eigenvalue at $U$ and
conjugation by $\tau$. If $A_Z\ne0$ and $M_Z$ is rational
then $M_Z\ge3$, since $A_Z\notin F$ and the values one
and two would give $\sqrt5$ and $\sqrt3$ respectively.
If $M_Z$ has distinct conjugates then
\begin{equation}\label{eq:tytwo}
   A_Z^2+(A_Z')^2
   =\frac{2\operatorname{Nm} M_Z+4\Tr M_Z}
          {\operatorname{Nm} M_Z+4\Tr M_Z+16}\ge\frac25 .
\end{equation}
The prime uses the embedding negating $t$ and fixing
$\sqrt\ell$. The inequality follows from norm at least
one and trace at least two.

Let $v_d,v_{d'}$ be the normalized Fourier vectors of
the four vacuum labels for the two indicated characters.
At a label with $a+b>0$, the two coordinates of
$S v_d,S v_{d'}$ are
\[
       \frac{a+bt}{12}(A_Z\pm A_Z')
\]
up to interchange and signs. For lines the plus sign is
at $d$. In particular the sum of the two squared
coordinates is $(a+bt)^2(A_Z^2+(A_Z')^2)/72$.

\paragraph{A dyadic saving.}
We show that all labels with $b>0$ have $A_Z=0$.
For $i=d,d'$ project $v_i$ to dyadic level four if
$4\mid i$, and to dyadic level two otherwise. The
squared norm of this part is at least
$\sqrt i|\widehat p_i|$. Indeed the twist-one
compression of $S$ has norm at most $1/\sqrt i$ and
is supported on that level at two by the local averages
(Lemma~\ref{li:shell}). This projection commutes
with $S$, and cannot contribute to twists of dyadic
order eight. The labels over $Y$ have twist prime to
$\ell$, so the local estimate at $\ell$ gives
\[
   \sum_{b_Z>0}|(Sv_i)_Z|^2
        \le (1-\sqrt i|\widehat p_i|)/\ell .
\]
The two upper bounds add to less than $.060$.
Indeed $|\widehat p_d|+|\widehat p_{d'}|\ge v/3$.
At seven also $|\widehat p_{28}|\ge v/3-1/\sqrt{21}$
and at thirteen $|\widehat p_{156}|\ge v/3-1/\sqrt{13}$.
A rational nonzero $M_Z$ would cost at least
$2\cdot3(6/7)/72$ by its two translates.
Distinct conjugates require four translates and cost
at least $4\cdot3(2/5)/72$ by \eqref{eq:tytwo}.
Both are too large. This proves the claim.
In particular $z\in\Z[t]$, since there exists a label
with $b_Z=1$ and then $c_Z+e_Z t=t z$ by
\eqref{eq:tytau}. Thus $r,H$ are even.

\subsection{The two nonidentity lines}
The four vacuum labels all have $a=1$ by
\eqref{eq:tytau}. They contribute exactly $|\widehat p_i|^2$
to the sum of $|(Sv_i)_Z|^2$ at twist one. All other
unit-induction constituents have $A_Z=0$, by the rational
codegrees six in the commutative case and three on the
matrix block otherwise. This exhausts the labels over
lines at twist one. Indeed the unit contributes mass one
and each nonidentity line contributes $1/3$. Thus
\eqref{eq:tytau} gives $\sum_{\theta_Z=1}a_Z^2=12(1+2/3)=20$.
The vacuum labels
contribute four and the other induction labels contribute
$4\cdot2^2$ or $4^2$, respectively.
We deal with the nonidentity lines by projecting onto cube-root twists. For $i=d,d'$
this costs at most $(i,9)/i$ by Lemma~\ref{li:projection}.

When $\ell=13$, these two bounds, after the vacuum
contributions, add to less than $.030$, using
$|\widehat p_i|\ge v/3-1/\sqrt{j}$ for the other conductor
$j$. In particular any $a\ge2$ with $A_Z\ne0$ is
impossible. Its conjugates cost at least $4\cdot4(2/5)/72$
in the case of distinct $M_Z$ and $2\cdot4(6/7)/72$
in the rational case.

When $\ell=7$ we use a bound at an individual primitive
cube root $\xi$. For the vector $v_{21}$ the mass
there is at most twice that at twist one, hence at most
$2/21$. To see this, first project onto the twist-one
space away from three after $S$. At three, the mass on
all cube roots is the squared norm of the projection onto
level three of the source. The mass at one is one third
of that same norm. Indeed the two averages use the lower
unipotents divisible by three and all lower unipotents,
respectively. For the first assertion use triangular
factorization on the upper-fixed source, and for the
second cancel the unit parameters by the nontrivial
diagonal character as in Lemma~\ref{li:projection}.
At $28$ the remaining mass on all cube roots after
the vacuum is at most
\[
            1/28-(v/3-1/\sqrt{21})^2 <.0225 .
\]
A label with $a\ge2$ and nonzero $A_Z$ at a primitive
cube root must have $a=2$ and an orbit of size two since
the sum of $a^2$ there is eight. Thus $M_Z$ is rational.
Only one of the two transforms is nonzero there, and the
pair costs $2 A_Z^2/9\ge2/21$. This requires equality
at $21$.

\paragraph{A single line in the restriction.}
It remains to check that if $a=1$ over a nonidentity line
and $A_Z\ne0$, then again $\ell=7$ and equality is required
at $21$. This is only an issue if $\delta=1$. Otherwise
centrality of the restriction, on commuting with $Q$,
forces equal coefficients at $g,g^2$.

Use the relative center $\cE=Z_{\Vec_{C_3}}(\cC)$ as in
Lemma~\ref{lem:relativeCodegrees}. All simples have
three lifts. The nine lines form the central group
$H_0=C_3\times\widehat C_3$, by the relative crossings.
Let $T_0,R_0$ denote the self-dual lifts of $Y,Q$.
They exist uniquely since duality inverts the character
line acting on each fiber. We have
\[
    T_0^2=\sum_{h\in\Gamma}h,\quad |\Gamma|=3,\qquad
    R_0^2=1+B R_0,\quad
    B\in\Z_{\ge0}\{H_0,hT_0:h\in H_0\} .
\]
Indeed $\Gamma$ is the stabilizer of $T_0$, projecting
bijectively onto the three lines. The product $R_0T_0$
is a character translate of $T_0R_0$. Squaring the
commutation relation at $T_0^2$ shows this character is
trivial since characters act freely over $Q$. Thus
$\cE$ has commutative ring, the regular extension of the
ring on $H_0,hT_0$ by $R_0$. In particular $B=B^*$.

Index the characters of this subring by their restriction
$\chi$ to $H_0$. For $\chi|_\Gamma=1$ there are two
choices $T_0\mapsto\pm t$ of codegree eighteen, and
otherwise just $T_0\mapsto0$ of codegree nine. In either
case the two extensions have $R_0$-values $u$ with
$u^2=1+\chi(B)u$, and codegree multiplied by $1+u^2$.
Here $\chi(B)$ denotes the extended evaluation. It belongs
to $\Z[t]$ by self-duality and the real sums of cube roots.

Under the center equivalence with
$Z(\cC)\boxtimes Z(\Vec_{C_3})^{\rm rev}$ the induction
label of an extended character is a pair $(Z,L)$
with $L$ a central line, $\theta_Z=\theta_L$ and
\[
 q_Z=\frac{3}{f_{\rm ext}},\qquad
 \chi|_{H_0}\text{ given by monodromy with }L
              \text{ in the reversed pointed center}.
\]
Indeed $H_0$ consists of the images of the second factor
lines, and the character formula is
$S_{(Z,L),(1,L')}/S_{(Z,L),1}$. This also explains the
parametrization without a choice of identification of the
second factor with its dual. The underlying action is the
one in Lemma~\ref{lem:relativeCodegrees}. Thus every label
over a line occurs and one with $a=1$ occurs once, since
the maps over the given line form a one-dimensional space
with just one character.

The codegree-eighteen choices give $a=1$ and the
codegree-nine choices give $a=2$. In fact $\tau$ over
$F$ exchanges the roots unless $u\in F$. In that case
$q_Z$ is rational by \eqref{eq:tytau}, so $u^2$ is a
rational unit and equals one. In either case the assertion
follows by the relative sum. For the nontrivial characters
of $H_0/\Gamma$ the corresponding lines $L$ are dual,
with the same twist. They lie over nonidentity lines since
$\Gamma$ projects bijectively to $C_3$ and hence the
annihilator of $\Gamma$ meets the character lines
trivially under monodromy. Consequently the eight resulting
$a=1$ labels have the same primitive cube-root twist.
They use the two conjugate parameters
\[
                    A\pm B_1\sqrt3,\qquad A,B_1\in\Z ,
\]
obtained at $B$, since the two inverse characters give
the same evaluations. They have the same squared
coordinates at each of $v_d,v_{d'}$ after $S$, by the
action interchanging $t,-t$ and the two roots, with
equal evaluations counted separately. Moreover $3\mid A$
since its residue modulo three equals $r\bmod3$ by
reducing cube roots to one.

At thirteen the eight contributions for nonzero $A_Z$
would cost at least $8(2/5)/72>.030$ in total.
At seven they give
\[
 |A_Z+A_Z'|<\sqrt{18\cdot .0225},\qquad
 |A_Z-A_Z'|\le\sqrt{18\cdot2/21}.
\]
In particular $|A_Z|,|A_Z'|<.974$ and
$|A|+|B_1|\sqrt3<8.61$ by
$M_Z=(A+B_1\sqrt3)^2$ at one choice of embedding.
If $A B_1\ne0$, the possible pairs of absolute values
are $(3,1),(3,2),(3,3),(6,1)$. The norms of
$4+(A+B_1\sqrt3)^2$ are respectively
$148,193,628,1417$, none square, contrary to the
biquadratic field (the two roots $u$ belong to $K$
since $u^2$ does and $\chi(B)\ne0$). Otherwise $M_Z$
is rational and again the eight labels contribute at
least $8(3/7)/36=2/21$ at just one of the two types.
This proves the required equality assertion.

\subsection{Excluding equality and finishing the proof}
If equality occurs at $21$ over a primitive cube root,
then the twist-one projection of $Sv_{21}$ has full
allowed mass $1/21$. In particular $v_{21}$ is invariant
at two. Indeed the local compression at two has norm
at most $1/2$ off invariants and the remaining norm
bound is $1/\sqrt{21}$. Hence the second transform
equals $-\widehat p_{21}$ by Bruhat at the odd primes,
since $(21/2)=-1$.

Write $\nu=\nu_2(Y)$, $S_0=\sum\nu_2(Q_i)$,
$\nu_P=\nu_2(P)$. Thus $S_0=\pm1,\pm3$ by duality or
conjugation. We have $\nu=-1$. If positive the first
second-indicator difference would exceed $.439$ in
absolute value, since $w\ge\varepsilon^3$, contradicting
the upper bound $.299$ above.
The vanishing of the sum of the two transforms at
twenty-one now says
\[
           \frac{S_0+t\nu_P-(2-t)z}{w}\in\sqrt7\,\Q .
\]
Indeed the expression is six times the corresponding
difference over $F$, and only the character of conductor
twenty-eight remains in it.

Write $j=2k+b$ with $b=0,1$. The ratio $w/w'$ shows
\[
   w=\sqrt7\, u(1+t)^b\varepsilon^k,\qquad
   z=C+A(1+t)^b\varepsilon^{k+1},\qquad
   C=(2+t)(S_0+t\nu_P)
\]
with $u,A\in\Z$. For the first equality $w/\sqrt7$ lies
in $F$ and its square is a rational multiple of
$\varepsilon^j$ with $(1+t)^2=2\varepsilon$. Taking
the positive square root makes the remaining coefficient
rational, since the only alternative would be a rational
multiple of $t$ and the square is a unit at three.
Both asserted integers follow by primitivity and
integrality. Here $w^2=1+z^2$ and seven is unramified,
so $w/\sqrt7$ is integral. If $b=1$, reduction modulo
two gives $z^2=0$ and $w^2=0$, impossible.

Here is the small congruence check for $b=0$. Negate
$C,A$ together as needed. In the last two columns we
give the residues of $k$ modulo four allowed by
$1+(C+A\varepsilon^{k+1})^2=7u^2\varepsilon^{2k}$
modulo sixteen and seven, respectively.
\[
 \begin{array}{c|cc}
 C&16&7\\\hline
  5+3t&1&0,3\\
  1+t &3&0\\
  9+5t&1&0\\
  3+t&3&0
 \end{array}
\]
To verify the entries divide the equation by
$\varepsilon^{2k}$. For $k=0,1,2,3$ write
$C\varepsilon^{-k}=a+bt$, $\varepsilon^{-k}=c+dt$.
Check the two residues
\[
       2\big(cd+(a+2A)(b+A)\big)=0,\qquad
       c^2+3d^2+(a+2A)^2+3(b+A)^2\in7\cdot\{\text{squares}\}.
\]
Modulo sixteen take $A=0,\ldots,7$ and squares
$0,1,4,9$. Modulo seven use
$C+A\varepsilon^{k+1}=\pm3t$. Four exponents suffice
since $\varepsilon^4=97+56t$ reduces to $-1$ modulo
seven and to one modulo eight. Thus equality is impossible.

We have proved that outside the four vacuum translates,
every label over $\cB$ satisfies $\tau q_Z=q_Z$.
Choose a label $W$ of twist order divisible by $\ell$
on which $Sv_{d'}$ is nonzero. Such a label exists by
the local projection bound $1/\ell$ on the other twists.
For a label over $\cB$ with $\tau q_Z=q_Z$, the modular
codegree $1/q_Z^2$ is a unit at $\ell$ by
\eqref{eq:tytau}. Its coordinate line is consequently
fixed by the local factor at $\ell$, by the residue
argument of Proposition~\ref{prop:thirdlift}. In particular
$S_{W,Z}=0$ there.

Only the four vacuum labels contribute to the diagonal
entry at $W$ of $1+N_U$, since the eigenvalue vanishes
at $a_Z=b_Z=0$. We have $q_W=(c_W+e_Wt)/(12w)$.
The two vacuum labels over the first embedding contribute
$(2+x^2+x^{-2})q_W^2$, and the other two its conjugate.
Hence
\[
            (1+N_U)_{W,W}=(c_W^2+3e_W^2)/18 .
\]
Integrality forces $3\mid c_W,e_W$, successively modulo
three and nine. Thus $q_W$ is integral at three, since
$w$ is a unit there. Its reciprocal squared, an algebraic
integer, is a unit at three. Thus $W$ forms a singleton block by Corollary~\ref{li:boundary}.
The local group at three preserves its line by
Corollary~\ref{cor:localgraph}, and the twist of $W$ has order
prime to three by Corollary~\ref{li:boundary}. In the canonical
lift of the center the upper unipotents therefore act trivially
on this line. So do their lower conjugates, hence also the
central diagonal $-I$. The character of $v_{d'}$ is odd at
three, and $S$ commutes with this
local diagonal. This contradicts $(Sv_{d'})_W\ne0$ and
proves Theorem~\ref{thm:tythree}.%

\subsection{Rank three and a consequence for the subcategory lattice}
\begin{proposition}\label{prop:shortbase}
A rank-eight fusion category has no rank-three subcategory
with a nonintegral simple dimension. If it has trivial universal
grading and a proper fusion subcategory with a nonintegral
simple dimension, it contains a Fibonacci object or its ring
is $H_8$, one of \eqref{eq:twins}, or one of the two rings
with identified lines in Theorem~\ref{thm:pairfinish}.
\end{proposition}
\begin{proof}
For the three-dimensional field algebra of $\mathcal P_5$
use divisibility of the total rank by three.
For $C_2+m$ with $m=0,2$ the matrix of the nonline on
each exterior component has on line invariants the two roots
of $t^2=2+mt$, with equal multiplicity. The Perron root is
simple, so the component has two line orbits.
Two vertices would require a symmetric matrix with
off-diagonal square $2+i(m-i)$, $0\le i\le m$, none
square. Thus each component has three or four vertices
and they cannot fill the five positions.
This completes the rank-three list \cite[Theorem~1.1]{R3}.

Use Theorems~\ref{thm:irrone}, \ref{thm:sixbase},
\ref{thm:fivebase} for ranks seven through five.
For rank four the only remaining entries without a
Fibonacci object are treated in
Theorems~\ref{thm:pairfinish}, \ref{thm:threebase},
\ref{thm:pnine}, \ref{thm:hfour} and \ref{thm:tythree}.
For rank two use \cite[Theorem~1.1]{R2}.
\end{proof}

\rankchapter{fibmatrix}{Fibonacci objects and exceptional subcategories}{%
We begin with the action of a Fibonacci object. Its commutation
relations and the possible dimensions of the other simples lead
to a two-orbit construction over Fibonacci and semion
and to a modular problem of rank $36$. The last sections treat
exceptional inclusions and the quaternion case.}
\section{A noncentral Fibonacci object}\label{sec:fibmatrix}

\begin{theorem}\label{thm:fibmatrix}
If a noncommutative rank-eight Grothendieck ring contains a
Fibonacci object, it is the crossed product exchanging the two
Fibonacci factors, the graded extension of $T$ in
Proposition~\ref{prop:irrsix}, or $H_8$.
\end{theorem}
Theorem~\ref{thm:irrgraded} and its proof cover nontrivial
universal gradings. In the ungraded case we show that there
is a subcategory of type $T$.

\subsection{A square and two pairs}
A Fibonacci class $f$ cannot be central in the ring, since it
would have irrational trace on the unique matrix block.
Its left action consists of four pairs. As in the proof of
\cite[Proposition~14.2]{R6}, a right off-diagonal
block commutes with the Fibonacci matrix, hence is zero or
the identity by the matching condition. The two diagonal
blocks adjacent to an identity block are scalars zero and
one. One left pair is already $1,f$. Thus the basis is
\[
   1,\ f,\ P,\ fP=Pf,\ X,\ fX,\ Xf,\ fXf .
\]
Both $P,X$ are self-dual by their positions in the two
matchings. Set
\[
 r=d_P,\quad x=d_X,\quad F=\Q(\sqrt5),\quad n=2+\phi,
 \qquad D=n(1+r^2+nx^2).
\]
In the signed quotient choose the lift satisfying $f^2=1+f$,
then use the indicated products as lifts. They agree on the
commuting pair by their dimensions, and the matchings with
these choices are the very same. In particular this quotient
also has a matrix block, and an irrational Fibonacci trace
again rules out a scalar action there.

\begin{lemma}\label{lem:fibnorm}
In either order let $b$ be its matrix codegree. Over $\phi$
there are two scalar characters, of codegrees $D_1,D_2$.
Their values $r_i,x_i$ on $P,X$ satisfy
\begin{equation}\label{eq:fibnorm}
 \begin{aligned}
 D_i&=n(1+r_i^2+n x_i^2),&
 \frac1{D_1}+\frac1{D_2}&=\frac1n-\frac1b,\\
 1+\lambda r_i+h x_i&=0,& b&=n(1+\lambda^2)+h^2
                 \qquad(\lambda,h\in\Z[\phi]).
 \end{aligned}
\end{equation}
At $\phi'=1-\phi$ use conjugate coefficients.
For $b\le20$ the possibilities, up to separate signs, are as follows.
\[
\begin{array}{c|rrrrrrrrrrr}
 b&4&5&6&9&10&11&14&15&16&19&20\\\hline
 \lambda&0&\phi-1&\phi-1&\phi-1&\phi-1&\phi-2&\phi-1&
          \phi&2\phi-2&\phi-2&2\\
 h&\phi-1&0&1&2&2\phi-1&1+\phi&3&
             \phi-3&1+\phi&3\phi-1&\phi-3
\end{array}
\]
\end{lemma}
\begin{proof}
Use a star model with $M_f=\operatorname{diag}(\phi,\phi')$.
Then $M_P$ is diagonal with conjugate entries $\lambda,\lambda'$.
Indeed use the integral traces at $P,fP$ and integrality of
eigenvalues. Similarly the first diagonal entry of $M_X$ is
$h/n$ with $h$ integral since $n=\sqrt5\phi$.
By trace orthogonality the three rows
\[
          (1,r_1,x_1),\quad (1,r_2,x_2),\quad
          (1,\lambda,h/n)
\]
are orthogonal with weights $1,1,n$ and squared lengths
$D_1/n,D_2/n,b/n$. The number of scalar rows over either
root follows from the left action. The rows are real since
$P,X$ are self-dual. At the first coordinate orthogonality
gives the reciprocal sum. For the table write $\lambda=a+c\phi$,
$h=u+v\phi$. The two equations are
\[
   b=2+2a^2+2ac+3c^2+u^2+v^2,\qquad
   0=1+(a+3c)^2-5c^2+2uv+v^2.
\]
Take $0\le c\le2$ by the first equation and choice of sign.
For $v>0$ use $1\le v\le4$ and solve the second equation
for $u$, retaining $u^2+v^2\le18-2a^2-2ac-3c^2$.
For $v=0$ the second equation fixes $(a+3c)^2$.
\end{proof}

At $b=4$ in the ordinary order we have $x_i=\phi$ for both
rows over $\phi$ by positivity on the dimension row.
The two matrices $M_f,M_X$ are Fibonacci matrices satisfying
$M_XM_fM_X=M_fM_XM_f$. Indeed $h=1-\phi$, so
$\tr M_X=1$, $\tr M_f M_X=-1$ and its off-diagonal entry
has squared modulus $4/5$ by orthogonality on the square.
This gives the braid relation by multiplication. The scalar
rows also satisfy it. Hence we obtain $T$, and
Theorem~\ref{thm:tt} applies.

At $b=5$ the scalar values of $P$ are those of $f$, and
$M_P$ has entries $\phi',\phi$. Thus $P$ is Fibonacci.
The action of $P$ on the four exterior vertices commutes
with left and right $f$. It is right multiplication by $f$,
also seen on all blocks in the relation $PX=Xf$.
Consequently
\begin{equation}\label{eq:fibswap}
  X^2=1+(1+fP)(l+mf)X,\qquad x-1/x=n(l+m\phi).
\end{equation}
Indeed the square commutes with $f$, its inner part is
$1$ by reciprocity and the kernel of multiplication by
$f-P$ on the two-factor ring is $(1+fP)\Z[f]$.
Here $l,m\ge0$, and they are not both zero in the ungraded case.
The same formula with signed coefficients holds in the signed
order since $PX=Xf$ there by the matching and $P^2=1+P$
with the consistent sign. To see the sign, choose the
Fibonacci lift of $P$. The dimensions of the two Fibonacci
lifts have equal absolute value by $PX=Xf$ downstairs, hence
are the same root and the lifts agree in this relation.

\subsection{The quadratic case}
By Proposition~\ref{li:fields} the field $K$ is $F$ or quartic.
If $K=F$ then \eqref{eq:fibswap} is impossible. The positive
unit $x\in\Z[\phi]$ has $x-1/x$ rational or of trace zero,
whereas $n(l+m\phi)$ is irrational and of positive trace.

We can assume $b\ge6$ in the ordinary order. Neither $P$ nor
$X$ is a line. If $X$ is a line then it conjugates $f$ to a
second Fibonacci class, necessarily $P$ by the distinct
left and right matchings. This gives the graded crossed
product. If $P$ is a line then $PX=X$ by the matchings.
Thus $\lambda=1$ since $M_X$ has nonzero off-diagonal
entry. But $b=2n+4/x^2\le 2n+4$ excludes this by the table.
It follows that $r,x\ge\sqrt2$ and $D\ge n(3+2n)>37$.

Write $D_1=D,D_2=H$. Then $H\in F$, $H/n$ is integral and
$H/H'=\phi^{2j}$ for an integer $j$. We have
\[
       0\le 1/D'-1/D\le1/\sqrt5
\]
by the nonconstant projection (Theorem~\ref{li:fourier}) on the
quadratic dimension orbit. Only the ordinary Perron pair is
needed in the target, as in \cite[\S11.1]{R7}. The difference
of the two reciprocal sums in \eqref{eq:fibnorm} is exactly
$1/\sqrt5$, whence $j\ge0$. Moreover
\[
 \phi^{2j}\le
   \frac{1/n'-1/b}{1/n-1/b-1/37}<\phi^4
\]
(the maximum is at six). Thus $H$ is a positive integer
multiple of $5$ or of $n$, respectively, and $H<12.2$.
Substituting $H=5,10,2n,3n$ into
$0<1/n-1/H-1/b\le1/37$ and using Lemma~\ref{lem:fibnorm}
gives
\[
 \begin{array}{c|l}
 H& b\\\hline
 5&14,15,16,19,20\\
 10&6\\
 2n&\text{none}\\
 3n&6
 \end{array}
\]
The ratio $D/D'$ must be an even power of $\phi$. In the
first row $14,16,19$ give ratios respectively in
$(91,92),(33,34),(19,20)$, so are discarded.
For the others the short norm calculation is
\[
\begin{array}{c|c|c}
 (b,H)&D/n-1=r^2+nx^2&(r,x)\\\hline
 (6,10),(15,5)&4\phi^4&(\phi,\phi^2),\ (\phi^3,\phi)\\
 (6,3n)&5+6\phi&\varnothing\\
 (20,5)&3+4\phi&\varnothing
\end{array}
\]
For instance $1.414<x<2.76$, $|x'|<.97$ by the two
equations, so $x=\phi$ or $\phi^2$ by taking their difference.
Take the two square roots for $r$ in $F$ and require integrality.

In the first pair $P$ is Fibonacci by dimension and
$[P^2:f]=0$. On the exterior square $P$ acts by left
or right $f$ since its matrix commutes with both matchings.
Indeed it takes $X$ to a single vertex $fX$ or $Xf$
by the Fibonacci rule and dimensions, which determines
the whole action. Right $f$ would give $PX=Xf$, and then
$M_P$ has first entry $\phi'$ by the off-diagonal entry
of $M_X$. This requires $b=6$ in the two rows under
consideration and violates $1+\lambda r+hx=0$. For left
$f$ the inner part of $X^2$ is $1+fP$ by reciprocity.
The remaining dimension divided by $x$ is $2\phi-2$,
impossible in the nonnegative Fibonacci cone.

In the second pair $X$ is Fibonacci by $[X^2:f]=0$ and
dimension. The object $XfX$ is simple since
$\tau((1+X)f(1+X)f)=1$. If it is $fXf$ we have $T$.
Otherwise it is $P$ and the last word is $fP=Pf$.
Here the two Fibonacci seeds can be taken positive
simultaneously. Indeed if their signed dimensions were
different roots, squaring the dimensions of the eight
simple words and summing would give $E=10$. But
$\operatorname{Nm}_F(D)=225$ and $E/D$ is integral.
For the same root take a Galois conjugate if necessary.
Now \cite[Corollary~1.7]{HL} allows only lengths two and
three for a finite pair of distinct positive generators.
This rules out the last word of length four.

\subsection{Two signed moments in the quartic case}
Suppose $[K:\Q]=4$. We write $b_0$ for the ordinary
matrix codegree, $b$ for the signed one. We have
$b\ge b_0\ge5$ by the preceding reduction and
\cite[Lemma~2.1]{R7}, since the only complementary block
is rational in either order.

We give some details on the use of the signed estimates.
Choose the embedding with signed $f$-dimension $\phi$ and
let $j$ be the nontrivial automorphism over $F$.
Use $q=1/E$, $p=1/D$ and
\[
 z=\sum_{\text{self-dual }Y}\nu_2(\widetilde Y)Y,\qquad
 y=e(z)/E .
\]
Here $e$ is the signed dimension row and the indicator uses
the chosen lift. In particular $z^*=z$ is central by
\cite[(2.5)]{R7}. Put
\[
 t=\Tr_K q=1-2/b,\qquad Q=\Tr_K y=1-2a/b,
\]
where $a$ is the scalar of $z$ on the signed matrix block.
It is an integer by trace rationality and integrality.
We claim
\begin{equation}\label{eq:fibmom}
 0\le a\le2,\qquad
 \widehat q_5+\widehat y_5=0,\qquad
 |\widehat q_\eta|+|\widehat y_\eta|\le 2/\sqrt d
\end{equation}
for nontrivial $\eta$ of conductor $d$. The subscript five
refers to the quadratic character.
The second-moment and projection arguments of
Corollary~\ref{li:dyadic} and Proposition~\ref{li:constant} apply with the following
choice of induction vectors. Use the normalized
sum of the four signed dimension labels in the minus space
of $J$. Its $S$ and $ST^2S$ expectations are $t,Q$ by
the same insertion identity. The operator $ST^2S-2S$
has real part at least $-I$ in compression to the
diagonal invariants fixed by $T^2$, by \eqref{li:forms}. Thus $2t-1\le Q\le1$.
For a nontrivial diagonal type, the additional induction
label is fixed, so the nonconstant ordinary mass $P$ of
Theorem~\ref{li:fourier} is just $|\widehat p_\eta|^2$. The bound in Corollary~\ref{li:dyadic} uses only the two dimension orbits
in this case. At conductor five
$|\widehat p_5|=1/\sqrt5$ by subtracting the reciprocal
sums in \eqref{eq:fibnorm}. Equality forces
$\widehat y_5=-\widehat q_5$ since $(2/5)=-1$.
This proves \eqref{eq:fibmom}.

The coefficient of $f$ in $z$ is $1$ by its Fibonacci
subcategory. Equivalently, subtract the two partial traces
of $y$ and use \eqref{eq:fibmom}. Centrality forces equal
coefficients on $X,fXf$. Therefore
\[
   a=1+\phi+(\pm1\pm\phi)\lambda\pm h.
\]
In particular at $b=5,9,11$ the bound $0\le a\le2$
gives $a=1$ in each case by Lemma~\ref{lem:fibnorm}.

\subsection{A relative norm test}
Write
\[
 T=1/n-1/b,\quad W=E\,j(E)/b^2,\quad A=(bT)^2 W-4.
\]
Primes below denote the other embedding of $F$. The number
$W$ is a totally positive integral $d$-number since $E/b$
is integral. We have
\begin{equation}\label{eq:fibdisc}
 K=F(\sqrt{bW}),\qquad A/b\in F^2,\qquad
 W=m\phi^i\begin{cases}1&i\text{ even},\\
                    \sqrt5&i\text{ odd},\end{cases}
 \quad m\in\Z_{>0},\quad i\in\Z .
\end{equation}
Indeed the signed determinant of the three rows in
Lemma~\ref{lem:fibnorm} changes sign under $j$, since the
dimension row generates $K$. Its square is
$E\,j(E)b/n^4$. This proves the first assertion, and
$A=(E-j(E))^2/(E\,j(E))$ proves the second by division
by the determinant squared. For the third, $W/W'=\phi^{2i}$,
and the indicated generators are primitive in $\Z[\phi]$.

For the two characters nontrivial on $j$ set $B$ equal
to the sum of the reciprocal square roots of their conductors.
If $K$ is biquadratic the conductor pair is $d,5d$ with
$d\ge8$ prime to five. In the cyclic case the common
conductor is at least $15$, since the square of the
character has conductor five and a quartic character modulo
five is odd. Thus $B<.517$. Fourier inversion in
\eqref{eq:fibmom} gives at each real place
\[
  |q-j(q)|\le B,\qquad
  4(q+y)\ge t+Q-2B,\qquad
  y\le q+\sqrt{5q}.
\]
For the last inequality remove the unit from the six
self-dual terms and apply Cauchy--Schwarz.
For any upper bound $B_*$ for $B$ put
\[
 v=1-(1+a)/b-B_*,\qquad
 h_0=\left(\frac{v}{\sqrt5+\sqrt{5+4v}}\right)^2\quad(v>0).
\]
Every $q$ is then at least $h_0$. Taking the product on each
pair with sums $T,T'$ gives
\begin{equation}\label{eq:fibbox}
 \frac4{b^2T^2}\le W\le\frac1{b^2 h_0(T-h_0)},\qquad
 \frac4{b^2T'^2}\le W'\le\frac4{b^2(T'^2-B_*^2)}
 \qquad(T'>B_*).
\end{equation}
If $h_0>T/2$ the case is already empty.

At six the congruence $A\equiv0\bmod3$ follows from
$A/b\in F^2$ since three is inert. Thus $W\equiv1\bmod3$.
Its norm makes $i$ even, and $\phi$ has order eight
modulo three, so $4\mid i$. Now $3$ divides the squarefree
part of $6m$. We can take $B_*=.418$ since $d\ge12$.

At five the ordinary codegree is five as well. From
\eqref{eq:fibswap} with signed coefficients,
\[
  W=\phi^4(4+n^2(l_s+m_s\phi)^2)\equiv4\phi^4\bmod5.
\]
Indeed the two signed $X$-values are roots with product
$-1$, since otherwise the degree over $F$ would be one.
This requires $i$ even and $i\equiv4\bmod10$.
For the congruence, $\phi^2$ has order five modulo
scalars in $(\Z[\phi]/5)^\times$, as follows by writing
$\phi=(1+\sqrt5)/2$ there. Also $m$ is a nonzero square
modulo five. Thus $K$ cannot be $F(\sqrt2)$ by
\eqref{eq:fibdisc}, and we again take $B_*=.418$.

Here is the entire remaining arithmetic. The intervals are
rounded outwards in \eqref{eq:fibbox}, using $.517$ except
in the first two rows. The fourth column lists $(i,m)$ from
\eqref{eq:fibdisc}, with the congruences just proved.
\[
\begin{array}{r|c|c|l|l}
 b&W&W'&(i,m)&25\operatorname{Nm}_F(A)\\\hline
 5&(27.41,346)&(.583,1.610)&(4,4),(4,9)&0,625\\
 6&(9.22,780)&(.358,.821)&(4,5)&1125\\
 9&(1.80,24.67)&(.131,.458)&(2,1),(4,1),(4,2),(4,3)&341,121,3204,9649\\
 10&(1.28,36.62)&(.102,.329)&(4,1),(4,2),(5,1),(6,2)&725,7100,7025,900\\
 11&(.96,11.23)&(.082,.249)&(4,1)&1881
\end{array}
\]
For example bound $\phi^{2i}$ by division of the two
intervals, then intersect the two intervals for $m$.
At six the possible multiples of four are $4$ only,
and $m=3,4,5$ reduces to $5$ modulo three. For the last
column use
\[
 25\operatorname{Nm}(A)=
 \big(b^2/5-b+1\big)^2\,25\operatorname{Nm}(W)
 -100\Tr_F((bT)^2W)+400.
\]
At $b\ge14$ both upper bounds in \eqref{eq:fibbox}
decrease, taking $a=2$. At fourteen they are less than
$7.7412,.12913$ respectively, of product less than one.
Other values below fourteen are excluded by the matrix table.
The last column must be square by \eqref{eq:fibdisc}.
Every square there has $bW$ already square in $F$.
This contradicts the degree and proves
Theorem~\ref{thm:fibmatrix}.%

\section{Two copies of the even part of \texorpdfstring{$E_8$}{E8}}
\label{sec:e8extension}
\begin{theorem}\label{thm:e8extension}
There are exactly four rank-eight Grothendieck rings containing
$\mathcal E=\Ad(E_8)$. Two are graded. The others are
$\Fib\boxtimes\mathcal E$ and
\begin{equation}\label{eq:e8square}
   f^2=1+f,\quad T^2=1+(1+f)T,\quad
                 X^2=1+(1+f)X
\end{equation}
on the eight square-free monomials in the three commuting
generators. The latter ring has multiplicity eight.
\end{theorem}

The two graded examples occur in
Proposition~\ref{prop:irrregular} and
Lemma~\ref{lem:rankfouractions} with the discussion following it.
The construction of \eqref{eq:e8square} uses
\cite[Lemma~3.3]{EdieBP}. The center of the positive even
category has a Fibonacci factor. Its generator forgets to $f$
by dimension. Take a second copy with the reversed tensor
product, so its central Fibonacci braiding is reversed.
Use the canonical diagonal algebra $1+f\boxtimes f$ from the
two central factors \cite{DMNO}. Its underlying algebra is
connected, so right modules in the product form a fusion
category with tensor free-module functor. The two images of
$f$ agree by adjunction. Free modules on the eight monomials
$ f^iT^j\boxtimes X^k$, with exponents zero or one, are
simple and distinct. Indeed the extra term in their Hom
pairings vanishes on the second factor by
$[f X^k:X^{k'}]=0$. They exhaust by dominance or dimension.
This proves the rules. The largest coefficient is the
coefficient of $f$ in $(1+f)^3=5+8f$, attained in
$(fTX)^2$.

\subsection{Two integral bases}
Write $\cB$ for the subcategory, $t=d_T$ and
$L=\Q(t)=\Q(\zeta_{15})^+$. Index the embeddings cyclically
from zero, sending $t$ to $t_1=(t-1)/\phi$ in the first
step. The four values are the roots of
$t_i^2=1+(1+\phi_i)t_i$ with $\phi_i=\phi,\phi',\phi,\phi'$
and signs $+,+,-,-$ respectively. Put
\[
 N=(2+\phi)(1+t^2),\qquad h_i=1/N_i,\quad
 H_i=h_i(1+\phi_i)(1+t_i)=h_{i+1}.
\]
For later numerical inequalities here are values to within
$10^{-6}$, directly from the quadratic equations.
\[
\begin{array}{c|rrrr}
 i&0&1&2&3\\\hline
 t_i&2.956295&1.209057&-.338261&-.827091\\
 h_i&.028378&.293932&.248015&.429675
\end{array}
\]
In particular the transforms of $h$ at the quadratic and two
quartic characters have absolute values $1/\sqrt5$ and
$1/\sqrt{15}$ respectively, by squaring.

The integers of $L$ have basis $1,\phi,t,\phi t$ by
the discriminant $1125$ (compare \cite[Theorem~3.2 and \S5.3]{R4}).
An alternative basis is $u_i=1-t_i$, since the trace Gram
matrix is circulant with first row $(9,-1,-6,-1)$.
We shall use
\begin{equation}\label{eq:e8units}
    \mathcal O_L^\times=\langle-1,\phi,t,t_1\rangle .
\end{equation}
For a verification, the three logarithm columns at absolute
values are
\[
 (u,-u,u,-u),\quad (v,w,-v,-w),\quad (w,-v,-w,v),
 \qquad (u,v,w)=(\log\phi,\log t,\log t_1).
\]
The three entries are within $.00001$ of
$.48121,1.08394,.18984$. Subtract integer multiples of
these columns so that all three coordinates in the resulting
logarithm basis have modulus at most $1/2$.
Each conjugate of the resulting unit has modulus between
$1/2.405$ and $2.405$. The trace of its square is below
twelve by convexity of the exponential on the log interval
and the zero log sum. For $z=\sum b_i u_i$ use
\[
 4\Tr z^2=(\sum b_i)^2+5(\sum(-1)^ib_i)^2+
                  30((b_0-b_2)^2+(b_1-b_3)^2).
\]
Thus the short vectors up to sign are $1,\phi,\phi^{-1}$,
the $u_i$ and $1-u_i$. Indeed one opposite difference
of modulus one leaves an odd sum of modulus one or three
and an alternating sum of modulus one. Both differences
zero give the first three. Now $1-t=-\phi t_1$ and
$t_{i+2}=-1/t_i$, proving \eqref{eq:e8units}.

\subsection{The exterior action}
We assume the grading trivial. The action outside $\cB$
is regular over $\Q$ since $\cB$ gives a field of degree four.
By Lemma~\ref{lem:rankfouractions} the exterior has dimension
vector
\[
           x(1,\phi,r,\phi r),\qquad
 (A,r)=
 \begin{cases}
   (1,t) &\text{in type I},\\
   (1+t,t_1)&\text{in type II}.
 \end{cases}
\]
Write $X$ for its first object and $Y$ for the third.
Indeed in type II we have $TX=X+fY$. The four exterior
dimensions are distinct, so all vertices are self-dual
and the ring is commutative. The internal end
$(X^2)_{\cB}$ has dimension $A$, a totally positive unit
since $1+t=\phi t/t_1$. In the ring the exterior is a free
module on $X$ over $\cB$ since $Y=rX$ in the field notation.
Write
\begin{equation}\label{eq:e8P}
 x^2=A+P x,\qquad R=x^2/A,\qquad D=N(1+R).
\end{equation}
Thus $P$ belongs to the nonnegative cone in the basis
$1,\phi,r,\phi r$. The formula represents the ring too,
with no ambiguity when $x\in L$, by taking exterior
coefficients in $X^2$. The graded case is $P=0$.

Pass to a conjugate positive on $\cB$ by the rank-four
theorem. The positive lifts on the exterior have the same
action by the neutral simples. For type I this follows
from the simple action on $X$. For type II the action of
$f$ gives the same pairs. The signed matrix of $T$ over
$\Q(\phi)$ has trace $1+\phi$ by irreducibility, so its
diagonal signs are positive. Its off-diagonal sign is
positive by the positive dimension vector and $t>\phi$.
Consequently the inside of $X^2$ has the same coefficients
by reciprocity. Use $x_s,P_s,R_s,E$ in the signed version
of \eqref{eq:e8P}. Then $|P_s|\le P$, $P_s\equiv P\bmod2$.

\begin{lemma}\label{lem:fibsign}
The exterior second indicators in these lifts have the form
$(\epsilon,\epsilon,\epsilon',\epsilon')$.
\end{lemma}
\begin{proof}
For either $Z=X,Y$, the pair $Z,fZ$ is the regular
Fibonacci bimodule. Indeed the left module is regular by
tensoring with $Z$, and the right action gives a tensor
autoequivalence since the right generator acts by the
Fibonacci matrix. A Fibonacci tensor autoequivalence is
isomorphic to the identity. To recall the short argument,
write its two tensorator scalars on the square as $a,b$.
Commuting with the change of parenthesization at the
generator in the cube gives $a=b^2$, since a channel of
the unit mixes with the other channel in the Fibonacci
associator \cite{HL}. Rescale by $b$. The isomorphism
is unique by $f^2=1+f$.
There is therefore a unique relative lift of $Z$ over
Fibonacci, and it is self-dual. This reasoning also
holds on the indicated lifts in the sphericalization.
The dual-crossing proof of Lemma~\ref{lem:crosssign}
applies to any self-dual object in place of the line
when its product with the lifted object is simple.
It gives $\nu_2(fZ)=\nu_2(f)\nu_2(Z)=\nu_2(Z)$.
\end{proof}

\subsection{A paired second-indicator estimate}
In both orders the two rows over any embedding of $L$
are obtained by substituting the two roots of the exterior
equation. For the signed one, let $q^+,q^-$ denote the
reciprocal codegrees, and $y^\pm$ these numbers times the
value on the signed second-indicator class. Their sums are
$h,H$ respectively. Indeed the two roots have product
$-A$, and the neutral signs are positive by odd multiplicity
in a square, or by odd exponent. Put $q=q^--q^+$,
$y=y^--y^+$, in a consistent choice of order of the two roots.
At each place write
\[
\begin{gathered}
 v_i=\frac{R_{s,i}-1}{R_{s,i}+1},\qquad
 q_i=h_i v_i,\qquad
 y_i=H_i v_i\pm b_i\sqrt{1-v_i^2},\\
 b_i=h_i\sqrt{A_i}\,\big|(1+\phi_i)(1+\delta r_i)\big|,
 \quad \delta=\epsilon\epsilon' .
\end{gathered}
\]
The first root gives $R_{s,i}$ here. We allow either sign
separately as an inequality. For the ordinary reciprocal
difference write $p_i$. The four possible absolute rows $b$
are given within $.000002$ by
\begin{equation}\label{eq:e8b}
\begin{array}{c|rrrr}
 \mathrm I+&.293932&.248015&.429675&.028378\\
 \mathrm I-&.145342&.023471&.868949&.299864\\
 \mathrm {II}+&.326444&.110423&.091330&.269999\\
 \mathrm {II}-&.030893&.223314&.965066&.133508
\end{array}
\end{equation}

If $K=L$, the two signed roots lie in $L$ by
Proposition~\ref{li:fields}. Use conjugates of one of them first,
and use hats for the four-point Fourier transform. Then
\begin{equation}\label{eq:e8sep}
  |\widehat q_\eta|,\ |\widehat y_\eta|,\ |\widehat p_\eta|
   \ \le 1/\sqrt{c_\eta}\qquad(\eta\ne1).
\end{equation}
For example, projection onto the two signed orbits with
the signed minus vacuum vector gives
$|\widehat q^+_\eta|^2+|\widehat q^-_\eta|^2\le1/c_\eta$
by Lemma~\ref{li:projection} and Theorem~\ref{li:fourier} at odd conductor.
The $J$-differences have twist square one and the same
bound applies with $ST^2S$ for $y$ by Bruhat away from two.
For $p$ use signed plus to ordinary minus. The sum of the
two transforms has modulus $1/\sqrt{c_\eta}$ in all three
cases, giving \eqref{eq:e8sep} by the parallelogram law.

If $[K:\Q]=8$, the rational algebras are fields.
Here $K=L(\sqrt d)$ with $d$ a positive quadratic
discriminant prime to five. Indeed a cyclic extension of
degree eight containing $L$ would require a character at
five of order eight. For the remaining group
$C_4\times C_2$ we may twist the extra quadratic character
by the one at five. Index the four pairs using representatives
fixing $\sqrt d$. Now the transforms of the differences
are the full transforms on the four characters nontrivial
over $L$. In frequency order $0,1,2,3$ their conductors are
\begin{equation}\label{eq:e8cond}
   (d,c,5d,c),\qquad c=15d/(3,d)^2 .
\end{equation}
At odd $d$ we have the three separate bounds
\eqref{eq:e8sep} with these conductors, also at frequency
zero. At even $d$, writing $d_j$ for these four conductors,
\begin{equation}\label{eq:e8both}
 |\widehat q_j|+|\widehat y_j|+\sqrt{d_j}|\widehat p_j|^2
 \le 2/\sqrt{d_j}.
\end{equation}
This is Corollary~\ref{li:dyadic} in full degree.
In a positive conjugate Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} improve it to
\begin{equation}\label{eq:e8pos}
              2|\widehat q_j|+|\widehat y_j|\le2/\sqrt{d_j}
\end{equation}
by choosing the relative phase on the two words.

\subsection{The split case}
Suppose first $K=L$. Use
$\ell_i=\log(|x_{s,i}|/\sqrt{A_i})$. These sum to zero
since $x_s$ is a unit, and $v_i=\tanh\ell_i$.
Interchange the roots if necessary so that $\ell_0\ge0$.
For $z=q$ or $y$ we have
\begin{align*}
 (z_0-z_2)^2+(z_1-z_3)^2&\le1/15,\\
 |z_0-z_1+z_2-z_3|&\le1/\sqrt5,\\
 |z_i-z_{i+1}|&\le1/(2\sqrt5)+1/\sqrt{30}<.4063 .
\end{align*}
They imply the following bounds, with room to spare except
in the first comparison for $\ell_3$.
\begin{equation}\label{eq:e8log}
           |\ell_i|<(6,4,2.1,1.8)_i .
\end{equation}
Indeed $h_3\tanh(1.8)>.4068$ excludes $\ell_3\le-1.8$.
If $\ell_3\ge1.8$, then $q_1>.148$, $\ell_2<-1.8$, contrary
to the alternating bound. If $\ell_2\le-2.1$, then
$q_2<-.2406$, $q_0<.0176$ and $\ell_0<.74$.
Moreover $|q_1-q_3|<.094$ and $q_1+q_3<.225$, whence
$\ell_1<.62$ and $\ell_3<.4$, contradicting the zero sum.
If $\ell_2\ge2.1$, then $|q_1-q_3|<.148$ and
$q_1+q_3>-.207$, so $\ell_1>-.71$ and $\ell_3>-.45$,
again impossible. In particular $\ell_1<3.9$.
Now $\ell_1\le-4$ forces $q_3<0$, $q_2<.12$ and
$\ell_0>3.4$. And $\ell_0\ge6$ forces $\ell_3>-1.39$
and $\ell_2>-1.66$ by the adjacent and opposite bounds,
so $\ell_1<-2.95$. In either case
\[
 y_0-y_1\ge H_0\tanh(3.4)+H_1\tanh(2.95)
              -.327/\cosh(3.4)-.249/\cosh(2.95)>.4063.
\]

Here is the unit calculation. Write $x_s=\pm\phi^a t^b t_1^c$
and $e=0,1$ for types I, II. With
$i=a-e/2,\ j=b-e/2,\ k=c+e/2$ the two opposite pairs are
\[
      \ell_{0,2}=ui\pm(vj+wk),\qquad
      \ell_{1,3}=-ui\pm(wj-vk).
\]
The following table gives the pairs $bc$ after
\eqref{eq:e8log} and the squared bound at opposite vertices.
In parentheses is $\mathrm{Nm}_{L/\Q}(1+R_s)$ when the
alternating bound also holds.
\[
\begin{array}{c|ll}
a&\mathrm I&\mathrm{II}\\\hline
-2,-1&10&\\
0&00(16),10(45)&\\
1&00(25),10(61)&\\
2&00,10&10(61),20(241)\\
3&00,01,10,11,21(2896)&00,10,20\\
4&01,11,21&10,20,21(3271),31(16771)\\
5&11,21&10,11,21,31\\
6&&21,31
\end{array}
\]
For detail on reproducing the small table, $-2.19<i<6.03$
by the first two opposite logs. Put $l=vj+wk$ and $m=wj-vk$.
Intersect
\[
 [ -ui,6-ui)\cap(ui-2.1,ui+2.1),\qquad
 (-4+ui,4+ui)\cap(-ui-1.8,-ui+1.8)
\]
respectively with the intervals on which
\[
 \begin{gathered}
 \left|h_0\tanh(ui+l)-h_2\tanh(ui-l)\right|\le1/\sqrt{15},\\
 \left|h_1\tanh(-ui+m)-h_3\tanh(-ui-m)\right|\le1/\sqrt{15}.
\end{gathered}
\]
Both differences increase. Use $k=(wl-vm)/(v^2+w^2)$, then
the intervals for $j$ at fixed $k$, retaining the pairs whose
two squared differences sum to at most $1/15$. All comparisons
of transforms can equivalently use $(x_{s,i}^2-A_i)/(x_{s,i}^2+A_i)$
directly. In the last column of tests multiply the four
$1+x_{s,i}^2/A_i$.

Since $E$ and $N$ are $d$-numbers, the same holds for $1+R_s$.
Every prime away from $3,5$ must therefore have valuation
divisible by four in its norm. This removes $61,241,2896=16\cdot181$,
$3271$ and $16771=31\cdot541$. In particular $e=0$.
For the ordinary root the norm is at most $45$ by $E/D$.
It equals $16\prod_i\cosh\ell_i$ with the ordinary logs, so
each absolute log is below $1.72$. The same table with $p$
in place of $q$ gives $x=1,\phi,t$. The first is graded.
For the last two the exterior coefficient $P=x-x^{-1}$
equals $1,1+\phi$, respectively, giving the two asserted
ungraded rings.

\subsection{Descent in degree eight}
Theorem~\ref{thm:octodd} disposes of odd norm, since every
nonunit class of $\mathcal P_{15}$ generates (its square
contains label two). Hence $2$ divides the norm of
$1+R$. It is inert in $L$, so the relative norm $4+P^2/A$
gives $P=2U$, $U\in\mathcal O_L$. Write $P_s=2U_s$ too,
and put
\[
 w^2=1+U^2/A,\quad w_s^2=1+U_s^2/A,\qquad
 \lambda=w_s/w .
\]
Use positive square roots at the initial embedding.
Both $Aw^2$ and $Aw_s^2$ give $K/L$, so $\lambda\in L$.
Taking the relative norm of $E/D$ gives $\lambda^2$,
hence $\lambda$ is integral, and $0<\lambda_0\le1$.
With $z_i=|v_i|$ we have
\begin{equation}\label{eq:e8z}
 |\lambda_i|\le |w_{s,i}|=(1-z_i^2)^{-1/2},\qquad
 |p_i|^2=h_i^2(1-\lambda_i^2(1-z_i^2)).
\end{equation}
For odd $d$, $d\ge13$ and $3\mid d$ implies $d\ge21$.
Thus $|q_i|,|y_i|\le\frac14\sum_j1/\sqrt{d_j}<.164$.
It follows from $|q_i|=h_i z_i$ that
$(|\lambda_1|,|\lambda_2|,|\lambda_3|)<(1.21,1.34,1.09)$.

For even $d$ set
\[
 M=\frac14\sum_j2/\sqrt{d_j},\quad
 Y_i(z)=|H_i z-b_i\sqrt{1-z^2}|,\qquad
 m_i(z)=h_i z+Y_i(z).
\]
Here $M<.347121$ except at $d=12$, where $M<.432495$.
By Fourier inversion, Parseval and \eqref{eq:e8both},
\begin{equation}\label{eq:e8m}
 m_i(z_i)+\sqrt d\sum_j h_j^2(1-\lambda_j^2)_+
        \le M,\qquad a_+=\max(a,0).
\end{equation}
The following table gives upper bounds for
$|\lambda_1|,|\lambda_2|,|\lambda_3|$. The last column lists
all points in the corresponding box besides $1$, with the
lower bound in \eqref{eq:e8m} specified below.
\[
\begin{array}{c|c|c|l}
d&\text{row}&\text{bounds}&\lambda\ \text{and lower bound}\\\hline
\text{odd}&\text{all}&1.21,1.34,1.09&\\
\text{even},\ne12&\mathrm I+&2.02,1.89,1.66&\phi-1\ (.4514)\\
&\mathrm I-&1.36,2.99,1.02&\\
&\mathrm {II}+&1.57,1.28,1.03&\\
&\mathrm {II}-&1.93,3.25,1.25&t-1-\phi\ (.4151)\\\hline
12&\mathrm I+&3.10,2.37,1.51&\\
&\mathrm I-&1.39,3.91,8.31&2-3\phi-2t+2\phi t\ (.7270)\\
&\mathrm {II}+&1.51,1.47,2.20&\\
&\mathrm {II}-&2.92,4.27,1.56&t-1-\phi\ (.4329),\quad 2\phi-t\ (.9383)\\
&&& 1+\phi+t-\phi t\ (.4500)
\end{array}
\]
We include the arithmetic to allow the bounds to be checked
without a unit search.
\begin{enumerate}
\item For $d=12$, type I, impose
$\lambda\bmod2\in\F_4^\times$. Indeed $1+U^2=3s^2$ locally
at two, with $s\equiv1+U\bmod2$. Substitution modulo four
gives $U^2+U+1=0\bmod2$, and likewise for $U_s$.
Use $\lambda\equiv(1+U_s)/(1+U)$.
\item To obtain the bounds first use $m_i(z)\le M$.
Put $z_*=b_i/\sqrt{H_i^2+b_i^2}$. If $h_i z_*\le M$,
the largest admissible $z$ lies on the increasing
branch $z\ge z_*$ and solves
$(h_i+H_i)z-M=b_i\sqrt{1-z^2}$, or equals $1$ if
$h_i+H_i\le M$. Otherwise use the concave branch before
$z_*$, on which the upper endpoint solves
$(h_i-H_i)z+b_i\sqrt{1-z^2}=M$ when $b_i\le M$.
If both endpoint values exceed $M$ there is no solution. At $d=12$ also use, for $\{i,j\}=\{1,3\}$,
\[
 h_i z_i\le
   \min\bigl(.447214-h_j z_j,\ .432495-Y_j(z_j)\bigr).
\]
Indeed $|q_1|+|q_3|=\max|q_1\pm q_3|$ is bounded by
$\max(1/\sqrt{12}+1/\sqrt{60},2/\sqrt{20})$ using the real
and imaginary parts of the transforms. Also $|q_i|+|y_j|\le M$.
The maximum of the minimum is obtained where the two entries
agree or $Y_j$ vanishes, whichever comes first.
For example, in row $\mathrm I-$ at $12$ use
$(h_1+H_1)z_1-.023471\sqrt{1-z_1^2}$ near the crossing
of the two bounds for index three, or equivalently solve
$h_1z_1-Y_1(z_1)=.447214-.432495$ on the decreasing branch
of $Y_1$. Apply \eqref{eq:e8z}.
\item For the lattice check write $\lambda=a+b\phi+(c+e\phi)t$.
If $L_i$ are the bounds, $L_0=1$, then
\[
 |c+e\phi_i|\le (L_i+L_{i+2})/(t_i-t_{i+2})
                  \qquad(i=0,1).
\]
In the first of these two pairs one can use
$-L_2\le (c+e\phi)(t_0-t_2)\le1+L_2$.
Subtract to bound $e$, then intersect the two intervals for $c$.
In type I at $12$, $c,e$ are even. Lastly intersect the
intervals $[-L_j,L_j]-(c+e\phi_j)t_j$ for $j=i,i+2$,
restricting $j=0$ to $(0,1]$ before translation.
These give the same two steps for $b,a$.
\item The numbers in parentheses are rounded down from
\[
 \sqrt{d_*}\sum_i h_i^2(1-\lambda_i^2)_+
       +\max_i\min_{z\ge\sqrt{(1-\lambda_i^{-2})_+}} m_i(z)
\]
with $d_*=8$ or $12$ as appropriate. For the minimum on
$[0,1]$ use the left endpoint and the zero of $Y_i$ if
in range, by concavity before that zero and increase after it.
\end{enumerate}
Thus $\lambda=1$. The two roots for the global dimensions
agree as sets over $L$, yielding a positive conjugate.

\subsection{The last four inequalities}
Work now with positive dimensions. Write
$u_i=|U_i|/\sqrt{A_i}$, so $z_i=u_i/\sqrt{1+u_i^2}$
and $\prod u_i\ge1$. For odd $d$ the bound $.164$ on
$h_i z_i$ gives $u_1<.673$, $u_2<.882$, $u_3<.414$.
Thus $u_0>4$ and $|y_0|\ge Y_0(z_0)>.20$, impossible.

For even $d$ use \eqref{eq:e8pos}. We have
\begin{equation}\label{eq:e8poslast}
 2h_i z_i+|y_j|\le M\quad(0\le i,j\le3).
\end{equation}
For $i=j=2$ the minimum of $2h_2 z+Y_2(z)$ is at least
$.444$ for both minus rows and $.3507$ for $\mathrm I+$,
by the same endpoint test as before. This leaves
$\mathrm I+$ at $12$ and $\mathrm {II}+$.

In the first case \eqref{eq:e8poslast} gives
$(u_1,u_2,u_3)<(1.05,1.20,.57)$ by squaring on the
increasing branches. If $u_0\ge4$, then $|y_0|>.213$.
But the opposite sums and differences at $0,2$ give
\[
  2|q_0\pm q_2|+|y_0\pm y_2|\le .447214 .
\]
Choose the sign adding the absolute values of the $y$'s.
The left side exceeds $.3507+.213-.057$, a contradiction.
Consequently $u_0<4$. The sum $\sum h_i u_i^2<1.4$ is
the squared length of $U$ in the neutral basis. Thus $U$
is a basis vector, necessarily $f$ by $U^2+U+1=0\bmod2$.
But then $u_2=\phi$.

For $\mathrm{II}+$, the bounds on $(u_1,u_2,u_3)$ are
$(.80,.66,.207)$ at $12$ and $(.622,.524,.096)$ elsewhere.
In the latter case $u_0>31$, so
$2h_0z_0+Y_0(z_0)>.339$, excluding $d\ge24$ since
$M<.306$ there. At $8$ one has $|y_3|>.266$ and
$|y_0|>.283$, whence $z_1<.15$, $z_2<.13$ by
\eqref{eq:e8poslast}. Thus $u_0>500$ and
$2h_0 z_0+Y_0(z_0)>.349$, also impossible.

Finally at $12$, $u_0>9.1$ gives $|y_0|>.255$, while
$|y_3|>.258$. Thus $z_1<.30$ and $z_2<.36$.
Substitute these into $\prod u_i\ge1$ to obtain
$u_0>39$, $|y_0|>.285$. Another substitution gives
\[
 (z_1,z_2,z_3)<V=(.30,.305,.203),\qquad
                \sqrt{1-z_0^2}<.022 .
\]
Take $v_0>0$, and let $s_i=\pm1$ be the signs in
$y_i=H_i v_i+s_i b_i\sqrt{1-v_i^2}$.
Here is a short separation of the eight sign patterns.
For $c=(1,c_1,c_2,c_3)$ set $e_i=-c_iH_i/(2h_i)$ at
$i>0$. Bound $c\cdot y+2e\cdot q$ from below by
\[
 (H_0+2e_0h_0)\sqrt{1-.022^2}-.022 b_0
   + \sum_{i=1}^3 b_i\min(s_ic_i,s_ic_i\sqrt{1-V_i^2})
\]
and from above by
$\frac14\sum_j(2/\sqrt{d_j})
\max(|\widehat c_j|,|\widehat e_j|)$ by \eqref{eq:e8pos}.
In every row the bounds contradict each other.
\[
\begin{array}{c|rrrr|rr}
 (s_1s_2s_3)&c_1&c_2&c_3&e_0&\text{lower}&\text{upper}\\\hline
 **-&0&0&-1&0&.5510&.4501\\
 --+&-.9&-.66&1.24&-.23&.7536&.7041\\
 -++&-.7&.28&.97&1.52&.7274&.6959\\
 +-+&2.8&-2.06&4.24&5&2.1654&2.1426\\
 +++&.6&.5&1&.125&.6648&.5971
\end{array}
\]
This finishes the proof of Theorem~\ref{thm:e8extension}.%

\section{Two commuting Fibonacci objects}\label{sec:fibsquare}
Suppose $f,g$ are distinct commuting Fibonacci objects.
They generate a copy of the Fibonacci square. Indeed
$fg$ is simple by rigidity, and the four products close.
We treat the commutative ring case. The exterior action is
regular or $f,g$ have the same two pairs, by the matching
argument of Lemma~\ref{lem:rankfouractions}.

\begin{proposition}\label{prop:fibsquarereg}
With regular exterior action the ungraded possibilities
are $\Fib^{\boxtimes3}$ and $\Fib\boxtimes\mathcal E$.
\end{proposition}
\begin{proof}
Let $X$ be the exterior vertex at the unit. It is self-dual
by dimension. With $n=2+\phi$ and $F=\Q(\sqrt5)$ write
\[
 X^2=1+P X,\qquad P=a+bf+cg+efg,\qquad
 R=a+e+(b+c+e)\phi,\quad x=d_X,\quad D=n^2(1+x^2).
\]
If $x\in F$, the unit $x$ has $x-x^{-1}$ rational or of
trace zero. Hence $P=a$, yielding the first ring by the
rank-two result. Otherwise $K=F(x)$ is quartic. Use
\[
  w=\sqrt{1+R^2/4},\quad
  h_0=1/n^2,\quad h_1=1/(n')^2,\qquad H_i=h_{1-i}
\]
where the prime on $F$ denotes conjugation.
As in Section~\ref{sec:reg4}, $w/w'=\phi^l$,
$l>0$ even in the biquadratic case and odd in the cyclic
case, with positive square roots. We do not assume a
positive conjugate on the Fibonacci square.

\paragraph{The two sectors of four.}
Take the lifts of $f,g$ satisfying their Fibonacci rules
in the signed order and the products with a lift of $X$.
They commute by nonzero spherical dimensions and simplicity
of the products. Write $P_s$ for the signed coefficient in
the square with these lifts. Its coefficients are bounded
by those of $P$ in absolute value. The signed second signs
are all positive in the subcategory and all equal, say
$\epsilon$, outside. Indeed the two Fibonacci lifts
have second sign one by their own pivotal subcategories.
Use Lemma~\ref{lem:fibsign} for both actions, with the
corresponding spherical lifts (the sign statement is
unchanged under transport of scalars).

Consider first the four signed characters with equal
values on $f,g$, called the diagonal sector. Put
\[
 r=P_s(\phi,\phi),\qquad r_0=r,\quad r_1=r',\qquad
 q_i=\frac{h_i r_i}{\sqrt{4+r_i^2}},\quad
 y_i=\frac{H_i(r_i-2\epsilon)}{\sqrt{4+r_i^2}} .
\]
These are the two differences of reciprocal codegrees and
second-indicator entries, as in Section~\ref{sec:e8extension},
since $h_i(1+\phi_i)^2=H_i$.
At an odd conductor $d$ the projections of \emph{all}
signed reciprocal rows and of all signed second rows obey
\begin{equation}\label{eq:fibodd}
 \frac14\sum_\chi|\widehat{1/f_\chi}|^2\le1/d,\qquad
 \frac14\sum_\chi|\widehat{\chi(z)/f_\chi}|^2\le1/d ,
\end{equation}
where $z$ is the signed second class and the hats use
the full group of $K$. Use the signed minus vector for the
vacuum orbit as source and the signed minus induction
labels as targets, with $S$ or $ST^2S$ respectively, by
Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}. At the odd primes these
compressions agree up to phase by Bruhat, and at two use
contraction. In particular neither assertion requires the
spherical row to be diagonal.

The diagonal roots cannot be in $F$. Otherwise the two
orbits of size two contribute at conductor five at least
$(h_0-h_1)^2=1/5$ to the first bound, equality requiring
that the two differences $q_0,q_1$ agree up to sign.
For a unit root in $F$ its conjugate is up to sign the
reciprocal, so this requires $r=0$. But then the second
rows have values $0,H_i$ and contribute $2/5$.
If a root is outside $F$ then $r\ne0$ and its codegree
puts it in $K$. Thus the four rows form an orbit.
Let $\iota=1$ or $\mathrm i$ according as $K$ is
biquadratic or cyclic. Write $Q=q_0\pm\iota q_1$ and
$Y=y_0\pm\iota y_1$ with linked signs. For the two
characters nontrivial over $F$ we have
\begin{equation}\label{eq:fibsquarebound}
               |Q|+|Y|\le 2/\sqrt d
\end{equation}
at the corresponding conductor. For even conductor use
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} with a coefficient of modulus two
on $S$ to align these two entries. At odd conductor use
\eqref{eq:fibodd}.

\paragraph{A short quadratic calculation.}
The biquadratic conductors are $d,5d$, $d\ge8$.
Thus $|q_1|\le2/\sqrt{40}+h_0<.394$ and
$|y_0|\le2/\sqrt{40}+\sqrt2 H_1<.425$.
The cyclic conductor is odd at least fifteen or even at least
twenty, so both bounds can be replaced by $.448$ in that
case, using \eqref{eq:fibodd} when odd. Solving the two
inequalities gives $|r_0|<14.66$, $|r_1|<3.31$.

Write $r=A+B\phi$, reversing the lift of $X$ to have
$B\ge0$, and $A\ge0$ if $B=0$. Put $u=4+A^2+B^2$,
$v=B(2A+B)$. Then
\[
 u^2+uv-v^2\in\Z^2\quad\text{or}\quad5\Z^2
\]
respectively, meaning a square or five times a square.
This is the norm of $4+r^2$, whose square root generates
$K/F$. The table records each range of $A$, then those
passing this test with $4+r^2$ nonsquare in $F$. The last
two columns use respectively the square and five-times-square
tests.
\[
\begin{array}{c|c|l|l}
 B&A&\text{biquadratic}&\text{cyclic}\\\hline
0&0,\ldots,3&2,3&\\
1&-2,\ldots,3&&-2,1,3\\
2&-2,\ldots,4&2&-2,0\\
3&-1,\ldots,5&&\\
4&0,\ldots,5&&2,4\\
5&0,\ldots,6&&\\
6&1,\ldots,4&4&\\
7&2,3&&
\end{array}
\]
For a norm $m^2$ one tests $2u+v\pm2m$ for a rational
square using a nonzero choice, also allowing five times
a square. In the biquadratic column the minima of
$|Q|+|Y|$ over the signs and $\epsilon$ are bounded
below in table order by $.3162,.496,.461,.507$.
Compare with $2/\sqrt{40}$. In the cyclic column the
corresponding lower bounds are
$.832,.230,.679,.647,.482,.541,.742$.
Here $d=15$ permits up to $2/\sqrt{15}$, but in entry
$(A,B)=(0,2)$ already $|Q|=\sqrt{2/25}>1/\sqrt{15}$.
Thus only $r=2,1+\phi$ remain, both with $\epsilon=1$.

\paragraph{Excluding $r=2$.}
Here $K=F(\sqrt2)$ and $|Q|=2/\sqrt{40}$ at conductor
forty. In Theorem~\ref{li:fourier} write $O,T$ for the ordinary
and signed masses. Then $40(2O+T)\le4$ and $T\ge|Q|^2$, so the
ordinary Perron transform vanishes there. Its two terms
give
\[
        |R'|/R=\phi^{-4-l}
\]
by $h_1/h_0=\phi^4$. Put $z_0=R/2$ for this paragraph.
Using $w/w'=\phi^l$ gives
\[
 z_0^2=\phi^{l+4}F_l/3,\qquad
 w^2=\phi^l F_{l+4}/3
\]
with $F_i$ the Fibonacci numbers. Hence $F_l/3$ and
$F_{l+4}/6$ are squares in $F$, since $w/\sqrt2\in F$
and $l$ is even. Rational squares in $F$ are rational
squares or five times those. Thus $3\mid F_l$,
$2\mid F_{l+4}$, so $l=4k$ with $k\equiv2\bmod3$.
These divisibilities follow immediately by the short
periods modulo three and two.

Write $L_i$ for the Lucas numbers. In $F_{4k}=F_{2k}L_{2k}$
the factors are odd and coprime by
$L_j^2-5F_j^2=4(-1)^j$. Since $L_{2k}\equiv\pm2\bmod5$,
it cannot be a square. Thus $3\mid L_{2k}$, forcing $k$
odd by reduction modulo three. Then $F_k L_k=F_{2k}$
is a square or five times one, forcing $L_k$ square
since the two factors are coprime and $5\nmid L_k$.
But $k\equiv5\bmod6$ gives $L_k\equiv3,7\bmod8$, absurd.

\paragraph{The fifteenth-root field.}
For $r=1+\phi$ we have $K=\Q(\zeta_{15})^+$ and
$|Q|^2=|Y|^2=1/75$. If the signed dimension row is
diagonal, taking norms of $E/D$ immediately gives
$4ww'\le\sqrt{45}$.

Otherwise put $t=P_s(\phi,\phi')$. The signed dimension
row belongs to this second sector, whose roots generate
$K/F$ by Proposition~\ref{li:fields}. Here both weights and
both second weights are $1/5$. The two estimates
\eqref{eq:fibodd} at fifteen give
\[
  \sum_{u=t,t'}\frac{u^2}{4+u^2}\le4/3,\qquad
  \sum_{u=t,t'}\frac{(u-2)^2}{4+u^2}\le4/3 .
\]
Let $M=\max(|t|,|t'|)$, interchanging $f,g$ so that
$M=|t|$. Set $W=1+M^2/4$. For $M\ge9$, the first bound
and integrality of $E/D$ give
\[
    1+R^2/4=w^2\le (ww')^2
       \le W(1+(t')^2/4)\le W/(2/3-1/W).
\]
Here the norms of the neutral factors $5,n^2$ are equal.
This gives $R<1.29M$, by dividing through by $M^2$ and
using $M\ge9$. But apply the row
$(1,\phi,-\phi,-\phi^2)$ to the coefficients of $P_s$.
Its absolute value is at most $R$. Resolving the row in
the four characters of the neutral ring gives
\[
   R\ge \left|\frac{2+2\phi^2}{5}\,t+
               h_0(1-\phi^4)(1+\phi)\right|
          >1.447 M-1.172 ,
\]
impossible. This proves $M<9$.

For clarity, write $t=A+B\phi$ with $B\ge0$ after
interchanging $f,g$ again if needed. Then
$A+3B\equiv-1\bmod5$ since $t\equiv r\bmod\sqrt5$.
The first bound gives $\min(|t|,|t'|)\le\sqrt8$, hence
$B\le5$. Under these restrictions the pairs passing the
first bound are
\[
       (-1,0),\ (1,1),\ (-2,2),\ (-5,3),\ (0,3),\ (2,4).
\]
Only $(1,1)$ passes the second. Thus also in this case
$4ww'\le\sqrt{45}$.

Consequently $R<2.70$. Since $R$ is irrational and
$P$ is nonnegative, its possible values are $\phi$ and
$1+\phi$. For the former $4+R^2$ has norm twenty-nine, excluded.
For the latter $P=fg$ would have mixed value $-1$
with split roots, giving codegrees $5n,5n'$.
This is impossible since the diagonal rows already exhaust
the first projection of \eqref{eq:fibodd} in the ordinary
order at five, by $(h_0-h_1)^2=1/5$ and
Theorem~\ref{li:fourier}. Hence $P=1+f$ up to exchange.
The resulting product with $\mathcal E$ exists, completing
the proof.
\end{proof}
\subsection{Coincident exterior actions}
\begin{theorem}\label{thm:fibsquare}
In the commutative case the ungraded rings containing two
distinct Fibonacci objects are the two of
Proposition~\ref{prop:fibsquarereg}.
\end{theorem}

Suppose the actions agree on the complement, with pairs
$X,fX$ and $Y,fY$. Retain $n=2+\phi$, $F=\Q(\sqrt5)$.
By the rank-four result choose spherical lifts on the
subcategory $\cB$. In the signed order the two matrices
on each pair agree. Indeed they satisfy the Fibonacci
rule and have the same diagonal entries modulo two.
The off-diagonal signs agree by the dimension vector and
the fact that the two possible roots have different
absolute values. Thus the spherical dimensions of $f,g$
coincide. Work in the embedding where both are $\phi$ and
use positive lifts on each exterior pair. In particular
the four simple lifts in $\cB$ form a positive subcategory
in the sphericalization. Both orders are commutative.
In fact $f,g$ are central by the same simple products on
the right. The two sectors with $f\ne g$ have dimension
one each, and the two with equal values have dimension
three each. This leaves no matrix block.

\begin{lemma}\label{lem:sharedlocal}
The field $K$ is $F$ or cyclic quartic. In each order
write $x,y$ for the respective exterior dimensions at
$X,Y$ and
\[
     H=1+(x^2+y^2)/n,\qquad
   D=n^2 H\ \text{or}\ E=n^2 H
\]
as appropriate. At five, $x,y$ vanish in the residue field
and $H$ reduces to $1$ in degree two and $2$ in degree four.
In degree two, $x,y\in n\Z[\phi]$.
\end{lemma}
\begin{proof}
Both $x^2/n$ and $y^2/n$ are algebraic integers.
Indeed the internal end of the smaller vertex of either
pair is $A=1+fg$, by the two action matrices, also on
the chosen lifts. Form the relative product of the vertex
and its dual over $A$. Its dimension is the stated quotient.
For spherical dimensions one can see this directly on
the separability idempotent. In the copairing inserted
at the cut the summand through $fg$ has zero trace, since
closing either outside leg gives a map from $fg$ to the
unit. The coefficient through the unit is $1/n$, as
follows by the same calculation on $A\otimes_A A=A$.
Here $A$ is connected separable by the internal end
description in Lemma~\ref{lem:mass}. This proves the
vanishing of $x,y$ at five.

Use the character $\chi$ taking $(f,g)$ to
$(\phi,\phi')$, zero on the exterior. Its codegree is five,
and the corresponding field factor is $F$ with maximal
projected order. Locally at five its dual lattice for
the unit trace is the maximal ideal, since the different
is generated by $\sqrt5$. By Proposition~\ref{li:conductor} the
block contains precisely one other local factor, a DVR
with the same residue field. Both dimensions in the
appropriate order generate $K$ together with $F$ by
Proposition~\ref{li:fields}. All places of $K$ at five lie in
this block since the two Fibonacci values agree modulo
$\sqrt5$ and $x,y$ vanish there. Thus $K$ is totally
ramified at five. Its degree is even and at most six,
so the abelian local extension is tame of degree two
or four, and cyclic.

Put $k=[K:\Q]$. The dual lattice of this second factor
is again the maximal ideal by the same lemma. Since the
different exponent is $k-1$, its codegree has valuation
$k$ in uniformizer units. Hence $H$ is a unit at five.
The mass of the block is locally integral, so
\[
       2+\Tr_{K/\Q}\big(5/(n^2 H)\big)=0\bmod5 .
\]
Since $5/n^2=\phi^{-2}\equiv-1$, this is the asserted
residue. In degree two $n$ generates the prime.
\end{proof}

\subsection{Counting the copies of \texorpdfstring{$fg$}{fg}}
Work in the center of the sphericalization. Let
$s,u,v,w$ denote the multiplicity vectors $I(1),I(f),I(g),I(fg)$
for the indicated neutral lifts. Thus $s$ has sixteen
entries one, indexed by the eight characters of each order.
For an induction label $i$ use $f_i$ for the codegree
in its order, so $S_{1i}=1/(2f_i)$.
Use $J$ as in Lemma~\ref{lem:third}.

\begin{lemma}\label{lem:weightsfg}
At any label $i$ of $s$, $u_i,v_i\in\{0,1\}$, and on
passing to a Galois mate negating $\sqrt5$ we have
\begin{equation}\label{eq:sharedmates}
    (u_i,v_i,w_i)\longmapsto (1-u_i,1-v_i,1-u_i-v_i+w_i).
\end{equation}
In each order at most two induction labels have $u_i\ne v_i$.
Let $P_1$ denote projection to twist one and let $W$ be
the sum of $w_i$ at the four labels with unequal Fibonacci
values, called mixed labels. Then
\begin{equation}\label{eq:wnorm}
           \|P_1 w\|^2=26-2W .
\end{equation}
Moreover the vector $L=P_1(2w-u-v)$ satisfies
\begin{equation}\label{eq:ellvac}
                     (SL)_1=2/5,\qquad (SL)_J=0 .
\end{equation}
\end{lemma}
\begin{proof}
We use $S I(b)=\sum_i \chi_i(b)e_i$ and the Galois
action on $S$ from \cite[\S2]{R7}. Applying a field
automorphism to $S^{-1}$ on the character vectors gives
\eqref{eq:sharedmates}, since the Galois permutation has
positive sign on $s$. This also proves the bounds.
There is no negative lift of $f,g,fg$ over $s$, since
their coefficients in the forgotten induced unit are
zero. Indeed the left matrices of $f,g,fg$ are the same
in both orders, and we can use the regular traces to
compute the coefficients.

Let $A,A'$ be the two mixed labels of one order.
The unit vectors
\[
         (1\pm J)(e_A-e_{A'})/2
\]
are fixed by $T^2$ and have diagonal type of conductor
five. Their $S$-images on $s$ have entries
$(u_i-v_i)/\sqrt{20}$ on the selected order and zero
on the other, by the induction formula. On $Js$ the
absolute values repeat, since tensoring by $J$ multiplies
each $S$-entry by the evaluation of $J$ at the other
label, a common sign on $A,A'$. Projection at five onto
$T^2$-fixed vectors gives squared norm at most $1/5$
by Lemma~\ref{li:projection}. This proves the assertion on
unequal entries.

The vectors $u,v,w$ are supported on fifth roots of unity.
Indeed projecting a central object to the four neutral
lifts preserves its half-braiding there and the twist.
For the twist, use naturality in the crossing with the
summand being projected onto and take the pivotal trace.
This neutral category is the tensor product of two
Fibonacci categories. To see the assertion directly,
$g$ has its unique relative lift over $f$ as in
Lemma~\ref{lem:fibsign}. The square of this lift contains
the unit by self-duality, and its complement must be
the same lift. Thus the subcategory generated by $g$
lifts over that of $f$, giving the product tensor
functor, an equivalence on the four simples.
Each Fibonacci center has exponent five.

For $b=f,g,fg$ write $m=I(b)$. At an induction label
the relation $STS=T^{-1}ST^{-1}$ yields
$(STm)_i=m_i$ since $Sm$ has twist one.
Apply Galois automorphisms taking fifth roots to their
$k$-th powers, $1\le k\le4$. On the $S$-rows these
permute the induction labels. Thus averaging gives
\begin{equation}\label{eq:fifthproj}
             (S P_1 m)_i=
         \big(\chi_i(b)+2(m_i+m_{i'})\big)/5
\end{equation}
with the mate of \eqref{eq:sharedmates}.
At $J$ all terms vanish since $Sm$ is supported on $s$
and $J$ and its Galois mates have no positive neutral
summand. Equation \eqref{eq:sharedmates} at the vacuum
now gives \eqref{eq:ellvac}.

Finally $\|w\|^2=46$ and $\sum_i w_i=14$ by the regular
traces of $(fg)^2,fg$. Per order the trace of $fg$ is
$1+2\cdot3=7$. Equivalently for the norm, use the induction
pairing in the commutative sphericalization.
Since $Sw$ is twist-fixed,
\[
   \langle w,Tw\rangle=\sum_i\chi_i(fg)w_i .
\]
Average over the four powers as above. The average of
$\chi_i(fg)$ is $3/2$ off the mixed labels and $-1$ on
them. We obtain $(46+4(3(14-W)/2-W))/5=26-2W$.
\end{proof}

\begin{proposition}\label{prop:weightshape}
The field is $F$. In each order the two mixed labels
have $u_i+v_i=1$, $w_i=0$. Of the three pairs with equal
Fibonacci values, the dimension pair has $(u_i,v_i,w_i)$
equal to $(0,0,0)$ and its mate, and the two remaining
pairs have $(0,0,1)$ and its mate. The last four codegrees
have valuation $1/2$ at five, with $v_5(5)=1$.
\end{proposition}
\begin{proof}
At any induction label use the residue
\begin{equation}\label{eq:fgres}
      E/f_i\equiv 1-2(u_i+v_i)-w_i
\end{equation}
in the residue field at five. Indeed its spherical dimension
is $E/f_i$ and the exterior dimensions vanish, while
$\phi\equiv-2$. Two sorts of pairs occur in
\eqref{eq:sharedmates}. They have representatives
$(0,0,j)$ or $(1,0,j)$ up to exchanging $f,g$, $j\ge0$.
Their residues and squared contributions to $w$ are
\[
\begin{array}{c|cc}
 &\text{residue}&\text{sum of squares}\\\hline
(0,0,j)&1-j&j^2+(j+1)^2\\
(1,0,j)&-1-j&2j^2 .
\end{array}
\]
For counting one can pair an even Galois orbit using
any consecutive disjoint pairs in the action negating
$\sqrt5$. Equivalently the two patterns occur equally
often by \eqref{eq:sharedmates}.

In degree four the four dimension translates in each order
have residue one, the mixed pair has residue $-2$ and
the two remaining labels have residue zero.
For the last assertion, the sum of $E/f_i$ over all
three characters with $f=g=\phi$ is $E/n^2$ by restricting
the unit trace. The two dimension translates there already
give residue two. A mixed pair therefore costs at least
two in squared norm, with $w$-sum at least two.
Hence $W\ge4$ and $\|P_1 w\|^2\le18$. Per order the
minimum costs are $2,2,5$ in the three groups. Thus all
minima are attained and $P_1w$ has no further support.
Also $P_1u,P_1v$ have no support off $s$. In fact off
$s$ the Galois rule for $u$ takes the value to its
negative up to Galois sign. On the part over the neutral
lifts it is simpler to use the twist-one objects of
the product center. The only simples of twist one whose
restriction contains $f$ or $g$ are the two diagonal
products on a single Fibonacci factor and the product
of both diagonal products, all containing the unit.
Indeed the other twist-one labels are supported on $fg$.
Consequently $L$ on the induction labels has entries
$0,1,2$ respectively in the three groups above.
The four mixed entries alone give $(SL)_1=4/10$.
The additional positive entries contradict \eqref{eq:ellvac}.

In degree two the dimension pair has residue one and
the mixed pair has residue $-1$. The residues of the two
remaining pairs sum to zero by the same partial trace.
Here is the complete count with cost at most $26$ per
order, charging also twice the mixed $w$-sum as in
\eqref{eq:wnorm}. Write $a_j,b_j$ for the two rows of
the small table above.
\[
\begin{array}{c|c|c|r}
\text{dimension}&\text{mixed}&\text{other pairs}&\text{cost}\\\hline
a_0&a_2&a_0,b_0&25\\
a_0&b_0&a_0,a_2&15\\
a_0&b_0&a_1,a_1&11
\end{array}
\]
Indeed at most one $b$ is allowed, and $a_j$ with $j>3$
and $b_j$ with $j>3$ may be dropped at once by cost.
Thus the first row is impossible. If the second were
used, the other order would use the third and $L$ would
be supported on $s$. In this event \eqref{eq:ellvac}
gives separately in each order
\[
                   \sum_i(2w_i-u_i-v_i)/f_i=2/5 .
\]
Indeed the $J$-row changes the sign on just one order.
For the third row the left side is
$2(3/5-\Tr(1/G))-2/5$, with $G=E$ or $D$ in that order,
since the total mass of the equal-value sector is $3/5$.
This forces $\Tr(5/G)=1$, contrary to its residue $-2$
in the proof of Lemma~\ref{lem:sharedlocal}.
Thus both orders use the last row. Its remaining labels
have residue zero. Their codegrees are multiples of $n$
in $\Z[\phi]$, by the equal-value sector and the squared
row formula, and divide $E$. This proves the valuation.
\end{proof}

\subsection{An equation with three positive terms}
Write $\epsilon=\phi^2$ for this subsection. Use the signed
order and put
\[
  x=nU,\quad y=nV,\quad S_0=U^2+V^2,\qquad
  E=n^2 H,\qquad H=1+nS_0=m\epsilon^i .
\]
Here $m$ is a positive rational integer, prime to five,
and $i\in\Z$. Indeed $H/H'$ is a totally positive unit and
$H$ is integral and prime to $\sqrt5$. A totally positive
$d$-number in $F$ prime to five is a rational integer times
a power of $\epsilon$, by taking its invariant ideal.
Moreover
\[
             m\ge 1+2\sqrt5,\qquad m\equiv(-1)^i\bmod5
\]
by taking norms (use $\sqrt{\mathrm{Nm}(U^2+V^2)}\ge2$)
and reducing modulo $n$. The same observations apply in
the ordinary order.

\begin{lemma}\label{lem:fibinteger}
The only possible values of $m$ in the signed order are
$16$ and $19$.
\end{lemma}
\begin{proof}
For the two other rows over $f=g=\phi$ write their
codegrees as $ng_1,ng_2$. Each $g_j$ is integral and prime
to five by Proposition~\ref{prop:weightshape}. Thus
\begin{equation}\label{eq:sharedmass}
             \frac1H+\frac n{g_1}+\frac n{g_2}=1.
\end{equation}
If $g_1=g_2$, then $S_0\mid2$ since $g_1 S_0=2H$.
The norm inequality gives $U=\pm V$ a unit and
$S_0=2\epsilon^j$ for some $j$. Therefore
$H=1+2n\epsilon^j$ divides $19$ by substituting its
conjugate (multiply by $2n\epsilon^j$). Thus $m=19$.

If the codegrees differ, the two rows have values in
$F$, since automorphisms over $F$ cannot exchange them.
In particular all classes are self-dual. Write the last
two coordinates of the shortened rows as $(p,q),(r,s)$,
the first coordinate being one. They are orthogonal to
$(1,nU,nV)$ and to one another with weights $n,1,1$.
Hence
\[
    pU+qV=rU+sV=-1,\qquad pr+qs=-n .
\]
Consequently $(p-r,q-s)=T(V,-U)$ with $T\in\Z[\phi]$
because $U,V$ generate the unit ideal. Taking the squared
length of this difference gives $S_0 T^2=g_1+g_2$.
By \eqref{eq:sharedmass}, $g_1 g_2=HT^2$.

Since the codegrees divide $E$, the two numbers
$A=H/g_1$, $B=H/g_2$ are integral. They are totally
positive $d$-numbers prime to five. The same is true of
$T^2$. Write
\[
 A=a\epsilon^j,\qquad B=b\epsilon^l,\qquad
 T^2=t^2\epsilon^k,\quad a,b,t\in\Z_{>0},\quad a\le b .
\]
For the square use that a rational square in $F$ prime
to five is a square in $\Q$. We obtain
\begin{equation}\label{eq:shareddio}
       H=ABT^2=1+n(A+B),\qquad m=abt^2 .
\end{equation}

\paragraph{Bounding the smaller coefficient.}
We show $at^2<65$. Suppose otherwise. Let $a_j$ denote
the three terms of \eqref{eq:sharedmass} and $b_j$
their conjugates, using indices $0,1,2$ within this
paragraph. Both triples sum to one. Their componentwise
products $1/m^2,5/(bt^2)^2,5/(at^2)^2$ are below $.00119$.
Write $h=1/n^2$, $h'=1/(n')^2$.
The first projection in \eqref{eq:fibodd}, with two in
place of four in the orbit normalization, gives
\[
                 |h a_j-h'b_j|\le1/\sqrt5 .
\]
Thus $b_j<.855$, since for $b_j\ge.85$ one can use
$a_j<.0014$. Take $a_j\ge1/3$. Then $b_j<.00357$,
and the other two $b$-values sum to more than $.9964$,
so their reciprocal sum is at most
$1/.855+1/.1414<8.25$. Consequently $a_j>.9901$ and
$b_j<.00121$.

The signed second vector on the four neutral objects
is all ones and on each exterior pair has constant sign
by Lemma~\ref{lem:fibsign}. At this pair of characters
the second entries therefore differ in absolute value
by at least
\begin{equation}\label{eq:shareddiff}
 h'a_j-h b_j-
  \frac{\sqrt2\phi^2}{n^{3/2}}\sqrt{a_j(1-a_j)}
  -\frac{\sqrt2(\phi')^2}{(n')^{3/2}}\sqrt{b_j(1-b_j)} .
\end{equation}
Indeed the neutral contribution is multiplication of the
reciprocal by $\phi^4$ or $(\phi')^4$. Use Cauchy--Schwarz
on the two remaining coordinates, whose squared sum is
$n(1-a_j)/a_j$, and similarly after conjugation.
Expression \eqref{eq:shareddiff} exceeds $.452$, violating
the second projection in \eqref{eq:fibodd}. This proves
the bound.

\paragraph{The integer divisions.}
Taking norms in \eqref{eq:shareddio} modulo $a$ and $b$
gives
\[
      a\mid5b^2-1,\qquad b\mid5a^2-1,\qquad
                    ab\equiv\pm1\bmod5 .
\]
Indeed $nB\equiv-1\bmod a$, and likewise for $b$.
Thus each odd prime in $a$ is $\pm1\bmod5$ by quadratic
reciprocity, and $8\nmid a$. With $a\le64$ the following
table gives the full division check. A dash means no
divisor $b\ge a$ passes both the reverse divisibility and
the product residue.
\[
\begin{array}{r|r|l@{\qquad}r|r|l}
 a&5a^2-1&b&a&5a^2-1&b\\\hline
 1&4&1,4&31&4\cdot1201&-\\
 2&19&-&38&7219&-\\
 4&79&79&41&4\cdot11\cdot191&-\\
 11&4\cdot151&151&44&9679&-\\
 19&4\cdot11\cdot41&-&58&11^2\cdot139&-\\
 22&41\cdot59&-&59&4\cdot19\cdot229&-\\
 29&4\cdot1051&-&61&4\cdot4651&-
\end{array}
\]
At $(4,79)$ use $nB\equiv-1\bmod4$. The only rational
residue of $n\epsilon^l$ modulo four is $3$, using
$l\bmod3$, impossible. At $(11,151)$ the only such
residue modulo eleven is $7$ at $l=2\bmod5$, and
$151\cdot7\not\equiv-1\bmod11$.

Thus $a=1,b=1,4$ and $t\le8$. Taking the norm of $H-1$
gives
\[
 5L_{2(j-l)}=t^2(m-L_{2i})-
                     (5a^2+5b^2-1)/(ab)
\]
with Lucas numbers as above. For reproducibility, the
following are the values to be tested for $L_{2(j-l)}$
as $|i|$ increases with $L_{2i}<m$, $m\equiv(-1)^i\bmod5$.
\[
\begin{array}{r|l|l}
 t& b=1& b=4\\\hline
 2&-&7,3\\
 3&9&57,48\\
 4&43,27&191,143\\
 6&243,207&1011,903,147\\
 7&449,302&1897,1848,1456\\
 8&779,587&3247,3183,2671
\end{array}
\]
The comparison sequence starts
$2,3,7,18,47,123,322,843,2207,5778$. Only $m=16$ remains.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:fibsquare}]
In the ordinary order write $D=n^2 m_0\epsilon^h$.
Since $E/D$ is integral, $m_0\mid m$. The conditions
$m_0\ge1+2\sqrt5$ and $m_0\equiv(-1)^h\bmod5$ force
$m_0=m$. Also $D\ge D'$ gives $h\ge-1$, and
$m_0\epsilon^{-|h|}>1$.

If $h=0$, the translated vacuum of the sphericalization
at the nonidentity embedding of $F$ has ordinary dimension
$D/D'=\phi^4$ by \cite[(2.4)]{R7}. Its restriction already
contains $1+f+g+fg$ by \eqref{eq:sharedmates}. Thus this
is its whole restriction. On either remaining ordinary
character with $f=g=\phi$, equation (2.4) of that paper
gives $f_i/f_i'=\phi^4$. This is impossible since
$f_i/n$ is a $d$-number prime to five, so that
$f_i/f_i'$ is $\phi$ to a power congruent to two modulo four.

For $m_0=19$, $D$ has odd norm. By \cite[Theorem~3.2]{R7}
there is a spherical section. Its dimension character
after making both Fibonacci dimensions positive must
be the ordinary Perron row. In fact both exterior dimensions
vanish at five by the relative-product argument, so the
uniqueness of the other local factor in
Lemma~\ref{lem:sharedlocal} applies in the ordinary order.
Hence $E=D$ in this embedding. Equality of the two
remaining codegrees, the case giving nineteen, forces the
ordinary dimensions of $X,Y$ to coincide by the argument
$U=\pm V$ above. More explicitly $U=V=\phi^j$,
$1+2n\epsilon^j=19\epsilon^h$. Its norm is
$21+10 F_{2j+1}$ with $F_i$ the Fibonacci sequence, so
$j=4,-5$. The second gives a dimension less than one.
Thus $j=4,h=3$. The second-indicator vector must be the
restriction of the Galois mate of the vacuum, by odd norm
and Proposition~\ref{li:rotation}. Its dimension must be
$D/D'=\phi^{16}$. But the sum of all simple dimensions
is only $\phi^4+2\phi^2 n\phi^4$, a contradiction.

Finally $m_0=16$ forces $h=2$. Now
\[
         U^2+V^2=(16\epsilon^2-1)/n=9+13\phi .
\]
Up to exchange the only positive pair in $\Z[\phi]$ is
$U=\phi,V=2+2\phi$. Indeed the sum of squares of the four
integer coefficients is nine. The coefficient of $\phi$
in the sum of squares requires the pattern $2,2,1,0$
with the two twos together and the one on $\phi$.
In particular $X,Y$ are self-dual. In $X^2$ the interior
part is $1+fg$. Write $A,B$ for the exterior coefficients
on the two pairs, using $\phi$ to record the second member
of each. They belong to $\Z_{\ge0}+\Z_{\ge0}\phi$ and
\[
                 A+2\phi B=x-n/x=2+2\phi .
\]
By reciprocity $XY$ has first coefficient $B$, so the
second is $x-B/(2\phi)$. Thus $2\mid B$, forcing $B=0$.
But this gives a rank-six subcategory containing two
commuting Fibonacci objects, excluded here by
Theorem~\ref{thm:sixbase}. This completes the proof.
\end{proof}
\section{A Fibonacci object and a line}\label{sec:fibline}
Let $f$ be Fibonacci in a commutative ring, and assume
trivial universal grading. The action of the line group
on the Fibonacci pairs has a regular orbit through $1$.
If the group has order four the ring is the graded product
with the pointed ring. If it has order three we have the
rank-six subcategory on its orbit and Theorem~\ref{thm:sixbase}
applies. Thus we take the line group of order two with
generator $g$. Put $n=2+\phi$, $F=\Q(\sqrt5)$ and write
$\cB$ for the subcategory generated by $f,g$.

\subsection{Two pairs fixed by the line}
\begin{proposition}\label{prop:fibfixed}
If $g$ fixes the four exterior simples, the ring is
$\Fib\boxtimes\Rep(D_{10})$.
\end{proposition}
\begin{proof}
Use $X,fX,Y,fY$ for these simples. The existence of fixed
points trivializes the pointed associator. Choose the
Fibonacci lift of $f$ and transport scalars to take its
positive embedding. Use the positive lifts of $g$ and
of the exterior simples. In the signed order $g$ still
fixes the four exterior simples and $f$ acts as before by
the dimension vector. Both orders are commutative, by the
same sector count as in the preceding section with $g=-1$
in place of the mixed sector. At $g=-1$ the characters
are supported on $\cB$, with codegrees $2n,2n'$.

In either order let $x,y$ denote the dimension values of
$X,Y$, and $G=D$ or $E$ as appropriate. Then
\[
             G=2nH,\qquad H=1+(x^2+y^2)/2 .
\]
The numbers $x^2/2,y^2/2$ are integral by the internal
end argument of Lemma~\ref{lem:sharedlocal} with $1+g$.
At two, $F$ is unramified quadratic and the factor at
$g=-1$ has dual lattice its maximal ideal. All dimension
rows reduce to its residue over the corresponding embedding
of $F$, since $x,y$ reduce to zero. Thus
Proposition~\ref{li:conductor} gives a single other local factor,
a DVR with residue field $\F_4$, necessarily the completion
of $K$. Here again use Proposition~\ref{li:fields} and observe
that all places at two must occur in this same block.
The extension over $F$ is totally ramified there, of
degree at most three. The degree three case is impossible
since the extension is abelian over $\Q$, so there is no
tame ramification at two. Thus $K=F$ or is quartic.

\paragraph{The quartic case.}
Use $s=I(1),w=I(g)$ in the sphericalization and write $n_-$
for the sum of the two ordinary $g=-1$ labels. Then
\[
      S n_-=(s-w)/4,\quad
      \|w\|^2=16,\quad (s,w)=8,\quad
      \|P_1 w\|^2=12-W_- ,
\]
where $W_-$ is the $w$-sum on the four $g=-1$ labels
of both orders. Indeed for the first identity add the two
character values divided by $4n,4n'$ as in the induction
formula. The support of $w$ has twists $\pm1$ by the
trivial pointed associator. Use $\langle w,Tw\rangle
=\langle Sw,w\rangle$ for the last equation, as in
Lemma~\ref{lem:weightsfg}.

Off the four dimension rows and the two negative rows
in each order there are just two more rows. Their combined
$w$-sum over both orders is four. In fact they form a
union of geometric dyadic blocks in the sphericalization
by the local result above. Their sum vector $h$ is thus
fixed by the dyadic modular group by
Theorem~\ref{li:invariance}. Meanwhile $n_-$ is fixed
away from two, since it and its $S$-image are supported
on twists of order dividing two. Consequently
$\langle h,S n_-\rangle=\langle h,n_-\rangle=0$.

On all dimension rows $w_i=0$. This holds throughout
either orbit if true at one point by rationality of the
line evaluations. For the signed orbit start at the
vacuum. On the Perron label $A$ the two evaluations of
$FA$ at $g=-1$ are totally positive by
\cite[Lemma~2.1]{R7}. They are $1-w_A+c\phi$ and
$1-w_A+c\phi'$ for some integer $c$, forcing $w_A=0$.
It follows that $W_-=4$, hence $\|P_1w\|^2=8$.
Every nonzero coordinate there must be one by $(s,w)=8$.
In particular all four negative labels occur, and all
four other rows outside the two dimension orbits occur.
But $(SP_1w)_1=1/2$ since $P_1w=(w+Tw)/2$ and
$STw=Tw$. The four negative labels alone contribute
$1/(2n)+1/(2n')=1/2$, impossible.

\paragraph{The two remaining codegrees.}
We have $K=F$. Write $x=2U,y=2V$ by the local divisibility,
so $H=1+2(U^2+V^2)$ is a dyadic unit and $v_2(G)=1$.
In each order the other two rows over $f=\phi,g=1$ have
codegrees $ng_1,ng_2$ with $g_1,g_2$ integral in $F$.
We claim these are dyadic units. Their reciprocal sum
after removing $1/n$ is
\[
             1/g_1+1/g_2=(U^2+V^2)/H.
\]
If $g_1=g_2$, then $U^2+V^2$ divides two. The norm is
at least four by the two nonzero squares, so the sum
generates $(2)$, yielding the claim.

Otherwise both rows are defined over $F$, as in
Lemma~\ref{lem:fibinteger}. Any failure of the claim
would give valuation one for both $g_i$ by the sum
formula and divisibility of both codegrees into $E$.
Write $p,q$ for the values at $X,Y$ in one such row.
Then
\[
       g_i=2+p^2+q^2,\qquad Up+Vq=-1 .
\]
Thus $p\equiv q\bmod2$. However $H$ is rational modulo
four. Indeed a totally positive $d$-number in $F$ prime
to two is an odd integer times $\phi^{2j}$ or
$\sqrt5\phi^{2j+1}$. The power of $\phi$ is divisible
by three since $H\equiv1\bmod2$. Use $\phi^6=1\bmod4$
and $\sqrt5\phi^3=3\bmod4$. Thus $U+V\bmod2$ belongs
to $\F_2$, and the second equation forces $p,q\equiv1\bmod2$.
This contradicts $v_2(g_i)=1$.

Dyadic transfer (Theorem~\ref{li:transfer}) now matches
the two other rows with those of the opposite order
preserving codegrees and the embedding of $F$.
The latter is detected by reduction of the Fibonacci
generator. The reciprocal sum over $g=1,f=\phi$ gives
$E=D$. We can therefore work with the positive center.

\paragraph{A difference of two classes.}
In the ordinary dimensions $U,V\ge1$. Indeed apply
Lemma~\ref{lem:mass} at the identity of the dual for
either pair. The contribution of $\cB$ lies in $1+g$
in the sense of \eqref{eq:smallalgebra}, so it is one
or two, whereas $x^2/2,y^2/2$ and all exterior
contributions are divisible by two. Thus it is two
for both pairs.

Let $B$ be the restriction of the conjugate vacuum for
the nonidentity automorphism of $F$, and let $z$ be the
second-indicator class. Then
\[
          B_{\cB}=1+f,\quad z_{\cB}=(1+f)(1+g).
\]
The first equality follows by the Galois rule on the
induction vectors of the four classes, or by restricting
the character formula to $\cB$. In fact at the vacuum
the four multiplicities $1,0,0,0$ go to $1,1,0,0$ in
order $1,f,g,fg$. The second follows from the product
of the pointed and Fibonacci subcategories. The product
structure follows as for Lemma~\ref{lem:weightsfg},
using the unique relative lift of $g$.

By Proposition~\ref{li:rotation} the difference $z-B$ vanishes
on the two other rows over $f=\phi,g=1$, since their
codegrees are dyadic units. On the positive line sector
at this embedding the shortened coefficient row of
$z-B$ must therefore be proportional to $(1,U,V)$,
which annihilates these two rows by orthogonality.
The first entry is $1+\phi$. Hence the two exterior
coefficients are $(1+\phi)U,(1+\phi)V$. Neither can
exceed $1+\phi$ since $B$ is nonnegative. Thus
$U=V=1$, and $1,g,X,Y$ form the integral subcategory
with dimensions $1,1,2,2$. \hyperlink{cite.R4}{The rank-four theorem} gives
$\Rep(D_{10})$, and the product with Fibonacci follows.
\end{proof}
\subsection{Regular action of the line}
Suppose next that $g$ exchanges the exterior pairs. Write
\begin{equation}\label{eq:fibregular}
 \begin{gathered}
  X^*=hX,\quad h\in\{1,g\},\qquad
  XX^*=1+(a+bg+cf+efg)X,\\
  A=a+b,\quad B=c+e,\qquad r=A+B\phi,\quad
  t=a-b+(c-e)\phi,\\
  x=d_X=r/2+w,\quad w=\sqrt{1+r^2/4},\qquad
  D=2n(1+x^2).
 \end{gathered}
\end{equation}
Indeed the terms of $XX^*$ in the subcategory follow from
the regular action. For $h=g$ duality gives $a=b,c=e$.
We have $a+c,b+e>0$ since support in either coset gives a
grading, replacing $X$ by $gX$ as necessary. At $B=0$
the four simples $1,g,X,gX$ span a subcategory and one
has a product with Fibonacci. By the rank-four result and
the grading assumption the second factor is $P_6,S'$ or
$2D2$, in the notation of Section~\ref{sec:reg4}.

\begin{proposition}\label{prop:activesign}
Suppose $B>0$. Then the pointed subcategory has nontrivial
associator. Moreover in the signed order the analogue of
$t$ is zero, and $A,B$ are even.
\end{proposition}

\begin{proof}
As in Section~\ref{sec:reg4}, $x$ is a unit outside $F$
and $K=F(w)$ is quartic. Use lifts preserving the
Fibonacci rule, the positive lift of $g$, and the products
with a lift of $X$. Use an embedding positive on Fibonacci.
The four lifts in the subcategory form its positive copy.
Indeed $g$ commutes with $f$ by dimension, and $g^2=1$.
The chosen lifts commute with that of $X$ for the same
reason, so the signed order is commutative. Use subscripts
$s$ for its versions of $a,b,c,e,r,t,x,w$, with coefficients
congruent modulo two to the ordinary ones. In particular
$E=2n(1+x_s^2)$ with
$x_s^2=1+r_s x_s$. We can and do reverse the lift if needed
to take $x_s>0$ except when specifying a different convention.
By Proposition~\ref{li:fields} we have $K=F(x_s)$.

In the two sectors $g=\pm1$ the characters at $f=\phi$
come from $z^2=1+m z$ for $m=r_s,t_s$ respectively,
with codegrees $2n(1+z^2)$. The exception $h=g,g=-1$
uses $z=\pm i$ with codegree $4n$, and $t_s=0$ by
duality. We use the unaltered mate condition on lifts
since a dual and a translate by $g$ have the same
nonzero spherical dimension. There are also the conjugate
equations over $f=\phi'$.
Let $\eta=\nu_2(g)$ and let $\epsilon,\epsilon'$ denote
the signs on the two exterior pairs, both zero for $h=g$.
They are constant on each pair by the proof of
Lemma~\ref{lem:fibsign}. Call the sector $g=\eta$
the selected sector, with parameter $m$, and set
$s=(\epsilon+\eta\epsilon')/2$.

\paragraph{The selected sector.}
For $i=0,1$ use the two real places and put
\[
   h_i=1/(2n_i),\qquad H_i=2\phi_i^2 h_i=1-2h_i .
\]
The sums of the reciprocals and of the second entries
$\chi(z_2)/f_\chi$ in the selected sector at place $i$
are $h_i,H_i$, respectively. Here $z_2$ denotes the signed
second class. The differences are, in the same order,
\[
    q_i=h_i\,\frac{m_i}{\sqrt{4+m_i^2}},\qquad
    y_i=H_i\,\frac{m_i-2s}{\sqrt{4+m_i^2}} .
\]
Both differences are zero in the exceptional imaginary pair.

If the roots split over $F$, the second differences must
vanish. Indeed use the projection of \eqref{eq:fibodd}
at five and its identical proof at the trivial character
with bound one. The two pairs of rows over both places
in this sector alone use at least $(H_0-H_1)^2=1/5$
and $(H_0+H_1)^2=1$ respectively, by the parallelogram
identity. Thus both the sum and the difference of the two
$y_i$, with the appropriate orientation, vanish.
So $m=2s$, and $m=\pm2$ does not split. This gives
$m=s=0$.

Otherwise $m\ne0$ and the codegree puts the two roots
in $K$. At the two characters nontrivial over $F$ put
$Q=q_0\pm\iota q_1,\ Y=y_0\pm\iota y_1$, with $\iota=1$
or $i$ according as $K$ is biquadratic or cyclic.
Use linked signs at each conductor $d$. As in
Proposition~\ref{prop:fibsquarereg},
\begin{equation}\label{eq:frsel}
    \sqrt d\begin{cases}
      \max(|Q|,|Y|)&d\text{ odd},\\
      (|Q|+|Y|)/2&d\text{ even}
    \end{cases}
       \le 1 .
\end{equation}
Averaging the bounds gives $|q_i|+|y_i|\le2/\sqrt{15}$,
using $1/\sqrt8+1/\sqrt{40}<2/\sqrt{15}$.
Thus $|m_0|<4.80$, $|m_1|<5.94$ by substituting the
two displayed fractions, using $|s|\le1$.

Write $m=u+v\phi$ with $v\ge0$ by a choice of orientation,
also $u\ge0$ if $v=0$. The next table uses the square
and five-times-square test of
Proposition~\ref{prop:fibsquarereg}. For each nonsplit
entry it gives a lower bound on the larger left hand
side in \eqref{eq:frsel}, minimizing over $s$ and the
orientations. An exact value of at most one is shown
with its required $s$.
\[
\begin{array}{c|c|l|l}
 v&u\text{ tested}&u\text{ retained}&\text{bound}\\\hline
 0&0,\ldots,4&2,3&1/2\ (s=1),\ 1.50\\
 1&-5,\ldots,3&-4,-2,1,3&2.06,\ 1.11,\ 1\ (s=1),\ 2.23\\
 2&-4,\ldots,1&-4,-2,0&1.56,\ 1.70,\ 1.50\\
 3&-4,\ldots,-1&&\\
 4&-3,-2&-2&2.90
\end{array}
\]
For example at $v=1$ use conductors $35,15,15,35$,
and at $v=2$ use $(12,60),20,20$.

If $\eta=1$ the parameter is $r_s$, necessarily nonsplit.
But $4ww'\le4w_sw_s'$ by taking norms of $E/D$.
At $m=2$ this bounds the norm of $4+r^2$ by $64$,
while $A,B$ are even with $B\ge2$. At $m=1+\phi$
the bound is $45$ with both $A,B$ odd. Only $A=B=1$
can work, using $4+r^2\le45/4$. Then $t=\pm(1-\phi)$
by the support condition and the norm of $4+t^2$ is
$29$. This cannot give a split or an abelian quartic
field. This proves $\eta=-1$.

For this sign the two nonsplit possibilities require
$h=1$ and opposite exterior signs. By choosing $X$ or
$gX$ and its lift we use $t_s=2$ or $1+\phi$,
$\epsilon=1,\epsilon'=-1$. We exclude both possibilities.

\paragraph{Fourier entries between orbits.}
In the sphericalization write $P$ for the ordinary Perron
label, $C$ for the vacuum, $L$ for the signed negative
sector label over $\phi$ at $z=(t_s+\sqrt{4+t_s^2})/2$.
For any of $P,C,L$ write $e_R$ for its coordinate vector
and $R_\chi$ for the normalized Fourier vector on its
four translates, with a character $\chi$ nontrivial over
$F$. In this paragraph and the next two, $J$ acts by
permutation of coordinates. Put $R_\chi^-=(1-J)R_\chi/\sqrt2$.
The signed minus entries of $S$ are twice the entries
between the corresponding signed labels. Between a signed
label and an ordinary minus vector the multiplier is
$\sqrt2$, while between ordinary minus vectors the entries
are zero \cite[\S2.3]{R7}.

For the positive lifts of $1,f,g,fg$ the restriction
multiplicities of $C,P,L$ are $1,0,0,0$, and no opposite
lift occurs. To verify this, the traces at $g,fg$ in the
two orders vanish. For $f$ the two orders have the same
action, so no opposite lift occurs. The $f$-multiplicity
in a restriction over the unit is zero or one, interchanged
when the automorphism conjugates $\phi$, as in
\eqref{eq:sharedmates}. It is zero at the vacuum. At $P$
and $L$ it is zero also, by summing $S_{C,R}$ and its
translate on $C$ by the involution $\tau$ over $F$.
Indeed the induction formulas with $C$ on the character
side give $(1+b\phi)/(4n)$ where $b$ is that multiplicity,
while with $R$ on the character side they give $1/(4n)$.
Here the exterior terms cancel by the two roots.

For clarity, if the restriction of $R$ evaluates to
$1+l z$ on one of the above characters, the coefficient
of the difference on its two translates over $F$,
after doubling the $S$-entries, is up to orientation
\begin{equation}\label{eq:frrho}
       \frac{m-2l}{2n\sqrt{4+m^2}} .
\end{equation}
Take its Fourier transform on the two places with the
factor $\pm\iota$ as above. This gives the bilinear
entry on the two Fourier vectors (for twice $S$).
Indeed $S_{\alpha R,\beta V}=(\alpha\beta)S_{R,V}$
on induction labels by the Galois formula. The coefficient
$l$ belongs to $\Z[\phi]$, obtained by adding or
subtracting the two exterior restriction coefficients
in the chosen order.

\paragraph{The orbit at eight.}
Suppose $t_s=2$. Now $K=F(\sqrt2)$. Each of $r,r_s$ is
even by congruence. For $m=r,r_s$ we have
\[
       m/2\equiv1\bmod2,\qquad
       \sqrt{1+m^2/4}/\sqrt2\equiv1\bmod2 .
\]
Indeed $1+(m/2)^2$ is twice a square in $F$, so at
the inert prime it vanishes. Then its quotient by two
is one modulo two, proving the second assertion.
Further $t\equiv r_s\bmod4$ by the second signs.
In fact for each summand in $XX^*$ the lift of negative
second sign occurs evenly by \cite[Lemma~3.6]{R7}.
Consequently $a_s\equiv a,\ b_s\equiv-b$ and similarly
$c_s\equiv c,\ e_s\equiv-e\bmod4$.
Thus $t/2\equiv1\bmod2$, and $1+t^2/4$ has valuation
one. This gives another ordinary four-orbit, say with
representative $M$, with two roots over $F$.

Consider the column of the compression of $\sqrt d S$
at $L_\chi$ on the twist-one type of conductor $d=8$
or $40$, with bilinear pairings. Pairing with $C_\chi$
gives modulus $1/2$ at each conductor, by
\eqref{eq:frrho}. For the entries paired with $P_\chi^-$
and $L_\chi$, use \eqref{eq:frrho} on the signed
negative character and write $1-l=u+v\phi$.
After scaling by $\sqrt d$ the two Fourier values of
\eqref{eq:frrho} have absolute values
\[
                  |u|,\qquad |2v-u| .
\]
Thus the actual paired entries are these values divided
by $\sqrt2$ and by $2$, respectively.

We claim $l\equiv0\bmod2$ in both applications. At $P$
its value modulo two is unchanged on using the signed
positive character instead. The coefficient there is
\[
                    r_s/2-(w_s/w)r/2 ,
\]
by evaluating $FP$ at the spherical row as $E/D$.
This proves the congruence for $P$ by the dyadic formulas.
At $L$ use instead the ordinary Perron row on $FL$.
Symmetry of $S$ and \eqref{eq:frrho} show that its
exterior coefficient is
\[
                  r/2-(w/\sqrt2)(1-l_P),
\]
where $l_P$ is the preceding signed negative coefficient
at $P$. This gives the claim at $L$.

In particular the two integers $u,2v-u$ are odd.
The three displayed contributions to the squared norm
of the compressed column are at least $1/4,1/2,1/4$.
They exhaust the norm bound one. This column is
orthogonal to the column at $M_\chi^-$, since equality
for a contraction gives an isometry on the source line.
But the latter column has zero entries at $P_\chi^-$
and $L_\chi$, by the sector rule and the saturation just
proved. Thus it has zero entry at $C_\chi$ as well.
At both conductors this would make the two differences
for $1/f_M$ vanish, impossible since $t\ne0$.

\paragraph{The orbit at fifteen.}
Suppose $t_s=1+\phi$, so $4+t_s^2=3n$ and $K$ is the
real fifteenth-root field. We give the equality argument
at odd conductor. Compress to the diagonal type $\chi$
fixed by $T^2$, and use complex conjugation of coordinates
to return the inverse type to the source. Let $\mathsf A$
denote the resulting antilinear operator for $\sqrt{15} S$,
and $\mathsf B$ the one for $\sqrt{15}\chi(2)^{-1}ST^2S$.
They are commuting self-adjoint contractions on the
underlying real space, where self-adjointness means that
the associated complex bilinear pairings are symmetric.
Indeed on the odd factors the two compressions agree
by Bruhat, with norm at most one including the scaling.
At two the compressed $S$ is supported on the invariants
of the kernel modulo two. On this space $ST^2S$ acts by
the identity, and the space is stable under conjugation.
This proves commutation, including the conjugations,
and the norm assertion as in Lemma~\ref{li:shell} and Corollary~\ref{li:dyadic}.

The entry of $\mathsf B$ from $C_\chi^-$ to $L_\chi^-$
has modulus one. This follows from the formula for $Y$,
using the signed minus entries of the second word in
\cite[Lemma~7.1]{R7}. Thus
$\mathsf B C_\chi^-=\alpha L_\chi^-$ with $|\alpha|=1$,
and $\mathsf B^2 C_\chi^-=C_\chi^-$. The two diagonal
bilinear entries of $\mathsf A$ on these unit vectors
are complex conjugate up to $\alpha^{\pm2}$, by moving
$\mathsf B$ across the pairing and commuting it with
$\mathsf A$. Here
\[
      \alpha^2\in\{(1+2i)/\sqrt5,(1-2i)/\sqrt5\}.
\]
Indeed square the above $Y$ and multiply by $-15$,
since $\chi(2)^2=-1$.

Write $L_s=\sqrt{4+r_s^2}$, $L_t=\sqrt{4+t_s^2}$.
Cancel the common scaling $\sqrt{15}$ in the two
diagonal entries. By \eqref{eq:frrho} the real and
imaginary parts at $L_\chi^-$ belong to
$(2n L_t)^{-1}\mathcal O_K$, since $n$ and $L_t$
generate Galois-invariant ideals. Thus at $C_\chi^-$
the real part gives
\[
               \sqrt5 L_t\, r_s/L_s\in\mathcal O_K .
\]
Since $r_s$ is odd at two and coprime to $L_s$ at all
odd primes, $L_s$ divides $\sqrt5 L_t$. Consequently
\[
       N_{F/\Q}(4+r^2)\le N_{F/\Q}(4+r_s^2)
                         \le25\cdot45 .
\]
For odd $A,B$ the following are all norms in this range.
Use $A+B\phi<16.66$ and
$u^2+uv-v^2$ with $u=4+A^2+B^2,v=B(2A+B)$.
\[
 \begin{array}{c|l|l}
 B&A&\text{norms}\\\hline
 1&1,3,5&45,245,1109\\
 3&1,3&181,349\\
 5&1,3&725,509
 \end{array}
\]
Only $45$ can work since $4+r^2$ must be $3n$ times
a square in $F$ (the valuation at three is odd).
We have already excluded $A=B=1$.
This completes the proof of Proposition~\ref{prop:activesign}.
\end{proof}

\begin{corollary}\label{cor:fibnong}
If $B>0$, then $X^*=gX$.
\end{corollary}
\begin{proof}
Suppose $h=1$. By Proposition~\ref{prop:activesign} the
two exterior signs coincide. Every one of $a,b,c,e$ is
even. Indeed lift $X$ to the relative center for $g$,
working in the sphericalization. A lift exists since
conjugation fixes its class and the stabilizer is cyclic.
Each of the exterior lifts downstairs is self-dual,
but no lift of one of them to the relative center can
be self-dual by Lemma~\ref{lem:crosssign} and $\eta=-1$.
In the product of a relative lift with its dual they
therefore have even multiplicities after forgetting.
The signed coefficients are even as well. As $t_s=0$,
we have $r_s\equiv0\bmod4$, and the even multiplicity
of each negative sign in this square gives
$r\equiv\epsilon r_s\bmod4$.

Thus $K$ is unramified at two: the roots of
$u^2=1+r u$ may also be written $u=r/2+\sqrt{1+r^2/4}$,
where the radicand is one modulo four. For the signed
positive sector put $v_i=r_{s,i}/(2w_{s,i})$. Its two
differences for the reciprocal and the second entry are
up to linked orientations
\[
                 h_i v_i,\qquad -\epsilon H_i/w_{s,i}.
\]
At $i=1$ the larger absolute value is at least
$(h_1^{-2}+H_1^{-2})^{-1/2}>.219$.
In a biquadratic field the bounds of \eqref{eq:frsel}
average to at most $(1+1/\sqrt5)/(2\sqrt{13})<.201$.
In a cyclic field the only possible odd conductor is
fifteen. Then $|h_1v_1|\le 1/\sqrt{15}$ gives
$w_{s,1}<1.43$. As in \eqref{eq:pairlambda},
$w_s/w$ is integral in $F$, positive and at most one.
If strictly less than one the absolute conjugate is
at least $\phi$, by the fundamental unit or the norm.
Thus we can work in a positive conjugate.

Write $v=r/(2w)$, $v'=r'/(2w')$, with $w'>0$ as above.
Set $\rho=w'/w=\phi^{-j}$. Here $j$ is odd and positive.
It is divisible by three since $w^2,w'^2$ are one
modulo two and $\phi$ has order three there.
For $j=3$ use $w'<1.43$ and $A,B\equiv0\bmod4$
to get $B=4$, $A=0,4$. At zero the norm of $4+r^2$
is $464$, not five times a square. At four the
reciprocal transform has modulus $1/\sqrt{15}$.
Equality forces invariance at two, since on the other
parts of the dyadic upper triangular invariants the
compressed $S$ has norm at most $1/2$. Thus the second
transform must be the first times $\chi(2)=\pm i$
by Bruhat. Yet the two transforms agree up to a real
sign, since $h_i r_i/2=H_i$.

Finally let $j\ge9$. Let $p,y_2,y_3$ denote $1/D$,
the second entry, and the real third entry at the vacuum.
As in Lemma~\ref{lem:thirdjoint},
\[
    \max(|\widehat p|,|\widehat y_2|)
                 +\tfrac23|\widehat y_3|\le 1/\sqrt{15}.
\]
Indeed the second compression has the same support at
three as the first by Bruhat and uses contraction at two.
The maximum is at least $.219$ by the preceding calculation.

Write $u$ for the sum of the real parts of the third
indicators on $X,gX$, and $l$ for the corresponding
sum on $fX,fgX$.
Then $u\le A$ by the two trivalent dimensions. The third
entries have differences
\begin{equation}\label{eq:frthird}
     y_{3,i}=h_i\big(u+l\phi_i-\phi_i^2 r_i/2\big)/w_i.
\end{equation}
Indeed the neutral third class is $1+f$ by the product
structure. Thus
\[
 \sqrt{1+\rho^2}\,|\widehat y_3|
 \ \ge -y_{3,0}-\rho y_{3,1}
 \ \ge \frac{B-A}{4w}
       =\frac{\phi^{-2}v-\phi^2\rho v'}{2\sqrt5}.
\]
The last expression exceeds $.077$ since $\rho<.0132$
and $v\ge\sqrt{1-\rho^2}$. This contradicts the joint
estimate.
\end{proof}

\subsection{A dual pair and the prime two}
We retain $B>0$, so $h=g$. Thus $r=2(a+c\phi)$ and
$t=t_s=0$. We give a local restriction in a positive
conjugate before using the odd-conductor bounds.

\begin{lemma}\label{lem:frkernel}
Suppose there is a positive conjugate. The relative
center $\mathcal D=Z_{\langle g\rangle}(\cC)$ has four
lines, generating a Klein group. Outside its product with
Fibonacci it has a regular orbit under this product.
For a lift $Y$ of $X$ let $b$ denote the unique line
with $Y^*=bY$, and write $z$ for the nontrivial character
line over the unit. Then
\[
  YY^*=1+(1+b)(L+zM)Y,\quad
    L,M\in\Z_{\ge0}[f],\qquad (L+M)(\phi)=r/2 .
\]
Here evaluations use coefficients in the basis $1,f$.
Set $k=2(L-M)(\phi)$. If $k\ne0$, then
$w_k=\sqrt{1+k^2/4}$ generates $K/F$, and $w_k^2$ is a
$d$-number.

For an odd prime $p\ne5$ dividing the norm of $D$, suppose
$w_k^2$ is a unit at $p$, taking $w_0=1$. At every label
$W$ of $Z(\cC)$ with twist order divisible by $p$ one has
\begin{equation}\label{eq:frunitatp}
    F W\text{ supported outside }\cB,\qquad
    S_{1,W}=\frac{u+v\phi}{n w},\quad u,v\in\Z.
\end{equation}
\end{lemma}
\begin{proof}
Use the argument of Lemma~\ref{lem:relativeCodegrees}.
The lines are the pointed double of the pointed category
on $g$, the product of two opposite semion categories.
Equivalently the lifts over $g$ have twist $\pm i$ and
square one. The Fibonacci generator has its Fibonacci
lift from the product category. It commutes with $Y$:
to see this, lift $X$ over Fibonacci as in
Lemma~\ref{lem:fibsign}. Its crossing with $f$ is a map
in the relative center for $g$ if the two crossings are
compatible. Conjugation by $g$ transports the relative
lift over Fibonacci to another such lift, using the
product constraints on $f$. By uniqueness any isomorphism
on $X$ is then an isomorphism of these lifts, exactly
the required compatibility. Thus the lifts give the
asserted regular orbit, and taking duals gives the displayed
form of $YY^*$.

Among the four line characters the two negative on $b$
give the imaginary equations with $Y=\pm i$ and
codegrees $8n_i$. The other two give the real equations
with parameters $r,k$ respectively and codegrees
$4n_i(1+y^2)$, with $y$ the root in question.
The center of $\mathcal D$ is the product of $Z(\cC)$ and
the reverse pointed double, with the forgetting description
of Lemma~\ref{lem:relativeCodegrees}. In particular the
induction labels at $k$ project to labels over $g$, since
the character on $z$ is nontrivial. This follows by
monodromy with the character line of the pointed double,
as in Section~\ref{sec:orbiteight}. The value on $b$
also specifies which of the two lifts of $g$ occurs,
so all four labels at $k$ project to distinct labels
of one twist $i$ or $-i$. Their normalized vacuum entries
in $Z(\cC)$ are
\[
                     1/(2n_i(1+y^2)).
\]

The roots are in $K$ if $k\ne0$, by the codegrees of
$\mathcal D$ and $y^2=1+k_i y$. They cannot belong to $F$.
Indeed the restriction in $\mathcal D$ of the label at
the first place contains precisely one line, the unit,
and no translate of $f$ by a nonidentity line. This
follows by regular traces. Its dimension is
$(1+x^2)/(1+y^2)=1+l\phi+C x$ with $l\ge0,C\in F$.
If $y\in F$, comparison of the constant terms gives
$2/(1+y^2)=1+l\phi$, forcing $l=0$ and $y^2=1$.
The $d$-number assertion follows by the codegree theorem
\cite[Theorem~1.2]{OstrikD} since $y$ is a unit.

For the last claim the restriction of $W$ has zero
neutral part by the twists in the center of $\cB$.
Apply the vanishing argument of Proposition~\ref{prop:thirdlift}
to $W$ paired with the unit of the pointed double. All
induction columns except the four from $r$ have codegrees
prime to $p$. Their entries must vanish at this label.
Evaluating the restriction in $\mathcal D$ at the three
nontrivial line characters and both Fibonacci places
therefore gives equal coefficients on the four translates
of $Y$ and equal coefficients on the four translates
of $fY$. Forgetting this restriction to $\cC$ yields
\eqref{eq:frunitatp}, since $D=4nwx$.
\end{proof}

\begin{proposition}\label{prop:frodd}
In \eqref{eq:fibregular} with $B>0$ the field $K$ ramifies
at two.
\end{proposition}
\begin{proof}
Suppose it does not. For any $m=2u$ used below with
$\sqrt{1+u^2}$ generating $K/F$, $u\equiv0\bmod2$.
Indeed $u\equiv1$ gives valuation one for $1+u^2$,
and otherwise the unramified square root reduces to $1+u$,
so its square agrees with $(1+u)^2$ modulo four.
Thus $w^2\equiv1\bmod4$. In $w/w'=\phi^j$ we have
$3\mid j$. The bounds at the odd conductors applied to
the signed dimension orbit give
\[
 h_1\sqrt{1-w_{s,1}^{-2}}\le
 \max\big(1/\sqrt{15},(1+1/\sqrt5)/(2\sqrt{13})\big).
\]
As in Corollary~\ref{cor:fibnong}, $w_{s,1}<1.43$ and
we have a positive conjugate.

For any of our nontrivial-over-$F$ characters let $d$
be its conductor and let $v_\chi$ denote the normalized
vacuum Fourier vector in the positive center. Write
$P_\chi$ for the reciprocal transform, the bilinear entry
of $S$ at $v_\chi$. The second entry vanishes since
the second class is $(1-g)(1+f)$. Thus by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} we have
\[
             \sqrt d\, |P_\chi|\le 3/4.
\]
The two transforms are up to orientations
$h_0 r/(2w)\pm\iota h_1 r'/(2w')$.
Since $r/(2w)\ge\sqrt{1-\phi^{-6}}$, only conductor
fifteen in the cyclic case and $(13,65)$ in the
biquadratic case are possible. Indeed at $35$ the bound
is less than $.127$ and at $17,85$ the two bounds
average to less than $.132$.

\paragraph{A one-sided fourth root.}
Take $k$ from Lemma~\ref{lem:frkernel}. If nonzero, put
$K_\chi$ for the same reciprocal transform with $k,w_k$
in place of $r,w$. We have
\begin{equation}\label{eq:frfourth}
         2d\, |K_\chi|^2\le 1-\sqrt d\,|P_\chi|.
\end{equation}
Indeed the four labels above $g$ with parameter $k$
contribute $|K_\chi|^2$ to $Sv_\chi$ at one of the two
twists $\pm i$. This follows from their vacuum entries
by the Galois formula on the vacuum row, since the
four entries are the four conjugates. Project $Sv_\chi$
first to the space of trivial odd twist. Its squared norm
is at most $1/d$. In this projection the masses at the
two fourth roots $i,-i$ agree. In fact the vector before
applying the dyadic $S$ is fixed by the dyadic upper
triangular group, so the expectations of the dyadic lower
unipotents of all odd parameters agree, by the triangular
factorization in Lemma~\ref{li:projection}. Taking the two additive
Fourier coefficients of conductor four proves the assertion.
Finally both these masses come from the complement of
dyadic level two. The squared projection of $v_\chi$
on level two is at least $\sqrt d\,|P_\chi|$ since the
dyadic compression of $S$ is supported there. Applying
the odd norm bound to the complement proves
\eqref{eq:frfourth}.

Now at least one of $w_k,w_k'$ is at least $\phi^3$ if
they differ. Indeed their ratio is a power of $\phi$
with exponent divisible by three as above. If they agree,
$k$ is rational or of trace zero, impossible at fifteen.
In that equal case $k/2$ is an even rational integer
or an even multiple of $\sqrt5$, giving $|k|/(2w_k)\ge
2/\sqrt5$. At fifteen both $|P_\chi|,|K_\chi|$
are at least $h_0\sqrt{1-\phi^{-6}}>.134$,
contrary to \eqref{eq:frfourth}.
At thirteen and sixty-five, each scaled $|P_\chi|$
is greater than $.53$. Indeed their unscaled sum is
at least $2h_0\sqrt{1-\phi^{-12}}$ and each is at most
$3/(4\sqrt d)$. It follows that the sum of the two
$|K_\chi|$ is at most
$\sqrt{.47/2}(1/\sqrt{13}+1/\sqrt{65})<.195$.
But it is at least $4h_0/\sqrt5>.247$. This proves $k=0$.

\paragraph{A dyadic unit.}
Take $p=3$ or $13$ respectively. Its occurrence in
the conductor implies its occurrence in the dimension
norm by Corollary~\ref{li:primeexp} and the congruence
representation. At any label with twist order divisible
by $p$, \eqref{eq:frunitatp} makes the modular codegree
a dyadic unit. Hence its coordinate line is invariant
under the dyadic factor by Corollary~\ref{cor:localgraph}. The
factor acts trivially there: the $S$-entry against the
vacuum is nonzero, so the local twist on the line is
one, and its conjugates generate.
It follows that $v_\chi$ is dyadically invariant.
Indeed the component orthogonal to the dyadic invariants
has $S$-image supported at trivial $p$-part of the twist,
which is impossible for a nonzero vector of this type
by local projection at $p$. Invariance would give second
entry $\chi(2)P_\chi$ by Bruhat. The latter is nonzero
at either of the indicated fields, a contradiction.
\end{proof}
\subsection{Ramification in the dual-pair case}
Let $u=r/2=a+c\phi$, $u_s=r_s/2$, and keep $w,w',j,\rho$,
with $v=u/w,\ v'=u'/w'$. Write $P_\chi,Q_\chi$ for the
transforms of $1/D,1/E$ respectively at the two characters
nontrivial over $F$. Their absolute values are those of
\[
 h_0 v\pm\iota h_1v',\qquad
 h_0 u_s/w_s\pm\iota h_1 u_s'/w_s'.
\]

\begin{proposition}\label{prop:frsmall}
Assume $B>0$ in \eqref{eq:fibregular}. Then $u\equiv1\bmod2$,
$3\mid j$, and
\[
            K=F(\sqrt2) \quad\text{or}\quad F(\sqrt{2n}).
\]
In the latter case there is a positive conjugate.
\end{proposition}
\begin{proof}
The restriction of a Galois translate of the vacuum
negating $\sqrt5$ has ordinary dimension
\[
     D/\sigma(D)=
                \phi^2+\phi^2(u\pm\phi^j u')x.
\]
This formula holds in the sphericalization by simultaneous
induction. Its exterior coefficients agree on dual pairs,
since the translated label is self-dual. Thus
$u\equiv\phi^j u'\bmod2$. But
$1+u^2=\phi^{2j}(1+u'^2)$, so $1\equiv\phi^j\bmod2$
and $u\equiv u'\bmod2$. Vanishing of $u$ modulo two
would make the field unramified at two, excluded by
Proposition~\ref{prop:frodd}. This proves the congruences.

Both $w^2$ and $w_s^2$ have dyadic valuation one since
$u_s\equiv u\bmod2$. The dyadic conductor is eight,
by the quadratic different over the unramified field at
two. Use \eqref{eq:pairlambda}, with $\lambda=w_s/w$.
We have $\lambda\equiv1\bmod2$ since $w^2/2$ and
$w_s^2/2$ are one modulo two. If $\lambda\ne1$,
then $|\lambda'|\ge\phi^3$ since its $\phi$-coefficient
is even and $0<\lambda<1$. Thus
$h_1|u_s'/w_s'|>.3515$. In the cyclic case
$|Q_\chi|>.3515$ and the conductor is at least forty.
In the biquadratic case with conductor pair $d,5d$
and $d>8$ we have $|Q_\chi|>.3515-h_0>.213$
and $5d\ge120$. Both contradict
Theorem~\ref{li:fourier} at the larger conductor:
\begin{equation}\label{eq:frtwo}
          d_\chi |P_\chi|^2+\sqrt{d_\chi}|Q_\chi|\le2 .
\end{equation}
Hence except for $F(\sqrt2)$ we have a positive conjugate.

Use now $|P_\chi|\le1/\sqrt{d_\chi}$ and
$v\ge\sqrt{1-\phi^{-6}}$. In the cyclic case only forty
is possible by $h_0 v\le1/\sqrt{d_\chi}$. The field is
generated over $F$ by $\sqrt{2n}$. Indeed
$\sqrt n=2\cos(\pi/10)$, so we twist the two quartic
characters of conductor twenty by $(8/\cdot)$, the
character of $\sqrt2$. Their components at two become
$(-4/\cdot)(8/\cdot)=(-8/\cdot)$.
In the biquadratic case
$2h_0v\le H=(1+1/\sqrt5)/\sqrt d$ leaves just
$d=24$ in addition to eight. At twenty-four we have
$j\ge6$ and $|v'|\le H/(2h_1)<.409$. Use
Lemma~\ref{lem:thirdjoint} at both characters. By
\eqref{eq:frthird},
\[
 H \ge 2h_0 v+\tfrac43|y_{3,0}+\rho y_{3,1}|
     \ge 2h_0 v+\tfrac43\frac{\phi^{-2}v-\phi^2\rho v'}{2\sqrt5}.
\]
The right side exceeds $.36$ and $H<.296$.
\end{proof}

Write $\mathcal H_{40}$ for the commutative based ring
with basis $1,f,g,gf,X,fX,gX,gfX$ and relations
\begin{equation}\label{eq:heforty}
 f^2=1+f,\qquad g^2=1,\qquad X^*=gX,\qquad
 X^2=g+(1+2f)(1+g)X .
\end{equation}
Here $f$ and $g$ are self-dual. The monic relations
give the displayed basis and the coefficient of the
unit in a product gives the indicated duality.

\begin{proposition}\label{prop:frforty}
In the cyclic field of conductor forty the only possible
ring in \eqref{eq:fibregular} with $B>0$ is
$\mathcal H_{40}$ of \eqref{eq:heforty}. In a positive
conjugate the subcategory on $1,g,f,gf$ admits a central
lift, the product of a semion and a Fibonacci category.
\end{proposition}
\begin{proof}
Here $3\mid j$, $j$ odd. The reciprocal estimate at
forty gives $|v'|<.233$ since
$h_0^2v^2+h_1^2v'^2\le1/40$ and $v\ge\sqrt{1-\phi^{-6}}$.
We first show $j=3$. For $j\ge9$, use the disk estimate
in the proof for cyclic conductor sixteen in
Section~\ref{sec:reg4} with $1/\sqrt{40}$ in place of
$1/\sqrt8$. It applies because the character at three
is imaginary. Explicitly, with $p_i=-h_i v_i$ and
$y_i=y_{3,i}$ of \eqref{eq:frthird}, we obtain
for one choice of sign
\[
   (3p_0/2\pm y_1/2)^2+y_0^2\le1/40,\qquad
   y_0^2+y_1^2\le1/40.
\]
If $|y_1|\le|p_0|$ the first inequality gives
$y_0^2+p_0^2\le1/40$, and otherwise the second one does.
Since $|p_0|\ge h_0\sqrt{1-\phi^{-18}}>.1381$,
we have $|y_0+\rho y_1|<.080$. But the lower bound
$(\phi^{-2}v-\phi^2\rho v')/(2\sqrt5)$ exceeds $.083$.
This proves the claim.

Now $w'<1.029$, $|u'|<.240$ and $u<4.25$.
Since $c=(u-u')/\sqrt5$ is positive and even, $c=2$.
The bound on $|a+2\phi'|$ gives $a=1$. Hence
\[
   u=\phi^3,\qquad w=\phi\sqrt{2n},\qquad
                |P_\chi|^2=1/40 .
\]
This gives \eqref{eq:heforty} by $h=g$, $a=b$ and $c=e$.

\paragraph{Central lifts.}
In Lemma~\ref{lem:frkernel} the choices of $k/2$ are,
up to sign, $1,1-2\phi,1+2\phi$. The first two would
give $\sqrt2$ or $\sqrt6$ in $K$. Thus $k=\pm r$,
and $g$ lifts to the center. Indeed after choosing one
of the two lifts $Y$, the exterior coefficient in
$YY^*$ is supported on $1,b$ over the Fibonacci ring.
The simples generated by $Y,b,f$ then map bijectively
onto those downstairs. The tensor section gives the
lift as in Lemma~\ref{lem:cyclicsection}.
Its twist is $\pm i$ by Proposition~\ref{prop:activesign}.

For the Fibonacci factor take the relative center
$\cE=Z_{\Fib}(\cC)$. We describe the argument also for
general $a,c$ in the dual-pair case with a positive conjugate.
Over the neutral part we have
the two central Fibonacci generators $f_+,f_-$ and a
line still denoted by $g$. Take the unique lift $Y$
of $X$ as in Lemma~\ref{lem:fibsign}. In particular
$Y^*=gY$, and $Yg=gY$ by uniqueness. The action of the
two Fibonacci generators is regular on this relative
component since it is the center of the regular Fibonacci
bimodule. Hence
\[
 \begin{split}
 YY^*&=1+(1+g)U Y,\qquad
 U=\alpha+\beta f_++\gamma f_-+\delta f_+ f_-,\\
 a&=\alpha+\delta,\qquad c=\beta+\gamma+\delta.
 \end{split}
\]
Set $m=U(\phi,\phi')$, $W=\sqrt{1+m^2}$ and likewise
$m',W'$ at the other mixed place.

\paragraph{Size at the two mixed places.}
If $m\ne0$, then $W$ generates $K/F$ and $w/W$ is
integral in $F$. In fact the corresponding codegree at
$g=1$ is $10(1+z^2)$ where $z=m+W$, so $z\in K$
by induction in $\cE$. If $z\in F$, the dimension of
the induction label is
$\phi^2(1+x^2)/(1+z^2)$. In the basis $1,x$ over $F$
its two coefficients are algebraic integers, by
restriction. Thus $2/(1+z^2)$ is integral, forcing
$z^2=1$ by taking norms, since $z$ is a unit.
This is impossible. Taking the relative norm of
the label dimension now gives the assertion about $w/W$.

For $(a,c)=(1,2)$ the coefficient equations give just
\[
 U=1+2f_\pm,\qquad 1+f_++f_-,\qquad
                    f_+ f_-+f_\pm .
\]
In the middle case $m=2$ and $W=\sqrt5\in F$.
In the last case $m=\phi-1$ or $\phi'-1$, so $W^2$
is $n'$ or $n$. This is a unit at two whereas $w^2$
has valuation one. Thus $W$ cannot generate $K/F$,
since $W^2/w^2$ would have to be a square in $F$.
Only $U=1+2f_\pm$ remains. In this case $f_\pm,g,Y$
generate a subcategory on which forgetting is a tensor
equivalence, giving a central lift of Fibonacci.
Its monodromy with the central line lifting $g$ is
trivial. Indeed on the Fibonacci generator it is a
scalar $t$, and $f^2=1+f$ implies $t^2=1=t$.
This proves the assertion.
\end{proof}

\paragraph{The local character at two.}
There are two primitive quadratic characters of conductor
eight. Let $\eta=e^{2\pi i/40}$ and $\sigma_k(\eta)=\eta^k$.
Then
\[
 w=\phi(\eta^5+\eta^{-5})(\eta^2+\eta^{-2}),\qquad
 D=4nwx.
\]
In particular $\sigma_3^2(w)=-w$ and
$\sigma_3^2(D)\ne D$. As $[F(w):\Q]\le4$, the field
generated by $D$ is cyclic quartic. It contains $F$,
and $\sigma_{21}$ fixes $\eta^2$ but negates $w$,
so its conductor is forty. On fixing the fifth roots,
the two factors after $\phi$ have the following signs.
\[
\begin{array}{c|rrrr}
 k&1&11&21&31\\
 k\bmod8&1&3&5&7\\\hline
 \eta^5+\eta^{-5}&+&-&-&+\\
 \eta^2+\eta^{-2}&+&-&+&-\\
 \sigma_k(w)/w&+&+&-&-
\end{array}
\]
Thus the two quartic characters restrict at two to
$\epsilon=(-8/\cdot)$. Equivalently their components at
five are odd, and the global characters are even.
The diagonal action on the vacuum orbit has no additional
sign, since all conjugates of $1/D$ are positive.
Passing to a vacuum Fourier vector $v_\chi$ can replace
$\chi$ by its inverse according to convention, leaving
$\epsilon$ unchanged.

For example put $\xi=e^{2\pi i/8}$, $\zeta=e^{2\pi i/5}$.
In the positive center the unit vector $v_\chi$ satisfies
\begin{equation}\label{eq:heweights}
 40\sum_{\theta_Z=\xi^j\zeta^l}|(Sv_\chi)_Z|^2
      =\begin{cases}
        1&j\text{ even},\\
        1+\epsilon(j)\delta&j\text{ odd},
       \end{cases}
       \qquad -1\le\delta\le1.
\end{equation}
Indeed the bilinear $S$-entry has modulus $1/\sqrt{40}$.
On the upper-unipotent invariants compress $S$
between the two inverse diagonal types. At two and
five the local compressions are supported on levels
dividing eight and five, respectively, with norms at
most $1/\sqrt8$ and $1/\sqrt5$ by
Lemma~\ref{li:shell}.
At any other prime $p$ the local type is trivial.
Off the group invariants the compression has norm at
most $1/p$ by \eqref{li:trivial}. Hence on every
summand of level not dividing forty the product norm
is strictly below $1/\sqrt{40}$. Equality forces
$v_\chi$ to have level dividing forty. At five the nonconstant moments vanish
even after projection at two. The unit Bruhat cell
pairs inverse diagonal types on upper invariants,
and the quartic type differs from its inverse.

At two write $F(t)=(S_2v_\chi,T_2^tS_2v_\chi)$, with the
inner product linear in the second variable.
Equation~\eqref{eq:dyadsign} gives
$F(t/h)=\epsilon(h)F(t)$ for every odd $h$ with
$h\equiv1\pmod{\gcd(t,8)}$.
Taking $h=5$ gives zero at $t=2,4,6\bmod8$.
On units $F(t)=\epsilon(t)F(1)$, so
$\overline{F(1)}=F(-1)=-F(1)$. Inverting the eight
moments, with $F(0)=1$ and
$\sum_{t=1,3,5,7}\epsilon(t)\xi^{-t}=-i\sqrt8$
by \eqref{eq:dyadgauss},
gives the formula with $\delta=-i\sqrt8 F(1)$.
Nonnegativity gives the stated range. At the endpoints
the odd support is $\{1,3\}$ or $\{5,7\}$. The sums
of the two eighth roots are then $\pm i\sqrt2$.

\subsection{The last biquadratic field}
Write $\rho_0=\phi^3=2+\sqrt5$. In the remaining field
$K=F(\sqrt2)$ we have $j=6l$ with $l\ge1$. In particular
$w\ge \rho_0^2$ and $v>.9984$. For the rest of this case
use $\sigma$ for conjugation at five fixing $\sqrt2$,
and $v^*=\sigma(v)$, so $|v^*|=|v'|$.

\begin{lemma}\label{lem:frpos}
We have a positive conjugate and
\[
 -.056<v^*<.597,\quad w'<1.25 .
\]
There is no central lift of $f$ with Fibonacci rule.
\end{lemma}
\begin{proof}
Put $t=\max(w_s,w_s')$ and let $b\ge0$ be the corresponding
absolute value of $u_s$. We have $t\le w$ by the coefficient
bounds for $u_s$. The quotient $\lambda=t/w$ is integral
in $F$, by \eqref{eq:pairlambda} and the $d$-number property
of $w_s^2$. Indeed $w_s'/w_s$ is a unit of $F$, as is
seen also by writing $w_s\in\sqrt2 F$.
Suppose $\lambda<1$. Then $tt'\ge ww'$ and $t\ge\rho_0$,
where $t'$ means the other positive square root. We use
\[
        0<\lambda u-b=\frac{1-\lambda^2}{\lambda u+b}.
\]
Its absolute norm is strictly less than
\[
              \frac{t'}{t}\,
              \frac{|v'|+1}{v+\sqrt{1-1/t^2}}.
\]
This is less than one if $t\ne t'$, since then
$t'/t\le1/\phi$. If $t=t'$ and $|v'|\ge.9$, both transforms
$|P_{40}|,|Q_{40}|$ are greater than $.187$ by
$.9h_1-h_0>.187$, violating \eqref{eq:frtwo}.
Thus the norm is less than one also in this case. This is
impossible. Since $w_s'\le\sqrt{1+(a+c/\phi)^2}<w$, we have
$w_s=w$ as claimed. The inequalities
\[
 |h_0v+h_1v^*|\le1/\sqrt8,\qquad
 |h_0v-h_1v^*|\le1/\sqrt{40}
\]
give the indicated bounds.

Let $V$ be the unit vacuum Fourier vector of type eight.
The mass of $SV$ at any specified primitive fifth root
$\theta$ satisfies
\begin{equation}\label{eq:fifthcost}
     \sqrt8\,|P_8|+\tfrac{10}3\cdot8\|P_\theta SV\|^2\le1 .
\end{equation}
Indeed at five let $e$ be the squared projection of $V$
onto level five orthogonal to the invariants. The local
compression of $S$ is $-1/5$ on that space and zero at
higher level, hence $\sqrt8\,|P_8|\le1-4e/5$.
The local mass at a given primitive fifth root is
$6e/25$. To see this, average the lower unipotents of
parameters divisible by five, which projects onto level
five on these vectors. The four primitive frequencies
have equal masses by the unit Bruhat formula, and the
trivial frequency on the indicated complement has mass
$e/25$. Projection onto trivial twist elsewhere costs a
further factor of at least eight in squared norm, proving
\eqref{eq:fifthcost}.

A central Fibonacci lift $p$ has primitive fifth twist
and dimension $\phi$. Its product with the $\tau$-translate
of the vacuum, for $\tau$ over $F$, is simple of the
same twist. Indeed the Fibonacci factor of that translate
is trivial by $S_{p,\tau(1)}/S_{1,\tau(1)}=\phi$ and
the nondegenerate Fibonacci splitting. The two vacuum
entries are $\phi/D,\phi/\tau(D)$. Each gives
$|(SV)_Z|=\phi h_0 |v-v^*|/2$, since $\phi h_0$
changes sign at five. Thus \eqref{eq:fifthcost} implies
\[
    1\ge \sqrt8(h_0v+h_1v^*)+\tfrac23(v-v^*)^2.
\]
Minimizing the right side over $v^*$ gives
$\sqrt2\,v-3h_1^2>1.018$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:frpell}
In the field $F(\sqrt2)$ one necessarily has
\[
   u=\phi^6=5+8\phi,\qquad w=3\sqrt2\,\phi^3.
\]
\end{proposition}
\begin{proof}
We first bound the exponent $l$. Use the relative
Fibonacci center and the mixed evaluations introduced
in the proof of Proposition~\ref{prop:frforty}. Recall that
\[
 YY^*=1+(1+g)UY,\qquad
 U=\alpha+\beta f_++\gamma f_-+\delta f_+f_-,
 \qquad m=U(\phi,\phi'),\quad W=\sqrt{1+m^2}.
\]
If $m\ne0$, then $F(W)=K$ and $w/W$ is integral in $F$.

Neither $|m|$ nor $|m'|$ equals $u$. For instance equality
at $m$ requires $\gamma=\delta=0$ by positivity. Then
$f_+,g,Y$ generate a subcategory mapping isomorphically
onto $\cC$ by the forgetful functor. The resulting tensor
section supplies a central Fibonacci lift of $f$, excluded
by Lemma~\ref{lem:frpos}. The other place is identical.
Taking the larger of $W,W'$ first, say $W$, use the
nonzero integer norm of $u-(w/W)|m|$ to get
\[
       1\le 2w'\,\frac{w^2/W^2-1}{u+(w/W)|m|}.
\]
If $W\ge3$ the denominator exceeds $1.94w$, so
\begin{equation}\label{eq:frW}
                 W,W'\le1.14\sqrt w .
\end{equation}
The same bound is immediate when $W<3$, including $m=0$.

\paragraph{Third rotation in the relative center.}
Write $B_3$ for the polynomial in $f_+,f_-$ with four
coefficients the sums of the real parts of the third
indicators on each pair $Z,gZ$ in the exterior component
of $\cE$. Denote its
constant coefficient by $b_0$. By the rule for $YY^*$,
$b_0\le 2\alpha$. Put $b=B_3(\phi,\phi)$ and
$e=B_3(\phi,\phi')$. The neutral third class at $g=1$
is $(1+f_+)(1+f_-)$. The vacuum third entry of $\cE$
is $\phi^2/n$ times that of $\cC$, by the center product
of Lemma~\ref{lem:relativeCodegrees} applied to Fibonacci
(the third indicator of $f$ is one). Comparing the two
entries gives $b=\phi^2(u_3+\phi l_3)$, where $u_3,l_3$
are the exterior sums in $\cC$ as in \eqref{eq:frthird}.
With $H=(1/\sqrt8+1/\sqrt{40})/2$, the two conductor
bounds for this entry yield
\[
  |b-\phi^4 u|\le 2n\phi^2 H w,\qquad
  |b'-\phi'^4 u'|\le 2n'\phi'^2 H w'.
\]
For the mixed orbit the differences in the third entries
are $(e-m)/(10W)$ and $(e'-m')/(10W')$, up to orientation.
Indeed the entries are $(1+ez)/(10(1+z^2))$ and their
conjugates. For $m\ne0$ the four characters form a
Galois orbit by the two Fibonacci values and $z$.
Pairing its Fourier vectors with the vacuum Fourier
vectors in $\cE$ thus gives
\[
       |e-m|\le10 H W,\qquad |e'-m'|\le10 H W'.
\]
Here the Bruhat bounds for the third word at both
conductors are $1/\sqrt d$, as in Lemma~\ref{lem:third}
in a positive category. When $m=0$ use instead
$|e|,|e'|\le20$ from the two entries with $z=\pm1$.

Inverting the two Fibonacci matrices gives
\[
  0\ge b_0-2\alpha=
  \frac{b-2u}{n^2}+\frac{b'-2u'}{n'^2}
             +\frac{e-2m+e'-2m'}5.
\]
For $l\ge12$ we have $w>\phi^{36}-1>33\,000\,000$.
The first term is greater than $.00057 w$ since
$(\phi^4-2-2n\phi^2 H)/n^2>.000574$.
The second is greater than $-2$, and the last is greater
than $-1.63\sqrt w-8$ by \eqref{eq:frW}. Their sum
is positive. This proves $l\le11$.

\paragraph{A divisor calculation.}
Write $\rho_0^l=A_0+B_0\sqrt5$. The ratio of the two
positive roots gives
\[
    w=\sqrt{2\epsilon}\,T\rho_0^l,\qquad
           \epsilon=1\text{ or }5,\quad T\in\Z_{>0}.
\]
Indeed $w/\sqrt2$ belongs to $F$, and after division
by $\rho_0^l$ its conjugate agrees up to sign. The
square-free radicand makes the rational factor integral,
and it is odd by valuation. Since $w^2/2\equiv1\bmod4$,
writing $u=1+2h$ gives $h+h^2=0\bmod2$, so $4\mid c$.
Put $u/\rho_0^l=L+R\sqrt5$. Thus $L,R$ are integers
of the respective parities of $A_0,B_0$. Squaring gives
\[
   LR=A_0B_0,\qquad L^2+A_0^2+5(R^2+B_0^2)=2\epsilon T^2 .
\]
Both $L,R$ are positive. Write
\[
     A_0=dN,\quad B_0=eM,\quad L=dM,\quad R=eN
\]
by taking $d=(A_0,L)$. Here $M,N$ are coprime and odd
by the parities and $(A_0,B_0)=1$. We obtain
\[
 d^2N^2-5e^2M^2=(-1)^l,\qquad
 (d^2+5e^2)(M^2+N^2)/2=\epsilon T^2 .
\]
The factors in the second equality are coprime by the
first, and $5\nmid d$. Consequently
\[
             d^2+5e^2=F_0^2,\qquad M^2+N^2=2\epsilon t^2 .
\]

For $l\equiv2\bmod4$ one has $3\mid A_0$, $4\mid B_0$.
Then $3\nmid d$ by the square equation, so $3\mid N$
and $\epsilon=5$ by reduction modulo three.
But $(F_0N)^2-2(5et)^2=1$, so
$F_0N+5et\sqrt2$ is a power of $1+\sqrt2$.
As $4\mid e$ its exponent is a multiple of four by
reduction modulo four. This is impossible since
$(1+\sqrt2)^4=17+12\sqrt2$ and $3\mid F_0N$.

For odd $l$, neither $A_0$ nor $B_0$ is divisible by
three, forcing $\epsilon=1$. For $l=4,8$ respectively
the prime $7,47$ divides $A_0$ and cannot divide $d$
since five is a nonsquare. Thus it divides $N$, again
forcing $\epsilon=1$ since two is a square there.
Hence all odd primes of $MN$ are $\pm1\bmod8$. Moreover
\[
      (M/N)^2=\frac{\sqrt5 B_0}{A_0}
                  \frac{v+v^*}{v-v^*},
\]
by conjugating $v=(L+R\sqrt5)/(\sqrt2 T)$.
This gives $.94<M/N<2.01$ for $l>1$ by
Lemma~\ref{lem:frpos}. Here is the complete small division,
listing the largest possible divisors before the ratio
test in the last two columns.
\[
\begin{array}{c|l|l|r|r}
 l&A_0&B_0& N\mid & M\mid\\\hline
 1&2&1&1&1\\
 3&2\cdot19&17&1&17\\
 4&7\cdot23&8\cdot9&161&1\\
 5&2\cdot11\cdot31&5\cdot61&31&1\\
 7&2\cdot29\cdot211&13\cdot421&1&1\\
 8&47\cdot1103&16\cdot9\cdot7\cdot23&51841&161\\
 9&2\cdot19\cdot5779&17\cdot53\cdot109&1&17\\
 11&2\cdot199\cdot9901&89\cdot19801&199&89\cdot19801
\end{array}
\]
For the three factors above $1103$ trial division can
be shortened. Their prime factors are respectively
$\pm1$ modulo $9,11,11$, by the order of $\rho_0^2$
in the residue field (exclude the divisors of $A_0,B_0$
at the proper divisor exponents). Thus one only tests
these residues up to $76,99,140$, respectively.
Only $M=N=1$ survives in each row. For $l=3,4,5,11$
the required square $A_0^2+5B_0^2$ is $5,6,5,5$
modulo seven, respectively. For $l=7,8$ it is seven
modulo eleven, and for $l=9$ it is eight modulo thirteen.
This leaves just $l=1$, giving the asserted values.
\end{proof}
\subsection{A construction over Fibonacci and semion}\label{sec:he40reduction}

\begin{theorem}\label{thm:heforty}
The ring $\mathcal H_{40}$ in \eqref{eq:heforty} admits
a unitary categorification. In this categorification the
subcategory on $1,f,g,gf$ lifts to the center as the product
of positive Fibonacci and semion, with twists
$e^{4\pi i/5}$ and $i$.
\end{theorem}

Proposition~\ref{prop:frforty} suggests working over
this product. The two regular orbits reduce the
associator to a pair of maps in the product category.
We give the reduction and an algebraic certificate
for these maps.

Write $\cD=\Fib^+\boxtimes\mathrm{Semion}^+$ and use
$f,g$ for its Fibonacci and semion generators respectively.
Our braiding $c$ has twists $e^{4\pi i/5},i$ on these generators.
Put $\beta_{p,q}=c_{q,p}^{-1}$ and
\[
   A=\one\oplus f\oplus f\oplus g\oplus gf\oplus gf,
   \qquad x=\phi^3+\sqrt{1+\phi^6}.
\]
Use orthonormal fusion bases in $\cD$. In the Fibonacci factor
the associator from $(ff)f$ to $f(ff)$ at $f$, in the order
$\one,f$, and the reverse braiding on $ff$ are
\[
   \begin{pmatrix}\phi^{-1}&\phi^{-1/2}\\
                   \phi^{-1/2}&-\phi^{-1}\end{pmatrix},
   \qquad
   \operatorname{diag}(e^{4\pi i/5},e^{-3\pi i/5}).
\]
In the semion factor the associator on $ggg$ is $-1$
and $\beta_{g,g}=-i$. The remaining scalar associators and
unit constraints in each factor are trivial.

For clarity these data can be checked on the generators.
Write $J$ for the Fibonacci matrix above, $R$ for the
diagonal matrix and $s=e^{-3\pi i/5}$. In the two output
channels the hexagons reduce to $s^2=e^{4\pi i/5}$ and
$JRJRJ=\operatorname{diag}(1,s)$. The pentagon on four
copies of $f$ at the unit is $J^2=1$. At $f$, use the
successive pairs of intermediate labels
$(1,f),(f,1),(f,f)$ in either comb, starting with the
innermost pair. If $J_{ab}$ acts by $J$ in positions
$a,b$ and fixes the other position, the identity is
\[
     J_{13}J_{23}J_{13}=J_{23}P_{12}J_{23},
\]
where $P_{12}$ interchanges the first two positions.
Direct multiplication gives these identities using
$\phi^2=\phi+1$ and $s+s^{-1}=-\phi^{-1}$.
For semion the pentagon has two signs on one path and
none on the other, and the hexagons use $(-i)^2=-1$.

Consider two unitary maps in $\cD$
\[
     U:Ag\longrightarrow Ag,\qquad
     V:g\oplus AA\longrightarrow g\oplus AA.
\]
Define the following operators, using the canonical unit
and associativity identifications in $\cD$.
\begin{itemize}
\item On $(g\oplus AA)g$ put
\[
    B=1_{gg}\oplus(1_A\otimes U),\qquad
    T=\beta_{g,g}\oplus(\beta_{A,A}\otimes1_g).
\]
\item On $Ag\oplus gA\oplus(AA)A$ put
$C=U\oplus(V\otimes1_A)$. Let $D$ fix $gA$ pointwise
and act by $1_A\otimes V$ on $Ag\oplus A(AA)$, using
the associator on the third summand to pass between the
two bracketings. Let $H$ exchange $Ag$ and $gA$ by
$\beta_{A,g}$ and $\beta_{g,A}$ respectively, and act by
$\beta_{A,A}\otimes1_A$ on $(AA)A$.
\end{itemize}

\begin{lemma}\label{lem:he40reduction}
Suppose
\begin{equation}\label{eq:he40pent}
    (V\otimes1_g)B(V\otimes1_g)=BTB,
    \qquad CDC=DHD .
\end{equation}
If the entry of $V$ from the distinguished summand $g$ to
itself is $e^{-\pi i/4}/x$, there is a unitary fusion category
with the rules \eqref{eq:heforty} and a central lift of $\cD$.
\end{lemma}

\begin{proof}
Take two copies of $\cD$ as a semisimple category, denoting
an object of copy $i$ by $(p,i)$, $i=0,1$. Put
\[
 (p,i)(q,j)=\bigoplus_{l=0,1}(pqH_{ij}^l,l),
 \quad H_{0i}^l=H_{i0}^l=\delta_{il}\one,
 \quad H_{11}^0=g,\quad H_{11}^1=A.
\]
On morphisms use the tensor product in $\cD$ with the
identity on each $H_{ij}^l$. The unit is $(\one,0)$.
We suppress associativity maps in $\cD$ by coherence.
For each triple and output index write
\[
 F_{ijk}^t:\bigoplus_l H_{ij}^l H_{lk}^t
    \longrightarrow\bigoplus_m H_{jk}^m H_{im}^t.
\]
Take $F_{111}^0=U$, $F_{111}^1=V$ and use the canonical
identities whenever an input index is zero. On the product
of $(p,i),(q,j),(r,k)$, apply $\beta_{H_{ij}^l,r}$ to
the adjacent factors $H_{ij}^l,r$ in $pqH_{ij}^lrH_{lk}^t$,
then apply $F_{ijk}^t$ following $pqr$. This gives a natural
unitary associator satisfying the triangle.

Consider the pentagon on indices $i,j,k,h$
with output $n$. Move the four external objects of $\cD$
to the left in their original order, using $\beta$.
The initial and final coefficient objects are
\[
 \bigoplus_{l,m}H_{ij}^l H_{lk}^m H_{mh}^n,
 \qquad
 \bigoplus_{a,b}H_{kh}^a H_{ja}^b H_{ib}^n .
\]
The two paths give the two rows below, read from left to
right. On the first path $s$ denotes the output of $jk$.
\[
\begin{array}{ccc}
 F_{ijk}^m\otimes1 & 1\otimes F_{ish}^n & F_{jkh}^b\otimes1\\[2pt]
 1\otimes F_{lkh}^n & \beta_{H_{ij}^l,H_{kh}^a}\otimes1
                  & 1\otimes F_{ija}^n .
\end{array}
\]
Indeed, naturality moves the crossings with external
objects past each $F$ and the hexagons combine the crossings
with a product. On the second path $H_{ij}^l$ passes the
whole last pair, leaving the displayed crossing with its
coefficient. If one input index is zero this crossing is
trivial and deleting that input leaves the same map on
both paths.

For four indices equal to one and $n=0$ the initial and
final coefficient objects identify with $(g\oplus AA)g$.
The first path applies $V\otimes1_g,B,V\otimes1_g$
and the second applies $B,T,B$. For $n=1$ the object is
$Ag\oplus gA\oplus(AA)A$. The first path applies $C,D,C$
and the second applies $D,H,D$. Thus \eqref{eq:he40pent}
proves every pentagon.

The inclusion $p\mapsto(p,0)$ has half-braiding $c_{p,q}$
with $(q,j)$. For two consecutive factors $(q,j),(r,k)$
the inverse associator at the end of the half-braiding
identity inserts $c_{p,H_{jk}^m}$, giving $c_{p,qrH_{jk}^m}$
by the hexagon. Tensor compatibility follows from the other
hexagon since both included factors have index zero.

Write $X=(\one,1)$, $Y=gX$. Use the same isometry
$\one\to gg$ for the unit channels of $YX$ and $XY$.
The overlap of these channels under $\alpha_{X,Y,X}$
is the distinguished entry $z=e^{-\pi i/4}/x$ of $V$.
For $\alpha_{Y,X,Y}$ it is $iz=\overline z$. Indeed,
passing the coefficient $g$ across the last label $g$
contributes $-i$, and changing the unit channel from
$(gg)g$ to $g(gg)$ contributes $-1$. Multiply the two
isometries into $YX$ and $XY$ by $\sqrt{x}$ and
$e^{\pi i/4}\sqrt{x}$ respectively. The two conjugate
equations now read $xe^{\pi i/4}z=xe^{-\pi i/4}\overline z=1$.
Every simple is a product of objects of $\cD$ and $X$.
This proves rigidity, and $X^2=g+AX$, $X^*=gX$ give
the required ring.
\end{proof}

\paragraph{Diagonal changes of basis.}
Write $A_a$ for the summand at position $a=0,\ldots,5$ of $A$
and let $\Lambda$ act on $A_a$ by a nonzero scalar $\lambda_a$.
Set $L=1_g\oplus(\Lambda\otimes\Lambda)$.
If $U$ is diagonal, replacing $V$ by $L^{-1}VL$ preserves
\eqref{eq:he40pent}. Indeed on the first coefficient object
this conjugates both paths by $L\otimes1_g$, and on the
second by
\[
 (\Lambda\otimes1_g)\oplus(1_g\otimes\Lambda)
      \oplus(\Lambda\otimes\Lambda\otimes\Lambda).
\]
These statements follow by naturality of the braiding and
the associator of $\cD$. Thus in a table with a positive
diagonal metric $G=L^*L$ one can check $V^*GV=G$ in
place of unitarity. Conjugation by $L$ restores the unitary
maps and leaves the distinguished entry unchanged.

The metric may be rescaled on each simple block. Explicitly,
let $a,b,c$ be the three positive numbers in the certificate,
put $(k_0,k_1,k_2)=(1,b,c)$, $(d_0,d_1,d_2)=(1,\phi,\phi)$,
and take $q>0$ with $q^4=a/x^2$. For $0\le j\le2$ choose
\[
  |\lambda_j|^2=qk_j,\qquad
  |\lambda_{j+3}|^2=d_j/(xqk_j).
\]
On the blocks of $\one,f$ divide $G$ by $q^2$, leaving
the other two blocks unchanged. In the resulting metric the
distinguished summand has weight one. For $0\le i,j\le2$
the weights on the ordered pairs are
\[
\begin{array}{c|ccc}
 \text{pair}&(i,j)&(i+3,j+3)&(i,j+3)\text{ or }(j+3,i)\\ \hline
 \text{weight}& k_i k_j&d_i d_j/(a k_i k_j)&d_j k_i/(x k_j).
\end{array}
\]
In particular the verification needs no choice of fourth root.

\begin{proof}[Proof of Theorem~\ref{thm:heforty}]
Put $z=e^{2\pi i/120}$ and $h=\sqrt{\phi}>0$.
In the order of the six displayed summands of $A$, take $U$ diagonal
with exponents $(45,109,29,15,79,119)$ of $z$.
The \rankfile{checks/he40.json}{coefficient table} gives $V$ in the
basis $z^j h^t$, $0\le j<32$, $0\le t\le1$, of $\Omega=\mathbb Q(z,h)$.
Indeed, every conjugate of a real cyclotomic element is real,
whereas a conjugate of $\phi$ is negative.
The column of a matrix is the source and its row the target.
For an entry in the \rankfile{checks/he40.json}{table}, the
first integer is the denominator. The next $32$ integers
give the coefficients for $t=0$ in increasing $j$, and the
last $32$ those for $t=1$. The blocks for $\one,f,g,gf$ have sizes $10,16,11,16$.
In each block use the ordered pairs of summands of $A$ in lexicographic
order, putting the distinguished summand first in the $g$-block.
Read the blocks by rows. The three metric parameters
are in the order $a,b,c$, each given by its denominator
and the coefficients of its numerator on
$1,z^j+z^{-j}$ for $1\le j\le15$.
The \rankfile{checks/he40.py}{verification} gives
$a>1839/10^4$, $b>324/10^4$, $c>444/10^4$
by rational bounds on the cosine series.
It checks $xV_{g,g}=z^{-15}$ modulo $\Phi_{120}$, using
$x=\phi^3+\phi(z^{15}+z^{-15})(z^6+z^{-6})$.
The second identity of \eqref{eq:he40pent} has block sizes
$86,140,86,140$. Thus there are $54\,725$ scalar pentagon
identities and $733$ entries of $V^*GV=G$ to verify.

Here is the bound certifying the
\rankfile{checks/he40.cc}{modular matrix products}.
For $V$ and for $(a,b,c)$ let $d,e$ be the respective least common
denominators in the indicated bases.
Let $M$ be the maximum of $d$ and twice the largest sum of absolute
coefficients of an entry of $dV$. Define $N$ likewise for $e(a,b,c)$.
In every embedding, $|h|,|h^{-1}|<\sqrt2$.
After multiplying each matrix in \eqref{eq:he40pent} by $d$,
each entry has absolute value at most $16M$.
Indeed, recoupling in $D$ introduces at most four terms,
each containing a power $h^{-s}$ with $0\le s\le4$
up to a root of unity.
Rescale the displayed metric by $ab^2c^2$ on the first two blocks
and by $xbc$ on the last two. Each weight is then a monomial of
degree at most seven in $a,b,c$, times a factor among
$1,\phi,\phi^2,x$.
Since $|x|<16$ in every embedding, multiplying these weights by
$e^7$ gives algebraic integers bounded by $16N^7$.
The differences in the pentagon and metric tests, cleared respectively
by $d^3$ and $d^2e^7$, are therefore algebraic integers bounded by
\[
   2\cdot140^2(16M)^3,\qquad
   (140M^2+d^2)\,16N^7 .
\]
Both bounds are smaller than the product $P$ of the $21$ distinct
primes in the verification, all coprime to $de$.
At each prime we check every identity for all $32$ primitive
$120$th roots and both square roots of $z^{12}+z^{-12}$,
with conjugation acting by $z\mapsto z^{-1}$ and $h\mapsto h$.
All differences vanish. Interpolation first in $h$ and then in $z$
shows that each cleared difference belongs to $P\mathbb Z[z,h]$.
After division by $P$ its field norm is an integer of absolute value
less than one, hence zero.
Lemma~\ref{lem:he40reduction} now gives the required category.
\end{proof}

\subsection{The odd eighth roots at conductor forty}

\begin{proposition}\label{prop:heorient}
In a positive realization of $\mathcal H_{40}$, take the
central lift of Proposition~\ref{prop:frforty}. With
$\xi=e^{2\pi i/8}$ and $\zeta=e^{2\pi i/5}$, if
$\theta_f=\zeta^{2s}$ for $s=\pm1$ then $\delta=s$ in
\eqref{eq:heweights}. The center has rank $72$ and
the centralizer of the lifted product has rank $18$.
For the lift in Theorem~\ref{thm:heforty} the simples of
this centralizer with twist of order divisible by eight are
as follows, with $x=\dim X$.
\[
 \begin{array}{c|ccc}
 \text{twist}&\xi&\xi\zeta^3&\xi\zeta^4\\\hline
 \text{dimension}&2\phi^3x&2\phi x&2\phi^2x\\
 \text{number}&1&1&2
 \end{array}
\]
For $\theta_f=\zeta^2$ and each $l\bmod5$ the eight masses
on the left of \eqref{eq:heweights}, in order from $j=0$, are
$(1,2,1,2,1,0,1,0)$.
\end{proposition}
\begin{proof}
Write $\cD$ for the lifted product, retaining $f,g$ for its
generators. The Fibonacci factor is nondegenerate. Otherwise
it is symmetric, and the trace of $c_{f,f}$ is $\pm1\pm\phi$,
of modulus different from $|\theta_f\dim f|=\phi$.
The unnormalized $S$-entry at $f,f$ is therefore $-1$ by
orthogonality. Balancing gives $\theta_f^2+\phi\theta_f+1=0$,
so $\theta_f=\zeta^{\pm2}$. As $\theta_g=\pm i$, M\"uger
decomposition \cite[Theorem~8.21.4]{EGNO} gives
$Z(\cC)=\cD\boxtimes\cE$ with $\cE$ the centralizer.

\paragraph{Weights.}
Call a label pure if its restriction is supported on
$X,gX,fX,gfX$. For each simple $Y$ in $\cE$ the four labels
$aY$, $a=1,g,f,gf$, are pure together or none is.
A neutral summand $a$ in the restriction of $Y$ gives $aY$
in $I(1)$ with the same multiplicity, so $\theta_Y=\theta_a^{-1}$.
Distinctness of the twists in $\cD$ thus gives just one
label in $I(1)$ per nonpure family. Its four twists are ratios
of twists in $\cD$, with dyadic part $1$ or $\pm i$.

Put $q_Z=S_{1,Z}=\dim Z/D$ and $\tau=\sigma_{21}$.
The vacuum Fourier vector gives
\[
 W(Z):=40|(Sv_\chi)_Z|^2
 =40\Tr_{F/\Q}\left(\left(\frac{q_Z-\tau(q_Z)}2\right)^2\right).
\]
Indeed its four phases are $1,\pm i,-1,\mp i$ on successive
$\sigma_3$-translates and $\sigma_3^2|_K=\tau|_K$.
On a pure label write $\dim Z=(b+c\phi)x$, counting
summands in the two dual pairs. As $w^2=2n\phi^2$,
\[
 q_Z=\frac{b+c\phi}{4nw},\qquad
 W(Z)=40\Tr_{F/\Q}(q_Z^2)
     =\frac{(2b-c)^2+(b-c)^2}{4}>0 .
\]
Thus all twists have order dividing forty by the level bound
for $v_\chi$ and the description of the other labels.

\paragraph{Parity at twist $-1$.}
Here all labels are pure. The Galois permutation associated
to $\sigma_{17}$ gives another label at the same twist
with conjugate $q_Z^2$. The two values
differ since $N_{F/\Q}(w^2)=20$ is not a square. If $b,c$
are both even, $W(Z)$ is an integer, impossible as the total
weight here is one. Otherwise $W(Z)$ is nonintegral, so both
labels have an odd count. Duality doubles each, since the
restriction of a self-dual label has both counts even.
It follows that there are exactly four labels, each of
weight $1/4$, two with $(b,c)=(1,1)$ and two with $(1,2)$.

Now $\|I(X-gX)\|^2=16$. Indeed forgetting after induction
multiplies by $2(1+f^2)(1+XX^*)$, which acts as $4(2+f)$ on
$X-gX$. The four labels at $-1$ and their $g$-translates
have odd coefficients here since $b$ is odd.
Eight more come from the four induction labels with character
value $-1$ at $g$ and their $g$-translates. Their codegrees
are $4n,4n'$, hence dimensions $1+ux$ or $\phi^2(1+ux)$
with $u=\phi^3$. The coefficients of $x$ are $1+2\phi$
and $3+5\phi$, both with odd constant term in $1,\phi$.
The eight translates are distinct by invertibility and disjoint from
the originals by their twists $\pm i$. This exhausts the norm.

Consequently in every pure family $Y,gY,fY,gfY$ missing
twist $-1$ the counts $b,c$ for $Y$ are both even. Indeed
they are the first counts for $Y,fY$. At a primitive
eighth root Galois action at five again gives two distinct
labels of the same weight, now at least one each. Thus the
mass there is zero or at least two. By \eqref{eq:heweights}
we have $\delta=\pm1$.

\paragraph{Determining the sign.}
We may take $\theta_f=\zeta^2$ by complex conjugation,
which negates $\delta$. The active odd indices $j$ are
$1,3$ if $\delta=1$ and $5,7$ otherwise. Translation by
$g$ interchanges the two and preserves $l$. At either one
put $a_l=\sum_{\theta_Z=\xi^j\zeta^l}q_Z^2$.
Galois symmetry sends squares of vacuum entries to squares
at twists raised to the square of the Galois exponent. Thus
$a_l'=a_{-l}$ and $a_l+a_{-l}=1/20$ by the weight formula.
Also $\tau$ fixes the sum of squares at every twist since
$21^2\equiv1\bmod40$. Applying $(1-\tau)/2$ to the Gauss
sum $\sum_Z q_Z^2\theta_Z=1/D$ therefore gives
\[
 \delta i\sqrt2\sum_l a_l\zeta^l
             =-\frac{u}{4nw}=-\frac{\sqrt{2n}}{40}.
\]
Writing $a_l=1/40+c_l\sqrt5$ with $c_l=-c_{-l}$ rational
and using $\zeta-\zeta^{-1}=i\sqrt n$ and
$\zeta^2-\zeta^{-2}=i\sqrt n/\phi$ gives
\[
       200(a_l)_{l=0}^4=5(1,1,1,1,1)
                          +\delta\sqrt5(0,1,2,-2,-1).
\]

Only one of the two indices $j$ gives the other on multiplying
by $\theta_g$. Every twist $\xi^j\zeta^l$ of $\cE$ with $j$ odd must use this $j$.
Let $B_l$ be the contribution of $\cE$ to $a_l$ there.
Splitting off Fibonacci gives $a_l=B_l+\phi^2 B_{l-2}$. Thus
\[
        0\le B_1+\phi^6 B_0=a_1-\phi^2 a_{-1}+\phi^4 a_2.
\]
At $\delta=-1$ the right side is $-(5+9\sqrt5)/400$.
Hence $\delta=1$. The five equations have determinant
$1+\phi^{10}$ and substitution gives
\[
    (4nw)^2(B_l)_{l=0}^4=4(\phi^6,0,0,\phi^2,2\phi^4).
\]
As both counts are even, division by four gives sums of
squares in $\Z[\phi]$. After division by the indicated unit
squares the three nonzero sums are $1,1,2$. Each nonzero
square has trace at least two and $\sqrt2\notin F$, so there
are $1,1,2$ terms, all equal to one after scaling.
For $\theta_g=i$ we have $j=1$, giving the table.

\paragraph{The rank.}
There are eight nonpure families, since $I(1)$ has eight
distinct constituents. For the four with character value
$-1$ at $g$ all $q_Z$ belong to $F$, giving zero weight.
For each of the others write $q_{aY}=\sigma(1/D)$ at its
induction label. As the only neutral summand of $Y$ is $a$
with multiplicity one, comparison of the constant terms
over $1,x$ gives $(\dim a)^2=n/\sigma(n)$, using
$wx=1+ux$ and $w/\sigma(w)\in F$. Hence
\[
 W(Y)+W(fY)=\frac{40}{16}
       \Tr_{F/\Q}\left(\frac{u^2}{nw^2}\right)=\frac34
\]
by $nw^2=10\phi^4$. The $g$-translates double this.

Four distinct pure families meet twist $-1$. In each,
exactly one of $b,c$ for $Y$ is odd by the norm calculation.
Thus $Y,fY$ are not self-dual and each has weight at most
$1/2$ by duality and \eqref{eq:heweights}. Since
$4W(fY)=(b-c)^2+b^2$, the two bounds give
$(b,c)=(0,1)$ or $(1,2)$, again weight $3/2$ per family.
In every remaining pure family at even $j$, both counts
are even and both weights are at most one, forcing
$(b,c)=(2,2)$ and family weight four. The total at even
$j$ is twenty, leaving $(20-6-6)/4=2$ such families.
Together with the four at odd $j$ this gives
$8+4+2+4=18$ simples in $\cE$, as claimed.
\end{proof}
\section{A modular problem of rank thirty-six}\label{sec:fibthirtysix}
The last parameter of Proposition~\ref{prop:frpell} leads
to a separate existence question. We give a criterion which
in particular specifies the rank of the required modular
category. Keep
\[
   u=\phi^6,\quad w=3\sqrt2\phi^3,\quad x=u+w,\quad
   D=4nwx,\quad n=2+\phi .
\]
Write $\mathcal R$ for the based ring on the square-free
monomials in $f,g,X$, with commuting generators and
\begin{equation}\label{eq:frcandidate}
  f^2=1+f,\quad g^2=1,\quad X^*=gX,\quad
       X^2=g+(1+g)(5+8f)X .
\end{equation}
These formulas indeed define a based ring, by the monic
quadratic extensions and the unit coefficients. Its
multiplicity is $21$, the coefficient of $fX$ in $(fX)^2$.

\begin{theorem}\label{thm:fib36}
The based ring $\mathcal R$ is categorifiable over $\C$
if and only if there is a pseudo-unitary modular category
$\cD$ of rank thirty-six satisfying the following conditions.
Use normalized dimensions $q=d/D$ in the table, with
$\xi=e^{2\pi i/8},\ \zeta=e^{4\pi i/5},\
\omega=e^{2\pi i/3}$. Write
\[
 a\in\{\phi,\phi'\},\quad
 y=a^6\pm3\sqrt2\,a^3,\quad
 z=-1\pm\sqrt2,\quad t=\zeta^{\pm1},\quad r=\omega^{\pm1}.
\]
Each row uses all choices appearing in it, independently.
The third column counts copies per choice.
\[
\begin{array}{c|c|c|c}
     q&\theta&\text{copies}&\text{total}\\\hline
 1/(2(2+a)(1+y^2))&1&1&4\\
 1/(4(2+a))&-i&2&4\\
 1/(\sqrt{20}(1+z^2))&t&1&4\\
 1/(4\sqrt5)&-it&2&4\\ \hline
 a^2/(12\sqrt{10})&-1&2&4\\
 a^2/(6\sqrt{10})&\xi^{-1}&1&2\\
 1/(4\sqrt{10})&-t&2&4\\
 1/(2\sqrt{10})&\xi^{-1}t&1&2\\
 1/(6\sqrt2)&r,\ -r&1&4\\
 1/(6\sqrt2)&\xi^{-1}r&2&4
\end{array}
\]
The two copies at each dimension of the second row are
dual. Finally, $1+U$ admits a connected \'etale algebra
structure, where $U$ is the first-row simple of dimension
$x^2$.
\end{theorem}

\subsection{The two local distributions}
Assume first that $\mathcal R$ is realized. The universal
grading is trivial by the square of $X$. Use the positive
conjugate of Lemma~\ref{lem:frpos}. Write $V_8,V_{40}$
for the two vacuum Fourier vectors, taking coefficient
$1/2$ at the unit. With the previous $h_i,v,v^*$,
\[
       P_8=-1/(3\sqrt8),\qquad P_{40}=-1/\sqrt{40}.
\]
We give the local calculation that will also control the
pure labels of the center.

At forty equality of the compression bound gives invariance
at three and at every prime away from two and five.
Thus the real third transform at forty equals $P_{40}$
by Bruhat, since the character takes value one at three.
By \eqref{eq:frthird},
\[
    u_3+\phi l_3=\phi u+J n\phi^3
                    =8+13\phi+J(4+7\phi),\qquad J\in\Z.
\]
Here $u_3=2\Re\nu_3(X)$ and $l_3=2\Re\nu_3(fX)$
are integers since $X^*=gX$, $(fX)^*=fgX$ and duals
have equal third indicators. The difference from
$\phi u$, divided by $n\phi^3$, is fixed by conjugation
at five. Thus $J$ is rational and hence integral by
coprimality of $4,7$. Since $[X^3:1]=5$, we have
$u_3=10-3m$ for $0\le m\le5$ counting nontrivial
rotation eigenvalues with multiplicity. Hence $J=-1$
and $(u_3,l_3)=(4,6)$.
The real third transform at eight is now $-1/\sqrt8$.

Write $S_p$ for the local $S$. By the equality just
obtained, $V_8$ is at level eight at two and invariant
at all primes except two and three. At three it is at
level three, since on higher levels the real third
compression has norm at most $1/2$
(\eqref{li:trivial}). On level three this compression is the
identity, so the compressed $\sqrt8 S_2$ fixes $V_8$
by the character value $-1$ at three. Comparing with
$P_8$, we see that the local compression of $S_3$ is
$-1/3$ on $V_8$.

\paragraph{Separation at two.}
Use the geometric residue blocks of the modular ring, whose
coordinate projections commute with the corresponding
local modular action (Corollary~\ref{cor:localgraph}). The two pairs
of vacuum labels
\[
                     1,\tau(1)\qquad\text{and}\qquad
                     \sigma(1),\sigma\tau(1)
\]
lie in disjoint sets of dyadic blocks. In fact the value
of the dimension character on the label $\sigma(1)$ is
$D/\sigma D=\phi^2(1+(u\pm\phi^6 u')x)$, which reduces
to $\phi^2$ modulo the dyadic prime. Its conjugate at
five reduces to $\phi'^2$. The vacuum labels give these
values by the Galois action on characters. Consequently
$V_{40}$ is obtained from $V_8$ by signs constant on
dyadic blocks. The same holds for their images by $S_2$.
In particular the compressed $\sqrt8 S_2$ fixes $V_{40}$
as well, so the compressed $\sqrt5 S_5$ acts on it by
$-1$.

Let $P_{\rm odd}$ project onto twists of two-power order.
We have proved
\begin{equation}\label{eq:frseparated}
   P_{\rm odd} S V_8=-S_2 V_8/3,\qquad
   P_{\rm odd} S V_{40}=-S_2 V_{40}/\sqrt5,
   \qquad |(S_2 V_8)_Z|=|(S_2 V_{40})_Z|.
\end{equation}
The squared masses of the two $S$-images at each twist
are products of the following distributions, with zero
at any unlisted local twist:
\[
\begin{array}{c|c|c}
 &\text{twist}&\text{mass per value}\\\hline
 2\text{ in both}&1,-1,i,-i&1/8\\
                 &\xi,\xi^{-1}&1/4\\\hline
 3\text{ in }V_8&1,\omega,\omega^{-1}&1/9,\ 4/9,\ 4/9\\\hline
 5\text{ in }V_{40}&1,\zeta,\zeta^{-1}&1/5,\ 2/5,\ 2/5
\end{array}
\]
At two use Lemma~\ref{lem:dyadicweights}. At three the two
primitive frequencies agree by Bruhat. At five the Fourier
coefficient at a unit $a$ is $-(5/a)/\sqrt5$, where
$(5/a)$ denotes the character of conductor five, giving
the displayed distribution by the quadratic Gauss sum.
These formulas hold after projection at the other primes
as well, since the local actions commute.

\subsection{Labels meeting the subcategory}
First we show that $g$ has a central lift $G$. In
Lemma~\ref{lem:frkernel}, $k/2\equiv u\bmod2$, so it is
nonzero. Write $W=w_k$. We have $w/W$ integral by taking
the relative norm of the induction dimension as in
Proposition~\ref{prop:frpell}. Both $W,W'$ are at most
$w$, with strict inequality at the second place. Since
$W/\sqrt2\in F$ and $W^2$ is a $d$-number, its ratio to
the other positive root is a power of $\phi$, with
even exponent. This exponent is divisible by three by
reduction of $W^2/2$ modulo two, which gives one as
$k/2\equiv1\bmod2$.
If the two roots are unequal their ratio in decreasing
order is at least $\phi^6$. In this case $W=w$.
Indeed $WW'\le ww'=18$ up to the integral norm of
$w/W$, and $\phi^6>17$, forcing that norm to be one,
the ratio $\phi^6$ and the stated order. If the two
roots agree, $W$ is $\sqrt2$ or $3\sqrt2$, since
$W/\sqrt2$ is integral, rational or of trace zero and
divides $3\phi^3$. The latter root would give
$(k/2)^2=17$, impossible. At $W=\sqrt2$ the transform
at eight of the four labels at one fourth root from
Lemma~\ref{lem:frkernel} has modulus $1/\sqrt8$.
They would contribute $1/8$ there, exceeding $1/72$.
Hence $k=\pm 2u$. As in Proposition~\ref{prop:frforty},
a tensor section gives $G$. Choose the orientation so
that $\theta_G=i$. Its monodromy sign is denoted by
$\xi_Z\in\{1,-1\}$, so $\theta_{GZ}=i\xi_Z\theta_Z$.
The two signs are exchanged by multiplication by $G$.

The induced unit has the four vacuum translates of sign
one, and four labels of sign $-1$ in the two dual pairs
with $q_Z=1/(4n_i)$. These statements follow by evaluating
the eight characters on $g$. Here and below $q_Z=S_{1,Z}$
in the full center. Its restriction multiplicities at
$1,f$ on these eight labels are $1,0$ or $1,1$ according
as the Fibonacci value is $\phi$ or $\phi'$. For the
vacuum orbit this follows from the conjugate dimensions,
and for the imaginary characters use
$D/(4n_i)=\phi^{2i}(1+ux)$, $i=0,1$. No $g$ or $gf$
occurs by the regular traces.

Next use $\cE=Z_{\Fib}(\cC)$ from the proof of
Proposition~\ref{prop:frpell}. Here
$m=U(\phi,\phi')\equiv u\equiv-1\bmod\sqrt5$,
where $U$ temporarily denotes the polynomial in that proof.
We have $W^2=1+m^2$, $w/W$ integral and both roots
bounded by \eqref{eq:frW}. Since the mixed codegree
is a $d$-number, so is $W^2$. Its ratio to its conjugate
is a square of a unit, as $W/\sqrt2\in F$. Also
$m\equiv1\bmod2$ since the valuation of $1+m^2$ is odd.
As above the ratio of the positive roots is a power
of $\phi^6$. The bound \eqref{eq:frW} thus makes them
equal. It follows that $W=\sqrt2$, $m=-1$.

For clarity, in $Z(\cE)\simeq Z(\cC)\boxtimes
Z(\Fib)^{\rm rev}$ the four possible second factors of
an induction label are $1,f_+,f_-,f_+f_-$. Their two
monodromy character values on $f_+,f_-$ are read off
in the two Fibonacci factors. Indeed a central pair
acts on the module category by left and right
multiplication, as in Lemma~\ref{lem:relativeCodegrees}.
For a first factor $Z$, the multiplicity in the induction
is the multiplicity of the second factor in the restriction
of $Z$ to the relative center. This is adjunction applied
to their product there. In particular the labels over
the unit downstairs give exactly the eight equal-place
characters, the two options $1,f_+f_-$ accounting for
their respective restrictions. A mixed character gives
one label over $f$ of twist $t$, and each such label
occurs once, since the relative induction is multiplicity
free and the two twists are distinct. There are four
at each $t$, accounting for the eight remaining units
of squared norm of $I(f)$, whose total is twelve.
The sign is the relative character at $g$, since the lift
of $g$ there is the image of $G$. Thus at each $t$
there are two positive labels with
$q_Z=n/(\phi\cdot10(1+z^2))$ and two negative ones with
$q_Z=n/(20\phi)$. At $g$ and $gf$ all labels follow
by translation by $G$. This proves the first four rows
of the table after taking the positive sign.

\subsection{Pure labels}
A pure label has
\[
 q_Z=\frac{P}{12\sqrt{10}\,\phi^4}
        =\frac{T+B\sqrt5}{24\sqrt{10}},\qquad
 P=b+c_0\phi,\quad T,B\in\Z ,
\]
where $b,c_0$ count the two pairs of exterior simples
in its restriction. The integers $T,B$ have the same
parity. By Galois symmetry of the vacuum row,
\[
      (S V_8)_Z=B/(12\sqrt2),\qquad
      (S V_{40})_Z=T/(12\sqrt{10}).
\]
A pure label thus occurs on at least one of the two
images. At trivial odd twist \eqref{eq:frseparated}
gives $|T|=3|B|$, so
$P=j\phi^6$ or $j\phi^2$ with $j=|B|\ge1$.
The two possibilities are exchanged by Galois at
five up to the positive dimension convention, with the
dyadic twist fixed.

At $1,i$ the vacuum orbit and its $G$-translate already
exhaust the indicated masses. At $-1$ all labels are
pure. There $\sum j^2=4$, so both possibilities occur
twice with $j=1$. They translate to $-i$, since $i$
is unavailable, exhausting the masses there.
At either primitive eighth root we have $\sum j^2=8$.
We shall need the elementary identity
\[
          \sum_Z \big([FZ:X]-[FZ:gX]\big)^2=16.
\]
Indeed the sum is the squared norm of $I(X)-I(gX)$
by adjunction. Its $S$-image vanishes off the induction
labels of the four imaginary characters, at each of
which it is the difference of $i$ and $-i$ up to sign. The eight labels at $-1,-i$ just
counted have odd $b$, as do the four imaginary induction
labels and their $G$-translates, by the coefficient of
$x$ in $\phi^{2i}(1+ux)$. Thus every other $b$ is even.
At each primitive eighth root this forces $j=2$ and
one label of each dimension. Their $G$-pairs have
positive sign at $\xi^{-1}$.

If the twist is divisible in order by three, the
label is pure and $T=0$. Thus $P=j\sqrt5\phi^4$,
$q_Z=j/(12\sqrt2)$. Here $j$ is even. Indeed the
imaginary induction labels have modular codegrees
prime to three and hence vanish on this row. Evaluating
the restriction at the imaginary characters gives equal
multiplicities on each dual pair. The coefficient of
$\phi$ in $\sqrt5\phi^4$ is seven. The mass at any
one such twist gives $\sum j^2=4$ over a fourth root,
$8$ over a primitive eighth root. This gives one or
two copies of $j=2$ respectively. In particular the
last two rows count eight labels after taking one
from each $G$-pair.

For their signs, projection onto the local part at
three suffices. At a cube root alone these coordinates
in $S V_8$ come from the local action at three on
$V_8$, since the trivial dyadic twist projection acts
by $1/\sqrt8$. Hence they have sign one by residue
at three against $G$. At the negative of a primitive
cube root use the same local action on the negative
dyadic twist projection of $S_2 V_8$. This projection
has sign one throughout by the count at $-1$.
Here $S_3$ commutes with the projections at two and a
local action preserves the blocks by Corollary~\ref{cor:localgraph}.
At primitive eighth roots the two possible exponents
again force the positive sign at $\xi^{-1}$.

Finally suppose the twist includes a nontrivial fifth
root and the label is pure. Then $B=0$ and
$P=j\phi^4$, $q_Z=j/(12\sqrt{10})$. We claim $3\mid j$.
Take a label $Z_0$ at $\omega$ in the previous paragraph.
It belongs to a residue block at three meeting the
vacuum orbit. Also its coordinate line is fixed by
the local factor at five. In fact $V_8$ is invariant
there, and projection of $S V_8$ to the specified
dyadic and triadic twists is a multiple of this basis
vector, by the uniqueness just proved and the absence
of mixed orders divisible by fifteen. Consequently
$S_{Z_0,Z}=0$ at all nontrivial fifth twists.
Reduction of this character value at three gives
the vanishing of a conjugate of $j\phi^4 x$ there,
proving the claim.

At $t,it$ the two positive mixed labels and their
translates already exhaust the masses. Indeed the
two values $1/(\sqrt{20}(1+z^2))$ are exchanged by
the $\sqrt2$ change and negated
by the $\sqrt5$ change. Each contributes $1/40$ to
the squared norm at forty. At $-t$ one gets
$\sum j^2=18$, so two labels of $j=3$. Translation
forces their positive sign here and accounts for $-it$.
At $\xi^{\pm1}t$ one has $\sum j^2=36$.
To see that $j=6$, use the second difference budget
\[
    \sum_Z\big([FZ:fX]-[FZ:fgX]\big)^2
                  =8(\phi^2+\phi'^2)=24 .
\]
Odd coefficients of $\phi$ already account for four
at the imaginary unit labels and their translates,
four at $-1,-i$, eight at the negative mixed labels
and their translates (there $P=\phi u$), and eight
at $-t,-it$ over the two $t$'s. Thus $j$ is even
at the primitive eighth roots, as claimed.

The modular category of the theorem is the centralizer
of $G$. Its dimension is $D^2/2$. The subcategory on
$f,g$ gives an \'etale subalgebra of $I(1)$ of dimension
$D/(2n)=1+x^2$ by \cite[Theorem~4.10]{DMNO}.
The eight induction dimensions force its underlying
object to be $1+U$. Indeed the other nonunit first-row
dimensions exceed $x^2$, and the smaller imaginary pair
has dimension $(1+x^2)/2$ per label. Thus it belongs
to the centralizer. This proves necessity.

\subsection{Recovering the based ring}
Conversely let $\cD$ and $A=1+U$ satisfy the theorem.
The dimension sum in the table is $D^2/2$, and the
multiplicative central charge is $\xi^{-1}$. Here is
one check of the latter identity. Put $V=\sum q^2\theta$.
Using $\zeta+\zeta^{-1}=-\phi$ gives
\[
 V=\frac{61}{720}-\frac{3i}{40}
    -\frac{3\phi}{80}+\frac{i\phi}{40}
    -\frac7{720}+\frac{\phi}{80}
    +\xi^{-1}\left(\frac7{360}-\frac{\phi}{40}-\frac1{36}\right).
\]
The opposite dyadic signs over each cube root cancel.
Substitution gives $\sqrt2 D V=\xi^{-1}$.

The local modules $\mathcal L=\cD_A^0$ have dimension
$2n^2$ by \cite[Corollary~3.32]{DMNO} and the same
multiplicative central charge by the
\hyperref[para:localpositive]{module argument in Section~1}. We spell out their
structure. Forgetting
a simple module and dividing its dimension by $1+x^2$
puts its dimension in $K$. Its square belongs to $F$,
since equality in the Perron bound for the sum of the
squares forces equality term by term. Thus the dimension
is in $F$ or $\sqrt2 F$. If the latter occurs, these two
parts give a faithful grading of order two. Indeed
applying $\tau$ to any product gives equality in the
triangle inequality, fixing the signs of all summands.
The odd part has dimension $n^2$, impossible since each
odd square is divisible by two in $\mathcal O_F$.
Here two is inert in $F$, so an integral element of
$\sqrt2 F$ belongs to $\sqrt2\mathcal O_F$.

The square of each simple dimension divides $2n^2$
by the modular codegrees. By the units of $F$, the
Perron bound and the prime ideals at two and five,
the only dimensions possible are
\[
                1,\phi,\phi^2,\phi^3,\sqrt5,\sqrt5\phi .
\]
One of them is $\phi$. Otherwise the coefficient of
$\phi$ in the dimension sum gives $3b+8c+5e=10$
for the multiplicities of $\phi^2,\phi^3,\sqrt5\phi$.
This would force $e=2$, leaving no room for the unit.

A simple $Z$ of dimension $\phi$ gives a Fibonacci
generator. Indeed $ZZ^*=1+p$ with $d_p=\phi$ and $p$
self-dual. Also $pZ$ contains $Z$, with a line left
over. By rigidity $Z$ is a translate of $p$, hence
$p^2=1+p$. The resulting braided Fibonacci category
is nondegenerate and splits off. Its centralizer has
dimension $2n=4+2\phi$, forcing another $\phi$ by
the same list. Splitting twice leaves a modular
category of dimension two, necessarily a semion.
The two Fibonacci factors are oppositely braided and
the semion has twist $-i$. Indeed the Fibonacci central
charges are $\exp(\pm7\pi i/10)$ by the two twists
$\zeta^{\pm1}$, and the semion charges are $\xi^{\pm1}$.
The product is $\xi^{-1}$.

Adjoin a semion $\mathcal S$ of twist $i$ to $\cD$.
In $\mathcal Z=\cD\boxtimes\mathcal S$ the category of
local $A$-modules is therefore a center, that of a Fibonacci
category times a semion. Its canonical Lagrangian algebra
gives a Lagrangian algebra $L$ of $\mathcal Z$ containing
$A$ by \cite[\S3.6, Proposition~3.16]{DMNO}. Thus
$\mathcal Z=Z(\cC)$ for $\cC=\mathcal Z_L$, with
$L=I(1)$, $\FPdim\cC=D$. Moreover $A$ supplies a
subcategory $\cB\subset\cC$ of dimension $2n$ by
\cite[Theorem~4.10]{DMNO}.

We determine the rank without assuming it. The only
twist-one simples of $\mathcal Z$ are the first row
and the second row tensored with the semion line.
The four vacuum translates are exactly the four
first-row labels, since the four conjugates of $1/D$
are their positive normalized entries and are distinct.
Each occurs once in $L$ by its dimension character or
by Galois symmetry of $S L=L$. The remaining two
pairs occur with equal multiplicity within each pair
by duality. Both multiplicities are one, since their
normalized dimensions $1/(4n),1/(4n')$ are rationally
independent and the eight entries sum to one. Thus
$\|L\|^2=8$ and the ring is commutative. The universal
grading is trivial, since no nonidentity line occurs
over the unit.

The simple dimensions of $\cC$ belong to $K$ by
Proposition~\ref{li:fields}. On $\cB$ the same grading argument
as for $\mathcal L$ gives dimensions in $F$. The
bounds $d^2\le2n-1$, $(d')^2\le2n'-1$ for a nonunit
simple give only $1,\phi$ by writing $d=a+b\phi$.
Thus $\cB$ has two lines and two Fibonacci translates.
Apply Section~\ref{sec:fibline}. The fixed action has
different dimension, as do the product alternatives
with $B=0$ in \eqref{eq:fibregular} (their exterior
parameter is rational). The field here is biquadratic,
so Proposition~\ref{prop:frforty} gives no further
possibility. Hence by Proposition~\ref{prop:frpell}
the ring is
\eqref{eq:frcandidate}. This completes the proof of
Theorem~\ref{thm:fib36}.

\begin{remark}
Theorem~\ref{thm:fib36} is a reduction of an existence
problem. The existence of the required
category and algebra follows from the realization
of $\mathcal R$ in Theorem~\ref{thm:a3} below.
\end{remark}
\section{Separating the two Fibonacci values at five}
\label{sec:fibfiveblock}

\begin{theorem}\label{thm:fibdegree6}
In a commutative rank-eight Grothendieck ring with a
Fibonacci generator and $[K:\Q]=6$, the only possibility
is $\Fib\boxtimes\mathcal P_7$.
\end{theorem}

We mean by a Fibonacci generator a simple $f$ with
$f^2=1+f$, without requiring that $f$ generate the whole
category. The graded case has already been treated.
In particular the assertion here concerns a different
degree-six problem from the single orbit in rank six.
We first give the local argument that makes the reduction
to cubic arithmetic possible.

\subsection{The orders over the Fibonacci ring}
Use $F=\Q(\sqrt5)$, $n=2+\phi$ and $\mathcal O=\Z[\phi]$.
Write $Y_0=1,Y_1,Y_2,Y_3$ for the four smaller vertices
of the Fibonacci pairs. We work for now with trivial
grading and assume that both orders of the sphericalization
have real character rows and dimension character field
$K$. In degree six these conditions are automatic.
In fact each order contains $F$ rationally and is free
of rank four over $\mathcal O$, using the positive
Fibonacci lift. Choose the embedding with that lift of
dimension $\phi$ and use the corresponding products
as lifts of $fY_j$. The action on either side agrees by
nonzero spherical dimensions. The ordinary rational
algebra is $K\times F$ since the dimension character field
contains $K$ and is of degree at most eight. This gives
self-duality of every simple and hence of both lifts.
Thus the signed order is commutative as well, and the
same field argument applies. If the dimension norm is odd,
choose a positive conjugate from the outset by
\cite[Theorem~3.2]{R7}.

Take the characters over $f=\phi$ in one order and write
\[
        x_{ij}=\chi_i(Y_j),\qquad
        H_i=1+\sum_{j=1}^3 x_{ij}^2,\qquad
        p_i=1/(n H_i).
\]
The four rows on the $Y_j$ are orthogonal with squared
norms $H_i$ by character orthogonality on all eight
entries. In particular $\sum p_i=1/n$. The $H_i$ are
integral $d$-numbers. We denote the corresponding induction
labels of the sphericalization by $A_i$. The actual
normalized vacuum entries at these labels are $p_i/2$.
In the signed order set
\[
           y_i=\frac{\phi^2}{nH_i}
                     \Big(1+\sum_{j=1}^3\epsilon_j x_{ij}\Big),
\]
where $\epsilon_j$ is the second sign on the chosen lift.
This is its $ST^2S$ entry against the vacuum by
Lemma~\ref{lem:fibsign} and \cite[Lemma~7.1]{R7}.

\subsection{A local calculation in the center}

We need the calculation at five even when some
relative lengths are divisible by five. Use an
individual geometric residue block $B$ at five in
one of the two orders. This is a full block upstairs
since the two signs are separated at five. Write
$2m=|B|$, with $m$ rows over each of $\phi,\phi'$,
as inertia interchanges these values. In this paragraph
$s=I(1)$ and $w=I(f)$ are taken upstairs.
For the induction labels of $B$ put
\[
  s_B=\sum_{\chi\in B}e_{A_\chi},\qquad
  d_B=\sum_{\chi\in B}\delta_\chi e_{A_\chi},
  \qquad
  \delta_\chi=\begin{cases}1&\chi(f)=\phi,\\
                           -1&\chi(f)=\phi'.\end{cases}
\]

\begin{lemma}\label{lem:fiblocalblock}
There are two disjoint sets of $m$ simples each
over $f$, of twists $\zeta,\zeta^{-1}$ respectively,
where $\zeta=\exp(4\pi\mathrm i/5)$. With $b_B^\pm$
their coordinate sums,
\[
             S_5s_B=s_B,\qquad
    S_5d_B=(-d_B+2b_B^++2b_B^-)/\sqrt5 .
\]
Here the two sets are also disjoint from those of
the other blocks. Each induction label in $B$ contains
$f$ under forgetting exactly when $\delta_\chi=-1$,
then with multiplicity one.
\end{lemma}

\begin{proof}
We first check that $w$ is multiplicity-free.
Restrict the half-braiding to the Fibonacci subcategory.
On the underlying Fibonacci summands this gives an
object of $Z(\Fib)$. The simples there forget to
$1,f,f,1+f$, with twists $1,\zeta,\zeta^{-1},1$,
respectively. The two primitive twists can be read
from the Fibonacci modular matrices. The two
twist-one choices both contain the unit, which
occurs at most once. For a primitive twist the
multiplicity is the induction multiplicity for
the corresponding pair in
$Z(\mathcal S)\boxtimes Z(\Fib)^{\rm rev}$, where
$\mathcal S$ is the sphericalization. Indeed apply
the relative-center argument of
Lemma~\ref{lem:relativeCodegrees}, pairing with the
dual of the indicated simple of $Z(\Fib)$. This
multiplicity is again at most one. To see this, in
the relative center each regular Fibonacci bimodule
component has four simples, the unique smaller lift
and its translates by the two central generators
$f_+,f_-$ and their product, as in
Proposition~\ref{prop:frpell}. They are self-dual by
uniqueness, also on adjoining the sign line.
Thus the relative ring is commutative.

Now $S_5s_B=s_B$ by Theorem~\ref{li:invariance}
and
\[
       w_B=S_5(s_B+\sqrt5d_B)/2
\]
is a zero-one subvector of $w$ by
Proposition~\ref{prop:localsplit}. Its squared
norm is $3m$ and its inner product with $s_B$
is $m$. Its inner product with every other
$s_{B'}$ vanishes. Consequently it contains $m$
labels in $B$ and $2m$ of primitive twists.
The identity
\[
      (S_5d_B,T_5 S_5d_B)=(d_B,S_5d_B)
\]
follows from the local modular relation, since
$S_5^2d_B=d_B$ by the diagonal action. The right
side is real, so the two primitive twists occur
equally often. The left side is now
$(2m+4m(\zeta+\zeta^{-1}))/5=-2m/\sqrt5$.
Thus on $B$ the signs of $2w_B-s_B$ are exactly
$-\delta_\chi$, which proves both assertions.
\end{proof}

\begin{corollary}\label{cor:fiblocalpair}
Suppose $B$ consists of one pair. Write $p,p'$ for
the two reciprocal codegrees and $y,y'$ for the
second entries when working in the signed order.
Then
\[
          v=\sqrt5(p'-p)>0,\qquad G=1/v
\]
is a relative row length in the mixed order at
$(f_+,f_-)=(\phi,\phi')$. It is a $d$-number and
an algebraic integer. With $z_j$ the three
nonunit coordinates of that mixed row, in the signed
case
\begin{equation}\label{eq:fib5rot}
 \sqrt5\,|y-y'|
     =v\left|1+\sum_{j=1}^3\epsilon_j z_j\right|
     \le v+\sqrt{3v}.
\end{equation}
\end{corollary}
\begin{proof}
Write $s_B,d_B,b_B^+,b_B^-$ for the four vectors of
the lemma. They span a local subrepresentation.
Indeed apply $S_5$ and $S_5T_5$ to the formula for
$S_5d_B$ and use $S_5^2d_B=d_B$ and
$S_5T_5S_5d_B=T_5^{-1}S_5d_B$ to obtain the images
of $b_B^++b_B^-$ and $\zeta b_B^++\zeta^{-1}b_B^-$.
The orthogonal projection onto this subrepresentation
of the vacuum acted on by the other Weyl factors
is fixed by $T_5$. It is therefore a combination
of $s_B,d_B$. Applying $S_5$ gives vacuum entries
$(p'-p)/2$ on both primitive twists. The same
calculation for $ST^2S$ gives entries of modulus
$|y-y'|$ there in the signed case, since at five
Bruhat decomposition replaces $S_5$ on $d_B$
by $-S_5$ followed by a diagonal twist power.

In the relative center evaluate the two generators
at $\phi,\phi'$ and the sign line at the chosen
sign. This gives an order over $\mathcal O$ on
the four smaller lifts, with orthonormal pairing
by the regular bimodule action. Its multiplication
reduces modulo $\sqrt5$ to that of the original
order on the smaller vertices, obtained instead
at $\phi,\phi$. The sign line lies in the original
center factor, so the sign is preserved.
A primitive label paired with the corresponding
single Fibonacci generator has vacuum entry both
\[
          \frac{\phi}{n}\frac{p'-p}{2}
                      \quad\text{and}\quad \frac1{10G}
\]
for a mixed row length $G$. This proves the
difference formula and its sign. The relative
length is integral by orthogonality and is a
$d$-number by the full codegree. For the second
word the extra Fibonacci factor has entry of
modulus $1/\sqrt5$ by the two Fibonacci matrices.
On the character side the neutral second factor
evaluates to $(1+\phi)(1+\phi')=1$, and the
exterior signs are unchanged by Lemma~\ref{lem:fibsign}
applied to each generator. This proves
\eqref{eq:fib5rot}.
\end{proof}

\begin{lemma}\label{lem:fib5mix}
Suppose $K=F L$ with $L$ totally real abelian
unramified at five, $F\cap L=\Q$, and all character
fields of both orders contained in $K$. If all $H_i$
are units at five, the four numbers
\[
             v_i=\sqrt5(p_i'-p_i)
\]
in each order are positive, belong to $L$ and sum
to one. Here the prime is inertia at five. The four
$G_i=1/v_i$ are exactly the mixed lengths and are
units at five. Formula~\eqref{eq:fib5rot} holds in
the signed order.
\end{lemma}
\begin{proof}
Over $\mathcal O$ each of these rows is isolated
at five by its integral relative idempotent. In the
full order its block is exactly the pair with its
inertia mate. Indeed the sum of the two idempotents
is integral by the unramified base and trace duality
at five, since $n$ generates the different there.
Apply Corollary~\ref{cor:fiblocalpair} to all four
pairs. Their mixed labels are distinct by
Lemma~\ref{lem:fiblocalblock}, and $v_i$ is integral
at five from its formula.
\end{proof}

\subsection{The relative determinant in degree six}
We return to Theorem~\ref{thm:fibdegree6}. Now $L$ is
cyclic cubic of conductor $b$, $\disc(L)=b^2$. Thus
$b=7,9,13,19$ or $b\ge31$, and $5\nmid b$. In either
order let $N$ denote the relative length $H_i$ at the
dimension character, $H$ that at the remaining row
$\lambda$ over $f=\phi$. The four rows consist of
three conjugates over $F$ and this last row, which takes
values in $\mathcal O$. Put $\beta=N/H$ and let $\rho$
generate $\Gal(K/F)$. We claim
\begin{align}
 &\beta\text{ is integral},\qquad
   \Tr_{K/F}(1/\beta)=H-1,\qquad
   \operatorname{Nm}_{K/F}\beta=T^2,\quad T\in\mathcal O,
                                          \label{eq:frdet}\\
 &T^2\equiv-27\bmod H,\qquad
   B=\Tr_{K/F}(\beta)/T\in\mathcal O,\quad
                        B^2\equiv-3\bmod H . \label{eq:frcong}
\end{align}
Here and in the rest of the proof $T$ without a
subscript in an arithmetic formula denotes this number.

Indeed $N/H$ is a relative induction dimension for
the dimension row in the signed case. In both cases
integrality follows also from the trace equation, since
all conjugates of $\beta$ have the same valuation at a
given prime. For the norm, the character determinant
on the smaller vertices is in $F$, as $\rho$ is even.
Its square is $H^4\operatorname{Nm}_{K/F}(\beta)$,
proving the assertion. More precisely the projected
order in $K$ has relative index ideal
\begin{equation}\label{eq:frindex}
                         (HT/b).
\end{equation}
The kernel of projection is generated by the character
vector $\lambda$, since the unit entry is one. Its other
projection is $H\mathcal O$. Compare determinants using
relative discriminant $(b^2)$, as in the rank-four
argument of \cite[\S5.2]{R4}.

In the projected order there is thus a map to
$\mathcal O/(H)$ given by the other projection.
Use the simultaneous units $U_\gamma$ of
\cite[Lemma~2.1]{R7}. For $\gamma\in\Gal(K/F)$ their
coordinates are $(N/\gamma N,1)$. Subtract their sum
from the relative Casimir $\sum Y_j^2$, of coordinates
$(N,H)$. This gives $(\beta,H-3)$. Dividing by the
units shows that the three conjugates of $\beta$
map to $-3$. This proves the first congruence.
The relative unit coefficient of $U_\rho U_{\rho^2}$
is $(B^2+3)/H-2$, by the trace equation. This proves
the other claims.

\paragraph{Two unramified primes.}
We have $5\nmid H$ in the sense of ideals, since $-3$
is a nonsquare in the residue field. Also $T$ is a
unit at both two and five. To see this let $p=2,5$ and
suppose $T$ has positive valuation at $p$. Then $H$ is
a unit at $p$ by the congruence. Over the given embedding
of $F$, the three dimension rows must reduce to the same
character. In fact the reciprocal sum in any block over
that place is integral by the relative trace form on the
four-vertex order, excluding a singleton since
$v_p(N)>0$. We use here the geometric blocks for this
$\mathcal O$-order, as in \cite[\S2]{R7}.
Thus $N/\rho N$ has the same residue $\kappa$ at all
three rows, with $\kappa^3=1$. The same residue occurs
over the conjugate place of $F$: compare the three values
of $U_\sigma$, which have to agree in residue as well.
More explicitly, $\rho$ fixes $n$, so that
$\rho(D/\sigma D)/(D/\sigma D)$ is the quotient of
$\sigma(N/\rho N)$ by $N/\rho N$, and likewise for $E$.
Consequently $\kappa\in\F_p$ by Frobenius. Hence $\kappa=1$,
impossible since $\sum_{j=0}^2 N/\rho^j N=N(1-1/H)$
has positive valuation.

Thus the $H_i$ are units at five. The invariant ideals
of $H$ and $T$ give
\[
    H=m\phi^{2k},\qquad T=r\phi^a,\qquad
    m,r\in\Z_{>0},\quad k,a\in\Z,\quad 2\nmid r .
\]
Here choose $T>0$ at the first embedding. Indeed their
ideals are generated by rational integers since five
is absent, and $H$ is totally positive.

\subsection{The four mixed rows}
Lemma~\ref{lem:fib5mix} applies. For the remaining row
put $v_\lambda=1/M$. Thus
\begin{equation}\label{eq:frm}
 M=\frac{m}{L_{2k+1}},\qquad k\ge0,\qquad
 L_j=\phi^j+\phi'^j .
\end{equation}
Indeed this is the difference formula with $p_\lambda=1/(nH)$.
Here $M$ is a rational algebraic integer, $M>1$,
since $1/M$ is positive and less than one. For the other
three mixed rows write $v_i=1/G_i$ as before. These
numbers belong to $L$ and are cyclically permuted,
possibly equal, with sum $1-1/M$. Their cubic Fourier
coefficient satisfies
\begin{equation}\label{eq:frcub}
           \left|\sum_{i=0}^2 \omega^i v_i\right|
                          \le1/\sqrt b .
\end{equation}
For clarity, this sum is up to sign $\sqrt5$ times
the transform of $1/D$ or $1/E$ at a character of
conductor $5b$. Use the projection on the signed minus
vectors and the ordinary minus vectors, respectively,
as targets from the signed dimension vectors of the
appropriate sign. At two these are fixed by $T^2$
and contraction suffices. Use the odd-conductor estimate in Corollary~\ref{li:dyadic}, as the
two complementary rows are fixed by the cubic generator.
In particular no comparison of the two orders is
needed for this bound.

\begin{lemma}\label{lem:frthree}
In both orders the mixed spectrum has $M=3$, $b=9$,
and the three remaining $G_i$ are three times the
roots of
\[
                        z^3-9z^2+18z-9=0 .
\]
\end{lemma}
\begin{proof}
First suppose the three $G_i$ are distinct. The mixed
order over $F$ has fields $F,L F$, since a row length
of degree three forces a character of at least this
degree over $F$. In particular the remaining row has
entries in $\mathcal O$. Use
\[
        z=G_0/M,\quad A=\Tr_L z,\quad P=N_L z,\quad s=M-1 .
\]
As in \eqref{eq:frdet} and \eqref{eq:frindex},
$z$ is integral, $P$ is a square in $F$ and $M\sqrt P/b$
is integral in $F$. Since $P$ is a rational integer
prime to five it is a square in $\Z$ and
$b\mid M\sqrt P$.

We use the interval in rank four \cite[(5.3)]{R4}:
\[
        (s^2-M^2/b)/3\ \le A/P
                   <s^2/4+4/(sP).
\]
The left inequality is \eqref{eq:frcub} squared. The
right follows by writing $z_1,z_2$ for the other
conjugates and using
\[
     A-s^2P/4=z-\frac{(s z-2)^2}{4z}z_1 z_2,\qquad
                      z_1 z_2>4/s^2 .
\]
If $M\ge7$, the difference $s^2/12-M^2/(3b)$ is at
least $2/3$, impossible. At $M=5,6$ use
$b\mid M\sqrt P$, so $P\ge49$ at five and $P\ge9$
at six. This excludes both by the same difference.

\paragraph{Excluding two.}
If $M=2$ the interval excludes $b\ge31$ since
$P\ge b^2$. At $7,9,13,19$ the prime two is inert in
$L$ by the orders of two. The mixed order has the same
congruence $P\equiv-27\bmod M$. Indeed the simultaneous
units required in the proof of \eqref{eq:frcong}
belong also to the mixed order. Take the forgotten Galois
vacuum translates in the relative center of
Lemma~\ref{lem:fib5mix} and evaluate on the mixed rows.
By the induction formula their evaluations are the
ratios of the relevant codegrees $10G_i$, hence the
required ratios. Thus $P$ is odd. Projection onto $FL$
has index of valuation one at two by $M\sqrt P/b$.
Yet the map to $\mathcal O/(M)$ at the other projection
requires the residue image of this order at two to lie
in $\F_4$ inside $\F_{64}$, by lying over and inertness.
Its index valuation is at least two, a contradiction.

\paragraph{At three.}
For $M=3$ the strict upper bound gives $A-P<2$.
If $A=P+1$, the polynomial $z^3-Az^2+2Pz-P$ has
root one. Thus $A\le P$ and $b=7,9$. At seven,
three is inert in the cubic field. The row of degree
three reduces to the remaining row modulo three, by
the same lying-over argument, since three is also
inert in $F$. Subtract the rows and square with the
orthonormal pairing. This gives $G_0+3\equiv0\bmod9$,
hence $3\nmid P$, contrary to $P\equiv-27\bmod3$.
At nine, $A=P$ and $P=9h^2$ with $h$ a positive
integer. The discriminant $P^2(4P-27)$ must be square,
so $4h^2-3$ is square and $h=1$.

\paragraph{At four.}
For $M=4$ the interval and $P\ge b^2$ give $b=7$.
At $P=49$ we have $105<A<112$ while $P\mid A^3$ by
the $d$-number property. Thus $P\ge196$ and $A\ge47P/21$.
Writing $z$ for the largest root, $z\ge A/3$, we have
$z_1+z_2=(3-1/z)P/z<9P/A<5$. In particular
\begin{equation}\label{eq:frsmallv}
                         \min v_i<1/1728 .
\end{equation}

\paragraph{Constant triples.}
If the three $G_i$ are equal they are $3M/(M-1)$,
so $M=2$ or four. For $M=2$ the row of length two
has its entries in $\mathcal O$ by uniqueness. Up to
signs and order it is $(1,-1,0,0)$: the other three
entries have squares summing to one at both real places.
In the mixed order write the basis as $1,l,Y,Z$.
By orthogonality $l=1$ on every other row, so
$l^2=1,lY=Y,lZ=Z$. The other three rows have length
six and their sum vanishes at $Y,Z$. Thus the symmetric
trivalent coefficients at $YYY,YYZ,YZZ,ZZZ$ are
$a,c,-a,-c$. The trace of multiplication by $Y^2$
gives $6=4+2(a^2+c^2)$. Again by both embeddings
the pair is $(1,0)$ up to signs and exchange.
Then $Y^2=1+l+Y$, $YZ=-Z$, $Z^2=1+l-Y$.
Modulo $\sqrt5$ this algebra has a quadratic residue
factor, using $l=1,Y=-1,Z^2=3$. That is impossible
since the original algebra has the same reduction
and is maximal at five by \eqref{eq:frindex}, with
residue degrees one or three.

If all four lengths are four, the mixed table is the
Klein group table up to signs. Indeed the sum of the
squares of the entries in each multiplication matrix
is four by the character traces. For a nonunit matrix
this leaves two after removing the unit row and column.
Each remaining entry at both embeddings is bounded
by $\sqrt2$, so is $0,1$ or $-1$. The symmetric tensor
on the three nonunits has exactly two nonzero entries
per slice. If an entry $iij$ occurs with $i\ne j$,
it fills slice $i$ and forces $jjj$ to fill slice $j$,
leaving no way to fill the last slice. Thus just the
six all-distinct entries occur. In particular five
must split in $L$ by the same residue comparison.

We exclude this alternative in the signed order.
Use the second rotation from the signed dimension
orbit on the type of conductor five. Put
$t_i=\sqrt5(y_i-y_i')$ including $i=\lambda$.
We have
\[
       \sum_i t_i=1,\qquad
       \left|\sum_{i\ne\lambda}t_i\right|^2
                       +3|t_\lambda|^2\le1 .
\]
For the sum use the coefficient of the unit in the
relative signed second class, giving
$\sum_i y_i=\phi^2/n$. For the bound use
\eqref{eq:fibodd} on the six-element orbit, or directly
pair the signed minus Fourier vector with the
corresponding vector and the remaining signed minus
difference. The latter entry is $\sqrt{3/5}\,t_\lambda$,
since each sign at five occurs three times.
By \eqref{eq:fib5rot} and the Klein table every $t_i$
is a half-integer. The three conjugates must agree,
so their sum is zero by the bound. This contradicts
the two relations.

\paragraph{The moment at the small mixed entry.}
It remains to exclude $M=4$ with nonconstant triple.
If this occurs in either order, $b=7$ and it occurs
in both by the preceding analysis, since five is
inert at seven. Denote the ordinary numbers by $v_i$
and the signed ones by $\widetilde v_i$. We explain
how to use the last inequality of the rank-four cubic
argument before spherical descent.

Use $P=\gamma(1)$ for a Galois translate of the signed
vacuum with $\gamma\in\Gal(K/F)$, choosing $\gamma^2$
to index the smallest $\widetilde v_i$. This is possible
since squaring permutes the cubic group. Let $J$ act by permutation
as in Lemma~\ref{lem:third}. Form
\[
      a=(1+J)(e_P-e_{\sigma P})/2,\qquad
      a_-=(1-J)(e_P-e_{\sigma P})/2 .
\]
These are unit vectors. They are of quadratic diagonal
type at five, with the compressed local $\sqrt5 S_5$
acting by $-1$ by the proof of Lemma~\ref{lem:fib5mix}.
For the $J$-translates this follows as well since $J$
commutes with the local factor at five
\cite[\S2.3]{R7}. Let $S_*,T_*$ be the products of all
local factors except five.
The squared mass of $S_* a$ at trivial $T_*$ is at least
\[
              \sum_i v_i^2\ge 1/16+
                        \tfrac12(3/4-1/1728)^2 .
\]
Indeed its coordinates on the ordinary minus differences
for the four pairs are $v_i$, up to permutation. To
compute them use $S$ first: the ordinary minus entries
are differences of the ordinary reciprocal codegrees,
as in Theorem~\ref{li:fourier}. Removing the local
compression at five multiplies by $-\sqrt5$, since
both endpoints have the stated local eigenvalue and
the other operators preserve the trivial local twist.
The ordinary minus vectors have trivial twist.

The first two twist moments of $S_* a$ are
$\widetilde v_i$ and a number of modulus
$\sqrt5|y_i-y_i'|$ at the same index $\gamma^2$. For the first
use $S_*T_* S_*=T_*^{-1}S_* T_*^{-1}$ and
$T_*^{\pm1}a=a_-$, then the signed minus entries
of $S$. For the second use the signed plus entries
of $ST^2S$ from \cite[Lemma~7.1]{R7}. There is no
entry between $P$ and a $J$-translate in that formula.
At five the compression for this word is $1/\sqrt5$
by Bruhat. These moment calculations are unchanged on
translating the two indices together over $F$, except
for the common Galois conjugation on the chosen entries.
Since the left side of
\[
     1+\tfrac43\Re z+\tfrac23\Re(z^2)
                       \ge3\mathbf1_{\{z=1\}}
                         \qquad(|z|=1)
\]
is $(1+2\Re z)^2/3$, \eqref{eq:fib5rot} gives
\[
    3\left(\tfrac1{16}+\tfrac12(3/4-1/1728)^2\right)
         \le 1+2\widetilde v_i+2\sqrt{\widetilde v_i/3}.
\]
This fails at $\widetilde v_i=1/1728$ and hence below.
We have proved the lemma.
\end{proof}

\subsection{Returning to the degree-six order}
Use the signed order in this subsection, with $p_i=1/E_i$.
By the cubic just obtained, in increasing order the three
numbers $v_i$ lie in
\[
         (.0519,.0521),\quad(.1836,.1837),\quad(.4310,.4311)
\]
by substitution. Also equality holds in \eqref{eq:frcub}
in both orders.

As before write $t_i=\sqrt5(y_i-y_i')$. For the remaining
mixed row the three nonunit entries are $0,\pm1,\pm1$
in some order, since their squares sum to two in both
embeddings. Thus $|t_\lambda|$ is $1/3$ or one by
\eqref{eq:fib5rot}. The two projection relations in
the proof of Lemma~\ref{lem:frthree} force
$t_\lambda=1/3$. Set
\[
         c=1/(nH)+1/(n'H'),\qquad d=y_\lambda+y_\lambda'.
\]
The two constant moments are $1-c,1-d$ on the signed
orbit, whence $0\le d\le2c$ by Proposition~\ref{li:constant}.
Also $md$ is integral with parity that of $L_{2k+1}$.
Indeed $m\sqrt5 y_\lambda=\phi^{1-2k}
(1+\sum\epsilon_j\lambda(Y_j))$, whose trace is
$m/3=L_{2k+1}$ and whose $\phi$-coefficient is $md$.
We have
\[
  \frac1{6\sqrt5}+\frac d2=y_\lambda
      \le \frac{\phi^2}{nH}\big(1+\sqrt{3(H-1)}\big).
\]
At $k\ge3$ the right side is less than $.033$. At
$k=2$ it is less than $.087$, whereas $d\ge1/33$.
Thus $k=0,1$, giving $(m,c)=(3,1/3),(12,1/6)$.
In both cases $d\le1/3$, using the odd parity of $3d$
in the first case.

\paragraph{A lower bound at each place.}
We have $t_i=v_{\pi i}$ on the three labels, for a
cyclic permutation $\pi$. Indeed equality at conductor
$45$ in the ordinary projection implies that the signed
second transform is the signed reciprocal transform
multiplied by the character value at two
(Corollary~\ref{li:dyadic}). The factor at five is $-1$, and
at nine it is a cube root. Since the two triples have
the same sum, inversion proves the assertion.
At conductor nine alone the projection for $y$ gives
\[
     \left|\sum_i\omega^i(y_i+y_i')\right|\le1/3 .
\]
The sum without phases is $1-d\ge2/3$. Hence
$y_i+y_i'\ge0$ for every $i$. It follows that
\[
   \frac{v_{\pi i}}{2\sqrt5}\le y_i
          \le 2\phi^2\sqrt{p_i/n},\qquad
   p_i\ge \frac{n}{80\phi^4}v_{\pi i}^2,\qquad
   p_i'=p_i+v_i/\sqrt5 .
\]

Put $s=1/n-1/(nH)$ and $s'=1/n'-1/(n'H')$.
From \eqref{eq:frdet}
\[
      T^2=\frac1{(nH)^3\prod_i p_i},\qquad
      r^4=\frac1{(5m^2)^3\prod_i p_i p_i'} .
\]
For the first two increasing $p_i$ take the lower
bounds $.0000177,.000222$ just proved. For the
two increasing $p_i'$ take $.0519/\sqrt5,.1836/\sqrt5$.
For each product put all excess in the last entry.
We obtain the following outward bounds. For $|T'|$
also use the maximum product $(s'/3)^3$.
\[
\begin{array}{c|cc|cc}
  k&s&s'&r& |T'|\\\hline
 0&(.184,.185)&(.482,.483)&<69&(1.83,4.43)\\
 1&(.267,.268)&(.565,.566)&<8&(.765,2.12)
\end{array}
\]

At three the valuation of $G_i$ is $5/3$ by its
norm. We have $v_3(nH)=1$ and
$Nn/(\sigma(Nn))$ reduces to $(nH)/(n'H')$
by the projection to the remaining row. More precisely
the map modulo $H$ from the projected order, extended
to a place by lying over, gives this congruence on the
simultaneous unit $U_\sigma$. The same holds at the
three translates using the conjugate units and their
quotients over $F$. This last ratio reduces to
$\phi^{4k+2}\ne1$ since $\phi$ has order eight modulo
three. Thus $p_i'-p_i$ has the same valuation as $p_i$
at the chosen place. It follows that
$v_3(\beta)=2/3$ and $3\Vert r$.
Every prime of $r$ outside three has valuation divisible
by three since $K/F$ is unramified there and the
valuation of $\beta$ is invariant. As $r$ is odd we
get $r=3$ in both rows.

In the second row $4\mid m$ gives $3\mid a$ by the
congruence on $T^2$ modulo two. No $3\phi^{-a}$ with
$3\mid a$ lies in the displayed interval.
In the first row the interval gives $a=0,1$.
Here $3\mid B$ by \eqref{eq:frcong}, and
\[
         \sqrt6\le |B|\le 4|T|/3
\]
in both embeddings. For the lower bound use
$(\sum\beta_i)^2\ge3\sum_{i<j}\beta_i\beta_j$.
For the upper use the analogous inequality on
the reciprocals, of sum two. At $a=1$, $B/3$ has
first value in $(.81,2.16)$ and second value in
$(-.825,-.81)$ since $T'<0$. The difference is
a multiple of $\sqrt5$, leaving just the candidate
with $\phi$-coefficient one, impossible by the
second interval. At $a=0$ both values are in
$(.81,1.34)$ so $B=3$.

\paragraph{The trivalent coefficients.}
In particular $E$ has odd norm, so $D$ does too and
we are in the positive case by our initial choice.
We have $H=3$ and $\Tr_{K/F}N=27$.
The row $\lambda$ has two entries $\pm1$ and one
zero outside the unit. There is no exterior line
by Section~\ref{sec:fibline}. Orthogonality therefore
makes the two signs opposite. Write $X,Y,Z$ for the
three vertices, ordered so that $d_Y=d_X+1$.
Evaluation on $\lambda$ gives the same trivalent table
as in the rank-four cubic argument, now over $\mathcal O$:
\[
\begin{array}{c|cccccccccc}
 &XXX&XXY&XYY&YYY&XXZ&XYZ&YYZ&XZZ&YZZ&ZZZ\\\hline
 &a&a&a+1&a+1&j&j&j&l&l+1&p .
\end{array}
\]
Here $j\ne0$, as otherwise $d_X$ has degree at most
two over $F$ and hence belongs to $F$. But column orthogonality then gives
$(2/3)d_X^2+1/3=1$, forcing a line.
Summing the squared entries of the four multiplication
matrices gives
\[
  30=10+4(a^2+(a+1)^2)+12j^2
                  +3(l^2+(l+1)^2)+p^2 .
\]
Take the trace from $F$. Each of the parenthesized
terms has trace at least two, with equality only at
$0,-1$ for its parameter, by completing the square
and using the integral lattice. A nonzero square has
trace at least two, with equality only at $\pm1$ for
its root. Moreover $j^2$ of trace greater than two
would already cost too much. Thus $j=1$ by positivity.
For the two remaining parentheses the excess trace
over two is either zero or at least two. This forces
$a=l=0$ and $p=1$. The result is exactly the tensor
product with $\mathcal P_7$, which exists. This proves
Theorem~\ref{thm:fibdegree6}.%

\section{Four moments over Fibonacci}\label{sec:fibquadodd}
\begin{theorem}\label{thm:fibquadodd}
Suppose the ring is ungraded and commutative, contains
a Fibonacci object, and $K$ is quadratic with $N(D)$
odd. Then the ring is $\Fib^{\boxtimes3}$.
\end{theorem}
\begin{proof}
Here $K=F=\Q(\sqrt5)$. We can assume that $f$ is
the only Fibonacci object by Theorem~\ref{thm:fibsquare},
since the $E_8$ factor requires a quartic field.
There is no nontrivial line. Indeed the group order
is odd since it divides $D$. Its orbit through the
unit pair is regular by Section~\ref{sec:fibline}.
Thus the only nontrivial possibility is order three.
The orbit then gives a rank-six subcategory.
Among the commutative cases of Theorem~\ref{thm:sixbase},
the products with $\TY(C_3)$ and $\Rep A_4$ have even
norm, and those with $C_3+3$ and $C_3+6$ have quartic
dimension field.

Use the spherical structure given by
\cite[Theorem~3.2]{R7}. We need no positivity of the
spherical dimensions. The exponent is odd by
Corollary~\ref{li:primeexp} and the
second-indicator class is a forgotten conjugate of the
unit (Proposition~\ref{li:rotation}). Consequently every self-dual
simple has positive second indicator. We address
possible non-self-dual simples below.

Write $Y_0=1,Y_1,Y_2,Y_3$ for the smaller members of
the pairs as in Section~\ref{sec:fibfiveblock}.
Over $f=\phi$, take the four characters, with codegrees
$n H_i$ where $n=2+\phi$. The corresponding conjugates
lie over $\phi'=1-\phi$. Set
\[
    x_i=1/H_i,\qquad T_i=H_i/H_i',\qquad x_i'=T_i x_i.
\]
The $H_i$ are totally positive integral $d$-numbers
in $F$, by the squared norm on the four positions.
Thus $T_i=\phi^{2k_i}$, $k_i\in\Z$. Indeed $\phi$
generates the units modulo sign. One may see minimality
by taking the trace of a unit between $1$ and $\phi$
and using norm $\pm1$. We have
\[
 H_i=\begin{cases}
       m_i\phi^{k_i}& k_i\ \text{even},\\
       m_i\sqrt5\,\phi^{k_i}& k_i\ \text{odd}
      \end{cases}
 \qquad (m_i\in\Z_{>0}\text{ odd}).
\]
The quotients defining $m_i$ are rational and integral
by valuations. Oddness follows from
Corollary~\ref{li:primeexp}.

In the four-position algebra put
$W=\sum_{Y_j=Y_j^*}Y_j$ and let $a$ be the number of
summands. The second class is $(1+f)W$ and inverse
Frobenius at two acts nontrivially on $F$.
Hence $\chi_i(W)=T_i$ since $n/n'=\phi^2$.
Applying the unit coefficient to $1,W,W^2$ and
conjugating yields
\begin{equation}\label{eq:fib4mom}
        \sum x_i/T_i=a,\quad \sum x_i=1,\quad
        \sum x_i T_i=1,\quad \sum x_i T_i^2=a.
\end{equation}
Every row has at least two nonzero positions off the
unit. Otherwise it has only one by the unit equation,
necessarily at a self-dual $Y$ by complex conjugation.
This cannot be the Perron row. Orthogonality to that
row gives $\chi_i(Y)=-1/d_Y$, whence
\[
      0<T_i=1-1/d_Y<1 .
\]
Thus $d_Y\le\phi$. A nonline has dimension at least
$\sqrt2$ and an element $u+v\phi$ of $\Z[\phi]$ between
$\sqrt2$ and $2$ with conjugate of modulus at most
itself is necessarily $\phi$ (use $|v|<4/\sqrt5$).
A self-dual $Y$ of dimension $\phi$ is Fibonacci:
$Y^2=1+Z$ forces $YZ=Y+1$ by reciprocity and the
absence of other lines, hence $Z=Y$. This is excluded.

It follows that $N(H_i)\ge9$, with equality only for
$H_i=3$. In fact with $b$ nonzero positions off the
unit the norm is at least $(1+b)^2$. Average the
squared absolute values at each place over all
extensions to a common cyclotomic field. For every
nonzero entry the two averages have product at least
one by AM--GM and the integral norm. Apply Cauchy--Schwarz
between the two places including the unit. Equality
requires the two lists of averages to coincide since
their initial entries are one.

Set $u_i=x_i+x_i'$ and $r_i=T_i+T_i^{-1}-2$.
The bounds on $m_i$ give
\[
 \begin{array}{c|ccc}
 |k_i|&0&1&2\\\hline
 m_i\ge&3&3&5\\
 u_i\le&2/3&1/3&3/5
 \end{array}
\]
and for $k_i\ne0$ there is also the bound
\[
              u_i\le (a-1)\frac{t_i+1}{(t_i-1)^2},
                  \qquad t_i=\phi^{2|k_i|}.
\]
Indeed $\sum x_i(T_i-1)^2=a-1$, also after conjugation.
We have $\sum u_i=2$ and
\[
        \sum(x_i'-x_i)=\sum r_i(x_i'-x_i)=0
\]
by \eqref{eq:fib4mom}.

If $a=2$, a position with $|k_i|\ge2$ contributes
less than $.23$ to $\sum u_i$. There must be another
nonzero exponent, contributing at most $1/3$.
Even with $2/3$ at both remaining positions this is
impossible. Thus the nonunit summand of $W$ has
dimension at most $\phi^2-1=\phi$, already excluded.

For $a=4$ a position with $|k_i|\ge3$ contributes less
than $.20$. There can be only one such, and none with
$|k_i|=1$. The others have $r_i=0,5$. Thus
$\sum (r_i-5)(x_i'-x_i)$ has precisely one nonzero
term, a contradiction. All $|k_i|\le2$.
But then $1+\sum_{j=1}^3 d_{Y_j}\le\phi^4<7$,
so some exterior vertex has dimension less than two.
This again gives a second Fibonacci object.
\end{proof}
\section{Quadratic dimension with one Fibonacci object}
\label{sec:fibquad}

\begin{theorem}\label{thm:fibquad}
Let the ring be commutative and ungraded, with the
unit as its only invertible basis element and
$[\Q(D):\Q]=2$. If there is a Fibonacci object, the
ring is $\Fib^{\boxtimes3}$.
\end{theorem}

By Theorems~\ref{thm:fibsquare} and~\ref{thm:fibquadodd}
we may assume that the Fibonacci object $f$ is unique
and $N(D)$ even. We use two short character rows in the
signed order, bounding the second by a rotation estimate.
Two further lengths then satisfy an equation with two
reciprocal terms. The script
\rankfile{checks/fibquad.py}{\texttt{fibquad.py}} implements
the finite tests in this section.

\subsection{Four rows in each order}
Write
\[
 F=\Q(\sqrt5)=K,\quad n=2+\phi,\quad
 \alpha=1/n,\qquad \beta=1/n'=\phi^2/n,\qquad u=\phi^2 .
\]
Here and below a prime denotes conjugation in $F$.
Retain the smaller vertices $1,X,Y,Z$ of the Fibonacci
pairs. A rational simple dimension would give an
integral subcategory by Perron equality under
conjugation. Such a subcategory has rank at most
four since it cannot contain both members of a pair.
The integral lists through rank four give no nontrivial
possibility with only the unit invertible. Thus
$d_X,d_Y,d_Z>2$ by the small dimension argument
of Section~\ref{sec:fibquadodd}.
Indeed if a non-self-dual simple $U$ had dimension
$\phi$, then $UU^*=1+p$ for a self-dual simple $p$
of dimension $\phi$. Now $pU$ contains $U$ with a
line left over. This line is the unit, forcing
$p=U^*$, a contradiction.

Choose the signed lift of $f$ with the Fibonacci rule
and use the embedding positive on this lift. The same
pairing holds on the lifts by the dimension vector.
The signed order is commutative since $f$ is central
and each sector of dimension four has a dimension
character. Indeed both dimension character fields
are $F$ by Proposition~\ref{li:fields}. All full codegrees
belong to $F$ and divide $E$ by simultaneous induction.
Consider the four rows over $f=\phi$, in either order.
Their full lengths and the lengths on the four
smaller vertices are denoted by $L_i$ and $H_i$,
respectively. As before,
\[
        L_i=n H_i,\qquad \sum_i1/H_i=1 .
\]
All $H_i$ are algebraic integers by the character
length formula. Relative to $1,X,Y,Z$ we have an
order over $\Z[\phi]$ with unit coefficient pairing
orthonormal against duals. In the ordinary order
its tensor must have both coefficients of $1,\phi$
nonnegative, as these count the two members of each pair.

By the $d$-number property write
\begin{equation}\label{eq:fiL}
 L_i=L(k_i,m_i)=m_i b_{k_i}\phi^{k_i},\qquad
 b_k=\begin{cases}1&k\text{ even},\\ \sqrt5&k\text{ odd}.\end{cases}
\end{equation}
Here $k_i\in\Z$, $m_i$ is a positive integer,
and $5\mid m_i$ at even indices. In fact $L_i/L_i'=u^{k_i}$,
and after division by $b_{k_i}\phi^{k_i}$ the result is
rational, then integral by valuations. We use
\[
 p_i=1/L_i,\quad
 s_i=p_i+p_i'=C_{k_i}/m_i,\quad
 B_i=\sqrt5(p_i'-p_i)=W_{k_i}/m_i .
\]
The integers $C_k,W_k$ are obtained at scale one in
\eqref{eq:fiL}. The masses and the projection estimate give
\begin{equation}\label{eq:fiB}
        \sum s_i=1,\qquad \sum B_i=1,\qquad
                              \sum B_i^2\le1 .
\end{equation}
Indeed use \eqref{eq:fibodd} for the signed order
and the ordinary projection of Theorem~\ref{li:fourier}
at the same odd conductor.

Choose the lifts of the smaller vertices compatibly
with duality. In the signed order write
\[
 W=1+\epsilon_X X+\epsilon_Y Y+\epsilon_Z Z,\qquad
                 Y_i=\beta\,\chi_i(W)/H_i ,
\]
where the signs are second indicators, zero on a
dual pair. They are unchanged on the larger members
by Lemma~\ref{lem:fibsign}. Thus $Y_i$ are the signed
second entries and belong to $F$ by
\cite[Lemma~7.1]{R7}. As in \eqref{eq:fibodd},
\begin{equation}\label{eq:fiV}
   \sum (Y_i-Y_i')^2\le1/5,\qquad
   \sum (Y_i+Y_i')^2\le1 .
\end{equation}
Use the trivial character for the second bound.
These estimates also hold when some lengths are
repeated, taking conjugates by a single extension
of the field automorphism. At odd $m_i$ the row is
isolated at two. By Theorem~\ref{li:transfer} and Corollary~\ref{li:even}
the two orders have the same odd part of their lists,
matching $f$ since its two values are distinct in
residue. At such a signed row $Y_i=p_i'$, since
two is inert in $F$.

\paragraph{The generator.}
Let $a$ be the index at $D$. Then $a>0$.
The restriction $U$ of the translated vacuum acts
by $u^{k_i}$ on these four rows and by $u^{-k_i}$
on their mates in both orders. Its image downstairs
generates. Indeed it has irrational dimension, and
the only possible proper subcategory containing an
irrational dimension is Fibonacci, by the subcategory
results used in Proposition~\ref{prop:shortbase} and
the rank-four list \cite[Table~1]{R4}. In Fibonacci its
form $1+j f$ and total positivity give $j=1$.
Then Lemma~\ref{lem:unitfib} gives the excluded
rank-four product. In particular the other ordinary
indices have absolute value less than $a$. Write $t$
for the largest absolute signed index. We have
\begin{equation}\label{eq:fiU}
          a\ge t,\qquad
  5(u^a+u^{-a}-2)\le N(D)\mid N(E) .
\end{equation}
Use Perron domination upstairs and
\eqref{eq:fiB} at $D$. If $a=t$, the signed and
ordinary lists over $\phi$ coincide. In fact the
Perron eigenvalue occurs twice upstairs, so $U$ does
not generate there. Its constituents generate a
spherical section, since both lifts of one simple
would give the sign line and hence all lifts.
This identifies the two orders by changes of
sign, preserving the Fibonacci lift.

\subsection{Two bounded lengths}
For a row supported on $j$ positions outside the
unit we have $N(H_i)\ge(1+j)^2$ by the two-place
argument of Section~\ref{sec:fibquadodd}. The
only possibilities below nine from \eqref{eq:fiL}
and $H_i,H_i'>1$ are $2,n,n'$. A row supported on
one nonunit in the ordinary order has entry
$-1/d$ there by dimension orthogonality, with
$d>2$. This excludes all three lengths, and hence
also $n,n'$ in the signed order by odd transfer.
At norm nine equality for two nonzero positions
requires $H_i=3$. Thus $H_i=3\phi^{-2}$ could
only occur with one nonunit entry, necessarily
$\pm\phi^{-2}$ on a self-dual position. This is
impossible since $Y_i=p_i'$ requires
$\chi_i(W)=\phi^{-4}$. This excludes $(-1,3)$
in both orders.

\begin{lemma}\label{lem:fi2}
If a signed length $H_i$ equals two, there is
another signed length six or ten.
\end{lemma}
\begin{proof}
Its row is $\lambda=(1,1,0,0)$ after a choice of
lifts. The other three rows take $X$ to $-1$.
First $\lambda(W)=0$. Otherwise $\lambda(W)=2$
exhausts both bounds of \eqref{eq:fiV}, giving $W=1+X$
by inversion. Thus $Y,Z$ are dual and distinct.
In this order $X^2=1$ and $XY=-Y,\ XZ=-Z$
by the four rows. Hence $YZ=1-X+c(Y+Z)$ for
$c\in\Z[\phi]$, using duality. At the spherical
dimension row $Y,Z$ have the same value $y$ and
$X$ has value $-1$. Now $y^2=2+2cy$ is impossible
at the inert prime two.

In the four-position order over $\Z[\phi]$ the
block of $\lambda$ at two has exactly one further
local factor, totally ramified, by Proposition~\ref{li:conductor}. The spherical row
cannot be $\lambda$ since none of its entries
vanishes, and its length is even since $2\mid H_i$
and $L_i\mid E$. Thus it cannot be alone outside the
block. As it is defined over $F$, the other local
factor can therefore have only one geometric row.
Write this row as $(1,-1,2v,2w)$ and its length as $H$.
In fact $Y,Z$ must be self-dual, since the preceding
contradiction for a dual pair used only the row of
length two. Thus $4(v^2+w^2)=H-2$ belongs to $F$,
as does $\epsilon_Y v+\epsilon_Z w$ by the second
entry. Hence every conjugation over $F$ preserves or
interchanges the two signed coordinates. In either case
the conjugate row reduces to $\lambda$ at our fixed
place. It is therefore the same row. This proves that
the row is defined over $F$, so $v,w\in\Z[\phi]$ by
the common reduction and inertness.

By Theorem~\ref{li:transfer} and Corollary~\ref{li:even} the contribution of
the other row to the second entry is
$\beta(1/2+1/H')$. Consequently
\[
        2+2(\epsilon_Y v+\epsilon_Z w)=H/2+H/H',
             \qquad H=2+4(v^2+w^2).
\]
Taking traces and using $\Tr(H/H')\ge2$ gives
\[
        \Tr(v^2-\epsilon_Y v+w^2-\epsilon_Z w)\le0 .
\]
For $x\in\Z[\phi]$, $\Tr(x^2-x)$ is nonnegative,
with equality only at zero and one, by completing
the square at both places. Thus $v,w$ are zero or
their respective signs. They cannot both vanish
by orthogonality of $(1,-1,0,0)$ to the two
remaining rows. This gives the assertion.
\end{proof}

\begin{lemma}\label{lem:fi2bounded}
If there is no signed length two, the two largest
values of $\min(p_i,p_i')$ in that order are at least
$1/80$ and $1/10000$, respectively.
\end{lemma}
\begin{proof}
The sum of the four minima is at least
$(1-2/\sqrt5)/2$ by \eqref{eq:fiB}. Take the
largest at position one. There are $70$ possible
labels $(k_1,m_1)$ with minimum at least $1/80$,
using $3B_1^2+(1-B_1)^2\le3$ and the preceding
exclusions. Suppose the other three minima are
less than $\eta=10^{-4}$. Put
\[
      P=\alpha-p_1-3\eta,\qquad Q=\beta-p_1'-3\eta .
\]
Both are positive in all $70$ cases. If $j$ of the
three have $p_i>p_i'$, then $j=1$ or $2$ and
\[
             B_1^2+5(P^2/j+Q^2/(3-j))\le1 .
\]
Indeed sum the positive and negative parts of
$p_i-p_i'$ separately and apply Cauchy--Schwarz.
This leaves just $H_1=3,\ j=1$.

Write the first row as $(1,r)$ and the lone row
with $p_i>p_i'$ as $(1,s)$. We have $\chi_1(W)=1$
by odd transfer. In particular the three signs
have scalar product zero with $r$. Also
$x=1/H_i\ge2/3-2\eta/\alpha>.6659$.
Orthogonality gives
\[
            s=-r/2+v,\qquad \|v\|^2=H_i-3/2.
\]
Now $Y_i\ge\beta x(1-\sqrt{3(H_i-3/2)})>.44$,
while $|Y_i'|\le2\alpha\sqrt{\eta/\beta}<.007$
by the length at the other place. This contradicts
\eqref{eq:fiV}, as $(Y_1-Y_1')^2=1/45$.
\end{proof}

\subsection{The two remaining reciprocals}
Take the two labels in Lemma~\ref{lem:fi2} or
Lemma~\ref{lem:fi2bounded} as $I,J$. In the latter
case impose one more necessary test. Put
$\epsilon=\min(p_J,p_J')$ and
\[
 R=\alpha-p_I-p_J,\qquad
 C=1-B_I^2-B_J^2 .
\]
Then $R,R'>0$ and for some $0\le j\le2$ we have
\[
 5\left(\frac{(R-2\epsilon)_+^2}{j}
        +\frac{(R'-2\epsilon)_+^2}{2-j}\right)\le C,
\]
again by separating signs. A zero denominator requires
zero numerator. This gives $338$ pairs in all,
including the two from Lemma~\ref{lem:fi2}. In particular
$M=5m_I m_J\le3150$.

\begin{lemma}\label{lem:fibrecip}
Let $L,L_*$ be the two remaining full lengths, with
indices $i\ge j$. Then $|i|,|j|\le100$ or
\begin{equation}\label{eq:fiblarge}
 \begin{split}
       L&=R^{-1}(1+u^\ell),\qquad
       L_*=R^{-1}(1+u^{-\ell}),\\
       i&=k_0+\ell,\qquad j=k_0-\ell,\qquad
       R/R'=u^{-k_0}
 \end{split}
\end{equation}
with $\ell\ge7$ and $|k_0|\le26$.
\end{lemma}
\begin{proof}
We have $A=MR\in\Z[\phi]$, so $1/M\le A,A'\le M$.
Set $d=i-j$, $e=i+j$ and
\[
       \mu=L/L_*=RL-1=\lambda\phi^d .
\]
Then $\mu'=\lambda\phi^{-d}$ by the two indices.
Since $\mu^{-1}=RL_*-1$, both $M\lambda$ and
$M/\lambda$ are algebraic integers. But
$\lambda'=(-1)^d\lambda$, so $1/M\le\lambda\le M$.
Consequently
\[
  \gamma=\frac R{R'}\phi^e
      =\frac{\lambda+\phi^{-d}}{1+\lambda\phi^{-d}}
         \ \in[1/M,M],\qquad
      \phi^{|e|}\le M^3 .
\]
If $\lambda\ne\gamma$, take the norm of the nonzero
integer $M A'(\lambda-\gamma)$. Since
$|\gamma'|=1/\gamma$, this gives
\[
  \frac1{2M^5}\le\frac1{2M^3N(A)}
   \le|\lambda-\gamma|\le M^2\phi^{-d}.
\]
Thus $\phi^d\le2M^7$, giving the asserted bound.
Otherwise $\lambda=1$ and $d$ is even. Use
$\ell=d/2,\ k_0=e/2$ to obtain \eqref{eq:fiblarge},
retaining $\ell<7$ in the bounded case.
\end{proof}

\subsection{A uniform bound in the variable families}
In \eqref{eq:fiblarge} put $s=R+R'$, $b=\sqrt5(R'-R)$,
$T_r=u^r+u^{-r}$ and $c=1/(nR)$. The last two squares
in \eqref{eq:fiB} sum to
\[
       (5s^2+b^2)/2-10s^2/(T_\ell+2).
\]
Requiring the value at $\ell=7$ to be at most $C$
leaves the following twelve pairs of relative lengths.
\[
\begin{array}{c|l|c}
 H_I&H_J&k_0\\\hline
 2n'&2n&1\\
 2&6,\ 10&1\\
 3&3,\ 4,\ 5,\ 6,\ 7&1\\
 3&6u,\ 12n'\phi^6&0\\
 4&4&1\\
 2n&2n&0
\end{array}
\]
When $H_I,H_J$ differ, all four lengths are distinct.
The four rows over $\phi$ are then defined over $F$
and real. Their determinant squared is the product
of the four relative lengths. But the last two
multiply to $c^2(\phi^\ell+\phi^{-\ell})^2$, so
$H_I H_J$ must be a square in $F$. This leaves just
$(2n',2n)$ and $(2,10)$ among the unequal pairs.
For $(2,10)$ we have $c=5/2$. Since the largest norm
must occur at $E$, we get $10\mid E/n=(5/2)(1+u^{\pm\ell})$.
This is impossible since $u$ has order three modulo
two and $u^3\equiv1\bmod4$.

For the four remaining pairs we give a denominator
$q$ to be used below.
\[
\begin{array}{cc|ccc}
 H_I&H_J&c&q&k_0\\\hline
 2n'&2n&2&\sqrt5&1\\
 4&4&2&2&1\\
 3&3&3&1&1\\
 2n&2n&n'&2&0
\end{array}
\]
We have
\[
      t=\ell+k_0,\qquad N(E)=N(nc)(T_\ell+2).
\]
Indeed the norms of the last two lengths exceed
both earlier norms for $\ell\ge7$. If $a\ge t+2$,
then $5(T_a-2)>N(E)$ in each line. If $a=t+1$,
$N(E)/N(D)$ is an integer with odd valuation at
five by \eqref{eq:fiL}, whereas $25(T_a-2)>N(E)$.
Both comparisons follow directly from $u>2.61$
and $u^\ell>800$. Thus $a=t$ by \eqref{eq:fiU}.
We may identify the two orders up to signs.

Let $d,e$ be the parts off the unit of the two
ordinary rows of lengths $c(1+u^\ell)$ and
$c(1+u^{-\ell})$, respectively, with $d$ the
dimension row. Both are defined over $F$ by
uniqueness of their lengths. By orthogonality,
\begin{equation}\label{eq:fibplane}
 d=h+\phi^\ell v,\qquad e=h-\phi^{-\ell}v,
 \quad h\cdot h=c-1,\quad v\cdot v=c,\quad h\cdot v=0 .
\end{equation}
Writing $r_I,r_J$ for the other two rows off the unit,
the unit column gives
$h=-c(r_I/H_I+r_J/H_J)$. Hence $P=qh$ is integral,
including for coincident lengths, since $qc/H_I$
and $qc/H_J$ are integral. So is $Z=qv$. Each
coordinate of $v$ is positive by $d_j>2$ and
$c\le3$.

Choose a coordinate with $P_j\ne0$ and take
$x=d_j$ or $e_j$ according to the spherical row.
By \cite{BSP}, $x$ divides $E=nc(1+u^{\pm\ell})$.
Squaring $P_j\equiv\mp\phi^{\pm\ell}Z_j\bmod x$
gives
\[
       x\mid nc(P_j^2+Z_j^2).
\]
Both places have $P_j^2+Z_j^2\le q^2 c\le20$ by
orthogonality in \eqref{eq:fibplane}. Therefore
\[
    \phi^\ell/25-75\le|N(qx)|\le5\cdot45\cdot20^2 .
\]
For the lower bound expand the norm. Both factors
of the coefficient of $\phi^\ell$ are nonzero
integers of $F$ with both absolute values below
five, hence above $1/5$. This proves $\ell\le45$.
Enumerating the integral vectors $P,Z$ in
\eqref{eq:fibplane} gives respectively $2,4,6,4$
choices with $Z$ sorted. For $7\le\ell\le45$ none
has integral rows $d,e$, $d_j>2$ for all $j$,
and nonzero entries dividing the corresponding
$E$ on at least one of the two rows.

\subsection{Reconstructing the finite part}
To prove Theorem~\ref{thm:fibquad} it remains to consider
$|i|,|j|\le100$. Apart from the variable families treated
above, the two reciprocal equations give $146$ unordered
signed lists by the exact calculation in
Section~\ref{sec:checks}. Require that the largest
norm $N(E)$ be even and divisible by every norm,
with at least two even lengths, and $N(E)\ge80$
since the ordinary dimension is even and
$H=2$ is unavailable there. With distinct lengths
require the determinant square as above. Also use
\[
          \sum_i u^{h k_i}/H_i\in\Z[\phi]
                 \qquad (h=-2,-1,2,3).
\]
These are the unit coefficients of powers of the
integral unit $U$ in the order at $f=\phi$.
There remain $35$ lists, all with
$N(E)<5(T_{20}-2)$.

For each list take $t\le a<20$, using
\eqref{eq:fiU}. If $a=t$ take the same list in
the ordinary order. Otherwise the other three
indices have absolute value less than $a$,
and the four norms divide $N(E)$. Use the masses,
square bound, unit coefficients and odd transfer.
Require also that the three dimensions off the unit
lie in $\Z[\phi]$, exceed two, strictly dominate
the absolute values of their conjugates, and have
sum of squares $D/n-1$. To see strictness, if
$|d'_X|=d_X$, the constituents of $XX^*$ must all
have $d'_Y=d_Y$ by equality in the Perron bound for
the sum. They would be integral, hence trivial here,
forcing $X$ invertible. This gives just seven
possibilities, displayed with $D$ first, and $39$
dimension triples in all up to permutation.
\[
\begin{array}{c|ccc}
 (5,12)&(-1,4)&(1,4)&(1,12)\\
 (5,12)&(-1,4)&(1,6)&(1,6)\\
 (5,24)&(-1,8)&(1,3)&(1,3)\\
 (6,50)&(-4,50)&(0,10)&(2,10)\\
 (6,60)&(-3,12)&(1,3)&(2,15)\\
 (7,36)&(-5,36)&(1,4)&(1,4)\\
 (7,60)&(-3,10)&(1,4)&(3,6)
\end{array}
\]

For every other row of unique length enumerate
the three entries in $\Z[\phi]$ by the same
sum-of-squares condition, requiring orthogonality.
At a repeated length $H$ denote the two rows
off the unit by $r,s$. The sum $b=r+s$ and the
matrix $A=(r-s)(r-s)^t$ are already determined.
Indeed if the known rows are $z_i$ of lengths
$H_i$ then
\[
 b=-H\sum_i z_i/H_i,\qquad
 A=2H\left((\delta_{a,b^*})_{a,b}
      -\sum_i z_i z_i^t/H_i\right)-bb^t .
\]
Here test every duality compatible with the known
rows. Thus the contribution of the two rows to
the unit coefficient of a product of three smaller
vertices indexed by $j,k,l$ is
\[
       (b_j b_k b_l+b_j A_{kl}+b_k A_{jl}+b_l A_{jk})/(4H).
\]
This works also for nonreal rows. The only
integral tensor arises on the last line with
\[
        (d_X,d_Y,d_Z)=(1+4\phi,5+8\phi,7+12\phi).
\]
But its entry on $Y^3$ is $-2+4\phi$, giving
multiplicity $-2$ in the original basis. This
finishes the exclusion.\hfill$\square$%

\section{Duality over Fibonacci in degree four}
\label{sec:fibdual}
\begin{theorem}\label{thm:fibdual}
Suppose $K$ is quartic, the ring is commutative
and ungraded, contains a Fibonacci object $f$ and
has only the unit invertible. Then all simples
are self-dual.
\end{theorem}
We argue by contradiction. As in
Section~\ref{sec:fibquad}, work over the Fibonacci
ring with its positive generator and put
\[
 F=\Q(\phi),\qquad \mathcal O=\Z[\phi],\quad
 n=2+\phi,\quad \alpha=1/n,\quad \beta=1-\alpha .
\]
Use a prime for conjugation in $F$ and $\tau$
for the nonidentity element of $\Gal(K/F)$.
The smaller vertices are $1,X,Y,Y^*$ with
$X=X^*$ and $Y\ne Y^*$. Both orders are
commutative. Indeed the Fibonacci lift is central
and the dimension character in either sector of
size four precludes a matrix block. In each order
the four dimension translates give real rows.
Over $\phi$ the remaining two rows must be a
nonreal pair, by duality on the idempotents.

\subsection{A coordinate on the real pair}
In the signed order take $X$ with positive second
indicator and dual lifts of $Y,Y^*$. On $1,X,Y,Y^*$
write the nonreal rows as
\[
     (1,u,v,\bar v),\qquad(1,u,\bar v,v),\qquad
             s=v+\bar v,\quad u,s\in\mathcal O .
\]
Indeed conjugation over $F$ permutes the two rows
by stability of the dimension pair. Orthogonality
gives
\[
     L=2+2u^2+s^2,\quad h=L-2,\quad
        (v-\bar v)^2=-L,\quad
        v\bar v=(1+u^2+s^2)/2 .
\]
Here $L$ is their common relative length, so $nL$
is the full codegree. In particular $L$ is a totally
positive $d$-number and $s\equiv1+u\bmod2$.
Write $(1,x,y,y)$ for the signed dimension row and
$N=E/n$ for its relative length. Then
\[
      ux+sy=-1,\quad
    1/N+1/\tau N=h/L,\quad N/L\text{ integral}.
\]
The last assertion follows by induction and these
relations also show $L,L'>2$. If one of $u,s$
vanishes the other is a unit.

Put $t=-s x+2u y$. There is a $z\in\mathcal O$
such that
\begin{equation}\label{eq:fibdualt}
 \begin{gathered}
   x=(-2u-st)/h,\qquad  y=(-s+ut)/h,\qquad
   t^2=L+Lzt,\qquad N=(L+t^2)/h,\\
   \frac{N\tau N}{L^2}=\frac{4+Lz^2}{h^2}\in\mathcal O .
 \end{gathered}
\end{equation}
Indeed the simultaneous unit $U_\tau$ acts by one
on the nonreal rows. In the four-vertex order
its unit coefficient is one, by summing the
reciprocal lengths after translation. Hence
$U_\tau-1=z(-s X+u(Y+Y^*))$ with integral $z$,
since $(u,s)$ is the unit ideal. The value on
dimension is $N/\tau N-1=zt$. Now solve for
$x,y$ and use $N=1+x^2+2y^2$ and the reciprocal
mass. In particular $t$ generates $K$ over $F$
and its other root is $\tau t$.

\subsection{Bounding the nonreal length}
Use the following two pairs of masses
\[
 a=1-2/L,\qquad b=1-2(1+u)/L,\qquad
 P=\alpha a,\quad B=\beta b .
\]
Over $\phi$, $P,B$ are the sums on the dimension
pair of the reciprocal codegrees and second entries,
respectively. Indeed the second class there is
$(1+\phi)(1+X)$. Over $\phi'$ we have $P',B'$.
By \eqref{eq:fibodd} and the two constant moments
(Proposition~\ref{li:constant}),
\begin{equation}\label{eq:fibdualB}
 0\le\sqrt5(P'-P),\sqrt5(B-B')\le1,\qquad
  |2(P+P')-1|\le B+B'\le1 .
\end{equation}
For example the two contributions at five to
the squared reciprocal bound are $(P-P')^2$
and $(-1/\sqrt5-P+P')^2$. These estimates do
not require that the signed lengths be distinct.
In particular $L'\le\phi^2 L$. At odd $L$ we have
$1+u=L/L'$ by the isolated second entry
(Theorem~\ref{li:transfer} and Corollary~\ref{li:even}). Here the block sum
and its conjugate use just $F$, where two is inert.

Let $w=\sqrt L\,|z|$. We claim
\begin{equation}\label{eq:fibdualcost}
       (P+|B|)w-2\beta |s|/\sqrt L
                         \le .517\sqrt{4+w^2},
\end{equation}
and the analogous inequality at the other place.
For the two differences $p_*,y_*$ on the dimension
pair the bounds of \eqref{eq:fibsquarebound} give
$|p_*|+|y_*|\le\max\{2/\sqrt{15},
1/\sqrt8+1/\sqrt{40}\}<.517$. Indeed average over
the two characters nontrivial on $\Gal(K/F)$.
For cyclic fields take the modulus with the
relative phase $i$. By \eqref{eq:fibdualt},
$|p_*|/P=w/\sqrt{4+w^2}$. The weighted second
square on the pair is
\[
 \sum \frac{y_i^2}{p_i}=\frac{\beta^2}{\alpha}
            \left(2-\frac{2(1+u)^2}{L}\right)
\]
by the norm of $1+X$. Subtracting the contribution
of the mean gives
\[
     |y_* - B p_*/P|=\frac{2\beta |s|}{\sqrt L\sqrt{4+w^2}},
\]
since $a(2-2(1+u)^2/L)-b^2=s^2/L$.
This proves \eqref{eq:fibdualcost}.

We deduce $L<2000$. Otherwise $a\ge.999,\ b>.967$
using $|u|\le\sqrt{(L-2)/2}$, and
$b'\ge1-\phi^2(1-b)>.913$ by \eqref{eq:fibdualB}.
It follows that $L'>3.44$ by
$|u'|\le\sqrt{(L'-2)/2}$. Now $P+|B|>.973$,
$P'+|B'|>.555$, so \eqref{eq:fibdualcost} gives
$w<4$. The last integrality of \eqref{eq:fibdualt}
excludes $z=0$ since $\operatorname{Nm}(h)>4$.
Thus $\sqrt{L'}|z'|\ge\sqrt{LL'}/w>20.7$, contrary
to the same inequality at the other place.

\subsection{The two axes and the last norm calculation}
The length, parity, unit and odd conditions above and
\eqref{eq:fibdualB} give $258$ triples $(L,u,s)$ up to
sign of $s$ by \rankfile{checks/fibdual.py}{\texttt{fibdual.py}}. The triples with $us=0$ are
$(3,0,1),(4,1,0),(4,-1,0)$.

At $L=3$ dyadic transfer gives the same two lengths
in the ordinary order since $D$ has even norm.
Indeed odd norm is already excluded here by
Theorem~\ref{thm:oddquartic}. The ordinary $u,s$
would have $2u^2+s^2=1$, forcing $u=0,s=\pm1$,
hence an exterior dimension one.
At $(4,1,0)$ we have $P+P'=1/2,\ B+B'=0$.
By \eqref{eq:gcdmoment}, the ordinary dimension
orbit also has reciprocal mass $1/2$. Write $L_o$
for the ordinary nonreal length. Then
\[
       \alpha/L_o+\beta/L_o'=1/4,\qquad
         0\le\beta/L_o'-\alpha/L_o\le1/(2\sqrt5)
\]
using the ordinary version of the conductor-five
bound (Theorem~\ref{li:fourier}). Thus $L_o<21$.
Substituting $L_o=m b_k\phi^k$ as in
\eqref{eq:fiL}, $-1\le k\le6$, gives $4$ or
$8+8\phi$. At four, $2u^2+s^2=2$
forces $s=0,u=\pm1$ by the norm, giving an
exterior dimension one. At $8+8\phi$ the norm of
$h$ is twenty so neither $u$ nor $s$ can vanish.
The trace of $2u^2+s^2$ is $20$ and
$2(u')^2+(s')^2<1.06$. Testing
$\Tr(u^2)\le10,\Tr(s^2)\le20$ gives no
pair of nonzero elements. Finally $(4,-1,0)$ has $z\ne0$ since
$t^2=4$ does not generate $K$.

For $us\ne0$ we have $\operatorname{Nm}(h)\ge9$
by Cauchy--Schwarz, again excluding zero for $z$.
Apart from the following single triple the bounds
\eqref{eq:fibdualcost} give fewer than twenty tests
of the integrality in \eqref{eq:fibdualt} in all,
none successful. The exception is
\[
       L=112+176\phi,\qquad u=3+6\phi,\qquad s=2+4\phi .
\]
Use \cite{BSP} on the signed dimensions $x,y$,
which divide $nN$. Since
\[
     s^2 N=s^2+2+4ux+hx^2,\qquad
     u^2 N=u^2+1+2sy+hy^2,
\]
we have $x\mid n(s^2+2)$ and $y\mid n(u^2+1)$.
Write $A=x\tau x$ and $C=y\tau y$. By orthogonality
$A+2C=-1$. Hence
\[
  \operatorname{Nm}(A)\mid672400,\qquad
  \operatorname{Nm}(C)\mid1488400,\qquad
  \Tr(A)=4\operatorname{Nm}(C)-\operatorname{Nm}(A)-1 .
\]
Here the norm and trace are from $F$. The $45$
possible elements $A$ give no integral $z$ in
\[
       h^2 A=4u^2-Ls^2+2usLz .
\]
This finishes the proof.\hfill$\square$%

\section{Two equal lengths over Fibonacci}\label{sec:fibequal}
Keep the hypotheses of Theorem~\ref{thm:fibdual}
and suppose in addition that $N_K(D)$ is even.
In particular the Fibonacci object is unique by
Theorem~\ref{thm:fibsquare}. Work over $\phi$ with
the same $F,n,\alpha,\beta,\tau$ as before.
By a residual row we mean a row outside the dimension
orbit, in the indicated order. In each order there
are two residual rows over $\phi$.

\begin{theorem}\label{thm:fibequal}
The two residual rows of the signed order over
$\phi$ have distinct lengths.
\end{theorem}
The parity assumption matters here. For example
$\Fib\boxtimes\mathcal H_1$ has repeated relative
length three in a positive conjugate.

\subsection{A comparison of the two dimension pairs}
Here is a form of descent that uses just the image
of the signed order under its dimension character.
Write $x$ for the triple of signed dimensions on the
smaller exterior vertices. Put
\[
  \lambda=D/\tau D,\quad a_o=n/D+n/\tau D,\qquad
                    N=E/n,\quad a=1/N+1/\tau N .
\]
Both $a$ and $a_o$ lie strictly between zero and one
at the two real places.

\begin{lemma}\label{lem:fibcompare}
Suppose that the image of the signed order is
$\mathcal O+\mathcal O e$, where $e\tau e=-1$, and
$N=J(1+e^2)$ with $J=2,n,n'$ or $3$. At $J=3$
suppose also $a_o=1/3$. Then one of the conjugates
of the signed dimension character gives the ordinary
dimensions up to signs.
\end{lemma}
\begin{proof}
For every $\gamma\in\Gal(K/\Q)$ the restriction of
the induction label of the ordinary row at $\gamma D$
has signed dimension $E/\gamma D$. In particular
$E/D$ belongs to the displayed order. The functional
\[
            b\longmapsto \Tr_{K/F}(b/(1+e^2))
\]
takes $1,e$ to $1,0$. Thus $J a_o$ is integral.
It is a unit. For $J=2$ the only totally positive
integer strictly below $J$ at both places is one.
For $J=n$ the possibilities are $1,\phi^2$, with
their conjugates for $J=n'$, by testing traces two
through four. The assertion at three is immediate.

Choose a place of $K$ where $|e|$ is maximal and
choose $\gamma$ so that $\gamma D$ there is the
Perron dimension. Put $\lambda_\gamma=\gamma(\lambda)$.
Since $\tau$ commutes with $\gamma$,
\[
       \frac{1+e^2}{1+\lambda_\gamma}=1+b e,\qquad
                               b\in\mathcal O .
\]
Indeed the left side is $E/\gamma D$ divided by
\[
 nJ\,\gamma(a_o/n)
 =\frac{n}{\gamma n}\frac{J}{\gamma J}\,\gamma(Ja_o),
\]
a unit in $F$ since $n/n'=\phi^2$. The same trace
functional gives constant coefficient one.
In the chosen embedding Perron domination for
$U_\tau$ gives $\lambda_\gamma\ge E/\tau E=e^2$.
If strict then $0<|b|<1/|e|$.
At either extension of the other place of $F$,
positivity of $1+be$ and its $\tau$-conjugate
gives $|b'|<\max(|e'|,1/|e'|)\le|e|$.
This contradicts integrality of the norm of $b$.

Finally $U_\tau$ generates downstairs. Otherwise
its irrational dimension belongs to a proper
subcategory. By the subcategory reductions in the
proof of Theorem~\ref{thm:highfinite} the only one
here is Fibonacci. Indeed the other ungraded
possibilities without lines are excluded by
degree, parity or noncommutativity. In Fibonacci a
totally positive unit $1+j f$ of dimension greater
than one must have $j=1$. But $D/\tau D$ cannot
equal $\phi^2$, by applying $\tau$. Therefore equality
in Perron domination gives the assertion. Equivalently
$U_\tau$ does not generate upstairs by Perron
simplicity. Its constituents generate a section
since two lifts of one object would give the sign
line. The dimension eigenvalue of the chosen signed
row is Perron's on this section.
\end{proof}

\subsection{The orthogonal complement}
Assume the two relative lengths coincide, say at $L$.
The two residual rows are permuted over $F$, hence
$L\in\mathcal O$. Write them as $(1,r_1),(1,r_2)$
and put
\[
 u=r_1+r_2,\qquad v=r_1-r_2,\qquad
 h=L-2,\qquad S=\sum u_i.
\]
Select the lifts of the three smaller vertices to
have positive second indicator. Orthogonality gives
\begin{equation}\label{eq:fibeqgram}
 u^2=2h,\qquad v^2=2L,\qquad u\cdot v=0,\qquad
 u\cdot x=-2,\qquad v\cdot x=0 ,
\end{equation}
where squares on vectors are scalar squares.
We have $u_i,v_i v_j\in\mathcal O$, with
$v_i^2\equiv u_i^2\bmod4$ and
$v_iv_j\equiv u_iu_j\bmod2$. Indeed these congruences
are the integrality of the products of entries in
the two rows, taking their invariant combinations.
Also $S$ is even by $u^2=2h$ modulo two. We have
\[
       a=h/L,\qquad P=\alpha a,\qquad
                    B=\beta(1-(2+S)/L).
\]
These are again the mass on the relative dimension
pair, its full reciprocal mass and its full second
entry sum. Thus \eqref{eq:fibdualB} holds and
$2<L'\le\phi^2 L$. At odd $L$ each residual row
is isolated at two. Consequently $2+S=2L/L'$
and $\sum v_i=0$ by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.

Take a primitive vector $V\in\mathcal O^3$
perpendicular to $u,v$, unique up to units. It exists
since $v v^t$ is defined over $F$ and $\mathcal O$ is
norm Euclidean, as seen by rounding each coefficient
in $1,\phi$. Put
\[
                R=V^2,\qquad c=R/a,\qquad w=V\cdot x .
\]
There is a $z\in\mathcal O$ satisfying
\begin{equation}\label{eq:fibeqz}
 \begin{gathered}
  x=-u/h+Vw/R,\qquad w^2=c+czw,\qquad
           N=(2+zw)/a,\\
  T=cz^2,\qquad
  H=N\tau N/L^2=(4+T)/h^2\in\mathcal O,\qquad
                   K=F(\sqrt{c(4+T)}) .
 \end{gathered}
\end{equation}
As in \eqref{eq:fibdualt}, $U_\tau-1$ vanishes on
the residual rows and has zero relative unit
coefficient, so equals $zV$ in exterior coordinates.
Its signed dimension is $zw=N/\tau N-1$.
Use $N=1+x^2$ for the formulas. The element $w$
generates over $F$ since the dimension row does,
and $N/L$ is integral by induction. In particular
$H$ is a totally positive integral $d$-number.

\subsection{Bounding the common length}
Up to simultaneous change of signs the differences
of the two reciprocal entries and of the two second
entries are
\begin{equation}\label{eq:fibeqdelta}
  \Delta p=\frac{Pcz}{\sqrt{c(4+T)}},\qquad
  \Delta y=\frac{Bcz-2\beta\sum V_i}{\sqrt{c(4+T)}} .
\end{equation}
This follows from \eqref{eq:fibeqz} and the second
entry $\beta(1+\sum x_i)/N$. The sum of their
absolute values is at most $.517$ as in
\eqref{eq:fibdualcost}. Project the all-ones vector
perpendicularly to $u$ to obtain, at both places,
\begin{equation}\label{eq:fibeqcap}
  (P+|B|)\sqrt T
   \le .517\sqrt{4+T}+2\beta\sqrt{a(3-S^2/(2h))}.
\end{equation}
In particular $L<5000$. Otherwise $P>.276$ and
$B/\beta>.964$ by $S^2\le6h$. Therefore
$P'\ge P$ and $B'/\alpha>.905$ by \eqref{eq:fibdualB}.
This gives $h'>1$, $P+|B|>.97$, $P'+|B'|>.526$.
Testing $\sqrt T=8$ and $\sqrt{T'}=150$ in
\eqref{eq:fibeqcap} gives strict upper bounds at
these values, since the difference between the first
two terms increases. This contradicts
\[
                 (hh')^2\le(4+T)(4+T') .
\]

The calculation in \rankfile{checks/fibequal.py}{\texttt{fibequal.py}} leaves
$77$ pairs $(L,S)$, $134$ triples $u$ up to permutation
and $133$ choices of $(L,u,FV)$ after the Gram and
parity conditions and nonvanishing of the three
dimensions. We give the parameter tests below. They
are included in the \rankfile{checks/fibequal.py}{same calculation}.

\paragraph{Disjoint supports.}
In eighteen cases $u_i V_i=0$ for every $i$.
They have $u=(0,0,2l)$, so $x_3=-1/l$. Integrality
excludes six. For the others $l$ is one of
$\pm1,\phi,\phi'$, and up to interchanging the
first two entries
\[
        x=(e,\pm e/l,-1/l),\qquad J=1+l^{-2},
                  \qquad N=J(1+e^2).
\]
Indeed the quotient of the two nonzero coordinates
of $V$ gives the stated ratio, and $e\tau e=-1$
by orthogonality. The signed dimension order is
$\mathcal O+\mathcal O e$ by the relative trace
and norm of $e$. Lemma~\ref{lem:fibcompare} now
gives an exterior invertible or a second Fibonacci
object, both impossible. For the latter implication
use the self-dual dimension $\phi$ argument of
Section~\ref{sec:fibquadodd}.

\subsection{The norm calculation}
Use $\mathcal N$ for the norm from $F$. Define
\[
 C_i=u_i^2/h+L V_i^2/R=L-(u_i^2+v_i^2)/2,\qquad
 X_i=x_i\,\tau x_i=A_i+B_i z .
\]
In particular $C_i$ is integral, and
\begin{equation}\label{eq:fibeqnorm}
 \begin{gathered}
 h^2 A_i=2u_i^2-hC_i,\qquad h^2 B_i=-L u_i V_i,\\
 \mathcal N(X_i)\mid
       5\gcd(\mathcal N(L),\mathcal N(R))\mathcal N(C_i)^2 .
 \end{gathered}
\end{equation}
To see the divisibility apply \cite{BSP} in the
spherical conjugates, giving $x_i\mid nN$.
Use the identity
\[
      hV_i^2 N=R(C_i+2u_i x_i+h x_i^2)
\]
both as written and multiplied by $L/R$, since
$hL V_i^2/R=hC_i-u_i^2$ is integral. Hence
$x_i\mid nR C_i,nL C_i$. Take relative traces of
the quotients. Multiplying by $u_i$ and using
$u_i\Tr_{K/F}(x_i)=-hX_i-C_i$ gives
$X_i\mid nR C_i^2,nL C_i^2$ in $F$, as required.

In $104$ cases two varying forms are independent.
Write them as $X=A+Bz,\ Y=C+Dz$ and put
$W=DX/(AD-BC)$, so $W-1=BY/(AD-BC)$. The norms
of $W,W-1$ now have finite lists by
\eqref{eq:fibeqnorm}. They determine the trace of
$W$, hence at most two $z$ for each choice.
In another six cases \eqref{eq:fibeqcap} bounds
$z$ at both places.

In the last five cases $L=3,8\phi^2,16\phi^2$.
Take a varying form $X=A+Bz$ and fix
$k=\mathcal N(X)$. Express $H$ of \eqref{eq:fibeqz}
as a quadratic in $X$, clearing denominators to
write $mH=P_2(X)$, with $P_2\in\mathcal O[t]$.
The resultant
\[
       \mathcal R_k=\operatorname{Res}_t
          \big(P_2(t),t^2 P_2'(k/t)\big)
\]
uses conjugation of the coefficients for the prime.
It is nonzero in each test. Since $H$ divides
$H'$ it divides $\mathcal R_k$ by evaluation at
$X$. Thus $\mathcal N(H)\le|\mathcal N(\mathcal R_k)|$
gives a bound at both places by \eqref{eq:fibeqz}.

\paragraph{The last two rows of the calculation.}
Test \eqref{eq:fibeqz}, the integrality and
divisibility of the dimension entries, integrality
of the relative tensor and the joint bound
\eqref{eq:fibsquarebound} for the two Fourier
transforms from \eqref{eq:fibeqdelta}. Only
\[
\begin{array}{c|r|r|c}
 L&u&V&z\\\hline
 3&(0,-1,1)&(1,1,1)&2\\
 8&(-2,2,2)&(2,1,1)&2
\end{array}
\]
remain. In the second row $K=F(\sqrt2)$ and
$|\Delta p|=\alpha/\sqrt2$, $|\Delta p'|=\beta/\sqrt2$.
The two transforms therefore attain both bounds,
$2/\sqrt8$ and $2/\sqrt{40}$. By Corollary~\ref{li:dyadic}
the ordinary reciprocal transforms vanish at both
conductors. This gives $\tau D=D$, a contradiction.

At three we have $x=(e,e+1,e-1)$, $e^2=1+6e$,
$N=3(1+e^2)$. Dyadic transfer gives both ordinary
residual lengths three since $N_K(D)$ is even.
In particular $a_o=1/3$. By Lemma~\ref{lem:fibcompare}
we have the ordinary order up to changes of signs.
The relative tensor is rational since all the
parameters in the table are rational and the
contributions use both rows of each pair. Hence
the smaller vertices in the ordinary ring give
a rank-four subcategory. The product of Fibonacci
with such a category is excluded here by the
rank-four list, as in Lemma~\ref{lem:fibcompare}.
This proves Theorem~\ref{thm:fibequal}.\hfill$\square$%

\section{Distinct fixed lengths over Fibonacci}\label{sec:fibstatic}
We retain the hypotheses of Theorem~\ref{thm:fibequal}.
The following result leaves just one possibility for
the action over $F=\Q(\phi)$.

\begin{theorem}\label{thm:fibstatic}
The two residual signed rows over $\phi$ are exchanged
by $\tau$, and their relative lengths generate $K$ over $F$.
\end{theorem}

By Theorem~\ref{thm:fibequal} the lengths are distinct.
They belong to $K$ by simultaneous induction and
distinguish the two rows outside the dimension pair.
Suppose both are fixed by $\tau$. Since the dimension
pair is stable over $F$, the two residual rows are
then defined over $F$. Write them as $(1,r),(1,s)$
with relative lengths $L,M$ and put
\[
   r^2=L-1,\qquad s^2=M-1,\qquad r\cdot s=-1,\qquad
   S=1+\sum r_i,\qquad W=1+\sum s_i .
\]
As before we take the three smaller exterior lifts
of positive second indicator. We use $\mathcal N$ for
the norm from $F$. Order the rows so that
$\mathcal N(L)\le\mathcal N(M)$.

\subsection{An estimate comparing the two places}
Let $V$ be a primitive vector in $\mathcal O^3$
perpendicular to $r,s$. Use the following quantities
in the signed order. Let $J$ be a totally positive
generator of the least common multiple of $(L),(M)$.
We can prescribe both signs by the units $-1,\phi$.
Put
\[
 \begin{split}
   a&=1-1/L-1/M,\qquad b=1-S/L-W/M,\\
   R&=V^2,\quad c=R/a,\qquad
   p=-(r/L+s/M)/a,\qquad x=p+Vw/R .
 \end{split}
\]
Here $x$ is the signed dimension triple, $w=V\cdot x$.
With $N=E/n$ we have, exactly as for
\eqref{eq:fibeqz},
\begin{equation}\label{eq:fistaticT}
 w^2=c+czw,\qquad N=(2+zw)/a,\qquad T=cz^2,\quad
 N\tau N=(4+T)/a^2,\qquad z\in\mathcal O.
\end{equation}
Indeed $U_\tau-1$ vanishes on both rows and has
relative unit coefficient zero by translation of
the four reciprocals. Thus it has exterior coordinates
$zV$. Orthogonality gives the displayed $p$, and
$1+p^2=1/a$.
The two ratios $N/L,N/M$ are integral. Moreover
$N/L$ and $N/M$ belong to the image of the relative
order under the dimension character, by forgetting
the two corresponding induction labels. The
difference of any element of this image and its
$\tau$-conjugate belongs to
\[
            \frac{w-\tau w}R\mathcal O .
\]
Applying this to $N/L,N/M$ gives $cz\in J\mathcal O$.
Also $\mathcal N(J)=\operatorname{lcm}(\mathcal N(L),
\mathcal N(M))$ by the invariant ideals.

At either real place of $F$ let $\lambda$ denote
the larger of $N/\tau N$ and its inverse, and put
\[
     u=\frac{\lambda-1}{\lambda+1}=
                        \sqrt{\frac T{4+T}} .
\]
Use subscripts $0,1$ for the two places, with
$\phi_0=\phi>0$. Let $i$ be the place of larger
$u$, $j$ the other, and write $H=\mathcal N(aJ)$.

\begin{lemma}\label{lem:fistaticscale}
We have
\[
        u_i^2\ge 1-4/H .
\]
If there is a positive conjugate one can take $i=0$.
Otherwise
\begin{equation}\label{eq:fistaticrat}
     \sqrt{\lambda_i/\lambda_j}
           <\sqrt{\mathcal N(c)}\,\mathcal N(a_o),
 \qquad
   (1-u_j)(1+u_i)
      \le 4\sqrt{\mathcal N(LM)}/H ,
\end{equation}
where $a_o=n/D+n/\tau D$.
\end{lemma}
\begin{proof}
We have $J^2\mid N\tau N$, so
$(4+T_0)(4+T_1)\ge H^2$, giving the first bound.
In a positive conjugate the Perron eigenvalue
of $U_\tau$ dominates at both places. This conjugate
uses the positive Fibonacci root since the lift
satisfies the Fibonacci rule.

Suppose there is no positive conjugate. At place $i$
take the extension with $N/\tau N=\lambda_i$.
Choose $\gamma$ so that $\gamma D$ there is the
Perron dimension. Put $D_o=\gamma(D/n)$,
$\Lambda=D_o/\tau D_o$ and $A=N/D_o$.
This $A$ belongs to the image of the relative
order by induction, since $\gamma n/n$ is a unit.
Moreover $\Lambda>\lambda_i$ at the chosen extension.
Indeed equality would give a second Perron
eigenvector upstairs for $U_\tau$, this time in the
signed summand, hence a positive conjugate by the
last paragraph of Lemma~\ref{lem:fibcompare}.
Now
\[
       B=\frac{R(A-\tau A)}{w-\tau w}
                   \in\mathcal O\setminus\{0\},\qquad
       |B|=\sqrt c\,\gamma(a_o)
                 \frac{|\lambda-\Lambda|}{\sqrt\lambda(1+\Lambda)}
\]
at the extension with $N/\tau N=\lambda$ of
either place. Use $N=(1+\lambda)/a$ and
$|w-\tau w|=\sqrt{c(4+T)}$.
The last factor is strictly less than
$1/\sqrt{\lambda_i}$ at $i$, and at most
$\sqrt{\lambda_j}$ at $j$. Take norms.
Also $r\times s=g V$ with $g\in\mathcal O$ and
$g^2 R=LM-L-M$. Thus $c=LM/g^2$.
Since
\[
 \sqrt{(4+T_i)(4+T_j)}
    =\frac{4\sqrt{\lambda_i/\lambda_j}}
                         {(1+u_i)(1-u_j)},
\]
the second bound follows from $\mathcal N(a_o)<1$.
\end{proof}

\subsection{Bounding the two lengths}
Here are the estimates used to make the calculation
finite. Denote the two residual pairs of reciprocal
and second entries by
\[
    x_L=\alpha/L,\quad y_L=\beta S/L,\qquad
    x_M=\alpha/M,\quad y_M=\beta W/M .
\]
Write $P=\alpha a,\ B=\beta b,\ t=P+P',\ Q=B+B'$.
By \eqref{eq:fibodd}, the corresponding estimate
on the constant vector and \eqref{eq:fibdualB},
\begin{equation}\label{eq:fistaticell}
 \begin{aligned}
  (P-P')^2+2\sum (x_L-x_L')^2&\le 1/5,\\
  (B-B')^2+2\sum (y_L-y_L')^2&\le 1/5,\\
  Q^2+2\sum(y_L+y_L')^2&\le1,\qquad Q\ge|2t-1|.
 \end{aligned}
\end{equation}
The sums include $L,M$. Use also $t+Q\ge1/2$ by
Proposition~\ref{li:constant}. In a positive conjugate use
the additional bound at five on $4S_{\rm mod}+V_{\rm mod}$,
where the subscripts refer to the modular operators.
By Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} this gives the first inequality
of \eqref{eq:fistaticell} with $4P+B,4x_L+y_L$
and right side $9/5$ in place of $P,x_L,1/5$.

At place $i$ take simultaneous differences of the
two entries on the dimension pair and let $d_i,e_i$
be their absolute values for the reciprocal and the
second entry respectively. After a common sign the
differences are
\begin{equation}\label{eq:fistaticdiff}
       P_i u_i,\qquad B_i u_i\pm h_i\sqrt{1-u_i^2},
   \qquad
   h^2=\beta^2\big(a(4-S^2/L-W^2/M)-b^2\big).
\end{equation}
Indeed the second difference before changing signs
is $(Bcz-2\beta\sum V_l)/\sqrt{c(4+T)}$, as in
\eqref{eq:fibeqdelta}. Projecting the vector of
ones gives $h^2=\beta^2(\sum V_l)^2/c$.
If $K$ has even conductor, \eqref{eq:fibsquarebound}
gives
\[
     \max_i(d_i+e_i)\le 1/\sqrt8+1/\sqrt{40}<.51168,
                       \qquad d_0+d_1<.70712 .
\]
Indeed in the biquadratic case the conductors are
$D_1,5D_1$ with $D_1\ge8$, and in the cyclic case
they are equal and at least twenty.
At odd conductor the two separate bounds in
\eqref{eq:fibodd} give
\[
                d_0^2+d_1^2,\ e_0^2+e_1^2\le1/15
\]
since the biquadratic pair has $D_1\ge13$.
In both cases we can also use
\[
    \sum_{l=0}^1\big((P_l+B_l)u_l-
                      h_l\sqrt{1-u_l^2}\big)\le .731 .
\]
At even conductor take the transform with the two
positive signs in the biquadratic case, and use
Cauchy--Schwarz with $2/\sqrt{20}$ in the cyclic
case. At odd conductor use $2\sqrt{2/15}$.

In the positive case at even conductor the first
bound improves to $2d_i+e_i<.51168$ by using
$2S_{\rm mod}$ in that estimate. At odd conductor
we use also
\[
             (4d_i-.77460)_+^2+e_i^2\le1/15 .
\]
For conductor fifteen, the character takes the value
$\pm\mathrm i$ at two. Apply the bound
$3/\sqrt{15}$ for $4S_{\rm mod}-\overline{\eta(2)}V_{\rm mod}$
to get $4d_i\le3/\sqrt{15}+e_j$. In the other
cyclic cases the conductor is at least thirty-five.
In the biquadratic case each of $d_i,e_i$ is at most
$(1/\sqrt{13}+1/\sqrt{65})/2$. These estimates
suffice for the same inequality.

\paragraph{The finite ranges.}
The calculation in \rankfile{checks/fibstatic.py}{\texttt{fibstatic.py}} uses
\eqref{eq:fistaticell} and \eqref{eq:fistaticdiff}
as follows. First,
\[
                       \mathcal N(L)<400^2 .
\]
For the short interval verification of this inequality
suppose both norms are at least $400^2$.
Use $x_L x_L'\le1/(5\cdot400^2)$, and likewise for
$M$. Completing the square in \eqref{eq:fistaticell}
gives, for each label,
\[
    -.082 < x_L'-x_L,\ y_L-y_L'<.306,\qquad
               -.184<y_L+y_L'<.684 .
\]
For instance with $u=x_L'-x_L$ the bound is
$2u^2+2v^2+(1/\sqrt5-u-v)^2\le1/5$ with the analogous
$v$ for $M$. Thus $x_L<.084,\ x_L'<.308$.
The length gives
\[
   y_L\le\beta\left(\frac{x_L}{\alpha}
        +\sqrt{3(x_L/\alpha)(1-x_L/\alpha)}\right)
\]
and likewise at the other place. Apply also the
individual difference bounds just given and
$0\le\sum(y_L-y_L')\le1/\sqrt5$ to the sum of
these upper bounds. Use $H\ge aa'400^2$ and
$h_i\le\beta_i\sqrt3$. Bisecting the four reciprocal
intervals, in $179$ boxes including parents, gives
\[
          (P_i+B_i)u_i-h_i\sqrt{1-u_i^2}>.517
\]
at the place of larger $u_i$. Both conductor
alternatives exclude this.

For the first length use \eqref{eq:fiL} for $L$ itself,
with no extra condition at even index. As before
Lemma~\ref{lem:fi2}, the only possible norm below
nine is that of two. The two odd lengths $n,n'$
would transfer to the ordinary order and force a
dimension at most $\phi$. For odd $L$ use $S=L/L'$
by isolation, and for even $L$ use $S\in2\mathcal O$
by the length modulo two. Use $(S-1)^2\le3(L-1)$
at both places. If $\mathcal N(L)$ is prime to
five, the full pair forms a block as in the proof
of Lemma~\ref{lem:fib5mix}, since its two rows
are defined over $F$. In particular
\begin{equation}\label{eq:fistaticmixed}
 \frac1{\sqrt5(x_L'-x_L)}\in\Z_{\ge2},\qquad
                \frac{y_L-y_L'}{x_L'-x_L}\in\Z
\end{equation}
by Corollary~\ref{cor:fiblocalpair}. The mixed
length exceeds one by the presence of the other
three rows. For example this test excludes
$L=6\phi^2$, which would give $3/2$.

Now for a proposed \emph{lower} bound $m$ on
$\mathcal N(M)$ use
\[
 x_M x_M'\le1/(5m),\quad
 H\ge aa'm,\qquad
 \sqrt{\mathcal N(LM)}/H
        \le \sqrt{\mathcal N(L)/m}/(aa').
\]
In the second alternative of Lemma~\ref{lem:fistaticscale}
these inequalities give lower bounds on both $u_i$.
In the positive alternative use just the larger one,
at place zero. In each alternative use the lower bounds
for $d_i$ and $e_i$ from \eqref{eq:fistaticdiff}.
Bisection now takes place in $x_M,x_M',y_M,y_M'$.
If a box is undecided it is retained. First use
$m=\mathcal N(L)$ and require a triple $r$ with
the specified sum and length. This leaves $614$
choices of $(L,S)$. Starting at the first power
of four above $\mathcal N(L)$, multiply $m$ by
four until every box is excluded. For every one
of the $614$ choices the calculation stops by
$m=4096^2$.

\subsection{The planes and the relative norms}
Enumerate $M,W$ by the same length and sum rules.
The Gram determinant of $r,s,(1,1,1)$ must be
a square in $\mathcal O$. In fact the inner
products with $r,(1,1,1)$ and the square root
of the determinant determine $s$, unless $r$
is constant, when we enumerate $s$ just as for $r$.

If both lengths are even and the two residues
different, each needs a dimension row in its
dyadic block. Thus the two valuations coincide,
by the integrality of the two reciprocal sums
and the invariant ideal of $N$. If one length
has valuation one and the two residues coincide,
these two rows form a whole block by
Proposition~\ref{li:conductor} over the completion of
$\mathcal O$. Again the valuations agree. In this
case we also have
\[
                  S/L+W/M=1/L'+1/M'
\]
by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. Up to simultaneous
permutation the calculation leaves $731$ planes.

Put
\[
   g_i=R p_i,\quad C_i=R p_i^2+V_i^2/a,\quad
      (j_i)=(g_i,R,V_i^2),\qquad X_i=x_i\tau x_i ,
\]
where $i$ now ranges over the three coordinates.
Then
\begin{equation}\label{eq:fistaticnorm}
    X_i=2p_i^2-C_i/R+p_i V_i z/a,\qquad
       \mathcal N(X_i)\mid 5\mathcal N(C_i)^2/\mathcal N(j_i).
\end{equation}
Indeed $g_i=R x_i-V_i w$ is integral, and
\[
           V_i^2N=R x_i^2-2g_i x_i+C_i .
\]
Thus $C_i$ is integral and nonzero, since an
identically zero coordinate is impossible.
Use $x_i\mid nN$ by \cite{BSP}, after transport of
the sphericalization. This gives $x_i\mid nC_i/j_i$.
Take relative traces of the quotient and multiply
by $g_i$, using $g_i\Tr_{K/F} x_i=R X_i+C_i$,
to prove \eqref{eq:fistaticnorm}.

For a further congruence take $e\in\mathcal O^3$
with $e\cdot V=1$. In the four-vertex order, take
the unit coefficient of the cube of the exterior
combination with coefficients $e$. Character
inversion gives
\[
    \frac{(e\cdot r)^3}{L}+\frac{(e\cdot s)^3}{M}
     +a(e\cdot p)^3+\frac{3(e\cdot p)}R+\frac{cz}{R^2}
                           \in\mathcal O .
\]
Here the relative weighted moments of $w$ of
orders one through three are $0,R,Rcz$, by
\eqref{eq:fistaticT}. Combine the resulting
congruence on $cz$ modulo $R^2$ with
$cz\in J\mathcal O$ and $z\in\mathcal O$.
This leaves $172$ planes.

On $170$ of them two varying forms in
\eqref{eq:fistaticnorm} are independent. The
two-norm calculation after \eqref{eq:fibeqnorm}
gives $41$ parameters. Requiring \eqref{eq:fistaticT},
the integral trace and norm of each $x_i,nN/x_i$
and the cube congruence leaves
\[
     L=4,\quad M=12,\qquad r=(-1,1,1),\quad
       s=(1,-\sqrt5,\sqrt5),\quad
       V=(\sqrt5,\phi,\phi-1),\quad z=\sqrt5 .
\]
Here $c=12,\ T=60$ and $K=F(\sqrt3)$.
The difference of the reciprocal entries is
$\alpha\sqrt5/\sqrt{12}$ up to sign. Its transform
at sixty has squared modulus $5/12$, contradicting
\eqref{eq:fibsquarebound}.

\subsection{The last two planes}
These have $L=2,\ r=(-1,0,0)$. Write $l$ for
the one varying coordinate. The table gives
$k=1/a$ and $b_0$ for the constant term of
$1+\sum x_i$ on the dimension pair.
\[
 \begin{array}{c|c|c|cc}
 M&s&x&k&b_0\\\hline
 3&(1,-1,0)&(1,2,l)&6&4\\
 6&(1,0,2)&(1,l,-1)&3&1
 \end{array}
 \qquad
 l^2=k+kzl,\qquad N=k+l^2 .
\]
A positive conjugate is impossible since the first
exterior coordinate equals one. In the second
line $z$ is even by $6\mid N$.

In the notation of Lemma~\ref{lem:fistaticscale}
the signed image is $\mathcal O+\mathcal O l$.
The constant coefficient of $N/(D/n)$ is
$A_0=k a_o$, by taking the relative trace after
dividing by $N$. Thus $A_0\in\mathcal O$ and
$0<A_0<k$ at both places. When $k=6$ the odd
length three transfers to the ordinary order by
Theorem~\ref{li:transfer}, so $A_0<4$ there.
By \eqref{eq:fistaticrat},
\[
           1\le\sqrt{\lambda_i/\lambda_j}
                     <\mathcal N(A_0)/k.
\]
The only totally positive elements below three
at both places are $1,2,\phi^{\pm2}$. Below
four add $3,n,n'$. Thus $A_0=3$ at six and
$A_0=2$ at three. In particular
$\lambda_i/\lambda_j<9/4$. Now $4+kz^2$ is
a totally positive $d$-number by \eqref{eq:fistaticT}.
Its larger ratio to its conjugate is at most
$\lambda_i/\lambda_j<\phi^2$, hence one.
Consequently $z\in\Z$ or $z\in\sqrt5\,\Z$.

The field is $F(\sqrt{D_0})$ with $D_0=k(4+kz^2)$,
of valuation one at three. The two conductors
over $F$ are at least twelve. Take differences
within the dimension pair. Up to a simultaneous
sign they are
\[
              \frac{\alpha z}{\sqrt{D_0}},\qquad
              \frac{\beta(b_0 z-2)}{\sqrt{D_0}} .
\]
Using the transform with matching signs on the
two $z$ terms gives
\[
           ((1+b_0)|z|-2)/\sqrt{D_0}\le2/\sqrt{12}.
\]
Hence $|z|<2$ at six. At three we have $|z|\le8$,
since for $|z|\ge1$ squaring gives
$(2|z|-2)^2\le4+3z^2$.
For integral $z$, with $d$ the discriminant of
$\Q(\sqrt{D_0})$, use
\[
              d(|z|+|b_0 z-2|)^2\le4D_0 .
\]
For $z=\pm2\sqrt5$ at three, $D_0=192$ and the
transform at sixty instead gives
$60(2\sqrt5+|z-2/\sqrt5|)^2\le4D_0$, impossible.
The remaining pairs $(k,z)$ are
$(6,0),(3,0),(3,2),(3,8)$.

Write $N/(D/n)=A_0+Bl$, with $B\in\mathcal O$.
Choose the extension with $l>0$ largest, which
may be taken at the Perron place of $D$ by
conjugating the signed values over $F$. Then
$-A_0/l<B<0$ by strict Perron domination for
$U_\tau$. At the other place $|B'|<A_0 l/k$
by positivity on both roots, since $z$ is rational.
Thus $0<|\mathcal N(B)|<A_0^2/k<2$. In particular
\[
                  k/A_0<|B|l<A_0,\qquad
                              |B|\in\phi^\Z .
\]
For $(3,8)$ the interval contains no such multiple
of $l$. For the other three pairs $B$ is respectively
$-1,-1,-\phi^{-3}$. Evaluate
$1/D=(A_0+Bl)/(n(k+l^2))$. At the respective
conductors $d=24,12,60$ the quantities
$d|\widehat{1/D}|^2$ are $4,4,25$, contrary
to the ordinary bound two in Theorem~\ref{li:fourier}.
This proves Theorem~\ref{thm:fibstatic}.\hfill$\square$%

\section{Two moving pairs over Fibonacci}\label{sec:fibmoving}
\begin{theorem}\label{thm:fibmoving}
Suppose the dimension field is quartic and the rank-eight
ring is commutative, ungraded, has a Fibonacci object and
has only the unit invertible. If there is a positive
conjugate, the rings are exactly
\[
   \Fib\boxtimes\mathcal E,\qquad
   \text{\eqref{eq:e8square}},\qquad
   \Fib\boxtimes\mathcal H_1 .
\]
\end{theorem}
The odd case is Theorem~\ref{thm:oddquartic}. All three
constructions admit positive realizations. We exclude even
norm. By Theorems~\ref{thm:fibdual} and~\ref{thm:fibstatic}
all simples are self-dual and over $\phi$ we have two
pairs of rows, each exchanged by $\tau$. We may work in
the positive conjugate. In using the second indicator
column we still give the smaller exterior simples their
second signs. Thus in an orthogonal table with the
corresponding column signs the second class has
coefficient one on every basis vector.

\subsection{Two simultaneous estimates}
Use $N=D/n$ for the dimension length, $H$ for one
residual length, and a prime for the other place of $F$.
Put
\[
 \begin{gathered}
 a=1/N+1/\tau N,\qquad b=1/H+1/\tau H=1-a,\\
 J=H\tau H,\quad
 A^2=a^2N\tau N,\quad B^2=b^2J,\qquad
 P=\alpha a,\quad R=P',\qquad t=P+R.
 \end{gathered}
\]
Use positive square roots and subscripts $0,1$ for the
places of $F$. By the Perron bound on $U_\tau$ we have
$A_0\ge A_1,B_0,B_1$. Indeed $A_i^2$ is two plus the
ratio $N/\tau N$ and its inverse at that place, and
likewise for $B_i^2$. By induction $N/H$ is integral.
In particular
\begin{equation}\label{eq:fimovnorm}
 A_0^2 A_1^2\ \ge\ G:=\mathcal N(a)^2\mathcal N(J),
 \qquad A_0^2\ \ge\ \sqrt G=\frac{aa'}{bb'}B_0B_1 ,
\end{equation}
where $\mathcal N$ denotes norm from $F$.

For a row $(1,r)$ of relative length $L$ use the
two entries
\[
       p=\frac{\alpha}{L},\qquad
       y=\frac{\beta(1+\sum r_i)}{L}.
\]
Let $U$ be the sum of the $y$-entries on the
dimension pair over $\phi$, and $V=U'$. The residual
sums are $\beta-U,\alpha-V$ at the two places.
Equations~\eqref{eq:fibdualB}, \eqref{eq:gcdmoment}
and the estimate at five on $4S_{\rm mod}+V_{\rm mod}$
give
\begin{equation}\label{eq:fimmoments}
\begin{gathered}
 0\le R-P,\ U-V\le1/\sqrt5,\qquad
           4(R-P)-(U-V)\le3/\sqrt5,\\
 1\ge U+V\ge q:=\max\big\{|2t-1|,
                              3(t^2+(1-t)^2)-1-t\big\}.
\end{gathered}
\end{equation}
For the bound with coefficient four, the two differences
in the projection add to $3/\sqrt5$ up to sign, and
the sum of their squares is at most $9/5$.

Take differences $\delta$ within each pair, at each
of the two places. We claim that
\begin{equation}\label{eq:fimbudget}
       \sum_{\text{four pairs}}(\delta p)^2\le\frac3{40},
       \qquad
       \sum_{\text{four pairs}}(2\delta p+\delta y)^2
                       \le\frac13 .
\end{equation}
Use both characters nontrivial over $F$ in
Theorem~\ref{li:fourier}. For either of our
columns, averaging the two squared transform bounds
gives the sum on the left, by the two signs in the
biquadratic case and the relative phase $\mathrm i$
in the cyclic case. At conductor $d$ the two bounds
before squaring are $1/\sqrt d$ and $c_d/\sqrt d$,
where
\[
 c_d=\begin{cases}
 2&2\mid d,\\
 \max\{|2+\eta(2)|,|-1+\eta(2)|,1\}&2\nmid d .
 \end{cases}
\]
In the biquadratic case the conductors are $d,5d$
with $d\ge8$ prime to five. For odd $d$ the first
possibility is $13$, with $c_{13}=2$, and from
$17$ on even using three at both places suffices.
For a cyclic field the common conductor is even at
least twenty, or odd at least fifteen. At fifteen,
$\eta(2)=\pm\mathrm i$ and $c_{15}^2=5$.
The next possible odd conductor is at least
thirty-five, since the order-four character has
square of conductor five. This proves \eqref{eq:fimbudget}.

Consider a single pair with reciprocal sum $p_0$,
second sum $y_0$ and relative reciprocal sum $a_0$
at one place. If $C$ denotes its $A_i$ or $B_i$, take
the difference with $\delta p\ge0$. Then
\begin{equation}\label{eq:fimdiff}
 \delta p=p_0\sqrt{1-4/C^2},\qquad
 \left|\delta y-y_0\sqrt{1-4/C^2}\right|
          \le 2\beta_i\sqrt{3a_0}/C .
\end{equation}
Here and in the next estimate we use $\beta_i$ at
the indicated place. To see this, normalize the
four character rows to unit vectors, and project
the vectors $(1,0,0,0),(0,1,1,1)$ on the pair.
The projection of the first vector has squared length
$a_0$. In the plane of the two normalized rows,
changing the sign of one coordinate gives an inner
product $\sqrt{1-4/C^2}$ with the original unit
direction. The perpendicular coefficient has absolute
value $2/C$. The second vector has norm $\sqrt3$.
The same projection, using the orthogonality of the
two original vectors, gives
\[
             |U-\beta a|\le\beta\sqrt{3ab}.
\]

\subsection{Bounding the residual trace}
We have
\begin{equation}\label{eq:fimmovingbounds}
        B_0<9,\qquad B_1<16,\qquad b>1/25 .
\end{equation}
Indeed the sum of the absolute values of any two
terms before squaring in the second estimate of
\eqref{eq:fimbudget} is at most $\sqrt{2/3}$.
If $B_0\ge9$, applying \eqref{eq:fimdiff} to both
pairs over $\phi$ gives a lower bound
\[
  (2\alpha+\beta)\sqrt{1-4/81}
                  -2\beta\sqrt6/9>\sqrt{2/3}.
\]
If $B_1\ge16$ take the dimension pair over $\phi$
and the residual one over $\phi'$. The two coefficients
of the square roots have sum at least
\[
   2\beta+\alpha-2(R-P)+(U-V)
        \ge 2\beta+\alpha-3/(2\sqrt5)
\]
by \eqref{eq:fimmoments}. Multiplying this lower
bound by $\sqrt{1-4/256}$ and subtracting
$2\sqrt3/16$ still gives more than $\sqrt{2/3}$.
In both estimates one may take absolute values
of the individual coefficients first.

Finally $a'\ge a/\phi^2$ and $b'\ge b/\phi^2$ by
\eqref{eq:fimmoments}. If $b\le1/25$, then $a\ge24/25$
and \eqref{eq:fimovnorm} gives $A_0^2>55$.
The dimension pair alone over $\phi$ gives
\[
 \Big((2\alpha+\beta)\frac{24}{25}
             -\beta\sqrt{3/25}\Big)\sqrt{1-4/55}
          -2\beta\sqrt{3/55} > 1/\sqrt3 ,
\]
which proves \eqref{eq:fimmovingbounds}.

\subsection{Recovering the rows}
It remains to check a small set of relative traces.
Write
\[
     Y=B^2,\quad T=H+\tau H,\quad J=T^2/Y,\quad
     b=Y/T,\quad z=Y(Y-4).
\]
The element $Y$ is integral since $H$ is a $d$-number.
It is strictly greater than four at both places by
distinctness. Moreover $K=F(\sqrt z)$, so
$\mathcal N(z)$ is a square or five times a square.
Indeed $\sqrt{\mathcal N(z)}$ belongs to $F$ since
$\tau$ negates both square roots.

For clarity we give the integral basis used in the
calculation. In the square case set $v=z$, and in
the other case $v=zn'$. The square class of $v$ in
$F$ is represented by $\Tr(v)+2\sqrt{\mathcal N(v)}$,
as follows by squaring $v+\sqrt{\mathcal N(v)}$.
Take the positive square-free part $m$ and remove
a factor five if present. We have
$K=F(\sqrt\Delta)$, with relative basis
$1,(t_0+\sqrt\Delta)/2$ given by
\[
\begin{array}{l|c|cc}
 &\text{condition}&\Delta&t_0\\\hline
 \mathcal N(z)\text{ square}&m\equiv1\bmod4&m&1\\
                           &\text{otherwise}&4m&0\\
 \mathcal N(z)\text{ nonsquare}&m\equiv3\bmod4&mn&\phi^2\\
                           &\text{otherwise}&4mn&0 .
\end{array}
\]
Indeed the radicands before the factor four are
square-free as ideals in $F$. For an odd radicand
the only possible enlargement of the square-root
basis is by halving a translate, which requires
a square modulo four. There is only one candidate
for the translating residue modulo two, since two
is inert. For the two odd classes $m,mn$ it is
$1,\phi^2$ respectively. The even case is Eisenstein
at two.

Write the residual triple as $(u+v\sqrt\Delta)/2$
with $u,v\in\mathcal O^3$, reusing $v$ for a vector.
By exchanging the two rows we may fix one sign of
$Z=(H-\tau H)/\sqrt\Delta$. Orthogonality gives
\begin{equation}\label{eq:fimgram}
 u^2=T-4,\qquad v^2=T/\Delta,\qquad
       u\cdot v=Z,\qquad u\equiv t_0 v\bmod2 .
\end{equation}
In particular $\Delta\mid T,J$. For $J$ use
$4J=T^2-\Delta Z^2$, observing that $Z$ is even if
$\Delta$ is even. Thus we enumerate the totally
positive element $W=T/\Delta$ below
$25Y/\Delta$ and $25\phi^2Y'/\Delta'$ at the two
places. Require $J/J'$ integral and
$Z^2=(T^2-4J)/\Delta$ with $Z\in\mathcal O$.

Here are details of the last tests in
\rankfile{checks/fibmoving.py}{\texttt{fibmoving.py}}. Start with a lower bound
$M=\max(Y,Y',\sqrt G)$ on $A_0^2$. The two
residual pairs contribute
$\Tr((\alpha b)^2(1-4/Y))$ to the first estimate
in \eqref{eq:fimbudget}. Subtract this and
$P^2(1-4/M)$ from $3/40$, leaving $l$. If $l<0$
discard the trace. Otherwise
\[
 M\ \longleftarrow\
           \max\{M,G(1-l/R^2)/4\}
\]
is valid by $R^2(1-4/A_1^2)\le l$ and
\eqref{eq:fimovnorm}. Use this twice. In the
second estimate the dimension pair over $\phi$
alone contributes at least
\begin{equation}\label{eq:fimfinal}
 \left((2P+U)\sqrt{1-4/M}
                  -2\beta\sqrt{3a/M}\right)_+^2 .
\end{equation}
Before knowing the rows use
$2U\ge q+\max(0,4(R-P)-3/\sqrt5)$.
There are $135$ choices of $Y$ and $49$ traces
remaining after these tests.

For each trace solve \eqref{eq:fimgram}, enumerating
$v$ up to permutation and then the first coordinate
of $u$. On the other two coordinates the inner
product and the square of the determinant are known.
Whenever $(u\times v)_i=0$ the dimension pair has
a common coordinate
\[
          \frac{\Delta Z v_i-Tu_i}{2(J-T)}
\]
by the weighted column sum and orthogonality.
Its absolute value must exceed $\phi$. Indeed a
least nonunit dimension $d$ has $d^2\ge1+d$, and
equality gives a Fibonacci object. To see the latter,
if $X^2=1+Y$ and $d_X=d_Y=\phi$, then $XY$ has
a remaining line besides $X$, forcing $Y=X$.
Here the Fibonacci object is unique.

Finally set $s=2+\sum u_i$ and $r=\sum v_i$. Use
the actual sums in \eqref{eq:fimmoments} and
\eqref{eq:fimfinal}, where
\[
 U=\beta\left(1-\frac{Ts-\Delta Zr}{2J}\right).
\]
The residual pairs contribute exactly
\[
    \Tr\left(\frac{\Delta}{J^2}
       \left(2\alpha Z+\frac{\beta}{2}(Zs-Tr)\right)^2\right)
\]
to the second estimate of \eqref{eq:fimbudget}.
Adding this to \eqref{eq:fimfinal} excludes every
remaining triple. This proves Theorem~\ref{thm:fibmoving}.
\hfill$\square$%

\section{Bounding the residual ratios over Fibonacci}
\label{sec:fibcross}
Return to the hypotheses of Theorem~\ref{thm:fibdual}
with $N_K(D)$ even. By Theorem~\ref{thm:fibmoving}
we may assume there is no positive conjugate. We retain
the notation of Section~\ref{sec:fibmoving} with one change. Throughout
this section $N=E/n$ is the signed dimension length,
where we transport the spherical structure to use $\phi$
on the Fibonacci object. In particular the order of the
four numbers $A_0,A_1,B_0,B_1$ is no longer known.
The two residual signed rows are exchanged by $\tau$
by Theorems~\ref{thm:fibequal} and~\ref{thm:fibstatic}.

\begin{proposition}\label{prop:fibcross}
We have $B_i<10^{13}$ at both places. At each place
$\min(A_i,B_i)<17$. Moreover
\begin{equation}\label{eq:ficmasses}
  P>.00041,\quad R>.041,\quad
  b>1/4000,\quad b'>1/10500 .
\end{equation}
\end{proposition}

The large bound in this proposition will be used on
a unit, so that its logarithm enters the calculation.
The difficulty is that a large dimension ratio at one
place and a large residual ratio at the other are
compatible with the separate projection estimates.
We use two quotients in the same order to compare
them.

\subsection{The two projections of the signed order}
Let $\Delta$ be as in Section~\ref{sec:fibmoving}
and write $\mathcal O=\Z[\phi]$. The signed relative
order maps into $K\oplus K$ by the dimension and a
residual character. Both projections have full rank.
For the dimension character this follows from
Proposition~\ref{li:fields}, and for the residual one
from the two distinct conjugate lengths. Denote
their images by
\[
   L_N=\mathcal O+g_N\mathcal O_K,\qquad
   L_H=\mathcal O+g_H\mathcal O_K .
\]
Here $g_N,g_H$ are nonzero elements of $\mathcal O$,
as is seen by taking the second coordinate in an
integral relative basis and using principality.
Put $J_N=N\tau N$, $J_H=H\tau H$.
We have an equality of ideals
\begin{equation}\label{eq:ficglue}
        (J_N/(\Delta g_N^2))=(J_H/(\Delta g_H^2)).
\end{equation}
Indeed the relative pairing is the orthogonal sum of
$\Tr_{K/F}(xy/N)$ and $\Tr_{K/F}(xy/H)$, by character
orthogonality. The order is self-dual for this pairing,
since the four representatives of the Fibonacci pairs
have pairing matrix the identity over $\mathcal O$.
The intersection with either summand is therefore the
dual of its projection. On quotienting by the sum of
the intersections we obtain both
$L_N/L_N^\vee$ and $L_H/L_H^\vee$. Their index ideals
are the inverse determinants in \eqref{eq:ficglue}.

By induction $N/H$ is integral, so $g_H\mid g_N$.
In particular
\begin{equation}\label{eq:ficindex}
 r=|\mathcal N(g_N/g_H)|\in\Z_{>0},\qquad
 A_0 A_1=r\frac{aa'}{bb'}B_0B_1 .
\end{equation}
For arbitrary automorphisms $\gamma,\rho$ consider
\[
      \xi=\frac{\gamma E}{D},\qquad
      \delta=\frac{\gamma E}{\rho(nH)} .
\]
Both are totally positive integral $d$-numbers in
$\gamma L_N$. Indeed apply induction at the ordinary
dimension row and the signed residual row transported by
$\gamma^{-1}$ and $\gamma^{-1}\rho$ respectively,
and use the $d$-number property of the codegrees.
Hence
\begin{equation}\label{eq:ficdiv}
 N_K(\delta)=r^2,\qquad
 r\mid m(\xi),\ m(\delta),\qquad
 m(x)=\left|\mathcal N\left(\frac{x-\tau x}{\sqrt\Delta}\right)\right| .
\end{equation}
For this assertion $\sqrt\Delta$ can be replaced
by a conjugate, which generates the same different.
For every $h\in\Gal(K/\Q)$ Perron domination on
$U_h$ gives $\xi\le h\xi$, and at $h=\tau$ the
inequality is strict by the last paragraph of
Lemma~\ref{lem:fibcompare}. In particular $m(\xi)>0$.
Also $\xi<1$ since equality of all absolute
dimensions with the Perron dimensions would give
a positive conjugate. Perron domination at $\tau$
on the residual rows gives
$\xi\,\tau\delta\le\delta\,\tau\xi$.

\subsection{Estimates independent of the conductors}
Let $s=\Tr_K(1/D)$, $t=P+R$ and $Q=U+V$.
As in \eqref{eq:fibdualB} and \eqref{eq:gcdmoment},
\begin{equation}\label{eq:ficmom}
\begin{gathered}
 0\le R-P,\ U-V\le1/\sqrt5,\qquad |2t-1|\le Q\le1,\\
              t+Q\ge3(s^2+(1-s)^2)-1 .
\end{gathered}
\end{equation}
Projection of the unit vector of the unit object
and the sum of the other seven basis vectors on the
four signed dimension rows gives $Q\le t+\sqrt{7t(1-t)}$.
Thus $t>.086$ and $R>.041$. If $P\le.00041$, then
$a<.001484$ and
\[
       Q\le 2U\le 2\beta(a+\sqrt{3a})<.100,\qquad
       1-2t\ge 1-4P-2/\sqrt5>.103 ,
\]
a contradiction.

Use $\partial$ for a difference within a pair. At
each of the two characters nontrivial over $F$,
write $k$ for its conductor and use hats as in
\eqref{eq:fibodd}. On the two signed orbits write
$(p,y)$ for the two columns as before. On the ordinary
dimension orbit write $o=1/D$. We have
\begin{align}
 k\sum_{\rm orbits}|\widehat p|^2,\quad
 k\sum_{\rm orbits}|\widehat y|^2,\quad
 k|\widehat o|^2&\le1 &&(k\text{ odd}),\label{eq:ficodd}\\
 k\left(2|\widehat o|^2+
       \sum_{\rm orbits}|\widehat p\pm\widehat y|^2\right)
         &\le4 &&(k\text{ even}).\label{eq:ficeven}
\end{align}
These follow from \eqref{eq:fibodd} and
Theorem~\ref{li:fourier}, taking coefficients
$\pm2,1$ in the even case. In the biquadratic case
the conductors are $d,5d$ with $d\ge8$, and the hats
are the sum and difference of the two differences
on an orbit, up to phase. In the cyclic case use
$d\ge15$ and relative phase $\pm\mathrm i$.
Consequently
\begin{equation}\label{eq:ficbud}
 \sum_{\text{four pairs}}(\partial p+\partial y)^2
 \le\begin{cases}12/(5d)&\text{biquadratic},\\
                         4/d&\text{cyclic}\end{cases}
 \le .3,\qquad
       |\partial p|+|\partial y|<.517 .
\end{equation}
For the latter inequality use \eqref{eq:fibsquarebound}
on both characters, giving at most
$(1+1/\sqrt5)/\sqrt d$ or $2/\sqrt d$ respectively.

If both ratios at one place are at least $17$,
the sum of the two absolute differences of $p+y$
there is at least
\[
          \sqrt{1-4/289}-2\beta\sqrt6/17>\sqrt{.6}
\]
by \eqref{eq:fimdiff} and the sum of the four
entries, which is one. This contradicts
\eqref{eq:ficbud}. If $b\le1/4000$, then
$U\ge\beta(a-\sqrt{3ab})>.703$, $V>.255$ and
$R\ge P>.276$. Applying \eqref{eq:fimdiff} and
the individual estimate in \eqref{eq:ficbud} gives
$A_0<7$ and $A_1<100$. But $a'\ge a/\phi^2$,
so \eqref{eq:ficindex} gives $A_0A_1>6000$.
Now $b'\ge b/\phi^2$ proves \eqref{eq:ficmasses}.

\subsection{Large ratios at opposite places}
Assume $B_{1-i}\ge10^{13}$. Then $A_{1-i}<17$
and $A_i>9\cdot10^7$ by \eqref{eq:ficindex} and
$aa'=5PR>8\cdot10^{-5}$. Choose $\gamma E$ to
be the larger dimension length including its
Fibonacci factor at place $i$, and $\rho(nH)$
the larger residual one at place $1-i$.
Index the translates by $0,1,2,3$ in the order
$1,\tau,\sigma,\tau\sigma$, with $\sigma$ nontrivial
on $F$ and fixing $\sqrt d$ in the biquadratic case.
Use the five vectors
\[
 X_j=j(1/\gamma E),\quad H_j=j(1/\rho(nH)),\quad
                Y_j,\quad Z_j,\quad O_j=j(1/D),
\]
where $Y_j,Z_j$ are the corresponding second entries.
Here $H_j$ denotes a reciprocal, with a subscript
always in the four-element set.
We have
\begin{equation}\label{eq:ficpeak}
 X_0,H_0,O_0\le10^{-12},\qquad |Y_0|,|Z_0|\le10^{-6}.
\end{equation}
Indeed the smaller reciprocal on a pair with ratio
parameter $C$ is at most $2/C^2$ times its pair sum.
For the second entries use
$|y|\le\beta_l(w+\sqrt{3w})$, where $w=p/\alpha_l$
at place $l$. Also $O_0=\xi X_0$.

For these two large ratios the two sums of $p$
together are at least $\alpha$ and likewise for
$y$, by the first inequalities in \eqref{eq:ficmom}.
For example when $i=0$ they are $P+\beta-R$ and
$U+\alpha-V$. Thus the sum of the two absolute
differences of $p+y$ is at least $2\alpha-10^{-5}$.
By \eqref{eq:ficbud} it is at most $\sqrt{4.8/d}$
or $\sqrt{8/d}$. The only possibilities are
\[
     d=8,12,13\quad\text{or}\quad d=15,20
\]
respectively. For the cyclic conductors use that
the character has square of conductor five.

At the other place of the dimension pair take
$z=X_2$ or $X_3$ and let $y_z$ denote its second entry.
The sum of the four entries of $p+y$ at this place
gives
\[
      1-2z-2|y_z|-2H_0-2|Z_0|\le\sqrt{.6}
\]
by \eqref{eq:ficbud}. Using again the pointwise
bound for $y_z$ yields the second column of bounds
on the $X_j$ below. The first follows from
\eqref{eq:ficmasses} and \eqref{eq:ficpeak}.
For the last two use $O_j=\xi_j X_j$, with
$\xi_j=j(\xi)$, and the ordinary pair sums at most
$\alpha,\beta$.
\[
\begin{array}{c|cc|cc}
 i&X_1>& X_2,X_3>&\xi_1<&\xi_2+\xi_3<\\ \hline
 0&.0004&.02&700&37\\
 1&.04&.0016&7&453
\end{array}
\]
In particular $\Tr_K(\xi)<750$ and $N_K(\xi)<400000$.

\subsection{A finite comparison of quotients}
We specify all the remaining tests. For each place
$l$ put $x=(p_j)$ and $y=(y_j)$ on its four signed
rows in the same order, drawn from $X,H$ and $Y,Z$.
The first two entries of $X$ go with the last two
of $H$ at place $i$. By orthogonality,
\begin{equation}\label{eq:ficplane}
 \sum x_j=\alpha_l,\qquad \sum y_j=\beta_l,\qquad
             \sum y_j^2/x_j=4\beta_l^2/\alpha_l .
\end{equation}
At conductor five write $u=R-P$, $v=U-V$,
$w=O_2+O_3-O_0-O_1$, $h=1/\sqrt5$ and
$L=w^2+(h-w)^2$. As for the signed rows, $0\le w\le h$.
We have
\begin{equation}\label{eq:ficfive}
 8L+(2u-v)^2+(h-2u+v)^2\le9/5,\qquad
            \sqrt5|u-v|\le 2(1-5L).
\end{equation}
Apply Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} with $4S+V$
in the first estimate. In both, the ordinary
projection has squared norm at least $L$.
Indeed the remaining four ordinary rows have
average transform of modulus $|h-w|$, after
aligning their Fibonacci roots, and Cauchy--Schwarz
applies. In the second estimate use $\eta(2)=-1$
and the opposite signs of the two differences
defining $u,v$.

For each $\xi$ use \eqref{eq:ficpeak},
\eqref{eq:ficmom}, \eqref{eq:ficodd}--\eqref{eq:ficeven},
\eqref{eq:ficplane} and \eqref{eq:ficfive} together
with $O_j=\xi_j X_j$. There are $1647$ choices
before testing these inequalities, counted with
the place $i$, and $22$ remain after the \rankfile{checks/fibcross.json}{supplied linear combinations}. For each of these the same
inequalities bound $\delta_j=H_j/X_j$ on
$j=1,2,3$ in intervals $[l_j,h_j]$ with positive
lower endpoints. By \eqref{eq:ficdiv},
\[
     \Tr_K(\delta)\le
         m(\xi)^2/(l_1 l_2 l_3)+h_1+h_2+h_3\le238 .
\]
Enumerate $\delta$ with these bounds,
\eqref{eq:ficdiv} and $\xi_0\delta_1\le\xi_1\delta_0$.
Only five comparisons remain, all in the cyclic
field of conductor fifteen. On imposing
$H_j=\delta_j X_j$ the same system excludes all
five. The \rankfile{checks/fibcross.json}{certificates} for these assertions are
described in Section~\ref{sec:checks}.
This proves Proposition~\ref{prop:fibcross}.
\hfill$\square$%

\section{The height of the dimension pair}
\label{sec:fibheight}
We keep the hypotheses and notation of
Proposition~\ref{prop:fibcross}.

\begin{proposition}\label{prop:fibheight}
The smaller of $A_0,A_1$ is less than $32$ and
the larger is less than $10^{35}$. The only
possibilities for the conductors nontrivial over
$F$ are
\[
\begin{array}{c|l}
 (d,5d)& d=8,12,13,17,21,24,28,44,56\\
 (d,d)&d=15,20,35,40 .
\end{array}
\]
\end{proposition}

\subsection{A discriminant estimate}
Write $d,h$ for these two conductors with $d\le h$ and put
\[
   M=2(1/d+1/h),\qquad
   M_0=\begin{cases}M&2\mid d,\\ M/4&2\nmid d.\end{cases}
\]
Then $\sum(\partial p)^2\le M_0$ and
$\sum(\partial p+\partial y)^2\le M$ by
\eqref{eq:ficodd}--\eqref{eq:ficeven}.
Consider either orbit with length $L$, parameter $C$
and reciprocal pair sums $x_0,x_1$. We have $x_1\ge x_0$
by \eqref{eq:ficmom}, also for the residual orbit.
Put $T=L+\tau L$. The Gram equations \eqref{eq:fimgram}
give $\Delta\mid T$, even if the two lengths agree.
Consequently
\[
        C_0^2C_1^2=5x_0x_1\mathcal N(T)
                           \ge5x_0x_1\mathcal N(\Delta).
\]
The two contributions of this orbit to the first
bound are at least
\[
      x_0^2(1-16/(C_0^2C_1^2))
                    \ge x_0^2-16/(5\mathcal N(\Delta)).
\]
Indeed the sum of $1-4/C_j^2$ is at least one
minus the product of $4/C_j^2$. Since the two
values of $x_0$ add to $\alpha$,
\[
         \alpha^2/2\le M_0+32/(dh)
\]
using $\mathcal N(\Delta)=dh/5$.
This gives $d<66$ in the biquadratic case, $d<23$
if odd, and $d<113$ in the cyclic case, $d<45$
if odd. The integral basis calculation in
Section~\ref{sec:fibmoving} gives the list.

\subsection{When both ratios are large}
Assume $A_0,A_1\ge32$. Then
\[
             B_0<13,\qquad B_1<7,\qquad b>1/25 .
\]
In fact if $B_i\ge l$ for $l=13,7$ respectively,
the two absolute differences of $p+y$ at place $i$
have sum at least
\[
     \sqrt{1-4/l^2}-2\beta_i\sqrt{3(1/32^2+1/l^2)}
                   >\sqrt{.6}
\]
by \eqref{eq:fimdiff}, contrary to \eqref{eq:ficbud}.
If $b\le1/25$, we get
\[
   |\partial p|+|\partial y|\ge
      (24/25-\beta\sqrt{3/25})\sqrt{255/256}
                               -2\beta\sqrt3/32>.517
\]
on the dimension pair at place zero, again impossible.

Orient each dimension pair to have positive
$\partial p$. Replacing $\partial p+\partial y$
by $P+U,R+V$ at the two places has total absolute
error at most $1/8$. Indeed in \eqref{eq:fimdiff}
the perpendicular terms cost at most $2\sqrt3/32$,
and omitting the square roots costs at most
$12/32^2$ by $|U|\le 2\beta$, $|V|\le 2\alpha$.
In particular
\[
 \begin{split}
 t+|2t-1|&\le\sqrt{2M}+1/8,\\
 \tfrac{255}{256}\Tr(P^2)+
        \Tr\big((\alpha b)^2(1-4/B^2)\big)&\le M_0,\\
 \Tr((P+U)^2)+\sum_{\rm residual}
                         (\partial p+\partial y)^2
                          &\le(\sqrt M+1/8)^2 .
 \end{split}
\]
The last line is the triangle inequality for the vector
of the four differences. Here $\Tr$ is the trace from $F$.

Apply the calculation of Section~\ref{sec:fibmoving}
with $Y<169$, $Y'<49$. On $2053$ residual lengths
the first two tests leave $18$. On solving
\eqref{eq:fimgram} and imposing the last test and
$0\le U-V\le1/\sqrt5$, $|2t-1|\le U+V\le1$,
the only residual triples up to permutation and
interchange of the rows are
\[
      (0,1,1\pm\sqrt3),\qquad
      (1,1\pm\sqrt2,1\pm\sqrt2)
\]
with linked signs. The first forces the last
dimension to vanish by orthogonality. The second
forces the dimension triple $(-1,e,-e)$ with
$e\tau e=-1$. Its image order is
$\mathcal O+\mathcal O e$ and $N=2(1+e^2)$,
so Lemma~\ref{lem:fibcompare} gives a positive
conjugate. This proves $\min(A_0,A_1)<32$.

\subsection{The larger ratio}
Order the places so that $A_i\ge A_j$. Choose
$\gamma$ in \eqref{eq:ficdiv} taking $E$ to
the larger length including the Fibonacci factor
at place $i$. Put $\lambda_l\ge1$ for the larger
of $N/\tau N$ and its inverse at $l$. The smaller
length there is $(1+1/\lambda_l)/a_l$ without
the Fibonacci factor, the larger $(1+\lambda_l)/a_l$.
As $\xi<\tau\xi$ and $1/\tau D<\alpha$, we have
\[
 |\xi-\tau\xi|<\frac{\alpha(1+1/\lambda_i)}{\alpha_i a_i}.
\]
At the other place use $1/\sigma D,1/\tau\sigma D<\beta$
and positivity, giving
\[
 |\sigma\xi-\tau\sigma\xi|<
       \frac{\beta(1+\lambda_j)}{\alpha_j a_j}.
\]
Thus $r\le m(\xi)<2A_j^2/(aa'\sqrt{\mathcal N(\Delta)})$.
By \eqref{eq:ficindex},
\[
 A_i<\frac{2A_j B_0 B_1}{bb'\sqrt{\mathcal N(\Delta)}}<10^{35}
\]
using Proposition~\ref{prop:fibcross}. This proves
Proposition~\ref{prop:fibheight}.
\hfill$\square$%

\section{The quartic calculation over Fibonacci}
\label{sec:fibunits}
\begin{theorem}\label{thm:fibunits}
The ungraded commutative rank-eight Grothendieck
rings with a Fibonacci object and only one line are
\[
 \Fib^{\boxtimes3},\qquad
 \Fib\boxtimes\mathcal P_7,\qquad
 \Fib\boxtimes\mathcal H_1,\qquad
 \Fib\boxtimes\mathcal E,\qquad
                  \text{\eqref{eq:e8square}} .
\]
In particular all five have odd norm.
\end{theorem}

The field contains $F$. In degrees two, six and
eight use Theorems~\ref{thm:fibquad},
\ref{thm:fibdegree6} and~\ref{thm:fiboct}.
In degree four the odd case follows from
Theorem~\ref{thm:oddquartic}. The constructions
are in Table~\ref{tab:realized}.
For the remaining case we use the preceding two
sections, with no positive conjugate by
Theorem~\ref{thm:fibmoving}. The calculation below
uses only lengths and their quotients. In particular
one need not compute exterior triples of large norm.

\subsection{Two relative units}
Write $X=A^2$, $Y=B^2$. For either parameter, say $X$,
\[
     X=2+\lambda+1/\lambda,\qquad
     \lambda=N/\tau N,\qquad
                X(X-4)=\Delta z^2,\quad z\in\mathcal O .
\]
Indeed $\lambda$ is a totally positive relative
unit and $\lambda-\tau\lambda\in\sqrt\Delta\mathcal O$.
Include $X=4$ but exclude $Y=4$. By
Propositions~\ref{prop:fibcross} and~\ref{prop:fibheight}
the larger and smaller values of $X$ are less than
$10^{70}$ and $1024$ respectively. Both values of
$Y$ are less than $10^{26}$. Let $L$ denote the
product of the two bounds being used.

In a biquadratic field take the two quadratic units
$\lambda\sigma\lambda,\lambda\tau\sigma\lambda$.
Their traces $u,v$ in the fields of discriminants
$d,5d$ are at most $L+1$. Take all the quadratic
solutions as in \cite[\S10.5]{R7}. Then
\[
      X=2+(h\pm j\sqrt5)/2,\qquad
      h^2=(u+2)(v+2),\qquad 5j^2=(u-2)(v-2)
\]
with $h,j$ nonnegative integers. In fact $h$ and
$\pm j\sqrt5$ are the sum and difference of the
two conjugates of $\lambda+1/\lambda$.

In a cyclic field use the generator $w$ of the
positive relative units over $\Z[\mathrm i]$ as
in \cite[\S10.5]{R7}. It is certified again in
\rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}. Write $\lambda=w^i(\sigma w)^j$
with $w>1$ and $|\log\sigma w|\le\log w$.
The two logarithm vectors are perpendicular and
the sum of the absolute values of the two coordinates
of $\log\lambda$ is at most $\log L$. Hence
\[
        (\lfloor w+1/w\rfloor-1)^{\max(|i|,|j|)}
                         \le L .
\]
These two enumerations with the bounds on the
conjugates give $4632$ values of $X$ and $7591$
of $Y$ counted by field.

\subsection{Recovering the reciprocal masses}
Write $X=h n^e u^2$ with $h$ the content in the
basis $1,\phi$, $e=0,1$, $u\in\mathcal O$. The
existence of the decomposition is checked for each
value. Similarly write $Y=k n^{e'}v^2$. We have
\begin{equation}\label{eq:fiurecover}
     J_N=X/a^2,\qquad J_H=Y/b^2,\qquad a+b=1.
\end{equation}
By \eqref{eq:ficglue}, $J_N/J_H$ has square
ideal and is totally positive, so is a square in
$\mathcal O$. Thus $X/Y$ is a square in $F$.
In particular $e=e'$ by taking norms and $h/k$
is a square or five times a square in $\Q$.

The $d$-number $J_N$ has the form $m n^e\phi^{2l}$
for a positive integer $m$, by invariance of the
ideal and the norm parity at five. Therefore $a$
is a positive rational multiple of one of
\[
               \pm u\phi^j,\qquad \pm n u\phi^j .
\]
Both possibilities are needed since the square
root of a rational number in $F$ can be a rational
multiple of $\sqrt5=n/\phi$. Keep totally positive
vectors with ratio to the conjugate in
$(1/680,\phi^2]$, by \eqref{eq:ficmasses} and
\eqref{eq:ficmom}. For $b$ use $v$ in place of
$u$ and lower endpoint $1/4000$. All these
vectors are primitive since $u,v$ are primitive
and prime to $n$.

For two directions $C=c_0+c_1\phi$ and
$B=b_0+b_1\phi$, take $a=q C$, $b=q' B$,
where here $q,q'$ are two positive rational
numbers. If $c_1 b_1<0$, the unique solution is
\[
 q=\frac{b_1}{c_0 b_1-c_1 b_0},\qquad
 q'=\frac{-c_1}{c_0 b_1-c_1 b_0}.
\]
In lowest terms the squares of their numerators
divide $h,k$ respectively, by the integrality in
\eqref{eq:fiurecover}. At five the exponent of
$n$ in $n^{e-2s}$ for $C=\pm n^s u\phi^j$
is at most one, so the same divisibility holds
there. The only other case has both directions
equal to one. Write $a=m/l$ in lowest terms.
Then $m^2\mid h$, $(l-m)^2\mid k$ and $l<12m$
by $t=a>.086$.

Require the index $r$ of \eqref{eq:ficindex}
to be integral. For $C=\pm n^s u\phi^j$ and
$B=\pm n^{s'}v\phi^{j'}$ it equals
\[
                   r=\frac hk\,5^{s'-s}(q'/q)^2.
\]
Use also the bound at the end of
Section~\ref{sec:fibheight}. Apply \eqref{eq:ficmasses},
\eqref{eq:ficmom} on $P,R$, and require
\[
        \Delta\mid T_N=X/a,\quad T_H=Y/b,\quad J_N,\quad J_H .
\]
The two lengths are now known up to interchange
within each pair by their relative traces and norms.
Require integral roots in $K$ and the estimate
$\sum(\partial p)^2\le M_0$ of
Section~\ref{sec:fibheight}. There are $357$
possibilities. Since $D\mid E$, $N_K(N)$ must be
even. Taking also the two separate estimates on
$|\widehat p_N|^2+|\widehat p_H|^2$ at the
conductors nontrivial over $F$, with upper bounds
$1/c$ for odd $c$ and $4/c$ for even $c$, leaves
$192$ possibilities.

\subsection{Comparing with the Perron dimension}
Take a largest conjugate $G=\gamma E$ and
$\xi=G/D$. Use $\xi<1$ and, for each nonidentity
$j$, $j(\xi)<j(G)/j(n)$ from the ordinary relative
lengths. Together with $r\mid m(\xi)$, these are
effective bounds for the positive integral $d$-number
$\xi$. The table gives upper bounds on its trace
and norm, taken over the retained signed lengths
in each field.
\[
\begin{array}{r|r|rr|rr}
 d&\text{signed}&\Tr_K\xi&N_K(\xi)&
                \text{ordinary}&\text{last}\\ \hline
 8 &45&4433&9782192&17&0\\
 12&28&1457&13050&5&0\\
 28&6&203&4800&1&0\\
 15&5&27&190&0&0\\
 20&98&1027&134616&21&2\\
 40&10&691&5472&1&0
\end{array}
\]

Require $D=G/\xi$ integral of even norm and
$D/n$ integral. By triviality of the grading,
$D$ exceeds its three other conjugates. It
exceeds all conjugates of $E$ since there is
no positive conjugate. For each $j$ impose
\[
    D/jD\ \ge\ \rho(f/jf)
       \quad(f=D,E,nH,\quad \rho\in\Gal(K/\Q))
\]
by Perron domination on $U_j$, with strict
inequality for $j=\tau$, $f=E$. For the relative
length $D/n$ require both trace and norm over
$F$ divisible by $\Delta$ by \eqref{eq:fimgram}
in the ordinary order. The trace is strictly
smaller than the norm at both places by positivity
of the two remaining reciprocal entries. This
gives the ordinary column.

For the last column impose, at both even conductors
$c$ nontrivial over $F$ when present,
\[
       c\left(2|\widehat o|^2+|\widehat p_N|^2
                         +|\widehat p_H|^2\right)\le4
\]
by averaging the two signs in \eqref{eq:ficeven}.
The two remaining choices have the same $D$.
In the radical basis $1,\sqrt5,\sqrt{10+2\sqrt5},
\sqrt{10-2\sqrt5}$ it is
\[
                    (1300,580,492,304).
\]
At conductor five the squared modulus of the
transform of $1/D$ is $5/16$, exceeding $1/5$
by Theorem~\ref{li:fourier}. This final contradiction
proves Theorem~\ref{thm:fibunits}.
\hfill$\square$%

\section{An integral subcategory with no nontrivial lines}
\label{sec:perfirr}
\begin{theorem}\label{thm:perfirr}
In an ungraded rank-eight category of irrational
Frobenius--Perron dimension, a nontrivial integral
fusion subcategory contains a nontrivial line.
\end{theorem}
\begin{proof}
Suppose such a subcategory $\cB$ has only one line.
By Theorem~\ref{thm:irrone} its rank is at most six.
As in the proof of Theorem~\ref{thm:perfect}, the lower
ranks and \cite[Theorem~16.1 and Proposition~16.3]{R6}
give $\cB\simeq\Rep G$, where the possibilities for
the group, its order $q$, and the exterior rank $m$
are
\[
        (A_5,60,3),\qquad (\mathrm{PSL}_2(7),168,2).
\]

\paragraph{One exterior component.}
Suppose the exterior simples form an indecomposable
right $\cB$-module category $\cM$. Their dimensions
are $\lambda v_i$ with $v$ a positive primitive integral
vector, by the rank-one projection in the proof of
Lemma~\ref{lem:mass}. Here $\lambda$ is irrational.
Write $M=\lambda^2 v^tv$.
For any exterior $P$ the $\cB$-part of $P^*P$
has dimension $q d_P^2/M$. Comparing dimensions
in $P^*P$ therefore gives
\[
         M/q\in 1+\lambda\Q .
\]
The exterior is also stable under the left action.
By \eqref{eq:avgtrace} at the identity functor,
if the image of this action has dimension $e$, then
$M/q\in q/e+\lambda\Z$. As $q/e$ is a rational
integer by dominance, $e=q$. Thus the module dual
is tensor equivalent to $\Rep G$.

By \cite[\S3.4, Theorem~2]{OstrikMods}, the module
category is that of projective representations of
a subgroup $H\subset G$ for a fixed multiplier.
The dual contains $\Rep H$ as the part on the
identity double coset \cite{OstrikDouble}.
Since $G$ is simple, $H=1$ or $G$. The former
gives rank one. For the latter count the classes
with cyclic centralizer, together with the identity.
Each contributes one to the rank for any multiplier.
Indeed conjugation on the twisted group algebra
permutes the basis lines of a class, and the
stabilizer acts trivially on the line of a
representative when its centralizer is cyclic,
by using powers of a lift of a generator.
For $A_5$ take the classes of orders three, five,
five, and for $\mathrm{PSL}_2(7)$ the two classes
of order seven. Including the identity gives
more than $m$ in both cases.

\paragraph{More than one exterior component.}
We compare two estimates for the same two moments.
Let $k=[K:\Q]\ge2$, $t=\Tr_K(1/E)$ and
$Q=\Tr_K(e(z)/E)$ for the signed second class $z$,
now writing $e$ for the signed dimension character.
Use the canonical positive lifts on $\Rep G$.
In the signed basis the vector
\[
              v=\sum_{h\in\Gal(K/\Q)} h(e)/h(E)
\]
has squared length $t$ by orthogonality of the
distinct dimension rows. Its restriction to $\cB$
is $t$ times the dimension vector. In particular
$t\le1/q$, and $Q$ is the inner product with the
coefficient vector of $z$.

For an ordinary simple module $V$ of degree $n_V$
write $u_V=\Tr_K(1/f_V)/k$. The twist-one projection
in the proof of \eqref{eq:gcdmoment}, now using all
$k$ translates, gives
\[
       t+Q\ \ge\ 3L-1,\qquad
                   L=k\sum_V u_V^2 .
\]
Indeed on the ordinary minus label for $V$ the
projection has coefficient $\sqrt{k}\,u_V$.
This argument uses no commutativity hypothesis.

Restrict the ordinary regular module to $\cB$.
If a column $\chi$ of the group table occurs with
multiplicity $a_\chi$, its centralizer order $c_\chi$
satisfies
\[
   a_\chi=\sum_V n_V [V:\chi],\qquad
   1/c_\chi=\sum_V [V:\chi]u_V .
\]
The second equation is the restriction of the unit
trace averaged over $K$. Thus Cauchy--Schwarz gives
\[
           L\ge k\sum_\chi\frac{1}{a_\chi c_\chi^2}.
\]
Indeed distribute $u_V^2$ over the columns by
placing $n_V[V:\chi]$ copies of $(u_V/n_V)^2$
on column $\chi$. The numbers before squaring
then sum to $1/c_\chi$.

Each column occurs once on $\cB$ itself. For
$\mathrm{PSL}_2(7)$ both exterior components are
singletons, so only the identity column has larger
multiplicity. For $A_5$ there may also be a component
of size two. As in the proof of Theorem~\ref{thm:perfect}
its additional nonidentity column has centralizer
order four. Indeed the other rational column would
require a primitive positive integral pair whose
squared length divides three.

For $\mathrm{PSL}_2(7)$ we now have
\[
        t+Q\ge 6(1/9+1/16+1/64+2/49)-1
                  > 1/168+\sqrt{8/168},
\]
contrary to $Q\le\sqrt{8t}$. For $A_5$ use the
restriction of $v$ to $\cB$. Its contribution to
$Q$ is at most $16t$ by the sum of the five
dimensions $1,3,3,4,5$. On the other three
coordinates $v$ has squared norm $t-60t^2$.
This gives
\[
\begin{aligned}
 t+Q &\le 17t+\sqrt{3t(1-60t)}
             \le \frac{17+\sqrt{469}}{120}\\
     &<6(1/9+1/32+2/25)-1\le t+Q .
\end{aligned}
\]
The two contradictions finish the proof.
\end{proof}

\begin{corollary}\label{cor:simpleleft}
In the ungraded case of irrational dimension with
only one line there are precisely six nonsimple
rings, Nos.~$37,40,66,88,118,130$ of
Table~\ref{tab:realized}. Any further ring beyond
the table with these hypotheses is simple,
commutative and of even norm.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:suboverview},
\ref{thm:perfirr}, \ref{thm:noncommoverview}
and~\ref{thm:oddtotal}. No.~131 has two lines.
\end{proof}
\section{The quartic dimension of the exceptional level twenty-one inclusion}
\label{sec:q24}

We investigate a dimension arising in two different constructions.
One starts with the rank-six extensions of Ising and half-$E_6$.
The other starts with a conformal inclusion.
Write
\[
 r=\sqrt2,\quad h=\sqrt3,\quad
 A=3+2r+2h+rh,\quad B=2+2r+h+rh,\quad C=2+r+h+rh ,
\]
\[
       D_* =4(1+A^2)=144+96r+80h+56rh,\qquad
       K_*=\Q(r,h).
\]
In particular $D_*=(6+2h)(1+C^2)$.
The argument requires no bound on the fusion coefficients.

\begin{theorem}\label{thm:q24}
Every rank-eight complex fusion category of dimension
$\FPdim\cC=D_*$ has a positive spherical conjugate.
Its Grothendieck ring has a central involution $g$ acting
freely. For representatives $1,a,b,c$ of the four pairs the
dimensions are $1,A,B,C$ respectively.
Modulo $g=1$ multiply these numbers in $K_*$.
Modulo $g=-1$ the complete list of possibilities is
\[
\begin{array}{c|ccc|l}
     &a&b&c&\text{relations}\\\hline
 R_{\rm ex}& Q&UQ& U& Q^2=-1,\ U^2=1+2U,\ UQ=QU\\
 R_{\rm mat}& J&JK& K&J^2=K^2=1,\ JK=-KJ\\
 R_{\rm quat}& I&IJ& J&I^2=J^2=-1,\ IJ=-JI .
\end{array}
\]
\end{theorem}

All three occur. We construct the first two in this
section. Theorem~\ref{thm:quaternionconstruction}
constructs the last one directly from its multiplication
rules.

The two projections determine the coefficients by half-sum
and half-difference. For reference the tensor at $g=1$ on
the three nonunit classes is symmetric. We list its entries
by increasing triples of indices $1,2,3$ for $A,B,C$:
\begin{equation}\label{eq:q24sum}
\begin{array}{c|rrrrrrrrrr}
      &111&112&113&122&123&133&222&223&233&333\\\hline
 L    &6&4&4&4&3&2&2&2&2&2 .
\end{array}
\end{equation}
The entries with one index zero are $L_{0ij}=\delta_{ij}$.
This follows by multiplication. The table also verifies
directly that all three prescriptions give based rings,
of multiplicity three. In the two noncommutative examples
the dual is read by taking inverses on the signed generators.
In the first, $U$ is self-dual and $Q^*=-Q$.

\subsection{A choice of eight shortest vectors}
We deduce the existence of a nonidentity line from the
dimension. Put $D=D_*$ and $K=K_*$. We first exclude
a nontrivial grading. In a nontrivial grading the dimension of the neutral
component generates $K$. Its rank is at least four and
each nonempty component affords the four conjugate
dimension rows of the neutral ring in its action.
Thus each of two components has rank four. The rank-four
result \cite[Theorem~3.2]{R4} excludes the required field.
Now use Proposition~\ref{li:fields}, also for the signed
dimension character.

Projection onto the four dimension characters uses the form
$\Tr_K(xy/D)$. In it $1,A,B,C$ are orthogonal of squared
length $1/2$. Identify them with the coordinate vectors in
$\R^4$, doubling the form. An integral element has either
four integral or four strict half-integral coordinates.
Indeed $1,r,h,(r+rh)/2$ are an integral basis, by the
discriminant $8\cdot12\cdot24$. If the radical coordinates
are $z_0,z_r,z_h,z_{rh}$, the first three coordinates in
our new basis are
\[
        z_0-z_h-z_{rh},\qquad z_h-z_{rh},\qquad z_r-z_h,
\]
and the fourth completes the last two to $z_{rh}$.
For the eight simple dimensions, the sum of the outer
products of their vectors is $2I$ by character
orthogonality. Each has squared length at least one,
so all have squared length one.

Because the unit occurs, the number of half-integral
vectors is zero or four by the first diagonal entry.
If zero, we have two copies of each coordinate vector.
Otherwise there is one of each and the four remaining
vectors are orthonormal. The sign vectors up to global
sign in any such tetrad all have the same parity of the
number of negatives, so they are determined by that
parity and Perron positivity. With even parity we have
the simple of dimension $(-1-A+B+C)/2=2\cos(\pi/12)$.
Its product with its dual leaves after the unit a
dimension $1+h$ not expressible in the remaining
nonunit dimensions.

\paragraph{Odd parity.}
Let $X_0=1,X_1,X_2,X_3$ correspond to the coordinate
vectors, and $Y_i$ to the columns $h_i$ of
$H=\tfrac12\mathbf1\mathbf1^{\mathsf t}-I$, where
$\mathbf1$ in this matrix denotes a column of four ones.
The dimensions are all distinct. Thus all simples are
self-dual, and the ring is commutative. They project
on the other four character slots with the same form
in such a way that $X_i$ project to coordinate vectors
and $Y_i$ to $-h_i$. This follows by subtracting the
known projected Gram matrix from the identity.

Use the same basis on these four slots and call their
multiplication tensor $L-2J$, so that $J$ is symmetric
and $J_{0ij}=0$. The three-point coefficients with two
$X$'s and one $Y_k$ are $J(-,-,h_k)$, in particular
nonnegative integers. Now $Y_1$ has dimension
$1+2\cos(\pi/12)$ and
\[
                    Y_1^2=1+X_3,\qquad Y_1Y_2=X_2+X_3.
\]
The first follows by dimensions. For the second
the projected product is $B+C$. Its unit coordinate
vanishes. Any half columns used must therefore come
in pairs $h_0+h_j$, each of which is the sum of the
two nonunit coordinate vectors other than $j$.
This would require $Y_1$, excluded by its square.

Thus $E_1=J(h_1,-,-)$ kills $h_1,h_2$ as well as
the first coordinate, by projecting both products on
the other four slots. Consequently
$E_1=t vv^{\mathsf t}$ with $v=(0,1,1,0)^{\mathsf t}$,
$t$ a nonnegative integer. Since the projection of
$Y_1Y_3$ on dimensions is $A+B$, the same pairing
argument gives $t=0,1$ (the numbers of $X_1,X_2$
are $1-t$ each). Let $G=L(h_1,-,-)-2E_1$.
If $t=0$, this matrix generates the second algebra
just as it generates the first one, since the value of
$h_1$ has degree four. Thus the two tables agree and
the four $X_i$ span a rank-four subcategory, impossible.
If $t=1$ then
\[
      2G=\begin{pmatrix}
      1&-1&1&1\\-1&-1&-1&1\\1&-1&-3&1\\1&1&1&3
      \end{pmatrix}.
\]
The matrix $I-2G^2+G^3$ sends the first coordinate
vector to the third, so is multiplication by the
third basis element. Its third diagonal entry is $-10$.
This gives $[X_2^2:X_2]=(2-10)/2<0$.

\paragraph{The line.}
We have proved the integral-coordinate alternative.
The other simple of dimension one is an involution $g$,
central since on any pair there are only the identity
and the transposition, and duality respects the pair.
It fixes no simple. Indeed a fixed simple of dimension
$x$ gives a module for $1+g$ by trivializing the pointed
associator on its one-object orbit. The internal product
over that algebra with the dual module gives integrality
of $x^2/2$, whereas $A,B,C$ are units. Thus the four
pairs are free. All products modulo $g=1$ are forced by
the four independent dimensions.

\subsection{Three quadratic units and spherical descent}
Choose the positive lift of $g$ and use products with
it as the other lifts in the chosen pairs. The signed
lift of $g$ commutes with every simple lift since
dimensions are nonzero. In the signed order at $g=1$
the four dimension rows are a full set of characters
and the four representatives are self-dual. This order
is a field rationally, with orthonormal basis of size
four for the unit coefficient. Its four lengths are
the conjugates of $E/2$. The structure constants are
bounded in absolute value by those of $L$. Consequently
\begin{equation}\label{eq:q24trace}
  \Tr_K(1/E)=1/2,\qquad \Tr_K E\le576,\qquad
             M=\sqrt{N_K(E)}\in384\Z_{>0}.
\end{equation}
Indeed twice the sum of the squares of the four
multiplication matrices is the middle trace, counting
entries individually. For the last assertion use
the character determinant, which is rational since
the regular action of the Klein group is even.
Use also $E/D$ integral and $N_K(D)=384^2$.

Write $p=1/D$, $q=1/E$ and use unnormalized Fourier
coefficients indexed by the conductor. Directly
\begin{equation}\label{eq:q24four}
 \begin{array}{c|rrrr}
               & p&Ap&Bp&Cp\\\hline
  \text{constant}&1/2&0&0&0\\
  8&0&0&1/\sqrt8&-1/\sqrt8\\
 12&-1/\sqrt{12}&1/\sqrt{12}&-1/\sqrt{12}&0\\
 24&-1/\sqrt{24}&-1/\sqrt{24}&0&2/\sqrt{24}
 \end{array}
\end{equation}
In particular
$\sqrt{24}\,|\widehat q_{24}|\le1$
by the two-column projection of \cite[proof of Lemma~7.3]{R7}.
Only the signed and ordinary dimension orbits are used
in that estimate: the compressed contraction after
scaling has upper left entry of modulus
$\sqrt{24}\,|\widehat q_{24}|/2$, off-diagonal entries
of modulus $1/\sqrt2$, and other diagonal entry zero.

In the subfields of discriminants $8,12,24$ the totally
positive units are generated respectively by
\[
        u=3+2r,\quad v=2+h,\quad w=5+2rh .
\]
The relative norm of $E$ to each subfield is $M$
times a totally positive unit, since its absolute norm
is $M^2$ and the ideal is invariant. Multiply the three
relative norms. We obtain
\[
                 E^2=M u^i v^j w^l .
\]
Put $a_0=u^i+u^{-i}, b_0=v^j+v^{-j}, c_0=w^l+w^{-l}$.
Multiplying the two traces in \eqref{eq:q24trace}
and using the reciprocal trace to set the scale gives
\begin{align*}
       a_0 b_0+a_0c_0+b_0c_0 &\le284,\\
 M&=\left(\sqrt{(a_0+2)(b_0+2)(c_0+2)}
        \ \pm\sqrt{(a_0-2)(b_0-2)(c_0-2)}\right)^2 .
\end{align*}
Indeed the four conjugates divided by $\sqrt M$ are
the four products of square roots with an even number
inverted. These formulas follow by adding and subtracting
the two products of the three binomials.
The table gives the values of $M$ in the divisibility
test, in order of increasing $b_0$ within each row.
\[
\begin{array}{cc|l|l}
 c_0&a_0& b_0 & M\\\hline
 2&2&2,4,14,52&64,96,256,864\\
 2&6&2,4,14&128,192,512\\
 2&34&2,4&576,864\\
 10&2&2,4,14&192,288,768\\
 10&6&2,4,14&384,\ (256,1024),\ (384,3456)
\end{array}
\]
Only $768$ in the fourth line and the three multiples
of $384$ in the last remain. In both cases with a
zero exponent the magnitude of $\widehat q_{24}$ is
$1/\sqrt6$, by pairing the terms at $w^{1/2}$ and
$w^{-1/2}$. With $M=3456$ the conjugates are those
of $1152/D$, also exceeding the bound on the reciprocal
transform ($56rh/288$). The last possibility gives
precisely the conjugates of $D$. Transport to $E=D$,
giving the assertion on spherical structure.

\subsection{Consequences of equality in two projections}
Work in the positive conjugate. Write $\epsilon=\nu_2(g)$,
$t_X=\nu_2(X)+\nu_2(gX)$ for $X=a,b,c$.
The induction constituents for the four dimension
rows are exactly the labels at $g=1$. For each of
the three nonconstant modes let $v_j$ be the unit
vector with coordinates $\pm1/2$ on these four labels,
according to its character. It satisfies
$(v_j,Sv_j)=\widehat p_j$. At $12$ and $24$ the
projection to twist one has attained its norm bound
on $v_j$ alone. Thus
\begin{enumerate}
\item all remaining codegrees are in $\Q(r)$, by the
entries $1/f$ of $S$ from the vacuum and their
conjugates;
\item $(v_j,ST^2S v_j)=0$ at these two modes, by the
disjoint local supports at two of the two compressions
(Lemma~\ref{li:shell}).
\end{enumerate}
For the second statement one may also use
$2\sqrt j\,|\widehat p_j|+\sqrt j\,|\widehat y_j|\le2$
for the second transform in the positive center.
By \eqref{eq:q24four} this gives
\[
        t_a-t_b=1+\epsilon,\qquad
                -t_a+2t_c=1+\epsilon .
\]
Each $t_X$ is $0,2$ or $-2$, since the pair is fixed
or exchanged by duality. Hence
\begin{equation}\label{eq:q24signs}
       (t_a,t_b,t_c)=
       \begin{cases}
          (2,0,2)&\epsilon=1,\\
          (0,0,0)&\epsilon=-1 .
       \end{cases}
\end{equation}

\paragraph{A matrix algebra.}
In the noncommutative case the negative sector is
$M_2(\C)$ with trace form half the matrix trace
after projecting and doubling. In fact its codegree is
four and $a,b,c$ project to mutually orthogonal
traceless matrices of squared Frobenius norm two.
Each is Hermitian or skew-Hermitian according to
duality on its pair. It squares to $I$ or $-I$ by
the traceless matrix identity. The three anticommute,
and the product of two is the third up to sign by
orthogonality and the integral coefficients in the
negative sector. Thus one or three pairs are exchanged
by duality. Now $cc^*$ has multiplicity one on
each of the six nonlines by \eqref{eq:q24sum}.
Every self-dual simple has positive second indicator
if it occurs there by \cite[Lemma~3.6]{R7}.
By \eqref{eq:q24signs} either just the middle pair
is exchanged, yielding $R_{\rm mat}$, or all three
are exchanged, yielding $R_{\rm quat}$. Changing
a representative absorbs the product sign.

\paragraph{The remaining commutative case.}
Let $H_i$ denote the four squared lengths for $1,a,b,c$
in the negative sector. Their full codegrees are $2H_i$
and divide $D$. Thus the $H_i$ are totally positive
$d$-numbers in $\Q(r)$, with
\[
       v_2(H_i)\le5/2,\qquad v_3(H_i)\le1/2,
              \qquad \sum 1/H_i=1,
\]
and no other prime support. Since three is unramified
in $\Q(r)$ it does not occur. The possible values are
\[
               2,\quad4,\quad2(2\pm r),\quad4(2\pm r).
\]
Indeed write a positive generator of the ideal as
$2^m$ or $2^m(2+r)$, and allow powers of $3+2r$
as unit. Both conjugates must be greater than one.
The two values $2(2\pm r)$ would occur together and
their reciprocals already sum to one, leaving no room
for the other two lengths. The reciprocal sum thus
gives $k=0,1,2$ conjugate pairs
$4(2\pm r)$ with all other lengths four.

If $\epsilon=1$, the second transform at eight has
modulus $2/\sqrt8$ by \eqref{eq:q24four} and
\eqref{eq:q24signs}. By the same disjoint local
supports, $Sv_8$ is zero on twist one. So $k=0$.
Whenever $k=0$ the four negative multiplication
matrices have total squared length sixteen. Entries
in the unit slices cost ten, and the six entries
on distinct nonunits are odd by \eqref{eq:q24sum},
so they exhaust the norm. Thus $cc^*$ again forces
positive signs for all self-dual nonlines. Since
the coefficient on the three distinct nonunits is
odd, duality exchanges an even number of pairs:
otherwise it negates the negative coefficient tensor
on this triple. This contradicts \eqref{eq:q24signs}
for either sign of $g$.

So $\epsilon=-1$. Write $e_j$ for the negative basis
element of index $j=1,2,3$ and let $R$ be the tensor
of unit coefficients of the triple products in the
negative sector. Its entry $R_{jji}$ vanishes if $i$
is exchanged with its translate. If $i$ is self-dual,
\[
                   R_{jji}\equiv L_{jji}\pmod4.
\]
In fact the two multiplicities on its pair in
$X_jX_j^*$ have to be even: an odd one makes both odd
and forces both signs positive. Take their difference,
which is $R_{jji}$ up to sign. For each self-dual
$i$ the diagonal $L_{ijj}$ in \eqref{eq:q24sum}
has two entries equal to two modulo four, one at
$j=i$. Thus each such $i$ costs at least $4+3\cdot4$
in squared length, besides the previous sixteen.
But $\sum_i H_i=16+8k$. It follows that $k=2$,
just one pair is self-dual, and equality holds throughout.

Call its representative $U$ and choose its sign so
$U^2=1+2U$ at $g=-1$. Among the other two take $Q$ at
the index $j$ with $4\mid L_{ijj}$. Then $Q^2=-1$,
and the remaining representative can be taken as
$P=UQ$, using again the tensor on distinct indices.
It remains to prove that $U$ has dimension $C$.

\subsection{Identifying the self-dual pair}
Let $Z$ be any simple of the positive center. Write
$m,A_0,B_0,C_0$ for the multiplicities in $FZ$ added
on the four pairs, respectively. Introduce three integers
\begin{equation}\label{eq:XYZ24}
 x=B_0-C_0,\qquad y=A_0-B_0-m,\qquad
                         z=2C_0-A_0-m .
\end{equation}
By \eqref{eq:q24four} these give
\[
 (S v_8)_Z=\frac{x}{2\sqrt8},\quad
 (S v_{12})_Z=\frac y{2\sqrt{12}},\quad
 (S v_{24})_Z=\frac z{2\sqrt{24}},\qquad
 S_{1Z}=\frac m8+\frac x{4\sqrt8}+
                 \frac y{4\sqrt{12}}+\frac z{4\sqrt{24}} .
\]
Label the four negative characters by $\delta,\lambda=\pm1$,
with $U=1+\delta r$, $Q=i\lambda$.
Write $N_{\delta,\lambda}$ for the corresponding induction
labels. Their entries at the vacuum are $(2-\delta r)/16$.
Consequently they have $(m,x,y,z)=(1,-\delta,0,0)$.
Let $\pi$ project onto twist one and set
$n=\tfrac12\sum_{\delta,\lambda}\delta e_{N_{\delta,\lambda}}$.
The four entries of $Sv_8$ at these labels already
attain the bound of Lemma~\ref{li:projection}, so
$\pi Sv_8=-n/\sqrt8$. On the twist-one space of
diagonal type $\chi_8$, the quadratic character of
conductor eight, $\pi S\pi$ has norm at most $1/\sqrt8$
and preserves the type since $S$ inverts diagonal
characters. Equality on $v_8$ gives
$\pi S^*\pi Sv_8=v_8/8$. As $S$ is symmetric and
both vectors are real, $\pi Sn=-v_8/\sqrt8$.

Take $N=N_{+,\lambda}$ and put $t=[FN:U]-[FN:gU]$.
Since $N$ occurs once in $I(1)$ and
$\dim N=D(2-r)/16=1+A+C$, rational independence
shows that $FN$ consists of the unit and one
representative of each of the $a$- and $c$-pairs.
Evaluate the negative characters on $FN$.
The $Q,P$ terms cancel on summing over $\lambda'$, so
\[
 0=2(Sn)_N=\sum_{\delta'=\pm1}\delta'
   \frac{2-\delta'r}{8}\big(1+t(1+\delta'r)\big)
   =\frac r4(t-1).
\]
Thus $U$ occurs and cannot belong to the $b$-pair.

Write $V=ST^2S$ and $s=\nu_2(U)$. By
\eqref{eq:q24signs} the second indicator class is
$(1-g)(1+sU)$. For any $N=N_{\delta,\lambda}$ and
vacuum translate $P_\sigma$, with $d_X=\dim X$, the insertion formula
in \cite[(2.5) and Lemma~7.1]{R7} gives
\[
 V_{N,P_\sigma}=\sum_X\nu_2^N(X)\,\sigma(d_X/D)
              =\sigma(V_{N,1}),\qquad
 V_{N,1}=\frac{2-\delta r}{8}\big(1+s(1+\delta r)\big).
\]
Indeed $\nu_2^N(X)$ is integral since rotation on
$\Hom(FN,X^{\otimes2})$ is an involution by $\theta_N=1$.
For the last equality evaluate the ordinary indicator
class at the negative character and multiply by
$S_{1,N}$. If $s=-1$ then $V_{N,1}=(1-\delta r)/4$
and $(Vv_8)_N=-\delta r/2$. These four entries alone
have squared norm two, contrary to unitarity.
Thus $s=1$ and $V_{N,1}=1/4$.

Suppose $U=a$, so $Q=b$ and $P=c$ up to translation.
For $N=N_{+,\lambda}$ we have $FN=1+U+P'$ with
$P'=P$ or $gP$, and
\[
 \sum_X\nu_2^N(X)d_X=D/4=1+A^2=2+6A+4B+4C .
\]
The coefficient of $C$ gives
$\nu_2^N(P)+\nu_2^N(gP)=4$. But combining
$P^2=-1-2U$ at $g=-1$ with \eqref{eq:q24sum} gives
\[
          P^2=(gP)^2=g+2gU+Q+gQ+P+gP .
\]
Only $P'$ is common to $FN$ and this square, once
in each. Both rotation traces therefore have absolute
value one, a contradiction. Thus $U=c$ up to
translation, completing the exclusions of
Theorem~\ref{thm:q24}.

\subsection{The first two realizations}
For $R_{\rm mat}$ apply the construction in
\cite[Theorem~22.1 and (22.4)]{R6}.
It realizes the indicated dual of the quartic half-$E_6$
extension. For $R_{\rm ex}$ use the connected \'etale
algebra $L$ from the conformal embedding
$\SU(3)_{21}\subset(E_7)_1$, with
$\cM=\SU(3)_{21}$. We explain how to identify the
answer using just the branching and our theorem.

Write $j$ for cyclic permutation of the affine Dynkin
labels. By \cite[Table~2.1]{Gan21} the two local modules
restrict to the four $j$-orbits represented by
$(0,0),(4,4),(6,6),(10,10)$, and the four represented
by $(0,6),(4,7)$ and their duals, respectively.
All eight are free orbits, all branching multiplicities
one. The local category has dimension two. In
$Z(\cM_L)=\cM\boxtimes(\cM_L^0)^{\rm rev,br}$
the multiplicities in induction of the unit are exactly
these branching multiplicities, by adjunction with
the free module functor
\cite[Corollary~3.30 and Remark~3.31(i)]{DMNO}.
So $\cM_L$ has commutative ring of rank $24$.

The grading by triality descends to $\cM_L$ since $L$
is neutral. On the complexified ring, multiply each
class by the cube root corresponding to its degree.
On the characters this automorphism has no fixed
point. Indeed on free module classes the character
is the modular character at the corresponding branching
weight by the center description, and triality
multiplication permutes these by $j$ or $j^{-1}$
by the simple current formula. The trace is therefore
zero, giving eight simples in each degree. Using the
Weyl formula and the dimension formula for local modules
the neutral component has dimension
\[
 \frac{\sqrt{2\dim\cM}}{3}
     =\frac{8\sqrt6}
         {(2\sin(\pi/24))^2\,2\sin(\pi/12)}=D_* .
\]
It has commutative ring, hence gives $R_{\rm ex}$.%

\section{The quaternion case and a modular category of rank twenty}
\label{sec:q20}

Keep $D=D_*$ and put $L=D/\sqrt2$. Write
$\xi=\exp(2\pi i/8)$, $\omega=\exp(2\pi i/3)$ and
$\zeta_n=\exp(2\pi i/n)$. We give a criterion that uses
only dimensions, twists and a single algebra. We will
derive the rank as well as the orders of the twists.
In particular no classification of modular representations
at a specified level is needed.

\begin{theorem}\label{thm:q20}
The ring $R_{\rm quat}$ of Theorem~\ref{thm:q24} admits
a complex categorification if and only if there exists
a pseudo-unitary modular category $\cB$ of rank twenty
with the following properties.
The normalized dimensions $q=d/L$ and the twists are as
in the table. In the first line use all four embeddings
of $K_*$ and in the fourth line use both signs.
\[
\begin{array}{c|c|l|r}
 &q&\text{twists, with repetitions}&\text{count}\\\hline
 A_\sigma&\sqrt2/\sigma(D)&1&4\\
 W&\sqrt2/4&i&1\\
 H&1/4&\zeta_{32}^{3} i^j,\quad 0\le j<4&4\\
 &1/(2\sqrt6)\pm1/(4\sqrt3)&\omega^2&2\\
 &1/(2\sqrt6)&-i,\ -i\omega^2,\ -i\omega^2&3\\
 &1/(4\sqrt3)&-1,\ -\omega^2,\ -\omega^2,\
                                \xi^{-1},\ \xi^{-1}&5\\
 &1/(2\sqrt3)&\xi^{-1}\omega^2&1
\end{array}
\]
The direct sum $\bigoplus_\sigma A_\sigma$ admits a
connected \'etale algebra structure.
\end{theorem}

\subsection{The central line}
Suppose $R_{\rm quat}$ is realized. Take the positive
conjugate. For now work in the full center and write
$S^0$ for its modular matrix, $A_\sigma$ for the four
vacuum translates and $M$ for the matrix label. Put
$s=I(1),\,w=I(g)$ as vectors. The induction formulas give
\[
   s=\sum_\sigma e_{A_\sigma}+2e_M,\quad
   S^0 s=s,\quad S^0w=s-4e_M,\quad S^0 e_M=(s-w)/4.
\]
The supports of $s,w$ are disjoint. Indeed $g$ has
indicator $-1$ and hence the twists on $w$ are $\pm i$
by the indicator formula and equality in the triangle
inequality. The norm squared of $w$ is eight, four
at each twist, the latter by the first indicator and
the equations above. More explicitly $S^0w$ is supported
at twist one, so $w^{\mathsf t}T w=(S^0w)^{\mathsf t}
T^{-1}S^0 T^{-1}(S^0w)=0$.

Some entry of $w$ is one. Indeed the argument with
$z_2$ in the proof of Theorem~\ref{thm:orbitfive}
gives $\sum_Z\nu_2(Z)w_Z=[(1-g)^2:g]=-2$.
Two doubles would contribute a multiple of four by
self-duality on the two twists.

Use $m,x,y,z$ of \eqref{eq:XYZ24}. The three nonline
totals in $FZ$ are even, since $FZ$ is central in the
ring and the images of $a,b,c$ in the matrix block
span the traceless part. All conjugates of $S^0_{1Z}$
are positive for $Z$ over $g$. Indeed $S^0w$ is rational,
so Galois acts by positive permutations on $w$.
At an entry one the constant term in $S^0_{1Z}$
is $1/8$. Each of its three other radical terms must
have absolute value less than this, by pairing the four
conjugates. Hence $x=0$ and $y,z=\pm1$, by parity.
This gives the four conjugates of $1/D$. Moving to the
smallest of these we find a central line $G$ over $g$.
It has order two since the universal grading is trivial.

Reverse the braiding of the center if necessary, so that
$\theta_G=-i$. The line generates a nondegenerate
semion category and the center splits as its product
with the centralizer $\cB$ \cite{DGNOaction}.
All $A_\sigma$ centralize $G$ by Galois transport from
the unit. The images $GA_\sigma$ account for the four
single entries of $w$ at $-i$. Since $M$ has monodromy
$-1$ against $G$ by its character at $g$, the label
$W=GM$ in $\cB$ has twist $i$ and gives the remaining
double. The multiplicative central charge of $\cB$
is $\xi$. From here on use its normalized $S$,
with $STS=\xi T^{-1}ST^{-1}$, and $q_Z=S_{1Z}$.

\subsection{Three vectors on the vacuum orbit}
On the four $A_\sigma$ take the orthonormal vectors
$e,f,u,v$ given by half the signs of $1,r,h,rh$,
respectively, under the four embeddings.
On $e,e_W$ the matrix of $S$ is
$\tfrac1{\sqrt2}\left(\begin{smallmatrix}1&1\\1&-1
\end{smallmatrix}\right)$, by the preceding formulas.
All other simples apart from these five labels will
be called pure. On them $m=0$. Write $(X,Y,Z)$ for
the three integers $(x/2,y/2,z/2)$ of a pure label.
The columns from the vacuum translates in the full
center give the following in $\cB$:
\[
\begin{array}{c|ccc}
 & Sf&Su&Sv\\ \hline
 \text{vacuum orbit}&0&-u/\sqrt6&-v/\sqrt{12}\\
 W&0&0&0\\
 \text{pure}&X/2&Y/\sqrt6&Z/\sqrt{12}
\end{array}
\qquad
 q_{\rm pure}=\frac X4+\frac{Y}{2\sqrt6}+
                                \frac Z{4\sqrt3}.
\]
In particular
\begin{equation}\label{eq:q20weights}
             \sum X^2=4,\qquad\sum Y^2=5,\qquad\sum Z^2=11
\end{equation}
over pure simples. The twists for $Y\ne0$ and $Z\ne0$
divide twelve and twenty-four, respectively, by the
two saturated compressions in the preceding section.
Neither $1$ nor $i$ can occur there, since the full
center counts each entry at $\theta$ and $-i\theta$
with half the squared mass and the vacuum orbit exhausts
the projection at one.

\paragraph{Separating $X$.}
View $f$ first in the full center, with trivial semion
coordinate. If $P_1 S^0 f\ne0$, any contribution at one
comes from pure labels and costs at least $1/8$.
Thus the projection is saturated. By
Lemma~\ref{lem:dyadicweights} all support is at eighth
roots, and at each root the squared mass is exactly
$1/8$, since $(f,S^0f)=0$.
There can be no mixing of $X$ with $Y,Z$. Indeed the
Galois change $h\mapsto-h$ fixing $r$ preserves these
twists by the square law and changes the relative sign
of the $X$ term against the two others. This would require
two distinct labels of nonzero $X$ there.

If $P_1 S^0 f=0$, no support at all is possible on
twists dividing $24$. To see this, the only primes
are two and three by Cauchy's theorem. In the notation
of Lemma~\ref{lem:dyadicweights}, $AC f=0$ and $A^2$
is the projection onto level eight at two. On level
three at three, the unramified compression $C$ has
eigenvalues $1,-1/3$. Thus the simultaneous projection
of $f$ onto these two levels vanishes. Equivalently,
$S^0 f$ has no support at order dividing $24$.
Indeed the squared norm on this support is the expectation
of the lower unipotent average at multiples of $24$
on $f$. On upper invariants of its diagonal type this
is the projection to the stated levels, as in the proof
of Lemma~\ref{lem:dyadicweights}.

In either case $X$ occurs alone. A single $X=2$ would
give $Sf$ equal to a basis vector and the $f,f$ entry
of $STS$ would be nonzero. Thus we have four labels
$H$ with $X=1$ and $Sf=\tfrac12\sum_H e_H$.

\subsection{An integral projection and its three pairs}
Let $\alpha$ fix $r$ and negate $h$. On the pure
square of the fusion matrix of $A_\alpha$ the Verlinde
formula gives
\[
  (X,Y,Z)
  \begin{pmatrix}9&7&5\\7&6&4\\5&4&3\end{pmatrix}
      (X',Y',Z')^{\mathsf t}-I+2P ,
\]
where $P$ is orthogonal projection on the image by $S$
of the three-dimensional zero-sum space on $H$. Here
the first term denotes the matrix with the indicated
bilinear entries. To check it, start at eigenvalue $-1$.
The pure eigenvalues are $-1$ except for $+1$ at $H$.
The column at $W$ vanishes on the pure rows.
For the four low columns use
\[
 V_\sigma=\left(\frac{\sigma(r)}{4r},
    \frac{\sigma(h)}{2h\sqrt6},
    \frac{\sigma(rh)}{4rh\sqrt3}\right),\qquad
 \sum_\sigma \left(1+\frac{\sigma(D)}{\sigma\alpha(D)}\right)
 V_\sigma^{\mathsf t} V_\sigma
 =\begin{pmatrix}9&7&5\\7&6&4\\5&4&3\end{pmatrix}.
\]
The common sum from $H$ has image $f$, leaving $P$ on
the pure square. By symmetry of $S$ one can equivalently
take the conjugate image, since the projection is real.

Now $J=2P$ is integral, $J^2=2J$, and $J$ kills the
positive dimension vector. A diagonal two would leave no
other entry in its row. A diagonal one requires exactly
one more entry of modulus one, necessarily $-1$ between
two equal dimensions. Thus $J$ consists of three disjoint
difference blocks and zeros.

Let $V$ be the span of the matched differences inside
$H$, and $U$ its orthogonal complement on $H$. No
$H$ can be matched outside, by its dimension. The
compression of $S$ to $H$ has product with its adjoint
equal to the projection on $V$. By symmetry this holds
in the other order too. Thus $S$ preserves $V$ and sends
$U$ off $H$. But
\[
                  S T S f=\xi T^{-1}Sf
\]
is supported on $H$ with no zero entry.
It follows that $TSf\in V$. Therefore all four $H$'s
are matched inside, and their twists are $a,-a,b,-b$
in matched order. The third difference, normalized to
length one, is denoted $d$. The image of $U$ is
$\langle f,d\rangle$.

\paragraph{The six-dimensional calculation.}
In the normalized pair sums and the basis $f,d$ the
map to $U$ has matrix
\[
       R\operatorname{diag}(1,\gamma),\qquad
       R=2^{-1/2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
Here $|\gamma|=1$ and $\gamma^2=\pm1$ since $S^2$ is
duality. Denote the restriction on $V$ by $M_0$ in
normalized difference coordinates. Put $B=\operatorname{diag}(a,b)$.
The $U,U$ part of the modular relation is exactly
\begin{equation}\label{eq:q20block}
 M_0=\xi^{-1} B R\operatorname{diag}(1,\gamma^2\lambda)
                                   R^{\mathsf t} B ,
\end{equation}
where $\lambda$ is the average twist of the last matched
pair. Unitarity forces $|\lambda|=1$, hence both twists
are $\lambda$, of order dividing $24$.

We give the Galois argument determining the larger
conductor. Linearize $T$ by $\zeta_{24}^{-1}$.
The twist permutation at a unit $k$ raises twists to
$k^2$, since $k^2\equiv1\bmod24$ \cite{nearDLN}.
On $H$ it has positive signs as $q_H=1/4$.
The square orbit of a root of order $2^m3^n$ has size
$2^{\max(0,m-3)}3^{\max(0,n-1)}$. Thus $m\le5$ and
$n\le1$, since a ternary orbit of length three with
its negatives would require six labels.

Use $k=37$, congruent to $5$ modulo $32$ and to $1$
modulo $3$, so the ternary parts are fixed.
The permutation interchanges the two matched pairs.
Indeed the entries from one fixed member of the
outside pair to $H$ are $\pm\gamma/(2\sqrt2)$, with
opposite signs on the two pairs. They change sign under
this automorphism. If $m\le4$, we can therefore set $b=a$
by ordering the pairs. On $V$ the permutation is then
the interchange, multiplied by $+1$ for $m\le3$ or
by $-1$ for $m=4$. But the eigenvalue of $M_0$ on
$(1,1)$ is $a^2/\xi$ by \eqref{eq:q20block}. It changes
sign for $m\le3$ and stays fixed for $m=4$, the opposite
of the required action on the rows.

It follows that $m=5$. All four twists have the same
ternary part. This part is trivial, since the level at
three is at most three and the projection of $S^0 f$
on trivial ternary twist has squared norm at least
$1/9$ by the unramified compression. We may take $b=ia$.
All four $H$'s are self-dual, so $\gamma^2=1$ and
$M_0^2=I$. Squaring \eqref{eq:q20block} gives
\begin{equation}\label{eq:q20a}
                  a^4\lambda=i.
\end{equation}
In particular $\lambda$ is primitive of order eight.
The outside pair has $Y=0$ by twist support, and
consists of two equal positive values of $Z$.

\subsection{Two small weighted twist sums}
Let the $u$-distribution be the squared coordinates of
$Su$ multiplied by six, adding the four vacuum entries
as weight one. Define the $v$-distribution similarly
using twelve. For each, one third of the weight has
trivial ternary twist. This follows in the full center
from the primitive character at level three. On the
$S$-image the trivial upper-unipotent projection has
squared norm $1/3$ by cancellation of units. For $v$
half the weight has dyadic part a fourth root. In fact
at conductor eight the proof of
Lemma~\ref{lem:dyadicweights} gives squared mass $1/8$
at each fourth root before imposing any ternary
condition. The calculation there for fourth roots is
unchanged for the odd primitive character at eight,
since its value at five is still $-1$. Passing to
$\cB$ preserves the total at fourth roots. Applied
also after retaining only trivial ternary twist, it
gives weight two out of the four at trivial ternary
twist. Equivalently one can use the full-center
projection at the two twists $1,-1$ and their multiples
by $i$.

Consequently for $u$ the two weights with trivial
ternary twist are at $1$ and at $t=-1$ or $-i$.
For $v$ we have $1$ and some $t'=-1$ or $-i$,
and two primitive eighths, necessarily the pair
$\lambda,\lambda$ of the last paragraph with $Z=1$.
The sums of the twists in the two distributions, with
weights, are $-\sqrt6\,\xi$ and $-\sqrt{12}\,\xi$
by $STS$.

For $u$, let $P,Q$ be the sums of the fourth roots
multiplying $\omega,\omega^2$. Comparing coefficients in
$\Q(i,h)$ gives
\[
       1+t+P\omega+Q\omega^2=-h(1+i),\qquad
                  P=t+i,\quad Q=2+t-i.
\]
In each case four terms are required and determined,
by adding absolute values of real and imaginary parts.
For $v$, the fourth-root terms sum to zero since
$\xi$ is outside $\Q(i,h)$. Hence $P'=Q'=1+t'$
for those terms. For the primitive eighths divide by
$\xi$ and put $c=2\lambda/\xi$. The two corresponding
sums of fourth roots are $c+2i,c-2i$. They have only
four terms between them. Thus, with $\sigma=\pm1$,
\begin{equation}\label{eq:q20odd}
 \lambda=\sigma i\xi,\qquad
 \text{the other four primitive parts occur at }
                             \lambda\omega^\sigma .
\end{equation}

\paragraph{The indicator of $W$.}
The eigenvalues of $N_W$ are $\sigma'(D)/4$ on
$A_{\sigma'}$, $-2$ at $W$, and zero elsewhere.
In particular $[W^2:W]=576/32-1=17$ and
$\nu_2(W)=1$ by \cite[Lemma~3.6]{R7}.
Write $F_k,U_k,V_k$ for the means of $\theta^k$
in the $H,u,v$ distributions. Put $B_k=(1+i^k)/2$.
The modular indicator formula \cite{NS} gives
\begin{align}
 \nu_k(W)={}&9(|B_k|^2+|F_k|^2+|U_k|^2+|V_k|^2)
                       -|1-i^k|^2/8 \notag\\
 &+12r\Re(B_k\overline F_k+U_k\overline V_k)
   +10h\Re(B_k\overline U_k+F_k\overline V_k)\notag\\
 &+7rh\Re(B_k\overline V_k+F_k\overline U_k).
                       \label{eq:q20nu}
\end{align}
Indeed apply $N_W$ as a Hermitian form to $T^k q$.
In $S T^k q$ the four low entries are the signed
sums of $B_k,F_k,U_k,V_k$ divided by four, with
the signs of $1,r,h,rh$. The entry at $W$ is
$(1-i^k)/4$. In forming the sums there are no
$YZ$ cross terms, since each twist fiber has
$\sum YZ=0$ by the Galois change of $r$ fixing $h$
and the square law at $24$.

Here $F_2=B_2=0$ and $U_2=1/3$ or zero for $t=-1$
or $-i$, respectively. The contribution to $12V_2$
from the primitive eighth parts is $-2\sigma h$.
The other part is in $\Z[\omega]$.
Since $|V_2|^2$ is in $\Q(h)$ and $\Re V_2$ cannot
vanish, the term in $r$ forces $U_2=0$. We obtain
$|12V_2|^2=24$. If $t'=-i$, the four terms making
$P'=Q'=1-i$ would contribute zero to the second
moment, as would $1,-i$. So $t'=-1$.
The remaining fourth-root factors at nontrivial ternary
twist form two opposite pairs since $P'=Q'=0$.
Write their second moment together with $1,-1$ as
$2+2m\omega+2n\omega^2$, where $|m|+|n|\le2$.
The norm equation with $-2\sigma h$ gives
$m+n=2,\ |m-n|=2$. Thus the four twists are two
copies each of $\omega^\tau,-\omega^\tau$,
$\tau=\pm1$.

Now
\[
  B_4=1,\quad F_4=\sigma\xi^{-1},\quad U_4=-i/h,
       \quad V_4=(\omega^\tau-\omega^\sigma)/3 .
\]
If $\tau=-\sigma$, the coefficient of $r$ in
\eqref{eq:q20nu} is $-4\tau-5\sigma\tau$, nonzero.
This contradicts $\nu_4(W)\in\Z[i]$, so $\tau=\sigma$.

\subsection{A mixed pair is necessary}
The weighted twist distributions are
\[
\begin{array}{c|l}
u& 1,\ -i,\ 2[\omega^2],\ 2[-i\omega^2]\\
v& 1,\ -1,\ 2[\omega^\sigma],\ 2[-\omega^\sigma],\
                       2[\lambda],\ 4[\lambda\omega^\sigma].
\end{array}
\]
At a pure label with both $Y,Z$ nonzero the twist
must be common to the two rows. This is possible only
at $\omega^2$ with $\sigma=-1$. We prove there is such
a label.

Suppose there is none. There are five labels with
$Y=1$, and $Y$ vanishes elsewhere. Write $b$ for their
sum vector. Since $Su=(-u+b)/\sqrt6$, we have
$Sb=(5u+b)/\sqrt6$. In particular the orthogonal
projection $P_b$ onto the span of the five $S$-columns
indexed by those labels takes $b$ to a vector with
zero entries on the $Z$-labels. This follows by
projecting $S^*b$ onto the five coordinates and
applying $S$ again.

Take $\beta$ changing $r$ and fixing $h$. This time
$N_{A_\beta}$ on pure labels has eigenvalue $-1$
in the Verlinde formula except at the five $Y$-labels,
where it is $+1$. Repeat the calculation of the
bilinear matrix with $\beta$ in place of $\alpha$.
Its $Y,Z$ entry is $5/3$. Summing the five rows
against the label $Z=1$ at twist $-1$ thus gives
$25/3$, since the term $2P_b$ contributes zero.
This contradicts integrality.

We conclude that $\sigma=-1$ and that at $\omega^2$
we have $(Y,Z)=(1,\pm1)$, using Galois symmetry and
positivity. This determines everything in the theorem
by \eqref{eq:q20a} and \eqref{eq:q20odd}, except that
the last label might be replaced by four of half
its dimension at the same twist.

\subsection{Ruling out four equal labels}
Here we use only two commutations in the congruence
group. Assume we have four labels in place of the last
one. Remove the invariant plane on $e,e_W$ and the
six-dimensional space on $H,f,d$. Use linear
$\widetilde T=\zeta_{24}^{-1}T$. The remaining twists
of $\widetilde T$, given by exponents at $24$, are
\[
\begin{array}{c|rrrrrrrr}
          &23&15&3&11&20&9&17&12\\\hline
 \text{multiplicity}&2&2&2&1&1&2&1&4 .
\end{array}
\]
The representation here factors through
$\mathrm{SL}_2(\Z/24)$ by congruence \cite{nearDLN}.
Explicitly the original level divides $96$. The
conjugates of the upper unipotent at eight generate the
kernel at two from $32$ to $8$, which is additive
$I+8\mathfrak{sl}_2(\Z/4)$. The upper and lower
matrix units and a conjugate by a lower unipotent
span the three directions.

Consider the subspace invariant at three. Its spectrum
can use only $15,3,9,12$. In fact $15$ cannot occur.
The two projections there of $Su,Sv$ span that space
by the mixed pair. Both are orthogonal to invariants at
three since $u,v$ are at exponent $23$ and the
projection on invariants commutes with $S,\widetilde T$.

The three-dimensional difference space at $12$ is
invariant pointwise under the local group at three.
Indeed this group preserves the dyadic exponent, so
the only other exponent it can reach is $20$.
Write $S=S_2 S_3$. The projection of $S_2v$ on
dyadic exponent $12$ modulo eight lies on the one
coordinate at $20$, since its ternary exponent is
unchanged. But the projection of $Sv$ at $12$ is a
nonzero constant vector. Therefore $S_3$ maps the
coordinate at $20$ to a vector whose projection at
$12$ is a nonzero multiple of the constant vector.
By unitarity $S_3^{-1}$ sends each difference into the
space at $12$, with zero component at $20$.
Thus a difference vector and its inverse $S_3$-image
are both fixed by the ternary upper unipotents. Upper and lower
unipotents generate, proving the assertion.

On the ternary invariants the only possible eigenvalues
of $\widetilde T$ are now $\xi,\xi^3,-1$, with no
opposite pair. Put $B=S\widetilde T^{12}S^{-1}$.
It commutes with $\widetilde T^2$, since $2\cdot12=0$
modulo $24$. Here it must commute with $\widetilde T$
as well, since squaring is injective on the spectrum.
It already commutes with $S\widetilde T S^{-1}$,
so is central and equals $\widetilde T^{12}$.
The latter separates $-1$ from the other two values.
Hence $S$ preserves the $-1$ space here and acts on
it by $-1$, by the linear modular relation.

We have proved that $S$ acts by $-1$ on the three
differences. But the exponent-five Galois automorphism
preserves the four labels as a set and has sign $-1$
there, since it negates $1/(4\sqrt3)$. Applying it to
the rational equations for the differences forces
the underlying permutation to act as minus the identity
on that three-space. Its trace on four points would
be $-2$, impossible.

\subsection{The algebra and the converse}
Use the original braiding of the center and restrict its
central forgetful functor to $\cB$. Its right adjoint at the unit
is the portion of $I(1)$ in $\cB$, exactly the direct
sum of the $A_\sigma$. It is a connected \'etale algebra
by \cite[Lemma~3.5]{DMNO}. This remains true upon reversal
of the braiding, since $mc=m$ is equivalent to $mc^{-1}=m$
for the multiplication $m$ and self-braiding $c$.

Conversely assume the table and the algebra, denoted
by $A$. The category $\cC=\cB_A$ has dimension $D$,
and the local module category $\cB_A^0$ has dimension
two. Its nonunit line has twist $\pm i$, and as an
object of $\cB$ has dimension $D/2$. The only simple
of twist $-i$ has dimension $L/(2\sqrt6)$, which does
not divide $D/2$ with integral quotient. Thus the
nonunit local module restricts to $2W$.
By the center equivalence
\[
             Z(\cC)=\cB\boxtimes(\cB_A^0)^{\rm rev,br}
\]
the induction multiplicities are exactly the four
singles in $A$ and this double. Hence the rank is
eight and the ring is noncommutative. Its line has
negative indicator since it comes from the local
semion. Theorem~\ref{thm:q24} gives $R_{\rm quat}$,
proving Theorem~\ref{thm:q20}.

\rankgroup{Actions of lines, character degrees and finiteness}
\rankchapter{gthree}{Three-cycles and involutions with fixed points}{%
A line of order three acts by three-cycles. A line of order two
can have four or two fixed objects. In each case we compare the
resulting permutation action with the character table.}
\section{An inverted three-cycle}\label{sec:gthree}
Suppose the group of lines has order three, $D$ is irrational
and the grading is trivial. By \cite[Theorem~3.9]{R7}, a
generator $g$ fixes two simples $X,Y$ and cycles three more
$V_i=g^iV$. Right translation must preserve the three-cycle,
by duality and commutation with left translation. It cannot
fix the cycle pointwise since it fixes just two simples.
Choose $V$ self-dual and put $L=\sum V_i$.
If $Vg=gV$ the ring is commutative. Indeed the three
summands at the line characters have dimensions $4,2,2$
with a scalar in the first. Otherwise $Vg=g^{-1}V$,
all $V_i$ are self-dual, and the two nontrivial line
idempotents belong to one matrix block. We treat the latter
case here.

\subsection{Two multiplicity patterns}
Use $m=I(1)$ and $w=I(g)$ in the center of the
sphericalization, as in Section~\ref{sec:fourfixed}. In either
order there are four scalar rows over the trivial character
of the lines and a matrix block of codegree three. Indeed at
the nontrivial line idempotents $V$ interchanges the two
corners, $V^2$ acts as one and $X,Y$ vanish. Write $M_o,M_s$
for the two matrix labels, using the same letters for their
basis vectors. Then
\begin{equation}\label{eq:gthree}
    I(g^2)=w,\qquad Sw=m-3(M_o+M_s),\qquad
        S(M_o+M_s)=(m-w)/3 .
\end{equation}
Here $\|w\|^2=10$ and $(m,w)=4$ by adjunction.
The supports of $m,w$ are disjoint from those of $Jm,Jw$,
by the signs of dimensions at the positive lifts and
\eqref{eq:gthree}. The norms squared and overlaps therefore
halve in each sector, by applying $S$. All twists on $w$
are cube roots and each has weight $1/3$ in each sector both
for $2S_{P,Z}$ and for $2S_{1,Z}$, where $P$ labels the
Perron character. This follows by taking the first three
moments at $1,J,P,JP$ as in Section~\ref{sec:fourfixed}.

The entries at $M_o,M_s$ in $w$ are the same number $u$.
Indeed $S M_o=(1+J)(m-w)/6$ and
$S M_s=(1-J)(m-w)/6$, so use symmetry. Since $M$ has
multiplicity two in $m$, $u=0,1$. In each sector
\[
              (w,Tw)=2-3u
\]
where both vectors are restricted to that sector. As in
\eqref{eq:lineplus}, apply $S$ and use $STw=T^{-1}w$,
which follows from $T Sw=Sw$ and $S^2w=w$. Equivalently
one can first obtain the complex conjugate of the displayed
right side. Thus at $1,\omega,\omega^2$, for
$\omega=\exp(2\pi i/3)$, the squared norms are
$3-2u,1+u,1+u$.

The possibilities in each sector are as follows.
\begin{itemize}
\item For $u=1$ the twist-one part is $M$ alone.
There are two distinct labels at each primitive twist.
\item For $u=0$ the twist-one part consists of two scalar
induction labels and one further label. There is one label
at each primitive twist. Each dimension field is quadratic,
since its orbit misses $w$ by \cite[Lemma~3.8]{R7}.
\end{itemize}
All multiplicities in $w$ are one.

\paragraph{Character interpretation.}
Take $\mathcal E=Z_G(\widetilde{\cC})$ for $G=\langle g\rangle$
using the positive lifts. The associator on $G$ is trivializable
by the fixed points. There are three relative lifts of each
line or fixed point, and a single relative simple over the
cycle, for each choice of the sign. Indeed conjugation cycles
the $V_i$, and stabilizers are cyclic.
In the complexified ring fix the sign at $\varepsilon$ and
set the crossing character generator $z$ equal to $\omega$,
choosing the generator for the fiber over $g$.
The cycle disappears and the resulting algebra has dimension
five, with orthonormal representatives $1,g,g^2,X,Y$ for
the trace rescaled by six. Here $g$ has the trivial crossing.
It is central by the relative crossing. Its eigenvalues on
the last two representatives are $b_X(g,g),b_Y(g,g)$, up
to common inversion, by moving the crossing past the left
identification.

As in Lemma~\ref{lem:relativeCodegrees}, the induction labels
in this algebra are obtained by pairing a label $Z$ of $w$
with a pointed double label above the inverse line. The
choice of the latter is unique by twist one on induction.
The character at the trivially crossed $g$ is $\theta_Z$
up to common inversion, by the double braiding in the
second factor. Thus these are five scalar rows of codegrees
$E/\dim Z$ for the rescaled trace. In particular the
commutation forms at $X,Y$ are both trivial for $u=0$,
and are nondegenerate and opposite for $u=1$.

\subsection{The two nondegenerate forms}
Assume $u=1$. We prove the following result.
\begin{theorem}\label{thm:3nondeg}
In the inverted three-cycle case with nontrivial commutation
forms, if $[K:\Q]=4$ then the ring is \eqref{eq:twins}
with parameters $3,6$.
\end{theorem}

The objects $X,Y$ are self-dual since duality transposes
the forms. In either order, with the corresponding choice of
lifts, the rules have the shape
\begin{equation}\label{eq:gpoly}
\begin{aligned}
 X^2&=G+3aX+3bY+pL,&
 XY&=3bX+3cY+qL,&
 Y^2&=G+3cX+3dY+rL,\\
 VX&=pX+qY+hL,& VY&=qX+rY+kL,&
 V^2&=1+hX+kY+\ell L .
\end{aligned}
\end{equation}
We use $G$ also for the sum of the lines.
These identities follow from reciprocity, translation and
Lemma~\ref{lem:gap} applied upstairs as well as downstairs.
The fixed points commute with everything since they vanish
in the matrix block.

For a fixed point $W=X,Y$ use the unique self-dual relative
lift, with positive spherical dimension. In its summand
of the five-dimensional algebra the two values $z_\pm$ and
codegrees $f_\pm$ satisfy
\begin{equation}\label{eq:relative3}
          z^2=3+3jz,\qquad
          f=3+z^2,\qquad j\in\Z .
\end{equation}
Indeed only one fixed point is supported at the chosen
line idempotent. Its square has line projection three
there by the stabilizer of the lift, the graph of a
character of $G$. All coefficients on lifts of $W$
are multiples of three by Lemma~\ref{lem:gap} for this
graph, since the commutator is unchanged on forgetting.
The resulting linear coefficient is real in $\Z[\omega]$.
Write $j_{o,W},j_{s,W}$ for the two parameters.

\begin{lemma}\label{lem:threelocal}
In either order the four scalar rows form two pairs under
inertia at three. In each pair the two rows are interchanged,
with $V$ reducing to $1$ in one pair and $-1$ in the other.
In particular $[K:\Q]=2$ or $4$.
\end{lemma}
\begin{proof}
On any scalar row the values $x,y$ on $X,Y$ have
valuation at least $1/2$ by \eqref{eq:gpoly}. Here and
below the valuation of three is one. Thus $v$, the value
on $V$, reduces to $\pm1$. In fact
$x^2/3\equiv1+pv,\ y^2/3\equiv1+rv$ in residue.
With $B=\left(\begin{smallmatrix}p&q\\q&r\end{smallmatrix}\right)$,
associativity at $V^2X,V^2Y$ gives $B^2=I\bmod3$, and
the $Y$ coefficient at $X^2Y=X(XY)$, divided by three,
gives $\det B=-1\bmod3$. Thus $p+r=0\bmod3$.
The scalar codegree $f=3+x^2+y^2+3v^2$ satisfies
$f/3\equiv1$ in residue. Modulo three the action of $V$
on the four-dimensional quotient has diagonal blocks $B$
and the interchange of $1,V$, giving the stated two pairs.

The square of the determinant of the table at $1,X,Y,V$
is $\prod f/9$ by orthogonality. Its valuation is two.
The determinant itself has valuation one. Each difference
of paired rows has all entries of valuation at least $1/2$
by the same formulas, so in each there is equality somewhere.
If inertia fixed the pair pointwise those differences would
have integral valuations. This proves the inertia assertion.
The dimension rows have field $K$ by Proposition~\ref{li:fields}.
\end{proof}

\subsection{Nine labels at three}
Use $S_3,T_3,D_3(a)$ for the ternary factors in the
congruence representation. In either sector denote the
four scalar labels by $A$, the matrix label by $M$, and
the two pairs of primitive-twist labels of $w$ by $B_X,B_Y$,
using the correspondence \eqref{eq:relative3}.

\begin{lemma}\label{lem:nine}
The nine labels $A,M,B_X,B_Y$ in a sector form a geometric
residue character block at three. On the $-1$ space of
$D_3(-1)$ there are two mutually orthogonal planes.
Each is spanned by the unit difference $b_W$ on $B_W$
and a real unit vector $a_W$ on the two unit differences
$d_1,d_2$ of the inertia pairs of $A$. On such a plane
\[
   T_3=\operatorname{diag}(1,\xi_W),\qquad
   S_3=\frac i{\sqrt3}
       \begin{pmatrix}\pm1&\sqrt2\\\sqrt2&\mp1\end{pmatrix},
       \qquad \{\xi_X,\xi_Y\}=\{\omega,\omega^2\}
\]
with appropriate signs of $a_W$. Moreover
$\sqrt2(d_i,a_W)$ is rational and nonzero.
The diagonal character of $a_W,b_W$ is the quadratic
character of $\Q(\sqrt{9j_W^2+12})$.
\end{lemma}

\begin{proof}
The vector $M_o+M_s$ and its $S$-image are fixed by every
upper unipotent away from three. Thus the vector is fixed
also by all the lower ones there. Consequently
$S_3(M_o+M_s)=(m-w)/3$. The sector projections commute with
the ternary group. Indeed $J$ and its diagonal conjugate
commute with the even upper and lower unipotents, which
include the ternary unipotents. Thus $S_3 M$ in a sector
has exactly the nine indicated entries. All belong to
one geometric block by Corollary~\ref{cor:localgraph}.

For the converse evaluate the character of a central label
$Z$ at $M_o,M_s$, namely divide the two indicated $S$ entries
by $S_{1,Z}$. On the nine the two values agree and are
units at three by \eqref{eq:relative3}, \eqref{eq:gthree}
and Lemma~\ref{lem:threelocal}. Off the nine and their
$J$-translates in both sectors the entries vanish. On the
$J$-translates they have opposite signs. The sectors
themselves are separated by the value at $J$.
This proves the equality of the block with the nine.

Here $T_3^3=1$, so the action factors through
$\mathrm{SL}_2(\F_3)$, also directly from the presentation
with $S_3^2$ central of order at most two and
$(S_3T_3)^3=S_3^2$. The diagonal $D_3(-1)$ acts on $A$
as the two interchanges. On the $B$ it can only interchange
the members of the same pair or fix them, with positive
signs since $Sw$ is rational. Recall the simple
representations with central involution acting negatively.
On the normal quaternion group of order eight there is
just the two-dimensional type. It extends, since the
remaining generator of order three can be implemented by
an intertwiner scaled to have cube one. The extensions
differ by the three twists of this generator, and account
for all twelve dimensions of the negative summand of the
group algebra. In each, $T_3$ has distinct eigenvalues
as its conjugation action is nontrivial. Thus to accommodate
$d_1,d_2$ both $B$-pairs must also be interchanged. The
two planes follow. On the negative space $S_3$ is symmetric
and purely imaginary since $S_3^2=-1$. The relation
$S_3T_3S_3=T_3^{-1}S_3T_3^{-1}$ gives the displayed entries.

The local matrix $S_3$ has entries in $\Q(\omega)$ on this
block. Indeed use
\[
                 S_3=T_3^{-1}S T_3^{-1} S^{-1}T_3^{-1}.
\]
An automorphism away from three fixes this word by the
Galois formula for $S$, since its diagonal action commutes
with $T_3$. At three one may replace the middle
$T_3^{-1}$ by its restriction to ternary levels at most
three when evaluating on the block, since $S$ preserves
the kernel invariants. Equivalently the change under
an automorphism $a\equiv1\bmod3$ is trivial there by
conjugation of the middle twist by $D(a)$. Taking the
entry between $d_i,b_W$ proves rationality, and a zero
would require the other rational coefficient to be
$\pm\sqrt2$.

Finally all diagonals away from three preserve each $B$
pair. Their permutation on it is the action on the two
roots of \eqref{eq:relative3}, by the relative induction
correspondence, since they fix the pointed double entries.
They commute with $S_3$, so have the same action on $a_W$.
The inertia sign is negative in both descriptions, proving
the last assertion.
\end{proof}

\paragraph{Comparing the two orders.}
Write $a_{s,W},a_{o,W}$ for the two vectors and put
\[
\begin{split}
  L_W&=2|(a_{s,W},e_1)|,\qquad
  P_W=2(a_{o,W},S a_{s,W}),\\
  Q_W&=2(a_{s,W},S a_{s,W}),\qquad
  Y_W=(a_{s,W},ST^2S a_{s,W}).
\end{split}
\]
Then $L_W\in\Q_{>0}$ and $L_X^2+L_Y^2=2$.
For $j=j_{o,W}$ and $k=j_{s,W}$ we have
\begin{equation}\label{eq:threePY}
 L_W|P_W|=\frac{|j|}{\sqrt{9j^2+12}},\quad
 L_W|Q_W|=\frac{|k|}{\sqrt{9k^2+12}},\quad
 L_W|Y_W|=\frac{|2\nu_W-k|}{\sqrt{9k^2+12}},
\end{equation}
where $\nu_W$ is the second indicator of the self-dual
relative lift.

Indeed the action away from three, projected between the
two blocks or back to the same block, intertwines the
ternary actions. Thus between the negative planes it
vanishes for distinct primitive twists, and is scalar in
the indicated bases for the same twist. The ratios in
absolute value of the $b,a$ to the $a,a$ entries of
$S_3$ and of $S_3 T_3^2 S_3$ are both $\sqrt2$.
Now project the vacuum column onto $b_W$.
For $S$ the entries of twice the column are $1/f_\pm$
on the corresponding $B$-pair. For $ST^2S$ on the signed
pair the entries of the column itself are, up to a common phase,
\[
                    (1+\nu_W z_\pm)/f_\pm .
\]
To see this, apply the second-indicator identity of
\cite[\S2]{R7} to $\mathcal E$. The vacuum entries of
$ST^2S$ in the pointed double have modulus $1/3$ by
Fourier summation over the two copies of $C_3$, and the
second label is the same for the pair. The codegree is
$6f_\pm$. The lifts related by $\varepsilon$ contribute
equally to the signed numerator since their indicators
are opposite. Among the three relative lifts only the
self-dual one contributes, and the other fixed point and
the cycle evaluate to zero. This proves the formula.
Taking differences gives \eqref{eq:threePY}.

Suppose $[K:\Q]=4$. Both sectors have a regular Galois
action on $A$. In fact $K$ is biquadratic, since the two
independent negative directions in Lemma~\ref{lem:nine}
have quadratic diagonal characters. Denote the two different
quadratic conductors by $c_X,c_Y$, in the same order in
both sectors by the primitive twists and the intertwining
whenever $P_W\ne0$. In the remaining case the other conductor
is determined, since some $P_W$ is nonzero by $D$ generating
$K$. Each $a_W$ is a unit Fourier vector on the four labels,
so $L_X=L_Y=1$. Consequently $|P_W|,|Q_W|,|Y_W|$ are the
absolute transforms at $c_W$ of
\[
       p_0=1/D,\qquad q_0=1/E,\qquad
       y_0=(1+\nu_2(X)e_X+\nu_2(Y)e_Y+3\nu_2(V)e_V)/E
\]
respectively, with the indicators in this last display
taken on positive spherical lifts upstairs. Write
$\widehat p_c,\widehat q_c,\widehat y_c$ for the transforms.
For any of the three nonconstant modes we use
\begin{align}
 c|\widehat p_c|^2&\le(c,2),\qquad
 \sqrt c\, (|\widehat q_c|+|\widehat y_c|)
       \le 2-c|\widehat p_c|^2\quad(4\mid c), \label{eq:g3bounds}\\
 \sqrt c\,|\widehat q_c-\eta_c(2)\widehat y_c|
       &\le2(1-c|\widehat p_c|^2)\quad(c\text{ odd}).\notag
\end{align}
These follow from Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}.
The vacuum-vector estimates apply since the four scalar
coordinates already give the required ordinary projection.

\subsection{A simultaneous Pell obstruction}
The discriminants associated with \eqref{eq:relative3}
are either odd of the form $3n$, $n\equiv1\bmod3$,
$n\equiv3\bmod4$, or even of the form $12n$ with
$n\equiv1\bmod3$. Indeed remove squares from $9j^2+12$.
The first odd possibility is $21$, the even ones begin
with $12,84$. For odd $c$, \eqref{eq:threePY} and
\eqref{eq:g3bounds} force $|j|=1$ and $c=21$.
They also force $|k|=1$, since $c|\widehat q_c|^2\le1$
at odd conductor by the same projection. At even conductor
a nonzero $j$ has $|j|\ge2$, forcing $c\le24$.
For $j=0$ the field already gives $c=12$.
Since the two conductors are distinct we have
\[
                  K=\Q(\sqrt3,\sqrt7),\qquad c_X,c_Y=21,12
\]
in some order. At twelve any nonzero $j$ forces
$|j|=|k|=2$ and $\widehat y_{12}=0$. Indeed
$12|\widehat p_{12}|^2\ge1$, whereas
$\sqrt{12}(|k|+|2\nu_W-k|)/\sqrt{9k^2+12}\ge1$
for even $k$, with equality only for $k=2\nu_W$.

\begin{lemma}\label{lem:ellpell}
The two equations $A^2=1+3l^2$, $B^2=1+7l^2$ have
no simultaneous rational solution with $l\ne0$.
\end{lemma}
\begin{proof}
Such a solution gives a point with $y\ne0$ on the curve
\[
      (x,y)=(3+1/l^2,AB/l^3),\qquad
             y^2=x(x-3)(x+4).
\]
We show directly that the curve has only its two-torsion.
Use the usual two-isogeny descent \cite[\S2]{DMP}
at $(0,0)$. For the coefficients $(a,b)=(1,-12)$
of $x^2,x$ the other curve has coefficients $(-2,49)$.
The two square-class images have product of orders
$2^{2+\mathrm{rank}}$. In either image a square-free
class $d\mid b$ must admit
\[
           N^2=d m^4+a m^2 e^2+(b/d)e^4,\qquad
                                       \gcd(m,e)=1.
\]
On the first curve two-torsion gives $1,-3,3,-1$, so
it suffices to exclude $d=2$. For $m,e$ both odd the
right side is five modulo eight, and with one even it
is two or six. On the second curve $x\ge0$ and only
$d=7$ needs testing. For one even the residue modulo
eight is seven. For both odd it is twelve modulo sixteen.
Thus the rank is zero. Good reduction at five and eleven
gives four and twelve points respectively, by substitution
(the nonzero square values occur at no $x$ modulo five
and at $1,6,9,10$ modulo eleven). Prime-to-residue
torsion injects, leaving just the four rational two-torsion
points. All have $y=0$ or are the point at infinity.
\end{proof}

Suppose $j=0$ at twelve. Put
\[
        v=\sqrt{21}/7,\qquad a=3/D,\qquad
        4a_{\epsilon\delta}=1+\epsilon v+\epsilon\delta w,
              \qquad w\in\sqrt7\,\Q ,
\]
where signs index the four embeddings using the characters
of conductors $21,12$. Here $\sum a_{\epsilon\delta}=1$,
and $w\ne0$ since $D$ generates $K$. The product of the
four $a$'s is a rational square. Indeed the determinant in
Lemma~\ref{lem:threelocal} is rational since all Galois
permutations of the rows are even. Put
$\rho=16\sqrt{\operatorname{Nm}(a)}$.
Take the products of the two entries with fixed $\delta$
or fixed $\epsilon\delta$, dividing by $\sqrt{\operatorname{Nm}(a)}$.
These have norm one in the respective quadratic fields and
are
\[
    \frac{1-v^2-w^2\pm2vw}{\rho},\qquad
    \frac{1-v^2+w^2\pm2w}{\rho}.
\]
Since $2w/\rho=l\sqrt7$ implies
$2vw/\rho=l\sqrt3$, the rational parts solve precisely
the equations excluded by Lemma~\ref{lem:ellpell}.

\subsection{Determining the last transform}
Write $u=\sqrt3/2$ and take signs on the embeddings
separately for $p_0,q_0$ so that
\begin{align*}
          12p_{\epsilon\delta}&=1+\epsilon v+\delta u+
                                      \epsilon\delta w_o,\\
          12q_{\epsilon\delta}&=1+\epsilon v+\delta u+
                                      \epsilon\delta w_s,\\
          12y_{\epsilon\delta}&=1-\epsilon v+
                                      \epsilon\delta t .
\end{align*}
The third line uses the same signs as the second.
Indeed $\eta_{21}(2)=-1$ and the odd bound is saturated,
so $\widehat y_{21}=-\widehat q_{21}$. Also
\[
                \Tr(y_0)=1/3,\qquad \Tr(y_0^2/q_0)=16/3 .
\]
For these identities take the unit coefficient and squared
norm of the signed indicator vector, equal to one and six,
subtracting the matrix contribution $2/3$ in both cases.

By positivity $w_o,w_s>v+u-1>.5206$. At twenty-eight
\eqref{eq:g3bounds} gives
\[
   w_s+|t|\le\frac3{\sqrt{28}}(2-28w_o^2/9)<.660 .
\]
Hence $|t|<.140$. The $--$ term alone in the second
trace gives
\[
         1-v-u+w_s\ \ge\ (1+v-|t|)^2/64 ,
                       \qquad w_s>.555 .
\]
The ratio of products
\[
  \frac{q_{++}q_{--}}{q_{+-}q_{-+}}
      =\frac{(1+w_s)^2-(v+u)^2}{(1-w_s)^2-(v-u)^2}
\]
is a totally positive unit in $\Q(\sqrt7)$, by the
$d$-number property. It lies between $1/2$ and ten, so
is one since the first unit above one is $8+3\sqrt7$.
Thus $w_s=uv$. The same inequality at twenty-eight now
gives $w_o\le uv$. But $\operatorname{Nm}(p_0)\ge
\operatorname{Nm}(q_0)$ by integrality of $E/D$.
The product of the four positive factors is strictly
increasing for $v+u-1<w\le uv$. Indeed its logarithm
is strictly concave and the derivative is positive at
$uv$, by pairing the two products in the last display.
Thus $w_o=w_s=uv$.

\begin{proof}[Conclusion of Theorem~\ref{thm:3nondeg}]
Take $t_1=(3+\sqrt{21})/2$ and $t_2=3+2\sqrt3$.
Since $D$ is largest among its conjugates,
\[
        D=3(1+t_1^2/3)(1+t_2^2/3).
\]
For the pairing $\Tr(xy/D)$ the elements
$1,t_1,t_2,t_1t_2/3$ are orthogonal with squared norms
$1/3,1,1,1/3$. The two values $d_X,d_Y$ are orthogonal
unit vectors perpendicular to one, by the scalar table.
An integral element of this norm and with this orthogonality
has the form
\[
     (A t_1+B t_2+C t_1t_2/3)/2,\qquad
       3A^2+3B^2+C^2=12,\qquad A\equiv C\bmod2
\]
with integral $A,B,C$. Indeed an integral basis is
$1,\sqrt3,(\sqrt3+\sqrt7)/2,(1+\sqrt{21})/2$
by the discriminant, and $t_1t_2/3=t_1+\sqrt3+\sqrt7$.
With $B\ne0$ the only possibilities are $\pm t_2$.
With $B=0$ the pairs of absolute values $(|A|,|C|)$
are $(2,0),(1,3)$, no two of which give orthogonal
directions. Thus one fixed point has dimension $t_2$.
Its square is $G+6W$ by linear independence on the
four-dimensional quotient. Theorem~\ref{thm:threebase}
gives the result.
\end{proof}
\subsection{Quadratic dimension and two pairs}
\begin{theorem}\label{thm:3quad}
In the setting of Theorem~\ref{thm:3nondeg}, if
$[K:\Q]=2$ the ring is \eqref{eq:twins} with equal
parameters.
\end{theorem}

The diagonals away from three preserve both inertia pairs
in each sector, since they preserve the dimension pair.
By Lemma~\ref{lem:nine} every $a_W$ has both coordinates
nonzero. Consequently both pairs are over $K$ and all four
quadratic fields in \eqref{eq:relative3} are $K$.
Write $c=\disc K$. In either sector write $f_1,f_1'$ for
the dimension pair of codegrees and $f_2,f_2'$ for the other,
allowing equal values. Put
\[
      \delta_i=1/f_i-1/f_i',\qquad
      \tau_i=3(1/f_i+1/f_i'),\qquad \tau_1+\tau_2=1 .
\]
When needed use the sector as subscript.

We record the operator estimates on individual planes.
They hold with the normalization of \eqref{eq:threePY}:
\begin{align}
      cP_W^2&\le (c,2),&
       cQ_W^2&\le1\quad(c\text{ odd}),\label{eq:threeplanes}\\
 \sqrt c(|Q_W|+|Y_W|)&\le2-cP_W^2
                                      &&(4\mid c).\notag
\end{align}
Indeed take $z=a_{s,W}$ as the source, and use the unit
sum and difference of $z,Jz$ in Theorem~\ref{li:fourier}.
The sum has $S$-entry $P_W$ on the unit difference from
$a_{o,W}$ and its $J$-translate. The difference has
diagonal $S$-entry $Q_W$. Use the projection for $T^2$
at odd conductor, and the two projections for $T,T^2$
on $z$ and the sum at even conductor (the raw source
already gives $cP_W^2/2\le1$).
For the second line apply the even-conductor estimate in Corollary~\ref{li:dyadic} to the raw $z$. In detail, let $h$
be its squared projection to dyadic level $2^{v_2(c)}$
or lower. The word $ST^2S$ costs
$\sqrt c|Y_W|/2\le1-h$. On the lower levels compress
$\sqrt c\,S$ using the normalized projected $z$ and
the ordinary difference just described. The latter has
diagonal entry zero by the $J$ signs, so the symmetric
contraction gives $\sqrt c|Q_W|+cP_W^2\le2h$.

Project $2Se_1$ to the span of the two differences in
each sector. In one orthonormal basis the coordinates
are $\delta_i/\sqrt2$, and in the other they are, up
to signs, $L_W P_W/2$ or $L_W Q_W/2$. Thus
\begin{equation}\label{eq:delta3}
  \delta_1^2+\delta_2^2=
       \frac12\sum_{W=X,Y}\frac{j_W^2}{9j_W^2+12}
\end{equation}
using the parameters of that sector. In particular at
least one ordinary parameter is nonzero.

\paragraph{Odd conductor.}
Here $c\ge21$ and no ordinary $j$ vanishes. Equations
\eqref{eq:threePY} and \eqref{eq:threeplanes} force both
$L_W\ge1$, hence equality. Thus $c=21$ and all four
parameters have absolute value one. The matrix of the
$a_{s,W}$ on the inertia differences is a normalized
Hadamard matrix up to signs. Since $|Q_W|=1/\sqrt c$,
one signed $\delta_i$ vanishes and the other has absolute
value $1/\sqrt c$.

\paragraph{Even conductor.}
If an ordinary parameter vanishes we have $c=12$.
Otherwise take $L_W\le1$ and argue as at
\eqref{eq:g3bounds}, giving again $c=12$.
For any of the four parameters $j$ we have
\[
        j=2b,\qquad A^2-3b^2=1,\qquad
                  |j|\in\{0,2,8,30,\ldots\}
\]
by \eqref{eq:relative3}. For a plane with ordinary and
signed parameters $j,k$ put
\[
      C_j=\frac{12j^2}{9j^2+12},\qquad
      B_k=\frac{\sqrt{12}(|k|+|2\nu_W-k|)}{\sqrt{9k^2+12}}.
\]
Then $2L_W^2\ge B_k L_W+C_j$. We have $C_j\ge1$ for
$j\ne0$, and $B_k\ge1$, with $B_k\ge2$ unless
$k=2\nu_W$. Thus $L_W\ge1/2$ always, and $L_W\ge1$
for $j\ne0$. In the latter case $k=2\nu_W$, since
$L_W\le\sqrt7/2<(1+\sqrt3)/2$.

If $L_X=L_Y=1$, every nonzero ordinary parameter has
absolute value two. In particular the only alternative
to two parameters of absolute value two in the ordinary
sector is one such parameter and one zero. We now exclude
unequal $L_W$.

\begin{lemma}\label{lem:gL}
At twelve $L_X=L_Y=1$.
\end{lemma}
\begin{proof}
Otherwise the smaller $L_W$ is below one and hence
both signed parameters are $2\nu_W$. In particular
$Y_X=Y_Y=0$. Both signed differences are nonzero.
Indeed in the signed $a_W$ coordinates the two projected
entries of $2Se_1$ have equal absolute value by
\eqref{eq:threePY}, and the orthogonal change of basis
has unequal absolute entries in each row.

In either order $f_i/f_i'$ is a totally positive unit
in $\Q(\sqrt3)$ and is one in residue at three. Thus
with $\epsilon=2+\sqrt3$ we may write, orienting pairs
individually,
\[
     f_i=3m_i\epsilon^{r_i},\qquad
     \epsilon^{r_i}=A_i+B_i\sqrt3,\qquad
     r_i\ge0,\quad m_i\in\Z_{>0},\qquad
     \tau_i=2A_i/m_i .
\]
Indeed $\epsilon$ reduces to $-1$ so the ratio has even
exponent, and $f_i/3$ is integral. Apply this in the
signed order. Both $r_i\ge1$. The vanishing of $Y_W$
gives equal second-indicator entries in each inertia
pair, by projecting $ST^2S e_1$ to the two differences.
Thus the numerator $Z_i$ obtained by evaluating the
signed indicator vector on the first row of the pair
is $b_i\epsilon^{r_i}$ with $b_i\in\Z$, since $Z_i/f_i$
is rational. The same unit coefficient and norm as in
the quartic case give
\[
     \sum_i\tau_i b_i/A_i=1,\qquad
     \sum_i\tau_i b_i^2=16 .
\]
Hence $\sum_i\tau_i/A_i^2\ge1/16$. One exponent must
be one since $\epsilon^2=7+4\sqrt3$.

Let $\tau$ be the corresponding mass. By
\eqref{eq:delta3} the other rational part $A$ satisfies
\[
       \tfrac34\tau^2+(1-1/A^2)(1-\tau)^2=\tfrac34 .
\]
It follows $A>2$ and
\[
     \tau=(A^2-4)/(7A^2-4),\qquad
     4/\tau=28+96/(A^2-4).
\]
The latter must be integral, impossible for $A=7$ or
$A\ge26$.
\end{proof}

\paragraph{A zero ordinary parameter.}
At twelve suppose one ordinary parameter is zero. Then
the other has absolute value two. Both ordinary
$\delta_i$ are nonzero, since otherwise
$|\delta_i|\sqrt{12}=1/\sqrt2$ at the nonzero coordinate,
which is impossible in view of $\delta_i\in\sqrt3\,\Q$.
Use the parametrization in the proof of Lemma~\ref{lem:gL}
on the ordinary side. We obtain
\[
     3/8=\sum_i (1-1/A_i^2)\tau_i^2
            \ \ge\ \tfrac34\sum_i\tau_i^2\ \ge\ 3/8.
\]
Both $A_i=2$, both $\tau_i=1/2$, and $D=24\epsilon$.

Write
\[
  d_X/\sqrt3=a+b\sqrt3,\quad d_Y/\sqrt3=c_0+d\sqrt3,
                  \quad d_V=e+f\sqrt3 .
\]
These coefficients are integral by Lemma~\ref{lem:threelocal}.
The dimension and orthogonality to the conjugate row give
\[
  a^2+c_0^2+3f^2=8,\quad 3b^2+3d^2+e^2=7,\quad
                         ab+c_0 d+ef=4 .
\]
For $f=0$ one has $e\ge2$, hence $e=2$ and
$|a|=|c_0|=2$, impossible in the last equation.
For $|f|=1$ the first pair has absolute values $1,2$.
If $|e|=2$ equality in the last equation gives one
fixed point of dimension $\sqrt3$, excluded by
Theorem~\ref{thm:tythree}. For $|e|=1$ positivity and
the last equation give, after interchange,
\[
   d_X=3+2\sqrt3,\qquad d_Y=3+\sqrt3,\qquad d_V=1+\sqrt3 .
\]
In $Y^2-G$ the dimension is $3d_X$. Its only possible
expansion with coefficients on $X,Y,L$ divisible by
three on the first two is $3X$, by comparing the two
rational coordinates. Hence $3Y$ occurs in $XY$. The
remaining dimension is $6d_V$, so $X$ does not occur
in $XY$. Comparing $X^2-G$ now gives $6X$.
This contradicts Theorem~\ref{thm:threebase}.

\paragraph{The rational pair.}
We have proved, for $c=21,12$ respectively, that
\[
       c(\delta_{1,o}^2+\delta_{2,o}^2)=1,\qquad
       \{|\delta_{1,s}|,|\delta_{2,s}|\}=\{1/\sqrt c,0\}.
\]
Indeed both signed parameters at twelve now have
absolute value two and the same Hadamard argument applies.
In the signed sector let $H$ be the common rational
codegree on the equal pair. The other pair has ratio
$R>1$ in decreasing order. Thus
\[
             1/3-2/H=\frac{R+1}{\sqrt c(R-1)} .
\]
At twenty-one, $R$ is a power of $(5+\sqrt{21})/2$.
The first power makes the right side $1/3$, the second
$5/21$. Thus $17<H\le21$. At twelve, $R$ is a power
of $\epsilon^2$ and the first power gives $1/3$, the
second $7/24$. Thus $44<H\le48$. Since $H\equiv3\bmod9$
we get $H=21,48$ respectively. The other pair is
$H\lambda,H/\lambda$ with
\[
         \lambda=(5+\sqrt{21})/2,\qquad 7+4\sqrt3
\]
respectively.

We claim $D=H\lambda$. If $E$ is irrational use
Proposition~\ref{li:descent} since the other signed codegrees
are rational. If $E=H$ put $\alpha=H/D$. This is a
totally positive algebraic integer of trace $<H/3$
and $|\alpha-\alpha'|\le H/\sqrt c$. At $21$ these
conditions and irrationality give
$\alpha=(5-\sqrt{21})/2$ since $\alpha\le1$.
At twelve write $\alpha=a-b\sqrt3$ with
$1\le b\le4$. Since $|\delta_{1,o}|\sqrt{12}=b/4$
and $|\delta_{2,o}|\sqrt{12}$ is rational, the sum
of squares forces $b=4$. Hence $a=7$ as claimed.

\begin{proof}[Conclusion of Theorem~\ref{thm:3quad}]
Write $t=(3+\sqrt{21})/2$ or $3+2\sqrt3$, respectively.
Then $\lambda=t^2/3$ and $tt'=-3$. The two ratios
$d_X/t,d_Y/t$ are integral at every prime by the local
calculation at three. At twenty-one,
\[
    \Tr\left((d_X/t)^2+(d_Y/t)^2+3(d_V/t)^2\right)=9 .
\]
A nonrational integer in this field has squared trace
norm at least eleven. A rational integer of absolute
value at least two already costs eight. Thus $d_X=d_Y=t$
and $d_V=t^2/3$. Comparing constant terms in $XY$
and the two squares gives $XY=L$ and $X^2=G+3X$.

At twelve write
\[
  d_X/t=a+b\sqrt3,\qquad d_Y/t=c_0+d\sqrt3,\qquad
                 d_V/t=l+k/\sqrt3
\]
with integral coefficients. Dimension and orthogonality
as before give
\[
       a^2+c_0^2+3l^2=5,\qquad
       3b^2+3d^2+k^2=4,\qquad ab+c_0d+lk=2 .
\]
For $|k|=2$ both fixed dimensions are $t$ and we
conclude as before. Otherwise after exchange $b=0$,
$|d|=1$. If $l=0$ then $|c_0|=2$ and $c_0d=2$.
If $|l|=1$ then $|c_0|=1$ and $c_0d=lk=1$.
Thus $a=1$ and $d=k=1$ by positivity.
Divide the equation for $X^2-G$ by $t$. Its dimension
is six and both $Y,L$ would contribute strictly positive
irrational coefficients. This forces $X^2=G+6X$.
In all cases Theorem~\ref{thm:threebase} concludes.
\end{proof}
\subsection{The two trivial forms}
It remains to treat $u=0$. We first bound the ordinary
reciprocal mass. Write $x=d_X$, $y=d_Y$, $v=d_V$,
and write $A,A'$ for the dimension pair and $H_1,H_2$
for the remaining scalar labels in a sector. Let $Z$ be
the extra label at twist one in $w$ and $B,C$ its labels
at the two primitive twists, again in either sector.

\begin{lemma}\label{lem:gzeromass}
Three splits in $K$. In each sector the two dimension
codegrees divided by three are integral and reduce to
$-1$ at three. The codegrees $h_1,h_2$ of $H_1,H_2$
are units there. In the ordinary sector
\[
       \frac1D+\frac1{D'}=\frac1{3n},\qquad
       n\in\Z,\qquad 1<n\le52 .
\]
\end{lemma}
\begin{proof}
The values $x,y$ are divisible by three since $X,Y$
admit bimodule structures over the group algebra $G$,
by the trivial commutators. Use the bimodule dimension
formula in Lemma~\ref{lem:mass}. The same divisibility
holds for their positive spherical lifts. To see this
directly, use insertion on $U^*U$ for $U$ a lift of
$X,Y$. The three eigenspaces have dimensions $e_U^2/3$
by the vanishing partial traces, as in
Lemma~\ref{lem:fourforms}. The three lines are in just
one eigenspace, since translation commutes with insertion.
Every orbit of length three contributes a multiple of
three to each eigenspace for the same reason. For the
minimum valuation $m$ of the two fixed dimensions this
gives $2m-1\ge\min(m,1)$ on taking an eigenspace without
lines. Thus $m\ge1$.

In either order $V^2$ has line term one, and constant
coefficient on the cycle by conjugation by $g$.
Thus $v^2\equiv1$ at three, also for the signed value.
Hence both dimension codegrees divided by three reduce
to two. The two conjugate rows are orthogonal, giving
$vv'\equiv-1$ after division by three. In fact
$v^2\equiv1\bmod3$ in the ring of integers. These
relations force splitting. In the restriction of either
$H_i$ all three positive lines occur once and none of
their negatives occur. The cycle occurs with equal
multiplicities by centrality. Hence $E/h_i$ is divisible
by three, proving the assertion about $h_i$.

Since the twist-one mass of $w$ in each sector is $1/3$,
the normalized codegree $E/\dim Z$ of the relative row
at $Z$ is the inverse of $1/3-1/h_1-1/h_2$, a positive
rational integer. Integrality follows also from the row
norm in the five-dimensional algebra. In the ordinary
sector this is $3n$ as stated, since the reciprocal sum
has valuation $-1$ at three.

Suppose $n\ge53$. If $h_1\le h_2$ are rational, then
$3<h_1\le6n/(n-1)$, leaving four or five since three
is excluded as a divisor. The other codegree would be
$12+48/(n-4)$ or $15n/(2n-5)$ respectively, neither
an integer. Otherwise $h_1,h_2$ are conjugates in $K$.
Put $T=h_1/h_2+h_2/h_1$. This is integral, and
$K=\Q(\sqrt{T^2-4})$. Splitting at three forces $T\ge11$
by $3\le T\le10$ checked directly. For the discriminant
$c$ of $K$, projection of the vacuum difference to
these two ordinary rows gives
\[
     c\left(\frac{n-1}{3n}\right)^2\frac{T-2}{T+2}
                       \le(c,2)
\]
as in Theorem~\ref{li:fourier}. The smallest odd and even
discriminants with three split are thirteen and
twenty-eight. The displayed bound now forces $c=13$
and $T=11$. Indeed for $T\ge12$ the left side already
exceeds one at thirteen with $n=53$ if $T\ge13$,
and $T=12$ gives a different field. But
$h_1h_2=13(3n/(n-1))^2$ cannot be integral. This proves
the bound.
\end{proof}

\begin{lemma}\label{lem:gzerothird}
The third traces $b_U$ of Lemma~\ref{lem:third} satisfy
\[
          b_U=\Tr_{K/\Q}(d_U)/3\qquad (U=X,Y,V_i).
\]
\end{lemma}
\begin{proof}
We give the local calculation to keep track of the
sphericalization. In either sector the ternary block
at $M$ consists of
\[
                         M,A,A',Z,B,C .
\]
Indeed
\[
           S_3 M=(2M+A+A'-Z-B-C)/3
\]
by \eqref{eq:gthree} as in Lemma~\ref{lem:nine}. For
the converse evaluate at $M_o,M_s$ as there. Both
values are units at three on these six labels by the
preceding lemma and the masses at $B,C$. They vanish
off the indicated blocks and their $J$-translates,
including on $H_i$ since the contributions cancel.
The sector sign and the relative sign of the two
evaluations exclude the remaining labels.

Since three splits, $D_3(-1)$ fixes both dimension
labels. The other four labels are also fixed, by
\eqref{eq:gthree}, Galois invariance and their twists.
The action factors through $\mathrm{PSL}_2(\F_3)=A_4$.
Its three-dimensional simple, with $T_3$-eigenvalues
$1,\omega,\omega^2$, must occur since the involution
$S_3$ acts nontrivially. The remaining three dimensions
are trivial. On the twist-one subspace the nontrivial
direction is proportional to $M-A-A'+Z$, as is seen
by projecting $(I-S_3)M$. Thus
\[
                   (I-S_3)A=-(I-S_3)M .
\]

Use $A$ in the signed sector for the vacuum. On target
coordinates of twist one, the column of $ST^3S$ there
equals that of $S_{\ne3}$, the product away from three.
Indeed the ternary word is the identity on the block,
and away from three use Bruhat, with the diagonal of
parameter three fixing $A$ by splitting. More precisely
the right upper unipotent fixes $A$ and the left one
acts trivially on the target. Hence the difference
between the $ST^3S$ and $S$ columns there is
\[
         (S-S_{\ne3})M_s,\qquad
         S_{\ne3}M_s=(1-J)(M_o+M_s)/2 .
\]
For the latter identity use invariance of $M_o+M_s$
away from three and the interchange of the sector
involution and $J$ by $S_{\ne3}$.

At the ordinary induction labels this difference has
entry $1/6$ at $A,A'$, zero at $H_1,H_2$, and $-1/6$
at $M$. By the insertion formula of \cite[\S2]{R7},
the ordinary third-indicator class (add the two lifts)
therefore has evaluations $1+D/3,1+D'/3,1,1,0$,
respectively. Its inverse character expansion on the
nonlines gives exactly the displayed formula, since
the scalar idempotent sum is $G/3$ and the matrix
evaluation vanishes.
\end{proof}

\begin{theorem}\label{thm:gthree}
A noncommutative Grothendieck ring of rank eight with
irrational $D$, trivial universal grading and three
lines is one of the three rings \eqref{eq:twins}.
\end{theorem}
\begin{proof}
We need only exclude $u=0$. Write
\[
                 V^2=1+hX+kY+\ell L .
\]
The third rotation on the direct sum of the two cube
spaces for the lifts of $V$ has rational trace
$(v+v')/3$ by the proof of Lemma~\ref{lem:gzerothird}.
Since its dimension is $\ell$ and the eigenvalues are
cube roots,
\[
              3\ell-v-v'\in9\Z_{\ge0}.
\]
But $v>3\ell$, and $|v'|<9$. Indeed $D/D'>1$ is a
totally positive quadratic unit, at least $(3+\sqrt5)/2$,
so
\[
          1+(v')^2\le D'/3=n(1+D'/D)<82 .
\]
Consequently $v+v'=3\ell$ and
\[
                     hx+ky=-1-vv'\in\Z .
\]
Every simple occurring on the left has integral dimension,
by Perron domination at every conjugate. The simple $V$
has irrational dimension since $v'<0$.

If $h=k=0$ the lines and the three-cycle give a proper
rank-six subcategory, impossible by
Theorem~\ref{thm:sixbase}. Indeed the products there
are commutative and the two rings over $T$ do not
have three lines. If just one fixed point $X$
has integral dimension, the integral subcategory has
rank four, giving $x=3$ and $X^2=G+2X$. Then $XV$
contains $hL$ with $h\ge1$, so $XV=L$. The resulting
rank-seven subcategory is impossible by
\eqref{eq:corank}.

Thus the integral subcategory has rank five, with ring
$\Rep(C_7\rtimes C_3)$ by \cite{R5}. In particular
$X,Y$ are dual and $x=y=3$. We have $XV=YV=L$
since no integral constituent can occur and the cycle
coefficients are equal. Hence
\[
                   V^2=1+X+Y+\ell L,\qquad
                          v^2=7+3\ell v .
\]
There is a positive conjugate by Proposition~\ref{li:descent}.
Indeed the two remaining signed scalar rows must be
a nonreal pair to distinguish the dual fixed points,
so their codegrees are equal and rational. In this
positive category $\nu_3(V_i)=\ell$ for every $i$.
One can use Lemma~\ref{lem:gzerothird} again, since
the negative lift has no unit in its cube.

\paragraph{Dualizing the integral subcategory.}
Take bimodules over the regular algebra on the three lines.
The integral subcategory becomes pointed of order twenty-one.
Indeed the lines give three dual lines and each of $X,Y$
has nine bimodule structures since the two actions commute.
These have dimension one. Over the three-cycle there are
three simples $W_i$, each over $L$ and of dimension $v$.
The stabilizer in the two-sided action is the cyclic
subgroup generated by $(g,g)$ when the convention is
$U\mapsto gUg$. Its projective representations are
one-dimensional, giving these three choices. The three
dual lines cycle them on the left and inversely on the
right. Indeed the bimodule of an algebra automorphism
given by a character twists the left action by the
inverse character on left multiplication and the right
action by the character on right multiplication.
Thus conjugation cycles the $W_i$. Each is self-dual
since duality commutes with that cycle and is involutive.

The common stabilizer of the $W_i$ is the normal subgroup
of order seven on both sides. Its lines are the line
constituents of $W_i^2$, so $[W_i^3:1]=\ell$ by the
dimension equation and translation. Here the coefficients
of the $W_j$ are equal since $W_i^2$ commutes with the
dual lines. The mixed bicharacter on the order-seven
stabilizer is nondegenerate by Lemma~\ref{lem:gap}.

Morita equivalence preserves the sum of the three third
indicators in this situation. In fact the braided equivalence
of the positive centers preserves dimensions and twists,
and the coefficient of $v$ in the dimension of a central
simple is the total multiplicity of the three nonlinear
simples of dimension $v$ on either side. Apply the
indicator formula \cite[\S2]{R7}. Hence this sum is
$3\ell$, and each third rotation must be the identity.
But $\ell>0$, since otherwise $D$ is integral. On a
nonzero cube space insert a generator of the order-seven
stabilizer at a cut. Its rotate at the adjacent cut
commutes with it up to a primitive seventh root by the
same argument as in Lemma~\ref{lem:thirdcuts}. The two
operators cannot be identical. This contradiction proves
the theorem.
\end{proof}
\section{A commuting three-cycle}\label{sec:grid}
Keep the notation at the start of Section~\ref{sec:gthree},
now with $gV=Vg$. We use a local calculation in which the
two copies of $C_3$ in the pointed double play different
roles.

\subsection{The four directions}
Both based orders are commutative, by the dimensions of
the summands over the line characters. Put
\[
         V^2=1+hX+kY+r_0V+r_1(V_1+V_2),\qquad m=r_0-r_1 .
\]
Use the analogous parameters for positive lifts in the
signed order. The two characters above either nontrivial
line character have values $p$ on $V$ and codegrees $f$
given by
\begin{equation}\label{eq:cp}
              p^2=1+mp,\qquad f=3(1+p^2).
\end{equation}
Write $C_{\xi,p}$ for their labels, $\xi=\omega,\omega^2$
the value on $g$, and call the four labels above the
trivial line character the $A$-labels.

Use the relative center $\mathcal E$ at the positive
copies of $G$ in the sphericalization. Now each simple
has three relative lifts, since conjugation by $g$ is
trivial on classes. The two line generators $g,z$
of the pointed double in the relative center are central
in its ring, the first by the relative crossing, the
second by naturality of the character. Choose the
self-dual relative lift of $V$ with positive dimension.
Fixing the sector sign at $\varepsilon$, write $(a,b)$
for the character of the two generators with values
$\omega^a,\omega^b$. We choose $z$ so that $b$ specifies
the induction vector $I(g^b)$. As in
Section~\ref{sec:gthree} the normalized codegrees for
the trace rescaled by six are $E/\dim Z$ for the first
central label $Z$ of the induction pair. The other label
in the pair belongs to the reversed pointed double.
Its index is a linear function of $(a,b)$ by the
nondegenerate pairing there. In these coordinates the
twist on $Z$ is $\omega^{\pm ab}$ with a uniform sign.

Each of the nine summands has a representative for the
unit and one for $V$. A fixed point $U=X,Y$ contributes
one precisely on a line $a=\lambda_U b$, where
$\omega^{\lambda_U}$ is the mixed commutation scalar at
$g,g$, up to common inversion. Indeed the action of
$g$ changes its relative lift by this character, as in
Section~\ref{sec:gthree}. Whenever neither point
contributes, the two rows again obey \eqref{eq:cp}
with an integer parameter $m_{ab}$ in place of $m$.
These parameters are the Fourier coefficients at
$(a,b)$ of the multiplicities on the nine translates
of the chosen $V$ in its square. They are real by
duality, thus integral, constant on opposite indices
and all congruent to $m$ modulo three. At $b=0$ we
recover the original orders by forgetting the relative
crossing, and $m_{10}=m$.

\paragraph{Overlaps with the unit induction.}
For $j=1,2$ the vector $w_j=I(g^j)$ has norm squared
eight and overlap two with $I(1)$ and with $w_{3-j}$,
in each sector, by the induction isometry as in
Section~\ref{sec:fourfixed}. Its entries at the
induction labels of either sector, counted by their
value on $g$, have the multiplicities of the two
commutators at $X,Y$, with a common choice of inverse
for $j=1$ and the opposite choice for $j=2$.
To see this, use right modules over the group algebra
as in Lemma~\ref{lem:linecomm}. Translation by the
dual cyclic group permutes the three right structures
on the two fixed vertices and fixes the free orbits.
On a given nontrivial character space for this
translation, $g$ acts at $U$ by the commutator or its
inverse. On the induction side the same translation
on the maps to the regular algebra acts by the
character of the line summand in the target. The maps
to $g^j$ are invariant under wrapping $g$ around the
map, since wrapping $g^j$ acts by the twist, which
is one. Thus their dimensions count exactly the
indicated entries. The sign lift exchanges the two
copies of the construction upstairs, giving the same
multiplicities in either sector.

\subsection{A local Fourier identity}
Let $\bar t$ be either root of
$t^2=1+mt$ in a splitting residue field at three. The
two roots are distinct since $m^2+4$ is prime to three.
In the relative order take the residue representation
on which $g,z$ act trivially, $X,Y$ vanish and $V$
acts by $\bar t$. It exists by reduction from $(1,0)$.
In the center of the sphericalization write $W_{ab}$
for the vector of the corresponding decomposition
multiplicities at $(a,b)$, with the pointed double
label suppressed. That is, a characteristic-zero
simple module contributes the multiplicity of this
residue representation in its reduction, at the first
label of its induction pair. All vectors are real
and nonnegative. Use a separate array for either sign
at $\varepsilon$.

\begin{lemma}\label{lem:grid}
In the ternary action one has, with a uniform choice of sign,
\[
       S_3 W_{ab}=\frac13\sum_{i,j\in\F_3}
                             \omega^{\pm(aj+bi)}W_{ij}.
\]
In particular for any column $S e_Q$ with $\theta_Q^{}=1$
and for $q_{ab}=2W_{ab}^{\mathsf t} S e_Q$, one has
\[
               q_{ab}=q_{a0}+q_{0b}-q_{00}.
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{li:invariance} the decomposition column
$\sum W_{ab}\otimes e_{ab}$ is invariant under the local
modular action. We use here the relative Morita equivalence
of Lemma~\ref{lem:relativeCodegrees}. The spherical
structures agree under this description. Indeed on a
relative simple the trace is that of its underlying
object, and the image of a central pair has the dimension
of the first member since the pointed factor has positive
dimensions one. This identifies the transported pivotal
structure by its dimensions, hence also the twists.
The second action is the conjugate pointed action.
Its Fourier matrix gives the first identity.

Now $S_3^{-1}S e_Q$ is fixed by $T_3$. Thus the Fourier
transform of the array $q$ vanishes off the two axes.
This says the array is a sum of a function of $a$ and a
function of $b$, as asserted.
\end{proof}

\subsection{The two trivial commutators}
\begin{proposition}\label{prop:gridlift}
Suppose $\lambda_X=\lambda_Y=0$. The lines have a
twist-one central lift of order three in $\cC$.
The de-equivariantization is a commutative rank-eight
fusion ring with an order-three symmetry fixing just
two simples. The dimension field is quadratic.
\end{proposition}
\begin{proof}
There are two copies of $A$-labels in the overlap with
$w_1$, missing the two or more dimension labels.
The twist-one part of $w_1$ has squared norm four
by the dimension of the relative summand $(0,1)$.
A double copy would be the entire twist-one part, hence
have codegree six by the weight $1/3$ for $2S_{1,Z}$.
It could not be self-dual since the overlap with $w_2$
is two. Its dual would give another six above the trivial
line character, exhausting the mass there. Thus the
two labels are distinct, say $H,H'$, and the dimension
characters generate a quadratic field $K$. By duality
$w_2$ shares exactly these two labels with $w_1$.
The remaining two twist-one labels in $w_1$ are simple
copies. The labels with $a\ne0$ in the array are
also single copies, all distinct. In fact the pointed
double partner at a given nonzero $b$ is determined by
the twist, and the whole overlap of $w_1,w_2$ has been
used.

Both fixed dimensions are multiples of three, in either
order, by the bimodule and insertion arguments in
Lemma~\ref{lem:gzeromass}. Thus the reductions of the
dimension pair give the two different choices of $\bar t$:
orthogonality forces the product of the two $V$-values
to reduce to $-1$, and the quadratic is separable.
In particular $K$ is unramified at three, with splitting
precisely for $3\mid m$ in either sector.

For fixed $\bar t$, $W_{00}$ consists of one dimension
label and a subset of $H,H'$. We claim $W_{01}$
consists of this very subset and one extra label.
Indeed pair $S_3 W_{00}$ with $W_{11}$ and use symmetry
and Lemma~\ref{lem:grid}. Since $W_{11}$ has just one
entry disjoint from the other columns, this gives
\[
      \|W_{00}\|^2-(W_{00},W_{01})=1 .
\]
Here the two overlaps with $W_{01},W_{02}$ agree by
taking imaginary parts. Pairing $S_3 W_{01}$ with
$W_{10}$ similarly gives, with $\xi=\omega^{\pm1}$,
\[
     (W_{01},W_{00})+\xi\|W_{01}\|^2
                  +\xi^2(W_{01},W_{02})=\xi .
\]
Indeed $W_{10}$ is also a single label disjoint
from all the other columns. Since the three coefficients
are integers, both overlaps equal $\|W_{01}\|^2-1$.
The first pairing shows that $W_{01}$ contains the
entire subset of $H,H'$ occurring in $W_{00}$, and
the second now leaves exactly one more label.

\paragraph{The three quadratic parameters.}
Write $m_i$ for the parameters at
$(1,0),(1,1),(1,-1)$ in a given sector. We show they
are either all zero or all the same sign of one.
Every nonzero parameter generates $K$ through the root
of \eqref{eq:cp}. Indeed the normalized codegree belongs
to $K$ by the codegree result for the relative center,
whose Frobenius--Perron dimension is $6D$, and the root
is recovered from it. Put $c=\disc K$.
Apply the projection of Lemma~\ref{li:projection} to the
unit difference of the two vacuum labels and its
$J$-translate, keeping the labels in the six directions
$a\ne0$ (three directions, each with two nonzero indices).
These labels have twists of order dividing three, so
one uses $T^3$ and $T^6$ in place of $T$ and $T^2$,
with no change of the bounds since $3\nmid c$. Thus
\[
   2c\sum_i\frac{m_i^2}{9(m_i^2+4)}
                 \le \begin{cases}(c,2)&\text{ordinary},\\
                                   (c,4)&\text{signed}.
                    \end{cases}
\]
Each pair contributes the squared reciprocal difference
as the vacuum column is translated. The ordinary bound
at even conductor follows also from the raw $T^3$
projection retaining both $J$-copies.

If three splits, one nonzero parameter would have
absolute value at least three. The least possible odd
and even discriminants are thirteen and twenty-eight,
giving a contradiction in either sector. Otherwise all
parameters are nonzero. An even conductor would require
each parameter even, violating the ordinary bound already
at eight. At odd conductor the bound gives $c\le15/2$,
hence $c=5$. Absolute value two gives the field $\Q(\sqrt2)$
in \eqref{eq:cp}, and any larger absolute value
violates the same bound. The signs agree within each sector by
the congruence modulo three.

\paragraph{Finding the central line.}
In the signed array take $Q=P$, the ordinary Perron label,
and the reduction $\bar t$ containing the vacuum at the
origin. We claim $q_{10}=q_{11}$. The comparison involves the
numerator of each entry in the Perron column.
In both positions the root $p$ in the signed row is the
same by reduction and the preceding paragraph. For either
position
\[
                  q_{ab}=\frac{1+p\,s_{ab}}{3(1+p^2)}
\]
where $s_{ab}$ is the Fourier coefficient on the translates
of the relative lift of $V$ in the image of the central pair
$(P,1)$. This follows by applying the induction column formula
in the relative center. The only line in that image is the
unit, since the only line in $FP$ is the unit and its
relative crossing is trivial by adjunction. Equivalently
the unit map in $FP$ has trivial character since $P$
lies over the trivial character of $G$. The pointed double
contributes the vacuum entry $1/3$.
The integers $s_{ab}$ are real by self-duality, and are
congruent modulo three. For both roots the numerator is
positive by the Perron column. At $m_i=0$ this gives
$s_{ab}=0$. For $|m_i|=1$ it gives $s_{ab}\in\{0,m_i\}$,
so congruence proves the claim.

By Lemma~\ref{lem:grid}, $q_{01}=q_{00}$. Removing the
shared labels gives a single simple over $g$ with
Frobenius--Perron dimension one. Its twist is one.
The central lift descends from the sphericalization
since the label is in the signed sector. More explicitly,
its crossing with the kernel line $\varepsilon$ is trivial
by the monodromy with $J$ (the dimension of $J$ is $-1$).
Thus the crossings on the two lifts of each object agree
on forgetting, and give a crossing downstairs. The lift
is unique by trivial universal grading, hence has order
three. It generates a Tannakian subcategory.

\paragraph{The quotient.}
Write $\cA$ for the de-equivariantization. The three
lines give the unit and the three-cycle gives one more
fixed simple. Each of $X,Y$ splits into an orbit of
three by cyclic equivariantization. The invariant algebra
of $K_0(\cA)_\C$ is commutative, being the image of the
original algebra by forgetting equivariance. On the
complexified ring the deck generator has trace two,
accounted for by the two fixed scalar factors of the
dimension characters. In fact these are distinct since
the simple dimensions generate $K$, also after splitting.
Any further fixed matrix factor would have the action
by conjugation by a matrix with distinct eigenvalues,
since its invariant algebra is commutative. Its size
would be at most two by rank, and its trace contribution
strictly positive. A moved orbit of factors contributes
zero to the trace and has a copy of the factor in the
invariants. Thus only moved scalar factors remain.
This proves the proposition.
\end{proof}
\section{The quotient with two fixed objects}\label{sec:deck}
We classify the quotient in Proposition~\ref{prop:gridlift}.
Write $\Gamma$ for its cyclic symmetry, $1,V$ for the fixed
objects, and $X_i,Y_i$ for the two triples. Thus $V$ now
denotes the image of any of the three objects previously
called $V_i$. Write $a,b,v$ for the dimensions on the
triples and at $V$ respectively, and put
\[
       N=1+3a^2+3b^2+v^2=D/3,\qquad F=\Q(N),\quad c=\disc F .
\]
By the preceding proof $F$ is quadratic, either $\Q(\sqrt5)$
or split at three. Also $N$ is a unit at three since
$v^2\equiv1+mv$ there and $1+v^2\ne0$ in residue.
All codegrees in either order are therefore units at
three by Corollary~\ref{li:primeexp}.

\begin{theorem}\label{thm:deck}
In Proposition~\ref{prop:gridlift} there are exactly
three original rings. They are the product
$\Fib\boxtimes\Rep A_4$, the cyclic permutation
equivariantization of $\Fib^{\boxtimes3}$, and the
equivariantization giving the $4442$ even part.
\end{theorem}

\subsection{The lines of the quotient}
Since $v>1$, the quotient has one, four or seven lines.
At seven it is near-group with a nondegenerate commutation
form on $C_7$ by Lemma~\ref{lem:gap} and positive descent
for near-group rings \cite[Lemma~3.4]{R6}. No order-three
automorphism of $C_7$ preserves such a form.
At four the line group is Klein and the nonlines form
a regular orbit by Theorem~\ref{thm:fourirr}. If the
quotient has a grading, its universal grading group
cannot have a nontrivial quotient on which $\Gamma$
acts trivially. Indeed such a grading descends to a
grading of the equivariantization by using the common
degree of an orbit. By Theorem~\ref{thm:irrgraded} and
its proof, the only remaining graded possibility is
the product of Fibonacci with the Klein group. More
explicitly, neutral rank at least three gives grading
group of order two in the irrational case, and at
neutral rank two the ring is the product with a group
of order four. The same argument excludes any grading
if there is just one line.

In the ungraded case with four lines, the models of
Proposition~\ref{prop:orbitmodels} leave $h=0$, since
$V$ is self-dual. In the notation of \eqref{eq:gen4},
the coefficient $[V^2:V]$ in the quotient is $n=1,2$.
For $n=2$ the field is $\Q(\sqrt{17})$, neither of
the two possibilities above. For $n=1$ the order-three
action and equivariantization are given in
\cite[\S3]{Grossman2D2}.

In recovering a ring from its quotient in this section
an orbit of length three gives one object, a singleton
gives three, and the tensor unit has the prescribed lift.
Write $V_0$ for the self-dual lift of $V$. All products
are determined by forgetting and reciprocity, except
possibly the distribution of $[V^2:V]$ in $V_0^2$.
Indeed multiplying an object from a free orbit by a
line does not change it, so its product with any object
has equal coefficients on every lifted triple. The line
coefficients of $V_0^2$ follow by rigidity. In both of
the four-line cases $[V^2:V]=1$, forcing just $V_0$ by
duality. The graded quotient gives the product with
$\Rep A_4$, using the action cycling the Klein lines.

\subsection{Two triples of character rows}
Suppose henceforth that the unit is the only line in
the quotient. Every nonunit has irrational dimension.
Indeed the integral subcategory is $\Gamma$-invariant.
The possible proper ranks other than one are $2,4,5,7$.
The first three are excluded by \cite{R2,R4,R5}: at five,
$\Rep A_5$ has no triple of equal nonunit dimensions.
At seven use Theorem~\ref{thm:irrone}.

The six rows outside the two dimension rows form two
$\Gamma$-orbits of length three in each order. For the
signed assertion the generator permutes the positive
lifts, and again its trace is two. Its action fixes the
two signed dimension rows by Proposition~\ref{li:fields}.
A matrix block would be unique and contribute a positive
trace, since the absolute square of the trace of a
two-dimensional matrix of order dividing three is
positive. Hence this order too is commutative.

In either order use $N_0,N_0'$ for the two dimension
codegrees and $h,j$ for the codegrees on the triples.
We take $N_0\ge N_0'$ and, in the nonrational case,
$h>j$. The four characters on the invariant algebra are
the two fixed ones and the restrictions of the two
triples. On representatives $1,\sum X_i,\sum Y_i,V$
the squared row norm is calculated with weights
$1,1/3,1/3,1$. The four weighted norms are
$N_0,N_0',h/3,j/3$ respectively, by averaging the
rows. Write
\[
 s=1/N_0+1/N_0'=1-3/h-3/j,\qquad
 R=N_0/N_0',\qquad T=R+1/R.
\]
The two numbers $h,j$ are rational integers or a
conjugate pair in $F$. The projection to the two triples
and the dimension pair gives
\begin{equation}\label{eq:deckproj}
  c\left(s^2\frac{T-2}{T+2}+
          3(1/h-1/j)^2\,\mathbf1_{h\notin\Q}\right)\le1
\end{equation}
in the ordinary order for odd $c$, by
Theorem~\ref{li:fourier}. In the signed order at odd $c$
the same estimate uses the signed difference of the
vacuum and its $J$-translate as source after Fourier
projection. For even $c$ before descent the two bounds
are respectively two and four. After positive descent
the ordinary bound is always one.

\paragraph{The dimension plane.}
We recall the lattice calculation of \cite[\S16]{R7}
in a form useful for the triples. Let $P$ denote
orthogonal projection in the simple basis onto the plane
of the dimension pair $d,d'$. Take a primitive integral
direction $u$ of $d-d'$ and write
\[
   B=u^{\mathsf t}u,\qquad
   H=P e_1/s,\qquad d=H+\alpha u,\qquad
   \Delta=B/s.
\]
Here $e_1$ is the tensor unit basis vector. Then
\begin{equation}\label{eq:deckplane}
 H\perp u,\quad H^2=1/s,\quad
 \alpha\alpha'=-1/(sB),\quad
 N_0=(1+R)/s,\quad
 \Delta\sim c(T+2),\quad \Delta\in\Z,
\end{equation}
where $H^2$ denotes squared norm and $\sim$ denotes
equality of rational squareclasses. Indeed $u$ vanishes
at the unit and $H$ has entry one there, so the first
three formulas follow by projection and orthogonality.
An integral basis of the saturated plane lattice is
$u,b_0$ with $(b_0)_1=1$, by writing the dimensions in
an integral basis of $F$ containing one. The Gram
determinant is $\Delta$, also equal to $N_0N_0'$ up
to the squareclass of the field discriminant by taking
the two conjugate rows. This proves the formulas even
if the two codegrees are equal.

If $L P$ is integral then
\begin{equation}\label{eq:deckdiv}
         \Delta\mid L^2,\qquad B\mid L(Ls),
                    \qquad LsH\ \text{integral}.
\end{equation}
Indeed projection of the integral lattice gives the
full dual of the saturated lattice, so its discriminant
group has exponent dividing $L$. The last assertion
uses the unit column. In the ordinary case we choose
$u$ positive at all nonunits by the strict Perron
inequality there. Thus
\begin{equation}\label{eq:deckB}
        B=3u_1^2+3u_2^2+u_3^2\ge7
                     \qquad(u_i>0,\ \gcd(u_i)=1),
\end{equation}
where the subscripts indicate the two triples and $V$.

\subsection{When the field splits at three}
Suppose $h,j$ are nonrational. Write $T_h=h/j+j/h$.
As in Lemma~\ref{lem:gzeromass}, a nontrivial totally
positive unit has trace at least eleven here. Therefore
if $R>1$ the left hand side of \eqref{eq:deckproj} is
at least
\[
        \frac{9c}{13}\left(s^2+(1-s)^2/3\right)
                                   \ge\frac{9c}{52}.
\]
This exceeds one at $c\ge13$ and four at the least
even possibility $28$. Thus $h,j$ are rational except
possibly in the signed order at $R=1$. In that case
$N_0=2/s$ is a rational integer, and divisibility by
$h$ in the algebraic integers implies
\[
         2/s\ge 3\sqrt{T_h+2}/(1-s).
\]
For odd $c$ the projection requires
$(1-s)^2\le 39/(9c)$, for even $c$ it requires
$(1-s)^2\le156/(9c)$. Neither is possible at
$c\ge13,28$ respectively. This proves positive descent
by Proposition~\ref{li:descent}.

\subsection{Conjugate triple codegrees at five}
Take $c=5$ and $h,j$ nonrational. Write $u_0=\phi^2$,
$T_i=u_0^i+u_0^{-i}$ and
\[
  R=u_0^n,\qquad h/j=u_0^r,\qquad
  A_i=(T_i-2)/(T_i+2).
\]
Here $n\ge0$, $r\ge1$. The four invariant rows are
permuted in two pairs by Galois. Thus $N_0N_0'hj$ is
a square, by the determinant with column weights
above. Since $T_i+2$ is a square for even $i$ and five
times a square for odd $i$, $n\equiv r\bmod2$. Also
\[
         A_n s^2+A_r(1-s)^2/3\le1/5,\qquad
         A_1=1/5,\quad A_2=5/9,\quad A_3=4/5 .
\]
If $n,r\ge3$ this forces $n=r=3$, $s=1/4$,
$N_0=h=4(1+u_0^3)$. It is impossible in the ordinary
order by uniqueness of the dimension codegree at its
maximum (use the equality case of Perron domination,
or equality of the absolute values of all character
entries). Here and below, equality at a character of
the ordinary order forces a grading by its phases.

We give the remaining checks also for the signed order
to justify descent when the ordinary triples are rational.
\begin{itemize}
\item If $r\ge3$ and $n=0,1$, use
\[
        s\le\frac{\sqrt{T_n+2}}{\sqrt{T_n+2}
                                      +3\sqrt{T_r+2}}
\]
by divisibility of the signed dimension by $h$.
At $n=0$ we have $r\ge4$, giving $s\le2/23$, contrary
to the projection. At $n=1$ we obtain $s\le1/7$ while
the projection gives $s\ge1/7$. Thus $r=3$,
$N_0=7(1+u_0)$. These small $n$ are impossible in the
ordinary case here because $n\ge r$ there by Perron
domination (Proposition~\ref{li:fields}).
\item At $n=2$ the norm of $1+u_0^2$ is nine, hence
$s$ has valuation one at three by $N_0=(1+u_0^2)/s$.
This contradicts $s=1-3/h-3/j$.
\item For $r=2$ write $h=L u_0$,
$L=9/(1-s)\in\Z$, $L\ge10$. Then $LP$ is integral
by summing the two triple projections: the factor
$L$ clears both denominators, and the result is rational.
For $n\ge4$ the projection gives $s<2/5$ (substitute
$A_4=45/49$). For $n=0$ the preceding divisibility
bound gives $s\le2/11$. Thus $10\le L<15$.
By \eqref{eq:deckplane}, $\Delta\sim5$, so
\eqref{eq:deckdiv} forces $L=10$ and
$\Delta=5$ or $20$. But $B=\Delta/10$ can be neither
$1/2$ nor two, even allowing zeros in the integral
form $3u_1^2+3u_2^2+u_3^2$.
\item For $r=1$ write $h=L(1+u_0)$,
$L=3/(1-s)\in\Z$, $L\ge4$. The integrality of $L$
uses $1+u_0=2+\phi$. Again $LP$ is integral. To see
this, sum the three outer products of the characters
of codegree $h$. This is a matrix of integers of $F$,
since the orbit is preserved over $F$. Divide by
$1+u_0=\phi\sqrt5$ and add the conjugate. The different
of $F$ is $(\sqrt5)$, so the resulting entries are
integers. If $n=1$ the ordinary case is impossible by
$N_0>h$, and the signed norm bound gives $s\le1/4$,
so $L=4$. For $n\ge3$ the projection gives $s<1/2$,
hence $L=4,5$. In the ordinary case $L=4$ contradicts
$B\mid L(L-3)$.
\end{itemize}

\paragraph{Descent for ordinary rational triples.}
Suppose the ordinary triple codegrees are rational
and write $L_0$ for their least common multiple and
$s_o=\Tr_F(1/N)$. If the signed triples are rational
use Proposition~\ref{li:descent}. Otherwise use the preceding
list. The integer $L_0$ divides $N_0$ on the signed
side. In particular the cases $N_0=7(1+u_0)$ and
$4(1+u_0^3)$ have $L_0\mid7,8$ respectively.
The ordinary reciprocal sum then forces $s_o\le s$
in either case: for seven one needs both sevens, and
for eight both eights. For the remaining signed cases
one has $r=1$ and $s=1/4$ or $2/5$.

Here is a direct descent argument for these latter
possibilities. Let $N/N'=u_0^d$ so $d\ge n$ by
Proposition~\ref{li:fields}, and take the larger signed
dimension $N_0$. Since $N_0/N$ is integral,
\begin{equation}\label{eq:deckN}
            1\le\operatorname{Nm}(N_0/N)
             =\frac{T_n+2}{T_d+2}\left(\frac{s_o}s\right)^2.
\end{equation}
If $d=n$ the quotient is rational, hence one by the
Perron bound. If $s_o\le s$ this already settles the
matter. For $d>n$ the ordinary projection gives
\[
              1\le \operatorname{Nm}(N_0/N)
                          \le\frac{T_n+2}{5s^2(T_d-2)} .
\]

For $n=1$, $N_0=4(1+u_0)$ would require $L_0\mid4$,
impossible. For $n\ge3$ the last bound is below two at
$d=n+1$ and below one at $d\ge n+2$. Indeed the two
ratios $(T_n+2)/(T_{n+i}-2)$ decrease with $n$, by
writing them as $u_0^{-i}(1+u_0^{-n})^2/
(1-u_0^{-n-i})^2$. At $d=n+1$ norm one is impossible
since $(T_n+2)/(T_d+2)$ is not a rational square.
This proves positive descent in all ordinary rational
cases.

\paragraph{The remaining ordinary moving case.}
It has $r=1,L=5,s=2/5$, $n\ge3$ odd. Since $B\mid10$,
\eqref{eq:deckB} gives $u_1=u_2=1,u_3=2$.
The nonunit entries of $2H$ have squares summing to
six. Orthogonality to $u$ gives entries $-1,1,0$
on the two triples and $V$, after ordering. Therefore
\begin{equation}\label{eq:deckfib}
        a=(v-1)/2,\qquad b=(v+1)/2,\qquad
        v=\phi^n,\qquad N=\tfrac52(1+v^2).
\end{equation}
Indeed $vv'=-1$ by \eqref{eq:deckplane} and $R=v^2$.
Integrality forces $3\mid n$ by reduction modulo two.
Let $z$ denote the value of $V$ at a character of
codegree $h$. Orthogonality to the two dimension rows
gives $1-z,-1-z$ for the sums on the two triples.
The weighted norm gives $h=5(1+z^2)$ so $z=\pm\phi$,
and $z'= -1/z$. All rows are real since duality
commutes with the three-cycle and preserves each orbit.

The third-indicator class in the ordinary ring is
exactly $V^2$. Indeed by Proposition~\ref{li:rotation} it has
evaluation $f/f'$ on each ordinary character of codegree
$f$, since three is prime to the norm of $N$ and acts
nontrivially on $\sqrt5$. Use the sum of the two lifts
as in Lemma~\ref{lem:gzerothird}. The values $f/f'$
are the squares of the entries at $V$. Consequently
\[
  \frac{v+v'-(z+z')}{5}=[V^2:X_i]\le [X_i^2:X_i].
\]
Here the first equality is obtained by adding the
contributions $a/N'+a'/N$ and
$(1-z)/j+(1-z')/h$. If $n\ge9$ then $v>76$.
The character formula bounds the right side by
$v/20+1+5$: use $a^3/N<v/20$, $|a'|<1$ and
$|\chi(X_i)|\le\sqrt h<5$ on the remaining rows,
whose squared entries with reciprocal weights sum to
at most one. This is a contradiction.

Hence $n=3$ and $a=\phi$. The integer $[V^2:X_i]$
is one by the same formula, so $X_i^2=1+X_i$.
By Theorem~\ref{thm:fibsquare} and the quadratic
dimension field the quotient ring is $\Fib^{\boxtimes3}$.
The action cycles its three Fibonacci generators.
The coefficient $[V^2:V]=1$ again determines the lift.
The cyclic permutation of three copies of a Fibonacci
category supplies the model.

\subsection{The two rational triples}
We have a positive conjugate, and use $h\le j$ in
the ordinary order. Put $L=\operatorname{lcm}(h,j)$,
$A=Ls$ and keep $T=N/N'+N'/N$.
In addition to \eqref{eq:deckdiv} we have
\begin{equation}\label{eq:deckstatic}
       L\mid T-2,\qquad A^2\mid T+2,\qquad
       s^2\le1/c+4/L^2,\qquad T-2=\Delta l^2,\quad
                              l\in\Z_{>0}.
\end{equation}
Here $LP$ is integral by the two sums on the complementary
characters. For the rest we recall the proof of
\cite[\S16]{R7}. The forgotten conjugate vacuum has
eigenvalues $N/N',N'/N$ and one elsewhere, hence is
$1+l u$ with $l$ integral by primitivity. Evaluating
at $d$ gives $l=s(\alpha+\alpha')$, and substitution
gives the last equality. In the basis of the dimension
lattice write $d=b_0+xu$. The coefficient of $x$ in $N$
on reducing by the monic quadratic for $x$ is
$B(\alpha+\alpha')=\Delta l$. Both $N/h$ and $N/j$
lie in $\Z+\Z x$ by positive induction, giving the
first divisibility. Moreover $N/L$ is integral, so its
norm gives the second. The inequality follows by
adding $4/\operatorname{Nm}N$ to the squared
reciprocal difference.

Neither $h$ nor $j$ is divisible by three, and $h>3$.
If $h<j$ the invariant characters on the triples have
integer entries, being Galois fixed. For the first
triple write $a_1,b_1,z$ for the values on the two
orbit sums and $V$. Thus
\[
        h=3+a_1^2+b_1^2+3z^2,\qquad
                         1+a_1a+b_1b+zv=0 .
\]
This excludes four. At five the individual three rows
are rational: Galois commutes with their three-cycle,
so otherwise there is a cyclic cubic field unramified
outside five by Proposition~\ref{li:conductor}. This is impossible
by cyclotomicity. They have distinct reductions modulo
five by their squared distance ten. Each needs another
row in its geometric residue block at five by local
integrality of the mass. Neither dimension row can
join one because it is fixed by the three-cycle.
Thus each has exactly one partner from the other
triple. Then $1/5+1/j$ is integral at five, so $s$
is integral there. This gives $5\mid A$ as well as
$5\mid L$, contradicting \eqref{eq:deckstatic}.

\paragraph{Unequal triples.}
For $7\le h<j$ the determinant on the four invariant
rows gives $hj(T+2)\sim c$. Since $L\mid T-2$, all
odd primes dividing the square-free part of $hj$
divide $c$. At two one may directly use the determinant.
In fact $T+2$ is the squared trace of a square root of
the totally positive unit $R$.

If $c=5$ then $hj\sim1$ or $5$, by $R$ a power of
$\phi^2$. For $h=7$ this gives $j\ge28$, excluded by
$s^2\le1/5+4/j^2$ already at $28$. For $h=8,10$
the same bound gives $j<19,14$ respectively, leaving
only $(8,10)$ by squareclasses and $3\nmid j$.
For $h\ge11$ we have $j\ge13$ and already
$1-3/11-3/13>\sqrt{1/5+4/13^2}$.
For $(8,10)$, $L=40$, $A=13$. Writing $R=\phi^{2n}$
one needs $n$ even by $5\mid T-2$. Modulo thirteen
$\phi^2$ has order fourteen: $(\phi^2)^7=-1$
there, and $\phi^2\ne-1$. The requirement
$13\mid T+2$ would make $n$ odd.

If three splits, $c\ge13$ and
$s^2\le1/13+4/L^2$ leaves only $h=7$, $j=8,10,11$.
Indeed at $h=8,j=10$ use $L=40$, and larger $j$
are excluded already by $L\ge j$. For these three
pairs $c$ must be divisible by $7,35,77$ respectively,
and $c\le (s^2-4/L^2)^{-1}$ gives upper bounds
$27,14,12$. No real quadratic discriminant in these
ranges is divisible by the indicated number and split
at three. For the first the only possibility below
twenty-eight divisible by seven is twenty-one.

\paragraph{Equal triples.}
If $h=j$, the inequality of \eqref{eq:deckstatic} gives
$h\le11$ at five and $h\le8$ when three splits. We
check the four possibilities.
\begin{itemize}
\item At seven and eleven the second indicator vector
has value one on all six rows by Proposition~\ref{li:rotation}.
Thus after subtracting the unit it is proportional to
$u$, since its unit coefficient is zero. The coefficient
at $V$ is nonzero, so $u$ has all seven entries one off
the unit. This excludes eleven by $B\mid LA=55$.

At seven $\Delta=49$ and $H$ is integral with
$H^2=7$. Orthogonality to $u$ gives opposite unit
entries on the triples and zero at $V$. Hence
$v=\alpha$, $vv'=-1$, $v+v'=7l$ and
$N=7(1+v^2)$. The polynomial at seven has distinct
roots $\pm1$ in residue, so seven splits in $F$.
Also $T-2\ge49$ gives $c\le53$ by projection.
The only remaining field has $c=37$: the real
quadratic discriminants at most $53$ split at three
are $13,28,37,40$, and five is inert at seven.
Since $v^2\equiv1\bmod3$ in this case, $3\mid l$.
The indicator vector is the unit plus or minus $u$.
For the nonconstant vacuum coordinate of
$4S+ST^2S$ in the positive center, subtracting the
two conjugates gives absolute value at least
\[
                  \frac{5l-2}{\sqrt{49l^2+4}}
                          >3/\sqrt{37}.
\]
Indeed the indicator evaluation is $1\pm7v$.
This contradicts Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} since
$\eta_{37}(2)=-1$.

\item At eight $B\mid16$ so
$(u_1,u_2,u_3)=(2,1,1)$ up to interchange.
The nonunit entries of $2H$ have
$3a_1^2+3b_1^2+z^2=12$ and $6a_1+3b_1+z=0$,
so $a_1=0$. Thus $a=2\alpha$ has norm $-1$ and
trace $8l$, giving $F=\Q(\sqrt{16l^2+1})$ with odd
discriminant one modulo eight. But
$c\le16(T+2)/(T-2)\le17$ since $\Delta=64$.
The field of discriminant seventeen is inert at three.

\item At ten necessarily $c=5$. Here $5\mid T-2$
gives even exponent in $R=\phi^{2n}$. Thus $T+2$
is a square and $\Delta\sim5$. By $\Delta\mid100$
it is five or twenty, and $B=2\Delta/5$ leaves only
two or eight. Neither is possible in \eqref{eq:deckB}.
\end{itemize}
This finishes the proof of Theorem~\ref{thm:deck}.%

\section{Nontrivial commutation on a commuting three-cycle}
\label{sec:mixedthree}
We use the arrays of Lemma~\ref{lem:grid}. A direction
means the two nonzero multiples of a vector of $\F_3^2$.
Call it a direction of dimension two if neither fixed point
is supported there, so that it has the two rows
\eqref{eq:cp}. In a fixed sector, with a fixed residue
$\bar t$, either index of such a direction gives a single
label in the array.

\subsection{One nontrivial form}
\begin{proposition}\label{prop:mixedthree}
Exactly one nontrivial commutation form is impossible.
\end{proposition}
\begin{proof}
Both fixed points are self-dual by transposition of
the forms. Write $\lambda_X\ne0,\lambda_Y=0$.
Work in either sector. The two overlaps of $w_1$ with
unit induction are an $A$-label $H$ and a $C$-label
$C_0$. The latter has a prescribed nontrivial line
character. Since there is just one such overlap,
the root $p$ must be rational. Otherwise an automorphism
fixing $\omega$ exchanges the two real roots and
preserves $w_1$ by the induction formula. Thus $m=0$,
$p=\pm1$. The norm squared at twist one is three,
so $w_1$ there consists of $H,C_0$ and one further
label $Z$. The other two twists have squared norms
two and three. All multiplicities are one. In particular
the relative summands are scalar. The overlap with $w_2$
includes $H$ and does not include $C_0$.

\paragraph{The three relative rows at twist one.}
These have real integer values at the self-dual
representatives $Y,V$. Indeed over $\Q(\omega)$ all
three labels are separately fixed on induction, since
the three positions are distinguished by their
overlaps and line values. The pointed double also has
its entries in $\Q(\omega)$. With entries $y,v$ their
normalized codegrees are $3+y^2+3v^2$. At $C_0$
the codegree is six, so $y=0$, $v=\epsilon=\pm1$.
The other two rows therefore have $v=-\epsilon$
and $y$-values of product $-6$. Thus their codegrees
are
\[
                         (7,42)\quad\text{or}\quad(10,15).
\]
Write $f_*$ for the multiple of three, $f_0$ for the
other. In particular $W_{01}$ consists of $C_0$ at
one residue and of the $f_*$ label at the other.
The two residues on the $V$ coordinate are $1,-1$.

Take the direction $(s,1)$ of dimension two with
$s\ne0$, $s\ne\lambda_X$. Its parameter $m_*$ is a
multiple of three. We first prove $m_*=0$. There
are at most three $A$-labels in the dimension orbit
since it misses $H$. If $m_*\ne0$ then $K$ contains
the quadratic field of its codegrees, so has degree
two. The two labels at $(s,1)$ must both be disjoint
from $w_2$. Otherwise Galois over $\Q(\omega)$ gives
two more common labels besides $H$. Thus this direction
alone costs
\[
                    \frac{2c m_*^2}{9(m_*^2+4)}
\]
in the projection calculation of Proposition~\ref{prop:gridlift}.
Its field splits at three so $c\ge13$ odd or $c\ge28$
even. As before this exceeds even the signed bound.

\paragraph{Pairing two columns of the array.}
Here are details of the overlaps, which also locate the
dimension rows. At $(s,1)$ the unique label of a given
residue can coincide with the one at $(-s,-1)$ only
in the same residue. Indeed a cross coincidence would
give two by duality, and only one further overlap of
$w_1,w_2$ is available. Similarly $C_0$ occurs at
$(0,1)$ and $(\pm1,0)$ in the same residue. Otherwise
pair the Fourier formula for $W_{10}$ of one array
with $W_{s1}$ of the other and use symmetry. On the
side evaluating against $W_{s1}$ there are no overlaps.
On the other side the single cross coincidence would
give a nonzero entry, using $C_0$ or its dual.

In a fixed array put $e=(W_{s1},W_{-s,-1})$.
Pairing $S_3 W_{10}$ with $W_{s1}$ gives $e=1$
in the residue of $C_0$ and zero in the other. Indeed
after cancelling the contribution of the two vectors
themselves, the only possible remaining terms are the
opposite index of $W_{s1}$ on one side and the overlap
of $W_{10}$ with $W_{01}$ or $W_{02}$ on the other.
Next pair $S_3 W_{00}$ with $W_{s1}$. This gives
\[
             \|W_{00}\|^2-(W_{00},W_{01})=1+e
\]
by taking real and imaginary parts.

Apply Lemma~\ref{lem:grid} at the vacuum column.
Since the two directions of dimension two have
parameter zero, $q_{00}=q_{01}$.
In the array of $C_0$ we have exactly two $A$-labels
at the origin and the sum of their reciprocal
codegrees is $1/6$. In the other array we cannot
have a common label at $(0,0),(0,1)$, since that
alone exhausts the mass and the norm formula requires
another. Thus there is one label of codegree $f_*$
at the origin. The fourth $A$-label has codegree
$f_0$ by the mass. This fourth row is $H$.
Indeed consider the residue representation of that row
in the relative ring. Its $X$-value is zero since in the
ordinary or signed ring $X^2$ vanishes after setting
$g=1$ in residue, by Lemma~\ref{lem:gap}. Thus its
$Y$-value must be nonzero or it would already have been
counted. Apply the proof of Lemma~\ref{lem:grid} to
this residue. All its columns with $a\ne0$ are zero,
since then $Y$ acts by zero. Fourier transformation
at $(1,0),(-1,0)$ shows the remaining three columns
coincide. This proves the claim.

To identify the paired residue write $p_X=[VX:X]$,
$q=[VX:Y]$ in the given order. At $g=1$ we have
\[
 \begin{split}
    X^2&=3+3aX+3bY+3p_XV,\quad
    XY=3bX+3cY+3qV,\\
    Y^2&=3+3cX+dY+3rV .
 \end{split}
\]
Since $Y$ on $H$ is nonzero in residue, $3\nmid d$.
Thus on the other three rows $Y$ has valuation at least
one. The middle equation gives $3\mid q$, since
$X$ has valuation at least $1/2$. Comparing $X$ in
$V^2X=V(VX)$ now gives $p_X^2\equiv1\bmod3$.
At the residue $V=p_X$, $X^2/3$ reduces to two,
so there is ramification. This identifies the pair
as an inertia orbit. The singletons of distinct
codegrees are rational, the dimension orbit is this
pair, and $K$ is quadratic. These conclusions apply
in both sectors.

All complementary codegrees are rational, so we have
positive descent by Proposition~\ref{li:descent}. The
calculation of \eqref{eq:deckstatic} applies to the
original rank-eight ring with $s=1/6$ and $L=42$ or
$30$, the least common multiple of the complementary
codegrees. Then $L\mid T-2$ and $(L/6)^2\mid T+2$,
contradicting their common odd divisor.
\end{proof}
\subsection{Two nontrivial forms}
Assume $\lambda_X,\lambda_Y$ are both nonzero.
There are no $A$-labels over $g$, and the two
twist-one copies are $C$-labels. In the case of equal
forms they are the two roots over a common nontrivial
line character. In the opposite case they are single
copies over different characters, so $m=0$ by the
same Galois argument as in Proposition~\ref{prop:mixedthree}.
The assertions are in either sector.

We first give the local calculation at three. Put $M=r_0+2r_1$.
On the two fixed points let $B$ be the symmetric matrix
with entries $[VU:W]$, $U,W=X,Y$. In case of
self-dual fixed points write it as
$\left(\begin{smallmatrix}p&q\\q&r\end{smallmatrix}\right)$
and use \eqref{eq:gpoly} with $V^2$ replaced by the
formula in Section~\ref{sec:grid}. When $X,Y$ are dual,
the two diagonal entries are equal to $p$, the other
entries $q$, and
\[
             XY=G+3a(X+Y)+pL,\qquad
             X^2=3aX+3bY+qL .
\]
These coefficients are multiples of three at the fixed
vertices by Lemma~\ref{lem:gap}. Comparing $V^2X,V^2Y$
and $X^2Y$ as in Lemma~\ref{lem:threelocal} gives
\[
            B^2=I+m B,\qquad \det B=-1,\qquad
                         \tr B=m\pmod3 .
\]
For instance, in the dual case the coefficient of
$X$ in $X^2Y=X(XY)$ gives
$9a^2+9b^2+3q^2=3+18a^2+3p^2$.
Divide by three before reducing to get $q^2=1+p^2$
in residue.

All four $A$-rows reduce to one of the two choices
$\bar t$, with two of each by the characteristic
polynomial of $V$ modulo three. Indeed both fixed
entries vanish, by their squares. On a row with
$V$-value $z$, the codegree satisfies
\[
                 f/3\equiv1+z^2+2+mz=1-mz
                        =-(1+z^2)\quad\text{in residue}.
\]
Here in the dual case use $XY$ for the two squared
moduli. In particular $f$ has valuation one. As in
Lemma~\ref{lem:threelocal}, the determinant at the
four columns has valuation one and each paired
difference has valuation at least $1/2$. Thus inertia
interchanges each pair and $[K:\Q]=2,4$. In particular
the action on these four labels at three has exponent
two.

\begin{lemma}\label{lem:gmargins}
In each sector the sum of the reciprocal codegrees of
the two $A$-rows at a residue $\bar t$ is
\[
                      q_t=\frac1{3(1+t^2)},
\]
where $t$ is the lift at \eqref{eq:cp}.
If the forms are opposite then $m=0$. For equal forms,
either $m=0$ in both sectors or $|m|=1$ in both sectors.
In the equal-form case the arrays $2W_{ab}^{\mathsf t}
S e_1$ are constant, of value $q_t$.
\end{lemma}
\begin{proof}
For opposite forms consider $(\lambda_X,1)$.
At this index only $X$ contributes besides $1,V$.
Use its self-dual relative representative. The
three-dimensional summand is commutative and the
projected multiplication is of the form
\[
    X^2=3+3a_*X+3p_*V,\quad
    XV=p_*X+3h_*V,\quad V^2=1+h_*X+m_* V .
\]
Indeed the relative line stabilizer gives the constant
three and the divisibility at $X$ is as in
\eqref{eq:relative3}. The representatives are self-dual,
so inner products give the remaining coefficients with
weights $1,1/3,1$ in the row norm convention
(equivalently the row codegree is $3+x^2+3z^2$).
Here $m_*\equiv0$, $p_*\equiv p$ modulo three,
by evaluating the real Fourier sums on the relative
lifts. Associativity gives $p_*^2\equiv1\bmod3$.
There are two roots at the residue $p_*$ and one at
$-p_*$, by the reduction of the $V$-matrix. In the
second summand $(\lambda_Y,1)$ these counts are
reversed since $p+r\equiv0$.

The singleton in each of the two summands has integer
entries $x,z$. Indeed Galois over $\Q(\omega)$ can
only interchange the ramified pair or move all three
if there is a cubic orbit. The latter is impossible:
at the paired residue $x^2/3\equiv 1+p_*z=2$, so
inertia contains a transposition, whereas the character
fields are abelian. The real entries therefore belong
to $\Q$. Its codegree is at least six, since $z$ is
a unit at three. By Lemma~\ref{lem:grid}, at each
residue the two sums of reciprocal codegrees at
$(\lambda_X,1)$ and $(\lambda_Y,1)$ are the same.
Here both values at $(\pm1,0)$ are $1/6$.
These two singleton reciprocals, one at each residue,
must therefore sum to $1/3$. Both equal $1/6$.
At $(0,1)$ both labels have codegree six since they
are shared with the unit induction. As this is also
a direction of dimension two, this proves the
formula at the origin.

\paragraph{Equal forms.}
Let $(s,1)$ be the direction of dimension two with
$s\ne0$. Pairing $S_3W_{00}$ with $W_{s1}$ as in
Proposition~\ref{prop:mixedthree} gives
\[
                      2=1+(W_{s1},W_{-s,-1}).
\]
Thus these latter labels coincide for each root.
They use up the overlap of $w_1,w_2$. Each $W_{10}$
is one of $W_{01},W_{02}$ in the \emph{same} array.
For if it occurred in the other array, pairing
$S_3 W_{10}$ with $W_{s1}$ in the other array would
give zero on one side and a nonzero term on the other.
Consequently the two axis values at the vacuum column
are $q_t$. Denote the parameter at $(s,1)$ by $m_*$.

If either of $m,m_*$ in either order is nonzero,
its quadratic field lies in $K$ and is unramified at
three. This forces $[K:\Q]=4$, and all such fields
are the fixed field $F$ of inertia there. Let $c_0$
be its discriminant. The projection used in
Proposition~\ref{prop:gridlift} now gives
\begin{equation}\label{eq:gprojbound}
 \frac{c_0}9\left(\frac{4m^2}{m^2+4}
                    +\frac{2m_*^2}{m_*^2+4}\right)
 \ \le\ \begin{cases}(c_0,2)&\text{ordinary},\\
                      (c_0,4)&\text{signed} .
       \end{cases}
\end{equation}
Indeed take the unit Fourier vector of conductor $c_0$
on the four vacuum labels. Its projection on a given
pair at $b=0$ contributes twice the squared reciprocal
difference, since each embedding of $F$ occurs twice.
There are two such pairs. At the remaining direction
the pair is counted just once because the labels are
shared. As in the earlier proof the projections fix
the cube or sixth power of the twist.

If three splits in $F$ the parameters are multiples
of three and the smallest odd and even conductors
exclude them by \eqref{eq:gprojbound}. If three is
inert, both parameters in each order are nonzero:
the dimension orbit is transitive, so its two
residue pairs are exchanged by Frobenius, and
$m_*\equiv m\bmod3$. The ordinary bound excludes
every even conductor since $m,m_*$ would both be even.
At odd conductor it gives $c_0\le15/2$ so $c_0=5$.
Absolute value two gives the wrong field $\Q(\sqrt2)$
by \eqref{eq:cp}. Any larger absolute value violates
\eqref{eq:gprojbound} in either sector.
Thus $m_*=m=0$ or $m_*=m=\pm1$ in each order.
The roots are matched by their reductions, so the
value at $(s,1)$ too is $q_t$. The Fourier identity
now proves constancy, including the claimed formula.
\end{proof}

\subsection{Ternary support of the four scalar differences}
The following decomposition of the local representation
retains the imaginary part of the third trace.

\begin{lemma}\label{lem:ganti}
For either sector the subspace on the labels over
$1,g,g^2$ is invariant under the ternary action.
Inside it take the orthogonal complement of the two
arrays of Lemma~\ref{lem:grid}, meaning of the span of
all their entries. On the $D_3(-1)$-negative part of
this complement the twist-one space has basis the
two unit differences of the $A$-pairs. It is the
twist-one space in two planes of the form in
Lemma~\ref{lem:nine}. When the forms are equal the
two planes have the \emph{same} primitive twist.
When the forms are opposite there is one plane at
each primitive twist.
\end{lemma}
\begin{proof}
For the invariance, sum the two induction columns over
one nontrivial line character, taking both sectors.
By the induction transform this is the Fourier average
of $I(1),w_1,w_2$. At every label over a line it has
nonzero entry proportional to
\[
                   n_0+\omega n_1+\omega^2 n_2 ,
\]
where the $n_i$ are the multiplicities of $g^i$.
Indeed no label contains all three lines in the present
case. To see the last point in the opposite case,
pair $W_{00}$ with the Fourier transform of a relative
singleton of primitive twist. The norm squared at the
origin is two and there are no overlaps with either
other point on the vertical axis. Thus the singleton
over $g$ is also the opposite singleton over $g^2$.
This holds at each primitive twist, exhausting their
overlap. For equal forms we already accounted for it
in Lemma~\ref{lem:gmargins}.

More precisely, after division by the vacuum entry
the indicated column sum evaluates at a label $Z$ to
a unit at three. The numerator above is a unit in
residue: it is a single copy, two copies at one line
or two at different lines. The other factor is
$2E/(3\dim Z)$, with $E$ of valuation one.
For the claim that $\dim Z$ is a unit, the evaluation
itself is integral and $\dim Z$ is an algebraic integer.
Off the lines the evaluation is zero. Thus the indicated
support is a union of geometric blocks, proving invariance
by Corollary~\ref{cor:localgraph}. The sector projection commutes
with the local action as before. The twists have order
dividing three, so the action factors through
$\mathrm{SL}_2(\F_3)$.

At twist one the $C$-labels belong to the arrays and
only the two differences remain, both negative by
inertia. For equal forms the opposite primitive twist
has only the shared labels of the direction of dimension
two, also in the arrays. For opposite forms, at each
primitive twist there is the shared singleton and
there are two disjoint pairs, one over each nontrivial
line. Their two sums belong to the arrays. On the two
differences $D_3(-1)$ exchanges their supports, so
just one negative direction remains. In both cases the
description of the representations of
$\mathrm{SL}_2(\F_3)$ in Lemma~\ref{lem:nine} proves
the claims. In the equal case the whole negative space
at the remaining twist has dimension at most four
since the supports over $g,g^2$ are exchanged. Two
directions there already occur in the arrays, one
from each residue. Indeed in the summand of dimension
four at this twist the fixed coefficients in the
squares are divisible by three as before, so the two
residues account for all rows, with two copies per
residue as at the origin. Alternatively, this dimension
count follows without knowing that summand: in each
array pair $S_3 W_{00}$ against the column at the
remaining twist. The result gives squared norm plus
overlap with the opposite column equal to two. The
overlap vanishes, so both columns have squared norm
two. The two arrays are disjoint there since a matrix
block of size two would use up the entire multiplicity
and could not give squared norm two in either array.
\end{proof}

\begin{lemma}\label{lem:pair12}
If $m=0$ and $K$ is quadratic, all four ordinary $A$-rows
have character field $K$ and both pairs have irrational
codegrees. In particular $X,Y$ are self-dual.
\end{lemma}
\begin{proof}
Each pair has reciprocal sum $1/6$. If the complementary
pair has rational codegrees then both are twelve by
inertia. Its character field is quadratic. If it is
real of discriminant $d$, subtract the two rows.
Their squared distance gives
\[
                       d(i^2+j^2+3k^2)=24
\]
from the differences at $X,Y,V$. Since three ramifies,
$d=12,24$. A single differing coordinate is impossible
by orthogonality to dimension. Thus $d=12$, $k=0$,
and after interchanging rows the entries are
$s+\sqrt3,t-\sqrt3,z$ with $s,t,z\in\Z$.
The norm is twelve, so $s=t=0$, $z=\pm1$.
Orthogonality to both rows forces $v=1$, impossible.

In the nonreal case $X,Y$ are dual. Their entries are
conjugates of imaginary parts $\pm\sqrt3$ by squared
distance. They lie in $\Z[\omega]$, with integral real
part here. Again the norm forces real part zero and
$z=\pm1$, with the same contradiction. Thus the two
codegrees are irrational and in $K$, and the pair of
rows must be defined over that field. In fact if
$X,Y$ are dual at any degree then the only possible
nonreal pair uses two of the four $A$-positions, so
the dimension degree is two and the two remaining
codegrees are equal.
\end{proof}

\begin{proposition}\label{prop:gopposite}
The two nontrivial commutation forms cannot be opposite.
\end{proposition}
\begin{proof}
First suppose $[K:\Q]=4$. At one of the primitive twists
the negative direction outside the arrays in
Lemma~\ref{lem:ganti} has a rational unit vector $b$.
Indeed it is half the signed sum of the four labels
in the two disjoint pairs. Project $S_3 b$ onto the
twist-one space. The result is $i\sqrt{2/3}$ times
a real unit vector $a$ in the two $A$-differences.
The diagonals away from three preserve the line of
$b$, hence that of $a$. Some such diagonal interchanges
the $A$-pairs by transitivity. Thus $a$ has entries
$\pm1/2$ at their four positions. This contradicts
rationality of the entries of $S_3$ over $\Q(\omega)$
proved in Lemma~\ref{lem:nine}, since the entry between
$a,b$ would have modulus $\sqrt{2/3}$ and be purely
imaginary.

Now $K$ is quadratic. By the opposite-form calculation
in Lemma~\ref{lem:gmargins}, $p\equiv\pm1\bmod3$.
At the residue $V=p$ the value on $X$ satisfies
$X^2/3\equiv-1$ in residue, writing $X$ here also for
its character value. Thus the completion of $K$ at
three is $\Q_3(\sqrt{-3})$, by Lemma~\ref{lem:pair12}.

For either ordinary pair let $R>1$ be its codegree
ratio and $T=R+1/R$. Its codegrees are $6(1+R)$
and $6(1+R^{-1})$. We have $R\equiv1$ at three,
so $T\equiv2\bmod3$. Thus $T\ge8$, since five gives
the wrong local field. Each reciprocal difference
squared is
\[
                   \frac1{36}\frac{T-2}{T+2}\ge1/60 .
\]
If $c=\disc K$ and $O$ is the sum of the two squares,
$cO\le(c,2)$ by Theorem~\ref{li:fourier}.
The signed dimension cannot be rational: it would be
twelve, whereas $\operatorname{Nm} E\ge
\operatorname{Nm} D\ge360$. At even conductor use also
\[
            \sqrt c\,|1/E-1/E'|\le2-cO
\]
by Theorem~\ref{li:fourier}. These bounds give $c\le30$
at odd conductor and $c<60$ at even conductor.
The local field leaves only $c=24$.
But the totally positive units reducing to one at three
are powers of $(5+2\sqrt6)^2$. Hence $T\ge98$ for
both ordinary pairs and the signed dimension pair.
This gives $cO\ge1.28$ and
$\sqrt c\,|1/E-1/E'|\ge.8$, a contradiction.
\end{proof}

\subsection{The complex third trace}
Hereafter the forms are equal. For a simple $U$ put
\[
         n_U=\nu_3(\widetilde U)+\nu_3(\varepsilon\widetilde U),
               \qquad b_U=\Re n_U.
\]
These are traces of sums of cube rotations on a total
space of dimension $[U^3:1]$. In particular
\begin{equation}\label{eq:gtriangle}
                 b_U+\sqrt3|\Im n_U|\le [U^3:1] .
\end{equation}
Index the two ordinary inertia pairs by $i=0,1$ with
characters $\chi_i,\chi_i'$ and reciprocal codegrees
$p_i,p_i'$. Put $q_i=p_i+p_i'$, $\delta_i=p_i-p_i'$.
All four characters are real by Lemma~\ref{lem:pair12}
or transitivity. Let $\pi$ be the identity for $m=0$
and the transposition otherwise.

\begin{lemma}\label{lem:fullthird}
With signs $\epsilon_i=\pm1$ independent of $U$, one has
\[
 n_U=\frac32\sum_i q_{\pi i}(\chi_i(U)+\chi_i'(U))
    +\frac{i_{\C}\sqrt3}2\sum_i\epsilon_i\delta_{\pi i}
                                   (\chi_i(U)-\chi_i'(U)),
            \qquad i_{\C}=\sqrt{-1}.
\]
If $m=0$ the two signs agree.
\end{lemma}
\begin{proof}
The entries of $2ST^3Se_1$ at the ordinary induction
labels are the character evaluations of the third
indicator class divided by the respective codegrees
by \cite[(2.5)]{R7}. Use the ternary decomposition of
Lemma~\ref{lem:ganti}. Between twist-one endpoints,
the word away from three reduces by Bruhat to
$S_{\ne3}$ followed by a diagonal of parameter three
or its inverse. The ternary word acts as $D_3(-1)$.
Now $S_{\ne3}=S_3^{-1}S$. By Lemmas~\ref{lem:grid}
and~\ref{lem:gmargins}, the pairings of $2S_{\ne3}e_1$
against the nine entries of array $i$ are $3q_i$ at
the origin and zero elsewhere. Thus all four $C$
entries vanish, and the two $A$ sums are $3q_{\pi i}$.
The diagonal interchanges the two residues precisely
when $3$ is inert in $\Q(\sqrt{m^2+4})$, if that field
is quadratic.

On the differences, $S_{\ne3}e_1$ is fixed by $T_3$.
The compression of $S_3$ to the twist-one subspace of
the two planes is scalar $\pm i_{\C}/\sqrt3$, since
their other eigenvalue for the twist is the same.
Thus before the final permutations the two differences
are $\pm i_{\C}\sqrt3\delta_i$ with a common sign.
If $m=0$ the away diagonal either fixes or interchanges
the members of both pairs simultaneously, by the
regular action in degree four or Lemma~\ref{lem:pair12}
in degree two. Inverting the character expansion gives
the formula.
\end{proof}

\begin{proposition}\label{prop:gzeroparam}
The case of equal nonzero forms and $m=0$ is impossible.
\end{proposition}
\begin{proof}
Write $\ell=r_0=r_1$. At $V$ we have
\[
             b_V=(p+r+3\ell)/4,\qquad
                          |\Im n_V|=b_V/\sqrt3.
\]
Indeed $q_i=1/6$ and the sum of the four $V$ entries
is the trace of $V$ on the quotient at $g=1$.
For the imaginary part use
$\sum_i(p_i\chi_i(V)+p_i'\chi_i'(V))=0$,
the unit coefficient of $GV/3$. Now
\eqref{eq:gtriangle} gives $2b_V\le\ell$, so
$p=r=\ell=0$.

Use \eqref{eq:gpoly} in the ordinary ring.
Here $q>0$ by reduction at three. Comparing $X^2V$
and $Y^2V$ in the two orders of multiplication and
then $V^2X$ gives
\[
         a=c+h,\quad d=b+k,\quad q^2=1+3(ch+bk),
                    \qquad hk=bh+ck .
\]
If $h=k=0$ then $V$ is invertible. If only one
vanishes, one fixed point generates with the lines
a rank-four subcategory of near-group type. This is
impossible by the rank-four result and
Theorems~\ref{thm:tythree} and~\ref{thm:threebase},
since the commuting products there have $m=1$.

Suppose $hk>0$. The characteristic polynomial of $V$
on the quotient at $g=1$ is
\[
 t^4-(1+q^2+3h^2+3k^2)t^2-6hkqt+q^2
             =(t^2-st+u)(t^2+st+w),
\]
factored according to the two inertia pairs. Thus
$u w=q^2$ and $s(w-u)\ne0$. Give the four roots
weights three times their reciprocal codegrees.
The first three moments are $0,1,0$, by taking the
unit coefficient after projection by $G/3$. Each
pair has mass $1/2$. If the conditional means are
$M_0,-M_0$, the second and third moments give
\[
          1=s M_0-(u+w)/2,\qquad 0=(w-u)(M_0+s)/2.
\]
Thus $M_0=-s$ and $s^2<1$, since there is nonzero
variance within a pair (the Perron root is simple,
as $V$ generates). It follows that
$2q\le|u+w|=2+2s^2<4$. But $q=1$ forces $b=c=0$
and hence $hk=0$.
\end{proof}

\subsection{The two relative ratios}
Suppose now $|m|=1$. Put $F=\Q(\sqrt5)$, so $K/F$
is quadratic and its involution $\iota$ is inertia at
three. Use the two constants
\[
 q_L=\frac{1-1/\sqrt5}{6},\qquad
 q_H=\frac{1+1/\sqrt5}{6}.
\]
In either order these are the two pair sums. The letter
$L$ in this subscript means the smaller sum.
All four $A$-rows form one orbit by the field assertion
of Proposition~\ref{li:fields}. Use $R_i\ge1$ for the larger
codegree of pair $i$ divided by the smaller, in either
order, and put
\[
       H_i=2+R_i+1/R_i,\qquad
          f_i=(1+R_i)/q_i,\qquad f_i'=(1+1/R_i)/q_i .
\]
Index the pairs so that $H_0\ge H_1$. This indexing
is done separately in each order.

\begin{lemma}\label{lem:gH}
The field $K$ is biquadratic. In either order
\[
     H_0=n\phi^{4h},\qquad H_1=n\phi^{-4h},
                     \qquad n\in\Z_{>0},\quad h\in\Z_{\ge0}.
\]
If $h>0$, writing $P=\phi^{4h}$ and $J=P+P^{-1}$, one has
\begin{equation}\label{eq:gsize}
                         4P\le n\le J^2+2J-3 .
\end{equation}
The signed $n$ is at least the ordinary $n$.
\end{lemma}
\begin{proof}
All conjugate codegree ratios are units. Each $R_i$
reduces to one at three by the paired residue computation,
so the totally positive unit $H_0/H_1$ of $F$ reduces to one.
Since $\phi$ has order eight in the residue field, this
unit is $\phi^{8h}$. Hence $H_0/\phi^{4h}=n$ is rational
and integral. The ordinary four-row determinant at
$1,X,Y,V$ has square $\prod f/9=(15n)^2$. Thus every
Galois permutation of these rows is even, excluding a
cyclic group. Also $\operatorname{Nm}_K D=(45n)^2$,
giving the assertion for the signed integer by integrality
of $E/D$.

For the upper bound take $R=R_0$ and a conjugate
$S$ over the other embedding of $F$, so $S$ or $1/S$
is $R_1$. Let
\[
       A=\sqrt{RS}+1/\sqrt{RS},\qquad
       B=\sqrt{R/S}+\sqrt{S/R},
\]
with positive square roots. Their squares are rational
integers by the Klein action. Since $A+B=\sqrt{H_0 H_1}=n$
both are integers. Furthermore $AB+4=H_0+H_1=nJ$, so
\[
                     (A-J)(B-J)=J^2-4 .
\]
Both differences are positive when $h>0$, since
$n\ge4P>2J$. Their sum is at most $J^2-3$, as required.
\end{proof}

\begin{lemma}\label{lem:gorder}
The ordinary pair containing $D$ has sum $q_L$ and
has $H_0\ge H_1$.
\end{lemma}
\begin{proof}
For either automorphism $\sigma$ interchanging the
two pairs, $D/\sigma D\ge\phi^2$, by
Proposition~\ref{li:fields} applied to a $C$-row. This proves
the second assertion since $q_H/q_L=\phi^2$. It also
proves the first if $h=0$.

Suppose to the contrary that $h>0$ and $q_0=q_H$.
Besides five the two quadratic conductors are $c,5c$
with $5\nmid c$ and $3\mid c$. Put $p=1/D$, $q=1/E$.
The magnitudes of the two Fourier coefficients of $p$
are
\[
       |a+b|,\ |a-b|,\qquad
       a=q_H\sqrt{1-4/H_0}>.238,\quad |b|\le q_L<.093 ,
\]
respectively, allowing the sign of $b$ to depend on
the indexing. Here $H_0\ge4\phi^8$. The bound
$5c|\widehat p_{5c}|^2\le(2,c)$ of
Theorem~\ref{li:fourier} leaves only $c=12$.

Use both even inequalities in \eqref{eq:g3bounds}.
For the signed pair with sum $q_H$ let $H_*$ denote
its parameter. We obtain
\[
\begin{aligned}
 2 q_H\sqrt{1-4/H_*}
  &\le |\widehat q_{12}|+|\widehat q_{60}|\\
  &\le \frac{2}{\sqrt{12}}+\frac{2}{\sqrt{60}}
                  -\sqrt{12}(a+b)^2-\sqrt{60}(a-b)^2 <.30 .
\end{aligned}
\]
In the last step use the minimum in $b$, namely
$4\sqrt{12}\sqrt{60}\,a^2/(\sqrt{12}+\sqrt{60})$.
Thus $H_*<7$. Write $n_s,h_s$ for the signed parameters.
As $n_s\ge n\ge4\phi^4$, the pair with sum $q_L$ has
the larger signed parameter. By Perron domination
\[
     (n_s\phi^{4h_s}-2)/q_L \le D < n\phi^{4h}/q_H .
\]
It follows that $h_s<h$, whence
$H_*=n_s\phi^{-4h_s}\ge4\phi^4$, a contradiction.
\end{proof}

\subsection{A size estimate from third rotations}
\begin{proposition}\label{prop:gsize}
In the ordinary order $h=0$.
\end{proposition}
\begin{proof}
Suppose $h\ge1$. At the Perron row use the dimensions
$x,y,v$ on $X,Y,V$. Put
\[
      M^2=f_1+f_1'=n/(Pq_H),\qquad
      \lambda=3q_H,\quad \mu_0=3q_L=1-\lambda .
\]
The following inequalities include the first possible
exponent $h=1$:
\begin{equation}\label{eq:ginterval}
       M>4.07,\qquad f_0'<11,\qquad
       M/\sqrt D<.092,\qquad M^2/\sqrt D<.56 .
\end{equation}
Indeed $D>(nP-2)/q_L$, $n\ge4P$ and $P\ge\phi^4$.
For the last inequality use
\[
     \frac{M^4}D<\frac{q_L}{q_H^2}
         \frac{1+2/P-1/P^2+2/P^3+1/P^4}
              {P(1-1/(2P^2))}
\]
by \eqref{eq:gsize}. The numerator after $q_L/q_H^2$
is decreasing and substituting $P=\phi^4$ suffices.

For $Y$ write $y_j$ for the values on the four rows
$j=0,0',1,1'$, starting with $y_0=y$, and let
$w_j=y_j^2/f_j$. These weights sum to one.
Lemmas~\ref{lem:thirdcuts} and~\ref{lem:fullthird} give
\[
          \lambda(y+y_{0'})+\mu_0(y_1+y_{1'})
                  \le [Y^3:1]=\sum w_jy_j .
\]
The term $|(w_{0'}-\lambda)y_{0'}|$ is below $.81$.
For $w_{0'}\le\lambda$ maximize
$(\lambda-z)\sqrt{11z}$, otherwise use
$|y_{0'}|\le\sqrt{f_0'-3}<\sqrt8$. For the last two
terms Cauchy--Schwarz gives
\[
  \left|\sum_{j=1,1'}(w_j-\mu_0)y_j\right|
        \le M\left(\sum_{j=1,1'}w_j(w_j-\mu_0)^2\right)^{1/2}
        \le \lambda M .
\]
Thus if $y^2/D\le1/2$, then
\[
          (\lambda-y^2/D)y\le .81+\lambda M .
\]
First $y<4.15M$, then $y<1.61M$, then $y<1.33M$,
substituting each bound on the left using
\eqref{eq:ginterval}. The same holds for $x$.

For $V$ take $w_j=3v_j^2/f_j$, again summing to one
by column orthogonality at $GV$. Now
$3[V^3:1]=2m+\sum w_j v_j$ by the four $C$-rows.
Use $b_V\le[V^3:1]$ and the same argument, with
$\lambda,\mu_0$ replaced by $3\lambda/2,3\mu_0/2$.
The $0'$ term is bounded by
$\max_{0\le z\le1}(3\lambda/2-z)\sqrt{11z/3}<.84$.
Consequently
\[
      (3\lambda/2-3v^2/D)v \le 2+.84+.586 M/\sqrt3 .
\]
If $3v^2/D\le1/2$, this gives first $v<1.79M$
and then $v<1.05M$.

At least one of $x^2,y^2,3v^2$ must now be greater
than $D/2$, by adding the three bounds and using
\eqref{eq:ginterval}. If it is $3v^2$, then
\[
        \max(x^2,y^2)<1.33^2 M^2<3v .
\]
Any product of fixed points contains the three $V_i$
equally often. Thus the lines and fixed points form
a rank-five subcategory. This is impossible by
\cite{R5}, since the only rank-five ring with three
lines has a dual pair of fixed points.

If instead $x^2>D/2$, relabeling as necessary, then
$x>.97\sqrt D$ by the other two bounds. We have
\[
             \max(vy,v^2,y^2/3)
                 \le 1.33\cdot1.05 M^2 < x .
\]
Thus $X$ is absent from all products of the seven
other simples, using $3\mid[Y^2:X]$. This contradicts
\eqref{eq:corank} since the dimension field is quartic.
\end{proof}

\begin{theorem}\label{thm:gequal}
With three lines and equal nontrivial forms in the
commuting case, the only possibilities are the
products of Fibonacci with $C_3+3$ and $C_3+6$.
\end{theorem}
\begin{proof}
By Propositions~\ref{prop:gzeroparam} and~\ref{prop:gsize}
we have $|m|=1$ and $H_0=H_1$. Thus $R+R^{-1}$ is
rational for $R=D/\iota D$, and the quadratic field
of $R$ differs from $F$. Let $\sigma$ be the nonidentity
automorphism fixing $R$. In the ordinary order take
the class $U_\sigma$ of \cite[Lemma~2.1]{R7}, the
forgetful image of the Galois translate of the vacuum.
Its values at all eight characters are $f/\sigma f$.
Thus all are $\phi^2$ or $\phi^{-2}$, by the pair sums
and \eqref{eq:cp}. The class $U_\sigma-1$ is nonnegative
with zero unit coefficient. It is self-dual and satisfies
$Z^2=1+Z$, hence is a simple Fibonacci object.

This object cannot be fixed by $g$ since its square
contains only one line. Hence it is $V$ and $m=1$.
On $X,Y$ the action of $V$ is the regular Fibonacci
matrix, so we may take $VX=Y$. From $V^2=1+V$
one has $p=q-1=r-1=h=k=0$ in the notation of
\eqref{eq:gpoly} with the modified square of $V$.
In particular $X^2=G+3aX+3bY$.
The six simples in $G,L$ span $\Fib\boxtimes\Vec_{C_3}$
at the ring level. Theorem~\ref{thm:sixbase} gives the
two indicated products, both realized. Their forms are
nontrivial by the near-group commutator and agree by
the product construction.
\end{proof}
\section{A noncentral involution}\label{sec:nong}
\begin{theorem}\label{thm:nong}
Let $D$ be irrational and the universal grading trivial.
If there are two lines and the nonidentity line does not
commute with all simples, the ring is $H_4$.
\end{theorem}

We first record a useful extension of the two-row argument.
\begin{lemma}\label{lem:general2}
At rank eight, with $D$ irrational and trivial universal
grading, a scalar character of the ordinary ring cannot
have codegree two. In particular an involution cannot fix
all the nonlines.
\end{lemma}
\begin{proof}
Follow \cite[Lemma~2.7]{R7}, allowing matrix multiplicities.
The character is unique by the reciprocal sum, hence rational.
At its induction label $A$ upstairs write $b_Y=4S_{Y,A}$.
These are integers by induction. Their squared sum on
representatives of $J$-pairs in either sector is four
by orthogonality against $JA$. On the ordinary induction
labels their sum with weights $\dim V$ is two, by the unit
coefficient of $FA$ and the sign at $J$. The dimension orbit
in the ordinary sector has $k\ge2$ equal strictly positive
entries by Galois and symmetry. Thus all are one.
For $k=4$ the sum is impossible. At $k=3$ we need a negative
one at a scalar, exhausting the norm, and at $k=2$ any
other nonzero entries on induction must be two opposite
signs of equal weight, again exhausting the norm. Either
exhaustion gives $b_A=2$ by
\[
             \sum_{Y\ {\rm ordinary}/J}b_Y^2\theta_Y=2b_A
\]
from $STS=T^{-1}ST^{-1}$. This is impossible.

Consequently $k=2$, $b_A=0$, and both remaining entries of
modulus one have twist $-1$. Pair with the ordinary Perron
column at $P$, using orthogonality and then $STS$. As in
the cited argument the signed part vanishes separately
in both sums, by $JP$ and the opposite twists in a signed
pair. Adding gives $2S_{P,P}+2S_{P,P'}=1/2$ for the two
Perron positions. But $2S_{P,A}=1/2$ and the strictly
positive entries $2S_{P,A_V}$ with weights $\dim V$ sum
to one. This is impossible. Finally if only the lines
are interchanged by the involution, the negative summand
has dimension one and gives the excluded row.
\end{proof}

\subsection{The two permutations}
Write $g$ for the involution in Theorem~\ref{thm:nong}.
In either order it acts by the same permutations on the
simple basis, using the positive lifts. It is noncentral,
so we have a matrix block $M$ of degree two with
$M_g=\operatorname{diag}(1,-1)$, and four scalars.
Let $l$ be the number of scalar rows negative at $g$.
The total reciprocal masses of the positive and negative
scalars coincide since $\tau(g)=0$. Thus $l=1,2$ since
the dimension orbit is positive. The respective joint
eigenspaces of left and right action with signs
$++,+-,-+,--$ have dimensions
\[
                      5-l,\quad 1,\quad 1,\quad 1+l .
\]
In particular $l$ agrees in the two orders. Denote by
$b$ the matrix codegree in the order being considered.

If $l=1$ the negative scalar has integer codegree
$2b/(b-2)$. In the ordinary order $b\ge4$ by
Lemma~\ref{lem:three}, so this codegree is four or
three. Its entries are integers, zero on any simple
fixed by either multiplication. The two mixed signs
are afforded either by a free orbit of size four or
by two disjoint pairs, interchanged by duality.
In the former case the other two nonlines are fixed on
both sides, since the two $--$ positions are accounted
for. An integer row on the lines and the square has norm
$2$ modulo four, impossible.

In the latter case there remains one common pair $A,gA$,
so the codegree is four and $b=4$. In one disjoint pair
take $P$ with $Pg=P$ and $gP\ne P$. The upper left entries
of $M_P,M_A$ are integers, respectively by the rational
matrix trace and the rational diagonal of $M_A$ (the two
traces at $A,gA$ suffice). Let them be $p,x$. They satisfy
\[
                        2+4p^2+2x^2=b=4
\]
by matrix column orthogonality. Hence $p=0$.
But the three positive rows are real since at least two
are dimension rows. Thus the images of $P+gP$ and
$P^*+P^*g$ agree in every scalar factor, and both
matrix images are zero. This contradicts disjointness.

For $l=2$ the mixed signs require a free orbit of size
four, since now both actions are free. Thus the basis is
\[
                 1,g,\ A,gA,\ B,gB,Bg,gBg,
                    \qquad Ag=gA .
\]
Here $B^*$ is $B$ or $gBg$ by squaring duality.
Both dimension fields are quadratic. We keep the
positive lifts in the signed ring.

\subsection{The positive corner}
Put $c=\disc K$. Temporarily use the same notation in both
orders, writing $u,v$ for the dimensions of $A,B$ in that
order, $D_0$ for the dimension codegree and primes for
quadratic conjugation. In the ordinary order $u,v>1$.
To handle the signed one too, write $b_o,b_s$ for the
two matrix codegrees. We have $b_o\mid b_s$. Indeed
in the signed order let $Z$ be the restriction of the
ordinary Perron induction label. Its unit coefficient
is one and its coefficient on $g$ is zero by
\cite[Lemma~3.8]{R7}. Its value at the signed dimension
row is $E/D$ and its value on the matrix block is a
scalar $z$, necessarily integral over $\Z$. Thus
\[
    \frac12=\tau((1+g)Z/2)=\Tr_K(1/D)+z/b_s,\qquad
        \frac12=\Tr_K(1/D)+1/b_o ,
\]
proving divisibility. Write
\[
 M_A=\operatorname{diag}(x,y),\qquad
                  (M_B)_{11}=n/2,\quad (M_B)_{22}=j/2 .
\]
The four parameters are integers from the traces at
$A,gA,B,gB$ and integrality of eigenvalues at $A$. In
particular $x,y$ are real. Matrix column orthogonality and
the two diagonal entries at $B$ give
\begin{equation}\label{eq:nongb}
    L=b-2=2x^2+n^2=2y^2+j^2,\quad
    1+xu+nv=0,\qquad
     s=1/D_0+1/D_0'=1/2-1/b.
\end{equation}
The two integers $x,n$ are relatively prime by the
integral relation. In the ordinary order neither vanishes
since $u,v>1$. Thus $b_o\ge5$. Consequently $b_s\ge5$
and neither integer vanishes in the signed order either.
Also $y\ne0$ in both orders. Indeed the algebraic
integer values $t,z$ of a negative scalar row on $A,B$
satisfy $1+yt+jz=0$ by orthogonality to the second
diagonal coefficient. If $y=0$, the integer $j$ would
be a unit although $j^2=b-2>1$.
In particular $A^*=A$. In the ordinary order $x,n$
have opposite signs. In the signed one take representatives
of the two orbits, changing the lift on an entire orbit if
necessary, so that this holds too. Put
$a=|x|,\ r=|n|,\ e=\operatorname{sgn} x$ and
\[
        w=r u+2a v,\qquad
        u=\frac{r w-2e a}{L},\qquad v=\frac{a w+e r}{L}.
\]
The orthogonality relation $1+uu'+2vv'=0$ gives
$ww'=-b$, and $D_0=2(b+w^2)/L$.

Let $U$ be the forgotten conjugate vacuum upstairs.
It has coefficients one and zero on $1,g$ in both
orders. For the assertion at $g$, take the unit
coefficient of $gU$ by simultaneous induction
\cite[\S2]{R7}. It is the conjugate of the unit
coefficient of $g$, since the scalar values $\pm1$
and matrix trace zero are rational. The other
coefficients have the form $A_0,A_1$ on $A,gA$,
$B_0,B_1,B_1,B_0$ on the square, by conjugation by $g$.
The matrix value is $I$ since $b$ is rational. Its
upper left entry, followed by evaluation on dimension,
gives
\begin{equation}\label{eq:nongk}
 A_0+A_1=r k,\quad B_0+B_1=a k,\qquad
 1+k w=D_0/D_0'=w^2/b,\qquad w+w'=b k
\end{equation}
for an integer $k$. It is positive in the ordinary order.
In either order $k$ is nonzero. Indeed $k=0$ in
the signed one would give $E=2/s\le20/3$, whereas
$\operatorname{Nm}E\ge\operatorname{Nm}D\ge100$ by
the ordinary norm formula just below.

Since $u-u',v-v'$ are integral multiples of $\sqrt c$,
we have $w-w'=mL\sqrt c$ with $m\in\Z$ by coprimality.
In particular
\begin{equation}\label{eq:nongpell}
  b^2 k^2+4b=c m^2 L^2,\qquad
  D_0D_0'=4bc m^2,\qquad
  c(1/D_0-1/D_0')^2=
        \frac{c(b-2)^2}{4b^2}\frac{b k^2}{b k^2+4}.
\end{equation}
Every prime occurring to odd exponent in $b$ divides
$c$ by the $d$-number property.

\begin{lemma}\label{lem:nonglist}
There is a positive conjugate. In that conjugate the
positive corner has one of the following parameter sets:
\[
 \begin{array}{c|rrrr}
    c&b&a&r& k\\\hline
    5&5 &1&1 &5k^2+4=9m^2\\
    5&20&1&4 &4\\
    8&8 &1&2 &2 .
 \end{array}
\]
\end{lemma}
\begin{proof}
Write $P,Q$ for the ordinary and signed differences of
reciprocal dimension codegrees. By
Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} we have
\[
     cP^2,\ cQ^2\le1\quad(2\nmid c),\qquad
                cP^2+\sqrt c\,|Q|\le2\quad(2\mid c),
\]
using just the two dimension positions. Each of
$cP^2,cQ^2$ is at least $c(b-2)^2/(4b(b+4))$
for its own $b$. The only $b<8$ possible is five,
and it requires $5\mid c$. At even conductor five
as a codegree would therefore give $c\ge40$, impossible
in the joint bound. For $b\ge8$ the lower bound is
at least $3c/32$. This leaves precisely $5,8$ as
possible conductors.

At five the separate bounds give $b\le35$ in both
orders. Since $b$ is a square or five times a square,
testing $b-2=2a^2+r^2$ with $a,r>0$ leaves $5,20$.
The two $b$'s have the same parity. Indeed for the
alternating tensor $h_{ijk}=\tau([X_i,X_j]X_k)$ one has
$\sum_{i<j<k}h_{ijk}^2=2b$ by using matrix units of
length one, as in \cite[\S11]{R7}. The two tensors agree modulo two, so their
squared sums agree modulo four.

At eight both $b$'s are squares or twice squares, and
the joint bound gives
\[
             cP^2\le2-\sqrt{3/4},\qquad
                        \sqrt c|Q|\le 5/4 .
\]
Thus $b_o<16$ and $b_s\le32$. Again testing
$2a^2+r^2$ leaves only eight. Hence in either field
$b_o=b_s$. The two reciprocal sums $s$ agree, giving a positive
conjugate by the quadratic trace criterion
(Proposition~\ref{li:descent}).

Now $cP^2\le1$ also at eight. At $(c,b)=(8,8)$
this gives $k\le2$ and $2k^2+1=9m^2$ gives $k=2$.
At $(5,20)$ it gives $k\le4$ and
$20k^2+4=81m^2$ gives $k=4$. This proves the list.
\end{proof}

\subsection{The negative corner}
We use the positive conjugate. A negative scalar
row with entries $t,z$ at $A,B$ is orthogonal to
the second diagonal matrix coefficient. Thus
$1+yt+jz=0$. As $t,z$ are algebraic integers,
$\gcd(y,j)=1$, excluding $(\pm3,0)$ at $b=20$.
Now \eqref{eq:nongb} gives $|y|=1$ and $|j|=r$
in all three cases.
Choose representatives so that $y=x,j=n$. These
choices may affect whether $B$ is self-dual.
Each negative scalar row has values $t,z$ on $A,B$
with $1+x t+n z=0$ by orthogonality. They are real
since $A$ is self-dual. The two negative rows have
the formulas for $u,v$ with $w$ replaced by
$w_-=rt+2z$ and its partner. Their codegrees have
sum of reciprocals $s$ and cannot be equal since
$2/s$ is not an integer.

If the negative codegrees are irrational, they form
a pair over $K$. The rows also belong to $K$ since
their codegrees distinguish them. By the same
calculation as \eqref{eq:nongk}, using the lower
right matrix entry and differences instead of sums,
\[
       A_0-A_1=r k_-,\quad B_0-B_1=k_-,\qquad
              w_-+w_-'=b k_-,\qquad 0<|k_-|<k .
\]
Indeed the absolute values are bounded by the sums.
Equality would repeat the dimension codegree $D$
at a negative row, impossible by trivial grading
and Perron domination. Also $k_-\equiv k\bmod2$.
For $b=8,20$ the positive projection $cP^2=1$ is
already exhausted. Thus those two cases have rational
negative rows. At $b=5$, an irrational pair requires
$5k_-^2+4=9m_-^2$.

For rational rows $w_-$ consists of integral factors
with product $-b$. We must have $k$ even since
$A_0=A_1,B_0=B_1$ by evaluation at the two rows.
For $b=20$ one needs $w_-\equiv-4e\bmod18$
on both factors, impossible. For $b=8$ we have
$w=8+6\sqrt2$, so $e=-1$ and $v=1+\sqrt2$. The
two factors congruent to two modulo six are $2,-4$.
They give $z=0,-1$ at codegrees four and eight.
Here $M_B$ has diagonal $1,1$ and off-diagonal
entries of modulus $\sqrt2$ by column orthogonality.
Its traceless part is Hermitian or skew-Hermitian
according as $B^*=B$ or $B^*=gBg$. Consequently
\[
 [B^2:B]=\Tr_K(v^3/D)-1/8+\tr(M_B^2M_B^\dagger)/8
                   \in\{14/8,6/8\},
\]
using $\Tr_K(v^3/D)=1/8$. This is impossible.

\subsection{Bounding the last height}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:nong}]
Take $b=c=5$. Let $Q$ now denote the conjugate vacuum,
$z=(e_1-e_Q)/\sqrt2$ and $\Delta=u-u'=v-v'>0$.
Write
\[
    \delta=z^*S z,\qquad \beta=z^*ST^2S z,\qquad
                  \gamma=\Re(z^*ST^3S z).
\]
For the second signs put $i=\nu_2(A)+\nu_2(gA)$,
$j=\sum_{Y\in\{B,gB,Bg,gBg\}}\nu_2(Y)$ and
$h=1+\nu_2(g)$. Thus $i\in\{-2,0,2\}$, $h=0,2$,
and $j=\pm2$ since the two self-duals are conjugate
by $g$. The evaluation formulas give
\begin{equation}\label{eq:nongbeta}
 \Delta^2=5(5k^2+4)/9,\quad
 \Delta\delta=-k/2,\quad
 \Delta\beta=\left(-\frac h2+\frac{e(2i-j)}6\right)k
                                     +\frac{i+j}3 .
\end{equation}
Indeed $\beta$ is the difference for
$(h+iu+jv)/D$ by integrality of the second indicator
with twist-one insertion. Use
$\Delta(w/D-w'/D')=1$.

At $R_3=ST^3S$ both entries on the matrix label from
$1,Q$ are $1/5$ since its codegree is prime to three
(Corollary~\ref{li:support} and Proposition~\ref{li:rotation}). Also $R_3$ fixes both
$I(1),I(g)$, since their $S$-images have trivial twist.
Thus on either row the entries at $1,Q$ sum to $s$,
by adding the two induction vectors. The two diagonal
entries coincide by symmetry. Taking the sum of the two
third traces at $A,gA$ therefore gives
\[
    \Delta(\gamma-\delta)=\Re(\nu_3(A)+\nu_3(gA))
       \le [A^3:1]+[(gA)^3:1]
       =2\big(\Tr_K(u^3/D)+e/5\big)=\frac{5k-4e}9 .
\]
For the first equality apply $R_3-S$ to the induction
transform of $A+gA$. The last equality uses the moments
of $w$ with weights $1/D,1/D'$, namely $3/10,0,3/2,15k/2$
in orders zero through three.

By Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, \cite[Lemma~7.5]{R7},
\[
       |\beta|\le1/\sqrt5,\qquad
               |11\delta/3+2\beta/3+\gamma|\le2/\sqrt5 .
\]
Substitution yields
\[
           \Delta\beta\ge(8k+2e)/3-\sqrt{5k^2+4}.
\]
For $k\ge22$ the right side is greater than
$k/3+4/3$, by squaring. But the coefficient of $k$ in
$\Delta\beta$ in \eqref{eq:nongbeta} is either at most
$1/3$ or equal to one. The latter gives
$\Delta\beta\ge k-4/3>\sqrt{5k^2+4}/3$, also impossible.

Finally $5k^2+4=9m^2$ gives $k=1,8$ below twenty-two.
Indeed $(3m+k\sqrt5)/2$ for $m>0$ is a power of
$\phi^2$ and the first five positive coefficients
are $1,3,8,21,55$, with corresponding traces
$3,7,18,47,123$. An irrational negative pair would
require a smaller such $|k_-|$ of the same parity.
Thus the pair is rational and $k$ is even, giving
$k=8$. The integer $(5k-4e)/9$ forces $e=1$.
We get $w=20+9\sqrt5$, $u=3+6\phi$ and $v=4+6\phi$.
The rational factors with product $-5$ congruent to
$-1$ modulo three are $-1,5$, giving codegrees
four and twenty. Proposition~\ref{prop:h4recognition}
now applies, and existence was proved in
Theorem~\ref{thm:hecke}.
\end{proof}
\section{Four fixed points and a matrix block}\label{sec:fixedmatrix}
\begin{theorem}\label{thm:fixedmatrix}
Suppose $D$ is irrational, the grading trivial and the group
of lines of order two, central in the ring. If the ring is
noncommutative, the involution acts freely and is negative
on the matrix representation.
\end{theorem}
Let $g$ be the involution. Its negative summand in the algebra
has dimension the number of transpositions. If the matrix
block is negative it uses four transpositions and the conclusion
follows. If positive, there are at least six dimensions in the
positive summand, including at least two scalar rows.
Lemma~\ref{lem:general2} excludes one transposition. Thus the
only case to exclude has basis
\[
              1,g,\ X_1,X_2,X_3,X_4,\ P,gP,
                  \qquad gX_i=X_i.
\]
The positive summand has just two scalar characters $d,d'$,
the conjugate dimension rows, and the matrix block $M$.
In particular $K$ is quadratic. Write $c=\disc K$,
$b$ for the matrix codegree and
\[
    L=b-4>0,\qquad s=1/D+1/D'=1/2-2/b=L/(2b),
                       \qquad \delta=1/D-1/D'.
\]
The matrix duality is of orthogonal type. Indeed $M_P=M_{gP}$
is fixed under linear duality, and in the alternating case the
three-dimensional skew space would have to be supplied by the
four $X_i$, impossible. Thus exactly two fixed points are dual
to one another, as the only negative eigenvalue of duality on
the positive algebra is the one on the skew matrices. Write the
four as $X,Y,W,W^*$.

\subsection{The line and the determinant}
\begin{lemma}\label{lem:fixedbim}
The numbers $d_{X_i}/2$ are algebraic integers.
\end{lemma}
\begin{proof}
Use the positive lift of $g$ and put $m=I(1),w=I(g)$
upstairs. As in \eqref{eq:lineplus}, in each sector
$\|w\|^2=8$ and $(w,m)=4$. Use the ordinary sector
and let $a$ be the sum of the entries on its two
negative scalar labels. As $w$ misses both dimension
labels, we have
\[
           a+2w_M=4,\qquad \|w^+\|^2=6-a ,
\]
where $w^+$ is the twist-one part. Indeed in the formula
for $Sw$ each trace has its degree as absolute value and
the two negative scalars have sign minus, so the proof of
\eqref{eq:lineplus} applies verbatim with multiplicities.
If $a=4$ the norm is impossible. If $a=2$ both negative
labels occur, by the norm. But they already use the full
twist-one weight $1/2$ by the first argument in
\eqref{eq:linecount}, with $C_2$ in place of the group
of order four. Explicitly, pairing the sum of the two
negative labels with $2Se_P$ for the ordinary Perron
label (here $P$ denotes that label only) gives $1/2$ by
$S(m-w)/2$ and the sign projection. This leaves no
weight for $M$, a contradiction. Thus $a=0$.

The invertible's left and right identifications at every
$X_i$ now commute. Indeed on right modules for $1+g$,
the four differences of the two splittings at the fixed
points afford $w_V$ copies of each irreducible $V$,
as in Section~\ref{sec:onepair}. For a matrix representation
the invariant part on maps to the unit has dimension two,
as $g$ acts by the identity there. These two copies are
already in the image of free induction, just as in the
scalar calculation. On maps to $g$ the twist fixes
everything. Equivalently one can do this calculation on
the sphericalization, using both lifts and projecting by
the deck involution $\varepsilon$ to the ordinary sector.
On the differences $g$ thus has only positive eigenvalues.
It interchanges the two splittings at $X_i$ precisely if
the commutator is negative. This proves the assertion.
Each $X_i$ therefore underlies a bimodule for $1+g$,
of dimension $d_{X_i}/2$ in the dual category, as claimed.
\end{proof}

In the following calculation use coordinates $X,Y,W,P$
with multiplicities $1,1,2,2$. Put $T_i=\tr M_i$,
$d_i=d(i)$ and use these multiplicities in all inner
products of four-vectors. Use $T$ without an index for
this vector only in the arithmetic below.

\begin{lemma}\label{lem:fixedarith}
There are positive integers $t,H$ with
\begin{equation}\label{eq:fxnorm}
 t^2+4=cH^2,\quad \epsilon=(t+H\sqrt c)/2,\quad
 D/D'=\epsilon^2,\quad c\delta^2=s^2 t^2/H^2,\qquad
                 b\mid4t^2,\quad L\mid 4H^2 .
\end{equation}
Every odd prime in $b$ splits in $K$.
There is a nonnegative vector $B$ with the first three
coordinates integral and $2B_P$ integral such that
\begin{equation}\label{eq:fxlattice}
 \begin{gathered}
  \|T\|^2=2L,\qquad (T,B)=0,\qquad \|B\|^2=bL/2,\qquad
  d_i=2(B_i\epsilon-T_i)/L,\\
  G_i=\tr(M_i M_i^\dagger)=b/e_i-2(T_i^2+B_i^2)/L,
           \qquad e_X=e_Y=e_W=1,\quad e_P=2,\\
       G_i\equiv T_i+b\,\mathbf1_{i=W}\pmod2 .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
On the positive algebra use projections of
$1,X,Y,W,W^*,P$. The absolute trace determinant is
$1/4$ from the two free pairs. Computing instead on
$K$ and the four-dimensional matrix algebra over $\Q$
gives $DD'/c$ a rational square as in
\cite[Lemma~2.3]{R7}. In particular the matrix factor
costs a square even for a nonsplit rational form, by the
trace of a commutator against a third traceless element.
For the unit $R=D/D'>1$ write $u=R+1/R\in\Z$.
Now $u+2=s^2 DD'$ has square class $c$, and
$(u+2)(u-2)$ also has square class $c$ since $R$
generates $K$. Hence $u-2=t^2$ and $R=\epsilon^2$
with $\epsilon$ as stated. The root of
$x^2-tx-1=0$ is integral, so $H$ is integral.
In particular no odd prime $3\bmod4$ divides $c$ or $H$.

The projection of the unit vector to the dimension plane
has entries $s$ on the lines and $-T_i/b$ elsewhere.
Subtracting $-2T/L$ from the nonunit entries of $d$
leaves a vector proportional to $\epsilon$ over $\Q$,
by its weighted mean zero at $1/D,1/D'$.
This defines $B$ by \eqref{eq:fxlattice}.
The signs are nonnegative since the coefficients of the
forgotten conjugate vacuum on the fixed points, and their
average on $P,gP$, equal $-\delta(d_i-d_i')$. Here the
matrix contributes no difference and the two negative rows
drop out. The row norms and orthogonality give the first
three identities of \eqref{eq:fxlattice}. For example
$\sum T_i^2$ with multiplicities is $2b-8$, and
$1+\epsilon\epsilon'=0$ gives the norm of $B$ from
$d\cdot d'=0$ on the full basis.

The matrix projection on a coordinate has diagonal $G_i/b$,
and the two scalar positions together contribute
$2(T_i^2+B_i^2)/(bL)$. This gives the stated $G_i$,
since $P$ projects to squared length $1/2$. Each $G_i$
is integral. Thus $4B_i^2$ is integral, even at all
fixed coordinates, proving the lattice assertion by
rationality. The parity follows by taking the trace
of $M_i^2$, since $M_W-M_{W^*}$ has squared matrix
norm $2b$ and $\det M_i$ is integral.

Finally $\sum_i ((d_i-d_i')/\sqrt c)^2$ with
multiplicities is $2bH^2/L$ by \eqref{eq:fxlattice}.
This is an even integer. Indeed the four fixed
dimensions are divisible by two by Lemma~\ref{lem:fixedbim},
and the last dimension occurs twice.
Thus $L\mid bH^2$, equivalently $L\mid4H^2$.
The vector with entries
$-\delta(d_i-d_i')$ has squared norm $s t^2$, a
half-integer by the forgotten vacuum calculation,
so $b\mid4t^2$. An odd prime dividing $t$ splits in
$K$ by the first equation in \eqref{eq:fxnorm}.
\end{proof}

\subsection{The possible matrix codegrees}
\begin{lemma}\label{lem:fixedlist}
If $b\ne5,6,8$, the remaining possibilities $(c,b)$ are
\[
                 (5,29),\ (5,38),\ (8,14),\ (13,9).
\]
In the last case $t=36$.
\end{lemma}
\begin{proof}
Use $c\delta^2\le(c,2)$ by the projection of the unit
difference of the signed vacuum labels onto the ordinary
dimension pair (Theorem~\ref{li:fourier}). We give two refinements
at even conductor.

First, when $b$ is odd the signed algebra is noncommutative,
by the alternating tensor parity used in
Lemma~\ref{lem:nonglist}. Its matrix block must be positive
since the negative summand has dimension two. If its
codegree is $b_s$, evaluation of the signed image of the
Perron label at $(1+g)/2$ as in Section~\ref{sec:nong}
gives $2/b=2z/b_s$ for a positive rational algebraic
integer $z$. Thus $s_s=1/2-2/b_s\ge s$ for the reciprocal
sum at signed dimension. Maximizing $E$ and using
$\Tr_K((E/D)/E)=s\le s_s$ gives $E=D$ by the quadratic trace criterion
(Proposition~\ref{li:descent}). Hence $c\delta^2\le1$.

Secondly let $B_*$ be the sum of squared reciprocal
differences in the positive summand of the signed order,
one for each conjugate pair of unequal codegrees.
Include the dimension pair with contribution zero
if its codegrees are equal. We have
\begin{equation}\label{eq:fxB}
     c(2\delta^2+B_*)\le4,\qquad
    s\le\sqrt{3B_*}+2s/\sqrt{t^2+4}.
\end{equation}
For the first bound project $S$ at the signed vacuum
difference, of norm one, to twist one. The two ordinary
positions and their $J$-translates contribute
$\delta^2/2$. The positive signed positions contribute
$B_*/4$ by Galois symmetry. For the other bound the
coefficients with which the positive signed codegrees
contribute to the $(1+g)/2$ trace of the forgotten
Perron label are totally positive algebraic integers,
by simultaneous induction. The two dimension positions
contribute $s$, leaving $2/b$. The total reciprocal
mass of two unequal complementary positions with
weights $u,v$ is at most $|u-v|+2\sqrt{uv}$.
The latter term is paid for by their contribution to
$2/b$, by AM--GM on the orbit. In case of repetitions
apply the same argument counting all conjugate pairs
on that orbit. Equal weights on an orbit are paid for
entirely, also counting any matrix multiplicity.
At the dimension pair use instead
$2/\sqrt{EE'}\le2/\sqrt{DD'}=2s/\sqrt{t^2+4}$.
Adding and using Cauchy--Schwarz on at most three pairs
gives the result.

Now $c$ is an odd product of primes $1\bmod4$ or eight
times such a product. If $c\ge13$, then $t\ge3$ and
either $c$ is odd or $c\ge40$. Thus $s\le1/3$ and
$b\le12$. Neither ten nor eleven is possible as $L$
has a prime $3\bmod4$. At twelve equality requires
$t=3,c=13,H=1$, contradicting $L\mid4H^2$. At nine,
$3\mid t$ and $5\mid H$ by \eqref{eq:fxnorm}.
The inequality $c(5/18)^2\le(c,2)(1+4/t^2)$ gives
$c=13$ (at $t=3$ already $H=1$, so $t\ge6$).
Then $25\mid t^2+4$ and $t\le36$, giving $t=36$.

At five the initial traces $t$ are $1,4,11,29,76,199,\ldots$
of the odd powers of $\phi$. The first two leave no
new $b$ since $b\mid4t^2$ and $L$ has no odd prime
$3\bmod4$ (at $64$ use $3\mid L$). Hence
$5s^2\le1+4/121$, or $b\le44$. Its odd prime divisors
are $\pm1\bmod5$. Thus apart from powers of two we
need just
\[
         11,19,22,29,31,38,41,44 .
\]
Excluding odd primes $3\bmod4$ in $L$ leaves
$29,38,41,44$. At $44$ we have $5s^2=125/121$,
so $5\delta^2\le1$ forces $t\le11$. Thus $t=11$
by $b\mid4t^2$, and $H=5$. But $40\nmid4H^2$.
At $41$ the matrix codegree would divide $4t^2$, yet
$\phi^{20}=-1$ in residue there since
$\phi^{10}+\phi^{-10}=123$. Thus the order has
dyadic part eight, and no odd power can square to one.

At eight use $t=2,14,82,478,\ldots$ from the odd powers
of $1+\sqrt2$. Here $H$ is odd. If $t=2,14$ then $H=1,5$, and
$L\mid4H^2$, $b\mid4t^2$ leave no new $b$ except
fourteen. For $t\ge82$, \eqref{eq:fxB} gives
\[
 s^2\left(\left(1-\frac2{\sqrt{t^2+4}}\right)^2+
                    \frac{6t^2}{t^2+4}\right)\le3/2 ,
\]
hence $b\le56$, and $b<56$ if $t\ge478$.
At $82$ the value $56$ fails $b\mid4t^2$.
An odd $b$ is at most fourteen by the first refinement.
The odd primes of $b$ are $\pm1\bmod8$, and
$8\nmid L$. For even $b$ the only composite numbers
below $56$ using such an odd prime are
$14,28,34,46$. The condition on $L$ leaves fourteen,
as claimed.
\end{proof}

\subsection{The small lattices}
When $L>2$, all $B_i$ are positive. Otherwise one
gets an integer dimension at least two and $|T_i|\ge L$,
violating the norm. We will use repeatedly that
\begin{equation}\label{eq:fxcong}
 B_i\epsilon\equiv T_i\bmod L\quad(i=X,Y,W),
          \qquad 2B_P\epsilon\equiv2T_P\bmod L
\end{equation}
in the ring of integers. For odd $b$, \eqref{eq:fxlattice}
gives $T_X,T_Y$ odd and $T_W$ even. It also gives
$2B_P$ odd, from the norm, and $T_P$ even by $(T,B)=0$.

\paragraph{Six and eight.}
For $b=6$ we have $\|T\|^2=4$, $\|B\|^2=6$.
Neither $B_W$ nor $B_P$ can be zero by the norm
of $T$, and $B_P$ is integral. If $B_X=0$ or $B_Y=0$
the other three squares would have weighted sum six,
impossible. Thus all entries are one. At $X$,
$G_X=5-T_X^2$ contradicts parity.
At $b=8$, $H$ cannot be divisible by four since
$v_2(t^2+4)\le3$. Thus \eqref{eq:fxcong} forces even
entries at $X,Y,W$. These already use up $\|B\|^2=16$.

\paragraph{Nine.}
Here $t=36$, $\epsilon=18+5\sqrt{13}$, so $\epsilon$
reduces to three modulo five and one modulo two.
The bound $B_i\le\sqrt{45/2}<5$ at the fixed positions
forces $T_X,T_Y,T_W$ nonzero. Thus the norm ten requires
absolute values $1,1,2$ there. The first two $B_i$
are at least two and $B_P\ge5/2$, since $T_P=0$.
Hence $B=(2,2,1,5/2)$ and $T=(1,1,-2,0)$
by the norm and \eqref{eq:fxcong}.

Work in the positive conjugate supplied by odd $b$.
We have $\delta=-1/\sqrt{13}$, so the difference
$\beta$ for the second indicator divided by dimension
has to be $-\delta$. Indeed use
$|2\delta+\beta|\le1/\sqrt{13}$ and
$|\beta|\le1/\sqrt{13}$ by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, since two is a nonsquare at
thirteen. But the two lines have indicator one,
by fixed points, and $W,W^*$ have indicator zero.
Using $d_X=d_Y=(4\epsilon-2)/5$ and $d_P=\epsilon$
gives
\[
   \sqrt{13}\,\beta
       =-2+\frac49(\nu_2(X)+\nu_2(Y))
                       +\frac1{18}(\nu_2(P)+\nu_2(gP))<1 ,
\]
a contradiction.

\paragraph{Fourteen.}
Since $L=10$ and $H$ is odd, the fixed entries of
$B$ and $T$ are even by \eqref{eq:fxcong} and the
integrality of the fixed dimensions divided by two.
Also $T_P$ is even by the norm, $B_P$ odd by the
same test on $B$. Write $B=(2a,2d,2e,p)$.
Then
\[
      a^2+d^2+2e^2=(35-p^2)/2,\qquad p=1,3,5 .
\]
For $p=1$ subtract two or eight from seventeen, and
for $p=5$ subtract two from five. None is a sum of
two positive squares. For $p=3$ we get $e=2$ and
$\{a,d\}=\{1,2\}$. Thus $T_X,T_Y,T_W$ are all
nonzero by \eqref{eq:fxcong} modulo five, impossible
as $\|T/2\|^2=5$ with the prescribed weights.

\paragraph{Thirty-eight.}
Here $19\mid t$ and $17\mid H$. The odd powers of
$\phi$ with trace divisible by nineteen have exponent
divisible by nine. Indeed $\phi^{18}=1$ there,
by $t=76$ at exponent nine and norm $-1$, and
$\phi^6\ne1$ by the trace four at exponent three.
In particular $\epsilon\equiv1\bmod2$. The fixed
entries of $T$ are even: they have the parity of
the corresponding $B_i$ by \eqref{eq:fxcong}, so
$G_i$ is even by \eqref{eq:fxlattice}. The norm
then gives $T_P$ even and $B_P$ odd as at fourteen.

Write $B=(2a,2d,2e,p)$ and $T=2(i,j,k,l)$.
Modulo seventeen we have $\epsilon\equiv\pm4$
since $17\mid H$. All four entries of $T$ are
nonzero by \eqref{eq:fxcong} and the norm of $B$,
with the following possible exception: if $l=0$,
then $p=17$. This would leave
$a^2+d^2+2e^2=17$, already excluded at fourteen.
Thus
\[
       i^2+j^2+2k^2+2l^2=17
\]
gives absolute values $2,3,1,1$ after exchanging
$X,Y$. Now $p=9$ by reduction modulo seventeen and
oddness. We have $a\ge8$, $d\ge5$, $e\ge4$,
which use up the norm. In particular $B_W=8$,
$|T_W|=2$.

\subsection{A third rotation on fixed points}
\begin{lemma}\label{lem:fixedthree}
Neither $b=29$ nor $b=38$ occurs.
\end{lemma}
\begin{proof}
In these cases $c=5$ and $3\nmid b$.
Let $b_U$ be the real part of the sum of the two
third traces as in Lemma~\ref{lem:third}. Write
$\gamma$ for the difference, at the dimension pair,
of the evaluations of this class divided by codegree.
Then
\[
       |3\delta+\gamma|\le 2\sqrt{2/5},\qquad
       b_U=(\gamma-\delta)(d_U-d'_U)/2
                          \quad(U=X,Y,W,W^*).
\]
For the first inequality take the unit signed vacuum
difference and the unit ordinary Perron difference
antisymmetrized with its $J$-translate. The coefficient
of $3S+(R_3+R_{-3})/2$ has magnitude
$|3\delta+\gamma|/\sqrt2$, as in the proof of
Lemma~\ref{lem:third}. Apply \cite[Lemma~7.5]{R7}
with $\eta(3)=-1$. For the second identity the class
is central, and its value at the matrix is one by
Proposition~\ref{li:rotation} on the column of codegree $2b$.
Its coefficients at the two lines are one and zero.
Thus taking the unit trace after projection by $(1+g)/2$
leaves $s$ on the two dimension rows. Subtract the unit
class and invert at $U$, where the negative rows vanish.

For $b=29$ we have $t>10^4$. Indeed $29\mid t$ and
$5\mid H$. If $\epsilon=\phi^j$, the first requires
$7\mid j$ since $\phi^{14}=1$ modulo $29$ and
$\phi^2\ne1$. The second requires $5\mid j$ since
the coefficient of $\phi$ in $\phi^j$ is the Fibonacci
number of index $j$, divisible by five exactly at multiples
of five (or use the double root modulo five).
Take a fixed position with $B_U^2\le bL/8$ by averaging.
Then
\[
 d_U>790,\qquad |d'_U|<1,\qquad d_U^2/D<.26 .
\]
Indeed $1\le B_U\le\sqrt{bL/8}$, $|T_U|\le\sqrt{2L}$
and $D=(1+\epsilon^2)/s$. But
$(\gamma-\delta)/2\ge 2|\delta|-\sqrt{2/5}>.22$.
Here one can remove $\sqrt2$ in the first displayed
inequality, since $b$ is odd and we have a positive
conjugate. Thus the lower bound is in fact
$2|\delta|-1/\sqrt5>.41$. This contradicts
\[
       b_U\le [U^3:1]=d_U^3/D+(d_U')^3/D'+
                           \tr(M_U^3)/b
                \le .26d_U+1+\sqrt b,
\]
using $G_U\le b$.

For $b=38$ take $U=W$. Here $\epsilon\ge\phi^9>76$,
$d_W=(8\epsilon-T_W)/17>35$, $|d_W'|<.13$,
and $d_W^2/D<.11$. Also $G_W=34$ and
$\tr(M_W^2)=34-38=-4$, so
$|\tr(M_W^3)|=16$ by Cayley--Hamilton. Now
$2|\delta|-\sqrt{2/5}>.26$, and the same cubic
comparison gives a contradiction.
\end{proof}

\subsection{Matrix codegree five}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:fixedmatrix}]
It remains to take $L=1$. Work in a positive conjugate.
We have $T_X,T_Y$ odd, so $T_W=T_P=0$. Thus the norm
$5/2$ forces $B_W=1,B_P=1/2$ and $B_X=B_Y=0$.
Consequently
\[
     T_X=T_Y=-1,\qquad d_X=d_Y=2,\quad
          d_P=\epsilon,\quad d_W=2\epsilon,\quad
                       D=10(1+\epsilon^2).
\]
By independence of $1,\epsilon$ the first two squares
are $1+g$ plus $X$ or $Y$. They must be
$X^2=1+g+Y$, $Y^2=1+g+X$ since $M_X,M_Y$
have trace $-1$, determinant $-1$ by \eqref{eq:fxlattice}.
Hence both indicators are positive by
\cite[Lemma~3.6]{R7}, and $M_X+M_Y=-I$.

Only the unit of the first four positions $1,g,X,Y$
occurs in $PP^*$, by dimensions and the free pair.
Thus $XP,YP$ are distinct simples, by reciprocity.
They are $W,W^*$ in some order. Write
\[
          PP^*=1+iP+jgP+r(W+W^*).
\]
On the matrix block $M_P$ is Hermitian with trace zero
and squared norm two, so $M_P^2=I$. Since
$M_W+M_{W^*}=-M_P$, we have $i+j=r$. Hence $t=5r$
and $t\ge5$. Five splits in $K$ by $t^2+4=cH^2$.
In particular $c\ge13$, since neither five nor eight
is possible and $c$ has no odd prime $3\bmod4$.

The difference $\beta$ of the two second-indicator
evaluations divided by codegrees is the difference for
$(6+j_0\epsilon)/D$, $|j_0|\le2$. Thus
\[
      \sqrt c|\beta|\ge
          \sqrt c\,\frac{6t-4}{10\sqrt{t^2+4}} .
\]
At odd conductor this exceeds one, at even conductor
it exceeds two since then $c\ge40$. Both contradict
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. This finishes the proof.
\end{proof}
\section{An involution with four fixed points in the commutative case}
\label{sec:twofixed}
Retain $D$ irrational and the grading trivial. Assume
commutativity and write the basis as
\[
           1,g,\ P,gP,\ X_1,\ldots,X_4,
           \qquad g^2=1,\quad gX_i=X_i ,
\]
where $1,g$ are the only lines. Write $p=d_P$ and put
\[
        c=[P^2:P]-[P^2:gP].
\]
We can take $c\ge0$ by interchanging $P,gP$. The two
negative rows $B,B'$ (meaning $g=-1$) vanish on all
$X_i$. Write $z,z'$ for their values at $P$. If
$P^*=gP$, these values are purely imaginary and the
relation $z^2=-1+cz$ gives $c=0$. Otherwise
\begin{equation}\label{eq:twoneg}
 z,z'=(c\pm\sqrt h)/2,\qquad h=c^2+4,\qquad
 f_B=2(1+z^2),\quad f_{B'}=2(1+z'^2).
\end{equation}
At $c=0$ both codegrees are four in either duality.
These observations apply also to the signed order
with positive lifts and its own coefficient $c_s\equiv c\bmod2$.
Indeed the signed lift of $g$ of positive dimension
still acts by the given permutation on both sides.

\subsection{The overlap and a quadratic field}
Use $m=I(1),w=I(g)$ upstairs, and the weights and
sector convention of Section~\ref{sec:fourfixed}.
In either sector write $a$ for the sum of the
multiplicities of $w$ at the two negative labels.
The arguments of \eqref{eq:linecount}--\eqref{eq:lineplus},
with the order now two, give
\begin{equation}\label{eq:twow}
       (m,w)=4,\qquad\|w^+\|^2=6-a,\quad
       \|w^-\|^2=2+a,\qquad a=0\text{ or }1.
\end{equation}
Here the inner products are in one sector and $w^\pm$
are the parts at twists $\pm1$. The value of $a$ is
common to the sectors. For a possible signed matrix
block use traces and induction multiplicities as in
Lemma~\ref{lem:fixedbim}. The two negative labels
have combined weight $1/2$, so cannot both occur
without using up the entire twist-one mass. A
double copy of one negative label uses the full
available squared norm and gives insufficient overlap.

Put $k=[K:\Q]$. In the ordinary sector $w$ misses the
$k$ dimension labels of positive sign. If $a=1$, the
other three shared labels are distinct. If $a=0$, the
shared labels consist of four different positive
labels, or three with one doubled. Thus $k\le3$.
When $c>0$, the codegrees \eqref{eq:twoneg} give
$\Q(\sqrt h)\subseteq K$, so
\begin{equation}\label{eq:twoquad}
             K=\Q(\sqrt h),\qquad k=2,\quad a=0 .
\end{equation}
Indeed the two negative rows are conjugate and
the multiplicities on induction are Galois invariant.
The same conclusions about $k,a$ hold if $c_s\ne0$.
When $a=0$, the four fixed points have trivial
left-right commutator by the difference action of
Lemma~\ref{lem:linecomm} for the group of order two.
Consequently $d_{X_i}/2$ are algebraic integers as
in Lemma~\ref{lem:fixedbim}. Also $e_{X_i}^2/2$ are
algebraic integers for the signed dimensions, by
the relative product over $1+g$ as in
Lemma~\ref{lem:sharedlocal}.

\begin{proposition}\label{prop:twofixedodd}
If $c$ is odd the ring is $\Fib\boxtimes\Rep(D_{10})$.
\end{proposition}

\begin{proof}
For a central simple $Z$ let $m_Z^0,n_Z^0$ denote
the differences of multiplicities at $1,g$ and at
$P,gP$, respectively, in $FZ$ after forgetting lift
signs. By \eqref{eq:twoneg} and induction
\begin{equation}\label{eq:twoKB}
 S_{B,Z},S_{B',Z}
  =\frac18\left(m_Z^0\pm\frac{K_Z}{\sqrt h}\right),
                \qquad K_Z=2n_Z^0-cm_Z^0 .
\end{equation}
A doubled positive label is Galois fixed and has
$m_Z^0=-1$, since the only lines in its restriction
are over $1,g$ with positive lifts. Indeed $I(1)$ is
disjoint from both $I(\varepsilon)$ and $I(\varepsilon g)$
by the fixed-point count. Thus $K_Z$ is odd. But
applying the Galois permutation to that label in
\eqref{eq:twoKB} forces $K_Z=0$. Hence there are four
positive shared labels, each single.

\paragraph{Descent at two.}
The prime two is inert in $K$, since $h\equiv5\bmod8$.
In the ordinary order the negative factor at two
is the unramified quadratic DVR, generated by $z$
with trace dual its maximal ideal by \eqref{eq:twoneg}.
The $X_i$ vanish in the residue of a dimension row.
The equation for $P^2$ there is $x^2=1+x$.
Consequently the dimension and negative factors lie
in the same block. By Proposition~\ref{li:conductor} these
are its only factors, both maximal, giving a pair
of rows in each geometric residue block. In the signed
order the same two blocks already contain the signed
dimension and negative rows by $e_{X_i}^2/2$ integral
and $c_s$ odd. The equality of Cartan matrices
(Theorem~\ref{li:transfer}) leaves no other rows on them.
Apply the reciprocal sum of that theorem and add
over the two blocks. Subtracting $1/2$ on each side
for the negative labels gives
\[
                  \Tr_K(1/D)=\Tr_K(1/E).
\]
The quadratic trace criterion in Proposition~\ref{li:descent}
now gives pseudo-unitarity after transport to maximize $E$.

\paragraph{Equality in the projection bound.}
Now work in the positive center. Suppress lift signs
in \eqref{eq:twoKB} and replace $1/8$ by $1/4$.
Write $d=\disc K$. On the normalized difference
of the vacuum and its conjugate the reciprocal
codegrees at $B,B'$ give squared mass
$c^2/(4h)$ under $S$. There is further nonzero mass
at the vacuum. Thus Lemma~\ref{li:projection} gives
\[
                          d<4+16/c^2 .
\]
For $c=3$ the discriminant is $13$, and for $c\ge5$
the right side is less than five. Hence $c=1$,
$z=\phi$.

Apply the same lemma to $(B-B')/\sqrt2$ with the
twist-square projection. This vector has diagonal
character of conductor five. The entries of its
$S$-image are $K_Z/(2\sqrt{10})$, so
\[
                   \sum_{\theta_Z^2=1} K_Z^2\le8 .
\]
But $m_Z^0$ is odd at the two dimension labels,
the two negative labels, the two extra labels of
$w^+$ and the two labels of $w^-$. These eight
positions use the entire allowance. In particular
$n_Z^0=0$ at the four shared labels. Their dimensions
are therefore divisible by two, since the dimensions of
the fixed objects are even. As $v_2(D)=1$ by
$D/2\equiv1+p^2\ne0\bmod2$, all four shared
codegrees are dyadic units.

\paragraph{Recovering the dimensions.}
Let $U$ be the restriction of the conjugate vacuum
and $v=\sum_X\nu_2(X)X$. Then
\[
 U_1=1,\quad U_g=0,\quad U_P-U_{gP}=1,\qquad
          v_1=v_g=v_P=v_{gP}=1 .
\]
For $U$ evaluate on $B$ using $f_B/f_{B'}=\phi^2$.
For the indicators, the signs on $P,gP$ must be
the same. In fact the entry of $ST^2S$ between the
normalized differences of the vacuum pair and the
negative pair is $(v_P-v_{gP})/\sqrt5$ by
\cite[Lemma~7.1]{R7}. Its modulus is at most
$1/\sqrt5$ by Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. One of $P,gP$
occurs oddly in $P^2$, so its sign is positive by
\cite[Lemma~3.6]{R7}. The sign on $g$ follows from
a fixed point.

By Proposition~\ref{li:rotation} the class $v-U$ vanishes
on the four shared rows, since inverse Frobenius at
two acts by conjugation on $K$. On the negative rows
$v$ vanishes. Let $B_0$ be the negative label paired
at two with the Perron row. The block formula \eqref{li:moment} gives
\[
      \frac{d(v-U)}{D}=\rho,\qquad \rho=\frac1{f_{B_0'}}.
\]
Indeed the value of $d(v)/D$ is $1/D'+1/f_{B_0'}$.
Projecting $v-U$ to $g=1$ and using orthogonality
now gives, with $q_i=d_{X_i}/2$,
\begin{equation}\label{eq:twoPhi}
       \Tr_K(\rho p)=\frac{2-U_P-U_{gP}}2\le\frac12,
  \qquad 2\Tr_K(\rho q_i)=v_{X_i}-U_{X_i}\le1 .
\end{equation}
Write $p=a_0+b_0\phi$, $q_i=a_i+b_i\phi$ with
integral coordinates. In each case $b_j\ge0$ and
$2a_j+b_j\ge0$ by Perron domination.
If $p\equiv\phi\bmod2$, then
$\rho=\phi^2/(2(1+\phi^2))$ and $a_0+b_0\le1$.
Since $b_0$ is odd, this forces $p=\phi$.
The dimension equation for $P^2$ gives Fibonacci
and Proposition~\ref{prop:fibfixed} applies.

In the other case $p\equiv\phi'\bmod2$, so $a_0,b_0$
are odd and $\rho=1/(2(1+\phi^2))$. This time
\eqref{eq:twoPhi} says $a_j\le1$ for every $j$.
Orthogonality gives
\[
                1+N(p)+2\sum_i N(q_i)=0,\qquad
                N(a+b\phi)=a^2+ab-b^2 .
\]
The norm on the stated range is at most one.
Thus $N(p)\ge-9$, leaving $p=1+\phi$ or $1+3\phi$.
Indeed for $a_0\le-1$ we have $b_0\ge3$ and norm
at most $-11$. Both choices give $U_P=1,U_{gP}=0$.
For the $q_i$ we need only norms at least $-4$.
The possibilities are
\[
\begin{array}{c|ccc}
 N&1&-1&-4\\\hline
 q_i&1,\ 1+\phi&\phi,\ 1+2\phi&2\phi .
\end{array}
\]
For $p=1+\phi$ the sum of the four norms is $-1$.
Thus three are $1$ and the last is $-4$.
By \eqref{eq:twoPhi}, $U$ has no contribution from
the first three and at most one from the last.
Then $D/D'=d(U)$ is $2+\phi$ or $2+5\phi$,
neither of norm one. For $p=1+3\phi$ the sum is
two, giving three norms $1$ and one $-1$. An extra
term of $U$ could only be $2\phi$, again giving
$2+5\phi$. Thus $D/D'=2+3\phi=\phi^4$. Write $m$
for the number of $q_i=1$ and $j$ for the number of
$q_i=1+2\phi$. In
\[
 D=2+2(1+3\phi)^2+
         4\big(m+(3-m)(1+\phi)^2+(\phi+j(1+\phi))^2\big)
\]
the coefficient of $\phi$ minus the constant is
$20-8m+12j$, nonzero for $0\le m\le3$, $j=0,1$.
This contradicts $D\in\Q\phi^2$.
\end{proof}
\subsection{The even difference}
Here is a restriction in the other parity. In particular
the signed and ordinary negative sectors cannot have
different fields.

\begin{theorem}\label{thm:twofixedeven}
Under the hypotheses of Section~\ref{sec:twofixed},
if $c$ is even then $c=c_s=0$, with just the following
possible exception:
\[
           c=|c_s|=2,\qquad K=\Q(\sqrt2).
\]
In this exception the category does not admit a
positive conjugate. Both orders are commutative,
and the two lifts of $P,gP$ of positive dimension have
the same second indicator.
\end{theorem}

\paragraph{A congruence from the relative center.}
We may suppose $P^*=P$. Then
\[
                              c_s\equiv c\bmod4 .
\]
To see this, put $a=[P^2:P],b=[P^2:gP]$, and let
$a_s,b_s$ be the signed coefficients. Take the lifts
of positive dimension. By \cite[Lemma~3.6]{R7},
$a_s\equiv\nu_2(P)a$ and
$b_s\equiv\nu_2(gP)b\bmod4$, using indicators upstairs.
If the signs agree we are done since $c$ is even.

If the signs differ, the chosen lift of $P$ has
two mutually dual lifts in the relative center of
the sphericalization for $\langle g\rangle$, by
Lemma~\ref{lem:crosssign}. Indeed the action for the
relative crossing is cyclic. Its two choices differ
by tensoring by the sign line $z$ over the unit.
The same holds for $gP$, and for the opposite lifts
by tensoring with the central sign. The square of
either relative lift of $P$ is self-dual, since
the dual differs by $z$ and $z^2=1$.
Thus the two members of each of the indicated dual
pairs occur equally. Both $a,b$ are even, giving
the congruence in this case as well.

\paragraph{Comparison in the two orders.}
Assume at least one of $c,c_s$ is nonzero, so that
\eqref{eq:twoquad} holds. Write $d=\disc K$ and set
\[
       s=\Tr_K(1/D),\qquad t=\Tr_K(1/E).
\]
At the nontrivial character of $K$ let $O,H$ be
the squared ordinary and signed reciprocal transforms
in Theorem~\ref{li:fourier}. Thus a pair with conjugate
codegrees $F,F'$ contributes $(1/F-1/F')^2$.
A possible signed matrix block has rational codegree
and contributes zero. The projection estimates give
\begin{equation}\label{eq:twoevenest}
 dO\le(d,2),\quad dH\le(d,4),\quad d(2O+H)\le4 .
\end{equation}
The matrix case uses the same projection retaining just
scalar labels. Put $b(x)=x^2/(4(x^2+4))$. The negative
contributions are $b(c),b(c_s)$ respectively.

If a positive conjugate exists, then the signed order
identifies with the ordinary order after signs on
simples and $|c_s|=c$. The positive bound gives
$d b(c)<1$ since the dimension pair contributes.
This is impossible: at $c=2$ or four the left side
is one, and at $c\ge6$ it exceeds one.
Thus maximize $E$ by transport and assume $E<D$.
Then $s>t$ as in Lemma~\ref{lem:nc4pu}. The signed
positive sector must have a further irrational codegree
pair. Indeed let $L$ be the forgotten ordinary Perron
label. In its signed unit coefficient the dimension
pair costs $s$, the negative pair costs exactly $1/2$
since $L$ has one unit and no other lines, and each
orbit of rational codegree costs at least its reciprocal
mass by \cite[Lemma~2.1]{R7} and AM--GM. This would
give $1\ge 1+s-t$ without a further pair. In particular
the signed order must be commutative.

If $4\mid c$, any nonzero difference in the two
orders gives odd discriminant. Equations
\eqref{eq:twoevenest} would require $d b(x)<1$
for that difference, again impossible. Thus both
differences are two modulo four, giving even $d$.
For $c\ge6$, $d<8+32/c^2$, hence $d=8$,
and this also holds at $c=2$. If $c\ge6$,
$2b(c)+b(c_s)>1/2$, impossible. So $c=2$.

\paragraph{Short rows at $\sqrt2$.}
Neither order has a codegree three. Indeed a three
would be scalar by Lemma~\ref{lem:three} and dyadic
matching (Theorem~\ref{li:transfer}), whereas three
is inert in $\Q(\sqrt2)$, contrary to
Theorem~\ref{li:three}.

\paragraph{The signed difference.}
Suppose $|c_s|>2$. In $\Q(\sqrt2)$ it must be at
least $14$ since $1+(c_s/2)^2$ is twice a square.
After the negative contributions in
\eqref{eq:twoevenest}, there remains the bound
\[
                 2(O-b(c))+(H-b(c_s))\le1/200.
\]
Any pair of irrational codegrees of reciprocal sum
$z$ costs at least $z^2/2$ in its own transform.
Indeed its ratio is $u^j$ up to inversion, where
$u=3+2\sqrt2$, $j\ge1$, and the cost is
$z^2(u^j-1)^2/(u^j+1)^2$. In the signed sector
at least one supplementary pair must have $j\ge2$.
At $j=1$ an evaluation $\beta$ of $L$ contributes
$\Tr_K(\beta/F)\ge z$ on this pair. Indeed $\beta$ is
a totally positive integer of $K$, since it equals
$F\FPdim(FA)/D$ at the label $A$ by
\cite[Lemma~2.1]{R7}. For a unit minimize
at $1,u$, and for a nonunit use AM--GM and
$\Tr(u)+2=8$. For repeated pairs
apply this argument to each Galois-matched pair.
Thus the same unit coefficient argument applies.

There cannot be two supplementary irrational pairs:
their sums total $1/2-t$, whereas $s^2\le1/200$,
$t<s$, and the two costs together would exceed
$1/200$. Thus there is one such pair of sum $z$,
and
\[
              s^2+\tfrac89 z^2\le1/200,\qquad t\le s/2 .
\]
For the second inequality, $\alpha=E/D$ is a totally
positive integer of $\Z[\sqrt2]$ strictly below one
at the first embedding. Thus $\Tr\alpha\ge4$ and
$s=\Tr(\alpha/E)\ge2t$ by the common ordering of
the factors. Consequently
\[
             (t+z)^2\le (1/4+9/8)/200<1/144 .
\]
The other two positive codegrees have reciprocal
sum strictly between $5/12$ and $1/2$. A two is
impossible by mass and a three has been excluded.
Thus they are four and five, both rational characters.

The second signs on $P,gP$ agree, for \emph{any}
remaining $c_s$. In fact for opposite signs the
second rotation difference at the signed negative
pair has absolute value $2/\sqrt{c_s^2+4}$. Apply
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} with the better of $2S+V$
and $2S-V$, $V=ST^2S$, retaining the two ordinary
negative labels and the two signed ones. This gives
\[
       2b(c)+\frac{(|c_s|/2+2)^2}{c_s^2+4}\le4/8,
\]
which fails since $2b(c)=1/4$.

Return to the putative four and five. Each is shared
with $w$ once. Otherwise the pattern of a double and
two singles in \eqref{eq:twow} would require one of
these two rational labels doubled and the other
omitted, by the conjugate pair. But the four
and five give $0<z=1/20-t<1/20$, whereas
$2/f_{\rm double}+z=1/2$ would give $z=0$
or $1/10$. Indeed the weights $1/f$ sum to
$1/2$ in the signed twist-one
part of $w$ in this pattern. The signed sector
projection takes $Sw$ to $(1-J)Sw/2$, of vacuum
entry $1/2$, and $STw$ to $(1-J)Tw/2$, of vacuum
entry zero. Each induction label contributes $1/(2f)$
per copy.

The four-row has $P$-entry $\pm1$. Indeed otherwise
it has two odd fixed entries, excluded by the
difference matrix of Section~\ref{sec:onepair}.
For this application take the right modules over
$1+g$ upstairs and pass to the negative eigenspace
of the central sign, using differences of the two
lifts. The two lifts of any module are distinct
by their underlying objects, with splittings paired
by the central action. The matrices on this space
are integral. On the differences of splittings the
four-row has multiplicity one by
Lemma~\ref{lem:linecomm}. Thus the integral operator
there is $b\,v v^{\mathsf t}$ with $b\|v\|^2=4$.
Its diagonal must have the parities of the four
fixed entries, by the same free-module projection.
Two odd entries are impossible modulo four.

Let $\nu$ be the signed second class. On the four-row
its value is zero or four by equality of the two
second signs. Four would give two entries one in
the rotation column, by \cite[Lemma~7.1]{R7}. Thus
it is zero. By orthogonality the five-row has the
opposite sign on $P$, and one fixed entry of modulus
one. Its value on $\nu$ is at least three. But this
row is isolated at two, and
Theorem~\ref{li:transfer} and Corollary~\ref{li:even} give value one.
This finishes the proof of Theorem~\ref{thm:twofixedeven}.%

\subsection{The obstruction at difference two}
\begin{theorem}\label{thm:twoeight}
The exception of Theorem~\ref{thm:twofixedeven}
does not occur. Consequently in
Section~\ref{sec:twofixed}, outside the Fibonacci
product, both negative pairs have codegrees $4,4$.
\end{theorem}
Suppose $c=|c_s|=2$. We give the bounds reducing
the question to a short calculation with the two
orders. The program is \rankfile{checks/twoeight.py}{\texttt{twoeight.py}}.

\paragraph{The generator.}
There is no spherical structure. Indeed in such a
structure the spherical dimension orbit has size
two. The $S$-image of its normalized difference in
the center of this category itself has squared mass
at least $1/8$ on the negative pair, as in the
positive calculation of Proposition~\ref{prop:twofixedodd}.
This uses only the induction entries $1/f$ and the
permutation of induction labels. The ordinary
dimension pair also contributes, contradicting
Lemma~\ref{li:projection}.

Let $W$ be the restriction of the translated vacuum
upstairs, also denoting its classes in the two
orders by $W$. Its values are $F/F'$ at codegree
$F$, and it is self-dual. It generates downstairs:
its dimension $D/D'$ is irrational, whereas the
proper subcategories are integral by
Proposition~\ref{prop:shortbase} and the line action.
Indeed the two identified-line examples have regular
action. Thus $W$ generates upstairs too, as otherwise
the lifts in the generated subcategory give a
spherical section. Its Perron eigenvalue is simple.

Use the notation of \cite[\S12]{R7}, specialized to
$u=3+2\sqrt2$:
\[
  T_j=u^j+u^{-j},\quad B_j=2^{j\bmod2},\quad
  C_j=\sqrt{(T_j+2)/B_j},\quad P_j=(1+u^j)/C_j,\quad
  M_j=C_j(T_j-2).
\]
A conjugate pair of codegrees, or the pair of
dimension positions if the codegree repeats, is
specified by $(j,h)$ with larger codegree $hP_j$.
Here $j\ge0$, $h\in\Z_{>0}$ by the unit ratio and
primitivity of $P_j$ of norm $B_j$. Its reciprocal
mass and squared difference are respectively
\[
            w=C_j/h,\qquad
            R(j,h)=\frac{T_j-2}{B_j h^2}=\rho_j w^2 .
\]
Write $(n,l),(e,k)$ for $D,E$ and put $q=k/l$.
All other indices in both orders are less than $n$.
Every codegree divides $E$, so
$h\mid k$, $B_j\mid(k/h)B_e$. In particular $q$
is integral. Removing the negative pair in both
orders gives the bound
\begin{equation}\label{eq:twobudget}
      2\sum_{\rm ordinary,+} R(j,h)+
        \sum_{\rm signed,+} R(j,h)\le1/8
\end{equation}
by \eqref{eq:twoevenest}. Here and below $+$ means
$g=1$. In each order this part has mass $1/2$.
In the signed order it includes a supplementary
pair of index at least two by the argument of
Theorem~\ref{thm:twofixedeven}. Thus $n\ge3$,
$\rho_n\ge49/50$ and $s=C_n/l\le5/\sqrt{392}$.

\paragraph{A lower bound using twist minus one.}
Put $t=C_e/k$ as before and $Q=\Tr_K(e_0(\nu)/E)$
where $e_0$ is the signed dimension character.
We have
\begin{equation}\label{eq:twoqt}
  2t+\sqrt{6t}\ge Q
     \ge 1-4(1/2-t)+\frac{2(1/2-t)^2}{5/12},
                \qquad t>1/250 .
\end{equation}
For the first inequality, the projection of the
unit onto the dimension pair has squared norm $t$
and entries $t$ at the two lines. Pair it with
$\nu$ as in \cite[\S12]{R7}. For the other use
the normalized sum of the vacuum pair and its
$J$-translates, where $J$ is the central sign.
In the $S$-image the first two twist moments are
$t,Q$ by \cite[Lemma~7.1]{R7}. The ordinary
induction positions and their translates have
twist one and squared mass at least $1/3$.
Indeed the two negative labels contribute $1/4$
and the six positive labels at least $1/12$
by Cauchy--Schwarz. On the two ordinary labels of
$w^-$ and their translates the squared mass is
at least $1/4$. To see this, the entries before
the translate in the image of the vacuum alone
sum to $1/4$ by the two moments of $w$ as in the
preceding proof, and likewise for the conjugate
vacuum. The entries change sign on translation.
Remove mass $1/3$ at one and $1/4$ at minus one,
allowing fractional weights. On the remainder
of mass $5/12$ the first moment of $x=1-\Re\theta$
is $1/2-t$. Apply Cauchy--Schwarz to $x$ and use
$\Re\theta^2=1-4x+2x^2$. This proves
\eqref{eq:twoqt}, including the last inequality by
substitution.

\paragraph{One short pair.}
Mark a supplementary signed pair $J_0$ of largest
index $j\ge2$, with scale $k/r$ and mass $v$.
If the two remaining positive labels have rational
codegrees and rational evaluations on the forgotten
Perron label, use $L=1$. Otherwise use a further
pair $(i,L)$ of mass $z$, where $0\le i\le j$.
Indeed the evaluations belong to $K$ and are
Galois equivariant, allowing $i=0$ for a quadratic
orbit with rational codegree.
We have $2t\le s$, since $2C_e\le qC_n$. Indeed
$C_n>2C_{n-1}$ for even $n$. For odd $n$ either $q$
is even or $e$ is odd, hence $e\le n-2$.
For $L>1$ this gives
\[
       (t+v)^2\le\tfrac18\big(25/196+9/8\big)<.16 ,
\]
by \eqref{eq:twobudget}, hence $z>1/10$.

If $e\ge2$ we claim $i\le1$. Otherwise set
$p_F=1/F$ at the larger codegree of each of the
three signed positive pairs and $P=\sum p_F$.
Then $P\le1/(2(1+u^2))<1/68$.
Use $b_F=\chi_F(\nu)/F$, averaging over equal
codegrees as necessary. The negative rows vanish
on $\nu$ by the sign result already proved. Apply
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} to $2S+ST^2S$. The three
numbers
\[
                 p_{F'}-p_F+b_{F'}-b_F
\]
have sum of squares at most $1/8$ after retaining
the negative terms in both orders. Their sum is
at least $3/2-2P-2\sqrt{8P}$ by the unit
coefficient of $\nu$ and its squared norm at most
eight. This exceeds $\sqrt{3/8}$, a contradiction.
Thus $C_i=2$ and $L<20$. Also $8\mid B_i L^2$
by the different, so $L$ is even and $L\ge6$.
In both cases $L=1$ or $L>1$ at $e\ge2$ we have
$s<t+v$ by the cost of an index-zero or index-one
pair in Theorem~\ref{thm:twofixedeven}.

\paragraph{Bounding the indices.}
With $\alpha=E/D$ set
\[
  a=N(\alpha)=q^2 B_e/B_n,\quad
  b=(\alpha'-\alpha)^2=a(T_{n-e}-2),\quad
  g_*=\gcd\left(b/B_e,\sqrt{b(T_e-2)/B_e},M_e\right).
\]
Then $\alpha'<2s/t<127$, $a<127$, $b<127^2$
and $a^2+1<aT_{n-e}$ since $\alpha<1$.
For $e\ge2$ put $m=r^2B_e/B_j$. We have $m>1$,
since $m=1$ would force $r=1$ and then
$C_e+C_j\le q C_n$ contrary to $t+v>s$.
Here the $C_i$ are nondecreasing, with
$C_n>2C_{n-1}$ for even $n$ and $C_n>C_{n-1}$
for odd $n\ge3$. At odd $n$ either $q$ is even
or both $e,j$ are odd and at most $n-2$.

The moment determinant \cite[Lemma~12.5]{R7} gives
\begin{equation}\label{eq:twodet}
      r\mid Lg_*,\qquad k\mid Lg_*(T_e-T_j),
       \qquad k B_e\mid4Lb^2(m-1).
\end{equation}
We specify why the additional negative rows do not
change this argument. The determinant uses integrality
of $L\tau(A X)$ away from the $E,J_0$ pairs, where
$A$ is the difference of the forgotten Perron label
and the integral class with conjugate evaluations
from \cite[Lemma~2.1]{R7}. On the negative quotient
the former has class $1+l_0P$, $l_0\in\Z$, so
the difference has class $l_0(2P-c_s)$. The trace
contribution there is half the quotient trace and
is integral, also after multiplication by any
integral $X$. For the test by $W+W^{-1}-2$ the
contribution is two, again integral after multiplying
by any polynomial in $W+W^{-1}$. The other rows
outside the two pairs have rational evaluations
or belong to $(i,L)$ and are covered exactly as in
that lemma. Thus its two congruences on $A$ and
the difference of squared congruences have unchanged
moduli.

It follows that $k\le4L^3 b^4<4\cdot19^3\cdot127^8$
for $e\ge2$. At $e=0,1$ we have $k<250C_e=500$.
Since $C_n<k$, the recurrence gives $n<56$.

\paragraph{The calculation.}
We give all further tests in \rankfile{checks/twoeight.py}{\texttt{twoeight.py}}.
For $3\le n<56$ use $0\le e<n$, $1\le q<128$
with the preceding tests and
\[
                 3.9qC_n< k<250 C_e.
\]
At $e<2$ list multiples of $q$ directly. Otherwise
take $2\le j<n$ and $r\mid Lg_*$ as in
\eqref{eq:twodet}. Use $qC_n<C_e+rC_j<k/2$
and $k\mid L(M_e+rM_j)$. When $L>1$ the mass
identity fixes $k=2L(C_e+rC_j)/(L-4)$. At the
small $e$ where $i$ is unrestricted by the short
pair argument, simply take $0\le i\le j$ and use
the remaining mass to find $L$.

Complete the signed positive sector to mass $1/2$,
using individual rational divisors of $k$ at least four
for the two remaining positions if $L=1$.
Require $32\mid N(E)$ by the negative pair and equality
of prime supports of $N(E),N(D)$ by
Corollary~\ref{li:primeexp}. For the two dimension pairs and
the supplementary signed pairs $(i,h)$ require
$8\mid B_i h^2$ by the different, and also
$8\mid B_i C_i h$ if the character field is $K$,
by the squared distance of the rows as in
\eqref{eq:paircond}. We use this second test on the
dimension pairs and on unrepeated supplementary pairs. Use $2t\le s$ and the budget
\eqref{eq:twobudget}, retaining only the dimension
pair in the ordinary sum. The sums of $M_i/h$ and
$T_i M_i/h$ on the signed positive pairs are integral,
by the unit coefficients of $W+W^{-1}-2$ and its
product with $W+W^{-1}$. For $L=1$ with distinct
remaining codegrees $f,g$ require $B_e B_j fg$ a
square. Indeed the two positive pairs and the negative
pair are quadratic factors of discriminant eight.
Compare the product of codegrees with the product of
field discriminants modulo squares. The negative pair
cancels in this comparison.

Consider the forgotten ordinary Perron label in the
signed order. On a supplementary pair $(i,h)$ write
$\beta,\beta'$ for its values, starting at $hP_i$,
pairing by Galois conjugacy. These are totally
positive algebraic integers by \cite[Lemma~2.1]{R7}.
They belong to $K$ by the formula
$\beta= hP_i\FPdim(\mathcal F A)/D$ for the induction
label $A$, where $\mathcal F$ denotes restriction. Thus
\[
 \beta/P_i=x+y/\sqrt2,\qquad x,y\in\Z,\quad
 x>0,\quad y^2<2x^2,
\]
with $y$ even for even $i$, since
$P_{2a}=u^a$, $P_{2a+1}=(2+\sqrt2)u^a$.
The negative contribution to the unit coefficient is
$1/2$, as in Theorem~\ref{thm:twofixedeven}. Hence
\[
          1/2-s=\sum_{(i,h)}2x/h+\sum_f b_f/f ,
\]
where the last terms are the remaining rational
positions with positive integral evaluations $b_f$.
The \rankfile{checks/twoeight.py}{calculation} gives
fifteen signed records before this equation. Trying
the positive integers in it gives the following
possibilities at the marked pair, with $x_j,y_j$
denoting its two coordinates. We combine repetitions
and give the largest $|y_j|$ allowed by the two
conditions above.
\[
\begin{array}{rrrr|rrrr|c}
 n&l&e&k&j&k/r&x_j&\max |y_j|&\alpha/P_j'\\\hline
 3&56&1&56&2&28&1&0&1\\
 3&144&2&288&2&36&1&0&2+\sqrt2\\
 4&420&3&420&3&70&3&4&3+2\sqrt2\\
 5&420&3&420&3&70&1&1&1+1/\sqrt2\\
 8&6560&6&32800&6&820&15&20&5u^2\\
 8&8160&6&40800&6&816&29&40&5u^2
\end{array}
\]
But Perron domination requires $\beta'>\alpha$ there.
Indeed at the label $A$ of codegree $F'=(k/r)P_j'$
we have
\[
  \FPdim(\mathcal F A)=D\beta'/F'\ge E/F'=\dim(\mathcal F A).
\]
Equality would give agreement of dimensions on the
subcategory generated by $\mathcal F A$, by Perron
domination on all tensor powers. Since $E/F'$ has ratio
$u^{e+j}>1$ to its conjugate it is irrational, so
the image downstairs is the whole category by the
proper subcategory argument above. This would give
a spherical section, as this subcategory cannot contain
the negative lift of the unit. But the table gives
\[
      \beta'/P_j'=x_j-y_j/\sqrt2
                \le x_j+\max |y_j|/\sqrt2\le\alpha/P_j'
\]
in all six cases. This contradiction proves the theorem.%

\subsection{The two negative codegrees four}
In this subsection and the next, assume $c=c_s=0$.
To avoid confusion with the values of the two
negative rows on $P$, write $Z_0$ for the sum
of their induction labels, in both sectors taken
together. Use $m,w$ as in \eqref{eq:twow}, with
the vector notation for central objects. Then
\begin{equation}\label{eq:twozeroaction}
     Sm=m,\qquad Sw=m-2Z_0,\qquad SZ_0=(m-w)/2,
            \qquad S(w^+-Z_0)=w^+-Z_0 .
\end{equation}
Indeed $STw=Tw$ as in Section~\ref{sec:fourfixed}.
These identities hold also in a positive center
itself, when available, taking just its one sector.
All the displayed vectors are invariant under
the diagonal group. This follows first for the
induction sums, then by the action of $S$ and
preservation of the twist-one part.

\begin{lemma}\label{lem:twozerosigns}
In the signed order the indicators at the positive
lifts of $P,gP$ agree. Put $V=ST^2S$ and let $\nu$
be the signed indicator class. When both orders
are commutative, one has
\[
      V_{1,B}=V_{1,B'}=0,\qquad
                         (Vw^+)_{1}=0 .
\]
Here the first equality holds in either sector.
\end{lemma}
\begin{proof}
The only issue is for $P^*=P$. Opposite signs
would give $1/2,-1/2$ on the two signed labels by
the rotation formula in \cite[Lemma~7.1]{R7}.
Every signed vacuum translate has the same entries,
since they are rational. Apply $V$ to the normalized
sum of those $k$ translates. This costs $k/2$
in squared norm. The sum on induction is nonzero
since $Vm=m$, whereas the two entries cancel.
This is impossible. Only the two scalar negative
labels and the scalar vacuum translates are needed
here even if there is a signed matrix block.
Thus both entries vanish. On ordinary targets
the vacuum entries vanish by sector. The last
identity follows since $w^+-Z_0$ is fixed by $V$
and has zero vacuum entry.
\end{proof}

\begin{theorem}\label{thm:twozero}
In Section~\ref{sec:twofixed} the field $K$ is quadratic.
\end{theorem}

It remains to exclude $k=3$. Both orders are then
commutative, since there are only three places
after the dimension and negative labels. In
each order the three remaining rows are shared
with $w$. By \eqref{eq:twow} there are two cases.
We use the notation $s=\Tr_K(1/D),t=\Tr_K(1/E)$
and $Q$ of \eqref{eq:twoqt}.

\paragraph{The double.}
At $a=0$ the three multiplicities are $2,1,1$.
All remaining codegrees are rational, since a
cubic orbit is impossible. In either order write
$h,f,j$ for these codegrees, with $h$ doubled.
The two mass equations give
\[
     2/h+1/f+1/j=1/2,\qquad
     1/h=s\ \text{or}\ t
\]
in the ordinary or signed case, respectively.

All dimension labels and both negative pairs
have the same reduction at two. Indeed two is
unramified in $K$. Each fixed dimension vanishes
in residue by the divisibility of its square by
two, and both moving dimensions reduce to one by
the square relation. The doubles belong to this
same block. In fact for any other residue block of
the sphericalization order pair its induction sum
with $SZ_0$ by \cite[\S3.2]{R7}. The sum of
$m-w$ on it must be zero since it misses $Z_0$,
and every entry is nonpositive. This proves the
assertion. The double is a rational row. Its
fixed entries are even and its $P$-entry odd,
so $4\mid h$ and $h\ge8$ by the mass equation.

On the vector in \cite[Lemma~7.1]{R7}, the
twist-one mass in the $S$-image is at least
\[
 s^2+3/8+3(s^2+1/f^2+1/j^2)
              \ge 3/4-3s+10s^2
\]
using the ordinary $f,j$. The mass at minus
one is at least $3/8$, by the two ordinary
labels of $w^-$ as in \eqref{eq:twoqt}, now
with three translates. Remove these masses.
At most $3/32$ remains since $s\le1/8$. Thus
\[
  4t+\frac{2(1/4-t)^2}{3/32}
       \le Q\le 2t+\sqrt{6t(1-2t)},\qquad Q\le1 .
\]
For the upper bound the projection of the unit
to the signed dimension orbit has squared length
$t$ and entries $t,t$ on the lines. The first
two bounds are incompatible at $t\le1/12$ by
monotonicity. Thus $t=1/8$ and $Q\ge5/6$.
By Lemma~\ref{lem:twozerosigns}, summing on
$w^+$ gives $0=1-Q+\chi_h(\nu)/8$ for the
signed double. But that row has $P$-entry
$\pm1$ and one fixed entry $\pm2$, necessarily
on a self-dual simple. If $P$ is self-dual, the signs at the
pair agree, so $\chi_h(\nu)\in\{-2,2,6\}$.
Otherwise the two indicators vanish and the
only possible value is zero, giving $Q=1$.
But in this case the upper bound improves to
$2t+\sqrt{4t(1-2t)}<1$, again impossible.

\paragraph{The single negative row.}
At $a=1$ write $B$ for the shared negative label,
$B'$ for the other, and $\lambda_i$ for the three
remaining labels in a sector. Here $P$ is self-dual
since $B$ is distinguished by its multiplicity.
The three $\lambda_i$ do not form a single Galois
orbit in the signed sector. Indeed on that sector
of induction the row $8S_{B,-}$ is integral of
sum four, by evaluating the restriction with the
rational negative character and using the signed
unit coefficient of $FB$. The entries on the
dimension labels are one. The entries on $B,B'$
sum to zero by symmetry and \eqref{eq:twozeroaction},
or by evaluating their restrictions with the
two negative characters. Thus the entries on
the $\lambda_i$ have sum one. On a single orbit
they would be equal by rationality and the
diagonal action.

Consequently all complementary signed codegrees are
rational. Since $k=3$, Proposition~\ref{li:descent}
gives a pseudo-unitary conjugate.

Use this positive center henceforth. We have
\[
 m=M+B+B'+\sum\lambda_i,\qquad
 w^+=B+\sum\lambda_i+X,\qquad \|w^-\|^2=3,
\]
where $M$ is the sum of the three vacuum labels
and $X$ is a single extra label. The same argument
shows that the $\lambda_i$ have orbits of size
at most two. Put $f_i=f_{\lambda_i}$ and
$H=D/\dim X$. The number $H$ is integral since
its square is a modular formal codegree and the
two mass equations give
\begin{equation}\label{eq:twozs}
         s=\tfrac14+1/H,\qquad
         \sum 1/f_i=\tfrac14-1/H .
\end{equation}
In particular $H>4$ and $f_i\ge5$.

Put $b_Y=4S_{B,Y}$, an integer by restriction.
Set $u=b_B$ and $n_i=b_{\lambda_i}$. Since
$m-(w^+-Z_0)=M+B+2B'-X$ is fixed by $S$,
\[
 \begin{array}{c|rrrrr}
  & M\ \text{(each)}& B&B'&\lambda_i&X\\\hline
  4S_{B,-}&1&u&-u&n_i&-1-u\\
  4S_{B',-}&1&-u&2+u&-n_i&-1+u
 \end{array}
 \qquad
    S_{X,\lambda_i}=3/f_i-n_i/4 .
\]
Also $\sum n_i=1$. In the squared first row
the mass at twist one is at most $8+2u$, by
the total mass sixteen and the first twist
moment $4u$. Hence $3u^2+\sum n_i^2\le4$.
Now $HS_{X,Y}$ is integral for every $Y$ by
the modular character formula. Thus $H$ is even,
$f_i\mid12H$ and if $4\mid H$ then $f_i\mid3H$.
If $H\equiv2\bmod4$, then $|u|=1$ and exactly
one $n_i$ is odd, so exactly one $f_i$ fails
to divide $3H$.

Write $e=v_2(D)$. By the argument of
\cite[Theorem~9.9]{R7} at an unramified prime
$p\equiv2\bmod3$ dividing $N_K(D)$ we have
$v_p(s)=-v_p(D)$. Indeed the complementary
rows are all static. The values $p^{v_p(D)}/D_i$
at the three conjugates have equal residues if
a dimension row meets a complementary row, by
the simultaneous induction units. Otherwise all
dimension rows agree in residue since a singleton
would have nonintegral idempotent trace. Then
successive ratios reduce to a common cube root
fixed by Frobenius, necessarily one. In particular
\begin{equation}\label{eq:twoze}
    e=-v_2(s)\ge\max(2,v_2(H)),\qquad
                        e=\max_i v_2(f_i).
\end{equation}
For the last equality use \eqref{eq:twozs}
and $f_i\mid D$.

\paragraph{A second norm.}
Let $R$ count the self-dual simples. By the trace
of duality $R=6$ or $8$, since only the three
$\lambda_i$ may be nonreal. Use now the ordinary
second class $\nu=\sum_U\nu_2(U)U$ and put
\[
   a_i=\lambda_i(\nu),\quad Q=\Tr_K(d(\nu)/D),
        \qquad r=1-Q=\sum_i a_i/f_i=-V_{1X}.
\]
The last equality uses \eqref{eq:twozeroaction}
and Lemma~\ref{lem:twozerosigns}. The $a_i$ lie
in $K$ by rotation translation, hence are integers
by the orbit sizes. At odd $f_i$ we have $a_i=1$
by Proposition~\ref{li:rotation}. Otherwise $a_i$ is
even by $a_i^2\equiv f_i$ in characteristic two,
pairing dual columns.

We claim
\begin{equation}\label{eq:twoznorm}
    \sum a_i^2/f_i+Hr^2=R-5,\qquad Hr\in\Z,
                 \qquad r>0.
\end{equation}
First, the modular indicator formula gives
\[
 \sum_Y w_Y\nu_2(Y)=
 \sum_Y (Sw)_Y\frac{|V_{1Y}|^2}{S_{1Y}}
   =\sum_Y m_Y\frac{|V_{1Y}|^2}{S_{1Y}}
   =\|\nu\|^2=R ,
\]
since the negative positions vanish. All $8-R$
nonreal positions on induction occur in $w^+$.
Thus all other positions of $w$ are self-dual
with indicator one.

Use the relative center for $\langle g\rangle$
as in Section~\ref{sec:fourfixed}, now without
sphericalization. Write $z$ for the sign on the
crossing and $\widetilde g$ for the lift with
trivial crossing. In its ring the summand $z=-1$
has the eight scalar rows of $w$, of full
codegrees $2D/\dim Y$. The sign of $\widetilde g$
is the twist in $w$. Exactly one fixed simple $U_0$
has $b_{U_0}(g,g)=-1$, by Lemma~\ref{lem:linecomm}.
On the summand with $\widetilde g=-1$ we have
the three projected basis elements $1,P,U_0$.
Indeed $\widetilde g$ interchanges the two lifts
of $U_0$ and fixes each lift of the three other
fixed simples. All three rows are real by the
preceding paragraph. Thus the relative lifts of
$P,U_0$ are self-dual, since replacing by their
$z$-translates under duality would give a negative
sign in this summand. On $\widetilde g=1$ the
basis consists of the projections of $1,P$ and
the three remaining fixed points. Duality has
trace $5-(8-R)$ here. Consequently every self-dual
one of these three points has self-dual lifts,
as the $8-R$ non-self-dual simples already account
for all the loss in trace.

Insert $(1,\widetilde g)$ in the modular product
description of the center of the relative category.
In the reversed pointed double the second rotation
is the identity since all twists square to one.
Hence on induction the rotation entries are just
$V_{1Y}$ for $Y$ in $w^+$ and zero elsewhere.
The inserted object forgets to $\widetilde g$.
Its second class has coefficients zero or signs
according as a simple square omits or contains
$\widetilde g$, since its rotation is an involution
on a space of dimension at most one. The test on
a lift $L$ is $L^*=\widetilde g L$. It holds
precisely on the two lifts of each of the $R-5$
self-dual fixed points other than $U_0$. Taking
the squared norm by the full codegrees proves the
first formula of \eqref{eq:twoznorm}, after
division by two. The coefficients are opposite
on the two relative lifts since the class is
supported at $z=-1$. Evaluation on the row of
$X$ therefore gives $Hr$ integral. Finally $Q\le1$
and equality would imply $a_i=0$ for all $i$ by
\cite[Lemma~7.1]{R7}, contrary to the norm.

\paragraph{An effective height.}
Write $c_0$ for the cubic conductor. The projection
and cubic gap in Section~\ref{sec:oddcubic} give
$c_0<64$ since $s>1/4$. By Cauchy--Schwarz in
\eqref{eq:twoznorm} we have $r^2\le12(1/4-1/H)/H$.
In particular
\begin{equation}\label{eq:twozheight}
 \frac54\le 2s+Q\le
 \begin{cases}
    2\sqrt{3/c_0}&\text{if two is inert},\\
    6/\sqrt{c_0}&\text{otherwise}
 \end{cases}
 \quad{}+\frac{12}D+3\sqrt{6/D}.
\end{equation}
The lower bound reduces to $(4/H-1/4)^2\ge0$.
For the upper bound apply Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}
to $2S+V$. At a nontrivial cubic character $\eta$
the bound on the Fourier coefficient of
$(2+d(\nu))/D$ is
$\max(|2+\eta(2)|,|-1+\eta(2)|,1)/\sqrt{c_0}$.
Invert at the largest dimension and use
$d(\nu)\le2+\sqrt{6D}$. At $c_0=7,9,13,19$ two
is inert, and the next conductor is at least $31$.
Hence $D<10000$ except at $c_0=7$.

One further inequality shortens the calculation.
Use the compression $A_-=I+V-2S$ to upper triangular
invariants and $x=M/\sqrt3$. It satisfies
$0\le A_-\le3I$ by \cite[Lemma~3.11]{R7}.
With $\gamma=1+Q-2s$ this gives
\begin{equation}\label{eq:twozgamma}
   \gamma(3-\gamma)\ge
   \tfrac32+3(r+2/H)^2+3\sum (a_i-2)^2/f_i^2 .
\end{equation}
Indeed retain in $A_-x$ its components on $x$,
the two negatives, $X$ and the three $\lambda_i$.
These entries are constant on each diagonal
orbit by the rational rotation entries at these
positions, using translation as in
\cite[Lemma~7.1]{R7}.

\paragraph{The large dimensions.}
At $c_0=7$, if $D\ge10^7$, then $2s+Q<1.312$
by \eqref{eq:twozheight}. Thus $H\le84$ by the
bound on $r^2$. In \rankfile{checks/twozero.py}{\texttt{twozero.py}} take
even $4<H\le84$, and three ordered divisors
$f_i\ge5$ of $12H$ using \eqref{eq:twozs},
\eqref{eq:twoze} and the test on divisibility
into $3H$. Use $|a_i|\le\sqrt{3f_i}$ with the
indicated parities and odd-codegree values, and
impose \eqref{eq:twoznorm}, \eqref{eq:twozgamma}
and $2s+Q\le1.312$.
Only $H=30,40,42$ remain. At $30,40$ we have
$v_5(s)=-1$ and so $v_5(D)=1$. But five is
inert in the cubic field. For the projected order
$A_5$ on this factor, of index $5^i$ in the
maximal order, the dual with weight $1/D$ lies
in $A_5$ and has colength $3-2i$ there by
self-duality of the whole order. Thus $i\le1$
and $i=0$, as a proper suborder has residue
field of degree one and index at least $25$.
The dual of the maximal order is its maximal
ideal. By Proposition~\ref{li:conductor} this factor would
need a partner with residue degree three, impossible
among the complementary factors of degree at most
two. At $H=42$ the only
triple is $(7,14,84)$. The rational fourteen
requires just one dyadic partner by the same
lemma. But all the other even rows are in the
principal block or of valuation at least two,
as detailed below.

\paragraph{The bounded calculation.}
Use $L,Z,A,B,C$ of Section~\ref{sec:oddcubic}
for the dimension orbit, and put $U=10^7$ or
$10000$ as appropriate. Then
\[
 L^3<12U^2 C,\quad Cc_0^2\mid L^3,\quad
 4,H,f_i\mid L,\quad A=L/4+L/H,\quad
 A\text{ odd},\quad B\le3UC/L.
\]
Indeed the smallest conjugate of $D$ is below
twelve by $s>1/4$. Use \eqref{eq:twoze} and
$\Tr_K D=LB/C$. For each $C$ and $L$ as in
Section~\ref{sec:oddcubic}, with these bounds,
take even divisors $H>4$ of $L$ and $B=Cb$
in the indicated range. Use
$\operatorname{rad} C\mid A$, $3B<A^2$,
$27C<A^3$, $3AC<B^2$, the positive square
discriminant divisible by $c_0^2$, and
\[
   c_0(A^2-3B)\le L^2,\qquad
       CL\mid B^2-3AC,\ A^2B-9AC
\]
by the same projection and integral unit coefficients
as for one triple there. The result and the possible
$f_i$ from the same divisor tests as above are
\[
 \begin{array}{rr|rrrr|l}
 c_0&H&L&A&B&C&(f_i)\\\hline
 7&8&56&21&35&7&\text{none}\\
 7&16&784&245&2499&7&(16,16,16)\\
 7&56&728&195&6851&1&(7,14,56),\ (8,14,28)\\
 9&8&72&27&99&9&(24,24,24)
 \end{array}
\]
The two constant triples fail the same tests
on $a_i$, with $2s+Q\le2$ at $H=8$ and
$2s+Q\le1.34$ at $H=16$. The latter uses
$D\ge LB/(3C)>90000$ in \eqref{eq:twozheight}.
At $H=56$ we again encounter a rational fourteen.

For all the triples containing fourteen, the
fourteen-row is rational by uniqueness, and all
complementary characters are rational. Both
negative rows and the three dimension rows lie
in one dyadic block as before. Thus no member
of this block can be the sole partner of the
fourteen. A rational partner must have valuation
one by integrality of the block mass, whereas every
other available even codegree has valuation at
least two. This finishes Theorem~\ref{thm:twozero}.%

\subsection{Comparison of the two quadratic orders}
\label{sec:twosign}

\begin{theorem}\label{thm:twosign}
Under the hypotheses of Section~\ref{sec:twofixed}
the category has a pseudo-unitary Galois conjugate.
\end{theorem}

The conclusion in the Fibonacci product case follows
by transport on the Fibonacci object and the integral
subcategory. Consider $c=c_s=0$. Write $d$ for the
quadratic discriminant. We give the reduction of the
rank-seven moment determinant calculation, since the
extra position permits two supplementary pairs already
in the positive part at $g$.

A spherical structure already gives the result.
Otherwise in its center the two vacuum labels and
the two Perron labels would be disjoint. All four
are positive on $g$ and missed by $w$ by
\cite[Lemma~3.8]{R7}, contradicting the need for
at least three shared positive labels by \eqref{eq:twow}.
Thus assume no spherical structure and maximize $E$
by transport. As in the proof of
Theorem~\ref{thm:twoeight}, the translated vacuum
restriction $W$ generates upstairs. Indeed all proper
subcategories downstairs are integral, since the
moving pair cannot contain a Fibonacci object at
difference zero. The signed order is commutative,
since otherwise all signed complementary codegrees
would be rational. The same argument requires at
least one supplementary signed irrational pair.

\paragraph{A dyadic improvement.}
In either dimension character every fixed entry is
divisible by two in the algebraic integers. Indeed at
all but at most one fixed simple the two actions
commute by Lemma~\ref{lem:linecomm}. Use bimodules
over $1+g$ at these fixed simples upstairs. The
$m$-fold relative power of such a bimodule of spherical
dimension $x$ on its underlying object has dimension
$x^m/2^{m-1}$ on its underlying object. This follows
inductively by the separability trace of
Lemma~\ref{lem:sharedlocal}, so $2\mid x$. The
ordinary assertion is identical. At the last point
the square is divisible by two by one relative
product with the dual. Thus the entry on $P$ reduces
to one by $PP^*$ in either order. In particular its
square is one modulo two, since the degree is two.
Now $4\mid E$ by induction at the negative labels,
so the remaining signed entry has square divisible
by four and hence is even.

Write $L$ for the forgotten ordinary Perron label.
On the two negative characters in either order its
values are one. Indeed they are totally positive
algebraic integers of sum two by restriction, since
the only line is the unit. Thus the two coefficients
at $P,gP$ agree, and
\begin{equation}\label{eq:twoalpha}
     \alpha=E/D\in 1+2\mathcal O_K,\qquad
     \alpha'>2\sqrt d,\qquad 4\mid D,E .
\end{equation}
Here $\alpha$ is the signed dimension of $L$, a
totally positive integral $d$-number with $\alpha<1$.
The first assertion uses only the signed entries.
It gives the second by the quadratic difference
and the third by the dyadic unit property. This
also proves evenness at the last ordinary point
by the same sum of squares.

\paragraph{The three overlaps.}
Use $s,t,Q$ of \eqref{eq:twoqt}. We list the
possibilities in each order, using $t$ for the
signed side and replacing it by $s$ on the ordinary
side. Use the four remaining positive positions
after the dimension pair. We record multiplicities
in $w^+$ at these positions and the number of
simple labels of $w^+$ outside $m$.
\[
\begin{array}{c|c|c|c}
 a&\text{multiplicities}&\text{extra labels}&
        \text{mass identity}\\\hline
 0&2,1,1,0&0&t=1/h-1/l\\
 0&1,1,1,1&2&t=1/H_1+1/H_2\\
 1&1,1,1,0&1&t=1/4+1/H-1/l
\end{array}
\]
Here $h,l$ are the doubled and missed codegrees
when present. They are integers by uniqueness and
Galois symmetry. For an extra $Y$ set $H_Y=E/\dim Y$
on the signed side. The signed mass follows by
projecting the vacuum entry of $Sw^+$
as in Theorem~\ref{thm:twofixedeven}, or by taking
the vacuum entry of the sector projection of
\eqref{eq:twozeroaction}. The weights on ordinary induction at the
vacuum are $1/(2f)$, and on an extra they are
positive as well, since the latter supplies a formal
codegree for the relative center in the corresponding
sector, as in Section~\ref{sec:fourfixed}. The
relative category has the spherical structure
inherited by forgetting. Its center equivalence
with the modular product preserves dimensions,
as the restriction of a pair has underlying object
the tensor product of its two restrictions. Hence
it preserves the spherical structures and twists.
In either
sector the $1/f$ weights on $w^+$ sum to $1/2$
with these conventions. Indeed write $w^+=(w+Tw)/2$.
The two sector projections of $Sw$ have vacuum entry
$1/2$ and those of $STw=Tw$ have entry zero, using
disjointness from the $J$-translates. In the last
line $4\mid l$. All dimension and negative rows
coincide in residue at two, so the missed label
belongs to the principal block by the pairing with
$SZ_0$ as in the cubic proof. Its row is rational,
with even fixed entries and odd entry at $P$. On
the ordinary side $l\ge8$ by $d_P>1$ and
orthogonality. On the signed side if $l=4$ its
entry on $P$ is a sign and the fixed entries vanish.
The evaluation of $\nu$ there is zero or four by
Lemma~\ref{lem:twozerosigns}. Four is impossible by
the two vacuum translates. Thus the rotation
entry is zero at this label.

\paragraph{An inserted norm bound.}
In the second line of the table put $N=8$ if $P$
is self-dual, $N=6$ otherwise. We have
\begin{equation}\label{eq:twosignQ}
 1-\sqrt{2(12-N)t(1/2-t)}
          \le Q\le 2t+\sqrt{(N-2)t(1-2t)},
                        \qquad t>.045 .
\end{equation}
Indeed use the insertion proving \eqref{eq:twoznorm},
now in the relative center of the sphericalization,
with $g$ its positive lift. The projected induction
entries are $V_{1Y}$ on $w^+$, zero on the ordinary
sector. The full codegree is $4E/\dim Y$ on the
signed positions. Each coefficient of the inserted
class is zero or a sign. The only possible nonzero
ones are on the four lifts of each of the four
fixed simples, and also on the lifts of $P,gP$ when
dual to one another. Thus
\[
          \sum_{Y\in w^+_s}(E/\dim Y)|V_{1Y}|^2\le12-N .
\]
The sum of the rotation entries on the four shared
labels is $1-Q$, and on the two extras it is $Q-1$.
Apply Cauchy--Schwarz on the two sets of respective
weights $1/2-t,t$. The upper bound is the projection
estimate used at \eqref{eq:twoqt}, now removing the
moving pair when its indicators vanish. The last
inequality follows at either $N$ since
$2t+(2+\sqrt6)\sqrt{t(1-2t)}<1$ for $0\le t\le.045$.

In the last line $t>.03$. This is immediate unless
$l=4$. Then $1/H=t$, and the same argument with
$P$ self-dual gives $1-Q\le 2\sqrt t$ from the
one extra label. In the first line \eqref{eq:twoqt}
still applies since $a=0$. Thus in all cases
\begin{equation}\label{eq:twosignt}
             1/250<t<s<1/2,\qquad
                 2\sqrt d<\alpha'<2s/t<250 .
\end{equation}

\paragraph{Indices and scales.}
Use the notation of \cite[\S12]{R7}, as in
Theorem~\ref{thm:twoeight}, now with $u$ the first
totally positive unit above one in $K$. Write
$T_i=u^i+u^{-i}$ and $T_i+2=B_iC_i^2$ with $B_i$
squarefree. For a conjugate pair the larger codegree
is $bP_i$, $P_i=(1+u^i)/C_i$. The mass is $C_i/b$
and the squared difference is
$\rho_i(C_i/b)^2$, $\rho_i=(T_i-2)/(T_i+2)$.
Recall $B_i=1$ at even indices, $B_i=B_1\mid d$
otherwise. Write
\[
 D=(k/q)P_n,\quad E=kP_e,\quad
 a_0=N(\alpha)=q^2B_e/B_n,\qquad
 D_0=(\alpha'-\alpha)^2=a_0(T_{n-e}-2).
\]
All scales and individual static codegrees divide
$k$, and $bP_i\mid E$ requires $B_i\mid (k/b)B_e$.
By generation with $W$, $n>e$ and every supplementary
index is below $n$. We have $n\ge2$. At $d=5,8,12$
there must be a supplementary signed pair of index
at least two, by the unit coefficient of $L$ as
in \cite[\S12]{R7}. At $d=5$ both $n,e$ are
multiples of three, since $W$ evaluates to one on
the negatives, all dimension rows agree with
them in residue at two, and $u$ has order three
there.

By \eqref{eq:twoevenest} and \eqref{eq:twosignt}
we obtain $\rho_n\ge5/9$, $s^2\le18/(5d)$,
$t<s/\sqrt d$, whence $d\le475$. Further
\[
  a_0<250,\quad 4d\mid D_0,\quad D_0<250^2,
           \qquad a_0\ \text{odd},\qquad
                   a_0^2+1<a_0 T_{n-e}
\]
by \eqref{eq:twoalpha} and $\alpha<1$.

\paragraph{Two signed supplements.}
Mark a supplementary signed pair of largest index
$j$ with scale $k/r$. If the two further positions
have rational codegrees and rational evaluations
on $L$, set $l=1$. Otherwise take the further
pair with index $0\le i\le j$ and scale $l$,
allowing conjugate evaluations at a repeated
static codegree. These evaluations belong to
$K$ by \cite[Lemma~2.1]{R7}. In this second
case the two pairs are Galois-stable together,
and the only possible pattern on the signed side
is the second line of the overlap table. Indeed
a double or a miss would be individually rational.

We show that when $T_e>5000$ and $l>1$ we have
\begin{equation}\label{eq:twoIshort}
        d=8,\quad n=e+2,\quad q=1,\quad
              i\le1,\quad C_i/l>1/50 .
\end{equation}
First $t>.045$ by \eqref{eq:twosignQ}. Since
\[
   \alpha' t/s=(1+u^{-e})/(1+u^{-n})<1.00021
\]
and $d\rho_n s^2\le(d,2)$, this excludes
$d\ge13$ (use $d\ge24$ for even discriminants here). For $d=5,8,12$ respectively
use $s\ge b t$ with $b=9.46,5.826,6.92$.
At five the gap is a multiple of three and
$\alpha'\ge\sqrt{5u^3}$, by parity of $B$ at
gap three. At eight the gap is even since $a_0$
is odd, so $\alpha'\ge u$. At twelve use
\eqref{eq:twoalpha}. In particular $t<.1$.

Here is the short interval calculation in
\rankfile{checks/twosign.py}{\texttt{twosign.py}}. Write
\[
  R=1-\sqrt{2(12-N)t(1/2-t)},\quad
  A=4/d-1.998 b^2t^2,\qquad p=t/5000 .
\]
By \eqref{eq:twoevenest} and the compression
of $2S+V$ on the dimension difference, we have
\[
 .999 d b^2 t^2\le(d,2),\quad A\ge0,\quad
 R\le Q\le \min\{2t+\sqrt{(N-2)t(1-2t)},
                  \sqrt A-t+2p+2\sqrt{Np}\}.
\]
Indeed the vacuum coordinate at the larger $E$
has reciprocal less than $p$ and rotation entry
of absolute value at most $\sqrt{Np}$. At five use
also $Q\le1/\sqrt5+2\sqrt{Np}$ from $V$ alone.
Take intervals of length $1/1000$ in $[0,.1]$,
enlarging each bound by its separate endpoints.
Only $d=8,N=6,.045\le t\le.066$ remain. Thus
$\alpha'<12$ and $a_0$ odd force $q=1,n=e+2$.

Now retain the supplementary targets in the same
compression. Suppose both have index at least two,
or the pair of smaller index has mass at most
$1/50$. In the first case
use $(h,m)=(2,0)$ and in the second $(1,1/50)$,
retaining $h$ pairs of index at least two and
omitting mass at most $m$. The marked pair of
largest index can always be retained if the smaller
index is below two and has small mass. Put
$P_0=(1/2-t)/34$. A necessary inequality is
\begin{align*}
  &(t+Q-2p-2\sqrt{6p})_+^2\\
  &\quad +h^{-1}\left(
      3/2-t-Q-2P_0-m-
      \sqrt{(6-Q^2/t)(4P_0+m)}
        \right)_+^2\le A ,
\end{align*}
where $x_+=\max(x,0)$. In fact the reciprocals at
the larger supplementary codegrees retained have
sum at most $P_0$ since $1+u^2=18+12\sqrt2>34$. The sum of
all supplementary reciprocals and rotation entries
is $3/2-t-Q$. Form their differences within pairs,
subtracting twice the contributions at the larger
codegrees and once those at omitted positions.
In weighted Cauchy--Schwarz for the rotation entries
there remains at most $6-Q^2/t$ of the squared norm
of $\nu$. This gives the displayed inequality by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, averaging within repeated
fibers if needed. It fails on each interval just
listed, proving \eqref{eq:twoIshort}.

\paragraph{The determinant.}
Put $m_0=r^2B_e/B_j$. At $T_e>5000$ we have
\[
     C_e+rC_j>qC_n,\qquad m_0>1 .
\]
Indeed the mass deficit $s-t$ in the unit
coefficient of $L$ must be supplied by the marked
pair, by \eqref{eq:twoIshort} when $l>1$. If
$m_0=1$ then $r=1$ and $B_e=B_j$. With
$h=\max(e,j)$ we get
\[
 \frac{C_e+C_j}{q C_n}
   \le \frac{2.00042}{\sqrt{a_0 u^{n-h}}}<1 .
\]
For an even gap $n-h$ use $u>2.61$. Otherwise
$a_0\ge B_1\ge2$, by the divisibility of $qB_e$
by $B_n$ and the index parities. Here $B_1=1$
would give a totally positive square root of $u$.

Apply \cite[Lemma~12.5]{R7} to $E$ and the marked
pair, with
\[
 g_*=\gcd\left(D_0/B_e,\sqrt{D_0(T_e-2)/B_e},
                       C_e(T_e-2)\right).
\]
The other terms in the two determinant tests
are covered by the factor $l$ exactly as in that
lemma. The two extra negative labels have $W=L=1$
in evaluation and do not contribute. Thus
\[
 r\mid l g_*,\qquad k\mid l g_*(T_e-T_j),\qquad
                   k B_e\mid 4l D_0^2(m_0-1).
\]
In particular $k\le4l^3D_0^4$. At $l>1$ use
$l<100$ and $D_0=32$ by \eqref{eq:twoIshort}.
For $T_e\le5000$ use $k<250 C_e$ directly.
Hence $k<10^{24}$ and $T_n<10^{58}$ in all cases.

\paragraph{Joint spectra.}
We describe the finite part of \rankfile{checks/twosign.py}{\texttt{twosign.py}}.
For the positive fundamental discriminants up to
$475$ take the least solution $T_1>2$ to
$T_1^2-dz^2=4$, stopping at $250^2+2$ by
the bound for $T_{n-e}$. List the indices $n,e$
and $q$ with the preceding constraints, including
the first projection on the ordinary pair. For
small $T_e$ list the scales directly. Otherwise
take $l,j,r$ in the determinant ranges with
$r\mid lg_*$. With $M_i=C_i(T_i-2)$, take $k$
dividing
\[
    \gcd\big(4lD_0^2(m_0-1)/B_e,\
                 lg_*(T_e-T_j),\ l(M_e+rM_j)\big).
\]
The last term uses the trace of $W+W^{-1}-2$.
At $l>1$ we can use
$k=2l(C_e+rC_j)/(l-4)$ by the mass with $C_i=2$.

In both orders complete the mass to $1/2$ after
removing the two negative positions. Among the
remaining four places after dimension take up
to two supplementary pairs with indices below
$n$, completing by static divisors at least three.
The tests are as follows.
\begin{itemize}
\item Use divisibility into $E$, $4\mid D,E$,
the common prime supports of their norms, and
\eqref{eq:twoevenest}. At a pair of index $i$
and scale $b$ require $d\mid b^2 B_i$, and
$d\mid b B_i C_i$ for a character pair over $K$
by the different and row differences as in
\eqref{eq:paircond}.
\item The signed supplements of indices $i$ and
scales $b$ must cover the deficit
$s-t\le\sum (C_i-h_i)/b$. Use
$h_i=\lceil2/\sqrt{B_i}\rceil$ by AM--GM and
integrality of $\Tr(\beta/P_i)$ for the value
$\beta$ of $L$ (since $P_i\mid\sqrt d$), with
$h_1=C_1$ for $d=5,8,12$ as above.
\item In each order require the two sums of
$M_i/b$ and $T_i M_i/b$ over all pairs including
dimension to be integral. If the supplementary
pairs and the remaining static entries are
unrepeated in their respective lists, require
$\prod_i(dB_i)\prod f$ to be a square by the
regular discriminant. The negative factor has
square absolute discriminant in both dualities.
\item Match the odd-norm codegrees by
Theorem~\ref{li:transfer}. Compare the squared
lengths of $W-1$, given by the first sums above.
Their ordinary minus signed difference is a
nonnegative multiple of four by the lift
multiplicities. For odd $T_1$ compare the numbers
of indices prime to three by the characteristic
polynomial of $W$ modulo two as in \cite[\S12]{R7}.
\end{itemize}
There are $305$ joint spectra after these tests.
Impose the overlap table, with common $a$, using
only the mass formula for a signed double,
$t>.045$ for four singles, and $t>.03$ with
the missed-codegree restrictions in the last
line. All $105$ remaining joint spectra have
four signed singles, $d=8$, $q=1$ and $n=e+2$,
giving fourteen signed systems.

\paragraph{The last column.}
On each of these systems place the values $\beta$
of $L$ as in \cite[\S12]{R7}. On the signed
dimension pair they are $3\mp2\sqrt2$. On static
positions take positive integers, allowing also
a pair of conjugates in $K$ at two equal static
entries, as a pair of index zero. On any supplementary
pair take
\[
   \beta/P_i=(x+y\sqrt2)/2,\qquad x,y\in\Z,
         \quad x>0,\quad 2y^2<x^2 .
\]
This covers all possibilities since $B_i\mid2$.
Use the unit coefficient $\tau(L)=1$ to bound $x$
by the remaining mass times $b$. Require $\beta$
integral and check that the unit coefficients of
$L^2$ and $L^3$ are integers.
The counts are
\[
 \begin{array}{c|rrrrrrr}
  k&28&96&112&140&168&544&5236\\\hline
  \#&1&1&1&2&2&1&1 .
 \end{array}
\]
In every case a supplementary pair of positive
index has value $3+2\sqrt2$ at its larger codegree.
Thus at its smaller codegree $F'$ the value is
$\alpha$. For the corresponding induction label
$A$, the restriction has
\[
            \FPdim(FA)=D\alpha/F'=E/F'=\dim(FA).
\]
This is irrational since $e+i>0$ in its ratio
to its conjugate. On the tensor subcategory
generated by $FA$ the two dimensions agree
by Perron domination on products. Its image
downstairs cannot be proper by
Proposition~\ref{prop:shortbase}. Hence this
gives a positive section, a contradiction.
This proves Theorem~\ref{thm:twosign}.%

\subsection{Excluding a doubled label}
We continue with the two negative codegrees four,
now in the positive realization of
Theorem~\ref{thm:twosign}. Retain the preceding
overlap table with just one sector, $t=s$, and
write $R$ for the number of self-duals. The fixed
dimensions are even by the same bimodule argument
and $4\mid D$.

\begin{lemma}\label{lem:twodouble}
The first line of the overlap table is impossible.
\end{lemma}
\begin{proof}
Call the doubled label $A$, the missed one $L$
and the two remaining positive labels outside the
dimension pair $C,C'$. Both $A,L$ are rational.
As in the proof of \eqref{eq:twoznorm} one has
$\sum w_Y\nu_2(Y)=R$. The total multiplicity in
$w$ is six, so $R\le6$.

The entries of $L$ on the fixed points are even.
Indeed apply the module calculation of
Section~\ref{sec:onepair}. On the four differences
the integral operator for $L$ is zero by its
multiplicity, so the four diagonal entries on the
paired splittings give $x_j^2\equiv0\bmod2$.
By orthogonality to dimension the $P$-entry is odd,
since $2+2x_Pd_P+\sum x_jd_j=0$ with all $d_j$
even. Thus $L$ belongs to the principal dyadic
block. The same holds for $A$ by pairing the
block sums with $SZ_0$ as before, as the only
negative entry of $m-w$ on induction is at $A$.
Consequently its fixed entries are even, its
$P$-entry odd and $4\mid h$. We have $h>4$ by
the mass.

Write $X,Y$ for the evaluations of $\nu$ at $A,L$.
Since $(Vw^+)_1=0$, the two rotation entries
on $C,C'$ sum to $-2X/h$. Thus
\[
 s=1/h-1/l,\quad Q=1+X/h-Y/l,\qquad
     1/f_C+1/f_{C'}=1/2-2/h .
\]
By weighted Cauchy--Schwarz in each pair,
\begin{align*}
 R&\ge Q^2/s+X^2/h+Y^2/l+
                  \frac{4X^2/h^2}{1/2-2/h}\\
  &=\frac{h+4}2+\frac{2}{h-4}
       \left(X+\frac{h-4}2\right)^2
                     +\frac{(Y-h-X)^2}{l-h}.
\end{align*}
Hence $h=8$, $R=6$, $X=-2$. The row at $A$
has $P$-entry $\pm1$ and one fixed entry $\pm2$.
At $P^*=gP$ its indicator evaluation could only
be zero or four. Thus $P$ is self-dual. Now $C,C'$
are self-dual too since $\sum w_Y\nu_2(Y)=6$
is maximal. This makes all eight characters real,
contrary to $R=6$.
\end{proof}

\subsection{One extra label}\label{sec:twoextra}

\begin{theorem}\label{thm:twoextra}
With four fixed points and both differences zero
one has $a=0$. Thus all four remaining positive
labels are shared, once each, and there are two
extra labels at twist one.
\end{theorem}

To exclude the last line of the overlap table we use
the same two-dimensional space of invariants for all
the rotation tests. This gives small tables without
enumerating fusion rules.

Write the two induction sums as
\[
 m=M+B+B'+L+\sum_{i=1}^3\lambda_i,\qquad
 w^+=B+X+\sum_{i=1}^3\lambda_i,\qquad
                    \|w^-\|^2=3 .
\]
Here $M$ is the sum of the two dimension labels,
$L$ the missed label and $X$ the extra one. The
distinguished negative character $B$ is rational,
so $P$ is self-dual. Write
\[
 l=f_L,\quad f_i=f_{\lambda_i},\quad H=D/\dim X,\qquad
 s=\tfrac14-1/l+1/H,\quad
                   \sum_i1/f_i=\tfrac14-1/H .
\]
We have $4\mid l$, $l\ge8$ as before. The last
equations show that $H$ is rational, hence integral.
In particular $H>4$.

\paragraph{Two integer evaluations.}
Put
\[
 Y=\chi_L(\nu),\qquad r=\sum_i V_{1,\lambda_i}
        =-V_{1X},\qquad J=Hr,\qquad
 Q=\Tr_K(d(\nu)/D)=1-Y/l-r .
\]
As in \eqref{eq:twoznorm}, with $R=6$ or $8$,
\begin{equation}\label{eq:twoextraJ}
  \sum_i f_i|V_{1,\lambda_i}|^2+J^2/H=R-5,\qquad
  J\in2\Z,\qquad J^2\le3(H-4).
\end{equation}
Indeed all nonreal positions are among the
$\lambda_i$ and $\sum w_Z\nu_2(Z)=R$ forces
the remaining labels in $w$ to be real. Thus the
same relative basis and duality argument apply.
The relative character of $X$ is rational by
uniqueness and the diagonal action, since $m,w$
and their twist projections are invariant. Its
normalized squared length is $H$, of the form
$2+2t^2+\sum x_i^2$ on the line pair, the free
nonline pair and the three commuting fixed points.
This is even by the $S$-entries below. The evaluation
giving $-J$ after division by two is a signed sum
of the $x_i$ on self-dual positions. It is even by
pairing the other positions. The bound follows by
Cauchy--Schwarz on the three $\lambda_i$.

The rational row of $L$ has entries $1,1,t,t,2v_i$
with $t$ odd as in Lemma~\ref{lem:twodouble}.
Thus $Y\equiv l/2-2\bmod4$ by the formula for the
length, equality of the two signs on $P,gP$ and
pairing the nonreal positions. In particular,
\begin{align}
 A&=\Tr_K(d(\nu)^2/D)=5+J^2/H-Y^2/l,&
            w_D&=sA-Q^2\ge0, \label{eq:twoextraA}\\
 Q^2/s+Y^2/l&\le8,& Q^2+2(Y/l)^2+2r^2&\le1 .\notag
\end{align}
Use Parseval on $\nu$, and project $VM/\sqrt2$
onto $M,L,X$, using translation on the two
dimension labels.

\paragraph{The two short columns.}
Here and below $S,V$ are those of the positive center.
On the induction labels and $X$ the entries of the
two short columns, multiplied by four, are
\[
\begin{array}{c|rrrrrr}
 &M\ (\text{each})&B&B'&L&X&\lambda_i\\\hline
 B&1&\tau&-\tau&1+v&v-\tau-1&n_i\\
 B'&1&-\tau&2+\tau&1-v&\tau-v-1&-n_i
\end{array}
\]
with integers $\tau,v,n_i$. Indeed use
\eqref{eq:twozeroaction} and the two fixed vectors
\[
 m,\qquad q_0=m-(w^+-Z_0)=M+B+2B'+L-X .
\]
Since $HS_{XZ}$ is an algebraic integer, $H$ is
even. The sum against $m$ and the first twist
moment on the first column give
\begin{equation}\label{eq:twocharge}
 \sum n_i=1-v,\qquad
            3\tau^2+2v^2-2v\tau+\sum n_i^2\le4 .
\end{equation}
At equality, this column is supported at twists
$\pm1$ and the displayed positions exhaust twist
one. Its pairing with the vacuum column on twist
one, still multiplying the first column by four,
is $1/2$ by $S^2$ and $STS$. Hence
\begin{equation}\label{eq:twoexact}
       v/l+(v-\tau)/H+\sum n_i/f_i=1/4 .
\end{equation}

Write $e=v_2(D)$. By the principal reduction at
two, $4S_{BZ}\equiv\dim Z$ in residue. In
particular $\tau$ is odd precisely when $e=2$.
In this case $v$ is even, so \eqref{eq:twocharge}
forces $v=0$, $(n_i)=(0,0,1)$ up to permutation
and equality. This contradicts \eqref{eq:twoexact}
since $1/f_3\ge\sum1/f_i$. Thus $e>2$, $\tau=0$.
At $v=-1$ the entries are $0,1,1$ and equality is
again impossible. We are left with
\begin{equation}\label{eq:twochargeend}
\begin{array}{c|c|c}
 v&(n_i)\text{ up to order}&\text{valuations}\\\hline
 0&(0,0,1),\,(-1,1,1)& v_2(l)=v_2(H)=e\\
 1&(0,0,0),\,(-1,0,1)& \max(v_2(l),v_2(H))<e .
\end{array}
\end{equation}
An $n_i$ is odd exactly when $v_2(f_i)=e$.
Also $f_i n_i/4$ is integral in the field, and
\[
 S_{X,\lambda_i}
       =\Tr_K(1/f_i)+S_{L,\lambda_i}-n_i/4 .
\]
Consequently every rational $f_i$ divides
$2\operatorname{lcm}(l,H)$ and satisfies
$\operatorname{lcm}(l,H)(2/f_i-n_i/4)\in\Z$.

\paragraph{Four forms.}
On the upper triangular invariants let $\Pi$ be
orthogonal projection on $\langle m,q_0\rangle$.
The inverse Gram matrix in this order is
$\left(\begin{smallmatrix}9&-6\\-6&8\end{smallmatrix}\right)/36$.
On every subspace of these invariants the following
four forms are positive semidefinite:
\begin{equation}\label{eq:twoforms}
 I-V,\quad I+V-2S,\quad I+V+2S-4\Pi,\quad
                              3I+V+8S-12\Pi .
\end{equation}
Indeed substitute the vertices of
\cite[Lemma~3.11]{R7} on the orthogonal complement
and use $S=V=I$ on the two fixed vectors.

We first take $M,B,B',L$ in this order, with
$\|M\|^2=2$. Put
\[
  \beta=2V_{BB},\quad b=2V_{BL},\quad
                  h=l S_{LL},\quad t=l V_{LL}.
\]
These are integers and $t$ is even. We use here
and subsequently the following parity rule. For
a rational induction character of even codegree
$f$, the entries $fV_{\chi Z}$ at twist one are
even. Indeed modulo two the square of the integral
row element is both $f$ times that element and the
sum of the simple squares weighted by the row,
so apply the rotation trace as in \eqref{li:insertion}.
Also $h\equiv1+v\bmod2$ by the principal
reduction. Since $VZ_0=Z_0$ and $Vq_0=q_0$,
$2V_{BX}=2-\beta+b$. The norm of the $B$-row
therefore gives
\[
             (\beta,b)=(2,0),(1,0),(1,-1).
\]
In these coordinates the matrices of the forms
$S,V$ are
\[
 \begin{pmatrix}
  2s&1/2&1/2&2/l\\
  1/2&0&0&(1+v)/4\\
  1/2&0&1/2&(1-v)/4\\
  2/l&(1+v)/4&(1-v)/4&h/l
 \end{pmatrix},\qquad
 \begin{pmatrix}
  2Q&0&0&2Y/l\\
  0&\beta/2&1-\beta/2&b/2\\
  0&1-\beta/2&\beta/2&-b/2\\
  2Y/l&b/2&-b/2&t/l
 \end{pmatrix}.
\]
For $h,t$ use $-l/2\le h\le l$, $|t|\le l$ and
the first twist moment for $S$ and squared norm
for $V$ on the last row.

\paragraph{Heights and rotations.}
Write $d=\disc K$ and use $T_i,B_i,C_i,P_i$ as in
Section~\ref{sec:twosign}. In particular
\[
 D=kP_n=(1+u^n)/s,\quad k=C_n/s,\quad
        \rho_i=(T_i-2)/(T_i+2),\quad
        T_i+2=B_iC_i^2 .
\]
For the vacuum pair, or a second moving pair with
larger codegree $F$, use the following notation
with $F=D$ in the first case:
\[
 F=k_iP_i,\quad z=\Tr_K(1/F),\quad
 a=\chi_F(\nu),\quad U=\Tr_K(a/F),\quad
 W=z\Tr_K(a^2/F)-U^2 .
\]
Here $\chi_F$ is real since the moving pair consists
of distinct codegrees. The possible second pair is
among the $\lambda_i$ and has field $K$ since there
are just three places. Its index is strictly below
$n$ by the generating translated vacuum restriction.
This restriction generates since its dimension is
irrational and every proper subcategory is integral
here. The following tests are convenient:
\begin{align}
 W&=(a-a')^2/(k_i^2 B_i),&
 a-a'&=\pm k_i\sqrt{B_iW},&
       \Tr_K a&=(2U+\xi)/z,\qquad
       \xi=\pm\sqrt{W(T_i-2)} . \label{eq:twoextraW}
\end{align}
The signs are simultaneous. These are obtained by
solving the two moment equations. Thus $B_i W/d$
is a rational square. Require the coefficient of
$\sqrt d$ in $a-a'$, the trace and the norm of $a$
integral. At even norm of $F$ its evaluation vanishes
in dyadic residue by the same square argument as
for $Y$. Thus its trace and norm are even, the norm
a multiple of four for odd $d$. At odd norm one has
$U=z$ by Proposition~\ref{li:rotation}. Also
$d\mid k_i^2 B_i,k_iB_iC_i$ by the discriminant
and the squared length of the row difference.
At $d=5$ and even $k_i$ we require $3\mid i$.
Indeed the two dimension rows reduce to the principal
row and hence $3\mid n$ by evaluation on the
translated vacuum restriction. A remaining even
pair with $3\nmid i$ would have two distinct
nontrivial residues on that object, with no possible
partners.

Apply Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} on the normalized vacuum
difference. The squared costs of $S$ and $a_0S+V$
on the difference of the indicated pair are
\begin{equation}\label{eq:twoextraop}
 \rho_i z^2,\qquad
 \frac{(a_0 z+U)^2(T_i-2)-4(a_0z+U)\xi+4W}{T_i+2}.
\end{equation}
Indeed the coordinates are the differences of
reciprocals and of $(a_0+a)/F$, respectively. Their
squared sums over pairs are at most $1/d,C^2/d$
for
\[
 (a_0,C)=(0,1)\ (d\text{ odd}),\qquad
 (2,2),(4,3)\ (d\equiv5\bmod8),\qquad
                  (\pm2,2)\ (d\text{ even}).
\]
We also use $(0,2)$ at even discriminant by
averaging. At index above $32$ one may replace the
second expression by the lower bound
$(|a_0z+U|-10^{-5})_+^2$ and the first by
$z^2-10^{-7}$. Indeed $u>2.61$, $z<1$, $|U|\le1$
and $W\le8$. At all indices
\begin{equation}\label{eq:twoextraheight}
 a_0s+Q\le C/\sqrt d+2a_0/D+2\sqrt{8/D}
                  \quad(a_0\ge0).
\end{equation}

\paragraph{The ranges of $l,H$.}
The first projection gives $d<110$ since $s>1/8$
and $u>\sqrt d$. Put $G=\operatorname{lcm}(l,H)$,
so $G\mid k$ and $D\ge sG^2/2>G^2/16$.
If $l\ge512$, use
$Q\ge1-\sqrt{8/l}-\sqrt3/4$ in
\eqref{eq:twoextraheight}, with $a_0=4,2,0$ for
$d=5$, even $d$, and other odd $d$, respectively.
This is impossible in each case.

Suppose $H\ge20000$. Then $D>25\cdot10^6$ and
$|r|<.013$. Now $Q\ge1-1/\sqrt2-.013$
excludes odd $d\ge13$, and $Q\ge1-\sqrt{8/l}-.013$
excludes $l\ge32$ by the same bounds. For
$8\le l\le28$ use the congruence on $Y$,
$2Y^2\le l^2$, $Y^2\le8l$ and
\eqref{eq:twoextraheight}. This leaves
$(l,Y)=(12,8),(16,10),(20,12)$, with $d=5$ at
sixteen. Test \eqref{eq:twoforms} at $1/H=r=0$
adding $.027$ to the first diagonal entry in each
form, since the correction has absolute value
at most $16/H+2|r|$. In \rankfile{checks/twoforms.py}{\texttt{twoforms.py}}
the only survivors are
\[
      l=16,\quad v=0,\quad h=1,\quad
             t=-6,-4,\quad b=0,\quad \beta=1,2 .
\]
Hence $e=v_2(H)=4$. If all three remaining
codegrees are rational, decompose $1/4$ into
four unit fractions in increasing denominator
order. At each step the next denominator is at
most the number of terms left divided by the
remaining mass. With valuations at most four
and at least two equal to four, no denominator
of valuation four can exceed $15120$ in the
last position. The first three
denominators are at most $16,60,840$ even
without the valuation test, by the same steps.
Thus $H$ cannot occur.

Thus write the codegrees as $F,F',f$ with
$F=b_0P_i$ moving. The two $n_i$ on the pair
agree, so the one on $f$ is odd and $v_2(f)=4$.
The character determinant gives $B_nB_i l f$
square, as the two field discriminants cancel.
Hence $f=16,80,144$ or $f\ge400$.
Write $y=\chi_f(\nu)$. We have
\[
 z=\tfrac14-1/f-1/H,\quad U=r-y/f,\qquad
 b_0\ge\max\{H/f,1/(4/f+4/H)\}.
\]
Indeed $z=C_i/b_0$ and $4\mid f$. By
\eqref{eq:twoextraA}, $J^2/H>1.94$, so
$y^2/f+U^2/z<1.06$. The absolute cost coordinate
for $4S+V$ on either moving pair of codegree $G_0$
is at least
\[
  4z+U-8/G_0-2\sqrt{a_1/G_0}
\]
with $z=s,U=Q,a_1=8$ on the vacuum pair and
$a_1=1.06$ on the other. On the first it exceeds
$1.11$. At $f\ge80$ the second exceeds $.76$,
using $U\ge-.013-\sqrt{1.06/f}$,
$F\ge zb_0^2/2$ and $b_0\ge250,138,98$ on the
three successive ranges. This violates the
squared bound $9/5$.

At $f=16$ we have $F>146000$. If $y\le0$ the
sum of the two squares is at least
$(1.1238-r)^2+(.7442+r)^2>9/5$.
Hence $y=2$ by parity and the norm bound.
Adjoin the $f$-coordinate to \eqref{eq:twoforms}
with the same diagonal allowance. The two columns,
in units of $1/16$, have the form
\[
  (2,4n_f,-4n_f,x,h_0)^t,\qquad
                   (4,8b_0',-8b_0',z_0,t_0)^t .
\]
Here $x$ is odd by pairing the $L$-column with
$m$ and using equality on the conjugate pair.
For the same reason $2+x+h_0$ is even and
$20+t+z_0$, $4+z_0+t_0$ are multiples of four,
by the even rotation rule. Test the four forms
over these integers of absolute value at most
sixteen, using the first moment on $S$ and the
row norms on $V$ as before. No choice remains.
This proves $H<20000$.

\paragraph{The bounded calculation.}
We specify the rest of the calculation so that
it can be repeated without the tables of any other
rank. In \rankfile{checks/twoforms.py}{\texttt{twoforms.py}} take fundamental
$d<110$, $4\mid l$ in $[8,512)$ and even $H$
in $[6,20000)$. Obtain the fundamental positive
unit by continued fractions for the Pell equation,
taking a cube root if available for $d\equiv5\bmod8$
as in \cite[\S16]{R7}. For the indicated parities
of $Y,J$ use \eqref{eq:twoextraJ}--\eqref{eq:twoextraA}
and the square test of \eqref{eq:twoextraW}. Require
\[
 d s^2\rho_1\le1,\quad d(s^2-4/G^2)\le1,\qquad
  1/D\le\min(2/(sG^2),s/T_1,1/4)
\]
in \eqref{eq:twoextraheight}. At five and eight
$v_2(k)=1-v_2(s)$ since $v_2(C_n)=1$, by the
recurrence and $3\mid n$ at five. Allow an additional
$1/2$ in $e$ at eight. Use \eqref{eq:twochargeend}
and \eqref{eq:twoforms}. The $887$ records before the
forms give $303$ after them. These are tuples
$(d,l,H,Y,J)$, retaining the admissible columns.

\emph{Three static codegrees.}
In \rankfile{checks/twoextra.py}{\texttt{twoextra.py}} use the unit fraction
equation on the three $f_i$, their divisibilities
and \eqref{eq:twochargeend} with \eqref{eq:twoexact}
at equality. With $G_*=\operatorname{lcm}(G,f_1,f_2,f_3)$
and $A_*=G_*s$ require
\[
        G_*\mid T_n-2,\qquad B_n A_*^2\mid T_n+2 .
\]
Indeed subtract the unit from the translated vacuum
restriction. Its only nonzero evaluations are
$u^{\pm n}-1$ on dimension, since all other codegrees
are rational. Its pairing with the restriction of
a label of rational codegree $g$, including $X$ with
$g=H$, is $(T_n-2)/g$. The second test is $G_*\mid k$.
Use the trace recurrence modulo
$\operatorname{lcm}(G_*,B_1 A_*^2)$ until return of
the initial pair and parity. Necessarily
$\gcd(G_*,A_*)\mid4$, and it divides two if
$8\mid G_*$. Also $d(A_*^2-4)\le G_*^2$.

Each evaluation at the $\lambda_i$ lies in $K$ by
rotation translation. Use integers, one at an odd
codegree and even at an even codegree, or allow a
pair at equal $f_i$ and equal $n_i$ with values
$x\pm y\sqrt d/2$, $x,y\in\Z$. Indeed the trace is
even by reduction at two in the latter case. For
a nonreal pair take equal rational values and
$R=6$, otherwise $R=8$. Bound the means by
\eqref{eq:twoextraJ}, checking the linear and
squared sums there, hence recovering $y^2$.
Use \eqref{eq:twoextraop} first at $n>32$, which
fails in every case, then test $1\le n\le32$
directly with \eqref{eq:twoextraW} and the actual
valuations.

Here is the \rankfile{checks/twoextra.py}{output}, always $l=8,Y=2,v=1,h=2$
and $n_i=0$:
\[
\begin{array}{c|rr|c|c}
 d&n&H&J&(f_i)\\\hline
 5&6&10&2&(10,40,40)\\
 8&2&16&2,4,6&(16,16,16)
\end{array}
\]
In the first row the rational ten needs just one
further local factor at two by Proposition~\ref{li:conductor}.
Its partner must be totally ramified with codegree
generating the different times the maximal ideal.
The dimension field is inert, and the two forties
are rational or a quadratic pair, all with codegree
of valuation three. A quadratic ramified partner
would have different exponent $2\cdot3-1=5$,
impossible. In the second row put $u_i=8S_{L,\lambda_i}$.
These are even integers by the principal congruence,
with sum zero by $Sm=m$. But the squared length
of the restriction of $L$ would be
\[
 \sum_{Z\subset m} f_Z |S_{ZL}|^2
   =192/64+1+1/2+\tfrac14\sum u_i^2 ,
\]
a half-integer.

\emph{A supplementary moving pair.}
Use $F=b_0P_i,F',f$ as above, with indices $i<n$.
Use $f\mid2G$, the squareclass $B_n B_i l f$ square,
and \eqref{eq:twochargeend}. Write $n_f,n_*,n_*$
for the three entries. Here
$2v^2+n_f^2+2n_*^2<4$ in every case of
\eqref{eq:twochargeend} with two equal entries,
so we impose no equation \eqref{eq:twoexact}.
Put $y=\chi_f(\nu)$,
$z=1/4-1/H-1/f$ and $U=r-y/f$. Exclude
$v_2(f)=1$ at odd $d$ by the same partner argument
as for ten. Use
\[
 \Tr_K(\chi_F(\nu)^2/F)=3-J^2/H-y^2/f,\qquad
  Q^2+2(Y/l)^2+2r^2+2(y/f)^2+U^2\le1 .
\]
This bounds $y$ and fixes the variance on the
second pair. Test \eqref{eq:twoextraW} and
\eqref{eq:twoextraop}. For $i>32$ we may weaken
the two lower bounds by using $.001$ as the error
in each. For $i\le32$ require
\[
 G_0=\operatorname{lcm}(l,H,f,b_0B_i/\gcd(B_i,B_n))
                \mid k,\qquad b_0 n_*/4\in\Z .
\]
The first is divisibility into $D$ on the primitive
rays, using $P_iP_i'=B_i$. Thus $G_0s$ is integral
and the first cost of the vacuum pair is at least
$s^2-4/(B_nG_0^2)$. When $n\le32$ impose also
\[
 s(T_n-2)+z(T_i-2),\qquad z(T_i-2)(T_n-T_i)\in\Z
\]
from the second and third unit coefficients of the
translated vacuum restriction by the trace recurrence.
The remaining $(l,H,Y,J,f)$, all at five, are
\[
\begin{array}{c|l}
 i>32 &(8,18,2,6,8),\ (16,13680,10,-186,16),\\
      &(20,36,8,8,5),\ (20,100,8,16,5)\\
 i\le32 &(8,18,2,6,8),\ (20,36,8,8,5),\\
      &(20,36,8,8,9),\ (20,100,8,16,5).
\end{array}
\]

Adjoin the rational $f$-coordinate to
\eqref{eq:twoforms}. On it the two columns are
\[
 (2/f,n_f/4,-n_f/4,x,h_0/f)^t,\qquad
 (2y/f,-b/2,b/2,z_0,t_0/f)^t .
\]
Indeed the two equal entries of the $2V_B$ row
on the moving pair are integers. The sum on $m$
and the remaining norm at most one force both
zero, giving the displayed entry on $f$.
Take $x,z_0$ in multiples of $1/\gcd(l,f)$
and $h_0,t_0$ integral. Use absolute bounds one
on entries, $h_0/f\ge-1/2$, the parity rule
for each even rational row, equality of $S,V$
at the rational positions of the odd row by
Proposition~\ref{li:rotation} and $lx\equiv n_f\bmod2$.
For the $L,f$ rows recover the entries on $X$
from $q_0$ and the common entry on the moving pair
from $m$. Require integrality after multiplying
by the respective row codegree, including evenness
for the rotation entries in an even row. Use
also $H S_{XZ}, H V_{XZ}$ integral for $Z=L,f$.
For the second assertion insert $Z$ times the
trivial-crossing lift of $g$ in the relative center.
The pointed double has second rotation equal to
the identity, and the rational relative row of
$X$ has full codegree $2H$, so the parity rule
gives the result. Finally use the first moment
and row norm on $L$ and the four forms on five
coordinates. No case survives. This proves
Theorem~\ref{thm:twoextra}.%

\subsection{The two labels at minus one}
\label{sec:tworows}
Continue in the remaining case of
Theorem~\ref{thm:twoextra}. Use separate letters for
the two sums of shared and extra labels. Thus
\[
 m=M+B+B'+C,\quad w^+=C+X+Y,\quad w^-=Z+Z',
 \qquad C=\lambda_1+\cdots+\lambda_4.
\]
Let $N=8$ for $P^*=P$ and $N=6$ for $P^*=gP$.
Use the relative center at $\langle g\rangle$ as in
\eqref{eq:twoznorm}, with the lifts $\widetilde g,z$.
Its ring is commutative, since both induction sums
are multiplicity-free. On $z=-1$ write the normalized
codegree at $A$ as $G_A=D/\dim A$, so the full
codegree is $2G_A$. In particular put $h=G_X,H=G_Y$.
We have
\begin{equation}\label{eq:tworowmass}
  1/h+1/H=s,\qquad \sum1/f_i=1/2-s,\qquad
                  f_i=f_{\lambda_i}.
\end{equation}

Let $Q=\Tr_K(d(\nu)/D)$ as before. The argument
of \eqref{eq:twosignQ} in the positive category
gives $s>.045$ and
\[
                  1-Q\le\sqrt{(12-N)s(1-2s)} .
\]
There is a useful additional bound. The unit
vector $v=(M+X+Y)/2$ has $S,V$ expectations
$2s,2Q-1$, respectively. Indeed
\begin{equation}\label{eq:tworowq}
 M+2Z_0-X-Y=m-(w^+-Z_0)
\end{equation}
is fixed by both, and $VZ_0=Z_0$. All four
positions taken together are diagonal invariant.
Thus $I+V-2S\succeq0$ gives $Q\ge2s$. Combining
these two inequalities,
\begin{equation}\label{eq:twoQlow}
 Q\ge\begin{cases}1/3&N=8,\\1/4&N=6.\end{cases}
\end{equation}

\begin{theorem}\label{thm:twominus}
Both $G_Z,G_{Z'}$ equal four. The two labels are
self-dual at $N=8$ and dual to one another at $N=6$.
In either case $X,Y$ are self-dual.
\end{theorem}

\begin{proof}
On $z=\widetilde g=-1$ there are just the projected
basis elements $1,\widetilde P$ since the four
fixed points have trivial commutator. Write $t$
for the value of $\widetilde P$. In the nonreal
case $t=\pm i$ and in the real case
\[
      t^2=1+c_0t,\qquad G_Z,G_{Z'}=2(1+t^2).
\]
Indeed the basis is orthonormal for unit coefficient
on the projected basis, and duality sends
$\widetilde P$ to itself or its negative. The integer
$c_0$ is even by forgetting crossings and reducing
the original difference modulo two. We suppose
$c_0\ge0$. By the indicator sum used in
\eqref{eq:twoznorm}, if $N=8$ the two labels
must be real. If $N=6$ and they are nonreal this
same sum forces self-duality at $X,Y$, as it also
does for $N=8$.

\paragraph{A signed twist projection.}
Suppose $c_0>0$. The field $K$ contains
$\sqrt{c_0^2+4}$ by the two codegrees. Let
$x=(1-P')/\sqrt2$ be the vacuum difference,
where $P'$ denotes the conjugate vacuum label.
Then
\begin{equation}\label{eq:twozmprojection}
 \frac{c_0^2}{4(c_0^2+4)}
       \le\|\operatorname{pr}_{T=-1}Sx\|^2\le1/d .
\end{equation}
The first term counts the $Z,Z'$ entries. For
the second, in the unipotent average in Lemma~\ref{li:projection}, weight the term of
parameter $a$ by $(-1)^a$. This is constant on
unit orbits, so again only $d\mid a$ contributes.
It follows that $d=8$, $c_0=2$, with equality
throughout. Indeed a multiple of four for $c_0$
would require $d\le5$, with equality possible
only at $c_0=4$. At that endpoint the field
\emph{is} of discriminant five. But the projection
at twist one has the same upper bound, with
the same terms $d\mid a$ and without the sign.
For equality at minus one the matrix coefficient
of every lower unipotent of parameter $a$ divisible
by $d$ must be $(-1)^a$. This gives zero projection
at one, contrary to the vacuum entry. When $c_0$
is two modulo four the conductor is divisible by
eight, giving the assertion.

In the equality case the vector $x$ is fixed by
the lower unipotents of parameter divisible by
eight. Moreover
\begin{equation}\label{eq:twoyv}
 \langle x,Vx\rangle=0,\qquad
     \langle\operatorname{pr}_{T=-1}Sx,Vx\rangle=0 .
\end{equation}
For the first identity $V$ acts as the lower
unipotent of parameter $-2$ on $x$. Write
$U,L$ for the upper and lower unipotents and
$F(t)=\langle x,L(t)x\rangle$. For $h=1+bt$ a unit,
\[
 U(b)L(t)=L(t/h)\operatorname{diag}(h,h^{-1})U(b/h).
\]
Since $x$ is fixed by $U$ and transforms by the
quadratic character $\eta$ of conductor eight under
the diagonal, $F(t)=\eta(h)F(t/h)$. At $t=-2$ take
$b=-2$ at two and zero at the odd primes. Then
$h=5$ at two and $h=1$ elsewhere. Thus
$t/h\equiv t\bmod8$ and $\eta(h)=-1$, so $F(t)=0$. For the second identity
average $(-1)^a\langle x,S^{-1}T^aST^2Sx\rangle$.
At two the matrix in the coefficient has lower
left entry $1-2a$, a unit. Upper unipotents on
both sides reduce it to $S$ times the diagonal
of that entry. Thus with the odd components fixed,
the dependence on the dyadic parameter is precisely
the character of conductor eight at $1-2a$.
Translation by two in this parameter cancels the
weighted average.

\paragraph{The non-self-dual free pair.}
If $N=6$ but $Z,Z'$ are real, then
$\widetilde P^*=z\widetilde g\widetilde P$.
Insert the lift of $g$ with negative crossing in
the reversed double, with unit in the first
factor. Its twist is $-1$ and it forgets to
$z\widetilde g$. Its second class on the relative
ring has coefficients $\pm i$ precisely on the
four lifts above $P,gP$, since the square of
rotation is minus one on the corresponding
one-dimensional spaces. The class has support
in the character summand $z=\widetilde g=-1$,
by the identity second rotation of the pointed
double. Thus the four contributions at $Z$ agree,
and
\[
          V_{1Z}=-V_{1Z'}=\pm 2it/G_Z
                            =\pm i/\sqrt{c_0^2+4}
\]
with $t$ the root at $Z$. On translating the
vacuum divide out $i$ before conjugation, by
the same rotation formula. If $c_0=0$ these
entries alone exhaust the norm on $VM/\sqrt2$,
impossible by its pairing with $m$. At $c_0=2$
they give a nonzero entry of $Vx$ on
$(Z-Z')/\sqrt2$, contrary to \eqref{eq:twoyv} by
equality in \eqref{eq:twozmprojection}.

\paragraph{The self-dual free pair.}
There remains $c_0=2$ at $N=8$. By the first
identity of \eqref{eq:twoyv}, $d(\nu)=DQ/2$.
Thus $D Q^2\le32$ by Parseval and $D\le288$ by
\eqref{eq:twoQlow}. Also $4S_{B,Z}=4S_{B,Z'}=-1$.
Indeed the entries are rational, hence equal
by translation, and their sum is $-2$ by
$Sw^-$, or use the two conjugate restrictions
and $SZ_0$. Thus $\dim Z$ is a dyadic unit by
the principal reduction and $v_2(D)=v_2(G_Z)=5/2$.
Consequently $n$ is odd at $u=3+2\sqrt2$. Now
$D=(1+u^n)/s>2(1+u^n)$ forces $n=1$.
All $f_i$ are then static by generation.
Each divides $T_1-2=4$ by the restriction
pairing in the preceding calculation. This
contradicts \eqref{eq:tworowmass}.
\end{proof}

\subsection{The two scalar rows}\label{sec:twoscalars}

Write $\psi_X,\psi_Y$ for the two relative rows.
Let $D_0$ be the absolute discriminant of their
two-dimensional rational algebra, using $1$ if
both are rational. In particular $D_0=d$ when
$h,H$ are unequal conjugates.

\begin{lemma}\label{lem:twoscalars}
In the relative basis over $1,g,P,gP,X_i$,
each of the two rows has the form
\[
                (1,1,p_0,p_0,2q_1,2q_2,2q_3,2q_4)
\]
with algebraic integers in its character field.
Writing bars over the parameters of the other
row for the moment, we have
\[
      h=2+2p_0^2+4\sum q_i^2,\qquad
         1+p_0\bar p_0+2\sum q_i\bar q_i=0 .
\]
The two fields together with their codegrees satisfy
\begin{equation}\label{eq:twoRdet}
                         hH\sim d B_n D_0
\end{equation}
in rational squareclasses. In particular if $h,H$
are distinct integers then both are multiples of
four and $hH\sim d B_n$.
\end{lemma}

\begin{proof}
Let $\cD$ be the category of bimodules over
$A=1+g$. Its unit induction in the common center
is $m-Z_0+w^+=M+2C+X+Y$ by the same invariants
as in Section~\ref{sec:onepair}. In particular
$X,Y$ are scalar labels there. The functor from
the relative center to $\cD$ takes a lift $U$ to
$U\otimes A$ with left action through the crossing.
It is tensor by cancelling the middle free module
over $A$. On this functor either of the two scalar
characters restricts to the corresponding relative
character. Indeed on the restriction of $(J,1)$
from the modular product the image is precisely
the restriction of $J$ to the dual. The two
evaluations at $X$ are $hS_{XJ}$, from the
pointed-double factor $1/2$ and the full relative
codegree $2h$. Indeed if the character after composition
has label with first factor $U$, comparison gives
$G_U S_{U,J}=hS_{X,J}$ for every $J$. Unitarity
distinguishes the first factor, and only the negative
$z$-sector contains $X$.

At a fixed simple the four bimodules have the
four choices of left and right sign. The free
image just described is the sum of two, differing
by simultaneous change of signs. Indeed the two
right splittings induce the left action by the
same crossing. Conjugation by the sign line
interchanges these summands, so a scalar character
takes the same integral value on both. This proves
the divisibility by two. The length and orthogonality
are now immediate by Theorem~\ref{thm:twominus}.

For the determinant, take the two summands at
$\widetilde g=1$, with $z=1,-1$, on the rational
relative ring. Each has the same six-column
weights $2,2,1,1,1,1$. The character tables have
the same four Galois labels $\lambda_i$ by the
pointed-double description, and the remaining
pairs have discriminants $d,D_0$. The ratio of
the products of the row lengths squared therefore
has squareclass $dD_0$ by the trace determinant.
Equivalently take absolute squared determinants
of the two tables, whose Galois signs differ
only by the signs of the two pair permutations.
Use $N_K(D)=k^2B_n$ to obtain \eqref{eq:twoRdet}.
If the extra codegrees are distinct and rational
so are the two rows, and orthogonality forces
both $p_0$ entries odd.
\end{proof}

\begin{lemma}\label{lem:twopairnorm}
Let $J=-hV_{1X}$, $J'=-HV_{1Y}$ and use $R$ for
the number of self-duals downstairs. Set
$L=J^2/h+{J'}^2/H$. Then $J/h+J'/H=1-Q$ and
\[
  \Tr_K(d(\nu)^2/D)=2N-12+L,\quad
  \sum_i f_i |V_{1,\lambda_i}|^2=R+12-2N-L .
\]
Both $J,J'$ are even algebraic integers and lie in
the intersection of the field of the extra pair
with $K$. If both extra rows are rational then
\[
 \begin{cases}
       J^2\le4(h-4)&N=8,\\
       J\equiv h/2\bmod4&N=6
 \end{cases}
\]
and likewise at $H$. At $N=6$ we always have
$v_2(h)=v_2(H)=v_2(D)$.
\end{lemma}
\begin{proof}
Use again the insertion above $\widetilde g$ of
positive crossing. The four fixed points all have
commuting actions. On $z=-1,\widetilde g=1$ there
are six projected basis elements. On the first
two, over $1,P$, duality is the identity by
Theorem~\ref{thm:twominus}. Indeed on the negative
summand the sign of duality at $P$ is the same as
downstairs on the negative summand, so the lift
of $P$ is self-dual at $N=8$ and dual to
$\widetilde g\widetilde P$ at $N=6$. The $N-R$
nonreal shared rows account for the full loss
of trace from the $N-R$ non-self-dual fixed points.
Thus every self-dual fixed point has self-dual
lifts.

The inserted class has two opposite signs on
the lifts of each such fixed point, and also on
each free nonline at $N=6$. Its normalized squared
norm is $R+12-2N$. Its normalized evaluations are
the $f_i V_{1,\lambda_i}$ and $-J,-J'$. Subtract
from Parseval for $\nu$, using vanishing on $B,B'$.
The sum identity follows by pairing with
$w^+-Z_0$. By Lemma~\ref{lem:twoscalars} the
number $-J$ is a signed sum of the $2q_i$ over
self-dual fixed positions and also of $2p_0$ at
$N=6$. This proves evenness and the bounds by
length and reduction modulo four. For the field
assertion use the inserted formula in the relative
ring and the ordinary formula with $X$ inserted
on the vacuum row. Finally at $N=6$ the two
self-dual $X,Y$ have equal multiplicities of
$P,gP$ in restriction. Thus their entries on
$4S_B$ are $-1$. Use the principal reduction.
\end{proof}

In particular put $s_X=s$, $r=1-Q$ and
$w_X=sL-r^2$. The indicator variance of the
dimension pair is
\begin{equation}\label{eq:twoRvar}
          w_D=(2N-12)s+1-2Q+w_X .
\end{equation}
For distinct rational $h,H$, $w_X=(J-J')^2/(hH)$.
This also holds in the conjugate case. When $h,H$
are conjugate and unequal, apply \eqref{eq:twoextraop}
also on $(X-Y)/\sqrt2$, with $z=s,U=-r,W=w_X$.
This vector has the required diagonal character
by the Galois action on the two scalar labels.%

\subsection{Comparison modulo two}\label{sec:tworanges}

We give the remaining calculations in three stages.
The first bounds the extra rows, independently of the
four shared rows. The second treats a rational list
of four shared codegrees by a character table on six
columns. The third uses the moving pairs directly.

Write $P'$ for the conjugate vacuum label as before,
$F$ for ordinary restriction, and $F_-$ for restriction
of $(A,1)$ to the relative center followed by projection
to $z=-1$. Choose a lift of each simple for the projected
basis. Give both bases the orthonormal metric.

\begin{lemma}\label{lem:twoparity}
For any central simple $A$ the number
\[
 d(\nu) S_{1A}+d'(\nu) S_{P'A}
                      +J S_{XA}+J' S_{YA}
\]
is an integer, odd precisely when $\dim A$ is a
dyadic unit. Also
\begin{equation}\label{eq:twoPeven}
 (u^n-1)S_{1A}+(u^{-n}-1)S_{P'A}
           -(h/H-1)S_{XA}-(H/h-1)S_{YA}\in2\Z
\end{equation}
where in the last two terms replace both ratios by
one when $h,H$ are rational.
\end{lemma}

\begin{proof}
The coefficients of $F(A)$ and $F_-(A)$ agree
modulo two, being the sum and difference of the
two lift coefficients. At a relative character of
label $W$ the latter element has evaluation
$G_W S_{WA}$ by the pointed double. Compare
pairing $F(A)$ against $\nu$ with pairing $F_-(A)$
against the inserted class in the proof of
Lemma~\ref{lem:twopairnorm}. On each shared character
the contributions are identical by Parseval. The
negative positions contribute zero. The difference
is precisely the stated number. On the other hand
the two classes agree modulo two at the four fixed
points and are complementary on the two free pairs.
This gives the parity, since the fixed dimensions
are even and $d_P$ reduces to one.

Next compare pairing against $F(P')-1$ and
$F_-(P')-1$. Again the shared positions cancel.
The evaluation at $W$ before subtracting the unit
is $G_W/\sigma(G_W)$, where $\sigma$ is the
conjugation of $K$, by translation in the vacuum
column. This gives \eqref{eq:twoPeven}.
\end{proof}

In particular if $h,H$ are rational then
$2G_A\mid T_n-2$ for every rational $G_A$.
If all four $f_i$ are rational as well, then
$F_-(P')=1$ and $F(P')\equiv1\bmod2$ coefficientwise.

\paragraph{Bounds common to the two calculations.}
Use the notation of \eqref{eq:twoextraW} and put
\[
 B_* =12-N,\qquad r=1-Q,\qquad
 a=1/2-s,\quad R_*=B_*-L,\quad
 A_D=2N-12+L.
\]
Here $R_*$ bounds the shared indicator norm, with
one to subtract for each nonreal shared character.
In particular
\begin{gather}
 2s\le Q\le\min(1,2s+\sqrt{(N-2)s(1-2s)}),\qquad
                 r^2\le a R_*,\qquad Q^2\le s A_D .
 \label{eq:twoRbounds}
\end{gather}
For the first upper bound use the projection of
the unit to the dimension pair as in
Theorem~\ref{thm:twozero}. In particular
$Q+2s\ge1/2$ by minimizing
$1+2s-\sqrt{6s(1-2s)}$.
Thus $d<587$ by $d s^2\rho_1\le1$, $s>.045$
and $T_1\ge\sqrt{d+4}$. At $d>17$ we have
$T_n\le20000$. Indeed otherwise $D>40000$ and
\eqref{eq:twoextraheight} excludes odd $d\ge21$
with $a_0=0$, even $d\ge24$ with $a_0=2$.
There is no fundamental discriminant strictly
between seventeen and twenty-one.

Both $h,H$ are even algebraic integers by
$S_{Z_0,X}=S_{Z_0,Y}=-1/2$. Also
\[
     v_2(h)=v_2(D)\quad\Longleftrightarrow\quad
                   v_2(H)=v_2(D).
\]
Indeed the two entries $4S_{B,X},4S_{B,Y}$ are
integers of sum $-2$. To see the sum use
\eqref{eq:tworowq} at $B$, with
$S_{B,Z_0}=1/2$. For integrality use restriction,
recalling that $X,Y$ are self-dual. Now apply the
principal congruence. At $d=5,8$ we can read off
$2v_2(D)=2-2v_2(s)+[2\mid B_n]$ from $v_2(C_n)=1$,
as before.

On the shared rows the two equations
$S(m-w^++Z_0)=V(m-w^++Z_0)=m-w^++Z_0$ give
\begin{equation}\label{eq:twoRshares}
 S_{X+Y,\lambda}=\Tr_K(1/f_\lambda),\qquad
 V_{X+Y,\lambda}=\Tr_K(\chi_\lambda(\nu)/f_\lambda).
\end{equation}
In the second identity $VZ_0=Z_0$ is used. As
before the evaluation lies in $K$ by inserting
$\lambda$ in the vacuum formula. In particular
this remains true on a larger orbit above a repeated
codegree. A rational $f_\lambda$ divides $2G$, where
$G=\operatorname{lcm}(h,H)$ in the rational case
and $G=g B_b$ when $h=gP_b$. Indeed $G/h,G/H$
are integral.

\subsection{Bounding the two extra codegrees}

\begin{lemma}\label{lem:twoRrange}
Order rational codegrees as $h\le H$, conjugate
irrational ones as $h>H$. In the first case
$h\le44$ and $H<10000$. In the second case
$h=gP_b$ with $1\le b\le n$, $T_b\le20000$,
$g=C_b/s$ even and $B_b=B_n$.
\end{lemma}

\begin{proof}
Consider first the moving case. The inequality
$h\le D$ and the common mass give $b\le n$.
The squareclass follows from \eqref{eq:twoRdet}.
At $d=5$ also $3\mid b$. In fact $F_-(P')$
evaluates to one modulo two on the two rows by
Lemma~\ref{lem:twoscalars}, since $F(P')$ contains
one unit, no $g$, and equally many $P,gP$ by its
evaluations on $Z_0$. Hence $u^b\equiv1\bmod2$.

Compare the $V$ coordinates in \eqref{eq:twoextraop}
on the vacuum pair and the extra pair. Their means
are $Q,-r$. Passing from a difference to a sum costs
at most twice the contribution at the larger codegree.
Since $D\ge h>T_b/s$, we obtain
\[
 1\le C\sqrt{2/d}
          +2(\sqrt8+\sqrt6)\sqrt{s/T_b}
\]
with $C=1$ at odd $d$ and two otherwise.
This gives $T_b<1800$ except at eight. At eight
average the two estimates for $V\pm2S$ to replace
the first term by $\sqrt{1-16s^2\rho_b}$.
Consequently
\[
 T_b\rho_b^2\le(\sqrt8+\sqrt6)^2/(16s^3)<19110
\]
and $T_b\le20000$.

\paragraph{Rational denominators.}
The bound on $h$ follows from $s>.045$.
Suppose $H\ge10000$. We have $4\mid h,H$ by
Lemma~\ref{lem:twoscalars}, and $h\le20$. Put $j=J$.
The following small check is included in
\rankfile{checks/tworanges.py}{\texttt{tworanges.py}}. Use even $j$ in
Lemma~\ref{lem:twopairnorm}, \eqref{eq:twoRbounds}
and \eqref{eq:twoextraheight}, with
\[
 0<s-1/h\le10^{-4},\quad
 |Q-1+j/h|\le\sqrt{(B_*-j^2/h)/10000},
 \qquad D\ge sH^2/2 .
\]
For the last inequality use $H\mid k$. In the
height test allow $.0042$ above $C/\sqrt d$
and use $d=5,8,12,13,17$ and the weaker even
bound at twenty for larger even discriminants.
This leaves
\[
 d=8,\qquad
 \begin{cases}
   B_*=6,\quad h=12,16,20,\quad j=h/2,\\
   B_*=4,\quad h=20,\quad j=8 .
 \end{cases}
\]
In the first line $v_2(h)=v_2(H)=v_2(D)$ so $n$
is even and $hH\sim8$, impossible.

In the second line we have
\[
 .4499\le a<.45,\qquad |r-.4|<.009,\qquad
 R_*\le .8,\qquad R_*-r^2/a<.461 .
\]
In particular the four shared characters are real.
The remaining length available for $2S+V$ on moving
differences after the vacuum cost is less than $.1697$.
Indeed the vacuum coordinate has absolute value at
least $2s+Q-4/D-2\sqrt{8/D}>.6872$.

There is no shared codegree three by inertness
and Theorem~\ref{li:three}.
Nor is there a four. Such a character would be
rational by the mass, supported off the lines
on two fixed positions with entries $1,-1$ by
orthogonality. The rank-one projection on the
module differences in Section~\ref{sec:onepair}
excludes this. These exclusions hold also in the
bounded calculation, the exclusion of three being
used when $d\equiv2\bmod3$. For four static codegrees
split $9/20$ into five unit fractions of denominators
at least five. Test the largest denominator for
divisibility by four and squareclass five or ten
by \eqref{eq:twoRdet}. The maximum is $8820$.
The fourth denominator never exceeds $840$, even
without a squareclass test, so $H$ cannot be earlier
in the ordered list.

\paragraph{The moving differences.}
For a moving pair of mass $z$, mean $U$ and
variance $W$ among the shared characters,
\eqref{eq:twoextraop} gives
\[
             2z+U\le E/\sqrt{\rho_i}
                          +2\sqrt{W/(T_i-2)}
\]
where $E$ is the absolute cost coordinate. Count a
repeated pair twice. Indeed the sum of the two
differences is the required diagonal character vector
and its squared cost after normalization is twice
the displayed single-pair cost squared.
For two pairs we would have
$2a+r\le2\cdot.1697+\sqrt{aR_*-r^2}$ by
Cauchy--Schwarz and $T_i\ge6$, impossible.

For just one pair, put $p=1/f+1/l=a-z$ for the
remaining two rational codegrees $f\le l$. Then
\[
 W\le z(R_*-r^2/a)-a(U-zr/a)^2/p,
\]
by the mean on the remaining two. Thus
\begin{equation}\label{eq:twoRtriangle}
 (2+r/a)z\le .1697/\sqrt{\rho_i}
       +\sqrt{z(R_*-r^2/a)(4/(T_i-2)+p/a)} .
\end{equation}
It follows that $p>.22$, by dividing by $z$
and substituting $z\ge.2299$ otherwise. Thus
$f\le9,l<50$. At $i=1$ none of these $z$ can
equal $2/b_0$ with $b_0$ integral, by testing
$.4499-p\le 2/b_0<.45-p$.

At $i\ge2$ we have $T_i\ge34$ so the same bound
gives $p>1/4$. A single five needs a partner at
five by Proposition~\ref{li:conductor}. The two moving fields
are inert, so the partner must be $l<20$. This
would require two rational rows equal in residue,
impossible since the entries have absolute values
at most one and four respectively, with the latter
strictly below four for $l=10,15$. Two rational
fives are excluded in the same way. A quadratic
pair of fives must have discriminant five by its
row difference, impossible by the character determinant
since $B_nB_i$ has squareclass one or two.

Thus $6\le f\le l<12$. Both evaluations $x,y$ of
$\nu$ are integral. A nonrational evaluation would
require a pair over $K$ at $f=l\ge8$ by the row
difference. Use one at odd codegree and even values
at even codegree. Test
\[
 U=r-x/f-y/l,\qquad
 0\le W\le z(.8-x^2/f-y^2/l)-U^2,\qquad
                  2z+U\le .18+.354\sqrt W
\]
with the preceding intervals for $a,r$. No case
survives.
\end{proof}

\paragraph{The bounded calculation.}
Here are details for \rankfile{checks/tworanges.py}{\texttt{tworanges.py}}.
Find $T_1$ from $T_1^2-d x^2=4$ up to $20000$
and apply $d s^2\rho_1\le1$ first with $s=.045$.
At $d\le17$ this range includes the first solution.
Use $M_0=B_n$ equal to one or $B_1$.
Apply \eqref{eq:twoRbounds} and
\[
   w_D=s A_D-Q^2,\quad d M_0 w_D\text{ square}.
\]

For rational $h,H$, take the distinct pairs by
\eqref{eq:twoRdet} with $D_0=1$ and $4\mid h,H$.
For $h=H$ take $D_0$ the discriminant determined
by squareclass $dM_0$, with one for a square.
Require $D_0\mid 2h$ and $D_0\le h$ by the squared
length of the difference of the two rows. Indeed
after division by $\sqrt{D_0}$ its length squared
is at least two. Use the evaluations in
Lemma~\ref{lem:twopairnorm}. When $D_0>1$ take
$j\pm l\sqrt{D_0}$, $j\equiv lD_0\bmod2$, $l=0$
unless $D_0=d$. Bound their absolute values by
$\sqrt{B_*h}$ by the norm. Projecting $VM/\sqrt2$
on $M,X,Y,C$ gives
\[
 Q^2+2(j_1^2/h^2+j_2^2/H^2)+r^2/2\le1
\]
with $j_1,j_2=J,J'$ for rational rows and both
equal to $j$ for conjugate rows of equal codegree.
Use $G_*=\operatorname{lcm}(4,h,H)\mid k$ in
\[
 \rho_n s^2\ge s^2-4/(M_0G_*^2),\qquad
 1/D\le\min\{2/(sM_0G_*^2),s/T_1\}
\]
and \eqref{eq:twoextraheight}.

For moving $h=gP_b$ put $L_b^2=M_0(T_b-2)/d$
and write $A=gr$, $J-J'=l\sqrt d$. Then
\[
  \Tr_K J=\frac{2A+d L_b l/M_0}{C_b},\qquad
  sL=r^2+\frac{d l^2}{g^2 M_0}.
\]
Here $A,l$ are even integers since $J\in2\mathcal O_K$
and $P_b'/M_0$ lies in the inverse different.
Require $\Tr_K J\equiv d l\bmod4$,
$d\mid g^2 M_0,g M_0 C_b$ by squared lengths of the
exterior product and difference of the two rows.
Take $2C_b<g<C_b/.045$. Bound $A$ by
\eqref{eq:twoRbounds} and $|l|\le\sqrt{B_*g C_b M_0/d}$.
Use \eqref{eq:twoextraop} on $X-Y$, with the minus
sign in the evaluation $-J$. One may also bound
$Q+a_0s$ by
\[
 (C/\sqrt d+2\sqrt{8s/(T_b+2)})/\sqrt{\rho_b}
\]
from the vacuum term of \eqref{eq:twoextraop}.

Finally test the vacuum pair as in
\eqref{eq:twoextraW}--\eqref{eq:twoextraheight}
and the dyadic conditions above. Use the sum of
costs with the extra pair whenever it moves. In the
rational case require $2G_*\mid T_n-2$ by
\eqref{eq:twoPeven}. The test at $n>32$ keeps
only the cost lower bounds and those valuation
conditions independent of $n$ at the given $M_0$.
Each count includes a record of extra data once
if at least one vacuum possibility passes the test.
\[
\begin{array}{l|rr}
  &\text{total}&\text{admitting the test at }n>32\\\hline
 h,H\in\Z&1138&1120\\
 h,H\notin\Z&228&24
\end{array}
\]

\subsection{Four static shared codegrees}\label{sec:twostatic}

\begin{proposition}\label{prop:twostatic}
At least one of the four shared codegrees is irrational.
\end{proposition}
\begin{proof}
Suppose all four are rational. We give the details
of the small character table calculation, implemented
in \rankfile{checks/twostatic.py}{\texttt{twostatic.py}}. In the last step one needs
some fusion coefficients but no associator search.

\paragraph{The mass and the indicator.}
Split $1/2-s$ into four unit fractions with denominators
$f_i\mid 2G$, with three and four treated as above.
Take $L_0$ the least common multiple of $4,f_1,\ldots,f_4$
and also $h,H$ when rational, and $K_0$ its least common
multiple with $g$ in the moving case, else $K_0=L_0$.
Require
\[
             L_0\mid T_n-2,\qquad K_0\mid k .
\]
Indeed $F(P')-1$ now has evaluations only on dimension.
Its pairing with $F(A)$ is $(T_n-2)/G_A$ at the
indicated rational positions. As in
Section~\ref{sec:twoextra} take $A_*=K_0s\in\Z$,
$\gcd(A_*,L_0)\mid4$, dividing two if $8\mid L_0$.
Test the trace recurrence for $L_0\mid T_n-2$,
$B_n A_*^2\mid T_n+2$ and the specified $B_n$.
For the unbounded-index test stop on return of
the initial residues and parity, retaining a case
without decision if $200000$ steps are exceeded.

The evaluations $a_i=\chi_i(\nu)$ satisfy
\[
 \sum a_i/f_i=r,\qquad
       \sum a_i^2/f_i=R_*-\#\{\text{nonreal shared rows}\}.
\]
As before allow single integers or pairs
$x\pm y\sqrt d/2$ at equal denominators. Use the
odd codegree rule and evenness for single rational
evaluations at even codegree. For a nonreal orbit
of length four the evaluations, being real, repeat
on complex conjugate positions. In the test this is
covered by allowing the loss of two twice with
equal codegrees. The square sum bounds all variables.
If the four denominators are distinct, require
$d B_n\prod f_i$ square by the character determinant.

There are $47$ quadruples, or $120$ with the extra
data retained. Only $8,10,12,16,20$ occur at least
three times in any of them. An abelian cubic field
is impossible at each such codegree $f$. The
conductor is supported on primes one modulo three
and possibly a factor nine, and its square must
divide $f^3$ by Proposition~\ref{li:conductor}. A quartet
requires $f=12,d=12,B_n=1$. A biquadratic field
has square discriminant, contrary to the determinant
since $d B_n\sim3$. A cyclic quartic field unramified
away from two and three must have a character of
order four at two, of conductor sixteen there.
Its discriminant has dyadic valuation eleven,
incompatible with divisibility by $12^4$.

\paragraph{Four rows on six columns.}
Use the six positions $1,P,X_1,\ldots,X_4$ of weights
$2,2,1,1,1,1$. Allow rational rows and quadratic
pairs of signed discriminant $\delta$ at equal $f$.
Require the product of the $|\delta|$ to have
squareclass $d B_n\prod f_i$, since the absolute
discriminant of the negative part has trivial
squareclass. For a pair $(a\pm b\sqrt\delta)/2$
take orthogonal integral vectors with
\[
   \|a\|^2=2f,\quad \|b\|^2=2f/|\delta|\ge2,
   \quad a_0=2,\quad b_0=0,\quad a\equiv\delta b\bmod2 .
\]
For negative $\delta$, $b$ is antisymmetric on dual
pairs, so $|\delta|\mid f$, and $f/|\delta|$ is
square if there is only one such pair. For a rational
row take squared length $f$, first entry one. If
$t>0$ of its four fixed entries are odd, require
an odd divisor $b$ of $f$ with $f/b\ge t$ and
$f/b\equiv t\bmod4$, by the module differences in
Section~\ref{sec:onepair}. Every trace or rational
row has a negative entry by Perron orthogonality.
If supported off the lines at just one position,
that entry divides the first by the same orthogonality
and evenness of the fixed dimensions. For support
at $P$ also require $d_P>1$.

Enumerate these integral spheres by successive
orthogonality. Solve the previous linear equations,
range each free entry of weight $m$ over the integers
of square at most the remaining length divided by
$m$, and solve the last quadratic exactly. Sort the
four fixed columns lexicographically. Require a
duality realizing conjugation with the stated number
of pairs.

\paragraph{The height.}
We recall the dimension plane calculation of
\cite[\S\S12--14]{R7}. Write $v$ for the primitive
nonnegative normal to the four rows off the two
lines, with zero inserted on the lines, and
$N_0=\|v\|^2$. The normal is unique since no
combination of the four rows can be supported on
the lines. Its sign and nonnegativity follow from
$F(P')-1=jv$, $j>0$, by restriction and orthogonality.
Set
\[
 H_0=1,\qquad H_l=-\sum_i\frac{\chi_i(l)}{sf_i}
       \quad(l\ne0),\qquad
 \Delta=N_0/s,\qquad L_1=\operatorname{lcm}(4,f_i:1\le i\le4).
\]
Here $H_l$ denotes a coordinate, independently
of the extra codegree $H$. Then
\[
 d_l=H_l+\alpha v_l,\quad
 \Tr\alpha=j/s,\quad N_K(\alpha)=-1/(sN_0),\quad
                   \Delta j^2=T_n-2 .
\]
Indeed $sH$ is the projection of the unit onto
the two dimension rows in the full eight columns.
Pair with $v$ and use the orthogonality of the
dimension rows. Require
\[
 \Delta\in\Z,\quad\Delta\mid L_1^2,\quad
 \Delta\mid16\prod f_i,\quad\Delta\sim dB_n,\qquad
 L_1(s H_iH_l+v_i v_l/N_0)\in\Z .
\]
These are the primitive plane divisibilities of
\cite[\S16]{R7}, before identifying the repeated
columns. Indeed the projection has denominator
dividing $L_1$ by the static rows including the
negative pair. On the primitive dimension lattice
the Gram determinant is $\Delta$, with dual quotient
of exponent dividing $L_1$. The complementary
trace form on the projected lattice has determinant
$16\prod f_i/\Delta$. If $v_l=0$ require $H_l$
integral above one off the lines, even at fixed points.

The unit coefficient of a triple away from the
lines is
\begin{equation}\label{eq:twoRprod}
 t_{abc}=\sum_i\frac{\chi_i(a)\chi_i(b)\chi_i(c)}{f_i}
   +sH_aH_bH_c+\frac{\sum_{\rm cyc}H_av_bv_c}{N_0}
                          +\frac{jv_av_bv_c}{sN_0}.
\end{equation}
This follows by inversion. The two negative terms
cancel even if some copies of $P$ are replaced by
$gP$. Impose integrality by linear congruences in
$j$ and nonnegativity of constant expressions.
For each possible vector $\epsilon$ of second
indicators use
\[
       Q=s(H,\epsilon),\qquad
            \Delta w_D=(v,\epsilon)^2 .
\]
Require evaluation one at odd codegree. On each
of the two parity lifts of the height congruence
require even multiplicity of every simple with
indicator $-1$ in simple endomorphism objects,
as in \cite{R7}.

At $n\le32$ take the actual positive $j$, require
all triples nonnegative and test the vacuum costs
with actual sign, i.e.
$\rho_n(a_0s+Q-2(v,\epsilon)/(j\Delta))^2$.
Use the trace and norm
\[
       2H_l+jv_l/s,\qquad
 H_l^2+H_l v_l j/s-v_l^2/(sN_0)
\]
for the stated evenness of fixed dimensions, even
trace and odd norm of $d_P$, nonnegative traces
and divisibility of the norms into $N_K(D)$
by \cite{BSP}.

\paragraph{End of the calculation.}
The $208$ tables with plane and duality give $34$
after the triple congruences. With all tests the
following are the remaining possibilities, suppressing
the evaluations in the table. A star indicates the
unbounded-index test.
\[
\begin{array}{cc|cc|l|c}
 d&N& h&H&(f_i)&n\\\hline
 5&6&8&40&(8,8,20,20),\ (8,10,10,40)&6,*\\
 5&8&16&20&(5,8,32,32),\ (5,16,16,16)&6,*\\
 8&8&8&16&(8,16,16,16)&2\\
 8&6,8&D&D'&(8,16,16,16)&2
\end{array}
\]
In the first line there is a rational eight-row.
At its self-dual label $\lambda$ we have
$4S_{B,\lambda}=0$ since the negative row has
$P$-value $i$ and the two line coefficients of
$F\lambda$ agree. But $\dim\lambda$ is a dyadic
unit since $v_2(D)=v_2(h)=3$.

In the second line $\Delta=80$, $v_P=1$,
$H_P=1/9$. At any height, by \cite{BSP},
\[
  N_K(d_P)=(80j-79)/81\quad\text{divides}\quad
            N_K(D)=6400(80j^2+4)/81 .
\]
Hence $80j-79$ divides $6400(79^2+320)$,
excluding $n>32$. At $n=6$ we have $k=160$,
$\Tr d(\nu)=132$, $J=6,J'=4$. Put $t=S_{XY}$.
Then $S_{YY}=1/10-t$ by \eqref{eq:tworowq}.
Lemma~\ref{lem:twoparity} at $Y$ gives $7+2t$
even, so $t=\pm1/2$. But $4S_{B,Y},4S_{B',Y}$
are even of sum $-2$, so by the first twist moment
\[
 1/4+t^2+(1/10-t)^2\le (1+1/10-t)/2 ,
\]
false at both values.

In the third line $\Delta=32$ and $j=1$, contradicting
$F(P')\equiv1\bmod2$ by primitivity.

\paragraph{A quotient of rank ten.}
In the last line the central lift $X$ of $g$ has
dimension one and twist one. Its square is the
unit by trivial universal grading. De-equivariantize
by this copy of $\Rep(C_2)$, writing $\tau$ for
the involution on the quotient and $\Phi$ for
the tensor functor. We record exactly the part
of \eqref{eq:twoRprod} used here. Put $a=1+\sqrt2$.
There is a dual pair $A,A^*$ of fixed objects of
dimension $2a$, and a fixed object $E$ of dimension
$2(2+\sqrt2)$. The last fixed object has dimension
$2a$. One has
\[
  d_P=a^2,\qquad A^2=A+A^*+2E,\qquad
                    AA^*=1+g+P+gP+A+A^* .
\]
The only line in the quotient is the unit.
Indeed $P,gP$ give the same simple $p$ of dimension
$a^2$ and each fixed object gives an orbit of two
simples of half the original dimension.

Write $\Phi(A)=x+y$ with $y=\tau x$. Neither
$x$ nor $y$ is dual to a member of this orbit.
As $xx^*$ and $yy^*$ contain the unit and have
dimension $a^2$, the two copies of $p$ must occur
in the other two products. Thus $xy^*=yx^*=p$,
and likewise $x^*y=y^*x=p$.
In the unit coefficient of $(x+y)^3$ the mixed
triples occur in packets of six by cyclic symmetry
and $\tau$. The coefficient is two, so $x^2$
contains $x^*$. In $(x+y)^2(x^*+y^*)$ the unit
coefficient is again two. A mixed choice of the
three indices would have a cyclic adjacency giving
$p$, impossible. Thus $x^2$ also contains $x$.
The remaining dimension $a^2-2a=1$ would force
the unit in $x^2$, a contradiction.
\end{proof}

\subsection{The moving shared rows}\label{sec:twomove}

\begin{lemma}\label{lem:symdual}
Let a pseudo-unitary fusion category have as based ring
\[
 A[P]/\big(P^2-\delta-(X+Y)P\big),\qquad
       \delta\in\{1,g\},\quad A=K_0(\Rep(D_{10})),
\]
with basis the union of the standard basis $1,g,X,Y$
of $A$ and its product with $P$, where $X,Y$ have
dimension two. Then $\delta=g$ and $P^*=gP$.
Denote this last ring by $R_{\mathrm{sym}}$.
\end{lemma}
\begin{proof}
Use the positive structure. Since $X^2=1+g+Y$,
$Y^2=1+g+X$ and $PP^*=1+PX+PY$, the indicators
at $g,X,Y,PX,PY$ are one by \cite[Lemma~3.6]{R7}.
Here $PX,PY$ are self-dual for either value of
$\delta$. Write $\epsilon,\epsilon'$ for the
second indicators of $P,gP$ and $\nu$ for the
second indicator class.

Take a character with $g=1$ and $X+Y=-1$. Its
values at $X,Y$ are the two roots of $t^2+t=1$.
The value $p$ at $P$ is also a root of that equation.
Its codegree is $F=5(1+p^2)$, of norm $125$ in
$\Q(\sqrt5)$. Since two is inert, inverse Frobenius
exchanges $F,F'$. Thus Proposition~\ref{li:rotation} gives
\[
   1+(\epsilon+\epsilon'-1)p=\chi(\nu)
                 =F/F'=p^2=1-p .
\]
Consequently $\epsilon+\epsilon'=0$.

If $\delta=1$, both signs are nonzero. The negative
characters $B,B'$ at $g$ vanish on $X,Y,PX,PY$ and
give $P=\pm1$. Both have codegree four. The entries
of $V=ST^2S$ at these two positions on the vacuum
column are $1/2,-1/2$ in some order, since they
are $\pm(\epsilon-\epsilon')/4$. On the conjugate
vacuum column they are unchanged by rationality
and rotation translation \cite[proof of Lemma~7.1]{R7}.
Indeed at a twist-one insertion the second rotation is
an involution, so its trace is integral. The indicator
formula with the dimension character therefore conjugates
the vacuum column at those entries.
The two columns are distinct since the global
dimension is $100+40\sqrt5$. On their normalized
sum these two entries exhaust the norm and sum
to zero. This contradicts $V I(1)=I(1)$, as both
vacuum labels occur once in $I(1)$.
\end{proof}

\begin{theorem}\label{thm:twoallfixed}
Let the Grothendieck ring be commutative of rank eight,
with irrational global Frobenius--Perron dimension,
trivial universal grading and exactly two invertible
objects. If the nonidentity line fixes four simples,
the ring is $\Fib\boxtimes\Rep(D_{10})$ or $R_{\mathrm{sym}}$.
\end{theorem}

By Proposition~\ref{prop:twofixedodd} and
Theorems~\ref{thm:twoeight}--\ref{thm:twoextra}
it suffices to resolve the configuration in
Section~\ref{sec:tworows}. By
Proposition~\ref{prop:twostatic} there is at least
one moving pair. The script
\rankfile{checks/twomove.py}{\texttt{twomove.py}}
tests the records of Section~\ref{sec:tworanges}
as follows.

\paragraph{Three refinements.}
First, if $N=8$ and both extra characters are
rational, then
\[
                    J\equiv h/2-2\bmod4
\]
and likewise at $H$. Indeed in the row of
Lemma~\ref{lem:twoscalars} the $P$-entry is odd.
Modulo two the sum of the squares of the $q_i$
equals their signed sum on self-dual fixed positions,
since the dual pairs contribute even sums. Use
Lemma~\ref{lem:twopairnorm}.

Second, on a shared pair with codegrees $F=bP_i,F'$
use $z,U,W$ as in \eqref{eq:twoextraW}. Then
\begin{equation}\label{eq:twoRmeans}
                          Gz,\ GU\in\Z.
\end{equation}
Use \eqref{eq:twoRshares}. For the second assertion,
insert $(\lambda,\widetilde g)$ with the pointed
factor of trivial crossing in the relative modular
product. The coefficients of the second class
are integral, as the inserted twist is one. They
are opposite on the two lifts since the pointed
second rotation is the identity and the class is
supported at $z_{\rm sign}=-1$. Evaluation therefore
gives $hV_{X,\lambda}$ and $HV_{Y,\lambda}$ integral
after the division by two from full to normalized
codegrees. At a rational shared \emph{character}
of codegree $f$, if $h,H$ move one even has $f\mid g$.
Indeed $S_{X,\lambda}=S_{Y,\lambda}=1/f$ by
rationality and translation. Use $h/f\in\mathcal O_K$
and primitivity of $P_b$ in the notation $h=gP_b$.

Third, at $N=6$ a self-dual shared label $\lambda$
has
\[
                        v_2(f_\lambda)\le v_2(D)-1.
\]
Its restriction has one copy of each line, equally
many $P,gP$ and even dimensions on the fixed points.
This proves the assertion also at fractional valuations.

\paragraph{Trace tests.}
Write $T_b=2$ for the extra contribution when $h,H$
are rational. By the two restrictions of $P'$,
\begin{equation}\label{eq:twoRtrace}
 s(T_n-2)+\sum_i z_i(T_i-2)\in\Z,\qquad
                        s(T_n-T_b)\in4\Z
\end{equation}
where the sum is over moving shared pairs. Indeed
the first expression is $\|F(P')-1\|^2$ and the
corresponding expression with $b$ is
$\|F_-(P')-1\|^2$. The difference of the squared
norms is divisible by four by coefficientwise
parity. With a single moving pair also use
$z_i(T_i-2)(T_n-T_i)\in\Z$ as in
Section~\ref{sec:twoextra}. When $h,H$ are rational
we may require the first sum without $s(T_n-2)$
integral. Test the trace period as in
Section~\ref{sec:twostatic} in this case even for
$n>32$, including only the individually rational
denominators in $L_0$. This is permitted by
\eqref{eq:twoPeven}.

\paragraph{One moving pair.}
The remaining codegrees $f\le l$ are rational.
Take $f,l\mid2G$ with the exclusions of three and
four used previously. For the moving pair use
$B_i\in\{1,B_1\}$ and
\[
 z=a-p,\quad p=1/f+1/l,\qquad
 U=r-x/f-y/l,\qquad
 W=z(R_*-\ell-x^2/f-y^2/l)-U^2 ,
\]
where $x,y$ are the two static evaluations and $\ell$
is zero or two according as these rows are real or
a nonreal pair. The moving characters have field $K$.
For the two static rows take rational characters
or a quadratic pair of signed discriminant $\delta$,
using the row difference tests of
Section~\ref{sec:twostatic} and
\[
              |\delta|\sim B_n B_i f l
\]
with $\delta=1$ in the rational case. For rational
characters use the following local tests.
At $d=5$, a valuation-one axis at two must be paired
with the other rational row of valuation one by
Proposition~\ref{li:conductor}. The two $K$-orbits are inert
and the negative pair either has valuation two on
rational axes or is Gaussian with conductor exponent
$2\cdot2-2=2$. At $d=8$, $f=5$ forces $l>20$.
Indeed at five the two $K$-orbits are inert and the
two rational rows would have to agree in residue.
For $l=5,10,15$ this is impossible by the entry
bounds. At twenty they could differ only at a
single fixed position with entry of absolute value
four, contradicting Perron orthogonality.

Use the same integer or quadratic choices of $x,y$
as in Section~\ref{sec:twostatic}, the latter only
at $\delta=d$. For $Q=2s$ require $x=y=2$ on
rational characters. Indeed the vector $v$ in
Section~\ref{sec:tworows} gives equality in
$I+V-2S$. Pair it with each such label and use
\eqref{eq:twoRshares}. Use \eqref{eq:twoRmeans},
$W\ge0$, $B_iW/d$ square and
\[
                 Q^2+2(j_1^2/h^2+j_2^2/H^2)+U^2\le1
\]
as before, replacing the middle term by $r^2$ for
conjugate rows. This is projection on $M,X,Y$ and
the moving pair sum. Apply
\eqref{eq:twoRtriangle} with $2$ replaced by $a_0$,
$.1697$ by the remaining length for $a_0 S+V$
and $T_i$ by $T_1$.

Take $i<n$, by generation with the vacuum restriction.
Use \eqref{eq:twoextraW}--\eqref{eq:twoextraop}
with both signs of the difference, adding the
squared costs to the previous costs. Test
\eqref{eq:twoRtrace} and $b\mid k$, $bB_i\mid k B_n$
when the indices are available. At index above
$32$ use the same cost lower bounds as before.
For the valuation test there use $v_2(C_i)=1$
at eight and at five when $b$ is even. At twelve
with $B_i=1$ use $v_2(C_i)\ge1$ by even index.
The resulting data, omitting evaluation choices, are
\[
\begin{array}{cc|rr|rr|l}
 d&N&n&k&i&b&(f,l)\\\hline
 5&8&6&160&3&16&(5,16)\\
 8&8&2&48&1&8&(12,24),\ (16,16)\\
 8&8&3&80&1&16&(8,8)\\
 8&6&2&96&1&8&(6,48),\ (8,16)
\end{array}
\]
In particular neither large-index test survives.

\paragraph{Two moving pairs.}
We first bound the smaller index $i$. Let $E$ be
the length still available in the estimate for
$a_0S+V$ after the preceding costs. With $T=T_i$,
Cauchy--Schwarz as in the proof of
Lemma~\ref{lem:twoRrange} gives
\begin{equation}\label{eq:twoRmin}
   |a_0a+r|\le E\sqrt{2(T+2)/(T-2)}
                   +2\sqrt{(aR_*-r^2)/(T-2)} .
\end{equation}
Indeed use
$|a_0z+U|\le E_i/\sqrt{\rho_i}+2\sqrt{W/(T_i-2)}$
on each pair with its own cost $E_i$, and
$\sum W_i/z_i\le R_*-r^2/a$. The inequality also
holds for a single quartet by using twice the identical
pair data, as in Lemma~\ref{lem:twoRrange}.
The right side decreases. The surviving $(d,i)$
are $(5,1),(5,2),(8,1),(12,1)$, with respectively
$70,55,70,14$ choices including the vacuum records.

For two quadratic orbits let the second pair have
index $j\ge i$, mass $Z=a-z$, mean $U_2=r-U$,
and variance $W_2$. The determinant requires
$d B_n B_i B_j$ square. Take $b\mid C_iG$,
by \eqref{eq:twoRmeans}, with the usual
$d\mid b^2B_i,bB_iC_i$. Write the evaluation
at $F$ as $(p+l\sqrt d)/2$. Then
\[
 W=d l^2/(b^2 B_i),\quad
 2bU=C_i p-d l L_i/B_i,\quad
 W_2=Z(R_*-(W+U^2)/z)-U_2^2 ,
\]
where $L_i^2=B_i(T_i-2)/d$. Thus $W+U^2\le zR_*$ bounds both integers. Impose
\eqref{eq:twoRmeans} on both pairs and use the
same evaluation and cost tests as on a single pair.
At five there is a modification to the condition
on indices modulo three. The two conditions
\[
 b\text{ even and }3\nmid i,\qquad
 b_2\text{ even and }3\nmid j
\]
are equivalent, and if they hold then $a$ is integral
at two. Indeed use the integral dyadic idempotent
cutting out the eigenvalues of $F(P')$ whose
reductions have order three. Such a pair with even
scale has nonintegral reciprocal mass at two
because $C_i$ is odd. Hence the other pair must
contribute a nonintegral mass as well.
The total mass of the idempotent is integral.

At odd norm the condition from Proposition~\ref{li:rotation}
on either moving pair, including a repeated pair,
is $U=z$ in the notation for that pair. Indeed
the evaluation is $F/\sigma(F)$ for inverse
Frobenius $\sigma$. It can differ from one when
two is inert. We use only the equality of means
at this step, allowing both signs of the difference.

There are $54$ first choices before the final index
test, using the remaining length at $T_j\ge T_i$.
Test $j<n$ including the same large-index bounds,
\eqref{eq:twoRtrace} and the available scale
divisibilities. The results up to interchange all
have $d=5$, $n=3$, $i=j=1$ and $h=D$. They give
\[
\begin{array}{c|c|c}
 k&N&(b,b_2)\\\hline
 12&8&(4,12)\\
 20&6,8&(5,5).
\end{array}
\]
For a quartet the evaluation is constant over each
of $F,F'$ since it belongs to $K$. Put
$z=a/2,\ U=r/2,\ W=z(R_*-\ell)/2-U^2$
with $\ell=0,4$ according to reality. Test
$b=C_i/z$ integral, the square and trace conditions
of \eqref{eq:twoextraW}, $U=z$ at odd norm
and twice the costs. The surviving data have
$\ell=0$ and are
\[
\begin{array}{c|c|c|c|c|c}
 d&N&n&k&i&b\\\hline
 5&8&3&16&2&16\\
 5&6,8&3&20&1&5\\
 8&6&3&60&1&12 .
\end{array}
\]

\paragraph{The small dimensions.}
We specify a common final test for the three lists.
All remaining rows on the positive part are real.
Write $D=(T+L\sqrt d)/2$. Write a dimension as
$(t+l\sqrt d)/2$, using \emph{half} the dimension
for the four fixed objects. Use weights $2,2,4,4,4,4$
including the line position. Then
\[
 t,l\ge0,\quad t\equiv dl\bmod2,\qquad
 \sum m t^2=T,\quad \sum m l^2=T/d,\quad
                           \sum mtl=L
\]
with $m$ the weight. Indeed use the dimension and
conjugate dimension rows and their orthogonality.
The inequalities follow from the Perron bound.
Require positive dimensions above one off the lines,
even trace and odd norm of $d_P$, and divisibility
into $D$ by \cite{BSP}. For the vector of indicators
test $Q$ and $w_D$ by the trace and difference of
the dimension evaluation. For each rational shared
character remaining in the first list, take the
integral sphere in the six columns with the specified
evaluation, both orthogonalities to dimension and the
module parity test of Section~\ref{sec:twostatic}.

For one moving pair only the row at five remains,
with $h=16,H=20,J=6,J'=4$ and $\Tr d(\nu)=132$.
This was excluded by Lemma~\ref{lem:twoparity}
and the first moment in the proof of
Proposition~\ref{prop:twostatic}. For a quartet the
case at eight fails the indicator test. At five and
scale sixteen the
traces and difference coefficients on the six columns,
now with full fixed dimensions, are
\[
            (2,4,2,4,6,8),\qquad (0,2,2,0,2,4).
\]
The shared label of codegree $16P_2$ has dimension
$(5+\sqrt5)/2$. After the two lines this leaves
$\phi$, less than the least nonline dimension.

\paragraph{The common dimension at scale twenty.}
At $d=5$, $n=3$, $k=20$ the two dimension vectors
for either orbit pattern, using full fixed dimensions,
are
\[
 (2,4,4,4,8,8),\qquad (0,2,0,0,4,4).
\]
Thus with $p=2+\sqrt5$ the dimensions are
$1,1,p,p,2,2,2p,2p$. Denote the two objects of
dimension two by $X,Y$. They are self-dual by reality
of all rows at $g=1$. Together with the lines they
form the dihedral subring $A$ of
Lemma~\ref{lem:symdual}. Indeed $X^2,Y^2$ contain
both lines, $XY$ contains neither, and comparing
dimensions and applying reciprocity gives
$X^2=1+g+Y$, $Y^2=1+g+X$ and $XY=X+Y$.

Only the unit from $A$ occurs in $PP^*$, since
$p^2=1+4p$. Consequently $PX,PY$ are distinct
simples by reciprocity. As the negative difference
is zero, we have
\[
  PP^*=1+t(P+gP)+aPX+bPY,\qquad t+a+b=2 .
\]
On a character with $g=1$ and $X,Y$ equal to the
two roots $r,s$ of $z^2+z=1$, the value $v$ at
$P$ satisfies
\[
        v^2=1+(2t+ar+bs)v,\qquad F=5(1+v^2).
\]
The four shared codegrees are $5P_1,5P_1'$ twice
each. Hence $v^2=\phi^{\pm2}$ and $2t+ar+bs=\pm1$.
This forces $a=b=1$, $t=0$. Lemma~\ref{lem:symdual}
gives $R_{\mathrm{sym}}$, realized in
Theorem~\ref{thm:symfour}.

\paragraph{Four Fibonacci objects.}
For the two quadratic orbits at scale twelve the two vectors are
\[
             (2,4,2,2,6,6),\qquad(0,2,2,2,2,2).
\]
As $h=D$, de-equivariantize as in
Proposition~\ref{prop:twostatic}. The dimensions are
\[
                   1,\quad 4\text{ copies of }\phi,\quad
                   4\text{ copies of }\phi^2,\quad\phi^3 .
\]
Each simple $x$ of dimension $\phi$ is Fibonacci.
Indeed $xx^*=1+y$ with $y$ self-dual of dimension
$\phi$. Then $yx$ contains $x$, leaving the unit,
so $y=x$. No two distinct such objects commute.
Otherwise they give the Fibonacci square and the
dimension quotient
\[
                \frac{30+12\sqrt5}{(1+\phi^2)^2}
\]
has norm $36/5$, impossible. Fix $x$ and take
any of the three others $y$. Both $xy,yx$ are
simple, and $xyx$ is simple since
\[
      (xyx,xyx)=(y+xy,y+yx)=1 .
\]
Hence all three give the same object of dimension
$\phi^3$. But $x$ is invertible in the ring, with
inverse $x-1$. This contradiction proves
Theorem~\ref{thm:twoallfixed}.%

\subsection{The fixed point graph and the symmetric square}\label{sec:symfour}

\begin{theorem}\label{thm:symfour}
The ring $R_{\mathrm{sym}}$ of Lemma~\ref{lem:symdual}
is the Grothendieck ring of the unitary even part of
Liu's fixed point planar algebra at $N=4$. It also
arises by equivariantization from the symmetric square
embedding $\SU(4)_6\subset\SU(10)_1$. Its simple dimensions are
\[
  1,1,2,2,p,p,2p,2p,\qquad p=2+\sqrt5 .
\]
The two objects of dimension $p$ are dual to each other.
\end{theorem}
\begin{proof}
We identify the based rings in two ways. We do not need
an equivalence between the resulting categories.

\paragraph{Liu's fixed point construction.}
Take the principal even part for the third graph in
\cite[Theorem~9.8]{LiuYL}, namely $\mathrm{YL}(4)^\Omega$.
Label its even vertices, starting at the distinguished
one, by $1,g,X,Y,P,P',Z,W$ and its odd vertices by
$a,a',b,b',c,d$. The graph is specified by the following
neighbor sets, with juxtaposition denoting a list.
\[
\begin{array}{c|cccccccc}
 T &1&g&X&Y&P&P'&Z&W\\\hline
 \text{neighbors of }T&a&a'&c&d&bd&b'd&aa'bb'c&bb'cd
\end{array}
\]
Put $s=\sqrt{1+2p}$. The positive weights on the two sides
in these orders are
\[
    (1,1,2,2,p,p,2p,2p),\qquad s(1,1,p-2,p-2,2,2).
\]
Indeed the sum at the neighbors of each vertex is $s$
times its weight, using $p^2=1+4p$. Thus these are the
dimensions. Let $M$ be the incidence matrix with rows indexed by the
even vertices. Tensoring on the right by the basic bimodule
and then by its dual has matrix $MM^t$. Its first row
shows that this is right multiplication by $1+Z$. In particular
$Z=Z^*$ and
\[
            XZ=Z+W,\qquad PZ=Y+P+P'+Z+2W .
\]

The integral classes form a fusion subring by positivity
and irrationality of $p$. In $XX^*$ the unit occurs once,
so the remaining dimension three forces $g$ and one two.
That two is self-dual, and hence so are both twos.
The same calculation for $Y$ shows that $g$ fixes both.
Neither line occurs in $XY$, and each of $X,Y$ occurs
at most once by reciprocity with $X^2,Y^2$. Hence
$XY=YX=X+Y$, $X^2=1+g+Y$ and $Y^2=1+g+X$.
These are the rules of $A=K_0(\Rep(D_{10}))$.

Since $p^2=1+4p$, the integral part of both $PP^*$ and
$P^*P$ is just the unit. For $U,V$ in the basis of $A$,
\[
             \dim\Hom(UP,VP)=\dim\Hom(U,VPP^*)=\delta_{U,V}.
\]
Thus the four products with $P$ are distinct simples,
and likewise on the right. In particular $gP=Pg=P'$.
If $Z=XP$ then $XZ=P+P'+YP$, impossible.
So $Z=YP$. Taking duals gives $Z=P^*Y=PY$ since
$P^*$ is $P$ or $gP$. Consequently $W=XP=PX$.

Now $P^2=\delta+iP+jP'+kZ+lW$ with $\delta=1$ or
$g$ and nonnegative integral coefficients, again by
dimension. Comparing
\[
        PZ=P^2Y=Y+k(P+P')+(i+j+l)Z+(k+l)W
\]
with the graph gives $k=l=1$ and $i=j=0$. The category
is unitary, being the even part of a finite depth
subfactor planar algebra. Lemma~\ref{lem:symdual}
gives $\delta=g$ and proves the first assertion.

\paragraph{The second construction.}
We recover Xu's rank-ten fusion rules
\cite[\S3.2]{XuCFT} and construct an action of order two.
The involution inverts the five lines and fixes
one of the five nonlines. The two fixed simples each have two lifts
in the equivariantization.

\paragraph{The conformal embedding.}
Use the action on $\operatorname{Sym}^2\C^4$ and the
conformal embedding
\[
                       \SU(4)_6\ \subset\ \SU(10)_1 .
\]
The inclusion is at the level of affine vertex operator
algebras. The group homomorphism has kernel $\{\pm I\}$,
since all pairwise products of eigenvalues, including the
squares, must be one on the kernel.
The index is six, as follows by summing the squares of
$x_i+x_j$ for $i\le j$ and $\sum x_i=0$. Both central
charges are nine. See \cite[\S1.4.3]{CoqSch} for the
modular invariant and possible branching rules.
We determine the multiplicities we need directly,
with $L_1$ restricting on its lowest space to $200$.

Write $\cC$ for the category on the left and $A$ for
the restriction of the vacuum on the right. This is a
connected \'etale algebra. The local modules form the
pointed category on the right, with lines $L_j$ indexed
additively by $j\in\Z/10\Z$. Here we use
\cite[Theorem~3.5 and Corollary~3.6]{Gan21} for the two
positive integral levels. Write $\cB=\cC_A$ for all right
modules and $F$ for free induction. This is a tensor functor
lifting to the center \cite[\S\S3.3--3.4]{DMNO}. Both $\cC$ and
the local module category are pseudo-unitary. So is $\cB$,
since its center is their product with the second braiding
reversed \cite[Corollary~3.30]{DMNO}, and both global
dimension and Frobenius--Perron dimension square on
passing to the center.

Use three Dynkin labels $abc$ in $\cC$. The grading
$a+2b+3c\bmod4$ is the central character of $\SU(4)$.
The scalar $i$ on $\C^4$ acts by $-1$ on the symmetric
square, so $L_j$ has degree $2j\bmod4$. In particular
$A$ has degree zero. The grading passes to $\cB$ and
is faithful by free induction. Let $\cD$ be the neutral
component. With $s_r=2\sin(r\pi/10)$ the Weyl denominator
formula gives
\[
 \FPdim(\cC)=\frac{4\cdot10^3}{(s_1^3s_2^2s_3)^2},
 \qquad s_1^3s_2^2s_3=5-2\sqrt5 .
\]
Consequently, by \cite[Lemma~3.11 and Corollary~3.32]{DMNO}
and \cite[Proposition~8.20]{ENO},
\[
 \FPdim(A)=\sqrt{\FPdim(\cC)/10}=2(1+p^2),\qquad
 \FPdim(\cD)=\frac{\FPdim(\cC)}{4\FPdim(A)}=5(1+p^2).
\]

\paragraph{The ten simples.}
Let $J=600$ be the simple current of order four and
$V=010$ the exterior square. Then $\FPdim V=p$ by
the quantum Weyl formula. The simple current acts by
$J(abc)=(6-a-b-c,a,b)$ in Dynkin coordinates, so the
twist formula gives
\[
  \frac{\theta_{J(abc)}}{\theta_J\theta_{abc}}
       =\exp\bigl(-2\pi i(a+2b+3c)/4\bigr).
\]
Thus $J$ centralizes $A$ and $F(J)$ is local. Its order divides four and its
degree is two, so $F(J)=L_5$. Put
\[
               u=L_2,\qquad \rho=F(JV)\in\cD .
\]
Then $\rho$ is self-dual and its class commutes with
all classes by the central lift of $F$. In the notation
of \cite[\S3.2]{XuCFT}, the generators $\eta=\omega^2$
and $A=\omega^5\alpha_{\Lambda_2}$ correspond to $u$
and $\rho=L_5 F(V)$, respectively. Our $A$ denotes the
extension algebra.

To compute its products use
\[
 \begin{aligned}
 V^2&=000+020+101,\\
 V^3&=3(010)+2(111)+030+200+002 .
 \end{aligned}
\]
These are the ordinary tensor products, since already
the sum of the highest weights is in the level alcove.
The conformal weights on the two lines, in the indicated
order of distinct labels, have numerators
\[
            (0,12,8),\qquad (5,15,21,9,9)
\]
over twenty, by $(\lambda,\lambda+2\varrho)/20$ with
$\varrho$ the Weyl vector. In the restriction of $L_j$ the
numerator must be $j(10-j)$ plus a nonnegative multiple
of twenty, taking $0\le j<10$. Hence
\[
                 [\rho^2:u^i]=[F(V^2):L_{2i}]=[i=0]
                    \quad(i\in\Z/5\Z).
\]
Here and below we apply free-forgetful adjunction.
Thus $\rho$ is simple and its five line translates are
distinct. Together with the lines they account for the
whole dimension of $\cD$.

For $\rho^3$ compare $V^3$ with $L_{5+2i}$. The only
matches are $200,002$ at $j=1,9$ and $030$ at $j=3,7$,
all on the lowest conformal weight space. Indeed at $j=5$
the numerator $5$ is too small. The lowest spaces at $1,9$
are the symmetric square and its dual. At $3,7$ they are
its exterior cube and the dual of that cube. In the exterior
cube the two highest weight vectors
\[
 e_1^2\wedge e_1e_2\wedge e_2^2,\qquad
 e_1^2\wedge e_1e_2\wedge e_1e_3
\]
give $030$ and $301$ of dimensions $50$ and $70$,
exhausting $\binom{10}{3}$. Thus $030$ occurs once in
each cube. This proves
\[
 [\rho^2:u^i\rho]=[\rho^3:u^i]=[i\ne0],\qquad
                   \rho^2=1+\sum_{i=1}^4 u^i\rho .
\]

\paragraph{An action of order two.}
Take negative transpose on both Lie algebras, using the
symmetric bilinear form induced from the standard one on
$\C^4$ for the ten-dimensional space. These involutions
intertwine the embedding. They extend to involutions of
the affine vertex operator algebras, preserving the
conformal vectors.

For clarity, this gives an action on the module category,
including the coherence for the square. Pullback of module
structures preserves intertwining operators when all three
modules are pulled back. The universal tensor product
intertwiner therefore gives the tensor comparison. It
respects associativity and braiding since products,
iterates and continuation of the intertwiners are
unchanged. The unit comparison is the involution on the vacuum.
Applying the tensor comparison twice fixes the
universal intertwiner, hence gives the identity. On $A$
the larger involution identifies the pullback with $A$
as an algebra, since its multiplication is induced by
the vertex operator of the extension. This identification
also squares to the identity. Thus transport of the
$A$-action preserves relative tensor products and gives a
$C_2$-action on $\cB$. It preserves $\cD$. On local
modules it takes $L_j$ to $L_{-j}$, and it fixes $\rho$
since $V^*=V$ and $F(J)=F(J^{-1})$.

\paragraph{Equivariantization.}
In $\cD^{C_2}$ the two fixed classes $1,\rho$ each have
two lifts, since $H^2(C_2,\C^\times)=0$. Write these
as $1,g$ and $P,gP$ with $g$ the sign line.
Let $X,Y$ be the objects of the two free orbits on the
nonidentity lines, indexed by $\{\pm1\},\{\pm2\}$.
Their products are the dihedral rules in
Lemma~\ref{lem:symdual}. Indeed the nonfixed orbits
are read off by forgetting, and the two unit summands
in each square are interchanged, giving $1+g$.
The remaining free orbits give $PX=XP$ and $PY=YP$
by their restrictions. Finally
\[
              P^2=\delta+PX+PY,\qquad \delta\in\{1,g\}.
\]
The unique positive pivotal structure on $\cD$ is
preserved by the action \cite[Proposition~8.23]{ENO}
and induces a positive structure on the equivariantization.
Lemma~\ref{lem:symdual} now gives $\delta=g$, as required.
\end{proof}

\begin{remark}
There is a direct way to see the sign in this model.
Work temporarily in the equivariantization of all of
$\cB$. Lift $F(V)$ by free induction from a lift of
$V$, and lift $L_5$ as a local module. In the respective
affine categories their unit pairings are determined by
the invariant pairings on the lowest spaces
$\bigwedge^2\C^4$ and $\bigwedge^5\C^{10}$. Indeed a
map to the contragredient is determined by restriction
to the generating space, and the pairing there is the
exterior product up to scale. For $F(V)$ the unit
map from the square of the lift is obtained by applying
$F$ to the pairing of $V$, since the unit occurs once.
For $L_5$ the extension intertwiner restricts to an
$A$-balanced intertwiner for the smaller algebra. Pullback
commutes with restriction and carries the balancing
relation to itself under the chosen identification of $A$.
Thus the scalar on the induced pairing over $A$ is the
one computed in the extension.

On $\bigwedge^m\C^{2m}$ the linear map sending a
coordinate wedge to its complementary wedge with
the orientation sign intertwines negative transpose.
It preserves the exterior pairing and has square
$(-1)^m$. Consequently the operator of order two
on the lowest space preserves the pairing at $m=2$,
whereas at $m=5$ normalization by $\pm i$ negates
the pairing. The central crossing of $F(V)$ with
$L_5$ is equivariant, since it comes from the braiding
before induction. The product pairing on the square
of their tensor product therefore transforms by the
sign character. This tensor product is one of the two
lifts of $\rho$, giving $\delta=g$ for either lift.

The two individual signs also agree with the WZW orbifold
calculation of Birke, Fuchs and Schweigert
\cite[(2.26), (3.57), (3.68) and (3.85)]{BFS}.
For charge conjugation on $A_{2m-1}$ with orthogonal fixed
algebra their shift is $s=\Lambda_m/2$. At the middle
weight $\Lambda_m$ the sign relating the two labels under
duality is $\exp(-4\pi i(s,\Lambda_m))=(-1)^m$, since
$(\Lambda_m,\Lambda_m)=m/2$.
\end{remark}
\section{An involution with two fixed points}
\label{sec:trineg}
Suppose the ring commutative with just two lines and basis
\[
     1,g,\ P,gP,\ Q,gQ,\ X,Y,\qquad gX=X,\quad gY=Y .
\]
We continue with $D$ irrational and trivial universal
grading. In either order the positive and negative
summands at $g$ have dimensions five and three.
In the signed order take positive lifts. These give
the same permutation by the signs of the dimensions.
Both orders are commutative, since the signed positive
summand has at least two scalar rows. Put $k=[K:\Q]$,
so $2\le k\le4$ by Theorem~\ref{thm:quintic}.

Use $m=I(1),w=I(g)$ and denote by $B$ the sum of the
negative labels of $m$. Then as in \eqref{eq:twow} and
\eqref{eq:twozeroaction}, in either sector
\begin{equation}\label{eq:triangles}
 (m,w)=2,\qquad a=(B,w),\qquad
    \|w^+\|^2=5-a,\qquad \|w^-\|^2=3+a ,
\end{equation}
with the same $a$ in both. On full vectors
$SB=(m-w)/2$ and $S(w^+-B)=w^+-B$.
By Lemma~\ref{lem:linecomm}, $a$ counts the negative
commutators on $X,Y$. In particular at $a=0$ both
their dimensions are divisible by two as in
Lemma~\ref{lem:fixedbim}. The formulas also apply in
a positive spherical conjugate, working in its own center.

\subsection{Descent using only the positive summand}
\begin{lemma}\label{lem:tridescent}
If $k=3$ there is a pseudo-unitary conjugate. The same
conclusion holds at $k=2$ if all complementary positive
signed codegrees are rational.
\end{lemma}
\begin{proof}
At $k=3$ there are just two complementary positive rows,
so their codegrees, belonging to $K$, are rational.
Put $s_0=\Tr_K(1/D)$, $t_0=\Tr_K(1/E)$, $\alpha=E/D$.
Project the proof of \cite[Lemma~2.1]{R7} by $(1+g)/2$
in the signed order. The restriction of the ordinary
Perron label contains just the unit among the lines
by \cite[Lemma~3.8]{R7}. Its projection has unit
coefficient $1/2$, and the complementary part contributes
at least $1/2-t_0$ by the arithmetic-geometric mean
inequality on each orbit. The translated columns,
divided by the corresponding vacuum units, have projected
unit coefficient in $\frac12\Z$. The complementary part
is unchanged. Thus
\[
     s_0\le t_0,\qquad
     \Tr_K(\sigma(\alpha)/E)\in s_0+\tfrac12\Z_{\ge0}
             \quad(\sigma\in\Gal(K/\Q)),
\]
since the trace is positive and $s_0<1/2$.

Transport to maximize $E$. If $E$ is rational then
$\Tr\alpha\le k$, forcing $\alpha=1$. Otherwise $1/E$
has a strict minimum at the chosen embedding. So does
$\alpha$ if $\alpha\ne1$, by Propositions~\ref{li:descent} and~\ref{li:fields}
and integrality (a rational $\alpha\le1$ is one).
Subtract the minima in both lists, which preserves
comparisons of cyclic scalar products. In degree two
the unshifted product is then strictly larger than
the shifted one. In degree three with lists
$(0,x,y),(0,u,v)$ we have $xu+yv>\min(xv,yu)$.
Both contradict the trace condition.
\end{proof}

\subsection{A cubic orbit on the negative summand}
\begin{theorem}\label{thm:trineg}
The three negative characters in the ordinary order
cannot be a Galois orbit.
\end{theorem}

Suppose otherwise. On the negative projection with
orthonormal basis $1,P,Q$, the codegrees are the halves
of the original three. They cannot all be three. Indeed
the signed permutation calculation in
Section~\ref{sec:twolines} would give the order of
$C_3$ up to signs, with a rational character. Hence
these three halves are conjugates of a cubic number
$G$. They generate $K$, since $k\le4$, and so do the
negative characters. Work in a positive spherical
conjugate by Lemma~\ref{lem:tridescent}. The three
negative labels $B_i$ are missed by $w$ by
\eqref{eq:triangles} and Galois invariance. Thus $a=0$.
All four members of the two free pairs are self-dual,
since the negative algebra has real characters and the
projected duality is therefore the identity.

Let $c$ be the conductor of $K$ and $i_G$ the index
of the negative order in $\mathcal O_K$. Put
$P_3(x)=(\Tr x)^2-3\Tr(x\sigma x)$ for a generator
$\sigma$ of the cubic group. This is the squared
modulus of either nontrivial Fourier coefficient
on the three conjugates. We have
\begin{equation}\label{eq:triGN}
 \Tr(1/G)=1,\qquad N(G)=c^2i_G^2,\qquad
 \frac14-\frac{12}{N(G)}<P_3(1/G)\le\frac4c .
\end{equation}
Use the based determinant, the inequality of
\eqref{eq:pcub} and the projection in Theorem~\ref{li:fourier}
on the three labels $B_i$ with entries $1/(2G_i)$.
Thus $c=7,9$ or $13$ and two is inert in each.

\paragraph{The residue field.}
The three negative rows have distinct reductions at two.
Otherwise they all have the same reduction, hence values
in $\F_2$. By orthogonality the two nonunit entries
have residues $1,0$ in some order. Write the entries
$1+2u_i,2v_i$. Then $u_i+u_j=1$ in residue for all
$i\ne j$, which is impossible. Thus the order maps
onto $\F_8$ and is maximal at two. In particular $G$
is odd. Killing $X,Y$ and imposing $g=1$ modulo two
gives exactly this residue algebra. As $d_X,d_Y$ are
even, the three dimension rows $M_i$ match the $B_i$
bijectively in residue. Put
\[
                F=D/2,\qquad F\equiv G\bmod 2
\]
choosing $G$ by the match with the vacuum. Indeed
$F$ is integral and the congruence follows by squaring
the entries and using evenness at $X,Y$.

The two remaining positive labels have rational
codegrees $f,l$. Use the relative center at $\langle
g\rangle$ as in Section~\ref{sec:tworows}, with $z$
the crossing sign and $\widetilde g$ the trivial lift.
Project by $z=-1$. Both choices of $\widetilde g$ now
give orders having $\F_8$ as a quotient modulo two.
Indeed both fixed positions have commuting actions.
In the negative choice they disappear, leaving the
three representatives of the free pairs. In the
positive choice kill the two fixed positions modulo
two. Products with them have equal coefficients on
the two members of each free pair before this last
projection. The remaining products in either case
reduce to those of the ordinary negative order by
forgetting the crossings.

In particular each rational algebra needs a field
of degree at least three among its scalar factors.
Indeed a lift of a generator of $\F_8$ satisfies the
product of the monic characteristic polynomials in the
simple factors, including reduced characteristic
polynomials for matrix factors and taking norms to
$\Q$. These polynomials are integral and a matrix
block in dimension at most five can give only degree
two. Thus $w^-$ consists of three conjugate labels.
On $w^+$ there cannot be a double, which would give
a matrix block. Both $f,l$ are shared once and the
remaining three places again form a cubic orbit.
Write $2H,2C$ for $D/\dim A$ at a label of these two
orbits respectively, so that the full relative
codegrees are $4H,4C$. Then
\begin{equation}\label{eq:tricmass}
  \Tr(1/H)=1,\qquad
  s=\Tr(1/F)=\Tr(1/C)=1-2/f-2/l .
\end{equation}
Here $2C$ is an integral $d$-number in $K$, possibly
rational. The same proof as for $G$ gives
\eqref{eq:triGN} for $H$, with $i_H$ odd. Both $G$
and $H$ divide $F$ by induction.

For a shared label $\lambda$ we have
$\sum_i S_{B_i,\lambda}=0$ by $SB=(m-w)/2$.
These entries are equal, since the two character
fields meet in $\Q$ and Galois can cycle the $B_i$
while fixing $\lambda$. The restriction of $\lambda$
therefore has equal coefficients on each free pair.
Its dimension is even, so $f,l$ are odd since $F$
is odd. In particular the dyadic residue blocks on
the dimension rows are precisely the pairs $M_i,B_i$.

\paragraph{The odd primes.}
Projecting on all four orbits of twists dividing two
gives, by Lemma~\ref{li:projection} since $c$ is odd,
\begin{equation}\label{eq:tricfour}
 c\big(P_3(1/F)+P_3(1/G)+P_3(1/H)+P_3(1/C)\big)\le4 .
\end{equation}
If $C$ is rational its contribution is zero.
At $13$ the two bounds \eqref{eq:triGN} already
contradict this. At $7,9$ and index one the polynomial
of $G$ or $H$ is
\[
       x^3-bx^2+c^2 x-c^2,\quad 9\le b<c^2/4+4 .
\]
Indeed use \eqref{eq:triGN} and the harmonic mean.
A positive square discriminant gives only $b=14,18$
respectively. The contributions are $1/7,1/3$.
At odd index at least three they exceed
$1/4-12/(9c^2)$. This excludes nine and gives
$P_3(1/G),P_3(1/H)\ge1/7$ at seven.

Suppose a split prime $q$ divides $N(G)$ or $N(H)$,
so $q\ge13$. The ideal exponents are equal by the
$d$-number property and even by the square norm.
Consequently $e=v_q(F)\ge2$. Assume $f\le l$.
We claim $q^2\mid f$ or $q^2\mid l$. In fact if
$e>\max(v_q(f),v_q(l))$, the three dimension rows
must have equal reductions. To see this, in each
geometric residue block the sum of the reciprocal
codegrees is integral by lifting the block idempotent.
A single dimension row in its block could not cancel
its pole, since the negative rows are separated by $g$.
Thus all three occur together. The conjugates of
$F/\sigma F$ have equal residues by the forgotten
vacuum translate. This residue is a cube root of
unity, necessarily primitive as $q^e s$ reduces to
zero. It separates the dimension rows also from
the two rational codegrees. Now \cite[Theorem~9.10]{R7}
applied to this block leaves only $q=61$, which
is inert. This application uses just the three
Perron labels in the geometric block, as in
Lemma~\ref{lem:psquare}.

In particular $l\ge169$. We claim $f\ge7$.
Three is excluded in this degree by
Theorem~\ref{li:three}.
At $f=5$ this row is rational as $l>5$.
At five its block must contain just one further
DVR with residue field $\F_5$ by Proposition~\ref{li:conductor}.
As five is inert, this can only be the row of
codegree $l$. Thus the dimension factor splits
off locally and $s$ is integral at five. But
$5\mid F$. As above the ratio of successive
conjugates reduces to a primitive cube root of
unity. Frobenius permutes the conjugates cyclically
and fixes that ratio in residue, which is impossible
over $\F_5$.

Now $s\ge1-2/7-2/169>.702$. For any totally positive
$A$ with $\Tr(1/A)=s$ use the bound
\[
                P_3(1/A)>s^2/4-12/(s N(A))
\]
of \eqref{eq:pcub}. The two negative contributions
in \eqref{eq:tricfour} exceed $.249+1/7$, since at
least one of $G,H$ has norm at least $13^6$.
The same norm bound holds for $F$. If $f\ge24$ then
$s>.904$, already impossible. Otherwise $q^2\mid l$
and $v_q(s)\le-2$. Thus $2C$ has valuation at least
two above $q$ and $N(C)\ge13^6/8$. Both positive
contributions exceed $.12$, again impossible.
This proves that no split prime divides $N(G)N(H)$.

\paragraph{Elimination of the indices.}
We apply the square root argument of Lemma~\ref{lem:psquare}
to $G,H$. For clarity, for either number $A$ the invariant
ideal is a square by its square norm. The prime above
seven is principal and totally positive units are squares.
Write $A=u^2$, $v=1/u$. In the corresponding negative
order we have $A/\sigma A$ by the forgotten vacuum
translate, using the translate paired with the unit of
the reversed pointed double for $H$. At any odd prime
of the index the single residue extension has odd degree.
Hensel lifting gives $u/\sigma u$ in the completed order.
Away from the index this holds by maximality. Thus the
based trace gives
\[
          \Tr(v^2)=1,\qquad \Tr(v\sigma v)\in\Z.
\]
In particular $(\Tr v)^2$ is an odd integer below three,
so $\Tr(v\sigma v)=0$. Expanding the square now gives
\[
 P_3(1/A)=1+6N(v)\Tr v\ge1-\frac6{7i_A}.
\]
Hence $i_G=i_H=1$ by \eqref{eq:tricfour} and
$G,H$ are roots of $x^3-14x^2+49x-49$.

\paragraph{Second rotation.}
Let $\nu$ be the second indicator class and $e=d(\nu)$.
We have $\nu_2(g)=1$ by \cite[Lemma~3.6]{R7}, since
$gX=X$ implies that $g$ occurs once in $XX^*$. The negative quotient reduces
to $\F_8$, where squaring is onto. Thus each pair over
$P,Q$ occurs with odd total multiplicity in at least one
of $P^2,Q^2$, since $1^2=1$. The indicators on each pair
agree by Lemma~\ref{lem:freemean} below, whose proof uses
only the relative center at the line. As $X,Y$ vanish
on the negative rows, so does $\nu$.

Let $\rho$ be inverse Frobenius at two. The vacuum
column consists of the two rows of full codegrees
$2F$ and $2G$, so \eqref{li:moment} gives the first
identity in
\begin{equation}\label{eq:trirot}
 e=F\rho(1/F+1/G),\qquad
 R=\tfrac12\Tr(e^2/F)+1/f+1/l\in\{1,\ldots,8\}.
\end{equation}
For the second formula use Parseval for $\nu$, whose
squared norm is the number $R$ of self-duals. At both
odd rational codegrees the evaluation is one by
Proposition~\ref{li:rotation}.

Choose a conjugate $r$ of $2\cos(2\pi/7)$ with
$G=7/(2-r)$, and put $r'=\sigma r=r^2-2$,
$\rho=\sigma^2$. For the form $\Tr(vw/(\rho G))$
an orthonormal integral basis is
\[
        1,\qquad x=1+\rho r,\qquad y=-r'.
\]
Indeed these form a unimodular change from $1,r,r'$,
and one can multiply using $rr'=-1-r'$,
$\rho r=-1-r-r'$. Write $F/(\rho F)=u^2$ since
this is a totally positive unit by the $d$-number
property. Indeed $-1,r,r'$ realize independent signatures
and thus generate the units modulo squares. The cross term in
$\Tr(e^2/F)$ gives
\[
           2\Tr(u^2/(\rho G))<2R\le16.
\]
But $F\equiv G\bmod2$ and
$G/(\rho G)=(1+r)^2$, so $u\equiv1+r=1-x+y\bmod2$
since the residue field at two has injective squaring.
The three coordinates of
$u$ are odd and their squares sum to less than eight.
Thus $u=1\pm x\pm y$ up to sign.

Put $A=\Tr(F/(\rho F)^2)$.
In \eqref{eq:trirot} the cross term is now six.
Since $\rho G$ and $G$ are associates, $F/(\rho G)$
is integral. Pairing it with $1$ gives
$\Tr(F/(\rho G)^2)\in\Z$. Therefore
\[
          A-s=2R-7-\Tr(F/(\rho G)^2)\in\Z .
\]
The sign choice $--$ has norm $-7$. For the other
three the table gives a primitive $F_0$ with
$F_0/(\rho F_0)=u^2$. Thus $F/F_0$ is fixed by $\rho$.
It is an integer by primitivity, positive by the norms
and odd since $F$ is a unit at two. Write $F=mF_0$
in this calculation, with coordinates on $1,r,r'$.
\[
\begin{array}{c|r|r|r|r}
   &F_0&N(F_0)&ms&m(A-s)\\ \hline
 -+&(6,3,1)&49&1&2\\
 + -&(2,-1,1)&1&5&14\\
 ++&(2,-3,-5)&7&3&50
\end{array}
\]
These identities follow by multiplication, or see
\rankfile{checks/threecubic.py}{\texttt{threecubic.py}}.
The odd numbers $f,l$ divide $2F$, hence divide $m$
by primitivity. Therefore $m\ge ms+4$ by \eqref{eq:tricmass}.
But $m$ divides the last entry of its row, giving
$m=1$ in the first row and $m\le7$ in the second. In the
last row $7\mid m$ by $G\mid F$, impossible as $7\nmid50$.

This proves Theorem~\ref{thm:trineg}.\qed

\paragraph{Signs at a negative four-row.}
\begin{lemma}\label{lem:triqq}
Work in a positive conjugate. Suppose that on the negative
projection $P^*=P$, $Q^*=\pm Q$ and
$QQ^*=1+P+nQ$. Both $P,gP$ have second indicator one.
If $n$ is odd, so do $Q,gQ$, and the second indicator
class vanishes on every negative row.
\end{lemma}
\begin{proof}
The line $g$ occurs once in $XX^*$, hence has indicator
one by \cite[Lemma~3.6]{R7}. Each projected coefficient
in $QQ^*$ is the difference of the multiplicities on a
free pair. Their sum has the same parity. Since both
pairs are closed under duality, Lemma~\ref{lem:freemean}
applies to $P,gP$ and, for odd $n$, to $Q,gQ$.
Negative rows kill the fixed points and the sum of
each free pair, giving the last assertion.
\end{proof}%

\subsection{The cubic dimension field}
\begin{theorem}\label{thm:tristatic}
In Section~\ref{sec:trineg} the field $K$ is quadratic
or quartic.
\end{theorem}
Suppose $k=3$ and work in a positive conjugate. By
Theorem~\ref{thm:trineg}, all five complementary codegrees
are rational, since any irrational one would need three
places of the same sign. Write $f,h$ for the two positive
ones, $s=\Tr(1/D)$, $c=\operatorname{cond}K$ and $N=N_K(D)$.
The three negative rows have precisely the alternatives
of Section~\ref{sec:twolines}. Indeed that argument used
integrality of the halved codegrees and the signed based
table alone. Here the halves are rational algebraic
integers by the table. In all cases both fixed dimensions
are even. Their squares are divisible by two by a relative
product over $1+g$, as in Lemma~\ref{lem:sharedlocal},
and two is unramified.

\paragraph{An odd valuation and an even dimension.}
The case of three negative sixes is impossible. All
three dimension rows take both $P,Q$ to one in residue
at two, since the residue field at two has degree one
or three, and $P^3=1,\ Q=P^2$ in the reduced negative
order. They thus agree with the rational six-row.
Its partner would have to be a single totally ramified
DVR by Proposition~\ref{li:conductor}, a contradiction.

The remaining negative triples are $(4,6,12)$ and
$(4,8,8)$. Put $e=v_2(D)$, so $e\ge2$.
By the proof of \cite[Theorem~9.9]{R7},
\begin{equation}\label{eq:tristatic}
 \tfrac12-1/f-1/h=s,\qquad v_2(s)=-e,\qquad
                v_2(f)<v_2(h)=e
\end{equation}
after numbering the rows. Indeed the conjugates of
$2^e/D$ have equal reduction by the forgotten translates,
as in \eqref{eq:twoze}. This gives the first valuation,
and $f,h\mid D$ gives the second. Thus the two positive
complementary rows are rational. Taking the determinant
of the five positive rows, with column weights
$2,2,2,1,1$, gives
\begin{equation}\label{eq:tridet}
                 2Nfh\text{ a square},\qquad v_2(f)
                     \text{ odd}.
\end{equation}
Indeed the Galois permutations of the rows are even.

In $(4,6,12)$ the rational six-row needs one partner
at two of valuation one. This must be the $f$-row.
In both cases all three dimension rows therefore have
\[
       p=d_P\equiv1,\qquad q=d_Q\equiv0\bmod 2 .
\]
In fact the only other possible reduction from the
negative table is $(1,1)$ at the six-row, already
paired. The $h$-row has the same reduction as dimension
by integrality of the block mass. In $(4,8,8)$ the
$f$-row also has this reduction by evenness of $f$.
Thus $4\mid f$ in the latter case and $v_2(f)\ge3$.

We always have $e\ge3$. Otherwise write $p=1+2u$,
$x=d_X/2$, $y=d_Y/2$. Since all three $4/D_i$ have
equal nonzero reduction, this reduction is one by
Frobenius. Hence $x=y$ in residue by $D/4$. Orthogonality
of two distinct dimension rows divided by four now gives
$\bar u_i+\bar u_j=1$ for each pair, a contradiction.

\paragraph{Indicator restrictions.}
Use the second indicator class $\nu$ and write
\[
 b=\chi_f(\nu),\quad b'=\chi_h(\nu),\qquad
 Q_0=\Tr(d(\nu)/D)=1-b/f-b'/h.
\]
All negative rotation entries $\chi_i(\nu)/f_i$ vanish.
Indeed, at $(4,6,12)$ use Lemma~\ref{lem:triqq} with
$n=1$. At $(4,8,8)$ take $n=0$. Only $Q,gQ$ could
contribute. Their negative evaluations are zero or
opposite square roots of $2$ or $-2$. Yet each entry
lies in the cubic field $K$ by rotation with the
twist-one label inserted.

At $(4,6,12)$ the dyadic column of the six-row and
the $f$-row now gives $b/f=1/f+1/6$ by
\eqref{li:moment}. In particular $6\mid f$.

For a rational row of codegree divisible by eight,
the indicator evaluation is two modulo four. Indeed
its free entries are odd at $P$, even at $Q$ and its
fixed entries $2x,2y$ have $x+y$ odd by its length.
All fixed positions are self-dual since the five
positive characters are real. In particular an eight
has evaluation $\pm2$ by the norm bound.

\paragraph{Conductor at least 31.}
By the projection and cubic gap of \eqref{eq:nccbasic}
we have $s\le2/\sqrt c$. For use in the following
short estimates note also
\begin{equation}\label{eq:triheight}
 D\ge\frac{N(s^2-1/c)}9,\qquad
 Q_0\le \frac2{\sqrt c}+\frac6D+3\sqrt{6/D}.
\end{equation}
The former follows from $3\Tr D=N(s^2-P_3(1/D))$.
For the latter invert the two Fourier bounds of
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} for $V$ and use
$d(\nu)\le2+\sqrt{6D}$. We have $s\ge5/24$ by the
two lists, so $c\le92$.

First suppose the negative triple is $(4,6,12)$.
If three ramifies, $c=63$ in the given range.
Then $s\le2/\sqrt{63}$ forces $f=6,h=8$.
In \eqref{eq:triheight} use $N\ge8^3c^2$ by
the order discriminant and $8\mid D$. Thus
$Q_0<.347$ whereas $Q_0\ge5/12$.

If three is unramified and $f=6$, the $f$-row at
three must pair with the $h$-row. Indeed if it
pairs with a dimension factor by Proposition~\ref{li:conductor},
then three splits and $v_3(D)=1$. The three values
of $3/D_i$ have the same residue since the vacuum
units take value one at the $f$-row. The other two
dimension rows would require the $h$-row by the
pole of their reciprocal sum. In that event
$v_3(h)=1$ and this rational row cannot take two
partners. Thus $v_3(h)=1$ and $h/3\equiv1\bmod3$
by the mass of the pair. This gives $h=48$ or
$h\ge120$ since $8\mid h$. At $48$ the fixed entries
of the $h$-row are divisible by six by matching with
the $f$-row, whose fixed entries vanish by its length.
The two free values have absolute values $1,2$ and
just one fixed entry has absolute value six, again by
length. Hence $b'\le14$ and $Q_0\ge3/8$. Here
$31\le c\le40$ so $N\ge48^3c^2$, giving $Q_0<.368$.
At $h\ge120$ we have $Q_0\ge2/3-\sqrt{8/120}>.408$
by Parseval. For $f\ge18$ instead, $h=8$ is necessary
and $Q_0\ge1-1/18-1/6-1/4$. In both cases
$s\ge5/16$ and $N\ge24^3c^2$, giving $Q_0<.384$.

Now take $(4,8,8)$. We need $f=8$, $h=16,32,48$
by the valuations and $s\le2/\sqrt{31}$. For $h=16$
the norm of the rotation on the normalized sum gives
$b'\le6$, and for $h=48$ Parseval gives $b'\le18$.
At $32$ we have $b'\le14$ by Parseval and the
congruence modulo four. The possibility $(b,b')=(2,14)$
violates
\[
 \gamma(3-\gamma)\ \ge\
  3\left(\frac38+\frac{(b-2)^2}{f^2}
                     +\frac{(b'-2)^2}{h^2}\right),
 \qquad\gamma=1+Q_0-2s .
\]
This is the compression $0\le I+V-2S\le3I$ on
upper triangular invariants, as in \eqref{eq:twozgamma},
keeping the normalized vacuum sum and the other
induction orbits. Hence $Q_0\ge3/8$ in all cases.
By \eqref{eq:triheight}, $D<250000$. On the other
hand $N\ge h^3c^2$ since $c=31$ or $37$.
Substitution with the actual $s$ excludes $h\ge32$
and also $c=37$.

At $c=31,h=16$ we have $N<35\cdot10^6$.
Use the primitive reciprocal $Z=L/D$ and symmetric
functions $A,B,C$ of Section~\ref{sec:oddcubic}.
Here $C=1,31,31^2$, $16\mid L$, $N=L^3/C$ is
divisible by $31^2$ and $A=5L/16$. For
$0<3B\le A^2$ with $C\mid B$ use $B^2>3AC$,
the first two divisibilities of \eqref{eq:ncctraces}
and positive square discriminant divisible by $31^2$.
There is no polynomial, by \rankfile{checks/threestatic.py}{\texttt{threestatic.py}}.

\paragraph{The four short conductors.}
It remains to treat $7,9,13,19$, with two inert.
Put $a_0=\min(f,h)$, $F_0=\max(f,h)$.
As in \eqref{eq:twozheight} the operator $2S+V$
gives
\[
 2s+Q_0\le2\sqrt{3/c}+12/D+3\sqrt{6/D}.
\]
By Parseval $Q_0\ge1-\sqrt{16/a_0}$. Since $D\ge a_0$,
substitution at $512$ gives $a_0<512$.

We adapt the height bound of Lemma~\ref{lem:nccheight}
to the positive rows. Use its unit
exponents $x,y$ for $N/D^3$, set $m=\gcd(x,y)$ and
put $n=L/(F_0\delta)$. At two we already have
$v_2(D)=\max(v_2(f),v_2(h))$. At every odd prime
one can use just the positive rows, separated from the
negative rows by $g$. The three trace divisibilities
\eqref{eq:ncctraces} hold without any change, since
the forgotten translates take value one at all
complementary characters. The same argument with
\cite[Lemma~9.15]{R7} therefore gives
\[
 n\le 9\cdot19\cdot67^4 a_0m^2<2^{42}m^2.
\]
Here $a_0$ is even, hence $a_0 A\equiv-z\bmod F_0$
with $z=a_0 n\delta$. As in that lemma,
\[
 F_0\mid 3z(27Ca_0^3+z^3),\qquad
 z<2^{56}m^2,\qquad L<2^{274}m^{10}.
\]
Since $3^m<N\le L^3$ we obtain $m<1024$ and
$L<2^{400}$.

Use the same four integral bases and unit ranges as
in Section~\ref{sec:nccubic} with $400$ replacing
$360$, imposing $A$ odd by \eqref{eq:tristatic}.
For the divisors $L>2A$ given by \eqref{eq:ncctraces}
use $8\mid L$, $Cc^2\mid L^3$ and $c(A^2-3B)\le L^2$.
Take $f,h\mid L/\delta$ in \eqref{eq:tristatic},
requiring only $f\ge3$ initially. There are $5,5,1,0$
possibilities in the four fields. The square test
\eqref{eq:tridet} and $6\mid f$ when $v_2(f)=1$
exclude them all, as verified in \rankfile{checks/threestatic.py}{\texttt{threestatic.py}}.
This proves Theorem~\ref{thm:tristatic}.\qed%

\subsection{The quartic projection}
\label{sec:trifour}
Assume $k=4$. We first give an arithmetic reduction that
does not require any information on the negative table.
There is a single further positive character in each
order. Denote it by $\lambda$, with codegree $f$ in the
ordinary order and $h$ in the signed order. Both rows are
rational since the four dimension rows form a full orbit
in either order. Put
\[
 p=1/D,\quad q=1/E,\quad s=\Tr_K p=1/2-1/f,\quad
 t=\Tr_K q=1/2-1/h,\qquad \Delta=\disc K .
\]
Use the same notation in a positive conjugate with $D=E$.

\begin{lemma}\label{lem:tripos}
We have $f\mid h$, and for $(J,l)=(D,f),(E,h)$
\begin{equation}\label{eq:trifourdet}
                N_K(J)=2l\Delta r^2,\qquad r\in\Z_{>0}.
\end{equation}
In particular $f\ge8$, with the possible exception of
$f=5$ in a cyclic field with quadratic conductor divisible
by forty.
\end{lemma}
\begin{proof}
Use the projected unit coefficient as in
Lemma~\ref{lem:tridescent}. The value of the ordinary
Perron restriction on the extra signed character must
be $h/f$, hence an integer.

Write $(1,u,v,x,y)$ for the extra row on $1,P,Q,X,Y$.
The projection of this basis by $(1+g)/2$ has Gram
determinant $1/8$. The kernel of dimension on that
lattice has primitive generator
$(2,2u,2v,x,y)/c$, where $c=\gcd(2,x,y)$.
Its squared length is $l/c^2$. The projected image under
dimension therefore has determinant $c^2/(8l)$ for the
form $\Tr_K(zz'/J)$, where $z,z'$ are two arguments.
This is $\Delta i^2/N_K(J)$ with $i$ the index of
the dimension order. This proves \eqref{eq:trifourdet}
with $r=2i/c$.

To bound $f$, compress $2S$ on ordinary induction labels
to the normalized sum of the four dimension labels, the
extra positive label and $B/\sqrt3$ in that sector.
Put $n=2-a$ and let $z$ be the entry before compression
from the ordinary Perron label to the extra label.
It is a positive integer divided by $f$, by reciprocity.
The matrix is
\[
 M=\begin{pmatrix}
 1/2-z&2z&1/\sqrt3\\
 2z&(1+n)/2-4z&(1-n)/(2\sqrt3)\\
 1/\sqrt3&(1-n)/(2\sqrt3)&(3-a)/6
 \end{pmatrix}
\]
by \eqref{eq:triangles}, the induction sum and translation
of the rational entry $z$. As in \cite[Lemma~2.8]{R7},
$2M^2\preceq I+M$. Indeed the three vectors on normalized
$J$-pair sums are real and invariant by charge conjugation,
and projecting the $S$-images onto them retains only
twist one. Use $STS=T^{-1}ST^{-1}$ and bound other real
parts of twists below by $-1$. In the positive setting
use the single labels and $S$ itself.
Thus $\det(M+I/2)\ge0$. Four times this determinant is
$5-21z,3-13z,1-5z$ respectively. This gives $f\ge5$.

At each odd prime $p_0\equiv3\bmod4$, inertia has order
at most two. Hence the norm of a $d$-number and the field
discriminant have even valuation there. This removes six
and seven. At five the same reasoning applies unless
inertia has order four, requiring a cyclic field and
ramification of its quadratic subfield at five. Finally,
if inertia at two has order at most two the same two
valuations are again even, excluding odd $f$. Thus for
$f=5$ the cyclic quartic character also has square
ramified at two, of conductor eight there.
\end{proof}

\paragraph{A moment bound in both orders.}
For the signed second indicator class $\nu$ put
$y=e(\nu)/E$ with $e$ the signed dimension character.
Write $Q_0=\Tr_K y$. We claim
\begin{equation}\label{eq:trifourmoment}
                t+Q_0\ge1,\qquad a\in\{1,2\}.
\end{equation}
In the proof of \cite[Lemma~7.1]{R7} take the normalized
sum of four signed dimension plus vectors. In its $S$-image
the first two twist moments are $t,Q_0$. The mass at twist
minus one is at least $1/(3+a)$ by the same computation as
in \eqref{eq:twoqt}, with $w^-$ of squared norm $3+a$.
At twist one take the union of the ordinary induction
positions and the support of $w^+$ in this sector, including
their translates. Use $u=1/f$ and let $v$ be the sum of
the averages of reciprocal codegrees on the $a$ shared
negative labels. They occur singly by the squared norm.
There are $n=2-a$ copies of the extra positive label.
The remaining squared norm of $w^+$ is
$e_a=5-2a-n^2$, with $e_0=1,e_1=2,e_2=1$.
Cauchy--Schwarz thus gives the following lower bound for
the mass at one:
\[
 L=(1/2-u)^2+4u^2+
     4\left(\frac{v^2}{a}+\frac{(1/2-v)^2}{3-a}\right)
        +\frac{4(1/2-nu-v)^2}{e_a}.
\]
For $a=0$ set $v=v^2/a=0$. Here the pair coordinates
on $w^\pm$ have scalar product one with the respective
multiplicity vectors up to the choice of sign at minus
one. This follows from the equal half weights at the
vacuum, translated and summed with factor $1/2$.
The same argument works in the positive center.

At $a=0$ we have $f$ even by the sum of the entries from
$\lambda$ to $B$ in the preceding matrix. Thus $u\le1/8$
and $L=21u^2-9u+19/12>2/3$, impossible. For $a=1,2$
the unrestricted minima in $u,v$ are respectively $31/52$
and $3/5$. The squared weights are rational by the trace
formula. Averaging the twists as in Proposition~\ref{li:constant},
the trace of $\theta+\theta^2$ is at least $-1$ after
normalization, with value zero at $-1$. Consequently
$t+Q_0\ge3L+1/(3+a)-1$, proving \eqref{eq:trifourmoment}.

\paragraph{Two small reciprocals.}
Maximize $E$ by transport and number embeddings from zero.
For the positive case take $E=D$. As in
\eqref{eq:ncqproj}--\eqref{eq:ncqlayer}, at conductor
$d$ we have
\[
 d|\widehat p|^2\le(d,2),\quad d|\widehat q|^2\le(d,4),
 \quad d(2|\widehat p|^2+|\widehat q|^2)\le4,\quad
        |\widehat q|+|\widehat y|\le2/\sqrt d .
\]
At five use also
$\sqrt5\,|\widehat q+\widehat y|\le2(1-5|\widehat p|^2)$.
In the positive case use $|\widehat p|\le1/\sqrt d$
and Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} instead.

Assign the character with kernel $\{0,j\}$ to a difference
$j$ of order two, and a faithful character to one of order
four. Use $m=1,\sqrt2$ respectively. On $r=q_0+q_j$,
Fourier inversion and \eqref{eq:trifourmoment} give
\begin{equation}\label{eq:trifourpair}
  1\le t+Q_0\le m|\widehat q+\widehat y|+6r+2\sqrt{6r}.
\end{equation}
Indeed the projection of the unit to the two rows has
squared norm $r$ and coordinate $r$ at each line, so
$y_0+y_j\le2r+\sqrt{6r}$ by the six other positions.
The two line indicators are one by the trivializable
pointed associator. Since $2m/\sqrt d\le2/\sqrt5$
and is at most $2\sqrt{2/15}$ away from five,
\[
            E_j<5000,\quad E_j<1000\ \text{away from five}
                           \qquad(j\ne0).
\]
Use $r\le2q_j$ and substitute $.0004,.002$ respectively.

\begin{lemma}\label{lem:trifourheight}
If there is no pseudo-unitary conjugate,
\[
       N_K(D)\mid N_K(E),\qquad N_K(E)<10^{64},
                 \qquad D_j<1250000\quad(j\ne0).
\]
\end{lemma}
\begin{proof}
Put $\alpha=E/D$. This is an algebraic integer with
strict minimum $\alpha_0<1$ by Propositions~\ref{li:descent} and~\ref{li:fields}.
Indeed the proper subcategories are integral by
Proposition~\ref{prop:shortbase} and the line action.
The restriction of a nontrivial vacuum translate would
have irrational ordinary dimension $D/\sigma(D)$.
This is a nontrivial positive unit different from one
by trivial universal grading. In particular all four
$\alpha_i$ are distinct and less than $2500$.

For an involution $j$ take the difference of the columns
with values $\alpha,j(\alpha)$ as in
Lemma~\ref{lem:ncqheight}. The extra positive row
cancels. Project by $(1+g)/2$ to get
$2\Tr_K((\alpha-j(\alpha))\alpha^i/E)\in\Z$
for $0\le i\le3$. Thus for the minimal polynomial
$P_\alpha$, $E$ divides
$2(\alpha-j(\alpha))P'_\alpha(\alpha)$.
Take norms and use $16\cdot2500^{16}<10^{64}$.
Finally for the remaining indices $i,l$ outside $0,j$,
\[
   1\le N_K(\alpha)<\alpha_j^2\alpha_i\alpha_l,\qquad
   D_j<E_j\sqrt{E_i E_l}/4
\]
using $p_i p_l<1/16$. Apply the three bounds on $E_j$.
\end{proof}

\paragraph{The middle conductor.}
Write $A\le B\le C$ for the conductors of the three
nonconstant modes, temporarily using $B$ for a conductor.
We claim that $B<625$. Otherwise, as in the proof of
\eqref{eq:ncqrelative}, take the involution $j$ at $A$.
Now $\Delta=ABC$ and
\[
 p_0\le q_0\le\sqrt[3]{4/(.3\cdot10\Delta)}<.009 .
\]
The differences $q_j-q_0,|q_i-q_l|$ are at most
$2/\sqrt B\le.08$ by inversion. Hence $q_i,q_l>.06$
and
\[
 q_0\le1/(.06\sqrt{10\Delta})<.0038,\qquad q_i,q_l>.066 .
\]
For $p$ the two differences are at most $\sqrt{2/B}<.057$.
Thus $\max(p_i,p_l)<.279$ and
$P=|\widehat p_A|\ge s-4p_0-2\sqrt{2/B}>.17$.
This requires $A<70$.

Without descent \eqref{eq:trifourpair} gives
$q_j>.001,.0015,.003,.004$ at $A=5,8,\{12,13\},\ge17$
respectively. At five use $P>.17$ in the stronger bound.
In all four ranges \eqref{eq:ncqrelative} now gives
\[
             625/\sqrt A\le\frac{.057\cdot.279}{.066q_j}
                              <625/\sqrt A.
\]
In a positive conjugate $A\ge40$ would already contradict
$P>.17$. Hence $s\ge.375$. Now $p_i,p_l>.14$ by the
difference bounds $1/\sqrt B$. For $2S+V$ with $V=ST^2S$
the cost at $A$ is at most $.895$ by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, using $2/\sqrt A$ at five and even
$A$, and $3/\sqrt A$ otherwise. Pair inversion gives
\[
 1.375\le2s+Q_0\le.895+8r+2\sqrt{6r},\qquad p_j>.0035.
\]
Hence $D=N_K(D)p_i p_l p_j>2140$. But inversion at
zero alone gives
\[
 1.375\le2s+Q_0\le.895+6/25+16/D+4\sqrt{6/D}<1.375.
\]
This proves the claim.

\paragraph{Field selection.}
For reproducibility we give the details of
\rankfile{checks/trifour.py}{\texttt{trifour.py}}. Take the conductor triples as in
Section~\ref{sec:ncquartic}. Put $f_*=8$ except that
$f_*=5$ is used for cyclic fields with $40\mid A$.
Use $s_*=1/2-1/f_*$, $N_*=2f_*\Delta$.
Start with $z=\sqrt[3]{4/(s_* N_*)}$ as an upper bound
on $q_0$. For each $j\ne0$ take as lower bound $r_j$
on $q_0+q_j$ the larger of
\[
 \frac{s_*-m\sqrt{(d,4)/d}}2,\qquad
 \max\{r\in10^{-6}\Z\cap[0,.1]:
               2m/\sqrt d+6r+2\sqrt{6r}<1\}.
\]
Repeat four times
\[
   w_j=\max(r_j/2,r_j-z),\qquad
                 z\gets\min(z,1/(N_*\prod_{j\ne0}w_j)).
\]
Use inversion with $p_0\le q_0\le z$ to require
\[
 s_*\le4z+\sum_d\sqrt{(d,2)/d},\qquad
 1\le12z+4\sqrt{6z}+\sum_d2/\sqrt d .
\]
For a positive conjugate the first bound uses
$1/\sqrt d$ instead and one has
$1+s_*\le16z+4\sqrt{6z}+\sum_d3/\sqrt d$.
At $A=13$, $B=C$, one can replace this last sum by
$2/\sqrt{13}+2\sqrt{5/B}$, using the phases at two
for $2S+V$.

If the positive test fails, use \eqref{eq:ncqrelative}
for each involution $j$, bounding the denominator below
by $w_j\min(w_i,w_l)$. With $P_d=\sqrt{(d,2)/d}$,
the numerator is bounded by
\[
 \frac{P_b+P_c}2\cdot\frac{P_d+\max(P_b,P_c)}2
\]
in a biquadratic field, for the other two conductors
$b,c$. In a cyclic field use
$P_B(P_A+\sqrt2 P_B)/2$. These follow by inversion on
the differences from $p_0$. All roots in the field
tests are rounded outwards on a $10^{-8}$ grid.
There remain $319$ biquadratic and $58$ cyclic fields.

For $(40,80,80)$ there are two fields. Indeed an even
quartic character with square of conductor $40$ takes
either primitive fourth root on $5$ modulo $16$, and
either on a generator modulo $5$. The latter character
is odd, so the former must be odd too. This gives two
choices up to simultaneous inversion. Both are realized
by taking $u=\sqrt{10}$ and
\[
  \alpha^2=10+bu,\qquad \beta^2=10-bu,\qquad
  b=1,3,\qquad \alpha,\beta>0 .
\]
The norms $90,10$ of the radicands are nonsquares.
Since $\alpha\beta$ is $3u,u$ respectively, the map
$u\mapsto-u$, $\alpha\mapsto\beta$ sends $\beta$
to $-\alpha$, giving a cyclic quartic field.
The trace matrix of $1,u,\alpha,\beta$ is diagonal
with entries $4,40,40,40$, so only $2,5$ can ramify.
The square of a faithful character cuts out $\Q(u)$,
forcing conductors $16$ at $2$ and $5$ at $5$ for
the character itself. Finally the quotient of the two
positive-sign radicands is $(7+2u)/9$. If $7+2u$
were a square in $\Q(u)$, twice the rational part
of its square root would have square $14\pm6$,
which is impossible. Thus the fields are distinct.

The cyclic calculation uses the same \rankfile{checks/quartic_field.py}{relative unit certificates} as in
Section~\ref{sec:ncquartic}, with the additional witnesses
in \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}, verified there. In
$\Q(\sqrt{10})$ the least positive unit greater than one
of norm one is $19+6\sqrt{10}$, by direct inspection
of the first six possible positive second coefficients.

\begin{proposition}\label{prop:trifourfinite}
Under the assumptions of this subsection a positive
conjugate exists, and $D>10^{10}$.
\end{proposition}
\begin{proof}
We describe the bounded part of \rankfile{checks/trifour.py}{\texttt{trifour.py}}.
As in Section~\ref{sec:ncquartic}, use the quartic ray
algorithm of \cite[\S10.5]{R7}, first with $E\le10^{64}$
and the nonprincipal bounds $1000,1000,5000$, lowering
the last to $1000$ in the absence of conductor five.
This gives $167485$ ray iterations.

For either dimension $J=mW$ put $n=N_K(W)$,
$A=4n\Tr_K(1/W)$. Use
\[
 A/(2n)<m\le5A/(6n),\qquad
 l=\frac{4nm}{2nm-A}\in\Z,\quad l\ne6,7.
\]
For each involution $j$ and $R_i=W/i(W)$ use the
scale gcd of \cite[\S10.6]{R7}, doubling the trace
numerators before taking the gcd. Indeed for $0\le b_u\le3$
the numbers
\[
  2\Tr_K\left((i(1/W)-ij(1/W))\prod_{u\ne0} R_u^{b_u}\right)
\]
are integral multiples of $m$, by the projected unit
coefficient on differences of induction units multiplied
by induction units. On the extra row all these units
have coordinate one, by \cite[(2.4)]{R7}. Use both
cosets of $j$. For a repeated dimension $E$ the bound
$m\le5000$ suffices without this gcd, since the largest
conjugate then repeats and the maximum for a totally
positive integer is at least one. Require
\eqref{eq:trifourdet}, the single-order Fourier bounds
on $p,q$ above and
$2\Tr_K(R_i^2/J)+2/l\in\Z$. On $E$ impose $h\mid E$.
There are $64$ remaining signed dimensions in $19$ fields.

In each of these fields compute $D$ in the same way,
using the largest remaining signed norm in the field
as leading and norm bound, and the nonprincipal bound
of Lemma~\ref{lem:trifourheight}, allowing only distinct
conjugates. Pair the answers requiring $f\mid h$ and
the joint Fourier bound on $p,q$. At equality $D=E$
use the positive bound. Otherwise require $E<D$,
$\alpha$ integral with strict minimum at zero, and
$2\Tr_K(q\,i(\alpha))-2s\in\Z$ for each $i$.
There remain twelve equal pairs and two unequal pairs.

For the last test use $J=E$, taking the positive case
when equal. In $\mathcal O_K\oplus\Z$ put
\[
   \langle (x,a),(y,b)\rangle=\Tr_K(xy/E)+ab/h.
\]
Intersect the lattice with the conditions of pairing
half-integrally with every $(R_i,1)$. Use $(1,1)$ and
four mutually orthogonal vectors also perpendicular
to it, of squared lengths $1/2,1/2,1,1$ in the order
$P,Q,X,Y$. Enumerate on these spheres as in
Section~\ref{sec:ncquartic}. Require positive first
coordinates at the chosen embedding, greater than
one in the positive case. On $X,Y$ require their
squares in $K$ to be divisible by two, by the relative
product over $1+g$, also for the positive lifts
upstairs. Triple products paired with the unit are
integral if any factor is fixed, half-integral
otherwise, and nonnegative in the positive case.
Indeed the product with a fixed factor absorbs the
projection $(1+g)/2$. This leaves $43$ projected bases
counted over the fourteen pairs.

Try all second indicator classes on this basis,
with coordinate two at the unit, $0,\pm2$ on the free
pairs and $\pm1$ on each fixed object. The latter are
self-dual since all five positive rows are real.
If $b=\lambda(\nu)$ then $Q_0=1-b/h$ by the line signs.
The normalized sum in \cite[Lemma~7.1]{R7} has image
under $V$ with coefficient $Q_0$ on the same sum and
$2b/h$ on the extra row. Thus $0\le5b\le2h$.
For unequal dimensions use
\eqref{eq:ncqlayer}, including the extra bound at five.
In the positive case use
\[
  \sqrt d\,|\widehat y|\le1\ (d\text{ odd}),\qquad
  \sqrt d(2|\widehat p|+|\widehat y|)\le2\ (4\mid d),
      \qquad \sqrt5\,|\widehat p+\widehat y|\le3/2\ (d=5),
\]
from Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. Two choices remain, both
positive at $(5,8,40)$ with $f=8$ and $D>10^{10}$.
Outside the norm bound in the positive case we have
$D>10^{64}/5000^3$ by \eqref{eq:trifourpair}.
Lemma~\ref{lem:trifourheight} now gives both assertions.
\end{proof}
\subsection{The negative projection at high norm}
\label{sec:triblock}
We continue with $k=4$, now in a positive conjugate by
Proposition~\ref{prop:trifourfinite}. Thus $f=h$,
$s=t$ and $D>10^{10}$. In particular the inversion
error at the distinguished embedding for $jS+V$,
$0\le j\le2$, is bounded by
$16/D+4\sqrt{6/D}<10^{-4}$ as in
Section~\ref{sec:trifour}.
Some of the following arguments work also in degree two.

\begin{lemma}\label{lem:trimoving}
In a positive conjugate of degree $k=2$ or $4$, suppose
a negative codegree is irrational. Up to changes of
representatives the negative table is
\begin{equation}\label{eq:triminus}
 P^2=1,\qquad PQ=Q,\qquad Q^2=1+P+nQ,\qquad
        0<n\in2\Z .
\end{equation}
The moving pair is over the field of discriminant eight
or twelve. At $k=4$ and discriminant twelve one has $n=2$.
\end{lemma}
\begin{proof}
A cubic orbit cannot occur by Theorem~\ref{thm:trineg}.
An irrational codegree therefore has a conjugate and
each of the three rows is real, since their codegrees
are distinct. On the projection use the codegrees
divided by two, so the basis $1,P,Q$ is orthonormal.
Write the rational row as $(1,x,y)$, with
$r=x^2+y^2$, $b=1+r$. Here $r>0$ by the mass and
$\gcd(x,y)=1$ by evaluation on $P^2$. The other two
rows have the form
\[
      \left(1,\frac{-x+yt}{r},\frac{-y-xt}{r}\right),
      \qquad tt'=-b,\qquad j=t+t'\in\Z ,
\]
since $t$ is the evaluation on $yP-xQ$. Their codegrees
after division by two are $G=(2b+jt)/r$ and $G'$.
Consequently
\[
 GG'=b(4b+j^2)/r^2,\qquad
 G/G'+G'/G=2+j^2/b.
\]
These are integers, the latter by the $d$-number
condition. Thus $b\mid j^2$ and $r^2\mid 4+j^2/b$.

For $d$ the discriminant of the pair, the positive
projection estimate of Theorem~\ref{li:fourier} gives
\begin{equation}\label{eq:triminusd}
   \frac{k d}{2}\left(\frac r{2b}\right)^2
                   \frac{j^2}{4b+j^2}\le1 .
\end{equation}
Indeed the moving reciprocal difference has square
$(r/(2b))^2 j^2/(4b+j^2)$. At degree two the inequality
is strict since the two dimension codegrees differ.

For $r\ge5$ the last fraction is at least $1-4/r^2$,
so $d=5$ and $r\le10$. Primitivity leaves $r=5,10$.
These give $b=6,11$ respectively, with an odd prime
other than five dividing $b$ just once. The valuation
of $4b+j^2$ there is one, impossible.
For $r=2$ we have $6\mid j$, so $d\le12$, with equality
only for $k=2, |j|=6$ and equality in \eqref{eq:triminusd}.
But the field must ramify at three since $b=3$.
There are no other primitive values before five except
$r=1$.

Choose $(x,y)=(-1,0)$ at $r=1$. Now the two other
$P$-entries are one and the two $Q$-entries have product
$-2$. This gives \eqref{eq:triminus}, with $n=|j|$
even. For $n=2$ the discriminant is twelve, and $n=4$
gives equality at $k=2$, already excluded. For $n\ge6$
we have $d<20$ and at $k=4$ even $d<10$.
The equation $(n/2)^2+2$ equal to a square times
a squarefree radicand rules out the odd discriminants
$5,13,17$ by reduction modulo four. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:trishared}
In degree four there is a unique negative row of
codegree four, denoted $A$. It is shared with $w$,
and $a=1$. On the negative projection we have
\eqref{eq:triminus}, also allowing $n=0$ and
$Q^2=-(1+P)$ at zero. The indicators on $P,gP$ agree.
\end{lemma}
\begin{proof}
When the three codegrees are rational, use the table of
Section~\ref{sec:twolines}. Three sixes would exchange
the free pairs under duality, whereas the positive
projection has all five characters real. For irrational
codegrees use Lemma~\ref{lem:trimoving}.
Thus $A$ exists and is unique. Use $A(P)=-1,A(Q)=0$.
In all cases Lemma~\ref{lem:triqq} gives indicator one
on $P,gP$.

If the two remaining negative labels are both shared
and $A$ missed, the twist-one estimate before
\eqref{eq:trifourpair} gives
\[
    L\ge1/5+4(1/16+1/32)+4/16>1-1/5
\]
since the reciprocal mass of the other two is $1/4$.
If exactly one of them is shared they are distinguished
by the rational multiplicities. This is possible only
for codegrees six and twelve. Indeed the two eights in
the rational table are also conjugate as characters.
It remains to exclude the triple $4,6,12$.

Write $C,H$ for the six and twelve. At two the
valuation-one axis $C$ requires just one partner by
Proposition~\ref{li:conductor}. The two reductions at $A,H$ agree and differ from
that at $C$. For the block sum $v$ at $C$,
\[
                (v,m-w)=2(v,B)=2
\]
by \cite[\S3.2]{R7}, since $SB$ has dyadic twist
support. If its partner is a dimension factor it thus
has degree at most two. It is totally ramified with
maximal order and trace dual the maximal ideal
by Proposition~\ref{li:conductor}. As $4\mid D$, the only
possibility has degree two, different exponent three
and $v_2(D)=2$. Then $v_2(\Delta)=6$ by the Galois
property. The determinant formula in the proof of
Lemma~\ref{lem:tripos} forces $c=2$ and $v_2(f)=1$
since $v_2(N_K(D))=8$. Both fixed entries of $\lambda$
are even. In its reduction the negative table then
gives $P=1$ and the length gives $Q=1$, so $\lambda$
would also be in this block. This is impossible.

Thus $v=C+\lambda$, $v_2(f)=1$ and the block equation
requires $w_C=w_\lambda=0$. In particular $A,H$ are
shared. Put $Z=w^+-A-H$, a single label. Since
$Z-C$ is fixed by $S,T$, we have
$S_{\lambda Z}=S_{\lambda C}$. Now
\[
 S_{\lambda A}=S_{CA}=0,\qquad
 S_{\lambda C}=-1/6,\qquad S_{\lambda H}=2/3 .
\]
Indeed use $Sm=m$ and $SB=(m-w)/2$ at $A$, then
\cite[\S3.2]{R7} on $A$ against the block $v$.
At $C$ use the same two sums with the four entries
$1/6$, and finish with $SB$ at $\lambda$.

The entries $V_{1,C},V_{1,H}$ vanish by
Lemma~\ref{lem:triqq} with $n=1$.

By Proposition~\ref{li:rotation} applied to $v$,
$V_{1,\lambda}=1/f+1/6$. Since $V$ fixes $B$ and $m$,
we obtain
\[
 V_{\lambda\lambda}=1/3-4/f,\qquad
 S_{\lambda\lambda}=1/2-4/f.
\]
On $Se_\lambda$ the mass at twist one is at most
$(1+V_{\lambda\lambda})/2$, by averaging the second
power. But the four dimension positions, $\lambda$,
$C,Z,H$ alone require
\[
   4/f^2+(1/2-4/f)^2+2/36+4/9
                        >2/3-2/f ,
\]
since $1/12-2/f+20/f^2>0$. This excludes the triple.
\end{proof}

\begin{lemma}\label{lem:trieight}
In the remaining quartic case $f=8$,
$\lambda(\nu)=2$ and $v_2(D)>3$. Up to changing the
names of the fixed objects, the extra row and
dimension satisfy
\[
     \lambda(P)=\pm1,\quad\lambda(Q)=0,\qquad
     \{\lambda(X),\lambda(Y)\}=\{0,\pm2\},
          \qquad d_X=d_P\pm1\quad(\lambda(X)\ne0).
\]
\end{lemma}
\begin{proof}
Put $b=\lambda(\nu)$. On the extra label,
\[
          S_{\lambda\lambda}=1-4/f,\qquad
          V_{\lambda\lambda}=1-4b/f .
\]
Use $Sw=m-2B$, $VB=B$ and $w_\lambda=1$.
By \cite[Lemma~3.11]{R7} one has $I+V-2S\succeq0$
on upper triangular invariants, so $b\le2$. At odd
$f$, $b=1$ by the coprime indicator formula. For
even $f$, rotation parity gives $b=0,2$.
At zero $Ve_\lambda=e_\lambda$, so $Se_\lambda$
has twist support in $\{\pm1\}$. At two the compression
of $I+V-2S$ vanishes at $\lambda$. In the local
eigenvalue calculation of \eqref{li:trivial}, the eigenvalues
of $S,V$ are $(a c,b_0 c)$ for
\[
  (a,b_0)\in\{(1,1),(-1/2,1),(0,-1),(0,0)\},
                  \qquad -1/3\le c\le1 .
\]
Equality requires $c=1$ and the first or third pair.
Thus there are only odd local invariants and at two
only the trivial and exact level-four parts. The latter
has $S$-image supported at $\pm i$ by the second
moment. At either value of $b$ the even $f$ is therefore
a power of two by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.

On $2S+V$ inversion gives
\[
       2-(2+b)/f\le\sum_d H_d(2,1)+10^{-4},
\]
using the notation of Section~\ref{sec:ncquartic}.
Except at $(5,15,15)$ the sum is less than $1.92$. In a biquadratic field
the first three possible conductors below thirteen are
$5,8,12$. At five or even $d$ the cost is $2/\sqrt d$,
at thirteen it is $2/\sqrt{13}$, and at odd $d\ge17$
at most $3/\sqrt d$. In the cyclic case at $A=5$ the
faithful cost is at most $\sqrt{5/15}$ for odd $B$.

For explicit bounds, if $A\ge17$ and $B\ge24$ the
sum is at most $3/\sqrt{17}+6/\sqrt{24}$, improved
by using $3/\sqrt{29}$ in place of $3/\sqrt{24}$
for the last two. For $A\le13$ and $B\ge40$ use
$2/\sqrt5+6/\sqrt{40}$. For the intervening pairs take
\[
 A,B\in\{5,8,12,13,15,16,17,20,21,24,28,29,33,35,37,39\}
\]
and form the conductor triples as above. For the cyclic
triple at seventeen the faithful character takes value
$-1$ at two since two has order eight modulo seventeen.
The largest sum outside the exception is attained at
$5,8,40$. For $(5,15,15)$ the faithful phase at two
is imaginary. In this case use $S+V$ instead, giving
\[
 3/2-(1+b)/f\le 1.5/\sqrt5+2\sqrt{2/15}+10^{-4}<1.402 .
\]
If two is totally ramified all conductors are even.
The sum is then at most $2/\sqrt8+4/\sqrt{16}$
by the first three even quadratic conductors $8,12,24$
and the minimal faithful conductor sixteen at full
dyadic inertia.

It follows that $f<51$. For $f$ odd or $f=16$ we need
total ramification at two by \eqref{eq:trifourdet}.
The stronger bound excludes sixteen and requires $f\le10$
at odd $f$. For five even $A\ge40$ is necessary by
Lemma~\ref{lem:tripos}, and the sum is then below one.
This leaves $8,9,32$.

Take the relative center at $\langle g\rangle$,
as in \eqref{eq:twoznorm}. On $z=-1,\widetilde g=1$
there are four rows with labels $A,\lambda,Z,Z'$,
where $Z,Z'$ are the two extra labels of $w^+$.
All four have multiplicity one and the first two are
rational, by the modular product description and
Galois symmetry. Exactly one fixed simple has commuting
left and right actions, so the projected basis has
weights $2,2,2,1$ in the character length formula.
The row for $A$ has normalized codegree four, and
so, up to interchanging the two free nonline positions
and signs, has entries $(1,-1,0,0)$. The relative row
for $\lambda$ must therefore have
\[
                      f=4+2u^2+v^2,\qquad u,v\in\Z .
\]
This excludes nine and thirty-two by inspection.

In the original row both fixed entries of $\lambda$
are even, by the length modulo two and the forced
even entry on the simple with negative commutator
by Lemma~\ref{lem:gap}. Indeed that simple's square
has even coefficients on both fixed simples and equal
coefficients on either free pair. Hence its value
squares to zero modulo two. The negative table
modulo two then gives the free parities $1,0$. At
length eight we obtain the row in the statement
and the dimension relation by orthogonality.
The signs of the indicators on $P,gP$ agree, so
$b=2\bmod4$. Finally $S_{A,\lambda}=0$ from the
two induction sums at $A$. The rows of dimension
and $A$ coincide in residue at two by the negative
table and divisibility of the squared fixed dimensions
by two. Hence $D/8=\dim\lambda$ has positive valuation.
\end{proof}
\subsection{Two short columns in the quartic case}
\label{sec:triroots}
Write
\[
 M=\sum_{i=0}^3 P_i,\quad B=A+C+C',\qquad
 m=M+B+\lambda,\qquad w^+=A+\lambda+Z+Z',
\]
where $P_i$ are the four dimension labels and $A$ is
the negative four. We retain the basis notation $P,Q$
for the free pairs. Set $e=v_2(D)>3$.

\begin{lemma}\label{lem:tripairsign}
The second indicators agree within each free pair.
All eight labels of $w$ occur singly.
\end{lemma}
\begin{proof}
Only $Q$ needs the first assertion. Suppose the two
signs differ. Then $Q^*=Q$ and in \eqref{eq:triminus}
the two remaining negative entries on $Q$ have sum
$n$ and product $-2$. Write $r=\sqrt{n^2+8}$.
On their labels the second rotation entries are
$\pm1/r$, since the codegrees are $4+2q^2$ for
$q$ the corresponding value. In particular $r\in K$
by \cite[Lemma~7.1]{R7}. Their reciprocal codegrees
differ in absolute value by $n/(4r)$. This includes
$n=0$, with $r$ irrational. Take the quadratic mode
of the row pair, of conductor $d=8$ or $12$ by
Lemma~\ref{lem:trimoving}. Apply Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}
to $2S\pm V$ from this normalized mode on the four
vacuum positions, projecting only to $C,C'$. Choosing
the sign to add the differences gives
\[
       2\big(n/(2r)+2/r\big)^2\le4/d ,
\]
impossible even at eight.

A repeated label could occur only in $w^-$, which
would be a single double. The summand
$z=\widetilde g=-1$ in the relative center of
Lemma~\ref{lem:trieight} would be a single matrix block
of degree two. With normalized unit trace the
projected basis elements off the unit are the two
free representatives and the fixed object with
negative commutator, of squared lengths $1,1,2$.
They are traceless since the trace is the normalized
matrix trace. The first two square to $\pm I$
by duality and the two-by-two trace identity, and
their product is perpendicular to them and to the
unit, by the same identity and trace cyclicity.
Thus it is a rational multiple of the last basis
element, of squared length one, impossible.
\end{proof}

\begin{lemma}\label{lem:tricol}
There are two distinct labels of $w^-$, with sum $L$,
such that
\[
      Se_A=C_0-L/2,\qquad Ve_A=e_A,\qquad
      V e_\lambda=(M+Z+Z')/2-C_0 ,
\]
where $C_0$ is supported at twist one. On $m$ the
vector $4C_0$ is one on $M$ and zero elsewhere.
On each of the twists $i,-i$, the column $4Se_\lambda$
is integral of squared length four. It is zero away
from these twists and twist one.
\end{lemma}
\begin{proof}
Put $b_Y=4S_{AY}$. These are integers by the
restriction formula and have the same parity as
$8S_{\lambda Y}$ since the two rows agree modulo two.
They reduce to $\dim Y$ in residue at two. On $M$
they are one and at $\lambda$ zero. On $B$ they
are even, since the two other negative codegrees
have valuation at most three. Indeed in the moving
case the roots $q$ have valuation $1/2$ and
$4+2q^2=8+2nq$. At $C,C'$ the entries are equal
since these characters are conjugate, and the sum
on $B$ vanishes by $SB=(m-w)/2$. The norm of
the column now forces all three entries to vanish.

By Lemma~\ref{lem:trieight}, $Se_\lambda$ is supported
at twist one and the two primitive fourth roots,
with its twist-one part fixed by $S$ since it is
the projection onto modular invariants. In particular
the $b_Y$ are even on $w^-$. They sum to $-4$ there
by $Sw=m-2B$ and $S(w^+-B)=w^+-B$. This costs at
least eight in squared norm. The total squared norm
is sixteen and the first twist moment is zero by
$S_{AA}=0$. Thus the cost is exactly eight from two
entries $-2$, with all remaining weight at twist one.
This gives the first two equalities.

Let $u$ be the part of $8Se_\lambda$ at twist one.
Then $\|u\|^2=32$ by $S_{\lambda\lambda}=1/2$,
and $(u,C_0)=0$ by orthogonality. Also
\[
 (u,M)=4,\quad u_\lambda=4,\quad (u,Z+Z')=4,
\]
by the invariant $w^+-B$ and $S_{\lambda A}=0$.
Since $(C_0,Z+Z')=0$, the vector
$2M+4\lambda+2(Z+Z')-4C_0$ has squared norm
and scalar product with $u$ both equal to $32$.
Thus it equals $u$. Now $Ve_\lambda=u/4-e_\lambda$,
as claimed. Off twist one the two remaining parts of
$8Se_\lambda$ have equal squared length sixteen by
the first moment. They are even by the parity just
proved.
\end{proof}

\paragraph{The pair on the negative twist.}
For a simple central label $J$ put $q_J=S_{1J}$.
Write $L=L_1+L_2$ and $H_j=1/q_{L_j}$.
We claim that for some integer $u>0$, with
$r=\sqrt{u^2+16}$ irrational, we have
\begin{equation}\label{eq:tripairh}
 q_{L_1},q_{L_2}=\frac{1\pm u/r}8,\qquad
 V_{1,L_1}=-V_{1,L_2}=\pm i/r .
\end{equation}

Indeed $L=TS e_A-Se_A$ and
\[
                S L=-A+C_0+L/2=Se_A-A+L .
\]
Consequently $VL=L$, and $q_{L_1}+q_{L_2}=1/4$
by evaluation at the vacuum. Use the modular indicator
formula as in \eqref{eq:ncqcenterz} to obtain
\[
 \nu_2(L_1)+\nu_2(L_2)=1+
                (H_1+H_2)|V_{1,L_1}|^2 .
\]
Here $\nu_2(A)=1$ since it forgets to an object
containing the unit once, and $V_{1A}=0$. The two
labels are stable as a set under duality. Their
indicator sum must therefore be two.

The diagonal group acts by permutations on this pair,
by its definition using $A$, and also by the relative
induction description. For $j=1,2$ one has
$-i V_{1,L_j}\in K$ by the inserted rotation, since
its trace becomes integral on dividing by $i$. The
same rotation formula with the induction label on
the other side gives the entries on all four vacuum
labels by translating this real number before
multiplying back by $i$. If $H_1=H_2$ then both
equal eight and $\pm1/4$ is rational, impossible
since the squared norm on the normalized vacuum sum
would cost at least
\[
             (3/4)^2+4(2/8)^2+8(1/4)^2>1 .
\]
If $H_1\ne H_2$ the entries after division by $i$
are in the field of the pair, by inserting the
vacuum in the relative calculation at $z\widetilde g$
of Theorem~\ref{thm:twominus}. In detail the
coefficients after division by $i$ are integers and
the two relative character evaluations divided by
their full codegrees give these entries. Thus they
are rational if the two rows are fixed, and otherwise
belong to the quadratic field of $H_1$. This also
excludes distinct rational $H_1,H_2$, since
$H_1H_2=4(H_1+H_2)$ and the norm on the vacuum
sum requires $H_1+H_2\ge128/3$, whereas
$(H_1-4)(H_2-4)=16$ gives at most $25$.

For conjugate $H_1,H_2$ they are algebraic integers,
as normalized codegrees on the relative order.
Alternatively the row value $-H_j/2$ at $A$ is a
modular character value. Thus $r^2=H_1+H_2$ is
integral. Its positive square root belongs to the
quadratic field and is irrational by Galois
equivariance of the opposite evaluations. Now
$|H_1-H_2|/r$ is rational with square $r^2-16$.
This proves \eqref{eq:tripairh}.

\begin{proposition}\label{prop:trifive}
The pair in \eqref{eq:tripairh} requires
$\sqrt5\in K$, $r\in\sqrt5\,\Z$, $u\ge152$.
\end{proposition}
\begin{proof}
Use the unit vector $x$ with the phases of the
quadratic character of the pair on the four dimension
labels. Let $d$ be its conductor and let $P_-$ project
to twist $-1$. On $(L_1-L_2)/\sqrt2$ the respective
absolute entries of $P_-Sx,P_-Vx$ are
\[
                         \frac{u}{\sqrt8 r},\qquad
                         \frac{\sqrt8}{r}.
\]
By \eqref{eq:twozmprojection} we need
$d\le8+128/u^2$. At $u=1,\dots,7$ use directly the
discriminant of $\Q(\sqrt{u^2+16})$. Apart from
$d=5,8$ only $u=1,d=17$ is possible.

The two projections are orthogonal. As in the proof
of \eqref{eq:twoyv}, in the weighted unipotent
average the dependence at two is
$(-1)^a\chi_2(1-2a)$, with $\chi_2$ either trivial
or the character at eight. The sum vanishes in
both cases. With $h\in[0,1]$ one has
\[
\begin{array}{c|cc}
 &\|P_-Sx\|^2&\|P_-Vx\|^2\\\hline
 d\text{ odd}&\le3h/(4d)&\le(1-h)/d\\
 d=8&\le h/8&\le1-h .
\end{array}
\]
For the first line let $h$ be the squared norm on
dyadic level dividing two. At odd primes the
projection onto trivial twist costs at most $1/d$
in squared norm for both operators by Bruhat.
Locally at two $V$ fixes that level and $S$ can
reach twist $-1$ only from it, by the lower average
on even parameters. The twist-one projection there
takes at least one fourth of the squared norm by
\eqref{li:trivial}. At eight use $h$ the squared
norm on level dividing eight and \eqref{eq:dyfour}.
On this level $V$ has no projection to $T^2=1$.
Indeed conjugating the upper unipotent of parameter
two by $V_2$ gives the diagonal factor five and
a lower unipotent of parameter divisible by eight,
as in Lemma~\ref{lem:pjoint}.

Bessel's inequality on the indicated target and
Cauchy--Schwarz now give
\[
 \begin{cases}
   \sqrt{d/6}\,u+\sqrt{8d}\le r & (d\text{ odd}),\\
                       u+\sqrt8\le r & (d=8).
 \end{cases}
\]
The latter fails for $u\ge2$, and the former
leaves only $d=5$, $u>71$. Below $152$ the only
positive $u$ with $u^2+16$ five times a square are
$2,8,22,58$. This proves the assertion.
\end{proof}

\subsection{A trace form with two short vectors}
\label{sec:trilocal}

\begin{proposition}\label{prop:trilocal}
For the quartic case of Section~\ref{sec:trineg} one has
$v_2(D)=5$. The possible conductor triples reduce to
\[
 (5,8,40),\quad (5,13,65),\quad(5,17,85),\quad
 (5,21,105),\quad(5,40,40).
\]
Only the first allows an irrational negative codegree.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:trifive}, $K$ contains
$\Q(\sqrt5)$. We first derive a lattice test locally at two.
Set
\[
 \epsilon=\lambda(P),\quad x=\epsilon d_X/2,\quad
 t=1-x,\quad v=d_Q/2,\quad h=d_Y/2,\qquad
 B(a)=8\Tr_K(a/D).
\]
Thus $d_P=\epsilon(2x-1)$. On $x,t,v,h$ the form
$B(ab)$ has diagonal $1,2,1,2$ and zero cross terms.
Indeed on products of two simples the contribution
of the dimension rows to the unit coefficient is
the positive projection less the $\lambda$-term.
This gives in particular $B(1)=3$ and $B(x)=1$.

\paragraph{Integrality of the four vectors.}
Let $L$ be their span over $\Z_2$. We explain the
halves in this lattice. On the differences of right
structures at $X,Y$ the two characters are $A,\lambda$
by Lemma~\ref{lem:linecomm} and its proof. The
commutators distinguish the two positions, so every
simple acts diagonally there. Modulo two its entries
agree with the action on sums at those positions.
Equivalently the entry from $U$ to $V$ for a simple
$J$, with $U,V$ fixed, is congruent to $[JU:V]$.
Indeed the sum is the free module and passing to the
difference does not change a coefficient modulo two.
As both characters are even on $X,Y,Q$, the latter
multiplicities are even for each of these three $J$.

The values of $B$ on cubic monomials in $x,v,h$ are
integers. For three factors chosen among $X,Q,Y$ this
follows from the integral unit coefficient, correcting
for $\lambda$ on $X^3$ and for the negative order on
$Q^3$. The respective corrections before the sign
$\epsilon$ are $-\epsilon$ and $n/2$, the latter zero
also for the negative square at $n=0$.
Thus $B(x^3)$ is odd, and $B$ is even on every other
such monomial with at least two factors from $x,h$.
In the diagonal basis the coordinates at $t,h$ of
a product $a b$ are $B(tab)/2,B(hab)/2$. It follows that
\[
         xL,hL\subset L,\qquad v^2\in\tfrac12 L .
\]
In particular $x,h$ are integral, and multiplication
by $v$ has determinant of valuation at least $-1$
since just one column can have a denominator.
If two is unramified, $v^2\in\tfrac12 L$ already
implies integrality of $v$ at each place. Indeed
the only coefficient in this expansion not yet
known to multiply an integral element is the
integral coefficient of $v$ itself. In the ramified
case there is a single place, with residue degree
at least two since $\sqrt5\in K$. The determinant
bound proves integrality there as well.

\paragraph{Trace and translate congruences.}
Let $R$ denote forgetful restriction in the following
calculation. On induction the column of $S$ at $A$
is $1/4$ on the dimension rows and zero elsewhere by
Lemma~\ref{lem:tricol}. At $\lambda$ it is $1/8$
on the same rows and $1/2$ at $\lambda$, the other
entries vanishing by the formula for its twist-one
part in that proof. Thus
\[
 [R(A):J]=\Tr_K(d_J)/4,\quad
 [R(\lambda):J]=\Tr_K(d_J)/8+\lambda(J)/2.
\]
In particular $\Tr_K L\subset4\Z_2$.

For all $\sigma\in\Gal(K/\Q)$ and $a=x,v,h$ we have
\begin{equation}\label{eq:triloc}
 B(\sigma a)\equiv B(a)\pmod4,\qquad
 B(\sigma(a^2))\equiv B(a^2)\pmod2 ,
\end{equation}
where at $v$ the first congruence is taken only
modulo two if $n=2\bmod4$.
Indeed multiply the simple or its square by the
restriction of the appropriate translated vacuum
minus the unit. This contributes $B(\sigma a)-B(a)$
divided by four, up to sign, or the square difference
divided by two. The evaluation of the multiplier at
$\lambda$ is zero. In the negative order it is zero
unless the two unequal codegrees move. In that case
its value there is $(n/2)Q$, since the ratio at
a root $q$ is $q^2/2=1+nq/2$. The two corrections
at $Q,Q^2$ are therefore $n/4,n^2/4$ by the
original trace. This gives \eqref{eq:triloc}.
Moreover $D/\sigma D\equiv1\bmod2\mathcal O$ in
the maximal dyadic order. In the forgotten translate
the multiplicities at the lines are $1,0$ and
the total at $P,gP$ is even by the value one at
$\lambda$. All other dimensions are even.

\paragraph{The finite test.}
Write $B(\mathcal O)=2^{-c}\Z_2$, so $c\ge0$, and
$H=2^c B$. The form $H(a^2)$ is anisotropic over
$\Q_2$, being up to scale four squares by the
diagonal just computed. Consequently
\begin{equation}\label{eq:trihensel}
 H(a^2)\equiv0\bmod8\quad\Longrightarrow\quad
                      H(a\mathcal O)\subset2\Z_2
                          \qquad(a\in\mathcal O).
\end{equation}
Otherwise for some $b$ the polynomial $H((a+Xb)^2)$
has a root in $4\Z_2$ by Hensel, giving a nonzero
isotropic vector. Applying this to $a=1$ gives
$c\le2$ by primitivity of $H$ and $H(1)=3\cdot2^c$.

Put $\phi=(1+\sqrt5)/2$. We use the bases
$1,\phi,y,\phi y$ of $\mathcal O$, with $y$ as in
the table below. In the split case the quadratic
automorphism interchanges $y,1-y$. Otherwise it
interchanges the two roots. To see exhaustiveness,
over the unramified quadratic extension the
biquadratic cases come from the squareclasses of
$\Q_2$ modulo five, represented by $1,-1,2,-2$.
The cyclic quartic fields with this fixed quadratic
subfield are quadratic twists of the one with
$y^2=2+\phi$, since the quotient of two order-four
characters with the same square has order at most
two. Twisting multiplies the radicand by the
corresponding rational squareclass. The twist by
$-1$ gives the unramified quartic extension. Indeed
$-(2+\phi)\equiv(1+\phi)^2\bmod4$ and the extension
is cyclic quartic, so cannot split over the quadratic
extension locally. Equivalently its unramified model
is given by $y^2+y=\phi$, irreducible in residue.
For $y^2=2+\phi$, subtract $1+\phi$ from $y$ for
an Eisenstein generator, and for $-1$ subtract one.
At valuation one the displayed generators are already
Eisenstein.

For each $c$ enumerate the primitive forms $H$ modulo
$\max(8,4\cdot2^c)$, imposing its value at one and
$H\circ\sigma\equiv H\bmod2$ by the congruence of
the dimension ratios. Test \eqref{eq:trihensel}
on vectors modulo four. Then seek $x,v,h$ modulo
$4\cdot2^c$, with traces divisible by four, satisfying
\eqref{eq:triloc} and the prescribed Gram matrix
including the unit, modulo four for $B$. The weaker
test is needed only for $y^2=-1$, since a moving
negative pair with $n=2\bmod4$ requires
$\sqrt3\in K$ by Lemma~\ref{lem:trimoving}.
Here $n=2$ is the only possibility, since for
$n/2$ odd its square plus two is odd.
The counts of forms after \eqref{eq:trihensel}
and after the full test are given in order of
$c=0,1,2$ by \rankfile{checks/trilocal.py}{\texttt{trilocal.py}}.
\[
\begin{array}{c|r|r}
 &\text{primitive forms after the first test}
 &\text{forms admitting vectors}\\\hline
 y^2=y &(0,0,128)&(0,0,128)\\
 y^2+y=\phi &(0,0,128)&(0,0,0)\\
 y^2=-1 &(0,32,512)&(0,0,0)\\
 y^2=2,\ -2 &(0,80,256)&(0,16,0)\\
 y^2=2+\phi &(0,0,0)&(0,0,0)\\
 y^2=\pm2(2+\phi)&(0,80,256)&(0,8,0)
\end{array}
\]
Each count for two signs is per sign. For the
unramified case primitivity gives $v_2(D)=3+c=5$.
In both ramified rows which survive, $H(y),H(\phi y)$
are even for every survivor. Here $c=1$ and the
different is generated by $2y$. Hence $16/D$
belongs to $(2y)^{-1}\mathcal O$ and has valuation
$-3/2$ or $-1$ by primitivity. Evenness on
$y\mathcal O$ excludes $-3/2$. This gives the same
valuation five.

\paragraph{The conductors.}
In the biquadratic case write the conductors as
$5,b,5b$ with $5\nmid b$. Apply inversion to $V$
for odd $b$ and $2S+V$ for even $b$ as in the
proof of Lemma~\ref{lem:trieight}. Here
$s=3/8$, $Q_0=3/4$ since the negative evaluations
vanish and $\lambda(\nu)=2$. The two inequalities
after division by two in the even case give
\[
           3/4\le1/\sqrt5+(1+1/\sqrt5)/\sqrt b+10^{-4}.
\]
Thus $b\le22$. An even $b$ has dyadic part eight by
the table, so only eight remains there. In the cyclic
case the two faithful conductors $b$ also have
dyadic part eight. They are divisible by five, and
$3/4\le1/\sqrt5+2/\sqrt b+10^{-4}$ leaves just
forty. This proves the list, and only the first field
contains $\sqrt2$ or $\sqrt3$.
\end{proof}

\subsection{The unused part of the four-column}
\label{sec:trij}
Use the notation of Lemma~\ref{lem:tricol} and put
\[
          J=4C_0-M,\qquad q_T=S_{1T},\quad y_T=V_{1T}.
\]
Here $T$ as an index denotes a central simple. The vector
$J$ is integral of squared length four. It is disjoint from
both $m$ and $w$. Indeed its only possible intersection
with $w$ would be two opposite single entries at $Z,Z'$.
Then both dimensions would be dyadic units by the
congruence for $4S_{A,T}$. These two labels would be
fixed separately under the diagonal action, since $J$
and $w$ are invariant. Thus $1/q_Z$ and $1/q_{Z'}$
would be rational integers of valuation five at two.
But $q_Z+q_{Z'}=1/8$, impossible.

\begin{proposition}\label{prop:trij}
The square $P^2$ has all nonunit coefficients even.
If all simples are self-dual, $J$ has four entries $\pm1$
and assumes both signs.
\end{proposition}
\begin{proof}
In $P^2$ the coefficients on $P,gP$ are
$\epsilon(B(x^3)-1)$, on $Q,gQ$ they are
$B(x^2v)$, and at $X,Y$ they are
$\epsilon(B(x^3)-1),B(x^2h)$ by the diagonal
calculation of Proposition~\ref{prop:trilocal}.
Thus all these coefficients are even by the
cubic parities there.

Write $N$ for the number of self-duals in the original
category. Since $4C_0$ is fixed by
$V$ and $Q_0=3/4$, the vacuum entries give
\[
            \sum J_Tq_T=1/8,\qquad \sum J_T y_T=1/4 .
\]
For the first equation use $S_{1A}=1/4$ and
$\Tr_K(1/D)=3/8$. The central second indicator of $A$
now gives a third identity,
\begin{equation}\label{eq:trij}
             \sum J_T |y_T|^2/q_T=13/2-N .
\end{equation}
Indeed apply the modular indicator formula to
$4Se_A=M+J-2L$. In the measure $|y_T|^2/q_T$,
the mass on $M$ is $N-1/2$ by Parseval, since the
negative evaluations vanish and $\lambda(\nu)=2$.
The mass on $L$ is one by \eqref{eq:tripairh}.

For $N=8$ the sum in \eqref{eq:trij} is negative,
whereas $\sum J_T q_T$ is positive. Thus $J$ assumes
both signs. As $\|J\|^2=4$, each nonzero entry is a sign.
\end{proof}
\subsection{The two spectra at sixteen}
\label{sec:trisixteen}
The following argument compares the primitive sixteenth
roots reached from an ordinary difference with those
reached from a relative difference.

\begin{theorem}\label{thm:trisixteen}
In the remaining quartic case all eight simples are
self-dual.
\end{theorem}
\begin{proof}
Suppose $Q^*=gQ$. Then $n=0$, and $C,C'$ are
conjugate characters with values $\pm i\sqrt2$ on $Q$.
Use the two unit vectors
\[
             a=(C-C')/\sqrt2,\qquad b=(Z-Z')/\sqrt2 .
\]

\paragraph{The first difference.}
We have $V_{P_j,C}=0$ by translation, and
$V_{A,C}=V_{\lambda,C}=0$ by Lemma~\ref{lem:tricol}.
Thus
\[
             |[\nu^C:Q]|=\sqrt2\, |(a,Va)|.
\]
This integer is odd. Indeed rotation parity gives the
parity of
\[
        [Q^2:R(C)]=\Tr_K(d_Q^2)/8-1 .
\]
Here $S_{C,C}+S_{C',C}=1/2$ by $SB=(m-w)/2$.
Furthermore $\Tr_K(d_Q^2)/8$ is even, by the same
parity test for $\lambda$. In detail
$\nu^\lambda=R(A)$ by the $V$-column on induction,
and its coefficient at $Q$ is $\Tr_K(v)/2$ in the
notation of Proposition~\ref{prop:trilocal}.
The latter is even. This proves
\[
                  |(Sa,T^2 Sa)|=1/\sqrt2 ,
\]
since $S^2a=-a$ and the norm bound allows only
the odd integers $\pm1$.

Here and for the rest of this proof $T$ is again
the modular twist matrix. The vector $Sa$ has only
dyadic twists by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}, applied
to the two codegrees eight. At two its source has
diagonal character $\chi=(-8/\cdot)$. For every odd
$u$ equation~\eqref{eq:dyadsign} gives
\[
              (Sa,T^{2u} Sa)=\chi(u)(Sa,T^2 Sa).
\]
Indeed we may take $t=2u$, $h=u$ since $u$ is one modulo two. Average with
weight $\chi(u)$ over all odd parameters. On an
individual twist $\theta$ the average of
$\chi(u)\theta^{2u}$ vanishes unless
$\theta=\xi^j$ with $\xi=\exp(2\pi i/16)$ and
$j$ odd. In that case it is $i\chi(j)/\sqrt2$,
by conjugating \eqref{eq:dyadgauss} and dividing by four. Equality thus
requires only such twists with a common $\chi(j)$.
The two possible squares of the twists have equal
mass since their average is purely imaginary.
Within each square the two roots have equal mass
by the dyadic diagonal of parameter $3$ modulo $16$.

Write
\[
             d_U=[R(U):Q]-[R(U):gQ].
\]
We have $|(Sa)_U|=|d_U|/4$ by restriction. Thus
each of the four twists has $\sum d_U^2=4$.
The nonzero entries occur in opposite dual pairs at
the same twist. There are exactly four single entries
at each of the four twists. On the other four primitive
sixteenth roots all $d_U$ vanish.

\paragraph{Relative entries.}
Take the relative center at $\langle g\rangle$ as
in Lemma~\ref{lem:trieight}. In the part with negative
crossing sign and $\widetilde g=1$, use representatives
of $1,P,Q$ and the commuting fixed point. The relative
rows, after choosing signs for the lifts, are
\[
\begin{array}{c|rrrr}
 A&1&-1&0&0\\
 \lambda&1&1&0&2\\
 Z&1&1&z&-2\\
 Z'&1&1&z'&-2
\end{array}
\qquad G_Z=1/q_Z=8+2|z|^2 .
\]
Indeed $P^2$ reduces to the unit modulo two by the
calculation in Proposition~\ref{prop:trij}. This is
also true for its lift in the projected algebra by
forgetting crossings. Thus the nonzero free entry
of $A$ is at $P$. Orthogonality and the row lengths
give the rest. Either $z,z'$ are $2i,-2i$, or they
are real with $zz'=-4$ and integral sum.

For a central simple $U$ of twist order sixteen,
restrict $(U,1)$ to the relative category. At
negative crossing sign take the difference of the
two lift multiplicities, as in Lemma~\ref{lem:twoparity}.
On further projecting to $\widetilde g=1$ only
the $Q$-coordinate can be nonzero. There is no line
since $U$ occurs in neither $m$ nor $w$. The first two
rows vanish there by $S_{A,U}=S_{\lambda,U}=0$.
Denote this last free coordinate by $k_U$. It is
an integer congruent to $d_U$ modulo two, since
the two projected coordinates over $Q,gQ$ add.
Hence
\begin{equation}\label{eq:tribcost}
 |(Sb)_U|^2=
 \begin{cases}
 k_U^2/32& z=2i,\\
 k_U^2/(2r_0^2)& z,z'\text{ real},\quad
                   r_0^2=(z+z')^2+16 .
 \end{cases}
\end{equation}
Indeed the evaluations on $Z,Z'$ are respectively
$z k_U,z' k_U$, and are divided by $G_Z,G_{Z'}$
for the two $S$-entries. In the real case
$z/G_Z=-z'/G_{Z'}=\pm1/(2r_0)$.

\paragraph{The real parameter.}
In this case the two relative rows cannot both be
rational. In fact the insertion above $\widetilde g$
used in Lemma~\ref{lem:twopairnorm} gives
\begin{equation}\label{eq:trizv}
               V_{1,Z}=\frac{-2+2\delta z}{G_Z},
                 \qquad \delta=\pm1
\end{equation}
and similarly with the same sign at $Z'$.
For clarity, the relative lift of $Q$ has dual
$\widetilde g\widetilde Q$, since the positive
projection is real. The four lifts over $Q,gQ$
therefore give signs in this inserted class.
They agree in evaluation after accounting for the
crossing sign, since the pointed double has identity
second rotation, so the class is supported on this
projection. Dividing by the full codegree $2G_Z$
gives the term $2\delta z/G_Z$. The fixed contribution
is determined by $V_{1,\lambda}=1/4$ and the opposite
entries $2,-2$. A lift over $P$ cannot contribute by
its underlying duality. This proves \eqref{eq:trizv}.
But $VM=M+\lambda-V\lambda$ gives entry $-1/2$
at each of $Z,Z'$. If rational, the four translates
would all give $-1/8$ at each. This requires
$z^2+8\delta z-4=0$, impossible for rational $z$.

Write $j=|z+z'|>0$ and $d_0$ for the discriminant of
the pair. The two unequal reciprocal codegrees place
the field inside $K$. Moreover $8\mid j$. Indeed
use the translated vacuum exchanging the pair, and
read its $Q$-coefficient on the negative crossing
summand before imposing the value of $\widetilde g$.
In the negative choice of $\widetilde g$ the
$Q$-entry is purely imaginary by duality, so contributes
zero to the real part. In the positive choice the sum is
\[
                z/G_{Z'}+z'/G_Z=(z+z')/8 .
\]
Here the coefficient formula is the normalized
trace with weights $1/G$ on the full negative
crossing summand. This proves divisibility.
In particular $d_0$ is odd.

\paragraph{The other four twists.}
For either type of $b$, the mass of $Sb$ at
$\xi^j$ is the same as at $\xi^{j+4}$ for odd $j$.
To see this, first project to trivial odd twist,
which is independent of the dyadic factor.
The diagonal character at two is trivial in the
real case and $(-4/\cdot)$ in the imaginary case.
In the dyadic Fourier average the parameters divisible
by four already give identical terms. On odd parameters
the local coefficient is proportional to the character
of the parameter, by Bruhat decomposition. On parameters
$2u$ with $u$ odd it is proportional to the character
of $u$ by the lower unipotent calculation above.
Thus both remaining sums vanish by translation of
the parameter by eight. This proves the claim.

In the imaginary case each of the four twists of $Sa$
needs at least $4/32$ by \eqref{eq:tribcost}. With the
other four this is the full norm. But at each of the
other four all $k_U$ are even, and their nonzero
values occur in opposite dual pairs since the $Q$
position is skew under duality in the positive relative
projection. Their squares cannot sum to four.

In the real case the mass of $Sb$ on trivial odd twist
is at most $1/d_0$ by the odd local projection
of Lemma~\ref{li:projection}. Here one can retain every
dyadic twist since the estimate uses only the odd
primes. Thus $j=8$ is impossible. Indeed $d_0=5$
and the eight roots alone require $16/80$ by
\eqref{eq:tribcost}, whereas the vacuum entry is nonzero.

\paragraph{Excluding larger parameters.}
Let $x_0$ denote the normalized quadratic mode on $M$
for $d_0$. Up to an overall sign, its entries against
$b$ for $S,V$ are
\[
             -\frac{\sqrt2 j}{8r_0},\qquad
              \frac{\sqrt2(j/4\pm2)}{r_0}
\]
by the reciprocal difference and \eqref{eq:trizv}.
Their moduli are each at most $1/\sqrt{d_0}$.
At $j=24,32$ the first bound already fails, since
$d_0=37,65$. At sixteen the field has discriminant
seventeen, requiring the triple $(5,17,85)$.
Inversion for $V$ forces
\[
 |(x_0,Vx_0)|\ge3/4-1/\sqrt5-1/\sqrt{85}-10^{-4}>.194.
\]
Its square plus $8/272$ exceeds $1/17$,
contradicting the projection of $Vx_0$ onto
$x_0,b$. At $j\ge40$ the second entry is larger
in modulus than $1/\sqrt{13}$, so only five is left.
Here $j\ge152$ by the same equation as in
Proposition~\ref{prop:trifive}.

At five, consider the dyadic standard representation
of level two. On the twist-one part of this representation
the local compressions of $S,V$ are $-1/2,1$.
On the odd part the two compressions differ by
the factor $-1$ at this mode. Hence $S-V/2$ has
zero compression from this standard part to twist
one. On its orthogonal complement the norm of the
compression is at most $3/(2\sqrt5)$. The squared
length of the standard part of $x_0$ is at least
$5u^2/(6r^2)$ in the notation of \eqref{eq:tripairh}.
Indeed this follows from the projection to $L_1-L_2$
in Proposition~\ref{prop:trifive}, since the dyadic
trivial part cannot reach twist minus one.
We obtain
\[
 \frac{\sqrt2(j/4-1)}{r_0}
       \le |(b,(S-V/2)x_0)|
       \le\frac3{2\sqrt5}\sqrt{1-\frac{5u^2}{6r^2}} ,
\]
impossible at $j,u\ge152$. This excludes $Q^*=gQ$.
\end{proof}

\subsection{The last signed second moment}
\label{sec:trifinal}
In the quartic case retain $B(a)=8\Tr_K(a/D)$
for the trace functional of Section~\ref{sec:trilocal},
writing out $A+C+C'$ for the negative vector.
The letter $U$ indexes the support of $J$. All its
entries $b_U=J_U$ are signs by Proposition~\ref{prop:trij}
and Theorem~\ref{thm:trisixteen}.

\begin{lemma}\label{lem:trinegeven}
The parameter $n$ of Lemma~\ref{lem:trishared} is zero. At each
$U$ both $R(U)$ and $\nu^U$ have equal coefficients
at $Q,gQ$.
\end{lemma}
\begin{proof}
Put $a=(C-C')/\sqrt2$ as before. The two $Q$-values
are now real with sum $n$ and difference $r_1=
\sqrt{n^2+8}$ in one of the two orders. For $n>0$ the two negative
codegrees are unequal, so Proposition~\ref{prop:trilocal}
gives the field $\Q(\sqrt2)$ for this pair. For $n=0$
the same conclusion is immediate. In particular $8\mid n$ since
$(n/2)^2+2$ is twice a square, by reduction modulo
eight.

The first calculation in Theorem~\ref{thm:trisixteen}
now gives
\[
               [\nu^C:Q]=n/2+(r_1/2)(a,Va),
                  \qquad [\nu^C:Q]\ \text{odd},
\]
ordering the roots by decreasing value. Indeed the
entries of $V$ on $C+C'$ sum to one in the column
of $C$. The square in the parity calculation gives
$\Tr_K(d_Q^2)/8+1$ up to
\[
                 n\big(q S_{C,C}+q' S_{C',C}\big)
\]
where $q,q'$ are the two roots. This correction has
strictly positive dyadic valuation. Each root has
valuation $1/2$ and each negative codegree at $C,C'$
has valuation three. Its product with the corresponding
$S$-entry is integral by restriction.

Suppose $n>0$. Then $\sqrt2\in K$ by the unequal
conjugate codegrees. On the normalized dimension mode
for eight the entry
of $Sa$ has modulus $n/(\sqrt8 r_1)$. Consequently the
projection of $a$ to dyadic level dividing eight has
squared length at least $n^2/r_1^2$ by
Lemma~\ref{lem:dyadicweights}. On that projection the
compression of $V$ vanishes as in \eqref{eq:twoyv}.
Thus
\[
             2/r_1\le |(a,Va)|\le8/r_1^2 .
\]
This gives $r_1\le4$, impossible since $8\mid n$.

Thus $n=0$ and $|(a,Va)|=1/\sqrt2$. The same weighted average
as in Theorem~\ref{thm:trisixteen}, with character
$(8/\cdot)$ and the real Gauss sum, shows that $Sa$
is supported on primitive sixteenth roots. Also
$(Va,T Va)=0$. Indeed for lower unipotents $L(t)$
the matrix $V^{-1}TV$ is $-L(4)T^{-1}$, and
$(a,L(4)a)=0$ by the lower unipotent calculation
with diagonal unit five, which changes the sign
and fixes the parameter modulo sixteen.
Thus the squared mass of $Va$ on twist one is at
most $1/2$, already accounted for by $a$.
Both $Sa$ and $Va$ vanish at $U$. This gives both
coefficient identities by restriction and rotation.
\end{proof}

\paragraph{The local parities.}
In every case still under consideration
\begin{equation}\label{eq:triparities}
          x+h\equiv1\bmod2\mathcal O,\qquad
             B(xv^2)\equiv1,\quad B(hv^2)\equiv0\bmod2 .
\end{equation}
For the ramified cases these are three additional
outputs of the same test \rankfile{checks/trilocal.py}{\texttt{trilocal.py}}, now
retaining all orthogonal triples. It suffices to
check the two ramified rows of the table at $c=1$.
For all three unramified triples $(5,13,65)$,
$(5,17,85)$ and $(5,21,105)$, use the split
unramified row, since the Frobenius at two has order
two in each biquadratic field. Already before testing the cross
terms, the same \rankfile{checks/trilocal.py}{program}
gives $x\equiv v\equiv1$ and $h\equiv0$ modulo two.
Writing $\beta=32/D$, all its conjugates agree
modulo two by the induction units. Thus $\beta$
reduces to one. For $v=1+2b$ we obtain
$B((v^2-1)z)=\Tr_K(\beta(b+b^2)z)$, even for
$z=x,h$ by trace in the residue fields.

We claim the following two expansions, with integral
parameters depending on $U$:
\begin{align}
 \alpha_U=b_U\dim U
    &=1-2x+2(3x-1)m+2hl+4v k,\label{eq:trialpha}\\
 b_U d(\nu^U)/2
    &=x+h+2(3x-1)p+2h q+4v w_0 .\label{eq:trieb}
\end{align}
Indeed $\chi_A(R(U))=b_U$, $\lambda(R(U))=-b_U$
by the short columns. Thus for $R(U)$ with
multiplicities $m_P,m_{gP},m_X$,
\[
             m_P-m_{gP}=-b_U,\qquad
             m_P+m_{gP}=2m_X-\epsilon b_U .
\]
Use Lemma~\ref{lem:trinegeven} to obtain the first
formula. The same evaluations on $\nu^U$ are $0,-2b_U$,
and again both line coefficients are zero since
$R(U)$ misses the unit. The coefficients at $P,gP$
are even by the calculation of
Proposition~\ref{prop:trij}. The coefficient at $Y$
is odd. In fact $Y^2$ has equal coefficients on each
free pair, even at $Q$ and odd at $P$, and even
coefficients on the two fixed objects. At $P$ use
$\epsilon(B(xh^2)-1)$ and at $Q$ use $B(vh^2)$.

Finally, the coefficient of $\nu^U$ at $Q$ is even.
To see this write the multiplicities at $P,gP$ in
$Q^2$ as $a+1,a$, using the negative order.
The $X$-multiplicity is $B(xv^2)\epsilon$ and
the $Y$-multiplicity $B(hv^2)$. Evaluating at
$\lambda$ gives
$1+\epsilon(2a+1)-2\epsilon[Q^2:X]=0$.
Since $[Q^2:X]$ is odd, $a\equiv(1-\epsilon)/2$
modulo two. Hence
\[
 [Q^2:R(U)]\equiv a(m_P+m_{gP})+m_P+m_X\equiv0\bmod2.
\]
Here the two $Q$-positions contribute evenly and
$m_P=m_X-(1+\epsilon)b_U/2$.
This proves \eqref{eq:trieb} by rotation parity.

\paragraph{An integral deviation.}
Put
\[
 c_U=32b_U q_U=\beta\alpha_U,\qquad
 \delta_U=(b_U d(\nu^U)/2-\alpha_U)/2 .
\]
Thus $\alpha_U$ is one modulo two and
\begin{equation}\label{eq:tridelta}
       \delta_U=\frac{3x-1+h}2+(3x-1)j_1+h j_2+2v j_3
                                \in\mathcal O
\end{equation}
for integers $j_i$, by \eqref{eq:triparities}.
Since $y_U=d(\nu^U)/D$, the three signed moments
in Proposition~\ref{prop:trij} yield
\begin{equation}\label{eq:tridev}
 \sum_U c_U=4,\qquad \sum_U\beta\delta_U=0,\qquad
             \sum_U\beta\delta_U^2/\alpha_U=-4 .
\end{equation}
Indeed $\sum b_U|y_U-2q_U|^2/q_U=-2$ and
these entries are real.

In the unramified case put $x=1+2a$, $h=2e$.
Then $a+e\equiv1\bmod2$. To see this divide
$D=4(1-2x+3x^2+2v^2+h^2)$ by sixteen and
reduce modulo two, using $v\equiv1\bmod2$ and
$v_2(D)=5$. This gives $1+a^2+e^2=0$ in residue.
Consequently every $\delta_U$ is even by
\eqref{eq:tridelta}. Divide the last two equations
in \eqref{eq:tridev} by two and four respectively.
In residue their left sides are a sum and its square,
whereas the right sides are zero and one. This
excludes the unramified case.

\paragraph{The ramified trace.}
In both ramified cases the residue field is
$\F_4$. Write bars for reduction to this field.
The unit $\beta$ has residue one by the congruence
of the dimension ratios. Thus, for $z\in\mathcal O$,
\[
 2B(z)=\Tr_K(\beta z)/2
        \equiv\Tr_{\F_4/\F_2}(\bar z)\pmod2 .
\]
Indeed the local basis in Proposition~\ref{prop:trilocal}
is $1,y$ over the unramified quadratic ring, with
$y$ a uniformizer of relative trace zero. In particular
$\bar x,\bar h\in\F_2$ by their traces, so
$a=(\alpha_U-1)/2$ also reduces into $\F_2$ by
\eqref{eq:trialpha}. The diagonal form and
\eqref{eq:tridelta} give, for $\delta=\delta_U$,
\[
 B(\delta)=0,\qquad B(\delta x)=1+2j_1,\qquad
 B(\delta^2)=6(j_1+1/2)^2+2(j_2+1/2)^2+4j_3^2
                                      \in2\Z_2 .
\]
Hence $\bar\delta\in\F_2$, and
\begin{equation}\label{eq:trirameven}
 B(\delta^2/\alpha_U)=B(\delta^2)
             -2B(a\delta^2/\alpha_U)\in2\Z_2 .
\end{equation}
Moreover $\delta\notin 2\mathcal O$. Otherwise
$\delta=2z$ gives $\bar z\in\F_2$ by $B(\delta)=0$,
making $B(\delta x)=2B(zx)$ even.

\begin{theorem}\label{thm:triquadratic}
Let a commutative rank-eight Grothendieck ring of a
complex fusion category have irrational dimension and
trivial universal grading. If there are two lines and
the nonidentity line fixes exactly two simples, the
dimension field is quadratic.
\end{theorem}
\begin{proof}
It remains to rule out the two ramified quartic
cases. The support of $J$ is stable under the diagonal
action with signs. On it the pairs
$(b_U q_U,b_U y_U)$ are permuted by Galois conjugation.
For $q_U$ this is the usual translation. For $y_U$
use translation after inserting $U$, which has twist
one, and the fact that $V$ intertwines a diagonal
unit with its inverse between twist-one positions.
Indeed for the lower unipotent of parameter $-2$,
the two products with the diagonal have the same
lower left entry. Their upper left and lower right
entries differ by multiples of two since the diagonal
unit is odd. Explicitly, for $D_v=\operatorname{diag}(v,v^{-1})$
and $L=\left(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\right)$
we have $T^jD_vLT^{-j}=LD_v^{-1}$, with
$j=(v^2-1)/2$ and $v$ an odd representative. The sign on translation is
exactly the change in $b_U$ by the column of $A$.

Put $t_U=(y_U/q_U-2)/4=\delta_U/\alpha_U$.
Thus the pairs $(c_U,t_U)$ form a Galois-stable
multiset. A pair generating $K$ would account for
all four terms, giving
\[
 -4=\sum_U c_U t_U^2=\Tr_K(c_U t_U^2)
                 =4B(\delta_U^2/\alpha_U),
\]
contrary to \eqref{eq:trirameven}.

Each pair therefore lies in a quadratic subfield.
The cyclic quartic field has only the subfield
$\Q(\sqrt5)$ of degree two. In the biquadratic field
the others are $\Q(\sqrt2)$ and $\Q(\sqrt{10})$.
In the unramified subfield $\Q(\sqrt5)$,
$t_U$ would reduce modulo two to zero or one
since $\bar t_U=\bar\delta_U\in\F_2$.
In the other possible subfields $\Q(\sqrt d)$,
$d=2,10$, write $t_U=p+q\sqrt d$ with
$p,q\in\Z_2$. Here $p$ must be even, and the
same holds for the constant part in the unramified
case. Indeed $\delta_U\equiv t_U\bmod2\mathcal O$,
and $B(z^2)\bmod2$ is unchanged by adding
$2\mathcal O$ to $z$, since $2B$ is integral.
But $B(1)=3$, $B(d)=3d$ and $2B(\sqrt d)$ is even by the residue trace.
Since $\delta_U\notin2\mathcal O$, the unramified
case is impossible and $q$ is odd.

We thus have two conjugate pairs. In each,
$c_U=A+B_0\sqrt d$ with $A,B_0\in\Z_2$ and
$A$ odd. Its contribution to the last sum
in \eqref{eq:tridev} is
\[
  2A(p^2+dq^2)+4B_0dpq\equiv4\pmod8 .
\]
The sum cannot equal $-4$. This finishes the quartic
case. Use Theorem~\ref{thm:tristatic} to conclude.
\end{proof}
\subsection{Two fixed points in quadratic degree}
\label{sec:tridescent}
We now take $[K:\Q]=2$, writing $c$ for its
discriminant. There is no proper subcategory with an
irrational simple dimension. Indeed the cases with
identified lines in Theorem~\ref{thm:pairfinish} have
free line action. By Proposition~\ref{prop:shortbase}
only a Fibonacci object could intervene. The involution
then permutes the Fibonacci pairs preserving the two
ends, with one orbit already accounting for $1,g,f,gf$.
On the last two pairs it fixes either zero or four points.

\begin{theorem}\label{thm:tridescent}
There is a positive conjugate.
\end{theorem}
Suppose otherwise, maximizing $E$ by transport. Use
$s=\Tr_K(1/D)$, $t=\Tr_K(1/E)$, $\alpha=E/D$ and
the classes $L,W$ of Section~\ref{sec:twosign}.
By Lemma~\ref{lem:tridescent}, on the positive part
of the signed order the codegrees are
\[
             E,E',F,F',h,\qquad F>F',\quad h\in\Z .
\]
The first two are the dimension positions even if
$E=E'$. We use $\tau_+$ for the unit coefficient
after projection by $(1+g)/2$. Its values on the
order belong to $\frac12\Z$.

\paragraph{The spherical alternative.}
If the category is spherical, use its center and
the order of the category itself. The line $g$ has
dimension one because it fixes a simple. The dimension
pair and the Perron pair are disjoint, so $F=D$.
Take $L,L_1$ the restrictions of the two Perron labels.
As in the two-column argument of \cite[\S13]{R7},
the dimension pair contributes $s$ to $\tau_+(L)$.
The contribution of the Perron pair is
\[
    \frac{\FPdim L+\FPdim L_1}{D}
       \ \ge\ \frac{E'+E}{D'D}=N(\alpha)t .
\]
Indeed use the conjugate dimension on $L$ and the
dimension on $L_1$. The rational row contributes at
least $1/h$. Thus
$1/2\ge s+N(\alpha)t+1/h\ge1/2$.
Equality forces $\FPdim L=\alpha'$, irrational since
$0<\alpha<1$ is an algebraic integer. Hence $L$
generates, and equality on all its tensor powers
makes the conjugate dimension the Perron character.
This is a contradiction.

Henceforth $W$ generates the sphericalization. Its
ordinary dimension $D/D'$ is irrational, so the image
of the generated subcategory is the whole category.
Failure to generate upstairs would give a spherical
section, as in Theorem~\ref{thm:twoeight}.

\paragraph{Three invariant vectors.}
We prove
\begin{equation}\label{eq:tri250}
               t>1/250,\qquad \sqrt c<\alpha'<2s/t<250 .
\end{equation}
Use $Q_0$ as at \eqref{eq:trifourmoment}.
On the normalized sum $z_-$ of the two signed
vacuum minus vectors in Proposition~\ref{li:constant},
the expectation of $2S+V$, $V=ST^2S$, is $2t+Q_0$.
On the subspace fixed by $T^2$ and the diagonals
the real part of this compression is at least $-I$,
by \eqref{li:forms}.

Take the signed minus parts of
\[
                     m,\qquad Tw,\qquad w^+-B
\]
using normalized differences with their $J$-translates.
All three are fixed by $S$, by $T^2$ and by the
diagonals. Indeed this holds before projection by the
induction identities at \eqref{eq:triangles}, and $S$
interchanges the two commuting sign operators, sector
sign and translation by $J$. There is no overlap
with the translates, since neither $\varepsilon$
nor $\varepsilon g$ fixes a positive lift. Their
Gram matrix and inner products with $z_-$ are
\[
 G=\begin{pmatrix}
 8&2&-1\\
 2&8&5-2a\\
 -1&5-2a&8-3a
 \end{pmatrix},\qquad
                 (\sqrt2,0,0).
\]
On their span $2S+V$ is three. Therefore
\[
        4t+\sqrt{6t}\ \ge\ 2t+Q_0
         \ \ge\ 8(G^{-1})_{11}-1
          =\begin{cases}
             5/21&a=0,\\
             5/26&a=1,\\
             1/5&a=2.
           \end{cases}
\]
For the first bound project the unit to the dimension
pair as at \eqref{eq:twoqt}. This gives the claimed
lower bound for $t$. The other inequalities follow
from $\alpha'-\alpha\ge\sqrt c$ and
$\alpha't/s=(1+E'/E)/(1+D'/D)$.

\paragraph{Only one supplementary pair.}
Use the scales of Section~\ref{sec:twosign}, with
$k$ now denoting the scale of $E$. Thus
\[
 D=(k/q)P_n,\quad E=kP_e,\quad F=(k/r)P_j,
 \quad M_i=C_i(T_i-2),\quad n>\max(e,j),\quad j\ge1.
\]
Here we used the simplicity of the Perron root of
$W$. Let $a_0=N(\alpha)$ and
$d=(\alpha'-\alpha)^2=a_0(T_{n-e}-2)$.
By \eqref{eq:twoevenest}, retaining just the positive
pairs, $c\rho_n s^2\le(c,2)$. Since $n\ge2$,
$\rho_n\ge5/9$. Thus $c<1000$ by \eqref{eq:tri250}.
We have
\[
  a_0=q^2B_e/B_n<250,\quad d<250^2,\quad
  c\mid d,\quad a_0^2+1<a_0T_{n-e}.
\]
The mass and the projected determinant give
\begin{equation}\label{eq:trimass}
  C_e+r C_j+k/h=k/2,\qquad 2hB_eB_j\ \text{square}.
\end{equation}
For the latter use the determinant $1/8$ as in
Lemma~\ref{lem:tripos} and two quadratic factors
of discriminant $c$. Both factors have field $K$
since the signed dimension has this field and the
remaining two irrational codegrees occur singly.

The contribution to $\tau_+(L)=1/2$ at the dimension
pair is $s$. At the pair of $F$ it is at least
$r\lceil 2/\sqrt{B_j}\rceil/k$ by the trace and
AM--GM argument of Section~\ref{sec:twosign}. At
$c=5,8,12$ this forces $j\ge2$ by the index-one
calculation there. In particular $C_e+rC_j>qC_n$.
It follows that $m_0=N(E/F)=r^2B_e/B_j>1$.
Otherwise $r=1$ and $B_e=B_j$. Put $b=\max(e,j)$.
Then
\[
       \frac{C_e+C_j}{qC_n}\le
       \frac{2(1+u^{-b})}{\sqrt{a_0 u^{n-b}}}<1 .
\]
For even gap the denominator is at least $u$, and
for odd gap at least $\sqrt{B_1 u}$ by divisibility.
At five use $b\ge2$, and otherwise $u\ge2+\sqrt3$.

Use \cite[Lemma~12.5]{R7} on the projected order.
Here just the factor two for the unit coefficient
is needed. Indeed $2\tau_+$ is integral and
$L-L^\sigma$ and $W-1$ both vanish at the remaining
rational row. With
$g_*=\gcd(d/B_e,\sqrt{d(T_e-2)/B_e},M_e)$
this gives
\[
 r\mid2g_*,\qquad k\mid2g_*(T_e-T_j),\qquad
                kB_e\mid8d^2(m_0-1).
\]
Thus $k\le32g_*^2d^2<32\cdot250^8$. We also require
$k\mid 2(M_e+rM_j)$ and
$k\mid2(T_e M_e+r T_j M_j)$ using $W+W^{-1}-2$
and its product with $W+W^{-1}$.

\paragraph{The column test.}
The program \rankfile{checks/tridescent.py}{\texttt{tridescent.py}} takes
$T_1\le250^2+2$, $C_e<32\cdot250^8$ and
$T_{n-e}\le250^2+2$, so $T_n<10^{58}$.
Take $j,r$ as above, $k$ among divisors of the
indicated gcd and $h$ from \eqref{eq:trimass}.
Require divisibility into $E$, \eqref{eq:paircond},
the same prime supports for the two global norms,
the lower costs above and \eqref{eq:twoevenest} on
the positive pairs. This leaves eighteen possibilities.

Write $\beta$ for the evaluation of $L$ at the row of
$F$ and $y$ for its value at the rational position.
Both are totally positive integral, and
\[
  \frac{\beta}{P_j}=\frac{x+z\sqrt c/B_j}{2},\qquad
        qC_n+rx+yk/h=k/2,\qquad c z^2<B_j^2 x^2
\]
with $x,y,z$ integral, by the inverse different and
$P_j\mid\sqrt c$. Check the trace and norm of $\beta$
for integrality. Require $2\tau_+(L^2),2\tau_+(L^3)\in\Z$.
The eight surviving columns have $\beta>\beta'$.
Three have $\beta'<\alpha$, impossible since at
the corresponding label $A'$ one has
\[
     D\beta'/F'=\FPdim(\mathcal F A')\ \ge\ E/F'
\]
where $\mathcal F$ is the forgetful functor.
Four have equality. Then the common value is
irrational by $e+j>0$. The last has
\[
   (c,n,e,q,j,r,k,h)=(12,4,0,1,3,6,120,3),
   \qquad \beta=u,\quad \alpha=u^{-2}.
\]
Thus $D\beta/F=E'/F'$, again irrational, for the
label at $F$, using now the conjugate dimension.
In both equality cases the generated subcategory
maps onto the category downstairs. On it the
indicated spherical character is Perron by equality
on products. It therefore avoids the negative lift
of the unit, giving a spherical section, the final
contradiction. This proves Theorem~\ref{thm:tridescent}.%

\subsection{Small rows and the two differences}
\label{sec:trismall}
Work henceforth in the positive conjugate, in the
center of the category itself. Denote by $M$ the sum
of the vacuum pair. The other three positive labels
are called supplementary. We continue to write
$s=\Tr_K(1/D)$, $V=ST^2S$ and $\nu$ for the second
indicator class.

\begin{lemma}\label{lem:tric3}
The negative table with three sixes is impossible.
\end{lemma}
\begin{proof}
In this case $P^*=Q$ in suitable representatives.
The positive algebra therefore has a nonreal pair,
since $P,Q$ remain distinct there. There is room for
only one such pair, so $X,Y$ are self-dual, and
the pair is over an imaginary quadratic field.
At two each negative axis over the unramified base
has just one partner, by Proposition~\ref{li:conductor}.
Two of the axes have distinct primitive cube roots
at $P$. Neither dimension row can be a partner
there since it takes equal values at $P,Q$. Thus
the nonreal pair must partner these two axes, with
no further ramification. Each of the partner rows
has codegree $f$ of dyadic valuation one, by the
same proposition. Their entries $x,y$ on $X,Y$ are even
integers, since those values are real and reduce
to zero. The trace $b$ of the entry on $P$ is odd.

Comparing the norm and the length of the difference
of these two rows gives
\[
                 f=2(2+b^2+x^2+y^2).
\]
The three negative rows evaluate $\nu$ to zero,
since the free pairs are exchanged by duality.
On the nonreal pair the value is an integer $a$
and differs from two by $\pm x\pm y$. Apply
Proposition~\ref{li:rotation} to either of their dyadic
block sums at the vacuum. We get
\[
           a/f=1/6+1/f,\qquad
        (f/6-1)^2\le 2(x^2+y^2)\le f-6 .
\]
Since $f/2\equiv3\bmod4$, this leaves $6,30$.
At six $x=y=0$ and Perron orthogonality gives
$d_P=1$. At thirty $x^2+y^2=13-b^2$ is twelve
or four, incompatible with $\pm x\pm y=4$ in
even integers.
\end{proof}

In particular $P$ is self-dual and $Q^*=Q$ or
$gQ$. For a rational positive row $\lambda$
write $x,y$ for its fixed entries and $f$ for
its codegree. On the two differences of the
splittings over $X,Y$ for the algebra $1+g$,
let $J_\lambda$ be $f$ times the projection to
$\lambda$. As in Section~\ref{sec:onepair},
\begin{equation}\label{eq:tridiff}
  \operatorname{rank}J_\lambda=w_\lambda,\qquad
  J_\lambda\equiv
     \begin{pmatrix}x^2&xy\\xy&y^2\end{pmatrix}
                                      \pmod2 .
\end{equation}
Indeed the free module map now contributes the
five positive rows, with one difference at each
fixed point. At rank one $J_\lambda=bzz^{\mathsf t}$
for a primitive integral column $z$ and a positive
integer $b$ with $b\|z\|^2=f$. At rank zero or two
the matrix is zero or $fI$.

\begin{lithm}[Rank at ramification, {\cite[Theorem~6.18]{LI}}]
\label{li:ramrank}
Let a spherical fusion category of rank at least five have
irrational $D$ and a one-dimensional character of formal
codegree three. If three ramifies in $\Q(D)$, the rank is
five, six or nine.
\end{lithm}

\begin{lemma}\label{lem:tri34}
No positive codegree is three or four.
\end{lemma}
\begin{proof}
Either would be a unique, hence rational row by the
positive mass. At four, a single free entry of
modulus one would force a further line by
orthogonality to dimension. Thus both fixed
entries are odd. The only possible rank in
\eqref{eq:tridiff} is one. But $b$ would be odd
and both entries of $z$ odd, impossible at four.

Suppose there is a three-label $A$. Its only nonzero
entry off the lines is $-1$ at a fixed point $X$,
giving $d_X=2$. Thus $X^2=1+g+X$ by dimension and
evaluation. All other positive rows take value two
at $X$. Hence $XY=2Y$, $XP=P+gP$, $XQ=Q+gQ$.
The three exterior components over this subcategory
give $d_Y^2/6,d_P^2/3,d_Q^2/3$ integral by
Lemma~\ref{lem:mass}. Thus the dimension rows
belong to the geometric block of $A$ at three.
By Theorem~\ref{li:three}, $K$ is quadratic.
Now three ramifies by Proposition~\ref{li:conductor},
since the rational three-row has just one companion
factor, totally ramified. This contradicts
Theorem~\ref{li:ramrank} since the conjugate is positive
spherical of rank eight with $D$ irrational.
\end{proof}

\begin{proposition}\label{prop:triaone}
Write $A$ for the negative four-label and $C,H$
for the two remaining negative labels. With
$A(P)=-1,A(Q)=0$ the indicators of $P,gP$ agree.
The common positions of $m,w$ consist of $a$
distinct members of $B$ and $2-a$ supplementary
positions counted with multiplicities in $w$.
If $a=w_A=1$, then
\[
        m=M+A+C+H+\lambda+I+J,\qquad
        w^+=A+\lambda+Z+Z'.
\]
In this case all labels in $w$ occur singly.
Here $\lambda$ is rational, $I,J$ may be
interchanged by Galois, and $Z,Z'$ are outside
induction of the unit.
\end{proposition}

\begin{proof}
Existence and uniqueness of $A$ follow from
Lemmas~\ref{lem:trimoving}, \ref{lem:tric3} and
the rational negative table. A double negative
label in $w$ is impossible by \eqref{eq:triangles}
since at $a=2$ the squared norm of $w^+$ is three.
Neither vacuum occurs in $w$, by the absence of a
line other than the unit in the translated vacuum.
The count follows from \eqref{eq:triangles}.
For $a=w_A=1$, the two remaining squares at
twist one give $Z,Z'$ and the single supplementary
position $\lambda$ is rational by Galois invariance.
The argument of Lemma~\ref{lem:tripairsign}
excluding a single double at twist minus one
applies unchanged.

The assertion on the indicators is Lemma~\ref{lem:triqq}.

\end{proof}

For clarity, at a negative label $U$ the two
entries of $Sw^\pm$ are
\[
        (Sw^+)_U=(w_U-1)/2,\qquad
        (Sw^-)_U=-(1+w_U)/2 .
\]
Indeed add $SB$ to $w^+-B$ for the first one
and use $Sw=m-2B$ for the second.

\paragraph{The case $a=w_A=1$.}
Assume this overlap through the end of
Section~\ref{sec:triplane}.
Write $X$ for the fixed object with commuting
actions, $Y$ for the other one. Both are self-dual.
The entries of $I,J$ at the fixed points vanish
modulo any prime over two. Indeed, on the two
differences the action is diagonal with rows
$\lambda,A$ since the eigenvalues of $g$ differ.
The operator for $I$ or $J$ on this space is zero.
The parity argument of \eqref{eq:tridiff} thus
gives the assertion, using the product with the
dual entry on the diagonal. In particular $I,J$
are real, as are all positive characters, by
duality on the positive basis.%

\subsection{The two missed positive positions}
\label{sec:triangles}
Keep $a=w_A=1$ and the notation of
Proposition~\ref{prop:triaone}.
Put $f=f_\lambda,l=f_I,h=f_J$. The last two codegrees
are rational or conjugate over $K$. Use
\[
 b=\lambda(\nu),\quad x=\chi_I(\nu),\quad
 y=\chi_J(\nu),\quad Q_0=\Tr_K(d(\nu)/D),
 \quad G=D/\dim Z,\ \ G'=D/\dim Z'.
\]
Here $d$ denotes dimension. Put $R=8$ if $Q,gQ$
are self-dual with the same second sign, and $R=6$
otherwise. This is the squared norm of $\nu$ in
the positive projection. Put $B_0=1$ if $Q$ is
self-dual and $B_0=3$ otherwise. We have
\begin{align}
 s&=1/2-1/f-1/l-1/h,&
 z&=1/G+1/G'=1/4-1/f,\label{eq:trimasses}\\
 Q_0&=1-b/f-x/l-y/h,&
 A_0&=\Tr_K(d(\nu)^2/D)=R-b^2/f-x^2/l-y^2/h .
 \label{eq:triparse}
\end{align}
Indeed use the unit coefficients and Parseval on
the positive algebra, with $\nu$ invariant under
duality. In particular $Q_0^2\le sA_0$.

\begin{lemma}\label{lem:trib}
We have
\[
 f=4+2u_0^2+v_0^2\quad(u_0,v_0\in\Z),\qquad
 b^2\le B_0(f-4),\qquad
     b=\begin{cases}1&f\text{ odd},\\
             f/2-2\bmod4&f\text{ even}.
              \end{cases}
\]
In the even case $4\mid f$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:trieight} on $z_{\rm sign}=-1$,
$\widetilde g=1$ in the relative center, the rows
of $w^+$ have weights $2,2,2,1$. The first assertion
follows from the row of $A$. Insert $(1,\widetilde g)$
as at \eqref{eq:twoznorm}. The second indicator
entries on $w^+$ satisfy
\[
       V_{1A}=0,\qquad V_{1Z}+V_{1Z'}=-b/f,\qquad
       b^2/f+G|V_{1Z}|^2+G'|V_{1Z'}|^2\le B_0 .
\]
Use $V(w^+-B)=w^+-B$ and $VB=B$ for the sum.
For the norm the inserted class is supported on
this summand by the pointed second rotation.
Thus it has zero coefficient on either lift of $Y$,
since $\widetilde g$ interchanges them, while the
coefficients are opposite on the two lifts.
The unit pair and the $P$ pair cannot contribute
since their projections downstairs have $U^*\ne gU$.
This leaves the two lifts of $X$ and possibly
the four lifts of $Q,gQ$ if they are dual downstairs.
Each coefficient is zero or a sign. Divide by two
as in \eqref{eq:twoznorm}, then use weighted
Cauchy--Schwarz and \eqref{eq:trimasses}.

For odd codegree use Proposition~\ref{li:rotation}. Otherwise
the fixed entries of $\lambda$ are even by
\eqref{eq:tridiff} and the length. The negative table
modulo two gives $\lambda(P)$ odd and $\lambda(Q)$
even, except possibly at the negative triple
$4,6,12$. In the latter case a row with $\lambda(Q)$
odd would be in the dyadic block of the negative six.
This is impossible by the following block calculation.

Write $C,H$ for the negative six and twelve when
present. In the geometric dyadic block of $C$ there
is only one other factor, totally ramified with
maximal order, by Proposition~\ref{li:conductor}. The block
sum $v$ satisfies
\[
              (v,m-w)=2(v,B)=2
\]
by \cite[\S3.2]{R7} applied to $SB$. Thus the
other factor is a single missed axis. Indeed a factor
containing $\lambda$ would be that rational axis
alone, making the left side one. Every other axis
is missed. This proves the assertion about $\lambda(Q)$.

Now $4\mid f$ by the length. In the evaluation of
$\nu$, the two line contributions and the contributions
at $P,gP$ sum to zero modulo four. Those at $Q,gQ$
give zero modulo four as well. With the fixed entries
$2a,2a'$, we get $b\equiv2a+2a'\equiv f/2-2\bmod4$.
\end{proof}

\paragraph{The missed rows.}
In the case $4,6,12$ call the partner of $C$ in the
proof $I$. It is a rational row and $v_2(l)=1$.
Indeed, the dual of its local order on this axis
is the maximal ideal. Any conjugate would also have
valuation one in its codegree, since codegrees are
$d$-numbers. Both fixed entries vanish in residue as
above, so the only other residue possible is that
of $A,H$. This block cannot take another axis of
valuation one by Proposition~\ref{li:conductor}. This proves
rationality and also makes $J$ rational. In all
other cases the two missed positions reduce to
$A$. Their codegrees when rational are divisible by
four. The block already includes $A$ and the two
other negative rows, so an unramified axis of
valuation one cannot occur. Nor could a ramified
quadratic factor of this valuation meet any other
factor, since the different exponent is at least
two and the lattice on the factor contains the
codegree times the inverse different. The same
argument applies at $J$ for the triple $4,6,12$.
Here and below a row of even codegree with both
fixed entries zero in residue reduces on $P,Q$ by
the negative multiplication table, since the two
line signs coincide in residue.

For $4,6,12$ put $t=6V_{1C}$. By Lemma~\ref{lem:triqq}
and \eqref{li:moment} on $C+I$,
\begin{equation}\label{eq:trisix}
 t=V_{1H}=0,\qquad x=1+l/6,\qquad l\equiv6\bmod12 .
\end{equation}
Indeed $x$ is integral and $v_2(l)=1$. Also $l<312$
by $x^2/l\le8$. Some finite tests also allow $t=\pm2$
with $x=1+(1-t)l/6$.

At any rational missed character reducing to $A$,
the same parity calculation as at $\lambda$ gives
$x\equiv l/2-2\bmod4$ or $y\equiv h/2-2\bmod4$.

\paragraph{Upper and lower estimates.}
If $l,h$ are rational, put $a=1$ at $4,6,12$ and
zero otherwise, using $t=0$ when $a=0$. Set
\begin{equation}\label{eq:triL}
   L=s^2+2(1/f^2+1/l^2+1/h^2)+3/16+a/144+z^2 .
\end{equation}
Then
\begin{equation}\label{eq:triQlower}
 Q_0\ge \max\left\{
    3L-7/8-s,\quad -2+4s+\frac{2(3/4-s)^2}{7/8-L},
                 \quad 5/26-2s\right\}.
\end{equation}
Indeed use $SM/\sqrt2$. The mass at one is at
least $L$ by projection to $m,Z,Z'$ with
Cauchy--Schwarz on the last two and on $C,H$.
The mass at minus one is at least $1/8$ by $w^-$.
Remove this mass in the two moment estimates of
Proposition~\ref{li:constant}. The last bound comes
from the three invariant vectors of
Theorem~\ref{thm:tridescent}. For rational characters
at $I,J$ use also
\begin{equation}\label{eq:triV}
      Q_0^2+3b^2/f^2+2x^2/l^2+2y^2/h^2+t^2/9\le1 ,
\end{equation}
by projecting $VM/\sqrt2$ to the same positions,
retaining $C,H$ only for $4,6,12$.
This also applies with the two evaluations replaced
by their common mean at a conjugate pair.

On the normalized vacuum difference use the modes
of Section~\ref{sec:twoextra}, in particular
\[
 s\le1/\sqrt c+2/D,\qquad
 j s+Q_0\le R_j/\sqrt c+2j/D+2\sqrt{8/D},
\]
where $(j,R_j)=(0,1)$ at odd $c$, $(2,2)$ at even
$c$ or $c\equiv5\bmod8$, and $(4,3)$ at
$c\equiv5\bmod8$. These are estimates on $S$
and $jS+V$. If $G,G'$ are irrational, ordered
$G>G'$, also retain the normalized difference at
$Z,Z'$. Thus for the $j$th bound the sum of squares
of the positive parts of
\begin{equation}\label{eq:triZ}
 js+Q_0-2j/D-2\sqrt{8/D},
 \qquad jz-b/f-2j/G-2\sqrt{B_0/G}
\end{equation}
is at most $R_j^2/c$. Indeed $Z,Z'$ form an orbit
by the relative interpretation, with the second
entries summing to $-b/f$ and the larger-codegree
entry bounded as in Lemma~\ref{lem:trib}.
For $S$ alone the differences are $s-2/D,z-2/G$.%

\subsection{Bounding the three rational codegrees}
\label{sec:tritails}

\begin{proposition}\label{prop:tritails}
Suppose $a=w_A=1$. If $l,h$ are rational, take $l\le h$ except at
$4,6,12$ where \eqref{eq:trisix} specifies $l$.
Then $f<5000$ and $h<30000$.
\end{proposition}

\begin{proof}
Suppose first $f\ge5000$. Then
$s\ge5/24-1/f>.208$, as $l,h$ are multiples
of four at least eight except for the single
possible $l$ of \eqref{eq:trisix}. Since $f\mid D$
we have $D\ge sf^2/2>2500000$. Now $G,G'$ are
irrational. Otherwise the three unit fractions
of denominators $f,G,G'$ sum to $1/4$, giving
maximum denominator $420$ by sorted division.
These are algebraic integers since their squares
are modular formal codegrees. Being $d$-numbers
in $K$, they are a pair of some index $i>0$
and integral scale. Thus $C_i/z$ is integral,
so $f-4\mid16C_i$ and
\[
          G>T_i/z\ge4((f-4)^2/256-2)>389000 .
\]
The projection on $S$ alone gives $c=5,8$.
By \eqref{eq:triZ}, with $|b|/f<.0245$, we obtain
\[
    4s+Q_0<.934 \quad(c=5),\qquad
    2s+Q_0<.535 \quad(c=8).
\]
For $l,h\ge8$ the first lower bound
in \eqref{eq:triQlower} gives $4s+Q_0>.998$,
and $2s+Q_0>.535$ unless $l=h=8$. For the latter
one can use $s\ge1/2-1/8-1/12-1/5000$ and
$2/l^2+2/h^2\ge(1/2-1/f-s)^2$ when the two
are not both eight. For $l=6$ and $h\ge12$
the bounds are $1.04,.54$ respectively.
Indeed the lower expressions $3L+3s-7/8,3L+s-7/8$
increase with either denominator in these ranges.

At $l=h=8$ both characters are rational. A real
quadratic pair of codegree eight would have field
discriminant dividing sixteen by the row distance,
hence eight. Its value on $P$ reduces to one, so
its trace there is twice an odd integer. The
sum of the rows has squared length sixteen, already
used on the two lines and $P,gP$. This would force
$d_P=1$. Thus $x,y\equiv2\bmod4$, and
\eqref{eq:triQlower} together with the upper bounds
forces $x+y=8$, violating \eqref{eq:triV}.
At $l=6,h=8$, \eqref{eq:trisix} and the parity calculation
following it give $x=2$ and $y\equiv2\bmod4$.
They give no $Q_0=1-b/f-x/6-y/8$ in the window
$.077<Q_0<.12$ just obtained.

\paragraph{The other tail.}
Suppose $h\ge30000$. Put $p=16/30000^2$.
Since $s>1/8$ we have $1/D<p$ by $h\mid D$.
If $f\ge200$ then $s>.328$, $Q_0>.15$ by
\eqref{eq:triV} and the separate bounds
$|b|/f\le\sqrt{3/f}$, $|y|/h\le\sqrt{8/h}$.
If $l\ge200$ then $s>.294$ and
$Q_0> .36$ using $|b|/f\le\sqrt3/4$ and the norm
on $I,J$ together. Both are impossible by the
height estimates, using $j=4$ at five, $j=2$ at
eight or twelve, and $S$ at larger discriminants.

For the remaining small ranges the calculation is
\rankfile{checks/tritails.py}{\texttt{tritails.py}}. In the upper bounds group
the fields by using $5,8,13,17$ for five, the
even discriminants, the remaining $5\bmod8$
discriminants and those $1\bmod8$ respectively.
Use
\[
 s_*=1/2-1/f-1/l,\quad Q_*=1-b/f-x/l,\quad
 m_*=R-b^2/f-x^2/l .
\]
Take $s_*-1/30000\le s\le s_*$ and
$|Q_0-Q_*|\le\sqrt{m_*/30000}$. Test
$Q_0^2\le s_*m_*$, \eqref{eq:triQlower},
\eqref{eq:triV} and the upper bounds before
\eqref{eq:triZ} by separate endpoints, omitting
$1/h^2$ and $y^2/h^2$. With the restrictions
on $f,b,l,x$ above the only tuples
$(f,l,b,x)$ are
\[
       (5,16,1,10),\quad (5,20,1,12),\quad
       (7,12,1,8),\quad (8,6,2,2).
\]

In the last case $c=5$. Since all complementary
codegrees are static, $3\mid T_n-2$ by
\cite[\S16]{R7}, or by pairing the translated
vacuum minus the unit with the restriction of
the six-label. Hence $n$ is even by the order
of $u$ at three. The projected determinant requires
$2cf l h B_n$ square, so $h=30v^2$. At three
the positive six must be paired with the $h$-row,
since three is inert in $K$ and the negative rows
are separated by $g$. Hence $3\nmid v$ by
Proposition~\ref{li:conductor}. The block sum of reciprocals
gives $1/6+1/h$ integral at three, and thus $s$
integral there. But $D\equiv0$ at three and
$u^n\equiv1$, impossible since $s=(1+u^n)/D$.

\paragraph{Three compressed columns.}
On $M,\lambda,I$ use the four forms
\eqref{eq:twoforms} with the corresponding
projection onto $m,w^+-B$. For odd $f$ in the
list write the matrices of the forms $S,V$ as
\[
 \begin{pmatrix}
 2s&2/f&2/l\\
 2/f&a/f&r/f\\
 2/l&r/f&j/l
 \end{pmatrix},\qquad
 \begin{pmatrix}
 2Q_0&2/f&2x/l\\
 2/f&a/f&r/f\\
 2x/l&r/f&k/l
 \end{pmatrix}.
\]
Here $a,r,j,k$ are integers by insertion and
rationality, with $f\mid lr$ and $k$ even. Indeed
the fixed entries of $I$ are even and each pair
has the same square at its two members. Use
rotation parity on the insertion of $I$.
The common column uses Proposition~\ref{li:rotation}.
The sum of the three negative entries of that
column is zero by $SB=(m-w)/2$. Hence the bound
at twist one for $5Se_\lambda$ or $7Se_\lambda$,
the norm of $Ve_I$ and the first moment of $Se_I$
give respectively
\[
 2+a^2+r^2+(f-2-a-r)^2\le f+(f-1)a,\qquad
 2x^2+k^2\le l^2,\qquad 2(2+j^2)\le l^2+lj .
\]
Use that the $S$-image of $\lambda$ is supported
on $f$-power twists, with Galois mean at least
$-1/(f-1)$. The identity and projection forms are
\[
              \operatorname{diag}(2,1,1),\qquad
    \frac1{39}\begin{pmatrix}20&12&10\\12&15&6\\10&6&5\end{pmatrix}.
\]
Substitute $s_*,Q_*$ and increase the first diagonal
of each of the four tests by $1/30$, covering
$2\sqrt{8/30000}+16/30000$. For none of the
three triples of odd $f$ are all four matrices
positive semidefinite. This proves the bounds.
\end{proof}
\subsection{The shared four and three rational codegrees}
\label{sec:triplane}

\begin{theorem}\label{thm:triplane}
With $a=w_A=1$, the two missed positive codegrees
are irrational.
\end{theorem}

Suppose both rational. Use the notation of
Sections~\ref{sec:triangles}--\ref{sec:tritails}.
The small rows determine a rational plane.
Frobenius divisibility bounds the position in that plane
without any a priori bound on the fusion coefficients.

\paragraph{Ranges.}
At most one of $f,l,h$ reaches $200$. Indeed if both
$l,h$ do, then $s\ge.29$ and
$Q_0\ge1-\sqrt3/4-\sqrt{16/200}>.28$.
If $f$ and one missed codegree do, the other one,
if at least eight, gives
\[
 s\ge.365,\qquad Q_0\ge1-\sqrt{3/200}-1/\sqrt2-.2>-.031
\]
by \eqref{eq:triV}. At six use \eqref{eq:trisix}
to get $s>.323$, $Q_0>.34$. In each case
$D\ge s\cdot200^2/2$. Use $4S+V$ at five,
$2S+V$ or $S$ at eight and $S$ at larger
discriminants, as in Section~\ref{sec:triangles}.

Use the totally positive fundamental unit $u>1$ of
$K$ and
\[
 D=(1+u^n)/s,\quad T_n=u^n+u^{-n},\quad
 T_n+2=B_n C_n^2,\quad k_0=C_n/s .
\]
Thus $B_n$ is squarefree and $D$ has content $k_0$
and norm $B_n k_0^2$, as in \cite[\S12]{R7}.
In particular $B_n\mid c$. Put
\[
 L_0=\operatorname{lcm}(4,f,l,h),\qquad
 A_0=L_0s .
\]
Here $A_0$ denotes the integer in this formula,
independently of the second moment above.
Require
\begin{equation}\label{eq:trik}
 L_0\mid k_0,\qquad L_0\mid2(T_n-2),\qquad
 c s^2\frac{T_1-2}{T_1+2}\le1,\qquad
 s^2\le 1/c+4/(B_n L_0^2).
\end{equation}
Indeed all four denominators divide $D$. For the
second test put $W=F(P')$ for the restriction of the
second vacuum label. Project $W-1$ by $1+g$.
Its pairing with the restriction of any label of $m$
of rational codegree $t$ is $2(T_n-2)/t$, by the
evaluations on the two vacuum characters. The last
two inequalities follow from $c(s^2-4/N_K(D))\le1$.
If all negative codegrees are rational the projector
is unnecessary and $L_0\mid T_n-2$.

It follows that $(L_0,A_0)\mid4$, with the gcd
dividing two if $16\mid L_0$. Indeed $A_0\mid C_n$.
At $8\parallel L_0$ in the moving negative case use
also $c=8,12$. In either case $v_2(T_n+2)\le4$,
so $v_2(C_n)\le2$. Indeed for $T_1=6$ the traces
alternate between $2,6$ modulo sixteen starting at
$T_0=2$. For $T_1=4$ they repeat $2,4,6,4$ modulo eight.
Thus for odd $n$ the valuations of $T_n+2$ are three and one,
respectively. For even $n=2m$ use $T_{2m}+2=T_m^2$.
Also $c<4096$, since otherwise $T_n\ge64$, $s<.017$
and $1/D\le s/64$. The upper estimates of
Section~\ref{sec:triangles} for $2S+V$ or, at odd
$c$, for $V$ give $2s+Q_0<.15$, contradicting
\eqref{eq:triQlower}.

Let $\delta=1$ for three rational characters, or
the field discriminant for a pair of conjugate
characters at $l=h$. The determinant with weights
$2,2,2,1,1$ gives
\[
                2c B_n f l h\sim\delta
\]
in rational squareclasses. Indeed the two possible
permutation signs are the quadratic characters of
$c$ and $\delta$. The calculation
\rankfile{checks/tristatic.py}{\texttt{tristatic.py}} gives $12611$ choices of
$(f,l,h,c,B_n,\delta)$ after the preliminary tests
of Section~\ref{sec:checks} and retains $3203$
after the moment bounds.

\paragraph{Three rows.}
Use orthogonality as in Section~\ref{sec:twostatic}
on $1,P,Q,X,Y$ with the indicated weights. On
a rational row use first coordinate one and
squared length the codegree. On a conjugate pair
use $(p\pm q\sqrt\delta)/2$ with integral orthogonal
rows $p,q$ of first coordinates $2,0$, lengths
squared $2h,2h/\delta$, and $p\equiv\delta q\bmod2$.
In particular $\delta\le h$ since $q$ is orthogonal
to dimension, and $\delta\mid h^2$ by the trace
discriminant. Test the rational parities in
Section~\ref{sec:triangles}. At a rational row the
$Y$-entry is even by the differences. If the
$X$-entry is even too, use the residues at $P,Q$
already proved. On each row with first coordinate
positive require a negative entry. If it is the
only nonzero entry off the lines, use orthogonality
to dimension and the strict inequality $d_i>1$ there.

Write $v$ for the primitive nonnegative integral
direction of $d-d'$, $N_0=(v,v)$ and
$\Delta=N_0/s$. Put
\[
 H_0=1,\qquad H_j=-s^{-1}\sum_i\chi_i(j)/f_i
                             \quad(j\ne0),
\]
summing over the three supplementary rows. As in
Section~\ref{sec:twostatic}, $d=H+\alpha v$ with
\begin{equation}\label{eq:trir}
 \Tr\alpha=r/(2s),\qquad N_K(\alpha)=-1/(sN_0),
 \qquad \Delta r^2=4(T_n-2),\qquad r\in\Z_{>0}.
\end{equation}
Here $(1+g)(W-1)=rv$, explaining the factor two.
For completeness, $sH$ is the projection of the unit,
so $\|H\|^2=1/s$ and $H\perp v$. Use $(d,d')=0$
and evaluate $rv$ on $d,d'$ for the formulas.
Writing $d=b+xv$ with $b$ integral by B\'ezout
as in \cite[\S16]{R7}, the Gram determinant of
$b,v$ is $\Delta$, so $\Delta$ is integral.
It has squareclass $cB_n$. At a zero of $v$ require
an integral dimension, greater than one off the lines.
If $v$ is supported on just one fixed point,
the seven other simples give an integral subcategory
by positivity, contrary to Theorem~\ref{thm:irrone}.

Use \eqref{eq:twoRprod} on the positive algebra with
$j=r/2$ for the triple coefficient at the unit.
For triples of free representatives subtract $1/2$
on $PQQ$ and also on $QQQ$ for $4,6,12$. The result
must be a nonnegative integer. Indeed the two choices
obtained by changing a representative differ by
the negative coefficient, which is odd just there.
This test allows a difference of either sign and
can ignore its size. Elsewhere use the actual
coefficient. Solve the resulting linear congruences
in $r$.

\paragraph{A bound from simple norms.}
For each remaining plane there is at least one $i$
with $H_i v_i\ne0$, checked in \rankfile{checks/triplane.py}{\texttt{triplane.py}}.
For such an $i$ clear denominators to write
\[
 N_K(d_i)=H_i^2-\frac{v_i^2}{sN_0}
            +\frac{H_i v_i}{2s}r=\frac{a_i+b_i r}{e_i}.
\]
Write $s=p_0/q_0$ in lowest terms. By \cite{BSP},
$N_K(d_i)\mid N_K(D)=(16+\Delta r^2)/(4s^2)$.
Eliminating $r$ gives the useful divisibility
\begin{equation}\label{eq:triresultant}
     a_i+b_i r\mid e_i q_0^2(16 b_i^2+\Delta a_i^2).
\end{equation}
The right side is strictly positive. Use the
minimum of the resulting upper bounds on $r$.
For each trace in range test \eqref{eq:trik},
\eqref{eq:trir}, the triple conditions, and
integrality of the simple traces and norms.
Traces are nonnegative by Perron domination,
norms divide $N_K(D)$ and each simple discriminant
is $c$ times a square. Finally on the two differences
of the module category the actions are $\lambda,A$.
Thus, for every $U$,
\[
 [UX:Y]\equiv0,\quad [UX:X]\equiv\lambda(U),\quad
        [UY:Y]\equiv A(U)\pmod2 .
\]
Indeed differences and sums act alike in residue.
The largest index reached in the trace loop is $172$.
There are $32$ results before the last parity test,
$20$ after it, and five tables after forgetting
which character is shared and ordering the two fixed
positions by trace.

\paragraph{The five tables.}
Call the fixed positions in this order $U,W_0$.
In the table, write $d=(P,Q,U,W_0)$ for the
nontrivial dimensions and $t[p,q,x,y]$ for a
supplementary row of codegree $t$ with these
four entries. For the first two lines use
$(c,k_0,p_*,e)=(5,80,9+4\sqrt5,2)$ or
$(17,272,33+8\sqrt{17},4)$, respectively.
Put $p=9+4\sqrt5$, $z=2+\sqrt3$, $r_0=\sqrt{105}$.
\[
\begin{array}{c|c|l}
D& d &\text{supplementary rows}\\\hline
k_0 p_* &(p_*,(p_*-1)/e,p_*-1,p_*+1)
 & 8[-1,0,2,0],\ 8[1,0,0,-2]\\
 &&(k_0/2)[-1,2e,-2,0]\\[2pt]
160p&(p,p+1,p+1,2p-2)&5[-1,0,0,1],\ 8[1,0,-2,0]\\
 &&16[1,-2,2,0]\\[2pt]
48z^2&(2z-1,2z,2z,6z-2)&8[1,0,-2,0],\ 16[1,-2,2,0]\\
 &&48[-3,-2,-2,4]\\[2pt]
840(41+4r_0)&(41+4r_0,40+4r_0,&5[1,0,0,-1],\ 6[-1,1,0,0]\\
 &60+6r_0,84+8r_0)&28[-1,-2,4,0]
\end{array}
\]

At $105$, one of $P,gP$ occurs oddly in $QQ^*$,
by the negative table. Thus both their indicators
are positive by \cite{R7} and Proposition~\ref{prop:triaone}.
This contradicts evaluation one at the five-row.

\paragraph{The discriminant twelve.}
Call the three supplementary labels $I,J,L$ in the
order displayed, independently of the earlier
labelling. The dimension of $L$ is $z^2=1+2d_P$.
It contains the unit once on restriction. Since
$d_Q=d_U=d_P+1$, $d_{W_0}>2d_P$ and there is
at most one $g$, the remainder consists of two
members of $P,gP$ with repetition allowed. Hence
$S_{IL}=3/8$, $S_{JL}=3/16$ by evaluation.
Inverting at $W_0$ gives
\[
      [FI:W_0]=20/8+4(3/8)=4,\qquad
      [FJ:W_0]=20/16+4(3/16)=2 .
\]
By dimensions $FI=1+g+4W_0$, $FJ=1+2W_0$,
so $I$ is shared. Thus on $A,I,J$ the matrix
of $S$ is
\[
 \begin{pmatrix}
 0&0&1/4\\0&1/4&1/8\\1/4&1/8&1/16
 \end{pmatrix}.
\]
For the top left entry, $4Se_A$ on $B$ has even
integral entries, the last two equal, with sum
zero. Indeed $A$ reduces to the dimension row
at two. All negative codegrees have valuation
at most three by \eqref{eq:triminus} and the
rational table, and $v_2(D)=4$. Equality holds
at the conjugate pair $C,H$ by rationality of the
$A$-column. A nonzero triple costs at least
$24$ squares against a total of $16$.

Let $\Pi$ project to $\langle m,w^+-B\rangle$.
The sum of the first and last forms of
\eqref{eq:twoforms} gives $I_{\rm op}+2S-3\Pi
\succeq0$ on the upper triangular invariants.
On the displayed positions its matrix multiplied
by $26$ is
\[
        \begin{pmatrix}16&-12&3\\-12&9&-11/2\\
                        3&-11/2&77/4\end{pmatrix}.
\]
Indeed the two invariant vectors have Gram entries
$8,-1,5$, and restrictions $(1,1,1),(0,1,0)$.
The column $(3,4,0)^t$ has zero form value but
nonzero pairing with the last position, impossible.

\paragraph{A twist-one vector.}
For the remaining three possibilities write
$D=k_0 p$ with $p=9+4\sqrt5$ or $33+8\sqrt{17}$.
Here $C,H$ have codegree eight and are conjugate,
since $3\nmid N_K(D)$ and Lemma~\ref{lem:trimoving}
excludes a moving pair. As above for $b=4Se_A$
the entries on $B$ are even, with sum zero and
$b_C=b_H$. Hence they vanish. On $M$ the entries
are one and on all three supplementary positions
they are even, by $A$ in residue and the displayed
dimensions.

We claim $Ve_A=e_A$. On twist-one positions the
entries of $4Ve_A$ are even integers by rotation
parity as in the proof following \eqref{eq:twoforms}. They are
zero on $M$, equal at $C,H$ by character conjugacy,
and have sum four on each of $B,m,w^+$.
By the norm the only alternative to the claim
has entries two at $C,H$, zero at $A$. Its two
remaining entries must then be two at $Z,Z'$,
as the sum on the supplementary positions vanishes.
But pairing with $Se_1$, fixed by $V$, would give
$1/4=(1/4+1/4-1/f)/2$, impossible.

Consequently $b=b_++b_-$ has support only at
twists $1,-1$, with eight squares at each by
$S_{AA}=0$. The sum on $m$ is four. Hence
\[
 b_+=M+2L+\epsilon_1 T_1+\epsilon_2 T_2,
       \qquad \epsilon_i=\pm1 ,
\]
with $L$ supplementary and $T_1,T_2$ distinct
outside $m$. Here subscripts on $T$ denote
labels. Since $STS=T^{-1}ST^{-1}$, the vector
$b_+-b_-$ is fixed by $S$, so
\begin{equation}\label{eq:trifixed}
           S(b_++2A)=b_++2A .
\end{equation}
At the vacuum this gives
\[
  \epsilon_1\frac{\dim T_1}p+
  \epsilon_2\frac{\dim T_2}p
       = k_0/2-\Tr(p)-2k_0/f_L
       \in\begin{cases}
           \{2,18\}&k_0=80,\\
           \{22,42\}&k_0=160,\\
           \{2,66\}&k_0=272 .
          \end{cases}
\]
At $160$ the five-row cannot be $L$ since
$S_{A,L}=1/2$.

\paragraph{The two odd dimensions.}
Let $d=\dim T_i$. It is a dyadic unit, by $b_{T_i}$
in residue. Since $D/d$ is integral by modular
divisibility, $N_K(d)$ divides $k_0^2$. Every
simple dimension is a rational integer modulo four,
so $N_K(d)\equiv1\bmod4$. Thus
$N_K(d)=1,c,c^2$, and $d$ is totally positive.
It follows that
\[
              d\in\{1,c,(p+1)/2\}\cdot p^{\Z}.
\]
Indeed $(p+1)/2$ has norm $c$, and the unique
prime over $c$ is ramified. After removing the
indicated factor we have a totally positive unit
scalar modulo four. At $17$ the fundamental
totally positive unit is $p$ by the continued
fraction of $\sqrt{17}$. At five the fundamental
one is $(3+\sqrt5)/2$, of order three in residue,
with cube $p$.

A rational $d$ would give a central line over
$g$, as every nonline has strictly positive
radical coefficient and $w$ is multiplicity free.
This is impossible when $a=1$. Indeed naturality
of a half-braiding with $g$ on a map $Ug\to U$
forces the commutator at every fixed simple to be
the same self-crossing scalar. Also $1\le d\le k_0p$
and $p^2>k_0$. Thus with $\eta=(p+1)/2$ the
possible $d/p$ lie among
\[
               1,\ c,\ p,\ cp,\ \eta/p,\ \eta,\ \eta p .
\]
In a nonzero rational signed sum of two entries,
the only possible nonrational summands are
$\eta/p,\eta$ taken with the same sign. Their
sum is $1+\Tr(p)/2$. Comparing the rational
sums with the required values leaves only two
copies of $1$, both positive. Thus $k_0=80$ or
$272$ and $f_L=8$.

The sum of $b$ on $w^+$ is zero by the overlap
identities. Consequently $T_1,T_2$ both miss $w$
and $L$ is not shared. Now $FT_i$ has dimension
$p$ and no line. In the first two tables the only
possibility is $P$ or $gP$, since $d_U=p-1$ and
$p/d_Q$ is irrational. As $b_{T_i}=1$, we get
$FT_i=gP$. At $T_1$ equation~\eqref{eq:trifixed}
reads
\[
     S_{T_1,T_1}+S_{T_1,T_2}
               =1/2-2/k_0-\chi_L(P)/4 .
\]
The absolute value on the left is at most
$2p/k_0<1/2$ by the character bound. Hence
$\chi_L(P)=1$. For the other eight-label $I$,
with $\chi_I(P)=-1$, the same invariant gives
$2S_{I,L}=0$, as $S_{I,A}=0$ and the two
$T_i$ cancel $M$. But then
\[
              [FI:W_0]=\Tr(d_{W_0})/8-2S_{I,L}
                            \in\{20/8,68/8\}.
\]
Neither value is integral. This proves
Theorem~\ref{thm:triplane}.\qed%

\subsection{The moving pair with a shared four}
\label{sec:trimove}

\begin{theorem}\label{thm:trimove}
In the quadratic case with two fixed points,
$a=w_A=1$ is impossible.
\end{theorem}

Suppose otherwise. By Theorem~\ref{thm:triplane}
the missed pair $I,J$ has codegrees $l,l'$ with
$l>l'$. In particular the negative triple is
not $4,6,12$ by Section~\ref{sec:triangles}.
Keep $T_n,B_n,C_n$ and the other unit notation,
putting $P_j=(1+u^j)/C_j$ and
$\rho_j=(T_j-2)/(T_j+2)$. Write
\[
 D=k_0P_n,\quad l=kP_i,\qquad
 r=\Tr_K(1/l)=C_i/k,\qquad
 a_0=s+r=1/2-1/f.
\]
The two positions have character field $K$, since
there are just two and their codegrees lie in $K$.
We have
\begin{equation}\label{eq:trimove}
       0<i<n,\quad f\sim 2B_iB_n,\qquad
             c(s^2\rho_n+r^2\rho_i)\le1 .
\end{equation}
Indeed the restriction of the second vacuum label
has irrational dimension $u^n$ and generates, by
Section~\ref{sec:tridescent}. Its value on $I$
is $u^i$, giving strict inequality. The determinant
uses two transpositions. The last estimate is the
$S$ bound with both normalized differences.

\paragraph{Indices.}
Since $a_0\ge3/10$, we have
$c a_0^2\le1/\rho_1+1/\rho_2$. This first gives
$c\le111$ by $\rho_1\ge1/5$. Taking the first two
unit traces gives $c=5,8,12,13,17,21,24$.
In each case \eqref{eq:trimove} and $4\mid f$ at
even $f$ give $f\ge8$. Thus $a_0\ge3/8$, excluding
$17,24$. At $5,13,21$ the indices $i,n$ are divisible
by three. Indeed on $M,I,J$ both fixed entries
vanish in dyadic residue, by divisibility of the
squares of the fixed dimensions by two and by the
module differences, respectively. The negative table
then forces the residues $1,0$ at $P,Q$. Evaluating
the second vacuum restriction shows $u^i,u^n$
reduce to one, and $T_1$ is odd. This excludes
$13,21$ by the last bound in \eqref{eq:trimove}.

Apply \eqref{eq:twoRmin} to the two pairs themselves.
Explicitly if $E_j$ is the available length for
$jS+V$ on their differences, then
\begin{equation}\label{eq:trimindex}
 j a_0+1-b/f\le E_j\sqrt{2/\rho_i}+4/\sqrt{T_i-2}.
\end{equation}
Indeed the two variances divided by their respective
masses sum to at most eight. At five use $j=4$,
$E_j=3/\sqrt5$. For $i\ge6$ the right side is
less than $2.14$, whereas the left side is at
least $2.25$ at $f=8$, and exceeds $2.14$ for
$f\ge12$ by Lemma~\ref{lem:trib} (intermediate
$f$ are excluded by the squareclass).
At eight and twelve use $j=2$, $E_j=2/\sqrt c$.
The left side is at least $7/4-\sqrt3/4>1.31$.
This leaves
\[
              (c,i)=(5,3),(8,1),(8,2),
                              (12,1),(12,2),(12,3).
\]

\paragraph{Scales.}
If $r\le1/80$, then $s\ge.3625$ and $k\ge80$,
so $1/D\le2/(sk^2)<.00087$. By Parseval
$Q_0\ge1-\sqrt3/4-\sqrt{8r}>.25$.
Use the vacuum bounds for $4S+V$ at five and
$2S+V$ at eight and twelve to get a contradiction.
Thus $k<80C_i$.

If $f\ge5000$, the extra pair $Z,Z'$ moves with
$G>389000$ as in Proposition~\ref{prop:tritails}.
Put $z=1/4-1/f$. Then
\[
     \frac{a_0^2}{1/\rho_1+1/\rho_2}+(z-2/G)^2\le1/c
\]
excludes eight and twelve. At five the cost in
\eqref{eq:triZ} on the extra pair is at least
$.969$ in absolute value for $4S+V$. Now
$E_4\le\sqrt{9/5-.969^2}$ in \eqref{eq:trimindex},
again impossible.

\paragraph{Two dyadic conditions.}
Use $e=v_2(D)$, with valuation normalized on
rational integers. Then
\begin{equation}\label{eq:trimval}
 e\ge5/2,\qquad e>v_2(f),\qquad
                 2\mid k,\quad \operatorname{lcm}(4,f,k)\mid k_0 .
\end{equation}
The first bound uses the two negative codegrees
besides four, of valuation at least $5/2$.
On $4Se_A$ the entries at $I,J$ are equal,
the sum on $B$ is zero, and the sum on $M$ is two.
Thus the entry at $\lambda$ is even. It reduces
to $\dim\lambda$ at two, giving strict inequality.
Both fixed entries of $I$ vanish in residue, so
their squares are divisible by two and $2\mid l$
by the length. The last condition follows from
divisibility into $D$.

\paragraph{Recovering all rows.}
The script \rankfile{checks/trimove.py}{\texttt{trimove.py}}
implements the following tests.
On $I,J$ use $x,x'$ for the evaluations at $\nu$
and $U=\Tr(x/l)$ for their mean with the indicated
weights. Use \eqref{eq:twoextraW} and
\eqref{eq:twoextraop} to bound the two integers
in $x$ and compute its costs. On each pair the
evaluation vanishes in dyadic residue, since fixed
entries do and free pairs have equal or opposite
indicators, including the possibility zero.
The traces of the evaluations are therefore even
and the norms even, divisible by four at five.

For the row on $I$ take $(p+q\sqrt c)/2$ with
integral vectors and $p\equiv cq\bmod2$. Put
$L_i=\sqrt{B_i(T_i-2)/c}$. Use
\[
 \|p\|^2=c\|q\|^2=k B_i C_i,\qquad
 (p,q)=kL_i,\qquad p_0=2,\quad q_0=0 .
\]
These are just the two lengths and orthogonality.
Test vanishing in dyadic residue at both fixed
positions. Add the rational row of $\lambda$ by
the orthogonal sphere calculation and require the
specified indicator evaluations. Use signs at all
self-duals, with both $P$ signs positive by odd
multiplicity in $QQ^*$, and zero on the $Q$ pair
if its projection is zero.

In the dimension plane of Section~\ref{sec:triplane}
write $W$ for the restriction of the second vacuum.
Use the integer $m_0=(v,W-1)>0$. The projections
of $W-1$ outside the plane may now be nonzero.
The projection to the plane is $m_0v/N_0$, since
$H$ is perpendicular to $W-1$. Thus
\[
 \Tr\alpha=m_0/(sN_0),\qquad
 m_0^2=sN_0(T_n-2),\qquad
 N_K(D)=(4sN_0+m_0^2)/(s^3 N_0) .
\]
Again there is always a coordinate with $H_jv_j\ne0$.
Write its norm as $(a+b_1m_0)/e_1$ and $s=P_0/Q_1$
in lowest terms. The elimination of \eqref{eq:triresultant}
now gives
\[
 a+b_1m_0\mid e_1 Q_1^2(4N_0P_0 b_1^2+Q_1 a^2).
\]
Up to the resulting bounds test the simple traces
and norms as before and the simultaneous costs
of $jS+V$ on both pairs. The largest index reached
is $63$. Up to interchanging the fixed objects
the only result is $c=8$, $(n,k_0)=(2,32)$,
$(i,k)=(1,8)$, $f=16$. With $t=\sqrt2$, the
entries on $P,Q$ and the two fixed positions
$U_1,U_2$ in order are
\[
\begin{array}{c|rrrr}
 d&3+2t&2+2t&2+2t&4+2t\\
 I&1+t&0&-t&-2-t\\
 \lambda&-1&2&-2&0
\end{array}
\]
But $D=32d_P$ and $l=8(2+t)$. Hence the coefficient
$[PU_1:U_2]$ would be
$\Tr_K(d_{U_1}d_{U_2}/32+(1+t)t/8)=3/2$.
This proves Theorem~\ref{thm:trimove}.\qed%

\subsection{Two shared negative labels, the four missed}
\label{sec:tritwo}

\begin{theorem}\label{thm:tritwo}
In the quadratic two-fixed-point case we cannot have
$a=2$ and $w_A=0$.
\end{theorem}

Suppose we do. The two differences of the module
category now carry the rows $C,H$. The action of
$P$ on them is the identity. If $Q^*=gQ$, the
action of $Q$ would be an integral skew matrix
of order two with square $-2I$, impossible.
So the four nonline free simples are self-dual.
In particular the signs at $P,gP$ are both positive
by Proposition~\ref{prop:triaone} and odd multiplicity
in $QQ^*$. The signs at $Q,gQ$ are positive as
well. Indeed $Q$ acts on the two differences by
a symmetric integral matrix with determinant
$-2$, the product of the two $Q$-values at
$C,H$. If its diagonal entries were both even,
its determinant would be the negative of a square
modulo four. Thus one diagonal entry is odd.
For the corresponding fixed point $U$, reduction
modulo two from differences to sums gives
$[QU:U]=[gQU:U]$ odd. Apply
\cite[Lemma~3.6]{R7} to $UU^*$.

At every positive character the two
fixed entries vanish in dyadic residue, by the zero
action of its row element on the two differences.
For a dual pair of fixed points use the off-diagonal
entries of the comparison \eqref{eq:tridiff} to get
the squares as well.

Write
\[
 w^+=C+H+Z,\qquad SZ-SA=Z-A,\qquad VZ-VA=Z-A .
\]
Here and below a label also denotes its basis vector.
In particular $\dim Z=D/4$.

\begin{lemma}\label{lem:tritwocol}
The column $\beta=4Se_A$ satisfies
\[
 \beta_A=2,\qquad Ve_A=e_A,\qquad
     \beta_+=M+2A-2Z+J ,
\]
where the subscript denotes the part at twist one.
Here $J$ has two unit entries with signs, disjoint
from $m,w^+$, and $M+2A+J$ is fixed by $S,T$.
The valuation $v_2(D)$ is strictly larger than that
of each supplementary codegree.
\end{lemma}
\begin{proof}
Write $t=\beta_A$. The column is integral, has
entries one on $M$, entry $t-4$ at $Z$ and sum
two on $B$. As $t^2+(t-4)^2\ge8$, its squared
norm sixteen implies $1\le t\le3$.

Suppose first the negative table is $4,6,12$,
with $C$ at six. Let $v$ be the geometric block
sum at $C$ at two. Then $(v,m-w)=2(v,B)=2$
by \cite[\S3.2]{R7}, and there is just one
other factor, a totally ramified DVR by
Proposition~\ref{li:conductor}. Both partners are therefore
positive missed positions of one quadratic field,
since $C$ itself is shared. Indeed an orbit of
three supplementary rows is cyclic of degree three
and cannot have a local factor of degree two.
The entries of $\beta$ at the two partners are
equal to some integer $y$, and $\beta_C=-2y$.
For the latter assertion $Se_A$ has only two-power
twist support and $Sv$ has odd twist support, by
\cite[\S3]{R7}. Thus $STS$ and $ST^2S$ give zero
between $A$ and $v$, as does $S$.

If the partners are $M$, we have $\beta_C=-2$
and $\beta_H=4-t$. This costs at least
$2+4+t^2+2(4-t)^2>16$. Otherwise the single
remaining supplementary position has entry
$-2y$, since $\beta$ sums to four on $m$.
Thus $16\ge 8+2+10y^2$, giving $y=0$.
The remaining positive row is rational of codegree
divisible by four, by its fixed entries and the
residue of $A$. Indeed the residue of $C$ already
has its two partners. Hence $\beta$ vanishes
at a label whose dimension is $D$ divided by
a multiple of four. As dimension reduces to $A$,
this gives $v_2(D)>2$, so $t$ is even.

In all other negative tables $v_2(D)\ge5/2$
and dimension again reduces to $A$, giving
$t$ even. We have proved $t=2$ in every case.
Now $\beta_C=\beta_H=0$, by the calculation
above or by equality at the conjugate positions.

By rotation parity the entries of $Ve_A$ at
twist one are half-integers. At any other twist this
still holds up to a square root of the twist. Indeed
after this phase correction the inserted rotation is
an involution. For the integral row element
$L=\sum_U A(U)U$ we have $L^2=4L$. Hence by
\cite[(2.5)]{R7},
\[
  4\theta_Y^{1/2}(Ve_A)_Y
    \equiv (L^2,FY)\equiv 0\pmod2
\]
in $\Z$. The entries at $A,Z$
differ by one and the sum on $B$ is one. Unless
$Ve_A=e_A$, the entries at $A,Z$ must therefore
be $1/2,-1/2$ and precisely one of $C,H$ must
have entry $1/2$. Equality at conjugate positions
excludes this except at $4,6,12$. In the latter
case the three supplementary entries must sum to
zero and there is only one quarter of squared norm
left. Thus all three are zero. The entry at $C$
is zero as well by pairing with $v$. Thus $H$ has
entry $1/2$ and the last quarter of squared norm
is a single entry of modulus $1/2$. Its phase must
be real by pairing with $Se_1$. This gives $1/4=1/24\pm q_Y/2$
where $q_Y=S_{1Y}$. This is impossible since
$1/q_Y$ must be integral.

Thus $\beta$ is supported on twists $\pm1$.
By the first moment it has twelve squares at one.
After $M,A,Z$ there remain two unit squares,
giving $J$. The invariant \eqref{eq:trifixed}
holds with $b_+=\beta_+$, so $\sum J_Yq_Y=1/2-s$.
Also $J$ sums to zero on $m$. If it met $m$,
the two entries would have opposite signs at
supplementary positions, contradicting the mass
$1/2-s$ of all three. Hence $\beta$ is zero at
all three, proving the strict valuation by reduction
at two. Add $2(Z-A)$ to the invariant for the
last assertion about $J$.
\end{proof}

\paragraph{Three invariant vectors.}
Set $Q_0=\Tr_K(d(\nu)/D)$. In addition to the
signs of Section~\ref{sec:trismall}, the two fixed
objects may now be dual. Let $\Pi$ project onto
$m,Z-A,M+2A+J$. On $M,B,A$ it has matrix of pairings
\[
       \frac16\begin{pmatrix}
            5&4&2\\4&8&4\\2&4&4
       \end{pmatrix}.
\]
Indeed the Gram entries of the invariants are
$8,-1,4,2,-2,8$ in upper triangular order.
Use the last two forms of \eqref{eq:twoforms}
with this projection. On these positions
$S,V$ have forms
\[
 \begin{pmatrix}2s&1&1/2\\1&1/2&1/2\\1/2&1/2&1/2\end{pmatrix},
 \qquad
 \begin{pmatrix}2Q_0&0&0\\0&3&1\\0&1&1\end{pmatrix}.
\]
Taking the determinant for the first test and
the top entry for the second gives
\begin{equation}\label{eq:tritwo}
 Q_0+2s\ge7/8,\qquad Q_0+8s\ge2,\qquad s\ge1/8 ,
\end{equation}
the last by $Q_0\le1$. Thus $c\le320$ by
$c s^2\rho_n\le1$. For $c\ne5$ we get $D<1584$.
Indeed the upper bounds before \eqref{eq:triZ}
give
\[
             Q_0+2s\le3/\sqrt{17}+4/D+2\sqrt{8/D}
\]
using $2/\sqrt8<3/\sqrt{17}$ at eight and
$2S+V$ also at thirteen. The right side is below
$7/8$ at $1584$.

\paragraph{Denominators.}
All rational supplementary codegrees are multiples of
four and hence at least eight. Indeed in the block
of $A$ the conductor argument of
Section~\ref{sec:triangles} applies. For the possible
two partners at $C$ the different exponent at two
is two or three, and the dual is the maximal ideal,
so the valuation is $3/2$ or two. At a rational
character its evaluation on $\nu$ is congruent to
half the codegree minus two modulo four as before.
This uses the fact that, for a pair of dual fixed
points, their equal even entries sum to zero
modulo four.

For $c\ne5$ take $T_n<800$, $k_0^2 B_n<12800$
and $s=C_n/k_0$ by \eqref{eq:tritwo}. Indeed
$T_n/s<D$ and $D'<2/s\le16$, so
$k_0^2 B_n=(D+D')/s<12800$.
For a static triple $f,l,h$ take multiples of
four dividing $k_0$ and use the strict valuations,
the mass, and the determinant at distinct codegrees.
Use $L_0=\operatorname{lcm}(4,f,l,h)$ and
$L_0\mid2(T_n-2)$ as in \eqref{eq:trik}.
For a moving pair use $l=kP_i$ and
\eqref{eq:trimove}, with $k$ even,
$k\mid k_0$, $k B_i\mid k_0 B_n$ and
$c\mid k^2 B_i,k B_i C_i$.

\paragraph{The field of discriminant five.}
Again $3\mid n$, and $3\mid i$ if the pair moves.
The residue argument in Section~\ref{sec:trimove}
still applies since a partner field at $C$ must
be ramified. Also $4\mid k$ in the moving case,
by the block at $A$ over the unramified base.
We have
\[
           7/8+2s\le4s+Q_0
                    \le3/\sqrt5+8/D+2\sqrt{8/D}.
\]
In particular $s<.247$ at $D\ge50000$.
For three static denominators $L_0\mid T_n-2$
as in \eqref{eq:trik}, since every negative codegree
is rational by Lemma~\ref{lem:trimoving}. Also
$L_0s\mid C_n$ and $C_n^2\mid T_n+2$, so
$\gcd(L_0,L_0s)\mid2$ since $v_2(C_n)=1$. We have $L_0<900$.
Indeed otherwise $D\ge sL_0^2/2>50000$ and
for sorted denominators $f\le l\le h$ this forces
$f=8$ and $l=8,12$. At $l=8$ we obtain $h<334$
and $L_0\le2h$. At $l=12$ we have $h<23$ and
$L_0\le6h$. Both are impossible.

For a moving pair \eqref{eq:trimindex} still
holds, with $b$ the evaluation of the remaining
rational row. By the determinant $f=8$ or
$f\ge32$. At eight we have $b\equiv2\bmod4$
and $2b^2\le f^2$ from $VM/\sqrt2$, so $b\le2$.
Otherwise use $b^2\le8f$. Thus the left side
for $4S+V$ is at least $2.25$, forcing $i=3$.
Now $r=2/k$. If $k\ge800$ then $D\ge40000$
and $s\ge.3725$, impossible by the upper bound.
If $f\ge900$ then $s<.247$, giving $r>.25$,
impossible for $4\mid k$.

\paragraph{Short lists.}
With the indicator tests in Section~\ref{sec:checks},
\rankfile{checks/tritwo.py}{\texttt{tritwo.py}} gives the following possibilities.
Write $F_i=kP_i$ for a moving codegree.
\[
\begin{array}{ccc|l}
 c&n&k_0&\text{supplementary codegrees}\\\hline
 5&6&80&8,8,40\quad(\text{six self-duals})\\
 8&1&16&8,8,8\\
 8&2&32&8,8,16\quad\text{or }16,F_1,F_1'\ (k=8)\\
 8&3&48&8,F_1,F_1'\ (k=12)\\
 12&2&24&12,F_1,F_1'\ (k=4)
\end{array}
\]
In the first line $X,Y$ are dual. The rational
forty-row would have fixed entries equal and
even, odd entry at $P$ and even at $Q$. Its
squared length is four modulo eight, impossible.

For the other lines inversion and
Lemma~\ref{lem:tritwocol} give, for every simple $U$,
\[
 [FA:U]=\tfrac14\Tr_K(d_U)+\tfrac12 A(U),
 \qquad
 (U^2,FA)
      =\tfrac14\Tr_K(d_U^2)+\tfrac12 A(U)^2
                              \equiv A(U)\bmod2 ,
\]
where we use the based inner product. Indeed $Ve_A=e_A$ means the
second inserted class has coefficients $A(U)$,
so the congruence is rotation parity.
Writing $d_U=x_U+y_U\sqrt m$, $m=2,3$, the
integers $x_U$ are odd at $P$ and even at
$Q,X,Y$. All $y_U$ are even by the congruence.

In the fourth line $D=480+336\sqrt2>950$ and $s=5/24$.
Write $d(\nu)=x+y\sqrt2$. Both $x,y$ are even,
since the two indicators on $P,gP$ agree and the
two lines contribute an even integer. Thus
$Q_0=(10x-14y)/48\in\tfrac1{12}\Z$. But
\eqref{eq:tritwo} and the vacuum bound for $2S+V$ give
\[
   7/8\le Q_0+2s\le 2/\sqrt8+4/D+2\sqrt{8/D}<11/12 ,
\]
so $11/24\le Q_0<1/2$, a contradiction.

For the remaining $D=r_0+s_0\sqrt m$ use
\[
       \|x\|^2=m\|y\|^2=r_0/2,\qquad
                 (x,y)=s_0/2 ,
\]
including both lines. All entries are nonnegative
by Perron domination. The only solution with
nonline dimensions above one is in the third
line and, up to exchanging $X,Y$, gives
\[
  p=d_P=3+2\sqrt2,\qquad d_Q=d_X=p-1,\qquad d_Y=p+1 .
\]

A rational eight-row is impossible. It has
$P$-entry $\pm1$, zero at $Q$ and a single fixed
entry $\pm2$. But $X^2=1+g+P+gP+Q+gQ$.
Indeed $[X^2:P]$ is odd from the action of $P$
on the differences. On these same
differences the action of $Q$ is a symmetric
integral matrix with trace even and determinant
$-2$, since $3\nmid N_K(D)$. Both diagonal
entries must be odd, as two even entries would
give the negative of a square congruent to two
modulo four.
Consequently $[X^2:Q]$ is odd too. The listed
summands already exhaust the dimension. Evaluation
on the eight-row contradicts this square by
orthogonality to dimension. A conjugate pair
of eights is impossible by the row-length argument
of Proposition~\ref{prop:tritails}.

In the moving case let $\lambda$ be the rational
sixteen-row. Its entries on $P,Q,X,Y$ are
$(-1,2,-2,0)$ by the length, the parities and
orthogonality to dimension. The label $I$ with
codegree $8P_1$ has dimension $p+1$. Its
restriction contains one unit and no $g$,
so is $1+P$ or $1+gP$. Hence
$S_{\lambda,I}=S_{\lambda,J}=0$ on the moving pair.
Using $SB$ and $Sm$ gives
$S_{\lambda\lambda}=1/2-2/16=3/8$.
But $F\lambda$ has dimension $2p$, contains the
unit and no $g$, and must contain a member of the
$P$ pair since $\chi_A(F\lambda)=0$. Thus it has
just one further summand of dimension $p-1$.
Evaluation on $\lambda$ cannot give six. This
proves Theorem~\ref{thm:tritwo}.\qed%

\subsection{The block at six}
\label{sec:tristhree}

When $a>0$, the only remaining possibility has
negative codegrees $4,6,12$ in that order on
$A,C,H$, and exactly one of $C,H$ is shared.
Indeed otherwise $C,H$ are conjugate as characters,
and we can apply Theorems~\ref{thm:trimove}
and \ref{thm:tritwo}. Take negative values
\[
 A(P)=-1,\quad C(P)=H(P)=1,\qquad
 A(Q)=0,\quad C(Q)=-1,\quad H(Q)=2 .
\]
In the rest of this subsection suppose $C$ shared.

\begin{theorem}\label{thm:tristhree}
The negative six cannot be shared.
\end{theorem}

Consider again the dyadic block sum $v$ at $C$.
There is a single local partner, a totally ramified
DVR. Since $(v,m-w)=2$, this must give two missed
positions. When $a=1$ the one shared positive
position is rational and cannot belong to this
partner. Thus the partners are conjugate and
exhaust a quadratic orbit $\Gamma$ as in
Lemma~\ref{lem:tritwocol}. Its codegree has
valuation $(d_2+1)/2$, where $d_2=2$ or $3$ is
the different exponent, by the same conductor
argument.

We first show $\Gamma\ne M$. Otherwise
$4S_{AC}=-2$ by pairing $A$ with $v$ as in that
lemma. For $a=1$ the four is missed. Writing
$t=4S_{AA}$ gives $4S_{AH}=4-t$ and the
twist-one bound
\[
             2+4+t^2+(4-t)^2\le 8+2t ,
\]
impossible. For $a=2$ we would have $v_2(D)=2$,
since four divides $D$. Dimension reduces to $C$.
On $6Se_C$ the sum on the three supplementary
positions is four by the sums on $m,M,B$.
But the parity at a label is the residue of its
dimension. Every rational supplementary codegree
has valuation two by the argument after
\eqref{eq:tritwo}, as all three positions are
missed and reduce to $A$. A pair of irrational
codegrees has equal valuations. Thus an odd
number of the three entries are odd, a contradiction.

\paragraph{A prescribed mean.}
There is now a single rational supplementary
character $\lambda$ of codegree $f$ outside
$\Gamma$. It is shared at $a=1$, missed at
$a=2$. If $f$ is even it is divisible by four. Indeed in that case both fixed entries
are even by the differences, and reduction at
$P,Q$ must give $1,0$ since the six already has
its partners. In every case $b=\lambda(\nu)$
is one at odd codegree and $f/2-2$ modulo four
at even codegree.

The two fixed objects are self-dual. This holds
by their different commutators for $a=1$.
For $a=2$ the differences carry $A,C$, so
the two diagonal coefficients of $Q$ sum to
$-1$ there. Hence $[QX:X]$ and $[QY:Y]$
have different parities, impossible at a dual
pair. At $a=1$ the difference at the fixed
object with negative commutator has $Q$-value
$-1$. Thus always $Q,gQ$ both occur oddly in
one simple endomorphism object. All free signs
are positive, so $V_{1C}=0$.

Let $r$ be the sum of reciprocal codegrees on
$\Gamma$ and $U$ the sum of the corresponding
entries in $Ve_1$. By the block formula
in \eqref{li:moment} on $v$,
\begin{equation}\label{eq:trimean}
  s=1/2-1/f-r,\qquad U=1/6+r,\qquad
          Q_0=5/6-r-b/f .
\end{equation}

\paragraph{The range for $r$.}
If the two codegrees are equal to $h$, then
$4\parallel h$. The trace of the indicator
evaluation is $2+h/6$, so $12\mid h$ and
$r\le1/6$.
If they move, write them $kP_i,kP_i'$ as before.
Then $kU$ is an integer since $P_i$ divides
the different, so $6\mid k$. Use
\eqref{eq:trimove} with $s+r\ge3/10$.
Only $c=8,12,24$ among the discriminants
ramified at two survive
\[
          c(3/10)^2\le 1/\rho_1+1/\rho_2 .
\]
In these fields $f\ge8$ by its squareclass.
Use \eqref{eq:trimindex} with $j=2$ and
$E_j=2/\sqrt c$. The left side is at least
$1.12$ by $2b^2\le f^2$ and the arithmetic
of $b$ at eight and at odd $f$. As
\[
          2v_2(k)+v_2(B_i)=v_2(c)+1
\]
this leaves $(c,i)=(8,2),(12,1),(12,3),(24,1)$.
In these four cases respectively $C_i=6,1,3,2$.
Taking $6\mid k$, the valuation above and
$C_i/k<1/2$ gives $r\le1/6$ again.

\paragraph{Small table test.}
Thus $s\ge2/15$ and $c\le281$. Also $f<128$
and $k,h<512$ when present. Indeed $f\ge128$
gives $s>.325$, $Q_0>.416$ by
\eqref{eq:trimean} and $|b|\le\sqrt{8f}$,
while $1/D\le2/(sf^2)$. If $k$ or $h$ reaches
$512$, then $r\le6/512$ and
$1/D\le2/(s\cdot512^2)$. At odd $f$ we have
$Q_0=1/3+s$, $s>.288$ and at even $f$ we have
$s>.363$, $Q_0>.114$ by $2b^2\le f^2$.
In all cases apply the upper estimate for
$4s+Q_0$ at five or $2s+Q_0$ in larger fields
as in the proof of Theorem~\ref{thm:tritwo}.

With \eqref{eq:trimean}, the determinant and
the moment tests, \rankfile{checks/tristhree.py}{\texttt{tristhree.py}} leaves
only $h=12$ with character discriminant eight.
For the row pair $(p\pm q\sqrt8)/2$ this gives
\[
             \|p\|^2=24,\quad\|q\|^2=3,\quad (p,q)=0 .
\]
The three entries of $p/2$ on $1,P,Q$ are odd
by reduction to $C$. Thus they are signs and
the last two entries are zero. It follows that
$q(P)=\pm q(Q)$ since $q(1)=0$. The squared
length three would have to be a sum of two
squares. This proves Theorem~\ref{thm:tristhree}.\qed%

\subsection{The last negative overlap}
\label{sec:tritwelve}

\begin{theorem}\label{thm:tritwelve}
Let the Grothendieck ring be commutative, with
irrational global Frobenius--Perron dimension,
trivial universal grading, two lines and two
fixed points. Then both fixed objects have
commuting left and right actions of the involution.
\end{theorem}

By the preceding reductions we need only consider
the overlap with $w_C=0,w_H=1$ in the notation
of Section~\ref{sec:tristhree}. Here $w_A=a-1$.
Use the three supplementary positions $\lambda,I,J$
in the notation of \eqref{eq:triparse}, with $I$
the partner of $C$ at two. The block sum is $C+I$
by the argument following Lemma~\ref{lem:trib}:
the only other factor has to supply one missed
position. A shared rational position at $a=1$
would be a separate factor. As there, $I$ is
rational, with codegree $l$ of valuation one.
Both fixed entries of every missed positive
character vanish in dyadic residue by the
two differences. For $a=2$ all supplementary
positions are missed. For $a=1$ designate the
single shared one by $\lambda$. Thus
\[
  \begin{array}{c|l|l}
     a&w^+&\text{supplementary codegrees}\\\hline
     1&H+\lambda+Z+Z'&f,l,h\text{ rational}\\
     2&A+H+Z&l\text{ rational},\ f,h\text{ rational or conjugate}
  \end{array}
\]
Here $Z,Z'$ are outside $m$, by the counts and
the absence of a vacuum in $w$.

\paragraph{A prescribed indicator.}
By Lemma~\ref{lem:triqq} with $n=1$, all four indicators
on the $P,Q$ pairs are one. For $a=1$ the two fixed
points are self-dual. As in Lemma~\ref{lem:trib} the
inserted class gives
\[
 b^2/f+G|V_{1Z}|^2+G'|V_{1Z'}|^2\le1,\qquad
 V_{1Z}+V_{1Z'}=-b/f .
\]
Here $z=1/G+1/G'=5/12-1/f$, so $b^2\le f-12/5$ by
Cauchy--Schwarz. In either case \eqref{li:moment} on
$C+I$ gives, as in \eqref{eq:trisix},
\begin{equation}\label{eq:tritwelve}
  l\equiv6\bmod12,\quad l<312,\quad x=1+l/6 ,
  \qquad V_{1A}=V_{1C}=V_{1H}=0 .
\end{equation}
Indeed the evaluation $x$ is even, and $x^2/l\le8$.
At $f,h$ we have multiples of four at rational
missed characters and the evaluation congruences
of Section~\ref{sec:triangles}. At a shared
rational row the same holds, except that odd $f$
is possible with $b=1$. The projected squared norm of $\nu$ is
eight, or six if the fixed objects are dual.

\paragraph{The moment inequalities.}
Keep $s,Q_0$ from \eqref{eq:trimasses}--\eqref{eq:triparse}.
For rational codegrees put $r_-=1/(6+2a)$ and
\[
 L=s^2+2/f^2+2/l^2+2/h^2+7/36+
 \begin{cases}
        (5/12-1/f)^2 & a=1,\\
        1/18 & a=2.
 \end{cases}
\]
These are lower bounds on the masses of
$SM/\sqrt2$ at minus one and one respectively:
use $w^-$ and then $m$ with the extra labels,
as in \eqref{eq:triL}. For $a=2$ we used
$\dim Z=D/6$. Consequently
\begin{align}
 Q_0&\ge 3L-1+r_- -s,\label{eq:tritwelvelo}\\
 Q_0&\ge -3+4s+8r_-+\frac{2(1-2r_--s)^2}{1-r_- -L},
                  \nonumber\\
 Q_0^2&+(4-a)b^2/f^2+2x^2/l^2+2y^2/h^2\le1 .
                  \nonumber
\end{align}
Use the first two moments as in \eqref{eq:triQlower},
in particular applying Cauchy--Schwarz to the real
parts after removing masses $L,r_-$.
Equality $L+r_-=1$ is impossible by $s<1/2$.
For a pair of conjugate characters at a common
codegree the last inequality uses their mean
evaluation at both positions. The upper estimates
before \eqref{eq:triZ} are unchanged.

\paragraph{Moving codegrees.}
If $f=kP_i,h=kP_i'$ move then $a=2$.
The fixed objects are self-dual, since the
remaining two characters have real field $K$.
Apply \eqref{eq:trimove} and \eqref{eq:trimindex}
with $l,x$ in place of $f,b$ there. Thus
\[
  a_0=1/2-1/l\ge1/3,\quad r=C_i/k,\quad
  s=a_0-r,\quad l\sim 2B_iB_n,\quad c\le90 .
\]
Both indices are divisible by three for odd
$T_1$, as both pairs reduce to $A$.
With the largest available $j=0,2$ or $4$ for
each $c$, the left side of \eqref{eq:trimindex}
is $j a_0+5/6-1/l$. Using also the $S$ bound
gives nine choices of $(c,i,l,B_n)$, all with
$c=5,8,12$. Now $r>1/200$. Otherwise
$s>.328$, $Q_0\ge2/3-\sqrt{8r}$ and
$D\ge sk^2/2>6500$, violating the upper
bound for $4S+V$ at five or $2S+V$ at eight
or twelve. Thus $k<200C_i$.
The same variance and integral trace tests
as in Section~\ref{sec:tristhree} leave no
possibility, using the first inequality
of \eqref{eq:tritwelvelo} with
$2/f^2+2/h^2=2r^2 T_i/(T_i+2)$.
The exact calculation here and below is
\rankfile{checks/tritwelve.py}{\texttt{tritwelve.py}}.

\paragraph{Rational codegrees.}
Take $f\le h$ when $a=2$. First $f<500$.
Indeed if $f\ge500$ and $a=1$, then
$z=5/12-1/f$ cannot be a sum of two reciprocal
integers. The smaller denominator would be
three or four, and neither works.
Arguing as in Proposition~\ref{prop:tritails}
gives $5f-12\mid144 C_i$ at the extra pair.
Thus $G>T_i/z>700$ at the larger codegree.
Now $s>.206$ and $D\ge sf^2/2$, so
\[
          (s-2/D)^2+(z-2/G)^2>1/5,
\]
impossible. At $a=2$ and $f\ge500$ one has
$s>.329$, $D>41000$, $Q_0\ge2/3-\sqrt{16/500}$,
again impossible by the upper bounds.

Next take $h\ge30000$. Here $s>1/8$ and
$1/D<16/30000^2$. As in the proof of
Proposition~\ref{prop:tritails}, put
$s_*=s+1/h$, $Q_*=Q_0+y/h$. Apply the
vacuum bounds and the last test of
\eqref{eq:tritwelvelo} allowing
$|y|/h\le\sqrt{8/30000}$. This leaves
\[
 l=6,\qquad (c,f,b)\in
 \{(5,8,2),(5,12,4),(5,20,12),(8,20,12)\}.
\]

\begin{lemma}\label{lem:triinert}
Suppose $l=6$, $f\ne h$ rational, and
three inert in $K$. Then $3\mid f$ and
$f\ne12$, and likewise for $h$.
\end{lemma}
\begin{proof}
At three the six-row $I$ must have a single
partner, by Proposition~\ref{li:conductor}. It cannot be
a dimension row by inertia. The negative signs
are separate since $g$ distinguishes the two
summands. The partner is therefore one of the
other two rational characters, with codegree of
valuation one. If $3\nmid f$ the partner must
be $J$, and the sum of the reciprocal codegrees
at $I,J$ is integral at three by applying the
unit coefficient to their local idempotent.
This makes $s$ integral at three, contrary to
\[
       s=C_n/k_0,\quad 3\mid k_0,\quad
        B_n C_n^2=T_n+2\equiv4\bmod3
\]
by \eqref{eq:trik}.

A rational twelve-row cannot be the partner.
Its fixed entries would have to be multiples of
three by comparison with $I$, hence zero since
they are even. The entries on $P,Q$ in the
six-row are signs $\epsilon,\eta$, and the
twelve-row would have entries $\epsilon,-2\eta$
by orthogonality and dyadic residue.
Orthogonality of both rows to dimension is
then impossible. If instead the partner were
$J$, the twelve-row itself would need a
single partner, with none available.
\end{proof}

This disposes of all four triples, proving
$h<30000$.

\paragraph{The two remaining fields.}
Apply the rational plane calculation of
Section~\ref{sec:triplane}, with the details
in Section~\ref{sec:checks}. In particular
\eqref{eq:triresultant} bounds the trace index.
There remain only
\[
\begin{array}{c|rrr|c}
   a & c & n & k_0 & (f,l,h)\\\hline
   2 & 13 &3&60 &(12,6,12)\\
   2 & 40 &1&12 &(12,6,12).
\end{array}
\]
In both cases the twelve-rows are conjugate.
At thirteen the mean evaluation of $\nu$ on
them must be three by the moment tests.
But their mean row on $1,P,Q,X,Y$ is
$(1,\pm1,0,\pm1,\pm1)$. Its evaluation is even
for any allowed signs, including a dual pair
at $X,Y$.

At forty take $\beta=4Se_A$. We have
$\beta_C=\beta_Z=-\beta_I$ by pairing $A$
with $Z-C$ and with the block sum $C+I$ as
in Lemma~\ref{lem:tritwocol}. This entry is
even since $6S_{AC}$ is integral. A nonzero
entry would thus cost twelve squares in the
three positions, two at $M$ and at least $16/5$
on the support of $w^-$ since $(\beta,w^-)=-4$.
So all three entries vanish. Since the sums on
$m,B,M$ are $4,0,2$, the two conjugate positions
have entry one each. Yet $v_2(D)=5/2$ and
dimension reduces to $A$. Thus at these positions
$\beta$ must reduce to $D/12$, which vanishes.
This proves Theorem~\ref{thm:tritwelve}.\qed%

\subsection{Two commuting fixed points}
\label{sec:trizero}
We retain the assumptions of Theorem~\ref{thm:tritwelve}.
Now $a=0$ and the three labels of $w^-$ are
distinct. Besides $A,C,H$ there are three positive
supplementary labels in $m$. The total multiplicity
on them in $w^+$ is two.

\begin{lemma}\label{lem:tridouble}
All eight labels of $w$ occur singly.
\end{lemma}
\begin{proof}
Suppose $w^+=2\lambda+Z$, where $\lambda$
is supplementary and $Z$ is outside $m$.
Both are rational for the diagonal action.
On the two differences, the $\lambda$ row
element acts by $fI$ with $f=f_\lambda$.
Thus \eqref{eq:tridiff} forces $f$ even and
both fixed entries even. By the negative table
in residue the $P$-entry is odd. The $Q$-entry
is even: otherwise we have $4,6,12$ and the
dyadic block of the negative six would consist
of the six and $\lambda$, contradicting the
pairing with $m-w$ in Section~\ref{sec:triangles}.
Hence $4\mid f$.

Put $G=D/\dim Z$ and use the relative center
at $\langle g\rangle$ as in Section~\ref{sec:twoscalars}.
On the summand $z=-1,\widetilde g=1$ we have
one matrix row and one scalar row. The latter,
at $Z$, has integer entries with both fixed
entries even. Indeed $Z$ occurs once in
$m-B+w^+$, the unit induction in the bimodule
category over $1+g$, and the proof of
Lemma~\ref{lem:twoscalars} using its scalar
character applies unchanged. To see the restriction
in this case, the composite character on the
relative ring has degree one. The tests on the
restrictions of $(J,1)$ in the modular product
distinguish its first label by unitarity, and
$Z$ occurs only on $z=-1$.

The length of this row is $G$. It is even,
and $2/f+1/G=1/2$, so $f=8,G=4$.
The relative row at $Z$ now vanishes on
both fixed objects and on the $Q$-pair.
Indeed the $P$-entry must be odd by reduction
at two, since forgetting the sign of the crossing
identifies the multiplication tables modulo two
and $P^2=1$ in the negative projection.

Insert $(1,\widetilde g)$ as in
Lemma~\ref{lem:trib}. Its coefficient on a lift
of $U$ can be nonzero only if $U^*=gU$.
Evaluation at the relative row just found
therefore gives $V_{1Z}=0$. Since $Vw^+=w^+$,
also $\lambda(\nu)=0$. But the ordinary eight-row
has entries $\pm1,0$ at $P,Q$ and one fixed
entry $\pm2$, the other zero. In particular
the fixed objects are self-dual. The two
indicators at $P,gP$ agree, giving
$\lambda(\nu)\equiv2\bmod4$. This contradiction
proves the lemma.
\end{proof}

Write
\[
   m=M+B+I+\lambda+J,\qquad
   w^+=\lambda+J+Z_1+Z_2+Z_3 .
\]
Now $I$ is rational, $\lambda,J$ rational or
conjugate. Use $l,f,h$ and $x,b,y$ respectively
for the codegrees and the evaluations on $\nu$.
The relative Grothendieck ring is commutative
since both induction sums are multiplicity-free.
The three $Z_j$ have scalar relative rows,
again with fixed entries divisible by two as
algebraic integers.

\begin{lemma}\label{lem:trinewI}
In the negative triple $4,6,12$, $I$ is the
partner of $C$ at two and \eqref{eq:trisix}
holds with the present $l,x$. Otherwise $4\mid l$
and $x\equiv l/2-2\bmod4$.
\end{lemma}
\begin{proof}
Both fixed entries of $I$ are even, by the
operator on differences. At $4,6,12$ there
must be just one missed position in the factor
partnering $C$. It cannot contain a dimension
position since on a rational axis of the block
the codegree has valuation one. Thus it is $I$.
Apply the calculation at \eqref{eq:trisix}.
In the other cases reduction to $A$ gives the
assertions as before. In all cases dimension
reduces to $A$, by the even fixed dimensions
and the same negative table.
\end{proof}

\paragraph{Two reciprocal sums.}
Put $G_j=D/\dim Z_j$ and use
\[
 u=1/f+1/h,\quad z=\sum_j1/G_j=1/2-u=s+1/l,
 \qquad r=b/f+y/h=1-Q_0-x/l .
\]
Let $E=2$ if $Q^*=Q$ and $E=4$ otherwise.
From the insertion in Lemma~\ref{lem:tridouble},
\begin{equation}\label{eq:triznorm}
 \frac{b^2}f+\frac{y^2}h+\sum_j G_j|V_{1,Z_j}|^2
     \le E,\qquad r^2\le 2Euz .
\end{equation}
Indeed the two lifts of each fixed simple and
possibly the four lifts of $Q,gQ$ contribute
at most unit squares. Divide by two, use
$Vw^+=w^+$ for the sum and apply weighted
Cauchy--Schwarz on the two parts.

There is an additional linear estimate specific
to this overlap. Put $Z=Z_1+Z_2+Z_3$ and
$v=M+I-Z=m-(w^+-B)-2B$. Then
\[
                  Sv=B+w^-,\qquad Vv=v .
\]
In particular $(v,(1+V-2S)v)=12$ and
$(M,(1+V-2S)v)=4$ on the diagonal invariants.
The first of the following estimates is
Cauchy--Schwarz for this semidefinite form.
For the others use the three invariants of
Section~\ref{sec:tridescent} and the two
twist masses as in \eqref{eq:tritwelvelo}:
\begin{align}
 Q_0&\ge\max\{2s-1/3,\ 5/21-2s,\ 3L-5/6-s\},
                      \label{eq:trizlo}\\
 L&=s^2+2/l^2+2/f^2+2/h^2+3/16+2z^2/3,\nonumber\\
 Q_0^2&+2x^2/l^2+2b^2/f^2+2y^2/h^2+2r^2/3\le1 .
                      \label{eq:trizhi}
\end{align}
In the last estimate use rational characters,
or the mean at a conjugate pair of equal
codegrees. The bound at $Z$ follows from the
sum $-r$ on either vacuum. At $w^-$ the
squared mass of $SM/\sqrt2$ is at least $1/6$.

\begin{lemma}\label{lem:trizpar}
At a rational shared row of even codegree $f$,
either $4\mid f$, both fixed entries are even
and $b\equiv f/2-2\bmod4$, or
\[
                f\equiv h\equiv2\bmod4,
          \qquad r=u,\qquad b,y\in2\Z .
\]
In the second alternative the other row is
also rational.
\end{lemma}
\begin{proof}
The fixed entries have the same parity. When
both are even, reduction to $A$ follows as in
Lemma~\ref{lem:tridouble}, and gives the first
alternative. When both are odd, the rank-one
matrix $J_\lambda$ in \eqref{eq:tridiff} is an
odd multiple of $vv^{\mathsf t}$ for a primitive
vector with both entries odd. Thus exactly one
two divides $f$. Only the other shared row can
have the same reduction. It is rational since
$\lambda$ is, and its codegree has valuation
one by Proposition~\ref{li:conductor}. Apply
Proposition~\ref{li:rotation} to the two-row block to
get $r=u$. The indicator evaluations are even
by pairing dual basis elements.
\end{proof}

\begin{proposition}\label{prop:trizbounds}
If $f,h$ are rational, order them by $f\le h$.
Then $l,h<30000$, and at most one of the three
codegrees $f,h,l$ reaches $200$.
\end{proposition}

\begin{proof}
At a repeated codegree use the mean evaluation
in place of $b,y$. It is integral: in a quadratic
pair at even codegree the evaluations vanish
in dyadic residue by squaring, or are already
equal integers in the nonreal case. At odd
codegree the evaluations are one.

Suppose first $l\ge30000$. Thus $s>.099$ and
$1/D\le2/(sl^2)$. If $z\ge.27$, then
$Q_0\ge1-1/\sqrt2-\sqrt{8/l}$ by
\eqref{eq:triznorm}. Use $4S+V$ at five,
$2S+V$ for even discriminants or thirteen, and
$S$ at larger odd discriminants to obtain a
contradiction. Hence $u>.23$, giving $f\le8$
and $h\le33$. In the second case of
Lemma~\ref{lem:trizpar},
$Q_0\ge1/2+z-\sqrt{8/l}$ is already too large.
The calculation of \rankfile{checks/trizero.py}{\texttt{trizero.py}} on
\eqref{eq:triznorm} and the upper bounds leaves
only $f=h=6$ with mean evaluation two.
These two rows must be rational. Otherwise
their difference divided by the square root
of their field discriminant $\delta$ has
squared length $12/|\delta|$ with integral
entries and is orthogonal to dimension.
This leaves no positive discriminant. At a
negative one only two opposite entries at
$X,Y$ are allowed, and neither $12/3$ nor
$12/4$ is twice an integral square.
Now Lemma~\ref{lem:trizpar} gives mean one.

Suppose next $h\ge30000$. Then $s>1/8$ and
$1/D<16/30000^2$. At $f\ge400$ we have
$s>.330$, $r\le\sqrt{4(1/f+1/h)}<.101$
and $Q_0\ge1-r-1/\sqrt2$. At $l\ge400$ use
$s>.297$, $r\le\sqrt{8(.2001)(.2999)}$
and $|x|/l\le\sqrt{8/400}$. Both ranges
contradict the same upper estimates.
In the second alternative of Lemma~\ref{lem:trizpar},
\[
                  1/f\le |y-1|/h\le\sqrt{4/h}+1/h
\]
so $f>85$, $r<.012$ and $s>.321$, again
impossible. On the remaining small ranges
\rankfile{checks/trizero.py}{\texttt{trizero.py}} gives
\[
 \begin{array}{c|c}
 (f,l,b,x)&\text{restriction}\\\hline
 (5,16,1,10),\ (5,20,1,12)& E=2\\
 (8,6,2,2),\ (12,6,4,2)& E=2,\quad c=5 .
 \end{array}
\]
The second line is excluded by Lemma~\ref{lem:triinert}
since the rational twelve-row has even fixed
entries by Lemma~\ref{lem:trizpar}.
For the first line use the three columns of
Proposition~\ref{prop:tritails}. Only the
projection changes. Its matrix of pairings is
\[
         \Pi=\frac1{63}\begin{pmatrix}
               32&18&16\\18&18&9\\16&9&8
              \end{pmatrix}
\]
by the Gram matrix of $m,w^+-B$. Again no
choice passes the four forms.

Finally if $f,h\ge200$ then $s>.323$,
$D>6400$ and $r\le.2$. At $l=6$ use $x\le2$.
Otherwise $s\ge.365$ and $x/l\le1/\sqrt2$.
If $l,h\ge200$ we have $s\ge.29$, $D\ge5800$,
$x/l\le.2$. When $f\ge10$, $s\ge.39$ and
$r\le1/\sqrt2$ suffice. Below ten
$r\le1/4+\sqrt{4/200}$ by Lemma~\ref{lem:trizpar}
and the odd evaluation. Each case contradicts
the upper bounds. This proves the proposition.
\end{proof}

\subsection{The rational supplementary codegrees}
\label{sec:trizstatic}

\begin{theorem}\label{thm:trizstatic}
Under the hypotheses of Theorem~\ref{thm:tritwelve},
if all three supplementary codegrees are rational
the ring is $\mathcal L_4$.
\end{theorem}

\paragraph{Four positive tables.}
Use Proposition~\ref{prop:trizbounds} and the
rational plane calculation of
Section~\ref{sec:triplane}. Here $\lambda,J$,
when conjugate, are the eigencharacters on the
two differences. A real quadratic field of
discriminant $\delta$ there requires its
squareclass to be a sum of two squares, by
the eigenvalue gap of a symmetric integral matrix
of size two. An imaginary field can only be
$\Q(i)$, by the same argument with a nonsymmetric
normal matrix. In this case $f=4b_0^2$ for
some integer $b_0$: the difference of the two
rows has opposite entries $2i b_0,-2i b_0$ at
the fixed points and vanishes elsewhere.

The program \rankfile{checks/trizstatic.py}{\texttt{trizstatic.py}}, described in
Section~\ref{sec:checks}, leaves $20$ marked
tables, counting the ordering of the fixed
objects. Two have $f=h=7$, with a shared row
\[
                 [0,0,-1,2]
\]
on $P,Q,X,Y$ up to interchanging $X,Y$. Here
$[P^2:X]$ and $[QQ^*:Y]$ are odd. Thus
$\nu_2(X)=\nu_2(Y)=1$ by the indicator on an
endomorphism object \cite{R7}. Evaluation on
the row gives three instead of one.

The remaining $18$ tables give four positive
projections after forgetting the marking.
Put $D=k_0p$, with $p=d_P$ a unit, and
$d=(d_P,d_Q,d_X,d_Y)$. Three have the common
description
\begin{equation}\label{eq:trizmet}
 \begin{gathered}
 (k_0,p,j)=(32,3+2\sqrt2,1),\ (80,9+4\sqrt5,2),\
                (272,33+8\sqrt{17},4),\\
 d=(p,(p-1)/j,p-1,p+1),\\
 8[-1,0,2,0],\quad 8[1,0,0,-2],\quad
                   (k_0/2)[-1,2j,-2,0].
 \end{gathered}
\end{equation}
At $272$ the last row is missed. The fourth table is
\begin{equation}\label{eq:triz160}
 \begin{gathered}
 k_0=160,\quad p=9+4\sqrt5,\quad
 d=(p,p+1,p+1,2p-2),\\
 5[-1,0,0,1],\qquad 8[1,0,-2,0],\qquad 16[1,-2,2,0],
 \end{gathered}
\end{equation}
with the five shared.

All four negative projections have codegrees
$4,8,8$. Indeed $3\nmid N_K(D)$ and only at
$32$ can the negative pair move by
Lemma~\ref{lem:trimoving}. There the sum
$[Q^2:Q]+[Q^2:gQ]$ is two by the positive table,
while parameter two in \eqref{eq:triminus}
would require $\sqrt3\in K$.

\paragraph{The four-column.}
Put $\beta=4Se_A$. Its entries reduce to the
dimensions at two, and hence are even on all
positions of $m$ except the two vacua, where
they are one. In fact $e=v_2(k_0)\ge4$ and
all complementary codegrees have valuation
strictly below $e$. The sum on $B$ is two and the
entries at $C,H$ agree by conjugacy. The sum
on the three supplementary positions is zero.
The squared norm sixteen gives
\[
    \beta_A=2,\qquad \beta_C=\beta_H=0,\qquad
            \beta_I=\beta_\lambda=\beta_J=0 .
\]
For the last assertion use the first moment,
which bounds the squared mass at one by twelve.
The entries of $S$ on the columns of $C,H$
at these three rational positions agree.
Thus $SB$ gives zero on both columns at the
shared rows and $1/4$ on both at $I$. In
particular
\[
             [FC:Y]=\Tr_K(d_Y)/8+\chi_I(Y)/4 .
\]
At $80,272$ integrality forces the missed row
to be $8[1,0,0,-2]$, so $272$ is excluded.
At $32$ this same row cannot be missed.

Moreover $Ve_A=e_A$. Indeed its twist-one entries
are half-integers, equal at $C,H$ and summing
to one on $B$. The only alternative by norm has
$V_{AA}=0$. Then $I+V-2S$ has zero entry on
the diagonal at $A$. As in the proof of
Lemma~\ref{lem:trieight}, $Se_A$ would have
twists only $1,\pm i$. This contradicts
$(\beta,w^-)=-2$. Consequently the parts
$\beta_+,\beta_-$ at $1,-1$ exhaust $\beta$
and have squared lengths $12,4$ respectively.

\begin{lemma}\label{lem:trizneg}
We have $\beta_-=-2W$ for a single label of
$w^-$ with dimension $D/4$.
\end{lemma}
\begin{proof}
On $\widetilde g=z=-1$ in the relative ring
there are three scalar rows with labels in $w^-$
and orthonormal projected basis $1,P,Q$ for
the unit trace. The codegrees here are half the
normalized codegrees $G_R=D/\dim R$. We show
$v_2(G_R)\le3$.

For rational codegrees this follows at once
from the integral reciprocal triples summing
to one. Otherwise there are a rational row
and a pair with distinct codegrees. Use
$b=1+x^2+y^2=1+r$ and $j$ from the proof of
Lemma~\ref{lem:trimoving}. The rational row has
$G_R=2b$, and the other two have product
$4b(4b+j^2)/r^2$. Here $x,y$ are relatively
prime by evaluating a basis square, and $r>0$
by the mass. For odd $r$ one has $v_2(b)=1$,
so $v_2(4b+j^2)\le3$. For even $r$,
$v_2(r)=1$ and $b\equiv3\bmod8$, giving
$v_2(4b+j^2)\le4$. The two valuations are
equal by the $d$-number property. This proves
the claim.

Thus all three entries of $\beta$ on $w^-$
are even. They sum to $-2$, so exhaust
$\beta_-$ in one entry. Since $S\beta=4A$
and $ST\beta=T\beta$, we obtain
\[
                   SW=Se_A+W-A
\]
and the dimension follows at the unit.
\end{proof}

\paragraph{The three extra positions.}
Write
\[
         \beta_+=M+2A+J_0,\qquad
       \|J_0\|^2=6,\qquad (J_0,Z_1+Z_2+Z_3)=-2 .
\]
Here $J_0$ misses $m$. Either two of the three
extra entries are odd or all are even. In the
second case exactly one is $-2$ and the others
are zero. In either case choose the distinguished
even position $Z_0$, the one with entry $-2$
if present. It is rational in the relative
table. Its normalized codegree $g_0$ is divisible
by four. Indeed both fixed entries are even and
the free entries are odd at $P$, even at $Q$
by reduction as in Lemma~\ref{lem:tridouble}.
Each of the other two normalized codegrees
is divisible by two, by the length and the
even fixed entries. It has valuation $e$
exactly at an odd entry of $\beta$.

Here is the short calculation for these three
codegrees. Each divides $D$. For a moving pair
$b_0P_i,b_0P_i'$ require $b_0 B_i\mid k_0$,
since $D=k_0p$ with $p$ a unit, and
$C_i\le k_0$. The field of the pair must be
$K$. For distinct rational entries off $Z_0$
require multiples of four for both.
In these two cases impose
\[
                  G_1G_2G_3\sim c l\delta_0,
\]
where $\delta_0=c$ for a moving pair and
one for distinct rational entries off $Z_0$.
Indeed compare the two relative tables at
$\widetilde g=1$ as in \eqref{eq:twoRdet}.
The shared rows cancel and $N_K(D)=k_0^2$.
At equal integral codegrees one can omit this
test. Using the sum $z$ of the reciprocals
leaves the following options if no $G_i=D$:
\[
 \begin{array}{c|c|c}
 k_0&g_0\text{ with two odd entries}&
                    g_0\text{ with none}\\\hline
 32&4&8,16\\
 80&-&4\\
 160&-&8,16,20 .
 \end{array}
\]
At $32$ a relative row of codegree four has
entries $1,\pm1,0,0,0$. Orthogonality would
force the value on $P$ to be the opposite
sign everywhere else. Thus the projected
square of $P$ is one. Reducing modulo two
contradicts $[P^2:X]=1$ in the ordinary
positive projection.

\paragraph{The two positions outside both inductions.}
We are reduced to the last column, where
\[
           J_0=-2Z_0+\epsilon U+\epsilon' U',
                  \qquad \epsilon,\epsilon'\in\{1,-1\}.
\]
The labels $U,U'$ miss both $m,w$.
Since $\beta_++2A$ is $S$-invariant by
\eqref{eq:trifixed}, at the unit we obtain
\begin{equation}\label{eq:trizodd}
  \epsilon\dim U/p+\epsilon'\dim U'/p
                       =2k_0/g_0-\Tr_K p .
\end{equation}
Both dimensions are dyadic units and irrational,
as their restrictions contain no lines and
all other dimensions have positive radical
coefficient. At discriminant five apply the
odd dimension calculation at the end of
Section~\ref{sec:triplane}. The nonzero rational
signed sums have absolute value at most ten,
and a sum of absolute value two requires both
dimensions $p$ with equal signs.
At eight each dimension $d$ has norm $\pm1$,
hence one since $d$ has even coefficient of
$\sqrt2$. Thus $d/p=1$ or $p$, by the
fundamental unit and $p^2>32$. Again a rational
sum of absolute value two requires $p,p$.
In the table the right side of \eqref{eq:trizodd}
is $22$ at $80$ and at $(160,8)$, and $\pm2$
otherwise. Hence
\[
  \dim U=\dim U'=p,\quad \epsilon=\epsilon',\quad
     m_0=k_0/g_0,\quad t=\Tr_K p=2m_0-2\epsilon .
\]
By dimension, $FU,FU'$ can only be $P$ or
$gP$ at the two remaining scales $32,160$.
They are equal, since the value at $A$ is
$\epsilon$ on both.

\paragraph{A zero in the multiplication matrix.}
Put $T_0=U+U'$ and $a_i=g_0 S_{Z_0,U_i}$,
where $U_1=U,\ U_2=U'$. The $a_i$ are
integers by the rational relative row at
$Z_0$, evaluating it on the restrictions of
$(U_i,1)$ in the modular product.
The same invariant gives
\[
           S_{T_0,U_i}=2\epsilon(a_i/g_0-1/k_0).
\]
By Lemma~\ref{lem:trizneg},
\[
          2S(A+W)=M+J_0.
\]
Now $p^2<D/4$, so the $U_i,U_j$ entries in
the multiplication matrix of $A+W$ are zero
by dimension. Use Verlinde on $T_0,T_0$.
The entries of $ST_0$ on $M$ are $2/k_0$,
since each $\dim U_i/D=1/k_0$ is rational.
After multiplication by $k_0$ we obtain
\begin{equation}\label{eq:trizsum}
 0=4t-2m_0(a_1+a_2)^2+
                  4\epsilon\sum_{i=1}^2(m_0a_i-1)^2 .
\end{equation}
The row at $Z_0$ is self-dual by rationality
and $U,U'$ have the same sign, so the formula
also applies if those two labels are exchanged
by duality.

At $\epsilon=1$, $m_0\ge4$ and the right side
is strictly positive. Indeed use
$(a_1+a_2)^2\le2(a_1^2+a_2^2)$ and minimize
the two quadratics.
At $\epsilon=-1$ consider $U U'^*$. It
contains precisely one constituent of $m$,
counting multiplicities, since the two
restrictions agree and are simple. It contains
none of $w$ since multiplication by $g$ moves
that simple. Evaluation of its restriction at
$A$ gives one. The contribution of $A$ itself
is impossible by dimension and those of $U,U'$
are nonpositive. By the support of $\beta$,
the constituent must therefore be the other
vacuum. Its dimension is $p^2$, exhausting
the product. All three twists in this product
are one, so balancing gives
$S_{U,U'^*}=p/k_0$. This entry is real, hence
$S_{U,U'}=p/k_0$. By the character bound
$S_{T_0,U_i}\ge0$, giving $a_i\le0$.
The right side of \eqref{eq:trizsum} is
positive at $(0,0)$ and negative as soon
as either integer is negative. This finishes
the exclusion.

\paragraph{Using rank seven.}
We have proved that some $Z_j$ has dimension
one. This is a lift $G$ of $g$, of twist one
and order two by the trivial universal grading.
The free functor $\Phi$ for $1+G$ gives a
de-equivariantization $\cE$ of rank seven.
In fact the orbits on the free pairs give
three simples and the two fixed objects each
split in two. The dimension is $D/2$.
Of the dimensions at $k_0=32,80,160$, only
the first occurs at rank seven by
\cite[Theorem~1.1 and Table~1]{R7}, in row
$21$.

It remains to check duality on $Q$. Suppose
$Q^*=gQ$. In the quotient write
\[
 \Phi(P)=P_0,\quad\Phi(Q)=Q_0',\quad
 \Phi(X)=X_1+X_2,\quad\Phi(Y)=Y_1+Y_2 .
\]
The dimensions, apart from the unit, are
$p,p-1,(p-1)/2,(p+1)/2$ in this order.
By \cite[proof of Proposition~1.3]{R7} there are
three self-duals in the quotient. Thus the
$X_i$ are dual, as are the $Y_i$. Moreover
$\nu_2(Q_0')=1$. Indeed the positive table
gives $[X^2:Q]=[X^2:gQ]=1$.
Neither $X_i^2$ can contain $Q_0'$ since
$\dim X_i^2=p$ and the unit is absent.
Thus $Q_0'$ occurs once in $X_1 X_1^*$
and in $X_2 X_2^*$.

Use the second class $\nu^G$ for the central
insertion $G$. For a simple $U$,
\[
          \nu_2^{\cE}(\Phi U)=\nu_2(U)+\nu_2^G(U).
\]
Indeed the invariant maps in the quotient
are maps from $1+g$ to $U^2$ by free adjunction.
Rotation preserves the two summands. On the
second, passing the $g$-strand across $U$
uses precisely the half-braiding of $G$, by
the tensor structure on free modules. The
positive pivotal structures are compatible
since the spherical structure induced using
the central algebra of dimension two has
positive dimensions.
Thus $\nu^G$ has coefficients $1,1$ at
$Q,gQ$ and $-1,-1$ at $X,Y$; it vanishes
elsewhere. Here $\nu_2(X)=\nu_2(Y)=1$ by
their odd multiplicities in $P^2$.

Tensoring by $G$ permutes the two shared
labels, since it interchanges $m,w$.
At each shared row $\chi$ with label $L$,
\[
              \chi(\nu^G)=f_\chi V_{G,L}
                         =f_\chi V_{1,GL}.
\]
The second equality follows since multiplication
by $G$ commutes with $ST^2S$ by Verlinde and
$G^2=1$. Now $8[1,0,0,-2]$ is shared.
At the sixteen-row evaluation on $\nu^G$
gives six, while evaluation on $\nu$ on the
three rows in \eqref{eq:trizmet} gives
$2,2,-2$. Hence the sixteen is missed.
But then $8[-1,0,2,0]$ is shared and gives
$-2$ on $\nu^G$, again impossible.

Thus $Q$ is self-dual. The positive table
together with $P^2=1,\ PQ=Q,\ Q^2=1+P$ on
the negative projection determines the ring
up to the choices of representatives. These
are the two projections of $\mathcal L_4$
in Theorem~\ref{thm:ngcenter}, by
\eqref{eq:ngww} and the dimension table.
This proves Theorem~\ref{thm:trizstatic}.\qed%

\subsection{The shared quadratic pair}
\label{sec:trizmove}
\begin{theorem}\label{thm:triall}
Let the rank-eight Grothendieck ring be commutative,
of irrational global Frobenius--Perron dimension, with
trivial universal grading. If it has two invertibles and
the nonidentity invertible fixes precisely two simples,
then the ring is $\mathcal L_4$.
\end{theorem}
By Theorems~\ref{thm:triquadratic}, \ref{thm:tridescent},
\ref{thm:tritwelve} and \ref{thm:trizstatic}, it remains
to exclude a pair $\lambda,J$ with unequal conjugate
codegrees $f>h$. We work in the positive conjugate.

\paragraph{Indices and scales.}
In the notation of Section~\ref{sec:trimove} write
\[
 D=k_0P_n,\qquad f=kP_i,\qquad
 u=C_i/k,\qquad s=C_n/k_0 .
\]
Here $u$ denotes the reciprocal mass, and we write
$U$ for the fundamental totally positive unit.
As in \eqref{eq:trimove},
\[
 0<i<n,\qquad l\sim 2B_iB_n,\qquad
 c(s^2\rho_n+u^2\rho_i)\le1.
\]
The two differences give a symmetric integral matrix with
eigenvalues generating $K$, since all positive rows are real.
Thus $c$ has no prime factor congruent to three modulo four.
Every odd prime dividing $B_j$ divides $c$ by
$(T_j-2)(T_j+2)=cL^2$ with $L$ integral.
In particular $l$ is eight or at least sixteen by
Lemma~\ref{lem:trinewI} and the squareclass.

Now $s+u=1/2-1/l\ge3/8$ gives $c\le72$.
Use \eqref{eq:trimindex} with $a_0=s+u$ and $x/l$
in place of $b/f$. At eight $x\le2$ by the parity
and \eqref{eq:trizhi}, and otherwise $x/l\le1/\sqrt2$.
At odd $T_1$ require $3\mid n$ as in
Section~\ref{sec:trimove}, since dimension reduces
to $A$. The two inequalities leave
\[
         c=5,\ i\le6,\qquad c=8,\ i\le3,\qquad
         c=13,\ i=1 .
\]
In these fields $v_2(C_n)=1$. Indeed for trace
six the fundamental square root $1+\sqrt2$ has
odd radical coefficient at odd powers and odd rational
coefficient at even powers. For traces three and eleven
start at the cube of the fundamental unit, whose trace
is $18$ or $1298$. In each case the formula for $C_n$
follows also by the trace recurrence modulo $16$ and
the squareclass $B_n$.

If $u\le1/100$, then $s\ge.365$, $D\ge sk^2/2>1800$
and $r\le .2$ by \eqref{eq:triznorm}. At $l=8$
we have $Q_0\ge.55$. Otherwise $s\ge.4275$ and
$Q_0\ge .8-1/\sqrt2$. Both contradict
\eqref{eq:twoextraheight}. The same bound excludes
$l\ge100,\ u\le1/10$ by $s\ge.39,\ D\ge1950$
and $Q_0\ge1-\sqrt{8/100}-\sqrt{.4}$.

Suppose $l\ge30000$. Then $1/D\le2/(sl^2)$,
and $z<.27$ as in Proposition~\ref{prop:trizbounds}.
Hence $2C_i<k<5C_i$. Use
\eqref{eq:twoextraW}--\eqref{eq:twoextraop} on
$\lambda,J$, with evaluation $b$, mass $u$ and
weighted evaluation $r$. At odd norm $r=u$.
The same holds at $5,13$ for $3\nmid i$.
Indeed the translated vacuum restriction takes
values $U^{\pm i}$ on the pair. These differ
in dyadic residue from one, the value on every
other row in residue. The static codegrees
give value one, as does the dimension pair
in residue. Apply Proposition~\ref{li:rotation} on the
union of the two positions.
With $s\ge z-1/30000$ and
$Q_0\ge 1-r-\sqrt{8/30000}$, the calculation
\rankfile{checks/trizmove.py\#L65}{\texttt{tail}} of \rankfile{checks/trizmove.py}{\texttt{trizmove.py}} leaves no case.

\paragraph{The planes.}
In the resulting finite ranges apply
\eqref{eq:triznorm}--\eqref{eq:trizhi} and
the same plane procedure as in
Section~\ref{sec:trimove}, interchanging the
roles of the missed and shared rows. The details
are in Section~\ref{sec:checks}. There are
$48$ signed planes. On $32$ of them the norm
resultant applies and only two tables remain,
up to the order of $X,Y$. The first is precisely
the table at the end of Section~\ref{sec:trimove}
with different marking, hence fails the same
integrality test. In the second we have
\[
        (c,n,k_0,i,k,l)=(8,3,48,1,12,8),\qquad
        d_X=2+2\sqrt2,\quad\lambda(X)=3+2\sqrt2 ,
\]
contradicting Perron domination.

The other planes have disjoint supports for $H,v$
of Section~\ref{sec:triplane}. For the rest of the
proof write $v$ instead for the positive root of
$v^2=1+av$, with $a=1$ or $2$, so that $c=a^2+4$.
Put $p=v^{2n},\ \alpha=2v^n$, with $n>1$ odd
and $3\mid n$ for $a=1$. Precisely the following
forms survive, for a sign $\epsilon$:
\begin{equation}\label{eq:trizsplit}
\begin{array}{c|c|cccc}
       &\text{codegree}&P&Q&X&Y\\\hline
 d&24(1+p)&3&\alpha&2&2\alpha\\
 I&8&-1&0&2&0\\
 \lambda&3(1+v^2)&0&\epsilon v&-1&-\epsilon v .
\end{array}
\end{equation}
Include the conjugates of the first and last rows.
We have $Q_0=5/12$ by the indicator signs in the
calculation. Equivalently $x=2,\ r=1/3$.
Write $W$ for the other vacuum label of dimension $p$.

\paragraph{An integral column.}
Set $L=\lambda+J$ and
\[
             \beta=3SL=I_{\cC}(1+g-X),
\]
where $I_{\cC}$ denotes induction to the center.
Indeed $3S_{L,R}$ is the evaluation of $FR$ by
$3(\lambda/f+J/h)$, with values $1,1,-1$ on
$1,g,X$ and zero elsewhere. At primes other
than three the pair is a union of residue blocks.
Only the prime dividing $c$ needs attention by
Corollary~\ref{li:support}. There the $P$-entry zero
separates it from every other row. Thus $SL$ has
only three-power twists.

Write $[F\lambda:P+gP]_{\rm tot}$ for the sum
of the two multiplicities. The rational coordinate
of $\dim\lambda$ in the basis $1,\alpha$ is eight,
since
\[
    D/f=8+4\alpha A_n,\qquad
    A_n=(v^{n-1}-v^{1-n})/\sqrt c\in\Z .
\]
Both lines occur once. Thus $3[F\lambda:P+gP]_{\rm tot}
+2[F\lambda:X]=6$. Three copies of $X$ would
give $S_{I,\lambda}=1$, impossible. Consequently
$\beta_\lambda=\beta_J=2$.

For any central simple $R$ define
\[
    j_R=[FR:Q]+[FR:gQ]-[FR:Y],\qquad
    b_R=-a\beta_R+2\epsilon j_R .
\]
Then
\begin{equation}\label{eq:trizb}
     S_{\lambda,R}=\frac16(\beta_R+b_R/\sqrt c),
     \qquad S_{J,R}=\frac16(\beta_R-b_R/\sqrt c).
\end{equation}
On the orthonormal vectors
$x_0=(1-W)/\sqrt2,\ y_0=(\lambda-J)/\sqrt2$
the compression of $\sqrt c S$ is
\[
        \begin{pmatrix}
           \sqrt c(2/D-1/24)&-a/3\\
           -a/3&2t/3
        \end{pmatrix},\qquad t=\epsilon j_\lambda-a .
\]
Its norm is at most one by Lemma~\ref{li:projection}.
In particular $a=2$ forces $t=0$, by the determinant
test with the identity plus or minus this matrix.
But $j_\lambda\equiv4A_n\bmod3$. Also
$2\Tr_K(v^n)\equiv\epsilon a\bmod3$.
Indeed $QQ^*$ has rational dimension coordinate
four and contains the unit but not $g$. Evaluating
at $I$ shows that it contains one of $P,gP$
and no $X$. Evaluating at $\lambda$ shows that
the sum of the two $Q$-multiplicities less the
$Y$-multiplicity is $\epsilon a$, and the
$\alpha$-coordinate is $2\Tr_K(v^n)$.
For $a=2$ at $n=1,3,5,7$ modulo eight this gives
$\epsilon A_n\equiv0,1,0,1\bmod3$, respectively,
by $v^4\equiv-1\bmod3$. Hence $t\ne0$.

\paragraph{A local estimate at three.}
There remains $a=1$. The following use of the local
modular representation removes the unbounded index.
Let $S_3$ be the Weyl element of the three-primary
factor, $E_3$ the orthogonal projection onto the
invariants of this factor and $P_3$ the projection
onto twists of order prime to three. We claim
\[
                   \|(1-E_3)x_0\|^2\ge2/9 .
\]
At three the two dimension positions pair with
$\lambda,J$ in some order. Indeed $v$ has order
eight in the residue field, $v'=v^3$ there and
the dimension entries $2v^n$ and their conjugates
match $\epsilon v,\epsilon v'$ by their trace.
All other entries match by \eqref{eq:trizsplit}.
The $I$ row and the negative rows are separated
by $P$ and $g$. Thus one of $x_0\pm y_0$ is
three-locally invariant by Theorem~\ref{li:invariance}.

On the other hand $\lambda,J$ are in distinct
geometric blocks of the \emph{center} at three,
by the values $v^{\pm2}$ of the character ratios
at $W$. Thus $S_3\lambda,S_3J$ have disjoint
supports by Corollary~\ref{cor:localgraph}. As $S_3 L=SL$,
\[
 \begin{aligned}
  \|(1-E_3)x_0\|^2
    &=\|(1-E_3)y_0\|^2
       \ge \|(1-P_3)S_3y_0\|^2\\
    &=\frac1{18}\sum_{\theta_R\ne1}\beta_R^2 .
 \end{aligned}
\]
The total squared mass is $18$, with first twist
moment $12$ by $STS=T^{-1}ST^{-1}$ and the two
entries at $\lambda,J$. Galois averaging gives
at least four squares off twist one. This proves
the claim.

Now compress $V=ST^2S$ to twist one and the
quadratic diagonal character of conductor five.
At three this is the local $S$ compression by
Bruhat. Its spectrum off $E_3$ has absolute
value at most $1/3$ by \eqref{li:trivial}.
The product of all other factors has norm at most
$1/\sqrt5$ by Lemma~\ref{li:shell}, or directly
by the projection at five. As $E_3$ commutes
with these operators we obtain
\[
       \sqrt5\left|2d(\nu)/D-5/12\right|
      =\sqrt5\,|(x_0,Vx_0)|
      \le 1-\tfrac23\|(1-E_3)x_0\|^2
      \le 23/27 .
\]
For $n\ge9$ we have $v^n>75$ and
$d(\nu)\le10+8v^n$, a contradiction.

\paragraph{The first index.}
Necessarily $n=3$, $p=1+2\alpha$.
Of the three extra labels in $w^+$ the entries
of $\beta$ sum to two, by $Sw=m-2B$.
Each is at most one, so call them $Z_1,Z_2,Z_0$
with entries $1,1,0$ respectively.
In fact $Z_1,Z_2$ are interchanged under the
diagonals. The extra labels form a permutation
set since the diagonals preserve $m,w^+$.
They preserve $\beta$ as well. At both $Z_1,Z_2$
the integer $b_R$ in \eqref{eq:trizb} is odd.
Thus the corresponding $S$ entries are irrational
and the two labels are exchanged. In particular
$b_{Z_1}=-b_{Z_2}$.

Write $\dim Z_i=1+3a_i+\ell_i\alpha$ for
$i=1,2$, by the multiplicity of $g$ and the
absence of $X$. The nonnegative integers $a_i$
are congruent modulo two. Indeed the values
of $4S_{A,Z_i}$ agree by rationality, and are
$-1-[FZ_i:P]+[FZ_i:gP]$.
The number $G_0=D/\dim Z_0$ is rational.
Thus by the reciprocal mass $z=1/6$,
\[
       \dim Z_1+\dim Z_2=(1/6-1/G_0)24(2+2\alpha).
\]
The rational coordinate is less than eight,
forcing $a_1=a_2=0$. Hence $\ell_1+\ell_2=2$.
They cannot both be one, as then $j_{Z_i}=1$
on both, contradicting the opposite $b$ entries.
One of the labels therefore has dimension one.
It is a central lift of $g$ of twist one.
As at the end of Section~\ref{sec:trizstatic},
the quotient has rank seven. Its dimension
$12(1+v^6)$ is absent from \cite[Table~1]{R7}.
This proves Theorem~\ref{thm:triall}.\qed%

\rankchapter{pauli}{Free involutions and their realizations}{%
When an involution acts freely, the eight simples form four
pairs. We separate the matrix block from the commutative case
and identify models by passing to dual categories and
centralizers.}
\section{The free central involution and the matrix algebra}
\label{sec:pauli}

Here the only lines are $1,g$. The central involution
$g$ acts freely, and
the algebra at $g=-1$ is a single matrix block.
We assume trivial universal grading throughout this section.
Use representatives $1,X_1,X_2,X_3$. The full
matrix codegree is four by the trace of $(1-g)/2$.
The three images in the matrix block are traceless,
orthonormal for half the matrix trace. The other summand
is commutative since it has dimension four and has
a scalar row. At $g=1$ use the unit coefficient of the
quotient as trace, so the four representatives have
squared norm one. Its codegrees are half the corresponding
full codegrees.

\begin{lemma}\label{lem:paulisum}
Each pair is closed under duality. In the positive quotient
$g=1$ the tensor of triple products is symmetric, with
\[
 X_i^2=1+2\sum_j n_{ij}X_j,\qquad
          [X_1 X_2:X_3]=r\quad\text{odd}.
\]
In the matrix block $X_i$ square to $\pm I$ and anticommute.
One or three pairs are exchanged internally by duality.
The same statements hold in the signed order, with the
positive lift of $g$, and
\[
                     n_{ij}^{s}\equiv n_{ij}\pmod2.
\]
\end{lemma}
\begin{proof}
Suppose first that two pairs are dual to each other,
with representatives $A,A^*$, and let $C$ be the remaining
nonunit. In the matrix block the traceless matrix for
$A$ has square zero, by orthogonality to its adjoint.
Thus its product with its adjoint is twice a rank-one
projection. This has the form $I\pm C$ since it is
orthogonal to $A,A^*$, with real integral coefficients
in the matrix basis. Reduction modulo two agrees in
both summands. In the positive quotient the squared
norm of $A^2$ is therefore divisible by four and that
of $AA^*$ is two modulo four. Commutativity contradicts
equality of these norms.

We now have the three Hermitian or skew-Hermitian
matrices of Section~\ref{sec:q24}. Orthogonality gives
anticommutation and squares $\pm I$, and the product
of two different ones is the third up to sign. Taking
adjoints gives an odd number of minus signs for the
three squares. Reduction modulo two gives the stated
tensor.

On the sphericalization take the lifts of positive
spherical dimension, so $g$ acts in exactly the same way.
At $g=-1$ in the signed order commutativity is
impossible, since adjunction would negate the trace of
the product of the three distinct generators, an odd
integer. Thus this is again a matrix block and the
same argument applies. In a repeated triple the two
coefficients on a pair are equal in each order. Each
of the two ordinary coefficients is congruent modulo
two to its signed counterpart.
\end{proof}

\begin{lemma}\label{lem:pauliperm}
In either positive quotient put $P=I+n$ modulo two.
The column sums of $P$ are one and its distinct rows
are orthogonal over $\F_2$. The following are equivalent.
\begin{enumerate}
\item Some character takes all its values in an
unramified extension of $\Q_2$.
\item $P$ is a permutation matrix.
\item All four characters take all values in unramified
extensions of $\Q_2$.
\end{enumerate}
If these hold, every character has nonunit entries
$1+2x_i$ with $x_i$ integral at two, and codegree
in $4+8\mathcal O$ at two. The reductions of the
three $x_i$ for the four rows form an affine plane
over $\F_2$. On differences of this plane Frobenius
acts as $P$ on the even-sum plane of $\F_2^3$.
\end{lemma}
\begin{proof}
Write $n_i$ for row $i$. Equating the two pairings
of $i,i,j,j$ and $i,i,j,k$ for distinct $i,j,k$ gives
\begin{align}
 n_i\cdot n_j &= n_{ij}^2+n_{ji}^2+(r^2-1)/4,\label{eq:pauli1}\\
 r(n_{ii}-n_{ji}-n_{ki})&=
 2(n_{ij}n_{ik}-n_{ij}n_{jk}-n_{ik}n_{kj}).
 \label{eq:pauli2}
\end{align}
Reduction gives the column and row assertions.
Every character entry on a nonunit reduces to one
in residue. On an unramified row its square is one
modulo four, so every row sum of $n$ is even.
Now $PP^{\mathsf t}=I$ and no row can be all ones,
which gives the permutation.

Conversely assume all row sums even. Put the three
entries in the form $1+2x_i$ over the algebraic closure.
Then
\[
 x_i^2+x_i=\tfrac12\sum_j n_{ij}+\sum_j n_{ij}x_j .
\]
A negative minimum valuation is impossible. Modulo two
we obtain $x^{(2)}=Px+c$ for a constant vector $c$
over $\F_2$. Moreover $x_1+x_2+x_3$ reduces to a
constant in $\F_2$ by the mixed product. Distinct rows
have distinct reductions, by subtracting the displayed
equations and using invertibility of $P$ at the smallest
valuation of a difference. Thus inertia fixes all rows.
The differences satisfy $z^{(2)}=Pz$, $\sum z_i=0$.
There are just four solutions. For the identity permutation
these are the binary vectors of even sum. For a transposition
they are $(a,a^2,a+a^2)$ over $\F_4$, and for a three-cycle
they are $(a,a^2,a^4)$ over $\F_8$ with trace zero,
after ordering the coordinates. Frobenius has the stated
action up to identification of the two planes, since its
order on differences is respectively one, two or three.
Finally the codegree divided by four reduces to
$1+\sum_i(x_i+x_i^2)=1$.
\end{proof}

\subsection{The other four scalar rows}
Pass to the relative center of the sphericalization with
respect to the positive lift of $g$. Its subgroup of
lines over $1,g$ is the group of the pointed double,
a Klein group $G$ for either associator. Indeed for the
nontrivial associator the two crossings on $g$ are $\pm i$,
and in taking their tensor square the associator supplies
the extra minus sign. These lines are central by the
crossing. Include also the central sign $\varepsilon$
in the group of lines used for projection. We have
four free orbits over the four pairs. As in the proof
of Lemma~\ref{lem:relativeCodegrees} all relative lifts
exist since the group of the crossing is cyclic.
In the lift of each $X_i$ use either crossing and
the positive dimension. Its dual is its translate by
$h_i\in G$. Write $z$ for the nonidentity element over
the unit and $h=h_1 h_2 h_3$. Thus $h$ lies over $g$.

\begin{lemma}\label{lem:paulirel}
For either sign at $\varepsilon$, there are two matrix
blocks, at the two characters of $G$ negative on $h$,
and two commutative algebras of dimension four.
At the additional commutative algebra, with $z=-1$,
the coefficients on $X_j$ in $X_i X_i^*$ are
$2\widetilde n_{ij}$ with $\widetilde n_{ij}\equiv n_{ij}$
modulo two. In particular if at least two columns of
$n$ are nonzero modulo two, all representatives there
are self-dual and Lemma~\ref{lem:pauliperm} holds also
at this algebra with the very same $P$.
\end{lemma}
\begin{proof}
The coefficient on three distinct indices is odd in
every projection. Taking adjoints thus forbids
commutativity at a character negative on $h$. This
gives a matrix block, the only noncommutative possibility
in dimension four. Conversely at a matrix block the
traceless images and their product signs force $h$
negative, as above.
The two matrix projections of $X_i X_i^*$ have
no nonunit entries. Fourier inversion on $G$ now
gives coefficients $(n_{ij}\pm\widetilde n_{ij})/2$
on each of two translates in the ordinary sector,
and similarly using $n^s$ in the signed one.
This proves the parity. Nonzero columns require
the corresponding $h_j$ to be positive at this
character, by self-duality of $X_i X_i^*$. Two such
values force the third.
\end{proof}

Write $F_i$ for the four codegrees at $g=1$ in the
ordinary order and $H_i$ for those in the new commutative
algebra at ordinary sign, again with the unit coefficient
normalized to one. There is an important common bound.
For $k=[K:\Q]$ and a nontrivial character $\eta$
of this field of odd conductor $c$ we have
\begin{equation}\label{eq:paulibound}
   F_i,H_i\in K,\qquad
   \frac1k\sum_{i=1}^4
     \left(\big|\widehat{1/F_i}\big|^2+
           \big|\widehat{1/H_i}\big|^2\right)\le4/c .
\end{equation}
Use the induction columns over $1$ and $g$ upstairs.
Those for $F_i$ are the four ordinary scalar labels,
with $S_{1,A_i}=1/(4F_i)$. Those for $H_i$ are four
distinct labels in $I(g)$, each with multiplicity
one and $S_{1,B_i}=1/(4H_i)$. Indeed in the relative
center the full codegrees are $8H_i$, and its global
dimension is $4E$. The projection $z=-1$ corresponds to
the central objects paired with a lift of $g$, as in
Section~\ref{sec:fourfixed}. The twist selects that
lift uniquely, also for the nontrivial associator.
The two lists are disjoint by the free action. The
central sign $J$ translates them into disjoint lists
over $\varepsilon,\varepsilon g$, respectively. The
vacuum orbit thus places all these entries in $K$.
Use the unit vector on that orbit with Fourier weights
$\eta$ and its normalized sum with its $J$-translate.
The latter has twist square one and its $S$-image on
ordinary labels is $\sqrt2$ times the original.
Retain the four lists, of twists dividing four, in
the projection of Lemma~\ref{li:projection} with $l=4$.
This proves \eqref{eq:paulibound}.

Exactly the same assertion holds for the two signed
lists, by taking the difference in place of the sum
with the $J$-translate.

\subsection{Cubic descent with a second list}
\begin{proposition}\label{prop:pauli3}
In the cubic case the conductor $c$ is $7,9$ or $13$.
Each of the four commutative algebras above has three
characters over $K$ and one rational character of
codegree $4m$ with $m$ odd. There is a positive
spherical conjugate.
\end{proposition}
\begin{proof}
For the ordinary positive quotient write $F=D/2$.
The fourth row is rational, and two is unramified in
$K$ since $K$ is cyclic cubic. Apply
Lemma~\ref{lem:pauliperm}. Put $h=4m$ for the codegree
of the rational row and
\[
 p=1/F,\quad s=\Tr p=1-1/h,\quad N=N_K(F),\quad
                 P(p)=|\widehat p|^2 .
\]
The dimension order has index $i$ in $\mathcal O_K$,
divisible by four since its reduction lies in the prime
field. Thus
\begin{equation}\label{eq:pcub}
 N=h c^2 i^2,\qquad
 P(p)=s^2-3\Tr(F)/N>s^2/4-12/(sN).
\end{equation}
Indeed the kernel at dimension maps onto $h\Z$ in
the rational factor by the primitive character vector.
Use the character determinant. For the strict inequality, separating $F_0$ from $F_1,F_2$,
\[
 \Tr(F)-s^2 N/4
   =F_0-\frac{(sF_0-2)^2}{4F_0}F_1F_2<4/s ,
\]
since $F_1 F_2>4/s^2$. This proves \eqref{eq:pcub}.

It follows that $c<31$ by \eqref{eq:paulibound},
leaving $7,9,13,19$. In each, two is inert by its
order modulo the conductor. Thus Frobenius is a
three-cycle. The affine action in
Lemma~\ref{lem:pauliperm} shows that $P$ is also a
three-cycle. In particular every column of $n$ is
nonzero modulo two. Apply the two lemmas to the
other three algebras. In each the Frobenius action
on the four characters again has order three,
since an affine map with this linear part has order
three. All codegrees lie in $K$. If they were all
rational they would be at least four and hence all
four by the reciprocal sum. The squared norms of
the four multiplication matrices would sum to
sixteen, already used by the unit slices and the
six odd mixed entries. Thus $n$ would vanish modulo
two, impossible. Consequently there is a full
cubic orbit and one rational row. The character
fields equal the codegree fields since the latter
distinguish all four rows. The same determinant and
bound \eqref{eq:pcub} now apply in all four cases.
In particular two contributions greater than
\[
                9/64-1/(4\cdot7^2)>.1355
\]
occur in each projection. This excludes $19$.

For descent transport to maximize $E$. Let $q=2/E$,
$t=\Tr q$ and $\alpha=E/D$. We have $s\le t$ by
\cite[Lemma~2.1]{R7}, since the other signed codegrees
are rational. By the signed projection
\[
     P(q)<4/7-.1355,\qquad
     q_{\rm middle}\ge(t-\sqrt{P(q)})/3>.0298 .
\]
Indeed a list of three numbers with middle entry $b$
and sum $t$ has Fourier modulus at least $t-3b$.
Moreover
\[
 N_K(\alpha)=
 \frac{\Tr(E/2)}{\Tr F}\,
             \frac{s^2-P(p)}{t^2-P(q)}< 7.
\]
The trace ratio is at most one by the bound on
the signed tensor, comparing the sums of squares
of the four multiplication matrices after subtracting
the rational codegrees. Here the signed rational
codegree is at least $h$ by $t\ge s$. For the strict
inequality use $s\le t$ and $t\ge3/4$.
At nine substitute $4/9-.1355$ for the upper bound on
$P(q)$ to get norm less than three. The norm is odd,
and the ideal invariant, so in all three cases it is
one. Further $\alpha\equiv1\bmod2$ by
Lemma~\ref{lem:pauliperm}.

If $\alpha\ne1$, its minimum $\alpha_0<1$ is at
the least $q$. Hence $\Tr\alpha<1+s/q_{\rm middle}<35$.
In fact the same bound with
$q_{\rm middle}\ge(t-\sqrt{4/7-.1355})/3$
gives $\Tr\alpha<27$, since $s\le t$.
To check this short range write $r$ for the positive
root of $X^3-aX^2-(a+3)X-1$ for $a=-1,0,1$ at
$c=7,9,13$, and $r'=-(1+r)/r$. The discriminant
is $c^2$, giving an integral basis $1,r,r'$
(the change from the power basis is unimodular).
All totally positive units are squares by the signatures
of $-1,r,r'$ and the unit theorem. Thus $\alpha=u^2$
with $u\equiv1\bmod2$. Write $u=i+2jr+2kr'$. Now
\[
  81>3\Tr(u^2)=(\Tr u)^2+8c(j^2-jk+k^2).
\]
Only seven and $j^2-jk+k^2=1$ remain. Up to sign
and conjugacy $u=i+2r$ with $i$ odd, $|3i-2|<5$.
Thus $i=1$. The three conjugates of $(1+2r)^2$
have exactly one below one. Consequently in
$s-t=\sum (\alpha_i-1)q_i$ replacing all $q_i$
by the least gives a strictly positive lower bound.
This contradiction proves descent.
\end{proof}

\subsection{Taking the square root inside the order}
\begin{lemma}\label{lem:psquare}
In Proposition~\ref{prop:pauli3} the ordinary rational
codegree $h$ at $g=1$ cannot be four.
\end{lemma}
\begin{proof}
Work in the positive conjugate. Suppose $h=4$.
Let $H$ denote one of the other three conjugate
codegrees in the second list, with $h'$ its rational
singleton. In the center of the category itself write
$A$ for the rational induction label at $g=1$, $M$
for the matrix label, and $B$ for the label over $g$
with $S_{1,B}=1/(2H)$. If $m=I(1)$, $w=I(g)$, then
\[
              Sm=m,\qquad Se_M=(m-w)/4 .
\]
Consequently
\[
 S_{A,B}=1/2-\Tr(1/(2H))=1/(2h').
\]
Multiplication by $2h$ gives an algebraic integer,
by the induction formula at $A$. Thus $h'=4$.

We show that no odd prime dividing $N(F)$ splits
completely in $K$. Indeed let $l$ be such a split
prime. All three reciprocals have a pole by ideal
invariance. Their characters must have identical
reduction at a place over $l$, since the rational
row has unit codegree and the trace of the idempotent
of an isolated row is integral. Here we work on the
positive algebra, separated by the invertible
denominator two. On the three rows the forgotten
vacuum translate acts by conjugates of
$F/\sigma F$ for a generator $\sigma$. Thus this unit
reduces to a cube root of unity, necessarily primitive
since $s$ is integral there and $l\ne3$.
By \cite[Theorem~9.10]{R7} the only pairs $(c,l)$
possible are $(7,61),(9,7)$. In both the prime is
inert. The cited local argument uses the Perron
residue block alone. Its required invariance holds
also here for the decomposition column supported on
the three scalar rows by the invariance in
Theorem~\ref{li:invariance}.
The same nonsplitting statement holds for $N(H)$,
since $H$ divides $F$ by induction in the relative
center, whose dimension is $4F$ and codegree $4H$.

For either $G=F,H$ set $T=G/4$ and let $B_0$ be
the order obtained by evaluation at this row.
The norm of $T$ is a square by \eqref{eq:pcub}.
It is integral, with invariant ideal by induction
or the $d$-number property. Every ideal exponent
is even, since the field degree is odd. The ideal
square root is principal. Indeed at an unramified prime
the invariant part comes from a rational integer, and
at the ramified prime $r^2+r+1$ for $c=7,13$, or
$2+r$ for $c=9$, has norm that prime. The signatures
in the preceding proof now give $T=u^2$ in $K$.

The forgotten vacuum translate has value $u^2/\sigma(u)^2$
in $B_0$, using the relative center for $G=H$.
We claim $u/\sigma u$ lies in $B_0$ locally at every
odd prime. Outside the primes of the index this is
immediate, and the index primes divide $N(G)$ by
\eqref{eq:pcub}. At a nonsplit prime there is just one
place. The residue extension over the residue field of
the order has odd degree, so the square root already
has residue in the smaller field. Hensel lifting in
the complete local order proves the claim.

Put $v=1/u$. Then
\[
             \Tr(v^2)=3,\qquad \Tr(v\,\sigma v)\in\Z .
\]
For the second assertion, the trace of $x/T$ is integral
for every $x$ in $B_0$, since it is four times the
based trace of a lift minus its rational value.
Use $x=u/\sigma u$ locally, and integrality of $v$ at two.
Thus $(\Tr v)^2$ is an odd integer. By strict Cauchy--Schwarz
it is less than nine, hence one. It follows that
$\Tr(v\,\sigma v)=-1$, and
\[
          P(1/G)=\frac{9-3(1-2N_K(v)\Tr v)}{16}
                         \ge \frac38(1-1/c).
\]
Here $|N_K(u)|=ci/4\ge c$. The two contributions
violate \eqref{eq:paulibound} even at seven.
\end{proof}

\subsection{The cubic exclusion}
\begin{theorem}\label{thm:pauli3}
The situation of Section~\ref{sec:pauli} is impossible
in degree three.
\end{theorem}
\begin{proof}
Keep the notation of the last two proofs. Now
$h\ge12$, $s\ge11/12$, $N\ge64\cdot3\cdot49$.
In particular
\[
       P(p)>.208,\qquad P(1/H)>.1355,\qquad F>1200.
\]
For the last inequality use $P(p)<4/7-.1355$.
Thus $\Tr F=N(s^2-P(p))/3>1260$ and the middle
reciprocal is at least $(s-\sqrt{P(p)})/3>.085$.

First suppose $\epsilon=\nu_2(g)=-1$. On the unit
nonconstant Fourier vector of the three vacuum
translates put
\[
      a=\sqrt{cP(p)}/2,\qquad b=\sqrt{cP(1/H)}/2.
\]
Then $a+2b^2\le1$. Indeed this is the dyadic estimate
of the proof of Theorem~\ref{thm:orbitfive} applied to this vector
and its conjugate. For details, the coefficient of $S$
between them comes only from the first dyadic level,
and on that level the odd compression costs $1/\sqrt c$.
Their projections to this level have equal norm by
complex conjugation. Thus the squared norm on that
level is at least $a$. The odd upper-invariant
projection of the $S$-image off that level therefore
has squared norm at most $(1-a)/c$. It accounts for
all entries at twists $\pm i$. The squared weights
at these two twists agree by the lower unipotent
identity of the proof of Theorem~\ref{thm:orbitfive}. The three
labels for $H$ have the same twist, since the relative
line character selects a fixed lift, and cost $b^2/c$.
This proves the inequality, contradicted by the two
lower bounds.

Thus $\epsilon=1$. If all three nonunit pairs are
exchanged by duality then $\nu_2=1+g$. Otherwise
the four self-dual nonlines have positive indicator
by \cite[Lemma~3.6]{R7}, since each occurs with odd
multiplicity in some $X_iX_i^*$ by the three-cycle
parity. Write
\[
    y=\frac{1+\sum_{j\in J} d_j}F,\qquad
    t=1+\sum_{j\in J}\lambda_j ,
\]
where $J$ indexes the zero or two self-dual pairs and
$\lambda$ is the rational row with unit entry omitted.
The entries of $V=ST^2S$ from the vacuum to the
four scalar labels are the three conjugates of $y$
and $t/h$ by the indicator formula. Hence $\Tr y=1-t/h$
by the unit coefficient. We have
\[
                    s+\Tr y\ge3/2 .
\]
At $h=12$ use $t\le1+\sqrt{2(h-1)}$ and integrality
to get $t\le5$. At $h\ge20$ the same bound suffices
without rounding.
On a nonconstant cubic mode $2S+V$ has compression
of norm at most $\sqrt{3/c}$ by
Lemma~\ref{li:shell}, since $\eta(2)$ is a primitive
cube root. The corresponding coefficient is
$\widehat{p+y}$, by induction and Galois transport in
the scalar columns. Thus
\[
      3/2\le 3(p+y)+2\sqrt{3/c}
         \le 6/F+3\sqrt{2/F}+2\sqrt{3/7}<3/2 ,
\]
finishing the proof.
\end{proof}
\section{Two quadratic pairs at the free involution}
\label{sec:paulitwo}

We continue with the hypotheses of Section~\ref{sec:pauli}
and take $K=\Q(\sqrt m)$, $m>1$ squarefree, of discriminant
$c$. Codegrees in this section are for the rank-four
quotient, with $F=D/2$ and $G=E/2$. A prime means the
other embedding.
There is no proper subcategory with a nonintegral simple
dimension by Proposition~\ref{prop:shortbase} and
Theorem~\ref{thm:fibmatrix}. In particular each row
of $n$ has a nonzero off-diagonal entry. Otherwise that
pair and the lines would close, with nonline dimension
satisfying $x^2=1+2n_{ii}x$.

\begin{lemma}\label{lem:pauligen}
The unit $W$ from the translated vacuum generates the
category and, in the absence of a spherical structure,
the sphericalization. If a spherical structure exists,
there is a positive spherical conjugate.
\end{lemma}
\begin{proof}
The Perron value $F/F'$ is irrational, so the first
assertion and the usual two-lift argument of
\cite[Corollary~12.3]{R7} give generation. Indeed a generated
subcategory upstairs surjecting on all simples either
contains the central sign or gives a spherical copy of
the original category. The Perron eigenvalue is simple
since $W$ is self-dual. In particular all other codegree
ratios are strictly smaller wherever we have generation.

In the spherical case the dimension character can have
a negative value at $g$. This is impossible because a
scalar row cannot lie on the matrix block. Thus it gives
another pair of characters in the positive quotient unless
there already is a positive conjugate. Take the embedding
maximizing $E$ and suppose we have two disjoint pairs.
Use the two Perron columns as in \cite[\S13]{R7}.
Let $L,L'$ here denote the restrictions of the induction
labels at the Perron character and its conjugate.
On the dimension pair the contribution to the quotient
unit coefficient of $L$ is $s=1/F+1/F'$ by symmetry.
On the Perron pair it is
\[
   \frac{\FPdim L+\FPdim L'}{F}
          \ \ge\ \frac{G'/F'+G/F'}{F}
          =N_K(G/F)(1-s).
\]
Indeed the two lower bounds are the conjugated spherical
evaluation on $L$ and the spherical evaluation on $L'$.
Since the unit coefficient is one and the norm is a
positive integer, equality holds. Thus the conjugated
spherical evaluation agrees with Perron on the subcategory
generated by $L$, by equality on its tensor powers and
their duals. As its value $G'/F'$ is irrational, this
subcategory is the whole category, a contradiction.
\end{proof}

\subsection{Quadratic coordinates}
In either order consider an orbit of two characters
over $K$, with codegree $J\ge J'$ and $J/J'$ an
algebraic unit. We use this also for the signed
dimension orbit when $G$ is rational.
\begin{lemma}\label{lem:pauliquad}
There are positive integers $a,b,l,u$ and a nonnegative
integer $v$ with
\begin{equation}\label{eq:pquad}
 \begin{gathered}
 m=ab,\quad au^2-bv^2=1,\quad
 J=4l(au+v\sqrt m),\\
 s_J=\frac1J+\frac1{J'}=\frac u{2l},\quad
 \delta_J^2=\left(\frac1{J'}-\frac1J\right)^2
                 =s_J^2-\frac1{4al^2}.
 \end{gathered}
\end{equation}
Writing the three nonunit entries of the row as
$A+\sqrt m B$ gives integral vectors with
\[
       \|A\|^2=2lau-1,\quad \|B\|^2=2lu/b,\quad
                      A\cdot B=2lv .
\]
\end{lemma}
\begin{proof}
The codegree is divisible by four. Indeed the quotient
Casimir is $4+2\sum_{ij} n_{ij} X_j$ and each column
sum is even. Further, $W$ projects to $1+2x$ with $x$
integral in this quotient. Its unit coefficient is one,
as the two lifts of the unit cannot both occur and
$g$ cannot occur in unit induction. Its two coefficients
on every other pair are equal by centrality on the
matrix block. The statement applies also at signed sign.
Hence the ratio $R=J/J'$ is one modulo two and
$R+1/R-2=(R-1)^2/R$ is divisible by four.
Write $(2+R+1/R)/4=au^2$ with $a$ squarefree.
If $R>1$ then $R-1/R$ generates $K$, giving
$au^2-1=bv^2$ with $ab=m$ by coprimality.
For $R=1$ take $a=u=1$. Now $J/4$ is a positive
rational multiple $l$ of $au+v\sqrt m$, and $l$
is integral by the squarefree norm $a$.
The row entries have integral coefficients also for
$m\equiv1\bmod4$ by Lemma~\ref{lem:pauliperm}.
Orthogonality to the conjugate and the row norm
give the three vector identities.
\end{proof}

When the two remaining codegrees are irrational, they
are a second pair over $K$. Indeed coincident irrational
pairs at $F$ are excluded by simplicity in
Lemma~\ref{lem:pauligen}, and in the signed order one
uses that the signed dimension pair already has field $K$.
The determinant of the character table is rational since
the Galois action exchanges two pairs. Hence the two
values of $a$ in \eqref{eq:pquad} are identical.

\begin{lemma}\label{lem:paulilattice}
Let the two pairs have respective parameters
\[
     (l,u,v)=(Lk,Lr,v),\qquad
              (J_0 k,J_0 w,z),\qquad
              (L,J_0)=1,\quad r+w=2k .
\]
These positive integers always exist. When the second
codegree divides the first we have $J_0=1$.
There are three orthogonal integral vectors $V,B,C$
with
\begin{equation}\label{eq:plattice}
 \begin{gathered}
  \|V\|^2=rw,\qquad \|B\|^2=2kr/b,\qquad \|C\|^2=2kw/b,\\
   d=\frac{V+bvB}{r}+\sqrt m\, L B,\qquad
   p=\frac{-V+bzC}{w}+\sqrt m\, J_0 C ,
 \end{gathered}
\end{equation}
where $d,p$ are the two nonunit rows at the larger
codegrees. In the ordinary algebra $B\ge0$ when $d$
is Perron.
\end{lemma}
\begin{proof}
Take $k$ to be the gcd of the two scales in
\eqref{eq:pquad}. The reciprocal sum gives $r,w$
by coprimality, and the divisibility statement follows
by norms. For the first row put
$V=2k\Tr(d/J)$ and analogously use $-V$ on the second
row by the vanishing of the trace on nonunits. In the
notation of Lemma~\ref{lem:pauliquad} this first vector
is $(uA-bvB_{\rm old})/L$. The two denominators being
coprime, $V$ is integral. Since $(bv,u)=1$ we have
$L\mid B_{\rm old}$, and similarly on the second side.
This gives \eqref{eq:plattice} by substitution and
orthogonality of the rows. Nonnegativity follows by
the Perron bound on each entry.
\end{proof}

\subsection{The conductor and the two signs}
Put $s=s_F$. Define $O$ to be $\delta_F^2$, adding
$\delta_H^2$ when there is a second irrational pair
$H,H'$. Define $T_0$ similarly in the signed quotient,
counting the dimension pair also when its difference
is zero. Then
\begin{equation}\label{eq:psigned}
 cO\le4(c,2),\qquad cT_0\le4(c,4),\qquad
 c(2O+T_0)\le16,\qquad cO\le4\quad\text{after descent}.
\end{equation}
These are the projections of Theorem~\ref{li:fourier},
with the factors of two for the full codegrees. We retain
only the scalar labels in these projections. For clarity the following bounds on the
fields apply already before descent.

\begin{lemma}\label{lem:pfields}
The possible discriminants are $5,8,12$.
If both complementary codegrees $f\le g_0$ are
rational, then $s\ge2/3$, and at even discriminant
$s\ge3/4$.
\end{lemma}
\begin{proof}
Rational codegrees are multiples of four. Two fours
are impossible. A real quadratic character pair at
four has difference of squared length eight, with
at least two nonzero entries by orthogonality to
dimension, and each costs at least five. Two rational
rows would be sign rows. Their sum gives a second
line in the quotient, also impossible.
This proves the first mass bound. A single four
gives a rational row, forcing $c$ odd by
Lemma~\ref{lem:pauliperm}. Also $u\ge3$ in
\eqref{eq:pquad} since neither $1/(2l)$ nor $1/l$
lies in $[2/3,1)$. Hence $O\ge8s^2/9$ and the
claim follows from \eqref{eq:psigned}.

For two moving pairs each $au^2\ge2$ and
$O\ge1/4$. At odd discriminant $c\ge13$ both
$au^2\ge5$, already impossible. At even $c\ge17$
both $au^2\ge5$ also, except possibly for
$au^2=3$ giving $c=24$. This gives $O\ge2/5$
in the first case and $O\ge1/3$ at $24$. At $24$
equality requires the same ratio for the two pairs,
contrary to Lemma~\ref{lem:pauligen}.
For the other even discriminants, $c\le20$ suffices:
the only one in $[17,20]$ would have to be fundamental,
and there is none.
\end{proof}

Write $\epsilon$ for the second indicator of the positive
lift of $g$. In a positive conjugate just use the
original category.
\begin{lemma}\label{lem:psigns}
If $\epsilon=1$, writing $t=1/G+1/G'$,
\[
 y_J=\chi_J(\nu)/J,\qquad Q=y_G+y_{G'},\qquad
      |t-1/2|\le Q\le t+\sqrt{2t(1-t)} .
\]
Here $\nu=1+\sum e_i X_i$ in the signed positive
quotient, where $e_i$ is the indicator of the chosen
lift (zero for an exchanged pair).
\end{lemma}
\begin{proof}
In signed indicator sums the two coefficients on
each pair agree by centrality on the matrix algebra.
Let $\epsilon=1$. In the center of the sphericalization
take normalized differences of signed induction labels
with their $J$-translates, $J$ here the central sign.
Write $x$ for the normalized sum on the four scalar
positions, $z$ for the normalized sum on the dimension
pair alone. As in Proposition~\ref{li:constant}, \cite[proof of Lemma~7.1]{R7} we have
\[
 \langle z,Sz\rangle=t/2,\qquad
 \langle z,Vz\rangle=Q,\qquad V=ST^2S .
\]
Indeed the indicator substitution on a signed dimension
row gives the evaluation on $2\nu$ divided by the
full codegree. The entries to its central-sign translates
are zero by the opposite dimensions of the lifts.
The same formulas hold in a positive conjugate using
the original labels without central signs.
Now $Sx$ is supported on induction over the lines
since it is obtained by adding the inductions over
$1,g$ and projecting to the signs. Thus $Vx=x$.
Also $\langle x,Sx\rangle=1/2$ and
$\langle x,Sz\rangle=1/(2\sqrt2)$ by this same sum.
On the unit vector $\sqrt2z-x$ the $S,V$ expectations
are therefore $t-1/2,2Q-1$. Since this vector is fixed
by $T^2$ and diagonals, the bound $V\pm2S\ge-I$
in compression from \eqref{li:forms} gives the
lower bound. The upper bound follows by projecting
the unit class to the dimension pair. Its squared
norm is $t$ and its unit coordinate $t$, and there
are at most two nonunit coordinates of $\nu$.
\end{proof}

\paragraph{Two pairs of self-dual objects at negative sign.}
The next observation applies also in degree four.
Work after descent in the positive category with
$\epsilon=-1$. Let $A_j$ be the four scalar labels
of $m=I(1)$ and $M$ its double label. In $I(g)$
write $Y$ for each of the four singles and $J_*$ for
the double. Thus $S_{1Y}=1/(2H_Y)$ for the codegrees
of the additional commutative quotient in
Lemma~\ref{lem:paulirel}. We use the relative center
of the category itself, without sphericalization.
Put $V=ST^2S$ and $\theta=\pm i$ for the common
twist of the four singles.

\begin{lemma}\label{lem:pskew}
Suppose the pairs indexed by $1,2$ are self-dual
objectwise and the third pair is exchanged.
In the additional commutative quotient duality
negates the first two representatives and fixes
the third, denoted $T_0$. With a choice of sign
we have
\[
  T_0^2=1+2n_*T_0,\qquad n_*\in\Z_{\ge0},\qquad
  H_Y=2(1+x_Y^2),\qquad
  \sqrt\theta\,V_{1Y}=\pm x_Y/H_Y ,
\]
where the values $x_Y=n_*\pm\sqrt{n_*^2+1}$ of $T_0$
occur twice each and the sign in the last equality
is common. The first two columns of $n$ are even.
\end{lemma}
\begin{proof}
Put $e_1,e_2$ for the common indicators on
the two self-dual pairs. The signs agree within
each pair by centrality on the matrix block. The
indicator class is $1-g+(1+g)(e_1X_1+e_2X_2)$,
so the coefficient of $g$ in its square is $-2+4=2$. This equals
$\sum_Z\nu_2(Z)[FZ:g]$ in the center as in
Theorem~\ref{thm:orbitfive}, writing $FZ$ for
restriction here. Each self-dual single would
contribute $-1$ by its single copy of $g$, and
the double contributes at most two. Thus all four
singles are non-self-dual. The corresponding
characters of the additional quotient are paired
by duality, since the pointed double has self-dual
lines. Its linear duality therefore negates two
of the three representatives and fixes one.
Only this last representative can occur in any
product $X_i X_i^*$ off the unit. By
Lemma~\ref{lem:paulirel} its square has the indicated
form. Each of its two values occurs twice by the
conjugate pairs and linear independence. The
reciprocal weights $1/H_Y$ sum to one and pair to
zero with this representative, giving the formula
for $H_Y$.

To locate the fixed representative use the
modular indicator formula. We identify a label with its
coordinate vector. Put $w=\sum_j A_j/2$.
We have $VM=w$ by
$SM=(m-I(g))/4$, $Sm=m$,
$SI(g)=m-4M$ and $T^2 I(g)=-I(g)$.
Here $J_*$ has twist $-\theta$ by the other
choice of crossing. Also $V_{1,J_*}=0$.
Indeed $VI(g)=I(g)$, while $STI(g)=-TI(g)$
by $STS=T^{-1}ST^{-1}$ applied to $m-4M$.
Thus $VTI(g)=-TI(g)$, so $V$ interchanges
the two twist parts of $I(g)$. The indicator sum on $m$ is six by the six
self-duals, using the same indicator square at the
unit. The four scalar labels are self-dual since
their characters are real, and have indicator one
by the single copy of the unit in restriction.
Consequently $M$ has indicator one.
In the formula for $\nu_2(M)$ the term from $M$
is $1/2$ and the four scalar terms sum to one.
Indeed $V_{1,A_j}$ is the evaluation of
$e_1 X_1+e_2 X_2$ divided by $F_j$.
Thus $\sum_j F_j |V_{1,A_j}|^2=2$ by Parseval
in the quotient. It follows that
\[
                \sum_Y H_Y |V_{1Y}|^2=1 .
\]

Write $s_0$ for the lift of $g$ in the pointed
double of twist $\theta$. Insert $(1,s_0z)$ in
the center of the relative category under the
modular product equivalence. On the reversed
pointed double the second rotation matrix is
translation by $z$, since the squared twist is
its monodromy character. Thus the only possible
nonzero entries at induction labels are at
$(Y,s_0)$, with values $V_{1Y}$. The inserted
class, multiplied by $\sqrt\theta$, has integral
coefficients zero or signs, since it inserts a
line and the normalized rotation is an involution.
Its squared norm is $\sum_Y4H_Y|V_{1Y}|^2=4$,
by the full relative codegrees. The coefficients
on a line orbit differ only by the signs of the
fixed line character since the class is supported
on this quotient. A nonzero coefficient over $U$
requires $U^*=gU$ downstairs. Thus exactly the
four lifts over the third pair occur. Evaluating the class at $(Y,s_0)$ and dividing by
$4H_Y$ gives the third representative's value
divided by $H_Y$, up to a common sign.
This is real, since inserting $Y$ in the original
category gives $\sqrt\theta\,V_{1Y}$ by evaluating
an integral normalized rotation class at the
dimension character and dividing by $D$
\cite[(2.5)]{R7}. Thus the character values of
the third representative are all real, so it is
fixed by duality. This proves the rotation formula. Finally
the two even columns follow from the parity
of Lemma~\ref{lem:paulirel}.
\end{proof}

\begin{lemma}\label{lem:pskewfive}
In the situation of Lemma~\ref{lem:pskew} at
$K=\Q(\sqrt5)$ one has $H_Y=4$ for all four
singles, $n\equiv0\bmod2$, and
$Q=V_{1,A_0}+V_{1,A_1}=0$ for the two dimension
positions $A_0,A_1$.
\end{lemma}
\begin{proof}
First $O>2/5$. With rational complementary
codegrees use $s\ge2/3$ and $au^2\ge81$ by
the Pell equation with $u\ge3$.
With two moving pairs use $au^2\ge5$ on
each, strictly on at least one, in \eqref{eq:pquad}.
If $n_*>0$, then $n_*^2+1$ is five times a
square and $n_*\ge2$, since $H_Y\in K$.
The second list contributes
\[
      2\left(1/H_Y-1/H_Y'\right)^2
                         =\frac{n_*^2}{2(n_*^2+1)}\ge2/5,
\]
contrary to \eqref{eq:paulibound}. Hence all $H_Y=4$.
The sum of squared multiplication entries on the
additional quotient is then sixteen, exhausted
by the unit slices and the six odd mixed entries.
Thus $n$ is even by Lemma~\ref{lem:paulirel}.

Each entry $V_{1Y}$ is unchanged at the other
vacuum by Lemma~\ref{lem:pskew} and the insertion
formula with $Y$ inserted, which translates the
entry after multiplication by $\sqrt\theta$.
On $V(A_0+A_1)/\sqrt2$ the four singles therefore
cost $8/16$ in squared norm and $M$ costs $1/2$.
This forces $Q=0$.
\end{proof}

\subsection{Rational complementary codegrees after descent}
\begin{proposition}\label{prop:prational}
There is no positive conjugate with rational
complementary codegrees.
\end{proposition}
\begin{proof}
At even $c$, the bound $cO\le4$ requires equality
throughout the rational argument of
Lemma~\ref{lem:pfields}. Thus $c=8$, $F=8(3+2\sqrt2)$,
$s=3/4$. The vectors of Lemma~\ref{lem:pauliquad}
have squared lengths $11,6$ and dot product eight.
Both are nonnegative so, up to permutation,
$A=(3,1,1)$, $B=(2,1,1)$. Two nonunit dimensions
are $\xi=1+\sqrt2$, the third is $\xi^2$.
A square of either small one in the quotient is
one plus twice a small one. It must be the other
by absence of a subcategory. Thus their product
contains both twice, impossible.

At $c=5$ the first $au^2$ in \eqref{eq:pquad} with
$u\ge3$ is $81$ (the solutions start with
$u=1,9$ at $a=1$ and $u=1,17$ at $a=5$).
Thus $F>350$ since $l\ge5$.
As $\eta(2)=-1$, the compression of $4S+V$ has
norm at most $3/\sqrt5$ between the quadratic
types, by Lemma~\ref{li:shell}.
If $\epsilon=-1$ and every nonunit pair is exchanged,
the evaluation of the indicator sum is zero in the
positive quotient. Thus $2s\sqrt{80/81}\le3/\sqrt5$,
requiring $f=4,g_0=12$. The two rational rows would
make $N_K(F) f g_0$ of square class five by the
character determinant, impossible.

For either remaining sign let $y_J$ denote the
second rotation entry at the scalar label of
codegree $J$ and put $Q=y_F+y_{F'}$.
Invert the difference at $F$, giving
\[
        2s+Q\le3/\sqrt5+6/F+2\sqrt{2/F}<1.512 .
\]
Here $|y_F|\le1/F+\sqrt{2/F}$ using the two
possible self-dual pairs. At negative sign we have
$Q=0$ by Lemma~\ref{lem:pskewfive}. Also $P=I$
in Lemma~\ref{lem:pauliperm}, so Frobenius acts
by a translation on the four characters. It exchanges
the two dimension positions, hence has no fixed
character. Consequently the two remaining codegrees
are equal and at least twelve by their dyadic congruence.
This gives $s\ge5/6$, impossible.

At positive sign, if $f\ge8$ then $s\ge3/4$ and $Q\ge1/4$,
a contradiction. Otherwise the value of $\nu$ on
the four-row is odd and at most one, since it
contributes this value divided by four on each
of the two dimension positions of a unit vector
under $V$. On the remaining row it is at most
$1+\sqrt{2(g_0-1)}$. Thus
\[
      Q\ge1-\tfrac14-\frac{1+\sqrt{22}}{12}>.275 ,
\]
by the unit coefficient. This again contradicts
the bound since $s\ge2/3$.
\end{proof}

\subsection{A diagonal inequality from rotation}
Here is a useful elementary form of the obstruction
at three.
\begin{lemma}\label{lem:pdiagonal}
Suppose the nonnegative tensor of the ordinary
quotient in Lemma~\ref{lem:paulisum} has no zero off-diagonal row and
\[
                       n_{ii}\ge\sum_{j\ne i}n_{ji}
                       \qquad(1\le i\le3).
\]
It admits no real unit vector $v$ on the nonunit
positions such that multiplication by
$\sum v_i X_i$ is orthogonal.
\end{lemma}
\begin{proof}
If all off-diagonal entries were positive,
\eqref{eq:pauli2} would give $n_{ik}>n_{jk}$
and the reverse. Thus one row $i$ points only
to $j$, meaning $n_{ij}>0$ and $n_{ik}=0$.
Then \eqref{eq:pauli2} requires $n_{jk}=0$, so
$j$ points only to $i$, and the last row must
point to both by the same argument.
Write
\[
  a=n_{ki},\quad b=n_{kj},\quad A=n_{ij},\quad B=n_{ji}.
\]
There is equality on columns $i,j$, and
\eqref{eq:pauli1} at $i,k$ gives
\[
        (r^2-1)/4=aB+bA\le ab
\]
by \eqref{eq:pauli2} at $k$. Thus $a,b\ge2$.
On the two diagonal entries of the proposed
orthogonal matrix,
\[
 |(B+a)v_i+A v_j|\le1/2,\qquad
 |B v_i+(A+b)v_j|\le1/2 .
\]
Adding the reverse triangle inequalities with
the diagonal terms first yields
$a|v_i|+b|v_j|\le1$. Hence $|v_k|\ge\sqrt3/2$.
The $j,k$ entry now gives
\[
  1\ge |r v_i+2b v_k|\ge b\sqrt3-r/a .
\]
But $a(b\sqrt3-1)>\sqrt{4ab+1}\ge r$ for $a,b\ge2$,
a contradiction.
\end{proof}

\begin{proposition}\label{prop:pmoving}
There is no positive conjugate with two moving pairs.
\end{proposition}
\begin{proof}
Use \eqref{eq:plattice} with $J_0=1$ by induction.
At twelve the two factors $au^2,aw^2$ are at
least four, giving $O\ge3/8>4/12$.
At five and eight $u,w$ are odd by the Pell equation.
The case $k=1$ with $b=1$ is impossible: $B$ has
squared norm two and $V$ is a coordinate vector
orthogonal to it, so some Perron dimension is one.

At five $k$ is odd by Lemma~\ref{lem:pauliperm}.
First let $w=1$. Then $a=5$, since $H$ moves.
Thus $k\ge3$, $s\ge5/6$, $u\ge17$, $F>350$.
The same $4S+V$ bound as in Proposition~\ref{prop:prational}
at the dimension pair alone is impossible for either
sign. Otherwise $w\ge9$, so $k\ge5$ and $H,F>350$.
For $\epsilon=-1$ and three exchanged pairs the bound
on $4S+V$, retaining both target pairs, gives $O\le9/20$,
whereas
\[
 O=s^2+(1-s)^2-\frac{1+1/L^2}{4ak^2}\ge .48 .
\]
In the other cases sum the two coordinates of
the same projected column and use Cauchy--Schwarz.
Let $\gamma=(1+\epsilon)/2$. Since the indicator
quotient, divided by two, has unit entry $\gamma$,
we obtain
\[
  2+\gamma\le 3\sqrt{2/5}
             +\sum_{J=F,H}\big((4+2\gamma)/J+2\sqrt{2/J}\big).
\]
Indeed the column is the image of the normalized
difference of the dimension positions. Its coordinates
on the two normalized differences are the differences
of $2/J+y_J$ by the indicator formula and Galois
transport on the other index. This is already
impossible for $\gamma=1$.

For $\gamma=0$ we have $F>H>3aw^2$ since $2k>w$
and $z\sqrt5>aw/2$. This excludes $a=5$, when
$w\ge17$, and $a=1$, $w\ge161$, since then
both codegrees exceed $4000$. Only $a=1,b=5,w=9$
remains. Here $5\mid k$ by $\|C\|^2=18k/5$.
Also $u\ge161$ since the dimension ratio is
strictly larger. Thus $F>3u^2>77000$ by $2Lk>u$.
For $k\ge15$ we have $H=4k(9+4\sqrt5)>1076$,
again impossible in the displayed inequality.
Thus $k=5$, $r=1$. Now $B=(1,1,0)$ after ordering
by nonnegativity and length. Since
$\|V\|^2=9$, $V_1+V_2=0$, $d_3=V_3>1$, we obtain
$V=(0,0,3)$. Then $C_3=0$ and $p_3=-1/3$ in
\eqref{eq:plattice}, contrary to integrality.

At eight the bound $O\le1/2$ becomes
\[
                   2(r-k)^2\le(1+1/L^2)/a.
\]
Unless $r=k$ we need $L=a=1$ and $u,w$ differ
by two. The only such positive Pell coordinates
are $3,1$, by the recurrence $x_{n+2}=6x_{n+1}-x_n$,
and the smaller gives a static pair.
Hence $r=w=k$. If $a=1$, $V$ has all entries
odd by \eqref{eq:plattice}, since the real parts
$A_i$ in \eqref{eq:pquad} are odd (reduce the
squares at the prime above two) and $b=2$.
This contradicts $\|V\|^2=k^2$ modulo eight.

Thus $a=2,b=1$. Neither $u$ nor $w$ is divisible
by three since they satisfy $2x^2-y^2=1$.
Therefore three does not divide the norm of $D$,
since $k=w$, $Lk=u$. By
Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp}
the third indicator class equals $W$, as three is
inert. Projecting to $g=1$ write $W=1+2\sum x_i X_i$.
Inverting the values $F/F',H/H'$ and their
conjugates gives
\[
        2x=(vB+zC)/k .
\]
Indeed the contribution on each pair after subtracting
the unit is $\delta_J$ times the row difference.
This vector is the sum of the rational parts of $d,p$
by \eqref{eq:plattice}. Taking traces of multiplication
by each $X_i$ therefore gives
$2x_i=\sum_j n_{ji}$. But $x_i$ is the third indicator
of either representative on the pair, so is at most
$[X_i^3:1]=n_{ii}$ in the original ring.
Apply Lemma~\ref{lem:pdiagonal}. The required vector
is $V/k$, since the class with values $1,1,-1,-1$
has by inversion zero unit coefficient and nonunit
coefficients $V/k$. This finishes the proof.
\end{proof}

\subsection{A divisor of the difference of exponents}
\begin{theorem}\label{thm:pauli2}
In the case of Section~\ref{sec:pauli} the dimension
field cannot be quadratic.
\end{theorem}
\begin{proof}
Suppose such a ring is realized. The preceding two
propositions and Lemma~\ref{lem:pauligen} exclude
a spherical structure. Transport to maximize $E$.
By Proposition~\ref{li:descent} there must be a moving
complementary pair in the signed order.

Write $\alpha=G/F$ and take the class $Y$ of the
ordinary Perron label in the signed positive quotient.
By centrality on the signed matrix block,
$Y\equiv1\bmod2$ as in Lemma~\ref{lem:pauliquad}.
We have $0<\alpha<1$. The values of $Y$ on the two
signed pairs are $\alpha,\alpha'$ and $\beta,\beta'$,
respectively, where both $\alpha,\beta$ belong to
$1+2\mathcal O_K$ and to $\Z[\sqrt m]$. This follows
from simultaneous induction and the integral row
coordinates.

In the signed quotient use Lemma~\ref{lem:paulilattice},
with $J_0=1$ by divisibility of all codegrees into
$E$. Thus the signed codegrees are
\[
 G=4Lk(au+v\sqrt m),\qquad
 H=4k(aw+z\sqrt m),\qquad u=Lr,\quad r+w=2k .
\]
Set $t=s_G$. The unit coefficient gives
\[
  s=\Tr(\alpha/G),\qquad 1-s=\Tr(\beta/H),\qquad
                   t=r/(2k).
\]
Writing $\alpha=A+B\sqrt m$ yields
\[
          2Lks=Au-b B v,\qquad 2k(1-s)\in\Z,
                      \qquad L\mid B.
\]
The last assertion uses $(u,bv)=1$.

Use the following parametrization in the three fields.
For $c=5,8,12$ put
\[
                  x=2+\sqrt5,\quad 1+\sqrt2,\quad
                       2+\sqrt3,
\]
respectively. For $i\ge0$ put $a_i=1$ for $x^i$ of
norm one and $a_i=m$ otherwise, $b_i=m/a_i$, and
\[
   u_i=\frac{x^i+x^{-i}}{2\sqrt{a_i}},\qquad
   v_i=\frac{x^i-x^{-i}}{2\sqrt{b_i}} .
\]
These integers give all solutions of \eqref{eq:pquad}:
$m$ is prime, so this is just the Pell equation with
either norm in $\Z[\sqrt m]$. Reduction by $x$ leaves
no unit strictly between one and $x$ by the norm
equation. Write $n,e,h$ for the indices of $F,G,H$.
Since the ratios are $x^{2i}$, Lemma~\ref{lem:pauligen}
gives $n>e,h$ and $h>0$. Also $a_e=a_h=a$.
Write $F=4l\sqrt{a_n}x^n$, $q=Lk/l$. Then
\begin{equation}\label{eq:pgap}
 \begin{gathered}
 \alpha=q\sqrt{a/a_n}\,x^{e-n},\qquad
 q\in\Z_{>0},\qquad
 t=\frac{s u_e}{q u_n}\le\frac{2s}{\alpha'},\\
          s=\frac{q u_n}{u_e+L u_h},\qquad
          \frac Lq=\frac{(1-t)u_n}{s u_h}.
 \end{gathered}
\end{equation}
Here integrality of $q$ follows from the integral
norm $q^2a/a_n$.

\paragraph{Twelve.}
The congruence $\alpha\equiv1\bmod2$ gives even $n-e$,
since $x$ reduces to $\sqrt3$ of order two. Hence
$t\le2/x^2<.144$, $w\ge6$ and
\[
 T_0\ge (1-t)^2(1-1/w^2)>.71 .
\]
But $O\ge3/8$ by Lemma~\ref{lem:pfields} and its proof,
contradicting \eqref{eq:psigned}.

\paragraph{Five.}
All scales are odd by Lemma~\ref{lem:pauliperm}.
For an odd gap $n-e$ we have
$\sqrt{N_K(\alpha)}\ge\sqrt5$. In all cases
$\alpha'\ge\sqrt5\,x$ and $t<.212$. Hence $w\ge4$,
so $w\ge9$ by the Pell equation. Now
\[
                .8\ge T_0\ge(1-t)^2(80/81)
\]
gives $t\ge .1$. Thus $\alpha'\le20$, leaving
$n-e=1$ with norm five or $n-e=2$ with norm one,
by oddness. In both cases $L=1$, since
$\alpha=5-2\sqrt5$ or $9-4\sqrt5$ and $L\mid B$.
For an odd gap, $q u_n>2u_{n-1}$ for $n\ge2$.
Indeed if $n$ is even then $u_n/u_{n-1}$ exceeds two,
and if odd we have $q=5$ so the inequality follows
from the same formula for $u_i$. In the even-gap case
use directly $u_n>2u_{n-2}$ and $h\le n-2$
by parity. Thus $q u_n>u_e+u_h$, impossible.

\paragraph{Eight.}
We give details of the approximation here to avoid
any search through pairs of exponents.
Every $u_i$ is odd. On the three nonunit coordinates
the rational parts are odd by the reduction of the
square at two. Thus $\|A\|^2\equiv3\bmod8$ in
Lemma~\ref{lem:pauliquad}, and the scale times $a_i$
is two modulo four. The valuation of the codegree
divided by four is one at even indices and $1/2$ at
odd indices. Consequently $n-e=2j$ is even by the
unit residue of $\alpha$. Also $d=n-h\ge2$ is even.

Let $p=L/(L,q)$. Since $L\mid u_e$ and
$B=-q v_{2j}$, we have
\[
                     p\mid (u_e,v_{2j}).
\]
In fact $p>1$: by \eqref{eq:pgap}, $t\le2x^{-2j}$,
and $u_n/u_h\ge5$ by the recurrence, so $L/q>1$.
Put $g=\gcd(e,2j)$. Then
\begin{equation}\label{eq:pdiv}
                     g\mid j,\qquad p\mid u_g.
\end{equation}
Indeed $p$ is odd. Modulo $p$ in $\Z[\sqrt2]$
we have $(x^2)^e=-1$, $(x^2)^{2j}=1$. Raising to
the common multiple shows that $2j/g$ is even,
so $e/g$ is odd. B\'ezout gives $(x^2)^g=-1$,
proving \eqref{eq:pdiv}.

We have $j\ge4$. For $j=1,2$ the lower bound
$5(1-2x^{-2j})$ on $L/q$ exceeds $u_j$.
At three use $n\ge6$ and $h\le n-2$ to get
$u_n/u_h>5.8$, whereas $u_3=5$.
Now
\[
       u_g\ge L/q\ge(1-2x^{-2j})\,x^d/(1+x^{-2})
                     > .85 x^d .
\]
Thus $g>d$ since $u_g\le(1+x^{-2})x^g/2$,
and $h=n-d\ge j+1$.

We next claim
\begin{equation}\label{eq:psqueeze}
                       |s-1/2|\le1.7 x^{-j}.
\end{equation}
By \eqref{eq:psigned} and the contribution of $H$,
\[
 2O\le2-T_0\le1+4x^{-2j}+4x^{-2h}.
\]
The contribution of $F$ is at least $s^2-4x^{-2n}$
by \eqref{eq:pquad}. Rational complements are impossible
since $s\ge3/4$ in that case. Write $l_1$ for the scale
on the other ordinary pair. Unless $s=1/2$, the distance
$|s-1/2|$ is at least $1/(2l_1)$ since
$1-s$ has that denominator. It follows that
\[
   O\ge s^2+(1-s)^2-4x^{-2n}-(s-1/2)^2 .
\]
Combining proves \eqref{eq:psqueeze}.

Finally $C=q u_g/L$ is an integer. By \eqref{eq:pgap},
\[
        2C=u_g x^{-d}
              \frac{2s}{1-t}\frac{1+x^{-2h}}{1+x^{-2n}} .
\]
The product of the two fractions differs from one
by less than $3.6x^{-j}$ by \eqref{eq:psqueeze},
$j\ge4$, $h>j$. Since $d$ is even, $a_{g-d}=a_g$.
We obtain
\[
  |2C-u_{g-d}|
   \le 3.6u_g x^{-d-j}
                 +\tfrac12 x^{-(g-d)}
   <1
\]
by $d\ge2$, $g\le j$ and $g>d$. This is impossible
since $u_{g-d}$ is odd. The three cases finish the
proof of the theorem.
\end{proof}
\section{The biquadratic field at the free involution}
\label{sec:pauliv}

We use the hypotheses of Section~\ref{sec:pauli} with
$[K:\Q]=4$. In particular the four scalar rows in
either order are conjugate, by Proposition~\ref{li:fields}.
Continue to use quotient codegrees
\[
         F=D/2,\quad G=E/2,\qquad p=1/F,\quad q=1/G.
\]
Thus $\Tr_K p=\Tr_K q=1$. Identify the two quotients
at $g=1$ with orders $B_o,B_s$ in $K$ through the two
dimension characters. Transport to maximize $G$.
We use the following consequence of simultaneous induction.

\begin{lemma}\label{lem:fouralpha}
Put $\alpha=G/F$. Every conjugate of $\alpha$ lies in
$1+2B_s$. If $\alpha\ne1$, its minimum is attained only
at the distinguished place. Write this place as $0$.
For any conjugate $z$ of $\alpha$ we have
\[
   \Tr_K(qz),\ \Tr_K(q\alpha z)\in1+2\Z_{\ge0},
             \qquad
   \Tr_K(q(\alpha-1)(z-1))\in4\Z .
\]
\end{lemma}
\begin{proof}
On the sphericalization, take the forgotten labels
of the conjugates of the signed dimension and
ordinary Perron characters. At $g=1$ all these classes
are one modulo two in both orders. Indeed the unit
occurs once, its negative lift and either lift over $g$
are absent, and the coefficients on the two members
of each nonunit pair are equal by centrality on the
matrix algebra. The absence over $g$ uses freeness.
The first set of classes consists of units in both
orders by \cite[Lemma~2.1]{R7}. Dividing the second
set by the first, with corresponding embeddings, gives
the conjugates of $\alpha$ in $B_s$ by the same lemma.
Now the unit coefficient there is $\Tr_K(q\,\cdot)$,
giving the congruences. For the minimum use
Propositions~\ref{li:descent} and~\ref{li:fields}. Equality at another place $\sigma$
would support the translated vacuum on a proper
subcategory, although its dimension $F/\sigma F$ is a
nontrivial positive unit, hence irrational. Here there
is no proper subcategory with a nonintegral simple
dimension by Proposition~\ref{prop:shortbase} and
Theorem~\ref{thm:fibmatrix}.
\end{proof}

\subsection{The three relative norms}
From now on take $K$ biquadratic. Write $1,2,3$ for
the involutions. For the fixed field of $i$ use $d_i$
for the fundamental discriminant and put
\[
        \delta_i(p)=2(p_0+p_i)-1,\qquad
        \delta_i(q)=2(q_0+q_i)-1 .
\]
They are the Fourier coefficients at the corresponding
quadratic character. We will use
\begin{equation}\label{eq:p4joint}
 \sqrt{d_i}\,|\delta_i(p)|\le2\sqrt{(d_i,2)},\qquad
 \frac{\sqrt{d_i}}2|\delta_i(q)|
       \le\min\left((d_i,2),\,2-\frac{d_i}4\delta_i(p)^2\right)
\end{equation}
from Theorem~\ref{li:fourier}, retaining just the scalar
columns in the two orders. The factors of two here are
from the quotient normalization.

\begin{lemma}\label{lem:p4units}
Take $J=F$ or $G$, and write
\[
 M=\sqrt{N_K(J)},\quad \lambda=\Tr_K(J)/M,\quad
 u_i=J_0J_i/M,\qquad A_i=(u_i+1/u_i)/2 .
\]
Then $16\mid M$, the $u_i$ are totally positive units
of norm one in the respective quadratic fields, and
$\lambda,A_1,A_2,A_3$ are odd positive integers.
All $u_i\ge1$. They are all strictly greater than one for
$J=F$. Moreover
\begin{align}
 J_0/J_i &=u_j u_k,\qquad J_0^2=M u_1u_2u_3,
                         &&\{i,j,k\}=\{1,2,3\},\label{eq:p4R}\\
 M\lambda&=4(1+A_1 A_2+A_1 A_3+A_2 A_3),\label{eq:p4L}\\
 M(\lambda\pm1)^2&=8\prod_i(A_i\pm1),\label{eq:p4prod}\\
       \lambda&=A_i+\sqrt{A_i^2-1}\,\delta_i(1/J).
                                                   \label{eq:p4Fourier}
\end{align}
\end{lemma}
\begin{proof}
The determinant of the four character rows has absolute
value $M$ and is rational because every Galois permutation
is even. In the Casimir $4+2\sum n_{ij}X_j$ each column
sum of $n$ is even by Lemma~\ref{lem:pauliperm}, proving
the multiple of sixteen by norms. Invariance of the
ideal of $J$ gives the quadratic units and
\eqref{eq:p4R} follows by multiplication.

Put $a_i=2A_i\in\Z$. Multiply the traces of $J$ and
$1/J$ to get \eqref{eq:p4L}. The sum and difference
of the two traces after writing $J/\sqrt M$ as the
product of the three $\sqrt{u_i}$ give
\eqref{eq:p4prod} on squaring. More explicitly the
other conjugate values of $J/\sqrt M$ are obtained by
inverting two factors at a time. In particular
\begin{equation}\label{eq:p4integer}
 (\lambda+1/\lambda)(4+\sum_{i<j}a_i a_j)
                    = a_1a_2a_3+4\sum_i a_i .
\end{equation}

In the corresponding quotient the class of the
translated vacuum has value $R_i=J_0/J_i$ and the form
$1+2x_i$ with $x_i$ integral of unit coefficient zero.
On taking unit coefficients in $R_j R_k$ we get
\[
         1+4x_j\cdot x_k=\Tr_K(J u_i/M)=\lambda a_i-1 .
\]
Indeed $J/(M u_i)=1/J_i$. Thus for $\lambda=m/n$
in lowest terms $n$ divides all $a_i$.
Equation~\eqref{eq:p4integer} gives $n^2\mid4$.
If $n=2$ then $4\mid a_i$ by the dot products, giving
$v_2(M)=3$ by \eqref{eq:p4L}, impossible. If $\lambda$
is even all $a_i$ must be odd, again contradicting
\eqref{eq:p4L}. Thus $\lambda$ is odd and every
$a_i$ is two modulo four.

As $J_0$ is largest, at most one of the three $u_i$
is below one. A single such value would give
$\lambda<1$ by the unsquared difference
$\sqrt M(\lambda-1)=\prod(\sqrt{u_i}-1/\sqrt{u_i})$,
since no other $u_j$ could then equal one.
In the ordinary case $u_i=1$ would make $R_j=u_k$ lie
in a quadratic field. But the translated vacuum has
irrational dimension and generates the category by the
argument of Lemma~\ref{lem:fouralpha}. Its class is
self-dual since all character values are real and
it acts as one on the matrix block. Thus its Perron
eigenvalue is simple, impossible with the repeated
value $u_k$. Finally $\Tr_K(u_i/J)=\lambda$ gives
\eqref{eq:p4Fourier}.
\end{proof}

\subsection{An integral trace argument for descent}
\begin{theorem}\label{thm:p4descent}
With biquadratic dimension field in
Section~\ref{sec:pauli} there is a positive spherical
conjugate.
\end{theorem}
\begin{proof}
Suppose $\alpha\ne1$. Write $\alpha_i=i(\alpha)$.
By Lemma~\ref{lem:fouralpha} the least value is
$\alpha_0<1$ and the four values are distinct. The
equality $\sum q_i\alpha_i=1$ gives values on both sides
of one. More than one must be below one, since $q_0$
is least and $\Tr_K(\alpha)>4$ by the norm.

\paragraph{One value above one.}
Suppose $\alpha_i$ is the only such value. Then
$\Tr_K(q\,i(\alpha))<2$ since $q_0\alpha_i\le q_i\alpha_i<1$.
By Lemma~\ref{lem:fouralpha} it is one.
Also $\Tr_K(q\alpha\,i(\alpha))<3$ since
$(q_0+q_i)\alpha_0\alpha_i<2$. It too is one.
Write
\[
 a=1-\alpha_0,\quad b=1-\alpha_j,\quad
 c=1-\alpha_k,\quad e=\alpha_i-1 .
\]
Sum the two unit trace identities for $\alpha,i(\alpha)$
after subtracting one. Then take the trace of their
product after subtracting one from each factor. These
give
\[
 (q_0+q_i)(e-a)=(q_j+q_k)(b+c),\qquad
 (q_0+q_i)ae=(q_j+q_k)bc .
\]
This would give $ae/(e-a)=bc/(b+c)$, although the
first is greater than $a$ and the second less than $a$.

\paragraph{Two values above one.}
Label the other small value $\alpha_1$ and write
\[
 x=q_0+q_1,\qquad s=p_0+p_1,\qquad
             c=\alpha_2-1,\quad e=\alpha_3-1 .
\]
For $i=2,3$ put
\[
 L_i=\Tr_K(q\,i(\alpha)),\qquad H_i=\Tr_K(q\alpha\,i(\alpha)).
\]
The involution exchanges the small and large values, so
$H_i-L_i=\Tr_K(q(\alpha-1)(i(\alpha)-1))$ is strictly
negative. Hence $L_i\ge H_i+4\ge5$. In particular
\begin{equation}\label{eq:p4cross}
 q_0c+q_1e>4,\qquad q_1c+q_0e>4,\qquad
                  q_2c+q_3e=x-s .
\end{equation}
Since $q_0\le q_2,q_3$ we have $q_1c,q_1e>4-x$.
Thus $x^2>(1-x)(4-x)$ and $x>4/5$.
Now $(q_2,q_3)$ is a nonnegative linear combination
of $(q_0,q_1)$ and $(q_1,q_0)$, since $q_1>q_2,q_3$
and $q_0$ is least. Consequently
\begin{equation}\label{eq:p4LP}
               x-s>4(1-x)/x,\qquad x>2\sqrt2-2 .
\end{equation}
The absolute values of the three signed Fourier
coefficients are at least $2x-1>.6568$ since
$q_0+q_i\le1-x$ for $i=2,3$.
By \eqref{eq:p4joint} each discriminant is even at
most $37$ or odd at most nine. The list $5,8,12,24,28$
contains only one triple with square product,
$8,12,24$. In particular $x<.909$ by the bound at
twenty-four, since all three moduli are at least $2x-1$.

\paragraph{The relative units.}
Put $r=M_G/M_F=\sqrt{N_K(\alpha)}\in\Z_{>0}$ and
$v_i=u_i(F)/u_i(G)$ in Lemma~\ref{lem:p4units}. We have
\[
    \alpha_0\alpha_i=r/v_i,\qquad
    \alpha_j\alpha_k=r v_i,\qquad
    v_2v_3=\alpha_1/\alpha_0>1 .
\]
If $v_i>1$ then $v_i\ge3+\sqrt8$ since its half-trace
is an odd integer. This last property is preserved
under taking ratios in the same quadratic field,
by writing the units as $A+\sqrt{A^2-1}$ with $A$ odd.
For $i=2,3$ the equality $L_i=5$ implies $H_i=1$,
so $r v_i\le1$. Indeed $v_i>1$ would give
$H_i\ge x r v_i>1$, whereas for $v_i\le1$ both values
in the average are at least $r v_i$.
Writing $j$ for the other index in $\{2,3\}$ this gives
\begin{equation}\label{eq:p4five}
             L_i=5\quad\Longrightarrow\quad
                    \alpha_1\alpha_j\le1.
\end{equation}

If $d_1=24$, then $s>.37$ by \eqref{eq:p4joint} and
$x>2\sqrt2-2$. If both $L_i\ge7$, the estimate
\eqref{eq:p4LP} holds with six instead of four, giving
$s<.31$. Otherwise \eqref{eq:p4five} gives
$\alpha_j\le1/\alpha_1\le x/s<2.46$, impossible by
\eqref{eq:p4cross}.

\paragraph{The remaining position of twenty-four.}
Take $i,j$ in $\{2,3\}$ with $d_j=24$ and put
$z=q_0+q_j$. Then $.0917<z<.172$. Since $q_1>q_i,q_j$,
both $u_i(G)$ and $u_j(G)$ exceed one. By the odd
half-traces they are at least $3+\sqrt8$ and
$5+\sqrt{24}$ respectively. Thus
\[
   q_0/q_i<.102,\qquad q_0/q_j<.172,\qquad
    p_j\le\tfrac12+\tfrac12\sqrt{(2-\sqrt6(1-2z))/6}.
\]
The last bound is \eqref{eq:p4joint}.
If $L_i\ge7$, then
\[
 x\alpha_j \ \ge\ L_i-q_0\alpha_i-(1-x)
                > 7-.102-.172 ,
\]
so $\alpha_j>7.39$. Hence $p_j>7.39z/1.172$,
contradicting the displayed bound. To see the numerical
comparison, on $z\le.1$ the upper bound is below $.542$
and the lower above $.578$. On $.1\le z\le.172$ the
upper bound is below $.629$ and the lower above $.630$.
Thus $L_i=5$.

By the same estimate $\alpha_j>5.19$.
Equation~\eqref{eq:p4five} gives $s\le x/\alpha_j<.176$.
By the second bound in \eqref{eq:p4joint},
\[
  \tfrac14 d_1(1-2s)^2\le2-\tfrac12\sqrt{d_1}(2x-1).
\]
Since $x>2\sqrt2-2$, this gives $s>.231$ if
$d_1=12$. Hence $d_1=8$, giving $s>.134$.
Now $d_i=12$ gives $u_i(G)\ge7+\sqrt{48}$ by odd
half-trace, so $q_0/q_j<.072$. Thus
$p_j>5.19 z/1.072>.443$ and $p_i<.423$.
Also $v_i\le1$ and $v_j>1$ whence
$\alpha_i/\alpha_j=v_j/v_i\ge5+\sqrt{24}$.
It follows that $q_i<.009$.
Refine the estimate of $L_i$ using \eqref{eq:p4five}:
\[
 x\alpha_j>5-.102\cdot .423-.172/5.19>4.92,
 \qquad s\le x^2/4.92 .
\]
It follows that $p_j>5.41 z/1.072>5.04z$.
This forces $z<.113$ by the same upper bound on $p_j$:
at $.113$ that bound is below $.566$ and its derivative
is less than two thereafter. Thus $x>1-.113-.009=.878$.
Finally, at eight \eqref{eq:p4joint} gives
\[
 s\ge \frac12\left(1-\sqrt{1-(2x-1)/\sqrt2}\right)
                       >x^2/4.92\qquad (.878\le x\le.909).
\]
The last inequality holds at $.878$ and the derivative
of the middle expression exceeds $1/2$ throughout.
This contradiction proves descent.
\end{proof}

\subsection{The positive indicator}
\begin{proposition}\label{prop:p4positive}
In the biquadratic case, if the second indicator of the
involution is positive, the ring is $R_{\rm mat}$.
\end{proposition}
\begin{proof}
Use Theorem~\ref{thm:p4descent}. In the positive
conjugate put
\[
        y=(1+\sum e_i d_{X_i})/F
\]
as in Lemma~\ref{lem:psigns}, with at most two nonzero
second indicators $e_i$. We have $\Tr_K y=1$ by the
unit coefficient. On the four induction labels the
entries of $2S+ST^2S$ from the vacuum are the conjugates
of $p+y$. Thus Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} give
\begin{equation}\label{eq:p4plus}
 2-8/F-4\sqrt{2/F}\le \sum_i h(d_i),\qquad
 h(d)=\begin{cases}3/\sqrt d& d\equiv1\bmod8,\\
                    2/\sqrt d&\text{otherwise}.\end{cases}
\end{equation}
Indeed use inversion at the vacuum and the upper bound
on $\sum e_i d_{X_i}$. We also have
\[
     |\delta_i(p)|\le2/\sqrt{d_i},\qquad
     F=1+u_1u_2+u_2u_3+u_3u_1>3.77\sum_{i<j} A_i A_j,
\]
by projection, $\Tr_K p=1$, and $u_i\ge(1+\sqrt8/3)A_i$.

Here are details bounding the short list of fields.
At $8,12,24$ the sum in \eqref{eq:p4plus} is below
$1.693$, forcing $F<400$. The odd half-traces in
these three fields start at $3,7,5$ with next values
$17,97,49$, by the norm-one Pell equations. This forces
the first value in each. Substitution in $F$ gives
$D_*/2$ and Theorem~\ref{thm:q24} finishes this case.

Otherwise $F>700$. Indeed any two of $3,5,7$ would
give the previous field. With $3,9$ one needs the
third discriminant forty with half-trace at least
nineteen. In the other cases compare the ordered triple
of odd half-traces with $(3,11,13)$ or $(5,9,11)$.
They are distinct since $A_i^2-1$ determines the
quadratic field.

Without discriminant five the sum of $h$ is below
$1.75$. To check this, with eight the others are
$b,8b$ for odd $b\ge13$ or $4l,8l$ for odd $l\ge7$.
With seventeen and no eight they are $b,17b$ with
$b\ge12$. In the other cases each term is at most
$2/\sqrt{12}$. With five the others are $b,5b$,
and $b=12$ or $b\ge21$ again gives a sum below $1.75$
(use $21,24$ separately and $b\ge28$ thereafter).
For $b=13,17$ the sum is below $1.85$, impossible
since $F>1600$. Indeed $A_5\ge9$, the half-trace
at thirteen or seventeen is at least $33$, and the
last half-trace is at least eleven. Here subscripts
denote discriminants. The small half-trace checks just
use the square classes of $A^2-1$ for odd $A$.

Finally at $5,8,40$ the sum is below $1.918$, so
$F<5100$. The odd half-traces in these fields begin
\[
          (9,161),\quad(3,17,99),\quad(19,721).
\]
Only $A_5=9,A_{40}=19,A_8=3,17$ can occur.
But \eqref{eq:p4Fourier} at forty gives $\lambda>12$
whereas \eqref{eq:p4integer} gives
$\lambda+1/\lambda<10$ even for $A_8=17$.
\end{proof}
\section{The cyclic quartic field at the free involution}
\label{sec:paulicyclic}

Keep $F,G,p,q$ and the normalization of
Lemma~\ref{lem:fouralpha}. Suppose the quartic field
is cyclic. Write its automorphisms additively as
$0,1,2,3$, taking $\sigma$ at $1$. Write $d$ for the
quadratic conductor and $b$ for the faithful conductor.
The two estimates of \eqref{eq:p4joint} apply with
the respective Fourier coefficients
\[
   2(p_0+p_2)-1,\qquad (p_0-p_2)+\sqrt{-1}(p_1-p_3)
\]
and similarly at $q$, with absolute values as before.

\subsection{Two local obstructions}
\begin{lemma}\label{lem:p4cycd}
The faithful conductor is either odd and at least fifteen,
or divisible by eight with $d\ge13$ and $b\ge104$.
\end{lemma}
\begin{proof}
Recall that $d$ is the conductor of the square of an
even quartic Dirichlet character. Each odd prime in $d$
is one modulo four, with exponent one. The odd part
of $b$ is squarefree. At two the possible nontrivial
conductors are four and eight for a quadratic local
character, sixteen for a quartic one.

First suppose the local order is four. The character
determinant changes sign at the generator, so its
square $N_K(F)$ has square class $d$ and has odd
valuation at two. Over the unramified base the local
field is one of the two cyclic quartic subfields at
sixteen. It has a uniformizer $t$ with
$t^2=\pm(2+\sqrt2)$. Indeed use $\zeta_{16}+\zeta_{16}^{-1}$
or $\zeta_{16}^3-\zeta_{16}^{-3}$, up to conjugacy.
Take a generating automorphism of inertia. Its value on
$t$ divided by $t$ is $\pm(\sqrt2-1)$, differing from
one by valuation $1/2$ for $v(2)=1$. On any unit the
difference has valuation at least $3/4$ by expansion in
the uniformizer. But $F$ has odd uniformizer valuation.
This contradicts $F/\sigma F\equiv1\bmod2B_o$, using
a generator of inertia for $\sigma$.

Suppose next that $4\Vert b$. Over the unramified
base put $\pi=1+\sqrt{-1}$, so $\pi^2=2\pi-2$.
At a dimension row put $w_i=d_{X_i}$ and let $l_i$
be the row sum of $n$ modulo two. As two ramifies,
Lemma~\ref{lem:pauliperm} and the column sums give
$l=(1,1,0)^{\mathsf t}$ after ordering. Indeed the proof
of that lemma gives the unramified case if all row sums
are even. We have
\[
                 w_i=1+\pi l_i+2z_i
\]
with $z_i$ integral. To see this, reduce
$w_i^2=1+2\sum n_{ij}w_j$ first in residue, then
divide $w_i^2-1$ by two and reduce again. Substitution
modulo four now gives $nl=0\bmod2$.
It follows that, up to swapping $1,2$,
\[
 I+n\equiv
 \begin{pmatrix}1&0&1\\1&0&1\\1&1&1\end{pmatrix}\pmod2 .
\]
In fact the first two rows have even sum and odd
pairing with $l$, so are $101$ or $011$ and must
agree by orthogonality. Use the column sums for the
third row.

Write $t_i=\sum_j n_{ji}/2$. By \eqref{eq:pauli2}
\[
     t_i\equiv n_{ii}+n_{ij}n_{ik}
              +n_{ij}n_{jk}+n_{ik}n_{kj}\pmod2
                \quad(\{i,j,k\}=\{1,2,3\}).
\]
This gives $(1,0,0)$ in the displayed ordering. Hence
$F/4=1+\sum t_i w_i$ has valuation $1/2$. The inertia
involution changes $\pi$ by a difference of valuation
one and changes any unit by valuation at least one.
The ratio of $F$ to its conjugate therefore differs
from one by valuation $1/2$, again impossible.

It remains to exclude $8\Vert b$ with $d=5$. Put
\[
 P=F_0F_2,\qquad Q=F_1F_3,\qquad
 H=\sqrt{PQ},\qquad u=P/H.
\]
Then $H\in\sqrt5\,\Q$ by the character determinant and
$u$ is a quadratic unit of norm $-1$ by invariance of
the ideal of $F$. We have $u^2=P/Q\equiv1\bmod2$,
so $u\equiv1\bmod2$ in the quadratic field, unramified
at two. Thus $u=a+c\sqrt5$ with $a,c$ integers.
From $a^2+1=5c^2$ we get $c$ odd and $a\equiv2\bmod4$,
whence $v(u^2-1)=v(2au)=2$.
But writing $F/\sigma F=1+2x$, $x\in B_o$, gives
\[
          u^2=(1+2x)(1+2\sigma^2 x).
\]
Over the unramified base the local quadratic extension
has uniformizer $\sqrt{\pm2}$, so
$v(x-\sigma^2 x)\ge3/2$ by expansion. Also $x$ reduces
to the prime field since all three entries reduce to one.
The right hand side differs from one by valuation
strictly greater than two, a contradiction.

The least odd conductor of an even quartic character
is fifteen, since the quartic characters at five and
thirteen alone are odd. With dyadic part eight the
remaining odd part is a multiple of $d$, at least
thirteen, completing the proof.
\end{proof}

\begin{proposition}\label{prop:p4cycdesc}
There is a positive spherical conjugate in the cyclic case.
\end{proposition}
\begin{proof}
Assume otherwise. As in Theorem~\ref{thm:p4descent},
$\alpha=G/F$ has at least two values below one.
If only one is above one, say at $i$, put
$z=\sigma^i(\alpha)$. Then $\Tr_K(qz)<2$ by
$q_0\alpha_i\le q_i\alpha_i<1$, so this trace is
one by Lemma~\ref{lem:fouralpha}. But
\[
       \Tr_K(q\alpha(z-1))
        =\Tr_K(q(\alpha-\alpha_0)(z-1))<0,
\]
contrary to the same lemma. Thus two are below and
two above one.

Write $x,s$ for the sums of $q,p$ respectively on the
small pair. We claim $x>2\sqrt2-2$. For any translate
$z$ switching the two sets,
$\Tr_K(q(z-1))\ge4$ since
$\Tr_K(q(\alpha-1)(z-1))$ is strictly negative and
divisible by four. If the small positions are $0,2$,
both shifts by a generator exchange the sets. We get
exactly \eqref{eq:p4cross} after calling $2$ the other
small position and $1,3$ the two large ones. Thus the
argument of \eqref{eq:p4LP} applies.

Otherwise take the small positions to be $0,1$ and
put $c=\alpha_2-1$, $e=\alpha_3-1$. Necessarily $c>e$.
Indeed if the four values are increasing then
\[
 \Tr_K(q(\sigma^{-1}\alpha-\alpha))
        =\sum_{j=1}^3 (q_0-q_j)(\alpha_j-\alpha_{j-1})<0.
\]
At least one inequality $q_0<q_j$ is strict, since
$G$ cannot be rational by the discriminant.
Use the shift by two to obtain
$q_0c+q_1e>4$, while $q_2c+q_3e=x-s$. Thus $x>4/5$
as before, using $q_0 c\le q_2 c<x$ and
$(1-x)e\le x-s$. Since $q_2/(1-x)\ge q_0/x$,
the estimate in \eqref{eq:p4LP} follows.

In either case the faithful coefficient of $q$ has
modulus at least $2x-1>.6568$. Indeed for opposite
small positions use $q_2-q_0=x-2q_0$, and for adjacent
positions use $q_1-q_3=2x-1+q_2-q_0$.
But the upper bound $2(b,2)/\sqrt b$ is at most
$2/\sqrt{15}$ by Lemma~\ref{lem:p4cycd}.
\end{proof}

\subsection{A lower bound at conductor fifteen}
\begin{lemma}\label{lem:p4cycsize}
In the cyclic case $F>640$, and $F>3000$ for $b=15$.
\end{lemma}
\begin{proof}
Work after descent, so the quadratic and faithful
Fourier moduli are bounded by $2/\sqrt d,2/\sqrt b$.
Use $P,Q,H$ as above. By the character determinant
$N_K(F)=d b^2$ times a square. Also $4\mid F$. Thus
$N_K(F)\ge288000$. For odd $b$ use the factor $256$.
For even $b$ use $d\ge13$, $b\ge104$ and the factor
four.
Since $p_0$ is minimal and one of the other
weights is at least a quarter,
\[
 p_0\le(4/N_K(F))^{1/3}<.0241,\qquad
 p_2\ge(1-2/\sqrt5)/2-p_0>.0286 .
\]
Use $s=p_0+p_2$. The faithful bound gives
\[
       4p_1p_3\ge(1-s)^2+(s-2p_0)^2-4/b
                       \ge 1/2-2p_0-4/b .
\]
Thus $F=N_K(F)p_1p_2p_3>375$, improving
$p_0<.0027$ and $p_2>.05$. Substitution gives $F>640$.

At fifteen a second substitution gives $p_2>.051$,
$p_1p_3>.057$. This suffices if $N_K(F)$ is at least
four times the minimum. Otherwise $H=240\sqrt5$.
As in Lemma~\ref{lem:p4cycd}, $u=P/H$ is $a+c\sqrt5$
with $a^2+1=5c^2$, and $u>1$ since $P>640$, $Q<18$.
The solutions start at $2+\sqrt5,38+17\sqrt5,
682+305\sqrt5$ by the Pell equation.
The first gives $Q>18$. From the third on,
$F=P s-1/p_2>3000$ since $s>.052$.
For the second we have $P>40700$, $4/Q<.567$,
and $(1-s)^2\le4/Q+4/15$ gives $s>.086$.
This again gives $F>3000$.
\end{proof}

\begin{proposition}\label{prop:p4cycp}
In the cyclic case the involution cannot have positive
second indicator.
\end{proposition}
\begin{proof}
Use the positive structure of Proposition~\ref{prop:p4cycdesc}.
For $b\ne15$ apply the inversion argument of
\eqref{eq:p4plus}. The sum of the three compression bounds
is below $1.70$. For $b=17$ the values at two are
$1,-1,-1$, giving $7/\sqrt{17}$. Otherwise $b\ge35$
since no intermediate conductor admits an even quartic
character. At $d=5$ the faithful characters have values
$\pm i$ at two for odd $b$, so the sum is at most
$2/\sqrt5+2\sqrt5/\sqrt{35}$. At $d\ge13$ use
$3/\sqrt{17}+6/\sqrt{39}$ if $d\ge17$, and
$2/\sqrt{13}+6/\sqrt{39}$ for $d=13$.
Here $b\ge39$ if $d\ne5$ and $b\ne17$.
In each case the bound contradicts $F>640$.

At fifteen use $\tfrac35 S+ST^2S$ instead.
The constant Fourier coefficient is $1.3$ and
the other three in absolute value sum to at most
\[
        1.3/\sqrt5+2\sqrt{1+.6^2}/\sqrt{15}
                       <1.184
\]
by Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. But $4(1.3/F+\sqrt{2/F})<.106$
by Lemma~\ref{lem:p4cycsize}. Inversion at the vacuum
is impossible.
\end{proof}
\subsection{The additional quotient with nonreal characters}
Assume that the second indicator of the involution
is negative. Work in the positive conjugate supplied
by Theorem~\ref{thm:p4descent} or
Proposition~\ref{prop:p4cycdesc}. Write $A_\sigma$
for the four vacuum labels, $w_j=d_{X_j}$, $p=1/F$
and $V=ST^2S$.

\begin{lemma}\label{lem:pskewquartic}
In the situation of Lemma~\ref{lem:pskew} in
degree four, $K$ is biquadratic and contains
$\sqrt2$. We have $n_*=1$, $H_Y=8\pm4\sqrt2$
twice each and
\[
  F/H_Y\in 1+2B_o,\qquad
       x_Y F/H_Y\in w_3+2B_o,\qquad
       \sqrt2\in1+w_3+2(B_o)_2 .
\]
The first two columns of $n$ are even. Modulo
two its last row is $(0,0,1)$ and its last
column has weight two.
Writing $e_1,e_2$ for the common indicators on
the two self-dual pairs and
$y=(e_1w_1+e_2w_2)/F$, we have
\[
               |\delta_8(p)|=1/\sqrt2,\qquad
                              \widehat y_8=0 .
\]
\end{lemma}
\begin{proof}
Each $Y$ forgets to one copy of $g$, no unit
and equal coefficients on every nonunit pair by
centrality. This gives the first congruence.
Insert $Y$ in the original center. The normalized
second rotation traces on $1,g$ vanish, and on
each other pair they are equal integers $b_j$ by
centrality on the matrix block. Moreover $b_j$
has the parity of the Hom pairing of $X_j^2$
with the restriction of $Y$. This parity is odd
only at $j=3$, and is odd there, since the nonline
terms of $X_j^2$ occur in pairs and only $X_3^2$
contains $g$. Thus
\[
    r_Y=\sqrt\theta\,V_{1Y}=p\sum_j b_j w_j,\qquad
         \sqrt\theta\,V_{A_\sigma,Y}=\sigma(r_Y).
\]
This proves the second congruence by
Lemma~\ref{lem:pskew}. Also $\Tr_K r_Y=0$
by the quotient unit coefficient. In particular
$n_*\ne0$, since otherwise $r_Y=\pm1/4$.

Let $d$ be the discriminant of
$\Q(\sqrt{n_*^2+1})\subset K$ and $\chi$ the
corresponding quadratic character. Use the vector
$v=\frac12\sum_\sigma\chi(\sigma)A_\sigma$ and
let $P_\theta$ project to twist $\theta$.
The four single labels alone give
\[
  \frac{n_*^2}{4(n_*^2+1)}
     \le \|P_\theta Sv\|^2\le
       \begin{cases}1/(2d)&d\text{ odd},\\
                      1/d&8\mid d .
       \end{cases}
\]
Indeed $S_{A_\sigma,Y}=\sigma(1/(2H_Y))$.
These two conductor cases exhaust the possibilities
since $n_*^2+1$ is one modulo four for even $n_*$
and two modulo eight otherwise. For odd $d$,
projection to trivial odd twist costs at most $1/d$
in squared norm by Lemma~\ref{li:projection} applied
on the odd factors. The shares at $i,-i$ are
equal since the lower unipotent coefficient at
an odd dyadic parameter is independent of that
parameter by Bruhat and the trivial dyadic character.
For $8\mid d$ use the same lower unipotent average
with weight $\theta^{-a}$ at parameter $a$.
The terms with $8\nmid a$ cancel by the diagonal
unit five at two and one at the odd primes. Indeed
for the lower unipotent $L(a)$ the identity
$U(b)L(a)=L(a/u)D(u)U(b/u)$ with $u=1+ab$
shows that its coefficient changes sign under
$a\mapsto a/u$, by taking $u$ equal to this unit.
Here $U$ is upper unipotent and
$D(u)=\operatorname{diag}(u,u^{-1})$. This choice
is possible when $8\nmid a$, and it preserves the
weight. The odd factors again give the inverse odd
conductor.

It follows that $d=8$, $n_*=1$ with equality
throughout. In particular $K$ is biquadratic
by Lemma~\ref{lem:p4cycd}. The dyadic congruence
for $\sqrt2$ follows by dividing the first two,
since $x_Y=1\pm\sqrt2$. Squaring it modulo four
gives the last row of $n$, and the assertion on the
last column follows by Lemma~\ref{lem:pauliperm}.

For completeness we derive the two Fourier
conclusions from equality. Every lower unipotent
of parameter divisible by eight fixes $v$ by
equality in the average. Thus the odd factors
fix $v$, and at two it is on level dividing
eight by triangular factorization. In particular
$T^2 Vv=-Vv$, since
$V^{-1}T^2 V$ is upper triangular modulo eight
with diagonal entries five. The coefficient
$(v,Vv)=\widehat y_8$ vanishes.
The projection $P_\theta Sv$ is supported on
the four singles. At these positions its entries
are $\pm1/(4\sqrt2)$ and those of $Vv$ are
$\pm1/(2\sqrt{2\theta})$, with constant ratio
by the expressions for $1/H_Y$ and $r_Y$.
Therefore
\[
 \frac14=|(P_\theta Sv,Vv)|
    =\left|\frac18\sum_{a=0}^7
             \theta^{-a}\chi(1-2a)\right|\,|(v,Sv)|
    =\frac1{\sqrt2}|(v,Sv)|.
\]
Indeed $S^{-1}T^a ST^2S$ has lower left entry
$1-2a$, a unit at two, so upper translations
reduce the coefficient to the displayed one.
Finally $(v,Sv)=\delta_8(p)/2$.
\end{proof}

\begin{proposition}\label{prop:pskewimpossible}
In degree four, if the involution has negative
second indicator, all three pairs are exchanged
internally by duality.
\end{proposition}
\begin{proof}
Otherwise use Lemma~\ref{lem:pskewquartic}. Write
$K=\Q(\sqrt2,\sqrt m)$ with $m\ge3$ odd and
squarefree. Put $z=e_1 w_1+e_2 w_2$ and $y=pz$.
Index the nonidentity automorphisms by $i,j,k$,
fixing $\sqrt2,\sqrt m,\sqrt{2m}$ respectively.
At conductor $8m$ we have
\begin{equation}\label{eq:pskewbound}
     |\delta_k(p)|\le2/\sqrt{8m},\qquad
                     |\widehat y_{8m}|\le1/\sqrt m .
\end{equation}
Indeed on the unit Fourier vector of the four
vacuum labels the $S,V$ coefficients are respectively
$\delta_k(p)/2$ and $\widehat y_{8m}$ by the
induction and indicator formulas, translated by
Galois. The first bound is the ordinary compression
for $S$. For the second, compress at the odd primes
alone. There the lower left entry of $ST^2S$ is
a unit, so the upper invariant compression is that
of $S$ up to a diagonal character. This gives the
factor $1/\sqrt m$ by Lemma~\ref{li:projection}.

We have $p_0<.004$. In fact by Lemma~\ref{lem:p4units}
the three $A_i$ are distinct odd integers greater than
one, since the square classes of $A_i^2-1$ are distinct.
Thus $F=1+\sum_{i<j}u_i u_j>3.77(15+21+35)>267$.
Now $.29<p_k<.705$ by \eqref{eq:pskewbound}.
Consequently $\delta_i(p)=-1/\sqrt2$, since the
other sign would give $p_j+p_k<.147$. In particular
\[
 p_0+p_i=(1-1/\sqrt2)/2,\qquad
 p_j+p_k=(1+1/\sqrt2)/2,\qquad p_jp_k>.09 .
\]
The last estimate follows by taking the two
endpoints for $p_k$.

Let $\tau=i$ and put $x=1+\sqrt2$. For the
unit coefficient $L(a)=\Tr_K(pa)$ we have
$L(x)=0$ and $L(x^2)=1$. Also $\tau y=-y$
since both $\Tr_K y$ and $\widehat y_8$ vanish.
This relates the two pairs of conjugate values
without determining the signs $e_1,e_2$. In fact
\[
 R=F/\tau F,\qquad
       C=-z\,\tau(z)/2=z^2/(2R)\in B_o\cap\Q(\sqrt2).
\]
Here $R$ is a unit of $B_o$ by the translated
vacuum, and $z^2\in2B_o$ by Lemma~\ref{lem:paulisum}.
The element $C$ is totally positive and
\[
 L(C)=\tfrac12\Tr_K\big((\tau p)^{-1} y^2\big)
      =\tfrac12\Tr_K(z^2/F)=1 .
\]
Since the integers of $\Q(\sqrt2)$ are $\Z[x]$,
we obtain $C=1+b x$ with $b\in\{0,1,2\}$ by positivity.
If $b=1$ or $2$ then $x\in B_o[1/2]$. Its three
nonunit coordinates have sum of squares one.
Clearing powers of two and reducing modulo four
shows they are integral. Thus $x$ is a basis
element by positivity of its dimension. Its relation
$x^2=1+2x$ gives a proper subcategory with a
nonintegral simple, contrary to
Proposition~\ref{prop:shortbase} and
Theorem~\ref{thm:fibmatrix}.

Hence $C=1$ and $y^2=2p\,\tau p$. As $\tau y=-y$,
\[
 |\widehat y_{8m}|
   \ge 2\big(\sqrt{2p_jp_k}-\sqrt{2p_0p_i}\big)
   >2\big(\sqrt{.18}-\sqrt{.0012}\big)>.77 .
\]
This contradicts \eqref{eq:pskewbound} since
$m\ge3$.
\end{proof}

\subsection{The negative indicator at odd conductor}
We continue in degree four with a negative indicator
in the positive conjugate. By
Proposition~\ref{prop:pskewimpossible} the three
nonunit pairs are exchanged by duality.
Use $A_i$ for the four scalar induction labels. By the
matrix block and the indicator of $g$ the indicator class
is $1-g$, so the $A,A$ entries of $V=ST^2S$ vanish.
For any nonconstant character $\eta$ of odd conductor $d$
we therefore have
\begin{equation}\label{eq:p4odd}
        a_\eta=\tfrac12\sqrt d\,|\widehat p_\eta|\le3/4
\end{equation}
by \cite[Lemma~7.6]{R7}, or directly by the bound for
$4S-\overline{\eta(2)} V$ in Lemma~\ref{li:shell}.

Use the four single labels $B$ in induction of $g$,
as in Lemma~\ref{lem:paulirel} but in the category
itself. They have a common twist $\pm i$ and
$S_{1B}=1/(2H_B)$. There is also the double label
at the opposite twist. Write $h_B=1/H_B$.
Thus $H_B\in K$, $\sum_B h_B=1$. For each $B$,
\begin{equation}\label{eq:p4HB}
     \Tr_K h_B=1,\qquad F h_B\in1+2B_o.
\end{equation}
Indeed the restriction of $B$ contains $g$ once, no
unit, and equal coefficients on each nonunit pair by
centrality. Evaluate in the quotient. Further,
\begin{equation}\label{eq:p4AB}
          a_\eta+\frac d8\sum_B|\widehat{h_B}_\eta|^2
                         \le1
                   \qquad(d\text{ odd}).
\end{equation}
For clarity, use the unit vector $v$ on the four
$A$-labels with Fourier phases. Its $S$-image has
coefficient of absolute value $a_\eta/\sqrt d$ on
the conjugate vector. That coefficient comes from
the level-two part at two. The projection of $v$
there has squared length at least $a_\eta$ by the
odd local bound. The remaining part can supply squared
norm at most $(1-a_\eta)/d$ at trivial odd twist.
At the two primitive fourth roots that mass has equal
shares by the dyadic calculation in
Theorem~\ref{thm:orbitfive}. Each $B$ at one of these
roots contributes $|\widehat{h_B}_\eta|^2/16$, proving
\eqref{eq:p4AB}.

\begin{lemma}\label{lem:p4rationalB}
For an odd-conductor field $K$ none of the four $H_B$
is rational.
\end{lemma}
\begin{proof}
Otherwise $H_B=4$ by \eqref{eq:p4HB}. The column
$Se_B$ is supported on dyadic twists. Indeed in the
center of the relative center the corresponding induction
label has codegree $4H_B$ in the relative category.
Apply Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.
The modular representation here comes from the product
of the old center and the reverse of the pointed double
as in Lemma~\ref{lem:relativeCodegrees}, with second
factor having only dyadic twists. Thus $e_B$ is fixed
by all odd local factors, by the upper and lower
unipotents. So is $Ve_B$. The odd diagonals permute the
$A_i$ transitively since $K$ has odd conductor. The
four entries of $Ve_B$ there must agree.

On the other hand, multiply the inserted second
indicator class $\nu_2^B$ by a square root of $\theta_B$.
Its coefficients at $1,g$ vanish and the two coefficients
on each other pair agree by centrality. The common
coefficient $c_j$ on pair $j$ is an odd integer.
Indeed the normalized rotation is an involution and
$[X_j^2:FB]$ is odd, since $X_j^2$ contains $g$ once
and its other terms are paired, as are those of $FB$.
Here the bracket denotes the Hom pairing and $FB$
denotes forgetting. By the insertion formula the four
entries just considered, with the same normalizing root,
are the conjugates of
\[
                     \frac{\sum_j c_j d_{X_j}}F .
\]
Their sum is zero by the unit coefficient, and the
numerator is nonzero by linear independence of the
dimension basis. This contradicts equality.
\end{proof}

\begin{theorem}\label{thm:p4odd}
In degree four in Section~\ref{sec:pauli}, the negative
indicator requires a biquadratic field of even conductor.
In particular the cyclic field is impossible for either
sign.
\end{theorem}
\begin{proof}
First suppose the conductor is odd. If some $H_B$
has degree two, then $H_B=2(1+w)$ for a totally positive
quadratic unit $w$ by its reciprocal trace and the
$d$-number property in the relative category.
Also $w\equiv1\bmod2$ since $F$ is divisible by four
and $F/H_B$ is a unit at two by \eqref{eq:p4HB}.
The projection \eqref{eq:p4AB} at its discriminant $d$
counts at least two copies with
\[
   |\widehat{h_B}_\eta|^2
        =\left(\frac{w-1}{w+1}\right)^2
        =\frac{w+w^{-1}-2}{w+w^{-1}+2}.
\]
The trace of $w$ is two modulo four by its congruence,
so this squared modulus is at least $1/2$, impossible
at $d\ge13$. At five the first trace is eighteen
by $a^2-5c^2=1$, giving squared modulus at least $4/5$.
This uses up the whole bound. Since no $H_B$ is rational,
a second quadratic pair is then impossible, and a quartic
orbit does not fit.

Thus $H_B$ form a single orbit, and we put $h=1/H$
where $H$ is the largest of them. For every nonconstant
mode set $b_\eta=\sqrt d\,|\widehat h_\eta|/2$.
Equation~\eqref{eq:p4AB} gives
\[
 a_\eta+2b_\eta^2\le1,\qquad a_\eta+2b_\eta\le3/2 .
\]
The conductor sum $R=\sum_{\eta\ne1}1/\sqrt{d_\eta}$
is less than $.964$, using $5,15,15$ cyclically and
$5,13,65$ if five occurs in the biquadratic case.
Otherwise all three conductors are at least thirteen.

Both $N_K(F)$ and $N_K(H)$ are at least $256\cdot1125$.
In each case use the character determinant, since the
four distinct codegrees imply a quartic character field
equal to $K$. In the relative algebra the basis for the
quotient trace is orthonormal, so the same determinant
argument applies there. The discriminant is odd and at
least $1125$, and both lengths are divisible by four
by \eqref{eq:p4HB}. This gives $1/F,1/H<.044$.
Every pair of entries in either reciprocal tuple has
sum greater than $.164$, by \eqref{eq:p4odd} and
$b_\eta\le1/\sqrt2$. For adjacent cyclic positions use
$\sqrt2$ times the faithful modulus to bound the
difference of the two pair sums. Thus each nonprincipal
entry exceeds $.12$. By norms, $F,H>490$.
But Fourier inversion for $p+2h$ yields
\[
                  3-4/F-8/H\le3R,
\]
a contradiction.

For an even conductor in the cyclic case,
Lemma~\ref{lem:p4cycd} and \eqref{eq:p4odd} at the
quadratic character give
\[
         1-4/F\le1.5/\sqrt{13}+4/\sqrt{104},
\]
contradicting Lemma~\ref{lem:p4cycsize}.
Use Proposition~\ref{prop:p4cycp} for the other sign.
\end{proof}

\section{A gap for three dual pairs}\label{sec:paulifields}
We keep the hypotheses of Section~\ref{sec:pauli}.
The remaining possibility has indicator $-1$ on the
involution. Here the equations for the relative norms
give a gap independent of any prior bound on the tensor.

\begin{theorem}\label{thm:paulifields}
In the noncommutative ungraded case with precisely two
lines and irrational $D$, one has $H_4$,
$R_{\rm mat}$, $R_{\rm quat}$, or the following
necessary conditions. The nonidentity line is central
and free and has second indicator $-1$ in a positive
spherical conjugate. The six nonlines form three dual
pairs. We have
\[
 K=\Q(\sqrt{2a},\sqrt{2b}),\qquad
 \begin{array}{c|l}
 a&b\\\hline
 1&3,5,7,11,13,15,17,19,21,23,29,31,33,37,41,53\\
 3&7,15\\
 5&15\\
 7&35
 \end{array}
\]
and, in the notation of Lemma~\ref{lem:p4units} for $J=F$,
\[
     \lambda>2^{64},\qquad D>50\cdot 2^{128},\qquad
               \mu>2^{63} .
\]
The theorem does not assert existence in this last range.
\end{theorem}

\subsection{The quadratic discriminants}
By the preceding sections we need only treat a biquadratic
field of even conductor in the positive conjugate, with
all three pairs exchanged. The proof for $4\Vert b$ in
Lemma~\ref{lem:p4cycd} uses only the local extension
over the unramified base, and applies here too. Thus
some conductor is divisible by eight. There are two
such quadratic characters. Write their discriminants
as $8a,8b$ with $a<b$ odd squarefree, and the third as
$d(m)$ where
\[
 m=ab/(a,b)^2,\qquad
 d(s)=\begin{cases}s&s\equiv1\bmod4,\\4s&\text{otherwise}.\end{cases}
\]
By positivity and \eqref{eq:p4odd},
\begin{equation}\label{eq:p4short}
  1-4/F\le\sum_i B(d_i),\qquad
  B(d)=\begin{cases}3/(2\sqrt d)&d\text{ odd},\\
                     2/\sqrt d&d\text{ even}.\end{cases}
\end{equation}
Indeed $|\delta_i(p)|\le B(d_i)$. The three half-traces
$A_i$ are distinct odd integers greater than one, so
$F>3.77(15+21+35)>267$ as in
Proposition~\ref{prop:p4positive}. The sum must exceed $.984$.

It suffices to take $a\le7$ and $b\le63$.
For $a=1$ use $1/\sqrt2+1/\sqrt{2b}+3/(2\sqrt b)$.
For $a>1$ coprime to $b$ use
$1/\sqrt{2a}+1/\sqrt{2b}+3/(2\sqrt{ab})$.
If $(a,b)>1$ and $a\nmid b$, then $a\ge15,b\ge21$
and $m\ge15$, impossible. In the remaining case
$b=am$ with $a>1$. For $m\ge7$ compare with $a=3$.
For $m=3,5$ use the actual third discriminant and
compare with $a=11$. This proves the bounds since
nine is not squarefree. The resulting list consists of
the table of the theorem together with
$(1,35),(1,57),(1,61),(7,21)$.

\subsection{Intersecting three Pell sequences}
Set $H=2^{64}$. We first suppose $\lambda\le H$.
For $s=2a,2b,m$ the corresponding $A$ satisfies
\begin{equation}\label{eq:p4slot}
 A^2-s c^2=1,\quad A>1\ \text{odd},\qquad
    |\lambda-A|\le B(d(s))\sqrt{A^2-1}.
\end{equation}
This follows from \eqref{eq:p4Fourier}.
For the three entries $(A,B,C)$ in that order put
\[
         L=1+AB+AC+BC,\qquad N=2(ABC+A+B+C).
\]
By \eqref{eq:p4integer} we have $N/L=\lambda+1/\lambda$
and $\lambda>1$ by \eqref{eq:p4prod}. Thus on division
$N=tL+r$ one must have $t=\lambda$ and $tr=L$.

The calculation in \rankfile{checks/pell.py}{\texttt{checks/pell.py}} gives
\[
\begin{array}{cc|rrr|r}
a&b&A&B&C&\lambda\\\hline
1&3&3&5&7&3\\
1&3&17&5&7&5\\
1&3&99&49&97&49\\
1&5&19601&27379&51841&18721\\
1&11&577&197&199&169\\
1&17&99&35&33&29
\end{array}
\]
Here is why the \rankfile{checks/pell.py}{computation} is exhaustive in the stated
range. Start with the fundamental positive norm-one
solution in integers. Square it if its rational part
is even. The rational parts of all powers of this
result account for every odd $A$, by the Pell unit
theorem and the recurrence $A_{j+1}=2A_1A_j-A_{j-1}$.
Round $B(d)$ up to
$b_d=(1+\lfloor 10^6 B(d)\rfloor)/10^6$ using integer
square roots. Keep the successive closed intervals
$[(1-b_d)A,(1+b_d)A]$ up to the first left endpoint
exceeding $H$. For each interval of the first list
retain every interval meeting it from each of the
other lists, then intersect the latter two.
Both endpoints of each list increase, even when
successive intervals overlap. This gives $81$ triples
in the $24$ fields. Apply the division test and then
\eqref{eq:p4slot} by squaring.

At $\lambda=49$, \eqref{eq:p4L} gives $M=1568$, not
a multiple of the square root $48$ of the field
discriminant. At three the dimension is $D_*$ and
Theorem~\ref{thm:q24} applies.

\subsection{A quadratic vector}
For $5,29,169$ we have $\delta_8(p)=-1/\sqrt2$,
using the discriminant as subscript. In the rational
quotient $K$ put $x=1+\sqrt2$. With
$\tau(z)=\Tr_K(pz)$ we have $\tau(x)=0$, $\tau(x^2)=1$.
If $x$ belongs to the order $B_o$, it is a basis element
by orthonormality and positivity of its dimension.
Since $x^2=1+2x$, its two lifts together with the lines
give a proper subcategory with a nonintegral simple,
impossible here. In fact this argument works as soon as
$x\in B_o[1/2]$. A dyadic rational vector of length one
in three coordinates is integral, by reducing the sum
of three squares modulo four. At $5,29$ the indices
$M/\sqrt{d_1d_2d_3}$ are $4,8$ respectively,
so this settles both.

\subsection{The two larger values and the third rotation}
Let $w_i$ be the dimensions of the three nonunit pairs
and let $c_i$ be the real part of the sum of the
third indicators in pair $i$. We have $c_i\le 2n_{ii}$
by the dimensions of the rotation spaces, since a
repeated entry has equal coefficients on both lifts. Put
\[
 y=p(1+\sum c_i w_i),\qquad \Tr_K y=1,\qquad
 c_i=\Tr_K(yw_i).
\]
The $c_i$ are rational since each rotation of order
dividing three has half-integral real trace. The four
scalar characters are real, so the indicator formula
\cite[(2.5)]{R7} gives the vacuum entries of $S$ and
$(ST^3S+ST^{-3}S)/2$ at their labels in the full center
as the conjugates of $p/2$ and $y/2$, respectively.
In both cases all three quadratic
conductors are prime to three. Thus $|\widehat y_d|
\le2/\sqrt d$ and $|y_\sigma|<1$ by Fourier inversion.
At $\lambda=169$ we have
$\widehat p_8=-1/\sqrt2$ and at $18721$ we have
$\widehat p_{40}=-1/\sqrt{10}$, by \eqref{eq:p4Fourier}.
In each case saturation forces
$\widehat y_d=(\frac d3)\widehat p_d$ on that mode.
Indeed the local factor at three must be invariant
and the other factors give the character at three by
Bruhat, as in \cite[Lemma~7.5]{R7}. Consequently
\[
 \begin{array}{ll}
 169:& 4y_0\ge1+1/\sqrt2-2/\sqrt{44}-2/\sqrt{88}>1.19,\\[2pt]
 18721:&4y_0\ge1-1/\sqrt{10}-2/\sqrt8+26/(21\sqrt5)>.52 .
 \end{array}
\]
In the latter case use also $\widehat p_5=-2\sqrt5/7$.
The bound of \cite[Lemma~7.5]{R7} at five gives
$|(11/3)\widehat p_5+\widehat y_5|\le4/\sqrt5$
since $ST^2S$ vanishes on the scalar block.
For every nonidentity $\sigma$ one has
$p_\sigma=(1+\delta_\sigma(p))/2-p_0>1/9$
by \eqref{eq:p4short} and its individual bounds.
Hence $|\sigma(w_i)|<3$ and
\begin{equation}\label{eq:p4ycontradiction}
              y_0 w_i-9 < c_i\le 2n_{ii}.
\end{equation}

For completeness we explain how little of the based
ring has to be recovered. The three integral vectors
$Y_i=(F/F_i-1)/2$ on the nonunit coordinates are
nonnegative by induction. Their Gram matrix $G$ is
given by
\[
 2G_{jk}=\lambda A_i-1,\qquad
 2G_{ii}=A_jA_k-1+\frac{\lambda-A_i}{A_i^2-1}
                         \sqrt{\prod_l(A_l^2-1)}
\]
for $\{i,j,k\}=\{1,2,3\}$. For the diagonal use
$1+4G_{ii}=\sum_\sigma p_{\sigma i}^2/p_\sigma$,
pairing the summands at $0,i$ and $j,k$.
The off-diagonal is in Lemma~\ref{lem:p4units}.

The check in \rankfile{checks/gram.py}{\texttt{checks/gram.py}} uses the two
unimodular row operations
\[
 \begin{pmatrix}-3&3&-2\\-3&4&-3\\-5&-27&29\end{pmatrix},
 \qquad
 \begin{pmatrix}51&-48&-44\\-3&10&-11\\182&-175&-150\end{pmatrix}.
\]
The new squared lengths are $(2,3,24)$ and $(41,44,296)$.
Take all signed triples of integers of the indicated
squared lengths, impose the three inner products, then
undo the row operation. Up to column permutations this
gives two and six nonnegative matrices $Y$, respectively.
All are invertible. Solve
$2Yw=(u_j u_k-1)_i$ in the radical basis. Discard
$1+\sqrt2$ as above and require every $w_i^2$ to have
unit entry one and other entries nonnegative even
integers. This leaves one and three choices, respectively.
In the first case some $w_i>50$ has $n_{ii}=0$.
In the second some $w_i>3000$ has $2n_{ii}<.06w_i$.
Both contradict \eqref{eq:p4ycontradiction}.

\subsection{Size of a remaining example}
We have $\lambda>H$. Put $P=\sum_{i<j}A_i A_j$.
Since $A_i>\lambda/2$, \eqref{eq:p4integer} gives
\[
 \lambda<2(1+12/\lambda^2)\frac{\prod A_i}{P}
     \le \frac{2(1+12/\lambda^2)}{3\sqrt3}\sqrt P .
\]
Thus $4P>27H^2$ since $\lambda\ge H+1$ and
$12/\lambda^2<1/H$.
Using $D=2F>7.54 P$ gives the stated size and excludes
the four extra fields by \eqref{eq:p4short}.
Finally the trace of the quotient Casimir, obtained by
summing the squared entries of the four multiplication
matrices, is
\[
 4(1+P)=10+4\sum_i n_{ii}^2+
             12\sum_{i\ne j}n_{ij}^2+6r^2
     \le 10+84\mu^2+6(2\mu-1)^2 ,
\]
where $r$ again denotes the odd mixed coefficient.
This proves the multiplicity bound and completes
Theorem~\ref{thm:paulifields}.%

\section{A free involution in a commutative ring}
\label{sec:freecubic}
Let $1,g$ be the two lines. Assume the Grothendieck
ring is commutative, $g$ acts freely, $D$ is irrational
and the universal grading is trivial. The quotient
by $g=1$ is a based ring of rank four on pairs,
with dimension $D/2$. We do not assume it is
categorifiable. Its codegrees and those of the order
at $g=-1$ are half the corresponding full codegrees,
using as trace the unit coefficient on a basis of
representatives. In particular $[K:\Q]\le4$.

\begin{theorem}\label{thm:freecubic}
The dimension field in this case cannot be cubic.
\end{theorem}

Suppose otherwise and put $c$ for the conductor
and $F=D/2$. The dimension character generates $K$,
since the positive algebra has dimension four.
The remaining row $\lambda$ of this algebra is
rational, of codegree $h$. The positive algebra
of the signed order also has just one row outside
the three signed dimension rows. Such an algebra
has a scalar row, so is commutative. The proof
of Lemma~\ref{lem:tridescent} applies, with just one
rational complementary codegree. We work henceforth
in the positive conjugate. In particular
$h\mid F$ by induction.

\paragraph{The four orders.}
Use $m=I(1),\ w=I(g)$, and let $M$ be the sum
of the three vacuum translates, including the unit.
With $A=M+\lambda$ and $B=m-A$, one has
\begin{equation}\label{eq:freeAB}
   Sw=A-B,\qquad SA=(m+w)/2,\qquad SB=(m-w)/2.
\end{equation}
Indeed the first equality is induction evaluated
at $g$. The sums $m,w$ are disjoint by freeness.
Write $\delta=\nu_2(g)=\pm1$. The twists of $w$
have square $\delta$ as in the proof of
\cite[Lemma~3.8]{R7}.

Take the relative center over $\langle g\rangle$
as in Section~\ref{sec:pauli}, now for the category
itself. Project its order onto the four characters
of the Klein group of lifts of $1,g$. Each projected
order has the same four representatives, and their
products agree modulo two. Two orders are those at
$g=\pm1$ above. The other two correspond to the
two twists of $w$, with codegrees $G$ such that
$4G$ is a relative codegree. In particular
$F/G$ is integral by induction in the relative
center. For a scalar row in any of the four orders
the corresponding label $R$ in $m$ or $w$ occurs
once, and
\[
                   S_{1,R}=1/(2G).
\]
In particular $G\in K$ by translation on the vacuum
orbit. Each order either has four scalar rows or
consists of one matrix block of size two. In the
latter case the three nonunit basis matrices are
traceless and their products with their adjoints
are the identity whenever each class is dual to
itself up to a line.

Call a list of four codegrees moving if it has a
nonrational member. It then has a cubic orbit $G$
and one rational codegree $j$ with
\[
     s_G=\Tr_K(1/G)=1-1/j,\qquad
     N_G=N_K(G)=jc^2 i_G^2 .
\]
All its characters are real since the four
codegrees distinguish the rows. Here $i_G$ is the
index of the image in $\mathcal O_K$, and the norm
formula is the determinant calculation of
\eqref{eq:pcub}. In particular $j\ge2$. Also
$j\mid G$, since $G$ is a $d$-number and the
valuation of the trace of $1/G$ is $-v_q(j)$ at
every prime $q\mid j$. We have
\begin{equation}\label{eq:freecubmass}
 P_G=s_G^2-3\Tr_K(G)/N_G>
              s_G^2/4-12/(s_G N_G),\qquad
                   \sum_G P_G\le4/c .
\end{equation}
The sum runs over the moving lists, including
$G=F$ with $j=h$. Use \eqref{eq:pcub} for the
strict bound and project a nonconstant vacuum
Fourier vector by Lemma~\ref{li:projection}, retaining
the disjoint labels of $m,w$ of twists dividing
four, as in \eqref{eq:paulibound}.

\paragraph{Odd codegree at two.}
Suppose $F$ is a dyadic unit. The three dimension
idempotents, and therefore also the complementary
one, are integral at two, so $h$ is odd. The
reduction is \'etale. Two cannot split in $K$.
Otherwise there are four mutually orthogonal
binary rows with first entry one and all lengths
one. On the other three columns a row has weight
zero or two, and zero is impossible by orthogonality.

Thus the reduced ring over $\F_2$ is
$\F_2\times\F_8$. All four orders therefore have
four scalar rows with odd codegrees, with Frobenius
fixing one row and cycling the other three. Indeed
the four orthogonal idempotents lift over the
unramified splitting ring, and the trace pairing
is perfect. No list is static. Otherwise the
reciprocal equation would give $1/j+3/b=1$ in
odd positive integers.

For $j\ge5$ we have $P_G>1/c$. For $j=5$ use
$5\mid i_G$ since $5\nmid c$ and $j\mid G$.
For $j\ge7$ substitute $N_G\ge jc^2$ in
\eqref{eq:freecubmass}. For $j=3$ put $z=G/3$,
$b=N_K(z),\ t=\Tr_K z$. As in the rank-four
cubic proof \cite[\S5.2]{R4}, we have $t-b<2$.
Equality $t=b+1$ gives a root one of
$X^3-tX^2+2bX-b$, so $P_G\ge1/9$.
At seven, three is inert. The following index
argument also applies to signed orders. Indeed
evaluation at the rational row induces a map
from the cubic order to $\F_3$, since the kernel
of the cubic projection maps onto $3\Z$. The
three cubic rows therefore agree with the rational
one modulo three. Then $9\mid i_G$, while the
sum of the squares of the differences of entries
gives $G+3\equiv0\bmod9$. This contradicts
$b=(7i_G/3)^2$.

Thus equality holds in the projection with $c=9$
and $j=3$ throughout. In the positive order the
rank-four cubic calculation of \cite[\S5.2]{R4} gives
$\mathcal P_7$. For clarity, $t=b=9i_F^2$ and
cyclicity implies that $4i_F^2-3$ is square, so
$i_F=1$. The trace of the sum of the squares of
the multiplication matrices then gives the
rank-four multiplication table in that proof.

Here each quotient coefficient is zero or one,
and the negative order has real characters. Its
nonzero coefficients thus differ just by signs.
Write $X,Y,Z$ for the representatives over labels
$6,4,2$. In the negative order choose their signs
so that the rational row has entries $1,-1,0$
and $X^2=1+Z$. Indeed reduction of the rational
character agrees with that of the positive order
by the unique Frobenius fixed point. Evaluating
$XZ,XY,Y^2,YZ,Z^2$ at this row successively gives
the positive signs on all nonzero triples other
than $ZZZ$. For example $XZ=X+Y$ and
$XY=Y+Z$ by symmetry. Associativity in $X^2 Z$
gives the last sign. The chosen representatives
are closed under multiplication in the full ring.
This gives a grading, impossible.

\paragraph{Even codegree at two.}
Suppose $v_2(F)=e>0$. All three dimension rows
reduce to the same character. To see this, evaluate
the restriction of a vacuum translate, which has
values $\sigma^i(F/\sigma F)$ on the three rows
and one on $\lambda$, for a generator $\sigma$.
A dimension row cannot be isolated, by the
nonintegral trace of its idempotent. If it meets
$\lambda$, two successive conjugates of $2^e/F$
have equal residues. The remaining two rows
either meet one another, or both meet $\lambda$.
In either case all three residues agree by the
successive ratios. If the three rows form a block
by themselves, the successive ratios are the same
cube root of unity, fixed by Frobenius and hence
one. Thus in every case $2^e\Tr_K(1/F)$ is odd,
so $v_2(h)=e$. Thus $\lambda$ cannot be isolated.

If two is inert, the three rows have identical
reduction by Frobenius and the nonisolation of
$\lambda$. In the split case work directly with
binary residues. Each row has one or three odd
entries outside the unit, and the nonunit binary
supports of different rows meet in an odd number
of points by orthogonality. In this split
case the entries lie in $\Z_2$. A single odd
nonunit entry gives valuation one for the length,
and three give valuation two since each odd
square is one modulo eight. As $v_2(h)=e$, the
four supports are identical also in this case.
In particular $i_F$ is divisible by four.
The determinant gives $v_2(i_F)=e$, so $e=2$
and all four entries of each row reduce to one.

Write the nonunit entries of the dimension row
as $1+2x_i$. The classes of the $x_i$ modulo
two span the unramified cubic algebra modulo
constants, since the dimension order has index
four. Their sum is constant in residue by
orthogonality to $\lambda$. Evaluating $X_i^2$
modulo four now shows that all its nonunit
coefficients are even. Indeed their sum is even
and their reductions annihilate the $x_i$
modulo constants, whose only relation is the
sum. The mixed triple is odd by
$\|X_i X_j\|^2=(X_i^2,X_j^2)$.
Lemma~\ref{lem:pauliperm} applies to this table.

From \eqref{eq:freecubmass} and $N_F\ge64c^2$
we get $c<29$, hence $c=7,9,13,19$. Two is
inert in each, so in the notation of that lemma
$I+n$ is a three-cycle modulo two. At least one
other list must move. In fact on all four orders
$X_i X_i^*$ has even nonunit coefficients, since
the products agree modulo two. A matrix projection
contributes zero on the nonunits. On a static
scalar list all four codegrees are even, since
the unique character modulo two takes value one
on every representative. A two would be unique,
hence rational as a row, and its four entries
would all be odd, impossible. Thus the four
codegrees are four by the mass. The sum of
squared norms of the four multiplication matrices
is sixteen. The unit slices and the six odd mixed
entries already account for sixteen, so here
also the nonunit coefficients in $X_i X_i^*$
are zero. Fourier inversion on the Klein group
would therefore give $4\mid2n_{ij}$ for every
entry of the positive list if all other lists
were static.

On any other moving list the four rows are
over $K$ with a rational singleton. Thus
$j\equiv4\bmod8$, $4\mid i_G$ as before. At
the label of codegree $G$ the entry of $S\lambda$
is $1/2-s_G/2=1/(2j)$ by \eqref{eq:freeAB}.
Multiplying by $2h$ gives an algebraic integer,
so $j\mid h$. Each moving list gives
$P_G>9/64-1/(4c^2)>.1355$, excluding $19$.

Suppose $h=4$. Then also $j=4$. The proof of
Lemma~\ref{lem:psquare} from the nonsplitting
assertion onward applies to $F,G$ without change.
Indeed at an odd prime the positive order is
a direct factor. Each additional list is an order
in the relative ring with $G\mid F$, and contains
the ratio $G/\sigma G$ in its cubic image by
using the vacuum translate in the relative
center. Thus $P_F,P_G\ge(3/8)(1-1/c)$,
contradicting \eqref{eq:freecubmass}.
We have proved $h\ge12$. At seven no moving
list can have $j=12$. The rational row would
have valuation one at three, requiring one
other local factor of residue degree one by
Proposition~\ref{li:conductor}, whereas three is inert.

\paragraph{The two second rotations.}
For each moving list let $R_G$ be the largest
of its three conjugate codegrees. We use
\[
 \begin{array}{c|ccc}
       & j=4& j\ge12& j\ge20\\\hline
 R_G   &>165&>1200&>2400 .
 \end{array}
\]
Indeed at $j\ge12$ we have $P_G>.208$ by the
lower bound. Subtract $.208$ from $4/c$ for
the upper bound at four, and $.1355$ for the
others. Use $N_G\ge16jc^2$ and
\[
 R_G\ge N_G(s_G^2-P_G)/3-6/(s_G-\sqrt{P_G})
\]
as the middle reciprocal is at least
$(s_G-\sqrt{P_G})/3$.

If $\delta=-1$, no moving list occurs in $w$.
Indeed put $a=\sqrt{cP_F}/2,\ b=\sqrt{cP_G}/2$
for such a list. As in the proof of
Theorem~\ref{thm:pauli3}, the two twists $\pm i$
would give $a+2b^2\le1$, whereas
$\sqrt{7\cdot.208}/2+7\cdot.1355/2>1$.
Consequently in this case the negative order
must have the moving list. Denote it by $H$.

Let $\nu$ be the second class and $V=ST^2S$.
For the positive order use $e_i^+$ equal to
the mean of the indicators at $X_i,gX_i$.
For a moving negative order use $e_i^-$ equal
to half their difference. In either case of a
moving order in $m$ the representatives are
fixed by duality up to the line. When both
move, every simple is self-dual, so the two
triples of means and differences have disjoint
supports and all nonzero values are signs.
Write
\[
 b_\pm=(1\pm\delta)/2,\quad t_G=b_\pm+\sum_i e_i^\pm\lambda_{G,i},
 \quad y_G=(b_\pm+\sum_i e_i^\pm d_{G,i})/G ,
\]
where $\lambda_G$ is the rational row, $d_G$
the row of length squared $G$, and the signs
match the orders $F,H$ respectively. The
entries of $Ve_1$ are $t_G/j$ and the three
conjugates of $y_G$. Their sum is $b_\pm$,
by the coefficient of the unit on the projection.
For each such list set
\[
       L_G=s_G+b_\pm-t_G/j
            -3(1+b_\pm)/R_G-3\|e^\pm\|/\sqrt{R_G}.
\]
On a nonconstant vacuum Fourier vector the
operator $2S+V$ gives the Fourier coefficient
of $1/G+y_G$ on the corresponding orbit.
By Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} its norm is at most
$\sqrt{3/c}$, since $\eta(2)$ is a primitive
cube root of unity. Fourier inversion at the
largest codegree and Cauchy--Schwarz thus give
\begin{equation}\label{eq:freecubrotation}
         \sum_{G}\max(L_G,0)^2\le12/c ,
\end{equation}
using just the moving lists in $m$.

Take first the list with $b_\pm=1$, namely $F$
for $\delta=1$ and $H$ otherwise. At $j\ge20$,
\[
      s_G+1-t_G/j\ge 2-(2+\sqrt{3(j-1)})/j>1.52 .
\]
Using $R_G>2400$ contradicts
\eqref{eq:freecubrotation}. At twelve,
$t_G\le6$ by integrality. Now $c\ge9$ and
$R_G>1200$ again give a contradiction.

Only $\delta=-1$, $G=H$ and $j=4$ remain.
Let $\mu$ denote the rational negative label.
In $VM/\sqrt3$ the squared weight on $B$ is
\[
                 (1-t_H/4)^2+3(t_H/4)^2 .
\]
Thus $t_H=0,1,2$. At either endpoint the entire
image is on $B$, with equal entries on its cubic
orbit. Since $VA=B$ by \eqref{eq:freeAB} and
$T^2 w=-w$, we would have
$V\lambda\in\langle B,\mu\rangle$. But $SB$
has only dyadic twists and $S\mu$ does also
by its codegree eight. Applying $S^{-1}$ shows
the same for $S\lambda$, impossible since $h$
has an odd prime factor by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.

Finally $t_H=1$ gives $\|e^-\|^2=0$ or two,
since the three nonunit entries of $\lambda_H$
are signs. Zero contradicts
\eqref{eq:freecubrotation} already on $H$.
At two we have $\|e^+\|=1$ and
\[
 L_H>3/2-6/165-3\sqrt{2/165},\qquad
 L_F>1-(1+\sqrt{h-1})/h-3/R_F-3/\sqrt{R_F}.
\]
At $h\ge20$ use $R_F>2400$, giving
$L_H^2+L_F^2>12/7$. At twelve use
$R_F>1200$ to get $L_H^2+L_F^2>12/9$.
This proves Theorem~\ref{thm:freecubic}.\qed%

\section{Four pairs and a quartic field}
\label{sec:freefour}
Retain the hypotheses of Section~\ref{sec:freecubic},
this time with $[K:\Q]=4$. The quotient at $g=1$
is rationally $K$ via the dimension map. Thus its
four representatives are self-dual modulo the line.
The signed order has the same property at $g=1$
using the lift of positive dimension.

The signed quotient at $g=-1$ is also commutative.
Otherwise the matrix argument of Lemma~\ref{lem:paulisum}
gives three traceless matrices, an odd number of them
skew-adjoint, with odd mixed triple. Duality has the same
signs in the ordinary negative quotient, since duals
and translates by the positive lift of $g$ preserve
positive dimension. Its mixed triple would then be odd
by reduction modulo two but zero by commutativity and
duality.

Write $F=D/2$, $G=E/2$, $p=1/F$, $q=1/G$. As before,
\[
         \Tr_K p=\Tr_K q=1,\qquad
         N_K(F)=\disc(K)i_F^2,\qquad
         N_K(G)=\disc(K)i_G^2 ,
\]
where the indices refer to the respective dimension
orders. The third formula does not require $G$
to generate $K$.

\subsection{A trace identity on the eight orders}
Use the four orders of Section~\ref{sec:freecubic}
for each of the two signs in the sphericalization,
taking the relative center at the positive lift of
$g$. Let $\mathcal H$ run over the scalar lists and
write $H$ for a member of a list, with the same
quotient normalization as $F,G$. Then
\begin{equation}\label{eq:freefourtrace}
             H\in K,\qquad G/H\in\mathcal O_K,
                         \qquad \Tr_K(1/H)=1 .
\end{equation}
For the first two statements use the proof at
\eqref{eq:paulibound}. For the trace, let $M_s$
be the sum of the four signed dimension positions.
By the induction identities its image is
\[
      S M_s=\tfrac14(I(1)+I(g)-I(\varepsilon)
                                         -I(\varepsilon g)).
\]
Indeed Fourier projection on these four lines
selects exactly the signed positive summand.
The four supports are disjoint by freeness.
A scalar label $R$ of any list occurs once over
$1$ or $g$, with vacuum entry $1/(4H)$.
Its entries from $M_s$ are the four conjugates,
with repetitions, proving the identity. In a
positive spherical conjugate one can work directly
with the two lines and denominator two.

In particular a rational member is four and a
quadratic member is $2(1+u)$ with $u$ a totally
positive quadratic unit. Indeed for the latter
$\Tr_{\Q(H)}(1/H)=1/2$ and $H/H'$ is such a unit.
For every nonconstant character $\eta$ of odd
conductor $d_\eta$, separately for each sign,
\begin{equation}\label{eq:freefourcost}
          \frac14\sum_{\mathcal H}
             \sum_{H\in\mathcal H}|\widehat{1/H}_\eta|^2
                          \le4/d_\eta .
\end{equation}
Use the two disjoint sets of labels over $1,g$
and the twist-four projection of \eqref{eq:paulibound}.

\begin{theorem}\label{thm:freefourodd}
In the quartic case at a free involution, $N_K(F)$ is even.
\end{theorem}
\begin{proof}
Otherwise the four dimension idempotents are
integral at two. By the determinant $K$ is
unramified there. All eight orders have the same
reduction modulo two and hence are \'etale at two,
as in Section~\ref{sec:freecubic}. Every codegree
is therefore a dyadic unit. By \eqref{eq:freefourtrace}
each list consists of a quartic orbit. Write $x$
for any reciprocal in such an orbit.

We use the period argument of \cite[proof of Theorem~3.2]{R4} at
rank four with an average over the four lists
of ordinary sign. Set
\[
   L=\sum_{\eta\ne1}d_\eta^{-1/2},\qquad
   Z(x)=\sum_{\eta\ne1}\sqrt{d_\eta}\,|\widehat x_\eta|^2 .
\]
By \eqref{eq:freefourcost} the average of $Z(x)$
is at most $L$. Suppose $Z(x)\le L$. Then
$\sum_{\eta\ne1}|\widehat x_\eta|\le L$.
Order the conjugates $x_0\le x_1\le x_2\le x_3$.
The largest $L$ is $1/\sqrt5+2/\sqrt{15}<.964$.
For every other field $L<.86$. Indeed for odd
biquadratic fields containing $\sqrt5$ the other
two conductors are $b,5b$ with $b\ge13$ prime
to five. Without five they are all at least
thirteen. In a cyclic field the faithful conductor
is a multiple of the quadratic conductor, at
least fifteen, and when the latter is five and
the former exceeds fifteen it is at least
thirty-five.

Fourier inversion gives $x_0\ge(1-L)/4$,
$x_3\le(1+L)/4$ and
\[
                |2(x_0+x_1)-1|\le\sqrt{L/\sqrt5}.
\]
For the last bound the left side is the modulus
of a quadratic coefficient, or at most $\sqrt2$
times a faithful modulus in the cyclic case.
The latter uses two equal terms of $Z(x)$.
Thus $x_0+x_1>.17$, $x_3<.5$.
If $L<.86$, compare the ordered tuple with
$(.035,.135,.33,.5)$ by partial sums as in
\cite[proof of Theorem~3.2]{R4}. We get $1/N_K(x)<1300$, whereas
$1/N_K(x)$ is the discriminant times a square
and the field discriminant is at least $4225$.
At conductor fifteen use $(.009,.161,.33,.5)$,
giving $1/N_K(x)<4200$. Here the discriminant
is $1125$ and the index is odd, hence one.

Put $u_j=\zeta_{15}^{2^j}+\zeta_{15}^{-2^j}$ for
$j$ modulo four. The character order at $x$ is
maximal, so $\Tr_K(xu_j)$ are integers, of sum
one. Their Fourier magnitudes are one in the
constant mode and $\sqrt{d_\eta}|\widehat x_\eta|$
otherwise by the period computation of \cite[proof of Theorem~3.2]{R4}.
The quadratic coefficient is odd. The two faithful
coefficients are nonzero Gaussian integers, since
vanishing would pair the four terms equally at
opposite positions. Thus $Z(x)\ge L$, with
equality only for a coordinate vector of traces
by Parseval.

Consequently all four lists attain equality.
In particular the positive quotient has the
rank-four order with the trace form of
$\Q(\zeta_{15})^+$ in \cite[\S5.3]{R4}. The orthonormal
integral basis is unique up to signs and permutation,
with signs fixed by dimensions. That table has a
Fibonacci class $f$ and a class $X$ with
$X^2=1+X+fX$. Lifting $ff^*$ shows that one
representative is Fibonacci, since the only
nonunit summand must be self-dual.
This contradicts Proposition~\ref{prop:activesign},
as $A=B=1$ in \eqref{eq:fibregular}.
\end{proof}

\subsection{The trivial pointed associator}
\label{sec:freefourplus}
For the involution write $\delta$ for the second
indicator of its lift of positive dimension. This
is the sign of the associator on the two lines,
unchanged by conjugation. We shall use the following
test on the quotient tensor.

\begin{lemma}\label{lem:freemean}
Work in a positive spherical category. Let a line $g$
of order two be central in the ring and let $X,gX$
be distinct, with the pair closed under duality.
If the sum of their multiplicities in
$YY^*$ is odd for some simple $Y$, then both are
self-dual and
\[
             \nu_2(gX)=\delta\,\nu_2(X).
\]
In particular their indicator mean is one when
$\delta=1$.
\end{lemma}
\begin{proof}
Use the relative center at the line. Both $Y$ and
$X$ admit relative lifts. In the endomorphism object of
a lift of $Y$ the four lifts of the pair have odd
total multiplicity. They are permuted by duality,
so one of them is self-dual with odd multiplicity.
A self-dual lift remains self-dual on tensoring with
a central lift of $g$ in the relative center, coming
from the reversed pointed double. This central lift
has order two and second indicator $\delta$.
Tensoring a self-dual simple with it multiplies the
indicator by $\delta$. Indeed take the central
tensor functor from the product of this pointed
subcategory with the relative center to the relative
center. It preserves positive pivotal structures,
and on the invariant maps of the two tensor squares
it induces an isomorphism of lines. The same
argument compares with forgetting, since the two
underlying objects are simple. Finally at least
one of $X,gX$ has positive indicator by
\cite[Lemma~3.6]{R7}.
\end{proof}

\begin{theorem}\label{thm:freefourplus}
With the hypotheses of Section~\ref{sec:freefour},
suppose $\delta=1$ and no proper subcategory has
a nonintegral simple dimension. Then the ring is
$\mathcal P_{14}$.
\end{theorem}

\paragraph{A finite bound before descent.}
Transport to maximize $G$, with index zero for
the chosen embedding. Denote the signed dimension
values of the three representatives by $a_i$, using
positive lifts. Let $e_i$ be the mean of the two
second indicators on the corresponding pair of lifts.
Put $y=(1+\sum e_i a_i)/G$. Then
\[
                 \Tr_K y=1,\qquad
                 \sum_i e_i^2\le3 .
\]
Indeed the trace statement is the unit coefficient
in the signed positive order. Denote the three
conductors in increasing order by $A\le B\le C$.
For a nonzero difference $j$ of two indices, use
the character with kernel $\{0,j\}$ if $j$ has
order two, and a faithful character otherwise.
Write $d$ for the corresponding conductor, $m=1$
in the former case and $\sqrt2$ in the latter.

As in \eqref{eq:trifourpair}, now using
$p/2,q/2,y$ in Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic},
we get, with $r=q_0+q_j$,
\begin{equation}\label{eq:free4pair}
     \tfrac32\le2m/\sqrt d+3r+2\sqrt{3r},
         \qquad r\ge\tfrac12-m\sqrt{(d,4)/d} .
\end{equation}
In fact $\sqrt d(|\widehat q|/2+|\widehat y|)\le2$.
Use pair inversion and $y_0+y_j\le r+\sqrt{3r}$
by the projection on these two dimension rows.
Since $2m/\sqrt d\le2/\sqrt5$, this proves
$G_j<100$ for every $j\ne0$.
Also $B<625$. Otherwise Fourier inversion bounds
$|q_j-q_0|, |q_i-q_l|$ by $.16$ for $j$ at $A$
and the two remaining indices $i,l$.
Now $q_0\le(4/\disc K)^{1/3}<.013$,
so $q_i,q_l>1/4$ and
$q_0\le4/\sqrt{\disc K}<.0029$. This contradicts
\[
    \tfrac32\le 6q_0+4\sqrt{3q_0}+\sum_d 2/\sqrt d .
\]

Put $\alpha=G/F$. In the absence of a positive
conjugate its four values are distinct. Indeed
a translate with $\sigma\alpha=\alpha$ would be
supported over a proper subcategory by
Proposition~\ref{li:fields}. Its ordinary dimension
$F/\sigma F$ is a nontrivial positive unit,
hence irrational. All values of $\alpha$ are
less than $100$, as $\alpha_0<1$ and $F_j>1$.
Moreover $\alpha$ belongs to the signed positive
order by simultaneous induction. Thus
$\Tr_K(q\alpha^i)$ is integral for every $i$,
so $G$ divides $P'_\alpha(\alpha)$ for the
minimal polynomial $P_\alpha$. Also for $j\ne0$
\[
        1\le N_K(\alpha)<\alpha_j^2\alpha_i\alpha_l
          \quad\Longrightarrow\quad
                 F_j<G_j\sqrt{G_iG_l}/2<5000 .
\]
Here use $p_i p_l<1/4$. We have obtained
\begin{equation}\label{eq:free4height}
               N_K(F)\mid N_K(G),\qquad N_K(G)<100^{12}.
\end{equation}

For a positive conjugate work instead in its own
center. Then $G=F$, and the bounds on the other
three conjugates still apply. On the dimension
labels use $2S+V$ with $V=ST^2S$. For each
quadratic character the compression bound is
$3/\sqrt d$ at $d\equiv1\bmod8$ and $2/\sqrt d$
otherwise. For a faithful quartic character use
$2/\sqrt d$ at even conductor and $3/\sqrt d$
at odd conductor, except that at seventeen
$\eta(2)=-1$ gives $2/\sqrt{17}$. At conductor
fifteen use $S+V$ for all three modes as in
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. The sum of bounds there
is $1.5/\sqrt5+2\sqrt{2/15}<1.42$. In all other
cases the sum for $2S+V$ is less than $1.92$
by the short conductor check in \rankfile{checks/freefour.py}{\texttt{freefour.py}}.
The constant coefficient is $1.5$ or two respectively.
Inversion gives $.08<8/F+4\sqrt{3/F}$, hence
$F<100000$ and again \eqref{eq:free4height}.

\paragraph{The seven tensors.}
The resulting field and trace calculation described
in Section~\ref{sec:checks} gives $G=F$. Here are
the possible tensors in the positive quotient,
indexed by increasing triples on $X,Y,Z$ in
lexicographic order. A star in the last column
allows zero or one.
\begingroup\small\setlength\arraycolsep{3.5pt}
\[
\begin{array}{c|rrrrrrrrrr|c}
 (A,B,C)&XXX&XXY&XXZ&XYY&XYZ&XZZ&YYY&YYZ&YZZ&ZZZ&e\\\hline
 (5,8,40)&2&0&0&0&1&2&1&0&1&2& (1,*,*)\\
          &1&0&0&1&1&0&42&26&16&10&(0,1,1)\\
          &1&2&2&5&7&8&16&20&24&30&(0,1,1)\\
 (5,15,15)&4&0&4&0&1&8&1&0&1&12&(1,0,*)\\
 (5,20,20)&1&0&0&0&1&1&0&2&2&4&(0,0,1)\\
 (8,12,24)&2&2&2&2&3&4&2&4&4&6&(1,0,1)\\
 (8,16,16)&1&1&0&1&1&2&1&2&2&2&(1,*,*)
\end{array}
\]
\endgroup
In each row with two stars the starred entries agree.
Rows one, two and five have a Fibonacci class in
the quotient. As above this gives a Fibonacci object.
Row three fails Lemma~\ref{lem:freemean} at $X$,
and row four fails it at $Y$. Row six has dimension
$D_*$ of Section~\ref{sec:q24}, where the commutative
case forces $\delta=-1$.

In the last row all three means are one by
Lemma~\ref{lem:freemean}. In particular every
representative is self-dual. At $g=-1$ we have
a symmetric tensor with entries of the same parity
and bounded in absolute value by those in the table.
Choose the signs at $XXX,XXY,XYZ$ positive by
choosing the representatives successively. Write the
result as $(1,1,0,d,1,f,h,j,k,l)$. Equating the
contractions on $XXYY,XXYZ,XXZZ,XYZZ$ in turn gives
\[
 d+h=2,\qquad j=f,\qquad k=f(f-1),\qquad l=(f-1)k .
\]
Thus $d=h=1$, and $f=0$ or $2$ since $|k|\le2$.
At two the tensor is the last row itself, which would
give a grading. At zero it is
\[
                       (1,1,0,1,1,0,1,0,0,0).
\]
The latter gives $\mathcal P_{14}$ by the rule of
Proposition~\ref{prop:aderings} with $X_1,X_2,X_3$
as representatives. This proves
Theorem~\ref{thm:freefourplus}.\qed%

\subsection{The negative list for the nontrivial associator}
\label{sec:freeminus}
Suppose that $\delta=-1$ and work first in a positive
spherical conjugate. Let $A$ and $B$ be the lists in
$I(1)$ corresponding to $g=1$ and $g=-1$, respectively.
Take $V=ST^2S$. As in \eqref{eq:freeAB},
\[
 V\sum_{P\in A} e_P=\sum_{R\in B} e_R.
\]
For a representative $X_i$ of a nonunit pair, let
$e_i^+$ and $e_i^-$ be the mean and half-difference of
the second indicators on $X_i,gX_i$. They have disjoint
supports and each nonzero entry is a sign. At $R\in B$
write $\chi_R$ for the row and $H_R$ for the quotient
codegree. Put
\[
 h_R=1/H_R,\qquad
 y_R=h_R(1+\sum_i e_i^-\chi_R(X_i)),\qquad
 y_A=p\sum_i e_i^+d_{X_i}.
\]
The entries of $V$ from the vacuum to $B$ are the $y_R$.
Those on $A$ are the conjugates of $y_A$. By the same
rotation identity as in Section~\ref{sec:freecubic} the
entries from a translated vacuum are the corresponding
translates. In particular
\[
        y_R\in K,\qquad \Tr_K y_R=1,\qquad \Tr_K y_A=0 .
\]

\begin{proposition}\label{prop:freeH}
Every $H_R$ on the negative list is rational or quadratic.
\end{proposition}
\begin{proof}
A quartic $H$ would give a single orbit with distinct
codegrees. Thus the character field is $K$ and the
representatives are self-dual. In fact the characters are
determined by their codegrees, so they are real, and the
duality on the negative order is the identity. Its form
is $\Tr_K(xy/H)$ and all $H/\sigma H$ belong to this order
by simultaneous induction.

Repeat the positive case of Section~\ref{sec:freefourplus}
on $B$, taking the embedding of largest $H$ as zero.
The source vectors remain on $A$. The target
Fourier coefficients for $S,V$ on $B$ are now those
of $h/2,y$, with $h=1/H$ and $y=y_R$ at this row.
Since $\Tr_K h=\Tr_K y=1$ and $\sum(e_i^-)^2\le3$,
the argument of \eqref{eq:free4pair} applies without
change. So do the conductor bound and the estimate
$H<100000$ using $2S+V$ or $S+V$. Its norm is even,
since otherwise the order is \'etale at two,
and the same holds for the positive order, contrary
to Theorem~\ref{thm:freefourodd}.

Use either sign for each basis vector so as to have
positive values at zero, without requiring positivity
of the tensor or a lower bound of one on the entries.
The calculation in \rankfile{checks/freeminus.py}{\texttt{freeminus.py}} gives eleven
possibilities including the indicator choices. On nine,
\[
          \sum_{\eta\ne1}
              \sqrt{4/d_\eta-|\widehat h_\eta|^2}<4/5,
                          \qquad H>20 .
\]
By the simultaneous projection onto $A,B$ for $S$,
the sum bounds $\sum_{\eta\ne1}|\widehat p_\eta|$,
giving $F<20$. But $F/H$ is the positive dimension
of the central label $R$, hence at least one.

On the other two choices the conductors are $5,8,40$,
$H>1000$, and $\sum(e_i^-)^2=2$. Here
$d_\eta|\widehat h_\eta+\widehat y_\eta|^2=4$
for all three modes. These are the full squared bounds
for $2S+V$, so the coefficients on $A$ vanish.
Hence $p+y_A=1/4$ although
$p+y_A\le 1/F+1/\sqrt F$ and $F\ge H>1000$.
\end{proof}

\paragraph{A pair of distinct lengths.}
For a quadratic $H=2(1+u)$ choose $u>1$, and write
\[
 a=(u+u^{-1})/2,\qquad t=\sqrt u-1/\sqrt u,\qquad
    \delta_H=2(1/H'-1/H)=t/\sqrt{t^2+4}.
\]
Here $\delta_H$ is the absolute Fourier coefficient at
the discriminant $d$ of the quadratic field. Projection
of $S$ from the vacuum orbit gives
\begin{equation}\label{eq:freequadraticcost}
 d\left(|\widehat p_d|^2+\tfrac12\sum_H\delta_H^2\right)
                       \le4 ,
\end{equation}
using pairs at $d$ with multiplicity. Thus only
$d=5,8,12$ occur. Indeed $d\ge17$ would require
$a\le25/9$, whereas the half-traces below three
give only $5,8,12,21$ as possible discriminants
and at $21$ the bound fails. At $13$ the first
half-trace is $11/2$ and $\delta_H^2=9/13$.
At twelve only $a=2$ is possible.

Suppose the pair occurs only once. The two rows
are real over the same quadratic field since the
codegrees distinguish them. Write their nonunit
coordinates as
\[
              v+\sqrt u\,n,\qquad v-n/\sqrt u .
\]
By orthogonality $v,n$ are perpendicular with
$\|v\|=1,\ \|n\|^2=2$, and $v$ is rational since
$(0,v)$ is the difference of twice the projection
of the unit to the two rows and the unit itself.
By $\Tr_K y_R=1$, $e^-\cdot v=0$.
The Fourier coefficient of $h_R+y_R$ has absolute value
$2|t-e^-\cdot n|/\sqrt{t^2+4}$. Therefore
\begin{equation}\label{eq:freequarticpair}
 |t-e^-\cdot n|\le\sqrt{2(t^2+4)/d}
\end{equation}
by the projection of $2S+V$. In particular $t<8$,
since $|e^-\cdot n|\le\sqrt6$.

At five this leaves $t=1,\sqrt5,4,3\sqrt5$
by taking powers of $(3+\sqrt5)/2$. For the row
written $b+\sqrt5 c$, $2c$ is integral and
$\|2c\|^2=4(a+1)/5$ by the row difference.
This leaves just one and four. At eight the analogous
list from $3+2\sqrt2$ is $2,4\sqrt2$. The latter
is impossible by \eqref{eq:freequarticpair}, as
$4\sqrt2-\sqrt6>3$.

\begin{lemma}\label{lem:freev}
If the four lengths include just one occurrence
of a quadratic pair then the other two are both four,
and the negative table, after signs and permutation, is
\begin{equation}\label{eq:freev}
 X^2=1,\qquad Z=XY,\qquad Y^2=1+(t/2)(Y+Z),
                                     \quad t=4.
\end{equation}
All objects are self-dual and $e_X^-=0$,
$|e_Y^-|=|e_Z^-|=1$.
\end{lemma}
\begin{proof}
There cannot be two different pairs at five.
For a translate switching the two embeddings, the
simultaneous induction unit in the negative order
would have residues at two a primitive third root
and its inverse on the pair with $t=1$, and one
on the pair with $t=4$. A singleton residue block
is impossible since its idempotent would have
nonintegral unit coefficient $1/H$.
At eight and twelve only one choice each remains.

We claim $v$ is integral. At every odd prime, the
idempotent on the pair is integral locally. This
is clear if its lengths are units at that prime,
or if both other lengths are units. Otherwise the
other pair has a different discriminant. Take a
translate switching this pair and fixing the other
one. The simultaneous unit on this pair then
reduces to $-1$ since $2(1+u)$ has a pole in its
reciprocal, whereas on the other it is one. Thus
the pair splits off by idempotent lifting. This
proves the assertion away from two. At two use
$\|v\|^2=1$ in three rational coordinates, reducing
the sum of three squares modulo four.

Thus $v$ is a coordinate, say $X$, so $X^2=1$
with values one on the chosen pair and minus one
on the others. Multiplication by $X$ on $Y,Z$ is
a signed permutation. Suppose first it is diagonal.
Then one of $Y,Z$ vanishes on both rows and the
other has the values $\sqrt{2u},-\sqrt{2/u}$ up to
a common sign. In that case its square is
$1+X+\sqrt2\,tY$, taking $Y$ as that other coordinate.
By integrality this requires $d=12$ and $t=\sqrt2$.
Now $e^-\cdot n\in\{0,\pm\sqrt2\}$. At even
discriminant \eqref{eq:freequarticpair} also holds
with $e^-\cdot n$ in place of $t-e^-\cdot n$ by
using $2S-V$. No choice meets both bounds.

Thus after a sign $XY=Z$. The two rows take
$Y=Z=\sqrt u,-1/\sqrt u$ respectively, choosing
the common sign, and both coordinates must be
self-dual as they have real nonzero values.
The other two rows have $Y=-Z$ and give a
quadratic equation $Y^2=1+t'Y$ on them, with
$t'=0$ if the lengths are four. In particular
\[
         Y^2=1+\tfrac12(t+t')Y+\tfrac12(t-t')Z
\]
in the order. So $t,t'$ are integers of the same parity.
Since the only possible odd value in absolute value
is one, and there are no two different pairs at
the same discriminant, both are even. Eight would
give $t=2$, with both coefficients in this formula
odd. Lemma~\ref{lem:freemean} then gives
$|e_Y^-|=|e_Z^-|=1$. But the two bounds just used
require $e_Y^-+e_Z^-=1$. This excludes eight,
and leaves five with $t=4$ and two fours.
Finally \eqref{eq:freequarticpair} then requires
$e_Y^-+e_Z^-=2$, as claimed.
\end{proof}

\begin{proposition}\label{prop:freetwopairs}
If a quadratic codegree occurs in $B$, it and its
conjugate occur twice each.
\end{proposition}
\begin{proof}
Suppose otherwise and use \eqref{eq:freev}.
Consider the relative center $\cE$ at $g$ with
the Klein group of lifts and character line $z$
over the unit. Denote by $h_X,h_Y,h_Z$ the duality
translations on the other free orbits, as in
Section~\ref{sec:pauli}. We have
\[
                 h_X=z,\qquad h_Y=h_Z=1.
\]
In fact the second indicator class of $\cE$ is
supported on the quotient giving the list $B$.
In the product of centers the second rotation on
the reverse pointed double is translation by $z$
as in Lemma~\ref{lem:psignedrotation}. Thus the
only nonzero evaluations can come from pairs
$(R,z)$ with $R\in B$. On these rows the evaluation
of the class is $4H_R y_R$, so its image is
$4(1+\sum_i e_i^- X_i)$. The coefficients on a free
orbit are signed translates of each other. Hence a
representative has self-dual relative lifts exactly
when its difference is nonzero. All the underlying
classes are self-dual, giving the assertion.

As the mixed entry is odd, the two projections
negative on $z$ are matrix blocks, by the argument
of Lemma~\ref{lem:paulirel}. Their repeated coefficients
outside the unit vanish. Fourier inversion now gives,
for the positive quotient,
\[
 [X_i^2:X_j]=2n_{ij},\qquad
 P=I+n\equiv
 \begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}
                                              \pmod2 .
\]
Indeed the repeated coefficients in the two scalar
quotients agree modulo four since their sum and
difference are divisible by four. Use $Z^2=Y^2$
in \eqref{eq:freev}. By Lemma~\ref{lem:pauliperm}
two is unramified, and Frobenius on the four rows
has nontrivial linear part. A permutation of the
four embeddings induced by a Galois group of order four
is either the identity, a double transposition
or a four-cycle. The double transpositions are
precisely the nontrivial translations of the affine
plane. Thus $K$ is cyclic with generator $\sigma$
given by Frobenius and quadratic field $\Q(\sqrt5)$.
The square $\sigma^2$ acts on this plane by translation
by $(0,1,1)$, the unique nonzero difference fixed by $P$.

Apply simultaneous induction now in $\cE$ to $\sigma$.
On the matrix blocks the unit has value one by their
rational codegrees. On $B$ it has value $H_R/\sigma H_R$,
so its projection is $1+2(Y+Z)$ by \eqref{eq:freev}.
Indeed on the quadratic pair it is the square of
$2\pm\sqrt5$, and on the other pair it is one.
Fourier inversion on the four lines gives
\[
           F/\sigma F=1+2x,\qquad x\equiv Y+Z\bmod 2B_o
\]
in the positive dimension order $B_o$. Here and below
$Y,Z$ also denote their positive dimensions.
By Lemma~\ref{lem:pauliperm}, $Y,Z$ are one modulo
two in the local integers. Further
\[
 x\equiv0\bmod2\mathcal O_K,\qquad
              x-\sigma^2 x\equiv0\bmod4\mathcal O_K.
\]
For the second congruence, after dividing by two
the difference on $Y+Z$ reduces to $1+1$ by the
translation above. The even terms in $2B_o$ give
zero since the whole order reduces to the prime field.

Consequently
\[
 u=\frac{F\,\sigma^2F}{\sqrt{N_K(F)}}\qquad\text{satisfies}\qquad
       u^2=(1+2x)(1+2\sigma^2x)\equiv1\bmod8\mathcal O_K.
\]
But $u$ is a unit of norm $-1$ in $\Q(\sqrt5)$,
since $\sqrt{N_K(F)}\in\sqrt5\,\Q$ by the character
determinant. As in Lemma~\ref{lem:p4cycd}, $u^2$
differs from one by valuation exactly two. This is
the desired contradiction.
\end{proof}

\paragraph{Two copies of the same pair.}
\begin{proposition}\label{prop:freeN}
If $B$ contains an irrational codegree then in the
negative order we can use a basis $1,X,Y,Z$ with
\begin{equation}\label{eq:freeN}
   X^2=1+tX,\qquad Y^2=\pm1,\qquad Z=XY,
                           \qquad t=1\text{ or }2 .
\end{equation}
In this basis $e^-=(1,0,0)$. The lengths are
$5\pm\sqrt5$ at one, $8\pm4\sqrt2$ at two.
\end{proposition}
\begin{proof}
By \eqref{eq:freequadraticcost} the discriminants
$5,8,12$ give respectively $t^2=1,5,16$,
$t^2=4$, or $t^2=2$. Write $C$ for the Casimir
in the negative order, with values $H,H,H',H'$.
Since $H+H'=2(t^2+4)$, the class $N=C/2-2$
satisfies
\[
                 N^2=t^2(1+N),\qquad \|N\|^2=t^2.
\]
Indeed its unit coefficient is zero, and $N$ is
self-adjoint. Thus it is integral, by the three
squares test modulo four. Each nonzero coordinate
requires a self-dual representative.

If $t^2=2,5$ then up to signs and permutation
$N$ has coordinates $(1,1,0)$ or $(2,1,0)$ on the
nonunits. There cannot be just one skew representative
since complex conjugation would exchange just two
characters, whereas each conjugate length has the
same number of nonreal characters. Hence all rows
are real. Put $N=aX+Y$, $W=X-aY$ and $w=t^2=a^2+1$,
where $a=1$ or $2$. In character coordinates
$\langle W,Z\rangle$ is the plane of vectors with sum
zero on each equal-length pair, since the inner product
weights are equal within each pair and the two values of
$N$ differ. Hence products within this plane belong to
$\langle1,N\rangle$. Multiplication by $N$ on the plane
has trace $w$ and determinant $-w$, one copy of each
eigenvalue. By symmetry and integrality in the basis
$1,X,Y,Z$,
\[
 NW=rW+wbZ,\qquad NZ=bW+(w-r)Z,\qquad r,b\in\Z .
\]
Thus $(2r-w)^2+4wb^2=w(w+4)$. For $w=2,5$ this gives
$b=1$ after a sign change, and $r=0$ or $w$.
As $W^2=w+rN$ and $X=(aN+W)/w$, we get
\[
 [X^2:Z]=2a/w,\qquad [X^2:X]=(a^3+3ar/w)/w .
\]
Integrality forces $a=1$ and $r=w$. Thus
$Z^2=1$, $WZ=N$, and after negating $Z$ the rules are
\[
       Z^2=1,\quad XZ=-X,\quad YZ=Y,\quad XY=0,
       \qquad X^2=1+2X-Z,\quad Y^2=1+2Y+Z.
\]
On the two rows with $Z=-1$ the values of $X$
are $1\pm\sqrt3$ and $Y=0$. Thus $\Tr_K y_R=1$
implies $e_Z^-=0$, impossible by the odd entry
on $Z$ in the square of $X$ and Lemma~\ref{lem:freemean}.

In the remaining cases take $N=tX$.
Multiplication by $X$ on the other two coordinates
is symmetric with diagonal entries $b,t-b$ and
off-diagonal entry $r$. Indeed it satisfies
$X^2=1+tX$ and each eigenvalue occurs twice.
So $(2b-t)^2+4r^2=t^2+4$. For $t=1,2,4$ this gives
$|r|=1$ and up to ordering $b=0$. Take $Z=XY$.
The two representatives $Y,Z$ are either both
self-dual or both skew in the negative order.
There is no linear term in their regular traces.
More directly, the triple entries involving $X$
already cost $t^2+3t^2+6$ in squared norm, also for
skew representatives. This gives $Y^2=\pm1$.

The rows have $X=\sqrt u,-1/\sqrt u$ and independent
$Y=\pm1$ or $\pm i$. At four the $2S+V$ coefficient
averaged over the sign of $Y$ gives
\[
              \sqrt5\,|2t-2e_X^-|/\sqrt{t^2+4}\le2 ,
\]
impossible. For the other choices $e_Y^-=0$ by
$\Tr_K y_R=1$ on each real row, and automatically
on a nonreal row. At one we have $|e_X^-|=1$
by Lemma~\ref{lem:freemean}. The bound for $V$
at five, multiplied by five in squared norm, gives
$(1-2e_X^-)^2+4(e_Z^-)^2\le1$.
At two \eqref{eq:freequadraticcost} is saturated on
the negative rows alone. Use $2S+V$ and $2S-V$
at eight to obtain vanishing of the transform of
$y_R$ on each row. These give the asserted signs.
\end{proof}

\subsection{The pair at eight}
\begin{theorem}\label{thm:free8}
In the positive setting of Section~\ref{sec:freeminus}
suppose that no proper subcategory has a nonintegral
simple dimension. If the negative order has the pair
at eight in Proposition~\ref{prop:freeN}, the ring is
$R_{\rm ex}$.
\end{theorem}
\begin{proof}
Now $\sqrt2\in K$, the positive table has the
parities of Lemma~\ref{lem:paulisum}, and every
$R_\sigma=F/\sigma F$ belongs to $1+2B_o$.
Indeed on the negative table the corresponding
unit is one or $1+2X$ by the values of $X$.
Thus $K$ cannot be cyclic by the first local
argument of Lemma~\ref{lem:p4cycd} at sixteen.
Write its nontrivial discriminants as $8,f,l$
where $f$ belongs to an odd squarefree $m>1$
and $l=8m$.

Use Lemma~\ref{lem:p4units} for $F$. Its proof
uses just the stated parities, the congruence on the
$R_\sigma$ and simplicity of their Perron eigenvalues.
For the last condition each translated vacuum on a
nonidentity shift has irrational dimension $R_\sigma$
and hence generates by the hypothesis. Its restriction
is self-dual since the character values are real,
so its Perron eigenvalue is simple, also on the
positive quotient. In the notation of the lemma put
$A=A_8$, $a=A_f$, $b=A_l$, using the discriminants
to index the three positions. By saturation at eight,
$\widehat p_8=0$, so $\lambda=A$. The two identities
\eqref{eq:p4prod} now give
\[
         M=8(a+b),\qquad A(a+b)=1+ab,\qquad
         F\ge \Tr_K(F)/4=2(1+ab).
\]
Since $A,a,b$ are distinct odd integers greater
than one, $F\ge32$. Inversion gives
\[
         1-4/F\le 2/\sqrt f+2/\sqrt l,
\]
so $m=3$ or $5$. Indeed for $m\ge13$ the upper
bound is below $.76$ and at $7,11$ use $f=4m$.

At three the right side is $1/\sqrt3+1/\sqrt6$,
so $F<279$. The Pell units of odd half-trace for
$3,6$ start at $7,97$ and $5,49$ respectively
in half-traces. Thus $a=7,b=5,A=3$. By
\eqref{eq:p4Fourier} we recover $D_*$ in
Section~\ref{sec:q24}, giving the claim.

At five the initial half-traces are $9,19$
for $5,10$ respectively, so $F\ge344$.
If $Y,Z$ are skew in the negative order
then $e^+=0$. Use \eqref{eq:p4odd} at five,
as its proof needs only this vanishing.
We obtain
\[
      1-4/F\le 3/(2\sqrt5)+2/\sqrt{40},
\]
impossible. Suppose therefore that all classes
are self-dual. In the relative center the
duality translations at $X,Y,Z$ are $1,z,z$
respectively by the indicator argument of
Proposition~\ref{prop:freetwopairs}. The two
projections negative on $z$ are commutative
and both have two skew positions. Indeed the
product of the duality translations is one,
so a matrix block is impossible as in
Lemma~\ref{lem:paulirel}.

On either such projection we have $X^2=1+sX$
for some even integer $s$, since $X^2$ is
self-adjoint and the parities are prescribed.
At $s\ne0$ the two roots $x$ are irrational
and occur twice each, on two pairs of complex
conjugate rows. Thus the codegrees are $2(1+x^2)$
by orthogonality of the unit and $X$ columns.
At $s=0$ the same formulas apply, since each
of $X=1,-1$ occurs on one conjugate pair.
All these codegrees belong to $\Q(\sqrt2)$.
Indeed if the quadratic discriminant were $d=5$
or $40$, each of the four reciprocal coefficients
at that mode would have squared modulus
$s^2/(s^2+4)$. By \eqref{eq:pHb} the sum divided
by sixteen is at most $1/10$ or $1/40$,
respectively, whereas it is at least $1/8$.
Here the four labels in either projection have
the same twist $i$ or $-i$, just as in that estimate.

Take the involution $i$ fixing $\sqrt2$. All
three other projections of its simultaneous
induction unit in the relative center are one.
Therefore $R_i\equiv1\bmod4B_o$ by Fourier
inversion. Use the identity
\[
       \Tr_K(p R_j R_k)=2\lambda A_i-1
\]
of Lemma~\ref{lem:p4units}, permuting the
three distinct indices so that one of $j,k$
fixes $\sqrt2$. The left side is one modulo
eight, by the zero unit coefficients of $R_j-1$
and $R_k-1$. Thus $\lambda a,\lambda b$ are
both one modulo four. It follows that
$v_2(M)=v_2(8(a+b))=4$, giving $v_2(F)=2$.
But $8+4\sqrt2$ divides $F$ and has valuation
$5/2$. This finishes the proof.
\end{proof}

\subsection{The list of four fours}
\label{sec:freestatic}
Continue in the positive conjugate with negative
indicator on $g$ and assume that no proper subcategory
has a nonintegral simple dimension.

\begin{proposition}\label{prop:freestatic}
Suppose all four codegrees in $B$ are four.
Every simple is self-dual. In the negative order
the basis can be chosen with
\[
                X^2=Y^2=Z^2=1,\qquad XY=Z .
\]
The two labels over $g$ have multiplicity two
each. In the positive order all repeated entries
outside the unit are divisible by four, and all
$F/\sigma F$ belong to $1+4B_o$. The field $K$
has odd conductor. In the cyclic case this conductor is
seventeen.
\end{proposition}
\begin{proof}
The Casimir in the negative order is four, so all
regular traces off the unit vanish. Denote by
$\epsilon_i=\pm1$ the signs of the three representatives
under duality and use the symmetric form of triple
unit coefficients. As before the nonunit triples
have squared norm six with permutation weights.
If there is no mixed triple, then in the three
columns of the repeated entries every signed sum
with weights $\epsilon_i$ is zero by the Casimir.
No off-diagonal entry would force all entries zero.
One off-diagonal entry would allow just its cancelling
diagonal entry, of insufficient total cost. Thus
there are two unit off-diagonal entries, in a single
column $X$. The element $X$ is self-adjoint and
$X^2=1$. The average over the simultaneous rows at
each $X=\pm1$ of $4y_R$ is $1\pm e_X^-$, by
orthogonality to $1,X$. Taking traces gives $e_X^-=0$,
contrary to Lemma~\ref{lem:freemean} on this column.

Thus $XY=Z$ after signs, $X^2=1$, $Y^2=Z^2=\pm1$.
Here $e^-=0$. Indeed on self-dual coordinates
the character values are rational, so $y_R=1/4$
by its trace. In the relative center this means
that none of the three duality translations is
trivial, by the argument of
Proposition~\ref{prop:freetwopairs}. We have
$h_X=z$. If both other translations are also
$z$, the two remaining orders are matrix blocks
since the mixed triple is odd, as in that
proposition. In particular each label over $g$
has multiplicity two. Fourier inversion gives
the divisibilities of the statement, using the
vanishing of the three other repeated tensors
and the constancy of all their codegrees.
Now $P=I$ in Lemma~\ref{lem:pauliperm}, so two
is unramified and Frobenius acts by a translation.

To restrict the cyclic case,
observe that for a cyclic field of odd conductor
the quadratic constituent of its primitive quartic
character has discriminant $a$. Frobenius at two
has order at most two, so $a\equiv1\bmod8$.
By projection we have
\[
       1-4/F\le 2/\sqrt a+4/\sqrt b
\]
where $b$ is the faithful conductor. Use $F>640$
as in Lemma~\ref{lem:p4cycsize}, which uses only
the discriminant, divisibility by four and
projection. The prime factors of $a$ are one
modulo four, so $a=17$ or $a\ge41$, and the latter
is impossible. For $a=17$, the faithful character
at seventeen is even, so $b=17$ or $b\ge85$.
Only seventeen meets the bound.

\paragraph{The two skew positions.}
Suppose $Y,Z$ are skew. Use the insertions of the
two lifts of $g$ in the reverse pointed double as
in Lemma~\ref{lem:psignedrotation}. Each gives an
indicator class supported on just one of the two
relative projections negative on $z$, and together
these cover both projections. After multiplying by
the indicated square root of the twist, the class
has coefficient $\pm1$ on a lift of $X_i$ exactly
when $h_i$ is the inserted line, and zero otherwise.
Indeed the space for the rotation is one-dimensional
exactly when the inserted line occurs in the square,
and the normalized rotation is an involution.
Thus the two projections cannot both be matrix
blocks. The class would have to be central, and its
unit coordinate is zero.

It follows that $h_Y\ne h_Z$ because the mixed
triple is odd. Both relative projections are now
commutative with two skew positions each. Each has
one real nonunit position, $Y$ on one, $Z$ on the
other. The two applications of the insertion formula
give on their respective rows $\chi_W$ of codegree $H$
\[
          \sqrt{\theta_W}\,V_{1W}=\pm\chi_W(L)/H ,
\]
where $L$ is a single representative. This quantity
belongs to $K$ and has trace zero. In fact insert
$W$ in the original category and apply the normalized
rotation formula at the dimension character, as in
Lemma~\ref{lem:psignedrotation}. Here the pair
coefficients need not be equal, but the two line
coefficients still vanish. So $L$ must be the real
position, since the inserted class has nonzero
evaluation somewhere. We cannot have all $H=4$ in
this projection, as we would have $L^2=1$ and the
displayed trace would be nonzero.

Therefore both lists have the repeated lengths
$8\pm4\sqrt2$. Indeed as in Theorem~\ref{thm:free8}
we have $L^2=1+sL$ with $s$ a nonzero even integer.
At discriminant $d$ this gives
\[
           \frac{s^2}{4(s^2+4)}\le
      \begin{cases}
       1/(2d)&d\text{ odd},\\
       2/d&4\Vert d,\\
       1/d&8\mid d
      \end{cases}
\]
by \eqref{eq:pHb}. At five the left side is at least
$1/5$. At twelve $s^2+4$ would be three times a
square, impossible modulo three. This leaves only
$d=8$ and $|s|=2$.

Since $B$ is constant, $R_i=F/i(F)\in1+2B_o$ for
every $i$. The cyclic field with quadratic constituent
eight is again impossible by Lemma~\ref{lem:p4cycd}.
For the biquadratic field write $R_i=1+2x_i$
and apply Lemma~\ref{lem:p4units} as in
Theorem~\ref{thm:free8}. By Fourier inversion,
\[
       x_i\equiv
       \begin{cases}0&i\text{ fixes }\sqrt2,\\
                      Y+Z&\text{otherwise}
       \end{cases}\quad\bmod2B_o .
\]
Indeed each additional list has unit one in the
first case and $1+sL$ in the second. Thus every
$x_j\cdot x_k$ is even and $\lambda A_i$ is one
modulo four for every $i$. In \eqref{eq:p4L} the
three $A_i$ agree modulo four, so the factor
$1+\sum_{i<j}A_i A_j$ is four modulo eight.
This would give $v_2(F)=2$, contrary to divisibility
by $8+4\sqrt2$.

\end{proof}
\subsection{Separating the Weyl element at two}
\label{sec:freestatic2}

\begin{theorem}\label{thm:freestatic}
Under the hypotheses of Proposition~\ref{prop:freestatic}
the list $4,4,4,4$ is impossible.
\end{theorem}

We work towards a contradiction. Index the four positive
labels $P_j$ by $\Gamma=\Gal(K/\Q)$, with $P_0=1$, and
use $A_0,B_0$ for the coordinate sums of the two lists.
Write $w_c=d_{X_c}$ and denote conjugation by $j$ with
a subscript $j$, for example $w_{jc}=j(w_c)$.
In the positive order,
\begin{equation}\label{eq:staticbasis}
 w_c^2=1+4\sum_e n'_{ce}w_e,\qquad
 F/4=1+2\sum_c T_c w_c,\qquad
 T_c=\Tr_K(w_c)/8\in\Z .
\end{equation}
Indeed \eqref{eq:pauli2} with $n=2n'$ gives even
column sums of $n'$. Use the trace form
$\Tr_K(p\,\cdot)$, $p=1/F$, for the last assertion.
In the full ring $X_c^2\equiv1\bmod2$ by the negative
order. By Lemma~\ref{lem:pauliperm}, writing
$w_{jc}=1+2x_{jc}$, the differences $x_j-x_0$ reduce
to the four binary triples of even sum.

Let $S=S_2 S_*$ separate the local factor at two, and
similarly for $T$. Write $V=ST^2S$ and $V_2=S_2T_2^2S_2$.
The odd local groups fix both $A_0,B_0$ and every
coordinate in $B$. Indeed the two lists are separated
by $g$ in every odd residue field, and the full codegrees
in $B$ are eight, so use Theorem~\ref{li:invariance}.
Consequently
\begin{equation}\label{eq:staticsums}
 S_2 A_0=(I(1)+I(g))/2,\qquad V_2 A_0=B_0,\qquad
 S_2 e_R=S e_R,\quad V_2 e_R=V e_R\quad(R\in B)
\end{equation}
by \eqref{eq:freeAB}. As in Section~\ref{sec:freeminus}
the entries of $S,V$ from the vacuum to $B$ are
$1/8,1/4$ respectively, and on $A$ they are the
conjugates of $p/2,y$ where
\[
 y=p\sum_c e_c w_c,\qquad e_c=\nu_2(X_c)=\nu_2(gX_c)=\pm1,
       \quad \Tr_K y=0,\quad |y_0|\le\sqrt{3/F}.
\]
Here $e^-=0$ by Proposition~\ref{prop:freestatic} and
its proof.

\begin{lemma}\label{lem:staticmodes}
For a nonconstant character $\chi$ of $\Gamma$ of
conductor $d$ put
\[
 v=\tfrac12\sum_j\chi(j)e_{P_j},\qquad
 a=\widehat p_\chi/2,\qquad b=\chi(2)\widehat y_\chi .
\]
Here $\chi(2)=\pm1$. Write $t=\langle v,S_2v\rangle$,
$u=\langle v,V_2v\rangle$. The only possibilities are
\begin{equation}\label{eq:staticmodes}
\begin{array}{c|rr|l}
 &t&u&\text{conditions}\\\hline
 1 &1&1& b=a,\quad |a|\le1/\sqrt d\\
 0 &0&1& |2a+b|,\ |b-a|\le1/\sqrt d\\
 X &0&-1& a=0,\quad |b|\le1/\sqrt d .
\end{array}
\end{equation}
In particular $|\widehat y_\chi|\le1/\sqrt d$ in all cases.
\end{lemma}

\begin{proof}
The two local matrices compressed to $A$ commute with
the regular action by odd diagonals. The dyadic
diagonals fix $A$ pointwise, since $K$ has odd
conductor. Thus the compressed matrices are rational
and symmetric. For $S_2$ use Lemma~\ref{lem:localcolumns}
and the self-adjoint compression of
\eqref{li:trivial}. For $V_2$ the Galois action
only multiplies the lower unipotent parameter by a
unit. All these compressions agree by
Lemma~\ref{li:shell}. Both matrices
are integral away from two by Theorem~\ref{thm:localintegral}
applied at the other primes to the local generators.

Put $j_r=8(S_2)_{P_r,1}$, $k_r=4(V_2)_{P_r,1}$.
Take $l>0$ congruent to one on the two-part of
the exponent and zero on its odd part. In $ST^lS$
and $ST^{2l}S$ the odd operator is the diagonal
at $-1$ on the odd part, trivial on both lists.
At two the operators are $T_2^{-1}S_2T_2^{-1}$ and
$V_2$. By \cite[Eq.~(2.5)]{R7} the corresponding
indicator classes take constant values $1,2$ on
$B$. Thus their coefficients agree within each
nonunit pair. Using $\nu_l(g)=0$, $\nu_{2l}(g)=-1$,
we obtain
\begin{equation}\label{eq:staticjk}
 j_r F_r/4=1+2\sum_c \nu_l(X_c) w_{rc},\qquad
 k_r F_r/4=\sum_c \nu_{2l}(X_c) w_{rc}.
\end{equation}
Each $\nu_{2l}(X_c)$ reduces to one in residue at
two. Indeed the square of the trace reduces to the
trace of the square, which is $\nu_l(X_c^2)$ by
grouping the factors in pairs. Now use $X_c^2\equiv1$
and additivity of the indicator. As $F_r/4$ is a unit
at two, all $j_r,k_r$ are odd integers.
Also the $j_r$ agree modulo four by
\eqref{eq:staticjk} and $F/F_r\in1+4B_o$.

By \eqref{eq:staticsums} the sums of $j,k$ are $4,0$.
Hence $t=\widehat j_\chi/8$ is integral. For a quadratic
character use the sum of the two positive positions.
For a faithful cyclic character use $j_1=j_3$ and
$j_0-j_2=4-2j_1-2j_2\equiv0\bmod8$.
Also $\sum_r k_r^2\le12$ since the four entries to
$B$ of $V_2$ use a quarter of the squared norm.
If two $k_r$ were $1$ and two $-1$, with positive
positions $r,s$, inversion would give
\[
 \nu_{2l}(X_c)=\tfrac14\sum_i k_i w_{ic}
             =1+x_{rc}+x_{sc}-2T_c .
\]
This cannot reduce to one in all three positions.
So $k$ is a permutation of $\pm(3,-1,-1,-1)$
with an overall sign. In the cyclic case the
exceptional position is fixed by inversion.
It follows that $u=\widehat k_\chi/4=\pm1$.

On the dyadic upper triangular invariants the joint
eigenvalue pairs for the two compressions are
\[
             (1,1),\quad(-1/2,1),\quad(0,-1),\quad(0,0)
\]
by \eqref{li:trivial}. This gives the
three rows in \eqref{eq:staticmodes}. Indeed $u=-1$
forces the third eigenspace, and $u=1$ leaves only
the first two. Integrality gives $t=0$ or $1$.
At $t=0,u=1$ the two squared norms are $1/3,2/3$.

To see the bounds, $a,b$ are the matrix coefficients
from $v$ to $\bar v$ of $S,V$ respectively, with the
latter multiplied by $\chi(2)$. This uses the
translation on the two indices as in
Section~\ref{sec:freeminus}. At odd primes the two
resulting compressed operators agree by Bruhat
decomposition. Their norm at this type is at most
$1/\sqrt d$ by Lemma~\ref{li:projection}. The projections
onto the dyadic summands commute with the odd action
and are real, by the local averages and the Galois
formula on this type. In the middle row write $a=x-z/2$,
$b=x+z$. The bounds are $|x|\le1/(3\sqrt d)$,
$|z|\le2/(3\sqrt d)$ by Cauchy--Schwarz, as required.
\end{proof}

\begin{lemma}\label{lem:staticcyclic}
The field $K$ is biquadratic.
\end{lemma}
\begin{proof}
Suppose it is cyclic, hence of conductor seventeen.
Use the indexing and $P,Q,H$ of
Lemma~\ref{lem:p4cycd}. We claim $F>500000$.
By the discriminant and valuation at two,
$N_K F=256\cdot17^3 h^2$ with $h$ odd positive.
Using $F>640$ in the proof of Lemma~\ref{lem:p4cycsize}
gives $p_2>.255$ and $p_1p_3>.065$, hence
$F=N_K(F)p_1p_2p_3>20000 h^2$.
If $h=1,3$, the norm minus one unit
$P/H$ is greater than $17$ since $H=16h\cdot17\sqrt{17}$.
It is integral in the basis $1,\sqrt{17}$ since
its square is one modulo two. Hence it is at least
$(4+\sqrt{17})^3$ by the Pell equation. This gives
$Q<6.29$ and $p_1+p_3\ge2/\sqrt Q>.79$, impossible.
Thus $h\ge5$.

Write $s=p_0+p_2$ and use subscripts $q,f$ for
the quadratic and faithful Fourier coefficients,
taking $\chi_f(1)=\sqrt{-1}$ on the generator.
Then $.257<s<.486$ by $|\widehat p_q|,|\widehat p_f|
\le2/\sqrt{17}$. Neither character can have type $X$.
If the faithful one has type $1$, then
$\chi_f(2)=-1$ at the prime two, so
$y_0-y_2=(p_2-p_0)/2$. Thus
$|\widehat y_q|\ge p_2-p_0-4|y_0|>1/\sqrt{17}$.
For type $0$ the two inequalities give
$|\widehat p_f|\le4/(3\sqrt{17})$, hence $s<.324$.
Now $|\widehat p_q|>.35$ forces type $1$ at $q$,
so $\widehat y_q=\widehat p_q/2$. But then
\[
 \Re(\widehat p_f-\widehat y_f)=2p_0-s/2-1/4-2y_0
                                      <-1/\sqrt{17},
\]
contrary to the bound on $2a+b$.
\end{proof}

\begin{lemma}\label{lem:staticfields}
Write the three quadratic discriminants in increasing
order and record the rows of \eqref{eq:staticmodes}
in that order. Then $F>10^{20}$ and the possibilities
are
\[
 \begin{array}{c|l}
 (5,13,65)&010,\ 01X\\
 (5,17,85)&001\\
 (5,29,145)&010 .
 \end{array}
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:p4units} with $J=F$. Its proof
applies here. Indeed the ratios belong to $1+4B_o$
by Proposition~\ref{prop:freestatic}, with unit
coefficient one by translation. A nontrivial ratio is
irrational since it is a positive unit greater than one.
Thus its forgotten object generates by the hypothesis
on proper subcategories. The Perron eigenvalue is simple
since the ring is self-dual. This is the strictness
argument for the $u_i$ in that lemma.
Write $u_i=A_i+c_i\sqrt{d_i}$. We have
\begin{equation}\label{eq:staticpell}
 A_i^2-d_i c_i^2=1,\qquad
 \delta_i=\widehat p_i=\frac{\lambda-A_i}{c_i\sqrt{d_i}},
 \qquad \lambda A_i\equiv1\pmod8 .
\end{equation}
Here and below a Fourier subscript $i$ refers to the
character fixed by the involution $i$, that is, with
kernel $\{0,i\}$. The congruence follows from the dot
products for the translated vacua in
Lemma~\ref{lem:p4units}, now one modulo sixteen.

All $A_i$ are odd, so $h_i=v_2(c_i)\ge2$.
In particular $A_i\ge9$. As in the proof of
Proposition~\ref{prop:p4positive},
$F>3.77\sum_{i<j} A_i A_j>800$.
Thus $\sum 2/\sqrt{d_i}\ge1-4/F>.994$.
The first two discriminants are at most $36,1700$
respectively, by bounding each remaining term by
the preceding one and using $d_1\ge5$.
The third is $d_1d_2/(d_1,d_2)^2$.

The first test in \rankfile{checks/freestatic.py}{\texttt{freestatic.py}} takes the
three increasing sequences of Pell solutions as in
\eqref{eq:p4slot}, now for odd squarefree $d_i$ one
modulo four with bound $2/\sqrt{d_i}$. Up to
$\lambda=10^{10}$ only seven triples of intervals
\[
            [(1-2/\sqrt{d_i})A_i,(1+2/\sqrt{d_i})A_i]
\]
meet with the three $A_i$ equal modulo eight, using
outward rounding. None satisfies \eqref{eq:p4integer}.
Thus $A_i>\lambda/2>5\cdot10^9$ and $F>10^{20}$.

We next restrict type $1$. Let $\epsilon=\pm1$ be
the common residue of $\lambda,A_i$ modulo eight.
Then
\[
 v_2(A_i-\epsilon)=2h_i-1,\qquad
 v_2(\lambda-\epsilon)=h_1+h_2+h_3-2
\]
by \eqref{eq:p4prod} and $v_2(M)=4$.
Hence each $\delta_i$ is even at two, with valuation
one precisely when $h_i=2$. In contrast $\widehat y_i$
is a dyadic unit. To see this, let $E=\sum e_c w_c$.
The vector with entries
\[
 \widehat{w_c}_i/4=(w_{0c}+w_{ic})/2-\Tr_K(w_c)/4
             \equiv 1+x_{0c}+x_{ic}\pmod2
\]
reduces to a coordinate vector, by the even-sum plane.
Thus $\widehat E_i/4$ reduces to one and $\Tr_K E/4$
is integral. Expanding $y=pE$ with
$4p=1+\sum_i\delta_i$ proves the assertion.
So type $1$ requires $h_i=2$.

Finally for $k=-2,-1,0,1,2$, by inversion at the
vacuum and $|y_0|\le\sqrt{3/F}$ we have
$\sum_i|\delta_i+k\widehat y_i|>.999$.
By \eqref{eq:staticmodes}, with $f=\chi_i(2)$, each
summand times $\sqrt{d_i}$ is at most
\[
  \begin{cases}
    |2+k f|&\text{type }1,\\
    (|2+k f|+2|k f-1|)/3&\text{type }0,\\
    |k|&\text{type }X .
  \end{cases}
\]
At most one type $X$ is possible since $F$ has degree
four. To test $h_i=2$ it suffices to use the first
positive integral Pell solution with odd rational
part. An odd power preserves both $h_i$ and the
rational part modulo eight, while squaring raises
$h_i$ by one and gives rational part one modulo
eight. Applying these tests and the common residue
condition in \rankfile{checks/freestatic.py}{\texttt{freestatic.py}} gives the table.
\end{proof}

\subsection{Two labels at each twist}

For a simple $Y$ of the center put
\[
 q_Y=S_{1Y}=\frac{\FPdim(\mathcal F Y)}{2F},\qquad
 m_c^\pm(Y)=[\mathcal F Y:X_c]\pm[\mathcal F Y:gX_c],
\]
where $\mathcal F$ is the forgetful functor.
Call $Y$ exterior if it occurs in neither $I(1)$ nor
$I(g)$. For every $Y$ the multiplicities on both
members of each nonunit pair are even. Indeed use its
central class in the relative center, with the other
factor of the center of the relative center trivial.
Both projections negative on the character line $z$
are matrix blocks by Proposition~\ref{prop:freestatic}
and its proof. Their nonunit coefficients vanish by
centrality and tracelessness. Fourier inversion says
that the two relative lifts of each nonunit related
by $z$ occur equally often, as asserted.

In particular for exterior $Y$ we have
\begin{equation}\label{eq:staticparity}
 q_Y=p\sum_c l_c w_c,\qquad
 l_c=m_c^+(Y)/2\equiv m_c^-(Y)/2\pmod2 .
\end{equation}
We use two elementary observations.
First, if some $m_c^-(Y)\ne0$, there is a vector
fixed by the odd local groups nonzero at $Y$.
Indeed use $S\sum_{R\in B}\chi_R(X_c)e_R$,
whose entry is $m_c^-(Y)/2$ by the orthogonality
in the negative order. Second, if all $m_c^-(Y)$
vanish, then $v_2(q_Y)\ge-1$ and
$\widehat{q_Y}_i$ is even for every $i$, by the
same expansion used for $y$ in
Lemma~\ref{lem:staticfields}.

\begin{lemma}\label{lem:staticpair}
For either of the two characters of type $0$ or $X$
in each row of Lemma~\ref{lem:staticfields}, let
$v_i,a_i,b_i,u$ have the meanings of
Lemma~\ref{lem:staticmodes}. Then for type $0$,
\[
         \sqrt{d_i}\,|b_i+a_i|,\quad
         \sqrt{d_i}\,|b_i-a_i|
\]
are reciprocals of positive odd integers. For type $X$
the same holds for $\sqrt{d_i}\,|b_i|$.
\end{lemma}
\begin{proof}
Set $r_i=S_2 v_i$. It is real by
Lemma~\ref{lem:localcolumns}. Since $V_2v_i=u v_i$
by equality in norm, and $S_2^2v_i=v_i$,
the vector $r_i$ is supported on $T_2^2=u$.
In fact the twists themselves have square $u$,
as $T_*$ commutes with $S_2$. The two square roots
each carry half the squared norm since
$\langle r_i,T_2r_i\rangle=0$ by Bruhat and $t=0$.
There is no support on $A$ by $t=0$ and the
multiplicity-one regular action there. The labels
of $B$ are fixed by odd diagonals. So are the two
labels over $g$, since their sum is fixed by
\eqref{eq:staticsums} and their twists are distinct
and fixed by odd diagonals. Hence $r_i$ is exterior.

We first prove that every entry of $r_i$ is in
$\tfrac12\Z$. At a label $Y$ in its support write
\[
              s_j=8(S_2)_{Y,P_j}.
\]
These are integers by Lemma~\ref{lem:localcolumns}
and $v_2(2F)=3$. Their sum is zero by
\eqref{eq:staticsums}. Insert $Y$ in the indicator
of order $l$ in the proof of Lemma~\ref{lem:staticmodes}.
After multiplication by $\theta_Y$ its negative
projection is the negative projection of
$\mathcal F Y$ by \eqref{eq:staticsums} and
\cite[Eq.~(2.5)]{R7}. Its positive projection
has values $s_j F_j/4$ and zero unit coefficient.
As the two projections agree modulo two and the
negative coefficients are even, $s_j$ is even for
all $j$. Inverting the positive projection gives
\[
                \tfrac14\sum_j s_j w_{jc}
                  =\sum_j (s_j/2)x_{jc}\equiv0\pmod2 .
\]
The four vectors $(1,x_j)$ in residue have just
one relation up to scale, their sum, by the affine
plane. Thus the $s_j/2$ agree modulo two. Using
$\sum s_j=0$ gives
$r_i(Y)=\sum_j\chi_i(j)s_j/16\in\tfrac12\Z$.
Each of the two twists therefore has exactly two
labels, with coefficients $\pm1/2$.

For a twist $z$ let
\[
 C_z=\sum_{\theta_Y=z}r_i(Y)(Sv_i)_Y,\qquad
                      (Sv_i)_Y=\widehat{q_Y}_i/2 .
\]
Since the odd part of $V$ compresses as $\chi_i(2)S_*$
on this odd type, and $V_2v_i=u v_i$, we have
\[
 \sum_z C_z=\langle v_i,S_*v_i\rangle=u b_i,\qquad
 \sum_z z C_z=a_i .
\]
For the second equality use $S_2T_2S_2=T_2^{-1}S_2T_2^{-1}$
and $T_2v_i=v_i$, with $S_*v_i$ also fixed by $T_2$.
Thus $2C_{\pm1}=b_i\pm a_i$ for type $0$, and
$2C_{\pm\sqrt{-1}}=-b_i$ for type $X$.

There can be no label common to these supports for
the two characters. In fact the odd diagonals act by
signed permutations, preserving each pair since the
twists have order dividing four. A shared label cannot
be fixed up to sign by all these diagonals since its
two characters would agree. Hence a shared pair would
be a single orbit affording exactly the two nontrivial
characters, with no fixed vector. By
\eqref{eq:staticparity} and the observations following
it, all the $\widehat{q_Y}_i$ on this pair are even.
On a transitive pair the two products
$r_i(Y)(Sv_i)_Y$ agree, as both vectors transform
by $\chi_i$. Thus $2C_z=\pm\widehat{q_Y}_i$ is even.
But one of the two discriminants is $17,65$ or $145$,
with $h_i\ge3$ by the first Pell solutions
$(33,8),(129,16),(289,24)$ respectively.
For this character $a_i$ is even and $b_i$ is a
unit at two, a contradiction.

It follows that at every label of either support
$|(S_2)_{Y,1}|=1/4$. Indeed decompose the vacuum
in the four Fourier vectors. The constant vector
has image supported over $1,g$ and type $1$ is
fixed by $S_2$. Now $v_2(q_Y)\le-2$. To see this
use $S_2 e_Y=S_*^{-1}S e_Y$. The latter full
$S$-column divided by $q_Y$ consists of algebraic
integers by Verlinde, and $S_*^{-1}$ is integral
at two by Theorem~\ref{thm:localintegral}.
Here $(S_2)_{1,Y}=(S_2)_{Y,1}$ by symmetry of
$ST^lS$ and the formula at $l$ above.
Thus some $m_c^-(Y)$ is nonzero.

In particular the signed action on each pair
contains a fixed vector and $\chi_i$. It is transitive
since $r_i$ is nonzero on both labels. The restriction
of the vacuum column to this pair has zero component
on the fixed vector, by $S A_0=(I(1)+I(g))/2$
and averaging the vacuum over the odd diagonals.
Thus $q_Y$ transforms by $\chi_i$ alone, so it is a
positive rational multiple of $\sqrt{d_i}$.
We have $v_2(q_Y)=-2$ by \eqref{eq:staticparity}.
Since $1/q_Y^2$ is a formal codegree of the center,
$1/q_Y$ is integral. Squarefreeness of $d_i$ now gives
\[
 q_Y=1/(4n\sqrt{d_i}),\qquad n\in\Z_{>0}\text{ odd}.
\]
Finally $|2C_z|=|\widehat{q_Y}_i|=4q_Y$ by transitivity,
which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:freestatic}]
For each character put $R_i=-\delta_i/2-\widehat y_i$.
Then
\[
             \left|\sum_i R_i-\tfrac12\right|
             \le 2/F+4\sqrt{3/F}<10^{-6}.
\]
In each row the character of type $1$ has value $-1$
at two, so its term vanishes. By
Lemma~\ref{lem:staticpair} the two remaining terms
are of the form
\[
           \frac{\pm1}{m\sqrt5},\qquad
           \frac{\pm1}{n\sqrt d},\qquad
 d\in\{17,65,145\},\quad m,n\text{ odd positive}.
\]
Since $1/\sqrt{17}<.243$, the first term must be
$1/\sqrt5$. For the second we would need
$.05278<1/(n\sqrt d)<.05280$. On squaring, the
interval for $n$ lies strictly between $4$ and $5$,
$2$ and $3$, or $1$ and $2$, respectively.
\end{proof}
\section{Descent at four free pairs}
\label{sec:freedescent}
\begin{theorem}\label{thm:freedescent}
Let the Grothendieck ring be commutative of rank
eight, with trivial universal grading and precisely
two lines acting freely. Suppose that $[K:\Q]=4$
and no proper fusion subcategory has a nonintegral
simple dimension. Then there is a positive spherical
conjugate.
\end{theorem}

The difficulty is that the reciprocal of one of the
other three signed lengths might be arbitrarily
small. When the pointed associator is nontrivial,
the trace-one second rotation belongs to the
\emph{other} list. We will use the two lists together.
We first record a consequence of equality in the
second rotation estimate.

\subsection{Equality at five}
\begin{lemma}\label{lem:freeresonance}
Take $\delta=-1$. Suppose the negative signed list
has table
\[
       X^2=1+X,\quad Y^2=\pm1,\quad Z=XY ,
\]
where the representatives have been given signs if
necessary. Then
\[
                     \sqrt5\,\widehat q_5\in\tfrac12\Z .
\]
The same conclusion, with $p$ for $q$, holds in the
positive setting of Section~\ref{sec:freeminus}.
\end{lemma}
\begin{proof}
Use the sphericalization in the first case, and the
category itself in the second. Write $\ell=4,2$,
respectively, so that $S_{1R}=h_R/\ell$ on the
four negative labels, where
\[
  \chi_R(X)=x_\pm=(1\pm\sqrt5)/2,\qquad
              h_R=(5\mp\sqrt5)/20 .
\]
Each root occurs twice. Take $e^-$ to be the three
indicator differences divided by two, using the same
choices of signs. For the sphericalization use the
indicators on the positive lifts. The second rotation
has entries $y_R=h_R(1+e^-\cdot\chi_R)$ as before,
using just the three nonunit values in the dot product.
Indeed the two lifts of a simple have opposite
indicators, giving the extra factor of two in this
formula by \cite[Lemma~7.1]{R7} and its proof. This
also gives the translated entries and $y_R\in K$.
The trace $\Tr_K y_R$ is one. To see this directly,
in the sphericalization sum the four signed positive
columns of $S$, then apply $ST^2$. The first sum
is the combination of inductions in
Section~\ref{sec:freefour}, and $T^2$ negates just
the two terms over $g,\varepsilon g$. The resulting
sum of columns of $V=ST^2S$ is the sum of the
signed negative positions. With two lines use
\eqref{eq:freeAB}.

A nonzero repeated column modulo two forces a
nonzero indicator difference, just as in
Lemma~\ref{lem:freemean}. More precisely it suffices
that one coefficient on that column in a product
$TT^*$ be odd in the quotient. For the
sphericalization use the relative center of the
positive lift of $g$. Odd total multiplicity on
the orbit, including sign translates, again gives
a self-dual lift. Tensoring by the central lift of
$g$ multiplies the indicator by $-1$, and tensoring
by the sign changes both indicators simultaneously.
The comparison of rotation lines in that lemma
uses only the pivotal structures carried by these
central lines and the forgetful functor. This part
does not require pseudo-unitarity. Thus $|e_X^-|=1$.
The trace condition gives $e_Y^-=0$ on real rows,
and the skew positions have zero indicators.
Projection of $V$ at five gives
\[
                 (1-2e_X^-)^2+4(e_Z^-)^2\le1 .
\]
Hence $e^-=(1,0,0)$, and $y_R=(5\pm\sqrt5)/20$.

Let $v$ be the unit Fourier vector of the vacuum
orbit at five and $b$ the vector on the negative
labels with entries $\pm 1/2$ according to $x_\pm$.
Compress $S,V$ between twist-one vectors of this
diagonal type. These two compressions $S',V'$ are
commuting Hermitian operators. On the odd part the
two compressions are proportional by the sign
$\eta(2)=-1$, where $\eta$ is the character at five,
and on the dyadic part use the simultaneous
projections of Lemma~\ref{li:shell}. Both norms
are at most $1/\sqrt5$. By the entries just obtained
$\sqrt5 V'v=b$, so $\sqrt5 V'b=v$. It follows that
\[
           \widehat q_5/\ell
          =\langle v,S'v\rangle=\langle b,S'b\rangle ,
\]
using $p$ in the second setting. At a fixed negative
column $R'$ let $k_{R'}$ be its integer coefficient
on $X$ after forgetting and projecting to the
negative order. Its unit coefficient is one.
Summing with sign over $R$ removes the $Y,Z$ terms,
and gives $(2k_{R'}-1)/(\ell\sqrt5)$.
Consequently $2\sqrt5\widehat q_5=\sum_{R'}\pm k_{R'}$
with the signs of $b$.
\end{proof}

\subsection{The two small conjugates}
For the trivial pointed associator descent was proved
in Theorem~\ref{thm:freefourplus}. Take henceforth
$\delta=-1$ and transport to maximize $G$, using
place zero as before. In the positive signed order
put $\alpha=G/F$. We assume there is no positive
spherical conjugate. As in Lemma~\ref{lem:fouralpha}
the four values of $\alpha$ are distinct with
$\alpha_0<1$ least. For a shift $i$ write
\[
   L_i=\Tr_K(q\,i(\alpha)),\qquad
   H_i=\Tr_K(p\,i(\alpha)),\qquad U_i=G/i(G).
\]
Both traces are positive integers. Indeed the order
contains all the $i(\alpha)$, by simultaneous induction.
It also contains $U_i$ as a unit. At a shift of order
two $L_i=\Tr_K(p U_i)$. In the negative signed
order the columns corresponding to $\alpha,U_i$
have values
\[
       \beta_R=\chi_R(L),\qquad H_R/i(H_R)
\]
at the four labels $R$ of that order, using the
notation of \cite[Lemma~2.1]{R7}. The two projections
of each column agree modulo two on the common basis.
Each has unit coefficient one, since freeness rules
out both lifts over $g$. In particular $\beta_R$ are
totally positive, with $\sum_R h_R\beta_R=1$.

There are two values of $\alpha$ on each side of one.
Indeed the argument of Proposition~\ref{prop:p4cycdesc}
for the number on each side uses just the integrality
of $L_i,H_i$ and the minimum conditions. Let $x,s$
be the sums of $q,p$ at the two small values.
For a shift exchanging the two sets,
\[
 H_i-L_i=\Tr_K\big(q(\alpha-1)(i(\alpha)-1)\big)<0.
\]
Use the proof of \eqref{eq:p4cross}--\eqref{eq:p4LP}
and its cyclic version in Proposition~\ref{prop:p4cycdesc}
with one in place of four. The first step now gives
$x>1/2$, so that the required convex combination
still exists. Explicitly, $q_1=x-q_0$ at the other
small place is at least either remaining weight,
since their sum is $1-x$ and each is at least $q_0$.
We obtain
\begin{equation}\label{eq:freexc}
 x-s>(1-x)/x,\quad x>(\sqrt5-1)/2,\qquad
                    |\widehat q_\eta|\ge 2x-1>.236
\end{equation}
at all three nonconstant characters in the biquadratic
case, and at both faithful characters in the cyclic
case.

For a character of conductor $d$ put
$P=|\widehat p|$, $Q=|\widehat q|$, and use
$h_R=1/H_R$, $y_R$ as in Lemma~\ref{lem:freeresonance},
for any negative signed list. On the positive signed
list put $y=q\sum e_j^+ a_j$ with the three means
of indicators and the three signed dimension entries.
Then $\Tr_K y=0$ and $|y_i|\le\sqrt{3q_i}$ at each
place. We record the bounds we need, following
Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}. Use an overline
on a squared modulus to denote the average over $R$.
\begin{align}
 dP^2&\le4(d,2),&
  \sqrt d\, Q/2&\le 2-dP^2/4,\label{eq:freepr}\\
 d\big(Q^2+\overline{|\widehat h_R|^2}\big)&\le4(d,4),&
 d\big(Q^2+2P^2+\overline{|\widehat h_R|^2}\big)&\le16 .
 \label{eq:freecosts}
\end{align}
At even $d$ we have
\begin{equation}\label{eq:freeV}
 d\left(
 |\widehat q/2+\xi\widehat y|^2+
 P^2/2+\overline{|\widehat h_R/2+\xi\widehat y_R|^2}
 \right)\le4\qquad (|\xi|=1).
\end{equation}
This uses $2S+\xi V$ from the raw vacuum Fourier
vector. In particular averaging over both signs
adds $4\overline{|\widehat y_R|^2}$ inside the second
bound of \eqref{eq:freecosts}. The bound
\eqref{eq:freeV} holds also for $d=5,\xi=1$, and
at every even conductor we use
$\sqrt d (Q/2+|\widehat y|)\le 2-dP^2/4$ by the
two-layer estimate.

These bounds already restrict $K$ to $25$ biquadratic
and $10$ cyclic fields. Indeed all three biquadratic
conductors and each cyclic faithful conductor are below
$288$. For the biquadratic case use
\[
  x\le\tfrac12+\min_d\sqrt{(d,4)/d},\qquad
  s\ge\tfrac12-\max_d\sqrt{(d,2)/d}.
\]
In the cyclic case with faithful conductor $b$, use
$x\le\tfrac12+\sqrt{(b,4)/b}$ and for adjacent small
places $s\ge\tfrac12-\sqrt{2(b,2)/b}$. For opposite
small places $x\le 2\sqrt{(b,4)/b}+2q_0$ with
$q_0\le(4/\disc K)^{1/3}$. Apply \eqref{eq:freexc}
as in \rankfile{checks/freedescent.py}{\texttt{freedescent.py}}. We count both fields
at conductors $40,80,80$.

\paragraph{A small reciprocal.}
Suppose $q_j\le10^{-8}$ at a second place $j$.
If $j$ has order two, the conductor at its fixed
quadratic field is eight or twelve, by
\eqref{eq:freecosts}. In the cyclic case this requires
eight and $b=16,48,80$ by the field test.
For $j$ of order four the faithful
modulus is at least $(1-4\cdot10^{-8})/\sqrt2$,
by taking the sum or difference of its real and
imaginary parts. Thus $b=16,20$.

In the cyclic case at quadratic conductor eight the
negative list must contain a quartic orbit. We prove
this by restricting the shorter orbits.

\subsection{Parity of the negative translations}
\begin{lemma}\label{lem:freeparity}
Suppose the negative signed list consists of rational
entries and quadratic pairs of discriminants in
$\{5,8,12\}$. Then $U_i\equiv1$ modulo twice the
positive signed order for every $i$, unless the
negative signed order is the one in
Lemma~\ref{lem:freeresonance}.
\end{lemma}
\begin{proof}
It suffices to work on the negative list. The
translation unit minus one has unit coefficient zero
and squared length
\[
              \frac12\sum_{\text{switched pairs}}t^2
\]
with $t=\sqrt u-1/\sqrt u$ as in
Section~\ref{sec:freeminus}, counting repetitions.
Indeed on a switched pair the values of the unit are
$u,1/u$ and the weights are $1/(2(1+u))$ and
$u/(2(1+u))$. A multiple of four in this formula
means all three coefficients are even.

First consider a pair occurring once. Use its $v,n$
as in the proof of Proposition~\ref{prop:freeH}
and the following paragraph on distinct lengths.
Write $b=e^-\cdot n$. Then $e^-\cdot v=0$, and
\eqref{eq:freeV} gives
\[
 \frac{t/2+|t-2b|}{\sqrt{t^2+4}}\le\sqrt{8/d}
                      \quad (d=8,12),\qquad
 \frac{|3t/2-2b|}{\sqrt{t^2+4}}\le\sqrt{8/5}
                      \quad (d=5).
\]
Here $|b|\le\sqrt6$. The first three columns below
give the resulting short calculation. Take powers
of the fundamental totally positive unit until the
lower bound $(3t/2-2\sqrt6)/\sqrt{t^2+4}$ is too
large.
\[
\begin{array}{c|c|l|l}
 d& u_{\min}&t& \text{after the row test below}\\\hline
 5&(3+\sqrt5)/2&1,\sqrt5,4,3\sqrt5,11,8\sqrt5&1,4,11\\
 8&3+\sqrt8&2,4\sqrt2&4\sqrt2\\
 12&2+\sqrt3&\sqrt2,\sqrt{12},5\sqrt2&\text{none}
\end{array}
\]

At five use $(t^2+4)/5\in\Z$ from the squared length
of the difference of rows. At twelve the difference
$\sqrt{t^2+4}\,n$ has coordinates in $2\sqrt3\Z$,
excluding $\sqrt{12}$ by squared length. For
$t=\sqrt2$ the vector $n$ is $\sqrt2$ times a
coordinate, so $|t-2b|\ge t$, impossible. The last
possibility at twelve has integral $v$ by the
odd-prime splitting argument and the three squares
argument in Lemma~\ref{lem:freev}, since there is
no different pair remaining with that discriminant.
Thus it has the diagonal action in that proof,
as $t$ is not integral. This gives $|b|\le\sqrt2$,
too small.

At eight, $t=2$ has lengths supported at two, so
$v$ is integral. The diagonal action is impossible,
and the other two rows with $Y=-Z$ give integral
$t'$ with the same parity as $t$, as in
Lemma~\ref{lem:freev}. In fact $t'$ is zero or
four up to sign. Thus both coefficients
$(t\pm t')/2$ are odd. Both $e_Y^-,e_Z^-$ are signs
by the repeated column test, so $b$ is even and
$|t-2b|\ge2$, impossible. For later use, $t=4\sqrt2$
has integral $v$ too and requires the diagonal action.

At five the pair with $t$ odd gives two different
primitive third roots as residues of the simultaneous
translation unit switching five. Such a pair cannot
be accompanied by a pair with both residues one,
by the singleton idempotent argument of
Lemma~\ref{lem:freev}. If one and eleven both occur,
$v$ for one is integral since $n$ is integral by
the difference of the two rows, and $2v$ is integral
by their sum. Now $b,b'$ are the sum and difference
of two entries of $e^-$ up to signs. For $b=0$
the contribution to \eqref{eq:freeV} before multiplying
by five is at least
\[
                 \frac{1.5^2}{10}+\frac{12.5^2}{250}
                          >4/5 .
\]
For $b\ne0$, $|b'|\le1$, and $14.5^2/250>4/5$.
Thus each pair occurring once contributes a multiple
of four to the squared length.

Finally take two copies of the same pair. Average the
rows at each length. Their nonunit part is then
$\sqrt u\,n,-n/\sqrt u$ with $\|n\|=1$ by the
two spectral projections of the unit. The preceding
bounds now have $2/\sqrt d$ on the right and
$|b|\le\sqrt3$. This leaves $t^2=1,5,16$ at five,
four at eight, and two or twelve at twelve.
For $t^2=2,5$ the trace calculation in
Proposition~\ref{prop:freeN} again
gives a contradiction. It uses only the signed
order, $\Tr_K y_R=1$ and the repeated column test.
The case $t^2=1$ gives the table of
Lemma~\ref{lem:freeresonance} by that same proof.
In all other cases the norm test applies.
\end{proof}

In particular, in the cyclic case of quadratic
conductor eight, a shorter negative list would give
$G/\sigma G\equiv1\bmod 2$ for a generator $\sigma$.
But the inertia calculation at sixteen in
Lemma~\ref{lem:p4cycd} applies to $G$, whose norm
has odd valuation there. Thus the negative list
is quartic as asserted.

\subsection{Bounding a quartic negative list}
For the conductors in the table below, suppose $H$
has four different conjugates on the negative signed
list. We apply the pair estimate
\eqref{eq:free4pair} to this list with $h=1/H$ and
its own $y_R$. For the quadratic character of
conductor five use
\eqref{eq:freeV} with the plus sign. The trace-one
identity for $y_R$ and projection onto the two rows
are unchanged. Thus after placing the largest $H$
first all other lengths are below $100$.

Here are the lower bounds we use on
$(Q,P,|\widehat q/2+\widehat y|)$, in thousandths.
Each block of three numbers is in the given order
of conductors. For a cyclic field the last entry
of each block also applies to its conjugate mode.
\begin{equation}\label{eq:freetable}
\begin{array}{c|rrr|rrr|rrr}
  (d_1,d_2,d_3)&\multicolumn{3}{c|}{Q}
        &\multicolumn{3}{c|}{P}
        &\multicolumn{3}{c}{|\widehat q/2+\widehat y|}\\\hline
 (8,b,b),\ j=2&999&230&230&0&220&220&490&0&0\\
 (8,16,16),\ j=1&0&706&706&0&0&0&0&350&350\\
 (8,12,24)&999&590&590&340&0&0&490&0&0\\
 (8,12,24)&590&999&590&0&275&0&0&490&0\\
 (5,8,40)&600&999&600&360&510&60&260&490&260
\end{array}
\end{equation}
In the cyclic rows label the second small reciprocal
by $2$ for an involution, by $1$ for a generator.
In the former case $P$ on the faithful mode is at
least $p_2-p_0>.22$ by \eqref{eq:freepr} on the
quadratic mode. Use \eqref{eq:freexc} for $Q$ on
the faithful mode. In both cases the sum of
$q/2+y$ on the two small reciprocal positions has
absolute value less than $.0004$, while its full
trace is $1/2$. Take the quadratic coefficient or
the sum of the real and imaginary parts of a faithful
coefficient with suitable signs. This proves the
first two rows. We will justify the last three rows
when they are used.

By \eqref{eq:freeV} and these bounds the sum of the
three upper bounds on $|\widehat h/2+\widehat y_R|$
is below $1.461$, using
$\sqrt{4/d-P^2/2-|\widehat q/2+\widehat y|^2}$.
Inversion gives
\[
             .039<6/H+4\sqrt{3/H}
\]
at the largest $H$, hence $H<10^5$ and $N_K(H)<10^{11}$.
The signed calculation in \rankfile{checks/freedescent.py}{\texttt{freedescent.py}}
leaves just the first two rows, and just $b=16$,
with
\begin{equation}\label{eq:free16}
 |\widehat h_{16}|^2\ge1/4,\qquad
                      U_2\equiv1\bmod 2 B_s .
\end{equation}
Here $B_s$ is the positive signed order. For the
congruence use the negative order and reduce its
translation at the involution. The actual nonunit
coordinates there are $(2,0,4)$ or $(2,2,2)$
up to signed permutations.

\subsection{Where a second reciprocal can be small}
For the inequalities below,
\rankfile{checks/freetail.py}{\texttt{freetail.py}}
performs the interval subdivisions.

\paragraph{An adjacent pair in a cyclic field.}
Suppose $q_0,q_1\le10^{-8}$, with the indices cyclic.
The two other weights are greater than $.11$. Indeed
\eqref{eq:freecosts} bounds $(q_2-q_0)^2+(q_3-q_1)^2$
by $.8$ at twenty and by $.75$ at sixteen, using
\eqref{eq:free16}. At the faithful mode
$|\widehat p|<.383$ by \eqref{eq:freepr}.
Thus $p_1>.22$ by the sum of the real and imaginary
parts. In particular $\alpha_1$ is the largest
conjugate. The other small value of $\alpha$ must
be at $2$, since the increasing order $0,3,2,1$
is impossible by the cyclic ordering argument in
Proposition~\ref{prop:p4cycdesc}.

Put $x=q_0+q_2$, $s=p_2$, $t=p_1$, $z=p_3$,
$r=q_0/q_1$. The shift by one switches the two
sets, so $1\le H_1<L_1$, with
\[
 \begin{split}
   L_1&=rt+q_1s/q_2+q_2z/q_3+q_3\alpha_0,\\
   H_1&=rt\alpha_0+ts/q_2+sz/q_3+z\alpha_0 .
 \end{split}
\]
Use $0<\alpha_0<s/q_2$, $r\le1$,
$.618<x<.855$ at sixteen and $.618<x<.889$
at twenty. These upper bounds follow from the
two squared bounds just used on $\widehat q$.
With \eqref{eq:freepr}--\eqref{eq:freecosts}
at the faithful mode the interval test gives no
solution.

\paragraph{A pair interchanged by an involution.}
Label $j$ by $2$ and the other two positions by
$1,3$ with $q_1\ge q_3$. Use $x=q_0+q_1$.
In the biquadratic case $x<.910$ since one of the
conductors is at least twenty-four and
\eqref{eq:freexc} applies. In the cyclic case only
sixteen remains, and $x<.935$ follows from
\eqref{eq:free16} on the faithful mode. The estimate
at the character with kernel $\{0,2\}$ gives
$p_2>.22$ by \eqref{eq:freepr}. Hence $\alpha_2$ is
large and the other small value must be at $1$ by
\eqref{eq:freexc}. In particular $x>.618$.
We claim that
\[
      r=q_0/q_2\le.0005\qquad\text{or}\qquad
       r=q_3/q_1,\quad r+1/r\in\Z .
\]
Indeed $U_2$ has values $r,1/r,w,1/w$ with
$w=q_1/q_3$ in $(1,15)$. Its squared length gives
\[
  (q_0+q_2)(r+1/r)+(q_1+q_3)(w+1/w)\in\Z .
\]
The two numbers being averaged are either equal
or quadratic conjugates. In the latter case, if
$r>.0005$, the product of their distances to
this integer is at most $2\cdot10^{-8}\cdot2002^2<1$.
Equality of the two numbers is impossible in the
cyclic field since $U_2$ would be quadratic and the
involution takes it to its inverse. In the
biquadratic field with equality one has
$w=G_0G_3/\sqrt{N_K(G)}$. Thus it is a norm-one
unit in the quadratic field fixed by $3$.

Now put $s=p_1$, $z=p_3$, $t=p_2$. At the shift
by two $1\le H_2<L_2<20$, using
\begin{align}
 L_2&=rt+q_1z/q_3+q_2\alpha_0+q_3s/q_1,
                                      \label{eq:freeL}\\
 H_2&=(1+r)t\alpha_0+(q_1+q_3)sz/(q_1q_3).
                                      \label{eq:freeHL}
\end{align}
Solve \eqref{eq:freeL} for $z$ at each integral
$L_2$, using $t=1-s-z-q_0\alpha_0$.
The interval calculation with $0<\alpha_0<s/q_1$
gives $H_2=1$, excludes the equal-traces alternative,
and yields the following bounds. In the biquadratic
case the subscripts on the discriminants now refer to
the fixing involutions.
\begin{equation}\label{eq:freenarrow}
\begin{array}{c|r|l}
 \text{field or } (d_1,d_2,d_3)& L_2&\text{bounds}\\\hline
 \text{cyclic at sixteen}&2&\\
 (12,8,24)&2& x>.800,\quad t<.325\\
 (12,8,24)&3& x>.845,\quad t<.324,\quad s<.263\\
 (8,12,24)&4& x>.890,\quad t<.361\\
 (5,8,40)&2&.805\le x\le.808,\quad .305\le s\le.312,\\
 &&.227\le t\le.234,\quad .458\le z\le.466
\end{array}
\end{equation}

The cyclic row contradicts \eqref{eq:free16}, since
$L_2=\Tr_K(p U_2)$ would be odd by reduction in the
form $\Tr_K(q\alpha U_2)$. On the other rows the
lower bounds in \eqref{eq:freetable} now follow.
In particular at forty, $|\widehat q_{40}|>.609$
and hence $|\widehat y_{40}|<.012$ by the two-layer
bound. Since $y_0,y_2$ have absolute value below
$.00018$, $|\widehat y_5|<.013$ as well. Use the
calculation at \eqref{eq:free16} to exclude all
quartic negative lists in these fields.

\subsection{Eliminating the last short list}
In the biquadratic rows of \eqref{eq:freenarrow}
no quadratic pair on the negative list can have
discriminant twenty-four or forty. Indeed its
contribution to $\overline{|\widehat h_R|^2}$ at that
mode would be at least $1/3$, by the fundamental
units. But $Q>.59$, contradicting
\eqref{eq:freecosts} since $24(.59^2+1/3)>16$.
Apply Lemma~\ref{lem:freeparity}. Its exception at
five is impossible since
$1.35<\sqrt5|\widehat q_5|<1.40$ in that field.
Therefore $L_2$ is odd, leaving only the third row.

Here at twelve $Q>.68$, $P>.47$, so a pair
with $t^2\ge12$ occurring twice is too costly in
\eqref{eq:freecosts}. The proof of
Lemma~\ref{lem:freeparity} excludes any other
occurrence of twelve. At eight, the single pair
with parameter $4\sqrt2$ would have
$|\widehat h_R|^2=8/9$ and
$|\widehat y_R|^2\ge2/9$ from the diagonal action.
The sign average in \eqref{eq:freeV} is impossible
since
\[
         .999^2+2(.35)^2+4/9+4/9>2 .
\]
Thus the negative list is constant or consists of
two copies of $8\pm4\sqrt2$.

On the constant list $\beta=1$ by AM--GM applied
to its four positive evaluations, whose sum is
four and whose product is a positive integer.
On the other list we have $X^2=1+2X$, $Y^2=\pm1$,
$Z=XY$ as in Proposition~\ref{prop:freeN}. Write
$\beta=1+lX+mY+nZ$. All its evaluations lie in
$\Q(\sqrt2)$ since the coefficients on skew
positions vanish.

In either case the involution $\sigma$ at
position two fixes $\sqrt2$ and hence these
evaluations. In the notation
of \cite[Lemma~2.1]{R7}, the column
$U_\sigma^{-1}V_\sigma$ giving $\sigma(\alpha)$
in the positive signed order has negative projection
$\beta$, just as the column giving $\alpha$.
Thus $\sigma(\alpha)\equiv\alpha\bmod2B_s$.
If $\alpha\equiv1\bmod2B_s$, then
\[
 H_2-L_2=\Tr_K\big(q(\alpha-1)(\sigma(\alpha)-1)\big)
\]
would be divisible by four, whereas $H_2-L_2=-2$.
This excludes the constant list and gives
$\beta\not\equiv1$ modulo two. The same projections
give $H_2\equiv\|\beta\|^2\bmod2$, so $l+m+n$ is
even. At the two roots
$x=1\pm\sqrt2$ we need $1+lx>|m+nx|$.
These inequalities give $0\le l\le2$ and, after
the two parity conditions, just $1+X\pm Z$ with
$Y^2=1$. Indeed for $l=0,2$ the two bounds have
product one, forcing $m=n=0$ by the norm. At $l=1$
subtraction gives $|n|\le1$ and the smaller bound
then gives $m=0$.

Finally compress $\sqrt8 S$ from the vacuum
Fourier vector and the corresponding ordinary
minus vector of \cite[proof of Lemma~7.3]{R7} to these two
positions and the signed negative labels.
These are orthogonal unit vectors in twist one
of the same quadratic diagonal type. On the
negative labels the two columns use $h_R$ and
$h_R\beta_R$ respectively, by simultaneous
induction. On one sign of $Y$ the second quantity
equals the first, and on the other it interchanges
the two lengths in the reciprocal. Thus the two
Fourier columns there are orthogonal. After choosing
orthonormal target directions the matrix is, up to
signs,
\[
                 \begin{pmatrix}
                  Q/\sqrt2&P\\
                  P&0\\
                  1/2&0\\
                  0&1/\sqrt2
                 \end{pmatrix}.
\]
Here the ordinary minus vector uses the difference
with its sign translate divided by $\sqrt2$, giving
that factor of $\sqrt2$ in the second column. The
matrix must be contractive. This requires
\[
        (3/4-Q^2/2-P^2)(1/2-P^2)\ge Q^2P^2/2
\]
with both factors nonnegative, impossible for
$Q>.999$, $P>.35$. This rules out the second
small reciprocal in every case.

\paragraph{End of the proof of Theorem~\ref{thm:freedescent}.}
We now have $G_i<10^8$ at all three nondistinguished
places. The derivative argument at \eqref{eq:free4height}
gives $N_K(F)\mid N_K(G)$ and $N_K(G)<10^{96}$.
Use the integral rays as in Theorem~\ref{thm:freefourplus}
with these bounds, imposing \eqref{eq:freexc} and the
projection bounds. The comparison in
\rankfile{checks/freedescent.py}{\texttt{freedescent.py}} has $81$ signed and $46$
ordinary possibilities and no unequal match. This
proves the theorem.\qed%

\section{The two copies of the pair at five}
\label{sec:freefive}

Use the hypotheses of Theorem~\ref{thm:freedescent}
and pass to the positive conjugate. Consider the last
irrational pair in Proposition~\ref{prop:freeN}.
Thus the associator on the lines is nontrivial,
and at $g=-1$ the representatives satisfy
\[
         X^2=1+X,\qquad Y^2=\pm1,\qquad Z=XY.
\]
We first find a Fibonacci element in the \emph{rational}
algebra at $g=1$. Integrality in the given basis is
a separate question. This distinction is important
even when the dimension field and the Frobenius form
are prescribed.

\subsection{The trace form and the two real places}

Write $L=\Q(\sqrt5)$, $\phi=(1+\sqrt5)/2$, and
let $\tau$ be the nonidentity element over $L$.
Keep $A,B$ for the positions in induction of the
unit with $g=1,-1$ respectively. Use the two further
lists over $g$ as in Section~\ref{sec:freecubic}.
All corresponding orders have the parities of the
displayed table. They are commutative, since the
repeated coefficients in a matrix block would be
zero. Their common reduction is
$\F_4[\epsilon]/(\epsilon^2)$, with $X$ generating
the residue field.

\begin{lemma}\label{lem:freefibfield}
For any of these lists having four distinct conjugate
lengths $J$, let $B_J\subset K$ be its order, $p_J=1/J$.
Suppose
\[
                \sqrt5\,|\widehat {p_J}_5|=1 .
\]
There is a unique root $f$ of $f^2=1+f$ perpendicular
to one for the form $\Tr_K(p_J xy)$. It has length one
and lies in the order at two, reducing to $X$.
There are $u\in\Z[f]$, $w^2=1+u^2$ and a unit
$y=u+w$ of $\mathcal O_K$ with
\begin{equation}\label{eq:freeparam}
 K=L(w),\quad n=2+f,\qquad
 J=2nwy=n(1+y^2),\qquad
       J/\tau J=y^2,\qquad uy\in B_J.
\end{equation}
The vectors $1,f,y,fy$ are a rational orthonormal
basis. The ratio of the larger to the smaller
absolute value of $w$ is $\phi^j$, with $3\mid j$.
If $K$ is biquadratic $j$ is even, and otherwise
it is odd. Either $u$ is even and $K$ is unramified
at two, or $u\equiv1\bmod2$ and the relative
quadratic extension has dyadic discriminant exponent
three.
\end{lemma}
\begin{proof}
The simultaneous units in each order are $J/i(J)$.
This follows by using the forgotten translated vacuum
in the relative center, as in
Proposition~\ref{prop:freetwopairs}. By the negative
list their residues modulo two are one for $i$ over
$L$ and $1+X$ otherwise. In particular $X$ modulo
$2B_J$ lifts by Hensel's lemma to a root of the
Fibonacci polynomial. This root lies in
$L\otimes\Q_2$. Indeed $\tau$ fixes the residue of
$J/i(J)$ modulo $2B_J$, since
\[
         \tau(J/i(J))=(J/\tau i(J))/(J/\tau J).
\]
Equivalently, the subalgebra generated by all
translation units and their inverses is $\tau$-stable,
and Hensel lifting can be performed there or by the
convergent iteration in $B_J$ starting at $J/i(J)-1$.
In the latter argument the starting element and its
translate are both in $B_J$ with the same reduction,
so uniqueness of the lifted root applies.
Since two is inert in $L$, the lifted element is one
of the two global roots. Both are therefore in the
order at two.

The traces of the two roots against $p_J$ are zero
and one by hypothesis. Choose $f$ of trace zero.
It reduces to $X$ since the other root has unit
coefficient one. Its square has trace one, and
$p_J+\tau p_J=1/n$ by the two traces. Thus
\[
    R=J/\tau J=1+2x,\quad x\in B_J,\qquad
    J=n(1+R),\qquad T=\frac{(1+R)^2}{4R}=1+x^2/R .
\]
Here $T$ is integral in $L$, totally greater than
one, and $J\tau J=4n^2 T$. It is a $d$-number
since both $J$ and $n$ are. Also
$K=L(\sqrt{T(T-1)})$ by the equation for $R$.

The norm of $T-1$ is a square. Indeed the square
class of $\disc K$ is that of $N_L(T(T-1))$ by
the relative discriminant, and also that of
$N_L(T)$ by $N_K(J)=\disc(K)[\mathcal O_K:B_J]^2$.
Every odd prime ideal has even valuation on $T-1$.
At five this follows from the norm. At any other odd
prime an odd valuation would ramify $K/L$ at a place
where $J\tau J$ is a unit. All places over that prime
have the same valuation on $T$, contradicting the
index formula. At two an odd valuation would give
relative discriminant exponent three and
$v_2(N_K(J))=4$, again impossible. Here one divides
the radicand by an even power of two and uses the
Eisenstein quadratic polynomial. Now $L$ has class
number one by the Minkowski bound, and its totally
positive units are squares. Thus $T-1=u^2$ with
$u\in\Z[f]$.

Take $y=x/u$, $w=y-u$. These give \eqref{eq:freeparam}.
The weighted relative trace of $y$ is zero, since
$\tau y=-1/y$. This proves the orthonormality.
For $\sigma$ interchanging the places of $L$, put
$\rho=w/\sigma w$. It belongs to $L$ and is a unit
by the $d$-number property. We have
\[
          J/\sigma J=f^2\big(1+(u-\rho\sigma u)y\big).
\]
Reducing in $\mathcal O_K$ at two gives
$u\equiv\rho\sigma u$, since $f^2\equiv 1+X$ and
$y$ is a unit. In $1+u^2=\rho^2(1+(\sigma u)^2)$
we obtain $\rho\equiv1\bmod2$, and $u$ is fixed
modulo two. Hence $3\mid j$. The sign of the norm
of $\rho$ is determined by $\sigma^2 w=\pm w$,
giving the parity of $j$. For even $u$ use the
integral element $(1+w)/2$ with unit discriminant
at two. For $u\equiv1\bmod2$ the valuation of $T$
is one, giving the asserted relative discriminant.
\end{proof}

\begin{proposition}\label{prop:free5all}
On $A$ the hypothesis of Lemma~\ref{lem:freefibfield}
holds, and $j>0$. On either list over $g$ the
lengths are $5\pm\sqrt5$ twice each, or four distinct
conjugates satisfying the same hypothesis.
\end{proposition}
\begin{proof}
The dyadic lifting argument at the beginning of that
lemma applies already to $A$. Thus $\sqrt5\widehat p_5$
is odd at two, since $\sqrt5=2\phi-1$ and
$\Tr_K p=1$. By Lemma~\ref{lem:freeresonance} it
is an odd integer, and \eqref{eq:freequadraticcost}
bounds its square by three. Hence its value is
$c=\pm1$. If $j=0$ then $\rho=\pm1$ and $u^2$ is
rational. Taking either $\sigma$ or $\tau\sigma$
gives $F/\sigma F=f^2$ in the positive order.
Then $f$ is integral in the basis, hence a signed
coordinate. Its dimension must have absolute value
greater than one, so the sign is positive. This
would lift to a Fibonacci object as in the proof
of Theorem~\ref{thm:freefourodd}.

In the proof of Lemma~\ref{lem:freeresonance}
the compressed $S$-matrix on $v,b$ is now
\[
              \frac1{2\sqrt5}
              \begin{pmatrix}c&-1\\-1&c\end{pmatrix}.
\]
Thus $v-cb$ attains the bound for $S$, and $S(v-cb)$
is supported at twists dividing five. Indeed
the compression is supported at level five there
and equality at the unramified primes requires
invariance, by the local projections of
Lemma~\ref{li:shell}.
For a label $W$ over $g$ of quotient codegree $J$,
therefore,
\[
  \widehat{(1/J)}_5/4=(Sv)_W=c(Sb)_W
                    = c(2k_W+1)/(4\sqrt5)
\]
for an integer $k_W$. Use the same signed sum as
in Lemma~\ref{lem:freeresonance} with unit coefficient
$-1$, since $g$ occurs once and the unit is absent.
The left side has absolute value at most $1/4$
by \eqref{eq:freefourtrace}. This proves the
assertion, since a quadratic entry with this
coefficient has $J=5\pm\sqrt5$.
\end{proof}

\paragraph{The two positions over the line.}
The duality translations in the relative center are
$h_X=1$ and $h_Y=h_Z\ne1$. The first and the
nonidentity statements follow from $e^-=(1,0,0)$
as in Proposition~\ref{prop:freetwopairs}. The product
of the three translations is one since the mixed
coefficient is odd and every projected order is
commutative. If all representatives in the category
are self-dual then $h_Y=h_Z=z$ and both additional
orders have two skew positions. Otherwise $Y,Z$
are skew in $B$, and exactly one additional order
has two skew positions. An order with two skew
positions has no quartic orbit as its rows are not
all real. Thus its lengths are $5\pm\sqrt5$.
In particular, if both additional orders have these
lengths then
\begin{equation}\label{eq:freeodd}
                         F/\tau F\in1+4B_o .
\end{equation}
Indeed all three other projections of the translation
unit are one. Thus $uy$ is even and $K$ is unramified
at two.

\subsection{A column of squared length two}
We use the following elementary test to distinguish
a signed coordinate from a rational unit vector. In
the order of Lemma~\ref{lem:freefibfield} suppose
there is an integral combination $r$ of two of the
three nonunit basis elements, with coefficients
$\pm1$, perpendicular to $f$. Then
\[
                   r=\gamma y,\qquad \gamma=\pm1\pm f.
\]
Indeed $\gamma$ lies in $L$ by orthogonality to
$1,f$. It is integral since $y$ is a unit, and its
two integral coefficients have squared sum two.
Now $\gamma^2=r^2/R$ belongs to the order. This
gives $f$ or $3f$ in the order. If $f$ itself is
not integral in the basis, then $\gamma=\pm(1+f)$,
and after signs and ordering one has
\begin{equation}\label{eq:free3rot}
 \begin{split}
  3X&=f+2(f-1)y,\\
  3Y&=2f+(2+f)y,\\
  3Z&=-2f+(1+2f)y .
 \end{split}
\end{equation}
In fact take $r=Y+Z=(1+f)y$ and
$3f=X+2Y-2Z$, using the integral triples of
squared length nine. The vector $(1-f)y$ equals
$\pm(-4X+Y-Z)/3$ by orthogonality. In case of
the opposite sign replace $Y,Z$ by $-Z,-Y$,
and $y,u,w$ by their negatives.

\begin{lemma}\label{lem:free3rot}
Suppose the test applies to $A$. In the absence
of a Fibonacci object its positive quotient
has tensor
\begin{equation}\label{eq:free3tensor}
             (1,2,2,5,7,8,16,20,24,30)
\end{equation}
in the ordering of Theorem~\ref{thm:freefourplus}.
Its dimension field is $\Q(\sqrt5,\sqrt2)$, and
$F=2nwy$ with $f=\phi$, $u=\phi^6$,
$w=3\sqrt2\phi^3$, $y=u+w$.
\end{lemma}
\begin{proof}
A coordinate would lift to a Fibonacci object.
Use \eqref{eq:free3rot} before taking positive
signs. A dimension $d=(A_0+B_0 y)/3$ in that
display divides $D=2n(1+y^2)$ by \cite{BSP}.
Thus $d$ divides $2n(A_0^2+B_0^2)$ by multiplying
by $B_0^2$. The three absolute norms of $A_0^2+B_0^2$
from $L$ are $45,81,45$. Write $u=v+t f$,
$N=v^2+vt-t^2$ and let $a,b$ be the signed norms
from $K$ of the first two dimensions. Since
$N_{K/L}(3d)=A_0^2-B_0^2+2A_0 B_0 u$, we get
\[
 81a=16N-36v-68t-11,\qquad
 81b=-80N-20t+1 .
\]
Use $a\mid400\cdot45^2$, $b\mid400\cdot81^2$.
The second equation gives $b=1,81,6561$.
Substitution in the norm equation, as in
\rankfile{checks/freefive.py}{\texttt{freefive.py}}, leaves $(v,t)=(13,-8)$ or
$(-5,-8)$. In the first case direct multiplication
gives $Z^2=1-2Z$. Its pair and the two lines
therefore give a proper subcategory with a nonintegral
simple dimension. In the second case take positive
signs, changing $u,w,y$ simultaneously to their
negatives. The leading place has $f=\phi$, by
comparison of the four lengths. In the positive
quotient the dimension entries are now
\begin{equation}\label{eq:free3positive}
 \frac13\big(-f+2(f-1)y,\ -2f+(2+f)y,\ 2f+(1+2f)y\big).
\end{equation}
Their triple unit coefficients give
\eqref{eq:free3tensor}.
\end{proof}

\begin{corollary}\label{cor:free3rot}
The pairs of $Y,Z$ are exchanged internally by
duality. One additional list is a quartic orbit.
If the line has a central lift then the tensor of
the positive quotient is \eqref{eq:free3tensor}.
\end{corollary}
\paragraph{Proof of Corollary~\ref{cor:free3rot}.}
If $Y,Z$ are self-dual, then $e^+$ has exactly
two nonzero entries, of modulus one. The corresponding
vector in the positive order is orthogonal to $f$,
since the bound on $V$ at five is exhausted on $B$.
Indeed its transform is a nonzero scalar times
its pairing with $\sqrt5$. This gives
Lemma~\ref{lem:free3rot}, impossible by
\eqref{eq:freeodd}.

Suppose there is a central lift $G$ of $g$. It is
a scalar label over $g$ with length $F$, hence in
the quartic orbit. Use the inserted second rotation
of Lemma~\ref{lem:psignedrotation}, with the lift
in the reverse pointed double chosen to target
this orbit. Its normalized class on that projection
is $\pm Y\pm Z$. Indeed each coefficient is a sign
exactly on the positions with the prescribed
duality translation. As $h_Y=h_Z$ is over $g$,
just these two occur, on the real projection.
The skew projection has no such class. Equivalently
the line paired in the insertion is the duality
translation on those orbits. In the real projection
the vector is perpendicular to $f$ by the same
saturation at five. For clarity, compression on
the odd part at five already has norm at most
$1/\sqrt5$, retaining every dyadic twist, by Bruhat.
Thus the $V$-column at $v$ vanishes on $I(g)$.
For each real label $W$ the entries from the vacuum
translates, after multiplying by the fixed square
root of the twist, are the translates of the normalized
entry by insertion in the original category. Its
Fourier coefficient at five is therefore zero.

The real projection is the positive quotient up to
choices of signs. In fact in the relative center the
central lift gives a tensor section of forgetting,
using its crossing on all objects, so either character
on the extra line over the unit gives the same products
on these chosen lifts. The order containing the
dimension row at $G$ is the positive one under this
identification. Apply Lemma~\ref{lem:free3rot}.

It remains to see that a quartic orbit occurs even
without the lift. Suppose both lists are short.
Then \eqref{eq:freeodd} holds. The next argument
excludes this possibility and more generally
excludes odd conductor.

\paragraph{Odd conductor.}
For a length $J$ in Lemma~\ref{lem:freefibfield}
write $W_0,W_1$ for the absolute values of $w$
at the two places of $L$, in order of decreasing
size. Let $v_i=\sqrt{1-1/W_i^2}$. The two
nontrivial-over-$L$ coefficients of $1/(2J)$
have moduli
\begin{equation}\label{eq:free5p}
         |h_0 v_0\pm\iota h_1 v_1|,
 \qquad \{h_0,h_1\}=
 \left\{\frac{1-1/\sqrt5}4,\frac{1+1/\sqrt5}4\right\}
\end{equation}
by \eqref{eq:freeparam}, with $\iota=1$ or $i$ as
$K$ is biquadratic or cyclic and with the association
of signs to characters determined by the embeddings.
For $A$ use the upper bounds $1/\sqrt d$.
If $j>0$, then $v_0\ge\sqrt{1-\phi^{-6}}$
and $h_0$ must be the smaller weight. Indeed the
larger one would give $h_0v_0>.351$ whereas
the cyclic bound is at most $1/\sqrt{15}$, and
in the biquadratic case the average of the two
bounds is at most $(1+1/\sqrt5)/(2\sqrt8)$.
In the latter case write $d,5d$ for the other
conductors with $5\nmid d$.

Suppose $K$ has odd conductor and $Y,Z$ are
exchanged with their translates by duality.
Then $e^+=0$. Use the sharper $3/(4\sqrt d)$
in \eqref{eq:free5p} for $A$, by \eqref{eq:p4odd}.
As in Proposition~\ref{prop:frodd} this leaves
only fifteen or the pair $13,65$. If one of the
lists over $g$ were quartic, apply \eqref{eq:frfourth}
at its twist with $P_\chi,K_\chi$ given by
\eqref{eq:free5p} for $F,J$ respectively. That
proof uses only the two orbits. If $W_0=W_1$ in
the latter list then $|u|\ge2$ since $u$ is even
and rational or a multiple of $\sqrt5$. One of
the two moduli is at least $1/\sqrt5$ in the
biquadratic case, and this equality of the roots
is impossible cyclically. Otherwise at fifteen
both $|P_\chi|,|K_\chi|$ are greater than $.134$,
impossible by \eqref{eq:frfourth}. At thirteen and
sixty-five the two $\sqrt d\,|P_\chi|$ are greater
than $.53$ as in Proposition~\ref{prop:frodd},
so the sum of the two $|K_\chi|$ is below $.195$.
It is at least $(1-1/\sqrt5)\sqrt{1-\phi^{-6}}/2$
by \eqref{eq:free5p}.

We are left with two short lists. Let $l$ be three
or thirteen respectively. As in the last paragraph
of Proposition~\ref{prop:frodd}, for a label of twist
order divisible by $l$ use its product with the unit
of the reverse pointed double. Its restriction to
the relative center vanishes on all three other
orders, since their codegrees are prime to $l$.
The four coefficients in each free orbit agree.
Hence its dimension downstairs is divisible by
four. By \eqref{eq:freeparam}, $v_2(D)=2$, so the
modular codegree is a dyadic unit. The dyadic
invariance argument there now applies verbatim to
the two vacuum Fourier vectors. It forces second
entries of nonzero modulus $|P_\chi|$, contrary
to $e^+=0$.
\hfill$\square$

\begin{proposition}\label{prop:free5fields}
The possible dimension fields in this case are
$\Q(\sqrt5,\sqrt2)$, $\Q(\sqrt5,\sqrt6)$ and
the cyclic quartic field of conductor forty.
\end{proposition}
\begin{proof}
The dyadic part of the two conductors in
\eqref{eq:free5p} is eight by
Lemma~\ref{lem:freefibfield}. In the cyclic case
$h_0 v_0>.134$ gives $d<56$, so only forty remains.
In the biquadratic case $j\ge6$ and
\[
          (1-1/\sqrt5)\sqrt{1-\phi^{-12}}/2
                           \le (1+1/\sqrt5)/\sqrt d
\]
gives $d<28$. This leaves eight and twenty-four.
\end{proof}

\subsection{A central lift from the dyadic action}
\label{sec:freeinsertion}

We compare the two quartic orbits by isolating the
modular action at two. There will be no need to
solve relative unit equations for the two parameters
in \eqref{eq:freeparam}.

\begin{theorem}\label{thm:freepowers}
In the case of this section, with negative quotient
codegrees $5\pm\sqrt5$ twice each, the involution has
a central lift. The positive quotient has tensor
\eqref{eq:free3tensor}.
\end{theorem}
\begin{proof}
Use the positive conjugate. Write $P_i$ for the
vacuum translates and $W_i$ for the four labels
in the real orbit over $g$ given by
Corollary~\ref{cor:free3rot}. Their twists are
respectively one and a common $\theta=\pm i$.
Use $P_1=\one$ and put
\[
 q_{P_i}=1/(2i(F)),\qquad q_{W_i}=1/(2i(J)),
             \qquad q_R=S_{1,R}.
\]
Here $i$ runs over $\Gal(K/\Q)$, and we again use
$\tau$ for the nonidentity element over $L$.
For $F$ the leading embedding lies over the larger
$|w|$. Indeed the larger length over each place of $L$
is $2n|w|(|w|+\sqrt{w^2-1})$ by \eqref{eq:freeparam}.
The ratio of the absolute values of $w$ is at least
$\phi^3$ by Proposition~\ref{prop:free5all}, whereas
the ratio of the two values of $n$ is $\phi^2$.
Thus the smaller weight $h_0$ in \eqref{eq:free5p}
gives $f=\phi$ at the leading embedding.
We label $W_1$ so that the Fibonacci root for $J$
in Lemma~\ref{lem:freefibfield} is the same as for
$F$, namely $\phi$. The other choice is obtained by
an automorphism nontrivial on $L$.

In each of the three fields of
Proposition~\ref{prop:free5fields} the inertia at
two has order two, with character $\eta$ of conductor
eight on dyadic units. It is $(8/\cdot)$ or
$(-8/\cdot)$. Indeed the quadratic field $L$ is
unramified there and the conductor has dyadic part
eight. Both $2F,2J$ have valuation $5/2$, with
$v_2(2)=1$, by Lemma~\ref{lem:freefibfield}.
Write
\[
             d=e_1-e_{P_\tau},\qquad
             d'=e_{W_1}-e_{W_\tau}.
\]
Both vectors have local diagonal type $\eta$.
All signs of the Galois actions on the two quartets
are positive by the conjugate vacuum entries.

\paragraph{The local bound.}
Write $Q_z$ for projection onto dyadic twist $z$,
$S_2$ for the dyadic Weyl matrix. On upper
unipotent invariants of diagonal type $\eta$ one has
\begin{equation}\label{eq:free2bound}
              \|Q_z S_2\|\le1/\sqrt8\qquad(z^4=1).
\end{equation}
Use the lower unipotent average in
Lemma~\ref{lem:dyadicweights}. On each shell of
valuation below three, multiplication of the
parameter by $5$ preserves the additive character
for $z$ and negates the compressed coefficient,
as $\eta(5)=-1$. The multiples of eight give at most
one eighth of the squared norm. This works for
either parity of $\eta$.

\paragraph{The two pairs at each residue.}
Let $A_0=\sum_i e_{P_i}$. It is invariant at every odd
prime, since the signs at $g$ separate residue characters
there, by Theorem~\ref{li:invariance}. Thus
\[
             S_2 A_0=(I(1)+I(g))/2
\]
by \eqref{eq:freeAB}. Let $A_+=e_1+e_{P_\tau}$.
This pair lies in the geometric block of the vacuum
at two in the modular ring, since $\tau$ is inertia.
The other two members of $A_0$ lie in a different
block. Indeed for $\sigma$ nontrivial on $L$ the
modular character evaluated at $P_\sigma$ on each
quartet is given by the conjugates of $F/\sigma F$
or $J/\sigma J$, respectively. By
Lemma~\ref{lem:freefibfield} these reduce to the
squares of the corresponding Fibonacci roots, which
are distinct in residue. In fact $u\equiv1$ and
$w^2/2\equiv1$ modulo two in \eqref{eq:freeparam},
so $y$ and $w/\sigma w$ have residue one. The
ratio therefore reduces to $f/\sigma f$ for the
corresponding root $f$, with residue $f^2$.

For $R=1,W_1$ or their $\tau$-mates the root is
$\phi$ by our indexing. Thus $R$ is outside the
blocks of the two remaining members of $A_0$.
Since $S_2$ preserves the blocks by Corollary~\ref{cor:localgraph},
we have $(S_2 A_+)_R=(S_2 A_0)_R=1/2$. This nonzero
entry places all four positions in the vacuum block. Their dimensions
are dyadic units by $v_2(2F)=v_2(2J)=5/2$.
Lemma~\ref{lem:localentry} therefore gives
\begin{equation}\label{eq:free2val}
                  v_2((S_2)_{R,1})=-5/2 .
\end{equation}

\paragraph{Equality.}
Since $A_+=e_1+e_{P_\tau}$, it follows that
\[
        v_2((S_2d)_R)=v_2(2(S_2)_{R,1}-1/2)=-3/2 .
\]
The entries of $S_2d$ are integral away from two,
by Lemma~\ref{lem:localcolumns}. By the Galois formula
there, they lie in $\sqrt{\eta(-1)8}\,\Q$.
Consequently each of the four indicated entries
has modulus at least $1/\sqrt8$. They have opposite
signs on each pair by the diagonal at five. The
bound \eqref{eq:free2bound}, applied to $d$ of
squared norm two, now gives
\[
         Q_1S_2d=c d,\qquad Q_\theta S_2 d=c'd',
         \qquad |c|=|c'|=1/\sqrt8 .
\]
Write $S_*$ for the product of the odd Weyl elements.
The operator $Q_z S_2$ commutes with $S_*$.
Moreover on our source space the functional
$(d',Q_\theta S_2\,-)$ equals $c'(d,-)$, by equality
in Cauchy--Schwarz and \eqref{eq:free2bound}.
Likewise $(d,Q_1 S_2\,-)=c(d,-)$. Applying both
to $S_*d$ gives
\[
                         |(d,Sd)|=|(d',Sd)|.
\]
The entries on the two pairs are conjugates, whence
\[
          |1/F-1/\tau F|=|1/J-1/\tau J|.
\]
By \eqref{eq:freeparam} the two sides are
$|u/w|/n$ for the respective parameters with the
same $n=2+\phi$. Hence the absolute values of $w$
agree, as $w^2=1+u^2$. Thus $F$ occurs among
$J,\tau J$ and we have a dimension-one label over
$g$. Corollary~\ref{cor:free3rot} gives the tensor.
\end{proof}

\section{Two based rings at the same dimension}
\label{sec:rotation36}

The quotient in \eqref{eq:free3tensor} yields one further
ring, realized in Theorem~\ref{thm:a2}. It has the same global dimension and
the same list of dimensions and twists in the center as
the Fibonacci problem in Section~\ref{sec:fibthirtysix}.
We give criteria distinguishing them.

Let $\mathcal R_{15}$ have basis
$1,X,Y,Z,g,gX,gY,gZ$, where $g$ is a central involution.
Define its products by the two projections
\begin{equation}\label{eq:rot15}
\begin{array}{c|l}
 g=1&\text{the symmetric tensor \eqref{eq:free3tensor}
                   on the self-dual basis }1,X,Y,Z\\
 g=-1& X^2=1+X,\quad Z^2=-1,\quad Y=XZ=ZX.
\end{array}
\end{equation}
For example
\[
       X^2=1+X+(1+g)(Y+Z),\qquad
       Z^2=g+(1+g)(4X+12Y+15Z).
\]
The unit coefficients give $X^*=X$, $Y^*=gY$, $Z^*=gZ$.
The positive tensor is obtained by multiplying in the
field in the basis \eqref{eq:free3positive} with the unit
adjoined. Both projections are associative. The
coefficients in the first dominate the absolute values
of those in the second and agree with them modulo two.
Thus their half sums and half differences give a based
ring. Its maximum multiplicity is fifteen. Each nonline
generates the whole ring, even using just its product
with its dual and the constituents of their products.

Conversely there is only one way of completing the
positive tensor of Theorem~\ref{thm:freepowers}. In the second projection the unique
nonunit self-dual position with odd cube is $X$.
Of the two skew positions the one with odd coefficient
of $X$ in its square is $Y$. This fixes the identification
in \eqref{eq:rot15} after changing representatives by $g$.

\begin{theorem}\label{thm:rot36}
Use the rank, dimensions, twists and dual pairs in
Theorem~\ref{thm:fib36}. Let $B$ be the sum of the
four first-row objects there. The ring $\mathcal R_{15}$
is categorifiable over $\C$ if and only if there exists
such a pseudo-unitary modular category with a connected
\'etale algebra on $B$ having no proper nontrivial
connected \'etale subalgebra.

Replacing the last condition by the existence of such a
subalgebra gives a criterion for $\mathcal R$ of
\eqref{eq:frcandidate}. In this case the subalgebra
has underlying object $1+U$.
\end{theorem}

\subsection{The third rotation without a Fibonacci object}
Suppose $\mathcal R_{15}$ is realized. Its global
dimension is $D=4nwx$ with the notation of
Section~\ref{sec:fibthirtysix}. The dimension field is
quartic and the universal grading trivial. We may take
the positive conjugate by Theorem~\ref{thm:freedescent}.
The pointed associator is nontrivial by
Theorem~\ref{thm:freefourplus}. By
Theorem~\ref{thm:freepowers} there is a lift $G$ of $g$
to the center, with $\theta_G=i$ after a choice of
orientation. Use the sign of monodromy with $G$ as
in Section~\ref{sec:fibthirtysix}.

Use $v,b$ for the two vectors at five in
Lemma~\ref{lem:freeresonance}. The compression at
$v+b$ of $S$ is $-1/\sqrt5$ by
Proposition~\ref{prop:free5all}. In particular this
vector is invariant at all other primes and at level
five at five. Write $T_3=(ST^3S+ST^{-3}S)/2$. Its
twist-one compression takes $v+b$ to $(v+b)/\sqrt5$,
by Bruhat at five.

Put $a=\Re\nu_3(X)$ and let $h,l$ be the real parts
of the sums of the two third indicators on the orbits of
$Y,Z$. The cubic unit coefficients on $X,gX$ are one
and zero. Thus $a=1$ or $-1/2$. On the vacuum orbit the
third entry and its translates are given by conjugating
\[
 \frac{1+a d_X+h d_Y+l d_Z}{D}
      =\frac{1+k\phi+(c+d\phi)x}{D},
 \qquad k=(-a-2h+2l)/3 .
\]
By the indicator identity and the two character tables,
\[
  (v,T_3 e_1)=\frac{2k-1}{4\sqrt5},\qquad
  (b,T_3 e_1)=\frac{2a-1}{4\sqrt5}.
\]
For the second identity, on a $g=-1$ row the members
of each of the dual pairs over $Y,Z$ have opposite
character values and equal third indicators. Moreover
$gX$ has zero third indicator. Consequently
$k+a=2$. The separate bound $|2k-1|\le2$ from
Lemma~\ref{lem:thirdjoint} forces $a=k=1$.

At forty the reciprocal transform is $-1/\sqrt{40}$
as before. Equality gives the very same third transform
by Bruhat, hence
\[
    (c,d)=(8,13)+J(4,7),\qquad J\in\Q ,
\]
by the calculation of Section~\ref{sec:fibthirtysix}.
But \eqref{eq:free3positive} and $a=k=1$ give
$l=h+2$ and $(c,d)=(h,h+2)$. Thus $J=-1$ and
$(h,l)=(4,6)$. The third transform at eight is
$-1/\sqrt8$. The proof of \eqref{eq:frseparated}
and of the two local distributions now applies verbatim.
It only uses the vacuum entries, their third transforms
and the dyadic separation of the conjugates of $D$.

\subsection{Counting labels by the two character tables}

Write $F$ for the forgetful functor in this proof. Over
the unit we have the four vacuum translates and the
two imaginary pairs as in Section~\ref{sec:fibthirtysix}.
Their normalized dimensions follow from \eqref{eq:rot15}.
The pairs are dual by the action of conjugation on the
characters. The labels over $g$ are their $G$-translates,
with disjoint support by freeness. For a label $W$
outside these two inductions put
\[
 r_M=[FW:M]+[FW:gM],\qquad
 s_M=[FW:M]-[FW:gM]\qquad(M=X,Y,Z)
\]
and write
\[
       d_W=\beta\phi+P x,\qquad P\in\Q(\sqrt5).
\]
The restriction to the positive quotient gives
\begin{equation}\label{eq:rotcoeff}
 (r_X,r_Y,r_Z)=
       \tfrac13(-\beta-2c+2d,\ -2\beta+2c+d,\ 2\beta+c+2d)
       \quad(P=c+d\phi).
\end{equation}
The signed sums on the vacuum and imaginary orbits
give respectively
\[
             (Sv)_W=\frac{\beta}{2\sqrt5},\qquad
             (Sb)_W=\frac{s_X}{2\sqrt5}.
\]
On $GW$ the first is unchanged and the second negated.

The image $S(v+b)$ is supported at the eight induction
labels over one and at the two twists $t=\zeta^{\pm1}$.
Indeed the mass at each $t$ is $2/5$ times the initial
squared norm, by the quadratic Gauss sum at five with
compressed eigenvalue $-1/\sqrt5$. At each $t$ this mass
is equally divided between the two monodromy signs.
To see this, $S(v+b)=S_5(v+b)$ by invariance, and the
local action at five preserves the two signs by the
residue blocks at five. The vectors $v,b$ have opposite
signs of monodromy and the same local distribution.
More explicitly the two sign projections commute with
the local action and the local upper unipotent
projection. Thus the compressed $S_5$ acts on each of
$v,b$ by the same eigenvalue.
It follows that, outside the two inductions, either
$\beta=s_X=0$ or exactly one member of the $G$-pair
has twist $t$. On that member $\beta=s_X\in\Z$.
For each $t$ and each sign separately
\begin{equation}\label{eq:rotbeta}
                           \sum\beta^2=2 .
\end{equation}

We shall use twice the difference identities
\[
              \sum_W s_Y^2=24,\qquad \sum_W s_Z^2=16 ,
\]
extending the definition to all labels. They follow by
adjunction, since $\|I(M)-I(gM)\|^2$ is four times
the sum of $|\chi(M)|^2$ on the four negative characters.
For reference the positive restrictions on the unit
labels, apart from the unit itself, are as follows.
The entries are obtained by \eqref{eq:rotcoeff}
after subtracting one from the dimension.
\[
\begin{array}{c|c|c}
   & (r_X,r_Y,r_Z)&\text{copies}\\\hline
 \tau(1)&(4,12,14)&1\\
 \sigma(1),\sigma\tau(1)&(5,14,18),\ (5,16,20)&1\text{ each}\\
 D/(4n)&(2,6,7)&2\\
 D/(4n')&(5,15,19)&2
\end{array}
\]
In particular with their translates they use at least
four and eight from the two sums respectively.

\paragraph{Orders prime to five.}
Away from the two inductions we have $\beta=0$ here,
so $q_W=P/(12\sqrt{10}\,\phi^4)$. The calculation
after \eqref{eq:frseparated} at trivial odd twist
forces $P=j\phi^6$ or $j\phi^2$, initially with
$j>0$ rational. The vectors of \eqref{eq:rotcoeff}
are $j(2,6,7)$ and $j(0,1,1)$, so $j$ is integral.
They occur in equal numbers for any fixed $j$ and
twist by conjugation at five. At $1,i$ the vacuum
orbit and its translate exhaust the two Fourier masses.
At $-1$ we have $\sum j^2=4$, hence two of each type
with $j=1$. They translate to $-i$, using eight more
units in the sum for $Z$. This exhausts that sum.
Every other $r_Z$ is even. At each primitive eighth
root in the support, $\sum j^2=8$ therefore gives
one of each with $j=2$.

At orders divisible by three, the component at forty
vanishes. Nor can there be simultaneous factors of
three and five in the twist, by the local distributions.
Indeed a label with $\beta=0$ must appear on at least
one of the two Fourier images since $P\ne0$.
Here $P=j\sqrt5\phi^4$ gives the counts $j(2,5,6)$
and $q_W=j/(12\sqrt2)$. Thus $j$ is integral and is
even by vanishing of the four imaginary characters
on these labels as in Section~\ref{sec:fibthirtysix}.
In detail, their modular codegrees are prime to three,
so their entries vanish at these twists by residue.
The restriction at $g=-1$ is zero and $r_Y$ is even.
The squared masses give $\sum j^2=4$ over a fourth
root and eight over a primitive eighth root for each
nontrivial cube root. Hence $j=2$ throughout.
The signs at all these twists follow by the same local
action at three used in Section~\ref{sec:fibthirtysix}.

\paragraph{Orders divisible by five.}
Now $(SV_8)_W=0$. Write
\[
  q_W=\frac{\beta}{4\sqrt5}
         +\frac{P-\beta\phi u}{12\sqrt{10}\,\phi^4}.
\]
The vanishing says exactly $P-\beta\phi u=3j\phi^4$
with $j\in\Q$. Equation~\eqref{eq:rotcoeff} gives
\[
           (r_X,r_Y,r_Z)=
                 (3\beta+2j,\ 9\beta+7j,\ 12\beta+8j)
\]
so $j\in\Z$. Moreover $(SV_{40})_W=j/(2\sqrt{10})$.
For each $t$, we have $\sum j^2=2$ at each of the
twists $t,-t,it,-it$. The contributions at $t,-t$
have positive monodromy sign whenever $j\ne0$.
Indeed one acts locally at five on the respective
dyadic projections of $S_2V_{40}$. These are supported
on the vacuum orbit and the labels counted at $-1$,
respectively, by \eqref{eq:frseparated}. Both have
positive sign.

The preceding terms contribute eight to $\sum_W s_Y^2$,
including four at $-1,-i$. At $t$ the two negative
signs with $|\beta|=1$ in \eqref{eq:rotbeta} have
$j=0$, hence odd $r_Y$. At $-t$ the two contributions
of $|j|=1$ have $\beta=0$, again giving odd $r_Y$.
Together with the translates and both choices of $t$,
these terms account for the remaining sixteen. Thus at $t$ with positive
sign the two supports have to coincide by parity.
Both have $\beta=1$ by positivity and $j=\pm1$ in
opposite order by conjugation at two. These are
exactly $q_W=1/(\sqrt{20}(1+z^2))$ of
Theorem~\ref{thm:fib36}. At the primitive eighth roots
times $t$ we have $\beta=0$ and $\sum j^2=4$, forcing
one $j=2$ by parity. This accounts for every label.
In each pair of primitive eighth roots the positive
sign is at $\xi^{-1}$ times the odd part, since its
translate by $G$ has dyadic twist $\xi$.

\subsection{The algebra distinguishing the two rings}
We finish necessity and prove sufficiency together.
For either realization let $\cD$ be the centralizer
of the semion generated by $G$. Its entries are now
those of Theorem~\ref{thm:fib36}. The \'etale algebra
in $I(1)$ corresponding to the subcategory generated
by $g$ is $B$ by \cite[Theorem~4.10]{DMNO}.
Indeed restrict the forgetful functor to $\cD$.
Its right adjoint at the unit gives the trivial
monodromy summand of $I(1)$ with the inherited
multiplication. This is \'etale by
\cite[Lemma~3.5]{DMNO}, has dimension $D/2$, and
$g$ generates the unique two-dimensional fusion
subcategory.
The same correspondence reverses inclusions. For
$\mathcal R_{15}$ there is no proper intermediate
subcategory. For $\mathcal R$ the only one is generated
by $g,f$, by the products in \eqref{eq:frcandidate}.
Its algebra is $1+U$ by Theorem~\ref{thm:fib36}.

Conversely suppose $B$ admits a connected \'etale
algebra structure in the specified $\cD$. It has
dimension $D/2$, since the four first-row reciprocals
sum to $1/2$. The category of local $B$-modules has
dimension two and central charge $\xi^{-1}$ by the
charge calculation in Section~\ref{sec:fibthirtysix}
and the \hyperref[para:localpositive]{module argument in
Section~1}, using \cite[Corollary~3.32]{DMNO} for the dimension. It is the
semion of twist $-i$. Thus $\cC=\cD_B$ has dimension
$D$, with center $\cD$ times the semion of twist $i$.
Under this equivalence the induction of the unit
intersects $\cD$ in $B$ by the free module adjunction.
As in the converse of Theorem~\ref{thm:fib36},
the only twist-one labels are the eight indicated
there. They all occur once, by duality and rational
independence of the two remaining dimensions.
Hence $\cC$ is ungraded of rank eight with commutative
ring. The new semion line maps to a nonidentity line
$g$, since its twist is nontrivial.

There are exactly two lines. Their number is even,
and the four- and six-line classifications have
quadratic dimension field in irrational dimension.
The semion acts freely, since a fixed simple would
trivialize its associator by the module pentagon.
The subcategory generated by $g$ corresponds to $B$.
The negative induction labels have quotient codegrees
$5\pm\sqrt5$ twice each, since the signs of monodromy
with $G$ recover the character values at $g$.

If some proper fusion subcategory has a nonintegral
simple, Lemma~\ref{lem:subupper} forces $\mathcal R$
since $D>9000$.
In particular $\mathcal R_{15}$ has no such subcategory
by \eqref{eq:rot15}.
Otherwise we are precisely in the case of
Corollary~\ref{cor:free3rot}, with a central lift.
Equation~\eqref{eq:rot15} gives $\mathcal R_{15}$.
The two subcategory lattices already computed distinguish
the alternatives and prove Theorem~\ref{thm:rot36}.%

\section{Four free pairs in quadratic degree}
\label{sec:freeqd}
Here a possible failure of descent would force nearly
all the reciprocal mass on the second signed pair.
We first treat this possibility, using the rank-four
orders at the trivial character of the line. At
conductor eight a divisibility between two traces of
units gives a useful approximation from one side.

\begin{theorem}\label{thm:freeqd}
Under the hypotheses of Section~\ref{sec:freecubic},
suppose $[K:\Q]=2$ and no proper subcategory contains
a simple of irrational dimension. There is a positive
spherical conjugate.
\end{theorem}

\subsection{The two quadratic factors}
Put $c=\disc(K)$ and $F=D/2,G=E/2$. Use the two
orders upstairs, in each imposing $g=1$ with the
lift of positive dimension. Their chosen bases on
four pairs are orthonormal for the unit coefficient,
and their codegrees are half those before projection.
Each order is commutative since there are at least
two scalar rows. Write
\[
        s=\Tr_K(1/F),\quad t=\Tr_K(1/G),\quad
        \alpha=G/F .
\]
Assume the conclusion false and maximize $G$ by
transport. The two complementary signed codegrees
are $H,H'$ with $H>H'$, since rational complementary
codegrees would give descent by the proof of
Lemma~\ref{lem:tridescent}. The two dimension
characters have value field $K$. The remaining
signed characters also have this field, since
their codegrees distinguish them within their pair.
Thus the signed quotient algebra over $\Q$ is $K\times K$.
We have $\alpha<1$, $\alpha'>\sqrt c$ and
$t/s<2/\alpha'$ by the integrality and positivity
of $\alpha$ as in \cite[\S12]{R7}.

Use the indices, scales and unit $u$ of
Section~\ref{sec:twosign}, thus $T_i=u^i+u^{-i}$,
$T_i+2=B_i C_i^2$ with $B_i$ squarefree,
$P_i=(1+u^i)/C_i$ and $\rho_i=(T_i-2)/(T_i+2)$.
By simultaneous induction the quotient codegrees
divide $G$, and we may write
\[
 F=(k/q)P_n,\quad G=kP_e,\quad H=(k/r)P_j,
 \qquad q,r\mid k,\qquad B_n\mid q B_e .
\]
In particular $n>e$ by $\alpha<1<\alpha'$.
For the signed order the trace determinant gives
$B_e B_j$ square, so $B_e=B_j$. Hence
\begin{equation}\label{eq:freeqdmass}
 k=C_e+r C_j,\quad s=q C_n/k<1,\quad t=C_e/k .
\end{equation}

The translated vacuum restriction $W$ generates
downstairs because it has irrational dimension $u^n$.
If its constituents generate a proper subcategory
upstairs they supply a spherical section. That section
cannot contain the positive lift of $g$. Indeed in
such a section the two dimension pairs occupy the
whole positive summand at $g$. In the center of the
section take the label of the Perron character and
forget. In the unit coefficient of the projection
at $g=1$ the spherical pair costs $s$, and the Perron
pair costs at least $N_K(\alpha)t$, exactly as in the
spherical alternative in Theorem~\ref{thm:tridescent}.
Their masses sum to one. Thus equality holds and the
forgotten object has Perron dimension $\alpha'$ equal
to its conjugate spherical dimension. It generates
by irrationality, which gives the excluded positive
conjugate. If the section contains the other lift
of $g$, its Perron character extends to a signed
character negative on the positive lift. It follows
in all cases that $n>j$. Indeed on the regular module
of the sphericalization the multiplicity at $u^n$
is one when $W$ generates, and two for the section,
with the second character then outside the selected
summand. For the same reason any further moving
ordinary pair has index $i<n$.

Let $L$ be the forgotten Perron label upstairs and
let $\beta,\beta'$ be its signed evaluations at $H,H'$.
These are totally positive algebraic integers.
The only line of the restriction is the unit, so
\begin{equation}\label{eq:freeqdcost}
 k=qC_n+rx,\qquad x=\Tr_K(\beta/P_j)\in\Z,\quad
 x\ge\lceil 2/\sqrt{B_j}\rceil .
\end{equation}
Here $P_j\mid\sqrt c$, and the bound is by AM--GM.
In particular $r\mid\gcd(C_e,q C_n)$.
As in \cite[\S12]{R7}, at $c=5,8,12$ we have $j\ge2$,
since the cost $x$ at index one is at least $C_1$
and $s>t$. Also $r>1$. Indeed writing $b=\max(e,j)$,
\[
 \frac{C_e+C_j}{q C_n}\le
       \frac{2(1+u^{-b})}{\sqrt{N_K(\alpha)\,u^{n-b}}}<1 .
\]
The two indices $e,j$ have the same parity since
$B_1=1$ would give a totally positive square root
of $u$. At even gap use $u$ in the denominator,
at odd gap use $\sqrt{B_1 u}$ by divisibility.
Use $b\ge2$ at $5,8,12$ and $T_1\ge5$ elsewhere.

Let $O=s^2\rho_n$, adding $(1-s)^2\rho_i$ when
the ordinary complement is a moving pair. Set
$A=t^2\rho_e+(1-t)^2\rho_j$. The estimates of
\eqref{eq:twoevenest} on these rows alone give
\begin{equation}\label{eq:freeqdenergy}
   cO\le4(c,2),\qquad cA\le4(c,4),\qquad
                              c(2O+A)\le16 .
\end{equation}

\subsection{The small trace}
We claim that $t>1/250$ except possibly at $c=8,12$,
and that always $t>10^{-5}$. If $t\le1/250$ then
$C_j\ge249$ since $r\mid C_e$. Thus $A>.991$ and
\eqref{eq:freeqdenergy} leaves only $8,12$.
Suppose $t\le10^{-5}$. Then $C_j\ge99999$, so
$\rho_n,\rho_j>1-10^{-9}$ and
\[
             s<.709\ (c=8),\qquad s<.409\ (c=12).
\]
In any case two rational ordinary codegrees
$f\le b$ have $f\ge3$. A sole two would give a
rational row violating dimension orthogonality and
two twos would exhaust the mass.

At both discriminants every rational ordinary
codegree in the quotient is even. Indeed these
two orders at $g=1$ agree modulo two and have
perfect unit-coefficient pairings. Apply the
unit-codegree matching in Theorem~\ref{li:transfer}
over a complete splitting DVR at two. The two
characters in each signed pair have the same
reduction by ramification of $K$, so no signed
column is a singleton. An ordinary unit codegree
would require such a column.

At twelve a moving ordinary complement is impossible
since $\rho_i\ge1/3$ would give $O>.249$, exceeding
the combined bound. But even rational codegrees at
least four give $s\ge1/2$, again impossible.

\paragraph{The spacing at eight.}
Write $w=1+\sqrt2$, so $u=w^2$ and
$C_i=(w^i+w^{-i})/\sqrt{B_i}$ with $B_i=2$ for
odd $i$, one otherwise. Every $C_i$ is two
modulo four by the recurrence. The multiplier of
each quadratic codegree is even by the different
(Proposition~\ref{li:conductor}). As $k/r=C_e/r+C_j$ this
makes $r$ odd. Since $j<n$ and $s<.709$,
\[
          \frac qr=\frac{s C_j}{(1-t) C_n}<1.
\]
Thus $C_e,C_n$ have a common odd prime factor by
\eqref{eq:freeqdcost}. In particular $e>0$.
Put $m=\gcd(n,e)$. Both $n/m,e/m$ are odd,
and $r\mid qC_m$. Indeed modulo any odd prime
power dividing both $C_e,C_n$ we have
$u^e=u^n=-1$. Comparing at the common multiple
gives parity and B\'ezout gives $u^m=-1$, hence
divisibility of $C_m$. In particular $n\ge3m$
and $n-e\ge2m$.

Set $h=n-j$, an even integer at least two, and
$a=m-h$. Put $B=B_m=B_n=B_e=B_j$.
We have a positive even integer
\[
        D_0=q C_m/r=s C_m C_j/((1-t) C_n).
\]
It follows that $a\ge2$. Indeed the last expression is
less than $.711(w^{m-h}+w^{-m-h})/\sqrt B$.
Since $B_a=B$, we now have the strict estimate
\begin{equation}\label{eq:freeqdspace}
                  0<s C_a-D_0< s w^{-a}/\sqrt B .
\end{equation}
In fact the difference times $C_n/s$ is
\[
 \frac{(w^h-w^{-h})(w^{n-m}-w^{-(n-m)})}{B}
                                     -\frac{C_m C_e}{r}.
\]
The first term exceeds $.9 w^{h+n-m}/B$ whereas
$C_m C_e<1.01 w^{n-m}/B$ using $e\le n-2m$.
Dropping the second term gives the upper estimate.

For two rational codegrees $f\le b$, evenness
and $s=1-1/f-1/b<.709$ give $f=4$, $4\le b\le24$,
or $f=6$, $b=6,8$. Since $C_a$ is even, the
denominator of $sC_a$ is at most $22$. For $a\ge3$
the upper bound in \eqref{eq:freeqdspace} is below
$1/22$, using $B_3=2$. Thus $a=2$, $B=1$ and
$0<6s-4<.122$. This leaves only $f=4,b=14$.
Their rows are rational by uniqueness, so the
trace determinant requires $8Bfb$ to be a square,
a contradiction.

For a moving ordinary complement at $i$ we have
$B_i=B_n$ by the determinant. Write $s=1-C_i/l$
with $l$ the multiplier of that pair. If $i<a$
then $i\le a-2$, and the upper bound of
\eqref{eq:freeqdspace} multiplied by $l$ is at most
\[
         \frac{.709}{.291}\,(1+w^{-2})w^{-2}<1 ,
\]
impossible. Hence $i\ge a$. The combined bound
\eqref{eq:freeqdenergy} gives
\begin{equation}\label{eq:freeqdclose}
 (s-1/2)^2\le \frac t2+
  \frac1{B C_j^2}+\frac{2s^2}{B C_n^2}
                           +\frac{2(1-s)^2}{B C_i^2}.
\end{equation}
Since $C_i\ge C_a\ge6$, this forces $s>.344$.
Indeed $(1/2-s)^2-(1-s)^2/18$ on $[0,.344]$
is decreasing and exceeds $.0004$.
Also $t=s C_e/(q C_n)<.711 w^{-2m}$,
$m\ge a+2$, and $j\ge a+2m$. Thus the first
three terms times $C_a^2$ total less than $.014$.
But $C_a/2$ is odd, giving by \eqref{eq:freeqdspace}
\[
       (1-.172s)^2 < C_a^2(s-1/2)^2
                      < .014+2(1-s)^2 .
\]
This fails throughout $[.344,.709]$ by checking
the endpoints. This proves the claim on $t$.

\subsection{The finite calculation}
Take $L_0=100000$ at $8,12$ and $250$ elsewhere.
Put
\[
 N=N_K(\alpha)=q^2B_e/B_n,\qquad
 d=(\alpha-\alpha')^2=N(T_{n-e}-2).
\]
Then $N<\alpha'<2L_0$, $c\mid d$, $d<(2L_0)^2$
and $N^2+1<NT_{n-e}$ by $\alpha<1$.
Also $c<2000$ since outside $8,12$ we have
$\sqrt c<500s$ and $cs^2\le72/5$ by $\rho_n\ge5/9$.

For completeness the determinant conditions here are
\begin{gather*}
 M_i=C_i(T_i-2),\quad
 b_*=\gcd\left(d/B_e,\sqrt{d(T_e-2)/B_e},M_e\right),\\
 r\mid b_*,\quad k\mid b_*(T_e-T_j),\qquad
                    kB_e\mid 4d^2(r^2-1).
\end{gather*}
Use \cite[Lemma~12.5]{R7} on the signed quotient.
Its proof uses the two classes $L,L^\sigma$ with
conjugate evaluations and $W$, all integral here,
and the unit coefficient. There are no other rows
in this order, so the auxiliary multiplier there
is one. The norm of $G/H$ is $r^2$. In particular
$k\le4d^2 b_*^2<4(2L_0)^8$ since $r>1$.

The computation \rankfile{checks/freeqd.py}{\texttt{freeqd.py}} uses
\eqref{eq:freeqdmass}--\eqref{eq:freeqdenergy} and
these bounds. After the different and determinant
tests only
\[
                  (c,n,e,j,q,r,k)=(5,10,6,8,2,6,300)
\]
remains. Require the two traces of $W+W^{-1}-2$
and its product with $W+W^{-1}$ to be integral:
\[
           k\mid M_e+r M_j,\qquad
           k\mid T_eM_e+r T_jM_j .
\]
This removes the last entry, proving
Theorem~\ref{thm:freeqd}.\hfill$\square$%

\section{The quadratic quotient with two rational codegrees}
\label{sec:freeqa}

\begin{theorem}\label{thm:freeqa}
In Theorem~\ref{thm:freeqd} let the quotient by $g=1$
have two rational formal codegrees. The ring is
$\mathcal J_6$ of Theorem~\ref{thm:hidual}.
\end{theorem}

Use the positive spherical conjugate and write $A,B$
for the orders at $g=1,-1$. As before, all their
codegrees lie in $K$ and divide $F=D/2$. The forgotten
translate $U$ of the vacuum has dimension $u^n$ and
generates since it has irrational dimension. Thus any
other unequal conjugate pair of codegrees has index
strictly between zero and $n$. Indeed the values of $U$
are the ratios of the codegrees to their conjugates
and the Perron eigenvalue is simple.

\subsection{Bounding the rational codegrees}
Write $f\le b$ for the two rational codegrees of $A$,
and $L=\operatorname{lcm}(f,b)$. With the notation of
Section~\ref{sec:freeqd} we have
\begin{gather}
  s=1-1/f-1/b,\quad F=(1+u^n)/s,\quad
                        Ls\mid C_n,\quad L\mid T_n-2 ,
                           \label{eq:freeqaL}\\
             c s^2\rho_n\le4,\qquad
             s^2\le4/c+4/L^2 .\label{eq:freeqaS}
\end{gather}
Indeed $L\mid F$. Pair $U-1$ in $A$ with the
restriction of the label at $f$. Its unit coefficient
in the product is $(T_n-2)/f$ by evaluating on the two
dimension rows, the other evaluations of $U-1$ being
zero. Use $b$ similarly. The projection bound
in Lemma~\ref{li:projection} on the vacuum difference gives
\eqref{eq:freeqaS} since $N(F)\ge L^2$.
Now $f\ge3$ as in Section~\ref{sec:freeqd}.
Hence $c\le64$ by $s\ge1/3$ and
$T_n\ge\sqrt{c+4}$. Also $f\le20$ by $s\ge1-2/f$.

\begin{lemma}\label{lem:freeqa399}
One has $b<400$.
\end{lemma}
\begin{proof}
Suppose $b\ge400$. At $f=3$ the bound on $s$
allows only $c=5,8$. At three the rational row of
length three has one companion by
Proposition~\ref{li:conductor} applied to $A$. By inertness it
is the row of length $b$. The mass $1/3+1/b$ is
therefore integral at three, as is $s$. This contradicts
$3\mid F$ and $3\mid T_n-2$ by $sF=1+u^n$.

For $f\ge4$ we must have $c=5$. Write
$p=1/D$, $y=\sum_X\nu_2(X)d_X/D$, $Q=\Tr_K(y)$,
and $\widehat x=x-x'$. In the positive center
$Q\ge s-1$ by Proposition~\ref{li:constant} with vacuum mass
$s/2$. The quadratic character at two is $-1$.
By Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} we have
$\sqrt5|4\widehat p+\widehat y|\le3$. Hence
\[
   3s-1\le 2s+Q\le3/\sqrt5+8/D+2\sqrt{8/D}.
\]
This excludes $f\ge5$ since $D\ge2s b^2-4/s$
by the norm and $F'<2/s$.

It remains to exclude $f=4$. The two rational
characters are $(1,e_i)$ and $(1,h_i)$ with $e_i=\pm1$
for $1\le i\le3$. Write $(1,d_i)$ for the dimension
row. We have $\sum e_i d_i=-1$. In particular
\[
             \prod_{i=1}^3|N(d_i)|\le N(F)/16 .
\]
To prove this first reduce at two. The dimension and
conjugate rows have equal residues. Otherwise they
have residues outside $\F_2$ by inertness and each
is isolated from all other rows. Its primitive
idempotent would be integral locally, whereas its
unit coefficient is the reciprocal of an even
codegree. Thus the $d_i$ reduce to zero or one.
Their squares are respectively zero or one modulo
four, so $4\mid F$ forces all three to be odd.
Each $d_i$ divides $2F$ by \cite{BSP}. If a prime
divides two of them, the third has square one there
by the linear relation, giving $F\equiv2$, impossible.
This proves the product bound.

On the other hand $s\ge.7475$ gives
\[
 F\ge .7475 b^2-3,\qquad
 F'=(s-1/F)^{-1}<1.338,\qquad
       \sum_i(e_i d_i'+1/3)^2=F'-4/3 .
\]
The deviations in this last sum have sum zero, so
each has modulus below $.056$ and
$.275<|d_i'|<.4$. The vector $(d_i-d_i')$ is
parallel to $e\times h$ of squared length $3b-4$.
No coordinate vanishes, since $d_i>1$.
Also $b$ is even by $e\cdot h=-1$.
The trace determinant gives $5 B_n\cdot4b$ square,
so $4\mid b$ and all three $h_i$ are odd by their
squared length. The cross product is therefore even.
Since the difference has length $\sqrt{F+F'}$ and
is nonnegative,
\[
                    d_i\ge 2\sqrt{F/(3b)}-.4>19 .
\]
Order the dimensions increasingly. Then
$d_3\le1+2d_2$ and $F\le1+2d_2^2+d_3^2$ imply
$d_2d_3>F/4$. Thus the product of absolute norms
exceeds $.275^3\cdot19 F/4>F F'/16$.
\end{proof}

\subsection{The plane and the multiplication tensor}
Let $\gamma=1$ for two rational rows, and otherwise
let $\gamma$ be their field discriminant, so $f=b$.
Write the two conjugate rows as
$(x\pm\sqrt\gamma\,z)/2$ with $x,z$ integral and
$x_0=2,z_0=0$. Orthogonality gives
\[
          x\cdot z=0,\qquad x^2=2f,\qquad z^2=2f/|\gamma|
\]
using squares for squared lengths. In particular
$|\gamma|\le f$ since $z$ is orthogonal to dimension.
In both cases
\[
                       c B_n f b|\gamma|
                  \quad\text{is a square}.
\]
This follows by taking the character determinant,
whose rational squareclass after squaring is given
by the permutation sign of the rows. Complex
conjugation of the determinant changes at most the sign.

Let $v$ give the primitive nonnegative integral
direction of $d-d'$ including a zero at the unit.
Use the plane calculation of \cite[\S16]{R7}, with
$B_0=v^tv$. In detail,
\begin{gather*}
 d=H+\alpha v,\quad H\perp v,\quad
 H_0=1,\quad sH_i=-\sum_{\chi}\chi(i)/f_\chi\quad(i>0),\\
 H^t H=1/s,\qquad \Delta=B_0/s\mid fb,\qquad
 N(\alpha)=-1/(sB_0),\qquad
 \Tr_K(\alpha)=r/s,\qquad T_n-2=\Delta r^2 .
\end{gather*}
The sum is over the supplementary rows. Indeed $d=b_0+x_0v$
for an integral vector $b_0$ and an algebraic integer $x_0$
by primitivity. Thus $B_0H$ is integral. The primitive
plane has basis $b_0,v$ and Gram determinant $\Delta$.
Projecting the based lattice to its orthogonal complement
gives determinant $1/\Delta$ for the Euclidean form.
The form given there by the sum of the two character
products with conjugation is integral and has determinant
$fb/\Delta$. Finally $U=1+rv$ in $A$ by evaluating
on the four rows, with $r$ a positive integer.
The trace and norm formulas follow by orthogonality.

All $v_i$ for $i>0$ are positive. Otherwise $d_i=H_i$
is an integer at least two, whereas $H^tH\le3$.
Also some such $H_i$ is nonzero. For this $i$ use
\[
 Fv_i^2=B_0(d_i-H_i)^2+v_i^2/s,\qquad
            d_i\mid2(B_0 H_i^2+v_i^2/s)
\]
by \cite{BSP}. The parenthesis is at most $\Delta$
by the diagonal of the projection $sHH^t+vv^t/B_0$.
Consequently
\[
 4\Delta^2\ge|N(d_i)|
       =|H_i^2-v_i^2/(s B_0)+r H_i v_i/s|.
\]
As $|H_i|\ge1/(fb)$ we get $r\le(4\Delta^2+6)fb$,
and $T_n<10^{40}$.

The calculation \rankfile{checks/freeqa.py}{\texttt{freeqa.py}} now gives the
following table up to permutation. Use the nonunit
representatives $X,Y,Z$ in this order. The entries
of the last column are unit coefficients of the
ten unordered triples in lexicographic order,
beginning with $XXX,XXY,XXZ,XYY,XYZ$.
All rows have $f=b$. Put $v_*=6+3\sqrt5$.
{\small
\[
\begin{array}{rrr|c|l}
 c&n& f&2(d_X,d_Y,d_Z)&\text{tensor of }A\\\hline
 5&2&5 &(3,1,1)+\sqrt5(1,1,1)&1,1,1,0,1,0,1,0,0,1\\
 5&6&20 &(18,4,4)+\sqrt5(8,2,2)&16,4,4,0,1,0,4,0,0,4\\
 8&2&8 &(6,2,2)+\sqrt8(2,1,1)&4,2,2,0,1,0,2,0,0,2\\
 13&1&3 &(3,5,1)+\sqrt{13}(1,1,1)&1,1,1,2,1,0,2,1,1,0\\
 37&1&3 &(12,14,10)+\sqrt{37}(2,2,2)&4,4,4,5,4,3,5,4,4,3\\
 40&1&3 &(6,8,4)+\sqrt{40}(1,1,1)&2,2,2,3,2,1,3,2,2,1\\
 5&6&5 &2(v_*+1,v_*+1,v_*)&4,5,5,5,4,4,4,5,4,4
\end{array}
\]}
All character tables here are real. In the first
three rows $Y^2=1+mY$ in $A$ for $m=1,4,2$.
The preimage of this rank-two subring is a proper
fusion subring containing an irrational dimension.
In the four remaining rows every nonunit column
has odd multiplicity in some square in $A$. By
Lemma~\ref{lem:freemean} all simples are self-dual
and the indicator means are all one or all zero
according as $\delta=1$ or $-1$.

\subsection{The rows of index one}
All codegrees of $B$ are rational. At $c=13$
they divide three, impossible by reciprocal mass one
on four rows. At $c=37$ use the normalized vacuum
difference. Its $S$ and $V=ST^2S$ expectations are
$\widehat p,\widehat y$ with the notation of
Lemma~\ref{lem:freeqa399}. We find
\[
       \sqrt{37}\widehat p=-1,\qquad
       \sqrt{37}\widehat y\in\{-1,0\}.
\]
This violates the bound for $4S+V$ since the
quadratic character again takes value $-1$ at two.

At $c=40$ all four codegrees of $B$ divide six.
Exactly two are odd, hence equal to three. Indeed
the Casimir matrices $\sum_i N_iN_i^{\mathsf t}$ of
the two orders agree modulo two, and their eigenvalues
are the codegrees. In $A$ these are $60\pm18\sqrt{10}$
and two threes. Reciprocal mass gives $3,3,6,6$ in $B$.
By orthogonality the squared norm of its nonunit triple
tensor, counting ordered triples, is the sum of the
codegrees minus ten, removing triples involving the unit.
The entries $XYY,XZZ,YYY,ZZZ$ exhaust this norm
of eight by parity. Choosing signs for the
representatives gives the rules in $B$
\[
 \begin{gathered}
       X^2=1,\quad XY=Y,\quad XZ=-Z,\quad YZ=0,\\
             Y^2=1+X+Y,\qquad Z^2=1-X+Z .
 \end{gathered}
\]
The signs on $XYY,XZZ$ are opposite by
$(Y^2,Z^2)=0$. This determines the ring since
the two projections recover the coefficients of
each pair by half-sum and half-difference.
These are the projections of $\mathcal J_6$
by \eqref{eq:hiI}, using $P_0,\Pi_2,X_0$.
Conversely the rational characters on $A$ there
are $(1,1,-1,0),(1,-1,0,1)$, and the squares
in the full rules show that every nonline generates.

\subsection{The last row at five}
Here $D=60u^3$ with $u=(3+\sqrt5)/2$. Thus
$\sqrt5\widehat p=-2/3$ and $\sqrt5\widehat y$
is $-1$ for $\delta=1$, zero for $\delta=-1$.
At three the two dimension rows form one
decomposition column of the full ring. Indeed
$v_*=6+3\sqrt5$ vanishes in residue, the other
two rows at $g=1$ have full codegree ten, a
unit at three, and the sign at $g$ excludes all
the remaining rows.

Let $a$ be twice the sum of the real parts of
the third indicators on $X,gX,Y,gY$, and $b_0$
the analogous sum on $Z,gZ$. Thus $b_0\le8$
since the two latter rotation spaces have total
dimension $[Z^3:1]_A=4$. The third indicator at $g$ vanishes since
$g^3=g\ne\one$. Put
\[
 \ell=\frac{1+(a(v_*+1)+b_0v_*)/2}{D}.
\]
Taking real parts in \eqref{li:moment} for
this column gives
\[
 \ell+\ell'=1/D+1/D'=3/10 .
\]
The sum on the right is fixed under inverse Frobenius since it is rational. The expectations
of $R=\Re(ST^3S)$ on the normalized vacuum sum and
difference are $\ell+\ell'$ and $\ell-\ell'$,
by the insertion formula in \eqref{li:insertion}.
Indeed, each rotation with twist-one insertion has
cube one, so its trace has rational real part.
Thus interchanging the two embeddings interchanges
the columns in the real part of the insertion formula. Now
\[
   0=\ell+\ell'-3/10=(a-2b_0)/20,\qquad
   \sqrt5(\ell-\ell')=(b_0-8)/12\le0 .
\]
Thus the expectation of $(11S+2V)/3+R$ on the
difference is at most $-22/(9\sqrt5)$, contradicting
the bound $2/\sqrt5$ in \cite[Lemma~7.5]{R7}.
This proves Theorem~\ref{thm:freeqa}.\hfill$\square$%

\section{Two moving pairs on four free orbits}
\label{sec:freeqm}
Assume the hypotheses of Theorem~\ref{thm:freeqd}
and suppose that the quotient $A$ at $g=1$ has no
rational codegrees. Use the positive spherical conjugate.
Write the lengths in $A$ as $F,F',H,H'$ with
$F>F'$ and $H>H'$. All lie in $K$, and $F$ is simple
in this list by trivial grading. As a rational
algebra $A_\Q=K\times K$, with trivial involution.
The trace determinant gives $B_i=B_n$ in the notation
\[
    F=kP_n,\qquad H=lP_i,\qquad 0<i<n .
\]
For the strict inequality use generation by the
translated vacuum restriction $U$ as in
Section~\ref{sec:freeqa}. Put $B=B_i=B_n$.
The two indices have the same parity. Divisibility
and reciprocal mass give
\begin{equation}\label{eq:freeqm}
  r=k/l\in\Z,\qquad a=C_n/r\in\Z,\qquad
  l=a+C_i,\qquad s=C_n/k=a/l,\qquad t=C_i/l=1-s .
\end{equation}
Here $P_n/P_i=u^{(n-i)/2}$. The $S$ projection gives
\begin{equation}\label{eq:freeqmcost}
    s^2\rho_n+t^2\rho_i\le4/c,\qquad
    c\le4(1/\rho_1+1/\rho_3).
\end{equation}
In particular $c\le40$ as $\rho_1\ge1/5$.
Taking the first traces in this bound leaves
$c=5,8,12$.
Indeed for $c\ge13$ the first trace is at least
five and trace five occurs only at $c=21$. For
trace at least six the upper bound is below thirteen,
and at trace five it is below fourteen.

At twelve $u=2+\sqrt3$, and \eqref{eq:freeqmcost}
forces $i=1$ since $\rho_2=3/4$. Here $C_i=1$,
so $s\ge1/2$, with $s\ge2/3$ excluded by the same
estimate. Thus $H=2(1+u)$. The difference of the
two supplementary rows has squared length $H+H'=12$
and is a multiple of $\sqrt{12}$ entrywise. A single
nonzero entry is impossible by orthogonality to
dimension.

\subsection{Equal masses at eight}
\begin{proposition}\label{prop:freeqmeight}
The field of discriminant eight cannot occur.
\end{proposition}
\begin{proof}
Put $w=1+\sqrt2$, $u=w^2$. Equation~\eqref{eq:freeqmcost}
reads
\[
             (a-C_i)^2\le (8/B)(1+r^{-2}).
\]
All $C_j$ are two modulo four. Also $l$ is even by
the different in $A$ by Proposition~\ref{li:conductor}.
Hence $a$ is even and $r$ odd, so $a$ too is two
modulo four. Equality $|a-C_i|=4$ would require
$r=B=1$ and consecutive even-index values of $C$
differing by at most four, impossible at positive
indices. Thus
\[
 s=t=1/2,\qquad F=2(1+u^n),\qquad H=2(1+u^i),
                      \qquad C_i\mid C_n .
\]

Drop the unit coordinate and put $b=2/B$.
The dimension and other large row have respective forms
\[
       d=h+\sqrt b\,w^n v,\qquad e=-h+\sqrt b\,w^i z,\qquad
       h^2=1,\quad v^2=z^2=B ,
\]
with mutually orthogonal rational vectors $h,v,z$
and $v\ge0$. Indeed project the unit of $A$ to the
first pair and double it, obtaining $(1,h)$. The
other projection similarly gives $(1,-h)$. The two
remainders are orthogonal to these vectors and to
one another. Conjugation sends the first remainder
to $-u^{-n}$ times itself, as it does $\sqrt b\,w^n$.
The same holds with $i$ for the second.

Let $q$ be the denominator of $h$. It is odd since
three squares summing to zero modulo four must all
be even squares. Moreover $q\mid C_i$ since
$C_i h=-\Tr_K(e/P_i)$ and $P_i\mid\sqrt8$.
We have $q>1$ since an integral $h$ gives
$d_j=\pm1$ on its support. Hence $i\ge2$.
We claim $n=mi$ for odd $m\ge3$. Modulo $C_i/2$
both $u^n,u^i$ equal $-1$. A smaller positive index
with that property would give $C_i/2\mid C_j/2$
for $j<i$ by primitivity of $P_j$ and evenness
of $C_j$, which is impossible. This proves the claim
by taking the order in the unit group.

\paragraph{The second diagonal.}
Let $X,X'$ be the projected restrictions of the
induction labels at $H,H'$ and $\chi$ the row at $H$.
Put $\beta=\chi(X)$, so
$\Tr_K(\beta/H)=1-t=1/2$ by the unit coefficient
of $X$. On the two normalized differences of the
pairs the compression of $2S$ has matrix
\[
  \begin{pmatrix}-A_0&-A_1\\-A_1&Z\end{pmatrix},
  \qquad A_0=\tfrac12-\frac1{1+u^n},\quad
  A_1=\tfrac12-\frac1{1+u^i},\quad
  Z=\beta/H-\beta'/H' .
\]
Here we used symmetry and Galois transport on
induction as in \cite[\S14]{R7}. The norm is at
most $x=1/\sqrt2$ by Lemma~\ref{li:projection}.
Consequently
\[
       -x+A_1^2/(x-A_0)\le Z\le x-A_1^2/(x+A_0).
\]
Writing $p_j=1/(1+u^j)$ we get
$|Z-A_1|<4p_i$. Indeed $p_n<p_i/100$, and the
lower estimate gives
\[
 A_1-Z\le\frac{(1+A_1-x)p_i+(x+A_1)p_n}{x-A_0}<4p_i .
\]
The upper estimate gives $Z-A_1<2p_i$ by the same
expansion. Now $(\beta-u^i)/H$ has trace zero and
denominator dividing $2B C_i$. Hence either $Z=A_1$
or $|Z-A_1|\ge\sqrt2/(B C_i)$. Since $C_i\ge6$
and $p_i=(1+u^{-i})/(B C_i^2)$, this proves
$\beta=u^i$ and $\chi(X')=H\beta'/H'=1$.

\paragraph{The denominator.}
The restriction $X'-1$ vanishes at the second pair
and has zero unit coefficient. Its remaining coordinates
therefore lie on the line of $v$.
The vectors $p=qh$ and $z_0=qv$ are integral, the
latter since $\sqrt b\,z_0$ is integral by the
dimension row and $b$ is squarefree. Moreover $z_0$
is primitive. A prime dividing every entry divides
$q$ by its squared length, then divides every entry
of $p$ by the same dimension formula.
Thus $X'-1$ is an integral multiple of $z_0$.
Its dimension is a multiple of $q$, so
\[
 0\equiv F/H'-1
    =u^i\frac{1+u^{mi}}{1+u^i}-1
                  \equiv-m-1\pmod q .
\]
Here $u^i\equiv-1$ and the quotient is the alternating
polynomial of length $m$. This gives $q\le(m+1)/2$.

Choose a coordinate with $p_j\ne0$. All $(z_0)_j$
are nonzero, since otherwise $d_j\le1$. Write
$P=p_j$, $Z_0=(z_0)_j$. Since $d_j\mid2F$ by
\cite{BSP}, the equality $q d_j=P+\sqrt b\,w^n Z_0$
implies $d_j\mid4(P^2+bZ_0^2)$. Now
$P^2+bZ_0^2\le2q^2$ by orthogonality. Consequently
\[
 \frac{\sqrt b\,|P Z_0|(w^n-w^{-n})-2q^2}{q^2}
              \le|N(d_j)|\le16(P^2+bZ_0^2)^2\le64q^4 .
\]
For $m\ge9$ this fails already at $i=2$, since
$w^{2m}>64((m+1)/2)^6+2((m+1)/2)^2+1$
at nine and the successive ratios preserve it.
The odd divisor $q>1$ rules out $m=3,7$.
At $m=5$ we must have $q=3$ and $i=2$ by the
same inequality. Here $b=2$, and both vectors have
squared length nine. Neither can be axial since
$z_0$ is primitive and $q$ is minimal. Thus
$|P|,|Z_0|\in\{1,2\}$, and all four choices fail
the middle bound.
\end{proof}

\subsection{The smaller pair at five}
\begin{proposition}\label{prop:freeqmfive}
The field of discriminant five cannot occur.
\end{proposition}
\begin{proof}
Write $\phi=(1+\sqrt5)/2$, $u=\phi^2$.
In the full induction the two pairs together have
reciprocal mass $1/2$. For $V=ST^2S$ the sum of
the vacuum entries on those four positions is
$(1+\delta)/2$ by \eqref{eq:freeAB}, or by projecting
the indicator vector to the unit of $A$.
Use \eqref{eq:twoRmin} with the bound on $4S+V$
and indicator squared norm at most eight. This gives
\[
   2\le 2+(1+\delta)/2\le
       3\sqrt{\frac{2(T_i+2)}{5(T_i-2)}}+
                                 \frac4{\sqrt{T_i-2}} .
\]
Thus $i\le7$ since $T_8=2207$. Also $l\le16 C_i$,
since at $n\ge4$ we get $s\le14/15$ by
\eqref{eq:freeqmcost} and at $n=3$ we have $C_n=2$.

We first enumerate only the smaller pair.
Write $M=H+H'$, $R=(H-H')/\sqrt5$, and let
$(x\pm\sqrt5\,z)/2$ be the nonunit parts of its
two rows. Thus
\begin{equation}\label{eq:freeqm5rows}
      x^2=M-4,\qquad z^2=M/5,\qquad
      x\cdot z=R,\qquad x\equiv z\pmod2 .
\end{equation}
Drop the unit coordinate in $d$ as before.
Put $b=1$ at odd indices and $b=5$ at even indices.
Then
\begin{gather}
    a d=p+\sqrt b\,\phi^n v,\qquad
    p^2=a C_i,\qquad b v^2=a l,\qquad p\cdot v=0,
                        \label{eq:freeqm5v}\\
    p=\frac{2a(Rz-M x/5)}{\|x\times z\|^2},
             \qquad v\parallel x\times z,\quad v\ge0 .
                        \notag
\end{gather}
Indeed project the unit onto the first two rows
and divide by $s$. The result is $(1,p/a)$ by
orthogonality to the two smaller rows. Its nonunit
part is also $-\Tr_K(e/P_i)/a$ where $e$ is the
nonunit part of the row at $H$. Hence $p$ is integral.
The remainder transforms by $-u^{-n}$ under conjugation
as at eight, so $v$ is rational and then integral
since $\sqrt b\,v$ is integral.

The test \rankfile{checks/freeqm.py}{\texttt{freeqm.py}} gives $500$ choices in
\eqref{eq:freeqm5v}. All have some $p_j v_j\ne0$.
For such an index,
\[
 d_j\mid 2l(p_j^2+bv_j^2),\qquad
      \frac{\phi^n-\phi^{-n}-al}{a^2}\le
                  |N(d_j)|\le 4a^2 l^4.
\]
Indeed $d_j\mid 2F$ and $aF=l(1+\phi^{2n})$.
Use $p_j^2+bv_j^2\le al$ by orthogonality and the
two lengths. Thus $n<100$ since $a<l\le288$.

For these indices require the dimensions and their
quotients into $2F$ to be algebraic integers. The
remaining $25$ possibilities give six nonnegative
integral tensors in the order of Section~\ref{sec:freeqa},
with the first two equivalent. We display one
column $W$ with $W^2=1+mW$ in each.
\[
\begin{array}{rrr|l|cc}
 i&l&n&\text{tensor of }A&W&m\\\hline
 2&10&4&1,0,0,1,1,0,4,4,0,4&X&1\\
 3&15&7&5,5,3,10,5,0,15,8,0,11&Z&11\\
 4&25&6&7,4,8,3,5,0,1,3,0,11&Z&11\\
 4&25&6&11,1,11,0,1,0,1,0,0,11&Y&1\\
 6&65&8&29,1,29,0,1,0,1,0,0,29&Y&1
\end{array}
\]
In every case the preimage of this two-dimensional
subring contradicts the hypothesis on proper
subcategories.
\end{proof}

\begin{theorem}\label{thm:freeqall}
Let $\cC$ have commutative Grothendieck ring of rank
eight, trivial universal grading, two invertible
objects acting freely, and quadratic Frobenius--Perron
dimension. If every proper fusion subcategory is
integral then the ring is $\mathcal J_6$.
\end{theorem}
\begin{proof}
Apply Theorems~\ref{thm:freeqd} and~\ref{thm:freeqa}
and the exclusions above.
\end{proof}

\section{Two cyclic Haagerup--Izumi duals}\label{sec:hidual}
In rank six the two small generalized Haagerup duals
come from orders four and five \cite[\S20]{R6}.
At orders six and seven, duality with respect to
$A=1+\rho$ gives rank eight in both cases.
Only the dual at order six has a line of order two.

\begin{theorem}\label{thm:hidual}
For $n=6,7$ there is a commutative ungraded
Grothendieck ring $\mathcal J_n$ of rank eight with the
following rules. Put $G=C_n$, $r=|G[2]|$,
$m=(n-r)/2$ and $d=(n+\sqrt{n^2+4})/2$.
Use the basis
\[
 \begin{array}{c|cccc}
 &\beta_z&P_z&\Pi_g&X_i\\\hline
 \text{dimension}&1&d&d+1&d-1\\
 \text{number}&r&r&m&m
 \end{array}
\]
where $z\in G[2]$, $g$ indexes the other inverse
pairs and $i\in\Z/m$. All basis elements are self-dual.
Write $R$ for the sum of the nonlines and set
$I_z=\beta_z+P_z$, $I_g=\Pi_g$ otherwise, so $I_g=I_{-g}$.
The $\beta_z$ multiply by addition, translate the
indices of $P$ and $I$, and act regularly on $X$
when $n=6$. With $\beta_0=1$ use
\begin{equation}\label{eq:hiI}
       I_g I_h=I_{g+h}+I_{g-h}+R,\qquad I_g X_i=R.
\end{equation}
For $n=6$, naming the $X$'s suitably, we have
\[
 X_0^2=1+P_3+\Pi_1+\Pi_2+X_0,\qquad X_1=\beta_3 X_0 .
\]
For $n=7$ we have
\[
 X_i^2=1+\sum_g\Pi_g+X_i+X_{i+1},\qquad
 X_i X_{i+1}=P_0+\sum_g\Pi_g+X_i ,
\]
where each sum takes one representative of each inverse
pair outside $G[2]$.
\end{theorem}
\begin{proof}
Start with the rules
$\rho g=(-g)\rho$, $\rho^2=1+\sum_g g\rho$.
For $n=6$ use the existence in
\cite[Example~4.5 and (2.22)]{GID}, for $n=7$ use
\cite[Theorem~A(1) and Theorem~2.8]{GSY}. These give
a connected separable algebra of the indicated form.
At order seven choose one of the positive conjugates
whose matrix was checked to be Hermitian in
\cite[Remark~3.8]{GSY}. By the criterion there the
ambient category is unitary. The right $A$-modules
form a semisimple indecomposable module category,
hence admit a presentation by a haploid Q-system
by \cite[Corollary~3.8]{CGGH}. Its bimodule category
therefore gives a unitary model of the dual.
For the even case we use also the lift of the involution
to the center in \cite[Theorem~3.8]{GID}.
We do not use the conjectural part of the modular data
in that paper.

In right modules the $t_g=gA$ are distinct simples,
and $g\rho A=t_g+x$ for a common simple $x$.
This follows by free adjunction, since the Gram
matrix of the $g\rho A$ is identity plus the all-ones
matrix. With dimension normalized by $\dim A$,
$x$ has dimension $d-1$. These are all the simples
and $gx=x$. In bimodules put $I_g=AgA$, $R=Ax$,
writing juxtaposition here for tensor product before
passing to balanced products. We have
\[
 \langle I_g,I_h\rangle=\delta_{g,h}+\delta_{g,-h},
       \qquad A g\rho A=I_g+R.
\]
In particular the nonfixed pairs yield the stated
self-dual $\Pi_g$. The two summands at zero are
$1,P_0$. A central lift of $z$ gives an invertible
bimodule $\beta_z$ by tensoring with $A$. Its right
module is $t_z$, and it commutes with every bimodule.
Thus $I_z=\beta_z I_0$ and $P_z=\beta_zP_0$.
Taking the balanced product of two free bimodules gives
the first formula of \eqref{eq:hiI}.

On forgetting the left action, $I_g$ restricts to
$t_g+t_{-g}+x$, so each $P_z,\Pi_g$ occurs once in $R$.
Every remaining simple restricts to $a_i x$ and occurs
$a_i$ times in $R$, by adjunction. Comparing dimensions,
\[
                  \sum a_i^2=(n-r)/2\le3.
\]
This proves the asserted list since all $a_i=1$.
It also proves $I_g X_i=R$ by freeness and $gx=x$.
The opposite order gives the same product by duality,
since $R=I_0^2-2I_0$ is self-dual.
The span of the $\beta_z,P_z,\Pi_g$ and $R$ is
central of dimension $2r+m+1\ge6$. Thus the ring
is commutative, as a noncommutative algebra here would
have center of dimension five.

For $X_i X_j$ put $a=\#\{z:\beta_z X_i=X_j^*\}$.
By \eqref{eq:hiI} its coefficient at each $\Pi_g$ is one,
and at exactly one of $\beta_z,P_z$ it is one for each
$z$, at the line precisely in the indicated equality.
The remaining coefficient sum is $m-2+a$ by dimension.
Write $T_{ijk}=[X_i X_j X_k:1]$, a symmetric tensor.

\paragraph{Order six.}
If $\beta_3$ fixed both $X$'s there would be a character
\[
       \beta_3\mapsto-1,\quad P_0\mapsto-1,\quad
             \Pi_g,X_i\mapsto0.
\]
Indeed $R$ vanishes, and the products of $X$'s use
both lines or both $P$'s. This character has codegree
four. Its induction simple in the common center would
have dimension
\[
                      6(1+d^2)/4=3+9d .
\]
After forgetting into the original Haagerup--Izumi
category it would therefore have three lines counting
multiplicities. This is impossible. The pairings of
inductions of lines $g,h$ there are
$n(\delta_{g,h}+\delta_{g,-h})$, by summing conjugations.
The three lines must all lie in one inverse pair,
and in a nonfixed pair their multiplicities agree.
At zero the multiplicities are at most two by the
degrees of the simple representations of the original
ring (restrict to the cyclic group and use inversion
by $\rho$). At three use the central lift again.

Thus the involution exchanges the $X$'s, and each
$X_i X_j$ contains exactly one $X$. If $X_0^*=X_1$,
then $X_0^2=X_1^2$ is self-dual, impossible. Choose
the name $X_0$ so that it occurs in its own square.
This gives all the stated products.

\paragraph{Order seven.}
Now $\sum_k T_{ijk}=1+\delta_{i,j^*}$.
Suppose first that $X_1^*=X_2$ and $X_0$ is self-dual.
Invariance under duality gives
$T_{012}+2T_{112}=2$ and $T_{012}\le1$.
Hence $T_{112}=1$, $T_{012}=T_{011}=0$,
$T_{001}=T_{002}=1$.
This contradicts
$\langle X_0^2,X_1 X_2\rangle=\|X_0 X_1\|^2$,
since after removing equal contributions of four
from the other basis elements the two sides are
two and one.

All $X_i$ are therefore self-dual.
If $T_{012}=1$, the same norm identity with
$\langle X_i^2,X_j^2\rangle$ gives zero versus one
after the common four. Otherwise orient $i\to j$
when $T_{iij}=1$. Each edge has exactly one orientation,
and $T_{iii}$ is two minus the outdegree.
A transitive orientation fails the norm identity for
the source and sink. The cycle gives the asserted rules.
Finally $P_0^2=1+R$ puts every nonline in the adjoint
subcategory and the products give the remaining line.
\end{proof}

\paragraph{An explicit matrix for No.~77.}
Here is a direct check at seven, independent of the general
existence formula. Use the normalization of
\cite[Definition~2.1]{GSY} with $\omega=1$ and put
\[
 \begin{gathered}
 a=1/d,\quad t=-\frac{1+a}{7}=-\frac{a}{1-a},\quad
 u=\mathrm i\sqrt{-t},\quad Y=t-u,\quad M=Y\overline Y=t^2-t,\\
 S=-t/2+(2+a/2)u,\qquad \Delta=a(1-u),\\
 P(X)=X^3-SX^2+Y\overline S X-MY .
 \end{gathered}
\]
The discriminant is $\Delta^2$. Order the roots $r,s,q$ so
$(r-s)(s-q)(q-r)=\Delta$. All three have squared modulus $M$.
Indeed $z\mapsto M/\overline z$ permutes them by the coefficients
of $P$. It sends their difference product to
$-Y\overline\Delta/\overline Y=\Delta$ since
$\Delta/Y=u(1-a)$. This even involution on three letters
is the identity.

Use indices modulo seven and take $A_{g,0}=t+[g=0]$.
The five entries
\[
 (A_{1,2},A_{1,3},A_{1,4},A_{1,5},A_{2,4})
               =(r,Y,\overline q,Y,s)
\]
determine all the others by
$A_{g,h}=A_{-h,g-h}=\overline{A_{h,g}}$.
For the verification in
\rankfile{checks/inventory.gp}{\nolinkurl{checks/inventory.gp}},
reduce modulo $a^2+7a-1$, $u^2-t$ and $P(r)$, using
$s+q=S-r$ and $s-q=-\Delta/P'(r)$. This gives
(E1)--(E4) and the cubic identity (C) of \cite[\S2]{GSY}
for every choice of indices. Thus the matrix is Hermitian
and satisfies the Q-system boundary (2.9).
The reconstruction and unitarity criteria in
\cite[Theorems~2.5 and~2.8, Remark~2.9]{GSY} apply.

\subsection{An order-eight input and a noncommutative quotient}
A third construction uses the next cyclic group.
The distinction between the two types of splitting in
this construction matters for the duality.

\begin{theorem}\label{thm:hideeq}
There is an ungraded noncommutative Grothendieck ring
$\mathcal J'_8$ of dimension $136+32\sqrt{17}$ and
rank eight with no nonunit line. Put $d=4+\sqrt{17}$.
The dimensions of $1,U,V,W,Y_+,Y_-,Z_+,Z_-$ are
\[
       1,\ d,\ d+1,\ d-1,\quad
           (d+1)/2\ \text{twice},\quad (d-1)/2\ \text{twice}.
\]
Only $Z_+,Z_-$ are exchanged by duality. The following
proof gives the products.
\end{theorem}
\begin{proof}
Use $G=C_8$ and the category of
\cite[Examples~4.4 and 6.10]{GID}. Its involution
lifts to a central boson since $\epsilon_4(g)=(-1)^g$.
Take the same bimodules for $1+\rho$ as above.
All calculations through the general formula for
$\sum_k T_{ijk}$ apply with $r=2,m=3$. Indeed
$\sum a_i^2=3$ still gives three simples. The rank is
ten with center of dimension at least eight, so the
ring is again commutative. Write $\beta=\beta_4$.

The action of $\beta$ on the three $X$'s is nontrivial.
Otherwise the codegree-four argument above would give
a central simple of dimension $4+16d$ in the original
center. Four lines counted with multiplicities are
impossible also here. At a nonfixed pair the induction
of $g$ is multiplicity-free. To see this, in the tube
algebra at $g$ the summands
$\Hom(g a,a g)$ indexed by nonlines $a$ vanish.
The line summands form a twisted group algebra of the
cyclic group and hence commute. Equivalently their
nonzero generators compose by group addition up to a
nonzero scalar. This corner is the endomorphism algebra
of induction at $g$ \cite[\S2]{GID}.

Write the three as $B,\beta B,C$ with $\beta C=C$.
In the symmetric triple tensor let $v=T_{CCB}$,
$t=T_{CBB}$. Multiplying two positions by $\beta$
does not change an entry. The coefficient sums give
\[
                T_{CCC}+2v=3,\qquad v+2t=1 .
\]
Thus $T_{CCC}=v=1$, $t=0$. The two entries on triples
from $B,\beta B$, distinguished by parity, sum to two.
They are both one. Indeed this is automatic if
$B^*=\beta B$. Otherwise, if they differed, take
$\beta=P_0=-1$, $\Pi_g=C=0$ and send $B$ to a root
of $b^2=2\pm 2b$, with the sign given by the difference
of the entries. The formulas above give a character.
But its codegree $4+2b^2$ lies outside
$\Q(\sqrt{17})$, contrary to simultaneous induction.

\paragraph{Condensing the line.}
The central equivalence for the dual sends the boson
to the central lift of $\beta$ by its action on
$A$-modules. Take modules for $1+\beta$ in the dual.
We write $F$ for the free tensor functor. Each free
orbit of length two gives a simple, and each fixed
point gives two simples interchanged by the sign
automorphism of the algebra, by free adjunction as in
Proposition~\ref{prop:irrregular}. Here
\[
\begin{gathered}
 U=F(P_0),\quad V=F(\Pi_1)=F(\Pi_3),\quad W=F(B),\\
 Y=F(\Pi_2)=Y_++Y_-,\qquad Z=F(C)=Z_++Z_- .
\end{gathered}
\]
The sign automorphism gives a tensor automorphism
on the ring. On the invariant part put
$R'=2U+2V+Y+2W+Z$. We have
\[
\begin{array}{ll}
 U^2=1+R',& UV=V+R',\qquad UY=Y+R',\\
 V^2=1+U+Y+R',& VY=2V+R',\qquad Y^2=2+2U+R',\\
 (1+U)W=VW=YW=R',& (1+U)Z=VZ=YZ=R',\\
 W^2=1+U+2V+Y+2W,& WZ=2U+2V+Y+Z,\\
 Z^2=2+2V+Y+2W+Z.&
\end{array}
\]
This is just the image of the bimodule calculation.

\paragraph{The two differences.}
Put $a=Y_+-Y_-$, $b=Z_+-Z_-$.
Left multiplication by each of $U,V,W,Y,Z$ on
$(a,b)$ has a real symmetric integral matrix. For
$V,W,Y,Z$ all four entries are $\pm1$, by looking at
the coefficients of $Y,Z$ in their products with
$Y,Z$. For example if $L Y$ has coefficient one at
$Z$, then $L Y_+$ has just one of the two $Z$'s.

The six characters of the invariant algebra are the
two dimension rows and the following four, by direct
substitution:
\[
 \begin{array}{rrrrr}
 U&V&W&Y&Z\\\hline
  1&0&0&-2&0\\
  1&-2&0&2&0\\
 -1&0&0&0&2\\
 -1&0&2&0&-2
 \end{array}
\]
No dimension row can occur on the differences, since
the eigenvalues at $V$ must be among $0,\pm2,\pm\sqrt2$.
Thus by the nonzero matrices of $V,W$ the second and
fourth rows each occur once. If $J$ is the two-by-two
interchange matrix we may name the signs so that the
left actions are
\[
 U=J,\quad V=-I-J,\quad W=I-J,\quad
                 Y=I+J,\quad Z=-I+J .
\]
Indeed $U$ has trace zero and integral entries, and
a diagonal choice makes $V$ diagonal.

Write $a^*=e a$, $b^*=f b$, with $e,f=\pm1$.
Right actions follow by duality. Products of differences
lie in the invariant space and are determined by
$\tau(Luv)=\tau((Lu)v)$ for differences $u,v$ and
invariant $L$. Here $\tau(a^2)=2e,\tau(b^2)=2f$,
$\tau(ab)=0$. For instance
\[
 a^2=e(2-2V+2W+Y-Z).
\]
The coefficients in $4Y_+^2=Y^2+a^2+Ya+aY$
are given on the two pairs by
\[
                (1+e)Y+2a+(1-e)Z+(1+ef)b .
\]
Divisibility by four gives $e=1,f=-1$.
This proves noncommutativity, since $Ua=b$ while
$aU=-b$. Finally $U^2$ contains every simple, proving
the assertion on grading.
\end{proof}
\section{Centralizers in near-group doubles}\label{sec:ngcenter}

We give three other constructions. Two different
Grothendieck rings occur in the same dimension in the
odd case. We distinguish them by a third indicator.
In particular we do not need numerical identification of
modular data in \cite[Conjecture~2 and the discussion
following it]{EvansGannon}.

\begin{theorem}\label{thm:ngcenter}
The centralizer of the lines in the center of a unitary
$C_n+n$ category gives the following rank-eight rings.
\[
\begin{array}{c|c|c|c}
 n&D&\text{lines}&\text{rings}\\\hline
 4&96+64\sqrt2&2&\mathcal L_4\\
 5&5(2+(5+3\sqrt5)/2)^2&1&
    \mathcal L_{3,3},\ \mathcal L_9
\end{array}
\]
All three are realized, commutative and ungraded.
The last two are simple as fusion rings.
\end{theorem}

\subsection{The common part of the table}
Write $d^2=n(1+d)$, $d>0$, and $\rho$ for the
nonline of the near-group category. We use the center
calculation \cite[(4.51)--(4.57)]{EvansGannon}.
The lines $a_i$ lie over $i\in C_n$, the $b_i$ over
$i+\rho$, the $c_{ij}=c_{ji}$ over $i+j+\rho$
(here $i,j$ are \emph{distinct summands}), and all
other simples over $\rho$. The twists of the first
three kinds are $\xi^{i^2},\xi^{i^2},\xi^{ij}$
for a primitive $n$th root $\xi$. Tensoring by $a_k$
translates the indices of these three families by $k$.
Consequently the centralizer has basis
\[
  a_h,\ B_h=b_h\quad(h\in H=C_n[2]),\qquad
  C_i=c_{i,-i}\quad(i\in (C_n\setminus H)/\{\pm1\}),
  \qquad W_j\quad(j\in J),
\]
where $W_j$ lie over $\rho$. It has dimension $n(d+2)^2$
by the centralizer formula, so $|J|=3,4$ respectively.
For $n=4$ the nontrivial line $g=a_2$ fixes $C_1$.
Denote the action on $J$ by $j\mapsto hj$ for $a_h$.

Here is a rule for recovering the table. Use the line
action and duality first. In any other product the
multiplicities of the $B_h$ and $C_i$ are obtained by
forgetting and subtracting the already known line
terms. Indeed their restrictions have disjoint nonempty
supports on the near-group lines. Reciprocity then
gives all except the symmetric tensor
\[
                  T_{ijk}=[W_iW_jW_k:1].
\]
In particular, putting $\delta_h(i,j)=[hi=j^*]$,
\begin{equation}\label{eq:ngww}
 W_iW_j=\sum_{h\in H}\big(\delta_h(i,j)a_h+
        (1-\delta_h(i,j))B_h\big)+\sum_l C_l+
              \sum_k T_{ijk}W_{k^*}.
\end{equation}
Since there are three summands before the $W$ terms,
\[
  \sum_k T_{ijk}=n-3+\sum_h\delta_h(i,j)
\]
by restriction. Also $T$ is invariant under simultaneous
duality and under applying any $h$ in two slots.
Commutativity and associativity require
\[
     \sum_h [\delta_h(i,j)=\delta_h(k,l)]
                  +\sum_v T_{ijv} T_{klv^*}
\]
to be symmetric in the four indices. This is the unit
coefficient of the fourfold product with the constant
number of $C$ labels subtracted.

For clarity, the short calculation in \rankfile{checks/centers.py}{\texttt{centers.py}}
starts with the pair sums. For every orbit of unordered
triples under duality, subtract all its incidences from
the pair sums, with a common coefficient ranging from
zero until one sum would be negative. The other tests
are the preceding invariances and the four-index
symmetry. Up to relabeling the possibilities are as
follows.
\begin{itemize}
\item For $n=4$ label $J=\{0,1,2\}$. The line $g$
exchanges $1,2$, and duality fixes all three or
exchanges $1,2$. In the order of weakly increasing
triples, lexicographically, the entries are
\[
            1110001111,\qquad 1110000202,
\]
the latter only for trivial duality.
\item For $n=5$ all four labels are self-dual.
Take $L=C_3^2$ or $C_9$ and label $J$ by the nonzero
elements modulo sign. Then
\begin{equation}\label{eq:nineW}
 T_{ijk}=1-[k=\pm(i+j)]-[k=\pm(i-j)] .
\end{equation}
These are two different tables, with respectively
zero and three nonzero $T_{iii}$.
\end{itemize}
Indeed in the order-four case the line action and duality
are commuting involutions on three labels, hence either
trivial or the same transposition whenever nontrivial.
In the order-five case the numbers of assignments with
the given pair sums and duality are $708,16,0$ for
zero, one and two transpositions, with $9,0,0$ surviving
before relabeling.

\subsection{The even case}
Use the category of \cite[Example~9.5]{IzumiNear}.
Its existence can also be read with the evident index
correction in that example, where the second value
in the pair for $b(1),b(3)$ is printed as $b(2)$.
The character values lie in a $2$-power cyclotomic
field. In fact the near-group dimension $4(d+2)$
has norm a power of two, so this follows from
\cite{Cauchy,nearDLN} in the full center, since every
character of the centralizer extends to the full
complexified ring. The latter assertion follows by
simultaneous diagonalization of a unital inclusion
of commutative semisimple algebras.

For the second tensor in the list, quotient by $g=-1$
and write $b=B_0$, $w=W_1$. The rules above give
\[
                  b^2=1,\qquad bw=-w,\qquad
                  w^2=1-b-2w .
\]
A character nonzero on $w$ would require $\sqrt3$,
which excludes this tensor.

To determine duality, consider the simples $Y$ over
$\rho$ outside the centralizer. Under $a_1$ the
monodromy grade, a fourth root, changes sign.
Thus there are three such simples in grade $-1$,
the translates of $W_j$, and eight of odd grade
$\pm i$. Each orbit in odd grade has four labels,
since $g$ has monodromy $-1$ there and changes
the twist by a sign. The squared twist is constant
on any such orbit. The second indicator of $\rho$
is one \cite[Lemma~7.4 and Remark~3.11]{IzumiNear},
as the multiplicity space at zero has dimension one.
In the center formula for this indicator \cite{NS},
the $b_i$ contribute zero to the twist-square sum
and the $c_{ij}$ contribute $4(d+2)$. The $W_j$ and
their $a_1$ translates cancel. Hence the two odd
orbits have opposite squared twists.

In particular $Y^*$ belongs to the same orbit for
each odd $Y$ over $\rho$. Its character on the
centralizer is real, since all the translates have
the same restriction. The characters of $c_{ij}$
are zero on the $W_j$ by the center calculation.
All other columns have trivial monodromy with $g$
and cannot separate $W_1$ from $W_2$. Should these
labels be dual to one another, the odd columns
could not separate them either. This proves the
self-duality assertion for $\mathcal L_4$.

\subsection{Two inputs of order five}
Here are exact parameters for both types. Use
\cite[Lemma~7.4 and Theorem~9.1]{IzumiNear}.
Put $z=\sqrt5$, $r=\sqrt{-3}$, $w=e^{2\pi i/5}$,
and take
\[
 \langle i,j\rangle=w^{mij},\qquad a(j)=w^{2mj^2},
 \qquad B(j)=z b(j),\qquad B(0)=(z-3)/2 .
\]
The first solution is the one in \cite{R6},
\[
          m=1,\qquad c=-1,\qquad B(j)=w^{-j^2}\quad(j\ne0).
\]
For the second take $m=2$, $c=(r-1)/2$. Define
\[
 e=\frac{zrB(0)}{2(w^3-w^2)},\quad
 x=\frac{2e-1}{4},\quad y=\frac{-2e-1}{4},\qquad
 t^2=x^2-1,\quad tu=\frac{(3+z)e}{4}.
\]
Thus $e^2=(15-6z)/4$, $x,y\in(-1,1)$ and $u^2=y^2-1$.
Set
\[
        B(\pm1)=w^3(x\pm t),\qquad
        B(\pm2)=w^2(y\pm u).
\]
To obtain these formulas, factor $w^{-2j^2}$ out
of $B(j)$ so that the residual phases at opposite
indices are conjugate. The zero Fourier equation
gives $x+y=-1/2$, $x-y=e$ for their real parts.
The unit norms leave a sign for $tu$.

For both choices \rankfile{checks/five.py}{\texttt{five.py}} verifies $c^3\sum a=z$,
$\overline{B(j)}=a(j)B(-j)$, $|B(j)|^2=1-5[j=0]/d$
and
\begin{align*}
 \sum_j w^{mhj}B(j)&=zc a(h) B(h),\\
 \sum_j B(j+h)B(j+k)\overline{B(j)}
   &=z w^{-mhk}B(h)B(k)-5c/d
\end{align*}
for all shifts. These are the required equations,
using \cite[(9.8)]{IzumiNear} for the Fourier convention.
By the trace of $j_1j_2$ in
\cite[Remark~3.11 and Lemma~7.4]{IzumiNear},
\[
       \nu_3(\rho)=\frac c z\sum_j w^{-mj^2}a(j)
               =\begin{cases}-1&m=1,\\-c&m=2.\end{cases}
\]

\subsection{Identifying the factors}
The pointed part for $n=5$ is nondegenerate, so the
full center is its product with the centralizer.
Write $\sum_j\xi^{j^2}=\eta z$, $\eta=\pm1$,
and $\theta_i$ for the twists of the $W_i$.
On factoring the third twist sum over $\rho$,
\begin{align*}
 5(d+2)\nu_3(\rho)
     &=-\eta z\left((1+d)+(d+2)\frac{-\eta z-1}{2}
                                      +d\sum_i\theta_i^3\right),\\
 \sum_i\theta_i^3&=\frac{3\eta-1}{2}-3\eta\nu_3(\rho).
\end{align*}
Here $\sum_j\xi^{3j^2}=-\eta z$ and $z(d+2)=3d$.

We spell out the field test that reads off $L$.
For each nontrivial character $\lambda$ of $L$
modulo inversion there is a character of the fusion
ring given by
\[
     B_0\longmapsto-1,\quad C_i\longmapsto0,\quad
     W_j\longmapsto -\lambda(j)-\lambda(-j).
\]
Indeed the last four values sum to one and their
products follow from \eqref{eq:nineW}. The other
products follow from the restriction rule above,
using that each $B_0^2$, $B_0C_i$, $C_iC_j$ contains
each $W$ once. These four characters are the $W$
columns by \cite[(4.57)]{EvansGannon}, since precisely
those columns take value $-1$ on $B_0$.
Consequently their values are rational for $C_3^2$,
and generate the real cubic field of conductor nine
for $C_9$.

For $m=1$, the two possible cube sums are $4,-5$.
Only the first is possible, giving $\theta_i^3=1$
for all four labels. Balancing puts the character
values in $\Q(\zeta_{15})$, which excludes the cubic
field. For $m=2$, the cube sum is nonreal. If all
four $W$ characters were rational, the corresponding
columns in the full center would be fixed by every
Galois automorphism, since their pointed character
is trivial. The Galois relation in the center
\cite[Theorem~II]{nearDLN} gives
$\theta_i^{a^2}=\theta_i$ for every $a$ prime to
the exponent. Thus their orders divide $24$. The
exponent is odd by \cite{Cauchy}, since the norm of
$5(d+2)$ is odd. This contradicts the cube sum and
gives $L=C_9$.

Finally $B_0^2$ contains $B_0$, every $W$ and
every $C$. It also contains $B_2$ in the even case,
where $C$ is fixed by $g$. This gives trivial
universal grading in both cases. For $n=5$ the square
of each $C$ contains $B_0$ and each $W_i^2$ contains
both $C$ labels, proving simplicity. This completes
the proof of Theorem~\ref{thm:ngcenter}.%

\section{Two further rings of types A and D}\label{sec:ade}
\begin{proposition}\label{prop:aderings}
There are ungraded commutative examples
\[
\begin{array}{c|c|c|c}
 &D &[K:\Q]&\text{lines}\\ \hline
 \mathcal P_{14}&4/\sin^2(\pi/16)&4&2\\
 \mathcal D_{14}&13/(4\sin^2(\pi/26))&6&1 .
\end{array}
\]
The only nontrivial proper subcategory in the first
ring is pointed, and the second ring is simple.
\end{proposition}
\begin{proof}
In $\mathcal P_{14}$ label the even simples of
$\SU(2)_{14}$ by $X_i=V_{2i}$, $0\le i\le7$.
The line $X_7$ sends $i$ to $7-i$, and
\[
    X_iX_j=\sum_{a=|i-j|}^{\min(i+j,14-i-j)} X_a .
\]
The square of each nonline contains the generator $X_1$.

For $\mathcal D_{14}$ take the local modules of the
algebra $V_0+V_{24}$ in $\SU(2)_{24}$.
By \cite[\S\S6--7]{KO} the free module map on the
even part identifies $V_{2i}$ and $V_{24-2i}$
with image $X_i$, $0\le i<6$, and sends $V_{12}$ to
$Y_++Y_-$. It gives all products of $X$ labels by
the preceding rule with $14$ changed to $24$
before identification. By \cite[Theorem~7.2]{KO},
\[
     Y_\pm^2=X_0+X_2+X_4+Y_\pm,\qquad
     Y_+Y_-=X_1+X_3+X_5 .
\]
These rules and reciprocity specify every product.
All objects are self-dual. Each $X_i$ with $i>0$
generates, since its square contains $X_1$.
Each $Y$ generates by its square as well.
The dimensions follow from the usual sine formula
with factors $1/2,1/4$ respectively, and generate
the real cyclotomic fields of conductors $16,13$.
\end{proof}

\rankchapter{eh}{Matrix blocks, odd norms and translated units}{%
We treat the remaining noncommutative character tables and the
restrictions from an odd norm of $D$. The final sections
introduce the argument with translated units used to prove
finiteness.}
\section{The extended Haagerup dimension}\label{sec:eh}
\hyperlink{cite.R6}{The rank-six paper} recovers $\mathcal{EH}_1$ at a
cubic dimension with a single ramified prime.
In rank eight the same dimension determines the
three other rings in this Morita class, together.

\begin{theorem}\label{thm:eh}
Let $\cC$ have rank eight and let $D$ be the largest
root of
\[
             x^3-585x^2+8450x-21125 .
\]
Then $\cC$ has a positive spherical conjugate and
its Grothendieck ring is one of
$\mathcal{EH}_2,\mathcal{EH}_3,\mathcal{EH}_4$.
All three occur. They are noncommutative and simple
as based rings. Each is determined by the dimension
of its unique dual pair.
\end{theorem}

\subsection{A saturated cubic mode}
Let $r$ be the positive root of $r^3-r^2-4r-1=0$.
Then $K=\Q(r)$ is cyclic of conductor thirteen with
integral basis $1,r,r^2$, by the discriminant $13^2$.
Write $p=1/D$. Directly
\[
       p=(22+5r-5r^2)/65,\quad
       s=\Tr_K p=2/5,\qquad
       \frac{3\Tr_K(p^2)-s^2}2=\frac1{13}.
\]
In particular $D$ is irrational. The universal grading
is trivial. Indeed its order divides $D$, so the only
possible nontrivial order at most eight is five.
Each homogeneous component would have at least three
simples since it affords the neutral dimension character
and all conjugates, with neutral dimension $D/5$.

We have a spherical structure by \cite[Theorem~3.2]{R7}.
Use the three vacuum translates as source, with coefficients
of a unit Fourier vector of nonconstant type. The three
Perron induction labels after $S$ use up the entire squared
bound $1/13$ by Theorem~\ref{li:fourier}. Indeed their vacuum
entries are the conjugates of $p$, and the expression above
is the squared Fourier modulus. The argument uses no
multiplicity-one assertion on the other labels. Their
vacuum entries $1/f_V$ must therefore have zero Fourier
coefficient. All complementary codegrees are rational.

Every rational codegree is at least five by
Corollary~\ref{li:primeexp} and $N_K(D)=5^3\,13^2$.
If $E$ were rational, at least three scalar slots
outside the Perron orbit would have codegree $E$,
since the spherical character generates $K$. Also
$65\mid E$ since $D\mid E$. These slots and the at
most two others cannot give reciprocal mass $3/5$.
Thus $E$ is a conjugate of $D$ and we pass to
the positive conjugate. Now every rational codegree
divides $D$, hence equals five. Their degrees must
sum to three and their squared degrees to five.
This gives one rational character $\lambda$ and one
matrix block of degree two. By Lemma~\ref{lem:matrix8},
there is exactly one dual pair $X,X^*$.

\subsection{Three integral coordinates}
Write
\[
         d_i=a_i(1+r)+b_i r+c_i(r+r^2),\qquad
         v_i=(a_i,b_i,c_i).
\]
By Proposition~\ref{li:fields} the $d_i$ lie in $K$.
The change of integral basis has determinant one, so the coordinates are integers.
In this basis $5\Tr_K(pxy)$ is the ordinary dot
product. Thus the matrix with columns $v_i$ satisfies
\begin{equation}\label{eq:ehframe}
             \sum_i v_i^{\mathsf t}v_i=5I,\qquad
                 v_{\one}=(1,-1,0),
\end{equation}
with $v_i$ viewed as row vectors in the sum. This follows
from orthogonality of the three conjugate rows.

In fact $c_i$ is precisely the second indicator at each
nonunit. Inverse Frobenius at two sends $r$ to
$3+r-r^2$, giving
\[
                     D/\sigma D=1+5(r+r^2).
\]
By Proposition~\ref{li:rotation} the second indicator sum
minus the unit is zero on both complementary factors,
and has this ratio minus one on the dimension character.
Inversion with $5\Tr_K(pxy)$ proves the assertion.
All signs on self-duals are positive by the same proposition,
since the exponent is odd and the indicator sum is an
actual object.

The rows $a,b$ outside the unit have squared lengths
four and dot product one. Thus all entries are
$0,\pm1$. The two columns of the pair are equal,
with $c=0$. Their common first two coordinates
$(x,y)$ are $(1,0),(0,1)$ or $(1,1)$, since a nontrivial
line would have odd order and its order would divide
$D$, requiring at least two dual pairs.
On the five remaining columns $c=1$, so the two rows
have sums zero, squared lengths $4-2x,4-2y$, and dot
product $1-2xy$.

\subsection{Which residue character?}
Let $d_s$ denote evaluation at $r=s$ modulo five,
for $s=1,2,3$. We claim that $\lambda$ reduces to one
of these characters. For the matrix trace $t$ we have
\[
      5\tau=a-b+\lambda+t,\qquad
              d_1+d_2+d_3\equiv\lambda+t\pmod5 .
\]
Indeed $5p$ reduces to $-1$ at all three places.
If none of the three characters agreed with $\lambda$,
we could take an integral class $L$ reducing to zero
at all three and to one at $\lambda$, by comaximality
of distinct kernels. Thus $t(L^j)=-1\bmod5$ for
all $j\ge1$. But the first two power sums give
determinant one modulo five, and the third then gives
two, impossible.

Every entry of $\lambda$ is $0,\pm1$. Indeed it has
squared length five, and a single nonunit entry of
absolute value two would contradict orthogonality
to dimension. Evaluating at $X$ now forces
$s=3,1,2$, respectively. At each choice the two
zero-sum rows above give just the following columns.
In the last column a sign pair is the first two coordinates
of one of the five self-dual nonunits.
\[
\begin{array}{c|c|c|l}
 (x,y)&s&d_X&(a,b)\ \text{at }c=1\\\hline
 (1,0)&3&1+r&(-1,-1),(0,-1),(0,1),(0,1),(1,0)\\
 (0,1)&1&r&(-1,0),(-1,0),(0,-1),(1,0),(1,1)\\
 (1,1)&2&1+2r&(-1,1),(0,-1),(0,0),(0,0),(1,0)
\end{array}
\]
For the first two rows the supports of sizes two
and four meet in one place with equal signs. For the
last they meet once with opposite signs. In each
case one of the two choices of sign gives a residue
$\pm2$ on some column. For example for the first row
the other choice contains $(-1,0)$ with residue $-2$.
This also determines the whole row $\lambda$ uniquely.

\subsection{Uniqueness and realization}
The three dimension characters and $\lambda$ determine
$t$ and $\tr(M_i M_j)$ by applying $\tau$ to simples
and to pairs. For the traceless matrices
$B_i=M_i-t_i I/2$ they therefore determine the
bilinear Gram matrix. The remaining trilinear form
$\tr(B_i B_j B_k)$ is alternating and is determined up
to one global sign. Indeed its square on a triple is
$-1/2$ times the determinant of the corresponding
three-by-three Gram matrix, as one checks on the two
off-diagonal matrix units and $\operatorname{diag}(1,-1)$.
All triples follow from one independent triple by
linearity. Changing the sign gives opposite multiplication,
based isomorphic by duality. Inversion of
$\tau(X_i X_j X_k^*)$ now determines the ring.

For existence take the three categories of
\cite[\S2]{EH8}. They have the required dimension by
Morita equivalence with $\mathcal{EH}_1$ of \cite{R6}.
The displayed fusion tables there have rank eight
and dual pairs $(A,B),(X,\bar X),(Z,\bar Z)$
respectively. Their dimensions distinguish the rows,
lying respectively in $(3,4),(2,3),(6,7)$, also seen
by applying the positive dimension character to those
tables. No nonunit dimension in our list is integral
or quadratic. A proper subcategory with a nonunit
is impossible by Proposition~\ref{prop:shortbase},
since neither a Fibonacci object nor any line occurs
and $H_8$ has a different dimension. This proves
Theorem~\ref{thm:eh}.%

\section{The noncommutative cubic case}\label{sec:nccubic}
\begin{theorem}\label{thm:nccubic}
If $\cC$ has rank eight, $[K:\Q]=3$ and
$K_0(\cC)$ is noncommutative, then its Grothendieck ring
is one of $\mathcal{EH}_2,\mathcal{EH}_3,\mathcal{EH}_4$.
\end{theorem}

The key issue is to control the height even if the two
orders differ. In the ordinary order the matrix block
leaves a single character besides the three conjugates of
dimension. In the signed order there might instead be
two cubic orbits and a conjugate pair. We show how the
alternating trace in the first order bounds the height
of that alternative in the second.

\subsection{The two rational codegrees}
The universal grading is trivial. Each component would
have at least three simples by the degree of its neutral
dimension, leaving only $C_2$. The two grading twists
of the three Perron rows would already require six
scalar positions. They are distinct since their
codegrees distinguish the three places. There is no
nonunit line by Theorems~\ref{thm:paulifields},
\ref{thm:gthree}, \ref{thm:fourirr} and
Sections~\ref{sec:seven}, \ref{sec:six}. Indeed the
transitive orbits at four or six lines give quadratic
dimensions, and the three rings at three lines have
degrees two or four.

Use $\lambda,f$ for the remaining scalar row and its
codegree, and $t_X,b$ for matrix trace and codegree as
in Section~\ref{sec:matrix}. The simple dimensions
generate $K$ by Proposition~\ref{li:fields}. Put
\[
 c=\operatorname{cond} K,\quad N=N_K(D),\quad
 p=1/D,\quad s=\Tr p=1-1/f-2/b,\quad
 P(p)=\big(3\Tr(p^2)-s^2\big)/2.
\]
We have $f,b\ge4$ by Lemmas~\ref{lem:general2}
and~\ref{lem:three} and Theorem~\ref{li:three}.
Both rows are integral by Galois invariance. We will use
\begin{equation}\label{eq:nccbasic}
 fN\text{ square},\qquad c^2\mid N,\qquad
 (1-s)N\ge5c^2,\qquad cP(p)\le1,\qquad s\le2/\sqrt c .
\end{equation}
Use the determinant of the trace form
\cite[Lemmas~2.3 and 2.5]{R7}, the nonunit minors
\cite[Lemma~9.1]{R7}, and Theorem~\ref{li:fourier} on the ordinary Perron orbit.
For the last
inequality use the uniform cubic gap in the proof of
\cite[Theorem~9.2]{R7}. It gives $P(p)\ge s^2/4$
except possibly at $c=7,\ s=1/n$ with $n\ge2$.

\begin{lemma}\label{lem:nccfour}
Suppose $b=4$. Then there is exactly one dual pair
$X,X^*$, and $t_X=\pm1$, $\tr(M_X M_X^*)=3$.
In particular $f=4$ is impossible.
\end{lemma}
\begin{proof}
We have $\sum t_Y^2=8$ and $t_{\one}=2$. If the
nonunit traces are all even, the only nonzero one
is $\pm2$, giving a line by orthogonality to dimension.
With three pairs they would all be even. Indeed in
the notation of Lemma~\ref{lem:matrix8} the self-dual
matrices are scalar, and the determinant of
$t_Y I/2+P_i$ is $t_Y^2/4+1$. Thus there is just
one pair since all scalar rows are real.

Write $L_X=\tr(M_X M_X^*)$. By trace orthogonality
and the determinant congruence in the proof of
\cite[Lemma~2.3]{R7},
\[
       2L_X\ge t_X^2+4,\qquad L_X<4,\qquad
                       L_X\equiv t_X\pmod2.
\]
If $L_X=2$ then $M_X$ is purely skew with square $-I$.
For self-dual $Y$ its traceless part $B_Y=M_Y-t_Y I/2$
anticommutes with $M_X$. The commutator $[X,Y]$
lives entirely in the matrix block. Its squared
based norm is
\[
         \tfrac14\|2M_X B_Y\|_{\rm HS}^2
             =\tr(M_Y M_Y^*)-t_Y^2/2.
\]
Hence all traces are even, impossible. This proves
the assertions on $X$. The projection on the three
dimension rows gives
\begin{equation}\label{eq:nccx}
 \Tr(p d_X^2)=1/4-\lambda_X^2/f,\qquad
 \Tr(p d_X)=-t_X/4-\lambda_X/f .
\end{equation}
At $f=4$ the first forces $\lambda_X=0$. Thus equality
holds in Cauchy--Schwarz with $s=1/4$, forcing
$d_X=1$.
\end{proof}

\subsection{A height bound before descent}
Suppose that no conjugate is pseudo-unitary. Maximize
$E$ by transport. Put $\alpha=E/D$, $q=1/E$ and
$t=\Tr q$. By Proposition~\ref{li:descent}, at least one signed
complementary codegree is irrational.

An irrational complementary orbit needs three slots.
So the signed order is commutative and has three signed
dimension characters, three real characters with
conjugate codegrees $H$ and two further scalar
characters. The first six are real by the dimension
field assertion and uniqueness at each $H$. Since the
two orders have the same duality permutation, the last
two characters are exchanged by conjugation and there
is just one non-self-dual pair of simples. The common
codegree of the two characters is rational. We must
have $f$ even. Otherwise by dyadic transfer
(Theorem~\ref{li:transfer}) there would be exactly one
signed occurrence of the odd rational codegree $f$,
impossible.

\paragraph{The alternating trace.}
Put $h_{ijk}=\tau([X_i,X_j]X_k)$. This alternating
array satisfies
\[
                      \sum_{i<j<k} h_{ijk}^2=2b.
\]
Indeed compute the squared norm in matrix units scaled
by $\sqrt b$. The unscaled squared Hilbert--Schmidt
norms of all ordered commutators of two matrix units
sum to twelve. As in \cite[\S11]{R7}, contraction with
any scalar row or the trace row is zero. Every entry is
even since the signed order is commutative modulo two.
A nonzero triple requires another triple through each
edge by contraction with positive dimension. Hence
$b\ge8$ and $b$ is even.

We exclude $(f,b)=(4,8)$. Exactly four triples
occur, the four faces on a set of four vertices. In
fact each edge must repeat, so the fourth vertices
used at the first three edges coincide. On the four
vertices $d,\lambda,t_X$ are each constant by
contraction, using positivity of $d$ to determine the
signs. The common $\lambda$-value is zero. All three
other nonunit matrices are scalar since those objects
commute with everything. On each self-dual $Y$ the
trace $t_Y$ is even. To see this, let $U=X-X^*$
for the unique dual pair. It is zero on the scalar
rows and skew on the matrix block, so
$UY+YU=t_Y U$. Reduction modulo two gives the
claim since $U$ is primitive and the reduction
commutes. Thus on the four vertices the common trace
is zero by its squared norm, as at least two are
self-dual. The trace divided by two and $\lambda$
are now orthogonal sign rows on the remaining four
positions, including the unit. Their sum has just two
nonzero entries, giving a line by orthogonality to
dimension. This is impossible.

\begin{lemma}\label{lem:nccmiddle}
If there is no positive conjugate then $c=7,9,13$
and, in increasing order,
\[
             q_0\le q_1\le q_2,\qquad q_1>1/40000.
\]
In particular $\Tr\alpha<40001$.
\end{lemma}
\begin{proof}
We have $s\ge .55$ by the last paragraph, so
\eqref{eq:nccbasic} gives the list and $P(p)\ge s^2/4$.
Two is inert in all three fields. Write $\eta$ for
a nontrivial cubic character and use hats for the
unnormalized Fourier coefficients. Put
\[
 L_0=s^2+3/f^2+3/b^2,\quad
 y=q\, e(z),\quad Q=\Tr y
\]
where $e$ is the spherical dimension on the signed
order and $z$ is the sum of the lifts of positive second
indicator of the six self-duals, in that order.
We need two inequalities
\begin{equation}\label{eq:nccjoint}
 t+Q\ge3L_0-1,\qquad
 \sqrt c\,|\widehat q-\overline{\eta(2)}\widehat y|
                          \le2(1-cP(p)).
\end{equation}
Apply Corollary~\ref{li:dyadic} and Proposition~\ref{li:constant}.
For the constant mode the ordinary terms are
$s^2,3/f^2,3/b^2$, the matrix label counted once.
On a nonconstant mode the ordinary contribution is
$P(p)$. Take $l=1,m=-\overline{\eta(2)}$ in the odd
estimate, so that $A=0$ and $B_0=2$.

Suppose $q_1\le1/40000$. Normalize the Fourier phases
to be one at $q_2$. Since $\sum y_i^2/q_i\le6$
by orthogonality, we get
\[
 |t-\widehat q|\le 2\sqrt3\,q_1,\qquad
 |Q-\widehat y|\le\sqrt{3}\sqrt{12q_1}.
\]
Now $|t-\overline{\eta(2)}Q|\ge\sqrt3(t+Q)/2$ since
$\eta(2)$ is a primitive cube root. Thus
\[
  3L_0-1-\frac4{\sqrt{21}}(1-7s^2/4)
       \le4q_1+2\sqrt{12q_1}<.035 .
\]
But the left hand side exceeds $.058$. For $f=4$
take $b\ge10$, and for $f\ge6$ take $b\ge8$.
In each range $s,L_0$ are least at the lower
endpoints, by differentiation. This proves the claim.
Use $\alpha_0<1$ and $\sum_i\alpha_i q_i=s$ for
the trace bound.
\end{proof}

\paragraph{Separating the two signed cubic orbits.}
The height now follows from the pairing argument of
\cite[Theorem~9.7]{R7}. For clarity, the two extra
characters here give just \emph{one} more coordinate
in the algebra needed for that argument. Use the
three integral classes $U_\sigma^{-1}V_\sigma$ of
\cite[Lemma~2.1]{R7} in the signed order. Their
values on the signed dimension orbit are the three
cyclic shifts of the conjugates of $\alpha$. At the
conjugate pair they have the same rational value,
since the evaluations there lie in $K$ by the
induction formula and also in an imaginary quadratic
field. Their contribution to the trace has weight
$2/g$ for their common codegree $g$.

Put $R=\sqrt{\disc(P_\alpha)}$ for the minimal polynomial
of $\alpha$, and $m=N_K(E/H)$. Both are positive
integers. We claim
\begin{equation}\label{eq:nccpair}
                    m\mid R^3,\qquad E\mid R^2(m+1).
\end{equation}
Fix a prime in $K$ with integral valuation $v$, set
$e_0=v(E)$, $h=v(H)$, and let $d$ be the least
valuation of a difference of conjugates of $\alpha$.
In the algebra generated by the three classes, with
coefficients extended to the local integers, call
evaluations close if they agree modulo the
$(d+1)$st power of the maximal ideal. The three
dimension positions and the rational position are
pairwise nonclose, by the three shifts. To separate
a position from a nonclose one use an element zero
at the latter, with valuation at most $d$ at the former.
Isolating a dimension position from the other two and
the rational one by three factors gives $e_0-h\le3d$
by integrality of the trace. As $v(R)\ge3d$ and the
ideals of $E,H$ are invariant, this gives the first
divisibility.

If $e_0>6d$, each dimension position needs a close
$H$-position, since six factors would otherwise
isolate it. This pairs the two triples. For one pair
use five factors removing all the other positions.
Their product has values $x,y$ on the pair and
$l=v(x)\le5d$. Multiplying by a further element
vanishing at the second position and taking the trace
shows that all differences on the pair have valuation
at least $e_0-l$. Hence $y/x\equiv1$ to valuation
$e_0-l-d$, comparing the five factors separately.
The integral trace of the product gives
$1+(E_i/H_j)y/x\equiv0$ to valuation $e_0-l$.
Multiplying the resulting congruences
$E_i/H_j\equiv-1$ to valuation $e_0-6d$ over the
three pairs proves \eqref{eq:nccpair}.

Since $R<40001^3<2^{46}$ by Lemma~\ref{lem:nccmiddle},
the least positive rational integer multiple $L$ of
$D$ satisfies
\begin{equation}\label{eq:nccL1}
           L\le R^2(m+1)<2^{231}
\end{equation}
by $D\mid E$. This includes the possibility that
$E$ is rational.

\subsection{The height in a positive realization}
Suppose now that a positive conjugate exists. Then
$f,b\mid D$. Let $A_0,B_0$ label $\lambda$ and
the matrix module in the positive center, and put
\[
    w=S_{A_0,B_0},\qquad v=fw,\qquad u=bw .
\]
Both $u,v$ are integers by induction. Each vacuum
translate has entries $1/f,1/b$ at these two labels.
Invariance of $I(1)$ gives
\[
       f S_{A_0,A_0}=f-3-2v,\qquad
       b S_{B_0,B_0}= b-(3+u)/2 .
\]
In particular $u$ is odd, and $\gcd(f,b)>1$
since $0<|w|<1$.

If $c\ge31$, then
$s\le2/\sqrt{31}$ leaves only
$b=4,\ 4\le f\le7$, or $(b,f)=(5,4)$.
Coprimality excludes the latter and $u$ odd forces
$4\mid f$ in the former. Use Lemma~\ref{lem:nccfour}.
Consequently, with or without descent, we have
\begin{equation}\label{eq:ncclist}
   c\in\{7,9,13,19\},\qquad 4\le a:=\min(f,b)\le12 .
\end{equation}
Indeed $s\le2/\sqrt7$ would fail for $a\ge13$.

\paragraph{Integral traces in the ordinary order.}
Put $Z=L/D$ and use $A,B,C$ for its elementary
symmetric functions. The ideal of $Z$ is invariant
and $Z$ has no rational prime factor. Thus
$C=\ell^j$ with $0\le j\le2$ for the ramified prime
$\ell$ of $K$. Put $\delta=\ell^{[j>0]}$.
The largest integer dividing $D$ is $L/\delta$.
In both settings one has
\begin{equation}\label{eq:ncctraces}
 CL\mid B^2-3AC,\quad A^2B-9AC,\quad
                         \Tr((Z')^3Z'')-AC
\end{equation}
where $Z',Z''$ follow $Z$ in cyclic order.
Indeed take the two nonidentity vacuum translates,
in the ordinary order of the sphericalization if
necessary. Subtract one from each forgotten class.
They vanish on the two rational blocks, and on the
dimension character take values $Z'/Z-1,Z''/Z-1$.
Take the based traces of the product, the square
of the sum and the first square as in
\cite[\S9, common cubic parameters]{R7}.

\begin{lemma}\label{lem:nccheight}
In the positive case $L<2^{360}$.
\end{lemma}
\begin{proof}
Let $F=\max(f,b)$, let $\epsilon=1$ or $2$ be its
multiplicity in the reciprocal sum, using one when
the two codegrees coincide, and put $n=L/(F\delta)$.
Use the integral basis $1,r,r^2$ of \cite[\S9]{R7}
for $r^3-mr^2-(m+3)r-1=0$, with $m=-1,0,1,2$
in the order of \eqref{eq:ncclist}. For
$U=r^2,\ V=(\sigma r)^2,\ \sigma r=-(1+r)/r$ write
\[
       N/D^3=Z^3/C=U^x V^y,\qquad h=\gcd(x,y).
\]
By the local estimates in the proof of
\cite[Lemma~9.15]{R7} for rational complementary
codegrees,
\[
                  n\le9\cdot19\cdot67^4\,a h^2<2^{36}h^2 .
\]
Here are the details of applicability of those
estimates with a matrix block. For $u_0=D/\sigma D$
the trace of the forgotten translate evaluated in
the polynomial $(X-1)(X-\sigma u_0)(X-\sigma^2u_0)$
gives $D\mid(u_0-1)(u_0-\sigma u_0)(u_0-\sigma^2u_0)$
since both complementary blocks have value one.
At an unramified prime $q$ with
$v_q(D)>\max(v_q(f),v_q(b))$ the three Perron
characters have identical reduction. Otherwise the
trace of a lift of a primitive residue idempotent
meeting only one Perron character has a pole,
using the decomposition columns of \cite[\S3]{R7}.
The three ratios therefore reduce to a common cube
root. At $q\ne3$ this is primitive since $q^{v_q(D)}s$
vanishes in residue. This separates the three scalar
rows from the two rational blocks by the forgotten
translate. Hence \cite[Theorem~9.10]{R7} applies to
their decomposition column by local invariance, giving
only $(c,q)=(7,61),(9,7),(19,67)$. That proof uses the
sum of the three rows and the center, independently
of the other module degrees.
The unramified logarithm estimate then gives
$v_q(n)\le v_q(a)+4+2v_q(h)$ at this one possible
prime. At three the trace of the square of the
translate minus one gives $v_3(n)\le v_3(a)+2$
in the unramified calculation of
\cite[Theorem~9.9]{R7}. At the ramified prime
the local unit calculation of \cite[Lemma~9.15]{R7}
uses only the displayed divisibility for $u_0$ and
$v_\ell(s)\ge-\max(v_\ell(f),v_\ell(b))$. It gives
$v_\ell(n)\le v_\ell(a)+1+2v_\ell(h)$ for
$\ell\ne3$ and $v_3(n)\le v_3(a)+2$ at nine.
At every other prime the contribution to $n$ divides
$a$. This proves the claimed bound.

To bound $F$ without a scalar singleton hypothesis,
multiply the first numerator in \eqref{eq:ncctraces}
by $A^3$ and subtract the second times $AB+9C$.
Thus $L\mid3A(27C-A^3)$. Since
$aA\equiv-\epsilon a n\delta\bmod F$, setting
$z=\epsilon a n\delta$ gives
\[
                 F\mid 3z(27Ca^3+z^3).
\]
In particular $z<2^{46}h^2$, $F<2^{187}h^8$
and $L<2^{228}h^{10}$. A nontrivial totally positive
cubic unit has a conjugate greater than three,
by the Vandermonde estimate in \cite[Lemma~9.15]{R7}.
Apply this to $(Z^3/C)^{1/h}$. All conjugates of
$D$ exceed one, so $3^h<N\le L^3<2^{684}h^{30}$.
This implies $h<1024$ by comparison at that point
and of successive ratios thereafter. This proves
the lemma.
\end{proof}

\subsection{Eight possible spectra}
The computation \rankfile{checks/cubic.py}{\texttt{checks/cubic.py}} is common
to both cases. The four cubic fields and their
positive units are those of \cite[\S9, common cubic
parameters]{R7}. To specify the range precisely, put
$\pi_0=1$, $\pi_1=r^2+r+1$, $\pi_2=\pi_1^2/U$
except that at nine use $2+r$ and $(2+r)^2/V$.
The positive units are generated by $U,V$. Every
primitive $Z$ is a conjugate of
\[
              \pi_j U^i V^k,\qquad i,k\ge0,\qquad i+j>0 .
\]
Indeed the exponent pair for $\pi_j^3/\ell^j$ is
$(0,0),(2,1),(1,2)$ with the last two interchanged
at nine. Conjugation on $U^x V^y$ sends $(x,y)$
to $(-y,x-y)$, so take $x>0,y\ge0$.
In the principal embedding $\pi_j\ge1$ and
$U^4>2^u,V^4>2^v$ for
$(u,v)=(2,6),(7,4),(11,3),(14,2)$ respectively.
Thus $ui+vk<1440$ by \eqref{eq:nccL1} and
Lemma~\ref{lem:nccheight}.

Discard $A\ge 2^{360}$ and take divisors $L>A$ of
the gcd in \eqref{eq:ncctraces} divided by $C$,
requiring $\delta\mid L$. There are respectively
$33,20,17,14$ primitive $Z$ for which that gcd
divided by $C$ exceeds $A$. Use $s=A/L$, $N=L^3/C$,
and solve $1/f+2/b=1-s$ by trying $4\le a\le12$
in each position. Retain \eqref{eq:nccbasic}. The
complete result in coordinates $1,r,r^2$ is
\[
\begin{array}{c|r|r|rr}
 c&Z&L&f&b\\\hline
 7&(-9,63,187)&1183&7&14\\
 7&(-9,63,187)&1183&28&8\\
 7&(1,4,4)&28&28&7\\
 7&(3,8,4)&56&8&4\\
 9&(1,4,4)&72&8&4\\
 9&(24,8,-5)&63&21&7\\
 13&(7,5,0)&65&5&5\\
 13&(1819,825,-360)&7605&5&5
\end{array}
\]
The first two rows violate Corollary~\ref{li:primeexp}
since $N$ is odd and $b$ even. Every remaining row
has a positive conjugate by the necessary conditions
$f$ even, $b\ge8$ even for failure of descent.

\paragraph{The two rows with $b=4$.}
In each $8p$ is integral at two with trace three.
Every simple dimension reduces to $\F_2$ at this
inert prime. Indeed for an integral class $x$,
\[
              8\tau(x)=\Tr(8p\,d(x))+\lambda(x)+2t_x .
\]
If the reduction of the dimension order were all
of $\F_8$, the equation would factor the reduction of
the unital character $\lambda$ through $\F_8$ with
values in $\F_2$, impossible. Thus each square
$d_X^2$ is zero or one modulo four locally, so
$8\Tr(p d_X^2)$ is zero or three modulo four.
For the dual pair \eqref{eq:nccx} makes this positive
integer $2-\lambda_X^2$, a contradiction.

\paragraph{The two sevens and the large row at thirteen.}
In the positive category write $\nu$ for the second
indicator sum and $Q=\Tr(d(\nu)/D)$. The rotation
bound of Theorem~\ref{li:fourier} on the two nonconstant
cubic modes gives
\[
     2s+Q\le2\sqrt{3/c}+9/D+3\sqrt{5/D}.
\]
Indeed invert at the vacuum using $2S+ST^2S$,
as in \cite[\S9, indicator moments]{R7}. There are
at most five nonunit self-duals. On the matrix
block the evaluation of $\nu$ is one since $b$
is odd, by Proposition~\ref{li:rotation}. Thus
$Q=1-2/b-\lambda(\nu)/f$. At odd $f$ we similarly
have $Q=s$ and at $28$ use
$\lambda(\nu)\le1+\sqrt{135}$.
But $D\ge N(s^2-1/c)/9$ by
$3\Tr D=N(s^2-P(p))$. For $c=7,9,13$ the lower
bounds on $D$ are $774,3087,24024195$, respectively,
giving upper bounds $1.57,1.28,.97$ for $2s+Q$.
Its lower bounds are $1.62,2,1.2$.

The remaining row, at $c=13,L=65$, has reciprocal
polynomial determined by
$\Tr Z=26$, $\Tr(Z'Z'')=117$, $N_K(Z)=13$.
Consequently $D$ is the largest root in
Theorem~\ref{thm:eh}. This proves Theorem~\ref{thm:nccubic}.%

\section{A quartic obstruction with one matrix block}\label{sec:ncquartic}
This section excludes the remaining noncommutative
quartic case with no nonunit line. The small and large
dimensions call for different arguments. At large
dimension a norm in a quadratic subfield can be
determined from the second indicator.

\begin{theorem}\label{thm:ncquartic}
If a rank-eight complex fusion category has quartic
dimension field and only the unit invertible, then
its Grothendieck ring is commutative.
\end{theorem}

Suppose otherwise. The grading is trivial, by the grading theorems or
by counting the Perron characters and their twists.
Indeed the four distinct codegrees already use all
four scalar rows. Each dimension character generates
$K$ by Proposition~\ref{li:fields}. Use $b$ for the ordinary
matrix codegree and put
\[
   p=1/D,\quad q=1/E,\quad s=\Tr_K p=1-2/b,\quad
   t=\Tr_K q,\quad N=N_K(D),\quad \Delta=\disc K .
\]
We have $b\ge4$ by Lemma~\ref{lem:three}. In particular
$s\ge1/2$. On the regular idempotent of an integral
subcategory of dimension $n$ all dimension rows are
one and the matrix trace is nonnegative, so $1/n\ge s$.
The only possibility besides the unit would give
another line. Apply Proposition~\ref{prop:shortbase}
and Theorem~\ref{thm:fibmatrix} for the nonintegral
proper subcategories. Thus every nonunit simple generates,
and its dimension generates $K$ by Perron simplicity
applied to the sum of that simple, its dual and the unit.
Likewise each $D/\sigma D$ for $\sigma\ne1$ generates
$K$, using the forgotten translate in the ordinary order.
In particular in a biquadratic field $D\cdot\sigma D$
cannot be rational, since the ratios for the other
two involutions would then lie in quadratic subfields.
We shall use
\begin{equation}\label{eq:ncqd}
   5\Delta\le N,\qquad N/\Delta\text{ an integer square},
   \qquad N\mid N_K(E)
\end{equation}
by \cite[Lemmas~2.3, 2.5 and 2.9]{R7} and simultaneous
induction.

\subsection{The order at four}
Use $t_i$ and $M_i$ as in Section~\ref{sec:matrix}.
Here and below the alternating trace is
$h(X,Y,Z)=\tau([X,Y]Z)$.

\begin{lemma}\label{lem:ncqfour}
For $b=4$ the simple dimensions are
\[
       1,\quad x,x,\quad y,y,\quad x+y,\quad u,v,
                  \qquad x-y=1 .
\]
On the projected order $A$ of dimensions the form
$\Tr_K(p\,ab)$ is diagonal on the basis $x,y,u,v$,
with diagonal $1/4,1/4,1,1$. If $A^*$ denotes the
trace dual for this form, then
\[
      A/A^*\simeq(\Z/4)[r]/(r^2+r+1),\qquad
      16\mid\sqrt{N/\Delta},\qquad
                D/\sigma D\in1+2\mathcal O_K .
\]
In particular a dyadic residue field contains $\F_4$.
\end{lemma}
\begin{proof}
The matrix argument of Lemma~\ref{lem:nccfour}
up to \eqref{eq:nccx} uses only reality of all scalar
rows and absence of nonunit lines. Thus for the unique
pair $X,X^*$ we have $t_X=\epsilon=\pm1$ and
$\tr(M_XM_X^*)=3$. Use the real orthogonal model of
the matrix summand, with transpose for duality. Put
\[
 H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 L=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad J=HL.
\]
By orthogonal conjugation and a choice of the pair
representative,
\[
  2M_X=\epsilon I+H+2J,\qquad
  2M_i=t_i I+a_iH+2c_i L\quad (i\text{ self-dual}).
\]
Here $a_i=2\tr(M_XM_i)-\epsilon t_i\equiv t_i\bmod2$
and $c_i=\pm h(X,X^*,i)$ are integers. Trace orthogonality
gives $\sum c_i^2=2$, $\sum a_i^2=6$ and
$\sum_{i\ne1}t_i^2=2$ on the self-duals.
The two nonzero $c_i$ are opposite by dimension
orthogonality, at objects $A_1,A_2$ of equal dimension.
Also $a_i,t_i$ agree there by orthogonality to $c$.
As $2h(X,i,j)=\pm(a_i c_j-a_j c_i)$, the $a_i$
and $t_i$ at every other self-dual are even.
It follows that $t_{A_1}=t_{A_2}=-\epsilon$ by positivity
and orthogonality to dimension. On taking the inner
product of the $H$ and trace rows we get
$a_{A_1}=a_{A_2}=1$. The remaining nonzero $a_i$
is $-2$ at $C$ by its norm and positivity.
The two unused simples $U,V$ vanish in the matrix block.

Writing $w=d_X$ we get $d_{A_i}=w+\epsilon$
and $d_C=2w+\epsilon$. Put $x=\max(w,w+\epsilon)$,
$y=x-1$, $u=d_U$, $v=d_V$.
Projection away from the matrix block now gives the
claimed diagonal form. In particular
$A^*=\langle 4x,4y,u,v\rangle_\Z$ is the image of
the pure dimension lattice, that is, the classes zero
on the matrix block, by self-duality of the full order.
As $M_X^2-\epsilon M_X+I=0$, the quotient ring has
the stated form. The induction units have matrix
coordinate one, so $D/\sigma D-1\in A^*$.

At two the quotient gives a residue field containing
$\F_4$. All places above two therefore have even
residue degree, by the Galois property. If $A_2$ had
two local factors, their two ambient fields would
both be unramified quadratic. On the factor
supplying the displayed quotient, the residue degree
already forces maximality. Thus $4p$ is a unit there
by trace duality on this factor. All conjugates of
$4p$ agree modulo four there, by the induction units.
This contradicts $\Tr_K(4p)=2$. Hence $A_2$ is local.

By Hensel lifting $A_2$ contains the unramified
quadratic integers $T_0$ sending $r$ to a root of
$r^2+r+1$. Write $\mathcal O$ for the maximal order
over $\Z_2$. As $\mathcal O/T_0$ is free of rank one
over $T_0$, we have $A_2=T_0+2^i\mathcal O$.
Now $\sqrt{N/\Delta}=4[\mathcal O_K:A]$ by the
diagonal form. The case $i=0$ would give
$v_2(N/\Delta)=4$, hence $2p$ in the codifferent
by invariance of the ideals. This contradicts
$\Tr_K(p x)=1/4$. Therefore $i\ge1$, the claimed
divisibility follows and $A_2^*\subset 2\mathcal O$
by reduction modulo the residue map of $T_0$.
\end{proof}

Write the three nontrivial conductors of $K$ in
increasing order as $a,c,d$, with repetitions allowed.
For $b=4$ we may require one of these conductors to
be five modulo eight or the field to be cyclic of
odd conductor. Indeed the residue Frobenius must act
nontrivially. In the biquadratic case a character trivial
on inertia detects this action. In the cyclic case
with ramification the inertia subgroup must have
order two and we use the quadratic character.

\subsection{A bound for failure of descent}
Assume that no positive conjugate exists, and maximize $E$.
Use index $0$ for the distinguished embedding. Put
$\alpha=E/D$. Thus $q_0\le q_i$, $p_0<q_0$ and the
four conjugates of $\alpha$ are distinct with minimum
$\alpha_0$, by simplicity and Proposition~\ref{li:fields}.
Indeed an ordinary translate with the same value for
both dimensions would be supported on a proper subcategory.

We specify the projection inequalities used below.
For a nontrivial mode of conductor $f$ put
$P=|\widehat p|$, $R=|\widehat q|$. In the signed order
let $z$ be the second indicator sum and put
$y'=e(z)/E$, $Q=\Tr_K y'$, with $e$ the spherical
dimension row. Let $T_f$ denote the contribution of
the signed induction labels to the projected squared
norm, including $R^2$. For the estimates it suffices
to keep $R^2$ and to add $2(1/F-1/F')^2$ if two other
signed codegrees are a quadratic pair $F,F'$ at $f$.
Then
\begin{align}
 fP^2&\le (f,2),\qquad f T_f\le(f,4),\qquad
                   f(2P^2+T_f)\le4,\label{eq:ncqproj}\\
 \sqrt f(R+|\widehat{y'}|)
   &\le 2-fP^2\quad(4\mid f),\label{eq:ncqlayer}\\
 \sqrt f(R+|\widehat{y'}|)&\le 2\quad(f\text{ odd}),\qquad
 \sqrt5\,|\widehat q+\widehat{y'}|\le 2(1-5P^2)
                                      \quad(f=5),\notag\\
 t+Q&\ge 3\big(s^2+4/b^2\big)-1 .\label{eq:ncqmom}
\end{align}
These follow from Theorem~\ref{li:fourier}, Corollary~\ref{li:dyadic}
and Proposition~\ref{li:constant}. In \eqref{li:oddscalar} use the triangle
inequality for odd $f$, and $l=m=1$, $\eta(2)=-1$ at five.
The ordinary projection at the constant character has mass
$s^2+4/b^2$, counting the matrix module once.

If the signed order is noncommutative its complementary
block is a matrix block. Its codegree is $b'=b l$
with $l$ a positive integer. Indeed the forgotten
Perron label has integral scalar value $l$ on this
block and its unit coefficient is $s+2l/b'=1$
by \cite[Lemma~2.1]{R7}. Thus $t=1-2/b'\ge s$.
If the signed order is commutative, the alternating
trace is even in the ordinary order and $b\ge8$
is even by the contraction argument in
Section~\ref{sec:nccubic}. There must be just one dual
pair since the four real signed dimension rows leave
room for at most two conjugate pairs. The other
signed positions consist of two real rows and a
conjugate pair with a common rational codegree.
The latter assertion follows since a nonreal character
cannot be conjugate under Galois to a real one, by
cyclotomicity. Thus at most two signed codegrees are
irrational outside the dimension orbit.

\begin{lemma}\label{lem:ncqsmall}
For every $j\ne0$ one has $q_0+q_j>10^{-6}$.
\end{lemma}
\begin{proof}
Suppose $r=q_0+q_j\le10^{-6}$. Use the character with
kernel $\{0,j\}$ if $j$ has order two, and a faithful
character otherwise. Use $m=1,\sqrt2$ respectively.
Pair inversion gives
\[
 t\le mR+2r,\quad
 t+Q\le m|\widehat q+\widehat{y'}|+4r+2\sqrt{5r}.
\]
Indeed the unit projection on the two rows has norm
$\sqrt r$ and the second indicator sum has at most
five nonunit entries. In the cyclic case the difference
of the two pair sums uses the real and imaginary parts
of the faithful coefficient. We use the error bound
$.00448$ in the second estimate.

\paragraph{Commutative signed order.}
Here $s\ge.75$. At $b\ge10$ we have $t+Q\ge1.04$,
and at eight $t+Q\ge.875$. Thus only $b=8,f=5$
can survive the layer bounds. They give
\[
 P<.074,\qquad .423<t<.448 .
\]
For the lower bound use $|\widehat{y'}|\le1/\sqrt5$
by Theorem~\ref{li:fourier}. As $p_0<10^{-6}$, inversion
for $p$ requires the sum of the two other projection
bounds $\sqrt{(d',2)/d'}$ to exceed $.6759$.
Only $5,8,40$ is possible. For example the largest
alternative in the cyclic case is $2/\sqrt{10}$
and in the biquadratic case one can first bound the
smaller of the other two conductors by $17$.
It follows that $|\widehat p_8|>.452$.

The signed complement must have a quadratic pair
$F,F'$ since otherwise $t\ge s$. Write $v=1/F-1/F'$
and $w$ for the reciprocal mass of the conjugate pair.
The unit coefficient of the forgotten Perron label
gives
\[
        1/4\ge w+2/\sqrt{FF'},\qquad
        v^2>(.552-w)^2-(.25-w)^2>.09
\]
by total positivity and integrality of the evaluations.
At five the projection leaves at most $1/5-.423^2$
for $2v^2$. At eight it leaves at most $1/2-2(.452)^2$,
and at forty at most $1/10$. This excludes the pair.

\paragraph{Signed matrix block.}
For $t\ge.6$ we have $t+Q\ge3t-1\ge.8$ by
Proposition~\ref{li:constant} with $k/r=1/2$. At odd $f$, $mR\le1/\sqrt5$, and at even $f$ use
$m(R+|\widehat{y'}|)\le1/\sqrt2$. Thus
$b'=b=4$ and $s=t=1/2$.

Write shifts additively and put
\[
      L_i=\Tr_K(q\,i(\alpha)),\qquad
      H_i=\Tr_K(p\,i(\alpha)).
\]
Both are in $1/2+\Z_{\ge0}$. Indeed the classes
$U_i^{-1}V_i$ of \cite[Lemma~2.1]{R7} give the
translates of $\alpha$ with matrix coordinate one.
Take the unit coefficient on each class and on
its product with the unshifted class. At least two
$\alpha_i$ are below one, since $q_0$ is least and
$\Tr_K\alpha>4$. If just one value $\alpha_i$ were
above one, then $L_i<1$ since $q_0\alpha_i\le p_i<1/2$.
Thus $L_i=1/2$ and
\[
     H_i-1/2=\Tr_K(q(\alpha-\alpha_0)(i(\alpha)-1))<0
\]
where $\alpha_0$ is subtracted as a real constant.
This is impossible.

Let $0,h$ be the two small positions of $\alpha$ and
set $X=q_0+q_h$. For any shift interchanging the
two sets,
\[
             H_i-L_i=\Tr_K(q(\alpha-1)(i(\alpha)-1))<0,
                      \qquad L_i\ge1.5 .
\]
In the biquadratic case or for $h$ of order two this
implies $X>.366$. Indeed for the other two positions
write $c_1,c_2$ for the two positive excesses over
one, $r_1,r_2$ for the corresponding $q$'s. Then
\[
 r_1 c_1+r_2 c_2<X,\qquad
 q_0c_1+q_h c_2>1,\qquad q_h c_1+q_0c_2>1 .
\]
Thus $q_h c_i>1-X$, giving $X>1/3$.
Now $q_h>\max r_i$ since $q_0\le 10^{-6}$. Hence $(r_1,r_2)$ is a nonnegative
linear combination of $(q_0,q_h)$ and $(q_h,q_0)$,
so $X^2>1/2-X$ as required.

Since $mR\ge.5-2r$, the conductor at $j$ is even
and at most $16m^2$. Thus $K$ ramifies at two.
By Lemma~\ref{lem:ncqfour} its local degree is four,
with ramification and residue degrees two. Write
$\iota$ for the nonidentity inertia element.

In the cyclic case $j$ is a generator since the
quadratic subfield is unramified at two. The faithful
conductor is $20$, the only multiple of four at most
$32$ divisible by a possible odd quadratic conductor
of a real cyclic quartic field. Number the positions with
$j=1$. We have $p_1>.1$ by \eqref{eq:ncqlayer}, using
$R\ge(.5-2r)/\sqrt2$ and $|2(p_0+p_1)-.5|\le\sqrt2 P$.
Moreover $q_2+q_3=.5-r$ and $q_2^2+q_3^2<.20001$,
so both exceed $.05$. Thus $\alpha_1$ is largest.
If $h=3$ then $\alpha_0<\alpha_3<\alpha_2<\alpha_1$,
whence $L_1<s$ by $q_0\le q_1$ and $q_0<q_2,q_3$.
Hence $h=2$.

In either case $q_h>.36599$ and $q_k<.135$ for
the remaining index $k$. Write $y_i=i(y')$.
The two dyadic decomposition columns each contain
two signed dimension labels and the matrix label
once. Indeed in the ordinary order the two scalar
residues from the field each occur twice and
$M_X$ has the two distinct eigenvalues of
$T^2+T+1$ in residue, by Lemma~\ref{lem:ncqfour}. Indeed $M_{A_i}\equiv I+M_X\bmod 2$ in
the displayed model, and the other self-dual matrices
are scalar modulo two. Thus reduction splits into
the two eigenspaces of $M_X$.
Thus the two ordinary columns have squared length
three and product one. By Theorem~\ref{li:transfer}
the signed columns have the same Gram matrix,
so the common entry comes from the unique matrix
label. The four signed scalar labels occur in pairs
because rows in the same inertia orbit have identical
reductions. Each column therefore has one inertia pair.

For either pair $I$, the column mass is
$Q_I=\sum_{i\in I}q_i+1/4$. The inverse Frobenius
interchanges the two columns, whose masses sum to one.
Thus Corollary~\ref{li:even} gives
\[
 \sum_{i\in I} y_i+M/4=1-Q_I,
\]
where $M$ is the signed matrix scalar of the second
indicator. Since $j\notin\{0,\iota\}$, each pair
contains one of $0,j$. At these two small positions
$|y_i|\le\sqrt{6q_i}<.003$ by Cauchy--Schwarz, since
only the six self-duals contribute.
Subtracting the identities gives $|y_h-y_k|>.224$.

In the biquadratic case use the second even conductor
$g$. It is at least $24$, since $8,12$ together
would give three even conductors. Hence at $g$,
\[
   |\widehat q|+|\widehat{y'}|>.23+.218>2/\sqrt{24}.
\]
In the cyclic case use the sum of the moduli of the two real
coordinates, divided by $\sqrt2$, as a lower bound
for the faithful modulus. This gives
\[
   |\widehat q|+|\widehat{y'}|
        >(.499+.218)/\sqrt2>2/\sqrt{20}.
\]
Both contradict \eqref{eq:ncqlayer}.

\end{proof}

\begin{lemma}\label{lem:ncqheight}
In the absence of a positive conjugate,
\[
             N\le N_K(E)<10^{110}.
\]
\end{lemma}
\begin{proof}
Choose an involution $j$ fixing the signed complementary
evaluations of the forgotten Perron label. This is
possible since they lie in $K$ and there are at most
two potentially quadratic values, the other values
being rational. Subtracting the simultaneous classes
for $1,j$ leaves the pure value
$\delta=\alpha-j(\alpha)$. Thus
$\Tr_K(\delta\alpha^i/E)\in\Z$ for $0\le i\le3$.
For the minimal polynomial $P_\alpha$, synthetic
division gives $\delta P'_\alpha(\alpha)/E$ integral
as in \cite[\S10.4]{R7}. In fact the sum of the four
conjugates of
$(\delta/E) P_\alpha(X)/(X-\alpha)$ has integral
coefficients, and we evaluate at $\alpha$.
Every $\alpha_i<2\cdot10^6$ by Lemma~\ref{lem:ncqsmall}
and $p_i<1$. The norm of the numerator is a product
of sixteen differences and the result follows.
\end{proof}

\subsection{Conductors and dimension ratios}
We give the bounds for the common computation with
or without descent. In a positive realization set
$q=p$, $t=s$ and use its own center. Use
$P_f=\sqrt{(f,2)/f}$ as an upper bound on the
modulus of the ordinary coefficient at conductor $f$,
improving to $1/\sqrt f$ in the positive case.
Put $m_f=\sqrt2$ for faithful cyclic modes and
$m_f=1$ otherwise. A difference of places $j$ is
assigned the character used for $j$ in the proof of
Lemma~\ref{lem:ncqsmall}. In particular
$|2(p_0+p_j)-s|\le m_fP_f$.

\paragraph{Nonprincipal dimensions.}
Every $D_j$ for $j\ne0$ is less than $150$, with at
most one exception which is below $10^4$.
Indeed $4p_j\ge s-m_fP_f$.
Only a quadratic character at eight or a faithful
character at sixteen can need attention, since
$m_fP_f\le 1/\sqrt5$ otherwise. For $b\ge5$
use $s\ge.6$ and for $b=4$ the cyclic conductor
sixteen is excluded by Lemma~\ref{lem:ncqfour}.
In the positive case the improved bound gives
$D_j<76$ throughout. In the other case with $f=8$
and $b=4$ we have $t\ge.5$ by the signed matrix
block. If $p_j\le10^{-4}$ then $P\ge.4996$, so
$R<.0012$ by \eqref{eq:ncqlayer}. Thus
$q_j>.124$ and $q_i+q_k>.249$ at the other two
positions. Lemma~\ref{lem:ncqsmall} gives
$q_i q_k>1.2\cdot 10^{-7}$. Since
$\alpha_j>\alpha_0$ and the norm is at least one,
\[
       p_j\ge q_j\sqrt{q_iq_k/(p_ip_k)}>10^{-4}
\]
using $p_i p_k\le1/16$.

\paragraph{The middle conductor.}
We claim $c<625$. Suppose otherwise. We have
$p_0^3\le 4/(sN)$ so $p_0<.01$ by
\eqref{eq:ncqd}. Let $j$ be the involution at $a$.
Writing $P=|\widehat p_a|$, inversion gives
\[
 P\ge s-4p_0-2\sqrt{2/c}>.346,\qquad
 p_j-p_0\le\sqrt{2/c},\qquad
 \max(p_i,p_k)-p_0\le(P+2/\sqrt c)/2 .
\]
Hence $a<17$ and $s<.654$, excluding the commutative
signed case. Without descent, $t\ge s$, and $q_0<.01$
by the same norm estimate. At $a=5$ use
$|\widehat q_a|\le1/\sqrt5$ and at even $a$ use
$|\widehat q_a|\le 2/\sqrt a-\sqrt a\,P^2<.37$.
This gives $q_j>.016$, also at thirteen. Likewise
$q_i,q_k>.18$ by the bounds at $c,d$ on the
difference $q_j-q_0$ and on $q_i-q_k$.
The relative discriminant over the field at $a$
now gives
\begin{equation}\label{eq:ncqrelative}
 \sqrt{cd/a}\le|(\alpha_0-\alpha_j)(\alpha_i-\alpha_k)|
 \le\frac{(p_j-p_0)(\max(p_i,p_k)-p_0)}
                   {q_j\min(q_i,q_k)}<7 ,
\end{equation}
an impossibility. Use the relative order generated
by $\alpha$ for the first inequality, and
$\alpha_l-\alpha_0\le(p_l-p_0)/q_l$ for the second.

In the positive case pair inversion gives
$p_j>.016$ and $p_i,p_k>.20$, so that
$D=Np_i p_j p_k>6000$. Put $V=ST^2S$.
On the normalized sum of the four Perron positions
let $Q$ be the expectation of $V$. One has $Q\ge2s-1$
by Proposition~\ref{li:constant}. The inequality of Theorem~\ref{li:fourier} for
$4S+V$ gives
\[
       2\le4s+Q\le\sqrt2+10/\sqrt c+20/D+4\sqrt{5/D}<2.
\]
At $a=5$ the phase at two is $-1$ and at thirteen
even the cost $5/\sqrt{13}$ suffices. The error uses
the at most five nonunit self-duals in the indicator.
This proves the claim.

\paragraph{The field calculation.}
Use the conductor construction of \cite[\S10.4]{R7}.
For clarity, for squarefree $k>1$ put $a=\disc\Q(\sqrt k)$.
Take a second squarefree $n$ for $c$ and use $kn$
for $d$, removing square factors and requiring $a<c<d$.
For a cyclic field all odd primes in $k$ are one modulo
four. Use squarefree $n\ge1$ prime to $k$ and $c=d$
given by $2an$ for even $k$. For odd $k$ use $an$
if $n$ is odd and $k\equiv1\bmod8$ is equivalent to
$n\equiv1\bmod4$, and $4an$ otherwise.
The \rankfile{checks/quartic.py}{code} keeps $a,c<625$ and tests
\[
  s_0\le4\sqrt[3]{4/(5\Delta s_0)}
              +P_a+P_c+P_d ,
\]
using $s_0=1/2$ if the dyadic condition of
Lemma~\ref{lem:ncqfour} holds and $3/5$ otherwise.

For six extra cyclic pairs $(a,c)$ apply two more
bounds before the unit calculation. The pairs are
\[
 (13,91),(13,143),(13,260),(17,136),(29,116),(40,80).
\]
In the positive case start with the cube root bound
$z$ on $p_0$, use
$w_f=s_0-m_f/\sqrt f$ and replace $z$ twice by
\[
       \min\left(z,\left(5\Delta\prod_f
                   \max\{w_f/4,w_f/2-z\}\right)^{-1}\right)
\]
by pair inversion. Then $4z+\sum_f 1/\sqrt f<s_0$.
In the general bound the right hand side of the
previous cube root test is below $3/4$, so $t\ge s_0$.
Use \eqref{eq:ncqrelative} with
$q_l\ge(s_0-m_f\sqrt{(f,4)/f})/4$ on the right
and the same numerator bounds as before.
In each case the upper bound is too small.
All roots in these tests are rounded up to the next
multiple of $10^{-8}$. We obtain $396$ biquadratic
fields and $55$ cyclic conductor triples. The latter
are among the single-orientation fields of
\cite[\S10.5]{R7}.

\subsection{The finite part of the obstruction}
The following calculation is in \rankfile{checks/quartic.py}{\texttt{checks/quartic.py}}.
It uses the field routines of the preceding paper
in \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}. We give the bounds
explicitly to distinguish the two roles of the height.
By Lemma~\ref{lem:ncqheight} the calculation accounts
for every failure of descent. For the positive case
we shall also need the estimates of the next subsection.

Put $H_*=10^{110}$. For $N\le H_*$ apply the ray
algorithm of \cite[\S10.5]{R7} with largest conjugate
at most $H_*$, two nonprincipal bounds $150$ and
the other $150$, raised to $10^4$ only in the presence
of a conductor eight. Each conjugate exceeds one by
the reciprocal sum, so $D\le N$. The algorithm writes
$D=hW$ with $W$ primitive integral on a totally positive
$d$-number ray. In a biquadratic field it enumerates
the three relative norm ratios by quadratic units.
In the cyclic fields it checks generators of the
relative units as well as the quadratic unit range.
The calculation gives $180017$ rays before the scale
tests, counting the iterations with their multiplicities.

Use $\Tr(1/W)/h=1-2/b$, and hence
$\Tr(1/W)<h\le 2\Tr(1/W)$.
Put $R_i=W/i(W)$. On the matrix block the simultaneous
unit of this dimension acts as one. Thus
\begin{equation}\label{eq:ncqgcd}
 h\ \mid\
 \Tr_K\left((j(1/W)-1/W)\prod_{i\ne0} R_i^{e_i}\right)
 \quad(0\le e_i\le3)
\end{equation}
for every involution $j$, and likewise for the
difference of the other two translates. These are
integral trace conditions as in \cite[\S10.6]{R7}.
The gcd is nonzero by considering the square of
$R_j-1$. Require that $W$ is strictly maximal and
has the primitivity properties proved above,
$5\Delta\le N\le H_*$, $\Delta\mid N$ and
$f|\widehat p_f|^2\le(f,2)$ on all modes.
For $b=4$ also apply the dyadic field condition.
This gives fourteen scales with $b=4$, four with
$b=5$ and none for any other $b$.

Apply the square condition of \eqref{eq:ncqd},
$\Tr_K(pR_i^2)+1-s\in\Z$ for all $i$ and
Lemma~\ref{lem:ncqfour}. The four remaining possibilities
have $b=4$. In the radical coordinates of
\cite[\S10.5]{R7} they are
\[
\begin{array}{c|r@{\quad}r@{\quad}r@{\quad}r}
(a,c,d)&\multicolumn{4}{c}{16D}\\\hline
5,8,40&195840&87552&69120&30912\\
 &455148800&203548672&160919360&71965312\\
 &95108670720&42533890560&33625992960&15038001216\\
5,40,40&11520&5120&3008&1856
\end{array}
\]
For the first three use $1,\sqrt5,\sqrt8,\sqrt{40}$.
For the last use $1,\sqrt5,Y,Z$ with
$Y^2=20+4\sqrt5$, $Z^2=20-4\sqrt5$ and
$YZ=8\sqrt5$.

For each possibility repeat the ray calculation for
$E$ with all conjugates at most $\Tr_K D$, allowing
equalities among them. Since the signed block is a
matrix block, writing $\Tr_K(1/W)=z/m$ in lowest
terms now gives $mh-z\mid z$ by
$z/(mh)=1-1/(2l)$. Require $E<D$, $D\mid E$,
$\alpha=E/D$ strictly least at the principal place,
$\Tr_K(q\,i(\alpha))\in1/2+\Z$ for all $i$ and
\eqref{eq:ncqproj} with $T_f=|\widehat q_f|^2$.
There are no solutions.

\paragraph{The positive test.}
Every $x$ in Lemma~\ref{lem:ncqfour} has $x>2$,
generates the field and satisfies
\[
 4\Tr_K(p x)=4\Tr_K(p x^2)=1,\qquad
 4\Tr_K(p x^3)\in2\Z,\qquad
 4\Tr_K(pR_i x)\in\Z .
\]
For the cubic test the matrix trace of the cube is
even, using the matrices in the lemma. For $u,v$
use $\Tr_K(pR_i u)\in\Z$ and similarly for $v$,
since the matrix coordinate vanishes. Intersect
the maximal order with these linear congruences,
and enumerate vectors of squared norm one with
weight $4p$ for $x$ and $p$ for $u,v$. The \rankfile{checks/quartic.py}{computation}
uses integer row operations for the intersections
and completion of squares in an integral basis for
the vectors. Impose positivity, orthogonality as in
the lemma, and $\Tr_K(pu^3),\Tr_K(pv^3)\ge0$.
Up to interchange of $u,v$ the counts are $0,0,3,0$.

Write $\nu$ for the ordinary second indicator sum.
Its matrix is scalar by centrality, so the signs at
$A_1,A_2,C$ must agree. For each of the three bases
try both $A=x,y$ and the eight choices in
\[
       d(\nu)=1\pm(2A+x+y)\pm u\pm v .
\]
None pass both
\[
 \sqrt5\,|\widehat{d(\nu)p}_5|\le1,\qquad
  \sqrt f\big(2|\widehat p_f|+|\widehat{d(\nu)p}_f|\big)\le2
                         \quad(f=8,40).
\]
These are Theorem~\ref{li:fourier}, allowing independent
phases in the last bound. This finishes the finite part.

\subsection{The positive case above the finite range}
Now $N>10^{110}$, so $D>10^{104}$ since
$D_j<76$ for $j\ne0$. Write $\chi_B(\nu)$ for the scalar action
of $\nu$ on the matrix block and put
\[
 Q=1-2\chi_B(\nu)/b,\quad
 U=\Re(ST^3S),\quad Z=\langle w,Uw\rangle,\quad W=U_{11},
 \qquad w=\tfrac12\sum_{i=0}^3 e_{P_i}
\]
for the dimension labels $P_i$. The real part denotes
the Hermitian part. The formula for $Q$ is trace
inversion of the second indicator vector, as before.
We have
\[
   2s-1\le Q\le1,\qquad
          Z\ge\max\{5s-2Q-2,\ s+(Q-1)/2\}.
\]
Indeed apply \cite[Lemma~3.11]{R7} on $w$.
The scalar $\chi_B(\nu)$ is an integer, hence
$0,1,2$, and is one for $b$ odd by
Proposition~\ref{li:rotation}. For $b=4$ the signs on
$A_1,A_2,C$ agree and $\chi_B(\nu)=0,2$.
For $3\nmid b$ one has $Z=s$ by the same coprime
formula on the matrix label, using invariance of
$2w+2e_B$.

\paragraph{The moment comparisons.}
Write $H_f(l,m),J_f(l,m)$ for the bounds of
Lemma~\ref{li:shell} and \cite[Lemma~7.5]{R7},
respectively, at the corresponding
character, with coefficients $1/2,1/2$ on the two
third rotations in the second bound. Inversion at the
vacuum gives for the coefficients used below
\[
  ls+mQ\le\sum H_f(l,m)+10^{-12},\qquad
  4W\ge ls+mQ+Z-\sum J_f(l,m)-10^{-12}.
\]
The error is bounded by
$4|l|/D+4|m|\sqrt{6/D}$. The entries on the four
dimension labels are the translates of the vacuum
entries by the same rotation argument as in
Lemma~\ref{lem:q5gap}.

The calculation \rankfile{checks/quartic.py\#L330}{\texttt{high}} in \rankfile{checks/quartic.py}{\texttt{quartic.py}}
uses $(l,m)=(1,0),(0,1),(i/2,1)$ for $2\le i\le16$,
and also $(1,-1),(2,-1)$ at four and five. In the
second comparison use the eleven pairs
\[
\begin{split}
  (20l,20m)={}&(29,19),(36,18),(44,17),(48,17),
                    (52,16),(60,15),\\
             & (60,20),(76,14),(32,14),(120,60),(87,27).
\end{split}
\]
The phases are the values of the quadratic characters
and the even quartic characters as in \cite[\S10.7]{R7}.
At $13,39,39$ and $13,52,52$ the faithful phases at
$(2,3)$ are $(i,0)$ and $(0,-1)$ up to conjugation.
Use the bounds in the table, where a lower bound can
be substituted whenever its coefficient is nonnegative.
\[
\begin{array}{c|ccc|l}
 b&s&Q&Z&\text{result}\\\hline
 4&1/2&1&1/2&\text{excluded}\\
 4&1/2&0&1/2&W>.1001\ \text{or a field below}\\
 5&3/5&3/5&3/5&W>.15\\
 6&2/3&1/3&\ge2/3&W>.1375\\
 6&2/3&\ge2/3&\ge1/2&W>.15\\
 \text{odd }\ge7&\ge5/7&\ge5/7&-&\text{excluded}\\
 \text{even }\ge8&\ge3/4&\ge1/2&-&\text{excluded}
\end{array}
\]

\paragraph{From $W$ to simple dimensions.}
For $b\le6$, the cubic comparison of
\cite[\S10.7]{R7} gives, on every simple,
\begin{equation}\label{eq:ncqW}
         W d_X\le d_X^3/D+40 .
\end{equation}
Indeed $\Re\nu_3(X)\le[X^3:1]$.
For the nonprincipal terms on the right the normalized
squared scalar and matrix lengths sum to at most one,
and each operator norm is at most $\sqrt{76}$.
For the nonprincipal indicator terms use the row
of $ST^3 S$ and Cauchy--Schwarz, with
$|\tr M_X|^2\le2\tr(M_XM_X^*)$. This costs at most
$\sqrt{152}$. These are the scalar and matrix trace
versions of the same comparison.

Whenever $W>.1$, \eqref{eq:ncqW} implies that either
$d_X<1000$ or $d_X>\sqrt{.05D}$. The smaller
objects form a proper subcategory by dimensions.
Thus every nonunit has $d_X^2>(W-.00001)D$.
This is impossible at $W>.15$, and also for $b=4$
at $W>.1001$ since $x+y$ contributes at least four
times the minimum squared nonunit dimension.

\paragraph{Codegree six.}
Here $Q=1/3$, so the signed sum of the nonunit
self-dual traces is two. There is only one dual pair
by Lemma~\ref{lem:matrix8}. By the preceding estimate
the ratio of any two nonunit dimensions lies between
$1/1.15$ and $1.15$. We record the small matrix test
that rules this out.

Let $t_0=|t_X|$, $L_X=\tr M_XM_X^*$ for the pair,
and $T$ the list of absolute traces on the five other
nonunits in decreasing order. Change the matrix signs
to have nonnegative traces, and carry the signs on
the dimension coordinates. By \cite[Lemma~2.3]{R7},
$2L_X\ge t_0^2+6$, $L_X<6$, and
$L_X\equiv t_0\bmod2$. Together with $\sum t_i^2=12$
and the stated signed sum this gives
\[
    (t_0,L_X,T)=(0,4,(2,1,1,1,1)),\quad
                         (1,5,(2,1,1,0,0)).
\]
Put $l=2L_X-t_0^2-6$. Use the same axes as at four,
writing
\[
 2M_X=t_0I+\sqrt l\, H+\sqrt6\, J,\qquad
 2M_i=T_i I+a_i H/\sqrt l+c_i\sqrt{6/l}\, L .
\]
Again $a_i\equiv t_0T_i\bmod2$ and $c_i$ are integers
by trace and commutator integrality. The two integer
vectors on the self-dual nonunits satisfy
\[
 a^2=2l(6-l),\quad c^2=2l,\quad
 a\cdot c=c\cdot T=0,\quad a\cdot T=-2t_0l .
\]
For $l=3$, integrality of
$\tr(M_i^2)=(lT_i^2+a_i^2+6c_i^2)/(2l)$ gives
$3\mid a_i$. Hence $\sum|a_i|\le6$ by $a^2=18$.

The three rows
\[
          (2t_0,T),\qquad(2l,a),\qquad(0,c)
\]
therefore admit common column signs making their
sums zero. Indeed they annihilate the signed dimension
vector up to $-2$ on the trace row, and all dimensions
in question exceed $1000$ with ratio below $1.15$.
In each row the sum of absolute values is at most twelve by
Cauchy--Schwarz and the preceding bound for $l=3$.
After dividing the dimension vector by its least
absolute entry, replacing its components by their
signs therefore leaves each sum of modulus at most
$12\cdot .15+.002<2$. Each sum is even by the squared
length of the row, so it vanishes.

For $l=3$ we have $a=(0,-3,-3,0,0)$ by parity,
its squared length and $a\cdot T$. The second row
forces equal signs on the two columns with $T_i=1$,
but the first requires opposite signs.

For $l=2$, each of $a/2,c$ has squared length four
and is orthogonal to $(2,1,1,1,1)$. Hence each
has four unit entries. The first position must vanish
since otherwise the last four entries have odd sum.
The four nonzero entries have two signs of each kind. The last row requires
an even number of sign changes on those four columns,
whereas the second requires an odd number.

For an independent enumeration of the $32$ ordered
arrays satisfying the Gram and alternating integrality
tests, see \rankfile{checks/quartic.py\#L387}{\texttt{six}}
in \rankfile{checks/quartic.py}{\texttt{quartic.py}}.

\paragraph{Remaining fields.}
The only branch left has $b=4$, $Q=0$. The conductor
triples from the moment calculation are
\[
\begin{array}{c|l}
 a&(c,d)\\\hline
5&(8,40),(12,60),(13,65),(15,15),(17,85),(20,20),\\
 &(21,105),(24,120),(28,140),(35,35),(40,40),(55,55)\\
8&(13,104)\\
12&(13,156),(21,28)\\
13&(17,221),(39,39)\\
17&(17,17)
\end{array}
\]

\subsection{The local order and the two residue columns}
The following residue calculation uses the same height bound.
Write $\mathcal O,T_0$ for the dyadic rings in
Lemma~\ref{lem:ncqfour}, and normalize $v_2(2)=1$.
Let $A_2=T_0+2^l\mathcal O$ with $l\ge1$. The determinant
and invariance of the ideal give
\[
               v_2(D)=1+l+v_2(\Delta)/4 .
\]
The quotient map $\rho:A_2\to T_0/4T_0$ of the lemma
is reduction on $T_0$. Its value on $2^l\mathcal O$
is in $2T_0/4T_0$ by nilpotence. Use $B$ for the
matrix label. Invariance of $I(1)$ gives $S_{BB}=1/2$
since $S_{P_i B}=1/4$. The forgotten class gives
\begin{equation}\label{eq:ncqD4}
  D/4\in2+A^*,\qquad
  D/4=1+2(x^2-x)+U_0^2+V_0^2,\qquad
              U_0=u/2,\quad V_0=v/2 .
\end{equation}
Here $U_0,V_0$ are integral at two by the lemma.

\begin{lemma}\label{lem:ncqlevels}
Exactly the following alternatives need be considered.
\begin{enumerate}
\item $l=2$ and all conductors odd.
\item $l=1$ and the conductor triple is one of
\[
   (5,8,40),\quad (5,24,120),\quad
         (5,40,40),\quad (8,13,104).
\]
\end{enumerate}
In both cases there is an involution $\iota$ fixing
$T_0$ pointwise. Its fixed field has odd discriminant
$h\equiv5\bmod8$.
\end{lemma}
\begin{proof}
Fix a basis $1,z$ of $\mathcal O$ over $T_0$.
The classes of $u,v$ in
$A_2/(T_0+2^{l+1}\mathcal O)$ form an $\F_2$-basis.
Indeed $1,x$ project to a basis of $T_0/2T_0$ in
residue, and $1,x,u,v$ give a basis of $A_2$.
Writing $\rho(2^l z)=2e$, an element
$a+2^l b z$ lies in $A_2^*$ exactly when
$a\equiv-2be\bmod4T_0$.

Put $L=U_0+V_0$. If $l\ge2$, \eqref{eq:ncqD4}
gives $L^2\equiv1\bmod2\mathcal O$. Here $L$
reduces into $T_0/2T_0$, so $L\equiv1$ and $e$ is
a unit. The reductions of $U_0,V_0$ thus form a
basis of $\F_4$. If $l=1$, these reductions form
a basis of the line $(z-e)\F_4$ in $\mathcal O/2$.
In either case $U_0^2+U_0V_0+V_0^2\equiv0\bmod2$.
Using $x^2-x\equiv1\bmod2$ we obtain
\[
                  D/4\equiv 3-L^2\bmod4\mathcal O.
\]

For $l\ge2$ this gives $D/4\equiv2\bmod4$, so $l=2$
and $\Delta$ is odd. Write $D/8=1+2c$.
Then $4c\in A_2^*$ by \eqref{eq:ncqD4}, whence
$c\in T_0+2\mathcal O$ since $e$ is a unit.
In the unramified case the ambient algebra is an
unramified quartic field or two unramified quadratic
fields. In the former the order-two automorphism fixes
$T_0$. In the latter $T_0$ is the graph of one of
the two identifications of the quadratic rings.

We first rule out a cyclic group in this split case.
The order-two Frobenius would be in the kernel of
the quadratic character, so two would split in the
quadratic subfield. The list above leaves only
$(17,17,17)$, since a cyclic quartic field has
two faithful characters of the same conductor.
Write $\sigma$ for a generator. Frobenius is
$\sigma^2$ and interchanges the two scalar residues.
Thus, replacing $\sigma$ by its inverse if necessary,
the two decomposition columns are
\[
  e_P+e_{P_\sigma}+e_B,\qquad
  e_{P_{\sigma^2}}+e_{P_{\sigma^3}}+e_B .
\]
Indeed $x$ distinguishes the two residues, and $M_X$
has the two distinct cube roots different from one
as eigenvalues modulo two.

Put $\beta=p(1+d(\nu))$. Applying
Proposition~\ref{li:rotation} at the first column, with
$\chi_B(\nu)=2$, gives
\[
 p\,d(\nu)+\sigma(p\,d(\nu))+\tfrac24
       =\sigma^2p+\sigma^3p+\tfrac14.
\]
As $s=1/2$, this says $\beta+\sigma\beta=1/4$.
Hence $\sigma^2\beta=\beta$. At the quadratic
character $\eta$ we obtain
\[
 \tfrac12-10^{-12}
 < |4\beta-\tfrac12|=|\widehat\beta_\eta|
 \le \frac{2}{\sqrt{17}} ,
\]
a contradiction. The strict inequality uses
$|\beta|\le1/D+\sqrt{6/D}$ and $D>10^{104}$.
For the other inequality apply
Theorem~\ref{li:fourier} to $S+ST^2S$ at conductor
seventeen, keeping the four vacuum translates.

Thus in the split case the group is Klein.
Of the two involutions exchanging the places,
which differ by simultaneous Frobenius, one fixes
the graph $T_0$ pointwise. In both unramified cases
the other two nonidentity elements act on $T_0$
by Frobenius.

For $l=1$ the image of $L$ modulo $2\mathcal O$
lies outside $\F_4$ but has square in $\F_4$ since
$D/4\in A_2$. Thus $\mathcal O$ is ramified quadratic
over $T_0$. Take $\iota$ in inertia. For a uniformizer
$\pi$ write $\pi^2=2(a+b\pi)$ with $a$ a unit of $T_0$.
The relative different has valuation $1$ or $3/2$
from the derivative. Hence $v_2(D)=3$ or $7/2$.
Now $L\equiv1+s_1\pi\bmod2$ with $s_1$ a unit, and
\[
 D/8\equiv 1-a s_1^2-(s_1+b s_1^2)\pi\bmod2\mathcal O .
\]
If $v_2(D)=3$, its nonzero residue after division by
eight is in $\F_2$ since all the ratios $D/\sigma D$
reduce to one. This contradicts $a s_1^2\ne0$ in
residue. Therefore $v_2(\Delta)=6$. Reading off the
triples with this valuation gives the list.
In both alternatives Frobenius acts nontrivially on
the quadratic field fixed by $\iota$ and it is
unramified at two. This proves the assertion about $h$.
\end{proof}

Put $y'=p\,d(\nu)$, so $\Tr_K y'=Q=0$.
At two the columns of the decomposition matrix are
\[
          e_P+e_{P_\iota}+e_B,\qquad
          e_{P_j}+e_{P_{j\iota}}+e_B
                      \qquad(j\notin\{1,\iota\}).
\]
Indeed the two scalar residues differ on $x$, and
each occurs once in the reduction of the matrix
representation. In the matrices of Lemma~\ref{lem:ncqfour}
the two images of $A_i$ reduce to $M_X+I$, that of $C$
to $I$ and $M_X$ has residual polynomial $T^2+T+1$.
The columns are fixed by the dyadic modular group
by Theorem~\ref{li:invariance}. At the first column
Proposition~\ref{li:rotation} gives
\begin{equation}\label{eq:ncqresidue}
    y'_0+y'_\iota+\tfrac24=p_j+p_{j\iota}+\tfrac14,
               \qquad \widehat{y'}_h=-\widehat p_h .
\end{equation}
Here inverse Frobenius interchanges the two residues.

For $(5,24,120)$ and $(5,40,40)$ repeat the comparison
for $4W$ at $(l,m)=(6,3)$, replacing the coefficients
at five alone by $(11/3,2/3)$ using \eqref{eq:ncqresidue}.
At five the cost is $2/\sqrt5$. At $24,120$ it is
$6/\sqrt f$ and at either faithful character of conductor
forty it is $\sqrt{37/40}$ since the phase at three is
imaginary. Hence
\[
 4W\ge 3.5-\frac2{\sqrt5}-
 \max\left\{\frac6{\sqrt{24}}+\frac6{\sqrt{120}},
                        2\sqrt{37/40}\right\}-10^{-12}>.6.
\]
This is impossible by \eqref{eq:ncqW}. In the ramified
case we are left with $K=\Q(\sqrt2,\sqrt h)$,
$h=5,13$. Take $\pi=\sqrt2$. Then
$L\equiv1+\pi\bmod2$ by the formula for $D/8$.
Write $D=8\pi(a_0+b_0\pi)$ with $a_0$ a unit of $T_0$.
Since
\[
 D/\iota D-1=-2a_0/(a_0-b_0\pi)\in A_2^*,
           \qquad A_2^*/4\mathcal O=2(1+\pi)\F_4
              \quad\text{in }\mathcal O/4\mathcal O,
\]
we have $b_0/a_0\equiv1\bmod2$. In particular
\begin{equation}\label{eq:ncqram}
     D/\iota D\equiv-1+2\sqrt2\bmod4\mathcal O,
          \qquad v_2(d(\nu))=3/2 .
\end{equation}
For the second assertion the indicator sum in dimensions
is $\pm2(x+y)\pm u\pm v$ since the matrix action is
two. Its half reduces to $1+L$ modulo two.

\subsection{The two fourth roots}
We use a second application of the indicator, now
in the center itself. In this subsection put $V=ST^2S$.
Set
\[
 b_*=e_B,\quad z=2w-2b_*,\quad c=S z,\qquad
       q_Y=S_{1Y},\qquad a_Y=4S_{BY}.
\]
All $a_Y$ are integers. Indeed they are algebraic integers
and are the scalar actions on the rational matrix block.
The insertion formula and the value two on this block
give $V b_*=w$ by unitarity, since the four entries $1/2$
exhaust the norm. Thus $Vw=b_*$ by invariance of $I(1)$.
Consequently $T^2 c=-c$ and the entries of $c$ on its
support are $-a_Y$ by $z=I(1)-4b_*$. Write $c_+,c_-$
for its parts at $i,-i$. We have
\begin{equation}\label{eq:ncqroots}
 \|c_\pm\|^2=4,\qquad
 S c_\pm=(z\mp(c_+-c_-))/2,\qquad V c_\pm=c_\mp.
\end{equation}
Indeed $S T c=T^{-1} c=-T c$ by the modular relation,
whereas $S c=z$ is supported on twist one. Orthogonality
and $\|z\|^2=8$ give the two squared lengths. Thus at
each twist there is either a double entry or four single
entries in $c$.

Here $q_Y\in K$, and the column at $P_g$ has entry
$g(q_Y)$. At either twist the first residue column gives
\begin{equation}\label{eq:ncqpartners}
        q_Y+\iota(q_Y)=-a_Y/4,\qquad
        D q_Y\in a_Y+A^* .
\end{equation}
For the first identity use trivial dyadic twist on the
transform of the column, for the second the forgotten
class of $Y$. At a nonzero entry the multiset of
$q_Y/a_Y$ at the same twist and absolute multiplicity
is Galois invariant. Indeed the diagonal action gives
the same sign on numerator and denominator, and the
square of an odd unit fixes the twist. In particular
a double entry has $q_Y=1/4,a_Y=-2$.

On a single entry
\[
             t_Y=\iota(q_Y)/q_Y=-1-a_Y/(4q_Y)
\]
is a unit, since the last quotient is a modular
character value and $\iota(t_Y)=1/t_Y$. By
\eqref{eq:ncqpartners}, $D q_Y$ is a dyadic unit.
Since $\iota$ fixes $T_0$ we obtain
\begin{equation}\label{eq:ncqtY}
 t_Y\equiv D/\iota D\equiv
 \begin{cases}
 1& (l=2),\\
 -1+2\sqrt2&(l=1)
 \end{cases}
                         \pmod{4\mathcal O}.
\end{equation}
In the first case use $D/8\in T_0+4\mathcal O$.
In the second $\iota$ changes an element of
$T_0+2\mathcal O$ by a multiple of $4\sqrt2$.

\paragraph{The projection available at a single twist.}
Let $v_\eta$ be the unit vector on the four $P_g$
with coefficients $\eta(g)/2$. For a mode nontrivial
on $\iota$, of conductor $f$, at either $\theta=i,-i$
we have
\begin{equation}\label{eq:ncqmassy}
 \frac14\sum_{\theta_Y=\theta}|\widehat{q_Y}_\eta|^2
 \le
 \begin{cases}
   (1-\sqrt f\,|\widehat p_\eta|)/(2f)& l=2,\\
   1/f& l=1 .
 \end{cases}
\end{equation}
At odd conductor this is the projection in
\eqref{eq:p4AB}. The mass on the dyadic level dividing
two is at least $\sqrt f\,|\widehat p_\eta|$ and
the remaining projection on trivial odd twist has
equal shares at the two primitive fourth roots, each
at most half the available mass divided by $f$.
At $l=1$ use \eqref{eq:dyfour} after compression to
trivial odd twist. The same proof works with the
additional character of odd conductor $f/8$, costing
a factor $8/f$ in squared norm. In particular equality
at $f=8$ requires $v_\eta$ to lie at dyadic level
dividing eight. It then implies
\begin{equation}\label{eq:ncqyeight}
               \widehat{y'}_8=(v_\eta,Vv_\eta)=0
\end{equation}
by the support of the compression at two in
Lemma~\ref{li:shell}.

\paragraph{Two center identities.}
Use the modular indicator formula as in
Section~\ref{sec:fortytwo}. For a central simple $Y$,
\[
        \nu_2(Y)=\sum_Z (S_{YZ}/q_Z)|V_{1Z}|^2 .
\]
For $Y=B$ the four $P_g$ contribute
$\Tr_K(p\,d(\nu)^2)/4=1$. Indeed the squared norm of
the indicator class is six, and the matrix scalar
two contributes two. The $B$ term is $1/2$. We conclude
\begin{equation}\label{eq:ncqcenterB}
          \sum_{Z\in\operatorname{supp} c}
                    \frac{c_Z}{4q_Z}|V_{1Z}|^2\ge1/2 .
\end{equation}
If $Y$ is a double entry, $S(e_Y+b_*)=w-e_Y$
by \eqref{eq:ncqroots} and $V_{1Y}=0$ by the same
equation. Thus $\nu_2(B)+\nu_2(Y)=2$, so both
indicators are positive.

Also
\begin{equation}\label{eq:ncqcenterz}
              \sum_Y c_Y\nu_2(Y)=2 .
\end{equation}
Indeed the indicator formula gives
$\sum_Z z_Z |V_{1Z}|^2/q_Z$ since $S c=z$.
The contribution from the $P_g$ is four and that
from $B$ is $-2$.

\subsection{Excluding the unramified alternative}
Assume $l=2$. We show that $q_Y=1/8$ at every
single entry. The only other possibilities are a
quadratic value not fixed by $\iota$ or a quartic
value. For a quadratic value write $t=t_Y$. Since
$t\equiv1\bmod4$, the nonzero integer
$2-t-t^{-1}$ is divisible by sixteen. Thus
\[
     \left|\frac{1-t}{1+t}\right|^2\ge4/5.
\]
At the corresponding character the modulus of
$\widehat{q_Y}$ is half the unsquared modulus here
by \eqref{eq:ncqpartners}. At least two labels occur,
so the cost in \eqref{eq:ncqmassy} is at least $1/10$.
This requires $f=5$ and $\widehat p_5=0$, which
contradicts inversion at $p_0$. Indeed the other
two conductors in this biquadratic case give at most
$1/\sqrt{13}+1/\sqrt{65}<.41$.

For a quartic value all four single positions
are used by the conjugate ratios. Write $f_1,f_2$
for the two conductors nontrivial on $\iota$,
in increasing order. In the biquadratic case
$f_1\ge5$ and $f_2\ge17$ for $f_1=5$.
In particular the pair $5,13$ would have $h=65$,
which is one modulo eight. If $f_1>5$ then
$f_1\ge13$. In the cyclic case both faithful
conductors are at least fifteen.

Put $\beta=(1-t_Y)/(1+t_Y)$. If $\beta_1,\beta_2$
are its values modulo the change of sign by $\iota$,
the two coefficients $\widehat{q_Y}$ in question
have moduli $|\beta_1\pm\beta_2|/4$ in the Klein
case or $|\beta_1\pm i\beta_2|/4$ in the cyclic case.
By \eqref{eq:ncqmassy},
\[
 \max|\beta_j|\le\sqrt{2/f_1}+\sqrt{2/f_2}<.976,\qquad
 \beta_1^2+\beta_2^2\le 4/f_1+4/f_2<1.036 .
\]
Consequently
\[
 0<|N_K(1-t_Y)|
   =\frac{16\beta_1^2\beta_2^2}
          {(1-\beta_1^2)(1-\beta_2^2)}
 \le\frac{16(.518)^2}{(1-.976^2)(1-.518)}<256,
\]
impossible by \eqref{eq:ncqtY}.

We now have $c_Y/(4q_Y)=2$ on the whole support
of $c$. But $Vw=b_*$ and the mode at $h$ is
dyadically invariant by the two residue columns.
Thus the projection of $V e_P$ on these two twists
comes only from the two other modes. On either
source $v_\eta$, projection after $V$ onto trivial
odd twist has norm at most $1/\sqrt f$ by the
odd local bound and Bruhat decomposition. Therefore
\[
  \sum_{Y\in\operatorname{supp} c}|V_{1Y}|^2
        \le\tfrac14(1/\sqrt{f_1}+1/\sqrt{f_2})^2<1/4 ,
\]
contrary to \eqref{eq:ncqcenterB}.

\subsection{Excluding the ramified alternative}
It remains to treat $K=\Q(\sqrt2,\sqrt h)$.
Write $j$ for the involution fixing $\sqrt2$.
A single entry cannot have rational $q_Y$
by \eqref{eq:ncqtY}.

\paragraph{A full orbit.}
Suppose there is a quartic value on one of the
two twists. Again all four positions occur and
are self-dual since their ratios are distinct
and preserved by duality. We claim $a_Y=-1$ at all
four. To see this put $t=t_Y$. The unit $t\,j(t)$
in $\Q(\sqrt2)$ has norm one and is congruent to
one modulo four by \eqref{eq:ncqtY}. It is positive,
since among $\pm(3+2\sqrt2)^n$ this congruence
requires positive sign and even exponent.
Thus $t,j(t)$ have the same sign. If negative, the
two quantities $\beta_1,\beta_2$ used above both
have modulus greater than one. This would make
one of $|\widehat{q_Y}_8|,|\widehat{q_Y}_{8h}|$
greater than $1/2$, impossible by
\eqref{eq:ncqmassy}. Thus both are positive units
at the indicated real embeddings. The ratios
$q_Y/a_Y$ are all negative by \eqref{eq:ncqpartners},
as claimed.

Each of these four indicators in the center is $+1$.
Indeed in the forgotten class write $m_X,m_A$
for the common multiplicities on $X,X^*$ and on
$A_1,A_2$ respectively. The equalities on each
pair follow from centrality in the matrices.
The multiplicity of $C$ is $m_X+m_A$, which is
odd since $\epsilon(m_X-m_A)=a_Y$. The sign on
$C$ is positive. The two $A_i$ have positive sign
by their odd coefficient in one of $XX^*,X^*X$,
using the commutator and \cite[Lemma~3.6]{R7}.
Centrality of $\nu$ gives the same sign on $C$.
A self-duality on $Y$ descends under the pivotal
forgetful functor, so the odd multiplicity proves
the assertion.

Thus a full orbit contributes four to
\eqref{eq:ncqcenterz}, and a double contributes
two by the preceding indicator calculation. Since
both twists occur, at least one twist must
have a quadratic value.

\paragraph{A quadratic orbit.}
At that twist there are four singles, all with
quadratic values by the orbit sizes. For any of
them $t=t_Y$ lies in $\Q(\sqrt k)$ for $k=2,2h$
and has norm one. It cannot be negative since
$|\widehat{q_Y}_{4k}|>1/2$ would cost more than
$1/8$ already on a pair. It is not one. Hence
\[
   \left|\frac{1-t}{1+t}\right|^2\ge1/2 ,
\]
since the least trace of a nontrivial positive
norm-one unit in these fields is at least six
by $a^2-kb^2=1$. Even a pair thus costs at least
$1/16$, which excludes $k=2h$. At $k=2$ all four
cost at least $1/8$, so equality holds at eight
and \eqref{eq:ncqyeight} applies.

\paragraph{A short relative norm.}
Write $\xi=d(\nu)$. The vanishing of the constant
and eight coefficients of $y'$ gives $j(y')=-y'$.
Consequently
\[
     \alpha=-\xi j(\xi)=D\,j(D)(y')^2
              \in 8\Z[\sqrt2],\qquad
     \Tr_{\Q(\sqrt2)}\big(\alpha(p+j(p))\big)=4 .
\]
Use \eqref{eq:ncqram} for divisibility and
$\Tr_K(p\xi^2)=4$ for the trace. Write
$\alpha=8(a+b\sqrt2)$ with $a>|b|\sqrt2$.
Then $a+2b\sqrt2\,\widehat p_8=1$, so
$a-|b|\le1$ and $|b|\le2$. Both conjugates of
$\alpha$ are at least $8(3-2\sqrt2)>1.37$.

For the final comparison let $r=p_\iota$,
$t=p_{j\iota}$ and $v=|r-1/4|$.
As $|y'_0|\le\sqrt{6/D}$ and $y'_j=-y'_0$,
\eqref{eq:ncqresidue} gives
$|y'_\iota-(1/4-r)|<10^{-12}$ and
$||\widehat{y'}_{8h}|-2v|<10^{-12}$.
The bound
\[
      2|\widehat p_{8h}|+|\widehat{y'}_{8h}|
          \le 2/\sqrt{8h}
\]
thus gives $v<.159$ and $t>.170+v/2$. But then
\[
  (.1591)^2>(y'_\iota)^2=\iota(\alpha)rt
    \ge1.37(.25-v)(.170+v/2)>.03 .
\]
This contradiction completes the proof of
Theorem~\ref{thm:ncquartic}.%

\section{A second quartic orbit in the three-pair case}
\label{sec:paulicross}
Keep the notation of Sections~\ref{sec:pauli}
and~\ref{sec:pauliv}. Use the positive conjugate in
the biquadratic case where the central involution $g$
is free with negative second indicator. All three
nonunit pairs in the quotient correspond to dual
pairs upstairs. We write $F=D/2$, $p=1/F$, and use
$w_l$ for the three nonunit dimensions.

\begin{theorem}\label{thm:psecond}
In this case the four simple summands of multiplicity
one in $I(g)$ form a single Galois orbit. All four
are self-dual of second indicator $-1$. If one of
them has dimension $F/H$, then $H$ generates $K$.
\end{theorem}

\subsection{The inserted second rotation}
Write $P_\sigma$ for the four vacuum labels, $M_0$
for the matrix label, $Y$ for one of the four singles
and $J$ for the double in $I(g)$. Write $H_Y=H$
and $h_Y=1/H$. Recall from \eqref{eq:p4HB} that
\[
 \dim Y=Fh_Y,\quad q_Y=S_{1Y}=h_Y/2,\quad
            \Tr_K h_Y=1,\quad Fh_Y\in1+2B_o .
\]
Here $B_o$ is the order of dimensions in the positive
quotient at $g=1$. Write $\theta=\pm i$ for the
common twist of the $Y$.

Set $V=ST^2S$, $w=\tfrac12\sum e_{P_\sigma}$.
Now $V e_{M_0}=w$ by the value two of $1-g$ on
the matrix block, as at \eqref{eq:ncqroots}.
Here $c=I(g)$ since $S I(g)=2w-2e_{M_0}$.
Thus \eqref{eq:ncqroots} applies with $B=M_0$,
and the columns of $S$ on $e_{M_0}+e_J$ give
$w-e_J$. In the modular indicator formula
the contribution of every $P_\sigma$ vanishes,
since $1-g$ is zero there. The $M_0$ term in
$\nu_2(M_0)$ is $1/2$ and the remaining terms are
nonpositive. As $M_0$ is self-dual this gives
\begin{equation}\label{eq:p4crossmass}
     \nu_2(M_0)=-1,\qquad \nu_2(J)=1,\qquad
               \sum_Y H_Y |V_{1Y}|^2=3 .
\end{equation}
Indeed $V_{1J}=0$ by \eqref{eq:ncqroots}, and
the coefficient at $Y$ in the indicator formula for
$M_0$ is $-H_Y/2$. Also $\sum_Z c_Z\nu_2(Z)=-2$
by applying $S c=2w-2e_{M_0}$ to that formula.
This gives $\nu_2(Y)=-1$ for every single.

Let $\mathcal E$ be the relative center at
$\langle g\rangle$ without sphericalization.
Write $G$ for the four lines of its pointed double,
$z$ for the character line and $s$ for the lift
of $g$ of twist $\theta$. Use
Lemma~\ref{lem:relativeCodegrees} and the description
in Lemma~\ref{lem:paulirel}. In $Z(\mathcal E)$
the pairs $(Y,s)$ give the four characters of
the additional commutative quotient $\widetilde B$,
of full codegrees $4H_Y$. In particular $\widetilde B$
has real characters since $(Y,s)$ is self-dual.
Choose one representative $T_l$ in each of the
three nonunit orbits of $G$ and write $t_l(Y)$
for the corresponding values in the character of $Y$.
The positive unit coefficient form on this quotient
is the rescaled one with $1,T_1,T_2,T_3$ orthonormal.
The tensor obeys Lemma~\ref{lem:paulisum} with possibly
negative entries and with the same parities of
the repeated coefficients $\widetilde n_{ij}$ as in
Lemma~\ref{lem:paulirel}.

\begin{lemma}\label{lem:psignedrotation}
For a fixed square root of $\theta$ there are signs
$\epsilon_l$, independent of $Y$, such that
\[
      r_Y=\sqrt\theta V_{1Y}
          = h_Y\sum_l\epsilon_l t_l(Y)\in K,\qquad
                                  \Tr_K r_Y=0 .
\]
\end{lemma}
\begin{proof}
Use the insertion of $(1,sz)$ in $Z(\mathcal E)$.
In the reversed pointed double the second rotation
matrix is translation by $z$ since the squared twist
is the monodromy character of $z$. Thus on induction
labels the insertion has zero entries except at
$(Y,s)$, where its entries are $V_{1Y}$. In particular
the indicator class is supported only in
$\widetilde B$. Its coefficients after multiplication
by $\sqrt\theta$ are integral, since the twist of
$(1,sz)$ in this product is $\theta$. Each is zero
or a sign. Indeed the insertion forgets to a line,
so the rotation space on a simple has dimension
at most one. The coefficients on $G$ vanish since
all squares there are the unit. On a free orbit they
differ by the signs of the fixed line character.
By trace inversion the squared norm of this class
is $\sum_Y 4H_Y|V_{1Y}|^2=12$, so every nonline
has nonzero coefficient. At $(Y,s)$ evaluate the
class and divide by $4H_Y$ to obtain the formula.

In the original center insert $Y$ instead.
The normalized rotation traces on each pair are
equal by centrality in the matrix block and vanish
on $1,g$. Therefore $r_Y=p\sum_l m_l w_l$ for some
integers $m_l$. This proves the field and trace assertions.
\end{proof}

\subsection{The lengths on the second orbit}
First, $v_2(H_Y)=v_2(F)>2$. Indeed the equality
is \eqref{eq:p4HB}. For the inequality, the parity
calculation at \eqref{eq:pauli1}--\eqref{eq:pauli2}
gives
\[
 F/4=1+\sum_i t_i w_i,\qquad
 t_i=\tfrac12\sum_j n_{ji},\qquad
              \sum_i t_i\equiv1\bmod2 .
\]
Here are details of the last parity. The row sums
of $n$ modulo two are $1,1,0$ after permutation
since $K$ is ramified by Theorem~\ref{thm:p4odd}
and Lemma~\ref{lem:pauliperm}. The first two rows
of $P=I+n$ therefore belong to $\{000,110,101,011\}$
and are orthogonal, so either one is zero or
they agree. The third row is determined by the
column sums. Substitution in
\[
 t_i\equiv n_{ii}+n_{ij}n_{ik}+n_{ij}n_{jk}+n_{ik}n_{kj}
                      \pmod2,\qquad\{i,j,k\}=\{1,2,3\},
\]
from \eqref{eq:pauli2} gives $t$ of weight one or
three in the ten cases. Now each $w_i$ reduces to
one. This proves the inequality and excludes
$H_Y=4$, the only rational value allowed by the trace.

For a mode of conductor $f$ set
\[
                 B_f=\frac1{16}\sum_Y|\widehat{h_Y}_f|^2 .
\]
This is the squared mass on the singles after
applying $S$ to the unit Fourier vector of the
vacuum orbit. We have
\begin{equation}\label{eq:pHb}
 B_f\le
 \begin{cases}
  1/(2f)& f\text{ odd},\\
  2/f&4\Vert f,\\
  1/f&8\mid f.
 \end{cases}
\end{equation}
For the first and third cases use the projection
argument at \eqref{eq:ncqmassy}. At $4\Vert f$ the
odd factors cost $4/f$ in squared norm. At two,
the projection on just $i$ or $-i$ has squared norm
at most $1/2$ on the local $S$-image. Indeed average the lower
unipotents at even parameters after compression
to this diagonal type. For parameters of valuation
one the terms cancel by the character, and the
multiples of four give the invariant projection
with weight $1/2$. Thus the projection onto twists
of square one has weight half on level dividing
four and zero on its complement. For the two
primitive fourth roots together the same half
holds on that level and zero off it, by subtracting
from the projection onto all fourth roots.
This proves the bound.

Assume that some $H_Y$ is quadratic. It has the form
$2(1+v)$ with a totally positive quadratic unit $v$
of norm one, since $H_Y$ is a $d$-number and the
quadratic reciprocal sum is $1/2$. At its discriminant
$f$,
\[
       |\widehat{h_Y}_f|^2=(a-1)/(a+1),
          \qquad a=(v+1/v)/2 .
\]
Here $v\equiv1\bmod2$ by $4\mid H_Y$, so
$v=a+b\sqrt k$ with $a,b$ integral for squarefree
$k$. In fact $a$ is odd in the even discriminant
cases since $b$ is even. For odd $f$ the inequality
$v_2(H_Y)>2$ would imply $v\equiv-1\bmod4$.
By \eqref{eq:pHb} a pair would require
$(a-1)/(a+1)\le4/f$, impossible at $f\ge13$
since $a\ge3$. At five the first positive unit
with integral coefficients is $9+4\sqrt5$, which
is one modulo four, as are its powers.

At $8\mid f$ we have $a\ge3$ so $f\le16$, giving
eight. At $4\Vert f$ we have $a\ge7$. Indeed
$a=3,5$ would give squarefree parts two and six.
Thus $f\le64/3$ and only twelve remains.
For discriminant eight the generator $3+2\sqrt2$
gives $v_2(H_Y)=5/2$ on odd powers and two on
even powers. For twelve use $7+4\sqrt3$ for the
units congruent to one modulo two. The valuation
is then at least three on odd powers and two
on even powers. Thus the two pairs have the
same discriminant. At twelve the cost $B_f\ge3/16$
exceeds $2/f$. At eight equality forces
\[
          H_Y=8\pm4\sqrt2\quad\text{twice each}.
\]

In this case the trace of the Casimir in
$\widetilde B$ gives
\[
 32=10+4\sum_i \widetilde n_{ii}^2+
       12\sum_{i\ne j}\widetilde n_{ij}^2+
                6\widetilde r^2 .
\]
Here $\widetilde r$ is the odd mixed coefficient.
Some off-diagonal entry is odd, since otherwise
all diagonal entries would also be even by the
column sums and $P$ would be a permutation.
Hence there is one unit off the diagonal and one
on it, in the same column. In particular some
$T_j$ squares to one, so $t_j(Y)=\pm1$ in every
character. For the other two positions a change
of signs and indices gives $T_k^2=1+2T_k$ and
$T_l=\pm T_jT_k$ by the mixed coefficient.
Thus at either choice of $t_j$ the two values
of $t_k$ are $1\pm\sqrt2$, and $H_Y=2(1+t_k^2)$.
It follows that $\Tr_K(h_Y t_k)=\Tr_K(h_Y t_l)=0$
but $\Tr_K(h_Y t_j)=\pm1$, contrary to
Lemma~\ref{lem:psignedrotation}. The only remaining
degree is four. This proves Theorem~\ref{thm:psecond}.

\subsection{A second Pell test}
Choose the largest $H=H_Y$ and set $h=1/H$,
$r=r_Y$. Index the singles by $\tau$ so that
$h_{Y_\tau}=\tau h$. For a nonidentity character
of conductor $f$ with odd part $m$, use real signed
coefficients
\[
 a_f=\tfrac12\sqrt f\,\widehat p_f,\qquad
 b_f=\tfrac12\sqrt f\,\widehat h_f,\qquad
 R_f=\tfrac12\sqrt f\,\widehat r_f .
\]
Let $v,\widetilde v$ be the corresponding unit Fourier
vectors on the $P_\sigma,Y_\tau$ respectively.
Both are of the indicated diagonal type. Indeed the
Galois signs on these labels are positive by the
positivity of the conjugates of $p,h$. We have
\begin{align}
 (v,Sv)&=a_f/\sqrt f,\qquad
 (\widetilde v,Sv)=b_f/\sqrt f,\qquad
 (\widetilde v,\sqrt\theta Vv)=2R_f/\sqrt f ,
 \label{eq:p4bi}\\
 |R_f|&\le\tfrac12\sqrt{f/m}.
 \label{eq:p4Rbound}
\end{align}
The entries of $\sqrt\theta V$ on the rectangle are
$\sigma\tau(r)$. Indeed translate first the column
by Lemma~\ref{lem:psignedrotation} in $\widetilde B$
and then the row by insertion in the original
category. The characters at the four distinct $H_Y$
are conjugate since their codegrees distinguish them.
The norm bound follows by compressing just at the odd
primes. There $V$ has the same compression as $S$
up to the character at two.

\begin{proposition}\label{prop:psecondsmall}
Either $\lambda_H=\Tr_K(H)/\sqrt{N_K(H)}>2^{64}$
or
\[
 H=D_*/2,\qquad
 (b_8,b_{24},b_{12})=(0,-1,-1),\qquad
 (R_8,R_{24},R_{12})=(0,\pm1,0).
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:p4units} applies to $J=H$.
To check the translated units use the forgotten
$(P_\sigma,1)$ in the relative center. It has unit
line coefficient one and all other line coefficients
zero by reciprocity. On the two matrix summands its
value is one, since the corresponding labels come
from $M_0,J$ and the ratios
$S_{P_\sigma,M_0}/S_{1,M_0}$ and
$S_{P_\sigma,J}/S_{1,J}$ are one.
The two negative line characters thus give zero
Fourier coefficients on every nonunit orbit.
By inversion the coefficient at each $T_l$ in
$\widetilde B$ is even. The value of the class at
$Y$ is $H/\sigma H$ by \eqref{eq:p4bi} at the
level of entries. This gives the integral vectors
$(H/\sigma H-1)/2$ required in the proof of that
lemma. All other steps there up to the strict
inequalities on the $u_i$ apply without change.

If $u_i=1$, then $\lambda_H=1$. The other two units
are strictly greater than one since $H$ has degree
four. At either of their discriminants
$|\widehat h_f|^2=(A-1)/(A+1)\ge1/2$.
By \eqref{eq:pHb} a full orbit requires
\begin{equation}\label{eq:p4hsq}
 |\widehat h_f|^2\le
 \begin{cases}2/f&f\text{ odd},\\
               8/f&4\Vert f,\\
               4/f&8\mid f .
 \end{cases}
\end{equation}
At twelve the left side is at least $3/4$.
Consequently only eight can occur, a contradiction.

Now use the twenty fields of Theorem~\ref{thm:paulifields}
and the same interval test \eqref{eq:p4slot} with
the square roots of the bounds \eqref{eq:p4hsq}.
The calculation in \rankfile{checks/psecond.py}{\texttt{checks/psecond.py}} gives
$86$ triples and the following short list,
with $a=1$ throughout. A dash means the determinant
test fails.
\[
\begin{array}{c|rrr|r|r|r}
 b&A&B&C&\lambda_H&\text{bases}&
               \text{signs up to reversal}\\\hline
 3&3&5&7&3&1&1\\
 3&17&5&7&5&1&0\\
 3&99&49&97&49&-&-\\
 3&577&485&1351&441&1&0\\
 3&19601&4801&18817&6401&-&-\\
 11&577&197&199&169&2&0\\
 17&99&35&33&29&1&0
\end{array}
\]
Here the determinant $M_H$ must be divisible by
$\sqrt{\disc K}$ and by $32$, using $v_2(H)>2$.
For each remaining row form $H=1+\sum_{i<j}u_i u_j$
by the reciprocal trace. In $\mathcal O_K$ take
the sublattice pairing integrally with $1$ and with
all $(H/\sigma H-1)/2$ under $(x,y)\mapsto\Tr_K(hxy)$.
It contains $\widetilde B$. Enumerate orthonormal
triples perpendicular to $1$ in it, up to signs and
permutation. Require the repeated products to be even
in the nonunit positions and the mixed coefficient
to be odd. This gives the penultimate column.
Test all four relative signs in
Lemma~\ref{lem:psignedrotation} by \eqref{eq:p4Rbound}.
The surviving row has basis $1,A,B,C$ of
Section~\ref{sec:q24} up to permutation and signs.
In this case
\[
 H=72+48\sqrt2+40\sqrt3+28\sqrt6,\qquad
 h=\frac14-\frac{\sqrt3}{12}-\frac{\sqrt6}{24} .
\]
Substitution gives the stated coefficients.
\end{proof}%

\section{Coupling the two quartic orbits}
\label{sec:paulimodes}
We sharpen the field list of Theorem~\ref{thm:paulifields}.
We use a third row of Fourier coefficients, those
of the inserted rotation.

\begin{lemma}\label{lem:pjoint}
Use the signed coefficients of \eqref{eq:p4bi}.
For the indicated conductors,
\begin{align}
 |a_f|+2b_f^2+4R_f^2&\le1 &&(f\text{ odd}),\label{eq:poff}\\
 \max(|a_f|,b_f^2/2)+R_f^2&\le1 &&(4\Vert f),\label{eq:pfour}\\
 |R_f|&\le1 &&(8\mid f).\label{eq:peight}
\end{align}
If $f=8$, for every $k>0$ we also have
\begin{equation}\label{eq:pgram8}
              |a_8|+k|b_8|\le\sqrt{1+k^2+2k|R_8|}.
\end{equation}
\end{lemma}
\begin{proof}
First work at two and omit the local subscripts.
Let $E_j$ be the level projections, $x$ an upper
invariant vector of diagonal type $\chi$ of conductor
dividing eight. For $V=ST^2S$ we have
\[
 \|P_\theta Vx\|^2\le
 \begin{cases}
     \|(E_4-E_3)x\|^2 & \chi(5)=1,\\
     \|E_3 x\|^2/2 & \chi(5)=-1 .
 \end{cases}
\]
Indeed the matrix coefficients of
$V^{-1}U(t)V$ on the source equal those of
\[
          \chi(1-2t)L\big(-4t/(1-2t)\big).
\]
Averaging on multiples of four gives $E_4$.
On this level the parameter two gives $L(8)$
times $\chi(5)$, and $L(8)x=(2E_3-I)x$ by
the lower average. This identifies the part at
$T^2=-1$. For $\chi(5)=1$ we keep the entire mass.
For $\chi(5)=-1$ it splits equally between the
two roots. Indeed in this case the coefficient
of $L(4)$ on $E_3$ vanishes by upper translation
with diagonal factor five. Thus the parameter one
gives zero on this part.

Restore the odd primes. Projection to trivial odd
twist costs a factor at most $1/\sqrt m$ at odd part
$m$ of $f$. This proves \eqref{eq:peight}. For
$f$ odd the coefficient $a_f$ uses only $E_1$ and
costs at least $|a_f|$ in squared source norm.
The term $b_f$ uses $E_2-E_1$ and costs at least
$2b_f^2$ as at \eqref{eq:p4AB}. For $4\Vert f$
the two costs are on $E_2$ and at least $|a_f|$ and
$b_f^2/2$ by \eqref{eq:pHb} and the level support
of the upper compression of $S$. The disjoint cost
of $R_f$ on $E_4-E_3$ gives the first two estimates.

Now take $f=8$ and the dyadic operators
$A=\sqrt8[S_2]$, $B=\sqrt8 P_\theta^{(2)}S_2$.
On the source $A=A^*$ and $A^2=B^*B=E_3$.
For the square root with positive real part,
\begin{equation}\label{eq:p8maps}
          \sqrt{2\theta}\,P_\theta^{(2)} V_2=B A
\end{equation}
on this space. Both sides are isometries on $E_3$
and zero off it. To see equality multiply the left
side by $B^*$. The compression of
$S_2^{-1}U(t)V_2$ is $\chi(1-2t)[S_2]$ by Bruhat,
and the average of $\theta^{-t}\chi(1-2t)$ is
$(1+\theta^{-1})/2$. This gives $A$ and proves
\eqref{eq:p8maps}.

Let $C$ be the odd compression of
Lemma~\ref{lem:dyadicweights}. It is common to $S$
and $V$ on the trivial odd type. Put
$X=BCv$, $Y=BACv$. These vectors have a common
squared length $l\le1$ and
\[
 (\widetilde v,X)=b_8,\quad
 |(\widetilde v,Y)|=|R_8|,\quad
 (X,Y)=(v,AC^2 v),\qquad a_8=(v,ACv).
\]
Since $-1/3\le C\le1$, one has
$|C-C^2|\le I-C^2$ by spectral calculus. Hence
$|a_8-(X,Y)|\le1-l$. In an orthogonal enlargement
complete $X,Y$ to unit vectors $X',Y'$ with inner
product $a_8$. The absolute value of the inner product
of $X'$ with a signed sum of $Y'$ and $k\widetilde v$
can be made $|a_8|+k|b_8|$. Cauchy--Schwarz gives
\eqref{eq:pgram8}.
\end{proof}

\begin{theorem}\label{thm:p8fields}
In the last alternative of Theorem~\ref{thm:paulifields}
the field $K=\Q(\sqrt{2a},\sqrt{2b})$ satisfies
\[
     (a,b)\in\{(1,3),(1,5),(1,7),(1,11),(1,13),
                         (1,15),(3,15),(5,15)\}.
\]
\end{theorem}
\begin{proof}
If $H=D_*/2$, the field already occurs in the list,
at $(1,3)$. Otherwise Proposition~\ref{prop:psecondsmall}
gives $\lambda_H>2^{64}$, and $H\ge\lambda_H/4$.
Thus $4p,4h,4|r|<10^{-6}$ by the two size bounds,
using $|r|^2\le3h$ from \eqref{eq:p4crossmass}.
Fourier inversion gives
\[
    1-10^{-6}<-\sum_f 2a_f/\sqrt f,\quad
    1-10^{-6}<-\sum_f 2b_f/\sqrt f,\quad
                  \left|\sum_f 2R_f/\sqrt f\right|<10^{-6}.
\]
For $(3,7)$ and $(7,35)$ the third conductor is odd,
say $f$. We have $|a_f|+2|b_f|\le3/2$
by \eqref{eq:poff}. Consequently
\[
      1-10^{-6}<1/\sqrt{2a}+1/\sqrt{2b}+1/\sqrt f ,
\]
false for both pairs.

It remains to bound $b$ for $a=1$. Write $f=d(b)$
for the third conductor and put
\[
 x=1/\sqrt b,\quad L=\sqrt{8b/f},\quad
 u=|a_f|,\quad v=|b_f|,\quad z=|R_f| .
\]
By \eqref{eq:peight}, $|R_8|\le x(1+Lz)+.000002$.
Combining the two other inversions by \eqref{eq:pgram8}
gives, for $0< k\le 2$,
\[
 (1+k)\sqrt2 <
 \sqrt{1+k^2+2kx(1+Lz)}
          +x(1+k+L(u+kv))+.00002 .
\]
Suppose $b\ge17$ for $f$ odd or $b\ge19$ for $f$
even. Replace $x$ by $1/\sqrt{17}$ or $1/\sqrt{19}$
respectively. Write $t=\sqrt{1+k^2+2kx}$ and
bound the radical by $t+kxLz/t$.

For odd $f$ take $k=3/2$. By \eqref{eq:poff},
$u+kv\le1+k^2/8-4z^2$. The right side is at most
\[
 t+x\big(1+k+\sqrt8(1+k^2/8+k^2/(16t^2))\big)
                                   +.00002<3.505.
\]
For even $f$ take $k=9/10$. By \eqref{eq:pfour},
$u+kv\le1+k\sqrt2-(1+k/\sqrt2)z^2$.
The right side is at most
\[
 t+x\big(1+k+\sqrt2(1+k\sqrt2+k^2/(4t^2(1+k/\sqrt2)))\big)
                                  +.00002<2.683 .
\]
Both contradict the left side, proving the theorem.
\end{proof}

\section{The last two quadratic characters at a central involution}
\label{sec:paulilocal}

\begin{theorem}\label{thm:paulicomplete}
A noncommutative Grothendieck ring of rank eight with
two lines, irrational dimension and trivial universal
grading is $H_4$, $R_{\rm mat}$ or $R_{\rm quat}$.
\end{theorem}

Suppose otherwise. By Theorems~\ref{thm:paulifields}
and~\ref{thm:p8fields} we are in the three-pair case with
$\lambda>2^{64}$, in one of eight biquadratic fields
$K=\Q(\sqrt{2a},\sqrt{2b})$. Use the positive conjugate,
the two orbits $(P_\sigma),(Y_\sigma)$ and the signed
coefficients $a_f,b_f,R_f$ of \eqref{eq:p4bi}.
A bound on the denominators of $a_{8a},a_{8b}$ independent
of $\lambda$ allows us to compare three Pell sequences
modulo a few primes.

Write $S=S_2 S_*$ as in Lemma~\ref{lem:localcolumns},
and similarly for $T$ and $V=ST^2S$. We will use
that $S_2$ is integral away from two and $S_*^{\pm1}$
is integral at two, by Theorem~\ref{thm:localintegral}.
The Galois identity of Lemma~\ref{lem:localcolumns}
concerns the matrices of the center and hence applies
even when the original ring is noncommutative.

\subsection{The form of four squares}

For a squarefree $s$ with $\sqrt s$ in $K$ let $f$ be its
discriminant, $\chi$ its character and $v,\widetilde v$
the real unit vectors with coefficients $\chi(\sigma)/2$
on the two orbits respectively. Write
\[
 \sqrt s=d_0+\sum_{j=1}^3 d_j w_j,\qquad
 d_0=\Tr_K(p\sqrt s),\qquad d_j=\Tr_K(p\sqrt s\,w_j).
\]
Thus $d_0=2\sqrt{s/f}\,a_f$. In this section an exterior
label is a simple of the center outside $I(1),I(g)$.
For any label $Z$ put $q_Z=S_{1Z}$ and write its forgotten
dimension in the form
\[
 2F q_Z=m_Z+2\sum l_{Zj} w_j,\qquad
             m=I(1)+I(g),\quad l_{Zj}\in\Z .
\]
This uses centrality in the matrix block. Both summands
of $m$ are fixed by the odd local groups. Indeed the
vectors and their $S$-images are supported on twists
of order dividing four, so both odd unipotent groups
fix the vectors. Recall that the twists on $I(g)$ are
$\theta$ on the singles and $-\theta$ on the double,
where $\theta=\pm i$.

\begin{lemma}\label{lem:plocalform}
For $s=2a,2b$ all four $d_j$ are integral at two,
with exactly two odd. For $s$ odd either all are
integral at two or all the $2d_j$ are odd.
For $s$ even put $l=s/2$ and choose $\kappa=1$ or
$i$ according as the dyadic character $\chi_2$ at
$-1$ is $1$ or $-1$. Then
\begin{equation}\label{eq:plocalint}
 \frac{\sqrt8}{\kappa}(S_2v)_Z\in\tfrac12\Z,\qquad
 \frac{2\sqrt8}{\kappa}(S_2v)_Z\equiv m_Z d_0\pmod2 .
\end{equation}
\end{lemma}
\begin{proof}
The unit coefficient form on $B_o$ gives
$\sum_{j=0}^3 d_j^2=s$. For a primitive vector of
four dyadic integers the sum of squares has valuation
at most two, with two only if all four entries are odd.
This follows modulo eight and proves the assertions
on the $d_j$.

By Galois translation of the vacuum and the trace form,
\begin{equation}\label{eq:pfullentry}
    (Sv)_Z=\widehat{q_Z}_f/2
         =\frac{m_Z d_0+2\sum_j l_{Zj}d_j}{4\sqrt s}.
\end{equation}
For $s=2l$ multiply by $4\sqrt s$ and apply $S_*^{-1}$.
As $m$ is fixed, the result is $m d_0$ modulo two
in the local integers. On the other hand
$\sigma_u(S_2v)=\chi_2(u) S_2v$, so its entries
are in $\kappa\sqrt2\,\Z[1/2]$. The factor
$\kappa\sqrt l$ is a dyadic unit reducing to one
in the residue field. Thus the rational numbers in
the second assertion of \eqref{eq:plocalint} are
integral at two with the stated parity.
\end{proof}

\subsection{A single label at a dyadic twist}

Take $s=2l$ with $l=a$ or $b$ for the remainder of
this subsection. Write $Q_z$ for the projection to
$T_2=z$. Work on dyadic upper invariants of diagonal
type $\chi_2$, and denote compression by brackets. Put
\[
     A=\frac{\sqrt8}{\kappa}[S_2],\qquad
     e=E_3,\qquad t=(v,Av).
\]
Here $e$ is projection to level dividing eight at two.
The coefficients in \eqref{eq:plocalint} on the $P$
and $Y$ orbits are multiples of $v,\widetilde v$
respectively, by the diagonal action. Thus $t$ and
$\sqrt8(\widetilde v,S_2v)/\kappa$ are integers of
the same parity as $a_f$ at two.

We record the local calculation including its phases.
Let $\xi=\exp(2\pi i/8)$. Then $A=A^*$, $A^2=e$, and
\begin{equation}\label{eq:plocalmass}
 8(S_2 x,Q_z S_2 y)=
 \begin{cases}
 (x,e y)& z^4=1,\\
 (x,(e+\epsilon_z A)y)& z=\xi^j,\ j\text{ odd}
 \end{cases}
\end{equation}
for vectors of this upper type. The signs $\epsilon_z$
take each value twice. Indeed $S_2^2$ acts by
$\chi_2(-1)=\kappa^2$. As in the proof of
Lemma~\ref{lem:dyadicweights},
the multiples of eight in the twist average give
$e/8$ and the shells of valuation one and two cancel
by multiplication by five. For odd $k$ the compression
of $S_2^{-1}T_2^k S_2$ is $\chi_2(-k)[S_2]$ by
\eqref{eq:dyadsign}. For $z=\xi^j$ primitive,
\eqref{eq:dyadgauss} gives
\[
 \sum_{k=1,3,5,7}\chi_2(-k)z^{-k}
   =\kappa\sqrt8\,\chi_2(j),\qquad
 \epsilon_z=\kappa^2\chi_2(j)=\chi_2(-j).
\]
This proves the formula. In particular
taking $z=1$ gives $A^*A=e$ since $S_2$ intertwines
inverse diagonal types.

\begin{lemma}\label{lem:psingleton}
If $ev\ne0$, then $ev=v$. At twist $-1$ the vector
$S_2v$ is supported on just one exterior label. If
$t=0$ the same is true at each primitive eighth root
and at twist one. For any of these single labels $Z$,
\begin{equation}\label{eq:psingleton}
       q_Z=\frac1{4n_Z\sqrt s}\qquad
                  (n_Z\text{ a positive odd integer}).
\end{equation}
\end{lemma}
\begin{proof}
The odd twist of $S_2v$ is trivial. At $-1$ all
labels are exterior. By \eqref{eq:plocalint} every
nonzero entry has absolute value at least $1/\sqrt8$.
By \eqref{eq:plocalmass} its entire squared mass
there is $\|ev\|^2/8$. This proves the first two
assertions. For $t=0$ use the same calculation at
primitive eighth roots and at one. At one there
is no contribution on $P$ since $t=0$, or on the
matrix label since the latter is fixed by the
diagonals and $\chi$ is nontrivial.

Each single position transforms by the sign $\chi$.
Indeed $S_2 v$ has this type since the characters
are quadratic, and all eighth roots are fixed by
the square law. Thus $q_Z$ transforms by $\chi$ by
the Galois action on $S$, and $(Sv)_Z=2q_Z$.
By \eqref{eq:pfullentry}, $v_2(q_Z)\ge-5/2$.
Conversely $|(S_2)_{Z,1}|=1/(2\sqrt8)$ since
only $v$ contributes in the decomposition of the
vacuum on the four types. Now
$S_2^{-1}e_Z=S_* S^{-1}e_Z$ is integral at two
after division by $q_Z$, by Verlinde and local
integrality. The entry at $1$ gives the reverse
inequality. Since $q_Z$ is a positive rational
multiple of $\sqrt s$ and $1/q_Z^2$ a formal
codegree of the center, \eqref{eq:psingleton}
follows.
\end{proof}

\begin{proposition}\label{prop:pdiscrete}
Each of $a_{8a},a_{8b}$ is zero or has the form
\begin{equation}\label{eq:pdiscrete}
 \frac{x}{n},\qquad n\text{ odd positive},\qquad
 |x|=1\quad\text{or}\quad
      (x\ne0\text{ even and }x^2-1\mid n).
\end{equation}
If $a_f$ is odd at two then
$|a_f|=|b_f|=|R_f|=1/n$.
\end{proposition}

\begin{proof}
If $ev=0$ then $a_f=0$ by compression at two.
Otherwise set
\[
 c=\kappa\sqrt l\,(v,S_*v),\qquad
          a_f=\kappa\sqrt l\,(Av,S_*v).
\]
Both are real since the two local parities agree.
For the label $Z$ at $-1$ in Lemma~\ref{lem:psingleton},
apply \eqref{eq:plocalmass} with $x=v,y=S_*v$.
At this label $|(S_2v)_Z|=1/\sqrt8$ and
$(Sv)_Z=2q_Z$, so $|c|=1/n_Z$.

We have $t\in\{0,\pm1\}$. If $t=\pm1$ then
$Av=t v$ and $|a_f|=|c|$. Moreover
$Q_\theta S_2 v$ is proportional to $\widetilde v$
by the odd parity of the second integer following
\eqref{eq:pfullentry} and the mass $1/8$.
This gives $|b_f|=|c|$ by \eqref{eq:plocalmass}.

For the inserted coefficient use
\begin{equation}\label{eq:pinterlace}
              Q_\theta V_2 x=\gamma Q_\theta S_2 Ax,
                     \qquad |\gamma|=2
\end{equation}
on this dyadic upper type. This is \eqref{eq:p8maps}
up to phase, with the same argument for $\chi_2(-1)=-1$.
Indeed both squared norms are $(x,ex)/2$ by
Lemma~\ref{lem:pjoint} and \eqref{eq:plocalmass}.
In the product of the adjoint of $Q_\theta S_2$
with $Q_\theta V_2$, average the compressions of
$S_2^{-1}T_2^k V_2$, which are $\chi_2(1-2k)[S_2]$
by Bruhat. The mean of $\theta^{-k}\chi_2(1-2k)$
has modulus $1/\sqrt2$ for both characters.
This gives a scalar of modulus $1/4$ times $A$,
proving \eqref{eq:pinterlace} by equality in
Cauchy--Schwarz. On the odd upper type $V_*$ and
$S_*$ compress proportionally with factor a sign.
Hence \eqref{eq:p4bi} gives $|R_f|=|b_f|$ for
$t=\pm1$.

It remains to treat $t=0$. At either sign in the
second line of \eqref{eq:plocalmass} we get, from
the corresponding single label $Y$,
\[
                       |c\pm a_f|=1/n_Y .
\]
We claim $n_Y\mid n_Z$. For this purpose take
the single label $W$ at twist one. As at $-1$ we
have $n_W=n_Z$. Also $Av$ is $e_W$ up to a scalar
of modulus one. As a map on the upper type,
$Q_z S_2 A=\epsilon_z Q_z S_2$ for a primitive
eighth root $z$, by \eqref{eq:plocalmass}. Applying
this at the twist of $Y$ to $S_*v$ gives
$|S_{Y,W}|=|(Sv)_Y|=2q_Y$. Therefore
$2q_Y/q_W=2n_Z/n_Y$ is an algebraic integer by
Verlinde, and $n_Y$ is odd. With $n=n_Z$ both
$|1\pm n a_f|$ are odd divisors of $n$. It follows
that $x=n a_f$ is an even integer and $|x-1|,|x+1|$
are coprime divisors of $n$, as desired.
\end{proof}

\subsection{Two exceptional possibilities for the local projection}

\begin{lemma}\label{lem:psmallrotation}
If $|a_8|=2/3$, then $b_8=0$.
For $b=3a$, if the coordinates of
$\sqrt3$ in $B_o$ are not integral at two, there
is a number $e_0\in\{0,1/4,1/2,3/4\}$ such that
\[
                |a_{12}|\le e_0,\qquad
                         |R_{12}|^2\le1-e_0 .
\]
\end{lemma}

\begin{proof}
We first compute the parity in an inserted local
rotation. Use $s=2$ in the first assertion and
$s=3$ in the second, so $f=8,12$ respectively.
Put
\[
         L=\sqrt\theta\,(\widetilde v,V_2v).
\]
This lies in $\sqrt2\,\Z[1/2]$ for $s=2$ and
$i\,\Z[1/2]$ for $s=3$. To see this, on the dyadic
group write $V_2=D(-1)L_-(-2)$ with $L_-$ the lower
unipotent. Under $\sigma_u$ the lower parameter
becomes $-2/u$. For $k=(1-u)/2$ use
\[
 T_2^k L_-(-2)=L_-(-2/u)D(u) T_2^{k/u}.
\]
Thus the coefficient without the square root changes
by $\theta^k\chi_2(u)$, proving the assertion by
Galois action and integrality away from two.
We may inflate the dyadic level to contain eighth
roots. The same identity with $u$ a square shows
that the rectangle of $V_2$ between the two orbits
commutes with their diagonal permutations. Indeed
$k$ is then divisible by four.

Choose $l'>0$ congruent to one on the dyadic part
of the exponent and zero on the odd part. In
$ST^{2l'}S$ the odd operator acts on $v$ by a sign.
Insert $Y_0$ and set $\mu_j=\nu_{2l'}^{Y_0}(X_j)$.
By \cite[Eq.~(2.5)]{R7} and the rectangle just
considered,
\begin{equation}\label{eq:pinsertparity}
       \sqrt s\,L=\pm\sqrt\theta\sum_{j=1}^3 d_j\mu_j .
\end{equation}
Indeed the indicator class vanishes on the lines
and has equal coefficients on $X_j,gX_j$ by
centrality. Taking its value at each $P_\sigma$
and dividing by $2F_\sigma$ gives
$\sum_j\mu_j\,\sigma(p w_j)$. Taking the Fourier
coefficient and multiplying by $\sqrt s$ gives
\eqref{eq:pinsertparity}.

The three $\mu_j$ have the same nonzero residue at
two. For the square of the trace reduce to the
trace of the square, which is $\nu_{l'}^{Y_0}(X_j^2)$
by \cite[Lemma~2.5 and Proposition~2.8(ii)]{NgCong}.
The matrix block and the positive quotient give
\[
                X_j^2=g+(1+g)\sum_k n_{jk}X_k .
\]
Centrality again cancels the nonunit terms in
residue. The remaining $\nu_{l'}^{Y_0}(g)$ is a root
of unity since $l'$ is odd and $Y_0$ occurs once
in $I(g)$.

For $s=2$ and $|a_8|=2/3$ the integer $t$ from the
previous subsection is zero. The nonunit $d_j$
have even sum since $d_0$ is even. Thus $\sqrt2 L$
is a dyadic rational reducing to zero by
\eqref{eq:pinsertparity}. Its absolute value is
at most one by \eqref{eq:pinterlace}, so it vanishes.
We have both $(\widetilde v,S_2 v)=0$ by parity
and $(\widetilde v,S_2 A v)=0$ by \eqref{eq:pinterlace}.
On the odd upper invariants of trivial odd type
the compression $C$ of $S_*$ has spectrum in
$[-1/3,1]$ by Lemma~\ref{lem:dyadicweights}.
Since $Av$ is a unit vector perpendicular to $v$,
\[
        2/3=|(Av,Cv)|=|(Av,(C-1/3)v)|
\]
forces $Cv$ into the span of $v,Av$. This gives
$b_8=0$.

For $s=3$ with nonintegral coordinates at two, all
$2d_j$ are odd. Therefore $L\ne0$ by multiplying
\eqref{eq:pinsertparity} by two. Take
$e_0=(v,E_2v)$. The proof of Lemma~\ref{lem:pjoint}
gives both bounds of the statement, and also $e_0<1$
since $Q_\theta V_2$ vanishes on level four on
this type. Finally
\[
                      \|Q_{-1}S_2v\|^2=e_0/4 .
\]
In the lower unipotent average the odd parameters
and those of valuation one cancel by the character
of conductor four, leaving multiples of four.
All entries here are in $i\,\Z[1/2]$ by the
Galois formula. They belong to $(i/4)\Z$ by
\eqref{eq:pfullentry} since $m$ vanishes at
dyadic twist $-1$ and $S_*^{-1}$ preserves this
space and is integral at two. This proves the
discreteness of $e_0$.
\end{proof}

\paragraph{The field containing $\sqrt3$.}
When $b=3a$ and $\sqrt3$ has integral coordinates at
two, $a_{8a},a_{8b}$ have opposite parities there.
Moreover
\begin{equation}\label{eq:prodd}
          a_{8a}\text{ odd}\qquad\Longrightarrow\qquad R_{12}=0 .
\end{equation}
Indeed $1,\sqrt{2a},\sqrt{2b},\sqrt3$ form a basis
of $B_o$ at two. Their character determinant has
absolute value $96a$, and $v_2(M)=2v_2(F)>4$ by
Section~\ref{sec:paulicross}. Modulo two the two
vectors of $\sqrt{2a},\sqrt{2b}$ have weight two,
are distinct, and are orthogonal since their
product is $2a\sqrt3$. Thus their supports are
complementary, proving the parity assertion.

If $a_{8a}$ is odd, the vector of $\sqrt3$ has
weight three modulo two, with the unit position
among these three. Indeed its pairing with
$\sqrt{2b}$ is $3a_{8a}$ odd, so just one position
of the support of $\sqrt{2b}$ occurs. Both positions
of the complementary support therefore occur,
including the unit. Thus $a_{12}$ is odd at two.
Applying \eqref{eq:pfullentry} and $S_*^{-1}$ as
in Lemma~\ref{lem:plocalform}, the number
$2(v_{12},S_2v_{12})/i$ is an odd integer,
where $v_{12}$ denotes the corresponding vacuum
vector. Its absolute value is at most one by
the level-four compression. This forces level four
at two, giving \eqref{eq:prodd} by Lemma~\ref{lem:pjoint}.

\begin{proposition}\label{prop:ptwobig}
For every field in Theorem~\ref{thm:p8fields},
\[
      \min(|a_{8a}|,|a_{8b}|)\ge1/200,\qquad
      \max(|a_{8a}|,|a_{8b}|)\ge1/4 .
\]
\end{proposition}
\begin{proof}
Write $m=ab/(a,b)^2$, $d$ its discriminant, and
$u=1/\sqrt{2a}$, $v'=1/\sqrt{2b}$, $w=2/\sqrt d$.
In all eight fields we have
\begin{align}
 .999999&<u|a_{8a}|+v'|a_{8b}|+w|a_d|,\label{eq:paulilow}\\
 .98&<u|b_{8a}|+v'|b_{8b}|+w|b_d|,\notag\\
 u|R_{8a}|&<v'|R_{8b}|+w|R_d|+.000001 .\notag
\end{align}
Indeed these follow from the three inversions in
Theorem~\ref{thm:p8fields} unless $H=D_*/2$.
In that case the first still follows from the size
of $F$. The second has right side
$1/\sqrt6+1/\sqrt3>.98$, and the last has left side
zero, by Proposition~\ref{prop:psecondsmall}.

Use the bounds of Lemma~\ref{lem:pjoint} and
$|a_d|\le3/4$ for odd $d$ from \eqref{eq:p4odd}.
In particular $w|a_d|<.671$. This gives the claim
on the maximum. Also $v'+w|a_d|<.988$, by using
$b\ge3$ for even $d$ and $b\ge5$ for odd $d$.
Thus $|a_{8a}|\ge1/200$.

Suppose $|a_{8b}|<1/200$. The pair $(5,15)$ is
already impossible by \eqref{eq:paulilow}. At
$(3,15)$ we have $d=5$, so \eqref{eq:paulilow}
requires $|a_5|>.66$ and $|b_5|>.43$, contrary
to \eqref{eq:poff}.

Hence $a=1$. Since $1/\sqrt2$ is the weight of
$a_8$, the first inequality forces $|a_8|>.46$.
In \eqref{eq:pdiscrete} this leaves just $1,2/3$
for the absolute value. For $|x|\ge4$ even use
$|x|/(x^2-1)\le4/15$. For $b\ge7$ the bound
$w|a_d|\le 1.5/\sqrt{13}$ rules out $2/3$.
At one we have $|R_8|=1$, impossible since
$v'+w|R_d|\le1/\sqrt{14}+1/\sqrt7$ by
Lemma~\ref{lem:pjoint}, using $|R_d|\le1/2$ for
odd $d$.

For $b=5$ and $|a_8|=2/3$ use $b_8=0$, giving an
upper bound $1/\sqrt{10}+\sqrt{2/5}<.95$ on the
second sum. At $|a_8|=1$ we need $|R_5|>.436$,
so $|a_5|<.24$ by \eqref{eq:poff}, which contradicts
\eqref{eq:paulilow}.

Finally suppose $b=3$. If $|a_8|=1$ then $|R_8|=1$
and $|R_{12}|>1/2$. Also $|a_{12}|>1/2$.
If $|a_8|=2/3$ then $|a_{12}|>3/4$.
Thus in either case $\sqrt3$ has integral coordinates
at two by Lemma~\ref{lem:psmallrotation}.
At $|a_8|=1$ we now have $R_{12}=0$ by \eqref{eq:prodd},
a contradiction. At $|a_8|=2/3$ the coefficient
$a_{24}$ is odd at two. Hence $|b_{24}|=|a_{24}|$
and $b_8=0$, contradicting the second inequality
with $|b_{12}|\le\sqrt2$.
\end{proof}

\subsection{Congruences for three Pell sequences}

\begin{proof}[Proof of Theorem~\ref{thm:paulicomplete}]
Put $s=2a,t=2b,m=ab/(a,b)^2$, $c=a_{8a},d=a_{8b}$.
Propositions~\ref{prop:pdiscrete} and~\ref{prop:ptwobig}
give at most $778$ choices for either $c$ or $d$.
Indeed $|x|\le200$ and $n\le200|x|$ in
\eqref{eq:pdiscrete}. Only eight have absolute value
at least $1/4$. Thus there are at most $12384$
ordered pairs for each field.

Let $A,B,C$ be the three half-traces in the order
of \eqref{eq:p4slot}, with units
$A+X\sqrt s,B+Y\sqrt t,C+Z\sqrt m$ respectively.
By \eqref{eq:p4Fourier} and \eqref{eq:p4L},
\begin{equation}\label{eq:presidue}
 \lambda=A+cX=B+dY,\quad
 8(A-B)=M(c^2/s-d^2/t),\quad
 M\lambda=4(1+AB+AC+BC).
\end{equation}
For the middle identity use
$2A/M=p_0p_1+p_2p_3$ and $2B/M=p_0p_2+p_1p_3$,
and subtract the squares of
$2(p_0+p_i)-1$ at $i=1,2$.

Apply \eqref{eq:presidue} modulo
$3,5,7,11,13,17,19,29,31,41$ whenever the
denominators, $st$ and the factor of $M$ in
the middle equation are units. For each of
the three Pell sequences take the powers of its
generator modulo the prime until the identity
recurs. Retain the triples of exponents satisfying
\eqref{eq:presidue}. Delete a triple if at another
prime no triple agrees in each coordinate modulo
the gcd of the two corresponding periods. Repeat
until no further deletion occurs. A solution
survives every deletion since its exponents
are common to all primes.

Using also $1-10^{-6}<-\sum_f 2a_f/\sqrt f$,
the first Fourier inversion of Theorem~\ref{thm:p8fields}
which applies to either size of $H$, the calculation in
\rankfile{checks/paulires.py}{\texttt{paulires.py}}
leaves only
\[
 \begin{array}{rr|rr}
      a&b&c&d\\\hline
      1&3&-1/3&-2/3\\
      1&11&-1&-2/3\\
      5&15&-1&-1
 \end{array}
\]
In the first row $3\mid X$ since $\lambda$ is integral.
The exponent of $3+2\sqrt2$ is therefore even, by
squaring modulo three. Reduce now modulo five. The
possible pairs $(A,X)$ are $(1,0),(2,\pm2)$, and the
powers of $5+2\sqrt6$ give $(B,Y)=(\pm1,0),(0,\pm2)$.
In \eqref{eq:presidue} we have
$\lambda=A-2X=B+Y$ and $M=3(A-B)$ modulo five.
For $(A,X)=(1,0),(2,2),(2,-2)$ the last equality
of \eqref{eq:presidue} forces $C=4,3,3$, respectively.
But the powers of $7+4\sqrt3$ give only $C=1,2$.

In the middle row $|R_8|=1$ by
Proposition~\ref{prop:pdiscrete}, contradicting
the last inequality in \eqref{eq:paulilow} since
$1/\sqrt{22}+1/\sqrt{11}+.000001<.52$.

In the last row the first Fourier inversion gives
\[
 |a_{12}|\ge \sqrt3\,\big(.999999-1/\sqrt{10}-1/\sqrt{30}\big)>3/4 .
\]
Thus $\sqrt3$ has integral coordinates at two by
Lemma~\ref{lem:psmallrotation}. As $b=3a$, the
parity assertion preceding \eqref{eq:prodd} gives
opposite parities for $c,d$, again a contradiction.
\end{proof}
\section{A quadratic dimension field and a matrix block}
\label{sec:ncquadratic}

In this section assume $K$ quadratic of discriminant $c$,
the ring noncommutative, the universal grading trivial and
the unit the only line. The three rings in this case are
the Hecke dual $H_8$, the cyclic generalized Haagerup
quotient $\mathcal J'_8$ and the bimodule ring
$\mathcal Q_{17,\mathrm N}$. The matrix codegree
$b$ is at least four by Lemma~\ref{lem:three}. Write $D,D'$
for the Perron codegrees, $F,G$ for the other two scalar
codegrees and
\[
 s=1/D+1/D',\quad \delta=1/D'-1/D,\qquad
 s+1/F+1/G=1-2/b .
\]
Here $F,G$ are rational integers or a conjugate pair
over $K$ by simultaneous induction.

\begin{lemma}\label{lem:ncqsimple}
Besides $H_8$, all rings under consideration are simple.
In the simple case every nonunit dimension is irrational
and at least two. Write $R=D/D'$. Then
\[
 R>1,\qquad \delta=s\,\frac{R-1}{R+1},\qquad
               c(\delta^2+(1/F-1/G)^2\, [F\notin\Q])
                         \le(c,2).
\]
If $F,G$ are rational, $R\ge15$. Otherwise
$R>\max(F/G,G/F)$.
\end{lemma}
\begin{proof}
If a proper subcategory contains a simple of irrational
dimension, apply Proposition~\ref{prop:shortbase} and
Theorem~\ref{thm:fibmatrix}. Otherwise a nontrivial
proper subcategory would have the ring of $\Rep A_5$
or $\Rep(\mathrm{PSL}_2(7))$ by the lower-rank lists
and the corank-one argument. Restrict the representations
to that subcategory. At most five different characters
can occur since $d,d'$ agree there and the matrix block
has degree two. Thus only $\Rep A_5$ is possible.
All five positions must be used. By restriction of the
unit trace, the two matrix positions must be the two
five-rows, the only equal pair of codegrees left after
removing the dimension row. The exterior action of the
four-dimensional simple consequently has eigenvalues
$4,-1,-1$, impossible by the rank-one argument of
Section~\ref{sec:matrix}.

A rational dimension would be unchanged by conjugation.
A nonunit simple generates, so Perron equality on
its products forces equality of the two rows. In the
same way $|d_X'|=d_X$ would force rational dimension
on every constituent of $XX^*$, hence $X$ would be a
line. Thus $2d_X=a+b_0\sqrt c$ with positive integers
$a,b_0$ of the requisite parity. The only possibility
strictly below two is $\phi$. Then $XX^*=1+Y$ with
$d_Y=\phi$ and $Y$ self-dual. Since $Y$ occurs in
$XX^*$, $YX$ contains $X$ with remaining dimension
one. The unit must occur, so $X=Y$ is Fibonacci,
again impossible.

Use the ordinary image $L$ of the forgotten conjugate
vacuum in the sphericalization. It is self-dual with
unit coefficient one and acts on each representation
by the codegree divided by its conjugate
\cite[equation~(2.4)]{R7}. Thus $R>1$ and is a
totally positive unit. Since $L$ generates, $R$ is
the simple Perron eigenvalue, giving the strict
inequality in the irrational case. In the rational
case $L-1$ vanishes off the dimension pair and hence
\[
                  [L-1:X]=\delta(d_X-d_X')\quad(X\ne1).
\]
This follows by inversion on the pair. All seven
coefficients are positive, giving $R\ge15$.
The projection estimate is Theorem~\ref{li:fourier}.
The matrix label has rational codegree, so the ordinary
contribution is exactly the sum of the indicated squares.
\end{proof}

\subsection{Exclusion of three dual pairs}
\begin{theorem}\label{thm:ncqthree}
There is no such ring with three dual pairs.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:matrix8} all scalar characters
are real and $b=4n^2$. Use $W$ for the self-dual
nonunit and $X_i,X_i^*$ for the three pairs. By
the quaternion calculation of that lemma,
\[
 M_W=a I,\qquad M_{X_i}=a_i I+P_i,\qquad
 P_i^2=-n^2 I,\qquad
              1+a^2+2\sum a_i^2=2n^2 .
\]
The scalars are integers by traces and determinants.
Here $a$ is odd, and $n\ge2$ since at $n=1$
orthogonality of the trace to dimension gives
$d_W=1$. Every scalar row $(1,w,x_i,x_i)$ satisfies
\[
                   1+a w+2\sum a_i x_i=0.
\]
Thus $w\equiv1\bmod2$ and all four scalar codegrees
belong to $2\mathcal O_K$.

\paragraph{A second irrational pair.}
Order it by $F>G$ and put $z=1/F+1/G$.
Write $r(T)=T+T^{-1}-2$ for a totally positive
unit $T>1$ and $h(T)=r(T)/(4+r(T))$. We have
\[
 s+z\ge7/8,\qquad
 h(R)s^2+h(F/G)z^2\le (c,2)/c .
\]
At $c\ge12$ we have $r(F/G)\ge2$ and $r(R)\ge12$,
since $R$ is at least the square of the first unit
above one. The minimum on the left is at least
$(7/8)^2/(3+4/3)>1/6$.

At $c=8$ the first unit is $3+2\sqrt2$. If $F/G$
is at least its square then both $h$'s are at least
$8/9$, impossible. Otherwise $F=l(2+\sqrt2)$ with
$l$ a positive even integer by the valuation at two.
Thus $z=2/l$ and
\[
                (8/9)s^2+z^2/2\le1/4 .
\]
This forces $l=4$ and equality, so $R=(3+2\sqrt2)^2$.
But $N(D)$ would be a square, whereas $N(F)=2l^2$.
Their product must be a square by
\cite[Lemma~2.3]{R7}, since each scalar pair generates
the same quadratic field.

At five, if $F/G\ge\phi^4$ both $h$'s are at least
$5/9$ and the lower bound is $5(7/8)^2/18>1/5$.
Thus $F=l(2+\phi)$ with $l$ even, $z=1/l$.
For $l\ge4$ the term $(5/9)s^2$ already exceeds $1/5$.
At $l=2$ the trace of $F$ is ten. The character
entries belong to $K$ by uniqueness. In the sum of
the two squared row norms the unit contributes two
and a nonzero pair of positions contributes at least
four by AM--GM. A pair is necessary by orthogonality
to the two dimension rows. Since $w\equiv1\bmod2$
and $\Tr(w^2)\le4$, $w=\pm1$. Thus just one $x_i$
is nonzero. Subtracting the two character rows gives
a nonzero vector on that single pair orthogonal to
dimension, a contradiction.

\paragraph{Two rational codegrees.}
Here $4\le F\le G$ are even and $s\ge3/8$.
Since $\delta\ge7s/8$, only $c=5,8,12$ remain.
At eight the least unit at least $15$ is
$(3+2\sqrt2)^2$, giving $s\le3/(4\sqrt2)$.
At five and twelve one obtains $s\le1/2$ from
$\phi^6$ and $(2+\sqrt3)^3$ respectively.
Consequently $F=4$ and $G=4,6,8,10$.
At $F<G$ the two rows are rational. By
\cite[Lemma~2.3]{R7}, $N(D)$ has square class $cFG$,
so the squarefree part of $FG$ divides $c$ by the
$d$-number property. This removes ten and leaves
only twelve as discriminant for $G=6$. Here the
required square class of $N(D)$ is two. But
$s^2 N(D)=2+R+R^{-1}$ has square class one or six
according as the exponent of $2+\sqrt3$ is even or
odd.

A four-row has $w=\pm1$ and one nonzero $x_i=\pm1$,
even at repeated codegree. Indeed average over
conjugates, using the nonzero $w$ and the necessary
pair. Equality in AM--GM gives only real units of
absolute value one in every embedding.
Two four-rows would need different pair positions
and opposite $w$ by orthogonality to dimension
and to each other. Their two equations against the
matrix trace then give, up to signs,
$a_1=(a+1)/2$, $a_2=(a-1)/2$. Thus
$n^2=1+a^2+a_3^2$, impossible modulo four.

Finally at $(F,G)=(4,8)$ the bound on $s$ forces
$n=2$. Thus $a,a_1,a_2,a_3$ are all signs.
The eight-row has $w=\pm1$ and all $x_i=\pm1$.
At the position used by the four-row these two
characters cost $1/4+1/8$ in the basis norm.
The matrix summand costs
$2(a_i^2+n^2)/b=5/8$, leaving nothing for the
dimension row. This proves the theorem.
\end{proof}

\subsection{A single irrational pair of codegrees}

We use the following coordinates also with real complementary
characters. Assume that $F,G$ are integers and let $P$ be the
orthogonal projection onto the dimension plane. As in
\cite[\S11.2]{R7} put
\[
   sa=P e_0,\qquad L-1=kw,\qquad
   W=w\cdot w,\qquad w\text{ primitive},\quad k\ge1 .
\]
Here $w_0=0$ and $w_i>0$ for $i>0$. Since $w$ is in the
dimension plane we have
\begin{align}
 P&=saa^t+ww^t/W,\qquad d=a+xw,\quad d'=a+x'w,
       \label{eq:ncplanes}\\
 xx'&=-1/(sW),\qquad x+x'=k/s,\notag\\
 r&:=R+R^{-1}-2=k^2W/s,\quad
 N(D)=\frac{r+4}{s^2}=\frac{W(x-x')^2}{s} .
       \label{eq:ncr}
\end{align}
Indeed $d\cdot d'=0$ and $R=1+kWx$, $1/R=1+kWx'$.
Also $s\le531/1000$. At discriminants $5,8,12$ use the
least unit at least $15$ as above, and at $c>12$ use
$\delta\ge7s/8$.

\begin{theorem}\label{thm:ncqtwo}
There is no ring as in this section with two dual pairs.
\end{theorem}
\begin{proof}
Here $H_8$ is excluded by its duality. Write $F=G=f$,
and let the complementary scalar characters be
$\lambda,\bar\lambda$ with field $\Q(\sqrt{-m})$,
$m$ squarefree. By the trace determinant,
$N(D)/(cm)$ is a rational square. Consequently $m\mid c$
by the $d$-number property, and $W/(sm)$ is a rational
square by \eqref{eq:ncr}.

On the two pairs use primitive skew matrix coordinates
$r_1,r_2$ with $r_1\ge r_2\ge0$, and write
$l=r_1^2+r_2^2$. Thus the projection of
Lemma~\ref{lem:matrix8} has diagonal $j_i=br_i^2/l$
and $l\mid b$. Use $\rho_i=(r_2,-r_1)_i$ on the pair
representatives and opposite coordinates on their duals.
Use zero for both $j$ and $\rho$ elsewhere. Then
\[
        2\lambda_i=v_i+z\rho_i\sqrt{-m},\qquad
        f=mz^2 l,\qquad v_i^2+mz^2\rho_i^2\equiv0\bmod4 .
\]
Indeed the imaginary part is orthogonal to the matrix skew
direction, the coefficient $z$ is integral by primitivity,
and real and imaginary parts have the same norm.
Take $z>0$ by conjugation. If $z$ is odd then $m\equiv3\bmod4$.
Thus $f\ge6$. At three the row is supported on the unit
and one pair with real part $\pm1/2$, forcing a line.
At four there is one pair with values $\pm i$ and a
single nonunit sign, giving the same contradiction.
Five is impossible by the congruence.

\paragraph{Matrix codegree four.}
If $l=2$ the imaginary projection uses $1/4$ at each
member of both pairs. With $T_i=\tr M_iM_i^*$ one has
$2T_i\ge t_i^2+j_i$ and $T_i\equiv t_i+j_i\bmod2$
as in Lemma~\ref{lem:three}. Thus $j_i=2$, $T_i<3$
force $t_i=0$ at the pairs. The three nonunit
self-duals would have traces of squared sum four,
giving a line. Hence $l=1$.

Write $X$ for the matrix pair representative and $Y$
for the other one. The proof of Lemma~\ref{lem:ncqfour}
applies through the determination of the matrix entries,
treating $Y,Y^*$ as two equal symmetric matrices.
Indeed the two nonzero $c_i$ there have opposite signs,
so neither can be on this pair. The lone $-2$ entry
of the $a_i$ cannot be there either. Thus $M_Y=0$.
Every scalar row takes the values
\[
              w,\quad w+\epsilon,\quad 2w+\epsilon
\]
on $X$, the two $A_i$, and $C$, respectively, by orthogonality
to the matrix rows. In particular $w=\lambda_X\in\Z$,
and, putting $j=2w+\epsilon$ and $h=2\Re\lambda_Y$,
\[
               f=4(j^2+1)+h^2,\qquad h\ne0 .
\]
Use $\|\Re\lambda\|^2=f/2$. The nonvanishing follows
by taking the dot product with $w$ of \eqref{eq:ncplanes}
whose coordinates are proportional to $1,1,2$ at
$X,A_i,C$.

The image of the based order in its scalar factors
has a quotient $\F_4$ sending $X$ to a root of
$T^2+T+1$. To see this directly, project the full
order onto the matrix factor modulo the image there
of classes vanishing on every scalar row. The latter
lattice is trace dual to the projected matrix order
for the weight $1/4$. Equivalently, on the scalar side
the Gram matrix in the coordinates of $X,A_1,Y,Y^*$
is $\operatorname{diag}(1/4,1/4,1,1)$ by the same
matrix calculation as in Lemma~\ref{lem:ncqfour}.
Thus the common quotient has additive generators
$1,X$ of order four, and $X^2-\epsilon X+1=0$
there by Cayley--Hamilton. Reduction gives the
asserted field. By lying over, some scalar field must
supply this residue of $X$. Its value in the imaginary
field is integral rational. Hence $c\equiv5\bmod8$.

Now $f\ge9$ gives $s\ge5/18$, so $c<17$.
Then $m$ is $1,5$ or $13$ and $z$ is even, hence
$f\ge12$. This forces $c=5$ by $s\ge1/3$.
Consequently $f=4g$ with $g$ a square or five times
a square, and $g=j^2+1+(h/2)^2$ with $j$ odd. The
values $g<16$ give none. Otherwise $s\ge15/32>7/15$,
so $R<\phi^8$ by $\delta\le1/\sqrt5$. Then
$R=\phi^6$ and $N(D)=80g^2/(g-1)^2$, not integral.

\paragraph{Larger matrix codegrees.}
By $s\le531/1000$ we now have $5\le b\le14$ and
$6\le f\le29$. For each nonunit, the diagonal entry
of \eqref{eq:ncplanes} gives the positive integral square
\[
 \left(bf w_i\sqrt{sm/W}\right)^2
 =m\left[\left((b-T_i)f-\tfrac b2(v_i^2+mz^2\rho_i^2)\right)
        (bf-2f-2b)-(b v_i+f t_i)^2\right].
\]
Here $sa_i=-v_i/f-t_i/b$. The square root is rational,
so is integral. For each $v_i,t_i$ of squares at most
$2f-4,2b-4$ use $0\le T_i<b$ and the two conditions
on $T_i$ used at four. Assemble the three single and
two double positions by imposing, over the seven nonunits,
\[
 \sum(v_i^2,t_i^2,T_i,v_it_i)=(2f-4,2b-4,4b-2,-4),
 \qquad v\cdot w=t\cdot w=0 .
\]
Divide the seven positive roots by their gcd to recover
$w$. Finally use $m\mid c$ and
$c s^2 W\le(c,2)(W+4s)$ by \eqref{eq:ncr}. This small
square test (\rankfile{checks/ncimag.py}{\texttt{ncimag.py}}) leaves
\[
                 (b,f,W,c)=(5,20,50,8),\quad(6,8,60,5\text{ or }8).
\]
In the first case $r=100k^2$, so $r(r+4)$ of square
class $c$ requires $25k^2+1$ twice a square,
impossible modulo five. In the second $r=144k^2$,
so $36k^2+1$ is two or five times a square,
impossible modulo three.
\end{proof}
\subsection{One dual pair at matrix codegree four}
\label{sec:ncqf}

The local decomposition at two has a useful feature
here. The two residual characters with values in
$\F_4$ share the matrix row. Their two reciprocal
masses can be compared separately.

\begin{theorem}\label{thm:ncqs4}
In the simple case of Lemma~\ref{lem:ncqsimple},
suppose there is one dual pair, the two complementary
scalar codegrees are rational and the matrix codegree
is four. Then both complementary codegrees are nine
and there is just one possible ring. We denote it by
$\mathcal Q_{17,\mathrm N}$. Its dimension is
$2340+648\sqrt{13}$.
\end{theorem}

Suppose $b=4$, and write $f\le g$ for the complementary
codegrees. Use the matrix calculation of
Lemma~\ref{lem:ncqfour}, which is independent of the
scalar fields. In particular $t_X=\epsilon=\pm1$
on the pair and $t_{A_i}=-\epsilon$. Besides the unit
each scalar row takes the following values:
\[
\begin{array}{c|ccccc}
  &X,X^*&A_1,A_2&C&U&V\\\hline
  & (j-\epsilon)/2 &(j+\epsilon)/2 &j&u&v .
\end{array}
\]
In the dimension row put $j=z$, so that $z\ge5$.
For triples $a=(j,u,v)$ write
$(a,a)=2j^2+u^2+v^2$. The full row pairing is
$2+(a,a')$ for triples $a,a'$. In particular
$f,g\ge5$. For a rational four-row one would
have $j=\pm1,u=v=0$, impossible by orthogonality
to dimension. A nonrational row and its conjugate
have equal codegree and $s=1/2-2/f>0$.

Use $h=1$ for two rational characters, and otherwise
the discriminant of their common quadratic field.
In the latter case $h\mid 2f$ and $h\le f$ by the
squared length of the row difference, which is
orthogonal to dimension and has at least two
nonzero positions. In all cases
\begin{equation}\label{eq:nc4disc}
   \operatorname{sf}(fgh)\mid c,\qquad
       c\equiv5\bmod8\ \text{or}\ h\equiv5\bmod8 .
\end{equation}
Use the determinant and the $d$-number property for
the first condition. For the second, use the common
quotient of the scalar and matrix orders modulo two
as in Theorem~\ref{thm:ncqtwo}. One scalar character
must supply a residue of $X$ generating $\F_4$.

\begin{lemma}\label{lem:nc4pu}
If $h=1$, there is a positive conjugate.
\end{lemma}
\begin{proof}
In the ordinary decomposition matrix at two,
the residues of the dimension pair give the two
columns
\[
                 e_P+e_B,\qquad e_{P'}+e_B
\]
with $B$ the matrix label. Indeed the scalar rows
outside the dimension pair are rational. The two
residues furnished by $K$ occur once each in the
matrix representation. In the explicit model of
Lemma~\ref{lem:ncqfour}, $M_X$ reduces to a matrix
with polynomial $T^2+T+1$, the two $M_{A_i}$ reduce
to $M_X+I$, and $M_C$ reduces to the identity.

Suppose no conjugate is positive. The category does
not admit a spherical structure. Otherwise the
spherical character generates $K$ and so is in the
Perron orbit. The forgotten translate of the vacuum
therefore generates the sphericalization. Indeed its
image generates downstairs by simplicity, and either
both lifts occur or the generated subcategory gives
a spherical section as in \cite[Corollary~12.3]{R7}.
In particular on every signed scalar label of
codegree $J$ we have $J/J'<R$.

By Theorem~\ref{li:transfer}, the two signed
decomposition columns have the same Gram matrix as
the two displayed above. The common entry one
must occur on a matrix row, of codegree $b'$ say.
It cannot be of odd codegree by the same theorem.
The other two entries belong to scalar rows, with
codegrees $J,J'$, and
\[
              1/J_i+1/b'=1/D_i+1/4
                       \qquad(i=0,1).
\]
Indeed the right sides are irrational conjugates.
In particular $1/J'-1/J=\delta$ and $J/J'<R$ gives
$1/J>1/D$. Thus $b'\ge6$.

Transport to maximize $E$. With $\alpha=E/D$ we
have $0<\alpha<1$, $\alpha'>1$ and $\Tr\alpha>2$.
As $1/E'\ge1/E$ this gives
$\Tr(1/E)<\Tr(\alpha/E)=s$. Consequently the
$J$-pair is supplementary. Put $r_J=J/J'+J'/J-2$.
Then
\[
  \frac16\le 2(1/4-1/b')
     <\Tr(1/J)-\delta
     =\delta\big(\sqrt{1+4/r_J}-1\big).
\]
At $c\ge13$ we have $r_J\ge3$, contradicting
$\delta\le1/\sqrt c$. At $c=5$ the same contradiction
holds if $r_J\ge5$. Otherwise $J=a(2+\phi)$ for an
integer $a\ge1$. Every totally positive algebraic
integer $\beta\in K$ has $\Tr(\beta/J)\ge1/a$.
For a nonunit use AM--GM, and for a unit use
$\beta=\phi^{2l}$ and minimize at $l=0,1$.
Thus the $J$-pair in the signed unit coefficient of
the forgotten Perron label costs at least its full
reciprocal mass, and so does the rational matrix
label by \cite[Lemma~2.1]{R7}. The dimension orbit
costs $s>\Tr(1/E)$, a contradiction.
\end{proof}

\paragraph{Bounding the two codegrees.}
For $h=1$ use the positive conjugate and let $\nu$
be the second indicator class. Its matrix scalar is
$1-\epsilon$. Indeed the coefficient of $A_i$ in
$XX^*-X^*X$ is a sign, hence $\nu_2(A_i)=1$ by
\cite[Lemma~3.6]{R7}. Centrality forces the sign
at $C$ to be the same. Use Proposition~\ref{li:rotation}
at two with the column $e_P+e_B$. Inverse Frobenius
interchanges the two places, so
\begin{equation}\label{eq:nc4nu}
        \frac{d(\nu)}D=\frac1{D'}+\frac{\epsilon}4,
   \qquad d(\nu)+1=(s+\epsilon/4)D .
\end{equation}
If $g\ge200$, then $s\ge.295$, $D\ge sg^2/2$
since $g\mid D$, and $|d(\nu)|\le\sqrt{6D}$.
These contradict \eqref{eq:nc4nu}.

For $h>1$ we have $g=f\le60$. Indeed if $f>60$
then $s>7/15$, leaving only $c=5,8$ by
Lemma~\ref{lem:ncqsimple}. At eight the required
odd $h\equiv5\bmod8$ is impossible by
\eqref{eq:nc4disc}. At five $R<\phi^8$,
so $R=\phi^6$. Integrality of
$N(D)=80f^2/(f-4)^2$ gives $(f-4)^2\mid1280$.

\paragraph{The finite calculation.}
We give the details to specify even the normalization
of the primitive direction. In the triples for the
two complementary characters use $a,b_0$ themselves
when $h=1$, and $(a\pm b_0\sqrt h)/2$ otherwise.
In the first case use the two shells
$(a,a)=f-2,(b_0,b_0)=g-2$, odd first positions and
$(a,b_0)=-2$. In the second case take
\[
 (a,a)=2f-8,\quad (b_0,b_0)=2f/h,\quad
 (a,b_0)=0,
\]
requiring the five indicated character values to be
algebraic integers. If the residue of $X$ has to
come from this quadratic pair, the first coordinate
of $b_0$ is twice an odd integer.

Take the common perpendicular $w$ to $a,b_0$
for the triple pairing. It must be strictly positive.
Scale so that $w_z/2,w_u,w_v$ are relatively prime
integers. In the notation of \eqref{eq:ncplanes},
$W=(w,w)$ and the dimension triple is $a_*+xw$ with
\[
            s a_*=-a/f-b_0/g\quad(h=1),\qquad
            s a_*=-a/f\quad(h>1).
\]
Impose \eqref{eq:nc4disc} and
$c s^2W\le(c,2)(W+4s)$. For $h>1$ this leaves
\[
             (f,c,h,W)=(40,5,5,16),\ (40,5,5,144),\
                            (60,5,5,21).
\]
In each case $k^2W/s\le4/(cs^2-1)$, so use
\eqref{eq:ncr} to test the trace and norm of $z$.
The only integral pair is $4,-1$, contrary to $z\ge5$.

For $h=1$ take all eight choices of $\epsilon$ and
the two signs at $U,V$. The left side of the second
identity of \eqref{eq:nc4nu} is
\[
       2+\epsilon+2z\pm u\pm v .
\]
On the right substitute $D=2/s+kWx/s$ and compare
both coefficients in $1,x$. In every surviving
case $s+\epsilon/4\ne0$, so $k$ is fixed. Impose
integrality of $r=k^2W/s$, its discriminant condition
$r(r+4)\in c\Z^2$ and integral trace and norm at $z$.
The calculation in \rankfile{checks/ncfour.py}{\texttt{ncfour.py}} gives
\[
\begin{array}{cc|rrrr}
 f&g&c&r&\Tr z&N(z)\\\hline
 5&45&13&1296&20&-17\\
 9&9 &13&1296&20&-17\\
 9&9 &13&1296&36&-1
\end{array}
\]
Here $D=2340+648\sqrt{13}$, $N(D)=16848$.
The first two rows violate $z\mid D$ by \cite{BSP}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ncqs4}]
In the last row, up to interchanging the two characters
and ordering $U,V$ with $d_U>d_V$, the calculation gives
\[
 \epsilon=-1,\quad \nu_2(U)=\nu_2(V)=1,\quad k=1,\quad
 a=(-1,1,2),\quad b_0=(1,-2,1),\quad w=(10,12,4).
\]
Thus $a_*=(0,2/5,-6/5)$ and $z=18+5\sqrt{13}$.
In order of increasing dimension the table is as follows,
with $r_0=\sqrt{13}$.
\begin{equation}\label{eq:q17chars}
\setlength{\arraycolsep}{3pt}
\begin{array}{c|rrrrrrrr}
 &\one& V&A_1&A_2&X&X^*&C&U\\\hline
 2d&2&12+4r_0&17+5r_0&17+5r_0&19+5r_0&19+5r_0&2z&44+12r_0\\
 \chi_a&1&2&-1&-1&0&0&-1&1\\
 \chi_{b_0}&1&1&0&0&1&1&1&-2
\end{array}
\end{equation}
The fourth scalar character is $d'$. In the model of
Lemma~\ref{lem:ncqfour} the unit has matrix $I$,
$U,V$ have matrix zero and
\[
 M_{A_1},M_{A_2}=\begin{pmatrix}1&\pm1\\\pm1&0\end{pmatrix},
 \quad M_X=M_{X^*}^t=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},
 \quad M_C=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
The choice of signs amounts to naming $A_1,A_2$.
In particular for any three basis elements $i,j,l$,
inversion gives
\[
 [ij:l]=\Tr_{K/\Q}\left(\frac{d_i d_j d_l}{D}\right)
       +\frac{\chi_a(ijl^*)+\chi_{b_0}(ijl^*)}{9}
       +\frac{\tr(M_iM_jM_l^t)}{4}.
\]
This determines every product. The function
\rankfile{checks/ncfour.py\#L124}{\texttt{quadratic17}}
checks nonnegativity, integrality and maximum $17$.
\end{proof}

\paragraph{Multiplicity of the matrix label in induction.}
Write $B$ for the matrix label and $A,A'$ for the
two nine-labels in the positive center. Then
$4S_{B,Y}$ and $9S_{A,Y},9S_{A',Y}$ are integers.
Indeed they are the scalar actions of the forgotten
class of $Y$, rational by the table and integral
over $\Z$. Thus $S_{B,A}=S_{B,A'}=0$ by coprimality
and unitarity. The matrix label occurs \emph{twice}
in induction of the unit. The $B$ coordinate of
$S I(\one)=I(\one)$ therefore reads
\[
                 \tfrac14+\tfrac14+2S_{B,B}=2 .
\]
This gives $S_{B,B}=3/4$. It agrees with the common
center constructed below, where this label is called $A$.
Theorem~\ref{thm:q17} supplies the realization of
\eqref{eq:q17chars} independently of the upper bound.
\subsection{The square and integrality tests for real rows}
\label{sec:ncstatic}
Suppose there is one dual pair and the complementary
characters $\lambda,\mu$ are rational of codegrees
$f\le g$. Here are two tests used below. Both work
before spherical descent. They extend the diagonal
calculation of \cite[\S11.4]{R7} by retaining an
extra row and using all the mixed products.

Put $A=bfgs$, $p_i=\lambda_i,q_i=\mu_i$,
$G_{ij}=\tr(M_iM_j^*)$, $T_i=G_{ii}$ and
$\epsilon_i=[i\ne i^*]$. By the trace determinant,
$\operatorname{sf}(fg)\mid c$ and $W/(sfg)$ is
a rational square. For $i>0$ put
$y_i=bw_i\sqrt{sfg/W}$. By \eqref{eq:ncplanes}
\begin{align}
 Aa_i&=-fg t_i-b(gp_i+fq_i),\notag\\
 y_i^2&=(b-T_i)A-b((b-2)g-b)p_i^2-b((b-2)f-b)q_i^2
                  \notag\\[-2pt]
   &\qquad -fg t_i^2-2b(gp_i+fq_i)t_i-2b^2p_iq_i .
                  \label{eq:twosquare}
\end{align}
Thus $y_i$ is a positive integer. For prescribed
$p_i,q_i$ test
\[
 0\le T_i<b,\qquad 2T_i\ge t_i^2+b\epsilon_i,\qquad
 T_i\equiv t_i+b\epsilon_i\bmod2
\]
by \cite[Lemma~2.3]{R7}. Assemble by orthogonality
of the four rows $\lambda,\mu,t,y$ of squared
lengths $f,g,2b,bA$, taking $y_0=0$ and
$\sum T_i=4b$. Recover $w$ by dividing out the gcd.
Use the integral entries of
\[
 G=b(I-saa^t-ww^t/W-\lambda\lambda^t/f-\mu\mu^t/g).
\]

The alternating tensor $h_{ijk}=\tau([X_i,X_j]X_k)$
has squared length $2b$ on increasing triples and is
a volume form on the traceless matrix directions,
by the calculation in \cite[proof of Lemma~11.2]{R7}. The
orthogonal projection onto these directions is
$(2G-tt^t)/(2b)$. Hence
\[
 h_{ijk}^2=\det(2G-tt^t)_{\{i,j,k\}}/(4b^2)
\]
for distinct indices, by taking the squared minor.
In particular each of these values must be an integer
square. For the integrality test take either sign
independently. Indeed changing the sign affects
the following expression only by an integer:
\begin{align}
 \tau(X_iX_jX_l)
  &=s a_i a_j a_l+\frac{\sum_{\rm cyc}a_iw_jw_l}{W}
           +\frac{k w_iw_jw_l}{sW}
           +\frac{p_i p_j p_l}f+\frac{q_i q_j q_l}g\notag\\
  &\qquad+\frac{\sum_{\rm cyc}t_iG_{j,l^*}-t_it_jt_l}{2b}
           +\frac{h_{ijl}}2 .\label{eq:ncaff}
\end{align}
Use the polarized Cayley--Hamilton identity on
matrices, and the first three moments of $x$ with
weights $1/D,1/D'$ from \eqref{eq:ncr}.
The dimension traces and norms are also affine in
$k$. Intersect all the resulting congruences in
this one variable.

\paragraph{An indicator congruence.}
In a positive conjugate, suppose that $b$ is an odd
prime not dividing $fg$. Put
$u=\lambda(\nu)-1$, $v=\mu(\nu)-1$ for the second
indicator sum. Then
\begin{equation}\label{eq:ncprimenu}
             b\mid 5fg-gu^2-fv^2 .
\end{equation}
Indeed $z=\nu-\one$ has squared norm five and
vanishes on the matrix block by Proposition~\ref{li:rotation}.
By \eqref{eq:ncplanes}, since $z_0=0$,
\[
 \frac{sfg}{W}(z\cdot w)^2
     =s(5fg-gu^2-fv^2)-\frac{(gu+fv)^2}{fg}.
\]
The left side is a rational square and $s$ has
valuation $-1$ at $b$, proving the congruence.

\subsection{A scalar three at a split prime}
\begin{licor}[The two columns at three,
{\cite[Corollary~6.14, its proof and Remark~6.16]{LI}}]
\label{li:threecols}
In Theorem~\ref{li:three} work in the center of the sphericalization.
For each order let $A$ be its induction label of quotient codegree
three and $b=3S_3 e_A$. Its support is one whole geometric block
at three, of constant defect one. At the two dimension labels
of the corresponding order $b$ has entries one.
At ramification $b_A=1$.

Suppose three splits. Then $b_A=2$ and exactly one further
nonzero entry at twist one occurs, equal to $-1$ at a rational
scalar character of codegree $h$. The two remaining nonzero
entries have primitive cubic twists. For $F_0=D$ or $E$ in the
ordinary or signed order respectively,
\[
 \Tr_{K/\Q}(1/F_0)=1/h,\qquad h\equiv3\bmod9,\qquad h\ge12 .
\]
Apart from the dimension pair, three and $h$, every codegree
of that order is a unit at three. The ratio $h_-/h_+$ of the
signed to the ordinary value is a positive integer congruent
to one modulo three. If either value is odd they coincide.
Equality gives a pseudo-unitary conjugate.

For a spherical category after positive conjugation the
single-column statements apply in its own center with
$b=3S e_A=3S_3 e_A$ and $F_0=D$. At each place over three
one has $D/f_V\equiv b_{A_V}$ on induction labels.
\end{licor}

\begin{lemma}\label{lem:threefold}
In the simple case of Lemma~\ref{lem:ncqsimple}, a scalar
codegree three in either order implies ramification at three.
\end{lemma}
\begin{proof}
By Theorem~\ref{li:three} there is a unique rational
three-row in each order and three cannot be inert.
If it splits, Corollary~\ref{li:threecols} gives a rational
row of codegree $h\ge12$ with $s=1/h$ in the ordinary order.
This accounts for all four scalar positions. Hence
\[
                1/h+1/b=1/3
\]
by the reciprocal mass, forcing $b=4$.
All scalar rows are real. By the proof of
Lemma~\ref{lem:nccfour} up to \eqref{eq:nccx},
which uses only this reality and absence of nonunit
lines, there is just one dual pair $X,X^*$, with
$t_X=\pm1$. The rational three-row has nonunit
entries $1,-1$ at self-duals $i,j$ with $d_j=d_i+1$
by Perron orthogonality. Thus $t_j=t_i+2$.
Since $\sum t_Y^2=8$ and $t_{\one}=2$, the only
remaining nonzero traces are $t_i=-1,t_j=1$.
Orthogonality now gives $3+2t_X d_X=0$, impossible
since $d_X$ is integral over $\Z$.
\end{proof}%

\subsection{The remaining planes of rational codegree}

\begin{theorem}\label{thm:ncplanes}
In the simple case of Lemma~\ref{lem:ncqsimple},
if $b\ge5$ and the other two scalar codegrees are rational,
the ring is $\mathcal J'_8$ of Theorem~\ref{thm:hideeq}.
\end{theorem}

By Lemma~\ref{lem:general2} and
Theorems~\ref{thm:ncqthree}, \ref{thm:ncqtwo},
\ref{thm:ncqs4} and~\ref{thm:threeexact} we need
only consider one dual pair, $b\ge5$ and $4\le f\le g$.
Here $f,g$ denote codegrees. The corresponding
characters need not be rational.
The last citation is forward. Its proof for a
noncommutative ring uses Lemma~\ref{lem:threefold}
and is independent of the present subsection.

\paragraph{Comparison estimates.}
Write $n=\sqrt{N(D)}$, so $D\ge s n^2/2$ and
$\delta^2=s^2-4/n^2$. Without a positive conjugate,
maximize $E$ by transport and put $t=\Tr_K(1/E)$,
$\alpha=E/D$ and $\delta_E=1/E'-1/E$. We have
\begin{align}
 t &< s/\alpha'+1/n,\qquad \delta_E\ge t-2/n,\notag\\
 H&=\delta_E^2+\sum_J(1/J-1/J')^2,\qquad
       cH\le(c,4),\qquad c(2\delta^2+H)\le4,
               \label{eq:planemass}\\
 0<s-t &\le\sum_J\big(z_J-2/\sqrt{N(J)}\big),\qquad
                     H\ge(s-t)^2/2 ,\notag
\end{align}
where $J$ ranges over supplementary signed pairs of
irrational codegrees and $z_J=\Tr(1/J)$. Indeed
$E\ge\sqrt{N(E)}\ge n$, and $t/s<2/\alpha'<1$.
Use Theorem~\ref{li:fourier}, retaining only the
ordinary dimension pair and the moving signed pairs
including the signed dimension pair. For the deficit
use the signed unit coefficient of the forgotten
Perron label as in \cite[Lemma~2.1 and \S12.2]{R7}.
The dimension pair contributes $s$, every static
orbit contributes at least its reciprocal mass by
AM--GM, and each $J$-pair at least $2/\sqrt{N(J)}$,
grouping conjugates at repeated codegrees. There
are at most two such pairs. If the signed order
is commutative, its sole nonreal pair
uses two slots and has rational codegree. Each summand
of the deficit is at most $|1/J-1/J'|$. The smallest
possible $\alpha'$ at $c=5,8,12$ is respectively
$\phi^2,2+\sqrt2,2+\sqrt3$, by $0<\alpha<1$.
If that value is exceeded, then $\alpha'>2\sqrt c$
since $\alpha'-\alpha$ is a multiple of $\sqrt c$.

If the signed order is noncommutative, there is exactly
one supplementary pair. Write $b'$ for the signed matrix
codegree, $B=1-2/b'$ and $z=z_J=B-t$. In particular
\begin{equation}\label{eq:planeb}
 2/\sqrt{N(J)}\le B-s,\qquad H\ge\delta_E^2+z^2-(B-s)^2.
\end{equation}
Use $J/J'=u^j$, where $u$ generates the totally positive
units, $j>0$. As in \cite[\S12]{R7} put
$\rho_j=(u^j+u^{-j}-2)/(u^j+u^{-j}+2)$, so
$H=\delta_E^2+\rho_j z^2$. At $5,8,12$ we have $j\ge2$.
Indeed at $j=1$ every totally positive integral evaluation
$\beta$ in the signed unit coefficient contributes
$\Tr(\beta/J)\ge z$. For units minimize at $1,u$,
and for nonunits use $2\sqrt2\ge\sqrt{2+u+u^{-1}}$.
This is impossible since $s>t$.

\begin{lemma}\label{lem:planesigned}
If $b<8$ or some $t_i$ is odd the signed order is
noncommutative. In the latter case, if either $f$ or
$g$ is odd there is a positive conjugate. At odd $b$
one has $b'=b$. At $b=6$ with both complementary
characters rational one has $b'\ge6$.
\end{lemma}
\begin{proof}
If the signed order is commutative the ordinary alternating
tensor is even, hence $2b\ge16$ since there are at least
four triples as in Section~\ref{sec:nccubic}. Moreover,
the matrix representation must reduce at two to a
repeated character. A simple two-dimensional reduction
is impossible, and two distinct constituents would give
a nondiagonal entry in the common Gram matrix of the
decomposition columns. Thus every $t_i$ is even.

Use Theorem~\ref{li:transfer} for the matching of
odd codegrees. The norm of $D$ is even by
Theorem~\ref{thm:ncqodd}, whose proof below
does not use this theorem. Hence so is $N(E)$ since
$D\mid E$. An odd scalar codegree therefore matches
outside the signed dimension pair, giving a positive
conjugate by Proposition~\ref{li:descent} when the signed
order is noncommutative.

Suppose $b=6$. Some $t_i$ is odd. Otherwise on the
dual pair $t_X=0,T_X=4$ by the diagonal constraints.
Use the matrix coordinates at six in
Section~\ref{sec:ncquartic}, with $l=2$ and without
changing signs. On the five other nonunits $a_i$ is
even and
\[
   T_i=t_i^2/2+a_i^2/4+3c_i^2/2,\qquad \sum c_i^2=4.
\]
Thus $c_i$ is even, making the $c$-row supported at
one position, contrary to orthogonality to dimension.

Now $b'$ is even by dyadic matching. At $b'=4$
a simple two-dimensional residue is impossible by
the equality of reciprocal masses. Hence the ordinary
and signed matrix reductions have the same two distinct
constituents by the off-diagonal entry of the common
Gram matrix. In particular some signed matrix trace
is odd. In the signed order $T_X<4$ by the nonzero
dimension character, so $T_X=3,t_X=\pm1$ there by
the argument of Lemma~\ref{lem:nccfour} excluding
$T_X=2$. The matrix of $X$ has polynomial $x^2+x+1$
in residue. Each of the two constituents must occur
also on an ordinary scalar row by local integrality
of the trace of a lifted primitive idempotent. If the
two complementary characters are rational these two
rows must be the dimension pair. The column at the
larger dimension has ordinary mass $1/D+1/6<1/4$
and signed mass at least $1/4$, impossible.
\end{proof}

In a positive conjugate write $y=d(\nu)/D$ and
$Q=\Tr y$. The estimates needed below are
\begin{align}
 Q&\ge 2s-1,\qquad |y|\le\sqrt{6/D},\qquad c\delta^2\le1,
                                      \notag\\
  4\delta+Q-2y&\le 3/\sqrt5\quad(c=5),\qquad
  2\delta+|Q-2y|\le 2/\sqrt c\quad(4\mid c).
                                     \label{eq:planepu}
\end{align}
Apply Theorem~\ref{li:fourier} and Proposition~\ref{li:constant}
to the positive category. A rational four-row has
$|\lambda(\nu)|\le2$, by evenness of the evaluation
and the two entries $\lambda(\nu)/4$ in the unit
rotation column and its translate. For evenness reduce
$\lambda(\nu)^2$ modulo two, using the six self-duals.
At odd $b$ the scalar action on the matrix summand
is one by Proposition~\ref{li:rotation}.

\begin{lemma}\label{lem:planeranges}
It suffices to take
\[
             5\le b\le111,\qquad 4\le f\le29,\qquad f\le g<10000 .
\]
Moreover if $b\ge41$ and $f=g=4$ then $4\mid b$.
\end{lemma}
\begin{proof}
The bound $s\le.531$ gives $f\le29$. If $b\ge112$
it gives $f=g=4$. Since $s^2 N(D)=r+4$ is integral,
$n$ is at least the reduced denominator of $s$, here
at least $b/4$. Hence $\delta^2\ge s^2-64/b^2>1/5$.
Only $c=8$ is possible, without a positive conjugate.
But \eqref{eq:planemass} gives
\[
 \tfrac12\ge 2\delta^2+H\ge
   2(s^2-64/b^2)+(.707s-4/b)^2/2>\tfrac12 .
\]
For the additional divisibility note that the two
four-rows are rational since no real quadratic
discriminant is at most four. Their supports are
distinct. Otherwise their half-sum has support of
size two, giving a line by orthogonality to dimension.
Thus they have different residues. For $b\ge41$ we
have $c\le12$ since $s\ge37/82$. Two does not split.
At least one of the two residues therefore has no
dimension row. Its reciprocal mass $1/4+l/b$ must
be integral at two, with $0\le l\le2$, giving $4\mid b$.

Suppose $g\ge10000$. Then $b\le9$ and $f\le14$.
If $a=1-2/b-1/f$ has denominator $m$, then
$n\ge g/m$, since $ma-ms=m/g$. Here $m\le70$
by the bound on $s$, so $1/n\le.007$ and
$\delta>s-.0006$. We have $s>.349$, leaving only
$c=5,8,12$.

\paragraph{Positive conjugate.}
Here $g\mid D$ gives $n\ge g$. Except at $(b,f)=(5,4)$
we have $s>.399$. The only possible discriminant is
five by \eqref{eq:planepu}. But
$4\delta+Q-2y\ge6s-1-8/D-2\sqrt{6/D}>3/\sqrt5$.
At $(5,4)$ use
\[
           Q\ge 1-2/5-2/4-\sqrt{6/g}
\]
by the unit coefficient and Cauchy--Schwarz on the
$g$-row. Already at $g\ge1620$ this gives $Q>.039$,
contradicting \eqref{eq:planepu} at five or eight.

\paragraph{Large reciprocal trace.}
In the absence of a positive conjugate, $s\ge.457$
leaves only $c=8$, with $t\le.293s+.007$. For
$b\le7$ the signed order is noncommutative and
$H\ge(s-t)^2$, giving
\[
        \tfrac12\ge 2(s-.0006)^2+(.707s-.007)^2>\tfrac12.
\]
For $b\ge8$ use $s\ge.4999$ and divide the second
square by two, still impossible.

\paragraph{The three smaller ranges.}
We are left with $(b,f)=(5,4),(5,6),(6,4)$,
since at $(5,5)$ Lemma~\ref{lem:planesigned} applies.
In all three cases the signed order is noncommutative.
The bounds below will also be used after the finite
calculation. Put $e=1/n$ and use the following
intervals, with $s<a$.
\[
\begin{array}{c|c|c|c|c}
 (b,f)&a&s>& e\le &B\ge\\\hline
 (5,4)&7/20&.349&.002&3/5\\
 (5,6)&13/30&.433&.003&3/5\\
 (6,4)&5/12&.416&.002&2/3
\end{array}
\]
At $c=12$ the last two violate $12\delta^2\le2$.
In the first $t<.096$ gives $H\ge .504^2-.251^2$
by \eqref{eq:planeb}, contradicting
$2\delta^2+H\le1/3$. At $c=8$ the last two have
$t<.131$ and $H\ge(8/9)z^2\ge(8/9)(.469)^2$,
contrary to $2\delta^2+H\le1/2$.

At $c=5$ use $H\le1/5$. In the last row $t<.162$.
By \eqref{eq:planeb},
\[
 H\ge \max(0,t-.004)^2+(B-t)^2-(B-s)^2
 \ \ge\ .158^2+(2/3-.162)^2-(2/3-.416)^2>1/5 .
\]
In the first two rows $t<.136,.169$ respectively.
In the first, $z>.464$ and
$2z/\sqrt{2+u^j+u^{-j}}\le .251$ give $j\ge3$.
For $j\ge4$ the minimum of
$\max(0,t-.004)^2+(45/49)(.6-t)^2$ on this
interval exceeds $1/5$. For $j=3$ we need
$.464<z\le.5$ and $z=2/l$ for an integer $l$
by the scale formula of \cite[\S12]{R7}.
Thus $z=.5$, exhausting $H$ since $\rho_3=4/5$,
but $\delta_E\ge.096$.

In the middle row $z>.431$ and $B-s<.167$
give $j\ge4$. If $\alpha'>2\sqrt5$, then
$t<.101$ and $(45/49)z^2>1/5$. Otherwise
$\alpha'=\phi^2$, so $E=D/\phi^2$ and
\[
       .1653<t<.1657,\qquad \delta_E>.165,\qquad
              H>.165^2+(45/49)(.4343)^2>1/5 .
\]
Here we used $D\ge s/(2e^2)$.

\paragraph{One second rotation.}
The only case left is the first row at $c=8$.
Here $t<.105$, $z>.495$. At $j=2$ we have $z=6/l$
with $l$ integral and
$z^2\le(9/8)(1/2-2\delta^2)<.538^2$.
Thus $z=.5$, $t=.1$, incompatible with
$\alpha'=2+\sqrt2$ or $\alpha'>2\sqrt8$.

At $j\ge3$ use the signed class $Z$ of the
positive-indicator lifts of self-duals, with
$\|Z\|^2=6$. For $F=E,J$ put $p_F=1/F$ and
$y_F=\chi_F(Z)/F$, choosing the larger codegree.
Write $P=p_E+p_J$. We have
\[
 \sum_F (p_F+p_{F'})=\sum_F(y_F+y_{F'})=B .
\]
Indeed the signed matrix scalar on $Z$ is one.
Apply Proposition~\ref{li:rotation} in the sphericalization
to the decomposition column consisting of the two
matched matrix labels of codegree $2b$, one ordinary
and one signed. The ordinary second indicator sum is
zero and the signed one is $2Z$. Now
Theorem~\ref{li:fourier} with coefficient two on $S$
gives, on the four signed scalar rows,
\[
   \sum_F |p_{F'}-p_F+y_{F'}-y_F|^2\le 4/c-2\delta^2 .
\]
These are the signed scalar terms of the projection,
keeping only the ordinary dimension pair on the other
side. Consequently
\[
  2B\le 2P+2\sqrt{6P}+\sqrt{2(4/c-2\delta^2)} .
\]
But $P\le.002+.6/(1+u^3)<.0051$ and $\delta>.3489$.
The right side is less than $1.08$ whereas $2B=1.2$.
This proves the lemma.
\end{proof}

\paragraph{A finite test on three rows.}
For rational characters use \eqref{eq:twosquare} and
\eqref{eq:ncaff}. For real conjugate characters of
discriminant $h>1$ put $f=g$, $2\lambda=p+q\sqrt h$,
$2\mu=p-q\sqrt h$ and $A=bf-2b-2f$ for this calculation.
Then $h\mid 2f$, $h\le f$, $\operatorname{sf}(h)\mid c$
as in \eqref{eq:nc4disc}, and
\[
\begin{split}
  Aa_i&=-b p_i-f t_i,\qquad W/(sh)\in\Q^{\times2},\\
  y_i^2&=h\big[A\big((b-T_i)f-b(p_i^2+hq_i^2)/2\big)
                               -(bp_i+ft_i)^2\big] ,
 \qquad y_i=bf w_i\sqrt{sh/W}.
\end{split}
\]
The four orthogonal rows $p,q,t,y$ have squared lengths
$2f,2f/h,2b,bfhA$ and initial entries $2,0,2,0$.
Use $p_i^2\equiv hq_i^2\bmod4$ and take the sum
of the two conjugate cubic terms in \eqref{eq:ncaff}.

In either case use the discriminant bound
$c(7s/8)^2\le(c,2)$. Apply the sharper projection bound
at the least positive $k$ after the congruences, using
Lemma~\ref{lem:planesigned}. In square classes
\[
               r+4\ \sim\ cW/s .
\]
Its squarefree part must be a square modulo each odd
prime dividing the numerator of $W/s$, since
$r=k^2W/s$. At $c=5,8,12$ it is either one or
$5,2,6$ respectively, by parity of the unit exponent.

The test \rankfile{checks/ncplanes.py}{\texttt{ncplanes.py}} gives only rows with
some $t_i$ odd. Here is the \rankfile{checks/ncplanes.py}{output} grouped by the
bounds needed, with $h=1$ for two rational characters.
In each row $n\ge300$, except for the two rows
marked with an asterisk and the last two rows.
\[
\begin{array}{c|rrrl}
 h&b& f&g&c\\\hline
 1&5&4&\ge1620&5\\
 1&5&6&\ge5070&5\\
 1&7&4&\ge8&8\\
 1&7&8&8&8\\
 1&8&4&\ge196&8\\
 1&11&4&5&5\\
 1&15&4&8&8\\
 1&56&4&4&8\\
 5&11&5&5&5\\
 1&44&4&4&5^*\\
 1&8&4&4&5,8,13,17,24,28\,{}^*\\
 5&5&15&15&5\\
 5&6&10&10&5
\end{array}
\]
In particular, the signed order must be noncommutative.

\paragraph{Elimination.}
At five in the first two rows $n>1000$, so the
smaller-range estimates in the proof of
Lemma~\ref{lem:planeranges} apply, including the
positive case. At $b=8,15,56$ in the unmarked part
use the large reciprocal trace estimate with
$H\ge(s-t)^2$, since $s\ge.457$, or just
$8\delta^2>1$ in a positive conjugate. At $b=7$
without a positive conjugate we have
$.339<s<.465$, $t<.140$, $B=5/7$. Thus
\[
    2\delta^2+H>2(.3389)^2+(8/9)(.574)^2>1/2 .
\]
With a positive conjugate $s\le.4$. Among the planes
in the two rows at $b=7$, the calculation in
\rankfile{checks/ncplanes.py}{\texttt{ncplanes.py}}
then gives only $(f,g)=(4,8)$. Here $s=19/56$, $n\ge300$ and hence
$|Q|\le2/\sqrt8-2\delta+2\sqrt{6/D}<.07$.
Both character evaluations on $\nu$ are even by
the same parity as for a four-row. Thus
$Q=5/7-\lambda(\nu)/4-\mu(\nu)/8=-1/28$.
Since $|\lambda(\nu)|\le2$ and $|\mu(\nu)|\le\sqrt{48}$,
the evaluations are $(2,2)$ or $(0,6)$.
But \eqref{eq:ncprimenu} would give $7\mid148$ or
$7\mid52$, respectively.

At $b=11$ there is a positive conjugate,
so $Q\ge1-2/11-1/2-1/5$ in both rows, by the
odd-codegree evaluations and the four-row bound.
This contradicts \eqref{eq:planepu} since $s>.368$.

At $44$ we have $W=55$, $s=5/11$. Since
$r=121k^2$, $5\delta^2\le1$ requires $k=1$.
This gives $N(D)=605$ odd. In the last two rows,
$W=21$, $s=7/15$, $r=45k^2$. Again $k=1$.
But one simple has $a_i=-4/7$, $w_i=1$,
giving dimension $\phi$.

\paragraph{Identification.}
In the remaining row $s=1/4$, $W=16$,
$r=64k^2$, so $K=\Q(\sqrt{16k^2+1})$.
Its discriminant is one modulo eight, leaving
only $c=17$, and $17\delta^2\le1$ forces $k=1$.
Up to row interchange and permutation the \rankfile{checks/ncplanes.py}{output}
$(p_i,q_i,t_i,T_i,y_i)$ is
\[
\begin{array}{c|rrr|rr}
 &p&q&t&T&y\\\hline
 Y_\pm&-1&0&1&5&4\\
 V&0&0&-2&4&8\\
 W&0&0&2&4&8\\
 U&1&-1&0&2&8\\
 Z_\pm&0&1&-1&5&4
\end{array}
\]
The $Z$'s form the dual pair. In particular
$x=(4+\sqrt{17})/2$ in \eqref{eq:ncplanes}.
This specifies the tensor. The alternating form
on the traceless three-space is determined up to
overall sign by its length, and the two signs are
interchanged by duality.

Conversely the construction in Theorem~\ref{thm:hideeq}
has $D=136+32\sqrt{17}$, hence $17\delta^2=1$.
It is simple by Lemma~\ref{lem:ncqsimple} and the
other two scalar codegrees must be rational by the
same lemma. Thus it realizes the unique remaining
plane. This proves Theorem~\ref{thm:ncplanes}.%

\subsection{Two irrational pairs of codegrees}

\begin{theorem}\label{thm:ncmoving}
A simple noncommutative ring as in
Lemma~\ref{lem:ncqsimple} cannot have four
irrational scalar codegrees.
\end{theorem}

Write the two pairs $D,D'$ and $F,F'$ with
$F>F'$. There is one dual pair. Use the scale
notation of \cite[\S12]{R7},
\[
 T_i=u^i+u^{-i},\quad T_i+2=B_i C_i^2,\quad
 P_i=(1+u^i)/C_i,\quad \rho_i=(T_i-2)/(T_i+2),
\]
with $B_i$ squarefree, $C_i>0$ and $u$ the
fundamental totally positive unit.
The scale of any codegree of ratio $u^i$ is the
positive integer $h$ in $hP_i$. Indeed $P_i$ is an
algebraic integer of squarefree norm $B_i$, so it
is primitive. The norm and trace of $hP_i$ are
$B_i h^2,B_i C_i h$. The $B_i$ are $1$ at even
indices and $B_1$ at odd indices, with $B_1>1$
since $u$ has no totally positive square root in
$K$. Also $B_i\mid c$. For a pair of distinct
scalar characters over $K$ the two numbers
\begin{equation}\label{eq:paircond}
                   B_i h^2,\qquad B_i C_i h
\end{equation}
are divisible by $c$. For the norm, the lattice
supported on the scalar factor is the dual of the
projected order by unimodularity, hence contains
$hP_i$ times the inverse different. For the trace
use the squared length of the difference of the
two rows. The same conditions hold for an orbit
over $K$ with rational codegree, taking $i=0$.

We have
\begin{align}
 D&=k_D P_n,\qquad F=k_F P_m,\qquad n>m\ge1,\qquad
                         n\equiv m\bmod2,\notag\\
 s&=C_n/k_D,\qquad z=C_m/k_F,\qquad s+z=1-2/b,\notag\\
 O&=\rho_n s^2+\rho_m z^2,\qquad cO\le(c,2).
                                    \label{eq:movmass}
\end{align}
These follow from Lemma~\ref{lem:ncqsimple} and
the trace determinant, which gives $B_n=B_m$.
Both scalar pairs generate $K$ since their
codegrees do and have multiplicity one. Also
$N(D)$ is even by Theorem~\ref{thm:ncqodd}.

\begin{lemma}\label{lem:movranges}
The possibilities satisfy
\[
\begin{array}{c|c|c|c|c}
 c&T_1&B_1& b & z\text{ at }m=1\\\hline
 5&3&5&4,\ldots,10 &\le1/3\\
 8&6&2&5,\ldots,9 &\le1/3\\
 12&4&6&5&\le1/4
\end{array}
\]
In all cases $s<.51$, and at five $s<.5$.
For $b\ge8$ we have $m=1$. The signed order is
noncommutative.
\end{lemma}
\begin{proof}
Use $(s+z)^2\le O(1/\rho_1+1/\rho_2)$.
For $c\ge13$ odd, $T_1\ge5$, so the right side
is at most $(7/3+25/21)/c$. This is too small
except at thirteen, where $T_1=11$ suffices.
For $c\ge24$ even, $T_1\ge8$, giving at most
$(10/6+64/60)/12<1/4$. At $b=4$ the residue
field condition in Section~\ref{sec:ncqf} requires
five, since both scalar fields are $K$.

Let $\lambda$ be the $F$-row. At $m=1$, write
$\lambda=p+\theta q$ with
$\theta=\phi,\sqrt2,\sqrt3$ respectively.
The Gram entries $p^2,p\cdot q,q^2$ in the three
cases are
\[
          k_F(1,0,1),\qquad k_F(1,1/2,1/2),
                     \qquad k_F(3/2,1/2,1/2),
\]
by the norm and conjugate orthogonality. The
rows $p,q$ are integral with initial coordinates
$1,0$, and both are orthogonal to the positive
dimension character. At five $k_F=2$ would give
a line from $p$. At eight or twelve $k_F$ is even
and $k_F=2$ gives a singleton support for $q$.
At eight with $k_F=4$, $q$ has two signs.
The row $p$ has four signs and agrees with $q$
on those two positions. Thus $p-q$ gives a line.
This proves the last column of the table.

For $m=1$ use the last column and minimize
$\rho_3(1-2/b-z)^2+\rho_1 z^2$. At $b=11,10,6$
respectively the minimum already exceeds $(c,2)/c$.
For $m\ge2$ use $1/\rho_2+1/\rho_4$ in the
initial bound. This gives $b\le8,7,5$ respectively.
At five with $b=8$ this would require $m=2$
by $1/\rho_3+1/\rho_5$. Then $z=3/k_F$ with
$5\mid k_F$, and $z=.6$ already costs $1/5$.
For $z\le.3$ the projection again fails.
The bounds on $s$ follow from $\rho_n\ge\rho_3$.

Finally suppose the signed order commutative.
As in Lemma~\ref{lem:planesigned}, all $t_i$ and
all entries of the ordinary alternating tensor
are even. Hence $b=8,10$. On increasing triples
the sum of squares after division by two is $b/2$.
The support has at least four triples and each
edge occurs at least twice, by contraction against
dimension. Five triples are impossible. Indeed
there would be at most seven edges and at least
five vertices, each of degree at least three.
This leaves $b=8$, with four triples on the four
faces of a tetrahedron by the same count.

The tensor spans the top exterior power of the
three traceless directions. These directions are
supported on the four vertices and perpendicular
to dimension. Contraction at the six edges shows
that all four dimensions agree. Thus $t$ and every
scalar row are constant on the four vertices.
The projection onto the traceless directions has
diagonal $3/4$ there, so $T_i=6+t_i^2/2<8$ in
the notation of Section~\ref{sec:ncstatic}. The
traces on these four vertices vanish. On the
three other nonunits they are $\pm2$ by their
squared sum. At $b=8$ the mass bound now requires
$k_F=3,6$ respectively in the first two lines
of the table, by substituting the next possible
scale. Thus $q^2=3$ in both cases. The integral
row $q$ vanishes on the four equal positions and
has three signs on the others, contradicting
$q\cdot t=0$.
\end{proof}

\paragraph{Spherical structures.}
A spherical structure here gives a positive conjugate.
Indeed otherwise its dimension pair is the $F$-pair.
Maximize $E$ and use $X,Y$ for the forgotten Perron
label and its translate, as in the proof of
Theorem~\ref{thm:oneorbit} below. Put $a=N(E/D)$,
$t=\Tr(1/E)$. In the unit coefficient of $X$ the
spherical pair costs $s$, the matrix label at least
$2/b$, and the Perron pair contributes
\[
 \frac{d(X)+d(Y)}D\ge\frac{e'(X)+e(Y)}D
                      =\frac{E'+E}{DD'}=a t .
\]
Here $e$ is the spherical character and we used
symmetry on the Perron labels. Thus $a=1$ and
$d(X)=e'(X)=E'/D'>1$. Perron domination on powers of
$X$ forces agreement on the generated subcategory,
which is the full category by simplicity.

\begin{lemma}\label{lem:movsigned}
There is a positive conjugate.
\end{lemma}
\begin{proof}
Suppose otherwise. By the preceding paragraph no
spherical structure exists. As in Lemma~\ref{lem:nc4pu}, the translated
vacuum generates the sphericalization. Thus on the
signed side
\[
 E=kP_e,\quad J=(k/l)P_j,\quad
       0\le e<n,\ 2\le j<n,\quad
 t=C_e/k,\quad v=l C_j/k,\quad t+v=1-2/b'.
\]
Here $E$ is maximal, $J$ is the larger supplementary
codegree, $b'$ is the signed matrix codegree and
$t<s$. Use Proposition~\ref{li:descent} and the index-one
argument after \eqref{eq:planeb}. In particular
$J,J'$ are irrational. Both $q=k/k_D$ and $l$ are
positive integers, and $q B_e/B_n,l B_e/B_j$ are
integral by divisibility into $E$. Indeed both the
scales and the coefficients of the inverse ideals
can be compared prime by prime, using
$P_i^2=B_i u^i$. Also $b,b',k_F$ divide $k$.
Let
\[
 H=\rho_e t^2+\rho_j v^2,\qquad
       cH\le(c,4),\qquad c(2O+H)\le4 .
\]
These bounds are Theorem~\ref{li:fourier}, retaining
both ordinary pairs. Equation~\eqref{eq:planeb}
still holds with $v$ in place of $z$ by the same
signed unit coefficient, and $b'\ge4$ by dyadic
matching.

\paragraph{Bounds independent of the indices.}
We have
\begin{equation}\label{eq:movsmallt}
       t>1/50,\qquad b'\le200,\qquad
       \alpha'= (E/D)'<50 .
\end{equation}
At five $v\le.6$. If $t\le.02$ then $v\ge.48$
and $j=2,3$ by the bound on $H$. The allowed
scales give $v=.6,.5$ respectively, since $v=3/l_0$
with $5\mid l_0$ at two and $v=2/l_0$ at three.
Neither can occur since $v<t+v\le v+.02$.
Moreover $t/s<2/\alpha'\le2/\phi^2$, so
$t+v<.982$, giving the bound on $b'$.

At eight $O>1/8$. For $m=1$ minimize on $z\le1/3$,
using $\rho_3=49/50$ and $s+z\ge.6$. For $m\ge2$
use $(s+z)^2/(1/\rho_2+1/\rho_4)$. Thus $H<1/4$
and $v<.531$. At $b'\ge5$ this suffices. If $b'=4$,
then $b$ is even by dyadic transfer, hence at least
six. Repeating the same minima with $s+z\ge2/3$
gives $O>.164$, so $H<.172$ and $v<.44$.
At twelve $O>.13$ by the same two minima, and
$H<.074$. These estimates give $t>.02$ also in
both even fields, and $t/s<2/\alpha'\le2/(2+\sqrt2)$
gives the bound on $b'$. Finally $\alpha'<2s/t$
gives the last part of \eqref{eq:movsmallt} at five.
At eight and twelve the above bounds give even
$t>.06$.

\paragraph{A determinant.}
Put
\[
 a=q^2 B_e/B_n,\quad d=a(T_{n-e}-2)=(\alpha'-\alpha)^2,
 \quad M=l^2B_e/B_j .
\]
We have $M>1$. Otherwise $l=1$, $B_e=B_j$ and
\[
    \frac{t+v}s=
    \frac{\sqrt{T_e+2}+\sqrt{T_j+2}}{\sqrt{a(T_n+2)}} .
\]
For $a\ge2$ this is at most $\sqrt{2\cdot9/20}$
using $n\ge3$, $u\ge\phi^2$. For $a=1$ both
indices are at most $n-2$, so $n\ge4$ and the
ratio is at most $2\sqrt{9/49}$. Both estimates
contradict $t+v\ge1/2$, $s<.51$. The ratios follow
from $\sqrt{T_i+2}=u^{i/2}+u^{-i/2}$.

A short form of the determinant argument of
\cite[Lemma~12.5]{R7} gives
\begin{equation}\label{eq:movdet}
      lB_e\mid d,\qquad k B_e\mid4d^2(M-1).
\end{equation}
Let $P$ be the forgotten Perron class and $A$ its
difference from its conjugate evaluation class of
\cite[Lemma~2.1]{R7}. Then $A$ has values
$\delta,-\delta,\gamma,-\gamma$ on the two pairs,
where $\delta=\alpha-\alpha'$ and $\gamma=\beta-\beta'$
for the value $\beta$ of $P$ at $J$. Its matrix
scalar vanishes by rationality. In $k\tau(A(P-\alpha'))$
the dimension term is $d/P_e$, and both remaining
terms are multiples of $l$ in $\mathcal O_K$, since
$\gamma/P_j$ and $\gamma/P_j'$ are integral by
$\sqrt c\mid\gamma$ and $(\sqrt c/P_j)^2=(c/B_j)u^{-j}$.
As $l\mid k$ and
$P_e'$ is primitive, this proves the first divisibility.

Put $U=E/E'$, $h=E/J$, $h_*=E/J'$ and $d'=\gamma^2$.
Modulo $E$, the unit coefficients of $A,A^2$, multiplied
by $E$, give
\[
 \delta(1-U)\equiv-\gamma(h-h_*),\qquad
 d(1+U)\equiv-d'(h+h_*).
\]
The same test on $A(P-\alpha')(A^2-d')$ and
$A^2(A^2-d)$ gives $d(d-d')\equiv d'(d'-d)(h+h_*)\equiv0$.
Subtract $d$ times the square of the first congruence
from the square of the second. We obtain
$4d^2 U\equiv4d^2hh_*=4d^2UM$. Since $U$ is a unit
and $E=kP_e$, this proves \eqref{eq:movdet}.

\paragraph{The small calculation.}
Since $d<2500$ and $M\le d^2$, we have
$C_n<k<4\cdot2500^4$, so $n<100$.
Also $a<u^{n-e}$ implies $d>a(a-2)$, hence $q<50$.
In \rankfile{checks/ncmoving.py}{\texttt{ncmoving.py}} choose $n,e,q$ in these
ranges, testing $d/c$ an integral square. Choose
$l\mid d/B_e$, $2\le j<n$, $4\le b'\le200$, and put
\[
             k=b'(C_e+l C_j)/(b'-2).
\]
Use \eqref{eq:movdet}, the divisibilities above,
\eqref{eq:paircond} on all three pairs, $t<s<.51$,
$t>.02$, $cH\le(c,4)$ and
$4l^2\le k^2B_j(1-2/b'-s)^2$.
There are respectively $2,1,2$ entries at five,
eight and twelve with these tests, allowing
$a<T_{n-e}$ in the search. For every $b$ in
Lemma~\ref{lem:movranges} use $z=1-2/b-s$,
$k_F=C_m/z$ with $m<n$ of the same parity.
Apply \eqref{eq:movmass}, \eqref{eq:paircond},
$c(2O+H)\le4$, dyadic matching of odd matrix
codegrees and integrality of
$s(T_n-2)+z(T_m-2)$, the squared norm of the
translated vacuum minus one. The \rankfile{checks/ncmoving.py}{sole output} is
\[
 (c,b,n,k_D,m,k_F,b',e,j,k)=(5,4,6,60,2,15,4,0,4,60).
\]
But the ordinary $15P_2$ is a dyadic unit. By
Theorem~\ref{li:transfer} it must occur in the signed
order, whose only dyadic units are $15P_4$ and its
conjugate. The pair traces are $15C_2=45$ and
$15C_4=105$, a contradiction.
\end{proof}

\paragraph{Positive conjugates.}
Return to \eqref{eq:movmass} and assume a positive
conjugate. We have $c=5$ since $cO\le1$ and the
two minima in the proof above exclude eight and
twelve. Write $M$ for the scalar action of the
second indicator on the matrix block and set
\[
          p=1/D+1/F,\qquad Q=1-2M/b .
\]
There are two entries $M/b$ in the matrix column
of $ST^2S$ by rationality, so $M\le b/\sqrt2$,
and $M=1$ at odd $b$. In particular
\begin{equation}\label{eq:movpu}
    2\le 4(s+z)+Q\le 3\sqrt{2/5}+8p+2\sqrt{6p}.
\end{equation}
For the first inequality use integrality of $M$
at four. For the second project $4S+ST^2S$ on
the two pair differences as in \eqref{eq:planepu}. In the sum of the two
coordinates the terms from $S$ have modulus
$4(s+z-2p)$. In the same orientation the indicator
terms sum to $Q-2d(\nu)/D-2\lambda(\nu)/F$
by the unit coefficient, and the last two terms
cost at most $2\sqrt{6p}$.

Thus $p>1/2500$ and $F<5000$ since $D\ge F$
by Perron domination. This gives $m\le8$.
Also $z>.03$ since for $n\ge4$ one has
$s\le\sqrt{49/225}$ and for $n=3$ one has
$s=2/k_D<.5$. Thus $k_F^2\le FF'<5000\cdot2/.03$
and $k_F\le580$. 

\paragraph{The complementary plane.}
For $m,k_F$ fixed
and $c=5$, replace $p,q$ of the small-row argument
by the integral rows
\[
 \lambda=\phi^{\lfloor m/2\rfloor}(p+\phi q),\qquad
 p_0+\phi q_0
      =\phi^{-\lfloor m/2\rfloor},\qquad
 \operatorname{Gram}(p,q)=
 \begin{cases}
 k_F I_2 &m\text{ odd},\\
 (k_F/5)\begin{pmatrix}3&-1\\-1&2\end{pmatrix}&m\text{ even}.
 \end{cases}
\]
This follows by taking the norms and conjugate
pairing, as in \cite[\S15]{R7}. Write $C$ for
the orthogonal projection onto the span of $p,q$.
It is obtained with the inverse Gram matrix.
The dimension plane still has
\[
    d=a+xw,\quad d'=a+x'w,\quad P=saa^t+ww^t/W,\quad
          xx'=-1/(sW),
\]
taking $sa=P e_0$ and $w$ primitive positive on
the seven nonunits along $d-d'$, with $w_0=0$.
Put $y=x+x'>0$. Thus
\[
     r=T_n-2=sW y^2,\qquad
     N(D)=\frac{r+4}{s^2},\qquad W/s\sim5B_m.
\]
For the last relation use $N(D)=W(x-x')^2/s$.

With $L=bk_F$ use the positive square roots
\[
 \begin{split}
  sa_i&=-C_{i0}-t_i/b,\\
  Y_i^2&=5 B_m L^2\big[s(1-C_{ii}-T_i/b)
                                     -(C_{i0}+t_i/b)^2\big].
 \end{split}
\]
They are integers since $k_F C$ is integral and
$Y_i=L w_i\sqrt{5 B_m s/W}$. Use the same
matrix constraints as in \eqref{eq:twosquare},
including at four the specific pairs
$(|t_i|,T_i)=(1,3)$ on the dual pair and
$(1,3),(0,2),(0,0)$ on the single positions.
Assemble on the four rows $p,q,t,Y$ using their
Gram matrix, and $G=b(I-P-C)$ integral. Here
$Y$ has squared length $5B_m L^2 s$ and is
orthogonal to $p,q,t$.

Use \eqref{eq:ncaff} replacing $k/s$ by $y$
and the two rational terms by
$\Tr(\lambda_i\lambda_j\lambda_l/F)$.
The traces $2a_i+w_i y$ determine $y$ modulo
one since $w$ is primitive. Intersect the affine
integrality conditions on the norms and products.

In addition to the bounds above impose $5O\le1$ at $n=m+2$, and
\eqref{eq:movpu} using $p\le s/T_{m+2}+z/T_m$,
$3\sqrt{2/5}<1.8974$ and the upper bound on $M$.
On each progression $y=y_0+L_0l$ take $y_0$ least
positive, write $N(D)=Al^2+Bl+C$ and clear
denominators by $h_0$. There is an $i>0$ with
$a_i\ne0$ since $a_0=1$ and $a\cdot a=1/s>1$.
For each such $i$ the nonconstant integer polynomial
\[
  u_i+v_i l=N(d_i)=a_i^2+a_iw_i y-w_i^2/(sW)
\]
divides $N(D)$ at any solution by \cite{BSP}.
Thus its value divides
$h_0(Au_i^2-Bu_iv_i+Cv_i^2)$, a positive integer
since $N(D)$ is a positive quadratic.
Use the signed divisors of the smallest such integer
to recover $l\ge0$, checking the norm divisibility.
Test that $r$ is
integral and $r(r+4)/5$ an integral square.
Finally $r\ge T_{m+2}-2$ and $5O\le1$ using
$r/(r+4)$ at the actual height. The output of \rankfile{checks/ncmoving.py}{\texttt{ncmoving.py}} is
\[
 \begin{array}{c|cc|rr}
   b&m&k_F&r&y\\\hline
   4&1&12&121&11/5\\
   4&2&15&320&20/9\\
   4&2&20&45&15/7
 \end{array}
\]
In every case a dimension has trace one and norm
minus one. By Lemma~\ref{lem:ncqsimple} this is
impossible, completing the proof of
Theorem~\ref{thm:ncmoving}.

\begin{corollary}\label{cor:ncquadratic}
In rank eight with only the unit invertible, trivial
universal grading and quadratic dimension field,
there are exactly three noncommutative rings,
$H_8$, $\mathcal J'_8$ and $\mathcal Q_{17,\mathrm N}$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:ncqsimple} and
Theorems~\ref{thm:ncqthree}, \ref{thm:ncqtwo},
\ref{thm:ncqs4}, \ref{thm:ncplanes} and~\ref{thm:ncmoving}.
The constructions are Theorems~\ref{thm:hecke},
\ref{thm:hideeq} and~\ref{thm:q17}.
\end{proof}
\section{Quadratic dimension and odd norm}\label{sec:oddquad}

In this section the universal grading is trivial,
$K=\Q(\sqrt c)$ is quadratic of discriminant $c$ and
$N(D)$ is odd. We first treat noncommutative rings
and then determine rings with just one conjugate pair
of irrational codegrees. In talking about pairs we
always count multiplicities.

\subsection{The second indicator and the two moments}
By Proposition~\ref{li:fields} and Corollary~\ref{li:primeexp},
both dimension characters
generate $K$, a spherical structure exists, its exponent
is odd and the codegrees have odd norm. We reserve
$O,O'$ for the vacuum and its Galois translate in this
structure and $D,D'$ for the Perron codegree and its
conjugate. In particular we do not yet identify $O$
with the Perron label.

There are $m+1$ self-duals, with $m$ positive and odd.
The second indicator class is
\[
           Z=\sum_{X=X^*}X.
\]
Indeed it is a forgotten vacuum translate by
Proposition~\ref{li:rotation}, so the indicators are nonnegative.
It is different from the unit. Thus inverse Frobenius
at two acts nontrivially on $K$, giving $c\equiv5\bmod8$.
The class acts identically at rational codegrees,
including the matrix block when present. At each
irrational pair $F>F'$ use
\[
 T_F=F/F',\qquad r_F=T_F+T_F^{-1}-2,\qquad
 s_F=1/F+1/F',\qquad \delta_F=1/F'-1/F .
\]
The two actions of $Z$ are $T_F,T_F^{-1}$.
In particular $T_F$ is a totally positive unit,
$r_F$ a positive integer, $r_F(r_F+4)$ equal to $c$
times an integral square, and
\[
       F=(1+T_F)/s_F,\qquad
       \delta_F^2=s_F^2 r_F/(r_F+4).
\]
We have
\begin{equation}\label{eq:oddmom}
  \sum_F s_F+\sum_{\text{rational }f_V}\dim(V)/f_V=1,
  \qquad \sum_F r_Fs_F=m,\qquad
  c\sum_F\delta_F^2\le1 .
\end{equation}
The first two assertions are inversion at the unit and
the squared length of $Z-1$. For the third project the
$S$-image of $(e_O-e_{O'})/\sqrt2$ onto twist one.
Use Theorem~\ref{li:fourier} on its quadratic character and
retain just the induction entries. Finally
$T_D\ge1+m\sqrt2$ if the only line is the unit.

In this last situation every nonunit has irrational
dimension. Indeed a rational dimension attains the
Perron bound under conjugation, so the corresponding
simple generates an integral proper subcategory.
Its dimension would be odd by divisibility and the
integral lists through rank seven have no such example
with only the unit invertible \cite{R2,R3,R4,R5,R6,R7}.

\begin{theorem}\label{thm:ncqodd}
The only ungraded noncommutative ring in quadratic
degree and odd norm is the $(3,3)$ ring of
\eqref{eq:twins}.
\end{theorem}
\begin{proof}
The number of lines is odd by divisibility. Seven lines
give a commutative ring, five would fix all three
nonlines, excluded by \cite[Theorem~3.9]{R7}, and three
give the stated result by Theorem~\ref{thm:gthree}
and \eqref{eq:twins}. In fact at $(3,3)$ one has
$D=21(1+d_Y)$ and $N(D)=441$.

Suppose the only line is the unit. If there is just
one irrational pair, inversion gives, for each nonunit,
\begin{equation}\label{eq:oddone}
       [Z-1:X]=\delta_D(d_X-d_X').
\end{equation}
Hence all simples are self-dual, which implies
commutativity. Otherwise all four scalar rows come in
two quadratic pairs, so all are real. The matrix
codegree $b$ is odd, hence $b\ge5$ by Lemma~\ref{lem:three}
and $m=5$ by Lemma~\ref{lem:matrix8}. Write $F,F'$ for
the second pair. Then
\[
             s_D+s_F=1-2/b\ge3/5.
\]
If $c\ge13$, both $r$'s are at least three. Thus
$c\sum\delta^2\ge13(3/7)(3/5)^2/2>1$.
For $c=5$ the $T$'s are $\phi^{2k}$, $k\ge1$.
The $r$'s start at $1,5,16,45$. We have $r_D\ge16$
by the lower bound for $T_D$, hence $s_D\le5/16$.
It follows from the second moment that $r_F=1$ or $5$.

At $r_F=1$, $F=h\sqrt5\phi$ with $h$ a positive
odd integer, so $s_F=1/h$. The mass bounds give
$h=3$ and $b=5$. This requires $r_D=35/2$.
At $r_F=5$, $F=h\phi^2$, $s_F=3/h$ for odd $h$.
In both cases divide by the indicated factor and use
invariance and valuations. Now
\[
 s_D=\frac{10}{b(r_D-5)}\le2/11,\qquad
       3/5-2/11\le s_F<3/5
\]
by the projection bound. Hence $h=7$, $b=5$,
$r_D-5=35/3$, again impossible.
\end{proof}

\begin{lemma}\label{lem:oddthree}
Neither order can have a scalar character of codegree three.
\end{lemma}
\begin{proof}
Such a character would give a positive conjugate and a
rational ordinary three-row by Theorem~\ref{li:three}.
The row has exactly three nonzero entries, all signs.
The lines form a group of odd order by divisibility and so
all have entry one. Three lines would violate Perron
orthogonality. Thus there is only the unit line and every
nonunit dimension is irrational as above. A Fibonacci
object would give $K=\Q(\sqrt5)$, impossible since three
cannot be inert. The ring is commutative by
Theorem~\ref{thm:ncqodd} and simple by
Proposition~\ref{prop:shortbase}. Now use
Theorem~\ref{thm:threecolumn} below, whose proof is
independent of the present section.
\end{proof}

\subsection{One pair of irrational codegrees}
\begin{theorem}\label{thm:oneorbit}
In the setting of Section~\ref{sec:oddquad} suppose
only the unit is invertible and there are just two
irrational codegrees, with multiplicity. The possibilities
are precisely
\[
          \mathcal J_7,\qquad \mathcal L_{3,3},
                              \qquad \mathcal L_9 .
\]
Every category in this case has a positive conjugate.
\end{theorem}

\begin{proof}
By \eqref{eq:oddone} every simple is self-dual.
We can assume there is no Fibonacci object, by
Theorem~\ref{thm:fibquadodd}, since the cube of the
Fibonacci ring has eight irrational codegrees.

\paragraph{Positivity.}
Here we detail the use of the two Perron columns
of \cite[\S13]{R7}. Suppose the spherical dimension
character $e$ and Perron character $d$ have disjoint
orbits. Then $E$ is rational. Write $X=F A_d$,
$Y=F A_{d'}$, $\alpha=E/D$, $a=N(\alpha)\ge1$,
$s=\Tr(1/D)$ and $t=2/E$. In the unit coefficient of
$X$ the $e,e'$ contribution is $s$. The contribution
from $d,d'$ satisfies
\[
    \frac{d(X)+d(Y)}D\ \ge\
    \frac{e'(X)+e(Y)}D=\frac{2E}{D'D}=at .
\]
Indeed use symmetry of $S$ on the two Perron labels,
then the vacuum row and Galois symmetry.
On each other orbit all evaluations of $X$ are totally
positive algebraic integers by \cite[Lemma~2.1]{R7}.
Since the codegree there is rational, that orbit
contributes at least its reciprocal mass by AM--GM.
Thus $1\ge s+at+1-s-t$ and equality holds.
In particular $d(X)=e'(X)=E/D'$ is irrational.
Perron domination on the products of $X$ now gives
a proper subcategory with an irrational dimension,
since $d$ and $e'$ agree on every constituent.
Proposition~\ref{prop:shortbase} excludes this.
Indeed $H_8$ is noncommutative and the other
non-Fibonacci possibilities have nontrivial lines.
Hence the orbits coincide and we can work positively.

\paragraph{Dimension parameters.}
Set $r=r_D$. By \eqref{eq:oddmom} and \eqref{eq:oddone}
there is an integer $\lambda>0$ with
\begin{equation}\label{eq:oneorbitsizes}
\begin{aligned}
 s_D&=7/r,& h&=\lambda^2 c=r(r+4)/49,&
 D&=\big(7h+r\sqrt h\big)/2,\quad N(D)=rh,\\
 d_i&=(a_i+\sqrt h)/2,&
 \sum a_i&=r,&\sum a_i^2&=7h-4 ,
\end{aligned}
\end{equation}
where $i$ ranges over the seven nonunits. Indeed
$d_i-d_i'=1/\delta_D$ and $d(Z)=T_D$.
Use orthogonality to the conjugate dimension row for
the last assertion. Thus $r$ and $h$ are odd and
the $a_i$ are positive odd integers by the Perron bound.
For each of the six rational codegrees $f$, the
restriction of its induction label has dimension $D/f$.
Comparing irrational parts gives $f\mid r$. Moreover
\[
            1=\frac7r+\sum_f\frac1f,\qquad
       (a_i^2-h)/4\ \mid\ rh .
\]
The divisibility is the norm of simple-dimension
divisibility in a pseudo-unitary category
\cite{BSP}. This is the only additional input needed
for the dimension calculation.

The six rational codegrees are odd and at least
five by Lemma~\ref{lem:oddthree}.

\paragraph{The divisor calculation.}
The file \rankfile{checks/oneorbit.py}{\texttt{oneorbit.py}}
allows one three in the initial list of increasing
six-tuples. If a residual mass $x=u/v$ still has $k$
rational terms and $7/r$, take the smallest remaining
denominator $y$ among the rational terms. Then
$1<xy\le k+7$. At $k=1$ take $uy-v$ among the divisors
of $7v$ since $r/y$ is integral. Requiring $49\mid
r(r+4)$ gives $30$ spectra, nine without three.
In the trace calculation
take
\[
                  (7a_i-r)^2\le28(r-7),
\]
by summing these seven squares. The norm and two
trace conditions leave just the following profiles.
\[
\begin{array}{c|c|l}
 r&h&(a_i)\\\hline
 45&45&3,5,7,7,7,7,9\quad\text{or}\quad5,5,5,5,7,9,9\\
 49&53&5,5,5,7,9,9,9
\end{array}
\]

\paragraph{Recovery of the multiplication.}
We describe the rest of the calculation, including
the constraints used to shorten it. For a distinct
rational codegree $f$ of multiplicity $m_f$ put
\[
  C_{fi}=\sum_{\chi:f}\chi(i),\qquad
  P_{fij}=\sum_{\chi:f}\chi(i)\chi(j),\qquad
  p_{fi}=P_{fii},\qquad t_i=(7a_i-r)/2 .
\]
These entries are integral by Galois invariance. On
the seven nonunits the character sums satisfy
\[
 \sum_i C_{fi}=0,\qquad a\cdot C_f=-2m_f,\qquad
 C_f\cdot C_g=[f=g]fm_f-m_fm_g,\qquad
 \sum_f C_{fi}/f=-t_i/r .
\]
The first two identities are orthogonality to the
two dimension rows. The last follows by inversion.
For the diagonal entries use
\[
 \sum_i p_{fi}=m_f(f-1),\qquad
 \sum_f p_{fi}/f=(6r-t_i^2)/(7r),\qquad
 p_{fi}\equiv C_{fi}\pmod2,\qquad m_fp_{fi}\ge C_{fi}^2
\]
with equality in the inequality for $m_f=1$.
For the second identity subtract the orthogonal
projection onto the two dimension rows. Their span
has orthogonal basis $(0,1,\ldots,1)$ and
$(1,t_1/7,\ldots,t_7/7)$. The congruence follows
by squaring the sum, since the pairwise products
sum to an integer.

Write $v_{ij}$ for the nonunit part of $X_iX_j$.
Use nonnegative vectors with
\[
 \sum_k v_{ij,k}=(a_i+a_j)/2,\qquad
 a\cdot v_{ij}=(a_i a_j+h)/2-2[i=j],\qquad
 P_{fij}=[i=j]m_f+C_f\cdot v_{ij}.
\]
Use positive semidefiniteness of each
$m_fP_f-C_f^tC_f$ on pairs of indices, which follows
by subtracting the mean of the characters. Choose
the squares first, imposing
\[
      \sum_i v_{ii,j}=a_j+\sum_f C_{fj},\qquad
      \|v_{ij}\|^2=1+v_{ii}\cdot v_{jj}\quad(i\ne j).
\]
The first equality is the trace of multiplication
by $X_j$. Finally require symmetry of the triple
coefficients and of
$[i=j][k=l]+v_{ij}\cdot v_{kl}$, which is associativity.

The \rankfile{checks/oneorbit.py}{computation} orders equal dimensions by the
successive sums $C_f$, then compares full tensors
under permutations preserving the dimensions.
The only nonempty outputs are
\[
 \begin{array}{c|c|l|cc}
 r&\min a_i& f\text{ with multiplicity}&
     \text{labeled outputs}&\text{classes}\\\hline
 45&5&5,5,9,9,9,9&9&2\\
 49&5&7,7,7,7,7,7&4&1
 \end{array}
\]
These upper bounds suffice. Theorems~\ref{thm:ngcenter}
and \ref{thm:hidual} furnish respectively two and one
distinct examples with the displayed profiles.
For them $d(Z)=1+\sum d_i$ gives $r_D=45,49$
respectively, and $s_Dr_D=7$ by their dimensions.
Thus \eqref{eq:oddmom} permits no second irrational
pair and the examples attain the bounds.
\end{proof}

\subsection{Several pairs}
\begin{proposition}\label{prop:manyorbits}
If only the unit is invertible and there is more than
one pair of irrational codegrees in the setting of
Section~\ref{sec:oddquad}, the ring is
$\Fib^{\boxtimes3}$.
\end{proposition}
\begin{proof}
By Theorems~\ref{thm:ncqodd} and \ref{thm:fibquadodd}
we need only exclude a commutative ring without a
Fibonacci object. Such a ring has no proper nontrivial
subcategory by Proposition~\ref{prop:shortbase} and
the integral observation above. Thus $Z$ generates it,
so the largest $r_F$ is $r_D$ and occurs only once.
Indeed the graph of multiplication by the self-dual
generator $Z$ is connected. All nonunits have
$d_i\ge2$. To see this write
\[
         d_i=(a_i+b_i\sqrt c)/2,\qquad
 a_i\ge0,\quad b_i\ge1,\quad a_i\equiv b_i\bmod2 .
\]
The signs follow by Perron domination. The only
possibility below two is $\phi$. Then $XX^*=1+Y$
with $d_Y=\phi$ forces a self-dual object of that
dimension, hence a Fibonacci object as in
Theorem~\ref{thm:fibquadodd}. Consequently $r_D\ge2m$.

For an irrational pair suppress the subscript $F$.
Use the following parameters as in \cite[\S12]{R7}:
\[
 r+4=B C^2,\quad B\ \text{squarefree},\qquad
 F=k(1+T)/C,\quad N(F)=Bk^2,\quad s=C/k .
\]
Here $k$ is a positive odd integer. In fact
$(1+T)/C$ has integral trace $BC$ and norm $B$,
and $k$ is rational by conjugation. The norm identity
gives integrality. Also $B\mid c$, since a prime of
odd valuation in $r+4$ is odd and cannot divide $r$.
Use the conductor formula in Proposition~\ref{li:conductor}
on the character field, which contains $K$. It implies
every prime of $c$ divides $N(F)$, so $c/B\mid k$.
Finally $N(F)\ge9$. Otherwise the character has at
most two nonzero entries by the two-place AM--GM
argument of Theorem~\ref{thm:fibquadodd}. A row
supported on the unit and one other position cannot
be orthogonal to both dimension rows since the other
dimension is irrational.

Let $l=2,3,4$ be the number of pairs. Then respectively
\[
            \sum_F s_F\ge 1/5,\quad 3/5,\quad 1
\]
by Lemma~\ref{lem:oddthree}, since there are $8-2l$
rational codegrees. The calculation allows a single
three when three is not inert. For this larger list
use $1/15,7/15,1$ instead. Thus the least $r_F$ is at most
$m$ divided by the indicated lower bound by
\eqref{eq:oddmom}. This bounds the field list.
For any given $c$ take the first $r_1>0$ with
$r_1(r_1+4)$ equal to $c$ times a square.
The corresponding $(r_1+2+\sqrt{r_1(r_1+4)})/2$
generates the totally positive units, by minimality.
All further $r$'s follow by the trace recurrence
\[
 r_{j+1}+2=(r_1+2)(r_j+2)-(r_{j-1}+2),\qquad r_0=0 .
\]

The resulting calculation is finite without an
a priori bound on $r_D$ or $N(D)$. Order the
masses $1/f$ and $C/k$ together in decreasing order,
allowing equality. Suppose there are $n$ terms left
and the residuals of the first two equations of
\eqref{eq:oddmom} are $x,y$. The next mass $w$
satisfies
\[
                    x/n\le w\le x .
\]
For a pair this first bounds $r\le ny/x$, then
$k\le n C/x$. Debit $w,rw,cw^2r/(r+4)$ from the
three respective budgets. A rational term costs only
$w$ from the first. Require the two equalities and
the projection bound. Also require that at most $m+1$
of the individual codegrees have odd multiplicity,
since each forces a real row. Indeed complex conjugation
on rows is duality, with trace $m+1$.

The implementation \rankfile{checks/manyorbits.py}{\texttt{manyorbits.py}} obtains
the following nonempty rows after these tests and
the two bounds on the largest $r$. All have $c=5$,
$(r_D,B_D,C_D)=(16,5,2)$.
\[
\begin{array}{cc|rr}
 l&m&\text{spectra}& k_D\\\hline
 2&3&1&11\\
 2&5&2&7\\
 2&7&3&5\\
 4&3&1&15\\
 4&7&2&5
\end{array}
\]
We finish by the trace of the dimension equation,
conjugate orthogonality and the evaluation of $Z$.
Writing $k=k_D$ these read
\[
  \sum a_i^2=10k-4,\quad \sum b_i^2=2k,\quad
  \sum a_i b_i=4k,\qquad
  \sum_{\rm sd} a_i=16,\quad\sum_{\rm sd} b_i=8 ,
\]
with sums over nonunits, the last two over self-duals.
At $m=5$, five positive integers of sum eight cost
at least fourteen squares and two more positions
are needed. At $m=7$ six $b_i$ equal one, requiring
at least $6\cdot9$ in the first sum since
$(a_i,b_i)\ne(1,1)$. At $m=3$ the three $b_i$
cost at least $22$ squares, excluding $k=11$.
At $15$ direct substitution gives $1,3,4$ for
the three $b_i$ and one on each dual pair.
Indeed the residual sum of squares must be twice
the sum of two positive squares. Both dual pairs
have $a_i=3$, since $16^2/3+2(9+25)>146$.
On the three self-duals, in the order of $b_i$
above, the linear identities now require
$(a_i)=(3,7,6)$ or $(5,1,10)$. Neither has squared
length $110$, as required. This completes the proof.
\end{proof}

\begin{theorem}\label{thm:quadraticodd}
In rank eight there are exactly seven rings with
quadratic $K$ and odd $N(D)$. All are ungraded.
Writing $n=2+\phi$, they are as follows.
\[
\begin{array}{c|l|c}
\text{lines}&\text{ring}&D\\\hline
7&C_7+7&7(2+d_X)\\
3&(3,3)\text{ in \eqref{eq:twins}}&21(1+d_Y)\\
3&(\Fib^{\boxtimes3})^{C_3}\text{ by cyclic permutation}
     &3n^3\\
1&\Fib^{\boxtimes3}&n^3\\
1&\mathcal J_7&7(1+d^2),\quad d=(7+\sqrt{53})/2\\
1&\mathcal L_{3,3},\ \mathcal L_9
      &5\big(2+(5+3\sqrt5)/2\big)^2
\end{array}
\]
\end{theorem}
\begin{proof}
In Section~\ref{sec:irrgraded} every nontrivial
grading in irrational dimension has even order.
The group of lines must have odd order. At seven
lines use Theorem~\ref{thm:seven}, since the two
higher levels give even norm. At five use
\cite[Theorem~3.9]{R7}. At three lines use
Theorems~\ref{thm:ncqodd}, \ref{thm:deck} and
\ref{thm:gequal} and the exclusions in
Sections~\ref{sec:mixedthree} ff. The two products
with near-group rings have degree four. Both the
product with $\Rep A_4$ and the $4442$ example have
even norm, the latter from the quotient dimension
$4(1+(2+\sqrt5)^2)$. At one line use
Theorem~\ref{thm:oneorbit} and
Proposition~\ref{prop:manyorbits}. The dimensions
in the table verify the claimed parity and degree.
\end{proof}
\section{A polynomial bound in odd cubic norm}\label{sec:oddcubic}

\begin{theorem}\label{thm:oddcubic}
The only rank-eight rings with $[K:\Q]=3$ and odd
$N_K(D)$ are the three extended Haagerup rings.
\end{theorem}

We give a second approach to the cubic field when
the norm is odd. Its main advantage is a bound on
the polynomial of a primitive algebraic integer.
One can work with all cubic conductors at once.

\subsection{Small rational codegrees in odd norm}
We give the prime estimate also for use in higher degree.
Let the universal grading be trivial and $N(D)$ odd,
and suppose the ring is commutative. Put $k=[K:\Q]$.
Use a spherical structure by Corollary~\ref{li:primeexp}.
There are $k$ distinct vacuum translates by
Proposition~\ref{li:fields}. Denote their labels by $O_i$.
Use $O$ for the vacuum. In particular the labels
$O_i$ need not be the Perron orbit.

\begin{lemma}\label{lem:oddprime}
If $k\ge3$, no codegree is three. In degree three
there are at most two codegrees five. More generally
for $j$ occurrences of a prime codegree $p<8$ one has
$kj\le (p+1)^2/4$.
\end{lemma}
\begin{proof}
The exclusion of three follows from
Theorem~\ref{li:three}.
No $O_i$ has codegree $p<8$, since its character
is nowhere zero. Average the squared length over the
conjugates and apply AM--GM to each of its eight entries.
For the set $A$ of the $j>0$ prime labels put
$v=pS\sum_{a\in A}e_a$. This is integral by induction
and Galois invariance, and supported at $p$-power
twists by Corollary~\ref{li:support}. It is
$j$ at each $O_i$. Its entries on induction sum to
$pj$. Averaging the first twist moment of its squares
gives
\[
       k j^2+\sum_{a\in A}v_a^2
       \ \le\ \sum_{\theta_Y=1}v_Y^2
       \ \le\ pj+(p-1)\sum_{a\in A}v_a.
\]
Indeed the moment is $p\sum v_a$, the total norm
squared is $p^2j$ and the mean of any nontrivial
$p$-power root is at least $-1/(p-1)$.
Completing squares gives the bound.

Equality in the bound requires all $v_a=(p-1)/2$,
no further twist-one entries and only primitive
$p$th twists on the remaining support. The induction
sum then gives $k=(p+1)/2$. For $k=3,p=5,j=3$
the untwisted
and first twisted pairings with $S e_O$ are zero
and $j$. The pairing on twist one is $j(p-1)/p$.
Indeed the first twisted pairing is rational, and the
coefficients in these sums are in $K$. As $K$ and
$\Q(\zeta_5)$ are disjoint we can average over all
primitive fifth roots fixing $K$. Thus
$3\Tr_K(1/E)+6/5=12/5$, exhausting the mass on
six labels.
\end{proof}

\subsection{Weights on three cyclically ordered places}
We may assume commutativity in proving
Theorem~\ref{thm:oddcubic}, by Theorem~\ref{thm:nccubic}.
There is no grading by Section~\ref{sec:irrgraded}.
Every codegree has odd norm by Corollary~\ref{li:primeexp}.
By Proposition~\ref{li:rotation} and Corollary~\ref{li:primeexp} the second
indicator class $Z_2$ is the sum of the self-dual
simples and acts at each codegree $F$ by $F/\sigma F$,
where $\sigma$ is inverse Frobenius at two. Since the
rank is even, $\sigma$ is a generator of the cubic
Galois group. Put $m=\|Z_2-1\|^2\in\{1,3,5,7\}$.

The irrational codegrees form one or two triples.
The Perron codegree occurs only once since an equality
of lengths with the Perron row gives a grading by
phases. Thus at each irrational codegree the row
is unique, has field $K$ and is real. For each triple
let $L$ be the least positive rational integer
divisible by $F$ in $\mathcal O_K$. Put
\[
 Z=L/F,\quad z_i=\sigma^i Z,\quad
 A=\sum z_i,\quad B=\sum_{i<j}z_iz_j,\quad C=\prod z_i .
\]
Write $c$ for the conductor of $K$. A cyclic cubic
conductor is a product of distinct primes $1\bmod3$
with an optional factor nine. By invariance of
the ideal of $Z$, its norm $C$ is cubefree, supported
on ramified primes. In particular $C\mid c^2$.
Also $\operatorname{rad} C\mid A$ and $C\mid B$ since
$Z$ is a $d$-number, as in \cite[proof of Theorem~9.2]{R7}.
The order determinant \cite[Lemma~2.5]{R7} gives
$c^2\mid L^3/C$. Thus $L$ is odd.

For this triple define
\[
     s=A/L,\qquad P=(A^2-3B)/L^2,\qquad
     J=\sum_i (z_{i+1}-z_i)^2/z_i.
\]
The entries in the last sum are algebraic integers
since all $z_i/z_j$ are units. With sums over triples
and over the remaining rational codegrees $f$, we have
\begin{equation}\label{eq:odd3mom}
       \sum s+\sum 1/f=1,\qquad
       \sum J/L=m,\qquad c\sum P\le1 .
\end{equation}
Use the unit trace, the squared length of $Z_2-1$
and the projection of a nonconstant Fourier mode
on the vacuum orbit as in Section~\ref{sec:eh}.
We have $P\ge s^2/4$ except for
$(A,B,C)=(7,14,7)$, $c=7$, by the uniform cubic gap
of \cite[proof of Theorem~9.2]{R7}.

\begin{lemma}\label{lem:odd3box}
If $s\ge s_0$, put $W=\lceil 1+7/s_0\rceil$ and
$R=\lceil(2WC)^{1/3}\rceil$. Except at $(7,14,7)$
the polynomial of $Z$ satisfies
\[
                   A\le 4WR,\qquad
         B\le\min(A^2/4,2AR)
\]
and $Y<(2WC)^{1/3}$ for the middle conjugate $Y$.
\end{lemma}
\begin{proof}
Write $X>Y>U$ for the decreasing rearrangement of the
three $z_i$. We have $A^2\ge4B$, so $X>A/2$.
Indeed otherwise $0\le Y+U-X<U$ whereas
$(X-Y-U)^2\ge4YU$. Further
\[
                 \sum z_{i+1}^2/z_i=A+J\le WA .
\]
The term ending at $X$ is at least $X^2/Y$ and the
term starting at $U$ is at least $Y^2/U=XY^3/C$.
Consequently $A<4WY$, $Y^3<2WC$ and $B<2AY$.
\end{proof}

\paragraph{The polynomial test.}
The discriminant of $x^3-Ax^2+Bx-C$ must be
a nonzero square $d^2$ with $c\mid d$. Both
cyclic directions give integers
\begin{equation}\label{eq:odd3J}
                 J_\pm=\frac{A^2B-2B^2-3AC\pm Ad}{2C}.
\end{equation}
Indeed multiply $\sum z_{i+1}^2/z_i$ by $C$ to get
$\sum z_{i+1}^3 z_{i+2}$. The difference of the two
cyclic expressions is the Vandermonde product times
$A$, up to sign. Subtract $AC$ after taking their
half-sum with the indicated half-difference.
We allow either direction for $J$ on each triple.

\begin{proof}[Proof of Theorem~\ref{thm:oddcubic}]
Here are the tests implemented in \rankfile{checks/oddcubic.py}{\texttt{oddcubic.py}}.
In Lemma~\ref{lem:odd3box} take $C$ among cubefree
divisors of $c^2$, run through multiples of
$\operatorname{rad}C$ for $A$ and multiples of $C$
for $B$, imposing $A^3>27C$ and $B^2>3AC$.
Include the exception separately. Use the discriminant
and \eqref{eq:odd3J}.

\paragraph{One irrational triple.}
By Lemma~\ref{lem:oddprime} the remaining five
codegrees give $s\ge1-2/5-3/7=6/35$. Thus $c\le136$
by the projection and cubic gap, and $W=42$ suffices.
For each of the two choices of direction, take
$L=J/m$, integral, odd, greater than $A$ and at most
$35A/6$. Require $cP\le1$, $c^2\mid L^3/C$ and
$(1-s)L^3/C\ge5c^2$ by \cite[Lemma~9.1]{R7}.
Finally use
\[
         CL\mid B^2-3AC,\qquad CL\mid A^2B-9AC .
\]
These are the first two integral traces of
\cite[\S9]{R7}. Indeed subtract one from each of
the two nonidentity forgotten vacuum translates.
Take the unit coefficient of their product and of
the square of their sum. Only the triple contributes.
The \rankfile{checks/oddcubic.py}{output} is
\[
            (c,A,B,C,d,L,m)=(13,26,117,13,1625,65,5).
\]
Thus $D=65/Z$ has exactly the polynomial of
Theorem~\ref{thm:eh}, which excludes commutativity.

\paragraph{Two irrational triples.}
Write $s_1\ge s_2$. Now $s_1+s_2\ge3/5$ so $c\le22$
by the gap and Cauchy--Schwarz, including conductor
seven. First apply the polynomial bound at
$s_0=3/10$. For each orbit take $A<L\le A/s_0$
odd with $c^2\mid L^3/C$, $cP<1$ and
$0<\min J_\pm\le7L$, requiring both $J_\pm$ integral.
The largest resulting mass in each conductor
is shown in the table. In particular $s_1\le10/21$,
so $s_2\ge13/105$. Repeat the calculation with this
lower bound.
\[
\begin{array}{c|rrc}
 c&\#(s\ge3/10)&\#(s\ge13/105)&
     \text{first maximum}\\\hline
 7&13&144&10/21\\
 9&7&80&3/7\\
 13&1&40&1/3\\
 19&0&11&\text{--}
\end{array}
\]
The counts are polynomial and scale choices before
matching. Combine the two lists by \eqref{eq:odd3mom}.
For $x=1-s_1-s_2>0$ the remaining codegrees are odd
$f\le g$, $f\ge5$, $1<fx\le2$ and $1/g=x-1/f$.
Since the six cubic rows are real, $m=7$ or $5$,
the latter requiring $f=g$. We obtain only
\[
\begin{array}{c|cr|cr|ccc}
 c&(A,B,C)_1&L_1&(A,B,C)_2&L_2& f&g&m\\\hline
 7&(10,17,1)&21&(5,6,1)&21&7&7&5\\
 7&(14,49,7)&35&(7,14,7)&35&5&5&7
\end{array}
\]

In each row the product of all eight codegrees is
a square. The trace determinant in Proposition~\ref{li:conductor}
forces the complementary two-dimensional algebra
to split rationally. Indeed a quadratic field
would have odd absolute discriminant, necessarily
a nonsquare, and both cubic discriminants are
squares. Rationality excludes $m=5$. In the last
row five is inert in the cubic field of conductor
seven. Thus by Proposition~\ref{li:conductor} the two rational
five-rows can only pair with one another locally.
Their entries have absolute value at most two, so
agreement modulo five makes the rows equal.
This contradiction proves the theorem in view
of Theorem~\ref{thm:nccubic} and $21125=5^3\,13^2$.
\end{proof}
\section{Odd norm in degree six}\label{sec:oddsextic}

\begin{theorem}\label{thm:oddsextic}
If $[K:\Q]=6$ and $N=N_K(D)$ is odd, the ring is
$\Fib\boxtimes\mathcal P_7$ or $\mathcal D_{14}$.
\end{theorem}

The ring is commutative by degree, the grading trivial
by Section~\ref{sec:irrgraded}, and we may take a
pseudo-unitary conjugate by \cite[Theorem~3.2]{R7}.
The group of $K$ is cyclic. As in \cite[\S12]{R6}
write $d,b,a$ for the conductors in orders two, three
and six. Then
\[
           a=\operatorname{lcm}(d,b),\qquad
           \Delta=\disc K=d b^2 a^2 .
\]
In particular $d$ is odd squarefree, $1\bmod 4$,
and $b$ is as in Section~\ref{sec:oddcubic}.
The complementary algebra $H$ is split or quadratic,
of absolute discriminant $\delta$, with codegrees
$f,g$. Write
\[
     w=1/f+1/g,\quad s=1-w,\quad
     p_i=1/i(D)\quad(i\in\Gal(K/\Q)=\Z/6).
\]
Thus $\sum p_i=s$ and
\begin{equation}\label{eq:6norm}
       \Delta\mid N,\quad wN\ge 2\Delta,\qquad
       N\delta/(\Delta fg)\in(\Q^\times)^2
\end{equation}
by \cite[Lemma~9.1]{R7} and Proposition~\ref{li:conductor}.

\subsection{Bounds for the conductor and norm}
For rational $f,g$ take $f\le g$ and put $r=\epsilon=0$.
We have $f\ge7$. Indeed Lemma~\ref{lem:oddprime}
leaves at most one five. Its vector has six entries
one and two more $u,v$ on induction, with
$u+v=-1$ and $6+u^2+v^2\le5+4u$, impossible.
Here $\delta=1$ unless $f=g$, when it is squarefree
dividing $f$ by the conductor formula. Also
$\operatorname{lcm}(f,g)^6\mid N$ since both divide $D$.

Otherwise $H$ is the quadratic subfield, $\delta=d$.
As in Proposition~\ref{prop:manyorbits} take
\[
 r=f/g+g/f-2,\quad r(r+4)=d t^2,\quad r+4=B C^2,
 \qquad fg=B k^2,\quad w=C/k,\quad
 \epsilon^2=\frac{r w^2}{r+4}.
\]
Here $B$ is squarefree dividing $d$, $k$ is an odd
multiple of $d/B$, and $(fg)^3\mid N$ by $f\mid D$.

Use the Fourier convention of Section~\ref{sec:septic}.
In orders two, three and six the respective bounds
on $|\widehat p|$ are
\begin{equation}\label{eq:sixbounds}
 A=\sqrt{1/d-3\epsilon^2},\qquad
 B_0=1/\sqrt b,\qquad C_0=1/\sqrt a .
\end{equation}
Indeed use Theorem~\ref{li:fourier} on the corresponding
unit Fourier vector of the six vacuum labels.
For the quadratic mode and irrational $f,g$,
the two complementary entries each have modulus
$3|1/f-1/g|/\sqrt6$ and must be retained.
In particular $w\le1/3$. This follows immediately
for $r\ge6$ or $r=0$. Among smaller positive $r$,
only $1,3,5$ give odd quadratic discriminant.
For the first two, $C=1$ and $k=1$ is impossible.
At $r=5$ we have $5\mid k$, $C=3$, and the bound
$3d\epsilon^2\le1$ gives $k\ge15$.

Let $t_0$ be the step of inverse Frobenius at two.
As in Section~\ref{sec:oddcubic}, the second indicator
is the sum of the self-duals. Write $m+1$ for their
number. We have $m=7$, or $m=5$ with $f=g$,
since at least the six Perron rows are real. Thus
$t_0\ne0$. Up to orientation we may take
\[
 t_0=2\ (d\equiv1\bmod8),\qquad
 t_0\in\{1,3\}\ (d\equiv5\bmod8).
\]
In the latter case take just one if $b<31$,
since $2$ acts nontrivially at $7,9,13,19$ in
the cubic quotient. Comparing the squared norm of
the indicator with its character expansion gives
\begin{equation}\label{eq:sixmoment}
 \sum_i p_{i+t_0}^2/p_i=m+s-\ell w<8,\qquad
 \ell=\begin{cases}r& d\equiv5\bmod8,\\0&d\equiv1\bmod8.\end{cases}
\end{equation}
In particular $\ell w<7$ by strict Cauchy--Schwarz.

\begin{lemma}\label{lem:sexticbounds}
We have $d<500$, $b<128$, $N<160^6$.
\end{lemma}
\begin{proof}
Write $S_j$ for the sum of the smallest $j$ entries.
For any nonnegative vector $u$ Fourier inversion gives
\[
 6\sum u_i p_i\ge s\sum u_i-A|\widehat u_3|
       -2 B_0|\widehat u_2|-2 C_0|\widehat u_1| .
\]
For indicators of $j$ positions the loss after the
first term on the right has maxima
\[
\begin{aligned}
 L_1=L_5&=A+2B_0+2C_0,\\
 L_2=L_4&=\max\{2B_0+2\sqrt3 C_0,2(A+B_0+C_0),4B_0\},\\
 L_3&=\max\{3A,A+4C_0,A+2\sqrt3 B_0+2C_0\}.
\end{aligned}
\]
For the pair of positions $i,i+t_0$ use the
corresponding term in $L_2$ alone. Also
$p_{i+t_0}\le\sqrt{8p_i}$. If $d\ge500$, use
$A,C_0\le.045$, $B_0\le.378$ and at step three
$B_0\le.180$. Thus $p_i+p_{i+t_0}>.065$ and
$p_i>.0005$. For $b\ge128$ use $B_0,C_0\le.089$,
$A\le.448$ and at step two $A\le.243$.
The same argument gives $p_i>.0008$. We obtain
the lower bounds
\[
\begin{array}{c|rrrrrr}
 &S_1&S_2&S_3&S_4&S_5&S_6\\\hline
 d\ge500&.0005&.001&.09&.19&.405&2/3\\
 b\ge128&.0008&.013&.109&.235&.421&2/3
\end{array}
\]
The product of successive increments bounds $1/N$
below, as in Section~\ref{sec:septic}. Thus
$N<9\cdot10^9$ in the first case and $N<2\cdot10^8$
in the second, contradicting $N\ge6\Delta$.

For the finite box use the following refinement,
implemented in \rankfile{checks/oddsextic.py}{\texttt{oddsextic.py}}. For each
nonempty subset $M$ form a lower bound $W(M)$
on its mass by the same Fourier inequality.
Use the indicator, and for $|M|\le3$ also let
the weights on $M$ take values $1,1/2,1/4$ with
maximum one. Take the best bound including zero.
Visiting larger subsets first, put
$y=W(M\cup(M+t_0))$. Improve $W(M)$ to at least
$y^2/(8+2y)$, since $x$ the mass of $M$ satisfies
$y\le x+\sqrt{8x}$ by \eqref{eq:sixmoment}.
Use the minimum over $j$-subsets for $S_j$,
also using $S_j\ge j S_{j-1}/(j-1)$.
The \rankfile{checks/oddsextic.py}{program} scales by $10^{10}$, rounds all
lower bounds down and rounds subtracted radicals
up by integer square roots. Taking $s=2/3$,
$\epsilon=0$ yields $N<160^6$ whenever the
product bound is consistent with $N\ge6\Delta$.
\end{proof}

\subsection{The lattice in the cubic subfield}
Reapply the last product bound using the actual
$w,\epsilon^2$. In the rational case $g<160$,
and in the irrational case $k<160$ and
$r+4=fgw^2<160^2/9$. For each choice impose
\eqref{eq:6norm}, the divisibilities from $f,g$ and
\[
  v_q(N)\equiv0\bmod 6/e_q,\qquad
  e_q=2^{[q\mid d]}3^{[q\mid b]} .
\]
Indeed $D$ generates an invariant ideal, and the
inertia order is $e_q$. After imposing the parity
in \eqref{eq:6norm}, all norms are obtained by
multiplying the smallest admissible prime powers
by a square on primes dividing $b$ and an odd sixth
power away from $b$. This leaves $42$ choices including
the norm, with $b=7,9,13$.

Write $L$ for the cubic subfield. Put
\[
          p=1/D=(u+\sqrt d\,v)/2,\qquad u,v\in L.
\]
For $q^n\Vert N$ put $e=3^{[q\mid b]}$,
$h=\lfloor en/6\rfloor$, $j=\lfloor e(n+3[q\mid d])/6\rfloor$,
and take denominators
\[
       H_0=\prod q^{\lceil h/e\rceil},\qquad
       J=\prod q^{\lceil j/e\rceil}.
\]
Then $U=H_0u$ and $V=Jv$ are integral. Indeed $u$ is
the relative trace of $p$ and $v$ that of $p/\sqrt d$.
With $q$ of valuation one the two traces have valuations
at least $-n/6,-n/6-[q\mid d]/2$, respectively, in
$\frac1e\Z$. At $q\mid b$ the two norms are divisible
respectively by $q^{(-h\bmod3)},q^{(-j\bmod3)}$ by
total ramification. Put $X=(J/H_0)U$, $Y=V$.
Then $X\equiv Y\bmod 2$ since $\sqrt d\equiv1\bmod2$.

The Fourier bounds give, with traces in $L$,
\[
 \Tr u=s,\quad |\Tr v|\le1/d,\qquad
 P(u)\le1/b,\quad P(v)\le1/(da),\qquad
 P(z)=\big(3\Tr(z^2)-(\Tr z)^2\big)/2.
\]
For $b=7,9,13$ use a root $\rho$ of
$x^3-hx^2-(h+3)x-1$ with $h=-1,0,1$,
respectively, and $\rho'=-(1+\rho)/\rho$.
The discriminant is $b^2$, so $1,\rho,\rho'$
form an integral basis. Thus
$P(i+j\rho+k\rho')=b(j^2-jk+k^2)$.
Run through these two ellipses for $U,V$, taking
either sign of $V\ne0$ up to conjugacy. Require
$X,Y$ not both rational, $X$ and $Z=X^2-dY^2$
totally positive and $N_L Z=(2J)^6/N$. Finally
test \eqref{eq:sixmoment} in either cubic direction.
The \rankfile{checks/oddsextic.py}{full output} up to conjugacy is as follows.
The displayed coordinates use $1,\rho,\rho^2$.
\[
\begin{array}{c|c|c|r|r|c|c}
 (d,b)&\delta&(f,g)\ \text{or}\ (r,B,k)&N&J& X&Y\\\hline
 (5,9)&5&(1,5,3)&7381125&45&(0,-5,5)&(0,1,-1)\\
 (13,13)&13&(13,13)&4826809&169&(13,-13,13)&(3,-5,1)
\end{array}
\]
Both give $m=7$.

\begin{proof}[Proof of Theorem~\ref{thm:oddsextic}]
It remains to recover the order. In the two rows
$H$ is the real quadratic field of discriminant
$5,13$ respectively. Use $I_K,I_H$ for the indices
of the projected orders. The lattice in $H$ cut out by
the kernel of the dimension map is dual to the projection
onto $H$, so it has determinant $fg/(\delta I_H^2)$
for the based metric by Proposition~\ref{li:conductor}.
This is also the determinant of the kernel computed
on the dimension side. Thus
\[
        \frac{N}{\Delta I_K^2}
               =\frac{fg}{\delta I_H^2},\qquad
        N/\Delta=fg/\delta=9,\ 13
\]
in the two cases. Necessarily $I_H=I_K=1$.
Indeed determinant one for the kernel would make
it a coordinate plane by Cauchy--Binet, contrary
to positivity of simple dimensions.

The order is therefore the graph modulo the two
conductors of a unital isomorphism between the
quotients of $\mathcal O_K$ and $\mathcal O_H$.
Their sizes are $9,13$ respectively. At thirteen
the isomorphism is unique. In the first row choose
the embedding of $H$ with $f=3(2+\phi)$.
Its conductor is $(3)$ since $(2+\phi)/\sqrt5=\phi$,
so the quotient is $\F_9$. Two gluings could differ
only by conjugation on this field. Integrality of
the unit coefficient in both orders would then give
\[
         \Tr_H((y-y')/(2+\phi))\in3\Z
           \qquad(y\in\mathcal O_H),
\]
which fails at $y=\phi$. Hence in each case the trace
and order are determined up to isomorphism.
The orthonormal basis consists up to signs of the
vectors of norm one, and Perron positivity fixes
the signs.

Finally the examples of Theorem~\ref{thm:pnine}
and Proposition~\ref{prop:aderings} realize the
two possibilities. The first has dimension
$(2+\phi)9/(4\sin^2(\pi/9))$ with cubic factor of
norm $243$, and the second has dimension
$13/(4\sin^2(\pi/26))$ with denominator a unit.
Both dimensions have degree six and the indicated
norms.
\end{proof}
\section{Odd norm in degree four}\label{sec:oddquartic}
\begin{theorem}\label{thm:oddquartic}
In quartic degree the rank-eight rings with $N_K(D)$
odd are
\[
      \Fib\boxtimes\mathcal E,\quad
      \text{\eqref{eq:e8square}},\quad
      \Fib\boxtimes\mathcal H_1,\quad
      \Fib\boxtimes(C_3+3).
\]
\end{theorem}

The grading is trivial and the number of lines odd.
The ring is commutative. Indeed at three lines the
noncommutative possibilities of Theorem~\ref{thm:gthree}
either have quadratic dimension or contain $C_3+6$
of even norm. Five lines are impossible by
\cite[Theorem~3.9]{R7} and seven give quadratic
dimension. With one line use Theorem~\ref{thm:ncquartic}.

Take a spherical structure by \cite[Theorem~3.2]{R7}.
The two orbits of the spherical and Perron characters
have length four. They could be disjoint. In particular
we allow the intrinsic dimension $E$ to have repeated
conjugates. Index by $i\in G=\Gal(K/\Q)$ and put
\[
       p_i=1/i(E),\qquad s=\sum_i p_i,\quad
       N=N_K(E),\qquad \Delta=\disc K=abc ,
\]
where $a\le b\le c$ are the three nontrivial
conductors. They are odd since $\Delta\mid N$ and
all codegrees have odd norm by
Corollary~\ref{li:primeexp} and Proposition~\ref{li:conductor}.

\subsection{A lower bound from averaging twists}
\begin{lemma}\label{lem:oddfourmass}
We have $s\ge1/3$ and $N\ge7\Delta$.
\end{lemma}
\begin{proof}
Let $x$ be half the sum of the basis vectors on the
vacuum orbit in the center. The entries of $Sx$ are
rational by the Galois action on induction columns
\cite[(2.6)]{R7}. The four on the vacuum orbit are
$s/2$, and the other four induction entries sum to
$2(1-s)$. Thus the squared mass on twist one is at
least $s^2+(1-s)^2$. The first twist moment is
$\langle x,Sx\rangle=s$. Average over the conjugates
of the roots of unity. At odd order the mean is at
least $-1/2$, so
\[
             2s\ge 3\big(s^2+(1-s)^2\big)-1 .
\]
This proves the first assertion. For the second,
$(1-s)N\ge4\Delta$ by the proof of
\cite[Lemma~9.1]{R7}. The same minors argument
applies to the spherical dimension row since none
of its entries vanishes. Now $N/\Delta$ is odd.
\end{proof}

Write $\sigma$ for inverse Frobenius at two, and $m+1$
for the number of self-duals. The four real characters
give $m\in\{3,5,7\}$ by duality on the primitive
idempotents. As in Section~\ref{sec:oddcubic}, we have
$\sigma\ne1$ and
\begin{equation}\label{eq:odd4moment}
            J_E=\sum_i (p_{i\sigma}-p_i)^2/p_i
                  \le m .
\end{equation}
The difference is the complementary contribution
to the squared norm of the second indicator minus the
unit. We also have $|\widehat p_\eta|\le1/\sqrt{d_\eta}$
in each nontrivial mode of conductor $d_\eta$.

\subsection{A finite box}
Suppose first that $\sigma$ is an involution.
The character with kernel $\langle\sigma\rangle$
has quadratic conductor $d\equiv1\bmod8$, so
$d\ge17$. Let $x,y$ be the two sums over
$\sigma$-pairs. Then $4xy\ge s^2-1/d$. A pair of
sum $x$ and product $z$ contributes $x^3/z-4x$
to $J_E$. By AM--GM
\begin{equation}\label{eq:o4N}
          N\le 16(7+4s)^2/(s^2-1/d)^3
                   <8\cdot 10^6 .
\end{equation}
Use monotonicity in $s$ and Lemma~\ref{lem:oddfourmass}.
In a biquadratic field $\sqrt\Delta$ is the least
common multiple of the conductors, so is below $1200$.

In a cyclic field $a$ is the quadratic conductor and
$b=c$ the faithful one. Both are squarefree and $a$
is a product of primes $1\bmod4$. At the primes of
$a$ the local order is four and elsewhere on $b$
it is two. Even parity requires
$b/a\equiv1\bmod4$ if $a\equiv1\bmod8$, and
$b/a\equiv3\bmod4$ otherwise. In the first case
$\sigma$ must be the involution. In the other it is
a generator. We claim $b<2000$ also for a generator.
Otherwise Fourier inversion gives
\[
 p_i+p_{i\sigma}\ge(s-\sqrt{2/b})/2>.15,\qquad
 s-p_i\ge(3s-1/\sqrt a-2/\sqrt b)/4>.126 .
\]
By $p_{i\sigma}^2<8p_i$ we have $p_i>.0025$,
so using partial sums $.0025,.005,.126,1/3$ gives
$N<7\cdot10^6$, impossible.

Within the box apply the partial sum method of
Lemma~\ref{lem:sexticbounds} at $s_0=1/3$ with
the four positions indexed by $G$. For one and
three positions the Fourier loss from $j s_0$
before dividing by four is
$\sum_{u=a,b,c}1/\sqrt u$, counting multiplicities.
For a pair differing by an involution use
$(s_0-1/\sqrt d)/2$ with the corresponding quadratic
conductor $d$, and for a pair differing by a generator
use $(s_0-\sqrt{2/b})/2$. Again update a subset mass
from the lower bound $y$ for its union with the
$\sigma$-translate by $y^2/(8+2y)$. Use also
\eqref{eq:o4N} when available. We call the resulting
integer upper bound $U$. Radicals in losses are
rounded up to a multiple of $10^{-12}$.

The test $U\ge7\Delta$ leaves $34$ triples. At
$(13,91,91)$ one gets $U<17\Delta$. Since $E$
is a $d$-number, norm valuations off $13,7$
are multiples of four, and at seven are even.
Hence $N=13\Delta$. Now $13s$ is integral. Indeed
$1/E$ has valuation $-1$ at thirteen and $-1/2$
at seven, the latter allowed by the inverse
different. At $s_0=5/13$ the test fails. The $33$
remaining triples are within the fields of
\cite[\S10.5]{R7}, with a single orientation up
to inversion in every cyclic case.

\subsection{From the spherical orbit to the dimension row}
Here are the remaining tests in \rankfile{checks/oddquartic.py}{\texttt{oddquartic.py}}.
Choose each orbit representative at its largest value.
Use the quartic algorithm described in
Section~\ref{sec:ncquartic} with all three bounds
$\lfloor U/27\rfloor+1$. Indeed the product of
any three conjugates of $E$ exceeds $27$ since
their reciprocals sum to less than one. On each
primitive ray $W$ use $E=hW$ for odd $h$ with
\[
        \Tr_K(1/W)<h\le3\Tr_K(1/W),\qquad
        N=h^4 N_K(W)\le U .
\]
Keep odd $N$ divisible by $\Delta$, $(1-s)N\ge4\Delta$,
the Fourier bounds and \eqref{eq:odd4moment},
allowing both generators at order four. Counting
the choice of step gives
\[
\begin{array}{c|rrrrr}
 (a,b,c)& (5,13,65)&(5,15,15)&(5,21,105)&
        (13,39,39)&(17,17,17)\\\hline
 \#&1&20&1&1&1
\end{array}
\]

Each remaining codegree divides $E$ by induction.
They have total mass $1-s$.
\begin{itemize}
\item For a second quartic codegree $F$, take rays
with bound $\lfloor N/27\rfloor+1$. Its mass fixes
the scale and $\Delta\mid N_K(F)\mid N$.
All eight rows are real, so require $J_E+J_F=7$,
and take $D$ to be the larger of $E,F$.
\item Otherwise $E=D$ in our chosen embedding.
Take rational $f\ge5$ with $f^4\mid N$ by
Lemma~\ref{lem:oddprime}, and pairs in quadratic
subfields of discriminant $d$. Use
$(r,B,C,k)$ as in Section~\ref{sec:oddsextic},
so $B^2k^4\mid N$ and $C\le k(1-s)$.
A pair contributes $rC/k$ to $m-J_E$ if
$d\equiv5\bmod8$, zero otherwise. Rational entries
contribute zero.
\end{itemize}
In both cases require degree four for $D$ and retain
the complementary terms of the projection bound.
Specifically add the squared Fourier coefficient of
$1/F$ at a second quartic orbit. For each quadratic
pair add $2(C/k)^2 r/(r+4)$ to the squared modulus
in its quadratic mode, by the normalized Fourier
vector on four labels. The resulting sum must be at
most the reciprocal of the conductor.

There are six choices of $(K,D,\sigma,m)$.
For the last calculation enumerate algebraic integers
$x\in K$ with $\Tr_K(x^2/D)\le1$. Use the integral
basis and successive orthogonal projections of
\cite[\S10.6]{R7}, keeping also the interior.
For a nonunit dimension $x$ require
\[
 x=1\ \text{or}\ x\ge\sqrt2,\qquad
 x\ge|i(x)|,\qquad
 (\Tr_K(x/D))^2\le
   (1-\Tr_K(1/D))(1-\Tr_K(x^2/D)).
\]
The last inequality is Cauchy--Schwarz on the
complement of the four normalized Perron rows,
using the columns of the unit and this simple.
Select $m$ self-dual dimensions besides the unit
and $(7-m)/2$ dimensions counted twice, with
repetitions allowed. Require
\[
       \sum_{X=X^*}d_X=D/\sigma D,\qquad
       \sum_X d_X\,i(d_X)=D[i=1]\quad(i\in G).
\]
Writing $t$ for the largest root used in
Section~\ref{sec:e8extension}, $u=(1+\sqrt{13})/2$
and $v=(3+\sqrt{21})/2$, the \rankfile{checks/oddquartic.py}{output} is
\[
\begin{array}{r|r|l}
 N_K(D)&m&\text{simple dimensions}\\\hline
 28125&7&(1,\phi,\phi,\phi^2,t,\phi t,\phi t,\phi^2t)\\
 50625&7&(1,\phi,t,t,\phi t,\phi t,t^2,\phi t^2)\\
 342225&7&(1,u,u+1,u+2)\cdot(1,\phi)\\
 99225&3&(1,1,1,v)\cdot(1,\phi)
\end{array}
\]
A dot means all pairwise products.

\begin{proof}[Proof of Theorem~\ref{thm:oddquartic}]
In the first two rows any object $f$ of dimension
$\phi$ satisfies $f^2=1+f$. Indeed $f^2=1+g$ with
$d_g=\phi$, and $fg$ contains $f$ with a remaining
line, necessarily the unit. The first row therefore
gives $\Fib\boxtimes\mathcal E$ by
Theorem~\ref{thm:fibsquare}.

In the second row let $X,Y$ be the simples of
dimension $t$. The Fibonacci action pairs them with
the two of dimension $\phi t$ by the matching rule.
Then $XY$ contains neither the unit nor $f$. It is
simple since $t^2=1+(1+\phi)t$ cannot be a sum of
copies of $t,\phi t$. Here $1,\phi,t,\phi t$ are
independent. Since $X^2$ contains the unit and no $f$,
it must contain one copy each of dimensions $t,\phi t$.
Neither $Y$ nor $fY$ occurs by the rule for $XY$ and
reciprocity. Hence $X^2=1+(1+f)X$, and likewise for
$Y$. This is \eqref{eq:e8square}.

In the third and fourth rows, dimensions in the
respective subfields $\Q(u),\Q(v)$ give subcategories.
Indeed the coefficient of $\phi$ over that subfield
is positive for every other dimension. In the third
row the rank-four list gives $\mathcal H_1$, so apply
Theorem~\ref{thm:hfour}. In the fourth it gives
$C_3+3$, so apply Theorem~\ref{thm:threebase}.
The four constructions realize the displayed dimensions,
whose squared sums have the stated norms.
\end{proof}
\section{The two orders in full degree}\label{sec:octeven}
We now assume $[K:\Q]=8$ and $N_K(D)$ even.
Both rational algebras identify with $K$. The
simple dimensions in each order form an orthonormal
integral basis of the respective order with its
weighted trace form. In particular all simples are
self-dual. Put $G=\Gal(K/\Q)$ and transport to
maximize the intrinsic global dimension $E$. Use
the notation
\[
 p=1/D,\quad q=1/E,\quad y=e(\nu_2)/E,\quad
 \Delta=\disc K,\quad
 N_K(D)=\Delta h^2,\quad N_K(E)=\Delta H^2 .
\]
Here $e$ is the signed dimension character and the
indicator is taken in the signed order. The indices
satisfy $h\mid H$ by integrality of $E/D$. We have
$p_0\le q_0=\min q_i$, writing subscripts for conjugates
and $0$ for the identity. All three traces are one.
For $M\subset G$ use $q_M=\sum_{g\in M}q_g$, and
similarly for $y$. Then
\begin{equation}\label{eq:octQ}
               |y_M-q_M|\le\sqrt{7q_M(1-q_M)}.
\end{equation}
Indeed project the unit column onto the normalized
rows in $M$. The projection has squared norm and
unit coordinate $q_M$. Pair its tail with the seven
second signs.

\subsection{Field selection}
Write $d=d_\eta$ for the conductor of the mode $\eta$
and use a hat for the Fourier convention of
Section~\ref{sec:septic}. We use the following form
of \cite[Lemma~12.2]{R6}, whose proof applies
unchanged to a single orbit of any length. The same
bounds follow from Corollary~\ref{li:dyadic}. Put
\[
 P(u,v,w)=\max_{0\le t\le1}\{ut+v t^2+w(1-t^2)\}.
\]
For complex coefficients $A,B,C$, the quantity
$\sqrt d\,|A\widehat p+B\widehat q+C\widehat y|$
is at most
\begin{equation}\label{eq:o8modes}
 J_\eta(A,B,C)=
 \begin{cases}
  P(|A|,|B+\eta(2)C|,\max(|B-\eta(2)C|,|C|))
                       &d\ \text{odd},\\
  P(\sqrt2|A|,0,2\max(|B|,|C|))&d\ \text{even}.
 \end{cases}
\end{equation}
At odd conductor the squared mass on the local
positive $S$-space at two is at least $d|\widehat p|^2$.
At even conductor use
$\sqrt d(|\widehat q|+|\widehat y|)\le2-d|\widehat p|^2$.
In particular $|2\widehat p+\widehat q|\le3/\sqrt d$,
so
\begin{equation}\label{eq:o8fast}
       1\le8\Delta^{-1/8}+\sum_{\eta\ne1}1/\sqrt d
\end{equation}
by inversion at zero.

\begin{lemma}\label{lem:o8small}
The characters of conductors below $1024$ generate
$\widehat G$.
\end{lemma}
\begin{proof}
Otherwise they lie in a subgroup of order four.
On its three nontrivial modes the sums of
\[
         d^{-1},\qquad (4,d)/d,\qquad
         J_\eta(2,1,1)/(4\sqrt d)
\]
are at most $.35,1,.79$ respectively. For the
first two estimates in the biquadratic case, with
five the pair of remaining conductors is at least
$8,40$ when the smaller is eight, $12,60$ if it is
twelve, and at least $13,17$ otherwise. For the second estimate without
five the three greatest weights are at $8,12,24$.
For the last estimate the three greatest quadratic
terms occur at $5,8,17$, since the odd weight
has numerator $5/8$ when two is inert and one when
it splits, and the even numerator is $3/4$.
In the cyclic quartic case the smallest possible
faithful conductors are $15,16,17$. At fifteen and
seventeen use quadratic conductors five and seventeen
respectively, and at even conductor use sixteen as
a lower bound. These lists also give discriminant
at least $1125$ for the quartic subfield.

The remaining four terms cost at most $4/32$ in
the last estimate. By inversion and \eqref{eq:octQ},
\[
          8(q_0+\sqrt{7q_0}/4)\ge1-.79-4/32,
                   \qquad q_0>.00024 .
\]
For $j$ positions the sum of $(q+y)/2$ is at least
$(j-\sqrt{.36 j(8-j)})/8$ by Parseval, since the
nonconstant moduli are at most $1/\sqrt d$. For
$q$ alone use $1.016$ in place of $.36$.
For $j=3,4$ combine the first bound with
\eqref{eq:octQ}, and use the second at $j=5,6,7$.
This gives the successive lower bounds
\[
 .00024,\ .00048,\ .002,\ .014,\ .134,\ .31,\ .54,\ 1
\]
for the increasing partial sums of $q$.
The increment product gives
$N_K(E)<4.3\cdot10^{14}$, contradicting
$\Delta\ge1125\cdot1024^4$.
\end{proof}

\begin{proposition}\label{prop:octfields}
In full degree with even norm there are at most $51$
profiles of conductors and phases as specified below.
For a positive conjugate there are at most $27$.
\end{proposition}
\begin{proof}
The calculation is in \rankfile{checks/octic.py}{\texttt{octic.py}}. At odd primes
the characters factor modulo the prime. At two use
the values on $-1,5$ through modulus $32$. Record for
each nontrivial mode the conductor and, at odd
conductor, the value at two. We use the following
generator choices.
\begin{itemize}
\item For $C_8$ take a generator of conductor below
$1024$. For a cyclic generator of order four or eight
one may normalize the first local component attaining
the full order by choosing a power prime to the order.
\item For $C_4\times C_2$ choose a quartic character
of smallest conductor and an independent quadratic
of smallest conductor. The first has conductor below
$1024$. For the second, either its conductor is below
$1024$ or there is a second quartic of conductor below
$1024$ outside the first cyclic subgroup. The two
quartics then have the same square. Use their product
or quotient as the quadratic character.
\item For $C_2^3$ take the first three successively
independent quadratic discriminants in increasing order.
The product conductor of two such characters is the
fundamental discriminant obtained by multiplying the
two squarefree radicands. At each step
\eqref{eq:o8fast} applies with any lower bounds on
the remaining conductors.
\end{itemize}

For the test let $M$ be a set of the $j$ smallest
positions of $q$, chosen to contain $0$. Apply
\eqref{eq:o8modes} to
$ajp_0+bq_M+c y_M$ using nonnegative integers
$a,b,c\le6$ of sum at most eight and gcd one. With
$r_\eta=|\sum_{i\in M}\eta(i)|$ put
\[
  L=\frac18\left(j(a+b+c)-\max_{M}
    \sum_{\eta\ne1}J_\eta(aj,b r_\eta,c r_\eta)/\sqrt d\right).
\]
The common phase of the last two coefficients
is immaterial. If $q_0\le v$, we get
\[
 (a+b+c)q_M+c\sqrt{7q_M}\ge L,\qquad
 (b+c)q_M+c\sqrt{7q_M}\ge L-ajv .
\]
For the positive case use $q=p$, $a=0$ and the
bound of Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} instead, with numerator
\[
 r_\eta\begin{cases}
 \max\{|b+\eta(2)c|,|-b/2+\eta(2)c|,c\}&d\text{ odd},\\
 \max\{b,2c\}&d\text{ even}.
 \end{cases}
\]

Round all lower bounds down and all losses up, with
scale $10^{12}$. For each $j$ keep the greatest lower
bound on $q_M$, also using monotonicity of the
averages. Apply the increment product with
$N_K(E)\ge\Delta$, improved to $256\Delta$ at
odd conductor since then two is unramified and
$(E)$ is invariant. To reduce $v$, start at $1/8$
and test $q_0\ge t$ by requiring also that every
successive partial sum increase by at least $t$.
A failed product or sum test gives $v=t$ as a new
upper bound. The \rankfile{checks/octic.py}{program} uses bisection for these
tests and at most four passes through the inequalities.
The \rankfile{checks/expected.txt\#L100-L151}{transcript} lists all remaining profiles and the
bounds on $H$ when finite. The count in the three
groups in the general case is $3,33,15$.
\end{proof}

\subsection{Separating the two dimension functions}

\begin{lemma}\label{lem:oct96}
The cyclic profile of conductor $96$ does not occur.
\end{lemma}
\begin{proof}
Here $h\mid H\le2$ and two is totally ramified, by
the order of the local character of conductor $32$.
Thus the ordinary order contains the square of the
prime above two. Indeed the conductor of this order
has norm $h^2$ by Proposition~\ref{li:conductor}. Consequently
it contains $\sqrt2$ and the conjugates of
$t=2\cos(\pi/8)$ in the quartic subfield, since
$t^2=2+\sqrt2$.

Now $\Tr(p\sqrt2)$ and $\Tr(pt)$ are integers.
For the former the sole frequency has conductor eight,
giving modulus at most $\sqrt2\sqrt{2/8}$. For the
latter there are only the two quartic frequencies
of conductor sixteen. By Cauchy--Schwarz the bound
is $\sqrt2\sqrt{4/16}$, using mean square two for
the embeddings of $t$. The same applies to every
conjugate of $t$. Thus all three modes vanish.
By \eqref{eq:o8modes},
$8p_i\ge1-4\sqrt{2/96}>.42$. This contradicts
$N_K(D)\ge8\cdot16^2\cdot96^4$.
\end{proof}

Write $A,T$ for the ordinary and signed orders. For
$g\in G$ the same forgotten simple of the center gives
the two units
\[
      U_g=D/gD\in A,\qquad U'_g=E/gE\in T
\]
by \cite[Lemma~2.1]{R7}. In $A$ it has nonnegative
coefficients, including one copy of the unit. The
coefficients in $T$ agree modulo two and are bounded
in modulus by the former. In particular
$U_g>2$ for $g\ne0$, since $D$ generates $K$ and
there is no nonidentity line. We have $U'_g\le U_g$.

\begin{lemma}\label{lem:octalpha}
Unless the category has a positive conjugate,
$\alpha=E/D$ generates $K$ and $N_K(E)<2^{896}$.
\end{lemma}
\begin{proof}
Suppose $g\ne0$ fixes $\alpha$. By
Proposition~\ref{li:fields} the support of $U_g$ generates
a proper fusion subcategory. Its rational ring is
a subfield of $K$, of degree two or four. In the
rank-four list of \cite[Table~1]{R4} the only field is
the rational ring of $\mathcal E$. Each ring in
Theorem~\ref{thm:e8extension} has dimension field
of degree less than eight. This leaves the Fibonacci
ring \cite[Theorem~1.1]{R2}. Hence $U_g=1+l\phi$ with $l\ge1$. The formal
codegrees $D,gD$ are totally positive, so their quotient
is a totally positive unit. Its norm in $\Q(\sqrt5)$
is therefore $1+l-l^2=1$, giving $l=1$.
If $g$ fixed $\phi$, iterating $gD=D/(1+\phi)$
would give an impossibility. Thus $g$ conjugates
$\phi$ and fixes $D/n$ for $n=2+\phi$.

Set $F=\Q(\phi)$, $L=D/n$. Use as an $F$-basis
the dimensions of the four smaller vertices $Y_i$
of the Fibonacci pairs as in
Section~\ref{sec:fibfiveblock}. Then
$L=\sum_i d_{Y_i}^2$, and $\Tr_{K/F} L$ is rational
since it is fixed by $g$. Multiplication by $Y_i$ in
this basis has symmetric entries
\[
             N_{Y_iY_j}^{Y_k}+
                   \phi N_{Y_iY_j}^{fY_k}.
\]
Indeed use self-duality and move $f$ to either side
by reciprocity. The sum of the squares of these entries
over $i,j,k$ is exactly $\Tr_{K/F} L$. The coefficient
of $\phi$ in each square is nonnegative, strictly so
if the second multiplicity is positive. All the latter
multiplicities therefore vanish. The four smaller
vertices now give the excluded rank-four subcategory.

This proves primitivity. By the calculation in
Proposition~\ref{prop:octfields} the sum of the two
least $q_i$ exceeds $2/2^{16}$ in all remaining
profiles. Thus $\alpha_i=p_i/q_i<2^{16}$ for $i\ne0$,
while $\alpha_0\le1$. Since $\alpha\in T$ by
simultaneous induction,
\[
 N_K(E)=\disc T\le\disc\Z[\alpha]
     =\prod_{i<j}(\alpha_i-\alpha_j)^2<2^{16\cdot56}.
\]
\end{proof}

\begin{theorem}\label{thm:octeven}
In degree eight with even norm there must be a
positive conjugate. Moreover
\[
                  D>2^{1024},\qquad \mu>2^{507}.
\]
\end{theorem}

We give the proof in the next three subsections. Its
finite part tests possible dimensions before any
multiplication tables are formed.

\subsection{The logarithms of the ratios}
For $W=D$ or $E$ we have $\Tr(1/W)=1$,
$W_0\ge W_g>1$. Write $R_g=W_0/W_g$. We use
\begin{equation}\label{eq:octnormal}
       W_0=\sum_gR_g,\qquad
       \frac1{W_g}=\frac{R_g}{\sum_iR_i}.
\end{equation}
Here is a way to enumerate the ratios without computing
the full unit group or class group.

For each nontrivial cyclic subgroup of $\widehat G$
choose a generator $\eta$ of order $k$ and put
\[
 C_\eta=\prod_{\eta(g)=1}W_g\Big/
                      \prod_{\eta(g)=-1}W_g.
\]
It is a totally positive unit of the corresponding
cyclic subfield, inverted by the involution. We call
such units relative units. Then
\begin{equation}\label{eq:octw}
      W^8/N_K(W)=\prod_{\langle\eta\rangle\ne1}
                  C_\eta^{\,k/2}
                =\prod_{j=1}^7 e_j^{w_j a_j},
                 \qquad a_j\in\Z.
\end{equation}
Indeed the sum of the generators of a subgroup at
$g$ is $k/2$ or $-k/2$ at the two displayed values
and zero otherwise. In the second expression we use
a basis $e_j$ of each relative group with weight
$w_j=k/2$. The automorphisms permute these generators
up to inversion.

\paragraph{Fields of degree two and four.}
For the quadratic fields use the first positive Pell
solution as in \cite[\S10.5]{R7}. For a cyclic quartic
use a generator $U$ and its first translate by
$\sigma$. We include the checks of that reference
in \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}. In brief, the two
logarithms carry the relative group to a square
lattice, with $\sigma$ a quarter turn. With $a,c$ the
quadratic and faithful conductors a nonzero vector
has length at least $\log(c/\sqrt a)/\sqrt2$, by
the relative discriminant. The witnesses have length
less than $4\sqrt2\log(c/\sqrt a)$. To exclude a
prime index factor below $64$ check the lines modulo
each odd prime by reduction at auxiliary primes. At
two check $U\sigma U$ by the relative trace square
test there. The same tests apply to the additional
fields below.

Use coordinates $1,\sqrt d,Y,Z$ with
$Y^2=r+s\sqrt d$, $Z^2=r-s\sqrt d$ and positive
radicals. The action is $(Y,Z)\mapsto(Z,-Y)$.
For $a=17,c=136$ take $(d,r,s)=(17,34,8)$, twisting
the field at seventeen by $\sqrt2$. For $a=40,c=80$
take $(10,10,3)$ and $(10,10,1)$. Both are cyclic
since $YZ=\sqrt{10}$ or $3\sqrt{10}$. There is no
ramification outside two and five by the basis
discriminant. The local quartic characters must have
order four at both primes by the quadratic conductor.
There are two possibilities up to inversion and parity.
The fields are distinct, since
\[
       Y'=(\sqrt5-\sqrt2)Y,\qquad Z'=(\sqrt5+\sqrt2)Z
\]
would otherwise put $\sqrt5$ in the cyclic quartic.
The coordinates of $4U$ for the three additions are
\[
       (268,64,64,8),\quad(796,144,264,120),\quad
                     (156,48,56,40).
\]

For the remaining profiles with $a=5,8,13,17$ there
is a unique local quartic component up to inversion.
The other nontrivial components at odd primes are
quadratic. Evenness determines the sign of the dyadic
component at $-1$.

For $C_4\times C_2$ use the presentation by the first
quartic character and the independent quadratic of
conductor $b$ in the field test. The other quartic
character is their product. Except at the pair over
forty just discussed, its $Y,Z$ are the first ones
multiplied by a positive rational multiple of $\sqrt b$.
The \rankfile{checks/octic_units.py}{code} checks the square class of the ratio of the
two $r$'s. The displayed formulas over forty give the
same convention for the action. For a cyclic octic
of conductor $m=17,32$ use the action of three.
This sends $Y$ to $Z$ in the quartic subfield.
For $32$ use $Y=4\cos(\pi/8)$. For $17$ put
$c_i=\sum_{j=0}^3\cos(2\pi\,3^{i+4j}/17)$.
Then $Y=(c_0-c_2)+(c_1-c_3)$,
$Z=(c_1-c_3)-(c_0-c_2)$ by squaring, with both
signs positive.

\paragraph{The two octic relative groups.}
Put
\[
    \pi_i=2-2\cos(2\pi\,3^i/m),\qquad
       V_i=\pi_{i+4}/\pi_i\quad(0\le i<4).
\]
These are relative units, since the $\pi_i$ generate
the same ideal. We verify that they form a basis.
Use natural logarithms at the first four embeddings.
Each of the four columns has squared length below
$29$ by interval evaluation. A nonzero logarithm
vector $x$ of a relative unit $u$ has length exceeding
$1.92$, since
\[
   1\le |N_K(u-1)|^{1/2}=\prod_i 2\sinh(|x_i|/2)
     \le (2\sinh(\|x\|/4))^4 .
\]
Use concavity of $\log\sinh$ and Cauchy--Schwarz.
Packing balls of radius $.96$ gives covolume greater
than four. Thus after independence is checked the
index is less than $29^2/4<220$.

For each odd prime $p\le220$ use primes
$\ell=1+jmp$, $1\le j<250$, reducing the primitive
$m$th root to elements of order $m$ modulo $\ell$.
Raise each image of $V_i$ to $(\ell-1)/p$ and take
logarithms in the group of order $p$. The resulting
rows have rank four modulo $p$ in every case.
This also proves independence by dividing any
relation to primitivity. At two a nonzero kernel would
contain the all-one vector, since cyclic shift on
four binary entries has only that nonzero fixed
vector and has order four. But
\[
         \sum_{g\in G}\sqrt{\prod_{i=0}^3gV_i}
                  \notin\Z
\]
by interval evaluation. This excludes a square root
in the relative group.

\paragraph{Exponent congruences.}
By \eqref{eq:octw} we have
$R_g=\prod e_j^{b_j/4}$ with integral $b_j$. To
obtain $b$, subtract the $g$-translate of the weighted
exponent vector and divide by two. The weight-one
coordinates are only changed in sign. For each
generator $g$ of $G$ impose the necessary integrality
of the two traces of
\[
       \prod e_j^{(b_j\bmod 4)/4},\qquad
       \prod e_j^{(b_j\bmod 2)/2}.
\]
Every root here is positive at every place, since
the products are obtained from $R_g$ and $R_g^2$
by division by units. It suffices to test $a\bmod4$.
Use the lattice spanned by all retained vectors
and $4\Z^7$.

\subsection{A finite region in the unit lattice}
Use logarithms to base two throughout this calculation.
Suppose $L_i=\log_2 W_i$ satisfy
\[
      L_0\le P\le1024,\qquad
      l\le L^{\downarrow}_j\le b_j\quad(2\le j\le8)
\]
with the nonprincipal logarithms in decreasing order,
numbered starting at two. The vector
$\lambda=(\log_2 R_g)_{g\ne0}$ is given by a real
linear map on $a$. Its matrix has entries
\[
     \tfrac18 w_j(\log_2 e_j-\log_2 g(e_j)).
\]
In \rankfile{checks/octic_rays.py}{\texttt{octic\_rays.py}} replace each logarithm by
a lower endpoint with error at most $2^{-47}$.
The new matrix has inverse of maximum row sum in
absolute values at most ten in each case. Hence
$\|a\|_\infty\le 11\cdot1024$ by substitution,
and the new image $u$ differs from $\lambda$ in
each coordinate by less than $\epsilon=10^{-6}$.

Let $V$ be an integer upper bound for
$\sum(x_i-\bar x)^2$ on the box
$\prod_{j=2}^8[l-\epsilon,b_j+\epsilon]$, with
bar denoting the mean. It suffices to use the
vertices by convexity. We enumerate in the ellipsoid
\[
   6(P+1)^2\sum_g(u_g-\bar u)^2+V\bar u^2
                         \le7(P+1)^2 V .
\]
Indeed centering removes $L_0$. Use integral changes
of basis and complete squares over the rationals.
The recursion fixes one integer coefficient at a
time, enumerating the interval on which the new
square fits the remaining allowance. After scaling
the allowance to $2^{64}$ the \rankfile{checks/octic_rays.py}{program} may round
a square down, which only enlarges the list.
For each opposite pair choose the sign for which
all entries are at least $-\epsilon$. Both signs
are possible only at zero by the inverse bound.
Use also $\max u+l\le P+\epsilon$ and
$\max u+l\le u^{\uparrow}_j+b_j+2\epsilon$.

For $W=E$ use $P=20$ first. For the remainder take
$P=1024$, using $q_0\le2^{-20}$ in the bounds.
In both ranges use any smaller upper bound from
$N_K(E)$ or a lower bound on $q_0$. If $m_j$ is
a lower bound on the sum of the $j$ smallest $q_i$
from Proposition~\ref{prop:octfields}, take
\[
       l=-\log_2(1-m_7),\qquad
       b_j=\log_2(j/m_j),\qquad m_8=1.
\]
In the second range one can replace $j/m_j$ by
$(j-1)/(m_j-2^{-20})$ if smaller.

After \eqref{eq:octnormal}, test the separate Fourier
bounds of \eqref{eq:o8modes}, the norm condition
and the integrality of
\begin{equation}\label{eq:octmoment}
       M_{g,h}(q)=\sum_i q_{i+g}q_{i+h}/q_i
             =\Tr(q U'_g U'_h).
\end{equation}
We use additive notation for $G$. The diagonal
test alone, with the stated preliminary filters,
leaves $71$ vectors. This count is before testing the
other entries of $M(q)$.

\subsection{Matching the ordinary order}
For each of these signed vectors use the same
procedure on $D$. Put $N=N_K(E)$. We have $N_K(D)\mid N$
and
\[
       |\widehat p|\le
       \begin{cases}
          1/\sqrt d&d\text{ odd},\\
          \sqrt{(2-\sqrt d\,|\widehat q|)/d}
                                     &d\text{ even}.
       \end{cases}
\]
Use these upper bounds in Fourier inversion for
partial sums of $p$, giving $l,b_j$ as above whenever
the corresponding lower mass is positive. In addition
use, including at $j=1$,
\[
           L^{\downarrow}_j
            \le \tfrac1j\log_2\big(N/(8-j)^{8-j}\big).
\]
Here $L^{\downarrow}_1=L_0$ and $0^0=1$.
Indeed the product of the $8-j$ smallest dimensions
$D_i$ is at least $(8-j)^{8-j}$ by AM--GM on
the reciprocals. These estimates give the upper
bound $P$ by rounding up at $j=1$. The largest $N$
used is less than $2^{64}$. Also use the norm bound
in logarithms, $8L_0-\sum_{g\ne0}\lambda_g\le\log_2 N$.

Require $U_g\ge U'_g$, $U_g>2$ for $g\ne0$,
and $h\mid H$. Finally
\[
       M_{g,h}(p)-M_{g,h}(q)\in2\Z_{\ge0},\qquad
       \sum_i p_i q_{i+g}/q_i\in\Z .
\]
The first follows by the comparison of coefficients
of the same forgotten objects above, the second
by taking the signed unit coefficient of $\alpha U'_g$.
The computation leaves no pairs. As a control,
omitting the even-norm condition at conductor
seventeen gives the index-one pair of
Theorem~\ref{thm:octodd}.

\begin{proof}[Conclusion of Theorem~\ref{thm:octeven}]
By Lemmas~\ref{lem:oct96} and \ref{lem:octalpha}
this excludes every case without a positive conjugate,
since each $E_i>1$. After positive descent we have
$E=D$ and the same calculation excludes $D\le2^{1024}$.
Each fusion matrix has row sums at most $8\mu$, so
$D\le512\mu^2$.
\end{proof}
\section{No Fibonacci object in degree eight}
\label{sec:fibfull}

\begin{theorem}\label{thm:fiboct}
A rank-eight category with a Fibonacci object has
dimension field of degree at most six.
\end{theorem}
We prove this after the full-degree estimates of
Section~\ref{sec:octeven}. We first isolate a single
field using the Fourier coefficients at five. In that
field the third indicator forces the Fibonacci object
to lift to the center. A second moment in the
conjugate Fibonacci sector then excludes the lift.
The finite checks are in \rankfile{checks/fiboct.py}{\texttt{fiboct.py}}.

\subsection{Three columns in the field of conductor sixty}
Degree seven is impossible by Theorem~\ref{thm:septic}.
Suppose $[K:\Q]=8$. The odd case is impossible by
Theorem~\ref{thm:octodd}, since $\Q(\sqrt5)$ is not
in the field of conductor seventeen. By
Theorem~\ref{thm:octeven} we may assume positivity and
$D>2^{1024}$. Use the ordinary center. Its eight
induction labels $A_g$ are the vacuum translates,
indexed by $G=\Gal(K/\Q)$, in additive notation.
For its modular operators put
\[
 V=ST^2S,\qquad W=(ST^3S+ST^{-3}S)/2,\qquad
 p_g=S_{1,A_g},\quad y_g=V_{1,A_g},\quad z_g=W_{1,A_g}.
\]
Thus $p_g=1/gD$, and $y_g,z_g$ are $p_g$ times
the evaluations of the second and real third
indicator classes on that row. Write
\[
 n=2+\phi,\quad \alpha=1/n,\quad \beta=1-\alpha,\qquad
 F=\Q(\phi),\qquad H=\Gal(K/F).
\]
In each column the sum over $G$ is one. Restricted
to $H$ the sums are
\begin{equation}\label{eq:octfibsum}
       \sum_H p_g=\alpha,\qquad
          \sum_H y_g=\sum_H z_g=\beta .
\end{equation}
Indeed use character inversion for the unit and $f$.
The second and third indicators of $f$ are one.
Thus the nontrivial character of conductor five
has coefficients $-1/\sqrt5,1/\sqrt5,1/\sqrt5$.
Also $p_0<2^{-1024}$ and $|y_0|<2^{-510}$ by
Cauchy--Schwarz.

Use the positive profiles of
Proposition~\ref{prop:octfields}. Every finite index
bound there gives $N_K(D)<2^{100}$, impossible.
Sixteen of the other profiles contain conductor
five. For $(b,c)=(0,1),(1,2),(1,1),(2,1)$ require
\[
 b(1-1/\sqrt5)+c(1+1/\sqrt5)-.001
 \le \sum_{d_\eta\ne1,5} H_\eta(b,c)
\]
by inversion at zero. Here as in Lemma~\ref{li:shell}
\[
 \sqrt{d_\eta}H_\eta(b,c)=
 \begin{cases}
 \max\{|b+\eta(2)c|,|-b/2+\eta(2)c|,|c|\}
                                  &d_\eta\text{ odd},\\
 \max\{|b|,2|c|\}&d_\eta\text{ even}.
 \end{cases}
\]
This leaves only $5,12,15,15,20,20,60$. Thus
$K=\Q(\zeta_{60})^+$, since that field has degree
eight. The pair bound
\[
       8(p_0+p_g)\ge2-\sum_{\eta\ne1}
                           |1+\eta(g)|/\sqrt{d_\eta}
\]
gives $p_g>.007$ for every $g\ne0$.

Use next \cite[Lemma~7.5]{R7} on $2S+V+W$.
The coefficients between inverse types are those of
$2p+y+z$. For $W$ one can also see this by expanding
the vacuum in its Fourier vectors. The types must
be inverse away from three by Bruhat and hence
everywhere, since the nontrivial local character
at three is odd. At conductors $12,15,60$ the
numerator is the maximum of $\sqrt3$ and
$\sqrt{d_\eta}H_\eta(2,1)$. At twenty use
$\eta(3)=\pm i$, giving numerator $\sqrt5$.
The coefficient at five is zero. Consequently
\begin{equation}\label{eq:octfibthree}
 8(2p_0+y_0+z_0)\ \ge\
   4-\frac2{\sqrt{12}}-\frac2{\sqrt3}
                  -1-\frac2{\sqrt{60}},\qquad z_0>.126.
\end{equation}

\subsection{Forcing a central lift}
Let $Y_0=1,Y_1,Y_2,Y_3$ be the smaller members of
the Fibonacci pairs and $d_j$ their dimensions.
Every exterior simple generates. Indeed the rational
algebra of any proper fusion subcategory is a subfield.
In rank four the only field case is $\mathcal E$,
excluded by Theorem~\ref{thm:e8extension}. In rank
two the unique possible subfield generated by a
simple of dimension $\phi$ is already accounted for,
since the dimension map is injective. Thus
\[
                    d_j\ge(D/8)^{1/14}>2^{72}
                                  \qquad(1\le j\le3).
\]
For the first inequality every vertex has distance
at most seven from the unit in the connected graph
of the self-dual generator.

Consider $\cE=Z_{\Fib}(\cC)$ as in
Proposition~\ref{prop:frpell}. There are four regular
components with smaller lifts still denoted $Y_j$.
They are self-dual by uniqueness, as are their
products with either or both central generators
$f_+,f_-$. In particular the relative ring is
commutative. Evaluate the two generators at the
four ordered pairs of $\phi,\phi'$. We denote
evaluation at $(\phi,\phi)$ by $++$, and use
$--,+-,-+$ analogously. Each order has orthonormal
pairing on the four smaller vertices. Denote
the four relative lengths at one evaluation by
$G_i$ and their maximum by $M$. At equal places
we recover the original rows, so that all lengths
other than $D/n$ are less than $150$.

Suppose $f$ has no lift to the center of $\cC$.
At a mixed evaluation we have
\begin{equation}\label{eq:fibsmallmixed}
                        M<2^{-72}D.
\end{equation}
Indeed a mixed row has full codegree $5G_i$ in
$\cE$. In $Z(\cC)\boxtimes Z(\Fib)^{\rm rev}$
its induction label pairs a simple $B$ with a single
Fibonacci generator, as in Lemma~\ref{lem:relativeCodegrees}
and Section~\ref{sec:fibthirtysix}. Thus
\[
                 d_B=nD/(5\phi G_i)=D/(\sqrt5 G_i).
\]
Its neutral restriction is exactly one $f$. The
primitive fifth twist singles out that generator
of $Z(\Fib)$, and the induction is multiplicity
free. There must be an exterior summand, proving
\eqref{eq:fibsmallmixed}.

For $j=1,2,3$ put
\[
 C_j=\sum_L [Y_j^3:L]L,\qquad
 B_j=\sum_L\Re\nu_3(LY_j)L,
                  \qquad L=1,f_+,f_-,f_+f_- .
\]
The constant coefficient of $B_j$ is at most
that of $C_j$. At each evaluation
\[
 |C_j|\le\sqrt M,\qquad |B_j|\le n^2\sqrt M .
\]
For the first bound write $C_j=\sum_i x_{ij}^3/G_i$
on the four rows, using $\sum_i x_{ij}^2/G_i=1$.
For the second, on every row the third class
evaluates to the full codegree times an entry of
the third word. Divide the rows by $\sqrt{G_i}$,
then use orthogonality and the column norm bound
one. The ratio of full to relative codegree is
at most $n^2$. At $++$ we have more precisely
\[
 C_j^{++}\le d_j^3/(D/n)+\sqrt{150},\qquad
 \sum_{j=1}^3 d_j B_j^{++}=\phi^2(D z_0-\phi^2).
\]
The equality follows from the vacuum third entry
of $\cE$, equal to $\phi^2 z_0/n$ by the product
of centers, with neutral numerator $\phi^4$.

Inverting the two Fibonacci evaluations, the weights
on $++,+-,-+,--$ of the constant coefficient are
$\alpha^2,1/5,1/5,\beta^2$. Thus
\[
 B_j^{++}\le C_j^{++}+ 200\cdot 2^{-36}\sqrt D ,
\]
by \eqref{eq:fibsmallmixed} and the bounds at $--$.
Multiply by $d_j$ and sum. Since
$\sum d_j^4\le (D/n)^2$ we get
\[
                  z_0\le\frac1{n\phi^2}+.001<.107 ,
\]
contrary to \eqref{eq:octfibthree}.

Hence there is a central lift of $f$. It generates
a Fibonacci subcategory. Indeed on the subcategory
of the center restricting to $\Fib$ the forgetful
functor is fully faithful. By adjunction it suffices
to check that only the unit among the induction
labels restricts entirely to $\Fib$. This follows
from their dimensions $D/gD=p_g D$ for $g\ne0$
and their multiplicities at $1,f$, respectively
one and at most one. The latter assertion also
follows from the restriction of the translated
vacuum and \eqref{eq:octfibsum} by orthogonality.
This Fibonacci factor is nondegenerate and splits
off in $Z(\cC)$ by \cite[Theorem~3.13]{DGNOaction}.
For nondegeneracy, a nontrivial symmetric center
would give a symmetric Fibonacci category, impossible
by integrality.

\subsection{A conditional moment}
For the remainder of the proof the following identity
is important.
\begin{equation}\label{eq:octcond}
           \sum_{g\notin H} y_g^2/p_g
             =\frac{4\alpha^2}{\beta}>.42 .
\end{equation}
Indeed use the orthogonal rows at $\phi'$ on the
four smaller vertices. The second signs agree on
each pair by Lemma~\ref{lem:fibsign}, and all four
have absolute value one. Thus $y_g$ at that place
is $\alpha$ times the scalar product with the sign
vector divided by the relative length, whereas
$p_g$ is $\beta$ divided by that length.

Let $J$ now denote the local diagonal $D_5(2)$ of
the modular group. It sends $A_g$ to $A_{g+\rho}$
for a fixed $\rho$ outside $H$. For the three
nontrivial characters $\lambda$ of $H$ put
\[
 w_\lambda=\tfrac12\sum_{g\in H}\lambda(g)e_{A_g}.
\]
These are real since $H=C_2^2$. The four matrix
entries
\begin{equation}\label{eq:octfour}
  (\langle w_\lambda,S w_\lambda\rangle,
   \langle w_\lambda,S Jw_\lambda\rangle,
   \langle w_\lambda,V w_\lambda\rangle,
   \langle w_\lambda,V Jw_\lambda\rangle)
\end{equation}
are the unnormalized Fourier coefficients on $H$
of $p_g,p_{g+\rho},y_g,y_{g+\rho}$ in that order.
This follows from the entries $p_{g+h},y_{g+h}$
at $A_g,A_h$ by the induction identities in Theorem~\ref{li:fourier}. Every label in $w_\lambda$
has first component the unit in the Fibonacci factor.
Indeed the eigenvalue at the central lift is
$g(\phi)=\phi$, so the other component of the
Fibonacci character table is excluded.

We give a small local calculation bounding these four
entries jointly. Away from five the three types are
the odd quadratic at three, the odd quadratic at four,
and their product. Denote them by $d=3,4,12$.
The eigenvalue of $D_5(-1)$ is
$\delta=-1,-1,1$, respectively, since the full
diagonal at $-1$ fixes the induction labels.

\begin{lemma}\label{lem:oct5poly}
The vector \eqref{eq:octfour} belongs to the
convex hull of
\[
       \frac{\pm1}{\sqrt d}(a x,a v,b v,b\delta x),
       \quad (a,b)\in
 \begin{cases}
       \{(1,-1),(-1/2,-1),(0,1)\}&d=3,\\
       \{(1,0),(0,2)\}&d=4,12 .
 \end{cases}
\]
For $\delta=1$ take the pairs $(x,v)$
\[
   (\alpha,\beta),\quad
   (-\phi/5,(\phi-1)/5),\quad
   ((\phi-1)/5,-\phi/5).
\]
For $\delta=-1$ take $\sqrt n/5$ times the pairs
\[
      (-1,\phi-1),\qquad (\phi-1,1),\qquad
      (1-2/\sqrt5,-(1+3/\sqrt5)/2).
\]
\end{lemma}
\begin{proof}
We explain the calculation to make the small
compression at five reproducible. Use
$\zeta=\exp(2\pi i/5)$, choosing the braiding up
to reversal. Normalize the Fibonacci factor by
\[
 S_F=\frac{i}{\sqrt n}
         \begin{pmatrix}1&\phi\\\phi&-1\end{pmatrix},
       \qquad T_F=\operatorname{diag}(\zeta^{-1},\zeta).
\]
Indeed the twist of the generator satisfies
$\theta^2+\phi\theta+1=0$ by balancing, giving
$\theta=\zeta^{\pm2}$. The two matrices give a
representation of $\mathrm{SL}_2(\F_5)$, checked
also by multiplication. Our convention here is
$S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
The full representation is their tensor product
with a representation on the other factor. To
see this, cancel the first factor on words in
$S,T$, using the inverse normalizing phases on
the second factor. The latter representation factors
through the common congruence quotient since the
other two do.

At five both $S$ and $V$ in this compression are
supported on level five. Indeed all vectors in
question are upper unipotent invariant there and
have diagonal type factoring through five, allowing
a sum of types. Use the lower unipotent average as
in \eqref{li:levels}, then Bruhat for $V$.
The level projection acts on the second factor
alone, since the first already has this level.
Thus the second factor at five may be treated as
a representation of $\mathrm{SL}_2(\F_5)$. On it the
input has $T$-eigenvalue $\zeta$ and $-I$-eigenvalue
$-\delta$. Use the projector
\[
        P=(1-\delta S^2)\sum_{j=0}^4\zeta^{-j}T^j/10.
\]
For $U=S,SJ,V,VJ$ denote by $[U]$ the element
$(U_F)_{00} P U P$ of the group algebra over
$\Q(\zeta)$. This compresses at the unit of the
Fibonacci factor. Put $s=[S],t=[SJ]$.
The identities are
\[
       [V]=t,\qquad [VJ]=\delta s,\qquad
       \prod_i(s-x_i'P)=0,\qquad
       (t-v_i'P)\prod_{j\ne i}(s-x_j'P)=0 .
\]
Here $(x_i',v_i')=(x_i,v_i)$ at $\delta=1$ and
$\sqrt{-1}(x_i,v_i)$ at $\delta=-1$. The products are in the corner
with identity $P$. They are verified by multiplying
the $120$ group elements in \rankfile{checks/fiboct.py}{\texttt{fiboct.py}}.
Since $s^*=\delta s$, its spectral projections are
orthogonal and these are precisely the required
joint bounds at five. Conjugating both factors gives
the same bounds for the other braiding.

For $d=3$ the odd quadratic at three gives a common
operator of norm at most $1/\sqrt3$ and a relative
minus sign for $V$, by Bruhat. The dyadic pair of
eigenvalues is $(1,1),(-1/2,1),(0,-1)$ or zero.
For $d=4,12$ the dyadic compressions are supported
on orthogonal subspaces, with bounds $1/2,1$ for
$S,V$. If three is present multiply by $1/\sqrt3$.
These are the local estimates in Lemma~\ref{li:shell}. Other local factors give common
contractions. On each joint summand we therefore
have the stated tuple times a common scalar of
modulus at most one, absorbing any phase. Taking
real parts and weighting by the squared lengths
of the projections of $w_\lambda$ proves the
convex hull assertion.
\end{proof}

\paragraph{Conclusion of Theorem~\ref{thm:fiboct}.}
Use the three convex combinations independently.
Adjoin the constant tuple $(\alpha,\beta,\beta,\alpha)$
by \eqref{eq:octfibsum} and invert on $C_2^2$. The
sum of the first columns and that of the third
columns before division by four are $4p_0,4y_0$.
Both are less than $10^{-10}$ in absolute value.
There are only two additional linear restrictions.
As detailed in Section~\ref{sec:checks}, the vertex
calculation gives on the other coset
\[
       \min_{g\notin H}p_g>.11266,\qquad
       \sum_{g\notin H} y_g^2/p_g<.329 .
\]
The second bound follows by convexity from the
vertices, and contradicts \eqref{eq:octcond}.
This proves the theorem.\hfill$\square$%

\section{Two residual characters in degree six}\label{sec:sexticeven}

Assume $[K:\Q]=6$ and $N(D)$ even. The two algebras
are commutative by degree, with a dimension factor $K$
and a complementary algebra of dimension two in each.
We retain $d,b,a,\Delta$ from Section~\ref{sec:oddsextic},
now allowing even fundamental discriminants $d$.
Write $p_i,q_i,y_i,s,t,Q$ as in Section~\ref{sec:octeven},
with $i\in\Z/6$, so that $s,t,Q$ are the respective
traces. Transport to make $E$ maximal. In particular
$p_0\le q_0\le q_i$.

\subsection{Prime divisors and dimension blocks}

Here is a useful strengthening of the prime-power
pairing when the codegree has more than one prime divisor.
Use the signed order of a commutative sphericalization
ring, with signed dimension field $K=\Q(D)$. Call a
geometric residue block pure if it is nonempty and
consists entirely of signed dimension rows.

\begin{lemma}\label{lem:pureprime}
Let $A$ be a signed label of rational codegree $f$.
If an odd prime $l$ divides $f$ and the character
orbit of $A$ has size prime to $l$, there is no
pure block at $l$. This orbit condition is automatic
for the two supplementary labels in degree six. The same holds at $l=2$ if $f$ is even
and the character of $A$ is rational.
\end{lemma}
\begin{proof}
For odd $l$ the two orders separate on reduction.
Let $B$ be a pure block and write $P_i$ for the
signed dimension labels in the center of the
sphericalization. By Theorem~\ref{li:invariance} and Proposition~\ref{li:rotation}, with $\Theta$ the diagonal twist,
\[
 u_i=2f(S\Theta^l S)_{P_i,A},\qquad
                   \sum_{i\in B} u_i=|B| .
\]
Indeed $S_{P_i,A}=1/(2f)$ and we may replace $l$
by a full-level unit on the transform of the block
sum. On the other hand each $u_i$ vanishes modulo
every prime above $l$ by the column Frobenius
congruence (Corollary~\ref{li:support} and Proposition~\ref{li:rotation}), using $P_i$
as insertion.

To allow $l\mid|B|$, sum $u_i$ over the $a$ labels in
the character orbit of $A$, writing $v_i$ for this sum.
Then $v_i\in\Q(\zeta_l)$, by the insertion formula
with $P_i$ as insertion since the sum of the characters
is integral. Put $M=K\cap\Q(\zeta_l)$ and
$m=[M:\Q]$. The value $v_i$ depends only on $i|_M$.
Indeed use instead the orbit labels as insertions.
Their rotation traces are in $\Q(\zeta_l)$ since
they have twist one. The $i$-dependence is through
the $i$-translate of the spherical character divided
by $i(E)$. Two lifts agreeing on $M$ can be compared
by an automorphism fixing $\zeta_l$, which now fixes
$v_i$ as well.
The set $B$ is invariant under inertia at $l$, which
surjects onto $\Gal(M/\Q)$ by total ramification.
Each restriction occurs $|B|/m$ times. Cancelling
this integer gives $am$ as the sum of $m$ entries
vanishing in residue, impossible since $m\mid l-1$
and $l\nmid a$.

At two use the signed minus vectors of
Lemma~\ref{lem:q5local}. The sum on $B$ is fixed by
$S_2$ and $\Theta_2^2$. Paired with $A^-$ it therefore
has the same entries for $S$ and $S\Theta^2 S$.
Indeed at odd primes the endpoints are fixed by
the upper unipotents and the diagonal in the Bruhat
formula can be put on $A^-$, which it fixes.
The entries at each $P_i^-$ are $1/f$ and
$\chi_A(z)/f$, respectively, by
\cite[Lemma~7.1]{R7}. This forces $\chi_A(z)=1$,
contrary to $\chi_A(z)\equiv f\bmod2$ by duality
and the integral character row.
\end{proof}

\begin{corollary}\label{cor:sixsimpleprime}
If a rational character of the signed complement
has $v_l(f)=1$, then $l\mid b$. In particular $l$
cannot be two or five.
\end{corollary}
\begin{proof}
Work over an unramified base with sufficiently large
residue field. Set $e=2^{[l\mid d]}3^{[l\mid b]}$.
There are $6/e$ totally ramified factors for $K$.
The remaining character is also rational. By
Proposition~\ref{li:conductor} the $f$-axis has exactly
one partner. It has to be a dimension factor by
Lemma~\ref{lem:pureprime}, since otherwise neither
complementary axis is available. The projection to
that factor is maximal, and its trace dual is the
maximal ideal. Hence the conductor on every dimension
factor is the maximal ideal by invariance of $(E)$
and of the different. In particular each projection
is maximal since it contains this ideal and the base
scalars. Applying the same local lemma to every such
factor now pairs each with a complementary axis.
Thus $6/e\le2$.
\end{proof}

\subsection{Lower bounds for both traces}
Write $f,g$ for the two complementary codegrees
in the order under consideration. For an irrational
pair we use $r,B,C,k,w,\epsilon$ as in
Section~\ref{sec:oddsextic}. Thus $w=C/k=1/f+1/g$,
$fg=B k^2$, $d\mid Bk^2$, and
$\epsilon^2=r w^2/(r+4)$. Use $\epsilon=0$ at
rational codegrees.

\begin{lemma}\label{lem:sexmass}
In the ordinary order $s\ge2/3$ and a rational
complementary codegree is at least six.
In the signed order rational complementary codegrees
are at least seven. We have
\[
 t\ge
 \begin{cases}
 .565&d=8,\\
 .615&d=12,\\
 2/3&d=5,\\
 5/7&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
First take the ordinary order. The proof of
\cite[Lemma~2.8]{R7} gives two positive numbers
$x_1,x_2$ with
\[
        (x_1+x_2)^2+6(x_1^2+x_2^2)
                      \le3(x_1+x_2)/2 .
\]
In particular $x_1+x_2\le3/8$. These numbers are
the Galois means of $\chi(L)/f_\chi$ on the two
positions, for the induction element $L$ of
\cite[Lemma~2.1]{R7}. They are at least $1/f,1/g$
for rational $f,g$, and each at least $1/\sqrt{fg}$
for an irrational pair by AM--GM.

For rational $f\le g$ one has $f\ge5$. Indeed
at $x_1\ge1/4$ the left side less the right is
at least $1/16-x_2+7x_2^2>0$.
If $f=5$ then $g>5$, so the character of the five
is rational. In its column $10S_{Y,A}$ the ordinary
Perron orbit gives six equal positive integers
by simultaneous induction. These must be ones since
the remaining two ordinary induction entries $u,v$
must bring the sum to five within squared norm $25$.
On this ordinary sector the twists in the column
have order a power of five. Indeed at primes other
than two and five the label is isolated. At two use
the block with its signed mate by
Theorem~\ref{li:transfer}. The block sum vanishes
after $S$ on all even-order twists. At the two
ordinary positions $Y,JY$ one summand changes sign
and the other does not, so both vanish there.
The twist average on the ordinary sector is $u/5$,
with $u$ the diagonal numerator, by $S\Theta S$
as in \cite[\S2.3]{R7}. The Galois mean of a
root of unity of five-power order is at least $-1/4$.
Thus $u+v=-1$ and $6+u^2+v^2\le5+4u$, impossible.

For irrational $f,g$ in either order the mode of
conductor $d$ gives
\[
               3d\epsilon^2\le(d,2)\quad\text{or}\quad
               3d\epsilon^2\le(d,4)
\]
respectively, by Theorem~\ref{li:fourier}.
For $r\ge6$ the ordinary bound gives $w\le1/3$.
Indeed the only discriminant with $(d,2)/d>1/5$
is eight, where after $r=4$ the next value is $32$
by the Pell equation. At $r=1,2,3,4,5$ the
discriminants are respectively $5,12,21,8,5$.
Use the displayed estimate, $d\mid Bk^2$ and
$2/(k\sqrt B)\le3/8$. This gives $k\ge3,4,3,6,9$
respectively, as required.

Now take the signed order. At rational codegrees
$t\ge s$ by simultaneous induction, so $f\le g$
implies $f\ge4$. At $f=4,5,6$ we have $g>f$
unless both are six. A quadratic pair of sixes
is impossible. The squared row difference twelve
is a multiple of the absolute field discriminant.
For a real pair this leaves twelve and the difference
is supported at one position, impossible against
the nowhere vanishing signed dimension row. For
an imaginary pair the unique pair of non-self-dual
simples gives $6=|\delta|u^2$ with $u\in\Z$, also
impossible. Thus Corollary~\ref{cor:sixsimpleprime}
excludes five and six.

At four let $A$ be its signed label and $x$ the
normalized sum of the six signed dimension minus
vectors. Use $C,V$ as in \eqref{eq:q5VC}.
We have $\chi_A(z)=0$ by parity and
$|\chi_A(z)|\le4/\sqrt6$. Also $C_{AA}\ge0$.
Indeed the first twist moment on the ordinary sector
is $C_{AA}$, and its mass at twist one is at least
$(6+2)/16$. The six ordinary Perron entries scaled
by four are positive integers, and the remaining
two entries must bring their sum to four. Now
$I+V\succeq2C$ on $x,A^-$ by \eqref{li:forms}
gives
\[
             3/2\le(1+Q-2t)(2-2C_{AA})\le4/3.
\]

At irrational signed codegrees, the signed unit
coefficient of $L$ gives
$2/(k\sqrt B)\le1-s\le1/3$. For $r=1,\ldots,5$
we obtain the same lower bounds for $k$ as before.
At $r\ge6$ use the signed projection bound.
For $d=8,12$ the first such $r$ is $32,12$
respectively. For odd $d\ge13$ use $r\ge3$, and
for even $d\ge28$ use $r\ge6$. At $d=24$ the first
$r$ is eight, with $B=3$, $C=2$ and $4\mid k$.
At $k=4$ the projection bound fails since
$3d\epsilon^2=12>4$, so $w\le1/4$. For $r>8$ at this conductor the projection
bound alone gives $w\le2/7$. This proves the estimates.
\end{proof}

\begin{corollary}\label{cor:sexprimitive}
Every nonunit simple generates. Unless there is a
positive conjugate, $\alpha=E/D$ generates $K$.
\end{corollary}
\begin{proof}
A rational simple dimension $x$ has $s x^2\le1$
by orthogonality, so gives a line. A nonidentity
line is impossible since its contribution on the
six dimension rows to its inner product with the
unit is $s>1/2$, and the other rows contribute
at most $1-s$ in absolute value.
For a proper subcategory with nonintegral dimensions
apply Proposition~\ref{prop:shortbase} and
Theorem~\ref{thm:fibdegree6}. The only commutative
case without a nonidentity line is
$\Fib\boxtimes\mathcal P_7$, of odd norm.
Primitivity now follows from Proposition~\ref{li:fields}
since a nonidentity automorphism fixing $\alpha<1$
would give a proper subcategory supporting an object
of dimension $D/i(D)>1$ containing the unit once.
\end{proof}

\subsection{Selecting the sextic fields}

\begin{theorem}\label{thm:sexeven}
In degree six with even norm, a positive conjugate requires
$D>2^{1024}$. In the absence of a positive conjugate
we have $E>2^{128}$ after transport, and at least two
conjugates of $E$, counted in $K$, exceed $2^{32}$.
The conductor pairs in the latter alternative belong
to the following list of twelve.
\[
\begin{array}{c|l}
 d&b\\\hline
 5&7,9,13,19\\
 8&7,9\\
 12&7,9\\
 13&13\\
 21,28,56&7
\end{array}
\]
\end{theorem}

The proof will use dimension ratios. We first bound
the conductors and the smaller conjugates. The argument
uses $K$ throughout, including when the intrinsic
dimension $E$ might belong to a proper subfield.

Let $T$ be the lower bound for $t$ of
Lemma~\ref{lem:sexmass}, and take $S=2/3$ as a
lower bound for $s$. When working separately in
the positive case take just $T=S$. We have
\begin{equation}\label{eq:sexn}
   \Delta\mid N(D)\mid N(E),\quad
   N(E)\ge N(D)\ge
          \begin{cases}64\Delta& d\ \text{odd},\\
                         6\Delta& d\ \text{even}.
          \end{cases}
\end{equation}
Use even norm and the invariant ideal of $D$ for
the first lower bound and \eqref{eq:6norm} for the
second. Also $(1-t)N(E)\ge2\Delta$ by the same
nonunit-minor argument of \cite[Lemma~9.1]{R7},
using nonvanishing of the signed simple dimensions.

\begin{lemma}\label{lem:sexfields}
We have $b<1024$ and $d<4096$. There are at most
$103$ pairs $(d,b)$, at most $37$ in the positive
case. All remaining $b$ belong to
$\{7,9,13,19,31,37,43\}$.
\end{lemma}
\begin{proof}
Recall that the nonconstant Fourier modes of orders
two, three and six have conductors $d,b,a$ respectively.
Use the bounds of \eqref{eq:o8modes} and the individual
projection bounds of Theorem~\ref{li:fourier}. In particular
for $b\ge1024$,
\[
  6p_i\ge 2/3-1/2-2(1+\sqrt2)/32>.015 .
\]
Thus $N(D)\le(.0025^5(2/3-.0125))^{-1}<1.6\cdot10^{13}$,
contrary to $N(D)\ge30 b^4$.

Suppose $d\ge4096$. By Proposition~\ref{li:constant}
\[
      Q\ge\max(2t-1,2-2t),\qquad t+Q\ge5/4.
\]
Apply \eqref{eq:o8modes} to $1.2p+q+y$. The
quadratic and each primitive cost at most $3.2/64$.
A cubic mode costs at most $.841$, by using the
nontrivial cubic phase at $7,9,13,19$ and the bound
$3.2/\sqrt{31}$ otherwise. Inversion at zero now gives
\[
    6(3.2 q_0+\sqrt{7 q_0})\ge2.05-1.682-9.6/64,
    \qquad q_0>.0001 ,
\]
using \eqref{eq:octQ}, valid also for partial sets of
the dimension orbit. The individual bounds on $q$
are $2/64,1/\sqrt7,2/64$. Thus the partial sums in
increasing order dominate
\[
    .0001,\quad .0002,\quad .09,\quad .19,\quad .40,\quad 2/3
\]
by the losses $L_j$ of
Lemma~\ref{lem:sexticbounds} with those mode bounds.
Their increments give $N(E)<2\cdot10^{11}$, whereas
$\Delta\ge49\cdot4096^3$.

For the rest use \rankfile{checks/sextic.py}{\texttt{sextic.py}}. Form all the
discriminants and cubic conductors in this box and
use the singleton inequality
\[
 S\le 6/N(D)^{1/6}+\sqrt{(2,d)/d}
                         +2/\sqrt b+2\sqrt{(2,d)/a}.
\]
The quadratic phase at odd $d$ is $(d/2)$ in Kronecker
notation. At a single prime-power cubic conductor
use the trivial phase if $b$ is prime with
$2^{(b-1)/3}=1\bmod b$, a primitive cube root
otherwise. At a product allow both. Up to conjugacy
the primitive sextic phase at odd conductor is the
quadratic phase divided by the cubic one.

For each $j=1,\ldots,5$ consider the $j$ smallest
$q$ positions $M$, taking one of them to be zero
in $\Z/6$. As in Proposition~\ref{prop:octfields}
use $ujp_0+v q_M+w y_M$ with primitive nonnegative
triples of sum at most eight and entries at most
six. In the positive case use $u=0$ and the
positive bound there. The constant term in six times
the expression is bounded below by
\[
 j\left(u S+\min_{x=T,\max(T,3/4)}
             \{v x+w\max(2x-1,2-2x)\}\right).
\]
For the loss take the maximum over the shapes in
$L_j$, using \eqref{eq:o8modes} at the three modes
with arguments $uj,v|\widehat{\mathbf1_M}|,w|\widehat{\mathbf1_M}|$,
counting conjugate modes twice. Subtract and divide
by six to obtain $H$. Then
\[
 \begin{aligned}
    (u+v+w)q_M+w\sqrt{7q_M}&\ge H,\\
    (v+w)q_M+w\sqrt{7q_M}&\ge H-ujc,\qquad q_0\le c .
 \end{aligned}
\]
Use the procedure of Proposition~\ref{prop:octfields}
with three passes, starting at $c=T/6$ by
\eqref{eq:sexn} (checked in the loop). Round down
the lower bounds at scale $10^{12}$, optionally
weakening them to $jT/6$ if larger. The last sum
is bounded below by $T$. The product test uses
\eqref{eq:sexn}. For an upper bound on $q_0$ given
by bisection, the \rankfile{checks/sextic.py}{program} tests a proposed minimum
by raising successive sums to give at least that
increment. These bounds give the stated counts.
The full list is in the \rankfile{checks/expected.txt\#L206-L309}{transcript}.
\end{proof}

\subsection{A first bound in the absence of positivity}

Let $m_j$ denote the resulting lower bounds for the
increasing partial sums of $q$. The \rankfile{checks/sextic.py}{program} gives
$m_3>0$ throughout. Only the twelve pairs in the
theorem have $m_2=0$ in this calculation. Write
\[
       c_j=\log_2(j/m_j)
\]
where defined. Thus $c_j$ bounds the logarithm of
the $j$th largest conjugate of $E$. If $m_2=0$
and we are testing the hypothesis that the second
largest conjugate is at most $2^{32}$, set $c_2=32$.

\begin{lemma}\label{lem:sexdesc}
If no conjugate is positive and $c_2$ is available, then
\[
                \log_2 N(E)\le3\sum_{j=2}^6(7-j)c_j .
\]
\end{lemma}
\begin{proof}
Let $A$ be the projection of the signed order to $K$
and $I$ its index in $\mathcal O_K$. By the determinant
identity used in Theorem~\ref{thm:oddsextic},
$N(E)\le\Delta I^2 fg$ with $f,g$ the signed
complementary codegrees. Also $(fg)^3\mid N(E)$
since each divides $E$. The element $\alpha=E/D$
lies in $A$ by simultaneous induction and generates
$K$ by Corollary~\ref{cor:sexprimitive}. Thus
\[
 N(E)^{2/3}\le\disc A\le
      \prod_{i<j}(\alpha_i-\alpha_j)^2.
\]
Here $\alpha_0<1$ and the other five entries are
bounded by the five remaining conjugates of $E$,
since $p_i<1$. Order the factors by these bounds.
Positivity bounds each difference by the larger
upper bound. This gives the result.
\end{proof}

\subsection{Certifying the positive units}\label{sec:sexunits}

All the remaining cubic fields are unique for their
conductors. For the variable $\rho$ take the least
real root of the monic polynomial of degree three
with lower coefficients as follows, in descending order.
\[
\begin{array}{c|rrr}
 b&[x^2]&[x]&[1]\\\hline
7&1&-2&-1\\
9&0&-3&1\\
13&1&-4&1\\
19&1&-6&-7\\
31&1&-10&-8\\
37&1&-12&11\\
43&1&-14&8
\end{array}
\]
These are irreducible with discriminant $b^2$ or
$4b^2$. Thus each generates the cyclic field stated,
since two does not ramify in a cyclic cubic field.
Use the generator $\sigma$ of $\Gal(K/\Q)$ cycling
the roots in increasing order and negating $\sqrt d$.

For each pair the file \rankfile{checks/sextic_units.py}{\texttt{sextic\_units.py}}
includes five elements $U_1,\ldots,U_5$ written on
the basis $1,\rho,\rho^2$ and its multiples by $\sqrt d$.
These \rankfile{checks/sextic_units.py}{witnesses} were obtained using PARI/GP.
The following verification is independent of the
method of finding them.

\begin{lemma}\label{lem:sexunits}
For every conductor pair of Lemma~\ref{lem:sexfields}
in the \rankfile{checks/expected.txt\#L206-L310}{transcript} these five elements generate the
totally positive units.
\end{lemma}
\begin{proof}
For each element compute the first six power traces
and hence the six coefficients of the characteristic
polynomial by Newton identities. They are integral
with constant term one. Isolate the three real roots
by bisection, and evaluate at all six places to check
positivity. Write $A$ for the $6$ by $5$ matrix of
base-two logarithms with these five columns.

A nonzero logarithm vector $x$ of a totally positive
unit has length greater than three. Indeed taking
the norm of its difference from one gives
\[
      1\le\prod_i2\sinh((\log 2)|x_i|/2)
        \le \big(2\sinh((\log 2)\|x\|/(2\sqrt6))\big)^6,
\]
where $\log$ on the right is natural. Use concavity
of $\log\sinh$ on the positive half-line.
By packing balls of radius $3/2$ in the hyperplane
of sum zero, the covolume of the full lattice,
after dropping the last coordinate, is at least
\[
           \frac{8\pi^2}{15\sqrt6}(3/2)^5>16.
\]
Compute the absolute determinant after dropping the
last row of $A$. It is nonzero, and its upper bound
divided by sixteen bounds the index. The largest
integer bound is $6803$.

We describe how to test all the primes in this
bound without enumerating a five-dimensional space
modulo each. First compute the integral action $F$
of $\sigma$ on the five generators. Solve on the
first five rows and round to nearest integers.
Then compare $AF$ to the cyclic row shift of $A$.
Every coordinate differs by less than one. Thus
the two units in each comparison agree, by the
length bound. In particular the lattice is stable.

If a prime $l$ divides the index, the kernel of
\[
     \F_l^5\longrightarrow
     \mathcal O_K^{\times,+}/(\mathcal O_K^{\times,+})^l
\]
given by the five units is nonzero and $F$-stable.
It contains a simple submodule. Test all lines in
the eigenspaces for scalar sixth roots. At $l=2$
also test all lines in the kernel of $F^2+F+1$.
For $l>3$ with $l\equiv2\bmod3$ the additional
irreducible factors are $X^2\pm X+1$. Each kernel
is checked to have dimension two, so testing one
nonzero vector in each suffices.

For a vector $v$ on a tested line take centered
representatives and compute
\[
                 \sum_{i=0}^5 2^{(Av)_i/l} .
\]
This would be the trace of the totally positive
root and hence an integer. The interval for each
of the $92\,280$ tests contains no integer.

For the bounds on rounding, the initial interval
arithmetic is that of Section~\ref{sec:octeven}.
Use logarithms with lower endpoints in units
of $2^{-160}$ and width at most two such units.
All logarithms are less than $65$ in absolute value,
so the determinant error is bounded by
$120\cdot5\cdot65^4\cdot2^{-159}<1$.
In the last test the \rankfile{checks/sextic_units.py}{program} computes a lower
endpoint for $(Av)_i/l$ with error at most
$12\cdot2^{-160}$. Split the exponent into an
integer and twenty fractional digits in base $256$.
The tables for the latter are obtained by repeated
square roots of two. Each entry has error at most
$2\cdot2^{-160}$. The exact product of the fractional
factors is at most two, so the accumulated loss in
the twenty downward rounded multiplications is at
most $200\cdot2^{-160}$. Allow $256\cdot2^{-160}$
before applying the integral shift to cover also
the exponent error.
\end{proof}

\subsection{One ratio and the primitive reciprocal}

We give the arithmetic for both $W=E$ and $W=D$.
Let $R_i=W/\sigma^i W$. The totally positive
unit $V=R_1$ determines them all by
\[
           V=\prod_{j=1}^5 U_j^{x_j},\qquad
           R_i=\prod_{k=0}^{i-1}\sigma^k V .
\]
On the ray of $1/W$ let $Z$ be the primitive integral
element, so $1/W=Z/L$ with $L$ a positive integer.
Indeed $Z$ is obtained by clearing denominators of
$1/W$ minimally, and if $Z$ were divisible by a
rational prime $l\nmid L$ so would be $L=ZW$.
The ideal of $Z$ is invariant. In particular $n=N(Z)$
has exponents in $[0,5]$ supported at the ramified
primes. Put $C=\Tr Z$, so
\[
          \Tr(1/W)=C/L,\qquad N(W)=L^6/n.
\]

To compute $Z$ first take $V=U_j$. Write
$P=\sum_{i=0}^5 R_i$, so $\sigma(P)=P/V$.
The number $P$ is an algebraic integer of invariant
ideal. Its norm is
$P^6/\prod R_i$. For each ramified prime $l$ take
$e_{lj}$ to be the least nonnegative residue of
$-v_l(N(P))$ modulo six. With
\[
           n_j=\prod l^{e_{lj}},\qquad
           Z_j=\frac{(n_j N(P))^{1/6}}P ,
\]
the numerator is a positive integer and $Z_j$ is
primitive integral. For arbitrary $x$ the primitive
element is now
\begin{equation}\label{eq:sexZ}
 Z=\prod_j Z_j^{x_j}
       \prod_{l\mid db}l^{-\lfloor\sum_j e_{lj} x_j/6\rfloor}.
\end{equation}
This follows by taking valuations and the ratio
under $\sigma$, which determines the element up to
a rational multiple.

The scale is restricted by a small number of
integral traces. Write
\[
          M_{ij}=\sum_k \frac{Z_{k+i} Z_{k+j}}{Z_k},
           \qquad Z_k=\sigma^k Z.
\]
This is an integer since the two ratios are units.
For $i=2,4$ and any $j$,
\begin{equation}\label{eq:sexgcd}
                  L\mid M_{ij}-C .
\end{equation}
Indeed take the unit coefficient of the product of
the two simultaneous induction units. The six
dimension rows give $M_{ij}/L$. All complementary
codegrees are fixed by $\sigma^i$, so the remaining
two give $1-C/L$, even if interchanged by $\sigma^j$.
Let $G$ be the gcd of \eqref{eq:sexgcd}. Use
\[
 C<L\le C/T,\qquad
     2\mid L,\quad \Delta n\mid L^6,\qquad L\mid G
\]
for $E$, and the same tests with $S$ in place of
$T$ for $D$. The scale loop runs through multiples
of the required divisor, or through $G/L$ if the
latter interval is shorter and $G\ne0$.
This includes ratios generating proper subfields.

\subsection{The search region and final comparison}

Use $W=E$ first. In the positive case take
$E=D\le2^{1024}$. Otherwise use
Lemma~\ref{lem:sexdesc} where $m_2>0$. Where $m_2=0$
test the union of the following two regions.
\begin{enumerate}
\item $E\le2^{128}$, taking $c_2=128$,
\item the second largest conjugate is at most
$2^{32}$, using $c_2=32$ and Lemma~\ref{lem:sexdesc}.
\end{enumerate}
In all these tests $\log_2 E\le P$ with $P\le1024$.
For the lemma this is checked by the \rankfile{checks/sextic_rays.py}{program}.
One can decrease $P$ using an upper bound for
$N(E)$ or a positive $m_1$. The five remaining
logarithms of $E_i$ in decreasing order are bounded
above by $c_2,\ldots,c_6$, truncated at $P$, and
below by $l=-\log_2(1-m_5)$.

Here are details of the lattice enumeration in
\rankfile{checks/sextic_rays.py}{\texttt{sextic\_rays.py}}. Use as coordinates
$u_i=\log_2 R_i$ for $1\le i\le5$, computed from
$x$ by taking the first five successive partial sums
of the rows of $A$. Truncate the matrix at $48$
binary places. The approximate matrix has inverse
of maximum absolute row sum at most three. Thus
$\|x\|_\infty\le4\cdot1024$, and as in
Section~\ref{sec:octeven} we can allow error
$\epsilon=10^{-6}$ in each $u_i$.

For clarity let $J$ consist of all five indices, or
omit the one of least $u_i$, trying each omission,
when $c_2>c_3+4$ after truncation. Let $k=|J|$
and $\bar u$ be the mean over $J$. Bound
$\sum_{i\in J}(u_i-\bar u)^2$ by $V_0$, the ceiling
of the maximum variance sum at the vertices of the
box of the $k$ smaller logarithms of $E_i$ with the
endpoints enlarged by $\epsilon$. As before, centering
removes the principal logarithm. Use the ellipsoid
\[
  \frac{k-1}{V_0}\sum_{i\in J}(u_i-\bar u)^2
    +\frac{\bar u^2}{(P+1)^2}
    +\frac{(u_h-\bar u)^2}{(\lceil c_2\rceil+1)^2}
       \le 5 ,
\]
omitting the last term unless there is an omitted
index $h$. The last numerator is bounded by its
denominator since the largest difference of
nonprincipal logarithms is at most $c_2$.
The same completion of squares and outward rounding
as in Section~\ref{sec:octeven} applies.
Require $u_i\ge0$, $\max u+l\le P$ and
$\max u+l\le u^{\uparrow}_j+c_{j+1}$ for
$1\le j\le5$, allowing the indicated errors.

On each ray test the individual Fourier bounds
first at trace $T$ and then at the actual trace.
Require \eqref{eq:sexn}, the lower bound for
$(1-t)N(E)$, the six prefix inequalities and the
bound on $q_0$. In the positive case also use
$R_i>2$ for $i\ne0$ by Corollary~\ref{cor:sexprimitive}
and simultaneous induction. Otherwise compare the
signed order with the ordinary order as follows.

Given $H=N(E)$ use the same enumeration with $W=D$,
lower logarithmic bound zero and upper bounds
\[
   \log_2 D^{\downarrow}_j\le
       \frac1j\log_2\big(H/(6-j)^{6-j}\big),
                 \qquad 1\le j\le6 ,
\]
using $0^0=1$. This is AM--GM on reciprocals as in
the octic calculation. Also $6\max u-\sum u_i\le\log_2 H$.
Use the individual mode bounds on $p$ (the weaker
$2/\sqrt{d_\eta}$ suffices at even conductor),
$D/i(D)>2$ for $i\ne0$ and $N(D)\mid H$. In
comparing the two orders require
\[
      D/i(D)\ge E/i(E),\qquad
          l\mid H\ \Longrightarrow\ l\mid N(D)
                       \quad(l\ \text{prime}).
\]
Use Proposition~\ref{li:fields} and Corollary~\ref{li:primeexp}.
We can discard identical unit vectors $x$ in the
two calculations, since then $\alpha$ would be rational.

For a final test, at $t<5/7$ the signed pair must be
irrational. Write $m=fg$, $w=1-t$. Then
\begin{equation}\label{eq:sexlast}
 m^3\mid H,\quad m\mid L^2,\quad d\mid mw,\quad
 r=mw^2-4\in\Z_{>0},\quad r(r+4)\in d\Z^2,\quad
 d\big(|\widehat q_3|^2+3r/m\big)\le(d,4).
\end{equation}
Here $L$ is the signed scale, the subscript $3$
is the quadratic frequency, and $d\Z^2$ denotes
$d$ times an integer square. For $d\mid mw$ note
that $mw=f+g$ is the squared length of the difference
of the conjugate character rows. In a positive
conjugate use one on the right of the last inequality.
Test also
\[
        (M_{ii}-C)/L\ \text{in the ordinary order}
            \ \ge\ (M_{ii}-C)/L\ \text{in the signed order}
                         \qquad (i=2,4).
\]
Indeed these are the squared based lengths of the
same forgotten objects less one. All these classes
are self-dual since every character evaluation is
real, and each signed coefficient is the difference
of the two multiplicities whose sum gives the
ordinary coefficient.

\begin{proof}[Conclusion of Theorem~\ref{thm:sexeven}]
The positive calculation before \eqref{eq:sexlast}
leaves $(d,b,L,C,n)=(5,7,140,95,125)$ and
$(12,9,36,24,1)$. In the first case $w=9/28$,
so $r\le4/(15w^2-1)<8$. This leaves only $1,5$
at discriminant five, neither giving $w=C_0/k$
for the corresponding $C_0=1,3$ in $r+4=B C_0^2$.
In the second case even $r=2$ violates the
positive projection bound.

In the other case the scale and Fourier tests leave
$32$ signed dimensions. Comparison with the ordinary
order gives five pairs, all with $(d,b)=(12,9)$,
$t=2/3$ and the same $L,C,n$ in both orders of a
given pair. At $L=18$ the required
$r$ would give $m=9(r+4)$, $12\mid m/3$ and
$m\mid324$. The positive possibilities reduce to
$r=8,32$, both failing $r(r+4)=12u^2$.
At $L=36$ the signed quadratic coefficient in two
cases has square $1/3$, leaving no room for the
irrational pair. In the last case $L=36,C=24$ and
$M_{22}=1428$ in the ordinary order, $2292$ in the
signed order, violating the length comparison.
The field, index and scale computations, including
these final tests, are reproduced by \rankfile{checks/sextic.py}{\nolinkurl{checks/sextic.py}}, \rankfile{checks/sextic_units.py}{\nolinkurl{checks/sextic_units.py}} and \rankfile{checks/sextic_rays.py}{\nolinkurl{checks/sextic_rays.py}}
described in Section~\ref{sec:checks}.
\end{proof}
\section{Two pairs of codegrees over the golden field}
\label{sec:shortthree}
Throughout this section the ring is simple and commutative, the
category has a spherical structure and the dimension
field is $K=\Q(\sqrt5)$. We do not assume that the
spherical character is the Perron character.
Put $\phi=(1+\sqrt5)/2$, $u=\phi^2$ and write a
prime for conjugation. By Proposition~\ref{li:descent}
all formal codegrees belong to $K$.

\begin{proposition}\label{prop:shortthree}
The codegree $G=3(2+\phi)$ cannot occur twice.
\end{proposition}

Two short pairs would force a third pair of integral
vectors of the same length by the local actions at
three and five.
The last pair need not consist of character rows.

\subsection{The four short rows}
Suppose $G$ occurs twice. Its two pairs already
use $2/3$ of the reciprocal mass. Both the Perron and
the spherical orbit have length two, by
Proposition~\ref{li:fields}. Neither can be one of the short
pairs, since a nowhere zero row of length squared $G$
would give $GG'\ge8^2$ by Cauchy--Schwarz and norms.
Here and below $GG'=45$.

If the four rows are one orbit, its abelian quartic
field $L$ contains $K$ and has discriminant dividing
$45^2$ by Proposition~\ref{li:conductor}. A cyclic quartic
would have a conductor divisible by five on the faithful
characters, giving a factor $5^3$. In the biquadratic
case the conductor product leaves just $K(\sqrt{-3})$.
Write a row as
\[
            p+\phi q+\sqrt{-3}(v+\phi w).
\]
In the product integral basis all four vectors are
half-integral with $p-v,q-w$ integral.
The real and imaginary parts are orthogonal and
the character is orthogonal to its conjugate under
complex conjugation. Including the embeddings at
five gives four perpendicular vectors of squared
lengths $3/2,3/2,1/2,1/2$ in the displayed order.
For example the squared length of $p+\phi q$ is
$G/2$ and it is perpendicular to $p+\phi' q$.
The vector $p$ therefore consists of its unit entry
one and just two half entries. These are equal on
a dual pair by the congruence with the antisymmetric
$v$. Orthogonality to the Perron row forces that pair
to be invertible, contrary to simplicity.

There remain two pairs over $K$. Write their rows
at $G$ as $p+\phi q,r+\phi s$. Then $p,q,r,s$ are
orthogonal integral vectors of squared length three,
with unit entries $1,0,1,0$. At three there are
four distinct geometric residues on the four rows.
Indeed three is inert, and agreement, even across
the two pairs, would give $q\equiv\pm s\bmod3$,
impossible by orthogonality and the entries $0,\pm1$.
Within one pair use $q,s\not\equiv0$.
Each of the four rows has valuation one on its
codegree and requires a partner
(Proposition~\ref{li:conductor}). Thus all four other rows
are used, singly, and their codegrees also have
valuation one, by the block mass. On a short row the
simultaneous unit has value $u$ or $u^{-1}$, of order
four in residue. Thus all four other codegrees are
irrational and their indices are odd, where the
index of $F>F'$ is the positive $i$ with $F/F'=u^i$.

Write $D,D',H,H'$ for the remaining codegrees,
$D>D'$, $H>H'$. They are distinct. Indeed the
translated vacuum generates by simplicity. Hence
the largest eigenvalue of its forgotten class is
simple and has strictly largest index. In particular
all rows have field $K$ and all simples are self-dual.
Write $n>i$ for the two indices. By the odd index
formula of \cite[\S14]{R7}, or by dividing by
$\phi^n,\phi^i$ respectively, we have
\[
         D=3d\sqrt5\,\phi^n,\qquad H=3h\sqrt5\,\phi^i
           \qquad (d,h\in\Z_{>0}).
\]

\subsection{Local Weyl matrices}
Use the center of the given spherical structure.
Call the vacuum $P$, and the translate $P'$.
For a prime $l$ write $M_l$ for the local Weyl operator
$S_l$ compressed to the fixed space of the local
upper unipotent group, extended by zero on the
orthogonal complement. These operators at different
primes commute. In particular the compression of
$S$ to twist one is their product.

Let $A$ be any short label, with conjugate $A'$.
At five its pair is a whole residue block by the
conductor formula (Proposition~\ref{li:conductor}), since the
codegree generates the different. Thus $S_5$ fixes
$A+A'$, writing labels also for coordinate vectors.
Its action on $A-A'$ has entries in
$5^{-1/2}\Z$. Indeed use
Lemma~\ref{lem:localcolumns} and the quadratic
Galois action at five. At $A$ the numerator is
odd by the sum, since $S_5 A$ is integral at two.
The two entries at $A,A'$ are opposite.
By Lemma~\ref{li:projection} the squared norm after
compression is at most $2/5$. There is therefore
equality with no further entries, and
\[
       M_5 A=(A+A')/2+\epsilon_A(A-A')/(2\sqrt5),
                          \qquad\epsilon_A=\pm1 .
\]
At primes other than three and five the label is
fixed locally by the unit codegree criterion in
Corollary~\ref{li:support}.

At three put $b=3S_3 A$. It is integral and rational
by Lemma~\ref{lem:localcolumns}. Its sums on the
four three-blocks of induction are three on its
own and zero elsewhere, by local invariance.
If $x=b_A$, the squared norm on local twist one
is at most $3+2x$. Indeed the first local twist
moment is $3x$ by the modular relation at three
and a nontrivial three-power root has mean at least
$-1/2$. We have $x\ne3$, since otherwise $S_3 A=A$
would exclude factors of three from its global
column, contrary to Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.

Now $S_{P,A}$ is $1/G$ or $1/G'$. Compute this entry
on the compression $M_3M_5 A$. On our labels $M_3$
is symmetric, since the local diagonal at $-1$
fixes them and the local transvection formula is
symmetric. Also its entries are unchanged under
simultaneous conjugation of the labels, since the
diagonal at five commutes with the local action at
three. Thus
\[
    \{3(M_3)_{P,A},\,3(M_3)_{P,A'}\}=\{0,1\}.
\]
Indeed the sum is one and the difference is a sign
by comparing the two coefficients in $K$.

Name the short label partnered with $P$ by $B$.
Since $3-x$ is nonzero it must be one here.
Choose $A$ in the other pair with $b_P=1$ and write
$J$ for its partner. Then $b_B=-1$ and
$x^2+(3-x)^2+2\le3+2x$, giving $x=2$.
Equality excludes all other local twist-one entries.
Symmetry gives the same saturation for $B$, and
the block sums give
\[
 3M_3 A=2A+P+J-B,\qquad
 3M_3 B=2B+P+J-A .
\]
For the second equality use the sum on $\{A,J\}$.
Since $P+B,J+A$ are fixed, putting $w=P+J$ gives
\[
           3M_3 w=w+2(A+B).
\]
The sign at five is the same for $A,B$ by commutation
with $M_3$ on their differences and the nonzero cross
entry (with zero at the opposite orientation).
The expression $w=3M_3 A-2A+B$ shows that $w,w'$
have the very same two by two action at five and
are fixed locally away from three and five.
Taking the vacuum entry of $S w$ now gives
\begin{equation}\label{eq:shortthree}
 \frac1{f_P}+\frac1{f_J}
       =\frac16(1\pm1/\sqrt5).
\end{equation}

\subsection{Recovering a third orthogonal pair}
By conjugating the relation if necessary, take
the reciprocal on the Perron pair to be $1/D$.
Then the other is $1/H'$. Indeed with $1/H$ we
would have a positive weighted mean of $u^n,u^i$
equal to $u^{\pm1}$ on dividing the conjugated
equation by the given one. Thus
\[
          \phi^{-n}/d+\phi^i/h=\phi^\epsilon,
                               \qquad \epsilon=\pm1 .
\]
Write $F_j$ for Fibonacci numbers. Taking the conjugate
and eliminating one term gives
\[
              d=F_{n+i}/F_{i-\epsilon},\qquad
              h=F_{n+i}/F_{n+\epsilon}.
\]
Here $i=\epsilon$ is impossible by the same equations.
By the Fibonacci gcd formula $n+\epsilon$ divides
$n+i$ (if the former is two use evenness).
As $n\ge i+2$, the only possibility is $\epsilon=-1$,
$n=i+2$. Thus $d=h=\phi^{n-1}+\phi^{1-n}$ and
$1/D+1/H'=1/G$.

Let $a,b$ be the rows at $D,H'$ respectively.
We claim that the vector
\[
                  t=G(a/D+b/H')
\]
is integral over $\Z$. At three and five this follows
at once since $3\nmid d$ and $5\nmid d$.
For the latter use the Lucas number formula for $d$
and reduce at $\sqrt5$. At any prime dividing $d$
we have $u^{n-1}=-1$ in residue. Hence the simultaneous
unit takes the value $-u$ at the two selected rows
and the different value $-u^{-1}$ at the opposite
two. The four short rows are isolated there since
their codegrees are units. The selected sum is
therefore a union of residue blocks and the assertion
follows by idempotent lifting, or the character formula
for the idempotent sum.

The vector $t$ is perpendicular to $p,q,r,s$.
It has unit entry one and squared length $G$, and is
perpendicular to $t'$. Writing $t=p_1+\phi q_1$
gives another pair of perpendicular integral vectors
of squared length three. Moreover the Perron row
has dot product $G$ with $t$ and zero with $t'$.
Its projection onto this new plane is precisely $t$.

To see the contradiction, $p,r$ each have two tail
signs, opposite by positivity and absence of lines.
They share exactly one tail position, with opposite
signs there. Thus a vector orthogonal to them and
zero at the unit is constant on the three positions
of their tail union. The vectors $q,s$ vanish on
these positions since otherwise their entire support
would be there with a constant sign, contrary to
Perron orthogonality. They occupy three positions
each on the other four. They intersect in two, with
cancelling products. In the first four positions
(the unit and the tail union), the unique vector
orthogonal to $p,r$ with unit entry one and least
length has tail entries a permutation of $-1,0,1$.
This already has squared length three, so it is $p_1$.

If $q_1$ uses the first four positions it is constant
of modulus one on the three tails. Hence the Perron
row on them has the values $-1,0,1$ shifted by
$\pm\phi$, impossible. Otherwise it lies in the
last four positions. There, three orthogonal sign
vectors of squared length three have distinct omitted
positions, and a fourth perpendicular vector of that
length completes them. Indeed take the signed minors
divided by three, or use the column norm identity
to see that its entries are $0,\pm1$. Where this
fourth vector vanishes the Perron value must be
$\pm\phi$. This too is impossible. A simple of dimension
$\phi$ forces a Fibonacci object by
the dimension argument in the proof of
Theorem~\ref{thm:fibquadodd}
($XX^*=1+Y$ with $Y$ self-dual of dimension $\phi$).
This proves Proposition~\ref{prop:shortthree}.
\hfill$\square$

\subsection{The same two pairs before spherical descent}

\begin{proposition}\label{prop:shortthreeup}
Proposition~\ref{prop:shortthree} holds without
assuming the existence of a spherical structure.
\end{proposition}
\begin{proof}
Suppose there is no such structure. The argument
on the ordinary order preceding the local calculation
is unchanged. In particular all simples are self-dual,
$n$ is odd and
\[
           k_D>3F_n
\]
since the reciprocal mass left by the two short
pairs is $1/3$.

By dyadic transfer (Theorem~\ref{li:transfer}) all
four short rows have matching signed rows. They are
distinct scalar characters, so together with the
two spherical characters they exclude a matrix block.
The spherical characters are distinct from the short
rows by the same nowhere-zero test as before.
Each lift is self-dual, since the two lifts have
opposite nonzero dimensions, so all signed rows
are real. In the signed order the four short rows
are two pairs over $K$ by the field argument above.
The proof that their reductions at three are all
distinct used only the orthogonal vectors of length
squared three. Thus the four other signed labels are
their partners and have odd indices. Even if two
pairs have the same index, the other labels consist
of the dimension pair over $K$ and a second pair
over $K$.

We explain why the local calculation at three and
five applies to these signed labels. In the center
of the sphericalization denote tensoring by the
central sign by $J_0$. Use $Y^-=(Y-J_0Y)/\sqrt2$
for a signed label. For each short signed $A$ we have
\[
                   S_2 A^-=A^- .
\]
Indeed $A$ and its matching ordinary label form a
dyadic block of two labels upstairs. Their sum is
fixed by the dyadic group by Theorem~\ref{li:invariance}.
The projection to the signed minus space commutes
with $S_2$. To see this, $S$ exchanges the permutation
$J_0$ with the diagonal of the sign character, by
Verlinde. Both have eigenvalue $-1$ on this space.
Odd local actions preserve the joint eigenspaces
since upper unipotents of even parameter commute with
both involutions, and likewise their lower conjugates.
Thus the same exchange holds for $S_2$. The stated
projection of the fixed sum is $A^-/\sqrt2$.

For the signed vacuum $P$, the entry
$\langle P^-,S A^-\rangle$ is $1/f_A$ by the
sign identities of \cite[\S2.3]{R7}. The dyadic factor
can be omitted on $A^-$, so this entry is precisely
the $P,A$ entry of the product of odd local Weyl
matrices. Indeed these commute with $J_0$ and
preserve the dyadic twist, opposite on $A,J_0A$.
For the odd local calculations the extra factor
two in the upstairs codegrees is a unit. The blocks
at three and five lie wholly on the signed side
since the two orders separate at odd primes.
It follows that the arguments for $M_3 A,M_3 B$
and $M_5 A$ apply verbatim. For the last entry
on $w=P+J$, the same omission of the dyadic factor
holds on $w^-$ by the formula
$w=3M_3 A-2A+B$ and commutation. This proves
\eqref{eq:shortthree} for the two remaining signed
pairs.

Write $a\ge b$ for their odd indices. If the two
terms of \eqref{eq:shortthree} are both reciprocals of
larger members after simultaneous conjugation, the
weighted mean argument above forces $a=b=1$.
Writing their scales as $3h,3l$, the sum gives
$1/h+1/l=1$, so $h=l=2$. This is impossible as
$k_D>3F_n\ge6$ and $N(D)\mid N(E)$.
In the opposite orientation the Fibonacci formulas
above hold with $a,b$ in place of $n,i$.
For $a=b$ and $a-\epsilon,a+\epsilon>0$ the even
integer $a+1$ would divide $2a$, impossible unless
$a=1$ (where one of the denominators vanishes).
Thus $a=b+2$ and both scales are $3L_{a-1}$.
But $n>a$ since the translated vacuum generates the
sphericalization. Indeed it generates downstairs and
otherwise the subcategory upstairs would furnish
a spherical section, as in \cite[Corollary~12.3]{R7}.
Consequently $n\ge a+2$ and
$F_n\ge F_{a+2}> L_{a-1}$, again contradicting
$N(D)\mid N(E)$.
\end{proof}
\section{Four irrational pairs in quadratic degree}
\label{sec:golden}

\begin{theorem}\label{thm:golden}
A simple commutative rank-eight Grothendieck ring
of quadratic dimension field, admitting a spherical
realization, has a rational formal codegree.
\end{theorem}

\subsection{The field and the small pairs}
Suppose all four pairs move, that is, all eight
codegrees are irrational. The grading is trivial and
the norm of $D$ even by the previous classifications.
Write $c$ for the field discriminant. Use the notation
$T_j,B_j,C_j$ of \cite[\S12]{R7} for a pair
$F>F'$ of index $j$, so
\[
 T_j=F/F'+F'/F,\quad T_j+2=B_jC_j^2,\quad
 w_F=1/F+1/F'=C_j/k,\quad N(F)=B_j k^2
\]
with $B_j$ squarefree. The largest index occurs
once, at $D$, since the translated vacuum generates.
In particular it is at least two. Denote it by $n$.
Choose a spherical structure and maximize its global
dimension $E$ by transport.

By the twist-one projection bound
(Lemma~\ref{li:projection}) on the normalized difference
of the two vacuum translates, with
$\rho_j=(T_j-2)/(T_j+2)$,
\[
       c\sum \rho_j w_F^2\le1,\qquad
       c\le3/\rho_1+1/\rho_2.
\]
The second inequality uses $\sum w_F=1$. At $8,12$
the first traces are $6,4$ respectively, giving
strict contradictions. At $c\ge13$, $T_1\ge5$
and the same holds. Thus $c=5$. The generator of
the positive units is $u=\phi^2$.

Denote a pair by $(j,k)$, meaning
\[
 F=k\phi^j\begin{cases}\sqrt5& j\text{ odd},\\1&j\text{ even}.\end{cases}
 \qquad w_F=\frac{C_j}k,\qquad
 d_F=\sqrt5(1/F'-1/F).
\]
With $F_j,L_j$ the Fibonacci and Lucas numbers,
$(C_j,kd_F)$ is $(F_j,L_j)$ at odd index and
$(L_j,5F_j)$ at even index. At even index $5\mid k$
by the field discriminant, including repeated pairs
by the discriminant tower (Proposition~\ref{li:conductor}).
We have $k>C_j$ and $|d_F|<1$. The only remaining
possibility below $k=3$ is $(1,2)$, necessarily
unrepeated. Its row is $a+\phi b$ for perpendicular
integral vectors of squared length two, with unit
entries $1,0$. Orthogonality of $a$ to the Perron
row gives a nonidentity line. We may also discard
two occurrences of $(1,3)$ by
Proposition~\ref{prop:shortthree}.

\subsection{Fourier and indicator bounds}
Let $\nu$ be the second indicator vector. For each pair
use $x_F=\chi_F(\nu)$, taking its mean over the fiber
when necessary. Put
\[
 y_F=x_F/F,\quad Q_F=y_F+y_F',\quad
 b_F=\sqrt5(y_F'-y_F),\qquad
 R_F=F y_F^2+F'(y_F')^2 .
\]
All conjugations here are in $K$. The following
are the estimates of \cite[\S14]{R7}, on normalized
fiber sums if the pair repeats:
\begin{align}
 \sum Q_F=1,\quad \sum Q_F^2\le1,\quad
          \sum R_F\le8,\qquad &\sum d_F^2\le1,
                                                 \label{eq:golds}\\
 \sum(h d_F+b_F)^2\le C^2\qquad&
       (h,C)=(0,1),(2,2),(4,3).                 \label{eq:goldd}
\end{align}
Indeed the columns of $S,V=ST^2 S$ from the vacuum
to induction have entries $1/F,y_F$. The entries
of $V$ belong to $K$ by symmetry and integral
second rotation traces on twist-one insertions.
Project their sums and differences as in
\cite[\S14]{R7}. The other two tests follow by
inversion at the unit and the squared norm of $\nu$.
They use no positivity of the spherical structure.
If $k$ is odd, dyadic isolation gives $y_F=1/F'$.

For a fiber of size $m$, let $p+\phi q$ be
$\phi^{-\lfloor j/2\rfloor}$ times the sum of its
rows. This is defined over $\Z[\phi]$ by Galois
invariance over $K$. Its unit entry is
$m\phi^{-\lfloor j/2\rfloor}$. By orthogonality,
\begin{equation}\label{eq:goldgram}
 \big(\|p\|^2,\|q\|^2,(p,q)\big)=
 \begin{cases}
   m(k,k,0)&j\text{ odd},\\
   m(3k/5,2k/5,-k/5)&j\text{ even}.
 \end{cases}
\end{equation}
The possible values $i=(p,\nu)$ obey
$i\equiv \|p\|^2\bmod 2$ and
$(i-p_0)^2\le7(\|p\|^2-p_0^2)$, and similarly
for $v=(q,\nu)$. Indeed both vectors are constant
on dual pairs. Thus the two integers $i,v$ give
a short list for $x_F=\phi^{\lfloor j/2\rfloor}(i+\phi v)/m$.
For a repeated pair the computation allows the
weaker bound $(i-p_0)^2\le7(m\|p\|^2-p_0^2)$,
and likewise for $v$.

\paragraph{Bounds for the three smaller pairs.}
Order the four pairs by increasing larger member $F$.
The last is the Perron pair by Perron domination.
When $l$ pairs remain and their larger members are
at least $1/P$, put
\[
       r=1-\sum_{\rm fixed} w_F,\quad
       z=1-\sum_{\rm fixed} Q_F,\quad
       R=8-\sum_{\rm fixed} R_F .
\]
Cauchy--Schwarz gives $z^2\le rR$ and
\begin{align}
 \sum_{\rm fixed}d_F^2+5(r-2lP)_+^2/l&\le1,
 \qquad \sum_{\rm fixed} Q_F^2+z^2/l\le1, \nonumber\\
 |hr+z|&\le
 \sqrt{l(C^2-\sum_{\rm fixed}(h d_F+b_F)^2)/5}
                +2hlP+2\sqrt{RlP}.                  \label{eq:goldloss}
\end{align}
Here $x_+=\max(x,0)$. In the last inequality replace
$1/F'-1/F$ by $w_F-2/F$ and use
$\sum_{\rm remaining}|y_F|\le\sqrt{RlP}$.

The second member in our ordering is below $1200$.
Indeed with none fixed the last bound at $(4,3)$
excludes all four above that cutoff. With one fixed,
use $z\ge0$ and the first bound, testing the $615$
possibilities below $1200$ for that pair.
Next suppose the third member is at least $10000$.
Test the two fixed pairs with the bounds just given
including \eqref{eq:goldgram}. No choices remain.
In particular there is no unbounded search over the
three complementary pairs.

\subsection{The index at the Perron row}
Here and in the remainder of the proof the arithmetic
is supplied in \rankfile{checks/golden.py}{\texttt{golden.py}}. Write
$Z=(n,k_D)$ for the Perron pair. Retain the ordered
triples of smaller pairs under the two cutoffs.
Use \eqref{eq:goldloss} with none fixed and
$(h,C)=(4,3)$, then the first bound with two and
three fixed, using the reciprocal of the last fixed
member as $P$ for these last two tests.
There are $16122$ triples. Put
\[
   L=\operatorname{lcm}_{\rm triple} k,\qquad
   s=1-\sum_{\rm triple}w_F,\qquad M=Ls.
\]
We have $L\le30030$, $s\ge1/105$, all three indices
at most eight, and $k_D=LC_n/M$.

If the three pairs are distinct, the sum of all
four indices is even. Indeed the rational algebra is
$K^4$ and the regular discriminant has squareclass
$\prod N(F)$ by Proposition~\ref{li:conductor}. In all cases
use the integral unit $W$ from the translated vacuum.
For $P_0(t)=P_1(t)=1$ and
$P_{a+1}(t)=tP_a(t)-P_{a-1}(t)$, require
\[
        \tau(W^a)=\sum w_F P_a(T_j)\in\Z
                         \qquad (2\le a\le6).
\]
This follows by pairing the two eigenvalues
$u^{\pm j}$ with weights $1/F,1/F'$.

Let $\epsilon_j=0,1,-1$ according as $j\equiv0,1,2$
modulo three. At two $u$ has order three in residue.
The dyadic block moment \eqref{li:moment}, applied to the
unions specified by the residues of $W$, gives
\begin{equation}\label{eq:golddyad}
       \sum_{3\nmid j}(Q_F-w_F)=0,\qquad
               \sum\epsilon_j(b_F+d_F)=0 .
\end{equation}
Indeed inverse Frobenius exchanges the two weights.
If $3\nmid n$ these identities and $\sum Q_F=1$
give both Perron entries. In particular
$x_D\in 2\Z[\phi]$, since $x_D^2\equiv D\bmod2$
by duality and $k_D$ is even.

For $n\le60$ test the index and energy bounds,
integrality of $k_D$, the displayed moments, and
the condition that some codegree $E$ is divisible
by all the others. This last condition comes from
induction in the spherical category. On the $588$
resulting choices test the indicator conditions
\eqref{eq:golds}--\eqref{eq:goldd} using
\eqref{eq:goldloss} with $l=1$ when $3\mid n$,
and impose \eqref{eq:golddyad}.

For $n>60$ we have $D>10^{25}$, so only $D$
can be $E$ by norm divisibility. Moreover $3\mid n$.
Indeed otherwise $y_D+1/D$ belongs to
$(5L)^{-1}\Z[\phi]$ by the dyadic sum on its block
union, replacing $1/D'$ by $s-1/D$. The other
terms are sums over whole fibers, so their
denominators divide $5L$. Its conjugate has modulus
below four, while at the given place its modulus
is at most $\sqrt{8/D}+1/D$. The norm forces zero,
contradicting the evenness of $x_D$.
For each parity, try the residues of $T_n$ with
$3\mid n$ independently at the maximal prime powers
in $L$. The trace recurrence has determinant one
so we stop on return to the initial pair.
Require the integral moments after multiplication
by $L$ modulo each of these prime powers.
Apply \eqref{eq:goldloss} with $l=1,P=10^{-25}$
and \eqref{eq:golddyad}.

The long range leaves only odd $n$ and the following
triples, displaying the two indices of each pair
as $(j,k)$:
\[
 \begin{array}{ccc}
 (1,3)&(1,5)&(3,k),\quad k=5,7,8,10\\
 (1,3)&(1,7)&(3,5).
 \end{array}
\]
In the finite range the \rankfile{checks/expected.txt\#L551-L553}{transcript} lists $19$ choices
including nine for the first triple with $k=5$.

\subsection{Closing the remaining spectra}
\paragraph{Positivity.}
In every finite choice allowing $E\ne D$, all pairs
after deleting the Perron and spherical pairs have
index one, checked in the calculation. Here is the
two-column argument of \cite[proof of Theorem~13.1]{R7}
in this case. Let $X,Y$ be the forgotten labels of
the Perron character and its conjugate, and $e,e'$
the spherical rows. Put $\alpha=E/D$, $a=N(\alpha)$,
$t=1/E+1/E'$. All evaluations of $X$ are totally
positive algebraic integers, by symmetry and the
Perron character. In its unit coefficient the
spherical rows contribute $s$, while the two
Perron rows contribute
\[
     \frac{\FPdim X+\FPdim Y}{D}
            \ \ge\ \frac{e'(X)+e(Y)}{D}=a t.
\]
Each remaining pair contributes at least its mass,
grouping equal codegrees and matching conjugate
evaluations. For a nonunit evaluation use
$2\sqrt2>\sqrt5$ after multiplying by $\sqrt{N(F)}$,
and for a positive unit use
$\phi^{2j-1}+\phi^{1-2j}\ge\sqrt5$.
Thus $1\ge s+at+1-s-t$. This forces equality
and $\FPdim X=e'(X)=\alpha'$, irrational since
$0<\alpha<1$ is integral over $\Z$. The two
characters agree on every simple appearing in any
power of $X$ by equality in Perron domination.
Since $X$ is self-dual and generates by simplicity
this is impossible. We may therefore use a positive
conjugate. This already disposes of the triple
$(1,3),(1,4),(1,12)$ with $Z=(3,6)$, which
does not allow $E=D$.

\paragraph{Three distinct pairs.}
Make the three pairs of integral vectors in
\eqref{eq:goldgram}, with $m=1$, perpendicular
across the pairs, up to simultaneous signed
permutations of the seven tails.
Let $P$ be the complementary orthogonal projection,
$H=LP e_0$ where $e_0$ denotes the unit coordinate,
and $v$ the primitive integral direction of the
line in the complement with unit entry zero.
Then $H$ is integral by the displayed Gram matrices
and $H_0=M$. In the remaining choices here $n$ is
odd. In this plane the Perron vector has the form
\begin{equation}\label{eq:goldheight}
       d_X=\frac{H_X+b_X\phi^n}{M},
              \qquad b=\pm M v/\sqrt{s(v,v)}.
\end{equation}
Indeed the component along $H$ is $H/M$ by its
unit entry, with squared norm $1/s$. Subtract
this from $D=(1+\phi^{2n})/s$.
No tail coordinate of $v$ vanishes, since a rational
nonunit dimension would contradict simplicity of the
Perron eigenvalue for its generating object.

The $b_X$ are integral on all remaining frames by
direct substitution. By \cite{BSP}, $d_X\mid D$.
This gives the useful bound
\[
           d_X\ \mid\ L(H_X^2+b_X^2),
\]
by multiplying $D$ by $M b_X^2$ and subtracting
a multiple of $M d_X$. For the long range, in each
frame some $X$ satisfies
\[
    |H_X b_X| L_{61}-|H_X^2-b_X^2|
                    > M^2 L^2(H_X^2+b_X^2)^2 .
\]
This contradicts the bound by taking norms in
\eqref{eq:goldheight}. In the finite range check
integrality and divisibility in \eqref{eq:goldheight}
directly. All $44$ frames with nonvanishing tails
in this range fail.

\paragraph{Repetitions.}
The remaining finite spectra have $Z=(3,6),(4,20)$
or $(5,20)$. List $d_X=a+b\phi$ of positive trace
with $b>0$, $d_X\ge2$, dividing $D$, subject to
the two inequalities $d_X^2<D$, $(d_X')^2<D'$.
Indeed $XX^*$ generates for a nonunit $X$, giving
$|d_X'|<d_X$ by the Perron eigenvalue, and the only
possible value in $(1,2)$ is $\phi$.
Require the seven values to have squares summing
to $D-1$ and norms summing to $-1$. This leaves
respectively zero, zero and nine multisets.

In the last case all three smaller pairs are
$(1,4)$. The indicator test above gives
$(i,v)=(4,2)$ on their sum. Thus $Q_D=0$ and
\eqref{eq:golddyad} gives $b_D=1/5$, so
$x_D=-2\phi^5=-6-10\phi$. Try the signs
$0,\pm1$ on the tail, permitting zero only on a
repeated dimension. In the $76$ choices giving
$x_D$ the vector $p$ of \eqref{eq:goldgram}
must have unit entry three and three tail signs
by its squared length twelve. None gives both
$(p,\nu)=4$ and $(p,d)=0$. This finishes the
proof of Theorem~\ref{thm:golden}. \hfill$\square$%

\section{Four moving pairs before spherical descent}
\label{sec:fourfold}

Consider a simple commutative ring in rank eight
with $K=\Q(D)$ quadratic and with all eight formal
codegrees irrational. In view of
Theorem~\ref{thm:golden} we may assume the realization
has no spherical structure. Use the ordinary and
signed orders of the sphericalization, and write
\[
 c=\disc K,\qquad s=\Tr_K(1/D),\quad t=\Tr_K(1/E).
\]
Maximize $E$ by transport. By \cite[\S12]{R7}
the unit $W$ obtained by forgetting the translated
vacuum has eigenvalue $F/F'$ on each of the two
orders at codegree $F$. Its ordinary Perron index
$n$ is strictly larger than each other index in
either order, as in the proof of
Proposition~\ref{prop:shortthreeup}.
For a moving pair put
\[
 w_F=1/F+1/F',\qquad \delta_F=1/F'-1/F>0,
 \qquad \delta_F^2=\rho_j w_F^2.
\]
We use the index notation of Section~\ref{sec:golden}
also for a pair with equal rational codegrees, at
$j=0$ and $\rho_0=0$. In particular the spherical
pair has index $e\ge0$. There can be one signed matrix
block of degree two. Its codegree is rational by
uniqueness.

\subsection{A lower bound for the signed mass}
\begin{proposition}\label{prop:fourmass}
The fields have discriminant $5,8$ or $12$. There
is a positive absolute lower bound for $t$.
\end{proposition}
The issue in extending the rank-seven argument for
$t$ is that the term $1/7$ in \cite[(12.4)]{R7}
becomes zero here. We use the equality case of
the underlying operator estimate.

Write $Z$ for the signed second indicator class
of Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. On the signed
induction labels use
\[
 y_A=\chi_A(Z)/f_A,\qquad Q_A=y_A+y_A',
\]
where $\chi_A$ on a central class is the scalar
even for a matrix block. The $y_A$ are in $K$
by the inserted-indicator formula at the signed
vacuum and symmetry, exactly as for
\cite[Lemma~7.1]{R7}. Indeed the character trace
divided by its dimension is this scalar, and
centrality follows from the induction formula for
the indicator class upstairs. In particular
$|y_A|\le\sqrt{8/f_A}$ by the based trace norm.
For a conjugate pair $F,F'$ put
$\epsilon_F=y_{F'}-y_F$, pairing the evaluations
by conjugation if there are repetitions.

Put $O=\sum_R\delta_F^2$ over the four ordinary pairs.
Projection gives
\begin{equation}\label{eq:fourenergy}
 c O\le(c,2),\qquad
 c\left(2O+\sum_T\delta_F^2\right)\le4,\qquad
 \frac{a^2}2 O+
 \sum_T(a\delta_F/2+\epsilon_F)^2
 \le
 \begin{cases}
   9/5& c=5,\ a=4,\\
   4/c& c=8,12,\ a=2 .
 \end{cases}
\end{equation}
Here the signed sums may retain just the moving
scalar pairs. Use Theorem~\ref{li:fourier}
on the vacuum difference, keeping these coordinates
and discarding any others. By Cauchy--Schwarz
$O\ge1/(3/\rho_1+1/\rho_2)$. This already gives
the field list. At odd $c\ge13$ use $T_1\ge5$,
and at even $c\ge24$ use $T_1\ge\sqrt{c+4}$.

\begin{lemma}\label{lem:fourboundary}
If $t\to0$ along a sequence, then on every
signed label $A$ outside the spherical pair
of module dimension $m_A$ we have
\[
                Q_A+2\Tr_K(1/f_A)\longrightarrow m_A .
\]
\end{lemma}
\begin{proof}
In the modular representation of the center of
the sphericalization use the signed minus vectors
of Proposition~\ref{prop:shortthreeup}. Let $x$
be the unit vector on the sum of the two spherical
minus vectors. The vector
$w=\sum_A m_A A^-$ has squared norm eight and is
fixed by $S,T^2$ and the diagonals. This follows
from induction of the unit and the central sign as in
Proposition~\ref{li:constant}, retaining their multiplicities.
For clarity, the signed minus coordinates of $Sx$
and $Vx$ are
$\Tr_K(1/f_A)/\sqrt2,Q_A/\sqrt2$, respectively,
where $V=ST^2S$. For the first use the induction
character formula upstairs with codegree $2f_A$.
For the second use the insertion at the unit as in
\cite[Lemma~7.1]{R7}. The two lifts contribute
equally, and the entry with insertion at the central
sign is zero since it is absent from the square
of any lift. Conjugation of the vacuum acts on
the entries at twist one by integral rotation
traces, and preserves the zero entries at twist
minus one after division by $i$.

Compress the Hermitian part of $I+V+2S$ to the
joint fixed space of $T^2$ and the diagonals.
It defines an operator $0\le B\le4I$ by
\eqref{li:forms}. The signed minus
coordinates just given are real and invariant under
the diagonal permutations of the target.
More explicitly the coordinates before taking
the sum over the spherical orbit transform by
Galois, so their traces are constant on each
orbit. Also the Hermitian part gives the same
coordinates since $S,V$ are symmetric and the
vectors are real. Hence
\[
   \langle x,Bx\rangle=1+2t+Q_E\longrightarrow1,\qquad
   \|Bx-4\operatorname{pr}_{w}x\|^2
             \le4(2t+Q_E)\longrightarrow0 ,
\]
using $\|\operatorname{pr}_{w}x\|^2=1/4$ and $Bw=4w$.
Reading off the other coordinates proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fourmass}]
Suppose $t\to0$. After passing to subsequences
take the field fixed and the larger member of each
signed pair either bounded and fixed, or tending to
infinity. By Lemma~\ref{lem:fourboundary} no rational
codegree off the spherical pair can tend to infinity.
In a moving pair with unbounded larger member the
smaller one stays bounded by the same argument.
There must be such a pair $J,J'$ outside $E,E'$.
Indeed if all other codegrees were fixed their
reciprocal contributions to the unit coefficient
would sum to one already, although $t>0$.

Take $w_J\to r$. We have $\delta_J\to r$ and
$\epsilon_J\to1-2r$ since $y_J\to0$.
At $c=8,12$ the second and third bounds of
\eqref{eq:fourenergy} give
\[
          2\limsup O+\max\{r^2,(1-r)^2\}\le4/c ,
\]
impossible by the lower bound on $O$.
At five, $2\delta_J+\epsilon_J\to1$, so
$J$ is the only such pair and $\limsup O\le1/10$.
All signed codegrees other than the two pairs are
therefore fixed. In particular $t+w_J=r$ exactly.

On the ordinary side $D$ tends to infinity by
Perron domination, and $n$ tends to infinity. Indeed
bounded $n$ would bound every
ordinary index. All four masses would then be
fractions with bounded numerators of sum one,
so the denominators would also be bounded.
There must be at least two ordinary pairs of
index one. Otherwise Cauchy--Schwarz gives
$\liminf O\ge1/(1+5+2\cdot9/5)>1/10$.
In fact the three supplementary pairs are bounded.
If another larger member tends to infinity it costs
the square of its limiting mass, also when this
mass is zero. With only one further pair of
index one the same Cauchy bound applies in the
limit. With two, their masses are at most $1/3,1/4$
in decreasing order, by simplicity and
Proposition~\ref{prop:shortthreeup}.
Hence
\[
 \liminf O\ge \min_{0\le x\le1/3,\ 0\le y\le1/4}
                 \big((x^2+y^2)/5+(1-x-y)^2/2\big)>1/10 .
\]
Thus $s$ too is fixed.

Call an index active if it is prime to three and
put $\xi_j=0,1,-1$ according to $j=0,1,2$ modulo
three. The two orders have equal numbers of active
pairs, by the characteristic polynomial of $W$ at
two. The sums over active pairs of $w_F$ and of
$\xi_j\delta_F$ also agree. Indeed apply dyadic
transfer to the two nontrivial residues of $W$ and
take the sum and difference. Each active pair
consists of scalar characters. Keep all residues
of the indices fixed along the subsequence.
Multiply the second equality by $\sqrt5$ and take
limits. The contributions from fixed pairs are
rational, while $\delta_D\to s,\delta_J\to r$ and
$\delta_E\to0$. Hence $\xi_n s=\xi_j r$ for $j$
the index of $J$, and the fixed contributions match
exactly. If nonzero then $s=r$, which is impossible:
\[
      \delta_D>\delta_E+\delta_J
\]
by $s=t+w_J$ and strict maximality of $n$. Therefore
both indices are inactive. The first mass equality
now forces $e$ inactive too, since $t$ is positive
and tends to zero.

There are at least two active ordinary pairs, hence
exactly two on each side by the room on the signed
side. Thus the ordinary active mass is at most
$1/3+1/4$. On the signed side the two active
$Q_F$ sum to the active mass by the dyadic moment
of Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. Here the four
remaining signed rows are scalar, so both orders
are commutative. Lemma~\ref{lem:fourboundary}
then gives active mass $2/3$ in the limit, the
required contradiction.
\end{proof}

\subsection{At most two unbounded pairs}

We use the following convention on the signed side.
Besides the spherical pair, group conjugate moving
codegrees in pairs. At a rational codegree, a
nonrational evaluation on the forgotten Perron label
can also be grouped with its conjugate, with index zero.
Indeed these evaluations belong to $K$, and Galois
preserves the codegrees. We may include any pair of
equal static codegrees in this convention. The unique
possible matrix block, if present, has rational
evaluations on this label by uniqueness.

\begin{lemma}\label{lem:fourlarge}
Along any sequence with $n\to\infty$, pass to a
subsequence on which every rational codegree and the
larger member of every irrational pair are each fixed
or tend to infinity. At most one supplementary signed
pair of the above kind can have its larger codegree
tending to infinity.
\end{lemma}

\begin{proof}
Write $D=k_D P_n,E=kP_e,q=k/k_D$ and $\alpha=E/D$.
Here $P_j=(1+u^j)/C_j$ with $u$ the least totally
positive unit greater than one. By the simultaneous
induction identities \cite[\S12]{R7},
\[
 0<\alpha<1<\alpha',\qquad N(\alpha)=q^2B_e/B_n,\qquad
 \frac ts=\frac{1+u^{-e}}{\alpha'(1+u^{-n})},
 \qquad \alpha'/\alpha=u^{n-e}.
\]
Proposition~\ref{prop:fourmass} bounds $\alpha'$, so
we may take $\alpha$ and the positive gap $n-e$ fixed.
In particular $e\to\infty$. Write $s,t,O$ also for
their limits on a subsequence. Then $t/s=1/\alpha'$
is irrational. With $r=1/\rho_1$ we have
\begin{equation}\label{eq:fourlim}
 O\ge s^2+(1-s)^2/(3r),\qquad
 t<g s,\qquad
 \begin{array}{c|ccc}c&5&8&12\\\hline
 r&5&2&3\\
 g&.382&.293&.268
 \end{array}
\end{equation}
by the even and odd gap estimates of \cite[\S12]{R7}.
Indeed $\alpha'\ge u$ for an even gap, and
$(\alpha')^2\ge B_1u$ for an odd gap, with
$B_1=5,2,6$ respectively.

Suppose there are two such supplementary pairs.
The signed order is commutative. Use the three
unbounded pairs including $E$ and denote the total
mass of the remaining two rows by $1-x$. On the
three pairs $\delta_F\to w_F$ and $\epsilon_F\to Q_F$,
where the right sides denote limits. This includes
index zero with limit mass zero. The last two rows
are either a moving pair or two static rows. In the
latter case both are even, since the ordinary side
has no static row and odd codegrees match by dyadic
transfer (Theorem~\ref{li:transfer}). Neither can be
two, since $s=1/2$ would follow by
\cite[Lemma~2.7]{R7} on two-rows, contrary to
\eqref{eq:fourlim} and \eqref{eq:fourenergy}.
We will use also
\begin{equation}\label{eq:fourQ}
       \sum Q_F+\sum_f b_f/f=1,\qquad
       \sum Q_F^2+2\sum_f b_f^2/f^2\le1 ,
\end{equation}
when the last two rows are static with codegrees
$f$ and values $b_f$ on $Z$ rational. The sum is by
the unit coefficient and the bound by projecting
$V$ on the normalized sum of the two vacuum labels.

\paragraph{Discriminant five.}
The signed projection bound of Theorem~\ref{li:fourier}
is $\sum_T\delta_F^2\le1/5$.
A fourth moving pair of index at least two would give
a lower bound $1/(3+9/5)>1/5$. At index one its mass
$z$ satisfies $z^2/5+(1-z)^2/3\le1/5$, hence
$z>1/4$, with equality excluded since $t<.172$.
At scale two the unrepeated pair over $K$
has the two integral vectors $p,q$ in
\eqref{eq:goldgram}, each of squared length two.
Consequently $(p,Z)=0,2$ and $(q,Z)=0,\pm2$.
Indeed the two rows are real and $p,q$ are
constant on dual pairs. By the character formula
\[
   Q_F=(p,Z)/2,\qquad
   \sqrt5\epsilon_F=\big((p,Z)-2(q,Z)\big)/2 .
\]
The second equality uses $1/(2+\phi)=(3-\phi)/5$
and $\phi/(2+\phi)=1/\sqrt5$.
If $Q_F=1$, projection on the vacuum sum is
saturated. As in the argument at the end of
this proof, applying $S$ to the image under $V$
makes both masses $s,t$ have bounded denominators.
Indeed the two target codegrees have fixed norms.
This contradicts irrationality of the limiting ratio.
Thus $Q_F=0$, and $\epsilon_F=0$ by the bound
$\sum_T\epsilon_F^2\le1/5$ of
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. The other three pairs
in the limit then have $\sum(2\delta_F+\epsilon_F)=2$
by the unit coefficient. This contradicts
$9/5\ge8O+1/5+4/3$.
Thus the scale is three. Here $Q_F=1/3$ by odd
isolation. Consequently the last inequality of
\eqref{eq:fourenergy} gives $9/5\ge8O+4/3$,
impossible since $O\ge1/16$.

Let the last two rows be static. Write $a$ for the
common number of active pairs on each side and $h$
for their common limiting mass. On the signed side
they are all among the three unbounded pairs. The
dyadic moment gives $\sum_{\rm active}Q_F=h$, so
\[
                  8O+9h^2/a\le9/5
\]
when $a>0$. For $a=0$ the ordinary bound already
fails since $1/\rho_3=5/4$ and
$O\ge1/(1+3\cdot5/4)>1/5$. For $a=1$, the mass and second moment on the
single active pair give $Q_F=w_F$ and
$\epsilon_F=-\delta_F$, forcing $h=0$ in the
limit. This would give $O\ge4/15$.
For $a=2$ one has
\[
       O\ge h^2/(5a)+4(1-h)^2/(5(4-a)).
\]
Substitution gives a contradiction.
For $a=3$ the spherical pair is active, so neither
static row has codegree four. Indeed a four-row
belongs to the principal geometric block at two
by Corollary~\ref{li:support} applied to the sphericalization,
where its codegree is eight. Evaluating the central
label defining $W$ would give $u^e\equiv1$ in residue.
Now $h=x\ge2/3$, again impossible since $8O\ge1/2$.

\paragraph{Even discriminant.}
If the last two rows are a moving pair, the second
bound in \eqref{eq:fourenergy} gives
\[
       4/c\ge 2s^2+2(1-s)^2/(3r)
                            +t^2+(1-t)^2/(2+r).
\]
This is false even replacing $t$ by $gs$ at its
upper end, or by $1/(3+r)$ if the latter is
smaller. In fact the two quadratic minima using
$gs$ exceed $.515,.389$, respectively, and
$gs<1/(3+r)$ by $s^2\le2/c$.

Let the two rows have even codegrees $f\le l$.
With $x=1-1/f-1/l$ the same argument now gives
\begin{equation}\label{eq:fourstat}
   2s^2+2(1-s)^2/(3r)+(gs)^2+(x-gs)^2/2\le4/c.
\end{equation}
Here $gs<x/3$. The minimum over $s$ excludes
$x\ge7/12$ at twelve and $x\ge7/10$ at eight.
Thus only $4,4$ remains at twelve. At eight the
possibilities are $6,6$ or $4,l$ with $l\le18$.
In the unequal cases $l$ is a square or twice a
square, by the regular discriminant
(Proposition~\ref{li:conductor}). Indeed the three moving
orbits, also allowing index zero on the two
unbounded supplementary pairs, need a little care
here. Neither of those two pairs has zero limiting
mass, since otherwise $(gs)^2+(x-gs)^2$ in place
of the last two terms of \eqref{eq:fourstat} already
excludes $x\ge7/12$. Thus they move. Their character
fields are $K$ unless they repeat in a quartic
orbit over $K$, of discriminant square class one
or two by the sign of the Galois permutation.
The norms of their codegrees have square class
one or two as well. This leaves $l=8,16,18$.

For $4,18$, completing the square in
\eqref{eq:fourstat} gives $.145<s<.209$, with
slack below $.0025$. Each ordinary supplementary
index is one, since otherwise $3r=6$ in the
denominator can be replaced by $4+9/8$, already
impossible. Thus each mass is the reciprocal of
an integer since $8\mid 2k_F^2$. One mass is at
least $1/3$ since $s<.209$. Its squared deviation
from $(1-s)/3$, together with the other two, costs
at least $s^2/6>.0025$, a contradiction.

For all remaining pairs $b_f,b_l$ are integers.
Indeed they are in $K$, and for a repeated codegree
at most six the field of a quadratic orbit cannot
be $K$, by divisibility of $f^2$ by $c$ and
the row difference bound $|\disc K|\le f$.
They are even since $b_f^2\equiv f\bmod2$ by
duality. Put $b=b_f/f+b_l/l$. By the third
inequality of \eqref{eq:fourenergy},
\[
      (1+x-b)^2\le 3(4/c-2O),\qquad O\ge1/(1+3r).
\]
For $6,6$ this gives $b> .86$, impossible by
\eqref{eq:fourQ} and evenness. For $4,4$ it gives
$b>.69$, for $4,8$ it gives $b>.82$, and for
$4,16$ it gives $b>.88$. Thus $b=1$ in each case,
with both ratios $1/2$ by \eqref{eq:fourQ}.

This last equality has an exact consequence, even
before taking limits. Indeed the two integers can
be taken fixed on the sequence. By equality in the
projection in \eqref{eq:fourQ}, $V$ sends the sum
of the two spherical labels to the sum of the two
static labels. Applying $S$ to this identity recovers
the $S$-column of the first sum at every induction
position, since $S^2$ is duality and $T^2$ is
trivial there. At the signed vacuum and the ordinary
Perron label these entries are $t/2$ and $s/2$.
The other side has bounded denominators by the
induction formula with $2f,2l$. So the two masses
are fixed on a subsequence, contrary to the
irrationality of their limiting ratio.
\end{proof}

\subsection{Two pairs of equal norm}

\begin{lemma}\label{lem:fourmate}
With the conventions of Lemma~\ref{lem:fourlarge},
there is exactly one unbounded supplementary signed
pair $J$ with moving codegrees or with nonrational
evaluations of the forgotten Perron label. It has
$N(J)=N(E)$ eventually. There is a fixed signed pair
of index at least two. Also
\[
  y:=\lim(t+w_J)\in\Q,\qquad
  0<y<2gs,\qquad s\notin\Q,\qquad
  O\ge s^2+(1-s)^2/(1+2r),
\]
using $s$ for the limiting mass.
\end{lemma}
\begin{proof}
Write $X$ for the forgotten ordinary Perron label
and $X^\sigma$ for the integral class obtained by
dividing the conjugate column by the unit $W$.
Their evaluations in the signed order are conjugate
totally positive algebraic integers of $K$, including
$\alpha,\alpha'$ at the spherical character.
Set $A=X-X^\sigma$ and $d=(\alpha-\alpha')^2$.
All rational evaluations of $X$ disappear from $A$.

If the asserted pair is absent, multiply
$\tau_T(A(X-\alpha'))$ by a fixed integer $L$
clearing the codegrees at all fixed pairs. We find
$Ld/E$ integral, impossible. If present, the pair
is unique by Lemma~\ref{lem:fourlarge}. Apply the
two-pair congruence \cite[Lemma~12.5]{R7} to
$E,J$ with $L$ as above. Writing $j$ for the index
of $J$ and $l=k/k_J$, the two divisibilities needed
are
\[
           l\mid Ld,\qquad
           kB_e\mid 4Ld^2(l^2 B_e/B_j-1).
\]
For clarity, only the tests with a factor $A$ or
with a factor vanishing on rational evaluations
are needed here. In the congruence obtained from
$L E\,\tau_T(A Y)$ modulo $E$, the terms away from
the two pairs are zero. This includes any matrix block.
At $Y=X-\alpha'$ the congruence divided by $P_e$
gives $l\mid Ld$. The difference of squares in
\cite[Lemma~12.5]{R7} uses $Y=1,A$ and
$Y=(X-\alpha')(A^2-h),(X-\beta')(A^2-d)$, where
$\beta$ is the value of $X$ at $J$ and
$h=(\beta-\beta')^2$. Thus it gives the second
divisibility also in the present rank.
As $k\to\infty$ we obtain $l=1$ and $B_j=B_e$.

All other signed masses outside $E,J$ have rational
limits, including zero for any unbounded static row.
Take $n-j$ fixed or tending to infinity. With
$a=N(\alpha)$ we have
\[
       \frac ys=\frac{u^{-(n-e)/2}+
                       \lim u^{-(n-j)/2}}{\sqrt a}.
\]
Both terms separately, after division by $\sqrt a$,
are below $g$ by the gap estimate, because
$B_e=B_j$ and $j<n$. Their nonzero values are in
$K$ and have strictly larger conjugates. Indeed they
are the reciprocals of the conjugates of $E/D,J/D$
when the corresponding gaps are fixed. This proves
irrationality of the ratio, hence of the limit $s$.
There must be another unbounded pair on the ordinary
side, which proves the stronger bound on $O$.

Finally $\tau_T(X)=1$, of which the spherical pair
accounts for $s$ before taking limits. Static rows
and index-one pairs each cost at least their masses
by the positive trace estimate of
\cite[(12.3)]{R7}, also on a matrix block by its
multiplicity. Since $s>y$ in the limit, some other
pair must have index at least two.
\end{proof}

\begin{proposition}\label{prop:foureven}
In the setting of this section only finitely many
Grothendieck rings have $c=8$ or $12$.
\end{proposition}
\begin{proof}
It suffices to exclude a sequence with $n\to\infty$.
Indeed bounded indices on the ordinary side bound
the four scales by the reciprocal sum, and bounded
$D$ bounds the structure constants.

By Lemma~\ref{lem:fourmate} we have two remaining
signed pairs, one of fixed index $i\ge2$.
Put $r_2=1/\rho_2$, equal to $9/8,4/3$ respectively.
If the last pair moves, then
\[
  4/c\ge 2s^2+2(1-s)^2/(1+2r)+y^2/2+(1-y)^2/(r+r_2).
\]
The quadratic minima using $y=2gs$ exceed
$.591,.449$ respectively. This substitution lowers
the right hand side since $2gs<2/(2+r+r_2)$.
If the last two rows are static of total limiting
mass $z\le1/2$, replace the last term by
$(1-z-y)^2/r_2$. Again $y=2gs$ lowers the bound
as $s\le\sqrt{2/c}$. At twelve even $z=1/2$ gives
a minimum above $.383$. At eight $z\le5/12$ gives
a minimum above $.530$. Hence $c=8$ and both
static codegrees are four.

In this case $j=e$ eventually. Otherwise the two
gaps differ by at least two, since $B_j=B_e$.
Using $y\le .293(1+1/u)s<.344s$ in the same
quadratic gives a minimum above $1/2$.
Write $w=1/2-y$ for the mass at index $i$. We
have $.128<s<.331$ by the same bound with
$y=2gs$. The two four-rows have indicator
evaluations even integers as above. Their ratios
have sum $b\le1/2$, since equality at $b=1$ in
\eqref{eq:fourQ} was excluded by the irrational
limiting ratio. With $F$ the larger member at $i$,
the third bound of \eqref{eq:fourenergy} gives
\[
     1\le 3/2-b
      \le \sqrt{3(1/2-2O)}+2/F+2\sqrt{8/F}.
\]
Here the two unbounded pairs have zero limiting
entries at their larger members, and we used
$\delta_F=w-2/F$, $\epsilon_F=Q_F-2y_F$.
But $O\ge1/6$, and $i\ge3$ would give
$F^{-1}=w/(1+u^i)<1/396$, a contradiction.

Thus $i=2$ and $w=6/k_F$ with $4\mid k_F$ by the
different. Since $w>1/2-.586\cdot .331$ and
$w\le\sqrt{(1/2-2O)9/8}$, it is $3/8$. This makes
the signed masses of the four pairs exactly
$1/16,1/16,3/8,1/2$, the last comprising the
two four-rows. Each moving pair stays together
in residue at two since its rows are over $K$.
For the repeated $E$ this holds because the
dimension pair itself is over $K$.
Thus every dyadic block has dyadic rational mass.
Such a mass must be integral by the block
idempotent. It follows that there is a single block.

From $t=1/16$ and $s<.331$ we have $t/s>.188$.
Thus $n-e=1$ and $N(\alpha)=2$. Indeed an even
gap gives $t/s\le1/u$, and for an odd gap use
$(\alpha')^2=a u^{n-e}$ with $a$ twice a square.
In particular $\alpha$ is zero in dyadic residue.
Each four-row is rational or part of a Gaussian
pair, since a quadratic field would have discriminant
dividing sixteen with absolute value at most four.
Thus each value of the forgotten Perron label $X$
on these rows is a positive integer, as it belongs
to $K$. Both are even by the single block and the
value $\alpha$ on the spherical character. They
already account for at least one in $\tau_T(X)$,
although the remaining contributions are positive.
\end{proof}

\subsection{The two ordinary pairs}

\begin{theorem}\label{thm:fourfinite}
There are only finitely many simple commutative
Grothendieck rings of rank eight with quadratic
dimension field and no rational formal codegree.
\end{theorem}
\begin{proof}
It remains to exclude a sequence with $c=5$ and
$n\to\infty$ under the hypotheses of
Lemma~\ref{lem:fourmate}. We retain its conventions,
in particular taking limits in the masses unless an
exact equality is specified. Thus $s<.411$ and
$y<.764s$. The signed order is now commutative
since the fixed pair required by that lemma leaves
room for just two rows after the two unbounded pairs.
Write $w$ for the mass of this fixed pair of index
$i\ge2$ and $z=1-y-w$ for that of the two last rows.

\paragraph{The gaps on the signed side.}
Write $\phi=(1+\sqrt5)/2$, so $u=\phi^2$.
The two gaps $n-e,n-j$ have the same parity. If
odd, the first is at least three since $a\ge5$
and $\alpha<1$. If even, both are at least two.
In particular
\begin{equation}\label{eq:fourclose}
 y<.528s\quad\text{unless}\quad
                a=1,\quad e=j=n-2 .
\end{equation}
Indeed for odd gaps use
$(\phi^{-3}+\phi^{-1})/\sqrt5$, and for unequal
even gaps use $u^{-1}+u^{-2}$.
At equal even gaps of size two and $a>1$ use
$a\ge4$.

The signed energy is at most $1/5$. Every moving
pair other than $(1,2)$ has mass below $.467$.
At index two
use $5\mid k_F$ and exclude mass $3/5$ by energy.
For index three mass $1/2$ uses the entire energy
and at larger indices use $\rho_4=45/49$.
The two last rows, if static, must both be bounded.
Otherwise $z\le1/4$. If $z\le1/6$ then
$w\ge1-1/6-.764\cdot .411>.467$. If $z=1/4$,
a four-row makes $e$ inactive and
\eqref{eq:fourclose} holds. Indeed the exceptional
case gives the nonscalar value $\alpha=1/u$ in
dyadic residue, impossible on the principal block
containing the rational four-row by
Corollary~\ref{li:support}. This again gives $w>.467$.
Thus $y=(C_e+C_j)/k$ is fixed exactly.

We claim $n-j$ is bounded too. Otherwise pass to
$n-j\to\infty$, giving $y<.382s<.158$. If the two
last rows form a moving pair other than $(1,2)$,
then $w+z>.842$ is impossible when an index is
one or two. If both are at least three use
$w+z\le\sqrt{2/(5\rho_3)}$.

Suppose the last pair is $(1,2)$. Its $Q_F$
and $\epsilon_F$ are both zero by the scale-two
argument of Lemma~\ref{lem:fourlarge}.
We have $w>.342$ and thus $i\ge3$. No ordinary
pair is $(1,3)$ by dyadic matching. Consequently
$O\ge .15$. Indeed at most two ordinary pairs
are bounded. If both are of index one use masses
at most $1/4$, with cost at least
$2(1/4)^2/5+(1/2)^2/2$. If just one is of index
one use $1/80+(3/4)^2/(2+9/5)$, and otherwise
use $1/(2+18/5)$. In the limit the two coordinates
$2\delta+\epsilon$ at $E$ and the fixed pair $I$
of index $i$ therefore have sum at most
\[
       \sqrt{2(9/5-8\cdot .15-1/5)}<.895 .
\]
Here the contribution $1/5$ comes from $(1,2)$.
But both coordinates at $J$ tend to zero since
$w_J\to0$, so that this same sum is at least
$2-4/I-2\sqrt{8/I}>1$ by $I>(1+u^3)/.467$.
This rules out $(1,2)$.

Thus $z> .375$ is
static and includes a four-row, forcing $e$
inactive. This also gives $t<.192s$ since
$\alpha=1/u$ is excluded. Hence $w>.421$ and
$i\ge4$. The signed active mass must be positive,
since ordinary inactive pairs alone carrying all
the limiting mass would give
$O\ge 1/(1+3/\rho_3)>1/5$.
The only signed pair that can contribute to this
mass is the fixed pair at $i$, since $w_J\to0$.
The two dyadic moments on its nontrivial residues
therefore force $y_F=1/F'$ on the larger member
$F$ of this pair, taking limits. The entries at
$J,J'$ tend to zero, and the entries at $F,F'$
can be kept fixed by the norm bound and integrality.
But this costs $w(T_i-1)>8$ in the squared norm
of $Z$, a contradiction.

\paragraph{The ordinary mass at the two ends.}
There are at least two unbounded ordinary pairs.
With three, the fourth must be $(1,3)$ in the
notation of Section~\ref{sec:golden}. Indeed a
fixed index at least two would give
$O\ge1/(3+9/5)$, and at index one a mass at most
$1/4$ gives $O\ge1/5$, with equality requiring a
rational $s$. Four unbounded pairs would cost
at least $1/4$. With three we therefore have
\[
            O\ge1/45+s^2+(2/3-s)^2/2 ,
                \qquad s<.363 .
\]

Suppose instead that just the pairs of $D$ and $H$
are unbounded, with $H$ of index $b$. Put
$x=w_D+w_H$, a fixed rational, and
\[
           h=n-(e+j)/2\ge2 .
\]
We take both signed gaps fixed. The key divisibility
is that $k$ divides a fixed integral multiple of
$1+u^{n-h}$ in the integers of $K$, since
\[
    yk=C_e+C_j=
       \frac{(1+u^{(e-j)/2})(1+u^{n-h})}
                          {\sqrt{B_e}\phi^e}.
\]
In particular the gcd of $k$ and $C_n$ is bounded.
Modulo $k$, up to a fixed multiplier, we have
$u^n\equiv-u^h$, so
$B_nC_n^2=T_n+2\equiv 2-T_h\ne0$.

Write $l=k/k_H$. From
\[
                xk=q C_n+l C_b
\]
and $l\mid k$ we see that $l$ is bounded. Take it
fixed. Since $x-s>0$ by irrationality, also $n-b$
is bounded, say fixed equal to $d>0$. In the
ordinary order take the unit coefficient of
\[
             (W+W^{-1}-T_b)(W-u^{-n}).
\]
It is integral over $\Z$. The fixed pairs have
bounded denominators, and only $D$ contributes
among the four other rows. It follows that $k$
divides a fixed multiple of
$(T_n-T_b)(u^n-u^{-n})$. Replacing $u^n$ by $-u^h$
as above and letting $k\to\infty$ gives
\[
                  T_h=T_{h-d},\qquad d=2h ,
\]
since $u^h-u^{-h}\ne0$. Comparing the coefficients
of $\phi^{n-h}$ and $\phi^{h-n}$ in $xk=qC_n+lC_b$
now gives $l=q$. Indeed they agree on the left
by the formula for $yk$, and $B_b=B_n$.
Thus, in the limit,
\begin{equation}\label{eq:fourends}
       s=\frac{x}{1+u^{-h}},\qquad
       s^2+(x-s)^2\ge\frac79 x^2.
\end{equation}

\paragraph{The fixed pairs.}
With two unbounded ordinary pairs one of the
fixed ones must again be $(1,3)$. Otherwise if
both indices are at least two we obtain
$O\ge1/(9/7+18/5)>1/5$.
If both are one, both masses are at most $1/4$,
giving $O\ge 1/40+7/36>1/5$.
When just one is one use its mass at most $1/4$.
If the other has index two its mass is at most
$3/10$, giving
\[
          O\ge (1/4)^2/5+(3/10)^2\,5/9
                        +(9/20)^2\,7/9>1/5 .
\]
For higher index the lower bound is
$1/80+(3/4)^2/(9/7+5/4)>1/5$.
In these substitutions the minima occur at
the indicated endpoints by convexity.

In all cases the ordinary pair $(1,3)$ must also
occur on the signed side by dyadic transfer.
Consequently $z=1/3$ and $w=2/3-y$.
In fact $w<.38$. At the indices two, three and
four use $5\mid k_F$ for even index and the
exclusion of mass $1/2$ for index three. At three,
mass $2/5$ would require an odd scale and hence
a matching ordinary pair $(3,5)$. Along with
$(1,3)$ this already costs
$1/45+16/125+(7/9)(4/15)^2>1/5$ by
\eqref{eq:fourends}. At index at least five use
\[
             1/45+(121/125) w^2+(2/3-w)^2/2\le1/5 .
\]
It follows that $s>.375$, excluding three unbounded
ordinary pairs. Also \eqref{eq:fourclose} forces
$e=j=n-2$, so $h=2$.

The second fixed ordinary pair now has mass
$2/3-x<.238$ by \eqref{eq:fourends}. An index at
least three gives
\[
     O\ge1/45+(4/5)(.238)^2+(7/9)(2/3-.238)^2>1/5.
\]
At index two the mass is at most $1/5$, giving
$O\ge1/45+1/45+(7/9)(7/15)^2>1/5$.
At index one the mass is at most $1/5$ and cannot
be $1/5$ since no signed pair could match it.
Mass at most $1/6$ gives
$O\ge1/45+1/180+7/36>1/5$. This completes the
proof.
\end{proof}

\subsection{An explicit lower bound for the trace}

The preceding finiteness proof uses no calculation.
We can also bound the gap of the two dimension
indices numerically. We give the details because
a direct use of the constant-coefficient estimate
in rank seven gives no such bound in rank eight.

\begin{proposition}\label{prop:lowmass}
With the hypotheses of Proposition~\ref{prop:fourmass},
$t>2^{-16}$. In particular
$\alpha'<2^{17}$, $q^2 B_e/B_n<2^{17}$ and
$u^{n-e}<2^{34}$.
\end{proposition}
\begin{proof}
Suppose $t\le t_*=2^{-16}$. Use the notation of
Lemma~\ref{lem:fourlarge}, this time without taking
limits. Write $a=2$ at five and $a=1$ otherwise.
Put $M=9/5$ at five and $M=4/c$ otherwise. Then
\[
 O\ge O_0=\frac{1}{3r+1.01},\quad
 \sum_T\delta_F^2\le A:=\min\{(c,4)/c,4/c-2O_0\},
 \quad
 \sum_T(a\delta_F+\epsilon_F)^2\le M-2a^2 O .
\]
For the first bound use $1/\rho_n\le1.01$ at
$T_n\ge402$, and otherwise $s<402t_*$ by
$\alpha'<u^n$ and $e<n$. These bounds also exclude
$s=1/2$ by $O\ge\rho_ns^2+(1-s)^2/(3r)$.
The second and third estimates are the projections
used earlier. Also $\sum\epsilon_F^2\le(c,4)/c$
by Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}.

We use the quantitative assertion of the proof of
Lemma~\ref{lem:fourboundary}. The two spherical
coordinates satisfy
\[
    |Q_E|,|\epsilon_E|\le\sqrt{8t}<1/90,\qquad
    Q_E\le t+\sqrt{7t(1-t)}
\]
by Cauchy--Schwarz, keeping the unit in the last
bound. Hence, off the spherical pair,
\begin{equation}\label{eq:lowmass}
 \sum_F(Q_F+2w_F-1)^2+
 \frac12\sum_{A\ {\rm static}}(Q_A+4/f_A-m_A)^2
           \le 4(2t+Q_E)<1/24 .
\end{equation}
Here and below a static row is counted individually,
with $m_A=1$ unless it is the matrix block.
In particular $w_F>.055$ on every supplementary
moving pair, since $|Q_F|\le\sqrt{8w_F}$.
Every static row has $f_A\le80$ by
$|Q_A|\le2\sqrt{8/f_A}$. All static codegrees
are even by dyadic transfer. Two is impossible
as above, and on a matrix block its mass alone
would be one. At least one supplementary pair
moves with index at least two by the cost of the
forgotten Perron column and $t<s$.

For each static block write $b_A=\chi_A(Z)$, using
the central scalar. It is in $K$. If rational on a
scalar row it is even by duality. Otherwise group
nonrational values in conjugate pairs and use their
common mean $b$. This mean is integral. At even
$c$ this follows from the ring of integers, and
at five each value is zero in dyadic residue since
its square reduces to $f_A$ and two is inert.
Use $c\mid f_A^2$ for a nonrational value by the
different in the tower of the character field over
$K$. On a matrix block the value is an integer.
Thus in all cases use $Q_A=2b/f_A$, and require
\begin{align}
 \sum_F w_F+\sum_A m_A/f_A=1,\qquad&
 \sum_F Q_F+\sum_A m_A b/f_A=1, \nonumber\\
 \sum_F Q_F^2+2\sum_A b^2/f_A^2\le1,\qquad&
 \sum_F R_F+\sum_A m_A b^2/f_A\le8,           \label{eq:lowcost}\\
 R_F= F y_F^2+F'(y_F')^2 .\nonumber
\end{align}
Here $F$ includes $E$. The second line uses the
projection on the vacuum sum and the norm of $Z$,
respectively, averaging by convexity on static
pairs. A negative integer $b$ would violate
\eqref{eq:lowmass} at $f_A\ge4$.

\paragraph{The finite tests.}
The arithmetic is in \rankfile{checks/lowmass.py}{\texttt{lowmass.py}}.
Try the matrix block, two or four static rows,
or none. For two unequal static codegrees $f,l$
use $fl$ in square class $1,c,B_1,cB_1$ by
the regular discriminant. Here the spherical
pair is over $K$, and a repeated moving pair
may give the quartic field as in
Lemma~\ref{lem:fourlarge}. The same square classes
apply to rational $E$.

For a supplementary moving pair $(i,k_F)$
use $1\le i<n$ or simply $T_i<F$,
$c\mid k_F^2B_i$, $w_F>.055$ and
$\delta_F^2\le A$. At five with $k_F$ odd use
$Q_F=w_F$, $\epsilon_F=-\delta_F$ and
$R_F=w_F(T_i-1)$ by dyadic isolation.
When every such $F$ is at most $10^5$, the mass
sum with $0<t\le t_*$ and the bound on
$\sum\delta_F^2$ already give no solution.
There are respectively $659,646,446$ individual
pairs to try before matching the masses.

Let $J>10^5$ be the largest supplementary member.
First suppose that all three supplementary pairs
move. At twelve the cost in $\sum\delta_F^2$ is
at least $(1-t_*-2/10^5)^2/7>A$.
At eight an index-one pair of scale four would
cost $1/8$. But by \eqref{eq:lowmass},
\[
 w_J\ge 1-1/\sqrt{24}-\sqrt A
                             -2/10^5-2\sqrt{8/10^5}>.314 ,
\]
which leaves too little energy. Thus any index-one
mass is at most $1/3$. With two such masses,
the minimum of the cost is at the two upper
endpoints, giving at least
$1/9+(1/3-t_*-2/10^5)^2>A$.
With at most one, use
$(1-t_*-2/10^5)^2/(1+2+9/8)>A$.

At five suppose first that $(1,2)$ is absent.
If both other indices are at least two, the cost
is at least $(1-t_*-2/10^5)^2/(1+18/5)>A$.
With one index one use its mass at most $1/3$.
If the next index is at least three the cost is
at least $1/45+(2/3-t_*-2/10^5)^2/(1+5/4)>A$.
At index two use the two upper endpoints $1/3,3/10$.
With two index-one pairs use $1/3,1/4$, since
two copies of $(1,3)$ would match on the ordinary
side. The lower bound exceeds $1/5$ in both cases.
If $(1,2)$ occurs then $Q_F=\epsilon_F=0$ by
\eqref{eq:lowmass} and the scale-two calculation
above. We include this as a separate case below.

With a single moving supplement $J$, five is
impossible. A matrix block would leave $w_J\ge
1/2-t_*$, violating the energy. Otherwise $J$
must be active, since ordinary inactive pairs
cannot carry mass at least $1-t_*$ on at most
three pairs, and four inactive indices violate
$O\le1/5$ by strict maximality of $n$.
The two dyadic moments then give
$|Q_J-w_J|,|\epsilon_J+\delta_J|\le1/90+t_*$,
contradicting $w_J>.055$ and $|y_J|<\sqrt{8/10^5}$.

For the remaining tests with $m$ moving pairs
still to account for, let $x,b$ be the mass and
indicator sum left in \eqref{eq:lowcost} after
subtracting the known rows, before subtracting
the spherical pair. If the $m$ larger members all
exceed $1/P$ they cost at least
\[
 \frac{(x-t_*-2mP)_+^2}{m},\qquad
 \frac{\big(b-1/90+a(x-t_*-2mP)-2\sqrt{R mP}\big)_+^2}{m}
\]
in the two projection inequalities, where $R$
is the remaining budget in the last inequality
of \eqref{eq:lowcost}. Use Cauchy--Schwarz also
in \eqref{eq:lowmass} and \eqref{eq:lowcost}.
For $m=1,P=10^{-5}$ with just $J$ these tests
leave only $c=8$ and
\[
       (4,8,8,20),\ (4,8,8,24),\
       (4,8,10,12),\ (4,8,10,16).
\]
At the single multiple of five in the first and
last two lists, or of three in the second, the
rational line of valuation one has no totally
ramified partner by inertness in $K$ and
Proposition~\ref{li:conductor}. For $m=2,P=1/1000$ with
two static rows no list remains. The same holds
with $(1,2)$ in place of the two statics, directly
by the second projection inequality.

Thus there is a moving pair $I\le1000$ besides
$J$, with either two static rows or the exceptional
pair $(1,2)$. Try the entries on $I$ by integrality.
This unrepeated pair has character field $K$.
In particular $c\mid\Tr(I)$ and $\Tr(I)\ge2c$,
since the row difference is a nonzero multiple
of $\sqrt c$ on at least two entries by
orthogonality to the signed dimension row.
Use the preceding bounds again with $m=1$.
At five use also the number $l$ of active pairs
and their mass $v$ to require
\[
          O\ge v^2/(5l)+4(1-v)^2/(5(4-l)),
\]
omitting an absent term. Try both activity choices
for $E,J$, but require $E$ inactive if a static
codegree is a power of two. Use both dyadic
moments on the active pairs, allowing $1/90$
in absolute value for the spherical indicator
trace and difference. These tests leave nothing.
This proves the lower bound. The final assertions
follow from the formulas at the start of the proof
of Lemma~\ref{lem:fourlarge}.
\end{proof}
\section{A finiteness argument with translated units}
\label{sec:unitgcd}
A lower bound on a dimension leaves open the possibility
of infinitely many rings above it. For fields of degree
at least three we prove finiteness by comparing two
differences of units for each non-Perron character.
The argument uses the ordinary order and applies even
in the absence of a positive conjugate.

\begin{theorem}\label{thm:highfinite}
There are only finitely many based Grothendieck rings
of complex fusion categories of rank eight with
$[\Q(D):\Q]\ge3$.
\end{theorem}
Together with Theorem~\ref{thm:overview}, this reduces
finiteness in rank eight to degree two. The proof gives
no numerical cutoff for fusion multiplicities.

\subsection{Interpolation at the dimension character}
For the next result the rank $r$ is arbitrary. Take
$K=\Q(D)$ and $G=\Gal(K/\Q)$. Write $P$ for the
ordinary Perron module. By simultaneous induction
\cite[Lemma~2.1 and \S2.3]{R7} there are central
classes $U_i$ in the ordinary order with
\[
             \chi_V(U_i)=f_V/i(f_V),\qquad
             \chi_P(U_i)=D/i(D)\qquad(i\in G).
\]
Here $\chi_V$ is the scalar of a central element
on $V$. These values are totally positive units of
$K$, by the $d$-number property. In fact $U_i$ is
the class of an object, obtained by forgetting the
translated vacuum of the sphericalization. Its unit
coefficient is one because the opposite lift of the
unit is absent. Also $U_i$ is self-dual since all
the scalars are real.

\begin{proposition}\label{prop:unitgcd}
Fix $r$ and $K$. There are only finitely many rings
for which
\begin{equation}\label{eq:unitgcd}
             [\Q(D/f_V):\Q]\ge3
                   \qquad\text{for every }V\ne P .
\end{equation}
In particular, if $[K:\Q]\ge3$ this holds for the
rings in which the constituents of each $U_i$,
$i\ne1$, generate the category.
\end{proposition}
\begin{proof}
For $V\ne P$ put $x_V=D/f_V$. Form the nonzero
integral ideal
\[
 \mathfrak a_V=
      \big(1-x_V/i(x_V):i\in G\big)\subset\mathcal O_K .
\]
We claim
\begin{equation}\label{eq:unitideal}
                     \prod_{V\ne P}\mathfrak a_V
                                \ \subseteq\ D\mathcal O_K .
\end{equation}
Indeed choose $i_V$ independently for each such $V$
and take the unit coefficient of
\[
             \prod_{V\ne P}
         \left(U_{i_V}-\chi_V(U_{i_V})\,1\right).
\]
It belongs to $\mathcal O_K$. In the character formula
all terms except $P$ vanish. The remaining one is
$1/D$ times the product of the differences of the two
scalars at $P,V$. Each difference is a unit times the
corresponding displayed generator. This proves
\eqref{eq:unitideal} including the ideal multiplicities.
No integrality of $x_V$ itself was used.

For a totally positive $x=x_V$, two of the units
$x/i(x)$ are multiplicatively independent. Otherwise
the subgroup they generate is trivial or cyclic, since
totally positive units have no torsion. It is preserved
by $G$, by the quotient formula for a translate of a
generator. In the cyclic case take the kernel of its
action by $\{\pm1\}$. If $h$ is in the kernel, then
$x/h(x)$ is fixed by $h$, so its power of exponent
$\operatorname{ord}(h)$ is one. Thus $h(x)=x$.
This gives degree at most two in both cases, contrary
to \eqref{eq:unitgcd}.

Write $h$ now for the absolute logarithmic height,
and $\mathrm N$ for the absolute ideal norm. For
multiplicatively independent units $u,v$ of a fixed
number field, Corvaja and Zannier
\cite[Proposition~2]{CZ} give, for every $\epsilon>0$,
\[
 \log\mathrm N(1-u,1-v)
       \le \epsilon\max(h(u),h(v))+O_{K,\epsilon}(1).
\]
Use just the archimedean places in the set of allowed
places, drop their nonpositive terms in the negative
logarithm sum and absorb the degree into $\epsilon$.
The finitely many exceptional pairs are included in
the constant. For each $V$ use the two independent units
above. Their heights are at most $2\log D$. Indeed each
is a quotient of two eigenvalues of some $U_i$, each
of height at most $\log D$ by Perron domination, since
$i(D)\ge1$ and all conjugates occur in the spectrum.
Thus
\[
  \log D\ \le\ \log N_K(D)
   \ \le\ \sum_{V\ne P}\log\mathrm N\mathfrak a_V
   \ \le\ 2(r-1)\epsilon\log D+O_{K,r,\epsilon}(1).
\]
The first inequality uses $\sum_i 1/i(D)\le1$.
Taking $2r\epsilon<1$ bounds $D$, hence the integral
tensor by the dimension equations.

Finally, if $i\ne1$ fixes $D/f_V$ then
$\chi_V(U_i)=\chi_P(U_i)$. When the constituents
generate, left multiplication by $U_i$ is irreducible.
Indeed any simple occurs in a power by self-duality,
and rigidity connects any two vertices. Simplicity
of the Perron eigenvalue in the regular representation
then gives $V=P$. This proves the last assertion.
\end{proof}

\subsection{A field bound in prime degree}
\begin{lemma}\label{lem:unitprime}
In any fixed rank with trivial universal grading, only
finitely many dimension fields of prime degree occur.
More generally, in degree $k>1$ the fields in which
all nontrivial character conductors tend to infinity
cannot occur along an infinite sequence.
\end{lemma}
\begin{proof}
Write $c$ for the least nontrivial conductor.
For each ordinary codegree $f$ and each nontrivial
character $\eta$ of $G$ we have the rough estimate
\begin{equation}\label{eq:unitprime}
  \left|\sum_i \eta(i)/i(f)\right|\le 2\sqrt{k/c}.
\end{equation}
Indeed take the normalized Fourier vector of the
translated vacua of the sphericalization. The orbit
has length $k$ by Proposition~\ref{li:fields} and there are
no diagonal signs on induction. At the induction
position for $f$ its $S$-image has the indicated
sum divided by $2\sqrt k$. Project to twist one and
use Lemma~\ref{li:projection}.

If $c$ tends to infinity, the conjugates of $1/f$
differ by $o(1)$. Take a sequence with the same
module dimensions and with each reciprocal converging
in $[0,1]$. For a positive limit, $f$ has bounded
conjugates and bounded degree, hence belongs to a
finite set of algebraic integers. It must eventually
be a rational integer by the difference estimate.
Pass to a subsequence fixing those integers.
Their contributions already sum to one in the limit
of $\sum_V(\dim V)/f_V=1$. Since all contributions
are positive there can be no further terms at any
stage of the subsequence. This is impossible for the
nonrational $D$. In prime degree all nontrivial
characters are faithful, so a bound on the least
conductor bounds the field.
\end{proof}

\subsection{A field bound in degree four}
Here the least conductor alone is insufficient, as
one can keep a quadratic subfield fixed. We combine
three Fourier coefficients with weights $3,1,1$.

\begin{lemma}\label{lem:gcdquartic}
Suppose the category has rank eight and trivial
universal grading, and $[K:\Q]=4$. Write
$a\le b\le c$ for the three nontrivial conductors.
Then $b<2^{22}$. In particular only finitely many
such fields occur.
\end{lemma}
\begin{proof}
Use the sphericalization and transport to maximize
$E$. Keep $p_i=1/i(D),q_i=1/i(E),y_i=i(e(z)/E)$
with $z$ the signed second class, and let $s,t,Q$
be the corresponding sums over $G$. Both dimension
characters generate $K$ by Proposition~\ref{li:fields}.
By Perron domination $p_0\le q_0=\min q_i$.
The discriminant $\Delta=abc$ is at most
$N_K(D)\le N_K(E)$. Indeed Cauchy--Binet on the
four ordinary dimension rows gives the sum of the
squares of their maximal minors, each nonzero square
a multiple of $\Delta$. The last inequality follows
from the integrality of $E/D$.

We use two bounds in a form independent of the
complementary algebras. First,
\begin{equation}\label{eq:gcdmoment}
      t+Q\ge3\big(s^2+(1-s)^2\big)-1,\qquad
              3s+t+Q\ge13/8 .
\end{equation}
Here are details for possible matrix summands.
Use the normalized sum of the four signed dimension
plus vectors as in Proposition~\ref{li:constant}.
Its $S$-image has squared mass $s^2$ on the
ordinary dimension minus vectors. Its other ordinary
induction coordinates, indexed by $V$, are
$2u_V$ with $u_V=\Tr_K(1/f_V)/4$.
As $\sum_V n_V u_V=1-s$ and $\sum_V n_V^2=4$
on this complement, the additional squared mass
there is at least $(1-s)^2$. All these coordinates
have twist one. The first and second twist moments
of the whole $S$-image are $t,Q$ by the modular
relation and the inserted-indicator formula, exactly
as in the proof of \cite[Lemma~7.1]{R7}. Its squared
coordinates are rational by taking the trace over
the four vacuum translates. The Galois mean of
$\theta+\theta^2$ for a root of unity is at least
$-1$, giving the first bound. Adding $3s$ gives
$13/8+6(s-1/4)^2$ as lower bound.

Second, for a nonconstant mode of conductor $d$,
\begin{equation}\label{eq:gcdfrequency}
 |3\widehat p+\widehat q+\widehat y|
           \le \min(3/2,5/\sqrt d).
\end{equation}
Indeed the proof of \eqref{eq:o8modes} uses the
four dimension rows alone, retaining the ordinary
dimension contribution $|\widehat p|^2$ in the
projection of the plus vector. No hypothesis on
the residual blocks enters that estimate. For
even $d$ the numerator is bounded by
\[
       \max_{0\le x\le1}\{3\sqrt2 x+2(1-x^2)\}
                    =3\sqrt2 ,
\]
and $d\ge8$. At five the phase at two is $-1$,
giving $\max(3x+2(1-x^2))=25/8$. All other odd
conductors in degree four are at least thirteen.
Indeed a quadratic conductor is a fundamental
discriminant, and the least conductor of an even
quartic character is fifteen. Use five as numerator
in these remaining cases.

By \eqref{eq:octQ} applied to the four signed
dimension rows, $Q\le t+\sqrt{7t(1-t)}$, and
$t+Q\ge1/2$ by \eqref{eq:gcdmoment}. Hence $t>1/40$.
In particular
\[
           q_0^3\le4/(t\Delta)<32/b^2 .
\]
If $b\ge2^{22}$, this gives $q_0<2^{-13}$. Invert
the three modes at zero and use
$y_0\le q_0+\sqrt{7q_0}$ to obtain
\[
  13/8\le 3s+t+Q
       \le 3/2+10/\sqrt b+20q_0+4\sqrt{7q_0}<13/8 .
\]
This proves the bound. Any two distinct nonidentity
characters of a group of order four generate its
character group, so the first two conductors suffice.
\end{proof}

\subsection{When a translate stays in Fibonacci}
\begin{lemma}\label{lem:unitfib}
Suppose the ring is commutative with a Fibonacci
object $f$. If $U_i=1+f$ for some $i$, the smaller
vertices of the Fibonacci pairs span a fusion
subcategory and the ring is the product of its
ring with Fibonacci.
\end{lemma}
\begin{proof}
Write $Y_a$ for the smaller vertices. In the order
at $f=\phi$ the multiplication coefficients are
\[
          b_{ab}^c+\phi t_{ab}^c,\qquad
 b_{ab}^c=[Y_aY_b:Y_c],\quad t_{ab}^c=[Y_aY_b:fY_c].
\]
The unit coefficient form makes this basis orthonormal,
since $fY_a$ is distinct from every smaller vertex.
Thus the sum of the squares of all these coefficients
equals the regular trace of $\sum_a Y_aY_a^*$.
Equivalently it is
\[
           \sum_{\chi_V(f)=\phi} f_V/(2+\phi)
\]
by the character lengths, since the row on each
pair is proportional to $(1,\phi)$.
In particular this sum lies in $\Q(\phi)$. But
$D/i(D)=\phi^2$, so $i$ conjugates $\phi$ by
iteration. As $f_V/i(f_V)=1+\phi$ on every term,
each quotient is fixed by $i$. The sum is rational.
Every square on the left contributes
$2b_{ab}^c t_{ab}^c+(t_{ab}^c)^2$ to the coefficient
of $\phi$. Thus all $t_{ab}^c$ vanish. Duality
preserves the smaller vertices and multiplication
by $f$ recovers the product rule.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:highfinite}.}
First fix $K$. By Theorem~\ref{thm:overview} we may
assume the universal grading is trivial. For a
nonidentity $i$, the dimension of
$U_i$ is a positive unit different from one and is
therefore irrational. Suppose its constituents
generate a proper subcategory. We can discard the
finitely many rings with a proper subcategory of
rank at least three containing a simple of
nonintegral dimension. A subcategory of corank one
is integral by \eqref{eq:corank}. Ranks six and five
are treated in Theorems~\ref{thm:sixbase}
and~\ref{thm:fivebase}. For ranks three and four
use the rank-three exclusion and the rank-four
list in the proof of Proposition~\ref{prop:shortbase}.
The entries containing Fibonacci are covered by
Theorems~\ref{thm:fibmatrix}, \ref{thm:e8extension},
\ref{thm:fibsquare} and Section~\ref{sec:fibline},
including $\mathcal H_{40}$ of \eqref{eq:heforty}
and $\mathcal R$ of \eqref{eq:frcandidate}, realized
in Theorems~\ref{thm:heforty} and~\ref{thm:a3},
respectively.

The remaining proper subcategory must be Fibonacci.
Write $U_i=1+l f$. The norm $1+l-l^2$ must have
absolute value one, and the other place is positive.
Hence $l=1$. The noncommutative rings here have
already been determined by Theorem~\ref{thm:fibmatrix}.
For the commutative rings Lemma~\ref{lem:unitfib}
gives a product with one of the finitely many
rank-four rings. This proves finiteness
for fixed $K$ by Proposition~\ref{prop:unitgcd}.

Now use Lemmas~\ref{lem:unitprime} and~\ref{lem:gcdquartic}
in degrees three and four, and
Theorems~\ref{thm:quintic}, \ref{thm:septic} in
degrees five and seven. In degree eight use
Lemma~\ref{lem:o8small} and in degree six use
Lemma~\ref{lem:sexfields}, together with
Theorem~\ref{thm:oddtotal}. This completes the proof.
\hfill$\square$%

\rankgroup{Quadratic, cubic and sextic dimension fields}
\rankchapter{vanishing}{Formal codegrees in quadratic fields}{%
In quadratic degree the supplementary formal codegrees can lie
in conjugate pairs. The first task is to control small codegrees
and determine which pairs could grow in an infinite family.}
\section{A trace bound in quadratic degree}
\label{sec:vanishing}

The difficulty at rank eight in the estimate for $t$
is independent of the number of static rows. We give
a qualitative solution with no restriction on that
number. The proof will use the local Weyl operators at
two and three separately.

\begin{theorem}\label{thm:vanishing}
Consider simple commutative Grothendieck rings in
rank eight with $[K:\Q]=2$. There is an absolute
positive lower bound for
\[
                  t=\Tr_K(1/E).
\]
Consequently, after maximizing $E$ by transport,
the algebraic integer $E/D$ belongs to a finite set.
\end{theorem}

We keep the notation of Section~\ref{sec:fourfold},
now allowing rational codegrees also in the ordinary
order. In particular $O$ is the sum of the $\delta_F^2$
on its moving pairs, including the dimension pair.
Use $u$ for the generating totally positive unit
greater than one. The notation $k_F,P_i,C_i,B_i,T_i$
of that section applies at any quadratic discriminant
by \cite[\S12]{R7}. In limits, pass to subsequences
as necessary, including fixing the field by
Lemma~\ref{lem:unitprime}.

\subsection{A single supplementary pair}

Suppose $t\to0$. Each codegree with all conjugates
bounded can be kept fixed. We may take every remaining
pair with the larger member tending to infinity.
Lemma~\ref{lem:fourboundary} and its proof still apply.
In particular no supplementary static codegree in the
signed order can tend to infinity. At least one
supplementary pair $J,J'$ in that order must satisfy
$J\to\infty$, since otherwise the remaining reciprocal
sum $1-t$ would be fixed. Write
\[
       r=\lim w_J,\qquad \delta_J\to r,\qquad
                         \epsilon_J\to1-2r .
\]
Indeed $y_J\to0$ by the indicator norm, and $r>0$
by the same norm at the conjugate label.

At odd discriminant we have $c r^2\le1$ and
$c(1-2r)^2\le1$ by the separate projections of
Theorem~\ref{li:fourier}. Thus $c\le9$, giving
five. At even discriminant the two projections
\eqref{eq:fourenergy} give
\begin{equation}\label{eq:vanbounds}
 2\limsup O+\max\{r^2,(1-r)^2\}\le4/c ,
\end{equation}
so only eight and twelve are possible. These
estimates retain only the indicated scalar targets.
There cannot be two such supplementary pairs at
five, since each costs one in the last sum of
\eqref{eq:fourenergy}. In the even case sum the two
inequalities used in \eqref{eq:vanbounds}, retaining
both pairs in both inequalities. This would require
$c=8$ and both limiting masses $1/2$, leaving no
mass for the last two rows. In particular
\begin{equation}\label{eq:vanrs}
 t+w_J=r\in\Q\quad\text{exactly},\qquad
 r>1/4,\qquad
 \limsup O\le
 \begin{cases}1/10&c=5,\\1/8&c=8,\\1/24&c=12.\end{cases}
\end{equation}
At five use $|1-2r|\le1/\sqrt5$ for the lower
bound and $8O+(2\delta_J+\epsilon_J)^2\le9/5$
for the upper bound.

There is no spherical structure along this sequence.
Otherwise the signed order identifies with the ordinary
one by the choice of spherical lifts. Work in the
spherical center downstairs. The same $y$-entries
are obtained using the indicators of these lifts
with their signs. Apply the single-order part of
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} on the difference of the two
vacuum translates. At $J$ the limiting estimate is
$1+2r\le3/\sqrt5$ at five and $1\le2/\sqrt c$ at
eight and twelve, both impossible.

Write $D=k_D P_n$, $E=kP_e$, $J=k_J P_j$ and set
\[
 q=k/k_D,\quad l=k/k_J,\quad
 g=n-e,\quad \alpha=E/D,\quad
 a=N(\alpha)=q^2B_e/B_n,\quad d=a(T_g-2).
\]
Here $e$ may be zero. As before $n>e,j$ by generation,
and $n\to\infty$. Indeed bounded $n$ bounds the
ordinary indices, hence the scales by the mass
sum, whereas $D\ge E\to\infty$. We have
\begin{equation}\label{eq:vanparam}
       s=q C_n/k,\qquad t=C_e/k,\qquad
       rk=C_e+lC_j,\qquad a<u^g .
\end{equation}
Choose an integer $L$ clearing all fixed signed
codegrees and $r$, increasing it by fixed factors
whenever needed. Thus $l\mid L C_e$ since $l\mid k$.
By the two-pair congruence used in
Lemma~\ref{lem:fourmate},
\begin{equation}\label{eq:vandiv}
      l\mid Ld,\qquad
      kB_e\mid 4Ld^2(m-1),\qquad
      m=l^2 B_e/B_j .
\end{equation}
The proof there applies to every number of fixed
rows. In particular it allows a signed matrix block.

We cannot have $m=1$. In that case $l=1$ and $B_e=B_j$.
By the gap calculation in Lemma~\ref{lem:fourmate},
$\limsup w_J/s\le .382$, using $j\to\infty$.
But $\limsup s\le1/\sqrt8$ by \eqref{eq:vanrs}
and $\rho_n\to1$. Thus $m>1$ and
\begin{equation}\label{eq:vansize}
             n=O(g),\qquad t\ll u^{-g/2}.
\end{equation}
In fact $d\le u^{2g}$, so \eqref{eq:vandiv}
bounds $k$ by a fixed multiple of $u^{8g}$, while
$k\ge C_n\gg u^{n/2}$. The second bound uses
\eqref{eq:vanparam}. In particular $g\to\infty$.

\subsection{Small prime factors}

For a positive integer $b$ put $b_{(6)}=2^{v_2(b)}3^{v_3(b)}$.
In estimates below $n^A$ denotes a polynomial bound,
with the constant $A$ allowed to increase.
For each fixed prime and fixed unit $u$, the valuation
of $1-u^i$ grows at most logarithmically in $i\ge1$.
Indeed after taking a fixed power congruent to one
with valuation greater than $1/(p-1)$, the binomial
expansion increases this valuation by $v_p(b)$ on
raising to the power $b$, normalizing $v_p(p)=1$.
Before this threshold use the bounded valuations of
powers not divisible by the order at that precision.
The same estimate holds for $1+u^i$ by doubling.
Consequently
\[
    (C_i)_{(6)},\ |T_i-T_j|_{(6)}\le n^A
              \qquad (0\le i,j\le n,\ i\ne j),
\]
using the factorization of the trace difference.

\begin{lemma}\label{lem:vansmall}
We have
\[
             (k_D)_{(6)}\le n^A,\qquad
             k_{(6)}\sqrt t\longrightarrow0 .
\]
If $e=j$ then $2e-n$ is at least a positive
constant times $n$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Interpolate on $W$ in the ordinary order as in
Proposition~\ref{prop:unitgcd}. All differences
$u^n-u^i$ with $-n\le i<n$ have valuations at two
and three bounded by $O(\log n)$, giving the first
assertion since there are at most seven factors.

If $e\ne j$, take the signed unit coefficient
of $W+W^{-1}-T_j$. It gives $k\mid L C_e(T_e-T_j)$,
so \eqref{eq:vansize} suffices.

Now let $e=j$. Here the two large pairs have the
same eigenvalues on $W$. We use instead
\begin{equation}\label{eq:vangcd}
             \gcd(C_e,T_g-2)\ll n^A u^{g/4}.
\end{equation}
To see this omit the primes two and three,
at polynomial cost. At any remaining common prime,
the order of $u$ divides $g$ and $u^e$ reduces
to $-1$. With $b=\gcd(e,g)$ the residue of $u^b$
therefore has order two, $e/b$ is odd and $g/b$
even. Thus $b\le g/2$. The valuation in $1+u^e$
is the one in $1+u^b$ plus $v_p(e/b)$ by the
binomial expansion, valid also at five with
ramification index two. Since $C_e$ divides
$1+u^e$, the common part divides $(e/b)C_b$
up to the bounded factors from $P_b$, proving
\eqref{eq:vangcd}.

We have $l\mid L C_e$ and $l\mid Ld$. In particular
$l_{(6)}\le n^A$. Taking the gcd in these divisibilities
and using \eqref{eq:vangcd} gives
\[
      l\ll n^A(q/q_{(6)})^2 u^{g/4}.
\]
But $rk=(1+l)C_e$ and $q C_n\le k$, so
$q\ll l u^{-g/2}$. Hence
\[
   q_{(6)}\ll n^A\sqrt l\, u^{-3g/8},\qquad
               C_e\gg l\gg n^{-A}u^{3g/4}.
\]
The first inequality proves the second assertion
since $t=r/(1+l)$, and the last gives
$e\ge 3g/2-O(\log n)$, as claimed.
\end{proof}

\subsection{Two local expectations}

Let $P,P'$ denote the signed vacuum and its
conjugate, and write $\mathfrak j$ for the central
sign, to distinguish it from the codegree $J$.
Use the unit vector and the fixed vector of
Lemma~\ref{lem:fourboundary},
\[
 x=\tfrac12(e_P+e_{P'}-e_{\mathfrak j P}-e_{\mathfrak j P'}),
 \qquad w=\sum_{A\ {\rm signed}}m_A e_A^- ,
 \qquad x_0=\operatorname{pr}_w x,\quad \|x_0\|^2=1/4 .
\]
Here $e_A^\pm=(e_A\pm e_{\mathfrak j A})/\sqrt2$.
We have $S T w=\sum_{A\ {\rm ordinary}}e_A^-$
by taking this component of the $S$-invariant
induction of the unit. Indeed $S$ interchanges
the signed plus and ordinary minus spaces and
preserves the signed minus space, as follows from
the two sector signs. In particular $S T x_0$ has
coefficient $1/8$ at each ordinary induction label.
The corresponding coefficients of $S T x$ are
$\Tr_K(1/F)/2$ at codegree $F$.

\begin{lemma}\label{lem:vanweyl}
Along a subsequence one of the following holds.
\begin{enumerate}
\item $S_2 x=x$ and each supplementary signed label
satisfies $\Tr_K(1/f_A)\to m_A/3$. For every
three-block of ordinary characters the sum of
$\Tr_K(1/F)/2$ tends to one eighth of the number
of characters in the block.
\item Every ordinary character satisfies
$\Tr_K(1/F)\to1/4$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $S_p$ for the $p$-local Weyl operator as in
Section~\ref{sec:localintegral}, and put
\[
             b_p=\langle x,S_p x\rangle\qquad (p=2,3).
\]
These are rational with denominators powers of $p$
dividing the $p$-part of $Ck$ for a fixed integer $C$.
Indeed $x$ is fixed by all the diagonals, so the
local Galois formula of Lemma~\ref{lem:localcolumns}
gives rationality. For the denominator use $S_p=S_*^{-1}S$
on the columns at $P,P'$ with upstairs codegrees
$2E,2E'$. The same bound holds for their
$\mathfrak j$-translates, since the global $S$-entries
only acquire signs. Nor is commutativity needed
off these scalar columns. Use $P_e P_e'=B_e\mid c$
to clear their fixed norm factors. When $p=3$ the
denominator from the two copies of $x$ cancels.
Indeed $S_3$ commutes with $\mathfrak j$ and preserves
the dyadic twist, separating $P,P'$ from their
sign translates. A diagonal at five for $c=5$,
or at two for $c=8,12$, interchanges $P,P'$ and
commutes with $S_3$. Hence
$b_3=(S_3)_{P,P}+(S_3)_{P,P'}$.

For clarity we give the spectral argument yielding
\begin{equation}\label{eq:vanweyl}
                b_2+b_3=1+O(\sqrt t).
\end{equation}
Compress to the space fixed by $T^2$ and all
diagonals. At the odd primes the compressions of
$S$ and $V=ST^2S$ have the same factor $M$.
At a prime $p$ this has eigenvalues $1,-1/p,0$,
respectively on the group invariants, the other
level-$p$ invariants and their complement, by
\eqref{li:trivial}. Here level-$p$ invariants are fixed
by the kernel of reduction modulo $p$.
Thus outside the eigenvalues $1,-1/3$ of $M$
its absolute value is at most $1/5$. At $-1/3$
only the factor at three is nontrivial.

At two, write $C_2$ for the kernel of reduction
modulo two. On its invariants $S_2$ is an involution
and the local factor of $V$ acts as one. On the
orthogonal complement the compression of $S_2$
is zero, by averaging the lower unipotents of
even parameter as in \eqref{li:levels}.
Write $B$ for the compression of $I+2S+\Re V$,
where $\Re$ is Hermitian part. On $x-x_0$ its
quadratic form is $2t+Q_E=O(\sqrt t)$ by the
proof of Lemma~\ref{lem:fourboundary}. All local
projections just used commute with this compression,
including the sign projections of $S_2$ on the
$C_2$-invariants.

The following table records the parts of $x$,
up to an error of squared norm $O(\sqrt t)$,
with the last column denoting squared norm.
\[
\begin{array}{c|c|c|c}
 &\text{at two}&M& \\ \hline
 x_0&C_2\text{-fixed},\ S_2=1&1&1/4\\
 x_-&C_2\text{-fixed},\ S_2=-1&1&B_-\\
 x_3&C_2\text{-fixed},\ S_2=1&-1/3&H\\
 x_*&\text{off the }C_2\text{-invariants}&1&G
\end{array}
\]
Indeed $Bw=4w$, forcing the first local type.
On the $C_2$-invariants the eigenvalues of $B$
are $1+3M$ or $1-M$. Off them $B\ge1-|M|$ on
each eigenspace of $M$. This bounds the discarded
squared norm as asserted, discarding also the first
type orthogonal to $w$. The discarded space is
orthogonal for the compressed forms of $S,S_2,S_3$
as well. Hence, up to $O(\sqrt t)$,
\[
   t=1/4-B_--H/3,\quad b_2=1/4-B_-+H,
                  \quad b_3=1-4H/3 .
\]
This proves \eqref{eq:vanweyl}. Lemma~\ref{lem:vansmall}
now gives $b_2+b_3=1$ exactly for large $n$, since
a common denominator divides $C k_{(6)}$. Their
denominators are coprime and both entries have
absolute value at most one. Thus one equals one,
the other zero.

If $b_2=1$, then $S_2 x=x$ by unitarity. Also
$T_2^2 x=x$, so the factor of $V$ at two fixes $x$.
On the odd upper triangular invariants the two
compressions agree. Consequently $Q_A=\Tr_K(1/f_A)$
on each signed target by the coordinate formulas
of Lemma~\ref{lem:fourboundary}. Here one can first
average the targets over the diagonals since these
traces are constant on their orbits. This proves
the signed assertion.

To see the assertion on ordinary characters in
both cases, project $S T x$ onto twist one.
The part from $x_-$ is killed. Indeed in the
level-two quotient, $S_2 T_2 x_-$ has $T_2$-eigenvalue
$-1$ by $T_2 S_2 T_2=S_2 T_2 S_2$.
The part from $x_*$ is killed by projection onto
$T_2^2$-invariants since $T_2 x_*$ is still off
the $C_2$-invariants, fixed by the even upper
unipotents and by the diagonals. For the diagonals
use that the square of an odd unit is odd.
The part from $x_3$ stays orthogonal to the
three-local invariants. In particular it has
zero sum on each ordinary three-block by
Theorem~\ref{li:invariance}, since at three the
ordinary and signed reductions are separate.
Finally if $b_3=1$ then $H\to0$. Reading the
coefficients of $S T x_0$ gives both assertions.
\end{proof}

\subsection{Keeping a second ordinary index large}

We use an elementary estimate for the primitive
part of $C_n$. For all large $n$ the part supported
on rational primes at which $u$ has order exactly
$2n$ exceeds $\exp(\delta\sqrt n)$ for a fixed
$\delta>0$. Indeed
\[
 \log |N(\Phi_{2n}(u))|=\varphi(2n)\log u+O(1)
\]
by M\"obius inversion, since the sum of
$|\log(1-u^{-i})|$ converges. At a prime not
dividing $2n$ the order is $2n$. At primes dividing
$2n$ the total norm removed is bounded by a
polynomial in $n$. At two and three use the
valuation estimate above. For $p\ge5$ write
$2n=p^b h$ with $p\nmid h$. Use
$\Phi_{2n}(X)=\Phi_h(X^{p^b})/\Phi_h(X^{p^{b-1}})$.
If the residue order is $h$, the valuation gain is one
with $v_p(p)=1$, by expanding the $p$th power about one
in $(u^{hp^b}-1)/(u^{hp^{b-1}}-1)$ since ramification
is at most two. Otherwise it is zero.
The claim follows from $\varphi(2n)\ge\sqrt n$
and $1+u^n=C_n P_n$, since $\Phi_{2n}(u)$ divides
$1+u^n$. The order is the same at conjugate primes.

\begin{lemma}\label{lem:vanprimitive}
If $s$ is constant, then some supplementary
ordinary index is $\gg n$. If all supplementary
ordinary codegrees are fixed except a single moving pair
$H,H'$ of index $i$ with $w_H$ having a positive
limit, then $i\gg\sqrt n$.
\end{lemma}
\begin{proof}
Suppose $s$ is fixed, or pass to a subsequence with
$i=o(\sqrt n)$ in the second case. In the latter case
$k_H=C_i/w_H\ll u^{i/2}$. The reduced numerator of
$s$ is then at most a fixed multiple of $k_H$ by
the mass sum. Thus in either case some prime of
order $2n$ divides $k_D=C_n/s$, hence $k$.
We may take its residue characteristic large.

If $e=0$, use $(W-u^j)(W-u^{-j})$ in the signed
order. In the unit coefficient this kills the $J$-pair
and multiplies the contribution $2/E$ of the spherical
pair by a local unit, since $0<j<n$. The other terms
are integral at the prime since their denominators
are fixed. This is impossible since $E=k$.

For $e>0$ the two spherical values of $W$ are
distinct in residue at the chosen prime. One of
$u^{\pm j}$ must equal $u^e$ there. Indeed multiply
the class by a polynomial in $W$ killing all
other unbounded positions and take the signed
unit coefficient. If there were no match, the
position at $E$ would be the only nonintegral term.
In detail, one can use
$(W-u^{-e})(W-u^j)(W-u^{-j})$ over the splitting
integers. Thus $e=j$ since $0<e,j<n$.

By Lemma~\ref{lem:vansmall} we now have $2e-n\gg n$.
Take a prime at which $u$ has order $2e$. It divides
$C_e$, hence $k$ by $rk=(1+l)C_e$. By the equality
of prime supports of the two dimensions
(Corollary~\ref{li:primeexp}), it divides $k_D$ as well.
Apply the same interpolation argument in the
ordinary order at $u^n$. We have $e<n<2e$, so
$u^{-n}$ has a different residue. Some other position
must then have the same residue as $u^n$, forcing
a supplementary ordinary index $2e-n\gg n$. This
proves the first assertion and rules out the
subsequence in the second.
\end{proof}

\subsection{End of the trace argument}

First suppose $S_2 x=x$. Then $r=1/3$ and $c=12$
is impossible by \eqref{eq:vanbounds}. No fixed
signed static row has odd codegree. Indeed the
limiting trace condition gives six for a scalar
and three for a matrix block. An odd matrix
codegree would force an ordinary matrix block by
dyadic transfer (Theorem~\ref{li:transfer}).
Since $J,J'$ are irrational and $E,E'$ both
tend to infinity, the same transfer excludes
any bounded odd static codegree in the ordinary
order.

At five the fixed signed rows all move, since
at six a nonrational value of $Z$ in $K$ is
excluded by the different, while an integral one
would have to be one by the trace condition and
even by duality. Each of the two fixed pairs of
indices $a,b$ has mass $1/3$. Apply the separate
signed projection $5\sum_T\delta_F^2\le1$ of
Theorem~\ref{li:fourier}, retaining $J$ and these two pairs.
In the limit this gives
\[
                 1+\rho_a+\rho_b\le9/5 .
\]
Neither index can be at least three. Index two
would require scale nine, impossible by the
different. Hence both are $(1,3)$, contradicting
Proposition~\ref{prop:shortthreeup} after dyadic
transfer.

At eight, \eqref{eq:vanbounds} gives
$\limsup O\le1/36$. Every bounded static ordinary
codegree is at least six, since a codegree prime
to three forms a singleton three-block and would
have to be eight by Lemma~\ref{lem:vanweyl}.
If there are $b\ge2$ ordinary moving pairs, then
Cauchy--Schwarz gives
\[
 \liminf O\ \ge\
 \frac{(1-(8-2b)/6)^2}{1+2(b-1)}>1/36 .
\]
Thus only the dimension pair moves. Since
$\limsup s\le1/6$, at least five static rows stay
bounded. If all six stay bounded we contradict
Lemma~\ref{lem:vanprimitive}. Otherwise five
codegrees are six. At least one of the five is a
rational character. Indeed the field of an orbit
of odd size three or five would have discriminant
dividing six to that power by the conductor
formula. Such an abelian field cannot occur, since
a cubic requires conductor at least nine on these
primes, giving discriminant divisible by $3^4$,
and there is no character of order five there.

The rational six-line has a single totally ramified
partner at three by Proposition~\ref{li:conductor}. It cannot
be in the dimension orbit by inertness. If it is
among the six-rows, the limiting mass of this
geometric block is its size divided by six. If
it is the remaining rational line, the limiting
mass is $1/6$ for a block of size two. Both
contradict Lemma~\ref{lem:vanweyl}.

We are left with the second case of that lemma.
Every ordinary pair has mass tending to $1/4$
and every static codegree is eight eventually.
If every supplementary ordinary pair is bounded,
$s$ is constant, already excluded. Hence
$\liminf O\ge1/8$. By \eqref{eq:vanrs} only $c=8$
is possible, and there is precisely one other
moving pair $H,H'$ since every moving pair now
costs at least $1/32$ in the limit. Moreover $r=1/2$
by \eqref{eq:vanbounds}. Write $i$ for the index
of $H$. Lemma~\ref{lem:vanprimitive} gives
$i\gg\sqrt n$. In particular $1/H$, $1/D$ and
$t$ are all $O(\exp(-\delta\sqrt n))$, decreasing
$\delta>0$ as needed.

The two ordinary masses sum to $1/2$ and
$\delta_J=1/2-t-2/J$. We also have $1/J\ll t$.
Indeed $J/J'=u^j$ and $J=kP_j/l$ with
$l\mid L C_e$. More directly,
$w_J=C_j l/k$ is bounded below, so
$t=C_e/k=(C_e/l)w_J/C_j\gg 1/C_j$.
The inequality $2O+\delta_J^2\le1/2$ therefore
gives
\begin{equation}\label{eq:vansat}
    s=1/4+O(\exp(-\delta\sqrt n)),\qquad
    2O+\delta_J^2=1/2+O(\exp(-\delta\sqrt n))
\end{equation}
by completing the square in $s$.

Take $z=(e_P-e_{P'})/\sqrt2$ without the central
sign translates. It has diagonal character of
conductor eight. In the twist-one projection of
$S z$, the ordinary induction coordinates and
their translates contribute squared norm $O/2$
with $O$ denoting the energy. The two positions
at $J,J'$ contribute $\delta_J^2/4$. Thus
\eqref{eq:vansat} approaches the full bound $1/8$
of Lemmas~\ref{li:projection} and~\ref{li:shell} with error
$O(\exp(-\delta\sqrt n))$. In particular $z$
is within $O(\exp(-\delta'\sqrt n))$ of the
invariants of all odd local factors, for some
$\delta'>0$. Indeed in the upper triangular
invariant space at the odd primes their product
of compressed Weyl operators has norm at most
$1/3$ off the joint invariants. At two the norm
on this diagonal type is at most $1/\sqrt8$.
The target of the twist-one projection is already
of inverse diagonal type by the Weyl relation.

It follows that the entry of $S_2 z$ at the
ordinary Perron position differs from the
corresponding entry of $S z$ by
$O(\exp(-\delta'\sqrt n))$. The latter entry
is $-\delta_D/(2\sqrt2)$ and tends to
$-1/(8\sqrt2)$ with the same accuracy, again
decreasing $\delta'$ if needed. But the local
entry is rational. Indeed the Galois rule of
Lemma~\ref{lem:localcolumns} on the difference of
the two columns gives the same quadratic sign as
on $\sqrt2$. Its denominator is polynomial in $n$
by applying the same lemma on the row at $D$ and
using Lemma~\ref{lem:vansmall}. For this transposition
the local Weyl element is symmetric, as seen by
writing its inverse as
$T^b S T^b S^{-1}T^b$ with $b$ one at two and
zero at the other local factors. The scalar
column argument again works regardless of any
matrix block on the signed side.
Such rational approximation is impossible by
taking the norm of the difference with
$-1/(8\sqrt2)$. This proves the lower bound
in Theorem~\ref{thm:vanishing}. The finiteness
of $E/D$ follows from $0<E/D\le1$ and
$(E/D)'\le 2s/t$ by \eqref{eq:vanparam}, with
the same formulas in the spherical case.
\hfill$\square$

\begin{corollary}\label{cor:vanratio}
For complex fusion categories of rank eight, with
$E$ maximized by transport, the ratio $E/D$
belongs to a finite set.
\end{corollary}
\begin{proof}
By Theorems~\ref{thm:overview}, \ref{thm:nonsimple}
and~\ref{thm:highfinite} we need only supplement
Theorem~\ref{thm:vanishing} by finitely many
Grothendieck rings. A fixed ring allows only
finitely many signed orders. Indeed in a choice
of lifts every structure constant in that order
is a difference of two multiplicities with
prescribed sum. The dimension character is among
the finitely many scalar characters of this order.
\end{proof}

\subsection{An obstruction from the numerator of the ordinary mass}

\begin{proposition}\label{prop:vanobstruction}
In a simple commutative rank-eight ring with quadratic
dimension field put $D/D'=u^n$ and write
$s=\Tr_K(1/D)$ in lowest terms. Apart from finitely many
rings, if a given realization has no pseudo-unitary
conjugate, the numerator of $s$ is divisible by
the entire part of $C_n$ on primes where $u$ has
order $2n$. In particular this numerator exceeds
$\exp(\delta\sqrt n)$ for an absolute $\delta>0$.
\end{proposition}
\begin{proof}
Suppose the contrary along an unbounded sequence.
Fix $K$ and $\alpha=E/D$ by
Lemma~\ref{lem:unitprime} and Theorem~\ref{thm:vanishing},
maximizing $E$. We have $n\to\infty$ by the ordinary
mass argument, and $\alpha<1$. Since $N(\alpha)$
is a positive integer, $\alpha'/\alpha=u^{n-e}>1$.
Thus $n-e$ is fixed and positive. The strict
maximality of $n$ on both orders follows by generation
as before. For a spherical realization identify the
two orders and apply generation downstairs.

Take a prime $p$ of order $2n$ dividing $k_D$.
Then $p\mid k$ and $p\to\infty$. In the signed
order all occurrences of the eigenvalue $u^e$
of $W$ remain distinct in residue from the other
eigenvalues, since $0<e<n$ and every other
exponent is between $-n$ and $n$.
For every position with that eigenvalue the
codegree $F$ satisfies $E/F=l_F\in\Z_{>0}$
and $l_F t\le1$, by its reciprocal mass together
with that of its conjugate. All are scalar
positions, since the only possible matrix block
has rational codegree. Interpolation on $W$
leaves, up to a local unit, just
\[
                     \frac1E \sum_F l_F
\]
in the unit coefficient. This is impossible since
$E$ is a nonunit there while the sum is a positive
bounded integer by Theorem~\ref{thm:vanishing}.
Thus $k_D$ contains no such prime, proving the
divisibility by $s=C_n/k_D$. Use the estimate
preceding Lemma~\ref{lem:vanprimitive} to finish.
\end{proof}

\section{A divisibility argument in dimension three}
\label{sec:fixedplane}

The following finiteness result holds in every fixed rank.
The bounded codegrees may be rational or irrational,
and one further rational codegree has no prescribed bound. Write $d$ for the vector of Perron dimensions,
with unit coordinate numbered zero.

\begin{theorem}\label{thm:fixedplane}
Fix a rank $r$ and a bound $M$. Among the simple
commutative Grothendieck rings of complex fusion
categories with a spherical realization and
$[\Q(D):\Q]=2$, only finitely many have the
following property. After deleting $D,D'$ and at
most one rational codegree, every remaining
codegree and its conjugate are at most $M$.
\end{theorem}

\subsection{The rational space}

Suppose there is a sequence of such rings with
$D\to\infty$. The grading is trivial by simplicity.
The field $K$ can be fixed by Lemma~\ref{lem:unitprime},
and both dimension characters have field $K$.
Every codegree belongs to $K$ by \cite[\S2]{R7}.
We may fix all bounded rows. Indeed their entries
are algebraic integers of bounded degree, bounded
with all their conjugates by row orthogonality.
This also fixes the rational orthogonal projection
$P$ off these rows, since the rows being removed
form a union of Galois orbits.

The spherical dimension orbit has to be $D,D'$
eventually. Its codegree is divisible by $D$ by
induction, so cannot stay bounded with its conjugate.
An unbounded rational codegree would have to occur
twice to be this orbit. Thus we can work positively
after transport, by equality in Perron domination.
In particular every $d_i$ divides $D$ by \cite{BSP}.
For $i\ne0$ we have $|d'_i|<d_i$ by simplicity,
since $XX^*$ for a nonunit simple generates.
We will use in particular that $d_i$ is irrational.

Write $U=D/D'=u^n$. The mass $s=1/D+1/D'$ tends to
a fixed rational $s_0>0$. Indeed in the reciprocal
sum the only other term that can vary is one
positive reciprocal tending to zero. Thus $D'$ is
bounded and $n\to\infty$. Also $s_0\le1/\sqrt c<1$
by projection in the positive center, with
$c=\disc K$. Put
\[
           H=P e_0/s_0,\qquad
           V=\operatorname{im}P,\qquad V_0=V\cap e_0^\perp .
\]
Then $H_0=1$, $\|H\|^2=1/s_0$ and $H\perp V_0$.

First, if all supplementary rows are fixed, then
$d=H+\sqrt U\,v$ for a fixed real vector $v$ up
to sign, since $V_0$ has dimension one. Its
coordinate squares are rational since $V_0$ is
rational and $\|v\|^2=1/s_0$. Choose $i\ne0$ with
$H_i\ne0$. Then $v_i\ne0$ by irrationality. From
\[
       s_0 v_i^2 D=v_i^2+(d_i-H_i)^2
\]
we see that $d_i$ divides a fixed nonzero integer
after clearing denominators, but
$|N(d_i)|\to\infty$ since $d_i'\to H_i$.

We may therefore suppose the extra rational
codegree $k$ tends to infinity. Its character
$z$ is rational, since it occurs just once.
Now $V$ has dimension three. We have
\begin{equation}\label{eq:planescalars}
 s=s_0-1/k,\quad D=hkP_n,\quad C_n=h(s_0 k-1),
 \qquad T_n+2=B_n h^2(s_0 k-1)^2
\end{equation}
with $h$ a positive integer. Here $k\mid D$ by
induction and $P_n$ is primitive. Fix the parity of
$n$. Up to a fixed positive integer multiplier $C$,
\begin{equation}\label{eq:planecong}
             k\mid C(T_n-2),\qquad
             k\mid C(B_n h^2-4).
\end{equation}
Indeed the unit coefficient of $W^2-1$, with $W$
the translated vacuum, is $s(T_n-2)$ plus fixed
terms. Substitute \eqref{eq:planescalars}.
In what follows a fixed multiplier may be increased
from line to line. In particular $\gcd(k,h)$ stays
bounded. Also $h=o(\sqrt k)$ implies $B_n h^2=4$
eventually.

Put $\xi=z-H\in V_0$. Fix a rational linear map
of the rational plane $V_0$ taking each vector
to a perpendicular one, with squared norm scaled by
a fixed positive rational $m$. For instance take
a quarter turn multiplied by the square root of
the determinant of a rational Gram matrix.
Denote its value on $\xi$ by $v$. The entries of
$\xi,v$ have bounded denominators, and
\[
     \|\xi\|^2=k-1/s_0,\qquad
     d=H-\frac{\xi}{s_0 k-1}+\lambda v,\qquad
     \lambda^2=\frac{kU}{m(s_0 k-1)^2}.
\]
Indeed $(d,z)=0$ determines the component on $\xi$,
and what precedes $\lambda v$ has squared norm
$1/s$. By conjugate orthogonality
\[
     \lambda\lambda'=\frac{-k}{m(s_0 k-1)^2},\qquad
     (\lambda+\lambda')^2=\frac{k(T_n-2)}{m(s_0 k-1)^2}.
\]
Choose the sign of the perpendicular map so
$\lambda>0$, taking a subsequence as needed. Then
$v_i>0$ for $i\ne0$, and we have
\begin{equation}\label{eq:planeabsolute}
 \lambda\asymp h\sqrt k,\quad
 |\lambda'|\asymp 1/(h k^{3/2}),\quad d'\to H .
\end{equation}
Here $\asymp$ means that the ratio is bounded above
and below by fixed positive constants.

\subsection{A product estimate}

\begin{lemma}\label{lem:planeproduct}
Let $I$ be any set of positions with pairwise
nonproportional coordinate functionals on $V$.
Then
\begin{equation}\label{eq:planeproduct}
         \prod_{i\in I}|N(d_i)|\le C h^2 k^{3/2}.
\end{equation}
If $\gcd(k,z_i)$ stays bounded for each $i\in I$,
the bound improves to $C h^2$.
\end{lemma}
\begin{proof}
For distinct $i,j\in I$ the common divisor of
$d_i,d_j$ is bounded as an ideal. Indeed their
simultaneous vanishing on $V$ cuts out a rational
line. If this line has unit coordinate zero,
the two functionals span the unit coordinate.
Otherwise in the slice with unit coordinate one
they vanish together at a fixed rational vector $a$.
Thus $d-a$ has entries rational linear combinations
of $d_i,d_j$, with fixed coefficients. Any common
divisor divides $D$ and therefore, up to a fixed
factor, the nonzero rational $(a,a)$. This proves
in particular that $\prod_{i\in I} d_i$ divides
$C D$.

We record the gain at primes dividing $k$.
Use a valuation over $p$ normalized by $\operatorname{val}(p)=1$
and put $e=v_p(k)$. In valuation inequalities an
error denoted by $O_p(1)$ is bounded independently
of the sequence and is zero outside a fixed finite
set of primes. We may treat bounded exponents at
the exceptional primes by the preceding divisibility.
For the others, \eqref{eq:planescalars} and
\eqref{eq:planecong} give
\[
 \operatorname{val}(D)=\operatorname{val}(D')=e+O_p(1),
 \qquad \operatorname{val}(\lambda)=\operatorname{val}(\lambda')
                                           =e/2+O_p(1).
\]
The trace $\lambda+\lambda'$ has valuation at
least $e-O_p(1)$. The expression for $d$ therefore
gives
\begin{equation}\label{eq:planechi}
 \operatorname{val}(d_i-z_i),\
 \operatorname{val}(d_i'-z_i)\ge e/2-O_p(1),
 \qquad k\mid C\big(N(d_i)-z_i^2\big).
\end{equation}
In the last divisibility use the trace and norm of
$\lambda$ and $H-\xi/(s_0 k-1)\equiv z$ modulo $k$
up to fixed factors.

At most one $i\in I$ can contribute more than
$O_p(1)$ to the valuation of the product of norms.
Indeed if one conjugate has large valuation then
so does the other by \eqref{eq:planechi}, and we
have bounded the common divisors. At that position
\[
      \min\{\operatorname{val}(d_i),
              \operatorname{val}(d_i')\}\le e/2+O_p(1).
\]
To see this use the two fixed entries
\[
 P_{0i}=d_i/D+d'_i/D'+z_i/k,\qquad
 P_{ii}=d_i^2/D+(d'_i)^2/D'+z_i^2/k .
\]
If both valuations were larger, the first entry
would force the same lower bound on $z_i$ up to
fixed factors, contradicting the second since
$P_{ii}$ is fixed and nonzero. The larger valuation
is at most $e+O_p(1)$ by divisibility. This gives
$3e/2+O_p(1)$ in place of $2e+O_p(1)$ for the
product of norms. If the indicated gcd's stay
bounded, \eqref{eq:planechi} instead gives $O_p(1)$.
Together with $N(D)=B_n h^2 k^2$ these are the
two assertions.
\end{proof}

\subsection{When the limiting directions have disjoint supports}

Pass to limits $v/\sqrt k\to v_*$ and
$\xi/\sqrt k\to\xi_*$. The first vector is
nonnegative. If $H_i(v_*)_i\ne0$ somewhere, these products
have both signs as $i$ varies since $(H,v_*)=0$.
Choose two such positions of opposite sign. Their
coordinate functionals are independent on $V$ by
evaluation on $H,v_*$. Both norms have size
$\asymp h k$ by \eqref{eq:planeabsolute}, contrary
to Lemma~\ref{lem:planeproduct}.

Thus $v_*$ vanishes on the support of $H$. In the
rational plane $V_0$ this determines a rational
line. Indeed some $H_i\ne0$ off the unit, and no
such coordinate vanishes identically on $V_0$
since $v_i>0$. Take rational perpendicular
directions $a,b$ in $V_0$, with $b$ along $v_*$.
Write
\[
           \xi=p a+q b,\qquad
           v=\gamma p b+\delta q a ,
\]
where $\gamma,\delta$ are fixed nonzero rationals.
Then $|p|\asymp\sqrt k$, $q=o(\sqrt k)$ and
$p,q$ have bounded denominators. Moreover $q\ne0$
and we can choose two positions $i,j\ne0$ with
nonzero $H_i,H_j$ of opposite signs, since
$(H,v)=0$. Their functionals are independent as
$v_i,v_j>0$. Each norm now has size
$\asymp h\sqrt k\,|q|$.

If $q$ stays bounded take it fixed.
At either position $l=i,j$, $z_l=H_l+p a_l$
with $a_l\ne0$. The gcd of $z_l$ and $k$ is
bounded, since
\[
       k=1/s_0+\|a\|^2p^2+\|b\|^2q^2
\]
takes a fixed positive rational value at the
root of the linear polynomial $H_l+p a_l$.
The improved bound in Lemma~\ref{lem:planeproduct}
is impossible.

We may therefore take $|q|\to\infty$. Choose a
third position $l$ with $b_l\ne0$. It gives a
third direction, since $b_i=b_j=0$, and $H_l=0$.
Here $|z_l|\to\infty$, of order $\sqrt k$ if
$a_l\ne0$ and of order $|q|$ otherwise. Also
$d_l\asymp hk$ and
\[
          d_l'=-z_l/(s_0 k-1)+O(1/(hk)).
\]
Thus $|N(d_l)|\asymp h|z_l|$.
The product estimate on the three positions yields
\[
             h q^2|z_l|\le C\sqrt k .
\]
This excludes $a_l\ne0$ and gives $h=o(\sqrt k)$,
hence bounded $h$ by \eqref{eq:planecong}.
But now $|N(d_l)|=O(|z_l|)$ with $z_l^2=o(k)$.
The divisibility in \eqref{eq:planechi} forces
$N(d_l)=z_l^2$, which contradicts $|z_l|\to\infty$.
This proves Theorem~\ref{thm:fixedplane}.
\hfill$\square$

\begin{corollary}\label{cor:fixedgeneral}
Fix $M$. There are only finitely many simple
commutative rank-eight rings with quadratic dimension
field for which all formal codegrees except $D,D'$
are at most $M$. No spherical hypothesis is needed.
\end{corollary}
\begin{proof}
The six remaining codegrees together take only
finitely many values by boundedness of all their
conjugates. Thus $s$ takes only finitely many
values. Apply Proposition~\ref{prop:vanobstruction}
and then Theorem~\ref{thm:fixedplane}.
\end{proof}
\section{Large codegrees in a positive realization}
\label{sec:pularge}

We work in the positive center. We continue to
assume simplicity, commutativity, rank eight and
quadratic $K$. We use a pseudo-unitary conjugate
whenever one exists. Thus in this section the
vacuum pair has codegrees $D,D'$ and the indicator
is the vector of actual second indicators, with signs.
In particular for moving pairs we have
\begin{equation}\label{eq:pularge}
 c\sum\delta_F^2\le1,\qquad
 c\sum(a\delta_F+\sigma\epsilon_F)^2\le C^2,
\end{equation}
where $(a,\sigma,C)=(4,1,3)$ at five and
$(2,\pm1,2)$ at even discriminant. This is
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} on the difference of the
vacuum and its conjugate. It counts repetitions
since the indicator entries on induction belong to
$K$ by the formula with insertion.
Throughout this section we use the exclusion of
codegree three in Theorem~\ref{thm:threecolumn}
below.

\begin{proposition}\label{prop:pularge}
There is an absolute bound on the third largest
of the larger members of the moving pairs.
\end{proposition}

\begin{proof}
Suppose three larger members tend to infinity.
By Theorem~\ref{thm:golden} we have three pairs
and two static rows with codegrees $f\le h$.
They are at least four by \cite[Lemma~2.7]{R7}
and Theorem~\ref{thm:threecolumn}, whose proof
is independent of this section.
Put $x=1-1/f-1/h$, using limits for variable entries.
On every moving pair the limiting values satisfy
$\delta_F=w_F$ and $\epsilon_F=Q_F$ by the norm
of the indicator. Thus $x\le\sqrt{3/c}$.

\paragraph{The two indicator values.}
Let $b$ denote the sum of the evaluations on the
indicator divided by the corresponding codegrees on
the two static rows. The vacuum sum projection
\cite[\S14.1]{R7} gives
\[
       \sum Q_F^2+2\sum_{\rm static} z_i^2\le1,
           \qquad b=z_1+z_2,\quad \sum Q_F=1-b ,
\]
where $z_i$ is the mean of the two conjugate
evaluations divided by the codegree at row $i$.
In particular $b\le1$. Now $x\ge1/2$ gives
$c=5,8,12$ and \eqref{eq:pularge} gives
\[
 4x+1-b\le3\sqrt{3/5}\quad(c=5),\qquad
 2x+1-b\le2\sqrt{3/c}\quad(c=8,12).
\]
At five this leaves $4,4$ or $4,5$, and at twelve
just $4,4$. At eight it leaves $4,4$, $4,5$,
$4,6$, $4,7$ or $5,5$. Each five and seven has
indicator one by odd isolation. For $4,h$ with $h=5,6,7$ the
indicator evaluations are even integers at the even
rows, with the displayed squared norm constraint.
Thus $b\le7/10$ for $4,5$ and $4,7$, and $b\le5/6$
for $4,6$. These bounds and $b=2/5$ at $5,5$ exclude all four
lists.

Both codegrees are therefore four. Each indicator
evaluation is an even integer, since the character
field at a repeated four is rational or Gaussian
by the different and the row difference bound.
The inequalities force $b=1$, with both evaluations
two. Hence $V=ST^2S$ sends the sum of the vacuum
pair to the sum of the two four-labels by equality
in the norm projection. Apply $S$ and read on
induction. Each moving mass $w_F$ is in
$\tfrac14\Z$ by the character formula on the two
four-labels. Three positive such masses cannot
sum to $1/2$.
\end{proof}

\begin{theorem}\label{thm:puthree}
There is an absolute constant $M$ such that in
the setting of this section at least three of the
six codegrees outside $D,D'$ are at most $M$
together with all their conjugates. If exactly
three positions meet this bound, the other three
form a moving pair and a static row.
\end{theorem}
\begin{proof}
Pass to a subsequence with $D\to\infty$ and every
orbit either fixed or with its largest member
tending to infinity. A bound on $D$ would suffice,
since it would bound all structure constants.
The assertion about three bounded positions is
equivalent to excluding sequences with fewer than
three fixed positions. We will exclude exactly
three as well unless there are two unbounded pairs.

First suppose only the dimension pair is unbounded
among the moving pairs. Use limits and suppose at
most three positions are fixed. We have $cs^2\le1$.
If a moving pair of mass $w$ is fixed, then
$s+w\ge2/3$ and $(s+w)^2\le(1+1/\rho_1)/c$.
This forces five. Three is inert, so $s+w\ge3/4$.
The index must be one since $(1+9/5)/5<9/16$.
At index one, scale two gives a line by the
two-vector argument in Section~\ref{sec:golden}.
Thus $w\le1/3$, forcing $w=1/3$, the remaining
fixed codegree four and $s=5/12$. At this odd
scale $Q_F=1/3$ by dyadic isolation. The four
contributes at most $1/2$ to the indicator sum
by evenness and the norm projection. Thus
$4s+Q_D\ge 4s+1/6>3/\sqrt5$, impossible.

All fixed rows are therefore static. Two would
already require $s\ge1/2$ if both are at least
four. Let the three fixed codegrees be $f\le h\le k$.
Write $Q=Q_D$ in the limit. The two moments of
Proposition~\ref{li:constant} give
\[
 Q\ge 3\big(s^2+2/f^2+2/h^2+2/k^2\big)-1-s.
\]
Now $s\ge1/4$ gives $c=5,8,12,13$. At five the
lower bound $Q\ge5s^2-5s+1$ gives $s<23/60$
by $4s+Q\le3/\sqrt5$. Thus only
$(4,4,k)$ with $k\le8$ or $(4,5,5)$ is possible.
At eight $s\le1/\sqrt8$ leaves $k\le6$ in the
first list and at twelve and thirteen only
$(4,4,4)$ is possible. At $(4,4,8)$ we obtain
$4s+Q\ge89/64>3/\sqrt5$. At $(4,5,5)$ odd
isolation gives $Q\ge1/10$, impossible at both
five and eight.

For completeness, each evaluation on a four is
an even integer also with three fours, since
there is no cubic field unramified outside two,
and a real quadratic field would violate the
row difference bound. At thirteen we use the
separate $V$ projection $|Q|\le1/\sqrt{13}$
from Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. At three fours we have
$1/16\le Q<1/2$, impossible for a half-integer.
For $(4,4,k)$ with $k=5,7$ use
$Q\in1-1/k+\tfrac12\Z$. The moment lower bounds
are $-1/25,-5/49$ respectively, and the upper
bounds from \eqref{eq:pularge} are less than
$1/5$. This leaves neither value of $k$.
Finally at $(4,4,6)$ we have
$-1/12\le Q<1/6$ and $Q\in\tfrac16\Z$.
Thus $Q=0$. Evenness and the squared projection
force the evaluations at the three rows to be
$2,2,0$. The two four-labels again saturate the
projection exactly, making $s\in\tfrac14\Z$
before taking limits. Its limit is $1/3$.

By Proposition~\ref{prop:pularge} it remains to
consider two unbounded moving pairs, with at
most two fixed positions. Let $x$ be the limiting
sum of the two unbounded masses. If a fixed pair
of index $i$ accounts for the two positions,
Cauchy--Schwarz gives $c\le 2+1/\rho_i$, forcing
$c=5$ and $i=1$. But then $x\ge2/3>\sqrt{2/5}$.
If all fixed positions are static, then
$x\le\sqrt{2/c}$. Also $x\ge1/2$,
leaving five or eight. The limiting sum of the
$Q_F$ on the two unbounded pairs is nonnegative
by the static projection used above. Consequently
$4x\le3\sqrt{2/5}$ at five, impossible.
At eight $x=1/2$ forces two fours and a zero
indicator sum on the moving pairs in the limit.
Again the four-entries are exactly two, making
both moving masses positive multiples of $1/4$
before taking limits. This leaves no room for the
remaining static entries. This proves the theorem.
\end{proof}
\section{Two formal codegrees equal to four}
\label{sec:fourblocks}

\begin{theorem}\label{thm:fourblocks}
In the setting of Section~\ref{sec:pularge} only
finitely many rings have two or more formal codegrees
equal to four.
\end{theorem}

We prove the theorem by contradiction. As before,
pass to a sequence with $K$ fixed, $D\to\infty$
and each supplementary orbit fixed or unbounded.
Write $s=1/D+1/D'$ and use the same notation
for its limit, which is positive by
Theorem~\ref{thm:vanishing}. By
Theorems~\ref{thm:fixedplane} and~\ref{thm:puthree}
we need only consider the following two cases.
\begin{enumerate}
\item Exactly two supplementary static rows are
unbounded and there is no unbounded supplementary
moving pair.
\item There is one unbounded supplementary moving
pair $H,H'$ and at most one unbounded static row.
\end{enumerate}
In the second case put $w=1/H+1/H'$ and $x=s+w$.
If the two remaining positions after the fours
are static with codegrees $g,h$, then
\[
       x=\tfrac12-1/g-1/h .
\]
Write $b_i=\chi_i(\nu)$ and $z_i=b_i/f_i$ on a static row.
In particular $z_i\to0$ at an unbounded static row.
Use $d,e$ for the limits of $Q_D,Q_H$. The limiting
difference projections are
\begin{equation}\label{eq:fourblocks}
 c(s^2+w^2)\le1,\qquad
 c\big((as+\sigma d)^2+(aw+\sigma e)^2\big)\le C^2
\end{equation}
for $(a,\sigma,C)=(2,\pm1,2)$ at even $c$, and
$(0,1,1),(2,-\eta(2),2),(4,-\eta(2),3)$ at odd $c$,
where $\eta$ is the quadratic character. Use
\cite[\S14.1]{R7} and the vanishing of the two
large-member entries of $V$.

\subsection{A pair of columns}

There are at most three fours by the reciprocal sum.
All are rational characters with distinct supports.
Indeed the only possible quadratic field is Gaussian
by the difference bound, and a cyclic cubic cannot
ramify at two alone. The real part of a Gaussian
pair or the half-sum of two rational rows of the
same support has integral entries of squared length
two. Orthogonality to the positive row gives a
nonidentity invertible. The distinct supports give
distinct dyadic residues.

Choose two such labels $A,B$, in dyadic blocks
$0,1$ respectively. Use $\mathcal I$ for the eight
induction labels, $P,P'$ for the vacuum pair and
write
\[
 u=4Se_A,\quad v=4Se_B,\quad
 U=(u,v)|_{\mathcal I},\quad G=U|_{\{A,B\}},\quad
 M=8I+2G-U^tU .
\]
Here $e_A,e_B$ denote coordinate vectors. We use
the column argument of \cite[\S16, especially
Lemma~16.7]{R7}. Both full columns are integral and
supported on twists of two-power order. On induction
they are constant on character orbits and have
entries one on $P,P'$. Their sums on each dyadic
block are four for the source block and zero for
the others. With $l=v_2(D)\ge2$, normalized at two,
both entries at row $i$ have parity
$[v_2(f_i)=l]$ by the principal central congruence.
Call such a row \emph{high}. Also
$4\mid f_i u_i,f_i v_i$ by symmetry.
Any rational row sharing a four-residue has codegree
divisible by four, since the squared length of the
difference is $f_i+4$. The same argument works at
any row unramified at two, using the product of the
difference with its dual.

We have $G=G^t$ and $M\succeq0$ by weighting the
full Gram matrix by $(1+\Re\theta)/2$. There is
a useful equality condition. For $a\in\ker M$,
extend $a$ by zero outside $A,B$ and $\beta=Ua$ by
zero off induction. All remaining support of
$4Sa$ has twist $-1$. Consequently
\[
 S\beta=2a+2T^{-1}Sa,\quad V\beta=\beta,\quad
 \sum_{i\in\mathcal I}\frac{\beta_i}{f_i}=\frac{a_A+a_B}2,\quad
 \sum_{i\in\mathcal I}\frac{\beta_i\chi_i(\nu)}{f_i}=a_A+a_B .
\]
Indeed $\beta=2(I+T)Sa$, and $T^2$ fixes $S\beta$.
Take the vacuum entries of the first two equations.

Write $Y=2Ve_A$, and use also the version with $B$.
On induction $Y$ is integral with block sums two
on the source block and zero elsewhere. Its entries
at $P,P'$ both equal $b_A/2$. This integer is
zero or one. Indeed the squared length is four,
so a negative value would require two entries
$-1$ and an additional sum four with just two
squares left. If the full norm is used on induction then
$\sum Y_i/f_i=1/2$ by applying $S$. Finally
\begin{equation}\label{eq:fourY}
          \sum_{\mathcal I} u_i^2\le4+2u_A+2Y_A .
\end{equation}
Indeed the normalized trace of
$1+2\theta+\theta^2$ on two-power twists is four
at one and zero at $-1,\pm i$, and is one above
order four. Apply this to the first two moments
of $u_i^2$.

\paragraph{The finite calculation.}
In \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}} place $P,P'$ and
the four remaining labels among the blocks, allowing
singletons outside $0,1$. Neither four-block can be
a singleton by integrality of its reciprocal mass.
Nor can it consist of a four and one Perron label
alone, since the block indicator identity
(Theorem~\ref{li:transfer} and Corollary~\ref{li:even}) would give
\[
     \chi_D(\nu)/D=1/D+(1-b_A)/4
\]
after conjugating if needed. The left side tends
to zero. Take the four remaining entries of each
column in $[-2,2]$. Indeed their squared sum is at most
$8+2u_A-u_A^2-2\le7$ for the first column, and
similarly for the second. The block sums determine
the entries on $A,B$. Use the symmetry, parity
and Gram tests above. For each kernel relation on
the reciprocal masses the five weights
$s,1/f_1,\ldots,1/f_4$ are positive with sum $1/2$.
Thus twice the required weighted sum must lie strictly
between the extreme coefficients unless all agree.

Write a pair of signs for the two entries of a row
of $U$ if both are $\pm1$, and write $0$ for $(0,0)$.
Use upper triangular entries to specify symmetric
matrices. At least one Perron label belongs to block
$0$ or $1$. When $P,P'$ share a block choose it
to be block $0$. The result is as follows, allowing
interchange of the two columns in the third row
together with interchange of their source labels.
\[
\begin{array}{c|c|c}
 G &\text{four remaining rows of }U&M\\\hline
 (1,-1,3)&0,0,+-,++ &(4,0,0)\\
 (3,-1,3)&0,0,--,++ &(0,0,0)\\
 (2,0,2)&(-2,0),(0,2),+-,+- &(0,0,0)\\
 (2,0,2)&--,-+,+-,++ &(2,-2,2)\\
 (0,0,2)&-+,+-,+-,++ &(2,0,2)\\
 (0,0,2)&0,(0,2),+-,+- &(4,0,0)
\end{array}
\]
In the first two and last two rows, a negative
second entry belongs to block $0$ and a positive
one to block $1$.

\paragraph{A common exclusion.}
In row three the two single rows $(-2,0),(0,2)$
have rational characters, with codegrees $h,g$.
The positive two belongs to a four-block, so $g\ge8$.
Also $h$ is even. The two kernel identities give
\[
           1/h=s+1/g,\qquad 3/h+1/g=1/2 .
\]
This requires $h>6$, hence $h=g=8$ and $s=0$,
impossible. This calculation applies regardless of
the location of $P,P'$.

\subsection{Separated Perron labels}

In this case two splits in $K$ since one of the
Perron residues agrees with a rational character.
Thus $c\equiv1\bmod8$ and $c\ge17$.
A further fixed moving pair is impossible. Indeed
in the limit at most three moving masses would
sum to $1/2$ after the two fours and any unbounded
static rows. Their sum squared times $c$ is at most
$2+1/\rho_1$ by Cauchy--Schwarz, which is too small
since $T_1\ge 4\sqrt c$ in the split case
by the unit equation.

There are thus at most two fixed static rows besides
$A,B$. Any such row sharing one of their blocks
has codegree divisible by four. For a nonrational
pair with common codegree $f$, the difference of
the characters divided by the square root of their
field discriminant $\Delta$ is integral, with squared
length $2f/|\Delta|$. Thus $|\Delta|\le f$ and
$|\Delta|\mid 2f$, with $|\Delta|\mid f$ for a
nonreal pair by duality. The mass bound
$1/2-2/f\le\sqrt{2/17}$ gives $f\le12$.
At $f=6,10$ these discriminant tests exclude
ramification at two. Odd codegrees are isolated.
The same divisibility by four holds for any
unbounded rational character in a four-block and
for either member of $H,H'$ there by splitting.
If two unbounded static rows have a common
codegree and are conjugate, their indicator
entries still tend to zero.

If there are two unbounded static rows, each
four-block needs one of the two fixed rows by
the block indicator identity. Indeed with no such
row the four contributes $\pm1/4$ to the difference
between the two block sums. All other contributions
tend to zero, using conjugation first if the block
contains $P'$ alone among the Perron labels.
Thus each fixed codegree is at least eight, contrary
to $s\ge1/4>1/\sqrt{17}$.

There must be an unbounded moving pair. Its two
rows in $U$ agree. The other two positions are
static, with codegrees $g,h$. If either is unbounded
it is rational, since at most one is unbounded.
In the column test impose the divisibility by four
in the two four-blocks, and exclude a high singleton
by reciprocal integrality. After the common
exclusion above the possibilities, up to interchange,
are
\[
\begin{array}{c|c|c|c}
 G& H,H'&g,h&M\\\hline
 (1,1,1)&+-&-+,-+&(2,2,2)\\
 (2,0,2)&+-&-+,-+&(2,2,2)\\
 (2,0,2)&0&-+,+-&(4,0,4)\\
 (0,0,2)&+-&-+,++&(2,0,2)
\end{array}
\]
In the first row $H,H'$ are together in one
four-block and $g,h$ in the other. In the last
two rows $g,h$ occupy separate four-blocks.

Here $g,h$ are high, and each is at least eight.
This follows from $l>2$ except in the first row,
where they are at least twelve by their block.
Therefore $x\ge1/4$ and $c=17$. Moreover $b_A=b_B=0$.
Indeed $b_A=2$ would use one entry of $Y$ on each
Perron label. The block sums require an additional
$+1$ and $-1$, using the entire norm. Neither can
be on $H,H'$ since their entries agree. But the
reciprocal pairing is at most $s+1/4<1/2$ eventually.
The same applies at $B$.

In the first row the block with $g,h$ gives
$z_g+z_h=1/4+1/g+1/h$ in the limit by using the
conjugate with large Perron member in that block.
Thus $d+e=1/4+x>\sqrt{2/17}$. In the other rows
the equal valuations and $x\le\sqrt{2/17}$ give
\[
                     (g,h)=(8,8),\ (8,24)
\]
up to order. In the second list the two characters
are rational, so $gh B_n B_m$ must be square by
the determinant, where $H/H'=u^m$. This is
impossible since $B_1=17$. At $(8,8)$ the second
row gives $w=1/g+1/h$ by the kernel difference,
so $s=0$. In the last two rows both characters are
rational by their distinct column entries. All
characters are then real, so all simples are
self-dual. The half-difference congruence
\cite[\S15.1]{R7} for distinct rational rows $i,j$ in a block is
\begin{equation}\label{eq:fourhalf}
         f_i+f_j\equiv2(b_i-b_j)\pmod8 .
\end{equation}
It follows by pairing the integral half-difference
with $\nu$ modulo two. Hence $b_g,b_h\equiv2\bmod4$.
Now $d+e=1-(b_g+b_h)/8$ is a half-integer of
absolute value at most $\sqrt{2/17}$. This requires
$b_g+b_h=8$, contradicting
$2(b_g^2+b_h^2)\le64$ by the norm projection.

\subsection{The common Perron block}

\paragraph{The first four rows of the table.}
The third row has been excluded. In the fourth
row the four remaining characters are rational,
since their column entries distinguish them.
Their codegrees are multiples of eight. Write
$f,g,h,k$ for these codegrees in the order shown.
Use the kernel sum to get
\[
            s=1/f-1/k,\qquad 2/f+1/g+1/h=1/2 .
\]
Thus $f=g=h=8$, leaving at most one unbounded
supplementary position.

In the first two rows use the second column.
Write $f,g$ at second entries $-1,1$ and $h,k$
at the zeros. Then
\[
           s=1/f-1/g,\qquad 2/f+1/h+1/k=1/2 .
\]
Both $f,g$ are rational rows with valuation two,
so $f\ge12$ by its block. Also $f$ is bounded
by the positive limit of $s$. Static $h,k$ would
both be bounded by the second equation, so they
must be an unbounded moving pair. Its mass
$w\ge1/3$ gives $c=5,8$ by \eqref{eq:fourblocks}.
The zeros have valuation below two. At five they
cannot share a four-block by unramifiedness.
At eight their valuation is $3/2$ by the different,
giving isolation by trace duality
\cite[\S15.1]{R7}. Thus in either case the
indicator block sums give $e=w$. But $5w>3/\sqrt5$
and $3w>2/\sqrt8$, contrary to \eqref{eq:fourblocks}.

\paragraph{The fifth row.}
Write $g,h$ for the two rational codegrees in block
$1$, both high of valuation $l>2$.
We have $b_B=0$ since two entries one on $P,P'$
would require two further units of sum in block
$1$ and a correction of $-2$ in block $0$.
Hence
\[
              (b_g-1)/g+(b_h-1)/h=1/4 .
\]
Both are bounded, since if only one survived in
the limit its indicator evaluation would be odd.
The other two positions are therefore either both
unbounded static rows or an unbounded moving pair.

We have $b_A=0$ as well. Otherwise
\eqref{eq:fourY} forces $Y_A\ge1$ since the
induction squared norm of $u$ is six. Thus the
entries on $P,P',A$ are one and there is just
one $-1$ on a remaining row of block $0$.
This is impossible on a moving pair. For two
unbounded static rows the reciprocal pairing
would give $s\to1/4$, requiring $g=h=8$, in
violation of dyadic integrality of $1/4+1/g+1/h$.

Consequently $d+e=x+1/4$ with $x\ge1/4$,
putting $e=w=0$ if the two rows are static.
The projection bounds exclude that static case
since then $d\ge1/2$ and $2s+d\ge1$.
With a moving pair they give $c=5,8$ and
$x<39/100$. For $g,h\ge16$ of equal valuation
the latter bound requires $g=h=16$, violating
dyadic integrality. Thus $g=8$, $h=8k$ up to
order. The block mass forces $k\equiv5\bmod8$.
It follows that $x\ge7/20$, excluding five since
$4x+d+e\le3\sqrt{2/5}$. At eight the moving
valuations are integers since both pairs are high.
Thus $B_n=B_m=1$, contrary to the determinant
since $k$ is not square.

\subsection{The last row}

Write $g,h$ for the rational codegrees at $(0,2)$
and $0$ respectively. We have $g\ge8$ since its
row belongs to block $1$. Denote by $r$ the total
mass of the two high positions at $+-$. The
second column gives
\begin{equation}\label{eq:fourlastmass}
       r=s+2/g,\qquad 2s+3/g+1/h=1/2 .
\end{equation}
As in the preceding case $b_B=0$. If $g$ is
unbounded, $h$ must be bounded in block $1$,
with $h\ge8$, by the block indicator sum.
If the two high positions are static then
$r\le1/4$, so $1/h\ge1/g$. Thus for bounded $g$
the only possible two unbounded positions are
the two high ones, contradicting $r\ge s$.
For unbounded $g$ at least one high position
is unbounded, forcing $r\le1/8$ in the limit
and $1/h\ge1/4$, again impossible.

The two positions must therefore be $H,H'$
and unbounded, since otherwise at most one
position can be unbounded. The indicator kernel
identity for the second column gives in the limit
\begin{equation}\label{eq:fourlastind}
       d-e=1-2z_g,\qquad d+e=1-b_A/4-z_g-z_h .
\end{equation}
Now $g$ is bounded. Indeed $d-e=1$ would violate
\eqref{eq:fourblocks}, using both signs at even
$c$ and $s>0$. We may thus take $g,b_g$ fixed.

\begin{lemma}\label{lem:fourzeroy}
In the last row $b_A=0$.
\end{lemma}
\begin{proof}
Suppose $b_A=2$. If there are any further
entries of $Y$ on induction besides the two ones
on $P,P'$, they are a $+1$ and a $-1$ in the
same block. Neither can be on $H,H'$ by equality
on orbits. The positive entry is at a static row
of codegree at least four, since an odd row is
isolated. Thus the pairing $1/2$ is impossible
by $s<1/4$. Consequently $Y_A=0$.

On the span of $a=e_A$ and $p=e_P+e_{P'}$ one has
the positive semidefinite form
\[
        I+S+V-3S^*\pi_{\mathcal I} S ,
\]
where $\pi_{\mathcal I}$ is orthogonal projection.
Indeed $Sa,Sp$ are rational and the normalized trace
of $1+\theta+\theta^2$ is nonnegative and is three
on induction. The diagonal entry at $a$ is $1/4$
and the mixed entry is $3(1-x)/2$ by the displayed
table. At $p$ the entry tends to
\[
       2(1+s+d-3L),\qquad
       L=s^2+w^2+1/4+2/g^2+2/h^2 .
\]
The difference projection gives
$d\le1/\sqrt5$ at odd discriminant and
$d\le2/\sqrt8-2s$ at even discriminant.
For odd $c$ use $s\le1/4$ and $L\ge1/4$,
and for even $c$ use the latter bound on $d$
and $L\ge1/4$. In either case
\[
  \tfrac12(1+s+d-3L)<9/16
                \le \big(3(1-x)/2\big)^2 ,
\]
contradicting positivity.
\end{proof}

If $h$ is unbounded, the block of $B$ gives
$z_g=1/4+1/g$ in the limit, so $g\ge12$ by
evenness of $b_g$. Now $x\ge5/12$ and
$d+e=x+1/4$, impossible in \eqref{eq:fourblocks}.
We may therefore fix $g,h$.

\paragraph{The determinant.}
Both $s$ and $w$ are now fixed positive rational
numbers by \eqref{eq:fourlastmass}. The indices
$n,m$ tend to infinity. Since $H\mid D$, primitivity
gives $C_m\mid C C_n$ for a fixed positive integer
$C$ by $k_H=C_m/w$, $k_D=C_n/s$.
A prime of order $2m$ dividing $C_m$ exists for
large $m$ by the argument preceding
Lemma~\ref{lem:vanprimitive}, and we may take it
prime to $C$. Thus $n$ is an odd multiple of $m$,
so $B_n=B_m$. The determinant of the character
table gives $gh$ square.

If $h$ is also in block $1$ then
$1/4+1/g+1/h$ is dyadically integral. The two
valuations must agree and be at least three.
The odd parts agree modulo eight since $gh$ is
square. Hence $v_2(g)=v_2(h)=3$ and neither
codegree equals eight. Thus $g,h\ge24$ and
$x\ge5/12$, whereas $d+e=x+1/4$ by that block.
This is impossible as before.

\paragraph{The last rational test.}
We have $z_g=1/4+1/g$ and $g\equiv12\bmod16$
by block integrality. In particular $g\le128$
by $b_g^2/g\le8$. Either $h$ is odd, with $b_h=1$,
or it belongs to block $0$ and
$2b_h\equiv4+h\bmod8$ by \eqref{eq:fourhalf}.
All characters are real here. We have $h\ne4$.
If $h>2048$ then
\[
  x\ge5/12-1/2048,\qquad
  d+e\ge 2/3-\sqrt{8/2048} .
\]
This violates \eqref{eq:fourblocks}, using $4x+d+e$
at five and $2x+d+e$ at even discriminant.
At other odd discriminants use $d+e\le\sqrt{2/c}$.
Also $x>1/8$ since for $h=3$ we have $g\ge28$
by $s>0$, and otherwise $h\ge5$. Hence $c\le128$.

Use the indicated ranges, the square condition,
\eqref{eq:fourlastmass}, \eqref{eq:fourlastind}
and \eqref{eq:fourblocks}, with
\[
  d^2+e^2+2z_g^2+2z_h^2\le1,\qquad
  d^2/s+e^2/w+b_g^2/g+b_h^2/h\le8 .
\]
The last bound is Parseval and Cauchy--Schwarz
on each pair. If three is inert, omit $h=3$,
and require $9\mid g+h$ whenever either has
three-valuation one. Indeed the unique partner
must be the other rational row by the conductor
test of \cite[\S15.1]{R7}. The rational calculation
\rankfile{checks/fourblocks.py\#L106}{\texttt{final\_test}} in \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}}
leaves no case. This proves
Theorem~\ref{thm:fourblocks}.
\hfill$\square$%

\section{Exclusion of three in a spherical realization}
\label{sec:threecolumn}

\begin{theorem}\label{thm:threecolumn}
A simple rank-eight ring of quadratic dimension field with
a spherical realization has no formal codegree three.
\end{theorem}

By Lemma~\ref{lem:three} any three is scalar. Thus
Theorem~\ref{li:three} gives a positive conjugate and
excludes inertness at three. Ramification would force
rank five, six or nine by Theorem~\ref{li:ramrank}.
It remains to treat splitting.

Write $c$ for the discriminant of $K$, $P,P'$ for
the vacuum pair, $A$ for the unique
three-label, $\lambda$ for its rational character, and
$s=1/D+1/D'$. By Perron orthogonality and squared norm
three, after ordering the simples we have
\[
       \lambda=(1,1,-1,0,\ldots,0),\qquad d_2=d_1+1 .
\]
Here $d_i$ are the simple dimensions. By simplicity
$d_i>|d_i'|$ for $i>0$. Indeed equality forces every
constituent of $X_iX_i^*$ to have rational dimension,
and a rational nonunit would generate a proper subcategory.
In particular each nonunit dimension is irrational,
and so is $D$ since $D>D'$.

\subsection{The split column}

The ring is commutative by Lemma~\ref{lem:threefold}.
Let $W=F(P')$ be the forgotten translate of the vacuum.
On a row of codegree $f$ its value is $f/f'$ by symmetry
of the induction entries, as in Proposition~\ref{li:descent}.
These ratios are units, so the integral matrix of multiplication
by $W$ is unimodular. Moreover $W$ generates by simplicity
since its dimension $D/D'$ is irrational.

Put $\beta=3Se_A$.
By Corollary~\ref{li:threecols} in its single-column form,
the induction entries
of $\beta$ are $1,1,2$ on $P,P',A$ and $-1$ on a
rational label $B$ of codegree $h\equiv3\bmod9$, $h\ge12$.
Its support off induction has primitive cubic twists.
Put $p=e_P+e_{P'}$, $w_0=p-e_B$ and denote by
$\beta_{\rm out}$ the part of $\beta$ off induction.
The vector $w_0+3e_A$ is $S$-fixed by applying $S$
to $(I+T+T^{-1})Se_A$. Consequently
\[
 Sw_0=e_A-\beta_{\rm out},\quad
 s=1/h,\quad S_{BB}=2/h,\quad
 S_{Bi}=1/f_i+1/f_i'
\]
on the four complementary labels $i$, whose
codegrees are three-units. The last entry times
$h$ is integral by symmetry and rationality.
For the indicator notation of \cite[\S14.1]{R7}
write $V=ST^2S$. Now $Vw_0=TSTw_0$ by cubic support of
$Sw_0$, so
\begin{equation}\label{eq:splitindicator}
                   Q_D=\chi_B(\nu)/h .
\end{equation}

The vector $(p+2e_B)/\sqrt6$ now gives the first
moment bound
\[
 (1+3/h)/2\ \ge\
  9/h^2+6\sum_i\left(\frac{1/f_i+1/f_i'}2\right)^2
 \ \ge\ 9/h^2+\tfrac32(2/3-2/h)^2 .
\]
Thus $h=12,21,30$. For moving pairs use the
notation $u,T_i,C_i,\rho_i$ of \cite[\S12.2]{R7}.
The four positions cannot
consist of two moving pairs, since their total
mass at least $1/2$ would require
$c/4\le2/\rho_1$ by projection. In the split
case $c\ge13$, with $T_1=11$ at thirteen and
$T_1\ge6$ for the remaining $c\ge28$.

Each static codegree divides $2h$, and any moving
pair $H,H'$ has mass $w$ a positive multiple
of $1/h$. At $h=30$ equality in Cauchy--Schwarz
would require each static mass to be $3/20$.
At $12,21$ the possible static codegrees are $4,8$
and $7,14$ respectively, excluding two by
\cite[Lemma~2.7]{R7}. With one moving pair the
two static codegrees must be equal since $hw$ is
integral, and two fourteens violate the first bound.
Thus we obtain
\[
 \begin{array}{c|cc}
       h&\text{four static rows}&
          \text{two static rows and one moving mass}\\\hline
       12&(8,8,8,8)&(8,8),\ 1/4\\
       21&(7,7,7,7)&(7,7),\ 2/7
 \end{array}
\]

\paragraph{The moving pair.}
Since $c\rho_1/16\le1$, necessarily $c=13$.
For $28$ use $T_1=16$ and above $32$ use
$T_1\ge6$. The mass $2/7$ is impossible at index
one since $C_1=1$ and impossible above it since
$13\rho_2(2/7)^2>1$.
At $(8,8)$ write $D=12(1+u^n)$, $H=4(1+u^m)$.
We have $8\mid D$ and $u=(11+3\sqrt{13})/2$
has order three modulo two, so $3\mid n$. Also
$3\mid m$ since otherwise the two $H$-rows
have distinct nontrivial residues on the unit
$W$. All other rows take value one there. Each
$H$-row would then be isolated at two with even
codegree, contrary to Proposition~\ref{li:conductor}.
Thus $m\ge3$ and $n\ge6$ by generation. In
particular $H>5192$ and $D>2\cdot10^7$.

Set $i=\chi_B(\nu)$, $j$ the sum of the two
eight-evaluations, both even integers
by the parity argument of \cite[\S14.1]{R7}.
Indeed $\chi(\nu)^2\equiv\sum_{X=X^*}\chi(X)^2\equiv f_\chi$
at every dyadic place by pairing dual columns, and the
two eight-evaluations have rational sum. By
\eqref{eq:splitindicator} and odd isolation,
\[
     d=Q_D=i/12,\quad e=Q_H=2/3-2d-j/8,\quad
     R=8-1/3-i^2/12-j^2/16-12d^2\ge0 .
\]
Indeed $R$ bounds the remaining squared norm
on the moving pair by Parseval. In the projection
of $aS+V$ on the vacuum difference the two entries,
up to common sign, therefore differ from
$a/12+d,a/4+e$ by at most
\[
  1/500,\qquad a/2596+2\sqrt{R/5192},
\]
respectively, using $2a/D+2\sqrt{8/D}<1/500$.
For $a=0,4$ the respective squared norm bounds are
$1/13,9/13$ by Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, since
$\eta(2)=-1$ for discriminant thirteen.
Even with $R\le23/3$ the first bound gives $|i|\le2$
and $e>-.355$, and the second gives $e<-.088$.
This leaves $(i,j)=(-2,10),(0,8),(2,4)$. Using the
indicated $R$ gives squared norm greater than $1/13$
at $a=0$ in the first two cases and greater than
$9/13$ at $a=4$ in the third.

\subsection{The four equal static rows}

Use $d$ now for the vector of simple dimensions.
The description from \cite[\S16]{R7} takes the form
\[
 d=H_0+\xi v,\quad \|H_0\|^2=h,\quad
 B_0=\|v\|^2,\quad (H_0,v)=0,\quad
 \xi\xi'=-h/B_0,\quad \xi+\xi'=hj,\ \ j\in\Z_{>0} .
\]
Here $v$ is the primitive integral direction of
$d-d'$, strictly positive off the unit and zero
there, and $H_0$ is $h$ times the projection of the
unit onto the dimension plane. Indeed this plane
is rational and the formula for the norm of $\xi$
is conjugate orthogonality. The trace formula
follows by evaluating $W-1=jv$ on $d$ and the
static rows. In particular
\[
      D=h+B_0\xi^2,\quad T_n-2=hB_0j^2,\quad
      B_0\mid L^2/h,\quad (L/h)H_0\in\Z^8
\]
for $L$ the least common multiple of the static
codegrees. To recall the divisibility, the
projection times $L$ is integral by the other
rows. The integral lattice in the plane has a
basis consisting of $v$ and an integral vector
of unit coordinate one, using an integral basis
of $K$ in $d$. Hence its Gram determinant is
$h B_0$. The dual quotient is killed by $L$,
as the projection of the full standard lattice
is the dual. Finally $3\mid B_0$, since
$T_n-2=(u^n-1)^2/u^n$ has even valuation at
the split prime and $v_3(h)=1$.

At $h=21$ all static rows are odd. Thus
$\nu-\one$ is in the dimension plane with unit
coordinate zero, by dyadic isolation. It is a
nonzero integral multiple of $v$, since in even
rank there is a nonunit self-dual. This would give
$B_0=7$, a contradiction.

At $h=12$ we have $L=24$ and $B_0\ge7$. The
possibilities are $12,24,48$. Seven positive squares
cannot sum to twelve. At $24$ choose an odd $v_i$.
Then $N(d_i)=(H_0)_i^2+12jv_i(H_0)_i-v_i^2/2$
is nonintegral even allowing half-integers for
$(H_0)_i$. Hence $B_0=48$. Put
\[
  a=2H_0,\quad \tau=2\xi,\quad
  \tau+\tau'=24j,\quad N(\tau)=-1,\quad
  d_i=(a_i+v_i\tau)/2,\quad D=24+288j\tau .
\]
We have $a_0=2$, $a_i\equiv v_i\bmod2$ by integrality
of the norms, and
\[
 \sum_{i>0}v_i^2=48,\quad\sum_{i>0}a_i^2=44,\quad
 \sum_{i>0}v_i a_i=0.
\]
Choose $\lambda=(1,1,-1,0,\ldots,0)$ as before.
Then $v_1=v_2$, $a_2=a_1+2$. At the prime above
three pairing the dimension character with $\lambda$
we obtain $a\pm v\equiv-\lambda\bmod3$ with a
common choice of sign, since $\tau^2\equiv1$.

For $i>0$ write $x=a_i,y=v_i$. Since $d_i\mid D$
by \cite{BSP}, the trace of $D/d_i$ is integral, so
\[
       (x^2-y^2)/4+6jxy \ \mid\ 24x(1+144j^2).
\]
Some $i>2$ has $|x|=y$. Otherwise $|x|+y\ge6$ there
by the congruences at two and three. These five pairs
would use at least $90$ of the $92$ squares, leaving
too little for the first two. At $|x|=y$ the divisibility
gives $j\mid4$ and $3\nmid y$. In particular $y=3$
is impossible off the first two positions since it
would require $|x|=3$. The partitions of $48$ into
seven positive squares have roots
\[
 1111226,\quad1112344,\quad1122235,\quad2223333 .
\]
The first two $v_i$ agree, so only the first list
remains, with $x=0$ at $y=6$. If $v_1=v_2=2$ then
$\sum_{i>0}a_i^2\equiv4+4\bmod8$, impossible.
Thus $v_1=v_2=1$.

For $j=1,2,4$ the divisibility excludes
$(x,y)=(-3,1),(5,1),(4,2)$ by substitution.
With $a_2=a_1+2$ and $a_1\pm1\equiv-1\bmod3$ this
leaves $(a_1,a_2)=(1,3)$, with the plus sign.
All other $x$ are therefore $-1,-2,0$ at $y=1,2,6$
respectively, giving $20$ squares in place of $44$.
This proves Theorem~\ref{thm:threecolumn}.
\hfill$\square$%

\section{The three-column in the two orders}
\label{sec:threeup}

\begin{theorem}\label{thm:threeup}
For simple rank-eight Grothendieck rings of quadratic
dimension field with a formal codegree three, $E$ and
its conjugate are bounded. There are only finitely many
such rings.
\end{theorem}

This reduction and the exact exclusion in
Section~\ref{sec:threeexact} apply also to a noncommutative
ordinary order. They use no classification of the
noncommutative rings beyond Lemmas~\ref{lem:three}
and~\ref{lem:threefold}.

\subsection{Separating the two columns}

By Theorem~\ref{thm:threecolumn} we may assume there is
no spherical structure. Maximize $E$ by transport. A
three is scalar by Lemma~\ref{lem:three} and
Theorem~\ref{li:transfer}. By Theorem~\ref{li:three}
there is a unique rational three-row in each order,
and both dimension orbits are pairs over $K$. Write
$c$ for the discriminant of this field. We use
the notation of \cite[\S12]{R7} for the index $i$
of $F/F'=u^i$, with $u$ the generating totally positive
unit greater than one. Thus $T_i=u^i+u^{-i}$,
$T_i+2=B_iC_i^2$ with $B_i$ squarefree,
$P_i=(1+u^i)/C_i$ and $\rho_i=(T_i-2)/(T_i+2)$.
In particular $B_{2j}=1$, $C_{2j}=u^j+u^{-j}$
and $B_{2j+1}=B_1$ by geometric summation. Put
\[
 D=k_D P_n,\qquad E=kP_e,\qquad
 s=C_n/k_D,\quad t=C_e/k,\qquad \alpha=E/D .
\]
Each codegree $F$ lies in $K$ by Proposition~\ref{li:descent}
and divides $E$ by induction. Hence $F=k_FP_i$, with $k_F\mid k$
and $(k/k_F)B_e/B_i\in\Z$, by taking norms and
using squarefreeness.
The algebraic integer $\alpha$ satisfies $0<\alpha<1$,
so $\alpha'>\sqrt c$ and
\[
         t/s=(1+u^{-e})/\big((1+u^{-n})\alpha'\big)<2/\sqrt c .
\]
All other indices are strictly
less than $n$. Indeed the forgotten vacuum translate
$W$ acts by $F/F'$ on each simple module
by \cite[(2.4)]{R7}. It generates
the sphericalization since its ordinary image generates
by simplicity. Obtaining both lifts of any simple gives
the sign by duality, whereas selecting just one lift of
each would give a spherical section, as in the proof of
\cite[Corollary~12.3]{R7}.
As $W$ is self-dual, its fusion graph is connected,
and its Perron eigenvalue $u^n$ is simple.

The signed order has a supplementary moving pair
by Proposition~\ref{li:descent}. In particular $n\ge2$.
A matrix summand would leave at most one further
scalar position besides the signed dimension pair and
the three-row. Thus the signed order is commutative.

Let $a_R=e_A,a_T=e_B$ denote the ordinary and signed
three-labels in the center of the sphericalization.
Write $P$ for its vacuum, $q_Y=S_{P,Y}$, $J$ for
tensoring by the central sign and $S_*$ for the product
of the local Weyl elements away from three. Set
\[
 a=a_R+a_T,\qquad \beta=3Sa,\qquad
                    \beta_\bullet=3S_3a_\bullet .
\]

\begin{liinput}[Column identities,
{\cite[proof of Theorem~6.13, (6.7)--(6.8) and proofs of Corollary~6.14 and Theorem~6.15]{LI}}]
\label{li:threeparts}
Under the hypotheses of Theorem~\ref{li:three},
$\beta=\beta_R+\beta_T$. The two parts are integral, have
disjoint support and take value one at the respective dimension
pairs. In the order $R,T$ the signs are $+,-$, and
\begin{equation}\label{eq:3upstar}
          S_* a_{R,T}=(a\pm Ja)/2,\qquad
          S a_{R,T}=(\beta\pm J\beta)/6 ,
\end{equation}
\begin{equation}\label{eq:3upmom}
  \sum_Y 2q_Y(\beta_\bullet)_Y=0,\qquad
  \sum_Y 2q_Y\theta_Y(\beta_\bullet)_Y=1 .
\end{equation}
At any place $\mathfrak p$ above three, $v_3(D)=v_3(E)=1$,
and for any induction label of quotient codegree $G$
we have
\begin{equation}\label{eq:threeexactres}
                   E/G\equiv\beta_G\pmod{\mathfrak p}.
\end{equation}
A subscript here denotes the label, even if its
codegree repeats.
\end{liinput}

\subsection{A mass bound}

Put $Q=\Tr_K(e_0(z)/E)$, with $e_0$ the signed
dimension character and $z$ the signed second indicator
class of Corollary~\ref{li:even}. On the ordinary order put
\[
        L_R=2\sum_V\left(\Tr_K(1/f_V)/2\right)^2 .
\]
Then
\begin{equation}\label{eq:threeexactQ}
 -3+4t+\frac{2(1-t)^2}{1-L_R}
    \ \le\ Q\ \le\ t+\sqrt{7t(1-t)} .
\end{equation}
For the lower bound apply Proposition~\ref{li:constant}
with $k=2$, $P=L_R$ and $M=Q$. The signed reciprocal
mass gives $t<1$, so $1-t\le2(1-L_R)$ gives $L_R<1$.
Each simple module is counted once in $L_R$, with its
dimension as multiplicity only in the reciprocal mass.
Retaining the ordinary dimension pair in
Theorem~\ref{li:fourier} gives $c\rho_n s^2\le(c,2)$.
The upper bound
uses Cauchy--Schwarz on nonunit positions since the
trace of the signed dimension row divided by $E$ has
squared norm $t$ and unit entry $t$.

The three-row gives $L_R\ge2/9+2(2/3)^2/7=22/63$,
using $\sum_{V\ne A}(\dim V)^2=7$ in Cauchy--Schwarz.
Thus $t>1/1500$ by substitution and monotonicity
on the smaller interval.

When three splits, Corollary~\ref{li:threecols} gives
$s=1/h$, $t=1/g$ with $h,g\equiv3\bmod9$, $h,g\ge12$.
In particular $g<1500$ and $h<g$ since $c\ge13$.
As $\alpha'<2g/h$, there are only finitely many $\alpha$
by the bounds on both conjugates. The two independent
equations $s=1/D+1/D'$ and $t=1/(\alpha D)+1/(\alpha'D')$
now give only finitely many $D,E$.

\subsection{Ramification at three}

\begin{lithm}[The ramified planes, {\cite[Theorem~6.15 and its proof]{LI}}]
\label{li:plane}
If three ramifies, both blocks in Corollary~\ref{li:threecols}
are hyperbolic planes over $\F_3$. Their union is disjoint from
its $J$-translate. All nonzero $\beta_Y$ are
signs. In the bases $\beta_Y e_Y$, for $\omega=e^{2\pi i/3}$,
\[
 (S_3)_{(r,t),(r',t')}=\omega^{-rt'-r't}/3,\qquad
 (T_3)_{(r,t)}=\omega^{rt}.
\]
The chosen three-label is the origin. The only other induction
labels there are the dimension pair $\pm(1,0)$. Every other
quotient codegree outside the dimension pair and three in each
order has valuation less than one at three. Define
\begin{equation}\label{eq:3upk}
       k_Y=\frac{S_{B,Y}}{q_Y}
           =\frac{S_{A,Y}}{q_Y}
           =\frac{\beta_Y}{6q_Y}
           \equiv1\pmod{\mathfrak p}
\end{equation}
on the supports at every prime above three. The $k_Y$ are
algebraic integers in $K$ dividing $E/3$, and opposite points
give conjugate values. Put $F=D$ or $E$ in the corresponding
block. From the four pairs through $(1,0),(0,1),(1,1),(1,-1)$
take one value each, $k_0=F/3,k_1,k_2,k_3$, and put
$\Delta_i=1/k_i-1/k_i'$. Then
\begin{align*}
 \Tr_K(1/k_0+1/k_1)&=1,\qquad
 \Tr_K(1/k_2)=\Tr_K(1/k_3)=-1,\\
 \{\Delta_2^2,\Delta_3^2\}&=
 \{(\Delta_0+\Delta_1)^2,(\Delta_0-\Delta_1)^2\}.
\end{align*}
\end{lithm}

Assume now that three ramifies. Call the second twist-one pair $U,U'$ and the two pairs at
primitive cubic twists the primitive pairs.

\begin{lemma}\label{lem:3upangle}
The local involution $S_3^2$ exchanges the two members of
each of the four pairs on each block. Up to signs and ordering,
$\Delta_2=\Delta_0+\Delta_1$ and $\Delta_3=\Delta_0-\Delta_1$.
The ratios $k_i/k_i'$ and the two numbers $-1-k_2,-1-k_3$ are norm-one units,
all congruent to one at three.
\end{lemma}
\begin{proof}
The inversion on each plane and the two differences follow
from Theorem~\ref{li:plane}. By \eqref{eq:3upk} the integral
central dimensions are $\pm E/(3k_i)$. Moreover
$36k_i^2$ is a formal codegree of the center, so
$k_i/k_i'$ is a unit by the $d$-number property.
For the last two units use $\Tr_K(1/k_i)=-1$.
\end{proof}

Every supplementary moving codegree $G$ has
$v_3(G)=1/2$ by Theorem~\ref{li:plane} and Lemma~\ref{li:smallorder}
in the commutative orders, since $K$ ramifies and
$v_3(G)<1$. In a noncommutative ordinary order there
is no such pair. Consequently
$3\mid B_i$ and $u^i\equiv-1$ at its index $i$.
There is such a pair on the signed side, so
$u\equiv-1$ and all supplementary moving indices
are odd. Both $n,e$ are even, since $D/3,E/3$
are local units.

Put $v=-u$, so $T_1\ge4$. On the signed block set
\[
 X=u^e,\qquad y=3t,\qquad Y=k_1/k_1',\qquad
 z(H)=(H-1)/(H+1).
\]
The norm-one units congruent to one at three are
the powers of $v$. Take $Y=v^r$ and orient the two
primitive units as $A_0=v^a$, $B_0=v^b$ so that
\begin{equation}\label{eq:threeexactz}
 2y z(X)=z(A_0)-z(B_0),\qquad
 2(1-y)z(Y)=z(A_0)+z(B_0).
\end{equation}
This is the sum and difference in
Lemma~\ref{lem:3upangle}, allowing inversion of
either primitive unit. Since $1-y=\Tr_K(1/k_1)$
reduces to two, we have
\[
 E/3=(1+X)/y,\qquad k_1=(1+Y)/(1-y).
\]

\paragraph{The unit equation.}
Suppose $e>0$.
We have $\alpha'=(k/k_D)u^{(n-e)/2}\ge u$.
Since $n\ge4$, the ordinary projection
$c\rho_n s^2\le2$ gives $s<0.42$.
It follows that
\[
 0< y=3s\,\frac{1+u^{-e}}{(1+u^{-n})\alpha'}<0.37 .
\]
Every nonzero $|z(v^j)|$ is at least
$z(u^2)\ge\sqrt3/2$. Thus both terms in the
difference in \eqref{eq:threeexactz} are nonzero
and have the same sign. We may arrange $a,b,r>0$
by inverting $Y$ and exchanging the two inverted
primitive units if necessary. Also $a\ne b$.

Eliminating $y$ yields
\[
 YXB_0+YX-YA_0-Y-XB_0+A_0-A_0B_0X+A_0B_0=0 .
\]
Replace $v$ by an indeterminate in the left side.
The polynomial vanishes identically. Indeed its
value and derivative vanish at one and its coefficient
$\ell^1$-norm is at most eight. Otherwise division by
the minimal polynomial $t^2+T_1t+1$ of $v$ would
give a nonzero integral quotient $H$ with a double
zero at one. Then $\|H\|_1\ge4$ and
\[
 \|(t^2+T_1t+1)H\|_1>(T_1-2)\|H\|_1\ge8 ,
\]
where strictness follows from the two extreme
coefficients.

The exponent multisets therefore satisfy
\[
 \{r+e+b,r+e,a,a+b\}=\{r+a,r,e+b,a+b+e\}.
\]
The first exponent on the left gives either $r=a$
or $a=e+b$. Cancelling the equal entries and using
$a\ne b$ gives respectively $r=a=e$ or
$r=e+2b$, $a=e+b$.

In the first case $0<z(B_0)<z(X)<1$, so $b$ is
even and $b<e$. Put $m=e+b$ and $h=\gcd(m,2e)$.
Since
\[
       k_1=(X^2-1)(B_0+1)/(XB_0-1)
\]
is integral, $u^m-1$ divides $(u^{2e}-1)(u^b+1)$.
The ideal generated by $u^m-1,u^{2e}-1$ is generated
by $u^h-1$ by the Euclidean algorithm. Hence
$(u^m-1)/(u^h-1)$ divides $u^b+1$. This is impossible on taking
absolute norms, since $h\mid e-b$ and
\[
       (T_m-2)/(T_h-2)>u^{m-h}\ge u^{2b}>T_b+2 .
\]

In the second case
\[
                  E/3=(1+v^{e+b})(1+v^{-b}).
\]
Thus $b$ is even by positivity. Write $m=e+b$ and
$H=1+u^m$. Let $\tau$ take the unit coefficient
in the signed order and use the integral unit $W$
with value $F/F'$ at $F$ by \cite[(2.4)]{R7}. Reduce
$E\tau((1+W^m)(W-1)(W-u^{-e}))$ modulo $H$ in
$\mathcal O_K$. It vanishes since $H\mid E$.
In character coordinates each $E/F$ is integral
by induction.
Static rows and the conjugate
dimension row give zero, and $1+W^m$ vanishes
modulo $H$ on each supplementary moving row
since its index is odd. On the dimension row
$1+u^{em}\equiv2$ as $e$ is even. Hence
\[
 H\mid 2(u^e-1)(u^e-u^{-e}),\qquad
 H\mid 2(u^{2e}-1)^2 .
\]
Put $d=\gcd(e,b)$. A common ideal divisor of
$H$ and $u^{2e}-1$ divides $u^{2d}-1$, hence also
$2$ if $m/d$ is even, and $1+u^d$ otherwise.
Writing $\mathfrak a=(H,u^{2e}-1)$ we have
$(H)\mid(2)\mathfrak a^2$ by valuations.
In the even case this gives $H\mid8$, impossible
since $N(H)=T_m+2\ge196$. In the odd case $m\ge3d$
and $x=u^d>13$, giving
\[
 x^3 < N(H) \le 4(x+2+x^{-1})^2 < x^3 .
\]
This proves $e=0$.

Thus $E$ is bounded also at ramification, since
$t=2/E>1/1500$. In either case $D\le N(D)\le N(E)$,
as $D'\ge1$ and $D\mid E$. This bounds all structure
constants and proves Theorem~\ref{thm:threeup}.
\hfill$\square$%

\section{A bound on four supplementary codegrees}
\label{sec:threefixed}

\begin{theorem}\label{thm:pufour}
Among simple commutative rank-eight rings of
quadratic dimension field admitting a positive
conjugate, at least four of the six formal codegrees
outside $D,D'$ are bounded, with all their conjugates,
by an absolute constant.
\end{theorem}

We use two consequences of equality in small columns.
The first produces a vector fixed by $S,T$ and
supported on five labels. The second, at five,
will exclude the last possibility of two conjugate
characters of the same length.

Assume the assertion fails. Use the subsequence
of Theorem~\ref{thm:puthree} with exactly three
fixed supplementary positions. Thus there is an
unbounded pair $H,H'$ and one unbounded rational
row of codegree $k$. We take $D,H$ to be the larger
members. The pair $H,H'$ is a single orbit of
characters, since it is unrepeated. Use $s,w,x,d,e$
as in \eqref{eq:fourblocks}, and put $Q=d+e$.
For each fixed static orbit use $z_i=b_i/f_i$ where
$b_i$ is the mean of the evaluations on $\nu$ on that
orbit, with one summand per position. The unbounded
rational row gives zero in the limit. We use
\[
   \sum Q_F^2+2\sum z_i^2\le1,\qquad
   \sum Q_F^2/w_F+\sum f_i z_i^2\le8,\qquad
   \sum Q_F+\sum z_i=1 .
\]
These follow from the vacuum sum, Parseval and the
unit coordinate as before. A zero denominator
requires zero numerator. For a fixed moving pair
$J,J'$ one may replace its cost in the second bound
by $\Tr(Jy_J^2)$. We have $|1-Q|\le\sqrt{3/2}$
by the first bound. At five, $4x+Q\le3\sqrt{2/5}$.
At $c\ge8$ use $x^2\le 2/c$. Thus always
$x<531/1000$. By Theorems~\ref{thm:fourblocks}
and~\ref{thm:threecolumn} we may omit three and
allow only one four.

\subsection{The three fixed positions}

\paragraph{A fixed moving pair and a rational row.}
Let $J,J'$ be the pair and $f$ the rational codegree.
Then $x+w_J=1-1/f\ge3/4$, so
$c(3/4)^2\le2+1/\rho_1$ by the difference projection.
This leaves $c=5$. We have $w_J>21/100$ and
\[
   5-(4+b_f)/f-8/J-2y_J\le 3\sqrt{3/5}
\]
by summing the three coordinates in the $4S+V$
bound. Since $|b_f|/f\le1/\sqrt2$ and
$|y_J|\le\sqrt{8/J}$, this gives $J<60$.
In the notation $(i,a)$ of Section~\ref{sec:golden}
one need only take $i\le6$, $a\le60$. Impose
$5\mid N(J)$, omit $(1,2)$ as there, and require
\[
    5\big(\max(3/4-w_J,0)^2/2+\delta_J^2\big)\le1 .
\]
This gives
\[
          (1,3),\ (1,4),\ (2,10),\ (3,5),\ (3,6),
\]
so $w_J\le2/5$ and $f\le15$. Write
$Jy_J=A+B\phi$. Both absolute values are below
$\sqrt{480}$, so $|A|\le22$, $|B|\le20$.
For odd $a$, $y_J=1/J'$ by dyadic isolation and
Frobenius. Otherwise both coefficients are even
by squaring the evaluation in the residue field
at two, which is inert. The evaluation $b_f$ is one
at odd $f$ and even otherwise.
Use the three inequalities above with $d^2+e^2$
replaced by $Q^2/2$ and $d^2/s+e^2/w$ by $Q^2/x$.
Also require
\[
   5\big((a_0x+Q)^2/2+(a_0\delta_J+\epsilon_J)^2\big)
       \le C^2,\qquad (a_0,C)=(0,1),(2,2),(4,3).
\]
There is no case. This is \rankfile{checks/threefixed.py\#L37}{\texttt{moving}} in
\rankfile{checks/threefixed.py}{\nolinkurl{checks/threefixed.py}}.

\paragraph{Three static codegrees.}
Order them $f\le g\le h$. Now
\[
    7/20\le x=1-1/f-1/g-1/h<531/1000 .
\]
Thus $c=5,8,12,13$ and $f\le6,g\le9,h\le64$.
For a multiplicity $r$ at codegree $a$ try the
sum $b$ of evaluations with $b^2\le8ra$, equal
to $r$ at odd $a$ and even otherwise. Use the
three inequalities with the same replacements
as above and
\[
   c(ax+\sigma Q)^2\le2C^2
\]
for the triples of \eqref{eq:fourblocks}.
The function \rankfile{checks/threefixed.py\#L84}{\texttt{coarse}} gives $44$ lists
including the mean evaluations. None has $c=13$.
The only lists without a four are
$(5,5,10)$ and $(6,6,6)$ at $c=8$. The only
repetitions are of $5,6,8$.

A repeated six occurs only at $c=5,8$.
The characters must be rational. Indeed a cyclic
cubic conductor has square dividing $6^3$,
which is impossible. A quadratic pair could only
have discriminant $-3$ by the difference test
of Section~\ref{sec:fourblocks}. Then there is
only one nonreal pair, requiring $6/3$ square
by duality. Three is inert in both fields.
Each six requires another rational partner at three
by Proposition~\ref{li:conductor}. Two sixes cannot be partners
by local integrality of their reciprocal sum,
leaving at most one partner at $k$.

At $(5,5,10)$ we have $s=w=1/4$ and $d=e=0$
by \eqref{eq:fourblocks} with both signs.
The ten has evaluation six. It needs a single
local partner at two, either the unbounded rational
row or one moving pair. Its contribution $1/2$
to the block sum of $y_i-1/f_i$ cannot be cancelled
by a term tending to zero or by $-1/4$.

Thus $f=4$. Write $A$ for the four and $p=e_P+e_{P'}$.
A nonrational pair of eights cannot be in the
dyadic block of $A$. Indeed the only possible fields
are of discriminant $8,-8$, since $8/4$ is not
square for a sole Gaussian pair. Write its row
$a+\sqrt{\pm2}\,b$ with integral vectors.
Subtraction gives $\|b\|^2=2$, hence $\|a\|^2=4$.
In the block of $A$, $a$ would have the same
support as the four-row. Their half-sum has
squared length two, giving a nonidentity line.

\subsection{One four-column}

Use
\[
 U=4Se_A,\quad Y=2Ve_A,\quad l=U_A,\quad j=Y_A,\quad
 R=\|U|_{\mathcal I}\|^2 .
\]
We describe the remainder of the finite calculation.
Form dyadic blocks, taking unions under conjugation
to keep both moving pairs together. At $c=5,8,12$
two does not split. A rational row therefore stays
in its own original block. For repeated $g=h$
try both rational rows with separate evaluations
and a conjugate pair with common mean. Odd rows
are isolated and the four cannot be isolated.
A block containing the $k$-row and no moving pair
must consist of the $k$-row alone. Indeed in the
block indicator identity its contribution
$(b_k-1)/k$ tends to zero, so the fixed terms
sum to zero. It follows that $b_k=1$, requiring
$k$ odd. For a rational row of valuation one use
the single-partner condition, excluding an inert
partner. Impose \eqref{eq:fourhalf} between fixed
rational rows in the same block when all rows are real.
In each block impose the limiting identity
\[
  \sum (y_i-1/f_i)=0
\]
with contributions $d-s,e-w$ on the moving pairs.

Use the column tests of Section~\ref{sec:fourblocks}.
On induction $U,Y$ are integral and constant on
orbits, with block sums four and two on the source
block and zero on the others. We have $U_P=1$ and
$Y_P=b_A/2\in\{0,1\}$. On the fixed static labels
the parity of $U_i$ records whether $v_2(f_i)=v_2(D)$,
and $4\mid f_i U_i$. Also $Y_i=0$ at a static
row with $4\nmid f_i$ by \cite[Lemma~16.7]{R7}.
Use
\[
 \begin{gathered}
 R\le\min(8+2l,4+2l+2j),\qquad \|Y|_{\mathcal I}\|^2\le4,\\
 \big(2l-\langle U,Y\rangle_{\mathcal I}\big)^2
       \le (16-R)(4-\|Y|_{\mathcal I}\|^2) .
 \end{gathered}
\]
The last inequality uses $S^*V=T^2S$.
Thus $-1\le l\le3$, $|U_H|\le1$ and all remaining
entries have absolute value at most two.
If $R=8+2l$, then $Y=2e_A$ and
the induction pairings of $U$ with $Sp,Vp$ are
both two. Indeed $V$ fixes $U|_{\mathcal I}$
extended by zero by the equality calculation
there. Thus its pairing with $Vp$ is the sum
of its two Perron entries. If $Y$
uses all four squares on induction, its pairings
with $Sp,Vp$ are $1,0$ by unitarity.

Finally use on $p,e_A$ the positive semidefinite forms
\[
             I+V\pm2S,\qquad I+S+V-3S^*\pi_{\mathcal I}S
\]
of Proposition~\ref{li:constant} and
Lemma~\ref{lem:fourzeroy} above. For clarity the
first two give
\[
 (1+d\pm2s)(2+j\pm l)\ge (Y_P\pm1)^2
\]
with both factors nonnegative. In the last one use
the columns of $S$ on induction
\[
    (s,s,w,w,1/2,2/g,2/h,0)^t,\qquad U|_{\mathcal I}/4 .
\]
Their Gram matrix times three is to be subtracted from
\[
   \begin{pmatrix}
    2+2s+2d&1/2+Y_P\\1/2+Y_P&1+l/4+j/2
   \end{pmatrix}.
\]
The pairings with $Vp$ use $d,d,e,e,2z_A,2z_g,2z_h,0$
on the orbit averages.

The calculation \rankfile{checks/threefixed.py\#L293}{\texttt{reduced}} leaves just one
pattern for $U,Y$ in all $73$ surviving records.
\begin{equation}\label{eq:threefixed}
            U|_{\mathcal I}=p+2e_A,\qquad
            Y|_{\mathcal I}=p .
\end{equation}
Here and below we identify a restricted vector with
its extension by zero. At $c=5$ the remaining
codegrees are $g=5$, $h=5,7,8,12,16$. For $h=8,16$
the four is in the block of $P$, the $h$-row in
a different block with $H$, and $b_h=h/2-2$.

\subsection{Two extra labels}

The squared mass of $U$ on the full twist-one
space is at least $4l=8$ by the first moment.
It is at most $4+2l+2j=8$ by the calculation in
\eqref{eq:fourY}, applied on all twist-one labels.
There can be no entries at order two by the first
equality or above order four by the second. Thus
the twist-one part is
\[
                p+2e_A+v,\qquad
                v=\varepsilon_L e_L+\varepsilon_M e_M
\]
for two new labels and two signs, by integrality.
In fact
\begin{equation}\label{eq:twolifts}
           Y=p+v,\qquad
           S(p+2e_A+v)=p+2e_A+v .
\end{equation}
Indeed $Y$ is real since $T^2U$ is real and
invariant under duality. Also $U^t T Y=8S_{AA}=4$
by $STS=T^{-1}ST^{-1}$. Taking real parts gives
$v^t Y=2$, exhausting the two squares off induction.
Now $SY=T^2U/2=p+2e_A+v-U/2$, proving the second
assertion.

Write $q_i=S_{P,i}$ for every central label. On
$P$ and the $k$-row the fixed vector gives
\[
      \sum_{i=L,M}\varepsilon_i q_i=1/2-s,\qquad
      \sum_{i=L,M}\varepsilon_i S_{k,i}=-2/k ,
\]
where $s$ here is the actual reciprocal trace.
The numbers $r_i=\varepsilon_i/q_i$ are integral
over $\Z$, being four times the central character
on $A$. The numbers $S_{k,i}/q_i$ are also integral.
Consequently at least one $q_i$ tends to zero
after passing to a subsequence. Indeed otherwise
both $r_i$ and their conjugates are bounded.
Galois transport permutes the two labels with
signs since $U$ is integral, the twist-one space
and induction are stable, and there are only these
two additional entries. Bounded $r_i$ lie in a
fixed finite set in $K$, which gives a bounded
denominator for $2/k$.

If both $q_i$ are rational, each $r_i$ is divisible
by eight. Indeed $v_2(D)>2$ from $l=2$, and
$Dq_i\equiv U_i$ at the dyadic prime by the
principal central congruence. Thus $s\ge3/8$
in the limit. If the two are irrational,
$\varepsilon_i q_i$ are conjugates. Project
$S(e_P-e_{P'})/\sqrt2$ onto all twist-one labels
as in \cite[\S14.1]{R7}. The two additional
coordinates contribute $(1/2-s)^2$ in the limit.
Hence
\[
        1/c\ge s^2+(x-s)^2+(1/2-s)^2
        \ge x^2+1/4-(x+1/2)^2/3>1/8
\]
since $x\ge7/20$. The rational case also requires
$c=5$ by $cs^2\le1$.

\subsection{The five-column}

Write $F$ for a five-label. Use $a=e_F$ when it
is rational, and the sum of the two conjugate labels
when it is not. Put $q=\|a\|^2=1,2$ and
$\beta=5Sa$. This is an integral column supported
on five-power twists, as in
\cite[proof of Lemma~16.6]{R7}. Write $l_5$
for its common entry on the source labels.
On induction its entries are $q,q$ on $P,P'$,
say $z,z$ on $H,H'$, and $t$ at $k$. At $A$
and at $h\ne5$ the entries vanish. Indeed on a
rational target of codegree prime to five an entry
is a multiple of five by symmetry. The first moment
leaves at most $q(5+4l_5-l_5^2)-2q^2<25$ squares
after the source and the Perron pair. Write $r$ for the entry
at a second rational five, setting $r=0$ if absent.

The supports of $\beta,U$ meet only at twist one.
Their pairing vanishes. On induction it is $2q$,
so $\beta^t v=-2q$, costing at least $2q^2$
additional squares. The induction sum and the first
twist moment therefore give
\[
     2z+ql_5+t+r=3q,\qquad
     2z^2+ql_5^2+t^2+r^2+4q^2\le q(5+4l_5).
\]
A second rational five has $r\equiv l_5\bmod5$
by the principal congruence. The source block needs
one further local factor at five. For $q=1$ this
is the conductor lemma. For $q=2$ the field has
discriminant five. The row difference divided by
$\sqrt5$ has squared length two, so the projected
order is maximal at five and the dual is the maximal
ideal. Use Proposition~\ref{li:conductor}. Thus $5q-ql_5$
is $2q,2z,t$ or, if present, $r$. These tests leave
\[
              l_5=3,\quad z=t=r=0
\]
and no second rational five. See \rankfile{checks/threefixed.py\#L301}{\texttt{five\_columns}}
in the \rankfile{checks/threefixed.py}{same file}.

For $q=2$ the twist-one bound $34$ is attained.
Thus the additional part at twist one is $-2v$
and all remaining support is at primitive fifth
roots. Pairing with $Se_P$ gives zero, with first
twisted pairing two. By normalized trace the pairing
on twist one is $8/5$. Hence, exactly,
\[
       2s+6/5-2(1/2-s)=8/5 .
\]
This gives $s=7/20$, whereas $s+w=7/20-1/k$.

There is now one rational five. On induction the
congruence $D/f_i\equiv\beta_i$ at five gives
$v_5(D)=1$ and $v_5(H)<1$. Thus $n$ is even and
$m$ is odd, where $D/D'=u^n$ and $H/H'=u^m$.
Indeed the discriminant forces $v_5(H)\ge1/2$.
Since $B_n=1$ and $B_m=5$, the character determinant
gives $hk$ square. At $h=7,12$ use respectively
the inert prime $7,3$. The sole possible partner
of the $h$-row is the $k$-row, forcing valuation
one and $h+k\equiv0\bmod p^2$. This contradicts
the square condition since $p\equiv3\bmod4$.

Finally $h=8,16$. Let $B$ denote its label.
The column $hVe_B$ has sum $h$ in the dyadic
block of $B$ and zero on all the others. Indeed
$Se_B$ is supported on two-power twists, and
the $S$-transform of an ordinary block vector
is supported on odd twists. Their pairing is
unchanged by $T^2$. In the four-block the two
Perron labels contribute $2b_h$, the four contributes
zero by \eqref{eq:threefixed} and symmetry.
Thus $k$ belongs to that block and contributes
$-2b_h$. The other block consists just of $H,H',B$.
At $h=8$ its determinant has odd valuation on the
codegree side and even valuation on the order side
by unramifiedness at two, impossible. At $h=16$
the squared norm requires
\[
      h^2\ge 6b_h^2+h^2/3=216+256/3 ,
\]
again impossible. This proves Theorem~\ref{thm:pufour}.
\hfill$\square$%

\section{The possible quadratic fields in an infinite family}
\label{sec:highpu}

\begin{theorem}\label{thm:highpu}
Only finitely many rank-eight Grothendieck rings
have quadratic dimension field other than
$\Q(\sqrt5),\Q(\sqrt2),\Q(\sqrt3)$.
\end{theorem}

In view of Theorem~\ref{thm:nonsimple}, suppose
there is a sequence of distinct simple commutative
rings with $D\to\infty$ and $c=\disc K\ge13$.
We may fix $K$ by Lemma~\ref{lem:unitprime}.
Take subsequences and use limits as in
Section~\ref{sec:vanishing}. In particular $n\to\infty$,
and $s,t$ have positive limits. Codegree three
is excluded by Theorem~\ref{thm:threeup}. A signed
three is excluded as well by dyadic transfer.
Write $R_i=1/\rho_i=(T_i+2)/(T_i-2)$ for $i>0$.
Here $T_1\ge5$, so $R_1\le7/3$. At $13$ we have
$R_1=13/9$. At even $c\ge24$ we have $R_1\le5/3$,
since $T_1$ is even and trace six would give
discriminant eight.

\subsection{Without a positive conjugate}

In this subsection suppose $\alpha=E/D<1$.
By Theorem~\ref{thm:vanishing} we may keep $\alpha$
and $n-e$ fixed, with $t/s\to1/\alpha'<1/\sqrt c$.
The last inequality uses the difference of the
conjugates of $\alpha$. In each order count as
unbounded a pair whose larger member tends to
infinity. Its contribution to the limiting
difference energy is the square of its limiting
mass. At a fixed moving pair of index $i$ it is
the square of its mass divided by $R_i$.

First suppose the category has a spherical structure.
The spherical and Perron orbits are distinct.
There must be at least one other moving pair,
by the two-column argument of \cite[\S13]{R7}.
Indeed if the other codegrees were rational, the
unit coefficient of the forgotten Perron label
would give
\[
       1\ge s+N(\alpha)t+1-s-t .
\]
Equality requires the conjugate spherical character
to agree with the Perron character on that forgotten
object of irrational dimension $\alpha'$. They
would agree on the generated subcategory by equality
in Perron domination, impossible by simplicity.
The four-pair case has already been treated in
Theorem~\ref{thm:fourfinite}. With three pairs the
sum of their masses is at least $1/2$ since two
is excluded by \cite[Lemma~2.7]{R7}.
The difference projection in the spherical center
gives
\[
        c/4\le (s+t)^2/(s^2+t^2)+R_1
                \le 1+2\sqrt c/(c+1)+R_1 .
\]
This fails at $13$ and for $c\ge17$.

\paragraph{The signed side.}
Suppose now there is no spherical structure. Use
the ordinary and signed energies $O,H_T$ as in
Section~\ref{sec:fourfold}. The projection bounds
\cite[\S12]{R7} are
\[
          c O\le(c,2),\qquad c H_T\le(c,4),\qquad
          c(2O+H_T)\le4,\qquad O\ge s^2 .
\]
In the signed order count also any unbounded
pair of equal rational codegrees with nonrational
conjugate evaluations of the forgotten Perron label
$X$, as in Lemma~\ref{lem:fourlarge}. Its mass and
energy tend to zero. The argument with
$X-X^\sigma$ in Lemma~\ref{lem:fourmate} gives
at least one unbounded supplementary pair. Indeed
otherwise clearing the fixed denominators in
$\tau_T((X-X^\sigma)(X-\alpha'))$ gives
$E\mid L(\alpha-\alpha')^2$ for fixed $L$.
If there is exactly one such pair $J,J'$,
the same two congruences as there give
\[
              N(E)=N(J),\qquad k_J=k_E,\quad B_j=B_e .
\]
These deductions of the lemma use only the fixed
$\alpha$, the bounded denominators outside the
pairs on which $X-X^\sigma$ is nonzero, and
$k_E\to\infty$.

In this case $y=\lim(t+w_J)\le2s/\sqrt c$.
Indeed $J/D$ is integral, by $k_J=k_E$,
$B_j=B_e$ and $E/D$ integral. For fixed positive
$n-j$ the limiting ratio $w_J/s$ is the reciprocal
of the larger conjugate of $J/D$, and for $n-j$
tending to infinity it is zero. Strict maximality
of $n$ here uses generation in the nonspherical
case. Thus $y<s$. Some fixed moving pair must
remain in the signed order, since the contribution
of the spherical pair to $\tau_T(X)=1$ is $s$
and every static orbit costs at least its mass
by positivity, including a matrix block.
The signed order is therefore commutative.
A signed two would force $s=1/2$ by
\cite[Lemma~2.7]{R7}, impossible.

If two fixed moving pairs remain, then
$H_T\ge1/(2+2R_1)$, impossible both at odd and
even discriminants. If just one remains, say of
index $i$, its mass is at least $1/2-y$. At odd
$c$ this gives
\[
     1/c\ge H_T\ge (1/2-2/c)^2/R_1 ,
\]
impossible at $13$ and for $c\ge17$. At even
$c$ we obtain
\[
     4/c\ge (c+1)y^2/2+(1/2-y)^2/R_i
           \ge \frac1{4(R_i+2/(c+1))}.
\]
This fails for $c\ge28$. At $24$, $T_1=10$ and
$B_1=3$, so the inequality requires $i=1$.
Such a pair costs at least its entire mass in
$\tau_T(X)$. For a unit evaluation the minimum of
$\Tr(u^l/F)\sqrt{N(F)}$ at index one is
$\sqrt{12}$. Otherwise the norm of the evaluation
is at least three since $a^2-6b^2=2$ is impossible.
Use AM--GM. Again $s>y$ gives a contradiction.

\paragraph{Three unbounded signed pairs.}
This case includes the spherical pair and again
the order is commutative. A fourth moving pair,
bounded or not, gives $H_T\ge1/(3+R_1)$,
impossible. Thus the last two rows are static,
with limiting total mass $1-x\le1/2$. At odd
$c$, $H_T\ge x^2/3\ge1/12$ suffices. At even $c$,
\[
   \frac4c\ge (2c+1)t^2+(x-t)^2/2
         \ge x^2/(2+1/(2c+1)).
\]
Thus $x<7/12$, leaving $4,4$ or $4,5$.
Write $b$ for the sum of the indicator ratios on
the two rows. The sum of the three coordinates
$\delta_F+\epsilon_F$ is $x+1-b$ in the limit,
so Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, as in
\eqref{eq:fourenergy}, give $(x+1-b)^2\le12/c$. A five has evaluation
one and each four an even integer by the same
argument as in Lemma~\ref{lem:fourlarge}. At $4,5$
this gives $b\le7/10$. At $4,4$ it forces $b=1$.
The latter equality saturates the sum projection
and makes both $s,t$ have bounded denominators,
as at the end of that lemma. Their limiting ratio
would be rational, a contradiction.

\subsection{The remaining static lists in the positive case}

We may now work positively. By Theorems~\ref{thm:pufour}
and~\ref{thm:fixedplane}, exactly four supplementary
positions are fixed. The other two are unbounded
static rows or a moving pair $H,H'$. Accordingly
let $j=1,2$ be the total number of unbounded moving
pairs. Write $x,Q$ for the sum of their masses
and of their indicator sums, in the limit.
There is at most one four by Theorem~\ref{thm:fourblocks}.
If one fixed moving pair occurs, its mass together
with $x$ is at least $11/20$ and we obtain
\[
                   c(11/20)^2\le2+R_1 .
\]
This fails at $13$ and for $c\ge17$. Two fixed
moving pairs would already give $c\le 2+2R_1$.

Write $a\le b\le h\le l$ for the four fixed
static codegrees and let $f$ run over them.
Then
\[
       3/20\le x=1-\sum_f 1/f,\qquad cx^2\le j .
\]
In particular $c\le88$ and $h\le12$. We can use
$l\le200$. Indeed otherwise $x>7/20-1/200$
leaves only $c=13,j=2$ and the first three
positions must be $4,5,5$ or $4,5,6$.
Their indicator ratios have sum at most $31/30$
by the norm bound and parity. For $4,5,6$ the
six contributes at most $1/3$ if the four
contributes $1/2$, and at most $2/3$ otherwise.
For $4,5,5$ the sum is at most $9/10$.
Since $|b_l|/l\le\sqrt{8/l}$ this contradicts
$4x+Q\le3\sqrt{2/13}$ in both cases.

Use the indicator sums at equal codegrees as in
Section~\ref{sec:threefixed}. With $z_f$ the mean
evaluation divided by $f$ on each position, take
\[
 \begin{gathered}
 Q=1-\sum_f z_f,\qquad
 Q^2/j+2\sum_f z_f^2\le1,\quad
 Q^2/x+\sum_f fz_f^2\le8,\\
 c(a_0 x+\sigma Q)^2\le j C^2
 \qquad ((a_0,\sigma,C)\text{ as in }\eqref{eq:fourblocks}).
 \end{gathered}
\]
At $j=1$ put $L=x^2+2\sum_f f^{-2}$ and use also
\[
 Q\ge\max\{3L-1-x,\, -3+4x+2(1-x)^2/(1-L),
                  \,2x-1,\,-2x\}
\]
by Proposition~\ref{li:constant}. These are
the tests in \rankfile{checks/highpu.py\#L38}{\texttt{coarse}} of \rankfile{checks/highpu.py}{\nolinkurl{checks/highpu.py}}.
The outputs have sizes three and $456$ respectively.
At $j=1$ they are
\[
       (13;4,5,5,7),\quad (17;4,5,5,6),\quad
       (17;5,5,5,5).
\]
At $j=2$ the only multiplicities above two are
three or four at five or six.

\paragraph{Four fives.}
For either value of $j$ let $\beta$ be five times
$S$ applied to the sum of the four five-labels.
It has entries four on $P,P'$, say $2+x_i$
on the four fives, and $y,z$ on the last two
labels. The sum on induction and the first
moment give
\[
       \sum x_i+y+z=4,\qquad
       \sum x_i^2+y^2+z^2\le4 .
\]
Thus all six integers are zero or one and equality
holds. The pairing with $Se_P$ on induction
must equal $16/5$ by the primitive fifth twist
calculation of Section~\ref{sec:threefixed}. But
the four fives contribute at most $12/5$ and
the other four labels of total reciprocal mass
$1/5$ contribute strictly less than $4/5$.

\paragraph{Three fives.}
Here $j=2$. At least one of the three characters
is rational by the conductor bound on a cyclic
cubic field. Take $\beta=5Se_F$ for such a
five $F$. Write $l_0$ for its source entry,
$a_1,a_2$ on the other two fives, $d_0$ on the
last static row and $z$ on $H,H'$. Then
\[
 \begin{gathered}
    a_1+a_2+d_0+2z=3-l_0,\qquad a_i\equiv l_0\bmod5,\\
    (l_0-2)^2+a_1^2+a_2^2+d_0^2+2z^2\le7 .
 \end{gathered}
\]
The congruence is the principal central congruence.
The possibilities for $(l_0,a_1,a_2,d_0,z)$ are
\[
       (0,0,0,1,1),\quad(1,1,1,0,0),\quad(4,-1,-1,1,0).
\]
The first two lack a single companion giving
block sum five. The last attains the twist bound.
Thus $4/5=s+2/5+1/f_*$ for the remaining static
codegree $f_*$. This leaves zero mass for $H,H'$,
since the equality is exact.

\paragraph{The determinant.}
At $j=2$ set aside four sixes. On the remaining
lists try a quadratic pair at any repeated codegree
using $|\Delta|\le f$, $|\Delta|\mid2f$, with
$|\Delta|\mid f$ for a nonreal pair and
$f/|\Delta|$ square for a sole such pair, as above.
There cannot be a cubic orbit at six by the
conductor. Require
\[
          abhl B_n B_m\prod |\Delta|\ \text{square},
                         \qquad H/H'=u^m ,
\]
by Proposition~\ref{li:conductor}. Here $B_n B_m$ has
squareclass one or $B_1$. The function
\rankfile{checks/highpu.py\#L81}{\texttt{reduced}} gives the following table.
An asterisk marks a pair over $\Q(\sqrt5)$,
and all unmarked positions are rational.
\[
\begin{array}{c|l}
c&\text{four static codegrees}\\\hline
13,17 & (4,5,5,l),\ l=9,16,36,64\\
      & (4,5,5^*,20),\ (4,5,5^*,80),\
               (4,5,8,10),\ (5,5,6,6)\\
13 & (4,5,5,13),\ (4,5,5,52),\ (4,5,6,30),\
                 (4,5,10,10^*),\ (4,6,6,13)\\
17 & (4,5,5,68),\ (4,5,5,100),\ (4,6,6,9),\ (5,5,7,7)\\
21 & (4,5,5,7),\ (4,5,5,16)\\
24 & (4,5,5,9)\\
28 & (4,5,5,9),\ (4,5,5^*,10)
\end{array}
\]
The first two lines apply to each of $13,17$.

\subsection{Using the companions at five}

In the following argument use a rational five-label
or the sum of a conjugate pair of fives, and write
$q=1,2$ respectively. With $\beta$ again five times
the $S$-column, write $l_0$ for its common source
entry, $x_i$ for all entries on induction besides
the source and $P,P'$. Then
\[
    \sum x_i=q(3-l_0),\qquad
    q(l_0-2)^2+\sum x_i^2\le9q-2q^2 .
\]
Hence $1\le l_0\le4$. For $q=1,l_0=0$ use also
the required companion sum five. In all cases
$l_0\equiv qD/5$ at five by the principal
congruence, so $v_5(D)=1$. Each source has a
single totally ramified companion by the conductor
argument of Section~\ref{sec:threefixed}.

\paragraph{Five inert.}
This includes $c=13,17,28$. For $j=1$ after
the four-five case there are two fives. Only the
two unbounded static positions can provide companions.
Two rational fives cannot accompany each other by
the reciprocal test. Once a companion is taken
at most one other position remains to accompany
the inert dimension pair. A single such local
axis would have valuation one and would itself
need a totally ramified companion. Here if the
unbounded positions are conjugate and only one
is taken, their field splits at five. Thus the
dimension pair forms a block alone, contradicting
the zero sum of $\beta$ required on this block
since both entries are $q$.

For $j=2$ a rational five needs one of the
other static factors. A rational companion $f$
requires $5\Vert f$ and $25\mid 5+f$. This excludes
all rational choices in the table. A conjugate
ten-pair over $\Q(\sqrt5)$ would give
$1/5+2/10$ in its block, also impossible.
For a conjugate five-pair one needs
$2/5+1/f$ integral at five. This excludes $20,80$
and leaves just $10$ at $c=28$. Its entry would
be $10-2l_0$, forcing $-2$ at both $H,H'$
by the full sum. But
\[
             2(l_0-2)^2+(10-2l_0)^2+8>10 .
\]

\paragraph{Five split.}
The three lists at $c=21,24$ have the form
$(4,5,5,f_*)$, with $f_*=7,16,9$ respectively.
Take $\beta$ at one five. Its entries on the
four and $f_*$ vanish by the same integrality
and first moment argument as before. Writing
$r$ on the other five, $z$ on $H,H'$ gives
\[
  l_0+r+2z=3,\quad r\equiv l_0\bmod5,\qquad
        (l_0-2)^2+r^2+2z^2\le7 .
\]
This gives $(l_0,r,z)=(3,-2,1)$ or $(4,-1,0)$.
The first has no single companion of entry two
since five splits. In the second $\beta$ has used
$19$ squares on induction out of at most $21$
on twist one.

In each list the four-label $A$ has evaluation
two on $\nu$ in the calculation above. Write
$U=4Se_A$, $Y=2Ve_A$ as in Section~\ref{sec:threefixed}.
Then $Y|_{\mathcal I}=p$. Indeed the remaining
two squares could only add opposite signs at the
four and the sixteen. That would give
$s\pm(1/4-1/16)=1/2$, impossible since
$s\le1/\sqrt{21}$. Write $l=U_A$.
If $l=0$, the form $I+V+2S$ would require
$2s+d\ge1$, impossible by \eqref{eq:fourblocks}.
Also $l\ge0$ from $\|U|_{\mathcal I}\|^2\le4+2l$.
If $f_*$ is odd, $l$ is even by the column sum.
If $f_*=16$ it is even by $v_2(D)\ge4$.
Thus $l=2$. The two available further squares
and the induction sum now force
$U|_{\mathcal I}=p+2e_A$.

Consequently \eqref{eq:twolifts} applies. Pairing
$\beta$ with $U$ uses the two remaining squares at
twist one, giving $-v$ there off induction.
The primitive fifth twist calculation gives
\[
              4/5=s+3/5-(1/2-s)
\]
exactly, hence $s=7/20$. This exceeds even the
total moving mass $7/20-1/f_*$.

\subsection{The sixes}

At $(4,6,6,13)$ two is inert. The sixes must
pair at two, so the block identity requires
their two evaluations to sum to two. In the
calculation their mean is two. At $(4,6,6,9)$
three is inert and the sixes have no possible
partner at three.

Finally four sixes occur in the calculation only
at $13,17$, with mean evaluation two and one,
respectively. The field argument for four sixes
in \cite[\S16]{R7} gives only rational characters
and quadratic pairs over $\Q(\sqrt{-3})$.
Indeed the quartic must be $\Q(\zeta_{12})$
by the conductor. In a row over that field
the coefficient of $\sqrt3$ in the real part
has squared length $1/2$ and half-integer entries.
Its two nonzero entries are opposite by Perron
orthogonality. Duality preserves them, so they
are on self-dual columns where the real entries
belong to $\Z[\sqrt3]$, impossible.

If all are rational use the same partners as in
the preceding paragraph. A sole imaginary pair
would require $6/3$ square. With two imaginary
pairs there are two dual pairs of simples $X,Y$,
writing one name per pair. Each six-row takes
values
\[
       (a\pm\sqrt{-3})/2,\qquad(b\pm\sqrt{-3})/2
\]
on them, $a,b\in\{\pm1\}$, and has just one
further nonunit entry, a sign on a self-dual
column. Indeed the difference divided by
$\sqrt{-3}$ has squared length four, supported
on the two dual pairs. The length gives the claim.
If the two orbits use the same self-dual column,
orthogonality of their real parts forces opposite
signs there and agreement in just one of $a,b$.
Adding the Perron orthogonality equations gives
a nonidentity line.

Otherwise the four rows have distinct dyadic
residues, each with a primitive cube root among
its values. Each needs another label, and these
partners must be $P,P'$ and $H,H'$. At $17$ the
field splits at two, impossible. At $13$ the
quadratic fields of all four pairs are unramified
at two. Over the unramified splitting extension
each six-axis of valuation one has a unique
partner of valuation one by the conductor lemma.
Hence $v_2(k_D)=v_2(k_H)=1$. Also $3\mid n,m$
since the translated vacuum has residue one on
each six and $T_1=11$. For each such index
$i$, $v_2(C_i)=1$. Indeed $T_3=1298$ gives
$u^3\equiv1\bmod4$ by
$(u^3-1)^2=u^3(T_3-2)$. Thus
$C_n/k_D+C_m/k_H$ is dyadically even,
contrary to its value $1/3$.
This completes the proof of Theorem~\ref{thm:highpu}.
\hfill$\square$%

\section{Spherical realizations at discriminant twelve}
\label{sec:twelvebound}

\begin{theorem}\label{thm:twelvebound}
Only finitely many rank-eight Grothendieck rings
of dimension field $\Q(\sqrt3)$ admit a spherical
realization.
\end{theorem}

Suppose there is a sequence as in the preceding
proof with $c=12$ and a spherical realization.
Here $u=2+\sqrt3$, $B_1=6$ and $R_1=3$.
In the absence of a positive conjugate,
$t/s\le1/u$ in the limit by the gap bound.
Again a pair besides the Perron and spherical
ones must move, and four moving pairs are already
settled. At index one this additional pair would
cost its full mass or more in the forgotten Perron
column, as in \cite[(12.3)]{R7}. This gives the
same contradiction as when all remaining rows
are static. At higher index
\[
        3\le (s+t)^2/(s^2+t^2)+R_2
           \le 3/2+4/3 ,
\]
also impossible. We use a positive conjugate below.

\subsection{The initial lists}

Keep $j,x,Q$ of Section~\ref{sec:highpu}.
If there is a fixed moving pair, there can be
only one and $12(11/20)^2\le j+R_i$ forces
$i=1$. Its codegree is $k(3+\sqrt3)$ with $k$
even by the different. In its row $a+\sqrt3\,b$
one has $\|a\|^2+3\|b\|^2=3k$, $\|a\|^2\ge1$
and $\|b\|^2\ge2$ by orthogonality to the
Perron character. Thus $k\ge4$. For the other
two fixed rows $f,g$ we have
\[
         (1-1/k-1/f-1/g)^2/j+1/(3k^2)\le1/12 .
\]
This requires $j=2,k=4$ and
$(f,g)=(4,5),(4,6),(5,5)$. The determinant
would require $fg$ times the absolute discriminant
of these two rows to be in squareclass two or
three. This is impossible, including the possibility
of conjugate fives.

Thus the fixed positions are all static. Use
the function \rankfile{checks/highpu.py\#L38}{\texttt{coarse}} of the preceding
section with $c=12$. For $j=1$, $x\le1/\sqrt{12}$
gives last entry at most $16$ by the first three.
The lists are
\[
 \begin{gathered}
  (4,5,5,l)\quad(l=6,7,8,9,10,11,13),\qquad
  (4,5,6,l)\quad(l=6,8,9),\\
  (4,5,7,7),\quad(5,5,5,6),\quad(4,6,6,6),\quad
  (4,6,6,7).
 \end{gathered}
\]
At $j=2$ first set aside lists containing five.
Then $x\le1/\sqrt6$ gives last entry at most
$118$ and third at most $12$, using $4,6,6$
as the smallest possible first three.
Four sixes are impossible. If rational, there
are just two moving factors available to accompany
them at three. For the two imaginary pairs in
the last paragraph of Section~\ref{sec:highpu}
the four distinct nonrational dyadic residues
have no partners since two ramifies.

With the determinant test, the remaining lists
at $j=2$ are as follows, omitting those with
seven. The entries without a stated field are
rational.
\[
 \begin{array}{c|l}
 \text{codegrees}&\text{restriction}\\\hline
 (4,6,6,l)&l=6,9,16,24,36,54,64,96,100\\
 (4,6,8,l)&l=8,12,18\\
 (4,6,l,l)&l=9,10\\
 (4,8,8,8)&\text{one conjugate pair of discriminant }8,-8
 \end{array}
\]
Indeed for a triple seven we can include the cubic
of conductor seven, and a triple eight admits no
cubic field. See \rankfile{checks/twelvebound.py}{\nolinkurl{checks/twelvebound.py}}.
Every omitted list with seven has a rational seven
and possible other multiples $7,28$ only, allowing
a pair of sevens over $\Q(\sqrt{-7})$. Since
seven is inert, the required single companion
at seven fails reciprocal integrality in all cases.

\subsection{A common four-column argument}

Write $A$ for a four and use $U,Y,p$ from
Section~\ref{sec:threefixed}. When $b_A=2$
the two entries one on $P,P'$ leave room only
for an opposite pair on two static positions of
the same block, if there is any more support of
$Y$ on induction. Indeed the other moving pair
has equal entries, and the induction sum is two.
The two static codegrees must be divisible by four.
In that event we need
\begin{equation}\label{eq:12sat}
              s+1/f-1/g=1/2
\end{equation}
using limiting reciprocals for variable codegrees.

\begin{lemma}\label{lem:twelvecost}
Suppose $b_A=2$ and $Y|_{\mathcal I}=p$.
If $v_2(D)>2$, then $U|_{\mathcal I}=p+2e_A$.
This is impossible if $v_2(D)>3$ and $x\ge1/3$.
It is also impossible if $j=1$ and at least one
static codegree is unbounded.
\end{lemma}
\begin{proof}
The entry $l=U_A$ is even. It cannot be negative
by \eqref{eq:fourY} or zero by the form $I+V+2S$,
which would give $d+2s\ge1$. Thus $l=2$. As
in \eqref{eq:twolifts}, the full twist-one mass
of $U$ is eight. If the remaining two squares were
on induction, then $\Re(U^t TY)=2$ since the rest
has order four and $Y$ is real. But this pairing
is four. The induction sum now proves the claim.

Use $v$ of \eqref{eq:twolifts}. If the two
corresponding $q_i$ are rational, each is at
most $1/16$ when $v_2(D)>3$, hence
$s\ge3/8$, impossible. If they are irrational,
the signed $q_i$ are conjugates and the ratio
of their absolute values is a unit, since they
are Galois conjugates of entries of the vacuum
column. More explicitly $q_i'/q_i$ is a central
character value on the conjugate vacuum,
integral with inverse integral. The field has
no unit of norm $-1$ by reduction at three.
The relative difference of the two signed
values therefore has square at least
$\rho_1=1/3$, unless they agree. Agreement would
make them rational. The difference projection yields
\[
        1/12\ge s^2+(x-s)^2+(1/2-s)^2/3 ,
\]
impossible for $x\ge1/3$ by minimization in $s$.
For $j=1$ an unbounded static row forces at least
one $q_i$ to tend to zero by the same integrality
argument as in Section~\ref{sec:threefixed}.
Now the rational case gives $s\ge3/8$ already
at valuation strictly above two. In the irrational
case $s^2+(1/2-s)^2\le1/12$ is impossible.
\end{proof}

\subsection{Five inert}

At $j=1$ the same inert-prime argument as in
Section~\ref{sec:highpu} excludes all the lists
containing five except possibly $(4,5,5,10)$.
Indeed a five needs a companion outside the fives,
and with only the two variable positions available
this leaves at most one further local axis for
the dimension pair. This applies as well to a
rational five together with a conjugate pair since
$1/5+2/5$ is not integral at five.
At $(4,5,5,10)$ the ten is itself of valuation one.
It cannot accompany a rational five. The only
possibility is that it accompanies a conjugate
five-pair, leaving both variable positions for
the dimension pair. The entries of the summed
five-column on the latter two positions must
then sum to $-4$, costing at least eight squares.
The same inequality $2(l_0-2)^2+(10-2l_0)^2+8>10$
as before gives a contradiction.

Suppose $j=2$. Three and four fives were excluded
in Section~\ref{sec:highpu}, independently of $c$.
In all remaining cases with five, $v_5(D)=1$
as there. A rational five needs an ordinary companion
of valuation one with reciprocal mass $-1/5$
modulo the local integers. A rational companion has
codegree $h\equiv20\bmod25$. A nonrational
companion from a repeated codegree would require
this same congruence on a split axis, or
$2/h+1/5$ locally integral on the ramified pair.
Even the latter requires $h\ge15$. But one five
and two such positions with the last codegree
at least four would give $x>1/\sqrt6$.
Two rational fives would require two companions
of codegree at least $20$, again impossible.

A conjugate five-pair needs a companion of codegree
$10\bmod25$ on one local axis, or $20\bmod25$
on two ramified positions. The latter gives excessive
$x$. A further single static axis divisible by
five is impossible since it would itself need a
partner. Thus on induction the sum column has
just the source, its one companion and the moving
pairs available, other entries vanishing by
integrality. This is again impossible by the
eight-square argument at $j=1$.

There remains one rational five with rational
companion $h\equiv20\bmod25$. The other two
static rows $a,b$ must be $4,b$ with
$6\le b\le10$ by the mass bound, and $b=10$
has no partner. Use $\beta=5Se_F$ at the five.
Its entries on $a,b$ vanish. They are $l_0,5-l_0$
at the five and $h$, and hence $-1,-1$ at $H,H'$.
The twist-one bound requires $l_0=3,4$ and is
attained. Pairing with $Se_P$ gives
\[
      s-w+l_0/5+(5-l_0)/h=4/5 .
\]
Both $s,w$ are therefore fixed positive rationals.
As in Section~\ref{sec:fourblocks}, a primitive
divisor of $C_m$ forces $n$ an odd multiple of
$m$. The determinant now gives $b(h/5)$ square,
so $b=6$ or $9$ by reduction at five.

For $b=6$, write $h=30r^2$ with $r\equiv\pm2\bmod5$.
We have $w=23/120$ or $11/120+1/(2h)$, each of
dyadic valuation at most $-3$. Thus $v_2(H)\ge3$
and likewise $v_2(D)\ge3$. The six must pair
at two with $h$, so $r$ is odd and $h\ge270$.
The block sum gives
\[
      Q=x+(1-b_A)/4,\qquad x=23/60-1/h .
\]
Then $2x+Q\ge 3x-1/4>\sqrt{2/3}$, impossible.

For $b=9$ the mass bound gives $h=20$ since
$h/5$ is square. Now $x=7/18$. At $l_0=3$ we
get $s=11/45$, $w=13/90$. This would give
$v_2(D)<v_2(H)$ since $C_n,C_m$ have the same
valuation by the odd multiple relation.
At $l_0=4$ we have $s=61/360,w=79/360$.
The nine-label at three needs a companion
with translated vacuum value one in residue. At odd $n,m$ both moving
pairs have residue $-1$, and the nine would be
alone. Thus $n,m$ are even. Since $C_n$ is then even,
$v_2(D)\ge4$. The indicator test
gives $b_A=2$ and \eqref{eq:12sat} fails with
$4,20$. Apply Lemma~\ref{lem:twelvecost}.

\subsection{Without five}

\paragraph{One unbounded moving pair.}
For $(4,6,6,6)$ and $(4,6,6,7)$ a rational
six needs a dyadic partner. The dimension pair
has too high valuation, since a partner would need
$v_2(N(D))=v_2(c)+1=3$. The partner cannot be
an unbounded row since its indicator contribution
would tend to zero, leaving $(b_6-1)/6\ne0$.
A pair over $\Q(\sqrt{-3})$ has residue degree
two on its nonrational entries. Indeed its row
difference divided by $\sqrt{-3}$ has squared
length four on dual pairs, so some coefficient
is odd. Such a pair cannot partner a rational
six. This excludes three sixes, including the
case of one rational and one conjugate pair.

With two sixes the conjugate case itself is
impossible. It needs two additional labels at
the distinct nonrational residues. Only the
unbounded rows could supply these. They would
have to be conjugate, and nonreal since the
six-pair cannot be the only nonreal pair.
The determinant places their imaginary field
in squareclass $-7 B_n$, using the discriminants
$12,-3$ and the product of the four fixed codegrees.
This gives discriminant $-7$ or $-168$, neither inert
at two. Thus both sixes are rational and form one
dyadic block. In particular their evaluations
sum to two.

At $(4,6,6,7)$ the calculation gives
$b_A=2$ and
\[
       s=23/84,\qquad d=1/42
\]
in the limit. Since \eqref{eq:12sat} fails, use
$Y|_{\mathcal I}=p$. At valuation above two
Lemma~\ref{lem:twelvecost} applies. At valuation
two the odd $l=U_A$ must be one by
\eqref{eq:fourY}. The two six-entries are both
zero since they sum to zero and are even.
Thus one unbounded position has entry one and
the other zero. Use the last positive form
in Section~\ref{sec:threefixed} with this column.
Its determinant in the limit is
\[
     1+s+d-3(s^2+2/16+4/36+2/49)
       -\big(3/2-3(2s+1/2)/4\big)^2<0 .
\]

\paragraph{Two unbounded moving pairs and two sixes.}
At $(4,6,6,l)$, the sixes must meet separate moving
pairs at three. Indeed two sixes cannot match,
and neither $24$ nor $96$ has the required residue
modulo nine. The other listed entries divisible
by three have the wrong valuation, except another
six. Thus there are precisely two sixes and no
other multiple of three, since any such row would
be left without a partner. Both indices $n,m$
are even by ramification at three and valuation
one of both moving codegrees. Therefore both
dyadic valuations are integers. The two sixes
must now match at two, since a moving partner
would have valuation $3/2$.

This requires mean evaluation one on the two
sixes and leaves $l=16,64$ in the list.
For $b_A=0$ the only entry is $l=16$, $b_l=10$.
But separate even evaluations on the sixes give
\[
            2(4/36+100/256)>1 .
\]
Thus $b_A=2$. The only possible extra pair
in $Y$ uses $4,l$. In \eqref{eq:12sat} even
the smaller $s=1/4+1/l$ violates
$s^2+(x-s)^2\le1/12$ with $x=5/12-1/l$.
Apply Lemma~\ref{lem:twelvecost}.

\paragraph{One six.}
At $(4,6,10,10)$ use the two tens at five,
where they have no partners. At $(4,6,8,18)$
the six and eighteen must pair at two since
only $H$ could otherwise accompany them.
Both evaluations are zero in the list,
contrary to the block indicator identity.
At $(4,6,9,9)$ the six needs $H$ at two,
so $m$ is odd. At three the six needs the
dimension pair. The two nines cannot meet the
odd-index pair by the translated vacuum and their
combined reciprocal mass is not integral at three.

At $(4,6,8,12)$ the eight is the only fixed
row of valuation three. Again $H$ must have
valuation $3/2$, with $m$ odd. The determinant
gives $n$ odd too. Since $C_i$ is odd at odd
index, $v_2(w)=-1$, whereas $s+w=3/8$.
This requires $v_2(k_D)=3$, so $v_2(D)=7/2$.
The eight must be in the block of $P$ by reciprocal
integrality. The four and twelve cannot form a
separate block since it would require
$b_{12}=4-3b_A$, absent in the list. Thus the
four and eight share a block, so
$b_8\equiv b_A+2\bmod4$ by \eqref{eq:fourhalf}.
All entries with $b_A=0$ have $b_8=4$. Hence
$b_A=2$. Equation~\eqref{eq:12sat} would require
$s\ge1/3$. Apply Lemma~\ref{lem:twelvecost}.

At $(4,6,8,8)$ again $v_2(H)=3/2$, $m$ odd,
but now $n$ is even by the determinant.
Since $x=1/3$ we have $v_2(s)=-1$ and hence
$v_2(D)=3$. Indeed $v_2(C_n)=1,2$ at even
index by the trace recurrence, and each eight
divides $D$. All three fixed rows of codegrees
$4,8,8$ share the block of $P$ since their
reciprocals have no proper locally integral
subsum. Write $b,b'$ for the two eight-evaluations.
Both are $b_A+2$ modulo four. The calculation gives
\[
        (b_A,b_6,b+b')=(0,0,8),(0,2,6),(0,4,2),
                         (2,0,4),(2,2,2).
\]
Only the first and fourth meet the congruences.
In the first $b^2+(b')^2\ge40$, impossible.
In the fourth the only possibility is $0,4$
up to order. The four and the active eight use
the entire vacuum sum projection, exactly as in
Lemma~\ref{lem:fourlarge}. Thus $Vp$ is the sum
of those two labels. Applying $S$ makes both
$s,w$ multiples of $1/8$, contradicting
$s+w=1/3$.

\paragraph{Three eights.}
At $(4,8,8,8)$ call the rational eight $B$ and
the two conjugate eights $C,C'$. The four-block
misses $C,C'$ by Section~\ref{sec:threefixed}.
Both blocks need a moving pair since no nonempty
subsum of the four static masses is dyadically
integral. The parity of the $U$-column rules
out $v_2(D)=3$, since then three entries on
the static rows would be odd. Thus $v_2(D)>3$.

If $b_A=0$ the three eight-evaluations sum to
eight in the list. Should $B$ share the four-block,
$b_B\equiv2\bmod4$ by \eqref{eq:fourhalf} in
the real case. In the imaginary case the same
congruence holds. Indeed the integral half-difference
of two rational rows has identical entries on dual
pairs, whose contributions to its squared length
are even, while the indicators there vanish.
The projection then forces $b_B=2$. Hence the
moving pair in the other block has indicator
sum minus mass at most $-1/2$, whether or not
$B$ is in the four-block. Its mass is at least
$3/8-1/\sqrt{12}$. Thus the corresponding
$2\delta-\epsilon$ in the limit exceeds
$2/\sqrt{12}$, impossible.

Therefore $b_A=2$. Now \eqref{eq:12sat} again
fails since $s\le1/\sqrt{12}$. This last list
is excluded by Lemma~\ref{lem:twelvecost},
completing the proof of Theorem~\ref{thm:twelvebound}.
\hfill$\square$%

\section{Two pairs at bounded distance}
\label{sec:shortgap}

We first give a general argument on four character
rows. It pairs the larger member of one orbit with
the smaller member of the other. The resulting
integral difference controls the individual
dimensions by Frobenius divisibility.

\begin{proposition}\label{prop:shortgap}
Fix the rank. Consider a sequence of distinct
simple commutative Grothendieck rings with
quadratic field $K$, with $D\to\infty$, and
a second moving pair $H,H'$ such that
\[
  D/D'=u^n,\qquad H/H'=u^m,\qquad
  0<n-m=O(1),\quad
  H/D=\lambda\in K\ \text{fixed}.
\]
Suppose all other character rows are fixed and
the category has a spherical realization whose
dimension character belongs to one of these two
pairs. No such sequence exists.
\end{proposition}
\begin{proof}
Use $D,H$ for the larger entries. Write
$d,d',b,b'$ for the four rows, indexed in that
order by $D,D',H,H'$. They are real over $K$
since the pairs are unrepeated. The sum of their
reciprocal codegrees $x$ is fixed. Hence
\[
      xD=(1+1/\lambda)+(1+1/\lambda')u^n .
\]
In particular $D'$ and $H'$ stay bounded and $n$
tends to infinity. Write $k=k_D$ and
$U=u^n$, so $D=kP_n$. In congruences modulo $k$
we allow multiplication by a fixed nonzero integer.
All fixed nonzero elements of $K$ can therefore
be cancelled. The last display gives
\[
       U\equiv-r,\qquad
       r=\frac{1+1/\lambda}{1+1/\lambda'}>1 .
\]

In the ordinary order take the unit coefficient of
$(W-U^{-1})(W+W^{-1}-T_m)$. It is integral over
$\Z$. The fixed rows have bounded denominators,
and among the four remaining rows just $d$
contributes. Thus
\[
            (U-U^{-1})(T_n-T_m)\equiv0 .
\]
As $u^m=U\lambda/\lambda'$, replacing $U$ by
$-r$ gives a fixed element divisible by arbitrarily
large $k$. Hence $r^2=\lambda'/\lambda$. Expanding
gives $\lambda\lambda'=1$. Now $D/H$ is a totally
positive unit by induction if the dimension is $D$,
and by taking the inverse if it is $H$.
Thus $D/H=u^a$ for some $a>0$,
$n-m=2a$, $r=u^a$ and $k_H=k$.

\paragraph{The two differences.}
For every simple position $i$ take the unit
coefficient of $(W-U^{-1})X_i$ and multiply by
$D$. The fixed rows disappear modulo $k$.
The $d'$ term vanishes, and the $b$ term vanishes
in residue since $u^m\equiv U^{-1}$. The other
terms give
\[
       (U-U^{-1})(d_i-b'_i)\equiv0 ,
\]
since $D/H'=U/r\equiv-1$ and $u^{-m}\equiv U$.
Consequently the vector
\[
                      v=(d-b')/k
\]
has bounded denominators. Its two real norms are
bounded by orthogonality, since $D,H=O(k^2)$.
Take $v$ fixed. Put
\[
    C=\|v\|^2=(D+H')/k^2,\qquad
    A=\frac{H'd+Db'}{D+H'} .
\]
Thus
\begin{equation}\label{eq:crossedpair}
       d=A+\frac{P_n}C v,\qquad
       b'=A-\frac{P_m'}C v,\qquad (A,v)=0 .
\end{equation}
The vector $A$ also has bounded denominators, and
$\|A\|^2=DH'/(D+H')=r B_n/C$ with bounded
conjugate. We may take it fixed.

\paragraph{The divisor.}
For each $i$, one of $d_i,b_i'$ divides $D$
or $H'$ by \cite{BSP}, using the conjugate
embedding as needed. Since $P_n,P_m'$ have
bounded norm, this entry divides a fixed multiple
of $k$. It therefore divides, up to a fixed
multiplier, the other entry as well. By
\eqref{eq:crossedpair} it divides a fixed multiple of
\[
       A_i^2-(d_i-A_i)(b_i'-A_i)
                 =A_i^2+\frac{r B_n}{C^2}v_i^2 .
\]
This is strictly positive since $d_i>0$.
Its norm is bounded. Wherever $v_i\ne0$, both
$|d_i|$ and $|b_i|$ tend to infinity. If also
$A_i\ne0$, then $d_i'$ and $b_i'$ tend to the
nonzero limits $A_i',A_i$. This contradicts the
divisibility on either choice of spherical orbit.

We conclude that $v$ vanishes on the support of
$A$. But $A_0=1$ and
$\|A\|^2=(1/D+1/H')^{-1}>1$. Some nonunit
therefore has $d_i=b'_i$. Equality with Perron
on that simple implies equality on the category
it generates, by the triangle inequality and
Perron domination on every constituent of its
powers and dual powers. This contradicts simplicity.
\end{proof}

\begin{corollary}\label{cor:longgap}
In an infinite sequence as in Theorem~\ref{thm:pufour}
with a second unbounded moving pair $H,H'$ and
all four other positions fixed, $n-m$ tends
to infinity.
\end{corollary}
\begin{proof}
If the gap is fixed, $k_D/k_H$ is bounded
since $s=C_n/k_D$ has a positive lower bound
and $C_m/k_H\le1$. It is integral by $H\mid D$,
so we can keep it fixed. Now apply
Proposition~\ref{prop:shortgap}.
\end{proof}

\subsection{The spherical character}

\begin{theorem}\label{thm:sphericalfinite}
Apart from finitely many rank-eight Grothendieck
rings, every spherical realization has a
pseudo-unitary Galois conjugate.
\end{theorem}
\begin{proof}
By Theorems~\ref{thm:overview},
\ref{thm:nonsimple}, \ref{thm:highfinite},
\ref{thm:highpu} and~\ref{thm:twelvebound}
we can assume simplicity and commutativity with
$c=5,8$. As in Section~\ref{sec:highpu}, suppose
there are infinitely many exceptions, and transport
to the larger dimension $E$. Write $E/D=\alpha<1$
and fix $\alpha$ by Theorem~\ref{thm:vanishing}.
The spherical and Perron orbits are distinct,
with indices $e,n$ of fixed positive difference
$n-e$. A third pair $I,I'$ is needed by the
two-column argument, and its index is at least
two by the cost at index one in
\cite[(12.3)]{R7}. A fourth moving pair is
excluded by Theorem~\ref{thm:golden}. The two
static rows have codegrees at least four by
Theorem~\ref{thm:threecolumn} and
\cite[Lemma~2.7]{R7}.

\paragraph{If $I$ tends to infinity.}
Use the spherical vacuum pair in place of the
Perron pair in Proposition~\ref{prop:pularge}.
For clarity let $x$ be the limiting mass of the
three moving pairs and $b$ the sum of the two
static indicator ratios. The two estimates needed
are
\[
      b\le1,\quad
      4x+1-b\le3\sqrt{3/5}\quad(c=5),\qquad
      2x+1-b\le2\sqrt{3/8}\quad(c=8).
\]
They are the vacuum sum and difference projections
in the spherical center, with the large-member
indicator entries tending to zero. The possible
static lists are $4,4$ and $4,5$ at five, with
$4,6$, $4,7$, $5,5$ also at eight.
The odd evaluations are one and those on a four
are even integers. On the six the upper ratio
is $1/3$ if the four has ratio $1/2$, by projection.
Thus only $4,4$ remains and both ratios are $1/2$.
This saturates the vacuum sum projection. Applying
$S$ as at the end of Lemma~\ref{lem:fourlarge}
gives bounded denominators for $s,t$, impossible
since $t/s$ tends to the irrational $1/\alpha'$.

\paragraph{If $I$ is fixed.}
Put $w=\Tr(1/I)$ and $x=\lim(s+t)$.
If both static codegrees stay bounded,
Proposition~\ref{prop:shortgap} applied to $H=E$
finishes the proof. If one tends to infinity,
$x+w\ge3/4$. By $t/s\to1/\alpha'$ and the
gap estimates of \eqref{eq:fourlim},
\[
    (s+t)^2/(s^2+t^2)\le
       \begin{cases}5/3&c=5,\\ 8/5&c=8\end{cases}
\]
in the limit. At eight even $8(3/4)^2>8/5+9/8$.
At five the bound $5(x+w)^2\le 5/3+9/5$
precludes two unbounded statics. Call the fixed
static codegree $f$.

Use now the two congruences of
\cite[Lemma~12.5]{R7} as in
Lemma~\ref{lem:fourmate}, with $J=D$.
The single unbounded static character is rational.
It vanishes on $X-X^\sigma$, and both the fixed
pair and $f$ have fixed denominators. Thus
$N(E)=N(D)$ and $\alpha=u^{-a}$ with $a>0$.
If $f=4$, the four-label is in the principal
dyadic block of the center. Evaluating the
forgotten Perron label there shows that
$\alpha$ is rational in residue. Hence $3\mid a$.
Consequently $(s+t)^2/(s^2+t^2)\le10/9$ in
the limit. An index $i\ge3$ at $I$ is impossible
by $5(3/4)^2>10/9+5/4$. An index two gives
$w=3/k_I$ with $5\mid k_I$. Energy excludes $3/5$,
and for $w\le3/10$ we have
\[
     (9/10)(3/4-w)^2+(5/9)w^2>1/5 .
\]

If $f\ge5$, the bound $5(4/5)^2>5/3+5/4$
again requires index two. At $w\le3/10$ the
inequality
\[
      (3/5)(1-1/f-w)^2+(5/9)w^2\le1/5
\]
requires $w=3/10$, $f=5$. In particular $x=1/2$.
The $4S+V$ difference projection on just the
two unbounded pairs gives
\[
              2+4/5-Q_I\le3\sqrt{2/5}.
\]
Thus $Q_I>9/10$. But $I=10u$ and the integral
evaluation on its character is zero modulo two
by the same indicator parity argument as in
Section~\ref{sec:threefixed}. Consequently
$Q_I\in\frac15\Z$, whereas $Q_I^2+2/25\le1$
by the sum projection. This contradiction proves
the theorem.
\end{proof}
\section{Two pairs of fixed reciprocal sums}
\label{sec:fixedmasses}

The next result treats a situation in which the
two moving pairs need not be close. We use
Frobenius divisibility to attach integral points
to a circle and a varying unit. We first force
these points onto a curve. On the curve, divisibility
makes the Perron dimensions reciprocal polynomials.

\begin{theorem}\label{thm:fixedmasses}
Fix a rank, a real quadratic field, a bound for
the supplementary rows and two positive rational
numbers $s,w$. There are only finitely many
simple commutative Grothendieck rings with a
positive conjugate and with the following properties.
The field of $D$ is the given field, the ordinary
codegrees contain two moving pairs $D,D'$ and $H,H'$
with
\[
                 \Tr(1/D)=s,\qquad \Tr(1/H)=w,
\]
and all remaining codegrees are at most the given
bound.
\end{theorem}

\subsection{The two indices}

Suppose the contrary. Pass to distinct rings with
$D\to\infty$, working positively. We can fix the
bounded rows as in Section~\ref{sec:fixedplane}.
If $H$ stays bounded use Theorem~\ref{thm:fixedplane}.
Thus both larger members tend to infinity, and
$D'\to1/s$, $H'\to1/w$. Write
\[
 D=qM P_n,\qquad H=M P_m,\qquad
 qM=C_n/s,\quad M=C_m/w .
\]
Here $q$ is an integer by $H\mid D$ and primitivity.
As in Section~\ref{sec:fourblocks}, a primitive
divisor of $C_m$ gives $n=r m$ for an odd integer
$r$. To see why $n>m$, use the element $W$
obtained by forgetting the translated vacuum.
Its eigenvalues are the ratios of conjugate codegrees.
The eigenvalue at $D$ is simple and largest, by
the argument of \cite[\S12]{R7} for a simple ring.
Thus $r\ge3$. Keep $B_n=B_m=B$ fixed.

Write $d,d',b,b'$ for the rows in the indicated
order. They are real over $K$, each of the four
codegrees being unrepeated for large indices.
Let $P$ be the rational orthogonal projection
onto the span of $d,d'$ and $\Pi$ that onto all
four rows. Thus $\Pi$ is fixed. The entries of
$M P$ have bounded denominators by subtraction
of the $H,H'$ projection from $\Pi$. We allow
fixed integer multipliers in divisibility statements
below. The vector
\[
             v=\frac{d-d'}{q\sqrt c}
\]
has bounded denominators too. Indeed
$B M P_{0i}=(P_n'd_i+P_nd_i')/q$ and
$P_n+P_n'=B s q M$, while $N(P_n)=B$.
For every $i\ne0$, $v_i>0$ by simplicity.
Put $N_i=N(d_i)$ and $L_i=M P_{ii}$.

\begin{lemma}\label{lem:massnorm}
Eventually $r=3$, and for a fixed positive
integer $C$ one has
\[
                       N_i\mid C M L_i^2 .
\]
\end{lemma}
\begin{proof}
The identity
\[
  s d_i^2-2P_{0i}d_i+P_{ii}
          =D(sP_{ii}-P_{0i}^2)
\]
and $d_i\mid D$ by \cite{BSP} give
$d_i\mid C M L_i$ on multiplying by $M^2$.
Thus $|N_i|\ll M^4$. Some nonunit has $|d_i'|$
bounded below along a subsequence since $D'\to1/s>1$.
There $d_i\gg q$, whence $q\ll M^4$.
Writing $T=u^{m/2}$, we have
\[
      \sqrt B w M=T+T^{-1},\qquad
      q=\frac{w}{s}\frac{T^r+T^{-r}}{T+T^{-1}} .
\]
This leaves only $r=3,5$. The quotient in the
second formula is a polynomial in $(T+T^{-1})^2$
of constant term $-3$ or $5$. Hence $\gcd(M,q)$
is bounded.

Away from $M$, taking norms of $d_i\mid C M L_i$
is sufficient. At a prime over $p\mid M$ put
$e=v_p(M)$, $a=\operatorname{val}(d_i)$,
$b=\operatorname{val}(d_i')$, with
$\operatorname{val}(p)=1$. Both $D,D'$ have
valuation $e+O_p(1)$, in the convention of
Lemma~\ref{lem:planeproduct}. Thus
\[
 \max(a,b)\le e+O_p(1),\qquad
 \operatorname{val}(L_i)\ge2\min(a,b)-O_p(1)
\]
by divisibility and the formula for $P_{ii}$.
This proves the asserted divisibility, increasing
$C$ if necessary. In particular $|N_i|\ll M^3$,
so $r=5$ is impossible.
\end{proof}

\subsection{A circle in a rational plane}

Let $t_0=(b-b')/\sqrt c$. The first column of
$\Pi$, multiplied by $B M$, gives
\[
         P_n' v+P_m't_0\equiv0\pmod M
\]
up to a fixed multiplier, as in the calculation
for $M P_{0i}$. Since $P_n'=u^{-m}P_m'$
and $1+u^{-m}=C_mP_m'$, we see that
$L=(v-t_0)/M$ has bounded denominators.
The vectors $v,t_0$ are perpendicular, of squared
norms $B s M^2/c,B w M^2/c$. We can take $L$
fixed.

Put $x=s+w$, $\lambda=\sqrt{c/B}$ and set
\[
 A=P e_0/s,\quad V=\lambda v/(sM),\quad
 J=\Pi e_0/x,\quad F=\lambda L/x .
\]
Directly from orthogonality,
\begin{equation}\label{eq:masscoords}
 d=A+T^3 V,\quad d'=A-T^{-3}V,\quad
 P_{ii}=s(A_i^2+V_i^2),\quad
 N_i=A_i^2-V_i^2+(T^3-T^{-3}) A_iV_i .
\end{equation}
Each of $A,V$ has squared norm $1/s$.
The mutually perpendicular $J,F$ have squared
norm $1/x$. The vectors $A-J,V-F$ are
perpendicular with the same positive length
in the fixed rational plane
\[
       \mathcal P=\operatorname{im}\Pi\cap J^\perp\cap L^\perp .
\]
Indeed $A\perp v,t_0$, $V\perp J$ and
$(V,F)=1/x$. In particular, after fixing an
orientation, $A-J$ is a fixed quarter turn of $V-F$.
The corresponding linear map from $(V-F)/\lambda$
to $A-J$ is rational. A perpendicular map in a
rational orthogonal basis is rational up to a
scalar, and a single nonzero rational input with
rational output fixes that scalar.

Thus $(V-F)/\lambda$ varies on a rational circle
with a rational point. All coordinates of $M A$
and $M V/\lambda$ have bounded denominators.
We can use an angular parameter with
\begin{equation}\label{eq:massangle}
 \begin{split}
 V&=F+X\cos\theta+Y\sin\theta,\\
 A&=J+Y\cos\theta-X\sin\theta .
 \end{split}
\end{equation}
Here $X,Y$ are perpendicular and of equal length.
The unit entries are $A_0=J_0=1$ and $V_0=F_0=0$.
We have $V_i>0$ for every nonunit.

In the next argument it matters that the circle
and $T$ are initially two independent parameters.
A relation means the vanishing along a subsequence
of a nonzero rational function on their product
over $\overline{\Q}$. One may equivalently use
polynomial equations after clearing denominators.
Taking $T$ and the circle separately as variables,
write
\begin{equation}\label{eq:massheight}
 y_i=\frac{M^3 P_{ii}^2}{N_i}
     =\frac{M^3 s^2(A_i^2+V_i^2)^2}
       {A_i^2-V_i^2+(T^3-T^{-3}) A_i V_i}.
\end{equation}
By Lemma~\ref{lem:massnorm} these are nonzero
rationals with bounded denominators.

\subsection{Obtaining a curve}

Pass to a limit on the circle, and take $\theta=0$
there in \eqref{eq:massangle}. Write $A_*,V_*$
for the limiting vectors. If $A_{*i} V_{*i}\ne0$
at any position, $y_i$ is bounded. Fixing it gives
a relation by \eqref{eq:massheight}, since the
numerator contains a term in $T$ and the denominator
does not. At every such position we may keep $y_i$
fixed. The rest of this subsection establishes a
relation when the two supports are disjoint.

We use Schmidt's Subspace Theorem \cite{SchmidtST}
in the following form. For $d$ independent linear forms
in $d$ variables with real algebraic coefficients,
integer points of unbounded height $H$ where the
product of the absolute values of the forms is
$O(H^{-\delta})$, $\delta>0$, lie in finitely
many proper rational subspaces. A fixed common
denominator makes no difference.

\paragraph{Coordinates at the limit.}
In the disjoint case some nonunit has $A_{*i}\ne0$,
since $\|A_*\|^2=1/s>1$. Its coordinate $V_i$
is zero at the limit and strictly positive along
the sequence. Thus the limit point of the rational
circle has degree at most two, by intersection
with a rational line. We can take a rational
parameter $z$ on the circle regular and unramified
there, with finite limiting value $z_*$. For example
use projection from another rational point.
In particular $A_i,V_i/\lambda$ are rational
functions over $\Q$ of $z$. Put $h=z-z_*$ and
$\epsilon=|h|$, comparable to $|\theta|$.

No nonunit has both entries zero at the limit.
Indeed, in that case $X_i,Y_i$ are not both zero,
and $A_i,V_i$ have orders one and one, or one
and two in either order. Both nonzero entries
are bounded below in absolute value by a fixed
multiple of $1/M$. Hence the last term of $N_i$
in \eqref{eq:masscoords} dominates the first two.
It follows that $y_i=O(\epsilon)$, impossible.
A coordinate with $V_i$ constant has $V_i>0$
and $A_i=0$ identically, and can be omitted.
For every remaining nonunit exactly one of $A_i,V_i$
vanishes at the limit. Call the position simple or
double according to whether the order of this zero
is one or two. At order $e$ one has
\begin{equation}\label{eq:masslaurent}
 M\epsilon^e\gg1,\qquad
 y_i=f_i(z)+O(M^{-2}\epsilon^{-e}),\quad
 f_i(z)=\frac{s^2(A_i^2+V_i^2)^2}
                      {B^{3/2} w^3 A_i V_i}.
\end{equation}
This follows from \eqref{eq:massheight} using
$\sqrt B wM=T+T^{-1}$ and
$1/(M^3\epsilon^e)=O(M^{-2})$.
Here $\sqrt c f_i$ is a rational function over
$\Q$ with a pole of order $e$.

Let $I$ consist of the nonunits with $V_{*i}=0$
and let $J_1$ be the other nonunits.
A simple position of $I$ has $Y_i\ne0$,
and one of $J_1$ has $X_i\ne0$. Both occur,
since
\[
        \sum_I J_iY_i=\sum_{J_1}Y_i^2,\qquad
        \sum_{J_1} F_i X_i=\sum_I X_i^2
\]
by $J\perp Y$, $F\perp X$.

\paragraph{Independence.}
Write $Z_i=A_i+\mathrm i V_i$, with
$\mathrm i^2=-1$. By \eqref{eq:massangle} this
has the form $a_i+b_i\exp(\mathrm i\theta)$.
For two varying positions such that $Z_i/Z_j$
is nonconstant, $y_i,y_j$ are algebraically
independent as functions of the circle and $T$.
Indeed at $T=\mathrm i$ we have $M=0$ and
$N_i=(A_i-\mathrm i V_i)^2$. Thus both functions
vanish to order three along this divisor and their
leading ratio is $Z_i^2/Z_j^2$. The lowest homogeneous
part of a polynomial relation cannot vanish there.
A simple position and a double one always give such
a pair. Otherwise their constant ratio would be real
or purely imaginary by evaluation at the limit, and
the two orders would agree.

If there is no double position, there are two
simple ones with nonconstant ratio. Otherwise,
after normalizing on $I$, on the simple positions
we would have
\[
 \begin{array}{c|rrrr}
      &X_i&Y_i&J_i&F_i\\ \hline
 I &\kappa Y_i&Y_i&\eta Y_i&-\kappa Y_i\\
 J_1&X_i&-\kappa X_i&\kappa X_i&\eta X_i
 \end{array}
\]
with fixed $\kappa,\eta$. This follows by comparing
the constant and linear coefficients of $Z_i$,
using real ratios within either set and purely
imaginary ones across them. The first orthogonality
sum gives $\eta\ge0$. Now $J\perp X$ gives
$\kappa=0$, and then $\eta=0$. This contradicts
$\|J\|^2=1/x>1$ since even the omitted constant
coordinates have $J_i=0$. For the strict inequality,
the difference projection gives $s^2+w^2\le1/c$
in the limit, as in Section~\ref{sec:golden}.

\paragraph{Two simple positions.}
In the absence of double positions choose a simple
pair $i,j$ with nonconstant ratio.
First suppose $\epsilon\le M^{-3/4}$. We use
a complementary Pell coordinate
\[
                 R=(P_m-P_m')/\sqrt c
                    =\sqrt{B/c}(T-T^{-1}),
\]
an integer. A fixed algebraic linear combination of
$M,R$ is $T^{-1}$. Take these two numbers $M,R$
together with the two rational coordinates of
$M(V-F)/\lambda$ in a fixed rational basis of
$\mathcal P$. They have bounded denominators.
Four independent algebraic linear forms on this
vector are
\[
                M,\quad T^{-1},\quad M\sin\theta,
                     \quad M(1-\cos\theta).
\]
Their product is $O(M^2\epsilon^3)=O(M^{-1/4})$.
The Subspace Theorem gives a relation, since
$T,T^{-1}$ are independent as functions and the
circle spans its affine plane.

Suppose instead $\epsilon\ge M^{-3/4}$. The ratio
of the two leading Laurent coefficients of
$f_i,f_j$ belongs to $\Q(z_*)$. If it is rational
a rational linear combination of $y_i,y_j$ is
bounded, giving a relation. Otherwise take a
nonzero homogeneous quadratic $Q$ over $\Q$ killing
this leading direction. On the rational vector
\[
               (1,y_i,y_j,Q(y_i,y_j))
\]
of height $\asymp\epsilon^{-1}$ use the first two
coordinates and the remainders after subtracting
algebraic linear combinations of these from each
of the last two. Indeed we can cancel the simple
pole and constant term in the corresponding Laurent
expansions, since $Q(f_i,f_j)$ has at most a
simple pole. The two remainders are
\[
      O(\epsilon+M^{-2}\epsilon^{-1}),\qquad
      O(\epsilon+M^{-2}\epsilon^{-2}).
\]
These are $O(\epsilon)$ and $O(\epsilon^{2/3})$,
respectively. The product of all four forms is
$O(\epsilon^{2/3})$. Again the Subspace Theorem
gives a relation, by algebraic independence above.

\paragraph{One simple and one double position.}
Write $a,b$ for the corresponding $y$'s, in this
order. The limiting point is rational by tangency.
If $M\ge\epsilon^{-3}$, consider the seven monomials
\[
               a^2,\ ab,\ b^2,\ a^4,\ a^3b,\ a^2b^2,\ a^6 .
\]
Replacing $a,b$ by the corresponding $f$'s gives
Laurent expansions over $\Q$ with poles of order
at most six. The error is bounded by
$O(M^{-2}\epsilon^{-6})=O(1)$.
A rational combination killing the six negative
powers therefore gives a relation.

In the remaining range $\epsilon^{-2}\ll M\le
\epsilon^{-3}$ we give the details of a second
application of the Subspace Theorem. Since the
limiting radius vector is rational on our rational
circle, there are rational affine coordinates
$p_1,p_2$ on its plane with orders one and two
at the limit, respectively. Take a transverse
linear equation and the tangent there. Put
$P_1=M p_1,P_2=M p_2$. The eight entries
\[
     M,\ R,\ P_1,\ P_2,\ P_1 a,\ P_2 a,\ P_2 b,\ P_2 a^2
\]
have bounded denominators and height $\asymp M$.
Take $T^{-1}$ as the first form, leaving seven
entries after elimination of $R$. By
\eqref{eq:masslaurent} each of these seven is $M$
times a function regular at the limit, up to an
error $O(1/M)$. Successively cancelling the Taylor
coefficients gives seven independent forms of
orders at most
\[
       O(M\epsilon^j+M^{-1}),\qquad 0\le j\le6 .
\]
Indeed the kernel of the first $j$ coefficients
has dimension at least $7-j$, and the kernels
are nested. Thus the product is bounded by a
constant times
\[
      M^{-1}\prod_{j=0}^6 (M\epsilon^j+M^{-1})
                           \ll\epsilon^3 .
\]
For the last inequality use convexity of the
logarithm of this expression as a function of
$\log M$. The bounds at $M\asymp\epsilon^{-2}$
and $M=\epsilon^{-3}$ are $O(\epsilon^6)$
and $O(\epsilon^3)$.

The resulting linear dependence is a genuine
relation on the product. Indeed as functions
of $T$ over the circle, $a,b$ have different
pole sets, given by
\[
       T^3-T^{-3}=-(A_i^2-V_i^2)/(A_i V_i)
\]
at the respective positions. The right sides
have poles of different orders at the limit,
so are distinct and nonconstant. First compare
the double pole of $a^2$, then the pole of $b$,
then that of $a$, using independence of $p_1,p_2$.
The other four functions are linearly independent
as before. This completes the construction of a
curve in every case.

\subsection{Reciprocity on the curve}

Pass to an irreducible curve over $\overline{\Q}$
containing infinitely many of our points, with
$T$ nonconstant. We take an affine model by adjoining
the functions
\[
       T,\quad T^{-1},\quad M A_i,\quad M V_i,\quad
       d_i,\quad D/d_i\quad(0\le i<\operatorname{rank}).
\]
These suffice to recover the circle coordinates
rationally. Our points have coordinates in a fixed
number field with fixed denominators, since $T$
is a unit in $K(\sqrt u)$ and $d_i\mid D$.
By Siegel's theorem on integral points, in the
form recalled in \cite{SiegelZ}, the smooth
projective model has genus zero and at most two
points at infinity. One can equally apply it
after normalization, since the added integral
coordinates satisfy monic equations over the
given ring after enlarging the fixed set of primes.

There is exactly one zero and one pole of $T$,
both real by uniqueness, since the curve contains
infinitely many real points and is defined over
the real algebraic numbers. Thus we can use a
real parameter $t$ with these two points at
zero and infinity and
\[
                           T=t^\ell,\qquad \ell\ge1 .
\]
Here a positive scalar is absorbed into $t$,
choosing the sign so $t\to+\infty$ along our
points. All functions in the displayed affine
model are Laurent polynomials, with real
algebraic coefficients. Consequently $A_i,V_i$
have at most simple poles at $t^{2\ell}=-1$
and no other finite nonzero poles. They are
bounded at both ends by the circle equations
on the real line. Also $d_i$ is a real polynomial
of degree at most $3\ell$. Since
\[
                   D=(1+T^6)/s ,
\]
every nonzero root of $d_i$ lies on the unit circle.
In particular when its constant coefficient is
nonzero it is positive there at $t=0$, since
$d_i>0$ for large positive $t$ and there are no
positive real roots. Conjugating the nonreal roots
then gives
\begin{equation}\label{eq:massrecip}
               d_i(t)=t^{\deg d_i}d_i(1/t).
\end{equation}

Vanishing of $A_i$ at one end is equivalent to
vanishing at the other, and similarly for $V_i$.
To see this, extend the nonidentity automorphism
of $K$ to $\overline{\Q}$. It takes $T$ along the
sequence to $\pm T^{-1}$, hence takes $t$ to points
tending to zero. The values of $A_i,V_i/\lambda$
are rational. Evaluating the conjugated rational
functions at the conjugated points shows that
their limits at zero are the original limits at
infinity. Applying the inverse automorphism to
these algebraic limits gives the assertion.

Choose $X,Y$ as in \eqref{eq:massangle} at infinity
and write $\zeta=\exp(\mathrm i\theta)$ for the
rational function given by the two circle coordinates.
Thus $\zeta(\infty)=1$ and
\begin{equation}\label{eq:masszeta}
 Z_i=A_i+\mathrm i V_i=a_i+b_i\zeta,\quad
 a_i=J_i+\mathrm i F_i,\quad b_i=Y_i+\mathrm i X_i,
 \qquad
 2d_i=(1-\mathrm i T^3)Z_i+
       (1+\mathrm i T^3)(\overline a_i+\overline b_i/\zeta).
\end{equation}
The function $\zeta$ has modulus one for real $t$,
and has at most simple poles at $T=\pm\mathrm i$.
By regularity of $d_i$ for some $b_i\ne0$ a pole
requires $T=\mathrm i$. Its zeros are the conjugate
poles. In particular $\deg\zeta\le\ell$.

\paragraph{Overlapping supports.}
At each overlapping position we kept $y_i$ fixed.
Here $b_i\ne0$ since otherwise
\eqref{eq:massheight} is nonconstant in $T$ alone.
In particular $\zeta$ cannot be constant.
We have $\deg d_i=3\ell$ and $A_i(0)\ne0$. By
\eqref{eq:massrecip},
\[
      V_i(t)-A_i(1/t)=
                   t^{-3\ell}\big(V_i(1/t)-A_i(t)\big).
\]
The left side has denominator dividing $1+t^{2\ell}$
and is $O(t^{-3\ell})$ at infinity, so is zero.
Thus $Z_i(1/t)=\mathrm i(A_i(t)-\mathrm i V_i(t))$.

If $\zeta$ is regular at any root of $T=\mathrm i$,
it is also nonzero there. Equation \eqref{eq:massheight}
with $M=0$ gives $A_i-\mathrm i V_i=0$ there
for every overlapping $i$. Hence the ratios $Z_i/Z_j$
for these positions are constant by
\eqref{eq:masszeta}, and are real by the inversion
identity just proved. But the products $A_{*i}V_{*i}$
then all have the same sign where nonzero, contrary
to orthogonality.

It follows that all $\ell$ roots are poles, so
\[
                      \zeta=(T+\mathrm i)/(T-\mathrm i).
\]
Now $d_i$ is a polynomial in $T$ of degree three
with nonzero constant term. Its nonzero roots must
annul $1+T^6$, impossible for a real cubic.

\paragraph{Disjoint supports.}
Take a simple position of $I$ as above.
The circle parameter varies since $V_i$ tends
to zero through positive values. The order $h$
of $\zeta-1$ at infinity satisfies $1\le h\le\ell$,
and $V_i$ has the same order there. Thus
$\deg d_i=3\ell-h$ and $A_i(0)\ne0$. Reciprocity
gives
\[
       t^h V_i(t)-A_i(1/t)
                  =t^{-3\ell}\big(V_i(1/t)-t^h A_i(t)\big).
\]
If $h<\ell$ the left side vanishes identically,
by the same denominator argument. Evaluation at
zero gives $A_i(\infty)=0$, a contradiction.
Thus $h=\ell$, all $\ell$ poles occur and again
$\zeta=(T+\mathrm i)/(T-\mathrm i)$.

In particular $\zeta(0)=-1$. At every position
of $I$, vanishing of $V_i$ at both ends forces
$F_i=X_i=0$, and at every position of $J_1$,
vanishing of $A_i$ forces $J_i=Y_i=0$.
For $i\in I$ substitution now gives
\[
         d_i=J_i+Y_i(2T^2-1),\qquad Y_i>0 .
\]
The constant coefficient is positive and all
roots have modulus one, so $J_i=3Y_i$.
This contradicts $J\perp Y$. Theorem~\ref{thm:fixedmasses}
follows.
\hfill$\square$

\begin{corollary}\label{cor:fixedmassrank}
In an infinite sequence of distinct simple commutative
rank-eight rings with a positive conjugate, quadratic
dimension field and a second unbounded moving pair,
the reduced denominators of both $s$ and $w$ tend
to infinity.
\end{corollary}
\begin{proof}
The other four positions can be fixed on a subsequence
by Theorem~\ref{thm:pufour}. The field can also be
fixed, and $s+w$ is constant. Apply
Theorem~\ref{thm:fixedmasses}.
\end{proof}
\section{Four moving pairs in the signed order}
\label{sec:signedfour}

\begin{theorem}\label{thm:signedfour}
Apart from finitely many rank-eight Grothendieck
rings with $\Q(D)=\Q(\sqrt2)$ or $\Q(\sqrt3)$,
the signed order has at least two rational
formal codegrees, counted with multiplicity.
\end{theorem}

By Theorems~\ref{thm:fourfinite} and
\ref{thm:sphericalfinite}, it suffices to work
without a spherical structure. We assume all
signed pairs move, so the signed order is
commutative. We write $K=\Q(\sqrt r)$ with
$r=2,3$ and $c=4r$, and use the sequence conventions
of Section~\ref{sec:highpu}. All inequalities
between limiting masses in this section are for a
sequence with $D\to\infty$. Let $s,t>0$ be the
limiting reciprocal sums at $D,E$ respectively.
Then $t/s=1/\alpha'$ and
\[
              t<g s,\qquad g=.293,\ .268
                         \quad(r=2,3).
\]
By the same section at least two signed pairs are
unbounded, including $E,E'$. We can take the ordinary
order to have at least two static positions by
Theorem~\ref{thm:fourfinite}. All ordinary static
codegrees are even by dyadic transfer. In particular
they are at least four.

\subsection{The two tests at a fixed pair}

Let $O$ denote the limiting ordinary difference
energy as in Section~\ref{sec:highpu}, so $O\ge s^2$.
Write $Z$ for the signed second indicator and
$y_L=\chi_L(Z)/L$ at a signed codegree $L$.
On a pair $F,F'$ write $w_F,Q_F,\delta_F,\epsilon_F$
for the sum and the smaller-member entry minus the
larger-member entry for the two functions $1/L,y_L$,
respectively. Thus $\epsilon_F=y_{F'}-y_F$.
We use
\begin{equation}\label{eq:sfourtests}
 \sum Q_F=1,\quad \sum Q_F^2\le1,\quad
 \sum_L L y_L^2\le8,\quad
 2O+\sum_F(\delta_F\pm\epsilon_F)^2\le 1/r .
\end{equation}
These are the unit, sum projection, Parseval and
two difference bounds of Section~\ref{sec:fourfold},
using also the negative sign by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. On an unbounded pair
$\delta_F=w_F,\epsilon_F=Q_F$ in the limit,
even at zero limiting mass. For a fixed pair
$|Q_F|<1$, since equality would send the normalized
vacuum sum under $V$ onto a signed sum of two
fixed-codegree labels. Applying $S$ would give
bounded denominators of both $s,t$, as at the end
of Lemma~\ref{lem:fourlarge}.

When $F=kP_i=x+b\sqrt r$ is unrepeated, write its
row as $p+\sqrt r\,v$ and $\chi_F(Z)=a+d\sqrt r$.
Orthogonality to the conjugate and the signed
indicator convention give
\begin{equation}\label{eq:sfourparity}
 \|p\|^2=x/2\equiv a\pmod2,\qquad
 \|v\|^2=x/(2r)\equiv d\pmod2.
\end{equation}
Here $p,v$ are integral, with equal entries at dual
positions. In particular we can use the parity of
each coefficient, even when reduction modulo the
maximal ideal at two sees only their sum or just
one coefficient. We also require $4r\mid N(F)$,
valid even for a repeated pair by the discriminant
in a tower and Proposition~\ref{li:conductor}. At $r=2$,
$v_2(N(F))=3$ for an unrepeated $F$ makes its
quadratic factor an entire block at two by the
conductor formula. Then $Q_F=w_F$ by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.

\subsection{Three unbounded pairs}

Four unbounded pairs would give $1/r\ge 2O+1$
by the plus inequality. Suppose three are unbounded
and denote the remaining pair by $I,I'$, of index $i$.
Abbreviate $w=w_I$, $q=Q_I$. By summing the four
coordinates in the plus inequality,
\[
       2-2/I-2y_I\le 2/\sqrt r.
\]
Thus $I<110$ by $|y_I|\le\sqrt{8/I}$.
Since $I=(1+u^i)/w$, we need only $1\le i\le3$,
$k\le110$. Use \eqref{eq:sfourparity} and
\[
 \begin{split}
 q^2+(1-q)^2/3&\le1,\qquad
 \Tr(I y_I^2)+(1-q)^2/(1-w)\le8,\\
 2O+(\delta_I\pm\epsilon_I)^2+
            (1-w\pm(1-q))^2/3&\le1/r .
 \end{split}
\]
The bounds leave just the following two possibilities,
both at $r=2$, by the function \rankfile{checks/signedfour.py\#L55}{\texttt{three}}
of \rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}}.
\[
\begin{array}{c|r|rr|cc|cc}
 i&k&a&d&w&q&\Tr(Iy_I^2)&\text{upper bound for }O\\\hline
 1&12&8&4&1/6&2/3&16/3&7/432\\
 1&16&10&4&1/8&3/4&13/2&1/256
\end{array}
\]

Put $l=t+Q_E$. Its deviation from the mean of
the three unbounded coordinates satisfies
\[
       \tfrac32\big(l-(2-w-q)/3\big)^2\le
                      2(O_{\rm max}-O).
\]
On the second line $t<.293/16$, so
$l\le t+\sqrt{3t/2}<.19$, impossible.
On the first line $l> .24$.

\paragraph{Blocks of size two.}
Each dyadic residue block has the same size and
the same reciprocal mass in the two orders, and
on the signed side its indicator sum is that mass
by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.
Indeed each block on the signed side is a union
of pairs, since inertia exchanges the members of
each codegree orbit, pairing the positions also
in a repeated orbit. The mass is rational.
An individual pair filling a block therefore has
$Q_F=w_F$ exactly.

We claim that a block of size two has limiting
mass $b<1/4$. Otherwise this pair is unbounded
and distinct from the vacuum pair since $t<.04$.
Its plus coordinate is $2b$. Using the first
line of the table gives
\[
     2O+4b^2+l^2+(7/6-2b-l)^2+1/72\le1/2 .
\]
For $l>.24$, the minimum over $b\ge1/4$ occurs
at $1/4$. Thus
\[
   2O+\tfrac32(l-1/3)^2\le1/72,\qquad
   t<.025,\qquad l\le t+\sqrt{29t/12}
\]
by Parseval, reserving $b$ for the indicated pair.
This is impossible. On the intervals with endpoints
$0,.015,.020,.025$ bound $l$ above at the right
endpoint and $O$ below by $(t/.293)^2$ at the left.

\paragraph{Ordinary rows.}
As in Section~\ref{sec:fourblocks}, rational fours
have distinct dyadic residues and there are no
nonrational fours. Thus there are at most two,
since their blocks each use at least four positions.
In particular four fixed static positions
have mass at most $1/2+2/6$.

There cannot be three ordinary moving pairs.
Their limiting mass would be at least $1/2$,
whereas it is at most $\sqrt{5O}$ by
$1/\rho_1=2$. With two moving pairs and one
bounded, there is an unbounded static position,
so their mass is at least $1/4$ but at most
$\sqrt{3O}$. With both unbounded it is at most
$\sqrt{2O}<.181$. This requires all four static
positions to be fixed, of codegrees $4,4,6,6$.
With only one moving pair the fixed static positions
have mass at least $1-\sqrt O>.872$. There are
at most five of them, so the possibilities are
\[
          (4,6,6,6,6),\quad (4,6,6,6,8),
                         \quad (4,4,8,8,8)
\]
or a list with two fours and at least one six.

In these lists each six occupies a dyadic block
of size two. Indeed the field argument at the end
of Section~\ref{sec:highpu} gives only rational
sixes or pairs over $\Q(\sqrt{-3})$. After
unramified extension at two each axis has valuation
one. By the conductor lemma there is just one
totally ramified partner factor. Its degree is odd
by evenness of the block, hence one. Indeed every character field on these lists
is at most quadratic. With only one moving pair
there must be five fixed static positions, so the
unbounded position is rational. Besides one four
and three sixes, or two fours and one six, at
most two more fixed static positions need to be
considered. The sixes have already been treated.
With two moving pairs both are unrepeated.

Thus with two fours no six can occur. With one
four and at least three sixes, two sixes must be
in the same block, impossible by the bound on $b$.
Finally for $(4,4,8,8,8)$ both blocks have size
four. The one without $D,D'$ contains a four,
and either three eights or two eights and the
unbounded static codegree. The first possibility
gives mass $5/8$, which is not dyadically integral.
In the second both blocks have limiting mass $1/2$.
The block without $I$ then gives two unbounded plus
coordinates of sum one. This already costs $1/2$
in \eqref{eq:sfourtests}, a contradiction.

\subsection{Two unbounded pairs}

Write $y=t+w_J$ for the limiting mass of the two
unbounded signed pairs and $I,L$ for the two fixed
ones, with indices $i\le j$. The argument of
Lemma~\ref{lem:fourmate} through the equal-norm
calculation applies verbatim. Thus $y$ is rational,
$0<y<2gs$, the limit $s$ is irrational, and
$j\ge2$ by the positive cost at index one.
There is another unbounded ordinary moving pair.
For future use,
\begin{equation}\label{eq:sfourO}
                         O\ge1/288 .
\end{equation}
With exactly two moving pairs their total limiting
mass is at least $1/12$, since the four remaining
codegrees are even and cannot all be four.
With three moving pairs use $1/2$ for this mass
and $1/\rho_1\le3$ for the remaining pair.

At $r=3$ we have $2O+y^2/2>7y^2$. If $i\ge2$
this gives $1/3>1/(1/7+8/3)$, impossible.
For $i=1$ the scale $k$ is even. At $k\ge4$
the cost is at least
\[
             w^2/3+(1-w)^2/(1/7+4/3)>1/3
             \qquad(w=1/k\le1/4).
\]
At $k=2$ we have $\|p\|^2=3,\|v\|^2=1$ in
\eqref{eq:sfourparity}. Thus $a,d$ are odd,
$d=\pm1$ and $q=(a-d)/2=0$ since $|q|<1$.
This gives $|\epsilon_I|=1/\sqrt3$ already,
which violates \eqref{eq:sfourtests}.

Suppose $r=2$. We must have $i\le2$ by
\[
      2-2/I-2/L-2y_I-2y_L\le\sqrt2 .
\]
Indeed if $i,j\ge3$ then
$1/I+1/L\le1/(1+u^3)$ and
$|y_I+y_L|\le\sqrt{8/(1+u^3)}$.
At indices $1,2,3$ the masses are respectively
$2/k,6/k,10/k$. By $8\mid N(F)$ and the
difference bound their upper bounds are
$1/2,1/2,5/8$, with scales even and divisible
by four at index two. If $j\le3$, use also
$y<.293$. Thus $w_I>.082$ and $w_L>.207$,
so $k_I\le76$ and $k_L\le50$ suffice.
A repetition would require $i=j=2$, with masses
$3/8$ each since their sum is less than one.
But then $2(y/.586)^2+\delta_I^2+\delta_L^2>1/2$.
For distinct pairs impose \eqref{eq:sfourparity}
and \eqref{eq:sfourtests}, using
\[
 \begin{gathered}
      q_0=1-Q_I-Q_L,\qquad O\ge(y/.586)^2,\\
      q_0^2/2,\qquad q_0^2/y,\qquad
                 (y\pm q_0)^2/2
 \end{gathered}
\]
as the costs of the two unbounded pairs in the
last three tests. The function \rankfile{checks/signedfour.py\#L67}{\texttt{two}}
in \rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}} gives the empty list.

Finally let $j\ge4$, so $\rho_j>.996$ and
$2O+y^2/2>6.32 y^2$. Consequently
\[
      \rho_i w^2+.86(1-w)^2<1/2,\qquad w=w_I,
\]
by minimization over $y$. This requires
$w>1/4$ at index one and $w>.3$ at index two.
Use the same single fixed pair calculation as
for three unbounded pairs with the modification
\[
   2O+(\delta_I\pm\epsilon_I)^2+
       \tfrac13\big(|1-w\pm(1-q)|-.17\big)_+^2
           \le1/2 .
\]
Indeed $L>1154$ gives $2/L+2\sqrt{8/L}<.17$.
Together with \eqref{eq:sfourO} the function
\rankfile{checks/signedfour.py\#L87}{\texttt{far}} leaves just $i=2$, $k=16$,
$(a,d)=(12,8)$. Here $w=3/8$, $q=1/2$,
$\epsilon_I=0$, $\delta_I^2=1/8$.
But $1/L<(5/8)/1154$ and $\Tr(Iy_I^2)=6$,
so $.17$ can be replaced by $.068$ using Parseval.
This is impossible since
\[
             1/144+1/8+(9/8-.068)^2/3>1/2 .
\]
This proves Theorem~\ref{thm:signedfour}.
\hfill$\square$%

\section{The signed order at discriminant five}
\label{sec:signedfive}

\begin{theorem}\label{thm:signedfive}
Apart from finitely many rank-eight Grothendieck
rings with $\Q(D)=\Q(\sqrt5)$, the signed order
has a rational formal codegree.
\end{theorem}

As in Section~\ref{sec:signedfour} assume that
all four signed pairs move and that there is no
spherical realization. At least two signed pairs
are unbounded. We can take the ordinary order
to have at most three moving pairs, with all
its static codegrees even and at least four.
Use $s,t,O$ as before, with $t<.382s$ and
$O\le 1/5$. The tests in this field are
\begin{align}
 \sum_F Q_F=1,\quad \sum_F Q_F^2\le1,\quad
 \sum_L L y_L^2\le8,\quad
 \sum_F\delta_F^2&\le1/5,\label{eq:sfivetest}\\
 2h^2 O+\sum_F(h\delta_F+\epsilon_F)^2
             &\le (h+1)^2/5\quad(h=0,1,2)
                      \label{eq:sfiveplus}
\end{align}
by Theorem~\ref{li:fourier}. For fixed pairs
we again have $|Q_F|<1$. The scale conventions and
the parity test of \eqref{eq:goldgram} apply to
the signed order with $Z$ for $\nu$.
In particular at a signed pair $(1,2)$ we have
$Q_F=\epsilon_F=0$ by the argument in
Lemma~\ref{lem:fourlarge}. At odd scale
$Q_F=w_F$ and $\epsilon_F=-\delta_F$ by
dyadic isolation. For unbounded pairs we use
$\delta_F=w_F$, $\epsilon_F=Q_F$ in the limit.

Recall that an index is active when not divisible
by three. The number of active pairs and their
total mass agree between orders. On the signed
order alone
\begin{equation}\label{eq:sfiveactive}
 \sum_{\rm active} Q_F=\sum_{\rm active}w_F,\qquad
 \sum_{\rm active}\xi_i(\delta_F+\epsilon_F)=0,
\end{equation}
where $\xi_i=1,-1$ on indices $1,2$ modulo three.
These are the dyadic moments of
Theorem~\ref{li:transfer} and Corollary~\ref{li:even} at the two nontrivial
residues of $W$, as in Section~\ref{sec:fourfold}.
They count each row, so require no separation of
repeated pairs.

\subsection{Three unbounded pairs}

Four unbounded pairs cost at least $1/4$ in
\eqref{eq:sfivetest}. With three unbounded pairs
the fixed pair $I$ must have index one since
$1/(3+9/5)>1/5$. Writing $w=w_I$ gives
\[
             w^2/5+(1-w)^2/3\le 1/5 .
\]
Equality at $w=1/4$ would require $t=1/4$.
Thus $I=(1,2)$ or $(1,3)$.

\paragraph{Scale two.}
At $I$ the plus coordinate $2\delta_I+\epsilon_I$
is $1/\sqrt5$. The remaining three coordinates
have sum two, so $8O+1/5+4/3\le9/5$, giving
$O\le1/30$. By \eqref{eq:sfiveactive} there is
another active pair. If just one, of mass $v$,
its indicator sum is $1/2+v$, whence
$1/2+2v=1/(2\sqrt5)$ by the second identity,
impossible. Thus there are three active pairs.
If the spherical pair is inactive, the active
mass is $1-t> .9$. Otherwise there is no ordinary
four by the principal dyadic block of
Corollary~\ref{li:support} in the sphericalization.
Indeed the central label giving $W$ has value
one at a four and value $u^e$ at the vacuum,
different in residue. Both ordinary statics
are then at least six. Thus the active mass is
at least $2/3$ in either case. The ordinary energy
is at least $(2/3)^2/(1+5+5)>1/30$.

\paragraph{Scale three.}
There is a matching ordinary pair $(1,3)$.
Its cost is $1/45$ in $O$ and that of its mate
is $1/45$ in the last plus inequality. The other
three signed coordinates again sum to two.
Thus $O\le1/18$. If just one more pair is active
on the signed side, its limiting $w_F=Q_F$ is
zero by \eqref{eq:sfiveactive}. The remaining two
coordinates then cost at least two, impossible.

Suppose there are three active pairs. In the
ordinary order these are $D$, the fixed short
pair and a third pair of limiting mass $v$.
Put $z=s+v$. In \eqref{eq:sfiveplus} at $h=2$
the two active positions besides $I$ contribute
a sum $3z$, and the remaining one $2-3z$. Hence
\[
          8O+1/45+9z^2/2+(2-3z)^2\le9/5 .
\]
If the third ordinary pair has index at least
two we have $O\ge1/45+z^2/(1+9/5)$.
Otherwise $v\le1/4$ by the ordinary exclusions
in Section~\ref{sec:golden} and
Proposition~\ref{prop:shortthreeup}, and
$O\ge1/45+s^2+v^2/5$. Both substitutions give
a contradiction on minimizing the quadratic.
In the latter case the constrained minimum
is at $v=1/4$, $s=21/172$.

Finally if only the short pair is active, both
$n,e$ are divisible by three. The gap bound gives
$t\le.106s$, using $1/(\sqrt5\phi^3)$ for an odd
gap and $1/u^3$ for an even gap. Write $l=2t+Q_E$.
The short pair spends $2/3$ in Parseval. For the
remaining pairs the sums of masses and of indicator
ratios are both $2/3$, so
\[
           (Q_E-t)^2\le(20/3)t,\qquad
           l\le .318s+\sqrt{.707s}
                  \le .135+(.318+.707/.54)s .
\]
Here we used the weighted squared deviations from
the masses. But the plus inequality requires
\[
       1/5+8s^2+4/3+\tfrac32(l-2/3)^2\le9/5 ,
\]
inconsistent with the last affine upper bound by
completing the square.

\subsection{Two unbounded pairs}

As in the preceding section put $y=t+w_J$ for
their limiting mass. We have $y<.764s<.342$,
and at least two ordinary moving pairs are unbounded
since $s$ is irrational. Let $I,L$ be the two
fixed signed pairs, with indices $i\le j$,
masses $w,z$. Again $j\ge2$.

\paragraph{The smaller index.}
If $i\ge2$ and $j\ge4$ then
$1/5\ge1/(2+9/5+49/45)$, impossible.
For $i=j=3$ the analogous denominator is $2+5/2$.
For $i=2$ the mass is at most $.3$ by the
different and the energy bound, so $j=2$ would
give $w+z\le.6$. Thus $j=3$, $z>.358$.
It must be $.4$ since $z=2/k_L$ and $1/2$ consumes
the entire energy. This forces $w=.3$ and $y=.3$,
again of excessive cost. These estimates include
the case of a repeated fixed pair.

We now have $i=1$. At $j=2,3$ the above bounds
give $z\le.4$. At $j\ge4$ we have
$z\le\sqrt{49/225}<.467$. Thus $I=(1,k)$ with
$2\le k\le5$. At least one of the two fixed
scales is even, since otherwise both pairs would
transfer to the ordinary order, which already has
two unbounded moving pairs.

We claim $O\ge1/28$. For three ordinary moving
pairs the mass is at least $1/2$, so use
$(1/2)^2/(2+5)$. With two, their total mass is
at least $w$ since $I$ is active. This suffices
for $k=2,3$. At $k=4,5$ use $y>.283$.

\paragraph{A finite calculation.}
We have $L<10^6$. Indeed, writing $q=Q_I$,
the plus bound gives
\begin{equation}\label{eq:sfivecut}
   3-2w-q\le 4/L+2\sqrt{(8-\Tr(I y_I^2))/L}
          +\sqrt{3\big(9/5-8O-(2\delta_I+\epsilon_I)^2\big)} .
\end{equation}
For $k=2$ use $q=0$, $O\ge1/28$ and
$(2\delta_I+\epsilon_I)^2=1/5$. For $k=3$
use $q=1/3$ and $O\ge(y/.764)^2$, with
$y\ge2/3-\sqrt{(1/5-1/45)/\rho_j}$.
If $L\ge10^6$, here $z>.324$ so $\rho_j>.999$.
At $k=4,5$ use $q\le1/2$ by parity or isolation
and $y>.283$. These bounds contradict
\eqref{eq:sfivecut}.

Hence $j\le14$ and $z>.158$ gives $k_L<7C_j$.
Use \eqref{eq:goldgram}, \eqref{eq:sfivetest}
and \eqref{eq:sfiveplus}, writing $U=1-q-Q_L$.
On the two variable pairs use the lower bounds
$U^2/2,U^2/y,y^2/2$ for the three squared sums
in \eqref{eq:sfivetest}, and $(hy+U)^2/2$ in
\eqref{eq:sfiveplus}. Use $O\ge\max(1/28,(y/.764)^2)$.
The eight possibilities in \rankfile{checks/signedfive.py}{\nolinkurl{checks/signedfive.py}}
all have $I=(1,2)$. Grouping equal values of $Q_L$
and taking the largest upper bound on $O$ gives
\[
\begin{array}{c|c|c}
 L&Q_L&O\text{ at most}\\\hline
 (2,10)&2/5,\ 4/5&61/400\\
 (3,6)&2/3&23/180\\
 (3,8)&1/2&9/80\\
 (4,20)&1/2,\ 2/5&149/1600\\
 (5,14)&3/7&53/980
\end{array}
\]

If $L$ is active the active mass is at least $.8$.
The ordinary order has at least two unbounded moving
pairs. With no bounded one we have $O\ge.8^2/3$.
If the other index is at least two use
$.8^2/(2+9/5)$. For a bounded pair of index one
the mass is at most $1/4$, since $(1,3)$ would
transfer and $(1,2)$ is excluded in the ordinary
order. This gives $O\ge1/80+.55^2/2$.
All these bounds exceed $61/400$.

If $L$ is inactive, both unbounded signed pairs
are active by the scale-two argument above with
\eqref{eq:sfiveactive}. Thus $Q_L=z$ by subtraction.
This is false on both lines of index three.
Theorem~\ref{thm:signedfive} follows.
\hfill$\square$%

\section{The possible signed pairs}
\label{sec:signedshape}

The two determinant congruences have a further
consequence. Even if one allows additional large
rational codegrees, the sum of the reciprocal masses
at the two large pairs has bounded denominator.
We need the following convention just for this section.
In addition to the irrational pairs, group together
two positions of the same rational codegree if
their values on the forgotten Perron label $X$
are conjugate and nonrational, and call this a
pair of index zero. The class $X^\sigma$ has
the conjugate evaluations, as in
Lemma~\ref{lem:fourmate}. Matrix summands, if
present, have rational evaluations by uniqueness.

\begin{lemma}\label{lem:signedshape}
Suppose we have an infinite sequence of distinct
simple commutative rank-eight rings of quadratic
dimension field realized without a spherical
structure. Pass to a subsequence with fixed
$\alpha=E/D$, fixed field, and each signed
codegree pair or remaining position either fixed
or unbounded. If there is only one unbounded
signed pair $J,J'$ besides $E,E'$, then
\begin{enumerate}
\item $N(J)=N(E)$ and $J$ has positive index,
\item $t+w_J$ is constant on a subsequence,
\item the other four positions are fixed, with one
moving pair of index at least two and two rational
codegrees.
\end{enumerate}
\end{lemma}
\begin{proof}
The hypothesis and the two-pair calculation in
Section~\ref{sec:highpu} give $k_J=k=k_E$,
$B_j=B_e$ eventually. Put
\[
  A=X-X^\sigma,\qquad d=(\alpha-\alpha')^2,\qquad
  h=(\beta-\beta')^2
\]
where $\beta$ is the evaluation at $J$.
Here $d$ is fixed and nonzero. Take a fixed
integer $L$ clearing the bounded codegrees.
The unit coefficient of
$L A(X-\alpha')(A^2-h)$ shows that
$k\mid Ld(d-h)$. That of $L A^2$ gives
\[
                     k\mid L(d C_e+h C_j).
\]
All unpaired rational rows disappear in both
calculations, no matter how large their codegrees.
Thus $Ld^2(t+w_J)$ is an integer. This gives
the second conclusion and fixes the sum of the
remaining rational reciprocals, with multiplicities.
They can all be fixed by the Egyptian fraction
bound.

If $j=0$, use instead $L A(X-\alpha')(W-1)$.
It gives $E\mid Ld(u^e-1)$. Here $B_e=1$, so
\[
       k\mid C (P_e-P_e')/\sqrt c
\]
with $C$ fixed by multiplying by the unit
$P_e'$ and clearing the different.
Consequently $(P_e-P_e')/(k\sqrt c)$ has a
rational limit after taking a subsequence.
But $(P_e+P_e')/k=t$ has a positive rational
limit by the second conclusion since $w_J=2/k$.
The ratio tends to $1/\sqrt c$, impossible.

Finally the limiting sum $t+w_J$ is less than
the limiting $s$, as in Section~\ref{sec:highpu}.
Since the pair of $E$ already contributes $s$
in the unit coefficient of $X$, we need a fixed
pair of index at least two by
\cite[(12.3)]{R7}. Theorems~\ref{thm:signedfour}
and~\ref{thm:signedfive} exclude four moving pairs.
This proves the lemma.
\end{proof}

\begin{corollary}\label{cor:signedcomm}
Apart from finitely many rank-eight Grothendieck
rings both orders are commutative and each has at
least two rational formal codegrees.
\end{corollary}
\begin{proof}
Use Theorems~\ref{thm:nonsimple}, \ref{thm:highfinite}
and~\ref{thm:highpu} to assume the simple
commutative problem over the three remaining
quadratic fields. In a spherical realization the
orders agree in spherical lifts. Without one,
the argument with $X-X^\sigma$ in
Section~\ref{sec:highpu} gives at least one
unbounded supplementary signed pair along any
putative infinite sequence of exceptions.
With just one, Lemma~\ref{lem:signedshape}
excludes a matrix summand. With two or more
there is no room for such a summand. Apply
Theorems~\ref{thm:fourfinite}, \ref{thm:signedfour}
and~\ref{thm:signedfive} and count the irrational
positions in conjugate pairs.
\end{proof}
\section{An even column in the sphericalization}
\label{sec:signedcolumn}

In a single order, the integrality of $2Ve_A$ at
a rational four-label comes from a square modulo
two, as in \cite[Lemma~16.7]{R7}. In the
sphericalization the codegree upstairs is eight.
We first establish when the stronger divisibility
still holds. This will allow a count of two more
labels outside induction.

\subsection{A square in the ordinary order}

Use $R,T$ for the two orders and $\mathcal S$
for the sphericalization. In modular expressions
$T$ denotes the twist. We assume both orders
commutative, so that the ring upstairs is
commutative as well. For a rational character
$\lambda$ of the signed order use the same
choice of duality-preserving simple lifts in both tables. Its
reduction is a character $\bar\lambda$ of their
common algebra modulo two. Let $B$ denote the
corresponding local block over $\Z_2$ and $m$
its rank in either order.

\begin{lemma}\label{lem:signedsquare}
Suppose the codegree of $\lambda$ is divisible
by four.
Write $r$ for the ordinary class with the
coefficients of the character row of $\lambda$.
If $r^2\notin4R$, then the ordinary block is
the full ring of integers of a totally ramified
extension of $\Q_2$ of degree $m$, where $m$ is
a power of two. In this case the signed block is
also generated by one element over $\Z_2$.
\end{lemma}
\begin{proof}
Work first modulo two. Denote the image of $r$
by $b$. The unit coefficient of $bx$ is
$\bar\lambda(x)$, since $\lambda$ is rational
and respects duality. Thus $b$ belongs to the
block in question and spans its socle for the
unimodular based pairing. Its square is zero.
In particular $r^2/2$ is integral, and its reduction
is supported on the same block. Its unit coefficient
vanishes in residue since $\tau_R(r^2)$ is
the codegree of $\lambda$.

Write $\mathfrak m$
for the maximal ideal of the reduced block
$B/2B$ over $\F_2$. If $r^2/2$ has nonzero
reduction, there is an $x\in\mathfrak m$ with
$\tau_R(r^2\widetilde x/2)$ odd by nondegeneracy
and the vanishing just proved. Here tildes denote
lifts in the ordinary block. Thus
\[
      \bar\lambda(r\widetilde x/2)=1 .
\]
Here $r\widetilde x/2$ is integral because $bx=0$.
If the annihilator of $x$ has
dimension greater than one, take $a$ there outside
the socle. Its principal ideal contains $b$,
since every nonzero ideal meets the socle.
Hence $b=da$ with $d\in\mathfrak m$. Substituting
$\widetilde d\,\widetilde a$ for $r$ in the last
display leaves it unchanged, since the error
after division is a multiple of $\widetilde x$.
But $\widetilde a\widetilde x/2$ is integral and
$\bar\lambda(d)=0$, a contradiction.

The nilpotent operator of multiplication by $x$
therefore has a single Jordan block. Consequently
$1,x,\ldots,x^{m-1}$ are a basis, with $b=x^{m-1}$.
They lift to a basis in either order. In the
ordinary block $\bar\lambda(\widetilde x^m/2)=1$,
so the monic equation for the generator is
Eisenstein. This gives the assertion about the
ring of integers. The character fields are abelian
by cyclotomicity, and dyadic inertia in an abelian
extension of $\Q$ has order a power of two.
\end{proof}

\begin{corollary}\label{cor:signedsquare}
Suppose in rank eight that the signed order has
two rational characters, of codegrees four and
$g$ with $v_2(g)\ne2$, and three quadratic
character pairs over $\Q(\sqrt2)$. For the
four-character one has $r^2\in4R$.
\end{corollary}
\begin{proof}
Otherwise the preceding lemma applies. In a
monogenic block take $z$ a generator and let $P$
be its monic polynomial. At a rational character
$\lambda$ in the block one has
\[
            v_2(P'(\lambda(z)))=v_2(f_\lambda).
\]
Indeed the ideal cut out on that axis by vanishing
on all other factors is generated by
$P'(\lambda(z))$, by polynomial division. Apply
the conductor formula of Proposition~\ref{li:conductor}.
Each other rational axis or ramified pair
contributes at least one to this valuation,
since all the roots reduce to the same scalar.
At the four-axis the valuation is two. The block
cannot be a singleton by reciprocal integrality.
As the size is a power of two it must contain
the $g$-axis too, all pairs being ramified.
If the size is two then $v_2(g)=2$ immediately.
If it is four, the difference on the rational
axes has valuation one and each difference from
the four-axis to the quadratic roots has valuation
$1/2$. The same holds from the $g$-axis, again
giving $v_2(g)=2$. A larger size is impossible.
\end{proof}

\subsection{Two labels outside induction}

Let $A$ be the central induction label of a rational
signed character $\lambda$ of codegree four, and
$P,P'$ the two signed vacuum labels in the quadratic
problem. Write $O,O'$ for the ordinary Perron pair
in this subsection, and $H_R,H_T$ for the two
difference energies. Use the signed indicator $Z$
as before. Set
\[
       U=8Se_A,\qquad Y=2Ve_A,\qquad a=U_A,
                \qquad V=ST^2S .
\]

\begin{lemma}\label{lem:signedextra}
Consider a sequence as in Lemma~\ref{lem:signedshape}
without a spherical structure, with $D\to\infty$
and $0<t_0=\lim t<1/10$. Suppose
\begin{enumerate}
\item $\lambda(Z)=2$, $a$ is even, and $r^2\in4R$,
\item besides $A$ and one other rational signed
label, the signed induction labels form three
pairs of conjugates, allowing two such pairs in
a single Galois orbit.
\end{enumerate}
Then in the limit
\[
       2H_R+H_T+(1/2-t_0)^2\le4/c,\qquad
       H_T+(1/2-t_0)^2\le(c,4)/c .
\]
\end{lemma}
\begin{proof}
We first verify that every entry of $Y$ is an
integer times an inverse square root of its twist.
Write $\varepsilon$ for the negative lift of the
unit and $J$ for its central lift. The permutation
by $J$ and the diagonal involution with eigenvalues
$S_{J,i}/S_{P,i}$ are interchanged by $S$, and both
commute with $V$. Thus $Y$ is supported on the
signed sector. For an insertion $B$ in this sector
the class $\nu_2^B$ has ordinary image zero.
Indeed its ordinary character values are zero
by the same commutation and the insertion formula
\cite[(2.5)]{R7}. The two lift coefficients are
opposite. After multiplication by $\sqrt{\theta_B}$
they are integral and congruent modulo two to
the multiplicities of $FB$ in the squares of the
respective lifts, in the sense of the pairing
$\dim\Hom(FB,X^2)$.

To get the extra factor of two, use
$\widetilde r=\sum_X\lambda(X)X$ in the ring of
$\mathcal S$, summing over the chosen lifts only.
Its square has ordinary image in $4R$ by hypothesis
and signed image in $4T$ by the character
idempotent formula. Thus its coefficients upstairs
are even, by taking half-sums and half-differences.
Reducing its square modulo two and pairing with
$FB$ gives
\[
          \sum_X\lambda(X)\sqrt{\theta_B}\,\nu_2^B(X)
                           \equiv0\pmod2 .
\]
The insertion formula for the upstairs codegree
eight uses both lifts, doubling this sum. Hence
$\sqrt{\theta_B}\,Y_B$ is integral as claimed.

The column $U$ is integral by the character formula.
By isolation at all odd primes it is supported on
twists of two-power order, and $Y$ has the same
restriction on its twist support.
Indeed all odd local factors fix $e_A$ and commute
with the dyadic action. On induction the entries
of $Y$ are constant on character orbits by symmetry
and the insertion formula. Their sum is two since
the full induction vector is fixed by $V$. At
$P,P'$ both entries are one. There are only two
squares left since $\|Y\|^2=4$. If there are
further entries on induction these must be opposite
signs at the two rational labels. Applying $S$
at $P$ gives $1/2=t\pm(1/4-1/g)$ for the other
rational codegree $g$, impossible since $g\ge4$
eventually. Indeed two would give $s=1/2$ by
\cite[Lemma~2.7]{R7}, contrary to
Proposition~\ref{prop:vanobstruction}, and three
is excluded by Theorem~\ref{thm:threeup} and
dyadic transfer.

Thus there are exactly two extra entries, at
labels $L,M$ off induction. Both have twist one.
Indeed
\[
                U^tY=16(S^*V)_{AA}=2a .
\]
The contribution of $P,P'$ is two. As $a$ is even,
some further term has nonzero rational trace.
A square root of a nontrivial two-power twist has
trace zero. This proves the assertion for one of
the two entries. The other follows by applying $S$
at $P$, since the entries of its vacuum row are
real and nonzero.

Write $Y_L=\epsilon_L,Y_M=\epsilon_M$, both signs,
and put $q_i=2S_{P,i}$ and $p_i=2S_{O,i}$.
These belong to $K$ by induction. At $P,O$ the
identity $SY=T^2U/4$ gives
\begin{equation}\label{eq:signedtrace}
 \epsilon_Lq_L+\epsilon_Mq_M=1/2-t,\qquad
 \epsilon_Lp_L+\epsilon_Mp_M=U_O/2-s .
\end{equation}
The two signed $q$-entries form a Galois-stable
multiset, as do the signed $p$-entries. Indeed
$SY$ is real since $Y$ is real and duality
invariant, using $S^2e_A=e_A$. Thus $SY$ is
rational by its formula with the integral column
$U$. Galois acts by signed permutations on the
columns of $S$, preserving $Y$, and preserves the
pair $P,P'$ with positive signs. This proves the
multiset assertions.

We claim that the smaller absolute value among
$q_L,q_M$ tends to zero. Otherwise on a subsequence
the algebraic integers $2/q_i$ are bounded with
all conjugates, as are $p_i/q_i$. The former have
squares equal to formal codegrees in the modular
category and the latter are character values at
$O$. Thus both lists are fixed on a subsequence,
and so are $s,t$ by \eqref{eq:signedtrace}, since
$U_O$ is a bounded integer. This contradicts the
irrationality of the limiting ratio. In particular
the two signed $q$-entries must be conjugate and
irrational eventually. Indeed a rational entry
has absolute value two divided by an integer,
whereas the larger absolute value tends to a
number strictly between $2/5$ and $1/2$.

Project $S(e_P-e_{P'})/\sqrt2$ onto the twist-one
space as in Theorem~\ref{li:fourier}. The induction
coordinates including the ordinary $J$-translates
contribute $H_R/2+H_T/4$. The two new labels
contribute
$(\epsilon_Lq_L-\epsilon_Mq_M)^2/4$ by conjugation.
The sum is at most $1/c$. For the second estimate
use the normalized difference of this source and
its $J$-translate. Project onto the $T^2$-fixed space by
Lemma~\ref{li:projection} with $\ell=2$, as in
\cite[Lemma~7.3]{R7}. On the
signed sector this multiplies the entries by
$\sqrt2$ and we also count their $J$-translates,
with opposite sign and twist $-1$. Thus the cost
from each signed pair is multiplied by four.
The projection bound is now $(c,4)/c$. Take limits.
\end{proof}

\subsection{Excluding two irrational pairs}

\begin{theorem}\label{thm:signedthreepairs}
Apart from finitely many rank-eight Grothendieck
rings, a realization without a spherical structure
has exactly six irrational and two rational formal
codegrees in its signed order. At least two of the
three pairs of irrational codegrees have unbounded
larger member, in the sense that only finitely many
such rings have the second largest of these three
numbers below any prescribed bound.
\end{theorem}

\begin{proof}
Use Theorems~\ref{thm:nonsimple},
\ref{thm:highfinite} and~\ref{thm:highpu} and
Corollary~\ref{cor:signedcomm}. We adopt the
hypotheses and notation of Lemma~\ref{lem:signedshape}. We can
assume all static codegrees at least four as above.
Use $s,t$ for the positive limits, and count pairs
of index zero as in that lemma. We already know
the result if just one supplementary signed pair
is unbounded. Suppose at least two are unbounded.

First, two unbounded pairs of index zero are
impossible. Their total mass tends to zero.
The remaining two rows besides these and $E,E'$
would have to give mass $1-t$. If static they give
at most $1/2$. At index one their mass would be
at most $1/2$ by the scale and different, and at
larger index at most
$\sqrt{(c,4)/(c\rho_2)}$. These bounds are too small,
since $t<.172,.147,.110$ at $5,8,12$, respectively.
In particular there are at least two unbounded
pairs of positive index.

It remains to exclude two positive-index pairs
$E,J$, an unbounded pair of index zero of common
codegree $L$ and two more static rows $f\le g$.
Use the convention $1/f=0$ or $1/g=0$ for an
unbounded codegree in a limiting equation. Put
\[
 x=t+w_J=1-1/f-1/g\ge1/2 .
\]
We have
\begin{equation}\label{eq:signedtwocost}
 t^2+(x-t)^2\le(c,4)/c,\qquad
 2s^2+t^2+(x-t)^2\le4/c .
\end{equation}

\paragraph{Discriminant five.}
Here $t<.171$ by $t<.382s$ and $s^2\le1/5$.
The first inequality forces $f=4$, since at
$x\ge.6$ already $.171^2+(.6-.171)^2>1/5$.
The index $e$ is inactive. Indeed the power-of-two
codegree upstairs puts this four-label in the
principal block by Corollary~\ref{li:support}, and the
translated vacuum has value one on a static row.
If $J$ is active, \eqref{eq:sfiveactive} gives
$Q_J=w_J$ and $\epsilon_J=-\delta_J$, impossible
in the limit since $w_J=x-t>0$. With no active
signed pair the index $n$ is inactive too. Thus
$t\le.106s<.048$ as in Section~\ref{sec:signedfive},
and $(x-t)^2>1/5$.

\paragraph{Even discriminants.}
For $c=8,12$ respectively put
$\gamma=.293,.268$. By $t<\gamma s$ and
\eqref{eq:signedtwocost},
\[
        x^2\le \frac4c\left(1+\frac1{1+2/\gamma^2}\right).
\]
Hence $x<.722,.588$ respectively. In particular
$f,g$ are fixed. The pair at $L$ therefore consists
of two conjugate characters over $K$, by the
nonrational evaluations of $X$ and their repetition
at just two positions. If $f<g$ the discriminant
of the signed order gives
\begin{equation}\label{eq:signedtwodet}
                  c B_e B_j f g\quad\text{square}.
\end{equation}
Here $J$ has index $j$, the three quadratic factors
contribute discriminant square class $c$, and
$L^2$ is a square.

Let $b$ be the sum of the indicator ratios at
$f,g$. In the plus projection only the two
unbounded positive-index pairs are needed. The
indicator contributions at $L$ tend to zero by
Parseval, so
\[
             2s^2+(1+x-b)^2/2\le4/c,\qquad b>x .
\]
As before at two fours this forces both ratios
to be $1/2$. That would saturate the sum projection
and fix both $s,t$ before taking limits, impossible.
At twelve the only other choices are $4,5$ and
$4,6$. In \eqref{eq:signedtwodet} the required
square class of $fg$ is two or three. Neither list
works.

\paragraph{Discriminant eight.}
Here $fg$ is a square or twice a square if $f<g$.
If $f\ge5$, the bound on $x$ leaves
\[
             (5,5),\quad (5,10),\quad(6,6),\quad(7,7).
\]
At equal odd codegrees both evaluations are one
by dyadic isolation, giving $b<x$. At two sixes
the evaluations are even integers. Indeed the only
possible nonrational fields are imaginary by the
row difference and different tests. On self-dual
columns the values are then rational integers and
dual pairs contribute even squared length. The
projection bound $2\sum z_i^2\le1$ on the two
ratios gives $b\le2/3$. At $5,10$ the five needs
a single totally ramified partner at five. This
prime is inert in $K$, leaving just the ten, but
$1/5+1/10$ is not integral at five.

Consequently $f=4<g$. An odd $g$ would require
$1/2+1/g>3/4-1/g$, hence $g<8$, impossible by
\eqref{eq:signedtwodet}. The even possibilities
are
\[
                         g=8,16,18,32 .
\]
Indeed $g<36$ by the sharper displayed bound on
$x^2$. The evaluation at the four is two. If
it were nonpositive the second ratio would have
to exceed $x$, impossible by the even evaluation,
$2z_g^2\le1$ and $g z_g^2\le8$ on these four
choices.

We now apply Lemma~\ref{lem:signedextra}. Its square
condition follows from Corollary~\ref{cor:signedsquare}.
The entries of $U$ on signed induction sum to four
by the unit coefficient of $FA$ in the signed order.
They are constant on the three pairs by rationality.
Thus $a$ and the entry at $g$ have the same parity.
By the principal central congruence they are
congruent at two to $E/4,E/g$ respectively.
As $v_2(g)\ne2$, both entries are even.
Finally $x\ge5/8$ implies $t<1/10$ by
\eqref{eq:signedtwocost}, since
$2(t/.293)^2+t^2+(5/8-t)^2$ exceeds $1/2$
at $1/10$ and is increasing thereafter.
The lemma now gives
\[
       2(t/.293)^2+t^2+(5/8-t)^2+(1/2-t)^2\le1/2 .
\]
The minimum of the left side exceeds $.59$.
This contradiction finishes the proof.
\end{proof}
\section{Finiteness at discriminant twelve}
\label{sec:signedtwelve}

\begin{theorem}\label{thm:signedtwelve}
There are only finitely many rank-eight Grothendieck
rings of complex fusion categories with dimension
field $\Q(\sqrt3)$.
\end{theorem}

By Theorem~\ref{thm:twelvebound} we may suppose
that there is a sequence of distinct rings without
a spherical realization. The supports modulo two
of two signed character rows give a lower bound
on the ordinary difference energy.

Use $K=\Q(\sqrt3)$, $u=2+\sqrt3$, $B_1=6$,
the hypotheses of Lemma~\ref{lem:signedshape}
and the conclusion of Theorem~\ref{thm:signedthreepairs}.
As usual take subsequences with $D\to\infty$
and put $s,t$ for the positive limiting masses
at $D,E$, with $t<.268s$. Write $O$ for the
ordinary difference energy in the limit. All
static codegrees are at least four and there are
at most three moving pairs on the ordinary side.
We will repeatedly use
\[
                  2O+H_T\le1/3,\qquad O\ge s^2 .
\]

\subsection{One fixed signed pair}

Suppose a signed moving pair $I,I'$ stays fixed,
of index $i$ and mass $w$. Call the two other
pairs $E,J$ with limiting total mass $y$. Write
$f\le g$ for the static codegrees. First, if both
static positions tend to infinity, then $y+w=1$.
Since
\[
      (1+2/.268^2)t^2+(1-t-w)^2+\rho_i w^2\le1/3 ,
\]
we must have $i=1$. Indeed $1/\rho_2=4/3$.
At index one, $w=1/k_I$ with $k_I$ even by
the different. At $k_I=2$ the vector $v$ in
\eqref{eq:sfourparity} has squared length one.
It is orthogonal to the nowhere-zero signed
dimension row. Hence $w\le1/4$, again impossible.

We can now apply Lemma~\ref{lem:signedshape}.
Only $J$ besides $E$ is unbounded in its convention.
Consequently both static positions are fixed,
$i\ge2$, $B_e=B_j$ and $y<.536s$. Hence
\begin{equation}\label{eq:12fixedI}
    7.46 y^2+\rho_i w^2<1/3,\qquad
     y+w=1-1/f-1/g<.7 .
\end{equation}
For the last inequality use $1/\rho_i\le4/3$.
The determinant requires $fg$ in square class
three at even $i$ or two at odd $i$ for two rational
characters. There are three quadratic character
factors, including when $J=E$ since the dimension
character has field $K$. For $f=g$ this would
require a quadratic character field of absolute
discriminant in the indicated square class and at
most $f\le6$. The only possibility is discriminant
$-3$ at six, using also that the discriminant divides
$2f$. But $6/3$ would have to be a square for the
only imaginary pair. Indeed its difference is
supported on the sole dual pair and has squared
norm twelve.

For odd $i$ we have $i\ge3$ and
$1/\rho_i\le27/25$. Thus \eqref{eq:12fixedI}
gives $(y+w)^2<(1/7.46+27/25)/3<.637^2$,
excluding in particular $4,18$. The square classes
now leave $4,8$ at odd $i$ and $4,12$ at even $i$.
At $i\ge4$ use
$1/\rho_i\le49/48$ in \eqref{eq:12fixedI}
to get $y+w<5/8$. At two, $w=4/k_I$ with
$6\mid k_I$ by the different. The value $2/3$
exhausts the energy, and $1/3$ or less is too
small since $y<.212$. At three, $w=3/k_I$ with
$k_I$ even. This only leaves $w=1/2$, but
$7.46/64+25/108>1/3$.

\subsection{Three unbounded signed pairs}

Write $x=1-1/f-1/g$ for the limiting moving
mass, using zero reciprocals for any unbounded
static positions. As in Section~\ref{sec:signedcolumn}
let $a,b$ be the indicator evaluations at $f,g$,
using the mean on a conjugate pair, and let
$z=a/f+b/g$ in the limit. We have
\[
  (1+2/.268^2)t^2+(x-t)^2/2\le1/3,
   \qquad 2O+(1+x-z)^2/3\le1/3 .
\]
Thus $x<.824$ and $x<z<1$, where equality at one
would saturate the vacuum sum as before. This
gives $4\le f\le11$, $g\le150$. Indeed at
$f\ge6$ use the bound on $x$. At four and five
the first ratio is at most $1/2$, and the second
at most $\sqrt{8/g}$ by Parseval if $g$ is
large. These estimates exclude an unbounded
static position as well.

For $f<g$ the determinant requires $fg$ in
square class two or three. To see this also in
case of a repetition, an orbit of four moving
characters has biquadratic field. It contains $K$,
which cannot be the quadratic subfield of a cyclic
quartic extension of $\Q$. Indeed inertia at three
would then have order four, impossible for an
abelian extension at three. A biquadratic field
has square discriminant. This gives the same
square class as two factors $K$.

Use the two bounds
\begin{equation}\label{eq:signedtwelvelist}
  2(a/f)^2+2(b/g)^2+(1-z)^2/3\le1,\qquad
             a^2/f+b^2/g+(1-z)^2/x\le8 .
\end{equation}
The first follows from the vacuum sum and the
second from Parseval. Use one at odd codegrees
by dyadic isolation, and even integers at even
rational rows. The mean on a quadratic pair at
even codegree is integral. Indeed the square of
the evaluation of $Z$ reduces to the codegree
in characteristic two by pairing dual columns,
so its trace is even.

The $42$ choices in \rankfile{checks/signedtwelve.py}{\nolinkurl{checks/signedtwelve.py}}
give the following table. In the last two rows
both evaluations exceed one. Here
$L=1+x-z$ is the sum of the three limiting
coordinates $\delta_F+\epsilon_F$.
\[
\begin{array}{c|l|l}
 f&g&\text{restriction}\\\hline
 4&8,12,18,32,48,50,72,98&a=2,\quad b=4\text{ at }g=12\\
 5&10&\\
 6&8,12,18,32,48,50,72,98& L\ge7/8\\
 8&16& L=15/16
\end{array}
\]
The five needs a totally ramified partner at five.
This prime is inert in $K$ so only the ten could
serve, contrary to $1/5+1/10$ not being integral
at five.

\paragraph{The four.}
The two rational signed characters have distinct
dyadic residues if $g=12$. Indeed
\eqref{eq:fourhalf} holds also in the signed
order, since the two rational rows have the same
entries on dual positions and $Z$ has a sign on
each self-dual. But $4+12\not\equiv 2(2-4)\bmod8$.
Consequently $8S_{AA}$ is even at the four-label
$A$. To see this, the entries of $8Se_A$ on
each signed dyadic block have even sum. In fact
the full block sum is eight at the source and
zero elsewhere, by dyadic invariance of the block
vector and isolation of $A$ at every odd prime.
The two parts have equal sum by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. Inertia pairs all
moving positions and the entries on either member
agree. For the other $g$ the same evenness follows
from $v_2(g)\ne2$ as in Theorem~\ref{thm:signedthreepairs}.

The square condition of Lemma~\ref{lem:signedextra}
also holds. At distinct residues the four-block has
odd size greater than one, so use
Lemma~\ref{lem:signedsquare}. At a common residue
repeat the derivative argument of
Corollary~\ref{cor:signedsquare}. A block of size
eight is impossible since besides the $g$-axis
there are at least two local field factors, one
from the dimension pair. Each contributes at
least one to the valuation. A block of size four
would contain the two rational axes and a
ramified quadratic factor, giving $v_2(g)=2$
as there.

Now $x\ge5/8$, so $t<1/10$ by the first bound on
$x$ above. The extra pair of the lemma gives
\[
   2(t/.268)^2+t^2+(5/8-t)^2/2+(1/2-t)^2\le1/3 ,
\]
impossible by completing the square.

\subsection{The signed block of the dimension character}

We are left with $f=6$ or $8$. The coordinates
of the plus inequality have sum $L\ge7/8$.
In particular
\[
             O\le(1-L^2)/6\le 5/128 .
\]
Let $l=t+Q_E$ be the coordinate at the dimension
pair. Then $l>2t$. Otherwise $2t<L/3$ and
\[
       1/3\ge 2(t/.268)^2+l^2+(L-l)^2/2
              \ge 2(t/.268)^2+4t^2+(7/8-2t)^2/2 ,
\]
impossible by minimization.

Both static signed rows give a positive excess
of indicator ratio over reciprocal codegree.
On each dyadic block the total excess is zero by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. Indeed inertia over
two pairs each moving position with a position
of conjugate codegree, so the block mass is
rational. Thus the block containing $E$ contains
another moving pair, and every block contains at
least one moving pair. There are at most two
blocks and both residues are rational over
$\F_2$. Otherwise one nonrational residue and
its Frobenius conjugate would use two further
blocks besides the dimension block.

The same blocks with the same sizes and masses
occur on the ordinary side. We recall the small
ordinary rows needed here.
\begin{enumerate}
\item All static codegrees are even by dyadic
transfer. A four is rational, and there is at most
one in a block by the half-sum argument in
Section~\ref{sec:fourblocks}.
\item A six is rational as well. The possibilities
at six are rational rows or pairs over
$\Q(\sqrt{-3})$ by the field argument in
Section~\ref{sec:highpu}. For clarity, a fivefold
six still allows no degree-five field by the
conductor, since only two and three can ramify.
For a quadratic factor the difference bound gives
$|\Delta|\le6$ dividing twelve. A Gaussian pair
would have difference divided by $2\mathrm i$
of squared norm three, impossible on dual pairs.
In the remaining imaginary case the difference
divided by $\sqrt{-3}$ has squared norm four,
so an odd entry occurs and the residue is
nonrational, already excluded.
\item In each block the lengths of all rational
rows in either order agree modulo four, since
the reductions of their entries coincide and
squares modulo four depend only on parity.
Here length means squared Euclidean length.
A rational six has just one totally ramified
partner by the conductor lemma. Thus it cannot
occur in a block of size four, since dyadic
inertia has order a power of two. A block of
size three contains at most one six.
\end{enumerate}

\paragraph{The row of codegree six.}
In the signed order the six has a single
totally ramified partner. This cannot be the
other static row by the excess identity. The
block cannot contain $E$ since that would leave
no further moving pair in the block. A quartic
partner away from the dimension block would use
both remaining moving pairs, leaving none to
accompany $E$. Thus this block has size three and the other has size five.
The other rational row has codegree divisible by
four. Otherwise it too would require a single
partner, impossible in a block containing the
dimension pair and another moving pair.
By the congruence of squared lengths there can
therefore be at most one ordinary four and one
ordinary six in all.

Here are the resulting lower bounds on $O$.
There is at least one unbounded supplementary
ordinary position by Proposition~\ref{prop:vanobstruction}.
With only one ordinary moving pair this gives
\[
            s\ge 1-1/4-1/6-3/8=5/24 .
\]
With two unbounded moving pairs their mass is
at least $1-1/4-1/6-2/8=1/3$, so $O\ge1/18$.
With two pairs but only one unbounded, at most
three static rows are fixed. Thus
$O\ge(1-1/4-1/6-1/8)^2/4$ by $1/\rho_1=3$.
With three moving pairs use
$O\ge (1-1/4-1/6)^2/7$. All four bounds exceed
$5/128$.

\paragraph{The two remaining rows.}
At $8,16$ we have $O\le(1-(15/16)^2)/6=31/1536$.
Any ordinary six would be in a block without
either of these two signed rows. Such a block
has size two or four, hence two if it contains
a six. Its signed pair has limiting mass $v$
with plus coordinate $2v$ by the block identity.
If $v\ge1/4$ its cost together with the other
two coordinates is at least
\[
                    1/4+(15/16-1/2)^2/2>1/3 .
\]
Thus this block cannot contain two sixes.
There is only one other block for any four,
so the previous bounds again suffice.

Assume therefore no ordinary six, allowing two
ordinary fours. With three moving pairs we get
$O\ge(1/2)^2/7$, and with two we get at least
$(1/4)^2/2$ if both are unbounded and
$(3/8)^2/4$ otherwise. All are too large.
With only the dimension pair moving,
$s\ge1-2/4-3/8=1/8$. But
\[
        2s^2+t^2+(13/16-t)^2/2\le1/3
\]
is impossible for $s\ge1/8$ and $0<t<.268s$.
Indeed the minimum in this range with weak
inequalities is at $s=1/8$, $t=.268/8$.
This proves Theorem~\ref{thm:signedtwelve}.
\hfill$\square$%

\section{Two signed characters of codegree five}
\label{sec:signedfives}

\begin{theorem}\label{thm:signedfives}
Consider rank-eight rings of dimension field
$\Q(\sqrt5)$ with a realization without a spherical
structure. Only finitely many have two signed
formal codegrees equal to five.
\end{theorem}

Suppose the contrary. We use the conventions of
Section~\ref{sec:signedcolumn}. There are three
moving pairs in the signed order by
Theorem~\ref{thm:signedthreepairs}. Thus there
are exactly two fives. On the ordinary side we have
two fives as well by dyadic transfer. Each such
doublet consists of rational rows or of conjugates
over $K=\Q(\sqrt5)$, by the difference bound
$|\Delta|\le5$, $|\Delta|\mid10$. In the second
case the projections at five are maximal. Indeed
the difference of the rows divided by $\sqrt5$
has squared length two, so has an entry one up to
sign. At two the two reductions in this case have
values outside $\F_2$, since two is inert. Thus
the two doublets are of the same kind.

\subsection{The two sums}

Take one rational five-row or the pair of conjugate
rows in each order, matched at two. Denote their
number in each order by $h$. Write $a_R,a_T$ for
the two sums of induction labels, $a=a_R+a_T$.
Use $S_5$ for the local Weyl element at five.
As in \eqref{eq:3upstar} of Lemma~\ref{li:threeparts},
\[
 \beta=5Sa=\beta_R+\beta_T,\qquad
 \beta_\bullet=5S_5a_\bullet,\qquad
 S a_{R,T}=(\beta\pm J\beta)/10 ,
\]
where $J$ acts by the central sign. In fact $a$
is fixed by the other local factors by dyadic
matching and isolation. Both parts are integral
by the same matching on the two character sums.
They are supported on five-power twists in their
respective sectors. Their entries on induction
are constant on Galois orbits. On the signed
vacuum pair $P,P'$ they are $h$, and on the
ordinary Perron pair they are equal integers at
least $h$. Indeed, at the Perron label $P_0$ the value is
half the sum of $\varphi_V([FP_0])=5\FPdim(FA_V)/D$ over the
$2h$ chosen characters $V$, by symmetry of the induction matrix.
These are positive algebraic integers forming a Galois-stable
multiset, so their product is at least one. Apply AM--GM.

The entries on each induction block at five
sum to five times the number of sources there
by local invariance. For either part we have
\begin{equation}\label{eq:5upbound}
 \|\beta_\bullet\|^2=25h,\qquad
 \sum_{\theta_Y=1}(\beta_\bullet)_Y^2
             \le 5h+4(a_\bullet,\beta_\bullet)
\end{equation}
by the first moment. At equality every other
twist on the support is a primitive fifth root.
Put $q_Y=2S_{P,Y}$, so $q_Y\in K$ and $q_Y'=2S_{P',Y}$.
At equality we also have
\begin{equation}\label{eq:5upmass}
        \sum_{\theta_Y=1}(\beta_\bullet)_Y
                   (q_Y+q_Y')/2=4h/5 .
\end{equation}
Indeed both $P$ and $P'$ give the two identities
of \eqref{eq:3upmom} at five, with right sides
zero and $h$. Average them before taking normalized
trace so the coefficients are rational.

Each signed five-label lies in the principal
central block at five, since $\beta_T$ meets $P$
and $S_5$ preserves the geometric central blocks
by Corollary~\ref{cor:localgraph}. Here conjugate five-labels
are in the same central block because the character
values on forgotten objects are conjugate over the
ramified field. In particular at rational fives
the two entries of $\beta_T$ are congruent modulo
five by evaluating $a$.

\subsection{Rational five-rows}

Suppose the rows are rational and use $h=1$.
At five each of the two signed five-axes has
a single totally ramified partner. They cannot
accompany each other by reciprocal integrality.
Each partner has degree two or four, since its
field contains $K$. One of the partners is the
dimension pair. Indeed the two ones there require
other entries in its block, and the other two
pairs could only be used away from the fives
if at least one five had no partner.

Let $l,b$ be the entries on the source five and
the other five. They satisfy $l\equiv b\bmod5$.
If the dimension pair accompanies the source then
$l=3$ and the square bound forces $b=-2$.
If it accompanies the other five then $b=-2$,
whence $l=3$ by the bound again. In either case
the other companion is a pair with entries one.
Indeed the sum required there is two and the
entries are integral and constant on the orbit.
The squared sum on induction already equals
$2+9+4+2=17$, attaining \eqref{eq:5upbound}.
Thus by \eqref{eq:5upmass} the two companion
pairs have total mass $4/5-1/5=3/5$, leaving no
mass for the last pair.

\subsection{Conjugate five-rows}

Write $B,B'$ for the two signed five-labels.
Now $h=2$. Their projected order at five is
maximal with dual the maximal ideal, so there
is a single totally ramified partner by
Proposition~\ref{li:conductor}. With $l$ the common entry
on the fives, that partner must be the dimension
pair. Otherwise besides the two twos at $P,P'$
there would be a second pair of entries $-2,-2$
to cancel these in their block. The companion
would have entries $5-l,5-l$. But
\[
             2l^2+2(5-l)^2+16>10+8l .
\]
Thus $l=3$. The central congruence on $a_T$
gives $2E/5\equiv3$ at five, since $J$ takes
signed five-power twists to their negatives.
In particular $v_5(E)=1$ and $e$ is even.

We need the sharper gap bound
\begin{equation}\label{eq:5upt}
                       t_0:=\lim t<.066 .
\end{equation}
The integer at the ordinary Perron pair is
exactly two. Indeed by \eqref{eq:5upbound},
writing $l_0$ on the two ordinary fives and
$b_0$ on the ordinary Perron pair, one has
$b_0^2+(l_0-2)^2\le9$. At three equality holds
with $l_0=2$, using the entire twist-one mass.
Equation \eqref{eq:5upmass} gives $3s+4/5=8/5$,
contrary to Proposition~\ref{prop:vanobstruction}.
Now $b_0=2$ is half the sum of four totally
positive algebraic integers on the forgotten
ordinary Perron label, in two conjugate pairs.
Each value must be one. The central congruence
at a signed five gives $\alpha\equiv1$ at five.
For $n-e=2$ this is impossible since
$\alpha=q/u$, $q=1,2$ and $u\equiv-1$.
At an odd gap we have $n-e\ge3$ and
$\alpha'\ge\sqrt{5u^3}$. At the remaining even
gaps $\alpha'\ge u^2$. Use $s\le1/\sqrt5$ in
the limit to get \eqref{eq:5upt}.

\subsection{The principal block}

Write $p=e_P+e_{P'}$, $b=e_B+e_{B'}$.
The support of $\beta_T$ is exactly the principal
central block at five. It lies there by local
invariance of the block. Conversely the central
character value on $a$ reduces to $4E/5\ne0$
there, so $\beta$ cannot vanish. The ordinary
sector is separate by the central sign.

Consider the integral column
\[
                 \gamma=\sqrt5\, S_5(e_B-e_{B'}).
\]
Indeed its entries are rational by the Galois
action of Lemma~\ref{lem:localcolumns}, integral
away from five, and at five lie in
$(1/\sqrt5)\mathcal O$ by the same lemma.
They have the parities of $\beta_T$ since
$\sqrt5\equiv1\bmod2$. The entries at $B,B'$
are opposite odd integers. By the projection bound
in Lemma~\ref{li:projection} the squared sum on local
twist one is at most two. Thus these entries
are signs and all other such entries vanish.
No twist of order at least $25$ occurs on
$\gamma$, since a square orbit would use at
least ten further squares out of eight.
Here the local diagonals act by signed permutations
and carry twists to their unit-square powers.
Nor can such a twist occur on $\beta_T$, as
the entries would be even and cost at least
forty squares in addition to $18+8$.

Consequently the twist-one mass of $\beta_T$
is exactly $34$ by the first moment. Off $B,B'$
all its twist-one entries are even. On the remaining
two moving pairs the entries sum to zero, so a
nonzero pair would require at least sixteen further
squares, impossible. We obtain
\[
        \beta_T|_{\theta=1}=3b+2p+2v,\qquad
         v=\epsilon_L e_L+\epsilon_M e_M,
                    \qquad\epsilon_L,\epsilon_M=\pm1 ,
\]
where $L,M$ are outside induction. The signed
$q$-values on $L,M$ are conjugate or rational,
since the diagonals preserve $\beta_T$ and the
induction set. Equation \eqref{eq:5upmass} gives
\begin{equation}\label{eq:5upq}
               \epsilon_L q_L+\epsilon_M q_M=1/5-t .
\end{equation}
Every other signed induction position of codegree
$F$ has $v_5(F)<1$. Indeed its entry in $\beta_T$
vanishes. Evaluating the corresponding central
label on the characters indexed by $B,B'$ gives
two values of sum zero by symmetry and the twist
of the $J$-translate. Each reduces to the vacuum
value $E/F$, so $E/F\equiv0$ at five.
The different now gives $v_5(F)=1/2$, so both
supplementary indices are odd.

\subsection{Three differences}

For every label $Y$ of the block set
\[
              k_Y=\frac{(\beta_T)_Y}{5q_Y}.
\]
This is the character value on $b$, since the
$J$-translate has twist of even order. Thus it is
integral, congruent to three at five. All the
numerators $(\beta_T)_Y$ are units at five.
Indeed on primitive twists their squared sum
is sixteen. Hence $v_5(q_Y)=-1$ throughout the
block. In particular $5S_5e_Y$ is integral.
For this last assertion use Lemma~\ref{lem:localcolumns} with $S e_Y$
equal to $q_Y/2$ times a column of character
values. Integrality away from five uses the
local unipotent decomposition as there.

Besides $e_B-e_{B'}$ consider the difference
$e_P-e_{P'}$. If the local diagonals interchange
the two signed coordinates of $v$, consider
$\epsilon_L e_L-\epsilon_M e_M$ as well. This
interchange occurs in particular for nonrational
signed $q$-values, since Galois on $K$ acts at
five. Use the signed basis at $L,M$, so the
diagonals permute these two coordinates. Each
difference transforms by the quadratic character
of conductor five, the unique nontrivial character
of order two on the local units.

The image of each difference under $\sqrt5\, S_5$
is integral and supported in the block as before.
For the new differences its parity off the
corresponding pair can be read from
\begin{equation}\label{eq:5upsums}
       S_5(p+b)=p+b,\qquad S_5(v+b)=v+b .
\end{equation}
The first identity is induction block invariance.
For the second let $w=3b+2p+2v$. This is the
average of $T_5^i\beta_T$ for $0\le i\le4$,
using the local twist. Then
\[
                        S_5 w=b+w-\beta_T/5 .
\]
Indeed the term at zero gives $b$. For nonzero
$i$ the local Bruhat identity gives the four
terms $T_5^{-1/i}\beta_T/5$ in the average,
where the inverse is taken locally. The diagonal
factor fixes $b$ and $T_5$ fixes it as well.
Thus $w+b$ is fixed by $S_5$, giving the second
identity in \eqref{eq:5upsums}.

It follows that for each difference the entries
of its image at the source pair are odd. They are
therefore opposite signs in the signed basis, and
the image has no other entries at twist one,
by the same projection bound. On primitive twists
the entries of all these columns are congruent
modulo two to the entries of $\beta_T$.

For clarity divide the primitive fifth roots
into the two sets $\{\zeta,\zeta^{-1}\}$ and
$\{\zeta^2,\zeta^{-2}\}$ with $\zeta=\exp(2\pi
\mathrm i/5)$. For $\beta_T$ the squared mass
is four at each primitive root. Indeed the masses
at inverse roots are equal under the local
diagonal action, and the first moment is rational.
For any one difference column the masses per
root on the two sets, say $m_1,m_2$, satisfy
\[
 m_1+m_2=4,\qquad
 2+m_1(\sqrt5-1)/2+m_2(-\sqrt5-1)/2=\pm2\sqrt5 .
\]
This is again the first moment, using the two
opposite signs at the source. Thus each column
uses just one set, with squared mass four per
root there.

At a given root the entries of $\beta_T$ are
either one entry of modulus two or four signs.
In the latter case every difference column has
four signs there by parity. In the former case
there is only one axis, since the support is the
whole block. In particular if all primitive entries
are even there is room for at most two differences.
Indeed two columns using the same set would have
proportional primitive parts by the diagonal action,
contrary to orthogonality. If there are three
differences, all use four signs on the same set.
On those four axes at one root the signs of the
columns are pairwise orthogonal, since the inner
products at the inverse root are identical.

\subsection{The equation in units}

For $Y$ of primitive twist, the first identity in
\eqref{eq:5upsums} gives
\[
          q_Y+q_Y'=-(\beta_T)_Y/5,\qquad
          1/k_Y+1/k_Y'=-1 .
\]
In fact $S(p+b)$ has trivial local twist, and
the displayed equation uses its $Y$ entry.
In particular $Z_Y=-1-k_Y$ has norm one,
$Z_Y\equiv1$ at five, and
\[
  \frac{5(q_Y-q_Y')}{(\beta_T)_Y}
        = z(Z_Y),\qquad z(Z)=\frac{Z-1}{Z+1}.
\]
Each $Z_Y$ is a power of $-u$ by the congruence.
Thus $|z(Z_Y)|$ is zero or at least $\sqrt5/3$,
using $u^2$ for the smallest positive power
greater than one.

Put $y=5t$, $X=u^e$ and
\[
   \Delta_0=y z(X),\qquad
   \Delta_1=5(\epsilon_Lq_L-\epsilon_M q_M)
\]
in the exchanged case, taking $\Delta_1=0$
otherwise. The two differences are used up to
choice of sign. If the signed $q$-values are
rational in the exchanged case they agree.

We give the comparison on primitive coordinates.
Project $S_*(e_P-e_{P'})$, for the product $S_*$
of the Weyl elements away from five, onto this
block. Its local twist is trivial and its
diagonal type is the quadratic character. It
therefore lies in the span of the differences
just described. After applying $S_5$, its entries
are $(q_Y-q_Y')/2$ by local block invariance.
At $B,B'$ both vanish, so the coefficient of
their difference was zero. At $P,P'$ the
absolute coefficient before applying $S_5$
was $\sqrt5\,|\Delta_0|/10$, and at the exchanged
pair it was $\sqrt5\,|\Delta_1|/10$.
Consequently if $\Delta_1=0$ some primitive
entry gives
\[
                       |z(Z_Y)|=|\Delta_0| ,
\]
since the nonzero numerator in the corresponding
difference column has the same modulus as
$(\beta_T)_Y$. This is impossible by
\eqref{eq:5upt}. In the remaining case there
are three differences. The four signs for the
last two columns agree somewhere and disagree
somewhere on the same root. After inverting
units as needed, both $\Delta_0+\Delta_1$ and
$\Delta_0-\Delta_1$ are values $z(Z_Y)$.

If $q_L,q_M$ stay bounded away from zero we
can fix them by integrality of $k_L,k_M$ and
conjugation. Thus $y,\Delta_1$ are fixed.
The two values $\Delta_0\pm\Delta_1$ then vary
strictly as $e$ increases. Both must have limits
of modulus one, the only accumulation points
of $z$ on signed powers. This contradicts
$y>0$ and $\Delta_1\ne0$.

Thus one of the absolute values tends to zero
on a subsequence. Orient
$Y_1=\epsilon_Lq_L/(\epsilon_Mq_M)$ with
$|Y_1|\to\infty$. This is a signed power of $u$,
since $q_L'/q_L$ and its inverse are integral
by the central character at the conjugate
vacuum. By \eqref{eq:5upq}
\[
 \Delta_1=(1-y)z(Y_1),\qquad
 \Delta_0+\Delta_1\to1,\quad
 \Delta_0-\Delta_1\to 2y_0-1,\qquad y_0=5t_0 .
\]
Since $0<y_0<.33$, write
$\Delta_0-\Delta_1=z(V_0)$ with a fixed unit
$V_0=y_0/(1-y_0)$ strictly between zero and one,
and $\Delta_0+\Delta_1=z(Z)$ with $|Z|\to\infty$.

Eliminating $y$ gives
\begin{equation}\label{eq:3upunit}
     Z(V_0Y_1-V_0+X-1)=(V_0+1)XY_1-V_0Y_1-X .
\end{equation}
For $|X/Y_1|\to\infty$ or zero we would have
$Z/Y_1\to V_0+1$ or $Z/X\to1+1/V_0$, respectively.
Neither limit is a unit whereas a nonzero finite
limit of signed powers is a signed power.
Thus fix $r=X/Y_1$ on a subsequence.
At $r=-V_0$ we would have $|Z|\asymp X^2$,
whereas $1+Z$ divides $E/5$ since the primitive
entry is a sign and $E q_Y$ is integral.
But $|N(1+Z)|\asymp X^2$ and $N(E)\asymp X$.
Otherwise $Z/Y_1$ has a finite nonzero limit,
so is eventually fixed at some $b$. Comparing
coefficients in \eqref{eq:3upunit} gives
$b(V_0+r)=(V_0+1)r$ and $b(V_0+1)=V_0+r$.
Thus $(r-1)(r-V_0^2)=0$.

At ratio one,
\[
             E/5=(X^2-1)(1+V_0)/(XV_0-1)
\]
is impossible by the norm of the denominator,
which divides the fixed nonzero
$(1+V_0)(1-V_0^2)$. At ratio $V_0^2$ we have
$X=ZV_0$ and $E=5(1+Z)(1+V_0)$.
Write $V_0=u^{-d}$ with $d>0$ fixed. A large
prime at which $u$ has order $2(e+d)$ now divides
$E$ by the estimate preceding
Lemma~\ref{lem:vanprimitive}. The value $u^e$
of $W$ is distinct there from $1,u^{-e}$
and from the other moving values, whose indices
are odd whereas $e$ is even. Interpolation in
$W$ isolates $1/E$ in the signed unit coefficient,
contradicting integrality. This proves
Theorem~\ref{thm:signedfives}.
\hfill$\square$%

\section{Three large signed pairs at five}
\label{sec:signedgold}

\begin{theorem}\label{thm:signedgold}
Suppose a rank-eight fusion category over $\C$
has dimension field $\Q(\sqrt5)$. There is an
absolute bound on the third largest of the
larger members of the irrational pairs of signed
formal codegrees whenever there are at least
three such pairs.
\end{theorem}

For a spherical realization this follows from
Theorem~\ref{thm:sphericalfinite} and
Proposition~\ref{prop:pularge}, since we can
identify the two orders in spherical lifts.
Suppose there is a sequence violating the assertion
without a spherical structure. Use the notation
of Section~\ref{sec:signedtwelve} for the three
unbounded pairs. In particular $x=1-1/f-1/g$
is their limiting total mass. Write $z$ for the
sum of the two static indicator ratios and let
$Q=1-z$. The bounds we use are
\begin{equation}\label{eq:signedgold}
\begin{split}
   &t<.382s,\quad s^2\le O\le1/5,\qquad
             t^2+(x-t)^2/2\le1/5,\\
   &|Q|\le\sqrt{3/5},\quad Q>0,\qquad
                8O+(2x+Q)^2/3\le9/5 .
\end{split}
\end{equation}
These follow from \eqref{eq:sfivetest} and
\eqref{eq:sfiveplus} by Cauchy--Schwarz, excluding
$z=1$ by the saturation argument of
Lemma~\ref{lem:fourlarge}.

\subsection{The static positions}

One has $x<.75$. Otherwise the first line needs
$t\ge.15$ and then $8(.15/.382)^2+1.5^2/3>9/5$.
Thus both static positions are fixed. For $f<g$
one needs $fg$ square or five times a square,
by the determinant. Indeed the possible quartic
character field at a repetition is abelian and
contains $K$, giving discriminant square class
one or five as in \cite[\S12]{R7}.

\paragraph{A four.}
We have $t<.191s$ if $f=4$. For an odd gap
$n-e$ use $\alpha'\ge\sqrt{5u^3}$ as before.
For an even gap only $n-e=2$, $q=1$ has to
be excluded. Then $\alpha=u^{-1}$, with nonrational
residue at two. But the four-label has rational
evaluation on the forgotten Perron label, since
even in the Gaussian case the evaluation belongs
to $K$. Use the principal central congruence.

In fact $x<.7$ since otherwise
$8s^2+1.4^2/3<9/5$ gives $t<.073$ and then
$t^2+(.7-t)^2/2>1/5$. This leaves
\[
                        4\le g\in\{4,5,9,16\}.
\]
At the even codegrees the indicator evaluations
are even integers. At a Gaussian four use again
the real value and pair dual columns. One of
the fours must have evaluation two. Indeed at
$g\le9$ this follows from $Q\le\sqrt{3/5}$ and
the odd evaluations one, using the sum projection
for the upper bound at four. At $16$ the second
ratio is at most $10/16$ by that projection.
If the first were nonpositive then $Q\ge3/8$,
$8s^2\le9/5-(7/4)^2/3$ and $t<.0597$,
inconsistent with $x=11/16$ in \eqref{eq:signedgold}.
In particular in case of two fours they are
rational, of evaluations two and zero, and they
have distinct residues by \eqref{eq:fourhalf}.

Let $A$ be a rational four of evaluation two.
For $g\ne4$ we have $v_2(g)\ne2$, giving
$8S_{AA}$ even by the parity of the two rational
positions as in Section~\ref{sec:signedcolumn}.
For distinct residues use the block sum as in
Section~\ref{sec:signedtwelve}. Indeed on the
block of a rational character the moving labels
come in conjugate pairs under the decomposition
group, since two is inert. If the residue of
$g$ is different, Lemma~\ref{lem:signedsquare}
therefore gives $r^2\in4R$ by the odd block size.
If the residue is the same, the signed block
cannot be monogenic. In the derivative formula
at the four, the other rational position accounts
for at least one, and each moving local factor for
at least two since it contains the unramified
quadratic field. A block of just two rational
positions would require $v_2(g)=2$.

Apply Lemma~\ref{lem:signedextra}, since $t<.086$.
Its second inequality requires
\[
       t^2+(1/2-t)^2/2+(1/2-t)^2\le1/5 ,
\]
a contradiction.

\paragraph{The other lists.}
Now $x<.75$ and the determinant give
\[
                  (5,5),\ (5,9),\ (5,16),
                       \ (6,6),\ (7,7).
\]
Theorem~\ref{thm:signedfives} excludes the first.
At $5,16$ we have $z\le1/5+10/16$ by the
sum projection and parity. Thus $2x+Q\ge1.65$,
giving $t<.128$ and
$t^2+(59/80-t)^2/2>1/5$. At $7,7$ use
$Q=x=5/7$ to get $t<.071$, again impossible.

\subsection{The active pairs}

At $5,9$ we have $Q=x$. At $6,6$ the two
rows must be rational. A quadratic field would
have absolute discriminant at most six dividing
twelve, in square class one or five by the
determinant. Only the Gaussian field could work,
but the difference divided by $2\mathrm i$ would
have odd squared length on dual pairs. Each
six needs a single totally ramified partner at
two and the moving fields contain the unramified
quadratic field. Thus the two sixes form one
dyadic block. This gives $Q=x$ as well by the
block indicator identity. In the ordinary order
the same block has two positions and mass $1/3$.
It too consists of two sixes. Indeed a moving
pair in it would have inactive index, since
$W$ has residue one. Its cost is at least
$4/45$ in $O$, too large by \eqref{eq:signedgold}.
Two static positions of mass $1/3$ and codegrees
at least four and even would give $4,12$ or $6,6$.
The former is impossible by the squared length
modulo four on the six-block.

We now have on either order a fixed pair of
static positions of the indicated codegrees,
and obtain
\[
 \begin{array}{c|c|c|c}
      & x & O\le(9/5-3x^2)/8 & t\text{ greater than}\\\hline
  5,9&31/45&127/2700&.062\\
  6,6&2/3&7/120&.036
 \end{array}
\]
by \eqref{eq:signedgold}. In particular $t>.106s$.
Hence the two indices $n,e$ are not both inactive.
The number of active pairs agrees in the two orders.
It cannot be one since the active identities
\eqref{eq:sfiveactive} would give zero limiting
mass at this signed pair, whereas $x^2/2>1/5$.

There cannot be three ordinary moving pairs.
If so, a second pair besides $D$ would be
unbounded by Proposition~\ref{prop:vanobstruction},
and $O\ge x^2/(2+5)$, impossible. Thus we have two
active pairs on each side, and a single inactive
moving pair $I$ on the signed side. Its mass is
the sum of the remaining two ordinary static
reciprocals by active mass transfer.

Both these ordinary codegrees are at least six.
Indeed they are even by transfer, and $I$ is
an unrepeated pair over $K$ of index divisible
by three. Its scale is even by the same transfer.
The two members give a single rational residue.
Otherwise their distinct nonrational residues
could have no partners, as all other inactive
positions are in the fixed blocks already described.
The reciprocal mass $C_i/k_I$ is dyadically integral
with $2\Vert C_i$ at such an index, whence
$2\Vert k_I$. Here $2\Vert C_i$ follows from
$u^3\equiv1\bmod4$ and $1+u^i=C_i P_i$.
Since $P_i$ is a dyadic unit reducing to one, the codegree
is two modulo four. The projected row is over the
unramified field with scalar residue, so its
squared length modulo four excludes an ordinary
four in the same block.

Write $H$ for the second active ordinary pair.
If fixed, at least one of the two remaining
ordinary static codegrees is unbounded, so
$s+w_H\ge x-1/6\ge1/2$ in the limit. An index
at least two would give $O\ge(1/2)^2/(1+9/5)$.
At index one the mass is at most $1/4$, by
the line exclusion at $(1,2)$ and odd transfer
at $(1,3)$. Thus $s\ge1/4$, again impossible.

With both ordinary pairs unbounded,
$O\ge (x-1/3)^2/2$ excludes $5,9$.
At $6,6$ both remaining ordinary static codegrees
must also be six, since
$O\ge(2/3-1/6-1/8)^2/2$ otherwise.
All four sixes are rational by the rational
residues at two and the six-row argument of
Section~\ref{sec:signedtwelve}. At three they
need totally ramified partners. None can use
another six since $1/3$ is not integral there,
and three is inert in $K$. This finishes the proof
of Theorem~\ref{thm:signedgold}.
\hfill$\square$%

\rankchapter{goldgap}{Finiteness at discriminants five and eight}{%
We compare the orders of a translated unit in the two character
tables. The arguments over $\Q(\sqrt2)$ and $\Q(\sqrt5)$
complete the proof of finiteness in
Theorem~\ref{thm:rankfinite}.}
\section{Spherical descent at discriminant five}
\label{sec:goldgap}

\begin{theorem}\label{thm:goldgap}
Apart from finitely many rank-eight Grothendieck
rings with dimension field $\Q(\sqrt5)$, every
realization admits a pseudo-unitary Galois conjugate.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:sphericalfinite} we need
only treat the case without a spherical structure.
Suppose we have an infinite sequence as before.
By Theorems~\ref{thm:signedthreepairs} and
\ref{thm:signedgold} the signed moving pairs are
$E,J,I$, with $I$ fixed and $E,J$ unbounded.
Write $w=w_I$ and let $f\le g$ be the static
codegrees.

First $f,g$ cannot both tend to infinity. Indeed
$1/5\ge(1-w)^2/2+\rho_i w^2$ requires index
$i=1$ and $w=1/2$, by the scale formula. Then
$Q_I=\epsilon_I=0$ by Section~\ref{sec:signedfive}.
The two other coordinates of $2\delta+\epsilon$
have sum two, impossible in \eqref{eq:sfiveplus}.

Thus Lemma~\ref{lem:signedshape} applies. In
particular $f,g$ are fixed, $i\ge2$, $B_e=B_j$
and $k_J=k_E$. Put
\[
 x=1-1/f-1/g,\qquad y=t+w_J=x-w .
\]
For the limiting ordinary mass $s$ we have
\begin{equation}\label{eq:goldgapy}
 y<\gamma s,\qquad
 \gamma=\begin{cases}.528& f=4,\\ .764& f>4.\end{cases}
\end{equation}
Indeed $t/s$ and $w_J/s$ are the limits of
$C_e/(qC_n)$ and $C_j/(qC_n)$ with $q=k_E/k_D$.
Use the proof of Lemma~\ref{lem:fourmate}.
At a four, as in Section~\ref{sec:signedgold},
the gap $n-e=2$ with $q=1$ is impossible.
At even gaps with $q=1$ this leaves
$1/u^2+1/u<.528$. At even gaps with $q\ge2$
use $1/u$, and at odd gaps use $2/\sqrt{5u^3}$.
Also $s$ is irrational, since $y$ is rational
and $y/s$ is irrational as in that lemma.
Consequently a second ordinary moving pair
must be unbounded.

\paragraph{The two static rows.}
Use
\[
       y^2/2+\rho_i w^2\le1/5,\qquad y<.342 .
\]
These give $x<.75$ and even $x<.68$ if $f=4$.
In fact at index two the mass is at most $.3$
and at three at most $.4$. At higher indices
use $\rho_i\ge45/49$, taking $y<.237$ at a four.
A sharper bound for even $i$ is $x<.735$ by
the same estimates.

There are three quadratic factors on the moving
rows, since $I$ is fixed and even in case of
$E=J$ the dimension character has field $K$.
The determinant requires $fg$ times the absolute
discriminant of the static factors to be square
at odd $i$, five times a square at even $i$.
At a repetition $f=g\le7$ use also
$|\Delta|\le f$ and $|\Delta|\mid2f$ for a
quadratic factor. Class five then requires
$f=5$, excluded by Theorem~\ref{thm:signedfives}.
The lists are
\[
 \begin{array}{c|l}
      i\text{ odd}&4,4\quad 4,9\quad 6,6\quad 7,7\\
      i\text{ even}&4,5\quad 5,9 .
 \end{array}
\]

At a four there is no positive indicator evaluation.
As in Section~\ref{sec:signedgold}, an evaluation
two gives a rational row, since two equal such
ratios are impossible. In case of two fours the
other evaluation is zero by the sum projection,
so the residues are distinct. The proof there
of the square and parity conditions applies
without change, since only conjugacy of the
pairs is used. Thus Lemma~\ref{lem:signedextra}
applies with $t<.086$. This would give
\[
           \frac15\ge H_T+(1/2-t)^2
                   \ge\frac{(1/2)^2}{2+9/5}+(.414)^2 ,
\]
a contradiction.

Write $Q$ for one minus the sum of the two static
indicator ratios. We now have $Q\ge Q_*$, where
$Q_*=1$ for two fours, $1-1/g$ for just one four
and $x$ otherwise. In particular at two sixes
use their common dyadic block as in
Section~\ref{sec:signedgold}.

\paragraph{The fixed pair calculation.}
We have $I<10^5$. Otherwise
\[
       8(y/\gamma)^2+
       (2x+Q_*-4/I-2\sqrt{8/I})^2/3\le9/5
\]
by adding the three coordinates of the last
projection in \eqref{eq:sfiveplus}. With a four
the projection for $\epsilon$ alone gives
$Q_*\le\sqrt{3/5}+2\sqrt{8/I}$, impossible
since $Q_*\ge.8$. Without a four, use
$w>.158$ and $I=(1+u^i)/w$ to get
$\rho_i>.999$. Thus $w<.448$, $y>.218$
and $2x+Q_*\ge2$, contradicting the display.

Consequently $2\le i\le11$ and $k_I<7C_i$.
Use the evaluation bounds of
Section~\ref{sec:signedfive} at $I$. For the
other two pairs set $O\ge(y/\gamma)^2$ and
write $q_I=Q_I$. Use
\[
 (Q_*-q_I)_+^2/2,\qquad (Q_*-q_I)_+^2/y,\qquad
                (hy+Q_*-q_I)_+^2/2
\]
as the costs for the sum projection, Parseval
and the difference projection at $h=0,1,2$
respectively. The calculation in
\rankfile{checks/goldgap.py}{\nolinkurl{checks/goldgap.py}} gives
\[
 \begin{array}{cc|cc|cc}
 f&g&i&k_I&q_I&\sqrt5\,\epsilon_I\\\hline
 4&4&3&6&2/3&0\\
 4&4&5&14&3/7&3/7\\
 6&6&3&5&2/5&-4/5
 \end{array}
\]

On the last line the fixed pair occurs also
on the ordinary side by odd transfer. Besides
it there are two unbounded moving pairs. In fact
$s>y/.764>1/3$. The six-block of size two and
mass $1/3$ cannot contain $D,D'$ by this inequality
or the other unbounded pair since that would
give $O\ge s^2+1/9>1/5$. Any moving pair meeting
this block stays together there, since the
residue is rational and two is inert. The fixed
pair is isolated at two. Thus the block gives
the two remaining positions, leaving $s\le y$,
impossible.

On the first two lines $e$ is inactive by the
principal central congruence. On the first,
if $J$ alone is active its limiting mass is zero
by \eqref{eq:sfiveactive}. Then $y=t<.086$,
whereas $y=1/6$. With no active pair, $n,e,j$
are all divisible by three by transfer. Thus
$y<.212s$ by the gap estimate as in
Section~\ref{sec:signedfive}, again impossible.
On the second line $I$ is active with
$q_I>w=5/14$. Hence $J$ is active as well, and
the two identities of \eqref{eq:sfiveactive}
give
\[
   Q_J=w_J-1/14,\qquad
   |2w_J-1/14|=\delta_I+\epsilon_I=17/(14\sqrt5) .
\]
But $0\le w_J\le y=1/7$. This completes the proof.
\end{proof}
\section{A bounded signed pair at discriminant eight}
\label{sec:silvergap}

\begin{theorem}\label{thm:silvergap}
For each $M$ there are only finitely many
rank-eight Grothendieck rings with dimension
field $\Q(\sqrt2)$ admitting a realization
without spherical structure in which at most
two pairs of irrational signed formal codegrees
have larger member above $M$.
\end{theorem}

For the proof suppose the contrary, passing to
a sequence of distinct rings with $D\to\infty$.
Use Section~\ref{sec:signedfour} with $r=2$,
$u=3+2\sqrt2$ and Theorem~\ref{thm:signedthreepairs}.
Call the three signed pairs $E,J,I$, the last
fixed and the other two unbounded. As usual we
can pass to subsequences throughout. Use $s,t$
for the limiting masses at $D,E$, with $0<t<.293s$
and $s\le1/2$. Denote the index and mass of $I$
by $i,w$ and its scale by $k_I$. The static signed
codegrees are $4\le f\le g$. Write $O$ for the
limiting ordinary difference energy.

\subsection{The static positions}

The two static codegrees cannot both be unbounded.
Otherwise the two unbounded moving pairs have
total limiting mass $1-w$ and total indicator sum
$1-Q_I$. The plus projection gives
\[
       2-2/I-2\sqrt{8/I}\le\sqrt{3/2}.
\]
At $i\ge2$ we have $I\ge12u>69$ since
$w\le\sqrt{1/(2\rho_i)}\le3/4$ and at index two
$w=6/k_I$ with $4\mid k_I$, equality at $3/4$
being excluded by $O>0$. This contradicts the
display. At index one $w=2/k_I$ with $k_I$ even.
For $k_I\ge8$ use
\[
       2(t/.293)^2+t^2+(1-w-t)^2\le1/2 ,
\]
which is impossible. At $k_I=4,6$ the evaluations
of $Z$ are respectively $0,2+\sqrt2$ by
\eqref{eq:sfourparity} and the tests on a single
pair in Section~\ref{sec:signedfour}
(the function \rankfile{checks/signedfour.py\#L30}{\texttt{rows}} of \rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}}).
Thus $Q_I=0,1/3$ respectively, contrary to
$(2-w-Q_I)^2/2<1/2$.

Now Lemma~\ref{lem:signedshape} applies. In
particular $f,g$ are fixed, $i\ge2$, $k_J=k_E=k$
and $B_j=B_e$. Put
\[
          x=1-1/f-1/g,\qquad y=t+w_J=x-w
\]
with $w_J$ the limiting mass. The gap estimate
in Lemma~\ref{lem:fourmate} gives
\begin{equation}\label{eq:silvergapy}
 y<.586s,\qquad y<.344s\quad\text{unless}\quad
             e=j=n-1,\quad N(\alpha)=2 .
\end{equation}
Indeed at unequal gaps use $.293(1+1/u)$, and
at equal gaps use $2/u$ for even gaps and
$2/\sqrt{N(\alpha)u^{n-e}}$ for odd gaps.
Also $s$ is irrational as in that lemma,
so in the ordinary order there must be a second
unbounded moving pair. We have
\begin{equation}\label{eq:silvermass}
     6.32y^2+\rho_i w^2<
            2O+y^2/2+\rho_i w^2\le1/2 .
\end{equation}
Thus $w>1/5$ and $x<.77$. Indeed at $i\ge3$
use $\rho_i\ge.98$, and at index two use
$w\le1/2$, which gives $x<.71$.

The determinant requires $fg$ times the absolute
discriminant of the static factors to be square
at odd $i$, twice a square at even $i$. All
three moving factors are quadratic, even when
$E=J$ since the dimension character itself has
field $K$. For a quadratic static factor at $f=g$
the absolute discriminant is at most $f$ and
divides $2f$.

\subsection{A vanishing condition at four}

Here is a strengthening of the column argument
of Section~\ref{sec:signedcolumn}. We give it in
a form which does not require the fixed pair $I$.

\begin{lemma}\label{lem:silvercolumn}
In Lemma~\ref{lem:signedextra} replace $t_0<1/10$
by $t_0<.147$. Still assume the two numbered
hypotheses. Then eventually $a=2$, and
$U_i=0$ at every signed induction label outside
$P,P',A$. In particular each such signed codegree
has strictly smaller dyadic valuation than $E$.
\end{lemma}

\begin{proof}
Write $J_0$ for the central sign, and
$e_i^-=(e_i-e_{J_0i})/\sqrt2$ on the signed
sector. By the first part of the proof of
Lemma~\ref{lem:signedextra},
\[
        Y=e_P+e_{P'}+\epsilon_L e_L+\epsilon_M e_M ,
\]
where the two extra labels are signed, off
induction and of twist one. The argument up to
this assertion uses only $t_0+1/4<1/2$.

On the diagonal-invariant, twist-square fixed
space the Hermitian parts of $I+V\pm2S$ are
positive semidefinite by Proposition~\ref{li:constant}. Use the two vectors
$(e_P^-+e_{P'}^-)/\sqrt2$ and $e_A^-$.
Writing $t$ momentarily for the actual reciprocal
sum, the plus matrix is
\[
        \begin{pmatrix}
         1+Q_E+2t&\sqrt2\\
         \sqrt2&1+a/2
        \end{pmatrix}.
\]
Indeed $V e_A^-=Y^-/2$ in the minus coordinates,
and $S$ doubles its entries between signed
labels on passing to these coordinates. The first
diagonal entry is strictly below two eventually,
by $|Q_E+t|\le1/\sqrt2+o(1)$ from the plus
difference projection. Hence $a>0$. The minus
matrix gives $a\le2$, so evenness yields $a=2$.

As in Lemma~\ref{lem:signedextra}, $SY=T^2U/4$
is real. Thus on the support of $U$ every twist
has fourth power one. Now
\[
        S(I+V)e_A^-=(1+T^2)Se_A^-
\]
has squared norm two. The coordinates of $Se_A^-$
at the signed twist-one labels, in the minus
basis, are $U_i/4$. Thus the sum of $U_i^2$
over those labels is eight. The vacuum pair
and $A$ already use six. Since $U^tY=2a=4$,
we have $\epsilon_L U_L+\epsilon_M U_M=2$.
This uses the two remaining squares and proves
vanishing. For the valuation apply the principal
central congruence $U_i\equiv E/g_i$ in residue
at two, with $g_i$ the signed codegree.
\end{proof}

\begin{lemma}\label{lem:silverfour}
Under the hypotheses of the proof of
Theorem~\ref{thm:silvergap}, the indicator
evaluation at any signed four is nonpositive.
\end{lemma}
\begin{proof}
As in Section~\ref{sec:signedgold}, a positive
value is two at a rational row. In the case of
two fours their evaluations must then be two
and zero, with distinct residues by
\eqref{eq:fourhalf}. We will verify the hypotheses
of Lemma~\ref{lem:silvercolumn}. This suffices,
since $J$ and $E$ have equal valuations.

If the two static rows have distinct dyadic residues,
the evenness follows from the block sum as in
Section~\ref{sec:signedtwelve} and the square
condition from the odd block size and
Lemma~\ref{lem:signedsquare}. At equal residue
we need only consider $v_2(g)=2$, by
Corollary~\ref{cor:signedsquare} and the parity
argument in Theorem~\ref{thm:signedthreepairs}.
Consequently $g=4h^2\ge36$ for odd $h$, and $i$
is odd by the determinant. Here $v_2(E)>2$.
Otherwise $E,J$ have even index and scale of
valuation two. The fixed pair has odd index
and scale of valuation one. For every one of
these three pairs the vector $p$ in
\eqref{eq:sfourparity} has squared length two
modulo four. Thus none can share the residue
of the four. But $1/4+1/g$ is not dyadically
integral. This proves $v_2(E)>2$ and hence $a$
even by the principal central congruence.

Suppose finally that $r^2\notin4R$ in the notation
of Lemma~\ref{lem:signedsquare}. The block must
have size four. Size two fails by the reciprocal
sum, and size eight by the derivative valuation
as in Corollary~\ref{cor:signedsquare}. In the
ordinary order its four positions are conjugate
under local Galois. In particular it does not
contain the Perron pair. Write $b$ for its limiting
mass. Then $b\ge1-x$. By \eqref{eq:silvermass},
$x\ge13/18$, $\rho_i\ge.98$ imply $y<.2$.
If the four ordinary positions are moving they
consist of two copies of a pair, necessarily
unbounded by irrationality of $s$. Then
\[
       1/2\ge2O+H_T>
         (1-x)^2+6.32 y^2+.98(x-y)^2>1/2
\]
by minimizing first in $y$, then on $13/18\le x<.77$.
If static, their common codegree is fixed since
$b>0$. Thus $b$ is four divided by an integer.
The signed block cannot contain $I$, since this
would give $.8<b=1-y<1$. Hence $b\le1-x+y$.
The other four ordinary positions are two unbounded
pairs, giving
\[
        2O+H_T\ge (1-b)^2+.98(x-y)^2
                    \ge1.98(13/18-.2)^2>1/2 .
\]
This proves the square condition.
\end{proof}

\subsection{The indicator calculation}

Write $a,b$ now for the evaluations at $f,g$,
using their mean in case of a conjugate pair.
Put $z=1-a/f-b/g>0$, as in
Section~\ref{sec:signedtwelve}. We have
\[
    2(a/f)^2+2(b/g)^2+z^2/3\le1,\qquad
            a^2/f+b^2/g+z^2/x\le8 .
\]
Here $f\le8$ and $g\le400$. Indeed if $g>400$
then $x<.77$ requires $f=4$, and $x<.71$ at
index two rules out that index. At $i\ge3$
use $I=(1+u^i)/w>(1+u^3)/\sqrt{.5/.98}>278$,
$z\ge1-\sqrt{8/g}$, and
\begin{equation}\label{eq:silverplus}
      x+z-2/I-2\sqrt{8/I}\le\sqrt{3/2}
\end{equation}
from the plus projection. These bounds are inconsistent.

Use the determinant and parity conditions of
Sections~\ref{sec:signedtwelve} and~\ref{sec:silvergap}.
At $f=5$ the only possibilities are $g=5,10,20$,
and at six they are $6,12$. At a repetition here
neither five nor six allows a quadratic factor
by the determinant and the difference bound,
using also the Gaussian exclusion at six as in
Section~\ref{sec:signedgold}. Five and three are
inert in $K$, so a rational five or six requires
the other rational row as partner at five or
three respectively. Integrality of the sum of
their reciprocals there leaves $5,20$ and $6,12$.

We record a common obstruction for $4,8$, $4,16$
and $8,8$. In a single dyadic block we have
\begin{equation}\label{eq:silverone}
                         O\ge9/128 .
\end{equation}
Indeed all ordinary static codegrees are even,
there is at most one four, and there is no six
by the arguments of Section~\ref{sec:signedtwelve}.
For the rational six use also the congruence of
squared lengths with a rational four or eight
in the signed order. At $8,8$ even if neither
row is rational, a rational ordinary six would
require a single totally ramified partner of
degree seven, impossible. With two moving pairs
their mass is at least $1-1/4-3/8=3/8$ and both are
unbounded. With three it is at least $1-1/4-1/8=5/8$
and $O\ge(5/8)^2/4$ by $1/\rho_1=2$.

\paragraph{Indices through six.}
Use $k_I<5C_i$, $q=Q_I$ and the tests of
Section~\ref{sec:signedfour}. For the unbounded
pairs charge $(z-q)^2/2$ in the sum projection
and $(z-q)^2/y$ in Parseval, and impose
\begin{equation}\label{eq:silverO}
   (y/.586)^2<O\le O_*:=
   \frac12\min_\pm\big(1/2-(\delta_I\pm\epsilon_I)^2
                                -(y\pm(z-q))^2/2\big).
\end{equation}
The calculation in \rankfile{checks/silvergap.py}{\nolinkurl{checks/silvergap.py}} gives
\[
 \begin{array}{cc|cc|c|r}
 f&g&a&b&i&\#(k_I,\chi_I(Z))\\\hline
 4&8&0&4&4&3\\
 4&8&0&4&6&48\\
 8&8&2&4&3&1\\
 8&8&3&3&3&1
 \end{array}
\]
In every row $O_*<.055$ and $O_*\le(y/.344)^2$.
Thus $e=j=n-1$ by \eqref{eq:silvergapy} and the
two unbounded masses are exactly $y/2$ even before
taking limits. Moreover $v_2(k)=v_2(4/y)$ since
$2\Vert C_e$. Impose $k_I\mid k$ at two.
A dyadic block away from $I$ must give a nonempty
sublist of $y/2,y/2,1/f,1/g$ with dyadically
integral sum. The only such sublist left is
$y/2,y/2,1/g$ at $(f,g,i,k_I)=(4,8,6,360)$.
In this case the complement would have $q=w+1/4$
by the block indicator identity, which never holds.
Thus we have a single block, contrary to
\eqref{eq:silverone}.

\paragraph{The tail of indices.}
Here $I>300000$ since $i\ge7$ and
$w\le\sqrt{.5/.98}$. Thus
$y+\delta_I>x-.00001=:L$ and
$|\epsilon_I-q|<.011$. For $0\le r\le1$
average the two signs of \eqref{eq:silverO} with
weights $(1\pm r)/2$. Put $v=1-r^2$ and
$H=5.82+v/2$. Completing squares gives
\begin{equation}\label{eq:silveraverage}
\begin{split}
 1/2 &\ge 2O+v(\delta_I^2+y^2/2)
                    +(z-.011+rL)_+^2/3\\
     &\ge vH L^2/(H+v)+(z-.011+rL)_+^2/3 .
\end{split}
\end{equation}
Indeed after taking out the $v$-terms the
three coordinates sum to $z+\epsilon_I-q+
r(\delta_I+y)$. Then use $2O>5.82y^2$.

One weight suffices here and also in
Section~\ref{sec:silvertwoequal}. In the last line
of \eqref{eq:silveraverage} weaken $L$ to
$x-.000015$ and replace $.011$ by $.015$.
At $r=3/20$ the resulting bound increases with
$x,z$ and exceeds $.503$ at each of the five points
\[
  (1/2,1),\quad(5/8,3/4),\quad(11/16,1/2),
  \quad(25/36,4/9),\quad(3/4,1/5).
\]
Except at $(f,g,a,b)=(4,8,0,4),(4,16,0,10)$,
the pair $(x,z)$ dominates one of these points
coordinatewise, as we now show.

If $f=4$, then $a\le0$, and also $b\le0$ at $g=4$.
For $g\ge32$ use $b^2/g\le8$ to get $z\ge1/2$.
In between, the determinant allows $g=8,9,16,18,25$.
At odd $g$ use $b=1$. At $8,16,18$, respectively,
evenness and $2(b/g)^2<1$, $b^2/g<8$ give
$b\le4,10,10$. At $8,16$ an equality with $a=0$
gives the two exceptions. Otherwise $z\ge3/4,1/2$,
respectively. At $18$ we have $x=25/36$, $z\ge4/9$.

If $f=7$, the determinant and $x<.77$ force $g=7$,
so $x=z=5/7$. For $f=5,6,8$ we have $x\ge3/4$.
At $(5,20)$ use $a=1$, $b\le12$. At $(6,12)$
the two rational rows meet at three as above,
so $a\equiv b\bmod3$. Since both are even,
$z=1-(2a+b)/12$ is a positive multiple of $1/2$.
At $(8,8)$ the sum $a+b$ is even, so $z\ge1/4$.
Finally at $(8,9)$ we have $a\le4$, $b=1$.
This proves the assertion, also checked in
\rankfile{checks/silvergap.py}{\nolinkurl{checks/silvergap.py}}.

Return to $L=x-.00001$. In either exceptional case a single block
is impossible by \eqref{eq:silverone} and the
first line of \eqref{eq:silveraverage} at $r=2/5$.
Indeed replace $2O$ by $\max(9/64,5.82y^2)$ and
$\delta_I$ by $L-y$. The minimum at the crossing
of the two terms of the maximum exceeds $.51$.

Suppose there is a block away from $I$. It contains
one or two unbounded pairs as no nonempty subset
of the two static reciprocals is dyadically integral.
The three plus coordinates have total $A>1.05$
by the estimate in \eqref{eq:silverplus} before
the upper bound. Those in the block have total
twice their mass plus the sum there of
$1/4,(1-b)/g$, by the block indicator identity.

If both pairs belong to this block, the total
there is at most $2y+1/4$. Hence
\[
   1/2\ge5.82y^2+
       \min_{h\le 2y+1/4}\big(h^2/2+(A-h)^2\big).
\]
This is impossible by minimizing the quadratic,
even at $A=1.05$. If just one pair belongs, the
block cannot contain the four alone besides it.
Indeed dyadic integrality would give $v_2(k)=3$
from $2\Vert C_e,C_j$. Then $v_2(y)\ge-1$,
$v_2(w)\ge-2$ by $k_I\mid k$, inconsistent with
$v_2(x)\le-3$. Thus the total in the block is
at most $2p$ where $p<.293s$ is the limiting
mass of the pair. This time
\[
    1/2\ge 23.29 p^2+
        \min_{h\le 2p}\big(h^2+(A-h)^2/2\big),
\]
again impossible even at $A=1.05$. This completes
the proof of Theorem~\ref{thm:silvergap}.
\hfill$\square$

\begin{corollary}\label{cor:unitgcd}
Apart from finitely many rank-eight rings, the field
of $D$ is $\Q(\sqrt5)$ or $\Q(\sqrt2)$ and both
orders are commutative, each with at least two
rational formal codegrees counted with multiplicity.
Up to finitely many exceptions a realization
without a pseudo-unitary Galois conjugate has
field $\Q(\sqrt2)$ and admits no spherical structure.
\end{corollary}
\begin{proof}
Use Theorems~\ref{thm:overview}, \ref{thm:nonsimple},
\ref{thm:fourfinite}, \ref{thm:highfinite},
\ref{thm:highpu}, \ref{thm:signedtwelve},
\ref{thm:sphericalfinite} and~\ref{thm:goldgap},
together with Corollary~\ref{cor:signedcomm}.
\end{proof}
\section{A four and three unbounded pairs at eight}
\label{sec:silverfour}

We continue at discriminant eight, retaining the
notation of Section~\ref{sec:silvergap}, but now
with all three signed pairs unbounded. We will
use the vanishing of Lemma~\ref{lem:silvercolumn}
also on the ordinary side of the center.

\begin{theorem}\label{thm:silverfour}
Apart from finitely many rank-eight Grothendieck
rings with dimension field $\Q(\sqrt2)$, a
realization without a spherical structure has
nonpositive evaluation of $Z$ at every signed
character of formal codegree four.
\end{theorem}

Suppose to the contrary that we have an infinite
sequence of distinct rings with such a positive
evaluation. Use Theorems~\ref{thm:signedthreepairs}
and~\ref{thm:silvergap} to take the three signed
pairs unbounded and let $f=4\le g$ be the two
static codegrees. Write $A$ for the four-label
of positive evaluation. As in
Section~\ref{sec:signedgold}, its evaluation is
two and it is rational. When $g=4$ the other
evaluation is zero and the residues are distinct.

Put $b$ for the evaluation at $g$, and set
\[
            x=3/4-1/g,\qquad z=1/2-b/g .
\]
We use limits as before. The three plus coordinates
have sum $x+z$, so $(x+z)^2\le3/2$ by
\eqref{eq:sfourtests}. Thus $g$ stays bounded,
since otherwise $b/g\to0$ by Parseval and the sum
tends to $5/4$. As in Section~\ref{sec:signedgold},
the determinant requires $g$ square or twice
a square. Indeed a quartic character field at a
repeated pair is abelian and contains $K$. It is
biquadratic with square discriminant or cyclic
with discriminant square class that of $K$.

\subsection{The two sectors of the four-column}

We first verify the two hypotheses of
Lemma~\ref{lem:silvercolumn}. For the square
condition the argument of
Section~\ref{sec:signedtwelve} applies unless
$g=4h^2$ with odd $h>1$ and the dyadic residues
agree. In this case the block cannot have size two
by the reciprocal sum, or eight by the derivative
bound there. If the square condition fails,
Lemma~\ref{lem:signedsquare} therefore gives a
size-four block of conjugate positions in the
ordinary order. Write $m$ for its limiting mass.
In the signed order its complement consists of
two moving pairs. By the block indicator identity
of Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, their limiting
plus coordinates sum to $2(1-m)$. Hence
\[
                    2O+2(1-m)^2\le1/2
\]
and $m>1/2$. The four conjugate positions do
not include $D$, so $m<1$. If static their
common codegree could only be six by evenness.
A six cannot have this field by the argument
of Section~\ref{sec:signedtwelve}. If moving,
they are two copies of a pair. At index at least
two, also allowing an unbounded pair, we get
$2O\ge8m^2/9$, impossible in the display.
At index one, $m=4/k_F$ and $k_F$ is even,
forcing $k_F=6$. But then $v_2(F)=3/2$, equal
to the valuation of the different of $K$. This
is impossible by the conductor formula, since the
local degree-four extension is totally ramified
and the different increases strictly.

The same parity argument as in
Section~\ref{sec:signedtwelve} gives $8S_{AA}$
even except possibly at a common residue with
$v_2(g)=2$. In this case suppose $v_2(E)=2$.
Each moving pair then either has even index with
scale of valuation two or odd index with scale of
valuation one, by the different and divisibility
by $E$. In the first case its mass has valuation
$-1$, and in the second case it is integral at two.
The static sum $1/4+1/g$ has valuation $-1$.
The four-block must therefore contain an odd
number of pairs of the first kind, counting the
positions by dyadic inertia. At least one comes
from a quadratic local factor, since a degree-four
local factor contains two pairs of the same kind.
Over $K$ completed at two its row has the form
$p+\sqrt2 v$ with integral $p,v$. Its norm paired
with the conjugate is zero by orthogonality,
using the dual involution on the second row.
Consequently the sum of $p_Xp_{X^*}$ is half
the rational part of the codegree, two modulo
four. But in the four-block $p$ reduces to the
rational four-row, so this sum is zero modulo
four, also on pairing dual columns. This proves
$v_2(E)>2$ and gives evenness by the principal
central congruence.

We now have the conclusion of
Lemma~\ref{lem:silvercolumn}. In particular the
signed column on induction has entries $1,1,2$
at $P,P',A$ and zero elsewhere. By the block
sums these three labels are in the same dyadic
block.

\begin{lemma}\label{lem:fourordnorm}
One has $U_O=1$ at the ordinary Perron label,
and $v_2(E)=v_2(D)$. In the limit $t\le s/u$.
\end{lemma}
\begin{proof}
In this proof only let $O,O'$ denote the
ordinary Perron labels. The ordinary sector of
$U=8Se_A$ has squared norm $32$. Its first twist
moment with weights $U_i^2$ is $8U_A=16$, by
$STS=T^{-1}ST^{-1}$ and cancellation of the
signed terms under the central sign $J_0$.
Its second moment is zero. Indeed it is zero on
the full column by $Y_A=0$, and zero on the
signed sector by the calculation of
Lemma~\ref{lem:silvercolumn}. All twists on the
support are fourth roots. Thus the ordinary mass
at twist one is sixteen and that at $-1$ is zero.

The entries $U_O=U_{O'}$ are positive integers
by evaluation of the forgotten Perron label
at $A$. The two $J_0$-translates have their
negatives at the same twist. This leaves one or
two for the common value. At two they use all
the ordinary twist-one mass. In the folded
coordinates of \cite[\S2.3]{R7} this gives
\[
      S(I+V)e_A^+=(1+T^2)S e_A^+=e_O^-+e_{O'}^- .
\]
Indeed the coordinates of $S e_A^+$ on ordinary
minus axes are $U_i/4$. Apply $S$ once more.
On the signed induction axes the resulting left
side $e_A^++V e_A^+$ is supported on $A,P,P'$.
But the right side has strictly positive coordinates
on every such axis, by total positivity of the
two Perron columns \cite[Lemma~2.1]{R7}.
Therefore $U_O=1$.
The principal central congruence gives that
$\alpha=E/D$ is a dyadic unit. Hence $n-e$
is even, and $\alpha'\ge u$ as asserted.
\end{proof}

\subsection{Using the two extra labels}

Return to $O$ for the ordinary energy. We again
use the two labels $L,M$ from
Lemma~\ref{lem:signedextra}. Its conclusion about
their conjugate entries holds here too. Indeed by
the equality case in Lemma~\ref{lem:silvercolumn}
one has $U_i=\epsilon_i$ at these two labels.
The character value $S_{A,i}/S_{P,i}$ thus gives
$1/(4q_i)$ integral for $q_i=2S_{P,i}$. The proof
of Lemma~\ref{lem:signedextra} shows that the
smaller absolute value tends to zero, using
irrationality of the limiting ratio $s/t$.
A rational $q_i$ has absolute value at most
$1/4$, so the two signed entries must eventually
be conjugate and irrational.

Write $p$ for the limiting mass of one of the
two supplementary signed pairs. Use $r\in[0,1]$,
and average the two signs in the difference
projection with weights $(1\pm r)/2$, as in
\eqref{eq:silveraverage}. Include the projection
onto $(\epsilon_L e_L-\epsilon_M e_M)/\sqrt2$.
The diagonal action preserves $Y$ and permutes
$\epsilon_L e_L,\epsilon_M e_M$ as it permutes
$\epsilon_L q_L,\epsilon_M q_M$.
Their difference therefore has the quadratic
character of $K$. Its coordinate from $2S$ on the
normalized vacuum difference has limiting
absolute value $1/2-t$. After completing squares
we can drop the unknown second-indicator part on
this new axis, retaining its first square with
factor $1-r^2$. Thus
\begin{equation}\label{eq:silversplit}
 \begin{split}
 1/2&\ge 2O+(1-r^2)\big((1/2-t)^2+t^2+p^2+
                  (x-t-p)^2\big)+C,\\
 C&=(z+rx)^2/3,\qquad 2O\ge 67.8t^2 .
 \end{split}
\end{equation}
Here $C$ is the lower bound for
$\sum_F(Q_F+rw_F)^2$. At $r=0$, dropping $C$
and minimizing gives $g<36$. Indeed
\[
   x^2/2+1/4-(1+x)^2/(4\cdot70.3)>1/2
                               \quad(x\ge13/18).
\]

At $g=4,8,9,16,18,25,32$ use the bounds
\[
 z>0,\qquad 2(b/g)^2+z^2/3\le1/2,\qquad
                b^2/g+z^2/x\le7 .
\]
The last two inequalities are the sum projection
and Parseval, with Cauchy--Schwarz on the moving
pairs. If $z=0$ the sum projection is saturated
on the two static labels. Applying $S$ at the vacuum
as in Lemma~\ref{lem:fourlarge} gives
$t=1/4+1/g$, impossible since $t<.147$.
The file \rankfile{checks/silverfour.py}{\nolinkurl{checks/silverfour.py}} minimizes
\eqref{eq:silversplit} over $p,t$, at
$r=0,1/50,\ldots,1/2$. It leaves
\[
 (g,b)=(4,0),(8,2),(16,6),(18,6),(18,8),(32,14)
                    \qquad\text{and}\qquad O<1/16 .
\]
To test an additional lower bound $O\ge B$, use
$2O\ge6B/5+(2/5)67.8t^2$.

There must be more than one dyadic block.
Indeed in a single block there is at most one
ordinary four, no ordinary six and all ordinary
statics are even, as in \eqref{eq:silverone}.
At least one supplementary ordinary position
is unbounded by Proposition~\ref{prop:vanobstruction}.
With a single moving pair $s\ge1-1/4-4/8=1/4$.
With two moving pairs and one bounded we have
$O\ge(1-1/4-2/8)^2/3$, and with three moving
pairs $O\ge(5/8)^2/5$. Together with
\eqref{eq:silverone} for two unbounded pairs
this contradicts $O<1/16$.

The block of $E,A$ contains a second moving pair.
Otherwise $Q_E\le t-1/4$ by its indicator sum,
using the distinct residues at two fours.
But $x+z\ge3/4$, and
\[
      67.8t^2+(2t-1/4)^2+(1-2t)^2/2>1/2 .
\]
Here $t\le\sqrt{O}/u<.043$. The row at $g$
cannot form a block by itself. Thus outside the
block of $E,A$ there is exactly one block, with
one moving pair, of mass say $p$. Use the stronger
bound in \eqref{eq:silversplit}
\[
    C=((1+r)p-h)^2+(z-p+h+r(x-p))^2/2
\]
where $h=(b-1)/g$ if $g$ is in this block,
zero otherwise. Indeed the indicator sum on this
pair is $p-h$. The same quadratic test leaves
only $g$ in the outer block and
\begin{equation}\label{eq:silverlast}
 (g,b)=(8,2),(16,6),(18,6),(18,8),\qquad O<.032 .
\end{equation}

\subsection{The ordinary blocks of sizes five and three}

In \eqref{eq:silverlast} the ordinary blocks
have sizes five and three. All static codegrees
are even. In a block containing a signed row of
length divisible by four a rational ordinary
length is divisible by four. Again the sixes are
rational by the argument of
Section~\ref{sec:signedtwelve}. Thus there is
at most one four in each block, and for $g=18$
the block of size three has no four and at most
one six.

If $g=18$, with one moving pair this gives
$s\ge1-1/4-1/6-3/8=5/24$ as there is also an
unbounded static position. With two, use
$O\ge(1-1/4-1/6-2/8)^2/3$. With three use
$O\ge(1-1/4-1/6)^2/5$. These all contradict
\eqref{eq:silverlast}.

Let $g=8$ or $16$. There are no sixes. With
three moving pairs $O\ge(1/2)^2/5$. With two
moving pairs of which one is fixed,
$O\ge(1-2/4-1/8)^2/3$. With two unbounded pairs
the remaining four positions must be $4,4,8,8$,
since their mass is greater than
$1-\sqrt{2\cdot.032}$. With just one moving
pair there must be five bounded static rows of
mass greater than $1-\sqrt{.032}$. This leaves
\[
   (4,4,8,8,8),\ (4,4,8,8,10),\
   (4,4,8,8,12),\ (4,4,8,8,14),\ (4,4,8,10,10).
\]
A rational ten or fourteen is impossible by the residue
condition. A pair of tens could have absolute
discriminant four or five by the different and
difference bound. The Gaussian case fails by
the odd squared norm of the difference divided
by $2\mathrm i$ on dual columns. At five the
difference divided by $\sqrt5$ has squared norm
four. Both rows have rational dyadic residue
since both blocks have rational residue, so this
difference vector is even by
Frobenius conjugacy at the inert prime two. It would be supported
at a single entry, contradicting orthogonality
to the Perron row.

In particular there is an ordinary four in each
block. The Perron pair is in the block of size
five. Indeed the ordinary entries of $U$ on
induction have squared sum at most eight by the
proof of Lemma~\ref{lem:fourordnorm}. They sum
to four on the block of size five containing $A$,
and zero on the other. If the Perron pair were
on the latter, the two ones would force at least
four more squares on the third entry. This leaves
at most two squares for five integers of sum four.

It follows that in the two-pair case the block
of size five consists of the Perron pair and
$4,8,8$. Otherwise the size-three block would
have mass $1/2$, impossible. But $4,8,8$ requires
$v_2(s)=-1$ by block integrality, using the actual
$s=C_n/k_D$. This gives $v_2(D)\le 5/2$ since
$2\Vert C_n$. This is impossible by
Lemma~\ref{lem:fourordnorm} and $8\mid E$.

In the single-pair case let $h$ be the unbounded
static codegree. The size-three block must contain
$4,8,h$. Indeed $4,8,8$ and $4,8,12$ are not
integral at two and $1/4+1/12$ is already integral
there. Thus $v_2(h)=3$. We just excluded $4,8,8$
beside the Perron pair, leaving $4,8,12$. Then
$v_2(s)=-3$, giving $v_2(k_D)=4$. By the determinant
\[
                8B_n\cdot4^2\,8^2\,12h
                   \quad\text{is a square}.
\]
All static rows are rational, the two eights
having distinct residues. Thus $n$ is even and
$v_2(E)=v_2(D)=4$. In the signed block of size
five, the mass $C_e/k$ at $E$ has valuation
$-3$ and the four has valuation $-2$ on its
reciprocal. Therefore the remaining moving pair
has mass of valuation $-3$. Its scale is divisible
by sixteen, contradicting the strict inequality in
Lemma~\ref{lem:silvercolumn}. This proves
Theorem~\ref{thm:silverfour}.
\hfill$\square$%

\section{Matching orders of the translated unit}
\label{sec:silverorder}

\begin{theorem}\label{thm:silverorder}
Fix a bound $M$. There are only finitely many
rank-eight Grothendieck rings of complex fusion
categories with a realization without a pseudo-unitary
Galois conjugate in which at most one ordinary
irrational pair has larger member greater than $M$.
\end{theorem}

This time the comparison between the two orders
will take place at large odd primes. For the
translated unit $W$, a residue of the Perron
eigenvalue which can be matched only by itself
or by a static row puts the order of $u$ modulo
the prime among the divisors of $2n$. A signed
eigenvalue has index $e=n-h$ with $h$ fixed and
positive. We use both the amount of cancellation
required at that eigenvalue and the sizes of the
scales that could provide it.

\subsection{Positive limiting masses}

As before assume a sequence of distinct rings.
By Corollary~\ref{cor:unitgcd} and
Theorems~\ref{thm:signedthreepairs} and
\ref{thm:silvergap} we have $K=\Q(\sqrt2)$
and three signed pairs $E,J,L$ with unbounded
larger members. Use $n,e,j,l$ for the indices
of $D,E,J,L$, with $n-e=h$ fixed positive.
Recall that $k=k_E$, that $k/k_D$ is fixed and
that $t$ has positive limit. Thus, with natural
logarithms and $c_0=(\log u)/2$,
\[
                    \log k=c_0 n+O(1).
\]
This subsection makes no assumption about the
number of unbounded ordinary pairs.

\begin{lemma}\label{lem:silverpositive}
Both supplementary signed masses have positive
limits on any convergent subsequence. In particular
\[
   \log k_J=c_0 j+O(1),\qquad
   \log k_L=c_0 l+O(1).
\]
\end{lemma}
\begin{proof}
Otherwise write $f\le g$ for the static codegrees,
$x=1-1/f-1/g$ for the limiting mass on the three
pairs, and $a,b$ for the two static evaluations
as in Section~\ref{sec:signedtwelve}. Use zero
reciprocals and zero indicator ratios at unbounded
static entries. The two remaining moving pairs
must account for $x$ and $1-a/f-b/g$ in the limit,
by Parseval. As in \eqref{eq:signedtwocost},
\[
     2(t/.293)^2+t^2+(x-t)^2\le1/2,\qquad
                   1+x-a/f-b/g<1 .
\]
These imply $x<.722$ and $a/f+b/g>x$.
The static list and determinant argument of
Section~\ref{sec:signedcolumn} applies, since
here too the determinant requires $fg$ square or
twice a square when $f<g$. This includes a
possible quartic factor as in
Section~\ref{sec:silverfour}. The argument gives
a four with positive indicator evaluation, contrary
to Theorem~\ref{thm:silverfour}. The logarithms
follow from the scale formula.
\end{proof}

\subsection{A local comparison}

Now assume that only the ordinary Perron pair
has unbounded larger member among the ordinary
moving pairs. For all but a fixed finite set of
primes $p$ dividing $k$, we have
\begin{equation}\label{eq:silver2n}
                       u^{2n}\equiv1\pmod p .
\end{equation}
Indeed in the ordinary order take the unit
coefficient of $(W-1)(W-u^{-n})$, clearing any
bounded moving denominators. This leaves
$(u^n-1)(u^n-u^{-n})/D$ up to a bounded denominator.
Exclude the ramified prime and the fixed factors
of $k/k_D$. Since $u$ has norm one, at a split
prime the congruence at either place implies that
at both. At each fixed prime the valuation of $k$
is $O(\log n)$ by interpolation as in the proof of
Lemma~\ref{lem:vansmall}. Thus we can discard any
fixed finite set of primes at logarithmic cost
$O(\log n)$ in $\log k$.

Work at one such remaining prime and put
$N=v_p(k)$. By \eqref{eq:silver2n}, $u^e$ is
distinct in residue from $1,u^{-e}$ after
excluding the fixed divisors of $u^{2h}-1$.
If several pairs have index $e$, group them
on the larger side. Their reciprocal sum there is
a positive integer multiple of $1/E$ with bounded
multiplier, since $k/k_F$ is integral and
$w_F=(k/k_F)t$ for such pairs. We can therefore
exclude the primes of the multiplier too.

For each remaining supplementary pair of index
$z\in\{j,l\}$, counted with multiplicity, put
\[
     b_z=v_p(k_F),\qquad
     d_z=v_p\big((u^e-u^z)(u^e-u^{-z})\big).
\]
At a repeated index use its own scale at each
position. The valuation is independent of the
place at $p$. We have
\begin{equation}\label{eq:silverlocal}
          N\le\sum_z\min(b_z,d_z),\qquad
          N\le\max_z b_z .
\end{equation}
For the first inequality choose any sublist and
multiply the polynomial $(W-1)(W-u^{-e})$ by
$(W-u^z)(W-u^{-z})$ at every chosen index.
In the signed unit coefficient the grouped term
has valuation $-N+\sum_{\rm chosen}d_z$.
The remaining terms have valuations at least
$-b_z$. Thus $N$ is at most the sum of the
chosen $d_z$ plus the maximum of the unchosen
$b_z$ and zero. Replacing the maximum by a sum and
choosing the smaller cost proves the first
inequality. The empty choice gives the second,
with empty maximum taken as zero.

\subsection{The possible common divisors}

Let $A_z$ be the sum over the retained primes of
$\min(b_z,d_z)\log p$. Pass to subsequences with
the ratios $z/n$ and $A_z/(c_0 n)$ convergent.
We claim that
\begin{equation}\label{eq:silverhalf}
             \lim A_z/(c_0 n)\le1/2 ,
\end{equation}
with equality requiring $z=n/2\pm h$ eventually.

Indeed one bound for $A_z$ is $\log k_F$.
For the other bound set $a_\pm=\gcd(2n,e\pm z)$
with positive gcd. The index $e$ has already
been removed. Outside the discarded primes every
divisor contributing to $d_z$ divides
$u^{a_+}-1$ or $u^{a_-}-1$. Moreover the excess
valuation in each factor is at most
$v_p((e\pm z)/a_\pm)$ by the binomial expansion
at an odd unramified prime. Since
$|N_{K/\Q}(u^a-1)|<u^a$ and divisibility is at
both places or at the inert prime, this gives
\[
    A_z\le c_0(a_++a_-)+O(\log n).
\]
If both gcds are $o(n)$ we are done. Otherwise,
on a further subsequence, $e\pm z$ for one sign
is a fixed rational multiple of $n$ with bounded
denominator. The other gcd is bounded since
$e=n-h$ and $h\ne0$. Therefore
\[
       z=(a/b)n\pm h,\qquad
                 0\le a/b\le1,\quad (a,b)=1 .
\]
The endpoint zero gives $\log k_F=o(n)$,
and one would give $z=e$ or $z>n-1$.
For $0<a<b$ the large gcd is
$(n/b)\gcd(2b,b\pm a)$. Thus the limit in
\eqref{eq:silverhalf} is at most
\[
                   \frac{\min(a,\gcd(2b,b\pm a))}{b}.
\]
The gcd is one or two, and is one for $b=3,a=2$.
The only way to reach $1/2$ is $a=1,b=2$.

By the first bound of \eqref{eq:silverlocal}
both supplementary pairs must therefore be
present in the comparison and both reach equality.
For both indices the large gcd is $n/2$. In
particular, summing the maximum of the two $d_z$
times $\log p$ over the retained primes costs
at most $c_0 n/2+O(\log n)$, using the same
binomial argument with this common exponent.
On the other hand the second bound of
\eqref{eq:silverlocal} implies
\[
   \sum_p\min(b_j,b_l)\log p
       \le \log k_J+\log k_L-\log k+O(\log n)
       =O(\log n)
\]
on these primes. Since
$\sum_z\min(b_z,d_z)\le \max_z d_z+\min_z b_z$
for two terms, this contradicts
$\log k=c_0n+O(1)$. Theorem~\ref{thm:silverorder}
follows.
\hfill$\square$%

\section{Separation of the signed scales}
\label{sec:silverscale}

\begin{theorem}\label{thm:silverscale}
Consider an infinite sequence of distinct rank-eight
Grothendieck rings with specified realizations having
no pseudo-unitary Galois conjugate. After passing to
a subsequence, the signed order has two fixed
rational codegrees and three pairs of positive
limiting mass in $\Q(\sqrt2)$. Write $e,j,l$ for
the three indices with $e$ that of $E$. Then for
some $\delta>0$, eventually
\[
  \delta n\le j,l\le e-\delta n,\qquad
  n\le j+l+O(1),\qquad
    \tfrac12(e-j)-O(1)\le e-l\le2(e-j)+O(1).
\]
\end{theorem}

We continue in the setting of
Section~\ref{sec:silverorder}, with the ordinary
order now having at least two unbounded pairs.
First we use the two signs of the difference
projection to separate the norm of $E$ from
the two other norms. An odd number of character
rows in a local block will then give a square
condition on $k$.

\subsection{A bound on two masses}

Write $4\le f\le g$ for the two signed static
codegrees, $a,b$ for their evaluations on $Z$
as in Section~\ref{sec:signedtwelve}, and
\[
               x=1-1/f-1/g,\qquad z=1-a/f-b/g .
\]
Again use limits. The three signed plus coordinates
have sum $x+z\le\sqrt{3/2}$, so $f$ is bounded by
Parseval. In fact $g$ is bounded as well.
Suppose otherwise. Then $f$ gives a rational
character, and $a/f\le1/\sqrt2$. Hence
$1/f+a/f\ge 2-\sqrt{3/2}$ requires $f\le14$.
Use one at odd $f$, a nonpositive value at four
by Theorem~\ref{thm:silverfour}, and even values
otherwise. Only $f=6,a=4$ remains.

Here $x+z=7/6$ and $O\le5/216$. The dyadic
block of $E$ contains another moving pair.
Otherwise its plus coordinate $p$ is at most
$2t$ by the block indicator identity, even if the
unbounded row at $g$ is present. But
\[
         2(t/.293)^2+p^2+(7/6-p)^2/2\le1/2
\]
is impossible for $p\le2t$. The six requires a
single totally ramified partner and cannot form
a block just with $g$ by the indicator identity.
It cannot share the block of $E$, since the latter
contains the dimension factor and another pair.
Thus the six and the last pair form a block of
size three. There is no room for another block
except possibly an isolated $g$. In the ordinary
order there is at most one four, since there is
none on the six-block by the squared length
modulo four. Any odd codegree is unbounded by
dyadic transfer. Thus four ordinary static rows
leave at least $1-1/4-3/6=1/4$ for the two
unbounded pairs, giving $O\ge1/32$. With three
moving pairs we have $O\ge(1-1/4-1/6)^2/4$.
Both estimates contradict the bound just obtained.

In particular we may fix $f,g$ and $a,b$, and
$z>0$ by the sum projection and its saturation
argument. For either supplementary signed pair,
say $J$, put $y=t+w_J$. For $0\le r\le1$ let
$v=1-r^2$. Averaging the difference bounds with
weights $(1\pm r)/2$ gives
\begin{equation}\label{eq:silvery}
       1/2\ge 2O+v\big(y^2/2+(x-y)^2\big)+(z+rx)^2/3 .
\end{equation}

\begin{lemma}\label{lem:silvernorm}
One has $t+w_J>.344s$ in the limit. Eventually
$N(E)\ne N(J)$ and $N(E)\ne N(L)$.
\end{lemma}
\begin{proof}
If $y\le\gamma s$, then \eqref{eq:silvery} gives
\begin{equation}\label{eq:silverprice}
        v x^2\frac{2+v\gamma^2/2}{2+3v\gamma^2/2}
                    +(z+rx)^2/3\le1/2 .
\end{equation}
Use $\gamma=.586$ first. Already $r=0$ requires
$x<.762$. At $f>4$, the determinant leaves
$5,5$, $5,10$, $5,20$, $6,6$, $6,12$, $7,7$ and
$8,8$. Use $fg$ square or twice a square at
distinct positions. At $7,7$ both evaluations
are one, contrary to $x+z\le\sqrt{3/2}$.
At $5,5$ the determinant and the difference bound
$|\Delta|\le5$, $|\Delta|\mid10$ exclude a
quadratic factor. The two rational rows would
have to accompany each other at the inert prime
five, whereas $2/5$ is not integral there.
At $5,10$ and $6,6$ use the inert primes as in
Section~\ref{sec:silvergap}. At the latter a
Gaussian factor again fails by its difference
and no other quadratic discriminant is possible.
In all other cases $x=3/4$ and $z\ge1/6$ by
parity, integrality of the mean at eight and
$2(a/f)^2+2(b/g)^2+z^2/3\le1$. This contradicts
\eqref{eq:silverprice} at $r=.18$.

At $f=4$ we have $a\le0$, and $b\le0$ too if
$g=4$, by Theorem~\ref{thm:silverfour}. Thus $g<36$ by
$x+1-\sqrt{8/g}\le\sqrt{3/2}$. Check $g$ square
or twice a square with the same sum bound and
$a^2/f+b^2/g+z^2/x\le8$. This leaves
\[
        (g,a,b)=(8,0,4),(16,0,8),(16,0,10),(18,0,10).
\]
The second and fourth fail \eqref{eq:silverprice}
at $r=.4$. With $\gamma=.344$ the first and
third fail at $.46,.32$ respectively. This proves
the strict bound on $y$.

If the norms agree, $k_J=k$ and $B_j=B_e$, hence
$y<.586s$. Thus we are left with $g=8$ or $16$
and the indicated evaluations $4,10$ respectively.
The argument at the end of
Section~\ref{sec:silvergap} now applies to the
block or blocks away from $L$, using zero error
in the limiting plus sum and taking $L$ in place
of the fixed pair there. Explicitly, a block
away from $L$ containing both $E,J$ has plus
sum at most $2y+1/4$. One containing just one
of them cannot include the four alone besides
it, since then $v_2(k)=3$ while $v_2(x)\le-3$,
$v_2(y)\ge-1$ and $v_2(w_L)\ge-2$ before taking
limits. Thus its plus sum is at most $2p$ for
its moving mass $p<.293s$. Both contradict the
two quadratic bounds there with total greater
than $1.05$. In a single block use
\eqref{eq:silverone} and \eqref{eq:silvery}
at $r=2/5$, as in \eqref{eq:silveraverage}.
This proves the norm assertion.
\end{proof}

\subsection{A square at the large primes}

Put
\[
   a_J=k/k_J,\quad a_L=k/k_L,\qquad
   m_F=N(E/F)=a_F^2 B_e/B_i\quad(F=J,L)
\]
where $i$ is the index of $F$. There is a fixed
positive integer $C$ with
\begin{equation}\label{eq:silverdiv}
       (a_J,a_L)\mid C,\quad
       a_L\mid C(m_J-1),\qquad a_J\mid C(m_L-1).
\end{equation}
For the first use the unit coefficient of
$(X-X^\sigma)(X-\alpha')$ in the signed order
as in Lemma~\ref{lem:fourmate}. After clearing
the two static positions the first pair contributes
$(\alpha-\alpha')^2/E$ and the other two have
denominators dividing $2k_J,2k_L$ respectively.
For the second use the two-pair determinant in
that lemma with multiplier $C_1 k_L$, where $C_1$
clears the static rows and the factor $P_l$ by
$P_l\mid2$. This gives
$k\mid C k_L(m_J-1)$. Interchange the two pairs
for the last assertion.

Suppose either $a_F$ stays bounded. Then both
do, by Lemma~\ref{lem:silvernorm} and
\eqref{eq:silverdiv}. We may fix them, and also
the differences $e-j,e-l$ by
Lemma~\ref{lem:silverpositive}. We claim that
$k$ is a square times one of finitely many integers.
To see this work at a prime $p\mid k$ outside
a fixed finite set and pass to an unramified
extension at $p$ splitting $K$ and the fixed
static factors. We need not split a possible
quartic field of a repeated supplementary pair.

Let $B$ be the local block of the dimension
character, over the integers of the unramified
extension splitting $K$. It does not meet the
static positions, whose fixed codegrees are
units at $p$ and whose fields may be split as
well. It contains at most one member of each
moving pair. Indeed $X,X^\sigma$ at the dimension
character have distinct residues $\alpha,\alpha'$.
The values at another member must have the same
ordered residues, and the other member interchanges
these two values. For a quartic field the two
positions at the same codegree have identical
evaluations of $X,X^\sigma,W$ in $K$, so are
counted with their multiplicities.

For any two positions in $B$ the ratios $F/F'$
are congruent by $W$. The block has integral
reciprocal sum by taking the unit coefficient of
its idempotent. Thus there is a position besides
the dimension character. Moreover if there were
only one other, of codegree $F$, then
\[
           E/F\equiv-1,\qquad (E/F)^2\equiv m_F
                  \qquad\text{in residue}.
\]
This is impossible after excluding the fixed
prime divisors of $m_F-1$. Thus there are exactly
three positions, one from each pair.

To apply the determinant formula we check
unramifiedness in the possible quartic case.
At a repeated supplementary codegree the three
positions would have codegrees $E,F,F$. Thus
$1+2E/F$ vanishes in residue, forcing
$4m_F\equiv1$, again impossible for large $p$.
So this case has no such prime divisor of $k$.
Otherwise the block is split over the unramified
extension. The pairing $\tau_T(xy)$ is unimodular
there. In the three scalar coordinates its
determinant has valuation $-3v_p(k)$, since
each of the three codegrees has valuation $v_p(k)$.
A change of basis alters this by an even integer.
This proves the claim.

Fix the square class and write $k=d b_0^2$ with
$d$ fixed squarefree. The reciprocal sum is
\[
             xk=C_e+a_J C_j+a_L C_l .
\]
Since the gaps are fixed, after fixing parities
the right side equals $\Tr(\xi)$ with
$\xi=c_1 P_e$ for a fixed totally positive
$c_1\in K$. Indeed $C_i=\Tr(P_i/B_i)$ and each
ratio $P_i/P_e$ is fixed. The norm of $\xi$ is
therefore fixed and nonzero. With a fixed
denominator cleared, we have integral points on
\[
          x^2d^2 b_0^4-8y_0^2=4N(\xi),
                 \qquad y_0=(\xi-\xi')/\sqrt8 .
\]
The quartic has four distinct roots, so the
smooth projective completion has genus one.
Siegel's theorem \cite{SiegelZ} contradicts
$k\to\infty$. Thus both $a_J,a_L$ tend to infinity.

\subsection{A linear gap}

By Lemma~\ref{lem:silverpositive},
\[
        \log a_J=c_0(e-j)+O(1),\qquad
        \log a_L=c_0(e-l)+O(1).
\]
The gcd in \eqref{eq:silverdiv} and $a_J,a_L\mid k$
give $n\le j+l+O(1)$. The last two divisibilities
there give both bounds comparing the gaps in
Theorem~\ref{thm:silverscale}. It remains to show
that $H=\max(e-j,e-l)$ grows at least linearly
with $n$, since then both gaps do, and the lower
bound on $j+l$ gives the two individual lower
bounds.

Both gaps tend to infinity. Write $\mathcal I$
for the set of distinct indices among $j,l$ and
$A_i$ for the sum of the corresponding $a_F$
at each such index. Put $U=u^e$, $U_i=u^i$.
Choose a fixed positive integer $C$ clearing
the static positions and put
\[
  \Gamma=C(\alpha-\alpha')
        \prod_{i\in\mathcal I}(U-U_i)
        \prod_{\substack{i,j_0\in\mathcal I\\i<j_0}}
                      (U_i-U_{j_0}) .
\]
This is nonzero and $\log |N(\Gamma)|=O(1+H)$,
by removing powers of $u$ from the differences.

Work at any prime over $p\mid k$ and denote its
valuation by $\nu$, normalized at $p$. Write
$b=\nu(\Gamma)$ and $N_0=v_p(k)$. We claim
\[
    N_0\le 10b+
       \sum_{i\in\mathcal I}v_p\big(A_i^2 B_e/B_i-1\big).
\]
Here $A_i^2 B_e/B_i$ is an integer greater than
one eventually, by divisibility and $A_i\to\infty$.
Suppose $N_0>10b$. Then $\nu(U-U^{-1})\le b$.
Indeed otherwise $\nu(U-U_i^{-1})=\nu(U-U_i)$
for each $i$, and
\[
    C\,\tau_T\left((X-\alpha')
        \prod_{i\in\mathcal I}(W-U_i)(W-U_i^{-1})\right)
\]
has just the dimension term besides integral
terms. Its numerator has valuation at most $2b$,
contrary to $\nu(E)\ge N_0$.

At most one index $i$ has $\nu(U-U_i^{-1})>b$
by the last product in $\Gamma$. There must be
one, since otherwise the same interpolation
with $W-U^{-1}$ in place of $X-\alpha'$ costs
at most $5b$. Take this exceptional index and
put $Z_0=U_i^{-1}$. Let $G(W)$ be $C$ times
the product of the linear factors vanishing at
$U^{-1}$, all $U_d$ for $d\in\mathcal I$ and
all $U_d^{-1}$ other than $Z_0$. Thus
$\nu(G(U))\le5b$. The unit coefficient of
$G(W)(W-Z_0)$ gives $\nu(U-Z_0)\ge N_0-5b$.
The one of $G(W)$ gives
\[
       \nu\left(G(U)+R G(Z_0)\right)\ge N_0,\qquad
                R=A_iP_e/P_i' .
\]
Since $R$ is integral and
$G(U)-G(Z_0)$ is divisible by $U-Z_0$,
we obtain $\nu(1+R)\ge N_0-10b$.
Now $R^2=(A_i^2 B_e/B_i)U/Z_0$, which proves
the claim.

Summing the claim with weights $\log p$ gives
$\log k=O(1+H)$ by the norm bound for $\Gamma$
and the scale estimates. This proves
Theorem~\ref{thm:silverscale}.
\hfill$\square$%

\section{Two large ordinary pairs and their indices}
\label{sec:silverlines}

\begin{theorem}\label{thm:silverlines}
Fix $M$. Consider rank-eight rings admitting a
realization without a pseudo-unitary Galois conjugate,
with at most two ordinary irrational pairs having
larger member above $M$. Up to finitely many rings,
there are exactly two such pairs and their indices
$n>m$ lie on finitely many lines
\[
                    m=A n+B,\qquad A,B\in\Q .
\]
\end{theorem}

The statement allows either four ordinary static
positions or two such positions and a bounded
moving pair. We prove it by contradiction. If no
finite list works, enumerate the rational lines and
successively choose distinct rings missing the first
$1,2,\ldots$ lines. By Theorem~\ref{thm:silverorder}
we can assume the larger members $D,H$ both tend
to infinity. We use $n,m$ for their indices, so
$1,n,m$ have no nontrivial rational linear relation
on any infinite subsequence. In particular $m$
tends to infinity. Use all the conventions and
conclusions of Section~\ref{sec:silverscale}.
Here $k_F\mid k$ for either order and every static
codegree divides $k$ by \cite[\S12]{R7}.

\subsection{A restriction at two}

We first record facts independent of the linear
relations. Recall that $f\le g$ are the fixed
signed static codegrees, $a,b$ their indicator
evaluations, $x=1-1/f-1/g$ and $z=1-a/f-b/g$.
Use the mean at conjugate positions.

\begin{lemma}\label{lem:silverblocks}
In the setting of Theorem~\ref{thm:silverscale},
\[
 x+z\ge7/8,\qquad
 x+z\ge1\quad\text{if $f$ or $g$ is odd}.
\]
There is at most one unbounded ordinary static
position. If there is one, the other three
supplementary positions besides $D,D',H,H'$
and this one are fixed statics, and the three
signed pairs do not all belong to the same
dyadic block.
\end{lemma}
\begin{proof}
We have $z>0$ and
\begin{equation}\label{eq:silverbounds}
  2O+(x+z)^2/3\le1/2,\quad
  2(a/f)^2+2(b/g)^2+z^2/3\le1,\quad
           a^2/f+b^2/g+z^2/x\le8 .
\end{equation}
For $f\ge16$ the first lower bound is immediate
from $x$. If one row is odd its evaluation is
one and $x+z\ge2-3/16-1/\sqrt2>1$.
For $f<16$, $g\ge256$ use $b/g\le\sqrt{8/g}$.
At $f=4$ use $a\le0$ by
Theorem~\ref{thm:silverfour}, at odd $f$ use
$a=1$, and otherwise use $a/f\le1/\sqrt2$,
improving the second ratio to $1/g$ at odd $g$.

For clarity, the short check for $4\le f\le15$,
$f\le g\le255$ is the following. Retain $fg$
square or twice a square. For each position $d$
take integers of absolute value at most
$d/\sqrt2$, taking only one at odd $d$ and only
nonpositive values at four. Take even integers
at even $d$ except for a common mean at equal
positions. These are the conditions of
Section~\ref{sec:signedtwelve}. Discard $z\le0$
and use the last two inequalities of
\eqref{eq:silverbounds}. There are no violations
of $7/8$, and the only violations of the bound
for an odd row are
\[
                 (5,10,1,6),\qquad (5,20,1,12).
\]
At five the rational row needs a totally ramified
partner by Proposition~\ref{li:conductor}. Since five is
inert in $K$, only the other static row can serve.
The first list fails integrality of the reciprocal
sum there and the second fails $b\equiv1\bmod5$.

Thus $O<1/8$. With two unbounded static positions
there are at most two further static positions,
each of codegree at least four. Two moving pairs
then give $O\ge(1-2/4)^2/2$. With three moving
pairs and even one unbounded static position we
have $O\ge(1-1/4)^2/4$ by $1/\rho_1=2$, since
at least two pairs are unbounded. This proves the
assertions about ordinary rows.

Suppose there is one unbounded static and the
three signed pairs lie in the same block. Now
$O\ge(1-3/4)^2/2=1/32$. If both signed static
rows are outside, $z=x$ by the block identity,
giving $x\le\sqrt{21}/8$. This leaves only
$4,4$ or $4,5$, incompatible with $z=x$ and
the evaluations at four and five.
A single position outside has odd codegree by
dyadic integrality. By dyadic transfer
(Theorem~\ref{li:transfer} and Corollary~\ref{li:even}) there is
then one matching odd row in the ordinary order.
All other rows belong to a block of size seven,
or eight if no row was outside. In this block
there is at most one four and no six by the
argument of Section~\ref{sec:signedtwelve}.
Indeed the residue is rational, and a rational
six would need a single totally ramified partner
of degree six or seven. With no odd row we get
$O\ge(1-1/4-2/8)^2/2=1/8$. With one we get
$O\ge(1-1/4-1/5-1/8)^2/2>1/12$, contradicting
$x+z\ge1$ and \eqref{eq:silverbounds}.
\end{proof}

\subsection{Which powers can coincide?}

Pass to a subsequence on which every rational
linear form in $1,n,m,j,l$ is either eventually
zero or eventually nonzero, by diagonal selection.
Treat the sequences up to eventual equality as
vectors over $\Q$. A direction will mean a line
through zero in this vector space. Consider the
nonzero differences of the exponents in each list
\[
        n,-n,m,-m,0,\qquad
        e,-e,j,-j,l,-l,0 .
\]
Here and below the fixed moving rows can simply
be cleared by constant denominators. If two
differences $A,B$ have distinct directions then
$\gcd(A,B)=o(n)$, since otherwise their quotients
by the gcd would be bounded on a subsequence.
Consequently
\[
 \sum_p\min\{v_p(u^A-1),v_p(u^B-1)\}\log p=o(n).
\]
Use the ideal generated by $u^{\gcd(A,B)}-1$
and its norm. At split primes the two valuations
are equal by conjugation. Valuations are normalized
at the rational prime.

We make the error convention explicit. For each
$p\mid k$ put $N_p=v_p(k)$ and let $\eta_p$ be
the sum of the minima just considered over all
pairs of distinct directions, using all differences.
We can omit any fixed finite set of primes, since
their contribution to $\log k$ is $O(\log n)$
by the interpolation of Section~\ref{sec:silverorder}.
Also omit the primes with $N_p\le1000\eta_p$.
Thus
\[
      \sum_{\rm retained}N_p\log p=c_0 n+o(n),
       \qquad \sum_{\rm retained}\eta_p\log p=o(n).
\]
For each retained prime at most one direction
can have valuation greater than $\eta_p$.
Use the unit coefficient of the product of the
linear factors in $W$ killing all the other
ordinary values besides $u^n$. Its contribution
at $D$ has denominator of valuation $N_p$.
Hence one direction occurs and it is that of
\[
                       n,\quad n-m,\quad n+m .
\]
These are three distinct directions. Call the
first the direction of the Perron pair and the
last two the crossed directions. Pass to
subsequences with all normalized logarithmic
contributions convergent, retaining only directions
of positive limiting contribution. The total
discarded weight is still $o(n)$. Use precision
$N_p-O(\eta_p)$ to mean a valuation bound from
below, with uniform constants. Only the explicit
interpolation steps below require the cutoff $1000$.

Here is the two-term calculation used repeatedly.
If a pole $U$ of denominator valuation $N_p$
has only one possible partner $V$ in the direction
at $p$, take $G(W)$ the product of the factors
killing the other positions, times a fixed clearing
integer. Thus $v_p(G(U))\le7\eta_p$. The unit
coefficient with the additional factor $W-V$ gives
$v_p(U-V)\ge N_p-7\eta_p$. Using just $G(W)$
now gives, for the two codegrees $F_U,F_V$,
\begin{equation}\label{eq:silvermatch}
     U\equiv V,\qquad F_U/F_V\equiv-1
                  \quad\text{to precision }N_p-14\eta_p .
\end{equation}
Indeed $F_U/F_V$ is locally integral and
$G(U)-G(V)$ is divisible by $U-V$.
In particular the partner has the full denominator
valuation. A single isolated position costs at most
$7\eta_p$ in its denominator by the same argument.
At a crossed direction $d=n\pm m$ this gives
\begin{equation}\label{eq:silvercross}
  v_p(k_H)=N_p,\qquad
   u^d\equiv1,\qquad N_{K/\Q}(D/H)\equiv1
                    \quad\text{to precision }N_p-O(\eta_p) ,
\end{equation}
using the square of the ratio in \eqref{eq:silvermatch}
and $F/F'=U$. Any unbounded ordinary static is
isolated there. At the direction of $n$ we have
$v_p(k_H)\le7\eta_p$ and $u^{2n}\equiv1\bmod p$
by interpolation at $D$, allowing also the factor
$W-1$.

\paragraph{The signed partners.}
The plane spanned by $n,m$ does not contain
$e=n-h$, since $h$ is fixed positive. Thus at
most one of $e-j,e+j$ and at most one of
$e-l,e+l$ can lie in that plane. Moreover $u^e$
cannot be matched by $1$ or $u^{-e}$ to valuation
greater than $\eta_p$. At least one of the four
differences must be in the direction at $p$ by
interpolation at $E$. If only one were available
over all retained primes, say $e-j$, then
\eqref{eq:silvermatch} would imply
$\log k_J\ge\log k-o(n)$, contrary to
Theorem~\ref{thm:silverscale}. Hence both
$j$ and $l$ supply a difference. Write them as
\[
                 A=e-j_*,\qquad B=e-l_* ,
        \qquad j_*=\pm j,\quad l_*=\pm l .
\]
Thus there are at most two retained directions.

If the directions of $A,B$ differ, the direction
of $A$ has $v_p(k_J)=N_p$ and $v_p(k_L)=O(\eta_p)$.
Indeed the latter pair is isolated, as
$j_*-l_*=B-A$ belongs to neither line and
$j_*+l_*=2e-A-B$ is outside the plane.
Moreover
\begin{equation}\label{eq:silverorient}
      u^A\equiv1,\qquad m_J=a_J^2 B_e/B_j\equiv1
                      \quad\text{to precision }N_p-O(\eta_p).
\end{equation}
Interchange the letters for the other direction.
In particular their respective logarithmic
contributions are
\[
              c_0 j+o(n),\qquad c_0 l+o(n),
            \qquad j+l=n+o(n).
\]

\subsection{The directions that must occur}

Suppose only the direction of $n$ occurs. We then
have \eqref{eq:silver2n} at all retained primes.
The proof of Theorem~\ref{thm:silverorder} from
\eqref{eq:silverlocal} onwards gives a contradiction.
Indeed allowing $O(\eta_p)$ in the two local
inequalities and discarding weight $o(n)$ does
not change \eqref{eq:silverhalf}. The last upper
bound for the sum of the minima becomes
$c_0n/2+o(n)$, still impossible.

Suppose next that only crossed directions occur.
By \eqref{eq:silvercross} we have
$\log(k/k_H)=o(n)$. Thus
\[
        N_{K/\Q}(D/H)=\frac{(k/k_H)^2 B_n}{q^2 B_m}=1
\]
eventually, since the numerator of the difference
from one has logarithmic size $o(n)$ if nonzero,
and is divisible by primes with total logarithmic
weight $c_0 n+o(n)$, counted to the indicated
precisions. In particular $k_D=k_H$ and $B_n=B_m$.
For either crossed direction $d$ we obtain
\begin{equation}\label{eq:silverminus}
                        u^{d/2}\equiv-1
               \quad\text{to precision }N_p-O(\eta_p)
\end{equation}
from \eqref{eq:silvermatch}, since $d$ is even.
The weight of that direction is at most
$c_0 d/2+o(n)$ by the norm of $u^{d/2}+1$.

If both crossed directions occur, their bounds sum
to $c_0n+o(n)$ and hence both are attained to
within $o(n)$. Take $d=n+m$ and let $A$ correspond
to this direction. Then $j=d/2+o(n)$ and
$A/d$ is a fixed rational number. For
$\beta=\lim j/n\in[1/2,1)$ the latter number is
$(1\pm\beta)/(2\beta)$, strictly between zero
and one or strictly between one and two.
Write it in lowest terms with denominator $b>1$.
At the contributing primes $u^{d/b}\equiv1$ to
precision $N_p-O(\eta_p)$ by \eqref{eq:silverorient}
and B\'ezout. An even $b$ contradicts
\eqref{eq:silverminus}, while an odd $b$ gives
weight at most $c_0 d/3+o(n)$.

Finally if only one crossed direction occurs,
$d=2n+o(n)$. Write $A/d=a/b$ in lowest terms.
Here $0<a<b$ by the bounds on $j$.
In the first inequality of \eqref{eq:silverlocal}
the contribution of the $j$-position, divided
by $c_0 n$, has upper limit at most
\[
     \min\{|1-2a/b|,2/b\}
\]
when $b$ is odd, and zero when it is even.
Indeed the scale bound is $j/n\to|1-2a/b|$.
The other sign of $j$ costs $O(\eta_p)$ and
$\gcd(d,A)=d/b$. Apply the binomial valuation
argument of Section~\ref{sec:silverorder} to
the primes satisfying \eqref{eq:silverminus},
omitting the fixed divisors of $ab$. At even
$b$ no such prime can divide $u^A-1$.
The displayed upper bound is strictly less
than $1/2$, using $|1-2a/3|=1/3$ at $b=3$.
The same applies to $l$, a contradiction.
This argument allows equal supplementary indices.

\subsection{The sign at the Perron pair}

There remain the direction of $n$, say that
of $A$, and a crossed direction $d$, that of $B$.
As in Section~\ref{sec:silverorder}, write
$j=(a/b)n\pm h$ with $0<a<b$ coprime. The weight
$c_0 j+o(n)$ of the first direction is at most
\[
                 c_0(n/b)\gcd(2b,b\pm a)+o(n).
\]
Thus $a=1$, since the gcd is at most two and is
one if $a=2$. Put $N_0=n/b$, an integer. We have
\[
      j=N_0\pm h,\qquad l=(b-1)N_0+o(n),\qquad
                  A=(b\pm1)N_0 .
\]
At the first direction $u^{2n}\equiv1\bmod p$
and $u^A\equiv1$ to precision $N_p-O(\eta_p)$.
Excluding the fixed primes dividing $2(b^2-1)$,
the order in residue divides $2N_0$, so by lifting
\[
            u^{N_0}\equiv\epsilon_p,\qquad
            \epsilon_p\in\{1,-1\}
                \quad\text{to precision }N_p-O(\eta_p).
\]
When $b$ is even only the positive sign is possible.

\begin{lemma}\label{lem:silversign}
One sign $\epsilon$ accounts for the entire first
direction up to weight $o(n)$.
\end{lemma}
\begin{proof}
With all remaining ordinary positions fixed
besides the two large pairs, the reciprocal sum
in the ordinary order requires $C_n$ to vanish
to precision $N_p-O(\eta_p)$ at these primes
because $v_p(k_H)=O(\eta_p)$. Thus $u^n\equiv-1$
and only the negative sign is possible.

Otherwise there is a single unbounded ordinary
static position by Lemma~\ref{lem:silverblocks}.
Suppose the negative sign has positive limiting
weight on a subsequence. There $b$ is odd and
$u^n\equiv-1$ to precision $N_p-O(\eta_p)$.
Consequently $s=C_n/k_D$ has valuation at least
$-O(\eta_p)$, as does $w_H$. By the reciprocal
sum the same is true of the unbounded static
reciprocal. Thus every ordinary dyadic block mass
has this property, since each moving pair belongs
to one block by inertia. By Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, the signed and
ordinary masses agree on each block.
Here $v_p(t)=-N_p+O(\eta_p)$, since $2e$ is
outside the plane, while $v_p(k_L)=O(\eta_p)$.
Hence $E$ and $J$ belong to the same dyadic block.
We can fix the block partition on a subsequence.

At the crossed direction, suppose $E$ and $L$
belong to distinct dyadic blocks. Now $k_J$
and the unbounded ordinary static codegree have
valuation $O(\eta_p)$. We again have
$v_p(t)=-N_p+O(\eta_p)$.
Thus $D,H$ must be in different dyadic blocks
and the block of $E$ gives $t\equiv\pm s$
up to terms of valuation at least $-O(\eta_p)$,
using the ordinary total sum if the block contains
$H$. After multiplying by $D$ this reads
\[
         1+u^n\equiv\pm(1/\alpha+u^n/\alpha')
                    \quad\text{to precision }N_p-O(\eta_p).
\]
Both coefficients after subtraction are nonzero.
Thus for some fixed $\gamma\in K^\times$,
\[
        u^d\equiv1,\qquad u^n\equiv\gamma
           \quad\text{to precision }N_p-O(\eta_p),
\]
by \eqref{eq:silvercross}. Omit the fixed prime
divisors of the numerator and denominator of $\gamma$.
By the pigeonhole principle on multiples of $d$
modulo $n$ choose integers $r,s=O(\sqrt n)$ with
$r>0$ and $|rd-sn|=O(\sqrt n)$. Now
$u^{rd-sn}\gamma^s-1$ vanishes to the same
precisions. Clearing denominators and taking
the norm costs only $O(\sqrt n)$ in logarithmic
size, whereas the primes of this direction
contribute $\gg n$. Hence $u^{rd-sn}\gamma^s=1$.
In particular $s\ne0$.

Taking just one such identity gives fixed integers
$A_0,B_0$ with $B_0\ne0$ and $\gamma^{B_0}=u^{A_0}$.
Thus $u^{\gcd(d,B_0n-A_0)}\equiv1$ to the same
precisions by B\'ezout. Taking norms again gives
$\gcd(d,B_0n-A_0)\gg n$. The ratio $d/(B_0n-A_0)$
is then constant on a subsequence, contrary to the
independence of $1,n,m$.

Thus all three signed pairs would be in one
dyadic block, contradicting
Lemma~\ref{lem:silverblocks}. This proves the lemma.
\end{proof}

\subsection{A resultant at the crossed direction}

In this subsection a small element of $K$ means
one of logarithmic height $o(n)$. Products, sums
and nonzero quotients of boundedly many small
elements are small. Put
\[
                   T_0=u^{N_0/2},\qquad Z_0=T_0^2 .
\]
Both lie in $K$ since $\sqrt u=1+\sqrt2$.
The integers $k_J$ and $a_L=k/k_L$ have the
valuations $N_p+O(\eta_p)$ on the first direction
and $O(\eta_p)$ on the crossed direction. Both
have logarithm $c_0 N_0+o(n)$. Hence
\begin{equation}\label{eq:silversmall}
       a_L=c_1(T_0-\epsilon/T_0),\qquad
       k_J=c_2(T_0-\epsilon/T_0)
\end{equation}
with positive small $c_1,c_2$. Indeed the parenthesis
is integral and has valuation at least
$N_p-O(\eta_p)$ at both places above a split prime
or at the inert place on the first direction,
up to discarded weight $o(n)$ by
Lemma~\ref{lem:silversign}. Its two archimedean
absolute values have logarithm $c_0 N_0+O(1)$.
Thus the quotients have denominator ideals of
logarithmic norm $o(n)$ and both archimedean
logarithms are $o(n)$.

On the crossed direction we have
\[
      A_0(Z_0+Z_0^{-1}-2\epsilon)-1=m_L-1
                    \equiv0,\qquad u^d\equiv1
               \quad\text{to precision } N_p-O(\eta_p),
\]
where $A_0=c_1^2 B_e/B_l$ is positive, small and
rational by conjugation in \eqref{eq:silversmall}.
Since $B=e-l_*$ is a fixed rational multiple of
$d$, the limit of $d/N_0$ is positive rational,
say $P/Q$ with $P,Q$ positive integers.
Set $\Delta=Qd-PN_0=o(n)$, nonzero eventually
by independence. Consider the polynomials
\[
       A_0(Y-\epsilon)^2-Y,\qquad u^\Delta Y^P-1.
\]
They have small coefficients and vanish at $Z_0$
to the displayed precisions. They must have a
common root. Otherwise their nonzero resultant
has height $o(n)$, impossible since the crossed
direction has positive limiting weight. More
explicitly, clear denominators by integers of
logarithm $o(n)$ and use the polynomial B\'ezout
identity for the resultant at the integral $Z_0$.
This argument also works for the two coprime
quotients after dividing by the monic gcd,
whose coefficients are small by the Euclidean
algorithm in bounded degree.

Every common root $R_0$ has modulus
$u^{-\Delta/P}\ne1$ and satisfies
\[
                 R_0+R_0^{-1}=2\epsilon+1/A_0>-2 .
\]
It is therefore positive real. There is only
one such root and it is simple. Thus $R_0\in K$
is small and the monic gcd is $Y-R_0$. By the
same B\'ezout argument for the quotients, the
valuations of $Z_0-R_0$ are at least
$N_p-O(\eta_p)$ on the crossed direction with
additional losses of total logarithmic norm
$o(n)$. Indeed multiply the quotient identity
by $Z_0-R_0$ and use the original congruences.

Taking norms of $Z_0-R_0$ now gives
\[
          2c_0(b-1)N_0\le 2c_0N_0+o(n) .
\]
Here the denominator ideal has logarithmic norm
$o(n)$, one archimedean absolute value is at most
$\exp(2c_0N_0+o(n))$ and the other at most
$\exp(o(n))$. Hence $b=2$ and $\epsilon=1$.
Applying the height argument of
\eqref{eq:silversmall} to
$(Z_0-R_0)/T_0$ and $k_L$ yields
\[
          k_L=c_3(T_0-R_0/T_0),\qquad
          a_J=c_4(T_0-R_0/T_0)
\]
with positive small coefficients, using
$a_J/k_L=a_L/k_J$.

Finally the signed reciprocal sum reads
\[
               x a_L k_L=C_e+a_J C_j+a_L C_l .
\]
Since $e=2N_0-h$, $j=N_0\pm h$ and $l=N_0+o(n)$,
the three $C$'s are Laurent polynomials in $T_0$
of bounded degree with positive small coefficients,
by $C_i=(u^{i/2}+u^{-i/2})/\sqrt{B_i}$.
After substitution this is an identity of Laurent
polynomials. Indeed any nonzero highest coefficient
has absolute value at least $\exp(-o(n))$,
so its term dominates at $T_0$.
Evaluate at $\max(1,\sqrt{R_0})$. The left side
vanishes and the right side is strictly positive.
This contradiction proves
Theorem~\ref{thm:silverlines}.
\hfill$\square$%

\section{The four bounded ordinary positions at eight}
\label{sec:silverblocks}

\begin{theorem}\label{thm:silverblocks}
There is an absolute bound $M$ such that, apart
from finitely many rank-eight rings, a realization
with no pseudo-unitary Galois conjugate has exactly
two ordinary irrational pairs with larger member
above $M$, and all four other ordinary codegrees
are at most $M$.
\end{theorem}

Work on a sequence of distinct rings as in
Theorem~\ref{thm:silverscale}. We can take $D,H$
unbounded by Theorem~\ref{thm:silverorder}. We
must exclude a third unbounded moving pair, or
one unbounded static among the four remaining
positions by Lemma~\ref{lem:silverblocks}. This
suffices by choosing sequences with the third
largest orbit maximum tending to infinity.

\subsection{The static list at high ordinary energy}

Set $L_0=x+z$ as in the preceding section.
If $O\ge25/288$ then $48 L_0^2\le47$. Under
this last restriction we have
\begin{equation}\label{eq:silverhigh}
\begin{array}{c|c@{\qquad}c|c}
 (f,g)&(a,b)&(f,g)&(a,b)\\\hline
 (6,48)&(4,10)&(8,16)&(2,10),(4,6)\\
 (8,18)&(4,6),(4,8)&(8,32)&(4,12)\\
 (8,36)&(4,14)&(16,18)&(6,10),(8,8).
\end{array}
\end{equation}
In particular $v_2(E)\ge3$. The only case with
$L_0<15/16$ is $8,18$ with evaluations $4,8$.

Here are the ranges for the calculation.
If $f\ge20$ then $L_0\ge1.9-\sqrt{.8}$ by
Parseval. At $g\ge400$ use
$b/g\le\sqrt{8/g}$, and at the first position
use $a\le0$ at four, $a=1$ at odd $f$,
$a\le4$ at six and $a/f\le1/\sqrt2$ otherwise.
These bounds exclude both ranges. Repeat the
check of Lemma~\ref{lem:silverblocks} on the
remaining rectangle. No equal positions remain.
If one of the inert primes three or five has
valuation one at either row, the two static rows
must pair by Proposition~\ref{li:conductor}, so
$p^2\mid f+g$ and $p\mid a-b$. This gives
\eqref{eq:silverhigh} in \rankfile{checks/silverblocks.py}{\nolinkurl{checks/silverblocks.py}}.

\subsection{The ordinary four-column}

Let $A$ be an ordinary label of codegree four.
It is rational and different such labels have
distinct dyadic residues by Section~\ref{sec:fourblocks}.
Use $J_0$ for the central sign and
$e_i^+=(e_i+e_{J_0i})/\sqrt2$ for the ordinary
induction labels. Let $P,P'$ now denote the
ordinary Perron pair. Write
\[
       \beta_i= f_i\FPdim(FA_i)/D,\qquad
       \omega_i=\beta_i/f_i
\]
on these eight positions, where $F$ in $FA_i$
denotes forgetting. These are positive weights
with $\sum_i\omega_i=1$ by \cite[\S12]{R7}.
In particular $\beta_A$ is a positive integer.
Put $u_i=8S_{i,A}$ on ordinary induction.
The column is integral by the character formula
and constant on character orbits by symmetry. We have
\begin{equation}\label{eq:silverordinary}
  u_P=u_{P'}=\beta_A,\quad
  u_i\equiv [v_2(f_i)=v_2(E)]\pmod2,\quad
  \sum_{i\in B_R}u_i=4[A\in B_R].
\end{equation}
The parity is the principal central congruence
\eqref{li:principal} applied upstairs at the
label of codegree eight, since its central
character on $A_i$ reduces to $E/f_i$.

For the last identity the dyadic factor fixes the
full induction vector on the residue block and
the odd factors fix both $e_A$ and $e_{J_0 A}$.
For the latter assertion use isolation away from
two for $A$, and observe that multiplication by
$J_0$ changes twists at most by signs and is
interchanged by $S$ with a diagonal sign.
Thus the entries of the transform of the block
vector at $A,J_0 A$ are $[A\in B_R],0$.
Adding picks out the ordinary part as claimed.

For one or two ordinary fours take $U$ the
corresponding matrix of these columns, $G$ its
symmetric restriction to the source rows. As in
Section~\ref{sec:fourblocks},
\[
                  M=8I+2G-U^tU\succeq0,\qquad
     \sum_i\omega_i(Uv)_i=(Uv)_P/2\quad(v\in\ker M).
\]
Indeed the projection of $4S$ on the ordinary
plus vectors just defined has these columns.
The real twist moment on their span gives the
inequality using the weight $(1+\Re\theta)/2$.
For equality view $v$ on the source plus vectors.
All other support of $4Sv$ is at twist $-1$,
so $Uv=2(I+T)Sv$ in the full space. Apply $S$
and take the $P$ plus coordinate, using
$2S_{P,i}=\omega_i$.

\begin{lemma}\label{lem:silverordinary}
At an ordinary four, if $v_2(E)>2$ then
$\beta_A=1$ and $t\le s/u$ in the limit.
With two ordinary fours both $\beta$'s are one
regardless of $v_2(E)$.
\end{lemma}
\begin{proof}
The diagonal inequality gives
$2\beta_A^2+(u_A-1)^2\le9$. If $v_2(E)>2$
and $\beta_A=2$, then $u_A$ is even and
$u_A=0,2$. Every other entry besides $P,P',A$
is zero and the column sum gives $u_A=0$.
Equality in the diagonal test gives
$\omega_P+\omega_{P'}=1/2$. But $\omega_A=1/2$
already, impossible. With two fours their
$\beta$'s have the same parity by
\eqref{eq:silverordinary}, so two is again
excluded by the sum of the weights. Now
$\beta_A=1$ implies $v_2(E)=v_2(D)$.
Thus $n-e$ is even and $\alpha'\ge u$,
giving the mass bound.
\end{proof}

\subsection{Two ordinary fours}

Take two four-labels $A,B$ and call their blocks
$0,1$. The integer column test of
Section~\ref{sec:fourblocks} up to and including
the kernel test applies with $\omega_i$ in place
of $1/f_i$. Indeed $\omega_A=\omega_B=1/4$,
the other weights are strictly positive of sum
$1/2$ and the two entries at $P,P'$ agree in
each column. These labels are together by inertia.
The two rows at $H,H'$ must also agree in their
entries and block number. In a quartic orbit
pair the positions by inertia over two, which
acts nontrivially on $K$.

For ease of checking we give the reduced list
from \rankfile{checks/silverblocks.py}{\nolinkurl{checks/silverblocks.py}}. Label the last
two positions $C,D_0$. Write $+-$ for $(1,-1)$
and $0$ for $(0,0)$. Up to interchanging $A,B$,
the Perron pair is in block zero.
\[
\begin{array}{c|ccc|ccc}
  G&H&C&D_0&B(H)&B(C)&B(D_0)\\\hline
  (1,-1,3)&0&+-&++& *&0&1\\
  (3,-1,3)&0&--&++& *&0&1\\
  (2,0,2)&+-&(-2,0)&(0,2)&0&0&1\\
  (2,0,2)&-+&(0,-2)&(2,0)&1&0&1\\
  (0,0,2)&+-&-+&++&0&1&1\\
  (0,0,2)&+-&0&(0,2)&0&0,1,2&1
\end{array}
\]
The asterisk allows any block. In particular
there is no room for a third moving pair, since
$C,D_0$ cannot form a pair. Thus with two fours
we need only exclude the case that one of $C,D_0$
is an unbounded static position. Both rows are
then rational. Write $a_0,b_0$ for their codegrees,
one fixed and the other tending to infinity.

The first two lines have $v_2(E)=2$. Both last
positions have valuation two and neither can be
a four, being in a four-block. Thus the fixed one
is at least twelve and
\[
       O\ge(1-1/2-1/12)^2/2=25/288,
\]
contrary to \eqref{eq:silverhigh}.
In the remaining lines $v_2(D)=v_2(H)=v_2(E)$
by the column parities. Thus $B_n=B_m$ and
$a_0b_0$ is a square by the determinant.
Any rational position in a four-block has length
divisible by four in either order by the residue
of its squared length. In particular if there
are only the two four-blocks then $L_0\ge15/16$
by \eqref{eq:silverhigh}, since the sole exception
would have a rational signed eighteen in one of
these blocks.

\paragraph{A block of size two.}
If the block of $B$ has size two then
$b_0\equiv12\bmod16$ by the dyadic integrality
of $1/4+1/b_0$. If $C$ lies in block zero,
$a_0$ is divisible by four and the square
condition implies $a_0\ge12$ as well. If $C$
is a singleton, it has odd codegree, at least
seven by the same square condition and the
exclusion of three. In this case $L_0\ge1$ by
transfer and Lemma~\ref{lem:silverblocks}.

The matching signed block of size two cannot
consist of the two statics since then $z=x$
and all three signed pairs would lie outside
this block. Indeed $2x\le\sqrt{3/2}$ would
leave $4,4$, $4,5$, $4,6$, $4,7$ or $5,5$.
The determinant and the evaluations at four
exclude the first four, and $5,5$ contradicts
$2O+(2x)^2/3\le1/2$ since here $O\ge(5/14)^2/2$.
Hence the block consists of one moving pair of
limiting mass $w\ge1/4$, and its plus coordinate
is $2w$ by the block indicator identity. Therefore
\[
             1/2\ge 2O+4w^2+(L_0-2w)^2/2 .
\]
The right side is minimized in the allowed range
at $w=1/4$ since $L_0\le\sqrt{3/2}$. It exceeds
$1/2$ both with $2O\ge(5/12)^2$, $L_0\ge15/16$
and with $2O\ge(5/14)^2$, $L_0\ge1$.

\paragraph{A block of size three.}
If $C,D_0$ both belong to block one, the three
reciprocals $1/4,1/a_0,1/b_0$ have dyadically
integral sum. Thus the two valuations are equal
and at least three. The odd parts agree modulo
eight by the square condition. It follows that
both valuations are three and the odd parts are
three modulo four. In particular the fixed
codegree is at least $24$. But
\[
         2O+L_0^2/3\ge(1/2-1/24)^2+(15/16)^2/3>1/2 .
\]

\paragraph{Two blocks of size four.}
In the fourth line of the table $M=0$.
Write $p,r$ for the sums of $\omega$ on the
Perron and $H$ pairs. The kernel identities give
\[
     r=p+2\omega_{D_0},\qquad p+r=2\omega_C,\qquad
               3\omega_C+\omega_{D_0}=1/2 .
\]
Thus $0<\omega_{D_0}<1/8<\omega_C<1/6$.
Neither last codegree can equal eight, since
each $\beta$ is a positive integer. Both are
therefore at least twelve, giving
$A_0=\lim(s+w_H)\ge5/12$. One of the signed
blocks consists of two moving pairs by parity.
Its limiting mass $w$ is at least $1/4+p_0$
where $p_0$ is the limiting mass of the ordinary
pair in the corresponding block. Thus
\[
          1/2\ge 2p_0^2+2(A_0-p_0)^2+
                     2w^2+(L_0-2w)^2 .
\]
This is impossible. For instance replace the
second square by $2(5/12-p_0)_+^2$ and the last
by $(15/16-2w)_+^2$. Minimization on
$w\ge1/4+p_0$ gives a lower bound greater than
$.517$, attained at $p_0=29/240$, $w=1/4+p_0$.
This finishes the two-four case.

\subsection{At most one ordinary four}

If an odd ordinary row occurs then $O\le1/12$
by Lemma~\ref{lem:silverblocks}. With three large
moving pairs their total mass is at least $11/20$,
giving $O\ge(11/20)^2/3$. With two large pairs
and an unbounded static position the three fixed
statics must have reciprocal sum at least
$1-1/\sqrt6$. Two odd rows give $L_0=2x\ge6/5$ by transfer,
impossible since $2O\ge(1-1/4-2/5)^2$.
With one odd row the only possible list is
$4,5,6$, giving $2O\ge(23/60)^2$ and $L_0<1.03$.
The odd five transfers and requires the other
signed static as partner at five. By the determinant
the latter codegree is $g=5d^2$ or $10d^2$.
The inequality $1.6-1/g-\sqrt{8/g}<1.03$
leaves only ten or twenty. The former fails
reciprocal integrality at five and the latter
requires $b\ge12$, incompatible with $b^2\le160$
and $b\equiv1\bmod5$.

All ordinary static codegrees are therefore even.
Write $A_0$ for the total limiting mass of the
unbounded moving pairs and $d$ for their number
besides the Perron pair. Use
\begin{equation}\label{eq:silverlastO}
      O\ge s^2+(A_0-s)^2/d,\qquad
             2O+t^2+(x-t)^2/2\le1/2 .
\end{equation}

With three unbounded pairs $A_0\ge7/12$, giving
$2O\ge 2(7/12)^2/3$. Thus $L_0<15/16$ and
\eqref{eq:silverhigh} forces $x=59/72$.
But \eqref{eq:silverlastO} with $d=2$ and
$t\le.293s$ has lower bound greater than $.517$
in its second inequality, by completing the
square. Here $s\le\sqrt O<7/12$ and
$.293s<x/3$, so we can use $A_0=7/12$ and
$t=.293s$ for this lower bound.

Suppose there is an unbounded static. Then a
four must occur, since $A_0\ge1-3/6$ otherwise
and $O<1/8$. The other two fixed rows cannot
both be six. Indeed a nonrational pair would
have two distinct nonrational dyadic residues
by Section~\ref{sec:signedtwelve}. Every other
ordinary position has rational residue, so such
a six would be a singleton, impossible. For
two rational sixes use the inert prime three.
They cannot pair with each other since $1/3$
is not integral there. Each needs a separate
totally ramified partner and only the unbounded
static is available.

Thus $A_0\ge1-1/4-1/6-1/8=11/24$. Again
$L_0<15/16$ and $x=59/72$. Now $v_2(E)\ge3$
by \eqref{eq:silverhigh}. By
Lemma~\ref{lem:silverordinary}, $t<.172s$ in
the limit. With $d=1$ the lower bound in
\eqref{eq:silverlastO} is greater than $.514$
by the same minimization. This proves
Theorem~\ref{thm:silverblocks}.
\hfill$\square$%

\section{Eliminating the nonzero intercepts}
\label{sec:silveraffine}

\begin{theorem}\label{thm:silveraffine}
In Theorem~\ref{thm:silverblocks} the two ordinary
indices satisfy $m/n\in\mathcal A$ for a finite set
$\mathcal A\subset\Q\cap(0,1)$.
\end{theorem}

Suppose otherwise. By Theorem~\ref{thm:silverlines}
we can take a sequence as before with
\[
         m=\lambda n+b_0,\quad
          0\le\lambda\le1,\quad b_0\ne0
\]
for fixed rationals $\lambda,b_0$. We include
$\lambda=0$, since $H$ could tend to infinity
with $m$ fixed and $k_H$ unbounded. Fix the four
bounded ordinary positions. Thus for a fixed rational
$x_R>0$ and $a_H=k/k_H$ we have
\begin{equation}\label{eq:silverordinarymass}
            x_R k=q C_n+a_H C_m .
\end{equation}
Write $\xi,\psi$ for the limits of $j/n,l/n$.
Theorem~\ref{thm:silverscale} gives
\[
 \xi+\psi\ge1,\qquad
  1/3\le\xi,\psi<1,\qquad
              \xi=1/3\ \Longrightarrow\ \psi=2/3 ,
\]
and similarly on interchanging the two.

Use the directions and the valuation conventions of
Section~\ref{sec:silverlines}, dividing logarithmic
weights by $c_0 n$ and taking limits throughout.
Now $n,m$ are independent but $1$ is in their
span. The only possible directions are still
$n$ and $d_\pm=n\pm m$. Their weights sum to one.
On the first we have
\[
            u^n\equiv-1,\qquad v_p(k_H)=O(\eta_p),
\]
to the usual precision $N_p-O(\eta_p)$ by
\eqref{eq:silverordinarymass}. On the other two
we have \eqref{eq:silvercross}. Write $\delta$
for the weight of the first direction, so that
\[
                 \log a_H/(c_0 n)\longrightarrow\delta.
\]
In particular, either $N_{K/\Q}(D/H)=1$ on
a subsequence, in which case $a_H=q$ and
$\delta=0$, or
\begin{equation}\label{eq:silverthird}
                  1-\delta\le2\delta .
\end{equation}
Indeed the crossed primes divide the nonzero
integer $a_H^2 B_n-q^2 B_m$ to the indicated
precisions.

We give one detail of the use of directions
when $e$ itself can occur. At each contributing
prime some difference $e\pm j$ or $e\pm l$
has to give a match for $E$, even when
$u^{2e}\equiv1$. Use $X-\alpha'$ to kill
$E'$ with no loss at $E$, clearing the static
denominators and excluding the fixed primes of
$\alpha-\alpha'$. In particular at least one of
the four differences has the prime's direction.
More precisely, outside primes of total weight
zero at least one gives equality in residue.
This follows by the same interpolation since
the product of the four differences of eigenvalues
has valuation at least $N_p$. For any fixed
rational proportionality $a/b$ of exponents one
can omit the primes dividing $ab$ in applying
the binomial argument. If two exponents are
nonproportional, coincidences at the same prime
to valuation $>\eta_p$ are impossible. These
observations also allow an exponent difference
of bounded nonzero absolute value, which has
weight zero.

\subsection{A positive contribution at the Perron pair}

Assume \eqref{eq:silverthird}. At the direction
of $n$ the value $u^e$ is separated in residue
from $u^{-e},1$ after discarding fixed primes.
A supplementary pair that can match it on a
positive weight here, say $J$, must have
\[
                 j=(a/b)n\pm h,\qquad
                 e\pm j=(b\pm a)n/b
\]
with consistent signs in the second formula,
$0<a<b$ coprime. Indeed use the valuation of
$u^{e\pm j}-1$ and the direction of $n$.
The integers $a,b$ must both be odd, since
otherwise the common gcd of $2n$ and the
matching exponent would divide $n$. Outside
fixed primes the match requires
$u^{n/b}\equiv-1\bmod p$ and the entire
contribution of such primes is at most $1/b$.
Here $v_p(u^{n/b}+1)=v_p(u^n+1)$ by binomial
lifting. In using these assertions one can
equivalently require a match to valuation
$>\eta_p$ and discard weight zero. Indeed if
a difference is not proportional to $n$, its
valuation on this direction is at most $\eta_p$.

Suppose both pairs can supply a match of positive
weight. Then $\xi,\psi$ are odd over odd and
both strictly exceed $1/3$. The part of $\log k_J$
at this direction has weight at most $1/b$
for $\xi=a/b$, and similarly for $L$.
To see this, at $u^n=-1$ the supplementary
values cannot be self-matched, since the offsets
$\pm h$ are nonzero. One pair must match $E$
and its reciprocal then matches $E'$. The only
way for the other to have denominator valuation
greater than $O(\eta_p)$ is to match one of those
same values, by interpolation. Thus both scales
require positive weight away from $n$.

The only remaining differences available for the
two signed matches are $2e$ minus the respective
multiples of $n$ just used. Each has the form
\[
                   (1\pm \xi)n-2h
           \quad\text{or}\quad (1\pm\psi)n-2h .
\]
Since these have negative constant terms, only
one crossed direction can occur, as the two
$d_\pm$ have opposite constant terms and a
direction with bounded exponent cannot contribute.
If the two displayed forms coincide, the two
denominators are equal and the direction of $n$
has weight at most $1/b$, giving $b=3$ and
$\xi=1/3$, impossible. Otherwise only one
pair, say $J$, matches $E$ at the crossed
direction. This direction is not that of $e$,
since $\xi<1$. The other pair must match itself
there to carry its required weight. Thus $l$
is proportional to $(1\pm\xi)n-2h$. Comparing
constant terms gives $\psi=(1\pm\xi)/2$.
This has the same odd denominator $b$ in lowest
terms. The first direction again costs at most
$1/b$, a contradiction.

Thus just one pair supplies the first direction,
say $J$. The bounds on $\delta$ give
\[
      \delta=\xi=1/3,\quad \psi=2/3,\qquad
       j=n/3\pm h,\qquad u^{n/3}\equiv-1
\]
at the first direction to precision $N_p-O(\eta_p)$.
Here and below we may again discard weight zero.
By \eqref{eq:silvermatch} the first direction
accounts for all of $\log k_J$ up to $o(n)$.
Consequently, by \eqref{eq:silverdiv}, $a_L$
has the full weight $1/3$ there and at the
crossed directions
\[
             m_L\equiv1,\qquad u^{d_\pm}\equiv1
\]
with losses of total logarithmic norm $o(n)$.
Indeed $\gcd(a_J,a_L)$ is bounded and
$a_J\mid C(m_L-1)$.

Put $N_0=n/3$, $Z_0=u^{N_0}$ and $T_0=Z_0^{1/2}$.
As in \eqref{eq:silversmall}, both $a_H$ and $a_L$
are positive small multiples of $T_0+T_0^{-1}$.
Indeed each has logarithm $c_0 N_0+o(n)$ and
the full weight $1/3$ on the first direction,
with losses of total logarithmic size $o(n)$.
There $Z_0\equiv-1$ to precision $N_p-O(\eta_p)$.

Suppose first that $m=b_0$ is fixed. Write
$a_H=c_H(T_0+T_0^{-1})$. Dividing
\eqref{eq:silverordinarymass} by $a_H$ gives
\[
 x_R k_H=C_m+\frac{q}{c_H\sqrt{B_n}}
                         (Z_0+Z_0^{-1}-1).
\]
Take a crossed direction $d_\pm$ of positive weight.
There $v_p(k_H)=N_p$ and $u^{\pm m}Z_0^3\equiv1$
to the usual precision. By the resultant argument of
Section~\ref{sec:silverlines}, the polynomials
\[
 C_m Y+\frac{q}{c_H\sqrt{B_n}}(Y^2-Y+1),
                 \qquad u^{\pm m}Y^3-1
\]
have a common root. Indeed the coefficients are small,
and evaluating at $Z_0$ gives the required divisibilities
after clearing denominators. Such a root $R$ has
$|R|\ne1$ since $m>0$. The first equation makes
$R+R^{-1}$ real, so $R$ is real, and the second
makes it positive. But the first polynomial is
strictly positive on the positive real axis.

Thus $\lambda>0$. Write $a_L=c_L(T_0+T_0^{-1})$.
The congruence $m_L\equiv1$ now gives the polynomial
$A_0(Y+1)^2-Y$ with $A_0=c_L^2 B_e/B_l$, as in
Section~\ref{sec:silverlines}. For a contributing crossed
direction $d_\pm=3(1\pm\lambda)N_0\pm b_0$ we have
$1\pm\lambda>0$, since a bounded exponent has weight
zero. The resultant argument gives the common root
\[
                 R_\pm=u^{\mp b_0/(3(1\pm\lambda))}.
\]
The norm estimate on $Z_0-R_\pm$ bounds that
weight by $1/3$. Hence both directions are needed.
In particular $\lambda<1$. But $R_+,R_-$
are distinct roots of the same quadratic
$A_0(Y+1)^2-Y$, so they are reciprocal. Since
$b_0\ne0$, this would give $\lambda=0$.

\subsection{Equal ordinary norms}

We are left with $k_D=k_H$ and $B_n=B_m$.
Here the two crossed weights are exactly
$(1\pm\lambda)/2$, by \eqref{eq:silverminus}
and the sum of the two bounds. In fact, for
$r_\pm=(n\pm m)/2$, we have
\begin{equation}\label{eq:silverfactor}
             k=c_1 C_{r_+} C_{r_-}
\end{equation}
with $c_1$ fixed positive after fixing parities,
by factoring $C_n+C_m$ in
\eqref{eq:silverordinarymass}.

Take a primitive prime of $C_{r_+}$, that is,
one at which $u$ has order $n+m$.
It exists and tends to infinity by the argument
of Section~\ref{sec:vanishing}. Thus it divides
$k$. The signed comparison at this prime forces
one of $e\pm j,e\pm l$ divisible by $n+m$.
All four are positive and less than $2n$ for
large $n$. Thus, up to order,
\[
                       e+j=n+m,\qquad j=m+h .
\]
This excludes $\lambda=1$ since $j$ stays linearly
below $n$, and $\lambda=0$ since $j$ grows at least
linearly, by Theorem~\ref{thm:silverscale}.

Likewise take a primitive prime of $C_{r_-}$.
Neither $e+j=n+m$ nor $e-j=n-m-2h$ can be a
multiple of $n-m$ along a subsequence, since
$n-m$ grows linearly and the two directions
are distinct. Thus one of $e\pm l$ is a fixed
positive integral multiple of $d_-$. On the
other hand the weight $(1+\lambda)/2$ at
$d_+$ exceeds $\xi=\lambda$. Consequently $L$
also has to match $E$ there on positive weight.
Indeed $e$ is not in that direction and without
a further match \eqref{eq:silvermatch} charges
the full amount to $k_J$. Hence the other
difference satisfies
\[
            e\mp l=(a/b)d_+,\qquad (a,b)=1 .
\]
Its denominator is odd by \eqref{eq:silverminus}.
It is greater than one, since an integral multiple
would force $l=j$ and make the match at $d_-$
impossible. The part of the $d_+$ weight where
$L$ can match is at most $(1+\lambda)/(2b)$
by $u^{r_+/b}\equiv-1$, using
\eqref{eq:silverminus} and binomial lifting.

On the complementary part of the $d_+$ direction
the full denominator belongs to $k_J$, and
$E/J' \equiv -1$ by \eqref{eq:silvermatch}.
Since $e+j=d_+$ is even and $u^{d_+/2}\equiv-1$,
this reads $a_J\equiv1$ to the same precision.
We obtain
\[
      \frac{1+\lambda}{2}\left(1-\frac1b\right)
                  \le\min(\lambda,1-\lambda)
\]
by bounding the two integers $k_J$ and $a_J-1$.
For odd $b\ge3$ this forces $b=3,\lambda=1/2$.
Then $a=1$ since $0<1\pm\psi<2$ and $\psi>0$.
Thus
\[
           e-l=d_+/3,\qquad e+l=3d_-,\qquad
                        b_0=3h/4 .
\]

Put $r=d_+/6\in\Z$ and $Z_0=u^r$. Then
$r_-=r+c$ with $c=-2b_0/3$ a fixed nonzero
integer. In \eqref{eq:silverfactor} we have
\[
             C_{3r}=C_r(Z_0+Z_0^{-1}-1).
\]
The factor $Z_0+Z_0^{-1}-1$ accounts for the
entire complementary weight $1/2$ just considered.
Indeed it is prime to $C_r$ away from three
and the fixed primes, and $u^{2r}-1$ is a unit
there. Its logarithm is $c_0 n/2+O(1)$.
The other difference $e+l=3d_-$ has independent
direction and hence costs only $o(n)$ there.
Thus both $k_J$ and $a_J-1$ are multiples of
this factor up to losses of logarithmic size $o(n)$.
Both have logarithm $c_0n/2+o(n)$. As in
\eqref{eq:silversmall} their quotients by the
factor are small. From $a_J=k/k_J$ it follows that
\[
 \begin{split}
      a_J-1&=c_2(Z_0+Z_0^{-1}-1),\\
      a_J&=c_3(Z_0^{1/2}+Z_0^{-1/2})
                (u^{c/2}Z_0^{1/2}+u^{-c/2}Z_0^{-1/2})
 \end{split}
\]
for positive small $c_2,c_3$. Subtract. As
at the end of Section~\ref{sec:silverlines},
this must be a Laurent polynomial identity.
Comparing the two extreme coefficients gives
$u^{c/2}=u^{-c/2}$, a contradiction. This proves
Theorem~\ref{thm:silveraffine}.
\hfill$\square$%

\section{A fixed ratio of ordinary indices}
\label{sec:silverratio}

\begin{theorem}\label{thm:silverratio}
Only finitely many rank-eight Grothendieck rings
of complex fusion categories admit a realization
with no pseudo-unitary Galois conjugate.
\end{theorem}

When the ordinary indices are proportional, the orders
of a power of the fundamental unit at the primes dividing
the large scale belong to a common bounded list. At these
primes we separate the two positions of each signed pair.
The sum on one side of the separation is fixed, giving two
equations and a descent on polynomials.

\subsection{A partial sum of three reciprocals}

Take a sequence of distinct rings as in the
theorem. Theorems~\ref{thm:silverscale},
\ref{thm:silverblocks} and~\ref{thm:silveraffine}
give the setting of the preceding section with
\[
          n=bN,\quad m=aN,\quad 0<a<b,\qquad
                      e=bN-h ,
\]
for fixed positive integers $a,b,h$ with $N\to\infty$.
We may still rescale $N$ to clear denominators,
and fix all parities on subsequences. The four
ordinary positions outside $D,D',H,H'$ are fixed.
In particular \eqref{eq:silverordinarymass} holds.
Interpolation at the ordinary Perron position gives
\begin{equation}\label{eq:silverfixedorder}
 k\ \bigm|\ C\,(u^{2bN}-1)(u^{(b+a)N}-1)(u^{(b-a)N}-1)
\end{equation}
in the integers of $K$, with $C$ fixed. Indeed
kill $D',H,H'$ by three linear factors in $W$,
clear the fixed denominators and use $k=q k_D$.

Both supplementary signed indices can be oriented
so that
\begin{equation}\label{eq:silverorientations}
         j_*=\pm j=cN-h,\qquad l_*=\pm l=dN-h
\end{equation}
with $c,d$ nonzero integers after the indicated
rescaling. To see this, use the direction argument
of Section~\ref{sec:silverlines}. There is now
only one possible direction, that of $N$. The
index $e$ does not have this direction. At most
one of $e\pm j$ can have it, and likewise for
$e\pm l$. If only one such difference were
available, \eqref{eq:silvermatch} at $E$ would
give $\log k_F\ge\log k-o(n)$ for the corresponding
pair $F$, contrary to Theorem~\ref{thm:silverscale}.
Thus both oriented differences are rational
multiples of $N$. We have
\begin{equation}\label{eq:silverdegrees}
  b/3\le |c|,|d|<b,\quad |c|+|d|\ge b,\quad
                  b-|c|\le 2(b-|d|)
\end{equation}
and also the last inequality with $c,d$
interchanged.

Put
\[
 T=u^{N/2}=(1+\sqrt2)^N,\quad T'=\epsilon/T,\quad
 \epsilon=(-1)^N,\quad
 A=a_J\sqrt{B_e/B_j},\quad B=a_L\sqrt{B_e/B_l}.
\]
Thus $A,B$ are positive algebraic integers since
their squares are $m_J,m_L$, and
\[
  k\asymp T^b,\qquad A\asymp T^{b-|c|},\qquad
                           B\asymp T^{b-|d|}.
\]
The notation $\asymp$ allows upper and lower
bounds by fixed positive factors.

\begin{lemma}\label{lem:silverpartial}
After a subsequence there are fixed positive
$z_1,z_2\in K$ with $z_2=\epsilon^b z_1'$ and
\begin{equation}\label{eq:silverpartial}
 \begin{aligned}
       z_1 k&=T^b+A T^c+B T^d,\\
       z_2 k&=T^{-b}+A T^{-c}+B T^{-d}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
On signed characters separate the three values
$u^{-e},u^{-j_*},u^{-l_*}$ of $W$ from their
inverses and from one. The reciprocal sum on
the first three positions is
\[
             \frac{u^{-h/2}}{\sqrt{B_e}\,k}
                            (T^b+A T^c+B T^d).
\]
Its denominator divides $2k$ since every scale
divides $k$ and $P_i$ divides two. It divides
also the resultant of the two monic polynomials
with the two indicated lists of roots, allowing
multiplicity within a list. Indeed the B\'ezout
identity gives an integral polynomial taking
this resultant on the first list and zero on the
second. Apply the signed unit coefficient.

Up to units each factor of this resultant has
the form $u^{vN+w}-1$ with $w$ one of
$\pm h,\pm 2h$. Its common ideal divisor with
$u^{rN}-1$ for $r=2b,b+a,b-a$ divides
$u^{rw}-1$, which is fixed and nonzero. By
\eqref{eq:silverfixedorder} the reciprocal sum
therefore has bounded denominators. Both its
archimedean values lie between zero and one
by positivity and the full reciprocal sum.
Thus it can be taken fixed. Conjugate the
first equation using
$A'=\epsilon^{b-c}A$, $B'=\epsilon^{b-d}B$,
by the parities in \eqref{eq:silverorientations}.
This proves the lemma.
\end{proof}

\subsection{Two elementary facts on a unit sequence}

We record two consequences of $T'=\epsilon/T$.
If a rational function over $K$ takes values
with bounded denominators at infinitely many
of these $T$, then it is a Laurent polynomial.
Indeed subtract the negative powers in its
expansion at zero and the polynomial part at
infinity. The remainder is regular at zero and
vanishes at infinity. Its values still have
bounded denominators, since $T$ is a unit, and
both archimedean values are bounded. This gives
a finite set of values, forcing the remainder
to be identically zero.

Also, if a rational integer $M$ satisfies
$M=\gamma T^s+O(1)$ for $\gamma\in K$ fixed
and $s>0$ integral, then on a subsequence it
equals a fixed Laurent polynomial at $T$.
Subtract $\Tr_{K/\Q}(\gamma T^s)$. The difference
is rational, bounded with bounded denominators.

\subsection{Equal oriented exponents}

At least one of $c,d$ is negative by the second
equation of \eqref{eq:silverpartial}. Suppose
$c=d=-i$ with $i>0$. Eliminating $A+B$ gives
\[
          k=\frac{T^{b+i}-T^{-b-i}}
                       {z_1 T^i-z_2 T^{-i}} .
\]
This is a Laurent polynomial by the first fact.
All the denominator roots are roots of unity,
so $z_1=z_2$, and $2i\mid2(b+i)$. Since
$b/2\le i<b$ we have $b=2i$. Writing $S_0=A+B$,
\[
               S_0=T^i+T^{-i},\qquad z_1 k=S_0^2-1 .
\]
Here $z_1$ is rational. The number $k/(a_Ja_L)$
has bounded denominator by \eqref{eq:silverdiv}
and is bounded by the scale estimates. Thus
$AB=\lambda_0(S_0^2-1)$ for a fixed positive
rational $\lambda_0$ on a subsequence. Hence
\[
          (A-B)^2=(1-4\lambda_0)S_0^2+4\lambda_0 .
\]
If $\lambda_0>1/4$ this is impossible for large
$T$. For $\lambda_0<1/4$ the polynomial
\[
       (Y^2-4)\big((1-4\lambda_0)Y^2+4\lambda_0\big)
\]
has four distinct roots. Its square-root curve
has genus one, yet $Y=S_0$ and the square root
$(T^i-T^{-i})(A-B)$ give infinitely many integral
points over $K$, contrary to Siegel's theorem
\cite{SiegelZ}. Finally $\lambda_0=1/4$ implies
$A-B=\pm1$. Since $j=l$ the two numbers have the
same square-root factor, so both are rational
integers. Then $S_0$ is rational, forcing $iN$
even, in which case it is an even integer by
the trace in $\Z[\sqrt2]$. This is incompatible
with the difference one in absolute value.

\subsection{Recovering Laurent polynomials}

Assume henceforth $c\ne d$. We claim that
$k,A,B$ are values of fixed Laurent polynomials
over $K$ after a subsequence. It suffices to
recover $k$ as a rational function, since then
\eqref{eq:silverpartial} determines $A,B$ by a
nonsingular linear system and we may apply the
first elementary fact above.

\paragraph{Opposite signs.}
Take $c=-i$, $d=j_0$, both $i,j_0>0$. Dividing
the second equation of \eqref{eq:silverpartial}
by $k$ gives
\[
  z_2=\sqrt{B_e/B_j}\,T^i/k_J+O(T^{-2j_0}) .
\]
By \eqref{eq:silverdegrees},
$i\le(b+j_0)/2\le 2j_0$. Thus
$k_J=\sqrt{B_e/B_j}\,T^i/z_2+O(1)$ and $k_J$
is given by a Laurent polynomial by the second
elementary fact above. Substituting
$A=k\sqrt{B_e/B_j}/k_J$ gives two linear
equations in $k,B$. Eliminating $B$ leaves a
nonzero right side $T^b-T^{2j_0-b}$, so this
determines $k$ as a rational function.

\paragraph{Two negative signs.}
Take $c=-i,d=-j_0$ with $0<i<j_0$. The first
equation of \eqref{eq:silverpartial} gives
\[
       k=z_1^{-1}T^b(1+\theta),\qquad
                 \theta\asymp T^{-2i}.
\]
Consequently
\[
     w_H=x_R-q C_n/k=w_0+O(T^{-2i}),\qquad
                       w_0=x_R-q z_1/\sqrt{B_n}.
\]
Suppose $w_0>0$. For fixed nonzero
$\gamma_1,\gamma_2\in K$ we obtain
\[
 \begin{aligned}
   k_H&=\gamma_1 T^a(1+O(T^{-2i}+T^{-2a})),\\
   a_H&=\gamma_2 T^{b-a}(1+O(T^{-2i}+T^{-2a})).
 \end{aligned}
\]
If $a\le 2i$ use the first and otherwise use the
second, since $i\ge b/3$. In either case the
absolute error is bounded, so one of the two
integers is given by a Laurent polynomial.
Using $k=a_H k_H$ in
\eqref{eq:silverordinarymass} now recovers $k$.

\paragraph{Zero limiting mass at the second ordinary pair.}
If $w_0=0$, then
\[
      w_H=x_R(\theta-T^{-2b})/(1+\theta)
                     \asymp T^{-2i},\quad
      k_H\asymp T^{a+2i},\quad a_H\asymp T^{b-a-2i}.
\]
We can suppose $M_0=a_H^2 B_n-q^2 B_m\ne0$,
since otherwise $a_H$ is fixed and the claim
already follows. We show
\begin{equation}\label{eq:silverHbound}
          \log k_H\le2\log C_m+\log |M_0|+O(\log N) .
\end{equation}
This is impossible since it gives
$a+2i\le2b-4i$, whereas $a>0$ and $3i\ge b$.

For the proof work at $p\mid k_H$ outside a fixed
finite set, at a place over $p$, and write
$v=v_p(k)$. Fixed primes cost $O(\log N)$
by \eqref{eq:silverfixedorder} and the valuation
estimate in Section~\ref{sec:silverorder}.
Let $s_0$ be the order of $u^N$ in residue.
It divides one of $2b,b+a,b-a$ by
\eqref{eq:silverfixedorder}. Put
$r_0=v_p(u^{s_0 N}-1)$. Every fixed nonzero
power of $u^N$ occurring in the following
argument has difference from one of valuation
either zero or $r_0$, by excluding the primes
of the finitely many exponents. Interpolation at
$E$ in the signed order gives $v\le2r_0$.
Indeed only the two factors with differences of
exponents $(b-c)N,(b-d)N$ can contribute,
by the separation in Lemma~\ref{lem:silverpartial}.

If $u^m\equiv-1$ in residue, $v_p(C_m)=r_0$,
which pays for the whole valuation. Suppose
$u^m\equiv1$. Then $u^n\equiv1$ as well.
Otherwise interpolation on the two ordinary
pairs separates $H,H'$ from $D,D'$, forcing
$C_m/k_H$ integral, which it is not. Here
\[
                  B_m C_m^2\equiv B_n C_n^2\equiv4
                           \pmod {p^{2r_0}},
\]
since $U+U^{-1}-2=(U-1)^2/U$.
Squaring \eqref{eq:silverordinarymass} in the
form $a_H C_m\equiv-q C_n\bmod p^v$ therefore
gives $p^v\mid M_0$.

Finally if $u^m\not\equiv\pm1$, one of
$u^{\pm n}$ must match $u^m$ in residue, by
interpolation at $H$. There is then exactly one
partner for $D$ and the two-term calculation
\eqref{eq:silvermatch} gives $N_{K/\Q}(D/H)$
congruent to one to full precision $v$, again
giving $p^v\mid M_0$. This proves
\eqref{eq:silverHbound} and completes the claim.

\subsection{A polynomial descent}

Write $k(Y),A(Y),B(Y)$ for the Laurent polynomials
just obtained. All the identities hold identically
since $T$ takes infinitely many values. A divisibility
at the values also gives a Laurent divisibility
whenever the quotient has bounded denominators,
by the first elementary fact. Thus $A(Y),B(Y)$
divide $k(Y)$ and $k(Y)$ divides
\[
        (Y^{4b}-1)(Y^{2(b+a)}-1)(Y^{2(b-a)}-1)
\]
by \eqref{eq:silverfixedorder}. All nonzero roots
are roots of unity. All three polynomials have
positive leading coefficients. Their largest
exponents are $b,b-|c|,b-|d|$ respectively,
and their least exponents are the negatives of
these numbers. Indeed conjugation of the values
sends $T$ to $\epsilon/T$, fixes $k$, and
multiplies each of $A,B$ by a fixed sign.

The three functions are positive on $(1,\infty)$.
At one the first identity of \eqref{eq:silverpartial}
gives $z_1 k(1)=1+A(1)+B(1)>0$.
Thus none vanishes at one, since both $A,B$
divide $k$. By reality of the coefficients and
the location of the roots each function is
reciprocal, that is, unchanged by $Y\mapsto1/Y$.
Indeed inversion permutes the roots with multiplicity
and evaluation at one fixes the scalar. We have
$z_1=z_2$ as well.

Let $\gamma_A,\gamma_B$ be the two leading
coefficients of $A,B$. Both are rational.
For $A$ use the identity
\[
               A^\sigma(\epsilon/Y)=\epsilon^{b-c}A(Y),
\]
where $\sigma$ conjugates the coefficients.
The extreme coefficients agree and
$\epsilon^{b-|c|}=\epsilon^{b-c}$. Similarly for $B$.
In fact
\[
                 1/\gamma_A,\ 1/\gamma_B\in\Z_{>0}.
\]
For this, take a nonzero root $\zeta$ of $B$,
which exists since $|d|<b$. It is also a root of
$k$, so $A(\zeta)=-\zeta^{b-c}$ by the first
identity of \eqref{eq:silverpartial}. The monic
Laurent polynomial $A/\gamma_A$ has algebraic
integer coefficients by its roots, hence its
value there is an algebraic integer. Dividing
by the root of unity gives the assertion for
$A$ and likewise for $B$.

Compare the coefficients of $Y^b$ in the two
equations \eqref{eq:silverpartial}. With
$c<0<d$ this gives $\gamma_A=1+\gamma_B$,
impossible. With both negative it gives
$\gamma_A+\gamma_B=1$, so both coefficients
equal $1/2$. Now $F=2A,G=2B$ are monic ordinary
polynomials in $X=Y+Y^{-1}$ of distinct positive
degrees, by reciprocity and $c\ne d$. We have
\[
                       F\mid G^2-4,\qquad G\mid F^2-4
\]
by \eqref{eq:silverdiv}, first in Laurent
polynomials, hence in $K[X]$ since the quotients
are reciprocal.

No such two monic polynomials exist. Suppose
$\deg F>\deg G$. Then $H=(G^2-4)/F$ is monic
of degree less than $\deg G$. Since $F,G$ are
coprime, $FG$ divides $F^2+G^2-4$, so
$G\mid F+H$ and $G\mid H^2-4$. Replace $F,G$
by $G,H$. This strictly decreases the larger
degree, and a monic constant $H=1$ would give
$G\mid-3$ with $\deg G>0$. This contradiction
proves Theorem~\ref{thm:silverratio}.
\hfill$\square$%

\section{Two unbounded rational codegrees at discriminant eight}
\label{sec:silverstatic}

\begin{theorem}\label{thm:silverstatic}
In rank eight with dimension field $\Q(\sqrt2)$
all rational formal codegrees are bounded by
an absolute constant.
\end{theorem}

Suppose the contrary along a sequence of distinct
rings. By Theorems~\ref{thm:nonsimple} and
\ref{thm:silverratio} we may work in the simple
commutative case with a positive conjugate.
By Theorems~\ref{thm:pufour} and~\ref{thm:fixedplane}
there are exactly two unbounded rational codegrees
$g_1,g_2$ and four fixed positions besides the
Perron pair. Use $s,Q_D$ for the mass and indicator
sum at this pair, with $s$ of positive limit.
We distinguish limits explicitly when needed.
There is no three and at most one four by
Theorems~\ref{thm:threecolumn} and~\ref{thm:fourblocks}.

\subsection{A possible fixed moving pair}

Two fixed moving pairs would give $8\le1+2/\rho_1=5$.
With one such pair $I,I'$ of index $i$ let
$f\le g$ be the two fixed rational codegrees
and $w$ the mass at $I,I'$. In the limit
\[
      s+w=1-1/f-1/g\ge11/20,\qquad
      s^2+\rho_i w^2\le1/8.
\]
Thus $i=1$ since $\rho_2=8/9$, and
$s+w\le\sqrt{3/8}$ gives $f\le5,g\le7$.
We have $I=k_I(2+\sqrt2)$ with $k_I$ even,
$w=2/k_I$. In particular $w\ge11/20-1/\sqrt8$
gives $k_I\le10$. The inequalities give just
\[
              (f,g,k_I)=(4,5,6),(4,5,8),(4,6,6).
\]

Let $a,b$ be the indicator values at $f,g$ and
$y+z\sqrt2$ the one at $I$. Here the indicator
is the vector of second indicators in the positive
realization. Put $Q=2(y-z)/k_I$ and
$d=1-a/f-b/g-Q$, the limiting $Q_D$.
The norm projection, Parseval and the two signs
of the difference projection require
\[
\begin{aligned}
 d^2+Q^2+2(a/f)^2+2(b/g)^2&\le1,\\
 d^2/s+a^2/f+b^2/g+(2y^2-4yz+4z^2)/k_I&\le8,\\
 (2s\pm d)^2+2\big(w\pm(y-2z)/k_I\big)^2&\le1/2 .
\end{aligned}
\]
We have $y$ even, $z\equiv k_I/2\bmod2$,
$y^2\le8 k_I$ and $z^2\le4 k_I$ by the two row
vectors in \eqref{eq:sfourparity}. At $k_I=6$
the pair is a whole dyadic block by the different
and conductor, so $Q=w$. Taking $a=0,2$ and
$b=1$ at five, even at six, gives
\[
   (f,g,k_I,a,b,y,z)=(4,5,6,2,1,2,1),
                              \quad (4,6,6,0,4,2,1)
\]
in \rankfile{checks/silverstatic.py}{\nolinkurl{checks/silverstatic.py}}.

In the second list the four must belong to the
dyadic block of the Perron pair. Indeed the
indicator excess $(a-1)/4$ cannot cancel with
a sum of terms tending to zero, and the six
has a different residue by length modulo four.
Here and below we use the dyadic block identity
of \cite[\S14.1]{R7}. The six requires a single
totally ramified partner by Proposition~\ref{li:conductor}.
Only unbounded statics are available, and their
indicator contributions tend to zero by Parseval,
contrary to $(b-1)/6=1/2$. We next exclude the
first list together with all remaining fives.

\subsection{The prime five}

As in Section~\ref{sec:highpu}, four fives are
impossible and a triple includes a rational five.
Take a rational five or a pair of conjugate
fives, $q=1,2$ respectively, and let $\beta$
be five times $S$ applied to their sum.
A conjugate pair has field $\Q(\sqrt5)$.
Recall from that section that $\beta$ is integral
and constant on each induction orbit, with
value $q$ at $P,P'$, common source value $l$,
and
\begin{equation}\label{eq:silverfive}
  1\le l\le4,\quad v_5(D)=1,\quad
        q(l-2)^2+\sum x_i^2\le9q-2q^2 .
\end{equation}
Here $x_i$ are the remaining induction entries.
The source block has just one totally ramified
partner by the conductor lemma, or its version
for a maximal quadratic projection at the fives.
In particular the inert Perron orbit is not the
partner.

At each of the two Perron positions the block
sum of $\beta$ is zero. Hence at least one
other position besides the two is in their block
or blocks. Any such position has rational codegree,
since the possible fixed moving pair above has
scale six and is isolated at five. It follows by
$W$ that $u^n\equiv1$ at five. Now the two Perron
residues are distinct. Otherwise $d-d'$ would
be divisible by five in the unramified character
field, giving $v_5(D+D')\ge2$ by its squared
length, impossible. Thus their residues are
nonrational over $\F_5$, being interchanged by
Frobenius.

No fixed static character can supply these residues.
Indeed besides the fives a repeated fixed codegree
divisible by five could only be ten, since its
two reciprocals together with $1/5$ and at most
$1/4$ must sum to at least $1-1/\sqrt8$.
Here all four fixed positions are static. A triple
of tens is too small in reciprocal sum as well.
The possible quadratic fields at ten, of
discriminant $5,-4$ by the different and
difference tests, are ramified or split at five.
Consequently the two unbounded rows must be
conjugate with one in each Perron block and
both entries $-q$ in $\beta$.

For $q=2$, the companion sum $10-2l$ on at
most two other positions contradicts
\eqref{eq:silverfive}. Thus take a rational
five. Its companion is fixed and rational.
Indeed a companion from two or more repeated
positions would require a repeated five or ten.
A single local axis of either length cannot
serve by reciprocal integrality, nor can two
of either length, since neither $1/5+2/5$ nor
$1/5+2/10$ is integral at five. At three
fives a degree-three partner is impossible
by the conductor. Write $g$ for the companion
codegree. Then
\[
                   (l-2)^2+(5-l)^2+2\le7 ,
\]
so $l=3,4$ and equality holds. The twist-one
mass bound is attained on induction. Pairing
with the vacuum column as in
Section~\ref{sec:highpu} gives exactly
\[
             4/5=s+l/5+(5-l)/g-1/g_1-1/g_2 .
\]
But $s+1/g_1+1/g_2$ is fixed, which would
make $1/g_1+1/g_2$ fixed and positive.
This excludes five.

\subsection{The sixes at two and three}

All four fixed positions are now static. With the
notation $a\le b\le h\le l$ of
Section~\ref{sec:highpu} the reciprocal sum
is at least $1-1/\sqrt8$. Thus $h\le8,l\le15$.
Apply the tests \rankfile{checks/highpu.py\#L38}{\texttt{coarse}} of that section
with $c=8,j=1$. The resulting lists, reproduced
in \rankfile{checks/silverstatic.py}{\nolinkurl{checks/silverstatic.py}}, are
\[
\begin{array}{c|l}
(4,6,6,l)&6,7,8,9,10,12,14\\
(4,6,7,l)&7,8,10\\
(4,6,8,8),\quad(6,6,6,6)&
\end{array}
\]

Every six is rational. Indeed the only other
possibility is a conjugate pair over $\Q(\sqrt{-3})$
by the discussion at the end of
Section~\ref{sec:highpu}. A single such pair has
distinct nonrational residues at two, as in
Section~\ref{sec:twelvebound}. These need both
unbounded static positions for partners. The
dyadic indicator identity on their union gives
$b_6=1$ in the limit, since the evaluation is
real, hence an integer common to the two sixes.
But its square is even by reduction modulo two,
summing the squares on self-dual columns and
cancelling the dual pairs. With two such pairs
we would have a nonidentity line or four distinct
nonrational residues, again by
Section~\ref{sec:highpu}. There are too few
partners in the latter case.

A rational six requires a single totally ramified
partner at two. It cannot use only unbounded
positions by the indicator identity. At
$(4,6,7,l)$ the four must meet the Perron pair.
Indeed a rational ten has a different dyadic
residue by the squared length of the difference,
and a contribution $(b_8-1)/8$ cannot cancel
$(b_4-1)/4$ by parity. The six can only meet
a ten, where the calculation gives $b_6=2,b_{10}=0$,
incompatible with the same identity.
At $(4,6,8,8)$ the Perron pair has valuation at
least three, whereas to partner the six we
would need
\[
               v_2(N(D))=v_2(8)+1=4
\]
by the conductor. Neither one nor two eights
give integral reciprocal sum with a six at two.

Now three is inert in $\Q(\sqrt2)$. Each six
needs its own partner at three and two sixes
cannot pair since $1/6+1/6=1/3$. This excludes
three and four sixes. For $(4,6,6,l)$ with
$l\ne6$ the Perron pair itself needs at least
one further position at three. Indeed
\[
                     3\mid T_n-2,\qquad 4\mid n .
\]
For the first assertion use the argument of
\cite[\S16]{R7}, valid with any number of static
codegrees. For clarity let $v$ be the primitive
integral direction of the difference of the
two Perron rows, and write the first row as
$p=b+\xi v$ with $b$ integral and $\xi$ an
algebraic integer. Put $B=v^t v$, $\lambda=v^t p$,
$\Delta=B b^t b-(v^t b)^2$. Orthogonality gives
$\lambda\lambda'=-\Delta$. Evaluating the integral
element $W=\mathbf1+jv$ on the Perron pair gives
$j=(\lambda+\lambda')/\Delta$ and
$T_n-2=\Delta j^2$. The coefficient of $\xi$
in $D$ is $\lambda+\lambda'$ and $D/6$ belongs
to $\Z+\Z\xi$ by forgetting a six-label. This
proves the divisibility. The second assertion
now follows since $u=3+2\sqrt2$ has order four
modulo three. Hence $v_3(s)=-v_3(D)<0$ as
$u^n\equiv1$, proving the claim about the
Perron pair.

There are only three possible partners, at
$l,g_1,g_2$. Thus $l=9,12$. At nine each $g_i$
must accompany a six, with
$g_i/3\equiv1\bmod3$. If the two are conjugate,
their field splits at three. It cannot be imaginary
since for a sole imaginary pair the codegree
divided by the absolute discriminant is a square.
Consequently
\[
                 8\cdot 4\cdot6^2\cdot9\cdot g_1g_2
\]
must be a square locally at three by the determinant
and $B_n=1$. Its unit part is a nonsquare.

At twelve the twelve must accompany a six, since
a single rational axis of valuation one cannot
accompany an inert pair. The same argument shows
that $g_1,g_2$ are rational, since one accompanies
a six and the other the Perron pair. At two the
two sixes have to meet each other. Indeed neither
four nor twelve is a possible partner, and at
most one six can meet the Perron pair.
The two evaluations therefore sum to two.
The calculation gives
\[
              (b_4,b_{12})=(0,8),(2,2).
\]
The first violates the norm bound, since the
two sixes have even evaluations and
$2((2/6)^2+(8/12)^2)>1$.

\subsection{The last four-column}

In the remaining case $s\to1/3$, $Q_D\to0$.
The four belongs to the Perron block since the
excesses $1/4,1/12$ cannot cancel. In particular
$v_2(D)>2$. Indeed at valuation two, writing
$p=p_0+\sqrt2\,p_1$ with integral vectors, we
have
\[
       \|p_0\|^2=(D+D')/4\equiv2\bmod4
\]
since $D=k_Du^{n/2}$ with $4\Vert k_D$. Yet
$p_0$ has the same reduction as the four-row.

Use $Y,U,A$ of Section~\ref{sec:threefixed}.
We have $Y_P=Y_{P'}=1$. Any further entries
on induction would give \eqref{eq:12sat}, with
neither entry on a six since its codegree is
not divisible by four. The only limiting
difference $1/6$ is from four and twelve, and
the exact pairing would make $s=1/3$ already.
Hence $Y|_{\mathcal I}=e_P+e_{P'}$. As in
Lemma~\ref{lem:twelvecost}, the even entry $U_A$
is two since $2s+Q_D<1$, and \eqref{eq:twolifts}
holds. At least one of the two additional vacuum
entries tends to zero along a subsequence since
their signed sum $1/2-s$ is nonconstant with a
limit. More explicitly, otherwise their reciprocals
would be algebraic integers with bounded conjugates
in the fixed quadratic field. In the rational
case divisibility of the denominators by eight
would give $1/6\le1/8$. In the irrational case
the difference projection would require
\[
                     1/9+1/36\le1/8 .
\]
This proves Theorem~\ref{thm:silverstatic}.
\hfill$\square$%

\section{A necessary four at discriminant eight}
\label{sec:silvermoving}

\begin{theorem}\label{thm:silvermoving}
Apart from finitely many rank-eight rings with
dimension field $\Q(\sqrt2)$, there are exactly
four rational formal codegrees. They include
a unique four, no five and at most one six.
The four has indicator evaluation zero in a
positive conjugate.
\end{theorem}

Take a sequence of distinct rings with this
field. We may pass to positive realizations
by Theorem~\ref{thm:silverratio}. By
Theorems~\ref{thm:pufour}, \ref{thm:fixedplane}
and~\ref{thm:silverstatic} we have two unbounded
pairs $D,D'$ and $H,H'$ with four fixed positions.
We use $D=qM P_n,H=M P_m$, $q$ a positive
integer, and
\[
     s=C_n/(qM),\qquad w=C_m/M,\qquad x=s+w .
\]
By Corollaries~\ref{cor:longgap}
and~\ref{cor:fixedmassrank}, $n-m$ and the
denominators of $s,w$ tend to infinity. In
particular no exact affine relation over $\Q$
between $s,w$ except a multiple of $s+w=x$
can persist on a subsequence. Write $d,e$ for
the limits of the two indicator sums and use
$s,w$ also for their limits.

\subsection{A strict inequality}

We have $x<1/2$. Indeed $x\le1/2$ follows by
the difference projection. If $x=1/2$, the
limiting masses are $s=w=1/4$, with $d=e=0$
by the two signs of \eqref{eq:fourblocks}. Thus
$q\to\infty$. Before taking limits, use
\[
  s^2+w^2-\frac4{B_n q^2 M^2}-\frac4{B_m M^2}
               \le1/8 .
\]
Since $M$ is even by the different, the integer
\[
      h=M(s-w)=M/2-2C_m,\qquad
      h^2\le8/B_m+8/(B_nq^2)
\]
has absolute value at most two eventually.
It cannot vanish. Since $C_n=q(C_m+h)$
and $2\Vert C_i$ for every $i$ by the trace
recurrence, $h=\pm2$ is impossible. If $h$ is
odd we have $2\Vert M$, so $m$ is odd by
the different. Then $H,H'$ are a whole dyadic
block since $v_2(N(H))=3$. This gives $e=w$,
a contradiction.

\subsection{A four with positive evaluation}

Suppose a four $A$ occurs and $b_A=2$.
By Theorem~\ref{thm:fourblocks} there is just
one such codegree. Then
\[
        Y|_{\mathcal I}=p=e_P+e_{P'}
\]
in the notation of Section~\ref{sec:threefixed}.
Otherwise there would be two more entries with
opposite signs. Neither can belong to a moving
pair by equality on orbits. The full pairing
$\sum Y_i/f_i=1/2$ then makes $s$ fixed.
Thus $A$ is in the Perron block at two. We have
$v_2(D)>2$, using the squared length modulo four
at the end of Section~\ref{sec:silverstatic}
if $v_2(D)=2$. As $2s+d\le1/\sqrt2$ in the
limit, the proof of Lemma~\ref{lem:twelvecost}
gives \eqref{eq:twolifts}. Again at least one
of the two additional vacuum entries tends to
zero along a subsequence, since the signed
sum is $1/2-s$. Rational entries would give
$s\ge3/8$. Irrational entries require
\[
  1/8\ge s^2+w^2+(1/2-s)^2+
                \sum_{I}\delta_I^2\ge1/8
\]
in the limit, with the sum over fixed moving
pairs. Consequently there is no such fixed
pair and $x=1/4$.

\subsection{The fives and sixes}

As in Section~\ref{sec:silverstatic}, take
the column $\beta$ of a rational five or of
a conjugate pair, with multiplicity denoted
here by $r=1,2$. The estimate
\eqref{eq:silverfive} applies with $r$ in
place of $q$. Its companion must use fixed
static positions, since five is inert. The
total of their entries in the source block
besides the source is $r(5-l)$. The sum on
the remaining positions outside the source
block and $P,P'$ is $-2r$.

At $r=2$ there are at most two possible
companion positions. Their squared cost is at
least $2(5-l)^2$ and the other entries cost
at least four by integrality. But
$2(l-2)^2+2(5-l)^2+4>10$. At $r=1$ and a
single companion position the bound becomes
\[
               (l-2)^2+(5-l)^2+2\le7 .
\]
Thus $l=3,4$ and the remaining entries are
two minus ones and zeros. Equality in the
twist estimate gives $\sum_i\beta_i/f_i=4/5$
on induction. The coefficient of $s$ is one
and that of $w$ is zero or $-1$, impossible.

A companion with more than one position must
use a conjugate pair of codegree $g$, totally
ramified locally. Indeed a cubic field cannot
be totally ramified at five since the character
fields are abelian. The reciprocal sum
$1/5+2/g$ gives $g\equiv15\bmod25$, and
$x<1/2$ requires $g<40$. Thus $g=15$ and the
last position is four or five. At four its
evaluation is zero by the preceding subsection
since $x=5/12$. Hence $d+e=2/3$, impossible
by $2x+|d+e|\le1$. At five one has $x=7/15$
and $d+e=7/15$, also impossible.

There is at most one six. To see this, two
rational sixes require two other static positions
at three since three is inert and they cannot
pair. These positions would each have codegree
at least twelve, by the congruence
$g\equiv3\bmod9$ on a rational local companion.
This contradicts $x<1/2$. A nonrational six-pair
has field $\Q(\sqrt{-3})$ and needs two further
positions with distinct nonrational residues at
two, as in Section~\ref{sec:highpu}. Two such
pairs are excluded by the same argument as there
since two ramifies in the dimension field.
With just one such pair its partners would
have equal even codegree $g<12$, and the only
possibilities besides six are eight and ten.
Neither can supply an inert quadratic pair
in this configuration. Indeed the difference test gives
discriminant $-4,8,-8$ at eight and $5,-4$
at ten. At ten the discriminant five would
be real, leaving just the one imaginary pair
at six, contrary to the square condition $6/3$
from duality.

In particular the exceptional $x=1/4$ with a
four of evaluation two is impossible, since
the three remaining static rows would have
to be three sixes.

\subsection{A fixed moving pair}

Two such pairs would give $8\le2+2/\rho_1=6$.
If there is one, say $I,I'$, with static positions
$f\le g$, then
\[
           8(1-1/f-1/g)^2\le2+1/\rho_1=4 .
\]
Without a four this requires $6,6$ or $6,7$,
excluded by the companion condition at three.
Thus $f=4$, $b_4=0$, and $7\le g\le23$.
Write $I=kP_i>I'$, $y=\chi_I(\nu)/I$,
$z=b_g/g$. The sum of three coordinates in
the plus estimate of \eqref{eq:pularge} gives
\[
   2(3/4-1/g)+1-z-4/I-2y\le\sqrt{3/2}.
\]
Since $z\le1/\sqrt2$ and $|y|\le\sqrt{8/I}$,
this gives $I<500$, so we may use $i\le8$ and
even $k\le150$. The determinant requires $g$ or
$2g$ square. Use \eqref{eq:sfourparity} on $I$,
and put $t=\Tr y$, $Q=1-z-t$. The tests are
\[
\begin{aligned}
 Q^2/2+2z^2+t^2&\le1,\qquad
 Q^2/x+g z^2+\Tr(I y^2)\le8,\\
 x^2/2+\delta_I^2&\le1/8,\qquad
 (2x\pm Q)^2/2+(2\delta_I\pm\epsilon_I)^2\le1/2 .
\end{aligned}
\]
We can omit $|t|=1$ since then $Vp$ would be
supported on the fixed pair and applying $S$
would bound the denominator of $s$. The only
possibility in \rankfile{checks/silvermoving.py}{\nolinkurl{checks/silvermoving.py}} is
\[
          I=8(2+\sqrt2),\quad g=8,\qquad
          \chi_I(\nu)=4+2\sqrt2,\quad b_g=4 .
\]

Here the four and eight are in different dyadic
blocks by \eqref{eq:fourhalf}. Each must meet an
unbounded pair since neither has locally integral
mass even on adding $1/I+1/I'=1/4$. In the block
of the eight the unbounded mass has valuation $-3$.
In the block of the four it has valuation $-2$
or $-1$. Thus $v_2(k_D)=4$ and the four is with
$H,H'$, since $2\Vert C_j$ and $M\mid k_D$.
In $U=4Se_A$ the entries on all these fixed
rows and $H,H'$ are even by the principal
congruence, since $v_2(I)=7/2$. The source entry
$l$ is zero or two by the norm bound. The source
block sum four requires $l=0$ since all other
positions there come in pairs. At least eight
more squares are needed there in addition to
the two at $P,P'$, contrary to the bound $8+2l$.

\subsection{Four rational codegrees without a four}

Suppose finally that there is no four. The
four positions have reciprocal sum strictly
above $1/2$. The first three have sum at most
$1/6+2/7$, so the last is below $42$.
Use \rankfile{checks/highpu.py\#L38}{\texttt{coarse}} from Section~\ref{sec:highpu}
with $c=8,j=2$, requiring a second multiple of
three in the presence of six. When the four
codegrees are distinct require their product
or twice their product to be square by the
determinant. The resulting lists are
\[
 \begin{array}{c|l}
  (6,7,7,l)&9,12,15\\
  (6,7,9,9),\ (6,8,8,9)&\\
  (7,7,7,l)&8,10\\
  (7,7,8,l)&8,10\\
  (7,8,8,9)&
 \end{array}
\]
by \rankfile{checks/silvermoving.py}{\nolinkurl{checks/silvermoving.py}}. A lone
multiple $10,15$ of five is impossible by
inertness. A nine cannot accompany a six
at three, even taking two nines by reciprocal
integrality. At $(6,7,7,12)$ the six and twelve
must agree at three, whereas $b_6\not\equiv
b_{12}\bmod3$ throughout the calculation.
At $(7,8,8,9)$ the determinant fails at seven.

\paragraph{Three sevens.}
At $(7,7,7,8)$ the determinant requires an
imaginary pair of sevens over $\Q(\sqrt{-7})$
and one rational seven. Indeed a cubic orbit
would have square discriminant. Use $\gamma$
equal to seven times the $S$-column of the
rational seven. As with the five-column this
is integral, supported on seven-power twists,
and has zero entry at the eight. Write $l$
for its source entry, $a$ on the other two
sevens and $z$ on $H,H'$. Its sum and first
twist moment give
\[
       l+2a+2z=5,\qquad
       (l-3)^2+2a^2+2z^2\le14 .
\]
For the second use the squared norm $49$ and
first moment $7l$, taking normalized traces
which are at least $-1/6$. Its companion
cannot be the two sevens by reciprocal
integrality. Thus $7-l=1$ or $z$, since seven
splits. The first gives even $l$. In the
second, $l$ must be five, and then $a=-2,z=2$
violate the bound.

\paragraph{Two sevens.}
At $(7,7,8,8)$ the two sevens are rational
by the determinant and the possible fields
at eight. The sum of the two eight-evaluations
is six in the calculation. If the eights are
conjugate, the Gaussian case fails since $8/4$
is not a square. At discriminant $8$ or $-8$
write the row $a+\sqrt{\pm2}\,b$. Then
$\|a\|^2=4$, so the integral part of the
evaluation is even, whereas it must be three.
Thus the eights are rational with even evaluations
two and four by the norm bound. They lie in
different dyadic blocks by \eqref{eq:fourhalf}.
Each block contains one moving pair.

Call the eight with the Perron pair $A$ and
the other $B$. Set $J_C=4Ve_C$ for $C=A,B$.
These columns have sum four on their own
block and zero on the others, by the same
twist support argument as for $Y$. The two
Perron entries are $b_C/2$. Consequently
$(J_B)_A=-b_B$, so $b_B=2$ by the squared
norm $16$. By symmetry the entries of $J_A$
on $P,P',H,H',A,B$ are
\[
                        2,2,1,1,0,-2 .
\]
The entries on the sevens vanish. In the
limit $d=s-3/8,e=w-1/8$ by the block identities.
The inner product with $Vp$ on induction
therefore tends to
\[
           4d+2e-1=2s+2x-11/4,\qquad x=13/28 .
\]
Its absolute value exceeds $11/10$ since
$s\le1/\sqrt8$. But the full pairing vanishes,
and the product of squared norms off induction
is at most
\[
             2(2-1-1/4-8/49)<(11/10)^2 .
\]
This proves Theorem~\ref{thm:silvermoving}.
\hfill$\square$%

\section{Four lists at discriminant eight}
\label{sec:silvercolumns}

\begin{theorem}\label{thm:silvercolumns}
In the setting of Theorem~\ref{thm:silvermoving},
apart from finitely many rings the rational
codegrees, their indicator evaluations, the
valuations $V_0=2v_2(D),W_0=2v_2(H)$ and
the discriminant $\Delta$ of any nonrational
static pair occur in the following table.
An entry one for $\Delta$ means all four
static characters are rational.
\[
 \begin{array}{c|c|cc|c}
   \text{codegrees}&\text{evaluations}&V_0&W_0&\Delta\\\hline
   4,6,8,48&0,2,2,14&10&4&1\\
   4,7,8,14&0,1,2,6&8&4&1\\
   4,8,8,8&0,2,2,2&8&3,5,7&1\\
   4,8,8,8&0,2,2,2&8&6&8,-8\\
   4,8,8,16&0,2,2,6&10&4,8&1
 \end{array}
\]
All rational rows in the table of codegree
divisible by four have the same residue at two
as the Perron row. The evaluations at a nonrational
pair are given by their mean.
\end{theorem}

The key additional test uses the columns at the
powers of two together. The Gram matrix of the
forgotten objects has integer entries. These give
congruences between two traces, independently of
the sizes of the entries of the character table.
We also use the kernel of a matrix of second
moments to detect a fixed reciprocal sum.

\subsection{A finite range}

We have the four fixed codegrees $4,g,h,l$ with
$6\le g\le h\le l$, $h\ge7$. Put
\[
      x_0=3/4-1/g-1/h,\qquad x=x_0-1/l<1/2 .
\]
Thus $g\le11,h\le23$. Use the tests of
Section~\ref{sec:highpu} for two unbounded pairs
with $c=8$. For a selection of static orbits
with mean indicator ratios $z_i$ per position,
we can require $2\sum z_i^2<1$. Indeed equality
forces $Vp$ to be supported on those orbits
and constant on each one. Then $SVp=T^2Sp$
makes $s$ fixed by reading the vacuum entry.
This also works with means over equal codegrees.

If $x_0>1/2$ the excess is at least $1/(4gh)$.
Otherwise for the two mean ratios $z,z'$ at $g,h$
we have
\[
             |1-z-z'|+2x_0-1\ge1/30 .
\]
This small calculation is \rankfile{checks/silvercolumns.py\#L26}{\texttt{cutoff}} in
\rankfile{checks/silvercolumns.py}{\nolinkurl{checks/silvercolumns.py}}, using just the
parity, Parseval and $2(z^2+(z')^2)<1$.
For $l>8192$ the correction
$2/l+\sqrt{8/l}$ is smaller than $1/30$,
contrary to $2x+|d+e|\le1$. Thus the single
bound $8192$ suffices.

For equal positions allow the quadratic fields
of Section~\ref{sec:highpu} and the cubic fields
of conductors seven and nine. Indeed a triple
would have codegree below twelve, so these are
the only cubic possibilities by the conductor.
Write $\Delta$ for the field discriminant, or one
when all rows are rational. We require $ghl|\Delta|$
to be square or twice a square. When all rows
are rational, for $p=3,5$ each position with
$p\Vert f$ needs another with $p^2\mid f+f_*$
by inertness. In every case a six needs a
second multiple of three. After the scalar tests
in \rankfile{checks/silvercolumns.py\#L50}{\texttt{data}}, the only nontrivial values of
$\Delta$ are
\[
                  -7,\ 5,\ -3,\ 8,\ -8,\ 12 .
\]
In particular two does not split at a conjugate
pair of even codegree. We now separate the
evaluations of repeated rational characters,
retaining a common mean only at a quadratic
pair. This mean is integral by the parity of
the sum.

\subsection{The blocks and the four-column}

Form dyadic blocks as in
Section~\ref{sec:threefixed}, keeping the two
members of each moving pair together. A fixed
odd label is isolated. We can join the two
isolated positions of a conjugate odd pair
for the calculation. No rational even character
is isolated. A rational character of codegree
of valuation one needs a single local partner.
For a moving partner $F$ the conductor gives
$v_2(N(F))=4$. Impose \eqref{eq:fourhalf}
on rational characters in a common block,
also in the presence of a nonreal pair as in
Section~\ref{sec:twelvebound}. A conjugate pair
of eights cannot share the four-block, by
Section~\ref{sec:threefixed}. Use the determinant
parity on each block, subtracting three from
the norm valuation of each moving pair, and
$v_2(\Delta)$ for a static quadratic pair.
Blocks of fixed rows alone must have locally
integral mass.

For a block $J$ let $a_J$ be one plus the
dyadic valuation of the denominator of its
fixed mass. Use
\[
  i=v_2(k_D),\quad j=v_2(k_H),\quad
  V_0=2i+[n\text{ odd}],\quad W_0=2j+[m\text{ odd}] .
\]
The valuations of $s,w$ are $1-i,1-j$.
Thus a block with just one moving pair has
its corresponding index $i$ or $j$ equal to
$a_J$. Here we use $i,j\ge1$ by the different.
If both pairs occur together then $i=a_J>j$
or $i=j>a_J$. Impose $V_0\ge W_0$,
$V_0\ge2a$ for $a$ the largest valuation of
a static codegree, and the different bounds
$V_0,W_0\ge3$ with isolation at three in these
doubled valuations. In the equal case $i=j$
we can represent all $i\ge2a$ by $2a$, since
both traces below then vanish modulo $2^{2a}$.
Keep the parities of $n,m$.

Use all the four-column tests of
Section~\ref{sec:threefixed} with $Y_P=0$ and
the actual last codegree $l$. Here the last
position contributes $2/l,2b_l/l$ in $Sp,Vp$,
and $(b_l-1)/l$ to its block identity. Impose
the congruence on $f_i U_i/4$ in the source block
and the principal parity of $U_H$. If the first
moment bound is attained on induction, the exact
pairing with $Se_P$ requires $U_H=1$ since
$s$ has unbounded denominator. For the same
reason $\|Y|_{\mathcal I}\|^2=4$ requires $Y_H=0$.

Before extending the calculation, make the
following removals in \rankfile{checks/silvercolumns.py\#L195}{\texttt{retained}}.
\begin{itemize}
\item With a six the only nonrational option
has two twelves. They cannot accompany the six
at three since $1/6+2/12=1/3$. For rational
companions use $b_6\equiv b_f\bmod3$ when the
position with $f\equiv3\bmod9$ is unique.
\item At three tens a rational ten has no
companion at five. Neither one nor two other
tens give integral total reciprocal mass there.
\item The other occurrences of a nonrational
twelve have discriminant eight and the same
residue as the four. The rational part of
the twelve-row would have squared length six,
impossible modulo four. At a conjugate pair
of eights use evenness of the mean evaluation,
as at the end of Section~\ref{sec:silvermoving}.
\end{itemize}
This leaves
\[
\begin{gathered}
  (4,6,8,48),\quad(4,7,7,16),\quad(4,7,8,14),\quad
  (4,7,14,16),\\
  (4,8,8,l)\quad(l=8,16,32),\qquad (4,8,9,16).
\end{gathered}
\]

\subsection{A joint calculation with small columns}

Take all rational static characters $B$ whose
codegrees $r$ are powers of two. Use on induction
the integral columns
\[
             U^B=rSe_B,\qquad Y^B=(r/2)Ve_B .
\]
Integrality follows from the character and
insertion formulas of \cite[\S14.1]{R7}, since
$rV_{BJ}$ is even for an induction label $J$.
On $P,P'$ the entries are one and $b_B/2$
respectively. The columns are constant on
character orbits. They vanish at odd positions.
Indeed $Se_B$ is supported on two-power twists
by isolation at all other primes. Thus the
block sum argument for four gives sums $r,r/2$
on the source block, zero elsewhere. The
principal central congruence gives
\[
          U^B_i\equiv [2v_2(f_i)=V_0]\pmod2 .
\]
Also $f_i U_i^B/r=\chi_i(FB)$ is integral and
has the residue of $U_B^B$ in the source block.
At rational even rows $i$, $f_iY_i^B/r$ is
integral by symmetry. The first twist moment
gives $\sum_i (U_i^B)^2\le(r^2+r U_B^B)/2$
on induction.

\paragraph{The two traces.}
Write $(a,v)=(r,U^B)$ or $(r/2,Y^B)$. Then
$f_i v_i/a$ are the evaluations of an integral
vector in the ring, namely $FB$ or $\nu_2^B$.
Consequently for two such records $(a,v),(b,z)$
we have
\begin{equation}\label{eq:silvergrams}
   v_Pz_P\Tr D+v_Hz_H\Tr H+
          \sum_{i\ \mathrm{static}} f_i v_i z_i
                      \equiv0\bmod ab
\end{equation}
by the based pairing. We test both traces modulo
the square of the largest $r$, requiring
valuations $i+1+[n\text{ odd}]$ and
$j+1+[m\text{ odd}]$ respectively. This uses
$\Tr P_n=B_n C_n$.

\paragraph{The positive forms.}
Write $E$ for the span of the selected source
labels. Write $S_0,V_0'$ for the forms of $S,V$
on this subspace, $N$ for the identity form, and
$A,B_0$ for the matrices taking a source vector
to the restrictions of $S,V$ to induction. Take
as basis $r e_B$ at a label of codegree $r$.
We use
\[
 N+V_0'+j S_0\succeq0\quad(j=-2,2,4).
\]
The first two are as before. For the last,
compress locally at two as in \eqref{li:trivial}.
The other factors act trivially on $E$ by
isolation and the residue block identity. The
spectral pairs at two on upper triangular
invariants are
$(1,1),(-1/2,1),(0,-1),(0,0)$, giving the claim.

Set
\[
 R=\tfrac14(N+2S_0+V_0')-A^t A .
\]
In addition require
\begin{equation}\label{eq:silverpsd}
       \begin{pmatrix}
          R&S_0-A^t B_0\\
          S_0-B_0^t A&N-B_0^t B_0
       \end{pmatrix}\succeq0.
\end{equation}
To see this, compress first to the space fixed
by the full upper triangular group, writing
$\widehat S,\widehat V$ for the two compressed
operators. Their entries against induction
orbit sums are unchanged, since these sums
are upper triangular invariants. In particular
we recover $A,B_0$ on induction by orbit
constancy. On the subrepresentation generated
by $E$ only the local factor at two acts.
The same four spectral pairs give
\[
  \widehat S^2\le(I+2\widehat S+\widehat V)/4,\qquad
  \widehat S\widehat V=\widehat S,\qquad
  \widehat V^2\le I .
\]
Subtract the Gram matrix on induction to obtain
\eqref{eq:silverpsd}.

Finally if $v\in\ker R$ then
\[
                       (Av)_P=(Av)_H .
\]
Indeed for the corresponding source vector $a$
the twist-one part of $Sa$ is $Av$, and there
are no twists above order four on $Sa$, by
the argument of \eqref{eq:fourY}. Hence the
twist-one part is
$(I+T+T^2+T^{-1})Sa/4$. Applying $S$ and reading
the vacuum gives a fixed rational combination
of the source coefficients. Here $S^2$ has zero
entry against the vacuum, the two first moments
give $S_{P,B}$ and the second gives $V_{P,B}$.
Taking rational $v$ in the kernel now proves
the assertion by the unbounded denominator of
$s$. These tests in \rankfile{checks/silverpower.py}{\nolinkurl{checks/silverpower.py}}
give exactly the rows of
Theorem~\ref{thm:silvercolumns}.
\hfill$\square$

\subsection{The local Weyl coefficient at equality}

\begin{theorem}\label{thm:silverfinite}
Only finitely many rank-eight Grothendieck rings
of complex fusion categories have dimension field
$\Q(\sqrt2)$.
\end{theorem}
\begin{proof}
On a sequence of distinct rings take the positive
conjugate and pass to one row of the table in
Theorem~\ref{thm:silvercolumns}. The four lists
have a common feature. With $Q=d+e$ and $x=s+w$,
their values are
\[
             (x,Q)=(7/16,1/8),\ (23/56,5/28),\
                    (3/8,1/4),\ (7/16,1/8).
\]
In particular $2x+Q=1$ in every case.

On the modular space write $z,z_H$ for the
normalized differences of the two induction
pairs, taking the label of the larger codegree
first. They are orthogonal unit vectors fixed
by the upper unipotents and of diagonal type
$\eta=(8/\cdot)$, the even quadratic character of
conductor eight. Let $C$ denote the
compression of $2S+V$ to this upper triangular
type. Its column on $z$ has entries at $z,z_H$
tending to $-(2s+d),-(2w+e)$ respectively.
Here the large-member entries of $V$ tend to
zero by Parseval. Consequently
\[
          \liminf\|Cz\|^2\ge(2x+Q)^2/2=1/2 .
\]

Let $E_{\rm odd}$ project onto the joint
invariants of all odd local factors. At two
the compression of $2S_2+S_2 T_2^2 S_2$ on
this type has norm at most $1/\sqrt2$ by
Lemma~\ref{li:shell}. In detail,
the two summands are supported on the level-eight
invariants and their orthogonal complement,
respectively, each with bound $2/\sqrt8$.
At odd primes the upper triangular type is
trivial. By Bruhat the two summands have the
same compressed odd factor, with local eigenvalues
$1,-1/p,0$ and the first occurring only on
group invariants, as in
Section~\ref{sec:vanishing}. Thus
\[
       \|Cz\|^2\le
       \tfrac12\|E_{\rm odd}z\|^2+
       \tfrac1{18}\|(1-E_{\rm odd})z\|^2 .
\]
This follows on each tensor product of local
representations. It proves that
$\|(1-E_{\rm odd})z\|\to0$. The full Weyl
matrix $S$ and its dyadic factor $S_2$ agree
on the image of $E_{\rm odd}$. In particular
\[
  \langle z+z_H,S_2z\rangle
       =\langle z+z_H,Sz\rangle+o(1)
       =2/D+2/H-x+o(1)\longrightarrow -x .
\]

This is impossible by Lemma~\ref{lem:localcolumns}.
Indeed the coefficient on the left belongs to
$\sqrt2\,\Q$. In the Galois formula the two
normalizations combine into the rational
factor $1/2$ and the source difference
transforms by $\eta$. It is integral away from
two, and $2^6$ times it is integral at two
since $v_2(D)\le5$ in the table. Its absolute
value is at most $\sqrt2$ by unitarity. Thus
it belongs to a finite set of trace-zero numbers,
whereas $-x$ is rational and nonzero.
\end{proof}

\begin{corollary}\label{cor:onlygold}
Apart from finitely many rank-eight rings, the
field of the Frobenius--Perron dimension is
$\Q(\sqrt5)$ and every realization has a
pseudo-unitary Galois conjugate.
\end{corollary}
\begin{proof}
Combine Corollary~\ref{cor:unitgcd} and
Theorems~\ref{thm:silverratio}
and~\ref{thm:silverfinite}.
\end{proof}
\section{Two local coefficients at five}
\label{sec:goldlocal}

By Corollary~\ref{cor:onlygold} it suffices for
finiteness to consider the positive case over
$K=\Q(\sqrt5)$. We give a restriction for the
five-labels which uses both parities of a local
Weyl coefficient. Throughout this section work
in the positive center, in the simple commutative
case, with the notation of
Sections~\ref{sec:golden} and~\ref{sec:threefixed}.
We use $p=e_P+e_{P'}$, $z=(e_P-e_{P'})/\sqrt2$,
$S_l$ for the Weyl element at a prime $l$,
and $\eta$ for the quadratic character of
conductor five.

\begin{lemma}\label{lem:goldlocal}
Suppose the geometric block of the Perron
character at five consists of $P,P'$ and one
rational character of codegree five or one
conjugate pair of characters of codegree five.
Let $r=1,2$ respectively. Suppose $v_5(D)=1$.
Put
\[
 \delta=1/D'-1/D,\qquad
 \epsilon=\chi_{P'}(\nu)/D'-\chi_P(\nu)/D,\qquad
 t=\sqrt5\langle z,S_5z\rangle .
\]
Then $t=0$ for $r=1$, and $t=\pm1$ for $r=2$.
In particular
\begin{equation}\label{eq:goldlocal}
          \sqrt5\,\delta\le(3-t)/4,\qquad
          \sqrt5(2\delta+\epsilon)\le(3+t)/2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $a$ for the sum of the $r$ additional
positions and $\beta=5Sa$. The vector $p+a$
is invariant at five by the block identity.
The vector $a$ is invariant at every other prime
by isolation. Hence
\begin{equation}\label{eq:goldfivep}
             S_5p=p+a-\beta/5 .
\end{equation}
In particular $5(S_5p)_P=5-r$. By
Lemma~\ref{lem:localcolumns} all entries of
$5S_5(e_P-e_{P'})$ are algebraic integers
transforming by $\eta$. Thus they belong to
$\sqrt5\Z$. At every position the two columns
$5S_5p$ and $5S_5(e_P-e_{P'})$ agree modulo
two. In particular the numerator after dividing
by $\sqrt5$ has parity $5-r$ at $P$.
The entries of the difference column at $P,P'$
are opposite by its diagonal type. Its entry
at $P$ is $\sqrt5\,t$. By the local form of
Lemma~\ref{li:projection} we have $|t|\le1$, giving
the asserted alternatives.

For the inequalities compress to the upper
triangular type $\eta$, with trivial type at the
other primes. Write $M_5$ for the compression
of $S_5$. The operator $C=-\sqrt5 M_5$ is a
self-adjoint contraction. Indeed the central
element at five acts trivially on this type.
At the other primes use the local compressions
of \eqref{li:trivial}. At two the joint spectrum
for $S_2,S_2T_2^2 S_2$ is contained in
\[
   \{(1,1),(-1/2,1),(0,-1),(0,0)\}.
\]
At the remaining primes besides five the two
compressed operators agree by Bruhat, and their
product over those primes has eigenvalues in
$[-1/3,1]$. At five the compressed factor of
$V$ is $-M_5$ since $\eta(2)=-1$.
Thus on a joint eigenspace the two operators
$-\sqrt5 S,-\sqrt5(2S+V)$ after compression
have eigenvalues
\[
                  c_0 h b,\qquad c_0 h(2b-j)
\]
where $c_0\in[-1,1]$ is the eigenvalue of $C$,
$h\in[-1/3,1]$, and $(b,j)$ is in the displayed
list. They are at most $(3+c_0)/4,(3-c_0)/2$,
respectively, by checking the endpoints.
Take expectations on $z$ using
$\langle z,Sz\rangle=-\delta$ and
$\langle z,Vz\rangle=-\epsilon$ by the
insertion formula. This proves \eqref{eq:goldlocal}.
\end{proof}

\subsection{Interchange of two differences}

\begin{lemma}\label{lem:goldswap}
Consider a sequence with $D\to\infty$ along
which $s=\Tr(1/D)$ has unbounded denominators.
Pass to a subsequence on which the denominators
tend to infinity.
Suppose the hypotheses of Lemma~\ref{lem:goldlocal}
hold, with either $r$. There cannot also be a
rational four $A$ with
\[
      v_2(D)>2,\qquad
      (2Ve_A)|_{\mathcal I}=p .
\]
\end{lemma}
\begin{proof}
Pass to convergent subsequences of the masses
and indicator sums, denoting limits by a subscript
zero. In particular $\delta\to s_0$ and
$\epsilon\to d_0$ by Parseval. By the difference
bound $2s_0+d_0\le2/\sqrt5<1$. The four-column
calculation of Lemma~\ref{lem:twelvecost}, up to
\eqref{eq:twolifts}, therefore applies. Thus
\[
        2Ve_A=p+v,\qquad
        v=\varepsilon_L e_L+\varepsilon_M e_M,\qquad
        \sum_{i=L,M}\varepsilon_i q_i=1/2-s
\]
for two signs and two labels of twist one outside
induction, with $q_i=S_{P,i}$. The vector $v$ is
the part outside induction of $4Se_A$ at twist
one.

If $r=2$, the column $\beta$ has entries two
at $P,P'$ and entry three at both fives, by the
block sum. Its pairing with $4Se_A$ on twists
other than one is zero by the relatively prime
twist supports, and $\beta_A=0$. Hence
$\beta^t v=-4$. The first twist moment allows
only $34$ squares at one, of which $26$ are
already used on these induction entries.
Thus $\beta=-2v$ on the remaining twist-one
positions. Pairing with $Se_P$ and taking the
normalized trace of the first moment gives
\[
                   8/5=2s+6/5-2(1/2-s)
\]
as in Section~\ref{sec:threefixed}. This makes
$s$ fixed.

Suppose $r=1$. Then $s_0\le3/(4\sqrt5)$.
At least one of $q_L,q_M$ tends to zero upon
passage to a subsequence. Otherwise their
reciprocals, algebraic integers with bounded
conjugates, could take only finitely many values,
as in Section~\ref{sec:threefixed}. If both are
rational they are at most $1/8$ by the dyadic
congruence there, which would give $s_0\ge3/8$.

Thus $\varepsilon_L q_L,\varepsilon_M q_M$ are
conjugate elements of $K$.
Indeed the diagonal action fixes their signed
sum vector $v$, and these vacuum entries belong
to $K$ by forgetting. Hence
\[
           y=(\varepsilon_L e_L-\varepsilon_M e_M)/\sqrt2
\]
has diagonal type $\eta$. Now $p+v$ is fixed
by $S_5$, since $e_A$ is invariant at five
and $V$ acts on it only at two. From
\eqref{eq:goldfivep},
\[
               \langle v,S_5p\rangle=2/5 .
\]
The two signed entries agree by the diagonal
action. Thus at each of $L,M$ the column $5S_5p$
has an odd entry. By the parity argument of
Lemma~\ref{lem:goldlocal} we obtain
\[
                  |\langle y,M_5 z\rangle|\ge1/\sqrt5 .
\]
As $\|M_5\|\le1/\sqrt5$ on this type, $M_5$
interchanges $y,z$ up to a common factor
$\pm1/\sqrt5$.

The full compression of $S$ on the type commutes
with $M_5$ by the local product decomposition.
Its two diagonal entries on $y,z$ are therefore
equal. The off-diagonal entry is
$\varepsilon_L q_L-\varepsilon_M q_M$, by
Galois transport on the vacuum index. The norm
bound on this two-dimensional compression gives
\[
             |\delta|+|\varepsilon_L q_L-
                       \varepsilon_M q_M|\le1/\sqrt5 .
\]
The limit of the left side is $1/2$, a
contradiction.
\end{proof}
\section{A single irrational pair over the golden field}
\label{sec:goldtails}

\begin{theorem}\label{thm:goldtails}
There are only finitely many rank-eight
Grothendieck rings with dimension field
$\Q(\sqrt5)$ and six rational formal codegrees,
counting positions.
\end{theorem}

Assume the contrary. By the preceding sections
take a sequence in the simple commutative case,
working positively, with $D\to\infty$. By
Theorems~\ref{thm:pufour} and~\ref{thm:fixedplane}
there are four fixed supplementary codegrees
$f_1\le f_2\le f_3\le f_4$, and two rational
codegrees $g_1,g_2$ tending to infinity.
Put $x=1-\sum_i1/f_i$, so
\begin{equation}\label{eq:goldtailsmass}
                 s=x-1/g_1-1/g_2\longrightarrow x .
\end{equation}
In particular the reduced denominator of $s$
tends to infinity.

\subsection{A short range}

Write $b_i$ for the mean indicator value at
$f_i$ over equal positions, and $d$ for the
limit of the indicator sum at the Perron pair.
Thus $d=1-\sum_i b_i/f_i$. As in
Section~\ref{sec:highpu}, use the tests of
\rankfile{checks/goldtails.py\#L9}{\texttt{coarse}} with one unbounded moving pair.
There is at most one four and all the other
positions have codegrees at least five.
We have
\[
          2x-1\le d,\qquad 4x+d\le3/\sqrt5 ,
\]
giving $x<391/1000$ and $f_3\le12$.
If $f_4>512$, only $4,5,5$ or $4,5,6$ can
occur at the first three positions. In the
second case $b_1/4+b_3/6\le5/6$ by evenness
and the norm projection. Thus in either case
$4x+d\ge3/2-4/512-1/8$, using
$|b_4|/f_4\le\sqrt{8/f_4}$. This is impossible.
The scalar tests give $1007$ lists with
evaluations, in \rankfile{checks/goldtails.py}{\nolinkurl{checks/goldtails.py}}.

\subsection{Characters at two}

We claim that in \rankfile{checks/goldtails.py}{these lists}
\begin{equation}\label{eq:goldtailsdyad}
              \sum_{2\Vert f_i}(b_i-1)/f_i=0 .
\end{equation}
Each rational character in the sum needs a single
totally ramified partner at two. This cannot be
the inert dimension pair. It cannot come from
$g_1,g_2$ alone, since the indicator excess of
the rational character is nonzero and that of
any unbounded static orbit tends to zero by
Parseval. Here we use the dyadic identity of
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. A single rational
partner must have valuation one as well. With
at least one valuation-one position, the only
repeated even fixed codegrees are $6,8,10$.
A quadratic partner at $f$ of field discriminant
$\Delta$ would require $2v_2(f)-v_2(\Delta)=1$
by the conductor and maximality of the projected
order. This fails for a ramified quadratic
field at all three values.

As in Section~\ref{sec:silverstatic}, at six
all the characters are rational. To recall the
argument, the only other orbits would be pairs
over $\Q(\sqrt{-3})$. Their two distinct
nonrational residues at two would have to find
partners, with four distinct residues if two
such pairs occur, since the alternative gives a
nonidentity line. The fixed lists with a six
and a repeated ten have just one six. Work over the unramified splitting extension
at two. Each six-axis there requires a single
totally ramified partner. If one of a conjugate
pair were partnered with $P$ or $P'$, the other
would be partnered with the other Perron label
by Frobenius. On the block containing $P$ the
dyadic identity gives in the limit
$b/6=x+1/6$ for the common evaluation $b$,
since Frobenius conjugates $K$ and the entry
at $P$ tends to zero. This is impossible for
$11/20-1/3\le x<391/1000$ and even $b$.
Otherwise only $g_1,g_2$ are available for
these partners. The dyadic identity on the
union would require $b=1$. Evenness here follows
by summing squares in residue as in that section.

At ten the only possible quadratic pair has
field $K$. Indeed the difference and conductor
leave additionally the Gaussian field, where
the imaginary part would be antisymmetric of
squared length five. For a pair over $K$, the
coefficient of $\phi$ has squared length four
by the row difference. If all its entries were
even, its sole nonzero coordinate would violate
orthogonality to the Perron row. Hence again
the residues at two are distinct and nonrational.
A repeated ten occurs only in $(4,5,10,10)$
and $(4,6,10,10)$. The two unbounded positions
would have to supply the partners, making the
mean evaluation one. This is already sufficient
for \eqref{eq:goldtailsdyad}.
The claim follows by summing the block identities.

This leaves $390$ lists. The only remaining
positions of valuation one at two are two
rational sixes with mean evaluation one. In
particular when present these sixes form a
block together at two.

\subsection{A three-local obstruction}

Suppose there are two sixes $B,C$. Write
$D=k_D P_n$. Since the least common multiple
of the six static codegrees divides $T_n-2$,
as proved in Section~\ref{sec:silverstatic},
$u^n\equiv1$ at three. It follows that
$v_3(s)=-v_3(D)<0$, using divisibility by six.
Thus the Perron pair needs an additional
position at three. Each six needs a separate
partner as well. Indeed three is inert and
$2/6$ is not integral at three. There are at
most three other positions divisible by three
in the lists. Consequently the block or blocks
on $P,P'$ have just one other position in total,
and each six has a single other position.

Use $\gamma=3S_3 e_B$. It is integral and
rational by Lemma~\ref{lem:localcolumns}, and
its sums on three-blocks are three on the
source block and zero on the others. Its two
Perron entries are equal since the diagonal at
five commutes with $S_3$. Write $j$ for their
common value and $l$ for its entry at $B$.
By the first local twist moment, as in
Section~\ref{sec:shortthree},
\[
                l^2+(3-l)^2+6j^2\le3+2l .
\]
Here the extra position with the Perron pair
has value $-2j$. Thus $j=0$. The same holds at
$C$. But $e_B+e_C$ is invariant away from three
by the block at two and isolation elsewhere.
The vacuum entry of $S_3(e_B+e_C)=S(e_B+e_C)$
is $1/3$, a contradiction.

\subsection{The prime seven}

Whenever seven occurs the fixed multiples of
seven are $(7),(7,7)$ or $(7,28)$. We first
show $v_7(D)=1$. Take a rational seven or the
sum of the conjugate sevens over $\Q(\sqrt{-7})$,
writing $a$ for the vector and $r=1,2$ for the
number of positions. These are all possibilities
by the difference bound. The source has a single
totally ramified partner by the conductor, also
in the second case since the conductor on the
quadratic field at seven is its maximal ideal.
There are at most two positions for this partner.
Put $\gamma=7Sa$. Its common source entry $l$
and the entries $y_i$ on induction away from
the source and the Perron pair satisfy
\[
          r(l-3)^2+\sum y_i^2\le16r-2r^2,
          \qquad l\equiv rD/7\pmod{\mathfrak p_7}
\]
by the first moment and principal congruence
as in Section~\ref{sec:silvermoving}.
Here $\mathfrak p_7$ denotes a prime above
seven. The companion entries sum to $r(7-l)$.
The bound excludes every multiple of seven for
$l$, proving the valuation claim.

Again $u^n\equiv1$ in residue and $s$ is
nonintegral at seven. The inert Perron pair
cannot use just one other position. Such an axis
has valuation one, requiring a totally ramified
partner. Nor can the source or its companion be
in either Perron block. If there is an additional
rational seven or a twenty-eight, it cannot
partner the first seven by reciprocal integrality,
and it too requires a totally ramified partner.
This leaves at most one position available for
the Perron pair, which proves the exclusion.
The exclusions at three and seven leave $351$ lists.

\subsection{The block at five}

Suppose five occurs. Four fives are impossible
by Section~\ref{sec:highpu}, and a triple
includes a rational character. Take one rational
five or one conjugate pair over $K$, with vector
$a$ and size $r=1,2$. As in
\eqref{eq:silverfive} use $\beta=5Sa$, with
common source entry $l$, entries $r$ on $P,P'$
and remaining induction entries $y_i$. We have
\begin{equation}\label{eq:gtbeta}
  v_5(D)=1,\quad 1\le l\le4,\qquad
  r(l-2)^2+\sum y_i^2\le9r-2r^2 .
\end{equation}
Indeed here too the source requires one totally
ramified partner on at most two positions. Among
the surviving lists the only repeated fixed
multiple of five is five itself. On the Perron
factor the conductor is the maximal ideal
since $v_5(D)=1$ and the field has discriminant
five. Hence that projection is maximal as well,
and the Perron pair needs one other totally
ramified factor by Proposition~\ref{li:conductor}.

We claim that these two factors accompany one
another. Otherwise the two companion sums of
$\beta$ are $r(5-l)$ and $-2r$. With at most
two entries for each, \eqref{eq:gtbeta} already
excludes $r=2$. For $r=1$ let $i,j$ be the
numbers of companion entries in the source
and Perron blocks, respectively. The entries
on a companion pair agree. Thus
\[
         (l-2)^2+(5-l)^2/i+4/j\le7,\qquad
         i\mid 5-l,\qquad 1\le i,j\le2 .
\]
This gives $l=3$ with $(i,j)=(2,1),(1,2),(2,2)$,
or $l=4$ with $(1,2)$. The source cannot have
another pair of fives as partner by reciprocal
integrality. At $l=3$ the Perron pair cannot
have such a partner either, since its entries
would be $-1$ and every five-entry is congruent
to $l$ modulo five. Thus at $l=3$ any companion
pair must use both unbounded positions, so that
$(2,2)$ is impossible.

In each remaining case the first moment bound
is attained on induction. Hence all nonzero
entries off induction have primitive fifth
twist, and
\[
                4/5=\sum_{i\in\mathcal I}\beta_i/f_i
\]
exactly by pairing with $Se_P$ as before.
If $i=1$ and the companion pair in the Perron
block uses both unbounded positions, this is
impossible by \eqref{eq:goldtailsmass}, since
each of those positions has entry $-1$. If
that pair is fixed then $l=4$ and at most one
of the two unbounded positions can have nonzero
entry, equal to one. Again the right side would
be strictly below its limit.

It remains to consider $l=3,(i,j)=(2,1)$.
The two unbounded positions have entry one.
Let $f$ be the fixed codegree with entry $-2$,
and $h,k$ the two with zero entry. Then
\[
               3/f+1/h+1/k=3/5 .
\]
By the principal congruence $f/5\equiv1\bmod5$.
At five the first term alone is $3/5$, and at
$f\ge30$ we would need $1/h+1/k\ge1/2$
with at most one four. This proves the claim.

We therefore have $l=3$ and
\eqref{eq:goldfivep}. A rational five must
be unique. Indeed every other five would have
entry $-2$ by \eqref{eq:gtbeta} and the
congruence. Two such entries are too costly.
One would require two other entries one and
attainment of the first moment bound. This
gives the same displayed equation with $f=5$,
even allowing variable $h,k$, and is impossible.

\subsection{The two kinds of five}

For a rational five, Lemma~\ref{lem:goldlocal}
gives $x\le3/(4\sqrt5)$. In the lists this
leaves a four $A$ and at least one eight.
For two conjugate fives, the same lemma
excludes every list except those with a four
of evaluation two. Indeed in all the others
the calculation gives
\[
                   x>1/(2\sqrt5),\qquad
                   2x+d>1/\sqrt5 ,
\]
excluding the two signs.

Suppose first that $b_A=2$. Write $U=4Se_A$,
$Y=2Ve_A$. Then $Y|_{\mathcal I}=p$. Any
further entries would be a positive and a
negative unit, giving \eqref{eq:12sat} before
taking limits. At most one of the terms
$-1/g_1,-1/g_2$ in \eqref{eq:goldtailsmass}
could be cancelled, an impossibility. Thus
$v_2(D)>2$ is excluded by
Lemma~\ref{lem:goldswap}. This disposes of
the rational five, since the eight divides $D$.

At $v_2(D)=2$ with conjugate fives, $U_A$ is
odd by the principal congruence. The bound
$\|U|_{\mathcal I}\|^2\le4+2U_A$ forces
$U_A=1$. The moment bound at twist one is
therefore six, of which at least four squares
are used on induction by the sum. We next show
that $\beta$ vanishes on induction outside
$P,P'$ and the fives. Indeed
$|\sqrt5\langle z,S_5z\rangle|=1$, so $M_5 z$
is proportional to $z$ by equality in the local
norm bound. At every other twist-one position
$5S_5p$ is even by the parity argument of
Lemma~\ref{lem:goldlocal}. Thus all remaining
induction entries of $\beta$ are even. They sum
to zero, with at most eight squares available.
If nonzero they must be $2,-2$, giving
$8/5=2s+6/5+2/f-2/h$ exactly at their codegrees
$f,h$. As for \eqref{eq:12sat}, this is impossible.

Both $U$ and $Y$ are supported on two-power
twists, by invariance away from two. Their
pairings with $\beta$ vanish, for $Y$ by
$S^*V=T^2 S$ and $\beta_A=0$. Each of the two
pairings on induction is four. Off induction
at twist one $\beta$ has at most eight squares,
$U,Y$ at most two each. Thus Cauchy--Schwarz
forces equality for both. In particular their
remaining twist-one parts agree and $Y$ is
supported at twist one. This gives
$\langle U,Y\rangle=4$, whereas
$S^*V=T^2 S$ gives $2U_A=2$.

\subsection{The zero evaluation and the last list}

For a rational five with $b_A=0$ the only list is
\[
     (4,5,8,8),\qquad (b_i)=(0,1,3,3),\qquad
                              (x,d)=(3/10,1/20).
\]
The two eights are rational with evaluations
two and four. Indeed for a quadratic pair the
possible fields have discriminant $8,-8,-4$,
and the integral rational part of a row has
squared length four in each, forcing an even
mean evaluation. For rational rows use evenness
and the norm bound.

Here $\beta$ vanishes at the four and eights
by symmetry and the twist-one bound. Its entries
on the two unbounded positions sum to zero.
If they are nonzero they must be $1,-1$ by
\eqref{eq:gtbeta}. Each position is then
rational, hence the entry of $S_5z$ there is
zero by diagonal type. The parity in
\eqref{eq:goldfivep} rules this out.

On the vectors $p,e_A,a$ the positive form
$I+V-2S$ compressed to the upper triangular
invariants has limiting matrix
\[
              \begin{pmatrix}
               9/10&-1&-2/5\\
               -1&1+(Y_A-U_A)/2&0\\
               -2/5&0&2/5
              \end{pmatrix}.
\]
Here the $V$ entries against the rational
five equal the $S$ entries, by the coprime
formula on its twist support. We have $Y_A\le2$
and $U_A\ge0$, since the latter is even and
$2+U_A^2\le4+2U_A+2Y_A$.
Thus positivity forces $Y_A=2,U_A=0$
and $p+e_A/2+a$ is in the limiting kernel.
The pairing of this vector in the same form
with either eight $G$ tends to zero by
Cauchy--Schwarz. Since $Y=2e_A$, it gives
\[
                    0=(b_G-2)/4-U_G/4 .
\]
In particular $U_G=2$ at the eight of evaluation
four. That position is in a different dyadic
block from $A$ by \eqref{eq:fourhalf}. The
column $U$ has at most eight squares on induction.
After the two Perron entries and this two,
only two squares remain. They cannot both
cancel the positive sum outside the block of
$A$ and complete its required sum four.

Finally in the absence of five the calculation
gives just
\[
           (4,8,8,8),\qquad (b_i)=(2,2,2,2).
\]
There is no cubic orbit by the conductor.
The mean at any quadratic pair is even as
above. Thus every orbit mean is two, since
any difference from this common mean increases
$2\sum (b_i/f_i)^2$ by at least $1/8$, whereas
$d^2+2\sum(b_i/f_i)^2=15/16$ at the common
mean. The block identity at two now requires
every fixed position to be in the Perron block.
Indeed no block of fixed positions has zero
limiting indicator excess, and a conjugate
eight-pair is ramified at two. But at least
one eight is rational, and it cannot share
the residue of the four by \eqref{eq:fourhalf}.
This proves Theorem~\ref{thm:goldtails}.
\hfill$\square$%

\section{Boundedness of the rational formal codegrees}
\label{sec:goldfixed}

\begin{theorem}\label{thm:goldfixed}
There is an absolute upper bound for the rational
formal codegrees of all Grothendieck rings of
complex fusion categories of rank eight.
\end{theorem}

Assume the contrary. By Corollary~\ref{cor:onlygold}
and Theorem~\ref{thm:nonsimple} we may work positively
in the simple commutative case over $\Q(\sqrt5)$.
By Theorems~\ref{thm:pufour}, \ref{thm:fixedplane}
and~\ref{thm:goldtails} we have four fixed
supplementary positions, at least one fixed moving
pair among them, and two unbounded rational
codegrees $g_1,g_2$. Use $x,d$ for the limits of
$s,Q_D$, respectively. For a fixed moving pair
$I,I'$ with $I>I'$ put
\[
 w=1/I+1/I',\quad a=\sqrt5(1/I'-1/I),\quad
 t=y_I+y_{I'},\quad b=\sqrt5(y_{I'}-y_I),
              \qquad y_I=\chi_I(\nu)/I .
\]
Take means in a repeated pair. In particular
\begin{equation}\label{eq:gfixedproj}
          5(hx+d)^2+\sum_I(ha+b)^2\le C^2,
          \qquad(h,C)=(0,1),(2,2),(4,3).
\end{equation}
We give the bounds for the short calculation
in \rankfile{checks/goldfixed.py}{\nolinkurl{checks/goldfixed.py}}.

\subsection{The four fixed positions}

\paragraph{Two moving pairs.}
Summing the three coordinates for $h=4$ gives
\[
          5-2\sum_I(4/I+y_I)\le3\sqrt{3/5}.
\]
Since $|y_I|\le\sqrt{8/I}$, the smaller $I$
is below forty. Testing the scales as in
Section~\ref{sec:golden} gives $w\le1/3$ for
this pair. Removing its coordinate from the
estimate gives, for the other pair $J$,
\[
              5-4/3-1-8/J-2\sqrt{8/J}
                        \le3\sqrt{2/5}.
\]
Hence $J<80$. A repeated pair satisfying
$5(1-2w)^2+2a^2\le1$ can only be $(1,3)$,
excluded by Proposition~\ref{prop:shortthree}.
On distinct pairs use the individual indicator
choices of Section~\ref{sec:golden}, the
bounds \eqref{eq:gfixedproj} and
\begin{equation}\label{eq:gfixednorm}
 d^2+\sum_I t^2+2\sum_f(b_f/f)^2\le1,\qquad
 d^2/x+\sum_I\Tr(I y_I^2)+\sum_f b_f^2/f\le8 .
\end{equation}
Here and below $f$ runs over the fixed static
positions and we use the mean $b_f$ at repeated
ones. The values of $x,d$ are obtained by
subtracting the fixed masses and indicator
sums from one, respectively.
There is no solution.

\paragraph{One moving pair.}
Write $f\le g$ for the fixed static codegrees.
We have $x+w\ge11/20$ and $x\le1/\sqrt5$,
so $w>1/10$. The fixed statics contribute at
most $4(1/4+1/5)+1$ to the sum of four times
the masses and the indicator evaluations divided
by the codegrees, by \eqref{eq:gfixednorm}.
Thus
\[
             5-14/5-8/I-2\sqrt{8/I}
                        \le3\sqrt{2/5},
\]
giving $I<500$. Enumerate $(i,k)$ at
$I=kP_i$ as in Section~\ref{sec:golden} and
its indicator choices, requiring
$5\max(0,11/20-w)^2+a^2\le1$.
The minimum of
\[
          5-4w-t-\sqrt{(9-(4a+b)^2)/5}
\]
exceeds $3/2+3/20$ in this list. This quantity
is at most $(4+b_f)/f+(4+b_g)/g$ by
\eqref{eq:gfixedproj}. The first term is at
most $3/2$ by parity at four and the norm
projection elsewhere. Thus $4/g+\sqrt{8/g}>3/20$,
giving $g<500$. At these bounds
\eqref{eq:gfixedproj} and \eqref{eq:gfixednorm}
leave $29$ lists with indicator data.

\subsection{Two local reductions}

When one of the fixed static codegrees has
valuation one at two, the lists give $f=4$
and $2\Vert g$. Its rational character has
no partner. Both moving pairs are inert,
and unbounded positions alone cannot cancel
$(b_g-1)/g$ in the block identity.

If $k$ is even and $3\nmid i$, the two values
of $W$ on $I,I'$ have nontrivial distinct
residues at two, since $u$ has order three.
They must therefore meet the two Perron positions
separately. Write $J$ for the partner of $P$.
By the dyadic block identity on these two
labels, since Frobenius conjugates $K$,
\[
           y_P+y_J=1/D'+1/J' .
\]
Taking limits yields $y_J=x+1/J'$. This is
an equality of elements of $K$ with rational
$x$. Hence $t=w+2x,\ b=-a$, excluding all
these lists.

At $(i,k)=(1,3),(3,6),(3,7)$ the pair requires
$n$ odd, where $D/D'=u^n$. For the first two
use the prime three and for the third use
seven. The residue orders of $u$ are four and
eight respectively. Thus $u^i,u^{-i}$ are
distinct in residue and neither is one.
The only available partners are $P,P'$.
This excludes any simultaneous five, since
the five-column calculation \eqref{eq:gtbeta}
requires $v_5(D)=1$, hence $n$ even. In that
calculation the only needed restriction on the
other orbits is that the companion has at most
two positions, which holds here.

The remaining lists are
\[
\begin{array}{c|c|c}
 (i,k)& f&g\\\hline
 (1,3)&4&7,8,12,16,20\\
 (3,5)&4&7\\
 (3,8)&4&5
\end{array}
\]
At $(3,5)$ the mass $2/5$ at $I,I'$ is
nonintegral at five, with $W$ reducing to $-1$.
Hence $n$ is odd. But $7\mid D$, and at seven
$u^n,u^{-n}$ are distinct, different from one.
There are no partners since $I,I'$ are isolated
there.

At $(3,8)$ the pair $I,I'$ is a whole block
at five by the different. The rational five
must meet the Perron pair. Otherwise their two
companions must use $g_1,g_2$ singly and
\eqref{eq:gtbeta} requires
$(l-2)^2+(5-l)^2+4\le7$. Now $v_2(D)\ge3$,
and the evaluation at the four $A$ is two
in the calculation. Again $2Ve_A$ restricts
to $p$ on induction, since any further entries
would be opposite signs, hence on static
positions, giving the same impossible
cancellation in \eqref{eq:goldtailsmass}.
Lemma~\ref{lem:goldswap} applies.

\subsection{The two partners at three}

Here is the additional estimate needed for the
first row of the table. It uses the signs of
the local operators together with a block at
another prime.

\begin{lemma}\label{lem:goldthird}
Suppose in the positive setting over $\Q(\sqrt5)$
that the pair with codegree $3(2+\phi)$ and its
conjugate is unrepeated. Suppose each is a
partner of a Perron label in a block of two
at three. Then
\[
                   |4\delta+\epsilon|\le2/\sqrt5
\]
in the notation of Lemma~\ref{lem:goldlocal}.
\end{lemma}
\begin{proof}
Let $B$ be the partner of $P$, and $B'$ its
conjugate. Use the local compressions $M_l$ of
Section~\ref{sec:shortthree}. That calculation
gives
\[
      M_5(e_B-e_{B'})=\frac{\sigma}{\sqrt5}
                         (e_B-e_{B'}),\qquad
      \{3(M_3)_{P,B},\,3(M_3)_{P,B'}\}=\{0,1\},
                \qquad \sigma=\pm1 .
\]
Indeed the pair alone is a five-block and both
labels are invariant away from three and five.
Thus the vacuum entries $1/I,1/I'$ are read on
$M_3M_5$ as there, independently of any other
short pair. The entry $3(M_3)_{P,B}$ cannot
vanish. Otherwise the block sum makes
$(M_3)_{B,B}=1$ so $S_3$ fixes $e_B$, impossible
since $S e_B$ has a denominator at three in
its vacuum entry, whereas the other local
factors are integral there. Hence
$(M_3)_{B,B}=2/3$ and $(M_3)_{B,B'}=0$ by
the block sums.

On the space of upper triangular type $\eta$
put
\[
     y=(e_B-e_{B'})/\sqrt2,\quad
     z=(e_P-e_{P'})/\sqrt2,\quad
     L=\sqrt5(4S+V)/3
\]
with $L$ compressed to that space. Then
$L$ is a self-adjoint contraction, it preserves
the three-local invariants and
\[
 L y=\sigma M_3y,\qquad
 \langle y,M_3y\rangle=2/3,\qquad
                       z+y\text{ is invariant at three}.
\]
For the first assertions use the local product
as in Lemma~\ref{lem:goldlocal}, with
$\max |4b-j|=3$ on the dyadic spectrum there.
On $y$ the dyadic action is trivial and
$\eta(2)=-1$. The last assertion follows by
subtracting the two block sums.

Decompose into three-local group invariants
and their orthogonal complement, with subscripts
zero and one. We have $z_1=-y_1$. Put
$a_0=\|y_1\|^2$. Then
\[
  2/3\ge 1-a_0-a_0/3,\qquad
                 \langle z_0,y_0\rangle=a_0 ,
\]
using $M_3\ge-1/3$ and $\langle z,y\rangle=0$.
Thus $a_0\ge1/4$ and $a_0<1$. On the second
space the contribution to
$\langle z,\sigma Lz\rangle$ is $a_0-1/3$.
On the first, $\sigma L$ fixes $y_0$, giving
a lower bound by twice the squared projection
on $y_0$ minus $\|z_0\|^2$. Altogether
\[
 \frac23\ge\langle z,\sigma Lz\rangle
 \ge a_0-\frac13+\frac{2a_0^2}{1-a_0}-(1-a_0)
 =\frac{2a_0}{1-a_0}-\frac43\ge-\frac23 .
\]
Reading the vacuum difference proves the lemma.
\end{proof}

At $(1,3)$ the blocks required by the lemma
were just proved, using $W$ at three. In
every entry of the first row of the table
the calculation gives $\sqrt5(4x+d)>2$.
This contradicts Lemma~\ref{lem:goldthird}
in the limit, and proves
Theorem~\ref{thm:goldfixed}.
\hfill$\square$

\begin{corollary}\label{cor:goldtwomove}
Any sequence of distinct rank-eight rings has
a subsequence with positive realizations over
$\Q(\sqrt5)$, with four fixed supplementary
positions and two pairs $D,D'$ and $H,H'$
such that $D,H\to\infty$. The two reciprocal
sums have unbounded denominators and the gap
of indices tends to infinity.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:onlygold} and
Theorems~\ref{thm:pufour}, \ref{thm:fixedplane}
and~\ref{thm:goldfixed}, then Corollaries~\ref{cor:longgap}
and~\ref{cor:fixedmassrank}.
\end{proof}
\section{A two-unit identity for the Perron difference}
\label{sec:golddivisor}

For the remainder of the finiteness problem take
a sequence as in Corollary~\ref{cor:goldtwomove}.
Use the notation
\[
 D=qM P_n,\quad H=M P_m,\quad X=u^n,\quad
 s=C_n/(qM),\quad w=C_m/M,\quad x=s+w .
\]
Here $q$ is a positive integer since $H$ divides
$D$ by induction, and $x$ is fixed. Use
$u=\phi^2$ and $B_i,C_i,P_i$ as before. Take
subsequences so that $s,w$ have limits $s_0,w_0$.
We have $s_0>0$ by Theorem~\ref{thm:vanishing}.
Write
\[
            z(Y)=\frac{Y-1}{Y+1},\qquad
            \delta=1/D'-1/D=s z(X).
\]
The following obstruction will be applied to a
local block. It uses no bound on the orders of the
two units occurring there.

\begin{theorem}\label{thm:golddivisor}
Suppose $w_0>0$. For a fixed positive rational
number $c_0$ there cannot be an identity
\begin{equation}\label{eq:goldunits}
           c_0\delta=\frac{z(Z)+z(V)}2
\end{equation}
along the sequence, where $Z,V$ are signed
powers of $u$ different from $-1$ and $1+Z,1+V$
both divide a fixed nonzero integer times $D$.
\end{theorem}

\subsection{Growth and proportionality}

We allow fixed positive integer multipliers $L$
in divisibilities. They may increase from line
to line. We have
\[
       qM\asymp\phi^n,\qquad M\asymp\phi^m,
       \qquad q\mid L C_n ,
\]
by the limits and $C_n/q=xM-C_m$. Moreover
\begin{equation}\label{eq:goldgrowth}
          \log q\gg n .
\end{equation}
Indeed the unit coefficient of
$W+W^{-1}-T_n$ gives $M\mid L C_m(T_n-T_m)$,
since the four fixed positions have bounded
denominators. Thus
\[
           M\mid L C_m^3(B_n q^2-B_m)
\]
using $T_i+2=B_i C_i^2$. Suppose $\log q=o(n)$.
Then $m/n\to1$ and
\[
        \gcd(M,C_m)\mid L\gcd(C_n,C_m),\qquad
                    \log\gcd(C_n,C_m)=o(n).
\]
For the latter estimate use $1+u^i=C_iP_i$ and
the gcd of $u^{2n}-1,u^{2m}-1$, with
$\gcd(n,m)\le n-m=o(n)$. This would force
$B_n q^2=B_m$, so $q=1$, contrary to
$n-m\to\infty$ and the two positive limits.

Now assume \eqref{eq:goldunits} and write
$Z=e u^a,V=f u^b$ with $e,f=\pm1$ fixed on a
subsequence. Taking norms of $1+Z,1+V$ gives
$|a|,|b|\le n+O(1)$ since $N(D)\asymp u^n$.
We have $ZV\ne1$ and the identity reads
\begin{equation}\label{eq:goldquot}
            D=c_0\frac{(X-1)(1+Z)(1+V)}{ZV-1}.
\end{equation}
We recall the elementary divisibility argument
for proportional indices. For nonzero integers
$i,j=O(n)$ the logarithm of the absolute ideal
norm of a common divisor of $u^i\pm1,u^j\pm1$
is $O(\gcd(i,j))$, by doubling the exponents
and using the Euclidean algorithm. Thus a
common divisor of logarithmic norm $\gg n$
makes the ratio $i/j$ fixed after passage to
a subsequence. In a product of a fixed number
of factors we may make this comparison one
factor at a time, since the gcd with a product
divides the product of the gcd's.

Apply this first to $q$, which divides both
$L(1+X)$ and $D$. In \eqref{eq:goldquot},
$X-1$ has bounded common divisor with $1+X$.
By \eqref{eq:goldgrowth}, after interchanging
the units if necessary, $a/n$ is a fixed
nonzero rational. If $|a|,|b|$ both tend to
infinity, then $a,b$ are eventually positive
since the right side of \eqref{eq:goldunits} has a positive limit.
Otherwise we can take $b$ fixed. In particular
$|a+b|\gg n$ in either case.

Next $ZV-1$ divides $L(X-1)(1+Z)(1+V)$.
Its logarithmic norm is $\gg n$. Comparing
with the three factors gives $b/n$ fixed too.
Indeed proportionality of $a+b$ to any of
$n,a,b$ suffices, and a constant factor can
be ignored. This allows $b=0$, when $V=1$.
Now $a>0$ and $b\ge0$.

Finally $m/n$ is fixed on a subsequence. To
see this, $M$ divides the same numerator
$L(X-1)(1+Z)(1+V)$. If $m=o(n)$, we first
need a lower bound on $M$. We give it here
without any proportionality assumption on $m$.

\begin{lemma}\label{lem:goldscale}
With the two positive limits above, $q\ll M^4$.
In particular $m\gg n$.
\end{lemma}
\begin{proof}
Use the Perron row $d$, the projection $P$ onto
the span of $d,d'$, as in
Section~\ref{sec:fixedmasses}. Then $MP$ has
bounded denominators by subtracting the $H,H'$
projection from the fixed projection
onto the four rows at $D,D',H,H'$.
To see the effect on the first column, write
\[
 B_n M P_{0i}=\frac{P_n'd_i+P_n d_i'}q,\qquad
 \frac{P_n+P_n'}q=B_n(xM-C_m).
\]
Subtract $d_i'$ times the second expression from
the first and multiply by $P_n$. Since $P_nP_n'=B_n$
is bounded, $(d-d')/(q\sqrt5)$ has bounded
denominators.
In particular $d_i\gg q$ on every nonunit
position by $|d_i'|<d_i$. Use the identity
\[
 s d_i^2-2P_{0i}d_i+P_{ii}
          =D(sP_{ii}-P_{0i}^2).
\]
Since $d_i\mid D$ by \cite{BSP}, after multiplying
by $L M^2$ we obtain $d_i\mid L M^2 P_{ii}$,
giving $|N(d_i)|\ll M^4$. Since $D'\to1/s_0>1$,
some nonunit has $|d_i'|$ bounded away from
zero along a subsequence.
This proves the lemma.
\end{proof}

By interpolation on $W$ at $u^m$,
\[
       M\mid L(u^m-u^{-m})(u^m-u^n)(u^m-u^{-n}).
\]
Indeed take the unit coefficient of the product
of the three corresponding differences with $W$
as first argument. Since $\log M\gg n$, comparison
with the numerator of \eqref{eq:goldquot}
makes one of $2m,m-n,m+n$ proportional to $n$.
This proves the assertion.

\subsection{Evaluation at one}

Write $n=Nl,m=Jl,a=Al,b=Bl$ for fixed integers
with $0<J<N$, $0<A\le N$, $0\le B\le N$ and
$l\to\infty$. Set
\[
 R(T)=\frac{(T^N-1)(1+eT^A)(1+fT^B)}
                         {efT^{A+B}-1},\qquad
 Q(T)=\frac{c_0 x R(T)-(1+T^N)}{1+T^J}.
\]
At $T=u^l$ their values are $D/c_0$ and
$qP_n/P_m$, respectively. These values have
bounded denominators, as does $(1+T^N)/Q(T)$
by $q\mid L C_n$. Consequently
\[
          R,Q\in\Q[T],\qquad Q\mid 1+T^N
                                     \quad\text{in }\Q[T].
\]
Here we use that a reduced rational function
with bounded denominators at these powers has
denominator a monomial. Indeed B\'ezout bounds
the norm of its denominator at $u^l$, whereas
that norm grows without bound if there are at
least two terms, by the embeddings at $u^l$
and $u^{-l}$. For the last quotient, $Q(0)$
is nonzero since
\[
         Q(0)=c_0 x (1+[B=0])-1>0 .
\]
This uses $c_0 s_0=1$ if $B>0$ and
$c_0s_0=1/2$ otherwise, from \eqref{eq:goldunits}.

By Gauss' lemma $Q(T)/Q(0)$ belongs to $\Z[T]$
and divides $1+T^N$ there. Hence
\[
                       0<Q(1)\le2Q(0),
\]
where positivity follows by absence of positive
roots. If either sign is negative, $R(1)=0$
even when the denominator vanishes there. This
would give $Q(1)=-1$. Thus both signs are
positive, and $Q(1)=2c_0 x N/(A+B)-1$.

When $B>0$ the inequality forces $A+B>N$.
At a primitive root of order $A+B$ the numerator
of $R$ must vanish, so $A=B$. Cancelling
$1+T^A$ then gives $A\mid N$, hence $A=N$.
When $B=0$ the inequality gives $A>N/2$ and
polynomiality again requires $A\mid N$. In
both cases $R(T)$ is a constant times $1+T^N$,
making $s$ constant. This contradicts
Corollary~\ref{cor:goldtwomove} and proves
Theorem~\ref{thm:golddivisor}.
\hfill$\square$%

\section{The Perron pair and a five-block}
\label{sec:goldfiveblock}

\begin{theorem}\label{thm:goldfiveblock}
In the situation of Corollary~\ref{cor:goldtwomove},
the block at five on $P,P'$ cannot consist of
this pair together with a rational character
of codegree five or a conjugate pair of such
characters.
\end{theorem}

Suppose this occurs on a subsequence. We keep
the notation $r,a,p,\beta$ of
Lemma~\ref{lem:goldlocal}. Thus $\beta=5Sa=5S_5a$.
The block sum forces the common source entry
three. In particular $v_5(D)=1$ by the principal
congruence, so $n$ is even. We write $q_Y=S_{P,Y}$
as before and use $X=u^n$ as in the preceding
section.

\subsection{The principal block in the center}

We adapt the calculation of
Section~\ref{sec:signedfives} to the positive
center, including the case with one rational
five-label. We give details since in this case
the two differences interchange.

The support of $\beta$ is precisely the
principal block at five in the center. Indeed
the source labels are in a common central block,
by reducing their characters on forgotten
objects in the ramified case. This block contains
$P$ by local invariance and $\beta_P=r$.
We use Corollary~\ref{cor:localgraph} throughout for local
invariance of the coordinate projection. Conversely
on this central block the character value
\[
                 k_Y=\frac{\beta_Y}{5q_Y}
\]
on the source sum is integral and congruent to
$rD/5$ at five. Thus it cannot vanish.
Use signed coordinate vectors at these labels,
with signs given by $\beta$, so the local
diagonals permute them. All have twists of
five-power order by isolation of the source
away from five.

Put $d_P=e_P-e_{P'}$. On the block, for any
difference $d$ of two signed coordinates
exchanged by the local diagonals with character
$\eta$, consider
\[
                    \gamma_d=\sqrt5 S_5 d .
\]
At first use only $d_P$, or the difference
$d_a$ on a conjugate source pair. These columns
are integral by Lemma~\ref{lem:localcolumns},
as in Section~\ref{sec:goldlocal}. Their
squared norms are ten and the squared mass
at twist one is at most two. Their parities
are those of five times $S_5$ on the corresponding
coordinate sum.

For $r=2$ the column $\gamma_{d_a}$ uses both
available squares at twist one on its own pair,
since the entries there are odd. For $r=1$ the
column $\gamma_{d_P}$ has zero entries at
$P,P'$ by Lemma~\ref{lem:goldlocal}. It has
nonzero projection to twist one. Indeed otherwise
the full Weyl coefficient on $d_P$ would vanish
by the product of local compressions, yet
$\delta>0$. The local diagonal type requires
at least two entries, since in the signed basis
the action on the block is by permutations.
Thus here too two squares are used.

There is no twist of order $25$ or higher on
the selected column, since a square orbit at
such a twist uses at least ten further squares.
The parity on primitive and higher twists is
that of $\beta$ by \eqref{eq:goldfivep} and
$5S_5a=\beta$. Hence at orders above five
the entries of $\beta$ would be even, costing
at least forty squares in addition to
$9r+2r^2$ on the source and Perron positions.
This exceeds $25r$. Thus the whole block has
twists of order dividing five. Its $\beta$
mass at twist one is $17r$ by the first
moment, and the mass at each nontrivial fifth
root is $2r$ by summing over the two inverse
pairs and using rationality of the moment.

The following lists describe the twist-one
part of $\beta$. The letters for the additional
coordinates include their signs. We allow these
coordinates to be induction positions.
\[
 \begin{array}{c|l}
 r& \beta|_{\theta=1}\\\hline
 1 & p+3a+v+2e_J^{\,*}\\
 2 & 2p+3a+2v
 \end{array}
 \qquad
 v=\varepsilon_L e_L+\varepsilon_M e_M .
\]
Here $e_J^{\,*}$ denotes a single signed
coordinate. For $r=1$, among the remaining
six squares there are exactly two odd entries,
by $\gamma_{d_P}$ and \eqref{eq:goldfivep}.
These are on the exchanged pair $L,M$.
For $r=2$ the eight remaining squares must
come from even entries by $\gamma_{d_a}$.
In particular no nonzero entry of $\beta$ is
divisible by five, so $v_5(q_Y)=-1$ throughout
the block. It follows that $\gamma_d$ is
integral also for an exchanged pair at $v$.
Indeed Lemma~\ref{lem:localcolumns} applies with $5S e_Y$ integral at five since
its entries are $5q_Y$ times central character
values.

\subsection{Contributions from primitive twists}

If the signed coordinates of $v$ are exchanged
by the local diagonals, let $d_v$ be their
difference. For $r=1$ this always occurs,
and $M_5$ interchanges $d_P,d_v$ up to a common
factor $\pm1/\sqrt5$. Indeed $\gamma_{d_P}$ has
twist-one part $\pm d_v$, and equality in the
norm bound gives the reverse interchange.
For $r=2$ the compression acts on $d_P,d_a$
individually by factors $\pm1/\sqrt5$. It does
so on $d_v$ when present as well. To see this,
write $b$ for the twist-one part of $\beta$.
Then $b+a$ is fixed by $S_5$. Indeed averaging
the five translates $T_5^i\beta$ gives $b$.
Applying $S_5$ and using Bruhat for
$i=1,2,3,4$ gives
$S_5 b=a+b-\beta/5$, exactly as for
\eqref{eq:5upsums}.
Since $p+a$ is invariant,
$v+a$ is invariant too. Consequently
$5S_5v=5(v+a)-\beta$, with odd entries in the
signed basis on $v$, proving the assertion
by parity and the norm bound.

Here are the primitive parts of the difference
columns, using their squared norms and first
moments.
\begin{itemize}
\item If $r=1$, both $\gamma_{d_P},\gamma_{d_v}$
have zero first moment and two squares at
twist one. Thus each has two squares at every
primitive root. On each such root there are
exactly two axes by the mass of $\beta$.
Both columns have signs on both. Their inner
product on the primitive axes is zero since
their twist-one parts are orthogonal.
\item If $r=2$, the first moment on any one
difference column is $\pm2\sqrt5$. Hence just
one inverse pair of primitive roots is used, with
four squares per root, as in
Section~\ref{sec:signedfives}. At a given root,
$\beta$ has either four signs or a single entry
of modulus two. The parities of all the difference
columns are those of $\beta$ there. If all the
primitive entries are even, at most two differences
can occur, since two using the same roots would
have proportional primitive parts by the action
of the local diagonals. When three differences
occur they use the same roots, and on the four
axes over either one they have pairwise orthogonal
sign vectors. This follows by orthogonality on
the full primitive part and equality of the
inner products on inverse roots.
\end{itemize}

For a primitive label $Y$ we have
\[
          q_Y+q_Y'=-\beta_Y/5.
\]
Indeed $p+a$ is invariant at five, so
$S(p+a)$ has no such coordinate. Thus $1/k_Y+1/k_Y'=-1$, or
$k_Y'=-k_Y/(1+k_Y)$. In particular $U_Y=-1-k_Y$
is an algebraic integer of norm one. It is a signed power of $u$, with
\[
       \frac{5(q_Y-q_Y')}{\beta_Y}=z(U_Y),\qquad
                    1+U_Y\mid \beta_Y D .
\]
The divisibility follows from integrality of
$D q_Y$. Reversing the sign of $z(U_Y)$ amounts
to inverting the unit.

Now project $S_*d_P$ onto this central block,
with $S_*$ the product of the local Weyl elements
away from five. The projection is fixed by
$T_5$ and has local diagonal type $\eta$.
Hence it lies in the span of the differences
above. Applying $S_5$ to it gives the restriction
of $S d_P$, by invariance of the block.
The latter has entries $q_Y-q_Y'$. On $d_a$
its coefficient is zero when this difference
is present, and on $d_P$ its coefficient
is $-\delta$. Write $\Delta$ for the coefficient
on $d_v$ if present, zero otherwise.

The signed permutation action just computed for
$\sqrt5 M_5$ now gives
\begin{equation}\label{eq:goldprimitive}
                  5\delta=(z(Z)+z(V_0))/2
\end{equation}
for two of the primitive units up to inversion,
allowing repetition. In detail, the coefficients
before applying $S_5$ are, up to signs and the
interchange when $r=1$, $\sqrt5\delta$ and
$\sqrt5\Delta$. When $\Delta=0$ read any
primitive coordinate used by the first of these
columns. The absolute numerator in that column
is $|\beta_Y|$, giving $5\delta$ up to sign.
When $\Delta\ne0$, on the shared primitive axes
both columns and $\beta$ have signs. The two
columns agree somewhere and disagree somewhere,
giving $5\delta\pm5\Delta$ up to signs. This
proves \eqref{eq:goldprimitive}.

\subsection{The second mass}

It remains to check $w_0>0$ for
Theorem~\ref{thm:golddivisor}. We show that
$x$ is neither $1/10$ nor $1/5$.
First note that at a fixed moving pair $I,I'$
the mass is strictly less than $9/20$. Indeed
$\sqrt5\delta_I<1$. At index at least six
use $1/\sqrt{5\rho_6}=9/20$ and monotonicity.
At indices one through five the bounds on
the integer scale in Section~\ref{sec:golden}
give at most $1/3,3/10,2/5,7/20,5/12$,
respectively.
Since there is at most one four this gives
$x>1/10$, also when all four positions are
static.

If all are static with a five, their four
reciprocals cannot sum to $4/5$ except with
four fives, already excluded. Indeed with
one four the next two after $4,5$ would
have to sum in reciprocals to $7/20$,
impossible with integers at least five.
If a fixed moving pair occurs with $x=1/5$,
the other static position besides a five has
codegree at most six. Six is excluded at two,
since it needs a single totally ramified partner
and all moving pairs are inert. At four and
five the mass at $I,I'$ is $7/20$ and $2/5$,
respectively. Thus $5\mid k_I$. It follows
that $v_5(I)=1$ since $I\mid D$, and both
entries of $\beta$ on this pair are nonzero by
the principal congruence. In fact the value of
$\beta$ at an induction label of codegree $G$
is congruent to $rD/G$ at five by evaluating
that label on the source characters.

For $r=2$ both entries would have to be the
same even number, exhausting the eight remaining
squares without sum zero. For $r=1$ with a four,
only $I,I'$ and $H,H'$ are available for the
remaining induction entries. Their sum is zero,
so four odd entries or more than six squares
would be required, contrary to the twist-one
list. With another rational five, its entry
would be $-2$, leaving two ones on $I,I'$.
This would use the whole twist-one mass, giving
$4/5=s+1/5+\Tr(1/I)$ by the first moment,
contrary to $s\le x=1/5$. This proves the
assertions about $x$.

If $w_0=0$, then $5\delta\to5x$ is rational
and positive. For signed powers the only
accumulation points of $z$ are $\pm1$, and
fixed values are of trace zero. Passing to
subsequences in \eqref{eq:goldprimitive}, at
least one term tends to $1$ and the other
must tend to $1$ or be zero. This requires
$x=1/5$ or $1/10$. We can therefore apply
Theorem~\ref{thm:golddivisor} to
\eqref{eq:goldprimitive}, proving
Theorem~\ref{thm:goldfiveblock}.
\hfill$\square$

\subsection{Separate blocks}

\begin{corollary}\label{cor:nofive}
There are only finitely many rank-eight
Grothendieck rings having a formal codegree
equal to five.
\end{corollary}
\begin{proof}
Otherwise take the sequence in
Corollary~\ref{cor:goldtwomove}. Four fives are
excluded by the argument of Section~\ref{sec:highpu}.
There is a rational five or a pair of conjugate
fives over $\Q(\sqrt5)$, as in
Section~\ref{sec:goldtails}. Take $a,r,\beta,l$
as there. The source requires just one totally
ramified partner at five. Such a partner uses
at most two positions. Indeed the other fixed
positions number at most three, and an abelian
totally ramified extension of degree three at
five is impossible by tame inertia.

Consequently \eqref{eq:gtbeta} holds, in particular
$v_5(D)=1$. The Perron pair also has just one
totally ramified partner, on at most two positions.
By Theorem~\ref{thm:goldfiveblock} the blocks
are distinct. Thus as in
Section~\ref{sec:goldtails} we have $r=1$, and
the two sizes $i,j$ of the respective partners
satisfy
\[
 (l,i,j)=(3,2,2),(3,1,2),(3,2,1)
                          \text{ or }(4,1,2).
\]

For the first case let $v$ be the sum of the
two positions of the source partner. They are
exchanged by the local diagonals at five and
their difference $d_v$ has type $\eta$. Their
codegrees divide $D$. Hence $\sqrt5 S_5 d_v$
is integral by Lemma~\ref{lem:localcolumns},
with at most two squares on twist one. But
\[
                   5S_5 v=5(v+a)-\beta
\]
by block invariance, so this difference column
has four odd entries on the Perron pair and
its partner. Indeed $\beta$ is one on each
Perron position and minus one on each of
their two partners.

In the last three cases the first moment
bound on induction is attained, and
\[
              4/5=\sum_{i\in\mathcal I}\beta_i/f_i
\]
by the primitive twist calculation. Since
$s+w=x$ is fixed but $s$ has unbounded
denominators, the two entries on $H,H'$
must equal one. Here the bound on the integral
entries allows passage to a constant subsequence.
Thus only $(3,2,1)$ remains and $H,H'$ accompany
the source. With $g$ the codegree at the single
partner of the Perron pair and $h,k$ the two
remaining codegrees we have
\[
                       3/g+1/h+1/k=3/5 .
\]
As in Section~\ref{sec:goldtails}, the principal
congruence gives $g/5\equiv1\bmod5$ since
$\beta$ has entry $-2$ there. At $g=5$ there
is no room for either remaining position. At
$g\ge30$ these two positions would have total
mass at least $1/2$. This is impossible by
the bound on a fixed moving pair above or by
the exclusion of two fours.
\end{proof}
\section{The short pair of norm forty-five}
\label{sec:goldthird}

Continue with the sequence of
Corollary~\ref{cor:goldtwomove}. We first
analyze a pair with codegrees $3(2+\phi)$
and its conjugate. The local matrix at three
will produce two consecutive signed dimensions
in the center.

\begin{theorem}\label{thm:goldthird}
Such a sequence cannot have both a four and
a fixed pair with codegrees $3(2+\phi)$ and
its conjugate.
\end{theorem}

We develop the column argument also for later
use without the four. Suppose the fixed pair
has codegrees $3(2+\phi)$ and its conjugate.
Suppose the two remaining positions have
rational codegrees $f,g$ with at most one
divisible by three, having rational characters
at such a multiple. This applies in particular
to the theorem by Theorem~\ref{thm:fourblocks}.
Use the positive center and $q_Y=S_{P,Y}$.

\subsection{The two blocks}

Let $B,B'$ denote the two short labels, with
$B$ chosen so that
\[
      \alpha=3S_3 e_B,\qquad
             \alpha_P=1,\quad \alpha_{P'}=0 .
\]
This is possible by the calculation at the start
of Lemma~\ref{lem:goldthird}, before the use of
the partner assumption. Write $I$ for the
codegree at $B$ in this orientation. Thus
$I/I'=u^{\pm1}$. Recall that $S_5$ fixes
$e_B+e_{B'}$ and the twist-one part of its
action on the difference is multiplication by
$\pm1/\sqrt5$. Both labels are fixed locally
away from three and five. The column $\alpha$
is integral, supported on twists of three-power
order. Denote its translate at $B'$ by $\alpha'$.

In the ordinary order $B,B'$ have distinct
residues at three by $W$, each of order four
on this unit. Each needs just one partner,
which must come from the Perron or the $H$ pair
since the rational codegrees have $W$-value one.
Here we use inertness, the single-partner
property and the fact that only these two
other pairs can occur. Write $l=\alpha_B$.
By the block sum its partner has entry $3-l$.
If the partner is from the Perron pair then
$l=2$, since $l=3$ would make $S_3 e_B=e_B$,
impossible by the denominator of $1/I$.
If the partner is from the $H$ pair, the first
moment gives
\[
               l^2+(3-l)^2+1\le3+2l,
\]
again giving $l=2$ (with $l=3$ excluded).
In either case $\alpha_{B'}=0$ by the block
sums and the same bound.

We claim that $B$ must accompany $P$. In the
center these two labels lie in the same block
at three by $\alpha_P=1$ and local invariance.
The character on $B+B'$ there has value
\[
              \frac{\alpha_Y+\alpha'_Y}{3q_Y}
\]
at a label $Y$. At $P,B$ these values are
$D/3,2I/3$, respectively. Thus
\begin{equation}\label{eq:gold3red}
                 D/3\equiv 2I/3\bmod3 .
\end{equation}
In particular $v_3(D)=1$ and the two residues
on the Perron pair differ. We have $n$ odd
since $D/D'\equiv I/I'$ at three. The Perron
labels now require partners in the ordinary
order as well. If the short labels were already
used, none would be available. This proves the
claim, and excludes a multiple of three among
$f,g$, since a lone such position could only
have valuation one, requiring a totally ramified
partner.

The two central blocks containing $P,P'$ are
distinct by \eqref{eq:gold3red}. In particular
$\alpha,\alpha'$ have disjoint supports. On the
other induction positions their entries vanish.
Indeed $f,g$ are units at three, and on $H,H'$
the sum $\alpha+\alpha'$ has equal entries and
total zero by the block sums. We obtain
\[
           \alpha|_{\theta=1}=2e_B+e_P+v ,
               \qquad \|v\|^2\le2 ,
\]
where $v$ has integral entries off induction.

\subsection{Two extra coordinates}

If $Y$ is on the support of $\alpha$ then
\begin{equation}\label{eq:gold3entry}
                     S_{B,Y}=\alpha_Y/I .
\end{equation}
In fact $Y$ has trivial local twist at five.
We can read the $Y$ entry of $S e_B$ by applying
$S_3$ to the five-compression on $B$. Only the
coefficient at $B$ contributes, by disjointness,
and it is $3/I$ by the vacuum entry. On a
nontrivial twist on this support we therefore
have $q_Y=-\alpha_Y/I$, since $e_P+e_B$ is
invariant at three, so its image under $S$ has
trivial local twist there. Also
$\sum q_Y\alpha_Y=0$ by cancelling $S_3$ in
the pairing and using the same five-compression.
Put $r=\|v\|^2$. The nontrivial twists use $4-r$
squares. This gives
\[
                 1/D+\sum_Y v_Y q_Y=(2-r)/I .
\]
Thus $r\ne0$. At $r=1$ we would have
$\pm q_L=1/I-1/D$ for the sole additional
coordinate. Since $1/q_L$ is integral (its square
is a formal codegree of the center), the integer
$t=D/I-1$ divides $I$. Thus $t'\to0$ and
$N(t)$ stays bounded. Write $U=XI'/I$, so
$t+1=U(1+t')$. The difference $t-U$ is bounded
in both embeddings as $U=O(t)$, and its conjugate
tends to zero. It is therefore eventually zero.
Now $D=I(1+U)$. In particular $s_0=1/I'$ is
irrational, so $w_0>0$. Yet $q$ divides fixed
multiples of both $1+U$ and $1+X$, whose common
divisor is bounded since $U/X=u^{\pm1}$.
This contradicts \eqref{eq:goldgrowth}.

Consequently
\begin{equation}\label{eq:gold3v}
 v=\varepsilon_L e_L+\varepsilon_R e_R,\qquad
        1/D+\varepsilon_Lq_L+\varepsilon_Rq_R=0 .
\end{equation}
The vector $v'$ from $\alpha'$ is its signed
translate at five and has disjoint support.
Each of the signed coordinates in $v$ satisfies
\begin{equation}\label{eq:gold3dimension}
                \varepsilon_Y Dq_Y\equiv1\bmod3 .
\end{equation}
Indeed the value of the character at $B$ on
the forgotten central label $Y$ is
$I S_{B,Y}=\varepsilon_Y$. Reduce using
the ordinary block at three.

\subsection{An improved projection bound}

Let $M_3$ denote the compressed local Weyl
operator and set $K_0=e_P+v$. We have
\[
                   M_3 K_0=e_B .
\]
Indeed the first moment is attained, so the
nontrivial twists of $\alpha$ are primitive
third roots. Averaging its three translates as
in Section~\ref{sec:goldfiveblock} shows that
$3e_B+K_0$ is invariant at three. Use
$3M_3e_B=2e_B+K_0$.
As $K_0=3M_3e_B-2e_B$ the same away-from-three
actions hold on $K_0,K_0'$ as on $e_B,e_{B'}$,
in particular for the compressed action at five.

Use $L_0=\sqrt5(4S+V)/3$ compressed as in
Lemma~\ref{lem:goldthird}, and set
\[
 z=(e_P-e_{P'})/\sqrt2,\quad
 y=(e_B-e_{B'})/\sqrt2,\quad h=(v-v')/\sqrt2 .
\]
Thus $\|h\|^2=2$ and
\[
           L_0(z+h)=\sigma y,\qquad
                 L_0 y=\sigma(2y+z+h)/3 ,
\]
where $\sigma$ is the sign of the five-compression
in Lemma~\ref{lem:goldthird}. Indeed on these
vectors the dyadic factor is trivial and the factor
at five for $V$ is the negative of that for $S$.
The first identity forces the pairing of
$L_0 z$ with $h$ to be the negative of its
pairing with $z$. Project $L_0z$ onto
$z,h,y$ and the normalized difference on
$H,H'$. With $d_0,e_0$ the limits of the
indicator sums at $D,H$, the contraction bound
therefore gives
\[
 \tfrac32(4s_0+d_0)^2+(4w_0+e_0)^2\le8/5,\qquad
                  4x+d_0+e_0\le\sqrt{8/3}.
\]
Also at a rational character of codegree $g$,
\begin{equation}\label{eq:gold3ratio}
                       3(b_g/g)^2\le1 .
\end{equation}
Indeed its $V$ column is invariant at three
and has zero entry at $B,B'$ by the local
product on the two short labels. For the latter
assertion the odd Bruhat formula gives the same
compression as for $S$ on the sum and its
negative on the difference, since the labels
are fixed at two. Thus the column is perpendicular
to $K_0,K_0'$ by invariance. Its entries $b_g/g$
at $P,P'$ require at least one further square
of this size on the two extra pairs together.

\subsection{The four}

Suppose now $f=4$ with label $A$. Then $g$ is
a square or five times a square by the determinant.
It is greater than five, by
Theorem~\ref{thm:fourblocks} and
Corollary~\ref{cor:nofive}. If $b_A=0$, then
\[
      7/3-(4+b_g)/g\le\sqrt{8/3},
                           \qquad b_g/g\le1/\sqrt3 .
\]
Here the pair at $I$ has indicator sum $1/3$
by isolation at two. The two inequalities give
$g<33$. Exclude nine by \eqref{eq:gold3red},
and use $b_g=1$ at odd $g$ and evenness at
even $g$. Only $(g,b_g)=(16,8)$ remains.

But now $A$ and the sixteen are in separate
blocks at two by \eqref{eq:fourhalf}. Each
requires a moving pair in its block. On a
moving pair accompanying either rational row
the two residues are rational, so its index
is divisible by three by the value of $W$.
Its reciprocal sum has dyadic valuation one
minus the valuation of its codegree. The block
sums thus give valuations three and five on
the moving pairs, respectively. Necessarily
$H,H'$ accompany $A$ since $H\mid D$.
In $U=4Se_A$ the entry on $H,H'$ is even by
principal parity, and the entry $l$ at $A$
satisfies $l+2U_H=4$. This contradicts
$2+l^2+2U_H^2\le4+2l+2Y_A\le8+2l$ together
with the two extra squares forced below.

Thus $b_A=2$. On induction $Y=2Ve_A$ restricts
to $e_P+e_{P'}$. Indeed any additional entries
would be two opposite signs on the two static
positions, forcing $s$ fixed by the exact
pairing with $Se_P$.
The column $U$ is invariant at three and
has zero entries at $B,B'$, so
\[
                \langle v,U\rangle=\langle v',U\rangle=-1 .
\]
This holds independently of the value of $b_A$
and gives the two squares used above. The bound
on the full twist-one mass is now $4+2l$ by
\eqref{eq:fourY}, as $Y_A=0$. After reserving
the two extra squares and the entries on
$P,P',A$, this leaves at most $2l-l^2$.
By the induction sum four, either $l=2$ with
no more entries or $l=1$ with a one on the
$g$-row. In particular on $v,v'$ there is
a single sign each, say $-\varepsilon_L$ on
$L$ and its signed translate on $v'$.

The full twist-one bound is attained, hence
only twists of order dividing four occur in $U$.
Pairing the twist-one part with $Se_P$ gives
one. Indeed average the zeroth, two first and
second moments, which give $0,1,1,2$ by the
modular identities. Thus setting
$t=-\varepsilon_L Dq_L$ gives
\begin{equation}\label{eq:gold3trace}
            \lambda D=1+X+t+X t',
              \qquad\lambda=1-l/4-(2-l)/g .
\end{equation}
The signed term at the translated coordinate
is $t'/D'$ by Galois transport. By
\eqref{eq:gold3v} we have
$t-1=\varepsilon_R Dq_R$. Both $t,t-1$ are
nonzero algebraic integers dividing $D$, and
are congruent to $-1,1$ respectively modulo
three by \eqref{eq:gold3dimension}.

\subsection{Two consecutive divisors}

We finish the proof of Theorem~\ref{thm:goldthird}.
Both $t/t'$ and $(t-1)/(t'-1)$ are units since
$q_Y'/q_Y$ and its inverse are integral by
the central character on $P'$. Thus $t,t-1$
also divide fixed integer multiples of $1+X$
by \eqref{eq:gold3trace}. The number $t'$ is
bounded since $D'$ is bounded. If $t$ stays
bounded, take it fixed. For $w_0>0$, reduction
of \eqref{eq:gold3trace} modulo $q$ with
$q\mid L(1+X)$ forces $t=t'$ by
\eqref{eq:goldgrowth}, after clearing fixed
denominators. For $w_0=0$ we have
$1+t'=\lambda/x$, again giving $t=t'$.
Either would make $s$ fixed.

We may therefore assume $|t|\to\infty$.
The norm-one units congruent to one modulo
three are exactly the powers of $R=-u^2$,
since $u$ has order four there. Write
\[
            t/t'=R^a,\qquad
                   (t-1)/(t'-1)=R^b .
\]
Both indices tend to positive infinity. They
are unequal and, replacing $t$ by $1-t$ if
necessary, we may take $b>a$. Put $h=b-a$.
Then
\[
                 t=\frac{1-R^b}{1-R^h} .
\]
Consequently $h\mid b$ by the gcd identity for
powers and strict increase of $|N(1-R^i)|$
for $i\ge1$. This last assertion follows from
$|R|>6$. Write $b=(k+1)h$, $k\ge1$.

If $k\ge2$ let $j\ge3$ be the odd member
of $k,k+1$. Then
\[
                       \frac{1-R^{jh}}{1-R^h}
                              \ \mid\ L(1+u^n).
\]
This is impossible. For odd $h$ the numerator
$1+u^{2jh}$ has common divisor with $1+u^n$
dividing two, since $n$ is odd. For even $h$
use $1-u^{2jh}$. Its common divisor with
$1+u^n$ divides $1+u^{\gcd(2jh,n)}$, up to a
factor two, by the Euclidean algorithm with
signs. The exponent is at most $jh$.
The logarithm of the absolute norm of the
quotient on the left is $2(j-1)h\log u+O(1)$,
whereas the common divisor has logarithmic
norm at most $jh\log u+O(1)$.

Finally at $k=1$ we have $t=1+R^h$ and
$h\to\infty$. For even $h$ use the same
coprimality of $1+u^{2h}$ with $1+u^n$
away from two. For odd $h$ use the divisor
$1-u^h$, again coprime away from two with
common divisor dividing two. This proves the
theorem.
\hfill$\square$%

\section{Three or more irrational pairs}
\label{sec:goldmoving}

We first record a local calculation. In the positive
setting over $K=\Q(\sqrt5)$ write $y_F=\chi_F(\nu)/F$.
Use a prime to translate a label defined over $K$.

\begin{lemma}\label{lem:twoexternal}
Let $F,J$ be different codegrees of two characters
defined over $K$ which together form a geometric
dyadic block, with $v_2(F)=1$. There is a signed
twist-one coordinate outside induction with signed
vacuum entry
\begin{equation}\label{eq:twoexternal}
        q=y_{F'}-1/J,\qquad q'=1/F'-y_J.
\end{equation}
In particular these two quantities are nonzero and
$1/q$ is integral. If $F$ is fixed then $J$ is
bounded.
\end{lemma}
\begin{proof}
Write $a=e_F+e_J$, $d=e_F-e_J$. The column
$\alpha=2S_2e_F$ is integral by
Lemma~\ref{lem:localcolumns}, since the dyadic
diagonals fix $e_F$. Its entries at $F,J$ sum to
two because $a$ is invariant at two. They must
both be one. Otherwise $S_2e_F$ is a coordinate
vector, whereas $S e_F=S_* S_2e_F$ has entry $1/F$
at the vacuum and $S_*$ is integral at two.
Here $S_*$ is the product away from two.

The two remaining signs have opposite twists by
$\alpha^*T_2\alpha=2$, and all twists on the support
are dyadic. One must have twist one. Indeed
$S_2d=\alpha-a$ has nonzero projection to local
twist one since $S_*$ preserves it and
$(S d)_P=1/F-1/J\ne0$. Hence
\[
 S_2d=r+t,\qquad T_2r=r,\quad T_2t=-t
\]
for signed coordinate vectors $r,t$. The block
sums exclude an induction coordinate at $r$.
The modular relation gives $S_2(r-t)=r-t$, and
$S_2(r+t)=d$, whence $2S_2 r=d+r-t$.

Now $S_2 T_2^2 S_2$ fixes $e_F,e_J$. By Bruhat
at the odd primes, the vacuum entries of
$S_* e_F,S_*e_J$ are $y_{F'},y_{J'}$, respectively.
Indeed the odd diagonal with exponent two acts by
conjugation on $K$, and the upper unipotents fix
the two labels and the vacuum. Also
$(S_* r)_P=1/F-1/J$ and $(S_*t)_P=0$. Consequently
\[
        2(Sr)_P=y_{F'}-y_{J'}+1/F-1/J .
\]
Use $y_{F'}+y_{J'}=1/F+1/J$ from the dyadic block
identity to get \eqref{eq:twoexternal}.
The reciprocal of a signed vacuum entry is integral
since its square is a formal codegree of the center.

If $J\to\infty$ then $y_J\to0$ by Parseval. Take
$y_F$ fixed by the indicator bound. It cannot be
zero, since $y_F+y_J=1/F'+1/J'$. Thus both $q,q'$
have nonzero limits, so the integral reciprocals
take only finitely many values. This contradicts
the first equation of \eqref{eq:twoexternal}.
\end{proof}

\begin{theorem}\label{thm:goldmoving}
Only finitely many rank-eight Grothendieck rings
have more than four irrational formal codegrees,
counting positions.
\end{theorem}
\begin{proof}
Use Corollary~\ref{cor:goldtwomove} and
Theorem~\ref{thm:golden}. It remains to exclude
one fixed moving pair $I,I'$ and two static
positions $f\le g$, besides $D,D',H,H'$. Here
$f\ge4,\ g\ge6$ and neither is five by
Corollary~\ref{cor:nofive} and the earlier results.
At $f=4$ omit $(i,k)=(1,3)$ for $I=kP_i$ by
Theorem~\ref{thm:goldthird}.

\paragraph{The scalar calculation.}
Put $v=\Tr(1/I)$, $a=\sqrt5(1/I'-1/I)$,
$t=y_I+y_{I'}$, $b=\sqrt5(y_{I'}-y_I)$ and
$r=\Tr(I y_I^2)$, with $I>I'$ and $y_I$ as in
Section~\ref{sec:goldfixed}. Write $z_j=b_j/j$
for each static ratio, using means at $f=g$.
Set $Q=d_0+e_0=1-t-z_f-z_g$, so the limit
tests imply
\begin{align*}
 t^2+2z_f^2+2z_g^2+Q^2/2&\le1,\\
 r+f z_f^2+g z_g^2+Q^2/x&\le8,\qquad
                         5x^2/2+a^2\le1,\\
             5(hx+Q)^2/2+(ha+b)^2&\le C^2
                \quad((h,C)=(0,1),(2,2),(4,3)).
\end{align*}
Here $x=1-v-1/f-1/g$. We have
$t^2+2z_f^2+2z_g^2<1$ since equality would
support $V(e_P+e_{P'})$ entirely on the four
fixed positions, making $s$ fixed by applying
$S$ as in Section~\ref{sec:silvercolumns}.
Likewise $r<8$, since equality forces $t=1$
by Parseval and the unit coordinate.

We have $(4+b_f)/f+(4+b_g)/g\le5/2$.
Indeed for $f\ge6$ use $z_f+z_g\le1$.
At four the evaluation is zero or two. In
the latter case $z_g\le1/2$, with even
evaluation at six and evaluation one at seven.
Thus summing the three difference coordinates
for $4S+V$ gives
\[
              5-5/2-8/I-2\sqrt{8/I}
                        \le3\sqrt{3/5} ,
\]
whence $I<1200$. Use the choices for $(I,t,b)$
of Section~\ref{sec:golden}, requiring
$5(7/12-v)_+^2/2+a^2\le1$. The quantity
\[
             G=5-4v-t-\sqrt{2(9-(4a+b)^2)/5}
\]
is a lower bound on $(4+b_f)/f+(4+b_g)/g$.
For the choices with $G\le5/2$ we have
$G\ge31/20$ except at $(1,3)$ with $G>3/2$
and $(2,10)$ with $r=36/5,\ G>7/5$.
In the first exception $f\ge6$ and in the
second $b_4=2$ is too costly. This gives
$f\le64,\ g\le4096$. Indeed use
$4/j+\sqrt{(8-r)/j}$ for either contribution,
with the additional bounds
$(4+b_f)/f\le3/2$ in general,
$4/6+1/\sqrt2$ for $f\ge6$, and one for
a four of evaluation zero. At $(2,10)$ with
$r=36/5$ the last position contributes at most
$4/g+\sqrt{4/(5g)}$, less than $3/200$ if
$g>4096$.
For $f\ne g$ require $fg$ a square or five
times a square by the determinant.
There are $96$ lists with evaluations by
\rankfile{checks/goldmoving.py}{\nolinkurl{checks/goldmoving.py}}.

\paragraph{At two.}
First take $f\ne g$. A valuation-one static
position requires a single totally ramified
partner, necessarily the other static position,
also of valuation one. Require the two indicator
excesses $(b_j-1)/j$ to sum to zero in that case.
If $k$ is even and $3\nmid i$, then $W$ has two
distinct nontrivial residues at $I,I'$.
Thus each needs a partner from $D,D'$ or $H,H'$.
They cannot use both pairs, since on these
lists the two static excesses do not sum to
zero. In particular the two nontrivial blocks
have exactly two positions each. There are $72$
lists to check here, all with $f=4$. Writing the
fixed moving pair as $(i,k)$, their distribution is
\[
\begin{array}{c|r|l}
 (i,k)&\text{number}&t\\\hline
 (1,4)&63&1/2\\
 (1,6)&2&1/3,2/3\\
 (2,10)&6&1/5,2/5,4/5\\
 (2,20)&1&3/5 .
\end{array}
\]
At $(1,6),(2,10)$ apply Lemma~\ref{lem:twoexternal}
to the member of the fixed pair partnered with
the larger member of an unbounded pair.

At $(1,4)$ the four-evaluation is two except for
$(g,b_g)=(16,8),(20,10)$ with four-evaluation zero.
In either exception the two static labels must
be in different blocks by \eqref{eq:fourhalf},
impossible since there is at most one moving pair
available to them and Frobenius fixes both static
characters.

Let $A$ denote the four. At evaluation two the
column $2Ve_A$ restricts to $e_P+e_{P'}$ on
induction. Any remaining entries would have to be
two opposite signs on $A$ and the $g$-label by
the norm and sum. This would force $s$ fixed after
applying $S$ at the vacuum. Thus $A$ shares the
block of $P,P'$ and $3\mid n$. At $(1,4)$ use
\[
                 C=V(e_I+e_{I'}).
\]
The input sum is invariant at every odd prime,
since the pair is a whole block at five by the
different and both labels are isolated elsewhere
away from two. Consequently $C$ has sum one in
each of the two nontrivial blocks and zero in all
others. Its entries at $P,P'$ are $1/2,1/2$,
and its entry at $A$ is zero by symmetry.
The block of $A$ therefore needs the $g$-label
with entry $-1$. The two blocks of size two
already require together one square by Cauchy,
so the total would be at least $5/2>2$.

In the last list $(i,k)=(2,20)$, $g=9$, $b_f=2$
and $y_I=y_{I'}=3/10$. As above $P,P'$ are in
the block of $A$ at two. Hence $I,I'$ pair with
$H,H'$ there. The dyadic identity gives
\[
        y_H=1/H'-(9\pm\sqrt5)/40 .
\]
Since $H/H'$ is a unit and $H y_H$ integral, we
get $v_5(H)\ge1$. At three, $D$ has positive
valuation and $u$ has order four in residue.
If $n$ were odd then the two Perron residues on
$W$ would be distinct of order four, so the
index of $H$ would also be odd to supply partners.
But the two indices have opposite parities by
the determinant. Thus $n$ is even and $H$ has
odd index, forcing $v_5(H)\ge3/2$ and $v_5(D)\ge2$.
Now $I$ has valuation one at five and needs a single
totally ramified partner of valuation one by the
conductor. None is available.

After these tests $16$ lists remain. Their
codegrees are given by
\[
\begin{array}{c|l}
     f,g &(i,k)\\\hline
     6,6 &(1,3),(1,4),(1,6),(2,10)\\
     8,8 &(1,3),(1,4)\\
     10,10 &(1,3)\\
     4,9 &(3,5),(3,7),(3,8)
\end{array}
\]
Two sixes are impossible. The only quadratic
possibility of discriminant $-3$ is excluded
by the duality test for a sole nonreal pair.
For rational sixes inertness at three leaves
only one another as partners, contrary to
reciprocal integrality. At two tens we have
$4x+Q>\sqrt{8/3}$, contradicting the projection
of Section~\ref{sec:goldthird}.

The eights are rational. Indeed the options
of discriminant $8,-8$ fail the determinant
and the Gaussian option fails the duality test.
Their mean evaluation is three, so the two even
evaluations differ by two modulo four. Thus
the labels lie in separate dyadic blocks by
\eqref{eq:fourhalf}. The fixed moving pair is
isolated or has nontrivial $W$ residues, so
each eight needs one of the other moving
pairs. Since $W$ reduces to one there, both
indices are multiples of three. Thus $s,w$
have dyadic valuation $-3$, giving codegree
valuation four on both moving pairs. Call the
eight partnered with $P,P'$ by the letter $A$,
and the other one $G$. The two evaluations are
two and four by the individual norm bound.
We use $U=8Se_A,\ Y=4Ve_A$ and the columns
for $G$ as in Section~\ref{sec:silvercolumns}.
If $b_G=4$, its second column has entries two
on the Perron pair, hence $-4$ at $A$ by
the block sum. This exceeds the budget of
sixteen squares. Thus $b_A=4$ and $Y_A=0$
by the same block sum. But $U_A=6$ and
$U_G=-2$ by symmetry and the two block sums
on the Perron block. This gives
\[
          42\le\|U|_{\mathcal I}\|^2
                   \le16+4(U_A+Y_A)=40
\]
by the twist-one bound of Section~\ref{sec:silvercolumns}.

\paragraph{A four and a nine.}
Here $b_4=2$ and $n,m$ have the same parity
by the determinant, since $i=3$. At $(3,5)$
the mass $2/5$ requires another pair with $W$
reducing to $-1$ at five. At $(3,7)$ the two
nontrivial residues of $W$ at seven require
partners of odd index, since $u$ has order
eight there. Thus in both cases $n,m$ are
odd. This would isolate the nine at three by
$W$, which is impossible.

Finally at $(3,8)$ we have $v_2(D)\ge3$.
With $A$ the four, $Y=2Ve_A$ restricts to
$e_P+e_{P'}$ on induction by the induction
sum and the vanishing on the odd nine. Use
the first assertion of Lemma~\ref{lem:twelvecost},
whose column calculation applies here as well.
In detail $l=4S_{AA}$ is even, and $l=0$
would imply $2s_0+d_0\ge1$ by the positive
form there, whereas $2s_0+d_0\le2/\sqrt5$.
Thus $l=2$ and the two squares on twist one
outside $A,P,P'$ are off induction by
\eqref{eq:twolifts}. By principal parity
$v_2(D)>v_2(H),v_2(I)$, in particular
$v_2(D)\ge4$. Also $P,A$ share a block by
the sums of $Y$, hence $3\mid n$. If $H$
is even then $3\mid m$ as well, since otherwise
its two $W$ residues have no partners. Thus
\[
               v_2(s+w)=1-v_2(D)\le-3 ,
\]
contrary to $x=7/18$. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:goldstatic}
In any infinite sequence of distinct rank-eight
Grothendieck rings we can pass to the configuration
of Corollary~\ref{cor:goldtwomove} with four
fixed rational formal codegrees. None is three
or five and at most one is four.
\end{corollary}
\section{Bounds for the four rational codegrees}
\label{sec:goldstatic}

We now assume the situation of
Corollary~\ref{cor:goldstatic}. The four fixed
rational codegrees are
\[
                     4\le f\le g\le h\le l,
                 \qquad g\ge6,\qquad f\ne5 .
\]
Recall that a rational codegree need not have a
rational character. We first bound the four
numbers, then determine the fields to test.

\subsection{An absolute cutoff}

\begin{lemma}\label{lem:goldcut}
One has
\[
                 f\le9,\quad g\le18,\quad
                    h\le120,\quad l\le1024 .
\]
\end{lemma}
\begin{proof}
Use $j$ to run through the four positions,
with repetitions, and write $b_j$ for the mean
indicator evaluation on equal codegrees,
$z_j=b_j/j$. Put $x=1-\sum 1/j$, $Q=1-\sum z_j$.
We require
\begin{equation}\label{eq:goldstatictest}
\begin{gathered}
 2\sum z_j^2<1,\qquad
 Q^2/2+2\sum z_j^2\le1,\qquad
               Q^2/x+\sum jz_j^2\le8 ,\\
  5x^2\le2,\qquad 5(ax+Q)^2\le2C^2,\qquad
                   (a,C)=(0,1),(2,2),(4,3).
\end{gathered}
\end{equation}
Use Section~\ref{sec:goldmoving} for strictness
in the first test. We have $Q>1-\sqrt2$, so
$x<579/1000$ by the last test, giving the bounds
on $f,g$. As there,
\[
        (4+b_f)/f+(4+b_g)/g\le5/2.
\]
For clarity when $f=4,\ b_f=2$ and a six
repeats, each of its mean ratios is at most
$1/(2\sqrt2)$ for two sixes, $1/(2\sqrt3)$
for three. The sum of evaluations is even,
so the mean is at most two. Therefore
\[
        5-3\sqrt{2/5}\le\sum (4+b_j)/j
                         \le5/2+2(4/h+\sqrt{8/h}) .
\]
This gives the bound on $h$.

If $l>1024$, use the first three positions
in $2\sum z_j^2<1$ and require
\[
      \sum_{j=f,g,h}(4+b_j)/j
       \ge5-3\sqrt{2/5}-4/1024-\sqrt{8/1024}.
\]
For the $13$ lists with means given by
\rankfile{checks/goldstatic.py\#L95}{\texttt{cutoff}} in \rankfile{checks/goldstatic.py}{\nolinkurl{checks/goldstatic.py}},
the possible triples are
\[
 (4,6,h),\quad h=6,7,8,9,10,12,14,18,22,\qquad
                      (4,7,10),\quad(4,8,10).
\]
With two sixes both characters are rational
by the test for a sole nonreal pair of
Section~\ref{sec:fourblocks}. At three these
two positions would both need the $l$-row
as their unique partner, which is impossible.

For the other triples the absolute value of
\[
                 \sum_{2\Vert j,\ j=f,g,h}
                                    (b_j-1)/j
\]
is at least $1/6$ in the calculation. By
inertness at two each such position requires a
single rational partner of the same valuation,
so the sum over all four must vanish by the
block identity at two. But the last term has
absolute value at most $1/l+\sqrt{8/l}<1/6$.
\end{proof}

\subsection{The fields}

We describe the calculation in
\rankfile{checks/goldstatic.py}{\nolinkurl{checks/goldstatic.py}}. For a multiplicity
$m$ use the total evaluation as in
Section~\ref{sec:threefixed}. At an odd codegree
this is $m$, at an even one an even integer
of absolute value at most $\sqrt{8mj}$, with
the possibilities zero and two at four.
Test \eqref{eq:goldstatictest}. The scalar
tests permit multiplicity at least three only
at $6,7,8,9,10,12$. Indeed the first three
positions when equal are at most nine, and
for the last three this is the short calculation
of \rankfile{checks/goldstatic.py\#L95}{\texttt{cutoff}}. A cubic orbit at any of
these values is cyclic, with conductor seven
or nine at seven or nine respectively, by the
discriminant bound. Use the quadratic possibilities
of Section~\ref{sec:fourblocks}, in particular
\[
        |\Delta|\le j,\quad |\Delta|\mid 2j,\qquad
           |\Delta|\mid j\quad(\Delta<0).
\]
If there is only one nonreal pair require
$j/|\Delta|$ square. For each partition into
orbits require
\begin{equation}\label{eq:goldstaticdet}
              fghl\prod_{\rm orbits}|\Delta|
                 \quad\text{a square or five times a square}
\end{equation}
by the determinant, with $\Delta$ the field
discriminant once per orbit. We reserve the
case of a single quartic orbit, which needs
no test here. With just rational characters
at the four positions impose the following
necessary condition for $p=3,7,13,17,23$.
Each $j$ exactly divisible by $p$ needs another
static position $j_*$ with
$p^2\mid j+j_*$ by inertness and reciprocal
integrality. This gives $2886$ lists with
means and fields, on $224$ lists of codegrees.

The following are the only cases with at
most two static orbits:
\[
   (4,9,9,9),\quad (6,6,6,6),\quad
   (6,6,j,j)\ (j=9,12,18),\quad (8,8,8,8).
\]
For the cubic case at nine, $b_4=2$.
We treat this case at the start of
Section~\ref{sec:goldcolumns}, then use the
projection in Section~\ref{sec:goldend}.

\paragraph{Sixes.}
For four sixes apply the argument at the end
of Section~\ref{sec:highpu}. The quartic
possibility is excluded there. For two pairs
over $\Q(\sqrt{-3})$ the four distinct dyadic
residues require the other four positions as
partners of valuation one. Each moving index
is divisible by three since $W$ has value one
at a six. But $v_2(C_i)=1$ for every multiple
$i$ of three here as well, by the Fibonacci
and Lucas formulas. Thus $s,w$ are dyadic units
and $s+w=1/3$ is impossible.

With two sixes and $j=9,12,18$ both pairs have
field $\Q(\sqrt{-3})$. The differences of the
rows divided by $\sqrt{-3}$ are two orthogonal
integral vectors, antisymmetric on the two
dual pairs. On taking just one member per dual
pair their squared lengths are two and $j/3$.
A nonzero integral vector perpendicular to
a pair of signs has squared length twice a
square, which none of $3,4,6$ is.

\paragraph{Eights.}
With four eights the mean is $5/2$. When
there are two quadratic pairs the possible
discriminants are $8,-8,-4$. For each pair
the rational part of the character row is
integral of squared length four. Its pairing
with $\nu$ is even, since dual entries contribute
in pairs to the squared length and the other
indicators are signs. Hence the total evaluation
would be divisible by four, contrary to ten.
For a quartic orbit use the abelian conductor
formula. The field is ramified only at two.
A cyclic quartic field would have faithful
characters of conductor sixteen and quadratic
character of conductor eight, giving
discriminant valuation eleven, impossible by
\eqref{eq:goldstaticdet}. The biquadratic
possibility is $\Q(\zeta_8)$. In the integral
basis $1,\zeta_8,\zeta_8^2,\zeta_8^3$ the four
coefficient vectors are perpendicular and of
squared length two by the four conjugate rows.
Indeed the matrix of embeddings of this basis
has Hermitian Gram matrix $4I$. The first vector
has unit entry one and forces a nonidentity
line by Perron orthogonality.

This leaves the four static positions with
at least three orbits, besides the cubic case
kept above.%

\section{Reduction to three lists of codegrees}
\label{sec:goldcolumns}

\begin{proposition}\label{prop:goldcolumns}
In the situation of Corollary~\ref{cor:goldstatic}
the static codegrees and indicator evaluations
satisfy the following table.
\[
 \begin{array}{c|c|l}
       f,g,h,l& b_f,b_g,b_h,b_l&\text{static characters}\\\hline
        4,8,8,16 &0,2,2,6&\text{rational}\\
        4,9,9,9 &2,1,1,1&\text{rational or a cubic orbit at nine}\\
        4,9,9,16&2,1,1,4&\text{rational}
 \end{array}
\]
In the first row all eight positions have
the same dyadic residue and $v_2(D)=5$.
For at least one of the two eights $B$, writing
$G$ for the sixteen, we have
\begin{equation}\label{eq:goldaux8}
 \begin{gathered}
      U^B=8Se_B,\qquad Y^B=4Ve_B,\\
      U^B_H=Y^B_H=0,\qquad U^B_G=2,\qquad
              Y^B_P=1,\qquad Y^B_G=0 .
 \end{gathered}
\end{equation}
In both rows involving nine, with $A$ the four
and $p=e_P+e_{P'}$, we have
\begin{equation}\label{eq:goldaux4}
 v_2(D)>2,\qquad
       (4Se_A)|_{\mathcal I}=p+2e_A,\qquad
           (2Ve_A)|_{\mathcal I}=p .
\end{equation}
\end{proposition}

For the cubic orbit at nine we can verify
\eqref{eq:goldaux4} at once. The nine-labels
are isolated at two and $A$ is the only static
label of even codegree. Hence the entry at
$A$ in $4Se_A$ is even by the sum, giving
$v_2(D)>2$ by principal parity. The square
bound and the sum imply that $2Ve_A$ restricts
to $p$, since its two Perron entries are one.
Apply the first assertion of
Lemma~\ref{lem:twelvecost}, using
$2s_0+d_0\le2/\sqrt5$ as at the end of
Section~\ref{sec:goldmoving}.

\subsection{Dyadic blocks}

For the other lists surviving
Section~\ref{sec:goldstatic} we use
\rankfile{checks/goldcolumns.py}{\nolinkurl{checks/goldcolumns.py}}. We give details
of the filtration, including the valuation ranges.

Separate the mean evaluations on rational
characters at each repeated codegree and keep
a common mean on a conjugate pair. This mean
is integral by evenness of the sum at an even
codegree. Moreover if both the codegree and the
discriminant are divisible by four, the mean is
even by pairing the integral rational part of the
row with $\nu$, as for two pairs of eights above.
Use \eqref{eq:goldstatictest} again with these
values. At $p=3,7$ apply the single-partner
test also in the presence of a quadratic pair.
A rational position with $p\Vert j$ can have
a rational partner, a single axis from a split
pair, or both axes from a ramified pair. For a
partner of size $r=1,2$ and codegree $i$ require
$p\Vert i,\ p^2\mid rj+i$ by reciprocal
integrality. At rational partners require the
two evaluations congruent modulo $p$. A pair
over $\Q(\sqrt{-7})$ of codegree seven would
itself need one companion at seven by the
different. Its order is maximal there since
the difference divided by $\sqrt{-7}$ has
squared length two. None of the possible
rational partners has $7^2\mid2i+7$.

At two form unions of geometric blocks under
the local Galois action, keeping the two moving
pairs together internally. There is at most one
nonrational static pair. The possible discriminants
of its field are
\[
          -24,-8,-3,5,8,12\ \text{or }24 ,
\]
so two does not split. Use the following tests.
\begin{itemize}
\item Odd positions are isolated, collecting
conjugates. An even rational position cannot
be alone. A rational position of valuation one
cannot meet a moving pair by inertness and
requires just one further factor.
Use \eqref{eq:fourhalf} between rational
positions in a common block, as in
Section~\ref{sec:twelvebound}. A pair of
conjugate eights cannot share the four-block
by Section~\ref{sec:threefixed}.
\item In each block the sum of valuations of
the codegrees, less the valuation of the field
discriminant of any conjugate static pair there,
is even. This is the determinant test applied to
the local direct factor. The two moving pairs
make even contributions. On a block with no
moving pair require integral mass at two and
$\sum (b_j-1)/j=0$.
\end{itemize}
In all the resulting blocks at least one moving
pair meets static positions. On that pair $W$
reduces to one and its index is a multiple of
three. On any other moving pair of even codegree
the same holds, since otherwise the two residues
of $W$ would be distinct and have no partners.

Write $i=v_2(D),\,j=v_2(H)$, so
$i\ge j\ge0$ and $i$ is at least the maximum
$a$ of the four static valuations. By the last
observation we have $v_2(s)=1-i$, and
$v_2(w)=1-j$ for $j>0$.
For a block with moving positions put $c$ equal
to one plus the dyadic valuation of the
denominator of its static mass. For a single
moving pair of positive valuation this gives
that valuation exactly. A zero valuation
requires $c=1$. For both pairs together we can
take $i=c>j$ or $i=j>c$, allowing $i=j=1$
also when $c=1$. In the equal case it suffices
to retain values up to $\max(c+1,2a)$, since
the traces used below then vanish to the required
precision and the other tests see just equality
or comparison with a fixed valuation.

\subsection{The columns}

At a four use exactly the two columns $U,Y$
and the tests of Section~\ref{sec:threefixed},
using the actual last codegree in place of the
unbounded one. In particular the scalar variable
$s_0$ in that calculation ranges from zero to
$x$, and the other mass is $x-s_0$. Use the
principal parity at $H,H'$ and impose
$g_0 U_{g_0}/4\equiv U_A\bmod2$ in the source
block for static positions $g_0$. If $H$ is odd
then both entries there vanish. When either
the first moment or the norm of $Y$ is exhausted
on induction, use the exact pairing with $Se_P$
before taking limits as in
Section~\ref{sec:silvercolumns}. Thus the
coefficients at $P$ and $H$ in the corresponding
column agree by variability of $s$. Also impose
the single-source forms including
\eqref{eq:silverpsd}.

The first count at each step distinguishes
the lists of codegrees and fields. The second
also distinguishes evaluations and all other
choices made up to that step.
\[
\begin{array}{l|rr}
    &\text{lists}&\text{records}\\\hline
 \text{separate evaluations}&245&2783\\
 \text{partners at three and seven}&202&1220\\
 \text{dyadic blocks}&66&797\\
 \text{valuations}&65&555\\
 \text{four-column}&17&167
\end{array}
\]
All the records at the fourth step have a four.
The only possible nonrational pairs after the
last step are
\[
            (j,\Delta)=(12,8),(12,-3),(10,5).
\]

\paragraph{Two twelves.}
At discriminant eight the twelve-labels share
the four-block. The integral rational part of
a row has squared length six but agrees modulo
two with the four-row of squared length four,
which is impossible. At discriminant $-3$ the
mean evaluation is odd. There is a single dual
pair. The difference divided by $\sqrt{-3}$
has squared length eight and therefore entries
$\pm2$ on that pair. The rational part is again
integral of squared length six, contradicting
the odd mean.

\paragraph{Two tens.}
For the two characters over $K$ the difference
divided by $\sqrt5$ has squared length four and
cannot have just one nonzero entry by Perron
orthogonality. Thus at two the two residues
are distinct and nonrational. They require
separate partners, each of valuation one.
These can only be $H,H'$, since $i\ge2$.
Use $J$ for the position partnered with $H$.
Keep its evaluation on $\nu$ fixed. It lies
in $2\Z[\phi]$ by the reduction of the
indicator at two. Thus the evaluations on this
pair are $b\pm k\sqrt5$ for integers $b,k$.
Their contribution to the squared norm of the
projection of $V(e_P-e_{P'})/\sqrt2$ is
$k^2/5$, whereas the bound is $1/5$.

Applying the indicator identity separately on
the two blocks gives, in the limit,
\[
             y_J=w_0+1/10,\qquad
               y_{J'}=1/10-e_0 .
\]
Here $H$ denotes the larger member, so $y_H$
tends to zero. If $|k|=1$ the difference
projection is exhausted and $e_0=0$, impossible
since $y_{J'}$ is irrational. Hence $k=0$,
$b$ is even and
\[
                 w_0=(b-1)/10,\qquad e_0=-w_0 .
\]
The routine \rankfile{checks/goldcolumns.py\#L173}{\texttt{tens}} checks that the sum
projection or one of the difference projections
for $V,4S+V$ fails with these values.

\paragraph{Auxiliary columns.}
For the remaining rational characters append
the columns at eight and sixteen by
Section~\ref{sec:silvercolumns}. Thus use
\eqref{eq:silvergrams}, the positive forms
including \eqref{eq:silverpsd} and the kernel
test there. The valuations of $\Tr D,\Tr H$
are $i+1,j+1$ respectively for positive
valuations, by $3\mid n$ and $3\mid m$ in
those cases. When $H$ is odd the terms
involving $\Tr H$ vanish as the columns have
zero entries there. This leaves six, four and
seven records on the three respective lists of
the proposition, with precisely the stated
restrictions. This proves
Proposition~\ref{prop:goldcolumns}.
\hfill$\square$%

\section{Finiteness in rank eight}
\label{sec:goldend}

\begin{theorem}\label{thm:rankfinite}
There are only finitely many based isomorphism
classes of Grothendieck rings of complex fusion
categories of rank eight.
\end{theorem}

Suppose there is an infinite sequence of distinct
rings. Apply Corollary~\ref{cor:goldstatic} and
Proposition~\ref{prop:goldcolumns}. We exclude
two rows of the table together by removing a
known component from two projections. For the
last row we will use just one coordinate of a
second rotation.

\subsection{A nine}

In either row containing a nine use
\eqref{eq:goldaux4} and \eqref{eq:twolifts}.
Thus
\[
            2Ve_A=e_P+e_{P'}+
                        \varepsilon_L e_L+\varepsilon_M e_M ,
       \qquad \varepsilon_L q_L+\varepsilon_M q_M=1/2-s
\]
for two extra labels of twist one. Recall that
$q_Y=S_{P,Y}$. The two signed entries are rational
or conjugate, and at least one tends to zero
on a subsequence. Indeed their reciprocals are
algebraic integers and $s$ has unbounded
denominators. In the rational case they have
absolute values at most $1/8$ by the dyadic
congruence of Section~\ref{sec:threefixed}.
Thus $s_0\ge3/8$.

Use the projections of the two columns
\[
       S(e_P-e_{P'})/\sqrt2,\qquad
         V(e_P-e_{P'})/\sqrt2
\]
on the normalized differences of $P,P'$ and
$H,H'$, adding the normalized signed difference
of $L,M$ in the irrational case. Orient the
first two coordinates so the first column
has limits $s_0,w_0$. In the added coordinate
the limit is $1/2-s_0$ up to orientation, by
Galois transport. Write $\xi,\psi$ for the
two limiting vectors and $B$ for the last
coordinate of $\xi$, using a zero coordinate
in the rational case. Their first two coordinates
sum to $x,Q$ respectively, and
\[
              \|\psi\|\le1/\sqrt5,\qquad
                         \|4\xi+\psi\|\le3/\sqrt5
\]
by the difference bounds. Project perpendicularly
to $(1,1,0)$ and use the triangle inequality:
\[
  16\big((2s_0-x)^2/2+B^2\big)
       \le\left(\sqrt{1/5-Q^2/2}
              +\sqrt{9/5-(4x+Q)^2/2}\right)^2 .
\]
In the rational case the left side is at least
$8(3/4-x)^2$. In the other case minimizing the
quadratic gives at least $8(1-x)^2/3$.
At
\[
             (x,Q)=(5/12,1/6),\qquad (67/144,1/36)
\]
both lower bounds strictly exceed the right
side. This is also checked by \rankfile{checks/goldcolumns.py\#L205}{\texttt{projection}}
in \rankfile{checks/goldcolumns.py}{\nolinkurl{checks/goldcolumns.py}}.

\subsection{A second rotation at eight}

We are left with $4,8,8,16$, all static characters
rational and all simples self-dual. Write their
rows $A,B,C,G$ in order of codegree. We use the
same letters for the corresponding induction
labels. Let $d$ be the Perron row. All eight rows
are congruent at two and $v_2(D)=5$. In
particular we can write
\[
                 d=e+\sqrt5\,a
\]
with integral vectors $e,a$. Indeed the
coefficient of $\phi$ is even. The unit entries
of $e,a$ are $1,0$. Since $3\mid n$ we have
$v_2(\Tr D)=6$. By orthogonality
\begin{equation}\label{eq:goldnorm16}
                     20\|a\|^2=\Tr D .
\end{equation}

\paragraph{The four rational rows.}
We can permute the nonunit columns and change
their signs for the following coordinate
calculation. The sign at the unit is fixed.
Write $+$ and $-$ for entries $1,-1$. The four
rows can be put in the form
\[
 \begin{array}{c|rrrr|rrrr}
         &0&1&2&3&4&5&6&7\\\hline
   A &+&+&+&+&0&0&0&0\\
   B &+&+&-&-&2&0&0&0\\
   C &+&-&+&-&0&2&0&0\\
   G &+&+&-&-&-2&0&2&2
 \end{array}
\]
where we allow interchange of the two eights.
Indeed the four is immediate. Each eight has
four odd entries and then just one even entry
of modulus two. If those extra positions agree,
orthogonality forces equal first four signs and
opposite last entries, contrary to Perron
orthogonality of their difference. The support
signs therefore give two perpendicular balanced
patterns. At sixteen, an entry of modulus three
would require inner products of modulus four
with both patterns on the first four positions,
since the remaining three signs there are then
equal. This requires two further squares of
four, whereas just one remains. Hence all four
initial entries are signs and three twos are
needed. A third balanced pattern perpendicular
to both would leave just two places for them.
This proves the displayed form.

Let $B_*$ be the eight given by
\eqref{eq:goldaux8}, either $B$ or $C$ in this
array, and put $U=U^{B_*},Y=Y^{B_*}$. All static
entries of $U$ are even by the principal
congruence since $v_2(D)=5$. The forgotten
object at $B_*$ has integral coordinates given by
\[
            \frac18\left(2e+\sum_{J=A,B,C,G}U_J J\right)
\]
by the induction transform and $U_H=0$.
Reducing modulo four in the numerator gives
$e\equiv A\bmod2$, since all four rational
rows agree modulo two and the unit coordinates
are one. Hence $a$ is even by $d\equiv A$ at
two. Moreover at $j=6,7$ the numerator is
$2e_j+4$, so
\begin{equation}\label{eq:golde16}
                         e_j\equiv2\bmod4 .
\end{equation}

\paragraph{The last two coordinates.}
The even vector $a$ is perpendicular to all
four rows, with zero unit coordinate. Therefore
\[
             a/2=(0,-p,-q,p+q,p,q,p+r,p-r)
\]
for integers $p,q,r$. By \eqref{eq:goldnorm16},
\[
              5p^2+3q^2+2pq+2r^2\equiv0\bmod4 .
\]
First $p,q$ agree modulo two, then $r$ has
that same parity. Hence $a_j\equiv0\bmod4$
for $j=6,7$.

On the simple $X_j$ the second rotation with
insertion $B_*$ has trace congruent modulo two
to the dimension of its space, since the
insertion has twist one. The trace and space
dimension are, respectively,
\[
        \frac14\sum_i Y_i\chi_i(X_j),\qquad
                  \frac18\sum_i U_i\chi_i(X_j)^2 .
\]
These are the insertion formula and the expression
for $\dim\Hom(F(B_*),X_j^2)$ by the induction
transform, with $F$ the forgetful functor. The sums run through induction
positions. Changing the sign of a column changes
only the sign of the trace, preserving the parity
test. At $j=6,7$ we obtain
\[
          4e_j-2(e_j^2+5a_j^2)-2G_j^2
                                  \equiv0\bmod16 .
\]
Indeed $Y_P=1,\ Y_G=0$, $U_P=1,\ U_G=2$
and both entries at $H$ vanish in the calculation.
By \eqref{eq:golde16} and $4\mid a_j$ the first
two terms cancel modulo sixteen. The last is
$-8$. This contradiction proves
Theorem~\ref{thm:rankfinite}.
\hfill$\square$

\begin{corollary}\label{cor:rank8categories}
Up to tensor equivalence there are only finitely
many complex fusion categories of rank eight.
\end{corollary}
\begin{proof}
Apply Ocneanu rigidity \cite[Theorem~2.28]{ENO} to each ring.
\end{proof}

The argument is ineffective. In particular
Theorem~\ref{thm:rankfinite} does not by itself
enumerate the rings.%

\rankchapter{cubichigh}{Cubic dimension fields}{%
In degree three we separate the possible supplementary
characters. The candidate of maximum multiplicity $27$ leads to
modular data of rank $42$. Its construction appears in
Chapter~\ref{ch:octenergy}.}
\section{Five rational codegrees in cubic degree}
\label{sec:cubichigh}

We return to the classification after the finiteness
argument. Assume the ring is simple and commutative,
$[K:\Q]=3$ and $N_K(D)$ even. In this section we
assume a positive conjugate and five rational
codegrees outside the Perron orbit. We work in the
positive realization. Put
\[
   c=\operatorname{cond} K,\qquad N=N_K(D),
   \qquad f_1\le\cdots\le f_5,\qquad
   \ell=\operatorname{lcm}(f_1,\dots,f_5).
\]
By induction every $f_i$ divides $D$, hence $\ell\mid D$.

\begin{theorem}\label{thm:cubichigh}
Under these assumptions the conductor $c$ is
$7,9,13$ or $19$.
\end{theorem}

We use several cubic arguments of \cite[\S9]{R7}.
At rank eight, two fours with different residues
require particular care. We shall also use the fact
that a prime occurring just once in the least common
multiple must occur in several different positions.

\subsection{The polynomial and its denominators}

Use $D_i$ for the three conjugates, with $D_0=D$,
and write $P_i$ for their labels in the center.
Put $p=1/D$, $s=\Tr p$ and
$P(x)=(3\Tr(x^2)-(\Tr x)^2)/2$ for $x\in K$.
We have
\begin{equation}\label{eq:chmas}
    s=1-\sum_i1/f_i\ge1/16,\quad
    c P(p)\le 1,\quad s\le 2/\sqrt c,\quad
    c^2\mid N,\quad (1-s)N\ge 5c^2,\quad N\ge6c^2.
\end{equation}
Use the ordinary mass bound, Fourier projection,
uniform cubic gap and the two minor arguments
of Theorem~\ref{li:fourier}, \cite[Lemmas~2.8, 2.9, 9.1 and proof of Theorem~9.2]{R7}. In particular the uniform gap
uses only an irrational cubic codegree and its
three symmetric functions. With $L$ the least
positive integer divisible by $D$, set $Z=L/D$
and write $A,B,C$ for the elementary symmetric
functions of its three conjugates. Then
\[
   A=Ls,\quad C=L^3/N,\quad
   A^2-3B=L^2 P(p),\qquad
   B\le A^2/4\quad(c\ne7).
\]
Indeed $C$ is cubefree and supported at the
ramified primes, with $C\mid B$. The sole exception
in the gap argument has $(A,B,C)=(7,14,7)$.
The two induction traces of
\eqref{eq:ncctraces} apply unchanged since every
remaining codegree is rational. In particular
\begin{equation}\label{eq:chgb}
  LC\mid B^2-3AC,\ A^2 B-9AC,\qquad
                     L\mid 3A(27C-A^3).
\end{equation}
The last divisibility follows by eliminating $B$
as in Lemma~\ref{lem:nccheight}.

\begin{lemma}\label{lem:chloc}
Suppose $c\ge31$. For any prime $q\mid\ell$
every geometric block at $q$ containing a Perron label
also contains a supplementary label. If $q\nmid c$ and
$q\Vert\ell$, then at least three supplementary
positions are divisible by $q$. If exactly three
are divisible, their codegrees agree modulo $q^2$.
If moreover $q$ is inert, there are at least three
equal supplementary codegrees divisible by $q$,
on a cubic character orbit. If $9\mid c$ and
$3\Vert\ell$, then $v_3(N)=5$.
\end{lemma}
\begin{proof}
Fix an induction label $J$ with $q\mid f_J$ in the
complement. For a putative block on Perron positions
$I$ alone let $a_i=f_J(ST^q S)_{P_i,J}$. The block
rotation identity gives $\sum_{i\in I}a_i=|I|$,
whereas each $a_i$ vanishes in residue by the
column Frobenius congruence
(Corollary~\ref{li:support} and Proposition~\ref{li:rotation}).
Thus $q=2,3$. In these two cases the entries are
conjugate by the insertion formula, taking extensions
fixing $\zeta_q$, since $K\cap\Q(\zeta_q)=\Q$.
Applying these extensions to the equality and
summing gives $\sum_i a_i=3$. At two this already
contradicts reduction.

At three the character field of $J$ cannot contain
$K$. Otherwise it has degree three since there are
only five supplementary positions. This would give
three equal codegrees $f$ with $c^2\mid f^3$.
Three is excluded by Theorem~\ref{li:three}.
A two would give a line by orthogonality.
Thus $s\ge1/2-3/f$. For $c=31$ we have $f\ge31$,
and for $c>31$ we have $f\ge21$ by the form of a
cubic conductor. Both contradict \eqref{eq:chmas}.
Character fields are abelian by the center formula
$SI(X)$ on the induction positions. Adjoining
$\zeta_3$ to the field of $J$ therefore still
gives a field disjoint from $K$. By symmetry,
using $P_i$ as insertion, every $a_i$ belongs
to that field. Hence the conjugations above fix
each $a_i$, giving $a_i=1$, a contradiction.

Work over an unramified base with sufficiently
large residue field. On a local field factor with
$v_q(f)=1$ the conductor is the whole ring or the
maximal ideal, by the different formula of
Proposition~\ref{li:conductor}. Indeed if the ramification
index is $e$, the different exponent is at least
$e-1$. In the former case the factor is isolated.
In the latter case the projection onto its ring of
integers is surjective, since scalars already cover
the residue field. Thus this factor is paired with
exactly one other field factor, also of conductor
the maximal ideal, by Proposition~\ref{li:conductor}.

If $q\nmid c$, the three dimension branches are
unramified. They must therefore be paired separately
to three supplementary factors. With just three
supplementary positions the factors have degree
one. The ratios $D_i/D_{i+1}$ all reduce to one
by simultaneous induction at the matched characters.
Thus the block masses $1/D_i+1/f_j$ give the stated
congruence. At an inert prime the residue Frobenius
cycles the three partners. They have to come from
one character orbit of size divisible by three,
hence of size three. Indeed the character fields
are abelian by the center induction formula, and
the unramified degree of a partner is a multiple
of three. In the ramified case $9\mid c$ the single
dimension factor has different exponent four.
Its conductor is the maximal ideal, giving
$v_3(N)=5$.
\end{proof}

For $c\ge31$ each $q\mid\ell$ therefore has a
block meeting both parts of the character list.
In particular, reducing the simultaneous units
on this block and using all the translates gives
\begin{equation}\label{eq:chloc}
                 D_i/D_j\equiv1\quad\text{in residue}
                            \quad(i,j=0,1,2).
\end{equation}
At a tamely ramified prime the ratio for an inertia
generator gives an integral value of $v_q(D)$ with
$v_q(q)=1$, since inertia acts on a uniformizer
modulo its square by a primitive third root of unity.
Thus for $q\ne3$, taking the trace of $1/D$ shows
\[
             v_q(\ell)=v_q(D)=v_q(L) \quad(q\mid\ell).
\]
Indeed the three leading residues coincide, and
$1-s=\sum1/f_i$, $\ell\mid D$. In particular at
two the maximum valuation of the $f_i$ is positive
and occurs an odd number of times. To see positivity
even before using \eqref{eq:chloc}, apply the
argument of \cite[Theorem~9.9(1)]{R7}. If two
divides no supplementary position the only
possible dyadic block on the three Perron
positions is the triple, since a single pole
is impossible. The translate ratios then have
the same residue, a cube root fixed by Frobenius,
hence one. This gives a dyadic pole in $s$.

\begin{lemma}\label{lem:chsplit}
If $c\ge31$ and two splits in $K$, then
\[
 \operatorname{rad}(c)\mid\ell,\qquad
       (L/\ell,C)\in\{(1,1),(3,1),(3,3),(3,9)\}.
\]
\end{lemma}
\begin{proof}
Every prime divisor of $N$ divides $\ell$ by
the split argument of \cite[Theorem~9.12]{R7}.
Indeed otherwise a central simple with twist order
divisible by the missing prime has zero entries
in every supplementary row, so its normalized
dimension has trace zero by unit induction.
Its three dyadic valuations are the same by the
$d$-number property of the modular codegree.
After scaling by a power of two the three residues
are one, a contradiction. This proves the assertion
on the conductor as well. By \eqref{eq:chloc} and
the calculation following it we need consider only
$3\mid\ell$.

At an unramified three put $e=v_3(D)$. For $e\ge3$
write $3^e/D_i=a+3x_i$ with a common scalar unit
$a$ by \eqref{eq:chloc}. Take the based trace of
the square of a nontrivial translate minus the
unit, that is, of $(U_\sigma-1)^2$. Only the
Perron orbit contributes. After multiplying by
$3^e$ and dividing by nine, reduction gives
$\sum_i(\bar x_{i+1}-\bar x_i)^2=0$. This is
$-(\sum_i\bar x_i)^2=0$, so $v_3(s)=1-e$
as in \cite[Theorem~9.9]{R7}. Thus $e\le1+v_3(\ell)$,
also true for $e<3$.

At ramified three let $v$ have $v(3)=3$ and
write $b=v(D)$ and $u=D/\sigma D$. By the trace
of the interpolating polynomial as in the proof of
Lemma~\ref{lem:nccheight},
\[
             D\mid(u-1)(u-\sigma u)(u-\sigma^2 u).
\]
The different exponent is four, so for a uniformizer
$\pi$ one has $v(\sigma\pi-\pi)=2$. Indeed the two
nonidentity automorphisms give the same valuation
and their sum of valuations is the different exponent.
Consequently $v(\sigma x-x)=v(x)+1$ if $3\nmid v(x)$,
by writing $x$ as a power of $\pi$ times a local unit
and using that every unit is fixed modulo $\pi^2$.
If $3\nmid b$ this gives $v(u-1)=1$, $b\le5$.
Otherwise put $w=3^{b/3}/D$ and choose a rational
integer $a$ with $v(w-a)>0$. If $v(w-a)=1$, then
$v(u-1)=2$ and $b\le8$. If $v(w-a)\ge2$ then
$\Tr(w)\equiv3a\bmod9$ by the different, giving
$v_3(s)=1-b/3$. Thus $v_3(L)\le1+v_3(\ell)$.
If $L=\ell$, divisibility $\ell\mid D\mid L$
gives $C=1$. Otherwise $C\mid9$ by primitivity.
\end{proof}

\subsection{The two smallest columns}

As in Lemma~\ref{lem:chloc}, we may omit two and
three. The proof of Lemma~\ref{lem:oddprime} for
five gives at most two positions of codegree five,
since $K$ is disjoint from $\Q(\zeta_5)$.

\begin{lemma}\label{lem:chfive}
In the presence of a five, the prime five splits
in $K$ and the supplementary positions are
\[
       (4,5,5,12,30),\quad(5,5,6,6,30),\quad
       (4,5,5,8,80),\quad(4,5,5,7,280).
\]
\end{lemma}
\begin{proof}
Take one orbit of $r$ five-labels with sum $a$ and
put $\beta=5Sa$. If $r=2$ the field has discriminant
five, by the difference argument of
Section~\ref{sec:fourblocks}, so both labels belong
to the same character block at five. In either case
the local conductor of this factor is the maximal
ideal. Its block has exactly one other local factor
over a splitting unramified base, by the proof of
Lemma~\ref{lem:chloc}.

The integral vector $\beta$ has entry $r$ on each
Perron label, and the same integer entry $b$ on
each of the $r$ labels. Its squared mass at twist
one is at most $5r+4rb$ as in
Lemma~\ref{lem:oddprime}. Its sums on the blocks
at five are $5r$ on its own and zero on every
other by \cite[\S3.2]{R7}.
Suppose the block of $a$ misses the Perron labels.
For $r=2$ the three remaining positions must
cancel at least six units of mass, costing at
least twelve squares. Hence $24+2b^2\le10+8b$,
impossible. For $r=1$ we need
\[
           3+b^2+3+|5-b|\le5+4b .
\]
This gives equality with $b=2,3$, requiring
$3+5-b$ more entries of modulus one in just four
positions.

Thus exactly one Perron position is in this block,
and five splits since the block is preserved by
Frobenius. We have $b=4$. At $r=2$ this costs
$12+32>42$ squares. At $r=1$ the other four
supplementary entries are $-1,-1,0,0$ by the
sum and squared mass. Write $g\le h$ for the
codegrees at the negative entries, $i\le j$
for the other two. By the principal central
congruence \eqref{li:principal} we have
$\beta_J\equiv D/f_J$ at five, evaluating on the
object with label $J$. Thus $D/5\equiv4$,
$g,h\equiv5\bmod25$ and $5\nmid ij$.
Equality in the squared mass bound gives only
primitive fifth twists outside the indicated
positions. Pairing with the vacuum column as in
Lemma~\ref{lem:oddprime} gives
\[
    s+4/5-1/g-1/h=4/5,\qquad
    2/g+2/h+1/i+1/j=4/5 .
\]
This requires $g=5$ and $h\ge30$. Hence
$4\le i\le6$ and $2/h=2/5-1/i-1/j$.
For $i=4$ positivity gives $j\ge7$ and hence
$h\le280$. For $i=6$ the bound is smaller, and
$i=5$ was excluded. This gives the four lists.
\end{proof}

\begin{lemma}\label{lem:chfour}
There are at most two fours, and two fours require
that two split. If $c=31$, $f_1=f_2=4$ and
$f_3=6,7$, then $f_4\le7$.
\end{lemma}
\begin{proof}
Put $M=s^2+3\sum1/f_i^2$. The first moment gives
$2M\le1+s$ on the normalized sum of the Perron
labels, excluding three fours since
$2s^2+9/8\ge1+s$. Thus all four-rows are rational
with distinct supports as in
Section~\ref{sec:fourblocks}. For each such label
$A$ take $U=4Se_A$, $Y=2Ve_A$, with $V=ST^2 S$.
Keep the column properties of that section,
using the positive center. Thus $U$ is integral,
has sum four on the block of $A$ at two and
zero on each other block. Write $l=U_A$.
Its five supplementary entries sum to one and
have squared sum at most $5+2l$, since the three
Perron entries are one. Their negative entries
have total absolute value at most two. Indeed
otherwise the absolute sum is at least seven,
forcing $5+2l\ge49/5$, so $l\ge3$. But
$5+2l-l^2\le2$ then. Thus the block of $A$
contains a Perron label. Two such blocks require
splitting since each four-row is rational.

Write $b_A$ for the evaluation of the second
indicator class $\nu$ at this character. On the
induction labels $Y$ is integral, with sum two
and with entry $b_A/2$ on each Perron position.
Since $\|Y\|^2=4$, either $b_A=0$ or
$Y=\sum e_{P_i}-e_J$ for a supplementary label $J$
and $b_A=2$. In the latter case $SY=2T^2Se_A$
gives $s-1/f_J=1/2$ at the vacuum. In particular
when $s\le1/2$ we have $b_A=0$.

Now take the last case of the statement with
$f_4\ge8$. By Lemma~\ref{lem:chsplit},
$31\mid\ell$. At $f_3=7$ also $49\mid\ell$ by
Lemma~\ref{lem:chloc}, since seven is inert and
a triple of equal codegrees divisible by seven
would have to consist of three sevens. In either
case $\ell\ge372$ and
\[
 D\ge\sqrt{N s/3}\ge\sqrt{\ell^3/48}>1000 ,
\]
since the smallest conjugate of $D$ is at most
$3/s$. The rational third position is in neither
four-block. A seven is isolated, and at six the
squared length of the difference from a four-row
is ten, not divisible by four.

All supplementary indicator evaluations are rational:
they belong to $K$ by the insertion formula and
their character fields have degree at most two.
Write $y_i=\chi_{P_i}(\nu)/D_i$. On a four-block
with Perron positions $I$ the dyadic identity reads
\begin{equation}\label{eq:chblock}
  \sum_{i\in I}(y_i-p_i)=1/4-
            \sum_J(b_J-1)/f_J ,
\end{equation}
where $p_i=1/D_i$ and the sum runs over the extra
supplementary positions in that block. Indeed
two splits. Since $|I|=1,2$ the rationality of
the right side makes $y_i-p_i$ a single rational
number $\lambda$ on all three positions. We have
$|\lambda|\le\sqrt{7/D}$ by Cauchy--Schwarz.
Hence each four-block must contain one more
supplementary position, precisely one in each.
At $f_3=6$ this is impossible since the six also
needs a partner at two.

At $f_3=7$ we have $\ell\ge4\cdot49\cdot31$,
so $|\lambda|<.01$. Both remaining codegrees
are divisible by four. Indeed the corresponding
characters are unramified at two, since a ramified
pair would be in the same block. Apply the squared
length argument over the unramified base to the
difference from the four-row, using the duality
permutation in the pairing. Now one of their
codegrees $f$ is at least $196$. But its evaluation
satisfies $b/f>.23$ by \eqref{eq:chblock}, contrary
to $b^2/f\le8$.
\end{proof}

\subsection{Two moments on the three places}

For each position in a packet of $m$ equal codegrees
$f$ use the mean $b$ of its indicator evaluations.
Keep $M=s^2+3\sum1/f_i^2$ and put
\[
  t=1-\sum b_i/f_i,\qquad
           \gamma_\pm=1+t\pm2s,\qquad v=1-s .
\]
In particular $t$ is the sum of the three $y_i$.
The tests of \cite[\S9, indicator moments and
rational cubic spectra]{R7} give
\begin{align}
 b&=1\quad(f\text{ odd}),\qquad mb\in 2\Z\quad(f\text{ even}),
                  \qquad \sum b_i^2/f_i\le8,\label{eq:chpars}\\
 2M&\le1+s,\qquad t^2+3\sum b_i^2/f_i^2\le1,\notag\\
 t&\ge \max(3M-1-s,1-4v+2v^2/(1-M)),\label{eq:chL}\\
 \gamma_\pm^2&+3\sum (b_i\pm2)^2/f_i^2\le
                     r_\pm\gamma_\pm,\quad(r_+,r_-)=(4,3).
                       \label{eq:chpm}
\end{align}
For the first line use dyadic isolation at odd
codegrees, parity on a full packet and the squared
norm of $\nu$. For the remaining bounds take the
normalized sum of the three Perron labels.
The induction projection of its $S$-image has squared
norm $M$, and the first and second moments are
$s,t$. Apply Proposition~\ref{li:constant} for the lower
bounds on $t$, with $(t,M,P)$ there equal to $(s,t,M)$
here. For \eqref{eq:chpm} use the positive compressions
of $I+V\pm2S$ of norms at most $r_\pm$ on the upper
triangular invariants by \cite[Lemma~3.11]{R7}, and
project the images onto the packet sums. This also explains
why using the means suffices without knowing the
character fields.

If two is inert, then for real $r$,
\begin{equation}\label{eq:chmode}
 |rs+t|\le 2\sqrt{\max\{r^2-r+1,r^2/4+r/2+1,1\}/c}
                  +3(|r|+1)/D+3\sqrt{7/D}.
\end{equation}
Use Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} on the two nonconstant
modes, since the cubic character takes a primitive
cube root at two. Invert at the vacuum using
$|y_0-p_0|\le\sqrt{7/D}$. For
$n=\max(6c^2,\operatorname{lcm}(c^2,\ell^3))$,
\begin{equation}\label{eq:chlow}
          D\ge\max(\sqrt{ns/3},n(s^2-1/c)/9).
\end{equation}
Use the smallest conjugate as before, then
$\Tr D=N(s^2-P(p))/3$. If $9\mid c$ and
$3\Vert\ell$, include $243$ in the lcm by
Lemma~\ref{lem:chloc}.

\subsection{The large conductors}

\begin{proof}[Proof of Theorem~\ref{thm:cubichigh}]
Suppose $c\ge31$. The tests described below
are in \rankfile{checks/cubichigh.py}{\texttt{cubichigh.py}}. In both branches
use the local conditions of Lemma~\ref{lem:chloc}
and the odd multiplicity of the maximum dyadic
valuation. The conductor is a squarefree product
of primes congruent to one modulo three times
one or nine. It is at most $1024$ by \eqref{eq:chmas}.
For the four lists with a five, none has
$\operatorname{rad}(c)\mid\ell$ in the allowed range.
For inert two each fails \eqref{eq:chpars}--\eqref{eq:chmode}
with the lower bound \eqref{eq:chlow}. Here and below
one can use $2r=-4,-2,0,2,3,4,5,6,8,12$ and round
the square root in the lower bound down to an integer.
For this test take $c\ge37$, omitting $43$ since
two splits at $31,43$.

\emph{Split two.}
Without a five enumerate the first four positions,
using $s\le2/\sqrt{31}$ or $s\le2/\sqrt{43}$
respectively for $c=31$ and $c\ge43$. This is finite.
Indeed at the fourth position $i$ require
\[
       1-\sum_{j=1}^3 1/f_j-2/i\le 2/\sqrt c .
\]
The first three reciprocals sum to at most $2/3$
by Lemma~\ref{lem:chfour}. The only triples for which
the estimate fails to bound $i$ are $(4,4,6),(4,4,7)$
at $31$, when that lemma gives $i\le7$.

Take $a$ the lcm of these four codegrees. Write
$f_5=g w$ with $g=\gcd(f_5,a)$, so $\ell=aw$.
Use Lemma~\ref{lem:chsplit}, writing $e=L/\ell$.
For each $g\mid a$ it suffices to take
\[
          w\mid (ae/g)^3/C+27,\qquad (w,a/g)=1 .
\]
This is the norm congruence of
\cite[Theorem~9.13]{R7} with
$N_K(D/f_5)=(ae/g)^3/C$. The last congruence
of \eqref{eq:chgb}, \eqref{eq:chmas} and the
local conditions leave $21$ tests on $(c,L,A,C)$,
using just the norm and mass restrictions specified
in Section~\ref{sec:checks}. Take $B$ a positive
multiple of $C$ at most $A^2/4$, satisfying
\eqref{eq:chgb}. The discriminant must be a
positive square divisible by $c^2$. No value passes.

\emph{Inert two.}
We have at most one four, so $s\ge1/12$, $c\le576$.
Also $4\mid\ell$. Otherwise the inert assertion of
Lemma~\ref{lem:chloc} gives a cubic character orbit at
a common even codegree at least fourteen. Indeed
the square of its conductor divides the cube of
the codegree. This gives
$s\ge1-1/4-1/6-3/14>2/\sqrt{37}$.
Similarly at $c=37$ the valuation of $\ell$ at
three cannot be one since three is inert there.
A cubic character orbit would then have a common
codegree divisible by three and at least twenty-one.

We need only take $f_5\le256$. Otherwise
$s\ge1/4-1/256$ and \eqref{eq:chlow} gives $D>62000$.
By Cauchy--Schwarz on the four shorter positions,
\[
    2s+t\ge 3M+s-1\ge3s^2+\tfrac94(1-s)^2+s-1
                          -9/(2f_5)>.64 .
\]
Here the minimum before the subtraction is $2/3$.
This contradicts \eqref{eq:chmode} at $r=2$.
In the resulting range the same tests as for a
five leave only
\[
     c=63,\quad (6,6,6,6,12),\qquad
                  (b_i)=(1,1,1,1,4).
\]
Then $2s+t=1/2$ so $D<20000$ by \eqref{eq:chmode},
giving $N<3900000$ by the proof of \eqref{eq:chlow}.
We have $v_2(N)=6$, $v_3(N)=5$ and $7^2\mid N$,
hence $N=2^6 3^5 7^2$ since every additional
prime factor would be at least seven or contribute
its cube. This gives $(L,A,C)=(252,63,21)$, again
failing the polynomial test.
\end{proof}

\section{Two simple candidates at conductor seven}
\label{sec:cubicsmall}

\begin{theorem}\label{thm:cubicsmall}
Suppose the ring is simple and commutative,
$[K:\Q]=3$ and $N_K(D)$ is even. If a positive
conjugate exists and the five formal codegrees
besides the conjugates of $D$ are rational, the
ring is one of $\mathcal B_{10},\mathcal B_{27}$
below. Both are simple based rings
with irrational Frobenius--Perron dimensions,
of maximum multiplicities $10,27$ respectively.
\end{theorem}

Theorem~\ref{thm:cubicsigns} will exclude
$\mathcal B_{10}$ and give further conditions on
a categorification of $\mathcal B_{27}$.
Their occurrence in the calculation is quite rigid.
They have the same global dimension and different
duality, with just one repeated simple dimension
in the second ring.

\subsection{An effective cutoff}

Continue with the notation of Section~\ref{sec:cubichigh}.
Theorem~\ref{thm:cubichigh} gives $c=7,9,13,19$.
Two is inert in all four fields. In particular there
is at most one four. The maximum dyadic valuation
on the $f_i$ is $v_2(L)>0$ and occurs an odd number
of times. Indeed the proof of Lemma~\ref{lem:chloc}
at two and the dyadic argument following that lemma
use no lower bound on the conductor.

\begin{lemma}\label{lem:cstail}
We have $f_3<1000$ and $f_4<2^{32}$.
\end{lemma}
\begin{proof}
The lists with a five already have these bounds.
Suppose first $f_3\ge1000$. With $v=1-s$ we have
\[
 .24<v\le 5/12+.003,\qquad
 M\ge s^2+\tfrac32(v-.003)^2.
\]
The first two positions give this bound on $M$
by Cauchy--Schwarz. Consequently \eqref{eq:chL} gives
\[
      2s+t\ge3-6v+\frac{2v}{2.009-2.5v}>1.35 .
\]
The last expression is decreasing in this interval.
But $D>2\cdot10^7$ by \eqref{eq:chlow}, contradicting
\eqref{eq:chmode} at $r=2$.

Suppose now that $J=f_4\ge 2^{32}$. Use a subscript
$0$ for $s,v,t,M$ formed with the first three positions
only. By \eqref{eq:chlow}, $D>2^{45}$. Since
$M\ge s^2+(v-2/J)^2$, we need $v>.38$. Otherwise
\[
   2s+t\ge3-6v+\frac{2v}{2+4/J-2v}>1.33 ,
\]
again impossible. Thus $v_0>.379$, giving $f_1\le7$,
$f_2\le15$. At a four the indicator value is zero.
Indeed by the proof of Lemma~\ref{lem:chfour} the
alternative gives $s-1/f_j=1/2$. Taking $k=1/f_j$
if $j\le3$ and zero otherwise gives
$0<s_0-k-1/2\le3/J$, whereas the denominator on
the left is at most $2\cdot7\cdot15\cdot1000$.

Take the indicator means on the first three positions.
We have
\[
 |s_0-s|\le2/J,\quad |M_0-M|\le 5/J,\quad
 |t_0-t|\le4/\sqrt J.
\]
The last bound uses \eqref{eq:chpars}. Test all the
triples just bounded with $s_0<.621$. First require
\[
 \max\left(3M_0+s_0-1,\;
          6s_0-3+\frac{2(1-s_0)^2}{1-M_0}\right)
       \le 2\sqrt{3/c}+10^{-5}.
\]
This follows from \eqref{eq:chL} and \eqref{eq:chmode}
at two, since $M_0<3/4$ from the ranges of $s_0,f_i$.
Then use the first inequality involving $t^2$,
\eqref{eq:chpm} and \eqref{eq:chmode}, with the
three positions only and an additive allowance
$.001$ on the right, replacing the two error terms
in \eqref{eq:chmode}. These allowances follow from
the three displayed estimates and $|t|\le1$,
$0\le\gamma_\pm\le r_\pm$. For the last test take
$2r=-4,-2,0,1,2,3,4,5,6,8,12$.

The calculation in \rankfile{checks/cubicsmall.py}{\texttt{cubicsmall.py}} leaves
\[
\begin{array}{c|l}
 c& (f_1,f_2,f_3)\\\hline
 7&(4,6,6),\ (6,6,6),\ (6,6,7),\ (6,6,8),\ (6,6,10)\\
 9&(6,6,6).
\end{array}
\]
Each six has packet mean two, as does the ten.

Consider the union of all geometric dyadic blocks
containing these sixes or the ten. None contains
a dimension row. Indeed the ten occurs at most once, and a six occurs
at most three times. A cubic character field at six
would have conductor $c'$ with $(c')^2\mid6^3$,
which is impossible. Thus every such field
has degree at most two.
At dyadic valuation one the local factors are
isolated or paired as in Lemma~\ref{lem:chloc}.
In a pairing with a dimension position its
unramified factor would have conductor the maximal
ideal and the residue Frobenius would have to
cycle three partners. Neither can the rational
four or the singleton eight be a partner since
its conductor is a higher power. A seven is isolated.
Thus on this union the sum of
$(\chi_i(\nu)-1)/f_i$ is nonzero. The short positions
contribute at least $1/3$ and the two tails at most
$4/\sqrt J+2/J$ in absolute value. This contradicts
the dyadic block identity (\eqref{li:moment}).
\end{proof}

\begin{lemma}\label{lem:csheight}
We have $L<2^{550}$.
\end{lemma}
\begin{proof}
Put $F=f_5$, $a=\operatorname{lcm}(f_1,\ldots,f_4)$.
Then $a<2^{62}$. Use $\delta,U,V,x,y,h$ as in
Lemma~\ref{lem:nccheight}, and put $n=L/(F\delta)$.
Exactly the local proof of that lemma gives
\[
 n\le9\cdot19\cdot67^4\,a h^2<2^{94} h^2 .
\]
Indeed the forgotten translates are one on every
supplementary position, and the pole test there
uses only the maximum of the valuations of $a,F$.
In particular if this maximum is exceeded at
an unramified prime different from three, the
dimension rows form a block by themselves,
so \cite[Theorem~9.10]{R7} still applies.
Now use the singleton estimate
\cite[Theorem~9.13]{R7} on the last position.
Its proof clears all the other denominators by
$a$, with no restriction on their number. Thus
\[
 F\le a\big((n\delta)^3/C+27\big)<2^{360}h^6,\qquad
 L<2^{459}h^8,\qquad 3^h<N<2^{1377}h^{24}.
\]
This gives $h<2048$ and the claimed bound.
\end{proof}

\subsection{Reconstructing dimensions from a trace form}

Use the unit sector in Section~\ref{sec:nccubic}
with $ui+vk<2200$ in place of $1440$. For $A<2^{550}$
again require $L>A$ dividing the gcd from
\eqref{eq:ncctraces} divided by $C$. Take $L$ even,
$c^2\mid L^3/C$, $(L-A)L^2\ge5Cc^2$ and
$c(A^2-3B)\le L^2$. Solve
\[
             \sum_{i=1}^5 L/f_i=L-A,\qquad
                     4\le f_i\mid L/\delta
\]
using the test for a five in Lemma~\ref{lem:chfive}
when necessary, at most one four and the dyadic
test preceding Lemma~\ref{lem:cstail}.
There are $14,25,1,0$ spectra respectively,
using $7,4,1,0$ distinct pairs $(Z,L)$.
At $13$ the list $(4,8,8,10,16)$ is impossible.
The argument of Lemma~\ref{lem:chloc} at an
unramified prime $q>3$ does not use the lower
bound on $c$. Apply it at five.

For each of the other pairs $(Z,L)$ take the
basis $w=(1,r,r^2)$ in Lemma~\ref{lem:nccheight}
and the symmetric matrix
\[
     H_{ij}=\Tr(Zw_iw_j).
\]
Let $v_X$ be the column of coordinates of $d_X$
in this basis. Orthogonality of the three
conjugates of the dimension character gives
\begin{equation}\label{eq:csgram}
   \sum_X v_X v_X^{\mathsf T}=L H^{-1},\qquad
                       v_X^{\mathsf T}H v_X\le L .
\end{equation}
Indeed for the matrix $W$ with rows $\sigma^i(w)$
the first matrix on the left, conjugated by $W$
and $W^{\mathsf T}$, is diagonal with entries
$L/\sigma^i(Z)$. The inequality follows by
positivity.

For $a\in\mathcal O_K$ put
\[
      T_j(a)=\Tr((\sigma^j Z-Z)a)/L,\qquad j=1,2.
\]
For a dimension $d_X$ require $T_j(d_X)\ge0$,
and $T_j(d_X^l)$ integral for $l=1,2,3$.
These are the based traces against $X^l$ of
a forgotten vacuum translate minus the unit,
so even nonnegativity holds on all three powers.
For the columns other than the unit, require
$d_X\mid D$ by \cite{BSP}, and $d_X\ge2$
when $d_X$ is rational. Subtract the outer
squares of the unit column and the proposed column
from $LH^{-1}$ and require the difference to be
positive semidefinite. This leaves at most $22$
choices for a nonunit column in any one case.
Build the sum in \eqref{eq:csgram} in order on
this finite set. Seven multisets remain
at $L=28$ and five at $L=56$, all at
\[
            c=7,\qquad Z=(1+2r)^2 .
\]
The calculation here and the following completion
of the rows are in \rankfile{checks/cubicsmall.py}{\texttt{cubicsmall.py}}.

\subsection{A matching at seven}

For $L=28,56$ the lists just obtained are
\[
\begin{array}{c|ll}
 28&(7,14,28,28,28)&(14,14,14,14,28)\\
 56&(4,7,8,8,56)&(4,7,8,14,14)\\
   &(4,8,8,8,28)&(7,7,8,8,8).
\end{array}
\]
Work at seven over a splitting unramified base.
The dimension factor has conductor the maximal
ideal since $v_7(D)=1$ and the different exponent
is two. Each other factor of codegree divisible by
seven also has conductor the maximal ideal by
tameness. Pair them by the argument of
Lemma~\ref{lem:chloc}. If the partner of the
dimension factor has $m$ geometric positions of
codegree $f$, integrality of the block mass gives
\[
        \frac{12}{L/7}+m\,\frac7f=0\pmod7 ,
\]
since $r\equiv2$, $Z\equiv4$ at seven.

At $L=28$ the partner has one position at $14$
or two at $28$. In the first list, the isolated
value seven needs a partner with residue six in
the second term. Thus all three $28$-positions
must be one ramified cubic factor. The character
fields are then cubic cyclic or rational, with
square discriminants. This is impossible since
the product of the eight codegrees has dyadic
valuation thirteen. In the second list, the single
$28$ must likewise meet three positions at $14$.
Their common field is the cubic field of conductor
seven since its discriminant divides $14^3$.
At two their three unramified branches of conductor
the maximal ideal are cycled by Frobenius. They
cannot be paired with each other, and the remaining
$14$ gives only one more branch of this conductor.
This excludes $28$.

At $L=56$ the required residue is two, excluding
the first two lists for this $L$. In the last list
the sevens constitute a ramified pair. Their
character field is $\Q(\sqrt{-7})$ by the
discriminant bound. Hence there must be a dual
pair of simples. Of the five dimension multisets
just one has any repetition, and in it just two
dimensions coincide. In this multiset all dimensions
are odd modulo two. Thus it cannot occur with
a four, since the four-row must match dimension
in residue by Lemma~\ref{lem:chfour} and has only
four entries in its support.

In both lists the three eight-rows must be rational.
Indeed no cubic discriminant divides $8^3$.
Every eight-row is real by counting the fixed
points of duality on rows and columns. A quadratic
pair would have discriminant eight. The difference
of its rows divided by $\sqrt8$ has integral entries
and squared length two by orthogonality. Thus it
is supported on two equal dimensions, with opposite
signs. Even in the repeated case this is impossible
since the two corresponding simples are dual and
the rows are real.

\subsection{Two character tables}

Complete the three dimension rows with three
integral mutually orthogonal eight-rows of squared
length eight and first entry one. For the first
list also take the rational four-row, imposing
the dyadic congruence. In the second list require
equal entries on the dual pair. In each case
there is just one completion up to permutations.
Indeed one need only try entries $-2,\ldots,2$
for the eight-rows and $-1,0,1$ for the four-row.
The last row, or the sum of the conjugate pair,
is determined by $\sum_\chi\chi/f_\chi=e_0$.
For a seven-pair its difference divided by
$\sqrt{-7}$ has squared length two and opposite
entries on the two dual columns.

Here are the resulting tables, giving the
coordinates of $d$ in the first three rows.
Thus the characters to use there are
$d=a+br+er^2$ and its two conjugates. We may
take $r=2\cos(4\pi/7)$ to make $d$ positive.
In both tables use the unit in column zero.
The first gives $\mathcal B_{10}$,
\begin{equation}\label{eq:csreal}
\begin{array}{c|rrrrrrrr}
a&1 & 36 & 32 & 31 & 23 & 22 & 9 & 8\\
b&0 & -8 & -8 & -8 & -6 & -6 & -2 & -2\\
e&0 & -16 & -14 & -14 & -10 & -10 & -4 & -4\\\hline
8&1 & 0 & -2 & 1 & 1 & 0 & 1 & 0\\
8&1 & 0 & 0 & -1 & -1 & 2 & 1 & 0\\
8&1 & 0 & 0 & -1 & 1 & 0 & -1 & 2\\
4&1 & 0 & 0 & 1 & -1 & 0 & -1 & 0\\
28&1 & -2 & 2 & 1 & -1 & -2 & 3 & 2
\end{array}
\end{equation}
and the second gives $\mathcal B_{27}$, using
$(u\pm\sqrt{-7}\,v)/2$ at seven,
\begin{equation}\label{eq:cspair}
\begin{array}{c|rrrrrrrr}
a&1 & 49 & 31 & 23 & 19 & 9 & 9 & 5\\
b&0 & -12 & -8 & -6 & -4 & -2 & -2 & -2\\
e&0 & -22 & -14 & -10 & -8 & -4 & -4 & -2\\\hline
8&1 & -1 & 1 & 1 & -1 & 1 & 1 & -1\\
8&1 & 1 & -1 & -1 & -1 & 1 & 1 & 1\\
8&1 & 1 & -1 & 1 & -1 & -1 & -1 & -1\\
u&2 & 0 & 2 & -2 & 0 & -1 & -1 & 0\\
v&0 & 0 & 0 & 0 & 0 & 1 & -1 & 0.
\end{array}
\end{equation}
In particular, in the latter table $X=X_7$
has $X^2=1+X+X_3$ and $XX_5=XX_6=X_1$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubicsmall}]
Recover the products by
\[
          N_{ij}^k=\sum_\chi
          \chi_i\chi_j\overline{\chi_k}/f_\chi
\]
with $\chi_i=\chi(X_i)$. The nonnegative integral
entries, the based ring axioms and the maximum entries
are checked by \rankfile{checks/cubicsmall.py}{\texttt{cubicsmall.py}} and the call to \rankfile{checks/inventory.py}{\texttt{inventory.py}} in
\rankfile{checks/cubicsigns.py}{\texttt{cubicsigns.py}}. Closing the support of each
nonunit column under products and duality gives all
eight positions. The two tables have global dimension
$56/Z$. The second ring is No.~133 of
Table~\ref{tab:realized}, constructed in
Section~\ref{sec:b27}.
\end{proof}
\section{Descent and an exclusion at conductor seven}
\label{sec:cubicsigns}

\begin{theorem}\label{thm:cubicsigns}
The based ring $\mathcal B_{10}$ has no complex
categorification. Any complex categorification of
$\mathcal B_{27}$ has a positive conjugate. In the
positive realization the second indicator is one
on every self-dual simple.
\end{theorem}

We first test a single signed multiplication matrix.
For the exclusion we will then need a four-row,
three eight-rows and the two-dimensional space of
nonconstant modes on the three dimension labels.

\subsection{One signed matrix}

\begin{lemma}\label{lem:csdescent}
For either of the two based rings, a complex
categorification has a positive conjugate.
\end{lemma}
\begin{proof}
Suppose not. The signed dimension character $e$
generates $K=\Q(\zeta_7)^+$ by Proposition~\ref{li:fields}.
The signed order must have an irrational complementary
codegree by the dot product argument of
Section~\ref{sec:nccubic}. All codegrees belong to
$K$. Thus we have two orbits of three linear characters
with values in $K$, leaving exactly two linear
characters. Indeed there is no room for a matrix
block, and the stabilizer of a member of the second
triple fixes the character since it fixes its codegree.
If its three codegrees coincide with the intrinsic
ones, use here the complement of the specified
dimension orbit, which is itself Galois stable.

Write $A$ for multiplication by $X_7$ and $T$ for
multiplication by one of its lifts in the signed
order, with the indexing of
\eqref{eq:csreal}--\eqref{eq:cspair}. The lift is
self-dual since its spherical dimension is nonzero.
Thus $T$ is symmetric and
\[
       |T_{ij}|\le A_{ij},\qquad T_{ij}\equiv A_{ij}
       \pmod2,\qquad T_{07}=1 .
\]
Indeed the two lift multiplicities add in the
ordinary order and subtract in the signed order.
For $x\in\mathcal O_K$ put $p_x(t)=N_K(t-x)$,
also for rational $x$. We have
\[
 \det(tI-T)=p_\lambda(t)p_\rho(t)(t^2-at+b),\qquad
 \lambda=e(X_7)\ne0,\quad \rho\in\mathcal O_K,\quad a,b\in\Z .
\]
Moreover
\begin{equation}\label{eq:csspec}
 \Tr(\lambda^2+\rho^2)+a^2-2b\le\tr(A^2),\qquad
                 2b\le a^2,\qquad 4b\le a^2 .
\end{equation}
In both cases $a,b$ are even. Indeed at
$\mathcal B_{10}$ all roots in residue at two
are zero, and at $\mathcal B_{27}$ six are one
and two are zero. In the latter case the two zeros
cannot occur on a cubic orbit because two is inert.
Thus $\lambda,\rho$ are both zero modulo two in
the first case and both one in the second. In
the second case also $a^2=4b$ and $4\mid a$.
The signed duality permutation has one pair,
so the two remaining characters are exchanged by
complex conjugation and agree at the self-dual lift.

Here are the ranges for the short calculation of
\rankfile{checks/cubicsigns.py}{\texttt{cubicsigns.py}}. The two values of $\tr(A^2)$
are $76,38$. Enumerate $\lambda,\rho$ up to conjugacy
in the integral basis of $K$, using \eqref{eq:csspec}.
For the last two roots their sum has square at most
twice their sum of squares. Changing lifts by signs $\epsilon_i$ with
$\epsilon_0=1$ multiplies $T_{ij}$ by
$\epsilon_7\epsilon_i\epsilon_j$. As $A_{77}=1$,
take $T_{77}=1$ first. By changing the signs
of the other lifts take
positive entries on the following tree edges, indicated
by their endpoints,
\[
\begin{array}{c|l}
 \mathcal B_{10}&07,\ 27,\ 47,\ 25,\ 26,\ 34\\
 \mathcal B_{27}&07,\ 37,\ 13,\ 23,\ 34,\ 15,\ 16 .
\end{array}
\]
In the first row also take the first nonzero among
$T_{12},\ldots,T_{15}$ positive if there is one.
In the second row use dual lifts at $5,6$, so the
last two signs can be taken positive together.

The characteristic polynomial comparison gives
\[
\begin{array}{c|rrr}
 &\text{polynomials}&\text{matrices}&\text{matches}\\\hline
 \mathcal B_{10}&2874&425088&4\\
 \mathcal B_{27}&58&192&0 .
\end{array}
\]
On all four matches $\lambda$ is irrational.
In three cases position $1$ is isolated, impossible
since $e(X_1)\ne0$ would force $\lambda=T_{11}$.
In the last case $T=A$ and $p_\lambda$ is the
polynomial of $d_{X_7}$, which occurs with multiplicity
one. A conjugate of $e$ is therefore the dimension
row $d$ by the eigenvector equation and normalization
at the unit. This gives a positive conjugate, a
contradiction.
\end{proof}

\subsection{The signs on the self-dual simples}

Work in a positive conjugate. A self-dual simple occurring
with odd multiplicity in $XX^*$ has second indicator one
by \cite[Lemma~3.6]{R7}. In $\mathcal B_{10}$ the indices
occurring with odd multiplicity in $X_4^2$ and $X_6^2$ are
respectively $0,4,5,6,7$ and $0,2,3,6,7$.
In $\mathcal B_{27}$ we have
$X_5X_6=1+X_1+X_2$ and $X_7^2=1+X_3+X_7$.
Thus only $X_1$ in the first table and $X_4$ in the
second could have negative indicator.

Put $\nu=\sum_X\nu_2(X)X$ and $Y=Z d(\nu)$.
Since $d(\nu)/D=Y/56$, the bound for $V$ on
a nonconstant cubic mode in Theorem~\ref{li:fourier} with Lemma~\ref{li:shell} gives
\begin{equation}\label{eq:csdisk}
  P(Y)=\big(3\Tr(Y^2)-(\Tr Y)^2\big)/2\le 56^2/7=448 .
\end{equation}
A negative sign at the remaining position in either
table gives
\[
 d(\nu)=90-24r-40r^2,\qquad Y=-6-16r,\qquad
 P(Y)=16^2P(r)=1792 ,
\]
a contradiction. Hence all self-duals have positive
indicator. Write $t=\Tr(Y)/56$ and $b_i=\chi_i(\nu)$,
using the static positions in the orders $(4,8,8,8,28)$
and $(7,7,8,8,8)$ respectively. This gives
\begin{equation}\label{eq:cssigns}
\begin{array}{c|ccc}
 &Y&t&(b_i)\\\hline
 \mathcal B_{10}&2&3/28&(0,2,2,2,4)\\
 \mathcal B_{27}&8r^2&5/7&(1,1,0,0,0).
\end{array}
\end{equation}

\subsection{The four-row at the endpoint}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubicsigns}]
Suppose $\mathcal B_{10}$ is realized. Write $A$
for the four-label, $B_1,B_2,B_3$ for the eight-labels
and $x=\sum_i e_{P_i}$. On their span compress
\[
                 J=I+V-2S,\qquad 0\le J\le3I
\]
by \cite[Lemma~3.11]{R7}, as all these vectors are
upper triangular invariant. Indeed $1+V-2S$ ranges
from zero to three on the five vertices there. We use the unnormalized
$x$. By \eqref{eq:cssigns},
\[
   (x,Jx)=3(1+t-2s)=9/7,\qquad
   (e_A,Jx)=-3/2,\qquad (e_{B_i},Jx)=0 .
\]
Write $l=4S_{AA}$ and $u_i=4S_{A B_i}$.
The four-row in \eqref{eq:csreal} reduces to
the dimension row modulo two, so $l$ is even
and $u_i$ are odd, by evaluation on the forgotten
objects with dimensions $D/4,D/8$. The first
twist moment on $4Se_A$ gives
\[
           3+l^2+\sum_i u_i^2\le 8+2l ,
\]
so $l\ge0$.

The Schur complement at $x$ gives
$1+V_{AA}-l/2\ge7/4$. Consequently $l=0$ and
$V_{AA}\ge3/4$. By insertion $4V_{AA}$ is integral.
If $V_{AA}=3/4$, the Schur complement has zero
diagonal at $A$, forcing $V_{A B_i}=2S_{A B_i}$
for all $i$. This contradicts contraction since
$9/16+3/4>1$. Thus $V_{AA}=1$, giving
$V_{A B_i}=0$.

The same Schur complement now has diagonal $1/4$
at $A$ and cross entries $-u_i/2$. Therefore the
compression of $J$ to the three eight-labels
dominates $u u^{\mathsf T}$. Since
$\|u\|^2\ge3$, the upper bound on $J$ forces
$\|u\|^2=3$ and the vector with those three
coordinates to be a $3$-eigenvector of $J$.
Its image has $A$-coordinate $-3/2$, a
contradiction.
\end{proof}
\section{A modular criterion of rank forty-two}
\label{sec:cubiccenter}

We determine the center required for the remaining
simple candidate of Section~\ref{sec:cubicsmall}.
Write $\zeta=\exp(2\pi i/7)$, $r=\zeta^2+\zeta^{-2}$,
$\sigma(\zeta)=\zeta^3$, $Z=(1+2r)^2$ and $D=56/Z$.
Coordinates in $K$ use $1,r,r^2$. For any label $J$
in a positive modular category of dimension $D^2$ use
$q_J=56S_{1J}=Z\dim J$. Put
\[
    z=(-8,4,4),\qquad v=(16,-12,-12),\qquad
    w=(19,-4,-8).
\]

\begin{theorem}\label{thm:cubiccenter}
The based ring $\mathcal B_{27}$ is categorifiable
over $\C$ if and only if there is a pseudo-unitary
modular category of dimension $D^2$ with the following
labels, dimensions and twists, in which
\begin{equation}\label{eq:cclag}
              P_0+P_1+P_2+A_++A_-+B_1+B_2+B_3
\end{equation}
admits a connected \'etale algebra. Use $P_0=\one$.
In the last three rows take $i=0,1,2$ and
$j=\pm2^i\bmod7$. The counts include all indices.
\[
\begin{array}{c|c|c|r}
 J & q_J & \theta_J & \#\\\hline
 P_i &\sigma^i Z &1&3\\
 A_\pm&8&1&2\\
 B_k,\ W_l&7&1&3+4\\
 X_\pm&1&1&2\\
 D_i\ (0\le i<3)&\sigma^i w&-1&3\\
 D_3&7&-1&1\\
 C_{j,\pm}&|\sigma^i z|&\zeta^j&12\\
 C_{j,0}&|8+\sigma^i z|&\zeta^j&6\\
 E_j&|\sigma^i v|&-\zeta^j&6
\end{array}
\]
In the forward direction the full modular data
of the center of a positive realization are forced
up to labeling, as specified in
Section~\ref{sec:cubicdata}.
\end{theorem}

For the converse, the sum of the $q$'s in
\eqref{eq:cclag} is $19+16+21=56$.
Thus the algebra is Lagrangian. Its fusion category
of modules has dimension $D$, with the given center
and unit induction \eqref{eq:cclag} by
\cite[Lemma~3.11, Corollary~4.1(i) and Proposition~4.4]{DMNO}.
It is pseudo-unitary by the dimension equality
for the center. Its Grothendieck ring is commutative
of rank eight, with the codegrees of
\eqref{eq:cspair}, by the multiplicities and
dimensions of the induction constituents. It is
simple by Theorem~\ref{thm:nonsimple}, since no
nonsimple entry has this dimension. Now apply
Theorem~\ref{thm:cubicsmall}.

For the forward direction fix a positive realization
by Theorem~\ref{thm:cubicsigns} and work in its
center. Use the induction labels $P_i,A_\pm,B_k$
for the dimension characters $\sigma^i d$, the
seven-pair and the three eight-rows, respectively.
We use $X_\pm$ only for central labels,
distinguishing them from the simple basis
$X_0,\ldots,X_7$ of \eqref{eq:cspair}.
Use $p,a,b$ for the sums of the coordinate vectors
of the $P,A,B$ labels, respectively, and
$\mathcal I=p+a+b$. Thus $S\mathcal I=T\mathcal I
=\mathcal I$. By the Cauchy theorem only two
and seven divide the exponent.

\subsection{A saturated coefficient}

Write $q=q_J$ at any central label $J$. We have
\[
    q\in\mathcal O_K,\quad q\mid56,\quad
              56 S_{P_i,J}=\sigma^i q .
\]
Indeed $Z$ is a unit, $\dim J=d(FJ)$, and
$1/S_{1J}^2$ is a formal codegree of the center.
For the last equality use induction. Put
\[
 \Delta(q)=\Tr(q^2)-(\Tr q)^2/3,\quad
 Y=Z d(\nu)=8r^2,\quad V=ST^2S.
\]
Write $S_l,T_l$ for the local actions, $M_l$
for $S_l$ compressed to $T_l=1$.

\begin{lemma}\label{lem:ccsat}
Let $U$ be the perpendicular complement of $p$
in the three-dimensional space on the $P_i$.
On $U$ we have
\[
 M_2=-I/2,\qquad M_7 U=U,\qquad M_7^*M_7=I/7,
 \qquad T_2^2 S_2|_U=S_2|_U,\quad T_7^7 S_7|_U=S_7|_U .
\]
In particular $q_J$ is rational if the order of
$\theta_J$ does not divide fourteen. Moreover
\begin{equation}\label{eq:ccvariance}
  \sum_{T_2(J)=1}\Delta(q_J)=1568,\qquad
  \sum_{T_7(J)=1}\Delta(q_J)=896 .
\end{equation}
\end{lemma}
\begin{proof}
Take a unit Fourier vector $u$ of nonconstant
diagonal character $\eta$ on these three labels.
With hats as in \cite[\S7]{R7} the two coefficients
from $u$ to $\bar u$ of $S,\overline{\eta(2)}V$
are $\widehat Z/56,\widehat{\varphi Y}/56$.
Here $\varphi=\sigma^2$ on $K$ and
\[
                 \varphi Y=(24,-8,-8)=26-2Z .
\]
Thus the coefficients are $s_0,-2s_0$ with
$|s_0|=1/(2\sqrt7)$.

Write $J_2$ for the local compression of
$S_2 T_2^2 S_2$. By Bruhat these coefficients
come from $M_7 M_2,M_7 J_2$ on $u$.
The projection bound for $M_7$ is $1/\sqrt7$,
so the second coefficient attains its norm bound.
Consequently $\|J_2u\|=1$ and $M_7^*\bar u$
is a scalar multiple of $J_2u$. Taking the
ratio of coefficients gives
$\langle J_2 u,M_2u\rangle=-1/2$.
On the dyadic upper triangular invariants the
joint spectrum of $M_2,J_2$ is contained in
\[
             \{(1,1),\ (-1/2,1),\ (0,-1),\ (0,0)\}
\]
by the local calculation of \eqref{li:trivial}.
Only $(-1/2,1)$ is possible. This proves the
first three assertions, using both Fourier
vectors. The dyadic component at this pair factors
through reduction modulo two.

At seven, equality in the projection bound gives
the assertion about $T_7^7$. Indeed in the average
of the lower unipotent coefficients the unit
parameters sum to zero by the nontrivial diagonal
character, as in Lemma~\ref{li:projection}. All the
parameters divisible by seven must therefore
give coefficient one. Conjugate by $S_7$.
The full image $SU$ is thus supported on twists
of order dividing fourteen. Finally $\Delta(q)/56^2$
is the squared projection of $S e_J$ onto $U$.
Sum on each indicated part, using the two squared
local compression norms $1/4,1/7$ on the two
orthogonal modes.
\end{proof}

\subsection{Two columns on the seven-part}

Write $\delta=\sum_{i=1}^6(\frac i7)\zeta^i$,
so $\delta^2=-7$, and put
\[
       14S_{A_\pm,J}=h_J\pm\delta g_J,\qquad
       8S_{B_k,J}=b_{kJ},\qquad H_J=\sum_k b_{kJ}.
\]
We also use $h,g,H$ for the vectors of these
coordinates. The coordinates are integers with $h_J\equiv g_J
\bmod2$ by \eqref{eq:cspair} and induction.
On dual labels $g$ changes sign and $h$ stays
fixed. The $A$ columns are supported on twists
of seven-power order and the $B$ columns on twists
of two-power order by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.
The cross entries vanish by the coprime
denominators. Hence $h=2,4,0$ and $H=3,0,5$ on
$P,A,B$ respectively, using $S\mathcal I=\mathcal I$.
On every label we have
\begin{equation}\label{eq:ccunit}
             \Tr q+8h+7H=56\mathbf1_{J\in\mathcal I}.
\end{equation}

\begin{lemma}\label{lem:cclevel}
The exponent is fourteen. At twist one and at
each primitive seventh root the squared masses
of $h,g$ are
\[
  \begin{array}{c|rr}
        & h&g\\\hline
     1 &62&2\\
     \zeta^j\ (j\ne0)&6&2 .
  \end{array}
\]
\end{lemma}
\begin{proof}
Their full squared masses are $98,14$ by
orthogonality. On the difference of the
$A$-vectors the diagonal character is quadratic
of conductor seven. Thus at twist one the squared
mass of $g$ is at most two by projection. In
particular $g=0$ on $A_\pm$ since it is even there.
A twist of order at least $49$ on either column
would give a square orbit of length at least
$21$. The absolute values of $h,g$ are constant
on the orbit by Galois symmetry. Thus $g=0$
there and $h$ would use at least $84$ squares.
This is impossible since $44$ are used on
induction. This excludes all twists with order
divisible by $49$ by Lemma~\ref{lem:ccsat} and
\eqref{eq:ccunit}.

Also $Vb=b$. Indeed $V$ has zero entries from
$b$ to the $P_i$ by \eqref{eq:cssigns}, and
to the seven-pair by coprimality on that pair.
Use $V\mathcal I=\mathcal I$ and unitarity.
Hence $T^2Sb=Sb$ since $b$ is self-dual.
Now $4\mid\operatorname{ord}(\theta_J)$ would give
$H=0$ and again a zero $q$ by the same argument.
Both primes occur by the Cauchy theorem.

The first moments of the two squared columns
are $56,0$, respectively, by $STS=T^{-1}ST^{-1}$
at the two sum and difference vectors.
Rationality forces equal squared masses at
all six primitive roots, giving the table.
\end{proof}

\begin{lemma}\label{lem:ccseven}
At each primitive seventh root there are three
labels. On the first two $g=\pm1$, and $h$ is
a common sign. On the third $g=0$ and $h$ is
twice a sign. Writing $t=h q$ on the pair,
we have
\[
  t\in\{z,\sigma z,\sigma^2 z\},\qquad
                     (h/2)q=-8-t\quad\text{on the third}.
\]
Off the three $P_i$, every label of twist one
has rational $q$.
\end{lemma}
\begin{proof}
The table and parity in Lemma~\ref{lem:cclevel}
give the stated three labels in the union of
the supports. For $7\nmid n$, the coefficient
of $ST^nS$ from $a$ to $P_0$ is $2/7$ by
Proposition~\ref{li:rotation}. At $n=0$ it is zero.
Fourier inversion gives $\sum h q=-16$ at
each primitive root, proving the relation.
By \eqref{eq:ccunit}, $\Tr t=-8$. At any one
of these roots the three contributions to
\eqref{eq:ccvariance} are all $\Delta(t)$.
In the positive center the Galois permutations
send a dimension coordinate $q$ to a signed
conjugate and act by squares on twists. In
particular the value of $\Delta(t)$ at a root
occurs at three roots.

In fact each of the two square orbits already
requires $\Delta(t)\ge224/3$. To check this,
enumerate $\Tr(t^2)\le96$ with $\Tr t=-8$
and $t,8+t\mid56$. There are just the three
displayed solutions, each giving equality.
This enumeration and the two below use the
integral basis and the positive form
$\Tr(x^2)$ in \rankfile{checks/cubiccenter.py}{\texttt{cubiccenter.py}}.
Now $6\cdot224=1344$, and the $P$-labels use
the remaining $224$ of the first sum in
\eqref{eq:ccvariance}. Thus each orbit attains
its minimum, and every other odd-order position
has rational $q$. No further position at a
primitive seventh root is possible by
\eqref{eq:ccunit}.
\end{proof}

\subsection{The two real twists}

For the two-primary columns one has
\begin{equation}\label{eq:ccbunit}
 b_{kJ}\ne0\ \text{for some }k
 \quad\Longrightarrow\quad
       v_2(b_{kJ})=v_2(q_J)\ \text{for every }k .
\end{equation}
Indeed $Se_{B_k}=S_2e_{B_k}$ is supported on
the principal block at two in the center,
by \cite[\S3.2]{R7}. On that block
$S_{B_k,J}/S_{1J}$ is a unit, being congruent
to $D/8$. The same block contains all $P_i$
since $b_{kP_i}=1$.

For $J$ off induction put $G_i=8(S_2)_{J,P_i}$.
They are rational integers by Lemma~\ref{lem:localcolumns}
since the dyadic diagonal fixes each $P_i$ and
$v_2(D)=3$. We have $\sum_iG_i=-H$ since $S_2$
fixes $\mathcal I$ and $a$. For $\theta=1$ the
three $G_i$ coincide by Lemma~\ref{lem:ccsat},
so $3\mid H$. In particular $3\mid h$ by
\eqref{eq:ccunit} and the rationality of $q$.

At twist one $g$ has two entries $\pm1$ outside
induction. They use at least eighteen $h$-squares,
hence all the remainder. Write $X_\pm$ for these
two labels and choose $g=\pm1$. There $h=\pm3$.
From $q\mid56$ and $3q+8h+7H=0$ we get
$h=-3$, and either $q=8,H=0$ or $q=1,H=3$.
In the first case all the $b_{kJ}$ vanish there
by \eqref{eq:ccbunit} and the squared length.
Thus only the $P_i$ would contribute to the
Verlinde coefficient at $A_+,A_-,B_k$, giving
\[
               \Tr(D)/(7^2\cdot8)=83/7 ,
\]
impossible. This proves the assertion about
$X_\pm$ in the theorem.

For $\theta=-1$ we will also need $3\mid H$.
For $u\in U$ the projection of $Su$ onto $T_7=1$
is $S_2 M_7 u$. Its projection onto $T=1$ is
$-M_7u/2$ by Lemma~\ref{lem:ccsat}. In particular
$M_7$ on $U$ is minus twice the compression of
$S$ to $U$. Apply this to $e_{P_0}-p/3$ at $J$
with $\theta=-1$ to get
\[
  4(q-\Tr(q)/3)=-\sum_i G_i(\sigma^i Z-19/3).
\]
Thus $4q+\sum_i G_i\sigma^i Z=47\sum_iG_i/3$
by \eqref{eq:ccunit}, as needed. Here $H$ cannot
be zero. Otherwise $q$ would be irrational by
\eqref{eq:ccunit}, and some $G_i$ nonzero by
the last formula. This puts $J$ on the principal
block at two, so that $H$ is a sum of three
integers of the same dyadic valuation by the proof
of \eqref{eq:ccbunit}.

The squared mass of $H$ at $-1$ is $36$, since
$H=8Sb$ and $(b,Sb)=15/8$. Thus the nonconstant
$q$'s at $-1$, of total variance $896-224=672$,
must consist of one triple with $|H|=3$, leaving
one rational position with $q=7$. Indeed the
nonconstant positions occur in triples, each
using at least $27$ squares. Here $|\Tr q|=21$ by \eqref{eq:ccunit}, so
the common variance $\Delta(q)=224$ gives
$\Tr(q^2)=371$. Up to sign we may enumerate at
trace $21$. The only divisors of $56$ with this
trace and squared length are the three conjugates
of $w$, all positive. As $q>0$, this proves
the list at $-1$, with $H=-3$ throughout.

At twist one the $H$-squares left after the
induction positions and $X_\pm$ are
\[
             3\cdot64-36-3\cdot9-3\cdot25-2\cdot9=36.
\]
Use \eqref{eq:ccunit} with $h=0$ to get either
four $W$-labels with $q=7$ or one with $q=14$.

\subsection{An indicator in the center}

\begin{lemma}\label{lem:ccfourW}
There are four $W$-labels.
\end{lemma}
\begin{proof}
Suppose the single label $W$ has $q_W=14$.
It is isolated at seven in the center since
$1/S_{1W}^2=16$. Its coordinate line is preserved
by the seven-part of the modular action, by
Corollary~\ref{cor:localgraph}, and fixed since $T_7$
fixes it. Thus $Se_W$ vanishes at the primitive
seventh roots. Also $S_{W,A_\pm}=0$. Orthogonality
to $7Sa$ now gives
\[
             \sum_\pm S_{W,X_\pm}=1/2
\]
since the three $P_i$ entries are $1/4$.

In the center itself the second indicator is
\[
     \nu_2(W)=\sum_J |V_{1J}|^2 S_{W,J}/S_{1J}.
\]
This is the modular indicator formula of \cite{NS}
by Verlinde. The vector $V e_{P_0}$ is supported
on twists of odd order. Indeed the dyadic factor
is trivial at exponent fourteen. At the $P_i$
its entries are $\sigma^i Y/56$.
At $X_\pm$ they are $1/7$ and at the $B_k$ and
$W$ they vanish. Indeed at any of these twist-one
targets Bruhat at seven gives the entry of a
local $S_7$-column of a $P_i$. At each target
the three entries agree by Lemma~\ref{lem:ccsat},
and
\[
                      S_7p=p+a-h/7
\]
by invariance of $p+a$ and $Sa=S_7a$.
Thus the entry is $-h_J/21$ at these targets.
Consequently
\[
             \nu_2(W)=\frac{\Tr(Y^2/Z)}{224}
                         +\frac{28}{49}
                      =\frac{320}{224}+\frac{28}{49}=2,
\]
which is impossible for a simple object.
\end{proof}

\subsection{Recovering the nonreal twists}

For $j\bmod7$ write
\[
       C_j^*=\sum_{\theta=\zeta^j}q^2,\qquad
       E_j^*=\sum_{\theta=-\zeta^j}q^2 ,
\]
where the stars denote sums, not duals.
At a primitive fourteenth root we have $h=g=0$
and all $b_{kJ}=0$. Thus $\Tr q=0$, and inversion
on the character table gives
$\Tr(q d_X)\equiv0\bmod56$ for every simple $X$.
The total variance on these positions is
\[
       2\cdot56^2-1568-672=4032.
\]

For odd $n$ prime to seven and $k=n\bmod7$,
the two vacuum coefficients of $ST^nS,ST^{2n}S$
give
\begin{equation}\label{eq:ccweights}
 \sum_j(C_j^*-E_j^*)\zeta^{jk}=56\,\sigma_{1/k}(Z),
 \qquad
 \sum_j(C_j^*+E_j^*)\zeta^{2jk}=56\,\sigma_{1/k}(Y),
\end{equation}
where the subscript denotes the power on $\zeta$.
Use Bruhat for the first. For the second apply
$\sigma_n$ to the coefficient with both endpoints
$P_{\sigma_{1/n}}$ for $V$. The Galois translates
of the two $S$-entries restore the vacuum entries,
whereas $\sigma_n$ on the coefficient
$\sigma_{1/n}^2(Y)/56$ leaves $\sigma_{1/n}(Y)/56$.

The values $C_0^*=668,E_0^*=420$ fix the missing
constant terms in inversion. This gives
\[
     C_1^*=(176,16,-32),\qquad E_1^*=(400,48,-96).
\]
The same values occur at $-1$ in the index, and
at $\pm2^i$ take their $\sigma^i$-translates.
In particular at each primitive fourteenth root
the sum of the $\Tr(q^2)$ is $672$, so we may
use this bound for a single $q$. With $\Tr q=0$,
$q\mid56$ and the preceding congruences, the
possibilities up to sign and conjugacy are
\[
          (12,-4,-8),\ v,\qquad
                  \Tr(q^2)=224,\ 672
\]
respectively. No sum of three squares of
conjugates of the former gives $E_1^*$, whereas
$v^2=E_1^*$. At $\zeta$ the equality
$2t^2+(8+t)^2=C_1^*$ gives $t=z$ among the three
possibilities in Lemma~\ref{lem:ccseven}. This
proves the displayed dimension and twist table.%

\section{Uniqueness of the cubic modular data}\label{sec:cubicdata}

For the forward implication of Theorem~\ref{thm:cubiccenter},
we determine the eight induction columns. Linear algebra
and one congruence at two then determine the full matrix.

\subsection{The forgetful map}

Use the notation of the preceding section. The
columns of $56S$ for $P_i,A_\pm,B_k$ are respectively
\begin{equation}\label{eq:cccols}
       \sigma^i q,\qquad 4(h\pm\delta g),\qquad 7 b_k .
\end{equation}
Here $q$ is given in Theorem~\ref{thm:cubiccenter},
and $g$ is zero except at $X_\pm,C_{j,\pm}$ where
it is $\pm1$. The other entries are as follows,
with omitted entries zero. In the $C$-rows put
$t=\sigma^i z$ for $j=\pm2^i$.
\[
\begin{array}{c|rc}
 J & h_J & b_{kJ}\\\hline
 P_i&2&1\\
 A_\pm&4&0\\
 B_l&0&8\delta_{kl}-1\\
 X_\pm&-3&1\\
 W_l,\ D_i\ (0\le i\le3)&0&-1\\
 C_{j,\pm}&\operatorname{sgn}(t)&0\\
 C_{j,0}&-2\operatorname{sgn}(8+t)&0
\end{array}
\]
In particular the multiplicity of $X_s$ in $FJ$
is
\begin{equation}\label{eq:ccF}
  \frac{\Tr(q_J d_s)+4h_Ju_s+28g_J v_s+
                    7\sum_k b_{kJ}\chi_{B_k}(X_s)}{56}
\end{equation}
by \eqref{eq:cspair} and character orthogonality.
Here $u_s,v_s$ are the last two rows in that table.
One consequence is the simple image $FD_2=X_4$.

Only the $b$-entries remain to be proved.
The three labels $D_0,D_1,D_2$ are cycled by
Galois symmetry without sign since $w$ is totally
positive. Thus $b_k$ is constant there. It is
odd by \eqref{eq:ccbunit}, with absolute value
at most three since $3\cdot5^2>64$. Among the
three-tuples with these restrictions and sum $-3$,
only $(-1,-1,-1)$ makes \eqref{eq:ccF} integral
at $D_0$, as checked in \rankfile{checks/cubiccenter.py}{\texttt{cubiccenter.py}}.
Now $b_k,H$ are supported at the two real twists.
Orthogonality and the first twist moment give
\[
     \sum_{\theta_J=-1} b_{kJ}H_J
                = (64-8H_{B_k})/2=12 .
\]
Thus $b_{kD_3}=-1$ also. Similarly
\[
     4=\sum_{\theta_J=-1}b_{kJ}^2
                            =(64-8b_{kB_k})/2 ,
\]
so $b_{kB_k}=7$. There are eleven squares left
for the other eleven labels of twist one outside
the $A$-pair. All are nonzero by \eqref{eq:ccbunit}.
Their signs are forced by the sums $H$.

\subsection{The known subspace}

Use $i$ for any one of the eight induction labels
and denote by $i^{(m)}$ its translate at
$\zeta\mapsto\zeta^m$ for $7\nmid m$. This adds
$\log_3(m)$ modulo three on the $P$-labels,
exchanges the $A$-labels for nonsquares, and
fixes the $B$-labels. We know the action of $S$
on the following vectors,
\[
       e_i,\quad Se_i,\quad T^n S e_i
                   \quad (1\le n<14,\ n\ne7).
\]
Indeed $S^2e_i=e_{i^*}$. For odd $n$ use
$m=n^{-1}\bmod14$ in Bruhat to get
\[
             ST^n S e_i=T^{-m} S e_{i^{(m)}}.
\]
For even $n$ take the even $m$ inverse to $n$
modulo seven. The same formula holds for $A_\pm$.
For $B_k$ the result is $e_{B_k}$. For $P_i$ use
$T^{-m}S_7e_{P_i^{(m)}}$, since the dyadic
factor is trivial in $ST^nS$. At $T_2(J)=-1$
the $S_7$-column vanishes. At $T_2(J)=1$ it is
given by
\[
  56(S_7)_{J,P_i}
    =\frac{8(7(p+a)_J-h_J)}{3}
                    -2\left(\sigma^i q_J-\frac{\Tr q_J}{3}\right).
\]
Indeed $S_7p=p+a-h/7$. On the differences use
$S=S_2S_7$ and compress at $T_2=1$ using
Lemma~\ref{lem:ccsat}.

The known subspace has dimension $38$. Its
orthogonal complement $N$ is the sum of the
three-dimensional space of differences on the
$W$-labels and the line on the unit vector
\[
       d_0=(e_{D_0}+e_{D_1}+e_{D_2}-3e_{D_3})/\sqrt{12}.
\]
Indeed these four directions are perpendicular
to all the vectors above and their prescribed
images, using $\Tr w=21$. For the lower bound
on the rank, multiply the inputs by $56$ and
reduce modulo a prime over $1009$. Elimination
gives $38$ pivots, as verified in
\rankfile{checks/cubicdata.py}{\texttt{cubicdata.py}}. Thus $N$ is stable under
both $S$ and $T$.

\subsection{A local choice}

On $N$ the action factors through
$\mathrm{SL}_2(\F_2)\simeq S_3$ since $T^2=1$
there. The $-1$ eigenspace of $T$ has dimension
one. Thus we have either three trivial characters
and the sign, or two trivial characters and the
standard representation. The first choice gives
$S=1$ on the differences and $S d_0=-d_0$.
Adjoining these four equations determines a
unique matrix. In it
\[
                         56S_{D_3,D_3}=-35 .
\]
For the second choice $(d_0,S d_0)=1/2$, since
$S,T$ act by distinct transpositions on the
standard representation. The same matrix entry
would increase by $56\cdot(3/2)\cdot(9/12)=63$
to $28$. This gives $S_{D_3,D_3}/S_{1,D_3}=4$,
impossible on the principal block at two. Indeed
$D_3$ lies there by the nonzero $B$-entry, and
$\dim D_3=D/8$ is a unit at two.

This proves uniqueness and completes the proof
of Theorem~\ref{thm:cubiccenter}. \hfill$\square$

\begin{proposition}\label{prop:ccdata}
The resulting symmetric unitary $S$ and diagonal
$T$ satisfy $STS=T^{-1}ST^{-1}$ and $S^2$ acts
by a permutation preserving $T$, with $26$ fixed
labels. The Verlinde coefficients are nonnegative
integers with maximum $186$.
\end{proposition}
\begin{proof}
The calculation in \rankfile{checks/cubicdata.py}{\texttt{cubicdata.py}} uses
the six powers $1,\zeta,\ldots,\zeta^5$ for each
entry of $56S$. It checks all the prescribed images
in characteristic zero, the displayed tests on the
matrices, and the $13244$ symmetric triples of
Verlinde coefficients before dualizing the output.
See Section~\ref{sec:checks}.
\end{proof}

To obtain the category and the required algebra
we use the realization of $\mathcal B_{27}$ in
Theorem~\ref{thm:b27}
and take its center.%

\section{Bounds with two cubic orbits}
\label{sec:cubictails}

Suppose that the rank-eight ring of a positive category
is simple and commutative, with $[K:\Q]=3$ and $N_K(D)$
even. We consider the case of a second irrational orbit
of formal codegrees.
Indeed any irrational complementary codegree generates
$K$ and uses three of the five remaining positions.
So the eight codegrees, with notation for their
induction labels, are
\[
  \begin{array}{c|cccc}
      &P_i&C_i&A&B\\\hline
    &D_i&H_i&f&g
  \end{array}
        \qquad (i=0,1,2),\qquad f\le g .
\]
The first six characters are real with field $K$,
by uniqueness at each codegree. Here simplicity
excludes repetitions of $D$ since equality in
Perron domination would give a grading. Take $D,H$
to be the largest members of the respective orbits.
Thus $D>H$. The other two characters are rational
or quadratic, and $f,g$ are integers.

\begin{theorem}\label{thm:cubictails}
We have $c=\operatorname{cond}K\in\{7,9,13,19\}$,
$H<2^{19}$ and $f<2^{16}$. If $L$ is the least
positive integer multiple of $D$, then $L<2^{512}$.
\end{theorem}

\subsection{The two small columns}
Write $p=1/D$, $h=1/H$, $s=\Tr p$, $w=\Tr h$ and
$P(x)=(3\Tr(x^2)-(\Tr x)^2)/2$. We have
\begin{equation}\label{eq:ctsum}
 s+w=1-1/f-1/g,\qquad c(P(p)+P(h))\le1,\qquad
 s\ge1/16 .
\end{equation}
Use the simultaneous Fourier projection as in
\eqref{eq:chmas}. For the last inequality we explain
why the argument of \cite[Lemma~2.8]{R7} still works
with irrational complementary codegrees in the positive
case. The Perron induction label is the vacuum, so its
forgetful image is the unit. Thus the averages on the
five complementary positions are
\[
       w/3,\quad w/3,\quad w/3,\quad 1/f,\quad 1/g .
\]
Indeed one averages $1/f_j$ over the three field
automorphisms. Their sum is $1-s$. The first twist
moment on the sum of the three Perron labels gives
\[
 (1-s)^2+3\big(w^2/3+1/f^2+1/g^2\big)\le3(1-s)/2 .
\]
Cauchy on the five averages gives $1-s\le15/16$.
Again the uniform gap gives $4P(x)\ge(\Tr x)^2$
for $x=p,h$ except at conductor seven for
the shape with elementary symmetric functions
$(7,14,7)$. Three is excluded by
Theorem~\ref{li:three}, and two by orthogonality.
Consequently $c\le32$ since $s+w\ge1/2$.

\begin{lemma}\label{lem:ctsmall}
There is no five. There is at most one four.
If $f=4$ then $v_2(g)\ne2$.
\end{lemma}
\begin{proof}
Consider a rational $4$- or $5$-row with label $A$,
interchanging the rational positions if necessary.
Write its scaled column $fSe_A$ on induction as
$(1,1,1,k,k,k,l,m)$, using Galois symmetry.
At four the row is necessarily rational, and two
such rows have distinct dyadic residues, by the
argument of Section~\ref{sec:fourblocks}.
At four the sum and first moment give
\[
        3k+l+m=1,\qquad
        3+3k^2+l^2+m^2\le 8+2l .
\]
Thus $k=0$ and $l=0,1,2$. The block of $A$ at
two must contain a $P_i$ since the sum there
is four. If there are two fours, each of their
two distinct blocks requires at least two $P_i$,
which is impossible. Since the column meets the
principal block, its entries on induction are
odd precisely where the codegree has valuation
$v_2(D)$ by the principal central congruence.
In particular $l,m$ have opposite parity, so
$v_2(g)\ne2$.

At five we obtain instead
\[
 3k+l+m=2,\qquad 3k^2+(l-2)^2+m^2\le6 .
\]
Thus $k=0$, $1\le l\le3$. The sum five on the
block of $A$ requires at least two $P_i$.
But over an unramified splitting base the factor
of $A$ has at most one partner, by the conductor
argument of Lemma~\ref{lem:chloc}, and $K$ is
unramified at five. For a quadratic pair at five
use the sum of the two columns scaled by five.
The entries are $(2,2,2,k,k,k,l,l)$ and
\[
           3k+2l=4,\qquad 3k^2+2(l-2)^2\le6 .
\]
They give $k=0,l=2$. The union of the two
blocks has sum ten, requiring three $P_i$.
Again the two factors have at most two partners.
The first moment bounds used here are the
ones of Lemma~\ref{lem:oddprime} applied to the
individual rational row or to the Galois pair.
\end{proof}

In particular $s+w\ge 7/12$. So $c\le 8(12/7)^2$
and only $7,9,13,19$ occur. Two is inert in
all four fields.

\subsection{Indicators}

Let $V=ST^2S$, $\nu=\sum_X\nu_2(X)X$ and write
\[
 y=d(\nu)/D,\quad z=\chi_H(\nu)/H,\quad
 Q=\Tr y,\quad R=\Tr z,\quad
 a=\chi_A(\nu),\quad b=\chi_B(\nu).
\]
Here $\chi_H$ has codegree $H$. By insertion
$a,b$ belong to $K$, hence are integers since
the two character fields have degree at most
two. Thus a quadratic pair gives $a=b$.
At odd $f$ we have $a=1$, and in general
$a\equiv f\bmod2$. For the latter square the
indicator sum in residue characteristic two.
The self-duals contribute the squares of their
character values, and each dual pair contributes
zero to the codegree in residue. Likewise for $b$
and for the square of $\chi_H(\nu)$.

From the unit induction sum and the norm of
$V$ on the normalized sum of the $P_i$ we get
\begin{equation}\label{eq:ctind}
  Q+R=1-a/f-b/g,\qquad
  Q^2+R^2+3(a/f)^2+3(b/g)^2\le1 .
\end{equation}
Also $a^2/f+b^2/g\le8$ by the norm of $\nu$.
For $j=0,2$ put $A_j=js+Q$, $B_j=jw+R$.
The simultaneous bound of Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}
for $jS+V$ at the two nonconstant modes gives
\begin{equation}\label{eq:ctmodes}
        P(jp+y)+P(jh+z)\le (j+1)/c .
\end{equation}
Here we used inertness at two as in
\cite[Lemma~9.14]{R7}. At the largest embedding
of each orbit the absolute value of its entry
in $jp+y$ or $jh+z$ is at most
$(j+1)/G+\sqrt{7/G}$, $G=D,H$ respectively,
by Cauchy--Schwarz on the seven nonunit positions.
For $j=2$ this gives
\begin{equation}\label{eq:ctineq}
  u A_2+v B_2\le 2\sqrt{3(u^2+v^2)/c}+
                       uE(D)+vE(H),\quad
 E(G)=9/G+3\sqrt{7/G}
\end{equation}
for $u,v\ge0$. Indeed one coordinate differs
from the mean by at most $2\sqrt P/3$.

\begin{lemma}\label{lem:ctdyadic}
If one of $f,g$ has dyadic valuation one, both
do. We then have $a/f+b/g=1/f+1/g$ and the two
characters are rational.
\end{lemma}
\begin{proof}
A local factor of valuation one is either isolated
or has just one partner as in Lemma~\ref{lem:chloc}.
In the ramified quadratic case the different exponent
is at least two so the factor is isolated. In the
unramified case a position on either triple cannot
be its partner, since residue Frobenius cycles
that triple and fixes or interchanges the remaining
two. Nor can an unramified position be isolated
by integrality of its reciprocal mass. Thus the
two labels form a union of blocks and have valuation
one. Applying the block rotation identity of
Proposition~\ref{li:rotation} at the vacuum gives the
equality in the statement. A quadratic pair would
give $a=b=1$ contrary to parity.
\end{proof}

\begin{lemma}\label{lem:ctboundH}
We have $H<2^{19}$.
\end{lemma}
\begin{proof}
Assume $H\ge2^{19}$. By \eqref{eq:ctineq} with
$u=v=1$,
\begin{equation}\label{eq:ctlarge}
     3-(2+a)/f-(2+b)/g=A_2+B_2
       \le 2\sqrt{6/c}+2E(2^{19})<15/8 .
\end{equation}
Hence Lemma~\ref{lem:ctdyadic} excludes valuation
one since then $3/f+3/g\le1$.

At a rational even codegree $f$, the column
$fVe_A$ has even integral entries on induction.
In fact insertion uses the involution traces
$\nu_2^J(X)$, congruent to $(X^2,FJ)$ modulo two
in the based inner product. In the
commutative ring modulo two,
\[
   \sum_X\chi_A(X)X^2\equiv
        \bigg(\sum_X\chi_A(X)X\bigg)^2\equiv0
\]
since the integral sum squares to $f$ times
itself. The entries on each triple are constant
by insertion and symmetry. The column sum on
induction is $f$.

When $f=4$ this implies $a=0$ or $2$. In fact
$2Ve_A$ has norm squared four, and if its three
Perron entries are nonzero then they are one
and there is a single $-1$ elsewhere, by the
sum two. In that event this last entry can only
be at $B$. Indeed applying $S$ and taking the
vacuum entry gives $s-1/f_J=1/2$ for its position
$J$, excluding $J=A$. Thus
\[
    2Ve_A=\sum_i e_{P_i}-e_B,\quad
    s=1/2+1/g,\quad w=1/4-2/g .
\]
Orthogonality with $Ve_{P_0}$ gives $Q=b/g$,
so $R=1/2-2Q$. Now $2A_2+B_2=3$, contrary to
\eqref{eq:ctineq} with $(u,v)=(2,1)$.

Consequently $(2+a)/f\le3/4$. To see this, use
$a=0$ at four, $a=1$ at odd $f$, and
$3a^2\le f^2$ with $a$ even at $8,12$ and above.
Thus $2/g+\sqrt{8/g}>3/8$, giving $g<72$.
Using \eqref{eq:ctlarge}, parity, the individual
norm bounds and \eqref{eq:ctind} with
$Q^2+R^2\ge(Q+R)^2/2$ leaves, up to order,
\[
 \begin{array}{c|rrr}
 f&g&a&b\\\hline
 4&8&0&4\\
 4&12&0&6\\
 7&8&1&4\\
 8&8&2&4\\
 8&12&2&6
 \end{array}
\]
as verified by \rankfile{checks/cubictails.py}{\texttt{cubictails.py}}.
The two cases with $g=12$ have $c=7$ by
\eqref{eq:ctlarge}. Three is inert there,
so the factor at $12$, of conductor exponent
one at three, has no possible partner.

In the first row $A$ and $B$ must have the
same dyadic residue. Indeed in the proof of
Lemma~\ref{lem:ctsmall} all three $P_i$ are
in the block of $A$ by inertness. The valuation
of $D$ is at least three, so $l$ is even,
requiring $m$ in the same block to reach sum
four. But $(\chi_A-\chi_B)/2$ would then be an
integral vector of squared length three and
indicator evaluation $-2$. All simples are
self-dual as all rows are real, so this is
impossible by parity.

In the fourth row both characters are rational
since $a\ne b$. They are distinct in residue by
the same parity test, now with squared length
four and evaluation $-1$. Each of their blocks
needs one of the triples by the reciprocal mass,
and therefore contains all of it by inertness.
Thus the $P_i$ are in a block with one label, say
$J$, from $A,B$. Write $J'$ for the other.
On the block of $J$ the sum of $8Se_{J'}$ is zero,
since its source is dyadic and in the other block.
The same holds for $4Ve_{J'}$ by block rotation.
This forces the $A,B$ cross entry of $4V$ to
have absolute value at least three. Yet the
three Perron entries alone in $4Ve_B$ use
twelve of its sixteen squares.

Finally let $(f,g)=(7,8)$. In $4Ve_B$ the
entry at $A$ is zero by coprimality, and the
three entries on $P$ are two. Thus the common
entry on $C_i$ and the entry at $B$ are either
$(0,-2)$ or $(-1,1)$ by the sum and squared
length. Both use all the squares. Apply $S$,
so the result on induction is $4Se_B$.
For $(0,-2)$ we get at $P_0,C_i$
\[
       s=3/8,\qquad 2w=6 S_{B,C_i}.
\]
But $w=5/14$ and $8 S_{B,C_i}$ is integral.
For $(-1,1)$ the equation at $A$ gives
$7S_{A,C_i}=2$, hence $7S_{AA}=-2$ by the sum.
This contradicts the first moment bound at seven
in the proof of Lemma~\ref{lem:oddprime}.
\end{proof}

\subsection{Bounding the smaller rational codegree}

Write $D=L/Z$, $H=M/W$ in the primitive
parametrization of \cite[\S9]{R7}, recalled
after Lemma~\ref{lem:nccheight}. Put
\[
 (A_Z,B_Z,C_Z),\qquad (R_W,S_W,C_W)
\]
for the elementary symmetric functions of $Z,W$.
The field generator $r$ and the orientation
$\sigma r=-(1+r)/r$ are those in that parametrization.
The norms $L^3/C_Z,M^3/C_W$ are multiples of $c^2$
and at least $6c^2,4c^2$ respectively by the
minor arguments of \cite[Theorem~9.4]{R7}. For
the second, the rank-three saturated lattice on
the three character vectors contains no coordinate
vector, by orthogonality to dimension. Also
$M\mid L$ by $H\mid D$. We have
\begin{equation}\label{eq:ctW}
        R_W<M<2^{22},\qquad
                R_W S_W<3\cdot2^{19} C_W .
\end{equation}
Indeed $M<2^{19}C_W^{1/3}$ and
$\Tr H=MS_W/C_W<3\cdot2^{19}$.

\begin{lemma}\label{lem:ctboundf}
The smaller rational codegree satisfies $f<2^{16}$.
\end{lemma}
\begin{proof}
Suppose $g\ge f\ge2^{16}$. Then $s+w>999/1000$,
so $c=7$. Also $D\ge g$. Inequality
\eqref{eq:ctineq} gives $H<100$ since
\[
   3-4/2^{16}-2\sqrt{8/2^{16}}
       >2\sqrt{6/7}+E(2^{16})+E(100).
\]
We have $4P(p)\ge s^2$. Indeed the exceptional
shape has $A_Z=7$ and $s=7/L\ge1/16$, contradicting
$g\mid L$.

Enumerating $W,M$ as in \eqref{eq:ctW} with
$100$ in place of $2^{19}$, use $4\cdot49\le
M^3/C_W\in49\Z$, positivity of $100-H_i$, and
\[
      (999/1000-w)^2/4+P(h)\le1/7 .
\]
The resulting $(W,M)$ are
\[
 ((0,0,1),14),\quad ((1,1,1),14),\quad
 ((1,1,1),21),\quad ((2,5,4),49).
\]
In the second, $2h$ belongs to the codifferent
and $w=1/2$. Thus $2\Tr(h\chi_H)$ is an integral
vector of squared length two and first entry
one. Orthogonality to $d$ gives a nonidentity
line.

For the other three put $x=\chi_H(\nu)$.
Enumerate the integral $x$ with $\Tr(Wx^2)\le 8M$
and $x^2\equiv H\bmod2$. If $M$ is odd require
$Wx$ to be a conjugate of $W$ under a generator,
by Proposition~\ref{li:rotation}. Put
$B(t)=\max(0,|t|-3/50)^2$. Then
\[
   B(1-R)+4P(z)\le4/7,\qquad
   B(3-2w-R)+4P(2h+z)\le12/7 .
\]
These follow from \eqref{eq:ctmodes} at $j=0,2$
by using the largest $D$ coordinate, since
$2\sqrt{8/2^{16}}+4/2^{16}+E(2^{16})<3/50$.
The three lists of $x$ are empty. The two
enumerations are in \rankfile{checks/cubictails.py}{\texttt{cubictails.py}}.
\end{proof}

\subsection{The height}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubictails}]
We spell out the modifications to
\cite[Lemma~9.15]{R7}. In the notation of that
proof take $a_0=\operatorname{lcm}(f,M)<2^{38}$
for the common denominator other than $g$.
Use $p_0$ for the ramified prime, and
$\delta=p_0^{[C_Z>1]}$. Write
\[
  n=L/(g\delta),\qquad
      Z^3/C_Z=U^i V_0^k,\qquad h_0=\gcd(i,k),
\]
where $U=r^2$, $V_0=\sigma U$. Thus $n$ is
the largest integer dividing $D/g$.

First consider a prime $q\ne3,p_0$ for which
$e=v_q(D)>\max(v_q(g),v_q(a_0))$.
The three Perron characters have equal reduction
over an unramified splitting base, since otherwise
a block with just one of them has nonintegral
reciprocal mass. As in Lemma~\ref{lem:nccheight},
$D/\sigma D$ reduces to a primitive cube root
$\xi$ in $\F_q$ since the normalized mass $q^e s$
vanishes in residue. Thus $q\equiv1\bmod3$.
If the Perron labels constitute a block, the
only possibilities for $(c,q)$ are $(7,61)$,
$(9,7)$ and $(19,67)$ by \cite[Theorem~9.10]{R7}.
Otherwise the block meets the $H$-triple since the
two rational-codegree positions have translate
value one. Thus the conjugates of $W$ reduce to
a scalar multiple of $1,\xi,\xi^2$, so $q\mid
R_W,S_W$. The test on \eqref{eq:ctW} gives
\[
  \begin{array}{c|cccc}
  c&7&9&13&19\\\hline
  q\ne p_0,\quad q\equiv1\bmod3&13&7,19&-&7
  \end{array}
\]
with the indicated divisibility. For every prime
in both lists the local estimate is
\[
             e\le v_q(a_0)+4+2v_q(h_0).
\]
Indeed the interpolation polynomial used in
Lemma~\ref{lem:nccheight}, evaluated on the
forgotten translate and multiplied by $a_0$,
gives
\[
 D\mid a_0(u-1)(u-\sigma u)(u-\sigma^2u),
                 \qquad u=D/\sigma D .
\]
The multiplier clears all other denominators
except $g$, where the polynomial vanishes.
Taking the vertex of the two least differences
at each place gives $Z^3/C_Z\equiv1$ modulo
$q^{\lceil(e-v_q(a_0))/2\rceil}$. To use the
logarithm calculation of \cite[Lemma~9.15]{R7}
form, for $X=U,V_0$,
\[
   d_X=(X^{q^3-1}-1)/q,\qquad
                 L_X=d_X-qd_X^2/2\bmod q^2.
\]
The minors of the two $L_X$ have gcd with $q^2$
equal to $q$ for the three isolated-block pairs
and one for the extra pairs $(7,13),(9,19),(19,7)$,
as checked in \rankfile{checks/cubictails.py}{\texttt{cubictails.py}}. Thus
$U^iV_0^k\equiv1\bmod q^3$ forces $q\mid i,k$
by additivity of the truncated logarithm.
Successive $q$th powers of a principal unit
increase its valuation by one. This gives the
estimate by removing $q^{v_q(h_0)}$ from the
two exponents.

At three and at $p_0$ the proof of
\cite[Lemma~9.15]{R7} uses only the preceding
interpolation divisibility, the trace of
$a_0$ times the square of the forgotten translate
minus one (with the subtraction inside the square),
and $v_q(s)\ge-\max(v_q(a_0),v_q(g))$.
They all hold here. Thus the extra factor in
$n$ beyond $a_0$ divides $9$ at three and
$p_0^{1+2v_{p_0}(h_0)}$ at $p_0\ne3$.
Consequently
\[
      n\le9\cdot19\cdot(67\cdot19)^4a_0 h_0^2
              < 2^{88} h_0^2 .
\]
By \cite[Theorem~9.13]{R7},
\[
   g\le a_0\big((n\delta)^3/C_Z+27\big)
        < 2^{318} h_0^6,\qquad L<2^{411}h_0^8 .
\]
Finally $3^{h_0}<N_K(D)\le L^3$ by the same unit
estimate as in Lemma~\ref{lem:nccheight}. Hence
$h_0<1024$ and $L<2^{512}$.
\end{proof}
\section{The five double spectra}
\label{sec:cubicdouble}

\begin{theorem}\label{thm:cubicdouble}
Suppose that the rank-eight Grothendieck ring is
simple and commutative, $[K:\Q]=3$ and $N_K(D)$
is even. If the category has a positive conjugate,
then the ring is $\mathcal B_{27}$.
\end{theorem}
The conclusion is a necessary condition. Its
existence question is that of
Theorem~\ref{thm:cubiccenter}.

\subsection{Two simultaneous trace divisibilities}
Retain the double spectrum and notation of
Section~\ref{sec:cubictails}. For the three
elementary symmetric functions $A',B',C'$ of
a primitive element $Z$ define
\[
 G(Z)=\frac1{C'}\big((B')^2-3A'C',\
       (A')^2B'-9A'C',\
       \Tr((\sigma Z)^3\sigma^2 Z)-A'C'\big).
\]
Put $g_Z$ equal to the gcd of these three
integers. Write $b_0=L/M$. The three integral
traces of \cite[\S9]{R7} give
\begin{equation}\label{eq:cdgcd}
 b_0\mid g_Z,\qquad
       M\mid\gcd\left(G(Z)/b_0+G(W)\right).
\end{equation}
Indeed in the calculation of \eqref{eq:ncctraces}
the two nontrivial translates minus one now have
two contributing orbits, giving
$G(Z)/L+G(W)/M\in\Z^3$. We may rotate each
orbit independently, using the same generator.
The first entry of each vector in the sum is
positive. The second gcd in \eqref{eq:cdgcd}
therefore gives a divisor calculation for $M$.

Here are the precise tests of \rankfile{checks/cubicdouble.py}{\texttt{cubicdouble.py}}.
Enumerate $W$ by \eqref{eq:ctW} and $Z$ with
$A_Z<2^{512}$ and $2^{22}g_Z>A_Z$.
For every pair take the divisors in \eqref{eq:cdgcd}.
Impose the following conditions, writing $x=b_0$,
$C=C_Z$ and $T=C_W$.
\[
\begin{gathered}
 A_Z+xR_W<L\le2(A_Z+xR_W),\quad L\text{ even},
       \qquad M S_W<3\cdot 2^{19}T,\\
 T(2^{19})^3-M S_W(2^{19})^2+M^2R_W 2^{19}-M^3>0,\\
 Cc^2\mid L^3,\quad Tc^2\mid M^3,\quad C\mid x^3T,
 \quad M^3\ge4c^2T,\quad L^2(L-A_Z)\ge5c^2C,\\
 c\big(A_Z^2-3B_Z+x^2(R_W^2-3S_W)\big)\le L^2 .
\end{gathered}
\]
Use \eqref{eq:ctsum}, positivity of the product
of the $2^{19}-H_i$, divisibility of $D$ by $H$,
and the minor arguments above.
For each resulting scale take $f\le g$ dividing
$L/\delta$, with $L/f+L/g=L-A_Z-xR_W$.
Require $f\ge4$, no five, and the valuation
conditions of Lemmas~\ref{lem:ctsmall}
and~\ref{lem:ctdyadic}. Omit equal triples and
the case $c=7,W=(1,1,1),M=14$ which gives a line.

When $f\ne g$ or $v_2(f)=1$, require
$xCTfg$ to be a square. Indeed the two
characters are then rational, and the
discriminant formula of Proposition~\ref{li:conductor}
gives $N(D)N(H)fg$ square. At $f=g=7$ the only
possible quadratic field is $\Q(\sqrt{-7})$
by its discriminant dividing $49$. Thus $xCT$
is a square or seven times a square, respectively
for two rational characters or the conjugate pair.
The successive counts are
\[
\begin{array}{c|rrrr}
 c&W&Z&\text{scales}&\text{spectra}\\\hline
 7&96&742&144&5\\
 9&58&467&56&0\\
 13&38&315&6&0\\
 19&26&236&0&0
\end{array}
\]
All five spectra have $f=g=7$. The two rows
are conjugate in the first four and rational
in the fifth.
\begin{equation}\label{eq:cd5}
\begin{array}{c|r r|r r}
 &Z&L&W&M\\\hline
 1&(1,2,1)&28&(0,1,3)&28\\
 2&(-1,-1,3)&28&(1,1,1)&28\\
 3&(1,4,4)&56&(3,8,4)&56\\
 4&(-3,3,22)&196&(1,2,1)&28\\
 5&(-9,63,187)&2366&(0,0,1)&14
\end{array}
\end{equation}

\subsection{Three exclusions}
The first row has $\Tr D=140$ and
$\prod_i(140-H_i)<0$, impossible since $H<D$.

In the fourth row put $k=7S_{A,C_i}=7S_{B,C_i}$,
a rational integer by the two fields. Write
$14S_{AA}=l+\sqrt{-7}\,t$ with $l\equiv t\bmod2$.
Then $l=4-3k$ by the induction sum. The first
moment bound for $7S(e_A+e_B)$ gives
\[
          12+12k^2+2l^2\le14+12l ,
\]
so $k=0,1$. The squared based length of $FA$ is
\[
   \frac{\Tr D+k^2\Tr H}{49}+\frac{l^2+7t^2}{14}
           =\frac{8820+140k^2}{49}+\frac{l^2+7t^2}{14}.
\]
For both choices it is nonintegral, a contradiction.

In the fifth row the conjugates of $Z$ are
distinct modulo two. Thus the three Perron
characters have distinct residues, by evaluating
a forgotten translate. The two odd codegrees
are isolated. Each Perron position needs a
partner by its pole, so we have three pairs
with the $H$-positions. At each pair $p+h$
is integral at two. Thus after matching with
$Z$ in \eqref{eq:cd5} use $W=(3,-1,-1)$,
the unique conjugate for which $Z+(L/M)W$
is even. Take $p=Z/L$ and $h=W/M$ at the matched embeddings,
using $1,r,r^2$ with $r=2\cos(4\pi/7)$.
For inverse Frobenius $\rho r=-(1+r)/r$, the column
identity \eqref{li:moment} at two gives
\[
       p\,d(\nu)+h x=\rho(p+h),\qquad x=\chi_H(\nu).
\]
Since $W$ is a unit, $H=14/W$ is even. As in
\eqref{eq:ctind}, $x^2\equiv H\bmod2$, hence
$x\in2\mathcal O_K$ since two is inert.

Use the trace pairing with $v=616-152r-274r^2$.
Direct multiplication using $r^3=1+2r-r^2$ gives
\[
\begin{gathered}
 (\Tr(vh),\Tr(vhr),\Tr(vhr^2))=(146,-65,29),\\
 \Tr(v^2p)=6/169,\qquad
 \Tr(v\rho(p+h))=105-11/169 .
\end{gathered}
\]
Thus $\Tr(vhx)$ is an even integer and
$|\Tr(vp\,d(\nu))|\ge158/169$. Yet by Parseval for
the indicator class of squared norm at most eight,
\[
 |\Tr(vp\,d(\nu))|^2\le
 \Tr(v^2p)\Tr(p\,d(\nu)^2)\le48/169 .
\]
This is impossible since $158^2>48\cdot169$.

\subsection{The two remaining character tables}

Use $k,l,t$ as for the fourth row. In rows two
and three we have $k=0$. Indeed $H_i k/7$ is
the character value on $FA$ at $C_i$, whereas
$7$ does not divide $H_i$ in the ring of integers.
Hence $l=4$. The difference on $A,B$ has
nontrivial diagonal character of conductor seven,
so $|S_{AA}-S_{AB}|\le1/\sqrt7$ by projection.
Hence $|t|\le1$, giving $t=0$ by parity.

Write the characters on the pair as
$(u\pm\sqrt{-7}\,v)/2$ with integral vectors
$u,v$ equal in residue modulo two. Orthogonality
gives squared lengths $14,2$, respectively.
The vector $v$ is supported on just the dual pair
of columns and has opposite signs there.
For a simple $X_i$ with dimension $d_i$ we have
\[
              [FA:X_i]=(\Tr d_i+2u_i)/7 .
\]
Consequently $u_i$ is determined modulo seven,
hence determined since $|u_i|\le3$.

Take $r=2\cos(4\pi/7)$ so that $D$ is largest
in both rows. Write $\mathbf d_i$ for the column
of $d_i$ in the integral basis $1,r,r^2$, and
$B(U)$ for the Gram matrix of $\Tr(Uxy)$
in that basis. As in \eqref{eq:csgram} we have
\[
       \sum_{i=0}^7\mathbf d_i\mathbf d_i^{\mathsf T}
                        =L B(Z)^{-1}.
\]
Generate unordered lists using
$\Tr(Zd_i^2)\le L$, $d_0=1$, $d_i>1$ for $i>0$,
and $d_i\mid D$ by \cite{BSP}. Impose the
conditions on $u,v$ just proved, orthogonality
of $u$ to dimension and nonnegativity of $FA$.

Now choose $x_i=\chi_H(X_i)$ for the character
of codegree $M/W$ of \eqref{eq:cd5}, fixing
that particular conjugate. Start at $x_0=1$,
using $\Tr(Wx_i^2)\le M=L$. Fill one column
at a time using
\[
 \Tr(Wx_ix_j)=L\delta_{ij}-\Tr(Zd_id_j)
                       -L(u_iu_j+7v_iv_j)/14 .
\]
For either nontrivial $\gamma\in\Gal(K/\Q)$ also
require
\[
     \Tr(\gamma(Z)d_i)+\Tr(\gamma(W)x_i)+(L/7)u_i
                               \in L\Z_{\ge0}
\]
by the forgotten vacuum translates. Finally use
character inversion on all symmetric triples.
The successive counts in \rankfile{checks/cubicdouble.py}{\texttt{cubicdouble.py}}
are
\[
\begin{array}{c|rrrrr}
  &d&u&\text{tables}&\text{integral}&
                      \text{nonnegative integral}\\\hline
 2&25&3&1&1&1\\
 3&81&11&14&5&0
\end{array}
\]
In the remaining table the dimensions
\[
     1,\quad (4,-1,-2),\quad (3,0,-1),\quad
                    (2,-1,-1),\quad(2,-1,-1)
\]
give five simples closed under products and
duality. This contradicts simplicity.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubicdouble}]
The five exclusions exhaust the case of a
second cubic orbit by Theorem~\ref{thm:cubictails}.
With five rational complementary codegrees
use Theorems~\ref{thm:cubicsmall}
and~\ref{thm:cubicsigns}.
\end{proof}
\section{The intrinsic dimension in the cubic case}
\label{sec:cubicintrinsic}

We now drop the hypothesis of a positive conjugate.
Throughout this section suppose the ring is simple,
commutative, of rank eight, with $[K:\Q]=3$ and
$N_K(D)$ even. Write $E$ for the intrinsic global
dimension, maximized by transport.

\begin{theorem}\label{thm:cubicintrinsic}
One has $\Q(E)=K$, and the conductor $c$ of $K$
is $7,9,13$ or $19$. If there is no positive
conjugate, the signed character algebra has two
cubic factors and two further linear characters.
Their codegrees, in that order, are
\[
            E_i,\quad H_i,\quad f,\quad g,
       \qquad i=0,1,2,\quad 4\le f\le g,
       \qquad f,g\in\Z\setminus\{5\}.
\]
Here $H$ is irrational and $D,H,f,g$ all divide $E$.
\end{theorem}

\begin{proof}
The case with a positive conjugate follows from
Theorem~\ref{thm:cubicdouble}. Otherwise use
Proposition~\ref{li:descent}
and the first paragraph of the proof of
Lemma~\ref{lem:csdescent}. They give the required
profile, allowing $E$ to be rational for now and
allowing coincidences between the two triples.
The divisibilities follow by induction.
Use the notation
\[
 \begin{array}{c|cccc}
  \text{signed labels}&P_i&C_i&A&B\\\hline
  \text{reciprocal codegree}&q_i&h_i&1/f&1/g
 \end{array}
 \qquad
 p=1/D,\quad s=\Tr p,\quad t=\Tr q,\quad w=\Tr h .
\]
Thus $t+w=1-1/f-1/g$ and
\[
         c(P(q)+P(h))\le1,\qquad cP(p)\le1
\]
by simultaneous projection, with $P$ as in
Section~\ref{sec:cubictails}. Let $C$ denote the
compression to signed minus induction vectors as in
Lemma~\ref{lem:q5local}, with matrix entries $2S_{IJ}$.
Write $\nu$ for the signed sum of the lifts with
positive second indicator, one for each self-dual
simple, and $e$ for the spherical character. Put
\[
    y=q\,e(\nu),\quad z=h\,\chi_H(\nu),\qquad
    Q=\Tr y,\quad R=\Tr z,\qquad
    a=\chi_A(\nu),\quad b=\chi_B(\nu).
\]
By \cite[Lemma~7.1]{R7}, $a,b$ belong to $K$ and
are therefore rational integers by the character
degrees. They have the respective parities of $f,g$
by the squaring argument at \eqref{eq:ctind}.

\paragraph{The small rational codegrees.}
Two and three are excluded by
\cite[Lemma~2.7]{R7} and Theorem~\ref{li:three}.
For a rational character at $j=5$ the column
of $jC$, with its own label placed first among the
two rational-codegree positions, has the form
\[
        (1,1,1,k,k,k,l,m),\qquad
   3+3k+l+m=j,\qquad
   3+3k^2+l^2+m^2\le j+(j-1)l .
\]
All entries are integers by induction, with
constancy on the triples by conjugation.
Indeed this column uses only the $j$-local
transformation by Lemma~\ref{lem:q5local}.
On upper triangular invariants its compression
$U$ has spectrum in $\{1,-1/j,0\}$, so
$jU^2\preceq I+(j-1)U$. The induction entries
of the column are already constant on diagonal
orbits. For a quadratic pair use the sum of the
two columns with entries $(2,2,2,k,k,k,l,l)$,
sum $2j$, squared length at most $2j+2(j-1)l$.
Thus the argument of Lemma~\ref{lem:ctsmall} applies
verbatim, using the local block sum in
Lemma~\ref{lem:q5local}. In particular in the
ramified quadratic case the different at five has
exponent one, so that over the local integers
Proposition~\ref{li:conductor} gives just one other factor.

If one of $f,g$ has dyadic valuation one, both
do and the two characters are rational, provided
two is inert. Indeed the proof of
Lemma~\ref{lem:ctdyadic} uses the same local orders
and the signed block rotation of
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, giving
$a/f+b/g=1/f+1/g$ and thus excluding a quadratic pair.

\paragraph{Bounding the conductor.}
For rational $E$ we have $c\mid E$ as in
\cite[Theorem~9.2]{R7}. Then
$1/2\le3/c+2/\sqrt c$, so $c<31$.
For irrational $E$ the uniform gap of that
proof gives $c\le32$. At $31$, if $q_m$ is the
middle entry of $q$, then
\[
  1/2-3q_m\le\sqrt{P(q)}+2\sqrt{P(h)}\le\sqrt{5/31}.
\]
Indeed project $q$ onto the largest coordinate
after subtracting the mean. Thus $q_m>3/100$.
The strict minimum of $\alpha=E/D$ at the
minimum of $q$ is less than one, so
\begin{equation}\label{eq:ciheight}
        \Tr\alpha<1+s/q_m\le1+2/(q_m\sqrt c).
\end{equation}
This gives $\Tr\alpha<13$. For a totally positive
irrational integral $d$-number of trace $u\le12$
its other two symmetric functions $v,n$ satisfy
\[
  1\le v\le u^2/3,\quad 1\le n\le u^3/27,\quad
  n\mid u^3,\quad n^2\mid v^3 .
\]
No $4\le u\le12$ gives a positive square
discriminant divisible by $31^2$, as checked
in \rankfile{checks/cubicintrinsic.py}{\texttt{cubicintrinsic.py}}. This gives the
four conductors claimed, with two inert in each.

\paragraph{Rational intrinsic dimension.}
Assume $E$ rational. We have
\[
               1/2\le 2t+Q,\qquad |Q|\le \sqrt{8t}.
\]
For the first bound use \eqref{li:forms}
on the normalized sum of the three signed
vacuum minus vectors. The real compression of
$2S+ST^2S$ is at least $-I$ there and is three
on the unit induction sum, of squared projection
$3/8$. For the second use the norm of $\nu$.
Thus $E=3/t\le118$, and $2c\mid E$ since $D\mid E$.

In the notation of Section~\ref{sec:cubicdouble}
take $H=M/W$ with $M\mid E$, $R_W<M$ and $M\mid g_W$
by the single moving orbit trace. Require
\[
    4c^2\le M^3/C_W\in c^2\Z,\quad
    c(R_W^2-3S_W)\le M^2,\quad
    E/f+E/g=E-3-(E/M)R_W .
\]
Use divisors $f,g$ of $E$ as above, and require
$EMC_Wfg$ square when $f\ne g$ or $v_2(f)=1$ by
the discriminant formula. The list in
\rankfile{checks/cubicintrinsic.py}{\texttt{cubicintrinsic.py}} is
\[
\begin{array}{c|r|r|rrr}
 c&E&W&M&f&g\\\hline
 7&28&(0,0,1)&7&7&28\\
 7&84&(1,4,4)&28&7&7
\end{array}
\]
In the first row the odd $H_i$ also occur in the
ordinary order by dyadic transfer. They exhaust
the Fourier bound $P(h)=1/7$, so must be the
Perron orbit. But $(1-w)N_K(H)=98<5\cdot49$,
contrary to \cite[Lemma~9.1]{R7}.
In the second row the valuation at three of
the product of all signed codegrees is three.
The normalization discriminant is prime to three,
since any quadratic character field here has
discriminant dividing $49$. This contradicts
Proposition~\ref{li:conductor} and finishes the proof.
\end{proof}
\section{Two effective bounds for cubic descent}
\label{sec:cubicdescent}

Keep the notation and hypotheses of
Section~\ref{sec:cubicintrinsic} and assume there
is no positive conjugate. We use $H$ for the largest
member of its orbit. Let $q_m,h_m$ denote the middle
entries of the two reciprocal triples, ordered
separately. Put $E=L/Z$ and $H=M/W$ in the notation
of Section~\ref{sec:cubicdouble}, so $x=L/M$ is integral.
Write $A,B,C$ for the three elementary symmetric
functions of $Z$, and $R_W,S_W,T_W$ for those of $W$.
In particular $A=Lt$ and $R_W=Mw$.

\begin{theorem}\label{thm:cubicdescent}
In this setting
\[
        q_m<2^{-32},\qquad H\ge 2^{40},\qquad
        h_m>2^{-10},\qquad f\le13 .
\]
\end{theorem}

\subsection{The two middle entries}

We use the signed projection and indicator bounds
\begin{equation}\label{eq:cibasic}
\begin{gathered}
      c(P(y)+P(z))\le1,\qquad
      Q+R=1-a/f-b/g,\qquad
      Q^2+R^2+3(a/f)^2+3(b/g)^2\le1,\\
      \Tr(y^2/q+z^2/h)+a^2/f+b^2/g\le8,\qquad
      t>1/40 .
\end{gathered}
\end{equation}
The first is the zero $S$-coefficient case of
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. For the next two use
the fixed unit induction sum and the norm of
$ST^2S$ as at \eqref{eq:ctind}, using the two
signed minus triples. The last line follows by
the norm of $\nu$ and $2t+\sqrt{8t}\ge1/2$.

\begin{lemma}\label{lem:cimiddle}
At least one of $q_m,h_m$ is greater than $2^{-10}$.
\end{lemma}
\begin{proof}
Suppose both are at most this bound. Then
\[
    1-1/f-1/g=t+w\le\sqrt{2/7}+6/1024<7/12 .
\]
Thus $f=g=4$. For a conjugate pair $a=b=0$
by parity and \eqref{eq:cibasic}. We claim the
same for two rational characters.

Consider the first of them. In
Lemma~\ref{lem:signedsquare} we necessarily have
$r^2\in4R_{\rm ord}$, writing $R_{\rm ord}$ for
the ordinary order. Indeed a block of size two
would have to consist of the two rational rows
by inertness and would have nonintegral dyadic
mass $1/2$. In a monogenic block of size at least
four the derivative at the rational axis would
have valuation at least three since all factors
are unramified. This is impossible by the conductor
argument of Corollary~\ref{cor:signedsquare}.

Consequently $2ST^2Se_A$ has integral entries on
induction by the insertion argument in the proof of
Lemma~\ref{lem:signedextra}. Their sum is two.
Indeed the unfolded unit induction vector is fixed
by $S,T$. The three entries on $P_i$ are $a/2$.
If $a\ne0$ then by the squared norm four these
entries are one and the only remaining entry is
$-1$ on some induction label $J_0$. Applying $S$
and taking the vacuum entry gives
$t-1/f_{J_0}=1/2$, contrary to
$t\le1/\sqrt7+3/1024$. This proves the claim.

Normalize the Fourier weights to be one at the
largest reciprocal on each triple independently.
By Cauchy--Schwarz on the other two entries,
\[
           |Q-\widehat y|\le\sqrt{48q_m},
       \qquad |R-\widehat z|\le\sqrt{48h_m}.
\]
It follows that $1=Q+R\le\sqrt{2/7}+2\sqrt{48/1024}<1$.
\end{proof}

\subsection{Height from the middle entry}

\begin{lemma}\label{lem:cipair}
Put $r_\alpha=\sqrt{\disc(P_\alpha)}$ for the
minimal polynomial of $\alpha=E/D$, and $m=x^3T_W/C$.
Then
\begin{equation}\label{eq:cipair}
                 m\mid r_\alpha^3,\qquad
                 L\mid r_\alpha^2(m+1) .
\end{equation}
In particular if $q_m\ge 2^{-j}$ with $j\ge3$ then
$L<2^{15j+1}$.
\end{lemma}
\begin{proof}
The pairing argument at \eqref{eq:nccpair} applies
with the following modification. On each of the
two remaining characters the three classes
$U_\sigma^{-1}V_\sigma$ have constant value as
$\sigma$ varies. Indeed the value before conjugation
is in $K$ and also in a field of degree at most two.
The two constants need not agree. At a place with
$d$ the least valuation of an edge of the triangle
of conjugates of $\alpha$, a \emph{difference}
of two of these classes vanishes on both extra
characters and has valuation exactly $d$ at a
specified dimension position. Use this as one
factor wherever the rational position is removed
in the proof of \eqref{eq:nccpair}. Thus the
three-, six- and five-factor products in that
proof are still available. For the last product
the difference factor too has its values congruent
on the chosen pair to valuation at least $v(E)-l$
in the notation there. This gives
$m=N_K(E/H)\mid r_\alpha^3$ and $E\mid r_\alpha^2(m+1)$,
which proves \eqref{eq:cipair}.

Finally \eqref{eq:ciheight} gives $\Tr\alpha<2^j$
in the indicated range. Bound each of the three
factors of the Vandermonde by the trace.
\end{proof}

\subsection{Height from the second orbit}

\begin{lemma}\label{lem:ciheight}
If $q_m<2^{-32}$ then $f\le13$.
If in addition $H<2^{40}$ then $L<2^{768}$.
\end{lemma}
\begin{proof}
Except in the exceptional shape of the uniform gap,
\[
       t+w\le 3q_m+\sqrt{P(q)}+2\sqrt{P(h)}
          \le 3q_m+\sqrt{5/c}<6/7 .
\]
For the exceptional $H$-shape use instead
$w+\sqrt{(1-w^2)/7}\le 1/2+\sqrt{3/28}$
since $w\le1/2$. This gives $f\le13$.

For the second assertion use the height proof of
Theorem~\ref{thm:cubictails}, replacing $D$ by $E$,
$2^{19}$ by $2^{40}$, and taking
$a_0=\operatorname{lcm}(f,M)<2^{47}$ since
$M<2^{40}T_W^{1/3}<2^{43}$. We detail why
the proof works with signs.

The trace and interpolation formulas are in the
signed order with the same values of the forgotten
vacuum translates. For the isolated triple step
in \cite[Theorem~9.10]{R7} take the center of the
sphericalization. At the odd prime $q_*$ in that
step the two sectors are separate, and the
residue block of the three signed positions gives
$\Tr_K S_{\mathbf1,Y}=0$ at every label $Y$ of
nontrivial $q_*$-primary twist, by the local
invariance of their sum. Here
$S_{\mathbf1,Y}=e(FY)/(2E)$. It never vanishes,
its inverse square is a modular formal codegree,
and one such $Y$ lies in the vacuum block of the
center. Indeed otherwise the local group would act
trivially on that block, giving trivial local twist
on the support of $Se_{\mathbf1}$, contrary to
categorical Cauchy. Thus the unit
$\sigma(S_{\mathbf1,Y})/S_{\mathbf1,Y}$ reduces
to $E/\sigma E$ at this place and the same
simplest cubic field argument applies.

For the nonisolated triple use
$R_WS_W<3\cdot2^{40}T_W$ and $R_W<2^{43}$.
Here is the union of the two lists of primes,
with the ones where the logarithm minors have
gcd $q_*$ instead of one shown in the last column.
\[
\begin{array}{c|l|l}
 c&q_*&\text{exceptional minors}\\\hline
 7&13,43,61,181&61\\
 9&7,13,19,37,73&7,73\\
 13&31&\\
 19&7,13,31,67&67
\end{array}
\]
All the bounds at three and at the ramified
prime in that proof use just the signed trace,
which is integral. Finally the norm congruence
of \cite[Theorem~9.13]{R7} applies as well.
For completeness, put $n=L/(g\delta)$,
$J=E/g$, $N=N_K(J)$ and $b_0=g/\gcd(g,a_0)$.
Unless $b_0=1$ the $g$-row is rational. The
image of its forgotten label has value $J$
at the vacuum and scalar $u$ at that row.
Multiply the trace of each of its first three
powers by $g$ and reduce modulo $b_0$. This gives
$u\equiv-3$, $\Tr(J^2)\equiv-u^3$.
The product of the two nonidentity forgotten
vacuum translates has vacuum value $J^3/N$
and value one on this row. Multiplying its
trace by $gN$ gives $\Tr(J^2)+N\equiv0$.
Thus $g\le a_0(N+27)$.

Each product of primes in the table is below
$2^{23}$. With $h_0$ the gcd of the unit exponents
as in that height proof, we therefore have
\[
   n\le 9\cdot19\cdot 2^{92}a_0 h_0^2<2^{147}h_0^2,
  \quad g<2^{504}h_0^6,\quad L<2^{656}h_0^8.
\]
Since $3^{h_0}<N_K(E)\le L^3$ we have $h_0<2048$,
which suffices.
\end{proof}

\subsection{Twenty spectra}

We give both ranges for \rankfile{checks/cubicdescent.py}{\texttt{cubicdescent.py}}.
The inputs to the enumeration are the field and
the preceding bounds. As in \eqref{eq:cdgcd} use
\[
      x\mid g_Z,\qquad
      M\mid\gcd(G(Z)/x+G(W)).
\]
These are traces of the same integral translates
in the signed order. In both ranges use the scale
tests following \eqref{eq:cdgcd}, with $E$ replacing
$D$, and $L<40A$. Use the two tests involving
$2^{19}$ only in the first range, replacing it
by $2^{40}$. The minor bound
$(1-t)N_K(E)\ge5c^2$ uses the proof of
\cite[Lemma~9.1]{R7} since every simple signed
dimension is nonzero. Use the same divisor and
square tests for $f,g$ as in
Section~\ref{sec:cubicdouble} except that we allow
$f=g=4$, allow $v_2(g)=2$ at $f=4$, and remove
neither coincident triples nor any line case.

\begin{enumerate}
\item For $q_m<2^{-32}$ and $H<2^{40}$ enumerate
$W$ with $R_W<2^{43}$ and $R_WS_W<3\cdot2^{40}T_W$.
Use $A<2^{768}$ and $2^{43}g_Z>A$.
\item For $q_m\ge2^{-32}$ take
$A,R_W<2^{481}$ with
\[
    A^2<3\cdot2^{32}B,\qquad
    A<\min(2^{32},1+\lfloor120A^2/B\rfloor)^6
                (1+\lfloor x^3p_0^2/C\rfloor)
\]
where $p_0$ is the ramified prime. Indeed
$B\le3ALq_m$ and $L<40A$, so apply
\eqref{eq:ciheight} and \eqref{eq:cipair}.
If $A<2^{151}$ and $A^2<3072B$ use
$R_W<2^{157}$ by $L<40A$.
Otherwise $q_m<2^{-10}$ by Lemma~\ref{lem:cipair}
and $B\ge Lq_m A/3$, so $R_W^2<3072 S_W$ by
Lemma~\ref{lem:cimiddle}. In this latter case or
when $A\ge2^{86}$ require $R_W\ge\lfloor A/(14x)\rfloor$.
Indeed $q_m\ge1/64$ implies $\Tr\alpha<50$ and
$L<2\cdot50^{15}<2^{86}$. At $q_m<1/64$ we have
$w\ge1/2-3/64-1/\sqrt7>1/14$.
Throughout, $xR_W<39 A$ by $A+xR_W<L$.
\end{enumerate}

The two searches give identical sets of spectra.
For each list $\alpha$ using multiples and rotations
of primitive elements up to trace $1+3AL/B$.
Put $P_0=\alpha Z$ and $U=\Tr P_0$. We require
\[
 \begin{gathered}
    A+xR_W>U,\qquad
       (A+xR_W-U)^3\ge27x^3 T_W,\qquad cP(P_0)\le L^2,\\
    D=L/P_0\in\mathcal O_K,\qquad 2c^2\mid N_K(D),
       \qquad (1-U/L)N_K(D)\ge5c^2 .
 \end{gathered}
\]
Indeed the forgotten Perron label has values
$\alpha,\beta,u,v$ in the four signed positions
up to conjugation, with $\beta$ totally positive
integral and $u,v$ positive rational integers by
\cite[Lemma~2.1]{R7}. Its unit coefficient gives
\begin{equation}\label{eq:cibeta}
 L= U+x\Tr(\beta W)+uL/f+vL/g ,
\end{equation}
where $W$ may be rotated. Use AM--GM.
Finally $U$ must exceed at least one of its two
cyclic shifts in $\alpha$ by the common minima
argument of Section~\ref{sec:nccubic}.

Here the first two columns count $Z,W$ in the first
range. The next two give the numbers of $Z$ and of
$W$ in the second range with the respective
restrictions $A^2<3\cdot2^{32}B$ and $R_W^2<3072S_W$.
The last column counts choices of $\alpha$ with
the spectrum included.
\[
\begin{array}{c|rr|rr|rr}
 c&Z&W& Z&W&\text{spectra}&\alpha\\\hline
 7&2327&392&21592&7568&12&11\\
 9&1473&246&13374&4683&6&3\\
 13&954&152&8308&2910&2&0\\
 19&702&104&5822&2034&0&0
\end{array}
\]
The fourteen choices are grouped as follows.
\[
\begin{array}{c|r r|r r|c|l}
 c&Z&L&W&M&(f,g)&\alpha\\\hline
 7&(35,100,48)&784&(3,8,4)&112&(4,4)&
       \begin{array}{l}(5,-1,-2)\\(-2,-3,4)\\(-3,-5,6)\end{array}\\
 9&(1,2,1)&36&(7,3,-1)&36&(4,12)&
       \begin{array}{l}(15,2,-5)\\(-3,-7,5)\\(32,4,-11)\end{array}\\
 7&(1,2,1)&28&(0,1,3)&28&
       \begin{array}{c}(4,28)\\(7,7)\end{array}&
       \begin{array}{l}(-1,-2,3)\\(0,0,1)\\(-2,-3,4)\\(8,-1,-3)\end{array}
\end{array}
\]

\subsection{Comparing the two orders}

At $L=784$ each $\alpha$ is nonscalar modulo two.
Thus $d=0$ in the pairing argument at two.
It requires $m\equiv-1\bmod16$, whereas $m=7^3$.

At $L=36,28$ the three signed dimension characters
have distinct dyadic residues. Indeed the forgotten
vacuum translates separate them since $Z$ is
nonscalar in $\F_8$. None can be isolated by
reciprocal mass, so each pairs with one $H_i$ by
inertness. At $36$ the two rational rows then
form a block of size two. They are equal modulo
four. In fact the order on that block consists of
pairs of dyadic integers equal modulo a fixed
power of two, determined by its intersection with
one axis, here $4\Z_2$ by the conductor formula.
The difference of their rows divided by four
is therefore an integral vector of squared length
$(4+12)/16=1$. This contradicts orthogonality
to the nowhere-zero signed dimension vector.

It remains to treat $28$. The four respective values
of $P_0$ are
\[
       (0,1,3),\quad(1,3,2),\quad(-1,-1,3),\quad(4,4,1).
\]
The first has trace fourteen. By \eqref{eq:cibeta}
the totally positive integer $\beta W$ has trace
at most six and norm divisible by seven. Thus its
trace and norm must be six and seven. Yet
$X^3-6X^2+jX-7$ has negative discriminant for
each $1\le j\le12$.

In the other three cases $P_0$ is nonscalar modulo
two. Hence the ordinary dimension characters have
distinct residues, and their partners must have
irrational codegrees since the forgotten translate
takes value one on rational codegrees. Write their
reciprocals as $V_0/28$ and its conjugates.
In the signed pairs rotate $W$ so that $Z+W$
is divisible by four by local reciprocal integrality.
This gives $W=(7,2,-1)$. The mass of each pair
agrees with that of the corresponding ordinary
pair by Theorem~\ref{li:transfer}. Consequently
\[
                V_0=\sigma^j(Z+W)-P_0,\qquad 0\le j<3 .
\]
Keeping only totally positive $V_0$ gives
\[
\begin{array}{c|c}
 P_0&V_0\\\hline
 (-1,-1,3)&(1,1,1)\\
 (4,4,1)&(4,0,-1)
\end{array}
\]
For a pair of numerators $v,w$ put
\[
       B(v,w)=\frac{8+\Tr((\sigma v)^2/v+(\sigma w)^2/w)}{28}.
\]
This is the squared based length of the forgotten
vacuum translate $U_\sigma$, since the two
rational codegrees have total mass $8/28$ in
either order. The signed length squared is
$B(Z,W)=12$ whereas the ordinary length squared
is $B(P_0,V_0)=8$ in both cases. This is impossible
since the two multiplicities above each simple
are added in the ordinary order and subtracted in
the signed order.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubicdescent}]
The calculation excludes both ranges. The last
two assertions now follow from Lemmas~\ref{lem:cimiddle}
and~\ref{lem:ciheight}.
\end{proof}
\section{The remaining conductor for cubic descent}
\label{sec:cubiclarge}

\begin{theorem}\label{thm:cubiclarge}
For a simple commutative rank-eight Grothendieck
ring with cubic dimension field and even $N_K(D)$
the field is $\Q(\zeta_7)^+$. If there is no positive
conjugate, $H$ is even at two, both signed cubic
triples have scalar residue there, and the possible
dyadic block sizes are
\[
                 8,\qquad 7+1,\qquad 4+4 .
\]
The two supplementary rational codegrees satisfy
$4\le f\le12$, $g\le72$.
\end{theorem}

Keep the notation of Section~\ref{sec:cubicdescent}
when there is no positive conjugate. The case with
one follows from Theorem~\ref{thm:cubicdouble}.
Write
\[
   T_0=t+w=1-1/f-1/g,\qquad Y=Q+R=1-a/f-b/g .
\]
The ordinary nonconstant Fourier mass $\mathcal O$
is $P(p)$ plus $P(1/G)$ if there is another orbit
of irrational ordinary codegrees $G_i$.

\subsection{Indicator inequalities}

Since $q_m<2^{-32}$ and $H\ge2^{40}$ we have
\begin{equation}\label{eq:cltotal}
 \begin{aligned}
       T_0&\le\sqrt{5/c}+10^{-6},\\
       jT_0+Y&\le\sqrt{5(j^2+j+1)/c}+1/5000
                   &&(0\le j\le6),\\
       T_0+Y&\le\sqrt{5(3/c-2\mathcal O)}+1/5000 .
 \end{aligned}
\end{equation}
Indeed use the signed minus nonconstant mode
on the $P_i$ and project $jS+ST^2S$ onto the
two signed minus triples. The squared norm is
\[
       P(jq+y)+P(jh+z)\le(j^2+j+1)/c.
\]
As in Corollary~\ref{li:dyadic}, on the odd factors
the two projected operators agree up to the
phase $\eta(2)$ of a primitive cube root, and
the first has norm at most $1/\sqrt c$.
On the dyadic level-two part the local operators
are $(\pm1,1)$ and on the complement the first
vanishes in compression. For $j=1$ also use
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} with coefficients $2,1$
on the unfolded twist-one vector, giving the
stronger right side $3/c-2\mathcal O$ since
$\max_{(u,v)\in\mathcal A_2}|2u+v\eta(2)|^2=3$
in the notation there.

At the largest $q_i$ normalize the Fourier phase
as in Lemma~\ref{lem:cimiddle}. At the smallest
$h_i$ use the difference from the mean. Thus
\begin{equation}\label{eq:clsplit}
 \begin{aligned}
 |jt+Q|&\le\sqrt{P(jq+y)}+2\sqrt3\,j q_m+\sqrt{48q_m},\\
 |jw+R|&\le2\sqrt{P(jh+z)}+3j/H+3\sqrt{8/H}.
 \end{aligned}
\end{equation}
Omit the indicator terms for the corresponding
bound on $T_0$. This proves \eqref{eq:cltotal}.

The codegrees $H_i$ are even. Otherwise they are
isolated at two and $z=\rho(h)$ by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, where $\rho$ is the
inverse Frobenius at two. Since two is inert, at
the place where $h=1/H$ we have $z\ge h_m$.
Thus $\Tr(z^2/h)\ge H h_m^2>8$.
In particular each of the six cubic positions
has a partner at two by local reciprocal integrality.

\paragraph{A four.}
We claim $a=0$ whenever $f=4$. Two fours have
$a=b=0$ by the proof of Lemma~\ref{lem:cimiddle},
which only requires the smallness of $q_m$ in
that step. Otherwise $A$ is rational. As there,
the only exception to divisibility of $r^2$ by
four in the ordinary order would require a block
of size two. The same applies to the conclusion
$a=0$, as $t<1/2$. In that exception the block
consists of $A,B$ with $v_2(g)=2$. The difference
of the two rows divided by four has squared length
$(4+g)/16$, an integer bigger than one by the
argument at $L=36$ in Section~\ref{sec:cubicdescent}.
So $g\ge28$. By block rotation $Y=T_0\ge5/7$.
Now $|a|\ge2$ would give
$3(a/4)^2+Y^2/2>1$, contrary to \eqref{eq:cibasic}.

\paragraph{The scalar list.}
One has $g\le112$. Indeed for $f\ge7$ use
$T_0<.846$, for $f=6$ use $T_0=Y$ and
$T_0+Y<1.465$, and for four use
\[
          1.465>T_0+Y\ge 7/4-1/g-\sqrt{8/g}.
\]
At an odd codegree the corresponding $a$ or $b$
is one by isolation and block rotation. Enumerate
$4\le f\le13$, $f\le g\le112$, omitting five,
using the parity conditions, the dyadic
valuation-one condition of Theorem~\ref{thm:cubicintrinsic}
and the first two bounds of \eqref{eq:cltotal}.
Use $a\le b$ for equal codegrees and
\[
       3(a/f)^2+3(b/g)^2+Y^2/2\le1,\qquad
       a^2/f+b^2/g+Y^2/T_0\le8
\]
from \eqref{eq:cibasic}. For $f\ne g$ or $a\ne b$,
at any inert prime $l$ of valuation one in either
integer require $l^2\mid f+g$. Indeed the rational
axis can pair only with the other, by
Proposition~\ref{li:conductor}, so use the reciprocal mass.
Before and after this last test the counts from
\rankfile{checks/cubiclarge.py}{\texttt{cubiclarge.py}} are
\[
 \begin{array}{c|rr}
   c&\text{scalar}&\text{local}\\\hline
    7&162&79\\
    9&7&4\\
    13,19&0&0
 \end{array}
\]
All entries have $f\le12$, $g\le72$, and neither
integer has dyadic valuation one.

\subsection{The four cases at nine}

The four rows at $c=9$ have $f=4$, $a=0$,
$g=8,12,16,24$, $b=g/2$. The two rational rows
are in distinct dyadic blocks. Otherwise their
difference divided by two has squared length
$(4+g)/4$ and evaluation $(a-b)/2$ at $\nu$.
These must have the same parity since all
characters are real and all simples self-dual.
But $4+g-2(a-b)\equiv4\bmod8$.

Each block therefore needs one of the triples,
and contains the whole triple by inertness.
If the $P_i$ are with $A$ then $Q=t+1/4$.
But $2t+Q\ge1/2$ requires $Q\ge1/3$, so
\[
      \max(0,|Q|-1/8000)^2+
      \tfrac14\max(0,|1/2-Q|-1/100000)^2>1/9
\]
by monotonicity for $Q\ge1/3$. This contradicts
\eqref{eq:clsplit} at zero. If the $P_i$ are with
$B$ then $Q=t+1/g-1/2$ and $t\ge7/24$.
Now $T_0\ge5/8$ gives
\[
         (t-10^{-6})^2+(w-10^{-6})^2/4>1/9,
\]
with minimum for the relevant range bounded below
by the value at $t=7/24$, $w=1/3$. Again this
contradicts projection.

\subsection{Ruling out equal totals at seven}

The entries in the scalar list at seven with
$T_0=Y$ are precisely
\[
     (f,g,a,b)=(4,28,0,8),\ (4,36,0,10),\
                    (4,52,0,14),\ (7,7,1,1).
\]
We will use the ordinary order to exclude all four.

\begin{lemma}\label{lem:clfour}
If the five ordinary complementary codegrees are
rational, an ordinary four-row must lie in a
dyadic block containing a Perron position.
There is at most one four.
\end{lemma}
\begin{proof}
As in Section~\ref{sec:fourblocks}, the four-rows
are rational with distinct dyadic residues. In
fact there can be at most three by the reciprocal
sum. A cubic character field ramifying at two
alone is impossible. For a quadratic pair the
row difference bound gives only the Gaussian
case, and an integral vector of squared length
two with unit entry one would give a line.

On ordinary plus vectors use the column of $4S$
of such a row, so its entries on ordinary induction
are $8S_{I,A}$ with $A$ now the ordinary four-label.
They are integers and constant on character orbits.
They sum to four on its dyadic block and zero on
other blocks. This is the proof of
Lemma~\ref{lem:q5local} on ordinary plus vectors,
since $S$ preserves that space and the odd local
groups preserve all four spaces. The three
Perron entries are equal positive integers by
simultaneous induction and Galois symmetry,
say $u$. With diagonal entry $l$, the squared sum
on induction is at most $8+2l$ by the first moment.
Indeed ordinary plus induction has twist one and
the twist expectation of the full column is $4l$
by $STS$. Thus $u=1$, since $3u^2+(l-1)^2\le9$.
The remaining five entries sum to one, have squared
sum at most $5+2l$ and cannot have negative entries
of total absolute value three or more, as in
Lemma~\ref{lem:chfour}. Hence some Perron position
is in the block. Inertness puts all three there,
giving uniqueness.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cubiclarge}]
Suppose $T_0=Y$. Then $T_0\ge5/7$, so
\eqref{eq:cltotal} gives
\[
             \mathcal O\le\frac12\left(
            \frac37-\frac15(10/7-1/5000)^2\right)
                        <.0104 .
\]
An ordinary second cubic orbit would give
$\mathcal O\ge(1/2)^2/14$ by the uniform gap,
using the weaker constant $1/7$ even at the
exceptional shape. Here the two remaining
ordinary codegrees are at least four by
\cite[Lemma~2.7]{R7} and dyadic transfer, since
there is no signed three.
Thus the five ordinary complements are rational
and $s\ge1/16$. The exceptional shape for $D$
would give $s=1/n$, $\Tr D=14n\le224$, whereas
$D\ge H\ge2^{40}$ by Perron domination in the
sphericalization. Hence $\mathcal O\ge s^2/4$
and $s<.204$.

Consider the signed blocks at two. If a triple
has nonscalar residue, its members must pair
with those of the other triple by Frobenius and
the pole of each mass. The three blocks of size
two then give corresponding ordinary blocks.
The three ordinary Perron positions must occupy
one place in each, since the remaining two
positions cannot hold a triple fixed in residue.
Their three partners have a common even codegree
$d_0$ and character field of degree three.
Indeed residual Frobenius cycles the three
partners and the character fields are abelian.
Thus the orbit size is a multiple of three and
at most five. Its field discriminant divides
$d_0^3$, so $d_0\ge14$ by the form of a cyclic
cubic conductor. This would give
$s\ge 1-3/14-2/4>.204$.

Consequently each triple has scalar residue.
Neither can form a block by itself. For example,
the simultaneous translates then give $q_i/q_j$
equal to one in residue for all $i,j$, so
$v_2(t)=v_2(q)<0$. The same holds for $h$.
An odd integer position is isolated. The only
possible block sizes are therefore $8$, $4+4$,
$6+2$ or $6+1+1$.

An ordinary rational codegree of dyadic valuation
one cannot be in a block of size four, six or
eight. Indeed pass to a sufficiently large
unramified base as in Lemma~\ref{lem:chloc}.
A ramified factor has different exponent at
least its degree, so must be isolated. Equality
of the exponent with the degree requires degree
two here. In detail the extension is abelian with
dyadic inertia of order a power of two. For
ramification degree $e$ every automorphism acts
trivially on a uniformizer modulo its square,
since the multiplicative group of the residue
field has odd order. The derivative at that
uniformizer thus has valuation at least $2(e-1)$. An unramified
axis has just one totally ramified partner whose
degree is a power of two. A block of even size
then has size two.

In the case $6+2$ the signed block of size two
has mass $1/4+1/g$. Its ordinary codegrees are
even by dyadic transfer. Their smaller member
is four or six by the mass, and six gives no
even integer partner at $g=28,36,52$. Thus there
is no valuation one in this case either.
If all five ordinary complements are even they
are therefore multiples of four. By
Lemma~\ref{lem:clfour} this gives
$s\ge1-1/4-4/8=1/4$. In the remaining case
there are two odd sevens and three multiples of
four, giving $s\ge1-2/7-1/4-2/8=3/14$.
Both bounds contradict $s<.204$.

We have proved $T_0\ne Y$. In particular the
two supplementary signed labels do not form
a union of dyadic blocks, by block rotation.
This excludes nonscalar residue for either
triple and excludes two isolated odd positions.
The same pole argument excludes a triple by
itself, leaving only the block sizes stated.
\end{proof}
\section{Four signed columns at conductor seven}
\label{sec:cubiccolumns}

Assume the hypotheses of Theorem~\ref{thm:cubiclarge}
and suppose that there is no positive conjugate.
The two character tables can have different cubic
codegrees. To compare them, we first bound four columns
of the signed table using only a lower bound for the
ordinary Fourier mass.

\begin{lemma}\label{lem:ccrational}
Both extra signed characters are rational and all
simples are self-dual. All ordinary complementary
rational codegrees are multiples of four except
for an isolated odd position when one is present
in the signed table. The odd codegrees then agree.
One has $\mathcal O\ge1/75$.
\end{lemma}

\begin{proof}
By the calculation in Section~\ref{sec:cubiclarge}
the possibilities for equal $f,g$ and equal $a,b$
are the two eights and the two twelves.
We record a local argument ruling out two twelves.
At three, work over a sufficiently large unramified
base. A position of valuation one, rational or in
a quadratic pair, has conductor the maximal ideal
of its factor, since any ramification is tame.
The projected order is maximal, as it contains
that ideal and the scalars. By Proposition~\ref{li:conductor}
there must be exactly one other factor in the block.
Neither cubic factor can supply it, since three
is inert and Frobenius would require three partners.
This excludes the ramified pair and in the other
cases would require $9\mid12+12$ by the local mass.
The same argument works at any odd inert prime
with one or two supplementary positions of valuation
one and no other supplementary position of positive
valuation, with one or two cubic factors.

Write
\[
 e=v_2(E),\quad d=v_2(H),\quad r=v_2(f),\quad r'=v_2(g).
\]
At two the simultaneous translates show that
$2^e/E,2^d/H$ reduce to one on their triples.
Thus $v_2(t)=-e$ and $v_2(w)=-d$. At two eights
necessarily $e=d\ge3$ since $t+w=3/4$.
For a quadratic pair the absolute discriminant
must divide $64$ and have even valuation by the
determinant. Only the Gaussian field remains.
There would be exactly one non-self-dual pair
of simples, by the trace of duality. The imaginary
part of the character row has squared length four
by orthogonality to the conjugate row. It consists
of two opposite integers and zeros, impossible.
This proves rationality. All the signed characters
are now real, so duality is trivial on that order
and hence also on the ordinary basis.

For a geometric dyadic block of size $1$ use
Theorem~\ref{li:transfer} and its reciprocal mass.
The remaining blocks have sizes $4,7,8$.
A position of valuation one in either order is
impossible by the local argument at the end of
Section~\ref{sec:cubiclarge}. For an unramified axis
the block would have size one plus a power of two.
A ramified factor of valuation one would be isolated
of size two. This applies also to each cubic axis.
In particular $e\ge d\ge2$.

If the ordinary table has two cubic orbits, the
uniform cubic gap gives $\mathcal O\ge (1/2)^2/14$
using $P(x)\ge(\Tr x)^2/7$ for both triples,
including the exceptional shape. Here the two
remaining codegrees are at least four.
Otherwise $s\ge1-1/7-1/4-3/8=13/56$ by
Lemma~\ref{lem:clfour}. The exceptional shape of
$D$ is excluded as in Theorem~\ref{thm:cubiclarge}.
Thus $\mathcal O\ge s^2/4\ge1/75$.
\end{proof}

\subsection{Two column tests}

Keep $C,V$ for the compressions of $S$ and the
Hermitian part of $ST^2S$ to signed minus induction,
as at \eqref{eq:q5VC}. Put $P=\sum_i P_i^-$,
without normalizing. Use the coordinate order
$P_i,C_i,A,B$ of Section~\ref{sec:cubicintrinsic},
where $C_i$ labels the triple of codegrees $H_i$.
Denote by $U$ the matrix of columns
\[
             fCA^-,\quad gCB^-,\quad fVA^-,\quad gVB^-.
\]
In a column with source codegree $j$ write
$(b_0,k,l,m)$ for its four entries, the first two
to be repeated three times. Here $l,m$ refer to
$A,B$ in this order. The four values of $b_0$
are $1,1,a,b$.

\begin{lemma}\label{lem:ccgram}
These four vectors have integral entries and column
sums $f,g,f,g$. The following two tests hold.
\begin{enumerate}
\item With $N=\operatorname{diag}(f^2,g^2)$ and $C_0$
the matrix of the form $C$ on $fA^-,gB^-$,
\[
       \begin{pmatrix}N&C_0\\ C_0&N\end{pmatrix}
                                    -U^{\mathsf T}U\succeq0 .
\]
\item For two columns $u,v$, of source codegrees
$j,j'$, including a column paired with itself,
\begin{equation}\label{eq:cctrace}
 jj'\mid b_{0,u}b_{0,v}\Tr E+k_uk_v\Tr H+
                                  f l_ul_v+g m_um_v .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The two columns of the first kind use ordinary
induction in the sphericalization, evaluated by
the rational signed characters. For a column
of the second kind use the insertion formula
\cite[(2.5)]{R7}. At a signed induction insertion
the two lift coefficients of the indicator are
opposite, as in Lemma~\ref{lem:signedextra}, and
are integers. At its $J$-translate the corresponding
coefficients are imaginary, so taking the real part
retains just the twist-one insertion. Symmetry
and Galois translation give constancy on the two
triples in each case. For the column sums use the
fixed sum of all signed minus induction vectors.
The first test follows from the Gram matrix of the
full columns of $S,ST^2S$, with the indicated scalings.
Indeed $S^*ST^2S=T^2S$ and $T^2$ fixes the sources.
Remove the real projection on the induction positions.

For the second test the values of an integral signed
class at the eight characters are
\begin{equation}\label{eq:ccvalues}
        \frac1j(b_0 E_i,\ k H_i,\ f l,\ g m) .
\end{equation}
Use the forgotten source for the first kind and
the insertion with that source for the second,
retaining one lift coefficient from each opposite
pair. Take the unit coefficient of a product of
these classes.
\end{proof}

\subsection{The calculation}

We specify the tests of \rankfile{checks/cubiccolumns.py}{\nolinkurl{checks/cubiccolumns.py}}.
Use the scalar list of Theorem~\ref{thm:cubiclarge}
with $T_0\ne Y$, removing two twelves. Write the
dyadic block indices in order as $(0,0,f\bmod2,g\bmod2)$
or, with both supplementary positions even,
$(0,1,j,1-j)$ for $j=0,1$.

\begin{enumerate}
\item Require $e\ge\max(d,r,r')$, $d\ge2$ and
$e+d+r+r'$ even by the determinant. In two blocks
of four each triple has the valuation of its partner
by the block mass. In one block of even positions
an even number of positions must attain $e$.
If the two rational positions are together use
$8\mid f+g-2(a-b)$, by the half-difference argument
at nine. Use $e\le 2\max(r,r')$ with the endpoint
representing all larger valuations. Indeed beyond
$\max(r,r')$ one has $e=d$. The two traces in
\eqref{eq:cctrace} have valuations $e,d$ and the
dyadic test sees neither beyond the given endpoint.

\item Take the integral columns with their prescribed
sums, squared norm at most the squared source codegree,
symmetry after undoing the scaling and integral
values \eqref{eq:ccvalues}. For the first kind the
entry at a target of codegree $h$ has parity
$[v_2(h)=e]$ whenever the source is in the block
of $E$ or has two-power codegree. In the former
case evaluate the forgotten target at the common
residue. In the latter apply the principal central
congruence \eqref{li:principal} upstairs. Use the
same parity in the reverse direction for a target
in the block of $E$, after changing the scaling.

\item At an even source of valuation $u$ the second
kind has even entries if the block has size seven
or eight, or if $u=2$. Indeed in
Lemma~\ref{lem:signedsquare} the size of a monogenic
exception must be a power of two. At a rational axis
the valuation of the derivative is at least the
size minus one, since all signed factors are unramified.
Here $u\le6$ from the scalar list.
Now use the insertion argument of
Lemma~\ref{lem:signedextra}, which gives the extra
factor two for each twist-one insertion.

\item Require equality of the two kinds of column
sums on each block, for the same source. Indeed the
signed minus sum on a block is fixed by the dyadic
group as in Lemma~\ref{lem:q5local}. On the odd
factors the compressions of the two operators agree
on upper triangular invariants. At a two-power
source the sum on each block is the source codegree
times the membership indicator by that lemma.
For an odd source $j=p^u$ the columns themselves
agree, and the squared norm on induction is at most
\[
                 (j^2+(p-1)j l_0)/p
\]
where $l_0$ is its own entry, by the odd local
compression as in Section~\ref{sec:cubicintrinsic}.
Every odd source in the list is a prime power.

At $f=7$ its rational axis pairs with just one
other local factor at seven. This must be $E$ or
$H$, since $49\nmid7+g$ at the multiples of seven
in the list. The local sum in Lemma~\ref{lem:q5local}
requires $l=4$ or $3k+l=7$. In particular at
$l=4,k=0$ the partner is $E$ and $m=0$.
Then $7\nmid g$. Otherwise $E/g$ would be a unit
at seven, since $v_7(E)=1$ by the conductor on
the paired totally ramified factor, of different
exponent two. But the forgotten $B$ has value zero
at $A$, contrary to equality of residues.

\item Apply Lemma~\ref{lem:ccgram}, using only the
dyadic part of the second test. On the three vectors
$P,fA^-,gB^-$ the norm matrix is $\operatorname{diag}(3,f^2,g^2)$.
The first rows of the forms $C,V$ are respectively
\[
                 3(t,1,1),\qquad 3(Q,a,b).
\]
Impose positive semidefiniteness of $I-V$ and
$I+V\pm2C$, after projecting away the fixed sum.
This applies \eqref{li:forms} on the
three vectors. The projection subtracts
$(3,f,g)^{\mathsf T}(3,f,g)/8$ from each of the
three forms $I,C,V$.

\item Finally use $2t+Q\ge1/2$, $t+Q\ge1/8$,
$Q^2+R^2\le1-3(a/f)^2-3(b/g)^2$, and
\begin{equation}\label{eq:ccarea}
\begin{aligned}
 t^2+w^2/4&\le1/7+10^{-6},\\
 (jt+Q)^2+(jw+R)^2/4&\le
      (j^2+j+1)/7+(1+j)/2000-2[j=1]\mathcal O
\end{aligned}
\end{equation}
for $j=0,1/2,1,2,3,5,8$. In this calculation use
$1/75$ for $\mathcal O$. These follow from
\eqref{eq:cibasic}, Proposition~\ref{li:constant} and
\eqref{eq:clsplit}, whose proof works also at
$j=8$. The Euclidean norm of the two errors, the
second halved, is less than $1/8000$ for the listed
$j$, and less than $10^{-7}$ without indicators.
In two blocks of four add $Q=t+(1-a)/f$ if $A$
is with the first triple, and its counterpart with
$b,g$ otherwise, by block rotation.
\end{enumerate}

There remain $359$ choices of blocks, valuations
and columns, over $25$ scalar rows. Only two have
two blocks of four, both at $(8,8,2,2)$. To see how
the region in $(t,Q)$ is retained, put $x=jt+Q$ and
$k=jT_0+Y$. For a right side $r$ in \eqref{eq:ccarea}
the inequality $x^2+(k-x)^2/4\le r$ becomes
\[
              |5x-k|\le2\sqrt{5r-k^2}.
\]
Use the same formula with $x=t$, $k=T_0$ in the first
inequality. Rounding each square root outwards gives
linear bounds on $Q$ in terms of $t$. Comparing each
lower bound with each upper bound gives the interval
for $t$. We retain these bounds with the four columns.%

\section{Comparing the ordinary and signed columns}
\label{sec:cubicordinary}

\begin{theorem}\label{thm:cubicordinary}
Let a simple commutative rank-eight Grothendieck
ring have cubic dimension field and even norm of
the Perron codegree. If the five other codegrees
outside the Perron orbit are rational, the category
has a positive conjugate. The only possibility for
the ring is $\mathcal B_{27}$.
\end{theorem}

By Theorem~\ref{thm:cubicdouble} it suffices to work
under the hypotheses of Section~\ref{sec:cubiccolumns}
and derive a contradiction. We use the induction
positions in both orders. The formulas for the
moments will apply also with a second ordinary
cubic orbit.

\subsection{Which block sums agree}

Let $X$ denote the matrix of $S$ from signed plus
to ordinary minus induction vectors. Its entries
are $2S_{I,J}$, with $I$ ordinary and $J$ signed.
For a joint residue block at two denote the sums
of the corresponding induction vectors by
$u^\pm$ in the signed and $v^\pm$ in the ordinary
order. Regard the two sign choices within each
order as using identical coordinate lists.

\begin{lemma}\label{lem:cmblocks}
On these lists,
\[
                     X^{\mathsf T}v=C u=V u .
\]
At an ordinary label of two-power codegree the
entry of $X u$ is the membership indicator for
the corresponding block.
\end{lemma}
\begin{proof}
The joint induction sum is fixed by the local
group at two, by Theorem~\ref{li:invariance}.
Projecting onto the four sign spaces gives
\[
 S_2u^-=u^-,\qquad S_2v^+=v^+,\qquad S_2u^+=v^- .
\]
Indeed the odd factors preserve each space, so
$S_2$ permutes them as $S$ does. Write $S'$ for
the product of the odd factors. Thus $S v^-=S'u^+$
and $S u^-=S'u^-$. The dyadic twist takes $u^+$
to $u^-$, similarly for each signed induction
position, and commutes with $S'$. This gives
the first equality. For the second use the block
argument of Section~\ref{sec:cubiccolumns}.
At the indicated ordinary position the odd
factors fix the minus vector by isolation.
Now use $S_2u^+=v^-$ again.
\end{proof}

In particular an isolated odd position determines
a whole row of $X$ from its signed mate.

\subsection{Three tests with the ordinary positions}

Let $G_X=X^{\mathsf T}X$. As forms on real signed
induction coordinates constant on character orbits
one has
\begin{equation}\label{eq:cmmom}
 \begin{gathered}
     I+C\succeq 2G_X,\qquad I+C+V\succeq3G_X,\\
 \begin{pmatrix}
   I-G_X&C-G_X\\ C-G_X&(I+V)/2-G_X
 \end{pmatrix}\succeq0 .
 \end{gathered}
\end{equation}
Indeed on the $S$-images of the signed plus vectors
the first two real twist moments are $C,V$.
For the first use $STS=T^{-1}ST^{-1}$ and for
the second use the insertion at the two lifts
as in Lemma~\ref{lem:ccgram}. All the signed
characters are real here. The twist-one contribution
on ordinary minus induction is $G_X$. Off induction
use $1+\Re\theta\ge0$, the nonnegative normalized
trace of $1+\theta+\theta^2$, and the Gram matrix
of $1,\Re\theta$. For the trace argument the
$S$-images of sums over character orbits have
rational coordinates, by the induction formula.

On the span of the two-power positions also use
$I+2C+V\succeq4G_X$. This follows by the same
averaging for $1+2\theta+\theta^2$ on roots of
two-power order, since the other local factors
fix the source. At an odd prime-power position
$p^j$ use $I+(p-1)C\succeq pG_X$ on that line,
by the normalized trace of $1+(p-1)\theta$.

Write
\[
 L=s^2+3\sum_i\big(\Tr_K(1/F_i)/3\big)^2
\]
where the sum is over all five ordinary complementary
positions. The entry of $G_X$ on $P$ is $3L$.
In addition to $t+Q\ge3L-1$ we use
\begin{equation}\label{eq:cmupper}
           t+Q\le .873(1-7\mathcal O)+1/5000 .
\end{equation}
In fact \eqref{li:oddscalar} gives
$\sqrt7|\widehat q-\overline{\eta(2)}\widehat y|
\le2(1-7\mathcal O)$.
Normalize the phase at the largest $q_i$ and use
the errors in \eqref{eq:clsplit} there. Since
$|t-\overline{\eta(2)}Q|^2=t^2+tQ+Q^2\ge3(t+Q)^2/4$,
this gives the claim.

\subsection{Bounding the fourth rational codegree}

Suppose now all five $F_i$ are rational. They are
integers, and we order them by placing an odd one
first if present, then sorting the even ones in
increasing order. By \eqref{eq:cmupper} and the
ordinary gap,
\begin{equation}\label{eq:cmfour}
      4.52775\,s^2+9\sum_i1/F_i^2\le1.8732 .
\end{equation}
Consequently $F_4<144$. Otherwise in decreasing
order the reciprocals are bounded above by
$1/4,1/7,1/8,1/144,1/144$ by Lemmas~\ref{lem:clfour}
and~\ref{lem:ccrational}. Minimize first over the
largest reciprocal without constraints, replacing
$4.52775$ by $9\cdot4.52775/(9+4.52775)$ in the
expression on the other four. That expression is
decreasing in each of the four variables on the
box. Its value at the upper corner exceeds $1.879$.

For $F_1,\ldots,F_4$ use \eqref{eq:cmfour} with
$1/F_4$ in place of $1/F_5$ in $s$ and omit the
last square. In the $359$ signed records of
Section~\ref{sec:cubiccolumns}, the only odd values of
$f,g$ are seven and nine. The numbers of initial ordinary lists
$(F_1,\ldots,F_4)$ with no odd entry, with seven and with
nine are $56,68,37$, respectively. In all three cases
$F_3\le24$.
Thus every complementary character field is disjoint
from $K$. Indeed otherwise there would be at least
three equal codegrees divisible by seven by the
discriminant of $K$. They must be multiples of
$28$, impossible.

\subsection{Two integral columns and the last reciprocal}

Write the columns $f X A^+,g X B^+$ as the pairs
\[
        (u,v)\ \text{three times},\qquad
                      (x_i,y_i)\quad(1\le i\le5).
\]
The entries are integers by the two rational sources,
and $u,v>0$ by Perron evaluation. At the ordinary
Perron label the row sum of $X$ gives
\[
                s+u/f+v/g<1
\]
by positivity of the entries on the $H$-triple.
The column sums give $3u+\sum x_i=f$ and
$3v+\sum y_i=g$.

At an ordinary supplementary position $i$ put
$h=F_i$. Its row in $h X$ is
\begin{equation}\label{eq:cmord}
      (1,1,1,k,k,k,l,m),\qquad
      l=h x_i/f,\quad m=h y_i/g,\quad
                   k=(h-3-l-m)/3.
\end{equation}
These are integers. Indeed the entries at the
second triple belong to its character field and
to the field of the ordinary position, so are
rational and equal by disjointness. Integrality
also follows from the induction formula.
The squared length is at most $h^2$.
Moreover the forgotten ordinary label defines an
integral signed class with values \eqref{eq:ccvalues}
using $j=h$, $b_0=1$. Thus we may add these
records to the trace test \eqref{eq:cctrace}.

Here are details of \rankfile{checks/cubicordinary.py}{\nolinkurl{checks/cubicordinary.py}}.
\begin{enumerate}
\item Choose the first four codegrees as above.
At every stage use lower bounds for $L,\mathcal O$
in $3L-1\le t+Q$, \eqref{eq:cmupper} and the
$j=1$ test of \eqref{eq:ccarea}. For a last
reciprocal in $[a_0,a_1]$ use $a_1$ in $s$,
$a_0$ in its square term in $L$, and $s^2/4$
with this lower $s$ for $\mathcal O$.
With two blocks of four put the Perron triple in
one of them with any one other position. Use the
equality of reciprocal masses with the corresponding
signed block, allowing the indicated interval for
the last reciprocal. An ordinary four must be
in the Perron block and forces $n=v_2(D)=e$
by Lemma~\ref{lem:clfour} and the principal parity
of its entry one at the Perron label.

\item Put $b_*=2\max(r,r',v_2(F_1),\ldots,v_2(F_4))$.
Extend the high equal case of Section~\ref{sec:cubiccolumns}
to $e=d=b_*$, again using the endpoint to represent
all higher values. Take $2\le n\le e$. If an actual
$e>b_*$ occurs, represent $n=e$ by $b_*$ and
$n<e$ by $\min(n,b_*-1)$. This preserves all
equalities with the highest valuation and all
divisibility and parity tests using the first
four codegrees.

\item Take the first four pairs from \eqref{eq:cmord},
using integrality of \eqref{eq:ccvalues},
Lemma~\ref{lem:cmblocks}, and the first-kind parity
test in both directions as in
Section~\ref{sec:cubiccolumns}. In particular at
an even position $h$ in the block of $E$ the last
three entries $k,l,m$ have the parities of
$[d=e],[r=e],[r'=e]$. Use the joint dyadic trace
test for these four records and the four signed
records. At the Perron triple take $3u^2\le f^2$,
$3v^2\le g^2$, with $Du/f,Dv/g$ integral at two,
and the same parity tests. The final pair is now
determined by the column sums. Its codegree is of
valuation $e$ precisely when there are an odd number
of positions of that valuation among the first seven
ordinary positions. This follows by the reciprocal
sum, since $2^n/D$ reduces to one. Use this for
the parity of $x_5,y_5$. Impose \eqref{eq:cmmom}
and the prime-power tests on the two columns.

\item By \eqref{eq:cmord} the last codegree must
be a multiple of
\[
 b_0=\operatorname{lcm}\left(4,\frac f{\gcd(f,x_5)},
                       \frac g{\gcd(g,y_5)}\right).
\]
Triple this step if $b_0(1-x_5/f-y_5/g)$ is not
divisible by three. Write $b_1$ for the resulting
step and $j=\lceil F_4/b_1\rceil$. Test the integers
from $j$ through $128j-1$ as multipliers of $b_1$,
and test the entire interval $[0,1/(128jb_1)]$
of remaining reciprocals. At a single codegree
use $v_2(s)=-n$, divisibility by $2^{v_2(F_5)}$
in $E$ and $kH$, and the parities in both directions
for \eqref{eq:cmord} in the block of $E$. Omit these
last local tests if $e=b_*$ and $v_2(F_5)\ge b_*-1$,
so the representation by the endpoint is harmless.

\item For each interval or singleton add $P$ to the
two test vectors. Use the first two inequalities of
\eqref{eq:cmmom} and the last with coefficients
$(b,2)$ for $-3\le b\le3$. In the row of $G_X$
at $P$ the two new cross entries are
\[
       3\left(s(u,v)+\sum_i(x_i,y_i)/F_i\right).
\]
They vary on a line segment. Use the minimum of
the Schur complement correction on this segment,
as detailed in Section~\ref{sec:checks}.
\end{enumerate}

There are $1917$ choices of signed record and first
four codegrees after the initial bounds on $t+Q$.
Step three leaves $465$ choices. No infinite interval
or split into two blocks of four survives.
The $258$ remaining choices give the following
twelve rows, grouping equal entries in the first column.
\[
\begin{array}{c|l}
 (f,g,a,b)&(F_i)\\\hline
 (7,8,1,2)&(7,4,8,12,12)\\
 (7,16,1,6)&(7,4,12,12,16),\ (7,8,8,8,16)\\
 (7,36,1,14)&(7,8,8,8,12)\\
 (7,36,1,16)&(7,8,8,8,12),\ (7,8,8,8,36),\ (7,8,8,12,12)\\
 (8,8,2,2)&(8,8,8,8,J)\ (J=8,24,40,56),\ (8,8,8,12,12)
\end{array}
\]
Throughout the last line $e=d=n=3$.
Section~\ref{sec:cubicresidue} excludes all twelve rows.%

\section{Cubes on the common algebra modulo two}
\label{sec:cubicresidue}

To prove Theorem~\ref{thm:cubicordinary} we compare
the two orders by counting the vectors on which the
unit coefficient of the cube is odd.

\subsection{The two spectra of the ordinary order}

For the twelve entries of the preceding calculation
we can discard every row with a twelve, a twenty-four
or a forty. Indeed the only supplementary positions
of positive valuation at three or five, respectively,
are then a singleton or two twelves. Apply the
inert-prime argument of Lemma~\ref{lem:ccrational},
now with only one cubic field factor. In the case
of two twelves the sum $24$ is not divisible by nine.

Two more exclusions use a norm. Whenever the five
ordinary complementary codegrees $F_i$ are rational
and $n=v_2(D)\ge3$, put $w_0=2^n/D$. Then
\begin{equation}\label{eq:crnorm}
            N_K(w_0)\equiv 2^n s/3\pmod8.
\end{equation}
Indeed $w_0\equiv1\bmod2$ by simultaneous induction
at the common Perron residue. For every
$\sigma\in\Gal(K/\Q)$ we have an ordinary class
with value $\sigma(w_0)/w_0-1$ on the field factor
and zero elsewhere, by \cite[(2.4)]{R7} applied to a
forgotten vacuum translate, subtracting the unit.
Write $w_0=1+2b$. The unit coefficient of a product
of two such classes is integral. Thus the differences
$\sigma(\bar b)-\bar b$ are mutually orthogonal for the
trace form on $\F_8$. If $\bar b$ were nonscalar they
would span the trace-zero plane. This plane is irreducible
under Frobenius and the form on it is nondegenerate.
Consequently $w_0=u+4b'$ for an odd rational integer $u$,
and $N_K(w_0)\equiv u+4\Tr b'\equiv\Tr(w_0)/3\bmod8$.

For $(7,8,8,8,16)$ and $(7,8,8,8,36)$ the only
nontrivial supplementary character fields possible
are supported at two, by the discriminant at the
eights. Thus the determinant formula of
Proposition~\ref{li:conductor} requires $N_K(w_0)$ to be $7$
modulo eight in both cases. In \eqref{eq:crnorm}
the two right sides are $3,1$, respectively.
We are left with
\begin{equation}\label{eq:crrows}
 \begin{array}{c|c}
 \text{ordinary}& D_i,\ 8,\ 8,\ 8,\ 8,\ J\quad(J=8,56)\\
 \text{signed}& E_i,\ H_i,\ 8,\ 8 .
 \end{array}
\end{equation}
All codegrees in both orders have valuation three
at two, and in each order there is just one residue
block.

\subsection{The fourth power}

Let $\mathfrak m$ be the maximal ideal of the common
algebra over $\F_2$ and let $\tau$ be the unit coefficient.
In the signed order every local field factor is
unramified, with residue field $\F_8$ or $\F_2$.
Every lift of an element $x\in\mathfrak m$ has all
its coordinates even. Thus
\begin{equation}\label{eq:crfour}
                      \tau(x^4)=0\quad\text{in }\F_2
\end{equation}
by the valuations of the codegrees.

This forces \emph{all} the ordinary eight-rows to be
rational. Indeed their character fields are totally
real abelian, unramified away from two and of degree
at most five. Besides $\Q$ the possibilities are
$\Q(\sqrt2)$ and $\Q(\zeta_{16})^+$, by the cyclic
real dyadic cyclotomic tower. The latter is totally
ramified with different exponent eleven, as one also
sees from the Eisenstein polynomial $X^4-4X^2+2$.
The conductor on that factor would therefore be the
maximal ideal. The projection onto its integers would
be surjective since the order contains this ideal.
By Proposition~\ref{li:conductor} there would be just one other
field factor in the block, impossible.

For a quadratic pair write its two rows as
$r\pm b\sqrt2$, with $r,b$ integral vectors.
Orthogonality gives $b\cdot b=2$ and $b\cdot d=0$
for the Perron vector $d$. Thus $b$ is a difference
of two coordinate vectors, both away from the unit.
Different pairs have disjoint supports for these
differences, by orthogonality. On an integral lift
of $x\in\mathfrak m$ the value $r(x)$ is even and
the contribution of the pair to the fourth power is
\[
 \frac{(r(x)+b(x)\sqrt2)^4+(r(x)-b(x)\sqrt2)^4}{8}
                        \equiv b(x)\pmod2.
\]
All unramified contributions vanish modulo two.
Choose a basis element at one end of the difference
and subtract its residue times the unit. This gives
a contradiction to \eqref{eq:crfour}.

\subsection{Counting the cubes}

In either order let $M$ be the maximal order over
$\Z_2$, a product of unramified rings, and write $L$
for the given order over $\Z_2$. For $x\in L\cap2M$
form the vector $(x/2)\bmod2M$ and denote the space
of all such vectors by $W$. It is a totally isotropic
space for the sum of the residue trace forms. This
follows by taking $\tau(xy)$, since each $8/f_i$
reduces to one.

In fact
\[
              \dim_{\F_2}W=4,\qquad W^\perp=W.
\]
To see this, use the perfect pairing $8\tau(xy)$ on
$M$. The dual of $L$ for it is $L/8$, by unimodularity
of the based pairing. Thus the eight elementary
divisor exponents of $L$ in $M$ are symmetric about
$3/2$. Just one is zero since the residue is scalar,
so they are $0,1,1,1,2,2,2,3$. This gives the claim.

Write $V_0$ for the trace-zero plane in $\F_8$.
In each cubic residue coordinate split
$x/2\bmod2$ as $c+z$, with $c\in\F_2$, $z\in V_0$.
Let $U$ be the image of $W$ on the plane or pair
of planes so obtained. The map to $U$ descends to
a surjection $\mathfrak m\to U$, since changing the
lift adds a scalar residue. We claim that
\begin{equation}\label{eq:crcube}
           \tau(x^3)\equiv\sum_z [z\ne0]\pmod2
\end{equation}
for the resulting plane coordinates. Indeed the
residue trace of $(c+z)^3$ is $c+[z\ne0]$ since
each nonzero trace-zero element satisfies
$z^3=z+1$. On a rational position just the scalar
occurs. The sum of the scalars vanishes by the
isotropy of $W$, taking the self-pairing.

We first show that $U=V_0$ in the ordinary order.
Choose four of the rational eight-rows. The
projection of $W$ to their four scalar positions
has rank four. Here are details of this assertion.
The rows have first entry one, squared length eight
and a common reduction. Either they consist of signs
or they have four signs on a common support and
one entry $\pm2$ off it. On subtracting the first
row from each of the others and dividing by two,
the three difference rows vanish at the unit.
They are independent modulo two in the second
case, since the positions of the doubled entries
are distinct. A coincidence would force identical
signs on the common support and opposite doubled
entries, contradicting orthogonality to $d$.
In the first case the three binary rows are nonzero
and distinct. A dependence would make their sum
zero. After normalizing each column to start with
$+1$, the columns would then have just four possible
patterns, the columns of a Hadamard matrix of order
four. Orthogonality forces each to occur twice.
The two columns of the pattern at the unit would
give a second dimension equal to $\pm1$ by
orthogonality to $d$, which is impossible.

The independence just proved persists on the kernel
of the residue character since that character is one
at the unit. Together with the all-one vector obtained
from $2\one$, this proves the rank assertion. If
$\dim U\le1$, the trace-zero contribution to the
pairing on $W$ vanishes, since the plane is alternating.
The remaining projection would then be totally
isotropic in six scalar positions, including the
trace of the cubic position. Its dimension is at
most three, a contradiction. By \eqref{eq:crcube},
exactly three quarters of $\mathfrak m$ have odd cube
coefficient.

In the signed order $U\subset V_0\oplus V_0$ has
nonzero projection to both planes. Otherwise the
missing plane lies in $W^\perp=W$, contrary to
nondegeneracy on that plane. Let $a,b$ be the proportions
of $U$ in the two projection kernels. Both are at most
$1/2$. Their intersection has proportion at least $ab$,
since its codimension is at most the sum of the two
codimensions. By \eqref{eq:crcube} the cube coefficient
is odd precisely on the symmetric difference of the
kernels. Its proportion is therefore at most
\[
             a+b-2ab=\frac{1-(1-2a)(1-2b)}2\le\frac12 .
\]
This contradicts equality of the two based algebras
modulo two and completes the proof of
Theorem~\ref{thm:cubicordinary}.%

\section{The second ordinary cubic orbit}
\label{sec:cubicend}

\begin{theorem}\label{thm:cubicend}
Let $\cC$ be a complex fusion category whose
Grothendieck ring is simple and commutative of
rank eight. If $[K:\Q]=3$ and $N_K(D)$ is even,
then $\cC$ has a pseudo-unitary Galois conjugate
and its ring is $\mathcal B_{27}$.
\end{theorem}

The converse existence statement is
Theorem~\ref{thm:b27}, giving No.~133 in
Table~\ref{tab:realized}. We have no need of a
height bound on the remaining pair of cubic orbits.

\begin{proof}
Assume there is no positive conjugate.
By Theorem~\ref{thm:cubicordinary} the ordinary
codegrees are
\[
              D_i,\quad G_i,\quad F,\quad J .
\]
Here $G$ is irrational and the three characters
in this second orbit have field $K$ by uniqueness.
We put the possible odd codegree first, otherwise
$F\le J$. Use
\[
       s'=\Tr(1/G),\quad S_0=s+s'=1-1/F-1/J,\qquad
       n=v_2(D),\quad j=v_2(G).
\]
Each ordinary triple has a common dyadic residue,
since the blocks are at most two in number and
two is inert. Thus $v_2(s)=-n$, $v_2(s')=-j$
and $e\ge n,j\ge2$ as in Lemma~\ref{lem:ccrational}.

\paragraph{A numerical bound.}
Use $L\ge S_0^2/2+3/F^2+3/J^2$ and
\begin{equation}\label{eq:ceordinary}
       \mathcal O\ge\min\left\{\frac{S_0^2}8,\
                \frac{(S_0-1/4)^2}4+\frac1{112}\right\}.
\end{equation}
First exclude the exceptional shape for $D$. It gives
$\Tr D=14/s$, whereas $D\ge H\ge2^{40}$ by Perron
domination and Theorem~\ref{thm:cubicdescent}. Thus
$s<1/64$. By Cauchy on the other five positions,
\[
 L=s^2+(s')^2+3/F^2+3/J^2\ge s^2+3(1-s)^2/5 .
\]
Then $t+Q\ge3L-1>.74$, contradicting
$(t+Q)^2\le3/7+.001$ from \eqref{eq:ccarea} at $j=1$.
This argument does not require rationality of all five
complementary codegrees.
In that shape for $G$ one has $s'=1/m$ and
$v_2(m)=j$, so $s'\le1/4$. Use
$\mathcal O\ge (S_0-s')^2/4+(s')^2/7$ and
$S_0\ge1/2$. In all other cases use the ordinary
gap $P(x)\ge(\Tr x)^2/4$ twice.

The signed list gives $T_0+Y\ge37/32$. With
$x=t+Q$, \eqref{eq:ccarea} gives
\[
 x^2+(T_0+Y-x)^2/4+2\mathcal O\le3/7+.001.
\]
The first two terms are at least $(37/32)^2/5$,
so $S_0<.807$ by \eqref{eq:ceordinary}.
This leaves $F=4,8$ if both are even, and
$F=7,9$ otherwise. We have $J<200$ immediately
except possibly at $F=4$. But then $J\ge200$
would give $S_0\ge.745$, $x\ge3L-1>.395$,
and $2\mathcal O\ge .745^2/4$.
At these lower bounds the left side is greater
than $.439$, using monotonicity first in $x$
at $T_0+Y=37/32$, or the bound by $x^2$ alone
when $x\ge37/32$.

Use the $359$ choices of Section~\ref{sec:cubiccolumns},
the stated bounds for $L,\mathcal O$ and the
three inequalities on $t+Q$ of step one in
Section~\ref{sec:cubicordinary}. The remaining
possibilities for $(F,J)$ are
\[
      (4,4k)\quad(1\le k\le18),\qquad
               (7,4),\qquad(8,8).
\]
At $(7,4)$ one always has $e\ge3$ and at $(8,8)$
there is always a single block at two.

\paragraph{The ordinary four.}
A four-row is rational by the argument of
Lemma~\ref{lem:clfour}. On ordinary plus induction
vectors its scaled column of $4S$ has entries
\[
            u,u,u,k,k,k,l,m
\]
with $l$ its own entry and the four placed first
among the rational codegrees here. As in that lemma,
$u$ is a positive integer, and
\[
  3u+3k+l+m=4,\qquad 3u^2+3k^2+l^2+m^2\le 8+2l .
\]
Thus $u=1,k=0,l=0,1,2$. By the principal
congruence $n=e$, $j<e$ and $l,m$ have the
parities of the indicators that their respective
codegrees attain valuation $e$. As $l+m=1$
this excludes $(7,4)$. At $(4,4k)$ we must have
$v_2(J)=e>2$. In two blocks of four the sum on
the block of the four equals four and the sum on
the other is zero. The four must then be with
the Perron triple and $l=1$, contradicting parity.

For $(8,8)$ we have $n=j\ge3$ by
$v_2(s+s')=-2$ and $n,j\ge2$.
Thus we need only consider a single block at two.

\paragraph{The two remaining rows of $X$.}
Write the rows of the two scaled columns of $X$ as
\[
    (u,v)\quad\text{three times},\qquad
    (l,m)\quad\text{three times},\qquad
    (x_1,y_1),\ (x_2,y_2).
\]
All are integral by the signed rational characters
and constant on the triples. Take the last two
pairs by \eqref{eq:cmord} with the same norms,
integrality and parity tests. This applies also to
two conjugate ordinary characters since their field
is disjoint from $K$. Add the two trace records as
in Section~\ref{sec:cubicordinary}. Use the high
equal valuation convention there with endpoint
$2\max(r,r',v_2(F),v_2(J))$. At a four the valuation
$e$ is already fixed. At two eights the common
$n=j$ below a larger $e$ can be represented by
at most the endpoint minus one, since this still
exceeds $r,r'$.

For $(u,v)$ take the positive ranges of that
section, with $u/f+v/g<1$. Now
\[
      3(l,m)=(f,g)-3(u,v)-(x_1,y_1)-(x_2,y_2).
\]
Use integrality of $l,m,Gl/f,Gm/g$ at two
and the parity tests on all four entries.
In \rankfile{checks/cubicend.py}{\nolinkurl{checks/cubicend.py}} there are $184$
choices of signed record and $(F,J)$ after the
shape restrictions, and $66$ after the valuations.
For the last two pairs there are $2454$ choices
before the trace test and $1629$ afterwards.
Varying $n,j,u,v$ as indicated leaves $5367$
choices. None passes \eqref{eq:cmmom} with the
prime-power inequalities, even on the two columns
alone. This contradicts the absence of a positive
conjugate. Theorem~\ref{thm:cubicdouble} now gives
the result.
\end{proof}

\rankchapter{octthird}{Sextic dimension fields}{%
After a rotation estimate for degree eight we turn to the two
characters outside a sextic orbit. We distinguish a conjugate
pair from rational codegrees and treat the local restrictions on
each.}
\section{Three rotations in an octic field}\label{sec:octthird}
In full degree a gap in the global dimension can be
transferred to \emph{every} nontrivial fusion product.
This also shortens the list of fields.

\begin{theorem}\label{thm:octthird}
Suppose $[K:\Q]=8$ and $N_K(D)$ is even. There are
at most sixteen possible fields. Every nonunit
simple $X$ satisfies
\[
                     d_X>.15\sqrt D .
\]
For three nonunit simples, allowing repetitions,
\[
        \left|N_{XY}^Z-\frac{d_Xd_Yd_Z}D\right|<14,
          \qquad N_{XY}^Z>2^{503}.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:octeven} take a positive
conjugate and $p_0=1/D<2^{-1024}$. Use $p,y$ of
Section~\ref{sec:octeven}, now with $q=p$. Put
\[
 z=p\sum_X d_X\Re\nu_3(X).
\]
The three columns indexed by $G$ are the vacuum
column on the eight induction positions for
$S,V=ST^2S,W=(ST^3S+ST^{-3}S)/2$, respectively.
Indeed the third rotation has real part in
$\tfrac12\Z$ and we use the ordinary indicator
formula. Thus
\[
   \sum p_i=\sum y_i=\sum z_i=1,\quad
    |y_0|\le\sqrt{8p_0},\qquad\sum |z_i|^2\le1 .
\]

Here are details of the joint estimate. For $\eta\ne1$
of conductor $d$, put
\[
 H(A,B)=
 \begin{cases}
 \max\{|A+\eta(2)B|,|-A/2+\eta(2)B|,|B|\}
                                            &2\nmid d,\\
 \max\{|A|,2|B|\}&2\mid d .
 \end{cases}
\]
For real $a,b,c$ use
\begin{align*}
 \sqrt d\,|a\widehat p+b\widehat y+c\widehat z|
 &\le J_\eta(a,b,c),\\
 J_\eta(a,b,c)
 &=\begin{cases}
 \max\{|c|,\ \max_{j=1,-1/3}H(ja+c\eta(3),jb)\}
                       &3\nmid d,\\
 \max\{3|c|/2,H(a,b)\}&3\mid d .
 \end{cases}
\end{align*}
Apply Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, \cite[Lemma~7.5]{R7} in the positive
center. In the second line for $J_\eta$, the local
character at three is odd quadratic, as $G$ is a
two-group. The difference of the two local third
rotations divided by two has norm at most
$\sqrt3/2$ in compression, by the lower unipotent
average in the proof of Lemma~\ref{lem:third}.
It uses the complement of the level-three space.
This gives the improvement from $\sqrt3$ to
$3/2$ in the numerator. The Fourier pairing is
between inverse diagonal types, since agreement
away from three suffices for two even characters
of two-power order. For $V$ the same assertion
uses the diagonal action on the induction columns,
or directly the second indicator formula with
insertion as in Theorem~\ref{li:fourier}.

At $c>0$ invert at zero to get
\[
 z_0\ge
   \frac{a+b+c-\sum_{\eta\ne1}J_\eta(a,b,c)/\sqrt{d_\eta}}{8c}
       -\frac{a p_0+b y_0}c .
\]
Use also, for $i\ne0$,
\[
       8(p_0+p_i)\ge
          2-\sum_{\eta\ne1}|1+\eta(i)|/\sqrt{d_\eta}.
\]
In the field calculation of
Proposition~\ref{prop:octfields} keep the profiles
for which the positive index is unbounded by that
calculation. For every finite index bound, the norm
upper bound is less than $2^{40}$.
Restoring the characters and retaining the phase at
three when defined gives nineteen possibilities.
The bounds above give
\[
                  z_0>.023,\qquad p_i>1/196
                               \quad(i\ne0)
\]
in all nineteen. Three of the lists of conductors
even give $z_0>.143$, namely
\[
\begin{array}{c|c}
 G &\text{conductors in increasing order}\\\hline
 C_4\times C_2 & 5,15,15,57,95,95,285\\
 C_2^3 & 5,8,13,40,65,104,520\\
 C_2^3 & 5,8,17,40,85,136,680 .
\end{array}
\]
See \rankfile{checks/octthird.py}{\texttt{octthird.py}}. In each case the conductor
and the phases already specify the field among the
choices of generators tested there.

Set $x_i=i(d_X)$ and write $y'_i,z'_i$ for the
corresponding evaluations of $Y,Z$. Since
$\sum p_i x_i^2=1$, all $|x_i|$ off the identity
are less than $14$. Thus
\[
 \left|\sum_{i\ne0} p_i x_i y'_i z'_i\right|<14,
        \qquad \left|\sum_{i\ne0} z_i x_i\right|<42
\]
by Cauchy--Schwarz. The former gives the error
bound in the theorem by character inversion.
The latter gives
\[
       z_0d_X-42<\Re\nu_3(X)\le N_{XX}^X
                                      <d_X^3/D+14.
\]
If $d_X\ge 2^{20}$, then
$d_X^2/D>z_0-56/2^{20}$. Consequently every product
of two simples of dimension less than $2^{20}$ has
all constituents below the same threshold, since
the next possibility exceeds $.15\sqrt D$.
These small simples cannot exhaust the rank by
$D>2^{1024}$. Their rational span is a subfield of $K$,
so its degree is one, two or four. By the rank-two and
rank-four lists in \cite{R2,R4}, the only field cases of
degrees two and four are the Fibonacci ring and
$\mathcal E$, respectively. Both contain a Fibonacci
object, contrary to Theorem~\ref{thm:fiboct}.
Thus only the unit is small. This proves both
lower bounds, and $7(z_0-56/2^{20})<1$ excludes
the three displayed fields.
\end{proof}

\subsection{Using both parts of the third rotation}
\label{sec:thirdparts}

The following observation will be useful in lower degree.
In the positive center put $Z=ST^3S$, $U=(Z+Z^*)/2$,
$Y=(Z-Z^*)/(2\mathrm i\sqrt3)$ and
\[
                       U_h=U+hY,\qquad h=\pm1,\pm3 .
\]
Here $Z^*=ST^{-3}S$, since $S^2$ is charge conjugation.
Both $U$ and $Y$ are real symmetric.

\begin{lemma}\label{lem:thirdparts}
On real characters and on sums of dual characters the
insertion formula for $U_h$ at twist one uses the integer
\[
        b_h(\nu)=\Re\nu+\frac{h}{\sqrt3}\Im\nu
\]
in place of the third trace $\nu$. This integer is at
most the dimension of the rotation space. Reversing the direction of rotation amounts to
changing the sign of $h$.

For a nonconstant even type $\eta$ of conductor $d$
prime to three the bound $J_\eta(a,b,c)$ above applies
to $aS+bV+cU_h$ between opposite upper triangular types,
with $|c|$ in the outer maximum replaced by
$\max(1,(1+|h|)/2)|c|$. In particular the bound is
unchanged for $|h|=1$.
\end{lemma}
\begin{proof}
At a twist-one insertion the rotation has order dividing
three. The three eigenvalues contribute
$1,(-1+h)/2,(-1-h)/2$. This proves the assertion on
traces by symmetry of $Z$ and the indicator formula
\cite[(2.5)]{R7}. With these integer traces, simultaneous
inversion in the dimension orbit still applies. Indeed at
a fixed insertion the formula with the dimension character
and its translates gives the conjugates of a single element.
By symmetry the dimension block has entries indexed by the
product of the two automorphisms.

For the estimate, decompose at three as in
\cite[Lemma~7.5]{R7}. On the part of level dividing three,
the two local third rotations agree and the local Weyl
coefficients are $1,-1/3$. Above that level the Weyl and
second terms vanish in compression. For the two third
rotations one may average the lower unipotent parameters
over their classes $\pm3$ modulo nine, as in the proof of
Lemma~\ref{lem:third}. On lower characters of conductor
dividing nine the two phases are inverse cube roots of
unity. The other characters give zero. The combination is
therefore bounded in norm by $\max(1,(1+|h|)/2)$.
The two Bruhat factors away from three agree since the
type is even and unramified at three. They have norm
at most $1/\sqrt d$. This proves the estimate.
\end{proof}

In particular, on the real type of conductor five the
joint bound for $\sqrt5(S,V,U)$ from the dyadic and
ternary decompositions extends to $\sqrt5(S,V,U_h)$
by adjoining the vertices
$(0,0,\pm\max(1,(1+|h|)/2))$.
Indeed only the third operator acts on the additional
part, orthogonal to the levels dividing three at the
prime three. On this part take its spectral resolution.
More generally, $\|U_h\|\le\sqrt{1+h^2/3}$ by unitarity
of $Z$.%

\section{The distance between the two large sextic conjugates}
\label{sec:sixpair}

\begin{theorem}\label{thm:sixpair}
In the nonpositive alternative of
Theorem~\ref{thm:sexeven}, choose $E$ maximal
and write $G=\Z/6$. Exactly two conjugates of $E$,
counting positions, exceed $2^{32}$. Their indices
differ by an element of order three.
\end{theorem}

Keep the notation of Section~\ref{sec:sexticeven}.
For the two signed complementary characters write
$f,g$ for the codegrees and $u,v$ for the evaluations
on the signed second indicator. Put
\[
      w=1-t=1/f+1/g,\qquad
      \theta=1-Q=u/f+v/g .
\]
The signed unit induction sum is fixed by $S$ and
$ST^2S$ in minus coordinates, as in
\eqref{eq:q5VC}. We will use
\begin{equation}\label{eq:sixpairT}
         t+Q\ge5/4,\qquad 2t+Q\ge2,\qquad
                   u^2/f+v^2/g\le8 .
\end{equation}
The last bound follows from the squared norm of
the signed indicator. At an irrational pair put
$f<g$, $\epsilon=1/f-1/g$ and
$\delta=u/f-v/g$.

\begin{lemma}\label{lem:sixpairmode}
At an irrational pair we have
\[
       \sqrt{3d}\,\epsilon\le1\quad (2\nmid d),
   \qquad \sqrt{3d}\,(\epsilon+|\delta|)\le2
                                      \quad(2\mid d).
\]
\end{lemma}
\begin{proof}
In the odd case use the separate projection in
Lemma~\ref{lem:sexmass}. In the even case let
$x$ be the normalized alternating sum of the six
signed dimension induction labels in the center
of the sphericalization, and $x'$ the normalized
difference of the two remaining signed labels.
Take the labels themselves, before passing to
plus and minus coordinates. They are twist-fixed.
Both vectors have the quadratic diagonal type of
conductor $d$, since the two character orbits
have fields $K$ and its quadratic subfield.
Between these vectors the $S,ST^2S$ entries are
$\sqrt3\,\epsilon/2,\sqrt3\,\delta$, up to a
common choice of sign. Indeed the evaluations
$u,v$ are interchanged along with $f,g$ by the
generator. Use the insertion formula in the proof
of \cite[Lemma~7.1]{R7}. Now apply
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} to $2S\pm ST^2S$. The
compressed norms are at most $2/\sqrt d$ for
either sign.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sixpair}]
There are exactly two positions by the positive
third partial sum bound in
Section~\ref{sec:sexticeven}, which exceeds
$.0005$ for the twelve pairs. Write the two as
$0,j$ with $1\le j\le3$ after changing generator.
For $0\le k\le 5/2$,
\begin{equation}\label{eq:sixpairerror}
  3\big(k(q_0+q_j)+|y_0|+|y_j|\big)<.000131 .
\end{equation}
Indeed $q_0<2^{-128}$ and $q_j<2^{-32}$,
and $|y_i|\le\sqrt{8q_i}$.

For a mode of conductor $c$ use
\[
     |\widehat{kq+y}|\le
     \begin{cases}
       \sqrt{k^2+k+1}/\sqrt c & c\ \text{odd},\\
       2\max(k,1)/\sqrt c & c\ \text{even},
     \end{cases}
\]
where the odd case is used only for cubic and
primitive sextic modes in the twelve fields.
In fact $\Re\eta(2)=\pm1/2$ in those cases,
so this is \eqref{eq:o8modes}. Denote the two
bounds at $b,a$ by $B_k,A_k$ respectively.
For $j=1,3$ the quadratic mode cancels on the
two positions. Fourier inversion and
\eqref{eq:sixpairerror} give
\begin{equation}\label{eq:sixpairdist}
     kt+Q<.000131+
     \begin{cases}
        B_k+\sqrt3 A_k&j=1,\\
        2 B_k&j=3 .
     \end{cases}
\end{equation}

\paragraph{The two end distances.}
At $j=3$ use $k=2$ to obtain $b=7$.
At $j=1$ use $k=1$ to leave only
\[
          (13,13),\quad(21,7),\quad(28,7).
\]
For the last pair include $.3p_0$ in the test of
$(q_0+q_1+y_0+y_1)/2$. Writing
$P$ as in \eqref{eq:o8modes}, the cost of the
five nonconstant modes is
\[
 \frac{.3\sqrt2}{\sqrt{28}}+
 \frac{2P(.3,1/2,\sqrt3/2)}{\sqrt7}
 +\frac{2P(.3\sqrt2,0,\sqrt3)}{\sqrt{28}}
 <1.446 .
\]
But $.3s+t+Q\ge1.45$ and adding $1.8p_0$ to
the error in \eqref{eq:sixpairerror} cannot make
up the difference.

For $(13,13)$ at $j=1$ take $k=5/2$.
By $2t+Q\ge2$ we get $t<.733$. At irrational
codegrees the parameter $r$ of
Section~\ref{sec:oddsextic} is at least nine
by $r(r+4)\in13\Z^2$, so
$39\epsilon^2\ge39\cdot9(.267)^2/13>1$.
At rational codegrees we must have a seven by
Lemma~\ref{lem:sexmass}. If the other codegree is
different the seven-row is rational, contrary to
Corollary~\ref{cor:sixsimpleprime}. If both are seven
then dyadic isolation gives $Q=t=5/7$ by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, contrary to
\eqref{eq:sixpairdist} at $k=2$.

\paragraph{Near equality in the cubic bound.}
For $(21,7)$ at $j=1$, as for $b=7$ at $j=3$,
the remaining estimate is exactly
\[
        kt+Q<2\sqrt{(k^2+k+1)/7}+.000131 .
\]
Compare it at $k=1.94,2.06$ to the lower bound
at $k=2$. Then $.711<t<.718$, so using $k=2$
again gives
\[
                    .282<w<.289,\qquad \theta>.421 .
\]
The only possible rational pair is $7,7$, already
excluded by $Q=t$.

For the irrational pair, if $r\ge116$, then
\[
 \epsilon=w\sqrt{r/(r+4)}>.277,\qquad
  g=\frac{r+4+\sqrt{r(r+4)}}{2w}>\frac{r+2}w>400 .
\]
This excludes odd $d$ by Lemma~\ref{lem:sixpairmode}.
For even $d$ we also have
$|\delta|\ge\theta-2\sqrt{8/g}>.138$, giving
$\epsilon+|\delta|>.415>2/\sqrt{24}$, again impossible.

Write $r+4=BC^2$ with $B$ squarefree and $w=C/l$
as in Lemma~\ref{lem:sexmass}. Now $C\le10$, so
$.282<w<.289$ gives $|l-7C/2|<1/2$.
Thus $l=7C/2$ and $m_0=(r+4)/4$ is an integer at
least two. Here $fg=Bl^2$ and $f+g=BCl$. The different
gives $d\mid fg$ and the squared row difference
gives $d\mid f+g$ as in \eqref{eq:sexlast}. Hence
\[
  fg=49m_0,\qquad f+g=14m_0,\qquad
    d\mid7m_0,\qquad \epsilon^2=\frac{4(m_0-1)}{49m_0}.
\]
For even $d$ we have $4\mid m_0$, so
$3d\epsilon^2\le4$ forces $d\le21$.
At $d=8,12$ every prime divisor of $d$ divides
$m_0$. Thus $16m_0(m_0-1)\in d\Z^2$ forces $m_0-1$
to be a square, impossible modulo four.
For odd $d$ the bound $3d\epsilon^2\le1$ gives
$d=5$ and $m_0\le5$, hence $m_0=5$ since $d\mid7m_0$.
Now $fg=245$ gives two dyadic unit codegrees.
By dyadic isolation and rotation the two indicator
entries $u/f,v/g$ are a permutation of $1/f,1/g$,
contrary to $\theta>w$. This proves $j=2$.
\end{proof}
\section{A bound for the two signed sextic columns}
\label{sec:sixcolumns}

\begin{theorem}\label{thm:sixcolumns}
In the nonpositive alternative of
Theorem~\ref{thm:sexeven} the two signed
complementary codegrees satisfy
\[
                 \min(f,g)<20,\qquad\max(f,g)<1600 .
\]
\end{theorem}

\subsection{A test with unequal weights}
Keep the notation of Section~\ref{sec:sixpair} with
$j=2$ and $f\le g$. Write $\lambda$ for the real
quadratic Fourier coefficient of $q+y$. Put
\[
       M=\frac1{13}
       \left(\sqrt{363/b}+
       \begin{cases}
            \sqrt{363/a}& d\text{ odd},\\
            2\sqrt{181/a}& d\text{ even}.
       \end{cases}\right)
\]
We claim
\begin{align}
   &t+Q\le -\lambda+M+.0002,\qquad
                   |\lambda|\le2/\sqrt d,\label{eq:sixM}\\
   &\lambda^2+3(\epsilon+\delta)^2\le4/d
                         \qquad(f,g\notin\Q).\label{eq:sixu}
\end{align}
For the first inequality take weights $15,11$
on $q_0,q_2$ and $11,15$ on $y_0,y_2$, allowing
both pairs to be reversed simultaneously.
Invert as in \eqref{eq:sixpairdist}. The quadratic
coefficient has multiplier $26$. In the cubic
and primitive modes choose the order of the weights
as follows. Write $\omega=\exp(2\pi i/3)$ and use
a cubic character with phase $\omega$ at two.
The multiplier of $q$ is to be $15+11\bar\omega$
up to a unit scalar, and that of $y$ is then
$11+15\bar\omega$ with the same scalar. Their
squared moduli are $181$ and the squared moduli
of their sum and difference after applying the
phase to the latter are $361,363$. On passing
to the product character with the quadratic,
the multipliers are unchanged and at odd conductor
the phase changes sign. Thus \eqref{eq:o8modes}
gives the indicated costs, counting both conjugate
modes. The error from \eqref{eq:sixpairerror}
after weighting is less than $.0002$.

For the other bounds project
$2S+ST^2S$ on the alternating source of
Lemma~\ref{lem:sixpairmode}. Its component on the
same line is $\lambda$. At an irrational pair
retain the other line as well. The compression
has norm at most $2/\sqrt d$ by
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, since at odd $d$ the phase
is $-1$.

From the twelve conductor pairs we get
\[
 \begin{aligned}
  t+Q&<1.697,\qquad t+Q<1.603\quad\text{if }(d,b)\ne(5,7),\\
  M+.0002+4/\sqrt{3d}&<1.835 .
 \end{aligned}
\]
As $2t-1\le Q$, this proves $w>.101$, so $f<20$.
For an irrational pair \eqref{eq:sixu} gives
\[
    2-2(1+v)/g=t+Q+\epsilon+\delta
          \le M+.0002+4/\sqrt{3d}<1.835 .
\]
This excludes $g\ge1600$ by $|v|\le\sqrt{8g}$.

\subsection{A large rational codegree}

Suppose henceforth $g\ge1600$. Thus $f,g$ are
integers and $7\le f\le9$. The two characters
are rational by the distinct codegrees. Denote
their signed labels by $A,B$. Put $C,V,X$ as in
Section~\ref{sec:cubicordinary}, now with the
six signed dimension positions and the two rational
positions. The proofs of Lemmas~\ref{lem:ccgram}
and~\ref{lem:cmblocks}, and of \eqref{eq:cmmom},
apply unchanged, using the rational characters for
the two columns. In particular $C,V$ are symmetric
on these real coordinates, with row sums one, and
\[
                 I+V-2C\succeq0,\qquad I-V\succeq0 .
\]
We have
\begin{equation}\label{eq:sixeff}
       (1+u)/f+(1+v)/g>.303,\qquad
                   (1+v)/g<.072 .
\end{equation}
An odd $f$ gives $u=1$ by dyadic isolation,
excluding nine and requiring $(d,b)=(5,7)$ at seven.

At seven, over a sufficiently large unramified
base the seven-axis must pair with one of the
two dimension factors of degree three, by the
argument of Corollary~\ref{cor:sixsimpleprime}.
Thus $7C_{AA}=4$, by the sum on this block in
Lemma~\ref{lem:q5local}, and $7C_{BA}=-3$. The
$A$-columns of $C,V$ agree by the same lemma.
The $B$ diagonal of $I+V-2C$ is therefore
$6(2-v)/g-3/7$. Its nonnegativity contradicts
\eqref{eq:sixeff}.

Thus $f=8$. We have $u=2$ by \eqref{eq:sixeff},
parity and $6u^2\le64$. Since $Q\ge2t-1$ also
$v\le2$. Consequently $t+Q\ge1.625-3/g>1.603$,
so
\begin{equation}\label{eq:sixlargefield}
                 (d,b)=(5,7),\qquad t>.874 .
\end{equation}

\paragraph{The two columns of the eight.}
Write the $A$-columns of $8C,8V$ as
\[
       (1^6,2-r,r),\qquad (2^6,-4-l,l)
                 \qquad (r,l\in\Z),
\]
using exponents for repetitions. Put $e=v_2(E)$.
We have $e\ge3$ and $v_2(g)\le e$. More precisely
\begin{equation}\label{eq:sixeight}
       r\equiv [e=3]\equiv[v_2(g)=e]\pmod2 .
\end{equation}
Indeed the central label $A$ has codegree sixteen
upstairs and lies in the principal geometric block
at two by Corollary~\ref{li:support}. Hence its evaluations
on the forgotten induction objects, equivalently the
central character values $S_{A,Y}/S_{A,1}$, reduce
to their dimensions. Take $Y=A,B$. The integrality
of $E/8,E/g$ gives the claimed parities.

All eight signed positions have a common dyadic
residue. Indeed the determinant formula gives
$3+v_2(g)$ even, since $K$ is unramified and $E$
has invariant ideal. Thus $g$ is even. By
Lemma~\ref{lem:pureprime} every dimension block
must meet one of the two rational rows. Two is
inert and the rational rows are fixed by Frobenius.
Hence all six positions lie together, and neither
even rational row can be isolated. It follows that
$l$ is even. For clarity, apply
Lemma~\ref{lem:signedsquare} at $A$. A monogenic
signed block would require derivative valuation at
least seven at the rational axis since all eight
positions are unramified, contrary to valuation
three. The square in the ordinary order is therefore
divisible by four. The extra factor of two in the
proof of Lemma~\ref{lem:signedextra} applies at $B$,
as in Section~\ref{sec:cubiccolumns}.

The $B$ diagonal of $I-V$ gives
$l\ge-48v/g>-1$. On $A,B$ the matrix $I+V-2C$
is
\[
     \frac{2r-l}{8}
        \begin{pmatrix}1&-1\\-1&1\end{pmatrix}
       +\begin{pmatrix}0&0\\0&6(2-v)/g\end{pmatrix}.
\]
Hence $0\le l\le 2r$. At $A$ the two-power
estimate $I+2C+V\succeq4X^{\mathsf T}X$
gives $2r+l\le4$, since the column of $X$ sums to
one and its squared length is at least $1/8$.
This leaves
\[
                    (r,l)=(0,0),(2,0),(1,0),(1,2).
\]

\paragraph{The two even values of $r$.}
If $r=0$ or $2$, the squared length of the signed
image of $FA$ gives
\[
       64\mid\Tr E+8(2-r)^2+gr^2
\]
as in \eqref{eq:cctrace}. The unit $a_0=E/2^e$ at two
reduces to one. Indeed the simultaneous induction
units $E/i(E)$ reduce to one by the common residue
with the rational rows, so Frobenius fixes the
reduction of $a_0$. Hence $\Tr a_0$ is even.
We have $e>3$ and $v_2(g)<e$ by \eqref{eq:sixeight}.
If $e=4$, then $v_2(g)=3$ by parity and
Corollary~\ref{cor:sixsimpleprime}. The divisibility
above gives $\Tr a_0\equiv2\bmod4$ in either case.
But $a_0^{-1}\equiv a_0\bmod4$ and
\[
           \Tr(a_0^{-1})=16t=14-16/g\equiv0\bmod4,
\]
a contradiction. Thus $e\ge5$, excluding $r=0$
by the same divisibility.

At $r=2$ we have equality in the squared length
bound for $X$, so every entry of its $A$-column
equals $1/8$. Write $F,G$ for the two ordinary
complementary codegrees. The principal congruence
at $A$ applied to these two ordinary labels gives
$E/F\equiv E/G\equiv1$ in dyadic residue.
Hence $FG\ge 2^{2e}\ge1024$, since the product is
a rational integer. On the other hand
$1/F+1/G=1-s\ge 1-t>1/8$ by simultaneous induction
at the two rational signed rows. Thus
\[
                      (1/F-1/G)^2>3/256 .
\]
Now use Corollary~\ref{li:dyadic} on the quadratic mode.
The two ordinary complementary positions contribute
$3(1/F-1/G)^2$ to the ordinary projection energy
$\mathcal O$. Indeed the pair must be irrational,
since both rational codegrees would be at least
$32$, and then the generator exchanges them.
Since the quadratic phase at two is $-1$,
\[
 |\lambda|\le\frac2{\sqrt5}(1-5\mathcal O)
 \le\frac2{\sqrt5}\left(1-15(1/F-1/G)^2\right).
\]
This improves the upper bound in \eqref{eq:sixM}
to $1.697-90/(256\sqrt5)<1.54$, impossible.

\paragraph{The case $r=1,l=0$.}
Here $e=3$ and $g=8m$ with $m$ odd.
Work over $\Z_2$ in the signed order $L$ in
$M_0=O\oplus\Z_2^2$, where $O$ is the unramified
sextic ring of integers. With $w_0=8/E=1+2b_0$
the unit coefficient satisfies
\[
     8\tau(x,h,k)=\Tr(w_0 x)+h+k/m .
\]
The signed image of $FA$ has entries $(1/w_0,1,m)$.
The signed second rotation class $\nu^A$ for $A$
has entries $(E/4,-4,0)$, retaining one of the
opposite lift coefficients as in
Lemma~\ref{lem:ccgram}. These coefficients are
all odd. Indeed the difference from the vacuum
indicator at $X$ reduces to $\tau((FA-1)X^2)$
modulo two by the two rotation spaces.
Here is the parity argument, also useful for
other columns. The space
\[
      W=\{z\bmod 2M_0:2z\in L\}
\]
is totally isotropic for the sum of the three
residue trace pairings, by integrality of
$\tau$ on products. Write $FA-1=2Z$,
$X=a+2Y$ in $M_0$, with $a=0$ or $1$.
Then $\bar Z,\bar Y$ belong to $W$, and
the coordinatewise square root of $\bar Z$
belongs to $W$ as well. Indeed the first
coordinate of $\bar Z$ is $\bar b_0$, and
$(\sigma^i\bar b_0-\bar b_0,0,0)$ belongs to
$W$ for every Frobenius power, by subtracting
one from a simultaneous unit and dividing by
two. This works for any odd last two entries
of $FA$, as they are rational.
Thus $\bar Z$ pairs to zero with $\bar Y^2$
by Frobenius invariance of the trace, and
also with $\bar Y$. Since $\tau(FA-1)=0$,
this proves
\[
       \tau((FA-1)X^2)=8\tau(Z(Y^2+aY))\equiv0\bmod2 ,
\]
using the displayed formula for $8\tau$
on $M_0$.
Consequently
\[
  \Tr E/16+2=\|\nu^A\|^2\equiv0\bmod8,\qquad
            \Tr E/8+1+m=8\|FA\|^2\equiv0\bmod8
\]
in the signed order. Hence $m\equiv3\bmod8$.

The space $W$ contains the reduction of $(FA-1)/2$, whose
last two coordinates are $0,1$. Since the reduction
of the unit also lies in $W$, the vector $(1,0,0)$
cannot belong to it. But all
$(\sigma^i\bar b_0-\bar b_0,0,0)$ belong to $W$,
by subtracting the unit from the simultaneous
induction units with first entry $E/\sigma^i(E)$.
Here $\sigma$ is Frobenius and bars mean reduction.
Sum over the six translates. The first coordinate
is one since
\[
             \Tr b_0=(8t-6)/2=(1-1/m)/2
\]
is odd. This contradiction excludes the case.

\subsection{The dyadic action at equality}

It remains to exclude $r=1,l=2$. We have $e=3$.
Write $I_T^-$ for the sum of the eight signed minus
induction vectors. The $A$-column of $V$ now has
squared norm one. Thus on the full space
\[
            ST^2S A^-= I_T^-/4-A^-,
\]
since taking the real projection has retained
the full norm. The two sign vectors $A^\pm$ are
self-dual. Applying $S^{-1}$ shows that $S A^-$
off the induction labels and their $J$-translates
is supported on twists of square $-1$.
For $A^+$, the real second twist moment on $S A^+$
is $V_{AA}=-3/4$ by the proof of
\eqref{eq:cmmom}. Its mass on ordinary minus
induction is at least $1/8$. Equality is forced,
and outside these positions the twists again
have square $-1$.

The full column of $S$ at $A$ has support exactly
the principal geometric block of the center at two.
Indeed the column equals that of $S_2$ by isolation
at all odd primes. For the converse use the unit
$E/8$ in the principal congruence, as in the proof
of Lemma~\ref{lem:q5trivial}. Thus this block has
only dyadic twists, and the part of twist square
one is contained in induction and its $J$-translate.
In particular it contains the six signed dimension
labels and their $J$-translates, by the nonzero
entries of $C$.

For $k=1,\ldots,5$ use the unit Fourier vector
$z_k$ on the six signed minus dimension positions,
with frequency $k$ modulo six. All five
$\widehat q_k$ are nonzero. Indeed $q_0+q_2<2^{-31}$
and Fourier inversion would otherwise give
\[
     t<10^{-6}+
       \frac{[\widehat q_3\ne0]}{\sqrt5}
       +\frac{[\widehat q_2\ne0]}{\sqrt7}
       +\frac{[\widehat q_1\ne0]}{\sqrt{35}} .
\]
Any two terms sum to less than $.83$, contrary to
\eqref{eq:sixlargefield}.

We claim
\begin{equation}\label{eq:sixsigns}
   S_2 z_k=\lambda_k z_k,\qquad
   \lambda_k=\pm1,\qquad
   \lambda_k=1\quad\text{if }\widehat p_k\ne0 .
\end{equation}
The projection of $S_2z_k$ onto $T_2^2=1$ is on
the line of $z_k$. Indeed $S_2$ preserves the
signed minus space, preserves the principal block
and commutes with the odd diagonal group, which
gives all the characters of $K$. There is just one
such line on the signed induction pairs since $A,B$
are rational.
As in the proof of Lemma~\ref{lem:q5trivial} write
$E_1$ for the projection onto the kernel invariants
at level two. Then
\[
             S_2 E_1z_k=\operatorname{proj}_{T_2^2=1}S_2z_k .
\]
The same lower unipotent average works here:
$z_k$ is fixed by the even upper unipotents and
the dyadic diagonals. This projection is nonzero
since $\widehat q_k\ne0$ and the $S$-compression
between these types is supported on $E_1$.
As $E_1$ commutes with $S_2$, the line lies on
$E_1$ and is an eigenline. On this level the
dyadic factor is $\mathrm{SL}_2(\F_2)$, so the
sign is real. If it is negative, $S_2 T_2 z_k$
has $T_2$-eigenvalue $-1$, by
$T_2S_2T_2=S_2T_2S_2$. But $T_2 z_k$ is the
corresponding signed plus vector, and the ordinary
minus induction vectors have $T_2$-eigenvalue
one. Thus $\widehat p_k=0$, as claimed.

Now $\lambda_k=\lambda_{6-k}$ by complex conjugation.
The difference between the $(0,0)$ and $(0,3)$
entries of $S_2$ on the six signed minus positions
is
\[
                        (2\lambda_1+\lambda_3)/3 ,
\]
by expansion on the five eigenlines. It is integral
at three by Lemma~\ref{lem:localcolumns} (the
$J$-translates follow by the same argument or the
sign permutation). Thus $\lambda_1=\lambda_3$.
They are both positive, since $p$ generates $K$
and otherwise all odd modes of $p$ vanish.

\paragraph{The last two possibilities.}
On a nonconstant Fourier line the second rotation
has coefficient
\[
             \widehat y_k=\eta_k(2)\lambda_k\widehat q_k .
\]
This is Bruhat away from two and $T_2^2=1$ on
level two. Write $h$ for the shift multiplying
the Fourier coefficients by $\eta_k(2)$. It has
order six by \eqref{eq:sixlargefield}. If
$\lambda_2=1$, inversion gives
\[
              y_i=q_{i+h}+(Q-t)/6 .
\]
At $i=0,2$ this gives two odd positions of $q$
below $.022$, since $Q\ge 2t-1$. On the other
hand $q_4<.275$, by inversion on the even
positions after subtracting the two small ones,
or directly from
$2q_4\le 2(q_0+q_2)+1/\sqrt7+1/\sqrt{35}$.
Every entry of $q$ is less than $.425$ by the
individual Fourier bounds. This contradicts
$t>.874$.

If $\lambda_2=-1$ instead, then
$\lambda_k=-(-1)^k$ on the five modes, so
\[
              y_i=-q_{i+h+3}+(Q+t)/6 .
\]
At one of $i=0,2$ the indicated $q$-position
is again $0$ or $2$, since $h+3$ has order
three. This contradicts \eqref{eq:sixpairT}
and \eqref{eq:sixpairerror}, completing the
proof of Theorem~\ref{thm:sixcolumns}.%

\section{Two signed eights and the cubic mode}
\label{sec:sixeights}

\begin{theorem}\label{thm:sixeights}
In the nonpositive alternative of
Theorem~\ref{thm:sexeven}, if $d$ is odd the
two signed complementary codegrees cannot both
be eight.
\end{theorem}

Suppose $f=g=8$. Here $d=5,13,21$ is $5\bmod8$
and two is inert in the cubic field as well.
The following argument uses both the reduction of
the signed order at two and integrality of the
dyadic modular action at three.

\subsection{The two characters}
Both complementary characters must be rational.
In fact the absolute discriminant of a quadratic
factor would divide $64$, by the conductor formula.
The determinant requires even valuation by
unramifiedness of $K$, leaving just the Gaussian
field. There would be one pair of non-self-dual
simples by counting fixed characters. The imaginary
part of a row would have squared length four by
orthogonality, with just two opposite nonzero
integer coordinates, impossible. Thus duality is
trivial.

Use $A,B,C,V$ as in Section~\ref{sec:sixcolumns}.
We again have just one dyadic block in the signed
order, by Lemma~\ref{lem:pureprime} and the action
of Frobenius. Write $R_A,R_B$ for the integral
character rows. They agree modulo two but differ
modulo four. Indeed their difference has squared
length sixteen. If it were divisible by four it
would have just one nonzero entry, impossible since
all signed simple dimensions are nonzero.
The evaluations $u,v$ are even of modulus at most
three by the column norm. Their difference is
divisible by four since the half-difference of
the character rows has even squared length and
the second indicator is a characteristic vector
for the based pairing. By $t+Q<1.697$ we have
$u+v>0$, hence $u=v=2$.

The $A$-columns of $8C,8V$ have the form
\[
       (1^6,2-r,r),\qquad (2^6,-4-l,l)
\]
and the $B$-columns exchange the last two entries.
The difference of the two signed forgotten objects
is $(2-2r)(R_A-R_B)/8$ in basis coordinates, by
character inversion. This forces $r$ odd. By the
principal congruence as in \eqref{eq:sixeight},
$v_2(E)=3$.

\subsection{The half-differences at two}
Let $O$ be the ring of integers of the unramified
sextic field at two, write $\sigma$ for Frobenius,
and use the signed order $L$ over $\Z_2$, inside
$M=O\oplus\Z_2^2$. Write $\tau$ for its unit
coefficient. As in \eqref{eq:sixeight} we have
\[
 w_0=8/E=1+2b_0,\qquad \Tr w_0=6,\qquad
       8\tau(x,h,k)=\Tr(w_0x)+h+k.
\]
Bars denote reduction. The space
\[
 W=\{z\bmod 2M: 2z\in L\}
       \subset\F_{64}\oplus\F_2^2
\]
is totally isotropic for the sum of the three
residue trace forms, by the pairing $\tau$.
It contains $(1,1,1)$. Its projection onto the
last two coordinates is onto. Indeed $R_A-R_B$
differs from zero modulo four, and one may subtract
a multiple of the unit to make the common residue
zero without changing the difference of the two
evaluations. Therefore
\[
 W_0=\{z:(z,0,0)\in W\}\quad\text{has dimension
 at most two and does not contain }1 .
\]
For the last assertion otherwise $(0,1,1)\in W$,
contradicting isotropy and surjectivity.

All differences $\sigma^i\bar b_0-\bar b_0$
belong to $W_0$ by subtracting the unit from the
forgotten vacuum translates. We claim
\[
                     \bar b_0\in\F_8,\qquad
                \operatorname{Tr}_{8/2}(\bar b_0)=1 ,
\]
where the second trace is on residue fields.
Indeed $z=(1+\sigma^3)\bar b_0$ belongs to
$\F_8$ and has trace zero there since $\Tr b_0=0$.
If nonzero, its translates span the trace-zero
plane of $\F_8$ and hence all of $W_0$. But then
applying $1+\sigma^3$ to
$(1+\sigma)\bar b_0\in W_0$ gives
$(1+\sigma)z=0$, impossible.

By the determinant, $N(w_0)\equiv5\bmod8$ since
$\Delta$ is five modulo eight and $fg$ is a square.
Expanding with $\Tr b_0=0$ gives
\[
 N(w_0)\equiv 1-2\Tr(b_0^2)\pmod8,\qquad
          \Tr(b_0^2)\equiv2\bmod4 .
\]
Lift $\bar b_0$ to the unramified cubic subfield
to compute the last trace modulo four. This proves
the claim. We also have
\begin{equation}\label{eq:sixeighttrace}
 \Tr(1/w_0)\equiv 6+4\Tr(b_0^2)-8\Tr(b_0^3)
                              \equiv14\pmod{16}.
\end{equation}

The signed image of $FA$ has evaluations
$(1/w_0,2-r,r)$. Subtracting the unit gives
\[
       (\bar b_0,c,c)\in W,\qquad c=(r-1)/2\bmod2 .
\]
Here $c=1$. Otherwise $\bar b_0$ and all its
translates belong to $W_0$, giving one by the
cubic trace. Thus $r\equiv3\bmod4$.

Let $\nu^A$ denote the signed class giving the
second rotation column, with one of the two opposite
lift coefficients retained as in
Lemma~\ref{lem:ccgram}. Let $\nu$ be the class for
the vacuum. Then $\nu^A\equiv\nu\bmod2L$. Indeed
at a basis element $X$ the coefficient difference
reduces to $\tau((FA-1)X^2)$ by the rotation on
the two corresponding spaces, with all classes
taken in the signed order. Apply the parity argument for $r=1,l=0$
in Section~\ref{sec:sixcolumns}. The first
entry of $FA$ is $1/w_0$, its last two entries
are odd, and the half-differences of the translated
units give all the required Frobenius differences. Thus the eight
coefficients of $\nu^A$ are odd, and
\[
 0\equiv\|\nu^A\|^2=
             \Tr E/16+\frac{(-4-l)^2+l^2}8 \pmod8 .
\]
Here $\Tr E/16\equiv7\bmod8$ by
\eqref{eq:sixeighttrace}. Since $24+(-4-l)^2+l^2
\le64$ we get $l=-2$. Also $6+(2-r)^2+r^2\le64$,
so $r=-1,3$ by the congruence just proved. On
$(A^--B^-)/\sqrt2$ the $C,V$ entries are therefore
$\pm1/2,0$.

\subsection{The size of the extra support}
Let $Y$ be any central simple and write the signed
evaluations of $FY$ as $(x,h,k)$. We have
\begin{equation}\label{eq:sixmodfour}
                         h\equiv k\bmod4 .
\end{equation}
To see this write $w_0x=a+2c'$ with $a=0,1$.
All differences $\sigma^i\bar c'-\bar c'$ belong
to $W_0$. Indeed apply the Galois action to the
$S$-column of $Y$, obtaining another column up to
sign. On the induction positions the normalized
entries, multiplied by sixteen, are $w_0x$ with
its translates and the two integers $h,k$. Taking
the differences of the corresponding signed
classes proves the assertion. Summing the six
differences gives $\operatorname{Tr}_{64/2}(\bar c')$,
which must be zero since $1\notin W_0$.
The residue trace of $(x-a)/2$ is the same since
$\Tr b_0=0$. Apply isotropy of $W$ to the
half-difference of $FY$ and $a$ times the unit.
This gives \eqref{eq:sixmodfour}.

The vector $u_+=(A^-+B^-)/\sqrt2$ has
second moment $-1/2$ on its $S$-image, and the
mass on induction pairs is already $1/4$ by the
two $C$-columns. Thus off those pairs it is
supported on twists of square $-1$. As in
Section~\ref{sec:sixcolumns} the support of the
individual full column of $A$ is the whole
principal block, since $E/8$ is a unit at two.
Take a signed label $Y$ there of twist square
one, off induction and its $J$-translate. Then
\[
                 h=16S_{A,Y}=-16S_{B,Y}=-k\ne0 .
\]
In particular $|h|\ge2$ by \eqref{eq:sixmodfour}.
On $(A^--B^-)/\sqrt2$ the mass of its $S$-image
on twists of square one is at most $1/2$ by
the second moment zero. The induction part
already uses $1/4$. Each extra pair $Y,JY$ uses
$2(h/8)^2\ge1/8$. Thus there are at most two
extra pairs.

\subsection{A denominator of three}
On the six signed minus dimension positions let
$M_2$ be the compression of $S_2$. It is circulant
since the diagonal action away from two commutes
with $S_2$ and gives all the translates. As in
\eqref{eq:sixsigns} consider the Fourier vector
$z_2$ of order three. The extra pairs cannot
contribute to $S_2 z_2$ since a signed permutation
of at most two pairs has no eigenvalue of order
three. The signed minus line on each such pair is
indeed preserved up to permutation and sign, since
the odd diagonal group commutes with $J$ and
preserves the principal block and the induction
pairs.

The corresponding coefficient $\widehat q_2$
is nonzero. Otherwise inversion on $0,2$ would
give $t<1/\sqrt5+1/\sqrt{21}+10^{-6}$, impossible
at $t=3/4$. Indeed the primitive conductor is
at least $21$ except in the pair $(13,13)$, where
the sum of the two bounds is
$2/\sqrt{13}<1/\sqrt5+1/\sqrt{21}$.
The level-two argument of
\eqref{eq:sixsigns} now gives eigenvalue
$\lambda_2=\lambda_4=\pm1$ for $M_2$.

On the constant line the eigenvalue is $3/4$.
Indeed the full signed minus sum is fixed by
$S_2$ by block invariance. Subtract $A^-+B^-$,
whose image under $S_2$ equals its $S$-image
by isolation at odd primes. It follows by Fourier
inversion that
\[
              (M_2)_{00}+(M_2)_{03}
                       =\frac{3/4+2\lambda_2}{3}.
\]
This contradicts integrality at three by
Lemma~\ref{lem:localcolumns}. Theorem~\ref{thm:sixeights}
follows.%

\section{An irrational pair at odd quadratic discriminant}
\label{sec:sixgold}

\begin{theorem}\label{thm:sixgold}
In the nonpositive alternative of Theorem~\ref{thm:sexeven}
at odd $d$, both signed supplementary codegrees are rational.
\end{theorem}

Suppose they are irrational, say $f<g$ at labels $A,B$.
First eliminate $d=13,21$. At those discriminants
$r=f/g+g/f-2$ is at least nine and three respectively
by $r(r+4)\in d\Z^2$. Thus $w=1/f+1/g\le1/\sqrt{27}$
by Lemma~\ref{lem:sixpairmode}, since
$\epsilon^2=rw^2/(r+4)$. But $2-3w\le t+Q<1.37$
by \eqref{eq:sixM} for the two conductor pairs.
Hence $d=5$.

The character field of the two rows is $H=\Q(\sqrt5)$, since the two
characters must form one pair and already have codegrees
generating $H$. In particular all the signed rows are
real, so all simples are self-dual. Recall that $t=1-w\ge2/3$.

\subsection{Two dyadic restrictions}

If both codegrees are units at two, dyadic isolation
gives $Q=t$ and the two matching ordinary codegrees
are again $f,g$ by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.
Apply Corollary~\ref{li:dyadic} on the quadratic mode
as in Section~\ref{sec:sixcolumns}. Thus
\begin{equation}\label{eq:sixgoldiso}
           2-2w+6\sqrt5\,\epsilon^2 <1.697 ,
\end{equation}
with $1.603$ on the right for $b\ne7$.
Since $\epsilon^2=rw^2/(r+4)$, already $r\ge5$
is impossible by completing the square.
The only smaller value with $r(r+4)\in5\Z^2$ is
$r=1$. Then $w=1/k$ with $k$ odd, $k\ge3$.
At $k\ge5$ the left side exceeds $1.70$.
At $k=3$ we require $b=7$ and $f,g=3(5\mp\sqrt5)/2$.

We record the obstruction at three that rules this
out and will be used again. In the field with
$(d,b)=(5,7)$ three is unramified and inert. If
both supplementary codegrees have valuation one
at three, work over a sufficiently large unramified
base. Each supplementary axis has conductor the
maximal ideal. Thus each has just one partner by
Proposition~\ref{li:conductor}. A dimension position cannot
be that partner, since the square of Frobenius fixes
the two axes and has no fixed dimension position.
Consequently $w$ is integral at three by taking
the unit coefficient of the idempotent on the two
axes. This excludes $k=3$.

Suppose now that the two codegrees are even at two.
They have equal valuation there. We claim that
$A,B$ have the same residue character. Otherwise
each must meet a dimension position, by integrality
of the local mass. Two is inert in $K$ and Frobenius
exchanges $A,B$. Hence the two blocks consist of
alternate triples of dimension positions, each
with one of $A,B$. Subtract the two second-indicator
identities in Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. The
inverse Frobenius exchanges the two masses, so
\[
                   \lambda=\pm(\epsilon+\delta).
\]
By \eqref{eq:sixu}, $|\lambda|\le1/\sqrt5$.
But \eqref{eq:sixM} would now give
\[
 \frac54\le t+Q\le
  \frac1{\sqrt5}+\frac{\sqrt{363}}{13}
             \left(\frac1{\sqrt7}+\frac1{\sqrt{35}}\right)
                +.0002<1.2491 .
\]
This proves the claim.

On the two rows a simultaneous induction unit takes
the values $f/g,g/f$. Their common reduction must
be one, so $r$ is even. Also every entry of either
row belongs to $\Z[\sqrt5]$, since the common
residue is fixed by Frobenius.

\subsection{An orthogonal choice of weights}

The estimate for an irrational pair in
Section~\ref{sec:sixcolumns} gives $g<1200$, since
$2/1200+2\sqrt{8/1200}<.165$. If $r\ge320$, then
$w\le\sqrt{(r+4)/(15r)}$ by Lemma~\ref{lem:sixpairmode},
giving $g>(r+2)/w>1200$. Among the positive even
$r<320$ with $r(r+4)\in5\Z^2$ only $16$ occurs.
Thus
\[
 f=k(5-2\sqrt5),\quad g=k(5+2\sqrt5),\quad
              w=2/k,\qquad \epsilon=4/(k\sqrt5)
\]
for an even integer $k$. By $w>.101$ and
$3\epsilon^2\le1/5$ the choices are $8,10,12,14,16,18$.

Write $q_*=\widehat q_3$, $y_*=\widehat y_3$
for the two alternating coefficients. Then
\begin{align}
 q_*^2+3\epsilon^2&\le1/5,\qquad
             y_*^2+3\delta^2\le1/5,\label{eq:sixgoldquad}\\
 t+\frac{13}{24}Q
     &\le -q_*-\frac{13}{24}y_*+
       \frac76\left(\frac1{\sqrt b}
                    +\frac1{\sqrt{5b}}\right)+.0001 .
                                          \label{eq:sixgoldtest}
\end{align}
For the first line apply the projection bound for $S$
on the signed minus space and the compression of the
second rotation on the twist-one space as in
Lemma~\ref{lem:sixpairmode}. For the second line use
weights $13,11$ on $q_0,q_2$ and $5,8$ on $y_0,y_2$,
reversing both pairs if necessary. As in
Section~\ref{sec:sixcolumns} choose the cubic phase
$\omega$ at two. The coefficients
$13+11\bar\omega$ and $\omega(5+8\bar\omega)$
are perpendicular, of squared lengths $147,49$.
Thus either sign gives modulus $14$, as needed
for both the cubic and the primitive character.
Use \eqref{eq:o8modes} and divide by $24$.
The terms at $0,2$ cost less than $.0001$ by
$|y_i|\le\sqrt{8q_i}$.

If $k\equiv2\bmod4$, the two supplementary rows
form a separate dyadic block. Indeed the projection
of the signed order onto $H$ at two is contained
in $\Z_2+2\mathcal O_H$ and contains $2\mathcal O_H$
already on that factor alone, by the conductor formula.
This projected order is self-dual for the trace pairing
with weight $1/f$, since its index is two and the norm
of $f$ has valuation two. Hence it splits off by
unimodularity. The block identity gives $Q=t$.

For an explicit comparison put
\[
 B_k=1-2/k-\sqrt{(1-48/k^2)/5}
      +\frac{13}{24}(Q_{\min}-1/\sqrt5),
 \qquad
 Q_{\min}=\begin{cases}
          1-2/k&k\equiv2\bmod4,\\
          1-4/k&4\mid k .
          \end{cases}
\]
By \eqref{eq:sixgoldquad}--\eqref{eq:sixgoldtest},
$B_k\le 7(1+1/\sqrt5)/(6\sqrt b)+.0001$.
Direct substitution leaves just
\[
                      (k,b)=(8,7),(8,9),(12,7),(16,7).
\]
At $k=12$ the obstruction at three applies since
$w=1/6$.

\subsection{Using the other end of the quadratic column}

Let $z$ be the alternating unit vector on the six
signed minus dimension positions and let
$x=(A^--B^-)/\sqrt2$. In this order the compression
of $S$ on the two lines is
\[
        \begin{pmatrix}
                q_* & \sqrt3\,\epsilon\\
                \sqrt3\,\epsilon & L
        \end{pmatrix},\qquad
           \left\|\begin{pmatrix}
                q_* & \sqrt3\,\epsilon\\
                \sqrt3\,\epsilon & L
           \end{pmatrix}\right\|\le 1/\sqrt5 .
\]
The sign follows by taking the positive term of
$z$ at the vacuum. Use Lemma~\ref{li:projection}
with upper parameter two. By Galois conjugation
$C_{BB}=C_{AA}$ and $C_{AB}$ is its conjugate in
$H$. Thus $C_{AA}+C_{AB}=1-6/k$, $C_{AA}-C_{AB}=L$.
Writing $L=j\sqrt5/(10k)$ with $j$ rational gives
\begin{equation}\label{eq:sixgoldj}
 \chi_A(FA)=f C_{AA}
       =\frac{5(k-6)-j}2+
                    (6-k+j/4)\sqrt5 .
\end{equation}
In particular $4\mid j$ by the residue claim.

At $k=16$ the squared length in the signed order of
$FA+FB$ is
\[
        \frac{\Tr E}{64}+\frac{125}2 .
\]
Indeed its entries are $E_i/8,5f/8,5g/8$.
Thus $\Tr E\equiv32\bmod64$. Put $e=v_2(E)\ge4$.
The simultaneous units show that $E/2^e$ reduces
to one at two. To see this, the two supplementary
positions must meet the dimension positions if
$Q\ne t$, by the block identity. Here
\eqref{eq:sixgoldtest} and \eqref{eq:sixgoldquad}
exclude $Q=t$. By inertness we have one block
and all the ratios $E/\sigma(E)$ reduce to one.
In particular $\Tr(E/2^e)$ is even, so $e=4$.
Since $E/f$ is a unit, \eqref{eq:sixgoldj} is odd
in residue and $8\mid j$. The norm of the second
column gives $j\le24$. The lower spectral bound
therefore gives
\[
 -q_*\le\frac1{\sqrt5}
       -\frac{3\epsilon^2}{1/\sqrt5+24\sqrt5/160}
             <.3993 .
\]
Yet \eqref{eq:sixgoldtest} with $Q\ge3/4$
and $|y_*|\le1/\sqrt5$ gives $-q_*>.4007$.

\subsection{Equality at eight}

Finally take $k=8$. Here $Q=1/2$. Indeed write the
character row as $s_0+t_0\sqrt5$ with integral vectors,
using lifts of positive second indicator. Orthogonality
to the conjugate and the squared length give
$\|s_0\|^2=20,\|t_0\|^2=4$. Thus both coefficients
of $u$ are even, making $\theta=u/f+v/g$ a multiple
of $1/2$. The bounds $Q\ge1/2$ and
\eqref{eq:sixgoldtest} exclude every other value.
Once more the signed order has a single dyadic block.

Inversion for $q_0+q_2$ gives
\[
       -q_*\ge3/4-1/\sqrt7-1/\sqrt{35}-10^{-6}>.20 .
\]
The lower spectral bound then requires
$L>.112$. Since $4\mid j$ the second column
bound gives $j=8$ and equality in
$L^2+3\epsilon^2\le1/5$. Thus all of the projection
of $Sx$ onto twist square one lies on the signed
induction pairs. Furthermore $\chi_A(FA)=1$ by
\eqref{eq:sixgoldj}, so the value $E/f$ is a
dyadic unit.

Put $v_0=A^-+B^-$. On the full space one has
\[
                    ST^2S v_0=I_T^-/2-v_0 ,
\]
using the notation of Section~\ref{sec:sixcolumns}.
Indeed the six projected entries equal $\theta=1/2$,
and the other two are both $1-3\theta=-1/2$
by symmetry, conjugation and the row sums.
These entries account for the whole squared norm
two. Hence $Sv_0$ off induction pairs is supported
on twists of square $-1$. Together with the result
for $x$, this shows that $SA^-$ vanishes at every
extra signed pair of twist square one.

All six signed dimension positions are in the
principal geometric block of the center at two,
by the common character residue and the formula
for $S_{Y,A}/S_{1,A}$ as a forgotten character.
This block has only twists of two-power order.
There can be no additional signed positions there
at twist square one. Indeed $S_{A,Y}/S_{1,Y}$
reduces to $E/f$, a unit, whereas on these positions
the signed minus calculation gives $S_{A,Y}=0$.

Now $S_2v_0=Sv_0$. At five the supplementary
quadratic factor has conductor the whole maximal
order, since $v_5(f)=1/2$ and the different has
the same valuation. Thus the pair is a block and
its sum is fixed by the local group. All other
odd primes give isolation. Arguing as at the end of
Section~\ref{sec:sixeights}, the compression of $S_2$
on the six minus dimension positions has constant
coefficient $3/4$ and coefficient $\pm1$ in the two
cubic modes. In fact the difference of $A,B$ has
quadratic type, so cannot contribute to the latter.
The cubic Fourier coefficient of $q$ is nonzero,
since otherwise $3/4<1/\sqrt5+1/\sqrt{35}+10^{-6}$.
Again $(3/4\pm2)/3$ would have to be integral at
three. This contradiction proves Theorem~\ref{thm:sixgold}.%

\section{The even quadratic discriminants in degree six}
\label{sec:sixirr}

\begin{theorem}\label{thm:sixirr}
In the nonpositive alternative of Theorem~\ref{thm:sexeven},
if the two signed supplementary codegrees are irrational,
then
\[
 d=8,\qquad b=7,9,\qquad
 f,g=8(2\mp\sqrt2),\qquad u,v=4\mp2\sqrt2 .
\]
\end{theorem}

\subsection{The scalar tests}

By Theorem~\ref{thm:sixgold} we can take $d$ even.
Write $m=d/4$ and $H=\Q(\sqrt m)$.
The signed supplementary character rows are conjugate
over $H$, since their codegrees are distinct and
generate that field. Use the notation
\[
 f=p-z\sqrt m,\quad g=p+z\sqrt m,\qquad
 u=a+c\sqrt m,\quad v=a-c\sqrt m
\]
with integers $p,z,a,c$. Here $z>0$. The two rows
can be written $s_0\pm\sqrt m\,t_0$ with integral
vectors. All simples are self-dual. Choosing the
lifts of positive second indicator gives
\[
 \begin{array}{lll}
  \|s_0\|^2=p/2,& \|t_0\|^2=p/(2m),&
                                s_0\cdot t_0=-z/2,\\
   a\equiv p/2\bmod2,& c\equiv p/(2m)\bmod2,&
                   a^2\le4p,\quad mc^2\le4p .
 \end{array}
\]
Indeed use the two squared lengths and the
orthogonality of the conjugate rows.

As in Section~\ref{sec:sixgold}, $g<1200$.
Use positive integers $r<1200$ satisfying
$r(r+4)=dh^2$, write $r+4=BC^2$ with $B$
squarefree, and set
\[
        n=fg=B k^2,\quad w=C/k,\quad
                2p=BCk,\quad z=hk/C .
\]
Here $r=g/f+f/g-2<g$ by $f>1$.
Use $1\le k<10C$, $w>.101$, $n\ge36$ and
the lower bound for $t$ of Lemma~\ref{lem:sexmass}.
For the six conductor pairs in order
\[
 (8,7),(8,9),(12,7),(12,9),(28,7),(56,7)
\]
take the respective upper bounds
$.831,.733,.780,.834,.946,.831$ on $M+.0002$
in \eqref{eq:sixM}. Write $M'$ for this bound.
Keep the entries satisfying
\begin{equation}\label{eq:sixevtest}
 \begin{gathered}
  \max(5/4-t,2-2t,2t-1)\le Q\le1,\qquad
               Q^2/t+u^2/f+v^2/g\le8,\\
  3d(\epsilon+|\delta|)^2\le4,\qquad
          d((t+Q-M')^2+3(\epsilon+\delta)^2)\le4 .
 \end{gathered}
\end{equation}
For the norm bound use the signed second indicator
and Cauchy--Schwarz on the dimension positions.
For the last two inequalities use
Lemma~\ref{lem:sixpairmode} and \eqref{eq:sixu}.
The short loop in \rankfile{checks/sixirr.py}{\texttt{sixirr.py}} gives only
\[
\begin{array}{cc|rrrr}
d& b&r&k&a&c\\\hline
8&7&4&6&2&-1\\
8&7,9&4&8&4&-2\\
8&7&4&12&4&-2\\
8&7&4&12&6&-4\\
8&7&32&28&16&-11\\
8&7&32&32&18&-12
\end{array}
\]
At $k=6,12$ use the obstruction at three from
Section~\ref{sec:sixgold}, since three is again
inert in $K$ and the local mass $2/k$ is not integral.

\subsection{The valuation in the last two rows}

Here $f=k(3-2\sqrt2)$, $w=6/k$. Put $n_0=v_2(k)$.
The signed order has a single dyadic block.
The two supplementary positions lie together by
inertia and must meet some dimension position
since $w$ is not integral at two. Frobenius and
inertia give transitivity on all six such positions.

In fact $v_2(E)=n_0$. This valuation is integral
by the determinant formula. Indeed the discriminants
of the sextic and quadratic factors have respective
valuations nine and three, $v_2(fg)$ is even and
$v_2(N(E))=6v_2(E)$ is therefore even. The residue
of $E/2^{v_2(E)}$ is one by the simultaneous units
and Frobenius. Here $K$ at two is obtained by
adjoining $\sqrt2$ to the unramified cubic extension.
In the basis $1,\sqrt2$ the rational part of
$2^{v_2(E)}/E$ therefore has odd cubic trace.
So $v_2(t)=1-v_2(E)$, proving the assertion.

At $k=28$ each of the four quadratic factors over
a sufficiently large unramified base now has
conductor the maximal ideal, since the different
has exponent three and the codegree has exponent
four. Each projected order is maximal because it
contains this ideal and the base scalars. This
contradicts the single block by Proposition~\ref{li:conductor}.

\subsection{Three traces at thirty-two}

For the rest of the proof let $k=32$. Put
\[
          W=32/E=X+\sqrt2 Y,\qquad
          W^{-1}=E/32=A_0+\sqrt2 B_0 ,
\]
with the four coefficients in the unramified cubic
ring of integers. Write $\Tr_3$ for its trace.
We claim
\begin{equation}\label{eq:sixevW}
         X\equiv A_0\equiv1,\qquad Y\equiv B_0\equiv0
                                                  \pmod2 .
\end{equation}
The first congruences follow from the common residue.
Use $A,B$ for the two supplementary labels.
The signed class $FA+FB$ has values
$3E_i/16,7f/16,7g/16$, since its $C$-column has
value $3/16$ on the six positions and $7/16$
on each of the other two. Hence
\[
  \Tr_3 X=13,\qquad
 \frac{9\Tr E+49(f+g)}{256}\in\Z,\qquad
                 \Tr_3 A_0\equiv1\bmod4.
\]
The middle assertion is the squared length.
Since $X$ is one modulo two, inversion gives
$A_0\equiv X+2Y^2\bmod4$. Thus the reduction of
$Y$ has trace zero.

Let $\sigma$ induce Frobenius on the cubic field
and fix $\sqrt2$. The two simultaneous induction
units with first entries $\sigma^i(W)/W$ for
$i=1,2$ have both supplementary entries one.
Subtract the unit from each and take the unit
coefficient of their product. This gives
\[
    \Tr\left((\sigma W-W)(\sigma^2 W-W)W^{-1}\right)
                               \in32\Z_2 .
\]
Dividing by four and reducing gives
$\Tr_3((\sigma Y-Y)(\sigma^2Y-Y))=0\bmod2$.
Indeed in the rational part only the product of
the two $\sqrt2$-terms survives after dividing
that part by two. If $\bar Y$ were nonzero, the
two differences would be distinct nonzero vectors
in the trace-zero plane of $\F_8$. Their pairing
is one since the trace form there is alternating
and nondegenerate. This proves \eqref{eq:sixevW}.

\subsection{A restriction on a local matrix entry}

Use the \emph{individual} twist-one signed induction
labels in the center of the sphericalization.
Let $z_0$ be the normalized alternating sum of the
six signed dimension labels, and $x_0$ the normalized
difference of $A,B$, with the signs as in
Section~\ref{sec:sixgold}. For the local factors
at two write
\[
            R=2S_2,\qquad V'=S_2T_2^2 S_2 .
\]
We show that
\begin{equation}\label{eq:sixevgrid}
             a_0=\sqrt2\,\langle z_0,(R+V')z_0\rangle
                                       \in\tfrac14\Z .
\end{equation}
Both $A,B$ are fixed by every odd factor by isolation.
The $R,V'$ columns there agree with $2S,ST^2S$,
respectively. Denote the $C$-coefficient on the
difference line by $L$ as in \eqref{eq:sixgoldj},
now with $L\in\sqrt2\Q$. We have
\[
      16L\in\sqrt2\Z,\qquad
       \chi_A(FA-FB)=fL,\quad\chi_B(FA-FB)=-gL.
\]
Indeed $f(7/16+L)/2$ is integral, and
$f/32$ is a unit. On the field factor the
difference $FA-FB$ has value $\epsilon E$ with
$\epsilon=\sqrt2/8$.

Let $P$ be the signed vacuum label. For either
operator $R,V'$ write $m_i$ for the entries of
its $P$-column on the signed dimension labels and
$m_A,m_B$ for the two remaining entries. Then
\[
        m_i=(l_i+\sqrt2 h_i)/32,\qquad
      l_i,h_i\in\Z,\qquad m_{i+3}=\overline{m_i},
\]
where the bar denotes the nontrivial automorphism
of $H$. Moreover, if $Z$ is an integral signed class
and $Z_i,Z_A,Z_B$ denote its evaluations,
\begin{equation}\label{eq:sixevint}
              \sum_i m_i Z_i + m_A Z_A + m_B Z_B
                           \text{ is integral at two}.
\end{equation}

Here are details of these assertions. For $R$ use
Lemma~\ref{lem:localcolumns} and
$S_2=S_*^{-1}S$ where $S_*$ is the odd part.
Its inverse has integral entries at two, so the
column, after multiplying each entry by its
codegree in the signed order, gives the evaluations
of a linear combination of signed forgotten classes
integral at two. This proves \eqref{eq:sixevint}
by the based pairing. The local Galois formula
gives both the field and the exchange of $i,i+3$.

For $V'$ choose $j$ equal to two modulo the dyadic
level and zero modulo the odd level, with $j/2$
odd. On the columns in question $V'=ST^jS$,
since the square of the odd Weyl factor fixes
these labels. Indeed its diagonal at $-1$ acts
trivially on the real cubic field, and the
quadratic character here has conductor eight. By the insertion formula
with insertion $P$, the indicator class has zero
ordinary part, since the lower unipotent of even
parameter preserves the sectors. Its opposite
lift coefficients are algebraic integers in
$\Q(\zeta_{j/2})$. Keeping one coefficient gives
the same assertion for the weighted column, hence
\eqref{eq:sixevint}. The entries are integral away
from two by Theorem~\ref{thm:localintegral}, applied
at every odd prime to the lower unipotent.
They lie in the dyadic cyclotomic field by the
local formula, and in $K(\zeta_{j/2})$ by insertion.
The intersection lies in $H$, and dyadic inertia
exchanges $i,i+3$ by insertion. This proves all
the assertions.

Take $Z=FA-FB$ in \eqref{eq:sixevint}. The
supplementary contribution is zero for $R$ and
$(u-v)L=-24\sqrt2 L$ for $V'$, both integral.
In the six other entries the sum is
\[
       \sum_i (l_i+\sqrt2 h_i)\frac{\sqrt2}8
                                  \,i(W^{-1}).
\]
Pairing $i,i+3$ and using \eqref{eq:sixevW}
gives $h_0+h_1+h_2\equiv0\bmod2$.
The two local matrices commute with the odd
diagonal group which cycles the three positions.
The alternating line coefficient of either is
therefore $2\sqrt2(h_0-h_1+h_2)/32$.
This proves \eqref{eq:sixevgrid}.

\subsection{Removing the odd factors}

On the upper triangular type with character of
conductor eight, compress $\sqrt2(R+V')$ and call
the resulting operator $H_0$. It is a self-adjoint
contraction by Lemma~\ref{li:shell},
since the two terms have disjoint support in
the dyadic levels. For self-adjointness of the
second term use that the two signs in the local
lower unipotent have equal compression for this
even character, as in Lemma~\ref{li:shell}. The compression
of $\sqrt2(2S+ST^2S)$ is $B H_0$, with $B$ the
commuting compressed odd Weyl factor. Its spectrum
is in $[-1/3,1]$ by Bruhat, and $Bx_0=x_0$.
In particular
\[
 \theta_0=\langle z_0,B H_0 z_0\rangle
      =\sqrt2\lambda,\qquad
       |\langle x_0,H_0 z_0\rangle|^2
        =6(\epsilon+\delta)^2=3/16
\]
since $\delta=0$. By \eqref{eq:sixevgrid} we
have $a_0\ge-3/4$, as the nonzero cross entry
excludes $-1$.

On the $B=1$ part use $0\preceq I+H_0\preceq2I$
and Cauchy--Schwarz against $x_0$. On the other
parts use
\[
          1+b h\ge (h-bh)/2\quad
                   (-1/3\le b\le1,\ -1\le h\le1).
\]
Adding gives
\[
          1+\theta_0\ge 3/32+(a_0-\theta_0)/2,
                \qquad \theta_0\ge-41/48 .
\]
Yet \eqref{eq:sixM} gives
$\theta_0\le\sqrt2(.831-23/16)<-.857$.
This proves Theorem~\ref{thm:sixirr}.%

\section{The supplementary pair of discriminant eight}
\label{sec:sixlastirr}

\begin{theorem}\label{thm:sixlastirr}
In the nonpositive alternative of Theorem~\ref{thm:sexeven},
the two signed supplementary codegrees are rational.
\end{theorem}

By Theorem~\ref{thm:sixirr} assume
\[
  f=8(2-\sqrt2),\quad g=8(2+\sqrt2),\quad
  w=1/4,\quad \theta=1/2,\quad
  \epsilon=\sqrt2/8,\quad \delta=0.
\]
In particular $t=3/4$ and $Q=1/2$.
We will use the odd part of the modular action twice.
The cubic mode and the primitive mode see a factor
of norm at most $1/\sqrt b$ there. On the quadratic
mode the odd character is trivial, but we can
improve the norm on a particular matrix entry by
subtracting a scalar.

\subsection{The ordinary sum and the signed valuation}

Keep $A,B$ for the signed pair. Write $X$ for the
ordinary minus by signed plus matrix of $S$.
The second twist moment on $S(A^++B^+)$ is $-1$.
Indeed its squared norm is two and each of the two
row sums on this pair in $V$ equals $1-3\theta$.
Use the indicator formula as in \eqref{eq:cmmom}
on the sum of the conjugate positions. Thus the
mass at twist one is at most $1/2$. But the entries
of $X(A^++B^+)$ sum to two by the full induction
sum, so equality is necessary. Every entry of the
sum column is $1/4$. Reading this at the ordinary
Perron label gives
\begin{equation}\label{eq:sxlmass}
              s=3/4,\qquad
       \frac{\chi_A(L_0)}{f}=\frac18+\frac{m\sqrt2}{16},
                       \qquad m=0,\pm1 .
\end{equation}
Here $L_0$ is the forgotten ordinary Perron label.
Indeed the mixed row on the six signed dimension
positions has sum $s$. The two remaining entries
are positive conjugates by simultaneous induction,
and $16/f=2+\sqrt2$.

The signed order has a single block at two by
inertness in the cubic subfield, inertia in the
quadratic one and the nonintegral mass $w$.
This time $v_2(E)=n+1/2$, $n\ge3$, by the
determinant and $f\mid E$. Put
\[
 E=2^n(2-\sqrt2)(A_0+\sqrt2 B_0),\qquad
 X_0+\sqrt2 Y_0=(A_0+\sqrt2 B_0)^{-1}
\]
at two, with all coefficients in the unramified
cubic ring of integers. We have $X_0\equiv A_0\equiv1$
modulo two, by the simultaneous units and Frobenius.
Set
\[
           T_0=\Tr E/32=2^{n-3}\Tr_3(A_0-B_0).
\]
Now $\Tr_3(X_0+Y_0)=3\cdot 2^{n-3}$ from the value
of $t$. Since $B_0\equiv Y_0\bmod2$, at $n\ge4$
we would have $4\mid T_0$.

Write $L$ for the $C$-coefficient on the normalized
difference of the two supplementary minus positions.
Thus $C_{AA}=(1/4+L)/2$. As $f C_{AA}$ is integral
in $\Z[\sqrt2]$, we have $L=j\sqrt2/8$ with $j$
an integer. The squared signed lengths of $FA+FB$
and $FA-FB$ are respectively
\[
                    2T_0+2,\qquad T_0+j^2 .
\]
Indeed the first class has values $E_i/4,f/4,g/4$
and the second $\epsilon i(E)$ with alternating
signs, $fL,-gL$. The lengths must agree modulo
four, impossible if $4\mid T_0$. Consequently $n=3$.

We will need
\begin{equation}\label{eq:sxlunit}
                         Y_0\equiv0\bmod2 .
\end{equation}
Its residue has trace zero. Let $\sigma$ be the
cubic Frobenius fixing $\sqrt2$. The simultaneous
units for $\sigma,\sigma^2$ minus one are supported
on the field factor. For $i=1,2$ the corresponding
entry is
\[
         \frac{\sigma^i(X_0+\sqrt2 Y_0)}{X_0+\sqrt2 Y_0}-1
                =2a_i+\sqrt2 b_i,\qquad
                 b_i\equiv\sigma^i Y_0-Y_0\bmod2 .
\]
The same formula for the residue of the coefficient
of $\sqrt2$ holds by linearity for sums of these
two differences. For a field entry $x+\sqrt2 y$
its contribution to four times the unit coefficient
is
\[
             \Tr_3((X_0+Y_0)x+(X_0+2Y_0)y).
\]
Applying this to the squares gives
$\Tr_3((1+Y_0)b_i^2)=0\bmod2$. If the residue of
$Y_0$ is nonzero these squares span the trace-zero
plane over $\F_2$, so $Y_0$ is scalar in residue,
impossible. This proves \eqref{eq:sxlunit}.

\subsection{The rational parts of the local columns}

Use $R=2S_2,V'=S_2T_2^2S_2$ as in
Section~\ref{sec:sixirr}. We need their columns
at $P$, and also the column of $R$ at the ordinary
Perron position $O$. Write the entries on the
signed dimension positions as
\begin{equation}\label{eq:sxlgrid}
       m_i=(2l_i+\sqrt2 h_i)/16,\qquad
       l_{i+3}=l_i,\quad h_{i+3}=-h_i,\qquad
                         l_i,h_i\in\Z .
\end{equation}
The weights $i(E)m_i$ and the two analogously
weighted supplementary entries are the evaluations
of an integral signed class over a dyadic splitting
ring. This follows as in \eqref{eq:sixevint}, now
with $v_2(E)=7/2$. The argument for $R$ with source
$O$ is identical, using the symmetry of $S_2$.
For instance the local Weyl word can be written
as an upper, a lower and the same upper unipotent,
each symmetric. On the two supplementary positions
the weighted entries are $1,1$ for the $P$-column
of $R$, $u,v$ for that of $V'$, and
$\chi_A(L_0),\chi_B(L_0)$ for the $O$-column of $R$,
by isolation at odd primes.

For clarity we can descend the assertion about these
weighted evaluations to the unramified splitting
base of the cubic factor. Each pair of values
above a cubic position consists of conjugates
in the ramified quadratic extension, by
\eqref{eq:sxlgrid}. Thus the corresponding
class in the rationalized order is defined over
the unramified base. Its coefficients in the
signed basis are integral since this can be
checked after extending scalars. On these three
factors use the indices $0,2,4$, each with its
quadratic mate. In the residue field all $h_i$
have the common residue of the two supplementary
evaluations, by $E/f\equiv1\bmod2$ on these three
positions and
\[
    \frac f{16}(2l_i+\sqrt2 h_i)
             =2l_i-h_i+\sqrt2(h_i-l_i).
\]

For each of the first two columns we claim that
all $l_i$ agree modulo two. By commutation with
the odd diagonal action, the two other columns
at $P_2,P_4$ cycle the three entries $m_0,m_2,m_4$,
with the codegree weights attached to the targets.
By symmetry $m_2=m_4$. Subtract successive columns
in this three-cycle and pair the resulting two
classes. Only one quadratic factor contributes,
since the unweighted differences have just two
opposite entries and the supplementary values
cancel. With $\Delta l=l_0-l_2$, $\Delta h=h_0-h_2$,
their product at this factor is, up to sign,
\[
       (i(E)/f)^2
       \big(2\Delta l-\Delta h+
                         \sqrt2(\Delta h-\Delta l)\big)^2 .
\]
If $\Delta l$ is odd, the term being squared in
parentheses has even rational part and odd
$\sqrt2$-coefficient. Thus its square is $2$
modulo four. The same holds for the displayed
product by \eqref{eq:sxlunit}. Its contribution
to four times the unit coefficient is then two
modulo four by the local trace formula on a
single factor. This contradicts integrality.

Let $z_c^-$ be the cubic Fourier unit vector on
the six signed minus dimension positions. Put
\[
             c_0=\langle z_c^-,S_2z_c^-\rangle,
                   \qquad c_1=\Re\langle z_c^-,V'z_c^-\rangle .
\]
These are $(l_0-l_2)/4$ in the first and second
columns respectively. Indeed on the signed minus
pairs the $S_2$ entries double. The extra entries
in $V'$ from the $J$-translates of the insertions
are purely imaginary. In the insertion proof in
Section~\ref{sec:sixirr} they lie in
$\mathrm i K(\zeta_{j/2})$ with coefficients in
the dyadic field, hence in $\mathrm i\Q(\sqrt2)$.
Symmetry removes them in the Hermitian part.
The column sums on the six positions give
$l_0+2l_2=3,2$ respectively, by the signed
induction sum fixed by the local group. Thus
\[
                       c_0=0,\qquad c_1\le1/2 .
\]
In fact $l_0-l_2$ is even and the two absolute
values are at most one.

\subsection{Separating the cubic and primitive modes}

With $\eta$ a cubic character and
$\omega=\eta(2)$, the preceding result gives
\begin{align}
 |\widehat p_2|&\le\sqrt{3/(8b)},\label{eq:sxlcubic}\\
 \sqrt b\,|B\widehat q_2+C\widehat y_2|
 &\le \tfrac38(|B+\omega C|+|B-\omega C|)
                         +\tfrac14 |C|\quad (|B|=|C|).
                         \label{eq:sxlcost}
\end{align}
Here and below the cubic index can be conjugated.
Indeed split $z_c^-$ on the level-two space and
its orthogonal complement as in Corollary~\ref{li:dyadic}. The positive and negative
$S_2$ components have the same squared mass $h$
since $c_0=0$. Thus $c_1\ge4h-1$, giving $h\le3/8$.
The ordinary projection uses only the positive
component. On the two components the second
rotation at two acts as the identity. The remainder
costs at most $(1-2h)|C|$ since the compressed
$S_2$ vanishes there. This gives both estimates
since $|B+\omega C|+|B-\omega C|\ge2|C|$.

Write $X_2$ for the local mixed matrix from signed
plus to ordinary minus. For the quadratic and
primitive modes let $p'_k$ denote the corresponding
entry of $X_2$ between the two dimension orbits.
Thus the odd diagonal character is preserved and
the quadratic character is its own inverse. By
\eqref{eq:sxlgrid} on the mixed column, the two
moduli are
\[
    |p'_3|=\frac{\sqrt2}8|h_0+h_2+h_4|,\qquad
    |p'_1|=\frac{\sqrt2}8|h_0+\omega h_2+\bar\omega h_4| .
\]
We will use
\begin{equation}\label{eq:sxlprim}
 \sqrt{56}\,(|\widehat q_1|+|\widehat y_1|)
              \le 2-8|p'_1|^2\qquad(b=7),
\end{equation}
with $\sqrt{8b}$ in general, and $|p'_3|\le1/2$.

Here are details of this local version of the
projection estimate. On the dyadic upper triangular
type of conductor eight, compress to the signed
sector of $T_2$-fixed vectors. Use $C_2,V_2$ for
the compressions of $\sqrt2 R,\sqrt2 V'$ there,
and let $J_2$ be twice the local mixed projection
to the full ordinary minus space of this upper
triangular type. More precisely the mixed block
of $\sqrt2 R$ is $J_2$, which on a signed
induction label uses the plus component of
coefficient $1/\sqrt2$, so its induction entries
are twice the entries of $X_2$.
The two compressions are supported on the level-eight
space and its complement respectively, and
\begin{equation}\label{eq:sxlSchur}
       I\pm C_2\pm V_2\succeq J_2^*J_2
\end{equation}
for either sign independently. Indeed on the first
space the compression of $\sqrt2 R$ has norm at
most one and zero ordinary minus diagonal block.
Take the Schur complement, as in
Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}. The level projection
preserves the sign spaces, $J_2$ vanishes on the
second space, and the compression there of
$\sqrt2 V'$ has norm at most one.

All these operators intertwine the odd factors.
On the ordinary projection in the quadratic mode
this proves $|p'_3|\le1/2$. In the primitive mode
the odd compression between inverse types has
norm at most $1/\sqrt b$ and is the same up to
phase in the two terms. On the level-eight part
use \eqref{eq:sxlSchur} with $V_2=0$. In absolute
value the $C_2$ pairing of two vectors is bounded
by the geometric mean of their squared lengths
for the form $I-J_2^*J_2$, by the two signs.
The odd compression costs at most $1/\sqrt b$
also in this form since it commutes with it.
On the complementary part use the ordinary
Hilbert norm and the same odd factor bound.
Taking the primitive Fourier vector on the
individual signed labels and its conjugate as
endpoints proves \eqref{eq:sxlprim}. Indeed both
lose at least $4|p'_1|^2$ in squared length.

\subsection{Vanishing of the two local mixed entries}

Use the quadratic vectors $z_0,x_0$ on the individual
signed labels as in Section~\ref{sec:sixirr}.
As there,
\[
 a_0=\langle z_0,(C_2+V_2)z_0\rangle\in\tfrac14\Z,\qquad
 |\langle x_0,(C_2+V_2)z_0\rangle|^2=3/16 .
\]
Here the grid follows directly from
\eqref{eq:sxlgrid}, since the alternating sum
of the six entries multiplied by $\sqrt2$ is
$(h_0+h_2+h_4)/4$ in either column.
Thus again $\sqrt2\lambda\ge-41/48$ by the
odd factor estimate there.

If $p'_1\ne0$, the parity of the three $h_i$ on
the mixed column gives $|p'_1|\ge\sqrt2/4$.
Use \eqref{eq:sxlcost} with $B=C$ of modulus
$1/2$, inverting on the mean of positions $0,2$
for $q+y$. Combining with \eqref{eq:sxlprim}
gives
\[
        \frac54\le\frac{41}{48\sqrt2}
            +\frac2{\sqrt7}
                  \left(\frac{3(1+\sqrt3)}{16}+\frac18\right)
            +\frac1{\sqrt{56}}+.0002<1.23 ,
\]
impossible. Thus the three $h_i$ agree on the
mixed column. By $|p'_3|\le1/2$ they are all zero.
Consequently $\chi_A(L_0)$ has zero residue.
Multiplying \eqref{eq:sxlmass} by $f$ shows that
$m=0$. In particular, denoting the quadratic
unit vector on the ordinary minus orbit by $o$,
\[
                \langle o,J_2 z_0\rangle=0,\qquad
                \langle o,J_2 x_0\rangle=0 .
\]
The second assertion uses isolation at odd primes
of $A,B$, and the equality of their mixed entries
at $O$.

\subsection{A sharper price for the ordinary coefficient}

We claim
\begin{equation}\label{eq:sxlsharp}
             -\sqrt2\lambda\le 25/28-9|\widehat p_3|^2 .
\end{equation}
Put $H_0=C_2+V_2$. Its $x_0$ diagonal entry $l$
belongs to $\tfrac14\Z$. In fact it equals
$\sqrt2(L+L')$, where $L'$ is the analogous
difference coefficient of $V$. We have
$f(-1/2+L')/2\in\Z[\sqrt2]$ by the insertion
formula at $A$, so $L'\in(\sqrt2/8)\Z$ as for $L$.
The nonzero cross entry implies $l\le3/4$.

Let $B_0'$ denote the compressed odd Weyl operator
on the odd upper triangular invariants. Use its
eigenspaces with eigenvalues $b'\in[-1/3,1]$
on both sides of $J_2$ and denote the components
of $z_0,o$ by $z_{b'},o_{b'}$. On each space
let $P_{b'}$ project onto the line of $o_{b'}$,
or be zero when there is no such line. By
\eqref{eq:sxlSchur} we have
\[
  1+\sqrt2\lambda
    =\sum_{b'}\langle z_{b'},(I+b'H_0)z_{b'}\rangle
    \ge\frac{3/16}{1+l}
                 +\sum_{b'}\|P_{b'}J_2 z_{b'}\|^2 .
\]
Indeed the inequality without the fraction
follows by interpolation. On the $b'=1$ term
apply Cauchy--Schwarz for the remaining positive
form $I+H_0-J_2^*P_1J_2$ against $x_0$.
The mixed term vanishes there on $x_0$ by
odd invariance and the second vanishing above.

Finally,
\[
     2\widehat p_3
         =\sum_{b'}(b'-1/3)
               \langle o_{b'},J_2z_{b'}\rangle .
\]
Indeed with coefficient $b'$ this is the full
mixed entry, and subtraction uses the first
vanishing. Since $|b'-1/3|\le2/3$, the last sum
of squared norms is at least $9|\widehat p_3|^2$.
Using $(3/16)/(1+l)\ge3/28$ proves
\eqref{eq:sxlsharp}.

\paragraph{The final weights.}
Combine $p_0$ with weights $.45,.75$ on $q_0,q_2$
and $.75,.45$ on $y_0,y_2$, or reverse both pairs
of weights to put the cubic phase at $\omega$
as in Section~\ref{sec:sixgold}. For the cubic
coefficients $B=.45+.75\bar\omega$,
$C=.75+.45\bar\omega$ write
\[
        c=|B|=|C|=\sqrt{.4275},\qquad
      |B+\omega C|=.15,\quad |B-\omega C|=.75\sqrt3 .
\]
By \eqref{eq:sxlsharp} the quadratic cost is at
most $1.2(25/28)/\sqrt2+\sqrt2/(36\cdot1.2)$,
maximizing over $|\widehat p_3|$. Use
\eqref{eq:sxlcubic}--\eqref{eq:sxlcost} at the cubic
character and \eqref{eq:o8modes} for the primitive
one. Inversion now gives
\[
\begin{aligned}
 2.25=s+1.2(t+Q)
   &\le \frac{1.2\cdot25}{28\sqrt2}
                +\frac{\sqrt2}{36\cdot1.2}+.0003\\
   &\quad+\frac2{\sqrt7}
       \left(\sqrt{3/8}+\tfrac38(.15+.75\sqrt3)+c/4\right)
       +\frac2{\sqrt{56}}\left(2c+\frac1{4c}\right)
      <2.24 .
\end{aligned}
\]
The error allowance uses \eqref{eq:sixpairerror}
and $p_0\le q_0$. This contradiction proves
Theorem~\ref{thm:sixlastirr}.%

\section{Distinct integral supplementary codegrees in degree six}
\label{sec:sixrat}

\begin{theorem}\label{thm:sixrat}
In the nonpositive alternative of
Theorem~\ref{thm:sexeven}, the two signed supplementary
codegrees are equal integers $h$ with $7\le h<20$.
\end{theorem}

By Theorems~\ref{thm:sixcolumns} and~\ref{thm:sixlastirr}
it suffices to exclude $7\le f<g<1600$ with $f<20$.
Their characters $A,B$ are rational, hence all the
simples are self-dual. Retain $u,v,C,V$ of
Section~\ref{sec:sixcolumns}.

\subsection{The integer test}

For a prime $l$ write $i=v_l(f)$ and $j=v_l(g)$.
If $l\nmid d$ then $i+j$ is even by the determinant,
since the valuation on $K$ has ramification index
one or three and $(E)$ is invariant. If either
exponent is one, require $l\mid b$ and
$ij=[l\nmid d]$. Indeed in the proof of
Corollary~\ref{cor:sixsimpleprime} each dimension
factor pairs with a rational axis of exponent one,
and any remaining singleton has exponent zero.

At an odd $f$ set $u=1$ by isolation. At an even
$f$ take $u$ even by the characteristic property of
the second indicator. Use the same rule for $v$.
If both are even codegrees, then
\[
                     f+g\equiv2(u-v)\pmod8 .
\]
Indeed there is one block at two. Each dimension
position must meet a rational row by
Lemma~\ref{lem:pureprime}, and inertia and Frobenius
are transitive on the six positions. Both rational
rows must occur in this block since neither is
isolated. Use the characteristic property on the
integral half-difference of the two rows.

Apply \eqref{eq:sixpairT}, $Q\ge2t-1$, the upper
bound \eqref{eq:sixM} and
\[
 Q^2+6(u^2/f^2+v^2/g^2)\le1,\qquad
                  Q^2/t+u^2/f+v^2/g\le8 .
\]
These follow from the norm of the second rotation
on the normalized dimension sum and that of the
signed second indicator, respectively. The four
columns of $C,V$ scaled at the source by $f,g$
have the form
\[
 \begin{array}{c|rrr}
       &\text{six dimensions}&A&B\\\hline
  f C_A & 1 & f-6-r&r\\
  g C_B & 1 & x&g-6-x\\
  f V_A & u & f-6u-l& l\\
  g V_B & v & y & g-6v-y
 \end{array}
 \qquad       x=gr/f,\qquad y=gl/f .
\]
Use integral columns with squared length at most
the square of the scaling factor. If a codegree is
odd take $r=l$ by isolation. For two rows
$(m,h,k),(m',h',k')$ of this display with scaling
factors $a,a'$ impose
\[
         mm'\Tr E\equiv-fhh'-gkk'\pmod{aa'}
\]
by Lemma~\ref{lem:ccgram}. Finally, on $A,B$ test
\[
     I-V\succeq0,\quad I-2C+V\succeq0,\quad
     I+2C+V\succeq\tfrac12\one\one^{\mathsf T}
\]
by \eqref{li:forms}, removing
the fixed sum on eight positions.

Here are the resulting possibilities, grouped
according to the argument that will exclude them.
The check in \rankfile{checks/sixrat.py}{\nolinkurl{checks/sixrat.py}} takes
$-f\le r,l\le f$ and tests the trace congruences
by pairwise compatibility.
\[
\begin{array}{cc|cccc|l}
d & b & f & g & u & v & \text{additional restrictions}\\\hline
5 &7,9 & 9&16&1&2&\\
5 &7   & 9&36&1&2&\\
5 &7,9 & 8&\ge32&2&2&(r,l)=(2,0)\\
5 &7,9 & 8&\ge72&2&\text{even}&r=1,\ l=0,2\\
8 &7,9 & 8&16&2&2&\\
8 &7   & 8&32&2&2&\\
8 &7,9 & 8&9&2&1&\\
12&9   & 8&9&2&1&
\end{array}
\]

\subsection{Discriminant five}

At $f=9$ all dimension positions lie with $A$ at
three. Indeed the decomposition group is transitive,
since three is inert in the quadratic field and
inert or totally ramified in the cubic field.
Apply Lemma~\ref{lem:pureprime} and use that a
nonunit axis cannot stand alone. This includes $B$
when $g=36$, impossible since $u\ne v\bmod3$.
For $g=16$ use the following local observation.

\begin{lemma}\label{lem:sixthree}
Suppose $d=5$ or $8$, $b=7$ or $9$, and the signed
supplement is split. If $3\mid fg$, the product $fg$ cannot be a square.
\end{lemma}
\begin{proof}
All dimension positions meet the same rational
axis, by the argument just given. Every simultaneous
induction unit with first entry $E/\sigma(E)$
takes value one at that axis. In $K$ at three
write $E=\pi^m z$ with $z$ a unit and $\pi$ a
uniformizer from the cubic subfield. At $b=7$
take $\pi=3$. At $b=9$ the cubic inertia is wild,
so in both cases every $\sigma(\pi)/\pi$ reduces
to one. Thus $\bar z$ is fixed by Frobenius, and
$N_{K/\Q}(z)$ reduces to one. Also $N_{K/\Q}(\pi)$
is a local square. Consequently $N_{K/\Q}(E)$ is a
square at three, contrary to its determinant square
class $d f g$, since $d$ is a nonsquare at three.
\end{proof}

At $f=8$ use the proofs in
Section~\ref{sec:sixcolumns}. We specify the
changes to the estimates to allow these smaller
values of $g$ and $b=9$. In the case $(r,l)=(2,0)$
the argument proving $e=v_2(E)\ge5$ is unchanged,
as is $FG\ge1024$ for the two ordinary supplementary
codegrees. Their reciprocal sum is at least
$w>1/8$, so they are irrational and
$(1/F-1/G)^2\ge w^2-1/256$. Hence
\[
             2-3w+6\sqrt5(w^2-1/256)<1.697 .
\]
The left hand side is increasing for $w\ge1/8$
and already exceeds $1.78$ at that endpoint.

For $r=1$ we have $e=3$ and $v_2(g)=3$ by
\eqref{eq:sixeight}. The proof for $l=0$ uses
only these valuations and the two columns.
For $l=2$ we have $t>.861$. The sum of any two
of the three individual Fourier bounds for $q$
is still below $.83$, and the shift at two still
has order six. Thus the proof of
\eqref{eq:sixsigns} and the contradiction at
$\lambda_2=-1$ apply. At $\lambda_2=1$ two odd
positions have $q_i<.024$, since
$(t-Q)/6\le(1-t)/6$. The unchanged bounds
$q_4<.275$ and $\max q_i<.425$ again contradict
the lower bound for $t$.

\subsection{A joint estimate}

For the three remaining conductor pairs use $p_0$
with coefficients $24/32,27/32$ on $q_0,q_2$ and
$27/32,24/32$ on $y_0,y_2$, reversing both pairs
of coefficients if necessary as in \eqref{eq:sixM}.
Set $c=|24+27\bar\omega|/32=\sqrt{657}/32$ and
$L=51/32$. By \eqref{eq:o8modes} we have
\[
\begin{aligned}
 s+L(t+Q)
 &<.0003+\frac{P(\sqrt2,0,2L)}{\sqrt d}
       +\frac{2P(1,21/32,27\sqrt3/32)}{\sqrt b}
       +\frac{2P(\sqrt2,0,2c)}{\sqrt a}\\
 &<\begin{cases}
    3.034 &(d,b)=(8,7),\\
    2.816 &b=9 .
   \end{cases}
\end{aligned}
\]
The second bound is impossible since $s\ge2/3$ and
$t+Q\ge101/72$.

At $(8,7)$ suppose $g=16$ or $32$. We claim
$s\ge3/4$. The ordinary order also has a single
dyadic block, since the two orders agree modulo two.
A rational supplementary codegree is therefore
even and at least six. A rational character with
codegree six would have just one partner by
Proposition~\ref{li:conductor}, impossible. A quadratic pair
of sixes is excluded as in Lemma~\ref{lem:sexmass}.
Thus the claim holds for rational ordinary
codegrees. For irrational $F,G$, if $s<3/4$ then
\[
  (1/F-1/G)^2\ge (1-s)^2/2>1/32
\]
since $F/G+G/F-2\ge4$ in discriminant eight.
By Corollary~\ref{li:dyadic} this gives
$t+Q<1.538-3\sqrt8/32$, impossible. The claim
follows. But now $s+L(t+Q)\ge3/4+23L/16>3.04$.

\subsection{The pair eight and nine}

Here $d=8,b=7,t=55/72,Q=23/36$. At two the
nine is isolated. The remaining seven signed
positions form a single block. The determinant gives
integral valuation $n=v_2(E)$ since $v_2(\Delta)=9$
and $v_2(fg)=3$. Write
\[
              W=2^n/E=X+\sqrt2 Y,\qquad
                 W^{-1}=A_0+\sqrt2 B_0
\]
with coefficients in the unramified cubic ring.
As in Section~\ref{sec:sixirr}, $X\equiv1\bmod2$
and $v_2(t)=1-n$, so $n=4$.

Consider as in Section~\ref{sec:sixlastirr} the
columns of $R=2S_2$ and $V'=S_2 T_2^2 S_2$ at
the signed vacuum on the individual signed
induction labels. At the eight their entries are
$1/8$ and $2/8$ since this label is fixed at odd
primes. At the nine they vanish by dyadic isolation.
On the dimension positions they have the form
\[
   m_i=(l_i+\sqrt2 h_i)/16,\qquad
             m_{i+3}=(l_i-\sqrt2 h_i)/16,\quad l_i,h_i\in\Z
\]
by \eqref{eq:sixevint} and its proof. In particular
the weighted entries $i(E)m_i$ are evaluations of
an integral signed class over the unramified splitting
base of the cubic field. By symmetry $m_2=m_4$.

Put $x=l_0-l_2$, $z=h_0-h_2$, separately in
either column. We have
\begin{equation}\label{eq:sxrdiv}
                          4\mid x .
\end{equation}
Indeed the odd diagonal action supplies the two
cyclic shifts of the column on the three quadratic
factors. The two successive column differences
have just one common factor in their supports,
with the supplementary entries cancelling. Pair
their weighted classes by the unit coefficient
as in Section~\ref{sec:sixlastirr}. Taking the
quadratic trace on the common factor gives
\[
             A_0(x^2+2z^2)+4B_0xz\equiv0\bmod8
\]
up to a cubic translate and a choice of sign of
$z$. Since $A_0$ is a unit this forces $x$ even,
then $z$ even and then $4\mid x$.

On the cubic minus Fourier line denote the
$S_2$ entry and the real part of the $V'$ entry
by $c_0,c_1$. In each case the entry is $x/8$
by the same sign projection as in
Section~\ref{sec:sixlastirr}. The sums
$l_0+2l_2$ are seven and six, by the signed
induction sum. Thus \eqref{eq:sxrdiv} gives
\[
                    c_0=-1,\ 1/2,\qquad c_1=0 .
\]
In fact the two numerators are multiples of four
between $-8$ and $8$ and are respectively one
and zero modulo three. Write $h_+,h_-$ for the
squared masses on the positive and negative
$S_2$ spaces at level two. Then
\[
        h_+-h_-=c_0,\qquad
                      2(h_++h_-)-1\le c_1 .
\]
Hence $h_+=1/2$ and $h_-=0$.

Use the weights $1,2$ on $q_0,q_2$ and $2,1$ on
$y_0,y_2$, with the same orientation convention.
On the cubic mode the two multipliers
$B=1+2\bar\omega,C=2+\bar\omega$ have modulus
$\sqrt3$ and $B+\omega C=0$. The positive component
therefore costs zero, and the part off level two
costs at most $\sqrt3/2$ before division by $\sqrt7$.
Using \eqref{eq:o8modes} on the other two modes
now gives
\[
 \frac{101}{72}=t+Q<
     \frac2{\sqrt8}+\frac{\sqrt3}{3\sqrt7}
                  +\frac{4\sqrt3}{3\sqrt{56}}+.0002<1.235 .
\]
This contradiction proves Theorem~\ref{thm:sixrat}.%

\section{The common signed codegree in degree six}
\label{sec:sixsame}

\begin{theorem}\label{thm:sixsame}
In the nonpositive alternative of
Theorem~\ref{thm:sexeven} the common signed
supplementary codegree $h$ and conductor pair
$(d,b)$ belong to
\[
 \begin{array}{c|l}
 h & (d,b)\\\hline
  8&(8,7),(8,9),(12,7),(12,9),(28,7)\\
 16&(5,7).
 \end{array}
\]
In all these cases $Q=1-4/h$ and $v_2(E)=v_2(h)$.
\end{theorem}

In view of Theorem~\ref{thm:sixrat} we have
$7\le h<20$. Denote the two supplementary
positions by $A,B$. We allow the corresponding
algebra $H$ to be split or quadratic. If quadratic,
its absolute discriminant $\delta$ divides $2h$,
since the squared length of the difference of
the character rows is $2h$. For an imaginary
pair we even have $h=\delta u_0^2$ with integral
$u_0$. Indeed there is just one pair of non-self-dual
simples by counting fixed characters, so the row
difference is supported on just two opposite entries.

\subsection{Prime divisors of exponent one}

If $l$ is odd and $v_l(h)=1$, then
\begin{equation}\label{eq:sxsprime}
             l\mid b,\qquad
           [l\mid d]=[l\text{ ramifies in }H] .
\end{equation}
Here and below a split algebra has discriminant
one. Over a sufficiently large unramified base
there are two factors of $H$ in the unramified
case and one otherwise. On each the conductor
is the maximal ideal, since ramification is tame.
The projection is maximal, as it contains the
base and the maximal ideal. By
Proposition~\ref{li:conductor} each such factor has just
one partner. By Lemma~\ref{lem:pureprime} every
dimension factor must be a partner and none of
the supplementary factors can pair with another.
Counting gives \eqref{eq:sxsprime}.

For $v_2(h)=1$ the supplementary positions
form a union of dyadic blocks. In the ramified
case the different exponent is two by the
conductor formula, and the full maximal order
on that factor splits off. Otherwise each axis
has just one partner. The square of Frobenius
fixes each supplementary axis, and has no fixed
dimension factor because two is inert in the
cubic field. Hence the two axes must pair.
In these cases, and also at odd $h$, we have
$Q=t$ by Theorem~\ref{li:transfer} and Corollary~\ref{li:even} applied
to the supplementary set.

\subsection{Reduction to seven and the two powers of two}

Use $t=1-2/h$, $Q\ge2t-1$ and \eqref{eq:sixM}.
At $4\nmid h$ we have $2-4/h<1.697$, hence
$h\le13$. At $h=10,11,13$ condition
\eqref{eq:sxsprime} leaves only $h=13,b=13$,
where $t+Q>1.69$ is too large by \eqref{eq:sixM}.
At nine the possible pairs are $(5,7),(5,9)$.
The supplementary algebra is split by the
discriminant condition, contradicting
Lemma~\ref{lem:sixthree}.

At $h=12$ the lower bound $2-6/h$ and
\eqref{eq:sxsprime} require $(d,b)=(5,9)$,
with $H$ unramified at three. The only possible
quadratic discriminant in absolute value is eight.
Indeed use the divisibility by $24$ and the
stronger condition in the imaginary case. But
this gives the wrong determinant parity at two,
since $K$ is unramified there. For split $H$ use
Lemma~\ref{lem:sixthree} again.

At sixteen we require $(d,b)=(5,7)$. At eight
use Theorem~\ref{thm:sixeights} and exclude
$(56,7)$ by \eqref{eq:sixM}. We address these
two powers of two below.

\subsection{The local matrix at seven}

If $h=7$, then $b=7$ and $d=5,8$ by
\eqref{eq:sxsprime} and \eqref{eq:sixM}.
The supplementary algebra is split, since it is
unramified at seven and $\delta\mid14$.
At $d=5$ Frobenius at seven exchanges the
two cubic factors and fixes each supplementary
axis, contradicting the pairing. Thus $d=8$.

Use the signed minus induction positions.
The two geometric blocks of the signed order
at seven each consist of three dimension positions
of one parity and one rational position. Put $A$
with the even triple. As in Lemma~\ref{lem:q5local},
$S_7$ fixes each block sum. On $A^-,B^-$ the
columns of $S_7$ equal those of $S$ and their
entries on the six dimension positions are $1/7$.
Also $v_7(E)=1$ by the conductor on either cubic
factor, since the different exponent is two.

Consider the column of $7S_7$ at $P_0^-$.
On the even and odd triples its entries are
respectively the conjugates of cubic integers
$x,y$ with
\[
                       \Tr_3 x=6,\qquad \Tr_3 y=-1 .
\]
Indeed integrality and the action of cubic Galois
conjugation follow from Lemma~\ref{lem:localcolumns}
and the traces from the block sums. Index
the triples by $i$ and $i+3$ with $i=0,2,4$
in corresponding order. Write $\widehat x,\widehat y$
for their Fourier coefficients at a fixed nontrivial
cubic character. Then
\[
                    |\widehat x\pm\widehat y|\le\sqrt7 .
\]
To see this, the local Weyl element inverts the
cubic diagonal action and commutes with the
interchange of the triples from the dyadic
diagonal. On the normalized Fourier vectors of
the six positions, with the two possible signs
at the interchange, the coefficients to the
conjugate vectors are therefore
$(\widehat x\pm\widehat y)/7$, up to conjugating
both numerators. Use the local projection bound
of Lemma~\ref{li:projection} at seven.

Let $\rho=\zeta_7+\zeta_7^{-1}$. Its three
conjugates form an integral basis of the cubic
field, since their discriminant is $49$.
On an integer with coordinates $a_0,a_1,a_2$
the squared modulus of the nonconstant Fourier
coefficient is
\[
                7|a_0+a_1\omega+a_2\omega^2|^2 .
\]
This follows by the cubic Gauss sum, or by
the trace pairing on the three conjugates.
Thus $|\widehat x|^2+|\widehat y|^2\le7$ and
$\Tr_3 y=-1$ imply $x=2$ and $y$ a conjugate
of $\rho$. Indeed the triples of norm one in the
display after removing the factor seven are signed
coordinate vectors modulo the constant vector.
The trace fixes the sign and the constant.

Both local projection bounds are now equalities.
Let $z_+,z_-$ be the unit Fourier vectors just
used and $S_*$ the complementary Weyl element.
The projection of $S_7z_\pm$ onto the fixed
space of the upper unipotents at seven is entirely
on $\bar z_\pm$, by equality. Since $S_*$
commutes with this projection, passage to $S$
multiplies the coefficient by the real number
$\langle\bar z_\pm,S_*\bar z_\pm\rangle$.
It is real because $S_*^2$ fixes the vectors.
Consequently the two nonconstant Fourier
coefficients on the even triple of $q$ are
real multiples, with the same multiplier, of
the corresponding coefficients of the triple
of $y$. Indeed the even triple is obtained by
taking the half-sum of the two signs, and
$\widehat x=0$.

Thus $(q_0,q_2,q_4)$ is a real linear combination
of the constant vector and a permutation of the
three conjugates of $\rho$. These conjugates
are less than four apart and more than one
apart, as follows from $X^3+X^2-2X-1$.
From $q_0,q_2<2^{-32}$ we get $q_4<5\cdot2^{-32}$.
Thus $q_0+q_2+q_4<7\cdot2^{-32}$, whereas the three
smallest entries already sum to more than $.0005$
by the proof of Theorem~\ref{thm:sixpair}.

\subsection{The two powers of two}

For $h=8,16$, the supplementary rows lie in the
same dyadic block as the dimension rows. Indeed
the only possible quadratic fields have absolute
discriminant $4$ or $8$, so the supplementary
positions in that case are together and must meet
a dimension position by their mass $2/h$. For
split $H$ use Lemma~\ref{lem:pureprime}. In either
case inertia and Frobenius act transitively on the
six dimension positions.

We have $u+v\in4\Z$, in the notation of
Section~\ref{sec:sixpair}. For split $H$ apply the
characteristic congruence of
Section~\ref{sec:sixrat}. In the quadratic case
the rows have integral real parts on self-duals
and their half-sum has squared length $h/2$.
The two entries on any non-self-dual pair coincide
in that half-sum. Taking the second indicator
proves the assertion. Now $u+v\le4$ by $Q\ge2t-1$,
and $u+v>0$ by \eqref{eq:sixM}, proving $Q=1-4/h$.

For the valuation, the two entries of $hC_A$
at $A,B$ sum to $h-6$. Here $C$ denotes the
$S$-matrix on signed minus vectors, allowing complex
entries. If $H$ is split, the entries are integers
$p,r$. At eight, the argument of
Section~\ref{sec:sixeights} shows they are odd,
using the difference of the character rows.
At sixteen the squared norm in the signed order
of $FA-FB$ is $2(p-r)^2/16$, by character
inversion. Thus $4\mid p-r$ and they are again
odd. If $H$ is quadratic, the entries are
conjugate with rational part $h/2-3$. At eight
only absolute discriminant eight is possible by the
imaginary condition, so they are units at two.
At sixteen absolute discriminant eight has the
wrong determinant parity, leaving the Gaussian
case. There is just one pair of non-self-duals,
and the imaginary entries of either character
row on that pair are $\pm2$ by the squared
length of the difference. Thus the entries at
$A,B$ are units once more.

As these are the evaluations of the signed class
of $FA$, its dimension evaluation $E/h$ is also
a unit, proving Theorem~\ref{thm:sixsame}.%

\section{The common signed codegree sixteen}
\label{sec:sixsixteen}

\begin{theorem}\label{thm:sixsixteen}
The case $h=16$ of Theorem~\ref{thm:sixsame}
is impossible.
\end{theorem}

Here $d=5,b=7$, $t=7/8$ and $Q=3/4$. The idea
is to keep track of the difference of two local
matrix entries. A congruence separates the possible
values into two ranges, each of which is excluded
by cancelling one of the two terms in the
odd-conductor Fourier bound.

\subsection{The dyadic compression}

On the six signed minus dimension positions let
$M$ be the compression of $S_2$. Write $c_k$
for its Fourier eigenvalues. It is circulant since
the odd diagonals give all six shifts. It is also
symmetric. Its first column has the form
\[
           \frac1{16}(a_0,a_1,a_2,a_3,a_2,a_1),
                   \qquad a_i\in2\Z+1 .
\]
Indeed its entries are dyadic rationals by
Lemma~\ref{lem:localcolumns}. The weighted entries
$i(E)a_i/16$ are the dimension evaluations of
an integral signed class over a dyadic splitting
ring, by the proof of \eqref{eq:sixevint}. The
two supplementary values of the class are one
since the two labels are fixed at odd primes.
The assertion follows by the common residue and
$v_2(E)=4$. The signed induction sum gives
$c_0=1-2/16$.

We use a refinement of the odd-conductor bound.
For a nontrivial mode of conductor $m$ write
$\xi=\eta(2)$. Then
\begin{equation}\label{eq:sxslayers}
 \sqrt m\,|B\widehat q_k+C\widehat y_k|
   \le \frac{1+c_k}{2}|B+\xi C|
                   +\frac{1-c_k}{2}|B-\xi C| .
\end{equation}
In fact the masses $h_+,h_-$ on the two local $S$-eigenspaces
at level two in Corollary~\ref{li:dyadic} have difference
$c_k$. Off level two the cost is at most $|C|$
per unit mass. Use
$2|C|\le |B+\xi C|+|B-\xi C|$ there.
Taking the two multipliers equal to one at
the quadratic mode gives
$\sqrt5|\lambda|\le 1-c_3$. By \eqref{eq:sixM}
we have $-\lambda> .82$. But
\[
                     c_3=(14-4a_1-2a_3)/16
                                  \in\tfrac14\Z .
\]
Consequently $c_3=-1$ and
\begin{equation}\label{eq:sxssums}
                  a_0+2a_2=-1,\qquad a_3+2a_1=15 .
\end{equation}

\subsection{A congruence from opposite positions}

Put $x=a_0-a_2$ and $z=a_3-a_1$.
We claim $4\mid x,z$. Work at two and set
\[
                W=16/E=1+2b_0,\qquad
                        \Tr b_0=(16t-6)/2=4 .
\]
The residue of $W$ is one by the simultaneous units,
as in Section~\ref{sec:sixcolumns}. Take the
columns at the even positions $0,2,4$ and pair
two successive differences of the corresponding
weighted signed classes. The two supplementary
coordinates vanish. There is just one common
position on each of the even and odd triples,
and these positions are opposite. By integrality
of the unit coefficient we get, up to a translate,
\[
                   x^2/W+z^2/\sigma^3 W\equiv0\bmod16 ,
\]
where $\sigma$ is Frobenius. The signs agree
on the two triples because the shifts act in
the same direction. Both $x,z$ are even.
If one half is odd, both halves are odd by reduction
after division by four. Reducing modulo four after
the same division gives
\[
                     \bar b_0+\sigma^3\bar b_0=1 .
\]
Taking the cubic residue trace gives
$\Tr b_0\equiv1\bmod2$, a contradiction.

By \eqref{eq:sxssums},
\[
           c_2=(x+z)/16,\qquad c_1=(x-z)/16,
     \qquad c_2,c_1\in\{-1,-1/4,1/2\}.
\]
Indeed $x/4\equiv-1$ and $z/4\equiv0\bmod3$.
It follows that $D_0=c_2-c_1/\sqrt5$ satisfies
\begin{equation}\label{eq:sxsgap}
 D_0\ge-\tfrac14+\tfrac1{4\sqrt5}
          \qquad\text{or}\qquad
 D_0\le-\tfrac14-\tfrac1{2\sqrt5}.
\end{equation}

\subsection{Two choices of weights}

Use weights $r,s'$ on $q_0,q_2$ and $l,m'$ on
$y_0,y_2$ with the orientation of \eqref{eq:sixM}.
For $B=r+s'\bar\omega$, $C=l+m'\bar\omega$ put
$U=|B+\omega C|$, $V_0=|B-\omega C|$. The primitive
mode interchanges these two costs since the
quadratic phase is $-1$. Thus \eqref{eq:sxslayers}
gives, for the two choices below,
\[
 (r+s')t+(l+m')Q
 <\frac{r+s'+l+m'}{\sqrt5}
  +\frac{(U+V_0)(1+1/\sqrt5)+(U-V_0)D_0}{\sqrt7}
  +.003 .
\]
The last allowance covers the errors at $0,2$ by
\eqref{eq:sixpairerror}. For the first alternative
of \eqref{eq:sxsgap} take $(3,5,5,2)$, so
$U=0,V_0=\sqrt{76}$. The left side is $12.25$
while the right side is at most
\[
 \frac{15}{\sqrt5}+\sqrt{\frac{76}7}
 \left(\frac54+\frac3{4\sqrt5}\right)+.003<11.94.
\]
For the second take $(10,3,-3,7)$, so
$U=\sqrt{316},V_0=0$. The left side is $14.375$
while the right side is at most
\[
 \frac{17}{\sqrt5}+\sqrt{\frac{316}7}
 \left(\frac34+\frac1{2\sqrt5}\right)+.003<14.15.
\]
Both alternatives are impossible, proving
Theorem~\ref{thm:sixsixteen}.%

\section{Two eights at even quadratic discriminant}
\label{sec:sixequal}

\begin{theorem}\label{thm:sixequal}
Every rank-eight complex fusion category with
dimension field of degree six has a pseudo-unitary
Galois conjugate.
\end{theorem}

In odd norm use \cite[Theorem~3.2]{R7}. In even
norm suppose no conjugate is pseudo-unitary.
By Theorems~\ref{thm:sixsame} and~\ref{thm:sixsixteen}
we are left with
\[
 h=8,\qquad t=3/4,\quad Q=1/2,\quad v_2(E)=3 ,
 \qquad (d,b)=(8,7),(8,9),(12,7),(12,9),(28,7).
\]
Use the determinant at two. When $d=8$ the
supplementary field is $\Q(\sqrt2)$ or
$\Q(\sqrt{-2})$, and when $d=12,28$ the two
supplementary characters are rational. Indeed
the parity of the valuation of the supplementary
discriminant is that of $v_2(\Delta)$, and the
Gaussian pair was excluded at eight in the proof
of Theorem~\ref{thm:sixsame}.

\subsection{The cubic line}

We have $s=3/4$. In fact equality holds in
$t+Q\ge3L-1\ge5/4$ of Proposition~\ref{li:constant},
where the ordinary mass $L$, denoted $P$ there, is at least
$s^2+3(1-s)^2$ by Cauchy--Schwarz on the two
supplementary positions. Use the unit cubic
Fourier vector $z$ on the signed minus dimension
positions. Let $P$ denote the orthogonal projection
onto $T_2^2=1$. We claim
\begin{equation}\label{eq:sxeproj}
                              PS_2 z\ne0 .
\end{equation}
Indeed $PS_2z=S_2E_1z$ as in \eqref{eq:sixsigns},
where $E_1$ projects onto level two at two.
The cubic character is unramified there.
If this projection vanished, both $\widehat q_2$
and $\widehat p_2$ would vanish by
Corollary~\ref{li:dyadic}. Inversion for
$p_0+q_0$ would then give
\[
 \frac32=s+t<
       \frac94\left(\frac1{\sqrt d}+\frac2{\sqrt a}\right)
                           +10^{-6}<1.41 .
\]
Indeed $\sqrt m(|\widehat p|+|\widehat q|)\le9/4$
at even conductor $m$ by \eqref{eq:o8modes}.

\subsection{Possible support outside induction}

As in Section~\ref{sec:sixeights}, the signed
dimension positions belong to the principal geometric
block at two in the center of the sphericalization.
The full $S$-column at $A$ has this block as support,
since $A$ is fixed by all odd factors and
$E/8$ is a dyadic unit. This uses the principal
congruence on the full column and works also when
$A,B$ are not self-dual. On the block all twists
have two-power order.

The unit vector $(A^-+B^-)/\sqrt2$ has real second
twist moment $-1/2$ after application of $S$.
Indeed the six dimension entries of its second
rotation on signed minus induction have sum
$6(1-Q)/\sqrt2$, and the full signed sum is fixed.
The squared mass of its $S$-image on signed induction
pairs is $1/4$, using entries $1/8$ from either
source at each dimension position and the row sums.
Thus off these pairs the image is supported on
twists of square $-1$.

Let $Y,JY$ be an additional signed pair in the
block with twist square one. We have
\[
               h_Y=16 S_{A,Y}=-16 S_{B,Y}\ne0 .
\]
These are evaluations of the signed class of $FY$.
When $d=8$ they have residue zero, since
$h_Y$ is then an anti-invariant integer of the
quadratic supplementary field.

Consider the entries on the six signed minus
dimension positions in the $Y^-$ column of $S_2$.
They are $m_j=2(S_2)_{P_j,Y}$ on individual
labels, since $S_2$ carries signed plus into
ordinary minus. For $j=0,2,4$ write
\[
 m_j=(a_j+\beta b_j)/8,\qquad
 m_{j+3}=(a_j-\beta b_j)/8,\quad a_j,b_j\in\Z,
 \qquad
 \beta=\begin{cases}
       \sqrt2&d=8,\\
       \mathrm i&d=12,28 .
       \end{cases}
\]
This follows from Lemma~\ref{lem:localcolumns}
at the $P_j$ by symmetry. The dyadic part of
the quadratic character cuts out the indicated
quadratic field. In fact the factor at two is
$(8/\cdot)$ for $d=8$ and $(-4/\cdot)$ for both
$d=12$ and $d=28$, since $12=(-4)(-3)$ and
$28=(-4)(-7)$. The denominator uses
$v_2(E)=3$. The entries at $A^-,B^-$ are
$h_Y/8,-h_Y/8$ by isolation at odd primes, so
\begin{equation}\label{eq:sxesum}
                          a_0+a_2+a_4=0
\end{equation}
by the signed sum fixed by $S_2$.

We prove that the three $a_j$ are even. As in
\eqref{eq:sixevint}, the weighted entries
$j(E)m_j,h_Y,-h_Y$ are the evaluations of an
integral signed class over a dyadic splitting
ring. This statement needs no induction assumption
on the source $Y$, since the inverse odd matrix
in $S_2=S S_*^{-1}$ is integral at two.
All eight signed positions are in one residue
block, and $j(E)/8$ reduces to one by the
simultaneous units. At $d=8$ this proves the
claim since $h_Y$ has zero residue.

\subsection{The imaginary dyadic part}

For $d=12,28$ the three $a_j+b_j$ have common
parity. Over a sufficiently large unramified
base write $j(E)/8=A_j+\mathrm i B_j$ with
$A_j+B_j\equiv1\bmod2$. We have three quadratic
factors, since the quadratic extension at two
becomes Gaussian after this base change.
We can cycle the three $m_j$ and can also
conjugate them all simultaneously, retaining the
weights $j(E)$ on the targets and the two
supplementary evaluations. Indeed the odd
diagonals commute with $S_2$ and act by all six
shifts because the odd part of the quadratic
character is nontrivial. Apply that permutation
to the column, using the corresponding signed
basis vector up to sign as new source.

Take the difference with the conjugated column,
and pair it by the unit coefficient with the
difference with the cyclic shift by two. Both
differences vanish at the two supplementary
positions. Write $\Delta a_j=a_j-a_{j+2}$ and
similarly for $b_j$. On each of the three factors
the weighted entries of these differences are
\[
 (A_j+\mathrm iB_j)2\mathrm i b_j,\qquad
 (A_j+\mathrm iB_j)(\Delta a_j+\mathrm i\Delta b_j).
\]
Using the quadratic trace on their product divided
by $j(E)$ gives
\[
        \sum_{j=0,2,4} b_j
            (A_j\Delta b_j+B_j\Delta a_j)
                         \equiv0\bmod2 .
\]
Since $\Delta a_j\equiv\Delta b_j\bmod2$ we get
$\sum b_j(b_j-b_{j+2})\equiv0\bmod2$. For a binary
triple this requires the triple to be constant.
Thus the $a_j$ also agree modulo two, and all
are even by \eqref{eq:sxesum}.

\subsection{The mass on additional pairs}

The $S_2$ coefficient on the cubic line itself
is zero. To see this, use the same calculation
with source $P_0^-$ in place of $Y^-$. The two
supplementary evaluations are now one, and the
three $a_j$ sum to three. For $d=8$ they are all
odd by the common residue. For $d=12,28$ the
same two differences used above still have zero
supplementary entries, so again the $a_j$ agree
modulo two and are odd. Also $a_2=a_4$ by symmetry
and commutation with the cycle of the three positions.
The coefficient is $(a_0-a_2)/4$, since the two
opposite entries are added. It is a multiple of
$3/2$ and has modulus at most one.

In fact the whole projection of $S_2z$ on induction
pairs vanishes. The cubic action excludes $A,B$.
The cycle of order three restricts the other
entries to the two cubic lines, one on each triple.
The dyadic diagonal interchanging the triples
also fixes $S_2 z$, since it fixes $z$ and is
inverted by $S_2$. This leaves only the line
of $z$ itself, already excluded.

By symmetry the squared modulus of the coefficient
of $S_2z$ on an additional pair is
\begin{equation}\label{eq:sxeorbit}
                \frac1{96}|a_0+\omega a_2+\bar\omega a_4|^2 .
\end{equation}
Here the normalization is $1/\sqrt6$ in $z$ and
the two opposite entries add to $a_j/4$.
Since $a_j$ are even and sum to zero, the squared
modulus in \eqref{eq:sxeorbit} is a multiple of
$1/8$, by writing the triple as $(2x,2y,-2x-2y)$.
Every nonzero contribution occurs on an orbit
of length divisible by three. Indeed a lift of
the cubic shift in the odd diagonal group acts
by signed permutations of the extra pairs, and
the coefficient vector has eigenvalue of order
three. It preserves the support in question since
it commutes with $S_2$ and permutes the signed
induction positions within the principal block.
In particular
\[
                 H_0=\|PS_2z\|^2\in\{3/8,3/4\},
\]
using \eqref{eq:sxeproj}.

\subsection{Counting cubic eigenvectors at conductor eight}

Suppose first $d=8$. There are at most eight
additional pairs in the principal block. Indeed
write $h_Y=m\sqrt{\pm2}$ with $m\in\Z$ nonzero.
The normalized difference $x$ of $A^-,B^-$
has dyadic diagonal character of conductor eight.
The squared norm of the projection of its $S_2$-image
onto $T_2^2=1$ is at most $1/2$ by
Lemma~\ref{li:projection}. Each additional pair
uses $2|h_Y/8|^2=m^2/16$.

Consider in that block the signed minus space
fixed by $T_2^2$ and by the dyadic diagonals
on which a lift of the odd cubic shift has the
eigenvalue of $z$. It has dimension at least three.
Indeed it contains the three nonzero orthogonal
vectors
\[
                         E_1z,\quad S_2E_1z,\quad z-E_1z .
\]
Use $0<H_0<1$ and the vanishing of the cubic
coefficient. The membership assertions follow
since the odd factors commute with the local
group at two, $S_2$ inverts the dyadic diagonals,
and $E_1z=S_2^{-1}PS_2z$.

But on induction pairs this space has only one
dimension. On the additional pairs take the joint
action of the odd shift and a dyadic diagonal which
exchanges $A,B$. These commute and act by signed
permutations. Each orbit contributing to the
required space must have length divisible by
three and has multiplicity at most one for any
joint character, since one coordinate determines
a vector on the orbit. It must also have even
length. Otherwise the dyadic diagonal, of
two-power order, acts trivially on its underlying
pairs by transitivity and commutation. The signs
would all be positive since the orbit contributes
a fixed vector. This contradicts the nonzero
entries of $S_2x$ on every additional pair, since
the same diagonal negates $S_2x$.
Thus two contributing orbits would require at
least twelve additional pairs, a contradiction.

\subsection{The other three fields}

It remains to treat $(12,7),(12,9),(28,7)$.
The positive and negative level-two masses on
the cubic line are equal, since the $S_2$
coefficient vanishes. Each is $H_0/2\le3/8$.
Use Corollary~\ref{li:dyadic} as in
\eqref{eq:sxlcubic}--\eqref{eq:sxlcost}.
Combine $p_0$ with weights $3/4,1$ on $q_0,q_2$
and $1,3/4$ on $y_0,y_2$, with the orientation
of \eqref{eq:sixM}. The two cubic multipliers
have modulus $c=\sqrt{13}/4$ and the two costs
after applying the phase are $1/2,\sqrt3$.
Using \eqref{eq:o8modes} for the other modes
gives
\[
\begin{aligned}
 \frac{47}{16}=s+\frac74(t+Q)
  &<\frac{7/2+1/7}{\sqrt d}
   +\frac2{\sqrt b}\left(\sqrt{3/8}
             +\tfrac38(1/2+\sqrt3)+c/4\right)\\
  &\hspace{20mm}+\frac2{\sqrt a}\left(2c+\frac1{4c}\right)
                                                   +.0003<2.87 .
\end{aligned}
\]
This contradiction proves Theorem~\ref{thm:sixequal}.%

\section{The positive sextic problem and a sharp second moment}
\label{sec:sxpueight}

Assume $[K:\Q]=6$ and $N_K(D)$ even. Take a
pseudo-unitary conjugate by Theorem~\ref{thm:sixequal}
and work in its positive center. Thus the two
positions $A,B$ supplementary to the six $P_i$
now refer to the actual unit induction. Write
$S,T,V=ST^2S$ for the positive center matrices.
Keep $p_i=1/i(D)$, $s=t$ and $Q$ from
Section~\ref{sec:sexticeven}. We have $p_0<2^{-1024}$
by Theorem~\ref{thm:sexeven}. Only the following
pairs have no norm upper bound in
Lemma~\ref{lem:sexfields} in the positive case.
All its finite bounds are smaller than $2^{40}$,
so we may use just these pairs.
\begin{equation}\label{eq:sxpufields}
\begin{array}{c|l@{\qquad}c|l}
 d & b &d& b\\\hline
 5&7,9,13,19,31 &21&7,9\\
 8&7,9,13,31 &24&7,9\\
 12&7,9 &28,29&7\\
 13&7,9,13 &33&7,9\\
 17&7,9 &56,77&7
\end{array}
\end{equation}

\begin{theorem}\label{thm:sxpueight}
With the above assumptions, the supplementary
codegrees cannot both be eight with $Q=1/2$.
\end{theorem}

This is the case $s=3/4$ with equality in the
bound $s+Q\ge5/4$. The proof will use both
$T_2=1$ and $T_2^2=1$ in the positive center.
We include the changes from
Sections~\ref{sec:sixeights} and~\ref{sec:sixequal},
since here there is no second small reciprocal
position.

\subsection{The two local blocks}

Assume the stated equality. Put $v=(A+B)/\sqrt2$,
writing a label for its coordinate vector. As in
Section~\ref{sec:sixequal}, the real second twist
moment on $Sv$ is $-1/2$, and the induction mass
is already $1/4$. Thus off induction $Sv$ is
supported on twists of square $-1$. The same
translates to $S_2v=Sv$ by isolation at odd primes.

Write $H$ for the supplementary algebra.
As in Theorem~\ref{thm:sixsame}, it is split
or has absolute discriminant eight. In the latter
case $A,B$ belong to one dyadic block of the
original ring by inertia. Every dimension position
meets $A$ or $B$. Indeed the argument at two in
Lemma~\ref{lem:pureprime} works with $A+B$,
which is fixed by the odd diagonals. A pure block
would have the same pairing with $S(A+B)$ and
$V(A+B)$, since its sum is fixed at two and
Bruhat applies elsewhere. But at each dimension
position the first entry is $1/4$ and the second
is $1/2$. For the latter apply the indicator formula
and $1-Q=1/2$ on the pair. This argument also
covers $b=31$, where two splits in the cubic field.

When $H$ is split write the two entries of $8SA$
on the supplementary positions as $2-r,r$.
They are odd by the character difference argument
of Section~\ref{sec:sixeights}. Indeed the difference
of the two rows cannot be divisible by four,
and $(2-2r)/8$ times it is integral. For quadratic
$H$ the entries have rational part one and are
again dyadic units. Thus $D/8$ is a unit at two,
using the common residue with a dimension position.
The determinant now gives
\[
     H\text{ quadratic}\quad\Longleftrightarrow\quad
                             d=8,24,56.
\]
Here $v_2(\Delta)=3v_2(d)$ and $v_2(N(D))=18$.

For split $H$ with $A,B$ in distinct blocks
each block contains three dimension positions.
In fact each block sum is fixed by $S_2$ and
$S_2A=SA$, $S_2B=SB$. Hence the number in
either block is $6+r$, giving $r=-3$.
This needs $d$ odd with two split in the
quadratic field, by inertia and Frobenius.
Moreover $S_2(A-B)=A-B$ by equality of norms.

The full $S$-column of $A$ has support the
principal geometric block at two in the center
by $v_2(D)=3$ and Corollary~\ref{li:support}.
It contains all six $P_i$. Call its noninduction
positions of twist square one \emph{additional}
positions. At each such $Y$,
\begin{equation}\label{eq:sxpuY}
            8S_{A,Y}=h_Y=-8S_{B,Y}\ne0 .
\end{equation}
In particular if the blocks were distinct there
are no additional positions.

\subsection{The parity on additional positions}

First let $d$ be odd. We claim that every $h_Y$
is even. We can take a single dyadic block in
the original ring by the preceding argument.
Use the proof of \eqref{eq:sixmodfour}, now
in the unramified sextic algebra at two, allowing
a product. Here are the details needed in the
split case. Put
\[
                      W=8/D=1+2b_0,\qquad \Tr b_0=0.
\]
Indeed in every dimension position $D/8$ reduces
to one by the entries of $FA$. The totally
isotropic space of residues of halves as in
Section~\ref{sec:sixeights} projects onto the last
two coordinates, since the two rational rows
differ modulo four. Hence its part supported on
the sextic factor does not contain one.
For the evaluations $(x,h_Y,-h_Y)$ of $FY$
write $Wx=a+2c$ with $a=0,1$. The differences
$\sigma^i\bar c-\bar c$ belong to that last
space by Galois action on the $S$-column, where
$\sigma$ generates the global group. Summing
over all six automorphisms gives $\Tr\bar c=0$.
Since $\Tr b_0=0$, isotropy applied to the half
of $FY-a$ now gives $h_Y\equiv-h_Y\bmod4$.

We next record the grid on additional positions.
Use $m_j=(S_2)_{P_j,Y}$, with indices modulo six.
In odd discriminant put
\[
                    m_j=a_j/8,\qquad a_j\in\Z .
\]
The $a_j$ are even by the common residue, since
$h_Y$ is even. The three sums $a_j+a_{j+3}$
are multiples of four. In fact write $a_j=2b_j$.
The weighted column as in Section~\ref{sec:sixequal}
gives an integral class over a dyadic splitting
ring with entries $j(D)a_j/8,h_Y,-h_Y$. This
holds also for any shift of the $a_j$, keeping
the weights on the targets, since the odd diagonals
give all six shifts. Take its pairing with each
shift by the unit coefficient and multiply by two.
The supplementary contribution is integral before
the multiplication, and $j(D)/8$ reduces to one.
Thus $\sum b_j b_{j+k}=0\bmod2$ for every $k$.
For $B(X)=\sum b_jX^j$ over $\F_2$ this gives
$B(X)B(X^{-1})=0\bmod X^6-1$. Both irreducible
factors of $X^3-1$ are reciprocal, so $X^3-1$
divides $B$.

At even discriminant write for $j=0,2,4$
\[
  m_j=(a_j+\beta b_j)/8,\qquad m_{j+3}=(a_j-\beta b_j)/8,
  \quad a_j,b_j\in\Z,\qquad
  \beta^2=\begin{cases}
           2&d=8,\\
          -2&d=24,56,\\
          -1&d=12,28 .
          \end{cases}
\]
Here as before use Lemma~\ref{lem:localcolumns},
now directly on the positive center, and the
dyadic part of the quadratic character. In particular
$24=(-8)(-3)$ and $56=(-8)(-7)$ both give the
odd character $(-8/\cdot)$ at two. We have
$\sum_{j=0,2,4}a_j=0$ by the induction sum.
All three $a_j$ are even. At $\beta^2=\pm2$
this follows by reduction since $h_Y$ is an
anti-invariant integer in a quadratic field of
absolute discriminant eight. At $\beta^2=-1$
use the difference pairing of
Section~\ref{sec:sixequal}, with the same
denominators and the same shifts.

In all cases, therefore, the sums of opposite
entries of the local column have the form
\[
             m_j+m_{j+3}=t_j/2,\qquad
                   t_j\in\Z,\qquad t_0+t_2+t_4=0 .
\]
For the unit cubic Fourier vector $z$ on the
$P_i$ this gives
\begin{equation}\label{eq:sxpucost}
                  |(S_2z)_Y|^2\in\tfrac18\Z ,
\end{equation}
as in \eqref{eq:sxeorbit}.

\subsection{The dimension of the cubic eigenspace}

We will prove $\widehat p_2=0$. Suppose otherwise.
Let $P$ be the projection onto $T_2^2=1$, and let
$E_1$ project onto the dyadic level-two space.
Then $PS_2z=S_2E_1z\ne0$. In fact the cubic
diagonal type is trivial at two, and the full
$S$ pairing uses only this level as in
\eqref{eq:sxeproj}. Write
\[
        H_0=\|E_1z\|^2,\qquad c=\langle z,S_2z\rangle .
\]
The induction projection of $S_2z$ is $cz$ by
the diagonal action. The only remaining positions
of $PS_2z$ are additional positions, since the
principal block has twists of two-power order.
On level two the group at two is
$\mathrm{SL}_2(\F_2)\simeq S_3$. Since $T_2z=z$
we have
\begin{equation}\label{eq:sxpuhc}
                  -H_0/2\le c\le H_0 .
\end{equation}
Indeed on the $T_2$-fixed line in the standard
representation the $S_2$ coefficient is $-1/2$.
It is one in the trivial representation. The
squared masses of $PS_2z$ on $T_2=1,-1$ are
$(H_0+c)/2,(H_0-c)/2$, respectively, by the
first moment on $E_1 z$.

We have $c\in(3/4)\Z$. For odd $d$ the local
compression is circulant with entries in
$\frac18\Z$ and first column sum $3/4$ by the
two supplementary columns. The numerators in
this column are all odd by the weighted class
on the original ring. This last observation also
works for distinct blocks, since both supplementary
values are one and every dimension position meets
one of them. Symmetry now gives
$c=(6-3(a_1+a_2))/8$ using the numerators on this
column. For even $d$ the calculation with source
$P_0$ in Section~\ref{sec:sixequal} gives $c=0$,
also for $\beta^2=-2$ by the same reduction.

On either sign of $T_2$ the additional positions
contribute a multiple of $3/8$ to the squared
norm. Use \eqref{eq:sxpucost} and orbits under
a lift of the odd cubic shift, which commutes
with $T_2$. Every contributing orbit has length
divisible by three. Thus $c=3/4$ is impossible,
since $0\le(H_0-c)/2\le1/8$ would force $H_0=c$
and then $H_0-c^2=3/16$. By \eqref{eq:sxpuhc}
we conclude
\[
                        c=0,\qquad H_0=3/4 .
\]
Each sign uses exactly one orbit of length three,
with squared modulus $1/8$ at each of its positions.

The part of the principal block fixed by $T_2^2$
and the dyadic diagonals, with the odd cubic
eigenvalue of $z$, now has dimension at least four.
Indeed the component $E_1z$ with coefficient zero
for $S_2$ needs both a trivial and a standard
summand on level two, giving at least three
dimensions there. The fourth is $z-E_1z$.
All these vectors have the required type, since
the odd shift commutes with the dyadic group and
the dyadic diagonals are trivial at level two.
Only one dimension comes from induction.

We show there is room for at most two more.
For odd $d$ there are at most eight additional
positions by the evenness of $h_Y$, since each
uses $2|h_Y/8|^2\ge1/8$ in the $S_2$-image of
$x=(A-B)/\sqrt2$. At $d=8,24,56$ each uses at
least $1/16$, but the available mass is at most
$1/2$, by the projection bound on $x$ at
conductor eight as in Section~\ref{sec:sixequal}.
Again there are at most eight. Each contributing
orbit needs at least three positions and provides
at most one dimension.

At $d=12,28$ the two orbits of length three
found above must be preserved by every dyadic
diagonal, since there is only one per sign in
the support of $PS_2 z$. The permutations induced
on either triple are trivial, by commutation with
the three-cycle and two-power order. Their signs
are positive by invariance of $PS_2 z$. Thus
$m_{j+3}=m_j$, so $b_j=0$ and $h_Y$ is even by
the residue calculation. This uses a diagonal
interchanging opposite positions. The same
argument applies to any orbit of length three
supporting a joint eigenvector by itself.

Consequently each sign of $T_2$ already uses
at least $3/8$ in $S_2x$. Write $L=(1-r)/4$
for the $S_2$ coefficient on $x$. Its induction
projection is $Lx$ and its real first moment on
$S_2x=Sx$ is $L$. Since the mass at $T=\pm1$
is at most $(1\pm L)/2$ and $T=T_2$ on this block,
\[
         L^2+3/8\le(1+L)/2,\qquad
                         3/8\le(1-L)/2 .
\]
As $L\in\frac12\Z$, necessarily $L=0$.
This leaves at most $1/8$ per sign. Any further
joint orbit contributing to the required space
needs either three positions with even $h_Y$, or
at least six with $h_Y$ nonzero integral, costing
at least $6/32$. Here we take the joint action of
the odd shift and all dyadic diagonals. Its orbits
have constant twist on the two signs and provide
at most one dimension each. This gives the same
contradiction and proves $\widehat p_2=0$.

\subsection{When the cubic coefficient vanishes}

Inversion at zero now gives
\[
                3/4< 1/\sqrt d+2/\sqrt a+10^{-6}.
\]
In \eqref{eq:sxpufields} only $(5,7),(13,13)$
remain. In both cases the two odd frequencies
of orders six and two have nonzero coefficients
by the same estimate. Two is inert in $K$ and
there is a single dyadic block of the original
ring.

There are at most two additional positions. The computation
of Section~\ref{sec:sixeights} through
\eqref{eq:sixmodfour} applies in the positive center.
Indeed $d\equiv5\bmod8$ and the two rational
indicator evaluations are even of modulus at most
$8/\sqrt6$, with sum four, so both equal two.
In the ordinary order $W=8/D$ has trace six
and norm five modulo eight. The arguments
with the half-differences therefore give
$\Tr(W^{-1})\equiv14\bmod16$ and $r\equiv3\bmod4$.
For the positive center the indicator with
insertion $A$ already has integral coefficients
on the original simples. All are odd by the
same rotation congruence and common binary residue.
Thus the two entries of $8VA$ on $A,B$ are
$-2,-2$ as in that calculation. It follows that
$Sx$ has second moment zero and induction mass
$1/4$. The mass on twists of square one outside
induction is at most $1/4$, proving the bound of two
since $h_Y$ is even and nonzero.

Write $c_j$ for the eigenvalues of the circulant
compression of $S_2$ on the six dimension positions.
For the primitive frequency the additional positions
cannot contribute, since at most two positions are
available. Thus for its unit vector $z_1$ we have
$PS_2z_1=c_1z_1$. As before this is $S_2 E_1z_1$,
nonzero since $\widehat p_1\ne0$. Hence $z_1$
lies on level two and is an eigenvector. As
$T_2z_1=z_1$ this gives $c_1=1$. For the cubic
frequency the same argument gives $c_2=0$ or one.
The latter is impossible by integrality at three
of $(3/4+2c_2)/3$ as in Section~\ref{sec:sixeights}.

On the quadratic line $-1/2\le c_3\le1$.
The first diagonal entry of the compression is
$(3/4+2+c_3)/6$, an odd multiple of $1/8$ by
the common residue. Thus $c_3=-1/2$ or one.
In the former case the quadratic line is on
level two and entirely in the standard type by
\eqref{eq:sxpuhc}. The odd compression then
gives $|\widehat p_3|\le1/(2\sqrt d)$, impossible
by inversion since $1/(2\sqrt d)+2/\sqrt a<.70$
in both fields. Thus $c_3=1$.

Consequently $S_2$ fixes all three differences
$P_i-P_{i+3}$, by equality of norms on the odd
frequencies. This implies that $p_i-p_{i+3}$
is integral at two by Theorem~\ref{thm:localintegral},
applying only the odd Weyl product to the
differences. But $\widehat p_2=0$ gives
$p_i+p_{i+3}=1/4$. Thus $8p_i\equiv1\bmod4$
and $(8p_i)(8p_{i+3})\equiv1\bmod16$.
This contradicts $N(W)\equiv5\bmod8$ and proves
Theorem~\ref{thm:sxpueight}.%

\section{Twelve conductor pairs in degree six}
\label{sec:sixpositive}

We continue in the positive center of
Section~\ref{sec:sxpueight}. Keep $w=1-s$ and
$1-Q$ for the sums on the two supplementary
positions of the first and second rotations.
Use $f\le g$ for their codegrees and $u,v$
for their evaluations on the second indicator.

\begin{theorem}\label{thm:sixpositive}
In degree six and even norm, outside
\begin{equation}\label{eq:sxpusmall}
               (5,7),(5,9),(5,13),(8,7),(13,13),(21,7)
\end{equation}
the conductor pair and supplementary codegrees
belong to the following table.
\[
\begin{array}{cc|l}
d& b &(f,g)\\\hline
8 &9 &(8,9),(8,16)\\
12&7 &(8,9),(8,16)\\
12&9 &(8,9),(8,16),(8,25)\\
13&7 &(9,9),(9,16)\\
28&7 &(7,7),(7,8),(7,9),(7,16),(8,28)\\
56&7 &(7,8)
\end{array}
\]
\end{theorem}

\subsection{Two weights on the vacuum}

For a nonconstant character $\eta$ of conductor
$m$ let $H_\eta(x,z)$ be the cost in
Lemma~\ref{li:shell}. Thus
\[
 \sqrt m H_\eta(x,z)=
 \begin{cases}
 \max(|x+\eta(2)z|,|-x/2+\eta(2)z|,|z|)&2\nmid m,\\
 \max(|x|,2|z|)&2\mid m .
 \end{cases}
\]
Use subscripts $2,3,6$ for the orders of the
characters. Either choice works at three and six
as our weights are real. The cubic phase at two
is a primitive cube root except at $b=31$, where
it is one. The quadratic phase, when defined,
is $(d/2)$ in Kronecker notation. Write
\[
   h=H_2(x,z),\qquad
                  L=2H_3(x,z)+2H_6(x,z)+10^{-10}.
\]
Use $\epsilon=1/f-1/g,\ \delta=u/f-v/g$ for
irrational codegrees and put both equal to zero
otherwise. For the weights used below we have
\begin{equation}\label{eq:sxpuweight}
   (xs+zQ-L)_+^2+3(x\epsilon+z\delta)^2\le h^2.
\end{equation}
Indeed invert $xp+zy$ at zero and use
$p_0<2^{-1024}$ and $|y_0|\le\sqrt{8p_0}$.
On the quadratic mode retain also the component
on the supplementary difference as in
Lemma~\ref{lem:sixpairmode}, this time for
$xS+zV$ on the positive center.

Use the scalar inequalities
\begin{align}
  &s\ge2/3,\quad
  \max(5/4-s,2-2s,2s-1)\le Q\le1,\label{eq:sxpuscalar}\\
  &s+Q\ge3(s^2+3w^2+3\epsilon^2)-1,\qquad
             Q^2/s+u^2/f+v^2/g\le 8 .\notag
\end{align}
For the first inequality on the second line use
Proposition~\ref{li:constant}, retaining
$6/f^2+6/g^2$ in place of $3w^2$ at distinct
rational codegrees. The last bound follows
by the norm of the second indicator. Take
\[
 \begin{split}
 (x,z)={}&(1,0),(2,1),(1,1),(4,1),(3,1),(1,2),(1,10),\\
          &(10,-1),(5,2),(3,2),(9,5),(39,20),(21,10).
 \end{split}
\]
In each of the twenty pairs outside
\eqref{eq:sxpusmall}, the maximum of
$(x+z-L-h)/(x+2z)$ over the weights with $z\ge0$
exceeds $.139$. Thus $w>.139$ by $Q\ge1-2w$.
At irrational codegrees the weights $(2,1)$ give
\[
      3-2(2+v)/g=2s+Q+2\epsilon+\delta
                           \le L+2h/\sqrt3<3-.48 .
\]
This excludes $g\ge256$ by $|v|\le\sqrt{8g}$.

\subsection{Irrational codegrees}

As in Section~\ref{sec:sixirr} take $r,j,B,C,k$
positive with
\[
 r<256,\quad r(r+4)=dj^2,\quad r+4=BC^2,\quad
       3C\le k<8C,\quad B\text{ squarefree}.
\]
Then
\[
 n=fg=Bk^2,\quad m=f+g=BkC,\qquad
          w=C/k,\quad \epsilon=\frac{jk\sqrt d}{Cn}.
\]
Use $n\ge36$, $d\mid n$ as in
Section~\ref{sec:sexticeven}, and $C\mid jk$
since $g-f$ belongs to $\sqrt d\,\Z$.
Write $u,v=(a_0\pm c\sqrt d)/2$ with
$a_0\equiv dc\bmod2$. The sum and the difference
divided by $\sqrt d$ of the two character rows
are integral vectors of squared lengths $m,m/d$.
Pair with the characteristic vector of the
second indicator. All simples are self-dual.
This gives
\[
   a_0\equiv m\bmod2,\qquad c\equiv m/d\bmod2,\qquad
                 a_0^2\le8m,\quad c^2\le8m/d .
\]
For odd $n$ both axes are isolated at two, so
$1-Q=w$ and $\delta=(d/2)\epsilon$ by Bruhat
at the odd factors. The tests
\eqref{eq:sxpuweight}--\eqref{eq:sxpuscalar}
leave no entry.

\subsection{Equal codegrees}

We first note an equality condition in
\eqref{eq:sxpuscalar}.
\begin{lemma}\label{lem:sxpuodd}
If $Q=2s-1$, the sum of the dimension positions
is fixed by every odd local factor. In particular
$s$ has denominator a power of two.
\end{lemma}
\begin{proof}
On the upper triangular invariants the compression
of $I-2S+V$ has eigenvalues
\[
  1+a(b_0-2c),\qquad
     (c,b_0)=(1,1),(-1/2,1),(0,-1),(0,0)
\]
by \eqref{li:trivial}. Here $a$ is the odd Weyl
coefficient, a product of numbers $1,-1/l,0$
at the odd primes $l$. In particular $a\ge-1/3$.
A zero requires $a=1$, hence invariance at every
odd prime. The expectation on the normalized sum
is zero by assumption. Its $S$-image is therefore
its $S_2$-image, integral away from two before
normalizing by Lemma~\ref{lem:localcolumns}.
At each dimension position the corresponding
entry is $s$.
\end{proof}

For $f=g=h_0$ we have $7\le h_0\le14$. Put
$a_0=u+v$, an integer from zero to four by
\eqref{eq:sxpuscalar}. Use
\eqref{eq:sxsprime} at each odd prime of exponent
one. For $4\nmid h_0$ take $a_0=2$ as in
Section~\ref{sec:sixsame}. In the argument at
$v_2(h_0)=1$ we may assume $b\ne31$ since
$h_0=10,14$ require $b$ divisible by five or
seven. At twelve exclude $a_0=4$ by
Lemma~\ref{lem:sxpuodd}.

At eight we have $4\mid a_0$. Indeed for a
quadratic pair the discriminant must have absolute
value eight, as in Section~\ref{sec:sxpueight}.
The half-sum of the two rows is integral with
squared length four, so its pairing with the
second indicator is even. This holds also for
an imaginary pair since the two non-self-dual
coordinates are equal in the sum. For rational
rows with common dyadic residue use the same
argument. For distinct blocks there is no pure block,
by Lemma~\ref{lem:pureprime}. The block sum argument of
Section~\ref{sec:sxpueight} gives $r=-3$, so
$S(A-B)=A-B$, which implies $V(A-B)=A-B$
and $u=v$. Both are even. Now
Theorem~\ref{thm:sxpueight} excludes $a_0=4$.

The scalar tests leave only $a_0=2$, with
\[
\begin{array}{c|l}
 h_0 &(d,b)\\\hline
 7&(12,7),(13,7),(17,7),(28,7)\\
 9&(12,9),(13,7),(17,7),(28,7).
\end{array}
\]
At seven the first three have split supplementary
algebra by \eqref{eq:sxsprime} and the discriminant
bound. But seven is inert in each quadratic
subfield, contradicting the pairing with a
rational axis. At $(28,7)$ the supplementary
field must be $\Q(\sqrt{-7})$.

At nine the supplementary algebra is split,
since the absolute discriminant divides $18$ and
the imaginary case would require $9=3j^2$. At
$(17,7)$ use the proof of Lemma~\ref{lem:sixthree},
since three is inert in both subfields. At $d=12,28$
use the dyadic norm test below.

\subsection{The norm and column tests}

For a split supplementary algebra,
\begin{equation}\label{eq:sxpunorm}
           -fg\in N_{\Q(\sqrt d)/\Q}(\Q(\sqrt d)^\times).
\end{equation}
Indeed $N_K(D)$ has square class $dfg$ by the
determinant, and $-d$ is a norm. At an odd prime
$l\mid d$ put $x=d/l$ and $fg=l^e y$ with $y$
a unit. Thus $-y(-x)^e$ is a square in residue
by removing the norm of $\sqrt d$. At $d=12,28$
put $fg=2^e y$ with $y$ odd. Then
\[
              y\equiv\begin{cases}
                    -(-1)^e& d=12,\\
                    -1&d=28
                \end{cases}\pmod4 .
\]
Indeed the unit norms from $\Q_2(\sqrt3)$ and
$\Q_2(\sqrt7)$ are one modulo four by the norm
form, and $1+\sqrt3,1+\sqrt7$ have norms $-2,-6$.
This excludes $fg=81$ at either discriminant.

For $f<g$ rational use the tests of
Section~\ref{sec:sixrat} on $f,g,u,v,r,l$,
replacing \eqref{eq:sixM} by
\eqref{eq:sxpuweight}. Here $C$ is the compression
of $S$ and $V$ that of the second rotation, on
the eight actual induction positions. Use the
half-difference congruence only if $d\not\equiv1\bmod8$
and $b\ne31$, so the decomposition group at two
is transitive. Use \eqref{eq:sxpunorm} as above.
At $f=8$ also test
\[
             1+2C_{AA}+V_{AA}\ge4\|C_A\|^2 .
\]
Indeed $SA$ is supported on two-power twists.
The entries are rational by the integral character
row, so averaging $1+2\theta+\theta^2$ on each
order of twists gives the bound.

Here $7\le f\le14$ since $w>.139$. For each
possible $f$ after the test on primes of exponent
one, the field-specific lower bound for $w$
already exceeds $1/f+1/600$, except at $d=28$,
$b=f=7$. In this case
$2s+Q=18/7-(2+v)/g$ contradicts
\eqref{eq:sxpuweight} for $g\ge600$ by
$|v|\le\sqrt{8g}$.
The loop in \rankfile{checks/sixpositive.py}{\nolinkurl{checks/sixpositive.py}} now gives
the distinct pairs in the theorem. In all these
entries
\[
       (r,l)=(0,0)\quad\text{except at }(8,16),
                \quad\text{where } (r,l)=(\pm2,-4).
\]
Odd codegrees have indicator evaluation one.
Even ones have evaluation two, except at $28$,
where it is zero, and at $(d,b,f,g)=(28,7,7,8)$
where the eight allows zero or two. This proves
Theorem~\ref{thm:sixpositive}.%

\section{Traces at two and three local Fourier coefficients}
\label{sec:sixdyadic}

\begin{theorem}\label{thm:sixdyadic}
In Theorem~\ref{thm:sixpositive}, outside
\eqref{eq:sxpusmall} the following entries suffice.
\[
\begin{array}{cc|l}
d&b&(f,g)\\\hline
13&7 &(9,9)\\
28&7 &(7,7),(7,9)
\end{array}
\]
\end{theorem}

We keep $A,B$ for the supplementary positions, ordered
by codegree unless indicated. In each case to be
excluded here they are rational and at least one
has even codegree. There is a single geometric
block at two containing the six dimension positions
and the even axes. Indeed use
Lemma~\ref{lem:pureprime}, transitivity at two,
and the impossibility of an isolated even axis.

\subsection{A half-integral valuation}

Suppose $d=12,28$ and one codegree is eight.
Write $D=2^n\pi Z$ locally, where $\pi=1+\sqrt m$,
$m=d/4$ and $Z$ is a unit. Indeed the valuation
is half-integral by the determinant, since
$v_2(\Delta)=6$ and $v_2(fg)$ is odd. In the
unramified cubic ring write $Z=X+\pi Y$.
Then $X\equiv1\bmod2$. For the simultaneous
induction units for the cubic group have value
one at the rational positions, hence every
translate of $X$ has the same residue. Write
$\Tr_3$ for the unramified cubic trace.
The quadratic traces of $\pi,\pi^2,1/\pi$ are
$2,2(1+m),2/(1-m)$, respectively. The last
is a dyadic unit. Using also the same reduction
for $Z^{-1}$ gives
\[
             v_2(\Tr D)=n+1,\qquad v_2(s)=-n .
\]
If the other codegree is not sixteen, then $n=3$.
The trace congruence for the first column at the
eight in Section~\ref{sec:sixrat} reads
$\Tr D+32\equiv0\bmod64$, impossible. For the
sixteen, $n=4$ and $r=\pm2$. The same congruence
now gives $\Tr D\equiv0\bmod64$, also impossible.

\subsection{Discriminant eight and a sixteen}

We treat both $b=9$ here and $b=7$ in
Section~\ref{sec:sixsmall}. In each case $f=8$, $g=16$,
$s=13/16$ and $r=\pm2$ in the column test of
Section~\ref{sec:sixrat}. Two is inert in the cubic
field. Both rational axes are in the block of the
dimension positions as above.
Write $n=v_2(D)$, an integer by the determinant.
Use
\[
          W=2^n/D=X+\sqrt2 Y,\qquad
                          W^{-1}=A_0+\sqrt2 B_0 .
\]
As before $X,A_0\equiv1\bmod2$, so
$v_2(s)=1-n$ and $n=5$.
We have
\[
 \Tr_3 X=13,\qquad \Tr_3 A_0\equiv1\bmod4 .
\]
Indeed use the squared norm of $FB$ from the
column test, which gives
$\Tr D+8(2r)^2+16(10-2r)^2\equiv0\bmod256$
with $r=\pm2$.

The calculation proving \eqref{eq:sixevW}
gives $2\mid Y$. To recall it, inversion gives
$A_0\equiv X+2Y^2\bmod4$, so $\bar Y$ has trace
zero. With $\sigma$ the cubic Frobenius, the unit
coefficient of the product of the two translated
units minus one in each factor gives
\[
  \Tr\big((\sigma W-W)(\sigma^2 W-W)W^{-1}\big)
                                              \in32\Z_2 .
\]
After dividing by four this gives
$\Tr_3((\sigma Y-Y)(\sigma^2 Y-Y))=0\bmod2$.
For nonzero $\bar Y$ the differences are distinct
nonzero elements of the trace-zero plane and
their pairing is one. Thus $\bar Y=0$.

Write $X=1+2c$. Dividing the same trace by
eight now gives
$\Tr_3((\sigma c-c)(\sigma^2 c-c))=0\bmod2$.
Indeed both differences of $W$ are divisible
by two, and after division by two their rational
parts are the corresponding differences of $c$.
If $\bar c$ were nonscalar, its two differences would
again be distinct nonzero elements of the trace-zero
plane. Thus $\bar c$ is scalar, and $\Tr_3 c=5$ gives
\[
                           X\equiv-1\bmod4 .
\]

\paragraph{The trace form at two.}
Consider the quadratic form given by the unit coefficient
of a square. All eight characters are real, so all simples
are self-dual and the form is a sum of eight squares.
In character coordinates $(a+\sqrt2\,b_0,h,k)$ it is
$\Tr((a+\sqrt2\,b_0)^2/D)+h^2/8+k^2/16$.
Multiplying by the square $16$ gives
\[
        \Tr_3(Xa^2+4Yab_0+2Xb_0^2)+2h^2+k^2 .
\]
Set $\mathcal B(a,k)=\Tr_3(Xa^2)+k^2$. Completing the square
in $a$ identifies the displayed form over $\Q_2$ with
$\mathcal B\perp 2\mathcal B$. Indeed $1-2Y^2/X^2$ is one
modulo eight and hence a square in the unramified
cubic field by Hensel's lemma.

The determinant $\delta$ of $\mathcal B$ has square class $-1$.
The cubic trace discriminant is a square since the
extension is cyclic of degree three. The other factor
is the cubic norm of $X=-1+4c_0$, where $\Tr_3 c_0=4$,
so this norm is $-1+4\Tr_3 c_0\equiv-1\bmod8$.
Write $\epsilon$ for the Hasse invariant, the product
of the Hilbert symbols over unordered pairs of diagonal
entries. In rank four each entry occurs in three pairs,
so $\epsilon(2\mathcal B)=(2,2)_2^6(2,\delta)_2^3
\epsilon(\mathcal B)$. Hence
\[
  \epsilon(\mathcal B\perp 2\mathcal B)=(2,\delta)_2(\delta,\delta)_2
                 =(\delta,-2)_2=(-1,-2)_2=-1 .
\]
For the last sign, $x^2+2y^2=-1$ would require
$x,y\in\Z_2$ by the distinct valuation parities,
and is impossible modulo eight. This contradicts
the invariant $+1$ of the sum of eight squares.

\subsection{A cubic coefficient at discriminants eight and fifty-six}

Consider $(d,b,f,g)=(8,9,8,9)$ or $(56,7,7,8)$.
Write $\beta=\sqrt2$ or $\sqrt{-2}$ respectively,
the square root belonging to the dyadic part
of the quadratic character. Locally $n=v_2(D)$
is integral and $2^n/D$ has rational part one
modulo two over the unramified cubic base.
Thus $1-n=v_2(s)=-3$.

Take the columns at $P_0$ of $S_2,V'=S_2T_2^2S_2$.
On the eight the entries are $1/8,2/8$ and on
the odd axis they vanish, by isolation. On the
six dimension positions write the entries of
either column
\[
      m_j=(a_j+\beta b_j)/16,\qquad
         m_{j+3}=(a_j-\beta b_j)/16,\qquad j=0,2,4
\]
with integral $a_j,b_j$. Here and below,
when $d=56$ one may adjoin the unramified part
of the quadratic field to the local base.
For $S_2$ use Lemma~\ref{lem:localcolumns}.
For $V'$ use the proof of \eqref{eq:sixevint}
in the positive center. Choose $j$ as there and
let $S_*$ be the product of the odd Weyl elements.
Then $ST^jS=V'S_*^2$ and $S_*^4=1$.
The insertion for the $P_0$-column of $V'$ is
therefore $S_*^2P_0$. This is $P_0$ for $d=8$
but $P_3$ for $d=56=(-8)(-7)$, since the odd
diagonal at $-1$ acts trivially on the cubic
field and by the character $(-7/\cdot)$ on the
quadratic factor in the latter case.
Both insertions have twist one and $j$ is twice
an odd integer, so the coefficients of the
insertion class belong to an odd cyclotomic
field. Intersection with the dyadic field gives
$\Q(\beta)$ for the entries, and dyadic inertia
exchanges opposite indices. In both cases the
entries weighted by the codegrees are evaluations
of an integral class over a local splitting base.

Both matrices are symmetric and commute with
the odd cubic shifts. Thus $m_2=m_4$.
For $x=a_0-a_2,z=b_0-b_2$ pair two successive
differences of the shifted columns as in
Section~\ref{sec:sixrat}. With $D/16=A_0+\beta B_0$
the single common quadratic factor gives
\[
          A_0(x^2+\beta^2 z^2)+2\beta^2 B_0xz
                                      \equiv0\bmod8
\]
up to translation and choice of sign.
Here $A_0$ is a unit. Thus $x$ is even, then
$z$ is even, then $4\mid x$.

The cubic Fourier coefficients of the two
compressions are $x/8$ for the respective
columns. The induction sum gives $a_0+2a_2=7,6$
respectively. Thus the two coefficients are
$1/2,0$, since the first lies in $[-1/2,1]$
and the second in $[-1,1]$.
In the terminology of \eqref{li:trivial} the cubic
vector therefore has squared masses $1/2,0,1/2$
on the dyadic types
$(1,1),(-1/2,1),(0,-1)$, respectively.
Indeed use the joint spectrum in
Lemma~\ref{lem:sxpuodd}. The same distribution
holds for the conjugate vector. Apply the
odd projection bound separately on the types.
With $\omega$ a primitive cube root this gives
\[
      \sqrt b\,|2\widehat p_2+\widehat y_2|
              \le (|2+\omega|+1)/2 .
\]
Inversion at zero now gives
\[
  2s+Q<\frac2{\sqrt d}+\frac4{\sqrt{\operatorname{lcm}(d,b)}}
                         +\frac{\sqrt3+1}{\sqrt b}+10^{-6}.
\]
At $(8,9)$ the right side is less than $2.09$
against $13/6$. At $(56,7)$ it is less than $1.84$
against $29/14$.

\subsection{Discriminant thirteen and a sixteen}

Here $f=9,g=16$, so $s=119/144$,
$2s+Q=29/12$. The integer $n=v_2(D)$ is at
least five since $D/2^n$ reduces to one as
before and $\Tr(1/D)$ has valuation $-4$.
Also $n\le5$, since $\Tr D\equiv192\bmod256$
by the column at $B$, and $\Tr(D/2^n)$ is even.

The compression of $S_2$ on the six dimension
positions is symmetric circulant, with entries
in $\frac1{32}\Z$ by Lemma~\ref{lem:localcolumns}.
Write $c_j$ for its Fourier eigenvalues at
frequencies $j=1,2,3$. All are in
$\frac1{32}\Z$, by symmetry. Each is an average
of the first coordinates of the four types
\[
                 (1,1),(-1/2,1),(0,-1),(0,0).
\]
The upper bound in \eqref{eq:sxpuweight} at
$(x,z)=(2,1)$ has very little slack, since
\[
  \frac2{\sqrt{13}}+2\sqrt{3/7}+\frac{2\sqrt7}{\sqrt{91}}
                                      <29/12+.0021 .
\]
In the quadratic term the cost before division
by $\sqrt{13}$ is two only in the second type,
and at most one in the others. If $c_3>-1/2$,
the mass in the others is at least $1/48$,
losing at least $1/(48\sqrt{13})>.005$.
For the primitive term the cost before division
by $\sqrt{91}$ is $\sqrt7$ only in the first
type, and at most one elsewhere. If $c_1<1$
we lose at least $2(\sqrt7-1)/(48\sqrt{91})>.007$
on the pair. Here the masses are the same on
conjugate vectors, as the local level projections
are preserved by complex conjugation, or by
computing the masses from the unipotent averages.
Thus $c_3=-1/2$ and $c_1=1$.

On the primitive vectors $S_2$ is the identity.
On the alternating vector the projection of
$S_2$ to $T_2=1$ is $-1/2$ times that vector,
by the level-two standard representation.
Since the odd Weyl product preserves this
projection and is integral at two by
Theorem~\ref{thm:localintegral}, the primitive
coefficients of $p$ are integral at two and
twice the quadratic coefficient is integral.
For example, take the unnormalized vector
and read the coordinate at $P_0$ after the
full Weyl element. Inverting on the three odd
frequencies gives
\[
                  2(p_i-p_{i+3})\text{ integral at two}.
\]
It follows that $32p$ descends modulo sixteen
to the unramified cubic subring. Its norm
is then a square modulo eight. But the determinant
requires the class of $13\cdot9\cdot16$, with
odd part five modulo eight, a contradiction.

\subsection{A seven with a sixteen}

It remains to exclude $d=28,b=7,f=7,g=16$.
Here $v_7(D)=1$ by the conductor calculation
of Corollary~\ref{cor:sixsimpleprime}. The Weyl
element $S_7$ fixes $B$, and $S_7A=SA$ has
entry $1/7$ on $A$ and the six dimension
positions. On those six positions the column
of $7S_7$ at $P_0$ consists of the conjugates
of an integer $x$ in $\Q(\zeta_7)$ by
Lemma~\ref{lem:localcolumns}. The local diagonals
at seven act through the full cyclic group of
order six. Thus $\Tr x=6$ by the induction sum.
Each nonconstant Fourier coefficient of the
conjugates of $x$ has modulus at most $\sqrt7$,
by Lemma~\ref{li:projection} on this local group.

Write $x=\sum_{j=1}^6 a_j\zeta_7^j$ with integral
coefficients. Thus $\sum a_j=-6$. At nonconstant
frequencies the Fourier coefficients of the
conjugates are those of the $a_j$ on the
multiplicative group, up to conjugation of the
character and a Gauss sum of modulus $\sqrt7$.
Parseval gives $6\sum(a_j+1)^2\le5$, so $x=1$.

We use the resulting zero on the cubic mode.
For its unit vector $z$ project $S_7 z$ onto
the $T_7$-fixed space. The result has norm at
most $1/\sqrt7$ and is orthogonal to $\bar z$.
The remaining factors on this mode have trivial
diagonal character. In the compression computing
$2\widehat p_2+\widehat y_2$ they contribute
\[
                 a(2c+\omega b_0),\qquad -1/3\le a\le1 ,
\]
with $(c,b_0)$ the four dyadic types, $a$ the
product over odd primes other than seven, and
$\omega$ a primitive cube root coming from
Bruhat at seven. We can subtract a scalar from
this operator by the orthogonality just proved.
For $\Im\omega>0$ take $\mathrm i/\sqrt3$ and
otherwise its conjugate. The distance to the
scalar is at most $\sqrt{7/3}$ at both endpoints
for each of the four types. Consequently
\[
       2s+Q < 6/\sqrt{28}+2/\sqrt3+10^{-6}<2.29 ,
\]
contradicting $2s+Q=3-3/7-4/16$.
This proves Theorem~\ref{thm:sixdyadic}.%

\section{Two sevens and three rotations}
\label{sec:sixseven}

\begin{theorem}\label{thm:sixseven}
In the setting of Theorem~\ref{thm:sixdyadic}
the pair $(7,7)$ at $(28,7)$ does not occur.
\end{theorem}

Here the local calculation at seven gives an
equality on each nontrivial mode. The resulting
phases are useful even though the remaining
local Weyl elements need not preserve the span
of the induction labels.

\subsection{The local equality}

Use the positive center. The supplementary
field is $\Q(\sqrt{-7})$ by
Section~\ref{sec:sixpositive}. Both supplementary
labels are fixed by every local factor away
from seven. We have
\[
      s=Q=\Tr z=5/7,\qquad
          z_i=i\left(\sum_X d_X\Re\nu_3(X)/D\right).
\]
Indeed use Proposition~\ref{li:rotation} at powers two
and three. The column $z$ on the dimension labels
is the vacuum column of $U=(ST^3S+ST^{-3}S)/2$.
Index the Galois group by $j\bmod6$ using the
image of $3^j$ on the seven-part and the identity
at two.

As at the end of Section~\ref{sec:sixdyadic}
the column at $P_0$ of $7S_7$ on the six dimension
positions consists of the conjugates of an integer
$x$ in $\Q(\zeta_7)$. Indeed $v_7(D)=1$, since
the supplementary factor has conductor the maximal
ideal and pairs with the unique dimension factor
as in \eqref{eq:sxsprime}. We have $\Tr x=5$
since each supplementary entry of this column
is one. Writing
$x=\sum_{j=1}^6 a_j\zeta_7^j$, Parseval gives
\[
         \sum_j a_j=-5,\qquad
                   \sum_j(a_j+5/6)^2\le5/6 .
\]
Hence $\sum a_j^2\le5$, so
$x=1+\zeta_7^h$ for $1\le h\le6$. All five
local projection bounds are equalities.

Put $\xi=\exp(2\pi\mathrm i/6)$, $w=\xi^k$
and
\[
       t_k=\frac1{7}\sum_{j=0}^5 w^j\zeta_7^{h3^j},
       \qquad v_k=6^{-1/2}\sum_{j=0}^5 w^j P_j.
\]
The projection of $S_7 v_k$ to the $T_7$-fixed
space is exactly $t_k\overline v_k$ at $k\ne0$.
Its coefficient on that vector follows from
the diagonal action and its modulus $1/\sqrt7$
uses the whole bound. In particular the other
local factors in each Fourier entry now occur
as an expectation on a single vector.

\subsection{Keeping the phases}

We give the small convex sets used for evaluating
these expectations. For $k=1,2,3$ the triple
$(\widehat p_k,\widehat y_k,\widehat z_k)$ is
in the convex hull of the following points.
\begin{equation}\label{eq:sxsev}
       t_k\big(ace,\ w^2 b_0ce,\ w^4 ad_0e\big).
\end{equation}
Here use
\[
  (c,d_0)=(1,1),(-1/3,1),(0,-1/2),(0,0)
\]
for the factor at three.
For $k=2$ take $e=1,-1/5$ and
\[
        (a,b_0)=(1,1),(-1/2,1),(0,-1),(0,0).
\]
For $k=1,3$ take $e=1$ and
\[
   (a,b_0)=(\pm\mathrm i/2,0),(0,\pm\mathrm i).
\]

To prove this, use the upper triangular types
as in Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, \cite[Lemma~7.5]{R7}. At seven
Bruhat gives the multipliers $w^2,w$ at two
and three since $3^2\equiv2\bmod7$.
At two the character is trivial for $k=2$ and
the character of conductor four for odd $k$.
Its value on three is therefore $(-1)^k$,
giving $w^4$ for the full multiplier at three.
At the prime three the pairs are just the
unramified Weyl coefficient and the Hermitian
third rotation of \eqref{li:trivial}. The factors
at the remaining primes give a common real
coefficient in $[-1/5,1]$.

At two in the ramified case the compressed
Weyl element has norm at most $1/2$ and
is skew-Hermitian since its square before
compression acts by $-1$. The compressed
second rotation is also skew-Hermitian.
Indeed the lower unipotents of parameters
$2,-2$ have opposite compressions by
$U(b)L(t)=L(t/(1+bt))D(1+bt)U(b/(1+bt))$
with $1+bt=-1$. Here $U(b),L(t)$ denote
the upper and lower unipotents. The two
compressions have disjoint level support by
the local calculation of Lemma~\ref{li:shell}.
This gives the last four vertices, absorbing
$e$ in their convex hull. The local operators
at distinct primes commute, so their joint
projections give the claimed convex combinations.

\subsection{The third indicator}

For clarity the table gives lower bounds on the
three nonconstant contributions to six times
each indicated expression. Combine $k=1,2$ with
their negatives in their respective columns.
The entries are rounded down.
\[
\begin{array}{c|l|rrr}
h&\text{expression}& k=1 & k=2 & k=3\\\hline
1,6&p_0&-.147&-.339&-.190\\
2,5&p_0&-.229&-.048&-.190\\
3,4&p_0+p_1&-.604&-.678&0\\
   &p_0+p_2&-.229&-.024&-.378\\
   &p_0+p_3&0&-1.259&0\\
   &p_0+p_4&-.147&-.678&-.378\\
   &p_0+p_5&-.522&-.024&0\\
   &2p_0+y_0+z_0&-.604&-.630&-.567
\end{array}
\]
Here are explicit arithmetic instructions to
verify the bounds. At a vertex of \eqref{eq:sxsev}
write $(P,Y,Z)$ for its coordinates. Take the
minimum of the real parts of $P$,
$(1+w^{-j})P$ or $2P+Y+Z$, respectively,
multiplying by two except for $k=3$.
The last expression in the table uses
$(x,z)=(2,1)$ from Section~\ref{sec:sixpositive}
with one third rotation added. For the sums
defining $t_k$ one can use the intervals of
radius $10^{-7}$ about
\[
\begin{array}{c|rr}
j& \Re\zeta_7^j&\Im\zeta_7^j\\\hline
1& .62348980& .78183148\\
2&-.22252093& .97492791\\
3&-.90096887& .43388374
\end{array}
\]
by the cubic for $2\Re\zeta_7^j$ in
Section~\ref{sec:sixsame} and positive square
roots. The zeros use $1+w^{-j}=0$. Changing
$h$ to $7-h$ changes $t_k$ by $(-1)^k$.

The constant contribution of each single term
is $5/7$. The first two rows contradict
$p_0<2^{-1024}$. The others, using also
$|y_0|\le\sqrt{8p_0}$, imply
\[
                 p_j>.024\ (j\ne0),\qquad z_0>.175 .
\]
Include both supplementary positions in character
inversion. At every non-Perron position $i$ the character
value on each simple is less than seven in modulus
by the row norm. Thus
\[
      z_0d_X-49<\Re\nu_3(X)
               \le N_{XX}^{X^*}<d_X^3/D+7 .
\]
For the first error use the entries of the
$U$-column, each of modulus at most one, and
character inversion. For the last use the same
inversion and Cauchy--Schwarz on two of the
three factors. Hence each $d_X\ge2^{20}$ has
$d_X^2/D>.17$. Two simples below $2^{20}$
have product of dimension below $2^{40}$, less than
the lower bound for any simple above the gap.
The small simples therefore form a fusion subcategory,
which is proper by the lower bound on $D$.
Every nonunit simple generates by
Corollary~\ref{cor:sexprimitive}.
Thus all seven nonunit simples have
$d_X^2/D>.17$, a contradiction. This proves
Theorem~\ref{thm:sixseven}.%

\section{A nine at discriminants thirteen and twenty-eight}
\label{sec:sixnine}

\begin{theorem}\label{thm:sixnine}
In degree six with even norm the conductor pair
$(d,b)$ belongs to
\[
           (5,7),\ (5,9),\ (5,13),\ (8,7),\
                                  (13,13),\ (21,7).
\]
\end{theorem}

By Theorems~\ref{thm:sixdyadic} and~\ref{thm:sixseven}
only the pairs $(9,9)$ at $(13,7)$ and $(7,9)$
at $(28,7)$ remain to be excluded. In both cases
the supplementary characters are rational.

\subsection{The possible third entries at nine}

\begin{lemma}\label{lem:sxnine}
In the positive center in degree six, let $B$
be a rational supplementary axis of codegree nine.
Then
\[
              \chi_B(\nu_3)\in
                   \{0,(3+\sqrt{-3})/2,(3-\sqrt{-3})/2\}.
\]
\end{lemma}
\begin{proof}
Write $u_3=\chi_B(\nu_3)$ and
$\omega=\exp(2\pi\mathrm i/3)$. This value is
in $\Z[\omega]$ and vanishes modulo $1-\omega$
by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}. On each dimension
position the column at $B$ of $ST^3S$ has
entry $u_3/9$. Indeed the indicator with
insertion $B$ has coefficients in $\Q(\omega)$,
disjoint from $K$. Apply the insertion formula
and extend the dimension automorphisms fixing
$\omega$. The eight induction entries sum to one,
giving
\[
              6|u_3/9|^2+|1-6u_3/9|^2/2\le1 .
\]
Writing $u_3=(3a+b\sqrt{-3})/2$ with
$a,b\in\Z$ of the same parity, this says
$(12a-9)^2+48b^2\le189$, proving the claim.
\end{proof}

\subsection{A common trace at three}

\begin{lemma}\label{lem:sxnthree}
Suppose both supplementary codegrees are rational,
three splits in the quadratic subfield and is
inert in the cubic subfield, and $v_3(s)\le-2$.
Then $n=v_3(D)=1-v_3(s)$ and $W=3^n/D$ satisfies
\[
     W\equiv C\bmod3,\qquad \Tr W\equiv6C\bmod9
                       \qquad(C=\pm1).
\]
\end{lemma}
\begin{proof}
We have $3\mid fg$ since $s=1-1/f-1/g$.
Every dimension position meets a supplementary
axis in residue by Lemma~\ref{lem:pureprime}.
The simultaneous induction units evaluate to
one on both supplementary positions. Thus all
six translates of $W$ have the same residue.
The two cubic factors are unramified, so
$W=C+3X$ with $C=\pm1$ locally.
Since $\Tr W=3^n s$ is divisible by three,
$n\ge3$.

Take the cubic automorphism $\sigma$ inducing
Frobenius on each factor. Taking the unit coefficient of
$(U_\sigma-1)^2$ for the corresponding simultaneous
unit (or its inverse according to the orientation
of $\sigma$) gives
\[
          \Tr((\sigma W-W)^2/W)\in3^n\Z_3.
\]
Dividing by nine gives $\Tr((\sigma X-X)^2)=0$
in residue. On either cubic residue field
$\tr((\sigma x-x)^2)=-(\tr x)^2$ by expansion
in characteristic three. The sum of two squares
over $\F_3$ vanishes only when both vanish.
Thus $\Tr W\equiv6C\bmod9$, giving the claim.
\end{proof}

\subsection{The two nines}

At $(d,b)=(13,7)$ three splits in the quadratic
field and is inert in the cubic field. Both axes
are rational of length nine and $s=7/9$, so
$n=3$ by Lemma~\ref{lem:sxnthree}.
Apply Lemma~\ref{lem:sixwitt}, whose proof is
independent of the sextic exclusions. The character
coordinates of the based lattice are self-dual for
\[
              \Tr_K(x^2/D)+y^2/9+z^2/9
\]
as all characters are real. At three, the two
axes are unimodular after rescaling. The field
summand, after removing a square power of three,
is $3^{-1}$ times a unimodular form. Its reduction
is the sum of two identical forms
$C\tr(x^2)$ on the cubic residue field. Its
determinant is a square, contrary to the required
class $(-1)^3$ in rank six.

\subsection{The seven and the nine}

Here $s=Q=47/63$. The calculation at seven
at the end of Section~\ref{sec:sixdyadic}
applies without change. In particular
\begin{equation}\label{eq:sxncub}
                  |2\widehat p_2+\widehat y_2|\le1/\sqrt3 .
\end{equation}
We need also the compression at three.

Three splits in $\Q(\sqrt7)$ and is inert in
the cubic field. Thus Lemma~\ref{lem:sxnthree}
gives $v_3(D)=3$ and $6C\equiv27s\equiv6\bmod9$,
so $C=1$. All six dimension positions meet $B$
at three by Lemma~\ref{lem:pureprime}, since
$A$ is isolated.

Let $c_j$ be the Fourier eigenvalues at frequencies
$j=1,2,3$ of the compression of $S_3$ on the six
dimension labels. It is symmetric circulant since
the diagonals away from three give all six shifts.
The first column has the form
\[
             \frac1{27}(a_0,a_1,a_2,a_3,a_2,a_1),
                     \qquad a_i\in\Z .
\]
This follows by Lemmas~\ref{lem:localcolumns}
and~\ref{lem:sxnthree}. Its entries sum to $8/9$
since $S_3 B=SB$ and $S_3 A=A$. All $a_i$ are
one modulo three. Indeed $S_3$ is $S$ times
a matrix integral at three. Thus the column
weighted at the targets by the codegrees gives
evaluations of an integral class over a local
splitting base. Its value at $B$ is one, and
$i(D)/27$ has residue one. In particular
\[
    c_2=\frac{24-3(a_1+a_2)}{27}\in\tfrac13\Z,\qquad
    c_1-c_3=\frac{a_1-a_2}{9}\in\tfrac13\Z .
\]

The local eigenvalues on upper triangular
invariants at three are $1,-1/3,0$. Their
absolute values are bounded by the affine
function $x\mapsto(1+x)/2$. Decompose a unit
Fourier vector and its conjugate by these
local eigenspaces. They have the same masses,
since the level projections on the invariant
vectors are averages over lower unipotents,
preserved by complex conjugation. Alternatively
use the arithmetic mean of their masses in
Cauchy--Schwarz, since the expectations $c_j$
are equal at opposite frequencies. The local
factor at three in $2S+V$ is the same for both
terms. We obtain
\[
 |2\widehat p_j+\widehat y_j|\le
        \frac{1+c_j}2
       \begin{cases}
          \sqrt{3/7} & j=2,\\
          1/\sqrt7 & j=1,3
       \end{cases}
\]
by the other local bounds in \eqref{eq:sxpuweight}.

If $c_2<1$ then $c_2\le2/3$, giving
\[
        3s <(3+5\sqrt3/3)/\sqrt7+10^{-6}<2.226 .
\]
Thus $c_2=1$ since $3s=47/21$. But this requires
$a_1+a_2=-1$, so $c_1\ne c_3$ and
$(1-c_1)+(1-c_3)\ge1/3$.
Using \eqref{eq:sxncub} on the cubic frequency
now gives
\[
        3s <(3-1/6)/\sqrt7+2/\sqrt3+10^{-6}<2.226 .
\]
This final contradiction proves
Theorem~\ref{thm:sixnine}.%

\section{A bound for the smaller positive codegree}
\label{sec:sixbound}

\begin{theorem}\label{thm:sixbound}
In the sextic positive case of Theorem~\ref{thm:sixnine},
the sum $w=1/f+1/g$ satisfies the strict lower bounds
in the last column. In particular $f<44$.
\[
\begin{array}{cc|rrr|r|r}
 d&b&x&y'&z'&M\text{ below, upper bound}&w\text{ exceeds}\\\hline
 5&7 &25&7&9 &30.797&.047\\
 5&9 &18&9&10&23.306&.101\\
 5&13&28&15&2&35.839&.124\\
 8&7 &3&1&1 &3.3183&.128\\
13&13&5&3&2&7.665&.046\\
21&7 &26&7&11&30.738&.067
\end{array}
\]
\end{theorem}

To apply the third rotation without an a priori
bound on the larger supplementary codegree, we
use its divisibility into $D$ to estimate the
non-Perron contributions.

\subsection{A small third entry}

\begin{lemma}\label{lem:sxzsmall}
If $s+Q\ge1.52$, then $p_j>2^{-16}$ for $j\ne0$
and $z_0\le1/7+2^{-36}$ in the notation of
Section~\ref{sec:sixseven}.
\end{lemma}
\begin{proof}
For $j\ne0$ we have
\[
       s+Q\le3(p_0+p_j+|y_0|+|y_j|)
       +\frac12\sum_{\eta\ne1}|1+\eta(j)|H_\eta(1,1)
\]
by inversion, using the costs of
Section~\ref{sec:sixpositive}. For $j$ of
order six, three and two the last term is
respectively at most $1.20,1.475,1$ in the
six fields. If $p_j\le2^{-16}$, use
$|y_j|\le\sqrt{8p_j}$ and $p_0<2^{-1024}$
to obtain $s+Q<1.51$.

Consequently $N(D)<2^{80}D$. The supplementary
codegrees divide $D$ by the induction dimensions.
Since $g$ is rational or has conjugate $f>1$,
\[
                   g^3\le N(D)<2^{80}D.
\]
Thus all non-Perron character values on simples
have modulus less than $B=2^{14}D^{1/6}$.
By the same character inversion as in
Section~\ref{sec:sixseven},
\[
                    z_0d_X<d_X^3/D+8B .
\]
If $z_0>1/7+2^{-36}$, then
$d_X\ge D^{2/9}$ implies $d_X^2/D>1/7$
since $8B/D^{2/9}<2^{-36}$. The simples of
dimension less than $D^{2/9}$ are closed under
products since $D^{4/9}<\sqrt{D/7}$. They form
a proper fusion subcategory. Simplicity and
the seven nonunit terms in $D$ give the
contradiction.
\end{proof}

\subsection{Three rotations with a cubic character at three}

Write $Z=\Tr z$. The three columns $p,y,z$
on the dimension positions correspond to
$S,V,U$ in the positive center, as in
Section~\ref{sec:sixseven}. On the six positions
the full blocks have entries $p_{i+j},y_{i+j},
z_{i+j}$. For the third rotation one can fix the
insertion, extend the dimension automorphism
fixing $\zeta_3$ and take the average of the
two rotations. Indeed the trace with twist-one
insertion lies in $\Q(\zeta_3)$ and the average
is rational. Use symmetry to identify the
first row.

Let $m$ be the conductor of a nonconstant
character $\eta$. For the nonnegative weights
in the theorem put
\[
 J_\eta=
 \begin{cases}
  \max\big\{z'/\sqrt m,\
    \max_{j=1,-1/3}
       H_\eta(jx+\eta(3)z',jy')\big\}&3\nmid m,\\
  \max\{3z'/(2\sqrt m),H_\eta(x,y')\}&3\mid m .
 \end{cases}
\]
Then
\begin{equation}\label{eq:sxthird}
  |x\widehat p_\eta+y'\widehat y_\eta+z'\widehat z_\eta|
                       \le J_\eta,\qquad
          M=\sum_{\eta\ne1}J_\eta .
\end{equation}
For $3\nmid m$ use \cite[Lemma~7.5]{R7}.
For $3\parallel m$ use the improvement in
Section~\ref{sec:octthird}. We include the case
$9\mid m$, where the local character has conductor
nine. The Weyl term at three is supported on
level dividing nine, and the two third rotations
on its orthogonal complement by Lemma~\ref{li:shell}.
In the lower unipotent average of \eqref{li:gauss},
the two signs use disjoint additive frequencies.
Indeed on replacing $3$ by $3u$, $u=1+3j$, the
character factor is a primitive cube root to
the power $j$ up to inversion. The frequencies
for the two signs must therefore have opposite
nonzero residues modulo three at conductor
twenty-seven. More explicitly the average over
$u\equiv1\bmod3$ first kills conductors above
twenty-seven by averaging over $u\equiv1\bmod9$.
On a lower character $t\mapsto\zeta_{27}^{lt}$,
the two averages then contain
\[
  \frac13\sum_{j=0}^2
             \zeta_3^{(a\pm l)j},\qquad 3\nmid a .
\]
The half-sum has norm at most $1/2$ before
applying the upper triangular projections,
also if each sign is multiplied by a phase.
The remaining primes cost at most $3/\sqrt m$.
This proves \eqref{eq:sxthird}.

\subsection{The invariant component}

On the normalized sum of the six dimension
positions the three expectations are $s,Q,Z$.
The joint bound of \cite[Lemma~3.11]{R7} on upper
triangular invariants gives, for nonnegative
weights,
\begin{equation}\label{eq:sxweights}
 xw+y'(1-Q)+z'(1-Z)
 \le w\big(x+\max(8y'/5+9z'/5,\,2y'+z')\big).
\end{equation}
Indeed the triples $(s,Q,Z)$ lie in the convex
hull of
\[
 (1,1,1),\quad(-1/2,1,-1/2),\quad(-1/3,-1/3,1),
       \quad(1/6,-1/3,-1/2),\quad(0,-1,0).
\]
This also follows immediately by multiplying the
two unramified pairs in \eqref{eq:sxsev} with
common factor $1$ or $-1/5$. Test the displayed
inequality at the vertices.

Suppose one of the bounds in
Theorem~\ref{thm:sixbound} fails. Since
$Q\ge1-2w$ we have $s+Q\ge2-3w>1.52$.
By Lemma~\ref{lem:sxzsmall}, inversion at zero
in \eqref{eq:sxthird} gives
\[
        xs+y'Q+z'Z<M+6z'/7+10^{-7}.
\]
Together with \eqref{eq:sxweights} this gives
\[
 w>\frac{x+y'+z'/7-M-10^{-7}}
               {x+\max(8y'/5+9z'/5,\,2y'+z')} .
\]
For checking $M$, use the quadratic phases
$-1$ at two when defined and $-1,-1,1$ at
three for $d=5,8,13$. At two take cubic phase
$\omega$ a primitive cube root. Then at three
use $\bar\omega$ for $b=7$ and $\omega$ for
$b=13$. Multiply phases for the primitive
mode when defined. In the order of the table
the three integers $36m J_\eta^2$ at orders
two, three and six are
\[
 \begin{array}{rrr}
8100&10512&39312\\
6084&8748&20412\\
28224&21492&55764\\
144&171&468\\
1521&900&1116\\
14400&11025&32652
 \end{array}
\]
by substitution. This gives the claimed bounds
and proves Theorem~\ref{thm:sixbound}.%

\section{The positive columns at two conductor pairs}
\label{sec:sixsmall}

We apply the preceding bounds at $(5,13)$ and
$(8,7)$. In both fields the quadratic mode is
particularly restrictive. At the second conductor
pair we use the extra information at two obtained
in Section~\ref{sec:sixdyadic}.

\begin{proposition}\label{prop:sixsmall}
At $(d,b)=(5,13)$ the remaining equal codegrees
and sums $u+v$ are $(8,0),(16,4)$, writing
the common codegree first. In the irrational case
the remaining parameters $(r,k)$ belong to
\[
                 (1,5),\quad(16,10),\quad(16,16).
\]
At $(d,b)=(8,7)$ the rational pairs are reduced to
$(7,7),(8,8),(8,9)$. The eight in the equal pair
has $u+v=0$. The irrational pairs are reduced to
\[
                     (r,k)=(4,14),(32,32),(32,36).
\]
\end{proposition}

\subsection{The finite tests}

Use the loops of Section~\ref{sec:sixpositive}
with $w>.124,.128$ respectively. At irrational
codegrees the argument with $(x,z)=(2,1)$ gives
$2(2+v)/g>.33$, so $g<400$ and $r<400$.
At equal codegrees use $h_0\le16$, and at distinct
integers test initially $g<512$. The program
\rankfile{checks/sixsmall.py}{\nolinkurl{checks/sixsmall.py}} gives the following
results. For irrational pairs we include all
the parameters before the further local tests.
\[
\begin{array}{cc|r|l}
d&b&r& k\\\hline
5&13&1&4,5,6,8\\
 &&5&15,20\\
 &&16&10,11,12,14,16\\
8&7&4&10,12,14\\
 &&32&32,36,40,44
\end{array}
\]
For equal codegrees the tests give the pairs
in the proposition and $(9,9)$ in either field.
For distinct integral codegrees they give
\[
\begin{array}{cc|rr|l}
d& b & f&g & \text{conditions}\\\hline
5&13 &9&16&\\
8&7  &9&16,25,32&\\
8&7  &8&9&u=0,2\\
8&7  &8&16&(r,l)=(\pm2,-4)\\
8&7  &8&25,36,49,81,100,121&u=2,\quad r=l=0\\
 &&8&169,196,225,289,324&u=2,\quad r=l=0\\
\multicolumn{2}{c|}{\text{both}}&8&72,200&
                 u=2,\quad r=1,\quad l=0,2\\
5&13&8&392&u=2,\quad r=1,\quad l=0,2
\end{array}
\]
Here $r,l$ in the integral case always denote
the entries of the two columns at the smaller
codegree, as in Section~\ref{sec:sixrat}.

\subsection{A large second integer}

Take now $g\ge512$. Since $w>.124$ we need
$f=7,8$. The seven is possible only at $(8,7)$.
There the local paired block at seven has three
dimension positions and $A$. Thus $r=-3$ by
the block sum, exactly as in
Section~\ref{sec:sixcolumns}. But then
$g C_{BB}=g-6+3g/7>g$.

For the eight we have $u=2$. Indeed use
$2s+Q<2.551$ by \eqref{eq:sxpuweight},
$|v|\le\sqrt{8g}$ and the even integer
$|u|\le8/\sqrt6$. Hence $v\le2$ by $Q\ge2s-1$.
The $B$ diagonal of $I-V$ gives
$l\ge-48v/g>-1$. Also $2r-l\ge0$ by
$I-2C+V$ at $A$. The power-of-two estimate
at $A$ in Section~\ref{sec:sixpositive} gives
\[
                    r^2+l\le3 .
\]
Consequently $r=0,l=0$ or $r=1,l=0,1,2$.

We treat $r=1$ here and in the finite list
simultaneously. The principal block congruence
\eqref{eq:sixeight} gives $v_2(D)=v_2(g)=3$.
By the determinant $d=5$. Here $l$ is even.
Indeed the weighted $V$-column at $A$ is an
integral class, with value $i(D)/4$ on dimension
positions and $gl/8$ at $B$. These positions
have common dyadic residue.

\subsection{An odd off-diagonal entry}

For $r=1,l=0$ use the proof for these entries in
Section~\ref{sec:sixcolumns}. For precision, the
positive insertion class $\nu^A$ has evaluations
$(D/4,-4,0)$. Its coefficients are odd by
$\tau((FA-1)X^2)=0\bmod2$ on simples $X$,
by the half-difference pairing in
Section~\ref{sec:sixcolumns} applied to the
positive order. Here $\tau$ denotes the unit
coefficient. Thus with $g=8m$,
\[
       \Tr D/16+2\equiv0\bmod8,\qquad
       \Tr D/8+1+m\equiv0\bmod8 .
\]
As there, $m\equiv3\bmod8$ makes the half of
$FA-1$ pair nontrivially in residue with the
sum of the half-differences of the translated
units. This contradicts integrality of the pairing.

At $r=1,l=2$ the induction entries of $SA$ are
all $1/8$ and $V_{AA}=-3/4$. Thus off induction
$SA$ is supported on twists of square $-1$.
It is the full principal block at two by
Corollary~\ref{li:support} and the fact that
$D/8$ is a unit there. All eight induction
vectors lie in the block, and are fixed by
the dyadic upper triangular group. For each
such vector $z$, the projection of $S_2z$ onto
$T_2^2=1$ is $S_2 E_1 z$ as in
Section~\ref{sec:sxpueight}. Within the block
this projection lies on induction, since the
twists are of two-power order. In particular
it has no $T_2=-1$ part. The level-two standard
type therefore has zero mass, by the two
sign masses in Section~\ref{sec:sxpueight}.
We conclude that $S_2 E_1 z$ is the projection
of $z$ onto local invariants. Thus the compression
of $S_2$ to induction is an orthogonal projection.

On the three-dimensional span of $A,B$ and the
sum of the dimension positions this projection
fixes the full sum $\mathcal I$ and kills
$A-\mathcal I/8$, since $S_2 A=SA$.
The span is stable by the odd diagonals.
The expectation on the normalized dimension
sum is $3/4$ or $3/4+1/7$ according as the
third orthogonal line is killed or fixed.
The latter number is impossible by integrality
at seven. On the cubic Fourier vector the
projection has coefficient $c=0$ or $1$.
But $(3/4+2c)/3$ is integral at three by
summing the two opposite entries of the
circulant compression at the vacuum.
Thus $c=0$. The cubic coefficient of $p$
vanishes, since it uses only dyadic level two.
Now $s\ge7/8-1/72$, whereas
$1/\sqrt5+2/\sqrt{65}<.70$, contradicting
inversion at zero.

\subsection{A zero off-diagonal entry}

Take $f=8$, $u=2$, $r=l=0$. If $d=5$,
the argument at the two even values of $r$
in Section~\ref{sec:sixcolumns} applies directly.
Indeed the determinant forces $v_2(g)$ odd
and at least three, and $n=v_2(D)>3$,
$v_2(g)<n$ by \eqref{eq:sixeight}.
The trace satisfies $\Tr D\equiv32\bmod64$.
But $D/2^n$ reduces to one by the common residue.
Thus $n=4$, $v_2(g)=3$, and inversion of the unit
modulo four gives the contradiction
$\Tr(D/16)\equiv2\bmod4$ and $16s\equiv0\bmod4$.

Suppose $d=8$. If $g$ is odd, the cubic estimate
in Section~\ref{sec:sixdyadic} gives
\[
      5/2-3/g=2s+Q
          <2/\sqrt8+4/\sqrt{56}+(\sqrt3+1)/\sqrt7
                                  +10^{-6}<2.28 .
\]
Indeed $v_2(D)=4$ as before, since $v_2(s)=-3$,
and only the isolation of the odd axis at two was
used. Thus $g<14$.

For even $g$ consider $S_2 B$. Since $S_2A=SA$, the entry of
$S_2$ between $A$ and $B$ is zero. The entries
at the dimension positions of $S_2 B$ are
all the same by the diagonal action. Write
them $t$, so the diagonal entry at $B$ is
$1-6t$. Since $B$ is rational, $t$ is dyadic
rational with denominator dividing $g$ by
Lemma~\ref{lem:localcolumns}. It is nonzero,
for otherwise $S_2 B=B$ and the twists on $SB$
have odd order, contrary to Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.
The lower bound $1-6t\ge-1/2$ is strict:
equality would put $B$ entirely in the level-two
standard type, so that the $T_2$-fixed projection
of $S_2 B$ is just $-B/2$. Hence $0<t<1/4$.
This excludes $v_2(g)\le2$, in particular all
remaining even $g$ in the finite list in this case.
For $g\ge512$ the inequality $w>.128$ itself
excludes $f=8$.

\subsection{The other rational entries}

The entries $r=\pm2$ in the table give precisely
the hypotheses of the trace form argument in
Section~\ref{sec:sixdyadic}, excluding $(8,16)$
at $(8,7)$. Three is
inert in the quadratic and cubic subfields in
both cases of this section. Thus
Lemma~\ref{lem:sixthree} excludes the two nines
and the pairs $(9,16),(9,25)$. At a common nine
the supplementary algebra is split by the
discriminant argument of
Section~\ref{sec:sixpositive}.

For $(9,32)$ at $(8,7)$ we have $v=2$,
$2s+Q=3-3/9-4/32$. We use again the two
dyadic columns in Section~\ref{sec:sixdyadic}.
This time $v_2(D)=6$ by the determinant,
common residue and $v_2(s)=-5$. On the six
positions the entries of $V'=S_2 T_2^2 S_2$
now have denominator $64$, with numerators
$a_j\pm\sqrt2 b_j$ as there. For $x=a_0-a_2$,
$z=b_0-b_2$ the same difference pairing gives
\[
             A_0(x^2+2z^2)+4B_0xz\equiv0\bmod32
          \qquad (D/64=A_0+\sqrt2 B_0).
\]
Thus $8\mid x$, by
the distinct valuations of $x^2$ and $2z^2$,
the mixed term having higher valuation than
their minimum. The column sum gives
$a_0+2a_2=30$ by the entry $2/32$ on the
thirty-two. Hence the cubic coefficient
$x/32$ is a multiple of $3/4$, at most $3/4$.
At least $1/8$ of the cubic vector is therefore
off level two in squared mass. On this part
the dyadic cost in $2S+V$ is at most one in
place of $\sqrt3$. This gives
\[
              2s+Q<2/\sqrt8+4/\sqrt{56}
                   +\frac{7\sqrt3+1}{4\sqrt7}
                              +10^{-6}<2.49 ,
\]
impossible.

\subsection{The first tests at irrational codegrees}

For $(5,13)$ the entries with $k=6,11,12,14$
have a prime $l=3,11,3,7$, respectively,
of valuation one in $k$, unramified and inert
in the cubic field and unramified in the quadratic
field. For $(8,7)$ use the same argument with
$l=5,3,5,11$ at $k=10,12,40,44$, respectively.
The two supplementary axes must pair with
each other as in Section~\ref{sec:sixgold},
since Frobenius squared fixes each but no dimension
position. Yet $w$ is not integral there.
At $(5,13)$ and $k=15$ the pairing at three
still holds. Hence $(R_A-R_B)/(3\sqrt5)$ for
the two character rows is an integral vector
of squared length $(f+g)/45=1$. This is
impossible by orthogonality to the dimension row.

At $(5,13)$ we must also exclude $r=1,k=4,8$
and $r=5,k=20$. In these three cases the two
supplementary rows are distinct in dyadic
residue. Indeed $r$ is odd and the simultaneous
units have entries $f/g,g/f$. As in
Section~\ref{sec:sixgold}, the two blocks have
alternate triples of dimension positions with
one supplementary axis apiece. Pairing the
block sums with the two rotations gives
\[
                   |\widehat p_3+\widehat y_3|
                                 =|\epsilon+\delta| .
\]
In the three cases $|\epsilon+\delta|\le\sqrt5/10$
by the tested $a_0,c$ of Section~\ref{sec:sixpositive}.
But $s+Q\ge3/2$, whereas inversion gives
\[
          s+Q<\sqrt5/10+\sqrt{7/13}
                            +2\sqrt{3/65}+10^{-6}<1.39 .
\]
This proves Proposition~\ref{prop:sixsmall}.%

\section{The cubic conductor thirteen with discriminant five}
\label{sec:sixthirteen}

\begin{theorem}\label{thm:sixthirteen}
The conductor pair $(5,13)$ does not occur in
the positive sextic problem.
\end{theorem}

We need two refinements of the estimates on
rotations. The first uses just one short relation
among the simple dimensions.

\begin{lemma}\label{lem:sxshort}
Under the hypotheses of Lemma~\ref{lem:sxzsmall},
suppose a vector $R\in\Z^8$ is orthogonal to
the dimension row, $|R_{\one}|\le1$, and
$\sum_{X\ne\one}R_X^2=m$ is odd. Then
\[
           z_0\le\frac1{6+(1+1/\sqrt m)^2}+10^{-7}.
\]
\end{lemma}
\begin{proof}
The sum of the seven tail entries of $R$
has absolute value at least one. If $z_0$ exceeds
the proposed bound, it suffices here to consider
$z_0>10^{-7}$. The proof of
Lemma~\ref{lem:sxzsmall}, using simplicity again,
gives $d_X/\sqrt D\ge a=\sqrt{z_0-2^{-36}}$
for every nonunit. Indeed the gap above $D^{2/9}$
still implies closure of the small objects.
Write $d_X/\sqrt D=a+e_X$ for these seven
objects. With $e_X\ge0$ we have
\[
           a\le D^{-1/2}+\sqrt m\,\|e\|,
   \qquad 1\ge7a^2+2a\|e\|+\|e\|^2 .
\]
Thus $1\ge6a^2+(a+(a-D^{-1/2})/\sqrt m)^2$,
proving the estimate.
\end{proof}

\subsection{Equal codegrees}

By Proposition~\ref{prop:sixsmall} these are
eight and sixteen with $(s,Q)=(3/4,1),(7/8,3/4)$
respectively. We have $Z=s$ by isolation at three.
Both satisfy $s+Q>1.52$. For the two cases take
the following weights in \eqref{eq:sxthird}.
The middle triple gives $4mJ_\eta^2$ at the
three orders $2,3,6$ with $m$ the conductor.
\[
\begin{array}{c|rrr|rrr|c}
 &x&y'&z'&&&&z_0\text{ exceeds}\\\hline
8   &17&10&2&1225&919&2548&.146\\
16  &11&6&1&484&372&988&.138
\end{array}
\]
Indeed $6z'z_0>xs+y'Q+z'Z-M-10^{-7}$
by inversion. The first line contradicts
Lemma~\ref{lem:sxzsmall}. At sixteen the algebra
is split or Gaussian as in
Section~\ref{sec:sixsame}. In the first case take
a character row and in the second the half-sum
of the rows. This gives $m=15,7$ respectively
in Lemma~\ref{lem:sxshort}, so $z_0<.133$.

\subsection{Two quadratic estimates}

Take a unit alternating vector $v_0$ on the
six dimension positions and $x_0=(A-B)/\sqrt2$.
At irrational codegrees the $S,V$ entries between
them are $\sqrt3\epsilon,\sqrt3\delta$, respectively.
Both vectors have type of conductor five. We have
\begin{equation}\label{eq:sxstand}
 \sqrt5\,|2\widehat p_3+\widehat y_3|
                   \le 2-\frac{15}9(2\epsilon-\delta)^2 .
\end{equation}
In fact the local types at two for $S,V$,
including the phase $-1$ of two in the odd
factor, give
\[
               (1,-1),(-1/2,-1),(0,1),(0,0).
\]
Only the second can give cost two for $2S+V$.
But $2S-V$ vanishes on that type, and costs
at most three times $1/\sqrt5$ elsewhere.
Thus at least $15(2\epsilon-\delta)^2/9$ of
the squared mass of $v_0$ is on the other types
by the entry with $x_0$. This proves
\eqref{eq:sxstand}.

At $(r,k)=(16,10)$ the two indicator choices
in the computation give
$\epsilon=2\sqrt5/25,\ \delta=-\epsilon,-3\epsilon/2$.
At $(16,16)$ they give
$\epsilon=\sqrt5/20,\ \delta=-3\epsilon/2$.
The loss on the right of \eqref{eq:sxstand} is
at least $.48,.25$ respectively. Inversion at
zero thus gives
\[
          2s+Q< (2-\text{loss})/\sqrt5+
                         2\sqrt{3/13}+2\sqrt{7/65}+10^{-6},
\]
impossible since $2s+Q$ is $2.4,2.5$ respectively.

It remains to treat $(r,k)=(1,5)$, where
$f,g=5(5\mp\sqrt5)/2$, $s=Q=Z=4/5$ and
$\epsilon=\sqrt5/25$. Take
$F=15S+8V+U$. In order $2,3,6$ the
costs squared before division by the conductors
are
$225,171,441$. We will save
\[
                   \frac{3}{25}\frac{15+\sqrt{189}}2
\]
from the first cost $15$ before division by
$\sqrt5$.

Indeed on the upper triangular type let $R$ be
$\sqrt5$ times the compression of the product
of the Weyl elements away from two and three.
This is a Hermitian contraction, by the even
quadratic character at five and the projection
bound. The vector $x_0$ is fixed by the local
groups at two and three, by isolation. On these
joint invariants the compression of $\sqrt5 F$
is $6R$, since $15-8-1=6$.
Write $v$ for the projection of $v_0$ to this
space. Thus $v\perp x_0$ and
\[
       |\langle v,Rx_0\rangle|^2=15\epsilon^2=3/25 .
\]
Put $l=\langle x_0,Rx_0\rangle$. Applying
$I\pm R\succeq0$ on these two vectors gives
$|l|<1$ and
\[
           \|v\|^2\pm\langle v,Rv\rangle
                      \ge\frac{3}{25(1\pm l)}.
\]
Consequently
\[
  15\|v\|^2+6\langle v,Rv\rangle
   \ \ge\ \frac3{25}\left(\frac{21}{2(1+l)}
                           +\frac9{2(1-l)}\right)
   \ \ge\ \frac3{25}\frac{15+\sqrt{189}}2.
\]
On the orthogonal complement use the lower
bound $-15$ for the compression of $\sqrt5 F$.
This proves the claimed saving for the lower
bound, which is the direction needed at the
vacuum.

It follows that
\[
 6z_0> 24\cdot4/5-
       \frac{15-3(15+\sqrt{189})/50}{\sqrt5}
       -2\sqrt{171/13}-42/\sqrt{65}-10^{-7}>.799 .
\]
But $(R_A-R_B)/\sqrt5$ is an integral relation
on the dimension row with squared length
$(f+g)/5=5$ and first entry zero. Thus
$z_0<.124$ by Lemma~\ref{lem:sxshort}.
This completes the proof of
Theorem~\ref{thm:sixthirteen}.%

\section{A unit separation and the pair of conductors eight and seven}
\label{sec:sixlast8}

\begin{theorem}\label{thm:sixlast8}
In degree six with even norm the conductor pair
$(d,b)$ belongs to
\[
                  (5,7),\quad(5,9),\quad(13,13),\quad(21,7).
\]
\end{theorem}

For the two sevens in Proposition~\ref{prop:sixsmall},
we use the gap in Theorem~\ref{thm:sexeven} to exclude
a short relation among units. The estimate also holds
in the other four fields.

\subsection{Separation of a short relation}

\begin{lemma}\label{lem:sixlogs}
For $(d,b)$ in the theorem or $(8,7)$ put
$L=\log_2 D>1024$. There is no totally positive
unit $W\in K$ with
\[
    0<|W-1|<2^{16}/D,\qquad
               |\log_2\sigma(W)|\le4L
                     \quad(\sigma\in\Gal(K/\Q)).
\]
\end{lemma}
\begin{proof}
Use the positive unit basis $U_1,\ldots,U_5$
of Lemma~\ref{lem:sexunits} and write
$W=\prod U_i^{x_i}$. Conjugate if necessary
so that the small difference is at the first
real embedding in that calculation. The matrix
of binary logarithms has entries of modulus
less than six and its first five rows have inverse
of maximum absolute row sum less than five.
This follows also from the calculation below.
Hence $B=\max |x_i|\le20L$.

Apply Matveev's theorem \cite{Matveev} in the form of
\cite[Theorem~2]{DGL}.
Omit terms with $x_i=0$. We have degree six, at most
five logarithms and height bounds $100$. Indeed these bounds exceed both six
times the logarithmic heights and the absolute
natural logarithms at the chosen place. Thus
\[
        (L-16)\log 2<10^{28}(1+\log(20L)),
\]
since $1.4\cdot30^8\cdot5^{4.5}\cdot6^2
(1+\log6)100^5<10^{28}$.
It follows that $L<2^{110}$ and $B<2^{115}$.

To give the final comparison, take integer
lower bounds $a_i$ for $2^{800}\log_2 U_i$
at this place, of error at most two.
In the lattice in $\Z^6$ generated by
\[
                   (e_i,a_i),\qquad 1\le i\le5 ,
\]
where the $e_i$ are the five coordinate vectors,
the length of every nonzero vector exceeds
$2^{150}$. This short calculation is supplied
in \rankfile{checks/sixlogs.py}{\nolinkurl{checks/sixlogs.py}}. It makes integral
basis changes, then checks that all five
Gram--Schmidt squared lengths exceed $2^{300}$.
Use the last nonzero coefficient in this basis
for the stated lower bound. The \rankfile{checks/sixlogs.py}{program} also
checks the initial logarithm bound and an inverse
norm below four for the truncated matrix, so
the norm for the actual inverse is less than five
by the geometric series bound.
But $|\log_2 W|<2^{18}/D$ gives
$|\sum a_i x_i|<10B+1$, contradicting the
lattice bound.
\end{proof}

\subsection{A local projection equality at seven}

Take $(d,b)=(8,7)$ and $f=g=7$. The supplementary
algebra is split as in Section~\ref{sec:sixsame}.
We apply the local calculation there, replacing
the signed minus positions by the actual induction
labels. At seven each rational axis pairs with
a triple of dimension positions, and each is
fixed by the local groups away from seven.
The entries of $7S_7$ at $P_0$ on the two
triples are the conjugates of cubic integers
of traces six and minus one. As proved there
by the Gauss sum and the two projection bounds,
the first is two and the second is a conjugate
of $\rho=\zeta_7+\zeta_7^{-1}$.
Both bounds are equalities. On passing to the
full Weyl element, each of the two nonconstant
lines, with either sign for the interchange
of the triples, therefore acquires a real multiplier.
Here the dyadic character is even, so the square
of the complementary Weyl element fixes the lines.

Consequently for an ordering $t_0,t_2,t_4$ of
the three conjugates of $\rho$ the even triple
$p_0,p_2,p_4$ is affine in $t_0,t_2,t_4$.
Equivalently
\[
        (t_2-t_4)p_0+(t_4-t_0)p_2+(t_0-t_2)p_4=0.
\]
At least one of $p_2,p_4$ exceeds $.08$ since
their sum with $p_0$ is at least
$(5/7-1/\sqrt8)/2$. Choose the notation so
$p_4>.08$. Each ratio of two differences of
the $t_j$ is a unit since their absolute norms are
seven and there is just one prime over seven
in the cubic field. All conjugate absolute
values of such ratios lie between $1/4$ and
four, as in Section~\ref{sec:sixsame}.
Thus
\[
                   H=\frac{t_4-t_0}{t_2-t_0}
                       \frac{p_2}{p_4}
\]
is a unit by the $d$-number property. The
relation gives $0<|H-1|<50/D$.
Every conjugate of $H$ has absolute value
between $1/(4D)$ and $4D$. Hence $W=H^2$
contradicts Lemma~\ref{lem:sixlogs}.

\subsection{The irrational pairs}

At $(r,k)=(4,14)$ we have $s=6/7$ and
$Q=5/7$ in both records, contradicting
Lemma~\ref{lem:sxpuodd}. For $(32,32)$ the
entry between the alternating and supplementary
difference vectors of $2S-V$ is
$\sqrt3(2\epsilon-\delta)$ with
$\epsilon=\sqrt8/16$ and $\delta=-\epsilon$.
It exceeds $2/\sqrt8$, contrary to
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}.

At $(32,36)$ we have $f,g=36(3\mp2\sqrt2)$,
$w=1/6$. The argument at $k=28$ of
Section~\ref{sec:sixirr} applies. To recall
the details, inertia puts the supplementary
characters together and they must meet a
dimension factor at two by the denominator of
$w$. The cubic Frobenius gives one block.
The determinant gives integral $n=v_2(D)$,
so the common residue of the simultaneous
units gives $v_2(s)=1-n$ as in that section.
Thus $n=2$. All four quadratic factors over
a large unramified base have different exponent
three and codegree exponent four. The conductor
on each is the maximal ideal, which forces
pairing, contradicting the single block.

\subsection{Two eights}

Here $s=3/4,Q=1,Z=3/4$. If the supplementary
algebra is split, the character difference
argument of Section~\ref{sec:sxpueight} gives
odd entries on the last two positions of $8SA$.
Then $D/8$ is a dyadic unit by the principal
congruence, impossible since $v_2(\Delta)=9$
and the determinant would have odd valuation
after removing $N(D)$. Hence the supplementary
field has absolute discriminant eight. Its two
rows have integral half-sum, of squared length
four, with unit entry one.

Apply \eqref{eq:sxthird} to $(x,y',z')=(3,1,1)$.
The three values of $mJ_\eta^2$ are $4,19/4,13$.
Thus
\[
      6z_0> 4-2/\sqrt8-\sqrt{19/7}
                          -2\sqrt{13/56}-10^{-7}>.68 .
\]
As in Lemma~\ref{lem:sxshort}, each nonunit
dimension exceeds $\sqrt{.11D}$. But the integral
half-sum gives a relation with three nonunit
coefficients $\pm1$ and constant term one.
Thus one dimension is at least $2\sqrt{.11D}-1$,
and its square together with the six other
nonunit squares exceeds $D$.

\subsection{An eight and a nine}

We have $s=55/72$, $Q=8/9-u/8$. In this
subsection replace $U$ by $U_h$ with $h=3$ or $-3$
in Lemma~\ref{lem:thirdparts}. Choose the sign to
give vacuum entry zero at the nine, possible by
Lemma~\ref{lem:sxnine}. The eight gives $1/8$
by isolation. Thus $Z=7/8$ for the new column $z$,
and the same upper bound by $[X^3:1]$ holds.
In Lemmas~\ref{lem:sxzsmall} and~\ref{lem:sxshort}
use $\|U_h\|\le2$. The error $8B$ increases to at
most $15B$, and $15B/D^{2/9}<2^{-36}$.

The dyadic computation
of Section~\ref{sec:sixdyadic} at $(8,9,8,9)$
uses only the local field and the two codegrees,
with the last column sum depending on $u$.
The local coefficient of $S_2$ on the cubic
line is $1/2$. For $S_2 T_2^2 S_2$ the coefficient
is zero if $u=2$. If $u=0$, the sum
$a_0+2a_2$ in that computation is eight,
so the coefficient is $1$ or $-1/2$ by the
same divisibility. It must be one by the joint
spectrum, since the first coefficient is $1/2$.
Thus the squared masses in the three types
$(1,1),(-1/2,1),(0,-1)$ are
\[
      (1/2,0,1/2)\quad\text{at }u=2,\qquad
      (2/3,1/3,0)\quad\text{at }u=0.
\]
The local estimates apply separately on each type
as in Section~\ref{sec:sixdyadic}.

First, $p_j>2^{-16}$ for $j\ne0$. At $u=0$
use Lemma~\ref{lem:sxzsmall}. At $u=2$ use
its proof, replacing $H_3(1,1)$ by $1/\sqrt7$
on the cubic frequency. Indeed the two types
present have equal cost one before division by
$\sqrt7$. Thus the half-sum in that proof is
at most $2/\sqrt8+1/\sqrt7+2/\sqrt{56}<1.353$
at order three and at most $1.20$ otherwise.
Now $s+Q=101/72$ suffices.

At weights $(3,1,1)$ the quadratic and primitive
costs before division by the square root of the
conductor are $2,\sqrt{13}$. On the cubic mode
they are $2,\sqrt{19}/2,1$ in the three dyadic types
above. Indeed all conductors are prime to three.
In Lemma~\ref{lem:thirdparts} the part above level
three costs at most two on the first two modes
and $2|a|$ on the cubic mode on the dyadic type
$(a,b_0)$. These terms do not increase the maxima.
Thus
\[
 6z_0>3s+Q+7/8-2/\sqrt8-2\sqrt{13/56}
                     -2H/\sqrt7-10^{-7},
 \quad
 H=\begin{cases}
     3/2&u=2,\\
     (4+\sqrt{19}/2)/3&u=0 .
    \end{cases}
\]
This gives $z_0>.137$ in both cases. The proof
of Lemma~\ref{lem:sxshort} now applies to the
row of the eight with $m=7$, giving $z_0<.127$.
Together with Theorems~\ref{thm:sixnine}
and~\ref{thm:sixthirteen}, this proves
Theorem~\ref{thm:sixlast8}.%

\section{Rational codegrees at conductors five and nine}
\label{sec:six59}

\begin{proposition}\label{prop:six59}
If $(d,b)=(5,9)$, the two supplementary
codegrees are irrational.
\end{proposition}

Write $T=1-Q$ and $R=1-Z$. We use
\begin{equation}\label{eq:six59}
   60z_0>13.694-18w-9T-10R,\qquad
   R\le\min(w+T/2,5w-2T).
\end{equation}
These follow by inversion in \eqref{eq:sxthird}
with weights $(18,9,10)$ and by the vertex
test in the proof of \eqref{eq:sxweights}.
For the first bound on $R$ use
$U-S\succeq-(I-V)/2$ on the invariant type. The cost before rounding is less
than $23.3059$, leaving room for the error
at the vacuum. When $3\nmid fg$ we have $R=w$
by isolation, with the two supplementary
positions taken together.

\subsection{Equal codegrees}

By Theorem~\ref{thm:sixbound}, $w>.101$.
Use the equal-codegree test of
Section~\ref{sec:sixpositive} for $7\le h\le19$.
It leaves $8,9,12,16,18$. The exclusions at
nine and twelve in Section~\ref{sec:sixsame}
apply without change. At eighteen we have
$w=T=1/9$, giving $z_0>.15$ in contradiction
to Lemma~\ref{lem:sxzsmall}. At sixteen
$w=R=1/8,\ T\le1/4$, giving $z_0>.1323$.
The split and Gaussian alternatives give
$z_0<.132$ by Lemma~\ref{lem:sxshort} as
in Section~\ref{sec:sixthirteen}.

At eight, $w=R=1/4,\ T=0$, so $z_0>.1115$.
The half-sum of the two rows is integral.
Indeed in the quadratic case the discriminant
has absolute value eight. In the split case
there is a single dyadic block by transitivity
of Frobenius on the six positions, as in
Section~\ref{sec:sixrat}. Thus the half-sum has
unit coordinate one and three further entries
$\pm1$. This contradicts $d_X^2>.11D$ for
each nonunit exactly as in Section~\ref{sec:sixlast8}.

\subsection{Two distinct integers}

Use the tests of Section~\ref{sec:sixpositive},
including Lemma~\ref{lem:sixthree} whenever
$3\mid fg$. For $g<2048$ the numbers of tuples
$(f,g,u,v,r,l)$ by $(f,u)$ are
\[
 \begin{array}{c|rrrrr}
 (f,u)&(8,0)&(8,2)&(9,1)&(16,0)&(16,2)\\\hline
 &293&46&9&1&1
 \end{array}
\]
as checked in \rankfile{checks/six59.py}{\nolinkurl{checks/six59.py}}. In the
second column $g\ge72$ and $(r,l)$ belongs to
$(0,0),(1,0),(1,2)$. In every other column
$s+Q\ge1.52$ and \eqref{eq:six59} gives
$z_0>.136$, even $z_0>.144$ at nine, using
$R\le w+T/2$ there.
Thus Lemma~\ref{lem:sxzsmall} excludes the nine,
and Lemma~\ref{lem:sxshort} applied to the
row of $f$ excludes the even values.

Take $g\ge2048$. By $w>.101$ and the prime
test of Section~\ref{sec:sixrat}, $f=8,9$.
We have $|v|/g\le\sqrt{8/g}\le1/16$.
At eight this leaves $u=0,2$ by $T\ge0$,
parity and $6u^2\le f^2$. At zero,
\eqref{eq:six59} gives $z_0>.155$.

At nine, $u=1$. The prime test and
Lemma~\ref{lem:sixthree} give $g=125j^2$.
Indeed all prime exponents are even except
that at five, which cannot be one. Moreover
if $g$ is even then $16\mid g$. To see this
use the last dyadic column argument of
Section~\ref{sec:sixsmall}. The nine is fixed
by the dyadic group, so the six equal entries
of $S_2B$ have dyadic denominator dividing
$g$ and lie strictly between zero and $1/4$.
At odd $g$ we have $v=1$. At even $g$
we have $4\mid j$, so $g\ge8000$. Thus
\eqref{eq:six59} with $R\le w+T/2$ gives
\[
 60z_0>13.694-14/3-(28+14v)/g>8.58,
\]
using $v/g\le\sqrt{8/8000}$ in the even case. These
bounds for the large integers contradict
Lemma~\ref{lem:sxzsmall} since $s+Q>1.52$
in each application.

Finally take $f=8,u=2$. For $g\ge2048$ the
column inequalities and congruence of
Section~\ref{sec:sixsmall} again leave only
$(r,l)=(0,0),(1,0),(1,2)$. For both ranges
of $g$, the exclusions for the first two
use just inertness at two and discriminant
five. For $(1,2)$ the same dyadic projection
gives a vanishing cubic coefficient of $p$.
Here the last inequality is
\[
       7/8-1/72\le s<1/\sqrt5+2/\sqrt{45}+10^{-7},
\]
again impossible. This proves
Proposition~\ref{prop:six59}.%

\section{The quadratic mode at conductors five and nine}
\label{sec:sixmode}

\begin{theorem}\label{thm:sixmode}
In degree six with even norm, $(d,b)$ belongs to
\[
                     (5,7),\quad (13,13),\quad (21,7).
\]
\end{theorem}

By Theorem~\ref{thm:sixlast8} and
Proposition~\ref{prop:six59} it suffices to exclude
irrational codegrees for $(d,b)=(5,9)$. First
we give two observations for the four fields
in Theorem~\ref{thm:sixlast8}. Keep the notation
$r,j,B,C,k,m,n,a_0,c$ of Section~\ref{sec:sixpositive}
and $T=1-Q$, $R=1-Z$. Use $A,B$ also for the
supplementary induction positions. The quadratic
field $H$ is $\Q(\sqrt d)$. All characters are real
and two is inert in both subfields.
In particular $B$ in $n=Bk^2$ is odd, since
the two valuations of $f,g$ at two are equal.

\subsection{The two possible residues}

Suppose $k$ is even. Let $v_0$ be the normalized
alternating sum of the six dimension positions
with positive sign at the vacuum, and
$x_0=(A-B)/\sqrt2$. If the two supplementary
characters have distinct dyadic residues, then
\begin{equation}\label{eq:sxmodedist}
      \sqrt d\,|\epsilon+\delta|\le3/8,\qquad
            s+Q\le|\epsilon+\delta|+L(1,1),
\end{equation}
where $L$ is as in Section~\ref{sec:sixpositive}.
Indeed the two blocks are alternate triples
with one supplementary axis each, as in
Section~\ref{sec:sixgold}. Their difference
is proportional to $\sqrt3 v_0\pm x_0$.
It is fixed by the dyadic factor. On the
quadratic type the odd phase at two is $-1$.
Thus the compression of $S+V$ on our two
vectors kills this combination. Its off-diagonal
entry is $\sqrt3(\epsilon+\delta)$, so its first
diagonal entry has absolute value
$|\epsilon+\delta|$ and the norm is four
times this. Use the cost $3/(2\sqrt d)$
and invert at zero.

If the residues agree, then $r$ is even by
the simultaneous induction units. Write
$R_A,R_B$ for the two character rows.
The vectors
\[
             (R_A+R_B)/2,\qquad
                          (R_A-R_B)/(2\sqrt d)
\]
are integral and have squared lengths $m/4,m/(4d)$.
Indeed the common residue is fixed by Frobenius and
$\sqrt d$ is a dyadic unit. Thus
\begin{equation}\label{eq:sxmodecommon}
    4\mid m,\qquad 2a_0\equiv m,\qquad
                  2c\equiv m/d\pmod8
\end{equation}
by pairing with the second indicator. Also
\begin{equation}\label{eq:sxmodefour}
            T=w\quad\text{if }v_2(k)\le2 .
\end{equation}

To see this last consequence, consider at a
prime $l$ the column $S_l(A+B)$. It has a
common entry $t_l$ at the six dimension positions
and a common entry $1-3t_l$ at the other two,
by the diagonal action and the fixed full sum.
These entries are rational by
Lemma~\ref{lem:localcolumns}. On the unit
vector $h$ proportional to
$\sum P_i-3(A+B)$, the expectation of $S_l$
is $1-4t_l$, hence
\[
                   0\le t_l\le(1+1/l)/4 .
\]
If $t_l=0$ then $A+B$ is fixed by the local
group. This implies $T=w$ at two or $R=w$
at three by Bruhat, since the sum has trivial
diagonal type. For $l=2$ the denominator
divides $2^{v_2(k)-1}$. Indeed the columns
$fSA,gSB$ are congruent at two, by the
forgotten character formula and the common
residue. Multiply by the inverse product of
the other local Weyl elements, which is
integral there, and use
$f/2^{v_2(k)}\equiv g/2^{v_2(k)}\bmod2$.
It follows that $t_2=0$ in \eqref{eq:sxmodefour}.

\subsection{An equality at three}

If $3\nmid d$ we have
\begin{equation}\label{eq:sxmode3}
     v_3(k)=1,\quad w<5/24\quad\Longrightarrow\quad R=w .
\end{equation}
Indeed $v_3(f)=v_3(g)=1$ by ideal invariance
and unramifiedness. Now $t_3$ has denominator
dividing three. Its only nonzero possibility
is $1/3$. This gives expectation $-1/3$
on $h$, the least local eigenvalue on upper
triangular invariants. On the corresponding
space the other local Weyl elements together
have compression bounded below by $-1/2$.
Thus
\[
                 1-4w=\langle h,Sh\rangle\le1/6
\]
by the local spectra of \eqref{li:trivial},
contrary to the hypothesis. This proves
\eqref{eq:sxmode3}.

\subsection{A gain in the third rotation estimate}

We now specialize to $(5,9)$. We will use
\begin{equation}\label{eq:sxmodegain}
 60z_0>13.694-18w-9T-10R+
                   \sqrt5(4\epsilon-\delta/2)^2 .
\end{equation}
To prove this, compress $S,V,U$ to the full
upper triangular type of the quadratic character
and multiply by $\sqrt5$. Write $P,Y,W$ for
the three resulting operators. They are commuting
self-adjoint operators, with joint spectrum
in the convex hull of
\[
   (p,y,z)=\pm(ac,-b_0c,-ad_0),\qquad
   \begin{aligned}
    (a,b_0)&=(1,1),(-1/2,1),(0,-1),(0,0),\\
    (c,d_0)&=(1,1),(-1/3,1),(0,-1/2),(0,0).
   \end{aligned}
\]
Indeed apply the two unramified local pairs
of \eqref{eq:sxsev} at two and three. Both
phases are $-1$. The remaining common factor
is a Hermitian contraction, as in
Section~\ref{sec:sixthirteen}.

At the displayed points one checks
\[
          (8p-y+3)^2\le 12(13+18p+9y+10z).
\]
Convexity extends this inequality to the joint
spectrum. Apply the operator inequality on
$v_0$, retaining the entry against $x_0$
in the squared norm. This gives
\[
   13+\sqrt5(18\widehat p_3+9\widehat y_3+10\widehat z_3)
                       \ge 5(4\epsilon-\delta/2)^2 .
\]
Here $\langle x_0,Pv_0\rangle=\sqrt{15}\epsilon$
and likewise for $Y$ with $\delta$. Using this
in the quadratic term of \eqref{eq:six59}
proves \eqref{eq:sxmodegain}.

\subsection{The short list}

For $(x,z)=(2,1)$ the quantity $3-L-2h/\sqrt3$
in Section~\ref{sec:sixpositive} exceeds $.02369$.
Thus
\[
           .02369<2(2+v)/g\le4/g+2\sqrt{8/g},
                  \qquad r<g<60000 .
\]
Use the irrational-codegree calculation of that
section with $w>.101$. At a prime $l\nmid db$
of valuation one in $k$ which is inert in the
cubic field, require $l\mid C$ by the pairing
argument of Section~\ref{sec:sixsmall}. At two
this pairing also gives $T=w$ if $2\parallel k$.
Test \eqref{eq:sxmodedist} or
\eqref{eq:sxmodecommon}--\eqref{eq:sxmodefour}
at even $k$, the equality condition of
Lemma~\ref{lem:sxpuodd}, and
\[
 \sqrt{3d}\,|\delta|\le1,\qquad
 \sqrt{3d}\,|2\epsilon-\delta|\le3,\qquad
  2s+Q\le L(2,1)+
                  \frac{2-d(2\epsilon-\delta)^2/3}{\sqrt d}.
\]
These are the separate quadratic costs and
\eqref{eq:sxstand}. This leaves $38$ tuples
$(r,k,a_0,c)$. Use \eqref{eq:sxmodegain}
with $R$ bounded by \eqref{eq:six59},
\eqref{eq:sxmode3} and $R=w$ for $3\nmid n$.
Discard entries giving $z_0>.143$ with
$s+Q\ge1.52$ by Lemma~\ref{lem:sxzsmall}.
The result from \rankfile{checks/sixmode.py}{\nolinkurl{checks/sixmode.py}} is
\[
 \begin{array}{rrrr|r|r}
       r&k&a_0&c&m&10^4z_0\text{ exceeds}\\\hline
   1&5&3&-1&25&1109\\
   5&15&7&-3&45&1216\\
   16&10&14&-6&100&1264\\
   16&16&28&-12&160&1418\\
   16&16&20&-8&160&1398\\
   16&16&12&-4&160&1381\\
   45&45&47&-21&315&1361
 \end{array}
\]
All seven have $s+Q\ge1.52$.

At $k=5,10$ take $(R_A-R_B)/\sqrt5$
and $(R_A-R_B)/(2\sqrt5)$ respectively.
For the latter use the pairing at two.
These are integral relations of squared length
five with zero unit coordinate. Every nonunit
has $d_X^2>.11D$ by the proof of
Lemma~\ref{lem:sxshort}. A coefficient of
absolute value two would force a dimension
greater than $2\sqrt{.11D}$, which is impossible
together with the other six squares. Otherwise
at least three dimensions must be balanced by
at most two. Cauchy--Schwarz then gives
$D>(5+9/2)\cdot.11D$, again impossible.
At $k=16$ the residues agree by
\eqref{eq:sxmodedist}, since
$s+Q=13/8>3/(8\sqrt5)+L(1,1)$.
The half-sum has tail of squared length $39$.
Lemma~\ref{lem:sxshort} gives $z_0<.137$.

Finally let $k=15,45$. Then
$f=k(3-\sqrt5)/2,k(7-3\sqrt5)/2$ respectively,
so $f$ and $g$ are units times $k$.
Write $\omega=\exp(2\pi\mathrm i/3)$ and let
$u_A,u_B$ be the two entries at the vacuum of the
full third rotation $ST^3S$. Put
\[
   M=k(u_A+u_B),\qquad J=k(u_A-u_B)/\sqrt5 .
\]
Both are in $(1-\omega)\Z[\omega]$, with
$M\equiv J\bmod 2$. Indeed the two values
$ku_A,ku_B$ are conjugate in
$\Z[(1+\sqrt5)/2,\omega]$ over $\Z[\omega]$
by insertion at the vacuum. They vanish modulo
$1-\omega$ by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}, since
three is unramified in $H$. Take their trace and
their difference divided by $\sqrt5$.
In particular $kR=\Re M$ belongs to $\tfrac32\Z$.

At $k=15$ the proof of \eqref{eq:sxmode3}
gives $t_3=0$, so $A+B$ is fixed at three and
$M=kw=3$ by Bruhat, also for the full rotation.
The entry between $x_0,v_0$ is
$\sqrt3(u_A-u_B)$, by the insertion formula
as in Section~\ref{sec:sixbound}, extending
the automorphisms of $K$ to fix $\omega$.
Its modulus is at most $1/\sqrt5$ by projection
at five, using only contraction at three. Thus $|J|^2\le3$. In view of the
divisibility and parity, $J=\pm\sqrt{-3}$,
so the entry would be purely imaginary of
modulus $1/\sqrt5$. However its imaginary part
has modulus at most $\sqrt3/(2\sqrt5)$. Indeed
in the difference of the two third rotations
the Bruhat factors away from three coincide
on this even type. At three compress to upper
triangular invariants. Averaging the lower
unipotent parameter $3$ or $-3$ over its class
modulo nine kills the characters of conductor
above nine, as in Lemma~\ref{lem:third}.
The remaining half-difference has norm at most
$\sqrt3/2$ by the cube roots of unity.

At $k=45$ we have $T=w=7/45$, so
$R\le7/30$ by \eqref{eq:six59}. Equality would
give zero expectation for $I+2U-3S$ on $A+B$,
since its $S,V,U$ expectations after normalization
are $1-3w,1-3T,1-3R$. Both labels are fixed
at primes other than three and five by isolation.
On the upper triangular invariants the $S,U$
eigenvalues on these components have the form
$ce,d_0 e$, with
\[
 (c,d_0)=(1,1),(-1/3,1),(0,-1/2),(0,0)
         \quad\text{at three},\qquad
           -1/5\le e\le1\quad\text{at five},
\]
by \cite[Lemma~3.11 and its proof]{R7}.
Thus $1+(2d_0-3c)e\ge0$, with equality
only for $e=1$. This would force $A+B$ fixed
also at five. But then $S(A+B)=S_3(A+B)$
has entries integral at five by
Lemma~\ref{lem:localcolumns}, whereas its vacuum entry is $7/45$.
Hence $45R<21/2$, so $R\le1/5$.
Use \eqref{eq:sxmodegain} to get $z_0>.141$.
The integral difference divided by $\sqrt5$
has squared length $63$, giving $z_0<.138$ by
Lemma~\ref{lem:sxshort}. This proves
Theorem~\ref{thm:sixmode}.%

\section{The two supplementary codegrees at discriminant twenty-one}
\label{sec:six21}

\begin{proposition}\label{prop:six21}
If $(d,b)=(21,7)$, the supplementary codegrees
are distinct integers, with
\[
 f\in\{7,8,9,16,25,27\},\qquad
                    fg=3j^2\text{ or }21j^2 .
\]
\end{proposition}

Here $K=\Q(\zeta_{21})^+$. In place of
\eqref{eq:six59} we have
\begin{equation}\label{eq:sx21}
       66z_0>13.262-26w-7T-11R,\qquad
             R\le\min(w+T/2,5w-2T)
\end{equation}
by the last line of Theorem~\ref{thm:sixbound}.
The cost is less than $30.7371$. Keep $w>.067$.

\subsection{A quadratic character ramified at three}

Suppose $f,g$ are irrational. With the conventions
of Section~\ref{sec:sixmode}, use $P,Y,W$ for
the three compressions on the quadratic type,
this time scaled by $\sqrt{21}$. The joint
spectrum lies in the convex hull of
\[
 (p,y,z)=\pm(ac,-b_0c,ad_0),\qquad
   \begin{aligned}
    (a,b_0)&=(1,1),(-1/2,1),(0,-1),(0,0),\\
    (c,d_0)&=(1,0),(0,3/2).
   \end{aligned}
\]
Indeed at three we have the odd quadratic
character. The compressed Weyl element is
skew-Hermitian and supported at level three.
The skew-Hermitian part of the compressed
third rotation is supported on the orthogonal
complement, with norm at most $\sqrt3/2$ as
in Section~\ref{sec:octthird}. It is the
skew-Hermitian part that enters, because the
common Weyl factor at seven is skew-Hermitian,
with norm in compression at most $1/\sqrt7$.
The phases away from three in the third
rotation are real on this type, and the phase
at two for the second rotation is $-1$.
These commuting local factors give the assertion.

At the vertices we have
\[
           (314p+29y+186)^2
                    \le10^4(20+26p+7y+11z).
\]
Thus the right side of the strict inequality
in \eqref{eq:sx21} can be increased by
\begin{equation}\label{eq:sx21gain}
     3\sqrt{21}\,(3.14\epsilon+.29\delta)^2
\end{equation}
by retaining the entry against $x_0$ as
in \eqref{eq:sxmodegain}.

Run the two-column tests of
Section~\ref{sec:sixmode} before the third
rotation. The same estimate with weights $(2,1)$
now gives $2(2+v)/g>.032$, so $r<g<40000$.
The test \eqref{eq:sxstand} used there only
requires that the quadratic character have odd
conductor and have value $-1$ at two, with
five replaced by $d$. We obtain
\[
 \begin{array}{rr|l|r}
 r&k&(a_0,c)& 10^4z_0\text{ exceeds}\\\hline
 3&9&(5,-1)&1265\\
 21&63&(23,-5)&1503\\
 108&42&(74,-16),(56,-12)&1463\\
    &48&(92,-20),(84,-18),(56,-12)&1443\\
    &54&(92,-20),(56,-12)&1549
 \end{array}
\]
using \eqref{eq:sx21}--\eqref{eq:sx21gain}
for the last column. All entries satisfy
$s+Q\ge1.52$. See \rankfile{checks/six21.py}{\nolinkurl{checks/six21.py}}.
Only the first survives Lemma~\ref{lem:sxzsmall}.
There $(R_A-R_B)/\sqrt{21}$ is an integral
relation of squared length three, with zero
unit coordinate. One nonunit dimension is a
sum of two others, impossible since every
nonunit has $d_X^2>.12D$.

\subsection{The norm condition}

Let $\Delta_H$ denote the absolute discriminant
of the supplementary algebra, one in the split
case. The determinant now gives
\begin{equation}\label{eq:sx21norm}
        -\Delta_H fg\in
                    N_{\Q(\sqrt{21})/\Q}(\Q(\sqrt{21})^\times)
\end{equation}
as in \eqref{eq:sxpunorm}. For an imaginary
pair the positive trace form gives the absolute
discriminant. At equal codegrees $h$ the test of
Section~\ref{sec:sixpositive} gives
\[
                      h=7,8,9,14,16,18,25,27,28 .
\]
At $h=25,27,28$ one gets $z_0>.143$ directly
by \eqref{eq:sx21}, since $T=2/h$ at the
first two, $T\le4/h$ at the last and $R=w$
if $h$ is prime to three. Also $s+Q>1.52$.

For the others use $\Delta_H\mid 2h$, with
$h/\Delta_H$ a square in the imaginary case,
and \eqref{eq:sxsprime}. This leaves only
$1,4,7,8,12,28$ for $\Delta_H$. Indeed at
$h=14$ one may have the real discriminant
$28$, and at $h=18$ an absolute
discriminant $3$ would require $18/3$ a square.
At seven the negative of $1,4,8$ is a nonsquare,
and at three the negatives of seven and $28$
are nonsquares.
This leaves only $\Delta_H=12$, $h=18$.
Here $s=Q=8/9$ so \eqref{eq:sx21} gives
$z_0>.117$. The difference divided by $\sqrt{12}$
again has squared length three. As above,
$10\cdot.11>1$ gives the contradiction.

Consequently $f<g$ are integers and the algebra
is split. Use $f<2/.067$ and the exponent test
of Section~\ref{sec:sixrat}. A prime of exponent
one must be seven, and the only prime exponents
in $fg$ that may be odd are those at three and
seven. By \eqref{eq:sx21norm} the exponent at
three must be odd since $-1,-7$ are nonsquares
there. In particular $27$ divides one codegree.
The possible smaller integers before imposing
$w>.067$ on the pair are $7,8,9,16,25,27,28$.
At $f=28$ the larger one is at most $31$, and
none of $29,30,31$ works. This proves
Proposition~\ref{prop:six21}.%

\section{The trace form at three}
\label{sec:sixreciprocity}

\begin{theorem}\label{thm:sixreciprocity}
In degree six with even norm the conductor pair
is $(5,7)$ or $(13,13)$.
\end{theorem}

We exclude all the remaining integers at
discriminant twenty-one at once. The translated
units determine a local square class. With this
class the trace form of the proposed rational
algebra has no self-dual lattice at three.

\begin{lemma}\label{lem:sixwitt}
Over $\Q_l$ for $l$ odd, suppose a symmetric form
is equivalent to $b_0\perp l^{-1}b_1$, with
$b_0,b_1$ unimodular over $\Z_l$. If there is a
self-dual lattice, the reduction of $b_1$ admits
a subspace equal to its orthogonal complement.
In particular if $b_1$ has rank $2k$ then its
determinant has square class $(-1)^k$ modulo $l$.
\end{lemma}
\begin{proof}
Write $L=L^\#$ for the self-dual lattice and
$O_i$ for the two unimodular lattices. Put
$M=O_0\oplus lO_1$, so $M^\#=O_0\oplus O_1$.
On $M^\#/M$ the induced pairing, with values
in $l^{-1}\Z_l/\Z_l$, is the reduction of $b_1$.
The image of $L\cap M^\#$ is its own orthogonal
complement there, since
$(L\cap M^\#)^\#=L+M$. The determinant statement
follows by completing a basis of that image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sixreciprocity}]
By Theorem~\ref{thm:sixmode} and
Proposition~\ref{prop:six21} it remains to exclude
$K=\Q(\zeta_{21})^+$ with two rational axes.
After interchanging their names if necessary,
\[
          a=v_3(g)\ge3\text{ is odd},\qquad
                     v_3(f)\le2\text{ is even}.
\]
Indeed $v_3(fg)$ is odd and neither exponent
can be one by Section~\ref{sec:sixrat}. The
smaller integer is at most $27$, and when
it equals $27$ the other is less than $34$
by $w>.067$. Write $g=3^a g'$.

The square class of $N_K(D)$ is $21fg$.
Thus $n=v_3(D)$ is integral, since
$v_3(N_K(D))=6n$ is even and the ramification
index is two. Put $W=3^n/D$. All six dimension
positions have common residue with the $g$-axis
by Lemma~\ref{lem:pureprime} and transitivity
of the decomposition group. Indeed one rational
axis must meet the six positions, and a
nonisolated second axis must then also meet
them. Thus $\gamma(W)/W$ reduces to one for
all automorphisms $\gamma$, by simultaneous
induction. In particular $W$ reduces to a
scalar $C=\pm1$. Since $\Tr W=3^n s$ is
divisible by three, $n\ge a+1$.

We claim
\begin{equation}\label{eq:sixtracesign}
               n=a+1,\qquad C\equiv1/g'\pmod3 .
\end{equation}
Write
\[
           W=C+3X+\pi Y,\qquad \pi=\sqrt{21},
\]
with $X,Y$ integral in the unramified cubic
field at three. Denote its trace by $\tr_3$,
and let $\sigma$ be Frobenius fixing $\pi$.
For every $\gamma$ the unit coefficient of
the square of the translated unit minus one
gives
\[
       \Tr\big((\gamma W-W)^2/W\big)\in 3^n\Z_3 ,
\]
as in Lemma~\ref{lem:sxnthree}. Using first
the involution and then $\sigma$, divide by
three and reduce to obtain
\[
        \tr_3(Y^2)\equiv
                   \tr_3((\sigma Y-Y)^2)\equiv0\pmod3 .
\]
The latter trace reduces to $-(\tr_3Y)^2$.
Thus the reduction of $Y$ is scalar, since its
first two elementary symmetric functions are
zero in characteristic three. It follows that
$\sigma W-W$ is divisible by three, with quotient
reducing to $\sigma X-X$. Divide the same identity
by nine and reduce to get $\tr_3 X\equiv0\bmod3$.
Therefore $3^n s\equiv6C\bmod9$.
This gives $n=a+1$, and then
$6C\equiv-3/g'\bmod9$, proving
\eqref{eq:sixtracesign}.

All simples are self-dual. In the character
coordinates their integral span is self-dual
for the form
\[
          \Tr_K(x^2/D)+y^2/f+z^2/g .
\]
Locally $W/C$ is a square by Hensel's lemma.
Writing the resulting field variable as
$u+\pi v$ gives, up to equivalence, the first
summand
\[
        \frac{2C}{3^n}\big(\tr_3(u^2)+21\tr_3(v^2)\big).
\]
Now $n$ is even. Removing even powers of three
in all four terms gives precisely the following
four-dimensional form for the reduction of
$b_1$ in Lemma~\ref{lem:sixwitt}:
\[
           2\cdot7 C\,\tr_{\F_{27}/\F_3}(v^2)
                              + (1/g')z^2 .
\]
The trace form of the cubic residue field has
square determinant since Frobenius acts by a
three-cycle on the embeddings, fixing the
determinant of the embedding matrix. Hence the
displayed determinant has class
$(-C)^3 C=-1$ over $\F_3$.
It would have to be a square. This contradiction
finishes the proof.
\end{proof}
\section{The dyadic order with two odd supplementary integers}
\label{sec:six21odd}

At the two remaining conductor pairs two is
inert. We give a local restriction for the
case of odd supplementary integers. It will
also be useful to have the resulting Fourier
coefficients explicitly.

\subsection{A norm obstruction to a single residue}

\begin{lemma}\label{lem:sxpuretwo}
Let $K$ be cyclic sextic, unramified and inert
at two, and suppose the supplementary algebra
consists of two rational axes of odd codegrees
$f,g$. Write $e=v_2(D)>0$ and $W=2^e/D$.
On the six positions, either the cubic Fourier
vectors are fixed by the dyadic group, or there
is just one residue and
\[
            e\le 2 \quad\text{or}\quad
                              N(W)\equiv3\pmod8 .
\]
\end{lemma}
\begin{proof}
The odd axes split off. The image in the residue
field of $K$ is a subfield, say $\F_{2^j}$.
Let $\sigma$ induce Frobenius. The reduction of
$\sigma(W)/W$ is $\bar W$, so $\bar W$ belongs
to this subfield by simultaneous induction.
The blocks on the six positions consist of
indices equal modulo $j$, indexing now by
$\sigma$. Each has integral reciprocal mass,
so $6/j$ is even by multiplying that mass by
$2^e$ and reducing. At $j=3$ the cubic vectors
are fixed by Theorem~\ref{li:invariance}.

Suppose $j=1$ and $e\ge3$. Write $W=1+2X$,
$x=\bar X$. Since $\Tr W=2^e s$,
\[
                   \Tr X\equiv1\pmod4 .
\]
In the residue field, the span of
$\sigma^i x-x$ is totally isotropic for the
trace pairing. Indeed take the unit coefficient
of the product of two translated units minus one
in each factor. This gives
\[
 \Tr\left((\sigma^i W-W)(\sigma^k W-W)/W\right)
                                    \in2^e\Z_2 ,
\]
and we divide by four and reduce. The span
therefore has dimension at most three.

It follows that $x\in\F_4+\F_8$. Indeed
$(\sigma-1)x$ is annihilated by a divisor of
$(t+1)^2(t^2+t+1)^2$ of degree at most three.
Thus the minimal polynomial on the cyclic space
of $x$ divides $(t+1)^2(t^2+t+1)$, giving the
claim by the coprime factors. Write $x=a+b$
with $a\in\F_4$ of trace one and $b\in\F_8$.
The second elementary symmetric function of
the six translates of $a$ is zero, by squaring
and multiplying the three repeated quadratic
factors, or by the coefficient of degree four
in $(t^2+t+1)^3$. That of $b$ is its cubic trace,
and the cross term is the same trace since
$\Tr(ab)=\Tr_{\F_8/\F_2}(b)$ in residue.
Hence the second elementary function of $x$
vanishes. Expansion now gives
$N(W)\equiv1+2\Tr X\equiv3\bmod8$.
\end{proof}

\begin{corollary}\label{cor:sxpuregrid}
In the positive case of Lemma~\ref{lem:sxpuretwo}
suppose $N(W)\not\equiv3\bmod8$. Write
$c_1,c_2,c_3$ for the dyadic Weyl expectations
on the Fourier modes of orders six, three and
two. Either $c_2=1$ or $c_2=-1/2$ with
\[
          (c_1,c_3)=(-1/2,-1/2),\quad
                          (-1/2,1),\quad (1/2,1/2).
\]
\end{corollary}
\begin{proof}
If the cubic vectors are not fixed, the preceding
lemma gives $e\le2$ and one residue. On the six
positions the compression of $S_2$ is symmetric
circulant since the odd diagonal action gives
all six shifts. Its first column is
\[
               (a_0,a_1,a_2,a_3,a_2,a_1)/4
\]
with integers of one parity. Indeed use
Lemma~\ref{lem:localcolumns}. If $e=2$ the
column weighted by target codegrees consists
of evaluations of a class integral at two,
as in Section~\ref{sec:sixnine}. The residues
of $D_i/4$ are one. The sum of the six entries
is one by isolation of the other positions.
Thus $c_2=1-3(a_1+a_2)/4$ is $1$ or $-1/2$,
since the local spectrum lies in $[-1/2,1]$.
In the latter case both $c_1,c_3$ are
half-integers and
$a_0=2(2c_1+c_3)/3$, $a_1=1+2(c_1-c_3)/3$,
$a_2=1-2(c_1-c_3)/3$, $a_3=-a_0$, giving
the listed possibilities.
\end{proof}
\section{Odd primes in the two remaining sextic fields}
\label{sec:sixoddwitt}

Write $H$ for the supplementary algebra and $\Delta_H$
for its absolute discriminant, taking $\Delta_H=1$
in the split case. A rational pair means rational
\emph{codegrees}, allowing a quadratic algebra at
a repeated codegree.

\begin{theorem}\label{thm:sixoddwitt}
In degree six with even norm, rational codegrees
$f\le g$ satisfy $3\nmid fg$ and the following list.
Here $j$ denotes a positive integer.
\[
\begin{array}{cc|l|l}
 d&b& f=g & (f,g)\text{ with }f<g\\\hline
 5&7 &8,16,32 & (8,8j^2),\ (16,j^2)\\
13&13&8,13,16,26,32&
 (8,8j^2),\ (8,104j^2),\ (13,j^2),\\
 &&& (16,j^2),\ (16,13j^2),\ (25,52)
\end{array}
\]
At $13$ and $26$ in the equal column the algebra
is $\Q(\sqrt{13})$. At the powers of two it is
split, with the additional possibility $\Q(i)$ at
sixteen. For $(5,7)$ all odd prime divisors of
$fg$ are $\pm1$ modulo five.
At irrational codegrees for $(5,7)$ the parameter
$B$ of Section~\ref{sec:sixpositive} equals five
and $5\mid k$.
\end{theorem}

\subsection{A common reduction}

For rational codegrees the determinant gives
\begin{equation}\label{eq:sxowdet}
       N_K(D)\equiv d\Delta_H fg
                             \pmod{\Q^{\times 2}} .
\end{equation}
Take the positive trace pairing, using complex
conjugation on an imaginary $H$. If an odd
prime $l$ divides $fg$, every dimension position
meets a supplementary character by
Lemma~\ref{lem:pureprime}. The simultaneous units
have value one on both supplementary characters.
Hence
\[
                       \gamma D/D\equiv1
\]
in residue for every $\gamma\in\Gal(K/\Q)$, at
every position. All ramification here is tame.
Consequently $n=v_l(D)$ is an integer, by applying a
generator of inertia to a uniformizer. The unit
$W=l^n/D$ has the same scalar residue $C\in\F_l^\times$
at all six positions. In particular
\begin{equation}\label{eq:sxowsq}
    d\Delta_H fg \text{ is a square in }\Q_l,
           \qquad \Tr W\equiv6C\bmod l .
\end{equation}
Indeed the norm of $W$ reduces to $C^6$.
For $l>3$ we have $n=-v_l(s)$, where
$s=1-1/f-1/g$. Recall also that $D/f,D/g$
are algebraic integers.

At a common codegree $h<44$, every prime dividing
$\Delta_H$ divides $2h$, by the row difference.
The exponent of two in $\Delta_H$ is even by
\eqref{eq:sxowdet}. By \eqref{eq:sxowsq} an
odd prime dividing $\Delta_H$ must equal $d$.
Thus the only possibilities for $H$ are the
split algebra, $\Q(i)$, $\Q(\sqrt d)$ and
$\Q(\sqrt{-d})$. In the last case
$h=4dj^2$ by the imaginary row difference
in Section~\ref{sec:sixsame}, and $d$ occurs
to exponent one if $h<44$. This case requires
$d=5$, impossible by \eqref{eq:sxsprime}.
For $\Q(\sqrt d)$ one has $d\mid h$, so
$d=5$ similarly requires $h=25$.

\subsection{The obstruction at three}

Suppose $3\mid fg$. If $d=5$, then $H$ cannot
be $\Q(\sqrt5)$ by the preceding paragraph.
The product $fg$ is a square or five times
a square, since in the split case the valuation
at every prime away from $d$ is even by
\eqref{eq:sxowdet} and the ramification indices.
We deal with the factor five below. For $d=13$
the corresponding two classes are both squares
at three. We prove directly that whenever
$d=13$ no pair divisible by three is possible.

Put $a=\max(v_3(f),v_3(g))\ge2$ by the
exponent-one tests, and use the common reduction
with $l=3$. In this field three splits in the
quadratic field and is inert in the cubic field.
We have $v_3(s)=-a$, since at equal exponents
the two unit parts agree modulo three. Thus
Lemma~\ref{lem:sxnthree} gives $n=a+1$.

If $a$ is even, the two supplementary exponents
are even. The odd block $b_1$ of
Lemma~\ref{lem:sixwitt} consists just of
the two cubic trace forms multiplied by $C$.
It has square determinant in rank six, impossible.
This also treats the Gaussian possibility, since
its trace pairing is unimodular at three before
scaling. If $a$ is odd, both supplementary
exponents are odd. Here $H$ is split, since
$h=4j^2$ in the Gaussian case and $3\mid h$
is impossible for the real quadratic alternative
by $13\mid h$, $h<44$ and \eqref{eq:sxsprime}.
Thus $b_1$ has rank two and determinant a square,
again impossible.

\subsection{The obstruction at five}

Take $(d,b)=(5,7)$. For rational codegrees
suppose $5\mid fg$. In the split case the two
exponents have opposite parity by
\eqref{eq:sxowsq}. Neither exponent is one,
and $f<44$. If $a$ denotes the larger exponent,
then $a$ is odd and at least three, since the
smaller codegree can only have exponent zero or two.
The Gaussian case cannot occur since
$5\mid h=4j^2$ would imply $h\ge100$.
Use $n=v_5(D)$ and $W=5^n/D$ as before, so
$n=a$. If the larger exponent belongs to $g$,
put $g=5^a g'$ and obtain
\[
                       6C=-1/g'\quad\text{in }\F_5 .
\]
The field at five is the unramified cubic field
extended by $\sqrt5$. In the trace form replace
$W$ by $C$, since the quotient is a square.
The odd block $b_1$ is the cubic trace form
scaled by $2C$ and the line scaled by $1/g'$.
Its determinant has class $(-1/3)^3$ over
$\F_5$, a nonsquare in rank four. This is
impossible by Lemma~\ref{lem:sixwitt}.

Consider now $H=\Q(\sqrt5)$, including irrational
codegrees. At irrational codegrees we have
$B=1$ or $5$ by $r(r+4)=5j^2$ and
$B k^2=fg$. In either case the two codegrees
have positive valuation at five since $5\mid fg$.
There can be no pure block. Indeed on a pure block
$J$ use Proposition~\ref{li:rotation} in the positive
center, to get
\[
       \sum_{i\in J} f(ST^5 S)_{P_i,A}=|J|,
\]
since the automorphism away from five fixes
$f\in\Q(\sqrt5)$. Each summand vanishes in
residue by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}. But $J$
is a union of inertia pairs, of size two, four
or six. In particular if $B=5$ and $5\nmid k$,
the valuation $1/2$ of $f$ would split off the
quadratic factor, since the different has
valuation $1/2$. This proves $5\mid k$ in that
case.

For the common $h=25$ and for $B=1$ put
$a=v_5(f)=v_5(g)\in\Z_{>0}$ and let $F$ be
the common residue of $5^a/f,5^a/g$. The
simultaneous units reduce to one on the
supplementary characters, since $f/g$ does.
Thus the common reduction argument above works
unchanged, with $n=a$ and $6C=-2F$.
In the odd block, if $a$ is odd we obtain
$2C$ times the cubic trace form and the
line scaled by $2F$. If $a$ is even the same
two terms occur, now from the coefficients of
$\sqrt5$ instead of the constant coefficients.
The determinant class is again $(-1/3)^3$.
This excludes both cases.

\subsection{Reading off the integers}

At $(5,7)$ it follows that $fg$ is a square and
every odd prime divisor splits in $\Q(\sqrt5)$
by \eqref{eq:sxowsq}. In particular three and
seven are excluded. In either field the common
codegrees are now as stated. Indeed at powers
of two the Gaussian case needs $h=4j^2$.
At $d=13$, $h=25$ is impossible by
\eqref{eq:sxowsq} at five. Apply also
\eqref{eq:sxsprime}, the dyadic restriction
of Section~\ref{sec:sixsame} at valuation one
and $7\le h<44$.

For $f<g$ use Section~\ref{sec:sixrat}. At
$d=5$ we have $f=8,16,32$. At $d=13$ we have
$f=8,13,16,25,32$ and $fg$ is a square or
thirteen times a square. At $f=13$ the
exponent-one condition forces $13\nmid g$.
At $f=25$ the second square class is forced
by \eqref{eq:sxowsq} at five, and $w>.046$
gives $g<167$, leaving $52$. At $f=32$ one
has $32<g<68$ and $g=2j^2$ or $26j^2$,
impossible since the exponent of two cannot be
one. This proves Theorem~\ref{thm:sixoddwitt}.%

\section{The third rotation on the supplementary algebra}
\label{sec:sixthirdfree}

\begin{theorem}\label{thm:sixthirdfree}
For both pairs in Theorem~\ref{thm:sixreciprocity}
the supplementary norm $fg$ is prime to three.
For $(13,13)$ the supplementary codegrees are
rational.
\end{theorem}

\subsection{The two geometric blocks of size four}

By Theorem~\ref{thm:sixoddwitt} it suffices to
consider irrational $f,g$. In either field
$B=1$ or $d$, since $B$ is odd, $r(r+4)=dj^2$
and $(r,r+4)\mid4$. Also
\begin{equation}\label{eq:sxthirdd}
                             d\mid k .
\end{equation}
Indeed $d\mid Bk^2$, and at $B=d$ the
argument at five in Section~\ref{sec:sixoddwitt}
works also at thirteen. The prime-to-thirteen
automorphism fixes $f$ and a pure block cannot
have size divisible by thirteen.

Suppose $a=v_3(k)>0$, so $v_3(f)=v_3(g)=a$
by invariance of the formal codegree ideals.
Use a splitting unramified base at three.
The six positions comprise two Frobenius
triples for the cubic automorphism $\sigma$,
chosen to fix $H=\Q(\sqrt d)$. We may take
the square of Frobenius or its inverse, so
it fixes both supplementary positions.
In particular any block meeting a supplementary
position is stable under $\sigma$.

Suppose first that $A,B$ have distinct residues.
Neither can stand alone. Hence both blocks
have size four with one triple apiece.
Put $e=v_3(D)$ and $W=3^e/D$. The reductions
of $W$ on each triple are constant, since the
simultaneous unit for $\sigma$ has value one
on the two supplementary positions.
Let $c$ denote that residue on the first
triple. The unit coefficient of the block idempotent
gives
\[
          \sum_{\text{triple}} W_i +3^e/f
                                     \in3^e\mathcal O
\]
with the first supplementary position denoted by
$A$. Thus $e>a$. The self-dual trace form on
this block requires $3e+a$ even by the determinant.
In particular $e\ge a+2\ge3$.

Now the unit coefficient of the square of the
simultaneous unit minus one can be taken on this
block alone. Write $W_i=c+3X_i$ with a common
lift of $c$. Dividing by nine as in
Lemma~\ref{lem:sxnthree} gives
\[
        0=\sum (X_{i+2}-X_i)^2
                    =-\left(\sum X_i\right)^2
                  \quad\text{in residue}
\]
on the triple. Thus $\sum W_i\equiv3c\bmod9$,
contrary to $e-a\ge2$.

\subsection{A common residue at three}

At $d=5$ one has $B=5$ and $r$ a square.
Reducing $r+4=5C^2$ modulo three gives
$r\equiv1$. Hence $f/g$ and $g/f$ have sum
zero and product one in residue, so they are
distinct. These are values of a simultaneous
unit, and the preceding case applies.

Let $d=13$ and suppose the residues agree.
At least one triple meets $A,B$. Indeed, if
neither did, the sum of the six dimension
positions would be fixed by the local group
at three. Pairing this sum with the $A$-column
of $ST^3S$ and multiplying by $f$ gives six
by Proposition~\ref{li:rotation}, since three splits
in $H$. The six entries after this multiplication
are constant on each triple. To see this,
write the entry as $\chi_A(\nu_3^{P_i})$
in $H(\zeta_3)$, and apply $\sigma$ fixing
$\zeta_3$ to the expression with $A$ as
insertion and $P_i$ as character. Thus the
two entries, one per triple, sum to two.
Both vanish in residue by
Corollary~\ref{li:support} and Proposition~\ref{li:rotation}, a contradiction.
In particular $a\ge2$. Indeed, at $a=1$ the dual
of either supplementary axis over the unramified
splitting base is its maximal ideal. The axis
would have just one partner by Proposition~\ref{li:conductor},
yet its block contains an entire triple.

Since the two unit values are equal in
residue, $f/g$ reduces to $1$ or $-1$.
At a position meeting $A,B$ evaluate the
simultaneous units for all six shifts.
It follows that the reductions of $W_i$
on the two triples are $c,c$ or $c,-c$,
respectively, with $c\in\F_3^\times$ since
three splits in $H$ and the cubic residues
are Frobenius invariant. The second possibility
contradicts the determinant, since $N_K(W)$
is a square at three by its class $d^2 B$.
In the first possibility $v_3(s)=-a$.
Now $3^e s=\Tr W$ is divisible by three, so
$e\ge a+1\ge3$. The proof of Lemma~\ref{lem:sxnthree}
applies since $\sigma$ fixes both supplementary
positions and all six residues of $W$ agree.
Hence $e=a+1$. Locally the two supplementary
summands are rational lines with the same unit
class. As in Section~\ref{sec:sixoddwitt}, the odd
block has square determinant in rank two or six. This proves
the first assertion of Theorem~\ref{thm:sixthirdfree}.

In particular $Z=s$ throughout. At irrational
codegrees the supplementary difference for
the third rotation is $-\epsilon$ at $d=5$
and $\epsilon$ at $d=13$, by
Proposition~\ref{li:rotation}.

\subsection{An effective bound at thirteen}

Suppose $d=13$. Use $x=5,y'=3,z'=2$ in
Theorem~\ref{thm:sixbound}, now retaining the
off-diagonal quadratic entry. With
$L=2(5+\sqrt{31})/\sqrt{13}<5.862$ this gives
\begin{equation}\label{eq:sxthirteengain}
  7s+3Q-12z_0 <
   L+10^{-7}+\sqrt{169/52-3(7\epsilon+3\delta)^2}.
\end{equation}
Indeed at order two the operator bound is
$13/(2\sqrt{13})$ by \eqref{eq:sxthird}, and
the entry against the supplementary difference
is $\sqrt3(7\epsilon+3\delta)$.
If $g\ge5000$ then
\[
      w\le1/\sqrt{39}+2/g,\qquad
      T\le1/\sqrt{39}+2\sqrt{8/g}.
\]
Here we used the separate bounds on
$\epsilon,\delta$. Thus $s+Q>1.52$.
Add $7\epsilon+3\delta$ in
\eqref{eq:sxthirteengain}, use
Lemma~\ref{lem:sxzsmall} and maximize on the ellipse.
We obtain
\[
  14/g+6\sqrt{8/g}\ge(14+6v)/g
        >8+2/7-L-13/\sqrt{39}-10^{-6}>.342 ,
\]
a contradiction.

Use $w>.046$, $g<5000$, \eqref{eq:sxthirdd}
and $3\nmid k$ in the two-column test of
Section~\ref{sec:sixmode}. This gives just
\[
\begin{array}{rrrr|rrrr}
r& k&a_0&c&w&T&\epsilon/\sqrt{13}&\delta/\sqrt{13}\\\hline
9&13&11&-3&1/13&1/13&3/169&-3/169\\
117&104&88&-24&11/104&2/13&3/104&0\\
117&104&66&-18&11/104&3/26&3/104&0
\end{array}
\]
as can be checked by \rankfile{checks/sixthirdfree.py}{\nolinkurl{checks/sixthirdfree.py}}.
In the first row \eqref{eq:sxthirteengain}
gives $z_0>.135$. But $(R_A-R_B)/\sqrt{13}$
has squared length $13$, so
Lemma~\ref{lem:sxshort} gives $z_0<.132$.

\subsection{Equality on the alternating line}

For either remaining row, $r$ is odd, so
the residues at two differ. Use the vectors
$v_0,x_0$ of Section~\ref{sec:sixmode}.
We have equality in the first part of
\eqref{eq:sxmodedist}, since
$\sqrt{13}\epsilon=3/8$ and $\delta=0$.
Let $P,Y$ be the compressions of $\sqrt{13}S$
and $\sqrt{13}V$ to the quadratic upper
triangular type. In an orthonormal basis
\[
     L_0=(\sqrt3 v_0+\iota x_0)/2,\qquad
     M_0=(v_0-\iota\sqrt3 x_0)/2,\quad
                            \iota\in\{1,-1\},
\]
the first vector is fixed at two for one choice
of $\iota$. Hence $(P+Y)L_0=0$. As the entry of
$P+Y$ between $v_0,x_0$ is $3\sqrt3/8$,
the expectation on $M_0$ has modulus $3/2$.

This is the full norm bound, attained only
on the dyadic type $(-1/2,1)$ in the notation
of Section~\ref{sec:sixmode}. Indeed the other
three types give costs $0,1,0$. On this type
$Y=2P$, including the negative phase at two.
Consequently $PM_0=tM_0/2,\ YM_0=tM_0$
for a sign $t$, by the equality case for a
Hermitian contraction. The $Y$ entry between
$v_0$ and $x_0$ vanishes, so
$\langle L_0,YL_0\rangle=t$ and
$\langle L_0,PL_0\rangle=-t$. Thus
\[
    \sqrt{13}|2\widehat p_3+\widehat y_3|
       =|\langle v_0,(2P+Y)v_0\rangle|=1/4 .
\]
Inversion gives
\[
    2s+Q<\frac{1/4+2\sqrt3+2\sqrt7}{\sqrt{13}}
                               +10^{-7}<2.50 ,
\]
whereas $2s+Q>2.63$ in both rows.
This proves Theorem~\ref{thm:sixthirdfree}.%

\section{Squaring in the dyadic order}
\label{sec:sixfrobenius}

We study a rational supplementary codegree eight.
A parity assertion here uses the Frobenius
translates of a specific vector in the order.

\begin{theorem}\label{thm:sixfrobenius}
In the rational pairs of Theorem~\ref{thm:sixoddwitt}
take $f=8$ and $g=8m$. The following alternatives
remain.
\begin{enumerate}
\item $m$ is odd, $v_2(D)=3$, $u=l=0$ and
$r=3$ or $(m,r)=(1,-1)$. The character row of $A$ has all entries
$\pm1$. The dyadic part of the exponent is two.
\item $(d,b)=(13,13)$, $g=416j^2$ and
$u=l=0$, $r=2$.
\end{enumerate}
We use the column notation of Section~\ref{sec:sixrat}
also at equality.
\end{theorem}

\subsection{A bound on the valuation}

\begin{lemma}\label{lem:sxwdyad}
Suppose the supplementary algebra is split,
one codegree is even and $e=v_2(D)\ge3$. Write
$W=2^e/D$. If $N(W)\equiv1\bmod4$, then
\[
       W=1+2X,\qquad \bar X\in\F_8,\qquad
          \Tr W\equiv \Tr(1/W)\equiv2\bmod4 .
\]
In particular $e=1-v_2(s)$. If moreover
$N(W)\equiv5\bmod8$, then $e\le5$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pureprime} and transitivity
the six positions share a residue with an
even axis. The simultaneous units give
$W\equiv1\bmod2$. The argument by isotropy in
Lemma~\ref{lem:sxpuretwo} gives
$\bar X\in\F_4+\F_8$, since the supplementary
entries of the units are one. The norm
modulo four gives $\Tr X$ even. This eliminates
the nontrivial quadratic component, proving the
first assertions.

Write $\theta=(1+\sqrt d)/2$ and
$W=U+4\theta Y$ with $U,Y$ in the unramified
cubic ring and $U\equiv1\bmod2$. Write $\iota$
for the quadratic involution and $\tr$ for the
cubic trace. Then
\[
        N(W)\equiv1+4\tr Y\bmod8
\]
by taking first the relative norm and removing
the odd square of the cubic norm of $U$.
For $N(W)\equiv5\bmod8$ it follows that
$\tr Y$ is odd. On taking the unit coefficient
of the square of the simultaneous unit minus one
we have
\[
 2^e\ \Bigm|\ \Tr\frac{(\iota W-W)^2}{W}
       =16d\,\tr\left(Y^2\frac{2U+4Y}{W\iota W}\right).
\]
The right side has valuation exactly five,
as $\tr(Y^2)$ is odd.
\end{proof}

\subsection{The axis of weight one eighth}

Write $m=j^2$ or $13j^2$ as in
Theorem~\ref{thm:sixoddwitt}. Thus
$N(W)\equiv1\bmod4$ and $e\ge3$ by induction.
If $m$ is odd, $v_2(s)=-2$ and $e=3$.
If $m$ is even, $e=v_2(g)+1\ge6$, so the
norm is one modulo eight and $m=52j'^2$,
$d=13$. In both alternatives all positions
have common residue.

Use the two columns at $A$ in
Section~\ref{sec:sixrat}, with entries
\[
       8SA=(1^6,2-r,r),\qquad
       8VA=(u^6,8-6u-l,l)
\]
on induction. The entry $r$ is odd exactly
when $e=3$ by the principal congruence, as in
\eqref{eq:sixeight}. At $m=1$, the common eight
has $u+v=0$ by Section~\ref{sec:sixpositive},
so $Q=1$ and $u=v=0$ by equality of norms
on the dimension sum. At $m>1$ we have
$g\ge104$, so $r\ge0$ by the $B$ diagonal
of $S$. The column norm and parity give
$u=0,2$. Indeed $u=-2$ would need $v/g\ge1/4$
by $T\ge0$, impossible by the squared norm
of the second indicator.

For $u=2$ the argument at the large eight
in Section~\ref{sec:sixsmall} uses only $g>96$.
It gives $(r,l)=(0,0),(1,0),(1,2)$.
The first requires $e\ge6$ but then
$\Tr D+32\equiv0\bmod64$ is impossible.
The second requires $m\equiv3\bmod8$ by the
parity argument there. The last gives a
vanishing cubic coefficient of $p$ by the
same dyadic projection. This requires
\[
      7/8-1/104\le s<
           1/\sqrt d+2/\sqrt{\operatorname{lcm}(d,b)}
                                      +10^{-7}<.84 ,
\]
impossible. Hence $u=0$.

\subsection{The parity of the insertion}

First take $m$ odd. The second insertion class
for $A$ is
\[
            \nu^A=R_A+\frac l8(R_B-R_A)
\]
by evaluation at the eight characters.
Every coefficient is odd by the parity argument
of Section~\ref{sec:sixcolumns}, using
$FA=(1/W,2-r,mr)$ in character coordinates.
Thus
\[
            (8-l)^2+ml^2=8\|\nu^A\|^2\equiv0\bmod64 .
\]
As $m\equiv1\bmod4$, this forces $8\mid l$.
Indeed valuation zero or one of $l$ gives
valuation one or three of the left side,
and valuation two gives $32$ modulo $64$.
The two rows have common residue, so all
entries of $R_A$ are odd, hence $\pm1$ by
the norm. Consequently
\begin{equation}\label{eq:sxcharpar}
           \tau(x^2)\equiv\chi_A(x)\pmod2
\end{equation}
for every integral class $x$.

We now have $r\equiv3\bmod4$. Apply
\eqref{eq:sxcharpar} to $FA$ to see that
\[
       \Tr(1/W)+(2-r)^2+mr^2\equiv8\bmod16 .
\]
Here $\Tr W=7-1/m$, and
\[
      \Tr(1/W)\equiv12-\Tr W+4\Tr X^2\bmod16 .
\]
For $\bar X\in\F_8$ we have
$\Tr X^2\equiv2\tr(\bar X)\bmod4$
by choosing a cubic lift. We give the
resulting congruence explicitly.
In fact
\[
       N(W)\equiv1+2\Tr X+4\tr(\bar X)\bmod8 ,
\]
since the three residues of the cubic element
each occur twice. For $m\equiv1,5\bmod8$ the
norm is $5,1$ respectively by
\eqref{eq:sxowdet}, and $\Tr W\equiv6,2\bmod8$
respectively. Thus $\tr(\bar X)=1$ in both cases,
so $\Tr(1/W)+m\equiv13+1/m+m\equiv15\bmod16$.
This gives the asserted residue of $r$.
The column norm leaves $r=-1,3$, with the first
only possible at equality.

The norm of $VA$ leaves $l=0$ or $8$.
In the latter case $VA=B$, hence $T^2SA=SB$
where $T$ here denotes the modular twist.
Comparing the entry at $A$ gives $r=1$,
impossible. Thus $VA=A$, so the twists on
$SA$ are signs. Its support is the entire
principal dyadic block by $e=3$, as in
Section~\ref{sec:sixsmall}. By stability of
this block $S_2P_0$ is fixed by $T_2^2$, hence
so is $SP_0$ by commutation with the odd factors.
This column has no zero entry, proving the
assertion on the exponent.

\subsection{Unequal dyadic valuations}

Now $m$ is even, $g=2^{e-1}m'$ with $m'$ odd
and $e\ge6$. The inequality
$1+2S_{AA}+V_{AA}\ge4\|S_A\|^2$ on the
induction compression gives $r^2+l\le15$.
Here $l\ge0$ since $V_{AA}\le1$.
Thus $r=0$ or $2$, and zero is impossible
by $\Tr D+32\equiv0\bmod64$ as before.
The $B$ diagonal of $I-2S+V$ gives
$l\le4+48(2-v)/g<5$ since $T=v/g\ge0$
in the scalar notation. Integrality of
$\|\nu^A\|^2=((8-l)^2+ml^2)/8$ gives $4\mid l$.

We show $\nu^A\equiv R_A$ modulo two.
It suffices to prove $\tau(FA\,z^2)$ even
when $z$ has zero residue, since $\tau(FA)=1$.
Write the coordinates of $z$ as $(2t,2a,2c)$.
Since $FA$ has entries $(D/8,0,g/4)$, we have
\[
              \tau(FA\,z^2)=\Tr(t^2)/2+c^2.
\]
The integrality of $\tau(z)$ and its pairings
with the simultaneous units implies
\[
   \Tr\bar t=0,\qquad
   \Tr\big((\sigma^i\bar X-\bar X)\bar t\big)=0
\]
for every Frobenius power, using $W=1+2X$ as
above. Since $\bar X\in\F_8$, summing the
three cubic translates gives $\Tr(\bar X\bar t)=0$
and hence $\Tr(\bar X\bar t^2)=0$.
Finally $\tau(z^2)\in\Z_2$ gives
\[
       \Tr(Wt^2)+2^{e-3}a^2+2c^2/m'\equiv0\bmod4 ,
\]
so $\Tr(t^2)+2c^2\equiv0\bmod4$ as required.
By the rotation formula this proves the
congruence of $\nu^A$ and $R_A$. At $l=4$
it would give $4\mid R_A-R_B$, impossible
since $8+g$ is not a multiple of sixteen.
This proves Theorem~\ref{thm:sixfrobenius}.%

\section{A dyadic grid at the smaller codegree eight}
\label{sec:sixagrid}

\begin{theorem}\label{thm:sixagrid}
If the smaller rational supplementary codegree
is eight, the remaining possibilities are
\[
 (d,b,f,g)=(5,7,8,8),\qquad (13,13,8,416j^2).
\]
In the first case the three dyadic Weyl entries
on the primitive, cubic and quadratic Fourier
lines are $1,0,-1/2$, respectively.
\end{theorem}

Use the first alternative of
Theorem~\ref{thm:sixfrobenius}, writing $g=8m$.
In particular the dyadic action factors through
$\mathrm{SL}_2(\F_2)$.

\subsection{Six triples}

Let $c_1,c_2,c_3$ be the expectations in the
order of the theorem. The compression of
$S_2$ to the dimension positions is symmetric
circulant, with first column
\[
             (a,b',c,h,c,b')/8
\]
by the odd diagonal action and
Lemma~\ref{lem:localcolumns}. The six numerators
are odd integers. Indeed use the weighted
column over a splitting base as in
Section~\ref{sec:sixnine}. The $A$ value is
one since $S_2A=SA$, and all $D_i/8$ reduce
to one, where $D_i=i(D)$.
At $B$ let the entry before weighting be
$t/8$, common to the six columns. Thus $mt$
is odd, and $t$ is integral by the denominator
bound at $B$. The $B$ diagonal of $S_2$
is $1-(6t+r)/8$, between $-1/2$ and $1$.
Since $r=-1$ or $3$, it follows that $t=1$.
Hence $a+2b'+2c+h=6$.

Put $x=a-c$, $z=h-b'$. Pair successive
differences of the weighted columns at $0,2,4$
as in Section~\ref{sec:sixsixteen}. Again
there are two opposite positions in the
intersection, so
\[
                          x^2+z^2\equiv0\bmod8
\]
since $x,z$ are even and $D_i/8\equiv1\bmod2$.
Consequently $x\equiv z\bmod4$ and $c_1,c_2$
are half-integers. But $c_2=(6-3(b'+c))/8$
is also a multiple of $3/4$. Thus $c_2=0$.
We have $a+h=b'+c=2$, and
\[
            c_1=(a+b'-2)/4,\qquad
            c_3=(a-2b'+1)/4 .
\]
Using $-1/2\le c_j\le1$ gives
\[
 (c_1,c_3)=(-1/2,-1/2),\ (-1/2,1),\ (0,0),\
                 (1/2,1/2),\ (1,-1/2),\ (1,1).
\]

\subsection{Two upper bounds for the third indicator}

In every case $s+Q\ge1.52$, since at equality
$Q=1$ and otherwise $s\ge7/8-1/104$,
$Q\ge2s-1$. We claim
\begin{equation}\label{eq:sxagridz}
         z_0<.10715,\qquad z_0<.10001\quad(m=1).
\end{equation}
Indeed by Theorem~\ref{thm:sixfrobenius} the
row $R_A$ gives a relation with all signs.
For $z_0>.1$, each of the seven normalized
nonunit dimensions is at least
$u_0=\sqrt{z_0-2^{-36}}$ by the proof of
Lemma~\ref{lem:sxzsmall}. At least four are
balanced by at most three up to $D^{-1/2}$.
Thus
\[
           1\ge4u_0^2+(4u_0-D^{-1/2})^2/3 .
\]
At equality of the two codegrees use
$(R_A+R_B)/2$, whose coefficients consist
of one at the unit and three other signs.
Indeed $R_B$ is odd as well. One of these
three normalized dimensions is at least
$2u_0-D^{-1/2}$, giving the second bound.

\subsection{The costs on the two summands}

For a nonconstant mode $\eta$ of conductor $n$
and dyadic entry $c_j$, put
\[
 \begin{aligned}
 J(a')&=\max_{r'=1,-1/3}
       |r'(a'x+\eta(2)y')+a'\eta(3)z'|,\\
 K_\eta&=\frac{(1+2c_j)J(1)+(2-2c_j)J(-1/2)}
                                             {3\sqrt n} .
 \end{aligned}
\]
These are the bounds of \eqref{eq:sxthird} with
the dyadic masses prescribed. In fact the
upper unipotent fixed lines at two have local
pairs $(1,1),(-1/2,1)$ with masses determined
by $c_j$. Use their orthogonal projections and
Cauchy--Schwarz between conjugate Fourier
vectors, whose masses agree since their entries
$c_j$ agree. At three the other two unramified
choices cost at most $|a'z'|/2$, already
covered since the two arguments in $J$ include
$a'\eta(3)z'$ in their convex hull.
Theorem~\ref{thm:sixthirdfree} gives $Z=s$, so
\[
          (x+z')s+y'Q-6z'z_0<
                         \sum_{\eta\ne1} K_\eta+10^{-7}.
\]
At $(13,13)$ take $(x,y',z')=(5,3,3)$.
The sum on the right before the error is less
than $7.064$ for all six pairs of entries by
substitution. At $m=1$ the left side exceeds
$7.19$ by \eqref{eq:sxagridz}. Otherwise
$s>.865$, $Q>.73$ and it exceeds $7.18$.

At $(5,7)$ take $(3,3,1)$. Except for
$(c_1,c_3)=(1,-1/2)$ the sum is less than
$5.384$. The left side exceeds $5.399$ at
equality. If $m>1$ then $m\ge121$ by the
splitting condition of Theorem~\ref{thm:sixoddwitt}.
Thus $s>.8739$, $Q\ge1-\sqrt{8/g}>.909$,
giving the same contradiction. Finally for
$(1,-1/2)$ with $m>1$ take $(15,3,7)$.
The sum is less than $17.286$ whereas the
left side exceeds $17.45$.
This proves Theorem~\ref{thm:sixagrid}.%

\section{Commuting local actions at a common eight}
\label{sec:sixaequal}

\begin{theorem}\label{thm:sixaequal}
If the smaller rational supplementary codegree
is eight then $(d,b)=(13,13)$ and $g=416j^2$.
\end{theorem}

By Theorem~\ref{thm:sixagrid} it suffices to
exclude $(5,7)$ with $f=g=8$. Use $z_j$ in
this section for the unit Fourier vectors
of frequencies $j=1,2,3$ on the six positions,
retaining $z_0$ for the third indicator entry.
Thus $s=Z=3/4$, $Q=1$, $z_0<.10001$.
The expectations of $S_2$ on these three vectors
are $1,0,-1/2$. The key restriction on the
cubic mode is that its two dyadic components have
the same local expectation at three.

\subsection{A common entry at three}

There is a number $c\in\frac13\Z$ such that
\begin{equation}\label{eq:sxae3}
    \langle z_j,S_3 z_j\rangle=c\ (j=1,2),
          \qquad S_3z_3=z_3 .
\end{equation}
This is clear if three does not divide $N(D)$,
by isolation. Suppose it divides $N(D)$.
The field at three is unramified and inert.
Put $n=v_3(D)>0$ and $W=3^n/D$.
Since $N(W)$ has class five, $\bar W$
is a nonsquare in $\F_{3^6}$. Its square
has order divisible by four, since
$3^6-1=8\cdot91$. But $\bar W^2$ belongs to
the residue image of the dimension factor, by
the simultaneous unit for Frobenius. This image
is a proper subfield, since six separate positions
are impossible by reciprocal integrality. Thus
it is $\F_9$, and $\bar W$ itself belongs to
$\F_9$ by the odd relative degree. The two pure
blocks are the two triples, since both supplementary
axes are isolated.

We have $n=2$. Indeed on either triple the
determinant of the self-dual form gives $3n$
even. For $n\ge3$ the proof on an individual
triple in Section~\ref{sec:sixthirdfree}
gives valuation one for the sum of the
three translates of $W$, impossible by
integrality of the block mass.

In the center the two triples still lie in
disjoint blocks at three. The character values
of $P_3$ there are $p_{i+3}/p_i$. Their
reductions on the two triples are the two
primitive fourth roots, since
$\bar W\in\F_9^\times$ has order eight.
By Corollary~\ref{cor:localgraph} the $S_3$ compression
does not mix the triples. It is symmetric
circulant by the diagonal action away from
three. Each triple sum is fixed. The common
off-diagonal entry within the triples is in
$\frac19\Z$ by Lemma~\ref{lem:localcolumns}.
Subtracting three times this entry from one
proves \eqref{eq:sxae3}.

\subsection{A short orbit at twist one}

We claim
\begin{equation}\label{eq:sxaefactor}
                 \langle z_2,S_2S_3 z_2\rangle=0 .
\end{equation}
We need only treat $n=2$. The column $S_3z_2$
is supported on twists of three-power order
and $S_2z_2$ on twists of order dividing two.
On induction the latter vector has zero projection
by its diagonal type and its zero expectation.

Consider a twist-one label $Y$ outside induction
contributing to $S_2z_2$. Write
\[
       a_j=8(S_2)_{P_j,Y},\qquad
       h=8S_{A,Y},\quad k=8S_{B,Y} .
\]
These are integers by Lemma~\ref{lem:localcolumns},
and we may use $S_2$ also at $A,B$. Moreover
$h,k$ are nonzero since the two columns have
the whole principal dyadic block as support.
All eight integers have common parity by the
weighted column and common residue as in
Section~\ref{sec:sixagrid}. Here the evaluations
of the weighted class are $a_j D_j/8,h,k$.
We have $a_j=a_{j+3}$. In fact the primitive
vectors are fixed by $S_2$ and the projection
of $S_2z_3$ to $T_2=1$ is $-z_3/2$, by the
standard representation at two. Hence the three
odd frequencies vanish in this row. The sum of
the eight integers is zero by the induction sum.
In particular
\[
                        4\mid h-k
\]
since $h+k=-2(a_0+a_1+a_2)$ and every $a_j$
has the parity of $h$.

The orbit of $Y$ under a diagonal away from
two giving the generating shift has length
divisible by three. Indeed $S_2z_2$ transforms
under it by a primitive cubic root, and the
diagonal acts by a signed permutation.
The values $h,k$ and the cyclic list $a_j$
are carried along up to a common sign.
We show that the orbit has length three.

On $(A-B)/\sqrt2$ the dyadic entry is
$\lambda=(2-2r)/8=\pm1/2$ and the induction
projection is scalar. On $(A+B)/\sqrt2$ the
entry is $1/4$ and the induction mass is $1/4$.
The mass on $T_2=1$ is half of one plus the
entry by the level-two representation. Thus
over all additional twist-one positions,
\[
     \sum\frac{(h-k)^2}{128}
       =\frac{1+\lambda}2-\lambda^2\le\frac12 ,
    \qquad
     \sum\frac{(h+k)^2}{128}=\frac38 .
\]
A length of at least six now requires $h=k$
and $|h|=1$. The $a_j$ are odd, with the
first three summing to $-h$. At this label
the cubic vector contributes squared mass
\[
     \frac{1}{24}\,
     \frac{(a_0-a_1)^2+(a_1-a_2)^2+(a_2-a_0)^2}{8} .
\]
Its total mass on $T_2=1$ is $1/2$.
For an orbit of length at least six the
second fraction is therefore at most two.
The three odd integers differ by at most two,
since a difference of four already gives at
least three in this fraction. Thus they are
all signs.

This is impossible. For the weighted class $x$
of this column over the dyadic splitting ring,
\eqref{eq:sxcharpar} gives
$\tau(x^2)\equiv\chi_A(x)^2\equiv1\bmod2$
by squaring the coefficients in residue.
Yet the eight signs give
\[
             \tau(x^2)=\frac{\Tr(D/8)+2}{8}
                                   \equiv0\bmod2
\]
by $\Tr(D/8)\equiv14\bmod16$ in
Section~\ref{sec:sixfrobenius}.
This proves the orbit assertion.

Consequently a lift of the quadratic involution,
given by the cube of the chosen diagonal,
fixes $Y$ up to sign. In the modular Galois
formula this gives
\[
               S_{P_3,Y}/S_{P_0,Y}=\pm1
\]
by symmetry. It follows that $Y$ belongs to
neither of the central blocks used by the two
triples at three, since the reductions there
have order four. This proves \eqref{eq:sxaefactor}.

\subsection{Two incompatible inequalities}

On upper triangular invariants at two the
two spectral projections of the compressed
$S_2$ are affine in this compression. They
commute with the action at three. Thus
\eqref{eq:sxae3} and \eqref{eq:sxaefactor}
show that on each of the two normalized
components of $z_2$ the expectation at three
is $c$. Their masses are $1/3,2/3$ on the
types with dyadic entries $1,-1/2$.
On $z_1$ only the first type occurs, also
with expectation $c$ at three.

First take $S+V$. At three a local entry
$t=1,-1/3,0$ has absolute value at most
$(1+t)/2$. Therefore by the same orthogonal
decomposition as in Section~\ref{sec:sixagrid},
\[
   \frac74 <\frac{3}{2\sqrt5}+
       \frac{1+c}2\left(
       \frac{2(1+\sqrt7)}{3\sqrt7}
             +2\sqrt{\frac3{35}}\right)+10^{-7}.
\]
At $c\le1/3$ the right side is less than $1.674$.
Hence $c=2/3$ or $1$.

Now take $S+V+U$. For the two cubic dyadic
types and the one primitive type, the costs
before division by the square root of the
conductor are
\[
\begin{array}{c|c|rrrr|c}
 j&a'& (1,1)&(-1/3,1)&(0,-1/2)&(0,0)&
                  \text{affine bound at }t\\\hline
 2&1&0&4/3&1/2&0&1-t\\
 2&-1/2&3/2&\sqrt{13}/6&1/4&0&3/2\\
 1&1&2&2/\sqrt3&1/2&0&
                      2-\frac34(2-2/\sqrt3)(1-t)
\end{array}
\]
Indeed at a local pair $(t,t')$ use
$|t(a'+\eta(2))+a't'\eta(3)|$. The affine bounds
can be evaluated at $c$. The quadratic mode
costs $1/\sqrt5$ by \eqref{eq:sxae3}.
Consequently
\[
  \frac52-6z_0<
   \frac1{\sqrt5}+\frac{2}{\sqrt7}\left(1+\frac{1-c}3\right)
   +\frac{2}{\sqrt{35}}
       \left(2-\frac34(2-2/\sqrt3)(1-c)\right)+10^{-7}
    <1.892 .
\]
But $\frac52-6z_0>1.899$ by \eqref{eq:sxagridz}.
This proves Theorem~\ref{thm:sixaequal}.%

\section{A larger second integer}
\label{sec:sixtailbound}

\begin{theorem}\label{thm:sixtailbound}
For rational supplementary codegrees $f<g$,
the field has $(d,b)=(13,13)$ and
\[
                             13\parallel fg .
\]
\end{theorem}

\subsection{Using the largest coefficient of a relation}

At $f=8,16$ the integral row of $f$ gives
\begin{equation}\label{eq:sxmaxcoeff}
             z_0<.12122,\quad .12858
                         \qquad\text{respectively}.
\end{equation}
Here and below we apply this observation when
$s+Q\ge1.52$. As in Lemma~\ref{lem:sxshort},
take $z_0>.1$ and write the seven normalized
nonunit dimensions as $a+e_i$ with
$a=\sqrt{z_0-2^{-36}}$ and $e_i\ge0$. The
tail has odd squared length $7$ or $15$, so
the sum of the $e_i$ weighted by the absolute
values of the row entries is at least
$A=a-D^{-1/2}$. At most one weight attains
$h=2,3$ respectively and none exceeds it.
Denote the corresponding excess by $t$, taking
$t=0$ if that weight is absent. Thus
\[
   1\ge 7a^2+2a\left(t+\frac{(A-ht)_+}{h-1}\right)+t^2
       \ge7a^2+2a A/h+(A/h)^2 .
\]
The minimum is at $t=A/h$ by the two
one-sided derivatives. This proves
\eqref{eq:sxmaxcoeff}.

\subsection{A bound before using an odd prime}

Use the list of Theorem~\ref{thm:sixoddwitt}
and Theorem~\ref{thm:sixaequal}. At $f=13$
or $(25,52)$ the claim already follows.
At $f=8$ we have $g=416j^2$ and
$Q\ge1-\sqrt{8/g}$ by $u=0$. At $f=16$
use $Q\ge2s-1$. In all three lines below we have
$s+Q>1.52$ for the indicated $g$. Take
\eqref{eq:sxthird} with $Z=s$, so
\[
        6z'z_0>(x+z')s+y'Q-M-10^{-7}.
\]
Here are the substitutions. The middle triple
gives $d J_2^2,b J_3^2,\operatorname{lcm}(d,b)J_6^2$
with subscripts denoting the orders of the modes.
\[
\begin{array}{cc|r|rrr|rrr|c}
 d&f&g\ge &x&y'&z'&&&& z_0\text{ exceeds}\\\hline
 13&8&70304&4&3&2&36&21&21&.1224\\
 13&16&1024&9&5&5&144&91&81&.1288\\
 5&16&361&25&7&9&225&292&1092&.1309
\end{array}
\]
All three lines are impossible. In particular
at $f=8$ the exponent of thirteen in $g$ is
one. At $f=16$ this is also true whenever
thirteen divides $g$, since $13^3>1024$
and the exponent at $d$ must be odd if
positive by \eqref{eq:sxowsq}.

Thus it remains to treat $f=16$ with $g$
a square prime to $d$. Every odd prime divisor
of $g$ splits in the quadratic field, by
\eqref{eq:sxowsq}. If $g$ is even then
$v_2(g)\le4$ by Lemma~\ref{lem:sxwdyad},
since the norm has class five modulo eight.
At $d=5$ this leaves only $g=11^2$.
At $d=13$ the possible odd primes below $32$
after excluding three are $17,23,29$.
Indeed $29\equiv3\bmod13$, a square.
This gives $g=17^2,23^2,29^2$.

\subsection{The action at the square root}

Let $g=p^2$ be any of these four squares.
At $p$ we have $v_p(D)=2$ by \eqref{eq:sxowsq}.
The compression of $S_p$ to the six positions
is rational symmetric circulant with denominator
dividing $p^2$ by Lemma~\ref{lem:localcolumns}.
Every numerator after multiplication by $p^2$
has the same residue modulo $p$. Indeed the
column weighted by target codegrees gives
evaluations of an integral class over the
splitting base. Each position meets $B$, with
$A$ isolated, and the weighted entry at $B$
is one since $S_pB=SB$. Now use the common
reduction of $p^2/D$.

Consequently each nonconstant Fourier entry
belongs to $p^{-1}\Z$, by symmetry and cancellation
of a constant vector. At least one differs
from one. Otherwise the matrix on the six
positions is the identity minus the all-ones
matrix divided by $6p^2$, by its row sum
$1-1/p^2$. This is impossible by the denominator
bound. For that mode the cost in
\eqref{eq:sxthird} acquires the factor
\[
               1-\frac{p-1}{p(p+1)} .
\]
Indeed the common local Weyl coefficient at $p$
takes values $t=1,-1/p,0$, with
$|t|\le(2+(p-1)t)/(p+1)$. Use the bound
on its expectation and the orthogonal projections
as in Section~\ref{sec:sixnine}.

Use the same weights as for $f=16$ above.
Now $Q\ge7/8-1/p^2$ since $v=1$ and $u\le2$
by parity and $Q\ge2s-1$. The saving on $M$
is at least
\[
   \frac{p-1}{p(p+1)}\min(J_2,2J_3,2J_6)
       >\begin{cases}.50&d=5,\\ .10&d=13.\end{cases}
\]
In both cases this gives $z_0>.12858$, a
contradiction. This proves Theorem~\ref{thm:sixtailbound}.%

\section{A column of periods at thirteen}
\label{sec:sixgauss}

\begin{theorem}\label{thm:sixgauss}
In degree six with even norm, rational
supplementary codegrees are equal. Their
common value is sixteen or thirty-two.
\end{theorem}

By Theorems~\ref{thm:sixoddwitt},
\ref{thm:sixaequal} and \ref{thm:sixtailbound}
it suffices to treat $K=\Q(\zeta_{13})^+$
with one exponent one at thirteen, or the
equal codegrees $13,26$ with supplementary
algebra $\Q(\sqrt{13})$. We have $v_{13}(D)=1$
by \eqref{eq:sxowsq} and the pole of $s$.

\subsection{The full local norm}

Let
\[
       \rho_i=2\cos(2\pi\cdot 2^i/13)\qquad(i\bmod6)
\]
and use the shift $2$ to index the dimension
positions. The entries at these positions of
$13S_{13}P_0$ are the six translates of an
integer $h\in\mathcal O_K$ by
Lemma~\ref{lem:localcolumns}. The entry sum
on the two supplementary positions is an
integer $t$. In the distinct case, one position
is fixed at thirteen by isolation. At the other
the entry is rational and integral by the
same lemma. It lies in $[0,2]$ since before
scaling the diagonal at that position is
$1-6t/13\in[-1/13,1]$. Moreover $t=0$ would
fix the position at thirteen, contrary to
Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.
For the equal pair $A+B$ is fixed away from
thirteen. Indeed at $26$ use the dyadic pairing
in Section~\ref{sec:sixsame}. Hence $t=2,1$
respectively at $13,26$.

By invariance of the full induction sum,
$\Tr h=13-t$. Write $h=\sum b_i\rho_i$ with
$b_i\in\Z$, using the integral basis obtained
by pairing opposite powers of $\zeta_{13}$.
Then $\sum b_i=t-13$. Every nonconstant
Fourier coefficient of the $b_i$ has modulus
at most one. Indeed convolution with the
periods multiplies its modulus by $\sqrt{13}$
by the Gauss sum formula, and the local
projection bound on the column is $\sqrt{13}$
after scaling. Thus
\[
          \sum_i\left(b_i-\frac{t-13}{6}\right)^2
                                      \le 5/6 .
\]
At $t=1$ this forces constant coefficients,
so all nonconstant modes vanish in the
compression of $S_{13}$. We justify below
why this case cannot arise. For $t=2$ there
are five entries $-2$ and one $-1$, so
\[
                         h=2+\rho_k .
\]
Every nonconstant local bound is then attained.

\subsection{The zero coefficient}

When $t=1$ the full column may still have
nonconstant Fourier entries. The vanishing
local entry allows us to subtract a scalar
operator in estimating each of them. Put
$\theta=\exp(2\pi\mathrm i/6)$ and
$w=\theta^j$ for $j=1,2,3$. Use $2S+V$
and the two conjugate Fourier vectors, as in
Section~\ref{sec:sixseven}. On the upper
invariants at thirteen, the compressed local
Weyl operator has norm at most $1/\sqrt{13}$
between the two diagonal types. Its matrix entry
between these two vectors is zero. Thus in
the remaining commuting factors we may subtract
any complex scalar times the identity. The
compression there is normal with spectrum
in the convex hull of
\[
              u(2a+wb_0),\qquad
 (a,b_0)=(1,1),(-1/2,1),(0,-1),(0,0),\quad
                         -1/3\le u\le1 ,
\]
by the unramified local spectra. Here the
phase of two comes from the diagonal at
thirteen, as in \eqref{eq:sxsev}. For the
three modes use these centers and squared radii:
\[
\begin{array}{c|cc}
 j&\text{center}&\text{radius squared}\\\hline
 1&5/6+\mathrm i\sqrt3/6&28/9\\
 2&\mathrm i\sqrt3/3&7/3\\
 3&-1/2&9/4
\end{array}
\]
as one verifies at the endpoints. Inverting
at zero gives
\[
 2s+Q<\frac{2\sqrt{28}/3+2\sqrt{7/3}+3/2}{\sqrt{13}}
                                             +10^{-7}<2.242 .
\]
But $s>.86$ in the distinct case, and also
at the common $26$, so $2s+Q\ge4s-1>2.44$.
This excludes $t=1$, in particular a split
thirteen, which is fixed away from thirteen
and has $t=1$.

\subsection{The saturated coefficient}

For $t=2$ write $w=\theta^j$ as above and put
\[
              H_j=\frac1{13}\sum_{i=0}^5 w^i\rho_{i+k}.
\]
By saturation the projection of the local Weyl
image of the Fourier vector onto the upper
invariants is precisely $H_j$ times the conjugate
vector. As in Section~\ref{sec:sixseven} this
keeps the phase in the cost for the real part.
Use
\begin{equation}\label{eq:sx13phas}
  \max\big|\Re\big(H_j(xac+y'wb_0c+z'w^4ad_0)\big)\big|
\end{equation}
where $(a,b_0)$ is as above and
$(c,d_0)=(1,1),(-1/3,1),(0,-1/2),(0,0)$.
To check the phases, let $b\equiv2^q\bmod13$
and write $u=b^{-1}$ in the local factor. The identity
\[
 S_{13} T_{13}^b S_{13}
   =T_{13}^{-u}S_{13}\rho(D_{13}(b))T_{13}^{-u}
\]
leaves the diagonal on the source after compression
to the upper unipotent invariants. By
Lemma~\ref{lem:localcolumns} it sends $P_i$ to
$P_{i-q}$, so the vector with coefficients $w^i$
has eigenvalue $w^q$. This gives $w$ at $b=2$
and $w^4$ at $b=3$. The remaining factor is a
Hermitian contraction. The costs
are unchanged on replacing $k$ by $k+3$.
For $k=0,2$ use $(x,y',z')=(2,1,0)$.
The sum, counting the first two modes twice,
is respectively less than $2.177,1.983$.
This contradicts $2s+Q\ge4s-1\ge31/13$.

For $k=1$ take $(x,y',z')=(1,2,1)$.
The sum is less than $2.608$. To facilitate
checking these substitutions, the pairs
$(\Re H_j,\Re(wH_j))$ in the first two modes
are given below with error less than $10^{-6}$.
In the last mode they are $((-1)^k,-(-1)^k)/\sqrt{13}$.
Also $\Re(w^4H_j)=(-1)^j\Re(wH_j)$.
\[
\begin{array}{c|rr|rr}
 k&\multicolumn{2}{c|}{j=1}&\multicolumn{2}{c}{j=2}\\\hline
 0&.238394&-.003557&.070064&-.267434\\
 1&.241951&.238394&.197370&.070064\\
 2&.003557&.241951&-.267434&.197370
\end{array}
\]
These follow directly from the six cosines,
for example by the cosine series through
degree $24$ on $[-\pi,\pi]$.

Consequently $2(s+Q)<2.608+6z_0+10^{-7}$.
At $f=8$ we have $g\ge416$, $u=0$,
$Q\ge1-\sqrt{8/g}$ and $z_0<.12122$.
The left side exceeds $3.46$ and the right
side is less than $3.336$. At $f=16$ the
smallest possible $g$ is $52$, giving
$2(s+Q)\ge6s-2>3.50$, again impossible by
Lemma~\ref{lem:sxzsmall}. The same estimates
work for $(25,52)$.

\subsection{Two thirteens}

It remains to consider the real quadratic
pair at the common $13$, still with $k=1$.
Here $s=Q=11/13$. We first show that
$e=v_2(D)=1$. The supplementary positions
are isolated at two. The proof in the first
paragraph of Lemma~\ref{lem:sxpuretwo}
applies with the same dimension factor,
giving either one block or three pairs.
Write $W=2^e/D$.
In the former case $W\equiv1\bmod2$.
Since $N(W)$ has square class one by
\eqref{eq:sxowdet}, we have $\Tr W\equiv2\bmod4$.
In the latter case the mass on each pair is
integral, so $\iota W\equiv-W\bmod2^e$ for
the quadratic involution. For $e\ge2$ this is
impossible. Indeed lift the common residue
of $W,\iota W$ to a cubic unit $u$. Then
$W\iota W\equiv-u^2\bmod4$, whose cubic
norm is $-1$ modulo four. Both cases give
$e=1$.

The dyadic compression now has half-integral
entries and row sum one on the six positions.
Write its first column as
$(a,b',c,h,c,b')/2$. Its three Fourier entries
$c_j$ are half-integers in $[-1/2,1]$.
We have $c_2=1-3(b'+c)/2$, hence $c_2=-1/2$
or $1$. In the latter case $h=2-a$,
$c_1=a+b'-1$, $c_3=a-2b'-1$, so $c_1=c_3=0$
or $c_1=c_3=1$. The latter would fix the
vacuum at two, contrary to even norm.

If $c_2=-1/2$ the cubic mode has only the
standard dyadic component. In \eqref{eq:sx13phas}
with $(1,2,1)$ its cost drops from at most
$.408$ to less than $.049$. Using $.481,.833$
for the other two orders six and two gives a
total below $1.894$. If $c_3=0$, the quadratic
mode has at most $2/3$ of its mass on the
standard component. At that mode the costs on
the four dyadic types in order are at most
$.370,.833,.555,0$. The affine bound $.679-.309a$
holds at all four types. Thus the cost at mean zero
is at most $.679$, giving a total below $2.458$.
In either case this contradicts
$4s-6z_0>2.52$ by Lemma~\ref{lem:sxzsmall}.
This proves Theorem~\ref{thm:sixgauss}.%

\section{Exclusion of rational supplementary codegrees}
\label{sec:sixdygrid}

\begin{theorem}\label{thm:sixdygrid}
Let a simple ungraded rank-eight ring with even
norm and dimension field of degree six be
categorifiable. Then
\[
 K=\Q(\sqrt5,\zeta_7+\zeta_7^{-1}),\qquad
 H=\Q(\sqrt5),\qquad
 fg=5k^2,\quad 5\mid k,\quad 3\nmid k ,
\]
and the two supplementary codegrees are irrational.
\end{theorem}

\subsection{The half-sum}

It suffices to exclude the equal rational
codegrees $h=16,32$ by
Theorems~\ref{thm:sixgauss}, \ref{thm:sixthirdfree}
and \ref{thm:sixoddwitt}. The half-sum
$R=(R_A+R_B)/2$ of the two character rows
is integral, has first entry one and squared
length $h/2$. Indeed in the split case there
is a single dyadic block by
Lemma~\ref{lem:pureprime} and inertness.
The other possibility is the Gaussian pair
at sixteen, when the sum takes twice the
real parts. Pairing with the second indicator
gives $4\mid u+v$ by the characteristic
property, valid also for this sum on a
non-self-dual pair since the two entries agree.
Therefore $u+v=0,4$.

At $32$ we have $s=15/16$, $Q\ge7/8$.
Use the weights $(25,7,9)$ at $(5,7)$ and
$(9,5,5)$ at $(13,13)$ from
Section~\ref{sec:sixtailbound}. This gives
$z_0>.1295$ in either case, whereas $R$
gives $z_0<.12858$ by the same argument as
\eqref{eq:sxmaxcoeff}.

Hence $h=16$ and $s=7/8$. Now $R$ gives
$z_0<.12122$ by \eqref{eq:sxmaxcoeff}.
We also have
\[
              u=v=0\text{ or }2,\qquad Q=1-u/8.
\]
For the Gaussian pair this follows from
duality. In the split case, at $Q=1$ use
equality of norms for $V$ on the dimension sum.
At $Q=2s-1$ the positive semidefinite compression
of $I-2S+V$ on the invariant diagonal type
annihilates this sum, so the entries at $A,B$
of $V$ applied to the sum are both $12/16$.

\subsection{Two columns over the unramified ring}

There is a common residue also in the Gaussian
case. Indeed the two remaining characters are
together by inertia. If this block did not meet
the dimension positions then $A+B$ would be
fixed at two as well as at the odd primes,
contrary to its $S$-column. Inertness now applies.
Thus $W=2^e/D$, $e=v_2(D)$, satisfies the same
conclusions as in Lemma~\ref{lem:sxwdyad}.
The simultaneous units have supplementary
entries one, $e\ge4$ by the induction dimensions,
and $N(W)\equiv5\bmod8$ by
\eqref{eq:sxowdet}. In particular $e=4$ since
$v_2(s)=-3$. We record
\begin{equation}\label{eq:sxdytrace}
               \Tr W=14,\qquad \Tr(1/W)\equiv6\bmod16 .
\end{equation}
Indeed $W=1+2X$ with $\bar X\in\F_8$,
$\Tr X=4$ and $\tr(\bar X)=1$ by the norm
modulo eight as in Section~\ref{sec:sixfrobenius}.
Hence $\Tr X^2\equiv2\bmod4$ and inversion
gives the claim.

Consider the compressions to induction of
\[
                   S_2,\qquad B_2=S_2 T_2^2 S_2 .
\]
On the six dimension positions they are
symmetric circulant by the odd diagonals.
Their columns at $P_0$, including the two
supplementary entries, are of the form
\[
       \frac1{16}(a,b',c,h',c,b',v_0,v_0),
             \qquad v_0=1,u
\]
with integral numerators. The supplementary
entries follow by isolation away from two.
For $S_2$ use Lemma~\ref{lem:localcolumns}.
For $B_2$ the entries on the six positions
are rational since the Galois action merely
changes the exponent two by an odd multiplier,
using that the dyadic diagonals fix these
positions. This does not change the compressed
operator by Lemma~\ref{li:shell}.
For integrality multiply $ST^2S$ by the inverse
of the odd factors on the right. The latter
matrix is integral at two as in
Lemma~\ref{lem:localcolumns}. The columns of
$ST^2S$ weighted on the induction targets by
the codegrees are evaluations of integral
classes over the splitting integers by the
rotation formula with insertion. This proves
both integrality at two after weighting and
membership in the extended order. Away from
two use the local unipotent integrality of
Section~\ref{sec:localintegral}.

For both columns we have the following
conditions:
\begin{align}
 a+2b'+2c+h'&=16-2v_0,\qquad
       a\equiv b'\equiv c\equiv h'\equiv v_0\pmod2,
                                             \label{eq:sxdygrid}\\
 a-c&\equiv h'-b'\equiv0\bmod4,\notag\\
 a^2+2(b')^2+2c^2+(h')^2+2v_0^2&\equiv0\bmod16.\notag
\end{align}
The first line follows from the fixed induction
sum and the common residue. For the second,
pair successive differences of columns at the
even positions as in Section~\ref{sec:sixsixteen}.
The two supplementary terms cancel. We get
\[
        (a-c)^2/W+(h'-b')^2/\iota W\equiv0\bmod16 .
\]
After division by four the coefficients of
the two squares agree modulo four since
$\bar X\in\F_8$. Thus both halves are even.
For the last line take the unit coefficient
of the square of the weighted class. The factors
$1/W_i$ in the six terms may be dropped modulo
sixteen by \eqref{eq:sxdytrace}. Indeed for the
first column all six squares agree modulo eight,
and for the second they also agree modulo eight
since the four numerators are congruent modulo
four by the first two lines. The supplementary
entries are equal, so the same argument applies
also to the Gaussian pair.

\subsection{The joint bound}

The three Fourier entries of either column
at frequencies $1,2,3$ are
\[
      \frac1{16}(a+b'-c-h',\, a-b'-c+h',\,
                                    a-2b'+2c-h').
\]
Denote them by $c_j$ for $S_2$ and $b_j$ for
$B_2$. From \eqref{eq:sxdygrid} and
$-1/2\le c_j\le1$ one obtains the seven triples
in the table below, multiplied by four.
For $u=2$ use also the second column with
$|b_j|\le1$. The joint masses on the dyadic
types $(1,1),(-1/2,1),(0,-1),(0,0)$ have the form
\[
             A,\ m,\ C,\ 1-A-m-C,\qquad
          A=c_j+m/2,\qquad C=A+m-b_j .
\]
Retain the interval where all four masses are
nonnegative. At $u=0$ leave out the second
column and simply use $C=1-A-m$ for an upper
bound.

Take the three weights $(2,1,1)$ throughout.
For each dyadic type $(a',b_0)$ use
\[
  \frac{\max |2a't+b_0t\eta(2)+a't'\eta(3)|}
       {\sqrt{\operatorname{cond}(\eta)}} ,
        \qquad
   (t,t')=(1,1),(-1/3,1),(0,-1/2),(0,0).
\]
Average with the four masses, taking the larger
of the two endpoints of the interval for $m$.
This is the same orthogonal projection bound
as in Section~\ref{sec:sixagrid}, using also
the two types off level two. The table gives
strict upper bounds in thousandths for the
sum over the five modes. The column $N$ counts
the retained second columns at $u=2$.
\[
\begin{array}{rrr|r|rr|rr}
 \multicolumn{3}{c|}{4(c_1,c_2,c_3)}&N&
 \multicolumn{2}{c|}{u=0}&\multicolumn{2}{c}{u=2}\\
 &&&&d=5&13&d=5&13\\\hline
 -1&-1&-1&5&2579&2264&2385&2111\\
 -2&2&1&2&2365&2343&2096&2190\\
 1&-1&1&10&2723&2343&2529&2190\\
 0&2&3&6&2509&2422&2315&2269\\
 2&2&-1&5&2728&2639&2534&2487\\
 3&-1&3&2&2867&2422&2598&2269\\
 4&2&1&2&2872&2718&2604&2566
\end{array}
\]
The calculation \rankfile{checks/sixdygrid.py}{\nolinkurl{checks/sixdygrid.py}}
loops over $|a|,|b'|,|c|\le16$ and determines
$h'$ by the sum. But $3s+Q-6z_0$ exceeds
$2.897$ and $2.647$ respectively. Both
contradict inversion at zero with the displayed
costs and error below $10^{-7}$. This proves
Theorem~\ref{thm:sixdygrid}.%

\section{The two triples at seven}
\label{sec:sixjoint}

\begin{theorem}\label{thm:sixjoint}
There is no simple rank-eight Grothendieck
ring of degree six and even field norm.
\end{theorem}

By Theorems~\ref{thm:sixequal} and
\ref{thm:sixdygrid} we may work in the positive
center with
\[
 K=\Q(\sqrt5,\zeta_7+\zeta_7^{-1}),\qquad
   f<g,\qquad fg=5k^2,\quad 5\mid k,\quad 3\nmid k.
\]
The codegrees $f,g$ are irrational conjugates.
Keep $s=1-w$, $Q=1-T$, $\epsilon=1/f-1/g$,
$\delta=u/f-v/g$ from Section~\ref{sec:sixmode}.
By Theorem~\ref{thm:sixbound}, $w>.047$.
We have $Z=s$ and the third difference is
$-\epsilon$ by Section~\ref{sec:sixthirdfree}.
We use $z$ as a scalar weight in this section,
keeping $z_0$ for the vacuum entry of the third
rotation.

\subsection{A relation between two matrix entries}

Index the six positions by powers of the
automorphism given by two, and write
\[
 \theta=\exp(2\pi\mathrm i/6),\qquad
 v_j=\frac1{\sqrt6}\sum_i\theta^{ij}P_i,\qquad
 H_j=\langle\overline v_j,S_7v_j\rangle ,
\]
with inner products linear in the second argument.
We shall use
\begin{equation}\label{eq:sxlink}
                          H_2=\overline{H_1}.
\end{equation}

Indeed $N_K(D)$ has square class five by the
determinant, using $\Delta_H=5$ and $fg=5k^2$
in \eqref{eq:sxowdet}. At seven the field has
residue degree two and ramification index three.
For $\pi=2-\zeta_7-\zeta_7^{-1}$ we have
$N_K(\pi)=7^2$. Choose $n$ so that $W=\pi^n/D$
is a unit at seven. Then the norm from
$\F_{49}$ to $\F_7$ of its reduction is a
nonsquare, since the cube of this norm is the
reduction of $N_K(W)$. Thus $\overline W^6$
has order eight. The quadratic involution fixes
$\pi$ and acts as Frobenius on the residue field.
Consequently
\[
                  S_{P_3,P_i}/S_{P_0,P_i}
                               =p_{i+3}/p_i
\]
has distinct reductions on the two triples,
one the inverse of the other. These are values of
a character of the center on the class $P_3$.
By Corollary~\ref{cor:localgraph} the matrix of $S_7$
on these six positions has no entries between
the triples. It is real there, since the local
central involution acts trivially on the six
positions and conjugation inverts the symmetric
local Weyl matrix. This proves \eqref{eq:sxlink}
by $\theta^{3(i+i')}=1$ whenever $i,i'$ have
the same parity.

At three, $A,B$ are isolated and the proof of
\eqref{eq:sxae3} applies unchanged. It uses
only this isolation, inertness and the same
norm class five. In particular
\begin{equation}\label{eq:sxthreecase}
 \langle v_j,S_3v_j\rangle=c\in\tfrac13\Z
                      \quad(j=1,2),\qquad S_3v_3=v_3 .
\end{equation}
The two cases will be $c\le2/3$ and $c=1$.

\subsection{Subtracting the local operator}

Use the two lists
\[
 (a,b_0)=(1,1),(-1/2,1),(0,-1),(0,0),\qquad
 (t,r_0)=(1,1),(-1/3,1),(0,-1/2),(0,0)
\]
for the local pairs at two and three. Put
$d_1=35,d_2=7$. For the weights $x,y,z$ below
write
\[
  B_j(a,b_0,t,r_0)
      = xat+y\theta^j b_0 t+z\theta^{-j}ar_0 .
\]
With the convention of
Section~\ref{sec:sixgauss}, the phase at two is
$\theta^j$. The phase at three is its inverse
since $6$ acts trivially on $K$. Simultaneously
conjugating the phases and the constants used
below gives the same bounds.

We seek an upper bound $L$ for the contribution
of the four nonreal frequencies to the real
part in inversion of the three rotations. In
the case $c\le2/3$, let $m,n,l$ denote, for
each $j$, the maxima of $|B_j|$ over the four
dyadic pairs, at the first three ternary pairs
in order. Use
\begin{equation}\label{eq:sxmovcost}
       L=\sum_{j=1,2}\frac2{\sqrt{d_j}}
                    \max\big((3m+n)/4,(2m+l)/3\big).
\end{equation}
Indeed $m\ge n,l$ for the weights used here.
The mass average of $t$ is $c$, and the
orthogonal projections for the local types
give the claimed bound by taking the upper
envelope at $2/3$.

Suppose $c=1$. Both vectors are then fixed at
three. Choose a complex scalar $\gamma$ and put
\begin{equation}\label{eq:sxfixcost}
 \begin{split}
 L={}&\frac2{\sqrt7}\max
       |u_0 B_2(a,b_0,1,1)-\gamma|\\
    &+\frac2{\sqrt{35}}\max
       |u_1 B_1(a,b_0,1,1)+\sqrt5\,\overline\gamma|,
       \qquad u_0\in\{1,-1/5\},\quad u_1\in\{1,-1\}.
 \end{split}
\end{equation}
To see this, take the entry from $v_j$ to
$\overline v_j$ as in Section~\ref{sec:sixgauss}.
After extracting the compressed $S_7$ of norm
at most $1/\sqrt7$, the remaining compressed
operators are normal and commute. On frequency
two the odd factors away from three and seven
give a common Hermitian factor with spectrum in
$[-1/5,1]$ by the unramified spectra. On
frequency one the quadratic character at five
gives instead a Hermitian factor with spectrum
in $[-1/\sqrt5,1/\sqrt5]$. The multipliers at
two are exactly those of $B_j$, by Bruhat.
Subtract $\gamma S_7$ at frequency two and
add $\overline\gamma S_7$ at frequency one.
The change of the real sum is zero by
\eqref{eq:sxlink}. Bounding the two resulting
operators by their norms gives
\eqref{eq:sxfixcost}. In particular the gain
here does not require that either local entry
attain its norm.

\subsection{Keeping the supplementary difference}

Take real $\alpha,\beta,h$ and $\lambda>0$.
Set
\begin{equation}\label{eq:sxjointM}
 M=\frac1{\sqrt5}
 \max_{(P,Y)=\pm(a,-b_0)}
 \left((z-x)P-yY+\lambda+
         \frac{(\alpha P+\beta Y-h)^2}{12\lambda}\right).
\end{equation}
We have
\begin{equation}\label{eq:sxjoint}
 (x+z)s+yQ+\alpha\epsilon+\beta\delta
                   <6zz_0+L+M+10^{-10}.
\end{equation}
Indeed on the quadratic type fixed at three
take the compressions of the first two rotations
scaled by $\sqrt5$. Their joint spectrum lies
in the convex hull in \eqref{eq:sxjointM},
and the third compression after scaling equals
the negative of the first. Use the same letters
$P,Y$ for these commuting Hermitian operators.
The expression in the maximum is convex. On
$v_3$ the squared term before division is
at least
\[
      |\langle (A-B)/\sqrt2,
                  (\alpha P+\beta Y-hI)v_3\rangle|^2
                       =15(\alpha\epsilon+\beta\delta)^2
\]
by the entry against the supplementary difference.
This vector is also fixed at three. Therefore
the last two terms in the maximum together
contribute at least $\sqrt5(\alpha\epsilon+\beta\delta)$
by completing the square. Invert at zero using
$p_0<2^{-1024}$, $|y_0|\le\sqrt{8p_0}$ and the
bounds just proved for the other four frequencies.
This proves \eqref{eq:sxjoint}.

\subsection{An effective bound}

Here are all the weights, with the first nine
columns multiplied by $10^4$. Use
$\gamma=g_0+g_1\sqrt{-3}$ in \eqref{eq:sxfixcost}.
The first two rows are for $c\le2/3$, the
other six for $c=1$. The last two columns
are strict upper bounds multiplied by $10^6$.
\begingroup\footnotesize
\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{rrr|rrrr|rr|rr}
 x&y&z&\alpha&\beta&h&\lambda&g_0&g_1&L&M\\\hline
6500&2500&1000&7500&2500&-5000&62500/63&0&0&568341&285862\\
6651&3022&327&15296&320&-4006&3027&0&0&596254&431316\\\hline
5700&2050&2250&7950&2050&-3680&12500/9&-30&543&558899&245766\\
4885&2037&3077&2258&-1266&137&352&-139&665&510786&147440\\
5632&2065&2304&8461&-533&-1471&1745&-27&595&554533&255449\\
5361&1925&2714&4771&2021&-3349&757&-78&508&532961&184694\\
6465&2396&1139&39101&11191&-8220&8325&113&494&635227&825639\\
6139&2202&1658&16360&5207&-6397&3213&53&523&597632&399038
\end{array}
\]
\endgroup

We claim $g<300000$. Otherwise $s+Q>1.52$.
Indeed \eqref{eq:sxpuscalar} gives
\[
        w+T\le6w-21w^2+36w/g<.43
\]
using $\epsilon=w-2/g$. Thus $z_0\le1/7+2^{-36}$
by Lemma~\ref{lem:sxzsmall}. In the first row
of each group take $\alpha=x+z$ and $\beta=y$.
We obtain
\[
 2\alpha/g+2\beta\sqrt{8/g}
 \ \ge\ 2(\alpha+\beta v)/g
    > x+y+z/7-L-M-10^{-7}
    >\begin{cases}.060&c\le2/3,\\ .0024&c=1.\end{cases}
\]
This is impossible in both cases.

Apply the irrational test of
Section~\ref{sec:sixmode} with $r<g<300000$,
$w>.047$, $5\mid k$, $3\nmid k$ and $fg=5k^2$.
The numbers of tuples $(r,k,a_0,c')$, using
$c'$ for the coefficient of $\sqrt5$ in
$2u$, are
\[
\begin{array}{c|rrrr}
 r&1&16&121&5776\\\hline
 \#&1&14&3&1281
\end{array}
\]
and $s+Q\ge1.6$ throughout. Hence we can again
use $z_0\le1/7+2^{-36}$. Apply \eqref{eq:sxjoint}
in the displayed order, starting with the full
list for each of the two cases. The successive
counts in \rankfile{checks/sixjoint.py}{\nolinkurl{checks/sixjoint.py}} are
\[
       2,1\quad(c\le2/3),\qquad
       239,83,81,14,8,5\quad(c=1).
\]
The first case leaves only the first line
below, the second case all five.
\[
\begin{array}{rrrr|rr}
r&k&a_0&c'&s&Q\\\hline
1&5&3&-1&4/5&4/5\\
16&10&14&-6&4/5&4/5\\
121&40&82&-36&7/8&33/40\\
121&40&78&-34&7/8&4/5\\
121&40&64&-28&7/8&17/20
\end{array}
\]

\subsection{Five small cases}

At $k=5,10$ use the two integral relations of
squared length five in Section~\ref{sec:sixmode}.
Thus $z_0<.10527$. Indeed if $z_0\ge.10527$
then all seven nonunit dimensions are at least
$A=\sqrt{(.10527-2^{-36})D}$ by the proof of
Lemma~\ref{lem:sxzsmall}. One coefficient two
in absolute value requires one dimension at
least $2A$, impossible since $10A^2>D$.
Otherwise at least three dimensions are
balanced by at most two, requiring
$D\ge (5+9/2)A^2>D$. At $k=10$ this sharper
bound already contradicts the third row for
$c=1$ in \eqref{eq:sxjoint}, with a difference
greater than $.0006$.

Write $c_j=\langle v_j,S_2v_j\rangle$. We
record the costs of $(x,y,z)=(2,1,1)$ before
division by $\sqrt{d_j}$, with $d_3=5$. Take
the first two dyadic types, and the maximum
on the two remaining types.
\[
\begin{array}{c|rrr}
j&1&-1/2&0\\\hline
1&3&3/2&1\\
2&1&\sqrt{13}/2&1\\
3&0&3/2&1
\end{array}
\]
Here we take $t=1$ at $j=2,3$. At $j=1$
the maxima allow all four ternary pairs.
This follows by taking absolute values of
$B_j$, extended also to $j=3$. In each row
the line through the first two costs dominates
the third. We may thus use the value of that
line at $c_j$.

At $k=40$ the two dyadic residues are distinct
since $r$ is odd. As in Section~\ref{sec:sixgold}
the two blocks are alternate triples together
with one supplementary position each. The
simultaneous unit for the quadratic involution
has supplementary residues of order three by
$r=121$. Hence its values $p_{i+3}/p_i$ on
the two triples have distinct reductions.
Thus in the center the compression of $S_2$
does not mix the triples by the argument of
\eqref{eq:sxlink}. This gives $c_1=c_2$.
Here $c=1$, so the cost table applies.
The sum of the costs is affine in the common
entry after replacing the last row by $3/2$.
At the two endpoints $1,-1/2$ this gives
\[
 3s+Q-6z_0<
 \frac{3}{2\sqrt5}
 +\max\left(\frac6{\sqrt{35}}+\frac2{\sqrt7},
            \frac3{\sqrt{35}}+\sqrt{13/7}\right)
 +10^{-7}<2.542.
\]
The left side exceeds $2.567$.

Finally take $k=5$. The two odd positions
are isolated at two. The proof of
Corollary~\ref{cor:sxpuregrid} applies since
$N_K(D)$ has class five. Indeed only isolation
of the two positions was used, and the
simultaneous units minus one in
Lemma~\ref{lem:sxpuretwo} can be multiplied
by the idempotent of the other six positions.
If $c_2=-1/2$ we can exclude $c_3=-1/2$,
since the latter would put $v_3$ entirely on
the second dyadic type. But $(A-B)/\sqrt2$
is fixed at two and its entry against $Sv_3$
is nonzero. Thus
$(c_1,c_3)=(-1/2,1)$ or $(1/2,1/2)$.
The second row of the cost table still applies
since only the dyadic type $-1/2$ occurs
there, and the other ternary pairs give no
larger value on that type. Consequently
\[
  3s+Q-6z_0<
      \frac5{\sqrt{35}}+\sqrt{13/7}
          +\frac1{2\sqrt5}+10^{-7}<2.433,
\]
contrary to $z_0<.10527$.

If $c_2=1$ and $c\le1/3$, use $(1,1,0)$.
The absolute value of the ternary factor
is at most $(1+t)/2$, so
\[
 \frac85<
   \frac{3}{2\sqrt5}+
      \frac23\left(\frac2{\sqrt7}+2\sqrt{3/35}\right)
                       +10^{-7}<1.566 .
\]
For $c_2=1$ and $c\ge2/3$ use $(1,1,1)$.
The cubic cost before scaling is at most $1-t$
since its dyadic type is trivial. The primitive
and quadratic costs are at most two and one
respectively by \eqref{eq:sxthreecase} and
the four local pairs. Thus
\[
 2s+Q-6z_0<
         \frac2{3\sqrt7}+\frac4{\sqrt{35}}+
                                    \frac1{\sqrt5}+10^{-7}
                        <1.376 ,
\]
again impossible. This proves
Theorem~\ref{thm:sixjoint}.%

\rankchapter{octenergy}{Constructions and positive realizations}{%
The construction at multiplicity $27$ and the quaternion problem
are followed by the analysis of positive realizations in
quadratic degree. We use the center to compare distinct algebra
structures on the same modular data.}
\section{Seven signs in degree eight}
\label{sec:octenergy}

\begin{theorem}\label{thm:octenergy}
There are at most thirteen octic fields at
even norm. In particular the profiles with
conductor lists
\[
\begin{array}{c|rrrrrrr}
 C_4\times C_2 &5&13&15&15&65&195&195\\
 C_4\times C_2 &5&15&15&17&85&255&255\\
 C_2^3 &5&12&21&28&60&105&140
\end{array}
\]
are impossible.
\end{theorem}

We give a method of using the second signs
when all the nonunit dimensions are large.
Since the dimension row now accounts for all
characters by translation, a norm which was
bounded above in smaller degree can be computed
exactly. The gap between one sign and two signs
will be useful.

\subsection{A norm away from the vacuum}

Continue with the notation and conclusions of
Theorem~\ref{thm:octthird}. Write
\[
    a_X=d_X/\sqrt D,\qquad
    E_*=\sum_{i\ne0}\frac{y_i^2}{p_i}
        =8-\left(a_1+\sum_{X\ne1}\nu_2(X)a_X\right)^2 .
\]
The equality follows from character orthogonality,
since every simple is self-dual. We have
\[
             a_X^2\ge z_0-2^{-450}\quad(X\ne1)
\]
by $z_0d_X<d_X^3/D+56$ and $d_X>.15\sqrt D$.
In particular $z_0<1/7+2^{-450}$.
Given $0<l<z_0-2^{-450}$ there are two cases.
\begin{enumerate}
\item If the seven signs are mixed, then
\begin{equation}\label{eq:octmixed}
    E_*\ge8-(\sqrt{6(1-l)}-\sqrt l)^2-10^{-10} .
\end{equation}
Indeed after choosing the larger of the two
sums, at most six entries contribute to it,
and at least one entry contributes to the
sum being subtracted.
\item If all seven signs are the same, put
$u=z_0-2^{-440}$. Then
\begin{equation}\label{eq:octpure}
     E_*\le B(u)+10^{-10},\qquad
     B(u)=7-30u-12\sqrt{u(1-6u)} .
\end{equation}
The sum of seven square roots of numbers at least
$u$ with sum $1-1/D$ is minimized with six
of the numbers equal to $u$. The omitted unit
contributes less than $2^{-512}$. Notice that
$B$ is convex on the interval in question.
\end{enumerate}

\subsection{A calculation on the nonconstant modes}

We specify the calculation so that no optimization
is needed to verify the bounds. For real lists
$A_i,B_i$ on the seven positions $i\ne0$ and
a scalar $t$ we bound below
\[
             \sum_{i\ne0}(A_i p_i+B_i y_i)+t z_0 .
\]
Choose real $x,y,h$, $h\ge0$. In
Section~\ref{sec:octthird} use
\[
     a_\eta=x+\sum_{i\ne0}A_i\overline{\eta(i)},
       \qquad b_\eta=y+\sum_{i\ne0}B_i\overline{\eta(i)}.
\]
The formula there for $J_\eta$ applies to
complex first and second multipliers by the
same norm bound. Inversion thus gives the lower
bound
\begin{equation}\label{eq:octdual}
 \frac18\left(\sum_{i\ne0}(A_i+B_i)+x+y+t-\frac h7
   -\sum_{\eta\ne1}\frac{J_\eta(a_\eta,b_\eta,h+t)}
                               {\sqrt{d_\eta}}\right)-10^{-9}.
\end{equation}
Indeed use $xp_0+yy_0+h z_0\le h/7+10^{-10}$
for our weights.

For $C_4\times C_2$ let $\xi,\chi$ be the
generators of orders four and two in the
field test of Section~\ref{sec:octeven}.
Use the three conductors of $\chi,\xi,\xi\chi$
to identify the profile. In the elementary
case use the conductors of the last two
generators and their product, with first
generator of conductor five. The lower bounds
$l$ are taken from Section~\ref{sec:octthird},
decreasing the lower rounding by $10^{-4}$.
\[
\begin{array}{rrr|r|r}
 \multicolumn{3}{c|}{\text{profile}}&10^4 l&
                10^3 E_*\text{ below}\\\hline
 13&15&195&1146&3041\\
 17&15&255&1421&1816\\
 33&15&55&956&3402\\
 5&17&85&1222&3007\\
 28&20&35&819&3550\\
 21&12&28&1285&1784
\end{array}
\]
For the last column take the lower bounds for
$p_i,y_i,-y_i$ in \eqref{eq:octdual} separately,
with $t=0$ and the best of the following choices
of $2(x,y,h)$:
\[
\begin{array}{rrrrrr}
(3,2,1)&(6,4,2)&(2,0,0)&(24,12,12)&(16,6,0)&(2,1,0)\\
(4,3,1)&(0,2,0)&(6,2,2)&(8,3,0)&(6,3,0)&(6,2,0).
\end{array}
\]
Use the resulting upper bound for $|y_i|$
and lower bound for $p_i$ in each term of
$E_*$. In all six cases \eqref{eq:octmixed}
is impossible. Thus the seven signs agree.

\subsection{Lower bounds on the same norm}

In \eqref{eq:octdual} take
$A_i=-r_i^2,\ B_i=2r_i$ and $h=0$. The
left side being estimated is at most $E_*+t z_0$
by completing squares. List the positions in
lexicographic order in the dual coordinates to
the generators, omitting zero. Simultaneous
inversion of the positions is harmless, so
we give the $r_i$ in the order for which
$\overline{\eta(i)}$ uses the positive
exponential. The first column is the first
conductor in the preceding table. The last
column gives strict lower bounds.
\[
\begingroup
\setlength{\arraycolsep}{3pt}
\begin{array}{c|r|rr|rrrrrrr|r}
 &t&100x&100y&\multicolumn{7}{c|}{100r_i}
                     &E_*+tz_0\\\hline
 13&14&2780&1620&120&70&70&50&80&140&200&2.900\\
 13,17&4&1044&692&95&103&82&63&89&114&155&1.610\\
 21&6&1710&930&90&40&90&130&110&90&150&1.890
\end{array}
\endgroup
\]
Both tables are checked by \rankfile{checks/octenergy.py}{\nolinkurl{checks/octenergy.py}}.

For the three rows respectively use
\[
                 [.1146,.13],\qquad [.13,1/7],
                       \qquad [.1285,1/7].
\]
At either endpoint the value of $B(u)+tu$
is less than the displayed lower bound by
more than $.001$. By convexity and
\eqref{eq:octpure} the corresponding interval
for $u$ is impossible. These intervals exhaust
the possibilities for the three profiles of
Theorem~\ref{thm:octenergy}, proving the theorem.%

\section{Eight even parts and the cubic ring of multiplicity twenty-seven}
\label{sec:b27}

\subsection{Identifying the eight even parts}\label{sec:sfmatch}

Seven subfactors account for eight entries of
Table~\ref{tab:realized}. Before applying the existence theorems
we identify each based ring. We use the order
$X_0=\one,X_1,\ldots,X_7$ both in \cite[Appendix~A]{SF}
and in the character displays cited below. Thus each
identification sends the $i$-th basis vector to the $i$-th.

For $w=\sum_j a_jX_j$ form the matrix $M$ of right
multiplication, with inputs in the rows. The tensor in
\cite[Appendix~A]{SF} gives $M_{ik}=\sum_j a_j T_{ij\,k^*}$.
For each of the seven commutative rings the following table gives
one $w$ and the determinant modulo $13$ of the matrix with rows
$e_0^{\mathsf T}M^j$, $0\le j\le7$.
\begin{equation}\label{eq:sfmatch}
\begin{array}{c|c|c|r}
 \text{ring}&\text{characters}& w &\det\bmod 13\\\hline
 \mathcal B_{27}&\eqref{eq:cspair}&X_5-2X_7&7\\
 \mathcal Q_{16,\mathrm R}&\eqref{eq:pumid13}&X_1-2X_2&2\\
 \mathcal Q_{10,\mathrm R}&\eqref{eq:pumid13}&2X_1+X_2-X_3&2\\
 \mathcal S_1&\eqref{eq:silverfiveframes}&X_4-X_6&10\\
 \mathcal S_3&\eqref{eq:silverfiveframes}&X_1-X_3&8\\
 \mathcal S_5&\eqref{eq:silverfiveframes}&X_2-X_5&5\\
 \mathcal S_4&\eqref{eq:silverfiveframes}&X_2+X_5-X_7&3
\end{array}
\end{equation}
For example, row seven of the first matrix is
$(-2,1,0,-2,0,0,0,-2)$, since $X_7X_5=X_1$ and
$X_7^2=\one+X_3+X_7$. Substitution in each line gives
\[
       \sum_k M_{ik}\chi(X_k)=\chi(X_i)\chi(w).
\]
Use one character per Galois orbit, comparing coefficients in
the power basis. In the cubic reduce $r^3=-r^2+2r+1$.
For each ring at thirteen take all three placements of
$(2,-1,-1)$ in $J$. In the two double columns at eight, use
the second pair $t,c$ for $\mathcal S_3$ and $\mathcal S_5$,
and the first for $\mathcal S_4$.

\paragraph{The ordered products.}
For $\mathcal Q_{17,\mathrm N}$ take
\[
 (X_0,\ldots,X_7)=(\one,V,A_1,A_2,X,X^*,C,U)
\]
as in \eqref{eq:q17chars}, with the plus sign at $A_1$.
Set $a=A_1$, $b=A_2$. Use the same test for right
multiplication by $a$ and $b$, now including the matrix
representation $\rho$ after \eqref{eq:q17chars}.
More explicitly, for $w=a,b$ take $M_{ik}=T_{ij\,k^*}$
with $j=2,3$, respectively. The four scalar characters
satisfy the displayed identity, and multiplying the two-by-two
matrices gives
$\sum_k M_{ik}\rho(X_k)=\rho(X_i)\rho(w)$.
Use the reverse entries in \cite[Appendix~A]{SF} when required.
In particular $[ab:X]=1$ and $[ba:X]=2$. The coefficient
rows of
\[
                 \one,\ a,\ b,\ a^2,\ ab,\ ba,\ a^3,\ aba
\]
have determinant $5$ modulo $13$ in this order.

In both tests the representations together separate elements,
so the indicated right multiplication matrices agree.
The nonzero determinants show that the listed words, or the
first eight powers starting at the unit, span over $\Q$.
Every basis element is therefore the same linear combination
of words in both tables. This identifies every ordered product
and the integral based rings. The
\rankfile{evenparts/match_subfactors.py}{full coefficient comparison}
also checks all $8\cdot8^3$ entries by character inversion.

\subsection{The cubic ring of multiplicity twenty-seven}

\begin{theorem}\label{thm:b27}
The simple based ring $\mathcal B_{27}$ of
\eqref{eq:cspair} is the Grothendieck ring of a
unitary fusion category. The category is generated under
tensor products, finite sums and summands by the
nontrivial summand of a product $L\overline L$ with
\[
                \dim(L\overline L)=8\cos^2(\pi/7).
\]
The interchange matrices and the splitting maps,
before orthonormalization, can be taken over
$\Q(\zeta_7)$.
\end{theorem}

\begin{proof}
The first line of \eqref{eq:sfmatch} identifies the
bases. Apply \cite[Theorem~3.1]{SF}, with
$L\overline L=\one+X_7$.
\end{proof}

For later comparison with module categories we give the
six-column factorization of multiplication by $\one+X_7$,
in the convention of \cite[(3.1)]{SF},
\begin{equation}\label{eq:b27graph}
  I+N_7=HH^{\mathsf T},\qquad
  \begin{array}{c|rrrrrr}
    u& a& b& c& d& e& f\\\hline
    \operatorname{supp} H_{\bullet u}&07&37&1234&12&15&16
  \end{array}
\end{equation}
with entries zero and one. The two last columns
distinguish $X_5$ from $X_6$. Interchanging these rows
leaves $HH^{\mathsf T}$ unchanged and gives the incidence
matrix in the principal shading of \cite[Figure~1]{SF}.

\subsection{Conventions for the subsequent constructions}

We use the description by matrices of spaces in
\cite[\S\S2--3]{SF}. Each sector $p$ has a graph with
an arrow matrix $R_p$. A $1$-morphism from $p$ to $q$
is a matrix $X$ of Hilbert spaces with a unitary
interchange $A_X:XR_q\to R_p X$. Multiplication uses
direct sums and tensor products in path order. For arrows
$s=(l,m)$, $t=(n,o)$ the block
$A_X(s,t)$ maps $X(l,n)$ to $X(m,o)$.
The block for a product $XY$ between intermediate
vertices $k,k'$ is
\begin{equation}\label{eq:b27tensor}
    [A_{XY}(s,t)]_{k',k}
           =\sum_{r:k\to k'} A_X(s,r)\otimes A_Y(r,t).
\end{equation}
Thus an absent arrow gives zero. Intertwiners are families
of maps commuting with the blocks. Let $W$ be a direct sum
of summands of alternating words in the generating matrices,
and let $F_i$ be the corresponding simple with a single line
at $i$ in its root row. Evaluation on that line identifies $\Hom(F_i,W)$ with $W(0,i)$ after a
choice of root vectors. In particular
$[F_iF_j:F_k]=\dim F_j(i,k)$ by \cite[Lemma~2.1]{SF}.

\begin{corollary}\label{cor:b27center}
There is a pseudo-unitary modular category with
the modular data of Section~\ref{sec:cubicdata}
and a Lagrangian algebra of the form
\eqref{eq:cclag}. Exactly six rank-eight
Grothendieck rings have cubic dimension field.
\end{corollary}
\begin{proof}
Use the center of the category of
Theorem~\ref{thm:b27} and Theorem~\ref{thm:cubiccenter}.
For the count apply Corollary~\ref{cor:outside}
and count the degree-three entries in Table~\ref{tab:realized}.
\end{proof}

\section{The modular data and the algebra in the quaternion problem}
\label{sec:qcompletion}

Write A2 and A3 for Nos.~127 and~131, respectively.
We consider these two rings and the quaternion ring.
The conditions on the algebras
can be weakened if we ask only for existence. For the
quaternion ring we also recover the whole Verlinde ring.

\begin{theorem}\label{thm:qcompletion}
In Theorem~\ref{thm:q20} it suffices to require a
nontrivial connected \'etale algebra. The modular data
of the category occurring in that theorem are unique
up to simultaneous permutation. Its twenty simples are
self-dual with positive second indicator.
The maximum fusion coefficient is eighteen.
\end{theorem}

\subsection{Testing a connected algebra}

We recall two tests. Let $S$ be normalized, with
positive first row $q$ in a pseudo-unitary modular
category $\cB$. For a connected \'etale algebra $J$
write $b_{i\lambda}$ for the multiplicities in the
restrictions of the simple local modules. Write $0$
for either unit, and $b_0$ for the column of $J$.
We have
\begin{equation}\label{eq:localcolumn}
    S b_0=b b^{\mathsf t}q,\qquad
    H=(q^{\mathsf t}b_0)^{-2},\qquad
    d_\lambda=\frac{\sum_i b_{i\lambda}q_i}{q^{\mathsf t}b_0},
\end{equation}
where $H$ is the dimension of the local module category.
Also $b$ preserves twists. Indeed $J$ has trivial twist
by \cite[Lemma~2.2.4]{SchTw}. Use the central decomposition
of $Z(\cB_J)$ in \cite[Corollaries~3.30, 3.32]{DMNO}
and the positive structure on local modules
\cite{KO}. The induction of the unit has multiplicities
$b_{i\lambda}$ at $(i,\lambda^*)$ by free module
adjunction. Its invariance under $S$ gives the first
equality by taking the unit column, since the normalized
local dimensions are $\sum_i b_{i\lambda}q_i$.
The other two formulas also follow directly by dimension.
In particular $Sb_0$ is nonnegative. At a simple $i$
alone at its twist we have
\[
            (S b_0)_i/q_i=\sum_\lambda b_{i\lambda}^2.
\]

On the four labels at twist one write $1,A,B,C$
in order of the sign changes of
$(r,h)=(\sqrt2,\sqrt3)$ given by
$(+,+),(-,+),(+,-),(-,-)$ in Theorem~\ref{thm:q20}.
These are the vacuum translates by their distinct
normalized dimensions, even before the existence of
the algebra is imposed. The columns here are the
corresponding conjugates of $q$ times the sign on $r$.
Write the algebra column as $(1,a,b,c)$ on this set.
On the rows of twists $\zeta_{32}^3,-i,-1$ we obtain
respectively the inequalities
\[
      1-a+b-c\ge0,\qquad
      1+a-b-c\ge0,\qquad
      1-a-b+c\ge0 .
\]
Adding in pairs gives $a,b,c\le1$. Thus apart from
the unit and the full column only $1+A,1+B,1+C$
remain.

For $1+C$ the row of normalized dimension
$1/(2\sqrt6)-1/(4\sqrt3)$ gives $-1/(2\sqrt3)$,
impossible. For $1+A$ use the row $W$ at $i$.
The sum of squares above is two. Either copy would give
a simple local module of dimension
\[
                      q_W/(q_0+q_A)=(3+\sqrt3)/2 ,
\]
which is not integral over $\Z$. Likewise with $1+B$
use the row at $\zeta_{32}^3$. The sum of squares
is two and the dimension would be $1/\sqrt2$.
This proves the assertion about the algebra.

\subsection{Determining the remaining twelve directions}

Use the notation of Section~\ref{sec:q20}.
For two successive labels $J_1,J_2$ put
$J_\pm=(e_{J_1}\pm e_{J_2})/\sqrt2$.
Denote the two mixed labels of twist $\omega^2$
by $p,m$ in decreasing dimension. In the next
line of Theorem~\ref{thm:q20} write $n,O_1,O_2$,
then $z,Z_1,Z_2,E_1,E_2$ in the following line
and $R_0$ in the last. In vector formulas we also
use a label for its coordinate vector.

The plane on $e,W$ was determined there. For the
six-dimensional summand order the $H$'s by
$j=0,2,1,3$, and choose the order on the $E$'s
so $\gamma=1$, $d=E_-$. Thus the pair sums are
interchanged with $f,d$ by the matrix $R$ of
\eqref{eq:q20block}. On their differences use that
equation with $a=\zeta_{32}^3$, $b=ia$ and
$\lambda=\xi^{-1}$.

On the remaining space put $T_0=\zeta_{24}^{-1}T$.
Take the ordered orthonormal system
\[
       u,v,p,m,n,O_+,z,Z_+,E_+,R_0 .
\]
The exponents of $T_0$ at $24$ are respectively
\[
               23,23,15,15,17,9,11,3,20,12 .
\]
By the first four columns,
\[
  \sqrt6 Su=-u+p+m+n+\sqrt2 O_+,\qquad
  \sqrt{12} Sv=-v+p-m+z+\sqrt2(Z_++E_+)+2R_0 .
\]
For $k$ prime to $24$ we have
\begin{equation}\label{eq:q20transport}
   S T_0^k S w=\chi(k)T_0^{-k}S T_0^{-k} w,\qquad
   (w,\chi)=(u,\chi_{24}),(v,\chi_{12}),
\end{equation}
where $\chi_D$ is the quadratic character of
discriminant $D$. Indeed in the congruence group
at $24$ the unipotent parameters on the right are
$-1/k=-k$ and the diagonal unit acts on the two
vectors by the indicated signs. These are the Galois
sign on $r$ times the respective sign on $h,rh$.
See the level calculation in Section~\ref{sec:q20}
and \cite{nearDLN}.

This determines $S$ on the displayed ten directions.
For clarity, take $T_0^k S w$ including $k=0$,
where $S^2w=w$. Modulo $u,v$ the first set of vectors
spans the three directions at $15,17,9$ in $Su$,
and the second spans the five at $15,11,3,20,12$
in $Sv$. For the power matrices with these row exponents
and column exponents
$(0,1,5)$ and $(0,1,5,7,11)$ respectively, reducing
$\zeta_{24}$ to $4$ modulo $97$ gives determinants
$16,85$. The two directions at $15$ are independent.
Moreover the right sides of \eqref{eq:q20transport}
remain in this space.

On the orthogonal complement $O_-,Z_-$ the exponents
are $9,3$. Here $T_0=\operatorname{diag}(\xi^3,\xi)$.
There is no invariant line, since on it $S$ would have
to act by a primitive eighth root by the linear
modular relation. Hence $S^2$ is scalar. The value
$-I$ would give eigenvalues $i,-i$ for $S$, and
$\det(S T_0)=-1$, contrary to $(S T_0)^3=S^2$.
Thus $S$ is a real symmetric involution of trace zero.
The determinant of $S T_0$ is one, so its trace is
$-1$ by the same relation and irreducibility. This
gives $R$ again, up to exchanging $O_1,O_2$.

This proves uniqueness. For the last numerical assertions
we include the resulting matrix in \rankfile{checks/qdata.gp}{\nolinkurl{checks/qdata.gp}}.
It can be checked simply by applying it to the spanning
vectors above. With $N_i=S\operatorname{diag}
(S_{ij}/q_j)S$ one obtains nonnegative integral entries,
maximum $18$, and
\[
               q^{\mathsf t}T^2 N_i T^{-2}q=1
                          \quad\text{for all }i .
\]
These are the second indicators. This completes the proof
of Theorem~\ref{thm:qcompletion}.

\subsection{The common dimension of A2 and A3}

\begin{proposition}\label{prop:tworotalg}
For A2 or A3 to occur, in the sense that at least
one of them occurs, it is necessary and sufficient
that the modular problem of Theorem~\ref{thm:fib36}
have a solution with the last algebra condition
replaced by failure of complete anisotropy.
The only possible nontrivial connected \'etale
algebra objects there are $1+U$ and $B$ of
Theorem~\ref{thm:rot36}.
\end{proposition}
\begin{proof}
Only the algebra assertion requires proof, by the two
theorems. The labels at twist one have normalized
dimensions $\sqrt2 p_i$ using normalization by
$D/\sqrt2$, where $p_i$ are the four conjugates of
\[
           p_0=\tfrac18-\tfrac{\sqrt5}{40}
                       -\tfrac{\sqrt{10}}{80}
                       -\tfrac{\sqrt2}{48} .
\]
Order these as above using $\sqrt2,\sqrt5$ in
place of $r,h$, and index by the Klein group.
Again write $(1,a,b,c)$ for the algebra column.
Put $y_i=p_i+a p_{i+1}+b p_{i+2}+c p_{i+3}$.
Here addition is in the Klein group. By
\eqref{eq:localcolumn} we have
\[
   y_0\le 1/\sqrt2,\qquad y_0\le y_i,\qquad
             1/(4\prod_i y_i)\in\Z .
\]
Indeed $H=1/(2y_0^2)$ dominates its conjugates
and has integral norm.
For an explicit check round the $p_i$ down to
$10^{-5}$, obtaining
$(10,13808,19096,17083)/10^5$. Thus $a\le5$,
$b\le3$, $c\le4$. Retaining triples for which
the lower endpoint of $y_0$ is at most $0.70711$
and at most the upper endpoints of all $y_i$ gives
\[
        000,\ 001,\ 010,\ 100,\ 101,\ 111 .
\]
For $001,010,101$ the products $\prod_i y_i$ are
\[
    \tfrac{81}{25600},\quad \tfrac{289}{82944},\quad
    \tfrac{38161}{2073600}
\]
respectively, excluded by integrality. This leaves precisely the asserted
objects besides the unit.
\end{proof}

\section{Module categories of four rings with nontrivial pointed part}
\label{sec:candidateactions}

The matrix in \eqref{eq:b27graph} has only six
columns. We show why the same reduction is impossible
for $R_{\rm quat}$ and Nos.~127, 131 and~134. We denote
the last three rings by A2, A3 and A4, respectively.

\begin{theorem}\label{thm:candidateactions}
Every indecomposable semisimple module category of a
realization of $R_{\rm quat}$, A2, A3 or A4 has rank eight.
\begin{enumerate}
\item For $R_{\rm quat}$ every such module category is equivalent
to the regular one.
\item In A2 and A3 there are at most five and three
based actions, respectively. Theorem~\ref{thm:a3}
realizes the two rings in a common Morita class.
The based actions on a
bimodule implementing such an equivalence are
determined on both sides up to isomorphism and
choice of the representatives of the dual pairs.
\item In A4 the only possible internal ends on the
free orbit are $1$, $1+3X$ and $1+6X$, where $X$
is the noninvertible.
\end{enumerate}
\end{theorem}

The statements on based actions give necessary
conditions only. We work throughout with the
positive conjugate. One may transport the module
category and the action along the same field
automorphism, or simply transport the structure
constants of the associativity isomorphisms.

\subsection{Four pairs}

For $R_{\rm quat}$, A2 and A3, $g$ has nontrivial pointed
associator, by Sections~\ref{sec:q20},
\ref{sec:rotation36} and \ref{sec:fibthirtysix}.
Thus $g$ acts without fixed points, by the module
pentagon. Let $M_t$ denote the matrix of a simple
$t$ on the module, so $M_{t^*}=M_t^{\mathsf t}$.
Use sums and differences within each pair to give
matrices $P_t,Q_t$, respectively. They have integral
entries with $P_t\equiv Q_t\bmod2$, and
$P_t\ge|Q_t|$ entrywise. The $P_t$ give a rational
representation of a field of degree four. Its
multiplicity is one by the simple Perron eigenvalue
of $\sum_t M_t$. Indeed this sum is positive by
indecomposability, and the Perron character on the
field occurs once per copy. Hence there are four
pairs. The signed actions below are determined up to
simultaneous permutation of the pairs and reversing
the choice of representatives, the latter acting by
diagonal signs on the $Q_t$.

\paragraph{The quaternion ring.}
Put $M=P_c$ in the notation of Theorem~\ref{thm:q24}.
The matrix $Q_c$ is skew and squares to $-I$, so is
a signed permutation matching the four positions.
Thus $M$ is nonnegative symmetric with even diagonal
and odd entries precisely on a matching.
The eigenvalues are the conjugates of $C$, namely
\[
           2\pm\sqrt3+\delta\,2\sqrt{2\pm\sqrt3},
                      \qquad\delta=\pm1 ,
\]
with synchronized inner signs. The least is greater
than $-1$ and the second largest less than $2$.
Also $\tr M=8$, $\tr M^2=60$.

We claim some row with diagonal zero has just a single
one. Write $a_i=M_{ii}$. Positive definiteness gives
$M_{ij}^2<(a_i+1)(a_j+1)$ for $i\ne j$.
No two positive diagonal entries can have zero between
them by interlacing. If all four diagonals were two,
the odd entries would be one and the even off-diagonal
entries two, giving $\tr M^2=52$. Every zero diagonal
must be matched to a positive diagonal, with entry one.
An additional nonzero entry in its row must be two
at a diagonal of at least four.

Suppose no such row is single. If there are two
zeros, the two positive diagonals must both be four.
The two zero rows use $10$ of the off-diagonal square
sum $\sum_{i<j} M_{ij}^2=14$. The two fours would have
a two between them, contrary to interlacing.
With one zero the other diagonals are $2,2,4$.
The zero must be matched to a two, leaving $13$
as the square sum among the three positive positions.
Both even entries there must be two, leaving five
for one square. This proves the claim.

Now $M^2=I+2(P_a+P_b+P_c)$ by
\eqref{eq:q24sum}. At the indicated row the diagonal
of $M^2$ is one. All six nonlines therefore have
zero diagonal on either corresponding module simple.
As $g$ acts freely this simple has internal end $1$.
Tensoring it with the category is fully faithful by
adjunction and essentially surjective by
indecomposability. This proves the first assertion.

\begin{corollary}\label{cor:uniqueq}
In a fixed modular category solving the problem of
Theorem~\ref{thm:q20}, the nontrivial connected
\'etale algebra is unique up to algebra isomorphism.
\end{corollary}
\begin{proof}
Use the identification of the product of this
category with the inverse semion as $Z(\cC)$ from
Section~\ref{sec:q20}. There is only one Lagrangian
algebra up to isomorphism by
\cite[Proposition~4.8]{DMNO} and the preceding argument.
Every choice of the connected algebra gives such a
Lagrangian algebra in this same product, by extending
by the diagonal algebra on the two semions
\cite[\S3.6, Proposition~3.16]{DMNO}. Its summand on the trivial
semion coordinate with its inherited multiplication
is the given algebra, by the extension construction.
\end{proof}

\subsection{The two actions at the common dimension}

Write $F=\left(\begin{smallmatrix}0&1\\1&1
\end{smallmatrix}\right)$ and $F_0=F\oplus F$.
A symmetric integral matrix $V$ with $V^2=I+V$
has diagonal entries zero or one by the diagonal
equations, and exactly one off-diagonal signed one
in each row. It consists of copies of $F$ up to
diagonal signs and permutation.

\paragraph{A3.}
Here $P_f=F_0$ and we may arrange $Q_f=F_0$ too,
by parity. The skew signed permutation $Q_X$ commutes
with $F_0$ and therefore interchanges the two blocks,
with signs constant on each block. Thus
\[
 P_X=\begin{pmatrix}
        aI+bF& cI+dF\\ cI+dF& (10-a)I+(16-b)F
       \end{pmatrix}
\]
where only $c$ is odd. Indeed commutation gives the
block form, and the trace of the two by two matrix
over $\Q(\phi)$ is $10+16\phi$ by
\eqref{eq:frcandidate}. The determinant is $-1$.
Exchanging blocks allows $a\le4$. With $e=10-a$,
$h=16-b$, we get
\[
             c^2+d^2=1+ae+bh,\qquad
             2cd+d^2=ah+be+bh .
\]
The first right side is at most $90$. Substituting
the even $a,b$ in $[0,4],[0,16]$, respectively,
leaves
\begin{equation}\label{eq:a3modules}
             (a,b,c,d)=(0,0,1,0),(2,2,3,6),(4,8,5,8).
\end{equation}

\paragraph{A2.}
Here $Q_X=F_0$ after choice of basis and $Q_Z$
is the same signed interchange as $Q_X$ in A3.
In each case the choice between this interchange
and its negative is removed by a sign on one block.
Set $M=P_X$. The following table gives the diagonal,
then the strict upper triangle in row order.
\begin{equation}\label{eq:a2modules}
\begin{array}{rrrr|rrrrrr}
 0&1&4&9&1&2&2&2&4&5\\
 0&1&8&5&1&0&0&2&2&7\\
 0&1&12&1&1&2&0&4&0&3\\
 4&1&4&5&3&4&4&2&2&5\\
 4&1&8&1&3&6&0&4&0&1
\end{array}
\end{equation}
We give the calculation to facilitate verification.
By \eqref{eq:free3tensor} the characteristic
polynomial is
\[
                T^4-14T^3-5T^2+18T+9 .
\]
The smallest root exceeds $-1$ and only one
exceeds $3/2$, by evaluation at $-1,-3/4,0,3/2,15$.
Take diagonals $a_i$ of sum $14$ and square sum at
most $206$ with the parity of $F_0$. Order the two
blocks lexicographically by diagonal. For each $i<j$
retain the entries $b=M_{ij}$ of the prescribed
parity satisfying
\[
 b^2<(a_i+1)(a_j+1),\qquad
 4b^2>(2a_i-3)(2a_j-3)\quad\text{if }a_i,a_j\ge2
\]
by interlacing. Use $\tr M^2=206$ and discard
duplicates from exchanging blocks. There are $44$
diagonals before the entry tests, $32$ matrices after
them and seven satisfying the polynomial identity.
Finally solve
\[
  2(P_Y+P_Z)=M^2-I-M,\qquad
      (M+2I)P_Y=2M+7(P_Y+P_Z).
\]
Nonnegative integrality and parity give exactly
\eqref{eq:a2modules}. The short calculation is
included in \rankfile{checks/qmodules.py}{\nolinkurl{checks/qmodules.py}}.

\paragraph{The Morita equivalence.}
On an invertible bimodule the actions of the two
lines agree. In fact the line on one side commutes
with the other action. On the four sums for that
action it belongs to the commutant of the regular
field representation, hence acts by $1$ since it
fixes the positive vector. It must interchange the
members of each pair since it acts freely.
Now on the sums the two fields are identified by
the positive eigenvalues. With subscripts distinguishing
the rings, \eqref{eq:free3positive} gives
\[
             3P_{X_2}=-F_0+2(F_0-I)P_{X_3}.
\]
In \eqref{eq:a3modules} only the middle choice gives
an integral matrix. It gives the first row of
\eqref{eq:a2modules}. On differences $Q_{X_2}$
commutes with $Q_f=F_0$ and the signed interchange.
Its support off the diagonal and its diagonal are
fixed by parity. Commutation then gives $Q_{X_2}=F_0$.
The signed interchange for $Q_{Z_2}$ is fixed up to
sign, which can be chosen by exchanging $Z_2,gZ_2$
and $Y_2,gY_2$. This proves the second assertion.

\subsection{The seven-line action}

For A4 let $X$ be the noninvertible. On orbit
sums the quadratic field acts, necessarily once
by Perron simplicity. Thus there are exactly two
orbits. The matrix of $X$ is symmetric, constant
on each rectangle of orbits. If both have size
seven its determinant on the sums is divisible
by $49$, whereas it must be $-7$. If both are
fixed it has diagonal $a,42-a$ and off-diagonal
$b$ with
\[
                    (a-21)^2+b^2=448 ,
\]
impossible at seven.

Thus the sizes are seven and one. Denote the
common entry on the first square by $a$, and on
the off-diagonal rectangles by $b$. The fixed
diagonal is $42-7a$, so
\[
        0\le a\le6,\qquad
        b^2=1+7a(6-a) .
\]
This leaves $a=0,1,3,5,6$. At a member of the
free orbit the internal end is $1+aX$.
The squared normalized module dimension there
is $1+ad$, where $d=21+8\sqrt7$. Indeed the
dimension-weighted sum of the action matrices is
the outer product of the positive module vector
normalized to squared length $D$. By
\cite[Theorem~1.2]{BSP}, $D^2/(1+ad)$ is an
algebraic integer. For $a=1,5$ the denominator
has norm $36$, impossible since $N(D)=49\cdot256$.
This proves Theorem~\ref{thm:candidateactions}.%

\section{One modular datum for two algebra conditions}
\label{sec:rotdata}

We return to the common dimension in
Proposition~\ref{prop:tworotalg}. One might try to
distinguish A2 and A3 by the unspecified entries of
the modular matrix. The following result determines
them, including the signs on all pairs of equal
dimension and twist.

\begin{theorem}\label{thm:rotdata}
In the modular problems of Theorems~\ref{thm:fib36}
and \ref{thm:rot36} there is a single possible pair
$(S,T)$ up to permutation of labels. All ten pairs
of identical dimension and twist are dual pairs.
All other simples are self-dual with positive
second indicator. The Verlinde coefficients have
maximum $130$. Both forgetful maps on Grothendieck
rings are determined up to the choice of representatives
of dual pairs and both have nonnegative integral
coefficients.
\end{theorem}

The data, including both restriction matrices,
are provided in \rankfile{A23-centralizer.json}{\nolinkurl{A23-centralizer.json}}.
Here $S$ is normalized by $D/\sqrt2$.
Theorems~\ref{thm:a2} and~\ref{thm:a3} realize these
data with both restrictions in a single Morita class.

\subsection{The common part of the two actions}

Read the rows of the table in Theorem~\ref{thm:fib36}
as $A,B,C,D_0,E,F,G,H,I,J,K$, splitting the row
at $r,-r$ into $I,J$. To keep the subscripts short
we write $D_0$ as the letter $D$ on labels only.
Signs on a row record the choices, in order, of
$a=\phi,\phi'$, the radical sign of $y$ or $z$,
and the exponent $+1,-1$ of $t$ or $r$, omitting
unused choices and putting the exponent first for
$C$. Thus $A_{++}$ is the unit, $A_{+-}=U$ and
$C_{+-}$ has $t=\zeta$ and $z=-1-\sqrt2$.

Write $q$ for the first column and put
$T_0=\zeta_{24} T$. This is the linearization
using the central charge in Section~\ref{sec:fibthirtysix}.
Use the signs on the four $A$'s in their stated
order. Their four columns are the conjugates of $q$
multiplied by the sign on $\sqrt2$, by Galois
symmetry. Indeed the normalized dimensions there
do not repeat. Write $\mathcal W$ for the space
of vectors constant on each pair of repeated labels.
We determine $S$ on this $26$-space first.

Here are the full linear instructions for that
calculation. We include an exact matrix satisfying
them in \rankfile{checks/rotdata.gp}{\nolinkurl{checks/rotdata.gp}}. Start with the four
coordinate vectors $e_j$ at $A$, their $S$-images
and the vectors
\[
       T_0^k S e_j,\qquad k\in(\Z/120)^\times .
\]
The image of the last vector is
\[
           T_0^m \sigma_k(S) T_0^m e_j,\qquad
                 m=-1/k\bmod120 ,
\]
by the congruence identity \cite{nearDLN}. One
can use $k^{-1}$ in the Galois action as well, since
only the four specified columns are needed and their
entries belong to $\Q(\sqrt2,\sqrt5)$. The first
four objects are self-dual by their dimensions, so
the images of $S e_j$ are also known.

If $V$ is a space on which $S$ has been determined,
enlarge it by both sets
\begin{equation}\label{eq:rotprolong}
  \{T_0 S w:w\in V,\ T_0^{-1}w\in V\},\qquad
  \{T_0^{-1}w:w\in V,\ T_0 S w\in V\}.
\end{equation}
In the first case read the image using
$S T_0 S w=T_0^{-1}S T_0^{-1}w$ from the right,
and in the second case use this identity from the
left. The starting dimension and the dimensions
after two enlargements are
\[
                          22,\quad25,\quad26 .
\]
All vectors are in $\mathcal W$. For a direct
way of checking the last calculation let $P$ be
the symmetric matrix specified by the signed entries
\rankfile{checks/rotdata.gp\#L11}{\texttt{codes}} in the program, expanded to identical
rows and columns on pairs. Its square is the
projection on $\mathcal W$, and it satisfies the
initial prescriptions and the linear modular relation
on that space. With $V$ now denoting a matrix of
basis columns, take the first halves of kernel vectors
of
\[
                   [V,\ T_0V],\qquad [T_0PV,\ V]
\]
as coefficient vectors for $w$ in the two sets.
This gives the dimensions above by column reduction
over $\Q(\zeta_{120})$. Induction on the enlargements
shows that any solution agrees with $P$ on $\mathcal W$.

\subsection{A signed permutation on ten differences}

Use normalized differences ordered in five consecutive
pairs
\[
                    B_\pm,\ D_\pm,\ E_\pm,\ G_\pm,\ K_\pm .
\]
Thus, for instance, $B_+$ now denotes the difference
of the two labels at $a=\phi$. Denote the restriction
of $S$ to this complement by $S'$. For $i$ a single
label the eigenvalues $S_{ij}/q_j$ on each repeated
pair coincide. Hence $N_i$ preserves the complement
and acts by
\[
     M_i=S'\operatorname{diag}(P_{ij}/q_j)_j(S')^* ,
\]
taking one $j$ per pair. This is an integral matrix.
Modulo two it is the matrix on normalized pair sums,
compressed to those ten sums, since a sum and a
difference have the same parity before normalization.
In particular its parity is known from $P$.

For $i=U$ the eigenvalues are four plus ones
and six minus ones in order. The parity matrix is
\[
               \begin{pmatrix}
                 0&I_4&0\\ I_4&0&0\\0&0&I_2
               \end{pmatrix}.
\]
Thus $M_U$ is a signed permutation with this support.
Its last two signs are negative by trace, and
permuting the two members of selected pairs we
make the interchanges positive. It follows that
\begin{equation}\label{eq:rotblock}
             S'=(R\otimes V)\oplus W,\qquad
 R=2^{-1/2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}
\end{equation}
for symmetric unitary matrices $V,W$ of sizes four
and two. Indeed the first four columns of $S'$
are an orthonormal basis of the positive eigenspace.
Their transposes and the negative eigenspace condition
then give the stated block form.

For $i=A_{-+}$ the ten eigenvalues in order are
\[
      \phi^2,\phi^{-2},-1,-1,\quad
                 -\phi^{-4},-\phi^4,-1,-1,\quad 1,1 .
\]
Hence the block from the first four to the next four
of $M_i$ is
\[
 V\operatorname{diag}\big((5-\sqrt5)/2,(5+\sqrt5)/2,0,0\big)V^*
   \equiv\begin{pmatrix}0&1&1&1\\1&1&0&0\\
                         1&0&1&1\\1&0&1&1\end{pmatrix}
                         \pmod2.
\]
Both parity calculations use just twice the corresponding
entries of $P\operatorname{diag}(P_{ij}/q_j)P$, with
$j$ now over all labels. The last block displayed
is positive semidefinite, of trace five and squared
Frobenius norm fifteen. Thus its diagonal is $(2,1,1,1)$,
since its diagonal squares sum to at most seven.
All off-diagonal entries have the least possible
absolute value. Simultaneous sign changes in the two
four-spaces allow all entries of the first row to be
positive. The final two rows agree, since the two
corresponding Gram vectors are parallel with equal
positive inner product with the first vector. Thus the
matrix is just the displayed binary matrix with its
top left entry replaced by two.

\subsection{Fixing the phases}

Put $h=\sqrt5$, $g=1/h$, $\ell=(1-g)/2$ and
$D_1=\operatorname{diag}(1,1,\zeta,\zeta^{-1})$.
Write $V=-iL$. The linear twists on the two
four-spaces are $\zeta_{24}^{-5}D_1$ and
$-i\zeta_{24}^{-5}D_1$. The modular relation gives
\[
                     L D_1 L=D_1^{-1} L D_1^{-1}.
\]
The first two columns of $L$ are the two normalized
eigenvectors of the preceding matrix for its distinct
nonzero eigenvalues. They have a common phase by
symmetry. With the convention
\[
  L=\begin{pmatrix}
       \ell&1-\ell&-g&-g\\
       1-\ell&\ell&g&g\\
       -g&g&j_0&j_1\\
       -g&g&j_1&j_0
     \end{pmatrix}
\]
this phase is one, by the modular relation on
$(1,1,0,0)$. Indeed the indicated first two columns
are the eigenvectors just computed before multiplying
by a phase. Orthogonality now forces the bottom block
to have both row sums $g$. The $(1,3)$ entry of the
modular relation gives $j_0=(g-1)/2$, $j_1=(g+1)/2$.

For $W$ the linear twists are $i,\zeta_{12}^7$.
If $W$ is diagonal, both entries are $i$ by the
linear relation. Otherwise the representation is
irreducible. Since the determinant of the twist
matrix has cube $-1$, $\det W=-1$ and $W^2=I$.
The product of $W$ with the twist matrix has cube
one and determinant $\omega$, so has trace
$1+\omega$ by irreducibility. Thus the diagonal
entries are $1/\sqrt3,-1/\sqrt3$, and the off-diagonal
entries have modulus $\sqrt{2/3}$. But the two
eigenvalues of $N_{I_+}$ here are $-1,2$ by its row
in $P$. This would give an entry of absolute value
$\sqrt2$ in its action on differences, impossible.
We obtain $W=iI$. In particular the square of
\eqref{eq:rotblock} is $-I$ as claimed.

\subsection{Two restriction matrices}

For completeness the exact checks of the modular
relation, integrality and the second indicators are
included with the calculation of $P$. The total
of the $36^3$ Verlinde coefficients is $1013994$.

For a label $l$ of the centralizer, the character
values of the forgotten class are
\[
                        S_{lj}/q_j
\]
at the four $A$'s and four $B$'s, by unit induction
in the full center. In fact on the second set we
use the translate by the semion, which does not
change this ratio. The first four characters are
the dimension characters, with signs ordered as
on the $A$'s. On $B$ we have $g=-1$ with the
two choices of Fibonacci value ordered by codegree.
Within each pair choose $i=\sqrt{-1}$ and $-i$
for the values of the skew generator, $Z$ in A2
and $X$ in A3.

There is only one relative choice of order. For
example, reversing just the second pair relative to
the order in \eqref{eq:rotblock}, the third entry
in character inversion on the first member of $B_+$
is $3-1/\sqrt5$ in A2, or $(5+1/\sqrt5)/2$ in A3.
The bases here start with $1,X,Y,Z$ and $1,f,X,fX$
respectively. In the \rankfile{A23-centralizer.json}{restriction tables}
the A3 basis instead places $g,gf$ before $X,fX$,
as in the \rankfile{rank8-rings.json}{ring inventory}. Reversing both pairs
just changes the skew generator to its dual. In the remaining order
the same inversion gives two nonnegative integral
matrices. The \rankfile{checks/rotdata.py}{program} checks both maps against
every product in the two rings. This proves
Theorem~\ref{thm:rotdata}.%

\section{Spherical descent in the simple quadratic problem}
\label{sec:sphgold}

\begin{theorem}\label{thm:sphgold}
Let $\cC$ be a spherical fusion category of rank eight
whose Grothendieck ring is simple and commutative.
If $[\Q(\FPdim\cC):\Q]=2$, then $\cC$ has a
pseudo-unitary Galois conjugate.
\end{theorem}

This removes the finite exception in
Theorem~\ref{thm:sphericalfinite} for the rings in question.
The issue is to distinguish the effects of two dimension
characters on a short column. The required estimates have
to hold in the same center. We use the spherical center
throughout, without making a positivity assumption.

\subsection{The third pair}

The grading is trivial. In odd norm, simplicity
leaves $\mathcal L_{3,3},\mathcal L_9,\mathcal J_7$
by Theorem~\ref{thm:quadraticodd}.
Theorem~\ref{thm:oneorbit} gives a positive conjugate
in all three cases. Hence assume $N(D)$ even.
Let $K=\Q(D)$ have discriminant $c$ and use a prime for its
conjugation. We retain the notation of Section~\ref{sec:golden}.
Maximize the global dimension $E$ by transport and suppose
that the spherical and Perron characters have distinct
orbits. Indeed, if they agree after transport, we are done.
The two orbits have size two, even when $E$ is rational.
Write $O,O'$ and $P,P'$ for their labels, of codegrees
$E,E'$ and $D,D'$, respectively. Thus
\[
 D=k_D P_n,\quad E=k_E P_e,\quad
 s=C_n/k_D,\quad t=C_e/k_E,\quad
 \alpha=E/D<1,\quad q=k_E/k_D .
\]
Here $P_j=(1+u^j)/C_j$ is the primitive element with
$P_j^2=B_j u^j$, and $C_0=2$, $P_0=B_0=1$.
Every codegree $F=k_F P_j$ divides $E$, so
\begin{equation}\label{eq:sphqdiv}
      k_F\mid k_E,\qquad (k_E/k_F) B_e/B_j\in\Z .
\end{equation}
The unit $W=F_{\!Z}O'$ obtained by forgetting the translated
vacuum has values $u^{\pm j}$ at this pair. Its constituents
generate by simplicity. Hence $n$ strictly exceeds all
other indices. We have
\begin{equation}\label{eq:sphtratio}
 A=t/s=\frac{C_e}{qC_n}
    =\frac{1+u^{-e}}{\alpha'(1+u^{-n})}<2/\sqrt c<1
\end{equation}
since $\alpha$ is an algebraic integer and $\alpha'>1$.

We recall the two-column argument of \cite[\S13]{R7}.
Write $X=F_{\!Z}P$ and $Y=F_{\!Z}P'$. The value of $X$
at $\chi$ is $f_\chi\FPdim(F_{\!Z}A_\chi)/D$ by symmetry,
a totally positive algebraic integer. In $\tau(X)=1$
the spherical pair contributes $s$ and the Perron pair
contributes
\[
   (\FPdim X+\FPdim Y)/D>
        (\alpha'+E/D')/D=N(\alpha)t .
\]
Indeed the conjugate spherical character takes value
$\alpha'$ on $X$, and the spherical character takes
value $E/D'$ on $Y$.
Equality at $X$ would make the conjugate character agree
with Perron on all products of $X,X^*$ and hence on the
whole ring, since $X$ has a nonunit constituent.
On every remaining orbit of rational codegree the cost
is at least its reciprocal mass by AM--GM. Thus there is
at least one further irrational pair $I,I'$ whose cost
is less than its mass $w=C_i/k_I$. At $c=5,8,12$ this
requires $i\ge2$ by the index-one estimate of
\cite[(12.3)]{R7}. The argument counts repeated
pairs with multiplicity, matching conjugate values.

By Theorem~\ref{thm:golden} the two remaining positions are
either static, of codegrees $f\le g$, or another moving pair
$J,J'$, in which case $E$ is rational. All static codegrees
are at least four by Theorem~\ref{thm:threecolumn} and
\cite[Lemma~2.7]{R7}. For the second case we take
$i$ the greater of the two supplementary indices, so
$i\ge2$ still holds at the three small discriminants.
We use
\begin{equation}\label{eq:sphproject}
 c\sum_F\rho_j w_F^2\le1,\qquad
 \rho_j=(T_j-2)/(T_j+2)
\end{equation}
from the spherical vacuum difference, as in
Section~\ref{sec:golden}.

\subsection{Two short columns}

First consider the case with $f,g$. A rational four
will mean a label of a rational character of codegree four.
All fours here are rational. Indeed the only quadratic
possibility by the row difference bound is a Gaussian
pair, whose real part has integral entries of squared
length two, giving an invertible by Perron orthogonality.
At $E$ rational we have $E\ge8$ by averaging the
squared norms of its nowhere-zero rows.

Recall the following conventions for the column of a
rational character at a prime power $h=p^a$. The vector
$hS e_L$ at its label $L$ is integral, supported on twists
of $p$-power order, and its entries sum to $h$ on induction.
They are constant on each character orbit, one at $O,O'$,
and at least one at $P,P'$ by total positivity and symmetry.
For a whole orbit of length two of codegree $h$ use the sum
of both columns, with vacuum entries two and Perron
entries at least two. These statements use the induction
formula and isolation away from $p$. Also $L$ is in the
principal block of the center at $p$, since the local Weyl
column is the full column and has a nonzero vacuum entry
(Corollary~\ref{cor:localgraph}). In particular
\begin{equation}\label{eq:sphcentral}
           hS_{R,L}\equiv E/f_R
              \pmod{\mathfrak p}\quad(R\text{ on induction}).
\end{equation}
The squared mass on twist one is bounded using
$(1+(p-1)\Re\theta)/p$, whose Galois average is zero
on primitive $p$-th roots and positive at higher orders.
The first moment is given by $STS=T^{-1}ST^{-1}$.
For distinct primes the columns are disjoint away
from twist one and the cross entry on their own
labels is zero by symmetry and coprimality.

\begin{lemma}\label{lem:sph45}
The lists $(4,4),(4,5)$ are impossible. For $(5,5)$
we must have $w=2/15$. If $f=4$, then
$4S_{P,L}=1$ for its label $L$.
\end{lemma}
\begin{proof}
For a single four put $a=4Se_L$, $j=a_L$.
The induction squares sum to at most $8+2j$.
Thus the two Perron entries must be one since
$2+2\cdot2^2+j^2>8+2j$.

At two fours let $b$ be the sum of the two scaled
columns. Its entries at the three pairs in the
order $E,D,I$ are $2,2,x$, and on the fours are
$j,l$. We have
\[
  j+l=-2x,\qquad
  16+2x^2+j^2+l^2\le16+2(j+l).
\]
Both $j,l$ are even by \eqref{eq:sphcentral}.
Consequently $j=l=x=0$ and there is equality.
All remaining support has twist $-1$. The part of $b$
on induction is therefore $(1+T)b/2$. Apply $S$ at
the vacuum to obtain $2(s+t)=1$, impossible.

At $(4,5)$ write the two columns on the three pairs
and then at their own labels as
$(1,1,x,j)$ and $(1,v,y,l)$, respectively. At the other
static label the entry is zero. The sums and bounds are
\[
  j=-2x,\quad 4+2x^2+j^2\le 8+2j,\qquad
  2v+2y+l=3,\quad 2+2v^2+2y^2+l^2\le5+4l .
\]
Thus $x=0,-1$, $v=1$ and $(y,l)=(0,1),(-1,3)$.
In the first case the five-block of the five-row
cannot have sum five, since its single further local
factor has at most two positions, by
Proposition~\ref{li:conductor}. In the second case the two
columns pair to at least four on induction, but can
use only four and two more squares respectively on
twist one. This contradicts orthogonality.

At $(5,5)$ sum both scaled columns and denote the sum
by $b$. Its entries on the three pairs are $2,v,x$
and on the two fives $j,l$. Then
\[
  2v+2x+j+l=6,\qquad
       2v^2+2x^2+(j-2)^2+(l-2)^2\le10 .
\]
Thus $v=2$ and $(j,l,x)=(1,1,0),(2,2,-1)$,
both with equality. The rest of the support has
primitive fifth twist. Pair $b$ with the rational
vector $S(e_O+e_{O'})/2$. The total is zero and
the first moment two. Averaging gives
\[
                2(s+t)+xw+(j+l)/5=8/5 .
\]
Since $s+t+w=3/5$, only the second choice works
and $w=2/15$.
\end{proof}

\subsection{Reduction to discriminant five}

Put $R_j=1/\rho_j$ for $j>0$. In the case of rational
$E$ and three moving pairs we have $E\ge8$, so
\[
          c(3/4)^2\le R_n+R_i+R_j ,
\]
where $j$ is the index at $J$. At $c\ge13$ the right
side is at most $25/21+14/3$ since $T_1\ge5$.
At eight and twelve it is at most
$R_3+R_2+R_1$, respectively $50/49+9/8+2$ and
$27/25+4/3+3$. These bounds are too small.

With $f,g$, Lemma~\ref{lem:sph45} gives
\[
    c(7/12)^2\le c(s+t+w)^2\le M+R_i,
       \qquad M=\frac{(1+A)^2}{\rho_n+\rho_e A^2}.
\]
At $13$ take $R_1=13/9$, and at $c\ge17$ take
$R_1\le7/3$. In both cases use
$M\le(25/21)(1+2/\sqrt c)^2$ for a contradiction.
For $c=8,12$ the first $B_1$ is respectively $2,6$.
By \eqref{eq:sphqdiv} we have
\begin{equation}\label{eq:sphA}
 A\le\frac{1+u^{-e}}{1+u^{-n}}\,
   u^{-(n-e)/2}
  \begin{cases}
      1&n-e\text{ even},\\
      1/\sqrt{B_1}&n-e\text{ odd}.
  \end{cases}
\end{equation}
At twelve this gives $A\le.35$, separating $e=0$
where $n\ge3$. Thus $M\le1.35^2\cdot27/25$,
again too small. At eight take $A\le.21$ for $e\le1$.
For $e\ge2$ we have $A\le.30$, using $C_2=6,C_3=10$
at $(e,n)=(2,3)$ and \eqref{eq:sphA} otherwise.
Consequently
\[
   M+R_i\le
   \max\left\{1.21^2\frac{50}{49},
      \frac{1.30^2}{49/50+(8/9)\cdot.30^2}\right\}
                     +9/8<8(7/12)^2 .
\]
This proves $c=5$.

Write a pair as $(j,k)$ as in Section~\ref{sec:golden},
now allowing $(0,k)$, and put $d_F=\sqrt5\delta_F$
where $\delta_F=1/F'-1/F$. Use the notation $Q_F,b_F,R_F$
of that section for indicator sum, scaled difference and
norm cost, respectively. In particular
$b_F=\sqrt5\,\epsilon_F$, $\epsilon_F=y_{F'}-y_F$.
For a static character put $l_f=\chi_f(\nu)$.
At odd $f$ this is one. At even $f$ it is zero modulo
two in $\Z[\phi]$, since it belongs to $K$ and
$l_f^2\equiv f$ in residue by duality.
As before, all these quantities refer to the spherical
structure, with its second indicators including their signs.

We record the static tests, denoted by \rankfile{checks/sphgold.py\#L11}{\texttt{shape}}
in \rankfile{checks/sphgold.py}{\nolinkurl{checks/sphgold.py}}. When $f<g$ both rows
are rational, so $fg$ is a square or five times a
square. More precisely
\begin{equation}\label{eq:sphdet}
                    5^{1+n+e+i}fg\quad\text{is a square}
\end{equation}
by the regular discriminant, since the three pairs
have field $K$. This remains true when $E=I$,
as the spherical character already accounts for
a full pair. If either $f$ or $g$ has dyadic valuation
one then so does the other, since two is inert
and a rational row of valuation one needs a single
totally ramified partner. The only possibility
is the other rational row with the same valuation
by the conductor formula.
When $f=g=6$, both rows would be rational. Indeed
a quadratic pair would have absolute discriminant
in square class one or five by the determinant,
hence only $-4$ or $5$ by the difference bound,
both impossible since the former must divide six
and the latter twelve. At three, inert, the two
rational sixes would have to pair with each other,
contradicting integrality of their block mass.

For a four, \eqref{eq:sphcentral} and
Lemma~\ref{lem:sph45} give $\alpha\equiv1$ at two.
Thus $q$ is odd and $3\mid n-e$ since
$\alpha/\alpha'=u^{e-n}$.

\subsection{Intrinsic dimension at least two thousand}

We use \eqref{eq:goldloss}, with the vacuum pair
included in exactly the same way as any other.
At rational $E$ and three moving pairs both
supplementary larger members are below $2000$.
If all four larger members are above or at
the cutoff then \eqref{eq:goldloss} at $(4,3)$
fails with none fixed. If only one pair is below
the cutoff, write $v$ for its mass. At index one
$v\le1/3$ by the exclusion of $(1,2)$ in
Section~\ref{sec:golden}. Since $Q_F\le1$, we have
\[
             4(1-v)\le 3\sqrt{3/5}+24/2000
                           +2\sqrt{24/2000}<8/3 .
\]
At index at least two we have
$v\le\sqrt{(9/5)/5}=.6$ and the first bound of
\eqref{eq:goldloss} gives
\[
   1\ge d_F^2+5(1-v-3/1000)^2/3
     \ge 5(.997)^2/(9/5+3)>1 .
\]
With both supplementary pairs below the cutoff we
have directly
\[
        d_I^2+d_J^2+5(.998-w_I-w_J)^2>1
\]
on the finite list with at least one index at
least two, contradicting \eqref{eq:sphproject}.
Here $2/E+2/D\le.002$.

In the case with $f,g$ put
\[
        x=1-1/f-1/g,\quad
        z=l_f/f+l_g/g
\]
using separate evaluations also when $f=g$.
Then $z\le1$ by the vacuum sum projection.
Either $f=g=5$ with $z=2/5$, or $x\ge23/36$
by the static tests. If $I\ge2000$,
\eqref{eq:goldloss} gives
\[
      \frac{23}{9}\le 4x+1-z
          \le 3\sqrt{3/5}+\frac{24}{2000}
                          +2\sqrt{\frac{24}{2000}}
          <\frac{23}{9}.
\]
Thus $I<2000$. We have $w\le13/30$ by the
list of pairs and $r=s+t=x-w\ge1/6$. Consequently
$u^n=Ds-1>165$ and $n\ge6$. We can use
\[
       A<.391,\qquad M\le1.72,\qquad
                    M\le1.28\text{ if }f=4 .
\]
In fact for $e\le3$ take $A\le2u^{-2}$ by
\eqref{eq:sphA}, and for $e\ge4$ take
$A\le(1+u^{-4})/u$ and $\rho_e\ge45/49$.
Here $\rho_n\ge320/324$. At a four the index
gap is a positive multiple of three, so
$A\le(1+u^{-2})/(\sqrt5\,u^{3/2})$ for
$e\ge2$ and $A\le2u^{-3}$ otherwise.

\paragraph{Two bounds for the static codegrees.}
Use $5x^2\le M+R_i\le1.72+1.8$ to take $f\le24$.
Suppose $g>1000$. If $i\ge3$ we would have
$5x^2\le M+5/4$, impossible for $f=4$ and for
$f\ge5$ separately. At $i=2$ we have $w=3/k_I$
with $5\mid k_I$, hence $w=3/10$ or $w\le1/5$.
Use
\begin{equation}\label{eq:sphshape}
                    5r^2\le M(1-d_I^2).
\end{equation}
On $0\le w\le1/5$ the left side after moving
$M d_I^2$ to the left is decreasing in $w$,
since $d_I^2=25w^2/9$. This excludes that
interval, and at $w=3/10$ requires $f=5$.
Then $z\le1/5+\sqrt{8/1000}$ and
\[
 4r+1-z\le Q_I+
   \sqrt{2(9-(4d_I+b_I)^2)/5}
       +16/2000+2\sqrt{16/2000}.
\]
The sum of the first two terms is at most $2.39$
by the twelve choices at $(2,10)$ from
\eqref{eq:goldgram}. This contradicts $r>.499$.

\paragraph{The calculation with one fixed pair.}
Take $I$ in the list below $2000$ with $i\ge2$,
$f\le g\le1000$, $f\le24$.
Use \rankfile{checks/sphgold.py\#L11}{\texttt{shape}} and \eqref{eq:sphshape} with the
two upper bounds for $M$, giving $566$ triples
$(I,f,g)$. For distinct static rows of different
lengths take the values $l_f,l_g$ as above with
$l_f^2\le8f$, $l_g^2\le8g$. At equal length take
their sum, an integer, even at even length, and
replace the two by their mean for the following
necessary tests. For each indicator choice on $I$
put
\[
 R=8-R_I-l_f^2/f-l_g^2/g,\qquad Z=1-z-Q_I .
\]
Keep
\[
 \begin{gathered}
  Z^2\le rR,\qquad
  2(l_f^2/f^2+l_g^2/g^2)+Q_I^2+Z^2/2\le1 ,\\
  |hr+Z|\le\sqrt{2(C^2-(hd_I+b_I)^2)/5}
                      +h/500+2\sqrt{R/1000}
 \end{gathered}
\]
for the three choices of $(h,C)$ in \eqref{eq:goldd}.
These are \eqref{eq:goldloss} on the two remaining
pairs and the sum and cost projections. Negative
radicands are always excluded.
At two fives no remaining $w$ equals $2/15$.
The \rankfile{checks/sphgold.py}{calculation} uses two
further tests.

\paragraph{A single four.}
With $I=(2,10)$ we have an unramified axis at two
of valuation one, distinct from its conjugate by
the residue of $W$, of order three. Over the
unramified base this needs a single partner, also
of valuation one since all the other axes split.
No static row has that residue. But $4\mid E$
and $v_2(D)=v_2(E)$, impossible.

In all other retained triples with $f=4$ the
calculation gives $l_f=2$. Let $L$ be the
four-label, $a=4Se_L$ and $Y=2Ve_L$, $V=ST^2S$.
On induction $Y$ has integral entries, as in
Section~\ref{sec:fourblocks}, by pairing the
rational four-row with the inserted second indicators
modulo two. They sum to two and include two ones
on $O,O'$. The squared norm is four. Thus any
additional entries on induction consist of a
$+1,-1$ on the two static labels, since the pairs
have equal entries. This would exhaust the norm.
Applying $S$ at $O$ then gives
\[
                 1/2=t\pm(1/4-1/g),
\]
impossible since $t<.391r/1.391<1/4$. Thus $Y_L=0$.

Write the remaining entries of $a$, after its four
ones on $O,O',P,P'$, as $x,x,j,l$ with $j=a_L$.
By \eqref{eq:fourY},
\[
        2x+j+l=0,\qquad 2x^2+j^2+l^2\le2j .
\]
Consequently $x=0$, $j=-l=0,1$.
If $j=1$, \eqref{eq:sphcentral} requires
$v_2(E)=v_2(g)=2$.

Use the positive semidefinite form
$I+S+V-3S^*\pi_{\mathcal I}S$ on the four-label
and the spherical sum, as in Lemma~\ref{lem:fourzeroy}.
Here $I$ in the form denotes the identity operator.
The images under $S$ are rational, and the same
normalized twist average applies. The diagonal
entries are
\[
   \frac{2-j}{8},\quad 2(1+t+Q_E-3L_0),
   \qquad L_0=s^2+t^2+w^2+1/8+2/g^2 .
\]
The mixed entry is $3(1-r-j(1/4-1/g))/2$. Hence
\[
 t+Q_E\ge \frac{9}{2-j}\big(1-r-j(1/4-1/g)\big)^2
                          +3L_0-1>1
\]
in every retained case, using only $s^2+t^2\ge r^2/2$
for the last inequality. This is impossible since
$Q_E\le1/\sqrt5+2\sqrt{8/2000}$ by the difference
bound and the cost.

\paragraph{The last dyadic test.}
Outside these cases the \rankfile{checks/sphgold.py}{output} is exactly
\[
\begin{array}{c|c|c|c}
 I&(f,g)&Q_I& b_I\\\hline
 (2,10)&(5,9),(5,16),(8,8)&4/5&0\\
 (2,10)&(8,8)&1/5&-1 .
\end{array}
\]
The valuation-one argument at $I$ now gives a
partner $H$ among $D,E$, of valuation one. Indeed
the two static labels have value one on $W$.
By the two block identities \eqref{eq:golddyad}
on this pair of conjugate blocks,
\[
    Q_I+Q_H=w+w_H,\qquad
    |\epsilon_H+\delta_H|=
    |\epsilon_I+\delta_I|=1/(2\sqrt5) .
\]
Here $d_I=1/2$, and the sign depends on which
members pair. We have $s\ge (7/18)/1.391>.279$
and hence $\delta_D>.278$. If $H=D$ on the first
line, the negative sign gives
$|\epsilon_D|>1/\sqrt5$, and the positive sign
gives $4\delta_D+\epsilon_D>1$, also impossible
since $(4\delta_I+\epsilon_I)^2=4/5$ leaves just
one in the squared norm bound $9/5$. On the
second line $\epsilon_D=0$ by the difference
projection, again impossible for $H=D$.

If $H=E$, the even static codegrees would have to
divide $E$, leaving only $(5,9)$ on the first line.
Thus $Q_D=s$ by the block sum and odd isolation.
But then
\[
  4\delta_D+\epsilon_D\ge
          5s-8/2000-2\sqrt{8/2000}>1 .
\]
This proves the exclusion for $E\ge2000$.

\subsection{Intrinsic dimension below two thousand}

For completeness we specify the entire short calculation.
Here $k_E<2000$ is even, and every multiplier divides
$k_E$. Indeed $k_D$ is even by even norm. Every index is
at most seventeen since $C_{18},C_{19}>2000$ and
$C_j$ increases in each parity. At even index
the multiplier is divisible by five by the different,
also for rational $E$. Take $n\ge3$, $e<n$, $2\le i<n$.
Impose \eqref{eq:sphqdiv}, $D>E$, Perron domination
of each other codegree by $D$, reciprocal mass one
and \eqref{eq:sphproject}. With a fourth pair take
$e=0$, and order the supplementary pairs by index
and then multiplier, giving each multiplier at least
three. With the static labels use \rankfile{checks/sphgold.py\#L11}{\texttt{shape}},
\eqref{eq:sphdet} when $f<g$ and the four-label test
on $q,n-e$. As in Section~\ref{sec:golden} use
$\tau(W^a)\in\Z$, $2\le a\le6$.

With a fourth pair there are five records before
the unit test. Their values of $\tau(W^2)$ are
\[
            37/2,\quad28/3,\quad308/3,\quad
            223/12,\quad967/21 .
\]
With the static labels there are $179$ records
before the unit test, $19$ afterwards. Of these,
seventeen have two fives with $w\ne2/15$. The other
two are
\[
\begin{array}{c|c|c|c}
 D&E&I&(f,g)\\\hline
 (4,20)&(2,20)&(2,10)&(10,10)\\
 (6,50)&(4,50)&(2,10)&(10,10).
\end{array}
\]
In the first record the valuation-one axis at
$I$ has no dyadic partner by the same argument as
for a single four. In the second, take the
indicator choices of \eqref{eq:goldgram} on the
three pairs. The residual sum $v=1-Q_D-Q_E-Q_I$
satisfies $5v\in\Z$ by evenness at ten. Its cost is
at least $5v^2$, and it contributes at least $v^2$
to the squared norm on the vacuum sum. The three
difference tests \eqref{eq:goldd}, the cost bound
eight and the sum bound one leave no choice.
This finishes the proof of Theorem~\ref{thm:sphgold}.
\hfill$\square$%

\section{Three moving pairs at discriminant at least twelve}
\label{sec:putwelve}

\begin{theorem}\label{thm:putwelve}
Suppose that a simple commutative Grothendieck ring
of rank eight and quadratic dimension field has a
spherical realization and exactly two rational formal
codegrees, counted with multiplicity. Then the field
is $\Q(\sqrt5)$ or $\Q(\sqrt2)$. The two rational
codegrees cannot both be four.
\end{theorem}

By Theorem~\ref{thm:sphgold} work positively. Denote the
moving pairs by $D,H,I$ with indices $n,h,i$ and masses
$s,v,w$ respectively. Thus $n>\max(h,i)$, and the static
codegrees $f\le g$ are at least four. Write
$x=s+v+w=1-1/f-1/g$. We have
\begin{equation}\label{eq:putwelve}
 \frac{s^2}{R_n}+\frac{v^2}{R_h}+\frac{w^2}{R_i}\le1/c,
             \qquad cx^2\le R_n+R_h+R_i ,
\end{equation}
where $R_j=(T_j+2)/(T_j-2)$.

\subsection{The two rational codegrees}

For $c\ge13$ we have $c/4\le25/21+14/3$, hence
$c=13,17,21$. At seventeen the first trace is $66$,
so even $x=1/2$ is too large. At thirteen the upper
bound for $cx^2$ is $121/117+26/9$, since $T_1=11$.
At twenty-one take $25/21+14/3$. Thus $x<11/20$,
forcing two fours.

In all the remaining fields $c=5,8,12,13,21$ the
prime two does not split. Apply the two-column table
of Section~\ref{sec:fourblocks} if $f=g=4$.
Its enumeration up to the first table uses no limit
except to exclude a block containing just a four and
one Perron label. Such a block is impossible here,
since reduction of either Perron row to a rational
character forces both Perron rows to have that residue.
At least one Perron label lies in a four-block by
that calculation, so the first table applies.
But in none of its six rows do the four remaining
entries of $U$ occur in two equal pairs, as they
must on $H,H'$ and $I,I'$. This excludes two fours
and settles $c\ge13$.

\subsection{The determinant at twelve}

Take $c=12$. Here $u=2+\sqrt3$, $B_1=6$, and
$R_1=3,R_2=4/3,R_3=27/25,R_4=49/48$.
Write $\Delta_0$ for the absolute discriminant of
the static algebra. Then
\begin{equation}\label{eq:putwelvedet}
          3\cdot 6^{n+h+i}fg\Delta_0
                         \quad\text{is a square}.
\end{equation}
Indeed the three pairs have algebra $K^3$, or
$K$ times a quartic field containing $K$.
The latter is biquadratic since a quadratic
character ramified at three cannot be the square
of a quartic character, by the cyclic group of
units modulo a power of three. Hence its discriminant
is a square, and the determinant gives the assertion.
For $f=g$ use the row-difference bound on a quadratic
static pair and, for an imaginary pair, the condition
$\Delta_0\mid f$ by duality. In particular $f=g=5$
is impossible. For distinct rows $fg$ must be in
square class two or three. This already gives $x\ge5/8$.

At least one supplementary index equals one, since
$27/25+8/3<12(5/8)^2$. Take $h=1$ and write
$H=a(3+\sqrt3)$, so $v=1/a$. We have $2\mid a$
by $12\mid N(H)$, also at a repeated pair by the
different in a tower. Further $a\ge4$, since at
two the row $p+\sqrt3 q$ would have $\|q\|^2=1$
by conjugate orthogonality, impossible by orthogonality
to the Perron row. A repeated pair at two uses the
whole mass.

\paragraph{Only one index one.}
If $i\ge2$, use
\[
          x\le v+\sqrt{(R_n+R_i)(1/12-v^2/3)}.
\]
The right side increases up to $v=1/4$ on our
interval. This requires $a=4$, $i=2$ and $x<.639$.
The only static list is $(4,8)$, forcing $n$ even.
Thus $n\ge4$. We have $I=b u$ with $6\mid b$ by
the different, and
\[
     \frac{48}{49}(3/8-4/b)^2+\frac34(4/b)^2
                                               \le1/16 .
\]
Only $b=18$ works. This gives $s=11/72$, so
$11\mid C_n=T_{n/2}$. But $u^5\equiv-1$ at eleven
by direct powering, whereas $u^{n/2}+u^{-n/2}=0$
in residue requires an element of order four.

\paragraph{Two indices one.}
Write $I=b(3+\sqrt3)$ with $b\ge a\ge4$ even.
The first inequality of \eqref{eq:putwelve} gives
\[
             x\le v+w+\sqrt{(4/3)(1/12-(v^2+w^2)/3)} .
\]
The right side increases in each variable through
$1/4$, so $x<.736$ and $b<12$ by substituting
$v=1/4,w=1/12$. Hence $f\le7$ and $g\le71$.
We give the short calculation explicitly. In the
determinant test allow a quadratic discriminant
of absolute value at most $f$ dividing $2f$
at $f=g$, requiring also that it divide $f$ in
the imaginary case. We omit $(6,6)$, which would require the pair over
$\Q(\sqrt{-3})$ by the determinant. Its two rows have
distinct nonrational dyadic residues since the difference
divided by $\sqrt{-3}$ has squared length four and is
antisymmetric, so has entries $\pm1$ on two dual pairs.
A partner for either valuation-one row therefore has
to come from a quartic field with residue degree two.
Each embedding of $\Q(\sqrt3)$ extends twice to this
field, so $H=I$ and $a=b$.
If $a\ge6$, the preceding bound at $v=w=1/6$ gives
\[
        \frac23=x\le\frac13+\frac{\sqrt7}{9}<\frac23 .
\]
Thus $a=b=4$. Over the unramified base the factor is quadratic,
obtained by adjoining $\sqrt3$, of different exponent
two. By the single-partner rule of
Proposition~\ref{li:conductor} its codegree must have
dyadic valuation $3/2$, whereas
$v_2(4(3+\sqrt3))=5/2$.

For the energy take $R_n$ at $2,3,4$ in the three
respective lines.
\[
\begin{array}{c|c|l}
 n&(a,b)&(f,g)\\\hline
 2&(4,4)&(4,12),(4,27),(4,48),(5,15),(6,8)\\
  &(4,6)&(4,12)\\\hline
 \text{odd}&(4,4)&(4,8),(4,18),(5,10)\\
  &(4,6)&(4,8)\\\hline
 \text{even},\ n\ge4 &(4,4)&(4,12)
\end{array}
\]
For $n=2$ require $k_D=4/s$ to be integral and
divisible by both static codegrees. Only the first
entry remains. At odd $n$ use $T_n\equiv4\bmod8$
and the integrality of
\[
             \tau(W^2)-1=s(T_n-2)+2(v+w).
\]
This excludes every case except $(5,10)$, when
$k_D=5C_n$ is odd and cannot be divisible by ten.

\subsection{Two equal supplementary pairs}

We are left with
\[
     n\text{ even},\quad s=1/6,\quad
     H=I=12+4\sqrt3,\quad (f,g)=(4,12),\quad k_D=6C_n .
\]
Here $H\mid D$ requires $24\mid k_D$ so $n\ne4$.
All characters are real. The only issue is an
imaginary quartic field in the supplementary positions.
Then there would be four nonreal rows, hence two
pairs of non-self-dual simples by the trace of duality.
Take representatives $X,Y$ and characters $\chi,\psi$
at $H,H'$ respectively. Form the matrix whose rows
are the values of these two characters on
$X-X^*,Y-Y^*$. Its Hermitian row Gram matrix is
$\operatorname{diag}(H,H')$, by subtracting the
conjugate rows of the character table. Its determinant
is real and hence in $K$, whereas its square is
$HH'=96$. This proves the assertion. In particular
$\|\nu\|^2=8$.

For a repeated pair use the sum of its two rows,
and otherwise take one at a time. Write
$p+\sqrt3 q$ for the row or sum with multiplicity $m$,
and $a+b\sqrt3$ for its value on $\nu$. Then
\[
         \|p\|^2=6m,\qquad \|q\|^2=2m,\qquad
                          a,b\in2\Z .
\]
Indeed the sum over the two rows is over $K$, and
both vectors are integral. The indicator parity now
follows by summing the entries modulo two.
Use $m=1$ on separate $K$-rows and $m=2$ in the
quartic case. In the latter case the two evaluations
on $\nu$ coincide as they belong to $K$. Thus the
sum of the $m$ differences $\epsilon_H=y_{H'}-y_H$
is
\[
                   (a-3b)/(4\sqrt3).
\]
The two sign bounds give
\[
 (2\delta_D\pm\epsilon_D)^2+
 \sum_{H,I}(2\delta_H\pm\epsilon_H)^2\le1/3,
                    \qquad \delta_H=1/(4\sqrt3).
\]
Any nonzero sum of differences would cost at least
$(m+1)^2/(12m)$ for one sign. At $m=1$ this
already uses the full budget, but the other pair
has difference an integral multiple of
$1/(2\sqrt3)$. It would have to cancel $2\delta_H$ for that sign.
Then the opposite sign also uses its full budget on
the two supplementary positions, forcing
$2\delta_D\pm\epsilon_D=0$ for both signs. This is
impossible. Hence all supplementary differences vanish.

It follows that the sum of the $m$ entries $Q_H$
is $(a-b)/4=b/2$, an integer. On separate pairs a
nonzero entry would saturate the sum projection.
The image of the vacuum sum under $V$ would have
to be just the sum on a supplementary pair, by
the unit equation. Applying $S$ at the vacuum gives
$s=1/4$, impossible. Thus in all cases we may write
\[
         Q_H=Q_I=l/2,\qquad l=0,1,-1 .
\]
Let $A,B$ be the indicator evaluations at four and
twelve respectively. Both are even. The unit, sum
and cost equations give
\begin{align*}
 &Q_D=1-l-A/4-B/12\in\tfrac16\Z,\\
 &Q_D^2+l^2/2+A^2/8+B^2/72\le1,\\
 &D y_D^2+D'y_{D'}^2+3l^2+A^2/4+B^2/12=8 .
\end{align*}

Suppose $n\ge6$. Since $D=6(1+u^n)>16000$,
\[
 |Q_D|\le 1/\sqrt6-2\delta_D+2\sqrt{8/D}<1/6 .
\]
Thus $Q_D=0$. The sum bound leaves just
$(l,A,B)=(0,2,6),(1,0,0)$. In the first case $V$
takes the vacuum sum to the sum of the two static
labels. This would give $s=1/3$ on applying $S$.
In the second case project $\nu$ onto the rational
dimension plane and call the projection $z$.
It has squared length five by the cost equation,
and unit coordinate zero. With $d,d'$ the two
dimension rows, write
\[
              d=6(d/D+d'/D')+\lambda z.
\]
Indeed the first term is perpendicular to $z$,
has unit entry one and squared length six. Thus
$\lambda\in K$ and $\lambda^2=6u^n/5$, impossible
because $n$ is even and $6/5$ is not a square in $K$.

Finally $n=2$ and $D=24u$. Then $\epsilon_D$ is
a multiple of $1/(2\sqrt3)$ by the same parity
argument on the two integral coefficient vectors
of the dimension row, of squared lengths $24,8$.
Since $|\epsilon_D|\le1/\sqrt6-2\delta_D<.12$,
it vanishes. The dimension cost is $24Q_D^2$.
Substitution of $l=0,\pm1$, $A=0,\pm2$ and
$B=0,\pm2,\pm4,\pm6,\pm8$ gives only
$(l,A,B)=(0,0,8)$. By equality in the sum bound
\[
          V(e_P+e_{P'})=\tfrac13(e_P+e_{P'})
                                   +\tfrac43 e_{12}.
\]
After applying $S$ at the four-label this gives
$1/2=1/6+(4/3)S_{4,12}$, so $4S_{4,12}=1$.
But $D/12=2u$ is even, contradicting
\eqref{eq:sphcentral}. This proves
Theorem~\ref{thm:putwelve}.\hfill$\square$%

\section{The dimension plane and three pairs at eight}
\label{sec:pueight}

\begin{theorem}\label{thm:pueight}
Under the hypotheses of Theorem~\ref{thm:putwelve} the
dimension field must be $\Q(\sqrt5)$.
\end{theorem}

We first give a height estimate independent of the small
discriminant. It makes the last, and potentially largest,
index effective without producing a list of fusion rings.

\subsection{A rational projection}

\begin{lemma}\label{lem:puplane}
Let $d,d'$ be the two dimension rows in the simple
commutative quadratic problem, in a positive realization.
Write $D=\|d\|^2$, $s=1/D+1/D'$, $D/D'=u^n$ and
$T_n=u^n+u^{-n}$. Let
\[
        P=d^td/D+(d')^td'/D'
\]
be the projection onto their span. Take a positive
integer $L$ clearing $P$ and put
\[
 U=Ls,\quad u_i=LP_{0i},\quad B_i^*=LP_{ii},\qquad
 h_i=U B_i^*-u_i^2 .
\]
For every nonidentity basis element,
\begin{equation}\label{eq:puplane}
  h_i>0,\qquad
  U d_i=u_i+\sqrt{h_i u^n},\qquad
              d_i\mid L B_i^* .
\end{equation}
Moreover, omitting the identity in the three sums,
\[
 \sum u_i^2=U(L-U),\quad
 \sum h_i=UL,\quad \sum u_i\sqrt{h_i}=0,\qquad
 T_n\le (U^2L^4+2L^2)^2+2 .
\]
\end{lemma}

\begin{proof}
The two rows are orthogonal and $|d_i'|<d_i$ for
$i\ne0$ by simplicity and trivial grading. The Gram
minor gives $h_i=L^2(d_i-d_i')^2/(DD')$, hence the
positive square root in \eqref{eq:puplane}. Clearing
denominators gives
\[
        L U d_i^2-2L u_i d_i+L B_i^*=h_i D .
\]
Now $d_i\mid D$ by \cite[Theorem~1.1]{BSP}.
The three sums follow from $P^2=P$, $\Tr P=2$
and $Pd^t=d^t$. In particular $B_i^*<L$, since
$B_i^*=L$ would force $u_i=0$ and $h_i=UL$.
Also $0<U<L$, and we can choose $i\ne0$ with
$u_i\ne0$. At this position
\[
    U^2 N(d_i)=u_i^2-h_i+u_i\sqrt{(T_n-2)h_i}.
\]
Use $|N(d_i)|\le (L B_i^*)^2$ and
$|u_i|\sqrt{h_i}\ge1$ to conclude.
\end{proof}

\subsection{Parameters at discriminant eight}

We use Theorem~\ref{thm:sphgold} and the notation
of Section~\ref{sec:putwelve}. Here
$u=(1+\sqrt2)^2$, $B_j=1,2$ for even, odd $j$
respectively, and
\[
 P_j=x_j+\sqrt2\,y_j,\qquad P_j^2=B_j u^j,\qquad
 C_j=2x_j/B_j,\qquad T_j+2=B_j C_j^2 .
\]
Thus $v_2(C_j)=1$. Write $H=aP_h$, $I=bP_i$,
$1\le h\le i<n$, with $a\le b$ in case of equality
of indices. We have $4/B_j\mid k$ for each pair
$F=kP_j$, by the different. The static algebra
has signed discriminant $\Delta$ with $1$ denoting
the split case. The supplementary algebra is either
$K^2$, or, only if $H=I$, a quartic field over
$\Q$ containing $K=\Q(\sqrt2)$. In the former case
\[
                  2B_n B_h B_i f g|\Delta|
                        \quad\text{is a square}.
\]
In the latter it may also be twice a square, by the
regular discriminant and the quadratic subfield of
a cyclic quartic. Use $\Delta=1$ at $f<g$. At equal
length $f\le9$ the row-difference bound
$|\Delta|\mid 2f$, $|\Delta|\le f$, with divisibility
by $f$ in the imaginary case, leaves besides $1$
only $8,-4,-8$ at eight, apart from the two fours
already excluded. With no other nonreal pair one
can omit $-4$ at eight since $8/4$ is not square.
For a rational row of valuation one at $p=3,5$,
the single partner must be the other rational row,
since both primes are inert in $K$. In particular
$p^2\mid f+g$. This excludes two fives.

It follows that $x=1-1/f-1/g\ge5/8$. To see this
use $fg$ square or twice square at distinct lengths.
Write $v=C_h/a$, $w=C_i/b$ as before. We have
$R_1=2$, $R_2=9/8$, $R_3=50/49$. Hence
\eqref{eq:putwelve} gives $h\le2$. If $i\ge2$
it gives $x\le\sqrt{(2+9/8+50/49)/8}<.721$,
so $g\le 40$. At index one the multiplier is at
least six, since four exhausts the difference bound.
For $i=1$ maximize
\[
            v+w+\sqrt{\tfrac98(1/8-(v^2+w^2)/2)}
\]
separately at $(a,b)=(6,6),(6,8),(8,8)$,
using monotonicity for the variable masses below
$1/4$. This gives $x\le19/24$. Thus $f\le9$ in all
cases and $g\le120$ if $f\ge5$. Also each of $v,w$
is at least $1/83$. Indeed the other mass together
with $s$ is at most
\[
 \max\left\{\tfrac13+\sqrt{\tfrac98(1/8-1/18)},
                  \sqrt{(9/8+50/49)/8}\right\}<5/8-1/83 .
\]
For the first term use monotonicity up to $1/3$.
In particular $a\le83 C_h$ and $b\le83 C_i$.

\subsection{Two projection tests}

For $F=kP_j$ of mass $w_F$ use the following
normalizations, writing $Y_F=\chi_F(\nu)/F$:
\[
 d_F=\sqrt2(1/F'-1/F),\quad Q_F=Y_F+Y_{F'},\quad
 e_F=\sqrt2(Y_{F'}-Y_F),\quad
 R_F^*=F Y_F^2+F'Y_{F'}^2.
\]
On a fiber in a quartic field the two evaluations
at $F$ coincide, since the entries of $V$ in question
are over $K$. Denote the static evaluations by
$A,B$ in order, and use their common mean $\bar A$
in both positions for the sum projection at a
nonsplit static algebra. Put $z=A/f+B/g$ and
$m_0=2(A^2/f^2+B^2/g^2)$ with this averaging in
$m_0$ only. The unit and norm equations and the
sum and difference projections of \cite[\S14]{R7} give
\begin{align}
 \sum Q_F &=1-z, &
 \sum R_F^*&=\sigma-A^2/f-B^2/g, \label{eq:eightcost}\\
 \sum Q_F^2 &\le1-m_0, &
 \sum(2d_F\pm e_F)^2&\le1. \label{eq:eightsign}
\end{align}
Here $\sigma$ is eight less the number of nonreal
characters. The two substitutions in the last
inequality are the projections of $2S\pm V$ on
the vacuum difference at discriminant eight.
We also use $\sum d_F^2\le1/4$.

For clarity, the integral inputs to these tests are
as follows. Write $p+\sqrt2 q$ for the sum of $m$
rows at $F$, with $m=2$ for a quartic field and
$m=1$ otherwise. Then
\[
 \|p\|^2=mkx_j/2,\qquad \|q\|^2=mkx_j/4,\qquad
 (p,q)=mky_j/2,\qquad p_0=m,\quad q_0=0.
\]
Use $(p,\nu)\equiv\|p\|^2\bmod2$ and the analogous
parity on $q$, then Cauchy on the last seven positions.
The calculation permits the weaker bounds
$|(p,\nu)-m|^2\le7m^2(kx_j/2-1)$ and
$|(q,\nu)|^2\le7m^2 kx_j/4$. At dyadic valuation
$3/2$ we have $Q_F=w_F$ by isolation and the block
moment. Indeed the different already uses this
valuation, also in a quartic extension by the tower
formula. At rational static rows use one at odd
length, and an even integer at even length. At
$-4,-8$ the evaluation is a rational even integer,
and at $8$ use $A,B=l\pm\sqrt2 t$, with $l,t$
even from the two coefficient norms $4,2$.
These assertions follow by the same parity test
or by reduction on dual pairs. The difference
projection on the last two entries gives $|t|\le2$.

Two ways of using the tests will be helpful. If
the indicators are fixed except at $I,D$, put
$r=w+s$, $Y=1-z-Q_H$, $J=\sigma-A^2/f-B^2/g-R_H^*$.
For $P_0\ge1/D+1/I$ require
\begin{align}
     Y^2&\le Jr,\qquad m_0+Q_H^2+Y^2/2\le1, \notag\\
 2r\pm Y&\le\sqrt{1-(2d_H\pm e_H)^2}
                 +4P_0+2\sqrt{JP_0}. \label{eq:eightloss}
\end{align}
This is Cauchy as in \eqref{eq:goldloss}. With only
$D$ left, write $J_D=J-R_I^*$, $Q=Y-Q_I$,
$V_D=sJ_D-Q^2$. Then $2B_n V_D$ is a rational
square since $V_D=(D Y_D-D'Y_{D'})^2/(DD')$.
Furthermore
\begin{equation}\label{eq:eightvariance}
 \frac{|2s\pm Q|}{\sqrt{R_n}}\le
 \sqrt{\frac{1-(2d_H\pm e_H)^2-(2d_I\pm e_I)^2}{2}}
                 +2\sqrt{\frac{V_D}{T_n+2}} .
\end{equation}
Indeed $d_D=\sqrt2 s/\sqrt{R_n}$ and
$|e_D-d_D Q/s|^2=8V_D/(T_n+2)$.

\subsection{Divisibility and progressions}

For fixed $H,I,f,g$ put $L=\operatorname{lcm}(a,b,f,g)$,
$U=Ls$. This $L$ clears the projection of
Lemma~\ref{lem:puplane}. Indeed subtract all the
other projections from the identity. At a moving
fiber use the relative trace into $\Z[\sqrt2]$ first,
and then $\Tr(P_j'\Z[\sqrt2])\subset B_j\Z$.
The static case is immediate. By divisibility of
every codegree into $D$,
\[
 L\mid k_D=LC_n/U,\qquad U\mid C_n,\quad 4\nmid U .
\]
At even $n$ require $k_D/a$ even for odd $h$, and
similarly for $b$. In addition to \eqref{eq:putwelve}
with $R_n$ replaced by $R_{i+1}$ we can use
\[
              2s^2+d_H^2+d_I^2\le1/4+8/L^2 .
\]
This follows from $2s^2-d_D^2=8/(B_n k_D^2)$.

Use the unit moments of Section~\ref{sec:golden}.
For $p_0(t)=p_1(t)=1$, $p_{j+1}(t)=tp_j(t)-p_{j-1}(t)$,
these are
\begin{equation}\label{eq:eightunit}
  U p_j(T_n)+L v p_j(T_h)+L w p_j(T_i)+L/f+L/g
                     \equiv0\bmod L,\qquad 2\le j\le6 .
\end{equation}
The first congruence fixes $T_n$ modulo
$L/\gcd(L,U)$, so the others may be tested immediately.
The simultaneous conditions on $n$ are just arithmetic
progressions. For an odd prime power $p^a\mid U$ require
$u^n=-1$ modulo $p^a$, so $n$ is half the order
modulo that order. The order divides
$p^{a-1}(p-(2/p))$ with the Legendre symbol, and one
may test $u^l=1\bmod p^a$ by $T_l=2\bmod p^{2a}$
since $u^{-l}-1=-u^{-l}(u^l-1)$. At two use the
period $2^a$ modulo $2^a$. For a prescribed residue of
$T_n$ use $T_{j+1}=6T_j-T_{j-1}$ through one period.
Intersect with the parity restriction on $n$.

\subsection{Bounding the two outer ranges}

We give the details of the finite arithmetic in
\rankfile{checks/pueight.py}{\nolinkurl{checks/pueight.py}}, including the inputs to
each projection. There are two ranges in which
one small column will decide the issue.

\paragraph{Large second index.}
For $i\ge8$ use $r=1-1/f-1/g-v$,
\[
       2r^2\le(R_8+R_9)(1/4-d_H^2),
      \qquad P_0=1/T_8
\]
in \eqref{eq:eightloss}, since $1/I\le w/T_i$ and
similarly for $D$. For $4\le i\le7$ use the progressions
just described with the full range of $b$. In
\eqref{eq:eightloss} take $P_0=w/T_i+s/T_{n_0}$, where
$n_0$ is the least possible $n>i$, decreased to
$24$ if larger. Check also \eqref{eq:putwelve} at $n_0$.
Here $h=1$ uses both energy bounds. Indeed at $h=2$
we would have $8x^2\le R_2+R_4+R_5$, forcing
$(f,g)=(4,8)$. By Cauchy--Schwarz,
\[
 (5a-48)^2\le8(R_i+R_{i+1})(a^2-256).
\]
Using $i=4$ on the right gives $25<a<29$, hence
$a=28$ since $4\mid a$. At $i\ge5$ this fails already
with $R_5+R_6$. At $i=4$, substituting $w=34/b$,
$s=23/56-w$ and $R_5$ for $R_n$ in \eqref{eq:putwelve}
gives $163<b<168$, hence $b=164$. But then $L=2296$ and
\[
 2s^2+d_H^2+d_I^2-\tfrac14=\frac{97}{2635808}>\frac8{L^2}.
\]

The counts before the progression test, after it, and after choosing
the indicators on $H,f,g$ and testing \eqref{eq:eightloss}
are
\[
\begin{array}{c|rrr}
 i&\text{data}&\text{progressions nonempty}&\text{with indicators}\\\hline
 4&541&0&0\\
 5&1920&15&49\\
 6&3140&3&0\\
 7&11181&50&154
\end{array}
\]
Here the data include the parity and the algebra choices.
With the eight records for $i\ge8$, all entries have
$f=4$, $e_H=0$, and the following values:
\[
\begin{array}{c|c|c|l}
 a&g&Q_H&(A,B)\\\hline
 6&8&1/3&(2,0),(2,2),(0,4)\\
 6&9&1/3&(2,1)\\
 8&8&0&(2,4)\\
 8&8&1/2&(0,4),(2,0)\\
 8&8&1&(0,0)\\
 10&8&1/5&(2,2)\\
 12&8&0&(2,4)
\end{array}
\]

\paragraph{Large static codegree.}
Suppose $g\ge2000$, so $f=4$, $h=i=1$. We have
$s\ge1/12-1/g$, $D+D'=sB_n k_D^2\ge s g^2$, hence
$1/D\le25/g^2$. The bound on $2s^2+d_H^2+d_I^2$
with $s\ge.749-v-w$ gives just
$(a,b)=(6,6),(6,8),(6,10),(8,8)$.
For any of the indicator choices at $H,I,4$ put
\[
 J_*=\sigma-R_H^*-R_I^*-A^2/4,\quad
 s_*=3/4-v-w,\qquad Y_*=1-Q_H-Q_I-A/4 .
\]
Use $J_*\ge0$ and replace $|Q|$ by its lower bound
$\max(0,|Y_*|-1/15)$ in $Q^2\le s_* J_*$ and
$Q^2+Q_H^2+Q_I^2+A^2/8\le1$, since $|B|/g<1/15$.
Finally require
\[
 |2s_*\pm Y_*|\le
 \sqrt{(1-(2d_H\pm e_H)^2-(2d_I\pm e_I)^2)/2}
                         +1/15+.017 ,
\]
using $2/g+4/D+2\sqrt{8/D}<.017$.
There are ten choices. They all have $e_H=e_I=0$.
If $A=2$ we have $(a,b)=(6,10),(8,8)$, while
$A=0$ requires $(8,8)$ with $(Q_H,Q_I)=(0,1)$
up to order or $(1/2,1/2)$.

\subsection{The four-column argument}

First, if $Q_H=1$ the sum projection is saturated,
so $V(e_P+e_{P'})=e_H+e_{H'}$. Applying $S$ at the
vacuum gives $s=v=1/4$. This is impossible in the
large static case, and in the other case gives
$w=1/8$, contradicting $b\mid k_D$ at two. The same
applies with $H,I$ exchanged.

\paragraph{Evaluation two.}
Let $A=2$ and use $U_4=4Se_4$, $Y_4=2Ve_4$ as in
Section~\ref{sec:fourblocks}. On induction $Y_4$
is integral, with sum two, and has two ones at
$P,P'$. Additional entries can only be $1,-1$
on the two static positions since moving entries
occur in pairs. This would use the whole norm and
give $s\pm(1/4-1/g)=1/2$, impossible since $s\le1/4$
for large $g$ and $s\le\sqrt{R_5/8}<1/4+1/9$
in the other range. Thus $Y_4$ restricts to the
vacuum sum.

We have $v_2(D)>2$. For large $i$ the denominator of
$s+w$ requires $v_2(k_D)\ge4$ at $g=8$ and at
least three at $g=9$, since $b\mid k_D$.
For large $g$ use $s=1/4-1/g$ or $13/60-1/g$.
If $v_2(g)\ne2$ this gives $v_2(k_D)\ge3$.
Otherwise $g=4t^2$ with $t$ odd, and the first
expression contradicts $8\mid k_D$. In the second
case the determinant requires odd $n$, giving
$v_2(D)\ge5/2$.

Consequently the source entry of $U_4$ is even.
The proof of Lemma~\ref{lem:twelvecost} applies
without a limit. Indeed at a zero entry the form
$I+V+2S$ would give $2s+Q\ge1$, whereas
\[
 2s+Q\le1/\sqrt2+4/D+2\sqrt{8/D}<1
\]
since $D>T_5$. Hence the entry is two, and
\eqref{eq:twolifts} gives two exterior twist-one
labels with signed vacuum entries of sum $1/2-s$.
If irrational they are conjugate, and their ratio
is a unit of norm one. Thus their relative
difference in absolute value is at least $1/\sqrt2$,
also for opposite signs. The difference projection
gives
\begin{equation}\label{eq:eightlifts}
 \frac18\ge (s-2/D)^2+v^2/2+w^2/R_i+(1/2-s)^2/2 .
\end{equation}
For large $i$, $w^2/R_i=(w-2/I)^2$. Put
$t=s-2/D$ and $z=w-2/I$. Then
$t+z+v>.622$, and the last term is at least
$(.499-t)^2/2$. Minimizing
$t^2+z^2+v^2/2+(.499-t)^2/2$ on this half space
gives more than $.139$. For large $g$ substitute
the two possibilities for $v,w$ and
$s_*-1/2000\le s<s_*$. Both give more than $.15$
in \eqref{eq:eightlifts}.

For rational entries each reciprocal is integral
and divisible by $2^{\lceil v_2(D)\rceil}$, by the
central congruence as in Section~\ref{sec:threefixed}.
This gives $s\ge1/4$, excluding large $g$, and
$s\ge3/8$ at $v_2(D)>3$, impossible. Only $g=9$,
$v_2(D)=3$, $a=6$ remains. Here
$s\le\sqrt{R_5(1/8-1/18)}<.265$, so both signed
entries must equal $1/8$. This gives $s=1/4$,
$w=1/18$, even $n$ and by the determinant even $i$.
The four and the Perron pair are in the same
dyadic block by the block sums of $Y_4$.
The $H$-pair is isolated, so block mass integrality
requires the $I$-pair in the four-block as well.
But the integral part $p$ of the $I$-row has
$\|p\|^2=b x_i/2=9 C_i x_i\equiv2\bmod4$.
It cannot have the same residue as a rational
row of squared length four.

\paragraph{Zero at four and large $i$.}
Here $B=4$, $g=8$, and $a=6,8$. The two rational
rows are in different dyadic blocks by
\eqref{eq:fourhalf}. Since the members of a moving
pair stay together, each block needs one of
$D,I$ for mass integrality, even allowing the
mass $1/4$ when $a=8$. At $a=6$ the pair is
isolated. The companion of eight has multiplier
of valuation four and the companion of four at
most three. Thus $D$ goes with eight and $I$ with
four by $b\mid k_D$. In $U_4$ every induction entry
outside the Perron pair is even by \eqref{eq:sphcentral}.
The four-block sum forces the source entry to be
zero modulo four, hence zero by the first moment
bound $8+2(U_4)_4$. Then a pair of entries of
absolute value at least two is needed, already
too much together with the Perron ones.

\paragraph{Zero at four and large $g$.}
Now $Q_H=Q_I=1/2$, $R_H^*+R_I^*=4$, $Q=-B/g$.
We have $s=(g-4)/(4g)$ and
\[
             v_2(k_D)=3+v_2(g)-v_2(g-4).
\]
As above $v_2(g)=2$ is impossible. If $v_2(g)=1$
the rational row needs a single partner. A totally
ramified quadratic partner over the unramified
base has codegree valuation two by the conductor,
and a quartic partner at most three. Indeed the
dyadic different exponent of an abelian quartic
field is at most eleven, by the conductor-discriminant
formula with conductor exponents at most $4,4,3$.
The dimension pair has valuation at least three,
and the only possible quartic factor has codegrees
$8(2\pm\sqrt2)$ of valuation $7/2$. Thus neither
can supply the partner. The four cannot be a
valuation-one rational partner either.

If $8\mid g$, the four and the $g$-row share a
block. Otherwise a block of the four without
$D$ would have mass one, two or three times $1/4$,
and the $g$-row cannot have integral block mass
without $D$ either. This counts a quartic fiber
in pairs since inertia acts nontrivially on $K$.
Thus $B\equiv2\bmod4$ by \eqref{eq:fourhalf}.
For odd $g$ we have $B=1$. In either case $B\ne0$,
so $\sigma=8$ by the cost. The variance requires
\[
             2 B_n g\,\big(4(g-4)-B^2\big)
                         \quad\text{a square}.
\]
At $8\mid g$, $g-4-(B/2)^2\equiv3\bmod8$, whereas
the odd part of $g$ is square. At odd $g$ we need
$g(4g-17)=t^2$, so $(8g-17)^2-16t^2=289$,
impossible for $g\ge2000$.

\subsection{The bounded calculation}

It remains to give the finite calculation at $i\le3$,
$g<2000$. Apply the same progression and indicator
tests as before, fixing this time both supplementary
indicators. Use \eqref{eq:eightsign} for the sum
bound, \eqref{eq:eightvariance} at $n_0$, the variance
square test, and the cost and unit equations
\eqref{eq:eightcost}. Counting with the indicator
choices in the last column gives
\[
\begin{array}{c|rrr}
 i&\text{data}&\text{progressions nonempty}&\text{with indicators}\\\hline
 1&860&67&173\\
 2&126&2&1\\
 3&342&5&12
\end{array}
\]
Forgetting the indicators gives $45$ records, or
$165$ with $n$ in the progressions and satisfying
Lemma~\ref{lem:puplane}.

Here are precise instructions for the last two
steps. When $n$ is odd put $e=1$, and otherwise
$e=2$. Since $\sqrt{h_i}\in K$ and the conjugate
of $\sqrt{h_i u^n}$ is negative, write
$h_i=e t_i^2$ with positive integral $t_i$.
For each record take
\[
  0<t_i\le\sqrt{UL/e},\quad |u_i|\le\sqrt{U(L-U)},
  \qquad
        d_i=\frac{u_i+t_i\sqrt e(1+\sqrt2)^n}{U}.
\]
Require positive integral coefficients of $d_i$
in the basis $1,\sqrt2$, $d_i\mid D$, and
$(u_i^2+e t_i^2)/U$ integral and strictly below $L$.
Take seven such choices in nondecreasing order of
$(t_i,u_i)$, with repetitions, using the three
sums of the lemma. The results are $12$ records
and $72$ lists counted with the records.

Write $d=p+\sqrt2\,q$, with $d_0=1$, and $D=k_D P_n$.
Grouping the lists by $n,k_D$ gives
\[
\begin{array}{c|rrrrrrr}
 n&2&2&3&3&4&6&6\\
 k_D&24&48&120&210&144&800&1008\\\hline
 \#&3&1&6&7&42&6&7
\end{array}
\]
The following argument uses only the groups
in the table and their indicator values, checked
by \rankfile{checks/pueight.py\#L640}{\texttt{local\_end}}.

For $n=2,3$ use respectively the primes $3,5$.
The two dimension positions have value $-1$ on $W$
in residue, whereas all other values are $1,u^{\pm1}$
since $h=i=1$. Neither dimension position can stand
alone by block mass. Thus the two meet, so the
prime divides $q$.
By $\|q\|^2=k_Dx_n/4$ the seven positive entries
of the quotient have squared sum $2,4,12,21$ in
the first four columns respectively. Only $21$
is possible, with entries $1,1,1,1,2,2,3$.
Here $k_D=210$, $H=I=6P_1$ and $f=g=7$.
The two rational sevens each need
one partner at seven by Proposition~\ref{li:conductor}.
They cannot meet each other by block mass, so
meet the dimension positions. Thus their difference
reduces to $\pm6q$ modulo seven, since $\sqrt2$
reduces to $\pm3$. Its squared length is fourteen,
yet the four entries with $q_i=5$ alone cost at
least sixteen.

For the last three columns the calculation gives
\[
 (H,I,g)=(8P_1,8P_1,72),\ (8P_1,8P_1,400),\
 (8P_1,56P_3,8),\quad f=4,\quad 4\mid B .
\]
The $g$-row needs the dimension pair at two by
block mass, since $8\mid g$ but $4v,4w$ are
dyadically integral. The four also lies in this
block. Otherwise all entries of $U_4$ in the block
of the four are even by \eqref{eq:sphcentral},
since $v_2(D)$ strictly exceeds the other valuations
outside the dimension pair. The off-diagonal entries
there occur in equal pairs by inertia. The block sum
four forces the diagonal entry to be zero modulo four,
hence zero by the first moment bound. Two entries of
absolute value at least two are then needed besides
the two Perron ones, impossible. Thus \eqref{eq:fourhalf}
gives $A\equiv2\bmod4$, hence $A=2$ on these lists.
The congruence still holds with nonself-dual simples,
since each dual pair contributes twice the same
square to the norm of the half-difference.

Apply the two exterior labels argument giving
\eqref{eq:eightlifts}. Indeed $s<1/4$, $v_2(D)\ge4$
and $D>4800$ suffice, since $2s+Q<1$ by the same
estimate. Rational entries would give $s\ge3/8$.
For irrational entries the right side of
\eqref{eq:eightlifts}, even with $2/D$ replaced
by $2/4800$, exceeds $.152,.155,.146$ respectively,
a contradiction. This proves
Theorem~\ref{thm:pueight}.
\hfill$\square$%

\section{An effective bound on the two static codegrees}
\label{sec:pugoldenbound}

\begin{theorem}\label{thm:pularge}
In the simple commutative rank-eight quadratic problem
with a spherical realization and exactly two rational formal
codegrees $f\le g$, we have $g<2000$.
\end{theorem}

This bound concerns codegrees counted with multiplicity.
In particular a conjugate pair of characters with rational
codegree is counted twice. We give a proof with explicit
cutoffs because the finiteness argument alone does not
supply a range for a classification.

By Theorems~\ref{thm:sphgold} and~\ref{thm:pueight} use
the positive center over $K=\Q(\sqrt5)$. Write $H,I$
for the supplementary larger members, of indices $h,i$,
with multipliers $a,b$, and $v,w$ for their respective
masses. Keep $n,s$ at $D$ and set
\[
             x=1-1/f-1/g=s+v+w .
\]
Use $(Q_J,b_J,R_J)$ of Section~\ref{sec:golden} for
each moving pair $J$, and $A,B$ for the two static
evaluations. We argue under $g\ge2000$.

\subsection{Preliminary estimates and the short pair}

First $f\le200$, so the two static rows are rational
and $fg$ is square or five times square by the
determinant. Indeed a quartic field containing $K$
has discriminant square or five times square. To
verify the bound, if $f>200$ use
\[
  s\le 2/D+\sqrt{(1-d_H^2-d_I^2)/5},\qquad
                         D>g .
\]
When both supplementary indices are at least two,
$x\le2/D+\sqrt{(1+2\cdot9/5)/5}$. At one index
one the mass is at most $1/3$ and its scaled
difference equals its mass. If this mass is at most
$1/4$, use $1/4+\sqrt{(1-1/16)(1+9/5)/5}+2/D$
when the other index is at least two. At mass $1/3$
the other index is either at least three, when
one uses $R_3=5/4$ in place of $9/5$ in this
estimate with $1/3$, or is two, when $w\le3/10$
and $d_I=5w/3$ taking $h=1$. In the latter case
substitute $w=3/10$ by monotonicity. Finally at two
indices one take $v=1/3,w=1/4$ by
Proposition~\ref{prop:shortthree}. In all cases
$x<.993$, impossible. The same bounds with both
masses at index one at most $1/4$ give $f\le60$.
Here and below we use $R_j=(T_j+2)/(T_j-2)$
when the subscript is an index.

We can omit $f=6$. At two the rational six would
require the other rational label alone as partner
since $K$ is inert. Then $(A-1)/6+(B-1)/g=0$
is impossible by parity and $B^2\le8g$.

We specify the facts used when the short pair
$(1,3)$ occurs. Write $H$ for that codegree.
Section~\ref{sec:goldthird} through \eqref{eq:gold3red}
gives
\[
 v_3(D)=1,\qquad n\ \text{odd},\qquad
         |4(1/D'-1/D)+y_{D'}-y_D|\le 2/\sqrt5 ,
\]
using Lemma~\ref{lem:goldthird} for the last inequality.
The pairing argument there applies even if both
rational rows are multiples of three. They cannot
supply either of the partners since $W$ has value
one on them. More explicitly, if the short rows
use the other supplementary pair, the block
containing $P$ would need a cancelling entry for
$\alpha_P=1$. The two remaining squares at twist
one after $2,1,1$ require just one entry $-1$
in that block if it is not already a partner
block. The conjugate short row lies in the
other short block whose sum is zero, so its entry
is zero. This proves the same central congruence.
As the Perron labels then require the short pair,
the other supplementary index cannot be odd
with $3\mid b$.

For $f=4$ there is no static multiple of three.
In this case the stronger estimate, with
$\delta_J=1/J'-1/J$, $\epsilon_J=y_{J'}-y_J$,
is
\begin{equation}\label{eq:pularge3}
     4(\delta_D+\delta_I)+\epsilon_D+\epsilon_I
                                          \le\sqrt{8/3}.
\end{equation}
Here is why no passage to a limit is needed.
Use Section~\ref{sec:goldthird} with its short
codegree denoted temporarily by $F$, in the
orientation of the three-column. In the case of
a single extra coordinate we have
$t=D/F-1\mid F$ and $t+1=U(1+t')$ with
$U=u^{n\pm1}$. Thus
\[
            N(t-U)=(N(t)-1)^2/N(D/F).
\]
Since $|N(t)|\le45$ and $k_D\ge g$, this forces
$t=U$. But then $k_D=3 C_{n\pm1}$, impossible
since $4\mid k_D$ and an even-index Lucas number
is not divisible by four. Thus there are two
extra coordinates. The projection onto $z,h,y$
and the supplementary difference in that section
gives \eqref{eq:pularge3} by Cauchy before taking
limits.

\subsection{The range of supplementary pairs}

Suppose $H\le I$ in this paragraph. The three
difference coordinates for $4S+V$ give, with
$P_0=1/H+1/I+1/D$,
\[
          4x+1-A/f-B/g\le
                 3\sqrt{3/5}+8P_0+2\sqrt{8P_0}.
\]
Since $x\ge.7495$, $A/f\le1/\sqrt2$ and
$B/g\le\sqrt{8/g}$, we have $H<2000$.
Suppose $I\ge2000$. Then
\[
 x\le v+.002+\sqrt{2(1-d_H^2)/5}.
\]
This gives $f\le16$ using $v\le1/3$ at index
one, and Cauchy with $R_h\le9/5$ otherwise.
Moreover $v\ge.16$ since
\[
 5\le4/f+4/g+4v+\sqrt{3/2}+3\sqrt{2/5}
                    +.008+\sqrt{8(.004+1/g)} .
\]
Here $A/f+Q_H\le\sqrt{3/2}$ by the sum projection.

Use the pairs below $2000$ of this mass, the
indicator choices on $H$ of Section~\ref{sec:golden},
and one at odd $f$ or even $A$ at even $f$.
Set
\[
 r=1-1/f-v,\quad Y=1-A/f-Q_H,\quad
 R=8-A^2/f-R_H,\quad M=1-2A^2/f^2-Q_H^2.
\]
Test $R,M\ge0$, $(|Y|-\sqrt{R/2000})_+^2\le
\min(rR,2M)$, where the subscript $+$ denotes the
positive part, and
\[
 |jr+Y|\le \sqrt{2(C^2-(jd_H+b_H)^2)/5}
             +.0025j+\sqrt{.0045R}
\]
for $(j,C)=(0,1),(2,2),(4,3)$.
These are the sum, cost and difference bounds
with $1/D+1/I\le.001$, using Cauchy on the two
larger members and the $g$-entry together.
The calculation in \rankfile{checks/pularge.py}{\nolinkurl{checks/pularge.py}} gives
only $f=4,A=2$ with
\[
           (h,a,Q_H,b_H)=(1,3,1/3,-1/3),
                                (1,4,1/2,-1/2).
\]
In the first case replace the last square-root
bound for the two differences by \eqref{eq:pularge3}.
This gives $11/6\le\sqrt{8/3}+.010+\sqrt{.0045\cdot8}$,
false.

We record the exclusion for $(1,4)$ for reuse.
If $f=4,A=2$ the column $2Ve_4$ has two ones at
$P,P'$, with at most two additional opposite signs
on the static labels on induction. Thus the
four-block contains $P,P'$ by the block sums,
and $3\mid n$. The two dyadic residues on
$H,H'$ at $(1,4)$ are nontrivial and distinct
on $W$. When this pair is unrepeated they must
have one partner each from $I,I'$. With
$Q_H=1/2$ the column $V(e_H+e_{H'})$ has entries
$1/2,1/2$ at $P,P'$, zero at the four and sums
one on each of the two blocks of size two.
Exactly as in Theorem~\ref{thm:goldmoving} this
exceeds its norm budget. This proves $I<2000$.

Now take the pairs in either order. Each has mass
at least $1/20$. In the absence of $(1,3)$,
the other mass plus $s$ is at most $.69$ using
$2/D+\sqrt{(1-d_H^2)/5}+v$ with $v\le1/4$
at index one, $v\le3/10$ at two and
$R_h\le5/4$ thereafter. With $H$ short we have
$D>9g$ and
\[
 11/6\le 4w+\sqrt{8w}+2/\sqrt5+
                  4/g+8/D+\sqrt{8(1/g+4/D)}
\]
by the bound at $D$ and $4/f+A/f\le3/2$. This
too gives $w>1/20$.

\subsection{The calculation with two fixed moving pairs}

There are $174$ pairs in the indicated range.
Take unordered choices, with the short pair first
if present. Put $r=1-1/f-v-w$. For a lower bound
$G$ on $g$ set
\[
 L_0=1/G,\qquad
 P_0=\min\{1/(2G),2/(G^2(r-L_0))\},
\]
omitting the second term if $r\le L_0$.
Then $1/D\le P_0$ since $D+D'=s B_n k_D^2$
and $P_n>2$. Start with $G=2000$. Use
\[
 r>0,\qquad 5(r-2L_0)_+^2+d_H^2+d_I^2\le1.
\]
Counting also $f$, including six at this step,
gives $2740$ choices.

Take the indicators on $H,I,f$ as above, omitting
six. At $H=I$ try separate $K$-pairs and a quartic
field with equal evaluations, using \eqref{eq:goldgram}.
Subtract also $Q_I,R_I,Q_I^2$ in $Y,R,M$ respectively.
Use $R,M\ge0$ and
\begin{align*}
 (|Y|-\sqrt{R L_0})_+^2&\le\min(rR,M),\\
 |jr+Y|&\le
 \sqrt{\big(C^2-(jd_H+b_H)^2-(jd_I+b_I)^2\big)/5}
       +2jP_0+jL_0+\sqrt{R(4P_0+L_0)} .
\end{align*}
In the short case bound the first radical at $j=4$
further by $2/\sqrt5$. Finally let $d,e$ be the
contributions from $H,I$ to the two left sides
of \eqref{eq:golddyad}. If $3\mid n$ require
$d=e=0$, and exclude exactly one pair of even
multiplier and index prime to three, which would
lack dyadic partners. Otherwise exclude $f=4,A=2$
and use
\[
 \big(|Y-r+d|-L_0\big)_+^2\le8L_0,\qquad
 \left||2r-d|-|e|/\sqrt5\right|
             \le 2\sqrt{8P_0}+2L_0+2P_0 .
\]
Indeed $Q_D=s-d$ and
$y_{D'}-y_D=-(1/D'-1/D)\pm e/\sqrt5$.
The calculation allows $10^{-10}$ extra on the
right of the latter bound for the rational enclosure
of the radical on the left. This gives $131$ records
including indicators.

\paragraph{From $2000$ to $999999$.}
There are $36$ distinct choices of $H,I,f,A$ and
supplementary algebra type. Take $fg$ square or five
times square, and require simultaneous valuation
one at two if either static codegree has this valuation.
At three and seven require $p^2\mid f+g$ if either
has valuation one, since these primes are inert.
For separate pairs require $5^{1+n+h+i}fg$ square.
Apply Lemma~\ref{lem:puplane} with
$L=\operatorname{lcm}(a,b,f,g)$, $U=Ls$.
This clears the projection just as in
Section~\ref{sec:pueight}, using
$\Tr(P_j'\Z[\phi])\subset B_j\Z$.
Use $n>h,i$, $k_D=LC_n/U$ even and divisible
by $L$. In particular $U\mid C_n$ and $4\nmid U$,
since the recurrences modulo four give $4\nmid F_n$
for odd $n$ and $4\nmid L_n$ for even $n$.
At even $n$ require $5\mid k_D$, with $5\mid k_D/a$
if $h$ is odd and $5\mid k_D/b$ if $i$ is odd.
Take the second moment \eqref{eq:eightunit} with
the present $T_j$, and impose $3\mid n$ at
$f=4,A=2$. When the short pair occurs require
$n$ odd and $9\nmid k_D$. The two records left
are
\[
  (h,a)=(1,3),\quad(i,b)=(3,6),\quad
  (f,g)=(8,2888),\qquad n=27,81 .
\]
Both fail the partner test at three.

\paragraph{From one million on.}
Repeat the indicator bounds on the $131$ records
at $G=10^6$. There are $83$ left. All but six
have the short pair. For the six the results are
\[
\begin{array}{c|c|c|c|r}
 (h,a)&(i,b)& f&\text{supplementary algebra}&\text{number}\\\hline
 (4,20)&(1,4)&4&K^2&1\\
 (1,4)&(1,4)&4&K^2&2\\
 (1,4)&(1,4)&4&\text{quartic}&1\\
 (2,10)&(2,10)&4&\text{quartic}&1\\
 (2,10)&(2,10)&5&\text{quartic}&1
\end{array}
\]
All fours have evaluation two. The first row has
$Q_I=1/2$, excluded above.

\subsection{A repeated small pair}

At two occurrences of $(1,4)$ the nontrivial
dyadic residues on $W$ have two positions each,
since $3\mid n$. With $K^2$ each geometric block
is a pair of split axes of valuation two. The two
characters agree modulo four by the conductor,
so the sum of the squares of their differences
is divisible by sixteen. But the sum is $2H$,
of valuation three.

In the quartic case the extension of $K$ is
unramified at five by the different. Hence the
field is biquadratic, since a cyclic quartic
containing $K$ has inertia of order four at five.
It can only be obtained by adjoining $i=\sqrt{-1}$
or $\sqrt{\pm2}$, by the discriminant support.
The latter two have different exponent three
over the unramified dyadic base. This would give
conductor exponent one on the quadratic block.
An order containing the maximal ideal in a totally
ramified quadratic field is maximal, a contradiction.
In $K(\sqrt{-1})$ the real part of the row is
integral over $\Z[\phi]$, by coprimality of the
discriminants. It has squared length $H/2$
and is orthogonal to its conjugate over $\Q$.
Its two integral coefficient vectors have squared
length two by \eqref{eq:goldgram}. The first
therefore makes a nonidentity dimension one by
orthogonality to the Perron row.

At the repeated $(2,10)$ the indicator test for
$f=5$ requires $Q_H=Q_I=1/2$. To see why this is
impossible, observe that the two positions over
each nontrivial dyadic residue of $W$ form a
union of blocks. Over the unramified base a
ramified factor here uses the entire valuation
one for the different, hence is isolated. In
the split case each valuation-one axis needs
one partner and there is at most one further
position with the required residue, since the
static labels have value one. Thus the two axes
partner each other. The dyadic moment on the
union and its translate gives $Q_H=Q_I=3/10$,
a contradiction.

In the case $f=4$ at this pair we have
$Q_H=Q_I=3/10$ and $b_H=b_I=-1/2$.
The residual cost after the two pairs and the
four is $17/5$ out of eight, so the quartic
field is real. It must be cyclic. Indeed for a
biquadratic field the only real possibility
given the support is $K(\sqrt2)$, whose different
at two is too large. At five the cyclic factor
has different exponent three and codegree valuation
one, hence conductor exponent one. It requires a
single totally ramified partner of valuation one.
We have $g=t^2$ or $5t^2$.
If $g=5t^2$ the determinant gives odd $n$, so
only $g$ can be the partner. But $3/5+1/(5t^2)$
cannot be integral at five, since $3t^2+1$
cannot vanish there. Thus $g=t^2$, $n$ is even
and $5\nmid g$, since otherwise neither $g$ nor
$D$ has valuation one.

The variance at $D$ is
\[
 V_D=(3/20-1/g)(17/5-B^2/g)-(-1/10-B/g)^2 .
\]
Here $5V_D$ is square, since
$D y_D-D'y_{D'}$ is a multiple of $\sqrt5$
over $\Q$ and $DD'$ is square. Hence
\[
       20g V_D=10g-3B^2-4B-68
\]
is an integer square. Reduction modulo five gives
$2(B-1)^2$, forcing $B\equiv1\bmod5$, then
reduction modulo $25$ forces $5\mid g$,
a contradiction.

\subsection{An explicit test on consecutive dimensions}

For the $77$ records with the short pair remove
$9\mid b$ and $3\mid b$ at odd $i$ as explained
above. At $f=5$ the argument of \eqref{eq:gtbeta}
gives $v_5(D)=1$, impossible for odd $n$.
All companions in this calculation have at most
two positions. At $f=7$ the lists have $7\nmid b$,
and $u$ has order eight at seven, so the two
Perron residues have no partners. In the cases
other than $f=4,A=2$ we also test the existence
of the rows at $H,I,f$. All characters are real.
Change the signs of the last seven coordinates
simultaneously on all rows to make $\nu$ the
all-ones vector. For each moving pair take $p,q$
from \eqref{eq:goldgram}, so their sums are
specified by $\phi^{-\lfloor j/2\rfloor}\chi_F(\nu)$.
The rational row has squared length $f$, sum $A$
and initial entry one. Make the three factors
mutually perpendicular. This is a short enumeration
of integral vectors, sorting columns with identical
prefixes as each row is added.

There remain $51$ records, one with $f=8$,
the others with $f=4,A=2$ and
\begin{equation}\label{eq:puconsecutive}
\begin{aligned}
  (i,b)={}&(1,5),(2,15),(3,7),(3,8),(3,10),(3,14),(3,16),\\
          &(6,60),(6,70),(6,80),(6,100),(6,110).
\end{aligned}
\end{equation}
We treat the latter together. Put $r=5/12-w$,
so $s=r-1/g$ and $17/300\le r<1/3$. We know
$3\mid n$, $n$ odd, $F_n=s k_D\ge r g-1$
and hence $n\ge27$. The column $2Ve_4$ restricts
to $p=e_P+e_{P'}$ since the two possible extra
signs would give $s\pm(1/4-1/g)=1/2$, impossible
on \eqref{eq:puconsecutive}.

The argument through \eqref{eq:gold3trace} in
Section~\ref{sec:goldthird} now applies exactly.
There is a pair of nonzero consecutive algebraic
integers $t,t-1$ in $K$, congruent to $-1,1$
at three, with both ratios to their conjugates
units. For $X=u^n$ and some $l=1,2$,
\[
              T=\frac{t+Xt'}{1+X}=
        \frac{1-l/4-(2-l)/g}{r-1/g}-1 .
\]
We give details of a small uniform separation
test. Write $T_0=(1-l/4)/r-1$. Then
$T_0<T<T_0+.0003$ and $0<T<13$. None of these
intervals contains an integer. For irrational $t$
write the two unit ratios as $R^a,R^b$ with
$R=-u^2$. This follows from the congruences
at three. Then $a,b,b-a$ are nonzero and
\[
             t=\frac{1-R^b}{1-R^{b-a}}.
\]
The gcd identity and strict increase of the absolute
norms of $1-R^j$ for positive $j$ give $b-a\mid b$.
Thus up to conjugation and $t\mapsto 1-t$ we have
$t=1+R^h+\cdots+R^{kh}$ with $h,k>0$.

Put $S_k=1+R^{-h}+\cdots+R^{-kh}$. The possible
values of $T$, up to $T\mapsto1-T$, are
\[
       S_k\frac{1+(-1)^{kh}u^{2kh-n}}{1+u^{-n}},
            \qquad
       S_k\frac{(-1)^{kh}u^{2kh}+u^{-n}}{1+u^{-n}}.
\]
The second requires $kh=1$, giving $1-u^2$ up
to an error below $.0001$. The first requires
$2kh-n\le1$ since $S_k\ge1-u^{-2}$. For $kh\le5$
use $S_k$ alone. For $kh>5$ replace $S_k$ by
$1/(1-R^{-h})$ at $h\le5$ and one otherwise.
For the other factor allow one or $1\pm u^j$,
$j=-9,-7,-5,-3,-1,1$. The errors are below
$.0002$ by geometric summation, also using
$2.618034$ for $u$ in this last finite calculation.
The resulting numbers and their complements to
one are at distance greater than $.002$ from
every $T_0$ on \eqref{eq:puconsecutive}.
This proves the exclusion.

\subsection{The last eight}

The remaining record has
\[
 (i,b)=(3,5),\quad f=8,\quad A=2,\quad
 Q_I=2/5,\quad b_I=-4/5,
\]
\[
 s=17/120-1/g,\quad Q_D=1/60-B/g .
\]
Here $g=8t^2$ by the determinant and the dyadic
partner test. We have $3\nmid t$ by $v_3(D)=1$
and $5\nmid t$ since $g$ is the only position
with residue one on $W$ at five apart from the
eight, isolated there. At two the two supplementary
pairs are isolated, so $3\mid n$.

We detail the small row test at this record.
The five rows, ordered $p_H,q_H,p_I,q_I$ and
the eight, are mutually perpendicular with
\[
\begin{array}{c|rrrrr}
 \text{squared length}&3&3&5&5&8\\
 \text{unit entry}&1&0&-1&1&1\\
 \text{sum}&1&1&3&5&2
\end{array}
\]
in the sign convention above. There are two
choices up to permutations of the last seven
columns. In the first the fourth coordinate
of every perpendicular vector is $-9$ times its
second. This is impossible on the signed Perron
vector by \cite[Theorem~1.1]{BSP} and $v_3(D)=1$.
For the other, take
\[
 \begin{pmatrix}
 1&1&0&0&0&0&0&-1\\
 0&0&1&1&0&0&-1&0\\
 -1&1&1&0&1&0&1&0\\
 1&0&0&1&0&1&1&1\\
 1&0&0&-1&2&0&-1&1
 \end{pmatrix}.
\]
The signed Perron row is then
\[
 (1,x,4z-x,x+1-5z,-3z,-2x+6z-4,1-z,1+x).
\]
Here $z$ is its sum, or $\chi_D(\nu)$. In
particular
\begin{equation}\label{eq:pudivtwo}
 \frac{D}{x(x+1)},\quad
 \frac{D}{3z(z-1)}\quad\text{are integral}.
\end{equation}
Indeed the two consecutive entries are coprime,
and $-3z,1-z$ are coprime as well. At three the
latter assertion follows by reducing $1-z$
on its partner at $H$ or $H'$, where the entry
is $-\phi$ or its conjugate. The first quotient
is divisible by three since the second and last
entries at the same pair are $1,-1$.

Suppose $t\ge10^6$. We have
\[
 \left|x'+16/17\right|,\ \left|z'-2/17\right|
          \le8/\sqrt g,\qquad
              |D'-120/17|\le100/g .
\]
Indeed $1/D'=s-1/D$, $D\ge s g^2/2$, and the
projection complementary to the five rows has
entry $-16/120$ between the first and second
positions. Its contributions there from $D,g$
have absolute values at most $1/\sqrt D,1/\sqrt g$
respectively. For $z$ use $Q_D$ and
$|z|/\sqrt D, |B|/\sqrt g\le1$ by the residual
cost $1/30$. These give the stated bounds.

If $|z|\ge\sqrt D/16$ the second quotient $Z$
of \eqref{eq:pudivtwo} satisfies $0<Z<86$ and
$|Z'+68/3|<.0007$ by substitution. This is
impossible since $|N(3Z+68)|\ge1$.
Otherwise $|x|\ge.12\sqrt D$ by
\[
 D=8x^2-42xz+20x+87z^2-60z+20 .
\]
The first quotient $X_0$ then satisfies
$0<X_0<70$ and $|X_0'+255/2|<.007$.
But $|N(2X_0+255)|\ge9$, again impossible.

Finally $354\le t\le10^6$ suffices. Use
$L=120t^2$ and $U=17t^2-15$ in
Lemma~\ref{lem:puplane}. Thus $n\le420$ and
$U\mid F_n$. The second unit moment further
requires $t\mid L_n$, with $L_n$ the Lucas
number. Indeed $T_n-2=L_n^2$ at odd $n$ and
$\gcd(U,t)=1$. Checking the odd multiples of
three up to $420$ gives no simultaneous solution,
finishing the proof of Theorem~\ref{thm:pularge}.
\hfill$\square$%

\section{Two effective divisibility arguments over the golden field}
\label{sec:pumoving}

\begin{theorem}\label{thm:pumoving}
Under the hypotheses of Theorem~\ref{thm:pularge}
the two supplementary pairs satisfy
\[
                        H,I<10^6 .
\]
Consequently the problem with exactly two rational
formal codegrees and a spherical realization admits
an explicit finite search.
\end{theorem}

We first give an exact version of the argument
with a five. We retain the notation
$H=aP_h,\ I=bP_i,\ D=k_D P_n$ of
Section~\ref{sec:pugoldenbound}. In this section
$H\le I$ and $f\le g$. As before $F_j,L_j$ stand
for the Fibonacci and Lucas numbers, defined also
at negative indices by the recurrence. We use
the elementary fact
\begin{equation}\label{eq:puodd}
   \gcd(F_j,L_m)\mid 2 \qquad (j\ \text{odd}).
\end{equation}
Indeed in the residue field at a common prime
we would have $(-u)^j=1$ and $(-u)^m=-1$
by Binet's formulas, with $u=\phi^2$.
For odd $j$, $v_2(F_j)$ is one at multiples
of three and zero otherwise, by the recurrence
modulo four. The same holds for $L_j$ at even
$j$.

\subsection{The multiplier in the presence of a five}

\begin{lemma}\label{lem:pufive}
Suppose $H<I$ and $g=5$. Then $n$ is even,
$h,i$ are odd and $5\nmid ab$.
If also $H=(1,a)$ with $a\in\{4,6,8\}$,
then $I<4096$.
\end{lemma}
\begin{proof}
All three moving pairs have field $K$ since
they are distinct. A five is rational or part
of a conjugate pair over $K$, by the different.
Take one of these orbits as source. Use
\eqref{eq:gtbeta} with $r=1,2$ respectively.
Its proof applies here since each companion
factor has at most two positions. In particular
$v_5(D)=1$, giving even $n$.

The source and Perron factors must accompany
one another at five. Here are the details also
when there are two rational fives. If the two
blocks differ, the size inequalities following
\eqref{eq:gtbeta} exclude $r=2$. A rational
five cannot take another rational five as
partner by reciprocal integrality. With a four,
the only possible companion sizes are then $2,2$,
excluded by the difference column in the proof
of Corollary~\ref{cor:nofive}. With two rational
fives, each requires a partner, so one of them
must accompany the Perron pair, again by this
exclusion. Use that five as source. Its column
$\beta$ has entry three there, and $-2$ on
the other five by congruence modulo five and
\eqref{eq:gtbeta}. Consequently the other five's
partner has two ones, exhausting the twist-one
bound. Pairing with the vacuum gives
$4/5=s+1/5+w_J$ by the first moment, with
$J$ that partner. This uses the whole reciprocal
mass, leaving zero at the remaining pair.
Thus two rational fives are impossible.

For either remaining source the determinant
gives $h+i$ even. If both are even, both
multipliers are divisible by five, so both
pairs have valuation one since they divide
$D$. The four entries of $\beta$ there are
nonzero by the principal congruence
$\beta_Y\equiv rD/f_Y$ at five. This contradicts
the twist-one lists in Section~\ref{sec:goldfiveblock}.
At $r=2$ it would require four even entries
among eight squares, and at $r=1$ at least
four odd entries or more than six squares.
Thus both indices are odd, and divisibility
by $D$ gives $5\nmid ab$.

Use \eqref{eq:goldprimitive}, whose proof
through the primitive twist calculation is
exact. The two units are powers of $-u$.
Indeed $1+U_Y=-k_Y$ is a unit at five on
those twists, so $U_Y$ reduces to one there,
and $u$ reduces to minus one. With the
notation of that equation,
\[
 z((-u)^j)=\sqrt5 F_j/L_j,\qquad
 \delta=\sqrt5 F_n/k_D .
\]
Hence for two integers $l,t$,
\begin{equation}\label{eq:pulucas}
                   k_D F_{l+t}=5 F_n L_l L_t ,
\end{equation}
by the addition formula. In particular $l+t\ne0$.

We now assume $h=1$ and $a\in\{4,6,8\}$,
so that $v=1/a$. Recall that $i<n$ since
the largest index occurs only at the Perron pair.
Set $L=\operatorname{lcm}(a,f,5)$,
$q=k_D/b$ and $r=1-1/f-1/5-1/a=s+w$.
Divisibility by $D$ gives $L\mid k_D$ and
$q\in\Z$, with $5\Vert q$.
The reciprocal sum and the unit coefficient
of $W+W^{-1}-T_n$ give
\begin{align}
 L_n&=q(br-F_i),\qquad q\mid\operatorname{den}(r)L_n,
                                    \label{eq:pu5bounds}\\
 (2-T_n)(1/f+1/5)&+(3-T_n)/a+(T_i-T_n)F_i/b\in\Z .
                                    \label{eq:pu5tau}
\end{align}
In particular $b\mid L F_i(T_n-T_i)$. Since $n$
is even and $i$ odd, Binet's formulas give
\[
 T_n-T_i=L_{n-i}L_{n+i}=L_n^2-5F_i^2 .
\]
At an odd prime $p\ne5$ we take
the order of $u$ in a residue field containing
$\phi$. At a prime of an odd-index Lucas number
this order is odd, and at one of an even-index
Lucas number it is even. This follows from
$u^d=(-1)^{d+1}$ at a prime of $L_d$.
A prime $p>5$ of $b$ cannot divide $F_i$,
since by \eqref{eq:pu5bounds} it would divide
$L_n$, contrary to \eqref{eq:puodd}. It must
therefore give odd order. Also $v_3(b)\le1$,
since three divides neither $F_i$ nor the two
odd-index Lucas numbers. In particular a prime
$p>5$ of $k_D$ giving even order must divide $L_n$.

Suppose $n>24$. Write $j=l+t$ in \eqref{eq:pulucas}.
For any $d>12$, Carmichael's theorem
\cite[Theorem~1]{Yabuta} gives a prime of $F_d$
at which $-u$ has order $d$, by Binet's formula.
Such a prime exceeds five since $2,3,5$ occur
already at indices $3,4,5$. Take $d=n$ if $4\mid n$
and $d=n/2$ otherwise. In both cases $u$ has
order $n$ at this prime, so it cannot divide
$L_n$ or $k_D$. As it divides $F_n$, we get
$d\mid j$ from \eqref{eq:pulucas}.

\paragraph{Equal parities of $l,t$.}
Then $n\mid j$, hence $k_D\mid 5 L_l L_t$.
If $l,t$ are even, $b$ has no prime divisor
above five and $v_2(k_D)\le2$ by the Lucas
recurrence. Thus $b\le12$ and $I<5b^2<4096$.
If both are odd, $v_2(k_D)\le4$ and $3\nmid k_D$.
No odd prime of $L_l L_t$ divides $L_n$,
so $q=5\cdot 2^v$ with $0\le v\le4$.
Let $b_o$ be the odd part of $b$. It is prime
to $5LF_i$. Reducing $T_n-T_i=L_n^2-5F_i^2$
modulo $b_o$, using $L_n\equiv-qF_i$ from
\eqref{eq:pu5bounds} and $T_n\equiv T_i$ from
\eqref{eq:pu5tau}, gives $b_o\mid(q^2-5)/5$.
As $5\Vert k_D$ and $q$ has no other odd prime
factor, we get
\[
 L_n<k_D\le 5\cdot16\cdot1279<L_{26},
\]
a contradiction.

\paragraph{Opposite parities.}
Take $l$ odd and $t$ even. Now $n=2m$ with
$m$ odd and $m\mid j$. A primitive prime of
$F_{|j|}$ divides neither $5$ nor $L_l L_t$
by \eqref{eq:puodd}, so $|j|\mid n$ by
\eqref{eq:pulucas}. Thus $|j|=m$ and $F_j=F_m$, even if $j=-m$. Hence
\[
              k_D=5 L_m L_l L_t .
\]
In particular $l>0$ by the sign of $L_l$.
At a primitive prime of $F_{2m}$, the order
of $u$ is $m$. This prime divides $L_m$
and cannot divide $q$. Thus it divides $b$,
so $u^{n-i}=1$ or $u^{n+i}=1$
by \eqref{eq:pu5tau}. Thus $m\mid i$.
It follows that $i=m$.

For $n>48$ we have $m\ge25$. If $t>6$,
a primitive prime of $F_{2t}$ divides $L_t$
and gives order $2t$ for $u$. Hence it divides
$L_n$ and $n/t$ is odd. Since $t<j\le m$
when $t>0$, this gives $t\le 2m/3$, which
holds also for $t\le6$. Thus $l\ge m/3$
if $j=m$. If $j=-m$, apply the same primitive
prime argument to $|t|=m+l$ to see that
$|t|=2m$, giving $l=m$. In either case $l\ge9$.

No odd prime of $L_m L_l$ divides $q$, since
it gives odd order, is different from three
and five, and $q\mid L L_n$. As each odd-index
Lucas number has dyadic valuation at most two,
\[
 b\ge L_m L_l/16\ge 76 L_m/16,\qquad
 w=F_m/b<.095 .
\]
On the other hand $l+|t|\ge m$ and Binet gives
\[
 s=\frac{L_{2m}}{5 L_m L_l L_t}
 \le \frac{1+\phi^{-4m}}
       {5(1-\phi^{-2m})(1-\phi^{-2l})}<.202.
\]
This contradicts $s+w=r\ge3/10$.

\paragraph{The small indices.}
For $n\le24$ take all positive odd $i<n$.
For $24<n\le48$ only $n=2i$ with $i$ odd
remains. For each even $n$ and $f=4,5$ take
$q\mid\operatorname{den}(r)L_n$ and compute
$b=(L_n/q+F_i)/r$. Require $b$ integral and
prime to five, $L\mid qb$, $25\nmid qb$ and
$b\mid L F_i(T_n-T_i)$. Of the $95$ tuples
thus obtained, $12$ satisfy \eqref{eq:pu5tau}.
In \rankfile{checks/pumoving.py}{\texttt{pumoving.py}}
the maximum of $5bF_i$ over these twelve
is $2860$. This suffices since
$I=b\sqrt5\,\phi^i<5bF_i$ for odd $i$.
\end{proof}

\subsection{The initial cutoffs}

Assume $I\ge N=10^6$. The sum of the three
difference coordinates at $4S+V$ gives
\begin{equation}\label{eq:pusumcut}
 4x+1-A/f-B/g\le3\sqrt{3/5}+8P_0+2\sqrt{8P_0},
 \qquad P_0=1/D+1/H+1/I .
\end{equation}
Use means at equal static codegrees.
The left side is at least $5/2$. At $f\ge6$
use $A/f+B/g\le1$, at five use evaluation one,
and at four use $A=0,2$, with $B/g\le1/2$
when $A=2$. Here seven has evaluation one and six beside four is impossible
by the dyadic partner test. This gives $H<4000$,
so $H<I$. Both static characters are rational
if $f\ne g$, and then $fg$ is square or five
times square. Also
\[
 x\le v+\sqrt{2(1-d_H^2)/5}+4/N<.93,
\]
using $v=d_H\le1/3$ at $h=1$ and Cauchy with
$(T_h+2)/(T_h-2)\le9/5$ otherwise.
Thus $f\le30$.

\paragraph{The four-column at large $D$.}
Write $E$ for the label of a four,
$U=4Se_E,\ Y=2Ve_E$, $p=e_P+e_{P'}$.
Recall the column rules of
Sections~\ref{sec:fourblocks} and~\ref{sec:silvercolumns}.
At $A=2$ we have $Y|_{\mathcal I}=p$ up to two
opposite signs on the static positions. Thus the
dyadic block of $E$ contains $P,P'$ and $3\mid n$.
At odd $g$ the additional signs are impossible.
When $Y|_{\mathcal I}=p$ and $v_2(D)>2$,
the proof of Lemma~\ref{lem:twelvecost} through
\eqref{eq:twolifts} applies, since
\[
 2s+Q_D\le 2/\sqrt5+4/D+2\sqrt{8/D}<1.
\]
In particular $U|_{\mathcal I}=p+2e_E$.

Suppose $(f,g,A)=(4,5,2)$. We have $v_2(D)>2$,
since otherwise each moving pair in the four-block
has reciprocal sum of valuation at least $-1$,
by $W=1$ in residue. They cannot cancel $1/4$.
Use Lemma~\ref{lem:goldlocal} with $r=1$ as in
Lemma~\ref{lem:pufive}. Thus
$s\le 3/(4\sqrt5)+2/D<.336$.
The two signed vacuum entries $q_1,q_2$ in
\eqref{eq:twolifts} have sum $1/2-s>.164$.
Their inverses are integral of the same dyadic
valuation $v_2(D)\ge3$, since the principal
congruence there makes both $Dq_i$ dyadic units.
If rational, they must therefore be $1/8,1/8$
or $1/8,1/24$ in some order. Both are impossible
since $v_5(s)=-1$ by $s=L_n/k_D$.

Otherwise the signed entries are conjugates,
and the interchange argument in the proof of
Lemma~\ref{lem:goldswap} gives
\[
                  s-2/D+|q_1-q_2|\le1/\sqrt5 .
\]
They are positive by this inequality. Their
ratio is a unit by the central character on $P'$.
Thus up to order the ratio is $u^j$ with $j>0$.
At $j\ge3$ the relative difference is at least
$2/\sqrt5$, impossible since $sD=1+u^n>19$
by $6\mid n$. At $j=1,2$ their sum is $C_j/k$
for a positive multiple $k$ of eight by the
usual integral parametrization of the two
reciprocals. This excludes $j=1$. At $j=2$,
$k=8$ fails at five and $k\ge16$ gives
$s\ge5/16$, contradicting the last inequality
with relative difference $\sqrt5/3$.

\subsection{A finite test with one known pair}

In the remaining cases the left side of
\eqref{eq:pusumcut} is at least $11/4$.
For four use $g=5$ with $A=0$ or $g\ge9$,
separating nine. For $f=5$ separate $g=5$,
then $g\ge9$. For $f\ge7$ use the sum bound,
and at six the first possible larger partner
is at least ten. Thus $H<250$ using
$P_0\le1/H+2/N$.

Use $f\le30,\ g<2000$, omitting two fours
and two sixes as in Sections~\ref{sec:putwelve}
and~\ref{sec:goldmoving}. Take the square
condition above. At distinct codegrees require
that valuation one at two occurs simultaneously,
with $(A-1)/f+(B-1)/g=0$ in that event.
At $p=3,7$ require $p^2\mid f+g$ when $f\ne g$
and either codegree has valuation one.
At equal codegrees we omit this test.

Take the choices at $H$ in Section~\ref{sec:golden}
and one at odd static codegrees, even integers
at even ones. Use means when equal, allowing
any integral sum of the indicated parity. Put
\begin{align*}
 r&=x-v,\quad Z=1-A/f-B/g-Q_H,\\
 R&=8-A^2/f-B^2/g-R_H,\quad
 M=1-2A^2/f^2-2B^2/g^2-Q_H^2 .
\end{align*}
Require $R,M\ge0$, $Z^2\le\min(rR,2M)$ and
\[
 |jr+Z|\le\sqrt{2(C^2-(jd_H+b_H)^2)/5}
                +4j/N+2\sqrt{2R/N}
\]
for the three tests of \eqref{eq:goldd},
by the same projection as in
Section~\ref{sec:pugoldenbound}.

The calculation \rankfile{checks/pumoving.py}{\nolinkurl{checks/pumoving.py}} gives
the following groups. The rows are disjoint.
The last five rows are restricted to $f=4,g>5$.
\[
\begin{array}{c|r|l}
 \text{condition}&\#&\text{additional information}\\\hline
 g=5 &24& \\
 f=5<g &10 & H=(1,3),(1,4)\\
 f\ge6 &3 & (f,g)=(8,8),(10,10)\\\hline
 H=(1,3)&562&\\
 H=(1,4)&75&Q_H=0,1/2,1\\
 H=(1,6),(2,10)&8&\\
 H=(3,6)&1&Q_H=M=0\\
 \text{others}&4&g=9,\ A=2
\end{array}
\]

\paragraph{The fives.}
With any five, $v_5(D)=1$ by \eqref{eq:gtbeta},
excluding $H=(1,3)$ by Section~\ref{sec:pugoldenbound}.
At $g=5$ the parity and divisibility conditions
of Lemma~\ref{lem:pufive} leave
$H=(1,4),(1,6),(1,8)$. In each case the lemma
gives $I<4096$.
At $f=5<g$ only $H=(1,4)$
with $g=16,20$ and $Q_H=1/2$ remains.

\paragraph{The eights and tens.}
The two lists at eight have mean evaluation three
with $H=(1,3),(1,4)$. The two-eight argument of
Section~\ref{sec:goldmoving} applies verbatim.
In particular the two eights must be in separate
blocks at two. The two other moving pairs must
have index divisible by three and multiplier
of dyadic valuation four. The two columns of
the eight accompanying $P$ then exceed the
twist-one bound. At ten the mean is four and
$H=(1,3)$. We include this record in the short
pair argument below.

\paragraph{Two distinct nontrivial residues at two.}
At $H=(1,4)$ first consider $Q_H=0$ or $1$.
Here $M=0$ forces $Q_D=Q_I=0$. But the union
of the two nontrivial residue blocks on $W$
containing $H,H'$ must have the same total
indicator ratio as reciprocal mass by
\eqref{eq:golddyad}. Its mass lies strictly
between zero and one.

Now $Q_H=1/2$. Write $C=V(e_H+e_{H'})$.
As in Section~\ref{sec:goldmoving} this has
entries $1/2$ at $P,P'$ and sums one in
each of the two blocks, zero in the others.
At $A=2$ on a four, the Perron pair accompanies
the four, so the two nontrivial blocks must
be completed by $I,I'$. Also $C_E=0$ by
symmetry. This forces $-1$ at the remaining
static position, giving squared norm at least
$5/2$ instead of two.

The remaining cases at this pair are the
five above and the four of evaluation zero
with $(g,B)=(16,6),(16,8),(20,10)$.
The block of $g$ must have a moving pair
by reciprocal integrality in all these cases.
If the Perron pair completes the two nontrivial
blocks, it has valuation two, so the remaining
pair of valuation at most two and index
divisible by three cannot cancel $1/g$ at
a five or at $g=16$. For the four with $g=20$
the two static labels are in different blocks
by \eqref{eq:fourhalf}, leaving too few pairs.
Thus $I,I'$ complete the two blocks, and
$P,P'$ must accompany $g$. At a four,
$C_E=0$ again. Indeed a nonzero entry would
give two equal nonzero integral entries of
$Y$ at $H,H'$ with two opposite entries at
$I,I'$ by the sums. This would exhaust the
norm with nothing in the source block.
Thus in every case $C$ again needs at least
$5/2$ squares.

\paragraph{Valuation one.}
For $H=(3,6)$ the same contradiction as at
$Q_H=0$ applies to the union of the two
dyadic blocks containing $H,H'$, possibly
one block. Indeed over an unramified splitting
base each needs a single partner of valuation
one. Neither static codegree has that valuation.

At $(1,6),(2,10)$ use Lemma~\ref{lem:twoexternal}.
The residues of $W$ are distinct, so the
valuation-one partners must come from $I,I'$,
since $4\mid k_D$. Use $F=H$ or $H'$ such that
$J=I$ is the larger member, and take the signed
entry $q$ of that lemma. In the eight records
$|y_{F'}|\ge1/20$ for either orientation.
As $F,F'<27$ and $|y_J|\le\sqrt{8/N}$,
\[
               |N_{K/\Q}(q)|>|y_{F'}|/(4F').
\]
But $F'/(qJ)=\chi_{F'}(\nu)/q-F'$ is integral
and nonzero. Taking norms gives
$N_{K/\Q}(J)<4\cdot500\cdot27\cdot20$,
impossible since $J'>2$ by $w<9/20$.

\paragraph{The last four records at nine.}
They have $H=(2,20),(3,5),(3,7),(3,8)$.
At $(2,20)$ we have $y_H=y_{H'}=3/10$,
so the dyadic block argument of
Section~\ref{sec:goldmoving} forces
$v_5(I)\ge1$, then $n$ even by reduction at
three, leaving the valuation-one pair $H,H'$
without its required companion at five.
At $(3,5),(3,7)$ the argument there forces
$n,i$ odd, isolating the nine at three.
At $(3,8)$ use the four-column above, since
$v_2(D)\ge3$. By principal parity
$v_2(D)>v_2(I),v_2(H)$, so $v_2(D)\ge4$.
The Perron index is divisible by three,
as is $i$ when $b$ is even by the residues
of $W$. This gives
$v_2(s+w)=1-v_2(D)\le-3$ whereas
$s+w=7/18$.

\subsection{The two consecutive divisors at a short pair}

It remains to study $H=(1,3)$ with a four or
two tens. In either case the stronger estimate
\eqref{eq:pularge3} holds. Indeed $n$ is odd,
$v_3(D)=1$ and there is no static multiple of
three by \eqref{eq:gold3red}. For the alternative
of a single extra coordinate in
Section~\ref{sec:goldthird}, the same norm
argument as in Section~\ref{sec:pugoldenbound}
applies with $k_D\ge b>\sqrt{2N/5}$.
In the notation there the nonzero norm would
be at most $46^2\cdot45/k_D^2<1$. The resulting
$k_D=3L_{n\pm1}$ is divisible neither by four
nor by five. Thus there are two extra coordinates.
In particular
\[
                 4r+Z\le\sqrt{8/3}+.0081,
\]
using $8(2/N)+2\sqrt{16/N}<.0081$.
This excludes the two tens. At a four, impose
also $3B^2\le g^2$ by \eqref{eq:gold3ratio}.
The calculation gives
\[
 \begin{array}{c|r|l}
 A&\#&g\\\hline
 0&2&16,20\\
 2&28&16,20,25,64,80,100,196 .
 \end{array}
\]

For $A=0$ both records have $B=g/2$, so the
two static labels are in distinct dyadic
blocks by \eqref{eq:fourhalf}. Each requires
a moving pair. The indices $n,i$ are both
multiples of three, so the moving pairs have
valuations three and $1+v_2(g)$ in the blocks
of the four and $g$ respectively. As in
Section~\ref{sec:goldthird}, the column $U$
needs at least two squares off induction on
twist one, by pairing with the two extra vectors
at three. If $P$ accompanies $g$, we have
$U_g=-2$ and $l+2U_I=4$, where $l=U_E$.
Thus the twist-one mass is at least
$8+l^2+2U_I^2>8+2l$, contradicting
\eqref{eq:fourY} on all twist-one labels.
If $P$ accompanies the four, divisibility
forces $g=20$ and both moving pairs have
valuation three. Thus $l=2$, $U_I$ is odd
by principal parity and $U_g=-2U_I$, again
requiring at least fourteen squares instead
of at most twelve.

Now $A=2$. The two possible opposite signs in
$Y|_{\mathcal I}$ cannot occur. Indeed the
column $Y$ is invariant at three and perpendicular
to $K_0,K_0'$ of Section~\ref{sec:goldthird},
by the argument of \eqref{eq:gold3ratio} at
the four itself. Hence its two entries one
on $P,P'$ require some support off induction.
Thus $Y|_{\mathcal I}=p$. The calculation of
$U$ through \eqref{eq:gold3trace} gives
\[
       \lambda D=1+X+t+Xt',\qquad X=u^n,\qquad
       \lambda=1-l/4-(2-l)/g,\quad l=1,2.
\]
Here $l=1$ requires $v_2(D)=v_2(g)=2$ by
principal parity at the two static labels.
Thus $J$, the denominator of $\lambda$, lies
in $\{2,10,50,98\}$.

The two nonzero consecutive divisors $t,t-1$
of $D$ have unit ratios with their conjugates
and $t\equiv-1$ modulo three. We also have
\begin{equation}\label{eq:puconsec2}
        t\equiv1\bmod 2,\qquad
        t\mid J(1+X),\qquad t-1\mid 2J(1+X).
\end{equation}
Indeed on the extra pair $L,R$ of
\eqref{eq:gold3v} the entries of $U$ are
a sign and zero, respectively. Since $E,P$
are in the same dyadic block we may evaluate
their congruence on the forgotten objects.
This gives the parity, and reducing the
trace identity after clearing its denominator
gives the other two divisibilities.

If $t$ is rational it is an integer and
$s=\lambda/(1+t)$. Thus $t\ge5$ by the two
congruences. The difference projection for
$S$ on twist one includes the signed
coordinates over $L,R$ and their disjoint
translates. Their contribution alone gives
\[
       5(t^2+(t-1)^2)(s-2/D)^2\le1 .
\]
But $\lambda\ge1/2$ and
$Ds=1+X\ge1+u^3$, so the left side is at least
$5\cdot41(1-2/(1+u^3))^2/144>1$.

For irrational $t$ use the consecutive-unit
calculation of Section~\ref{sec:goldthird}.
Up to conjugation and $t\mapsto1-t$ we have
\[
               t=1+R^h+\cdots+R^{kh},
        \qquad R=-u^2,\quad k,h>0 .
\]
Here $h$ denotes a new exponent. Both
transformations preserve the residue $-1$
modulo three, so $k\equiv1\bmod3$. The two
consecutive divisors both divide $2J(1+X)$
also after these transformations.

If $k\ge4$, take the odd $j$ among $k,k+1$.
Put $m=2h$ at odd $h$ and $m=h$ at even $h$.
The positive integer
\[
                  L_{jm}/L_m
\]
divides $(1-R^{jh})/(1-R^h)$ in $\Z[\phi]$.
For odd $h$ this follows from
$1+u^{2h}=u^h L_{2h}$. For even $h$ factor
$1-u^{2jh}$ and use the quotient of the
plus factors. In both cases the Lucas quotient
is integral since $j$ is odd. It therefore
divides $2J(1+X)$, hence $4J$ by
$1+X=P_n F_n$ and \eqref{eq:puodd}, since
$\sqrt5$ does not divide a Lucas number.
Here $j\ge5$ and $m$ is even. For $m\ge4$
or $j\ge9$ the quotient exceeds $392$ by
Binet's formula. At $m=2$ the remaining
quotients are $41,281$, neither dividing
any possible $4J$.

Finally let $k=1$. One of $t,t-1$ is a unit,
so in the original orientation it is $t$ by
\eqref{eq:puconsec2}. Thus $t=-R^{\pm h}$,
and $3\mid h$ by reduction modulo two.
At even $h$, $L_{2h}$ divides $4J$ as above,
impossible since $h\ge6$ and
$L_{12}=322$ divides none of the possibilities.
At odd $h$ use $1-u^{2h}$, divisible by $L_h$,
to obtain $L_h\mid4J$. Since $L_9=76$ and
$L_{15}>392$, only $h=3$ remains. The absolute
value of $t$ is a positive central dimension,
hence at least one. Thus $t=u^6$. At $n=3$
the trace identity gives $D<N$. Otherwise
$n\ge9$ since $n$ is odd and $3\mid n$, and
\[
 \frac{t+Xt'}{1+X}<u^{-3}+u^{-6}<.06,\qquad
                     s>\frac{1}{2(1.06)}>5/12 .
\]
This is impossible and proves
Theorem~\ref{thm:pumoving}.
\hfill$\square$%

\section{Exclusion of three moving pairs}
\label{sec:pufinal}

\begin{theorem}\label{thm:pufinal}
Let $\cC$ be a spherical fusion category of rank
eight with simple commutative Grothendieck ring
and quadratic dimension field. At least four
formal codegrees are rational, counting positions.
\end{theorem}
\begin{proof}
By Theorems~\ref{thm:golden}, \ref{thm:sphgold},
\ref{thm:putwelve} and~\ref{thm:pueight} the
remaining case has three moving pairs, field
$\Q(\sqrt5)$ and a positive realization.
Keep the notation of Sections~\ref{sec:pugoldenbound}
and~\ref{sec:pumoving}. We describe the finite
calculation in \rankfile{checks/pufinal.py}{\nolinkurl{checks/pufinal.py}}.
The order of the tests is useful. The denominator
of the dimension plane gives a short list of
spectra. The indicators determine the column
sums before any character rows are constructed.

\subsection{Two ranges for the supplementary pairs}

First suppose $4096<I<10^6$. Repeat the initial
cutoffs and the scalar test of
Section~\ref{sec:pumoving} with $N=4096$.
For clarity, $H<4000$ follows even at this
cutoff from $P_0\le3/H$. Thus the pairs
are distinct. The estimate on $x$ now gives
$x<.931$, still forcing $f\le30$. The
four-column argument at $(f,g,A)=(4,5,2)$
only uses
\[
  2/\sqrt5+4/N+2\sqrt{8/N}<1,\quad
  3/(4\sqrt5)+2/N<.336,\quad
  5/16-2/N+(3/16)\sqrt5/3>1/\sqrt5 .
\]
Thus we retain that exclusion. Using the
left side of \eqref{eq:pusumcut} at least
$11/4$ gives $H<300$. The test leaves $1880$
records, with $143$ different $H,f,g$.

We claim $w>1/100$. Otherwise put $e=1/100$.
In the scalar test use also
\[
 \begin{split}
 r-e&\le\sqrt{(1-d_H^2)/5}+2/N,\\
 |jr+Z|&\le\sqrt{(C^2-(jd_H+b_H)^2)/5}
            +j(e+2/N)+\sqrt{R(e+4/N)} .
 \end{split}
\]
This is the difference at $D$ alone, using
$Q_I$ and $2y_D$ in the error. For $H=(1,3)$,
$j=4$ use also $2/\sqrt5$ in place of the
first radical in the second line by
Lemma~\ref{lem:goldthird} and
Section~\ref{sec:pugoldenbound}. Eight records
remain. At $g=5$ they have $H=(1,4),(2,10)$,
so Lemma~\ref{lem:pufive} excludes both. The others have
$f=4,A=2,H=(1,4),Q_H=1/2$, excluded by
the column $V(e_H+e_{H'})$ as before.
This proves the claim. There are $10578$ pairs
in this range with $b<100C_i$, using
$5\mid b$ at even index and $d_I<1$.

For $I<4096$ use the $2210$ pairs in that
range, omitting a double $(1,3)$ by
Proposition~\ref{prop:shortthree}.
Take all $6326$ static choices $4\le f\le g<2000$
after the tests preceding the scalar calculation
in Section~\ref{sec:pumoving}. The square
condition at distinct static lengths applies
also at $H=I$, as in Section~\ref{sec:pugoldenbound}.
At three and seven the quartic algebra, if
present, still contains the inert field $K$,
so cannot give a totally ramified partner.
At equal lengths no test at three or seven
is needed. Use
\[
             v+w<x\le v+w+2/I+
                     \sqrt{(1-d_H^2-d_I^2)/5}.
\]
For the count below we specify the rounding.
In units of $10^{-9}$ round $x$ down, and
$v,w,1/I$ up by taking the next integer,
using the upper enclosure of $1/I$ from
Section~\ref{sec:golden}. Round the two squares
down in units of $10^{-18}$ and the radical
up as for the masses. Allow four extra units
on the lower bound for $x$. Omit
$v+w+2/I<1/10$ already on the upper estimates
since $x\ge11/20$.

\subsection{The spectra and the dimension plane}

Write $L=\operatorname{lcm}(a,b,f,g)$, $U=Ls$.
We use the conditions on $n,k_D$ of
Section~\ref{sec:pugoldenbound}, imposing the
determinant parity at this step only if both
$H\ne I$ and $f\ne g$. Use the height of
Lemma~\ref{lem:puplane}. Before the index test,
require $U>0$ and
\[
                 L^2(d_H^2+d_I^2)+5U^2\le L^2+20 ,
\]
by $d_D^2=5s^2-20/(B_n k_D^2)$.
The index column below counts also the second
unit moment of \eqref{eq:eightunit}. The last
column uses the moments through the fifth and
the exact difference bound $\sum d_F^2\le1$.
\[
\begin{array}{r|rrrr}
 I& H,I,f,g &\text{energy}& \text{indices}&
             \text{spectra}\\\hline
 <4096&1053117&964468&1336&1167\\
 4096<I<10^6&1512654&1134027&318&290
\end{array}
\]
Here $I$ is irrational so that no boundary
value is lost. A spectrum specifies
$(H,I,f,g,n,k_D)$.

At each spectrum apply Lemma~\ref{lem:puplane}.
Put $e=1$ at odd $n$ and $5$ at even $n$.
For a nonidentity column write $x_j=u_j$ in
the notation of that lemma. Then
\[
 h_j=e y_j^2,\qquad
 d_j=(x_j+y_j\sqrt e\,\phi^n)/U,\quad y_j\in\Z_{>0}.
\]
Indeed $\sqrt{h_j}\in K$ and $\sqrt{h_j}\phi^n$
has negative norm by the equation for the two
roots. Use $x_j^2+e y_j^2<UL$ divisible by $U$,
$x_j^2\le U(L-U)$, $d_j>1$, $\Tr d_j>0$,
$d_j\in\Z[\phi]$ and $d_j\mid D$.
Both signs of $x_j$ must occur by the identities
\begin{equation}\label{eq:pufinaldim}
     \sum x_j^2=U(L-U),\qquad
     e\sum y_j^2=UL,\qquad
     \sum x_j y_j=0 .
\end{equation}
At $237$ spectra there are individual choices
of both signs. We defer solving the three
equations until we have tested the indicators.

\subsection{The exact indicator test}

Use three types, numbered in the order $K^2$,
real quartic and imaginary quartic, for the
supplementary moving algebra. The latter two
require $H=I$. Let $t$ be the discriminant of
the static algebra. By the determinant and
the discriminant classes of a quartic field
containing $K$ we have
\[
                t=1,5,-4,-20 .
\]
Indeed only the absolute square classes one
and five are available. At type one require
$5^{1+n+h+i}fg|t|$ square. At $t\ne1$ require
$f=g$ and $|t|\mid f$. For $t=5$ this follows
from the different. For $t<0$ the difference
of the two rows is $\sqrt t$ times an integral
vector supported on dual pairs with opposite
entries, of squared length $2f$ before dividing
by $\sqrt t$.

At $t=1$ take the static choices of the scalar
test with the two evaluations separately,
including the dyadic equation at valuation one
also for equal lengths. At $A=2,f=4$ require
$3\mid n$ as in Section~\ref{sec:pumoving}.
At $t<0$ the two evaluations coincide. At
$t=5$ take $A,B=l\pm b_0\sqrt5$ with integral
$l,b_0$, since the sum of the two rows has
squared length $2f$ and hence even pairing
with $\nu$. We can take $b_0\ge0$.
At odd length both evaluations are one.
Use their mean in the sum projection for
a nonsplit static algebra.

For each supplementary moving pair use
\eqref{eq:goldgram} with the fiber size
one or two. At a quartic field the two
evaluations over a given codegree agree,
since $V_{P,Y}$ lies in $K$ by the second
insertion formula. Thus we have exact costs
even at these pairs. The sum of the $Q_F$
is $1-A/f-B/g$. The sum of the $R_F$ is
$\sigma-A^2/f-B^2/g$ by Parseval, where
$\sigma$ is eight less the number of nonreal
characters. This determines $Q_D,R_D$ once
the supplementary choices are made.
For $b_D$ take both rational solutions of
\[
        (b_D-d_D Q_D/s)^2=
                     20(sR_D-Q_D^2)/(T_n+2)
\]
by expanding the definitions. By duality
$\chi_D(\nu)^2\equiv D\equiv0\bmod2$. Since two
is inert, $\chi_D(\nu)\in 2\Z[\phi]$.
Require this divisibility, the two dyadic identities \eqref{eq:golddyad}, and the sum and
difference projections of Section~\ref{sec:golden}.
As in \eqref{eq:goldloss}, the \rankfile{checks/pufinal.py}{implementation}
tests the difference inequalities also with
one or two pairs left, using the sum of the
upper bounds on the larger reciprocals in
the error. This gives $239$ indicator records
at $48$ choices of spectrum and moving type.

\subsection{Completing the character rows}

Solve \eqref{eq:pufinaldim} up to column
permutations, joining sums of three terms to
sums of four. Counting once per spectrum
before using the indicator records gives
$2935$ lists. Test $\nu_0=1$, with $\sigma$
nonzero entries, all signs, and the prescribed
pairing with the dimension row. Sort the
entries on equal dimensions. There are
$2259$ choices including the records.
The only remaining negative $t$ is $-4$
at $f=8$ and moving type two. This would
give just one dual pair, so the row-difference
calculation above would require $8=4l^2$.

Use the following integral rows in the
orthogonal complement of the two coefficients
of the dimension row.
\begin{itemize}
\item For each supplementary moving factor
use the two rows in \eqref{eq:goldgram}.
Thus at a quartic field we construct just
the sum of the two rows over each codegree.
Their unit coefficients and pairings with
$\nu$ are specified by the normalization
there.
\item For $t=1$ use the two perpendicular
static rows of squared lengths $f,g$, initial
entry one and sums against $\nu$ equal to
$A,B$. For $t=5$ write one row as $p+\phi q$.
As at index zero in \eqref{eq:goldgram}, use
\[
       (\|p\|^2,\|q\|^2,(p,q))=(3f/5,2f/5,-f/5)
\]
and initial entries $1,0$. The pairings are
$l-b_0,2b_0$ respectively.
\end{itemize}
Rows belonging to distinct factors are
orthogonal. For each successive integral row
take entries bounded by the square root of
the remaining squared length. Test the
remaining inner products by Cauchy. The
new entries may be sorted on adjacent
identical columns of the preceding rows.
On the positions where $\nu$ vanishes,
each column so far constructed must occur
an even number of times by duality.

There are $74$ results. Eleven have a quartic
field, all of type two with
\[
          H=I=(2,15),\quad f=4,\quad g=20,
                  \quad D=60\phi^6 .
\]
The determinant makes the quartic field
discriminant square. Thus the field is
biquadratic since it is abelian. It is
unramified away from three and five by
the different at $15\phi^2$. Yet the only
real quadratic field unramified outside
these two primes is $K$ itself.

The other $63$ results give full real character
tables. Order the nonidentity columns by increasing
$(y_j,x_j)$, using the indicated sorting on ties.
For each triple in nondecreasing order require
\[
                 \sum_\chi
 \frac{\chi(X)\chi(Y)\chi(Z)}{f_\chi}\in\Z_{\ge0}.
\]
This is the unit coefficient of $XYZ$.
In fact it suffices to fix $X$ at the first
nonidentity column. Taking the pairs $(Y,Z)$
in lexicographic order, the first failure is a
nonintegral sum in $50$ cases and a negative
integer in the other $13$. This completes the proof.
\end{proof}
\section{Separated dyadic residues with two fours}
\label{sec:puseparated}

\begin{theorem}\label{thm:puseparated}
Let a simple commutative ring of rank eight have
quadratic dimension field, a spherical realization
and at least two formal codegrees four. Then the two
dimension characters have the same dyadic residue.
\end{theorem}

By Theorems~\ref{thm:sphgold} and~\ref{thm:pufinal}
work in a positive conjugate with at most one
supplementary moving pair. Use the two columns
of Section~\ref{sec:fourblocks}, including the notation
for the blocks of $A,B$ and for high rows. Here
we work at finite dimension throughout. In particular
the indicator at a Perron row cannot be dropped from
the block sums. We shall use its \emph{difference}
from the reciprocal formal codegree to bound denominators.

\subsection{A bound from a single block}

Suppose $P,P'$ are separated. A block consisting of
a single four and a single Perron row is impossible,
by the argument of \cite[\S16]{R7}. Indeed, writing
$y_D=\chi_D(\nu)/D$, it gives $y_D-1/D=\pm1/4$,
so $D<140$ by $|y_D|\le\sqrt{8/D}$. But two would
split and
\[
 D\ge (u^n-1)\sqrt c,\qquad c\equiv1\bmod8 .
\]
For $c\ge41$ use $u>4\sqrt c$ from the Pell equation,
and at $17,33$ use $u=33+8\sqrt{17},23+4\sqrt{33}$
respectively. Thus the column calculation applies.
At least one Perron row shares a four-residue,
so two splits in any event.

Let $T=T_n$, $s=1/D+1/D'$ as before. Then
\[
 D=(1+u^n)/s,\qquad c s^2(T-2)\le T+2,\qquad
 s\le1/4,\quad s<243/1000\ \text{unless }T=66.
\]
For the last two bounds use $T\ge4\sqrt c$ and
$T_2=4354$ at seventeen. On a four-block containing
one Perron row and otherwise only static rows $i$
(including its four), the block formula reads
\begin{equation}\label{eq:pusepshift}
 y_D-1/D=t=\sum_i(1-b_i)/f_i,\qquad b_i=\chi_i(\nu),
\end{equation}
taking the conjugate of the right side if required.
The shift $t$ is nonzero. Otherwise $\chi_D(\nu)=1$,
whereas its dyadic residue is that of $b_A$ or $b_B$,
which is even. In any case $|t|<3/\sqrt D$.

Suppose first all supplementary rows are static.
Take $L$ their least common multiple, including the
fours, $U=Ls$ and $m=N(D)/L^2$. As in \cite[(16.1)]{R7} we have
\begin{equation}\label{eq:pusepscale}
    L\mid T-2,\qquad T+2=mU^2,\qquad m\in\Z_{>0}.
\end{equation}
For the first assertion write $d=b+\xi v$ with
$v$ the primitive positive integral direction of
$d-d'$ and $b$ integral, $\xi$ a quadratic integer.
Put $\lambda=d\cdot v$, $\Delta=-N(\lambda)$.
By conjugate orthogonality
$D=(\lambda^2+\Delta)/\|v\|^2$ and
$T-2=(\Tr\lambda)^2/\Delta$.
The translated vacuum is
$\mathbf1+(\Tr\lambda/\Delta)v$ by evaluation,
so $\Delta\mid\Tr\lambda$. Each $D/f_i$
belongs to $\Z+\Z\xi$ by forgetting. The coefficient
of $\xi$ in $D$ is $\Tr\lambda$, proving the assertion.
The other two follow by $L\mid D$.

Let $L_0$ be the least common multiple in the block
of \eqref{eq:pusepshift}. If $t$ is rational, $L_0t$
is a nonzero integer. As $D>.95\,m s L^2$ we obtain
\begin{equation}\label{eq:pusepcut}
                    ms(L/L_0)^2<10 .
\end{equation}

\subsection{Placement and rationality of the shift}

On the four remaining positions after $A,B,P,P'$
write the four static codegrees as $a,b,d,e$, in
any order. Every such position in a four-block
has codegree divisible by four and at least eight.
Indeed the character fields are abelian, so any
ramification at two is wild. The different exponent
is then at least the ramification index. A factor
with codegree of valuation one would therefore be
isolated by trace duality. For unramified characters
use Section~\ref{sec:fourblocks}. Also each block has
evenly many high positions by reciprocal integrality,
since all leading units there have residue one.
Here $l=v_2(D)$ is integral as two splits.

We record the details needed from the column
calculation. In \rankfile{checks/puseparated.py}{\nolinkurl{checks/puseparated.py}} the
function \rankfile{checks/puseparated.py\#L12}{\texttt{shapes}} takes the separated
columns of \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}} after the
common exclusion of Section~\ref{sec:fourblocks}.
Impose the even counts of high positions and,
at $l=2$, high status throughout the four-blocks.
There are $71$ ordered placements with the conventions
of that calculation. The following are direct checks
on them.
\begin{enumerate}
\item Among the four positions each column pair
occurs at most twice. Either two or four positions
are high. In the former case the two high entries
are $+-$ and $-+$, $l>2$ and the two Perron rows
belong to the two four-blocks.
\item If a four-block with a Perron row has size
three, the other static row $g$ there is high,
$l>2$. If its column pair is repeated among
the four positions, the four pairs are twice
$+-$ and twice $-+$, $G=2I$, and the kernel
contains $(1,-1)$.
\item Otherwise both four-blocks have size four
and one Perron row each. At $l=2$ the two additional
rows of each block have identical column pairs,
different between the two blocks. At $l>2$
each block has one high and one other additional row.
\end{enumerate}
In particular $v_2(L)=l$, so $m$ is odd.
Since $4\mid L$, $U$ is even, with $v_2(U)=1$
if $l>2$.

For every three-label block in the second item
the shift is rational. Otherwise $g$ is repeated
on the same column pair by Galois symmetry.
The kernel identity gives equal total reciprocal
mass on the two signs, so the four entries form
two equal pairs $g,g,h,h$ of valuation $l$.
But $s=1/2-2/g-2/h$ then has valuation greater
than $1-l$, impossible.

In the third item at $l=2$ the shift is rational
by summing each character orbit. At $l>2$ the two
high characters are rational. An irrational shift
therefore requires a quadratic pair of the same
lower codegree $f$ across the two blocks. Its field
is $K$ by \eqref{eq:pusepshift}. Thus $c\mid f$
by the difference estimate and oddness of $c$,
so $f\ge68$. Since $s\le1/4$ both high codegrees
must be eight. Hence $s=1/4-2/f>.22$, $c=17$,
$f\equiv68\bmod136$, $L=2f$. For $f\ge1024$
the absolute value in \eqref{eq:pusepshift} is
at least $1/8-1/f-\sqrt{8/f}$ by evenness at eight.
This contradicts $|t|<3/\sqrt D$ since $D>.8 f^2$.
For the eight smaller values of $f$, take $U=f/2-4$
and $T_n$ from the recurrence with first trace $66$
up to Lemma~\ref{lem:puplane}. None satisfies
$L\mid T_n-2$, $U^2\mid T_n+2$. Here $L$ clears
the dimension plane projection by subtracting the
static rows and summing over their Galois orbits.
This finishes the rationality test.

\subsection{The finite lists}

Here are bounds for the generation of the four
remaining codegrees.
\begin{enumerate}
\item If $0<s<1/240$, order $a\le b\le d\le e$.
At least one of the first three is a multiple of
eight, since at $l=2$ all four would be at least
twelve. Take $a\le 4/(119/240)$, then
$b\le 3/(119/240-1/a)$ and
$d\le 2/(119/240-1/a-1/b)$. The denominators
are positive. The positive values of
$r=1/2-1/a-1/b-1/d$ in this range are at least
$1/120$ by direct calculation. Take
$1/r<e\le1/(r-1/240)$.
\item Otherwise if a three-label block occurs,
$g<512$. Indeed for $g\ge512$ we have
$1/4-1/g-\sqrt{8/g}>3/\sqrt D$ by
$D>.95\,g^2/240$. Take $L=gk$ with $k$ odd
and $k^2 s<10$ by \eqref{eq:pusepcut}.
Take another high divisor of $L$, then two
arbitrary divisors at least four.
\item With two four-label blocks we have
$s\ge1/24$, since the four entries are multiples
of four at least eight, and cannot all be eight.
At $T=66$ take divisors of $64$. Otherwise one
block contains two entries $a\le b$ with
$1/a+1/b\ge257/2000$. Thus $a=8$ or $12$,
$b\le285$. Take $L=k\operatorname{lcm}(a,b)$, $k^2s<10$,
and the other two entries dividing $L$.
\end{enumerate}

Recompute the least common multiple, test $0<s\le1/4$,
the high counts, the stated conditions at two on $U$
and that $U,L$ have no common odd prime by
\eqref{eq:pusepscale}. At $l=2$ take only
multiples of four at least eight. This gives $6267$
lists up to order. For odd $m<10/s$ take
$m(U/2)^2\equiv1\bmod L/4$ and $T=mU^2-2>16$.
There are $4277$ choices. Compute $c$ from $T^2-4$,
require $1<c\equiv1\bmod8$ and use
$c s^2(T-2)\le T+2$, leaving $99$ choices.
Place the four entries back into the $71$ patterns,
matching the high rows and requiring the lower
bound eight and divisibility by four in the
four-blocks. Test reciprocal integrality of any
block outside them containing only static entries.
Apply \eqref{eq:pusepcut} on each three-label block
with a four and a Perron row, or on both four-label
blocks in the absence of such a triple.
Only the following lists remain. Both Perron
labels share four-residues and exactly two of
the four entries are high.
\[
\begin{array}{c|rr|rr}
 (a,b,d,e)&T&c&\text{dimension lists}&\text{pairs of fours}\\\hline
 (5,5,40,40)&82&105&1&0\\
 (8,8,16,16)&66&17&4&1\\
 (8,8,16,16)&258&65&1&0\\
 (8,8,268,268)&287298&17&102&0\\
 (8,8,272,272)&4354&17&78&2
\end{array}
\]

\paragraph{The last two columns.}
Here and below use \rankfile{checks/puquadratic.py}{\nolinkurl{checks/puquadratic.py}}
to apply Lemma~\ref{lem:puplane} in an arbitrary
real quadratic field. Put
\[
             T-2=A_0 J^2,\qquad T^2-4=cZ^2
\]
with $A_0$ squarefree. Write $x_i=u_i$ in that
lemma. Taking traces shows that
$\sqrt{(T-2)h_i}$ is integral, so $h_i=A_0 v_i^2$
for $v_i$ a positive integer. Then
\begin{equation}\label{eq:pusepdim}
 d_i=(a_i+b_i\sqrt c)/2,\qquad
 U a_i=2x_i+A_0 Jv_i,\quad JU b_i=Zv_i .
\end{equation}
Take $x_i^2+A_0 v_i^2$ a multiple of $U$
strictly below $UL$. Test integrality, $a_i>0$,
$d_i>1$, $d_i\mid D$, and join seven positions
up to permutation on the three Gram sums of
Lemma~\ref{lem:puplane}.

The last column counts unordered pairs of
perpendicular integral rows of squared length four,
first coordinate one, perpendicular to both
dimensions. Require their supports to give exactly
the two distinct reductions of $d$. For this use
$\sqrt c\equiv\pm1\bmod4$ in the two embeddings,
with the signs interchanged if necessary.
In the last line the two high characters are
rational by the placements. The determinant then
requires the two eights to have absolute discriminant
in square class $cm\sim17$, which is impossible.

In the second line there is no further integral
row of squared length four perpendicular to these
four rows. Thus the eights are rational. Indeed
a quadratic pair would have discriminant of absolute
value four or eight by the difference bound and
divisibility by $16$. Its mean would be such an
integral row. The two sixteens are high, hence
rational. For clarity the unique completion,
writing the dimensions as the two numerator rows
in \eqref{eq:pusepdim} and suppressing the unit,
is
\[
\begin{array}{c|rrrrrrr}
 a_i&1&7&6&8&10&11&13\\
 b_i&1&1&2&2&2&3&3\\\hline
 4&0&-1&0&-1&0&0&1\\
 4&1&0&0&1&0&-1&0\\
 8&-1&0&0&1&-2&1&0\\
 8&0&1&2&-1&0&0&-1\\
 16&-1&-2&0&1&2&1&-2\\
 16&2&1&-2&-1&0&2&-1
\end{array}
\]
Indeed there are just two integral rows of each
required length perpendicular to the two dimension
rows and the two fours. With $D=272+64\sqrt{17}$
the unit coefficient of the cube of the first
nonidentity element would be $1/8$.

\subsection{One supplementary moving pair}

Write $H>H'$ for the pair, with mass $w$ and
index $j<n$. Write $g,h$ for the two static
codegrees besides the two fours. The four rows
of the separated table in Section~\ref{sec:fourblocks}
apply. The placement test there uses only equality
of the two column pairs at $H,H'$, divisibility by
four in the four-blocks at split two and exclusion
of high singletons. In particular $g,h$ are high
and at least eight. Put $x=s+w$. Then
\[
  1/4\le x=1/2-1/g-1/h,\qquad
  c x^2\le R_1+R_2,\quad R_i=(T_i+2)/(T_i-2).
\]
Thus $c=17$ or $33$ by $T_1>4\sqrt c$.
In particular $x<.349$, and at $33$ even
$x<.252$. At $l=2$ this forces $g=h=12$,
$c=17$. At $l>2$ we have $(g,h)=(8,8)$ or
$(8,24)$ up to order. The unequal case is
impossible by the determinant, since $B_1=17$
at seventeen and $ghB_n B_j$ must be square.
In row two of the separated table $w=1/g+1/h$
by the kernel difference, impossible at $(8,8)$.
In row one the same identity gives $s=w=1/6$.

As before $b_A=b_B=0$. Indeed $s<1/4$ since
$n\ge2$, so a positive and a negative correction
to the two ones on $P,P'$ cannot reach the pairing
$1/2$ in Section~\ref{sec:fourblocks}.
We claim $H<4096$. Otherwise
\[
 |Q_D+Q_H|\le\sqrt{2/c}+2\sqrt{8(1/D+1/H)}
              \le\sqrt{2/17}+1/8<1/2
\]
by the second indicator difference projection
and Parseval. In row one the block with $g,h$
has $z_g+z_h=5/12-t$ by \eqref{eq:pusepshift}.
These evaluations are rational since $c>12$
and the difference estimate excludes an orbit
over $K$. Hence $Q_D+Q_H=7/12+t$, impossible
by $|t|<3/\sqrt D$. In the last two rows the
half-difference congruence \eqref{eq:fourhalf}
gives $b_g,b_h\equiv2\bmod4$. Thus
$Q_D+Q_H=1-(b_g+b_h)/8$ is a half-integer.
It cannot vanish by $2(b_g^2+b_h^2)\le64$,
proving the claim.

Now $j=1$ since $H=(1+u^j)/w$ and $w<.349$.
Write $H=aP_1$ and $f=g=h$. We have $4\mid a$.
Indeed in row one $H,H'$ are high of valuation two.
In the last two rows if neither belongs to a four-block,
a three-label block with a rational eight gives
$|t|\ge1/8$ in \eqref{eq:pusepshift},
impossible since $D\ge (u^2-1)\sqrt c$.
Thus use unramifiedness in a four-block.

For the short calculation take
\[
 (c,T_1,B_1,C_1)=(17,66,17,2),\ (33,46,3,4),
 \quad a\le4096\,C_1/T_1,\quad c\mid a^2 B_1 .
\]
Use $s=1/2-2/f-C_1/a>0$ and $w=1/6$ at $f=12$.
Take $L=\operatorname{lcm}(4,f,a)$, $U=Ls$. This clears the
dimension projection since
$\Tr(P_1'\mathcal O_K)\subset B_1\Z$ by the
displayed parameters. Take $2\le n$ up to
Lemma~\ref{lem:puplane}. Require $k_D=C_n L/U$
integral, divisible by $f$ with the same dyadic
valuation and by $a$, with $B_1\mid k_D/a$
at even $n$, by $H\mid D$.
At $f=8$ require $n$ odd by the determinant on
the two rational characters and the two quadratic
factors. Use
\[
 L\mid U(T_n^i-2^i)+Lw(T_1^i-2^i)
 \quad(1\le i\le4),\qquad
 c(s^2/R_n+w^2/R_1)\le1 .
\]
The first tests follow by taking monic polynomial
combinations of \eqref{eq:eightunit}. The result of
\rankfile{checks/puseparated.py\#L198}{\texttt{move}} is $c=17$, $f=8$,
$(a,n)=(12,3),(12,5),(28,9)$.
None gives a dimension list by \eqref{eq:pusepdim}.
This proves Theorem~\ref{thm:puseparated}.
\hfill$\square$%

\section{Exclusion of two formal codegrees four}
\label{sec:pucommon}

\begin{theorem}\label{thm:pucommon}
A simple commutative rank-eight ring with
quadratic dimension field and a spherical realization
has at most one formal codegree four.
\end{theorem}

By Theorems~\ref{thm:sphgold}, \ref{thm:pufinal}
and~\ref{thm:puseparated} we can work positively
with the two Perron rows in the same block and
at most one further moving pair $H,H'$. We shall
use the six lines of the first table of
Section~\ref{sec:fourblocks}. The third line
was excluded there. The calculation will use
the order of the lines in that table, so in
particular the last line has number six.

\subsection{Completing the columns on twist one}

Let $\pi$ denote projection onto \emph{all}
twist-one labels. Write $M,N$ for $S,V$ compressed
by $\pi$, with $V=ST^2S$, and take the columns
\[
 R=4M(e_A,e_B),\qquad F=2N(e_A,e_B),
     \qquad G=R|_{A,B},\qquad J=F|_{A,B}.
\]
Here $M$ is local notation. Write $U_0$ for the
induction part of $R$, so the former slack
matrix is $8I+2G-U_0^t U_0$.

The columns of $R,F$ are integral. For $R$ this
is as before. For $F$ use the second rotation
formula with twist-one insertion $Y$,
$4V_{Y,A}=\chi_A(\nu_2^Y)$. Modulo two its
right side is the multiplicity pairing of $FY$
(the forgetful image) with
\[
             \sum_X\chi_A(X)X^2
                 \equiv\left(\sum_X\chi_A(X)X\right)^2
                 \equiv0\pmod2 .
\]
Here the rotation squares to the identity, the ring
is commutative and the element squared in the
middle is four times the character idempotent.
The same holds at $B$. The two entries of $R$
on any one row agree modulo two. Indeed by
Corollary~\ref{li:support} the central characters
$A,B$ are in the same geometric block as the
vacuum at two. Thus both entries are congruent
to $D S_{P,Y}$.

On the subspace fixed at odd primes and of trivial
upper triangular type at two the joint eigenvalues
of $M,N$ are among
\[
        (1,1),\quad(-1/2,1),\quad(0,-1),\quad(0,0)
\]
by \eqref{li:trivial}. The two source vectors
belong to this subspace by odd isolation and
rationality, and the compressions preserve it.
Hence $MN=M$, $N^2=4M^2-2M-N$ there, and
\begin{equation}\label{eq:pucommongram}
\begin{aligned}
 R^t F&=2G, & F^t F&=R^t R-2G-2J,\\
 4G&\preceq R^t R\preceq8I+2G,
      & F^t F&\preceq4I,\qquad
       4G+8J\preceq2R^tR .
\end{aligned}
\end{equation}
In particular with $q_Y=S_{P,Y}$ we have
$\sum_Y q_Y F_{Y,A}=1/2$ by $MN=M$.
If $F_A=2e_A$ we also have
\begin{equation}\label{eq:pucommonmass}
                       \sum_Y q_Y R_{Y,A}=1/2.
\end{equation}
Indeed $Ve_A=e_A$ by equality of norms, so $Se_A$
is supported on twists $\pm1$. Now
$R_A=2(I+T)Se_A$, and the formula follows by
applying $S$ and taking the vacuum entry.
We use both statements also at $B$.

\paragraph{The short calculation.}
In \rankfile{checks/pucommon.py\#L78}{\texttt{columns}} of \rankfile{checks/pucommon.py}{\nolinkurl{checks/pucommon.py}}
take $U_0$ as in Section~\ref{sec:fourblocks}.
Take the induction columns of $F$ with the same
block sums as there, squared length at most four,
equal entries $b_A/2,b_B/2$ respectively on
$P,P'$ and symmetric $J$. A single entry two in
a column must be at the source, by the block sum,
the pairing with $q$ and distinct four-residues.
Take the Gram matrix of the exterior part of $R$
between zero and the former slack. This determines
the exterior Gram matrix of $(R,F)$ by
\eqref{eq:pucommongram}. Decompose it into integral
row squares, up to permutation and change of sign,
requiring the common parity for $R$. The entries
are in $[-2,2]$ by the slack and norm bounds.

There are eight patterns after ignoring the block
locations on the four remaining positions.
All give $b_A=b_B=0$. We need the following
further information only on lines five and six.
The last column records the nonzero exterior
rows of $(R,F)$ up to sign.
\[
\begin{array}{c|c|c}
\text{line}&(F_A,F_B)&\text{exterior rows}\\\hline
5&(2e_A,2e_B)&(1,1,0,0),\ (1,-1,0,0)\\
6&(2e_A,2e_B)&(2,0,0,0)\\
6&(e_A+e_h,2e_B)&\varnothing
\end{array}
\]
In the last case $h$ is the zero row of $U_0$
among the four positions. It must belong to block
zero and have codegree four by the pairing with
$q$, impossible.

\subsection{Static scales on the five lines}

We first give bounds which also apply to the two
static positions besides the fours in the presence
of $H,H'$. We refer to a rational character by its
formal codegree when there is no ambiguity. Recall
that $b_g=\chi_g(\nu)$ is even for a rational
character of even codegree, by reducing its squared
length modulo two. Put $z_g=b_g/g$.

\paragraph{A block with a four.}
When block one contains only $B$ and $g$,
\begin{equation}\label{eq:pucommonone}
       g\equiv12\bmod16,\quad b_g=1+g/4,\quad
                            12\le g\le120 .
\end{equation}
Use dyadic integrality of $1/4+1/g$, the indicator
block sum and $b_g^2/g\le8$. When it contains
$B,g,h$ with the latter two divisible by four,
the corresponding conditions are
\begin{equation}\label{eq:pucommontwo}
\begin{gathered}
 v_2(g)=v_2(h)\ge3,\quad 1/4+1/g+1/h\in\Z_2,\qquad
            (b_g-1)/g+(b_h-1)/h=1/4,\\
 R_0=8-b_g^2/g-b_h^2/h\ge0,\qquad
                         2(z_g^2+z_h^2)\le1 .
\end{gathered}
\end{equation}
Take $g\le h$ temporarily. Cauchy--Schwarz gives
$1/4<\sqrt{16/g}$, hence $g<256$. Put
$z=1/4-(b_g-1)/g\ne0$, since $g/4$ is even.
Then $b_h=1+hz$ and $h\le(8-2z)/z^2$.
This gives $620$ ordered records in \rankfile{checks/pucommon.py\#L133}{\texttt{block}},
where the order is by $g\le h$, allowing both
orders of evaluations at equality. If all characters
are real, \eqref{eq:fourhalf} requires
$b_g,b_h\equiv2\bmod4$, leaving $320$.
We shall also use
\begin{equation}\label{eq:pucommonx}
            x=1/2-1/g-1/h\ge7/20 .
\end{equation}
Indeed if $g=8$ then $h/8\equiv5\bmod8$.
Otherwise both are at least sixteen.

\paragraph{Lines one and two.}
Write $f,g$ on second entries $-1,1$ respectively
among the four remaining positions. These are
rational characters with valuation two, and
\[
             s=1/f-1/g,\qquad w=1/2-2/f
\]
by the kernel, where $w$ denotes the total mass
of the zero rows. We have $12\le f<g$.
No zero row can belong to a four-block. Its
valuation is below two, which suffices for a
static row or an unramified moving pair. In a
ramified moving pair, equality with the valuation
of the different gives isolation. The only further
possibility below two is valuation $3/2$ with
$v_2(c)=2$. Writing $K=\Q(\sqrt d)$ with
$d\equiv3\bmod4$, $H=2(a_0+b_0\sqrt d)$ would
have both coefficients inside the parentheses odd.
Thus $w=\Tr(H)/N(H)$ would have valuation $-1$,
whereas $1/2-2/f$ is dyadically integral.
Hence \eqref{eq:pucommonone} applies.
If the zero rows are static, their codegrees are
at least five. Taking two reciprocals of sum $w$
gives only $f=12$ with $6,6$, or $f=20$ with $5,5$.

\paragraph{Line four.}
All characters are rational outside the dimension
pair. The kernel gives $8,8,8,h$ as in
Section~\ref{sec:fourblocks}. Here $h>8$ and an
eight is in block one together with $h$ and $B$.
Indeed the entries $--,+-,-+,++$ occur in
blocks $0,0,1,1$ respectively, by the block sums.
Use \eqref{eq:pucommontwo} with $g=8$.

\paragraph{Line five.}
Use $g,h$ for the two positions $-+,++$ in
block one. Thus \eqref{eq:pucommontwo} applies.
Let $w$ be the mass of the two positions $+-$,
both high. With the signs chosen in the
exterior table, let $q_+,q_-$ be the correspondingly
signed vacuum entries there. Equation
\eqref{eq:pucommonmass} on both columns gives
\[
             q_\pm=1/g\pm(w-1/4).
\]
In particular each entry is rational and nonzero,
and its absolute value is the reciprocal of an
integer of valuation $l$, by central integrality
and the principal congruence.

If the two positions are static then
$w\le 2^{1-l}$, so $l=3$ by the bound
$|q_-|\le2^{-l}$. Also $w\ge1/8+1/g$.
Thus one codegree is eight. If the other is
$k>8$ then $k\ge24$ and
$q_-=1/g+1/8-1/k>1/24$, forcing
$q_-=1/8$, $k=g$. Now $q_+=2/g-1/8$
requires $g=24$. In summary the two static
entries are $8,8$, or $8,24$ at $g=24$.

\paragraph{Line six.}
Use $g,h$ at $(0,2)$ and $0$, respectively.
These are rational, $g$ belongs to block one
and $h\ne4$, since a third four would have to
be alone. Write $w$ for the mass of the high
positions $+-$, in block zero. The second
column gives \eqref{eq:fourlastmass}, and
\eqref{eq:pucommonmass} at the first gives
the exterior entry $q$. Thus
\begin{equation}\label{eq:pucommonsix}
 \begin{gathered}
 s=1/4-3/(2g)-1/(2h),\qquad w=s+2/g,\\
             2q=1/g+1/h,\qquad gh/(g+h)\in\Z .
 \end{gathered}
\end{equation}
For the last condition use the central character
of the exterior label evaluated at $A$, which
gives the integrality of $(1/2)/q$.
If $h$ belongs to block one, use
\eqref{eq:pucommontwo}. Otherwise use
\eqref{eq:pucommonone} and $g+h\mid g^2$.
The indicator kernel identity for the second column
also gives, exactly,
\begin{equation}\label{eq:pucommonsixind}
      Q_D=1-(3z_g+z_h)/2,\qquad Q_*= (z_g-z_h)/2 ,
\end{equation}
where $Q_*$ is the total indicator mass on the
high positions $+-$.

If the high positions are static then $w\le1/4$.
Strict inequality gives $w\le1/6$, requiring
$h=5$, $g\ge30$, contrary to $g+h\mid h^2$.
Thus both high codegrees are eight, $g=h$,
and $g,h$ have valuation two since they are
below level three and divisible by four. They
cannot both belong to block one by
\eqref{eq:pucommontwo}, so use \eqref{eq:pucommonone}.

\subsection{The calculation with six rational codegrees}

Write $T=T_n$ for the trace of $u^n=D/D'$,
$L$ for the least common multiple of the six
static codegrees and $U=Ls$. We give some
details for the unit calculation, which will
also serve for a supplementary pair.
Write
\[
    T_i-2=A_i J_i^2,\qquad T_i+2=B_i C_i^2
\]
with both leading factors squarefree, and
$P_i=(1+u^i)/C_i$. Thus $P_i^2=B_i u^i$,
$N(P_i)=B_i$ and $P_i$ is integral and
primitive. In particular a pair of index $i$ has
larger member an integral multiple of $P_i$.
All odd prime factors of $A_i,B_i$ divide $c$
since $T_i^2-4$ is $c$ times a square and
the two factors have gcd dividing four.
Also $B_{2i}=1$ and $B_{2i+1}=B_1$ by taking
unit squares.

For each positive fundamental discriminant take the
smallest trace $T_1>2$ of a norm-one unit.
At $c=5,8,12,13$ the traces are $3,6,4,11$.
For $c>16$ use the convergents $p/q$ to $\sqrt c$
until their numerator reaches the current best trace,
testing $p^2-cq^2=4$ or $1$ with trace $p$ or $2p$.
This suffices since the reduced fraction of every
solution to $T^2-cZ^2=4$ approximates $\sqrt c$
to within $2/(\sqrt c Z^2)<1/(2Z^2)$.
Use the recurrence on the trace with this first
value. In the static problem $T_n\equiv2\bmod4$ by
\eqref{eq:pusepscale}, so $R_n\le2$ and
$c\le2/s^2$. We allow at least the range
through $16$ in the calculation.

Take the lists above, before the dimension tests,
using \eqref{eq:pucommontwo} without the
half-difference test. The numbers on lines
one and two together, four, five and six are
$12,7,479,7$ respectively, counting ordered
$g,h$ on line five. Use
\eqref{eq:pusepscale}, so $\gcd(L,U)$ is a
power of two. Take $T_n$ up to
Lemma~\ref{lem:puplane} with
\[
 L\mid T_n-2,\quad U\mid C_n,\quad
 k_D=L C_n/U,\quad c\mid B_n k_D^2,\quad
 v_2(B_n k_D^2)=2l,\quad c s^2\le R_n .
\]
In particular $T_n=5$ is impossible since $4\mid L$.
Take $l=2$ on lines one and two, $l=3$ on
the other lines. For $t_1,\ldots,t_4$ the four
remaining codegrees, the squarefree part of
\[
                    c B_n t_1t_2t_3t_4
\]
is one by the determinant, except possibly if
two undistinguished positions of equal codegree
$t$ form a quadratic pair. In that event this
part divides $2t$ and is at most $t$ by
the difference estimate. If it equals two
require $t\ge8$ by the discriminant.

There are $34$ spectra. Only the following two
give any dimension lists by \eqref{eq:pusepdim}.
\[
\begin{array}{c|c|rr|r}
 \text{line}&(g,h,t_3,t_4)&c&n&\#\\\hline
 6&(12,12,8,8)&145&1&5\\
 6&(76,76,8,8)&5&9&318
\end{array}
\]
At $145$ every list has some odd $b_i$ in
\eqref{eq:pusepdim}, contradicting the equality
of the Perron residues. At $76$ we use the
following observation, also needed below.
Whenever $g=h=76$, $b_g=20$ and $8 Q_*$
is integral, \eqref{eq:pucommonsixind} requires
$19\mid20-b_h$. The even integer $b_h$ has
absolute value at least eighteen, impossible by
$b_g^2+b_h^2\le8\cdot76$. For two eights,
$8Q_*$ is indeed integral by rationality of
the sum of their evaluations.

\subsection{An effective bound for the supplementary pair}

We now have $H=aP_m$, $m>0$, $w=C_m/a$
and $x=s+w$. The translated vacuum generates by
simplicity, so its Perron eigenvalue $u^n$ is
simple and exceeds $H/H'=u^m$. All characters are real since
the static positions are distinguished. We
claim $H<10000$. Suppose otherwise and put
$N_0=10000$. In the difference inequalities
\eqref{eq:fourblocks} use the exact differences
$\delta_D,\delta_H,\epsilon_D,\epsilon_H$
of Section~\ref{sec:pularge} in place of the
limiting $s,w,d,e$. Passing from a difference
of reciprocals to the corresponding sum has
error at most $2/N_0$ in each entry. Passing
from indicator differences to $Q_D,Q_H$
has total Euclidean error at most
$2\sqrt{R_0/N_0}$, with $R_0$ the remaining
Parseval bound after the two extra static
characters. We can always take $R_0=8$.

On lines one and two we have $w\ge1/3$, so
$c\le(1/3-2/N_0)^{-2}$, leaving $5,8$.
The moving pair is isolated from both four-blocks
as already shown, hence $Q_H=w$ by the block
sum on their complement. At five use
$5w\le3/\sqrt5+8/N_0+2\sqrt{8/N_0}$ and
at eight use $3w\le2/\sqrt8+4/N_0+2\sqrt{8/N_0}$,
both impossible.

On lines five and six with $g,h$ both in block
one, $x\ge7/20$ and $Q_D+Q_H=x+1/4$.
At five this gives
\[
       2\le 5x+1/4
          \le3\sqrt{2/5}+16/N_0+8/\sqrt{N_0},
\]
impossible. At other odd discriminants use
$3/5\le\sqrt{2/13}+8/\sqrt{N_0}$,
and at even discriminant use
$13/10\le1+8/N_0+8/\sqrt{N_0}$.

It remains to consider line six with $h$ outside
block one. Here $g$ satisfies \eqref{eq:pucommonone}
and $h\ge5$ with $g+h\mid g^2$. At odd $h$ take
$b_h=1$ by isolation. Otherwise $h$ is in block
zero, $4\mid h$ and $2b_h\equiv4+h\bmod8$
by \eqref{eq:fourhalf}. Put $q=Q_D$, $p=Q_H$
from \eqref{eq:pucommonsixind}. Use the two
norm projections
\[
 q^2/s+p^2/w\le R_0=8-b_g^2/g-b_h^2/h,
 \qquad q^2+p^2+2(z_g^2+z_h^2)\le1 .
\]
This gives $579$ choices in \rankfile{checks/pucommon.py\#L205}{\texttt{single\_block}},
all with $s\ge1/12$, $w\ge13/60$.
In particular $c\le40$ by the first inequality
below. For the triples of \eqref{eq:fourblocks}
impose
\[
\begin{split}
 c\big((s-2/N_0)^2+(w-2/N_0)^2\big)&\le1,\\
 \|(js+\sigma q,jw+\sigma p)\|_2
       &\le C/\sqrt c+2j\sqrt2/N_0+2\sqrt{R_0/N_0}.
\end{split}
\]
The \rankfile{checks/pucommon.py}{code} rounds each square root up to the next
multiple of $10^{-9}$. This leaves
\[
\begin{array}{c|c|c}
(g,h)&(b_g,b_h)&c\\\hline
(12,12)&(4,4)&5,8\\
(12,24)&(4,6)&5\\
(12,24)&(4,10)&5,8\\
(12,36)&(4,12)&5
\end{array}
\]
At $h=12$ the valuation-one rational rows at
three must partner one another since three is
inert, violating $9\mid g+h$.
At $h=36$ there is no partner for $g$, again by
Proposition~\ref{li:conductor}. At $h=24$ the
determinant requires $gh B_n B_m$ square,
impossible at five. At eight the valuations
of $D,H$ agree since both are high, so the
two indices have the same parity and the same
determinant obstruction applies. This proves
the claimed bound.

\subsection{The remaining calculation}

On lines one and two denote $f,g$ temporarily
by $g,h$ to treat all the cases together.
Use the possible pairs established above, including
the half-difference test in \eqref{eq:pucommontwo}.
Thus $x=1/2-1/g-1/h$. On lines one, two
and six $w$ is fixed by the pair. On line five
take $w=C_m/a<x$. Use
\[
 c\le\max(16,4/x^2),\qquad c x^2\le 2R_1,\qquad
              gh\ \text{in square class }1\ \text{or }B_1 .
\]
Indeed $c x^2\le R_1+R_2<4$ for $c>16$,
and the last test follows from the determinant.
Since $T_m=Hw-1+H'/H<Hw$ and $w<x<1/2$,
take $T_m<5000$, $aT_m\le10000 C_m$ and
$c\mid B_m a^2$. Write $\beta=v_2(B_m a^2)$.
On lines one and two require $\beta<4$.
On line five require $\beta=2v_2(g)$, and
on line six $\beta>2\max(v_2(g),v_2(h))$.
In particular $\beta$ may be odd in the last case.
For $m=1$ use $c(w^2/R_1+s^2/R_2)\le1$.
These tests give $14,40745,68$ records on lines
one and two combined, five and six, respectively.

Set $L=\operatorname{lcm}(4,g,h,a)$, $U=Ls$,
$W=Lw$. This $L$ clears the dimension projection.
Indeed $P_m^2=B_m u^m$ with $B_m$ squarefree,
so each prime of $B_m$ ramifies and the prime
ideal over it divides $P_m$. Hence
$\Tr(P_m'\mathcal O_K)\subset B_m\Z$ by the
different. Test $n>m$ up to Lemma~\ref{lem:puplane},
with $k_D=L C_n/U$ integral and
\[
\begin{gathered}
 L\mid k_D,\qquad B_m\mid k_D/a\quad(B_n=1),\qquad
 c\mid B_n k_D^2,\qquad gh B_n B_m\ \text{square},\\
 v_2(B_n k_D^2)=
 \begin{cases}4&\text{lines one and two},\\
                \beta&\text{lines five and six},
 \end{cases}\qquad
 c(s^2/R_n+w^2/R_m)\le1,\\
 L\mid U(T_n^i-2^i)+W(T_m^i-2^i)\qquad(1\le i\le4).
\end{gathered}
\]
Here use $H\mid D$ and the unit moments as in
Section~\ref{sec:puseparated}. All $19$ surviving
spectra are on line six, as follows.
\[
\begin{array}{c|r|c|l}
(g,h)&c&(m,a)&n\\\hline
 (12,12)&8&(2,24)&4,8,12\\
        &8&(4,136)&12,20,28\\
        &13&(3,40)&9,15\\
 (28,28)&8&(1,8)&3,9,15,21\\
        &8&(3,40)&15\\
 (60,15)&5&(6,80)&12,36,60\\
 (76,76)&5&(3,8)&9,27,45
\end{array}
\]
At $76$ use again the observation on $8Q_*$,
since $aQ_H$ is integral by the same trace
calculation used for the dimension projection.
For all other entries use \eqref{eq:pusepdim}.
Only $g=h=28$, $n=3$, $m=1$ survives.

\paragraph{A vanishing multiplicity.}
We have
\[
 D=560+392\sqrt2,\qquad H=16+8\sqrt2,\qquad
                    (L,U,W)=(56,10,14).
\]
There are $45$ dimension lists. Take perpendicular
integral characters of squared length four,
orthogonal to both dimension rows, with the first
reducing to the common dimension residue. This
gives $22$ choices. Adjoin integral characters of
squared length $28$, with the two respective
four-residues, testing orthogonality again.
Their block locations are forced since $g$ has
valuation two and $h=g$ cannot be in the same
block. There are six possibilities.

For the remaining projection $P^*$ of rank two,
compute $y_i=56P^*_{0i}$ and $z_i=56P^*_{ii}$.
The remaining character of squared length $H$
has entries
\[
          \frac{y_i\pm(1+\sqrt2)\sqrt{14z_i-y_i^2}}{14}
\]
by the Gram minor as in Lemma~\ref{lem:puplane},
now allowing either sign. The square roots are
integers by the trace. Test integrality and the
row inner products. This gives twelve choices.
In the order of \rankfile{checks/puquadratic.py\#L39}{\texttt{positions}} (increasing
$v_i$, then $x_i$), take the first two nonunit
basis elements $X,Y$. Retain the tables with
nonnegative unit coefficients at $X^3,X^2Y$
using the character trace formula. The two
remaining tables both have
\[
 d_X=2+\sqrt2,\quad
 \chi_H(X)=-\sqrt2,\quad
       \chi_A(X)+\chi_B(X)+\chi_g(X)+\chi_h(X)=-4 .
\]
In particular $\Tr N_X=0$, so $X$ is absent from
the forgetful image of induction of the unit.
Yet the first column on line six gives
\[
 [X:FA]=
 \frac{d_X+d_X'+\chi_H(X)+\chi_{H'}(X)}4=1
\]
by the induction transform, a contradiction.
This proves Theorem~\ref{thm:pucommon}.
\hfill$\square$%

\section{The possible columns at five}
\label{sec:pufives}

\begin{theorem}\label{thm:pufives}
In the situation of Theorem~\ref{thm:pucommon},
at most two formal codegrees equal five.
If there is one, then $v_5(D)=1$.
Take a rational five-label, or a conjugate pair
of five-labels, with sum of coordinate vectors
$a$ and $r=\|a\|^2$. In a positive conjugate
write $\beta=5Sa$, with common source entry $l$.
The entries on $P,P'$ are both $r$.
The following are necessary possibilities for
the other nonzero entries on induction.
An asterisk indicates equality in the first
moment bound on induction.
\[
\begin{array}{c|c|c|c}
r&l&\text{other entries}&\text{condition at five in }K\\\hline
1&3&\varnothing&\text{ramified}\\
1&3&-1,-1,2\ \ *&\text{ramified}\\
2&3&\varnothing&\text{ramified}\\
2&3&-2,2\ \ *&\text{ramified}\\
1&4&-1&\text{split}\\
1&4&-1,-1,1\ \ *&\\
\end{array}
\]
On the last line either another five occurs and
five splits, or the two negative entries are on
a supplementary moving pair. In particular with
six rational formal codegrees there is no five
at an inert prime five.
\end{theorem}

\subsection{A congruence for the local matrix}

We use Theorems~\ref{thm:sphgold},
\ref{thm:pufinal} and~\ref{thm:pucommon}.
Write $q_Y=S_{P,Y}$ and $p=e_P+e_{P'}$.
Four fives are impossible by the calculation of
Section~\ref{sec:highpu}, which uses just the
reciprocal sum and the five-column. With at most
three fives the only nontrivial orbit at five
has size two over $\Q(\sqrt5)$ by the different
and difference tests. We may take $r=1$ if
there are three.

The integral column $\beta=5S_5a$ has support
on twists of five-power order. It sums to $5r$
on induction. The first moment of its squared
entries is $5rl$ and their total is $25r$.
Thus for the $6-r$ remaining entries $x_i$
on induction,
\begin{equation}\label{eq:pufivebudget}
    \sum x_i=r(3-l),\qquad
    r(l-2)^2+\sum x_i^2\le9r-2r^2.
\end{equation}
This is the normalized trace bound, using
$-1/4$ on primitive fifth roots and zero on
higher orders. Equality gives only primitive
fifth roots off induction on the support and
\begin{equation}\label{eq:pufivepairing}
              \sum_{Y\in\mathcal I} q_Y\beta_Y=4r/5
\end{equation}
as in Section~\ref{sec:threefixed}, by pairing
with the vacuum column and using the first moment.

There must be one totally ramified partner in
the ordinary block of the source at five, as in
that section. Its $j$ entries in $\beta$ are
equal with sum $r(5-l)$. We have $j=1,2,4$ or
$5$ by local abelian ramification, and for $j>2$
they must all be among the $x_i$. For clarity,
the complete test is to take nondecreasing
$x_i$ from $-3$ through $3$, impose
\eqref{eq:pufivebudget} and require $j$ copies
of $r(5-l)/j$ among $r,r,x_1,\ldots,x_{6-r}$
with the stated restriction. The result, omitting
zero entries, is
\[
\begin{array}{c|c|l}
 r&l&\{x_i\ne0\}\\\hline
1&3&\varnothing,\ (-1,1),\ (-1,-1,1,1),
                 \ (-2,1,1),\ (-1,-1,2)\\
1&4&(-1),\ (-1,-1,1)\\
2&3&\varnothing,\ (-1,1),\ (-1,-1,1,1),
               \ (-1,-1,2),\ (-2,1,1),\ (-2,2)\\
2&4&(-1,-1)
\end{array}
\]
Here $l$ itself lies between zero and four
by the budget.

The source labels belong to one central block
at five by reduction of their characters on
forgotten objects. This block contains $P$ by
the nonvanishing entry there and local invariance
(Corollary~\ref{cor:localgraph}). Thus $rD/5\equiv l$ at five,
so $v_5(D)=1$. As in Section~\ref{sec:goldfiveblock},
the support of $\beta$ is precisely that block, since
on it
\[
                \beta_Y/(5q_Y)\equiv l
\]
is the reduction of a central character value.
In particular every further five is on the
support with entry congruent to $l$, by
Corollary~\ref{li:support}. An induction position
with nonzero entry has codegree of valuation one,
since no such entry is divisible by five.

For the argument we need the congruence on
the \emph{whole} local matrix column. At a label
$Y$ in the block with $5q_Y$ integral at five,
\begin{equation}\label{eq:pufivelocal}
              5S_5e_Y\equiv \frac{5q_Y}r\beta
                           \equiv\frac{\beta_Y}{rl}\beta .
\end{equation}
Indeed $5Se_Y$ reduces to $5q_Y$ times the
principal character column, and $\beta$ reduces
to $r$ times that same column. Apply $S_*^{-1}$,
integral at five as in Lemma~\ref{lem:localcolumns},
using $S_*a=a$.

\subsection{Source entry three}

Suppose first $r=2$. For the difference $d_a$ of
the source vectors, $\sqrt5 S_5d_a$ is integral
of squared mass at most two on twist one.
Its entries have the parities of $\beta$,
as in Section~\ref{sec:goldfiveblock}.
Hence both available squares are used on the
source and every $x_i$ is even. In either remaining
case the only possible partner is the Perron
pair, so five ramifies in $K$.

Take now $r=1$. The total squared mass of $\beta$
on twists of order at least $25$, if nonzero,
is at least ten by the orbit under squares.
It is a multiple of ten by the same argument.
The sum over each primitive fifth root of squares
of entries there is the same integer $h$.
Indeed project the first moment onto
$\Q(\zeta_5)$ by normalized trace, which
annihilates all higher roots, and use the
minimal polynomial of a primitive fifth root. Thus
the squared mass on twist one is $15+h$ and
either $h=2$ with no higher orders or $h=0$
with ten squares at higher orders.
In both cases there are at least eight entries
of modulus one off twist one.

If five were unramified in $K$, $5S_5 e_P$
would be integral and rational by
Lemma~\ref{lem:localcolumns}. It is congruent
to $\beta/3$ by \eqref{eq:pufivelocal}.
This costs at least $32$ squares, more than
its squared norm $25$. Thus five ramifies.
We shall also need
\begin{equation}\label{eq:pufivep}
                       S_5(p+a)=p+a .
\end{equation}
Indeed $w=S_5(p+a)$ is rational, integral away
from five and integral at five by
\eqref{eq:pufivelocal}, since $2/3+1\equiv0$.
Its squared length is three and its pairing
with $\beta$ is five. It is supported on the
central block. There is at most one entry of
modulus two in $\beta$ and the sole larger
entry is three on $a$, by the preceding masses.
Since $\beta$ is nonzero throughout the block,
$w$ uses the source and two unit entries.
Both must be on twist one. The local first
moment of $w$ is rational by Bruhat, being the
pairing of $w$ with $p+a$. Two nontrivial fifth
roots, or a single such root, cannot have rational
sum, and higher orders would need ten entries
by the local diagonals. Here twists on the
block have five-power order. Now $p+a$ is fixed
by both local unipotents, proving
\eqref{eq:pufivep}.

The difference $e_P-e_{P'}$ has the quadratic
diagonal type at five. As in
Section~\ref{sec:goldfiveblock} its image under
$\sqrt5 S_5$ has exactly two squares on twist
one. In detail it cannot project to zero there,
since the full compressed Weyl coefficient on
the difference is nonzero, and nonzero entries
occur in orbits of size at least two in the
coordinates signed by $\beta$. Its parities
are those of $5(p+a)-\beta$ by
\eqref{eq:pufivep}. Thus there must be exactly
two further odd entries at twist one, interchanged
by the local diagonals. The ten higher squares
would give ten more odd entries by parity, exceeding
the squared norm ten of the difference column. The entries
$(-1,1)$ are impossible since the two signs
cannot interchange on induction. The four-sign
pattern uses too many squares. Finally
$(-2,1,1)$ attains the bound in
\eqref{eq:pufivebudget} and is impossible. Indeed
if its codegree is $g$ and the total mass of
the zeros is $z$, \eqref{eq:pufivepairing}
requires $3/g+z=3/5$. On the negative entry
$-2g/5\equiv3$ modulo five, so $g=5$ or
$g\ge30$. The latter would need $z\ge1/2$,
which is impossible. The former would need
$z=0$, also impossible.

\subsection{Source entry four}

We give explicitly the bound just used for
the two zero positions. When static they have
combined mass at most $1/4+1/5$. For a moving
pair of index $m$ use $w\le\sqrt{R_m/c}$.
At $c\ge8$ this gives $w<1/2$ except possibly
at $(c,m)=(8,1),(12,1)$, where the positive
contribution from $P,P'$ again gives strict
inequality. At five use the estimate $w\le9/20$
of Section~\ref{sec:goldfiveblock}, which uses
only the different, the difference bound and
the exclusion of $(1,2)$ in Section~\ref{sec:golden}.

If $r=2$, the partner must be one Perron position
so five splits. The two negative entries must be
interchanged at five by the parity argument on
$d_a$, since their entries are odd. They thus
have the same static codegree $g$ with
$-g/5\equiv4$ modulo five. Equality
\eqref{eq:pufivepairing} gives $s=1/g$.
At $g=5$ four fives occur. Otherwise $g\ge30$
and the two zero positions would have mass
$3/5-3/g\ge1/2$.

For $r=1$, if the sole other entry is $-1$
then a single Perron position is required as
partner. In the last pattern of the theorem
write $w$ for the combined mass of the negative
entries and $x$ for the positive codegree outside
$P,P'$. Equation~\eqref{eq:pufivepairing} gives
\[
                 w=s+1/x,\qquad z=4/5-2w
\]
where $z$ is the mass of the zero positions.
If the negatives are static their codegrees
are five or at least thirty by the principal
congruence. They cannot both be five since
$z>0$, and at least one must be five since
$z<1/2$. In this case the two rational sources
have columns differing by five times the
difference of their coordinate vectors.
Indeed the entries at the two sources are
$4,-1$ and $-1,4$, respectively. Their differences
already account for the full squared norm $50$
by orthogonality. Each source needs its own
partner with entry one. Since there is only
one such position outside $P,P'$, one of these
partners is a single Perron position. This also proves the exclusion
of three fives and finishes the proof.
\hfill$\square$%

\section{An effective restriction on the quadratic field}
\label{sec:puhigh}

\begin{theorem}\label{thm:puhigh}
Suppose a simple commutative Grothendieck ring
of rank eight has a spherical realization and
quadratic dimension field of discriminant $c$.
If $c\ge40$ then its ring is $\mathcal J_7$,
at $c=53$.
\end{theorem}

Theorem~\ref{thm:quadraticodd} gives the odd-norm case.
For even norm work positively by Theorem~\ref{thm:sphgold}. Theorems~\ref{thm:pufinal},
\ref{thm:pucommon} and~\ref{thm:pufives} leave four
or six static positions, with at most one four
and two fives. An effective bound requires control
of both the largest rational codegree $k$ and the
dimension index. We bound $k$ by two arguments, one
using conjugate units and the other six simple
dimensions in three pairs. Section~\ref{sec:pufinite}
uses the dimension plane to bound the index and
complete the proof.

\subsection{Two conjugate fives}

We give a consequence of the calculation at five
that will apply to several fields. Write
$X=u^n=D/D'$, $s=\Tr(1/D)$,
$\delta=1/D'-1/D$, $z(Z)=(Z-1)/(Z+1)$.

\begin{lemma}\label{lem:puhighunits}
Suppose the two fives are conjugate and
$\beta$ has no further nonzero entries on
induction besides the source and $P,P'$.
Then
\[
                  5\delta=\tfrac12(z(Z)+z(V))
\]
for signed powers of $u$ other than $-1$.
If one of $Z,V$ is $1$, then $D-10\mid40$.
\end{lemma}

\begin{proof}
Five ramifies by Theorem~\ref{thm:pufives}.
The source has only $P,P'$ as possible partner,
so $p+a$ is invariant at five. Here $p=e_P+e_{P'}$
and $a$ is the sum of the two source vectors.
We can use the local argument of
Section~\ref{sec:goldfiveblock} with $r=2$.
For precision, the only change for a general
quadratic field ramified at five is that the
Perron difference can have an additional
diagonal character away from five. The local
character at five is still the quadratic
character of conductor five. The projection
of $S_*(e_P-e_{P'})$ on the principal central
block still has that local type and is fixed
by $T_5$. All vacuum entries $q_Y$ belong
to $K$ by forgetting, and their conjugates
are $S_{P',Y}$.

In detail, the part of $\beta$ on twist one is
\[
            2p+3a+2v,\qquad
            v=\varepsilon_L e_L+\varepsilon_M e_M
\]
with $L,M$ outside induction. The remaining
twists on the block are primitive fifth roots.
On each exchanged pair of signed coordinates
the difference is an eigenvector of
$\sqrt5 M_5$ of eigenvalue $\pm1$, by the
parity and first moment argument there.
The difference at $v$ is present only if its
two signed coordinates are interchanged.
Write $\Delta$ for the coefficient of this
difference in the full image of $e_P-e_{P'}$
on twist one, taking zero if absent.
The coefficients on the Perron and source
differences are $-\delta,0$.
At a primitive label $Y$ we have
$q_Y+q_Y'=-\beta_Y/5$ and
$5(q_Y-q_Y')/\beta_Y=z(U_Y)$, up to inversion,
with $U_Y=-1-\beta_Y/(5q_Y)$ of norm one.
In particular these are signed powers of $u$.

If $\Delta=0$ we can take
$z(Z)=z(V)=5\delta$ by reading a nonzero
primitive entry of the Perron difference column.
Otherwise all three difference columns occur.
As proved in Section~\ref{sec:goldfiveblock},
their primitive parts on the common roots are
orthogonal sign vectors and $\beta$ has entries
of modulus one there. Reading coordinates of
agreement and disagreement for the two columns
with nonzero coefficients gives, up to inversion,
\[
                z(Z),z(V)=5(\delta\pm\Delta).
\]
This proves the identity without any limit.

If one term is zero, $|\Delta|=\delta>0$.
The two signed entries of the vacuum column at
$v$ are conjugate, and their difference has
absolute value $\delta$. Their sum is $1/5-s$
by the first moment pairing on twist one,
since there the pairing of $\beta$ with the
vacuum column is $8/5$. Thus they are
$1/10-1/D,1/10-1/D'$. Each signed entry $q$
satisfies $2/(5q)\in\mathcal O_K$ by the central
character on $a$. Hence $4D/(D-10)$ is integral,
as required.
\end{proof}

\subsection{Four static positions}

Let $H=aP_m$ be the supplementary moving pair,
with $w=C_m/a$, and $n>m$. Put
$x=s+w=1-\sum_{i=1}^4 1/f_i$. Thus
\[
    x\ge11/60,\qquad cx^2\le R_1+R_2,\qquad
    R_i=(T_i+2)/(T_i-2).
\]
For $c\ge40$ one has $T_1\ge8$ since trace seven
gives the field of discriminant five.
Thus $R_1+R_2\le5/3+16/15$, so $c<82$ and
$f_4\le17$ in increasing order, using
$x\ge7/20-1/f_4$. Take the four lengths in
this range with the displayed bound for their
field. Exclude a five at an inert five except
possibly on the last line of Theorem~\ref{thm:pufives}.
That line, at inert five, needs a single static
codegree $g$ on the additional positive entry,
with $g/5\equiv4$ modulo five, hence $g\ge20$.

For the static algebra take the discriminant
$\Delta_0$ using the field tests given below.
Require $\Delta_0\prod f_i$ in square class one
or $B_1$ by the determinant, taking absolute
values throughout. The calculation
\rankfile{checks/puhigh.py\#L21}{\texttt{moving}} in \rankfile{checks/puhigh.py}{\nolinkurl{checks/puhigh.py}} gives
\[
     c=40,\quad T_1=38,\quad
     (f_i)=(4,5,5,8),\qquad x=9/40 .
\]
The square class is ten. We have $m=1$
since $40x^2>2R_2$. Here $H=a(10+3\sqrt{10})$,
$a$ even by the different, $w=2/a$.
The inequality
\[
        40\big(9w^2/10+360(x-w)^2/361\big)\le1
\]
gives $a=16,18,20$. Indeed $a>8$ by $w<x$
and $w\le1/16$ already gives a contradiction.
At twenty $v_5(H)>1$. At sixteen $s=1/10$,
$n$ is even and $k_D=10C_n$ has valuation two
at two, impossible at eight. Here $C_n=T_{n/2}$
and all traces are two modulo four by recurrence.

At eighteen $s=41/360$ and $v_5(H)=1/2$.
Thus Lemma~\ref{lem:puhighunits} applies.
Now $.56<5\delta<.58$ using $T_n\ge1442$.
But every nonzero $|z(Z)|$ lies between $.94$
and $1.06$ since $u+u^{-1}=38$. No mean of
two allowed values lies between $.56$ and $.58$.
This settles four static positions.

\subsection{Field tests on the static rows}

We record the tests common to the two calculations
with six static positions. They are implemented
in \rankfile{checks/pustatic.py}{\nolinkurl{checks/pustatic.py}}. Take $L=\operatorname{lcm}_i f_i$,
$U=Ls$, so \eqref{eq:pusepscale} holds. In
particular $v_p(D)=v_p(L)$ at every odd $p\mid L$
and $p\nmid U$ there, since
$T_n+2\equiv4\bmod p$. For the determinant require
\begin{equation}\label{eq:puhighdet}
                   c B_n\Delta_0\prod f_i\quad\text{square}.
\end{equation}

\paragraph{The character fields.}
For $c\ge40$, whenever \rankfile{checks/pustatic.py\#L42}{\texttt{orbits}} is used, multiplicity
above two occurs only at six, up to five copies,
or eight, up to three. At eight a cubic orbit
is impossible by ramification. At six a cubic
or quintic orbit is impossible by the different.
Indeed it could ramify only at two and three,
where tame inertia has order dividing one and
two respectively, and a character of order
three ramified at three needs conductor divisible
by nine. A quartic orbit at six was excluded in
Section~\ref{sec:highpu}.

For each quadratic pair of discriminant $d$ at
$f$ take $|d|\le f$, $|d|\mid2f$ by the row
difference. For $d<0$ take $|d|\mid f$ and
require the product of $f/|d|$ over the negative
discriminants to be square. Indeed divide the
differences by $\sqrt d$ and restrict to one
position per nontrivial dual pair of simples.
The resulting integral vectors are perpendicular
of squared lengths $f/|d|$. There are as many
vectors as positions by the dimension of the
antisymmetric subspace. The product of $|d|$
over all the pairs gives $\Delta_0$.
At two fives we take a conjugate pair exactly
when five ramifies in $K$, by
Theorem~\ref{thm:pufives}.

\paragraph{Matching at odd primes.}
At $p\mid L$ odd, let $r=v_p(L)$. Over the
unramified splitting extension make one entry
for each local factor of valuation one, weighted
by the reduction of $p$ times its reciprocal
mass. Thus a ramified quadratic contributes
one entry of weight $2p/f$ at a static pair,
and an unramified pair gives two entries of
weight $p/f$. At $r=1$ include also the
dimension pair, with combined weight
\[
             ps=-\sum_i p/f_i\pmod p .
\]
The two weights if unramified are equal since
$u^n$ reduces to one.

Match the entries in pairs of opposite weights.
Indeed each of these factors has maximal order
in projection, with dual equal to its maximal
ideal, by Proposition~\ref{li:conductor}.
For a ramified quadratic the conductor already
contains that ideal. A factor of higher valuation
cannot be a partner, since it would have to be
maximal in projection with its dual the maximal
ideal as well. A rational or ramified position
cannot match an inert position. At an inert
static pair the two residues are distinct by
the squared length $2f$ of the row difference
(using the Hermitian product). For the inert
dimension pair use $v_p(D+D')=1$ in the same way.
Thus these residues are nonrational.
The function \rankfile{checks/pustatic.py\#L77}{\texttt{odd\_test}} allows either
residue type for a split static pair.

\paragraph{Orthogonal vectors.}
For a rational row use an integral vector of
squared length $f$ starting at one. At a pair
of discriminant $d$ let $r=d$ if odd and $r=d/4$
otherwise, with $b=2,1$ respectively. Write
the row as $(x+\sqrt r\,y)/b$ with integral
vectors, starting at $b,0$ respectively, of
squared lengths $b^2 f/2,2f/|d|$, of matching
parity at $b=2$. All the vectors obtained this way
are mutually perpendicular. If working with just
the first five static rows, require that on the
plane perpendicular to them and to the unit
axis no nonunit coordinate vanish identically,
since that plane contains $d_P-d_{P'}$,
the difference of dimension rows.

\subsection{When the largest static codegree is at least 100000}

Write $a=(f_1,\ldots,f_5)$ in increasing order,
$k=f_6$, $K_0=10^5$ and
\[
 x=1-\sum_{i=1}^5 1/f_i,\qquad
 s=x-1/k,\qquad s_*=x-1/K_0,\qquad
 p_*=\frac2{K_0^2s_*}.
\]
The minimum $x$ is $1/60$. We have $1/D\le p_*$
by $N(D)\ge k^2$ and $D\ge N(D)s/2$.
Use $s^2\le1/c+4/L^2$, which follows from
$\delta^2\le 1/c$. Thus
\[
     x\le1/\sqrt{40}+1/(K_0-20),\qquad
                   c(s_*-2p_*)^2\le1 .
\]
For the first inequality use
$\sqrt{1/40+4/K_0^2}\le1/\sqrt{40}+2\sqrt{40}/K_0^2$.
These estimates bound the first five lengths,
since four reciprocals sum to at most $49/60$.
In particular $k$ is distinct from them and
its character is rational.

\paragraph{The indicator tests.}
Take the mean $b_i$ of $\chi(\nu)$ at each
fixed length, denoting the value by the same
symbol on every copy. The sum at a given length
is the multiplicity for odd length and an even
integer otherwise, with $b_4=0,2$. At even
length use the sum of squares modulo two, as
in Section~\ref{sec:threefixed}. Put
\[
 q=1-\sum b_i/f_i,\quad
 h=\sqrt{8/K_0},\quad e=h+2\sqrt{8p_*},\quad
 L_*=s_*^2+2\sum 1/f_i^2 ,
\]
summing over the first five positions.
Then $|Q_D-q|\le h$, and we use
\begin{align*}
 \sum b_i^2/f_i&\le8,\qquad 2\sum(b_i/f_i)^2\le1,\\
 q+h&\ge\max\left\{2s_*-1,-2x,3L_*-1-x,\,
             -3+4s_*+2(1-x)^2/(1-L_*)\right\}.
\end{align*}
These are Parseval, the projection on the sum
of the vacuum translates, and
Proposition~\ref{li:constant} as in
Section~\ref{sec:highpu}. For even $c$ require
\[
                 2s_*+|q|\le2/\sqrt c+e+4p_* .
\]
For odd $c$ require
\[
         |q|\le1/\sqrt c+e,\qquad
     |4s_*-\eta(2)q|\le3/\sqrt c+e+8p_* .
\]
Here $\eta$ is the character of $K$.
For the absolute value in the second condition
use the lower bound on $4s-\eta(2)Q_D$ when the
displayed expression is positive. When negative
the first condition suffices. These tests follow
by replacing the differences in the operator
bounds of \eqref{eq:fourblocks} by sums, with
errors at most $2p_*,2\sqrt{8p_*}$ respectively.

\paragraph{The last row kept symbolic.}
For each field choice above take $k=Ct^2$
with $C$ squarefree determined by
\eqref{eq:puhighdet}, trying $B_n=1,B_1$.
Use the odd matching test at $3,7,11$.
For each $p$ take $v_p(k)$ of parity $v_p(C)$
through $\max_{i\le5}v_p(f_i)+2$. Larger
valuations repeat one of these tests since
$k$ alone then has largest valuation.
Try all units in the required square class
modulo $p$ when $v_p(k)$ is one or the largest
valuation. Require nonzero leading sum
$\sum_{v_p(f)=r}p^r/f$ modulo $p$ when $r>0$,
including the last row in the sum.

Construct the five rows by the orthogonal
vector test, grouping equal partial frames up to
signs and permutations on the nonunit positions.
One may solve the linear conditions first and
complete a square in the last free variable.
The sign choices here are harmless since the
indicator vector is then tried with both signs
on each self-dual nonunit position. The involution
must be a signed permutation given by reflection
in the orthogonal complement of the imaginary
directions. Require the specified indicator
sums, with zero on non-self-duals.

On the even rows of the frame form blocks by
dyadic reduction, joining conjugate residues under
Frobenius. For each such group compute its mass
and shift
\[
      m=\sum 1/f_i,\qquad t=\sum(\chi_i(\nu)-1)/f_i .
\]
At most one group can have
\[
        |t|> h+1/K_0+\sqrt{8p_*}+p_* .
\]
Indeed it must contain $P'$ after completion
by the dyadic block identity, since this bound
allows both the last row and $P$. In the split
case Frobenius fixes the weights at the two
dimension positions, and otherwise conjugate
blocks have been joined. For $c\not\equiv1\bmod8$
count also groups with $t=0$ and $m$ nonintegral
at two towards this maximum of one. Such a group
cannot be completed by the last row alone,
which would have to be of even codegree with
evaluation one.

In \rankfile{checks/puhigh.py}{\nolinkurl{checks/puhigh.py}} all square root upper
bounds are rounded upwards in steps of $10^{-9}$.
There are $99$ prefixes, $440$ records with
discriminant and mean evaluations and $192$
records including the field choices after the
odd prime test, counting a choice just once
over the two parities. After the frame and
block tests the possibilities are as follows,
omitting evaluations.
\[
\begin{array}{c|c|l}
  a & 5x & c\\\hline
 (4,5,5,8,8)&1/2&41,44,89\\
 (4,5,5,8,9)&41/72&40,60\\
 (4,5,5,8,12)&17/24&40\\
 (4,5,5,8,13)&77/104&40\\
 (5,5,6,6,6)&1/2&40,85\\
 (5,5,6,6,8)&17/24&40
\end{array}
\]
All rows are rational except the conjugate
fives when $5\mid c$.

\subsection{Removal of the symbolic last row}

\paragraph{Ramification at five.}
In these rows $\beta$ has no further nonzero
entry on induction by Theorem~\ref{thm:pufives},
since there is at most one further multiple
of five. We have $|5\delta-5x|<.001$. At
$c=40,85$ every nonzero $|z(Z)|$ is in
$(.94,1.06)$. At sixty it equals $\sqrt{3/5}$
or $\sqrt{5/3}$ or is in $(.968,1.033)$,
using $T_1=8,T_2=62$. Thus
Lemma~\ref{lem:puhighunits} leaves only $x=1/10$
with one vanishing term. But now
\[
       N(D-10)=N(D)(1-10s)+100
                         =10N(D)/k+100>1600
\]
since $k\mid D$. This contradicts $D-10\mid40$.

\paragraph{Splitting at five.}
The first line gives two affine planes of
vectors with unit coordinate one perpendicular
to the five fixed rows, in the representatives
used by the calculation. Both planes have
the following common description up to a signed
permutation of the seven remaining coordinates.
\begin{equation}\label{eq:puhighcoords}
         t,\quad 2-2t,\quad 2+2t,\quad
            z,\quad -1-z,\quad t+z,\quad -1-t-z .
\end{equation}
Indeed the last two free coordinates in the
output of \rankfile{checks/pustatic.py\#L127}{\texttt{solve}} may be written $y,b$.
In the first plane take $t=1+y+b,z=-1-b$
and in the second $t=y,z=b$.

Write $A=2z+1+t$ for the dimension row and
$t_0,A_0$ for the coordinates on the $k$-row.
The inner product of two vectors in
\eqref{eq:puhighcoords}, including the unit,
is $10+10t t_0+AA_0$. Thus, writing $m=k-10$,
\[
 \begin{gathered}
 D=10+10t^2+A^2,\qquad m=10t_0^2+A_0^2,\\
 (t,A)=-\frac{10}{m}(t_0,A_0)+\xi(A_0,-10t_0),\\
       10m\xi^2=D-10-100/m,\qquad
                          \xi\xi'=-k/m^2 .
 \end{gathered}
\]
Here $t_0,A_0$ are integers and $A_0$ is even
if $t_0$ is odd. The last formula follows
by pairing with the conjugate dimension row.

Put $R=\sqrt{N(D)}/k=\sqrt{B_n}h$ with $h$
integral by $k\mid D$. We claim $R^2\ge k/4$.
Indeed $5\nmid k$ by the determinant, since
$v_5(D)=1$ and all the static rows are rational
with just two other multiples of five, the two
fives. Now $C_n=h(k-10)/10$ implies $5\mid h$,
and $k\mid T_n-2=R^2(k-10)^2/100-4$ gives
\[
                       k\mid100(R^2-4) .
\]
Since $R^2-4$ is a positive integer and
$\gcd(k,100)\le4$, the claim follows.

Consider the product
\[
                  \Pi=(t-1)(t+1)z(z+1)(t+z)(t+z+1) .
\]
Each factor divides $D$ by \cite{BSP}, using
\eqref{eq:puhighcoords}. Moreover
\begin{equation}\label{eq:puhighprod}
                    \Pi\mid 2^7\cdot3\cdot5^2\cdot11\,D .
\end{equation}
To see this, group the factors in their three
consecutive pairs. For one of the first pair
and a factor in another pair a common divisor
divides $20$ or $24$ by substitution in $D$.
For a factor in each of the last two pairs the
corresponding values are $11,20$.
At an odd prime at most three factors have
positive valuation. Except for the largest
valuation, they cost at most two powers of five,
one of three and one of eleven, since the last
two pairs cannot both contribute at three and
the first cannot contribute together with
another at eleven. At two discard one of the
first pair at cost at most one power, then
the two smaller valuations cost at most three
powers each. This proves \eqref{eq:puhighprod}
with valuations normalized on rational primes.

On the other hand $D'<21$ and
$D=N(D)s-D'>.099 R^2 k^2$. Thus
\[
       |\xi|>.098R\sqrt k,\quad
       |\xi'|<11/(Rk^{3/2}),\quad
              |t'|<.011,\quad |A'|<.033 .
\]
The factors of $\Pi$ in their three pairs have
leading coefficients in $\xi$ of absolute values
\[
       a=|A_0|,\quad b=|10t_0+A_0|/2,\quad
                        g=|10t_0-A_0|/2 .
\]
All are nonzero by irrationality of the dimensions.
We have $\max(b,g)\ge\sqrt m/2$ and, by the
triangle inequality on $a,b,g$, a second value
at least $\sqrt m/4$. Thus $abg\ge m/16$.
Each factor has absolute value at least $.09R\sqrt k$
times its leading absolute coefficient, since
the constant terms have magnitude at most two
and the coefficients are at least $1/2$.
The conjugate factors are at least $.9$ in absolute
value on the first pair and $.45$ on the others.
Consequently
\[
    |N(\Pi)|\ge .9^2\cdot .45^4\cdot .09^6 R^6 k^3
                              (m/16)^2
                     > 10^{-11} R^6 k^5 .
\]
Together with \eqref{eq:puhighprod} and
$R^2\ge k/4$ this gives
$k^5<16\cdot10^{11}(2^7\cdot3\cdot5^2\cdot11)^2$,
contrary to $k\ge10^5$.%

\section{The dimension planes at discriminant at least forty}
\label{sec:pufinite}

We complete the proof of Theorem~\ref{thm:puhigh}.
All six remaining codegrees are rational and
$k<10^5$ by Section~\ref{sec:puhigh}. The
calculation is in \rankfile{checks/pufinite.py}{\nolinkurl{checks/pufinite.py}}.
We include the odd norm in the first stages
to give a comparison with $\mathcal J_7$.

\subsection{Spectra}

Use the same notation $a,x,k$ and
$L=\operatorname{lcm}(f_1,\ldots,f_6)$, $U=Ls$.
Take the first five lengths through $100$ in
increasing order. This suffices by
\[
  s\ge11/60-2/f_5,\qquad
              s^2\le1/40+4/f_5^2 .
\]
We can stop at any prefix if completing it
with copies of the current length would give
$s>\sqrt{1/40+4/f^2}$, with $f$ that length.
At $(4,5,5,6,6)$ the last length must exceed
sixty and there is no usable frame by
the orthogonal vector calculation of the
preceding section. At other prefixes take
$k\ge f_5$ with $s=x-1/k>0$ and
$s^2\le1/40+4/k^2$, using monotonicity for
the last test.

Use \eqref{eq:pusepscale} and
Lemma~\ref{lem:puplane}, including
\[
\begin{gathered}
 c\le(L^2+4L)/U^2,\qquad
 T_n\le(U^2L^4+2L^2)^2+2,\qquad
 L\mid T_n-2,\quad U\mid C_n,\quad
                    k_D=LC_n/U,\\
 c\mid B_n k_D^2,\qquad c s^2(T_n-2)\le T_n+2 .
\end{gathered}
\]
Indeed $T_n\ge L+2$. We require $\gcd(U,L)$
a power of two. At a five require that five
does not stay inert and $v_5(N(D))=2$.
Put $Y=\operatorname{sf}(\prod f_i)$,
the squarefree part, and let $J$ be a multiple
of the product of the distinct repeated lengths.
Use
\[
  Y/\gcd(Y,2J)\mid c,\qquad
          \operatorname{sf}(A_nY)\mid J,\qquad
                           A_n\mid UL .
\]
The first two follow from the determinant since
$A_n$ has square class $cB_n$, odd primes of
$B_n$ divide $c$, and all primes of $\Delta_0$
divide repeated lengths. This needs no restriction
on the sizes of orbits. For the last divisibility
use $\sum A_n v_i^2=UL$ in the notation of
\eqref{eq:pusepdim}. These tests give $3461$
spectra, counting the index.

\subsection{The step in the dimension plane}

A useful reduction of the enumeration comes
from the primitive lattice $M$ of integral vectors
in the dimension plane. Write $v$ for the primitive
integral vector along $d-d'$, chosen positive off
the unit, and $\Delta$ for the Gram determinant
of $M$. We claim
\begin{equation}\label{eq:pufinitestep}
       \|v\|^2=s\Delta,\qquad
       \Delta\mid \gcd(L^2,\prod f_i,T_n-2),\qquad
                     \Delta=A_n b^2
\end{equation}
with integral $b$. Indeed a basis of $M$ consists
of $v$ and an integral vector with unit entry one,
by the expression $d=b_0+\xi v$ of
Section~\ref{sec:puseparated}. The first equality
follows by projection of the unit axis and
$T_n-2=\Delta j^2$ there with $j$ integral.
Projection of the standard lattice onto this plane
gives the full dual of $M$, by primitivity. The
projection has denominator dividing $L$, so the
quotient has exponent dividing $L$ and order
$\Delta$, giving $\Delta\mid L^2$.

For the other divisibility complete the two
vectors to a unimodular basis and project the
remaining six onto the static space. Their
Gram determinant is $1/\Delta$ by the Schur
complement. On that space the form summing the
six character products $\chi(X)\overline{\chi(Y)}$
has determinant $\prod f_i$ in orthonormal
coordinates. On the projected vectors it is
integral by Galois invariance, since the characters
kill the dimension plane. This gives the claim,
as in \cite[\S16]{R7}.

Write $b_*$ for the largest possible $b$ by the
divisibility in \eqref{eq:pufinitestep} alone.
Then $b\mid b_*$. The integers $v_i$ used in
\eqref{eq:pusepdim} are the coordinates of
$L v/(A_n b)$, by direction and squared length.
They must be multiples of $L/(A_n b_*)$, an
integer since $A_n$ is squarefree. Apply the
dimension plane tests, with this step and with
\[
                    U\mid x_i x_j+A_n v_i v_j
\]
for every pair of coordinates. The quotient
is the corresponding entry of the scaled
projection. There are $1968$ dimension lists
on $78$ spectra. The sole odd norm occurs at
$(7,7,7,7,7,7)$ with $(c,n)=(53,1)$, giving
the dimension list of $\mathcal J_7$.

\subsection{The last character rows}

At even norm use the field tests and the matching
of Section~\ref{sec:puhigh} at all odd primes
dividing $L$. The only repeated lengths above
multiplicity two in this calculation are six
and eight, within the ranges stated there.
There are $22$ spectra including the choices
of orbits. Require enough repeated dimension
entries for the number of dual pairs, since
the nonreal pairs of characters count the
two-element duality orbits. Take the perpendicular
integral vectors for the rows of length squared
at most ten, starting from the dimension plane
already determined. This leaves $14$ choices
of spectrum, orbits and dimension list.

Complete through length squared twelve. There
is now at most one missing character and it is
rational. Its row is its codegree times the
unit row of the complementary projection.
There are $92$ choices, counting both signs of the
difference in a quadratic orbit and taking the
vectors in increasing order at identical orbit types. Require
that the unit coefficients
\[
              \sum_\chi
           \frac{\chi(X)\chi(Y)\chi(Z)}{f_\chi}
\]
be nonnegative integers, with unique duals when
$Z$ is the unit. The result has $c=105,n=2$
and is
\[
  \begin{array}{c|c}
   (f_i)&\text{frames}\\\hline
   (4,5,7,7,8,24)&6\\
   (4,5,7,7,12,12)&8
  \end{array}
\]
Both rows have $D=840(41+4\sqrt{105})$, so
$\sqrt{105}\,\delta=1$. Put
$\epsilon=\chi_{P'}(\nu)/D'-\chi_P(\nu)/D$.
The compression tests are
\[
         \sqrt{105}\max\{|\epsilon|,
                |2\delta-\epsilon|/2,
                          |4\delta-\epsilon|/3\}\le1 .
\]
The negative signs use $\eta(2)=1$. The first
and third bounds force $\sqrt{105}\,\epsilon=1$.

Write the seven nonunit dimensions as
$(a_i+b_i\sqrt{105})/2$ and put $m_i=4a_i-41b_i$.
The unit already contributes one to
$\sqrt{105}\,\epsilon$, so $\sum_i m_i\nu_i=0$.
The $14$ frames give just two vectors, up to permutation,
\[
\begin{array}{r|r}
 (m_i)&\text{frames}\\\hline
 4(-1,1,1,0,-3,-3,4)&12\\
 (-13,2,2,13,-1,7,-14)&2
\end{array}
\]
In the first vector the sum after division by four
is odd. This parity is unchanged by the indicators,
since they are signs on self-dual labels and each
dual pair has equal dimensions. In the second vector,
the two sevens form a conjugate pair over
$\Q(\sqrt{-7})$ by the determinant at seven.
Thus there is a nontrivial dual pair, necessarily at
the two equal entries. Its indicators vanish.
The two terms of absolute value $13$ sum to $0$ or
$\pm26$, while the absolute value of any signed sum
of $1,7,14$ lies between $6$ and $22$.
This proves Theorem~\ref{thm:puhigh}.
\hfill$\square$%

\section{Four rational codegrees above discriminant twelve}
\label{sec:pumidmove}

\begin{theorem}\label{thm:pumidmove}
If a simple commutative rank-eight ring of quadratic
field has a spherical realization and four irrational
formal codegrees, then $c=5,8$ or $12$.
\end{theorem}

Work positively as before. By Theorem~\ref{thm:puhigh}
we need only treat
\[
                 c=13,17,21,24,28,29,33,37.
\]
For the four static lengths $f_1\le f_2\le f_3\le k$
put $x=1-\sum 1/f$, including $k$ in the sum.
For the moving pairs use $H=aP_m,D=k_D P_n$,
$n>m$, $w=C_m/a$, $s=x-w$. We have
\begin{equation}\label{eq:pumidmove}
 c(s^2/R_n+w^2/R_m)\le1,\qquad
               cx^2\le R_m+R_{m+1}\le R_1+R_2 .
\end{equation}
In particular $x<.437$ in our range.
We give the short calculations in
\rankfile{checks/pumidmove.py}{\nolinkurl{checks/pumidmove.py}}.

\subsection{Two restrictions at five}

By Theorem~\ref{thm:pufives} two fives must be
rational since five is unramified. With a single
five one of the other static lengths must be
$5$ or $20$ modulo $25$, by the source congruence
on the last two lines of that theorem. Indeed
the extra single negative entry in the penultimate
line or the extra positive entry on the last
line is rational. If five is inert there can
only be one five and the last line applies,
giving a length $g\equiv20\bmod25$ and
\begin{equation}\label{eq:pumidfive}
                           2w=x+1/g .
\end{equation}

Suppose now that there are two fives $B,C$
and a four $A$. We claim
\begin{equation}\label{eq:pumidfour}
                          \chi_A(\nu)=0 .
\end{equation}
For $\beta=5Se_B$ the last line of
Theorem~\ref{thm:pufives} is impossible. It
would require two further static multiples of
five, with opposite entries. Hence
\[
     \beta|_{\theta=1}=p+4e_B-e_C+v,\qquad
           v=\varepsilon_L e_L+\varepsilon_M e_M
\]
with $L,M$ outside induction.
Indeed only six squares remain off induction,
so a higher twist, requiring ten squares, is
impossible, and the first moment gives the
two extra signs. The twist-one pairing with
the vacuum gives $\sum v_i q_i=1/5-s$.
If $\chi_A(\nu)=2$, then $F=2Ve_A$ has
entries one on $P,P'$ and vanishes at $B,C$.
It has norm two, is supported on twists of
two-power order, and pairs to zero with
$\beta$ since $S_{A,B}=0$. Thus $F=p-v$
by equality in Cauchy--Schwarz. The vacuum
pairing gives $1/2=2s-1/5$, impossible by
$s\le\sqrt{R_2/c}<.29$. This proves the claim.

\subsection{Bounding the fourth static length}

Suppose $k\ge1000$. Use \eqref{eq:pumidmove}
with $x$ lowered by taking $k=1000$, and
exclude two fives at inert five. The third
length is at most twenty by $x<.437$.
The function \rankfile{checks/pumidmove.py\#L25}{\texttt{long\_last}} gives
\[
\begin{array}{c|l}
 c&(f_1,f_2,f_3)\\\hline
 13&(4,5,6),\ (4,5,7),\ (4,5,8),\ (4,6,6)\\
 21&(4,5,5),\ (4,5,6),\ (4,5,7)
\end{array}
\]
All require $m=1$ by using $R_2+R_3$, except
the first triple at thirteen.

Both fields are inert at two. A rational six
needs a single rational partner of valuation
one. The $k$-row cannot provide it, since a
six has nonzero indicator excess of absolute
value at least $1/6$ whereas the $k$-row
contributes at most $\sqrt{8/k}+1/k$.
This removes both triples with just one six.
At thirteen the other triples with a five
require $w=57/280$ or $17/80$ by
\eqref{eq:pumidfive}, whereas $w=1/a$.

For the remaining triples use $w=1/a$ and
\eqref{eq:pumidmove} with $R_n\le R_2$ and
$3\mid a$ at twenty-one. Direct substitution,
using $k\ge1000$, gives
\[
   c=21,\ (4,5,5),\ a=6,\qquad
   c=13,\ (4,6,6),\ a=4,5 .
\]
Here $a<32$ already follows from
$s\le\sqrt{R_2/c}$. At twenty-one $H,H'$
have valuation one with nonrational dyadic
residues by the translated vacuum, since $u$
has order three in residue. They have no partners,
since $D,D'$ have valuation at least two.

At thirteen both sixes are rational by the
antisymmetric determinant, so they partner
one another. For $a=4$ the dyadic residues
on $H,H'$ are again nonrational and distinct.
Each needs another position and only $P,P'$
are available. This would leave the four with
no possible partner since its indicator excess
has absolute value $1/4$.
For $a=5$ the pair $H,H'$ is isolated at two,
with $Q_H=w$ and $\epsilon_H=-\delta_H$
by dyadic Frobenius. Also $s=13/60-1/k$.
Here $\delta_F=1/F'-1/F$ and
$\epsilon_F=\chi_{F'}(\nu)/F'-\chi_F(\nu)/F$
on a moving pair. The indicator sum gives
\[
      Q_D\ge s-1/4-\sqrt{8/k},\qquad
            1/D\le2/(k^2 s)<10^{-5}.
\]
Consequently $4\delta_D+\epsilon_D>.71$,
using $|\chi_D(\nu)/D|\le\sqrt{8/D}$.
But $\sqrt{13}(4\delta_H+\epsilon_H)=9/5$
and $13(.71)^2+(9/5)^2>9$.
This proves $k<1000$.

\subsection{Bounding the supplementary moving pair}

Use the sorted lengths with $k<1000$ and
\eqref{eq:pumidmove}, imposing the static
restrictions at five. Require
$\Delta_0\prod f_i$ in square class one
or $B_1$ as in Section~\ref{sec:puhigh}.
The possible multiplicities above two here
are three or four at six or seven, and three
at eight or nine. There is no quartic orbit
at seven, since its field would be tame and
ramified only at seven. A cubic orbit contributes
square discriminant, so for this test can be
counted as three rational positions. Use
the quadratic pair and antisymmetric tests
of Section~\ref{sec:puhigh}.

Suppose $H\ge10^6$. Then also $D\ge10^6$.
For the mean indicator evaluations $b_i$ on
the static lengths put $z_i=b_i/f_i$,
$q=1-\sum z_i$ with the same conventions
as in Section~\ref{sec:puhigh}.
Take the possible sums with their parity,
\eqref{eq:pumidfour}, and
\[
  q^2/2+2\sum z_i^2\le1,\qquad
               q^2/x+\sum f_i z_i^2\le8 .
\]
From the difference bounds use
\[
 x\le\sqrt{2/c}+4\cdot10^{-6},\qquad
     |j x+\sigma q|\le C\sqrt{2/c}+.009
\]
for $(j,\sigma,C)=(2,\pm1,2)$ at even $c$,
and $(0,1,1),(4,-\eta(2),3)$ at odd $c$.
Indeed replacing the two differences by the
sums costs at most $4\cdot10^{-6}$ on the
reciprocals and $8/1000$ on the indicator
terms by Parseval.

This gives the following complete short list.
\[
\begin{array}{c|c|l}
 c&\text{lengths}&\text{mean evaluations at even lengths}\\\hline
 13&(4,6,6,13)&2,\ 2,\ 2\\
   &(6,6,6,6)&2,\ 2,\ 2,\ 2\\
 17&(4,6,6,9)&0,\ 2,\ 2\\
   &(6,6,6,6)&1,\ 1,\ 1,\ 1
\end{array}
\]
At thirteen rational sixes must pair at two
and then have mean evaluation one by the block
identity. At seventeen three is inert and the
rational sixes have no possible partners there.
The possibility of two pairs over $\Q(\sqrt{-3})$
at four sixes was excluded at the end of
Section~\ref{sec:highpu}. That argument uses
only the finite dyadic residues, the translated
vacuum and $s+w=1/3$. This proves $H<10^6$.

\subsection{The unit calculation}

Use the test of Section~\ref{sec:pucommon} for
a supplementary pair. In detail take $T_m\le10^6+1$,
$aT_m\le10^6 C_m$, $c\mid B_m a^2$,
$w=C_m/a<x$ and the first inequality of
\eqref{eq:pumidmove} with $R_n$ replaced by
$R_{m+1}$. When five occurs impose
$v_5(N(H))\le2$ and, at inert five,
\eqref{eq:pumidfive}. Now take
\[
    L=\operatorname{lcm}(f_1,f_2,f_3,k,a),
                    \quad U=Ls,\quad W=Lw .
\]
For $n>m$ up to Lemma~\ref{lem:puplane} impose
\[
\begin{gathered}
 U\mid C_n,\quad k_D=L C_n/U,\quad c\mid B_n k_D^2,
 \quad B_m\mid k_D/a\ (B_n=1),\quad A_n\mid UL,\\
 L\mid U(T_n^i-2^i)+W(T_m^i-2^i)
                             \qquad (i=1,2,3,4)
\end{gathered}
\]
with the exact energy of \eqref{eq:pumidmove}
and $v_5(N(D))=2$ if five occurs.
The counts at the length, scale $(m,a)$ and
spectrum stages are
\[
\begin{array}{c|rrr}
 c&\text{lengths}&\text{scales}&\text{spectra}\\\hline
 13&69&5572&35\\
 17&3&107&0\\
 21&91&93489&8\\
 24&11&1256&0\\
 29&2&263&0
\end{array}
\]
The three other discriminants give no lengths.
None of the $43$ spectra gives a dimension list
by Lemma~\ref{lem:puplane} and integrality of
the projection scaled by $L$. This proves
Theorem~\ref{thm:pumidmove}.
\hfill$\square$%

\section{Bounding the last two rational codegrees}
\label{sec:pumidsymbol}

\begin{theorem}\label{thm:pumidsymbol}
Suppose a simple commutative rank-eight ring with
six rational formal codegrees has quadratic dimension
field of discriminant $13\le c\le37$ and a spherical
realization. In increasing order the last two
rational formal codegrees satisfy
\[
                  f_5<1000,\qquad f_6<10^6 .
\]
\end{theorem}

In the positive conjugate, the five smallest static
rows determine a three-dimensional rational space.
We restrict the rows to obtain an effective product
bound in this space. At a four-label we use both
the $S$-column and the second rotation, whose
extra twist-one entries provide a short sum.

\subsection{The preliminary bounds}

Use $a$ for the first four or five lengths,
$r=6-|a|$ and $K$ for a common lower bound on
the other $r$ lengths. We can use the tests
of Section~\ref{sec:puhigh} with
\[
 x=1-\sum_{f\in a}1/f,\quad
 s_*=x-r/K,\quad p_*=2/(K^2s_*),\quad
 h=\sqrt{8r/K},\quad e=h+2\sqrt{8p_*}.
\]
Indeed $s_*\le s\le x$ and the indicator error
is bounded by Cauchy--Schwarz. The bound
$x\le\sqrt{1/c+4/K^2}+r/K$ applies as soon
as we use $K$ for the second largest length
or for the largest alone. If the fourth length
is at least $1000$ the three smallest contribute
at most $13/20$ and the rest at most $3/1000$,
which is impossible.

Take $r=2$, $K=1000$. The calculation
\rankfile{checks/pumidsymbol.py\#L61}{\texttt{first\_bound}} in \rankfile{checks/pumidsymbol.py}{\nolinkurl{checks/pumidsymbol.py}}
gives the following, with the mean evaluations
at even lengths only.
\[
\begin{array}{r|c|cc}
 c&a& b_4&b_6\\\hline
 13&(4,6,6,6)&2&4/3\\
 13&(4,6,6,7)&2&2\\
 21&(4,5,5,7)&2&\\
 24&(4,5,5,6)&2&0
\end{array}
\]
At thirteen the sixes are unramified at two
and each local factor needs a single partner.
Neither the four nor a dimension position can
be such a partner by the valuation. The sum
of the shifts $(b_i-1)/f_i$ on the sixes has
absolute value $1/6$ or $1/3$, whereas both
large rows together have shift bounded by
$\sqrt{16/1000}+2/1000$. This contradicts
the block identity.

When there are two fives the proof of
\eqref{eq:pumidfour} applies with $s<.28$
unless the last line of Theorem~\ref{thm:pufives}
occurs. That line requires two further multiples
of five. Writing $y$ for the large negative
position, the mass of the two zeros is
$2/5-2/y$. It is $1/4+1/7$ or $1/4+1/6$,
both impossible for $y\ge1000$. Thus $f_5<1000$.

\subsection{The first five rows}

Take $K=10^6$, $r=1$ and write $k=f_6\ge K$.
Again omit a five when it is inert.
We obtain $8777$ prefixes of five lengths
before using the indicators. One may first
omit the last indicator as well if its length
is distinct, adding $8/f_5$ under the square
root in $h$.

\paragraph{Exceptional multiplicities.}
If some length other than six or eight occurs
at least three times among the five, the
calculation after the indicator tests gives
either $c=17$ and exactly three multiples of
seven, all sevens, or a four with $b_4=2$.
We reserve the latter lists for the argument below.
At seventeen the field is inert at seven.
Every orbit of sevens is totally ramified there,
including degree one, by the different and
abelian ramification. Thus none can match
a dimension position of valuation one.
If $v_7(k)\le1$ the dimension positions need
partners, and cannot match each other since
their weights are equal. If $v_7(k)>1$ the
sevens would have to match among themselves.
Their weights are positive integers summing
to three, again impossible.

Among the remaining prefixes, four eights occur
only at $(4,8,8,8,8)$ with $c=13$.
Here the sum of their four indicator evaluations
is six or ten. A quartic orbit is impossible,
since the trace of an algebraic integer in
an abelian quartic field ramified only at two
is divisible by four. Indeed the field is
$\Q(\zeta_8)$ or a cyclic quartic subfield of
$\Q(\zeta_{16})$, by the characters of the
dyadic unit group. The discriminant exponent
is eight or eleven by conductor--discriminant,
so the inverse different contains $1/4$.

\paragraph{Ordinary multiplicities.}
Use the field choices, square class $k=Ct^2$,
odd prime tests and frame construction of
Section~\ref{sec:puhigh}, testing all odd primes
in the prefix or $C$. With a five we can require
$v_5(k)\le1$. With two fives and a four of
evaluation two we need a further length already
among the first five congruent to $20$ modulo
$25$ or greater than five and congruent to
$5$ modulo $25$, by the argument above.

We detail a short preliminary test at two.
On the fixed rows of valuation one require
\begin{equation}\label{eq:pumidshift}
             \left|\sum(b_i-1)/f_i\right|<.003
\end{equation}
in the following circumstances. Omit the test
when a quadratic pair of discriminant $\pm8$
has length four modulo eight. In every case where
we use the test, the field list gives only odd
discriminants on the rows of valuation one. The other
fixed static rows cannot be partners, since
none has dual the maximal ideal.
If the prefix contains a multiple of four
and $8\nmid c$, the same applies to the
dimension pair, since $v_2(D)\ge2$.
At $8\mid c$ this works if a length is
divisible by eight. Without any multiple of
four use the test only at $c\equiv5\bmod8$
with all fixed even rows rational, since
a single rational position cannot match
one member of an inert orbit.

In the remaining case $8\mid c$ without a
multiple of eight in the prefix, we also use
\eqref{eq:pumidshift} if there is a four
and at most one further multiple of four there.
Indeed a dimension partner would require
$v_2(D)=2$ by the different. On the column
$R=4\pi Se_A$ of Section~\ref{sec:pucommon}
the block of this pair uses six squares on
induction, with entries $1,1,-2$. The four-block
has at most three positions, including the
possible last row, since an unramified row
of valuation one cannot share the four-residue.
Its entries sum to four, costing at least
six more squares. The four-entry $l=R_A$
is odd by the principal congruence, so
$12\le8+2l$ forces $l\ge3$, impossible by
$6+l^2\le8+2l$. This proves the test also here.
In every application it follows by summing the
block identities, allowing error $\sqrt{8/K}+1/K$
for the last position. The fact about partners
used throughout is Proposition~\ref{li:conductor}, over the unramified
splitting extension.

After constructing the frame, use also the
dyadic grouping of Section~\ref{sec:puhigh}
with threshold $.003$ since
$h+1/K+\sqrt{8p_*}+p_*<.003$.
Of the $2177$ records, $269$ satisfy
\eqref{eq:pumidshift}. Specifying the rows and
indicator evaluations and imposing the block tests
gives $647$ records with these additional data.

\subsection{The second rotation at a four}

For every remaining prefix with a four $A$
of evaluation two, including those reserved
above, put $t_0=1/2-x$. The tests give
\[
         t_0>1/5,\qquad \operatorname{lcm}(a)\le1260.
\]
We claim that none can occur. On all twist-one
positions take
\[
               R=4\pi Se_A,\qquad F=2\pi Ve_A
\]
as in Section~\ref{sec:pucommon}.
The induction part of $F$ is $p=e_P+e_{P'}$.
Indeed any further entries there must be
a positive and a negative sign by the norm
and sum. These would exhaust the column, requiring
$1/f-1/g=1/2-s=t_0+1/k$ by the vacuum pairing.
This is impossible for fixed $f,g$ by the
denominator, or with one equal to $k$ by the
same argument or the sign.

For each nonzero exterior entry put
$z_i=F_i q_i$, $q_i=S_{P,i}$. We have one
or two signs as entries and
\[
        \sum z_i=t_0+1/k,\qquad
                 2/z_i\in\mathcal O_K .
\]
For the integrality use $2F_i/q_i$, a sum
of central character values weighted by
$4S_{Y,A}\theta_Y^2$. The signed numbers
$z_i$ are permuted by Galois. Indeed $F$
has trivial diagonal type on twist one as in
Section~\ref{sec:pucommon}, so the same signs
occur on its coordinates as in the transport
of the vacuum entries.

If they are irrational they form a conjugate
pair. The trace and norm of $2/z_i$ show that
the denominator of $t_0+1/k$ is at most
$4/|z_1z_2|$. It is at least $k/1260$.
The difference bound on twist one, using
these two positions and the dimension pair,
now gives
\[
 \frac1c\ge\delta^2+(z_1-z_2)^2
 \ge s^2-4/k^2+(1/2-s)^2-16\cdot1260/k
                         >1/13 .
\]
Here the signed coordinates of the conjugate
vacuum column are the conjugate numbers.

For rational entries write the larger positive
one as $2/m$, $1\le m\le4/t_0$.
One entry alone is impossible by the denominator.
For the other entry take $d=t_0-2/m$.
If $d\ne0$ we need $1/k=2/n-d>0$.
For $2/n$ of the same sign as $d$ the closest
choice above $d$ is $n=\lceil2/d\rceil-1$.
For opposite signs use $1/k>|d|$.
The function \rankfile{checks/pumidsymbol.py\#L153}{\texttt{short\_sum}} gives
$k\le353220$ in these cases. Thus $d=0$,
which in the calculation requires $x=1/4$,
and the only possible prefixes are
\[
 (4,6,6,8,24),\quad(4,6,6,12,12),\quad
 (4,6,9,9,9),\quad(4,7,7,7,14).
\]
The last two are at thirteen. The sole row
of valuation one among the five has shift of
absolute value at least $1/14$ and could only
match the last row. This is impossible.

On the first two lists $z_1,z_2=1/4,1/k$
in some order. Put $l=R_A$. By
\eqref{eq:pucommongram}, since $F_A=0$,
\[
            \|R\|^2=4+2l,\qquad R^tF=2l,
                         \qquad 0\le l\le2 .
\]
If $l=0$, summing to four on induction uses
at least four squares, so $R^tF=2$.
If $l=2$, both exterior signs of $F$ must
also be entries of $R$, by the remaining two
squares and the pairing. But $v_2(D)>2$ now,
so at $|q_i|=1/4$ the entry of $R$ is even
by the congruence $R_i\equiv Dq_i$.
If $l=1$, $v_2(D)=2$ and we are on the
second list. The two twelves and the four
all have odd entries in $R$. Along with
$P,P'$ this costs at least six squares on
induction, since the sum is even. But at
$|q_i|=1/4$ another odd entry is required
outside induction. This finishes the claim.

\subsection{The surviving rational frames}

All five rows are now rational. There are
$118$ records with $23$ distinct triples
$(c,a,C)$. Here are the prefixes, suppressing
the square class $C$.
\[
\begin{array}{r|l}
 c&a\\\hline
13&(4,6,6,8,12),\ (6,6,6,6,12)\\
17&(4,6,6,9,12)\\
21&(4,5,5,7,8),\ (4,5,5,7,12),\ (4,5,5,8,8),\\
  &(4,5,5,8,12),\ (4,5,5,9,20),\ (4,5,6,6,8),\\
  &(5,5,6,6,7),\ (5,6,6,7,8)\\
24&(4,5,5,8,8),\ (4,5,5,8,12),\ (4,5,6,6,16),\\
  &(4,5,8,8,8),\ (5,5,6,6,8)\\
29&(4,5,5,8,8)
\end{array}
\]
Section~\ref{sec:pumidproduct} excludes these
records by a product inequality.%

\section{An effective product inequality in a rational plane}
\label{sec:pumidproduct}

We keep the hypotheses of Theorem~\ref{thm:pumidsymbol}
and the $118$ records of the preceding section.
The calculation in \rankfile{checks/pumidproduct.py}{\nolinkurl{checks/pumidproduct.py}}
has two parts. The first bounds the size of
the trace and of the sixth length for each plane.
The second only uses the $23$ triples. In this
section the letter $R$ denotes a positive real number.

\subsection{The norm quotient}

Let $x=g/b$ be in lowest terms. We have
\[
 D=hkP_n,\quad R^2=N(D)/k^2=B_n h^2,\quad
       T_n+2=R^2(xk-1)^2,\qquad
                k\mid b^2(R^2-4),
\]
by \eqref{eq:planescalars} and $k\mid T_n-2$.
Here $h$ is integral, and the determinant gives
$B_n$ as the squarefree part of $cC\prod_{f\in a}f$.

We will use
\begin{equation}\label{eq:pumidproduct}
                  R^2>4,\qquad k\le b^2 R^2 .
\end{equation}
For $R^2<4$ check divisors $k=Ct^2$ of
$b^2(4-R^2)$ at least $10^6$ and of the
required square class, a vacuous list.
For $R^2=4$ one has $B_n=1$. If there is
a five we must have $5\mid C$ by $v_5(D)=1$.
Also $T_n-2$ has square class $c$, so
\[
             gk-2b\quad\text{has square class }cCg
\]
by $T_n-2=4xk(xk-2)$. In each case a prime
in this class divides $Cg$ but not $2b$.
This proves \eqref{eq:pumidproduct}.

\subsection{Directions and the size of the dimensions}

Let $P$ be the rational orthogonal projection
off the five rows, $z$ the integral $k$-row.
For $0\le i,j\le7$ put
\[
 p_i=P_{0i},\qquad H_i=p_i/x,\qquad
 G_{ij}=xP_{ij}-p_i p_j,\qquad
 J_i=G_{ii}k-xz_i^2+2p_i z_i-P_{ii}.
\]
Thus $P_{00}=x$ and $G/x$ projects onto the
plane in $\operatorname{im}P$ with unit entry zero.
Removing the $k$-row from $P$ in
Lemma~\ref{lem:puplane} gives
\[
             d_i=\frac{p_i k-z_i+\sqrt{kJ_i u^n}}{xk-1}
                   \quad (i\ne0),\qquad J_i>0 .
\]
In particular the conjugate takes the negative
square root with $u^{-n}$ inside.

Take a set $I$ from the nonunit columns with
$H_i\ne0$, one from each proportionality class
of coordinate functionals on $\operatorname{im}P$.
For the records we have
\[
 \begin{gathered}
 |I|\ge5,\qquad x>2/25,\qquad 1/25<|H_i|<4,\\
 B_i=\operatorname{lcm}\{\text{denominators of }
              G_{ii},x,2p_i,P_{ii}\}\le2520\qquad(i\in I).
 \end{gathered}
\]
Thus $J_i\ge1/B_i$. Also $J_i\le k$, directly
by completing the square in $z_i$. Since
$\sqrt{u^n}+1/\sqrt{u^n}=R(xk-1)$, we get
\[
   d_i\ge\tfrac34 R\sqrt{kJ_i},\qquad
   |d_i'-H_i|\le\frac{\sqrt{k}+4}{xk-1}
             +\frac{k}{(xk-1)\sqrt{u^n}}<.014 .
\]
Indeed the leading coefficient on the positive
side is at least $.99 R$, the constant term is
bounded by $4.02$, and $\sqrt{kJ_i}>19$.
Consequently
\begin{equation}\label{eq:pumidlower}
              |N(d_i)|\ge\tfrac13 |H_i| R\sqrt{k J_i}.
\end{equation}

To improve this simultaneously in several
directions write $\theta_i$ for the angle of
the projection of the $i$-th standard vector
in the plane with $z-H$. This last vector
has squared length $k-1/x$. Hence
\[
              J_i=(k-1/x)G_{ii}\sin^2\theta_i .
\]
Choose $i\in I$ minimizing $\sin^2\theta_i$.
For any $j$ the absolute sine of the angle
between the two projected standard vectors
is at most $2|\sin\theta_j|$. We can therefore use
\[
 J_j\ge A_j k^{e_j},\qquad
 (A_j,e_j)=
 \begin{cases}
 ((G_{ii}G_{jj}-G_{ij}^2)/(5G_{ii}),1)
       &\text{if the directions are independent},\\
 (1/B_j,0)&\text{otherwise}.
 \end{cases}
\]

\subsection{Clearing common divisors}

We compute a positive integer $E$ such that
\[
                       \prod_{i\in I}d_i\mid E D .
\]
This makes the first step of the proof of
Lemma~\ref{lem:planeproduct} explicit.
On the slice with unit coordinate one choose
two free coordinates, and express each remaining
one as an affine function of them. For $i,j\in I$
with independent linear parts write every
coordinate as
\[
                     d_l=a_l d_i+b_l d_j+c_l
\]
and take $M$ clearing all coefficients. A common
ideal divisor of $d_i,d_j$ divides the integer
$E_{ij}=M^2\sum_l c_l^2$, since $d_i\mid D$ by
\cite{BSP} and $D=\sum_l d_l^2$. For parallel
linear parts take a primitive integral combination
of the two coordinates cancelling both free
variables and use the absolute numerator of the
result as $E_{ij}$. This is nonzero by the choice
of representatives.

At each rational prime $p$ in these integers,
set $a_p(S)=0$ for $|S|<2$, and otherwise
\[
 a_p(S)=\min_{\{i,j\}\subset S}v_p(E_{ij})
             +\max_{i\in S}a_p(S\setminus\{i\}).
\]
Take $v_p(E)=a_p(I)$. Equivalently, start with
$E(S)=1$ for $|S|<2$ and multiply the gcd of
the $E_{ij}$ on $S$ by the lcm of the
$E(S\setminus\{i\})$ to obtain $E(S)$.
Indeed in a valuation
above $p$, normalized at $p$, the smallest
valuation of the dimensions in $S$ is bounded
by the minimum in this formula. Remove that
position and continue, using $d_i\mid D$
for the last one.

\subsection{Two bounds and the unit recurrence}

Write $r=|I|$, $m=\sum e_j$. By
\eqref{eq:pumidlower} and the divisibility,
\[
 R^{r-2}k^{(r+m-4)/2}\le
         Z=E^2\prod_{j\in I}\frac3{|H_j|\sqrt{A_j}} .
\]
Use \eqref{eq:pumidproduct} to give
\[
 k^{2r+m-6}\le Z^2 b^{2r-4},\qquad
              T_n^{r-2}\le Z^2 k^{r-m}x^{2r-4}.
\]
Trying each minimizing direction and rounding
the square roots in $Z$ down in steps of
$10^{-7}$ gives
\[
                   k<10^{13},\qquad T_n<10^{34}.
\]
Finally take the unit recurrence up to this
trace and require $T_n-2$ divisible by the five
lengths and $C$, with the required $B_n$.
In $T_n-2=A_n J_n^2$ the squarefree part
$A_n$ shows that $t\mid J_n$ for $k=Ct^2$.
Take those divisors giving $k\mid T_n-2$
in the indicated interval. Of $8838$ trials
none gives an integer $h=C_n/(xk-1)$.
This proves Theorem~\ref{thm:pumidsymbol}.
\hfill$\square$%

\section{Four simple candidates over the field of discriminant thirteen}
\label{sec:pumidfinite}

\begin{theorem}\label{thm:pumidfinite}
Suppose a simple commutative rank-eight ring
has quadratic dimension field of discriminant
$13\le c\le37$ and a spherical realization.
In a positive conjugate, the following list
contains all possibilities.
\begin{enumerate}
\item At $c=13$ there are the four based rings
of \eqref{eq:pumid13} below, with
\[
 D=2340+648\sqrt{13},\qquad
                    (f_i)=(4,9,9,9,9,36).
\]
The second indicator is $-1$ on a single position,
namely the one specified there, and $+1$ elsewhere.
\item At $c=24$ one has
$D=480(49+10\sqrt{24})$ with static lengths
$(5,5,8,8,12,16)$. The eights form a conjugate
pair over $\Q(\sqrt{-2})$. The seven nonunit
dimensions, in coordinates $a+b\sqrt{24}$, are
\[
    (10,2),\ (18,4),\ (25,5),\ (25,5),\
                    (40,8),\ (49,10),\ (78,16).
\]
\end{enumerate}
\end{theorem}

Proposition~\ref{prop:pumid24} below excludes the second case.

\subsection{The character tables at thirteen}

Each line below specifies two rings. Write
the dimension row as $a+b\sqrt{13}$, and use
$A,B,h$ for rows of squared lengths $4,36,9$.
We give the unit coordinates. The conjugate
of the dimension row gives the fifth row.
The remaining three rows, also of squared length
nine, are obtained from $x$ by inserting a triple
in the indicated three zero positions $J$, with
the three cyclic permutations.
\begin{equation}\label{eq:pumid13}
\begin{array}{c|rrrrrrrr|rrrrrrrr}
 &\multicolumn{8}{c|}{\mu=10}&\multicolumn{8}{c}{\mu=16}\\\hline
 a&1&7&11&11&11&12&17&18&1&3&3&3&4&18&19&21\\
 b&0&2&3&3&3&3&5&5&0&1&1&1&1&5&5&6\\
 A&1&-1&0&0&0&-1&0&1&1&0&0&0&-1&-1&0&1\\
 B&1&3&2&2&2&-3&-2&-1&1&2&2&2&-3&1&2&-3\\
 h&1&2&-1&-1&-1&0&0&1&1&1&1&1&2&-1&0&0\\
 x&1&0&0&0&0&0&1&-1&1&0&0&0&0&1&-1&0\\\hline
 J&\multicolumn{8}{c|}{(2,3,4)}&\multicolumn{8}{c}{(1,2,3)}\\
 \nu=-1&\multicolumn{8}{c|}{5}&\multicolumn{8}{c}{4}
\end{array}
\end{equation}
The triple is either $(2,-1,-1)$, denoted by
$\mathrm R$, or $(r,r^2-2,2-r-r^2)$, denoted by
$\mathrm C$, with $r=2\cos(2\pi/9)$. Write
$\mathcal Q_{\mu,\mathrm R}$ or
$\mathcal Q_{\mu,\mathrm C}$ accordingly.
In the order $(10,\mathrm C),(10,\mathrm R),
(16,\mathrm C),(16,\mathrm R)$ call the rings
Q1--Q4. Their $\kappa$'s are respectively
$644367,644376,868987,868996$.
The products are recovered by the trace of
three entries divided by the corresponding
formal codegree, summed over character orbits.
In particular these are actual based rings.
The calculation for Table~\ref{tab:realized}
verifies the structure constants, associativity,
simplicity and separation by $\kappa$ for all four.
Theorem~\ref{thm:thirteenorbit} below will
exclude Q1 and Q3.

\subsection{Bounding and enumerating spectra}

By Theorems~\ref{thm:sphgold}, \ref{thm:pufinal}
and~\ref{thm:pumidmove} we work positively with
six static lengths. We give the finite calculation
of \rankfile{checks/pumidfinite.py}{\nolinkurl{checks/pumidfinite.py}}.
Write $k=f_6$ and take $f_1\le\cdots\le f_5<1000$,
$k<10^6$ by Theorem~\ref{thm:pumidsymbol}.
At any step with next length $g$ use
$s^2\le1/c+4/g^2$ and the bound $1/g$ on
each remaining reciprocal. Use at most one
four and at most two fives, none at inert five.

For the first five lengths take
$l=\operatorname{lcm}_{i\le5}f_i$ and
$W$ the product of the distinct repeated
lengths among them. We require $l\mid T_n-2$
and use the height in Lemma~\ref{lem:puplane}
with $U,L$ replaced by $l(10^6-1)$.
At $k>f_5$ take
\[
 k=Ct^2,\quad C\ \text{squarefree},\qquad
 C\sim A_n d\prod_{i\le5} f_i,\qquad d\mid W .
\]
Indeed $A_n\sim cB_n$ and ramification in
the static algebra is possible only at the
primes of repeated lengths. At $k=f_5$ use
$d\mid Wf_5$. At $k>f_5$ use $t\mid J_n$
and in both cases require $k\mid T_n-2$.
Use throughout $Y\sim Z$ for equality of
positive rational square classes.

With $L=\operatorname{lcm}(l,k)$,
$U=L(1-\sum 1/f_i)$ and $k_D=LC_n/U$,
the final scalar tests are
\[
\begin{gathered}
 U>0,\quad U\mid C_n,\quad A_n\mid LU,\quad
     \gcd(U,L)\text{ a power of two},\quad c\mid B_n k_D^2,\\
 cU^2(T_n-2)\le L^2(T_n+2),\qquad
 T_n\le(U^2L^4+2L^2)^2+2 .
\end{gathered}
\]
These are as in Section~\ref{sec:pufinite}.
With a five apply $v_5(D)=1$.
This gives $1648$ spectra, specifying the
six lengths, field and Perron index.

\subsection{Traces at equal lengths}

Exclude odd norm by Theorem~\ref{thm:quadraticodd}.
If multiplicities are at most two except at six
(up to five) and eight (up to three), require
a static algebra passing the determinant and odd
prime tests of Section~\ref{sec:puhigh}. Use the
dimensions of Section~\ref{sec:pufinite}, including
the step in \eqref{eq:pufinitestep}. There are
$123$ spectra with individual choices of both
signs of the projection entry $u_i$. Both signs
are necessary by the last orthogonality sum of
Lemma~\ref{lem:puplane}. There are $5458$ lists
of dimensions over these spectra.

Before constructing the static rows, use for
each distinct static length $f$ of multiplicity
$m_f$ the row
\[
             t_f=\sum_{i:f_i=f}\chi_i .
\]
These are mutually perpendicular integral vectors,
of squared length $f m_f$ and unit entry $m_f$,
perpendicular to the two dimension rows.
With $P$ the dimension projection, the unit
column gives
\[
                    \sum_f t_f/f=e_0-P e_0.
\]
Construct all but one, in increasing order of
$m_f(f-m_f)$ then $f$, using divisibility of
the remainder by the reciprocal of the lcm
of the remaining lengths. This gives $1061$
systems up to permutations of equal columns.

Assign the second indicators $\nu$, putting zeros
in pairs among identical columns and signs elsewhere,
with one at the unit. Put $b_f=(\nu,t_f)$,
equal to $m_f$ at odd $f$, even at even $f$,
and zero or two at four. With $y_i=\chi_i(\nu)/f_i$
including the moving pair, put
\[
 Q=y_{P}+y_{P'},\quad \epsilon=y_{P'}-y_P,
     \quad H=s^2+2\sum_f m_f/f^2 .
\]
Use
\[
\begin{split}
 Q&\ge\max\{2s-1,-2s,3H-1-s,-3+4s+2(1-s)^2/(1-H)\},\\
 Q^2+2\sum_f b_f^2/(m_f f^2)&\le1,\qquad
  (\nu,P\nu)+\sum_f b_f^2/(m_f f)\le(\nu,\nu).
\end{split}
\]
These are the vacuum bounds and projections
of Section~\ref{sec:puhigh}, now with no error.
The last inequality is equality if all even
lengths have multiplicity one. Use also
\[
\begin{cases}
 \sqrt c(2\delta+|\epsilon|)\le2& c\text{ even},\\
 \sqrt c\max\{|\epsilon|,|2\delta-\eta(2)\epsilon|/2,
               |4\delta-\eta(2)\epsilon|/3\}\le1& c\text{ odd},
\end{cases}
\]
as in \eqref{eq:fourblocks}. This leaves $545$
records.

\subsection{Splitting the trace rows}

The program \rankfile{checks/pumidrows.py}{\nolinkurl{checks/pumidrows.py}}
completes these systems to character tables.
Multiplicities greater than two occur only at
\[
\begin{array}{r|r|r|c}
 c&f&m_f&\#\{\nu_i=0\}\\\hline
 13&9&3,4&0\\
 13&12&3&0,2\\
 17&8&6&0,2
\end{array}
\]
At twelve there is no cubic field by the different
at three. At eight all orbit sizes are powers of
two. A quartic orbit would have integral mean row
by the trace argument of Section~\ref{sec:pumidsymbol}.
It has squared length two and starts at one.
Orthogonality to the positive row would give
a nonidentity invertible. At nine all rows
are real by the zeros column. The higher orbit
is necessarily the real cubic of conductor nine,
since abelian ramification is possible only at three.

First omit the cubic orbit. Use the field choices
of Section~\ref{sec:puhigh}, requiring that the
number of imaginary quadratic pairs be half the
number of zeros. For each length decompose $t_f$
by the integral vectors there. Each new difference
is perpendicular to the remaining trace, and the
trace of an orbit of size $b$ pairs to $bf$ with
it. Subtract this trace and continue. Impose
perpendicularity to the other traces, the previous
rows and the two dimension rows. The imaginary
directions have support on the zero indicators,
and each row at odd length evaluates to one on
$\nu$. There are $354$ records with fields and
$32727$ completed systems, retaining the order
in which the orbits are taken. Test
\[
             \sum_\chi\frac{\chi_i\chi_j\chi_k}{f_\chi}
                          \in\Z_{\ge0}
\]
for every triple of basis positions, writing
$\chi_i=\chi(X_i)$. For $k=0$ require a single
nonzero entry per row. The counts are
\[
\begin{array}{c|c|r}
 c&\text{static lengths}&\text{records}\\\hline
 13&(4,9,9,9,9,36)&8\\
 24&(4,5,5,12,24,48)&4\\
 24&(4,5,5,12,32,32)&6\\
 24&(4,5,5,16,24,24)&6\\
 24&(5,5,8,8,12,16)&6 .
\end{array}
\]
At twenty-four all records with a four have
$b_4=2$, impossible by the proof of
\eqref{eq:pumidfour}, since there are no further
multiples of five. On the last line the eights
form a pair of discriminant $\pm8$. At $+8$ their
indicator evaluations differ. This is impossible
since the entries $V_{P,i}$ at induction labels
belong to $K$ by the second rotation with
twist-one insertion, so that these evaluations
belong to $K\cap\Q(\sqrt2)=\Q$.
At $-8$ the two records give exactly the
dimension list in the theorem.

\paragraph{The cubic orbit at nine.}
Three nines occur in $(6,6,9,9,9,18)$.
The sixes and eighteen are three unramified
positions of dyadic valuation one. The dimension
pair has valuation two, so a partner is missing.
At four nines use the integral basis
$1,r,r^2-2$ from \eqref{eq:pumid13}. Write a
row as
\[
                     x+r y+(r^2-2)z.
\]
The three rows are orthogonal of squared
length nine. Since $r^3=3r-1$, the trace matrix is
$[3]\oplus\left(\begin{smallmatrix}6&-3\\-3&6\end{smallmatrix}\right)$.
Multiplying its inverse by nine gives
\[
  x^2=3,\quad x\cdot y=x\cdot z=0,\quad
                y^2=z^2=2,\quad y\cdot z=1
\]
for the Euclidean pairings. Hence $y,z$ are
differences on a common triple of equal dimensions
by Perron orthogonality, with a common positive
or negative position. The other rows and $\nu$
are constant on this triple by orthogonality
and evaluation one on the cubic orbit.
Enumerate $x$ with $x_0=1$, $x\cdot t_9=9$
and $x\cdot\nu=1$. The remaining row is
$t_9-3x$. Test both orientations and signs for
the two differences. The same triple test leaves
four records.

Finally the \rankfile{checks/pumidrows.py}{code} compares the products at thirteen
with \eqref{eq:pumid13}, allowing permutations
of the three equal dimensions. For each $\mu$
there are four records giving the rational triple
and two giving the cubic triple. The signs of
$\nu$ are also compared under these permutations.
This proves Theorem~\ref{thm:pumidfinite}.
\hfill$\square$%

\section{Two centralizing subcategories at discriminant twenty-four}
\label{sec:pumid24}

\begin{proposition}\label{prop:pumid24}
The line of discriminant twenty-four in
Theorem~\ref{thm:pumidfinite} is impossible.
\end{proposition}

\begin{proof}
Here
\[
 K=\Q(\sqrt6),\quad u=5+2\sqrt6,\quad
 D=480u^2,\quad s=\frac{49}{240},\qquad
             \delta=\frac1{D'}-\frac1D=\frac1{\sqrt{24}} .
\]
Use the center of the positive conjugate.
Write $P,P'$ for the vacuum pair and $A,B,C$
for the twelve and the two fives respectively,
identifying a label with its coordinate vector.
As before put $p=P+P'$ and $z=P-P'$.
Write $M$ for $S$ compressed to twist one,
and $M_j$ for the same compression of the
local Weyl element $S_j$ at a prime $j$.
These local compressions commute and their
product is $M$, by separating the local
upper unipotent averages.

\paragraph{An exchanged pair at three.}
The upper triangular type of $z$ has conductor
$24$. The compression bound of \cite[\S14.1]{R7}
is attained since $(z,Mz)=-2\delta$. Hence
\begin{equation}\label{eq:pumid24sat}
 Mz=-\delta z,\qquad \|M_3z\|^2=2/3.
\end{equation}
Indeed the local bounds on this type at two
and three are $1/\sqrt8,1/\sqrt3$, respectively,
and the Weyl compressions preserve the quadratic
types. In particular $q_i=S_{P,i}$ is rational
at every other twist-one label, since $S_{P',i}$
is its conjugate.

All induction positions except $P,P',A$ are
fixed locally at three by their codegrees,
so $p+A$ is fixed there. Consider the two vectors
\[
               \beta=3 S_3 A,\qquad
               \gamma=\sqrt{-3}\, S_3 z .
\]
Both are integral rational vectors, supported on
twists of three-power order. For $\gamma$ use
Lemma~\ref{lem:localcolumns} on $3 S_3z$, which
is integral and transforms by the character
of conductor three, so belongs coordinatewise
to $\sqrt{-3}\,\Z$. Also
\[
              \gamma\equiv3(p+A)-\beta\pmod2
\]
by reducing $3S_3z$ and $3S_3p$.

The entries of $\beta$ on $P,P',A$ are
$b,b,3-2b$ since the local diagonals interchange
$P,P'$. For $l=3-2b$, the squared mass on
twist one is at most $3+2l$, by the normalized
trace of the first moment, which is $3l$.
Thus $2b^2+l^2\le3+2l$ gives $b=0,1$.
At zero $S_3 A=A$, whereas $S_{P,A}=1/12$
is not integral at three. Indeed all other
local factors are integral there. So $b=l=1$.

By \eqref{eq:pumid24sat} the twist-one part of
$\gamma$ uses two squares. Both entries are
outside induction by parity and isolation.
The same two positions are therefore occupied
by $\beta$, attaining its bound of five squares.
Write
\[
             \beta|_{\theta=1}=p+A+v,\qquad
                   v=\epsilon_Y Y+\epsilon_Z Z.
\]
The two signed positions of $v$ are interchanged
by the diagonal at $-1$ at three. Indeed this
diagonal fixes $\beta$ and negates $\gamma$,
which has nonzero entries in both positions.

\paragraph{Intersection with the five-column.}
The two fives have no further static multiple
of five available. Thus, as in the proof of
\eqref{eq:pumidfour}, we have
\[
        \alpha=5S B=5S_5 B,\qquad
        \alpha|_{\theta=1}=p+4B-C+w
\]
with two exterior signs in $w$. Since $S_5$
fixes $A$ and commutes with $S_3$, it fixes
$\beta$. Thus $(\alpha,\beta)=0$. The two vectors
are supported on twists of coprime orders. Their
overlap on induction contributes two, giving
$w=-v$. The two vacuum entries on $v$ are
rational and positive, so the Galois interchange
has no sign and they agree. The pairing
$\sum_i w_i q_i=1/5-s=-1/240$ now gives
\[
           v=Y+Z,\qquad q_Y=q_Z=1/480 .
\]
The twist-one part of $\gamma$ is $\pm(Y-Z)$.
Commutation with $M_3$ in \eqref{eq:pumid24sat}
gives $M(Y-Z)=-\delta(Y-Z)$.

We also need the sum of the two entries. Put
$a=p-B-C-Y-Z$, so $\alpha|_{\theta=1}=5B+a$.
Then $Ma=-a/5$. To see this, all four remaining
squares of $\alpha$ are at primitive fifth
roots. For the twist-one projection $\pi$,
the equation $\pi ST^j\alpha=\pi\alpha$ holds
for $j=1,2,3,4$ by Bruhat at five and invariance
of $B$ at the other primes. Averaging gives
\[
       M(5B+a)=\tfrac45(5B+a)+B ,
\]
using $S\alpha=5B$. The two five-columns agree
off their sources by the principal congruence
and the four remaining squares, or by applying
the overlap argument to $C$ as well. Reading
$Ma$ at $Y$ therefore gives
\[
             S_{Y,Y}+S_{Y,Z}=2/480+1/5=s .
\]
Together with the difference this yields
\[
                 S_{Y,Z}=\frac1{D'}
                     =\frac{\dim Y\dim Z}{D} .
\]

\paragraph{Dominance.}
The last equality means that $Y$ and $Z$
centralize each other, by balancing and
positivity of all dimensions. The subcategories
they generate both map dominantly to the given
fusion category by forgetting. Indeed neither $Y$
nor $Z$ occurs in the induction of the unit,
so their images have no unit summand by adjunction.
Each image therefore generates a nontrivial fusion
subcategory, and the ring is simple. Thus each has dimension
at least $D$. By the centralizer formula
\cite[Theorem~3.14]{DGNOaction} their dimensions
have product at most $D^2$, so both functors
are equivalences by the dimension criterion
\cite[Chapter~6]{EGNO}.

In particular the category is braided. It
cannot be symmetric since its dimension is
irrational. By simplicity it is nondegenerate.
The formal codegrees in the positive modular
category are then $D/d_i^2$. But no dimension
in the table has square $D/5$. This is the
required contradiction.
\end{proof}

\begin{corollary}\label{cor:pumid}
For every simple commutative rank-eight ring of
quadratic field with a spherical realization,
either the ring is $\mathcal J_7$, or it is one
of the four rings in \eqref{eq:pumid13}, or the
field discriminant belongs to $\{5,8,12\}$.
\end{corollary}
\begin{proof}
Use Theorems~\ref{thm:puhigh}
and~\ref{thm:pumidfinite}, and
Proposition~\ref{prop:pumid24}.
\end{proof}

\rankchapter{thirteendescent}{Discriminant thirteen and spherical descent}{%
Three constructions at discriminant thirteen have a common center
of rank $26$. The remaining sections finish the spherical
quadratic classification, first at twelve and eight and then at
five.}
\section{Spherical descent at discriminant thirteen}
\label{sec:thirteendescent}

\begin{theorem}\label{thm:thirteendescent}
Every complex fusion category with any of the four
rings in \eqref{eq:pumid13} has a pseudo-unitary
Galois conjugate.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:sphgold} treats spherical realizations.
Suppose there is no spherical structure, and maximize
$E$ by transport. Use the signed order of the
sphericalization, as in Section~\ref{sec:fourfold}.
The simples are self-dual. So are their lifts,
since duality preserves the nonzero dimension.
Thus the signed order is commutative.

\paragraph{The support bound.}
Every geometric residue of the ordinary order at
two is supported in at least four positions. Indeed
the rows in \eqref{eq:pumid13} reduce to rows with
support sizes $4$ at the two dimension rows, $A$
and $B$, and $5$ at $h$ and the rational triples.
For the cubic triples the size is $6$, since the
three roots of $x^3-3x+1$ are units at two.
This covers all residues by lifting to the split
order. The signed and ordinary tables agree modulo
two. Hence every signed character has at least four
nonzero entries. In particular every rational signed
codegree is at least four, by averaging the squared
length over the conjugate rows and using the norm
of each nonzero entry.

\paragraph{The index of the spherical pair.}
Write $u=(11+3\sqrt{13})/2$, so
\[
 P_1=(13+3\sqrt{13})/2,\quad P_2=u,\quad
 P_3=uP_1,\qquad D=36P_3,\qquad s=5/18.
\]
Here $u$ generates the totally positive units.
By the simultaneous induction identities of
\cite[\S12]{R7}, with strict maximality from
simplicity as in Section~\ref{sec:fourfold},
$E=kP_e$ with $e<3$, $D\mid E$ and $E<D$.
At even $e$ we need $468\mid k$.
Thus $e=2$ is impossible since $468u>D$.
At $e=1$ we need $36\mid k$. Hence in both
remaining cases
\[
                     t=\Tr_K(1/E)\le1/36 .
\]

\paragraph{The deficit.}
The other signed pairs have indices at most two.
The signed unit coefficient of the forgotten
Perron label is one, with contribution $s$ from
the spherical pair. A rational codegree contributes
at least its reciprocal on average, since the
evaluations are totally positive integers of $K$.
At an index-one pair $lP_1,lP_1'$ the contribution
is at least its entire reciprocal mass $1/l$.
Indeed for any totally positive algebraic integer
$\beta$ of $K$,
\[
     \Tr_K(\beta/P_1)\in\Z_{>0}
\]
since $P_1$ generates the different. At a repeated
pair we group the evaluations with their conjugates
as in \cite[\S12]{R7}. At an index-two pair
$l u,l u^{-1}$ the contribution is at least $2/l$,
while the mass is $11/l$. Consequently
\begin{equation}\label{eq:thirteendeficit}
                    \frac14\le s-t\le
                    \sum_{\text{index two}}\frac9l .
\end{equation}

Let $m$ be the number of supplementary moving pairs
and write $w_i$ for their masses. By the signed
projection bound $\sum_i \rho_i w_i^2\le1/13$,
with reciprocal weights $13/9,121/117$ at indices
one and two respectively. At $m=3$ this gives
$\sum w_i\le1/\sqrt3$, impossible. At $m=2$
at least one pair has index two, giving
\[
   1\le\frac1{36}+\frac24+
        \sqrt{\frac{13/9+121/117}{13}}<1.
\]
Thus there is a single pair of index two.
But its contribution to the projection bound is
$117/l^2$, so $l\ge39$, contradicting
\eqref{eq:thirteendeficit}.
\end{proof}
\section{The center at discriminant thirteen}
\label{sec:thirteencenter}

\begin{theorem}\label{thm:thirteencenter}
In a positive realization of any of Q1--Q4 the
center has rank $26$. With
$q_Y=\dim(Y)/D$, its labels are as follows.
Write $\zeta_l=\exp(2\pi i/l)$ and $\omega=\zeta_3$.
\[
\begin{array}{c|c|c|c}
  &q&\theta&\text{multiplicity per twist}\\\hline
 P,P'&1/D,1/D'&1&1+1\\
 A,B&1/4,1/36&1&1+1\\
 H_0,H_1,H_2,H_3&1/9&1&4\\
 Y&1/4&i,-i&2\\
 Z&1/\sqrt{13}&\zeta_{13}^{\,a},\
      (\frac{a}{13})=-1&1\\\hline
 \multicolumn{4}{c}{\text{one of the following two completions}}\\\hline
 \mathrm I&1/9&1,\omega,\omega^2&2,3,3\\
 \mathrm {II}&1/9&\omega,\omega^2,\
                   \zeta_9^b\ (3\nmid b)&1,1,1
\end{array}
\]
The eight induction labels are those on the first
three lines, with $H_0$ corresponding to $h$.
At each of the twists $i,-i$ the two labels are
dual to one another.
\end{theorem}

Work in the center of a positive conjugate by
Theorem~\ref{thm:thirteendescent}. Identify each label
with its coordinate vector. Write $p=P+P'$,
$z=P-P'$ and $a=\sum_{j=0}^3 H_j$, so $S$ fixes
$\mathcal I=p+A+B+a$. Use $S_l,T_l$ for local
generators at a prime $l$. Recall that $S_{P',Y}=q_Y'$
and that $q_Y$ belongs to $K=\Q(\sqrt{13})$ by
forgetting. The two coefficients
\[
  s=\frac1D+\frac1{D'}=\frac5{18},\qquad
  \delta=\frac1{D'}-\frac1D=\frac1{\sqrt{13}}
\]
will be used throughout.

\subsection{Saturation and the action at two}

\begin{lithm}[Half defect on induction,
{\cite[Theorem~6.7, Corollary~6.8 and its proof]{LI}}]
\label{li:half}
Let $p$ be odd. In the center of a spherical category $\cD$
suppose $v(f_V)=1/2$ for a full codegree. The geometric block $B$
of $A=A_V$ contains two positions $A,A'=A_{V'}$ of local twist one,
exchanged by inertia. Its other positions are indexed by
$u\in\F_p^\times/\{\pm1\}$ with local twists $\zeta^{ru^2}$
for some $r\ne0$, $\zeta=e^{2\pi i/p}$. Put
$G=\sum_{x\in\F_p}\zeta^{rx^2}$ and let $J$ here denote all-ones
matrices. In a signed basis with opposite signs at $A,A'$,
\[
 S_p\big|_B=\begin{pmatrix}
 I_2+(G^{-1}-1)J/2&G^{-1}J\\
 G^{-1}J&G^{-1}(\zeta^{2ruv}+\zeta^{-2ruv})_{u,v}
 \end{pmatrix}.
\]
In the original basis the local factor fixes $e_A+e_{A'}$,
and $S_{X,A}+S_{X,A'}=0$ if $(\theta_X)_p\ne1$.
For every $Y\in B\setminus\{A,A'\}$ one has
$[FY]=\pm([FA]-[FA'])$ with a common sign.
If $v(\dim\cD)=1/2$ and $A=\one$, then
$[FY]=[FA']-[\one]$.
\end{lithm}

Since $v_{13}(D)=1/2$, Theorem~\ref{li:half}
gives the cosine matrix on the principal block at thirteen.
Its two positions of local twist one are $P,P'$.
Let $G$ be its quadratic Gauss sum, $C=S_{13}$,
$H=\prod_{l\ne13}S_l$ and $E$ the projection onto
$T_{13}=1$. The signs on the two positions are opposite
in the cosine basis, so $ECz=z/G$. As $H$ commutes with $E$,
\[
     -2/\sqrt{13}=(z,Sz)=(z,Hz)/G .
\]
Since $|G|=\sqrt{13}$, equality in Cauchy--Schwarz gives
$Hz\in\C z$. The upper unipotents away from thirteen fix
$z$, so their conjugates by $H$ do as well. Thus $Hz=z$,
$G=-\sqrt{13}$ and
\begin{equation}\label{eq:thirteenz}
        S_l z=z\quad(l\ne13),\qquad
        T^{13}Sz=Sz,\qquad \pi Sz=-\delta z ,
\end{equation}
where $\pi$ projects onto twist one. Indeed $Sz=Cz$ has
only the six other entries of the cosine block besides
$z/G$, and is fixed by every $T_l$ with $l\ne13$.
Thus $q$ is rational outside primitive thirteenth roots
and the vacuum pair.

The four $H_j$ are fixed at two, by their odd
codegrees. The four-label $A$ is fixed at all odd
primes. Hence
\[
 S_2(p+A+B)=p+A+B,\qquad
 W=4S_2P,\qquad U=4S_2 A=4SA
\]
give two integral columns on two-power twists.
Use Lemma~\ref{lem:localcolumns}, noting that
$v_2(D)=2$ and the local diagonals at two fix
$P,A$. We also have
\begin{equation}\label{eq:thirteenparity}
                            W\equiv U\bmod2 .
\end{equation}
In fact the ordinary rows $d,A$ agree modulo
two by \eqref{eq:pumid13}. Evaluating on every
forgotten simple shows that $D S P$ and $4SA$
agree on reduction.
As $D/4\equiv1$ we can apply the inverse Weyl
action at the odd primes, integral at two and
fixing $U$.

On induction, in the order $P,P',A,B$, the two
columns are
\[
         W=(b,b-4,1,7-2b),\qquad
         U=(1,1,l,2-l).
\]
They vanish at the $H_j$. These formulas follow
from \eqref{eq:thirteenz}, symmetry and the fixed
sum. Since $b,l$ are odd and each squared length
is sixteen, $b=3$. Off induction $W$ has four
squares left. Their twist moment is zero since
$(W,T W)=4b$ by $S_2T_2S_2=T_2^{-1}S_2T_2^{-1}$.
Thus there are four signs, on four positions $Y$.

On these four positions $U$ is odd. Hence
$2+l^2+(2-l)^2\le12$, giving $l=-1,1,3$.
At $l=-1$ the four remaining squares could not
lower the induction contribution $12$ to the required
moment $(U,TU)=4l=-4$. Thus $l=1,3$.
If $l=3$ they are all signs, and if
$l=1$ the only other possibility there is a
single entry of modulus three and three signs.
But the exterior moment of $U$ is zero as well,
since $2+l^2+(2-l)^2=4l$. The single three
would change the moment of the four signs by
eight times a root of unity, using up all the
remaining squares. Thus both columns have signs
on the four positions. The induction contribution
to $(W,U)$ is four, so the signs are opposite.
Moreover
\[
   (W,T^2 U)=16(ST^2 S)_{P,A}=8
\]
since $\chi_A(\nu)=2$ by \eqref{eq:pumid13}.
Thus all four twists have square $-1$ and each
sign of $i$ occurs twice.

\subsection{The single four-column}

Write $V=ST^2S$, $R=\pi U$ and $F=2\pi VA$.
By \eqref{eq:pucommongram}, applied to this one
source, $F$ is integral and
\[
     \|F\|^2=\|R\|^2-2l-2F_A\le4,\qquad
                       \sum q_Y F_Y=1/2 .
\]
Its induction part is $p+j(A-B)$, $|j|\le1$,
by the first two entries, isolation at two and
the fixed sum $\mathcal I$. If $j\ne0$, all four
squares are used and the pairing with $q$ gives
$j=1$. For $j=0$, $l=3$ gives squared length six.
For $l=1$ the eight remaining exterior squares of
$U$ occupy two entries of modulus two by parity.
Their moments cancel, so at most one has twist
one. Thus $j=0$ gives squared length two or six,
and length squared two would force $F=p$,
contradicting the pairing. We have proved
\begin{equation}\label{eq:thirteenF}
           2 VA=p+A-B,\qquad S(p+A-B)=T^2 U/2 .
\end{equation}
For $l=1$ we now need $\|R\|^2=8$, so the two
extra twists are $1,-1$. At the latter position
the equations $S\mathcal I=\mathcal I$ and
\eqref{eq:thirteenF} give
\[
            2q+U_Y/4+S_{Y,B}=0,\qquad
            2q+U_Y/4-S_{Y,B}=U_Y/2 .
\]
This contradicts positivity.

It follows that $l=3$ and $S_2(P+A)=P+A$.
Writing $S_*$ for the odd Weyl action gives
$S(P+A)=S_*(P+A)$, supported on odd twists.
Thus on even twists $q=-U/4$, so there are just
the four positions found above, with $q=1/4$.
We have $S_{Y,B}=-1/4$ on them by the fixed sum.
They have the same forgetful image, with multiplicity
vector $(d+d'-A-B)/4$ in the character notation of
\eqref{eq:pumid13}. Explicitly the two vectors are
\[
 (0,3,5,5,5,7,9,9),\qquad (0,1,1,1,3,9,9,11).
\]
In particular there are odd multiplicities of
objects of both second indicators. This rules out
a self-dual central simple. Indeed a nondegenerate
form of either sign, on forgetting, must restrict
to a nondegenerate alternating form on the
multiplicity space of each constituent of the
opposite sign. This proves the duality assertion.

\subsection{No further action at two}

On the four $Y$ the odd local factors act trivially.
Indeed their actions preserve each of the two
$T_2$-eigenspaces and the odd upper unipotents
are the identity there. Put $v=\sum Y$ and
$r=p-A-B$. The preceding columns give
\[
       4S_2P=4P-r+v,\quad S_2r=v,\quad
       S_2v=r,\quad S_2 T_2v=-T_2v .
\]
For the last equation apply the braid relation
$S_2 T_2 S_2=T_2^{-1}S_2T_2^{-1}$ to $P$.

The two differences within the dual pairs also
span an invariant plane. In fact each real
difference $w$ has $S_2^2w=-w$, so $S_2w$ is
purely imaginary by symmetry and unitarity.
Taking the real part of the diagonal coefficient
of $S_2 T_2 S_2$ on $w$ gives minus the squared
mass of $S_2 w$ at $T_2=1$. The right side of
the braid relation gives zero. This proves the
assertion by orthogonality to $v,T_2v$.
On the two differences in the order $i,-i$,
write $T_2=iJ$, $J=\operatorname{diag}(1,-1)$ and $S_2=iL$.
Here $L$ is a real symmetric involution and is
rational by cyclotomicity, since $T_2$ has order
four and the odd action is trivial. We have
$LJL=JLJ$. A nondiagonal solution requires
off-diagonal entry $\pm\sqrt3/2$, hence $L=J$.

We have accounted for the entire local action
on $P,P',A,B$ and the four $Y$. The orthogonal
complement has $T_2=1$ and so is fixed locally
at two.

\subsection{The six positions at thirteen}

At every label of twist order divisible by thirteen,
$q+q'=0$ by Theorem~\ref{li:half}. Hence $(Sz)_Y=2q_Y>0$
there. These are exactly the six positions just found.
Their restrictions are $[FP']-[\one]$, so $q_Y=\delta$.
Their twists run once over the nonsquares since
$G=-\sqrt{13}$. This proves the line for $Z$.
The span of $z$ and the six $Z$ is invariant. It is the
orthogonal complement of $p$ in the local cosine block,
and each complementary factor fixes it pointwise by
commutation and projection of $Cz$ onto its distinct
nontrivial local twists.

\subsection{The remaining masses}

By the Cauchy theorem for the exponent the remaining
eight squares of mass in units of $1/81$ can occur
only at powers of three, including twist one.
Indeed outside the listed induction and even and
thirteenth positions, $q$ is rational, integral
at two and $Dq$ integral, so $m=9q$ is a positive
integer. Subtracting the known contributions in
the norm and first moment of $SP$ gives
\[
                   \sum m^2=8,\qquad
                   \sum m^2\theta=-1 .
\]
The masses are constant on square classes by
Galois symmetry, with no sign since $q$ is rational
and positive. At an order $3^j$, $j\ge2$, the two
square classes each have size $3^{j-1}$.
No order above nine is possible. The two classes at
nine separately have twist sum zero. If the mass
at one is $b$, the masses at the two primitive
cube roots must each be $b+1$. This leaves $6-3b$
squares at ninth roots, so $b=0,1,2$. All $m$ are
one, since at the first three twists each mass is at
most three and a larger $m$ at a ninth root would cost
at least twelve squares there by Galois symmetry.
Thus we have $2-b$ triples at ninth roots, counted
with multiplicity, each triple a square class.

Denote the four induction positions $H_j$ and the eight
further positions of $q=1/9$ together by $\mathcal X$. We have
\begin{equation}\label{eq:thirteenX}
             9(S_{X,P},S_{X,P'},S_{X,A},S_{X,B})
                         =(1,1,0,2)\qquad (X\in\mathcal X)
\end{equation}
by \eqref{eq:thirteenF}. Apply the character $B$
to the third indicator minus the first indicator.
By the induction formula the result is
\[
       \sum_J 36q_J S_{J,B}(\theta_J^3-\theta_J)
                =\frac89\sum_{X\in\mathcal X}
                             (\theta_X^3-\theta_X).
\]
The $Y$ cancel in pairs and the $Z$ have zero
coefficient. The primitive cube roots contribute
$3(b+1)$ inside the last sum and each triple of ninth
roots contributes $3\omega$ or $3\omega^2$. At $b=1$
the result is $8(6+3\omega^{\pm1})/9$. At $b=0$ with
two triples in the same class it is
$8(3+6\omega^{\pm1})/9$. Both values have norm $64/3$,
impossible since $B$ has integer values and indicators
are algebraic integers. Thus $b=2$ gives completion
$\mathrm I$, and $b=0$ with one triple in each class
gives completion $\mathrm{II}$.
This finishes the proof of Theorem~\ref{thm:thirteencenter}.
\hfill$\square$

We record one further consequence to use below.
By \eqref{eq:thirteenX} and the invariant spaces
at two and thirteen the twelve positions of
$\mathcal X$ together with
$c_0=(p+2B)/\sqrt6$ span an invariant subspace.
In fact
\[
                     S c_0=c_0/3+(\sqrt6/9)\sum X .
\]
\section{Exclusion of the cubic triples at nine}
\label{sec:thirteenorbit}

\begin{theorem}\label{thm:thirteenorbit}
Neither $\mathcal Q_{10,\mathrm C}$ nor
$\mathcal Q_{16,\mathrm C}$ admits a complex
categorification. In the other two cases only
completion $\mathrm I$ of Theorem~\ref{thm:thirteencenter}
is possible.
\end{theorem}
\begin{proof}
Use Theorems~\ref{thm:thirteendescent}
and~\ref{thm:thirteencenter}. Write
$M=9S|_{\mathcal X,\mathcal X}$ and denote the
column of twists on $\mathcal X$ by $\theta$.
Every entry of $M$ is an algebraic integer by the
Verlinde formula. Write $H$ for the set of the four
$H_j$, $C=M|_{H,H}$ and $\mathbf e$ for a column
of ones, of the indicated size. The invariant
subspace at the end of Section~\ref{sec:thirteencenter}
and the induction sum give
\begin{equation}\label{eq:thirteenM}
 \begin{gathered}
    M\mathbf e=-3\mathbf e,\qquad
    M\theta=9\bar\theta-3\mathbf e,\qquad
    C\mathbf e=5\mathbf e,\qquad
    M\mathbf1_H=9\mathbf1_H-4\mathbf e,\\
    MM^*=81I-6\mathbf e\mathbf e^t,\qquad
    M\operatorname{diag}(\theta)M
     =9\operatorname{diag}(\bar\theta)M
                  \operatorname{diag}(\bar\theta)-6\mathbf e\mathbf e^t .
 \end{gathered}
\end{equation}
For the second and last identities apply
$STS=T^{-1}ST^{-1}$. All $H$-rows are real, since
the corresponding characters are real.

\paragraph{Ninth roots.}
Suppose completion $\mathrm {II}$ occurs. Call
the two positions of twists $\omega^{\pm1}$
the two singles. With $\xi=\zeta_9$, index the
other six positions by
\[
                  \xi^{4^t},\quad \xi^{-4^t}
                         \qquad (0\le t\le2).
\]
The Galois action on all these positions is unsigned
since the $q$'s are positive and rational. The
singles are fixed, so the two entries of any
$H$-row there are rational. For a fixed $H$-row
write $r_t,s_t$ for its entries on the two triples,
and put $R=\sum r_t\omega^t$, $L=\sum s_t\omega^{-t}$.
Take a Galois element of power two modulo nine
and power one at four and thirteen. On the columns
it cycles each triple by $t\mapsto t+1$, since
it squares the power on the twists. On the rows
it permutes $H$, by the induction character formula.
Reversing both cycles if needed gives the same
argument. Consequently the contributions of the
two triples to $M\theta$, on applying successively
this row permutation, are
\[
                \xi\omega^{-j}R+\xi^{-1}\omega^j L
                                  \qquad(0\le j\le2).
\]
They are constant by the first line of
\eqref{eq:thirteenM}. Hence $R=L=0$. By reality
each triple is constant, thus integral since it
is now fixed by the Galois action.

The same line of \eqref{eq:thirteenM} shows that
the entries at the singles are both $-1$, and
the two triple columns are $-\mathbf e+v$ and
$-\mathbf e-v$ with $v\in\Z^4$ perpendicular
to $\mathbf e$. With $J=\mathbf e\mathbf e^t$
of size four, the last two equations on $H$ give
\[
       C^2=81I-14J-6vv^t,\qquad C^2=9C-5J .
\]
Thus $C=9I-J-2vv^t/3$. If $v\ne0$ the two
equalities on $v$ imply $\|v\|^2=27/2$,
impossible. It follows that $C=9I-J$. In
particular all four $H$-rows are rational and
distinct. They cannot realize a cubic orbit.

\paragraph{The third indicator.}
In the rational case every one of the eight
noninduction positions of $\mathcal X$ has
the same forgetful image, by \eqref{eq:thirteenX}
and the entries $-1$ just obtained. Their
contribution to the difference of the third and
first indicator vectors is zero, since
\[
                      \sum_{X\in\mathcal X}
                              (\theta_X^3-\theta_X)=0 .
\]
The $Y$ cancel in pairs. The $Z$ also have a
common forgetful image $(d-d')/\sqrt{13}$,
and cubing permutes their twists as $3$ is a
square modulo thirteen. Thus the third indicator
of every nonunit is zero. But the rotation on
$\Hom(\one,X_1^3)$ has order dividing three and
the space has dimension two or one at
$\mu=10,16$ respectively, by \eqref{eq:pumid13}.
Such a rotation cannot have trace zero.

\paragraph{The remaining exponent.}
In completion $\mathrm I$ the exponent is $156$.
Every character value is a coordinate of $S I(X)$
for some simple $X$ in the original category.
The field $\Q(\zeta_{156})$ does not contain
$2\cos(2\pi/9)$, since its intersection with
$\Q(\zeta_9)$ is $\Q(\zeta_3)$. This proves
the remaining exclusion.
\end{proof}
\section{Two modular data of rank twenty-six}
\label{sec:thirteendata}

\begin{theorem}\label{thm:thirteendata}
The existence of a complex fusion category with
ring Q2 or Q4 is equivalent to the following
condition. There is a pseudo-unitary modular
category of dimension $D^2$ with the dimensions and
twists of completion $\mathrm I$ in
Theorem~\ref{thm:thirteencenter}, in which
\begin{equation}\label{eq:thirteenlag}
                     P+P'+A+B+H_0+H_1+H_2+H_3
\end{equation}
admits a connected \'etale algebra. Here $P$ is
the unit. The category of modules gives Q4 if
it contains a simple of dimension $3+\sqrt{13}$,
and Q2 otherwise.

The modular data are among two possibilities up
to simultaneous permutation, described below.
There are at most three possibilities if we
distinguish the object \eqref{eq:thirteenlag}.
\end{theorem}

For the forward direction apply
Theorems~\ref{thm:thirteendescent}--\ref{thm:thirteenorbit}
and use induction of the unit. Conversely the sum
of the normalized dimensions in
\eqref{eq:thirteenlag} is one, so the algebra is
Lagrangian. As in Section~\ref{sec:cubiccenter},
the module category is a pseudo-unitary fusion
category of dimension $D$, of rank eight with
commutative Grothendieck ring, and the specified
modular category is its center by
\cite[Corollary~4.1(i)]{DMNO}. Theorem~\ref{thm:nonsimple}
implies simplicity by dimension. Thus
Theorems~\ref{thm:pumidfinite} and~\ref{thm:thirteenorbit}
give the alternatives, distinguished by the first
nonunit dimension in \eqref{eq:pumid13}.

\subsection{The two matrices}

Use the order $P,P',A,B$ followed by $\mathcal X$,
the four $Y$ and the six $Z$. The first diagonal
block is
\[
 \begin{pmatrix}
 1/D&1/D'&1/4&1/36\\
 1/D'&1/D&1/4&1/36\\
 1/4&1/4&3/4&-1/4\\
 1/36&1/36&-1/4&11/36
 \end{pmatrix}.
\]
The rows from the three other sets to this block
are respectively
\[
             (1,1,0,2)/9,\quad (1,1,-1,-1)/4,
                         \quad (1,-1,0,0)/\sqrt{13}.
\]
Between different sets among these three the
entries vanish. These assertions were proved
in Section~\ref{sec:thirteencenter}, with the
diagonal entry at $B$ following by the fixed
induction sum. On the $Y$ in order of twists
$i,-i$ the block is
\[
 \begin{pmatrix}
 -J/4+i uu^t/2&J/4\\
 J/4&-J/4-i uu^t/2
 \end{pmatrix},\qquad u=(1,-1)^t .
\]
Here and below $J$ denotes an all-ones matrix
of the relevant size. This is the action on
the sum, twist-weighted sum and two differences
computed there. On the six $Z$ indexed by
$\theta_j=\zeta_{13}^{2j^2}$, $1\le j\le6$, the
block is
\begin{equation}\label{eq:thirteenZ}
                  -\frac{2}{\sqrt{13}}
                       \cos(8\pi jk/13).
\end{equation}
To see uniqueness use
$ST^b S z=(\frac b{13})T^{-1/b}S z$
for $13\nmid b$ on this local subspace,
by Bruhat. At $b=0$ the result is $z$.
These equations determine the entries by
Fourier inversion and \eqref{eq:thirteenZ}
satisfies them by completing the square in
$\sum_{x\bmod13}\zeta_{13}^{2bx^2+4jx}$.

Use the three sets of sizes $6,3,3$ in
$\mathcal X$ ordered by twist $1,\omega,\omega^2$.
Put
\[
       S_{\mathcal X,\mathcal X}=\frac{3L-J}{9},
       \qquad
       L_0=\begin{pmatrix}
              3I&0&0\\0&3I-J&J\\0&J&3I-J
             \end{pmatrix}.
\]
One possibility is $L=L_0$. For the second
choose a difference $v_j$ of two coordinate
vectors in each of the three sets, $j=0,1,2$.
Then
\begin{equation}\label{eq:thirteenL}
   L=L_0-2\sum_{j=0}^2 v_jv_j^t+
                      \sum_{j\ne k} v_jv_k^t.
\end{equation}
The pair for $v_0$ consists either of two among
$H_1,H_2,H_3$ or of the two twist-one positions
outside induction.

\subsection{Reality at three}

Work first with $M=9S_{\mathcal X,\mathcal X}$
as in \eqref{eq:thirteenM}. Each entry belongs to
$\Q(\sqrt{-3})$, since the local actions away
from three are trivial on these positions.
At two this follows from the explicit action,
and at thirteen from the invariant space on
$z$ and the six nonresidue positions, whose
orthogonal complement has trivial upper unipotent.
Apply the local Galois formula.
All four $H$ are self-dual. Thus at each of
$1,\omega,\omega^2$ at most one dual pair of
distinct labels is possible.

Suppose there is such a pair. On the antisymmetric
subspace for duality take the orthonormal basis
of normalized differences. In this basis
$S=iR$ with $R$ a real symmetric orthogonal matrix,
whose entries belong to $\sqrt3\,\Q$. Indeed
the differences have the same normalization, so
all entries of $iR$ are in $\Q(\sqrt{-3})$.
For a row $j$ in this subspace the braid
relation gives
\[
             -\sum_k(\theta_k/\theta_j)R_{jk}^2
                                  = i R_{jj}.
\]
The real part gives $R_{jj}^2=1/3$. The imaginary
part then puts all the remaining $2/3$ in a single
position, impossible for an entry in $\sqrt3\,\Q$.

Hence $M$ is integral. In fact $M\equiv-J\bmod3$.
To verify this use a geometric block of the center
at a place over three. The sum of $q_j^2$ over a
block is integral at three, being the unit
coefficient of its lifted idempotent. If the block
contains any position in $\mathcal X$, it must
also contain $P,P'$ or $B$. Otherwise the
nonintegral contribution would be $k/81$ with
$1\le k\le12$. At any $X\in\mathcal X$ the three
corresponding character values are
$D/9,D'/9,8$, all reducing to $-1$. The values
of the characters in this block indexed by
$\mathcal X$ are the entries of $M$. This proves
integrality of $L=(M+J)/3$.

\subsection{The three difference spaces}

By \eqref{eq:thirteenM}, $L$ has row sums three
and $L\theta=3\bar\theta$. Thus $L$ agrees with
$L_0$ on the three set sums. On their orthogonal
complement in $\mathcal X$, a direct sum of three
difference spaces, $S=L/3$ and $S^2=1$.
Write $D_j$ for the diagonal blocks of $L$
there and $E_{jk}$ for the off-diagonal blocks.
On the $j$-th space the real and imaginary parts
of $STS=T^{-1}ST^{-1}$, after division by its
twist, give
\begin{equation}\label{eq:thirteenD}
 D_j^2=2D_j+3I,\qquad
              E_{jk} E_{kj}=3I-D_j\quad(k\ne j).
\end{equation}
Indeed the two off-diagonal products are equal
and their sum is $9I-D_j^2$. Thus the multiplicity
of $-1$ on the diagonal blocks is the same for
all three. It cannot be two, since on a set of
size three this would give full diagonal block
$-I+J/3$, contrary to integrality.

Multiplicity zero gives exactly $L_0$. For
multiplicity one, on either set of size three
the integral matrix $3I-J-L_{jj}$ is positive
of rank one, trace four and kills the sum.
Thus it equals $2v_jv_j^t$ for a coordinate
difference $v_j$. Indeed write it as an integral
multiple of the square of a primitive integral
column. A vector of squared length four on
three positions cannot have sum zero.
By \eqref{eq:thirteenD}, $L_{01}=v_0 v_1^t$
for an integral sum-zero column $v_0$ of
squared length two. The same identity specifies
the other blocks up to signs. On the three
normalized differences the diagonal entries of
$S$ are $-1/3$ and the others $\pm2/3$.
Orthogonality gives positive product of their
three signs, absorbed in the choices of the
$v_j$.

Finally $L\mathbf1_H=3\mathbf1_H$, so $v_0$
cannot mix induction with its complement.
For any $X\in\mathcal X$, the forgetful
multiplicity row is
\[
 \frac{d+d'+2B-\sum_{j=0}^3 H_j}{9}
                    +\frac13\sum_{j=0}^3 L_{X,H_j}H_j
\]
in character notation. The first term is integral
by \eqref{eq:pumid13}. There is a coordinate
with $h=2$ and all three other $H_j$ zero, so
$3\mid L_{X,H_0}$. This rules out $H_0$ in
$v_0$ and proves Theorem~\ref{thm:thirteendata}.
\hfill$\square$%

\section{The even part at index \texorpdfstring{$4+\sqrt{13}$}{4+sqrt(13)}}
\label{sec:q4}

\begin{theorem}\label{thm:q4}
There is a unitary fusion category with
Grothendieck ring $\mathcal Q_{16,\mathrm R}$
of \eqref{eq:pumid13}. It is the even category
of a pair of dual $1$-morphisms $L,\overline L$
with
\[
          L\overline L=\one+X_1,\qquad
          \dim(L\overline L)=4+\sqrt{13}.
\]
Before orthonormalization one can use the field
$\Q(z)$, where $|z|=1$ and
$z^4-3z^3+z^2-3z+1=0$.
\end{theorem}

\begin{proof}
The second line of \eqref{eq:sfmatch} identifies the
rational triple at maximum sixteen, hence Q4.
Apply \cite[Theorem~4.1]{SF}.
\end{proof}

\subsection{Notation for the common center}

Use the labeling of \cite[Figure~2 and (4.1)]{SF}.
The simples on the Q4 side are $X_p$. Write $\mathcal U$
for the opposite even part of rank twelve, $U_q$ for its
simples, $L_0=L$, $L_1=\overline L$ and $\widehat j$ for
the eight odd simples from Q4 to $\mathcal U$.
Write $H,G$ in the convention
\begin{equation}\label{eq:q4graphs}
 H_{pj}=[X_pL_0:\widehat j],\qquad
 G_{qj}=[L_0 U_q:\widehat j].
\end{equation}
By duality the two principal incidence matrices are $H,\tau G$
with $\tau=(3\,4)(10\,11)$, and $L_1 L_0=\one+U_2$.
Put $r=\sqrt{13}$ and use $z+z^{-1}=(3-r)/2$.
For the tube calculation in Section~\ref{sec:q4tube} use the
first-root path bases of \cite[proof of Theorem~4.1]{SF}.
The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/rank8-subfactors/verification/q4.gp}{paths} are selected at
$z=468380\bmod1000037$ and evaluated over $\Q(z)$.

\begin{corollary}\label{cor:q4}
One of the rank-$26$ modular data in
Theorem~\ref{thm:thirteendata} occurs for a
unitary modular category with a Lagrangian
algebra on \eqref{eq:thirteenlag}.
\end{corollary}
\begin{proof}
Use the center and induction of the unit in
Theorem~\ref{thm:q4}.
\end{proof}
\section{Two further rings at discriminant thirteen}
\label{sec:q2}

\begin{theorem}\label{thm:q2}
The ring $\mathcal Q_{10,\mathrm R}$ is realized by a
unitary fusion category Morita equivalent to the category
of Theorem~\ref{thm:q4}.
\end{theorem}
\begin{proof}
The third line of \eqref{eq:sfmatch} gives the rational
triple at maximum ten in \eqref{eq:pumid13}, hence Q2.
Apply \cite[Theorem~7.1(a) and Corollary~9.1]{SF}.
We denote this category of $C$-bimodules in $\mathcal U$
by $\mathcal B$, where $C=\one+U_8$. Its simples $Y_i$
are ordered as in \eqref{eq:pumid13}. In this order the free
bimodule on $\one$ is $\one_{\mathcal B}+Y_2$ by
\cite[Figure~5]{SF}.
\end{proof}

\begin{theorem}\label{thm:q17}
The noncommutative ring $\mathcal Q_{17,\mathrm N}$ of
\eqref{eq:q17chars} has a unitary realization in the
same Morita class as Q2 and Q4.
\end{theorem}
\begin{proof}
The ordered comparison in Section~\ref{sec:sfmatch}
identifies this ring with the dual side in
\cite[Theorem~7.1(b)]{SF}. Thus we may take the bimodules
over $C_7=\one+U_7$ in the same $\mathcal U$.
The Morita equivalences are those of
\cite[Corollary~9.1]{SF}.
\end{proof}

\begin{corollary}\label{cor:q2}
A single unitary modular category of rank twenty-six
admits three Lagrangian algebras whose module categories
have the rings Q4, Q2 and $\mathcal Q_{17,\mathrm N}$.
\end{corollary}
\begin{proof}
Use the first family of \cite[Corollary~9.1]{SF}.
The center of the Q4 realization has rank twenty-six by
Theorem~\ref{thm:thirteendata}.
\end{proof}

\subsection{Reading the multiplicities needed for induction}
For $a=8,7$ put $C_8=C$. Let $B_a,D_a$ denote the
principal and dual incidence matrices of
\cite[Figures~5 and~6]{SF}, respectively, with the odd labels
matched by duality. These two pairs of matrices supply all
the following data for the comparison of the inductions.

First, the matrix $M^{(a)}$ of underlying objects, with rows
indexed by $U_i$ and columns by simple $C_a$-bimodules $Y_b$
in the indicated dual ring, is
\begin{equation}\label{eq:sfres}
 M^{(a)}_{ib}=(B_aD_a^t)_{i,b^*}
 \qquad\text{by \cite[(8.4)]{SF}} .
\end{equation}
Here the involution is trivial for $a=8$ and interchanges
$4,5$ for $a=7$. Second, let $R_a$ be the action of $C_a$
on the eight odd simples of \eqref{eq:q4graphs}, with inputs
in the rows. Right multiplication by $C_a$ in $\mathcal U$
is $B_aB_a^t$. Associativity on $L_0 U_i C_a$ gives
\begin{equation}\label{eq:sfgram}
       GR_a=B_aB_a^tG,\qquad
       R_a=(G^tG)^{-1}G^t B_aB_a^t G .
\end{equation}
Indeed $\det(G^tG)=324$ by \cite[(4.1)]{SF}. In particular
these actions are determined by the graphs. The odd vertices
in \eqref{eq:sfgram} are those of the index $4+\sqrt{13}$
inclusion, whereas the columns of $B_a$ are the six odd
vertices of the inclusion defined by $C_a$.

\section{Identifying the common center of rank twenty-six}
\label{sec:q4tube}

\begin{theorem}\label{thm:q4tube}
For the categories of Theorems~\ref{thm:q4},
\ref{thm:q2} and~\ref{thm:q17} the modular datum of the
center is the first one of Theorem~\ref{thm:thirteendata},
with $L=L_0$.

In the notation of that theorem denote the two
twist-one positions of $\mathcal X$ outside
induction for Q4 by $E_1,E_2$. The three inductions
of the unit give Lagrangian algebras on the following
objects, up to labeling.
\[
\begin{array}{c|l}
 \mathrm{Q4}& P+P'+A+B+H_0+H_1+H_2+H_3\\
 \mathrm{Q2}& P+P'+A+B+H_0+H_2+E_1+E_2\\
 \mathcal Q_{17,\mathrm N}& P+P'+2A+H_1+E_1 .
\end{array}
\]
In the first two lines $h$ corresponds to $H_0,H_2$,
respectively. In the last line the scalar triples for
$H_1,E_1$ are respectively $(1,-2,1)$ and $(-1,1,2)$
in the notation of Section~\ref{sec:ncqf}.
\end{theorem}

The first assertion can be decided with three
diagonal entries. On the triple of twist $\omega$
the possible diagonals of $9S$ are
\[
                          (5,5,5),\qquad (5,-1,-1)
\]
up to order. We calculate this block directly
from the first graph construction. Only tubes
having one prescribed boundary simple are needed.

\subsection{A trace on one boundary}

Write $\mathcal C$ for the category of
Theorem~\ref{thm:q4}. Use lower case letters
for its simple objects, $d_i$ for their
dimensions, and $M,N$ for simple objects of
its center. Use half-braidings in the form
$\sigma^M_a:aM\to M a$. Denote by $V_{M,i}$
the space of maps $i\to M$ after forgetting.
We recall the tube description
\cite[\S\S2,4]{NYtube} and give the conventions
for this calculation.

Put
\[
   \mathcal T_{ij}=\bigoplus_a\Hom(i a,a j).
\]
For $p:i a\to a j$, $q:j b\to b l$ form
$(1_a\otimes q)(p\otimes1_b)$. Decompose $a b$
at the input and output and sum its diagonal
blocks on each multiplicity space. This defines
$pq\in\mathcal T_{il}$. Thus for a basis of
inclusions $u:c\to a b$ and dual projections
$\tilde u$ its $c$-component is
\begin{equation}\label{eq:q4tubeprod}
     \sum_u(\tilde u\otimes1_l)(1_a\otimes q)
          (p\otimes1_b)(1_i\otimes u).
\end{equation}
In particular these projections need not be
adjoints in the path bases.

The action $\rho_M(p):V_{M,j}\to V_{M,i}$ is
given by
\[
       v\longmapsto
       \operatorname{ptr}_{a}\!
        \left(\sigma^M_a(1_a\otimes v)p\right),
\]
closing the right strand. It respects products
by naturality, the half-braiding identity and
additivity of the partial trace. With these
conventions
\begin{equation}\label{eq:q4tubedecomp}
      \mathcal T_{ij}\simeq
        \bigoplus_M \Hom_{\mathbb C}(V_{M,j},V_{M,i}).
\end{equation}
For instance, one can see completeness directly.
A map intertwining the actions must respect
the vertex projections. Thus it comes from
a map of underlying objects. Testing all
$p$ in the partial trace formula shows that
this map intertwines the half-braidings, by
nondegeneracy of the trace pairing between
$\Hom(i a,a j)$ and $\Hom(a j,i a)$. The same
argument applies to subspaces by testing the
components from the subobject to its complement.
An invariant family therefore gives a central
subobject, since the half-braiding restricts to
an injection between objects of the same
dimension. This gives inequivalent irreducible
representations. The dimensions in
\eqref{eq:q4tubedecomp} agree by computing
$\dim\Hom(I(i),I(j))$ for central induction.
This proves the assertion.

Let $\chi_{M,i}$ be the ordinary trace on
$V_{M,i}$. On $\mathcal T_{ii}$ the element
with wrapping label $i$ and identity map on
$i i$ acts by the twist of $M$, by the partial
trace definition of the twist. For every $a$
define $B_{M,i}(a):a i\to i a$ by
\begin{equation}\label{eq:q4partial}
 \operatorname{Tr}_{i a}\big(B_{M,i}(a)p\big)
                    = d_i\chi_{M,i}(p)
            \quad (p\in\Hom(i a,a i)),
\end{equation}
where $\operatorname{Tr}$ is categorical trace.
Thus $B_{M,i}(a)$ sums the diagonal blocks of
$\sigma^M_a$ on the copies of $i$ in $M$.
It is itself an element of $\mathcal T_{aa}$,
with wrapping label $i$.

\begin{lemma}\label{lem:q4tube}
With $m=\dim V_{M,i}$,
\[
 \sum_a d_a\chi_{N,a}\big(B_{M,i}(a)\big)
              =m d_i\,\frac{D S_{MN}}{\dim M}.
\]
Here $S$ uses the trace of double braiding.
\end{lemma}
\begin{proof}
Trace the double braiding of $M,N$ over $N$.
This gives a central endomorphism of $M$,
hence the scalar $D S_{MN}/\dim M$.
Take the trace on the $i$-isotypic summand
after forgetting. Decomposing $N$ as well
gives the sum of the traces of
$B_{M,i}(a)B_{N,a}(i)$, as asserted.
\end{proof}
With the opposite convention one conjugates
the modular data. The two alternatives on
either primitive third root triple are unchanged.

\subsection{The three positions of twist \texorpdfstring{$\omega$}{omega}}

Set $i=X_1$ in the notation of Q4.
Write $\Omega$ for the twist element of
$\mathcal T_{ii}$. Use also $U\in\mathcal T_{ii}$
with wrapping label $X_2$ and coefficients
$1,2$ on the channels $X_3,X_6$ respectively.
Indeed $X_1 X_2=X_2 X_1=X_3+X_6$ as classes.
These coefficients refer to the root bases of
Section~\ref{sec:q4}. In general the basis of
$\Hom(i a,a j)$ consists of a choice of a
simple $k$, a copy of $k$ in $i a$ and a copy
in $a j$. The map sends that input line to
the indicated output line at the root and
annihilates the others.

Reduce at
\[
      p=1000039,\qquad z=57980,\qquad\omega=146730 .
\]
Both defining polynomials have simple roots
there. All matrices used in the products below
are integral at this place. This follows by
reducing the path matrices, including the
checks that each change of basis being inverted
is nonsingular. We describe the calculation
so that the sizes and the use of reduction are
explicit.

\begin{enumerate}
\item On $\mathcal T_{ij}$ form left multiplication
by $\Omega,U$. On the kernel of $\Omega-\omega$
the three eigenvalues of $U$ that occur as $j$
varies are
\[
                         143693,\quad823818,\quad830144.
\]
The dimensions are
\[
\begin{array}{c|rrrrrrrr}
 j&0&1&2&3&4&5&6&7\\\hline
 \dim\mathcal T_{ij}&9&55&46&46&46&239&248&276\\
 \dim\ker(\Omega-\omega)&0&3&3&3&0&12&15&12\\
 \text{dimension per eigenvalue}&0&1&1&1&0&4&5&4
\end{array}
\]
For $j=i$ take the three joint left eigenvectors
as covectors and normalize their values on the
identity of the corner to one.

\item Use each covector as $\chi_{M,i}$ in
\eqref{eq:q4partial}. In channel $k$ transpose
the matrix of covector entries and multiply by
$d_i/d_k$. This gives $B_{M,i}(a)$. On
$\mathcal T_{ia}$ take the trace of right
multiplication by this element on each of the
three joint eigenspaces in step one. Sum with
weights $d_a/d_i$. The matrix obtained modulo
$p$, with rows and columns in the indicated
eigenvalue order, is
\[
                   \begin{pmatrix}
                    5&-4&-4\\-4&5&-4\\-4&-4&5
                   \end{pmatrix}.
\]
\end{enumerate}

Here are the details for forming the matrices
in these steps. For $i,a,b,d$ take the change
of basis $R(a,b;i,d)$ from paths $i(a b)\to d$
to paths $(i a)b\to d$. For a summand $c$ of
$a b$ start with its root coordinate in
$(a b)(0,c)$ and propagate it along the basis
paths of $c(i,d)$ by \eqref{eq:b27tensor}.
Place the resulting vectors in columns, in
order of intermediate simple and then the two
multiplicity indices, inner index first.
To compute \eqref{eq:q4tubeprod} at $d$ apply
in succession
\[
 R(a,b;i,d),\quad p\otimes1_b,\quad
 R(j,b;a,d)^{-1},\quad 1_a\otimes q,\quad R(b,l;a,d).
\]
The last paths are $(a b)l\to d$ and one takes
the diagonal sums in the multiplicity index of
$c$ in $a b$. The file \rankfile{evenparts/q4tube.gp}{\texttt{q4tube.gp}}
uses \rankfile{evenparts/q4tube.gp\#L51}{\texttt{recT}},
\rankfile{evenparts/q4tube.gp\#L64}{\texttt{leftT}} and
\rankfile{evenparts/q4tube.gp\#L88}{\texttt{rightT}} for these steps.
It works from the matrices of the graph,
independently of the proposed modular data.

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm:q4tube}]
We justify the identification made in step two.
Over characteristic zero, the kernel on
$\mathcal T_{ii}$ has dimension $\sum_M m_M^2$
over the three labels of twist $\omega$, where
$m_M=\dim V_{M,i}$. The restriction formula of
Section~\ref{sec:thirteendata} gives
$\sum_M m_M=3$ for either datum. Equivalently
one may sum the three rows of the block before
applying character inversion. The computed
kernel dimension modulo $p$ is three, hence
$m_M=1$ for all three.

The projector to this twist is integral at the
chosen place, by averaging powers of $\Omega$
with denominator $156$. Thus reduction preserves
its rank on every $\mathcal T_{ij}$. On the
three-dimensional space at $j=i$ the three
simple roots of the auxiliary characteristic
polynomial lift separately. On all the other
spaces the same scalars act on the corresponding
summands by \eqref{eq:q4tubedecomp}. Their
pairwise differences are units, so the three
projectors are again integral. The normalized
covectors are the three characters, since each
has dimension one on this corner and its
normalization survives reduction. Right
multiplication in step two has trace
$\chi_{N,a}$ on the indicated summand by
\eqref{eq:q4tubedecomp}. By Lemma~\ref{lem:q4tube}
and $\dim M=D/9$ the resulting entries are the
reductions of $9S_{MN}$. The three diagonal
entries distinguish the alternatives, proving
$L=L_0$.
\end{proof}

\subsection{Placing the three algebras in a single ordering}

\begin{proof}[Proof of the second assertion of Theorem~\ref{thm:q4tube}]
Write $X_i,Y_i$ for the bases of Q4 and Q2
respectively, in the order of Section~\ref{sec:q2}. Write
$x_1,x_2,x_3$ for the three rational triple
rows in each case, in order of the positions
in $J$ in \eqref{eq:pumid13}. A superscript
$(4)$ or $(2)$ distinguishes the rings.

For Q2 return to $C=\one+U_8$ and its bimodule
category $\mathcal B$ in Section~\ref{sec:q2}.
Let $\mathcal M$ be the category of right
$C$-modules on the odd side from sector zero
to sector one, giving the Morita equivalence
between $\mathcal C$ and $\mathcal B$. We use
two observations.
\begin{enumerate}
\item The number of common summands in the
two inductions of the unit equals the rank
of $\mathcal M$. Indeed take the tube space
between the two unit boundaries in the
connected $2$-category of this equivalence.
Each simple between the two sectors gives
one dimension. Decomposition as in
\eqref{eq:q4tubedecomp}, now with the two
vertices at different sectors
\cite[Proposition~4.2 and Theorem~4.3]{NYtube},
gives the inner product of the inductions.
Both are multiplicity-free.
\item The images of the two complex rings
acting on $K_0(\mathcal M)_{\mathbb C}$ coincide.
Indeed both are images of the common center,
since forgetting is onto over $\mathbb C$
by the character formula in
Section~\ref{sec:thirteendata}. The two actions
of a central object are identified by its
half-braiding. In particular each character
occurring in this action identifies the
corresponding induction labels, by restricting
the characters of the common center.
\end{enumerate}

Let $T$ give the multiplicities in free right
modules on the odd objects $\widehat j$. We find
\[
 T=\begin{pmatrix}
 1&0&0&0&0&0\\0&1&1&0&0&0\\1&1&1&0&0&0\\
 0&1&0&1&1&0\\0&0&0&1&0&0\\1&2&1&1&1&1\\
 0&2&1&0&1&2\\0&1&0&0&1&0
 \end{pmatrix},\qquad
 \ker T=\mathbb C u,\quad u=(0,-1,1,0,1,0)^t .
\]
Indeed free adjunction gives $TT^t=R_8$ with $R_8$ as
in \eqref{eq:sfgram}. Multiplication verifies this equality
and $\ker T=\mathbb C u$.
For uniqueness, rows $0,4$ give two different
units. Rows $1,7$ have norm squared two and
meet in one place. Rows $2,3$ are the sums of
$0,1$ and $4,7$, respectively. In row $5$ the
entry in the common place of $1,7$ must be
two, since the three places in their union
contribute $k^2+2(3-k)^2\le7$. This leaves
one further unit. In row $6$ the same expression
is at most ten and the inner product with
row $5$ is eight, forcing the displayed row.
Every simple occurs in a free module. This
proves that the rank is six.

Take $m$ to be the first simple in this order,
the free module on $L_0$. Its internal ends
on the two sides have coefficient vectors
\[
      (1,1,1,1,0,1,2,1),\qquad
      (1,1,2,1,1,0,1,1).
\]
On the left use $[X_i L_0,L_0 C]$, with square
brackets here denoting inner product. On the
right the multiplicity is that of $\one+U_2$
paired with the underlying object of $Y_i$,
since $L_1 L_0=\one+U_2$. Thus we add rows $0,2$
of $M^{(8)}$ in \eqref{eq:sfres}.

The two internal ends have values
$87\pm24r,1,9$ on $P,P',A,B$. On $h,x_1,x_2,x_3$
their values are respectively $(3,0,0,0)$ and
$(0,3,0,0)$. A character occurs in the span
of translates of $m$ precisely when the value
is nonzero, by taking the $m,m$ entry of its
primitive idempotent. This identifies the first
five common positions, including
$h^{(4)}=x_1^{(2)}$. The span is $\operatorname{im}T^t$,
since free modules are preserved by the left
action and $T$ has rank five.

On its orthogonal complement let $\lambda_j$
be the eigenvalue of $Y_j$. Put
$v=T^t(e_1+e_7)=3e_1+u$, with positions
numbered from zero on both sides. For the
action matrix $M_j$ of $Y_j$,
\[
        v^t M_j v +3\lambda_j=9(M_j)_{11}.
\]
The left quadratic form is the inner product
of the underlying object of $Y_j$ with
$(\widehat1+\widehat7)^*(\widehat1+\widehat7)$
by free adjunction. Its coordinates follow from the
graphs as well. Put $X=U_2$ and $g=U_1$ in $\mathcal U$.
Thus $g^2=\one$ by \cite[(7.2)]{SF} and duality. In
\eqref{eq:q4graphs} rows $0,1,2,3$ of $G$ give
$\widehat1+\widehat7=L_0(X-\one)(\one+g)$ in the
Grothendieck group, since $Xg=U_3$. Indeed right
multiplication by $\one+X$ is
$(\tau G)(\tau G)^t$, giving $gX=U_4$ and hence
$Xg=U_3$ by duality. We obtain
\[
 (\widehat1+\widehat7)^*(\widehat1+\widehat7)
 =(\one+g)(X^3-X^2-X+\one)(\one+g).
\]
Before the last factor the vector is
$(1,1,1,0,1,0,4,4,2,2,2,2)$ by the same matrix.
Right multiplication by $g$ preserves dimensions and
interchanges $2,3$ and $4,5$. In fact $U_4g\ne U_4$,
since $U_4=gX$ and $Xg\ne X$. This gives
$(2,2,1,1,1,1,8,8,4,4,4,4)$. Pairing with the
columns of $M^{(8)}$ gives $66,102$ for
$j=1,2$. Hence $\lambda_1,\lambda_2$ are both
two modulo three. The character must be rational
and \eqref{eq:pumid13} gives just $h^{(2)}$.

Finally this last position cannot be
$x_1^{(4)}$. Otherwise the matrix of
$\one+X_1$ on the six simples would have
determinant
\[
                (4+r)(4-r)\cdot1\cdot3\cdot2\cdot3=54 .
\]
It factors as $K K^t$ via tensoring with
$L_1$ and its adjoint, with the other space
indexed by right $C$-modules in $\mathcal U$.
That space has rank six by \cite[Theorem~7.1(a)]{SF}.
Thus $54$ would be a square. We may interchange
$X_2,X_3$ and take $h^{(2)}=x_2^{(4)}$.
The last two labels in Q2 must be $E_1,E_2$
since there are exactly six common summands.

\paragraph{The third induction.}
Write $C_7=\one+U_7$ and consider the category of
right $C_7$-modules on the odd vertices from sector
zero to sector one. The free Gram matrix is
$R_7$ of \eqref{eq:sfgram}. Rows $0,4$ specify distinct
unit vectors in the multiplicity matrix. After
deleting those two columns, the eight rows are
\[
        0,a,b,b,0,2b,2b,a,\qquad
        (a,a)=2,\quad (b,b)=3,\quad (a,b)=2 .
\]
Thus $b$ uses three positions and $a$ uses two
of them. Every simple occurs in a free module,
so the rank is five. The same two-boundary tube
argument gives five for the inner product of the
inductions, now counting multiplicities.
The contribution of $P,P',A$ is four. Precisely
one of the two new nine-labels is common to Q4.

Let $m$ be the free module on $\widehat0$. Its
internal ends on the Q4 and $\mathcal Q_{17,\mathrm N}$
sides have respective coefficient vectors
\[
      (1,1,0,0,0,2,2,3),\qquad
      (1,1,1,1,1,1,3,2)
\]
with the second in increasing dimension. For the
first take the scalar product of each adjacency
row $H_{p\bullet}$ of \eqref{eq:q4graphs} with column zero
of the free Gram matrix, namely $(1,0,0,0,0,1,1,1)^t$.
For the second add rows $0,2$ of $M^{(7)}$ in
\eqref{eq:sfres}, since
$L_1L_0=\one+U_2$.
On the four nine-rows of Q4 the only nonzero value
is three at $x_1^{(4)}$. On the two nine-rows of
$\mathcal Q_{17,\mathrm N}$ the only nonzero value
is three at $(1,-2,1)$. These identify the same
central label. Indeed evaluation on the internal
end divided by nine gives the $m,m$ entry of the
corresponding scalar central idempotent. The common
center acts identically from both sides by the
half-braiding, and the character on that summand
is the normalized $S$-column by \cite[Eq.~(2.2)]{R7}.
Thus this label is $H_1$. The only twist-one
nine-labels outside the induction for Q4 are
$E_1,E_2$. We call the remaining label $E_1$,
interchanging the equal underlying columns of Q2
if needed.
\end{proof}

The file \rankfile{rank26.json}{\nolinkurl{rank26.json}} gives $S,T$, the
fusion coefficients of this center and all three
forgetful matrices in this common ordering.
In the last case, write $t_i$ for the matrix trace
and $a_i',a_i$ for the scalar values at $H_1,E_1$
on the $i$-th simple. By character inversion
the coefficient of this simple in $F(Y)$ is
\[
   d_iS_{Y,P}+d_i'S_{Y,P'}+t_iS_{Y,A}
                +a_i'S_{Y,H_1}+a_iS_{Y,E_1}.
\]
The trace term includes the matrix multiplicity.
The calculation in
\rankfile{checks/thirteendata.py}{\nolinkurl{checks/thirteendata.py}}
checks all three restriction maps on every product.
It leaves open whether the second datum of
Theorem~\ref{thm:thirteendata} can occur for another
category.%

\section{Four rational codegrees at discriminant twelve}
\label{sec:pudozen}

\begin{theorem}\label{thm:pudozen}
If a simple commutative rank-eight Grothendieck
ring of quadratic dimension field has a spherical
realization and exactly four rational formal
codegrees, its dimension field is $\Q(\sqrt5)$
or $\Q(\sqrt2)$.
\end{theorem}

By Theorem~\ref{thm:pumidmove} it remains to treat
$c=12$. Use the same notation, in particular
$H=aP_m$, $D=k_D P_n$ with $n>m$, $s=C_n/k_D$,
$w=C_m/a$, $x=s+w$, and write $k$ for the largest
static length. We have
\[
 12(s^2/R_n+w^2/R_m)\le1,\qquad
 R_1=3,\quad R_2=4/3,\quad R_3=27/25,\quad R_4=49/48 .
\]
At $m=1$ we have $w=1/a\le1/4$ by the argument
following \eqref{eq:putwelvedet}. Thus $x<.539$
by maximizing $w+\sqrt{(1/12-w^2/3)R_2}$ up to
$1/4$. For $m\ge2$ use $12x^2\le R_2+R_3$.
We give the calculations in \rankfile{checks/pudozen.py}{\nolinkurl{checks/pudozen.py}}.

\subsection{First eliminate five}

If a five occurs it has a rational companion of
length $l\equiv20\bmod25$ and we have
\[
                 2w=x+1/l
\]
by \eqref{eq:pumidfive}. Thus $w\ge23/120$.
Moreover $5\mid a$ by the nonzero entry on $H$
in Theorem~\ref{thm:pufives}. At $m=1,2,3$
respectively, $w=1/a,4/a,3/a$, with $10,30,10$
dividing $a$ respectively. Each is impossible,
using $x\le\sqrt{(R_3+R_4)/12}$ at $m=3$.

Hence $x\le\sqrt{(R_4+R_5)/12}<.412$.
The remaining two lengths must be $4,b$ with
$6\le b\le11$, since $2w<.462$. In particular
all four rows are rational. By the determinant,
$b(l/5)$ has square class one or six, so
$b=6,9,11$ by reduction at five. Then $w$ is
$23/120,79/360,101/440$ respectively. In the
first and last cases $C_m$ would be divisible
by $23$ or $101$. But $u=2+\sqrt3$ has respective
orders $11,17$ there.

In the middle case $l=20$ by the bound on $x$,
and $s=61/360$. Thus $79\mid C_m$, $61\mid C_n$,
requiring $m\equiv40\bmod80$, $n\equiv30\bmod60$.
Here one uses $u^i=-1$ in residue for each
prime dividing $C_i$. The four orders $11,17,80,60$
follow by powering modulo the respective primes
in the basis $1,\sqrt3$. No odd prime can divide
both $C_m,C_n$ since $v_2(m)\ne v_2(n)$.
Yet $a\mid k_D$ gives $61C_m\mid79C_n$, and
$C_m$ is twice an odd integer greater than $79$.
This excludes five.

\subsection{A bound on the largest static length}

Assume $k\ge1000$. Now $x\ge5/12-.001$,
so $m\le3$ and $w\le1/3$ by $12w^2\le R_m$
and the first-index bound. Hence $s>.08$ and
$T_n+2=B_n k_D^2s^2>6400$. In particular
$1/R_n>.999$. At $m=1$ the earlier maximum
now gives $x<.501$, also valid at $m=2,3$.
Thus the third length is at most thirteen
and $w>.125$, so $a\le40$. With $x$ lowered by
using $k=1000$ and $1/R_n$ replaced by $.999$,
the possibilities are
\[
 \begin{array}{c|l}
 (f_1,f_2,f_3)&(m,a)\\\hline
 (4,6,6)&(1,4),(1,6),(2,18),(2,24),(3,14)\\
 (4,6,j),\quad 7\le j\le12 &(1,4)\\
 (4,7,j),\quad 7\le j\le9 &(1,4)\\
 (4,8,8),\ (6,6,6)&(1,4).
 \end{array}
\]
All sixes are rational by the antisymmetric
determinant. A six cannot pair with $k$ at
two since its indicator shift has absolute value
at least $1/6$ and $\sqrt{8/k}+1/k<1/10$.
When $(m,a)=(1,4)$ neither moving pair can be
its partner, since both have valuation at
least $5/2$. This excludes three sixes and
the single six except beside a ten.

For $(4,6,6)$ use the two separate partners at
three. A moving partner must have even index
by the translated vacuum, valuation one and mass
congruent to $1/3$ modulo $\Z_3$. Neither
$H$ at $m=2$ works, since $w=2/9$ or $1/6$.
Hence $n$ is even and $k\equiv3\bmod9$.
But $k$ is a square or six times a square by
the determinant, a contradiction.

\paragraph{Five fixed rows.}
There remain the five prefixes in the first
column below. For each take the three fixed
static rows, allowing the field of discriminant
$-7$ for two sevens and $\pm8$ for two eights
by the determinant on the antisymmetric space.
Adjoin a row $r+\sqrt3\,b$ for $H=12+4\sqrt3$
and its conjugate. Here $b,r-b$ are orthogonal
integral rows of squared lengths two and four,
with initial entries zero and one respectively.
As in Section~\ref{sec:pumidsymbol} each nonunit
coordinate must be nonzero on the space of
differences orthogonal to the fixed rows.
The second column counts choices up to signed
permutation in the nonunit columns, keeping
equal lengths ordered. All surviving static
characters are rational.
\[
\begin{array}{c|rr}
 \text{prefix}&\text{rows}&\text{after signs}\\\hline
 (4,6,10)&0&0\\
 (4,7,7)&0&0\\
 (4,7,8)&8&0\\
 (4,7,9)&0&0\\
 (4,8,8)&20&24
\end{array}
\]
For the last column take all second indicator
signs with initial sign one, allowing the same
sign changes as on columns. Write $a_i$ for
their three static evaluations, $0$ or $2$
at four and one at odd lengths, and $i+j\sqrt3$
for their evaluation at $H$. Put
\[
 t=(i-j)/4,\quad z=(i-3j)/12,\quad
 s_0=s+1/k,\qquad q=1-t-\sum a_i/f_i ,
\]
so $Q_H=t$, $\epsilon_H=\sqrt3 z$. Use
\[
\begin{aligned}
 12\big(3(1/6\pm z)^2+
             \max(0,|2s_0\pm q|-.12)^2\big)&\le4,\\
  2\sum (a_i/f_i)^2+\max(0,|q|-.1)^2+t^2&\le1 .
\end{aligned}
\]
These are the difference and sum projections.
Indeed $s>.15$, $1/D\le2/(k^2s)$ and
$2/k+4/D+\sqrt{8/k}+2\sqrt{8/D}<.12$.

Finally group the three static rows and the
$H$-pair by residue modulo the dyadic prime.
Sum their shifts $(a_i-1)/f_i$ and $t-1/4$ in
each group. In every record two sums have
absolute value greater than $1/10$. Only the
Perron pair can correct such a sum, and the two
Perron rows have the same residue. This proves
$k<1000$.

\subsection{An effective bound on the supplementary pair}

We may assume $x\ge7/24$. The only shorter
lists are $(4,6,6,6)$ and $(4,6,6,7)$.
Three rational sixes cannot have separate partners
at three, and seven is inert and would have no
partner. The determinant test again requires
$\Delta_0\prod f_i$ to have square class one or
six. At a triple allow the quadratic pairs of
Section~\ref{sec:puhigh} and square discriminant
for a possible cubic, since it is cyclic. Omit
this test altogether at four equal lengths.

Suppose $D\ge H\ge N=25\cdot10^6$. With $b_i$
the mean evaluations, $z_i=b_i/f_i$, $q=1-\sum z_i$,
use the sum and difference tests of
Section~\ref{sec:pumidmove} in the form
\begin{gather*}
 q^2/2+2\sum z_i^2\le1,\qquad q^2/x+\sum f_i z_i^2\le8,\\
 x\le.408249,\qquad 2x+|q|\le.81810 .
\end{gather*}
The last two right hand sides are upper bounds
for $1/\sqrt6+4/N$ and $2/\sqrt6+8/N+8/\sqrt N$.
Apart from four sixes, excluded in
Section~\ref{sec:twelvebound}, this gives
\[
\begin{array}{c|l}
 \text{first lengths}&\text{last length}\\\hline
 4,6,6&9,16,24,36,54,64,96,100\\
 4,6,7&7,28\\
 4,6,8&8,12,18\\
 4,6,9&9\\
 4,6,10&10\\
 4,7,7&7,9\\
 4,8,8&8\\
 6,6,7&7
\end{array}
\]
We detail the use of Section~\ref{sec:twelvebound}
so as to distinguish exact tests from limiting
ones. The determinant and the obstruction at
seven apply unchanged, including a possible
imaginary pair of sevens and a cubic at three
sevens. Whenever two sixes in the first line
must pair with separate moving factors at three,
there can be no further multiple of three. Both
indices are even, so the sixes pair at two.
At mean one on them the calculation leaves $16,64$
since at $100$ the required mean is absent.
When $b_4=0$ the only entry is $16$ with
$b_{16}=10$ and the projection fails on separate
evaluations as before. Thus $b_4=2$. For a
single six the static tests there still apply.
In particular at $(4,6,8,18)$ both $b_6,b_{18}$
are zero, at $(4,6,8,12)$ every record with
$b_4=0$ has $b_8=4$, and at $(4,6,8,8)$ the
five triples of evaluations are unchanged.
The calculation with three eights still gives
sum $8-2b_4$ on the eights.

For the estimates used with these data we have
\[
 s,w<.289,\quad s^2+w^2\le1/12+4/N,\qquad
 |2s\pm Q_D|,\ |2w\pm Q_H|<.579 .
\]
Indeed the coordinate error in the last bound
is at most $4/N+2\sqrt{8/N}$. In the case of
three eights, a shift at most $-1/2$ on the
moving pair in the other block gives
$2\delta-\epsilon\ge3/8-.289+1/2-4/N-2\sqrt{8/N}>.579$.
The extra opposite signs in \eqref{eq:12sat}
are still impossible. For $16,64$ in the
first line they give $s^2+w^2>.087$, and
for $4,6,8,12$ or $4,8,8,8$ they give
$s\ge1/3$. The exclusions on the remaining
four-columns by Lemma~\ref{lem:twelvecost}
use $2s+Q_D<1$, $s<3/8$ and
\[
         s^2+w^2+(1/2-s)^2/3
            \ge 11/126>1/12+4/N\qquad(x\ge1/3).
\]
This verifies all the required inequalities
at finite $N$ and proves $H<N$.

\subsection{The remaining spectra}

Use the scale and unit tests of
Section~\ref{sec:pumidmove} with the new $N$.
In taking $a$, impose also
\[
      a\le\max\left\{\frac{194+C_m}x,\
                       \frac{C_m}{x-\sqrt{R_8/12}}\right\}.
\]
Indeed at $n\le8$ we have $C_n\le194$ and
$a\mid k_D$. Otherwise use $s\le\sqrt{R_8/12}$.
As before round upper bounds on square roots
up to steps of $10^{-9}$. At the spectrum stage
use the determinant with the specified parity
of $m+n$. Starting with $1056$ length lists
we obtain $115977$ scales and $108$ spectra.
At $(4,7,7,16)$ both sevens are rational by
the determinant and have no partners at seven.
For the rest apply Lemma~\ref{lem:puplane}
as in Section~\ref{sec:pumidmove}.
\[
\begin{array}{c|rrr|r}
 \text{lengths}&m&a&n&\#\text{ dimension lists}\\\hline
 4,6,6,9&8&1056&12&120\\
 4,6,8,8&5&46&6&107\\
 4,8,9,12&1&4&6&12\\
 4,9,9,9&2&18&4&16\\
 4,12,12,12&1&4&3&2\\
 6,6,6,6&1&10&4&9\\
 6,6,6,6&5&46&6&14\\
 6,6,8,8&2&18&4&16\\
 6,6,12,12&1&4&3&2
\end{array}
\]
Four sixes are impossible as before. At
$(4,6,6,9)$ the nine has no partner after
partnering the sixes. At $(4,8,9,12)$ the
twelve has no partner at three, since the
moving valuations are $1/2,2$. At $(6,6,8,8)$
the determinant requires rational rows and the
moving valuations at three are both two. At
$(4,6,8,8)$ both eights are rational and there
are no four perpendicular integral rows of
the given lengths orthogonal to both dimension
rows.

\paragraph{Three nines.}
We have $s=7/36$, $w=2/9$, $D=72u^2$ and
$H=18u$. The pair $H,H'$ is isolated at two
by the different, so $Q_H=w$. All three nines
have evaluation one. If $b_4=0$, then
$Q_D=s+1/4$ and
\[
         2\delta_D+\epsilon_D
            \ge3s+1/4-4/D-2\sqrt{8/D}>2/\sqrt{12}.
\]
Thus $b_4=2$ and $Y|_{\mathcal I}=p$.
As $v_2(D)=3$ and $2s+Q_D<1$,
Lemma~\ref{lem:twelvecost} through
\eqref{eq:twolifts} applies. The two signed
vacuum entries sum to $1/2-s>1/4$, impossible
for two rational entries of absolute value at
most $1/8$. In the irrational case
\[
       s^2/R_4+w^2/R_2+(1/2-s)^2/3>1/12 ,
\]
again impossible.

\paragraph{The two lists with twelves.}
Here $D=108+60\sqrt3$ and $H=12+4\sqrt3$.
Consider the coefficient of the unit in $X^3-X$
for a basis element $X$. At each static length $f$
the set of characters is Galois stable. Hence
\[
 \sum_{f_\chi=f}\big(\chi(X)^3-\chi(X)\big)
 \equiv \left(\sum_{f_\chi=f}\chi(X)\right)^3
       -\sum_{f_\chi=f}\chi(X)\equiv0\pmod3,
\]
since the power sums are rational integers by
Galois stability. The first congruence holds in
the ring of algebraic integers and hence in $\Z$.
As $9\nmid f$, the contribution after division
by $f$ is integral at three.

Each moving codegree has multiplicity one, so
the corresponding character takes values in
$\Z[\sqrt3]$. For a value $u+v\sqrt3$ on the
larger row of a pair, the pair contributes
\[
 \Tr_{\Q(\sqrt3)/\Q}\frac{u+v\sqrt3}{H}
       =\frac{u-v}{4},\qquad
 \Tr_{\Q(\sqrt3)/\Q}\frac{u+v\sqrt3}{D}
       =\frac{3u-5v}{12}
\]
for the supplementary and Perron pairs respectively.
Only the latter can fail integrality at three.

Write $d_i=x_i+y_i\sqrt3$. Every nonunit
dimension is irrational by simplicity, since
the basis elements with rational dimension
form a fusion subring by the Perron bound on
the conjugate dimension. Comparing rational
parts in $\sum_i d_i^2=D$ gives
$3\sum_i y_i^2\le107$. Thus $3\nmid y_i$ for
some $i$. Take $X=X_i$. In $d_i^3-d_i$ the
coefficient of $\sqrt3$ is $-y_i$ modulo three.
The Perron contribution is therefore nonintegral
at three, a contradiction.
This proves Theorem~\ref{thm:pudozen}.
\hfill$\square$%

\section{Six rational codegrees at discriminant twelve}
\label{sec:pudozenstatic}

\begin{theorem}\label{thm:pudozenstatic}
No simple commutative rank-eight Grothendieck
ring of dimension field $\Q(\sqrt3)$ admits a
spherical realization.
\end{theorem}

By Theorems~\ref{thm:sphgold}, \ref{thm:pufinal}
and~\ref{thm:pudozen} we can work positively
with six rational codegrees. Recall that five
is absent by Theorem~\ref{thm:pufives} and
inertness. We give the modifications to
Sections~\ref{sec:pumidsymbol}--\ref{sec:pumidfinite},
using \rankfile{checks/pudozenstatic.py}{\nolinkurl{checks/pudozenstatic.py}}.

\subsection{The fifth length}

Write $l,k$ for the last two lengths in
increasing order. Assume $l\ge1000$. Use
the estimates with two unspecified lengths
at the start of Section~\ref{sec:pumidsymbol}.
The only prefixes are $(4,6,6,6)$ and $(4,6,6,7)$.
The sixes are unramified at two. Their partners
there can only lie among the sixes and the last
two rows, as $v_2(D)\ge2$. With three sixes
the absolute value of the combined shift is at
least $1/6$ by parity, too large for the last
rows since $\sqrt{16/1000}+.002<1/6$.

At $(4,6,6,7)$ the two sixes are rational by
the same determinant argument as for one
unbounded moving pair in Section~\ref{sec:twelvebound}.
Indeed two nonreal sixes need two partners with
nonrational dyadic residues. The determinant
places these in an imaginary quadratic field
of discriminant $-7$ or $-168$, neither inert
at two. The rational sixes must partner one
another by the same shift bound as above.
The calculation gives $b_4=2$, so
\[
  23/84-.002\le s<23/84,\qquad
          |Q_D-1/42|\le \sqrt{16/1000}.
\]
Any two further signs in $Y$ on induction
would have to use the four and the last two
rows as available positions. Their reciprocal
difference cannot equal $1/2-s$. Hence
$Y|_{\mathcal I}=p$.

If $v_2(D)>2$ use Lemma~\ref{lem:twelvecost}
through \eqref{eq:twolifts}, since $2s+Q_D<1$.
In the rational case the two signed vacuum
entries must sum to a number between $.226$
and $.229$ and are signed reciprocals of
multiples of eight. This is impossible.
In the irrational case
\[
                s^2-4/1000^2+(1/2-s)^2/3>1/12 .
\]
If $v_2(D)=2$ the entry $U_A$ at the four
must be one by parity and \eqref{eq:fourY}.
The two six-entries are even of sum zero and
hence both zero by the same bound. One of
the last two rows has entry one, the other
zero. As in Section~\ref{sec:threefixed}
the determinant of the last positive form
is bounded above by
\[
 1+s+Q_D-3(s^2+2/16+4/36+2/49)
   -\big(3/2-3(2s+1/2+.002)/4\big)^2<0 .
\]
This proves $l<1000$.

\subsection{The last length}

Suppose $k\ge10^6$. Use the five-row calculation
of Section~\ref{sec:pumidsymbol}, with $a$ the
prefix, $x=s+1/k$. We first treat exceptional
multiplicities after the coarse tests.

If there are at least three sevens, all their
local fields at seven are totally ramified,
including degree one. A fourth row besides three
sevens with length divisible by seven can only
have length $7,14,21,28$ in the calculation.
If $v_7(k)\le1$ then $v_7(D)=1$ by
\eqref{eq:pusepscale}. Seven is inert, so the
two dimension positions cannot have partners,
as in Section~\ref{sec:pumidsymbol}. Otherwise
all sevens and the possible extra multiple must
match among themselves by reciprocal integrality.
This requires three sevens and a fourteen.
But this prefix has only one position of
dyadic valuation one, with absolute shift at
least $1/14$, too large for the last row.

The remaining exceptional triples are
\[
       (4,6,9,9,9),\quad(4,7,9,9,9),\quad
                           (4,6,10,10,10).
\]
The first has a single six at two and the
second a single seven at seven. For the latter
use the same inertness argument. At three tens
use it at five, since their orbits are rational
or over $\Q(\sqrt5)$ by the different and the
row difference. If $v_5(k)>1$ their own
reciprocal sum would have to be integral at five.

This leaves multiplicities up to five at six,
four at eight, and two elsewhere. The quartic
at eight is impossible by the integral mean row
of Section~\ref{sec:pumidfinite}. As there,
use the field and odd prime tests, then
\eqref{eq:pumidshift} in its stated range,
then the indicator and block tests with the
five rows. The counts are
\[
\begin{array}{c|rr|r}
 \text{prefixes}&\text{before shift}&\text{after shift}&
                    \text{distinct frame records}\\\hline
 2747&464&151&122 .
\end{array}
\]
Each has a four. The prefixes with $b_4=2$
all begin with $4,6,6$, followed by
\[
\begin{array}{c|l}
7&49,196,784,826\\
8&12,32,48,92,128,188,192\\
13&13
\end{array}
\]
where the second column lists alternatives.
Repeat the argument with the two exterior
entries in Section~\ref{sec:pumidsymbol}.
Here $t_0=1/2-x>1/5$, $\operatorname{lcm}(a)\le5000$
and the denominator of $t_0$ is at most $2352$.
The first two bounds rule out additional signs
in the second rotation on induction. The third
gives the denominator bound $k/2352$ for
$t_0+1/k$. Thus in the irrational case
\[
  1/12\ge s^2-4/k^2+(1/2-s)^2-16\cdot2352/k
             \ge1/8-4/k^2-16\cdot2352/k>1/12.
\]
In the rational case the same calculation of
the closest signed reciprocal gives $k\le409932$.

\paragraph{Evaluation zero.}
After dropping the evaluations, three rational
frames remain, with
\[
    (a,C)=((4,6,6,8,12),2),\quad
          ((4,6,6,8,32),3),\qquad k=Ct^2.
\]
Use Section~\ref{sec:pumidproduct}, where now
$n$ is even since $4\mid T_n-2$ and
$R^2=(k_D/k)^2$. For $R^2<4$ the divisibility
$k\mid b^2(R^2-4)$ is impossible with
$b$ the denominator of $x$. For $R^2=4$
on the first list $x=5/24$ and the square
class test there fails at five. On the second
list $x=25/96$ and
\[
           T_{n/2}+2=C_n+2=2xk=25t^2/16 ,
\]
impossible since $T_j$ only takes the values
$2,4$ modulo five.

With $R^2>4$ all the estimates of the product
inequality apply, including the bounds on
$H_i,B_i$ checked on the frames. They give
$k<25\cdot10^7$ and $T_n<10^{21}$. Take these
bounds in the same divisor test with $t\mid J_n$.
None of $405$ trials gives $xk-1$ dividing
$C_n$. We conclude $k<10^6$.

\subsection{Completing the calculation}

Use Section~\ref{sec:pumidfinite} at $c=12$ up
to the systems of trace rows. Of $695$ spectra,
$37$ allow both signs after the preliminary tests.
There are $156$ dimension lists counted with the
spectra, and $1232$ systems of trace rows on just
seven distinct lists of dimensions.

Write $X_0=1$ and $d_i=a_i+b_i\sqrt3$. Choose
the first nonunit $X$ minimizing $(a_i,b_i)$
lexicographically. By commutativity the nonnegative
integral matrix $M_{ij}=[X_i X_j:X]$ is symmetric.
It satisfies
\[
      M_{0j}=[X_j=X],\qquad Md=d_Xd
\]
since $M_{ij}=[X_i^*X:X_j]$ by reciprocity.
List the upper triangle one row at a time,
equating coefficients of $1,\sqrt3$. Both
$a_i,b_i$ are positive for $i>0$.
Only $97$ systems allow
a matrix, giving $1746$ choices in all.

For each static length $f$ write $R_f$ for the
sum of all character rows of that length. Viewed
as a class, $R_f/f$ is the sum of the corresponding
primitive idempotents, since conjugation preserves
the set of rows. Taking the coefficient of $X$
in $R_f^2=fR_f$ therefore gives
\[
                    R_f^t M R_f=fR_f(X).
\]
None of the choices satisfies these identities.
This proves Theorem~\ref{thm:pudozenstatic}.
\hfill$\square$%

\section{Six rational codegrees at discriminant eight}
\label{sec:pusilverstatic}

\begin{theorem}\label{thm:pusilverstatic}
If a simple commutative rank-eight Grothendieck
ring with six rational formal codegrees and
quadratic dimension field admits a spherical
realization, then the field has discriminant
five or thirteen. At thirteen the rings are
Nos.~124 and~128.
\end{theorem}

We need only treat $c=8$ in a positive realization.
Here $u=3+2\sqrt2$. We use
\rankfile{checks/pusilverstatic.py}{\nolinkurl{checks/pusilverstatic.py}} and the notation
of Section~\ref{sec:pudozenstatic}. In particular
the prime five is again inert.

\subsection{Two exterior labels}

We give a sharper estimate for the argument of
Section~\ref{sec:pumidsymbol}. Suppose there is
a four $A$ with evaluation $b_A=2$. Write
$Y=2Ve_A$ and $p=e_P+e_{P'}$ as before.
Assume $Y|_{\mathcal I}=p$ and $2s+Q_D<1$.
Then $v_2(D)>2$ as in Section~\ref{sec:silverstatic}.
Indeed the four belongs to the Perron block,
and at valuation two the squared norm of the
rational part of the Perron row is two modulo
four, whereas that row would reduce to the
four-row. Thus \eqref{eq:twolifts} holds.
The two signed vacuum entries $z_1,z_2$ there
have integral inverses of valuation greater
than two, and
\[
             z_1+z_2=1/2-s.
\]
If they are rational and the sum is greater than
$.145$, the larger is $1/8$ and the other is
$1/(8j)$ with $1\le j\le7$.

If they are irrational, let $b$ be the
denominator of $1/2-s$ in lowest terms.
We claim
\begin{equation}\label{eq:silverden}
           s^2+(1/2-s)^2\le1/8+4/N(D)+4/b^2 .
\end{equation}
Indeed the difference projection gives
$\delta_D^2+(z_1-z_2)^2\le1/8$. This suffices
if $z_1z_2<0$. Otherwise the entries are positive
and conjugate with unit ratio by the central
character argument of Lemma~\ref{lem:twelvecost}.
Up to order their reciprocals are $rP_j,rP_j'$
for a positive integer $r$, so $1/2-s=C_j/r$.
Consequently $z_1z_2=1/(B_j r^2)\le1/b^2$,
proving the claim. In particular we can use
a squared denominator throughout.

\subsection{The fifth length}

Suppose $k\ge l\ge1000$. Use the same coarse
tests with two unspecified lengths as in
Section~\ref{sec:pudozenstatic}. They give
\[
\begin{array}{c|l}
 (f_1,f_2,f_3)& f_4\\\hline
 4,6,6&6\ \text{through }16\\
 4,6,7&7\ \text{through }11\\
 4,6,8&8,9\\
 4,7,7&7,8,9\\
 6,6,6&6
\end{array}
\]
We use the partner argument of
Section~\ref{sec:silverstatic}. The sixes are
rational. A conjugate pair at six would have
distinct nonrational dyadic residues needing
the two large rows. Its common even indicator
evaluation gives absolute combined shift at
least $1/3$, while the large rows together
can give at most $\sqrt{16/1000}+.002$.
The case of two such pairs was already excluded
there. Nor can a rational six have only large
positions as partners.

At a single six with an eight the valuation
of $D$ is at least three, precluding a moving
partner at two. A pair of eights cannot partner
the six either by the conductor. With only
odd lengths besides the four, six and the
large positions, the four must meet the Perron
pair since its shift has absolute value $1/4$.
The same holds with a ten by distinct residues.
A six and a ten together would require
$5b_6+3b_{10}=8$, absent in the calculation.

At two or more sixes use three, inert in
the dimension field. Each six needs its own
partner and the Perron pair also needs at
least one more position by
\eqref{eq:pusepscale}. Thus there are two
sixes and the fourth length is a multiple
of three. The possibilities are $9,12,15$.
At fifteen the weight at three is the same
as that at six and there are not enough
partners. At nine the determinant fails
locally at three as in Section~\ref{sec:silverstatic}.
At twelve both large rows are rational and
the sixes pair at two, again as there.

At mean one on the sixes, the possible
$(b_A,b_{12})$ are
\[
               (0,6),(0,8),(2,0),(2,2),(2,4).
\]
The second fails the sum projection since the
sixes are individually even. In the first,
third and fifth the absolute value of the
indicator sum remaining after the four fixed
positions is $1/6$. Put $s_*=1/3-.002$.
The four fixed characters use at least $5/3$
in Parseval. As $1/D\le2/(10^6s_*)$, Cauchy
on the two large rows and the large member
of the Perron pair gives
\[
 2\delta_D+|\epsilon_D|\ge
 2s_*-\frac8{10^6s_*}+\frac16-
       \sqrt{(8-5/3)\big(.002+8/(10^6s_*)\big)}
                 >1/\sqrt2 .
\]
This leaves $(2,2)$.

\paragraph{The last four prefixes.}
Thus the only cases are $(4,6,6,12)$ and
$(4,7,7,j)$ for $j=7,8,9$. Each has $b_A=2$
and $.319<s<.354$. We have $2s+Q_D<1$
by the difference bound, with error at most
$4/D+2\sqrt{8/D}$. The only possible extra
entries in $Y$ on induction would be opposite
signs, with reciprocal difference $1/2-s$.
At $4,6,6,12$ the difference $1/6$ is strictly
too small. At $4,7,7,j$ only $4,8$ among the
fixed lengths can be used, again impossible.
This verifies the hypotheses for the two
exterior labels above.

For clarity the four intervals for $1/2-s$
are $(t,t+.002]$ with
\[
                   t=1/6,\ 5/28,\ 9/56,\ 37/252
\]
respectively. None contains $1/8+1/(8j)$
with $1\le j\le7$. For irrational entries they
must have the same sign and their ratio must
be $u$ up to order. Otherwise
\[
 s^2-4/10^6+\tfrac89(1/2-s)^2>1/8
\]
since $R_2=9/8$. For ratio $u$ we have
$1/2-s=C_1/r=2/r$, but none of the four
intervals contains such a number.
This proves $l<1000$.

\subsection{One long row}

Let $k\ge K_0=10^6$, and put
$a=(f_1,\ldots,f_5)$, $x=s+1/k$.
Apply the tests with one unspecified length
of Section~\ref{sec:pumidsymbol}. For ordinary
multiplicities we may apply the field and odd
prime tests before the indicator bounds.

\paragraph{Evaluation two.}
At a four of evaluation two put $t_0=1/2-x$.
In the calculation $t_0>.145$ and
$\operatorname{lcm}(a)<K_0/2$. As before,
the possible two additional signs in $Y$
on induction would require a difference of
reciprocals equal to $t_0+1/k$, impossible
by clearing denominators. The difference bound
also gives $2s+Q_D<1$ since $s>.08$ and
$1/D\le2/(K_0^2s)$. Apply the two exterior
label argument. No interval $(t_0,t_0+1/K_0]$
contains $1/8+1/(8j)$ with $1\le j\le7$.
Writing $b_0$ for the denominator of $t_0$,
\eqref{eq:silverden} gives
\[
           2\max\{K_0|x-1/4|-1,0\}^2\le4(1+b_0^2)
\]
since $b\ge k/b_0$ and $N(D)\ge k^2$.
Use this inequality before the shift and
frame calculation.

\paragraph{Exceptional multiplicities.}
These are multiplicities at least three away
from six and eight. If a ten occurs in such a
prefix, there are at most four tens and no
other multiple of five. At five all fields
of these tens have residue degree one. Indeed
they ramify only at two and five. Their characters
at two have conductor dividing four by the
different bound at two, and five splits in
$\Q(i)$. To see the conductor bound directly,
an inertia group with a character of conductor
at least eight has different valuation greater
than one by conductor--discriminant. Thus if
$v_5(k)\le1$ the inert dimension pair has no
possible partner, and otherwise the mass on
the tens is not integral at five. The same
argument excludes a sole length of valuation
one at five among the five rows.

At $(4,7,7,7,j)$ with $j>7$, the preliminary
calculation with $b_4=2$ leaves only $j=14$,
where the fourteen has no partner at two.
With $b_4=0$ the calculation leaves only even
$j$, with $|(b_j-1)/j|>.003$. The shifts of the
four and of $j$ are both too large for the
last row. Since the two Perron positions have
the same residue, the two fixed even positions
share a block, so $4\mid j$ and
$j+4\equiv2b_j\bmod8$ by \eqref{eq:fourhalf}.
The congruence is valid in the presence of
a dual pair as in Section~\ref{sec:twelvebound}.
The calculation leaves just $j=16$.

Before extending the ordinary field test the
exceptional prefixes left are
\[
\begin{gathered}
 (4,6,j,j,j)\quad (j=7,9,11,12),\qquad
 (4,7,7,7,16),\quad (4,9,9,9,12),\\
 (6,6,j,j,j)\quad (j=7,9),\qquad
 (6,7,7,7,j)\quad (j=7,8,14,16),\qquad
                         (7,7,7,7,8).
\end{gathered}
\]
At seven every orbit is totally ramified and
has degree dividing six. Consider the possible
cubic. In the displayed prefixes with a six
and three or more sevens, the sixes cannot
have partners at three. Indeed with a cubic
the sixes are rational by the antisymmetric
test. At most one could have the last row
as partner, and then the inert dimension pair
would be left without partners. At
$(7,7,7,7,8)$ the cubic and a rational seven
have different weights at seven. If $v_7(k)=0$
they cannot match the two equal weights of the
dimension pair. If $v_7(k)=1$ the number of
local axes to pair is odd, counting the cubic
as one. If $v_7(k)>1$ the sevens would have
to pair together, also impossible.
At $(4,7,7,7,16)$ a cubic similarly requires
$v_7(k)=1$, and $(k/7)^{-1}\equiv3\bmod7$
to match the two dimension weights. But the
determinant puts $k/7$ in square class one
or two, impossible modulo seven.

At nine we can use three integral rows even
in testing a possible cubic. Indeed the
vectors $x_0,y,z$ for a cubic row
$x_0+r y+(r^2-2)z$ in
Section~\ref{sec:pumidfinite} give three
perpendicular integral rows
\[
       x_0+2y-z,\qquad x_0+2z-y,\qquad x_0-y-z .
\]
Each has squared length nine, entry one at the
unit and indicator evaluation one. This preserves
the span, the square class of the discriminant,
and all the tests in use, since the nines are odd
and have valuation above one at three.
At eleven and twelve no cubic is possible by
the different. Thus the field test can now
use just rational and quadratic characters
throughout.

\paragraph{The resulting planes.}
Apply \eqref{eq:pumidshift} where applicable
and then the frame and block calculations of
Section~\ref{sec:pumidsymbol}. Of $24936$ initial
prefixes the calculation gives $11421$ records
before the shift, $1030$ afterwards and $222$
distinct frames with their orbit data and square
class $C$ of $k$, dropping indicator evaluations.
No four has evaluation two there. The frames
give $31$ distinct triples $(a,C,B_n)$.
Apply Section~\ref{sec:pumidproduct}. The tests
there for $R^2\le4$ exclude every triple.
The real orthogonal projection off the five
rows is computed on an orthogonal rational basis
of their span, using real and imaginary parts
for a nonreal pair. The bounds here are
\[
  |I|\ge4,\quad x\ge3/14,\quad
          1/100<|H_i|<2,\qquad B_i\le9072 .
\]
They suffice for \eqref{eq:pumidlower}, since
$\sqrt{kJ_i}>10$ and
\[
  \frac{\sqrt k+2}{xk-1}+
         \frac{k}{(xk-1)\sqrt{u^n}}<.005.
\]
The two product bounds yield $k<2\cdot10^{17}$
and $T_n<10^{48}$. The same divisor test
gives $171067$ trials with no integral scale.
This proves $k<10^6$.

\subsection{The dyadic prime and the finite calculation}

\begin{lemma}\label{lem:silverisolated}
In a positive realization at discriminant eight
with six odd rational codegrees we have
$v_2(D)>3/2$.
\end{lemma}
\begin{proof}
Suppose $v_2(D)=3/2$, the smallest possible
value by the different. The local Weyl element
$S_2$ fixes the six other induction labels by
dyadic isolation, hence fixes $p$ by the
induction sum. Write $z=e_P-e_{P'}$ and put
\[
       v=\sqrt2 S_2 z=2\sqrt2 S_2e_P-\sqrt2 p .
\]
By Lemma~\ref{lem:localcolumns} this vector
is integral everywhere. It is rational by
the Galois formula there, since $z$ has local
diagonal character of conductor eight, the
character of $\sqrt2$. Let $\pi_2$ be the
projection onto positions with trivial dyadic
twist. Then Lemma~\ref{li:projection} gives
\[
               \|\pi_2 v\|^2\le 2\|z\|^2/8=1/2 .
\]
Thus $\pi_2 S_2z=0$. The odd local factors
preserve this projection, whereas
$(z,Sz)=2(1/D-1/D')\ne0$, a contradiction.
\end{proof}

The calculation of Section~\ref{sec:pumidfinite}
gives successively $1267$ spectra, $67$ with
both signs after the preliminary tests, $1820$
dimension lists, $193$ systems of trace rows
and $504$ assignments of indicators.
The lengths of multiplicity at least three
are among $6,7,8,10,12,14,16,48$,
with multiplicity at least four only at
seven and twelve. Away from multiples of
seven there is no cubic by the different.
Four twelves occur only with a four and
a sixteen at $n=4$. The determinant requires
a quartic discriminant of square class two.
A cyclic quartic with this quadratic subfield
would require conductor divisible by sixteen
and different valuation at least $11/4$ at two,
impossible.

\paragraph{Higher orbits at seven.}
The following are all lists with at least
three sevens or three fourteens. In each
$n=3$ and $D=k_D(10+7\sqrt2)$.
\[
\begin{array}{c|r}
 \text{lengths}&k_D\\\hline
 4,7,14,14,14,28&28\\
 7,7,7,14,14,14&28\\
 7,7,7,7,28,28&28\\
 7,7,7,7,7,7&70
\end{array}
\]
The last line is excluded by
Lemma~\ref{lem:silverisolated}. The other three
have $D/7\equiv5\bmod7$ on both split axes.
Each requires a separate local partner with
weight four, where an axis of degree $j$ at
length $f$ has weight $7j/f$ modulo seven.
No orbit on the sevens can give this weight.
On a fourteen one needs degree one, on a
twenty-eight degree two. Thus on the third
line there are not enough partners. On the
first and second lines a cubic orbit on the
fourteens has weight five, so even with a
twenty-eight at most one dimension position
could be served. In the
second line with a cubic on the sevens, both
partners must be single axes at fourteen,
hence all three fourteens are rational since
the only possible quadratic pair there has
discriminant $-7$. They must pair at two
among themselves since $v_2(D)=5/2$, again
impossible.

For rational and quadratic characters the
trace splitting calculation of
Section~\ref{sec:pumidfinite} gives $127$ choices
of fields and no completed frame. This proves
Theorem~\ref{thm:pusilverstatic}.
\hfill$\square$%

\section{A bound on the fourth rational codegree at discriminant eight}
\label{sec:pusilverlong}

\begin{theorem}\label{thm:pusilverlong}
Suppose a simple commutative rank-eight
Grothendieck ring of dimension field
$\Q(\sqrt2)$ admits a spherical realization
and has four rational formal codegrees.
None is five and all are less than $21000$.
\end{theorem}

We use a positive conjugate and the notation
of Section~\ref{sec:pudozen}. In particular
$s=C_n/k_D$, $w=C_m/a$, $n>m$, $a\mid k_D$
and $s+w=x$. Here
\[
 R_1=2,\quad R_2=9/8,\quad R_3=50/49,
 \qquad 2\Vert C_i,\quad B_i=1+[i\text{ odd}].
\]
The last two identities follow by the recurrence
with $u=3+2\sqrt2$. For $F=D,H$ put
$y_F=\chi_F(\nu)/F$, $Q_F=y_F+y_{F'}$.
We recall the difference bounds
\begin{equation}\label{eq:silverlongdiff}
  \sum_F\delta_F^2\le1/8,\qquad
  \sum_F(2\delta_F\pm\epsilon_F)^2\le1/2,
  \quad
  \delta_F=1/F'-1/F,\quad \epsilon_F=Q_F-2y_F .
\end{equation}
Thus $\delta_D^2=s^2-4/N(D)=s^2/R_n$,
and similarly for $H$.
All finite calculations in this section are in
\rankfile{checks/pusilverlong.py}{\nolinkurl{checks/pusilverlong.py}}.

\subsection{The inert prime five}

In the presence of a five the last line of
Theorem~\ref{thm:pufives} applies.
The other three static lengths are $b\le g$
on the zeros and $l\equiv20\bmod25$ at the
positive partner. The latter is rational and
\[
          w=(4/5-1/b-1/g)/2,\qquad s=w-1/l.
\]
Neither $b$ nor $g$ is divisible by five by the
principal congruence at valuation one. By the
same congruence $D/5\equiv4$, $H/5\equiv1$
modulo five. Thus $u^m,u^n$ reduce to one.
The order of $u$ is six. In particular $m,n$
are even, $v_2(w)\le-1$ by the different,
and $H>39200$ by $T_6=39202$.
Using \eqref{eq:silverlongdiff} we have
\[
 s^2+w^2\le R_6/8<.12503,\qquad
 x<.5001,\qquad 2x+|Q_D+Q_H|<1.041 .
\]
For the last estimate the error is at most
$8/H+8/\sqrt H$ by Parseval.

Consequently $b\le8$, $g<430$ by substitution
of $l=20$ in the first estimate. Allow the
possible quadratic fields at $b=g$, with
discriminant $\Delta$ as in
Section~\ref{sec:highpu}, taking $\Delta=1$
otherwise. Put $C=\operatorname{sf}(bg|\Delta|)$.
The determinant gives $l=5Ct^2$, so use the
least such $l$ congruent to $20$ modulo $25$.
Every odd prime dividing the numerator of $w$
divides $C_m$. Hence the first positive power
of $u$ which is scalar modulo that prime has
even exponent and is $-1$. These tests give
\[
\begin{array}{c|rrrrrr}
 b&4&4&4&4&4&4\\
 g&14&21&64&196&256&324\\
 \min l&70&420&20&20&20&20\\
 w&67/280&211/840&171/640&267/980&699/2560&443/1620
\end{array}
\]
In every column $s<1/4$, using $s=x-w$
when $w>1/4$. Also $x\ge13/28$.

If $b_4=0$, the last five columns give
\[
 2x+Q_D+Q_H\ \ge\
 2(31/64)+4/5-\sqrt{(8-1/5)(1/64+1/20)}
 >1.041
\]
by Parseval. In the first column the fourteen
has a single partner at two, necessarily $l$
since $v_2(D)\ge v_2(H)=4$. The block identity
gives $Q_D+Q_H=4/5-1/14-1/l$, again impossible.

If $b_4=2$, there is no pair of opposite entries
as in \eqref{eq:12sat} because $s<1/4$. We have
$2s+Q_D<1$ by \eqref{eq:silverlongdiff}, so use
Section~\ref{sec:pusilverstatic}. The two exterior
entries cannot be rational since their sum exceeds
$1/4$. If irrational, the square of their
difference is at least $(1/2-s)^2/2$ by $R_1=2$.
This would give
\[
 s^2+w^2+(1/2-s)^2/2\le1/8+8/H ,
\]
impossible by minimizing at fixed $x\ge13/28$.
This excludes five.

\subsection{A long fourth row}

Assume the last length is $k\ge K=21000$.
Denote the others by $f=(f_1,f_2,f_3)$
in increasing order. We first establish
\[
 X=1-\sum_{i=1}^3 1/f_i=x+1/k,\qquad
 37/84\le X\le.598,\qquad f_3<500 .
\]
The only prefix below the proposed lower bound is
$(4,6,6)$. Here the sixes are rational, since a sole
imaginary six-pair fails the antisymmetric square
condition. Each needs a separate static partner
at three, which is inert. Only $k$ is available.
Thus $X\ge37/84$, with equality at $(4,6,7)$.

As $k\mid k_D$, we have
$s^2+w^2/R_m\le1/8+4/K^2$. For $m=1$,
$w=2/a\le1/3$ since $a$ is even and equality
$w=1/2$ exhausts the projection. For $m=2$,
$w=6/a<3/8$, $4\mid a$, so $w\le3/10$.
For $m\ge3$ use $w<5/14$. Thus
\[
 s>.08,\quad s<.353555,\quad w>.086 .
\]
For $m=1$ maximize $s+w$ up to $w=1/3$ in
the first estimate. For $m\ge2$ use
$x^2\le(1+R_2)(1/8+4/K^2)$. These give
$X<.598$ and $X<.516$ respectively.
In particular, if there are at least two sixes,
the remaining positions cannot both have length $k$.
All sixes are rational by the same antisymmetric
condition, since a cubic is impossible by the conductor.
Each needs a distinct static partner of length at least twelve. Hence the
only prefix with two sixes is $6,6,12$ by
the partner congruence at three. Also $f_2\le14$.

If $f_3\ge500$ then $f_1,f_2=4,6$ and $X>.581$,
requiring $m=1,a=6$. But the pair $H,H'$
is isolated at two since $v_2(N(H))=3$.
The four and six are in separate blocks,
with shifts of absolute value at least $1/6$.
The two long rows together can supply at most
$\sqrt{8(1/500+1/K)}+1/500+1/K<1/6$.
Only one block can use $D,D'$. This proves
the claimed bounds.

\subsection{When both moving pairs are large}

Suppose $H\ge10^6$. Write $b_i$ for the
indicator evaluations, averaged at equal lengths,
$z_i=b_i/f_i$ and $q=1-\sum z_i$ for the prefix.
By \eqref{eq:silverlongdiff} and Parseval
\[
        2X+|q|\le1+2/K+8/H+\sqrt{8(1/K+8/H)}<1.029 .
\]
Use $2\sum z_i^2\le1$, $\sum f_i z_i^2\le8$
and the parity and odd evaluations as in
Section~\ref{sec:threefixed}. The possibilities are
\[
\begin{array}{c|c}
 f& (b_i)\\\hline
 4,6,h,\ h=7,8,9,10,12 & 2,2,1+[2\mid h]\\
 4,6,h,\ h=8,12 & 2,0,h/2\\
 4,8,8 & 0,4,4\quad\text{or}\quad 2,2,2 .
\end{array}
\]
At $0,4,4$ the vector $Vp$ is exactly the
sum of the two eight-labels by its squared norm.
Applying $S$ shows $8s,8w$ are algebraic integers
and thus integers, impossible at $x=1/2-1/k$.

Throughout the rest of the proof at $b_4=2$
we have $2s+Q_D<1$ by \eqref{eq:silverlongdiff}
and $1/D\le2/(K^2s)$. Any additional entries
on induction in \eqref{eq:12sat} need their
positive sign at four since $1/2-s>.145$.
If the negative position is $k$, then
\[
         s=1/4+1/k,\qquad Q_D=b_k/k-1/2
\]
by the two pairings with $Sp,Vp$.
This violates \eqref{eq:silverlongdiff} with
the minus sign since $|b_k/k|\le\sqrt{8/K}$.
A negative position at eight gives $s=3/8$,
at twelve $s=1/3$ and $x=1/2-1/k$,
both impossible by the difference bound.

Use the two exterior entries as before. The
irrational case gives
\[
 s^2+(x-s)^2+(1/2-s)^2/2\le1/8+4/H+4/K^2,
\]
impossible for $x\ge37/84-1/K$. In the rational
case $v_2(D)=3$, hence $n$ is even, $v_2(s)=-2$,
and $s=3/8-1/(8j)$, $1\le j\le7$.
Only $1/4,7/20$ have this valuation, the latter
excluded by $w>.086$. At $s=1/4$ the column
$U|_{\mathcal I}=p+2e_A$ precludes eight by
the principal parity.

For $4,6,h$ remaining, the six must partner
$H$ at two. Indeed its shift is too large
for $k$, and a ten has shift of the same sign.
The ten would itself need this same partner,
so is excluded. Thus $v_2(H)=2$, $m$ is even
and $k$ has square class $6h$. At $h=7,9$
we need $k\equiv3\bmod9$ to accompany the six
at three, contrary to this square class.
At $h=12$ the valuation of $k$ is odd, so
$w=1/4-1/k$ cannot have valuation $-1$.
This proves $H<10^6$.

\subsection{The five shortest fixed rows}

Use $T_m\le10^6+1$, $4\mid a$ for even $m$
and $2\mid a$ otherwise, $aT_m/C_m<H<10^6$,
$w\ge X-1/K-.353555$ and
\[
             (s_0-1/K)^2+w^2/R_m\le1/8+4/K^2,
             \qquad s_0=X-w .
\]
At $b_4=2$ put $t=1/2-s_0$. In the case of two
irrational exterior entries of sum $t+1/k$,
write $b$ for the denominator of $t$. The
denominator of their sum is at least $k/b$.
By \eqref{eq:silverden} with the second pair
included we must have
\[
 (s_0-1/K)^2+w^2/R_m\le 1/8+4/K^2
                  -\max\{t^2/2,t^2-4b^2/K^2\}.
\]
There is no such case. Test $(t,t+1/K]$ for
the differences $1/4-1/g$ at fixed lengths
$4\mid g$ and for the sums of rational exterior
entries. With a negative sign at $k$ we need
$s_0=1/4+2/k$. For rational
exterior entries we need $t+1/k=1/8+1/(8j)$.
The possibilities, including both tests at
$(4,7,9)$, are
\[
\begin{array}{c|rr|c|c|r}
 f&m&a&s_0&\text{type}&k\\\hline
 4,6,7&6&1040&2731/10920&\text{negative at }k&21840\\
 4,6,9&6&1240&436/1395&\text{exterior},\ j=2&22320\\
 4,7,9&7&1374&14429/57708&\text{exterior},\ j=1&28854\\
 4,7,9&7&1374&14429/57708&\text{negative at }k&57708
\end{array}
\]
The minus sign in \eqref{eq:silverlongdiff}
excludes both negative entries at $k$ as above.
For $j=2$ we get $s=5/16$ of incorrect valuation.
For $j=1$ we get $s=1/4$, but $28854$ does
not have the required square class fourteen.

\paragraph{The other evaluations.}
Put $S_0=8-\sum f_i z_i^2$ and $Y_0=aT_m/C_m$.
Before enumerating $\chi_H(\nu)$ one can use
\[
 2(X-1/K)+|q|\le 1+4/Y_0+.001+
                         \sqrt{S_0(1/K+4/Y_0)} .
\]
Indeed the omitted error from $D$ is bounded
by $(4+2\sqrt{8K})/D$ by rationalizing the
difference of the square roots, and $s>.08$.
Write $H=A+B\sqrt2$, $\chi_H(\nu)=i+j\sqrt2$,
$u_0=Q_H$, $c_0=\Tr(Hy_H^2)$.
Use \eqref{eq:sfourparity}, with $u_0=w$ at
$v_2(H)=3/2$. Completing the square gives
\[
 c_0=2i^2/A+4A(j-Bi/A)^2/N(H)\le S_0 .
\]
With
\[
 p_0=2/(K^2(s_0-1/K)),\quad
 e_0=2/K+4p_0+\sqrt{S_0(1/K+4p_0)},\quad
 d_0=\max(0,|q-u_0|-\sqrt{S_0/K})
\]
impose
\[
\begin{gathered}
 d_0^2/s_0+c_0\le S_0,\qquad
 d_0^2+u_0^2+2\sum z_i^2\le1,\\
 (2\delta_H\pm\epsilon_H)^2+
   \max\{0,|2s_0\pm(q-u_0)|-e_0\}^2\le1/2 .
\end{gathered}
\]
Here $1/D\le p_0$ and the errors on the
$k$-row and $D$ are estimated together by
Cauchy--Schwarz. There are $905$ records.

\paragraph{Blocks.}
Use the static fields of
Section~\ref{sec:silvercolumns}, separating the
evaluations at rational rows. No static multiplicity
exceeds two. Take the two possible parities of $n$.
The square class $C$ of $k$ is determined by
\[
           C=\operatorname{sf}\big(B_n B_m
                               |\Delta|\prod f_i\big).
\]
At three and five pair the valuation-one local
factors with rational residue as in
Section~\ref{sec:pusilverstatic}. The moving fields
are inert there. Allow $k$ to supply one more
factor when $p\mid C$, with $k/p$ in the class
of $C/p$ modulo $p$.

For the dyadic blocks impose isolation of odd
lengths, the single partner condition, the
half-difference congruence \eqref{eq:fourhalf}
between rational prefix rows and the block
determinant parity as in Section~\ref{sec:silvercolumns}.
The even quadratic pairs here do not split at two.
Off the block of $D$ require locally integral
mass and zero shift, allowing the position of $k$
a shift of absolute value at most $\sqrt{8/K}+1/K$.
To see explicitly the finite range, let
\[
 d=v_2(k),\quad t=\max(v_2(a),v_2(f_1),v_2(f_2),v_2(f_3)),
 \qquad j_0=v_2(\operatorname{den}(s_0)).
\]
Then $v_2(k_D)=1+\max(d,j_0)$ unless $d=j_0>0$,
when it belongs to $[1,d]$. This uses
$2\Vert C_n$ and $v_2(s)\le0$.
If $d>t$ the last row must occur with $D$,
$j_0\le t$, and the tests depend only on the
parity of $d$. Hence include $d$ up to $t+2$.
The $90$ resulting records all have $m=1$.

\paragraph{Orthogonal rows.}
At $H=a(2+\sqrt2)$ the character has the
form $h+b+b\sqrt2$, with $h,b$ orthogonal
integral vectors of squared norm $a/2$ and
initial entries one and zero. Adjoin these
to the three static rows as in the five-row
calculation of Section~\ref{sec:pudozen}.
Use the actual residues on these five positions,
and require one indicator vector realizing
the evaluations, using the mean at a quadratic
pair. There are $22$ distinct ordered frames
in the calculation up to the column choices
of Section~\ref{sec:pumidsymbol}.

\subsection{The last length and the trace}

Apply Section~\ref{sec:pumidproduct}, with its
$x$ now equal to $s_0$. In particular
$k=Ct^2$, $R^2=B_n h^2$ with $h=k_D/k$, and
$T_n+2=R^2(xk-1)^2$. The scalar integrality
used here is
\begin{equation}\label{eq:longtranslated}
         (x-1/k)(T_n-2)+8/a\in\Z,\qquad
         k\mid L(T_n-2),\qquad L=\operatorname{lcm}(a,\operatorname{den}(x)),
\end{equation}
by the translated vacuum as in \eqref{eq:planecong}.

For the $22$ frames, with $I,G,H_i,J_i,B_i$
as in Section~\ref{sec:pumidproduct}, we have
\[
 r=|I|\ge4,\quad x>1/5,\quad 1/44<|H_i|\le8/5,\quad
 B_i\le2100,\quad
 \sqrt{KG_{ii}/x}<.6|H_i|(xK-1).
\]
Thus $|z_i-H_i|/(xk-1)<.6|H_i|$ for the $k$-row
$z$, by projecting onto the plane. It follows
from the formula there that
\[
 |d_i'|>.34|H_i|,\qquad d_i>.46R\sqrt{kJ_i},\qquad
       |N(d_i)|>|H_i| R\sqrt{kJ_i}/7 .
\]
Indeed $k/((xk-1)\sqrt{u^n})<.0013$,
$\sqrt{kJ_i}\ge\sqrt{10}$, and the constant
term in $d_i$ is bounded by
$8/5+\sqrt{k}/(xk-1)<1.64$ in absolute value.
Column signs may be restored before this estimate.

Use the same integer $E$ clearing common factors
and the same $A_i,e_i$, with $m_0=\sum e_i$.
Thus with seven in place of three in the
definition of $Z$ there,
\[
 R^{r-2} k^{(r+m_0-4)/2}\le Z,\qquad
               T_n^{r-2}\le Z^2 k^{r-m_0}x^{2r-4}.
\]
For $a\ne8$ we have $r+m_0>4$, so use $R\ge1$.
For $a=8$ we have $x=23/84$, $C=42$, $B_n=1$.
The prefix is $4,7,12$. Thus $4\mid k$, since
at valuation one it would have no partner at two.
In particular $84\mid k$ and
\eqref{eq:longtranslated} gives $k/84\mid R^2-4$.
Equality $R^2=4$ would make $23k-168$ have
square class $2\cdot42\cdot23$, impossible
at $23$, by $T_n-2=4xk(xk-2)$ of class two.
We may therefore use $k\le84^2R^2$.
These two calculations give respectively
\[
\begin{array}{c|r|cc}
 &\text{frames}&k<&T_n<\\\hline
 a\ne8&18&10^{16}&10^{31}\\
 a=8&4&10^{18}&10^{49}
\end{array}
\]
Finally $t\mid LJ_n$ when $T_n-2=A_n J_n^2$
by \eqref{eq:longtranslated}. At $a=8$ one can
use $J_n=J_{n/2}C_{n/2}$ to take divisors.
For $k=Ct^2$ in the enlarged ranges
$t\le10^8,10^9$ respectively, require $k\ge K$,
the indicated $B_n$ and $k\mid L(T_n-2)$.
None of $47845$ trials gives an integer
$h=C_n/(xk-1)$ satisfying $a\mid hk$ and
\eqref{eq:longtranslated}.
This proves Theorem~\ref{thm:pusilverlong}.
\hfill$\square$%

\section{Two large irrational pairs at discriminant eight}
\label{sec:pusilverbound}

\begin{theorem}\label{thm:pusilverbound}
Under the hypotheses of Theorem~\ref{thm:pusilverlong}
the larger member $H$ of the supplementary pair
is less than $10^8$.
\end{theorem}

Suppose $D\ge H\ge N=10^8$. We make
Sections~\ref{sec:silvermoving}
and~\ref{sec:silvercolumns} effective. The issue
is that an exact equation determining $s$ can
no longer be discarded. We shall use the
discreteness of a local coefficient, including
at the endpoint $x=1/2$.

Write $f$ for the ordered four lengths,
$z_i=b_i/f_i$ for their mean indicator ratios,
$x=s+w=1-\sum 1/f_i$, $d=Q_D$, $e=Q_H$ and
$q=d+e=1-\sum z_i$. Set $\eta=.000801$.
By \eqref{eq:silverlongdiff},
\begin{equation}\label{eq:pusilverloss}
\begin{gathered}
 s^2+w^2\le1/8+8/N,\qquad
 (2s\pm d)^2+(2w\pm e)^2\le1/2+\eta,\\
 x<.500001,\qquad 2x+|q|\le1+\eta .
\end{gathered}
\end{equation}
Indeed the Euclidean error in replacing the
two differences in the second estimate is at
most $4\sqrt2/N+2\sqrt{8/N}$ by Parseval.
The error on their sum is at most
$8/N+8/\sqrt N$.

\paragraph{The length calculation.}
Use the bound $20999$ and exclude five.
As in Section~\ref{sec:silvermoving}, two
sixes would require $6,6,12,12$.
For rational sixes use inertness at three.
Two nonrational sixes need two further positions
with nonrational residues at two, and neither
eight nor ten works by the field and duality
arguments there. Four sixes are excluded by
the residue argument at the end of
Section~\ref{sec:highpu}, since the dimension
field is ramified at two. At a single six we
need a second multiple of three.

Use the static orbits of Section~\ref{sec:silvercolumns},
with absolute discriminant $\Delta$, requiring
$\Delta\prod f_i$ square or twice a square.
For this test a cyclic cubic orbit can be
counted as three singletons. The only possible
fourfold repetition left is eight, retained
in any event. At maximum multiplicity two
when all positions are rational, pair the
valuation-one rows at three and five. It
suffices here to check the existence of a
partner with opposite local weight.

With $q^2/2+2\sum z_i^2\le1$,
$q^2/x+\sum f_i z_i^2\le8$ and the last line
of \eqref{eq:pusilverloss}, the calculation
\rankfile{checks/pusilverbound.py\#L66}{\texttt{coarse}} in \rankfile{checks/pusilverbound.py}{\nolinkurl{checks/pusilverbound.py}}
gives $10984$ records of lengths and means.
All have $9/28\le x\le1/2$.

\subsection{A quantitative local obstruction}

We first exclude
\begin{equation}\label{eq:pusilversat}
  2x+q=1,\qquad
 (x,v_2(D))\in
 \{(7/16,5),(23/56,4),(3/8,4)\},
\end{equation}
and also $x=1/2$ at $v_2(D)\le4$ with no
condition on $q$.
Use the unit differences $z,z_H$ of
Theorem~\ref{thm:silverfinite} and put
$y=(z+z_H)/\sqrt2$. For the compression $C$
of $2S+V$ there, or of $2S$ alone at $x=1/2$,
we have $|(y,Cz)|\ge(1-\eta)/\sqrt2$.
Let $E$ be the projection onto the odd local
invariants. The norm bounds there, applied to
$C$ and its adjoint, give
\[
   \|(1-E)z\|^2,\ \|(1-E)y\|^2\le9\eta/4 .
\]
On the upper triangular type in question
the compression of $S_2-S$ vanishes on $E$,
and on the complement has norm at most
$4/(3\sqrt8)$. Indeed the compressed odd
factor of $S$ there has eigenvalues in
$[-1/3,1/3]$, and the dyadic bound is $1/\sqrt8$.
Consequently
\[
 \big|(z+z_H,S_2z)+x\big|\le 3\eta/2+4/N<.0013 .
\]
By Lemma~\ref{lem:localcolumns} the coefficient
belongs to $2^{-j}\sqrt2\,\Z$ where
$j=1+\lceil v_2(D)\rceil$. It is in $\sqrt2\,\Q$
by the local diagonal character, with the
two normalizations giving a factor $1/2$,
so its valuation is at least $-1-v_2(D)$. For
a nonzero coefficient $a\sqrt2$, $a\in\Q$, this gives
$v_2(a)\ge-3/2-v_2(D)$. Now $v_2(a)$ is an integer
and $2v_2(D)$ is an integer, giving the stated lattice.
For $x=7/16$ use $j=6$, and for the other
three values use the lattice with $j=5$.
The distance to $-x$ is always greater than
$.004$, a contradiction.

In fact $x=1/2$ forces $s=w=1/4$.
To see this, put $k_D=ra$. By
\eqref{eq:pusilverloss}, $|s-w|\le.0004$.
Thus $r\ge2$ since $C_{m+1}/C_m\ge3/2$.
The integer $h=a/2-2C_m$ satisfies
\[
 C_n=r(C_m+h),\qquad h^2\le8/B_m+8/(B_n r^2)
\]
as in Section~\ref{sec:silvermoving}. An odd $h$
requires $2\Vert a$, hence $m$ odd and $e=w$
by dyadic isolation. But $3w>\sqrt{1/2+\eta}$.
The only possible nonzero even values $\pm2$
contradict $2\Vert C_i$. Thus $v_2(D)\le7/2$,
and the endpoint is excluded.

\subsection{Without a four}

After dropping $x=1/2$ the lists without
a four are
\[
\begin{array}{c|c}
 f&b\\\hline
 6,7,7,12&0,1,1,8\quad\text{or}\quad2,1,1,4
                    \quad\text{or}\quad4,1,1,0\\
 7,7,7,8&1,1,1,4\\
 7,7,8,8&1,1,3,3 .
\end{array}
\]
Use the three corresponding arguments of
Section~\ref{sec:silvermoving}. The first fails
the congruence at three. The proof with three
sevens is exact. With two sevens the block sums
give $d=s-3/8,e=w-1/8$ exactly. The final
estimate $|2s+2x-11/4|>11/10$ still holds
since $s<.353555$.

\subsection{The four with positive evaluation}

Use $A,U,Y$ as in Section~\ref{sec:threefixed}
and suppose $b_4=2$. If $Y$ has its remaining
two entries on induction, \eqref{eq:12sat}
requires the positive sign at $A$, since
$1/2-s>.145$. The negative position of length
$g$ is rational and belongs to the same block
as $A$ and the Perron pair by the block sums.
Then
\[
                  s=1/4+1/g,\qquad d=b_g/g-1/2 .
\]
In particular the denominator of $s$ is even
since $v_2(D)\ge2$. Using just this, $w>0$
and the first bound of \eqref{eq:pusilverloss}
leaves $g$ unrepeated. Use \eqref{eq:fourhalf},
the remaining bounds and the sum and Parseval
tests with $d,e$ separate. The two records are
\[
     f=(4,6,12,16),\ (4,8,8,16),\qquad
     b=(2,0,0,8),\quad g=16 .
\]
In both $s=5/16,w=1/8$, so $v_2(D),v_2(H)\ge4$.
The six has no partner at two. In the second
case $5\mid C_n$ forces $n$ odd by the order six
at five. Since $5C_m\mid2C_n$ also $m$ is odd.
Indeed $C_m>2$ and any odd prime dividing
$C_m,C_n$ requires $m,n$ of equal dyadic valuation.
The determinant excludes discriminants $8,-8$
for the two eights. A Gaussian pair would
be the sole imaginary pair. Its imaginary part
would have squared length $4=2a^2$ for some
$a\in\Z$ on the unique dual pair. Thus the
two eights are rational.
They both have evaluation zero by equality in
the sum bound. We have $d=e=0$, so the
evaluations on $D,H$ are integral multiples of
$\sqrt2 P_n,\sqrt2 P_m$, respectively. In fact
$P_i/\sqrt2$ is a unit at odd $i$ and both
coefficients of each evaluation are even by
\eqref{eq:sfourparity}. Parseval with eight
self-duals now gives
\[
              4s j^2+4w l^2=8-1-4=3 ,
\]
impossible for integral $j,l$.

\paragraph{Two exterior entries.}
Hence $Y|_{\mathcal I}=p$. As $2s+d<1$,
use \eqref{eq:twolifts} and
Section~\ref{sec:pusilverstatic}. For each
other static length $f_i$ the same fixed vector
gives
\begin{equation}\label{eq:pusilverext}
       \varepsilon_L S_{i,L}+\varepsilon_M S_{i,M}
                       =-2/f_i .
\end{equation}
Here $S_{i,j}/q_j$ is an algebraic integer.

If rational, the signed vacuum entries are
$1/8,1/(8j)$, $1\le j\le7$. As in
Section~\ref{sec:pusilverlong} we have $v_2(D)=3$,
with $s=1/4,7/20$ at $j=1,5$. All other lengths
divide $16j$ by \eqref{eq:pusilverext}, cannot
be divisible by sixteen and cannot have
valuation three since $U|_{\mathcal I}=p+2e_A$.
Thus $j=1$ is impossible. For $j=5$ they are
at least ten, giving $w\ge1/10$, too large.

For irrational entries put $t=1/2-s$. We have
\[
           s^2+w^2+t^2-1/8
              =2(s-1/4)^2+w^2
                 \ge \tfrac23(x-1/4)^2\ge1/294.
\]
Thus the signed entries are both positive by
the difference projection. Write their inverses
$rP_i,rP_i'$ as in Section~\ref{sec:pusilverstatic}.
We have
\[
 t=C_i/r,\quad v_2(D)=v_2(r)+\tfrac12[i\text{ odd}],
 \qquad
 2(s-1/4)^2+w^2\le4/(B_i r^2)+8/N .
\]
In particular $r\le34$. Also $8\mid r$. Indeed
$4\mid r$ by $v_2(D)>2$, and at $4\Vert r$
both $t$ and $s$ would have valuation $-1$,
impossible since $s+t=1/2$. Thus $i\le3$
and direct substitution leaves only
$(i,r)=(1,8),(2,24)$, both with $s=1/4$.
In the former the other lengths have no odd
prime divisor by \eqref{eq:pusilverext}, so are
all eight by $v_2(D)=7/2$. Then $w=1/8$
forces $v_2(H)\ge4$. In the latter all three
lengths divide $48$ and $v_2(D)=3$. The difference
bound requires $x<.334$, but eight is excluded by the principal
parity of $U$, and at most one of the
three lengths can be six. This also is impossible.

\subsection{The four with zero evaluation}

Separate the evaluations of distinct rational
characters, retaining means only within nontrivial
Galois orbits. Test $2\sum z_i^2=1$ \emph{after}
this separation. Indeed the two evaluations $0,4$
at length eight have mean two, but replacing them
by this mean decreases the sum of squares.
At equality $d=e=0$ and $Vp=\sum 2z_i e_i$,
the sum over the static positions. There is no
variance left within any orbit, so every evaluation
is an integer, even at even length by reduction of
its square modulo two. Applying $S$ and reading the
vacuum and $H$ gives
\[
 s=\sum_i 2z_i/f_i,\qquad
 \operatorname{den}(w)\mid\operatorname{lcm}_i
                    \operatorname{den}(2z_i/f_i).
\]
Use $s,w>0$, \eqref{eq:pusilverloss} and
$v_2(k_D)=1+v_2(\operatorname{den}(s))$
at least $v_2(a)$ and all $v_2(f_i)$.
The function \rankfile{checks/pusilverbound.py\#L129}{\texttt{equality\_rows}}
tries all such individual evaluations with the
prescribed sum at each length. Without reimposing
the field tests on the separated rows, this gives
\[
\begin{array}{c|c|c}
 f & b &w\\\hline
 4,6,8,12&0,0,4,6&1/6\\
 4,6,12,16&0,0,6,8&7/24\\
 4,6,12,72&0,4,2,12&25/108\\
 4,6,12,144&0,4,2,24&13/54\\
 4,8,8,16&0,0,4,8&1/4\\
 4,8,12,12&0,4,0,6&1/4
\end{array}
\]
In the first four lines the six can only use $H$
at two. On lines two and three its valuation is
too large. On lines one and four $(b_6-1)/6-w$
does not vanish.

On the last two lines the repeated length has
distinct integral evaluations, so both characters
are rational. The four contributes $-1/4$ to the
sum of indicator ratios minus reciprocal masses in
its dyadic block. Neither moving pair can contribute
positively since $d=e=0$. A positive contribution
must therefore come from a rational row of length
$g$ divisible by four with $b_g=g/2$. This would
give $4+g\equiv-g\bmod8$ by \eqref{eq:fourhalf},
which is impossible.

For strict inequality we repeat the block and
column calculation of Section~\ref{sec:silvercolumns}.
If a six occurs it needs a companion at three.
The only nonrational options beside it are pairs
of twelves or eighteens, neither of which gives
the required local partner. On a pair of twelves
here three ramifies, and $1/6+2/12=1/3$.
For rational choices we require at least one
length $g\equiv3\bmod9$ with $b_g\equiv b_6\bmod3$.
Use evenness of the mean evaluation on a
nonrational pair of eights.

For this finite range we use the following forms of
the tests in Sections~\ref{sec:threefixed} and~\ref{sec:silvercolumns}.
\begin{enumerate}
\item Use \eqref{eq:pusilverloss} instead of the
limiting projection bounds. Thus the interval
for $s$ has center $x/2$ and radius
$\sqrt{(1/4+16/N-x^2)/4}$. For $2s\pm d$
the center is $(2x\pm q)/2$ with radius
$\sqrt{1/4+\eta/2-(2x\pm q)^2/4}$.
\item Keep the exact pairings at the two
equalities for $U,Y$, allowing them to
determine $s$. In particular do not require
$U_H=1$ or $Y_H=0$ at the respective equalities.
\item In the auxiliary column calculation keep
\eqref{eq:silvergrams} and \eqref{eq:silverpsd}
but omit the condition on the image of $R$
coming from unbounded denominators.
\end{enumerate}
Before the auxiliary column tests there are
$680$ records. The argument of
Section~\ref{sec:silvercolumns} excludes the three
tens and the nonrational twelves. The only
lists after adjoining the auxiliary columns are
\[
\begin{array}{c|c|c|r}
 f& b&2v_2(D)&\#\\\hline
 4,6,8,48&0,2,2,14&10&3\\
 4,7,8,14&0,1,2,6&8&2\\
 4,8,8,8&0,2,2,2&8&344\\
 4,8,8,16&0,2,2,6&10&6
\end{array}
\]
In particular none uses the representative for
arbitrarily high valuations. All satisfy
\eqref{eq:pusilversat}. This proves
Theorem~\ref{thm:pusilverbound}.
\hfill$\square$%

\section{The four static positions at discriminant eight}
\label{sec:pusilverend}

\begin{theorem}\label{thm:pusilverend}
Suppose a simple commutative rank-eight Grothendieck
ring of dimension field $\Q(\sqrt2)$ has four rational
formal codegrees and admits a spherical realization.
Then it is among $\mathcal S_1,\mathcal S_3,\mathcal S_4,
\mathcal S_5$ in \eqref{eq:silverfiveframes} below. In each case
\[
      D=560+392\sqrt2,\qquad H=16+8\sqrt2 .
\]
\end{theorem}

In a positive conjugate, the calculation in
\rankfile{checks/pusilverend.py}{\nolinkurl{checks/pusilverend.py}}
uses Theorems~\ref{thm:pusilverlong} and~\ref{thm:pusilverbound},
the two plane calculations and the following restrictions.

\subsection{Trimming the ranges}

Use $s,w,d,e,q$ as in Section~\ref{sec:pusilverbound},
so $x=s+w$, $q=d+e$. We have $x\le5/8$ by
$8x^2\le R_1+R_2$. Write $f_1\le f_2\le f_3\le k$
for the four lengths. As in
Section~\ref{sec:silvermoving} a six needs
a second multiple of three, and twice six requires
$f_1=f_2=6$, $f_3\ge12$. Indeed for two rational
sixes inertness requires two further local partners
at three, both $3\bmod9$. For a nonreal pair
use the two nonrational residues at two, excluding
eight and ten as there. Three sixes cannot supply
the partners, and four were excluded in
Section~\ref{sec:pusilverbound}. In particular
$x\ge9/28$.

\paragraph{The third length.}
Suppose $f_3\ge700$. Then $k_D\ge700$ gives
\[
 s^2+w^2/R_m\le1/8+4/700^2 .
\]
As in Section~\ref{sec:pusilverlong}, $w\le1/3$
at $m=1$, so $x<.598$, and $x<.516$ if $m>1$.
Hence the first two lengths are $4,6$ and $x>.58$.
We need $m=1$, $a=6$, again impossible by the
separate shifts at two, since now
$\sqrt{16/700}+2/700<1/6$.

\paragraph{Small second mass.}
If $w<.001$ then $k_D\ge a>2000$,
$.32<s$ and $x<.355$. The lists must be
$4,7,7,g$ with $g=7,8,9$. Indeed in the
presence of a six a single rational partner
requires length at least twelve, and two nines
already give too large an $x$.
At $b_4=0$ we have $q\ge3/14$ since $b_8\le4$,
and $|e|\le\sqrt{8w}$. But $D\ge k_D^2s/2$,
so \eqref{eq:silverlongdiff} gives
$2s+|d|<.715$, a contradiction.

At $b_4=2$, additional entries on induction
in \eqref{eq:12sat} would force $s\ge1/4+1/9$.
Use \eqref{eq:twolifts}. Rational exterior
entries would require $s=1/4,7/20$ as in
Section~\ref{sec:pusilverlong}, neither within
$.001$ of the three values of $x$. For irrational
entries use the last argument at $b_4=2$ of
Section~\ref{sec:pusilverbound}, now with
\[
   2(s-1/4)^2+w^2\le4/(B_i r^2)+8/2000^2,\qquad
   C_i/r=1/2-s,\quad 8\mid r .
\]
Indeed it is the two norm errors $4/N(D),4/N(H)$
that occur here. Thus $r\le20$, $C_i<.18r$,
giving $i=1$, $r=8,16$, both impossible.

\paragraph{Three sevens with a four.}
For this list $H\le4000$. Otherwise
$2x+|q|\le1+8/\sqrt H+8/H<1.13$,
excluding $b_4=0$ since then $q=4/7$.
Again $2s+d<1$ and the two extra positions
are exterior. Rational entries are impossible
by \eqref{eq:pusilverext} since seven divides
neither $8$ nor $40$. In the irrational case
\[
       1/294\le4/(B_i r^2)+8/4000 ,
\]
hence $r\le53$, whereas $8\mid r$ and
$7\mid r$ by \eqref{eq:pusilverext}.

\subsection{Recovery of the rows}

Take the lengths in these ranges with one four
at most. As in Section~\ref{sec:pusilverbound}
use the determinant and duality square tests, counting
a cubic as three singletons for this purpose and
retaining all fourfold repetitions. For each list
use the last calculation of Section~\ref{sec:pumidmove},
replacing $10^6$ by $10^8$, with $a\le1000 C_m$.
At $L=\operatorname{lcm}(f_1,f_2,f_3,k,a)$,
$U=Ls$ divides $C_n$, so $4\nmid U$.
This gives
\[
\begin{array}{r|r|r|r|r|r}
 \text{lengths}&(m,a)&\text{spectra}&
 \text{after }(4,7,7,7)&\text{with dimensions}&
 \text{dimension lists}\\\hline
 88211&6975573&1390&1259&68&9600 .
\end{array}
\]
The fourth column imposes $H\le4000$ when the list is
$(4,7,7,7)$. The dimension tests use Lemma~\ref{lem:puplane}
and integrality of $LP$.

The only lists with a length occurring at least three
times among the spectra with dimensions are
\[
    (4,7,7,7),\quad(4,8,8,8),\quad
    (7,7,7,8),\quad (7,7,7,7).
\]
At eight a cubic is impossible by the conductor.
At seven the degree divides six, and a cubic
requires four sevens by the determinant. In both
spectra with four sevens we have $7\nmid a$,
$D/7\equiv D'/7\equiv3\bmod7$.
Each of the two split dimension axes requires
a partner of weight two at seven by the conductor
and the reciprocal block sum. A cubic and a rational
seven have weights three and one.

For rational and quadratic choices use
$\operatorname{sf}(\prod f_i|\Delta|)=
\operatorname{sf}(B_m B_n)$, with $\Delta$ the
product of the field discriminants, including
each quadratic factor once. Complete the two
dimension rows by the static rows using orthogonality,
with integral directions for each quadratic as in
Section~\ref{sec:pumidproduct}. This gives $6006$
choices of fields with dimensions and $334$ completions
to six rows. To recover the last two rows write
$P^*$ for the complementary projection,
$p_i=P^*_{0i}$, $H=A+B\sqrt2$, $h=N(H)$.
For the row $t+\sqrt2 c$ of length squared $H$
we have
\[
        c_i c_j=h(wP^*_{ij}-p_i p_j)/8,\qquad
        t_i=(hp_i+4Bc_i)/(2A).
\]
These are the Gram minor and the first row
of the projection. Use both signs and require
integrality. Finally use character inversion,
keeping nonnegative integral products. We obtain
\[
\begin{array}{c|r|r|r}
 f&\text{eight rows}&\text{pass}&\text{distinct tables}\\\hline
 4,7,7,28&28&3&3\\
 6,6,21,21&96&0&0\\
 7,7,7,7&4&4&2
\end{array}
\]
where the last two duplicates interchange the two
quadratic factors of codegree seven.

\subsection{Five character tables}

In every case $(n,k_D)=(3,56)$, $(m,a)=(1,8)$.
Number the basis from zero. Write $a,b,t,c$ now
for the coefficient rows of $a+b\sqrt2,t+c\sqrt2$
and take their two conjugates. Write $A,G$ for
the rows of lengths squared $4,28$, and use
$(L\pm\sqrt{-7}Z)/2$ for a seven-pair. For brevity
omit the first entry, respectively $1,0,1,0,1,1,2,0$
on $a,b,t,c,A,G,L,Z$. Put $\bar j=-j$ on the
integer entries in this display only.
\begin{equation}\label{eq:silverfiveframes}
\renewcommand{\arraystretch}{1.14}
\begin{array}{c|c|c|c}
 &\mathcal S_1&\mathcal S_2,\mathcal S_3&
           \mathcal S_4,\mathcal S_5\\\hline
 a&2,3,5,7,8,8,8&4,4,4,5,6,7,11&3,5,5,5,5,7,11\\
 b&1,1,4,5,5,6,6&2,2,3,3,5,5,8&1,3,3,4,4,5,8\\
 L&\bar2,0,0,\bar2,0,1,1&\bar1,\bar1,\bar2,0,0,2,0&
             0,\bar1,\bar1,0,0,\bar2,2\\
 Z&0,0,0,0,0,\bar1,1&1,\bar1,0,0,0,0,0&0,1,\bar1,0,0,0,0\\
 A\text{ or }L'&0,\bar1,\bar1,1,0,0,0&0,0,0,\bar1,0,\bar1,1&
               \bar2,0,0,\bar1,\bar1,2,0\\
 G\text{ or }Z'&\bar2,\bar1,3,1,2,\bar2,\bar2&
              \bar2,\bar2,2,3,\bar2,\bar1,1&0,0,0,1,\bar1,0,0\\\hline
 t&0,1,1,1,\bar2,0,0&0,0,0,1,2,\bar1,\bar1&\bar1,1,1,1,1,\bar1,\bar1\\
 c&\bar1,1,0,1,\bar1,0,0&0,0,\bar1,1,1,\bar1,0&
                                       \bar1,1,1,0,0,\bar1,0\\\hline
 t& &0,0,2,\bar1,0,1,\bar1&1,\bar1,\bar1,1,1,1,\bar1\\
 c& &0,0,1,\bar1,\bar1,1,0&1,\bar1,\bar1,0,0,1,0
\end{array}
\end{equation}
Use $L',Z'$ in the last column only, with initial
entries $2,0$. Where there are two choices of $t,c$,
take them in order. The dimension lists and the
trace of multiplication by the unique basis element
of dimension $4+3\sqrt2$ or $3+\sqrt2$, respectively,
distinguish the rings.

\paragraph{Signs.}
Test second indicators $\nu$ on these rows.
Use $b_7=1$ on every seven and $b_4=0,2$,
$d^2+e^2+2\sum_i z_i^2\le1$ in the notation
of Section~\ref{sec:pusilverbound}, and
\eqref{eq:silverlongdiff}. The sets of negative
positions on the five lines are respectively
\[
  \{1,2\}\text{ or }\{1\},\qquad
  \{3,4,6,7\},\qquad
  \{5\},\qquad \{1,6,7\},\qquad \varnothing .
\]
On the first line $[X_2^2:X_2]=1$ and on the
second $[X_3^2:X_3]=1$. A skew simple occurs
with even multiplicity in the square of a
self-dual simple, since the square carries a
symmetric self-duality. This leaves just the
second option on the first line and excludes
the second line, proving Theorem~\ref{thm:pusilverend}.
\hfill$\square$

For later use the indicator evaluations at $D,H$
in the three cases $1,3,5$ are
\[
                  22+14\sqrt2,\qquad 2+2\sqrt2 .
\]
On line four they are $-20-14\sqrt2,4+2\sqrt2$.
On lines one and three we have $b_4=0$, $b_{28}=8$.

\subsection{Descent for the five rings}

\begin{theorem}\label{thm:silverdescent}
Every complex realization of any ring in
\eqref{eq:silverfiveframes} has a pseudo-unitary Galois
conjugate. In particular $\mathcal S_2$ has no
complex realization.
\end{theorem}

\begin{proof}
It suffices by Theorem~\ref{thm:sphgold} to
exclude the absence of a spherical structure.
Each ring is simple, as is seen by taking powers
of the individual nonidentity elements using
\eqref{eq:silverfiveframes}. Choose dual-compatible lifts
of the simples to the sphericalization.

\paragraph{The signed order.}
Every ordinary seven is isolated at two.
On the remaining positions the reductions agree,
as is seen on $a,t$ and, when present, $A,G$.
The common residue has at least four nonzero entries.
In the split dyadic completion the isolated
idempotents also give rank-one factors of the
signed order. Indeed lift an idempotent from the
common reduction. Its two off-diagonal corners
are zero in the residue algebra
and hence vanish by Nakayama, and its corner
has rank one. The isolated factors are interchanged
in pairs by duality. They account for the whole
dimension of the minus eigenspace of the linear
duality, by the displayed tables. Thus duality
is the identity on the complementary factor.
Being an anti-automorphism, it makes this factor
commutative.

By Theorem~\ref{li:transfer} each lifted
isolated position has codegree seven. All other
signed codegrees have positive dyadic valuation,
since otherwise the position would itself be
isolated. In fact the remaining block of the common
reduction has rank four or six.
Each rational codegree there is even and at least
four by the support bound of
Section~\ref{sec:thirteendescent}.

\paragraph{The signed mass.}
Put $P_0=1$, $P_1=2+\sqrt2$, $P_2=3+2\sqrt2$,
and $B_i=N(P_i)$, $C_i=\Tr(1/P_i)$
for $i=0,1,2$, so the $C_i$ are $2,2,6$.
Maximize $E=kP_e$ by transport. Simplicity and nonpointedness give trivial universal grading.
Thus the signed dimension character generates
$K=\Q(\sqrt2)$ even at $e=0$, by Proposition~\ref{li:fields}. As in
Section~\ref{sec:thirteendescent}, $E<D$, $D\mid E$
and every signed index is at most two. Thus
$56\mid k$, $112\mid B_e k$ and
$t=C_e/k\le3/56$. For a moving pair $lP_i,lP_i'$
we require
\[
 l\mid k,\qquad B_i l\mid B_e k,\qquad
 4\mid B_i l .
\]
For the last condition use the different of
$K$ in the character field and the conductor
(Proposition~\ref{li:conductor}). Static lengths divide $k$.

Since $s=5/28$, the deficit argument of
Section~\ref{sec:thirteendescent} requires an
additional pair of index two. Indeed, an index-one
pair costs its full mass by \cite[(12.3)]{R7},
and at index two the difference between mass
and minimum cost is $(6-2)/l$. Thus
\[
 s-t\le\sum_{\text{supplementary index two}}4/l .
\]
Take one such $l$ and write $z$ for the mass
left after the spherical pair, this pair and
the sevens. The divisor calculation is
\[
 t+6/l+z=
 \begin{cases}
  3/7&\text{four sevens, }z=0,\\
  5/7&\text{two sevens, }z=1/f+1/g
                       \text{ or }C_i/r .
 \end{cases}
\]
For clarity one can loop over $k<1115,327,192$
at $e=0,1,2$ respectively, then $l\mid k$ as
above. At $z>0$ try $f\mid k$, $4\le f\le2/z$
even, $g=1/(z-1/f)$ an even divisor of $k$,
or $r=C_i/z$ with the moving divisibilities.
The result is
\[
\begin{array}{r|r|r|l}
 e&k&l&\text{remaining lengths}\\\hline
 0&112&16&4,14\\
 0&336&12&6,24\quad\text{or}\quad 8,12\\
 0&336&16&4,12\quad\text{or}\quad6,6\quad\text{or}\quad6P_1,6P_1'\\
 1&112&16&4,14\\
 1&168&12&6,28\\
 2&112&16&\text{none}\quad\text{or}\quad4,28
\end{array}
\]

\paragraph{Separation by the translated vacuum.}
At seven the signed spherical positions for
$e>0$ have different reductions on the induction
unit $W$, since $u=3+2\sqrt2$ reduces to an
element of order three. Every other signed
position of positive valuation there gives one
on $W$. Neither spherical position can stand
alone, by its reciprocal mass. This excludes
$e>0$. At $e=0$, the alternative $6P_1,6P_1'$
would give $u,u^{-1}$ on $W$ at three. These are
distinct since $u^2\equiv-1\bmod3$. The only other
positions of positive valuation there are the two
of codegree $336$, both giving one on $W$. Again
each of the two separated positions has nonintegral
reciprocal mass, a contradiction.

In the remaining cases the signed spherical
pair and the index-two pair both have field
$K$. The two sevens form a nonreal pair over
$\Q(\sqrt{-7})$ by the conductor. Consequently
the determinant requires
$7fg|\Delta|$ to be a square, with $\Delta=1$
for two rational characters and the quadratic
discriminant otherwise. The displayed distinct
pairs all fail, and at $6,6$ the discriminant
has no factor seven. This proves the theorem.
\end{proof}
\section{Two even parts at index \texorpdfstring{$4+\sqrt2$}{4+sqrt(2)}}
\label{sec:silverpair}

\begin{theorem}\label{thm:silverpair}
The rings $\mathcal S_1$ and $\mathcal S_5$ of
\eqref{eq:silverfiveframes} are realized by Morita
equivalent unitary fusion categories. They are the
two even parts of a pair of dual $1$-morphisms
$L_0,L_1$ with
\[
 L_0L_1=\one+X_2,\qquad L_1L_0=\one+X_1,
 \qquad \dim(L_0 L_1)=4+\sqrt2 .
\]
The first equality uses the numbering of $\mathcal S_1$
and the second that of $\mathcal S_5$.
\end{theorem}

\begin{proof}
In \eqref{eq:sfmatch} the choices $X_4-X_6$ and
$X_2-X_5$ identify the bases on the first and
second sides. Now apply \cite[Theorem~5.1]{SF}.
\end{proof}

\section{A third ring in the same Morita class}
\label{sec:silverthird}

\begin{theorem}\label{thm:silverthird}
The ring $\mathcal S_3$ is realized by a unitary
fusion category Morita equivalent to both categories
in Theorem~\ref{thm:silverpair}. One can take the
bimodules of an algebra on $\one+X_6$ on the
$\mathcal S_5$ side.
\end{theorem}

\begin{proof}
Use $X_1-X_3$ in \eqref{eq:sfmatch}, corresponding to the
second pair $t,c$ in the middle column of
\eqref{eq:silverfiveframes}. This identifies $\mathcal S_3$
with the dual even part at index $8+5\sqrt2$ in
\cite[Theorem~7.1(c)]{SF}. The starting category is the
$\mathcal S_5$ side of Theorem~\ref{thm:silverpair}.
The assertion follows from \cite[Corollary~9.1]{SF}.
\end{proof}

\section{A signed cup at discriminant eight}
\label{sec:silverfourth}

\begin{theorem}\label{thm:silverfourth}
There is a unitary realization of $\mathcal S_4$.
It has an indecomposable module category of rank eight
with a simple object of internal end
$\one+X_2+X_3$. In particular
$\mathcal S_1,\mathcal S_3,\mathcal S_4,\mathcal S_5$
are precisely the simple commutative rank-eight
rings of dimension field $\Q(\sqrt2)$ admitting a
spherical realization.
\end{theorem}

\begin{proof}
The last line of \eqref{eq:sfmatch} identifies the
fourth table of \eqref{eq:silverfiveframes}, with the
first pair $t,c$ in the last column. Apply
\cite[Theorem~6.1 and Figure~4]{SF} to obtain a
unitary even category with eight odd simples. The two-step return from
the root is $\one+X_2+X_3$, giving the claimed internal
end. The odd part is indecomposable by connectedness.
This model lies outside the Morita class of the preceding
three by \cite[Proposition~9.2]{SF}.

Finally Theorems~\ref{thm:sphgold} and~\ref{thm:pufinal}
give at least four rational codegrees under the
hypotheses in the last assertion. Six are excluded by
Theorem~\ref{thm:pusilverstatic}. Apply
Theorems~\ref{thm:pusilverend}, \ref{thm:silverpair}
and~\ref{thm:silverthird}, together with the realization
of $\mathcal S_4$ above.
\end{proof}
\section{The fifth rational codegree over the golden field}
\label{sec:goldenprefix}

\begin{theorem}\label{thm:goldenprefix}
Suppose a simple commutative rank-eight Grothendieck
ring with $K=\Q(\sqrt5)$ and $N(D)$ even admits a
spherical realization and has six rational formal codegrees.
In increasing order they satisfy $f_5<2000$.
\end{theorem}

Use Theorem~\ref{thm:sphgold} to work positively.
Write $s=1/D+1/D'$ and
$\delta=1/D'-1/D$. We use
\eqref{eq:pusepscale} and
\[
   D/D'=u^n,\qquad u=\phi^2,\qquad
   Q_D=y_D+y_{D'},\quad \epsilon=y_{D'}-y_D,
   \qquad y_F=\chi_F(\nu)/F .
\]
In particular the odd primes dividing any $f_i$
have $v_p(D)=\max_j v_p(f_j)$.

\subsection{Two ratios of Fibonacci and Lucas numbers}

\begin{lemma}\label{lem:goldratios}
If a five occurs, put $r=\#\{i:f_i=5\}$. Then
$r=1$ or $2$ and there are integers $a,b$ with
\begin{equation}\label{eq:goldratios}
         2\sqrt5\,\delta=\frac{F_a}{L_a}+\frac{F_b}{L_b},
 \qquad L_i=\phi^i+(-1/\phi)^i,\qquad
         \sqrt5 F_i=\phi^i-(-1/\phi)^i .
\end{equation}
In addition
\[
  \sqrt5\,\delta\le (3-t)/4,\qquad
  \sqrt5(2\delta+\epsilon)\le(3+t)/2,\qquad
  t\in\begin{cases}
    \{0\}&r=1,\\
    \{1,-1\}&r=2.
  \end{cases}
\]
If $r=2$ and a four occurs, the evaluation at the
four is zero.
\end{lemma}

\begin{proof}
Use Theorem~\ref{thm:pufives}. Only the source
entry three can occur, since five ramifies and all
supplementary positions are static. If there are two
fives they are conjugate. With $a_0$ the source sum,
$p=e_P+e_{P'}$ and $\beta=5Sa_0$, the same proof
gives $S_5(p+a_0)=p+a_0$ for both values of $r$.
For $r=2$ this is the block sum. The proof of
Lemma~\ref{lem:goldlocal} uses just this invariance,
the isolation of the source away from five and
$v_5(D)=1$. This gives the stated inequalities.

Use the calculation through
\eqref{eq:goldprimitive}. It applies at finite $D$,
including when the extra entries on twist one
belong to induction. To recall why, the support of
$\beta$ is the principal central block at five.
Its twists have order one or five and its twist-one
mass is $17r$. On this part the local Weyl compression
times $\sqrt5$ permutes the differences of exchanged
signed coordinates up to signs, interchanging the
Perron difference with the other one when $r=1$.
The source difference if present has coefficient
zero in the restriction of $S(e_P-e_{P'})$.
Reading the primitive coordinates gives
$5\delta=(z(Z)+z(V_0))/2$ with
$z(Z)=(Z-1)/(Z+1)$ as there.
For the unit $Z=-1-\beta_Y/(5q_Y)$ on a primitive
coordinate we have $Z\equiv1$ at five by the
central congruence $\beta_Y/(5q_Y)\equiv3$.
This is also true after inversion. Since
$u\equiv-1$, the only signed powers allowed are
$Z=(-u)^a$. Thus $z(Z)=\sqrt5 F_a/L_a$, giving
\eqref{eq:goldratios}.

For the final assertion suppose $Y=2Ve_A$ has
entries one on $P,P'$ for the four $A$.
Its two remaining squares must pair to $-4$ with
$\beta$ by orthogonality, as $S_{A,a_0}=0$.
Only twist one can contribute, by the coprime
supports. On this space outside the vacuum and
source pairs the column $\beta$ is $2v$ for a sum
of two signed axes $v$. Indeed the source pair
has $Y$-entries zero by isolation at two.
Thus $Y=p-v$. The twist-one vacuum pairings give
\[
          \langle v,Se_P\rangle=1/5-s,\qquad
          1/2=2s-1/5 .
\]
This would give $s=7/20$, impossible since the
four and two fives alone cost $13/20$.
\end{proof}

\subsection{Short rows and inert primes}

\begin{lemma}\label{lem:golden67}
Under the hypotheses of Theorem~\ref{thm:goldenprefix},
two rational characters of codegree six cannot be
partners at two. If seven occurs then $v_7(D)=1$,
and at least two static positions with codegree
divisible by seven have nonrational residues at seven.
\end{lemma}

\begin{proof}
Take a rational six $B$. At three its projection
has conductor the maximal ideal and needs a single
totally ramified partner. The dimension rows cannot
be that partner. Indeed at valuation one they have
distinct nonrational residues by inertness and
maximality of the projection, and a higher valuation
cannot partner $B$. On induction take the column
$3S_3 e_B$ as in Section~\ref{sec:goldtails}.
Its entries are integers, with common entry $j$
on the Perron pair and entry $l$ at $B$. The
remaining sum in the source block is $3-l$.
The first moment gives
\[
                 l^2+|3-l|+2j^2\le3+2l .
\]
If $j\ne0$ the inequality is strict, since the
Perron entries need cancellation outside the source
block. The integer inequality then fails. Thus
$j=0$. If two rational sixes were partners at two,
their sum would be fixed away from three. Its
$S$-image has vacuum entry $1/3$, a contradiction.

Take an orbit at seven, of size $r$. It is totally
ramified there, by abelian ramification and the
different. Its conductor is the maximal ideal,
so it must have a partner. In particular the orbit
cannot meet a dimension position of higher valuation.
As in Section~\ref{sec:goldtails} form seven times
the $S$-image of its sum, with common source
entry $l$ and remaining induction entries $y_i$
outside the source and the Perron pair. We have
\[
 r(l-3)^2+\sum y_i^2\le16r-2r^2,\qquad
                          l\equiv rD/7\pmod7
\]
where the congruence is in residue. At higher
valuation $l$ must be zero, since even seven
exceeds the budget. But then the companion
entries must sum to $7r$ with at most $6-r$
positions and $7r-2r^2$ squares, again impossible.
At valuation one consider also the possibility
that the two inert positions have equal residue.
Their projected order would then have index seven
in the unramified quadratic order, since it contains
the conductor. Its trace dual is contained in the
projection by self-duality of the full order.
The determinant is a unit, as the index cancels
$N(D)$ locally, so this would be a separate
summand. Its pair sum would be fixed by $S_7$,
impossible since its pairing with the image of
the seven-source under $7S_7$ is $2r$. The
two inert positions therefore have distinct
nonrational residues and need partners of those
residues. This proves the lemma.
\end{proof}

\subsection{Two large lengths}

\begin{proof}[Proof of Theorem~\ref{thm:goldenprefix}]
Suppose $k=f_6\ge f_5\ge K=2000$. Write
$x=1-\sum_{i=1}^4 1/f_i$. By
Theorems~\ref{thm:pucommon} and~\ref{thm:pufives}
we have $x\ge11/60$. As in Section~\ref{sec:pumidsymbol}
use
\[
    s_*=x-2/K,\quad p_*=2/(K^2s_*),\qquad
    s_*\le s\le x,\quad 1/D\le p_* .
\]
The inequalities $Q_D\ge2s-1$ and
$\sqrt5(4\delta+\epsilon)\le3$ imply
\[
 6s\le1+3/\sqrt5+8p_*+2\sqrt{8p_*}.
\]
If $s\ge.3$ use $1/D\le2/(.3K^2)$ in this
inequality. Thus $s<.392$, $x<.393$.
With just one five Lemma~\ref{lem:goldratios}
gives $x<.337$.

In particular $f_4\le42$ in the absence of five,
since the first three reciprocals sum to at
most $7/12$. With one five use $37/60$ instead.
With two fives and no four use $17/30$.
For $4,5,5$ and $f_4>42$, we would have
$s>.325$. The indicator at the four is zero.
Consequently
\[
 Q_D\ge 3/5-\sqrt{8/43}-\sqrt{16/2000}.
\]
This contradicts Lemma~\ref{lem:goldratios} for
either sign of $t$. Hence $f_4\le42$ in every case.

Use \rankfile{checks/pumidsymbol.py\#L31}{\texttt{coarse}} of Section~\ref{sec:pumidsymbol}
for the first four lengths, with $c=5$. Put $q=1-\sum b_i/f_i$,
$h=\sqrt{16/K}$, $e=h+2\sqrt{8p_*}$, so
$|q-Q_D|\le h$, $|q-\epsilon|\le e$. Also require
\[
 \begin{split}
   m^2+2\sum(b_i/f_i)^2&\le1,\qquad
   m^2/x+\sum b_i^2/f_i\le8,\quad m=\max(0,|q|-h),\\
   2s_*+q&\le 2/\sqrt5+e+4p_* .
 \end{split}
\]
Use Lemma~\ref{lem:goldratios} when applicable,
with $s_*-2p_*\le\delta\le x$. In
\eqref{eq:goldratios} it suffices to try indices
of absolute value below $32$ and the limiting
values $\pm1/\sqrt5$ allowing total error $10^{-9}$.
Indeed
\[
 \left|\frac{F_j}{L_j}-\frac1{\sqrt5}\right|
       \le\frac{2}{\sqrt5(\phi^{2j}-1)}\quad(j\ge32).
\]
The file \rankfile{checks/goldenprefix.py}{\nolinkurl{checks/goldenprefix.py}} gives $221$
records including indicator sums. We give the disposition
of the records in order.

\paragraph{Seven, $41$ records.}
The only multiples of seven in the prefix are seven
and fourteen, with multiplicities $a,b$ satisfying
$a+4b\not\equiv0\bmod7$. They have rational residue
at seven. Indeed the sevens are totally ramified and
the fourteen is single in \rankfile{checks/goldenprefix.py}{these lists}.
Lemma~\ref{lem:golden67} requires both last positions
to serve the two inert residues at seven. This
leaves the nonintegral mass $(a+4b)/7$ modulo
the local integers on the other blocks, impossible.

\paragraph{One six, $33$ records.}
The six is rational and has a single totally ramified
partner at two. A four is present and the dimension
positions have valuation at least two. Neither the
four nor a quadratic pair at eight can be a partner,
by the different. The only other possible repeated
lengths in the prefix are nine and ten. At ten
the only possible pair has field $\Q(\sqrt5)$,
with distinct nonrational residues as in
Section~\ref{sec:goldtails}. A partner among the
last two positions alone would require absolute
indicator shift at least $1/6$, whereas these two
together can supply at most $h+2/K<1/6$.
A rational partner at $g$ must satisfy
\[
       (b_g-1)/g=(1-b_6)/6,\qquad 2\Vert g .
\]
Whenever another length of valuation one at
two occurs in these records, $b_6=0$ or $2$
and $g=10$ or $14$. The equality would require
$6\mid g$, which is impossible.

\paragraph{Several sixes, $146$ records.}
The prefix starts with $4,6,6$ or $6,6,6$.
At six the only nonrational possibility is a pair
over $\Q(\sqrt{-3})$. With a four, such a pair
has two distinct nonrational residues at two
which require both large positions for partners,
since the dimension positions have higher valuation
and the possible third six is rational.
Its mean indicator evaluation is an even integer,
so these partners cannot supply the required
combined shift of absolute value at least $1/3$.
Thus with a four the sixes are rational. Two
of them must partner each other, since neither
can take only late positions and there is at most
one further position for partners. This contradicts
Lemma~\ref{lem:golden67}.

Without a four the prefixes are $(6,6,6,8)$
and $(6,6,6,6)$. The eight again forces the
sixes to be rational, by the same argument.
With four sixes even two rational ones would
have to partner one another. With two imaginary
pairs their two weights at three are $1,1$
modulo three, so each requires a separate
partner. Those two partners exhaust the last
positions. Yet $v_3(s)=-v_3(D)<0$ requires
a further position for the dimension rows.
Indeed a dimension position cannot partner
a totally ramified six at this inert prime.

\paragraph{The eights, one record.}
Here the prefix is $4,8,8,8$, with all means two.
As at the end of Section~\ref{sec:goldtails} the
orbit means at the eights are even. They must
all be two, since differing even means would
violate $2\sum(b_i/f_i)^2\le1$. There is at
least one rational eight, and it cannot share the
four-residue by \eqref{eq:fourhalf}. Each dyadic
group meeting the prefix has shift at least $1/8$,
since a conjugate pair at eight is ramified.
This exceeds $h+2/K$. Both groups would therefore
need the dimension positions, which cannot split
between them by inertness. This concludes the proof.
\end{proof}
\section{The largest rational codegree over the golden field}
\label{sec:goldenlast}

\begin{theorem}\label{thm:goldenlast}
Under the hypotheses of Theorem~\ref{thm:goldenprefix}
we have $f_6<10^6$.
\end{theorem}

Suppose $k=f_6\ge K=10^6$. Its row is rational.
The argument has two parts. We impose conditions
on the five other static rows without choosing $k$.
On the three-dimensional orthogonal complement
the product argument will apply except for one
shape of the coordinate functionals. Its squared
length form gives a contradiction at two.

\subsection{The five lengths}

Put $a=(f_1,\ldots,f_5)$ and use
$x,s_*,p_*,h,e$ of Section~\ref{sec:pumidsymbol}
with one unknown length. Thus $x\ge1/60$,
$h=\sqrt{8/K}$ and $e<.003$. As in
Section~\ref{sec:goldenprefix}, $x<.391$,
and $x<.336$ with just one five.
For $4,5,5$ we have $f_4\le42$. Otherwise
$s>.3034$ and $Q_D\ge3/5-\sqrt{16/43}-h$
since the four has evaluation zero. These
bounds contradict Lemma~\ref{lem:goldratios}
for both signs of $t$. Use the interval test
of the same section for \eqref{eq:goldratios}.

An odd inert prime cannot divide just one of
the five lengths to valuation one and be absent
from the other four. In fact at dimension valuation
one the two inert positions need nonrational
partners and both available positions are rational.
At higher dimension valuation the single fixed
position has no partner. If seven occurs,
Lemma~\ref{lem:golden67} requires a repeated
multiple of seven greater than $21$. Indeed
$14,21$ each occur at most twice in the presence
of seven by $x<.391$. At fourteen the only pair
has discriminant $-7$. At $21$ the possibilities
are $-3,-7,21$ and $-3$ is split at seven.

\paragraph{Partners of the sixes.}
Each rational six has a single totally ramified
partner at two, allowing degree one. The dimension
pair is inert, and two rational sixes cannot be
partners by Lemma~\ref{lem:golden67}. The final
row alone has absolute shift less than $.003$.
Thus reserve $j$ other positions at a common
even length $g$ in the prefix. By the different,
$j=1$ precisely for $2\Vert g$. Use disjoint
reservations for different sixes. If $b$ is the
evaluation at the rational six, then $b$ is even,
$|b|\le4$ and
\[
   g(1-b)/6\in\Z,\qquad
   |1-b|/6\le \sqrt{8j/g}+j/g .
\]
These follow from the block identity and
Cauchy--Schwarz. Hence $g<320j$, and $g<40j$
if $3\nmid g$.

The other possibility at six is an imaginary
pair of discriminant $-3$ as in
Section~\ref{sec:highpu}. Each of its nonrational
dyadic residues requires a separate partner.
With two such pairs the four residues are
distinct by the same section. The last row
cannot help, and the dimension pair cannot
help in the presence of a multiple of four.
In particular there are at most three sixes,
at most two with a multiple of four. In this
latter situation an imaginary pair requires
a further repeated even length.

With these tests and $f_5<2000$ there are
$4424$ prefixes. The lengths of multiplicity
at least three are as follows.
\[
\begin{array}{c|cccccc}
 f&6&8&9&10&11&12\\\hline
 \text{multiplicity}&3&3,4,5&3,4&3,4&3,4&3
\end{array}
\]

\subsection{The possible fields}

An orbit of degree at least three must be
the real cubic at nine. Indeed abelian inertia
and the different exclude cubic fields at
all the other lengths and a quintic at eight.
A quartic is impossible at nine and eleven
by the orders of the local character groups.
At eight its mean row is integral by the
trace argument of Section~\ref{sec:pumidsymbol}.
It has squared length two and unit entry one,
forcing a nonidentity invertible by orthogonality.

At ten a quartic conductor divides twenty.
For the fifth cyclotomic field, two has residue
degree four. If two positions have the same
residue, Frobenius gives the same residue for
two opposite positions, hence for a row $z$
and its complex conjugate. But the integral
vector $(z-\bar z)/2$ is then antisymmetric
of squared length five. The contributions
of dual columns would make five even.
Thus the four residues are distinct and of
degree four, and no partners are available.

In the biquadratic case write the row as
\[
         (a+\sqrt5\,b+i(c+\sqrt5\,e))/2 .
\]
Here $a,b,c,e$ are perpendicular integral
vectors, $c\equiv e\bmod2$ and $\|e\|^2=2$.
The antisymmetric vector $e$ is supported
on one dual pair. Then $c$ is zero there by
antisymmetry and orthogonality, a contradiction.
For the real field of conductor twenty put
$r=2\cos(\pi/10)$, $s_0=2\cos(3\pi/10)$.
An integral basis is $1,\phi,r,s_0$, since
$\phi=r^2-2$ and $s_0=r^3-3r$.
The last two are orthogonal to the first two
and to each other with trace squares ten.
Thus each of their coefficient vectors has
squared length one by the inverse trace form.
This contradicts Perron orthogonality.

\subsection{Computing the five rows}

Use the field and odd prime tests of
Section~\ref{sec:puhigh}, including $k=Ct^2$
with $C$ squarefree. Test every odd prime
dividing a length or $C$, with $v_5(k)\le1$
if five occurs. For the preliminary tests the
cubic at nine may be replaced by three rational
nines. The discriminant is square, there is no
test on positions of valuation one at nine,
and the indicator sum is three.

Apply the indicator tests of
Sections~\ref{sec:puhigh} and~\ref{sec:goldenprefix}.
For clarity, with $q=1-\sum b_i/f_i$ and
$M=2-2s_*^2-4\sum1/f_i^2$, the initial interval is
\begin{align*}
 q&\ge\max\{-.451,\ 2s_*-1-.003,\ -2x-.003,\\
 &\hspace{22mm} -3+4s_*+4(1-x)^2/M-.003,\
                     3(1-M/2)-1-x-.003\},\\
 q&\le\min\{.451,\ 1.345-4s_*\}.
\end{align*}
With two fives and $2s_*>.448$ add
$q\le.451-2s_*$ by Lemma~\ref{lem:goldratios}.
Split the sums among individual orbits, using
the same two quadratic bounds and even sums
at even lengths. For a pair of discriminant
$\pm8$ at eight the sum is divisible by four,
by the integral mean row of squared length four.

At two try the union of the blocks of $P,P'$
under Frobenius. The two positions belong to
one such group by inertness. Try all subsets
of the even orbits to join them, omitting this
test if a quadratic pair splits at two.
A four of evaluation two must be included.
Indeed $2Ve_A$ has entries one on $P,P'$.
If these had to cancel separately from the
sum two in the four-block, the norm would
exceed four. No rational position of valuation
one can be included. Use \eqref{eq:fourhalf}
on rational rows in the group, valid also on
dual pairs since they contribute twice to the
squared half-difference. A pair of discriminant
$\pm8$ at eight cannot share the four-residue
by Section~\ref{sec:threefixed}.

On the complementary even orbits of the prefix put
\[
  m=\sum 1/f_i,\quad t=\sum(\chi_i(\nu)-1)/f_i,
  \quad v=\sum v_2(f_i)-v_2(\Delta)
\]
where $\Delta$ is the product of their absolute
field discriminants. If they are complete we
need $t=0$, $m$ integral at two and $v$ even,
by the block identity, block integrality and
the determinant of the local order. Otherwise
they have to take the final row of even length.
The indicator evaluation on it is even, so
\[
   0<|t|<.003,\qquad
 j=-v_2(t)=-v_2(m)=v_2(k)>0,\qquad
             j\equiv v\equiv v_2(C)\pmod2 .
\]
Here the mass equality follows since $m+1/k$
is integral at two.

There are $2427$ prefixes with possible fields
and $44323$ choices of indicator means on these.
The tests leave $148$ records $(a,\text{fields},C)$
with $350$ choices including the orbit sums.
For $(4,6,6,30,30)$ with discriminants $-3,-15$
the sixes have no nonrational partners at two.
The same holds for the conjugate tens of
discriminant five on $(4,6,10,10,g)$, $g>10$.
After removing these cases no split pair at
even length remains.

Construct the orthogonal frames with the
specified indicator sums and use the dyadic
grouping on the actual rows as in
Section~\ref{sec:puhigh} with threshold $.003$.
In the cubic case omit this last test. Take
the three orthogonal vectors $x,y,2z-y$ in
the notation of Section~\ref{sec:pumidfinite},
of squared lengths $3,2,6$ with pairings
$1,0,0$ against $\nu$. Require matching
parities on the last two. There are $479$
ordinary and $20$ cubic records.

For one further test take the image of the
integral ring on these five rows. In integral
bases of the character fields the eight columns
generate a lattice of rank five. Reduce by
Euclidean operations and require every product
of two columns to belong to this lattice.
The signed choices in constructing a frame
do not affect this test. In the cubic basis
$1,r,s_0$ of Section~\ref{sec:pumidfinite}
use $r^2=2+s_0$, $rs_0=r-1$,
$s_0^2=2-r-s_0$. There remain $239$ distinct
frames with fields and square class, forgetting
the indicators.

\subsection{The last direction}

For four records $|I|=3$ in the notation of
Section~\ref{sec:pumidproduct}. In all four,
$a=(4,8,8,16,16)$, $C=2,10$ and the row of
length $k$ takes the form
\[
 (1,1+y,1+y,-2y,z,y,-1-2y,y),\qquad
                k=4(3y^2+2y+1)+z^2
\]
up to column signs and permutations fixing the
unit. Since $v_2(k)$ is odd, $z$ is even and
$8\mid k$. For either parity of $y$ the form
now gives $k\equiv8\bmod16$. Thus
$v_2(s)=v_2(3/8-1/k)\ge-2$.
By \eqref{eq:pusepscale} we have $3\mid n$,
using $u$ of order three modulo two. But
$C_n=L_n$ for $n$ even and $C_n=F_n$ for $n$
odd, so $v_2(C_n)=1$ by the recurrences modulo
four. This gives $v_2(D)=v_2(C_n/s)\le3$,
impossible since $16\mid D$.

For all remaining records there are $24$
triples $(a,C,B_n)$. The tests for $R^2\le4$
of Section~\ref{sec:pumidproduct} exclude
each triple. The same bounds $|I|\ge4$,
$x\ge3/14$, $1/100<|H_i|<2$, $B_i\le9072$
as in Section~\ref{sec:pusilverstatic} give
\[
                   k<10^{13},\qquad T_n<10^{35}
\]
by the two product inequalities.
The divisor test of Section~\ref{sec:pumidproduct}
gives $15393$ trials and no integral scale.
This proves Theorem~\ref{thm:goldenlast}.
\hfill$\square$%

\section{Six rational codegrees at discriminant five}
\label{sec:goldenfinite}

\begin{theorem}\label{thm:goldenfinite}
A simple commutative rank-eight Grothendieck ring
with $K=\Q(\sqrt5)$, $N(D)$ even and a spherical
realization has exactly four rational formal codegrees.
\end{theorem}

By Theorems~\ref{thm:sphgold} and~\ref{thm:pufinal}
it suffices to exclude six rational codegrees in
the positive case. We keep the notation of the
preceding two sections. Only one spectrum passes the
multiplication test. Two twist-one coordinates of
the center exclude it.

\subsection{The bounded calculation}

Use $f_5<2000$ and $f_6<10^6$ by
Theorems~\ref{thm:goldenprefix} and~\ref{thm:goldenlast}.
In \rankfile{checks/goldenfinite.py}{\nolinkurl{checks/goldenfinite.py}} we give the loop
over the first five lengths, followed by the
divisor calculation of Section~\ref{sec:pumidfinite}.
Here are the bounds used in the loop.

Let $f$ be a lower bound on all remaining lengths,
including the sixth. Then
\[
 s\le\sqrt{1/5+4/f^2}
       \le1/\sqrt5+2\sqrt5/f^2 .
\]
For $f\ge100$ use instead $s\le.391+2.55/f$
and, if exactly one five occurs, $s\le.336+.14/f$.
Indeed we can suppose $s\ge.3$, so
$1/D\le2/(.3f^2)$. Now use the upper bound for
$6s$ in Section~\ref{sec:goldenprefix}, and
Lemma~\ref{lem:goldratios} with a single five.
For $4,5,5$ and $f_5\ge500$ we have $f_4\le42$.
Otherwise $s\ge7/20-1/43-2/500$ and
$Q_D\ge3/5-\sqrt{8/43}-\sqrt{16/500}$,
contradicting the same lemma.
Use the interval test of \eqref{eq:goldratios}
if five occurs and $f_5\ge100$, with $K=f_5$
and one length left.

An odd inert prime occurring at just one position
of the prefix and to valuation one there requires
$f_6$ equal to that length. Otherwise the two
available rows are rational at that prime, or the
fixed row has no partner, as in
Section~\ref{sec:goldenlast}. In particular we
retain the possibility of a nonrational pair
on the last two positions.

This gives $224522$ prefixes. We list the counts
with the tests of Section~\ref{sec:pumidfinite}.
The first count precedes the even-norm test.
In passing to the second we require $k_D B_n$ even,
since $N(D)=k_D^2 B_n$. The preliminary field test
uses only the multiplicities of Section~\ref{sec:puhigh}.
\[
 \begin{array}{l|r}
 \text{spectra with the unit index and scale}&4560\\
 \text{both signs among the dimension choices}&237\\
 \text{dimension lists}&34820\\
 \text{systems of trace rows}&4840\\
 \text{assignments of indicators}&3453
 \end{array}
\]
The multiplicities at least three are three
or four at eight or ten, four at nine, and three
at twenty. There is no cubic at twenty by the
different. Section~\ref{sec:goldenlast} thus
leaves only a possible cubic at nine among
higher orbits. This would require three identical
columns in the two dimension rows and all the
trace rows by the two differences of squared
length two in Section~\ref{sec:pumidfinite}.
There are no such columns.

Use evaluation zero on a four in the presence
of two fives, and take the two fives to be conjugate.
Splitting the traces as in Section~\ref{sec:pumidfinite}
gives $2989$ choices with fields and $1054$
orthogonal frames. The eight records passing the
product test all have rational eights and nines and
\begin{equation}\label{eq:goldenfinal}
 (f_i)=(5,5,8,8,9,9),\qquad
             D=2520\phi^{12},\qquad s=23/180 .
\end{equation}

\subsection{The two twist-one coordinates}

For \eqref{eq:goldenfinal}, \eqref{eq:goldratios} gives
\[
              F_a/L_a+F_b/L_b=4/7.
\]
The only possible summands are $1,-3/7$.
Indeed the nonzero absolute ratios are one or
in $[1/3,1/2]$, by the recurrence, and two
positive summands would give at least $2/3$.

Use $v$ and $\Delta$ of Lemma~\ref{lem:puhighunits}.
The primitive contributions are unequal, so the
two signed coordinates at $v$ are exchanged and
their signed vacuum entries $q,q'$ are conjugate.
The primitive difference calculation gives
\[
  5(\delta\pm\Delta)=
      \sqrt5\,F_a/L_a,\ \sqrt5\,F_b/L_b
     \quad\text{in some order}.
\]
In particular $|q-q'|=|\Delta|=\sqrt5/7$.
On the other hand the twist-one pairing with
the vacuum gives
\[
                q+q'=1/5-s=13/180 .
\]
Thus $q,q'=(91\pm180\sqrt5)/2520$.
The central character on the source sum is
$2/(5q)$. Its norm
\[
                        -\frac{1008^2}{153719}
\]
is not integral. This excludes the last spectrum
and proves Theorem~\ref{thm:goldenfinite}.
\hfill$\square$%

\section{A four beside a five over the golden field}
\label{sec:goldenjoin}

In this and the following sections assume the
hypotheses of Theorem~\ref{thm:goldenfinite}.
Use the positive conjugate, and put
\[
 D=k_D P_n,\qquad H=aP_m,\qquad
  s=C_n/k_D,\qquad w=C_m/a,\qquad n>m .
\]
Thus $D,D',H,H'$ are the four irrational
formal codegrees and $s+w$ is the mass left
by the four rational ones. We first give
a finite version of the interchange argument
of Lemma~\ref{lem:goldswap}. The two exterior
entries of the four-column need not be small.

\begin{lemma}\label{lem:goldensource}
With four rational formal codegrees in the present
setting, the source entry at five in
Theorem~\ref{thm:pufives} must be three.
\end{lemma}

\begin{proof}
Since five ramifies, the only other possibility
in that theorem has one rational five $B$, two
negative entries on $H,H'$ and a further positive
entry on a rational position $G$ of codegree $g$.
Use letters for the coordinate vectors as well,
put $h=e_H+e_{H'}$ and write $b\le c$ for the two
lengths with zero entries. The congruence on
the principal block gives $g/5\equiv4\bmod5$
and $5\nmid bc$. Indeed $B$ is in the principal
central block by Corollary~\ref{li:support}. Evaluating
each induction label $Y$ at $B$ and at the
vacuum gives $\beta_Y\equiv D/f_Y$ at five,
where $f_Y\mid D$ is its codegree and
$\beta=5S_5 B=5SB$. We have
$v_5(D)=v_5(H)=1$, so $m,n$ are even and
$5\Vert a$. By \eqref{eq:pufivepairing} and
the reciprocal sum,
\[
       w=s+1/g,\qquad 2w=4/5-1/b-1/c .
\]

\paragraph{The local sum columns.}
The two entries on each moving pair cannot
separate at five. Hence $G$ is the partner of
$B$ by the block sum, and the two moving pairs
must accompany each other since their entries
in $\beta$ cancel. Thus $S_5$ fixes both $B+G$
and $p+h$. We have
\[
       \beta=5S_5B=p-h+4B+G+W ,
\]
where $W$ has a sign on one axis over each
primitive fifth root. Indeed the first moment
bound is attained on induction and the remaining
four squares are equidistributed by rationality
of the moment. This is the whole principal block
in the center by Section~\ref{sec:pufives}.

The integral column $5S_5p$ has entries $2,-2$
at $B,G$ by symmetry and is congruent to
$-2\beta$ modulo five by \eqref{eq:pufivelocal}.
Its common entries $x,y$ on the two pairs
satisfy $x+y=5$, $x\equiv3$, $y\equiv2$
modulo five. Its squared length is at least
$8+2(3^2+2^2)+4\cdot 2^2=50$, hence
\[
          5S_5p=3p+2h+2B-2G-2W .
\]
Let $S_*$ be the product away from five.
The projection of $S_*p$ to the block has
the form $A p+C h+J B+L G$ by its trivial
upper triangular type at five. Apply $5S_5$
and use the two fixed sums. Subtracting
the entries on the two pairs, and then those
at $B,G$, gives
\[
 \begin{aligned}
   5(s-w)&=A-C+2(J-L),\\
   5(2/5-2/g)&=4(A-C)+3(J-L).
 \end{aligned}
\]
Thus the coefficient of $W$ in $5Sp$ on the
block is $-2(A-C)+J-L=-2$.

\paragraph{The local differences.}
Write $d_P=e_P-e_{P'}$, $d_H=e_H-e_{H'}$.
As in Section~\ref{sec:goldfiveblock} the columns
$\sqrt5 S_5d_P,\sqrt5 S_5d_H$ are integral and
have the parities of $5S_5p,5S_5h$ respectively.
Each uses at most two squares at twist one, so
its restriction there is $\pm d_P,\pm d_H$,
respectively. The eight remaining squares in
each column are two entries $\pm2$ above an
inverse pair of primitive roots. These pairs
are disjoint. Otherwise the two primitive parts
would be proportional by the common diagonal
type and could not be orthogonal.

The projection of $S_*d_P$ to this block lies
in the span of $d_P,d_H$. After applying $S_5$
the coefficient on $d_H$ is $-\delta_H$, where
$\delta_H=1/H'-1/H$. Before applying it that
coefficient is therefore $\pm\sqrt5\,\delta_H$.
At a primitive position $Y$ used by the second
difference column we have proved
\[
   q_Y+q_Y'=-2\beta_Y/5,\qquad
                 |q_Y-q_Y'|=2\delta_H .
\]
Put $k_Y=\beta_Y/(5q_Y)$. This central character
value is integral and congruent to four at five.
Here $q_Y$ lies in $\Q(\sqrt5)$, by the dimension
of $FY$, and $q_Y'$ denotes its conjugate. The sum
equation reads $1/k_Y+1/k_Y'=-2$, so
$N(-1-2k_Y)=1$.
Thus $-1-2k_Y=(-u)^i$, since it reduces to one
at five. It also reduces to one at two, where
$u$ has order three, so $3\mid i$. Taking the
absolute difference divided by the absolute sum,
\[
   \sqrt5\,\delta_H=|F_i/L_i|
          \in [4/9,17/38]\cup\{1/2\}.
\]
Indeed $i\ne0$, and the successive extrema for
positive multiples of three are at $3,6,9$ by
the formula in \eqref{eq:goldratios}.

\paragraph{The remaining lengths.}
Here $w=L_m/a$ and
$\sqrt5\,\delta_H=5F_m/a$.
Since $5\Vert a$, the ratio bound forces
$a=10$ when $m=2$, and $a=30$ when $m=4$.
The first gives $w=3/10$, hence $1/b+1/c=1/5$,
contrary to $5\nmid bc$. At $w=7/30$ we have
$(b,c)=(4,12)$ or $(6,6)$. In the first case
$bc(g/5)$ must be square by the determinant,
impossible modulo five. In the second the sixes
are rational by the antisymmetric determinant.
At three they cannot accompany one another since
$1/6+1/6$ is not integral there. The moving
fields are inert. This leaves only $G$ for
their two separate partners, as in
Section~\ref{sec:goldstatic}.

Finally $m\ge6$ gives
$\delta_H=w\sqrt{1-4/L_m^2}\ge w\sqrt{80/81}$,
so $w\le9/40$. Thus $b=4$ and $6\le c\le10$
by Theorem~\ref{thm:pucommon} and $5\nmid bc$.
Again $bc(g/5)$ must be square by
\eqref{eq:goldstaticdet}, since all four static
characters are rational and $5\nmid bc(g/5)$.
As $g/5\equiv4$ and $b=4$, this leaves $c=6,9$
modulo five. At six we have
$\sqrt5\,\delta_H<23\sqrt5/120<4/9$. At nine,
$w=79/360$ gives
\[
       17/38 < \sqrt5\,w\sqrt{80/81}
                  \le\sqrt5\,\delta_H<\sqrt5\,w<1/2 ,
\]
also impossible.
\end{proof}

\begin{theorem}\label{thm:goldenjoin}
Suppose $D\ge10^5$ and the rational formal
codegrees include four and five. The second
indicator element $\nu$ has evaluation zero
at the four.
\end{theorem}

\begin{proof}
Use $A$ for the four and $a_0$ for the coordinate
sum on the five or the two fives, with
$r=\|a_0\|^2$. Write $\beta=5Sa_0$. By
Lemma~\ref{lem:goldensource} the source entry
is three, $v_5(D)=1$ and $S_5(p+a_0)=p+a_0$.
For $r=2$ the source needs just one partner
and the two entries on $P,P'$ exhaust its
required sum. For $r=1$ use \eqref{eq:pufivep}.
Hence the calculation of
Section~\ref{sec:goldfiveblock} applies.
In particular \eqref{eq:goldratios} and
\eqref{eq:goldlocal} hold, since their proofs
use only this invariance, the source isolation
away from five and the dimension valuation.

Assume evaluation two at $A$. Use the twist-one
columns
\[
             R=4\pi Se_A,\qquad F=2\pi Ve_A
\]
of Section~\ref{sec:pucommon}, where $\pi$
projects onto \emph{all} twist-one labels.
Both columns have entries one on $P,P'$.
They are fixed by $S_5$. Indeed $e_A$ is
invariant away from two and projection on the
dyadic twist-one space preserves this property.
Thus their pairings with $\beta$ vanish, as their
five-label entries vanish. Also
\begin{equation}\label{eq:goldenjoinq}
             \sum F_i q_i=1/2,\qquad q_i=S_{P,i}.
\end{equation}

For $r=2$ the part of $\beta$ at twist one
has the form $2p+3a_0+2v$ with $v$ a sum
of two signed axes. Its pairing with $F$
forces $F=p-v$ by the norm. The vacuum
pairing on twist one gives $v^tq=1/5-s$.
This would give $s=7/20$, already impossible
since $4,5,5$ use mass $13/20$ and there are
further positive terms.

\paragraph{The induction entries.}
We have $r=1$. Lemma~\ref{lem:goldlocal} gives
\[
     s<.336,\qquad 2s+Q_D<1,\qquad
                Q_D=y_D+y_{D'}.
\]
For the second estimate use $2\delta+\epsilon
\le3/(2\sqrt5)$, allowing error
$4/D+2\sqrt{8/D}$. Write
\[
       \pi\beta=p+3a_0+v+2e_J^* .
\]
Here $v$ is a sum of two signed axes which are
exchanged by the local diagonals at five and
$e_J^*$ is one signed axis.

If $F$ has further entries on induction there
are two opposite signs by the sum and the norm.
These are at static lengths $f,g$ divisible by
four by \cite[Lemma~16.7]{R7}. Thus
$s+1/f-1/g=1/2$, requiring $f=4$. Then
$\beta_g=2$ by the pairing. By
Theorem~\ref{thm:pufives} the two negative
entries of $\beta$ are necessarily at $H,H'$
since only one more static position is available.
Write $h$ for its length. The principal
congruence gives $2g/5\equiv3\bmod5$.
By \eqref{eq:pufivepairing} and the mass sum,
\[
 s=1/4+1/g,\qquad s-w+2/g=1/5,\qquad
                       (g-20)(h-4)=80 .
\]
This is impossible since $g\equiv20\bmod25$.

Thus $F|_{\mathcal I}=p$. The pairing forces
$\beta$ to have entries outside induction on
twist one. Consequently all three axes of
$v+2e_J^*$ are outside induction by the same
theorem. Denote the signed vacuum entries there
by $q_L^*,q_M^*,q_J^*$. We have
\begin{equation}\label{eq:goldenjoinfive}
 q_L^*+q_M^*+2q_J^*=1/5-s,\quad
 |q_L^*-q_M^*|\le1/\sqrt5-\delta .
\end{equation}
The first identity is the first moment pairing
with the vacuum, equal to $4/5$ on twist one.
For the second, the compression $\sqrt5 M_5$
interchanges the normalized Perron difference
and the normalized signed difference on $v$,
up to a common sign, as in
Section~\ref{sec:goldfiveblock}. The full Weyl
compression on this type commutes with $M_5$.
Its two diagonal entries here are both $-\delta$
and the off-diagonal entry is $q_L^*-q_M^*$.
This proves the bound by the norm $1/\sqrt5$.
The entries $q_L^*,q_M^*$ are conjugate in $K$,
and $q_J^*$ is rational. Their central character
values on $a_0$ are $1/(5q_L^*)$, $1/(5q_M^*)$
and $2/(5q_J^*)$, integral and congruent to
three at five.

\paragraph{The exchanged pair.}
If $F=p-v$, then $q_L^*+q_M^*=s-1/2$.
By \eqref{eq:goldenjoinfive} both entries
are negative of absolute value greater than
$1/40$. Write the two central character
values as $(c\pm b\sqrt5)/2$. Both are in
$(-8,0)$ and $c\equiv1\bmod5$, $c\equiv b\bmod2$.
The only $(c,|b|)$ are
\[
                (-14,0),\ (-9,1),\ (-9,3),\ (-4,0).
\]
The first two give $s>.4$. The third gives
$s=3/10$ and difference $\sqrt5/15$,
violating \eqref{eq:goldenjoinfive}. The last
has $s=3/10$ with zero difference. Thus by
\eqref{eq:goldprimitive} we need
$\sqrt5\,\delta=F_i/L_i$, impossible since
the left side is strictly between $1/2$ and one.

\paragraph{The single coordinate.}
In all remaining cases the part of $F$ off
induction contains $-e_J^*$ and at most one
other sign, away from the support of $\beta$.
Put $l=R_A$. In \eqref{eq:pucommongram} take
just this source. Since $F_A=0$ we have
\[
       4l\le\|R\|^2=2l+\|F\|^2,\qquad
                          R^t F=2l .
\]
The inequality $(1+Q_D+2s)(2+l)\ge4$
of Section~\ref{sec:threefixed} gives $l>0$.
Hence $l=1,2$.

For $l=2$, $\|R\|^2=8$ and $\|F\|^2=4$.
The pairing forces the two exterior signs
of $F$ to be entries of $R$ as well.
They have rational signed vacuum entries,
since the signed coordinate at $J$ is fixed
and the remaining signed coordinate must be
fixed too. Both entries have dyadic valuation
$-v_2(D)\le-3$ by $R_i\equiv Dq_i$ and
the even value of $l$. Their reciprocals are
integers, and at $J$ the reciprocal is divisible
by five by the character value above. Thus
$1/2-s\le1/8+1/40$, impossible.

For $l=1$ we have $v_2(D)=2$. On induction
$R$ has squared length at least four, since
it sums to four. Its exterior part must pair
to $-2$ with $v+2e_J^*$, and the induction
squared length is even. Thus on induction
$R=p+e_A+e_G$ with $G$ a static position
of length $g\ge8$, a multiple of four.
The exterior parts of $R,F$ have equal
squared length at most two and are orthogonal.
Both pair to $-2$ with $v+2e_J^*$. Hence
each has two signs. We also have
\[
                           \sum R_i q_i=1 .
\]
Indeed $\|F\|^2=4$ excludes the joint eigenvalue
$(0,0)$ in Section~\ref{sec:pucommon}. On the
other three eigenvalues $4M^2=I+2M+N$.
Read the vacuum entry on $e_A$.

If the exterior part of $R$ contains $-e_J^*$
then the other signs of $R,F$ are opposite.
Writing $b$ for the signed vacuum entry of the
one in $F$ gives
\[
  s+1/4+1/g-q_J^*-b=1,\qquad s-q_J^*+b=1/2 .
\]
Hence $b=-1/8+1/(2g)<0$, whereas
$|q_J^*|\le1/20$ by its valuation and the
factor five. This contradicts $s<.336$.

Otherwise the exterior part of $R$ is $-v$.
Then $q_L^*+q_M^*=s-3/4+1/g$.
Now $g\ge12$ since $v_2(D)=2$ and $g\mid D$.
By \eqref{eq:goldenjoinfive} both entries
are negative of absolute value at least
\[
          (3/4-1/12-1/\sqrt5-2/D)/2>1/10 .
\]
Thus both central character values are in
$(-2,0)$. Their trace would be an integer
strictly between $-4$ and zero congruent to
one modulo five. This last contradiction
proves the theorem.
\end{proof}
\section{A large last length over the golden field}
\label{sec:goldenhead}

\begin{theorem}\label{thm:goldenhead}
Keep the hypotheses of Theorem~\ref{thm:goldenfinite}
and order the rational codegrees as $f\le g\le h\le k$.
If $k\ge10^6$ then $h<400$ and $H<4000$.
\end{theorem}

Take $K=10^6$. Use the notation of
Section~\ref{sec:goldenjoin}, and write
\[
 \alpha=\sqrt5(1/H'-1/H),\qquad
 t=y_H+y_{H'},\qquad e=\sqrt5(y_{H'}-y_H),
             \qquad r=\Tr(Hy_H^2).
\]
For $(m,a)$ the choices of $\alpha,w,t,e,r$
are given in Section~\ref{sec:golden}.
Write $b_j$ for the indicator evaluation at a
static length $j$, taking the mean on repetitions.
We shall use
\[
 \begin{gathered}
 5\delta^2+\alpha^2\le1,\quad
 5(i\delta+\epsilon)^2+(i\alpha+e)^2\le C^2,\qquad
 (i,C)=(0,1),(2,2),(4,3),\\
 Q_D^2+t^2+2\sum(b_j/j)^2\le1,\qquad
            \Tr(Dy_D^2)+r+\sum b_j^2/j\le8 .
 \end{gathered}
\]
All sums on lengths count multiplicities.

\subsection{Two late positions}

Suppose $h\ge400$ and put
\[
       L=1/400+1/K,\qquad P_0=2/(K^2(1/10-L)).
\]
We have $w\le9/20$ as in
Section~\ref{sec:goldfiveblock}. Thus
$s\ge1/10-L$ and $1/D\le P_0$.
Also $s^2\le1/5+4/K^2$, giving $w>1/10$.
Since $4/f+4/g+b_f/f+b_g/g\le14/5$,
the estimate for $i=4$ gives
\[
 5-14/5-4L-\sqrt{8L}
       \le3/\sqrt5+8(P_0+1/H)+2\sqrt{8(P_0+1/H)} .
\]
In particular $H<500$. Here and in what follows
a mean evaluation on a length occurring also
in the omitted part can be used on both parts
by the sum of squares inequality.

For each $(m,a)$ in this range require
\[
                 5(11/20-L-w)^2+\alpha^2
                          \le1+20/K^2 .
\]
For each indicator choice put
\[
 Z(l)=5-4w-t-\sqrt{(9-(4\alpha+e)^2)/5}
                     -4l-8P_0-\sqrt{(8-r)(l+4P_0)} .
\]
Then $Z(L)\le(4+b_f)/f+(4+b_g)/g$.
In \rankfile{checks/goldenhead.py}{\nolinkurl{checks/goldenhead.py}} we also have
\[
         Z(L+1/400)>\min(3/2,1+\sqrt{(1-t^2)/2})
\]
in every case. The right side bounds
$(4+b_f)/f$ by parity at four and the sum
projection elsewhere. Thus $g<400$.

Use the following quantities before inserting
$h,k$:
\[
 s_0=1-w-1/f-1/g,\quad
 q_0=1-t-b_f/f-b_g/g,\qquad
 R=8-r-b_f^2/f-b_g^2/g .
\]
Require $R\ge0$, $q_0^2\le s_0R$ and
\begin{align*}
  5(s_0-L)^2+\alpha^2&\le1+20/K^2,\\
 \max(0,|q_0|-\sqrt{LR})^2+t^2
                +2(b_f/f)^2+2(b_g/g)^2&\le1,\\
 |i s_0+q_0|&\le\sqrt{(C^2-(i\alpha+e)^2)/5}\\
        &\quad+i(L+2P_0)+\sqrt{R(L+4P_0)} .
\end{align*}
These follow by Cauchy--Schwarz applied to
the two omitted evaluations and, for the last
inequality, $2y_D$. Here $q_0$ includes the
terms of the omitted pair of lengths. We get
$70$ records. The following tests are in order.

\paragraph{A nontrivial dyadic residue, $21$ records.}
If $a$ is even and $3\nmid m$, the two $H$-labels
have distinct nontrivial residues on $W$ since
$u$ has order three at two. Each must have a
partner. Necessarily these are $P,P'$ in some
order. For the label $J$ partnered with $P$,
the block identity gives
\[
               y_J+y_D=1/J'+1/D'.
\]
Consequently
\begin{equation}\label{eq:goldenheadsplit}
 \left||t-w-2s_0|-|e+\alpha|/\sqrt5\right|
                      \le 2(L+P_0+\sqrt{8P_0}).
\end{equation}
This fails on all $21$ records.

\paragraph{A five, $10$ records.}
Use Theorem~\ref{thm:goldenjoin}. In addition
if $m$ is odd then $5\nmid a$ by $v_5(D)=1$,
and $a$ is prime to three and seven since
$n$ is even. Indeed $u$ has order four and eight
there, respectively. The two $H$-residues on
$W$ would be distinct and without partners.

\paragraph{Static positions of valuation one, $19$ records.}
At $f\ne g$ these characters are rational.
Those of valuation one at two must have partners
outside the two inert moving pairs. Thus
\[
 \left|\sum_{j\in\{f,g\},\ 2\Vert j}(b_j-1)/j\right|
                                      \le\sqrt{8L}+L
\]
by the dyadic identity. For this estimate one
can use individual evaluations at $h,k$ if
necessary, allowing either one or both in the sum.

\paragraph{A short pair, $19$ records.}
Here $(m,a)=(1,3)$. At three the $H$-labels
have distinct residues of order four on $W$,
so they are partnered with the Perron labels.
Use Lemma~\ref{lem:goldthird}. In every record
\[
         4s_0+q_0>2/\sqrt5+4(L+2P_0)+\sqrt{8(L+4P_0)} .
\]

\paragraph{The last record.}
Here $(m,a)=(3,5)$ and $(f,g)=(4,7)$.
The $H$-pair has residue $-1$ on $W$ at five
and mass $2/5$. Thus $n$ is odd by block
integrality. At seven the two Perron positions
now have distinct nontrivial residues on $W$
and no partners. This proves $h<400$.

\subsection{The supplementary pair}

Write $J=(f,g,h)$, and put
\[
 \begin{gathered}
 x=1-\sum_{j\in J}1/j,\quad q=1-\sum_{j\in J} b_j/j,\quad
 M=8-\sum_{j\in J}b_j^2/j,\quad U=2\sum_{j\in J}(b_j/j)^2 .
 \end{gathered}
\]
Thus $s+w=x-1/k$. Require $M\ge0$,
$q^2\le xM$ and
$\max(0,|q|-\sqrt{M/K})^2\le2(1-U)$.
If $H\ge4000$, put $p_0=1/4000$.
By the difference bound at $i=4$,
\[
 4x+q\le3\sqrt{2/5}+8p_0+12/K+
                              \sqrt{M(4p_0+5/K)} .
\]
Here $1/D\le1/K$. Raise the right side to
$19/10$ if smaller. Using $q\ge1-\sqrt{3/2}$
to bound the lengths we get $32$ records.

Apply Theorem~\ref{thm:goldenjoin}.
Two or more sixes in $J$ are impossible.
They must be rational since an imaginary
pair of discriminant $-3$ cannot be the only
nonreal pair. They need separate partners at
two. Indeed the proof of Lemma~\ref{lem:golden67}
for two rational sixes is unchanged. The pair
$H,H'$ is inert at three and at two, and the
moment inequality there is independent of the
other lengths. The row of length $k$ cannot
serve since its absolute shift is at most
$\sqrt{8/K}+1/K<1/6$. This leaves at most
one further position for the partners.
For distinct lengths in $J$ require
\[
         \left|\sum_{j\in J,\ 2\Vert j}(b_j-1)/j\right|
                              \le\sqrt{8/K}+1/K
\]
as above. No record remains. This proves the
theorem, and also $4x+q>19/10$ independently
of the size of $H$.
\hfill$\square$%

\section{A bound on the four rational codegrees at five}
\label{sec:goldenproduct}

\begin{theorem}\label{thm:goldenproduct}
Suppose a simple commutative rank-eight Grothendieck
ring with $K=\Q(\sqrt5)$ and $N(D)$ even has a
spherical realization. Each rational formal codegree is less
than $10^6$.
\end{theorem}

Work in a positive conjugate. By
Theorem~\ref{thm:goldenfinite} there are four
rational formal codegrees $f\le g\le h\le k$.
Suppose $k\ge K=10^6$. We combine the bounds
$h<400$, $H<4000$ with the calculation on a
three-dimensional space of Section~\ref{sec:pumidproduct}.
In six configurations the translated vacuum
gives a congruence for the norm of a dimension
with zero constant term on the plane.

\subsection{Three lengths and a moving pair}

Continue the notation of Section~\ref{sec:goldenhead},
in particular $J=(f,g,h)$ and $x,q,M,U$.
Set
\[
   y=x-w,\qquad d=q-t,\qquad
   p=\min\{1/K,\,2/(K^2(y-1/K))\},
\]
omitting the second argument for $y\le1/K$.
Thus $s=y-1/k$, $1/D\le p$ by $N(D)\ge k^2$.
Before inserting the three lengths require
\[
  19/10<4x+q\le B
    =4w+t+\sqrt{(9-(4\alpha+e)^2)/5}+.007 .
\]
Here the lower bound was proved in
Theorem~\ref{thm:goldenhead} and
$12/K+\sqrt{40/K}<.007$.
For $(m,a)=(1,3)$ bound the radical also
by $\sqrt{4/5}$ as there.
Since $t^2\le8w$, this implies $w>1/40$.
Use $x\ge7/20$ and require
\begin{gather*}
 5\max\{0,x-w-1/K\}^2+\alpha^2\le1+20/K^2,\qquad
 q\ge1-\sqrt{3(1-t^2)/2},\\
 |q-t|\le\sqrt{(1-e^2)/5}+.007 .
\end{gather*}
In particular the first inequality with $x=7/20$
and the lower bound on $q$ together with $4x+q\le B$
give $x<.688$ on the finite list of supplements.

On the three lengths use the tests of
Theorem~\ref{thm:goldenhead}, including the
restrictions on sixes, and require $y>0$,
$M\ge r$ and
\begin{align*}
 d^2&\le y(M-r),\qquad
 \max\{0,|d|-\sqrt{(M-r)/K}\}^2+t^2+U\le1,\\
 |iy+d|&\le\sqrt{(C^2-(i\alpha+e)^2)/5}
            +i(1/K+2p)+\sqrt{(M-r)(1/K+4p)} .
\end{align*}
These are again Cauchy--Schwarz for the
remaining three rows. For $2\mid a$, $3\nmid m$
use \eqref{eq:goldenheadsplit} with $s_0=y$,
$L=1/K$, $P_0=p$, and require $|q-x|<.003$
by adding the block equations. This last
condition permits the preliminary test
$|2x-w-t\pm(e+\alpha)/\sqrt5|<.006$
for some sign, using $p\le1/K$.

If five occurs, Lemma~\ref{lem:goldensource}
gives source entry three. As at the start of
the proof of Theorem~\ref{thm:goldenjoin},
\eqref{eq:goldratios} therefore holds even
in the absence of a four. Test this equation
with $y-1/K-2p\le\delta\le y$ by the interval
calculation of Section~\ref{sec:goldenprefix}.
The file \rankfile{checks/goldenframes.py}{\nolinkurl{checks/goldenframes.py}} gives
$1573$ records. All have $a$ odd or $3\mid m$.

\paragraph{The nine records with a five.}
Here are $(J,m,a)$, omitting the indicators.
\[
\begin{array}{c|rr|r}
 J&m&a&\#\\\hline
 4,5,5&3&8&5\\
 4,5,5&6&120&1\\
 4,5,8&6&80&2\\
 5,5,10&6&60&1
\end{array}
\]
In the last three lines $v_5(H)=1$.
Hence both $H$-entries of $\beta$ are nonzero.
Indeed by the principal central congruence on
the source each is congruent to the number of
fives times $D/H$ or $D/H'$ at five.
With two fives this contradicts
Theorem~\ref{thm:pufives}, since these entries
are equal. With one five they must both be $-1$,
and the remaining $2$ must be at $k$.
But \eqref{eq:pufivepairing} then gives
$s-w+2/k=1/5$, whereas $s=1/5-1/k$ and $w=9/40$.

On the first line the $H$-entries vanish since
$v_5(H)=1/2$, leaving at most one more possible
nonzero entry, at $k$. Thus there are none.
We have $s=1/10-1/k$. The sum of ratios in
\eqref{eq:goldratios} is strictly between $.44$
and $.45$. Each nonzero ratio has absolute
value one or belongs in absolute value to
$[1/3,1/2]$, by the recurrences. One term
must therefore be zero. Lemma~\ref{lem:puhighunits}
gives $D-10\mid40$, but
\[
           N(D-10)=k_D^2(1-10s)+100>1600 .
\]
Here $n$ is even and $k\mid k_D$.

\subsection{The five known rows}

The only triple repetition left is eight,
where a cubic field is excluded by the different.
Use the rational and quadratic orbits of
Section~\ref{sec:goldenlast}, with $W_0$ the
list of pairs $(g_i,d_i)$ of length and signed
discriminant, using $d_i=1$ for rational characters.
Use the antisymmetric determinant there and the
full determinant
\[
 k=Ct_0^2,\qquad C=\operatorname{sf}\left(
 B_n B_m\prod_{j\in J}j\prod_{(g_i,d_i)\in W_0}|d_i|\right).
\]
Use either parity for $n$ subject to the following
conditions.
\begin{itemize}
\item For $5\mid a$ and $m$ odd the $H$-mass
is nonintegral at five on the remaining list.
Its residue on the translated vacuum $W$ is
$-1$, so $n$ must be odd.
\item At $p=3,7$ the order of $u$ is four or
eight respectively. If $p\mid a$ require equal
parities of $m,n$. If $p\nmid a$ but $p$ divides
a length in $J$ or $C$, require $n$ even.
Indeed the pair with odd index would otherwise
have distinct residues of full order on $W$ and
no partners.
\item At an odd inert prime of $\Q(\sqrt5)$
where all divisible lengths in $J$ have rational
rows, pair the rows of valuation one with
opposite leading reciprocal weights, allowing
the final row to participate if $p\mid C$.
The moving pairs are inert and cannot supply
the required totally ramified partner.
\end{itemize}
There are $867$ records including the fields
and parity of $n$. No even quadratic static
orbit splits at two.

Separate the indicator evaluations as in
Section~\ref{sec:goldcolumns}. Use the same
dyadic block tests, with both moving pairs
inert. On a union of blocks under Frobenius
not containing $D$, the mass is integral at two
and the total indicator shift vanishes.
Thus if it contains the final row with $k$
even, the remaining mass and shift both have
valuation $-v_2(k)$, and the remaining shift
has absolute value less than $.003$.
We have $3\mid n$, since otherwise the
Perron pair has distinct residues on $W$
without partners. Hence $2\Vert C_n$ and
we may take the same ranges for $v_2(k)$
and $v_2(k_D)$ as in Section~\ref{sec:pusilverlong},
with $s_0=y$.

If a four $A$ has evaluation two, its dyadic
block must contain $P,P'$ by the sums and
norm of $F=2\pi Ve_A$. In fact on induction
$F=p_0=e_P+e_{P'}$. Otherwise two further
opposite signs give $s+1/i-1/j=1/2$ as in
Section~\ref{sec:goldenjoin}, at static
positions $i,j$. We have $y<1/2$ and
$\operatorname{lcm}(2,f,g,h,a)<K/2$ on these
records, excluding $i=k$ by size and the
other cases by denominators. Also
$2s+Q_D\le2y+d+.003<1$ on the list.
If $v_2(D)>2$ we thus have
$R|_{\mathcal I}=p_0+2e_A$ for $R=4\pi Se_A$
by the first argument of Lemma~\ref{lem:twelvecost}.
Indeed $l=R_A$ is positive even and
$4l\le\|R\|^2=2l+\|F\|^2\le 2l+4$
by \eqref{eq:pucommongram}. Hence $l=2$
and the pairing $R^tF=4$ requires both
remaining squares of $R$ outside induction.
Thus no other codegree besides $D,D'$ has
maximal dyadic valuation.

This leaves $491$ records with the partitions
and valuations. Construct the three static
rows as in Section~\ref{sec:goldenlast}.
Write $\phi^{-\lfloor m/2\rfloor}\chi_H=X+Y\phi$.
For $m$ odd take $X,Y$ orthogonal of squared
lengths $a,a$. For $m$ even take $2X+Y,Y$
orthogonal of squared lengths $2a,2a/5$ with
equal parities. Use the prescribed initial
coordinates, test a common indicator vector
and require the image lattice on the five
rows to be a ring. This gives $1287$ records.
Comparing the actual dyadic residues gives
$385$, with $155$ distinct orthogonal frames.

\subsection{Bounding the index}

Use Section~\ref{sec:pumidproduct}, writing $x$
now for $y=g_0/b$ in lowest terms, $z$ for
the final row, $P$ for the projection and
$R^2=N(D)/k^2$. In particular
\[
   R^2=B_n(k_D/k)^2,\qquad T_n+2=R^2(xk-1)^2.
\]
For the representatives $I$ there we have
\[
 |I|\ge3,\qquad .1\le x\le.34,\qquad
 .032<|H_i|<2.17,\quad B_i\le4900 .
\]
Consequently $d_i\ge.75R\sqrt{kJ_i}$ and
$|d_i'-H_i|<.011$. Indeed $\sqrt{kJ_i}\ge100/7$,
the additive term in $d_i$ has modulus less
than $2.19$ and
\[
 \frac{\sqrt k+2.17}{xk-1}+
             \frac{k}{(xk-1)\sqrt{u^n}}<.011 .
\]
This gives \eqref{eq:pumidlower}.

\paragraph{Independent directions.}
For each possible minimizing direction use
any subset $I_0\subset I$ with $r=|I_0|\ge3$
and $r+l>4$, where $l$ counts directions
in $I_0$ independent of the minimizing one.
Writing $Z$ for the same product constant
on this subset we have
\[
       k^{r+l-4}\le Z^2,\qquad
       T_n^{r-2}\le Z^2k^{r-l}x^{2r-4},
\]
using just $R\ge1$. In $144$ frames this gives
$k<10^{23}$ and $T_n<10^{45}$.

\paragraph{Parallel directions.}
In the eleven other frames all the linear
parts indexed by $I$ are parallel. From the
unit coefficient of $W^2-1$ we have
\begin{equation}\label{eq:goldenproductW}
 (x-1/k)(T_n-2)+w(T_m-2)\in\Z,\qquad
               k\mid M(R^2-4),\quad M=\operatorname{lcm}(a,b^2).
\end{equation}
Indeed first $k\mid\operatorname{lcm}(a,b)(T_n-2)$,
then use $T_n+2=R^2(xk-1)^2$.
We have $M\le19600$. Thus $R^2<4$ is
impossible. Equality requires $n$ even and
the only such record has $x=19/56$, $C=35$.
Then $g_0 k-2b$ has square class $5Cg_0$
as in Section~\ref{sec:pumidproduct}. The prime
$19$ makes this impossible. We can therefore use
\[
                          k\le MR^2 .
\]
In five frames $|I|=4$. The product gives
$R^2\le Z$ with $A_i=1/B_i$ and $I_0=I$.
Hence $k<10^{11}$ and $T_n<10^{30}$.

\paragraph{Three representatives.}
In the remaining six frames $|I|=3$,
$x>.21$ and there is a nonunit position
$j$ with $H_j=0$, $p=P_{jj}=1$ or $1/2$
and $G_{ij}=0$ for all $i\in I$.
The two perpendicular directions in the plane
give
\[
 J_i=G_{ii}z_j^2/p\quad(i\in I),\qquad
 J_j=x((k-1/x)p-z_j^2).
\]
In particular $z_j$ is a nonzero integer.
With $E$ clearing the common divisors on $I$,
put
\[
         Z=E^2\prod_{i\in I}\frac{3\sqrt p}{|H_i|\sqrt{G_{ii}}}.
\]
By \eqref{eq:pumidlower},
\[
            R|z_j|^3\le Z\sqrt k,\qquad
                         T_n\le Z^2 k^3x^2 .
\]
In these six frames $A=\operatorname{lcm}(a,b,2)\le140$
and $Z<6.21\cdot10^7$. Write $c=z_j$,
$T=\Tr(d_j)$ and $B=N(d_j)$. Since $P_{0j}=0$,
\[
  \Tr(d_j/D)=-c/k,\qquad
  \Tr(d_j^2/D)=p-c^2/k .
\]
In the unit coefficient of $(W-1)X_j$ the
dimension pair contributes
\[
    \Tr(d_j/D')-\Tr(d_j/D)=sT+2c/k
                             =xT-(T-2c)/k .
\]
The static terms vanish and $a$ clears the
supplementary term since $a/H$ belongs to the
inverse different. Thus $k\mid A(T-2c)$.
Using $d_j^2=T d_j-B$ and $s=x-1/k$ gives
\[
      B-c^2=k(p+xB)+c(T-2c),\qquad k\mid A(B-c^2).
\]
Suppose $k\ge10^{22}$. Then $R\ge\sqrt{k/M}>7\cdot10^8$,
$|c|^3\le Z\sqrt M$, hence $1\le|c|<2100$.
Now $.1k<J_j<.34k$, so the two roots of
Section~\ref{sec:pumidproduct} give
\[
 .25Rk<d_j<.6Rk,\qquad 2|c|/k<|d'_j|<5|c|/k.
\]
Indeed $\sqrt{kJ_j/u^n}<10^{-8}$ by
$\sqrt{u^n}+1/\sqrt{u^n}=R(xk-1)$. The numerator
of $d'_j$ is $-c-\sqrt{kJ_j/u^n}$.
Consequently $c^2<|B|<3R|c|$. Hence
$0<|B-c^2|<4R|c|$, so
$k<4AR|c|\le4AZ\sqrt k$, a contradiction.
Thus $k<10^{22}$ and $T_n<10^{81}$ in all six frames.

\paragraph{The divisor test.}
Apply $k<10^{23}$ and $T_n<10^{81}$ uniformly.
There are $43$ lists $(J,m,a,n\bmod2,C)$.
For $3\mid n$, $m<n\le192$, require
\[
         g_0 k-b\mid b C_n,\qquad k=Ct_0^2.
\]
These follow from $C_n=(k_D/k)(xk-1)$.
The next possible index is too large.
No choice remains in
\rankfile{checks/goldenproduct.py}{\nolinkurl{checks/goldenproduct.py}}.
This proves Theorem~\ref{thm:goldenproduct}.
\hfill$\square$%

\section{Fibonacci divisors in the presence of a five}
\label{sec:goldenfivebound}

\begin{theorem}\label{thm:goldenfivebound}
Under the hypotheses of Theorem~\ref{thm:goldenproduct},
if one rational formal codegree equals five, then
$H<10^8$.
\end{theorem}

The two-unit calculation of
Section~\ref{sec:golddivisor} becomes particularly
short when the second moving index is odd. The
orders of $u=\phi^2$ at odd prime divisors of
$L_n$ and $L_{n\pm m}$ then have different
parities. We shall apply the primitive divisor
theorem to the \emph{numerator} $F_n$ in the
formula for $k_D$.

\subsection{A common calculation on four lengths}

Suppose $D>H\ge N=10^8$. For the moment we
allow also the case with no five. For the four
static lengths $f=(f_1,f_2,f_3,f_4)$ use
\[
 z_i=b_i/f_i,\quad x=s+w=1-\sum_i1/f_i,\qquad
 d=Q_D,\quad e=Q_H,\quad Q=d+e=1-\sum_i z_i .
\]
Use means at equal lengths. With $\eta=.000801$
we require
\begin{equation}\label{eq:goldenwindow}
\begin{gathered}
 Q^2/2+2\sum z_i^2\le1,\qquad
 Q^2/x+\sum f_i z_i^2\le8,\qquad
 s^2+w^2\le1/5+8/N,\\
 |jx+Q|\le C\sqrt{2/5}+\eta,\qquad
              (j,C)=(0,1),(2,2),(4,3).
\end{gathered}
\end{equation}
Indeed the error in summing the two differences
is at most $16/N+8/\sqrt N$ by Parseval. Thus
$x<.579$ and $f_1\le9$, $f_2\le18$.
As in Lemma~\ref{lem:goldcut},
\[
        (4+b_1)/f_1+(4+b_2)/f_2\le 5/2.
\]
This still holds with a five, by
Theorem~\ref{thm:goldenjoin} at four and
$z_2\le1/\sqrt2$ at $f_2\ge6$.
Thus $f_3\le120$ since otherwise
$5-3\sqrt{2/5}-\eta\le5/2+2(4/121+\sqrt{8/121})$.

For $f_4>1024$ use the first three lengths
and means as in Lemma~\ref{lem:goldcut},
retaining the error $\eta$ and allowing
equality in the first sum of squares.
There is one record with a five, at $4,5,6$,
and fifteen without. For $4,6,6$ the sixes
are rational by the antisymmetric determinant
and cannot both obtain a partner at three.
In each of the other records the three lengths
are distinct, and
\[
       \left|\sum_{i\le3,\ 2\Vert f_i}(b_i-1)/f_i\right|
                           >1/1024+\sqrt{8/1024}.
\]
This is impossible by the dyadic block identity
since both pairs are inert at two.

Apply \eqref{eq:goldenwindow} and the field
tests of Section~\ref{sec:goldstatic}, including
\eqref{eq:goldstaticdet}, with $f_4\le1024$.
The same six possible lengths of multiplicity
at least three suffice, by testing the last
three equal. If five occurs, require two fives
to be conjugate, no length divisible by $25$,
and zero evaluation at a four.
Here is the result of \rankfile{checks/goldenwindow.py}{\nolinkurl{checks/goldenwindow.py}}.
\[
 \begin{array}{l|rr}
          &\text{lists of lengths}&\text{with fields and means}\\\hline
 \text{with five}&165&994\\
 \text{without five}&226&2943
 \end{array}
\]

\subsection{The other entries in the five-column}

We now assume a five occurs, so that $n$ is
even and $v_5(k_D)=1$. Use $\beta$ and the
source size $r$ of Theorem~\ref{thm:pufives}.
By Lemma~\ref{lem:goldensource} the source
entry is three.
The nonzero entries on induction are exactly
the positions at valuation one, and at length
$g$ they satisfy $\beta_g g/5\equiv3$.
Use \eqref{eq:goldstaticdet} with the indicated
fields to determine the parity of $m$.

If $m$ is even then $5\mid a$, so the two
$H$-entries are equal and nonzero.
Thus $r=1$ and both entries are $-1$.
There must be a unique further multiple $g$
of five, with $g/5\equiv4\bmod5$.
As before \eqref{eq:pufivepairing} gives
$s-w+2/g=1/5$. On the list this gives
\[
                s=11/45,\ 43/160,\ 67/240,\ 3/10 .
\]
At each value the interval of radius $10^{-6}$
about $2\sqrt5\,s$ misses the sum of ratios in
\eqref{eq:goldratios}, although $D\ge N$.

Suppose $m$ odd. The $H$-entries vanish, since
$v_5(H)=1/2$. Suppose a further static length is divisible by five.
For $r=1$ all three remaining static lengths must then
be multiples of five. For $r=2$ both remaining lengths
must be multiples of five, with quotients congruent
to one and four modulo five. Neither pattern occurs
on the list. There remain $84$ lists of lengths.
Write $x=g/b$ in lowest terms. We use only
the following information until the final test:
\[
 \begin{gathered}
  \text{every prime of the four lengths is in }
                  \{2,3,5,7,11,13,17\},\\
                   v_{11}(b)\le2,\qquad 5\Vert b .
 \end{gathered}
\]
At $3,7$ the element $u$ has order four and
eight respectively. Thus neither prime divides
$a$, since the two $H$-positions would have
distinct residues of full order and no partners.

\subsection{Divisors and orders}

Write $q=k_D/a\in\Z$, so $5\Vert q$,
and let $i,j$ be the signed indices in
\eqref{eq:goldratios}, $t=i+j$. The addition
formulas give
\begin{equation}\label{eq:goldindices}
       k_D=\frac{5F_n L_i L_j}{F_t},\qquad
       x k_D=L_n+qF_m,\qquad q\mid b L_n .
\end{equation}
Indeed $2\sqrt5\,\delta=10F_n/k_D$ and the
sum in \eqref{eq:goldratios} is $2F_t/(L_iL_j)$.
In particular $t\ne0$. The unit coefficient
of $W^2-1$ gives
\[
 (L_n/k_D)(T_n-2)+(F_m/a)(T_m-2)\in\Z .
\]
Subtract $x(T_m-2)$ or $x(T_n-2)$ and clear
denominators to get
\begin{equation}\label{eq:goldorders}
 k_D\mid b L_n(T_n-T_m),\qquad
           a\mid b F_m(T_n-T_m).
\end{equation}

Here are the order tests used at odd primes
$p\ne5$, in a residue field containing $\phi$.
A divisor of $L_h$ has $u^h=(-1)^{h+1}$, and a
divisor of $F_h$ has $u^h=(-1)^h$.
In particular a prime of an even-index Lucas
number gives order divisible by four, a prime
of an odd-index Lucas number gives odd order,
and a prime of $F_m$ gives order twice an odd
number. Also $T_n\equiv T_m$ gives
$u^{n+m}=1$ or $u^{n-m}=1$, hence odd order.
The orders of $u$ at $11,13,17$ are $5,14,18$.
Thus \emph{no odd prime of any even-index Lucas
number divides $a$}, by \eqref{eq:goldorders}
and the exclusions at three and seven. Five
never divides a Lucas number.

Suppose $n>72$. We use Carmichael's theorem
\cite[Theorem~1]{Yabuta}. For $h>12$ there is
a prime of $F_h$ dividing no earlier positive-index
Fibonacci number. For $h>18$ such a prime lies
outside the displayed set and $-u$ has order
exactly $h$ there by the Fibonacci formula.
If $4\mid n$, take $h=n$. If $2\Vert n$, take
$h=n/2$. In both cases $u$ has order $n$,
so the prime cannot divide $k_D$ by
\eqref{eq:goldorders}. But it divides $F_n$.
Thus \eqref{eq:goldindices} implies
\begin{equation}\label{eq:goldt}
        n\mid t\quad(4\mid n),\qquad
        n/2\mid t\quad(2\Vert n).
\end{equation}

\paragraph{Equal parities.}
In this case $n\mid t$ and $k_D\mid5L_iL_j$.
If both indices are even, $a$ has no odd
prime divisor, so $a\le4$ by the Lucas
recurrence modulo eight. This contradicts
$H\ge N$ since $F_m<a$.
If both are odd, none of $3,7,13,17$ divides
$k_D$ and hence none divides a length. As odd
primes of $L_i L_j$ cannot divide $L_n$ we get
\[
            q=5\cdot2^v 11^l,\qquad
             0\le v\le4,\quad 0\le l\le v_{11}(b).
\]
Put $h=n-m$. From \eqref{eq:goldindices}
we have
\[
 \left|2\sqrt5\,\delta-
       \frac{2\sqrt5\,x}{1+q\phi^{-h}/\sqrt5}\right|<10^{-7}.
\]
Indeed $|F_m/L_n-\phi^{-h}/\sqrt5|\le\phi^{-n}$,
$q\le9680$ and $s-\delta=2s/(1+u^n)$.
At $h>79$ we may use $2\sqrt5\,x$ with
the same error. Check the odd $h\le79$ and
this last center, allowing $l\le2$ whenever
eleven divides any length. In every case even
the interval of radius $10^{-6}$ misses
\eqref{eq:goldratios}.

\paragraph{Opposite parities.}
Take $i$ even, $j$ odd. By \eqref{eq:goldt},
$n=2c$ with $c$ odd and $c\mid t$. The primitive
prime at $2c$ has $u$ of order $c$ and cannot
divide $F_t$ since $t$ is odd. It divides
$k_D$ and does not divide $L_n$. Thus
$c\mid n\pm m$ by \eqref{eq:goldorders},
forcing $m=c$.

Use $F_n=F_c L_c$. Now $k_D\mid5L_c L_i L_j$,
and the odd parts of both $L_c$ and $L_i$
divide $k_D$, since neither has an odd prime
in common with $F_t$. Denote positive odd part
by a subscript $\mathrm{o}$.
As $(L_i)_{\mathrm{o}}$ is prime to $a$,
it divides $q$. Arguing with $L_c L_j$ as
in the odd case gives
\[
             q=5\cdot2^v11^l (L_i)_{\mathrm{o}},
                      \qquad 0\le v\le5,\quad 0\le l\le2 .
\]
If $|i|>10$, the primitive prime at $2|i|$
gives $u$ of order $2|i|$. It divides $k_D$,
so must divide $L_n$ by \eqref{eq:goldorders}.
Thus $n/|i|$ is an odd integer.

Let $M=(L_c)_{\mathrm{o}}/\gcd((L_c)_{\mathrm{o}},121)$.
The only possible common prime of $(L_c)_{\mathrm{o}}$
and $b$ is eleven by the order tests, and
$v_{11}(b)\le2$. Hence $M$ divides the integer
$x k_D$. Modulo $M$ we have
\[
     q F_c\equiv-L_n\equiv-2,\qquad
               5 F_c^2=L_c^2+4,\qquad
                 2q+5F_c\equiv0,\quad q^2\equiv5.
\]
For $37\le c\le144$ odd, the $7722$ choices
of $c,|i|,v,l$ all fail
$L_c\mid484(2q+5F_c)$.
For $c>144$, if $|i|<n$ then $|i|\le2c/3$,
whence $q/L_c<40000\phi^{-c/3}<.000004$.
Thus $484(2q+5F_c)/L_c$ lies strictly between
$1082.25$ and $1082.27$, since
$5F_c/L_c=\sqrt5(1+2/(\phi^{2c}-1))$.
Finally, if $|i|=n$ then $L_n\equiv2\bmod M$
and $v_2(L_n)\le1$. Consequently $q$ is congruent
to a positive integer at most $38720$, whose
square cannot be five modulo $M\ge L_c/484$.

\subsection{The short indices}

For even $n\le72$ take $q/5$ a divisor of
$bL_n/5$ prime to five, and $m<n$ odd.
Use \eqref{eq:goldindices} to set
\[
 a=(b L_n/q+bF_m)/g,\qquad a>F_m,\qquad
                     a(T_m+2)\ge N F_m .
\]
Require $a$ integral and prime to $3,5,7$,
and all four lengths dividing $a q$.
Of $12706$ trials in \rankfile{checks/goldenfivebound.py}{\nolinkurl{checks/goldenfivebound.py}}
just two give an integral unit coefficient
of $W^2-1$:
\[
 \begin{array}{c|rr|rr}
   f& n&m&q&a\\\hline
   5,5,22,22&54&19&1001558430&8591\\
   5,8,12,12&48&21&36531345&22112
 \end{array}
\]
Both values of $10F_n/(a q)$ fail the ratio test.
This proves Theorem~\ref{thm:goldenfivebound}.
\hfill$\square$%

\section{Two large pairs without a five}
\label{sec:goldenplain}

\begin{theorem}\label{thm:goldenplain}
In the setting of Theorem~\ref{thm:goldenproduct},
$H<10^8$, whether or not a five occurs.
\end{theorem}

By Theorem~\ref{thm:goldenfivebound} take the
$2943$ records without a five from
\eqref{eq:goldenwindow}, still assuming
$D>H\ge N=10^8$.

\subsection{The finite column calculation}

We give the changes to Sections~\ref{sec:goldstatic}
and~\ref{sec:goldcolumns}. Set $\lambda=.0016$.
In the difference estimates use
\[
    (js+d)^2+(jw+e)^2\le C^2/5+\lambda,\qquad
           (j,C)=(0,1),(2,2),(4,3).
\]
Indeed the Euclidean error before squaring is at
most $8\sqrt2/N+2\sqrt{8/N}$. The same allowance
works if further coordinates are retained without
alteration.

The cases with at most two static orbits are
exactly as in Section~\ref{sec:goldstatic}.
In particular the mean is still $5/2$ for
four eights, and the exclusions there are exact.
Reserve the cubic case of $4,9,9,9$.
For the others use the blocks and valuations
of Section~\ref{sec:goldcolumns}. Use the two
columns $U=4Se_A$, $Y=2Ve_A$ at a four $A$,
recording only their induction entries.
Keep the actual $s,d$ in the pairings where
the first moment or the norm of $Y$ is exhausted.
The projection onto $s,d$ is the one in
Section~\ref{sec:threefixed} with the above
allowances and $s^2+w^2\le1/5+8/N$.
As in Section~\ref{sec:pusilverbound}, omit
the image test which used unbounded denominators.
In \rankfile{checks/goldenplain.py}{\nolinkurl{checks/goldenplain.py}} we get
\[
\begin{array}{l|rr}
  &\text{lists with fields}&\text{records}\\\hline
  \text{separate evaluations}&248&2848\\
  \text{partners at three and seven}&206&1277\\
  \text{dyadic blocks}&69&869\\
  \text{valuations}&68&618\\
  \text{four-column}&20&237
\end{array}
\]
At the fourth stage every list has a four.
The nonrational choices remaining after the
last step have $(f_i,\Delta)=(12,8),(12,-3)$
or $(10,5)$. The twelves over the field of
discriminant eight still share the four-block,
and the twelves of discriminant $-3$ still
have odd mean. This excludes both by
Section~\ref{sec:goldcolumns}.

At the tens $H$ must still have dyadic
valuation one and pair with one of the tens,
say $J$. Write the two evaluations as
$b\pm k\sqrt5$. For $|k|=1$ the difference
projection is exhausted, so $y_H=y_{H'}$
and both have modulus less than $.0003$.
But $y_{J'}=1/10+1/H-y_{H'}$, which is
impossible for $(b\pm\sqrt5)/10$.
Thus $k=0$ and $b$ is even. The block identity gives
\[
 y_H=1/H'-(b-1)/10,\qquad
                e=w-2(b-1)/10.
\]
Hence each of $w,e,s,d$ differs by at most
$.0003$ from its value calculated with
$w=(b-1)/10$. Allowing these errors in the
sum projection and the two difference estimates
at $j=0,4$ still excludes every record.

For rational characters append the auxiliary
columns as in Section~\ref{sec:goldcolumns},
again omitting the image test. The result is
\[
\begin{array}{c|c|c|r}
 f&b&v_2(D)&\#\\\hline
 4,8,8,16&0,2,2,6&5&6\\
 4,8,8,16&2,0,0,8&5&54\\
 4,9,9,9&2,1,1,1&\ge3&4\\
 4,9,9,16&2,1,1,4&\ge3&7\\
 4,9,9,20&2,1,1,6&2&6\\
 4,9,9,36&2,1,1,14&2&2
\end{array}
\]

\subsection{The two eights}

On both lines with two eights all positions
are congruent at two. On the first line
one of the eights satisfies \eqref{eq:goldaux8}.
The contradiction by second rotation in
Section~\ref{sec:goldend} applies without change.

On the second line $Vp=e_A+e_G$, with
$p=e_P+e_{P'}$ and $G$ the sixteen, by equality
in the sum projection. Thus $d=e=0$. Applying
$S$ and reading the vacuum gives
\[
               s=5/16,\qquad w=1/8 .
\]
Since $5\mid C_n$, $n$ is odd. The determinant
makes $m$ odd also. Now
$\chi_D(\nu)=j\phi^n$ and $\chi_H(\nu)=l\phi^m$
for integers $j,l$. Indeed each evaluation divided
by its codegree has trace zero, and dividing
the evaluation by the corresponding unit gives
a rational algebraic integer. All simples are
self-dual, so Parseval gives
\[
        8=1+4+(5/16)j^2+(1/8)l^2 .
\]
The equation $5j^2+2l^2=48$ has no integer
solution.

\subsection{The nines}

On the last two lines with last length $g=20,36$
the restriction of $Y$ is $p+e_A-e_G$, with $G$
the last label. Thus $s=1/4+1/g$. At twenty
this gives $s=3/10$, $w=8/45$. Since
$3\mid C_n$, $n$ is even by the Fibonacci
recurrence modulo three. The determinant makes
$m$ odd. But $8\mid C_m=F_m$ is impossible.
At thirty-six we have $s=5/18$, $w=2/9$, so
$n,m$ are both odd by the same argument as
for the two eights. Here the column calculation
gives $v_2(a)=1$. This requires $4\mid F_m$,
again impossible.

On the other two lines containing a nine
we have \eqref{eq:goldaux4}. Include also the
cubic case of $4,9,9,9$. Indeed for the cubic
the four-evaluation is two and the nines are
isolated at two. Thus $Y$ restricts to $p$,
the entry $U_A$ is even by the sum, and
$2s+d<1$ by the estimate at $j=2$. The first
assertion of Lemma~\ref{lem:twelvecost} gives
the same restriction of $U$.

Use \eqref{eq:twolifts} and write $z_1,z_2$
for the signed vacuum entries on the two new
axes $L,M$ there. Then
\[
 z_1+z_2=1/2-s,\qquad
             \varepsilon_L S_{i,L}+\varepsilon_M S_{i,M}=-2/9
\]
at a nine $i$, by the fixed vector. The reciprocals
of $z_1,z_2$ are integral with dyadic valuation
$v_2(D)\ge3$ by principal parity. At least one
has valuation at least two at three by the
second equation and central character integrality.
Since three is inert, in the conjugate case
both have this property.

In the projection of Section~\ref{sec:goldend}
write $B=0$ for rational entries, $B=z_1-z_2$
for conjugate entries. The same argument, now
with the two errors before squaring, gives
\[
  16\big((2s-x)^2/2+B^2\big)
       \le\left(\sqrt{1/5+\lambda-Q^2/2}
              +\sqrt{9/5+\lambda-(4x+Q)^2/2}\right)^2 .
\]
In the rational case $s\ge1/2-1/8-1/72$.
In the conjugate case $B^2\ge(1/2-s)^2-4/72^2$,
so the left member is at least
$8(1-x)^2/3-64/72^2$. Both bounds contradict
the inequality at $(x,Q)=(5/12,1/6),(67/144,1/36)$.
This proves Theorem~\ref{thm:goldenplain}.
\hfill$\square$%

\section{Completion of the spherical quadratic classification}
\label{sec:goldenend}

\begin{theorem}\label{thm:goldenend}
There is no simple commutative rank-eight Grothendieck
ring with $K=\Q(\sqrt5)$ and $N(D)$ even admitting
a spherical realization.
\end{theorem}

Work with a positive conjugate. By
Theorems~\ref{thm:goldenfinite}, \ref{thm:goldenproduct},
\ref{thm:goldenfivebound} and~\ref{thm:goldenplain},
there are four rational formal codegrees
\[
            f\le g\le h\le k<10^6,\qquad H<10^8 .
\]
We use $D=k_D P_n$, $H=aP_m$, $n>m$ as before.
Write $F=(f,g,h,k)$ and
\[
         x=1-\sum_{j\in F}1/j=s+w,\qquad
         s=C_n/k_D,\qquad w=C_m/a .
\]
We first shorten the list of lengths. For each
remaining list, the divisors of $C_n$ will recover
the possible scales $a$. The \rankfile{checks/goldenend.py}{computation} ends
with three spectra. One has the two fives of
Section~\ref{sec:goldenfinite}, at the same
global dimension. Both others violate dyadic
isolation at $H$.

\subsection{Two finite versions of the prefix estimate}

Use the proof up to and including the last record
of Section~\ref{sec:goldenhead}. Take lower bounds
$h_0,K$ on $h,k$, respectively, replacing $L$ there
by $1/h_0+1/K$ and keeping
$P_0=2/(K^2(1/10-L))$. In particular $D\ge1/P_0>10^5$
in the two applications, so Theorem~\ref{thm:goldenjoin}
applies. In each row the last five columns count the
records excluded by each successive test in
\rankfile{checks/goldenranges.py}{\nolinkurl{checks/goldenranges.py}}.
Each record is counted at its first exclusion.
\[
 \begin{array}{rr|r|rrrrr}
 h_0&K&\text{records}&
  \text{dyadic}&5&\text{valuation one}&(1,3)&(3,5)\\\hline
 2500&2500&45&13&7&13&11&1\\
 400&5000&71&22&10&19&19&1
 \end{array}
\]
Thus $h<2500$, and if $k\ge5000$ then $h<400$.

\paragraph{The range $5000\le k<10^6$.}
Suppose four and five both occur. We claim $D\ge10^5$.
If $D<10^5$, then $n$ is even by $v_5(D)=1$,
and $D\ge5000\phi^n$ gives $n\le6$, so $s\le18/5000$.
Thus $w>.346$ since $x=11/20-1/h-1/k$.
For $m=1,2$ we have $w\le1/3$, while at $m=3$
only $a=5$ would work, impossible by valuation at
five. At $m=4$ we have $a=20$ and $w=7/20$.
At $m=5$ we have $a=12,13,14$, with $12,14$
excluded at three and seven as in
Section~\ref{sec:goldenhead}. Neither $7/20$ nor
$5/13$ lies in $[x-18/5000,x)$ for any $h\ge5$.

We may therefore repeat the supplementary pair
calculation of Section~\ref{sec:goldenhead} with
$K=5000$ and $p_0=1/50000$. The $32$ preliminary
records all fail the same tests. Hence $H<50000$
and, writing $x_0=x+1/k$ and $q_0$ for the
corresponding sum before inserting $k$,
we have $4x_0+q_0>19/10$. Use the scalar tests of
Section~\ref{sec:goldenproduct} with the following
changes.
\[
\begin{array}{c|cc}
 &K=10^6&K=5000\\\hline
12/K+\sqrt{40/K}\ \text{bounded by}&.007&.093\\
2/K+\sqrt{8/K}\ \text{bounded by}&.003&.041\\
\text{lower bound for }w&1/40&1/60\\
\text{upper bound for }x_0&.688&.71
\end{array}
\]
The third line follows from
$4/60+\sqrt{8/60}+3/\sqrt5+.093<19/10$.
The last line is checked on the supplements
using the same two inequalities and the
additional dyadic test in the split case.
We obtain $3727$ records, or $1209$ distinct
$(f,g,h,m,a)$.

\paragraph{The range $k<5000$.}
Here $x\le.8$, and $x\le.7$ if $k\ge200$.
To see this, use
\begin{equation}\label{eq:goldenendmass}
         s^2+\rho_m w^2\le1/5+4/k^2,\qquad
                  \rho_m=(T_m-2)/(T_m+2).
\end{equation}
Indeed $k\mid k_D$ and $s^2-\delta^2=4/N(D)$.
For $k<20$ just sum the reciprocals. For
$k\ge20$ use $w\le1/3$ at $m=1$ and
$\rho_m\ge5/9$ elsewhere, with Cauchy--Schwarz.
For $k\ge200$ use $\rho_m\ge4/5$ at $m\ge3$.
At $m=2$ use $w\le3/10$, and at $m=1$, $a\ge4$
use $w\le1/4$.

It remains to treat $(m,a)=(1,3)$ at $k\ge200$.
If $x>.7$, then $s>11/30$ and $D\ge k^2s/2$.
At three the $H$-pair has distinct residues on
$W$ of order four, so we can use
Lemma~\ref{lem:goldthird}. It gives
\[
 Q_D\le 2/\sqrt5-4s+8/D+2\sqrt{8/D}<-1/2 .
\]
But $Q_H=1/3$ by odd scale, and hence the
sum projection requires
$Q_D^2+1/9+(2/3-Q_D)^2/2\le1$, a contradiction.

\subsection{The divisors of the reciprocal numerator}

For a list $G$ put
\[
 \mathcal D(G)=\left\{\operatorname{sf}\left(d\prod_{j\in G}j\right)
       :\ d\text{ squarefree},\
       d\mid\prod_{j\text{ repeated in }G}j\right\}.
\]
The last product uses each distinct repeated length
once. Here $\operatorname{sf}$ is the squarefree part.
We need $\operatorname{sf}(B_mB_n)\in\mathcal D(F)$
by the discriminant and different, since the two
quadratic factors contribute $5^2$ to the field
discriminant. Thus for $k>h$ take $k$ a square
times $d$ or $\operatorname{sf}(5d)$ for
$d\in\mathcal D((f,g,h))$. At $k=h$ allow
also the primes of $h$ as repeated primes.
On the long range this gives $616396$ suffix
tests including the choice of supplement.

On the short range take all $F$ with the bounds
on $x,h,k$, at most one four and two fives.
In generating the first three lengths exclude
multiples of $25$ if five has already occurred.
On the full list recheck the restrictions at five,
including $25\nmid k$ when five occurs. If an
odd inert prime divides just one of the four
lengths, its valuation there cannot be one.
Indeed such a position is rational, and at
valuation one its partner must be totally
ramified by the conductor. Neither moving
pair can serve. For four distinct lengths and
$p=2,3,7,13,17,23$ require the positions with
$p\Vert j$ to be even in number and, at odd $p$,
each to have another such position $i$ with
$p^2\mid i+j$, by the same argument.
Group the answers by
\[
             \ell=\operatorname{lcm}(F),\qquad M=\ell x .
\]

There is no need to loop over $10^8$ scales.
We have $T_m<H$ since $a>C_m$, and so $m\le19$.
For each $m$ write $b=a\alpha$, which is $L_m$
or $5F_m$ according to the parity of $m$.
Intersect $a\ge3$, $a>b$, $aM>\ell C_m$,
$aP_m<10^8$ with
\begin{equation}\label{eq:goldeninterval}
 (5M^2-\ell^2-20)a^2-10M\ell C_m a+
                       \ell^2(5C_m^2+b^2)\le0
\end{equation}
when the leading coefficient is positive.
This follows from \eqref{eq:goldenendmass} with
$\ell$ in place of $k$. We may stop at
$5M^2(T_m-2)>2T_m(\ell^2+20)$ by minimizing the
same form. Use $5\mid a$ at even $m$.

Write $d=(a,\ell)$, $L=\ell a/d$ and
\[
       U=Ls=(aM-\ell C_m)/d,\qquad W_0=Lw.
\]
Use $U\mid C_n$ and Lemma~\ref{lem:puplane}.
For the right endpoint $r$ of each interval
the following inequalities are checked before
using any table of divisors:
\[
 \ell r<4\cdot10^{13},\qquad
       ((rM-\ell C_m)^2(\ell r)^4+2(\ell r)^2)^2+2<T_{384}.
\]
On the long range check the same bounds directly
on $L$ and $(U^2L^4+2L^2)^2+2$. It suffices
to factor the $C_n$ through $n=383$.
The file \rankfile{checks/goldenspectrum.py}{\nolinkurl{checks/goldenspectrum.py}} proves
primality of the trial divisors and verifies
the full factorizations. There are $10371$
distinct divisors up to $4\cdot10^{13}$.
For each $d\mid\ell$ one can look up
\[
     U\equiv-(\ell/d)C_m\bmod M,\qquad
     a/d=(U+(\ell/d)C_m)/M
\]
and check the interval and gcd. This is just
the inverse of the direct loop used on short
intervals.

Finish with the unit calculation of
Section~\ref{sec:pumidmove}, including the four
congruences and the exact difference bound, with
$2\mid k_D$ by even norm. The short range yields
the following counts. We impose the discriminant
class with the actual parity of $n+m$ here.
\[
\begin{array}{l|r}
 \text{length lists before the local tests}&483563\\
 \text{after the local tests}&246035\\
 \text{pairs }(\ell,M)&214794\\
 \text{intervals with }m&1258023\\
 \text{scales after divisor lookup}&1926295\\
 \text{spectra}&6921
\end{array}
\]
The long range gives ten further spectra.

\subsection{The two planes and the products}

Use the progression of \eqref{eq:pufinitestep},
replacing $\prod f_i$ by $(N(H)/5)\prod_{j\in F}j$.
Indeed in the determinant argument on the orthogonal
complement include, besides the four static terms,
\[
     \Tr_{K/\Q}(\chi_H(X)\chi_H(Y)/\sqrt5).
\]
This form is integral on the projected vectors by
the inverse different. Its two eigenvalues on the
supplementary plane are $H/\sqrt5,-H'/\sqrt5$,
so its absolute determinant there is $N(H)/5$.
With the progression take the choices in
\eqref{eq:puplane}. Both signs of $u_i$ must occur,
since $\sum u_i^2>0$ and $\sum u_i\sqrt{h_i}=0$.

For $H>1000$ we may also require
\[
 4x+1-\sum_{j\in F,\ j\text{ odd}}1/j
     -\sqrt{8\sum_{j\in F,\ j\text{ even}}1/j}
       \le2.17 .
\]
Indeed the odd positions are isolated at two,
and we may use Parseval on the even ones.
As in \eqref{eq:goldenwindow} the bound on the
two sums together is
$3\sqrt{2/5}+16/H+8/\sqrt H<2.17$.
Join the positions as in Section~\ref{sec:pufinite},
requiring integrality of $LP$.
\[
\begin{array}{l|r}
 \text{spectra with an admissible progression}&3161\\
 \text{with both signs}&236\\
 \text{after the sum estimate}&214\\
 \text{with dimension lists}&106\\
 \text{dimension lists}&1932
\end{array}
\]

The only triples are at six or twelve. A cubic
would be cyclic with conductor a power of three
of exponent at least two. Already at conductor
nine the different has exponent four, whereas
the length has exponent three in the cubic.
There are no quadruples. Thus we can use the
rational and quadratic rows of
Section~\ref{sec:pusilverend}, with the static
field discriminants now required to satisfy
$\operatorname{sf}(|\Delta|\prod_{j\in F}j)
=\operatorname{sf}(B_mB_n)$. This gives $1470$
choices with dimensions and $346$ completions
to six rows. Write $H=A+B\phi$, $h_0=N(H)$.
For the supplementary row $t+\phi c$ the
last projection in that section gives
\[
        c_i c_j=h_0(wP^*_{ij}-p_i p_j)/5,\qquad
        t_i=(h_0p_i-(A-2B)c_i)/(2A+B).
\]
In \rankfile{checks/goldenend.py}{\nolinkurl{checks/goldenend.py}} the counts after
integrality of the rows and after nonnegative
integral multiplication are
\[
\begin{array}{r|rr}
 F&\text{frames}&\text{pass}\\\hline
 4,6,10,12&8&0\\
 4,6,20,30&4&0\\
 4,8,8,10&16&0\\
 4,12,12,12&4&0\\
 5,5,9,9&2&2\\
 5,5,12,60&4&0\\
 5,8,8,45&8&4\\
 6,6,12,12&8&0\\
 8,8,9,9&6&4
\end{array}
\]
All ten passing frames have $D=2520\phi^{12}$
and the same dimension vector, with rows of
coefficients on $1,\phi$ respectively
\[
 \begin{pmatrix}
 1&24&77&77&104&104&105&130\\
 0&42&126&126&168&168&168&210
 \end{pmatrix}.
\]
Permuting the equal columns gives four distinct
tables in total. We have left the congruence
$rD/5\equiv3$ at five out of this calculation.
It alone would have removed the row $5,8,8,45$.

\paragraph{Dyadic isolation.}
In both rows with two eights we have $H=45\phi^6$.
Its scale is odd. Hence $y_H=1/H'$ by
Section~\ref{sec:golden}. This would contribute
$H/(H')^2=\phi^{18}/45>8$ to the squared norm
of the indicator vector.

\paragraph{The two fives.}
In the remaining row $H=8\sqrt5\phi^3$.
The two fives are conjugate and there is no
further induction entry of valuation one at five
besides the Perron pair. Consequently the calculation
at the end of Section~\ref{sec:goldenfinite} applies
unchanged. Indeed the source is isolated away
from five, $S_5$ fixes the sum of the four
positions by Theorem~\ref{thm:pufives}, and
$2\sqrt5\,\delta=4/7$, $s=23/180$. Thus the
central character on the source sum again has
norm $-1008^2/153719$. This proves
Theorem~\ref{thm:goldenend}.
\hfill$\square$

\begin{corollary}\label{cor:quadraticspherical}
There are exactly nine simple commutative rank-eight
Grothendieck rings with quadratic dimension field and
a spherical realization. Each has a unitary model.
In the numbering of Table~\ref{tab:realized} they are
\[
 \begin{array}{c|l|l}
 c&\text{numbers}&\text{rings}\\\hline
 5&75,76&\mathcal L_{3,3},\mathcal L_9\\
 8&102,121,122,123&
   \mathcal S_1,\mathcal S_3,\mathcal S_4,\mathcal S_5\\
 13&124,128&\mathrm{Q2},\mathrm{Q4}\\
 53&77&\mathcal J_7
 \end{array}
\]
\end{corollary}
\begin{proof}
For odd norm use Theorem~\ref{thm:quadraticodd}.
A nonidentity line or a Fibonacci factor excludes
simplicity here, leaving Nos.~75--77. Their unitary
models are given by Theorems~\ref{thm:ngcenter}
and~\ref{thm:hidual}. In particular Nos.~75 and~76
have $D=45\phi^4$, $N(D)=2025$ and six rational
formal codegrees $5,5,9,9,9,9$ by
Theorem~\ref{thm:oneorbit}. This explains the norm
hypothesis in Theorems~\ref{thm:goldenfinite}
and~\ref{thm:goldenend}.

For even norm use Corollary~\ref{cor:pumid} and
Theorems~\ref{thm:goldenend}, \ref{thm:silverfourth},
\ref{thm:pudozenstatic} and~\ref{thm:thirteenorbit}.
At thirteen use Theorems~\ref{thm:q2} and~\ref{thm:q4}
for the realizations.
\end{proof}

\rankchapter{threeexact}{Signed orders and the first pairs at discriminant eight}{%
The signed order retains information lost by considering the
ordinary character table alone. We treat the higher
discriminants, then return to discriminant eight and separate
the cases by the number of moving pairs.}
\section{Exclusion of three in the two orders}
\label{sec:threeexact}

\begin{theorem}\label{thm:threeexact}
For a simple rank-eight Grothendieck ring with quadratic
dimension field, neither quotient order has a formal
codegree three.
\end{theorem}

\begin{proof}
Use the reductions and notation of Section~\ref{sec:threeup}.
They require no intervening classification results.

\paragraph{Split three.}
We have $s=1/h,t=1/g$, with $h,g\equiv3\bmod9$,
$g>h\ge12$, $D=h(1+u^n)$ and $E=g(1+u^e)$.
By \eqref{eq:threeexactres}, $\alpha\equiv1$ at both
places over three. Thus $\alpha'-\alpha\ge3\sqrt c$
and $g/h>3\sqrt c/2$.
The ordinary order is commutative by Lemma~\ref{lem:threefold}.
By Cauchy--Schwarz on its four remaining positions,
\[
       L_R\ge L(h)=3/h^2+2/9+(2/3-2/h)^2/2 .
\]
This is increasing for $h\ge12$. Substitution of
$L(12)=53/144$ in \eqref{eq:threeexactQ} gives $g<300$.
At $h\ge21$ we would have $g>113$ since $c\ge13$,
impossible in the same inequality at $L(21)$.
Thus $h=12$. By Corollary~\ref{li:threecols} we have
$g/h\in\Z$, congruent to one modulo three and hence
at most $22$.

Put $T=T_1$. Since $c\mid N(D)=144(T_n+2)$
by Proposition~\ref{li:conductor}, every odd prime of $c$
divides $T_n+2$. There is at least one such prime
since three splits. Modulo any such prime $T\equiv\pm2$
and $T_n\equiv-2$. Therefore $n$ is odd and $T\equiv-2$
at each of them. As $D/h\equiv-1$ above three by
\eqref{eq:threeexactres}, $u^n\equiv1$ there, hence
$u\equiv1$ there. Then $9\mid T-2$ since
$T-2=(u-1)^2/u$. In particular $u>10$ and $n\ge3$.
Also $B_1>1$ since each odd prime of $c$ divides
$T+2$ to odd order.

Put $q=k/k_D$ and $j=n-e$. Then
\[
 A=N(\alpha)=q^2B_e/B_1,\qquad
 \alpha'=\sqrt{Au^j}=\frac gh\frac{1+u^{-e}}{1+u^{-n}} .
\]
For odd $j$, $A$ is a multiple of $B_1$.
Hence $e=0$ is impossible, since $Au^j>2000$
whereas $\alpha'<44$. Thus $\alpha'<24.2$ and $j=1,2$.

If $j=1$ then $e$ is even. Write
\[
 G_n=C_n/C_1=u^{(1-n)/2}(1+u^n)/(1+u).
\]
This integer is coprime to $C_e$. Indeed at a common
prime $u^n=u^e=-1$ in residue, forcing $u=1$ and
characteristic two. But $G_n$ reduces to $n$ there.
As $g/h=qC_n/C_e$ is integral, $C_e$ divides $qC_1$.
Now $A<u$ by $\alpha<1$, so
\[
         T\le C_e\le qC_1<\sqrt{u(T+2)}=u+1 .
\]
This forces $qC_1=T$, impossible since
$A=T^2/(T+2)$ is integral.

If $j=2$ then $u<24.2$, so $T=11$ or $20$.
At $20$ three is inert. At $11$, $\alpha=q/u$
so $q\equiv1\bmod3$ and $q u<24.2$ give $q=1$.
For $e\ge3$ this gives $10.8<g/h<11$, impossible.
Thus $e=1$ and
\[
       (c,T,h,g,n,e,k_D,k)=(13,11,12,120,3,1,120,120).
\]
There can be no supplementary signed pair at index
two since $13$ would divide the square of its
multiplier dividing $120$.

We recall why index one alone cannot suffice here.
In the notation of \cite[\S12.2]{R7} the ordinary
Perron label restricts to an integral class on
the signed side with totally positive eigenvalues
$b\in K$, unit coefficient one, and contribution
$s>t$ from the signed dimension orbit. Static orbits
cost at least their reciprocal mass by AM--GM.
At index one, $C_1=1$ and $P_1=1+u$ generates
the different in discriminant thirteen. Thus
$\Tr_K(b/P_1)$ is a positive integer, so each such
pair costs at least $1/k_F=w_F$, also in repeated
pairs by grouping conjugates. This contradicts
the unit coefficient. The same argument applies in
discriminant twelve, where $C_1=1$ and $P_1$
divides the different.

\paragraph{A rational signed dimension.}
At ramification $e=0$, so $E$ is an integer.
It is even since $D\mid E$ and $N(D)$ is even
by Corollary~\ref{li:primeexp}. We have $8\le E<3000$
by the trace bound on dimensions and $t>1/1500$. Put $L=E/3\equiv4\bmod6$ by
\eqref{eq:threeexactres}. The exponents in
\eqref{eq:threeexactz} satisfy $a=b$ since $X=1$.
If $a=0$ then $k_1=2E/(E-6)$ is an integer and
$v_3(E)=1$, forcing $E=12$. In this case
$C_n=k_Ds\le12\sqrt{2/(c\rho_n)}$, so
$T_1\le C_n\le5$. As $u\equiv-1$ at three,
this gives $T_1=4$, $n=2$. Index one alone
was excluded above at discriminant twelve.

Suppose $a\ne0$. For the two blocks let $G_R,G_T$
be the respective sums of the squares of the two
primitive differences in Lemma~\ref{lem:3upangle}.
On each block the two twist-one pairs contribute
$G_\bullet/72$ to the squared norm of the twist-one
projection of $S(e_P-e_{P'})/\sqrt2$. Indeed the
entries on each pair before taking the difference
are $\beta_Y/(6k_Y)$ and its conjugate by
\eqref{eq:3upk} and Galois transport, with $\beta_Y=\pm1$. The ordinary block also has its
disjoint $J$-translate at the same twists with
unchanged squared coordinates. Hence
\[
                       2G_R+G_T\le 72/c
\]
by Lemma~\ref{li:projection}. There is at least one
nonzero primitive difference on the ordinary block
since $n>0$ and there are two on the signed block.
Each nonzero square is at least $3/4$, giving $c\le24$.
At $21$ the fundamental trace is five, incompatible
with the residue of $u$. At $24$ it is ten, raising
the bound per square to $24/25$, impossible.
Thus $c=12$ and $u=2+\sqrt3$.

Choose $a,r>0$. Equation~\eqref{eq:threeexactz} becomes
\[
               L(v^r-v^a)=(1+v^a)(v^r-1).
\]
The absolute norms of $1+v^a,1+v^r$ are at most
$L^2<10^6$ by $k_2,k_1\mid L$ and $0<1-y<1$,
so $a,r\le10$ since $T_{11}-2>10^6$. Since $1+v^a\mid L$, we have
$v^{|r-a|}-1\mid v^r-1$. The Euclidean algorithm
on the exponents gives $|r-a|\mid r$ by strict
increase of $|N(v^j-1)|$. Hence the two exponents
cannot both be odd. Since $z(v^a)<z(v^r)$,
$a$ is even and $r>a$ when $r$ is even.
Reducing the geometric sum for $L/(1+v^a)$ at
three gives $r/(r-a)\equiv2\bmod3$.
For example when $r<a$ the quotient reduces
to the negative of $r/(a-r)$. These conditions give
\[
\begin{array}{c|rrrrrrrr}
 a&2&2&4&4&6&8&8&10\\
 r&1&4&5&8&3&7&10&5\\
 L&4&16&154&196&52&7954&40546&724
\end{array}
\]

There are five signed positions left after the
dimension pair and the three-row. A moving pair
has odd index $i$ and multiplier now denoted by
$k_i$, with
\[
 6(T_{i+1}-2)\le6(T_n-2)\le k_D^2\le E^2,\qquad
               2k_i\mid L,\qquad 2\mid k_i .
\]
Use the ordinary projection, $B_i=6$, divisibility
by the different and $k_iP_i\mid E$.
At least one $i$ exceeds one, so $C_i\ge C_3=3$
and $C_i/k_i<2/3$ give $k_i\ge6$. Thus $L\ge16$
since $L\equiv4\bmod6$.
We have $L=4M$ with $M=4,13,49,181$.
Write $k_i=2m_i$, so $m_i\mid M$. The unit
coefficient of $W+W^{-1}-2$ in the signed order is
\[
           \sum_i \frac{C_i(3C_i^2-2)}{m_i}\in\Z .
\]
Here $C_i=1,3,11,41,153$ for $i=1,3,5,7,9$.
For the indices permitted by $6(T_{i+1}-2)\le E^2$
the numerators modulo $M$, in increasing order
of $i$, are
\[
\begin{array}{c|l}
 M&\text{residues}\\\hline
 4&1,3\\
 13&1,10,6\\
 49&1,26,2,48\\
 181&1,75,170,160,84
\end{array}
\]
Every numerator is a unit modulo $M$. A pair
at $i>1$ has $m_i>1$, so cancellation requires
a second pair with the same denominator, as $M$
is a prime power. At $M=49$ a denominator seven
allows only indices one and three, giving no cancellation.
At $M=4$ the higher index requires denominator four.
Thus only full denominators remain, with indices
$1,7$ at $49$ or $1,3$ at $4$. In the first case
the sole remaining reciprocal is $23/98$, impossible.
In the second the codegrees are
\[
       E=48,\qquad(i,k_i)=(3,8),(1,8),\qquad f=8 .
\]
The signed rational algebra has three quadratic
factors over $\Q(\sqrt3)$ and two rational axes.
Indeed the moving pairs are distinct and the
signed dimension orbit has degree two.
Its discriminant has square class three, while the
product of the formal codegrees has square class
$3\cdot8\sim6$, contrary to Proposition~\ref{li:conductor}.
\end{proof}
\section{The signed pairs in higher quadratic discriminant}
\label{sec:signedhigh}

We return to the notation of Section~\ref{sec:threeexact}
and assume there is no spherical structure. A supplementary
pair here always means a pair of irrational signed formal
codegrees outside the dimension pair.

\begin{theorem}\label{thm:signedhigh}
Let the ring be simple and commutative of rank eight,
with quadratic dimension field of discriminant $c\ge13$.
In the absence of a spherical structure the signed order
is commutative. There is just one supplementary pair.
\end{theorem}

\begin{proof}
There is at least one such pair. Hence $n\ge2$.
A matrix block would have degree two and leave just one
supplementary pair besides the dimension orbit. Its
codegree $f$ would be even by dyadic transfer and
$f\ge4$ by the reciprocal sum. In the commutative
case all static codegrees are at least four.
Indeed three is excluded by Theorem~\ref{thm:threeexact}
and a signed two forces $s=1/2$ by
\cite[Lemma~2.7]{R7}, impossible by the ordinary
projection $c\rho_n s^2\le(c,2)$.

\paragraph{Bounding the total mass.}
For the supplementary indices $i$ put
\[
 R_i=\frac{T_i+2}{T_i-2},\qquad
 X=\sum_i R_i,\qquad x=t+\sum_i w_i,\qquad
 \gamma\ge t/s .
\]
We can use $\gamma=2/\sqrt c$. The projections
of Theorem~\ref{li:fourier} give
\begin{align}
 x^2&\le (4/c)(X+\gamma^2R_2/2),\label{eq:highsignedX}\\
 x&\le\sqrt{(c,4)X/c}+\gamma\sqrt{(c,2)R_2/c}.
 \label{eq:highsignedY}
\end{align}
Indeed retain just $2s^2/R_2$ and the supplementary
pairs in $2O+H_T$ for the first, and use the two
separate bounds for the second. These estimates
also hold with a matrix block by projecting only on
the scalar coordinates.

If all three supplementary pairs occur then $x=1$.
With two, or with the matrix block, $x\ge1/2$.
Since $T_1\ge5$ and $R_2\le25/21$, the first bound
puts $c<80$ in all these cases. Substitution of the
fundamental traces in the two bounds excludes three
pairs. The possible fields for two pairs or the
matrix block, and improved values of $\gamma$, are
\[
\begin{array}{c|rrrr}
 c&13&21&24&28\\\hline
 T_1&11&5&10&16\\
 B_1&13&7&3&2\\
 \gamma&2/11&2/5&1/5&3/16
\end{array}
\]
For the last line, with gap at least two use
$(1+u^{-e})/(\alpha'(1+u^{-n}))\le2/T_1$,
since $\alpha'\ge u^{(n-e)/2}$.
At gap one the norm of $\alpha$ is at least $B_1$
and less than $u$, so only the last two fields
apply. Now $e\ge1$ gives the maximum at $e=1$,
namely $C_1/T_1$.

For $c=13,21$ a pair of index one costs at least
its mass in the signed unit coefficient of the
forgotten Perron label, since $C_1=1$ and $P_1$
divides the different. As in
Section~\ref{sec:threeexact}, at least one index
must therefore be at least two. For thirteen even
$X=R_1+R_2$ gives $x<1/2$. At twenty-one we have
$n\ge3$, so we can use $\gamma=3/10$ and get the
same contradiction. Indeed at $e=0$ use
$2u^{-3/2}$ and otherwise $(1+u^{-1})/u$.

At $24,28$ a supplementary pair at one has
respective mass at most $1/4,3/14$. Its multiplier
is divisible by $4,14$ respectively by the
different, and a mass $1/2$ at $24$ would exhaust
the mixed projection by itself. Thus a lone pair
at one, or two pairs both at one at $28$, cannot
give $x\ge1/2$. At $24$ two pairs at one cannot
save any mass in the unit coefficient by the
index-one calculation of Section~\ref{sec:highpu}.
A lone pair of index at least two gives $x<1/2$
by \eqref{eq:highsignedX}. This excludes the matrix
block.

\paragraph{The two static codegrees.}
Order the two indices as $i\le j$ with $j\ge2$.
Write $f\le g$ for the two remaining codegrees,
so $x=1-1/f-1/g$. For $i\ge2$ the bound
\eqref{eq:highsignedX} gives $x<.593$. For $i=1$
use
\[
      w_i^2/R_1+(x-w_i)^2/(R_2+\gamma^2 R_2/2)\le4/c
\]
at the upper bound on $w_i$ just found, which
lowers the left side. This gives $x<.615$. In
particular $f\le5$ and $g\le7$.

Let $d$ be one for two rational characters, or the
absolute discriminant of their quadratic field if
$f=g$ and they are conjugate. In the latter case
$d\mid 2f$ by the row difference and $d\le f$:
the difference has at least two nonzero coordinates
by orthogonality to the nowhere-zero signed
dimension row. In either case
\[
                       cfgd B_e B_i B_j
                    \quad\text{is a square}.
\]
Indeed the pair factors have discriminant product
of square class $c^3$. Repetition in a quartic
field over $K$ does not change this. Such an
abelian quartic field is biquadratic, since the
prime $3$ or $7$ ramifies in $K$ and a cyclic
quartic extension would require inertia of order
four there. This is impossible in the cyclotomic
field by reduction at this prime. Use the absolute
discriminant identity of Proposition~\ref{li:conductor}.

The resulting list is
\[
 c=24,\qquad(f,g)=(4,6),\qquad e+i+j\text{ even}.
\]
The substitutions are included in
\rankfile{checks/signedhigh.py}{\nolinkurl{checks/signedhigh.py}}. Now $i\le2$, since
$X=2R_3$ fails in \eqref{eq:highsignedX}.
Write $I$ for the multiplier at $i$. Testing
\[
 \frac{(C_i/I)^2}{R_i}
 +\frac{(7/12-C_i/I)^2}{R_2(1+1/50)}\le1/6,
 \qquad 24\mid I^2 B_i
\]
gives just
\[
 (i,I,t+w_j)=(1,8,1/3),\quad (2,36,11/36).
\]

\paragraph{A scale bound from six.}
The indicator evaluation $b$ on the signed six-row
is even by its integral coordinates, pairing dual
simples. Read the six-coordinate of the estimate
in the proof of Lemma~\ref{lem:fourboundary}:
\[
  1/18\le\frac12(2b/6+4/6-1)^2
    \le4(2t+Q_E)\le4(3t+\sqrt{7t}).
\]
Thus $t>1/40000$. We have $s<3/10$ and
$q C_n<12000C_e$ where $q=k/k_D$.
Set
\[
 a=q^2B_e/B_n,\quad d_0=(\alpha'-\alpha)^2
     =a(T_{n-e}-2)<6\cdot10^8,\qquad
 l=k/k_J,\quad m=l^2 B_e/B_j
\]
where $J$ denotes the larger codegree at $j$.
Indeed $\alpha'<2s/t$. We have $m>1$. Otherwise
$l=1$, $B_j=B_e$ and $J/D$ is integral.
The same bound as for $t/s$ gives $w_j/s\le1/5$,
whereas $t+w_j>3/10$.

The two-pair calculation of \cite[Lemma~12.5]{R7}
applies with $I$ clearing the one further pair.
The two static axes both have rational evaluations.
Consequently
\begin{align*}
 l&\mid I g_*,\qquad
 g_*=\gcd\big(d_0/B_e,\sqrt{d_0(T_e-2)/B_e},
                              C_e(T_e-2)\big),\\
 k B_e&\mid4I d_0^2(m-1).
\end{align*}
These divisibilities also follow by the argument
of Lemma~\ref{lem:fourmate}, retaining the tests
with $1,W+W^{-1}-2$ in the first congruence as
in the cited lemma. This gives
\[
   C_n<k\le4I^3 d_0^4<C_{100},
\]
so $n<100$.

For reproducibility, at $3\le n<100$, $0\le e<n$,
list $q$ subject to $q C_n<12000 C_e$,
$B_n\mid qB_e$ and $a^2+1<aT_{n-e}$.
Writing $t+w_j=N/R$ in lowest terms, we have
\[
       l\mid\gcd(Ig_*,R C_e),\qquad
       k=R(C_e+lC_j)/N .
\]
Use $2\le j<n$ with $e+i+j$ even,
$B_j\mid l B_e$, $m>1$. There are $253077$ trials
with $k<40000 C_e$ integral and divisible by
$q,l,4,6,I$. None satisfies
\[
   \frac{2q^2(T_n-2)/B_n+l^2(T_j-2)/B_j}{k^2}
             +\frac{T_i-2}{I^2 B_i}\le1/6 ,
\]
which is required even on omitting the dimension
pair from the signed energy. This proves the
theorem.
\end{proof}
\section{The last signed pair in higher discriminant}
\label{sec:signedone}

\begin{theorem}\label{thm:signedone}
Every complex fusion category with simple commutative
Grothendieck ring of rank eight and quadratic
dimension field of discriminant at least thirteen
has a pseudo-unitary Galois conjugate.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:sphgold} it suffices to obtain
a spherical structure. Suppose there is none.
Apply Theorem~\ref{thm:signedhigh}. Keep the notation
of its proof, with signed pairs $E,E'$ and $J,J'$,
the latter having index $j>0$ and multiplier $k_J$.
Write $f_1,\ldots,f_4$ for the four remaining signed
codegrees, all rational. Set
\[
 w=C_j/k_J,\qquad x=t+w=1-\sum_{i=1}^4 1/f_i.
\]
A single indicator coordinate gives the lower
bound on $t$ used below.

\subsection*{Small rational positions}

We first verify
\begin{equation}\label{eq:onehighx}
          1/20\le x<1/2-2/c,\qquad s<3/10.
\end{equation}
The lower bound follows from $f_i\ge4$ and $x>0$.
The upper bound on $s$ is immediate from
$c s^2\le(c,2) R_2$, using $T_1\ge8$ at even $c$.
For the upper bound on $x$ use
\eqref{eq:highsignedX}--\eqref{eq:highsignedY}
with $X=R_j$. At odd $c\ge29$ use $R_1\le7/3$
in the second bound, and at even $c\ge40$ use
$R_1\le5/3$ in the first bound. At seventeen use
$T_1=66$ in the second. At thirteen and twenty-one
we must have $j\ge2$ by the index-one cost,
so $x\le1/3$ using the improved $\gamma$.
At $28$ we have $w\le3/14$ for $j=1$, and
$x<.385$ for $j\ge2$. At $24$ we have $w\le1/4$
at one and $w\le5/18$ at two, since $12\mid k_J$
at two and $10/24$ exhausts the mixed projection.
For $j\ge3$ we have $x<.414$.

Every static character field meets $K$ in $\Q$.
Otherwise the orbit has size at least two and even.
A field containing $K$ at a rational codegree $f$
requires $c\mid f^2$ by the different, so $f\ge c/2$.
Here and below this uses that $c$ is fundamental.
Four such rows are impossible. For two the field
is $K$ and we even have $f\ge c$ by the row
difference argument of Section~\ref{sec:signedhigh}.
This would give $x\ge1/2-2/c$.
In particular the evaluations on the forgotten
Perron label and on the signed indicator $Z$ at
every such row are rational integers, since they
belong to $K$.

Write $b_i$ for these evaluations on $Z$. At odd
$f_i$ we have $b_i=1$ by dyadic isolation and
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}. At even $f_i$ they
are even since the character norm gives
$b_i^2\equiv f_i\bmod 2$ by pairing dual positions.
For the two pairs use the traces $Q_E,Q_J$ and
differences $\epsilon_E,\epsilon_J$ of the
indicator ratios, as in Section~\ref{sec:fourfold}.
Thus
\begin{equation}\label{eq:onehighQ}
 Q_E+Q_J+\sum b_i/f_i=1,\qquad
 |b_i|/f_i\le\min(1/\sqrt2,\sqrt{8/f_i}).
\end{equation}
The bounds use the two vacuum coordinates and the
row norm. The proof of Lemma~\ref{lem:fourboundary}
on the supplementary coordinates gives
\begin{equation}\label{eq:onehighB}
 (Q_J+2w-1)^2+
 \tfrac12\sum_i (2b_i/f_i+4/f_i-1)^2
 \le4(2t+Q_E)\le 4(3t+\sqrt{7t(1-t)})=:H.
\end{equation}
Indeed there are two equal entries on the pair.

\subsection*{The effective lower bound}

We claim $t>10^{-6}$. Otherwise $\sqrt H<.103$.
If $J\ge10000$, then
\[
 2w+Q_J\le2\delta_J+\epsilon_J+4/J+2\sqrt{8/J}
   \le\begin{cases}
       3/\sqrt c+4/J+2\sqrt{8/J}&(c\text{ odd}),\\
       4/\sqrt c+4/J+2\sqrt{8/J}&(c\text{ even}).
   \end{cases}
\]
Use the separate bounds at odd conductor, and
the bounds on $\delta_J,\delta_J+\epsilon_J$
at even conductor from Theorem~\ref{li:fourier}.
Both upper bounds are less than $.897$, impossible
by \eqref{eq:onehighB}. Thus $J<10000$.

Every $f_i$ is seven or even and at most $52$.
Indeed $|2b_i+4-f_i|<.146 f_i$, so at odd
codegree use $b_i=1$ and at even codegree use
$|b_i|\le\sqrt{8f_i}$. Put $L=\operatorname{lcm}_i f_i$.
For the $761$ sorted quadruples with these entries
and $0<x\le1/2$ we have $L^2<5000^2(x-10^{-6})$,
a short check in \rankfile{checks/signedone.py}{\nolinkurl{checks/signedone.py}}.
Now
\[
      k_J^2\le (J+J')/w<20000/w,\qquad
      0<L k_J t\in\Z .
\]
This gives $t>1/(5000\sqrt{20000})$, as claimed.

\subsection*{The two-pair divisibilities}

By \eqref{eq:highsignedX} and $x\ge1/20$
we need only $c\le2000$, using $T_1^2\ge c+4$
for larger discriminants. Write
\[
 q=k/k_D,\quad a=q^2B_e/B_n,\quad
 d=(\alpha'-\alpha)^2=a(T_{n-e}-2),\quad
 l=k/k_J,\quad m=l^2 B_e/B_j.
\]
Then $a<\alpha'<2s/t<600000$, $d<4\cdot10^{11}$.
We have $m>1$. Otherwise $l=1$, $B_j=B_e$,
and both $t/s$ and $w/s$ are less than
$2/\sqrt c$, using integrality of $J/D$ for
the second. At $13$ use instead $2/11$ as in
Section~\ref{sec:signedhigh}. This would give
$x<s$, impossible by the signed unit coefficient
of the forgotten Perron label.

Set $M_i=C_i(T_i-2)$ and
\[
    g_*=\gcd(d/B_e,\sqrt{d(T_e-2)/B_e},M_e).
\]
All the static evaluations on the forgotten
Perron label are rational. Thus the proof of
\cite[Lemma~12.5]{R7} gives
\begin{equation}\label{eq:onehighdiv}
    l\mid g_*,\qquad
    k\mid\gcd\big(g_*(T_e-T_j),4d^2(m-1)/B_e,
                           M_e+lM_j\big).
\end{equation}
In the last test take the unit coefficient of
$W+W^{-1}-2$. These tests use no bound on the
number of rational axes. In particular
$k\le4d^4$ and $T_n+2=B_n C_n^2<10^{99}$.

Here is the finite calculation. Let $U=q C_n$,
$A=C_e+lC_j$. If $\beta$ is the value of the
forgotten Perron label at $J$ and $\beta_i$ the
static values, then
\begin{equation}\label{eq:onehighcoin}
 A-U=l\,\Tr_K(\beta/P_j)+\sum_i(\beta_i-1)k/f_i .
\end{equation}
The trace is a positive integer since $P_j$
divides the different, and each $\beta_i\ge1$.
Use $A-U\ge l$. List $n>e$, $1\le j<n$, $q,l$
in the ranges just obtained, with $qB_e/B_n$,
$lB_e/B_j$ integral and $a^2+1<aT_{n-e}$.
For each, take $k$ by \eqref{eq:onehighdiv}
with
\[
      3U<k,\qquad 2A<k\le20A,\qquad k<10^6 C_e.
\]
Use the following further tests.
\begin{enumerate}
\item $q,l$ divide $k$ and $c$ divides both trace
and norm at $D,E,J$, by the character row
differences and the different. The signed rows
at $J,J'$ are over $K$ since $m>1$. Also $N(D)$
is even and every prime divisor of $k$ divides
$N(D)$ by \cite[Theorem~3.2]{R7} and Corollary~\ref{li:primeexp}.
\item Use the three bounds
$c\delta_D^2\le(c,2)$, $c(\delta_E^2+\delta_J^2)
\le(c,4)$ and $c(2\delta_D^2+\delta_E^2+\delta_J^2)
\le4$. There are $901064$ resulting parameters
including $k$. Write $k-A$ as a sum of four proper
divisors $k/f_i$ with $4\le f_1\le\cdots\le f_4$.
This leaves $183$ spectra with dimension data.
\item If $T_1$ is odd then $u$ has order three in
residue at two. The characteristic polynomials of
$W$ in the two orders agree modulo two. Thus
$3\mid e,j$ implies $3\mid n$. This leaves $166$.
At a repeated $f$ allow a quadratic orbit of
absolute discriminant dividing $2f$ and at most
$f$. No multiplicity exceeds three and a cubic
orbit has square discriminant by abelianity.
Require the product of the absolute discriminants
so chosen to have the square class of
$B_e B_j\prod f_i$. This leaves $37$.
\item Bound $Q_J$ above by
\[
 B=2\sqrt{8w/T_j}+
 \begin{cases}
  1/\sqrt c &(c\text{ odd}),\\
  \sqrt{4/c-2\delta_D^2}-\delta_J &(c\text{ even}).
 \end{cases}
\]
Indeed $1/J=w/(1+u^j)<w/T_j$. Thus
$h=\max(0,1-2w-B)^2\le H$ by
\eqref{eq:onehighB}. If $h+1/2>H$ then $b_i=0$
at every four. Test the first identity in
\eqref{eq:onehighQ} from above using these bounds,
$Q_E\le H/4-2t$, $b_i=1$ at odd lengths and
the bounds there on the other $b_i/f_i$.
\end{enumerate}
The results in \rankfile{checks/signedone.py}{\nolinkurl{checks/signedone.py}} are
\[
\begin{array}{c|rrr|rrr|l}
 c&n&e&j&q&l&k& f_i\\\hline
 21&4&0&2&4,12&120&2520&4,5,5,9\\
 24&4&0&3&1&6&528&4,4,6,8\\
 28&2&0&1&4&32&448&4,4,4,32
\end{array}
\]
At $21$ equation~\eqref{eq:onehighcoin} requires
$510$ or $326$ to be a positive multiple of
$120$ plus a nonnegative combination of
$630,504,280$. At $28$ it requires $34$ to
be a positive multiple of $32$ plus a multiple of
$14$. Both are impossible.

At $24$ the rational six-axis needs just one more
local factor in its dyadic block by
Proposition~\ref{li:conductor}. Its conductor on that factor
must be the maximal ideal by the same proposition.
Neither rational axis of length four or eight
can do this. A quadratic factor over $K$ would
require codegree valuation $3/2+1/2=2$, whereas
$E$ and $J$ have valuations four and three.
A quadratic factor on the two fours could only
be Gaussian, requiring valuation $1+1/2$, also
impossible. This finishes the proof.
\end{proof}

\begin{corollary}\label{cor:signedone}
In the simple commutative quadratic classification,
only discriminants $5,8,12$ can still require a
nonspherical calculation.
\end{corollary}
\section{Two short exclusions in the signed order}
\label{sec:signedscalar}

\begin{proposition}\label{prop:signedscalar}
In the simple commutative quadratic problem of rank
eight the signed order is commutative. Every rational
formal codegree in either order is at least four.
\end{proposition}
\begin{proof}
The ordinary exclusion at two is Lemma~\ref{lem:general2},
and both exclusions at three are Theorem~\ref{thm:threeexact}.
The spherical case follows at once by taking spherical
lifts. Assume there is no spherical structure. It
suffices by Theorem~\ref{thm:signedone} to use
$c=5,8,12$.

Suppose there is a signed matrix summand, of degree
two and formal codegree $b$. The other positions
are the signed dimension pair and a single moving
pair $J,J'$ by Proposition~\ref{li:descent}.
In the signed order set
\[
         h_{ijk}=\tau([X_i,X_j]X_k).
\]
This alternating array is even since the ordinary
order is commutative. As in
Section~\ref{sec:nccubic}, the matrix units give
$\sum_{i<j<k} h_{ijk}^2=2b$. Each edge in a nonzero
triple must occur in another such triple, since
contraction with the nowhere-zero signed dimension
row vanishes. There are at least four triples, so
$b\ge8$. In particular
\[
             x=t+w_J=1-2/b\ge3/4 .
\]

The index $j$ of $J$ is at least two by the
unit-coefficient argument of
\cite[(12.3)]{R7}. Indeed the scalar on
the matrix summand is a positive integer, so its
contribution is at least $2/b$, and a pair at one
cannot contribute less than its mass, contrary to
$s>t$. Thus $n\ge3$.
For $c=5,8,12$ respectively we can use
\[
             t/s\le1/2,\ 1/3,\ 1/3 .
\]
For a gap of at least two and $e\ge1$ use
$(1+u^{-1})/(u+u^{-2})$ by the gap formula.
At $e=0$ use $2u^{-3/2}$.
At gap one the norm is at least $B_1$, so only
eight is possible, and $e\ge2$ gives
$t/s\le(1+u^{-2})/\sqrt{2u}<1/3$.

At five, $s\le1/2$ by the ordinary projection.
For $j\ge3$, $w_J\le1/2$ by $\rho_3=4/5$ and
the signed projection. Now $s<1/2$ since $n>j$,
so $x<3/4$. At two the mass is $3/k_J$ with
$5\mid k_J$. Only $3/5$ can suffice. This exhausts
the signed projection and forces $e=0$. Now
$E=k$ is an even multiple of five and $2/k\ge3/20$,
so $k=10$. At odd $n$ divisibility of $E$ by $D$
requires $5\mid q$ and $k_D\le2$, impossible by
$s\le1/2$. At even $n\ge4$ already $C_n\ge7$.

At twelve the mixed projection gives
$x^2\le(4/12)(R_2+R_3/18)<9/16$, as in
\eqref{eq:highsignedX}. At eight and $j\ge3$
use $x^2\le(4/8)(R_3+R_3/18)<9/16$.
At eight and $j=2$ we have $w_J=6/k_J$ with
$4\mid k_J$. The value $3/4$ exhausts the mixed
projection by itself, so $w_J\le1/2$,
contrary to $x\ge3/4$ and $t\le s/3<1/4$.
This proves commutativity.

Finally, a signed two forces $s=1/2$ by
\cite[Lemma~2.7]{R7}. Its row is unique and
rational, so the value of the forgotten Perron
label there is a positive integer. The dimension
pair and this one row already contribute at
least $s+1/2=1$ to the unit coefficient, with
five strictly positive terms left.
\end{proof}
\section{Four signed pairs at discriminant twelve}
\label{sec:signed12four}

\begin{theorem}\label{thm:signed12four}
Let the ordinary ring be simple and commutative of
rank eight with dimension field $\Q(\sqrt3)$.
If there is no spherical structure, at most two
supplementary signed pairs have irrational codegrees.
\end{theorem}

The calculations here are effective. In particular
the dimension pair is allowed to have rational
codegree. The argument uses an upper bound on the
second smallest of three codegrees, and a separate
estimate when all three are small.

\begin{proof}
Use the notation of Sections~\ref{sec:signedfour}
and~\ref{sec:signedone}. Suppose there are three
supplementary signed pairs. The four pairs are
denoted by their larger members $E,I,H,J$, allowing
$E=E'$. An entry $(i,a)$ in a list of codegrees
means $aP_i$. We have $n\ge3$, $s<.43$ and
$t\le s/3$ by Proposition~\ref{prop:signedscalar}
and its proof. In particular
\[
         16t^2<2O,\qquad
         2O+\sum_F(\delta_F\pm\epsilon_F)^2\le1/3,
         \qquad 2O+\sum_F\delta_F^2\le1/3 .
\]
Here $\rho_n\ge25/27$. For an even index the
multiplier is divisible by six, for an odd
index by two, by $12\mid N(F)$.

\paragraph{The individual masses.}
At index one the mass is at most $1/4$. Indeed
$(1,2)$ of mass $1/2$ could not repeat and is
impossible by \eqref{eq:sfourparity}, since the
vector of irrational coefficients would have
squared length one and be perpendicular to the
nowhere-zero dimension row. At index two the
mass is at most $1/3$, since $4/6$ would already
cost $1/3$. Every supplementary mass is greater
than $1/10$. Otherwise the two others together
with $t$ must contribute at least $9/10$. At
indices at least three this costs at least
$(9/10)^2/(54/25+1/16)>1/3$. Two indices at
most two give insufficient mass. With just one
such index of mass $w$, minimize
\[
               \rho_iw^2+(9/10-w)^2/(27/25+1/16).
\]
For $i=1,2$ even the respective minima at
$1/4,1/3$ are too large.

Call $F$ short if $F\le Y=3000$. The finite list
of short supplementary pairs uses $a<10 C_i$
and $1+u^i=F w_F<Y$. Write $F=x+b\sqrt3$.
For the indicator value $A+D_0\sqrt3$ use
\begin{equation}\label{eq:12signedrow}
 \begin{gathered}
    A+D_0\equiv x\pmod2,\qquad
    p_F=\Tr_K\!\left((A+D_0\sqrt3)^2/F\right)\le8,\\
    |Q_F|\le1,\qquad (|\epsilon_F|+\delta_F)^2<1/3 .
 \end{gathered}
\end{equation}
Indeed the indicator square is congruent to the
codegree modulo two by pairing dual positions.
Here $b$ is even, and integrality of the quotient
by two can be read in $K$. These conditions apply
even in a repeated pair. When the row field is
$K$ impose \eqref{eq:sfourparity} as well.

\paragraph{Two short pairs.}
Suppose $E>Y$. Set $P=\sum_F 1/F$, one entry
per pair. The plus inequality and Parseval give
\[
                   2-2P-2\sqrt{8P}\le2/\sqrt3 .
\]
Thus some supplementary $I\le300$. If both other
supplementary members exceed $Y$, set $w=w_I$,
$q_0=Q_I$, $p=p_I$. Then
\begin{gather*}
 q_0^2+(1-q_0)^2/3\le1,\qquad p+(1-q_0)^2/(1-w)\le8,\\
 (\delta_I\pm\epsilon_I)^2+
 \tfrac13\left(|1-w\pm(1-q_0)|-6/Y-2\sqrt{3(8-p)/Y}\right)_+^2
 <1/3 .
\end{gather*}
In fact the sum of the three large-member
indicator ratios in absolute value is at most
$\sqrt{3(8-p)/Y}$. The first two tests are
Cauchy--Schwarz in the sum projection and in
Parseval. With \eqref{eq:12signedrow} this leaves
just $(1,4)$, $(A,D_0)=(6,2)$, $q_0=1$ by
\rankfile{checks/signed12four.py}{\nolinkurl{checks/signed12four.py}}. Equality in the
sum projection sends the vacuum sum to the sum
at $I,I'$ under $V$. Applying $S$ at the vacuum
as in Section~\ref{sec:fourfold} gives $t=w=1/4$,
impossible.

Choose two short pairs $I,H$ and write
$x_0=1-w_I-w_H=t+w_J$. If $J>Y$, then
\begin{equation}\label{eq:12eligible}
      \delta_I^2+\delta_H^2+.94 x_0^2-4x_0/Y<1/3 .
\end{equation}
Indeed $16t^2+(x_0-t)^2\ge16x_0^2/17$ and
$\delta_J=w_J-2/J$. There are $155$ unordered
pairs of short entries satisfying this test with
$x_0>0$. If all three are short, the $255$ triples
with $t>0$ and $16t^2+\sum_{F\ne E}\delta_F^2<1/3$
each contain a choice satisfying \eqref{eq:12eligible},
and give $t\ge1/680$. These small counts and the
following indicator calculation are reproduced in
the \rankfile{checks/signed12four.py}{same file}.

\paragraph{The lower bound on $t$.}
If $t\le1/10000$, then $J>Y$. For $I,H$ impose
\eqref{eq:12signedrow}, writing $r=1-Q_I-Q_H$
and $p=p_I+p_H$. We have
\begin{align*}
 Q_I^2+Q_H^2+r^2/2&\le1,\qquad p+r^2/x_0\le8,\\
 \sum_{F=I,H}(2w_F+Q_F-1)^2&\le4(3t+\sqrt{7t}),\\
 \sum_{F=I,H}(\delta_F\pm\epsilon_F)^2+
 \left(|x_0\pm r|-2t-2/Y-2\sqrt{(8-p)(t+1/Y)}\right)_+^2
 &<1/3 .
\end{align*}
The middle line is the estimate in the proof of
Lemma~\ref{lem:fourboundary}. In the last line
retain only $J$ besides $I,H$. The error in
replacing $\epsilon_J$ by $r$ is bounded by
$|Q_E|+2|y_J|$, giving the radical by Parseval.
Use $1/10000$ for $t$ on the error side. Only
\[
             I=H=4(3+\sqrt3),\qquad
             \chi_I(Z)=\chi_H(Z)=3+\sqrt3
\]
remains. Here we have omitted \eqref{eq:sfourparity}
on repetitions. That equality already excludes
a quadratic character at this pair.

A quartic orbit over $K$ is biquadratic as in
Section~\ref{sec:signedtwelve}, and ramifies
only at two and three by the different.
In the real case the field is $K(\sqrt2)$.
The half-trace $p$ of a row down to $K$ is
integral. For instance
\[
             1,\ \sqrt3,\ \sqrt2,\ (\sqrt6+\sqrt2)/2
\]
form an integral basis by the discriminant
$12\cdot8\cdot24$. Now $p\cdot p=I/2$ and
$p\cdot p'=0$ by orthogonality. Thus the vector
of coefficients of $\sqrt3$ has squared length
one, impossible as before. In the imaginary
case write a row $p+\sqrt{-d}\,v$ with $d>0$
rational and $p,v$ over $K$. There are precisely
two dual pairs, since exactly four characters
are nonreal and the involution has the same
trace on both bases. Take one position from
each dual pair to form $v_0$. Then
\[
        v_0\cdot v_0=I/(4d),\qquad
        v_0\cdot v_0'=0
\]
by subtracting the conjugate character rows.
The square of the determinant of $v_0,v_0'$
therefore has square class six, whereas the
determinant is anti-invariant over $K$, giving
square class three. This proves $t>1/10000$
when $E>Y$.

\paragraph{Joining the two spectra.}
The calculation in
\rankfile{checks/signedsmall.py}{\nolinkurl{checks/signedsmall.py}}
covers both ranges of $E$. For $E\le Y$
list $e,k$ directly and use $qC_n\le k/2$,
where $q=k/k_D$. For the supplementary pairs
list indices less than $n$ and multipliers
dividing $k$. In both ranges impose divisibility
of each codegree by the different in its character
field where quadratic, or $12\mid N(F)$ on a
possible repetition. Require $F\mid E$, equal
prime supports of $N(D),N(E)$ and
\[
 a=q^2 B_e/B_n,\qquad a^2+1<aT_{n-e},\qquad
 d=a(T_{n-e}-2).
\]
The sum of the four signed indices is even by
the discriminant. All the factors are quadratic
over $\Q$ with field $K$, apart from a possible
quartic or sextic over $K$ at a repetition. For
the quartic use the biquadratic argument. In the
sextic case the unique quadratic subfield is $K$
and gives the discriminant square class by the
sign character. Thus the four quadratic factors
can be used for the square class computation
even at a repetition.

For $E>Y$ use the $155$ short pairs above. Let
$L$ be the least common multiple of their
multipliers, so $L\le918$. Write $x_0=N/R$ in
lowest terms and $l=k/k_J$, $m=l^2 B_e/B_j$.
We have $R\mid L$ and $m>1$. Indeed equality
would give $l=1$ and $B_e=B_j$, hence $w_J\le
s/3$ by the same gap estimate as for $t$.
For precision, at even gap use $C_j/C_{j+2}\le
1/3$ for $j\ge1$. At odd gap use $q\ge6$ if
$n$ is odd and $q\ge1$ otherwise together with
$C_j/C_{j+1}$, considering the two parities of $j$.
Then $2O\ge25x_0^2/6$, which is impossible. For
two indices at least two use
$1/(6/25+8/3)>1/3$. For just one index one,
minimize $w^2/3+(1-w)^2/(6/25+4/3)$ up to $1/4$,
and for both at one use $x_0\ge1/2$.

With $g_*$ as in Section~\ref{sec:signedhigh}
and $M_i=C_i(T_i-2)$ the two-pair congruences
of \cite[Lemma~12.5]{R7} are
\begin{align*}
 l&\mid\gcd(Lg_*,R C_e),\qquad k=R(C_e+lC_j)/N,\\
 k/L&\mid \gcd\big(g_*(T_e-T_j),4d^2(m-1)/B_e,M_e+l M_j\big).
\end{align*}
The extra divisor $R C_e$ follows from $l\mid k$.
In particular $d<(2s/t)^2<8600^2$ and
$C_n\le k\le4L^3d^4$, so the indices are bounded.
For each $e<n$ list $q C_n<4300 C_e$, then
$1\le j<n$ and the divisors $l$ above.

In each order impose the reciprocal sum and
$2O+\sum_F\delta_F^2\le1/3$, using just the
ordinary dimension term before listing the other
ordinary rows. In addition the two sums
\[
                  \sum_{\rm pairs} M_i/k_F
\]
are integers of the same parity. They are the
unit coefficients of $W+W^{-1}-2$, whose two
images agree modulo two. For the ordinary rows
use again divisors of $E$ with indices less than
$n$, allowing even rational codegrees at least
four by dyadic transfer. An odd ordinary static
would require an odd signed codegree, impossible.

There are two small and four large distinct signed
lists after the signed tests. Of these, only
\[
               (4,336),\ (2,12),\ (4,42),\ (4,48),
                  \qquad (n,q)=(6,1)
\]
has any ordinary choices. It has three.
The pair $F=42(7+4\sqrt3)$ fills its dyadic block
by the conductor lemma, since $v_2(F)=1$
is the different valuation. Thus $Q_F=w_F=1/3$.
This forces $\chi_F(Z)=1+h\sqrt3(7+4\sqrt3)$
with $h\in\Z$ by taking the trace. Moreover
$h$ is odd by \eqref{eq:sfourparity}, and
$p_F=1/3+h^2\le8$, so $h=\pm1$.
Now
\[
      \delta_F+|\epsilon_F|
          =\sqrt3(4+|4-h|)/21\ge 1/\sqrt3 ,
\]
contrary to \eqref{eq:12signedrow}. This proves
the theorem.
\end{proof}
\section{A quantitative bound at three}
\label{sec:threeuniform}

We give an effective version of the ordinary block
estimate of Lemma~\ref{lem:vanweyl}. It only uses
one spectral inequality. In particular there is no
need here to bound a local denominator at either
two or three.

\begin{proposition}\label{prop:threeuniform}
In the simple commutative quadratic problem without
a spherical structure put
\[
     h=2t+Q_E,\qquad 0\le h\le3t+\sqrt{7t(1-t)} .
\]
For each geometric three-block $B$ in the ordinary
ring let $v_B$ be its size and
$m_B=\sum_{\chi\in B}\Tr_K(1/f_\chi)/2$. Then
\begin{equation}\label{eq:threeuniform}
              8\sum_B\frac{(m_B-v_B/8)^2}{v_B}\le h .
\end{equation}
In particular an ordinary four requires $h\ge1/8$.
For a dyadic block of rational reciprocal mass
$m$ and size $v$ in either order, containing both
or neither of the signed dimension positions in
its signed part, put $a=1$ or $0$ accordingly.
If the signed positions there are a union of
conjugate codegree pairs and static positions then
\begin{equation}\label{eq:twouniform}
                    |3m-v/2+a|^2\le 2vh .
\end{equation}
\end{proposition}

\begin{proof}
Retain the vectors $x,x_0$ and the compression
$B_0$ of $I+2S+\Re V$ of
Section~\ref{sec:vanishing}, with
$\langle x-x_0,B_0(x-x_0)\rangle=h$.
Project $ST(x-x_0)$ onto the joint space of
twist one and the three-local invariants. We
claim the squared norm is at most $h/4$.

Indeed, use the local decomposition in the proof
of Lemma~\ref{lem:vanweyl}. At two the projection
kills both the complement of the $C_2$-invariants
and the $S_2=-1$ component within these invariants,
as proved there. On the remaining component its
norm is at most one. At the odd primes the
source is upper triangular invariant, and $T$
acts trivially. The twist-one projection after
$S$ gives the compression of $S$ on that space,
since the Weyl element normalizes the diagonals.
The additional projection at three retains only
the trivial factor there. Thus if $b$ is the
eigenvalue of the compressed odd Weyl element,
then $-1/5\le b\le1$. The operator $B_0$ on this
component is $1+3b$. Now
\[
                           4b^2\le1+3b
\]
throughout the indicated interval. The discarded
components are orthogonal for $B_0$ and have
nonnegative cost. This proves the claim.

The sum of the induction positions of an ordinary
three-block is in the target of this projection
by Theorem~\ref{li:invariance}. So is its translate
by the central sign, since the sign permutation
commutes with the local group at three. Indeed
it commutes with the upper unipotents of odd
order and its $S$-conjugate is diagonal. These
two sums have opposite pairings with
$ST(x-x_0)$, each of absolute value
$|m_B-v_B/8|$, by the coordinate formulas of
Section~\ref{sec:vanishing}. Summing squared
projections gives \eqref{eq:threeuniform}.
A four is isolated at three.

For \eqref{eq:twouniform} sum the coordinates
of $B_0x-4x_0$ in the signed minus basis over
the signed part of the block. The coordinates
of $2Sx$ give $2\sqrt2\,m$. Those of $\Re Vx$
give $\sqrt2\,m$ by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, since the block
mass is rational and the indicator entries
are traced on each pair. At a static position
with nonrational indicator entry use its trace
as well, taking the trace of the whole block
identity. Finally $x$ contributes $\sqrt2\,a$
and $4x_0$ contributes $v/\sqrt2$. Cauchy--Schwarz
and the bound $4h$ for the squared norm from
Lemma~\ref{lem:fourboundary} give the result.
\end{proof}
\section{A single supplementary signed pair at twelve}
\label{sec:signed12one}

\begin{theorem}\label{thm:signed12one}
Under the hypotheses of Theorem~\ref{thm:signed12four},
in the absence of a spherical structure there must
be exactly two supplementary signed pairs of
irrational codegrees.
\end{theorem}

\begin{proof}
Suppose there is only one, say $J,J'$, with $J>J'$.
Let $f_1,\ldots,f_4$ be the four static signed
codegrees. Use
\[
 x=t+w_J=1-\sum_i 1/f_i,\qquad
 U=q C_n,\quad A=C_e+l C_j=kx,\qquad l=k/k_J .
\]
Then $s<x$ by the unit coefficient on $X$, the
forgotten ordinary Perron label, since the
supplementary pair contributes positively and
each static orbit contributes at least its mass.
In particular $j\ge2$ as before, $m=l^2 B_e/B_j>1$
by the equal-norm estimate in
Section~\ref{sec:signed12four}, and
\begin{equation}\label{eq:12singmass}
                    1/20\le x<.601 .
\end{equation}
For the lower bound use $f_i\ge4$.
At two the supplementary mass is at most $1/3$.
At three it is at most $1/2$, and at $1/2$
the cost $16t^2+25/108$ gives $t<.08$.
Otherwise at three use $3/8$. At $j\ge4$ apply
\eqref{eq:highsignedX} with $R_j\le49/48$ and
$\gamma^2R_n/2\le.06$.

\subsection*{Small static orbits}

Here are details concerning the row fields used
below. In either order the field of a four-row
is rational or Gaussian, and in the ordinary order
it is rational. Indeed the difference bound for
two conjugate rows gives $|\Delta|\le4$ dividing
eight, and a cubic cannot ramify only at two.
A Gaussian four-row has real and imaginary parts
of squared length two, supported on disjoint
pairs of positions by duality, one pair containing
the unit and the other exchanged by duality.
Its residue at two therefore has weight four just
as for a rational row. In the ordinary ring the
real part would give a line.

At six we can use the field argument of
Section~\ref{sec:highpu} in both orders.
To spell out the signed application, a cubic
field would need conductor divisible by nine,
with discriminant divisible by $3^4$, whereas
the different divides six. A quartic can only
be $\Q(\zeta_{12})$. Indeed the local different
at each of two and three has valuation at most
one, so the abelian conductor divides twelve.
For example, at two a character of conductor
divisible by eight would put at least half the
characters at that conductor or higher, giving
average conductor exponent greater than one.
At three use the same argument with two thirds
at exponent at least two. In the quartic row
the vector of coefficients of $\sqrt3$ in the
real part has squared length $1/2$ and half-integral
entries, by orthogonality. Its two nonzero entries
are on a single dual pair and are equal. Indeed
on a self-dual position they would be integral.
This is impossible by orthogonality to the
nowhere-zero dimension row, which is real and
equal on dual positions. At degree two only
$\Q(\sqrt{-3})$ remains, since a Gaussian pair
would have imaginary part of odd squared length
three on dual pairs. For ordinary sixes a possible
fifth position does not add a field of degree five
by the conductor, as in Section~\ref{sec:signedtwelve}.

\subsection*{An effective bound from ordinary sixes}

We first show
\begin{equation}\label{eq:12singt}
                       t>1/1200000 .
\end{equation}
Suppose $0<t\le t_*=1/1200000$. Set
\[
             H=4(3t_*+\sqrt{7t_*})<.0098,\qquad
             b_i=\tfrac12\Tr_K\chi_i(Z).
\]
These $b_i$ are integers since $\mathcal O_K=\Z[\sqrt3]$.
By the proof of Lemma~\ref{lem:fourboundary},
\begin{equation}\label{eq:12singdef}
 (Q_E+2t)^2+(Q_J+2w_J-1)^2+
 D_0\le 4h,\qquad
 D_0=2\sum_i\left((b_i+2)/f_i-1/2\right)^2 .
\end{equation}
Here $h$ is as in Proposition~\ref{prop:threeuniform}.
Thus $|(b_i+2)/f_i-1/2|<.07$. Odd rows would
give $b_i=1$, impossible. Even rows have $b_i$
even unless the evaluation is nonrational.
In that case the orbit contains $K$ in its
character field, so $6\mid f_i$ and at least
two such positions occur. Six is excluded by
the preceding field argument. Since
$|b_i|\le\sqrt{8f_i}$, the remaining $f_i$ are
four or even from eight to $52$.

We record the short calculation giving
\begin{equation}\label{eq:12singO}
                       x>.38,\qquad O<.044 .
\end{equation}
Put
\[
 r=1-\sum b_i/f_i,\quad p=8-\sum b_i^2/f_i,\quad
 R=\operatorname{den}(x),\quad v=2(Rt_*)^2/(x-t_*).
\]
Then $1/J\le v$ since $Rk_J t$ is a positive
integer and $2J\ge (x-t) k_J^2 B_j$.
Take the four entries $(f_i,b_i)$ in nondecreasing
order and impose
\[
 \begin{gathered}
 D_0\le H,\quad r^2\le p x,\quad
 2\sum b_i^2/f_i^2+r^2/2\le1,\quad
 |r+2x-1|\le\sqrt{H-D_0}+H/4,\\
 z=\max\big\{x-t_*-2v,\,
       |x\pm r|-t_*-2v-2\sqrt{(t_*+v)p}\big\},
                   \qquad 2O+z^2\le1/3 .
 \end{gathered}
\]
Here $x>0$ and both signs are used in the maximum.
The tests follow from Parseval, the sum projection,
\eqref{eq:12singdef} and the two difference bounds
at $J$. In particular $|\epsilon_J-r|$ is at most
$2|y_J|+|Q_E|$. The function \rankfile{checks/signed12one.py\#L23}{\texttt{short\_bounds}}
in \rankfile{checks/signed12one.py}{\nolinkurl{checks/signed12one.py}} gives $59$ choices,
with minimum $x=55/144$, and verifies both bounds
in \eqref{eq:12singO}.

All ordinary static codegrees are even by dyadic
transfer and none is four by
\eqref{eq:threeuniform}. We claim none is six.
Indeed a six cannot share its block at two with
a signed four. For a rational six the binary row
has weight two modulo four. For an imaginary
pair over $\Q(\sqrt{-3})$ the difference divided
by $\sqrt{-3}$ has squared length four on dual
positions, hence has an odd entry, giving a
nonrational residue.

The block of a six has size $v_B=2,3$ or $5$.
There is just one other totally ramified field
factor after unramified extension at two, by
the conductor lemma at valuation one. Its degree
is a power of two by abelian inertia. Write $m_B$
for the common reciprocal mass on the two sides.
Inertia at two pairs the positions of every moving
orbit in the block, so its mass is rational and
\eqref{eq:twouniform} holds. If the signed part
contains neither $E$ nor $J$, its mass is at most
$v_B/8$, impossible by that inequality. If it has
$E$ and size at most three its mass is at most
$t+1/8<1/6$. If it has $J$ and size two, its
mass is greater than $.38-t$, whereas two ordinary
positions contribute at most $1/3$ here. A block
of size three without $E$ requires $m_B>.45$ by
\eqref{eq:twouniform}. The two other ordinary
positions contribute at most $1/4$. Indeed at a
moving index one use $w\le1/4$ as in
Section~\ref{sec:signed12four}, at higher index
use $3w^2/4\le O$, and two static positions in
a ramified quadratic factor have codegree at
least eight.

Finally there cannot be three or four ordinary
moving pairs by \eqref{eq:12singO}, since with
$b\ge3$ pairs,
\[
           O\ge\frac{(1-(8-2b)/6)^2}{27/25+3(b-1)} .
\]
Thus in a block of size five the other four
positions have static codegree at least eight.
They are locally conjugate, so a moving codegree
there would require two pairs besides the
dimension orbit. Consequently $m_B\le2/3$,
forcing $E$ into this block. The remaining
three positions must have mass greater than
$.45$ by \eqref{eq:twouniform} summed on the
complement, using the same Cauchy--Schwarz
estimate. But their mass is $s+1/g$ with $g\ge6$,
and $s^2\le27 O/25$. This proves the claim.
Replacing six by eight in the last displayed
lower bound now excludes all $1\le b\le4$.
This proves \eqref{eq:12singt}.

\subsection*{The scale and field calculation}

Use $a,d,g_*,M_i$ as in
Section~\ref{sec:signed12four}. Let $L=1$ if
all four static evaluations of $X$ are rational.
Otherwise separate off a pair of codegree $L$
with nonrational evaluations. This is a quadratic
orbit over $\Q$ with field $K$. Indeed any orbit
containing $K$ needs codegree at least twelve
by the different and the exclusion at six above.
Four such positions contradict \eqref{eq:12singmass}.
Write $g\le b$ for the remaining two codegrees
when $L>1$. In that case
\[
    6\mid L,\quad 12 B_e B_j g b\,D_1\text{ is square},
           \qquad U+2k/L<A,
\]
where $D_1=1$ or, if $g=b$, the absolute
discriminant of a quadratic character field,
$D_1\le g$, $D_1\mid2g$. The last inequality
uses the trace of a nonrational totally positive
integer of $K$, which is at least four. The
square test gives $1/g+1/b\le3/8$ by trying
the pairs with larger sum. Hence $L\le78$ by
\eqref{eq:12singmass}. When $L\ge18$ we may
even take $g<10$ and $b<39$. The square test
then gives twenty choices counting the parity
of $e+j$.

With $t>1/T_*$, $T_*=1200000$, we have
$a<T_*$, $d<T_*^2$ and
\[
 \begin{gathered}
    l\mid\gcd(Lg_*,M_e),\qquad
    k\mid\gcd\big(Lg_*(T_e-T_j),4Ld^2(m-1)/B_e,
                                  M_e+lM_j\big),\\
      C_n\le k\le4L^3d^4,\quad
      k<T_* C_e,\qquad 100U\le43k,\qquad
                   k/20\le A\le .62k .
 \end{gathered}
\]
These are the same two-pair congruences, using
that all four static rows disappear from the
$W$-moment. For $L=1,12$ list the gap, the parity
of $e$, $q$, then $e$ and $2\le j<n$. For each
$l$ it suffices to take divisors $k$ of the gcd
in the first line, with the scale tests in
Section~\ref{sec:signed12four}. Fill the remaining
reciprocal sum with divisors of $k$. At $t<1/2000$
one may stop each static list at $400$ by
\eqref{eq:12singdef} and $|b_i|\le\sqrt{8 f_i}$.
For $L\ge18$ we already have $x=N/R$ in lowest
terms. Thus we may use the calculation for two
free pairs in Section~\ref{sec:signed12four},
with clearing factor $\operatorname{lcm}(L,R)$,
then impose $k\mid M_e+lM_j$.

The determinant test at $L=1$ uses
$B_e B_j\prod f_i$ multiplied by the absolute
discriminant of each possible quadratic orbit
at a repeated codegree. A cubic orbit has square
discriminant and we omit the test at four equal
codegrees. The counts are as follows. The ordinary
test uses the join in Section~\ref{sec:signed12four},
allowing also odd static codegrees on the signed list.
\[
\begin{array}{c|rr}
 &\text{signed lists}&\text{with an ordinary list}\\\hline
 L>1&4&1\\
 L=1&254&130
\end{array}
\]
At $L>1$ the remaining signed list has
$(e,k)=(0,144)$, $(j,k_J)=(3,6)$, and
$4,8,18,18$. The pair of eighteens over $K$
fills a dyadic block by the different and has
mass $1/9$. The ordinary pairs $(4,144),(2,144)$
and four static entries $4,4,4,8$ have no
two-position block of this mass.

\subsection*{Two integral classes}

For $L=1$ the following details specify the reduction
to eight spectra. First impose equal odd multisets
by dyadic transfer. With $h_0=3t+\sqrt{7t(1-t)}$
require
\[
 \begin{gathered}
  8\sum_{\substack{g\ {\rm ordinary\ static}\\3\nmid g}}
               (1/g-1/8)^2\le h_0,\qquad 3L_R-1+t\le h_0,\\
  2\sum_{f_i\ {\rm odd}}(1/2-3/f_i)^2+
  2\sum_{f_i\ {\rm even}}(1/2-2/f_i-\sqrt{8/f_i})_+^2\le4h_0 .
 \end{gathered}
\]
Use \eqref{eq:threeuniform}, Proposition~\ref{li:constant}
and \eqref{eq:12singdef}. This leaves $58$ lists.
The following calculations are in
\rankfile{checks/signed12join.py}{\nolinkurl{checks/signed12join.py}}.

Let $\beta$ be the value of $X$ at $J$ and
$b=\Tr(\beta/P_j)$. The positive integer $b$
and the four positive integral static evaluations
$r_i$ satisfy
\[
           U+lb+\sum_i (k/f_i)(r_i-1)=A .
\]
To list $\beta$ divide by $u^{\lfloor j/2\rfloor}$.
At even $j$ this gives $b/2+v\sqrt3$ with $b$
even and $12v^2<b^2$. At odd $j$ it gives
$b+v+v\sqrt3$ with $(2v-b)^2<3b^2$. These
formulas also show integrality of $b$.
Use the integrality of the unit coefficients
of the following classes, with $X^\sigma$ as
in Lemma~\ref{lem:fourmate}.
\[
 \begin{gathered}
 X^a-(X^\sigma)^a,\quad X^a(W^b-1)
     \quad(0\le a\le5,\ b=-1,1,2),\\
                   X^a(X^\sigma)^b\quad(0\le a,b\le3).
 \end{gathered}
\]
There are $24$ choices on $16$ lists. In every
case the four static evaluations are one.

No static character field on these lists contains
$K$, by the multiplicities and the test at six.
Thus $b_i=\chi_i(Z)$ is integral, even at even
$f_i$ and one at odd $f_i$. Enumerate these
integers with $|b_i|\le\min(f_i/\sqrt2,\sqrt{8f_i})$.
Use $r,p$ as in the calculation of \eqref{eq:12singO},
and require
\[
  p\ge0,\quad r^2/2+2\sum b_i^2/f_i^2\le1,\quad
  D_0\le4h_0,\quad
  r\le h_0-2t+\sqrt{1/3-2\delta_D^2}
                 -\delta_J+2\sqrt{2pw_J/T_j}.
\]
The last bound follows by writing $r=Q_E+Q_J$
and using $1/J\le2w_J/T_j$. At this step
\rankfile{checks/signed12join.py\#L128}{\texttt{compatible}}
uses the larger upper bound $3t+\sqrt{7t}$ for $h_0$.
Now $k\le20000$. Use \eqref{eq:12signedrow}
and \eqref{eq:sfourparity} on the two pairs.
Impose the unit and sum projection, Parseval
with even integral squared length at most eight,
\eqref{eq:12singdef}, and the difference projections
with $O\ge\delta_D^2$. Finally take the unit
coefficients of
\[
            (W^a-1)Z^b,\quad (X^a-1)Z^b
                          \qquad(a,b=1,2).
\]
Only the two pairs contribute. These tests give
the following table.
\[
\begin{array}{c|cc|l}
 n &(e,k)&(j,k_J)& (f_1,f_2,f_3,f_4)\\\hline
 4&(0,60)&(3,10)&(4,4,10,15),\ (4,5,6,20)\\
 6&(0,300)&(2,12)&(4,5,5,100)\\
 6&(0,240)&(4,48)&(4,4,10,10),\ (4,5,5,20)\\
 6&(2,240)&(4,60)&(4,4,8,8)\\
 6&(2,360)&(4,90)&(4,4,6,6)\\
 8&(0,912)&(5,38)&(4,6,6,8)
\end{array}
\]

\subsection*{Excluding the eight spectra by congruences}

The dimension character generates $K=\Q(\sqrt3)$ even
for rational $E$, by Proposition~\ref{li:fields} since the
universal grading is trivial. The pair $J,J'$ also
has field $K$. By the discriminant the last line of
the table requires an imaginary pair over
$\Q(\sqrt{-3})$ at six. As the only imaginary pair
it would require $6/3$ to be a square, by taking the
squared length of the difference on the single dual
pair. On the other lines the same discriminant test
allows only rational static rows, a Gaussian pair
at two fours, or the required pair over $\Q(\sqrt5)$
at the two fives of $(4,5,5,20)$. Indeed a Gaussian
pair at ten has impossible imaginary squared length
five on dual pairs. At eight it would have to
use two dual pairs, and in the presence of the
Gaussian fours it could not be perpendicular to
their imaginary parts.

Apply Proposition~\ref{li:conductor} to the commutative
signed order over $\Z_\ell$. A rational row with
$v_\ell(f)=1$ must meet exactly one other local
factor, totally ramified with conductor equal to
the maximal ideal. The two factors have the same
residue. At five, $K$ is inert and a row of codegree
$100$ has too large a conductor. Thus in the first
four spectra in reading order the rational rows at
\[
           (10,15),\quad (5,20),\quad (5,5),\quad (10,10)
\]
agree modulo five. Their differences have squared
lengths $25,25,10,20$. The first two would have
singleton support, impossible by orthogonality to
the nowhere-zero dimension row. The others fail
divisibility by $25$. For $(4,5,5,20)$ the rational
row at twenty meets the pair at five. Twice this
row minus the sum of the pair is integral and
divisible by five, yet has squared length $90$.
For $(4,4,6,6)$ the rational sixes agree modulo three.
Indeed $v_3(E)=v_3(J)=2$ with $v_3(3)=1$, so both
conductor exponents in $K$ are $2\cdot2-1=3$.
The difference has squared length $12$, impossible
modulo nine.

It remains to exclude $(4,4,8,8)$. Here
$E=240u$, $J=60u^2$ with $u=2+\sqrt3$. The two
$K$-factors belong to the same block at both three
and five. Indeed $\Tr_K(1/E)=1/60$ is nonintegral
at both primes, the static masses are integral there
and a block idempotent has integral unit coefficient.
Write the rows at $E,J$ as $p+v\sqrt3,P+H\sqrt3$
with integral vectors. At three the residue field
is $\mathbb F_3$, so $p\equiv P\bmod3$. At five
the reductions agree up to the involution of
$\mathbb F_{25}$. Direct agreement would give
$E+J\equiv0\bmod25$ by squaring the row difference,
whereas $E+J=900+480\sqrt3$. Hence $p\equiv P$,
$v\equiv-H\bmod5$.

Put $c=(p-P)/15$ and $b=(v+H)/5$. The pairs $p,v$
and $P,H$ are mutually orthogonal with Gram matrices
\[
 \begin{pmatrix}240&120\\120&80\end{pmatrix},\qquad
 \begin{pmatrix}210&120\\120&70\end{pmatrix}
\]
by orthogonality of the four characters. Thus $c^2=2$
and the vectors
\[
        b,\quad r=v-4c-3b,\quad s=p-8c-4b+r
\]
are perpendicular to $c$, with squared lengths six,
pairwise inner products $-2$ and unit coordinates
$0,0,1$ respectively. Also $(-b-r-s)^2=6$.

By \cite[Theorem~1.1]{BSP} each signed dimension
$d_i=p_i+v_i\sqrt3$ divides $E$, hence $240$, since
$d_i^2$ is the squared norm in the original category.
In particular $N(d_i)$ has no prime divisor outside
$2,3,5$. Choose signs and permute nonunit positions
so $c$ is one in two positions and zero elsewhere.
On these two positions the entries of $b,r,s$ are
$(B,R,S)$ and its negative. Each of $B,R,S,B+R+S$
has absolute value at most one by the four squared
lengths. The two corresponding dimensions are
\[
  8\pm(4B+S-R)+\big(4\pm(3B+R)\big)\sqrt3 .
\]
Of the ten triples up to simultaneous sign only
$(0,0,0)$ and $(1,-1,-1)$ pass the norm test.
Indeed, taking the first nonzero entry positive,
the other eight triples in lexicographic order
give forbidden norm divisors $11,13,13,61,11,13,13,23$,
respectively. In the second surviving case, deleting
the two positions and the unit leaves $r,s$ with
squared lengths $4,3$ and inner product $-4$,
contradicting Cauchy's inequality.

Thus $b,r,s$ vanish on the support of $c$. On the
five remaining nonunit positions we may take
$b=(1,1,2,0,0)$. There $r,s$ have squared lengths
$6,5$ and inner products $-2$ with $b$. Hence
$r_3\in\{-2,-1,0\}$ and $s_3\in\{-1,0\}$ by
$r_1+r_2+2r_3=s_1+s_2+2s_3=-2$ and the lengths.
The dimension $8+s_3-r_3+(6+r_3)\sqrt3$ has norm
$33,52,-11,6,-59,-44$ in lexicographic order,
forcing $(r_3,s_3)=(-1,0)$. The other four entries
of each vector have squares summing to five, hence
absolute values $2,1,0,0$ in some order. Thus
$r_1+r_2=0$ forces $r_1=r_2=0$, and $s_1+s_2=-2$
forces $\{s_1,s_2\}=\{-2,0\}$. At one position the
dimension is $4+3\sqrt3$, of norm $-11$.
\end{proof}
\section{Two supplementary signed pairs at twelve}
\label{sec:signed12tiny}

Suppose the hypotheses of Theorem~\ref{thm:signed12one}
hold and there is no spherical structure. Use
$E,I,J$ for the three pairs, allowing $E=E'$,
and $f\le g$ for the other codegrees. Let $e,i,j$
be the indices in that order, with $i,j\ge1$.
Write
\[
 x=t+w_I+w_J=1-1/f-1/g,\qquad
          k=k_E,\quad b=k_I,\quad l=k/k_J .
\]
There is no restriction on the order of $I,J$
unless specified. Set $D_1=1$ at two rational
static characters. Otherwise $f=g$ and $D_1$
is the absolute discriminant of their quadratic
field, with $D_1\le f$ and $D_1\mid2f$.

\begin{lemma}\label{lem:12tinymass}
We have
\[
  12 B_e B_i B_j f g D_1\text{ square},\qquad
  5/8\le x<.889,\quad w_I,w_J>1/50.
\]
If $n\ge7$, then $l^2 B_e/B_j>1$.
\end{lemma}
\begin{proof}
Use the discriminant as in
Section~\ref{sec:signedhigh}, including the
biquadratic argument in case of a repetition.
Checking $1/f+1/g>3/8$ gives no possibility.
By the proof of \eqref{eq:12singmass},
$t+w_I<.601$ and similarly for $J$. Indeed
index one gives $w_I\le1/4$ as in
Section~\ref{sec:signed12four}. For the upper
bound on $x$ one can assume both masses exceed
$1/4$. We have $16t^2<2O$. With both indices
at least three use
$x^2<(54/25+1/16)/3$. With one at two the
corresponding mass is $1/3$. If the other
index is at least three use
$x<1/3+\sqrt{(1/3-1/12)(27/25+1/16)}$.
Two indices at two are immediate.

For $n\ge7$, $t\le.27s$ by the gap estimate
in Section~\ref{sec:signed12four}. Indeed the
even gap gives at most $C_5/C_7=11/41$ for
positive indices, and index zero gives at most
$2/41$. At odd gap use $q\ge6$ if $n$ is odd
and $q\ge1$ otherwise. If $l^2B_e=B_j$ then
$l=1$, $B_e=B_j$ and the same estimate gives
$w_J\le.27s$. Thus
\[
             2O\ge 2\rho_n s^2>6.84(t+w_J)^2 .
\]
At $i\ge4$ this gives
$x^2<(49/48+1/6.84)/3<(5/8)^2$. At $i\le3$
we have $w_I\le3/8$ or $w_I=1/2$. In the
last case $6.84/64+25/108>1/3$, and in the
first even $6.84/16>1/3$.
\end{proof}

\begin{proposition}\label{prop:12tiny}
With two supplementary pairs as above,
$t>1/50000$.
\end{proposition}
\begin{proof}
Assume $t\le t_*=1/50000$ and put
$H=4(3t_*+\sqrt{7t_*})<.048$. Use $a,d$ for
the half-traces of the indicator values at $f,g$,
and set
\[
 \begin{split}
 R&=H-2\left((a+2)/f-1/2\right)^2
       -2\left((d+2)/g-1/2\right)^2,\\
 r&=1-a/f-d/g,\qquad p=8-a^2/f-d^2/g .
 \end{split}
\]
By the proof of Lemma~\ref{lem:fourboundary}
\begin{equation}\label{eq:12tinydef}
  (Q_E+2t)^2+\sum_{F=I,J}(2w_F+Q_F-1)^2\le R .
\end{equation}
Hence $|(a+2)/f-1/2|<.155$, and similarly at
$g$. As $|a|\le\sqrt{8f}$, both codegrees are
at most $90$. Six is impossible since its value
is even by Section~\ref{sec:signed12one}.
An odd codegree has indicator value one, leaving
five and seven. Neither can repeat by the
discriminant. For a five the other codegree
must be $10h^2$ or $15h^2$ with integral $h$.
Since five is inert in $K$ the five-row needs
the other rational axis in its block at five.
Indeed no moving position can supply a single
totally ramified factor there. This is the
valuation-one conductor argument of \cite{R7}.
Integrality of the mass of the two axes at five
is impossible. At seven the other codegree
would likewise be $14h^2$ or $21h^2$, and the
same local test requires at least $189$.

Order $I\le J$. Then $I\le30000$. Otherwise
sum the four coordinates
$\delta_F,\delta_F+\epsilon_F$ for $F=I,J$.
Their sum is at least
\[
 2-\sqrt{2H}-8/30000-2\sqrt{16/30000}>1.64
\]
by \eqref{eq:12tinydef} and Parseval. But the
sum of their squares is at most $2/3$.

Here are the details of the short calculation in
\rankfile{checks/signed12tiny.py}{\nolinkurl{checks/signed12tiny.py}}. At $f,g$ use
even values on singletons, and allow any
common integral mean at equal codegrees. The
latter must be conjugate by the discriminant.
Require
\[
   R\ge0,\qquad r^2\le px,\qquad
   2(a/f)^2+2(d/g)^2+r^2/3\le1,\qquad
   |2x+r-2|\le\sqrt{2R}+H/4 .
\]
For $I$ use $b<50C_i$ and \eqref{eq:12signedrow},
including \eqref{eq:sfourparity} unless
$0<x-2w_I\le t_*$. Write $w=w_I$, $y=x-w$,
$Q=Q_I$, and $p_I=\Tr_K(\chi_I(Z)^2/I)$. Then
\[
 \begin{gathered}
   1/J\le v=\min\left\{\frac{2}{\Tr_K I},
        \frac{2(\operatorname{den}(y)t_*)^2}{y-t_*}\right\},
       \qquad \delta_I^2+(y-t_*-2v)_+^2<1/3,\\
   R_1=R-(2w+Q-1)^2\ge0,\qquad
   |r-Q+2y-1|\le\sqrt{R_1}+H/4, \qquad
   (r-Q)^2\le y(p-p_I),\\
   2O+(\delta_I\pm\epsilon_I)^2+
    \left(|y\pm(r-Q)|-t_*-2v-
             \sqrt{(t_*+4v)(p-p_I)}\right)_+^2\le1/3 .
 \end{gathered}
\]
For $v$ use $J\ge I$ and the denominator
argument of Section~\ref{sec:signed12one}.
For the radical in the last bound use
$|Q_E|+2|y_J|$ and Cauchy--Schwarz.
The six remaining choices all give
$O<.022$ and $w_J>.45$. Their distinct data
$(f,g,i,b)$ are
\[
 (4,8,1,6),\quad(4,8,1,8),\quad(4,12,1,6),
       \quad(8,24,2,12),\quad(12,12,2,12).
\]

Every ordinary static codegree is even by dyadic
transfer and none is four by \eqref{eq:threeuniform}.
With $h\ge2$ ordinary moving pairs we would have
\[
      O\ge(1-(8-2h)/6)^2/(27/25+3(h-1))>.022 .
\]
Hence there is only the dimension pair, and
$s^2\le27O/25$. At least three of the six static
codegrees must be six, since $2/6+4/8=5/6$.

All signed residues at two are rational over
$\F_2$. Indeed $I,J$ are distinct by the list
and their masses. At the two twelves the possible
discriminants are $12,\pm8,-3$. In the last
case there is a sole dual pair and the difference
of rows divided by $\sqrt{-3}$ has squared length
eight there, hence both entries are even.
In all cases the two twelves have the same
residue. It follows as in
Section~\ref{sec:signed12one} that every ordinary
six is rational. Its block has size two, three
or five. At odd size the signed part must have
a rational static row of codegree divisible by
four, incompatible with the squared length of
the six modulo four. At size two the ordinary
mass lies in $(1/6,1/3]$. Two twelves give
only $1/6$, and the pairs $E,J$ are excluded
by their masses. Thus only the block of $I$
is available for the sixes, which is impossible.
\end{proof}

\begin{proposition}\label{prop:12mid}
In fact $t>1/2000$.
\end{proposition}
\begin{proof}
Let $1/50000<t\le t_*=1/2000$.
Keep the preceding notation, with this new $t_*$
in $H$. We now have $f\le18$ by the upper
bound on $x$, and $g\le400$ since
$\sqrt{H/2}<.349$ and
$|d|\le\sqrt{8g}$. Also $r>0$. Indeed $r=0$
would require both indicator ratios to be $1/2$
by the sum projection, with equality. Applying
$S$ at the vacuum as in
Section~\ref{sec:signed12four} would give
$t=1/f+1/g=1-x$, impossible.

The two sums of $\delta_F$ and $\delta_F+\epsilon_F$
on $F=I,J$ are bounded above by $\sqrt{2/3}$.
Thus for any $v_0\ge1/I$, as $I\le J$,
\[
 \begin{split}
  x-t_*-4v_0&<\sqrt{2/3},\\
  x+r-t_*-4v_0-\sqrt{(t_*+8v_0)p}&<\sqrt{2/3}.
 \end{split}
\]
Use Parseval on $Q_E+2y_I+2y_J$.
The tests on the static rows in
Proposition~\ref{prop:12tiny}, now allowing
all $4\le f\le18$ and $f\le g\le400$,
leave no solution with $v_0=1/5000$. Use the
discriminant test, half-trace one at odd lengths,
even values on singletons and at six, and an
integral common mean at a repetition.

Thus $I<5000$. Retain the two displayed bounds
with $v_0=1/I$ and replace $2/\Tr_K I$ by this
same value in the bound for $v$ at $J$.
Applying the remaining indicator tests gives
$230$ choices of $(f,g,i,b)$ with
\[
    y=x-w_I=N/R_0,\qquad
    R_0\mid L=\operatorname{lcm}(f,g,b)\le900
\]
in lowest terms. The calculation is in
\rankfile{checks/signed12middle.py}{\nolinkurl{checks/signed12middle.py}}.

Now $m=l^2 B_e/B_j>1$. For $n<7$ equality would
give $k=k_J<50C_j\le700$, whereas $k\ge2000$.
Use the two-pair calculation in
Section~\ref{sec:signed12four}, with $L$ as
above, $2000 C_e\le k<50000 C_e$ and
$k=R_0(C_e+lC_j)/N$. Here $L$ clears both
static rows even at nonrational evaluations.
In addition to the different, divisibility,
energy and discriminant tests there, impose
\begin{equation}\label{eq:12threeW}
    \sum_{F=E,I,J}(k/k_F)M_h T_h^v\equiv0\pmod k
              \qquad(v=0,1,2)
\end{equation}
where $h$ denotes the index of $F$. On dividing
the left sides by $k$ we obtain the unit coefficients
of $(W+W^{-1}-2)(W+W^{-1})^v$, since the factor
$W+W^{-1}-2$ contributes $T_h-2$ on a pair and
vanishes on the static positions. No signed list remains.
\end{proof}
\section{The scale in the two-pair problem at twelve}
\label{sec:signed12large}

\begin{theorem}\label{thm:12scale}
In the situation of Section~\ref{sec:signed12tiny},
the dimension multiplier satisfies $k\le100000$.
\end{theorem}

\begin{proof}
Suppose $k>100000$. Then $1/2000<t$ gives
$C_e>50$, hence $e\ge6$ and $n\ge7$. We will
use
\begin{equation}\label{eq:12scale}
  t\le .27s,\qquad 2O>27t^2,\qquad
  w_I,w_J<.58,\qquad 5/8\le x<.88 .
\end{equation}
For the individual masses use the earlier bounds
through index three. At four, $14/24$ exhausts
the energy and the next multiplier is thirty.
At higher indices $\rho_i\ge722/726$. The
bound $.88$ follows already from the estimates
in Lemma~\ref{lem:12tinymass}.

We explain a common calculation at a prescribed
$(n,e,q,k)$. For a moving slot of index $i<n$
and multiplier $b\mid k$, write $r=k/b$.
Use $B_i\mid rB_e$, $12\mid b^2 B_i$, $w_I>1/50$,
and omit $(1,2)$. With the two supplementary
slots impose the energy using $O\ge\delta_D^2$,
$\max(i,j)\ge2$, the different at an unrepeated
slot, and \eqref{eq:12threeW}. One can join on
the first two residues in that formula.
Complete the sum with two divisors $f\le g$ of $k$
by trying $4\le f\le18$, setting
\[
      A=C_e+r C_i+l C_j,\qquad
        g=\frac{k}{k-A-k/f},
\]
and testing the discriminant.
This calculation is \rankfile{checks/signed12direct.py\#L47}{\texttt{spectrum}} in
\rankfile{checks/signed12direct.py}{\nolinkurl{checks/signed12direct.py}}. Throughout,
$k_D=k/q$ and $k$ must satisfy the dimension
tests of Section~\ref{sec:signed12four}, including
the equality of prime supports.

\subsection*{At least one smaller member of the list $I,J$}

Set $Y=2000000$. First consider a pair of static
characters whose field could be $K$. This requires
$f=g=12$ by $x<.88$, the different and the
exclusion of $K$ at six. In fact we handle all
occurrences of $12,12$ together. Let $i\le j$.
Then $j\ge3$ by the mass, and $i\le3$ since
\[
                 (2\cdot49/48+1/27)/3<(5/6)^2 .
\]
The test
$\delta_I^2+(5/6-w_I)^2/(27/25+1/27)<1/3$
leaves $(i,b)=(1,4),(2,12),(3,6),(3,8)$.
Use $L=\operatorname{lcm}(b,12)$ and $y=5/6-w_I$
in the calculation of Proposition~\ref{prop:12mid},
now with $k<2000 C_e$. There is no result.

Assume next that $I\le Y$, interchanging $I,J$
if necessary. The static evaluations of $X$ are
now rational. We have $i\le10$ as $I w_I=1+u^i$,
and $b\le10000$ by $b^2 B_i=I I'<50Y$.
Indeed for $i\le5$ one has $b<50C_i\le700$ and
$B_i\le6$. For $i\ge6$ use $b\le50C_i-1$ and
$(1+u^i)/C_i=\sqrt{B_i}u^{i/2}\ge u^3>50$,
so $I'=(1+u^{-i})b/C_i<50$.
For each $i$ take the extreme multipliers of
the list given by
\[
  I\le Y,\qquad 12\mid b^2B_i,\qquad b<50C_i,\qquad
  \delta_I^2+(5/8-w_I)_+^2/3.1<1/3,
\]
omitting $(1,2)$. The last test uses
$1/\rho_j+1/27<3.1$. Denote the interval so
obtained by $[a_i,b_i]$.

In the two-pair argument use $L=b$.
With $d,g_*$ as in Section~\ref{sec:signed12four}
and $m=l^2 B_e/B_j>1$, we get
\begin{align}
 l&\mid b g_*,\quad l\mid g_*(T_e-T_i),
                         \label{eq:12largel}\\
 r&\mid\gcd\big(g_*(T_e-T_j),4d^2(m-1)/B_e,M_e+lM_j\big).
                         \label{eq:12larger}
\end{align}
For the second divisibility on $l$ interchange
the supplementary pairs. These are the congruences
of \cite[Lemma~12.5]{R7}, also valid at a repeated
pair. Here $d<(2s/t)^2<2000^2$, $N(\alpha)<2000$
and $C_n\le k\le 4\cdot10000^3 d^4$.

The search in
\rankfile{checks/signed12short.py}{\nolinkurl{checks/signed12short.py}}
proceeds as follows. Take the gap
$\Delta=n-e$ with $T_\Delta\le2000^2+2$,
the parity of $e$, and $q$ with $B_n\mid q B_e$,
$a=q^2 B_e/B_n<2000$, $a^2+1<aT_\Delta$,
$d=a(T_\Delta-2)<2000^2$. List $e$ subject
to the bounds just obtained and
\[
       100q C_n\le 43k,\qquad
       100000<k<2000 C_e,\qquad
       k\le4\cdot10000^3 d^2 g_*^2 .
\]
At fixed gap and parity the ratio $C_n/C_e$
increases with $e$ and $C_n$ increases as well.
For $i,j<n$ write $l=p h$ where $p\mid g_*$
and $(h,g_*/p)=1$. By \eqref{eq:12largel},
$h\mid T_e-T_i$ and $h\mid b$, so use
$1\le h\le b_i$ even when $e=i$. Impose
$k/50<lC_j<.58k$, then take divisors $r$ in
\eqref{eq:12larger} with $l\mid M_e+rM_i$.
Finally take $b$ in its interval with
\[
 b\mid\gcd\big((M_e+lM_j)/r+M_i,\;
                 M_i(T_i-T_j)(T_i-T_e)\big),
       \qquad k=rb,\qquad 5k/8\le A<.89 k .
\]
For the second term of this gcd use
\eqref{eq:12threeW} with polynomial
$(X-T_j)(X-T_e)$. Apply the tests at prescribed
scale described above. There are $123$ ordered
lists including the dimension parameters.
None admits an ordinary spectrum, using the
ordinary reciprocal sum and $W$-moment modulo
two as in Section~\ref{sec:signed12four}.

\subsection*{Both $I,J$ larger than $Y$}

Here $i,j\ge9$ since $1+u^i>Y/50$.
Thus $n\ge10$ and $\rho_n>.9999$. We make the
estimates of Section~\ref{sec:signedtwelve}
effective. Since $2E\ge B_e k^2t$, we have
\[
 P=1/E+1/I+1/J<1.4\cdot10^{-6},\qquad
       2P+2\sqrt{8P}<.0068 .
\]
Moreover $\rho_e\ge\rho_6$ and $2O+\delta_E^2
\ge28t^2$, so
\[
 28t^2+(x-t-2\cdot10^{-6})^2/2\le1/3,\qquad
                  x<.824,\quad t<.084 .
\]
Use $a,b_0$ for the half-traces at $f,g$, put
$z=a/f+b_0/g$ and $p=8-a^2/f-b_0^2/g$. As
in Proposition~\ref{prop:12mid}, $z<1$. The sum
$L$ of the three coordinates
$\delta_F+\epsilon_F$ satisfies
\[
       1+x-z-.0068<L\le\sqrt{1-6O}.
\]

In fact $z>x$. Otherwise $L>.9932$ and
$z>x-.0068$, so $p\le8-z^2/(1-x)<7$.
For the coordinate $v=\delta_E+\epsilon_E$
we have
\[
 v\le t+\sqrt{7t}+2\sqrt{8/E}<.163+12t ,
\]
using $\sqrt{7t}\le7/44+11t$. It would follow that
\[
 \begin{split}
  1/3&\ge 27t^2+v^2+(L-v)^2/2\\
     &\ge .9932^2/3+(.9932/3-.163)^2/6>1/3 ,
 \end{split}
\]
by completing the square. We can thus use exactly
the table of $42$ possibilities in
Section~\ref{sec:signedtwelve} and the exclusion
of the five there.

\subsection*{A rational four}

When $f=4$ we have $a=2$. Use the column of
Lemma~\ref{lem:signedextra}. All the arithmetic
hypotheses on the column hold by the proof in
Section~\ref{sec:signedtwelve}, which only uses
the entries of the table and the block sizes.
The proof of Lemma~\ref{lem:signedextra} through
\eqref{eq:signedtrace} applies at the present
finite scale since $t<.084$. Denote the two
signed $q$-entries there by $v_1,v_2$. Then
\[
  v_1+v_2=1/2-t,\qquad 2/v_i\in\mathcal O_K .
\]
If $D_0 v_i$ are both integral over $\Z$, then
$2D_0s,2D_0t$ are integers by \eqref{eq:signedtrace}
and integrality of the ratios $p_i/q_i$.

We can take $2D_0 t\le120$. Indeed, if the entries
are irrational they are conjugate. Projecting
as at the end of that lemma before passage to
a limit gives
\[
  (v_1-v_2)^2+2O+H_T\le1/3 .
\]
Thus $4v_1v_2\ge(1/2-t)^2+27t^2+
(5/8-t-2\cdot10^{-6})^2/2-1/3>.08$.
Take $D_0=|N(2/v_1)|<200$. If both are rational,
arrange $v_1\ge v_2$ and put $v_1=2/h$, $v_2=2/m$.
Then $1\le h\le9$. Take $D_0=h|m|$. At $h=4$
we have $v_2=-t$, and at $h=5$ we have
$v_2>.016$. At all other $h$ we have
$|v_2|>.08$. These give the stated bound.

Consequently
\[
 \frac{C_e}{\gcd(C_e,q C_n)}=\operatorname{den}(s/t)\le120,
             \qquad C_e\le120 q\sqrt{T_{n-e}-2}<600000 .
\]
For the gcd estimate take norms after subtracting
$1+u^e$ from $1+u^n$. Also $q C_n\le860 C_e$.
The function \rankfile{checks/signed12long.py\#L10}{\texttt{four}} in
\rankfile{checks/signed12long.py}{\nolinkurl{checks/signed12long.py}} checks these bounds
and the gap and norm conditions on $q$. The
$125$ triples have $C_e\le194$. Now $t<.00194$
contradicts
\[
       1/2\le4(2t+Q_E)\le4(3t+\sqrt{7t})
\]
at the four-coordinate of \eqref{eq:12tinydef}.
Here the first inequality uses the underlying
norm bound before replacing its right side by $H$.

\subsection*{The six and the eight}

For $f=6$ or $8$ we have $L>7/8-.0068=.8682$,
and $L>.9307$ at eight. The signed dimension
block must contain another moving pair. Indeed
if $Q_E\le t$ then $v\le2t+.0036<L/3$ and
\[
    1/3\ge 27t^2+(2t+.0036)^2+(.8682-2t-.0036)^2/2
\]
is false by minimization. Thus $Q_E>t$, and the
block assertion follows from the strict positive
excess at both static positions.

The block argument of Section~\ref{sec:signedtwelve}
now applies. There are at most two blocks at
two, every ordinary static codegree is even,
and at $f=6$ there is at most one ordinary four
and one ordinary six. At $f=8$ allow two ordinary
fours if there is no ordinary six. In the presence
of a six the argument gives at most one of each.
In detail, the block of a six then has size two
and consists on the signed side of one of $I,J$.
Two ordinary sixes there would give signed mass
$1/3$ with indicator sum $1/3$. The corresponding
plus coordinate exceeds $2/3-2/Y-2\sqrt{8/Y}$,
already impossible.

The following bounds result:
\[
\begin{array}{c|cc}
 f &O&s\\\hline
 6&<.0411&<.203\\
 8&<.0224&<.122
\end{array}
\]
Indeed use $6O\le1-L^2$. At eight the bound on
$s$ follows from
\[
     2\cdot.9999s^2+(13/16-.27s-2\cdot10^{-6})^2/2
                                     \le 1/3 ,
\]
which fails from $.122$ on. With three ordinary
moving pairs their total mass is at least $7/12$
at $f=6$ and $1/2$ at $f=8$, and the sum of
the three inverse $\rho$'s is at most $7.001$.
This exceeds the energy allowance in either
case, and four pairs are even easier. With two
pairs the mass is at least $1/3,1/4$ respectively.
The same test forces the other pair to be at
index one, of mass $w=1/4$ or $1/6$ by the
bound on $s$ and the exclusion of $(1,2)$.

Put $w=0$ if the dimension pair is the only
one. Every ordinary static codegree is at most
$400$. Indeed, omitting the largest of them leaves
at most $1/4+1/6+3/8$ at $f=6$ and $2/4+3/8$
at $f=8$, counting also $w$ in these bounds.
Now use the bounds on $s$. The function
\rankfile{checks/signed12long.py\#L28}{\texttt{ordinary}} in \rankfile{checks/signed12long.py}{\nolinkurl{checks/signed12long.py}}
lists the six or four static codegrees in order,
using the restrictions on fours and sixes and
the bounds in the table with $O\ge.9999 s^2+w^2/3$.
It gives $267$ masses $s$ with largest numerator
$433$.

\paragraph{An explicit primitive divisor test.}
Let $P(n)$ be the part of $C_n$ on primes at
which $u$ has residue order $2n$. At such primes
the entire part of $k$ on this support divides
\[
              A_0=\sum_{\text{signed index }e}k/k_F
                            <1/t<2000
\]
with one term per pair. Indeed interpolation on
$W$ at $u^e$ isolates those positions in residue
as in Proposition~\ref{prop:vanobstruction}.
All other exponents lie strictly between $-n$
and $n$, and $e>0$. Their contribution after
isolation is zero, and the remaining $A_0/E$
is integral there. Thus $P(n)$ divides $A_0$
times the numerator of $s$.

For the numerical cutoff we use, at $u=2+\sqrt3$ and $n\ge7$,
\[
     2nP(n)\ge |N(\Phi_{2n}(u))|^{1/2}
                >u^{\sqrt n}(1-1/(u-1)).
\]
By reciprocity $u^{-\varphi(2n)/2}\Phi_{2n}(u)$ is a
rational integer, the positive square root of the norm.
A prime away from $2n$ in it gives order $2n$ for $u$,
so its part divides $C_n$ by $N(1+u^n)=B_n C_n^2$
with $B_n=1,6$. A prime $p\ge5$ dividing $2n$ contributes
at most $p$ by the binomial calculation in
Section~\ref{sec:vanishing}. At three only $2n=2\cdot3^a$
matters. The first step has $\Phi_6(u)=3u$ and subsequent
steps have valuation gain one by the binomial expansion.
At two only powers of two occur, when
$\Phi_{2n}(u)=1+u^n$ has square root of the norm
$T_{n/2}\equiv2\bmod4$
by $T_{2i}=T_i^2-2$. For the strict lower bound,
reciprocity and the product formula give
\[
   |N(\Phi_{2n}(u))|^{1/2}
     \ge u^{\varphi(2n)/2}\prod_{i\ge1}(1-u^{-i}).
\]
The product exceeds $1-1/(u-1)$. Also $\varphi(2n)^2\ge4n$
for $n\ge7$. Multiply the factors $p^{b-2}(p-1)^2$ of
$\varphi(2n)^2/(2n)$ at $p^b\Vert 2n$, distinguishing
$v_2(2n)=1,2,\ge3$.
The estimate gives $n<400$ since $P(n)\le866000$.
For each $10\le n<400$ compute $P(n)$ by stripping
from $C_n$ all prime factors of $T_d-2$ for proper
divisors $d$ of $2n$, just by repeated gcd.
The test $P(n)/\gcd(P(n),\operatorname{num}(s))
\le2000$ gives $n\le30$.

Finally take $k_D=C_n/s$, $6\le e<n$ with
$C_e>50$, and $q$ with $100000<k=q k_D<2000 C_e$.
The dimension conditions and the bound $A_0<1/t$
on the part of $k$ above give $607$ choices.
None admits a signed spectrum with $f=6$ or $8$
and both $I,J>Y$ by the prescribed-scale calculation.
This proves Theorem~\ref{thm:12scale}.
\end{proof}
\section{Exclusion at discriminant twelve}
\label{sec:signed12end}

\begin{theorem}\label{thm:12end}
There is no simple commutative Grothendieck ring
of rank eight with dimension field $\Q(\sqrt3)$.
\end{theorem}
\begin{proof}
The spherical case is Corollary~\ref{cor:quadraticspherical}.
Otherwise the signed order is commutative by
Proposition~\ref{prop:signedscalar}, with exactly
two supplementary pairs of irrational codegrees
by Theorem~\ref{thm:signed12one}. The calculation
below allows both a repeated pair and $e=0$.

\paragraph{The two orders.}
Take $2\le k\le100000$ even by
Theorem~\ref{thm:12scale}. Use $2000 C_e>k$,
$48 C_e^2<k^2$, $n\ge\max(3,e+1)$, $q\mid k$,
$100q C_n\le43k$, $12\delta_D^2\le2$ and
the dimension tests in
Section~\ref{sec:signed12four}. In particular
$T_n-2\le k^2$. Use the prescribed-scale test
of Section~\ref{sec:signed12large} and the
ordinary completion of Section~\ref{sec:signed12four}.
Allow odd ordinary static codegrees from the signed list.
The counts in \rankfile{checks/signed12end.py}{\nolinkurl{checks/signed12end.py}}
are as follows, including $n,q$ in the signed
parameters.
\[
\begin{array}{lr}
 \text{signed spectra}&1632\\
 \text{pairs of spectra}&299\\
 \text{after the moment and norm tests}&204\\
 \text{after comparison of dyadic blocks}&27\\
 \text{distinct signed parameters among these}&3
\end{array}
\]
For the third line use equality of odd multisets
and equality modulo two between the two orders
of the moments in \eqref{eq:12threeW} after
division by $k$, for $v=0,1,2,3$. Impose the first and last
inequalities of the initial test in the paragraph
\emph{Two integral classes} of
Section~\ref{sec:signed12one}, using the two
static positions on the signed side.

On the fourth line partition the two lists,
keeping the two positions in each moving pair
together, including $E,E'$ even if $e=0$.
This is necessary by inertia at two, also at a
repeated pair, where one may pair the conjugate
codegrees within each block. Require that the mass of
each part have odd denominator in lowest terms,
matching the parts
by size and mass. A part has at most one ordinary
four. Moreover a four and a six cannot occur
in the same part on either side or across the
two sides by the residue argument of
Section~\ref{sec:signed12one}. Exclude the
signed static list $6,6$ with $I\ne J$. By
the discriminant it needs a pair over
$\Q(\sqrt{-3})$, impossible for a sole imaginary
pair at six.

\paragraph{A conductor of exponent one.}
The last three signed spectra are as follows.
The last column gives the dyadic conductor exponents
on $E,I,J,f,g$ in this order, taking two quadratic
factors at a repeated pair for the moment.
\[
\begin{array}{cc|ccc|c|c}
 n&q&(e,k)&(i,k_I)&(j,k_J)&(f,g)&\text{exponents}\\\hline
 4&1&(0,48)&(2,12)&(2,12)&(6,8)&6,2,2,1,3\\
 6&1&(4,240)&(1,10)&(4,30)&(4,8)&6,1,0,2,3\\
 8&1&(0,912)&(2,12)&(5,38)&(4,8)&6,2,1,2,3
\end{array}
\]
Indeed the dimension pair has field $K=\Q(\sqrt3)$
also at index zero, as in Section~\ref{sec:signed12one}.
The two static rows are rational. By
Proposition~\ref{li:conductor}, a factor over $K$ with codegree
$bP_h$ has conductor exponent
$2v_2(b)+(h\bmod 2)-2$, since the different has
exponent two.

In each line exactly one factor has conductor the
maximal ideal. Since its residue field is $\F_2$,
the projection already contains the whole valuation
ring, being unital and containing the maximal ideal.
By Proposition~\ref{li:conductor} this requires exactly one
other factor in its block, totally ramified and again
of conductor exponent one. None is available.

In the first line the repeated pair could instead
give a quartic field. It contains $K$ and is
biquadratic by the inertia argument at three in
Section~\ref{sec:signedtwelve}. A local partner
of degree two would be $K_2$ as before. For a totally
ramified partner of degree four, the different
exponent is even since the discriminant is a square.
The valuation of $12P_2$ is eight, so the conductor
exponent would still be even. This finishes the proof.
\end{proof}
\section{The signed dimension mass at eight}
\label{sec:silverfourlow}

Let the Grothendieck ring be simple and commutative
of rank eight with $K=\Q(\sqrt2)$ and assume
there is no spherical structure. We keep the
notation of Section~\ref{sec:signed12four}, with
\[
     c=8,\qquad u=3+2\sqrt2,\qquad B_1=2 .
\]
Now $C_h\equiv2\bmod4$ at every index by the
recurrence at step two. Every moving slot has
even multiplier, divisible by four at even
index, by $8\mid N(F)$. In the signed order the
dimension pair $E,E'$ may have index zero.
There is a supplementary pair of index at least
two, so $n\ge3$. We have
\[
      s<.51,\qquad t\le s/3,\qquad
      17t^2<2O,\qquad
      2O+\sum(\delta_F\pm\epsilon_F)^2\le1/2
\]
by the proof of Proposition~\ref{prop:signedscalar}
and $\rho_n\ge49/50$. Each supplementary moving
mass is less than $.71$. At indices one through
three use the respective maxima $1/2,1/2,5/8$,
since $6/8$ at two exhausts the energy.
At larger indices use $\rho_4=288/289$.

\begin{proposition}\label{prop:silverfourlow}
With three supplementary signed pairs of
irrational formal codegrees we have $t>1/2000$.
\end{proposition}
\begin{proof}
Call the pairs $I,H,J$, ordered by their larger
members $I\le H\le J$. Write
\[
        \pi_F=\Tr_K(\chi_F(Z)^2/F).
\]
Take successively $t_*=1/100000$ and $1/2000$,
assuming $t\le t_*$. We give the common tests
first. Put $R=4(3t_*+\sqrt{7t_*})$. Then
\begin{equation}\label{eq:silverfourbudget}
     (Q_E+2t)^2+\sum_{F=I,H,J}(Q_F+2w_F-1)^2
                   \le4(2t+Q_E)\le R
\end{equation}
as in Lemma~\ref{lem:fourboundary}. In particular
each supplementary mass is greater than $1/50$
since $|Q_F|\le\sqrt{8w_F}$. We have $I\le500$.
Otherwise by the unit coefficient and Parseval
the sum of the three supplementary plus coordinates
is at least
\[
   2-t_*-6/500-\sqrt{8(t_*+12/500)}>\sqrt{3/2},
\]
impossible.

\paragraph{Indicator values.}
For each short pair $F=aP_i=x+b\sqrt2$ use
\[
 \chi_F(Z)=A+D_0\sqrt2,\quad A\text{ even},\qquad
 \pi_F\le8,\quad |Q_F|\le1,\qquad
                  (\delta_F+|\epsilon_F|)^2<1/2 .
\]
Evenness follows by squaring modulo two as in
\eqref{eq:12signedrow}. Apply \eqref{eq:sfourparity}
unless the pair can repeat. When $v_2(N(F))=3$
use $Q_F=w_F$ even at a repetition. Indeed the
different of $K$ already has valuation $3/2$,
normalizing $v_2(2)=1$. Thus the character field
is unramified over $K$ at this place, and after
unramified extension each geometric quadratic
factor fills a block by the conductor formula.
Use the indicator identity on this block.
All these row tests are in
\rankfile{checks/silverdata.py}{\nolinkurl{checks/silverdata.py}}.

If $H>1000$ the single short pair cannot repeat.
Set $w=w_I$, $q_0=Q_I$, $p=\pi_I$.
Use \eqref{eq:silverfourbudget} at $I$,
$q_0^2+(1-q_0)^2/3\le1$, $p+(1-q_0)^2/(1-w)\le8$
and
\[
 (\delta_I\pm\epsilon_I)^2+
 \tfrac12\left(|1-w\pm(1-q_0)|-t_*-4/1000
       -\sqrt{(t_*+8/1000)(8-p)}\right)_+^2<1/2 .
\]
Indeed compare the two coordinates of $H,J$
with their sums after dropping the dimension pair.
The error for the indicator is at most
$|Q_E|+2|y_H|+2|y_J|$.
There is no possibility in either calculation.

Hence use $I\le500,H\le1000$. With
$y=1-w_I-w_H$, $Q=1-Q_I-Q_H$,
$P=8-\pi_I-\pi_H$, use
\[
 \begin{gathered}
 1/50<y<.71+t_*,\qquad
 1/J\le v=\min\{1/H,\ 2(\operatorname{den}(y)t_*)^2/(y-t_*)\},\\
 \delta_I^2+\delta_H^2+(y-t_*-2v)_+^2<1/2,\quad
 Q^2\le Py,\qquad Q_I^2+Q_H^2+Q^2/2\le1,\\
 R_1=R-\sum_{F=I,H}(Q_F+2w_F-1)^2\ge0,\quad
                 |2y+Q-1|\le\sqrt{R_1}+R/4,\\
 2O+\sum_{F=I,H}(\delta_F\pm\epsilon_F)^2+
  \left(|y\pm Q|-t_*-2v-\sqrt{(t_*+4v)P}\right)_+^2\le1/2 .
 \end{gathered}
\]
Use the argument of Proposition~\ref{prop:12tiny}.
Allow repetition with $J$ at a short pair $F$
if $0<y-w_F\le t_*$. The dimension pair has
$E\ge2/t_*$ and cannot repeat a short one.

\paragraph{The smaller threshold.}
For $t_*=1/100000$ the function \rankfile{checks/silverfourlow.py\#L24}{\texttt{two}}
in \rankfile{checks/silverfourlow.py}{\nolinkurl{checks/silverfourlow.py}} gives twelve
indicator choices on ten lists of short pairs.
They have
\[
        O<.097,\qquad y=N/R_0\ge5/12,\quad
        N\le15,\quad R_0\le28,\quad
   4\mid L=\operatorname{lcm}(k_I,k_H)\le60 .
\]
Here $N/R_0$ is reduced. Each nonempty sublist
of $I,H$ has indicator excess
$\sum(Q_F-w_F)$ of absolute value at least
$1/10$, with the sole exception of a single
$(1,6)$, of excess zero. This last pair fills
a dyadic block. Also $|Q_E-t|<.01$, and $E$
cannot fill a block since its mass has even
denominator by $4\mid k$, $C_e\equiv2\bmod4$.
Thus the block of $E$ contains $J$ and every
nonisolated short pair. In particular there is
just one block of size eight, or two of sizes
six and two with the smaller of mass $1/3$.
All residues are rational over $\F_2$.

\paragraph{Bounding the ordinary denominators.}
The ordinary static codegrees are even by dyadic
transfer and cannot be four by
\eqref{eq:threeuniform}. A six must be rational
as in Section~\ref{sec:signed12one}, since the
imaginary alternative over $\Q(\sqrt{-3})$
has nonrational dyadic residue. Its block at two
has size two, since its only partner factor is
totally ramified of degree a power of two.
Thus sixes occur only in a pair of total mass
$1/3$. At three each needs one totally ramified
partner factor. This cannot be the other six by
reciprocal integrality, nor a moving position
by inertness. Indeed a character field containing
$K$ has at least two residue embeddings, so
congruence to a rational row would give at least
two factors after unramified extension. Thus the
two sixes require two further static positions
at multiples of three at least twelve. In fact
all positions in these partner factors have
codegree at most $40$. For a factor of degree
$v\ge1$ with codegree above $40$ the mass of the
whole block is at most $1/6+v/40$. Its contribution
to \eqref{eq:threeuniform} alone is at least
\[
     \frac8{v+1}\left(\frac v{10}-\frac1{24}\right)^2
                            >.0084>2t+Q_E .
\]

There are at most two ordinary moving pairs.
Indeed three would have mass at least $3/4$ and
cost at least $(3/4)^2/(50/49+4)>.097$, and
four cost still more. With two their total mass
is at least $1/2$, since two sixes require at least
two twelves in the sense of the preceding lower
bound. The cost forces the other pair to have
index one, since $(1/2)^2/(50/49+9/8)>.097$.
Its mass $w$ is $1/3$ or $1/4$, by
$.98s^2+w^2/2<.097$, $s+w\ge1/2$, $w=2/k_F$
with $k_F$ even. Also $s+w<.542$. With one
moving pair put $w=0$, so $s<.315$. No remaining
static codegree exceeds $40$. Omitting one
such position leaves at most $5/8$ static mass
with one moving pair, or $3/8$ with two, using
the already bounded partners of any sixes.

Listing these even static codegrees with
$.98s^2+w^2/2<.097$ gives twelve values of $s$.
Their numerators are at most $109$ and their
denominators have no prime factor exceeding $13$.

\paragraph{The indices.}
Let $j$ be the index of $J$, $l=k/k_J$.
Then
\[
   N k=R_0(C_e+l C_j),\qquad l\mid R_0 C_e .
\]
At eight the part $P(n)$ of $C_n$ on primes
of order $2n$ satisfies
\[
 P(n)>\frac{u^{\sqrt n}}{3n}\qquad (n\ge7)
\]
by the estimate in Section~\ref{sec:signed12large}.
All odd primes are unramified. At two, possible
only when $2n$ is a power of two, use
$v_2(C_n)=1$. The product estimate uses
$1-1/(u-1)>2/3$.

If $e\ne j$, interpolation on $W$ at these primes
after multiplication by $L$ gives
\[
                   P(n)\mid2L\operatorname{num}(s).
\]
Indeed $E$ is isolated from $J,J'$ in residue.
At $e=0$ the two equal terms contribute $2/k$.
Otherwise even the conjugate of $E$ is separated.
Thus $n<100$. If $e=j$ then
$C_n\le s(1+R_0 C_e)C_e/y<24C_e^2$.
For $e\ge9$ take a prime of order $2e$, which
is at least $2e-1$ since $u$ has norm one.
It divides $k$ by the display for $Nk$ and
therefore $k_D$ by equality of prime supports.
It must divide $C_n$ by the denominator bound
on $s$. But then $n$ is an odd multiple of $e$
larger than $e$, contrary to $C_n<24C_e^2$.
Thus $e\le8$ and again $n<100$.

For these indices take $l\mid R_0 C_e$ and
compute $k$ as above. Use $k\ge100000 C_e$,
$k_D=C_n/s$, the dimension and gap conditions
and the signed $W$-moments
\eqref{eq:12threeW} on the four pairs for
$0\le v\le3$. No possibility remains.

\paragraph{The larger threshold.}
At $t_*=1/2000$ the same indicator tests give
$37$ lists with $y\ge1/4$ and $L\le156$.
We have $l^2 B_e/B_j>1$. Otherwise $B_e=B_j$
and $l=1$, giving $w_J\le s/3$ by the gap
estimate for $t$. Now take
$2000C_e\le k<100000 C_e$. Apply the two-pair
calculation of Section~\ref{sec:signed12four}
with $y=N/R_0$, $L$ as above and $s<.51$.
Use the same four signed moments and the
mixed energy. Deferring $8\mid N(J)$, the calculation
in \rankfile{checks/silverfourmid.py}{\nolinkurl{checks/silverfourmid.py}}
leaves only
\[
 (n,q)=(15,1),\qquad
 (E,I,H,J)=(1170498P_5,6P_1,6P_1,20181P_{10}).
\]
But $N(J)=20181^2$ is odd, a contradiction.
\end{proof}
\section{A scale bound for four pairs at eight}
\label{sec:silverfourlarge}

\begin{proposition}\label{prop:silverfourlarge}
In Proposition~\ref{prop:silverfourlow} one has
$k\le100000$.
\end{proposition}

\begin{proof}
Suppose $k>100000$. Then $C_e>50$, hence $e\ge5$
and $n\ge6$. We have
\[
 \rho_n>.9998,\quad s<.501,\quad
 t\le.294s,\quad 2O>23t^2,\quad
 2O+\delta_E^2>24t^2,\quad 1/E<\eta=4\cdot10^{-7}.
\]
Indeed, in $C_e/(qC_n)$ use $q\ge2$ if $n$ is odd
and $e$ even. At gap one the bound follows from
$(1+u^{-5})/\sqrt{2u}<.294$, and larger gaps
give less than $.18$. Also $2E\ge k^2t$.
Consequently $t<1/8$, since
\[
                 24t^2+(1-t)^2/6<1/2 .
\]
Thus $|Q_F|<1$ for all four pairs. Equality would
give $Q_F=1$ by the unit and sum projections and
$w_F\ge1/8$ by Parseval. But saturation sends the
vacuum sum under $V$ to the sum of these two labels.
Applying $S$ and evaluating at the signed vacuum
gives $t=w_F$, as at the end of
Lemma~\ref{lem:fourlarge}.

Write $P$ for a sum of reciprocal larger members
of some pairs and $p$ for the remaining Parseval
allowance for their indicator values. Over these
pairs the sum of their coordinates
$\delta_F\pm\epsilon_F$ differs from
$\sum(w_F\pm Q_F)$ by at most
\[
                     2P+2\sqrt{pP}.
\]
Thus $I\le320$, since otherwise the sum of all four
plus coordinates is at least $2-2P-2\sqrt{8P}>
\sqrt2$ with $P<\eta+3/320$.

\subsection*{Two shorter pairs}

Put
\[
 w=w_I,\qquad x=w_H,\qquad y=t+w_J,\qquad
 q_0=Q_I,\qquad p=8-\pi_I,\qquad z=1/H,\quad b=z+\eta .
\]
In particular $y<.86$. Test the indicator choices
at $I$ as in Section~\ref{sec:silverfourlow}.
Apply the two Parseval estimates
$q_0^2+(1-q_0)^2/3\le1$ and $(1-q_0)^2\le p(1-w)$.
Put $U_\pm=1/2-(\delta_I\pm\epsilon_I)^2$.
The following tests use only the short pairs:
\begin{align*}
 \delta_I^2+\delta_H^2+.95 y^2-4yz&<1/2,\\
 |1-w\pm(1-q_0)|&\le\sqrt{3U_\pm}+2(b+z)+2\sqrt{p(b+z)},\\
 2-w-q_0-x&\le\sqrt{2U_+}+2b+\sqrt{p(x+4b)},\\
 2-w-q_0-y&\le\sqrt{U_+}+2z+\sqrt{p(y+4z)}.
\end{align*}
The first follows by minimizing $24t^2+(y-t)^2$.
The second uses the three remaining coordinates.
For the third keep the two coordinates at $E,J$,
bounding $|Q_H|+2|y_E|+2|y_J|$ by Cauchy--Schwarz.
For the last keep just the coordinate at $H$.

In fact $x>1/100$. Otherwise $H\ge682$ since
$xH=1+u^h$, where $h$ is the index of $H$.
Use $z\le1/682$ and $x\le1/100$ in the third test.
In the first retain only
$\delta_I^2+.95(1-w-.01)^2-4/682$. There is no
choice of $I$ and its indicator. Also if $H>2000$
then $t>1/200$. Here in the third test interchange
$E,H$ and use $b=2/2000$ and $1/200$ in place of $x$.
These are the two preliminary tests in
\rankfile{checks/silverfourlarge.py}{\nolinkurl{checks/silverfourlarge.py}}.

First suppose $H\le Y=2000000$. Thus list
$I\le320,H\le Y$ with $x>1/100$.
There are $3615$ ordered choices for $I,H$
after the displayed tests. Repetition is allowed
for the indicator test at $I$ if $I=H$.
Put $l=k/k_J$ and $m=l^2B_e/B_j$ as before.

If $m=1$, then $J\ge k$ and $w_J\le.294s$
by the same estimate as for $t$. Indeed $l=1$,
$B_j=B_e$ and $n\ge6$. Hence $y<.297$ and
$2O\ge5.78y^2$. Use
\[
  5.78y^2+\delta_I^2+\delta_H^2+y^2/2-2/100000\le1/2 .
\]
For $H>10000$ repeat the second test with $5.78y^2$
subtracted from $U_\pm$ and $b+z$ replaced by
$\eta+.00011$. For $H\le10000$ retain the indicator
at $H$ as well. With $r=1-Q_I-Q_H$, $P=\eta+.00001$
and $p_0=p-\pi_H$ require
\begin{gather*}
 r^2\le p_0 y,\qquad Q_I^2+Q_H^2+r^2/2\le1,\\
 5.78y^2+\sum_{F=I,H}(\delta_F\pm\epsilon_F)^2+
 \tfrac12(|y\pm r|-2P-2\sqrt{p_0P})_+^2\le1/2 .
\end{gather*}
There is no result.

For $m>1$ apply the two-pair congruences of
Section~\ref{sec:signed12four}, with $N/R=y$,
$L=\operatorname{lcm}(k_I,k_H)\le15492$ and
$s<.51$. In the $774$ cases with $H\le2000$
use $t>1/2000$, and for the remaining $2841$
use $t>1/200$. Use the mixed energy and
the four signed moments \eqref{eq:12threeW}.
The respective numbers of signed spectra are
zero and two. Both remaining spectra have $q=1$,
with $n=10$ or $11$, and
\[
 (E,I,H,J)=(104160P_9,12P_1,868P_6,3360P_9).
\]
These four pairs are distinct, so all their fields
are $K$. The conductor exponent of $bP_i$ at two
is $2v_2(b)+(i\bmod2)-3$, giving $8,2,1,8$ in order.
As in Section~\ref{sec:signed12end}, the factor
of exponent one requires another such factor in
its block. This is impossible.

\subsection*{A single shorter pair}

Let $H>Y$. The second test with $z=1/Y$
leaves exactly
\[
  (I,\chi_I(Z))=(12P_1,8+4\sqrt2),\quad
                 (16P_1,10+4\sqrt2).
\]
Use $P=1/E+1/H+1/J<1.4\cdot10^{-6}$.
Write $v=\delta_E+\epsilon_E$, and let $L_0$
be the sum of the plus coordinates of $E,H,J$.
Thus $L_0\ge 2-w-q_0-2P-2\sqrt{pP}$ and
\begin{equation}\label{eq:silverplus8}
 2O+(\delta_I+\epsilon_I)^2+v^2+(L_0-v)^2/2\le1/2 .
\end{equation}
For $16P_1$ we have
\[
   (w,q_0,p)=(1/8,3/4,3/2),\qquad
   (\delta_I+\epsilon_I)^2=9/128,\qquad L_0>1.122 .
\]
Thus $O<.0052$ and $t<.022$. It follows that
$v\le t+\sqrt{pt}+2\sqrt{p\eta}<.206$, impossible
in \eqref{eq:silverplus8}.

For $12P_1$ we have
\[
   (w,q_0,p)=(1/6,2/3,8/3),\quad
   (\delta_I+\epsilon_I)^2=1/72,\quad L_0>1.1627 .
\]
This gives $O<.0178$, $s<.134$ and $v>.2$.
Every geometric block at two has even size, since
on the signed side each pair is joined by inertia.
No block of size two has mass at least $1/4$.
Indeed suppose otherwise. Its signed pair must
be $H$ or $J$. The indicator identity there gives
$Q_F=w_F$, so its plus coordinate $a$ satisfies
\[
 a\ge1/2-2/Y-2\sqrt{p/Y}>.497 .
\]
It costs at least $1/4$ in Parseval. Hence
\[
 v\le t+\sqrt{(29/12)t}+2\sqrt{p\eta}
         <6t+29/240+.0021.
\]
On the other hand
\[
      23t^2+1/72+a^2+v^2+(1.1627-a-v)_+^2<1/2 .
\]
Since $v>.2$ we can decrease $a$ to $.497$.
Minimizing the remaining quadratic gives the
contradiction
\[
 1/72+.497^2+.6657^2/2+
      \tfrac{46}{95}(.6657/2-29/240-.0021)^2>1/2 .
\]

The ordinary static codegrees are even.
The fours are in distinct blocks, as in
Section~\ref{sec:fourblocks}, now of size at
least four. A six occupies a block of size two
by the conductor argument of
Section~\ref{sec:signed12one}, and two sixes
cannot occupy the same block by the mass bound.
Also $I$ cannot fill a block by $Q_I\ne w$.
Thus we can have at most two fours and no six
if two, or at most one four with at most two
sixes. For two, three or four ordinary moving
pairs the total moving mass would be at least
$1/4,1/2,1$ respectively. Already
$(1/4)^2/(1.001+2)>.0178$ excludes two, and
the corresponding bounds for three and four
are stronger.

In the remaining six ordinary static positions
every codegree is at most $250$. Otherwise, on
omitting one $g>250$, the other five must be
$4,4,8,8,8$ by $s<.134$. There are two blocks
of size four. The one without the dimension
pair cannot have a four and three eights since
its mass would have even denominator. Thus the
masses are $1/2\pm1/g$. On the signed side the
block away from $I$ has two plus coordinates of
sum at least $1-2/g-2P-2\sqrt{pP}>.988$ by the
indicator identity. This is impossible since
$1/72+.988^2/2>1/2$.

Listing the six even integers with these bounds
gives $154$ values of $s$ of numerator at most
$121$. As in Section~\ref{sec:signed12large} the
part of $k$ on prime divisors of $P(n)$ divides
$\sum_{i_F=e} k/k_F<1/t<200$. In particular
$P(n)<24200$ and $n<100$ by
Section~\ref{sec:silverfourlow}. Take
$6\le e<n$ (indeed $C_e>500$) and $k_D=C_n/s$,
$100000<qk_D<200 C_e$. Use $12\mid k$,
the prime supports, the gap and divisibility
tests and the bound on the part of $k$ just given.
There are $20$ choices. None admits $H,J>Y$
by the signed mass and the first signed moment.
This proves the proposition.
\end{proof}
\section{Excluding four signed pairs at eight}
\label{sec:silverfourend}

\begin{theorem}\label{thm:silverfourend}
In the simple commutative quadratic problem over
$\Q(\sqrt2)$ without a spherical structure there
are at most two supplementary signed pairs of
irrational formal codegrees.
\end{theorem}

\begin{proof}
If there are three such pairs, then
$t>1/2000$ and $k\le100000$ by
Propositions~\ref{prop:silverfourlow}
and~\ref{prop:silverfourlarge}. We give the
finite calculation in \rankfile{checks/silverfourend.py}{\nolinkurl{checks/silverfourend.py}}.

Take even $k$ in this range. Use the dimension
conditions as in Section~\ref{sec:signed12four}
with $c=8$, $n\ge3$, $s<.51$, $34t^2<1$.
Take three signed pairs from the divisors of
$E$ with indices $1\le i<n$, at least one index
greater than one and $8\mid N(F)$. As in the
proof of Proposition~\ref{prop:silverfourlarge}
at $k\ge500$ one pair has larger member at most
$500$, since otherwise $P\le4/500$ in the estimate
on the sum of four plus coordinates.
Apply the mass and mixed energy tests and
\eqref{eq:12threeW}, also at $v=3$, and impose the two-pair
congruences of Section~\ref{sec:signed12four}
for each of the three choices of $J$, with
$L$ the least common multiple of the two
other multipliers. If all three supplementary
pairs are distinct the sum of the four indices
is even by the discriminant, using that the
dimension pair is defined over $K$ independently
of its index. There are $2653$ lists including
$n,q$, with the three supplementary pairs unordered.

Form the ordinary lists by the reciprocal sum,
energy and first moment modulo two as in
Section~\ref{sec:signed12four}. To the $4492$
joint lists apply the following tests.
\begin{itemize}
\item Compare the next three moments in
\eqref{eq:12threeW} modulo two. Use
\eqref{eq:threeuniform} for the ordinary static
positions of codegree prime to three. With
$P=1/E+1/I+1/H+1/J$ require
$1-P-\sqrt{8P}\le\sqrt{1/2-2O}$ by the sum
of plus coordinates.
\item Match sizes and masses of geometric blocks
at two. All sizes are even, all masses have odd
denominator, and any pair with $v_2(N(F))=3$
fills a block. In the ordinary order fours are
separated and each six has block size two
containing no four, as above.
\end{itemize}

For the last test a six is rational or in a pair
over $\Q(\sqrt{-3})$ by Section~\ref{sec:signed12one}.
Thus over the unramified completion at two it needs
one totally ramified partner by Proposition~\ref{li:conductor}.
The partner degree is a power of two by abelian inertia,
hence one by evenness of the block size.

The first test leaves $1649$ joint lists, and the
block test leaves $182$, with $54$ distinct signed
lists including $n,q$. In $40$ of the $182$ lists
some signed pair repeats. Apply the indicator tests
of Section~\ref{sec:silverfourlow} with the full
ordinary energy $O$ in both difference bounds.
Require the exact unit coefficient, the sum projection,
\eqref{eq:silverfourbudget} with $2t+Q_E$, and
$\sum_F\pi_F$ even and at most eight by Parseval.

Here is an integer parametrization that also works
at a repeated pair. Write
\[
 P_i=x+r\sqrt2,\qquad F=bP_i,\qquad
 2b\,\chi_F(Z)/F=a+c_0\sqrt2.
\]
By \cite[Lemma~7.1]{R7}, $\chi_F(Z)/F\in K$ even
at a repeated pair. Both $a,c_0$ are integral since $N(P_i)=B_i$ is
one or two. Put $A=xa+2rc_0$, $D_0=ra+xc_0$.
Then
\[
 \begin{gathered}
 2\chi_F(Z)=A+D_0\sqrt2,\qquad
 p=2b\pi_F=Aa+2D_0c_0,\qquad
 xp=B_i a^2+2D_0^2,\\
 Q_F=a/b,\qquad
 \delta_F\pm\epsilon_F=\sqrt2\,(2r/B_i\mp c_0)/b .
 \end{gathered}
\]
Take $|a|\le b$, with $a=C_i$ if $v_2(N(F))=3$.
Use $B_i a^2+2D_0^2\le16bx$ to list $c_0$.
Require $4\mid A$, $2\mid D_0$, and apply
\eqref{eq:sfourparity} only at unrepeated pairs.
One can discard $\pi_F+(1-Q_F)^2/(1-w_F)>8$
by Cauchy--Schwarz. Multiply the unit equation
by $k$, Parseval by $2k$ and the quadratic
inequalities by $k^2$. Three choices determine
$k Q_F$ and $2k\pi_F\bmod 4k$ at the remaining
pair.

Only $26$ joint lists remain, with $n=4$, $q=1$
and the following two signed lists. In both, all four
pairs are distinct with real quadratic character fields.
Thus every basis element is self-dual and Parseval
is exactly eight. The last column counts the joint
lists after imposing this equality.
\[
 \begin{array}{c|ccc|r}
 (e,k)&(i,k_I)&(h,k_H)&(j,k_J)&\text{joint lists}\\\hline
 (3,96)&(1,6)&(1,8)&(3,32)&20\\
 (3,168)&(1,6)&(1,8)&(3,28)&2
 \end{array}
\]

At $k=96$ the values of $Z$ at $E,I,H,J$ are forced
to be
\[
       -36-26\sqrt2,\quad 2+\sqrt2,\quad
       4+2\sqrt2,\quad 20+14\sqrt2 .
\]
But $W$ has value $F/F'$ at $F$. Hence the unit
coefficient of $WZ$ is
\[
 \sum_F\Tr_K\big(\chi_F(Z)/F'\big)
     =-181/24+1+3/2+99/8=22/3 ,
\]
a contradiction.

At $k=168$ both ordinary lists have moving pairs
$(4,168),(2,28)$. Their static codegrees are
$(4,8,8,12)$ and $(6,6,8,8)$ respectively. The
twelve is rational in the first case, as are the
sixes in the second by self-duality. At three,
which is inert in $K$, each of these rational
rows requires one totally ramified partner by
Proposition~\ref{li:conductor}. The rows of codegree four
or eight have unit codegree there. Thus the twelve
has no partner, and the two sixes would have to
form a block by themselves, of nonintegral mass
$1/3$ at three.
\end{proof}
\section{Four static signed positions at eight}
\label{sec:silveronelow}

Keep the hypotheses of Theorem~\ref{thm:silverfourend}.
We first treat just one supplementary signed
pair $J,J'$ of irrational codegrees. Write
\[
 x=t+w_J=1-\sum_{\nu=1}^4 1/f_\nu=N/R,\quad
 j=i_J\ge2,\qquad l=k/k_J .
\]
Here $N/R$ is reduced. We have $x>s$ and
$l^2B_e/B_j>1$ as in Section~\ref{sec:signed12one}.
Indeed equal norms would give $w_J\le s/3$
by the estimate on $t$, since $B_j=B_e$ and $l=1$.
In particular
\begin{equation}\label{eq:silveroneparams}
         Nk=R(C_e+lC_j),\qquad l\mid R C_e .
\end{equation}

\begin{proposition}\label{prop:silveronelow}
With one supplementary signed pair as above,
$t>1/1200000$.
\end{proposition}

The last case in the proof has two ordinary moving
pairs of total mass $1/2$. We use both pairs and
a signed pair together in the local calculation.
This removes a first-order error coming from
the splitting of the ordinary mass.

\begin{lemma}\label{lem:silverlocal8}
Suppose the ordinary pairs have indices $n>i>0$,
with larger members $D,H$ respectively, and all
four ordinary static codegrees are eight. Then
$v=v_2(k)=v_2(k_D)$ and
\begin{align}
  v&\le4+v_2(n-i)+v_2(n+i),\label{eq:silverv}\\
  1-\sqrt2\,2^{-v}\lfloor2^v/\sqrt2\rfloor
   &\le3(1/2-w_J+2/D+2/H+2/J).
                           \label{eq:silverlocal8}
\end{align}
\end{lemma}
\begin{proof}
Use the weights $\beta_A/f_A$ on the ordinary
positions, with $\beta_A$ the values of $X$,
as in Section~\ref{sec:silverblocks}. At every
eight-label $A$ the principal central congruence
\eqref{li:principal} gives
$\beta_A\equiv E/D$ in dyadic residue. This uses
only the power-of-two codegree upstairs, so also
holds at a nonrational character. If $v_2(D)<v_2(E)$,
then all four totally positive $\beta_A$ have even
constant coefficient in $\Z[\sqrt2]$. Their mean is
at least two by conjugation, leaving no weight
for the moving positions. Thus $v_2(D)=v_2(E)$,
giving both equality of multiplier valuations and
$B_n=B_e$. In the ordinary order the unit coefficient
of $W+W^{-1}-T_i$ gives
$k_D\mid C_n(T_n-T_i)$ since the static contribution
is $(2-T_i)/2$. Now
\[
 T_n-T_i=u^{-n}(u^{n-i}-1)(u^{n+i}-1).
\]
At odd exponent $a$, $v_2(u^a-1)=1$, and at
even exponent it is $3/2+v_2(a)$ by squaring.
This proves \eqref{eq:silverv}.

Use $z$ for the normalized difference of the
two signed vacuum labels, starting at $E$.
For $F=D,H,J$ let $z_F$ be the corresponding
normalized difference of induction labels, using
the ordinary labels at the first two pairs.
Write $\mathfrak j$ for tensoring by the central
sign. Put
\[
   y=(z_D-\mathfrak j z_D+z_H-\mathfrak j z_H+
                         2z_J)/\sqrt8 .
\]
These are unit vectors $y,z$ of twist one and
diagonal type the quadratic character of conductor
eight. By \cite[Lemma~7.1]{R7},
\[
    -\sqrt8\,\langle y,S z\rangle
       =\delta_D+\delta_H+\delta_J=1-\eta,\qquad
    \eta=1/2-w_J+2/D+2/H+2/J .
\]

On this upper triangular type write $\sqrt8 S$
after compression as $U M$, where $U$ is the
compression of $\sqrt8 S_2$ and $M$ that of
the product of the odd local factors. These commute,
$\|U\|\le1$ and $M$ has eigenvalues in
$[-1/3,1]$ as in Section~\ref{sec:pusilverbound}.
For the components $y_a,z_a$ at eigenvalue $a$
we have
\[
 \sum_a\|y_a\|\|z_a\|\le1,\qquad
 \sum_a |a|\,\|y_a\|\|z_a\|\ge1-\eta .
\]
Thus $|1-a|\le2(1-|a|)$ gives
\[
  \sqrt8\,|\langle y,(S_2-S)z\rangle|\le2\eta.
\]

Finally $\sqrt8\langle y,S_2z\rangle\in
2^{-v}\sqrt2\,\Z$. To see the denominator, the
column of $S_2$ at the signed vacuum belongs to
$K$ and becomes integral on multiplication by
$2^{v+2}$, by Lemma~\ref{lem:localcolumns} with
upstairs codegree $2E$. The conjugate is the
column at its mate, and on induction rows the
same conjugation exchanges the labels of each
pair. This last assertion also follows by symmetry
of the local Weyl matrix as at the end of
Section~\ref{sec:vanishing}. Therefore
$\langle z_F,S_2z\rangle$ is the difference of
two conjugate entries and belongs to
$2^{-v-1}\sqrt2\,\Z$. The two ordinary translates
give the negatives of the corresponding entries,
since $\mathfrak j$ commutes with the odd local
action and $S$ takes the sector sign to this
permutation. This proves the lattice assertion.
Its absolute value is at most one by compression,
giving \eqref{eq:silverlocal8}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:silveronelow}]
Suppose $t\le t_*=1/1200000$ and put
$H_0=4(3t_*+\sqrt{7t_*})<.0098$.
All calculations for this proof are in
\rankfile{checks/silveronelow.py}{\nolinkurl{checks/silveronelow.py}}.

\paragraph{The four signed rows.}
Use the indicator test \eqref{eq:12singdef}
with half-traces $b_\nu$ as in
Section~\ref{sec:signed12one}. Odd codegrees are
excluded, and each even $f_\nu$ lies between four
and $52$. At four the half-trace is zero. Six
is impossible by the same field argument as
there. A half-trace can be odd only at a repeated
multiple of four of size at least eight, by the
different of $K$. With $D_0$ as there put
\[
  r=1-\sum b_\nu/f_\nu,\quad p=8-\sum b_\nu^2/f_\nu,
       \qquad b_0=2(Rt_*)^2/(x-t_*).
\]
Here $1/J\le b_0$ by \eqref{eq:silveroneparams}.
Use
\begin{gather*}
 D_0\le H_0,\qquad r^2\le px,\qquad
 r^2/2+2\sum b_\nu^2/f_\nu^2\le1,\qquad
 |r+2x-1|\le\sqrt{H_0-D_0}+H_0/4,\\
 Z_0=\max\{x-t_*-2b_0,\ |x\pm r|-t_*-2b_0
                       -2\sqrt{(t_*+b_0)p}\},\qquad
                       2O+Z_0^2\le1/2 .
\end{gather*}
These are the same tests as for \eqref{eq:12singO}.
Unless all four lengths agree, require also
$B_e B_j\prod f_\nu$ times the absolute static
discriminant to be square. At a repetition allow
a quadratic orbit of absolute discriminant at
most the length and dividing twice the length.
A cubic has square discriminant.

There are $43$ records. They satisfy
\[
 x\ge5/16,\qquad R\le144,\qquad R/x<380,
       \qquad O<.127,\qquad s<.36 .
\]
The static codegrees have no prime factor above
eleven. At $O>.115$ the only lists are
\begin{equation}\label{eq:silveronelist}
 (4,8,8,18),\ (4,8,12,24),\ (4,8,16,16),\
                  (4,12,12,12),\ (8,8,8,8).
\end{equation}

\paragraph{Ordinary sixes and twelves.}
All ordinary static codegrees are even, and if
prime to three they equal eight by
\eqref{eq:threeuniform}. Each six is rational.
Indeed an imaginary pair over $\Q(\sqrt{-3})$
would give nonrational residues at two, as in
Section~\ref{sec:signed12one}. Its block can
meet none of the signed pairs $E,J$ or the
signed fours. Thus its mass is at most one
eighth of its size, impossible by
\eqref{eq:twouniform}. The mass is rational
since inertia joins all moving pairs at two.

At three a rational six needs just one partner
factor after unramified extension. It is static
by inertness, as in Section~\ref{sec:silverfourlow}.
If its length is six, the mass of the block is
its size divided by six, contrary to
\eqref{eq:threeuniform}. For degree $a\ge2$
and length at least twelve the contribution
there is at least
\[
                \frac{(a-1)^2}{72(a+1)}>.00245 .
\]
At degree one, a length at least eighteen also
fails the bound. Thus we can reserve one twelve
for each six.

With $b$ moving pairs we consequently have
\[
          O\ge \frac{(b/4)^2}{50/49+2(b-1)} .
\]
Four pairs are impossible. At three pairs both
supplementary indices must be one, since even
one replacement of $2$ in the denominator by
$9/8$ gives more than $.127$.

\paragraph{All supplementary ordinary indices one.}
Allow also the empty list. The masses of these
pairs are $1/a$ with integers $2\le a\le8$.
Indeed a mass below $1/8$ at two moving pairs
would require $s>3/8$, and at three the other
two masses sum to at most
$\sqrt{.127(50/49+2)}<5/8$. No static length
exceeds $100$. Otherwise omitting it leaves
static mass at most $(7-2b)/8$, since each
reserved pair is still present. At $b=1,3$
the resulting moving mass is too large. At $b=2$
use $.98s^2+1/(2a^2)<.127$ for $2\le a\le8$
to get $s+1/a<.615$.

List the static positions in this range and the
masses just described, with the exact sum and
$.98s^2+\sum1/(2a^2)<.127$. This gives $22$
values of $s$ with
\[
 s\ge1/24,\qquad \operatorname{num}(s)\le95 ,
\]
and no denominator prime above eleven. In
particular $n\ge7$, since
$2400000\le k=qC_n/s<(1+u^n)/s$ by the gap test.

Use $P(n)$ as in Section~\ref{sec:silverfourlow}.
If $e\ne j$, then $P(n)\mid\operatorname{num}(s)$
by interpolation on $W$. Every prime in $P(n)$
is at least $2n-1$, so the static entries cause no
denominator. At $e=0$ the two contributions $1/k$
are taken together. This gives $n<100$, but none
of the $22$ numerators meets the divisibility.

If $e=j$, then $l=x/t-1$ and
$C_e\ge l/R>3000$, so $e\ge10$.
We have $C_n\le s(1+R C_e)C_e/x<138 C_e^2$,
giving $n<3e$. A prime of order $2e$ divides
$k$ by \eqref{eq:silveroneparams}, since the
whole part $P(e)$ divides $Nk$ and exceeds
$144\ge N$. For $10\le e<100$ the minimum of
$P(e)$ is $269$, and thereafter the lower bound
of Section~\ref{sec:silverfourlow} suffices. By the equality of prime
supports the prime divides $k_D$, hence $C_n$.
This is impossible since $e<n<3e$.

\paragraph{A second ordinary index $i\ge2$.}
Write $w=C_i/k_H$. With
\[
                O\ge(s+w)^2/(50/49+9/8)
\]
we must have $s+w=1/2$. Indeed otherwise at
least one nonreserved static row has length
at least twelve, giving $s+w\ge13/24$.
In particular $O>.115$ and we may use
\eqref{eq:silveronelist}. The first list there
is impossible. At two the rational eighteen
needs one partner field factor. A four or a
pair of eights would give nonintegral mass,
as would a single eight. At a moving pair use
$v_2(k)\ge3$ and $x=4/9$ to get $v_2(k_J)=v_2(k)$.
Neither moving mass has valuation $-1$.
Thus $x=1/2$.

We check there is no ordinary six. Its geometric
block at two has size two, three or five. In size
two its static partner would have to be a six.
The signed side cannot have mass $1/3$ on two
positions, since the four cannot meet the six
by the binary weight argument of
Section~\ref{sec:signed12one}, and the moving
masses are $t,1/2-t$. In size three the signed
block containing $E$ has mass at most $t+1/8$,
too small. Without $E$ its mass lies strictly
between $.459$ and $.541$ by \eqref{eq:twouniform}.
This requires $J$ but $1/2-t+1/24>.541$.
In size five the other four ordinary positions
would have to form a single field factor.
There are only three further static positions
and both moving pairs have field $K$.
Thus the four ordinary static entries are eight.

\paragraph{The signed mass one half.}
We claim $v=v_2(k)\le4$. Put $c_h=C_h/2$,
which is odd. By \eqref{eq:silveroneparams}
and the unit coefficient of $W+W^{-1}-2$,
\[
      k=4(c_e+lc_j),\qquad l\mid4c_e,\qquad
      k\mid C_e(T_e-2)+l C_j(T_j-2).
\]
If $v\ge5$, then $l$ is odd, so $l\mid c_e$
and $8\mid c_e/l+c_j$. Since
$C_h(T_h-2)=8c_h(B_h c_h^2-1)$, reduction of
the last divisibility modulo sixteen shows that
$e,j$ have the same parity, since $B_h$ is
one for even $h$ and two for odd $h$.

Every positive divisor of $c_h$ is congruent
modulo eight to $1,3$ for $h$ even and $1,5$
for $h$ odd. Indeed write
$P_h=B_h c_h+b_h\sqrt2$ and use $N(P_h)=B_h$.
At an odd prime dividing $c_h$ this makes $-2$
a square for even $h$ and $-1$ a square for odd $h$.
Both sets of residues are closed under products.
Thus $c_e/l+c_j$ cannot vanish modulo eight,
proving the claim.

By Lemma~\ref{lem:silverlocal8},
\[
   1-\sqrt2\,2^{-v}\lfloor2^v/\sqrt2\rfloor
   \le3\left(t+34t^2+
          \frac{.76}{T_n-1}+\frac{.76}{T_i-1}\right).
\]
Indeed $1/J<17t^2$ as before,
$s<.36$, $w<.38$ by their separate costs and
$1/H=w/(1+u^i)$. The left side is at least
$1-11\sqrt2/16>.027$, whereas the right side is
less than $.024$ at $i\ge3$ and less than $.081$
at $i=2$. Thus $i=2$ and $v=4$, since $v\le3$
gives at least $1-5\sqrt2/8>.11$.

Now $s+w=1/2$ and $v_2(k_D)=4$ give
$v_2(k_H)=4$. As $.14<w=6/k_H<.38$, this
forces $k_H=16$. But then
$\delta_H^2=(8/9)(3/8)^2=1/8$ and
$s=1/8$. Thus $O\ge1/8+.98s^2$, contrary to
$O<.125001$ from $2O+(1/2-t-34t^2)^2\le1/2$.
\end{proof}
\section{The length of an exceptional static row}
\label{sec:silveronelong}

Keep $J$, $x$ and $l$ from
Section~\ref{sec:silveronelow}. We will apply the
two-pair congruence to $E,J$. An extra factor
is needed only on static rows where $X$ has
nonrational evaluation. We bound these first.

\begin{proposition}\label{prop:silveronelong}
With one supplementary signed pair, every static
signed codegree $L$ at which $X$ has nonrational
evaluation satisfies
\[
                 4\mid L,\qquad 8\le L\le10000.
\]
\end{proposition}

\begin{proof}
The field contains $K$. By the different $4\mid L$,
and four is impossible by the four-row test of
Section~\ref{sec:signed12one}. We will use
\begin{equation}\label{eq:silveronemass}
          s<1/2,\qquad 1/20\le x<.73 .
\end{equation}
Indeed $t\le s/3$ and $w_J>s-t$, so
\[
    1/2\ge2O+\delta_J^2\ge
          (1.96+(8/9)(4/9))s^2 .
\]
The lower bound on $x$ follows from the four
static entries. At $j=2,3$ the different and
$\delta_J^2<1/2$ give respectively $w_J\le1/2,5/8$.
In the second case at $5/8$ use
$17t^2+.98(5/8)^2<1/2$. At $j\ge4$ apply
$17t^2+\rho_4 w_J^2<1/2$.

Suppose $L>10000$. The two remaining static
codegrees $f\le g$ satisfy
\[
      x_0=1-1/f-1/g=x+2/L<.7302 .
\]
Thus $4\le f\le7$, $g\le50$. The two rows at
$L$ have field $K$, and the two others have
rational $X$-values. The determinant requires
$8 B_e B_j f g\Delta$ square, with $\Delta=1$
or, at $f=g$, the absolute discriminant of a
quadratic field, at most $f$ and dividing $2f$.

Apply \eqref{eq:12singdef} to the two positions
at $L$. By Parseval the absolute value of the mean
of the two indicator entries is at most $\sqrt{4L}$.
Thus
\[
 (1/2-2/L-\sqrt{4/L})_+^2
                 \le 2t+Q_E\le3t+\sqrt{7t(1-t)} .
\]
Consequently $t>1/200$ and $C_e>50$. As in
Section~\ref{sec:silverfourlarge} this gives
\begin{gather*}
 e\ge5,\quad n\ge6,\quad 2O>23t^2,\quad
 2O+\delta_E^2>24t^2,\quad
             t<.148,\quad 1/E<1/250000 .
\end{gather*}
In particular $w_J>.35$. The two finite lists
below are in \rankfile{checks/silveronelong.py}{\nolinkurl{checks/silveronelong.py}}.

\subsection*{When $J\le10000$}

List $f,g$ and the parity of $e+j$ as above,
then $J=bP_j$ with $j\ge2$, $w_J>1/3$,
$8\mid N(J)$. Write
\[
      y=x_0-w_J=t+2/L=N_1/R_1
\]
in lowest terms. Require $1/200<y<.15$ and
$\delta_J^2+23(y-.0002)^2<1/2$. There are
$43$ choices with $b\le88$, $N_1\le153$.

Now use $E$ and the static pair at $L$ in
\cite[Lemma~12.5]{R7}, clearing $J$ with $b$.
For $h=k/L$ we obtain
\[
 h\mid\gcd(b g_*,R_1 C_e),\qquad
 N_1 k=R_1(C_e+2h),\qquad
         k B_e\mid 4b d^2(h^2 B_e-1) ,
\]
where $d=(\alpha-\alpha')^2$ and $g_*$ is as in
Section~\ref{sec:signedhigh}. At $h^2B_e=1$
use also the unit coefficient of
$b(X-X^\sigma)(W-1)$. The $J$-term is integral
and only the dimension pair remains. Squaring
its contribution gives
\[
       k^2\mid4b^2 d(C_e^2-4),\qquad
       C_e+2\mid16 b^2d N_1^2.
\]
In particular $k<10^{14}d$ in this last case
since $R_1\le bfg$.

Use the gap calculation of
Section~\ref{sec:signed12four} with $t>1/200$,
$s<.51$ and the loose upper bound
$k\le4(10^{10})^3d^2\gcd(g_*,C_e)^2$.
List $h$ by the divisibility and compute $k$.
Impose the dimension conditions, $n>j$,
$\operatorname{lcm}(b,f,g,4h)\mid k$, $k>10000h$
and the above divisibilities. Finally require
\[
          k\mid M_e+(k/b)M_j,\qquad s+4/L<x_0 .
\]
The last inequality uses the trace of the two
nonrational $X$-values. There is no solution.

\subsection*{When $J>10000$}

Now $j\ge5$ since $w_J J=1+u^j$.
Thus $x^2<(1/24+1/.9994)/2<.722^2$,
and $g<36$. Omit $(5,10)$. Indeed the five
needs just one partner at five, necessarily
the ten by inertness of the other three pairs.
Their reciprocal sum is not integral at five.

Write $b_f,b_g$ for the indicator evaluations.
They are one at odd codegrees and even integers
at even ones. For $f=g\le7$ the determinant and
difference bound allow only the Gaussian field
among quadratic fields. Use the four-row argument
of Section~\ref{sec:signed12one} or the parity
of the sum of the squares in residue.
Put
\begin{gather*}
  z=1-b_f/f-b_g/g,\qquad p=8-b_f^2/f-b_g^2/g,\\
  x_*=x_0-.0002,\qquad U=.000104,\qquad
  \xi=2U+\sqrt{p(.0002+4U)} .
\end{gather*}
Use $2(b_f^2/f^2+b_g^2/g^2)\le1$, $z^2\le p x_0$.
Also $z>0$. Equality would saturate the sum
projection with $b_f/f=b_g/g=1/2$. Applying $S$
at the vacuum as in Section~\ref{sec:silverfourlarge}
would give $t=1/f+1/g$.

For $r=1/4,1/2$ use the two difference
projections with weights $(1\pm r)/2$. We have
\[
 \epsilon_E+\epsilon_J+r(\delta_E+\delta_J)
                        \ge z+r x_*-\xi .
\]
Indeed $1/E+1/J<U$, and the indicator terms
at both large conjugates and at the two static
positions of length $L$ cost at most
$\sqrt{p(4U+2/L)}$ by Cauchy--Schwarz.
Completing squares and putting $B=.999(1-r^2)$,
$A=23+B$ now gives
\[
         \frac{ABx_*^2}{A+B}+
              \frac{(z+r x_*-\xi)_+^2}{2}<1/2 .
\]
Here $A t^2+B w_J^2$ was minimized at fixed sum.
The remaining records all have $f=4,b_f=2$,
after possibly interchanging two fours. They are
\[
       (g,b_g)=(4,0),(8,2),(16,4),(16,6),
                       (18,6),(18,8),(32,14).
\]

\subsection*{The extra labels at finite scale}

Let $A$ now denote the four-label of evaluation
two. The other label at $g$ is rational even
at $g=4$ by the distinct evaluations. The two
hypotheses of Lemma~\ref{lem:silvercolumn} hold.
Indeed for $g>4$ use Corollary~\ref{cor:signedsquare}
and the parity argument of
Section~\ref{sec:signedtwelve}, since $v_2(g)\ne2$.
At $g=4$ the residues are distinct by
\eqref{eq:fourhalf}. The block has odd size greater
than one by inertia, excluding the exceptional case of
Lemma~\ref{lem:signedsquare}, and the block sum gives
evenness as in Section~\ref{sec:signedtwelve}.

The proof of Lemma~\ref{lem:silvercolumn} applies
without passing to a limit. Indeed $t+1/4<1/2$ and
\[
 Q_E+2t\le1/\sqrt2+t+2/E+2\sqrt{8/E}<1.
\]
Thus at the two extra labels we have
$U_i=\epsilon_i$ in the notation of that lemma.
By the proof of Lemma~\ref{lem:fourordnorm} we
have $v_2(E)=v_2(D)$ and $n-e$ even. Thus
$t/s\le(1+u^{-5})/u<.173$, so $2O\ge2\rho_n s^2>66.8t^2$
and $t<.087$.

Write $v_1,v_2$ for the two entries $\epsilon_i q_i$
in \eqref{eq:signedtrace}. They belong to $K$,
are Galois stable as a multiset, and
\[
       v_1+v_2=1/2-t,\qquad
              1/(4v_i)\in\Z[\sqrt2]
\]
by $S_{A,i}/S_{P,i}$. Two rational entries of
this form cannot have sum strictly between $3/8$
and $1/2$. Thus the entries are conjugate. Write
$1/(4v_1)=a+b\sqrt2$ and $m=a^2-2b^2$.
Then $t=(m-a)/(2m)$ gives $|m|\ge6$, and
\[
          (v_1-v_2)^2=(1/2-t)^2-1/(4m).
\]
Retain the extra difference axis of
Section~\ref{sec:silverfour} in the equal average
of the two signs. We obtain
\[
  1/2>66t^2+(x_*-.0002-t)^2+
                  (1/2-t)^2-1/24+\epsilon_E^2+\epsilon_J^2 .
\]
For $g\ge8$ we have $x_*\ge.6248$ and the
quadratic alone exceeds $1/2$. At $g=4$ we have
$x_*=.4998$ and $\epsilon_E+\epsilon_J\ge1/2-\xi>.4$.
Adding $.08$ gives the same contradiction.
\end{proof}
\section{Exactly two supplementary signed pairs at eight}
\label{sec:silverone}

\begin{theorem}\label{thm:silverone}
In the setting of Theorem~\ref{thm:silverfourend}
there are exactly two supplementary signed pairs
of irrational codegrees.
\end{theorem}

\begin{proof}
It remains to exclude one pair $J,J'$. We first determine
the possible signed spectra and then compare the
local factors at two and three. Use
\[
        U=q C_n,\qquad A=C_e+l C_j,\qquad
        m=l^2B_e/B_j>1,\qquad d=(\alpha-\alpha')^2 .
\]

\subsection*{The two-pair congruence}

Take $L=1$ if all four static evaluations of $X$
are rational. Otherwise start with a length $L$
with irrational evaluation as in
Proposition~\ref{prop:silveronelong}. First assume
one such length suffices to clear all these terms.
Use $T_*=1200000$ by Proposition~\ref{prop:silveronelow}.
At $L>1$ we may reduce this bound on $1/t$ by
\[
     (1/2-2/L-\sqrt{4/L})_+^2\le 3t+\sqrt{7t}.
\]
As in Section~\ref{sec:signed12one}, use
$a=q^2B_e/B_n<2T_*$, $d<2T_*^2$ and
\begin{gather*}
 l\mid\gcd(Lg_*,M_e),\qquad
 k\mid\gcd\big(Lg_*(T_e-T_j),4Ld^2(m-1)/B_e,
                                  M_e+lM_j\big),\\
 2U< k\le4L^3 d^4,\qquad k<T_* C_e,\qquad
                       .05k\le A<.73k .
\end{gather*}
Here the unscaled $W$-moment gives the last term
of each gcd. Use the gap, parity, $q,e,j$ and
divisors $l,k$, with the dimension conditions and
$2\delta_D^2+\delta_E^2+\delta_J^2\le1/2$.
Fill the static lengths by divisors of $k$ giving
the reciprocal sum. For $L>1$ reserve two copies
of $L$ with $U+2k/L<A$. At $t<1/2000$ stop at
static length $400$ as in Section~\ref{sec:signed12one}.

Use the determinant test there, now with $K=\Q(\sqrt2)$.
At $L>1$ include the discriminant eight for the
reserved pair. Even at four copies of $L$ this
allows all required square classes, since we allow
a further pair over $K$ and a quartic containing
$K$ is either biquadratic or cyclic with discriminant
square class two.

If two different lengths have irrational evaluation,
write them as $b_1<b_2$. By \eqref{eq:silveronemass}
we have $b_1=8,12$, $b_2\le100$. Now $e+j$ is
even by the determinant. Use the two free pairs of
Section~\ref{sec:signed12four} at prescribed
$x=1-2/b_1-2/b_2$ with $L=\operatorname{lcm}(b_1,b_2)$
and $U+2k/b_1+2k/b_2<A$.

Form the ordinary lists by the reciprocal sum,
energy and moment modulo two. Impose the first
three inequalities under \emph{Two integral classes}
in Section~\ref{sec:signed12one}, including equality
of the odd multisets. The results of
\rankfile{checks/silverone.py}{\nolinkurl{checks/silverone.py}} are
\[
\begin{array}{l|rr}
 \text{static }X&\text{signed records}&
                         \text{admitting ordinary data}\\\hline
 \text{rational}&378&105\\
 \text{one exceptional length}&84&8\\
 \text{two exceptional lengths}&2&0 .
\end{array}
\]

\subsection*{Unit coefficients and local factors}

For $b=\Tr(\beta/P_j)$ with $\beta=\chi_J(X)$,
use the same trace equation and unit coefficient
tests on $X,X^\sigma,W$ as in
Section~\ref{sec:signed12one}. Now $b$ is even.
In fact $\beta/u^{\lfloor j/2\rfloor}$ equals
\[
     b/2+v\sqrt2\quad(j\text{ even}),\qquad
     b/2+v+v\sqrt2\quad(j\text{ odd})
\]
for $v\in\Z$, and both conjugates must be positive.
The eight exceptional records have fewer than
four copies of $L$. Use $r\pm v_0\sqrt2$ with
$r\ge2$, $0<2v_0^2<r^2$ at two copies.
These make zero total contribution on
$X^a-(X^\sigma)^a$ and on $X^a(W^b-1)$.
There is no solution on these eight records.
For rational static values the $26$ choices give
$17$ spectra,
all with $q=1$.
\[
\begin{array}{ccc|rr|l}
 n&e&j&k&k_J&\text{static codegrees}\\\hline
 3&1&2&56&28&(4,4,8,8)\\
 4&0&3&112&28&(4,4,16,16),\ (4,8,8,8)\\
 6&0&4&672&96&(4,4,14,14)\\
 6&2&4&840&140&(4,4,5,20),\ (4,4,8,8)\\
 6&2&4&960&60&(4,6,160,240),\ (4,6,192,192),\\
   &&&&&(5,6,20,96),\ (6,8,8,96)\\
 12&4&8&97920&2880&(4,6,6,64)\\
 12&4&8&102816&3024&(4,4,9,144)\\
 12&4&8&114240&3360&(4,4,8,32)\\
 12&4&8&128520&3780&(4,6,6,9)\\
 12&4&8&134640&3960&(4,4,6,24)\\
 12&4&8&157080&4620&(4,4,8,8)\\
 12&4&4&171360&140&(4,4,4,144)
\end{array}
\]

\paragraph{A single factor of conductor exponent one.}
For $k=56,840,157080,171360$ the dyadic conductor
exponent at $J$ is one. Indeed the exponents on
$E,J$ are $2v_2(k)+ (e\bmod2)-3$ and
$2v_2(k_J)+(j\bmod2)-3$, respectively.
No other factor has exponent one. A four is rational
or Gaussian by Section~\ref{sec:signed12one}, so has
exponent two. A pair at eight has different exponent
at most three, hence conductor exponent at least three
if quadratic. The remaining rational lengths give the
assertion immediately. This is impossible by the
argument of Section~\ref{sec:signed12end}.

\paragraph{Six at the prime three.}
For $k=960,97920,128520,134640$ all signed sixes
are rational. Where there are two, a pair over
$\Q(\sqrt{-3})$ fails the determinant test, and
these are the only alternatives by
Section~\ref{sec:signed12one}. Each requires just
one totally ramified partner at three by
Proposition~\ref{li:conductor}. The partner must be
static by inertness in $K$, and cannot be another
six since $1/3$ is not integral at three.
For $97920,128520$ there are too few other static
positions of length divisible by three. For $134640$
the only possible partner gives $1/6+1/24=5/24$.
For $960$ it gives
\[
  1/6+1/240=41/240,\qquad
  1/6+1/96=1/6+2/192=17/96.
\]
Indeed a repeated $192$ requires a quadratic field
of absolute discriminant in the square class of six,
hence of discriminant $\pm24$, ramified at three.
All these masses fail integrality at three.

\paragraph{Binary weights.}
For $k=672,102816,114240$, the numbers of ordinary
lists passing the three inequalities and the odd
multiset test above are $6,2,4$, respectively.
Their minimum numbers of sixes are $3,3,2$.
Yet the signed side has at most $2,0,0$ positions,
respectively, whose binary weight is two modulo four.

Indeed every signed residue is binary. For the
fourteens, even allowing both discriminants $-4,-7$
by the difference bound gives only binary residues.
At fours use Section~\ref{sec:signed12one}.
On $E,J$ the rows $p+v\sqrt2$ of codegree $bP_i$
have weight $p\cdot p=b B_i C_i/4$ modulo four by
orthogonality to their conjugates, also at $e=0$.
This is zero modulo four throughout. Fours have weight four. For every rational row the
weight is congruent to its length modulo four.
Only the fourteens could contribute.
But each ordinary six must be rational, since a
pair over $\Q(\sqrt{-3})$ has nonbinary residue by
Section~\ref{sec:signed12one}. Its weight is two
modulo four, contradicting equality of the residue
multiplicities by Theorem~\ref{li:transfer}.

\paragraph{One dyadic block.}
At $k=112$ both signed lists have the same four
ordinary possibilities. In addition to $(4,112)$
they are
\[
 \begin{array}{c|l}
  \text{ordinary pairs}&\text{static}\\\hline
 (1,14),(2,112)&4,4\\
 (2,56),(2,28)&4,8\\
 (1,28)&4,4,16,16\\
 (1,28)&4,8,8,8 .
 \end{array}
\]
If there is more than one dyadic block, take one
away from $J,J'$. By inertia it contains both
positions at $E$ or neither. The latter is impossible
since a nonempty sum of the static masses is strictly
between zero and one with denominator a power of two.
Thus its mass is $1/56+u_0/16$ for $0\le u_0\le10$
integral. The denominator is odd only at $u_0=2$.
Hence the mass is $1/7$ and the size at least three.

No ordinary list has such a block. In units of $1/56$
the pair at $(4,112)$ contributes $17$, already too
much. In the first list the only way to reach eight
is the pair $(1,14)$ alone, of size two. In the
second list the other contributions are $6,12,14,7$.
In the last two, neither $1/7$ nor $1/7-1/14$ is a
sum of fractions with denominators powers of two.

All ordinary rows therefore have a common binary
residue of weight four by the four-row. The pairs
$(1,14),(2,28)$ give $p\cdot p=14,42$, respectively,
impossible modulo four. Two ordinary fours cannot
share a residue. Their half-sum would be supported
on two positions including the unit, and orthogonality
to the dimension row would give a nontrivial invertible.
This leaves the last list alone.

The eights in this list are rational.
Indeed a quadratic pair over $\Q(\sqrt{\pm2})$
would have mean of squared length four on the
same support as the four, giving the same
half-sum obstruction. A Gaussian pair would
be the only imaginary pair, requiring its
imaginary part of squared length four to lie on
one dual pair, which is impossible.

Write $S$ for the common support of size four.
Each eight has signs on $S$ and one entry $\pm2$
off $S$. These extra positions are distinct.
Otherwise orthogonality and the unit entry force
the same signs on $S$ and opposite doubles. The mean
of the two rows gives the same half-sum obstruction
with the four-row. Thus the restrictions to $S$ of the four-row
and the three eights form a Hadamard matrix. Change
column signs to make the four-row one on $S$.

Write the row at $28(2+\sqrt2)$ as $a+\sqrt2 y$
with integral vectors. Its squared length and
orthogonality to its conjugate give $\|y\|^2=14$.
We have $\sum_{i\in S}y_i=0$. By orthogonality to the
three eights and the Hadamard identity the three extra
coordinates contribute $\sum_{i\in S}y_i^2$ to the
squared length. Hence at the last position $b$
\[
                 14=2\sum_{i\in S}y_i^2+y_b^2 .
\]
The sum of squares on $S$ is even by the zero sum.
This would give $y_b^2\equiv2\bmod4$, a contradiction.
\end{proof}

\rankchapter{silvertwotiny}{The last signed pairs at eight and five}{%
We compare the signed and ordinary lengths at discriminants
eight and five. Using both orders closes the cases left by
spherical descent and completes the classification in degree
two.}
\section{Two supplementary signed pairs at eight}
\label{sec:silvertwotiny}

By Theorem~\ref{thm:silverone} we may now write
the signed pairs as $E,I,J$, with indices $e,i,j$
respectively, and put
\[
     x=t+w_I+w_J=1-1/f-1/g,\qquad 4\le f\le g ,
\]
where $f,g$ are the two static codegrees.
Thus $i,j\ge1$ and at least one is at least two.
We may have $e=0$ and also $I=J$. In all cases
$fg$ is square or twice a square, by the determinant
argument in Section~\ref{sec:silverfour} when
$f<g$. We write $a,b$ for the two indicator
evaluations, using half-traces when necessary,
and set
\[
           z=1-a/f-b/g,\qquad p=8-a^2/f-b^2/g .
\]
The notation for the pairs further includes
$\pi_F=\Tr_K(\chi_F(Z)^2/F)$, with the two
occurrences counted separately when equal.

\begin{proposition}\label{prop:silvertwotiny}
With these conventions $t>1/1200000$.
\end{proposition}
\begin{proof}
Suppose $t\le t_*=1/1200000$. Then
$h\le H/4$ with $H=4(3t_*+\sqrt{7t_*})<.0098$.
For the same reason as in the proof of
Proposition~\ref{prop:silveronelow}, $f,g$
are even and at most $52$. Thus all ordinary
static codegrees are even by dyadic transfer.

\paragraph{A lower bound on ordinary energy.}
Ordinary static codegrees prime to three equal
eight. For a rational six the reservation of
a separate twelve in
Section~\ref{sec:silveronelow} applies.
The other possible field at six is
$\Q(\sqrt{-3})$ by Section~\ref{sec:signed12one}.
Its different at three is the maximal ideal,
so the conductor at six on this factor is
also the maximal ideal. Hence the projection
is maximal since the residue field is $\mathbb F_3$.
It has just one partner factor with the same
residue field by Proposition~\ref{li:conductor}. That
factor is static by inertness. If its degree
is $d$ and its length $r$, then $6\mid r$ and
\[
       \frac8{2+d}
       \big(1/12+d(1/r-1/8)\big)^2<.00245
\]
by \eqref{eq:threeuniform}. Thus $r\ne6$ and
$d\le2$, since for $d\ge3$ the left side is at
least $(d-2)^2/(72(d+2))$. For $d=2$ the total
mass is at most $1/2$. For $d=1$ the partner is a $\Q_3$-axis,
with $3\Vert r$ by the conductor,
and $r=12$ violates the displayed bound. Hence
$r\ge24$ and the mass is at most $3/8$.
In each case the group has mass at most its
size divided by eight. Thus at $m$ ordinary moving pairs
\[
            O\ge\frac{(m/4)^2}{50/49+2(m-1)}>.06 .
\]

\paragraph{A short signed pair.}
For $a,b$ use one at an odd length, even values
at even lengths, allowing a common integral mean
at equal multiples of four of size at least eight.
The latter exception is for a pair over $K$.
Use
\begin{gather*}
 R=H-2\big((a+2)/f-1/2\big)^2-
              2\big((b+2)/g-1/2\big)^2\ge0,\\
 z^2\le px,\qquad z^2/3+2(a^2/f^2+b^2/g^2)\le1,\qquad
        |2x+z-2|\le\sqrt{2R}+H/4
\end{gather*}
by \eqref{eq:12tinydef}. There are $27$ records.
Every one satisfies
\[
 x+z-t_*-4/3000-\sqrt{p(t_*+8/3000)}>.9.
\]
If $3000<I\le J$, the left side is a lower
bound on the sum of the plus coordinates at
$I,J$ by Cauchy--Schwarz, yet this sum is at
most $\sqrt{1-4O}<.88$. Hence after ordering
$I\le J$ we have $I\le3000$.

Apply the remaining tests of
Proposition~\ref{prop:12tiny} with the following
parameters. Take $I=k_I P_i$ in this range with
$8\mid N(I)$, $\delta_I^2<1/2$, and let
\[
 y=x-w_I,\qquad
 v=\min\{2/\Tr_K I,\ 2(\operatorname{den}(y)t_*)^2/(y-t_*)\}.
\]
For $y>0$ one has $y>t_*$ on this list.
Again $1/J\le v$ since $k/k_J\mid
\operatorname{den}(y)C_e$. At $I$ impose the
individual indicator bounds with repetition
allowed if $0<x-2w_I\le t_*$. Use
\begin{gather*}
 \delta_I^2+(y-t_*-2v)_+^2+2O\le1/2,\quad
 R_1=R-(2w_I+Q_I-1)^2\ge0,\\
 |z-Q_I+2y-1|\le\sqrt{R_1}+H/4,\qquad
            (z-Q_I)^2\le y(p-\pi_I),\\
 2O+(\delta_I\pm\epsilon_I)^2+
 \left(|y\pm(z-Q_I)|-t_*-2v-
         \sqrt{(t_*+4v)(p-\pi_I)}\right)_+^2\le1/2 .
\end{gather*}
In the first test use $O>.06$, and in the last
use this strict bound on each sign. The calculation
in \rankfile{checks/silvertwotiny.py}{\nolinkurl{checks/silvertwotiny.py}} gives $19$
possibilities with
\[
  i\le2,\quad k_I\le16,\quad y\ge7/16,\quad
            \operatorname{den}(y)\le96,\qquad O<.111 .
\]
No prime greater than eleven divides $fg k_I$.

These bounds exclude imaginary sixes.
Indeed $k_J\ge1/(96t_*)$ and $k\ge2/t_*$, so
all three signed moving pairs are over $K$.
Here even if $E=J$, the dimension pair itself
is over $K$, leaving room for just one other
pair there. If the two static rows are conjugate,
their field has discriminant of absolute value
a power of two by the determinant since the
moving fields are all $K$. Thus every signed
residue at two is rational. An imaginary pair
of sixes has nonrational residues there by
Section~\ref{sec:signed12one}. This proves that
all sixes are rational, with separate twelves
as required below.

\paragraph{The primitive part.}
By the first lower bound there are at most two
ordinary moving pairs and any supplementary one
has index one, since $(1/2)^2/(50/49+9/8)>.111$.
Hence $s$ belongs to the list of $22$ rational
numbers in Section~\ref{sec:silveronelow} and
$n\ge7$ as there. Write $y=N/R_0$ in lowest terms
and $l=k/k_J$, so that
\[
            Nk=R_0(C_e+l C_j),\qquad l\mid R_0 C_e .
\]
At $e\ne j$, interpolation on $W$ at the primes
of $P(n)$ as in Section~\ref{sec:silverfourlow}
again requires $P(n)\mid\operatorname{num}(s)$,
impossible. Indeed all static terms and the
short pair have integral denominators locally
in the sense that $fg k_I$ is a unit there.
At $e=j$ we have $C_e\ge(y/t-1)/R_0>5400$,
so $e\ge10$. Also $C_n\le s(1+R_0 C_e)C_e/y
<112 C_e^2$, giving $n<3e$. A prime of $P(e)$
divides $k$ since $P(e)>96\ge N$. It divides
$k_D$ by equality of prime supports, hence $C_n$
by the denominator bound on $s$. This contradicts
$e<n<3e$ and proves the result.
\end{proof}
\section{The first range of multipliers at eight}
\label{sec:silvertwoend}

\begin{proposition}\label{prop:silvertwoend}
With the hypotheses and notation of
Section~\ref{sec:silvertwotiny}, one has $k>100000$.
\end{proposition}

\begin{proof}
We give the finite calculation. We first compare the two
spectra. Unit coefficients then reduce the problem
to sixteen signed lists, which we exclude locally.

\paragraph{Comparison of spectra.}
Use even $k\le100000$, $s<.51$, $34t^2<1$
and $1200000 C_e>k$. List $(n,e,q)$ by the
dimension tests of Section~\ref{sec:silverfourend}.
In particular $2(T_n-2)\le k^2$. Take two
supplementary slots as there and use
\eqref{eq:12threeW}. Complete the static sum
with divisors $4\le f\le g$ of $k$. Use
$fg$ square or twice a square, requiring
$2B_e B_i B_j fg$ square at distinct static
lengths and distinct supplementary pairs.
Apply the two-pair congruence of
\cite[Lemma~12.5]{R7} twice, retaining $E$
and one supplementary pair, clearing with the
multiplier of the other. In this clearing factor
include also $f$ by least common multiple when
$f=g$ is a multiple of four at least eight.

The result of \rankfile{checks/silvertwodirect.py}{\nolinkurl{checks/silvertwodirect.py}}
is $3537$ signed spectra including $n,q$. Join
with the ordinary order as in
Section~\ref{sec:signed12end}. The following
are the counts in \rankfile{checks/silvertwojoin.py}{\nolinkurl{checks/silvertwojoin.py}}.
\[
\begin{array}{l|rr}
 &\text{signed}&\text{joint}\\\hline
 \text{ordinary completion}&801&11671\\
 \text{moments and scalar tests}&492&5414\\
 \text{dyadic blocks}&212&1278\\
 \text{static indicators and inert primes}&95&375\\
 \text{first trace and four-column}&55&200
\end{array}
\]
Order the ordinary supplementary pairs by increasing
index and, at equal index, decreasing multiplier.
Thus the last column counts each joint spectrum
once. Use the odd multisets, moment congruences,
scalar inequalities and block comparisons of
Section~\ref{sec:signed12end}, with moments through
exponent five. In the
dyadic partitions isolate odd static positions
and pairs with $v_2(N(F))=3$. Even in the
presence of a repeated pair a position with this
valuation uses the full different of $K$. After
unramified extension each such pair is isolated.

Here are the remaining tests.
\begin{itemize}
\item For a static length $r$ occurring just
once with $p_0\Vert r$ at
$p_0=3,5,11,13,19,29$, require a static length
$s_0\ne r$ with $p_0\mid s_0$ such that
$1/r+a_0/s_0$ is integral at $p_0$ for some
$a_0$ between one and the multiplicity of $s_0$.
All these primes are inert, so a rational position
of valuation one needs a single totally ramified
static factor as in Section~\ref{sec:silverfourlow}.
\item Take the static indicator choices of
Section~\ref{sec:silvertwotiny} with
$H=4(3t+\sqrt{7t(1-t)})$, requiring $R\ge0$,
$z^2\le px$ and $z^2/3+2(a^2/f^2+b^2/g^2)\le1$.
At $z=0$ require $t=1-x$ by saturation. At two
fours with values two and zero require more than
one block by \eqref{eq:fourhalf}. Put $V=1/2-2O$,
$P=1/E+1/I+1/J$ and $P_F=P-1/F$.
Use the plus coordinates on all three pairs,
then on each two, to obtain
\[
 \begin{split}
 x+z&\le \sqrt{3V}+2P+2\sqrt{pP},\\
 x+z-w_F&\le\sqrt{2V}+2P_F+\sqrt{p(w_F+4P_F)} .
 \end{split}
\]
\item Require $s+2/k_I+2/k_J\le x$ from the
unit coefficient of $X$. At $f=4,a=2$ and
$I\ne J$, if $g=4$ or $v_2(g)\ne2$, apply the
column proof of Section~\ref{sec:silveronelong}
whenever
\[
         t+1/\sqrt2+2/E+2\sqrt{8/E}<1 .
\]
Thus $q$ is odd with $n-e$ even, and every
other signed codegree outside $E,E',4$ has
strictly smaller valuation than $E$ at two.
\end{itemize}

\paragraph{The forgotten Perron label.}
Use the two supplementary pairs in the calculation
of $X$ from Section~\ref{sec:silverone}, with the
same two formulas for each positive trace. Even
for a repeated pair the values of $X$ are in $K$
by the proof of Lemma~\ref{lem:fourmate}.
At the static positions take positive integers,
also allowing $r\pm d\sqrt2$ with
$0<2d^2<r^2$ if $f=g\ge8$ is divisible by four.
Use the unit coefficient of $X$ and those of
\[
 \begin{gathered}
 X^a-(X^\sigma)^a,\quad X^a(W^{\pm1}-1)
                              \quad(1\le a\le3),\\
                 X^a(X^\sigma)^b\quad(0\le a,b\le3).
 \end{gathered}
\]
For the first line join the residues of the two
supplementary contributions. These tests in
\rankfile{checks/silvertwoxz.py}{\nolinkurl{checks/silvertwoxz.py}}
give $55$ choices on $16$ signed spectra, all with
$q=1$ and $I\ne J$. The last column counts ordinary
lists for each signed spectrum. The table and the
ordinary data used below are checked in
\rankfile{checks/silvertwoend.py}{\nolinkurl{checks/silvertwoend.py}}.
\[
\begin{array}{c|ccc|c|r}
 n&(e,k)&(i,k_I)&(j,k_J)& f,g&\#\\\hline
 3&(1,56)&(1,8)&(2,28)&4,4&2\\
 3&(1,56)&(1,4)&(2,28)&8,8&4\\
 4&(2,96)&(2,32)&(2,24)&4,4&6\\
 4&(2,96)&(2,96)&(2,16)&4,4&6\\
 4&(0,112)&(1,8)&(3,28)&4,8&1\\
 4&(0,112)&(1,4)&(3,28)&16,16&1\\
 4&(0,112)&(2,16)&(3,28)&8,8&1\\
 4&(2,112)&(1,28)&(2,16)&4,4&2\\
 4&(3,168)&(1,24)&(3,28)&4,4&1\\
 5&(3,168)&(1,24)&(3,28)&4,4&2\\
 6&(0,672)&(1,4)&(4,96)&14,14&6\\
 6&(2,672)&(2,12)&(4,112)&6,48&5\\
 6&(2,672)&(2,12)&(4,112)&8,16&8\\
 6&(2,672)&(4,112)&(4,96)&6,6&11\\
 6&(2,840)&(1,4)&(4,140)&5,20&1\\
 6&(2,840)&(3,20)&(4,140)&5,20&1
\end{array}
\]

\paragraph{The local obstructions.}
Each of the three pairs has character field $K$.
Indeed the dimension pair already has this field
by Proposition~\ref{li:fields},
and the two remaining pairs are distinct.
At $k=56,840$ the only factor of dyadic conductor
exponent one is $J$. At $672$ with $(f,g)=(8,16)$
it is $I$. This is impossible as in
Section~\ref{sec:silverone}.

At $96$ and at $672$ with two sixes all three
indices are even. The product of the codegrees
is a square, whereas the three fields $K$ contribute
square class two to the absolute discriminant.
The two static positions cannot compensate. They
are rational or form a pair of discriminant $-4$
at four or $-3$ at six by Section~\ref{sec:signed12one}.

At $672$ with $(6,48)$ the block comparison forces
one dyadic block. The rational six has conductor
exponent one and can have only one partner factor
by Proposition~\ref{li:conductor}. With $(14,14)$ every ordinary
list contains at least three sixes. The binary weight
argument of Section~\ref{sec:silverone} applies,
since $(1,4)$ also has weight zero modulo four.
Only the two fourteens can have weight two modulo four.

\paragraph{The block at $168$.}
Each ordinary list contains two fours in distinct blocks
by Section~\ref{sec:silverone}. Thus there is a
signed block away from $E$. Its mass has odd
denominator. Since $w_I=1/12$ and $w_J=5/14$,
it consists of $I,I'$ and one four, or of $J,J'$
and both fours. The latter mass is $6/7$, leaving
only $1/7$ for a part containing an ordinary four.
Hence $I,I'$ share a block with a single four.
This four is rational, since a Gaussian pair stays
together at two.

Write $a$ for its row and $p+\sqrt2 v$ for the row
at $24(2+\sqrt2)$. Multiplying each basis element
by the block idempotent and taking its unit coefficient
gives, entrywise,
\[
   \frac a4+\Tr_K\left(\frac{p+\sqrt2 v}{24(2+\sqrt2)}\right)
       =\frac{3a+p-v}{12}\in\Z_2 .
\]
Thus $p-v-a$ is divisible by four. Orthogonality
gives $p^2=24$, $v^2=p\cdot v=12$ and
$a\cdot p=a\cdot v=0$. Hence
$\|p-v-a\|^2=16$. This vector is supported on
a single position, impossible since it is orthogonal
to the nowhere-zero signed dimension row.

\paragraph{The lists at $112$.}
Here the block comparison forces a single block
and the ordinary order has a four, hence the
residue has weight four. Besides $(4,112)$ the
ordinary lists are
\[
    (1,28),(1,8)\ ;\ 4,8,\qquad
    (1,28)\ ;\ 4,8,8,8,\qquad
    (2,56),(2,28)\ ;\ 4,8 .
\]
The last two were excluded at the end of
Section~\ref{sec:silverone}. The first reduces to
the same three-eights argument. Indeed write the
row at $8(2+\sqrt2)$ as $p+\sqrt2 v$. Its squared
length and orthogonality to its conjugate give
\[
          p^2=8,\qquad v^2=4,\qquad p\cdot v=4.
\]
Thus $p$ and $p-2v$ are orthogonal integral rows
of squared length eight. Both have unit entry one
and reduce modulo two to the common residue, since
$\sqrt2$ vanishes in the residue field. Together
with the rational eight they meet all the conditions
used there, giving the same contradiction modulo four.
\end{proof}
\section{A short signed pair for small reciprocal mass}
\label{sec:silvertwolarge}

\begin{proposition}\label{prop:silvertwolarge}
In Section~\ref{sec:silvertwotiny}, if $t\le1/2000$
then $\min(I,J)\le20000$.
\end{proposition}

\begin{proof}
Put $t_*=1/2000$, $Y=20000$ and suppose $I,J>Y$.
Use the static calculation of
Section~\ref{sec:silvertwotiny} at this $t_*$,
including one at odd lengths. Each length is at
most $400$ by the individual defect and Parseval
as in Section~\ref{sec:signed12one}. Also $z>0$,
since at $z=0$ we would have $t=1/f+1/g$ by
saturation. Use the sum of plus coordinates on
$I,J$ to obtain
\[
 L=x+z-t_*-4/Y-\sqrt{p(t_*+8/Y)}
               <\sqrt{1-4O}.
\]
The first test $L<1$ leaves $37$ records in
\rankfile{checks/silvertwolarge.py}{\nolinkurl{checks/silvertwolarge.py}}. Those with
an odd length or a length below eight are
\[
\begin{array}{cc|cc}
 f&g&a&b\\\hline
 5&20&1&10,12\\
 6&6&2&2\\
 6&12&2&6\\
 6&24&2&10,12 .
\end{array}
\]
At two sixes all rows there are rational by the
determinant and the six-row test. Thus at five
for the first line and at three for the others
the two static rows must pair by inertness.
We need both $p_0^2\mid f+g$ and
$p_0\mid a-b$ at the indicated prime $p_0$,
which excludes these lines.
The rest have
\begin{equation}\label{eq:silverlargeO}
 f,g\ge8\text{ even},\qquad O<.079,\qquad
 O\ge.06\ \Longrightarrow\ (f,g,a,b)=(8,18,4,8).
\end{equation}

\paragraph{Ordinary sixes.}
No ordinary static length is odd and there is
no four by \eqref{eq:threeuniform}. We claim
every six is rational. Otherwise the imaginary
pair over $\Q(\sqrt{-3})$ has nonrational dyadic
residue as in Section~\ref{sec:signed12one}.
On the signed side such a residue can only
occur at a repeated pair $I=J$. Indeed at equal
static lengths the quadratic discriminant, if
present, has no odd prime by the determinant,
so the two residues are rational. The dimension
pair has rational residue as well. Thus $I,J$
form a quartic factor, and the two conjugate
residues have size two each by inertia and
Frobenius. Each has mass $(x-t)/2>1/3$.
An ordinary block of size two containing the
nonrational six has at most mass $1/3$ since a
moving pair stays together and all static lengths
are at least six. This proves the claim.

At three each six therefore needs a separate
static partner of length divisible by three.
It cannot be six by integrality at three.
Consequently the total static mass is at most
one eighth of the number of positions. As in
Section~\ref{sec:silvertwotiny}, $O>.06$ and
two or more moving pairs would give $O>.082$.
Thus $D,D'$ are the only moving pair and
\[
                 1/4\le s<\sqrt{.079/.98}<.284 .
\]
All six static positions must be eights or
reserved six-twelve pairs. Indeed a reserved
partner at eighteen or above loses at least
$1/36$ from the maximum mass. In this case
$s\ge 5/18$ and the partner must be eighteen,
as a partner at twenty-four already loses
$1/24$. But the six needs an integral mass
at three with its partner factor, which is
impossible at a single eighteen. A further
position in the factor would lose at least
$1/8-1/18$ more. Outside the reserved pairs
a length of twelve or more also loses at least
$1/24$. Only one ten could occur, and it would
have no partner at five. Hence $s=1/4$.

\paragraph{Interpolation.}
By \eqref{eq:silverlargeO} we have $(f,g)=(8,18)$.
Since $k_D=4C_n$ and $18\mid k$, equality of
prime supports gives $3\mid C_n$, or $n\equiv2$
modulo four by the order of $u$ at three. Thus
$n\ge6$. Put $r=k/k_I,l=k/k_J$. Interpolation
on $W$ in the signed order gives
\begin{equation}\label{eq:silverlargeP}
       P(n)\mid 1+r[i=e]+l[j=e] .
\end{equation}
Indeed at each prime of $P(n)$ the value $u^e$
is distinct in residue from all the other
powers except those of equal index and orientation,
since every index is less than $n$. The two
static denominators are units there. Thus the
part of the reciprocal sum at this eigenvalue
is integral locally. At $e=0$ combine the two
equal positions. This proves the divisibility.

The right side of \eqref{eq:silverlargeP} is
at most $x/t<1200000$ by
Proposition~\ref{prop:silvertwotiny}, so
$n=6,10,14,18$. For this bound use
$P(n)>u^{\sqrt n}/(3n)$ at $n\ge160$, and the
minimum $1370881$ for $22\le n<160$ in the
progression. At all four remaining indices
$P(n)>1$, so we may take $i=e$.
We have $.1<w_I,w_J<.8$, since
$w_I=\delta_I+2/I<1/\sqrt2+2/Y$ and likewise
for $J$, while their sum is $x-t$. Hence
$i,j\ge5$ by $w_I I=1+u^i$.

Finally take $5\le e<n$, $q\le775$ since
$N(\alpha)=q^2B_e<2s/t$, and $k=4q C_n>100000$.
Require $18\mid k$, prime support as for $C_n$,
the gap test and $2000 C_e\le k<1200000 C_e$.
For $r\mid k$ in the mass range with $I>Y$
and $5\le j<n$ the test
\[
       l=(kx-(1+r)C_e)/C_j\in\Z_{>0},\qquad
           l\mid k,\qquad P(n)\mid1+r+l[j=e]
\]
has no solution.
\end{proof}
\section{A lower bound on the dimension trace at eight}
\label{sec:silvertwomid}

\begin{theorem}\label{thm:silvertwomid}
In the setting of Section~\ref{sec:silvertwotiny}
we have $t>1/2000$.
\end{theorem}
\begin{proof}
Suppose $t\le1/2000$. We have $k>100000$ and
may order $I\le J$, so $I\le20000$ by
Propositions~\ref{prop:silvertwoend}
and~\ref{prop:silvertwolarge}.
Both masses $w_I,w_J$ exceed $1/40$ by
\[
         2w_F+\sqrt{8w_F}\ge1-\sqrt{4(3t+\sqrt{7t})}
\]
from the defect. They are below $.73$ by the
individual energy and divisibility tests of
\eqref{eq:silveronemass}, also allowing
$w_F\le1/2$ at index one.

Divide the remaining range into three intervals
$1/T_*<t\le1/A$. Use the tests of
Section~\ref{sec:silvertwotiny} at $t_*=1/A$
as follows. Use static lengths through $400$
with $z>0$ as in Section~\ref{sec:silvertwolarge}.
Exclude $(5,5)$ and $(6,6)$ by the inert primes
five and three. For distinct lengths and
\[
          p_0=3,5,11,13,19,29,37,43,53,59,61,67,83
\]
with valuation one at either length use
$p_0^2\mid f+g$, $p_0\mid a-b$ by inertness.

Take $I=k_I P_i$ with $w_I>1/40$ in the indicated
range. Set $y=x-w_I$ and impose
$1/40<y<.74$. Use the upper bounds
\[
  1/I\le U,\qquad
  1/J\le v=\min\{U,2(\operatorname{den}(y)t_*)^2/(y-t_*)\}
\]
with $U$ computed by rounding down $\delta_I$
in $(w_I-\delta_I)/2$. Require
\[
            x+z-t_*-4U-\sqrt{p(t_*+8U)}\le1 .
\]
This is the same plus sum test as before. Use
the short indicator calculation with $O$ dropped
in the first energy bound. Unless $0<x-2w_I\le t_*$
we can use $I\ne J$. In that case require in
both signs of the last energy bound
\[
   O>.98(1/4-\lambda)^2,\qquad
     \lambda=\sum_{r\in(f,g),\ r\ \mathrm{odd}}
                          (1/r-1/8)_+ .
\]
Indeed all signed dyadic residues are rational,
so every ordinary six is rational. There is no
ordinary four. Each six needs a separate partner
of length at least twelve at three. A partner at
nine is impossible since at most two ordinary
positions have odd length, and neither $1/6+1/9$
nor $1/6+2/9$ is integral at three. Thus the
ordinary mass on $m$ moving pairs is at least
$m/4-\lambda$, by equality of the odd multisets,
so minimization as in Section~\ref{sec:silvertwotiny}
gives $O\ge(m/4-\lambda)^2/(50/49+2(m-1))$.
For $m\ge2$ this is strictly stronger since
$m/4-\lambda\ge m(1/4-\lambda)$ and $\lambda\le3/20$.
For $m=1$ equality requires $n=3$ and
$s=1/4-\lambda\ge1/10$. But $q^2 B_e/B_n<u^{n-e}$
then gives $10^5s<ks=qC_n<1+u^3<200$.

Count the distinct records $(f,g,i,k_I)$ and
put $L=\operatorname{lcm}(f,g,k_I)$. The results
of \rankfile{checks/silvertwomid.py}{\nolinkurl{checks/silvertwomid.py}} are
\[
 \begin{array}{rr|rrrr}
 A&T_*&\#&\min y&\max L&\text{signed spectra}\\\hline
 100000&1200000&25&3/8&600&0\\
 20000&100000&66&3/10&1440&0\\
 2000&20000&598&11/60&3600&4
 \end{array}
\]
To obtain the last column, write $y=N/R_0$
in lowest terms and $l=k/k_J$. We have
$l^2B_e/B_j>1$ since otherwise
$y\le t_*+s/3<.18$. Apply the two free pairs
calculation of Section~\ref{sec:signed12four}
at these $N,R_0,L,T_*$, using $s<.51$,
$k>100000$ and $k\ge A C_e$. Use the same tests
at prescribed scale as in
Section~\ref{sec:silvertwoend}. This includes
the determinant parity at distinct static lengths
if repetition of $I,J$ is excluded.

Ordinary completion gives $299$ joint records.
After the moments and scalar tests of
Section~\ref{sec:silvertwoend} there are six.
In every one there is just one ordinary static
length divisible by five, either $2310$ or $480$.
Each has valuation one at five and has no possible
partner. This proves the theorem.
\end{proof}
\section{An ordinary energy threshold at eight}
\label{sec:silvertwoordinary}

For the rest of the two-pair problem we have
\begin{equation}\label{eq:silvertwoscale}
 \begin{gathered}
        k>100000,\quad t>1/2000,\quad
        e\ge5,\quad n\ge6,\quad s<.501,\quad
              \rho_n>.9998,\\
  t\le.294s,\quad 2O>23t^2,\quad
       2O+\delta_E^2>24t^2,\quad
                 1/E<4\cdot10^{-7}.
 \end{gathered}
\end{equation}
Indeed apply Proposition~\ref{prop:silvertwoend}
and Theorem~\ref{thm:silvertwomid}, then the
estimates at the beginning of
Section~\ref{sec:silverfourlarge}.

\begin{lemma}\label{lem:silvertwoordinary}
If there is a single dyadic block then $O\ge.06$.
The same bound holds if the ordinary static
codegrees are even, at most one is four, and
none is six.
\end{lemma}
\begin{proof}
The first assertion follows from the second.
In fact no odd codegree occurs in a single block.
The fours are separated and a six would be rational,
since the nonrational alternative has nonrational
residue at two. It would need one totally ramified
partner of degree seven at two, impossible by
dyadic inertia.

Suppose $O<.06$ under the second set of hypotheses.
With $m\ge3$ ordinary moving pairs we would have
\[
       O\ge\frac{(1-1/4-(7-2m)/8)^2}
                     {1.001+2(m-1)}>.06
                  \qquad(m=3),
\]
and at four pairs even $1/7.001$ is too large.
For two pairs the mass is at least $3/8$, so
the second index must be one by
$(3/8)^2/(1.001+9/8)>.06$.
A four is necessary for either one or two pairs
by the same argument, using mass at least $1/4$
or $1/2$ respectively without a four.

With one pair we have $s<.245$, so each of the
five other lengths besides the four is below
$200$. With two write $1/a$ for the index-one
mass, with integral $a\ge2$. Thus $a\le8$ by
$s<.245$, and $s+1/a<\sqrt{3.001\cdot.06}$.
Each remaining static length is below $14$.
Use even lengths from eight in these ranges
with the reciprocal sum and the lower bound
$.9998s^2$ for the cost at $D$. This gives
$131$ records with $\operatorname{num}(s)\le123$.

In the signed order we have
\begin{equation}\label{eq:silvertwoPn}
 \frac{P(n)}{\gcd(P(n),\operatorname{num}(s))}
                    \mid \sum_{F:\ i_F=e} k/k_F<2000.
\end{equation}
Indeed the left side divides $k_D$ since it is
part of $C_n$ after cancellation. The interpolation
argument of \eqref{eq:silverlargeP} now needs no
condition on the static primes, since $u^e$ is
distinct from one and all static terms can also
be killed. The upper bound follows from
$t>1/2000$. Thus $P(n)<246000$ so $n<121$,
using Section~\ref{sec:silverfourlow}. We also
have $q\le45$. Indeed $N(\alpha)=q^2 B_e/B_n<2s/t<2004$
gives this for $B_e\ge B_n$. Otherwise $n-e$ is odd.
For gap at most three use $N(\alpha)<u^3$, and
for gap at least five use $C_n/C_e>57$ and
$q C_n/C_e=s/t<1002$.

For these $n,q$ compute $k_D=C_n/s$, and take
$5\le e<n$. Use the dimension conditions and
\eqref{eq:silvertwoPn}, requiring all multipliers
and static lengths to divide $k$, and the first
four ordinary moments as in \eqref{eq:12threeW}.
This leaves $147$ distinct $(n,e,q,k)$.
None gives a signed spectrum by the prescribed
scale test of Section~\ref{sec:silvertwoend}.
These calculations are in
\rankfile{checks/silvertwoordinary.py}{\nolinkurl{checks/silvertwoordinary.py}}.
\end{proof}
\section{Excluding equal norms at eight}
\label{sec:silvertwoequal}

\begin{theorem}\label{thm:silvertwoequal}
In Section~\ref{sec:silvertwotiny} neither
supplementary signed pair has the norm of $E$.
\end{theorem}

\begin{proof}
Suppose $N(J)=N(E)$. Thus $k_J=k$ and $B_j=B_e$.
Set $w=w_I$, $y=t+w_J=x-w$. The argument of
\eqref{eq:silvergapy} gives at finite scale
\[
       y<.586s,\qquad y<.345s
       \quad\text{unless } e=j=n-1,\quad N(\alpha)=2 .
\]
Indeed $C_h=(1+u^{-h})u^{h/2}/\sqrt{B_h}$
is increasing along each parity, so consider
$n-1,n-3$ for distinct indices and $n-2$ for
an even gap. Use $n\ge6$ and the restriction on
$q$ at odd gap. Either mass separately is below
$.293s$ by \eqref{eq:silvertwoscale} and the
same formula. In particular
\[
  2O>5.82y^2,\qquad
     6.32y^2+\rho_i w^2<.50001,\qquad w>1/5 .
\]
Here $1/E+1/J<.0000034$ and we used
$\delta_E^2+\delta_J^2\ge(y-2/E-2/J)^2/2$.
The index $i$ must be at least two by the cost
of an index-one pair on $X$.
At $i=2$ use $w\le1/2$ to get $x<.71$, and
otherwise use $\rho_i\ge.98$ to get $x<.77$.
All three pairs have field $K$, even at $E=J$,
since the dimension row already has field $K$
and $w>w_J$.

\subsection*{The four-label}

As in Lemma~\ref{lem:silverfour}, a positive
indicator evaluation at a four would give
a rational row with evaluation two. At two
fours the other value must be zero, since
$z>0$ by saturation and $t<.148<1-x$.
The residues are then distinct. The finite
column argument of Section~\ref{sec:silveronelong}
would contradict $v_2(J)=v_2(E)$. We need only
verify evenness of $8S_{AA}$ and the square
condition there for $g=4h^2\ge36$ with $h$
odd and the same residue as the four. This
is the only exceptional case by the determinant,
Corollary~\ref{cor:signedsquare} and the odd
block argument. Evenness holds by the proof
of Lemma~\ref{lem:silverfour}, since here too
$i$ is odd.

If the square condition fails then the
four-block has size four by that proof. It has
the two rational axes and just one quadratic
pair. By Lemma~\ref{lem:signedsquare} the ordinary
part is the ring of integers of a totally ramified
quartic field over $\Q_2$. The valuation of its
different, normalized at two, is $2$ or $11/4$.
Indeed by local conductor-discriminant the three
nontrivial conductor exponents on inertia are
$2,3,3$ in the biquadratic case and $3,4,4$ in
the cyclic case, using
$\Z_2^\times\simeq C_2\times\Z_2$ and total
ramification. The codegree on this maximal order
must have that valuation by
Proposition~\ref{li:conductor}. Thus only $2$ is possible.

Write $B$ for the block mass, so $B\ge1-x$.
The four ordinary positions do not include $D$.
If moving, the four are two copies of a pair
of even index. Thus
\[
      1/2\ge2O+H_T>
        (8/9)(1-x)^2+6.32 y^2+.98(x-y)^2-.00001
             >1/2
\]
by minimizing on $13/18\le x\le3/4$.
If static the mass is four divided by a length
of valuation two. It is strictly between $1/4$
and one, so it is $1/3$. The signed pair in
the block cannot be $I$, since $y<.2$ from
the energy bound above.

The valuation of this signed pair is $5/2$.
Indeed in the monogenic signed block of
Lemma~\ref{lem:signedsquare} the derivative
at a rational axis has valuation two. The
differences between its value and the two
quadratic roots must each have valuation $1/2$
and the difference on the rational axes valuation
one, as in Corollary~\ref{cor:signedsquare}.
Thus the quadratic generator value has unit
coefficient of $\sqrt2$, so the two roots differ
to valuation $3/2$. This gives $5/2$ on taking
the derivative there. Since the pair is $E$ or
$J$, we have $v_2(k)=2$.

The four remaining ordinary positions have
mass $2/3$. They cannot be two moving pairs
since then $2O\ge2(2/3)^2/3.001$ while
$\delta_I^2>.98(13/18-.2)^2$. With two
static positions the static sum is at most $1/3$.
Indeed both are even and eight is impossible
by $v_2(k)=2$. A four with a four, six or ten
is impossible by the residue test. They would
have to be in the same block since $D,D'$ stay
together and no even singleton is possible.
The six and ten would be rational at such
a repetition-free length and have different
binary weight modulo four from a four.
Thus $s\ge1/3$ and
\[
        2O+H_T>
              2(.9998)/9+.98(13/18-y)^2+y^2/2-.00001>1/2
\]
for $y<.2$. This proves the square condition
and excludes positive evaluation at four.

\subsection*{Quantitative indicator tests}

Apply the static list of Section~\ref{sec:silvergap}.
The same proof gives $f\le8,g\le400$. For the
latter bound at $g>400$ one has $f=4,i\ge3$
and $I>278$. Use \eqref{eq:silverplus} with
$1/I$ replaced throughout the error by
$1/278+.0000034$, still impossible.

For $2\le i\le6$ take $k_I<5C_i$ with
the different test. Use the sum projection and
Parseval just before \eqref{eq:silverO} with
$Q=Q_I$. For $\gamma=.345$ take $P=.0000034$,
and in the exceptional case $e=j=n-1$,
$N(\alpha)=2$ take $\gamma=.586$,
$P=.0000008$. Thus $P$ bounds $1/E+1/J$.
Require
\begin{align*}
 \frac{.9998y^2}{\gamma^2}
  < O &\le\frac12\min_\pm
    \big(1/2-(\delta_I\pm\epsilon_I)^2
          -(|y\pm(z-Q)|-\eta)_+^2/2\big),\\
       \eta&=2P+2\sqrt{(p-\pi_I)P}.
\end{align*}
This uses exactly the errors in the proof of
Proposition~\ref{prop:silverfourlarge}. There
is no choice at $\gamma=.345$. At $.586$ the
table of Section~\ref{sec:silvergap} holds with
counts $3,57,1,1$ in that order. Each gives
$O<.055$. The same test on the valuations and
subsets of $y/2,y/2,1/f,1/g$ leaves just
$(4,8,6,360)$ in the notation there, again
failing the block indicator identity. Hence
there is only one block, contrary to
Lemma~\ref{lem:silvertwoordinary}.

For $i\ge7$ use $I>300000$, so
$P_0=1/E+1/J+1/I<.00000674$. Thus the three
plus coordinates have sum greater than $x+z-.015$,
and the sum of the three $\delta$'s exceeds
$L=x-.000015$. As in \eqref{eq:silveraverage}
write $v=1-r^2$ and $H=5.82+v/2$. With
$Y_0=\delta_E+\delta_J$ we have
\[
 \begin{split}
 1/2&\ge 2O+v\big((L-Y_0)_+^2+Y_0^2/2\big)
                         +(z-.015+rL)_+^2/3\\
     &\ge vH L^2/(H+v)+(z-.015+rL)_+^2/3 .
 \end{split}
\]
The five bounds at $r=3/20$ in Section~\ref{sec:silvergap}
apply here, including the congruence at three
for $(6,12)$ from Section~\ref{sec:silvertwolarge}.
Thus only $(f,g,a,b)=(4,8,0,4),(4,16,0,10)$ remain.
See also \rankfile{checks/silvertwoequal.py}{\nolinkurl{checks/silvertwoequal.py}}.

In a single block use $2O\ge\max(.12,5.82Y_0^2)$
in the first line and take $r=.45$. In both cases
the minimum, at the crossing, exceeds $.508$.
Otherwise take a block away from $I$ as at
the end of Section~\ref{sec:silvergap}. Its
plus sum $h$ is at most $2y+.261$ for both
pairs in the block and $2p_1+.011$ for just
one of mass $p_1$. These are the bounds there
with error $.011$ since $1/E+1/J<.0000034$.
In particular the same argument by dyadic
valuation excludes a block of one pair and the
four alone. With total greater than $1.047$,
the two bounds give respectively
\[
 \begin{split}
   1/2&\ge5.82y^2+h^2/2+(1.047-h)_+^2,\\
   1/2&\ge23.25p_1^2+h^2+(1.047-h)_+^2/2 .
 \end{split}
\]
The minima on the indicated half-planes exceed
$.506$ and $.501$ respectively. This finishes
the proof.
\end{proof}
\section{Two auxiliary bounds at eight}
\label{sec:silvertwoweight}

We continue with \eqref{eq:silvertwoscale}. In
particular $t<.148$. For either supplementary
pair we have
\begin{equation}\label{eq:silvertwoceiling}
           t+w_I<.722,\qquad w_I<.73 .
\end{equation}
At index one $w_I\le1/2$. At indices two through
four the respective bounds are $1/2,5/8,34/52$
using the different, even for a repeated pair.
Use also $24t^2+\rho_i w_I^2<1/2$. At later
indices use
\[
    (t+w_I)^2 < \tfrac12(1/24+1/.9994)<.722^2
\]
by Cauchy since $\rho_i>.9994$.

\begin{lemma}\label{lem:silvertwoweight}
If the two static signed lengths agree they
are less than $128$. Moreover both supplementary
signed masses exceed $1/5000$.
\end{lemma}
\begin{proof}
Both calculations below are in
\rankfile{checks/silvertwoweight.py}{\nolinkurl{checks/silvertwoweight.py}}.

\paragraph{A repeated length.}
Suppose $f=g\ge128$, so $x\ge x_0=1-2/128$.
Call a supplementary pair small here if its
larger member is at most $5000$. Neither pair
can have $|Q_F|=1$, since saturation would force
$t=w_F$ as in Section~\ref{sec:silverfourlarge},
whereas $w_F\ge x_0-.723$. Let $A$ be the
set of small occurrences. Put
\[
   P=(2-|A|)/5000+4\cdot10^{-7},\qquad
   t_0=\max(0,x_0-\sum_{F\in A}w_F)\ [|A|=2] .
\]
Omitting the small pairs and using Parseval on
the static pair and the large conjugates gives
\begin{align*}
 1+x_0-\sum_{F\in A}(w_F+Q_F)
 &\le 2P+\sqrt{(8-\sum_{F\in A}\pi_F)(2/128+4P)}\\
 &\quad+\sqrt{(3-|A|)\Big(1/2-23t_0^2-
                      \sum_{F\in A}(\delta_F+\epsilon_F)^2\Big)} .
\end{align*}
This fails for $A$ empty. To check one or two
small pairs list the pairs through $5000$ as
in Section~\ref{sec:silverfourlow}, with
$w_F\ge x_0-.723$ and
\[
         \delta_F^2+(x_0-w_F)^2/2.05<1/2 .
\]
Indeed $1/24+1/\rho_h<2.05$ at the remaining
index $h$. With just one small pair use also
$\delta_F^2+.95(x_0-w_F-2P)_+^2<1/2$ by
minimizing over $t$. With two use
$\delta_I^2+\delta_J^2+24t_0^2<1/2$ and
$w_I+w_J<1-1/2000$. There are $37$ small pairs before the test with
$.95$, and $19$ after it in the case $|A|=1$.
For $|A|=2$ there are $36$ unordered choices
including possible repetitions. The indicator
tests of Section~\ref{sec:silverfourlow}, including
the sum projection on the small pairs, leave
a gap greater than $.027$ in the displayed
inequality, with the left side larger.

\paragraph{A small supplementary mass.}
Suppose $w_J\le Y=1/5000$. Then $x<13/18$
by \eqref{eq:silvertwoceiling}. Also
$w_I>1/3$ and $i\ge2$. Indeed index one would
give $s<t+w_J$ from the unit coefficient of $X$,
contrary to $t\le.294s$ and $t>1/2000$.
The possibilities for the static lengths are
\[
        (4,g),\qquad g=4,8,9,16,18,25,32,\qquad
               \text{or }(7,7).
\]
Here use the determinant and omit $(5,5),(5,10)$
and $(6,6)$ by the inert primes. We have $z>0$
by saturation. At $f=4,a=2$, all hypotheses of
the finite column argument of
Section~\ref{sec:silveronelong} hold, including
$g=4$ as before. In particular
\begin{equation}\label{eq:silvertwoextra}
    t<.087,\qquad
    66t^2+(1/2-t)^2-1/24+
             \sum_{F=E,I,J}(\delta_F^2+\epsilon_F^2)<1/2 .
\end{equation}

Take the static indicator bounds of
Section~\ref{sec:silvertwotiny}, omitting the
tests involving the defect. For $I\le10000$ use
the individual indicator tests of
Section~\ref{sec:silverfourlow}. Put
\[
   r=x-w_I,\quad t_0=(r-Y)_+,\quad
   \eta=\sqrt{(Y+4\cdot 4\cdot10^{-7})(p-\pi_I)}.
\]
Use $r>0$, $24t_0^2+\delta_I^2<1/2$,
$(z-Q_I)^2\le r(p-\pi_I)$ and the sum projection
at $I$ and the static positions. Require
\[
  23t_0^2+(\delta_I\pm\epsilon_I)^2+
  \big(|r\pm(z-Q_I)|-Y-8\cdot10^{-7}-\eta\big)_+^2<1/2 .
\]
Indeed $\eta$ bounds $|Q_J|+2|y_E|$. At a positive
four use also \eqref{eq:silvertwoextra} with $t_0$
in the first term and $r$ in the second, keeping
the $I$-terms and
$\epsilon_E^2\ge(|z-Q_I|-\eta)_+^2$.
There is no possibility.

Finally for $I>10000$ put $U=.000101$.
The plus sum on $E,I$ requires
\[
              x+z<1+2U+Y+\sqrt{p(Y+4U)} .
\]
There remain only positive fours. At $g\ge8$
use \eqref{eq:silvertwoextra} with
$\delta_I>.6246-t$. At $g=4$ use
$\delta_I>.4996-t$ and
$\epsilon_E+\epsilon_I\ge1/2-\sqrt{p(Y+4U)}>.4$.
In the two cases the lower bounds in
\eqref{eq:silvertwoextra} have minima greater than
$.579$ and $.523$, respectively, using $.4^2/2$
for $\epsilon_E^2+\epsilon_I^2$ in the latter.
\end{proof}
\section{The smaller supplementary multiplier at eight}
\label{sec:silvertwoshort}

\begin{theorem}\label{thm:silvertwoshort}
Under \eqref{eq:silvertwoscale} both $k_I,k_J$
are greater than $5000$.
\end{theorem}

\begin{proof}
Suppose $b=k_I\le5000$, interchanging pairs
as necessary. Put
\[
 r=k/b,\qquad l=k/k_J,\qquad m=l^2 B_e/B_j .
\]
We have $m>1$ by Theorem~\ref{thm:silvertwoequal}
and $1/5000<w_I,w_J<.73$ by
Lemma~\ref{lem:silvertwoweight}. Write $F=1$
if the static evaluations of $X$ are rational.
Otherwise $F=f=g$ is divisible by four and
$8\le F<128$.

The computation below is in
\rankfile{checks/silvertwoshort.py}{\nolinkurl{checks/silvertwoshort.py}}. In both cases put
\[
 d=(\alpha-\alpha')^2,\quad
 s_0=\gcd(d/B_e,\sqrt{d(T_e-2)/B_e},M_e),\quad
                    U=q C_n .
\]
Use $e\ge5$, $N(\alpha)<2010$, $d<2010^2$
by $\alpha'<2s/t$. We have
\begin{gather*}
 l\mid F b s_0,\qquad l\mid F s_0(T_e-T_i),\\
 r\mid \gcd\big(Fs_0(T_e-T_j),4F d^2(m-1)/B_e,
                                         M_e+lM_j\big),\\
 U<k\le 4(5000 F)^3 d^2 s_0^2,\qquad
                       100000<k<2000 C_e .
\end{gather*}
These are the congruences of
Section~\ref{sec:signed12large} with a further
clearing factor $F$ in the two-pair calculation.
Indeed, in \cite[Lemma~12.5]{R7} use $L=Fb$
for $E,J$ and $L=F k_J$ for $E,I$. The extra
factor clears the two static terms, and the
unscaled moment still gives $r\mid M_e+lM_j$.
For the bound on $k$ use
\[
 kB_e\le4F b d^2(m-1)<4F b d^2 l^2 B_e,\qquad
 l\le F b s_0 .
\]
Thus list the gap $n-e$, the parity
of $e$, $q$ and $e$ as there. Use in particular
$B_n\mid qB_e$, $q C_n<.501\cdot2000 C_e$ and
$N(\alpha)^2+1<N(\alpha)T_{n-e}$.

\paragraph{Rational evaluations.}
Use the calculation of
\eqref{eq:12largel}--\eqref{eq:12larger} with
$1\le i<n$,
\[
   C_i/.73\le b\le\min(5000,5000C_i),\quad
   1\le j<n,\quad k/5000\le l C_j\le .73 k .
\]
To list $l$ it is enough to take
$l/\gcd(l,s_0)$ among divisors of $T_e-T_i$
in the range through $5000$ since it divides $b$.
For $T_e=T_i$ allow all integers in that range.
For each $r$ in the stated gcd take
\[
    A=C_e+rC_i+l C_j,\qquad
    b\mid\gcd\big((M_e+l M_j)/r+M_i,\,
                             M_i(T_i-T_j)(T_i-T_e)\big)
\]
as there, with $A\le k\le2A$. Fill the two static
lengths by divisors of $k$ and use the prescribed
scale tests of Section~\ref{sec:silvertwoend}.

\paragraph{A nonrational evaluation.}
Here take $k_I\le k_J$, so $l\le r$. With
$H=F/2$ we have
\[
   (H-1)k=H(C_e+r C_i+l C_j),\qquad
                2/F\le1/4.
\]
Thus $1/38<w_I,w_J$ by \eqref{eq:silvertwoceiling}.
Also $e+i+j$ is even if $i\ne j$, since all four
pairs then have character field $K$, including
the static one. Use
\[
        F\mid 2(T_e-2)(T_i-2)(T_j-2)
\]
by the unit coefficient of the product of
$W+W^{-1}-T_h$ for $h=e,i,j$.

For clarity we detail a reduction of the divisor
lists in this case. The mass and the first
moment give
\[
 l\mid bH C_e,\quad l\mid H C_e(T_e-T_i),
     \qquad r\mid H(C_e+l C_j),\quad
            r\mid H C_e(T_e-T_j).
\]
Indeed $l\mid H(C_e+rC_i)$ and
$l\mid M_e+rM_i$, and similarly at $r$.
For each fixed $e$ group the admissible $n,q$
above using $124$ in the upper bound on $k$.
Let $U_0$ be the least common multiple of
$\gcd(2s_0,C_e)$ on this group and $D_0$ that
of $d$. Thus
\begin{gather*}
   l\mid H U_0 b,\quad l\mid H U_0(T_e-T_i),\\
 r\mid\gcd\big(H(C_e+l C_j),\ M_e+l M_j,\
          H U_0(T_e-T_j),\ 4F D_0^2(m-1)/B_e\big).
\end{gather*}
List $l$ by the same procedure with $H U_0$
in place of $s_0$, and $r$ by the last gcd.
Compute $k$ from the mass, require $F,l,r\mid k$,
and restore the individual dimension conditions
and prescribed scale tests.

\paragraph{End of the calculation.}
The two lists have $2759$ and $14$ records,
respectively, counting the indicated order of
the supplementary pairs. Impose the repeated
length bound of Lemma~\ref{lem:silvertwoweight}.
Use the static indicator, inert prime, first
trace and four-column tests of
Section~\ref{sec:silvertwoend} with only
$\delta_D^2$ charged for $O$. At two fours with
different evaluations require only a nontrivial
dyadic partition in the signed order. These tests
leave $189$ and $5$ records, respectively. Completion
in the ordinary order gives four joint records,
all from the first list. Up to interchanging
the supplementary pairs they have
\[
 (n,e,q,k)=(10,8,1,109504),\qquad
 (i,k_I)=(2,1856),\quad (j,k_J)=(8,1888)
\]
and $(f,g)=(4,8)$. One ordinary list has static
lengths $4,4,4,8,16,928$. The other replaces
$8,16$ by the moving pair $(2,32)$. In either
list the single rational row at $928=32\cdot29$
has no possible partner at the inert prime $29$
by Section~\ref{sec:silvertwoend}.
\end{proof}
\section{The positive four at finite scale}
\label{sec:silvertwopos}

\begin{theorem}\label{thm:silvertwopos}
In the signed two-pair problem at discriminant
eight every evaluation of $Z$ at a four is
nonpositive.
\end{theorem}
\begin{proof}
Let $A$ be a positive four, necessarily rational
with evaluation two as in Section~\ref{sec:silverfour}.
Retain $x,z,p$ from Section~\ref{sec:silvertwotiny}.
In particular $z=1/2-b/g>0$, since equality
would force $t=1/4+1/g$ by saturation.
We have
\[
  P=1/E+1/I+1/J<.000118,\qquad
   \sum_{F=E,I,J}(w_F^2-\delta_F^2)<10^{-6}.
\]
Indeed use Theorem~\ref{thm:silvertwoshort},
$P_i\ge2+\sqrt2$ for $i\ge1$ and
$w_F^2-\delta_F^2=4/N(F)$. On any subset of
these pairs the sum of the plus coordinates differs
from the sum of $w_F+Q_F$ by at most
$2P+2\sqrt{8P}<.062$.

\paragraph{The extra axis.}
Verify the hypotheses on the four-column as
in Section~\ref{sec:silverfour}. The evenness
argument there applies unchanged. At $g=4$
use distinct residues, since $b=0$. To check
the square condition in the one exceptional
case $g=4h^2$, $h>1$ odd and residues equal,
suppose we have the exceptional ordinary
block of size four of that section. Its codegrees
have dyadic valuation two by the local different
calculation in Section~\ref{sec:silvertwoequal}.
Write $B$ for its mass. The signed complement
has two pairs with total indicator contribution
$1-B$. Thus
\[
          1/2\ge2O+(2(1-B)-.062)_+^2/2 .
\]
In particular $.46<B<1$. Four equal static
codegrees of valuation two cannot give such a
mass. Two copies of a moving pair have even
index, so $2O\ge8B^2/9$, also impossible.

We may therefore use the finite column argument
of Section~\ref{sec:silveronelong}, which needs
only $t<.148$ and the indicated small bound on
$1/E$ before reaching the equality of dyadic
valuations. The dimension pair and $A$ are in
the same block. We have $v_2(D)=v_2(E)$, so
$q$ is odd and $n-e$ even. In particular
\[
       s/t\ge u/(1+u^{-5}),\quad 2O>67.8t^2,
                      \qquad t<.086 .
\]
The extra difference axis gives
$(1/2-t)^2-1/(4m)$ in the equal average, where
$m=c_1^2-2c_2^2$ and $t=(m-c_1)/(2m)$ with
$c_1,c_2$ integral. For $0<m<71$ this leaves just
$(m,c_1)=(28,26),(49,43)$.

First $w_I,w_J>.03$. Otherwise the larger of
the two is at least $x-t-.03$ and the equal
average requires
\[
  67.8t^2+(1/2-t)^2-1/112+
      (x-t-.03)^2+(z-.062)_+^2/3<.500001 .
\]
This fails both at $g=4$, with $z=1/2$, and
at $g\ge8$, with $x\ge5/8$. Hence $P<.0000032$
using
$1/I=(1+u^{-i})/(B_i k_I^2 w_I)$ and similarly
for $J$. We may replace the previous error
$.062$ by $\eta=.0102$. This bounds even the
sum of the absolute errors on the three
coordinates $\epsilon_F+r\delta_F$ compared with
$Q_F+rw_F$ for $0\le r\le1$.

\paragraph{The two blocks.}
Use $v=1-r^2$ and $w=w_J$. We have
\begin{equation}\label{eq:silvertwopos}
  2O+v\big((1/2-t)^2-1/(4m)+t^2+w^2+
                         (x-t-w)^2\big)+L\le.500014 ,
\end{equation}
where $L=(z+rx-\eta)_+^2/3$. This is the
weighted projection of \eqref{eq:silversplit}
including the preceding errors. With $r=0$ and
$L$ omitted it requires $g<64$. Indeed for
$x\ge47/64$,
\[
   1/4-1/112+x^2/2-(1+x)^2/(4\cdot70.3)>.500014 .
\]

The short checks for this proof are in
\rankfile{checks/silvertwopos.py}{\nolinkurl{checks/silvertwopos.py}}. Take $4\le g<64$
square or twice a square, and $b$ as in
Section~\ref{sec:silvertwotiny}, using $z>0$.
To test $O\ge O_*$ minimize the left hand side
over $t,w$ with $1/112$ for $1/(4m)$ and the bound
\[
  2O\ge 2\lambda O_*+(1-\lambda)67.8t^2 .
\]
At $r=1/5$ the minimum is
\[
 2\lambda O_*+L+
 v\left(\frac14-\frac1{112}+\frac{x^2}2\right)
 -\frac{v^2(1+x)^2}{4((1-\lambda)67.8+5v/2)}
\]
since $w=(x-t)/2$ at the minimum. With $\lambda=0$
the $66$ static choices reduce to
\[
 (g,b)=(4,0),(8,2),(16,4),(16,6),(18,6),
 (18,8),(32,12),(32,14),(36,14).
\]
Hence $x+z\ge3/4$. At $\lambda=17/25$ and $O_*=.046$
the minimum exceeds $.5005$ in all nine cases,
so $O<.046$. Thus there are at least two
blocks by Lemma~\ref{lem:silvertwoordinary}.

At least one of the supplementary pairs is in
the block of $A$. Otherwise $Q_E\le t-1/4$ by
the block sum. At $E$ alone the error on the
plus coordinate is less than $.004$. Thus
\[
        1/2>67.8t^2+(.246-2t)^2+
                          (.735+.246-2t)^2/2 ,
\]
which is impossible. Here we used distinct
residues at two fours. No odd $g$ survived
the quadratic test, so $g$ cannot stand alone.
There is exactly one pair, say $J$, outside
the block of $A$, possibly accompanied by $g$.
Set $d=(b-1)/g$ when $g$ is outside, zero otherwise.
At $g=4$ only the first option applies. Now
$Q_J=w-d$. In \eqref{eq:silvertwopos} we can use
\[
   L=.98\left(y^2+(z+rx-y)^2/2\right)-49\eta^2,
                 \qquad y=(1+r)w-d .
\]
Indeed this follows by projection onto the
singleton and the sum on the two remaining
pairs, using $\|a+b\|^2\ge.98\|a\|^2-49\|b\|^2$.

For this new $L$ minimize the quadratic in both
variables, retaining $r=1/5$ and $\lambda=17/25$.
At $O_*=.0425$ the minimum exceeds $.50003$ for
all $17$ placements. Thus $O<.0425$, so $t<1/28$
and we can replace $1/112$ by $1/284$. With
$r=3/25$, $\lambda=0$, requiring both bounds on
$L$ leaves the six placements in the table.
For the three upper bounds on $O$ use, respectively,
\[
 (r,\lambda)=(4/25,8/25),\qquad(0,3/5),
                   \qquad(1/5,17/25).
\]
Use the first expression for $L$ in the middle
line and the second expression in the others.
In each case the minimum at the indicated $O_*$
exceeds $.50005$. The bounds on $s$ follow from
$O\ge\rho_n s^2$.
\[
\begin{array}{c|c|c|c}
 \text{block sizes}&(g,b)&O<&s<\\\hline
 6,2&(8,2)&.011&.105\\
 5,3&(18,6),(18,8)&.030&.174\\
 5,3&(8,2),(16,6),(32,14)&.039&.198
\end{array}
\]
The larger block contains $A$. Only in the first
line does it also contain $g$.

\paragraph{Ordinary completion.}
All ordinary static lengths are even. There are
at most two fours, one in each block. A six is
rational by the rational residues, since the two
blocks have different sizes. It cannot occur in
a block meeting a rational row of length
divisible by four in either order. With three
or four ordinary moving pairs
$O\ge(1/2)^2/5.001$ or $1/7.001$, respectively.

In the first line two moving pairs would give
$O\ge(1/4)^2/3.001$. With one pair, if a six
occurs then there is at most one four. Each six
requires a separate partner at three of length
at least twelve, by inertness. Hence $s\ge1/8$,
impossible. Thus there are two fours by
Lemma~\ref{lem:silvertwoordinary}.

In the second line the three-block at two
contains no four, and at most one six by the
conductor at two. Indeed at a rational six
the only other local factor must be totally
ramified of degree two in a block of size three.
If there is no six use
Lemma~\ref{lem:silvertwoordinary}. With two
moving pairs $O\ge(1/3)^2/3.001$. With just one
there must also be a four since $5/24>.174$.

In the last line there are two fours by
Lemma~\ref{lem:silvertwoordinary}. Put
$K_0=v_2(k)=v_2(k_D)$. Since $w_J+1/g$ is
integral at two,
\[
     K_0\ge v_2(k_J)=1+v_2(g)\ge4.
\]
Then $v_2(w_I)=1-K_0$ by the larger block.
Thus $v_2(k_I)=K_0$, so $e,n$ are odd by
$v_2(I)<v_2(E)$ from the vanishing column.
As in Section~\ref{sec:silverfour} the ordinary
Perron pair is in the larger block by the two
sums of the ordinary part of the column.

Suppose there is a second ordinary moving pair
$H,H'$ of index at least two. Its mass together
with $s$ is below $\sqrt{.039(1.001+9/8)}<.288$.
The two statics besides the fours can only be
$8,8$ or $8,10$. A single ten is rational and
cannot be in either block. Since $4,8,8$ cannot
alone form a block at two, they occur with
$D,D'$, forcing $v_2(s)=-1$, impossible. If
instead the index is one, write $w_H=1/a_0$.
The total moving mass is below
$\sqrt{.039\cdot3.001}<.343$. Thus both other
statics are at most $34$ and $2\le a_0\le23$ by
$s<.198$ and total mass at least $1/4$.

\paragraph{Bounding the last length.}
With a single moving pair we claim all static
lengths are at most $1024$. In the first two
lines this follows directly by the bound on $s$.
In the third, suppose the largest length $h$
is greater than $1024$. Besides the two fours
and $h$ the three other statics have mass
greater than $.301$. At this mass a ten is
impossible. A rational row is excluded by its
residue. A nonrational pair of tens is excluded
as at the end of Section~\ref{sec:silverfour},
and a cubic conductor cannot be supported on
two and five. Thus the three lengths are
$8,8,d_0$ for $d_0=8,12,16,20$, using also
divisibility by four at every unrepeated length.

If the five-block contains $4,8,8$ we have already
seen the contradiction. Thus its other lengths
besides the four cannot be two eights. The
three-block cannot consist of $4,8,d_0$ by
integrality at two. Consequently the three-block
is $4,8,h$ and the five-block is $4,8,d_0$ with
the Perron pair, $d_0>8$. Then $v_2(h)=3$.
The two eights are in different rational residue
blocks and hence are rational. As $n$ is odd,
the determinant requires $8^2 d_0 h$ square,
a contradiction at two.

\paragraph{The remaining finite lists.}
Apply the calculation of
Section~\ref{sec:silvertwoordinary}. With one
pair use even lengths from eight through
$1024$ for the four remaining positions besides
$4,4$ or $4,6$ as above, with $s>0$ and the
stated bounds on $s$. In the last line also
require the denominator of $s$ divisible by
four, all unrepeated lengths divisible by four,
and a choice of two of the four remaining
positions giving integral mass at two with a
four. With two pairs use the stated ranges for
the index-one case and
$.9998s^2+1/(2a_0^2)<.039$. Use $q$ odd and
$n-e$ even. We get
\[
\begin{array}{c|rrr}
 \#\text{ pairs}&\#\text{ lists}&\max\operatorname{num}(s)&
                \#(n,e,q,k)\\\hline
  1&207&1761&44\\
  2&61&81&34
\end{array}
\]
The lists are counted without duplication.
Here $n<121$ still suffices, since $P(n)>2000^2$
for $121\le n\le160$ by direct calculation and
afterwards by the general estimate. None of the
prescribed scales admits a signed spectrum.
\end{proof}
\section{A repeated pair and equal evaluations at eight}
\label{sec:silvertworepeat}

\begin{proposition}\label{prop:silvertworepeat}
If $I=J$ the two evaluations of $X$ above $I$
are different. In particular all three moving
pairs are quadratic character orbits. Every
geometric dyadic residue in either order is
rational over $\F_2$, and there is at most one
pair of non-self-dual basis elements.
\end{proposition}
\begin{proof}
Suppose the evaluations agree and write $i=j$,
$r=k/k_I$ and $z_0=2r$. In fact $i\ge8$.
Indeed $w_I=(x-t)/2>.176$ and $k_I>5000$,
whereas $C_h\le338$ for $1\le h\le7$. Let $F=1$ when the
static evaluations of $X$ are rational and
$F=f=g$ otherwise, as in
Section~\ref{sec:silvertwoshort}. In the latter
case $8\le F<128$ and $4\mid F$.

Combine the two copies in the two-pair congruence,
using $z_0$ in place of $r$. Indeed all tests in
the proof of \cite[Lemma~12.5]{R7} use only the
evaluations of $X,X^\sigma,W$ and scalars. They
agree on the two copies, and $z_0\mid k$ since
$k_I$ is even. More explicitly the coefficients
$b,b_*$ in that proof become $2E/I,2E/I'$,
whose product is $(z_0^2B_e/B_i)(E/E')$.
The evaluations themselves do not change.
In the notation of
Section~\ref{sec:silvertwoshort} this gives
\begin{align*}
 z_0&\mid \gcd(Fs_0,M_e),\\
 k&\mid\gcd\left(Fs_0(T_e-T_i),\
       4Fd^2(z_0^2B_e/B_i-1)/B_e,\ M_e+z_0M_i\right).
\end{align*}
The unscaled moment gives the terms involving
$M$. Thus $q C_n< k\le4F^3d^2s_0^2$.
Take the dimension parameters as in that section
with this upper bound, $8\le i<n$, and $z_0$
even by divisors. Put $A=C_e+z_0 C_i$.
Take $k$ by divisors with $A<k\le2A$,
$k\ge5001r$. When $F>1$, $z_0\mid F C_e$
and $(F-2)k=F A$. Otherwise fill the two
static lengths by the reciprocal sum. The tests
at prescribed scale of Section~\ref{sec:silvertwoend}
leave no record for either choice of clearing,
by \rankfile{checks/silvertworepeat.py}{\nolinkurl{checks/silvertworepeat.py}}.

In a quartic character orbit the two positions
over a common moving codegree have the same
$X$-value, since the value belongs to $K$.
Thus only quadratic moving orbits occur. By the
determinant, the field of a static quadratic
orbit, if present, has absolute discriminant a
square or twice a square. Its possibilities
are the Gaussian field and $\Q(\sqrt{\pm2})$.
They all have rational dyadic residue, so we
can use the common reduction of the two orders.
Only the two static characters can be nonreal.
Counting eigenvalues of the dual involution in
the two bases proves the last assertion.
\end{proof}

In particular every ordinary six is rational by
the difference and residue tests of
Section~\ref{sec:signed12one}. At an even signed
static length, a rational row has even indicator
evaluation. On a conjugate pair at such a length
the two evaluations have even integral mean. For a
quadratic pair over $K$ use the coefficient
row of squared length $f/2$ as in
\eqref{eq:sfourparity}, since $4\mid f$. At a nonreal pair
use the common integral evaluation and reduction
of its square.%

\section{A uniform lower bound on the ordinary energy at eight}
\label{sec:silvertwoprice}

\begin{theorem}\label{thm:silvertwoprice}
Suppose the two signed static lengths are even
and $v_2(E)\ge3$. Then $O\ge.06$. If in addition
$K_0=v_2(k)\ge5$, we have $O\ge.065$.
\end{theorem}

\begin{proof}
Suppose the applicable bound fails. Thus
\[
      O<.065,\quad s<.255,\qquad
                s<.245\quad\text{if }K_0<5.
\]
All ordinary statics are even by transfer. Every
six needs a separate partner of length at least
twelve divisible by three, by
Proposition~\ref{prop:silvertworepeat} and
inertness at three. In particular the total
static mass besides the fours is at most one
eighth of the number of such positions.
In the presence of an ordinary four we have
$v_2(D)=v_2(E)$ by Lemma~\ref{lem:silverordinary},
so $v_2(s)=1-K_0$. There are at most two fours,
as will also follow below.

We will use the following observation about
a block of size two and mass $1/3$ when $s>.2$.
The two signed rows cannot be static, since
$1/f+1/g=1/3$ would give $4,12$ or $6,6$.
The first fails the determinant and the second
the inert prime test at three as in
Section~\ref{sec:silvertwolarge}. Thus the signed
block consists of a moving pair of mass $1/3$
and indicator sum $1/3$. Its plus coordinate
exceeds $.66$, by the multiplier bounds
and $1/F\le2/(k_F^2 w_F)$. Thus
$2O+.66^2<1/2$, impossible by $s>.2$.

\subsection*{Two ordinary fours}

Use the two columns in Section~\ref{sec:silverblocks},
with the four-blocks numbered zero and one,
and call an ordinary position high if its
codegree has valuation $v_2(E)$. The two column
entries there are odd precisely on high rows.
The calculation of \rankfile{checks/silvertwoprice.py}{\nolinkurl{checks/silvertwoprice.py}}
uses \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}} as there, retaining
the Perron pair together, even diagonal entries
and no singleton blocks. Up to interchanging the
two fours, the Perron pair is in block zero and
there are exactly two blocks. This excludes three
fours. Here are the remaining four positions by
block, omitting the two fours and the Perron pair.
Each sign stands for a unit entry.
\[
\begin{array}{cc|l|l}
  \#0 & (G_{00},G_{11})& 0&1\\\hline
 4&(2,2)&(0,-2)&-+,\ -+,\ (2,0)\\
 5&(0,2)&+-,\ +-&-+,\ ++\\
 5&(0,2)&+-,\ +-&(0,0),\ (0,2)\\
 5&(2,2)&--,\ +-&-+,\ ++\\
 6&(0,2)&(0,0),\ +-,\ +-&(0,2)\\
 6&(2,2)&(-2,0),\ +-,\ +-&(0,2)
\end{array}
\]
Here $G_{01}=0$. Orbits must have equal entries
and block number, so at most one further pair
can move. All other rows are rational except
possibly at an identical pair of high positions.
Every rational length besides the fours is
divisible by four and at least eight.

In the first line the two positions with even
columns have lengths at least twelve. This is
the kernel argument in Section~\ref{sec:silverblocks}
with two blocks of size four. It uses only the
sum of the positive weights on the two identical
column rows, even if they are static. In the
last two lines the one position beside the
four in block one has length $12\bmod16$ by
block integrality.

If a further pair moves, its valuation equals
$v_2(E)$ and the remaining two static lengths
$c,d$ have square product by the determinant.
They are at least twelve in the last two lines
as well, since the first cannot be eight by
the square condition. With blocks of sizes five
and three they are at least $24$ by the size-three
argument of Section~\ref{sec:silverblocks}.
Indeed the two dyadic valuations agree and are
at least three. The odd parts agree modulo eight,
so the two valuations are three and the odd
parts are three modulo four.

For the second moving pair at index at least
two the moving mass $1/2-1/c-1/d$ is less than
$\sqrt{2.126\cdot.065}<.372$, forcing $c=d=12$
by the square condition. This is impossible in
the first line since the kernel test gives
a weight strictly between $1/8$ and $1/6$ with
denominator dividing twelve. In the last two
lines a block has mass $1/3$, impossible by
the initial observation with $O>.05$ in place
of $s>.2$. Indeed $O\ge(1/3)^2/2.126$.

At index one the second mass $1/b$ has $4\mid b$
by the valuation. For $b\ge12$ we have
\[
         O\ge.9998(1/3-1/b)^2+1/(2b^2)>.065 .
\]
For $b=8$ the moving mass is less than $.365$,
again forcing $c=d=12$, with $s>.2$.
For $b=4$, $K_0=3$ and $s<.170$ by $O<.06$.
The first line fails since $1/4+s$ has valuation
at least $-1$ and the remaining length in block
zero is divisible by four. With sizes five and
three the two lengths must both be $24$, giving
$s=1/6$ contrary to $v_2(s)=-2$.

In the last two lines let $d$ be the length in
block one. Again $d=12$ is impossible by the
size-two argument, now using
$O\ge.9998/144+1/32$. For $d\ge28$,
$1/c+1/d=1/4-s>.08$ gives $c<23$.
Since $d\equiv12\bmod16$ and $cd$ is square,
the odd part of $c$ is three modulo four.
Thus $4\mid c$ and $c\ge12$ force $c=12$,
and $d=12j^2$ for odd $j\ge3$. Hence
$d\ge108$, with
\[
      .157<s=1/6-1/d<1/6,\qquad
      2O>.111,\quad t<.029 .
\]
Here $t/s<.173$ by the even gap. The block
of size two has mass $w=1/4+1/d\le7/27$.
It cannot contain both signed static rows.
Otherwise $x=z=1-w$ by the block sum and
the three plus coordinates have sum greater
than $2x-.062>\sqrt{3/2}$, using the error
at the start of Section~\ref{sec:silvertwopos}.
Hence one supplementary signed pair has mass
and indicator sum $w$. Denote its plus coordinate by $a_0$.
Since $1/F\le 2/(5000^2w)\le U=8/5000^2$,
\[
 a_0\ge 2w-2U-2\sqrt{8U}>.496 .
\]
The other two plus coordinates have sum at most
$\sqrt{2(.389-a_0^2)}$. Adding $a_0$ gives a
decreasing function for $a_0\ge.496$, since
$3(.496)^2>.389$. Thus
\[
 x+z<.062+.496+\sqrt{2(.389-.496^2)}<1.093 .
\]

We claim $x\ge.86$. Otherwise $4\le f\le14$,
and $1/f+1/g>.14$ has denominator of valuation
at most two by the three moving masses.
At equal lengths the common mean of two
conjugate indicator evaluations is even, and
at rational rows sharing this four-block both
lengths are divisible by four and
\eqref{eq:fourhalf} holds. In the equal
nonrational case a field over $K$ requires
$4\mid f$. A Gaussian pair would have imaginary
vector of squared length $f/2$ supported on
one dual pair, requiring $f=4a^2$, and the same
divisibility holds over $\Q(\sqrt{-2})$.
Thus $f=4,8,12$. At four use $a\le0$
by Theorem~\ref{thm:silvertwopos} and $g\ge36$
if $g>4$, by the determinant and the valuation
of the denominator. This is impossible by
$x+z<1.10$ and $b\le\sqrt{8g}$, also using
$b\le0$ at $g=4$. At eight the determinant
and the valuation require $g=8$ or $g\ge72$.
At twelve we must have $g=12$. Both equal
cases give $a+b$ divisible by four and $a+b<f$
by saturation, impossible. Indeed at saturation
$t=2/f>.148$. This proves the claim. But now
\[
    2O+H_T>.111+1/16+(.86-.029-7/27)^2-10^{-6}>1/2 .
\]
This finishes the two-pair case.

Suppose only the Perron pair moves. There are
at least two high statics, so $v_2(E)=K_0$ is
integral, and $n$ is even. We show $K_0\ge4$.
At $K_0=3$ the first line fails since $1/4+s$
has valuation at least $-1$ and the remaining
length in block zero is divisible by four.
In the size-five lines the other two statics
in block one must also be high, since three
lengths of valuation two have nonintegral mass.
In the size-six lines the two non-high statics
have valuation two. In either case the total
valuation of the static lengths is even.
Thus a quadratic field is necessary by the
determinant, since $8B_n=8$. It can only occur
at the two high rows in block zero. Their common
length $a$ cannot be eight. At an eight, a
pair over $\Q(\sqrt{\pm2})$ has mean of
squared length four in the four-block, excluded
as in Section~\ref{sec:silverone}, and a Gaussian
pair would need at least two dual pairs. But
$a\ge24$ gives
\[
          s\ge1/2-2/24-2/8
\]
and in the size-six lines the last two lengths
are at least twelve, giving $s\ge1/4$. In the
size-five lines $1/4+s+2/a$ is not integral
at two. This excludes $K_0=3$.

All four lengths are at most $1024$. Otherwise
omit one above $1024$. The other three must have
mass greater than $.254$ for $K_0=4$, greater
than $.244$ for $K_0\ge5$. A high position has
mass at most $2^{-K_0}$. In the first line use
the bound $1/12$ at the other positions. In the
size-five lines the two lengths in block one
have total mass at most $1/8+1/24$ by dyadic
integrality. Indeed if one is eight the other
has valuation three and cannot be eight.
In the size-six lines the length beside the
four in block one cannot be twelve. Otherwise
that block has mass $1/3$ and
$s\ge1/2-1/12-1/8-1/16-1/1024>.2$,
contrary to the initial observation. Thus the
two non-high lengths are at least eight and
$28$ respectively. These bounds give the
assertion in each line, also when the omitted
length is non-high.

\subsection*{At most one ordinary four}

With three or four moving pairs we would have
$O\ge(5/8)^2/5.001$ or $1/7.001$.
With two the mass is at least $3/8$, so the
second index is one by $(3/8)^2/2.126>.065$.
The total moving mass is then below $.442$,
a four is necessary and the other mass $1/b$
has $2\le b\le8$. No remaining length exceeds
$1024$ since the other two besides the four
have mass at most $1/6+1/8$, using the separate
partners of sixes.

With just one moving pair, suppose a static
length $h>1024$ occurs. There must be a four.
The four other lengths have mass greater than
$.494$. The possibilities, reserving the
partners at three, are
\[
\begin{array}{c|l}
 \#6&\text{remaining lengths besides the sixes}\\\hline
 0&8,8,8,8\\
 1&8,8,8\quad 8,8,10\quad 8,8,12\\
 2&8,12\quad 8,18\quad 8,24\quad 10,12\quad 12,12 .
\end{array}
\]
The two possibilities with a ten require $h$
to partner the ten at five and a six at three.
By the determinant $h$ is $15$ or $30$ times
a square. Any other character field besides
$K$ could only be at eights and has discriminant
supported on two. The partner tests require
$h\equiv3\bmod9$ and $h\equiv15\bmod25$.
The first excludes $15$ times a square, the
second $30$ times a square.

At two sixes the eighteen cannot serve at three.
In the case of two twelves they must be rational.
Indeed both sixes require their own partner, so
a quadratic pair of twelves would have to split
at three. Of the possible quadratic discriminants
dividing $24$ and of absolute value at most
twelve only $-8$ splits there. Its radical
coefficient would have odd squared length three
on dual pairs. Thus in these cases the two
sixes must form a block together at two.
They cannot meet a rational row of length
divisible by four or the dimension pair, the
latter by $v_2(s)\le-2$ and the single partner
condition. Only one other rational row, $h$, is
available. But the two sixes would give a
block of mass $1/3$ and $s>.2$.

In the case $6,8,8,12$ we have $s=1/4-1/h$,
so $K_0\ge5$ by $s>.245$ and hence
$v_2(h)=K_0-1$. The six has no possible
partner at two. In particular one or two
eights with a six do not have integral mass there.
In the case $6,8,8,8$ the six must likewise
pair with $h$ at two. Hence all three eights
are in the four-block with the Perron pair,
since a block made of only fours and eights
would have nonintegral mass.

For this last case and $8,8,8,8$ we record two
consequences of the Hadamard argument of
Section~\ref{sec:silverone}. If all eights in
either list are in the four-block then they
are rational. The quadratic cases are excluded
as above, and a cubic cannot ramify only at
two. For a quartic field its mean row is again
integral. Indeed an abelian quartic field
unramified outside two lies in $\Q(\zeta_{16})$
by the exponent bound on dyadic characters.
Averaging the powers of $\zeta_{16}$ over all
embeddings gives integers, and they span the
integers of that cyclotomic field. The mean
would have squared length two, impossible by
orthogonality to the positive row.

Thus the four and three eights give the Hadamard
matrix on their common support $S$, with
distinct extra positions as in
Section~\ref{sec:silverone}. Every integral row
orthogonal to these four has squared length
\[
                     2\|v_S\|^2+v_d^2
\]
for its restriction $v_S$ and its last entry
$v_d$. After signs the entries on $S$ sum to
zero. Thus the length cannot be two modulo four
and there cannot be a fourth eight, whose sign
vector on $S$ would have to extend the Hadamard
matrix. This finishes the case of a six.
For $8,8,8,8$ again $s=1/4-1/h$ gives $K_0\ge5$.
The labels at $h$ and the dimension pair are in
the same block since $v_2(h)=K_0-1>3$. No
other block can occur by the masses, giving
the same contradiction.

\subsection*{The finite check}

With at most one four, list the remaining
lengths using the bounds through $1024$ and
the reservations for sixes. Impose the reciprocal
sum and the bound
\[
               .9998s^2+1/(2b^2)<.065 ,
\]
omitting the second term for one pair. With
two fours and one pair list the four remaining
multiples of four from eight through $1024$.
Use $K_0=1-v_2(s)\ge4$, $0<s<.255$, $s<.245$
at $K_0=4$, and require at least two of the
four valuations to equal $K_0$ and none larger.
The counts in \rankfile{checks/silvertwoprice.py}{\nolinkurl{checks/silvertwoprice.py}}
are
\[
\begin{array}{c|rr}
  \#4&\text{one pair}&\text{two pairs}\\\hline
  0&4&0\\
  1&2884&36\\
  2&268&0
\end{array}
\]
The maximum numerator of $s$ is $3319$. The
primitive test of Section~\ref{sec:silvertwoordinary}
still gives $n<121$, checking through $160$ as
in Section~\ref{sec:silvertwopos}. Impose the
same moment, dimension and divisibility tests,
including $4\mid k$ throughout. Of $266$
distinct $(n,e,q,k)$, just one admits a signed
spectrum at prescribed scale. It has $n=10$,
$q=4$, signed pairs $(8,109504),(2,1856),(8,1888)$
in index and multiplier notation and statics
$4,8$. This contradicts Theorem~\ref{thm:silvertwoshort}.
\end{proof}
\section{The static signed lengths at eight}
\label{sec:silvertwostatic}

We keep the notation $4\le f\le g$, $a,b,x,z,p$
of Section~\ref{sec:silvertwotiny}. Put
\[
     K_0=v_2(k),\qquad
     K_*=\max\left(v_2(f),v_2(g),
               1+v_2(\operatorname{den}(1/f+1/g))\right).
\]
We have $K_0\ge K_*$ by $2\Vert C_i$.
We first give the indicator calculation. The
ordinary exclusions for two groups of its
outputs are in the next section.

\begin{lemma}\label{lem:silvertwostatic}
Both lengths exceed four. We have
\[
       x\ge3/4,\quad w_I,w_J>.028,\quad
           z>0,\qquad x+z<1.234.
\]
There are at most $70$ choices of $f,g,a,b$,
taking $a\ge b$ at equal lengths.
\end{lemma}

\begin{proof}
Saturation $z=0$ would give $a/f=b/g=1/2$
by the sum projection, so $f+g\le32$ and
$t=1/f+1/g\ge1/8$ as before. But
\[
          23t^2+t^2+(1-2t)^2/2<.500001
\]
is impossible. This uses
$\sum(w_F^2-\delta_F^2)<10^{-6}$ of
Section~\ref{sec:silvertwopos}.
For $P=1/E+1/I+1/J$ the sum of plus coordinates
gives
\begin{equation}\label{eq:silvertwostatic}
  x+z\le\sqrt{3(1/2-2O)}+2P+2\sqrt{pP},
                  \qquad P<.000118 .
\end{equation}

\paragraph{A four.}
If $f=4$ then $a\le0$ by
Theorem~\ref{thm:silvertwopos}. Thus $x+z$
is at least $7/4-1/g-\sqrt{8/g}$, giving
$g<50$ since $x+z<1.287$. For square or
twice-square $g$ use the sum projection,
Parseval and \eqref{eq:silvertwostatic}. In particular
two fours are impossible. Before charging any
ordinary energy this leaves $a=0$ and
\[
                 (g,b)=(8,4),(16,8),(16,10),
                                      (18,8),(18,10).
\]
Thus $K_0\ge3$, with $K_0\ge5$ at $g=16$.
We have $O\ge.06$ and at $16$, $O\ge.065$
by Theorem~\ref{thm:silvertwoprice}.

Here and below use
\[
          1/I=\frac{1+u^{-i}}{k_I^2 B_i w_I}
                     <4.12\cdot10^{-8}/w_I
\]
and similarly for $J$. If $w_J\le.005$ then
$w_I>.47$, so $P_J=1/E+1/I<7\cdot10^{-7}$.
But at $Y=.005$ we have
\[
      x+z>Y+\sqrt{1-4O}+2P_J+\sqrt{p(Y+4P_J)}
\]
on the five records, contrary to the plus sum
on $E,I$ as in Section~\ref{sec:silvertwoend}.
Thus both masses exceed $.005$, and the larger
exceeds $.23$. Use
$P<7\cdot10^{-7}+4.12\cdot10^{-8}/.005$
in \eqref{eq:silvertwostatic}. No record remains.

\paragraph{Bounds for the static list.}
The pairs of lengths $5,5$, $5,10$ and $6,6$
are excluded at the inert primes as before.
In particular equal lengths five and six have
rational rows by Proposition~\ref{prop:silvertworepeat}
and the difference bound. Two odd lengths
would give $x+z=2x>1.287$. We have $x\ge3/4$
by the determinant. Apply
\eqref{eq:silvertwoceiling} to obtain the two
mass bounds. Thus
\begin{equation}\label{eq:silvertwoerror}
 P<4\cdot10^{-7}
    +4.12\cdot10^{-8}\left(\frac1{x-.722}
                            +\frac2{x-.148}\right)
                  <.0000022 .
\end{equation}
The sum bound now gives $x+z<1.234$, improved to
$1.078$ at even $f,g$ and $K_*\ge3$.

Hence $f<36$ by
$x+z\ge2-2/f-4/\sqrt f$. Except at $f=6$,
$(a+1)/f\le3/4$ using parity, Parseval and
the sum projection. Thus $g\le65536$ by
$b/g\le\sqrt{8/g}$. If $f=6$ and $g$ is even,
$g=12j_0^2$ since $6j_0^2$ fails at three.
Thus $K_*\ge3$, and the same bound on $g$ holds
using $x+z<1.078$ and $a\le4$.

At $f=6$ with $g$ odd the determinant and the
partner at three require $g=3j_0^2\ge75$.
This whole range is impossible. Since $x\ge.82$,
\eqref{eq:silvertwoerror} gives $P<10^{-6}$.
At $a=4$ we have $p\le16/3$ and $x+z\ge7/6-2/g\ge1.14$.
Thus \eqref{eq:silvertwostatic} gives
\[
  2O\le \frac12-\frac13
   \left(1.14-2\cdot10^{-6}-2\sqrt{(16/3)10^{-6}}\right)^2
   <.072 .
\]
At $a\le2$ even $p\le8$ is incompatible with
$x+z\ge3/2-2/g$. Hence $O<.036$. There is one ordinary odd row of
length $g$. If there were two ordinary fours,
the column calculation of the next section
would give exactly three blocks, the two
four-blocks and the odd row. None could contain
the signed six by residue weight. With at most
one four, besides $g$ at most one ordinary
six need lack an even partner at three.
With $m=1,2,3$ ordinary moving pairs the total
moving mass is therefore at least
\[
     1-1/g-1/4-(6-2m)/8-1/24 .
\]
Its square divided by $1.001+2(m-1)$ exceeds
$.036$, a contradiction.

\paragraph{Ranges of the calculation.}
The file \rankfile{checks/silvertwostatic.py}{\nolinkurl{checks/silvertwostatic.py}} performs
the tests above. Take $fg$ square or twice
a square and, for distinct lengths, impose
$p_0^2\mid f+g$ and $p_0\mid a-b$ at
the inert primes $p_0$ of
Section~\ref{sec:silvertwomid} of valuation one
at either position. Use the indicator bounds
of Section~\ref{sec:silvertwotiny} without the
defect, taking even values at even lengths
by Proposition~\ref{prop:silvertworepeat}.
Use \eqref{eq:silvertwostatic} and
\eqref{eq:silvertwoerror}, with the lower
bound of Theorem~\ref{thm:silvertwoprice}
at even $f,g$ when $K_*\ge3$.
At $f=g\equiv4\bmod8$ if $4\nmid a-b$ then
$K_0\ge3$. Indeed these are distinct evaluations
on rational rows, which must lie in distinct
blocks by \eqref{eq:fourhalf}. A mass of
valuation $-2$ cannot be balanced at $K_0\le2$.
In this case raise $K_*$ to three for the test.

There are seven choices with an odd length,
$36$ with even lengths and $K_*\le2$, and $27$
others. In the middle group $29$ have both
lengths two modulo four and $O<.086$.
The other seven have $f=g=12,20$ or $28$,
with $O<.05$ and hence $K_0=2$.
\end{proof}
\section{Odd lengths and small dyadic valuations at eight}
\label{sec:silvertwoodd}

\begin{theorem}\label{thm:silvertwoodd}
In the signed problem at discriminant eight the
two static lengths are even and $K_0\ge3$.
The following table gives all $27$ remaining
possibilities for $f,g,a,b$, with the convention
$a\ge b$ if $f=g$.
\[
\begin{array}{cc|l}
 f&g&(a,b)\\\hline
 6&48&(4,10)\\
 6&192&(4,22),(4,28)\\
 6&300&(4,28),(4,34)\\
 8&8&(4,2)\\
 8&16&(2,10),(4,6)\\
 8&18&(2,10),(4,6),(4,8)\\
 8&32&(4,10),(4,12)\\
 8&36&(4,10),(4,12),(4,14)\\
 8&50&(4,16)\\
 12&12&(6,4),(8,2)\\
 14&28&(6,12),(8,8)\\
 16&16&(8,6),(10,4)\\
 16&18&(6,10),(8,6),(8,8),(10,4)
\end{array}
\]
In particular $O<.124$.
\end{theorem}

\begin{proof}
We exclude the other two groups of
Lemma~\ref{lem:silvertwostatic}.
For a rational signed row of length exactly twice
an odd integer the dyadic block consists of this
row and a single partner factor by the conductor.
The other signed static row cannot be its only
partner, since then $x=z$ by the block indicator
identity. Thus its partner is a moving pair,
of multiplier valuation two by dyadic integrality.
It has even index, for instance by the determinant
of the trace pairing on this block. Indeed the
length valuation one plus the norm valuation
of the moving pair minus the discriminant
valuation three must be even. The block has
residue weight two modulo four.

We will also use that at $v_2(E)=2$ every
moving signed pair has residue weight two
modulo four. For even index the multiplier has
valuation two, for odd index one. Use the
squared length $\Tr(F)/4$ of the integral
coefficient row in \eqref{eq:sfourparity}.
At valuation $v_2(F)>2$ the same formula gives
weight zero modulo four.

\subsection*{The seven odd cases}

The upper bounds from Section~\ref{sec:silvertwostatic}
are
\[
\begin{array}{cc|c|c}
 f&g&(a,b)&O<\\\hline
 7&14&(1,6),(1,8)&.0601\\
 7&28&(1,14)&.0192\\
 8&9&(4,1)&.0309\\
 9&16&(1,8),(1,10)&.0529\\
 9&18&(1,10)&.0243
\end{array}
\]
Write $h=7,9$ for the unique odd length, identical
in both orders. Ordinary sixes require separate
even partners of length at least twelve at three,
since $1/6+1/9$ is not integral there.

With two ordinary fours repeat the column
calculation of Section~\ref{sec:silvertwoprice},
allowing precisely one singleton block, and either
parity on the diagonal. The calculation is in
\rankfile{checks/silvertwoodd.py}{\nolinkurl{checks/silvertwoodd.py}}. The only blocks
are the two four-blocks and the singleton.
A signed length two modulo four would require
a block of size three and weight two modulo four.
Each four-block has weight zero modulo four.
Thus $K_0\ge3$. The remaining four positions
besides the fours and Perron pair have columns
and block numbers
\[
              (0,+-),\ (0,+-),\ (1,0\,2),\ (2,0\,0)
\]
as in that section. The length $d$ beside
the four in block one is $12\bmod16$. With a
second moving pair its valuation equals that of
$D$ and $dh$ is square by the determinant. This
excludes $h=9$. At $h=7$ we get $d\ge28$,
forcing $O\ge(1/2-1/7-1/28)^2/3.001>.0192$.
With only one moving pair the two high
positions are static, so $n$ is even. They must
form a quadratic orbit by the determinant at two.
Their common length is at least sixteen by the
eight-row test of Section~\ref{sec:silvertwoprice},
and at least $32$ at $(9,16)$ by $K_0\ge5$.
Use
\[
 s\ge1/2-1/h-1/12-
 \begin{cases}2/32&(f,g)=(9,16),\\
               2/16&\text{otherwise}.\end{cases}
\]
This contradicts the table.

There is therefore at most one ordinary four.
With three moving pairs the mass is at least
$1-1/7-1/4$, giving $O>.073$.
With two the mass is at least $5/14$ and
less than $\sqrt{.0601\cdot3.001}<.428$.
The second index must be one. Otherwise
the mass is less than
$\sqrt{.0601\cdot2.126}<.358$ so the static
lengths are $4,7,8,8$ or $4,7,6,12$. Both
fail the determinant at seven. Write $1/b_0$
for the index-one mass, so $2\le b_0\le10$
by $s<.246$. There is no length above $1024$
since $1-1/7-1/4-1/6-1/1024>.428$.

Suppose there is only one moving pair and a
length $l>1024$. There must be a four, since
with four further even lengths besides $l$ and
$h$, at most one six can use $l$ as partner
and their total mass is at most $1/2+1/24$.
Besides $4,h,l$ list the three remaining even
lengths, reserving one partner per six, with
$l$ available once. The following are upper
lists by $s<.246$ at seven, $s<.231$ at nine.
\[
\begin{array}{c|l}
 7& 8,8,8\quad 6,8,d\ (d=8,10,12,14)\quad
       6,10,10\quad 6,6,d\ (d=12,18,24,30,36)\\
 9& 6,8,8\quad 6,6,12
\end{array}
\]
Using $s<.139$ at $(7,28)$, and $s<.176$
at $(8,9),(9,18)$ already excludes those cases.

At $(7,14)$ the signed fourteen needs a
size-three block of weight two modulo four.
If $v_2(E)=2$ there is no residue for an ordinary
four. Thus $v_2(E)>2$, so $v_2(D)>2$ and
the dimension pair cannot occur in this
size-three block. The four other even positions
are in a single block because the pair at $E$
cannot stand alone by $v_2(t)<0$. This block
contains the four. Thus any ordinary six must
be in the size-three block with a quadratic
partner. No such partner exists. At eight the
only possible nonreal or real quadratic fields
have discriminant $-4,\pm8$. The Gaussian case
would need two pairs of duals and at $\pm8$
the real coefficient row has weight zero
modulo four. Tens cannot give a quadratic pair
by Section~\ref{sec:silverfour}. Without a six
the three eights cannot supply positions for
the size-three block either.

At $(9,16)$ both triples give $s=2/9-1/l$,
hence $v_2(l)=K_0-1\ge4$. For the single six
there is no partner at two by the mass test,
and two sixes would have to be together,
giving a block of size two and mass $1/3$,
impossible as in Section~\ref{sec:silvertwoprice}.

\subsection*{The small valuations}

In the $29$ cases with both lengths two modulo
four the rows are rational. Indeed a quadratic
pair over $K$ or $\Q(\sqrt{-2})$ requires a
multiple of four, as does a Gaussian pair since
there is at most one dual pair. The signed
static rows therefore require two blocks of size
three. The remaining pair alone has multiplier
valuation one by integrality at two and the
different. It cannot be $E$ by divisibility,
so $v_2(E)=2$. Thus none of the three blocks
can contain an ordinary four.

In the other seven cases $K_0=2$ by the previous
section. At $v_2(E)=2$ the static positions
cannot be rational characters. They would have
to form a block without any moving positions
by the residue weights, giving $z=x$. In a
nonrational pair of length $12,20,28$ the
Gaussian case would require four times a square,
and the radical row over $\Q(\sqrt{-2})$
would have odd squared length on dual pairs.
Thus we have a pair over $K$, with residue
weight two modulo four by its coefficient
length $f/2$. Again there is no ordinary four.

This leaves $v_2(E)=5/2$ if a four occurs.
With two fours use the column table in
Section~\ref{sec:silvertwoprice}. Its high
positions cannot be static. The only possibility
has a second moving pair of the same valuation
and two rational lengths $c,d$ besides the fours.
As there, $cd$ is square and both are multiples
of four at least twelve. Thus moving mass is
at least $1/3$. Since $O<.05$, the second
index is one and its mass $1/b_0$ has
$b_0\equiv2\bmod4$. From $s<.224$ and
$1/(2b_0^2)<.05$ we get $b_0=6$.
Thus $s<.191$ and $c=d=12$ by the square
condition. This fails the kernel test with
two blocks of size four. With sizes six and two
the smaller block has mass $1/3$, again
impossible by $O\ge.9998/36+1/72$. The
size-five lines require $c,d\ge24$.

It remains to consider no ordinary four with
$O<.086$, or one with $O<.05$. No static length
is divisible by eight. Three or more pairs are
impossible by the ordinary mass bound of
Section~\ref{sec:silvertwoprice}, using at
least $3/4$ with three and no four.
For two pairs the masses are at least $1/2$
and $3/8$ respectively, so a second index
above one is impossible. At index one use
\[
 s+1/b_0<.509,\quad s<.294
       \quad\text{or}\quad
 s+1/b_0<.390,\quad s<.225
\]
respectively, with $2\le b_0\le10$.
The same bounds on $s$ apply with one pair.
No length exceeds $1024$. Indeed for one
pair the other five would have mass at most
$3/6+2/12$ with no four, and
$1/4+2/6+1/12+1/10$ with one.
For two pairs the other three have mass at
most $2/6+1/12$ with no four, or
$1/4+1/6+1/10$ with one. Here the large
length may be a partner for one of the sixes.

\subsection*{Calculation with the two ordinary masses}

List the even static lengths through $1024$
under these restrictions. For clarity the
following are the bounds used, including the
previous odd cases. Take zero or one four
as applicable, reserve distinct lengths divisible
by three and at least twelve for the sixes
(counting with multiplicity), and take
$2\le b_0\le10$ with two moving pairs.
Use $U=s+1/b_0$ for two, and $U=s$ for one.
Test $.9998s^2+1/(2b_0^2)<B$ with the last
term omitted for one pair.
\[
\begin{array}{l|ccc|r}
    & U<\ (1)&U<\ (2)&B&\#\\\hline
 h=7&.246&.428&.061&2846\\
 h=9&.246&.428&.061&610\\
 K_0=2,\ \text{no four}&.294&.509&.086&3\\
 K_0=2,\ \text{one four}&.225&.390&.05&27
\end{array}
\]
In the last two lines omit multiples of eight.
Use the calculation of Section~\ref{sec:silvertwoordinary}
with $4\mid k$ throughout. The maximum numerator
of $s$ is $30449$ and $n<121$ by checking
$P(n)>2000\cdot31000$ for $121\le n\le208$
and using the general bound afterwards.
The $193$ prescribed scales all fail signed
completion by \rankfile{checks/silvertwoodd.py}{\nolinkurl{checks/silvertwoodd.py}}.
The final table of the theorem is the last
group of Lemma~\ref{lem:silvertwostatic}.
\end{proof}
\section{The ordinary moving mass at eight}
\label{sec:silvertwomass}

Each row of Theorem~\ref{thm:silvertwoodd} has
$f\ne g$ or $a\ne b$. Thus both static characters
are rational, all signed characters are real and
every basis element is self-dual. The same reality
then holds in the ordinary order. Write $m$ for
the number of moving pairs in that order,
$A$ for their total reciprocal mass and
$L$ for the sum of $1/\rho_i$ over these pairs
other than the dimension pair.

\begin{proposition}\label{prop:silvertwomass}
We have $m\le2$ and $s<.353$. If an ordinary
four occurs or $n-e\ge2$, then $s<.32$.
For $m=2$ let $H$ be the other ordinary pair.
\begin{enumerate}
\item At index one its mass is $1/b_0$ with
$2\le b_0\le75$. Without an ordinary four,
$b_0\le6$.
\item At index at least two, an ordinary four
is necessary and $A<.451$.
\end{enumerate}
\end{proposition}

\begin{proof}
Use $.9998s^2\le O<.124$ for the first bound
on $s$. Put $\gamma=.294$, replacing this by
$.173$ if $n-e\ge2$, in particular in the presence
of a four, since then $n-e$ is even. Indeed
$t/s=C_e/(q C_n)$ and $e\ge5$.

For $0\le r\le1$ weight the two signs in
\eqref{eq:sfourtests} by $(1\pm r)/2$, using
only the difference bounds. The sum of the
three $\epsilon_F+r\delta_F$ differs from
$z+rx$ by at most $2P+2\sqrt{8P}<.009$
by \eqref{eq:silvertwoerror}. Thus
\begin{equation}\label{eq:silvertwomass}
  2O+(1-r^2)\big((\gamma s)^2+(x-\gamma s)^2/2\big)
            +(z+rx-.009)_+^2/3 < .500001 .
\end{equation}
Here use $\sum(w_F^2-\delta_F^2)<10^{-6}$
and $t\le\gamma s<x/3$. We need only three
substitutions. By inspection of the table the
pair $(x,z)$ dominates one of
\[
 (3/4,1/4),\qquad (13/16,1/8),\qquad (59/72,1/18).
\]
Take $r=.70,.35,.15$ respectively.

For reproducibility the following are lower bounds
on the left for the indicated hypotheses, valid
for all three substitutions. In the first six
lines use $A\ge A_0$, $L\le L_0$ and
$O\ge .9998s^2+(A_0-s)^2/L_0$ by Cauchy--Schwarz.
Each entry just minimizes a quadratic in $s$.
The last line uses only the first term of
this bound on $O$, with $s\ge.32$.
\[
\begin{array}{ccc|c}
 \gamma&A_0&L_0&\text{lower bound}\\\hline
 .294&.750&4&.526\\
 .173&.625&25/8&.505\\
 .173&.680&4&.503\\
 .294&.490&9/8&.514\\
 .173&.451&9/8&.5008\\
 .294&.560&2&.504\\
 .173&-&-&.502
\end{array}
\]

Recall the reservations for sixes at three and
the two-four calculation of
Section~\ref{sec:silvertwoprice}.
Four moving pairs would give $O\ge1/7.001$.
For two moving pairs we have $A\ge1/2$ without
a four, $A\ge3/8$ with just one and $A\ge1/3$
with two. At supplementary index at least two
use $L\le9/8$, proving the assertion. At index
one use $A-s=1/b_0$ and the bounds on $s$.

Three moving pairs need a four by the first
line. There is exactly one, $A\ge5/8$ and
both other indices are one by the second line.
The remaining static length $d_0$ is even with
$8\le d_0\le14$ by $A<.68$. Write the other
two masses as $1/a_0,1/b_0$. Each is less than
$1/2$ by $O<.124$, and greater than
$5/8-\sqrt{3.001\cdot.124}>1/70$. Take
$3\le a_0\le b_0\le70$ with
\[
  0<s=3/4-1/d_0-1/a_0-1/b_0<.32,\qquad
  .9998s^2+1/(2a_0^2)+1/(2b_0^2)<.124 .
\]
There are $95$ lists and $\operatorname{num}(s)\le263$.
As in Section~\ref{sec:silvertwoordinary} use
\eqref{eq:silvertwoPn}, $n<121$, $q\le45$,
here with $8\mid k$, $q$ odd and the gap even.
The gap is at most seven since
$C_{e+8}>1000 C_e$ and $t>1/2000$.
Require divisibility by $d_0,2a_0,2b_0$
and use the first four ordinary moments.
Just $15$ dimension parameter sets remain, none
with a signed spectrum by \rankfile{checks/silvertwomass.py}{\nolinkurl{checks/silvertwomass.py}}.
\end{proof}
\section{Simultaneous moment divisibilities at eight}
\label{sec:silvertwogcd}

\begin{theorem}\label{thm:silvertwogcd}
In the nonspherical problem at discriminant eight
there are exactly two moving ordinary pairs.
The second has index at least two. An ordinary
four is necessary,
\[
  1/3\le A<.451,\qquad
     (n-e,q)\in\{(2,1),(2,3),(2,5),(4,1),(4,3)\}.
\]
\end{theorem}

The same large divisor occurs in both orders.
In the presence of a four this lets us dispense
with an upper bound on the ordinary static codegrees.

\begin{proof}
In the presence of a four, $n-e$ is even and
$q$ odd by Lemma~\ref{lem:silverordinary}.
If $n-e\ge6$ then $t<.0051s$. At gap four
with $q\ge5$, $t<.006s$. Either contradicts
\[
              1/8\le3t+\sqrt{7t(1-t)}
\]
by Proposition~\ref{prop:threeuniform} and
$s<.32$. At gap two, $q^2<u^2$.
Hence the asserted list holds in the presence
of a four. By Proposition~\ref{prop:silvertwomass}
we need only exclude a lone ordinary pair or a
second pair of index one.

\paragraph{The small masses without a four.}
First suppose there is no four. With a lone
pair take $s<.32$ for now. With a second pair
of index one take $A<.56$ from the calculation
of Proposition~\ref{prop:silvertwomass}.
Each static length is at most $75$. Indeed
on omitting one static, at most one six goes
unpartnered, so the other static mass is at
most $1/6+4/8$ or $1/6+2/8$ respectively.
Take even lengths from six with a distinct
partner divisible by three and at least twelve
for each six. With a second pair take
$2\le b_0\le6$, $s=A-1/b_0<.353$.
Use $s>0$ and
\[
           .9998s^2+1/(2b_0^2)<.124
\]
omitting the last term for a lone pair.
Of $107$ lists the greatest numerator of $s$
is $109$. The test of
Section~\ref{sec:silvertwoordinary} with $8\mid k$
gives $108$ choices of $(n,e,q,k)$, none admitting
a signed spectrum. Here and below the calculation
is in \rankfile{checks/silvertwogcd.py}{\nolinkurl{checks/silvertwogcd.py}}.

Thus without a four we need only treat a lone
pair with gap one, $q\in\{1,2\}$ since
$q^2 B_e/B_n<u$. With a four we treat the
five choices in the statement. In the argument
that follows put $h=n-e$.

\paragraph{The joint divisibilities.}
Set $b_0=1$ for a lone pair, and otherwise
$2\le b_0\le75$. The first two ordinary moments
give, with $b=b_0/\gcd(4,b_0)$,
\[
              b\mid T_n-6,\qquad k\mid q b M_n .
\]
Indeed the supplementary contribution to the
first moment is $4/b_0$ when present. Use the
notation $s_0$ of Section~\ref{sec:silvertwoshort}
and set
\[
 r=k/k_I,\quad l=k/k_J,\quad
 D_y=T_e-T_y,\quad G_y=\gcd(M_n,D_y),\quad
 W_y=\min(36C_y,G_y).
\]
In particular $k_I<36 C_i$ and $k_J<36 C_j$
by Lemma~\ref{lem:silvertwostatic}.
The three trace tests of \cite[Lemma~12.5]{R7}
give
\begin{equation}\label{eq:silverjoint}
 \gcd(r,l)\mid s_0,\qquad r\mid s_0 D_j,\qquad
 l\mid s_0 D_i,\qquad k\mid s_0 D_iD_j.
\end{equation}
For the first keep both supplementary contributions
in each of the three tests, without a clearing
multiplier. After scaling the unit coefficients by
$k$, the two contributions are multiples of $r$
and $l$ respectively. Indeed the values of
$X-X^\sigma$ at these pairs are divisible by
$P_i,P_j$ respectively, and the moment contributes
$rM_i,lM_j$. Reducing modulo $\gcd(r,l)$ leaves
exactly the three divisibilities on the dimension
pair giving $\gcd(r,l)\mid s_0$.
For the second multiply the tests for $r$ by
$W+W^{-1}-T_j$ to clear the other pair. Here
$W$ is the integral unit class, distinct from
the numerical bounds $W_y$. Clear both pairs
this way for the last, with just one factor
if $i=j$. Both static evaluations of $X$
are rational, so no static multiplier is needed.

Suppose first that $i,j\ne e$. We obtain
\begin{equation}\label{eq:silverjointW}
 \begin{split}
 k&\le q b s_0 W_i W_j,\\
 k^2&\le (q b s_0)^2\,36^2 C_i C_j
                                  \operatorname{lcm}(G_i,G_j).
 \end{split}
\end{equation}
For the first, $k$ is bounded by each of
$q b s_0$ times
\[
 G_iG_j,\quad 36 C_i G_j,\quad
               36 C_j G_i,\quad 36^2 C_i C_j.
\]
Use the last divisibility of \eqref{eq:silverjoint}
with $k\mid q b M_n$, then
$r\mid q b s_0G_j$, $l\mid q b s_0G_i$ and
$k=k_I r=k_J l$. For the fourth use
$k\mid s_0\operatorname{lcm}(k_I,k_J)$.
The second inequality follows from
$k^2=k_I k_J r l$ using $\gcd(r,l)\mid s_0$.

If $i=e$, group this pair with $E$.
The signed moments give
$k\mid (1+r)M_e D_j$ and $k\mid (1+r)M_e k_J$.
Thus, for $j\ne e$,
\begin{equation}\label{eq:silverjointE}
         k\le q b\cdot2000\gcd(M_n,M_e)W_j .
\end{equation}
Indeed $(1+r)t<1$. If also $j=e$ omit $W_j$,
using $(1+r+l)t<1$.

\paragraph{A bound on the index.}
We claim $n<1000$. Suppose otherwise, and put
$v=1+\sqrt2$ so $u=v^2$.
For $1\le y<n$, $y\ne e$, put
$d_\pm=\gcd(2n,|e\pm y|)$. We have
\begin{equation}\label{eq:silverjointd}
          G_y\le (2n)^2 v^{d_++d_-}.
\end{equation}
Indeed $M_n\mid T_{2n}-2$ and $D_y$ is associated
to $(u^{e+y}-1)(u^{e-y}-1)$.
For $a=|e\pm y|$ and $d=\gcd(2n,a)$,
a common ideal divisor of $(u^{2n}-1)^2$ and
$u^a-1$ divides $(a/d)(u^d-1)$. At any prime
in its support one has $u^d=1$ in residue.
At odd primes the assertion follows by the
binomial expansion, since they are unramified.
At two use the valuations of
Lemma~\ref{lem:silverlocal8}, noting that
$d$ is odd only when $a$ is odd.
Now use the two divisibilities together and take
square roots of absolute norms, with
$\sqrt{T_d-2}<v^d$. Also
$\gcd(M_n,M_e)\mid T_{2h}-2$, using the
gcd of $u^{2n}-1$ and $u^{2e}-1$.

Write $\max(d_+,d_-)=2n/c_0$.
We have $c_0\ge2$, and the smaller divisor
divides $2 c_0 h$ by adding $c_0(e+y)$
and $c_0(e-y)$ modulo that divisor.
If $c_0\ge12$ the sum of the two divisors
is at most $n/3$. For $5\le c_0\le11$
it is at most $2n/c_0+8c_0\le.45 n$.
For $c_0=2,3$ we have $y\le n/3+4$ directly.
Hence
\[
 W_y\le4n^2 v^{.45 n}
       \quad\text{unless}\quad c_0=4,\qquad
 W_y\le72 v^{n/2+4}\quad\text{in that case},
\]
since the exception gives $y=n/2\pm h$.
If both indices are exceptional, the ideal
bound in \eqref{eq:silverjointd} has a shared
factor $u^{n/2}-1$, needed only once in the lcm.
Thus $\operatorname{lcm}(G_i,G_j)\le
(2n)^4v^{n/2+64}$.

Substitution contradicts $k>2 C_n>v^n$.
For example with one exception use
\[
  5\cdot75\cdot10368\cdot288 n^2 v^4<v^{.05 n}
\]
in the first line of \eqref{eq:silverjointW},
since $s_0\le d\le10368$ in the notation of
Section~\ref{sec:silvertwoshort}. With none
use $5\cdot75\cdot10368\cdot16n^4<v^{.10n}$,
and with two use the second line and
\[
   (5\cdot75\cdot10368\cdot72)^2
               (2n)^4 v^{72}<v^{n/2}.
\]
For \eqref{eq:silverjointE} use
$T_8<1400000$. All comparisons hold at $1000$
and improve thereafter.

\paragraph{The finite calculation.}
Take $6\le n<1000$, $e\ge5$, the gap and
$q$ as above, with $B_n\mid q B_e$,
$N(\alpha)<u^h$, and
\[
       k_-=\max(100001,\lfloor1000q C_n/353\rfloor+1),
       \qquad k_+=2000 C_e-1,\qquad k_-\le k\le k_+.
\]
For the initial list, replace $k$ by $2qC_n<k$
in the first line of \eqref{eq:silverjointW}
and in \eqref{eq:silverjointE}, cancel $q$ and
use $b\le75$ and the maximum of $s_0$ over the
eligible $q$. List indices other than $e$ by
decreasing $W_y$, breaking ties by decreasing $y$.
For each allowed $b$ put $a_0=q b M_n$. For $i,j\ne e$ set
\[
  m_0=\gcd(a_0,s_0D_iD_j),\qquad
  U=\gcd(m_0,s_0D_j),\quad V=\gcd(m_0,s_0D_i)
\]
using just $D_i$ in the first gcd when $i=j$.
Then $k\mid m_0$, $r\mid U$, $l\mid V$.
Use $8,q\mid k$ and the upper bounds
\[
 k\le\min(36 C_i U,36 C_j V,36^2 C_i C_j s_0),\quad
 k^2\le36^2 C_i C_j s_0\operatorname{lcm}(U,V).
\]
For $i=e$ take $m_0=U=a_0$ and use
\eqref{eq:silverjointE} with $q b$ inside the
gcd on $M_n$ and on each occurrence of $M_n$
in $W_j$. This follows by taking gcds with
$a_0$ directly. For $i,j\ne e$ interchange
$(i,U)$ and $(j,V)$ if the latter gives a
smaller value of
\[
  \min\big(U,\lfloor36 C_i U/k_-\rfloor,
                          \lfloor k_+/C_i\rfloor\big) .
\]
There are $9444$ distinct ranges
$(n,e,i,j,q,k_-,k_+,U,m_0)$, with $n\le320$.

Take $R=100800$, the lcm of the denominators
of the $x$ in Theorem~\ref{thm:silvertwoodd}.
Each of $r,l$ is in the interval
$(k_-/(36 C_y),k_+/C_y]$ at the corresponding
index $y$, and satisfies the norm divisibility
with norm greater than one.
For $r\mid U$ put $A_1=C_e+r C_i$. Then
\[
 \begin{split}
 k&\mid m_1=\gcd\big(m_0,R(C_e D_j+
                                      r C_i(T_i-T_j))\big),\\
 l&\mid m_2=\gcd(m_1,M_e+rM_i,R A_1).
 \end{split}
\]
Indeed subtract $T_j-2$ times the reciprocal
sum of the moving terms from the first moment
after clearing by $R$. Use $k\ge5001r$,
$\operatorname{lcm}(8,q,r)\mid k$ with $m_1$,
and $4(A_1+m_2 C_j)\ge3k_-$ with $m_2$.
The counts of $r$ before the norm test, after
the $m_1$ test and after the $m_2$ bounds
are $2518467$, $177166$, $61044$ respectively.

Finally take $l\mid m_2$ and require $r\mid M_e+l M_j$.
Use $k\ge5001\max(r,l)$ and
$\operatorname{lcm}(8,q,r,l)\mid k$ with
\[
       k\mid \gcd(m_1,M_e+rM_i+l M_j,R(A_1+l C_j)).
\]
Of $1862$ resulting lists none admits
$k=(A_1+l C_j)/x$ in the interval with
these conditions and $f,g,2^{K_*}\mid k$
from the static table, including the improved
lower bound on the valuation when applicable.
\end{proof}
\section{Excluding two ordinary fours at eight}
\label{sec:silvertwodouble}

\begin{proposition}\label{prop:silvertwodouble}
There is exactly one ordinary four.
\end{proposition}

\begin{proof}
Assume two. Use the six lines of the table in
Section~\ref{sec:silvertwoprice}. There are two blocks
and each contains an ordinary four. Thus both
signed static lengths are divisible by four and
$x+z\ge15/16$ by Theorem~\ref{thm:silvertwoodd}.
The two remaining ordinary statics are rational
with lengths $c,d$ divisible by four and with
$cd$ a square. We have
\[
       A=1/2-1/c-1/d,\qquad 2O\ge2 A^2/2.126 ,
\]
since $1/\rho_n+1/\rho_m<2.126$ for $m\ge2$,
where $m$ now denotes the index of $H$.
No length $c,d$ can have valuation one at
three. Indeed it would need the other of the
same valuation with $9\mid c+d$, by inertness
and the conductor. But the square condition
makes $c/3,d/3$ congruent modulo three in
that case.

For sizes five and three the two lengths have
valuation three and odd parts three modulo four,
as in Section~\ref{sec:silvertwoprice}. Since
$24$ is excluded they are at least $56$,
contrary to $A<.451$.

For sizes six and two take $d$ in the second
block. Then $d\equiv12\bmod16$. Since $cd$ is square
and $4\mid c$, both lengths have even valuation
at least two and odd part three modulo four.
Thus both are at least $28$, since twelve is excluded.
The second block contains a signed moving pair,
as two statics there would give $x=z$.
Its mass $w=1/4+1/d$ is also its indicator sum.
Use the plus coordinates on that pair and on
the other two, with the error $.009$ of
Section~\ref{sec:silvertwomass} on each subset.
This gives
\[
  \tfrac12\ge
    \frac{2(3/7)^2}{2.126}
     +(2w-.009)^2+(15/16-2w-.009)_+^2/2 .
\]
The right side is increasing for $w\ge1/4$
and already exceeds $1/2$ there.

For sizes four and four, each block has one
moving ordinary pair of valuation $v_2(E)$,
a four and one remaining length. The moving
mass in either block has valuation $1-K_0$.
At $K_0=3$ the mass with the four already
has valuation at least $-1$, so cannot be
completed to a dyadic integer. Hence $K_0\ge4$
and $v_2(c)=v_2(d)=K_0-1$. Neither
length is eight by the kernel test of
Section~\ref{sec:silverblocks}. They cannot both be
sixteen since no multiple of $1/16$ lies
strictly between $1/8$ and $1/6$. If one is sixteen the
other is a square of valuation four by the
square condition, hence at least $144$.

One block contains two signed moving pairs.
Write $w$ for its whole mass, again equal to
the indicator sum on those pairs. Let $c_0,d_0$
be lower bounds for the two remaining lengths,
starting with this block. The two ordinary
moving masses are at least $w-1/4-1/c_0$
and $3/4-1/d_0-w$, respectively. Thus
\[
 \begin{split}
 \tfrac12\ge{}&
 \tfrac{16}9\big((w-1/4-1/c_0)_+^2+(3/4-1/d_0-w)_+^2\big)\\
    &+(2w-.009)^2/2+(15/16-2w-.009)_+^2 .
 \end{split}
\]
Here $w>1/4$. For $(c_0,d_0)=(24,24),(16,144)$
or $(144,16)$ the convex right side has minimum
greater than $.515,.551,.504$, respectively,
in each case at $.37<w<.40$. This disposes of
every line.
\end{proof}
\section{The last ordinary static lengths at eight}
\label{sec:silvertwoeights}

\begin{theorem}\label{thm:silvertwoeights}
The ordinary static lengths are $4,8,8,8$.
The second moving index $m$ is at least five.
\end{theorem}
\begin{proof}
Write $4,a_1,a_2,a_3$ for the static lengths,
in increasing order. The last three are even
and at least six. Recall $A=s+w_H<.451$ from
Theorem~\ref{thm:silvertwogcd}, so
\[
         1/a_1+1/a_2+1/a_3>.299 .
\]
There is at most one six, by the reservation
at three. Thus $a_3<150$. Require a further
multiple of three at a six. This gives $40$
triples.

A repeated length among these triples must be
eight, ten or twelve. There is no cubic orbit
at eight or ten, since a cyclic cubic field cannot
be unramified outside two and five. For a quadratic
orbit the field is real, its discriminant at most
the length and dividing twice the length. At ten
only five is possible and has nonrational dyadic
residue. At twelve, which repeats only with a six,
the discriminant is eight or twelve. The first
is inert at three, and in the second case the six
with both twelves would have nonintegral mass
at three. There is no partner for the six in
either case. At eight only discriminant eight is
possible.

Thus $a_1a_2a_3$ is square or twice a square by
the determinant. At $p=3,5,11,13,19,29,37,43$
require each length divisible exactly once by $p$
to have a partner summing with it to zero modulo
$p^2$, by inertness. The list is
\[
  (6,8,12),\ (6,8,48),\ (6,12,16),\ (6,12,18),\
                  (8,8,8),\ (8,8,16),\ (8,8,18).
\]
Hence $A=3/8,7/16$ or $4/9$.

At $2\le m\le4$ take $k_H<200 C_m/11$ since
$w_H=A-s>.055$. Require $8$ to divide both
trace and norm of $H$, and use $0<s<.32$ with
$.9998s^2+\delta_H^2<.124$. There are $861$
lists, with $\operatorname{num}(s)\le385$.
Apply \eqref{eq:silvertwoPn} as in
Section~\ref{sec:silvertwomass}, using the
five gap and multiplier choices of
Theorem~\ref{thm:silvertwogcd}, $k_H\mid k$
and $B_m\mid (k/k_H) B_e$. The first four
moments leave ten prescribed scales. None
admits a signed spectrum. Both calculations
are in \rankfile{checks/silvertwoeights.py}{\nolinkurl{checks/silvertwoeights.py}}.

We can now use $1/\rho_m<1.0006$.
If $A\ge7/16$, substitute
\[
     O\ge .9998s^2+(7/16-s)^2/1.0006
\]
in \eqref{eq:silvertwomass}. Here we can take
$\gamma=.172$ since $e\ge5$ and $n-e\ge2$.
For the three minimal pairs of that section take
$r=.70,.35,.16$ respectively. The three quadratic
minima exceed $.516,.508,.50016$, all impossible.

\paragraph{The six and the twelve.}
Suppose finally that the lengths are $4,6,8,12$.
The six and twelve are in the same block at
three, and reduce to identical rows there.
At two, the six needs a single partner. It
cannot meet the four, eight or twelve by the
weights of the residues. Its partner must be the
pair $H,H'$, since the multiplier valuation is
two, whereas $K_0\ge3$. The four, eight and
twelve must all accompany $D,D'$. Indeed the only
nonempty subsum of their reciprocal lengths
integral at two is $1/4+1/12=1/3$. A separate
block of this mass and size two is impossible
by the initial observation of
Section~\ref{sec:silvertwoprice}. Its signed side
would have to be a moving pair, since $1-x\le1/4$,
and the plus coordinate would exceed $.66$.
But $O\ge (3/8)^2/2.126>.06$, so
$2O+.66^2>1/2$.

Let $S$ be the support of the four-row. Both
the eight and the twelve have odd entries on $S$
and even entries elsewhere. The eight has signs
on $S$ and one double outside. If the twelve
has an entry of absolute value three on $S$,
the other three are signs and all remaining
entries vanish. Its pairing with the four-row
then forces its restriction after column signs
to be a permutation of $\pm(3,-1,-1,-1)$,
incompatible with orthogonality to the eight.
So the twelve has signs on $S$ and two doubles
outside.

The six reduces at three to this last row,
so has six signs in precisely these positions.
Its entries on $S$ agree with the twelve, and
off $S$ each double is replaced by the opposite
sign. Hence two thirds of the six-row plus one
third of the twelve-row is a sign vector on $S$
with unit entry one. Its half-sum with the
four-row is supported on just two positions
including the unit, by orthogonality. But this
half-sum is orthogonal to the Perron row, forcing
a second invertible. This proves the theorem.
\end{proof}
\section{The common dyadic residue at eight}
\label{sec:silvertwolocal}

Write $K_0=v_2(k)$ and $K_H=v_2(k_H)$.
The two moving ordinary pairs have codegrees
$D,D'$ and $H,H'$ of indices $n$ and $m$, respectively.

\begin{lemma}\label{lem:silvertwolocal}
There is a single dyadic block. The three ordinary
eight-rows are rational. We have $K_0=4$, $K_H=3$,
$n$ even and $m$ odd.
\end{lemma}

\begin{proof}
We have $K_0\ge4$ since
$s+w_H=3/8$ with multiplier valuations at
most $K_0$. The hypotheses of
Theorem~\ref{thm:silvertwogcd} give $q$ odd.
Every block needs a moving pair, by dyadic
integrality and the lengths $4,8,8,8$ of
Theorem~\ref{thm:silvertwoeights}.

\paragraph{All ordinary statics together.}
First suppose all ordinary static positions are
in the four-block. This includes the possibility
of a separate moving pair. The four-block
contains $D,D'$ since $v_2(s)=1-K_0$.
By the Hadamard argument of
Section~\ref{sec:silverone} the eights are
rational and every integral vector $z$ orthogonal
to the four static rows has
\begin{equation}\label{eq:silverlastnorm}
           \|z\|^2=2\|z_S\|^2+z_c^2 .
\end{equation}
Here $S$ is the support of the four-row and
$c$ is the position outside $S$ not used by
the three doubles. After column signs the
entries on $S$ sum to zero.

Put $v=1+\sqrt2$. Divide the dimension row
by $v^{\lfloor n/2\rfloor}$ and write the
result $p+\sqrt2 y$ with integral $p,y$.
The row is orthogonal to its conjugate and
its squared length is $k_D$ for $n$ even,
$k_D(2+\sqrt2)$ for $n$ odd. Thus
$p^2=k_D/2$ or $k_D$, respectively. But $p$
is odd on $S$ and even off $S$, giving
$p^2\equiv8,12\bmod16$ by
\eqref{eq:silverlastnorm}. Hence $n$ is even
and $K_0=4$. The determinant gives $m$ odd,
since the product of the four static lengths
is twice a square and the two moving fields
are $K$. The gap $n-e$ is even, so $B_e=1$.
Since $B_m=2$ divides $(k/k_H)B_e$, we have
$1\le K_H\le3$, using the different for the lower bound.

Divide the $H$-row by $v^{(m-1)/2}$, writing
it $x+\sqrt2 y_1$. This time
\[
       x^2=k_H,\qquad y_1^2=x\cdot y_1=k_H/2 .
\]
Thus $y_1$ and $x-y_1$ are orthogonal vectors
of equal squared length $k_H/2$. This length
cannot be two modulo four by
\eqref{eq:silverlastnorm}, since the entries
on $S$ have even sum. It cannot be odd either.
Both last entries would be odd, giving odd
pairing by polarization of the same identity.
Thus $K_H=3$. The block is unique since
$v_2(w_H)=v_2(C_m/k_H)=-2$.

\paragraph{Separated ordinary statics.}
In this case there are two blocks. The static
mass in the dimension block must be $1/8$ or
$3/8$, with $K_0=4$, by $v_2(s)=1-K_0\le-3$.
The other block has $K_H=2$ or $3$ respectively.
Use the four-column $U$ of
\eqref{eq:silverordinary}. Only the dimension
pair has odd entries, both one, and
$\sum U_i^2\le8+2U_A$ for $A$ the four.
This leaves $U_A=0,2$ since the first two
squares are already spent.

If the dimension block contains just one eight
besides the moving pair, its entry must be
$-2$ by the block sum. The other block needs
sum four with all entries even, using at least
eight squares. Thus the total is at least
fourteen, impossible. If instead the block
of $H$ has just the four besides this pair,
then $U_A+2U_H=4$, forcing $U_A=0$ and
$U_H=2$. This alone consumes the bound. The
only remaining split is four and four.

\paragraph{The signed static rows.}
Suppose then that the two blocks each have size four.
The signed static rows lie together, since moving
pairs are indivisible at two.
Their residue weight is zero modulo four.
Indeed for the dimension block use the real
coefficient row of $D$ before dividing by the
unit, of squared length $\Tr(D)/4$. In the other
block of a four and four split use the same
identity at $H$ with $K_H=3$.
Hence both $f,g$ are multiples of four.
Use $K_*\le4$ and
$f+g\equiv2(a-b)\bmod8$ by \eqref{eq:fourhalf}.
In Theorem~\ref{thm:silvertwoodd} this gives
only $8,36$ with $a=4$, $b=10,14$. At ten
the sum $x+z$ exceeds $1.06$, impossible by
\eqref{eq:silvertwostatic},
\eqref{eq:silvertwoerror} and
$O\ge(3/8)^2/(1.001+1.0006)>.07$.
At fourteen, $x=61/72$, $z=1/9$.
The signed block containing the
two statics has just one moving pair $F$.
Then $w_F-Q_F=x-z=53/72$ by the block identity.
So $\delta_F-\epsilon_F>53/72-.009>1/\sqrt2$,
contrary to the difference projection.
\end{proof}
\section{Orthogonality modulo eight}
\label{sec:silvertwoparity}

\begin{theorem}\label{thm:silvertwoparity}
Every simple commutative rank-eight Grothendieck
ring of a complex fusion category with dimension
field $\Q(\sqrt2)$ has a positive conjugate for
every realization. The rings are precisely
$\mathcal S_1,\mathcal S_3,\mathcal S_4,\mathcal S_5$.
\end{theorem}

\begin{proof}
It remains to exclude the configuration of
Lemma~\ref{lem:silvertwolocal}. We use only the ordinary
ring $R$. Its basis is self-dual by
Section~\ref{sec:silvertwomass}. Identify a row with
the vector of its values in this basis and write
$\langle\ ,\ \rangle$ for the ordinary dot product.
By Frobenius reciprocity the row of a character
$\chi$ is an eigenvector for multiplication by $r\in R$,
of eigenvalue $\chi(r)$. We keep the original basis
for multiplication.

\paragraph{The static rows modulo two.}
Let $A$ be the four-row and $B_1,B_2,B_3$ the
rational eight-rows. By the common residue the rows
\[
                   h_i=(B_i-A)/2
\]
are integral. In $R/2R$ let $L$ be the span of
$\bar A,\bar h_1,\bar h_2,\bar h_3$. It has dimension
four, since the $B_i$ have distinct doubles off
the support $S$ of $A$. The identities
\[
 \langle A,A\rangle=4,\qquad
 \langle A,h_i\rangle=-2,\qquad
 \langle h_i,h_j\rangle=1+2[i=j]
\]
give $\dim(L\cap L^\perp)=3$. At the unused position
$c$ of \eqref{eq:silverlastnorm} all these rows vanish.
Thus $L^\perp=(L\cap L^\perp)\oplus\F_2 e_c$,
where $e_c$ is the coordinate vector. In particular
every vector of zero squared norm in $L^\perp$ belongs to $L$.

\paragraph{The moving row.}
Write $x+\sqrt2 y$ for the row of $H$ divided by
$(1+\sqrt2)^{(m-1)/2}$ as in the preceding lemma.
Then
\[
 \|x\|^2=k_H,\qquad \|y\|^2=\langle x,y\rangle=k_H/2,
                  \qquad k_H\equiv8\pmod{16}.
\]
Reduction modulo $(\sqrt2)$ gives $\bar x=\bar A$,
since the dividing unit reduces to one. Put $z=(x-A)/2$.
By orthogonality
\[
 \langle z,A\rangle=-2,\qquad \langle z,h_i\rangle=1,
       \qquad \|z\|^2=k_H/4+1 .
\]
Thus $\bar z-\bar h_1\in L^\perp$ has zero squared norm
and $\bar z\in L$.

For $r\in R$ write $\chi_H(r)=\lambda(r)+\sqrt2\mu(r)$
with integral coefficients. Since
\[
       r h_i=B_i(r)h_i+\langle r,h_i\rangle A ,
\]
multiplication by $r-A(r)\one$ maps $L$ into $\F_2\bar A$
modulo two. On the other hand
\[
 (r-A(r)\one)z=
       \frac{\lambda(r)-A(r)}2\,x+\mu(r)y
\]
by the eigenvector identity for the normalized row.
The first coefficient is integral by the common residue.
Hence $\mu(r)\bar y\in\F_2\bar A$ for every $r$.
It follows that $\bar y\in\F_2\bar A$.
Indeed this is immediate if some $\mu(r)$ is odd.
If all are even, multiplication of the character row
by $(1+\sqrt2)^{-(m-1)/2}$ gives the same conclusion
since $\lambda\equiv A\bmod2$.

\paragraph{The inner product.}
The vectors $y$ and $x-y$ are orthogonal, both of
squared norm $k_H/2\equiv4\bmod8$. On $S$ one has all
entries even and the other all entries odd. Change
column signs on $S$ to make $A$ positive there.
Each restriction then sums to zero, so their inner
product on $S$ is divisible by four. Moreover
twice each restricted squared norm is divisible by
eight. Thus \eqref{eq:silverlastnorm} makes both
entries at $c$ congruent to two modulo four. Polarizing
that identity now gives
\[
  0=\langle y,x-y\rangle
    =2\langle y_S,(x-y)_S\rangle+y_c(x-y)_c
    \equiv4\pmod8 ,
\]
a contradiction. The classification with a positive
conjugate and the four realizations in
Theorems~\ref{thm:silverpair},
\ref{thm:silverthird} and~\ref{thm:silverfourth}
give the assertion.
\end{proof}
\section{Small signed dimension mass at five}
\label{sec:goldsignlow}

Suppose the ordinary ring is simple and commutative
of rank eight, with $K=\Q(\sqrt5)$, and the category
has no spherical structure. Keep the notation of
Sections~\ref{sec:signedfive} and~\ref{sec:signed12one}.
In particular $u=\phi^2$, $B_i=1,5$ at even and
odd index respectively, $M_i=C_i(T_i-2)$.
An active index is one not divisible by three.
Write $X$ for the forgotten ordinary Perron label.
By Proposition~\ref{prop:signedscalar} both orders
are commutative and all static lengths are at least
four. The argument with $X$ in its proof gives
a supplementary signed index at least two. Thus
$n\ge3$, $s\le1/2$ and $t\le s/2$.

\begin{proposition}\label{prop:goldsignlow}
If $J,J'$ is the only supplementary signed pair
of irrational codegrees, then $t>1/3000000$.
\end{proposition}

\begin{proof}
Use $j\ge2$ for its index, $l=k/k_J$ and write
\[
 x=t+w_J=1-\sum_{\nu=1}^4 1/f_\nu=N/R,\quad
 U=q C_n,\qquad A=C_e+lC_j=kx .
\]
Here $N/R$ is reduced. As in
Section~\ref{sec:silveronelow},
\[
               x>s,\qquad l\mid R C_e.
\]
The first inequality uses positivity at $J,J'$
and the mean at least one of the evaluations of
$X$ on each static orbit. The second follows
from $l\mid k$.

\paragraph{The signed positions.}
Suppose $t\le t_*=1/3000000$. Use
$H=4(3t_*+\sqrt{7t_*})<.0062$ and let
$b_\nu$ be the half-trace of the indicator
evaluation at $f_\nu$. By the argument for
\eqref{eq:12singdef},
\[
 D_0=2\sum_\nu\big((b_\nu+2)/f_\nu-1/2\big)^2,
 \qquad D_0+(Q_J+2w_J-1)^2\le 4h\le H ,
\]
where $h=2t+Q_E$. Odd lengths with $b_\nu=1$
are impossible. At even length the evaluation
has square zero modulo two by pairing dual
positions, so belongs to $2\mathcal O_K$ by
inertness. Thus $b_\nu$ is integral, and odd
only at a repeated multiple of five by the
different. We have $4\le f_\nu\le52$ and
$0\le b_\nu\le\sqrt{8f_\nu}$ by the defect and
Parseval.

Put
\[
 r=1-\sum b_\nu/f_\nu,\quad p=8-\sum b_\nu^2/f_\nu,
 \qquad v=2(Rt_*)^2/(x-t_*),\quad
 \eta=2\sqrt{(t_*+v)p}.
\]
We have $1/J\le v$, since $Rk_J t$ is a positive
integer and $2J\ge w_J k_J^2$. Thus
$|\epsilon_J-r|\le\eta$ by Parseval. As in
Section~\ref{sec:signed12one} use
\begin{gather*}
 D_0\le H,\qquad r^2\le px,\qquad
 2\sum b_\nu^2/f_\nu^2+r^2/2\le1,\qquad
 |r+2x-1|\le\sqrt{H-D_0}+H/4,\\
 x-t_*-2v\le1/\sqrt5,\qquad r-\eta\le1/\sqrt5,\\
     8O+(2x+r-2t_*-4v-\eta)_+^2\le9/5 .
\end{gather*}
The last three inequalities follow from
\eqref{eq:sfivetest}--\eqref{eq:sfiveplus},
which apply also with static positions, using
just the coordinates of the indicated pairs.
In the determinant test require $B_e B_j\prod f_\nu$
times the absolute static discriminant to be
square. At a repeated length $f$ allow a quadratic
field with absolute discriminant dividing $2f$
and at most $f$. A cubic has square discriminant.
Omit the test at four equal lengths.

There are eight records, as checked in
\rankfile{checks/goldsignlow.py}{\nolinkurl{checks/goldsignlow.py}}. They give
\[
  \min f_\nu=4,\quad x\ge3/10,\quad R\le80,\quad
  N\le31,\quad O<.101 .
\]
All static lengths have prime factors at most five.
The four forces $e$ inactive by the principal
central congruence on $W$, as in
Section~\ref{sec:signedfive}. A single active $J$
would give $Q_J=w_J,\epsilon_J=-\delta_J$ by
\eqref{eq:sfiveactive}. Thus $y_J=1/J'$
and $J y_J^2>8$ by $1/J\le v$.
Consequently $j$ and all ordinary indices are
inactive by dyadic transfer.

\paragraph{The ordinary positions.}
All ordinary static lengths are even and those
prime to three equal eight by
\eqref{eq:threeuniform}. We show how to group
the sixes with other static rows so that each
group has mass at most its size divided by eight.
At three a six is either rational or in a pair
over $\Q(\sqrt{-3})$ by the field argument in
Section~\ref{sec:signed12one}. In either case
the conductor on the local factor is its maximal
ideal, by the different. This also gives maximal
projection, since the residue field is $\mathbb F_3$.
Hence there is just one partner, with maximal
projection and the same residue field, by
Proposition~\ref{li:conductor}. It is static by
inertness of three in $K$.

Let $b=1,2$ be the size of the six-factor and
$a$ the degree of the partner of length $g$.
Then $6\mid g$ and
\[
   \frac8{b+a}
       \left(\frac b{24}+a(1/g-1/8)\right)^2
                   \le h < .00155 .
\]
Thus $g\ne6$. At $g\ge12$ we must have $a\le b$,
since already $(a-b)^2/(72(a+b))$ is too
large for $a>b$. When $a=b$ we have $g=12$.
For $b=2,a=1$ the partner is a $\Q_3$-axis with
$3\Vert g$ by its conductor. The bound gives
$24\le g\le96$ and the total mass is at most
$3/8$. This proves the grouping assertion.

If there are $m\ge2$ ordinary moving pairs,
then $n\ge6$ and
\[
              O\ge\frac{(m/4)^2}{81/80+5(m-1)/4}
                           >.101 .
\]
Thus there is only the dimension pair,
$s\ge1/4$ and $1+u^n>q C_n=ks\ge750000$ by
$a_0=q^2B_e/B_n<u^{n-e}$. In particular
$n\ge15$ and $s<.32$. Any ungrouped length
besides eight is twelve. Indeed a length at
least eighteen would give mass at most
$5/8+1/18$ on the six static positions, and
at eighteen this gives $s\ge23/72$.
Here one can use the sharper
$s<.318$ from $O<.101$ and $n\ge15$.

\paragraph{Primitive primes.}
Let $a$ count the triples $(6,6,6d_i)$ and $b$
the ungrouped twelves. Since $(6,12)$ has the mass
of $(8,8)$, we have
\[
 24s=6+b+\sum_{i=1}^a(1-4/d_i),\quad
 3a+b\le6,\quad 4\le d_i\le16,\quad 3\nmid d_i .
\]
With $s<.32$ this gives $47$ possible masses.
Write $P(i)$
for the part of $C_i$ at primes where $u$ has
order $2i$. At $i\ge15$ it has a prime divisor
at least $2i-1$. Indeed apply
\cite[Theorem~1]{Yabuta} at Fibonacci index $i$
for odd $i$ and $2i$ for even $i$. At the resulting
prime $-u$ has order that index, so $u$ has
order $2i$ and the prime divides $C_i$.

If $e\ne j$, interpolation in $W$ gives
$P(n)\mid\operatorname{num}(s)$. Indeed any
such prime dividing $k_D$ would divide $k$.
In the signed unit coefficient isolate the
position $u^e$ from $u^{-e},u^j,u^{-j}$
by the product of the corresponding linear
factors as in Lemma~\ref{lem:vanprimitive}.
At $e=0$ isolate both positions together,
of mass $2/k$. The static denominators are
prime to this prime. The result is impossible
by integrality.

Take a prime $p\mid P(n)$. The order $2n$ divides
\[
 M(p)=
 \begin{cases}
 (p-1)/2 & p\equiv\pm1\pmod5,\\
 p+1 & p\equiv\pm2\pmod5 ,
 \end{cases}
\]
since $u=\phi^2$ is a square at a split prime and
has norm one at an inert prime. Among the prime
factors $p\ge29$ of the $47$ numerators, only $47$
has $6\mid M(p)$ and $M(p)\ge30$. But
$u^4+u^{-4}=47$, so $u^8=-1$ at this prime.
This contradicts $3\mid n$.

If $e=j$, then
\[
       l=x/t-1,\qquad C_e\ge l/R>11000,\qquad
       C_n\le s(1+R C_e) C_e/x<90 C_e^2 .
\]
Thus $e\ge21$ by inactivity and $n<3e$ by
$C_h=\phi^h(1+u^{-h})/\sqrt{B_h}$.
A primitive prime at $2e$ exceeds $N$ and
divides $k$ by $Nk=R(1+l)C_e$. By equality
of prime supports it divides $k_D$, hence
$C_n$ since all ordinary static lengths have
prime factors at most thirteen. This contradicts
$e<n<3e$, completing the proof.
\end{proof}
\section{A norm test at discriminant five}
\label{sec:goldsignone}

\begin{theorem}\label{thm:goldsignone}
Under the hypotheses of Section~\ref{sec:goldsignlow}
there are at least two supplementary signed pairs
of irrational codegrees.
\end{theorem}
\begin{proof}
Continue with the notation for a single pair.
The final test uses only the two integral classes
$X$ and $X^\sigma$ of Lemma~\ref{lem:fourmate}.
We first bound the possible static denominators
of their difference.

\paragraph{Mass bounds.}
We have
\begin{equation}\label{eq:goldsignx}
        1/20\le x\le.65,\qquad m=l^2B_e/B_j>1 .
\end{equation}
The lower bound follows from the four lengths
at least four. At $m=1$ we have $B_e=B_j$ and
$l=1$. At even gap from $n$ the ratios $t/s,w_J/s$
would both be at most $1/2$ by comparing with
index $n-2$. At odd gap use the same comparison
at $n-1$ with $a=q^2B_e/B_n\ge5$. In detail the
bound is
\[
        \frac{\sqrt{T_{n-1}+2}}{\sqrt{5(T_n+2)}}
                                <1/2 .
\]
This contradicts $x>s$.

If $k_J$ is odd there is a matching ordinary pair,
and
\[
            (T_j-1)w_J\le8
\]
by $y_J=1/J'$ and Parseval. Thus $(2,5)$ is
impossible by $O\le1/5$. The same applies to
$(4,15),(5,11)$. At the indices $2$ to $6$ use
$5\mid k_J$ at even index and
$\rho_j w_J^2\le1/5$. At larger index use
$\rho_j\ge\rho_7$. This gives
\[
      w_J\le .449
       \quad\text{except at }(3,4),(6,40)
          \text{ of masses }1/2,\ 9/20 .
\]
Both exceptions exhaust the signed energy, giving
$e=0$. At $n=3$ use $w_J\le.3$. At $n\ge4$
we have $s\le7/15$, $t/s\le3/7$ by the gap
estimate in Proposition~\ref{prop:signedscalar},
using $n-2$ at even gap and $a\ge5$ at odd gap.
At $e=0$ even $t/s\le2/7$. This proves
\eqref{eq:goldsignx}.

\paragraph{Nonrational static evaluations.}
If all four evaluations of $X$ are rational set
$L=1$. Otherwise take $L$ the largest length
at a nonrational evaluation. It occurs at least
twice and is divisible by five by the different.
Any other such pair must have length dividing
$L$, since lengths at least ten and fifteen
would give $x\ge2/3$. Also
\begin{equation}\label{eq:goldsignsupp}
         L>1\quad\Longrightarrow\quad
         x\ge1/2-2/L,\qquad U+k/L<A .
\end{equation}
Indeed the trace of a nonrational totally positive
integer of $K$ is at least three.

We claim
\begin{equation}\label{eq:goldsignL}
 L<400,\qquad
 t>1/2000\ \text{ if } L\ge40,\qquad
 t>1/40000\ \text{ if } L\ge15\ \text{ is odd}.
\end{equation}
First suppose $L\ge40$ and $t\le1/2000$. We
have $x\ge.45$, so only the two exceptional
pairs above are possible. A four is necessary,
since otherwise $x\ge.55$. For the other length
$g$ we have $x=3/4-1/g-2/L$. At $g=4$ this
is $.45$ or at least $.455$ and less than $1/2$.
At $g\ge5$ it is $1/2$ or at least $.505$.
Neither works. The assertion for odd $L$ follows
from the contribution $2(1/2-3/L)^2$ to the
defect in Section~\ref{sec:goldsignlow}.

Suppose now $L\ge400$. Then $k\ge400$, $x\ge.495$.
If $e\le5$ we have $t\le7/400$. The only possible
pair is $(3,4)$ with $e=0$. We would have
$1/2<x\le.505$, whereas two fours give less
than $1/2$ and otherwise $x\ge.545$.
For $e\ge6$ use $t/s\le.384$ by the gap
at least two, $s<.448$ and
\[
                 \rho_e t^2+\rho_j w_J^2\le1/5 .
\]
If there is no four, then $x\ge.595$, requiring
$w_J>.422$. Thus $j\ge7$ by the same short list
as above, using $e>0$. But even
$t+\sqrt{(1/5-\rho_6 t^2)/\rho_7}<.59$
for $t\le.173$.

In the presence of a four, $e$ is inactive.
As $w_J>.32$, an active $J$ would give
$(T_j-1)w_J\le8$ as before by
\eqref{eq:sfiveactive}. Thus only index two
could be active, contrary to its mass bound.
Hence $n,e,j$ are all inactive. We have
$t/s\le.106$ by $n-e\ge3$, using $a\ge5$
at gap three and $e\ge6$. This gives
$t<.0475$, so $w_J>.4475$ and $j\ge9$.
Now $1/\sqrt{5\rho_9}<.4475$, a contradiction.
This proves \eqref{eq:goldsignL}.

\paragraph{The finite calculation.}
We specify the details of \rankfile{checks/goldsignone.py}{\nolinkurl{checks/goldsignone.py}}.
Use $t>1/T_*$ with $T_*=3000000$ by
Proposition~\ref{prop:goldsignlow}, decreased
as in \eqref{eq:goldsignL}. As in
Section~\ref{sec:signed12one} we have
\[
 \begin{gathered}
 a=q^2B_e/B_n,\quad a^2+1<a T_{n-e},\quad
 d=a(T_{n-e}-2)<T_*^2,\quad a<T_*,\\
 g_*=\gcd\big(d/B_e,\sqrt{d(T_e-2)/B_e},M_e\big),
 \quad l\mid\gcd(Lg_*,M_e),\\
 k\mid\gcd\big(Lg_*(T_e-T_j),4Ld^2(m-1)/B_e,
                            M_e+lM_j\big),\\
            2U\le k<T_* C_e,\qquad k\le4L^3 d^4 .
 \end{gathered}
\]
Indeed $\alpha'<2s/t$ and $\alpha<1$.
List the gap, parity of $e$, $q$, $e$, $j$,
then the divisors $l,k$ as indicated. Impose
\eqref{eq:goldsignx}--\eqref{eq:goldsignsupp}
and the individual energy bounds in both orders.
Require the different divisibilities and prime
support tests of Section~\ref{sec:signed12four}.
A lone active pair has dyadically integral mass
and hence odd multiplier, since $C_i$ is odd at
an active index. Consequently it cannot be $E$.
For two active pairs $x$ is dyadically integral.
Without active pairs also $n$ is inactive.

Fill the four static positions by divisors of
$k$, setting aside two copies of $L$ if $L>1$.
Use the determinant test of
Section~\ref{sec:goldsignlow} and require
\[
  2\sum_{f\ {\rm odd}}(1/2-3/f)^2+
  2\sum_{f\ {\rm even}}
             (1/2-2/f-\sqrt{8/f})_+^2
       \le4h_0,\qquad h_0=3t+\sqrt{7t(1-t)} .
\]
In particular $f\le400$ at $t<1/2000$.
Any static power of two in either order requires
$e$ inactive. This gives $114$ signed lists
counting the data $n,q,L$.

For the ordinary list use the join of
Section~\ref{sec:signed12four}. Impose also
$O\le1/5$, the ordinary exclusions at $(1,2)$
and twice $(1,3)$ of Section~\ref{sec:golden},
matching odd positions, and equal counts and
total masses of active pairs. With $g$ denoting
the ordinary static lengths, use
\[
  \begin{split}
  8\sum_{3\nmid g}(1/g-1/8)^2+
  16\sum_{3\nmid k_F}(w_F/2-1/8)^2 &\le h_0,\\
  3\left(\sum_g2/g^2+\sum_F w_F^2\right)-1+t&\le h_0 .
  \end{split}
\]
Here $F$ runs over ordinary moving pairs.
These follow from \eqref{eq:threeuniform}
at isolated positions and Proposition~\ref{li:constant}.
There are $38$ signed lists with an ordinary
choice.

\paragraph{The two unit coefficients.}
Write $\beta$ for the value of $X$ at $J$.
Then $b=\Tr(\beta/P_j)$ is a positive integer
since $P_j$ divides the different. Thus
$A\ge U+l$, with an additional charge $k/L$
if $L>1$. This leaves ten lists. They all have
\[
   (n,e,j,k_J)=(6,0,3,4),\qquad
   0\le u_0=A-U-l<l .
\]
So $b=1$ and $N(\beta)=1$. Indeed
$\beta/\phi^3=v+\phi$ with $v\in\Z$ and
$(2v+1)^2<5$ by total positivity of $\beta$.
Use $r_\nu$ for the static evaluations of $X$.
Now
\begin{align*}
 u_0&=\sum_\nu(k/f_\nu)(r_\nu-1),\\
 k(\tau_T(XX^\sigma)-1)
    &=2(q^2-1)+\sum_\nu(k/f_\nu)(N(r_\nu)-1).
\end{align*}
Here $N$ denotes field norm, including the square
on rational entries. The second equality uses
$N(\alpha)=q^2$. In the first equality try
positive integers $r_\nu$ and, when $L>1$,
a conjugate pair $(b_0\pm v\sqrt5)/2$ at $L$
with $b_0>0$, $b_0\equiv v\bmod2$ and
$0<5v^2<b_0^2$. None of the ten lists with
$L>1$ permits a second nonrational pair.
For clarity, the ten lists have
$(k,u_0)=(80,4),(120,14),(360,38),(720,74)$ with
multiplicities $6,1,1,2$, respectively. At $360$ and
$720$ there is no solution of the first equality.
Indeed $38$ is not a nonnegative combination of
$60,60,40,18$, and neither $(180,120,48,10)$ nor $(180,90,80,8)$
admits a nonnegative integer combination equal to $74$.
The possible values of the right side of the
second equality are
\[
 \begin{array}{c|l}
 k&\text{values}\\\hline
 80&6,12,16,18,24\\
 120&32,72
 \end{array}
\]
and there are no other possibilities. This
contradicts the integrality of $XX^\sigma$.
\end{proof}
\section{An active pair of multiplier two}
\label{sec:goldsignfour}

Continue in the nonspherical setting of
Section~\ref{sec:goldsignlow}. Use
\[
                 d_F=\sqrt5\,\delta_F,\qquad
                 b_F=\sqrt5\,\epsilon_F
\]
as in Section~\ref{sec:golden}. The following
restriction uses a single block at two, including
the distribution of its mass between the two
conjugate residues.

\begin{lemma}\label{lem:goldsignpartner}
Suppose the signed pair $I=(1,2)$ occurs. In its
geometric dyadic block the only other position is
from one of the following pairs:
\[
                        (1,10),\quad(2,30),\quad(2,50).
\]
\end{lemma}
\begin{proof}
The pair is unrepeated since $w_I=1/2$. It has
$Q_I=\epsilon_I=0$. Indeed the two squared
lengths two in \eqref{eq:goldgram} give
$Q_I=0,1$ as in Lemma~\ref{lem:fourlarge}.
At one, the sum projection is saturated and
$V$ sends the sum of the two signed vacuum
labels to the sum of the labels of $I,I'$.
Apply $S$ and read the vacuum coordinate.
Since $S V=S^2 T^2 S$, we get $t=w_I$,
impossible. At zero the same parity calculation
gives $\epsilon_I=0$.

After unramified extension at two the $I$-axis
has conductor the maximal ideal, as $2\Vert k_I$.
Thus its block has just one further field factor
by Proposition~\ref{li:conductor}. The block is exchanged
with its conjugate since the $W$-value is
nonrational in residue. The other factor is
totally ramified of degree $m=1,2$ by abelian
inertia and rank. All its positions have one
codegree, since the codegrees belong to $K$,
unramified at two. This is one side of an
active pair $F=(i,k_F)$, with multiplicity at
least $m$. Use the mean on these $m$ positions.
By Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, with $\xi_i=1,-1$
at $i=1,2$ modulo three, we have
\[
              Q_F=w_F+1/(2m),\qquad
              b_F=-d_F-\xi_i/(2m).
\]
Indeed inverse Frobenius exchanges the two
reciprocal weights. The block identity reads
$m y_F=m/F'+1/I'$ for $\xi_i=1$ and
$m y_F=m/F'+1/I$ for $\xi_i=-1$. In particular
$y_F\ge(1-1/\sqrt5)/(4m)$, so $F<420m$ by
$m F y_F^2\le8$.

Here is the full short calculation. Take
$F<420m$ of active index with $m w_F<1/2$,
$2\Vert k_F$ at $m=1$ and $4\mid k_F$ at
$m=2$. Indeed the conductor on the partner is
the maximal ideal, and in degree two the
different exponent is at least two, whereas
the codegree valuation in uniformizer units
is even. Use
\[
 m d_F^2<3/4,\qquad m b_F^2\le1,\qquad
 m\Tr(F y_F^2)\le8 .
\]
The first inequality is strict since neither
$3/4$ nor $3/8$ is a rational square.
Only the three squared sums are needed, with
no assumption on the global degree of any
individual row over $K$.
At $m=2$ the factor already uses the two
available supplementary pairs besides $I$.
It cannot include a dimension position since
the dimension field is unramified. The short
list at $m=2$ gives $w_F\le3/20$ by
\rankfile{checks/goldsignfour.py}{\nolinkurl{checks/goldsignfour.py}}. Thus
$t=1/2-2w_F\ge1/5$. The dimension pair must
be inactive since otherwise it alone is left
over the two active residues, impossible at
even multiplier. For inactive $e$ we have
$t<1/5$. At zero use $q C_n\ge7$, at $e=3$
use $t/s\le2/5$ with $s<1/2$, and at $e\ge6$
use $t/s\le.384$.

At $m=1$ the calculation gives the three
pairs in the statement and $(1,6),(2,10)$.
For the latter two, read the same block in
the ordinary order. There are two positions,
both active by $W$. Write $w_a,w_b$ for
their pair masses, allowing a repeated pair,
and put $\lambda_i=\xi_i\sqrt{5\rho_i}$.
By matching the block and its conjugate we get
\[
 (w_a+w_b,\lambda_a w_a+\lambda_b w_b)
        =(2/3,2/3)\quad\text{or}\quad(4/5,0)
\]
respectively. The positive $\lambda$'s start
at one and the negative ones have absolute
value at least $5/3$. Thus opposite signs
are required, since in the first case two
positive terms would require index one twice,
of mass at most $1/4$ each. Here an odd
multiplier is impossible in a block of size
two by dyadic isolation.

For the first equality the positive term has
mass $v\ge(2/3+10/9)/(\sqrt5+5/3)>.455$,
so index at least four. Hence
\[
          O\ge(45/49)v^2+(5/9)(2/3-v)^2>1/5 .
\]
For the second equality index one would leave
at least $.55$ for the negative term, impossible
by the weighted equality. Thus
$O\ge(4/5)^2/(49/45+9/5)>1/5$. This proves
the lemma.
\end{proof}

\begin{proposition}\label{prop:goldsignfour}
With three supplementary signed pairs we have
$t>1/10000$.
\end{proposition}

\begin{proof}
Suppose $t\le t_*=1/10000$ and put
$h_*=3t_*+\sqrt{7t_*}$. For each supplementary
pair $F$ we have
\[
       (2w_F+Q_F-1)^2\le 4h_* .
\]
Thus $w_F>1/25$ by $Q_F\le\sqrt{8w_F}$.
At least one of these pairs has index one.
Indeed with none, three pairs of index two have
total mass at most $.9$, and otherwise
$(1-t)^2/(18/5+5/4)>1/5$. The mass at two
is at most $.3$ by the different and the
exclusion of $(2,5)$.

Let $I=(1,k_I)$ have the largest mass among
the pairs of index one. Use $L,J$ for the other
two in increasing order of larger member.
We claim $L<600$. Otherwise for $k_I\ge3$
we have
\[
              \delta_L+\delta_J\ge2/3-t-4/600
                                   >\sqrt{2/5}.
\]
At $k_I=2$ we have $Q_I=0$ by the preceding
proof, so
\[
  \epsilon_L+\epsilon_J
      \ge1-\sqrt{8t}-2\sqrt{16/600}>\sqrt{2/5}.
\]
Both contradict the difference bounds.

Write $w=w_I$, $v=w_L$, $y=t+w_J=1-w-v$ and
$R=\operatorname{den}(y)$. Since $k_I<25$
and $k_L<600/(1+u)$, $R<4000$ and $J$ cannot
repeat either of these pairs by the denominator
of $t$. Also $k\ge10000$ excludes $E$ there.
As in Proposition~\ref{prop:goldsignlow},
$k_J\ge1/(Rt_*)$ and $1/J\le p_0$ where
$p_0=2(Rt_*)^2/(y-t_*)$.

Use \eqref{eq:goldgram} on $I,L$, with
multiplicity two if they coincide. In the
notation of \eqref{eq:sfivetest} set
\[
  z=1-Q_I-Q_L,\qquad
  p=8-\Tr(I y_I^2)-\Tr(L y_L^2).
\]
The remaining tests in \rankfile{checks/goldsignfour.py}{\nolinkurl{checks/goldsignfour.py}}
are
\begin{align*}
 d_I^2+d_L^2+5(y-t_*-2p_0)_+^2&\le1,\\
 Q_I^2+Q_L^2+z^2/2\le1,\qquad z^2&\le py,\\
 (2w+Q_I-1)^2+(2v+Q_L-1)^2+
               (|2y+z-1|-h_*)_+^2&\le4h_*,\\
 \sum_{F=I,L}(a d_F+b_F)^2+
 5\big(|ay+z|-2\sqrt{(t_*+p_0)p}
                  -a(t_*+2p_0)\big)_+^2&\le(a+1)^2
                      \qquad(a=0,1,2).
\end{align*}
The last line drops the $E$-term and the
ordinary energy from \eqref{eq:sfiveplus},
using $|\epsilon_J-z|\le2\sqrt{(t_*+p_0)p}$.
At odd multiplier take the isolated values,
and discard twice $(1,3)$ by dyadic transfer
and Proposition~\ref{prop:shortthreeup}.
There are $14$ records. They have
\[
 I=(1,2),\qquad
 L\in\{(1,6),(1,8),(2,20),(3,10),(3,12),(3,14)\},
             \qquad R\le20 .
\]
Thus $k_J\ge500$ and none of the three
possibilities of Lemma~\ref{lem:goldsignpartner}
is present. This proves the proposition.
\end{proof}
\section{Three supplementary signed pairs at five}
\label{sec:goldsignfourend}

\begin{theorem}\label{thm:goldsignfourend}
Under the hypotheses of Section~\ref{sec:goldsignlow}
there are exactly two supplementary signed
pairs of irrational codegrees.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:goldsignone} suppose there
are three, denoted by $I,H,J$ in order of
increasing larger member. Use indices $i,h,j$
respectively. We have $t>1/10000$ by
Proposition~\ref{prop:goldsignfour}. We first
consider the range $k>100000$. Here $C_e>10$,
so $e\ge6$, $n\ge8$ and
\[
 E>500000,\qquad s<.448,\qquad
       t\le.384s<.173,\qquad O\ge.998s^2 .
\]
Use the gap estimate and $E>k B_e C_e/2$.
Each supplementary mass is at most $.449$
except at $(1,2)$, by the proof of
\eqref{eq:goldsignx} and the contributions of
the other pairs. Also $I<61$ since
$1-2/E-6/61>\sqrt{4/5}$.

\paragraph{An equal norm.}
Write $y=t+w_J$. Suppose $N(J)=N(E)$, so
$k_J=k$ and $B_e=B_j$. Then
$w_J\le.384s$ by the same comparison with
$n-2,n-1$ as in Section~\ref{sec:goldsignone}.
Thus $y\le.768s\le.768\sqrt{(1/5)/.998}<.344$, giving
\[
 w_I+w_H>.656,\qquad
 \rho_i w_I^2+\rho_h w_H^2+(y-.000024)_+^2/2\le1/5 .
\]
Here $J>100000$ and the final term uses the
two remaining differences. At least one of
$i,h$ exceeds one. Otherwise both pairs contribute
at least their mass on $X$, impossible since
$s>y$.

One of $i,h$ equals one. Indeed if both are
at least three, use $\rho_3=4/5$ on their sum.
If one equals two, its mass is at most $.3$ and
the other index must be at least three. The last
inequality then fails already for masses
$.3,.356$ and $y=.344$, where the lower bound
is smallest. Write $w$ for the mass at one.
If $w\le1/4$, the other mass exceeds $.406$,
so its index is at least four. Use $\rho_4=45/49$
and minimize in the same way at $w=1/4$,
$y=.344$ to get a contradiction.

At $w=1/2$ neither $E$ nor $J$ can be the
partner of Lemma~\ref{lem:goldsignpartner},
so $y\ge.4$. It remains to take $w=1/3$.
The ordinary order contains the same pair,
so $O\ge1/45+.998(y/.768)^2$. The other short
mass exceeds $.322$ and thus has index at least
three. At three it must be $1/3$ or $2/5$.
The first makes $O>1/5$ and the second transfers
as well by its odd scale, adding $16/125$ to
the lower bound, again impossible.

At index at least four,
\[
     1/45+(45/49)(2/3-y)^2+(y-.000024)_+^2/2
                         \le1/5
\]
gives $y>.27$. The sum $P$ of inverse larger
members outside $(1,3)$ is less than $.01$,
using $1/F=w_F/(1+u^{i_F})$ at this other
short mass. The plus coordinates $2\delta+\epsilon$
outside $(1,3)$ have sum at least
$2-4P-2\sqrt{22P/3}$ by Parseval, since
$(1,3)$ has $Q=1/3$, $\epsilon=-\delta$ and
cost $2/3$ there. Whenever this pair occurs
and $P<.01$, Cauchy and \eqref{eq:sfiveplus}
therefore give
\begin{equation}\label{eq:goldsignplusP}
  8O+1/45+(2-4P-2\sqrt{22P/3})^2/3\le9/5 .
\end{equation}
Here $O\ge1/45+.998(y/.768)^2$ with $y>.27$,
a contradiction. This excludes equal norms.

\paragraph{Bounding the second pair.}
Suppose $H>1000$. Then $I=(1,3)$. Indeed
$(1,2)$ would need a partner by
Lemma~\ref{lem:goldsignpartner}. At $i\ge2$
we would need
\[
             (t-.000004)^2+(1-t-.004)^2/(9/5+2)
                                  \le1/5 .
\]
At index one with mass at most $1/4$, use
\[
         (t-.000004)^2+1/80+(.75-t-.004)^2/2
                                 \le1/5
\]
by minimizing over that mass. Both inequalities
fail up to $t=.173$. Now
\[
     1/45+(t-.000004)^2+(2/3-t-.004)^2/2\le1/5
\]
gives $t>.076$. In \eqref{eq:goldsignplusP} take
$P=1/E+1/H+1/J<.002002$. Thus $O<.095$.
Since $O\ge1/45+.998s^2$ by the ordinary pair
$(1,3)$, we have $s<.271$ and $t<.105$.
Both $w_H,w_J$ exceed $1/5$. Otherwise minimize
the signed energy bound at $t=.105$ and smaller
mass $.2$, obtaining at least
\[
 1/45+(.105-.000004)^2+(.2-.002)^2+
                     (2/3-.105-.2-.002)^2>1/5 .
\]
Hence both masses are below $2/5$, since
$t>.076$. Both multipliers are even since
$(T_h-1)w_H>(Hw_H-3)w_H>8$ and likewise for $J$.

Finally if $H\ge20000$ then $P<.000102$.
By \eqref{eq:goldsignplusP} we get $O<.065$,
$s<.208$ and $t<.08$. But the inequality giving
$t>.076$ now holds with $.004$ replaced by
$.0002$, and it fails even at $t=.08$.

\paragraph{Large multipliers.}
Here and below the arithmetic is given in
\rankfile{checks/goldsignfourend.py}{\nolinkurl{checks/goldsignfourend.py}}. For $H\le1000$
use $I<61$ and the bounds on individual short
pairs just given. Require $(T_a-1)w_F\le8$
at odd multiplier of index $a$, and discard
two copies of $(1,3)$. If $I=(1,2)$ require
$H\le50P_2$ by Lemma~\ref{lem:goldsignpartner}.
Put $y=1-w_I-w_H$ and require
\[
 \begin{gathered}
 1/10000<y\le.65,\qquad
 \delta_I^2+\delta_H^2+
        (t-.000004)^2+(y-t-2/H)_+^2\le1/5 .
 \end{gathered}
\]
Here $J\ge H$ and $w_J\le.449$ since $(1,2)$
is the smallest possible pair. Minimize the
quadratic on $[1/10000,\min(.173,y)]$, rounding
$1/H$ upwards as in Section~\ref{sec:golden}.
Of the $127$ choices, $35$ remain possible on
restricting to $t\le1/100$. For $H>1000$ take
$I=(1,3)$, $H<20000$, $1/5<w_H<2/5$ and $k_H$
even. This gives $47$ choices, namely $3,16,12,16$
at $h=6,7,8,9$ respectively.

For each list take $L=\operatorname{lcm}(k_I,k_H)$
and $y=N/R$ reduced. Use the two-pair calculation
of Section~\ref{sec:signed12four} with
$T_*=100,10000,14$ respectively on the $92,35,47$
lists. In particular with $l=k/k_J$ and
$m=l^2B_e/B_j>1$ we have
\[
 \begin{gathered}
  d<T_*^2,\quad C_n\le k\le4L^3d^4,\quad
  l\mid\gcd(Lg_*,R C_e),\quad Nk=R(C_e+l C_j),\\
  k\mid\gcd\big(Lg_*(T_e-T_j),4Ld^2(m-1)/B_e,
                                      L(M_e+lM_j)\big).
 \end{gathered}
\]
Use $e,i,h,j<n$, $q C_n\le k/2$ and the
prime support and scale tests as before.
At $k>100000$ require the signed energy bound
and the four integral moments
\begin{equation}\label{eq:goldsignmom}
               \sum_{F} M_{i_F} T_{i_F}^a/k_F\in\Z
                                    \quad(0\le a\le3)
\end{equation}
of $W+W^{-1}$, using its difference from two
as a factor. There are no solutions.

\paragraph{Small multipliers.}
At even $k\le100000$ use the dimension parameters
just as above with $t\le1/4$ and $n-e\ge2$.
We can assume $I\le80$ when $k>80$, since
otherwise the four differences sum to more than
$.9$. For the supplementary pairs take indices
below $n$ and multipliers dividing $k$ with
$F\mid E$, the different test, and again
$(T_a-1)w_F\le8$ at odd multiplier. Require
$\max(i,h,j)\ge2$, the signed energy, the sum
of masses and \eqref{eq:goldsignmom}. For each
choice of two supplementary pairs the other
is sought by its mass and first moment modulo
one. This gives $4222$ signed lists counting
$n,q$.

For each supplementary pair use in turn the
two-pair congruences with $L$ the least common
multiple of the other two multipliers, now
allowing $m=1$. Also discard twice $(1,3)$ and
require the four indices to have even sum when
the supplementary pairs are distinct, by the
determinant as in Section~\ref{sec:signed12four}.
This leaves $853$ lists. Impose
Lemma~\ref{lem:goldsignpartner}, dyadic integrality
of the active mass and
\[
 q C_n+\sum_{F=I,H,J} k/k_F\le k,\qquad
 \sum_{k_F\ {\rm odd}}(T_{i_F}-1)w_F\le8,\qquad
 \delta_D^2+\sum_{k_F\ {\rm odd}}\delta_F^2\le1/5 .
\]
These follow from the positive traces
$\Tr(\chi_F(X)/P_{i_F})$, Parseval and transfer.
There are $24$ lists. For each use the ordinary
tests of Section~\ref{sec:goldsignone}, matching
also $\sum\xi_{i_F}d_F$ on the active pairs
by equality of masses at each residue of $W$.
None admits an ordinary list. This completes
the proof.
\end{proof}
\section{Two supplementary signed pairs at five}
\label{sec:goldsigntiny}

Under the hypotheses of Section~\ref{sec:goldsignlow},
Theorem~\ref{thm:goldsignfourend} gives two
supplementary signed pairs. Write $E,I,J$ for the
three signed pairs, of indices $e,i,j$, and $f\le g$
for the two static codegrees.
We allow $e=0$ and $I=J$. The supplementary
indices are positive with $\max(i,j)\ge2$.
We write
\[
 x=t+w_I+w_J=1-1/f-1/g,\quad
 z=1-a/f-b/g,\qquad p=8-a^2/f-b^2/g
\]
where $a,b$ are the half-traces of the static
indicator evaluations. The product $fg$ is a
square or five times a square, by the determinant
when $f<g$. This includes a quartic factor on
two repeated pairs as in Section~\ref{sec:signedgold}.

\begin{proposition}\label{prop:goldsigntiny}
In these circumstances $t>1/1200000$.
\end{proposition}
\begin{proof}
Suppose $t\le t_*=1/1200000$ and put
$h_*=3t_*+\sqrt{7t_*}<.00245$.
As in Section~\ref{sec:goldsignlow} both static
lengths are even and at most $52$. The half-traces
are even integers, allowing also a common integral
mean at equal multiples of five. Use
\[
 \begin{gathered}
 R=4h_*-2((a+2)/f-1/2)^2-2((b+2)/g-1/2)^2\ge0,\\
 z^2\le px,\qquad z^2/3+2(a^2/f^2+b^2/g^2)\le1,
       \qquad |2x+z-2|\le\sqrt{2R}+h_* .
 \end{gathered}
\]
These are the unit and sum projections, Parseval
and the defect bound of Section~\ref{sec:silvertwotiny}.
The $19$ records in \rankfile{checks/goldsigntiny.py}{\nolinkurl{checks/goldsigntiny.py}}
give $I\le600$ after taking $I\le J$.
Indeed otherwise
\[
      x-t_*-4/600\le\sqrt{2/5},\qquad
      z-\sqrt{p(t_*+8/600)}\le\sqrt{2/5}
\]
by summing $\delta_I,\delta_J$ and
$\epsilon_I,\epsilon_J$ respectively, and no
record passes both tests.

\paragraph{The short calculation.}
Each supplementary mass exceeds $1/25$ as in
Proposition~\ref{prop:goldsignfour}. Use
\[
   y=x-w_I=N/R_0,\qquad
   v=\min\{1/I,\,2(R_0t_*)^2/(y-t_*)\}.
\]
The fraction is reduced, and the short range
has $y>t_*$ whenever $y>0$ and excludes
$0<x-2w_I\le t_*$, so $I$ cannot repeat.
In particular $1/J\le v$ by
$k/k_J\mid R_0 C_e$. Use \eqref{eq:goldgram}
on $I$, with $\pi_I=\Tr(I y_I^2)$, and require
\begin{gather*}
 d_I^2+5(y-t_*-2v)_+^2\le1,\quad
 R_1=R-(Q_I+2w_I-1)^2\ge0,\\
 |z-Q_I+2y-1|\le\sqrt{R_1}+h_*,
             \qquad(z-Q_I)^2\le y(p-\pi_I),\\
 10c^2 O+(c d_I+b_I)^2+
   5\left(|cy+z-Q_I|-c(t_*+2v)
            -\sqrt{(t_*+4v)(p-\pi_I)}\right)_+^2
                                    \le(c+1)^2.
\end{gather*}
Use $c=0,1,2$ in the last line. These follow
as in Proposition~\ref{prop:goldsignfour}.
Here we used
$|\epsilon_J-z+Q_I|\le |Q_E|+2|y_J|$.

The $24$ records have $y\ge3/10$, $R_0\le72$,
so $k_J>16000$ and $(1,2)$ is impossible by
Lemma~\ref{lem:goldsignpartner}. Every remaining
record has a static power of two, forcing $e$
inactive. If $f=g=4$ then $a=b=0$ and both
supplementary indices are inactive. Indeed if
both were active the indicator sum on them would
be $1/2-t$, giving $Q_E=1/2+t$, impossible.
A lone active pair would have odd multiplier
and $Q_F=w_F$, excluding $J$ by Parseval and
excluding $I$ since its multiplier is even
on these records. The remaining lists are
\[
 \begin{array}{c|c|c}
  (f,g)&I&O\text{ less than}\\\hline
  (4,4)&(3,10),\ (3,12),\ (3,14)&.076\\
  (4,16),\ (4,20),\ (4,36),\ (8,8)&(1,3)&.098
 \end{array}
\]
and $R_0\le48$, $N\le17$. In the second
line $J$ is inactive too since $(1,3)$ is
isolated at two and $J$ cannot be the only
remaining active pair. In both lines
$C_j\ge(3/10-t_*)/(48t_*)>7400$ and hence
$j\ge21$. The ordinary dimension index is
inactive by transfer, since in the second line
the only active pair is already matched.
Thus $3\mid n$ and $n\ge24$.

\paragraph{Ordinary masses.}
The ordinary static lengths are even.
At three, group each six with static partners
as in Sections~\ref{sec:silvertwotiny}
and~\ref{sec:goldsignlow}. These arguments
apply since three is inert, $h<.00245$, and
the estimate for a companion of degree one
to an imaginary pair still gives $g\le96$.
All grouped masses are at most one eighth of
the number of positions, and lengths prime to
three equal eight by \eqref{eq:threeuniform}.

In the first line there can be only one
ordinary pair by the energy bound in
Section~\ref{sec:goldsignlow}. Hence the same
$47$ masses suffice. In the second line at
$m\ge2$ ordinary pairs,
\[
      O\ge1/45+
           \frac{(m/4-1/3)^2}{1.001+5(m-2)/4}.
\]
This forces $m=2$, $1/6\le s<.276$.
No ungrouped length exceeds $66$, since on
deleting it the remaining three static
positions still have mass at most $3/8$.
Enumerating the groups with ungrouped lengths
eight or multiples of six from twelve to
$66$ gives $\operatorname{num}(s)\le77$.

Now if $e\ne j$, the same interpolation as in
Proposition~\ref{prop:goldsignlow} requires
$P(n)\mid\operatorname{num}(s)$, since $fgk_I$
has no prime above seven. The first list is
already excluded there. For the second, the only
prime factors at least $47$ of the numerators are
$47,59,61,67$. Again only $47$ has $6\mid M(p)$
and $M(p)\ge48$, and the same contradiction applies.
If $e=j$, then
$C_e\ge(y/t-1)/R_0>7400$, so $e\ge21$ and
$C_n\le s(1+R_0 C_e)C_e/y<80 C_e^2$. As before,
a primitive prime at $2e$ divides $k$, hence
$k_D$ and $C_n$, contradicting $e<n<3e$.
\end{proof}
\section{The two fives at finite scale}
\label{sec:goldsign55}

\begin{proposition}\label{prop:goldsign55}
In Section~\ref{sec:goldsigntiny}, if $f=g=5$
then $k\le100000$.
\end{proposition}

\begin{proof}
Suppose $k>100000$. The two fives match in
the ordinary order at two and are isolated at
three. By \eqref{eq:threeuniform},
\[
               3t+\sqrt{7t(1-t)}\ge16(1/5-1/8)^2=.09 .
\]
Consequently $t>.001$ and $C_e>100$.

\paragraph{The local calculation.}
We apply the argument of Section~\ref{sec:signedfives},
giving the details needed to replace the uses
of a limit there. Its three-pair hypothesis holds
by Theorem~\ref{thm:goldsignfourend}. The two
local columns of \eqref{eq:5upbound} exclude
rational fives already at finite scale. In the
conjugate case we get $v_5(E)=1$, $e$ even and
hence $e\ge10$. The alternative $b_0=3$ in
that calculation gives $s=4/15$. This is impossible
even at finite scale since then $4\mid C_n$.
Indeed $C_n$ is odd at active indices and
$2\Vert C_n$ at inactive ones, by
$u^3\equiv1\bmod4$ and $1+u^n=C_nP_n$.

Thus $b_0=2$ and $\alpha\equiv1$ at five by
the same central congruence. A gap of two is
excluded. At an odd gap $\alpha'\ge\sqrt{5u^3}$
and otherwise $\alpha'\ge u^2$. Therefore
\[
       t\le (1+u^{-10})s/u^2<.066
\]
by $s<.448$. The principal block calculation
through \eqref{eq:5upsums} now applies unchanged.
In particular $i,j$ are odd, by the vanishing
of the two supplementary pairs on $\beta_T$
and the different at five.

\paragraph{Signed powers of the unit.}
Write
\[
 r_d=z((-u)^d)=\frac{(-u)^d-1}{(-u)^d+1}
              =\sqrt5\,F_d/L_d,\qquad y=5t .
\]
Here $F_d,L_d$ are the Fibonacci and Lucas
numbers and $.005<y<.33$. The first difference
in Section~\ref{sec:signedfives} is
$\Delta_0=y r_e$, strictly between zero and
$\sqrt5/3$. Thus $\Delta_1$ cannot vanish by
the primitive-coordinate comparison there.
Orient the exchanged pair so that $\Delta_1>0$.
Then $\Delta_1=(1-y)r_c$ for a positive integer
$c$. Indeed the ratio
$\epsilon_L q_L/(\epsilon_M q_M)=k_M/k_L$
has norm one and is a unit by the conjugate
vacuum characters. Both $k_L,k_M$ reduce to
three at five, so this ratio is a power of $-u$.

The same comparison gives positive integers $a,b$
with
\begin{equation}\label{eq:goldsignunits}
 r_a=y r_e+(1-y)r_c,\qquad
 -r_b=y r_e-(1-y)r_c,\qquad L_a,L_b\mid k/5 .
\end{equation}
In fact the two values on the right are $z$ of
powers of $-u$, and the first is positive,
hence at least $\sqrt5/3$. Their sum is less
than $.66$, so the second is negative.
For divisibility, at the primitive coordinates
giving these values the entries of $\beta_T$
are signs. Thus $1+(-u)^a$ divides $E/5$
by $E q_Y$ integral and $Z_Y=-1-k_Y$, allowing
also inversion. As $1+(-u)^a=(-\phi)^a L_a$
and $e$ is even this gives the assertion, and
likewise at $b$.

\paragraph{Excluding odd $a$.}
For positive even indices $r_d$ increases to
one from below, and for positive odd indices
it decreases to one from above. If $a$ is odd,
then $c$ is odd and $a\ge c+2$. In particular
\[
       0<r_a-1<u^{-2}(r_c-1),\qquad
       y<\frac{r_c-1}{1-r_e}
        =\frac{u^e+1}{u^c-1}<2y .
\]
The last inequalities use the first equation
of \eqref{eq:goldsignunits} and
$1-y-u^{-2}>1/2$. Thus $c>e$, $a\ge13$
and $r_a-1<.00001$. Since $r_e>.9998$ and
$r_a-r_b=2yr_e>.00999$, we get $b=2$ or $4$.
It follows that
\[
     \frac1{1+u^b}<y<\frac{1.01}{1+u^b},
          \qquad .86<u^{e-c+b}<2.03 .
\]
For the second bound use $1<(1+u^{-e})/
(1-u^{-c})<1.001$. This interval contains just
the zeroth power, whereas $e-c+b$ is odd.

\paragraph{Even $a$.}
Here $b$ is even, $b<a$, and again $b=2$ or $4$
since $1-r_b>.00999$. We claim $a\le e$.
Otherwise $a>10$ and a primitive prime of
$F_{2a}$ gives $u$ of order $2a$ by
\cite[Theorem~1]{Yabuta}. It divides $L_a$
and hence $k$. But $u^e$ is distinct there from
$1,u^{-e},u^{\pm i},u^{\pm j}$, using the
evenness of $e$ and oddness of $i,j$. This is
impossible by interpolation on $W$ in the signed
unit coefficient.

Thus $r_c\le r_a<1$, so $c$ is even.
If $c<a$ we would have
\[
 y=\frac{r_a-r_c}{r_e-r_c}\ge
                1-\frac{1+u^c}{1+u^{c+2}}>.8 .
\]
Hence $c=a=e$. Adding the two equations of
\eqref{eq:goldsignunits} and using
$F_e L_b-F_b L_e=2F_{e-b}$ gives
\[
               k/5=F_e L_e L_b/F_{e-b}.
\]
Since $L_e\mid k/5$, this implies
$F_{e-b}\mid F_e L_b$ and thus
$F_{e-b}\mid F_b L_b=F_{2b}$ by the Fibonacci
addition formula. For $e\ge10$ and $b=2,4$
the only remaining possibility is $e=12,b=4$.
It gives $k=77280$, a contradiction.
\end{proof}
\section{A bound on a supplementary pair at five}
\label{sec:goldsigntwolarge}

Suppose throughout this section that $k>10^5$
in Section~\ref{sec:goldsigntiny}. We give
finite versions of the arguments with three
large pairs, and with a positive four, in
Section~\ref{sec:signedgold}. The errors in
the indicator projections must be controlled
also when $t$ is small.

\begin{lemma}\label{lem:goldsignpositive}
Suppose $f=4$, $g=4,5,9$ or $16$. If a four
has positive indicator evaluation, then
\[
      \min(I,J)<240000,\qquad
      v_2(k_I), v_2(k_J)<v_2(k).
\]
\end{lemma}
\begin{proof}
The index $e$ is inactive. We have $t<.086$.
Indeed for $e\le 12$ use $C_e/k$ directly.
Otherwise $s<.448$ and $t/s<.1911$ by the
gap estimate in Section~\ref{sec:signedgold}.
The excluded gap of two with $q=1$ would
give $\alpha=u^{-1}$, with nonrational
residue at the rational evaluation of $X$
on the four.

The positive evaluation is two, on a rational
row. At two fours the other evaluation is
zero by the sum projection and its equality
case as in Section~\ref{sec:silveronelong},
since $t\ne1/2$. Thus the residues are
distinct by \eqref{eq:fourhalf}. For a single
four we have $v_2(g)\ne2$. In both cases
the square and parity arguments of
Section~\ref{sec:signedgold} apply verbatim,
including for repeated supplementary pairs.
The proof of Lemma~\ref{lem:silvercolumn}
applies at finite scale since $t+1/4<1/2$ and
\[
      Q_E+2t\le2/\sqrt5+t+2/E+2\sqrt{8/E}<1
\]
by \eqref{eq:sfiveplus} at $h=1$.
This gives the valuation conclusion.

For the two extra labels write $v_1,v_2$
for the signed entries of \eqref{eq:signedtrace}
in the vacuum row. As in
Section~\ref{sec:silveronelong}, their sum
is $1/2-t$ and $1/(4v_i)$ are algebraic
integers in $K$. They cannot both be rational
since their sum lies strictly between $3/8$
and $1/2$. Thus they are conjugate.
Put $r=1/(4v_1)$ and $m=N(r)$. Then
$4t=2-\Tr(r)/m$ gives $|m|\ge3$, and
$|m|\ge4$ by inertness of three. The
second projection of Lemma~\ref{lem:signedextra}
now gives
\[
       \frac15\ge H_T+(v_1-v_2)^2
             =H_T+(1/2-t)^2-1/(4m) .
\]
If $I,J\ge240000$ we would have
$H_T\ge(t-.00002)_+^2+(1/2-t-.000017)^2/2$.
Substitution contradicts the bound even at
$t=.086$, the minimum over the stated range.
\end{proof}

\begin{proposition}\label{prop:goldsigntwolarge}
We have $\min(I,J)<240000$.
\end{proposition}
\begin{proof}
Suppose otherwise. For $P=1/E+1/I+1/J$ use
\begin{align}
 (t-2/E)_+^2+(x-t-.000017)_+^2/2
                        &\le1/5,\label{eq:goldsigntwolarge}\\
 0\le z&\le\sqrt{3/5}+2\sqrt{pP},\nonumber\\
 8O+(2x+z-4P-2\sqrt{pP})_+^2/3
                        &\le 9/5 .\nonumber
\end{align}
These are the difference projections with
$\sum|y_F|\le\sqrt{pP}$ on the three larger
members. Nonnegativity of $z$ follows from
the sum projection on the two static positions.
Here $P<.00001834$. Whenever $t>.01$
we have $C_e>1000$, $e\ge16$, $E\ge k^2t/2$,
and hence
\[
 P<.00000836,\quad 4P+2\sqrt{pP}<.0164,\quad
 O\ge.99999s^2,\qquad t/s<.3821 .
\]
At a four the last bound improves to $.1911$.

\paragraph{The static rows.}
If $x\ge.75$ we need $t>.158$ by the first
bound, contradicting the last one even at $z=0$.
At a four the same argument at $x\ge.7$
uses $t>.0769$. Thus with a four the possibilities
are $g=4,5,9,16$, and no four has positive
evaluation by Lemma~\ref{lem:goldsignpositive}.
At $g\le9$ this gives $z\ge.8$, impossible.
At $16$ the other evaluation is even and
at most ten by the sum projection. Thus
$z\ge3/8$ and $x=11/16$ gives $t>.0609$,
again impossible.

The determinant and Proposition~\ref{prop:goldsign55}
leave $(5,9),(5,16),(6,6),(7,7)$.
At $5,16$ use $z\ge1-1/5-10/16$ and
$t>.134$, and at $7,7$ use $z=5/7$ and
$t>.096$. Both violate the last inequality.
The rows at $6,6$ are rational and form a
single dyadic block as in Section~\ref{sec:signedgold}.
Thus $z=x$ for each remaining list. In particular
\[
 \begin{array}{c|ccc}
 (f,g)&t\text{ greater than}&s\text{ greater than}
                    &O\text{ less than}\\\hline
 (5,9)&.06265&.1639&.04986\\
 (6,6)&.03627&.0949&.06106
 \end{array}
\]
from \eqref{eq:goldsigntwolarge}. For the first
column of bounds, $(x-t-.000017)_+^2/2\le1/5$
first gives $t>.01$ in both rows. Thus
$2/E\le4/(k^2t)<4\cdot10^{-8}$ in the first
inequality of \eqref{eq:goldsigntwolarge}.
In either case we have the same two static lengths in
the ordinary order. For the odd lengths this
is transfer. At $6,6$ use the block of size
two and mass $1/3$ as in Section~\ref{sec:signedgold},
since $O<4/45$. Its two ordinary sixes are
rational by their rational residues.

\paragraph{Ordinary masses.}
There are at least two active pairs in either
order. Indeed $t/s>.106$, so $n,e$ cannot both
be inactive. A single active signed pair would
have $y_F=1/F'$ by \eqref{eq:sfiveactive},
giving $(T_i-1)w_F\le8$ at its index $i$.
This is impossible since each of the three
masses is greater than $.03$ by
\eqref{eq:goldsigntwolarge} and the energy
bound, and $T_i+2=F w_F(1+u^{-i})$.

At $6,6$ each of the two rational sixes needs
its own static partner at three by inertness
and the conductor, since $1/3$ is not integral
there. These partners have even codegrees at
least twelve. Thus just two ordinary moving
pairs remain, of mass at least $1/2$ together.
If the second has index one its mass is at most
$1/4$ by odd transfer and the line obstruction,
giving $s\ge1/4$. Otherwise
$O\ge(1/2)^2/2.801$. Both are impossible.

At $5,9$ three ordinary moving pairs would give
$O\ge.99999s^2+(x-s)^2/10$, impossible since
$s>.1639$. Thus there are two, $D,H$, both active.
The gap is two with $q=1$ by $t/s>.28$.
There is no ordinary four by the principal
congruence, and all further static lengths
are even. They cannot both be six. A six-factor
needs a further static partner at three as in
Section~\ref{sec:goldsignlow}. Two sixes
have mass $1/3$, and the rational nine cannot
be the partner since its conductor at three
is not maximal. Thus at index at least two
for $H$ we get
\[
   O\ge.99999s^2+(5/9)(31/45-7/24-s)^2>.057 .
\]
Thus $H$ has index one and even multiplier.
Since $s<.2234$, we have $w_H>.17$ and so
$w_H=1/4$.

The remaining two static reciprocals have
sum greater than $.215$ and integral at two,
by removing the whole active part.
If one length is six, it requires another even multiple of three
with valuation one at three. The size bound
leaves just twelve, but $1/6+1/12$ is not
integral at two. Without six only $8,8$ or
$8,10$ is possible, also excluded at two.
\end{proof}
\section{Equal norm at finite scale}
\label{sec:goldsignequal}

\begin{proposition}\label{prop:goldsignequal}
In Section~\ref{sec:goldsigntiny} suppose
$k>10^5$. Neither supplementary pair has
norm $N(E)$.
\end{proposition}
\begin{proof}
Suppose $N(J)=N(E)$, so $k_J=k$ and
$B_j=B_e$. Put $w=w_I$, $y=t+w_J=x-w$.
As in \eqref{eq:goldsignx} both summands of
$y$ are at most $s/2$, by comparison with
$n-2$ or $n-1$ according to parity. The unit coefficient of
$X$ on the dimension pair is $s$, with
positive contribution also on $J$. Thus $i\ge2$
by the lower bounds for static and index-one
positions in Lemma~\ref{lem:fourmate}.

By the short mass bound of \eqref{eq:goldsignx}
we have $w\le.45$, since $w=1/2$ at index
three would use the entire energy, leaving none
for $J$. Thus $C_e+C_j\ge k/20$, so $n\ge18$.
We now have
\[
 y<\gamma s,\qquad
 \gamma=\begin{cases}.528&f=4,\\ .764&f>4,\end{cases}
             \qquad .99999 s^2\le O\le1/5 .
\]
Indeed compare $\sqrt{T_h+2}/\sqrt{a(T_n+2)}$
at $h=e,j$ with its value at $n-2$ or $n-1$
as in \eqref{eq:goldgapy}, where $a=N(\alpha)$.
At an even gap with $q=1$ and $f=4$ use
$n-4$ for the first term. In particular $y<.342$,
and $y<.237$ with a four. We have $w>1/4$.
Neither $E$ nor $J$ can coincide with $I$,
since $t,w_J<.172$.

Put $P=.00001001$. We have $1/E+1/J<P$ since
both are at least $k$ and one is at least
$k^2 y/4$. Thus
\[
          (y-2P)^2/2+\rho_i w^2\le1/5 .
\]
At indices two and three use $w\le .3,.4$
respectively and otherwise $\rho_i\ge45/49$.
We get $x<.75$, even $x<.735$ at even $i$,
and $x<.68$ with a four. The determinant
calculation of Section~\ref{sec:goldgap}
applies, since there are three quadratic
factors even at $E=J$. Using
Proposition~\ref{prop:goldsign55}, we get
\[
 \begin{array}{c|l}
       i\text{ odd}&4,4\quad4,9\quad6,6\quad7,7\\
       i\text{ even}&4,5\quad5,9 .
 \end{array}
\]
Lemma~\ref{lem:goldsignpositive} excludes
positive evaluations at a four. Therefore
$z\ge z_*$ where $z_*=1$ at two fours,
$1-1/g$ at one four, and $x$ otherwise by
the argument on static rows in
Section~\ref{sec:signedgold}.

If $I\ge10^5$ we have
$z_*\le\sqrt{3/5}+2\sqrt{8(P+10^{-5})}<.8$.
Thus there is no four. We have $\rho_i>.999$
since $w>1/4$, giving $w<.448$ and $y>.218$.
The last inequality of \eqref{eq:goldsigntwolarge}
with $P$ there replaced by $P+10^{-5}$ and
$O\ge.99999(y/\gamma)^2$ gives a contradiction.
Hence $i\le11$, $k_I<4C_i$.

For each possible indicator evaluation at $I$
let $\pi_I=\Tr(I y_I^2)$ and $v=(z_*-Q_I)_+$.
Apply
\begin{gather*}
       Q_I^2+v^2/2\le1,\qquad \pi_I+v^2/y\le8,\\
  10h^2\cdot.99999(y/\gamma)^2+(hd_I+b_I)^2+
      \tfrac52\left(h(y-2P)+z_*-Q_I
                  -2\sqrt{(8-\pi_I)P}\right)_+^2
            \le(h+1)^2
\end{gather*}
for $h=0,1,2$ by the sum, Parseval and
difference bounds. The slightly enlarged
range $k_I<5C_i$ gives the following table
in \rankfile{checks/goldsignequal.py}{\nolinkurl{checks/goldsignequal.py}}.
\[
 \begin{array}{cc|cc|ccc}
 f&g&i&k_I&Q_I&b_I&y\\\hline
 4&4&3&6&2/3&0&1/6\\
 4&4&5&14&3/7&3/7&1/7\\
 4&5&8&110&12/55&4/11&27/220\\
 6&6&3&5&2/5&-4/5&4/15
 \end{array}
\]
The last row has a matching ordinary pair
of cost $16/125$ in $O$, impossible since
$s>1/3$. On all other rows $e$ is inactive.
On the first, $J$ cannot be the only active
pair since $w_J=1/6-t>.08$, $J>10^5$ and
$(T_j-1)w_J\le8$ would follow. With no
active pair, $n,e,j$ are all multiples of
three so $y<.212s$, also impossible.

On rows two and three $I$ is active, $Q_I\ne w$.
Thus $J$ is active and \eqref{eq:sfiveactive}
gives
\[
 \frac{|d_I+b_I|}{\sqrt5}
   =|2w_J+w-Q_I-2/J-2y_J|
   \le 2y+|w-Q_I|+2P+2\sqrt{8P} .
\]
The left side exceeds $.54$ on both rows,
the right side is less than $.48$.
\end{proof}
\section{The small signed multipliers at five}
\label{sec:goldsignsmall}

\begin{proposition}\label{prop:goldsignsmall}
In the two supplementary pair problem of
Section~\ref{sec:goldsigntiny} we have $k>10^5$.
\end{proposition}
\begin{proof}
We detail the short calculation in
\rankfile{checks/goldsignsmall.py}{\nolinkurl{checks/goldsignsmall.py}} and the local
arguments for its last two lists. Take even
$k\le10^5$. An upper bound on $n$ at given $k$
is the largest $n\ge3$ with $T_n-2\le k^2$,
$2C_n\le k$ and $2\mid k$, also $5\mid k$
if $n$ is even. Use $e\le n-2$, $t\le1/4$
and $1\le i,j<n$, $\max(i,j)\ge2$.
All signed lengths divide $E$. Order the
two supplementary pairs by decreasing mass,
breaking ties by decreasing index. Thus
$w_I\ge1/8$.

\paragraph{The reciprocal sums.}
Use the supplementary slots as in
Section~\ref{sec:goldsignfourend}, with
$(T_i-1)w_I\le8$ at odd multiplier and
likewise for $J$. Match on the first residue
of \eqref{eq:goldsignmom} and require integrality
through exponent two, the signed energy and
\[
         1/f+1/g=1-t-w_I-w_J,\qquad
                fg\text{ square or five times a square}.
\]
Require $e$ inactive if a power of two occurs.
This gives $1620$ signed lists. With the
ordinary parameters $n,q$ as in
Section~\ref{sec:goldsignfourend} use
\[
                  qC_n+k/k_I+k/k_J\le k x
\]
from $\tau_T(X)=1$. This gives $4753$ lists
counting $n,q$.

\paragraph{Compatibility.}
At $I\ne J$, $f\ne g$ require $5B_e B_i B_j f g$
square. Use Lemma~\ref{lem:goldsignpartner} and
the two-pair congruences on $E,J$, taking
$L=k_I$, replaced by $\operatorname{lcm}(L,f)$
if $f=g$ is divisible by five to cover possible
nonrational static evaluations. Use the same
test exchanging $I,J$, allowing equal norm
throughout. Also require the following.
\begin{itemize}
 \item The active mass is integral at two.
 If it vanishes then $n$ is inactive, and a
 single active pair has odd multiplier.
 \item A power of two excludes $q=1,n-e=2$.
 Indeed $\alpha=u^{-1}$ has nonrational residue,
 whereas the evaluation of $X$ there is rational
 by the different. The same applies on the
 ordinary side.
 \item The ordinary energy including the odd
 transfers has
 $\delta_D^2+\sum_{k_F\ {\rm odd}}\delta_F^2\le1/5$.
\end{itemize}
There are $219$ lists. Seek ordinary lists
as in Section~\ref{sec:goldsignfourend}, matching
also the odd static codegrees. There are $390$
matches on $21$ signed lists counting $n,q$.

When $f=g=4$ on \rankfile{checks/goldsignsmall.py}{these lists} one has
\[
      t<1/20,\qquad H_T+(1/2-t)^2-1/16>1/5 .
\]
Thus neither evaluation is positive. Indeed
the proof of Lemma~\ref{lem:goldsignpositive}
applies using $Q_E+2t\le\sqrt{8t}+2t<1$.
So require
\[
     1\le z\le\sqrt{3/5}+2\sqrt{8(1/E+1/I+1/J)}
\]
in this case. We are left with the table
\[
\begin{array}{c|cc|cc|cc}
 E&I&J&f&g&n&q\\\hline
 (3,96)&(3,6)&(3,6)&4&16&9&1\\
 (3,120)&(3,5)&(3,24)&4&4&6&1\\
 (4,180)&(4,20)&(2,10)&5&9&8&1\\
 (9,2400)&(9,100)&(1,3)&4&16&15&1\\
 (10,3960)&(10,360)&(5,22)&5&5&14&1
\end{array}
\]

\paragraph{Three norm tests and the two fives.}
On rows two to four take positive integral
static evaluations $r,s_0$ of $X$. At a
supplementary index $i$ with evaluation $\beta$
write $b_i=\Tr(\beta/P_i)$, $N_i=N(\beta)$.
Then $b_i$ is a positive integer and for some
$v\equiv b_i\bmod 2$ we have
\[
        4N_i=\begin{cases}5b_i^2-v^2&i\text{ odd},\\
                   b_i^2-5v^2&i\text{ even}.\end{cases}
\]
Indeed, writing $\beta/\phi^i=c+d\phi$ gives
$N_i=(-1)^i(c^2+cd-d^2)$. For odd $i$ take
$(b_i,v)=(d,2c+d)$, and for even $i$ interchange
the two entries. In particular $|v|<3b_i$.
With $A=k/k_I$, $B=k/k_J$, $R=k/f$, $S=k/g$ use
\begin{align*}
        k&=qC_n+A b_i+B b_j+Rr+Ss_0,\\
        0&\equiv C_e N(\alpha)+A C_iN_i+B C_j N_j+
                              Rr^2+Ss_0^2\pmod k
\end{align*}
from $\tau_T(X)$ and $\tau_T(XX^\sigma)$.
Subtract the contribution of
$b_i=b_j=r=s_0=1$ in the first line. On row two this
leaves $13$ to be expressed as a nonnegative sum
of $24,5,30$, and on row three it leaves $50$ as
a sum of $9,20$ (both $18$ and $36$ are multiples
of $9$). Neither is possible. On row four the
remainder $216$ can only be $9\cdot24$, since
the other coefficients are $800,600,150$. Thus
$b_i=10$, $b_j=r=s_0=1$, so $N(\alpha)=N_j=1$ and
$N_i=125-w^2$ with $0\le w\le11$. The second
line becomes $384-816w^2\equiv0\bmod2400$,
or $w^2\equiv24\bmod50$. Neither $24$ nor $74$
is a square.

On the last row apply the local argument
of Section~\ref{sec:signedfives} through
$2E/5\equiv3$ at five. This only requires the
three moving pairs and both fives, as explained
in Section~\ref{sec:goldsign55}. But
$2\cdot792\phi^{10}\equiv1$ at five.

\paragraph{A quartic factor at $k=96$.}
On the first row there must be a quartic
character field $L$ on the repeated pair.
Indeed if all three pairs were quadratic,
at three they would be unramified with
codegree valuation one. After unramified
extension each such position needs just one
partner by the conductor lemma. But the
residue of $W$ splits them into two groups
of three, since $u$ has order four in residue
and all indices are three. The two static
positions are isolated. The same argument
shows that $L$ ramifies at three.

We have $I=6\sqrt5\,\phi^3$. On every matching
ordinary list each reciprocal apart from
$1/D'$ is at most $1/4$ by direct inspection
of the supplementary masses, while
\[
            1/3<1/D'<.355,\qquad 2/I'>.63 .
\]
If $L$ ramifies at two, its ramification
degree is two since it contains $K$. The
different exponent is at least two, hence
exactly two by $v_2(I)=1$. By the conductor
formula the local factor then splits off
with maximal order. Over an unramified
extension there is a block of size two and
mass $2/I'$, impossible on the ordinary side.

If $L$ is unramified at two, it is
$K(\sqrt{-3})$. Indeed only three and five
can ramify by the different test, and at five
the inertia has order at most two by
$v_5(I)=1/2$. Thus the abelian quartic group
is generated by involutions, and the only
possible second quadratic fields have
discriminants $-3,-15$.

Let $\chi$ be one of these four characters,
of codegree $I$. Its reduction at two differs
from that of $\bar\chi$. Otherwise the
differences on dual pairs would all be
divisible by two in this unramified field.
By orthogonality
\[
       I=\tfrac12\|\chi-\bar\chi\|^2
         =\sum_{\{Y,Y^*\},\,Y\ne Y^*}
                   |\chi(Y)-\chi(Y^*)|^2
\]
would be divisible by four, impossible.
Here divisibility holds also on the conjugate
factor of each squared absolute value since
conjugation negates the difference.

Thus none of the four positions shares
residue with a real character. There is
no singleton by reciprocal integrality.
Consequently there are two blocks of size
two interchanged by duality, each of mass
$1/3$. This is impossible in the ordinary
order since $1/D'>1/3$ leaves less than
$2/3$ on the other positions. This completes
the proof.
\end{proof}
\section{An effective lower bound for the dimension mass at five}
\label{sec:goldsignmid}

\begin{proposition}\label{prop:goldsignmid}
In Section~\ref{sec:goldsigntiny} one has $t>1/2000$.
\end{proposition}
\begin{proof}
Assume $t\le1/2000$ and order $I\le J$.
By Propositions~\ref{prop:goldsignsmall}
and~\ref{prop:goldsignequal}, $k>10^5$ and
$N(J)<N(E)$. We have $w_I,w_J>1/40$. Indeed
for either mass $w$,
\[
       2w+\sqrt{8w}\ge1-2\sqrt h,\qquad
       h=2t+Q_E\le3t+\sqrt{7t(1-t)}<.061
\]
by the defect estimate of
Section~\ref{sec:silvertwotiny}. Also $g\le400$.
Otherwise
\[
     \sqrt{8/g}+2/g\ge (b+2)/g\ge 1/2-\sqrt{2h}
\]
fails, by Parseval and the same defect.
The equality case of the sum projection excludes
$z=0$, since it would give $t=1/f+1/g$.

Use four intervals $1/T_*<t\le t_*=1/A$
and put $h_*=3t_*+\sqrt{7t_*}$.
Here are the counts of the calculation in
\rankfile{checks/goldsignmid.py}{\nolinkurl{checks/goldsignmid.py}}. The first count
is of static data $(f,g,a,b)$ with $a\ge b$
at equal lengths. The second is of distinct
$(f,g,i,k_I)$, and $L=\operatorname{lcm}(f,g,k_I)$.
\[
\begin{array}{rr|r|rrr|r}
 A&T_*&Y&\#1&\#2&\max L&\text{spectra}\\\hline
 100000&1200000&600&49&12&60&0\\
 20000&100000&1000&118&17&192&0\\
 5000&20000&1000&295&32&300&0\\
 2000&5000&3000&760&107&2940&0
\end{array}
\]

\paragraph{Static positions.}
Take $f,g$ through $400$ with $fg$ square
or five times a square, excluding the two fives.
Use the indicator bounds of
Section~\ref{sec:goldsigntiny} with this $h_*$,
including $R\ge0$ and $|2x+z-2|\le\sqrt{2R}+h_*$.
At odd lengths the evaluation is one and,
if prime to three, count the isolated ordinary
position in \eqref{eq:threeuniform} by transfer.
For unequal lengths at every inert prime
\[
                 p_0=3,7,13,17,23,37,43,47
\]
of valuation one in either length require
$p_0^2\mid f+g$ and $p_0\mid a-b$. Indeed
the other rational position is the only possible
partner at this prime, so use reciprocal
integrality and common residue.

On each row $I\le Y$. Otherwise
\[
     x-t_*-4/Y\le\sqrt{2/5},\qquad
     z\le\sqrt{2/5}+\sqrt{p(t_*+8/Y)}
\]
as in Proposition~\ref{prop:goldsigntiny},
and the calculation checks that no static data
allow both inequalities.

\paragraph{The short pair.}
Take $I\le Y$ with the scale and energy conditions
of Section~\ref{sec:golden}, including
$(T_i-1)w_I\le8$ at odd scale. Use
\[
  1/40<y=x-w_I\le.501,\qquad
  1/I\le U,\qquad
  1/J\le v=\min\{U,2(\operatorname{den}(y)t_*)^2/(y-t_*)\},
\]
where $U$ rounds $1/I=(w_I-\delta_I)/2$ up
as in Section~\ref{sec:golden}. Here $w_J\le1/2$
by the energy bound and the short list of
Section~\ref{sec:goldsignone}. Apply the second
static inequality above with $4U+4v$ in place
of $8/Y$. Use the short calculation of
Proposition~\ref{prop:goldsigntiny} with these
bounds and $O\ge0$, also $O\ge\delta_I^2$
at odd multiplier. In the indicator choices
allow a mean on a double pair as well as a
single evaluation when $0<x-2w_I\le t_*$.
For $I=(1,2)$ require $0<y-w_J\le t_*$
with $w_J=1/10$ or $3/50$ by
Lemma~\ref{lem:goldsignpartner}.

\paragraph{The two other pairs.}
Use the calculation of Section~\ref{sec:signed12four}
on $E,J$ with $y=N/R_0$ reduced and clearing
multiplier $L$, as in
Section~\ref{sec:goldsignfourend}. In particular
\[
  d<T_*^2,\quad k\le4L^3d^4,\quad
  l\mid\gcd(Lg_*,R_0 C_e),\qquad Nk=R_0(C_e+l C_j).
\]
Require $k>10^5$, $k\ge A C_e$, the dimension,
signed slot and compatibility tests of
Section~\ref{sec:goldsignsmall}, prior to ordinary
completion. This gives the last column.
The intervals exhaust the range by
Proposition~\ref{prop:goldsigntiny}.
\end{proof}
\section{A short range of multipliers at five}
\label{sec:goldsignweight}

\begin{lemma}\label{lem:goldsignweight}
In Section~\ref{sec:goldsigntiny} one has
\[
       x<.954,\qquad f\le43,\qquad w_I,w_J>.01 .
\]
The pair with smaller large member has multiplier
at most $5000$.
\end{lemma}
\begin{proof}
We have $k>10^5$ and $t>1/2000$, so $C_e>50$.
Hence $e\ge10$, $s<.4473$ and $t/s<.3821$
by the gap estimate, giving $t<.171$. With a
four, $t/s<.1911$ and $t<.086$.

If $(1,2)$ occurs, Lemma~\ref{lem:goldsignpartner}
forces the other supplementary mass to be $1/10$
or $3/50$, giving $x<.772$. In all other cases
$w_I,w_J\le.449$ by the short mass estimate of
Section~\ref{sec:goldsignone}. Both exceptional
pairs there spend the full energy. If an index
is one or two the corresponding mass is at most
$1/3$, so $x<.171+1/3+.449<.954$.
Otherwise $w_I+w_J\le\sqrt{1/2}$ by
$\rho_3=4/5$. This proves the first two bounds.

Suppose now that $w_J\le.01$. Then
$x<.631$ forces $f=g=4$ or $f=4,g=5$ by
the determinant and Proposition~\ref{prop:goldsign55}.
Only $4,4$ is possible since $t<.086$ gives
$x<.545$. Thus
\[
        w_I>.404,\qquad t\ge.041 .
\]
The index $i$ is at least five by the same
short list. In particular $\rho_i>.96$.
The argument of Lemma~\ref{lem:goldsignpositive}
excludes positive evaluations, since
\[
 H_T+(1/2-t)^2-1/16
       \ge.96(.404)^2+(.414)^2-1/16>1/5 .
\]
Thus $z\ge1$. For $P=1/E+1/I$, Parseval
gives
\[
 \epsilon_E+\epsilon_I
        \ge 1-\sqrt{8(.01+4P)}
\]
by bounding $|Q_J|+2|y_E|+2|y_I|$.
At $i\ge6$ we have $P<.00001+.449/(1+u^6)$,
making this greater than $\sqrt{2/5}$.
At $i=5$ we must have $k_I=12$, using the
odd-scale test. Then $P<.0034$,
$t\ge.49-5/12>.073$ and $s>.38$.
At $h=2$ in \eqref{eq:sfiveplus} the cost is
at least
\[
    8\cdot.9999(.38)^2+
           (2(.49-2P)+1-\sqrt{8(.01+4P)})^2/2
                             >9/5 .
\]
This proves both lower bounds by symmetry.

Finally order $I\le J$. By
Proposition~\ref{prop:goldsigntwolarge} we have
$I<240000$. If $k_I>5000$ then $C_i>50$, so
$i\ge10$, and
\[
       k_I^2=\frac{I(1+u^{-i})}{B_iw_I}
               <240000(1+u^{-10})/.01<5000^2 ,
\]
as required.
\end{proof}
\section{Completion of the quadratic case}
\label{sec:goldsignlarge}

\begin{theorem}\label{thm:goldsignlarge}
There is no simple commutative Grothendieck ring
of rank eight with $K=\Q(\sqrt5)$ and $N(D)$ even.
\end{theorem}
\begin{proof}
The spherical case is Theorem~\ref{thm:goldenend}.
Suppose otherwise. Use Theorem~\ref{thm:goldsignfourend}
and Propositions~\ref{prop:goldsignsmall},
\ref{prop:goldsignmid} and~\ref{prop:goldsignequal}.
We have two supplementary signed pairs $I,J$,
both of norm strictly less than that of $E$, and
\[
           10^5< k<2000 C_e,\qquad t<.171 .
\]
Here and below we use the estimates of
Lemma~\ref{lem:goldsignweight}. The arithmetic
in the following two calculations is given
in \rankfile{checks/goldsignlarge.py}{\nolinkurl{checks/goldsignlarge.py}}.

\paragraph{Equal static multiples of five.}
The two static evaluations of $X$ are rational
unless $f=g$ is a multiple of five by the different.
The two fives were excluded in
Proposition~\ref{prop:goldsign55}. For $f=g$
a multiple of five between ten and forty, we have
$x\ge.8$. Thus $(1,2)$ is absent, and
\[
           w_I,w_J>.8-.171-.449>1/6 .
\]
We claim that $t>1/60$. Indeed with index one
or two the smaller mass is at most $1/3$,
so use $.8-1/3-.449>1/60$. With both indices
at least three use $w_I+w_J\le\sqrt{1/2}$.

Moreover one index is at most five. Otherwise
\[
      (t-.00002)^2+\rho_6(.8-t)^2/2\le1/5
\]
by the signed energy, impossible for
$1/60<t<.171$. Use $1\le i\le5$ and
$2C_i\le k_I<6C_i$, with $5\mid k_I$ if $i$
is even. Put $y=x-w_I$. In the range
$1/60<y\le.622$ there are $134$ choices,
including the static length. Apply the last
step of Section~\ref{sec:goldsignmid} with
$T_*=60$, imposing no parity condition
in advance. There is no solution.

\paragraph{Rational static evaluations.}
Order $I\le J$ and put
\[
 b=k_I,\quad r=k/b,\quad l=k/k_J,\quad
 m=l^2B_e/B_j>1,
\]
\[
 d=(\alpha-\alpha')^2,\qquad
 g_*=\gcd\big(d/B_e,\sqrt{d(T_e-2)/B_e},M_e\big).
\]
Here $b\le5000$ and $I<240000$.
We use the divisor calculation of
Section~\ref{sec:signed12large}. In particular,
\begin{align*}
 &l\mid bg_*,\qquad l\mid g_*(T_e-T_i),\\
 &r\mid \gcd\big(g_*(T_e-T_j),4d^2(m-1)/B_e,
                                     M_e+lM_j\big),\\
 &l\mid M_e+rM_i,\qquad
 b\mid\gcd\big((M_e+lM_j)/r+M_i,\,
                         M_i(T_i-T_j)(T_i-T_e)\big).
\end{align*}
Indeed, applied to $E,J$ the two-pair calculation
needs only the clearing factor $b$ since the
static evaluations of $X$ are rational. Use also
the calculation on $E,I$ and the integral moments
\eqref{eq:goldsignmom} through exponent two.

Here are the ranges. Use
\[
  C_n\le k\le4\cdot5000^3d^2g_*^2,\qquad
  qC_n\le k/2,\quad N(\alpha)<2000,\quad d<2000^2 .
\]
As before, list $n-e$ and $q$ at given parity
of $e$ by $a_0=q^2B_e/B_n\in\Z$,
$a_0^2+1<a_0T_{n-e}$, $d=a_0(T_{n-e}-2)$.
For $1\le i<n$ take $b$ in the interval
\[
       2C_i\le b<100C_i,\qquad b\le5000,\qquad
                          bP_i\le240000 .
\]
Write $l=p h$ with $p\mid g_*$ and
$(h,g_*/p)=1$. Then $h\mid T_e-T_i$ and
$h\mid b$, so only the integers through
the upper endpoint of the interval are needed
even when $e=i$. At $1\le j<n$ use
$k/100<lC_j\le k/2$. Take the divisors $r$
above, then $b$ using its gcd, with
\[
          k=rb,\qquad k/2\le A=C_e+r C_i+l C_j<k.
\]
Complete the sum with $4\le f\le43$ and
$g=k/(k-A-k/f)\ge f$, both divisors of $k$.
Use the dimension, slot and compatibility
tests of Section~\ref{sec:goldsignsmall},
prior to ordinary completion.

The sole result is
\[
 \begin{array}{ccc|cc|cc}
       E&I&J&f&g&n&q\\\hline
       (18,491940)&(2,60)&(17,3644)&4&4&22&3 .
 \end{array}
\]
Here $k=135 k_J$. Thus neither four has
positive indicator evaluation by
Lemma~\ref{lem:goldsignpositive}. It follows
that $z\ge1$. Both supplementary pairs are
active and $E$ is inactive. Consequently
\eqref{eq:sfiveactive} gives
\[
      1/2+t\le z-w_I-w_J=Q_E
          \le\sqrt{8t}<.31 ,
          \qquad t=5778/491940 .
\]
This is the final contradiction.
\end{proof}

\begin{corollary}\label{cor:quadraticend}
There are exactly nine simple commutative
rank-eight Grothendieck rings of quadratic
dimension field. Every realization of any
of these rings has a pseudo-unitary Galois
conjugate. All nine have unitary models.
The full quadratic list consists of the $62$
quadratic entries of Table~\ref{tab:realized}.
\end{corollary}
\begin{proof}
In odd norm Theorems~\ref{thm:quadraticodd}
and~\ref{thm:oneorbit} give Nos.~75--77 and a
positive conjugate for every realization.
For even norm apply Theorems~\ref{thm:goldsignlarge},
\ref{thm:silvertwoparity}, \ref{thm:12end}
and~\ref{thm:signedone}, then Theorem~\ref{thm:sphgold}
and Corollary~\ref{cor:quadraticspherical}.
For the full count use Theorems~\ref{thm:nonsimple}
and~\ref{thm:noncommoverview}. The table contains
$51$ nonsimple quadratic rings and two simple
noncommutative quadratic rings, Nos.~90 and~129.
Together with the nine above this gives $62$.
\end{proof}

\rankgroup{Quartic fields and the first restrictions in degree eight}
\rankchapter{quarticdouble}{Quartic fields and rational codegrees}{%
The first question in degree four is how the four supplementary
characters split into orbits. We bound the corresponding lengths
and examine rational codegrees using induction and local
projections.}
\section{Two quartic character orbits in the spherical center}
\label{sec:quarticdouble}

We now assume that the rank-eight ring is simple
and commutative, $[K:\Q]=4$ for $K=\Q(D)$ and
$N_K(D)$ is even. Put $G=\Gal(K/\Q)$ and write
$a\le b\le c$ for the three nontrivial conductors,
$\Delta=abc$. In this section we assume that
the category has a spherical structure.

\begin{theorem}\label{thm:quarticdouble}
Every spherical realization in this case has
a pseudo-unitary Galois conjugate.
\end{theorem}

We first give an estimate which also applies
after passage to a positive conjugate. It uses
the two orbits together, since a single orbit
need not have sufficient reciprocal mass.

\begin{lemma}\label{lem:quarticdouble}
Suppose the characters form two orbits of
length four, both with field $K$. In each
orbit choose a largest codegree. The smaller
$B$ of these two maxima satisfies $B<21153$,
and $b<625$.
\end{lemma}
\begin{proof}
Write $W,F$ for the two maxima. For a
character $\chi$ of codegree $W$ set
\[
     u=1/W,\qquad y=\chi(\nu_2)/W
\]
and define $v,z$ in the same way at $F$.
All these entries belong to $K$. We have
$\Tr_K(u+v)=\Tr_K(y+z)=1$ by the unit coefficient.
Orthogonality gives
\[
       |y+z|\le \sqrt{8(u+v)}\le4/\sqrt B.
\]
This uses the two corresponding entries of
the indicator vector in the normalized
character table.

For a nontrivial mode $\eta$ of conductor $d$ put
\[
 H_\eta(l)=\frac1{\sqrt d}
 \begin{cases}
 \max\{|l+\eta(2)|,|-l/2+\eta(2)|,1\}&2\nmid d,\\
 \max\{l,2\}&2\mid d ,
 \end{cases}\qquad l\ge0.
\]
On the two orbits the column of $lS+ST^2S$
at the vacuum gives the conjugates of
$lu+y,lv+z$. Apply the compression of
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} from the normalized
Fourier vector on the four translates of
the vacuum. Projecting onto the two inverse
types gives
\begin{equation}\label{eq:quarticdouble}
 |\widehat{lu+y}|^2+|\widehat{lv+z}|^2\le H_\eta(l)^2 .
\end{equation}
Indeed the other vacuum columns are the
corresponding translates by symmetry and the
insertion formula, whose second indicator traces
at twist-one insertions are integers.
A change of origin on either orbit contributes
only a phase. This calculation in the spherical
center uses the unitary modular representation
and does not require positive spherical dimensions.
The same argument with $S$ alone gives
\[
                    |\widehat u|^2+|\widehat v|^2\le1/d .
\]
Inversion at the chosen origins and
Cauchy--Schwarz now give
\begin{align}
 1&\le 8/B+\sum_{\eta\ne1}\sqrt{2/d_\eta},\nonumber\\
 l+1&\le 8l/B+16/\sqrt B+
                  \sqrt2\sum_{\eta\ne1}H_\eta(l).
                         \label{eq:quarticdoubleB}
\end{align}

Both norms are divisible by $\Delta$. In fact
each is the sum of squared maximal minors of
the four corresponding character rows by
orthogonality. The rows are real and each
nonzero squared minor is a positive multiple
of $\Delta$. If $b\ge625$, the first bound
in \eqref{eq:quarticdoubleB} gives
\[
        1\le8/B+\sqrt{2/5}+2\sqrt{2/625},
\]
so $B<32$, contrary to $B^4\ge\Delta\ge5\cdot625^2$.

Take the conductor triples with $b<625$ as
in Section~\ref{sec:ncquartic}. For the faithful
cyclic modes of odd conductor use $\eta(2)=\pm
\mathrm i$ if $a\equiv5\bmod8$, since
$\eta^2$ has conductor $a$. At $a=b=17$
use $\eta(2)=-1$ since $2^4\equiv-1\bmod17$.
Elsewhere $l+1$ suffices in the numerator for
odd faithful conductors. For each triple
use $l=2,27/10,3,4$ in \eqref{eq:quarticdoubleB}.
Every triple fails at $21153$. The calculation
of upper bounds $M$ is in
\rankfile{checks/quarticdouble.py}{\nolinkurl{checks/quarticdouble.py}}. Use the first
positive integer at which the inequalities fail,
rounding roots up at scale $10^8$. One can skip
a triple if the inequalities already fail at
the integer part of the fourth root of a lower
bound on the norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quarticdouble}]
Assume there is no positive conjugate.
By Proposition~\ref{li:fields} the Perron and spherical
characters generate $K$. Their orbits are
disjoint, so they give all eight characters.
Transport the spherical structure to make $E$
largest among its conjugates. Then $E<D$,
and $E$ is the $B$ of the lemma. Write
\[
      p=1/D,\qquad q=1/E,\qquad s=\Tr_K p,
                     \qquad t=\Tr_K q=1-s .
\]
We have $t\ge1/4$. Indeed take the unit vector
$x$ on the sum of the four spherical labels.
On these four labels $Sx$ is constant $t/2$,
and on the other four it is $s/2$.
The real part of the first twist moment on
$Sx$ is $t$, so $1+t\ge2(t^2+s^2)$.

Both norms are now at least $5\Delta$.
Every column is nonzero on each orbit since
simple squared norms are positive. Thus in
any nonzero maximal minor, replacing one column
by each of the four exterior columns gives
at least four further nonzero minors, using
a suitable position each time. Moreover
\[
     N_K(D)\mid N_K(E),\qquad
     N_K(E)\le16M^3,\qquad N_K(E)/N_K(D)
                        \text{ is a square}.
\]
Use integrality of $\alpha=E/D$, $\max q_i\ge1/16$
and the regular discriminant in $K\oplus K$.
Also $\alpha$ is strictly smaller than its other
conjugates by simplicity and
Proposition~\ref{li:fields}, applied to the forgotten
vacuum translates. Indeed their support cannot
be trivial since $D$ generates $K$.

Here is the calculation, continued in the \rankfile{checks/quarticdouble.py}{same file}. The preceding field bounds with $5\Delta$
leave $71$ conductor triples including $18$
cyclic ones. Use the quartic rays of
\cite[\S10.5]{R7} in \rankfile{checks/quartic_field.py}{\nolinkurl{checks/quartic_field.py}}.
For $E=hW$ take the primitive ray representatives
with largest conjugate at the chosen place,
all bounded by $M$. The scale satisfies
\[
             \Tr(1/W)<h\le4\Tr(1/W),\qquad hW\le M .
\]
Require even norm, the norm bounds and
$d|\widehat q|^2\le1$ on each nontrivial mode.
For $D=kV$ use all primitive rays whose norms
and conjugates are at most the largest remaining
$N_K(E)$ in the field, since all codegrees exceed
one. Require $V$ strictly largest and use
\[
         k\mid h,\qquad \Tr(1/V)=k(1-t).
\]
Indeed $E/k=\alpha V$ is integral.
Check $D>E$, the stated norm conditions including
evenness, and integrality and strict minimality
of $\alpha$. This gives the following counts
before the joint test on $S$.
\[
 \begin{array}{r|rrrrrrrr}
 a&5&5&5&5&5&8&8&8\\
 b&8&12&15&20&24&12&16&28\\
 c&40&60&15&20&120&24&16&56\\\hline
 \#&28&5&187&23&2&17&17&1
 \end{array}
\]
Impose $d(|\widehat p|^2+|\widehat q|^2)\le1$.
Of the $280$ choices only one survives. Its
conductors are $5,15,15$ and
$(s,t)=(37/50,13/50)$. For the involution $j$,
the integral translate $U_j$ would satisfy
\[
 \tau(U_j^2)=\Tr_K\left(\frac{j(p)^2}p+
                             \frac{j(q)^2}q\right)
                          =1100013/10 ,
\]
which is impossible.
\end{proof}
\section{Excluding a second quartic orbit in the dimension field}
\label{sec:quarticpositive}
By Theorem~\ref{thm:quarticdouble} we may work in
a positive conjugate. The following bounds also
apply to shorter orbits.
Write
\[
   p=1/D,\qquad y=\FPdim(\nu_2)/D,\qquad
      s=\Tr_K p,\quad Q=\Tr_K y,\quad t=1-s .
\]
Use $H_\eta(l,m)$ as in Lemma~\ref{li:shell},
so $H_\eta(l,1)=H_\eta(l)$ of the previous section.

\begin{lemma}\label{lem:quarticpositive}
We have $s\ge1/4$, and $D_i<4000$ at
every nonprincipal embedding $i$. Moreover,
for $b<625$ we have $t>1/32$, improved
to $t>1/5$ when $D>10^{22}$.
\end{lemma}
\begin{proof}
For $x$ the unit vector on the sum of
Perron labels, the squared mass $L$ of $Sx$
on induction is at least $s^2+t^2$. Thus
$1+s\ge2L$, giving the first bound, and
\begin{equation}\label{eq:quarticQ}
 1\ge Q\ge\max\{2s-1,1-2s,3L-1-s,4s+1/s-4\}.
\end{equation}
Use Proposition~\ref{li:constant}. For the last term
take the second moment of $1-\Re T$ on $Sx$.
Its first moment is $1-s$, and it vanishes
on induction, so $Q\ge 1-4t+2t^2/(1-L)$.

For $j\ne0$ put $r=p_0+p_j$. Use the
character with kernel $\{0,j\}$ for an
involution or a faithful character for a
cyclic generator. Put $m=1,\sqrt2$, respectively.
Pair inversion as in \cite[\S10.3]{R7} gives
\[
  2\sqrt7-4\le 3s+Q
       \le m H_\eta(3,1)+8r+2\sqrt{7r}.
\]
Indeed $y_0+y_j\le r+\sqrt{7r(1-r)}$ by
projection of the unit column.
The first term on the right is at most
$2/\sqrt3$. At quadratic modes check five
with phase $-1$, eight and twelve with
numerator three, and use $4/\sqrt{13}$
thereafter. For faithful modes use the phases
at fifteen and seventeen from the previous
section, numerator three at even conductor,
and $4\sqrt{2/d}$ for odd $d\ge25$.
These lists suffice by the conductor construction
of Section~\ref{sec:ncquartic}.
Thus $r>1/2000$ and $p_j\ge r/2$.

For $l\ge0$ we also have
\begin{equation}\label{eq:quarticPH}
 ls+Q\le\sum_{\eta\ne1} H_\eta(l,1)
                     +4l/D+4\sqrt{8/D}
\end{equation}
by inversion at zero. At $l=4$ the sum is less
than $3.471$. Indeed, the quadratic mode of
conductor $a$ contributes at most $\sqrt2$,
so for $b\ge24$ use $\sqrt2+10/\sqrt{24}$.
For $b<24$ the biquadratic triples come from
the fifteen pairs $a<b$ in $\{5,8,12,13,17,21\}$,
and the cyclic triples are
$(5,15,15),(5,20,20),(8,16,16),(17,17,17)$.
By the phases of Section~\ref{sec:quarticdouble},
the largest sum occurs at $(5,15,15)$ and is
$3/\sqrt5+2\sqrt{17/15}<3.471$.
The \rankfile{checks/quarticpositive.py}{calculation} also checks the bound
for every triple with $b<625$ before imposing
any restriction on a second orbit.
For $t\le1/32$ we have $D\ge4/t\ge128$,
since $D$ is the largest codegree. Now
$4s+Q\ge8s+1/s-4$ contradicts
\eqref{eq:quarticPH}. At $D>10^{22}$
the same inequality excludes $s\ge4/5$,
since $8s+1/s-4\ge 3.65$ in this range.
\end{proof}

\begin{theorem}\label{thm:quarticpositive}
The four remaining characters cannot form a
single orbit with field $K$. In particular
all their formal codegrees have degree at
most two.
\end{theorem}
\begin{proof}
Suppose the second orbit has field $K$.
Write $F$ for its largest codegree,
$v=1/F$, $z=B/F$ where $B=\chi_F(\nu_2)$.
Thus $\Tr v=t$ and $\Tr z=1-Q$. We allow
coincidences among the four conjugates of $F$.
We have $F<D$ by simplicity and
$F<M$ by Lemma~\ref{lem:quarticdouble}, using
the field-specific upper bound there. Indeed
$N_K(F)\ge5\Delta$ also on this second orbit.
In any nonzero maximal minor each interior
column can be replaced by some exterior
column. Otherwise a linear combination of
these rows is supported on just that position,
contrary to orthogonality with the Perron row.
This also proves the norm assertion for $D$
since these four character rows have real entries
and none of the Perron columns is zero,
using the exterior-column argument of
Section~\ref{sec:quarticdouble}.

The calculation in \rankfile{checks/quarticpositive.py}{\nolinkurl{checks/quarticpositive.py}}
uses only the two orbits. We describe the two
ranges separately. The coordinates in the tables
are those of Section~\ref{sec:octeven} and
\cite[\S10.5]{R7} with the quadratic radicals in
order of conductors in the biquadratic case.
In particular they are $\sqrt a,\sqrt b,\sqrt c$
there. We give $16$ times the coordinates of
an algebraic integer. Upper bounds for square
roots are rounded up at scale $10^8$ and the sum
in \eqref{eq:quarticPH} can be bounded by
$707107/10^6$ times the upper bound on
$\sqrt2\sum H_\eta(l,1)$.

\paragraph{Above $10^{22}$.}
Enumerate $F=kW$ on the rays with conjugates
at most $M$, requiring the largest conjugate
at the chosen place, $\Delta\mid N_K(F)$,
$5\Delta\le N_K(F)\le20M^3$ and $1/5\le t\le3/4$.
The upper norm bound follows from $t\ge1/5$.
Use \eqref{eq:quarticQ} in \eqref{eq:quarticPH}
at $l=2,3,4$ with error $10^{-7}$. Use also
\[
            s\le10^{-7}+\sum_{\eta\ne1}
                     \sqrt{1/d_\eta-|\widehat v_\eta|^2}
\]
from the joint projection of $S$. Require all
radicands nonnegative here and below. This gives
$218$ choices.

The characters are all real, so all simples
are self-dual. In the maximal order of $K$ take
\[
 B^2\equiv F\bmod 2,\qquad
       Q^2/s+\Tr(B^2/F)\le8 .
\]
Square the signed sum of the character entries
for the first assertion and use Parseval with
Cauchy--Schwarz for the second. Enumerate the
ellipsoid in each parity class, by completing
squares as in Section~\ref{sec:octeven}.
Use \eqref{eq:quarticQ} and
\begin{equation}\label{eq:q4b}
 |ls+mQ|\le10^{-7}+\sum_{\eta\ne1}
   \sqrt{H_\eta(l,m)^2-|\widehat{lv+mz}_\eta|^2}
\end{equation}
from \eqref{eq:quarticdouble}, now for both
coefficients. The pairs used are
\[
 (l,m)=(1,0),(0,1),(1,\pm1),(2,\pm1),(3,1),(4,1),(5,1).
\]
We obtain seven possibilities. The last column
counts the multisets described below.
\[
\begin{array}{c|r|r|r}
(a,b,c)&16F&16B&\#\\\hline
(8,12,24)&(192,0,0,0)&(32,0,0,0)&0\\
(8,16,16)&(256,64,0,0)&(64,16,0,0)&0\\
(5,8,40)&(320,0,80,0)&(64,0,16,0)&1\\
(5,8,40)&(480,160,0,0)&(112,48,0,0)&8\\
(5,20,20)&(160,0,0,0)&(32,0,0,0)&0\\
(5,15,15)&(360,120,0,0)&(56,24,0,0)&*\\
(5,15,15)&(360,120,56,32)&(104,40,16,8)&1
\end{array}
\]

\paragraph{The row marked with a star.}
Here $F=15\phi^2$, $B=\phi^4$,
$s=Q=3/5$. On the two normalized Fourier
vectors at five the compressions of $\sqrt5S$
and $\sqrt5 V$ for $V=ST^2 S$ are symmetric
contractions of the form
\[
        \begin{pmatrix}x&u\\u&r\end{pmatrix},
        \qquad \begin{pmatrix}w&-u\\-u&-r\end{pmatrix},
               \qquad u^2=4/9 .
\]
Indeed $u=\sqrt5\,\widehat v_5$. The four
supplementary labels are fixed locally at two
by odd isolation (Corollary~\ref{li:support}).
Thus the corresponding $V$ entries on the
mode are obtained from the $S$ entries with
the factor $-1$ at two by the unit Bruhat
formula at the odd primes.

Let $R$ be the diagonal $S$ entry at the chosen
supplementary label. The supplementary square
has entries $ij(R)$ by Galois symmetry, using
multiplicative notation on $G$. Thus
$\Tr R=s$ by the induction row sum and
$15R$ is integral by $15/F=\phi^{-2}$.
Its trace is nine, so
\[
       \Tr_{K/\Q(\sqrt5)}(15R)=(9+h\sqrt5)/2
                    \quad\text{with }h\text{ odd}.
\]
Consequently $r=h/3$ and $1/3\le|r|<1$.
Adding the two lower bounds from positivity
after adding the identity gives
\[
           -x-w\le2-\frac{2u^2}{1-r^2}\le1 .
\]
On the two faithful modes use $H_\eta(1,1)=
\sqrt{2/15}$. We get
\[
       6/5=s+Q\le10^{-7}+1/\sqrt5+2\sqrt{2/15},
\]
a contradiction.

\paragraph{Recovering the four rows.}
For the other six lines set
$[u,v]_F=\Tr_K(uv/F)$.
Take all the nonzero integers $u$ of $K$
with $[u,u]_F<1$, up to sign. The inequality
is strict on character entries by the nonzero
Perron coordinate. Choose a multiset of at most
eight such entries $x_j$, starting with the unit,
and complete by zeros. Require
\begin{equation}\label{eq:q4frame}
     \sum_j [u,x_j]_F[x_j,v]_F=[u,v]_F,\qquad
     \sum_j [x_j,x_j]_F=4 .
\end{equation}
Use the finite list for both $u,v$ and stop a
choice as soon as a diagonal sum exceeds its
target. This is necessary by orthogonality of
the four conjugate character rows. Conversely
the Gram matrix on the selected entries is an
orthogonal projection of rank four. The last
column of the table counts these multisets.

Put $P_{ij}=\delta_{ij}-[x_i,x_j]_F$. This is
the projection onto the other four rows, after
the same column signs. If a column is proportional
to the unit column then the absolute proportion
must exceed one off the unit, by Perron dimensions.
This excludes the last line of the table.
On the remaining nine multisets no sum of the
entries with arbitrary signs, keeping the unit
positive, gives $B$.

\paragraph{Through $10^{22}$.}
Take the same supplementary rays, now with
$1/32\le t\le3/4$ and $N_K(F)\le M^4$.
Require the separate Fourier bound for $v$ and
use \eqref{eq:quarticQ} in \eqref{eq:quarticPH}
at $2,3,4$, using $\Tr_K(F)/4$ as a lower
bound for $D$.

For $D=hW'$ take the rays with $D\le10^{22}$
and other conjugates at most $4000$ by
Lemma~\ref{lem:quarticpositive}. For each match
take $h=\Tr_K(1/W')/s$ integral and divisible
by $k$, since $D/F$ is integral. Require
$D$ strictly largest on both orbits, $N_K(D)$
even and divisible by $\Delta$, integrality
of $D/F$ and square $N_K(D)/N_K(F)$ by the
regular determinant. Use the joint Fourier
bound for $S$. Finally each $U_i$ with $i\ne0$
has Perron value greater than two and strictly
larger than every other evaluation. Indeed
it contains one unit and its support generates
by simplicity, so its fusion matrix is irreducible
with positive diagonal.

This gives $26$ pairs. Checking integrality of
the unit coefficients of products of distinct
$U_i$ leaves
\[
 \begin{array}{c|r|r}
 (a,b,c)&16D&16F\\\hline
 (5,8,40)&(67680,30240,23880,10680)&(320,0,80,0)\\
 (5,20,20)&(960,320,320,160)&(240,80,0,0).
 \end{array}
\]
The second has no multiset in \eqref{eq:q4frame}.
The first has one, without zeros. Complete
the columns by integers $y_i$ of $K$ with
$y_0=1$, $[y_i,y_j]_D=P_{ij}$, taking the
unit ball of this trace form. There are eight
choices. Make the $y_i$ positive by simultaneous
column signs. By character inversion six of
the tensors are nonintegral and both others
have a proper nontrivial fusion subcategory,
contrary to simplicity.

This proves the orbit assertion. A supplementary
codegree of degree four would generate $K$ and
force a character orbit of size at least four,
hence exactly four with field $K$.
\end{proof}
\section{A conductor bound in the positive quartic case}
\label{sec:quarticbound}

Retain the assumptions and notation of
Section~\ref{sec:quarticpositive}. We use the
positive conjugate throughout this section.
The order generated by the units $D/gD$ gives
an improvement on the absolute discriminant test
when two conductors are large.

\begin{proposition}\label{prop:quarticbound}
We have $b<1024$. The tests below leave at most
$500$ fields, of which $92$ are cyclic. At
$D>10^{20}$ they leave at most $209$ fields,
of which $51$ are cyclic.
\end{proposition}
\begin{proof}
As before $N=N_K(D)\ge5\Delta$. The four rows on
this orbit have no zero column, so use one basis
minor and one exchange for each exterior column.
Put $j$ for the nontrivial automorphism over
the quadratic field at $a$ and write $i,k$ for
the other two nonidentity elements. Set
\[
 X=p_j-p_0,\qquad Z=|p_i-p_k|,\qquad
 R=p_j/p_0,\qquad r=p_i/p_k.
\]
By the projection bounds, $X^2+Z^2\le1/b$.
In the cyclic case this is one squared Fourier
coefficient. In the other case it is the average
of two such squares. Since $R$ is a unit inverted
by $j$ and different from one, the relative order
generated by $R$ gives
\[
 \sqrt{bc/a}\le(R-1/R)|r-1/r|
  =XZ(1/p_0+1/p_j)(1/p_i+1/p_k).
\]
Here the relative discriminant has norm $bc/a$
by the tower law. We obtain
\begin{equation}\label{eq:quarticbound}
 p_0\le \frac{(1+p_0/p_j)\sqrt{a/(bc)}}{b\min(p_i,p_k)} .
\end{equation}

Suppose $b\ge1024$. We have $p_0^3\le4/(Ns)$
since some $p_l\ge s/4$. Thus $p_0<.0086$ and
\[
 1/4\le s\le4p_0+1/\sqrt a+2/\sqrt b,\qquad
 \min(p_i,p_k)\ge(s-\sqrt{2/b})/2-p_0>.094 .
\]
In particular $a<43$. By \eqref{eq:quarticbound}
with $p_0\le p_j$ we obtain $p_0<.000134$,
improved to $.000058$ at eight and $.000046$
at five. In the last case substituting
$p_j>1/4000$ gives $p_0<.000027$.

Use \eqref{eq:quarticPH} with the error term
$4(l+1)p_0+4\sqrt{7p_0}$, separating the unit
in $\nu_2$. We have $2s+Q\ge1$ and $4s+Q\ge5/3$
by \eqref{eq:quarticQ}. For the latter combine
$1-2s$ with $2-5s$, the tangent to
$4s+1/s-4$ at $1/3$. The following upper bounds
for the sum of the $H_\eta$ contradict these
inequalities after adding the errors.
\[
\begin{array}{r|c|c}
 a&l&\text{upper bound}\\\hline
 5&4&3/\sqrt5+2\sqrt{17}/32\\
 8&2&2/\sqrt8+6/32\\
 \ge12&4&5/\sqrt{17}+10/32 .
\end{array}
\]
At five in the biquadratic case $c=5b$, since
$5\mid b$ would give $c<b$. In the cyclic case
use the faithful phase at two. In the last line
use $4/\sqrt{12},3/\sqrt{13}$ at twelve and
thirteen.

\paragraph{The field tests.}
Take the conductor triples of
Section~\ref{sec:ncquartic} with the new cutoff.
Test $s\in[x,y]$ in four intervals with endpoints
$1/4,3/10,1/3,1/2,1$. Start with the upper bound
$z=(4/(5\Delta x))^{1/3}$ for $p_0$, also imposing
$10^{-20}$ in the second calculation.
For $d=a,b,c$ use $m_d=1$ except for the two
faithful characters where $m_d=\sqrt2$. By pair
inversion the three nonprincipal reciprocals
are bounded below by
\[
  L_d=\max\{1/4000,w_d/4,w_d/2-z\},
   \qquad w_d=x-m_d/\sqrt d .
\]
Improve $z$ five times by taking the minimum
with the following bounds and recomputing the $L_d$:
\[
 (5\Delta L_aL_bL_c)^{-1},\qquad
 (1+\min(1,z/L_a))\sqrt{a/(bc)}/(bL_b).
\]
Use $x\le4z+\sum_d1/\sqrt d$ and
\eqref{eq:quarticPH} with the error above. For
$l=2,3,4,5$ use the lower bound
\[
 \max\{v_l,(l+2)x-1,(l-2)x+1,(l-5)y+2\},
  \qquad(v_l)=(1,1.29,5/3,2).
\]
These follow from \eqref{eq:quarticQ} and its
tangent, using $2\sqrt7-4$ at three.
In \rankfile{checks/quarticbound.py}{\nolinkurl{checks/quarticbound.py}} round roots up
at scale $10^8$ and new upper bounds for $p_0$
up at scale $10^{10}$. Use the upper bound
of Section~\ref{sec:quarticpositive} for the sums
of the $H_\eta$.
The two counts include both fields at each of
$(40,80,80)$ and $(65,65,65)$ when retained.
The largest remaining middle conductors are
$895,635$ respectively.
\end{proof}

\paragraph{Certifying the extra cyclic fields.}
For the ray calculations we supply the additional
unit witnesses in \rankfile{checks/quartic_field.py}{\nolinkurl{checks/quartic_field.py}}.
In the notation of \cite[\S10.5]{R7} the extra
radical choices are
\[
\begin{array}{c|rrrrrrr}
 a&29&37&65&65&73&89&97\\\hline
 h&5&1&4&8&8&8&4\\
 l&2&6&7&1&3&5&9
\end{array}
\]
with $r=2an$ for $a\equiv5\bmod8$ and $r=an$
otherwise, where $n$ is the squarefree conductor
parameter of Section~\ref{sec:ncquartic}.
Indeed $h^2+l^2=a$. Take the square root $Y$
of $r+(rh/a)\sqrt a$ and its positive companion
as there. For $n=1$ and $a\equiv5\bmod8$ the
element $Y^2/4$ is integral of odd norm
$a(l/2)^2$ so the dyadic conductor exponent is
at most two. It is two by even parity of the
global character, since the odd quartic part is
odd. For $a\equiv1\bmod8$ the radicand is one
modulo four at $n=1$. No odd prime outside $a$
ramifies there, by the determinant of the basis
in \cite[\S10.5]{R7}. Twisting by $n$ gives
the required fields. At $65$ the two radicands
have quotient $33-4\sqrt{65}$, which is not a
square since $66\pm14$ are both nonsquares.
The local character count gives two fields up
to inversion at $65$ and just one for each other
new odd $a$. For $40$ use the two choices in
Section~\ref{sec:trifour}.

For completeness the exponent in the index
test of \cite[\S10.5]{R7} is allowed to grow.
Write $U$ for the totally positive relative unit
with $U>1$ and $U+1/U=(x+y\sqrt d)/2$, with
$d=a$ except for $d=10$ at $a=40$.
For $y>0$ take the least $e\in\{4,6,8\}$ such
that $xd^{e/2}<b^e$. The two logarithm coordinates
are bounded in modulus by $e\log(b/\sqrt d)$.
Every nonzero vector of the relative lattice has
length greater than $\log(b/\sqrt a)/\sqrt2$
by the relative discriminant. Thus at $a\ne40$
the index of the two perpendicular translates is
less than $4e^2$. At $40$ the \rankfile{checks/quarticbound.py}{code} tests $xa^2<b^4$
as before, so the bound $64$ still applies.
Test every odd prime below the index bound by
reduction at auxiliary primes at most $6000$,
and use the quadratic square test at two as in
that reference. This verifies all the witnesses
by integer arithmetic.%

\section{Recovering a table from the quartic projection}
\label{sec:quarticlow}

\begin{theorem}\label{thm:quarticlow}
Suppose the Grothendieck ring is simple and
commutative of rank eight, the field $K=\Q(D)$ is
quartic and $N_K(D)$ is even. If the category has
a spherical structure, then
\[
                         D>10^{200}.
\]
\end{theorem}

By Theorem~\ref{thm:quarticdouble} take a positive
conjugate. The numerical cutoff in this theorem
is for the global Frobenius--Perron dimension.
There is no input list of fusion rings.
The calculation will recover the dimension row
before determining even the fields of the four
other characters. We use the trace metric
\[
       [x,y]=\Tr_K(xy/D),\qquad N=N_K(D).
\]
Write $g=0,1,2,3$ as in \cite[\S10.5]{R7},
with $0$ the identity. In the biquadratic case the
nonidentity elements fix the radicals at $a,b,c$
respectively. In the cyclic case $1$ is the
involution. We use $U_g$ for both the induction
class and its dimension $D/gD$. At a character of
formal codegree $f$ its value is $f/gf$ by
\cite[(2.4)]{R7}. Thus all evaluations needed
for the first step are determined by the
codegrees.

\subsection{The reciprocal mass and the scale}
\label{sec:quarticlowmass}

By Theorem~\ref{thm:quarticpositive} the four other
codegrees consist of rational integers and at most
two quadratic pairs. A pair lies in one of the
quadratic subfields of $K$. Say that its index is
the involution fixing this subfield. In a
biquadratic field choose two \emph{different}
involutions $i,j$ covering all indices, completing
arbitrarily when necessary. Write $k=ij$. Then
\begin{equation}\label{eq:quarticlowzero}
      1+U_k-U_i-U_j,\qquad (U_i-1)(U_j-1)
\end{equation}
are supported on the dimension orbit alone.
If instead a single involution $i$ fixes every
codegree off this orbit, we can use
\begin{equation}\label{eq:quarticlowsingle}
         U_i-1,\qquad U_j-U_k
\end{equation}
for the other two nonidentity indices $j,k$.
This applies in particular to a cyclic field.

\begin{proof}[First step of the proof]
Take the fields of Proposition~\ref{prop:quarticbound}.
Use the positive integral primitive rays $W$ of
\cite[\S10.5]{R7} as in Section~\ref{sec:ncquartic}.
For $D=hW$ take the bound $10^{200}$ at the chosen
place, reduced to $10^{20}$ if the field failed
the second test. Use $4000$ at the other three
places by Lemma~\ref{lem:quarticpositive}.
Require strict maximality of $D$, and of each
$U_g$ for $g\ne0$, with $U_g>2$, as in
Section~\ref{sec:quarticpositive}.

For each of the two elements $Z$ in
\eqref{eq:quarticlowzero}, or in
\eqref{eq:quarticlowsingle} in the cyclic case,
compute
\begin{equation}\label{eq:quarticlowgcd}
    \Tr_K\left(\frac{Z}{W}\prod_{g=1}^3 U_g^{e_g}\right),
                    \qquad 0\le e_g\le3 .
\end{equation}
These numbers belong to $h\Z$, by the unit
coefficient. At least one is nonzero since
$U_1$ generates $K$ by strict maximality and the
trace form is nonsingular. Hence take all divisors
$h$ of their gcd with
\[
         \Tr_K(1/W)<h\le4\Tr_K(1/W).
\]
Require the four dimension bounds, $\Delta\mid N$,
$N\ge5\Delta$, even $N$, and $d_\eta|\widehat p_\eta|^2
\le1$ on all nontrivial modes. Retain the choices
of $i,j$ for which the tests pass, counting $D$
just once on this ray.

Use the scalar test of \eqref{eq:quarticQ}
with $L=s^2+(1-s)^2$, first replacing the last
term by its equal value $4s-3+2(1-s)^2/(1-L)$.
Require the lower bound at most one and use it
in \eqref{eq:quarticPH} for $l=2,3,4,5$. With
$m=\Tr_K(D)/4$, we may use the error
$(l+1)/m+4\sqrt{7/m}$. Indeed there is no
nontrivial invertible by simplicity, so each
nonunit simple has dimension at least $\sqrt2$
and $D\ge15$. For $g\ne0$ the class $U_g$
contains the unit and has dimension different
from one, so $D/gD\ge1+\sqrt2>12/5$.
Thus $m/D\le9/16$ and
\[
 D\left(\frac{l+1}{m}+4\sqrt{7/m}
       -\frac{4(l+1)}{D}-4\sqrt{7/D}\right)
 \ge -40/3+4\sqrt{105}/3>0 .
\]
This bounds the error of
Proposition~\ref{prop:quarticbound}.
In \rankfile{checks/quarticlow.py}{\nolinkurl{checks/quarticlow.py}} this gives
$472801$ ray iterations, $4336$ scales before
the scalar test and $3480$ after it.
\end{proof}

\paragraph{Rational codegrees.}
Each divides $h$ because $D/f$ is integral.
They are at least four. Two would give $L>1$
by the $S$ column on the invariant sum $x$
of Section~\ref{sec:quarticpositive}. For three,
sum the $m$ labels of this codegree to give $w$.
The column $Sw$ is supported on three-power twists
by Corollary~\ref{li:support}, since these labels
are isolated away from three. On induction $3Sw$
has four entries $m$ at the dimension orbit.
Let $a$ sum its entries on the $m$ labels.
Every entry of $3Sw$ is an integer, being the
sum over this Galois-stable set of the evaluations
on the corresponding forgotten class. Thus we
can rationally average the first twist moment
$\langle w,Sw\rangle=a/3$. All nontrivial
three-power orders contribute at least $-1/2$ on
average. Thus
\[
        4m^2+a^2/m\le9\|Sw\|^2_{\rm ind}\le3m+2a.
\]
This gives $m=1$, $a=1$ with equality. The sum
on induction would be five instead of three.

\paragraph{Quadratic pairs.}
At index $i$ with fundamental discriminant $d_i$
write the pair as
\[
 F_\pm=m(X\pm Y\sqrt{d_i})/2,\quad
 v=(X^2-d_iY^2)/4,\quad u=X/v,\quad r=X^2/v-2.
\]
Use the primitive quadratic rays in
\cite[\S10.5]{R7}, so $Y>0$, $v$ is squarefree,
$u$ is integral, $r=F_+/F_-+F_-/F_+$, and
$1/F_++1/F_-=u/m$. We have $m\mid h$ and
$vm^2\le\sqrt N$, since $D/F_\pm$ are integral.
Consequently $F_+/F_-\le\sqrt N$ as $F_->1$.
This bounds the Pell calculation independently
of the character fields. Check $D/F_\pm$
integral in $K$.

\begin{proof}[Second step of the proof]
Enumerate zero, one or two pairs, with repetition,
and fill the remaining positions by nondecreasing
rational codegrees. Require
\[
    h(1-s)=\sum_{\rm rat}h/f+\sum_{\rm pairs}hu/m.
\]
For a single index also check
\eqref{eq:quarticlowsingle} by \eqref{eq:quarticlowgcd},
and do this for every index if all four are rational.
For different indices use the choices retained
in the first step. Check the unit coefficients
of $U_gU_l$, $g,l\ne0$. Explicitly
\[
    [U_g,U_l]-s+
       \sum_{i\notin\{g,l\}}(r-2)u/m\in\Z ,
\]
where the sum is over pairs. Indeed a single
interchange leaves the reciprocal sum unchanged
and two interchanges contribute $(r-1)u/m$.
Use the joint projection of $S$ at each quadratic
mode, giving
\[
 d_i\left(|\widehat p_i|^2+
    2\sum_{\text{pairs of index }i}
            (1/F_+-1/F_-)^2\right)\le1.
\]
The factor two is the squared coefficient on the
normalized difference of the two labels per pair,
or its sum over a repeated pair. Repeat the scalar
test with the actual induction contribution
\[
    L=s^2+4\sum_{\rm rat}1/f^2+
                        2\sum_{\rm pairs}(u/m)^2 .
\]
Indeed the entries of $Sx$ are $s/2$, $2/f$
and $u/m$, respectively. This gives
$169,92,28$ profiles with zero, one and two
pairs.
\end{proof}

\subsection{The column lattice}
\label{sec:quarticrecover}
Let $P$ be the product of the four supplementary
codegrees, and $M$ the lcm of their rational
contents ($f$ or $m$). Let $A$ denote the image of
the Grothendieck ring under the dimension map.

\begin{lemma}\label{lem:quarticloworder}
For any full suborder $B\subseteq A$,
\[
      N\mid P\disc(B),\qquad
       M\Tr_K(B/D)\subseteq\Z .
\]
\end{lemma}
\begin{proof}
Use the determinant of the ordinary based scalar
product. Let $L_0$ be the integral kernel of
the dimension map. As in \cite[Lemma~2.5]{R7},
$N=\disc(A)\det\operatorname{Gram}(L_0)$.
On the orthogonal four-dimensional summand
corresponding to the supplementary characters,
the projected order has Gram determinant
$|\disc(A')|/P$ where $A'$ is its image in
the product of character fields. This is just
the sum of the trace forms divided by their
respective codegrees, with conjugation on the
second argument. The projected lattice is the
dual of $L_0$, since $L_0$ is primitive in the
unimodular based lattice. This proves the
divisibility.

For the second assertion take a lift in the
based ring and subtract the four supplementary
terms in its unit coefficient. A rational
codegree has denominator dividing $M$ after
summing the character values on the orbit.
On a quadratic pair first take the trace down
to the field of the pair. There $m/F_+$ is in
the codifferent. Indeed the relative-to-$\Q$
trace against $1$ and $(d_i+\sqrt{d_i})/2$ is
integral by the quadratic ray formula, or use
the squarefree norm $v$ supported at ramified
primes. Thus $M$ clears the denominators here
as well.
\end{proof}

\begin{proof}[Third step of the proof of Theorem~\ref{thm:quarticlow}]
We describe \rankfile{checks/quarticrecover.py}{\nolinkurl{checks/quarticrecover.py}}.
Start $B$ with the order generated by $D$, the
$U_g$ and the $D/f$ for all supplementary
codegrees. All belong to the image order by
induction. Adjoin the dimensions as they are
selected and check Lemma~\ref{lem:quarticloworder}
at every step. In adjoining $y$ use $B+By+By^2+By^3$
by the characteristic polynomial.

Enumerate nonunit dimensions $y$ from the integers
of $K$ with
\[
    [y,y]\le1,\quad y>1,\quad
    -y\le gy<y\ (g\ne0),\qquad D/y\in\mathcal O_K .
\]
The first bound is column orthogonality.
The next two use simplicity, applying Perron
simplicity to the unit plus the simple and its
dual. The last bound is \cite[Theorem~1.1]{BSP}.
For the trace form restrict the lattice first.
It must pair integrally with every dimension
of an integral class supported only on the
Perron orbit. Take the elements of
\eqref{eq:quarticlowzero} for two different
indices and those of \eqref{eq:quarticlowsingle}
for just one. For four rational codegrees take
all the $U_i-1$. For each quadratic pair, if the
indices occur without repetition, take also
\[
                (T-1)(T^2-rT+1),
\]
where $T$ is a translate $U_g$ interchanging that
pair alone. In each instance include products
by the monomials of \eqref{eq:quarticlowgcd}.
Intersect with the resulting trace congruences
by integer row operations, then use completion
of squares on the remaining lattice.

Let $G$ be the Gram matrix of $[\ ,\ ]$ on the
radical basis, and $v_y$ the column of coordinates
of $16y$. We seek a multiset of seven columns
such that
\begin{equation}\label{eq:quarticlowframe}
     \sum_{y\ne1} v_yv_y^t
            =256 G^{-1}-v_1v_1^t.
\end{equation}
Indeed the map from the based space to the
dimension factor is an orthogonal projection
in the trace metric. In decreasing order of the
\emph{squares} of the first coordinates, subtract
one outer product at a time. The residual matrix
must be positive semidefinite of rank at most
the number of missing columns, and the first
square to be subtracted is at least the average
of those still required. At the last step use
a lookup of the residual outer product.
This gives $330$ multisets on $30$ profiles.
\end{proof}

\subsection{Completion in three free variables}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticlow}]
If all four supplementary codegrees are distinct,
the corresponding character fields are exactly the
fields of their codegrees. Thus
$NP\Delta\prod d_i$ is a square, with one factor
$d_i$ per quadratic pair, by the determinant of
the regular trace form. After this test $264$
lists remain. Write $d_i'$ for the dimensions on
such a list including the unit, and use all
involutions $i\mapsto i^*$ preserving the list.
There are $361$ choices in total.

Set $R_i=1-[d_i',d_i']$ and take $B_0$ the
largest of the rational supplementary codegrees
and the sums $F_++F_-$ of the supplementary pairs.
For the symmetric tensor
$C_{ijk}=\tau(X_iX_jX_k)$ we have
\begin{align*}
 |C_{ijk}-[d_i'd_j',d_k']|^2&\le B_0 R_iR_jR_k,\\
 \sum_k C_{ijk}^2-[d_i'd_j',d_i'd_j']&\le B_0R_iR_j.
\end{align*}
Indeed by character inversion the second left
side is the squared length in the supplementary
factor. Each normalized column has squared
length $R_i$ there. Multiplying the entries of
two such columns costs a factor $\sqrt f$ at
a codegree $f$. This proves the second bound,
and the first follows by Cauchy--Schwarz.

For each pair $i,j$ off the unit impose
$C_{ij0}=\delta_{i,j^*}$ and
\[
           \sum_k C_{ijk} d_k'=d_i'd_j' .
\]
Choose four independent nonunit columns, checking
existence on every list. This leaves three
nonnegative integer variables with the indicated
intervals. Check both bounds and integrality and
nonnegativity of all the entries after substitution.
Identify triples under permutation and simultaneous
duality. For $12$ choices every product has a
possibility. Match them by equality on shared
triples, giving eight tensors. Of these four are
associative. Finally
\[
 \sum_{ijk} C_{ijk}^2-\Tr_K D
       =\sum_{\rm rat}f+\sum_{\rm pairs}(F_++F_-)
\]
by taking the trace of the Casimir in the regular
representation. The two sides in the four cases are
\[
\begin{array}{c|r|r|r|r}
(a,b,c)&4\Tr_K D&\text{left}&\text{right}&
      \text{occurrences}\\\hline
 (8,12,24)&526848&80&64&2\\
 (8,16,16)&2560&43&40&1\\
 (8,16,16)&2560&43&44&1
\end{array}
\]
so none has the required codegrees.
\end{proof}
\section{Two large supplementary codegrees in degree four}
\label{sec:quarticthird}

In this section we retain the hypotheses of
Theorem~\ref{thm:quarticlow}, so $D>10^{200}$.
The third rotation restricts how many of the four
codegrees outside the dimension orbit can be large.
We count positions with multiplicity.

\begin{theorem}\label{thm:quarticthird}
At most one supplementary codegree is at least
$10^8$. If all four are rational, at most one
is at least $10^4$. Moreover, if one member of a
quadratic pair is at least $2000$, both positions
outside that pair are less than $2000$.
\end{theorem}

\subsection{Three rotations and the dimension gap}

Work in the positive center and use $s,Q,t,x,L$ of
Section~\ref{sec:quarticpositive}. Write $P_i$
for the four dimension labels, $V=ST^2S$ and
\[
 U=(ST^3S+ST^{-3}S)/2,\qquad
 R=\langle x,Ux\rangle,\qquad W=U_{00}.
\]
On each supplementary character orbit of size $m_i$
let $u_i,v_i$ be the sums of $1/f,\chi(\nu_2)/f$.
By \cite[Lemma~7.1]{R7} the latter quotients belong
to $K$, by symmetry and integrality of the second
indicator at an insertion of twist one. We have
\[
 s=1-\sum u_i,\qquad Q=1-\sum v_i,\qquad
 L=s^2+4\sum u_i^2/m_i.
\]
In particular the same expressions work if two orbits
are combined when they have the same average reciprocal.

Use $H_\eta(l,m)$ as in Section~\ref{sec:quarticpositive}
and put $J_\eta^*(l,m)=J_\eta(l,m,1)/\sqrt{d_\eta}$
with the numerator of Section~\ref{sec:octthird}.
For all coefficients below, with $\epsilon=10^{-7}$,
\begin{align}
 ls+mQ &\le \sum_{\eta\ne1} H_\eta(l,m)+\epsilon,\label{eq:q3a}\\
 4W &\ge ls+mQ+R-\sum_{\eta\ne1}J_\eta^*(l,m)-\epsilon/2,\label{eq:q3b}\\
 R &\ge\max\{4L-s-Q-1,12L-5s-3Q-3,\nonumber\\
   &\hspace{42mm}5s-2Q-2,s+(Q-1)/2\}.\label{eq:q3c}
\end{align}
Indeed the first two follow by Fourier inversion
as in \cite[\S10.2]{R7} with the local improvement
at three of Section~\ref{sec:octthird}. On the four
labels the three matrices have entries depending
only on $ij$, by insertion, symmetry and Galois
conjugation. The real part of the third indicator
at these insertions belongs to $\tfrac12\Z$.
The error needed is at most
$4|l|/D+4|m|\sqrt{8/D}$. The last two terms
in \eqref{eq:q3c} follow from
\cite[Lemma~3.11]{R7}. For the first two, take
the rational average of the powers $1,2,3$ of
a twist in $Sx$ as in \cite[\S10.7]{R7}.
Their averages have the form $(ace,bce,ade)$ with
\[
 (a,b)=(1,1),(-1,1),(0,-1),(0,0),\quad
 (c,d)=(1,1),(-1/2,1),(0,-1/2),(0,0),
\]
and $-1/4\le e\le1$. Substitution proves both
bounds pointwise, using weight one in place of $L$
on induction and zero elsewhere.

On the $209$ fields of Proposition~\ref{prop:quarticbound}
we have, at $(l,m)=(4,1)$,
\[
 \sum H_\eta<3.471,\qquad
 \sum H_\eta+(\sqrt{3/2}-1)\max H_\eta<3.8 .
\]
As in Lemma~\ref{lem:quarticpositive}, $1/5<t\le3/4$.
For a rational codegree $f$ of orbit size $r$ put
$A=fv_i$. Then
\begin{equation}\label{eq:q3rat}
 A=r\ (f\ \text{odd}),\qquad A\in2\Z\ (f\ \text{even}),
 \qquad 4A^2+(rf-4A)^2/4\le rf^2.
\end{equation}
Indeed use Theorem~\ref{li:invariance} and Proposition~\ref{li:rotation}
on the sum of the orbit labels for odd $f$. For
even $f$, the sum of formal rows is integral,
its square equals $f$ times itself and its unit
entry is $r$. Apply second rotation parity.
For the last inequality apply $V$ to the label
sum. It takes the value $A/f$ at each $P_i$,
and the remaining four induction entries sum to
$r-4A/f$ by invariance of the induction vector.

\begin{lemma}\label{lem:q3large}
If $F_+\ge2000$ in a quadratic pair $F_+>F_-$,
then neither codegree outside this pair is at
least $2000$.
\end{lemma}
\begin{proof}
Put $w=(l+m\chi(\nu_2))/f$. For a quadratic pair
of discriminant $d$ replace $H_\eta$ at its
quadratic mode in \eqref{eq:q3a} by
\begin{equation}\label{eq:q3diff}
 \sqrt{H_\eta^2-2(w_+-w_-)^2}.
\end{equation}
Indeed project also on the normalized difference
of the two labels, as in \eqref{eq:quarticdouble}.
The differences add in squared norm when both
pairs have this index. This remains valid if a
single orbit covers the same pair twice. Its
character field meets $K$ in the quadratic field
by Theorem~\ref{thm:quarticpositive}, so the
two $w$-values are repeated. Equivalently use
the Fourier projection on all four positions.

At $(4,1)$ a position of codegree at least $2000$
has $|w|\le4/f+\sqrt{8/f}<.066$. A singleton
has $w\le1$ by \eqref{eq:q3rat}, using $f\ge4$
and treating $4,5,6,7$ separately. In
\[
           5=4s+Q+\sum w
\]
write the sum on each large pair as
$2w_+-(w_+-w_-)$. Combining the difference
with \eqref{eq:q3diff} costs at most
$\sqrt{1+n/2}\,H_\eta$ at a mode with $n$
such pairs, by Cauchy--Schwarz.
With two large pairs we obtain
\[
       5\le3.471+2\cdot .225\cdot1.415
                     +4\cdot .066+\epsilon ,
\]
impossible since every quadratic $H_\eta(4,1)$
is at most $\sqrt2$. With one and an additional
large rational position we get
$5\le3.8+1+3\cdot .066+\epsilon$, also impossible.
Here two equal large rational positions can be
bounded separately by $.066$.
\end{proof}

\begin{lemma}\label{lem:q3gap}
Suppose every nonprincipal codegree is at most
$B=10^{-4}\sqrt D$. Then $W\le1/7+10^{-40}$.
The denominator seven can be replaced by eight
if the complementary span contains an integral
row with unit entry zero or one and tail of
squared norm three or five.
\end{lemma}
\begin{proof}
Use the third indicator as in \cite[\S10.7]{R7}.
For each simple $X$,
\[
           d_X(W-d_X^2/D)\le2\sqrt B .
\]
Indeed $\Re\nu_3(X)\le[X^3:1]$. Inverting on
both sides gives the indicated principal terms.
In the cubic sum off the principal row use
$|\chi(X)|\le\sqrt B$ and column orthogonality.
For the indicator sum use Cauchy--Schwarz with
the other normalized rows and the vacuum column
of $U$, of norm at most one.

If $W>.12$, every $d_X$ is at most $20\sqrt B$
or exceeds $.05\sqrt D$. The smaller class is
closed under duality and tensor products since
$400B<.05\sqrt D$. It cannot exhaust the category.
By simplicity all seven nonunits are in the
larger class. With $d$ their least dimension we
obtain $W\le d^2/D+10^{-40}/2$.
In the presence of the integral row write the
seven dimensions as $d(1+x_i)$, $x_i\ge0$.
The tail coefficients have odd sum and absolute
value at most two. Orthogonality gives
$2\sum x_i\ge1-1/d$, so $D/d^2\ge8-1/d$.
This proves both bounds.
\end{proof}

\paragraph{Other integer combinations.}
For $3\nmid\disc K$ one may use \eqref{eq:q3b} with
$U_h$ and the modified bounds of Lemma~\ref{lem:thirdparts}.
Write $R_h,W_h$ for the entries $R,W$ taken with
$U_h$ instead of $U$. The upper bounds from the
dimension gap apply to $W_h$ as well. Indeed
$b_h(\nu_3(X))\le [X^3:1]$ and $\|U_h\|\le2$, so the
error $2\sqrt B$ becomes at most $3\sqrt B$. For $W_h>.12$ use
$27\sqrt B$ and $.08\sqrt D$ as cutoffs, since
$27(.12-.08^2)>3$ and $27^2B<.08\sqrt D$.
When all nonprincipal codegrees are at most
$10^{-8}\sqrt D$, take this smaller value of $B$.
For $W_h>.04$ we can then use $100\sqrt B$ and
$.1\sqrt D$. In particular this applies if the
supplementary lengths are below $10^4$, since
$D_i<4000$ for $i\ne0$ by Lemma~\ref{lem:quarticpositive}.
No lower estimate for $R$ from \eqref{eq:q3c}
is assumed for these other rotations.

\paragraph{One or two isolated rational nines.}
Suppose the only supplementary lengths of norm
divisible by three belong to $j=1,2$ rational
characters of length nine. Put $Z=ST^3S$ and
$e_i=9Z_{0,i}$ at the nines. For one of $h=3,-3$ we have
\begin{equation}\label{eq:qstar9}
         R_h\ge s+j/9 .
\end{equation}
Indeed $e_i=(3a_i+i\sqrt3\,b_i)/2$ with
$a_i,b_i\in\Z$ of the same parity by
Corollary~\ref{li:support} and Proposition~\ref{li:rotation}. On the four dimension
positions the corresponding entries of the full
complex column are all $e_i/9$, by insertion and
the rational character. The $S$ entries from the
nines to every other supplementary label vanish.
The denominator divides nine by rationality and the
other codegree clears it, so an entry would have to
be integral, of modulus less than one. The same
vanishing holds for $Z$. Each nine is fixed away
from three and every such other label is fixed at
three, so their pairing is unchanged by local
operators on the nine.
The $V$ entries at the nines agree with those of
$S$ by odd isolation. On $C$, the sum of the nines,
the entries at the individual nines of
$(U-S+(I-V)/2)C$ are therefore
$2/3-4\Re e_i/9$. Positivity gives $\sum a_i\le j$,
with equality only if each $a_i=1$.

For $\sum a_i\le0$ there is nothing left to check.
For $\sum a_i=1$ the sum of the $b_i$ is odd.
For $\sum a_i=2$ we have $j=2$ and both $a_i=1$.
Then $|b_i|=1$, since projecting the scaled column $9Z_{\cdot,i}$
on the dimension positions and the sum of the nines
gives $4|e_i|^2+|9-4e_i|^2/2\le81$.
If the two characters agree in residue at three,
then $b_1\equiv b_2\bmod3$ by the integral
$\zeta_3$ coefficients of the indicators.
If their residues differ, each requires a dimension
partner and its block contains no other supplementary
label. Let $k_i>0$ count the dimension labels in it.
Each nine is fixed away from three and both block sums
are fixed at three. Pairing the $Z$ column of each nine
with the opposite block sum gives
$k_2 e_1=k_1 e_2$ by symmetry. Thus again $b_1=b_2$.
Consequently $\sum a_i\le |\sum b_i|$ in every case.
Thus one sign makes the sum of the evaluations
at the nines nonpositive. The other supplementary
entries at the vacuum sum to their reciprocal mass
by Proposition~\ref{li:rotation}, using the same Bruhat
translate on each complete orbit. Invariance of
the induction sum now proves \eqref{eq:qstar9}.

\subsection{The two remaining positions}

\begin{proof}[Proof of Theorem~\ref{thm:quarticthird}]
Suppose two supplementary codegrees are at least
$10^8$, lowering the threshold to $10^4$ when
all are rational. By Lemma~\ref{lem:q3large}
we can remove two rational positions or an
entire quadratic pair, leaving two rational
positions or a quadratic pair below $2000$.
Here and below the bound $2000$ concerns the
remaining quadratic pair only.

The hypothesis of Lemma~\ref{lem:q3gap} holds.
Indeed $\sqrt{N_K(D)}<7100\sqrt D$ since
$p_j>1/2000-1/D$ at the three other places
and one is at least $(1/4-1/D)/3$.
A rational supplementary codegree has fourth
power at most $N_K(D)$. If both members of a
quadratic pair are at least $10^8$, their product
is at most $\sqrt{N_K(D)}$ as in
Section~\ref{sec:quarticlowmass}.

\paragraph{Short relations.}
For a remaining pair of conjugate characters
$\chi,\chi'$ of quadratic discriminant $\delta$,
the integral row $J=(\chi-\chi')/\sqrt\delta$
has unit entry zero and squared length
$(f+f')/|\delta|$ by orthogonality. This integer
is at least two by orthogonality with the
dimension row. At $f=f'=4$ only $\delta=-4$
is possible. Then the real part is integral
of squared length two with unit entry one,
impossible since no nonunit has dimension one.
At $f=f'=6$ the possibilities are $-3,-4$.
At $-4$ the row $J$ is antisymmetric under
duality and cannot have squared length three.
At $-3$ the row $(\chi+\chi'-J)/2$ is integral
of squared length four. Thus we may use eight
in Lemma~\ref{lem:q3gap} whenever a remaining
codegree is six, including a rational character
of this length.

We omit two fives by Theorem~\ref{thm:quarticrepeat}
below. Its argument at five uses only the first
rotation and is independent of this enumeration.

\paragraph{The scalar tests.}
Here are the full ranges of the calculation in
\rankfile{checks/quarticthird.py}{\nolinkurl{checks/quarticthird.py}}. In \eqref{eq:q3a}
use
\[
 (1,0),(0,1),(1,\pm1),(2,\pm1),(3,1),(4,1),(5,1).
\]
In \eqref{eq:q3b} use $20(l,m)$ in the list
\[
 (20,20),(25,20),(28,20),(30,20),(36,18),
 (40,18),(50,16),(60,20),(80,20),(100,40).
\]
Compute phases by the characters of
Section~\ref{sec:octthird}, now using the three
nontrivial characters of each quartic field.
Round square roots up at scale $10^8$ and use
the joint upper bounds of that section.
In each interval for $s,Q$ use a lower bound
$L_0$ for $L$. Require $2L_0\le1+s$ and apply
\eqref{eq:quarticQ}, using $4s-3+2(1-s)^2/(1-L_0)$
as the last lower bound. Take lower endpoints
for $s$ and $1-s$ separately here.
For \eqref{eq:q3b} insert each linear form
in \eqref{eq:q3c}, minimize the combined affine
expression on the box and allow total error
$\epsilon$ in comparing with $4/7$ or $4/8$.

For remaining rational $4\le f\le g$ we have
$f<20$ since $t>1/5$. Treat $g\ge120$ in a
single interval by setting $1/g\in[0,1/120]$.
Use the remaining mass $1/f+1/g$ with an extra
$[0,2/10^4]$ for the removed positions. In $L$
use the lower endpoints throughout. Use
\eqref{eq:q3rat} for the contributions to $1-Q$
at exact $f,g$, allowing also the orbit of size
two for $f=g>4$. For the unknown positions of
total mass at most $r$ the absolute error in $Q$
is at most $\sqrt{8r}$ by Parseval. This includes
the last interval for $g$. There are $1781$
boxes before the field tests and none after them.

\paragraph{A remaining quadratic pair.}
Write
\[
 F_\pm=(T\pm B_0\sqrt d)/2,\quad N_0=F_+F_-,
       \qquad \chi_\pm(\nu_2)=(a\pm b\sqrt d)/2.
\]
We have $F_+\le2000$, $T/N_0\ge.1999$.
The ratio $F_+/F_-$ is a nonidentity totally
positive unit so
$B_0\sqrt d/T\ge1/\sqrt5$. By \eqref{eq:q3diff}
at $(1,0)$ we have $2d^2 B_0^2\le N_0^2$,
giving $d\le64$. Use the quadratic rays of
Section~\ref{sec:quarticlowmass} and require
$T/d$ integral and at least two by the row $J$.
For $T/d=3$ use eight in
Lemma~\ref{lem:q3gap}. In $s$ subtract at most
$2/10^8$ for the removed positions, so the error
in $Q$ is at most $1/2500$. For $L$ use
$s^2+2(T/N_0)^2$ at the lower endpoint.
The tests up to \eqref{eq:q3a} at $(1,0)$
give $35$ choices of $(d,T,B_0)$.

Put
\[
 v=\frac{aT-dB_0 b}{2N_0},\qquad
 z=\frac{aB_0-bT}{2N_0}.
\]
Thus $Q$ is within the stated error of $1-v$.
By Parseval, the column norm on the label sum
and \eqref{eq:q3diff} at $(0,1)$, use
\begin{align*}
 a^2,\ db^2&\le8T,\qquad
 T(a^2+db^2)-2dabB_0\le32N_0,\\
 4v^2+(1-2v)^2&\le2,\qquad
 2d^2z^2\le\gcd(4,d).
\end{align*}
Take the full ranges $|a|\le\sqrt{8T}$ and
$|b|\le\sqrt{8T/d}$. The initial interval tests
leave $4369$ choices including $a,b$.
Use \eqref{eq:q3diff} with
$(w_+-w_-)^2=d(lB_0/N_0+mz)^2$ in the field
tests. No choice remains.
\end{proof}

\subsection{The local Weyl element at one or two nines}

\begin{lemma}\label{lem:qones3}
In the positive quartic setting of
Theorem~\ref{thm:quarticthird} suppose there
are $r=1,2$ rational supplementary characters
of length nine. Assume all other supplementary
lengths are units at three, allowing also a
conjugate quadratic pair of valuation $1/2$
ramified at three. Let $u_\eta$ be the
expectations of $S_3$ on the three nonconstant
unit Fourier vectors on the dimension positions.
\begin{enumerate}
\item If $r=1$ and three is unramified in $K$,
then $u_\eta\in\{0,2/3\}$ and at least one
vanishes. In the cyclic case the quadratic
one vanishes.
\item If three ramifies in the biquadratic
field $K$, then for $r=1$ all three vanish.
For $r=2$, the mode unramified at three has
$u_0\in\{-1/3,1/3,1\}$. The other two modes
have $u_j=\mathrm i\epsilon_j/\sqrt3$,
$\epsilon_j=\pm1$. These signs agree exactly
when $u_0=1/3$.
\end{enumerate}
In all these cases the term $H_\eta(l,n)$ in
\eqref{eq:q3a} may be multiplied by
$(1+u_\eta)/2$ at every mode unramified at
three.

In the ramified case with $r=2$ put
$Y=(ST^3S-ST^{-3}S)/(2\mathrm i\sqrt3)$,
as in Lemma~\ref{lem:thirdparts}.
For an operator $A$ write $A_\eta$ for its
expectation on the corresponding mode.
When $3\mid d_\eta$ write $\eta_*$ for
the part of $\eta$ away from three. Then
\begin{equation}\label{eq:qones3y}
       U_\eta=0,\qquad
       Y_\eta=\epsilon_\eta\eta_*(3)S_\eta.
\end{equation}
On the unramified mode $\eta_0$ at $u_0=1$
we have $U_{\eta_0}=\eta_0(3)S_{\eta_0}$
and $Y_{\eta_0}=0$.
\end{lemma}
\begin{proof}
Each nine $H$ is fixed away from three, so
$S_3 H=SH$ has entry $1/9$ on each of the
dimension labels $P_i$. Other supplementary
labels of unit length at three are fixed there.
For the possible ramified pair $C_+,C_-$ its
sum is fixed by Theorem~\ref{li:half}.
In fact these are the only two positions of local twist one
in their geometric block. Thus among supplementary labels
only the nines couple to the $P_i$ under $S_3$.

The dimension block of $9S_3$ is a symmetric
translation matrix since the local diagonal
action at three has order dividing two and
the other diagonals commute with $S_3$.
Write $(m_i)$ for its first column.
Each dimension position meets a nine in
residue by Lemmas~\ref{lem:pureprime}
and~\ref{lem:localinertia}. The simultaneous
units therefore give the same residue on the
ratios of dimension codegrees as at a nine.
As in \eqref{eq:qt5n}, tame inertia and
$9s\equiv-r\bmod3$ give $v_3(D)=2$ and
common residue $-r$ for the four $9/i(D)$.
Thus the $m_i$ are algebraic integers of
sum $9-r$ by Lemma~\ref{lem:localcolumns}
and the induction sum. Moreover
\[
                    m_i\equiv-r
\]
in residue at three. Indeed, the entries on
induction of a column of $S_3$, multiplied by
the respective codegrees, are evaluations of a
class integral over the splitting valuation
ring at three. This follows from
$S_3=S S_*^{-1}$, with $S_*$ the other local
factors, by Theorem~\ref{thm:localintegral}.
Its value at each nine for the first column
is one, proving the congruence.

Suppose $r=1$ and three is unramified in $K$.
The $m_i$ are rational by
Lemma~\ref{lem:localcolumns}. For a quadratic
mode the expectation is $(2(m_0+m_i)-8)/9$
for the nonidentity element in its kernel.
The numerator is a multiple of six, so the
spectrum in $[-1/3,1]$ gives zero or $2/3$.
In a cyclic field the same holds for the two
remaining modes. Indeed by symmetry their
numerator is $m_0-m_i$, even and divisible
by three. As $4m_0=8+9\sum_{\eta\ne1}u_\eta$,
an even number of these expectations is nonzero.

In the ramified biquadratic case write $j$
for the inertia generator. In pairs related
by $j$ the entries are
\[
             a\pm b\sqrt{-3},\qquad
             c\pm e\sqrt{-3},\qquad
             2a+2c=9-r ,
\]
by the same Galois formula, starting at the
identity. Hence $2a,2b,2c,2e$ are integers,
with $2a\equiv2b$ and $2c\equiv2e$ modulo two.
Subtract from the first column the column
shifted by $j$. The corresponding integral
class has zero evaluations on the supplementary
axes. The unit coefficient of its square gives
\[
      \sum_i \frac{i(D)}9(m_i-m_{i+j})^2
                                             \in9\mathcal O .
\]
Divide by three and reduce. Since $i(D)/9$
has common nonzero residue, $b^2+e^2\equiv0$
modulo three. Thus three divides both $2b$
and $2e$. At the two modes nontrivial on $j$
the local projection bound $1/\sqrt3$ gives
$|2b\pm2e|\le3$.

For $r=1$ parity now forces $b=e=0$. Hence
$a,c$ are integers congruent to $-1$ modulo
three, and $(2a-2c)/9\in[-1/3,1]$ gives
$a=c=2$. For $r=2$ precisely one of $2b,2e$
is $\pm3$ and the other is zero. Now
$a,c\equiv1$ modulo three, giving
$2a=2,5,8$ by the same interval for
$u_0=(2a-2c)/9$. The two remaining signs
agree precisely at $2a=5$, as asserted.

At a mode unramified at three the local
factor for both terms of \eqref{eq:q3a}
is the compressed Weyl element with eigenvalues
$x=1,-1/3,0$. Apply the estimate at the other
primes on each eigenspace and use
$|x|\le(1+x)/2$, as in
Section~\ref{sec:sixnine}. Opposite frequencies
have the same expectation, so Cauchy--Schwarz
gives the stated multiplier.

Finally at each ramified mode for $r=2$ the
local Weyl expectation attains the operator
norm on the type. Thus the vector has local
level dividing three by \eqref{li:levels},
and the compressed Weyl element acts on it
by $\mathrm i\epsilon_\eta/\sqrt3$. Both
local third rotations act by $-1$ there.
Away from three Bruhat gives the Weyl factor
times the two opposite phases $\eta_*(\pm3)$,
since the complementary character is odd.
Taking the sum and difference proves
\eqref{eq:qones3y}. At $u_0=1$ the mode is
fixed by the local group, giving the last
assertion by the same calculation.
\end{proof}

\begin{lemma}\label{lem:qramnine}
In Lemma~\ref{lem:qones3} take two rational nines and
assume both remaining supplementary lengths are units
at three. The following data are impossible. We list
the three conductors with the one prime to three first,
and allow $10^{-7}$ in the upper bound for $4W$.
\[
\begin{array}{c|c|c|c}
(d_0,d_1,d_2)&s&Q&4W\ \text{at most}\\ \hline
(8,12,24)&67/144&47/72&2/5\\
(5,12,60),\ (8,12,24),\ (28,12,21)&19/36&5/18&2/5\\
(17,12,204),\ (44,12,33)&19/36&5/18&16/33
\end{array}
\]
\end{lemma}
\begin{proof}
Write $v$ for the unit Fourier vector of conductor
$d_0$ and $u=u_0$ as in Lemma~\ref{lem:qones3}.
We need the local third rotation
\[
 Z_{(3)}=S_3 T_3^3 S_3,\qquad
 g=9\langle v,Z_{(3)}v\rangle,\qquad
 E=e_1+e_2=(3a+\mathrm i\sqrt3\,b)/2
\]
with $e_1,e_2$ as in \eqref{eq:qstar9}.
Thus $a\le2$ and $R=s+2/9-a/6$.
We claim that, in the Eisenstein integers,
\begin{equation}\label{eq:qramnine}
                 g=3G,\qquad G\equiv3-E\pmod4 .
\end{equation}

Indeed the dimension block of $Z_{(3)}$ commutes
with all translations supplied by the diagonals
away from three. Their images already give the
whole group, since no nontrivial character here has
conductor a power of three. At the two ramified
modes the local third rotation acts by $-1$, as
in Lemma~\ref{lem:qones3}. The trivial mode gives
$1-E/9$ by the induction sum, since on the two
nines $Z_{(3)}$ agrees with $ST^3S$ and the two
other supplementary positions are fixed locally.
Consequently
\[
                  9(Z_{(3)})_{00}=(g-9-E)/4 .
\]
Both sides are integral away from three by
Theorem~\ref{thm:localintegral}. At three the
entries on induction of a column of $Z_{(3)}$,
multiplied by the respective codegrees, give the
evaluations of a class over the splitting valuation
ring. Indeed this holds for $ST^3S$ by the insertion
formula and integrality of rotation traces, even at
insertions of arbitrary twist. Remove the complementary
local factors by Theorem~\ref{thm:localintegral}.
In particular $9(Z_{(3)})_{00}$ is also integral
at three, as $v_3(D)=2$.

Apply the same statement to $Z_{(3)}v$. The
supplementary coordinates vanish and on the dimension
positions the evaluations are $i(D)g v_i/9$.
The unit coefficient of the square is integral at
three, hence
\[
            \frac{g^2}{9}\cdot\frac14
                            \sum_i\frac{i(D)}9
                      \quad\text{is integral there}.
\]
The last factor is a unit by the common residue
of Lemma~\ref{lem:qones3}. Thus $g/3$ is integral.

To see that $g$ lies in $\Q(\sqrt{-3})$, write its
expectation using $S T_3^3 S^{-1}$, since $S_3^2$
fixes $v$. The modular Galois formula for $S$ acts
on its rows by signed permutations preserving the
line of $v$, as the diagonals translate the dimension
labels. Thus a cyclotomic automorphism with exponent
$k$ changes only the power of $T_3$ from $3$ to
$3k$ in the expectation. This makes no change for
$k\equiv1\bmod3$, since such a unit is a square at
three and we may conjugate by a local diagonal.
This also allows averaging over those powers.
On the part of level dividing three the local third
rotation acts by one. Above this level the lower
characters of conductor nine give the two primitive
cube roots, and higher conductors give zero in the
average, as in Lemma~\ref{lem:thirdparts}.
Reducing $3G-9-E$ modulo four now proves
\eqref{eq:qramnine}.

For $u=-1/3$ the estimate \eqref{eq:q3a} at $(2,1)$,
with multiplier $1/3$ on $d_0$, gives $2s+Q<1.23$.
For $u=1/3$ the multiplier is $2/3$. The bound is
less than $1.46$ in the first row and less than
$1.31$ when $d_0\ge17$. Thus $u=1$ except possibly
in the middle row at $d_0=5,8$.
At $u=1$ we have $g=9$, so $4\mid a$ by
\eqref{eq:qramnine}. Thus $a\le0$. At $d_0\ge17$
use \eqref{eq:qones3y} to get
$4W\ge R-1/\sqrt{d_0}\ge3/4-1/\sqrt{17}>.5$.

It remains to consider $d_0=5,8$, where
$\eta_0(3)=-1$. On the type at three write $x,z$
for the compressed local Weyl operator and the real
part of the local third rotation. On the level
dividing three the pairs are $(1,1),(-1/3,1)$.
Elsewhere $x=0$, $|z|\le1$. Thus $|x-z|\le1-x$.
Away from three the two factors for $S,U$ are
opposite by Bruhat. At the two ramified modes $U$
vanishes. Fourier inversion for $S+U$ now gives
\[
  4W\ge s+R-\frac{1-u}{\sqrt{d_0}}
             -\frac1{\sqrt{d_1}}-\frac1{\sqrt{d_2}}-10^{-7}.
\]
This excludes $a\le0$ in all remaining cases,
in particular $u=1$.

Take $u=1/3$ and $a=1,2$. Write
$G=(r+\mathrm i\sqrt3\,t)/2$. The part of $v$
of level dividing three has squared norm at least
$1/3$, since the Weyl compression vanishes off it.
The local third phases give
\[
            0\le r,\qquad r+3|t|\le6,\qquad
            r\equiv6-3a,\quad t\equiv-b\pmod4 .
\]
For $a=2$ we have $b=\pm2$ by the proof of
\eqref{eq:qstar9}, so $r=0$, $|t|=2$.
Only a third of the squared norm is then at level
dividing three, giving again multiplier $1/3$ in
\eqref{eq:q3a}. For $a=1$ we get $r=3$, $|t|=1$.
Thus two thirds of the squared norm are at level
dividing three and the rest gives a primitive
cube root. Indeed equality in $r+3|t|\le6$
leaves only $1$ and a single primitive cube root.
On the first part $|x-z|=1-x$, on the second
$|x-z|=1/2$. The numerator $1-u$ in the last
bound for $4W$ therefore improves to
$2/3-u+1/6=1/2$. This gives $4W>.44$ in both
fields, a contradiction.
\end{proof}
\section{Repeated short codegrees in degree four}
\label{sec:quarticrepeat}

\begin{theorem}\label{thm:quarticrepeat}
In the simple commutative spherical case of
quartic degree and even norm, neither four nor
five can occur twice as a formal codegree.
\end{theorem}

\begin{proof}
We continue to work in a positive conjugate.
The nonprincipal dimension codegrees need not
be considered for repetitions since $D$ has
four distinct conjugates of degree four.
Write $q=4,5$ and $p=2,5$ respectively. If $w$
is the sum of the $m$ induction labels of
codegree $q$, then
\[
             \beta=qSw\quad\text{is integral},\qquad
             \|\beta\|^2=mq^2 .
\]
Indeed at each label evaluate the corresponding
forgotten class and sum over the Galois-stable
set. The column is supported at twists of
$p$-power order by Corollary~\ref{li:support}.
Its entries at the $P_i$ are $m$. There cannot
be three fours by $t\le3/4$. For five, let $u$
be the sum of the entries of $\beta$ on the
$m$ labels. By rational averaging of the first
twist moment,
\[
              5(4m^2+u^2/m)\le25m+20u .
\]
Completing squares gives $m\le2$.

Suppose $m=2$, with labels $A,B$ and the
remaining two supplementary labels $C,E$.
Write $a,b,c,e$ for the four corresponding
entries of $\beta$. As the sum on induction
is $2q$, we have $a+b+c+e=2q-8$. Averaging
the first moment again gives
\[
 p(16+a^2+b^2+c^2+e^2)\le 2q^2+(p-1)q(a+b),
\]
using $-1/(p-1)$ at nonidentity $p$-power
twists. Thus
\[
        (a-r)^2+(b-r)^2+c^2+e^2\le2,\qquad
        r=q-3.
\]
The four differences sum to $-2$. Two are
$-1$ and two are zero. Equality also shows
that off induction the support has twist
order exactly $p$, with no twist-one entry.

In fact $(c,e)\ne(0,0)$. For the vector $x$
of Section~\ref{sec:quarticpositive} we have
$\langle\beta,Sx\rangle=0$ and
$\langle\beta,T Sx\rangle=4$ by $STS=T^{-1}ST^{-1}$.
The column $Sx$ is rational, so averaging gives
\[
       \langle\beta,Sx\rangle_{\rm ind}=4(p-1)/p .
\]
At $c=e=0$ the left side equals
$4s+2(a+b)/q$, giving $s=1-2/q$ although
two more positive reciprocals occur.

The crucial local condition is that for every
block $Z$ at $p$,
\begin{equation}\label{eq:quarticrepeat}
       \sum_{j\in Z}\beta_j=q\,|\{A,B\}\cap Z| .
\end{equation}
Indeed the decomposition column is the indicator of $Z$.
Sum \eqref{li:pair} for $A,B$ and multiply by $q$.

\paragraph{At five.}
Either the two characters are rational, or
they have field of discriminant five by the row
$J$ of Section~\ref{sec:quarticthird}. Indeed
$|\delta|\mid10$ and $|\delta|\le5$. Two rational
rows are distinct modulo five since the absolute
values off the unit are at most two.
Assume $a=2$, as we may by $(c,e)\ne(0,0)$.
By Proposition~\ref{li:conductor}, a rational $A$ has
just one other local factor in its block, totally
ramified and with maximal projected order.
If this is a dimension factor of degree $j$,
\eqref{eq:quarticrepeat} gives $2+2j=5$.
Otherwise all other entries in the block are
nonpositive. Both alternatives are impossible.

Thus the two rows are conjugate over
$\Q(\sqrt5)$ and $a=b=2$, $c=e=-1$.
The integral row difference divided by $\sqrt5$
has squared norm two, so some coordinate is a
unit at five. The order projected to the ramified
quadratic factor is therefore maximal there,
and the dual with weight $1/5$ is its maximal
ideal. Apply Proposition~\ref{li:conductor} to this factor.
It has exactly one other local factor in its
block, totally ramified. A dimension partner
would require $4+2j=10$, impossible since
$j\mid4$. Every other partner has negative
entries in the column. This excludes five.

\paragraph{At two.}
The two characters are rational by the exclusion
of conjugate fours in Section~\ref{sec:quarticthird}.
They are distinct modulo two. Otherwise their
average is integral with unit entry one and
squared norm two, contradicting orthogonality
with the dimension row.
Each of their blocks must contain a dimension
label by \eqref{eq:quarticrepeat}, since the
other available entries are at most one.
Thus there is more than one place over two
in $K$. In particular a quadratic subfield
splits at two. Indeed the decomposition subgroup
is proper and contained in a subgroup of index
two.

The two other characters are rational as well.
Otherwise Galois symmetry would give $c=e$,
hence $c=e=-1$ and $a=b=1$. But $4Se_A$
is integral with equal entries on $C,E$.
The four entries on $P_i$ already sum to four.
The sum on $A,B$ is $a=1$ by symmetry, leaving
an odd sum on $C,E$.

We may therefore use Lemma~\ref{lem:q3gap} since
the fourth power of each supplementary codegree
is at most $N_K(D)<7100^2D$. We have
\[
     L\ge s^2+1/2+2(1/2-s)^2=3s^2-2s+1 .
\]
From \eqref{eq:quarticQ} use
$2(1-s)^2/(1-L)\ge8(1-s)-8(1-L)$. Thus
\[
       2s+Q\ge8L-2s-3\ge13/8 .
\]
In the field test of Section~\ref{sec:quarticthird},
require a quadratic discriminant equal to one
modulo eight and use \eqref{eq:q3a} at $(2,1)$.
The only triples are
\[
       (5,13,65),\quad(5,17,85),\quad(17,17,17).
\]
They have $\sum J_\eta^*(1,2)<1.975$.
Both comparisons are included in
\rankfile{checks/quarticthird.py}{\nolinkurl{checks/quarticthird.py}}.
Now \eqref{eq:q3b} and \eqref{eq:q3c} give
\[
      4W\ge12L-4s-Q-3-1.975-\epsilon
            \ge23/9-1.975-\epsilon>4/7+.008 ,
\]
contradicting the dimension gap.
\end{proof}
\section{A single character of codegree five or seven}
\label{sec:quarticprime}

The block sums used for repetitions also give an
obstruction at a single character. In this section
a rational character means one with all values
rational. Its codegree can still be shared with
other characters.

\begin{theorem}\label{thm:quarticprime}
In the setting of Theorem~\ref{thm:quarticrepeat}
there is no rational character of codegree seven.
A codegree five requires total ramification at five
in $K$. In this case $v_5(D)=1$, the field is
cyclic with quadratic subfield $\Q(\sqrt5)$,
and the five and all four dimension labels
belong to one residue block.
\end{theorem}

\subsection{The first two blocks}
Take a rational character $A$ of codegree
$p=5,7$. By Theorem~\ref{thm:quarticrepeat}
this covers every five. Write
\[
 \beta=pSe_A,\qquad \beta_{\rm ind}=(1,1,1,1,a,b,c,e)
\]
in the order $P_i,A,B,C,E$. The argument of
Section~\ref{sec:quarticrepeat} gives
\begin{equation}\label{eq:quarticprime}
   a+b+c+e=p-4,\qquad
   4+a^2+b^2+c^2+e^2\le p+(p-1)a .
\end{equation}
The entries are integers, constant on each
Galois orbit. Their sum on the $p$-block of
$A$ is $p$, and on each other block zero.

By Proposition~\ref{li:conductor} the block of $A$ has
just one partner, a totally ramified local
factor with maximal projected order. This
partner must be a dimension factor. Indeed if
it accounts for $j$ of the three other
supplementary labels then $j=1,2$ and
\[
 4+a^2+(p-a)^2/j+16/(3-j)\le p+(p-1)a ,
\]
impossible in either case by completing squares.
If its degree is $j$ on the dimension orbit we
have $a=p-j$. Here $j=1,2,4$ with four possible
only at five by tameness. At a matching place,
reduction of the forgotten $A$ gives
\[
              D_i/p\equiv a .
\]
In particular $v_p(D)=1$. The evaluations of
the simultaneous units $U_g$ give
$D_i/D_l\equiv1$ for all $i,l$. At a
supplementary label $Y$ of codegree $f_Y$ we
also have
\begin{equation}\label{eq:quarticpres}
           \beta_Y\equiv D_i/i(f_Y).
\end{equation}
These are congruences in the splitting residue
field, using the class forgotten from $Y$.
At $j=4$ we have $p=5$ and $K$ is cyclic by tame
inertia. Its quadratic conductor $d$ is divisible by
five and divides the faithful conductor $b_0$.
Every odd prime dividing $d$ is one modulo four,
since the quadratic character is the square of
a quartic character. Suppose $d>5$. By
Theorem~\ref{thm:quarticlow} we may apply
\eqref{eq:q3a} to $2s+Q\ge1$. For even $d$ the
upper bound is at most $6/\sqrt{40}+\epsilon<1$.
For odd $d$ it is at most
$3/\sqrt d+6/\sqrt{b_0}+\epsilon$. Since $d=65$
or $d\ge85$, this leaves only $d=b_0=65$.

\paragraph{Total ramification at five and thirteen.}
For $(65,65,65)$, \eqref{eq:q3a} at
$(1,0),(0,1)$ gives $s,Q\le3/\sqrt{65}+\epsilon<.373$.
Thus $s>.313$ by \eqref{eq:quarticQ}, and the three
remaining reciprocals sum to $4/5-s>.427$.
A genuine quadratic pair lies in $\Q(\sqrt{65})$
since its entries lie in $K$.
The ratio has integral trace $r\ge4$, since trace
three would give $\Q(\sqrt5)$. The reciprocal sum
$u$ on the pair satisfies
$130u^2(r-2)/(r+2)\le1$ by \eqref{eq:q3diff}.
But $\sqrt{3/130}+1/4<.427$, and a rational
codegree is at least four by Section~\ref{sec:quarticlow}.
A four would give
\[
 L\ge s^2+4/25+1/4+2(11/20-s)^2>.611,
\]
contrary to $s+Q\ge3L-1$.

Since five cannot repeat, the three lengths are
integers from six through ten, by $1/3+1/11<.427$.
They cannot all be six since $s>.313$. Two conjugate
sixes would have discriminant $-3$ by
Section~\ref{sec:quarticthird}. Their integral row
difference divided by $\sqrt{-3}$ has squared length
four, impossible for an antisymmetric row on the
unique dual pair. Indeed duality interchanges only
the two imaginary characters, so it interchanges
just two basis vectors. A rational six needs exactly one
totally ramified partner at three by
Proposition~\ref{li:conductor}. Three is inert in $\Q(\sqrt{65})$.
Among the other lengths, two nines are too large by
$1/6+2/9<.427$. A single nine or another rational
six gives nonintegral block mass at three.

Thus all three lengths are seven, since $2/7+1/8<.427$.
Their characters cannot form a cubic orbit. Its field
would be cyclic, hence of square discriminant, whereas
$5\cdot7^3N_K(D)$ has odd valuation at seven by
unramifiedness and invariance of $(D)$, contradicting
Proposition~\ref{li:conductor}. For a rational seven the preceding
partner argument gives $j=1$ since seven is unramified.
Then \eqref{eq:quarticprime} gives $b=c=e=-1$,
contradicting \eqref{eq:quarticpres} at the five.

\paragraph{The split case.}
At $j=1$ inequality \eqref{eq:quarticprime}
excludes five and forces $b=c=e=-1$ at seven.
There is equality, so the noninduction part of
$\beta$ is supported on primitive seventh
twists. Averaging against $Sx$ as in
Section~\ref{sec:quarticrepeat} gives
\[
            12/7=2s+12/7-2(1-1/7-s).
\]
Thus $s=3/7$. The other three reciprocals sum
to $3/7$ and each has codegree of valuation one
at seven. Also each of the three remaining split
dimension factors has just one partner by the
local conductor lemma. The block sums force a
supplementary partner in each case.

Suppose two of the remaining codegrees form a
genuine quadratic pair. Then their sum of
reciprocals $u$ is at least $2/7$ since the third
codegree is a rational multiple of seven.
Their ratio has integral trace $r\ge3$ and
reduces to one by matching the values of the
$U_g$ in the blocks just found. Thus $r\equiv2$
modulo seven, so $r\ge9$. By \eqref{eq:q3diff},
\[
       2d u^2(r-2)/(r+2)\le1
\]
at their discriminant $d$. This gives $d<10$.
Five is inert at seven, and for eight the traces
start at $6,34$ by the unit $3+2\sqrt2$.
Already $34$ violates the inequality. Thus all
four codegrees are seven and $Q=s$ by
\eqref{eq:q3rat}. But $\sum H_\eta(2,1)+\epsilon<9/7$
in the fields of Proposition~\ref{prop:quarticbound}
at large height in which seven splits completely.
For this test require unramifiedness and splitting
in all quadratic subfields, omitting $(8,16,16)$
since $7\not\equiv\pm1\bmod16$. This contradicts
\eqref{eq:q3a}.

\paragraph{Two places of degree two.}
There remain two totally ramified quadratic
places over $p$. Take the $209$ fields as above,
requiring exactly two conductors divisible by $p$
and a quadratic subfield split at $p$. We give
details of the arithmetic tests in
\rankfile{checks/quarticprime.py}{\nolinkurl{checks/quarticprime.py}}.
\[
\begin{array}{c|r|c|c}
 p&\#& \sum H_\eta(4,1)<&
     \text{quadratic discriminant in the cyclic case}\\\hline
 5&37&2.524&\text{none}\\
 7&5&2.705&8
\end{array}
\]
At seven the full list consists of
\[
 (8,21,168),\ (8,28,56),\ (8,77,616),\
 (8,105,840),\ (8,112,112).
\]
The product of the supplementary codegrees times
the absolute discriminant of their character
algebra must be a square or twice a square,
by Proposition~\ref{li:conductor}. Indeed at odd primes
both $\Delta$ and $N_K(D)$ have even valuation
on these lists. For the latter use invariance of
the ideal and that there is no odd inertia of
order four. In the biquadratic fields $\Delta$
is a square and, except for $(8,28,56)$, at least
one quadratic discriminant is odd so two also
has ramification index at most two. In these
fields require a square.

\begin{lemma}\label{lem:qplocal}
In $(8,28,56)$ require a square also if the
supplementary codegrees are rational and
$4$ divides the denominator of $s$.
\end{lemma}
\begin{proof}
The local field at two is $\Q_2(\zeta_8)$,
since $-7$ is a dyadic square. Let $\pi=\zeta_8-1$
and suppose $v_\pi(D)$ odd. For $g$ acting by
cubing $\zeta_8$, the unit $g(\pi)/\pi$ differs
from one by a uniformizer, while $g$ fixes every
unit modulo $\pi^2$. Thus $U_g-1$ has value a
uniformizer at the dimension projection. At the
other characters it vanishes. The uniformizer
generates the local integer ring, so taking unit
coefficients gives
\[
              \Tr_{K_2/\Q_2}(\pi\mathcal O_{K_2}/D)
                          \subseteq\Z_2.
\]
In particular $2s\in\Z_2$, a contradiction.
\end{proof}

\paragraph{The second partner.}
The other dimension place itself has just one
partner. Indeed the conductor contains the maximal
ideal on this factor since the different exponent
is one and $v_p(D)=1$. Its residue field is prime,
so the projection is maximal and we can apply
Proposition~\ref{li:conductor}. The partner is totally
ramified. The block sum of $\beta$ requires
an entry $-2$ on one label or $-1$ on each of
two labels. Indeed these entries are equal on
the local conjugates. In the second case these
are a global quadratic orbit since the remaining
entry is zero. In the first case the character
with entry $-2$ must be rational. A conjugate
would require entries $-2,-2,2$, violating
\eqref{eq:quarticprime}.

In this first case the other two entries are
zero as well. At five this follows immediately
from \eqref{eq:quarticprime}. At seven the only
alternative is $1,-1$ and both characters would
then be rational. Write $g$ for the codegree at
$-2$. We have $g/p\equiv1\bmod p$ by
\eqref{eq:quarticpres}. The other two codegrees
would be $7m,7n$ with $m,n$ units at seven and
$m+n\equiv0\bmod7$, by the same congruence.
This contradicts the square test since two is a
square and $-1$ a nonsquare modulo seven.

At five this disposes of the rational second
partner. Indeed $g\ge30$ by the nonrepetition
of five. There is equality in \eqref{eq:quarticprime}
with entries $3,-2,0,0$, so the mixed moment as
in the split case gives
\[
               8/5=2s+6/5-4/g .
\]
Then $s=1/5+2/g$ and the two remaining reciprocals
sum to $3/5-3/g\ge1/2$. Hence
$L\ge4/25+1/2>(1+s)/2$.

\subsection{The remaining arithmetic at the two places}

The remaining tests use the following bounds
on the invariant space.
Here the vectors are the sums of the labels in
their respective orbits, $V$ denotes the real part
of the second compression, and $U$ is as in
Section~\ref{sec:quarticthird}:
\[
 I+V\succeq 2S,\qquad
 U\succeq5S-2V-2I,\qquad U\succeq S+(V-I)/2 .
\]
Use Proposition~\ref{li:constant}, \cite[Lemma~3.11]{R7}. If a set
of supplementary orbits contains all those with
codegree content divisible by three, and $w$
is its label sum, then
\begin{equation}\label{eq:qpr}
                R=s+\langle w,(U-S)w\rangle/4 .
\end{equation}
Indeed every omitted orbit sum is locally fixed
at three by Theorem~\ref{li:invariance}, so its
columns for $U,S$ agree on the invariant induction
vectors by the unit Bruhat identity. For a
quadratic orbit with primitive norm $n$, the
content suffices since the primitive reciprocal
is in the codifferent, as in \cite[\S10.7]{R7}.
Now use the invariant induction vector, which
is $2x$ plus the supplementary labels.
When $S,V$ have zero cross sums between the
two sets of supplementary labels, write $u,v$
for the two sums on $w$ as at the beginning of
Section~\ref{sec:quarticthird}. Then
\[
      0\le v\le 2u,\qquad
      R\ge s+\max\{2v-4u,-v/2\}.
\]
Indeed the $S,V$ moments on $w$ are
$\|w\|^2-4u,\|w\|^2-4v$.
In particular $R=s$ if no content is divisible
by three, using $w=0$.

In the field calculations retain the tests of
Section~\ref{sec:quarticthird}, including
\eqref{eq:q3diff} for a genuine quadratic pair.
For extra lower bounds on $R$ add $(20l,20m)=(70,14)$
to the list in \eqref{eq:q3b}. Use the denominator
seven in Lemma~\ref{lem:q3gap}, or eight for a
rational row of length four or six, or a row
difference $J$ of squared length three. The size
hypothesis holds throughout. Indeed all the
remaining genuine quadratic pairs have
$F_+<2000$. Otherwise in the argument of
Lemma~\ref{lem:q3large} one of the two rational
terms is $5/p$, the other at most one. The
resulting upper bound
\[
     H+(\sqrt{3/2}-1)\max H_\eta(4,1)
                   +5/p+1+.132+\epsilon
\]
is less than five on both field lists, with $H$
the tabulated upper bound. Use the previous norm
bound for rational codegrees.

For each remaining pair use $d,T,B_0,N_0,a,b$
of Section~\ref{sec:quarticthird}. Write $m$ for
its content and $n=N_0/m^2$ for its primitive norm.
Take $F_+$ at most $2000$ and use the rays with
ratio at most $2000$. For every such pair use
$|a|\le\sqrt{8T}$ and $|b|\le\sqrt{8T/d}$, independently
of the lower bound on $T/N_0$. In addition to the tests
of Section~\ref{sec:quarticthird} require
$a\equiv T,\ b\equiv T/d\bmod2$
by rotation parity applied to the integral sum
and the integral difference divided by $\sqrt d$.
When $N_0$ is odd, use $(a,b)=(2,0)$ at split
two, and
\[
             N_0(a,b)=(T^2-2N_0,TB_0)
\]
at inert two. Indeed then the second column
quotients are the reciprocals translated by
Frobenius at two by Proposition~\ref{li:rotation}.
For a common rational codegree $k$ of conjugate
characters allow the absolute field discriminants
dividing $2k$, from three through $k$, omitting
two modulo four. Use \eqref{eq:q3rat} for their
joint indicator as well as for the singletons.

\paragraph{Quadratic second partner.}
Here the supplementary orbits have sizes $1,2,1$.
Write $h$ for the last codegree. The middle
character field is ramified at $p$ and both
its codegrees divided by $p$ reduce to two by
\eqref{eq:quarticpres}. Thus at a common rational
codegree $g$ take $g\equiv 2p\bmod p^2$ and the
absolute discriminant divisible by $p$. In the
genuine quadratic case take $p\mid d$, $p\mid m$,
$p\nmid n$ and $T/p\equiv4\bmod p$. In either
case $p\nmid h$ by \eqref{eq:quarticpres}.

Let $u,v$ be the two sums on the middle pair.
We may require $u\ge1/100$. Indeed for smaller
$u$ use
\[
 1-1/p-1/h-1/100\le s\le1-1/p-1/h,\qquad
 L\ge s^2+4/p^2+4/h^2 .
\]
For $h=4,\ldots,9$ use \eqref{eq:quarticQ}
with the indicated endpoints, and for $h\ge10$
use just $4s$, contradicting the upper bound
for $4s+Q$. Thus $g\le200$ in the common case.
Use $4\le h<400$ and then one interval
$1/h\in[0,1/400]$ with indicator error
$\sqrt{8/400}$. For exact $h$ impose the square
test and the following extra bounds. Put $m=g$
in the common case.

If $(m,h)=1$ the entries of $S,V$ from the pair
to $h$ vanish. Indeed each is rational by the
rational character there, with denominator dividing
both contents, by the forgotten class and the
second insertion class. An integral entry is zero
since its conjugate is the same in that column.
The entries from $A$ to the pair are $-1/p$
for both matrices, and that to $h$ is zero.
Thus on the pair sum the moments are
$2+2/p-4u$, $2+2/p-4v$. Applying $I+V\succeq2S$
to this sum minus $e_A$ gives
$v\le2u-1/p$. At $3\nmid m$ use $R=s$ for
$3\nmid h$ and $R\ge s-j/(2h)$ for $3\mid h$
when $(h,m)=1$, with $j$ the indicator at $h$.

Before specifying the indicators, using only
the scalar tests without the quadratic difference,
there are $49,0$ choices at $5,7$ respectively
including the field and counting an interval once.
At five there are $13$ indicator choices before
the extra third moment bounds and none after them.
This proves the assertion at five.

\paragraph{A rational second partner at seven.}
Its codegree satisfies $g\equiv7\bmod49$.
The two other positions have valuation less than
one at seven by \eqref{eq:quarticpres}. For
rational codegrees $k\le h$ omit multiples of seven
and also five by what precedes. Two rational
characters of codegree six are impossible together.
Indeed they cannot partner each other at three
by reciprocal mass, and there is no totally
ramified dimension partner since $\sqrt2\in K$.
At most one could use $g$.
For a genuine quadratic pair omit $7\mid m$.

First take $g\ge56$. The sum of the reciprocals
on the last two positions exceeds $1/10$,
and in the rational case $k\le15$, by
$4s<2.706$. For $h\ge100$ use $1/h\in[0,1/100]$.
For the last two positions there are $3640$
choices including the field and their indicators
after the following preliminary test. Use
$4s+Q\le2.706$, taking $1/g\in[0,1/56]$
and the lower bound on $Q$ from \eqref{eq:quarticQ}.
Count a discriminant separately for conjugates of
common rational codegree, using the divisors
specified above.

Use nine intervals for $g$ with left endpoints
$7+49\cdot2^i$, $0\le i\le8$, the last unbounded.
Use $\sqrt{8r}$ as the error in $Q$ for all
interval positions of total reciprocal at most
$r$. The field tests leave just four intervals,
all bounded with $h$ exact when present. Take
each $g$ in these intervals in its residue class.
Use the square test and the exact indicator
choices at $g$. No choice passes.

\paragraph{Two rational sevens.}
Now $g=7$. Let $u,v$ be the sums on the two
other labels. We can take $u\ge1/20$, and
$k\le30$ in the rational case. Indeed apply
$8s+1/s-4\le 4s+Q\le2.706$ above $s=5/7-2/31$.
Treat $h\ge160$ by the interval $[0,1/160]$
for $1/h$ as before. For exact choices use
the square test. In particular at a common
rational codegree $k$ of conjugate characters,
a square absolute discriminant means $-4$.
Then $k/4$ is a square since the antisymmetric
row $J$ is supported on the unique dual pair.
The additional discriminants $8,-8$ allowed by
twice a square require $4\mid k$.

The cross entries with both sevens vanish for
$S,V$ by the block calculation applied to each.
Use $0\le v\le 2u$ and
\eqref{eq:qpr} with the corresponding lower
bound on $R$, using $R=s$ unless a remaining
content is divisible by three. The three
choices left all have field $(8,28,56)$:
\[
\begin{array}{c|c|c}
 \text{codegrees}&\text{evaluations on }\nu_2&
               W\text{ greater than}\\\hline
 4,9&0,1&.101\\
 8,8&2,2&.085\\
 16\pm4\sqrt8&(8\pm2\sqrt8)/2&.085
\end{array}
\]
The two eights are rational characters. For
the last column use $(l,m)=(3,1)$ in
\eqref{eq:q3b}, with $R\ge12L-5s-3Q-3$ in
the first line and $R=s$ in the other two.

\subsection{Four integral relations}

We finish the proof by sharpening
Lemma~\ref{lem:q3gap}. In all three cases
$W>.085$, so its proof works with the smaller
cutoff $30\sqrt B$ and gap $.1\sqrt D$, using
$B=10^{-6}\sqrt D$ as all relevant codegrees
are bounded. In particular for the least
nonunit dimension $d_*$,
\[
                  W\le d_*^2/D+10^{-40}.
\]
Subtract from the dimension row the projection
of the unit onto the span of its conjugates,
divided by $s$. This correction has norm
$1/\sqrt s\le2$. The resulting row has zero
unit entry, positive tail and is still orthogonal
to the supplementary characters.
Divide its tail by its smallest entry.
If its new squared norm is $G$ then
$G\le D/(d_*-2)^2$ by orthogonal projection.
At codegree four the three signed entries of
the integral relation force one of these seven
coordinates to be at least two, so $G\ge10$.
This contradicts the first line.

For the last two lines let $\chi,\chi'$ be
the remaining pair. For rational eights both
characters have the same reduction at two.
Indeed neither can be alone or form a block
with just the other by reciprocal mass, and
there is only one dimension place. Put
\[
          M=(\chi+\chi')/2,\qquad J=(\chi-\chi')/2 .
\]
In the quadratic case put instead
\[
          J=(\chi-\chi')/\sqrt8,\qquad
                    M=(\chi+\chi')/2-J .
\]
In either case these are orthogonal integral
rows of squared length four with unit entries
one and zero. Their indicator evaluations are
$2,j$ with $j=0,2$ respectively for the two
possibilities for $J$. All characters are real.

Change the signs of the seven columns off the
unit to make the indicator vector constant one.
Up to permutation the tail of $M$ is then
$(-1,0,0,0,0,1,1)$. Use the following small
calculation. Take the tails of $J,A,B$ of squared
lengths $4,6,6$ and sums $j,0,0$, omitting a
single coordinate of absolute value two for $J$
by orthogonality with the dimension row. Require
orthogonality of the full rows including $M$.
Identify column permutations, interchange of
$A,B$ and reversal of $J$ by taking the least
sorted list of seven columns. This leaves three
and four possibilities at $j=0,2$.

On the common kernel of the four tails minimize
$\sum_i |z_i|$ subject to every $|z_i|\ge1$.
In each orthant the minimum, if feasible, is
at a vertex, by compactness of bounded sublevel
sets. The kernel has dimension three since
the full orthogonal rows have span perpendicular
to the dimension row. Prescribe three entries
equal to $\pm1$ and solve the other four whenever
the minor is nonsingular. The least value over
each list is $19/2$. Thus $G\ge(19/2)^2/7$
by Cauchy--Schwarz, contradicting the last two
lines. This proves Theorem~\ref{thm:quarticprime}.
\hfill$\square$%

\section{When the four and the five meet}
\label{sec:quarticmeet}

\begin{theorem}\label{thm:quarticmeet}
Under the hypotheses of Theorem~\ref{thm:quarticrepeat}
the codegrees four and five cannot occur together.
\end{theorem}

\begin{proof}
Suppose they do. Write $A,B$ for the five and the
four respectively, and $C,E$ for the two other
supplementary labels. Both $A$ and $B$ are rational
characters by nonrepetition. Put
\[
 p=\sum_i e_{P_i},\qquad a=5Se_A,\qquad b=4Se_B.
\]
Use a subscript $+$ to restrict to \emph{all}
twist-one labels, with zeros elsewhere. The
integral columns $a,b$ are supported on twists
of five-power and two-power order respectively.
Their mutual entries at $B,A$ vanish by integrality
and symmetry, since $S_{AB}$ has denominator dividing
both four and five and neither column is concentrated
there. By Theorem~\ref{thm:quarticprime} the five-block
of $A$ consists of $A$ and the four $P_i$, so $a_A=1$.
Put $b_B=l$. The first twist moments give
\[
       \|a_+\|^2\le9,\qquad \|b_+\|^2\le8+2l .
\]
Their inner product is zero, since their supports
can intersect only at twist one. Write $x,y$ for
the entries of $a+b$ at $C,E$. Then
\[
        16+1+l^2+x^2+y^2\le17+2l,\qquad x+y=-l .
\]
The second identity uses the invariant induction vector.
Thus, interchanging $C,E$ if necessary, $(l,x,y)$
is $(0,0,0)$ or $(1,-1,0)$. Both give equality.
In particular
\[
        a_++b_+=2p+e_A+l(e_B-e_C) .
\]
Off twist one, $a$ is supported on primitive fifth
roots and $b$ at $-1$, by equality in rational
averaging.

We compute two pairings of this identity. Use the
rational vector $Sp$. We have
$\langle Sp,a\rangle=0$ and
$\langle Sp,Ta\rangle=4$ by the modular relation,
and likewise for $b$. Averaging at the nonidentity
twists gives
\[
      \langle Sp,a_+\rangle=16/5,\qquad
      \langle Sp,b_+\rangle=2 .
\]
Writing $g=f_C$, division by four gives
\[
              2s+1/5+l(1/4-1/g)=13/10 .
\]
At $l=0$ this gives $s=11/20$, leaving no mass
for $C,E$. Thus $l=1$ and $C,E$ are rational
characters since the entries $x,y$ distinguish them.

Write $a_C=-a_E=t$. Outside induction $a_+,b_+$
are opposite, so
\[
             4-2t^2=10-5-(1+t)^2-t^2,
              \qquad t=0 .
\]
Consequently $4\mid g$ by $b_C=-1$ and symmetry,
and $5\nmid g$ by \eqref{eq:quarticpres}. Put
$h=f_E$. We have
\[
       s=\frac{17}{40}+\frac1{2g}
         =\frac{11}{20}-\frac1g-\frac1h,
       \qquad (g-12)(h-8)=96,\qquad g>12 .
\]
Moreover $gh$ is square. Indeed $K$ is cyclic
with quadratic subfield of discriminant five,
so $\Delta$ is five times a square. The norm of
$D$ is a square since its ideal is invariant,
only five can have inertia of order four, and
$v_5(D)=1$. For the inertia assertion note that
the square of a faithful character is the
character of conductor five. Now apply discriminant
parity as in Section~\ref{sec:quarticprime}.
The positive multiples of four dividing $96$
give just $(g,h)=(20,20),(44,11)$ with square
product. Only the latter is prime to five.

For the second pairing use $V=ST^2S$. We have
$Vb_+=b_+$. Indeed $b_+=(I+T)b/2$, so $Sb_+$
is supported on twists $1,-1$ by the modular
relation. Also $\langle Vp,a_+\rangle=16/5$.
To see this, $e_A$ is fixed by all local groups
away from five and by the diagonal group. These
invariances persist for $a_+$, since the restriction
on its support is to the fixed space of the
five-primary upper unipotent. Thus $Va_+$ uses
just the factor at five. The unit Bruhat identity
there gives $Sa_+$ on twist-one entries, since the
right diagonal fixes $a_+$.

Put $b_g=\chi_C(\nu_2)$. The evaluations at $A,B,E$
are $1,0,1$ by \eqref{eq:q3rat}. Pairing the sum
with $Vp$ and dividing by four yields
\[
    2Q+1/5-b_g/g=9/5,\qquad
    Q=4/5-b_g/g-1/h .
\]
This would give $b_g=-2g/(3h)=-8/3$, impossible.
\end{proof}
\section{The three positions next to a five}
\label{sec:quarticfive}

\begin{theorem}\label{thm:quarticfive}
In the setting of Theorem~\ref{thm:quarticprime},
suppose $A$ has codegree five. On induction
$5Se_A$ has just the five entries one, at the
dimension labels and $A$. The other three codegrees
all have five-adic valuation less than one.
If two of them are a genuine quadratic pair, the
pair has primitive norm five and the third codegree
is a square.
\end{theorem}

\subsection{A bound for the remaining mass}

Write $w$ for the sum of the three labels outside
the five-block of $A$ and put
\[
      u=4/5-s,\qquad v=4/5-Q.
\]
The $S,V$ moments on $w$ are $3-4u,3-4v$.
Indeed the $A$ entries sum to zero for $S$ by
Theorem~\ref{thm:quarticprime} and the invariant
induction vector, and $S,V$ agree in these
pairings with $A$ by oddness. By \eqref{eq:qpr}
and the two subsequent estimates,
\begin{equation}\label{eq:qt5R}
 R\ge\max\{5s-2Q-8/5,\ s+Q/2-2/5\}.
\end{equation}

For the fields under consideration \eqref{eq:q3b}
at $(l,m)=(9/5,9/10)$ gives
\begin{equation}\label{eq:qt5W}
 \frac95s+\frac9{10}Q+R<4W+1.62061 .
\end{equation}
Here the quadratic mode costs $1.3/\sqrt5$.
The faithful conductor $b$ is $15,20$ or at
least $35$, since its character squares to the
quadratic character at five and must be even.
At $15$ the two contributions are each
$.9\sqrt{5/15}$. At $20$ each costs
$\sqrt{4.24/20}$ and above it at most
$\sqrt{6.85/35}$, since the phases at two and
three when present are imaginary. These give
the displayed bound including the error in
\eqref{eq:q3b}.

The minimum over $Q$ of the left side with
\eqref{eq:qt5R} substituted is $5.04s-1.072$.
Thus whenever Lemma~\ref{lem:q3gap} applies,
\begin{equation}\label{eq:qt5u}
          u>.15237,\qquad
          u>.16371\quad\text{if a rational
             character of codegree twenty occurs}.
\end{equation}
For the latter improvement we can use
$W\le9/70+10^{-40}$. Indeed, if $W>.12$, use
the seven coordinates $1+x_i$ of the proof of
that lemma. The integral tail of squared norm
nineteen has odd sum. If its entries have modulus
at most three, the side with the smaller initial
absolute sum must gain at least $1-1/d$ in
the corrections. There is at most one entry of
absolute value three on this side, since two
would leave only a single one on the other.
At this entry use
$2x+x^2\ge(8/3)x-1/9$ and at the others
$2x+x^2\ge(8/9)|a_i|x$, where $a_i$ is the
tail entry. Thus the total gain in squared
length is at least $7/9-8/(9d)$.
Otherwise the absolute values are $4,1,1,1$
with three zeros. The three smaller entries
must make up at least $1-1/d$ in the corrections.
Both bounds give the claim.

\subsection{The two nonzero entries}

\begin{proof}[Proof of Theorem~\ref{thm:quarticfive}]
The remaining three entries of $5Se_A$ are
integers of sum zero and sum of squares at most
four by \eqref{eq:quarticprime}. Suppose they
are $1,-1,0$ in order $B,C,E$. Thus all three
characters are rational. Write $g,h,k$ for
their codegrees. By \eqref{eq:quarticpres} and
the nonrepetition of five,
\[
    g\equiv5\bmod25,\quad g\ge30,\qquad
    h\equiv20\bmod25,\quad h\ge20,\qquad 5\nmid k.
\]
The two characters $B,C$ agree in residue at
five by the block sums. As in the proof of
Theorem~\ref{thm:quarticmeet}, $ghk$ is square,
so $k\equiv\pm1\bmod5$. Theorem~\ref{thm:quarticmeet}
also gives $k\ge6$.

At $k=6$ the character $E$ needs a single totally
ramified partner at each of two and three.
Neither can come from $K$ since $\sqrt5\in K$
and both primes are inert in its quadratic subfield.
The dyadic partner has codegree $f=g$ or $h$
of valuation one. Write $b_j$ for the indicator
evaluation of the character at $j$. The block
identity of Proposition~\ref{li:rotation} gives
\[
      b_f=1+(1-b_6)f/6,\qquad b_6\in\{0,2\}.
\]
Thus $f$ is six modulo twelve and $f<300$ by
$b_f^2\le8f$. This leaves $30,270$. At $30$
the same partner is forced at three, since
a single remaining character cannot also
supply a partner for the thirty. The difference of
the two rows divided by six is integral of squared
length one, contrary to orthogonality to the
dimension row. At $270$ the other codegree has
even valuation at three since $ghk$ is square,
so the six has no partner there.

Suppose now $k\ge9$. All four supplementary
codegrees are rational, so Lemma~\ref{lem:q3gap}
applies as in Section~\ref{sec:quarticthird}.
Use \eqref{eq:qt5u} with $u=1/g+1/h+1/k$.
For $h\ge45$ this forces $k=9$, $g=30$ and
$h<127$. Squareness leaves only $h=120$.
The thirty has no dyadic partner. For $h=20$
use the second bound. We have $k=9,11$ and
$g<406$. At eleven we need $g=30$, impossible
by squareness. At nine write $g=5a^2$ with
$a\equiv\pm1\bmod5$. The bound in fact gives
$g<385$, leaving $80,180$.

Both $B,C$ meet the unique dyadic place of $K$.
Indeed their reciprocals have nonintegral dyadic
sum, even taken together, and the other two
supplementary labels are isolated. Since all
characters are real, \eqref{eq:fourhalf} and the
congruence at five give
\[
 g+20\equiv2(b_g-b_{20})\bmod8,\qquad
 b_g\equiv b_{20}\bmod5 .
\]
Consequently $Q=31/45-b_g/g-b_{20}/20$ belongs
to $31/45+\tfrac18\Z$ at $80$ and
$31/45+\tfrac19\Z$ at $180$. But \eqref{eq:qt5R} and
\eqref{eq:qt5W} with $W\le9/70+10^{-40}$ give
\[
\begin{array}{c|c}
 g&\text{interval containing }Q\\\hline
 80&(.476,.559)\\
 180&(.519,.545)
\end{array}
\]
and both intersections are empty.

This proves vanishing. The valuation assertion
follows from \eqref{eq:quarticpres}. A genuine
quadratic pair must now be over $\Q(\sqrt5)$,
of content prime to five and primitive norm
$n=1$ or $5$. The remaining rational codegree
$k$ is prime to five. Discriminant parity,
including the discriminant of the pair, requires
$5nk$ square. Hence $n=5$ and $k$ is square.
\end{proof}
\section{Rational characters in the presence of a five}
\label{sec:quarticpoles}

Continue with the assumptions of
Theorem~\ref{thm:quarticfive}, and suppose throughout
this section that the remaining three characters
are rational. Denote their codegrees by $f,g,h$.
We retain the notation $u,v$ of that theorem. In
particular $u=1/f+1/g+1/h$, $5\nmid fgh$ and $fgh$
is a square by discriminant parity. Each of the
three lengths is at least six and none is seven.

\begin{theorem}\label{thm:quarticpoles}
No prime $p\ge7$ can have valuation one on any
of $f,g,h$. A six is impossible.
\end{theorem}

\subsection{The contribution at twist one}

Put $z_j=\chi_j(\nu_2)/f_j$ on the three positions,
and let $M$ be the corresponding three by three
submatrix of $V$. Its row sums are $1-4z_j$.
Indeed the entries with $A$ vanish by
Theorem~\ref{thm:quarticfive} and oddness.
We claim
\begin{equation}\label{eq:qt5psd}
     M^2+8zz^{\mathsf t}\preceq I,\qquad
             v^2+2\sum z_j^2\le v .
\end{equation}
To the projection on the induction labels add
the part of $5Se_A$ on the other twist-one labels.
Its squared norm is at most four. Each of the
three columns $Ve_j$ is fixed locally at five
since $e_j$ is. Thus it overlaps $5Se_A$ only at
twist one. The full pairing is zero by
$S^*V=T^2 S$, whereas the contribution on induction
is $4z_j$. Cauchy--Schwarz on the remaining part
adds at least $4zz^{\mathsf t}$ to the column Gram
matrix, proving the first inequality. Apply it
to three ones for the second.

The following table gives strict lower bounds for
$u$. A length in the heading need only be present,
and the dash means no additional condition.
\[
\begin{array}{c|rrrr}
 & - & 6 & 8 &16\\ \hline
 \text{all fields}&.15237&.18220&.16955&.16371\\
 3\nmid b &.17585&.20569&.19303&.18719\\
 b\ge55 &.21852&.24836&.23570&.22986
\end{array}
\]
Indeed in \eqref{eq:qt5W} we can replace the
constant by $1.50225$ for $3\nmid b$ and
$1.28721$ for $b\ge55$, by the same radical
estimates. Use $W\le1/G+10^{-40}$ with
$G=7,19/2,33/4,70/9$, respectively. For
$16$ use the proof for twenty, now with at
most one three. For $8$ use at most one two,
and $2x+x^2\ge3x-1/4$ there. Thus the
gain is at least $5/4-3/(2d)$. For $6$ the
absolute values are $2,1$ or five ones, so
one coordinate reaches two or two average
at least $3/2$, up to $1/d$ in the notation
of Lemma~\ref{lem:q3gap}. In using this argument
first assume $W>.10$ and use the two classes
$d_X\le 30\sqrt B$ and $d_X>.10\sqrt D$.
The smaller class is closed since
$900B<.10\sqrt D$. This justifies the dimension
gap also for the stronger bounds. Now apply
$5.04s-1.072$ as before.

\subsection{The prime of valuation one}

For each odd prime $p\mid fgh$, every dimension
position meets a supplementary character in
residue by Lemma~\ref{lem:pureprime}, applied
to the positive realization. The same is true
at two when $2\mid fgh$. At odd $p$ let $n=v_p(D)$.
As in Section~\ref{sec:sixoddwitt}, the simultaneous
units have residue one, so $n$ is integral by tame
inertia, and $p^n/D$ has a common nonzero scalar
residue $C$ at all four positions. Thus
\begin{equation}\label{eq:qt5n}
          4C\equiv p^n s\bmod p,\qquad
          n=-v_p(s)=\max_{j}v_p(f_j),
\end{equation}
using also integrality of $D/f_j$.

At two and three there is no totally ramified
dimension place since both primes are inert in
$\Q(\sqrt5)$. If one length has valuation one,
its unique partner by Proposition~\ref{li:conductor}
must therefore be a rational character, also
of valuation one. The third length is divisible
by the square of the prime, since it must account
for the dimension block.

Suppose now $p\ge7$ has valuation one on one of
the three lengths. If its partner is also a
rational character, their two lengths $r,t$ sum
to a multiple of $p^2$ by reciprocal integrality.
They sum to at least $2p^2$, since their row
difference divided by $p$ cannot have squared
length one. The third length is at least $p^2$
by the same block argument. Thus at $p=7$ we have
$u\le1/14+1/84+1/49$ since seven is excluded.
At $p\ge11$ we have
$u\le1/p+1/(2p^2-p)+1/p^2$. Both are impossible.

Otherwise the partner is a totally ramified
dimension place, forcing $n=1$ by the different
and conductor formula. It is impossible for $p$
to split completely. Indeed each dimension factor
would need a single partner as in the proof
of Corollary~\ref{cor:sixsimpleprime}, and
there are only three available. Thus there are
two ramified quadratic places, since the only
possible odd prime of total ramification is five.
Each of them has a single partner by the same
argument, the conductor containing the maximal
ideal. Hence $p\equiv\pm1\bmod5$, $p\ge11$ and
$b\ge5p$. Write $r,t$ for the two partner lengths,
$k$ for the remaining one. Reciprocal integrality
gives $p/r\equiv p/t\equiv-2C\bmod p$.

If $k=6$, both $r,t$ are multiples of $6p$ by
the block arguments at two and three, impossible
by the table. If $r,t$ are not both $p$, then
$1/r+1/t\le1/p+1/(p^2+p)$. This fails even
with $k=8$, using its column in the table, and
with $k\ge9$ use the first column. Thus $r=t=p$
and $k$ is a square. For $p\ge19$ even $k=9$
is too large. At $p=11$ the first column for $b\ge55$
and $5\nmid k$ leave $k=9,16$. Here
$s=4/5-2/11-1/k$. For $k=9$ we have $Q=s$ by
oddness. For $k=16$, \eqref{eq:q3rat} gives
$\chi(\nu_2)\in\{-2,0,2,4,6\}$ on this row,
so $Q\ge s-5/16$. In either case \eqref{eq:q3a}
gives the contradiction
\[
  2.46<4s+Q\le3/\sqrt5+2\sqrt{17/55}+10^{-7}<2.46 .
\]
This proves the first assertion
of Theorem~\ref{thm:quarticpoles}.

\subsection{Removing a six}

We need one further consequence at three.
Suppose $3\mid fgh$, $n$ in \eqref{eq:qt5n} is
even and all odd valuations at three, if present,
are one. Then
\begin{equation}\label{eq:qt5unram}
                              3\nmid b .
\end{equation}
Indeed if three ramifies then locally $K$ is
$L(\sqrt{3d})$ for $L$ unramified quadratic
and $d$ a unit of nonsquare norm. To see the
norm assertion, the discriminant has square
class five by cyclicity, whereas the two
quadratic trace summands give square class
$N_{L/\Q_3}(d)$. In the trace form with weight
$1/D$, the unit $3^n/D$ can be replaced by a
scalar unit by Hensel's lemma. Thus the odd
part of the form in Lemma~\ref{lem:sixwitt}
on this field is the binary trace form of $L$
scaled inside the trace by a scalar unit times
$d$. Its determinant is square since the unramified
quadratic trace has nonsquare determinant.
Any two rational terms of valuation one are
partners and contribute a hyperbolic plane by
reciprocal integrality. This contradicts the
lemma and proves \eqref{eq:qt5unram}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticpoles}]
Suppose $f=6$ and let $g$ be its dyadic partner.
As in Section~\ref{sec:quarticfive},
\[
  g\equiv6\bmod12,\quad g<300,\qquad
   b_6=0,2,\qquad b_g=1+(1-b_6)g/6 .
\]
Here $b_j$ denotes the indicator evaluation.
No prime at least seven can divide $g$ since
its square would divide $g$, and $6\cdot7^2=294$
is impossible. Indeed $294$ has valuation one
at three, so it would also have to partner the
six there, whereas $300$ is not divisible by nine.
Two sixes cannot pair at three either.
For $g=54$ the valuation at three is odd and
larger than one. The third length must
partner the six at three, contradicting
the squareness of $6gh$.
It follows that
\[
             g=18,\ 162,\qquad h=3t^2,
                   \qquad 2\mid t,\quad3\nmid t .
\]
Here $h$ partners the six at three, so
$b_h\equiv b_6\bmod3$. Moreover $3\nmid b$
by \eqref{eq:qt5unram}.

We have $b_6=0$. Otherwise in
\eqref{eq:qt5psd} put $z=(1/3,1/g-1/6,z_h)$.
Even minimizing $v^2-v+2\sum z_j^2$ over the
last coordinate gives a positive result at
both values of $g$. Thus
\[
       s=19/30-1/g-1/h,\qquad Q=s+(1-b_h)/h .
\]
At $162$ the bound $u>.20569$ forces $h=12$.
Then $b_h=0$ by the congruence and
\eqref{eq:q3rat}. This gives
$2.8s+1.4Q-.4>2$, whereas \eqref{eq:qt5R}
and \eqref{eq:qt5W} bound it by
$1.50225+8/19+10^{-7}$.

\paragraph{The factor at three for $g=18$.}
Write $E,G,H$ for the labels at $6,18,h$.
For the local Weyl matrix $S_3$, its columns
at $E,H$ have constant entries on the four
$P_i$, since the diagonals away from three
act transitively. These entries are zero.
Indeed the four positions together with $G$
form a block at three, so the column at $E$
would require minus four times this entry at
$G$. But the entry is a multiple of $1/3$ by
Lemma~\ref{lem:localcolumns}. Use the block
$E,H$ for the other column. Also $E+G$, writing
labels for basis vectors, is fixed locally away
from three by its dyadic block and isolation at
all larger primes. Thus the $G$ entry of
$S_3 e_{P_0}$ is $1/6+1/18=2/9$.

On the four dimension positions this last column
has the form
\[
            \tfrac19(a_0,a_1,a_2,a_1),\qquad
          a_0+2a_1+a_2=7,\quad a_i\equiv1\bmod3 .
\]
Indeed the proof of Section~\ref{sec:sixnine}
applies verbatim to the integrality and common
residue. The column is rational by unramifiedness
and Lemma~\ref{lem:localcolumns}. Symmetry and
the diagonal shifts give a symmetric circulant.
The column weighted by the codegrees gives the
evaluations of a class integral at three, since
$S_3$ is $S$ times a matrix integral at three.
The evaluation at $G$ is four, and
$9/D_i\equiv1$ by \eqref{eq:qt5n}.
The expectation on the quadratic mode is
$(7-4a_1)/9$, between $-1/3$ and one.
Thus it is $1/3$.

As at the end of Section~\ref{sec:sixnine},
the contribution of this mode in \eqref{eq:q3a}
can now be multiplied by $2/3$, using the
affine bound $(1+x)/2$ for absolute values of
the three local eigenvalues. This gives
\[
          2s+Q\le\frac{4}{3\sqrt5}
                      +\frac4{\sqrt{20}}+10^{-7}<1.491 .
\]
For the faithful modes the numerator two at
even conductor gives the stated bound. At odd
conductor $b\ge35$ use $\sqrt5$ instead of two.
At $h=12$ we have $b_h=0$, which fails this
test. For $h\ge192$ even
$Q\ge 26/45-\sqrt{8/h}$ fails. Thus $h=48$,
and $b_h$ is a multiple of six at least twelve.
Inequality~\eqref{eq:qt5psd} leaves just twelve.

\paragraph{The last three columns.}
Now $z=(0,2/9,1/4)$. We show $M_{EH}\ne0$.
The dyadic blocks are $E,G$ and $P_i,H$
apart from $A$. As at three, $S_2 e_E$ has
constant entries at the $P_i$ since the
diagonals away from two still act transitively.
These entries are multiples of $1/2$ by
Lemma~\ref{lem:localcolumns}, hence zero by
the required sum with $H$. The entries at $E,G$
sum to one. They must both be $1/2$ since
$S_2$ would otherwise fix $E$ or interchange
the two. Interchange violates the lower
eigenvalue bound $-1/2$ on upper triangular
invariants. Fixing $E$ would give
$S e_E=S_3 e_E$, impossible at the vacuum.

There are two further entries $\pm1/2$, with
opposite local twists by the first moment.
One must have local twist one. Indeed in the
pairing of $S_3^{-1}e_{P_0}$ with $S_2 e_E$
the two induction entries contribute only
$1/9$ to $1/6$. Thus $T_2^2 S_2 e_E=S_2 e_E$.
Consequently on induction $Ve_E$ agrees with
$S_3e_E$ by the unit Bruhat identity at three.
Its $H$ entry cannot vanish since this would
give one at $E$ and $S_3$ would fix $E$,
again impossible at the vacuum.

The three off-diagonal entries of $M$ are
multiples of $1/3$ by symmetry and second
rotation parity on the rational rows, since $f_iM_{ij}$ is even for $i\ne j$.
Indeed the indicator trace on the integral
character row is congruent modulo two to
the evaluation of its square at the forgotten
insertion, which is $f_i$ times an integer.
Now use $\gcd(3,9)=\gcd(3,24)=\gcd(9,24)=3$.
They have absolute value less than one by
\eqref{eq:qt5psd} and the nonzero $G,H$ entries
of $z$. For clarity the last test is just
\[
  L=\begin{pmatrix}
  9-3a-3b'&3a&3b'\\
  3a&1-3a-3c&3c\\
  3b'&3c&-3b'-3c
  \end{pmatrix},\qquad L=9M .
\]
For $-2\le a,b',c\le2$ require nonnegative
principal minors of
$162I-2L^2-(0,8,9)^{\mathsf t}(0,8,9)$,
by \eqref{eq:qt5psd}. This gives just
$(0,0,-1),(0,0,0),(0,0,1),(1,0,-1),(1,0,0)$.
All have $b'=0$, a contradiction.
\end{proof}
\section{The twenty-five labels through a five}
\label{sec:quarticplane}

Return to the assumptions of Theorem~\ref{thm:quarticfive}.
In particular we allow irrational characters among the
three remaining positions. We will use the local Weyl
element to obtain four more algebraic units in the
dimension field.

\begin{theorem}\label{thm:quarticplane}
The principal geometric block at five in the center
has exactly twenty-five labels. They can be put in
a square indexed by $\F_5^2$, with signs, so that
\begin{enumerate}
\item $A$ is at $(0,0)$, the four dimension labels
are at $(i,0)$, $i\ne0$, and these five signs are
positive. The axes are precisely the twist-one labels
of the block. Each primitive fifth root occurs four
times.
\item Write $P_i$ for $(i,0)$ and $E_j$ for $(0,j)$
for nonzero indices, with $P_1$ the vacuum.
The signed vacuum column at $(i,j)$ is
\begin{equation}\label{eq:quarticplane}
           p_i+r_j-1/5,\qquad p_0=r_0=1/5 .
\end{equation}
Here, only within this indexing of the square, the
index $0$ on $p$ is reserved for the origin.
For $i\ne0$ the $p_i$ are the conjugates of $1/D$,
and the $r_i$ are the corresponding conjugates of
a number $r\in K$.
\item $D r$ is a unit of norm one. We have
\begin{equation}\label{eq:quarticr}
 \Tr_K r=3/5-s,\qquad
 \phi(r_2-r_{-2})=r_1-r_{-1},\qquad
                  \phi=(1+\sqrt5)/2.
\end{equation}
At every position of the square the reciprocal
of five times \eqref{eq:quarticplane} is an
algebraic integer.
\end{enumerate}
\end{theorem}

\subsection{A cycle off induction}

Write $\beta=5Se_A$. Since $e_A$ is fixed at
all other primes, $\beta=5S_5e_A$ has support at
twists of five-power order. Its support is precisely
the indicated block. Indeed $A$ and the vacuum agree
at five on forgotten objects, so also on the center.
The projection onto their block commutes with $S_5$
by Corollary~\ref{cor:localgraph}. Conversely for a label $Z$
in that block its central character at $A$ satisfies
\[
             \frac{\beta_Z}{5S_{Z,P_1}}\equiv D/5\equiv1
\]
in residue, so $\beta_Z\ne0$. This also gives the
integrality of $5S_{Z,P_1}$ at five, since $\beta$
is integral. Change signs to make the entries of
$\beta$ on this block positive. The local diagonals
act there by permutations, since they preserve
$\beta$. By Theorem~\ref{thm:quarticfive} the only
induction positions here are $A$ and the four
dimension labels, with entries one.

The first twist moment of $\beta$ is five.
Averaging rationally gives
$\|\beta|_{T=1}\|^2\le9$, with equality only
for orders one and five. Thus we have at most four
additional labels at one. To show that we need
all four, put $\zeta=\exp(2\pi\mathrm i/5)$ and
index the four dimension labels by $\F_5^\times$
so that the inverse local diagonal of parameter
$a$ sends $P_i$ to $P_{ai}$. This uses total
ramification at five. With $p_*=\sum e_{P_i}$,
the block identity gives
\[
            5 S_5 p_*=5(p_*+e_A)-\beta .
\]

Let $u$ be the unit vector of a faithful diagonal
type on these four positions. The projection of
$S_5u$ to $T_5=1$ has squared norm at most $1/5$. Indeed
the matrix coefficients
$\langle S_5u,T_5^l S_5u\rangle$ vanish for
$5\nmid l$ by Bruhat, since $S_5$ exchanges the
type and its inverse. Average over all powers, bounding the
remaining coefficients by one. This projection is nonzero. Otherwise
the projection of $Su$ there would vanish as
well, since $S=S_*S_5$ with $S_*$ away from five.
But the faithful Fourier coefficient of $1/D$
is nonzero, since equality of its opposite
conjugates is impossible.

This projection has no entry on the $P_i$.
Indeed write $\alpha=5(S_5)_{P_1,P_1}$.
It is integral by Lemma~\ref{lem:localcolumns},
belongs to $\Q(\zeta)$ by the local diagonal
action, and has trace four by the block identity.
Write $\alpha=\sum_{i\ne0} c_i\zeta^i$ with
integral $c_i$. Then $\sum c_i=-4$. The modulus
of the faithful Fourier entry on the four positions
is
\[
          \frac1{\sqrt5}
     \left|\sum_{i\ne0}c_i\chi(i)\right|,
\]
by the elementary Gauss sum for a character $\chi$
of order four. The Gaussian integer in this formula
is divisible by $1+\mathrm i$, hence zero by the
upper bound. This proves the assertion since the
local matrix entries here are indexed by the product
of the two indices, by symmetry and the local
diagonals.

Thus there is a four-cycle at twist one outside
induction. It uses all four available squares and
we have equality in the first moment bound.
At each primitive fifth root the squared mass of
$\beta$ is four by the first moment. Moreover
$S_5u$ now has squared mass exactly $1/5$ on each
of the five twists by the vanishing just proved
for its moments. At a primitive root we cannot have
a single entry two in $\beta$, since the local
diagonal of parameter $-1$ would fix this label,
whereas it negates $S_5u$. Thus we have twenty-five
entries one in the signed coordinates.

\subsection{Two Fourier columns}

Let $e_*=\sum e_{E_j}$ sum the new four-cycle.
Then $e_*+e_A$ is fixed at five. Indeed if
$b$ is $\beta$ restricted to twist one, averaging
the five translates by $T_5$ and using Bruhat at
the four units gives $S_5 b=e_A+b-\beta/5$.
Subtract the formula for $S_5p_*$.
In particular for both cycles the sum of the
four columns of $5S_5$ is four on that cycle
and at $A$, and minus one elsewhere.

Each of the columns of $5S_5$ at the two cycles
is integral. The argument of Lemma~\ref{lem:localcolumns}
works also for $E_j$ since $5S_{E_j,P_1}$ is
integral at five and the corresponding character
values are algebraic integers. For a fixed target the four entries as
the source runs over its cycle are conjugates in
$\Q(\zeta)$.
Every entry is nonzero by its trace. The mean
of the squared absolute values of its four
conjugates is at least one by the norm, so we
have equality everywhere by the squared length
twenty-five. All entries are roots of unity.
Trace four gives one, and trace minus one gives
a primitive fifth root. Choose $E_1$ so that
$5(S_5)_{E_1,P_1}=\zeta$, and index its cycle
by the same local action as for the $P_i$.

For a label $Z$ write
\[
     5(S_5)_{Z,E_u}=\zeta^{iu},\qquad
     5(S_5)_{Z,P_v}=\zeta^{jv}.
\]
The pairs $(i,j)$ occur exactly once each.
Indeed orthogonality between the two sets of
columns, and with the constant column at $A$,
gives every nonconstant Fourier coefficient of
the counting function equal to zero. This gives
the asserted square, with the stated axes.
The part of $S_*e_{P_1}$ in the block lies on
the two axes since it is fixed by $T_5$.
Applying $S_5$ therefore gives an additive
function of the two indices, in the sense of
a sum of a function of $i$ and a function of $j$.
Its value at the origin is $1/5$. This proves
\eqref{eq:quarticplane} and also the last
integrality assertion by the central character
at $A$.

\subsection{The second axis}

For global Galois action, let the inverse diagonal
of parameter $a$ act by multiplication by $k(a)$
on the indices of $P$. It acts by the same
multiplication on the indices of $E$. Indeed the
part away from five preserves $\beta$, commutes
with $S_5$ and acts on the $P_i$ by a multiplier
of order dividing two. The pairing
$\zeta^{ij}/5$ forces the inverse multiplier on
the $E_j$, which is the same one. Here the
order assertion follows since the square of a
faithful character has conductor five.
The local part at five already acts as stated.
Consequently the two rows of numbers $p_i,r_i$
for $i\ne0$ are indexed by the same four embeddings
of $K$. On each square of two cycles the entries
of $S$ are indexed by the product of the two
indices.

We have $S b=e_A+b-\beta/5$. To see this, use the
same average as before with $T,S$ in place of
$T_5,S_5$, replacing the four units by full-level
units congruent to them modulo five. The vector
$e_A$ is fixed by all diagonals. Evaluating at
the vacuum gives $\Tr r=3/5-s$. At $E_1$ it gives
row sum $s$ for $S$ on $E$ by symmetry.
Let $X,Y$ be the two square submatrices $S_{P,P}$
and $S_{E,E}$, and put $B=(\zeta^{ij}/5)_{i,j\ne0}$.
On the orthogonal complement of the constant vector
in each cycle we have
\[
 X=BH^{\mathsf t}=HB,\qquad Y=BH,\qquad
                    H=(S_*)_{P,E} .
\]
Indeed compress $S=S_5S_*$, using twist one
at five and the support of the local columns.
The product $S_*$ is symmetric. This follows
also from the anti-involution on the congruence
group given by inversion and conjugation by
$\operatorname{diag}(1,-1)$, fixing the symmetric
generators and their local lifts. All submatrices
in the formulas preserve the constant lines and
their complements by diagonal symmetry.
Since $5\bar B B=I$ off the constants, on the
full spaces we obtain, with $J$ the all-ones matrix,
\[
                 X=5\bar B Y B+JY/5 .
\]
The correction follows by applying to the
constant vector.

Every $r_i/p_1$ is integral by the dimension
formula. Conversely the entries of $Y$ in row
$i$ divided by $r_i$ are integral by the character
formula. All $r_i$ generate the same fractional
ideal since their inverse squares are formal
codegrees of the center. Thus the matrix identity
gives integrality of $p_1/r_1$ away from five.
At five, $5r_1$ is a unit by the central congruence,
as is $5p_1$. This proves the unit assertion, and
the norm is one because a unit has norm one modulo
five in this totally ramified field.

Finally consider $C=(S_*)_{P,P}$. This matrix
is symmetric circulant by commutation with the
local diagonals. The nonconstant part of
$(S_{E,P})_{\cdot,1}$ is $B$ times the nonconstant
part of $C_{\cdot,1}$. The latter column takes
equal values at $2,-2$. Thus $r_j-r_{-j}$ is a
fixed multiple of $\zeta^j-\zeta^{-j}$, giving
the second identity of \eqref{eq:quarticr}.
This proves Theorem~\ref{thm:quarticplane}.%

\section{A five requires a nonrational character}
\label{sec:quarticrationalfive}

\begin{theorem}\label{thm:quarticrationalfive}
In the setting of Theorem~\ref{thm:quarticfive},
the other three supplementary characters cannot
all be rational.
\end{theorem}

Suppose otherwise, with lengths $f\le g\le h$.
We continue to write $u=4/5-s$, $v=4/5-Q$,
$z_i=b_i/f_i$, where $b_i$ denotes the second
indicator evaluation. All characters are real.
Use $U=\Re(ST^3S)$ on the induction labels.
For invariant induction vectors we use, in
particular, the two positive semidefinite forms
\begin{equation}\label{eq:qrfpos}
          I+V-2S,\qquad L_3=U-S+(I-V)/2
\end{equation}
of Section~\ref{sec:quarticprime}.
On the sum $w$ of the three remaining labels
they take the values $8u-4v$ and $4(R-s)+2v$.
In particular $Q\ge2s-4/5$.

\subsection{A zero at the prime five}

There is a useful improvement in all the
Fourier estimates involving the character
of conductor five. The expectation of $S_5$
on this mode is zero, since the local square
on the four dimension positions has all
entries $1/5$ by Section~\ref{sec:quarticplane}.
Consequently in bounding $ls+mQ+cR-4cW$ the
contribution of this mode is at most the
\emph{half range} of
\begin{equation}\label{eq:qrfhalf}
         (l a j-m a' j-c a j')e
\end{equation}
divided by $\sqrt5$, with
\[
\begin{array}{c|c}
 (a,a')&(1,1),(-1/2,1),(0,-1),(0,0)\\
 (j,j')&(1,1),(-1/3,1),(0,-1/2),(0,0)\\
 e&1,-1/7
\end{array}
\]
in the notation of \eqref{eq:sxsev}. Indeed
the first two rows give the local joint
eigenvalues at two and three. The other
unramified primes give a common factor in
$[-1/7,1]$. At five both multipliers are
$-1$, and the remaining factor $\sqrt5 S_5$
after compression is a self-adjoint contraction.
Subtract the midpoint of the range before
multiplying by this factor, as its expectation
vanishes. This proves the improvement.

Here are the bounds we need, including the
errors of \eqref{eq:q3a}--\eqref{eq:q3b}.
In the second column of numbers we require
$b\ge20$.
\begin{equation}\label{eq:qrfprices}
\begin{array}{c|rr}
  & b=15 & b\ge20\\ \hline
  2s+Q                 &1.82553&1.56525\\
  1.8s+.9Q+R-4W       &1.57590&1.45754\\
  3s+1.5Q+R-4W        &      &2.30865\\
  5s+2Q+R-4W          &      &3.62200
\end{array}
\end{equation}
All are strict upper bounds. Indeed the four
half ranges before dividing by $\sqrt5$ are
$1.5,1.2,2,3$. Add twice the faithful
contribution of Section~\ref{sec:octthird}.
At $15$ the two needed numerators are
$\sqrt5,.9\sqrt5$, at $20$ they are
$2,\sqrt{4.24},\sqrt{10},\sqrt{26}$.
At $b\ge35$ one can use
$\sqrt{l^2+(m+c)^2}$ for an odd conductor,
using the imaginary phases when present,
and $\max(\sqrt{l^2+c^2},2m)$ for an even
one. These estimates suffice also when three
divides the conductor.

\subsection{The possible lengths}

We give the short arithmetic list in detail.
Use Theorem~\ref{thm:quarticpoles} and its
table, writing $u>u_0$ for the relevant bound.
In particular $8\le f\le19$ and
$g<2/(u_0-1/f)$. Neither of these two lengths
can have a prime factor above three. Write
$h$ as the squarefree part of $fg$ times a
square prime to five. At each of two and three
a valuation one requires a second such valuation,
with the remaining valuation at least two.
At three the two partners must also sum to
zero modulo nine. These tests give the middle
column below, before using \eqref{eq:qt5n}
and \eqref{eq:qt5unram}. In the last column
we apply those two restrictions at three
and the stronger table bound when $3\nmid b$.
\[
\begin{array}{c|l|l}
 f&g& (g,h)\ \text{retained}\\\hline
 8&8,9,16,32&(8,t^2),(9,2t^2),(16,2t^2),(32,49),(32,64)\\
 9&9,16,27,32,36&(9,t^2),(16,t^2),(27,27),(27,108)\\
 12&\text{none}&\\
 16&16,18&(16,16)\\
 18&\text{none}&
\end{array}
\]
For example, for the middle column test
$g$ from $8,9,12,16,18,24,27,32,36,48$ in
the indicated range. If the first two
reciprocals have sum below $u_0$, use also
$h<1/(u_0-1/f-1/g)$. At $(8,32)$ this
leaves $36,49,64$, and at $(9,32),(9,36)$
it leaves $32,72$ and $36,49,64$ respectively.
At $(16,18)$ there is only $18$.
In the last column $t$ is subject to $h\ge g$
and the same tests. In particular at $(8,9)$
and $(8,16)$ it is even. Except for $(9,27)$,
if three divides any length then $3\nmid b$
by \eqref{eq:qt5unram}.

The pair $(9,27)$ is impossible. At $h=27$
we have $Q=s=4/5-1/9-2/27$, contradicting
the first line of \eqref{eq:qrfprices}. At
$108$ we have $u<.158$, whereas the second
line with \eqref{eq:qt5R} gives
$5.04s-1.072<1.57590+4/7+10^{-7}$,
so $u>.16124$.

When $b\ge20$, the first line implies
$s<.59132$ by $Q\ge2s-4/5$.
This excludes $(8,32),(16,16)$, and at
$(8,16)$ or $(9,16)$ it leaves only
$h=32$ or $h=16$ respectively. At $(8,16,32)$
we have $R=s$, $s=.58125$, $Q\ge.3625$,
contradicting the last line since
$W\le4/33+10^{-40}$ by the eight.

\subsection{A nine}

Suppose first that a nine is present and
neither of the other lengths is divisible by
three. Then $b\ge20$, $v_3(D)=2$ and the
calculation of $S_3$ in
Section~\ref{sec:quarticpoles} applies. The
entry of $S_3 e_{P_1}$ at the nine is $1/9$,
since the label is isolated away from three.
On the four dimension positions the symmetric
circulant has first column
$(a_0,a_1,a_2,a_1)/9$, with sum $8/9$ and
all numerators congruent to $-1$ modulo three
by \eqref{eq:qt5n} and the weighted column.
The eigenvalue $(8-4a_1)/9$ lies in
$[-1/3,1]$, so it is zero. Thus $a_1=2$,
$a_0+a_2=4$ and $(a_0-a_2)/9\le2/3$ by the
same interval. Using the affine bound
$(1+x)/2$ at three gives
\[
         2s+Q\le1/\sqrt5+(5/6)\,4/\sqrt{20}
                              +10^{-7}<1.193 .
\]
Here we use the original estimate
\eqref{eq:q3a} with this single local improvement.
This contradicts $2s+Q\ge4s-4/5$ at
$(8,9,h)$ and $(9,16,16)$.

Now suppose there are two nines, with
$h=t^2$. A third length of valuation two at
three is impossible by \eqref{eq:qt5n}.
If $3\mid h$, then $h\ge81$ and if $h$ is
even then $h\ge324$. Thus $2s+Q>1.56525$,
using $Q=s$ for odd $h$ and
$Q\ge4/5-2/9-\sqrt{8/324}$ otherwise.

Let $3\nmid h$. Write $B,C$ for the nines.
Their $S,V$ entries with the last position
vanish by coprimality and oddness. Thus
$b_h\le2$ by the first form in \eqref{eq:qrfpos}.

We use the last line of \eqref{eq:qrfprices}
also with $R_k,W_k$ for $k=\pm3$, as $3\nmid b$.
Indeed in \eqref{eq:qrfhalf} the additional
possibilities at three are $(j,j')=(0,1),(0,-2)$,
by the local averaging in Lemma~\ref{lem:thirdparts}.
They do not
enlarge the interval $[-4,2]$ at $(5,2,1)$.
Nor does the extra numerator two enlarge the
stated faithful bounds. The dimension gap for
$W_k$ holds with the same denominators by
Section~\ref{sec:quarticthird}. Now
\eqref{eq:qstar9} gives one $R_k\ge s+2/9$.
Since $h\ge16$, this implies
\[
  5s+2Q+R_k\ge 8(4/5-2/9)+2/9-10/h
                   >3.62200+4/7+10^{-7},
\]
a contradiction.

\paragraph{One nine and a larger multiple of three.}
The only such case left is $(8,9,h)$ with
$h=2t^2$. Valuation two on $h$ would give
$9/h\equiv-1\bmod3$, violating \eqref{eq:qt5n}.
Thus $h\ge648$, since $t$ is even and divisible
by nine. We have $s>.56234$. At eight $b_8$
is zero or two by \eqref{eq:q3rat}. Zero would
give $Q\ge4/5-1/9-\sqrt{8/648}$, impossible.

Write $B,C,H$ for the labels at $8,9,h$.
The $B,C$ entry vanishes for both $S,V$.
Write $S_{CC}=d/9$. Thus
$S_{CH}=V_{CH}=(5-d)/9$ by odd isolation.
Since the nine must meet a dimension place
at three, $d\equiv D/9\equiv0\bmod3$.
Indeed the two supplementary poles cannot
form a block together by their unequal valuations.
The first twist moment on $9SC$ gives
$4+d^2+(5-d)^2\le27+6d$, so $d=3,6$.

Write $N=I+V-2S$. Since $(Nw)_C=4/9$ and
$N_{CC}=1-d/9\le2/3$, we have
\[
   \langle w,Nw\rangle=8u-4v\ge8/27,\qquad
                  Q\ge2s-4/5+2/27 .
\]
Put $L(k)=U_k-S+(I-V)/2$, with $U_0=U$.
For $k=0$ the entries of $L(0)w$ at $B,C$
are $1/2$ and $2/3-4\Re e_C/9$ respectively,
where $e_C=\chi_C(\nu_3)$. If $\Re e_C=3/2$,
choose $k=\pm3$ so $b_k(e_C)\le0$, using
Corollary~\ref{li:support} and Proposition~\ref{li:rotation} as in \eqref{eq:qstar9}.
Otherwise take
$k=0$. In either case the two entries of $L(k)w$
have moduli at least $1/2,2/3$. The $B,C$
submatrix is diagonal with entries at most
$3/4,1$. Indeed $V_{BB}=-V_{BH}$ and
$|V_{BH}|\le1/2$ by \eqref{eq:qt5psd}.
At $C$ the local third rotation suffices,
as $C$ is fixed away from three. Its compressed
real combination has upper bound one, by the
local phases in Lemma~\ref{lem:thirdparts},
and $d\ge3$.

For $k=0$ positivity gives
$\langle w,L(0)w\rangle\ge1/3+4/9$.
For $k=\pm3$ set $w'=w-2C/3$. Then
\[
   \langle w,L(k)w\rangle\ge
   \langle w',L(k)w'\rangle+4/9,\qquad
   \langle w',Nw'\rangle\le8u-4v-8/27 .
\]
On the invariant vectors of level dividing
three at the prime three, $L(k)$ agrees in
compression with $L(0)$ and is positive.
This part contains $B$, contributing at
least $1/3$ by the same projection. On the
complement $S,V$ vanish in compression, so
$N=I$ and $L(k)\succeq-3I/2$ by
$\|U_k\|\le2$. These two parts are orthogonal
for all the forms. Consequently, in both cases,
\[
  4(R_k-s)+2v\ge 7/9-\tfrac32(8u-4v-8/27).
\]
Thus
\[
      5s+2Q+R_k\ge9s+Q+11/36-8/5
                      >3.62200+16/33+10^{-7},
\]
contrary to the last line of \eqref{eq:qrfprices}
and the eight. The possibility $(8,8,9)$ is
treated with the two eights below.

\subsection{Two eights}

At $(8,8,h)$ the eights agree modulo two.
Indeed both meet the single dimension place,
since a pair of eights has nonintegral reciprocal
sum there and $v_2(h)$ is even. The half-sum
of their rows has squared length four and
unit entry one. Thus we have
\begin{equation}\label{eq:qrften}
                      W\le1/10+10^{-40}.
\end{equation}
Indeed if $W>.09$, use the proof of
Lemma~\ref{lem:q3gap} with $B=10^{-6}\sqrt D$,
threshold $50\sqrt B$ and gap $.1\sqrt D$.
The three signs in the tail of the half-sum
force a coordinate of size at least $2d-1$
where $d$ is the least nonunit dimension.
The stronger choice of $B$ is legitimate since
$h^4\mid N_K(D)$ and $N_K(D)<7100^2 D$.

The two evaluations are equal by \eqref{eq:fourhalf}.
Suppose both equal two. In \eqref{eq:qt5psd}
we have $z=(1/4,1/4,y)$, where $y=b_h/h$.
The second inequality gives $3y^2\le0$.
In particular the first is an equality on
$w$. Then $Mw=H$ and $M^2w=H$, where $H$
denotes the last basis vector. Thus $VH=H$.
Let $e_*$ be the signed second cycle of
Section~\ref{sec:quarticplane}, and $p_*$
the sum on the first. The column of $V$
on the sum of the two eights equals
$(p_*-e_*)/2$. Indeed the two contributions
are forced by the pairing with $\beta$, and
exhaust its squared norm. Pair with $Se_{P_1}$.
This gives
\[
       1/4=\tfrac12(s-\Tr_K r)=s-3/10
\]
by $S^*V=T^2 S$, contrary to $s=11/20-1/h$.

Thus both evaluations are zero and
$0\le b_h/h\le 1/3$ by \eqref{eq:qt5psd}.
If $h$ is even its character also meets the
dimension place, so $b_h\equiv h/2\bmod4$
by \eqref{eq:fourhalf}.
At $h=9$ we have $b\ge20$ and
$2s+Q=47/30>1.56525$, impossible.
At $b\ge20$, the possibility $h=16$
has $Q\ge.55$, $R=s=.4875$, contradicting
line three of \eqref{eq:qrfprices} and
\eqref{eq:qrften}. For $h\ge36$ we use the
same bound with $R\ge s+Q/2-2/5$ from
\eqref{eq:qt5R}. It gives $4s+2Q<3.10866$.
At $36,49,64$ use $b_h\le10,1,20$ respectively,
and thereafter use $b_h/h\le\sqrt{8/81}$.
All violate this inequality.

At $b=15$ we have $3\nmid h$ and $R=s$.
If $h\ge121$ use $Q\ge4/5-\sqrt{8/121}$
in the second line of \eqref{eq:qrfprices}
to contradict \eqref{eq:qrften}. At $49$
use $Q=4/5-1/49$ in the first line.
At $16,64$ the same second line gives $W>.07$
using the respective lower bounds $.55,.4875$
for $Q$.

\subsection{The three cases at conductor fifteen}

For clarity, at $(8,16,h),(8,32,h)$ or $(16,16,16)$
with $b=15$ we have $3\nmid h$ and $R=s$.
Use $Q\ge2s-4/5$ in the second line of
\eqref{eq:qrfprices}. This gives
$4W>4.6s-2.29590$. At $(8,32,h)$ and
$(8,16,h)$ for $h\ge128$ we have
$s\ge.6046875$, violating the bound $4/33$
for $W$ up to $10^{-40}$. At $(16,16,16)$
use $s=.6125$ and the bound $9/70$.
This leaves precisely the following tests.
\[
\begin{array}{c|cccc}
 (f,g,h)&s&Q\ge&W>& W\le\ \text{up to }10^{-40}\\ \hline
 (8,8,16)&.4875&.55&.07&1/10\\
 (8,8,64)&.534375&.4875&.07&1/10\\
 (8,16,32)&.58125&.3625&.09&4/33
\end{array}
\]

\paragraph{Small entries in the square.}
Apply Theorem~\ref{thm:quarticplane}. In this
paragraph and the next, write the conjugates
in the order $1,2,-1,-2$ of $\F_5^\times$,
starting at the vacuum on the first axis.
Use $m=3/5-s$, so
\[
             m=9/80,\quad21/320,\quad 3/160
\]
respectively. By the argument for \eqref{eq:qrften}
all nonunit dimensions exceed $.1\sqrt D$.
Indeed the dimension gap with $50\sqrt B$ works
whenever $W>.07$. Hence
\[
         |r_i|>.1/\sqrt D,\qquad
                 \prod_i |r_i|=\prod_i p_i\le1/D .
\]
The first inequality holds since the new labels
are off induction, so their forgotten objects
have nonunit constituents. Thus two of the $r_i$
are smaller than $10^{-32}$ in modulus.
Their trace and the last equation of
\eqref{eq:quarticr} give the following list to
within $10^{-30}$, also allowing simultaneous
negation of the \emph{indices} on the second
axis:
\begin{equation}\label{eq:qrfaxis}
 \begin{array}{c|rrrr}
   &1&2&-1&-2\\ \hline
  A&0&m/2&0&m/2\\
  B&m/2&0&m/2&0\\
  C&0&0&m/\phi&m/\phi^2\\
  E&0&-\phi m&\phi^2m&0
 \end{array}
\end{equation}
This last reindexing only interchanges opposite
entries and does not change the quadratic
coefficient. The two entries prescribed nonzero
are both larger than $.007$ in absolute value.
Using the product again, the smaller entries
are at most $10^6/\sqrt D$, and the errors
in the whole table are less than $10^{-92}$.

Fix a nonzero index $j$. At one of the three
indices $i\ne0,1$ we must have
\begin{equation}\label{eq:qrfzero}
                  |p_i+r_{ij}-1/5|<10^{-17}.
\end{equation}
To see this let $\lambda$ be the entry of the
table for $r_j$ and set $z=5(p_1+r_j)-1$,
$g_0=5\lambda-1$. Then $1/z$ is integral and
$640g_0$ is integral. Also $z\ne g_0$ since
$\Tr_K z=-1$, whereas the trace of
$\lambda$ is one of $0,2m,-2m,6m$, none
equal to $3/5$. Consequently
\[
       |N_K(z)|\le640^4 |N_K(z-g_0)|<10^{-74}.
\]
Indeed $|z-g_0|<10^{-90}$ and the other
conjugates of the difference have modulus
at most eight. Since $|z|>.1$, this gives
\eqref{eq:qrfzero} by conjugation.

Put
\[
  X=2(p_1+p_{-1})-s,\quad Z=2(r_1+r_{-1})-m,\quad
               Y=|p_2-p_{-2}|,\qquad d_\pm=\sqrt5\pm2 .
\]
The four conditions \eqref{eq:qrfzero} leave,
to within $10^{-12}$,
\begin{equation}\label{eq:qrfpatterns}
\begin{array}{c|c|cc}
     &Z&\multicolumn{2}{c}{(X,Y)}\\ \hline
 A&-m&(m-1/5,m)&(-1/5,m/2)\\
 B&m &(m-1/5,m)&(-1/5,m/2)\\
 C&d_-m&(m-1/5,d_-m)&(-1/5-m,0)\\
 E&d_+m&(m-1/5,d_+m)&(-1/5-m,0)
\end{array}
\end{equation}
Here is one way to check the short substitution.
For each of the four $j$ mark one of the rows
$i=2,-1,-2$ and prescribe $p_i=1/5-\lambda_{ij}$
using the corresponding entry of \eqref{eq:qrfaxis}.
Two marks on a row must prescribe the same
value. At least two rows are marked. Fill the
last row by the sum $s$, requiring the sum
if all rows are marked. The nonzero differences
in these tests exceed $10^{-4}$, so using
the exact prescriptions gives the stated
list with room for the errors.

\paragraph{Three linear estimates.}
We now use $Z$ together with $X$. For the
quadratic character of conductor five let
$e_P,e_E$ be the two unit Fourier vectors on
the two cycles. The twist-one part of
$\sqrt5 S_5 e_P$ is precisely $e_E$ by the
local columns and the quadratic Gauss sum.
Consequently
\[
             Z=\langle e_E,S e_P\rangle
              =\langle e_P,S_*e_P\rangle/\sqrt5 .
\]
Here $S_*$ again denotes the product away
from five. The last equality uses the reverse
local pairing and the fact that $S_*e_P$ is
fixed by $T_5$. Thus we may include $Z$ in
the earlier half range calculation.

For real $l,c$ and nonnegative $A,B$ use
\[
 4W\ \ge\ s+Q-lX-cZ+A(s+X)-2BY-C-10^{-7}.
\]
Here $C$ can be taken equal to
\begin{align*}
 &\frac1{2\sqrt5}\sum_{\epsilon=\pm1}
   \max\left\{\big(\epsilon(laj-a'j-aj')-caj\big)e\right\}\\
 &\quad +\frac2{\sqrt{15}}
     \max\{3/2,\sqrt{A^2+(B-1)^2},
                   \sqrt{A^2/4+(B/2+1)^2}\} ,
\end{align*}
with the first maximum on the list of
\eqref{eq:qrfhalf}. In fact, for the quadratic
part of $lS+V+U$, add $cZ$ to the coefficient.
The two extrema after this addition come with
equal weights in bounding its negative, since
the local contraction at five has expectation
zero. Equivalently use linear interpolation at
$-1,1$ for that contraction on each joint
eigenspace, noting that the added term has
no factor from five other than $1/\sqrt5$.
For the faithful pair use the complex multipliers
$A\pm\mathrm i B$ on the first coefficient.
Choose the signs so that the imaginary part
opposes the phase at two. The bound on
Section~\ref{sec:octthird}'s level-three part
then gives the two indicated radicals, and
the remaining part gives $3/2$. The first
Fourier coefficient on either faithful mode
has real part $p_1-p_{-1}$ and imaginary
part of modulus $Y$. Finally invert the second
and third coefficients at the vacuum, using
$R=s$. The discarded terms involving $p_1$
and the second coefficient there are covered
by the displayed error for the following weights.

\[
 \begin{array}{rrrr|c}
  l&c&A&B&C\ \text{at most}\\ \hline
 2.2&-1.2&1.45&.625&1.31126\\
 -1& 2&1.30&.26&1.22182\\
 2.5&0&1.30&.26&1.44542
 \end{array}
\]
Use the first row throughout, except for line
$A$ of \eqref{eq:qrfpatterns} when $m=9/80$.
There use the second and third rows for the
first and second pair $(X,Y)$ respectively.
Substitution gives $W>.103,.106,.141$
in order of the three cases, exceeding each
of the upper bounds. This proves
Theorem~\ref{thm:quarticrationalfive}.
\hfill$\square$%

\section{A quadratic pair beside a five}
\label{sec:quarticpairfive}

\begin{theorem}\label{thm:quarticpairfive}
Under the hypotheses of Theorem~\ref{thm:quarticfive}
all four supplementary codegrees are rational.
\end{theorem}

\begin{proof}
Suppose two of the codegrees are distinct conjugates.
Use the notation of Section~\ref{sec:quarticplane},
in particular $p_1=1/D$. Denote the two new labels
by $C_+,C_-$, and the last one by $H$.
By Theorem~\ref{thm:quarticfive} their codegrees
are
\[
 F_\pm=m\sqrt5\,\phi^{\pm n},\qquad h=i^2,
       \qquad \phi=(1+\sqrt5)/2 ,
\]
where $n$ is positive and odd, $5\nmid mi$, and
$i\ge3$. Indeed the primitive part of the pair
has norm five, and the character field of the
pair is quadratic. Write $f,L$ for the Fibonacci
and Lucas numbers of index $n$. Put
\[
 x=1/F_-+1/F_+=f/m,\qquad
 \delta=1/F_--1/F_+=L/(m\sqrt5).
\]
Write $z_\pm=\chi_\pm(\nu_2)/F_\pm$,
$y=z_++z_-$, $\gamma=z_--z_+$ and
$c=\chi_H(\nu_2)$. Thus
\[
       s=4/5-x-1/h,\qquad Q=4/5-y-c/h.
\]
In particular $y+c/h\le 2(x+1/h)$ by
\eqref{eq:qrfpos} on the sum of the three labels.

\paragraph{The two signs of the local operator.}
Write $w=C_++C_-$, $d=(C_--C_+)/\sqrt2$,
using labels also for basis vectors. At five $w$
is locally fixed. Indeed the pair forms one
residue block since the characters are conjugate
at a ramified prime and the other blocks are
already accounted for. Write $M_l$ for the
compression of $S_l$ to upper invariants at $l$.
Then
\begin{equation}\label{eq:qpfM}
                 \sqrt5 M_5d=\epsilon d,\qquad
                              \epsilon=\pm1 .
\end{equation}
In fact $\sqrt5 S_5(C_--C_+)$ has integral
rational entries by Lemma~\ref{lem:localcolumns}.
The entries at the two labels are odd, by
comparison with $S_5w=w$ modulo two.
Their two squares exhaust the upper bound
of two for the projection by
Lemma~\ref{li:projection}. The diagonal action
interchanges the labels with a change of
sign on this vector, proving \eqref{eq:qpfM}.

Let $p,e$ be the two unit quadratic modes on
$P,E$ of Section~\ref{sec:quarticrationalfive},
so that $\sqrt5M_5$ exchanges them. Write
$p_\pm=(p\pm e)/\sqrt2$. In
\eqref{eq:qrfhalf} take $c=0$, replacing its
coefficients $l,m$ by $a,j$, and let $B$ be
the half range divided by $\sqrt5$. Then
\begin{equation}\label{eq:qpfB}
 2|\lambda|\le B,\quad
 |\langle p,(aS+jV)p\rangle|
 \le \tfrac12(B+\sqrt{B^2-4\lambda^2}),\qquad
                  \lambda=a\delta+j\gamma .
\end{equation}
Indeed the operators away from five commute
with $M_5$. The compression in question on
each of the two signs is that sign times the
operator away from five, divided by $\sqrt5$,
including the multiplier $-1$ at five for $V$.
After subtracting the signed midpoint on each
space we have norm at most $B$. These subtractions
cancel on $p$. The entry between $p,d$ has
modulus $\sqrt2|\lambda|$ by insertion. Thus
the entry between $p_\epsilon,d$ has modulus
$2|\lambda|$, proving the bound by the squared
column length. For $(a,j)=(1,0),(0,1),(2,1)$
the three values of $\sqrt5B$ are $3/4,1,3/2$.

\paragraph{Size bounds.}
We have $(2+c)/h\le7/18$. Indeed $H$ is fixed
locally at five, so its column for $V$ has entries
$c/h$ on the first axis and $-c/h$ on the second.
Use the local diagonals and the pairing with
$\beta$ as in \eqref{eq:qt5psd}. The three
remaining entries sum to $1-4c/h$, so
\[
                   24c^2+(h-4c)^2\le3h^2 .
\]
For $9,16,36,49$ use $c\le1,4,12,1$ by
\eqref{eq:q3rat} and this inequality, and
for $h\ge64$ use $c\le\sqrt{8h}$.

Use \eqref{eq:qpfB} at $(2,1)$,
writing $2x+y=\lambda+4/F_++2z_+$.
The two faithful contributions together are
at most $2/\sqrt3$ by \eqref{eq:qrfprices}.
Maximizing over $\lambda$ gives
\[
 2.4-\frac7{18}
 \le \frac2{\sqrt3}
 +\left(\frac12+\frac1{\sqrt2}\right)\frac{3}{2\sqrt5}
 +\frac4{F_+}+2\sqrt{8/F_+}+10^{-7}.
\]
Thus $F_+<16000$. We may apply
Lemma~\ref{lem:q3gap} as $h^4\mid N_K(D)$.
The second line of \eqref{eq:qrfprices} and
\eqref{eq:qt5R} give $5.04s-1.072<1.57590+4/7+10^{-7}$.
Together with \eqref{eq:qpfB} at $(1,0)$ this gives
\begin{equation}\label{eq:qpfsize}
     m\ge8L/3,\qquad x+1/h>.16124,\qquad
     m<20f,\qquad n=1,3,5,7.
\end{equation}
Indeed at $n=9$ already $L=76$ and
$(8L/3)\sqrt5\,\phi^n>16000$.
Also $x+1/h>.20868$ when $b\ge20$, by
$4s-4/5\le2s+Q$ and the first line of
\eqref{eq:qrfprices}.

\paragraph{Local partners.}
Let $l\mid m$ be prime with $l\nmid fL$.
The two values $\phi^{2n},\phi^{-2n}$ of
the simultaneous unit for a generator of
$\Gal(K/\Q)$ are distinct in residue, since
their difference is $\sqrt5 fL$. Thus each
member of the pair must meet a dimension label.
Indeed neither can be isolated by its pole,
and neither can meet $H$ or $A$.

At a matching dimension label the value for
the square of the generator is one. Hence
the four $D_j$ in opposite pairs have ratios
one in residue, and the two generator values
occur twice each. Each block therefore contains
one $C$ and its two corresponding $P$'s, since
a remaining single position could not be isolated.
In particular
\begin{equation}\label{eq:qpfl}
 l\nmid h,\qquad v_l(m)\equiv
              {\bf1}_{l\mid b}\pmod 2
       \quad\text{if $l$ is odd or $2\nmid b$}.
\end{equation}
The assertion $l\nmid h$ holds also at a ramified
two. For odd $l$ the opposite $D_j$ have integral
valuation by tame inertia, and the reciprocal
sum in a block even gives $v_l(D)=v_l(m)$.
For the parity assertion take the trace pairing
on one block over an unramified extension
splitting the residue fields. The pairing is
unimodular there since the block idempotents
are integral and all characters are real.
The discriminant of the maximal order has
valuation zero in the split case and one in
the ramified quadratic case. The three weights
contribute $-2v_l(D)-v_l(m)$. This proves
\eqref{eq:qpfl} also at an unramified two.

In particular $3\mid m$ implies $3\nmid h$.
Conversely if $3\mid h$ then $3\nmid b$.
Indeed the pair is isolated at three in
the latter case, and the argument of
\eqref{eq:qt5n} applies to $H$, giving
$v_3(D)=v_3(h)$ even with common scalar
residue of $3^{v_3(h)}/D_j$. Apply the
proof of \eqref{eq:qt5unram}, since the
quadratic character algebra of the pair is
unramified at three with unit weights.

\paragraph{Coprime lengths.}
If $(m,h)=1$ then $S_{H,C_\pm}=0$.
Indeed by symmetry the denominators divide
both $h$ and $F_\pm$, and the entries are
rational since the source $H$ is rational.
They cannot have modulus one. The entries
for $V$ are also zero since at least one side
is isolated at two, allowing us to put the
diagonal multiplier on that side.
Consequently $c\le2$ and $y\le2x$ separately,
by \eqref{eq:qrfpos}. At odd $m$ we have $y=x$
and
\[
              (5f^2-3)x\le8 .
\]
Indeed two interchanges the characters, so the
two indicator evaluations are $F_\pm/F_\mp$.
Apply Parseval to their two entries.

At $(n,m)=(1,3)$ we have $3\nmid h$ and
$x=1/3$. The rational vector $Sw$ has support
at twists of three-power order. Its entries
on the two axes are $x,-x$ respectively by
the same argument as for $H$. Its entries on
the pair equal $1-2x$ by the invariant induction
vector. Indeed the row sum to the four $P_i$
is $2x$. The first twist moment therefore gives
\[
  10/9=8x^2+2(1-2x)^2\le\|(Sw)_{T=1}\|^2
             \le\frac{2+4(1-2x)}3=10/9.
\]
Thus there are no other entries at twist one.
Pairing with $Se_H$ gives $0=8x/h$ since their
twist supports intersect only at one.

At $(n,m)=(1,4)$ we have $h$ odd by
\eqref{eq:qpfl}. The two indicator evaluations
are divisible by two in $\mathcal O_{\Q(\sqrt5)}$,
since their squares are $F_\pm$ modulo two by
self-duality and two is unramified. Write them
as $(a\pm t\sqrt5)/2$. Then $4\mid a-t$,
so $y=(a-t)/8$ is a half-integer. The column
$Vw$ gives $8y^2+2(1-2y)^2\le2$ as above.
Equality at $y=1/2$ would give
$Vw=(p_*-e_*)/2$, where the stars denote
the signed axis sums. Pairing with $Se_H$
would give $0=4/h$ by $S^*V=T^2S$.
Thus $y=0$ and $2s+Q=1.9-3/h$, impossible
by \eqref{eq:qrfprices} both at $h=9$, where
$b\ge20$, and at $h\ge49$.

\paragraph{The remaining lengths.}
If $h=9$, then $3\nmid mb$ and the single-nine
calculation of Section~\ref{sec:quarticrationalfive}
applies. Indeed it only uses the isolation of
the other supplementary labels at three and the
fact that the nine is fixed away from three.
It gives $2s+Q<1.193$. But now $x\le2/11$ by
\eqref{eq:qpfsize} and the two cases just
excluded. Thus $2s+Q\ge2.4-4x-3/9>1.193$.

Take $h\ge16$. At $b\ge20$ we need
$x>.14618$. If $m$ is odd and $(m,h)=1$,
then $2s+Q\ge2.4-3x-4/h>1.56525$.
For a common odd divisor of $m,h$ one has
$h\ge49$, so $x+1/h\le2/11+1/49<.20868$.
For even $m$ and $n\ne3$, two does not divide
$fL$, so again $h\ge49$. For even $m$ at
$n=3$ only $m=12$ is possible. Then $3\mid b$
by \eqref{eq:qpfl}, so $b\ge120$ by the
conductor list of Proposition~\ref{prop:quarticbound}.
This is impossible since
\[
 2s+Q\le1.5/\sqrt5+2\sqrt{5/120}+10^{-7},
 \qquad 2s+Q\ge2.4-4(1/6+1/16).
\]

For $b=15$ the small calculation is as follows.
Use $8L/3\le m<f/.09874$, $5\nmid m$, the
parity in \eqref{eq:qpfl} at every prime of
$m$ prime to $fL$, and $(5f^2-3)x\le8$ at
odd $m$. This gives
\[
 \begin{array}{c|rr|l}
 n& f&L&m\\\hline
 1&1&1&3,4\\
 3&2&4&12,16\\
 5&5&11&44,48\\
 7&13&29&108,116
 \end{array}
\]
The last two lines require $h\ge49$, which
violates \eqref{eq:qpfsize}. At $(3,16)$ we
need $h=16$ and $R=s$. Thus $s=.6125$ and
$Q\ge.425$. The second line of \eqref{eq:qrfprices}
gives $W>.1303$, contradicting the bound
$9/70+10^{-40}$ at sixteen.

\paragraph{Equality in the compression at three.}
There remains $(n,m)=(3,12)$, $b=15$ and
$3\nmid h$. Here $x=1/6$ and
$\delta=1/(3\sqrt5)$. The two blocks at three
containing the pair give
\[
  p+\tau d/\sqrt2\quad\text{fixed at three}
                    \qquad(\tau=\pm1)
\]
by taking their difference. Applying $\sqrt5 M_5$
gives another fixed vector. In particular
$(p_\epsilon+\tau d)/\sqrt2$ is fixed there.

We claim that the other unit vector
$(p_\epsilon-\tau d)/\sqrt2$ has eigenvalue
$-1/3$ under $M_3$. In fact $3S_3 C_+$ has
integral rational entries by Lemma~\ref{lem:localcolumns}.
On the two pairs of opposite dimension labels
write its entries as $j,j,k,k$, starting with
the matching pair. The entries on $C_+,C_-$
are $3-2j,-2k$ by the block sums. The first
moment at three gives
\[
        2j^2+2k^2+(3-2j)^2+4k^2\le3+2(3-2j).
\]
Here the same Bruhat calculation as for the
global first moment applies locally to a vector
fixed by upper unipotents. Thus $k=0$ and
$j=0,1$. At zero the column would give
$S_3 C_+=C_+$ and $SC_+$ would be integral
at three, impossible. The same holds for the
other column, giving $\langle d,M_3d\rangle=1/3$.
The expectation on the other unit vector is
therefore $-1/3$, the lower end of the spectrum
on this unramified type. This proves the claim.

Let $M$ be the product of the compressed Weyl
elements away from five, on upper invariants of
the quadratic type. Its expectations on these
two unit vectors are respectively in
$[-1/2,1]$ and $[-1/3,1/6]$, since all remaining
local factors have spectrum in $[-1/2,1]$.
Their difference has modulus
\[
        2|\langle p_\epsilon,Md\rangle|
                      =4\sqrt5\,\delta=4/3 .
\]
Thus the expectations are $1,-1/3$. The mixed
entry between the two unit vectors is zero
by commutation with $M_3$. Consequently
$\langle p_\epsilon,Mp_\epsilon\rangle=1/3$,
or in the notation of \eqref{eq:qrfpatterns},
\begin{equation}\label{eq:qpfXZ}
                    X+\epsilon Z=\epsilon/(3\sqrt5).
\end{equation}
Indeed the expectations of $S$ on $p,e$ agree
since $M$ commutes with $M_5$, and the mixed
entry is $Z$.

\paragraph{The two traces.}
We have $s=19/30-1/h$ and $h=16$ or $h\ge49$.
In fact $h<10^4$. Otherwise $y$ is a multiple
of $1/6$, since the two evaluations are
$(a\pm t\sqrt5)/2$ with $a,t$ even by the same
parity as at $m=4$, giving $y=(a-2t)/12$.
Also $|c/h|<.029$ and $y+c/h\le 2(x+1/h)$.
Thus $y\le1/6$ or $y=1/3$. In the former case
use $R\ge s+Q/2-2/5$, in the latter
$R\ge5s-2Q-8/5$. Both give
$1.8s+.9Q+R>2.16$, contrary to
\eqref{eq:qrfprices} and Lemma~\ref{lem:q3gap}.

For every remaining $h$ we have
$4W>5.04s-2.64790$, so $W>.057$.
All nonunit dimensions exceed $.05\sqrt D$ by
the proof of Lemma~\ref{lem:q3gap}, taking
$B=10^{-6}\sqrt D$ and threshold $50\sqrt B$.
Put $t_0=3/5-s=1/h-1/30$. Thus
$.012<|t_0|<1/30$. We may repeat the derivation
of \eqref{eq:qrfaxis} and \eqref{eq:qrfzero}
with $t_0$ for the trace, allowing the latter
bound to be $10^{-17}$.
Indeed $|r_j|>.05/\sqrt D$ on the second axis.
Two entries are smaller than $10^{-32}$ by the
product, and the two prescribed nonzero entries
have modulus above $.004$. Using the product
again gives errors below $10^{-90}$ in
\eqref{eq:qrfaxis}. For each approximate entry
$\lambda$ put $g_0=5\lambda-1$ as before.
Now $60h\,g_0$ is integral, $|g_0|>.5$, and
the trace again distinguishes $g_0$ from
$z=5(p_1+r_j)-1$. Thus
\[
         |N_K(z)|\le(60h)^4 |N_K(z-g_0)|<10^{-61}.
\]
This suffices for the four approximate zeros.

At least two of $p_2,p_{-1},p_{-2}$ are thereby
prescribed to within $10^{-16}$ as $1/5-\lambda$
with $\lambda$ from the second axis table. Indeed
one position alone would require all four entries
of that table to agree. Fill the third by the
trace $s$. In the resulting expression for
$X+\epsilon Z$ in $\Q(\sqrt5)$, the coefficient
of $\sqrt5$ is $j t_0$ with $j$ an integer of
absolute value at most three. To see this, the
coefficients in the table divided by $t_0$ are
zero or $\pm1/2$, at most two nonzero and
opposite. Thus $2p_{-1}$ contributes at most
two in these units and $2(r_1+r_{-1})$ at most
one. The rational part has absolute value
less than two. The error is below $10^{-14}$,
so equality with the right side of
\eqref{eq:qpfXZ} must be exact. Otherwise
the quadratic norm of the difference is at least
$(60h)^{-2}$, whereas the other conjugate
has modulus less than four.
Thus $15jt_0=\epsilon$. This is impossible.
In fact for $|j|=1,2,3$ the possible positive
values of $h$ from this equation are
$10,15,18,90$, none a square. This finishes
the proof.
\end{proof}
\section{Excluding five in degree four}
\label{sec:quarticnofive}

\begin{theorem}\label{thm:quarticnofive}
A simple commutative rank-eight Grothendieck ring
with a spherical realization, quartic dimension
field and even norm has no formal codegree five.
\end{theorem}

Suppose there is a five. By
Theorems~\ref{thm:quarticrationalfive}
and~\ref{thm:quarticpairfive}, the other three
supplementary codegrees are rational but some
of their characters are conjugate. Write the
codegrees as $f,f,h$ in this order, with the
first two conjugate. We have
\begin{equation}\label{eq:qnfmass}
        u=2/f+1/h=4/5-s>.16124,\qquad
        u>.20868\quad\text{if }b\ge20 .
\end{equation}
Here $b$ still denotes the faithful conductor.
Use \eqref{eq:qrfprices} and \eqref{eq:qt5R}
as for \eqref{eq:qpfsize}. In applying
Lemma~\ref{lem:q3gap}, each rational codegree
has fourth power dividing $N_K(D)$.

\subsection{Valuation one}

If the three characters form one orbit, then
$f=h$ is a square by discriminant parity as in
Section~\ref{sec:quarticmeet}. Indeed the cubic
field is cyclic, so its discriminant is square.
Thus $f=9,16$. At sixteen we would have a cyclic
cubic field ramified only at two, impossible.
At nine some dimension label meets the triple
at three since $3/9$ is not integral there.
The simultaneous units take value one on the
triple. As in \eqref{eq:qt5n}, $3^n/D_i$
at $n=v_3(D)$ has a common nonzero scalar
residue. Thus $n=-v_3(s)=1$ although nine
divides $D$.

Write $C,C'$ for the quadratic pair, $H$ for
the rational character at $h$ and $\delta$ for
the signed field discriminant of the pair.
Then
\begin{equation}\label{eq:qnfdisc}
   |\delta|\mid 2f,\quad |\delta|\le f,\quad
   |\delta| h\ \text{square},\qquad
   f=|\delta|t^2\quad\text{if }\delta<0 .
\end{equation}
Use the integral row difference of
Section~\ref{sec:quarticthird}, discriminant
parity and, for the last condition, the proof
of Section~\ref{sec:sixsame}. In the imaginary
case there is just one dual pair of distinct
simples.

For an odd prime $l\mid fh$, every dimension
label meets another orbit at $l$ by the proof
of Lemma~\ref{lem:pureprime}, using the positive
category and an orbit of size one or two.
Thus \eqref{eq:qt5n} holds, with
$n=\max(v_l(f),v_l(h))$. If an exterior field
factor at $l$ has codegree of valuation one,
over a sufficiently large unramified base its
conductor is the maximal ideal and the projected
order is maximal. Indeed the ramification index
is one or two and the different exponent is
one less. By Proposition~\ref{li:conductor} there is just
one partner, also with conductor the maximal ideal.

In particular $v_3(h)=1$ is impossible. Indeed
$3\mid\delta$ in that case. The partner over
$\Z_3$ must be totally ramified by
Proposition~\ref{li:conductor}, so cannot come from $K$.
Pairing with the ramified quadratic field would
leave a pure dimension block. Since a rational
seven is excluded, we get $h\ge8$, $f<56$ and
$5\nmid fh$.

\paragraph{Odd primes of valuation one on the pair.}
Suppose $v_l(f)=1$ for an odd prime $l$.
Some factor of the pair must meet a dimension
factor. Indeed two unramified factors cannot
pair with one another by reciprocal integrality,
and pairing a ramified quadratic factor with
$H$ leaves only pure dimension blocks. Hence
$n=1$ and every dimension factor has exactly
one partner as well.

If the quadratic pair is ramified then $v_l(h)=1$
by \eqref{eq:qnfdisc}, giving two exterior factors.
If unramified, $l\nmid h$, again giving two.
Thus there are two dimension factors, both
ramified quadratic, and $l\mid b$. For $l\ge11$
we get
\[
  2s+Q\le1.5/\sqrt5+2\sqrt{5/55}+10^{-7},
                     \qquad u>.281 .
\]
Here and at seven use the first half range
of \eqref{eq:qrfprices} with the actual
faithful conductor, and $2s+Q\ge4s-4/5$.
This is impossible for $f\ge13$. At eleven
we must have $f=11$, $\delta=-11$ and $h\ge11$,
again impossible. At seven $b\ge35$, giving
$u>.243$, so $f=7,14$. The second violates
\eqref{eq:qnfdisc}. At the first the ramified
quadratic factor needs a single totally ramified
partner over $\Z_7$, by the same local lemma.
There is no such dimension factor since seven
is inert in $\Q(\sqrt5)$.

\paragraph{At three.}
The pair must be unramified by the preceding
argument. Thus the two blocks each have one
of the pair and two opposite dimension labels.
As in Section~\ref{sec:quarticpairfive} the
difference of the blocks gives a fixed vector
at three of the form $p\pm (C-C')/2$, with $p$
the unit quadratic mode. Now $C,C'$ are fixed
locally at five, whereas $M_5^2p=p/5$.
By commutation we get $p$ itself fixed at three.
This contradicts the first moment calculation
in the paragraph on equality at three of
Section~\ref{sec:quarticpairfive}. Indeed
$3S_3 C$ again has rational integral entries
and the same bound
\[
       2j^2+2k^2+(3-2j)^2+4k^2\le3+2(3-2j)
\]
on the two pairs and the two singletons.
But $j=k$ by pairing with $p$, forcing both
zero and $S_3 C=C$. This would make $SC$
integral at three.

\subsection{Two short rows}

For clarity we give the remaining arithmetic.
The numbers below $56$ prime to five and without
an odd prime of valuation one, starting at six,
give the first column. Apply \eqref{eq:qnfdisc},
\eqref{eq:qnfmass} and the restrictions on $h$.
\[
\begin{array}{r|l|l}
 f&\delta& h\ \text{still possible}\\\hline
 8&8,-8& 2t^2\\
 9&\text{none}&\\
 16&8,-4& 8,18\ \text{or}\ 9,16\ \text{respectively}\\
 18&12&\text{none}\\
 27&-3&\text{none}\\
 32&8,-8&8\\
 36&-4,8,12,24&9,8\ \text{at}\ -4,8\ \text{respectively}\\
 49&\text{none}&\\
 54&12&\text{none}
\end{array}
\]
At $(36,9)$ we have $-v_3(s)=1$, contrary
to \eqref{eq:qt5n}. At $\delta=\pm8$ and
$v_2(h)=1$ the partner of $H$ cannot be a
dimension place by inertness. The quadratic
field has different exponent three, so the
conductor exponent $2v_2(f)-3$ must be one.
This fails on every such line. Thus at $f=8$
we have $h=8k^2$.

Write $\chi_C=B+\omega J$ where
$\omega=\sqrt2,\sqrt{-2}$ or $\sqrt{-1}$,
as appropriate. Then $B$ is an integral row
of squared norm $f/2$. Put
\[
       a=\chi_C(\nu_2)=\chi_{C'}(\nu_2),
       \quad c=\chi_H(\nu_2),\qquad
       v=2a/f+c/h=4/5-Q.
\]
The equality follows since these evaluations
belong to $K$ by Section~\ref{sec:quarticthird},
which does not contain the quadratic character
field. Both $a,c$ are even at even $h$ by pairing
the two integral rows $B,\chi_H$ modulo two
with $\nu_2$. This works also for the imaginary
fields, since on each integral row the two
non-self-dual entries agree. At $h=8$ we have
$c=0,2$ by the column bound in
Section~\ref{sec:quarticpairfive}.

At $(16,16),(32,8)$ use $s=.6125$, $R=s$,
$Q\ge.425$. As in Section~\ref{sec:quarticpairfive}
we obtain $W>.1303$, impossible at either
sixteen or eight. At $(16,9)$ we have
$3\nmid b$ by \eqref{eq:qt5unram}, which
uses only isolation of the pair at three here.
The cross entries of $S,V$ between $H$ and the
pair vanish by coprimality and oddness at $H$.
Thus $a\le2$ by \eqref{eq:qrfpos} on the pair
sum. Hence $2s+Q\ge47/30>1.56525$.

At $(36,8)$ the number $36v=2a+36c/8$ is zero
or one modulo four. Thus $v\le9/36$ or
$v\ge12/36$. In the first case use $R\ge s-v/2$
and in the second $R\ge s+2v-4u$. The second
line of \eqref{eq:qrfprices} gives $W>.1307$
in either case, contrary to the bound at eight.

\paragraph{Parity in the dyadic block.}
This leaves $(f,h)=(8,8k^2)$ or $(16,8)$, with
$|\delta|=8$. The two rows $B,\chi_H$ agree
modulo two. Indeed the pair is ramified at two,
reducing to $B$, and the pair and $H$ must
meet dimension positions since neither reciprocal
sum is integral. The four dimension positions
are transitive under the decomposition group at
two by inertness in the quadratic subfield and
cyclicity of $K$. Thus they are in one block
with $H$. Applying the half-difference argument
of \eqref{eq:fourhalf} gives
\[
                   f/2+h\equiv2(a-c)\pmod8 .
\]
Also
\begin{equation}\label{eq:qnften}
                   W\le1/10+10^{-40}
\end{equation}
by the proof of \eqref{eq:qrften}, using $B$
at eight and $(B+\chi_H)/2$ at sixteen. Both
give an integral row of squared norm four
with first entry one.

On these labels \eqref{eq:qt5psd} applies
with $z=(a/f,a/f,c/h)$ since all three labels
are fixed locally at five. Equivalently use the
two orbit sums in its proof, so only the
real symmetric part on this subspace is needed.
In particular
\[
        (2a/f+c/h)^2+4(a/f)^2+2(c/h)^2
                            \le2a/f+c/h .
\]
Minimizing over $c/h$ bounds $a/f$ between
$-1/20$ and $1/4$. At the upper endpoint
we must have $c=0$ and equality. The last
column argument for two eights in
Section~\ref{sec:quarticrationalfive} applies
unchanged. It gives $VH=H$ and
$V(C+C')=(p_*-e_*)/2$. Pairing with the
vacuum column of $S$ gives
$2/f=s-3/10$ by $S^*V=T^2 S$.
This would require $4/f+1/h=1/2$, impossible
for both families.

Thus for $(16,8)$ we have $a=c=0$ or $a=c=2$,
and the first violates the bound on $2s+Q$.
For $(8,8k^2)$ we have $a=0$ and $c\equiv2\bmod4$.
At $h=8$ this gives $c=2$. At $h=72$ use
$c\le22$ and $3\nmid b$ by \eqref{eq:qt5unram},
again with the pair isolated at three.
Then $2s+Q\ge47/30$. At $h\ge128$ we have
$s\ge.55-1/128$ and $Q\ge.55$ by $c^2\le8h$.
This forces $b=15$, so $3\nmid h$ by the
same local test, and $R=s$. But
$2.8s+.9Q>1.97591$, violating
\eqref{eq:qrfprices} and \eqref{eq:qnften}.

\paragraph{At thirty-two.}
Here $s=.51875$, $R=s$.
The same inequalities give $c>7$, so $c=10$
by $24c^2+(32-4c)^2\le3\cdot32^2$ and parity.
Write $z=V_{C,H}=V_{C',H}$. It is rational
with denominator dividing eight by insertion.
Indeed the two entries are conjugates by the
column at $H$ and each is rational by evaluating
at $H$ with the other label as insertion.
The squared length of the column at $H$, including
the two cycles, gives
\[
          8(10/32)^2+2z^2+(-1/4-2z)^2\le1 .
\]
Also $z\ge0$ by the pair column sum, since
$a=0$. Hence $z=0$.
Write $g=S_{C,H}=S_{C',H}$. Similarly $8g$ is
integral and in fact even, since
$8(S_{C,C}+S_{C,C'})=4-8g$ is the trace of an
integer in the quadratic field of discriminant
$\pm8$. At $H$ the diagonal of $I+V-2S$ gives
$g\ge1/4$, and equality is impossible by the
nonzero mixed entry with $C+C'$. Thus $g\ge1/2$.
The first moment on $(C+C')/\sqrt2$ gives
\[
          1/4+2g^2+(1/2-g)^2\le(1+1/2-g)/2,
\]
a contradiction. Here the term $1/4$ retains
the two axes at twist one.

\subsection{Three small conjugates}

We finish the proof of Theorem~\ref{thm:quarticnofive}.
The two remaining cases have $R=s$ and
\[
\begin{array}{c|cc|ccc}
 (f,h)&a&c&s&Q&t_0=3/5-s\\\hline
 (8,8)&0&2&.425&.55&7/40\\
 (16,8)&2&2&.55&.30&1/20
\end{array}
\]
In particular $W>.027$ by the second line
of \eqref{eq:qrfprices}. Use the dimension
gap of Lemma~\ref{lem:q3gap}, with
$B=10^{-8}\sqrt D$ and threshold $100\sqrt B$.
All nonunit dimensions exceed $.02\sqrt D$.

Use the two axes of Theorem~\ref{thm:quarticplane}.
As in \eqref{eq:qrfaxis}, to within
$10^5/\sqrt D$ the second row is one of
\[
 (0,t_0/2,0,t_0/2),\quad(t_0/2,0,t_0/2,0),
 \quad (0,0,t_0/\phi,t_0/\phi^2),\quad
                  (0,-\phi t_0,\phi^2 t_0,0)
\]
up to the same reindexing as there.
Indeed each entry has modulus above $.02/\sqrt D$
and the product is below $.007/D$ by the first
axis and its trace. As before two entries
have modulus below $10^{-32}$ and the other
two above $.018$, giving the stated precision.
Call the corresponding entries $\lambda_i$ and
take indices in the order $1,2,-1,-2$.

As in \eqref{eq:qrfzero}, for each nonzero $j$
take $z=5(p_1+r_j)-1$, $g_0=5\lambda_j-1$.
We have $|g_0|>.3$, $16g_0$ integral and $z\ne g_0$
by the trace test. Thus
\[
        |N_K(z)|\le16^4|N_K(z-g_0)|
                              <10^{14}/\sqrt D ,
\]
using eight as an upper bound on the other
three conjugates of the difference. This gives
a mark $i\ne1$ in each column $j$, with
$|p_i+\lambda_{ij}-1/5|<10^{-26}$.

Here we keep track of how often each column
can be marked. Write $k=1/5$. The limiting
values $\pi$ on the first axis are in the
following table. We allow the interchange
of positions two and four where necessary.
The last column counts the possible marks in
the four columns, in any order.
\[
\begin{array}{c|c|c}
\text{second axis}&\pi&\text{counts}\\\hline
 A,B &(0,k-t_0,k,k)&1,1,1,1\\
 A,B &(0,k-t_0/2,k-t_0/2,k)&1,1,2,2\\
 C,E &(0,k-\alpha,k,k-\beta)&1,1,1,1\\
 C,E &(0,k,k-t_0,k)&1,1,1,1
\end{array}
\]
In line three $\alpha,\beta$ are the nonzero
entries on the second axis. For verification
use the substitution of \eqref{eq:qrfpatterns}.
Choose $i$ among the three nonvacuum positions
in each column, require agreement at repeated
choices and fill a missing position by the
sum $s$. Check $k-\lambda_{ij}=\pi_i$ at
all positions to count the marks. Discard
nonpositive nonvacuum entries. For these two
$t_0$ the discrepancies in the agreement and
sum tests when nonzero exceed $.001$. In
particular the actual $p_i$ are within $10^{-24}$
of $\pi_i$.

\paragraph{A single mark in each column.}
On these lines the nonzero values of
$|5(\pi_i+\lambda_{ij})-1|$ exceed $.04$,
by direct substitution. Thus at each mark
the norm bound now gives
\[
                  |p_i-\pi_i|<10^{19}/\sqrt D.
\]
At least two distinct positions are marked.
By the trace we have error less than
$10^{20}/\sqrt D$ throughout.

Here is an obstruction to this much precision.
Put $F=\Q(\sqrt5)$, let $\sigma$ correspond
to index two, and use exponents $u,v=0,1,2,3$.
Form the matrix over $F$
\[
         L_{uv}=\sigma^{-u}(\pi_{2^{u+v}}).
\]
It is nonsingular. At the first line its
determinant in absolute value is
\[
        |(5t_0-3)(5t_0-1)(25t_0^2+1)|/625 .
\]
At the last two lines the corresponding
expression is
$|(5t_0-3)(5t_0-1)^2(5t_0+1)|/625$,
using $\alpha+\beta=t_0$ and
$\alpha-\beta=(\sqrt5\pm2)t_0$ up to sign.

Take $a_v$ to be the cofactors of row zero
in $80L$. These are algebraic integers,
with both conjugates bounded by $6\cdot80^3$.
Put
\[
                       z_*= \sum_v a_v p_{2^v}.
\]
The value $z_*$ is nonzero, since after
substitution of the table we get $80^3\det L$
up to the sign of the determinant, with error
below $10^{-70}$. At each of the other three
embeddings the substituted sum vanishes, by
construction of $L$. Yet $Dz_*$ is integral
by the simultaneous units. This gives
\[
 \frac1{7100^2 D}<\frac1{N_K(D)}
 \le |N_K(z_*)|
 \le (24\cdot80^3)^4 (10^{20}/\sqrt D)^3 ,
\]
impossible at $D>10^{200}$.

\paragraph{Two marks.}
Only the second line remains. Here $X=-1/5$,
$Y=t_0/2$ and $Z=\pm t_0$ to within $10^{-22}$,
in the notation of \eqref{eq:qrfpatterns}.
The negative sign violates
$\sqrt5(Z+X)\ge-1/2$, since the left side
is the expectation of the product away from
five on $(p+e)/\sqrt2$, as in
Section~\ref{sec:quarticpairfive}.

For $Z=t_0$ apply the final linear estimate of
Section~\ref{sec:quarticrationalfive}.
At $b=15$ take its first row. At $b\ge20$
use $l=2.2,c=-1.2,A=1.73,B=0$ there.
The quadratic contribution is unchanged.
The faithful contributions together are at
most $4/\sqrt{20}$, since at twenty
$1.73^2+1<4$, and at odd conductor at least
$35$ use $1.73^2+4<7$. At larger even
conductor the estimate at twenty suffices.
Thus one may use $C=1.31126$ and
$C=1.31126-3/\sqrt{15}+4/\sqrt{20}$ respectively.
In both cases
\[
       4W\ge s+Q+.44+1.2t_0+A(s-.2)-Bt_0-C-10^{-6}
                          > .51 .
\]
This contradicts \eqref{eq:qnften} and proves
Theorem~\ref{thm:quarticnofive}.
\hfill$\square$%

\section{A four with three further rational characters}
\label{sec:quarticfour}

We use a small part of the modular representation, together
with integrality in the original based ring. The same
unknown trace must give all the scalar products between
two lists of integral classes.

\begin{theorem}\label{thm:quarticfour}
In the setting of Theorem~\ref{thm:quarticrepeat},
if four occurs, some supplementary character takes
nonrational values.
\end{theorem}

Assume the contrary and write $A,B,C,H$ for the four
supplementary labels, of lengths $4,f,g,h$ with $f\le g\le h$.
We identify these labels with their standard basis vectors
in the modular representation, and use $\chi_i$ for
the corresponding rows of the character table.
Use $P_i$ for the four dimension labels, $P=\sum P_i$,
$x=P/2$, and $S,T,V,U,s,Q,R,W,L$ as in
Section~\ref{sec:quarticthird}. All simples in the fusion
category are self-dual. Put $w_i=\chi_i(\nu_2)$,
$c_i=1/f_i$, $z_i=w_i/f_i$ on the supplementary labels.
Then $w_A=0$ by \eqref{eq:q3rat}, and
\[
 s=1-\sum c_i,\qquad Q=1-\sum z_i,\qquad
 L=s^2+4\sum c_i^2,\qquad W\le1/10+10^{-40}.
\]
For the last bound use the proof of \eqref{eq:qrften}
directly on $\chi_A$, since $h^4\le N_K(D)$.
The three remaining lengths are at least six and none
is seven by the preceding sections.

\subsection{The two columns at four}

Write $b=4SA$, $a=b_A$ and let a subscript $+$ restrict
to twist one. As in Section~\ref{sec:quarticrepeat},
$b$ is integral, supported at twists of two-power order,
with entries one on the $P_i$, and
\[
      \sum_{i=A,B,C,H} b_i=0,\qquad
      4+\sum_{i=A,B,C,H} b_i^2\le\|b_+\|^2\le 8+2a.
\]
In particular $-1\le a\le2$. If $a=-1$, there is just
one further supplementary entry one, say at $J$, and
the support off induction is at $-1$. But
$\langle Sx,b_+\rangle=1$ by orthogonality and
$STS=T^{-1}ST^{-1}$, as $b_+=(b+Tb)/2$.
This gives $s=3/4-1/f_J$, leaving no room for the
other two lengths. Thus $a\ge0$.

The block of $A$ at two meets a dimension label.
Indeed the sum of $b$ on that block is four by
\eqref{eq:quarticrepeat} with one label. Without
a dimension label the supplementary entries would
have sum four on a subset and minus four on its
complement, costing at least sixteen squares.
Thus $a\equiv D_i/4$ in residue at a matching place.
In particular, if any length is divisible by eight
then $a$ is even. If $a=0$ and two does not split completely in $K$,
all four dimension labels meet $A$. Indeed at most
two positions there would require a subsum at least
two among the last three entries of $b$, of sum
zero. This costs at least six squares and only four
are available. Three positions require complete
splitting since reduction to a rational character is
constant on each decomposition orbit.

For an insertion $J$ of twist one, the trace of the
second rotation on an integral class $Z$ agrees
modulo two with $\tau(Z^2 F(J))$, with $\tau$ the
unit coefficient. This follows first on simples
and then by additivity modulo two. In particular
$f_i V_{iJ}$ is even for even $f_i$, by taking
the integral character row, whose square is $f_i$
times itself. Thus
\[
       t=1+V_{AA}-2S_{AA}
\]
is a half-integer at most two. It is positive since
the $x,A$ entry of $I+V-2S$ is $-1$.
For $f_i$ divisible by eight in the block of $A$,
take $Z=(\chi_A-\chi_i)/2$ with insertion $A$.
This gives
\[
       16S_{AA}+f_i^2 S_{iA}
            \equiv 2(4V_{AA}-f_i V_{iA})\pmod8 .
\]
Since $4S_{iA},2V_{iA}$ are integers, $t$ is then
integral.

Apply \cite[Lemma~3.11]{R7} to $x,A$. On the
invariant subspace $U$ has the same entries as $S$
at $A$ by isolation at three. In $U+2V+2I-5S$ the
$A$ diagonal is $2t$ and the cross entry is $-2$.
Thus
\begin{equation}\label{eq:q4scalar}
 Q\ge2s-1+1/t,\qquad
 R\ge\max\{5s-2Q-2+2/t,\ s+(Q-1)/2\}.
\end{equation}
Suppose the only supplementary lengths divisible
by three are $j=0,1,2$ nines. Then for some $k=\pm3$,
\begin{equation}\label{eq:q4onlynine}
                     R\ge s-j/18,\qquad R_k\ge s+j/9 .
\end{equation}
Indeed the proof of \eqref{eq:qstar9} gives
$\sum_i\Re e_i\le3j/2$ at the nines, and a
choice of $k$ with $\sum_i b_k(e_i)\le0$.
For $j=0$ use isolation. In general the entries
from each dimension position to a rational
supplementary label $i$ for $S,V,U$ are
$c_i,z_i,\Re\chi_i(\nu_3)/f_i$, respectively,
by the insertion formula as in \eqref{eq:qstar9}.

\subsection{Residues and the range of the calculation}

Use $n=(f,g,h)$ and write $a_0$ for the discriminant
of the quadratic subfield if $K$ is cyclic, or one
otherwise. For an odd prime $l\mid fgh$ we have
\begin{equation}\label{eq:q4odd}
   v_l(D)=-v_l(s)=\max_{r\in n}v_l(r),\qquad
                    a_0 fgh\in\Q_l^{\times 2}.
\end{equation}
Indeed \eqref{eq:qt5n} applies without change, using
Lemma~\ref{lem:pureprime}. In the determinant of
the eight character rows the dimension factor
contributes $\disc K/N_K(D)$ up to squares.
The latter norm is a local square by the common
scalar residue of $l^{v_l(D)}/D$. In particular
the odd square-free part of $fgh$ divides $a_0$,
and its primes are one modulo four since the
quadratic character is a square of a quartic one.

At two, if $v_2(fgh\disc K)$ is odd, then
$v_2(N_K(D))$ is odd. This requires total ramification
by invariance of the ideal of $D$. Thus all three
conductors are even. In the biquadratic case it also
requires that no length be divisible by eight.
In fact the three local quadratic conductors are
$4,8,8$ and the different exponent is eight.
For a uniformizer $\pi$ some $g$ has
$v_\pi(g\pi-\pi)=2$, since the sum of these three
valuations is eight by the different formula for
a uniformizer. The argument of Lemma~\ref{lem:qplocal}
gives $\Tr(\pi\mathcal O/D)\subseteq\Z_2$, so
$v_\pi(D)\le9$, excluding $8\mid D$.

We specify the local partner tests used below.
For each length of valuation one at an odd $l$ use
Proposition~\ref{li:conductor}, as in
Section~\ref{sec:quarticpoles}. If the maximum
valuation is at least two, two lengths $r,r'$ of
valuation one must pair together, with
\[
        l^2\mid r+r',\qquad r+r'\ge2l^2,\qquad
                      w_r\equiv w_{r'}\pmod l .
\]
Here subscripts indicate positions, even for equal
lengths. Indeed the row difference divided by $l$
is integral and cannot have norm one. A dimension
partner of such a length requires $v_l(D)=1$ by
the different formula. When the maximum is one,
every dimension factor needs a single partner.
There are fewer than four available. Thus there
is either total ramification and one partner, or
two ramified quadratic places with two partners.
In the second case a quadratic subfield must split,
and the partner lengths agree modulo $l^2$ by
the common residue in \eqref{eq:qt5n}. With three
lengths of valuation one, two must pair together.

At two the lengths of valuation one occur in a
pair, if at all. Indeed a dimension partner would
again force a single partner at every dimension
factor, by the invariant valuation and different.
This is impossible since $A$ meets a dimension
factor and has valuation two. In more detail the
single-partner conclusion follows when the conductor
on a dimension factor contains the maximal ideal
and the residue field is prime, as in
Section~\ref{sec:quarticprime}. These conditions
hold at a dimension partner of a valuation-one
rational factor and transfer to every conjugate
place. For a set $J$ of supplementary positions
forming a dyadic block,
\begin{equation}\label{eq:q4out}
        \sum_{J} c_i\in\Z_2,\qquad
        \sum_J(c_i-z_i)=0,\qquad
        f_i+f_j\equiv2(w_i-w_j)\pmod8\quad(i,j\in J,\ i\ne j).
\end{equation}
Use the block idempotent for the first assertion,
Proposition~\ref{li:rotation} at the vacuum for the second
and \eqref{eq:fourhalf} for the third. The last
congruence also holds between distinct rational rows
in the block of $A$.

\paragraph{The scalar calculation.}
The exact tests for this section and the next are
in \rankfile{checks/quarticfour.py}{\nolinkurl{checks/quarticfour.py}} on GitHub. Use the $209$
field profiles of Section~\ref{sec:quarticthird}
and \eqref{eq:q3a} for $(1,0),(0,1),(j,1)$,
$1\le j\le6$ or $j=8$. In \eqref{eq:q3b} use
$20(l,m)$ in the following array:
\[
\begin{array}{rrrrr}
(20,20)&(25,20)&(28,20)&(30,20)&(36,18)\\
(36,20)&(40,20)&(40,25)&(45,18)&(50,15)\\
(50,18)&(55,16)&(60,15)&(60,20)&(60,30)\\
(60,40)&(80,15)&(80,20)&(80,40)&(100,30)\\
(100,40)&(120,25)&(120,40)&(160,40)&(200,40)
\end{array}
\]
Use error $10^{-7}$ in both tests including
the rounding allowance in $4W\le2/5+4\cdot10^{-40}$.
For $0\le m\le2$, the lower bound on $R+mQ$ in
\eqref{eq:q4scalar} takes its minimum at
$Q=8s/5-3/5+4/(5t)$. Substitution gives
\[
     s<.5441,\qquad s<.443\ \ (t\le1),\qquad
                 s<.435\ \ (\text{two splits completely}).
\]
For the last test all conductors are odd and
the three characters take value one at two.
Thus $6\le f\le14$, $g\le53$ by
$1/f+2/g>.2059$.

Leave $(f,g)=(8,8),(8,9)$ aside. At $h\ge10^4$
a length of dyadic valuation one among $f,g$
requires the other one as partner. Indeed pairing
a length $r\le53$ to $h$ requires
$|w_h-1|\ge h/r$ by \eqref{eq:q4out}, whereas
$r$ here is at most $26$ by $1/f+1/g+10^{-4}>.2059$
and $|w_h|\le\sqrt{8h}$.
Enumerate $w_f,w_g$ by \eqref{eq:q3rat} and
$\sum w_i^2/f_i\le8$. In the tests above allow
\[
 0\le 3/4-1/f-1/g-s\le10^{-4},\qquad
 |1-z_f-z_g-Q|\le
          \sqrt{(8-w_f^2/f-w_g^2/g)/10^4}.
\]
Use $Q^2+4(z_f^2+z_g^2)\le1$ by projecting $Vx$.
Use \eqref{eq:quarticQ}, \eqref{eq:q3c},
\eqref{eq:q4scalar} at $t=2$, using the lower
endpoint in $s^2$ and dropping $4/h^2$ in $L$.
Take the weaker endpoint in each term, including
after substituting each lower bound on $R$ into
\eqref{eq:q3b}. There are eight records.
At $(6,6)$ none of the fields ramifies at three
and at $(8,11)$ none ramifies at eleven, contrary
to the partner test. The only other record has
$(f,g)=(8,12)$, $(w_f,w_g)=(0,4)$ and conductors
$(5,15,15)$. Two has just one place since it is
inert in the quadratic subfield. The eight cannot
meet the four or the twelve by \eqref{eq:fourhalf}.
It cannot form a block with $h$ by the same
estimate on $|w_h-1|$ as above.

At $h<10^4$ use all the arithmetic tests above
and the indicators of \eqref{eq:q3rat}. Use also
$Q^2/s+\sum w_i^2/f_i\le8$ and $Q^2+4\sum z_i^2\le1$.
Use the same scalar tests with exact $s,Q,L$,
including the first bound of \eqref{eq:q4onlynine}
when applicable. For $j=1$ refine \eqref{eq:q3a}
at $(2,1)$ by Lemma~\ref{lem:qones3}.
When three is unramified, use multiplier $1/2$
on the quadratic mode in a cyclic field or on
the smallest term in a biquadratic field, and
$5/6$ on both other terms. In a ramified
biquadratic field use $1/2$ on the single
unramified term. For $j=2$ with three unramified,
apply \eqref{eq:q3b} also at $(3,1)$ to $U_k$
with the second bound of \eqref{eq:q4onlynine},
using the costs of Lemma~\ref{lem:thirdparts}.
Here $4W_k\le 2/5+4\cdot10^{-40}$ by the
argument for \eqref{eq:qrften} with the smaller
cutoffs of Section~\ref{sec:quarticthird}.
Use $1,3/2,2$ for $t$, with one covering $t\le1$.
No completely split case passes these tests.
Choose the set $I$ of supplementary positions
in the block of $A$, among those of length divisible
by four. Test \eqref{eq:fourhalf} inside $I$.
All dimension positions meet $A$ when $t=2$
or when $t>1$ and some length is divisible by eight,
since then $a=0$. This is also required unless
some quadratic subfield splits at two. When it is
required, any remaining positions divisible by four
form a single block if present, so test
\eqref{eq:q4out}. Exclude $t=3/2$ if $I$ contains
a length divisible by eight.

There are $67$ records on $24$ triples, all with
$t>1$. Four records have $(f,g)=(8,16)$, all
at conductors $(8,16,16)$. In order of the lengths
the remaining data on these records are
\[
  (h,w_B,w_C,w_H)=(16,2,2,2),\ (25,2,2,1),\
                     (32,2,2,2),\ (36,2,2,0).
\]

One record has $(f,g,h)=(9,9,16)$, evaluations
$(1,1,2)$ and conductors $(8,12,24)$. This
would give $s=67/144$, $Q=47/72$, impossible
by Lemma~\ref{lem:qramnine}.

\paragraph{The common trace.}
For each of the other $62$ records take the symmetric
supplementary squares $S',V'$ of $S,V$. Write
\[
          M_{ij}=f_i S'_{ij},\qquad
          N_{ij}=f_i V'_{ij}.
\]
Their entries are integers by the insertion formula
and their row sums are $f_i-4,f_i-4w_i$, respectively.
Enumerate off-diagonal entries of $S'$ of modulus less
than one on the grid of denominator $\gcd(f_i,f_j)$.
Use the same grid for $V'$ with denominator halved
when both lengths are even. Otherwise $V'_{ij}=S'_{ij}$
by odd isolation. Strictness follows for $S'$ by the
entries on $P$ and for $V'$ when either $w_i$ or
$w_j$ is nonzero. In the calculation we allow the
endpoints for $V'$ if both vanish.
Determine diagonals by row sums. Test $N_{ii}$
even at even lengths, equality with $M_{ii}$ at
odd ones, and the row norm bounds
\[
     4+\sum_j M_{ij}^2\le f_i^2,\qquad
     4w_i^2+\sum_j N_{ij}^2\le f_i^2 .
\]
Use the column bounds at $A$, including the block
sums of $b$ and $4VA$ on $I$ when all dimension
positions are there. The sum of $4VA$ on $I$
is always four, since $VA$ has zero entries on
the dimension positions and $A$ is fixed away
from two. Require $I_4+V'\pm2S'$ positive
semidefinite. For each pair in $I$ and for
the pair of dyadic valuation one use
\[
 M_{ik}\equiv M_{jk}\pmod2,\qquad
 f_i M_{ik}+f_j M_{jk}\equiv2(N_{ik}-N_{jk})\pmod8 .
\]
These are evaluation on the forgotten classes and
second rotation on the integral half-difference.

For each $i$ take the two integral classes $F(i)$
and $\nu_2^i$ with insertion $i$.
Their component at the dimension character is
$D/f_i,w_iD/f_i$, respectively. Use a pair
$(u_i,B_i)=(1,M_{i,\cdot})$ or $(w_i,N_{i,\cdot})$
according to the choice. The integral scalar
products of these eight classes require the
simultaneous congruences
\begin{equation}\label{eq:q4gram}
 u_i u_j \Tr_K D+
      \sum_k f_k B_{ik} B_{jk}
                          \equiv0\pmod{f_i f_j}.
\end{equation}
Indeed the contribution of a supplementary row
$k$ is the product of the evaluations divided by
$f_k$ and symmetry gives its displayed numerator.
The calculation simply intersects arithmetic
progressions for the same integer $\Tr_K D$.
None of the $311$ matrix pairs passes this test.

\subsection{The pairs beginning with eight}

At $(8,8),(8,9)$, for $h\ge18$ the bound
$s<.443$ at $t\le1$ shows that $t>1$.
Also two cannot split completely. For smaller
$h$ use the same scalar and block tests as above,
including the split test. The conclusions are
the same. Thus $a=0$ and all dimension labels
meet $A$. The odd square-free part of $h$ has
all its primes one modulo four by \eqref{eq:q4odd}.
Both eights if present, or the single eight, must
meet $A$. Indeed in a separate block one eight
would require a partner $h=8k$ with $k\equiv-1\bmod8$
by reciprocal integrality, and two eights
would require $h=4k$ with $k\equiv-1\bmod4$.
Both are impossible. Consequently
\[
             w_B=2,\qquad t=2,\qquad VA=A,\qquad
              T^2 b=b,\qquad S b_+=2A+Tb/2 .
\]
Use \eqref{eq:fourhalf} and \eqref{eq:q3rat} for
the first, integrality of $t$ for the second
and $b_+=(b+Tb)/2$ for the last.
In particular $Vb_+=b_+$, since $Sb_+$ has
support at twists of order at most two.

If $g=8$ then $w_C=2$. The entries $b_B,b_C$
agree modulo two by reduction of $F(B),F(C)$
at $A$ and comparison with the dimension character.
Hence $b_H$ is even, and zero since
$b_B^2+b_C^2+b_H^2\le4$ and their sum is zero.
Now $V(B+C)$ has coefficient $1/2$ on each
dimension position. It is perpendicular to
$b_+$, so has scalar product $-2$ with $b_+-P$,
of squared norm four. This uses its whole remaining
norm. Thus
\[
                    V(B+C)=P-b_+/2 .
\]
Pair with $SJ$ for $J=B,C,H$. Since $S^*V=T^2 S$
and $Sb_+=2A+Tb/2$, we obtain
\[
                  S_{JB}+S_{JC}=4/f_J-b_J/4 .
\]
For $J=B,C$ this gives $S_{JH}=0$ by the row
sum on induction. For $J=H$ this is impossible.

Suppose $g=9$. Then $b_C=0$ by coprimality
and $b_B=-b_H=j$ with $|j|\le1$.
Since $V_{BA}=V_{BC}=0$ we have
$V_{BB}=-V_{BH}$. This entry is a multiple
of $1/4$, and $1/4+2V_{BB}^2\le1$ by
unitarity. Thus $V_{BB}\ge-1/2$.

Write $d=9 S_{CC}$. Then $9S_{CH}=5-d$,
and $V$ has the same entries on this row.
Rationally averaging the first moment of $9SC$
gives
\[
            4+d^2+(5-d)^2\le27+6d,\qquad 1\le d\le7.
\]
Project $I+V-2S$ on $x,A,C$. The $A,C$ entry
is zero, and the two diagonals are $2,1-d/9$.
Hence
\begin{equation}\label{eq:q4eightnine}
     s=37/72-1/h,\qquad
     Q\ge2s-\tfrac12+\frac{4}{9(9-d)} .
\end{equation}
For $3\nmid h$ we have $d=5$ and $R\ge s-1/18$
by \eqref{eq:q4onlynine}. Use the scalar tests at
these lower endpoints, including the refinement
at $(2,1)$ for $j=1$ above. At $h=64$, hence
for all larger $h$, only $(5,15,15)$ can remain.
For $h<64$ the same tests with the arithmetic
restrictions leave only $h=40$ at $(5,15,15)$.
This conductor is impossible by the proof of
\eqref{eq:qt5unram}, since $v_3(D)=2$ and the
four supplementary valuations are even.

Suppose $3\mid h$. By \eqref{eq:q4odd} the
valuation is even. First assume it exceeds two,
so $81\mid h$. The nine meets a dimension position
at three, since its block sum in $9SC$ must be nine
and the supplementary entries sum to five.
Thus $d\equiv D_i/9\equiv0\bmod3$, so $d=3,6$.
In particular \eqref{eq:q4eightnine} gives
$Q\ge2s-23/54$.

\paragraph{The two dyadic columns.}
Write $v=V_{BB}$, $r=8S_{BB}$, $w=A+B+C+H$,
$N=I+V-2S$ and $L=U-S+(I-V)/2$.
By isolation at three the $B$ diagonal of $L$
is $(1-v)/2$ and the $B$ entry of $Lw$ is $1/2$.
Hence
\begin{equation}\label{eq:qfourv}
 4(R-s)+2(1-Q)=\langle w,Lw\rangle
                       \ge\frac1{2(1-v)} .
\end{equation}
Reducing $F(B)$ at $A,B$, then using second
rotation parity on the half-difference with
insertion $B$, gives
\[
               r\equiv j\equiv4v\pmod2 .
\]
The two twist moments of the integral column $8SB$
give
\[
        4+4j^2+r^2+(4-2j-r)^2\le16+4r+16v .
\]
Indeed the squared mass on twist one is bounded
above by pairing the column with the average of
$I,T,T^{-1},T^2$, taking the rational average.
The weights at $-1$ and at order four vanish and
those at higher dyadic orders are $1/4$.

If $j\ne0$, then $8S_{BH}=4-2j-r$ is odd,
so $8\mid h$ and $h\ge648$. Project $N$ on
$x,A,B,C$. Eliminating $A$ gives the $B$
diagonal $1+v-r/4-1/8$ and cross entry $-j/4$
with $x$. The $B,C$ entry vanishes. Thus
\[
            Q\ge 2s-23/54+
                    \frac1{16(1+v-r/4-1/8)} .
\]
The denominator must be positive. The preceding
conditions leave only
\[
             (j,r,4v)=(-1,3,1),(1,1,-1),(1,1,1),(1,3,1).
\]
All fail the scalar tests with \eqref{eq:qfourv},
already at $h=648$.

Thus $j=0$ and $v=0,\pm1/2$. At either nonzero
value, pairing $VB$ with $b_+-P$ gives $-1$ since
$Vb_+=b_+$. The squared norm of $b_+-P$ is four.
Together with the entries on induction this exhausts
the norm of $VB$, so
\[
                   VB=P/2-b_+/4+v(B-H).
\]
Pair with $SC$. The left side gives zero, the
right side $(2-v(5-d))/9>0$. Hence $v=0$ and
$r=2,4$ by the moment bound.

Use $Q\ge2s-23/54$ and \eqref{eq:qfourv} in
the scalar tests. At multiples of $81$ below $648$
use also the arithmetic tests, and at $81$ use
$Q=23/36-1/81$ by odd isolation. This leaves
$81,324$ at $(8,16,16)$. At $648$, covering
all larger lengths, the only conductor triples are
\[
      (8,16,16),\ (5,8,40),\ (8,12,24),\ (5,15,15).
\]
The last is impossible by the trace form in
\eqref{eq:qt5unram}, since $v_3(D)$ and all
four supplementary valuations are even.

\paragraph{A nonzero imaginary part.}
Write $k=9Z_{0C}=\chi_C(\nu_3)$, with $Z=ST^3S$.
First suppose $\Re k=3/2$. Reversing the rotation
if necessary, $k=(3+\mathrm i\sqrt3\,b')/2$
with $b'\ge1$ odd. Here and below use $U,Y,U_i$
of Lemma~\ref{lem:thirdparts}. The dimension gap
gives $W_i\le1/10+10^{-40}$ as for \eqref{eq:qrften},
since $h^4\le N_K(D)<7100^2 D$.

In this paragraph compress all operators to the
upper triangular invariants. The joint eigenvalues
of $S,V,U,Y$ are
\[
   (ace,bce,ad'e,aye),\qquad -1/5\le e\le1,
\]
where
\[
\begin{gathered}
 (a,b)=(1,1),(-1/2,1),(0,-1),(0,0),\\
 (c,d',y)=(1,1,0),(-1/3,1,0),(0,-1/2,y),(0,0,0),
 \qquad |y|\le1/2 .
\end{gathered}
\]
Apply \eqref{li:trivial} at two
and three. The imaginary part at three is supported on
level nine and bounded after division by $\sqrt3$ by
$1/2$, by the same lower unipotent average as in
Lemma~\ref{lem:thirdparts}. It commutes with the
level projections, which determine the other two
operators there. This proves the assertion by Bruhat
at the remaining primes.

Consider the joint spectral projections of $A,B,C$.
The first two labels are fixed away from two and
$C$ away from three. Their three spectral spans
are pairwise orthogonal. Indeed $VA=A$, so $A$
uses only the first two dyadic types. Its products
with $B,SB$ are zero, and these separate the
two types. Each of $A,B$ can meet $C$ only in the
invariant space, where the product again vanishes
by orthogonality of the labels.

The projection of $x$ on the span for $A$ is $SA$,
of squared norm $1/2$, since $S_{AA}=0$ and
$\langle x,SA\rangle=1/2$. The span for $C$
costs squared norm at least $16/81$, since
\[
      \langle x,(U_3+I/2)C\rangle=(1+b')/3,\qquad
                     \|(U_3+I/2)C\|\le3/2 .
\]
At $r=2$ use $(S-I/4+3V/4)B$. Its product with
$x$ is $5/8$ and its squared norm is at most $5/4$.
Indeed $SVB=SB$ and $\|SB\|^2\le3/8$ by
$S^2\le S/2+(I+V)/4$ on the dyadic types.
This costs at least $5/16$, contradicting
$1/2+16/81+5/16>1$.

Thus $r=4$. Since $N_{BB}=0$, the two dyadic
types of $B$ are $(1,1),(0,-1)$ with equal
weights. The projection of $x$ here is $VB/2$.
Removing the two dyadic projections leaves
$X=x-SA-VB/2$, with
\[
  \|X\|^2=1/4,\quad
  \langle X,SX\rangle=s-3/8,\quad
  \langle X,VX\rangle=Q-1/2,\quad
  \langle X,U_iX\rangle=R_i-3/8 .
\]
Use $R_0=R$. Applying $I-S$ on $X,C$ gives
$(5/8-s)(1-d/9)\ge4/81$, ruling out $d=6$.

For $d=3$ we give two short projection inequalities.
In each row below $M\succeq0$ on the entire invariant
space and $\Lambda^2\preceq \alpha(I+3S)M$
on the spectral span of $C$.
\[
\begin{array}{c|c|c}
 M&\Lambda&\alpha\\ \hline
 7I/6-2S+V+U&3(3S+U+2Y)/16&1/8\\
 2I+3S+V+U_{-3}&(-I+30S+11U+13Y)/10&4/7
\end{array}
\]
For the first assertion substitute the endpoints of
$e,y$ above. For the second use only $a=b=e=1$.
The difference of the two sides is concave in $y$
when the square is subtracted, so again the two
endpoints suffice. Completing the square on the
spectral subspaces now gives
\[
 \langle X,MX\rangle\ge
        2\langle X,\Lambda C\rangle-2\alpha ,
\]
as $\langle C,(I+3S)C\rangle=2$.
The products of $X$ with $C,SC,UC,YC$ are
$0,2/9,1/3,b'/9$. Thus the two lower bounds
are $11/24-1/4$ and $106/45-8/7$.

In the field $(8,12,24)$ we have $h\ge648$.
The first row gives
\[
             3s+Q+R\ge2+5(s-3/8)-1/12>2.603 ,
\]
whereas \eqref{eq:q3b} gives less than $2.586$.
For $(5,8,40)$ and $(8,16,16)$ the second row gives
\[
            3s+Q+R_{-3}\ge3/2+106/45-8/7>2.71 ,
\]
whereas \eqref{eq:q3b} with Lemma~\ref{lem:thirdparts}
gives less than $2.689$. These checks use $(l,m)=(3,1)$.

\paragraph{The other real parts.}
Now $\Re k\ne3/2$. Since $2\Re k\in3\Z$,
the $C$ entry $2/3-4\Re k/9$ of $Lw$ has modulus
at least $2/3$. The $C$ diagonal is at most one
by $d\ge3$, and $L_{BC}=0$ by isolation.
Thus the lower bound in \eqref{eq:qfourv} gains
$4/9$, giving
\[
                   R\ge s+17/72+(Q-1)/2.
\]
This excludes $(5,8,40)$ and $(8,12,24)$ by the
scalar tests at $648$, and $(8,16,16)$ at $1296$
and above. In the latter field $h$ is a square by
\eqref{eq:q4odd} at three and the restriction on
the odd square-free part. At $729$ use
$Q=23/36-1/729$. At $324$ we have
$Q=23/36-w_H/324\ge 2s-23/54$, so $w_H\le14$.
The label $H$ meets $A$ at two by reciprocal
integrality, whence $4\mid w_H$ by \eqref{eq:fourhalf}.
It also meets $C$ at three, since three is inert
and both meet the dimension positions. Thus
$w_H\equiv1\bmod3$, giving $w_H\le4$.
Both lengths now fail the same scalar tests.

At $81$ the scalar tests require $(8,16,16)$
and $W>.0984$. As three is inert, the two
rows of lengths nine and eighty-one agree
modulo three. We include the short integral
calculation which gives a contradiction.
Change signs of the seven nonunit columns to
make the second signs positive. Orthogonality
now uses signed dimensions. Divide by the least
nonunit dimension $m$. By the proof of
\eqref{eq:qrften} the resulting seven entries
have squared norm below $10.163$. One has
absolute value at least $2-1/m$ by the row
of length four, and the others at least one.
Replacing these absolute values by $2,1,\ldots,1$
in the respective positions costs less than
$.082$ in the sum of absolute errors, by
subtracting the two squared norms. Each of the
four supplementary tails therefore annihilates
the resulting signed vector exactly. Indeed its
scalar product before rounding is $-1/m$ and
the error is at most $8\cdot.082$.

The first tail is $(-1,-1,0,0,0,0,1)$ up to
order. Take successively tails of squared norms
seven and eight with sums one and zero, of
product $-1$ with each earlier tail. Require
the second congruent to the first modulo two.
Sort columns with identical earlier entries.
There are two choices after the second tail
and ten after the third. Taking also the
signed vector, up to overall sign, gives ten
choices. None allows the tail of
$(\chi_H-\chi_C)/3$, of squared norm ten and
sum zero, with products $0,0,-3,0$ against the
three tails and the signed vector.
To sort this last tail one can leave the signed
vector free until the last product is tested.

\subsection{The local Weyl matrices}

For the lists left by the three preceding calculations
we use the local Weyl matrices at unramified primes.
At such an odd prime
$l$, write $S_l$ for the local Weyl matrix. On
the four dimension positions it commutes with
the regular translations since the diagonals away
from $l$ supply them all. It is symmetric and
the entries there are rational by
Lemma~\ref{lem:localcolumns}. Its eigenvalues
on these four positions belong to $[-1/l,1]$
by the upper triangular compression formula
in \eqref{li:trivial}. At an eigenvalue $u$ we may
multiply the corresponding term of the upper bound
on $2s+Q$ in \eqref{eq:q3a} by
\begin{equation}\label{eq:q4local}
                     \frac{2+(l-1)u}{l+1}.
\end{equation}
Indeed this affine function majorizes the absolute
value on the local spectrum $1,-1/l,0$. Use
the common local compression of $S,V$, decomposing
the Fourier vectors by its eigenspaces as in
Section~\ref{sec:sixnine}. The two inverse types
have the same expectation by symmetry.

\paragraph{A single pole of order two.}
First take $(4,8,16,36)$ over the cyclic field
of conductor sixteen. Write $J$ for the label of
length thirty-six. All dimension positions meet
$J$ and $v_3(D)=2$. The entries of $9S_3$ at $P_i,J$
are a common integer $k$ by Lemma~\ref{lem:localcolumns},
since $J$ is fixed by the diagonals and the
four dimension labels are permuted transitively
by the diagonals away from three. The
$J$ diagonal in $9S_3$ is $9-4k$ by the block
sum. The compression to $P/2,J$ therefore has
eigenvalues $1,1-5k/9$ in $S_3$. Thus $k=1,2$
since zero would make $S_3$ fix $J$, giving
integrality of $1/f_J$ at three by
Theorem~\ref{thm:localintegral}.

On the dimension positions the first column
of $9S_3$ has integral entries of sum $9-k$
congruent to $-k$ modulo three. Indeed multiply
the entries of the corresponding $S_3$ column
by the respective codegrees. The results are
evaluations of an integral class over the
splitting valuation ring, since the complementary
Weyl matrix is integral there. At $J$ we get
$k f_J/9$, and use \eqref{eq:qt5n} at three.
In cyclic order let the column be $(m,n,r,n)$
in $9S_3$. At $k=1$ the quadratic eigenvalue
$(8-4n)/9$ is zero by its range and congruence,
and $(m-r)/9\le2/3$ on the faithful modes.
At $k=2$ the quadratic eigenvalue
$(7-4n)/9$ is $1/3$. Thus \eqref{eq:q4local}
bounds $2s+Q$ by $1+2/(3\sqrt2)+10^{-7}<1.472$,
whereas $2s+Q>1.69$.

The list $(4,8,16,25)$ is similar at five.
Here $25S_5$ has first column $(m,n,r,n)$ on
the dimension positions of sum $24$ with all
entries one modulo five. The quadratic eigenvalue
$(24-4n)/25$ gives $n=1,6$. At $n=1$ we have
$m+r=22$ and $(m-r)/25\le4/5$. At $n=6$
the quadratic eigenvalue is zero. Thus
\eqref{eq:q4local} gives $2s+Q<1.49$ in both
cases, whereas $2s+Q=1.63$.

\paragraph{Two poles of order two.}
Return to $(4,8,9,h)$ with $v_3(h)=2$.
Use \eqref{eq:q4odd}: $h/9\equiv1\bmod3$ and
$a_0\equiv2\bmod3$, the first assertion from
noncancellation at the largest valuation. Thus
$K$ is cyclic and three is inert in its quadratic
subfield. Three cannot ramify in $K$. Indeed the
proof of \eqref{eq:qt5unram} uses precisely
that the quadratic discriminant is nonsquare
at three, here $a_0$, and that the valuations
at three are even. More explicitly, in the
ramified case the quadratic extension of the
unramified quadratic field $L$ is generated by
$\sqrt{3u}$ with $N_{L/\Q_3}(u)$ nonsquare
by the discriminant. In the trace form replace
$9/D$ by a scalar unit up to squares. The part
of odd valuation is a binary trace form on $L$
scaled inside the trace by a scalar times $u$.
It has square determinant, contrary to
Lemma~\ref{lem:sixwitt}.

So three is inert in $K$ and both $C,H$ meet
the dimension positions. In fact neither can
be isolated, and a block of those two alone has
nonintegral reciprocal sum. The $C$ column of
$9S_3$ agrees with $9SC$, so $d\equiv1\bmod3$.
The entries from $H$ to the dimension positions
in $9S_3$ are a common integer $k\equiv1\bmod3$
by the weighted column argument, using
$9/D\equiv1$. The $H$ diagonal is $4+d-4k$
by the block sum. Its range $[-3,9]$ with
$d=1,4,7$ gives $k=1$. Thus the dimension
column $(m,n,r,n)$ has sum seven and entries
one modulo three. The quadratic eigenvalue
is $1/3$. On the field list, multiplying only
the quadratic term by $2/3$ gives $2s+Q<1.491$.
But $h\ge36$ gives $2s+Q\ge4s-4/9\ge3/2$
by \eqref{eq:q4eightnine}.

\paragraph{The two nines.}
At $h=9$, $s=29/72$, $Q=19/36$ and $R\ge7/24$
by \eqref{eq:q4onlynine}. The field test with
\eqref{eq:q4odd} leaves only $(8,16,16)$.
Here $n=1$ and $m+r=5$. The faithful eigenvalue
$(m-r)/9$ is at most $1/3$ or is one. In the
first case
\[
              4/3=2s+Q\le(2/3)(1+1/\sqrt2)+10^{-7},
\]
which is impossible.

If the eigenvalue is one, the local unitary
$S_3$ fixes $P_0-P_2$, using subscripts modulo
four in cyclic order. The whole local group
fixes this difference since $T_3$ does.
Consequently its images by $S$ and $V$ are
integral at three. In particular, with
$p=1/D$ and $y=p B_0$ for $B_0=\FPdim(\nu_2)$,
\[
                 p-p_2,\quad y-y_2
                    \quad\text{are integral at three}.
\]
Since $9p$ is a unit this gives
$B_0\equiv B_{0,2}\bmod9$, where the second
subscript denotes the opposite embedding.
Write $B_0=1+3b_0$ locally, using the common
reduction with the nines. Then $\bar b_0$ belongs
to the quadratic residue subfield. Moreover
$\Tr B_0\equiv4\bmod9$ by pairing $\nu_2$
with $F(C)$: the two entries at the nines
contribute $5/9$. Thus $\bar b_0$ has trace
zero. By the eight signs and character
orthogonality,
\[
 \Tr(p(B_0-1)^2)
     =7-\sum_{i=A,B,C,H}(w_i-1)^2/f_i
     =53/8 .
\]
Reducing modulo three gives
$\Tr_{\F_{81}/\F_3}(\bar b_0^2)=1$, since
$9p\equiv1$. A trace-zero element of $\F_9$
is zero or has square $-1$, a contradiction.

\paragraph{The last two power-of-two lists.}
It remains to exclude $(4,8,16,16)$ and
$(4,8,16,32)$ at conductor sixteen.
Use $K=\Q(x)$ with
$x=\sqrt{2+\sqrt2}$, $z=\sqrt{2-\sqrt2}$.
The integral basis $1,\sqrt2,x,z$ follows
from its discriminant $2^{11}$.
Let $\sigma$ take $x$ to $z$, $z$ to $-x$.
For $i=1,2,3$ the class $U_{\sigma^i}-1$
vanishes on the supplementary rows. Pair with
the class forgotten from a sixteen to obtain
\[
          \Tr(\sigma^i(p)/p)\equiv4\pmod{16}.
\]
We can write $p=r(2-x)^j u^2$, with $r$ positive
rational, $0\le j\le3$ and $u$ an integral unit.
Indeed the fractional ideal is invariant, and
$2-x$ has norm two and is totally positive.
Every totally positive unit is square. The four
conjugates of $1+x$ have independent sign vectors
since each is negative at just one embedding,
and the unit group modulo squares has order
sixteen by Dirichlet's theorem.

For clarity the three traces divided by four
have the following residues modulo four:
\[
\begin{array}{c|ccc}
 j&1&2&3\\ \hline
 0&1&1&1\\
 1&3&3&1\\
 2&3&1&3\\
 3&1&3&3
\end{array}
\]
It suffices to multiply with $u=1+b\sqrt2+cx+ez$
for $b,c,e=0,1$. Indeed these cover the unit
residues modulo two, their squares suffice modulo
four and $\Tr(\mathcal O_K)\subseteq4\Z$.
Thus $j=0$. The norm of $D$ is a square, excluding
the last list by discriminant parity. On the first
list $s=1/2$ and $v_2(\Tr u^2)=2$, since the
constant coordinate of $u$ is odd. This gives
$v_2(D)=3$, impossible at a sixteen. This proves
Theorem~\ref{thm:quarticfour}.
\hfill$\square$%

\section{A four with conjugate characters of equal codegree}
\label{sec:quarticconjugate}

\begin{theorem}\label{thm:quarticconjugate}
In the simple commutative spherical case of
quartic degree and even norm, if a formal
codegree four occurs, the supplementary
codegrees are $4,h,F,F'$ with $h$ rational
and $F,F'$ distinct quadratic conjugates.
\end{theorem}

Suppose instead all four supplementary codegrees
are rational. By Theorem~\ref{thm:quarticfour}
some characters are conjugate. The four at $A$
is single. Keep $P,x,b,a,t$ of
Section~\ref{sec:quarticfour}. The argument at
$A$ through \eqref{eq:q4scalar} uses only the
rationality of its character and the lengths.
Indeed $4SA$ is still integral, with constant
entries on each orbit, and $U_g$ still has
value one on all supplementary positions.
The same holds for the bound on $W$, using
real parts in the third indicator. We retain
the scalar tests of that section, in particular
$s<.5441$. The calculations for this section
are in \rankfile{checks/quarticconjugate.py}{\nolinkurl{checks/quarticconjugate.py}}.

\subsection{The possible lengths}

For a single cubic orbit of common length $f$
we have $6\le f\le14$. The field discriminant
divides $f^3$ by the squared minors of the
three character rows. A cyclic cubic field
requires a prime one modulo three or the
factor nine in its conductor. Thus $f=7,9,13,14$.
The determinant of the character table excludes
seven and fourteen. Indeed the cubic discriminant
is a square and both the discriminant of $K$
and $N_K(D)$ have even valuation at seven by
the absence of total ramification there.
Nine is excluded by the argument at the start of
Section~\ref{sec:quarticnofive}, since the triple
must meet a dimension label at three and
$-v_3(s)=1$. At thirteen
$s=3/4-3/13$, $Q=1-3/13$, $R=s$ by isolation.
The scalar tests fail on all fields.

We are left with a conjugate pair $C,C'$ of
common length $f$, and a rational character
$H$ of length $h$. Write $\delta$ for the
signed discriminant of the pair. We have
\begin{gather}
   |\delta|\mid2f,\qquad |\delta|\le f,\qquad
   f=|\delta|v^2\quad(\delta<0,\ v\in\Z),\label{eq:qcfdisc}\\
   s=3/4-2/f-1/h,\qquad 2/f+1/h>.2059 .\nonumber
\end{gather}
Use the row $J=(\chi_C-\chi_{C'})/\sqrt\delta$
and Section~\ref{sec:sixsame}. In particular
$f\ne6,9$. We have $h\ge6$, $h\ne7$, $f\le51$.

For every odd prime $l\mid fh$, as in
\eqref{eq:q4odd}, we have
\begin{equation}\label{eq:qcfodd}
  -v_l(s)=\max\{v_l(f),v_l(h)\}=v_l(D),\qquad
                     a_0|\delta|h\in\Q_l^{\times2}.
\end{equation}
For the determinant take the absolute square,
so that an imaginary pair contributes $|\delta|$.
In particular the odd square-free part of
$|\delta|h$ divides $a_0$. If $v_2(\Delta|\delta|h)$
is odd, the same restriction at two holds as in
Section~\ref{sec:quarticfour}. All three conductors
are even and, in the biquadratic case, neither
$f$ nor $h$ is divisible by eight.

If one valuation on $f,h$ is one at $l$, their
maximum is one. To see this, work over an
unramified splitting base. Every exterior
factor of valuation one has a single partner
with maximal ideal as conductor, as in
Section~\ref{sec:quarticnofive}. A factor of
higher valuation cannot be such a partner by
the different formula. The two unramified
factors of the pair cannot partner each other
since $2/f$ is not integral at $l$. When
$v_l(f)=1$ the field $K$ must ramify at $l$,
since each of its factors needs a partner and
there are at most three available. If also
$l\mid\delta$ and $l\mid h$, a quadratic
subfield of $K$ splits at $l$. Indeed there
are then just two exterior factors, both
totally ramified over the original base, and
each must have a dimension partner. In particular
the rational $H$ has a totally ramified partner
of degree two.

At $f=7$ we have $\delta=-7$. By
\eqref{eq:qcfodd}, seven divides $h$, so
these two partner blocks occur. Put
$\beta=7S(C+C')$. As in
\eqref{eq:quarticrepeat}, its sum on the block
of the pair is fourteen. Each of the two dimension
entries there is two, so the equal entries at
$C,C'$ are five. The remaining entry at $H$
is $-4$. Averaging the first twist moment gives
\[
   16+2\cdot25+16\le14+6\cdot10 ,
\]
which is false.

\paragraph{A restriction at eight.}
If $f=8$, we have $\delta=\pm8$ and the row
$B=(\chi_C+\chi_{C'})/2$ is integral of squared
norm four. It gives the common reduction of
$C,C'$ at two. It cannot be congruent to
$\chi_A$ since the half-sum would have unit
entry one and squared norm two. Thus the pair
does not meet $A$. It must meet a dimension
position. Otherwise $1/4+1/h$ would have
to be integral at two, requiring $h=4k$
with $k\equiv-1\bmod4$. But the odd square-free
part of $h$ divides $a_0$ by \eqref{eq:qcfodd}.
Thus a quadratic subfield of $K$ splits at two.

Moreover $a=2$. Indeed $a$ is even. At $a=0$
the other three entries of $b$ must be zero,
since they have the form $j,j,-2j$ with at
most four squares available. The block sum
then puts every dimension label with $A$.
Thus $t\le1$ at $f=8$. The bound for $s$
in the scalar calculation with a quadratic
subfield split at two and $t\le1$ is less
than $.41$, so $h\le11$.

\paragraph{The calculation.}
For $f\ge10$ take
$h<1/(.2059-2/f)$. Use the arithmetic restrictions
above. For $i,j$ the evaluations of the second
indicator summed over the pair and taken at
$H$, respectively, use \eqref{eq:q3rat}.
Put $Q=1-i/f-j/h$. Use \eqref{eq:q4scalar}
at $t=2$ and \eqref{eq:q3a}, \eqref{eq:q3b}
with the same coefficients as before. If
$3\nmid fh$, use also $R\ge s$. If $3\nmid f$
and $h=9$, use $R\ge s-1/18$ by
\eqref{eq:q4onlynine} and the refinement of
\eqref{eq:q3a} at $(2,1)$ for one nine from
Section~\ref{sec:quarticfour}. Both apply to
a conjugate pair since it is fixed locally at
three and we use the sum over the pair.
The surviving lengths are
\[
\begin{array}{c|r|l}
 f&\delta&h\\ \hline
 8&8,-8&8\\
 10&5&9,16,36,144\\
 12&8&8,10\\
 16&-4,8&8 .
\end{array}
\]

At $f=8$ the entries $b_C,b_{C'},b_H$ agree
modulo two, by evaluating the three forgotten
classes at $A$ and at a matching dimension
position. Since $a=2$, they must be $0,0,-2$
by the sum and squared norm. The twist-one
mass of $b$ is already twelve on induction,
so the rest has twist $-1$. But then
\[
       1=\langle Sx,b_+\rangle=2s+1-4/8=5/4 .
\]

At $f=10$ the unramified dyadic factors
of the pair must partner one another. Indeed
they have valuation one, $h$ does not, and
a dimension partner would force single partners
at all dimension factors while $A$ meets one
of them. Thus $J$ is even, since five is odd.
It has squared norm four, so has just one
nonzero entry, impossible by orthogonality
with the dimension row.

At $f=12$ the integral row $B$ of squared norm
six gives the reduction of the pair at two.
Again the pair cannot meet $A$, since
$(\chi_A+B)/2$ would have nonintegral squared
norm. For $h=8$, $s=11/24$ forces $t>1$
and thus $a=0$. All dimension positions then meet
$A$ by the block sum as above, yet neither
$2/12$ nor $2/12+1/8$ is integral at two.
For $h=10$ the tests require $(5,15,15)$,
so two has just one place in $K$. Also $H$
cannot meet $A$, since $4+10$ is not divisible
by four. Thus the pair and $H$ form a block
by themselves. We get
\[
                 i/12+j/10=2/12+1/10
\]
by the block identity in \eqref{eq:q4out},
which applies to the orbit sum. None of the
surviving evaluations satisfies this identity.

\subsection{At sixteen}

It remains to treat the lengths $4,8,16,16$.
The scalar and arithmetic tests give $(8,16,16)$
at $\delta=-4$. At $\delta=8$ they give
\[
       (8,16,16),\quad(5,8,40),\quad(8,12,24),
       \quad(5,15,15),\quad(5,20,20).
\]
Put $p=1/D$. For all $g\in\Gal(K/\Q)$ we have
\begin{equation}\label{eq:qcfsixteen}
           \Tr p=1/2,\quad v_2(p)\le-4,\quad
                   \Tr(gp/p)\equiv4\bmod16.
\end{equation}
The last assertion follows exactly as at the
end of Section~\ref{sec:quarticfour}, since
all the codegrees outside the dimension orbit
are rational. That argument at $(8,16,16)$
applies as written, giving $v_2(p)=-3$.

\paragraph{The two biquadratic fields.}
Take $Z=2^m p$ integral and primitive at two,
so $0\le v_2(Z)<1$. The determinant gives
$r=v_2(N_K Z)=0,2$ since $|\delta|h=64$.
Thus $m\ge4$, and $m\ge5$ if $r=2$.
In particular $\Tr Z$ is divisible by eight,
or by sixteen if $r=2$.
Reduce the four coordinates of $Z$ in an
integral basis modulo sixteen. This preserves
$r$, both trace tests and the congruences
on $gZ/Z$, since the relative change has
valuation at least $4-r/4>3$ at each place,
and the traces are rational.
In the order of the fields above the counts
at $r=0,2$ after testing $\Tr Z$ are
$(8192,3072)$ and $(16384,2048)$.
For each $g$ test
\[
        \Tr\left(gZ\prod_{j\ne1}jZ\right)
                         \equiv4 N_K Z\bmod 2^{4+r},
             \qquad j\in\Gal(K/\Q).
\]
No residue satisfies all three tests.

\paragraph{The two remaining cyclic fields.}
We give the unit calculation explicitly. These
are the real cyclotomic fields of conductors
$15,20$. In each write $X=2\cos(2\pi/b)$ with
$b$ the conductor, so $1,X,X^2,X^3$ is an
integral basis. The relations are respectively
\[
             X^4=X^3+4X^2-4X-1,\qquad X^4=5X^2-5 .
\]
Use the following elements, with entries of
degree at most three given by their coordinates
in that basis.
\[
\begin{array}{c|rr}
 &15&20\\ \hline
 A_5 &1+X&X\\
 B_* &(-1,1,1,0)&(2,-3,-1,1)\\
 e_1 &-1&-1\\
 e_2 &(-1,3,0,-1)&(2,0,-1,0)\\
 e_3 &(-1,1,0,0)&(2,1,-1,0)\\
 e_4 &(-1,-3,1,1)&(3,3,-1,-1)
\end{array}
\]
The first two norms are $-5,-9$ at $15$
and $5,-4$ at $20$. Thus the elements generate
the unique primes at five and at the other
ramified prime, of respective ramification
indices four and two. The four $e_i$ have
norm one and generate the units modulo squares.
Indeed their sixteen products with exponents
zero or one have distinct quadratic residue
patterns under the four reductions
$(l,X\bmod l)$ in the corresponding line
\[
\begin{array}{c|cccc}
 15&(29,4)&(29,14)&(31,3)&(31,6)\\
 20&(19,6)&(19,11)&(19,13)&(79,43).
\end{array}
\]
Use Dirichlet's theorem for the order of
the quotient.

By invariance of the ideal and odd norm
valuation at five by discriminant parity,
$p$ is therefore a positive rational multiple
of $Z u^2$, where $u$ is an integral unit and
\[
            Z=A_5^i B_*^j\prod_{k=1}^4 e_k^{a_k},
         \qquad i=1,3,\quad j,a_k\in\{0,1\}.
\]
Require all four real embeddings of $Z$ to be
positive. This leaves four choices at each
conductor, all with $j=1$ at $15$ and $j=0$
at $20$. Hence $Z$ is a unit at two.
By \eqref{eq:qcfsixteen} we must have
$\Tr(Zu^2)\equiv0\bmod8$. For $u$ take the
$240,192$ residues modulo four of odd norm
in the two fields, respectively. The square
is determined modulo eight. No trace is
divisible by eight. This proves
Theorem~\ref{thm:quarticconjugate}.
\hfill$\square$

\section{A dyadic partner in a quadratic pair}
\label{sec:quarticdyadic}

\begin{theorem}\label{thm:quarticdyadic}
Under the hypotheses of Theorem~\ref{thm:quarticrepeat}
suppose the supplementary codegrees are $g,h,F_+,F_-$
with rational characters $G,H$ at $g,h$ and
$F_\pm$ distinct quadratic conjugates.
If $v_2(h)=1$, then $v_2(g)=1$ and $G,H$
form a dyadic block.
\end{theorem}

In particular in Theorem~\ref{thm:quarticconjugate}
the rational length $h$ cannot be twice an odd
integer. A relation between two rotations bounds
the larger quadratic codegree without using the
dimension gap.

\subsection{A local column of squared length four}

Use $C_\pm$ for the other two labels, $d$
for their field discriminant and $m,X,Y,v,u$
as in Section~\ref{sec:quarticlowmass}, so
\[
       F_\pm=m(X\pm Y\sqrt d)/2,\qquad
       X^2-dY^2=4v,\qquad X=vu .
\]
Put $w=C_++C_-$, $S=S_2 S_*$ with $S_*$
the product of the odd local Weyl elements.

A rational character of dyadic valuation one
cannot have a dimension partner in this degree.
Indeed $\alpha=2S_2 H$ has integral entries by
Lemma~\ref{lem:localcolumns}, with the same
entry at each of the four dimension labels since
$H$ is fixed by all diagonals. Its squared length
is four. A nonzero entry there would use all
four squares, contrary to the sum two on
induction. If the only partner were a dimension
factor the sum two on the block would therefore
give $S_2 H=H$. Then $SH=S_*H$ is integral at
two, contrary to its vacuum entry.

Suppose $H$ does not pair with $G$. By
Proposition~\ref{li:conductor} its partner comes from
the quadratic field and is totally ramified over
$\Q_2$. In the split case the second factor of
that field would also have valuation one. It
cannot pair with $G$ since this leaves a pure
dimension block, excluded by Lemma~\ref{lem:pureprime}.
If it has a dimension partner then each dimension
factor has a single partner as well. Indeed the
dimension conductor is then the maximal ideal at
one place and hence at every place. The residue
fields are prime, so the projected orders are
maximal. There is more than one dimension place
because the quadratic subfield splits. The only
remaining possible partner is $G$, which would
have to have valuation one, already excluded for
a dimension partner.

Thus $d$ is even and $H,C_+,C_-$ form one block.
The different formula gives
\begin{equation}\label{eq:qdyval}
                  2v_2(m)+v_2(v)=1+v_2(d).
\end{equation}
Moreover $4\mid g$, since a dimension block must
meet $G$. In $\alpha$ the entries on $C_+,C_-$
are equal. Their sum with the entry at $H$ is two.
Consequently they are both one with zero at $H$,
the other possibility $S_2 H=H$ having been
excluded. The two remaining squares have local
twist $-1$, since $\alpha^*T_2\alpha=0$ by the
local modular relation. It follows that
$V_2=S_2T_2^2S_2$ fixes $H$, and hence also $w$
by the block sum.

On the induction positions this gives
\begin{equation}\label{eq:qdypair}
                         2 SH=Vw,\qquad
                         S(H+w)=V(H+w).
\end{equation}
Indeed $S_*$ preserves the $T_2$-eigenspaces
and the projection of $\alpha$ at one is $w$.
On either $H$ or $w$, the odd part of $V$ has
the same entries at the induction positions
as $S_*$ by the unit Bruhat identity, since
both vectors are fixed by the odd diagonals.

Write $a=\chi_G(\nu_2)$, $c=\chi_H(\nu_2)$,
$z_\pm=\chi_\pm(\nu_2)/F_\pm$. Evaluating
\eqref{eq:qdypair} at the vacuum gives
\begin{equation}\label{eq:qdyxy}
      y=z_++z_-=2/h,\qquad
      x=1/F_++1/F_-=u/m=(1+c)/h .
\end{equation}
We also have $h\mid m$. In fact each of the
four supplementary entries of $SH$ belongs to
$\frac1m\Z$. At $C_\pm$ use symmetry, rationality
of $H$ and integrality after multiplication
by $F_\pm$. At $H,G$ use $Vw/2$, since the two
entries of $V$ at $C_\pm$ against a rational
character are equal and rational by the insertion
formula in either direction. Multiplication
by $F_\pm$ again gives algebraic integers.
As the four entries sum to $1-4/h$, we get
$h\mid4m$ and then $h\mid m$ by \eqref{eq:qdyval}.

\subsection{Bounding the larger member}

Put $t=(2+c)/h$ so $2x+y=2t$ and
\[
                    s=1-1/g-t,\qquad Q=1-a/g-t .
\]
Since $a<g/2$ by \eqref{eq:q3rat}, $a$ is even
and $4\mid g$, we have $(2+a)/g\le1/2$.
In \eqref{eq:q3diff} at $(2,1)$ write
$\lambda=2t-2(2/F_++z_+)$. Thus, with
$H_\eta=H_\eta(2,1)$ and $\eta_d$ the quadratic
mode of the pair,
\[
\begin{aligned}
  5/2&\le 2s+Q+3t\\
     &\le \sum_{\eta\ne1,\eta_d}H_\eta+
             \sqrt{H_{\eta_d}^2-2\lambda^2}
                  +\tfrac32\lambda+3(2/F_++z_+)+10^{-7}\\
     &<2.242+3(2/F_++\sqrt{8/F_+})+10^{-7}.
\end{aligned}
\]
Here maximize the two terms involving $\lambda$
by Cauchy--Schwarz, giving $\sqrt{17/8}\,H_{\eta_d}$.
The bound on the sum with this replacement
uses the $209$ fields with $d$ even.
Thus $F_+<1200$.

\paragraph{The remaining integers.}
All numerical tests of this section are in
\rankfile{checks/quarticdyadic.py}{\nolinkurl{checks/quarticdyadic.py}}.
Use the quadratic rays through ratio $1200$,
since $F_->1$, and require
\[
    m(X+Y\sqrt d)<2400,\qquad
                  2d^2Y^2\le m^2v^2 .
\]
The second test is the quadratic projection
of $S$. Impose \eqref{eq:qdyval}, $h\mid m$,
$h\ge6$, $v_2(h)=1$, and \eqref{eq:q3rat}
at $c=uh/m-1$. This gives $t\le1/3$.
Lemma~\ref{lem:q3gap} now applies since
$g^4\mid N_K(D)$.

First take $g=4$. Then $Q=s+1/4$ and
$W\le1/10+10^{-40}$. With $R\ge s+(Q-1)/2$
the scalar tests of Section~\ref{sec:quarticfour}
give $s<.51$. Imposing $1/4\le s<.51$ leaves
\[
\begin{array}{rrrrrrr}
 d&v&X&Y&m&h&c\\\hline
 8&1&6&2&28&14&2\\
 8&1&6&2&36&6&0\\
 12&6&6&1&6&6&0\\
 12&6&18&5&18&6&0\\
 24&3&6&1&12&6&0
\end{array}
\]
All violate discriminant parity at three or
seven. In fact $dvhg$ must have even valuation
at every prime three modulo four, and at
every odd prime when $K$ is biquadratic, by
the determinant and the invariance of $(D)$.

For $g\ge8$ we have $g<1600$. Indeed the
unmodified sum of the three $H_\eta$ above
is less than $1.918$ when a quadratic subfield
has even discriminant. Yet
$2s+Q\ge2-2/g-\sqrt{8/g}$.
Take multiples of four in this range. Use the
preceding parity conditions, \eqref{eq:q3rat}
at $g$, $s\ge1/4$, $Q\ge|2s-1|$ and the same
scalar tests with $W\le1/7+10^{-40}$ and the
last two terms of \eqref{eq:q3c} for $R$.
For $0\le b\le2$ one can first minimize $bQ+R$
at $Q=8s/5-3/5$.

There are $46$ records, all with $h=6$,
$v_3(g)=1$ and $v_3(F_\pm)>1$.
Thus $G,H$ must pair at three. Neither the
quadratic factors nor the dimension factors
can partner these valuation-one positions
by their different exponents and the
single-partner lemma. Require $9\mid g+6$
and $a\equiv c\bmod3$. This leaves
\[
     (5,8,40),\quad d=8,\quad
      (v,X,Y,m)=(1,6,2,36),\quad g=48,\quad a=12,\quad c=0 .
\]

Write the two second evaluations as
$(A\pm B\sqrt8)/2$. Since $y=1/3$ we have
$3A-8B=12$, so $A=4+8k$, $B=3k$ for some
integer $k$. Their contribution to the squared
norm of $\nu_2$ is $(2+k^2)/3$, while $G$
contributes three. Thus $k\le3$. At $(2,1)$
the difference $\lambda$ is $\sqrt8(8-k)/36$.
By \eqref{eq:q3diff},
\[
       41/24=2s+Q\le 2/\sqrt5+2/\sqrt{40}
                        +\sqrt{1/2-400/1296}+10^{-7} ,
\]
a contradiction. This proves
Theorem~\ref{thm:quarticdyadic}.
\hfill$\square$

\section{The six and the local actions at two and three}
\label{sec:quarticsix}

\begin{theorem}\label{thm:quarticsix}
In the simple commutative spherical case of
quartic degree and even norm there is no
formal codegree six.
\end{theorem}

Take a positive conjugate. We retain the notation
of Sections~\ref{sec:quarticthird} and
\ref{sec:quarticdyadic}. We use the following
observation also for a coordinate outside induction.

\begin{lemma}\label{lem:q6zero}
Let $E$ be a signed twist-one coordinate fixed
by all diagonals, with rational vacuum entry
$S_{0E}$ of valuation $-1$ at three. Then
$(S_3 E)_{P_i}=0$ at all four dimension positions.
In particular a rational character of codegree
of valuation one at three cannot have a dimension
partner there.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:localcolumns}, $A=3S_3 E$ is rational
and integral away from three. At three use $S_3=S_*^{-1}S$
and the integrality of $SE/S_{0E}$ and $3S_{0E}$.
Thus $A$ is integral. It is fixed by all diagonals,
so has a common entry $k$ at the $P_i$.
Put $a=\langle E,A\rangle$. Rational averaging
of $A^*T_3 A=3a$ gives
\[
         4k^2+a^2\le\|A|_{T=1}\|^2\le3+2a .
\]
Here $E$ is not a dimension label. If $k\ne0$
we get $|k|=1$, $a=1$, with no other entry
at twist one. The sum on induction would be
$4k+1$ or $4k$ instead of three or zero.
For the last assertion, a dimension partner
would be the unique other local factor in the
block by Proposition~\ref{li:conductor}. The block
sum now gives $a=3$ and $S_3 E=E$, impossible
by integrality at three of the other Weyl elements.
\end{proof}

\subsection{A rational character of length six}

Suppose first we have such a character $H$.
Put $A=3S_3H$ and $B=2S_2H$. Each column is
integral with constant entries on character
orbits. Neither column has a dimension entry
and $H$ cannot have a dimension partner at
either prime, by the lemma and the argument
at the start of Section~\ref{sec:quarticdyadic}.

At two the only possible partners are a rational
character $G$ of length $g$ with $v_2(g)=1$,
or a ramified quadratic factor. Indeed the
partner must be totally ramified, and there
is no totally ramified cyclic cubic at two.
If it is a single position $J$ of a larger
orbit, the sum of $B$ on $H,J$ is two, so the
two entries are one. Otherwise $S_2H$ is a
coordinate and $SH$ is integral at two. Every
conjugate of $J$ also has entry one. This is
impossible, since the sum on induction is two
and four squares there would contradict
$B^*T_2 B=2$.

In the quadratic case the block is $H,C,C'$.
Its sum forces $B_H=0$, $B_C=B_{C'}=1$,
and both remaining squares have local twist
$-1$. In the rational case $S_2(H+G)=H+G$.
We cannot have $g=6$, since then
$S(H+G)=S_3(H+G)$, impossible at the vacuum
by Lemma~\ref{lem:q6zero}. Hence $g>6$ and
as in Lemma~\ref{lem:twoexternal},
\begin{equation}\label{eq:q6rt}
 B=H+G+r+t,\qquad
 2S_2G=H+G-r-t,\qquad 2S_2r=H-G+r-t .
\end{equation}
Here $r,t$ are signed coordinates at $1,-1$,
respectively, outside induction. Indeed the
two extra signs have opposite twists and
$S_2(H-G)$ must have a component at local
twist one since $S(H-G)$ does. The induction
sum excludes $r$ there, and the modular
relation gives the last formula.
Each of $r,t$ is fixed by all diagonals since
$B$ is and the two twists distinguish them.

In both cases $S_2T_2^2S_2$ fixes $H$.
At induction positions therefore $VH$ agrees
with $S_3H$ by Bruhat at three and isolation
away from six. In particular
\begin{equation}\label{eq:q6zero}
                         \chi_H(\nu_2)=0 .
\end{equation}

\paragraph{A rational partner at two.}
Let $S_*$ denote the product away from two.
At the vacuum the column $S_*H$ has entry
zero by the preceding argument. Since $S_2$
fixes $H+G$, the corresponding entry of
$S_*G$ is $1/6+1/g$. Also $S_*t$ has entry
zero and $S_*r$ has entry $1/6-1/g$ by
\eqref{eq:q6rt}. Consequently
\[
        S_{0r}=-1/g,\qquad
        \chi_G(\nu_2)=1+g/6.
\]
For the second identity use Bruhat on $G$
as for $H$. Thus $g=6j$ with $j$ odd and
$j\le45$ by $(1+j)^2\le8g$. Moreover
$3\mid j$. Otherwise Lemma~\ref{lem:q6zero}
applies to $G,r$ as well as $H$, so
$SH=S_3B/2$ has zero vacuum entry.

At three $H$ thus has its partner among the
last two positions. Let $J$ denote one position
of this partner, with $n=1$ or $2$ positions
in total, and $L$ the other supplementary
position if $n=1$. Put
\[
        a=A_H,\qquad b=A_J,\qquad
        q=A_G,\qquad u=\langle r,A\rangle.
\]
Then $a+nb=3$, $a\ne3$ and, for $n=2$, $q=0$.
For $n=1$ we have $A_L=-q$. Hence
\[
                a^2+nb^2+2q^2+u^2\le3+2a.
\]
This gives $a=1,2$ and $|q|+|u|\le1$.
From $6SH=2S_2 A$ we get
\[
          6S_{HH}=a+q+u\le3,\qquad
          6S_{GH}=a+q-u\ge0 .
\]
On the block of $H$ at three the sum of
$6SH=3S_3B$ is three. On the whole induction
vector the sum is six, with four already on
the dimension positions. Thus $n=1$ and
\begin{equation}\label{eq:q6signs}
                6S_{JH}\ge0,\qquad 6S_{LH}\le-1 .
\end{equation}
Since $H$ is rational the opposite signs
separate the two characters, which must
therefore both be rational.

Write $k,\ell$ for their lengths. We have
$k\equiv3\bmod9$, $k\ge12$ by reciprocal
integrality on $H,J$. Moreover $9\mid\ell$.
Indeed at a three-unit length $S_3 L=L$,
contradicting \eqref{eq:q6signs} by $3S_3B$.
With valuation one there would be no available
partner since $G$ has higher valuation and
Lemma~\ref{lem:q6zero} excludes a dimension
partner. Neither $k$ nor $\ell$ has dyadic
valuation one. Otherwise the two must pair
there, leaving a pure dimension block.

\paragraph{A quadratic partner at two.}
Here the remaining character $G$ is rational,
and $4\mid g$ since it has to meet the
dimension labels by Lemma~\ref{lem:pureprime}.
If the quadratic lengths are different use
Theorem~\ref{thm:quarticdyadic}. Otherwise
denote them by $f$ and their signed field
discriminant by $\delta$. Equation~\eqref{eq:qdypair}
and its proof use only the local column and
the sum $C+C'$, so \eqref{eq:qdyxy} gives
$2/f=1/6$ by \eqref{eq:q6zero}. Thus $f=12$.
We have $2v_2(f)=1+v_2(\delta)$ by the different
formula. By \eqref{eq:qcfdisc} this gives
$\delta=8$.

Three is inert in this field. Thus $H$ pairs
with $G$ at three and $g\equiv3\bmod9$.
Over an unramified splitting base the two
positions of length twelve must each pair
with a dimension factor, since they cannot
pair together by reciprocal integrality and
there is no pure dimension block. By the
different formula each dimension factor has
the maximal ideal as conductor, and has a
single partner. In particular three ramifies
in $K$. As in \eqref{eq:qcfodd},
$8\cdot6g a_0$ is a square at three, so
$a_0\equiv1\bmod3$. Here $a_0$ is as in
Section~\ref{sec:quarticfour}.

\paragraph{The last lengths.}
All supplementary lengths in the two cases
are now rational. Use $W\le2/19+10^{-40}$
from the six in Section~\ref{sec:quarticpoles},
since each length to the fourth power divides
$N_K(D)$. Apply \eqref{eq:q3b} with the
coefficients of Section~\ref{sec:quarticfour},
minimizing $mQ+R$ by the last two bounds
in \eqref{eq:q3c} at $Q=(8s-3)/5$.
The calculation in \rankfile{checks/quarticsix.py}{\nolinkurl{checks/quarticsix.py}}
gives $s<.671$ in all fields. In either case
$s\ge7/12$, leaving nine conductor triples.
If three ramifies and $a_0\equiv1\bmod3$
then $s<.627$. With the quadratic partner,
$s=2/3-1/g$, so $g=12$ by its congruences.
Now $\chi_G(\nu_2)=0$ by \eqref{eq:q3rat} and
congruence to $H$ modulo three. Thus
$(s,Q)=(7/12,2/3)$ by \eqref{eq:qdyxy},
failing the same scalar tests.

In the rational case
\[
           s=5/6-1/(6j)-1/k-1/\ell<.671 .
\]
Using $j\ge3$ and $k\ge12$ gives
$\ell<9000/211$, hence $\ell=9,27,36$ since
$9\mid\ell$ and $v_2(\ell)\ne1$.
Apply \eqref{eq:q4odd} at three with product $6gk\ell$.
For $\ell=27$ the bound on $s$ forces $j=3$, $k=12$.
But $v_3(6\cdot18\cdot12\cdot27)=7$ and $3\nmid a_0$,
contrary to the square condition.
For $j=3$, $\ell=9$ we have $s=2/3-1/k$, so
$-v_3(s)\le1<v_3(\ell)$, also impossible.
In the remaining ranges $k<31$, hence $k=12,21$
by $k\equiv3\bmod9$ and $v_2(k)\ne1$.
Take $j=3,9,\ldots,45$ and put $P=6gk\ell$.
By \eqref{eq:q4odd}, $v_p(Pa_0)$ must be even
at each odd prime $p\mid P$. At three require
also $-v_3(s)=\max_{r\in\{6,g,k,\ell\}}v_3(r)$
and $Pa_0/3^{v_3(Pa_0)}\equiv1\bmod 3$.
This leaves only
\[
    (6,g,k,\ell)=(6,90,12,9),\qquad
       (5,15,15)\text{ or }(5,20,20).
\]
Again $\chi_J(\nu_2)=0$ by congruence to $H$.
Thus $(s,Q)=(113/180,32/45)$, failing
\eqref{eq:q3a}--\eqref{eq:q3c}.

\subsection{Nonrational characters of length six}

For completeness consider an orbit of such
characters. A cubic orbit is impossible since
the field discriminant divides $6^3$ and a
cyclic cubic would require at least $3^4$
in the discriminant if ramified only at two
and three.

For a quartic orbit the field discriminant
divides $6^4$. The only possibility is
$\Q(\mathrm i,\sqrt{-3})$. Indeed a character
of order four would need conductor divisible
by sixteen, and two quadratic conductors
divisible by eight are also impossible. This
leaves just the quadratic discriminants
$-3,-4,12$. Write the character row
\[
       X+\mathrm iY+\omega(Z+\mathrm iB)
\]
with integral rows and $\omega$ a primitive
cube root. Taking the four sign projections of
the four orthogonal rows gives
$\|2X-Z\|^2=6$ and $\|Z\|^2=2$.
The unit entry of $2X-Z$ is two. Its two other
nonzero entries are odd and hence on the
support of $Z$. As $Z$ is antisymmetric under
duality these positions are dual. Orthogonality
of $2X-Z$ with the dimension row forces a
nonunit of dimension one, impossible.

For a quadratic orbit $C,C'$ we must have
$\delta=-3$ by Section~\ref{sec:quarticthird}.
Write $\chi_C=X+\omega Y$. The integral
antisymmetric row $Y$ has squared norm four,
so is supported with signs on two dual pairs.
These require the last two characters to be
nonreal as well. On the self-dual positions
the squared length of the restriction of
$\chi_C$ is two. Indeed on the two dual pairs
the four entries each have squared modulus
at least one. The squared length on the
self-dual positions includes the unit and
is even. In particular $\chi_C(\nu_2)$ is even.

At two $C,C'$ have different reductions since
$Y$ has an odd entry. Over the unramified
splitting base each of the two positions has
a single partner by the conductor formula.
Neither can have a dimension partner. Indeed
$2S_2 C$ is rational integral by unramifiedness
and Lemma~\ref{lem:localcolumns}. Its entries
on the dimension positions agree since the
diagonals fixing $C$ act transitively there,
as $K$ is real. The sum and squared length
argument at the start of
Section~\ref{sec:quarticdyadic} now applies.
So the two partners use up both other supplementary positions,
and the sum of all dimension labels is fixed at two.
Pair this sum with $C$ for $S$ and $V$ as in
Lemma~\ref{lem:pureprime}, placing each odd Bruhat diagonal on
the sum, which it fixes. This gives $\chi_C(\nu_2)=1$,
contrary to evenness.
This proves Theorem~\ref{thm:quarticsix}.
\hfill$\square$%

\section{Four rational supplementary characters}
\label{sec:quarticrat}

\begin{theorem}\label{thm:quarticrat}
In the simple commutative spherical case of quartic
degree and even norm, if all four supplementary
characters are rational-valued, the three smallest
supplementary codegrees are $8,8,8$ or $8,8,9$.
\end{theorem}

We take a positive conjugate. Order the lengths as
$f\le g\le k\le h$. By Theorems~\ref{thm:quarticfour},
\ref{thm:quarticnofive}, \ref{thm:quarticsix} and
\ref{thm:quarticprime}, we have $f\ge8$.
We use $w_i,c_i,z_i$ as in Section~\ref{sec:quarticfour}.
By $h^4\le N_K(D)$ the dimension gap there applies
throughout. Thus $W\le 1/7+10^{-40}$, and
$W\le4/33+10^{-40}$ if $f=8$, by the estimate for
an eight in Section~\ref{sec:quarticpoles}.

\subsection{An equality in the second moment}

On the upper triangular invariants, with brackets
denoting compression, put
\[
     A=I+[V]-2[S],\qquad
     \lambda=\langle x,Ax\rangle=1+Q-2s .
\]
Then
\begin{equation}\label{eq:qrweights}
      4\sum_i (z_i-2c_i)^2\le \lambda(3-\lambda).
\end{equation}
Indeed $0\preceq A\preceq 3I$ by
\cite[Lemma~3.11]{R7}. Project $Ax$ on $x$ and
the four supplementary labels.

If $\lambda=0$ then each supplementary length
is a power of two. In fact the local eigenvalues
in the proof of the same lemma give
\[
  1+(b-2a)e,\qquad
  (a,b)=(1,1),(-1/2,1),(0,-1),(0,0),\qquad
                        -1/3\le e\le1
\]
for $A$, with $e$ the product of odd local
eigenvalues of the compressed Weyl elements.
Vanishing forces $e=1$ and hence all the odd
eigenvalues are one. Since the local actions
are unitary, $x$ is fixed by each odd Weyl
element. Now $Sx=S_2x$ is integral away from
two by the local formula of
Lemma~\ref{lem:localcolumns}. Its four
supplementary entries are $2/f_i$.

\subsection{Four nines}

\begin{lemma}\label{lem:qrfournines}
Suppose the four supplementary lengths are nine,
with either four rational characters or a cubic
orbit and a rational character. Then for one
$k=\pm3$ we have $R_k\ge2/3$. Neither of the
two conductor triples $(5,12,60),(8,12,24)$
is possible.
\end{lemma}
\begin{proof}
We have $s=Q=5/9$. In fact each second evaluation
is one by Proposition~\ref{li:rotation}. Equivalently,
on the cubic orbit the evaluations belong to the
intersection of the character field with $K$, which
is $\Q$, and their sum is three.
Write $Z=ST^3S$ and
$e_j=\chi_j(\nu_3)$ for the four evaluations.
As in \eqref{eq:qstar9}, the entries of $9Z$
from $j$ to the dimension labels are all
\[
        e_j=(3a_j+\mathrm i\sqrt3\,b_j)/2,\qquad
        a_j,b_j\in\Z,\qquad a_j\equiv b_j\pmod2 .
\]
Indeed the cubic character field, if present,
is totally real. After adjoining $\zeta_3$ its
intersection with $K(\zeta_3)$ is still just
$\Q(\zeta_3)$, so the insertion formulas in the two directions
and Corollary~\ref{li:support} and Proposition~\ref{li:rotation} give the same conclusion.
In particular $e_j$ is constant on the cubic orbit,
since its conjugates over $\Q(\zeta_3)$ coincide.

Put $a=\sum a_j$, $b=\sum b_j$ and $E=\sum e_j$.
Then $R=1-a/6$. Positivity of $U-S+(I-V)/2$
on the sum of all four labels gives $a\le4$,
with equality only when every $a_j=1$.
Since $\max R_{\pm3}=1-(a-|b|)/6$, it suffices
to exclude $a=4$, $b=0$.

Suppose these two equalities hold. In a residue
block $B$ at three let $d_B$ count its dimension
labels and $E_B$ sum its supplementary evaluations.
For two different blocks
\[
                         d_B E_C=d_C E_B .
\]
Indeed the block sum is fixed locally at three,
and each supplementary label is fixed away from
three. Pair the $Z$ columns of the supplementary
labels in $C$ with the sum of $B$, then reverse
the two blocks and use symmetry. Thus
$4E_B=d_B E$, and $\sum_{j\in B} b_j=0$.
Each nonempty group of supplementary labels
in one block therefore has size two or four.
Its $b_j$ agree modulo three, by evaluating the
coefficient of $\zeta_3$ in the indicator, so
each is divisible by three. The column estimate
\[
            4|e_j|^2+|9-4e_j|^2/4\le81
\]
gives $|b_j|\le3$. Thus two values are $3$ and
two are $-3$. The corresponding entries of
$U_3x$ are twice $4/3$ and twice $-2/3$,
by Lemma~\ref{lem:thirdparts}.
Their squares sum to $40/9>4$, impossible.

Now take the two indicated fields. The calculation
of Lemma~\ref{lem:qones3} applies with $r=4$.
In fact the rational singleton suffices for
Lemma~\ref{lem:pureprime}, all four codegrees
are rational and every supplementary label
is fixed away from three. The sum of the four
entries of the first column of $9S_3$ on the
dimension positions is five, with each entry
congruent to $-4$ at three. The same square
calculation at the inertia difference gives the
two ramified modes $\mathrm i\epsilon_j/\sqrt3$.
In the notation of that calculation the two
real parts, say $A,C$, satisfy $2A+2C=5$,
$2A\equiv2C\equiv1\bmod3$. Hence the unramified
expectation $u_0$ is $-1/3,1/3$ or $1$.
For $u_0\le1/3$, \eqref{eq:q3a} with the
multiplier at most $2/3$ on the unramified
mode gives $2s+Q<1.46$, contrary to $5/3$.

Thus $u_0=1$, with equal signs on the other
two modes since $2A=7$ and $2C=-2$.
As in Lemma~\ref{lem:qramnine}, the local third
rotation has expectations $1-E/9,1,-1,-1$.
Consequently its vacuum entry multiplied by
nine is $-E/4$, integral away from three.
Thus $E\in4\Z[\zeta_3]$, so $4\mid a$ and
$3a\equiv b\bmod8$.

Write $-P,-P'$ for the two ramified Fourier
coefficients of $S$, at $12$ and at $60$ or $24$
respectively. Thus $|P|\le1/\sqrt{12}$ and
$|P'|\le1/\sqrt{24}$. The unramified character
takes value $-1$ at three. In \eqref{eq:qones3y}
the two multipliers of the ramified coefficients
of $S$ are therefore opposite. Fourier inversion
gives
\[
  4W=1-a/6+5/9-P-P'-4/D,\qquad
  4Y_{00}=-b/18\pm(P-P') .
\]
By the dimension gap,
$4W_*:=4W+3|4Y_{00}|\le4/7+10^{-7}$, as all the
nonprincipal lengths are below $4000$.
The first identity forces $a=4$, hence
$b\equiv4\bmod8$. Thus
\[
 \begin{aligned}
   4W_* &\ge 8/9-P-P'+3\big||P-P'|-|b|/18\big|-4/D\\
        &\ge 10/9-2\max(P,P')-4/D>.5337 .
 \end{aligned}
\]
In particular $P>.269$ and $P+P'>.317$.

Index the three nonidentity elements by the
nontrivial characters having them in their kernel,
taking $12$ first and the remaining ramified mode
second. Put $p_i=i(1/D)$, $y_i=i(\FPdim(\nu_2)/D)$
and $\mathcal E=\sum_{i\ne0}y_i^2/p_i$.
The respective reciprocals are
$(s-P)/2,(s-P')/2,(P+P')/2$ to within $10^{-90}$.
All three are above $.133$ and $p_1<.144$.
For a character $i$ let $\widehat y_i$ denote its
Fourier coefficient. By the joint estimate at two,
\[
       |\widehat y_1|\le 2(1/\sqrt{12}-P),\qquad
       |\widehat y_2|\le 2/\sqrt{24}.
\]
Indeed at an even conductor $d$ the support
function is $\max(|l|,2|m|)/\sqrt d$.
As $2(y_i+y_0)=Q+\widehat y_i$, this gives
$.257<y_1<.298$, $.073<y_2<.483$,
$|y_3|<.226$. Hence
\[
  .67<\frac{.257^2}{.144}+
     \frac{(Q-.257)^2}{s-.144}-10^{-8}
       <\mathcal E
       <\frac{.298^2+.483^2+.226^2}{.133}<2.9 .
\]
For the lower estimate use Cauchy--Schwarz
on the last two terms, $|y_0|<10^{-90}$
and monotonicity since $y_1/p_1>Q/s$.

All simples are self-dual. The dimension gap
applied to $W_*$ gives $t_X=\FPdim(X)/\sqrt D>.365$
on the seven nonunits. Parseval on the second
signs $\epsilon_X=\nu_2(X)$ gives
\[
    68/9-\mathcal E=\left(\sum_X\epsilon_X t_X\right)^2,
\]
since the supplementary evaluations are all one.
With uniform nonunit signs the modulus on the
right before squaring is at least
$6\cdot .365+\sqrt{1-6\cdot .365^2}-10^{-8}$,
by concentrating the excess squared mass on
one entry. With both signs it is at most
$\sqrt{6(1-.365^2)}-.365+10^{-8}$ by
Cauchy--Schwarz. Thus $\mathcal E<.60$ or
$\mathcal E>3.88$, both impossible.
\end{proof}

\subsection{The length calculation}

Use \eqref{eq:q3a} and \eqref{eq:q3b} at the
coefficients of Section~\ref{sec:quarticfour},
with $4W$ bounded by $4/7$ or $16/33$ and the
same error allowance. The lower bound
\[
        R\ge\max\{s+(Q-1)/2,\,5s-2Q-2\}
\]
makes $mQ+R$ at least the value of this
piecewise linear bound at $Q=(8s-3)/5$ for
$0\le m\le2$. On the $209$ profiles we get
$s<.69975$, hence $f\le13$, $g\le17$, $k\le39$.
Omit $f=g=8$, $k\le9$ from now on.
The following short calculation is reproduced
in \rankfile{checks/quarticrat.py}{\nolinkurl{checks/quarticrat.py}}.

\paragraph{The unbounded interval.}
For $h\ge10^4$ put
\[
  s_0=1-\sum_{i=1}^3c_i-10^{-4},\quad
  Q_0=1-\sum_{i=1}^3 z_i,\quad
  Q_-=\max\{Q_0-.029,2s_0-1\},\quad Q_+=Q_0+.029 .
\]
Here $|z_4|\le\sqrt{8/h}$ by character
orthogonality. For the first three evaluations
use \eqref{eq:q3rat}. Require $Q_-\le Q_+$,
and apply the two upper estimates with
$s_0,Q_-$ and the lower bound
$\max\{s_0+(Q_--1)/2,5s_0-2Q_+-2\}$ for $R$.
There are $27$ choices of the field, the three
lengths and the three evaluations, all at conductor
fifteen. The triples are
\[
 \begin{array}{c|c}
    (f,g)& k\\ \hline
    (8,8)&10,11,12,13,14,15\\
    (8,9)&9,10,12\\
    (8,10)&10\\
    (9,9)&10,12\\
    (9,10)&10 .
 \end{array}
\]

A ten or fourteen must pair with another
length of valuation one at two by the first
argument of Section~\ref{sec:quarticdyadic}.
If this is $h$ then \eqref{eq:q4out} gives
$|w_4-1|\ge h/14>\sqrt{8h}+1$. For the two
tens none of the surviving evaluation pairs
has sum two. At eleven or thirteen, unramified
in $K$, a maximum valuation one requires
four partners, while at higher maximum the
single length of valuation one has no partner.

Every remaining triple contains a multiple
of three. The equalities \eqref{eq:q4odd}
hold with the product of all four lengths,
by the same proof. At three the product has
even valuation. If there is no length of
valuation one among the first three, all
valuations are therefore even. Otherwise
the twelve or fifteen must pair with $h$
by Lemma~\ref{lem:q6zero}. The maximum cannot
be one by the same lemma and
Lemma~\ref{lem:pureprime}. It must then
be two. In either case \eqref{eq:qt5unram}
applies, contradicting the conductor.
Indeed that trace form argument needs only
the scalar residue of $3^n/D$ and the pairing
of all terms of odd valuation, both valid here.

\paragraph{The finite interval.}
Take $h<10^4$. Use \eqref{eq:q4odd} and the
dyadic discriminant test of Section~\ref{sec:quarticfour},
requiring three even conductors if
$v_2(fgkh\disc K)$ is odd. Thus to generate $h$
it suffices to take
\[
    h=t j^2\,\operatorname{sf}_{\rm odd}(fgkz),
       \qquad t=1,2,\quad z\mid a_0,\quad z\text{ odd},
\]
where $\operatorname{sf}_{\rm odd}$ is the odd
square-free part modulo squares. At two there
are zero or two lengths of valuation one,
since these must pair together and a dimension
block needs another even length. On the pair
require $\sum(c_i-z_i)=0$.

For odd $l$ at maximum valuation greater than one,
any terms of valuation one must form a pair
whose lengths sum to a multiple of $l^2$ at
least $2l^2$. At maximum one exclude $l=3$
and require four lengths divisible by $l$
if $l$ is unramified. Apply also
\eqref{eq:qt5unram} at conductor fifteen under
the same conditions as above.

Use \eqref{eq:q3rat}, $2s-1\le Q\le1$,
\eqref{eq:qrweights} and the two upper estimates
with the preceding lower bound on $R$.
When three divides no length use $R=s$.
When three is unramified in $K$ and the only
lengths divisible by three are $j=1,2,4$ nines,
apply also \eqref{eq:q3b} with $U_\ell$ for a
favorable $\ell=\pm3$. Use the bound of
Lemma~\ref{lem:thirdparts} with $R_\ell\ge s+j/9$
for $j=1,2$ by \eqref{eq:qstar9}, or $R_\ell\ge2/3$
for $j=4$ by Lemma~\ref{lem:qrfournines}.
This leaves the following twenty-seven choices,
counting ordered evaluations.
\[
\begin{array}{c|c|r}
 (f,g,k,h)&\text{conductors}&\#\\ \hline
 (8,8,10,10)&(5,b,5b),\ b=8,12,13&6\\
 (8,8,16,16)&(5,15,15),(8,16,16)&10\\
 (8,8,16,20)&(5,15,15)&1\\
 (8,9,9,32)&(5,12,60),(8,12,24)&3\\
 (8,9,9,72)&(5,8,40)&1\\
 (9,9,9,9)&(5,12,60),(8,12,24)&2\\
 (9,9,9,36)&(5,8,40)&1\\
 (9,9,12,15)&(5,20,20)&1\\
 (9,10,10,16)&(5,12,60)&2
\end{array}
\]

\paragraph{Eliminating the short lists.}
With two tens, the two dimension places needed
at five would require splitting in a quadratic
subfield, whereas $b=8,12,13$ is a nonsquare
modulo five. Lemma~\ref{lem:qrfournines} excludes
the four nines.

At $(8,9,9,32)$ the evaluations are $(2,1,1,w)$,
$w=4,6$. Thus $s=179/288$ and $2s+Q>1.58$.
In Lemma~\ref{lem:qones3}, if $u_0\le1/3$ the
multiplier at most $2/3$ on the unramified mode
in \eqref{eq:q3a} gives $2s+Q<1.46$. Hence
$u_0=1$. By \eqref{eq:qones3y} and
$\eta_0(3)=-1$,
\[
   4W\ge s+R-1/\sqrt{12}-1/\sqrt{24}-4/D
         \ge 2s-1/9-1/\sqrt{12}-1/\sqrt{24}-4/D,
\]
contrary to $4W\le16/33+10^{-7}$. Here
$R\ge s-1/9$ follows from the proof of
\eqref{eq:qstar9}.

With a twenty all evaluations are two, so
$\lambda=0$, impossible. With $72$ the two
even labels meet the unique dimension place
at two, by their nonintegral individual and
joint masses. Their evaluations are two and
eight, contrary to \eqref{eq:fourhalf}.

If $H$ is the only even label, of length $r$
and evaluation $w$, put $a=S_{HH}$.
By odd isolation all other supplementary
entries in its column agree for $S,V$. Thus
\[
        V_{HH}=a-4(w-1)/r,\quad
        A_{HH}=1-a-4(w-1)/r,\quad
        A_{xH}=2(w-2)/r.
\]
At $r=12$, $w=4$, this gives $a\ge0$ and
$A_{HH}=-a$, contrary to positivity and
$A_{xH}\ne0$. At $r=36$, $w=8$, we have
$\lambda=1/6$, $A_{xH}=1/3$. Hence
$A_{HH}\ge2/3$ and $a\le-4/9$. But the first
twist moment gives
\[
           a^2+(8/9-a)^2/3\le(1+a)/2 .
\]

In the remaining list $(8,8,16,16)$ all four
meet the unique dimension place at two since
no nonempty subset has integral dyadic mass.
Hence all evaluations agree modulo four by
\eqref{eq:fourhalf}, leaving just $(2,2,2,2)$.
The half-sum of the two rows of length eight
gives \eqref{eq:qrften}. At conductor sixteen,
\eqref{eq:q3b} with $(l,m)=(3,1)$ gives
$W>.115$ since $s=R=5/8$ and $Q=1/4$,
a contradiction.

\subsection{The trace at the inert prime}

It remains to exclude conductor fifteen. We
record the argument in a form useful for other
lengths as well.

\begin{lemma}\label{lem:qrtrace}
Suppose $K$ is cyclic quartic with two inert,
all supplementary codegrees are rational and
one is divisible by sixteen. Write
$Z=2^m/D$, $m=v_2(D)$, and suppose
$Z\equiv1\bmod2$. If $N_K Z\equiv5\bmod8$,
then $\Tr_K Z\equiv0\bmod8$.
\end{lemma}
\begin{proof}
For a generator $\sigma$ we have, as in
\eqref{eq:qcfsixteen},
\[
                  \Tr(gZ/Z)\equiv4\bmod16
                    \qquad(g\in\langle\sigma\rangle).
\]
Indeed pair $U_g-1$ with the forgotten class
from the length divisible by sixteen.
Summing gives $16\mid\Tr Z\,\Tr(1/Z)$.
Writing $Z=1+2a$ shows $\Tr Z\equiv\Tr(1/Z)
\bmod4$, hence $\Tr a$ is even.

Reduction of the ratio for $\sigma$ gives
\[
   \frac{\Tr(\sigma Z/Z)-4}{4}
       \equiv\Tr(a^2-a\,\sigma a)
              -2\Tr(a^3-a^2\sigma a)\pmod4 .
\]
In particular $\Tr(a\,\sigma a)$ is even.
It equals $(a+\sigma^2 a)\sigma(a+\sigma^2 a)$,
the norm from the unramified quadratic subfield.
Thus $a$ reduces into $\F_4$, and this norm
is divisible by four. The cubic terms have
even trace, so $4\mid\Tr(a^2)$. It follows
that the second elementary symmetric function
of the conjugates of $a$ is even. Now
$5\equiv N_K Z\equiv1+2\Tr a\bmod8$ gives
the assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticrat}]
At conductor fifteen, two is inert and
the common reduction of the simultaneous
units is one. Hence $Z\equiv1\bmod2$.
The discriminant identity gives $N_K Z\equiv5
\bmod8$ since $8^2 16^2$ is square.
On the other hand the trace form
$\Tr(Zu^2)$ is anisotropic at two. Up to scaling
it is the complement in eight squares of
$\langle 8,8,16,16\rangle$, which is equivalent
to four squares. Use Witt cancellation and
the anisotropy of four squares over $\Q_2$.

The trace pairing on the maximal order is
unimodular at two, so take $v$ with $\Tr(Zv)$
odd. By Lemma~\ref{lem:qrtrace} the polynomial
$\Tr(Z(1+tv)^2)$ has value divisible by eight
and derivative of valuation one at zero.
Hensel's lemma produces an isotropic vector
with $t\in4\Z_2$, a contradiction.
\end{proof}
\section{Two rational eights with a nine}
\label{sec:quarticeightnine}

\begin{theorem}\label{thm:quarticeightnine}
Under the hypotheses of Theorem~\ref{thm:quarticrat}
the three smallest supplementary lengths are
$8,8,8$.
\end{theorem}
\begin{proof}
Assume $8,8,9,h$ with labels $B,B',C,H$.
Thus $s=23/36-1/h$. The odd square-free part of
$h$ divides $a_0$. In particular $v_3(h)$ is
even since the odd primes of $a_0$ are one
modulo four. We can therefore exclude conductor
fifteen by \eqref{eq:qt5unram}.

If two has a unique place in $K$, both eights
meet the dimension labels. Indeed a block of
one or two eights alone has nonintegral dyadic
mass. Adding $h$ would require $h/8\equiv-1\bmod8$
or $h/4\equiv-1\bmod4$, respectively, impossible
by the odd prime restriction. Thus in this
case the two evaluations are equal, and
$W\le1/10+10^{-40}$ by \eqref{eq:qrften}.
When a quadratic subfield splits at two,
allow independent evaluations, using only
$W\le4/33+10^{-40}$.

Put $d=9S_{CC}$. The eights have zero entries
to $C$ for $S,V,U$, by coprimality and isolation.
On the two eights $U$ has the entries of $S$.
As in \eqref{eq:q4eightnine} we have
$1\le d\le7$, $V_{CC}=d/9$ and
\[
   Q\ge 2s-1+\frac{4}{9(9-d)}\ge 2s-17/18 .
\]
Here use $I+V-2S$ on $x,C$.

If the evaluations on both eights are two, then
\begin{equation}\label{eq:qenR}
                   R\ge s+(Q-1)/2+1/6 .
\end{equation}
Indeed let $E=B+B'$ and $w=E+C+H$.
The entries of $VE$ at the four dimension
labels are $1/2$ and the entry at $C$ is zero.
Thus $|V_{EH}|\le1$. Since $V$ fixes the induction
sum we have $V_{EE}=-V_{EH}$. For the positive
form $L_3=U-S+(I-V)/2$ of \eqref{eq:qrfpos}
this gives
\[
    (L_3)_{EE}\le3/2,\qquad (L_3)_{Ew}=1,
    \qquad 4(R-s)+2(1-Q)=(L_3)_{ww}\ge2/3 .
\]
This proves \eqref{eq:qenR} without a third
indicator evaluation at the nine.

Use the upper estimates of Section~\ref{sec:quarticrat}.
If $h\ge256$ and there are $u$ evaluations two among
the eights, substitute
\[
       s_0=23/36-1/256,\qquad
       Q_0=\max\{2s_0-17/18,\,8/9-u/4-.177\}
\]
since $|w_H|/h\le\sqrt{8/h}$. Take
$R_0=s_0+(Q_0-1)/2$, adding $1/6$ for $u=2$.
All $531$ tests fail.

For $9\le h<256$ use the arithmetic tests of the
preceding section, including the stronger dyadic
discriminant condition of Section~\ref{sec:quarticfour}
in the biquadratic case since eight is present.
This gives $2250$ choices of field and length.
Use \eqref{eq:q3rat}, \eqref{eq:qrweights},
$2s-17/18\le Q\le1$ and the equality of the two
evaluations in the unique-place case. Apply
the upper estimates with
$R\ge\max\{s+(Q-1)/2,5s-2Q-2\}$, and separately
\eqref{eq:qstar9} with Lemma~\ref{lem:thirdparts}
whenever the only lengths divisible by three
are one or two nines and three is unramified in $K$.
For a single nine with $3\nmid h$, also use
Lemma~\ref{lem:qones3} in \eqref{eq:q3a}.
In the unramified case give the factor $1/2$ to
the smallest term, or to the quadratic term for
a cyclic field, and $5/6$ to the others.
In a ramified biquadratic field halve the term
unramified at three. This leaves sixteen choices.
After \eqref{eq:qenR} there are six, all with
$h=9$ and two evaluations two. The conductors are
\[
\begin{gathered}
 (5,8,40),\quad(5,12,60),\quad(8,12,24),\\
 (12,17,204),\quad(12,21,28),\quad(12,33,44).
\end{gathered}
\]
Here $s=19/36$, $Q=5/18$. Lemma~\ref{lem:qramnine}
excludes the last five.

For $(5,8,40)$ write $u_d$ for the local Weyl
expectation at three on the mode of conductor $d$.
As in Lemma~\ref{lem:qones3} the first column of
$9S_3$ on the dimension positions has rational
integer entries $m_i\equiv1\bmod3$ of sum seven.
Thus $9u_d=2(m_0+m_i)-7$ for the other element
$i$ of the corresponding kernel. Consequently
\[
    t_d=3u_d\in\{-1,1,3\},\qquad
    4m_0=7+3(t_5+t_8+t_{40}).
\]
The local multiplier $(1+u_d)/2$ in \eqref{eq:q3a}
at $(4,1)$ gives
\[
 \frac{43}{18}\le
 \frac{3+t_5}{2\sqrt5}+
 \frac{2(3+t_8)}{3\sqrt8}+
 \frac{2(3+t_{40})}{3\sqrt{40}}+10^{-7}.
\]
Thus $t_5,t_8\ge1$ and at least one equals three.
Indeed, subject to the congruence, the largest
right sides with $t_5=-1$, with $t_8=-1$, or with
$t_5=t_8=1$ occur respectively at
$(-1,3,1),(3,-1,1),(1,1,1)$, all below $2.284$.

Choose $k=\pm1$ with $R_k\ge s$. This is possible
since in the proof of \eqref{eq:qstar9} the two
sums satisfy $|\sum b_i|\ge\sum a_i$ and $\sum a_i\le2$.
At five and eight we have $\eta(3)=-1$.
Just as in Lemma~\ref{lem:qramnine}, the cost of
$S+U_k$ there is at most $(1-u_d)/\sqrt d$,
since the local third term has modulus at most
one on the higher levels by Lemma~\ref{lem:thirdparts}.
At forty use $2/\sqrt{40}$. Inversion now gives
\[
       4W_k\ge2s-\frac2{3\sqrt5}
                   -\frac2{\sqrt{40}}-10^{-7}>.44 .
\]
But two has a single place and the half-sum
of the two rows of length eight still gives
$4W_k\le2/5+10^{-40}$ by the dimension gap
for $U_k$. This finishes the proof.
\end{proof}
\section{Three eights at an inert prime}
\label{sec:quarticinert}

\begin{theorem}\label{thm:quarticinert}
Suppose the four supplementary characters of
Theorem~\ref{thm:quarticrat} have lengths
$8,8,8,h$, with $h=8t^2$, and two is inert in $K$.
This is impossible if $t=1$, if $t$ is even, or
if the evaluations of $\nu_2$ on the first three
characters are two.
\end{theorem}

The proof uses the image of the based order in
the four rational factors modulo four. In the
case of interest this image determines a partition
of the four factors into two pairs. The two rotations
respect the partition in different ways.

\begin{proof}
Write $\sigma$ for Frobenius at two. Thus $K$ is
cyclic quartic. Put $m=v_2(D)$, $Z=2^m/D$
and $p=1/D$. As in the proof of
Theorem~\ref{thm:quarticrat}, we have
\[
          Z\equiv1\bmod2,\quad N_K Z\equiv5\bmod8,
            \qquad 8\nmid\Tr Z .
\]
Indeed the product of the supplementary lengths
is a square and the discriminant of the quadratic
subfield is five modulo eight. The four supplementary
lines give the form $8\langle1,1,1,1\rangle$, so
the same anisotropy argument applies.
Consequently $t$ is odd by Lemma~\ref{lem:qrtrace}.
Since $s=(5-t^{-2})/8$ has valuation $-1$ and
$m\ge3$, we have $m=3$.

Write $u=t^2$, $Z=1+2a$. Then
\begin{equation}\label{eq:qitrace}
 \Tr Z=5-1/u,\quad
 \bar a\in\F_4\setminus\F_2,\quad
 \Tr(1/Z)\equiv-\Tr Z\bmod16,\quad
                       \sigma^2 Z\not\equiv Z\bmod8.
\end{equation}
Indeed $4\mid\Tr a$ and $\Tr(gZ/Z)\equiv4\bmod8$
for each $g$, using any eight as insertion as in
Lemma~\ref{lem:qrtrace}. The proof there gives
$\bar a\in\F_4$. The norm congruence implies that
the second elementary symmetric function of $a$
is odd, so $\bar a\notin\F_2$ and
$\Tr(a^2)\equiv2\bmod4$. Expand $1/Z$ using also
$2\mid\Tr(a^3)$ to get the third assertion.
For the last one, the fixed residues of $\sigma^2$
modulo eight lift to integers of the unramified
quadratic field, for example by Teichm\"uller
expansion. Their norms from the quartic field
are squares.

\paragraph{The residue subspace.}
Write $A,B,C,H$ for the supplementary labels, the
last one of length $h$. We work with the completed
based order $\mathcal R$ in
$M=\mathcal O\oplus\Z_2^4$, where $\mathcal O$
is the unramified quartic ring of integers.
All eight characters have common residue. Indeed
no nonempty subset of supplementary reciprocals
has integral dyadic sum since $u\equiv1\bmod8$.
Write the unit coefficient as
\[
     8\tau(x)=\Tr(Zx_0)+x_A+x_B+x_C+x_H/u .
\]
The space
\[
       L=\{\bar x\in M/2M:2x\in\mathcal R\}
\]
is totally isotropic for the direct sum of the
finite field trace pairing and the ordinary dot
product, by integrality on products. Hence
$\dim L\le4$. The element $U_\sigma-1$ gives
$(1,0,0,0,0)\in L$ by \eqref{eq:qitrace}.
The projection onto $A,B,C$ is onto.
Indeed $L$ contains the reduction of $1$ and
the reductions of $(X-\chi_A(X))/2$ for the
simple basis elements $X$. The two half-differences
of rows with $A$ are independent modulo two.
Otherwise two of the three rows agree modulo
four, and their difference divided by four is an
integral row of squared norm one perpendicular
to the dimension row.

Thus $\dim L=4$, its kernel on the last four
positions is the scalar line in $\F_{16}$, and
its projection there is the even-weight space
in $\F_2^4$. For the latter use orthogonality
to the scalar line and to the unit. Its kernel
on the first position is therefore the line
of four ones in the last four positions, by
orthogonality to the even-weight space.
In particular
\[
           (\chi_A+\chi_B+\chi_C+\chi_H)/4
                 \quad\text{is integral}.
\]
This follows by subtracting the common residue
from an element of $\mathcal R$ and dividing by
two. If $t=1$ the displayed row has unit entry
one and squared norm two, which is impossible.

Suppose henceforth $h\ge72$ and the three
evaluations are two. Write $c=\chi_H(\nu_2)$.
Then $c\le2$ since $1+Q-2s=(2-c)/h$.
For $i=A,B,C$ and $j=A,B,C,H$ put
\[
             M_{ij}=8S_{ij},\qquad N_{ij}=8V_{ij}.
\]
These are integers. The row sums are four
and zero respectively. For each $i$,
$(F(i)-1)/2$ reduces to an element of $L$,
whose first entry is $\bar a$ by $d(F(i))=1/Z$,
where $d$ denotes the dimension evaluation.
Its last four entries are $(M_{ij}-1)/2$
modulo two, since $u\equiv1\bmod8$.
Thus each row of $M_{ij}$ has two entries
one and two entries minus one modulo four.
Indeed the last four entries in $L$ can be
neither zero nor four ones since $\bar a$
is nonscalar. The patterns in the three
rows agree up to simultaneous negation of
a row, by the kernel on the first position.

\paragraph{The second rotation.}
We claim
\[
             \nu_2^i\equiv\nu_2\bmod2\mathcal R .
\]
As in Section~\ref{sec:sixcolumns}, the square
root in the residue algebra of the reduction
of $(F(i)-1)/2$ also belongs to $L$. Indeed
$\bar a^2=\bar a+1$ and the other components
are rational. Write $X=b+2Y$, $b=0,1$, and
$F(i)-1=2J$. Since $\tau(F(i)-1)=0$, we have
\[
      \tau((F(i)-1)X^2)=8\tau(J(Y^2+bY))\equiv0\bmod2 .
\]
Use total isotropy for $Y$ and for the square
root of $\bar J$, followed by Frobenius invariance
of the trace. Now apply \eqref{eq:q5generalized}.

In particular $\|\nu_2^i\|^2\equiv0\bmod8$
since the eight coefficients are odd. Thus
\begin{equation}\label{eq:qiN}
 0\equiv\frac{\Tr(1/Z)}{2}
         +\frac{N_{iA}^2+N_{iB}^2+N_{iC}^2+uN_{iH}^2}{8}
                             \pmod8 .
\end{equation}
The $N_{ij}$ are all even and congruent modulo
four by second rotation parity on the rows
and their half-differences, using symmetry
as in Section~\ref{sec:quarticfour}. They have
absolute value at most six since $16+\sum_j
N_{ij}^2\le64$. If divisible by four, there
are an even number of entries of absolute
value four per row, contradicting \eqref{eq:qiN}
modulo four. Otherwise the absolute values are
two and six, with at most one six per row.
Since
\[
           -\Tr Z+3+u=u+1/u-2\equiv0\bmod16 ,
\]
\eqref{eq:qitrace} and \eqref{eq:qiN} exclude
a six. Thus all entries are $\pm2$.

The difference of any two inserted indicators
belongs to $2\mathcal R$, with first coordinate
zero. Dividing by four and reducing therefore
gives an element of $L$ since the other four
coordinates are divisible by four before division.
Thus the three rows of $N_{ij}$ agree up to
sign. Put $E=A+B+C$ and $v=V_{EH}$. Since
$V_{HH}=1-4c/h-v\le1$, we have
$v\ge-8/h$, so $v=1/4$ or $3/4$.

If $v=3/4$, the norm of $VE$ is exhausted by
the four dimension entries $3/4$, the entry
$3/4$ at $H$ and three entries $-1/4$.
Hence $VE=3\mathcal I/4-E$ with $\mathcal I$
the sum of induction labels. Applying $S^{-1}$
gives $T^2SE=3\mathcal I/4-SE$, so $SE$ has
entries $3/8$ on induction. By the row sums
$M_{iH}=1$ for all three rows. Thus their
patterns modulo four agree without negation.
Symmetry gives a constant pattern on the first
three columns, impossible.

For $v=1/4$ put the negative last entry at $A$.
By the row sums, symmetry and agreement up to sign,
\[
             (N_{ij})=2\begin{pmatrix}
              -1&1&1&-1\\
              1&-1&-1&1\\
              1&-1&-1&1
             \end{pmatrix}.
\]
The norm of $V(B+C)$ is again exhausted, giving
$V(B+C)=\mathcal I/2-B-C$. Thus $S(B+C)$ has
entries $1/4$ on induction. Consequently
\[
       (M_{ij})=
          \begin{pmatrix}
              z&y&2-y&2-z\\
              y&x&2-x&2-y\\
              2-y&2-x&x&y
           \end{pmatrix}.
\]

On these three labels the forms $I+V-2S$ and
$I+V+4S$ are positive semidefinite, the latter
by $U=S$ here and \cite[Lemma~3.11]{R7}.
On $B-C$ they give $1/2\ge(x-1)/4\ge-1/4$,
so $x=1,3$. On $A$ they give $-1\le z\le3$.
If $x=1$, then $y\equiv-1\bmod4$ by the
row patterns, and $z\equiv1\bmod4$, so $z=1$.
On $A,B-C$ the second form has diagonals
$5/4,2$, with cross entry $y-1$ of absolute
value at least two. This is impossible.
If $x=3$, the kernel on $B-C$ of the first
form gives $y=1$, so $z=-1,3$. At $z=-1$
the inequality
\[
             4\|(SA)_{\rm ind}\|^2\le
                        1+2S_{AA}+V_{AA}
\]
gives $1\le1/2$. Indeed $SA$ is rational
and supported at dyadic twists, and
$1+2\Re T+\Re T^2$ averages to a nonnegative
number on each such order, equalling four at one.
We conclude $x=z=3$.

\paragraph{The faithful Fourier line.}
For each eight the two moments are now
$3/8,-1/4$. Since the column is rational on
dyadic twists, averaging gives support only
at one and $\pm\mathrm i$. Indeed
$1+\Re T^2-2\Re T$ averages to zero only at
orders one and four and has positive average
on all other dyadic orders. On $8SA$ the
mass at one is $24$, of which $16$ is on
induction.

As in Lemma~\ref{lem:q5trivial} the support of
each column is the whole principal geometric
block of the center at two. For a label $J$
in this block the central character value
$S_{Ji}/S_{J0}$ reduces to $D/8$, a unit.
Consequently the three integers $8S_{Ji}$ have
equal dyadic valuation. Off induction at
twist one the entries of $8SB$ and $8SC$
are opposite. If they were odd, the entries
at $B,C$ of $(F(J)-1)/2$ modulo two would
differ. To exclude this, write $b=Z d(F(J))$.
For any $g$ the vector
\[
             ((gb-b)/Z,0,0,0,0)
\]
belongs to $\mathcal R$ by signed Galois
translation, as in Lemma~\ref{lem:q5allodd}.
Thus $\bar b$ is scalar, and writing $b=b_0+2b_1$
with $b_0\in\Z_2$ shows $\sigma\bar b_1-\bar b_1$
is scalar by the kernel of $L$ on the last
four coordinates. Hence $\bar b_1\in\F_4$.
For odd entries $d(F(J))$ has residue one,
so the first entry of $(F(J)-1)/2$ reduces
into $\F_4$. In $L$ every vector with this
property has equal $B,C$ entries. Subtract
the reductions from $(F(A)-1)/2$ and the
scalar line in the first coordinate as needed,
then use the kernel on that coordinate. This
proves evenness. Hence the eight squares left
on $8SA$ allow at most two additional positions
at twist one.

Let $r$ be a faithful Fourier vector on the
four dimension labels. On the principal block
the odd diagonal group acts by permutations
in the signs of $SA$, since $A$ is rational
and the column never vanishes there. Thus
the projection of $S_2r$ onto $T_2^2=1$ lies
on the line of $r$. Indeed there are only
two additional positions, no twist minus
one, and the odd diagonals act through all
of $\Gal(K/\Q)$ on the dimension labels,
fixing the supplementary positions.
As in Lemma~\ref{lem:q5trivial}, the projection
is nonzero since the faithful Fourier
coefficient of $p$ is nonzero, and the level-two
projection shows that the full local group
at two fixes $r$. The same holds for its conjugate.

Put $Y=Z\,d(\nu_2)$. By Bruhat at odd primes,
on these two Fourier modes the coefficients
of $Y$ are those of $gZ$ for a translation
$g$ by two or its inverse. In particular
\[
                      (1-\sigma^2)Y=g(1-\sigma^2)Z .
\]
But $\nu_2^{P_\sigma}-\nu_2$ belongs to
$2\mathcal R$. Indeed $F(P_\sigma)-1$ is
twice an element with reduction on the
scalar line of $L$ in the first coordinate,
so the earlier square root argument applies.
The difference has coordinates
$((\sigma Y-Y)/Z,0,0,0,0)$ by Galois
translation of the second rotation indices.
Dividing by two, all its coordinates are
even by the common residue. Thus
$(\sigma Y-Y)/(4Z)$ has scalar residue by
the kernel property of $L$. Since
$Z\equiv1\bmod2$, we get $\sigma^2 Y\equiv
Y\bmod8$, contradicting \eqref{eq:qitrace}.
\end{proof}
\section{Three rational eights and a longer row}
\label{sec:quarticthreeeight}

\begin{theorem}\label{thm:quarticthreeeight}
Under the hypotheses of Theorem~\ref{thm:quarticrat}
all supplementary codegrees are eight.
\end{theorem}

We use Theorem~\ref{thm:quarticeightnine} and suppose
$h>8$. Use the notation $A,B,C,H$ and $E=A+B+C$
of the preceding section. Write $c=\chi_H(\nu_2)$.
If two has only one place in $K$, all the even
labels meet this place. As before, a separate
block with one or two eights would require the
odd part of $h$ to be three modulo four, and
a separate block with all three eights would
leave a pure dimension block. Thus the
evaluations at the three eights agree, and
$W\le1/10+10^{-40}$. When some quadratic
subfield splits at two we allow all choices
with $W\le4/33+10^{-40}$.

\subsection{A bound at the three eights}

Suppose the three evaluations are two. Thus
\[
       s=5/8-1/h,\qquad Q=1/4-c/h,\qquad c\le2 .
\]
Put $v=V_{EH}$, $b=S_{EH}$. Then
\begin{equation}\label{eq:qe3price}
   |v|\le3/4,\qquad
   R\ge s+(Q-1)/2+\frac9{8(3+v)} .
\end{equation}
Indeed $VE$ has entries $3/4$ at the four
dimension positions and sum $-v$ on the three
eights, so $9/4+4v^2/3\le3$. On $E$, the form
$L_3$ of \eqref{eq:qrfpos} has value $(3+v)/2$
and cross entry $3/2$ with $E+H$, as in
\eqref{eq:qenR}. This proves both bounds.

\begin{lemma}\label{lem:qe3zero}
If two has a single place, the three evaluations
are two and $v_2(h)\ne3$, then $v\le0$ and $c\ge0$.
\end{lemma}
\begin{proof}
For odd $h$ use isolation and coprimality.
Otherwise $4\mid h$ by the dyadic partner test.
For $i=A,B,C$ put $m_i=8S_{iH}$, $n_i=8V_{iH}$.
We show that all six integers are divisible
by four. Write $M_{ij}=8S_{ij}$ on the three
eights. These nine integers have common parity
by the dyadic block. Also $\sum_j M_{ij}=4-m_i$.

At $v_2(h)=2$ we have $m_i$ even since
$hS_{Hi}$ is integral. Hence $M_{ij}$ is even.
Now $hS_{Hi}$ is even by reduction of $F(i)$
at $H$ and at the eights, so $4\mid m_i$.
Likewise $hV_{Hi}$ is even by rotation parity,
giving $4\mid n_i$.

Otherwise $r=h/8$ is even. Thus $M_{ij}$ and
$m_i$ are even by reduction with the dimension
row, since $D/8$ is even in residue. The
$n_i$ are even by rotation parity. Consequently
\[
        hV_{HH}=h-4c-r\sum_i n_i\equiv0\bmod4 .
\]
By rotation parity on the half-difference
with $H$, $4\mid n_i$. For $m_i$ we have
$hS_{HH}=h-4-r\sum_i m_i\equiv0\bmod4$.
The integral squared norm of $F(H)$ gives
\[
    \Tr D/8+r^2\sum_i m_i^2+r(hS_{HH})^2
                    \equiv0\bmod 8r^2,
\]
by \eqref{eq:q4gram}. Hence $8\mid\Tr D/8$.
Now the same calculation on $F(i)$ gives
$8\mid\sum_j M_{ij}^2$. There are an even number
of twos modulo four in each row, as required.

If $v>0$ then $v=1/2$. Positivity of
$I+V-2S$ on $E$ gives $2b-v\ge0$, so $b\ge1/2$.
The dyadic moment estimate used at the end
of the preceding section gives
\[
     4\left(\frac9{16}+\frac{(3/2-b)^2}3+b^2\right)
            \le4\|(SE)_{\rm ind}\|^2\le6-2b-v ,
\]
impossible already at $b=1/2$. Finally
$V_{HH}=1-4c/h-v\le1$ gives $c\ge0$.
\end{proof}

\subsection{The remaining lengths}

For $h\ge648$ use $s_0=5/8-1/648$,
\[
 Q_0=\max\{2s_0-1,\,1-j/4-1/9\},\qquad
 R_0=s_0+(Q_0-1)/2+\tfrac3{10}[j=3]
\]
with $j$ the number of twos at the eights.
Use $\sqrt{8/648}=1/9$ and \eqref{eq:qe3price}.
With the same upper estimates as in
Section~\ref{sec:quarticrat}, only conductors
fifteen and sixteen remain, with $j=3$.
At sixteen the same bounds fail with
$3/8$ in place of $3/10$ or with $R_0=s_0$.
Indeed one of these improvements applies:
if three divides $h$, then $v_2(h)$ is even
by \eqref{eq:q4odd} at three, since the
odd part of $h$ is square. Otherwise $R=s$.

For $9\le h<648$ use the same arithmetic,
moment and field tests as in the preceding
length calculation in Section~\ref{sec:quarticrat},
with the extra dyadic discriminant condition of
Section~\ref{sec:quarticfour} in the biquadratic
case. Use \eqref{eq:fourhalf} when two has one
place. At $j=3$ apply \eqref{eq:qe3price} and
Lemma~\ref{lem:qe3zero}, and require $h$
a power of two if $c=2$ by the equality
$\lambda=0$ of Section~\ref{sec:quarticrat}.
The result is always $j=3$, with the following
fifteen choices.
\[
\begin{array}{c|l}
 \text{conductors}&(h,c)\\\hline
 (5,8,40),\ (8,12,24),\ (5,20,20)&(32,2)\\
 (5,15,15)&(32,2),(40,-2),(128,2),(512,2)\\
 (8,16,16)&(9,1),(16,2),(25,1),(32,2),\\
  &(36,0),(49,1),(64,2),(81,1)
\end{array}
\]
Both calculations are in
\rankfile{checks/quarticthreeeight.py}{\nolinkurl{checks/quarticthreeeight.py}}.

\paragraph{Conductor fifteen at all lengths.}
The determinant gives $h=8t^2$ or $40t^2$.
The first choice is excluded by
Theorem~\ref{thm:quarticinert}. In the second,
even $t$ would force $0\le c\le2$ and
$c\equiv2\bmod4$ by Lemma~\ref{lem:qe3zero}
and \eqref{eq:fourhalf}. This gives
$\lambda=0$, impossible since $5\mid h$.

For odd $t$ we have $v_2(s)\ge0$. The
valuation of $D$ at five is integral by
\eqref{eq:q4odd}. By the unit calculation
of \cite[Eq.~(10.17)]{R7}, locally at two
$2^m/D=r u^2$ with $m=v_2(D)$, $r$ a rational
unit and $u$ a local unit. Indeed the argument
there only uses integrality of the valuation
at five, since rational powers of five can
be removed. The second positive unit class,
represented by $2-2\cos(2\pi/15)$, is three
times a square. The common residue implies
$u=1+2z$. Thus
\[
       2^m s/r=\Tr(u^2)=4+4\Tr(z+z^2)\equiv4\bmod8 ,
\]
impossible since $m\ge3$.

\subsection{Short integral rows}

Switch signs on the nonunit columns by their
second indicators. As in Section~\ref{sec:quarticfour},
take successive integral tails of squared norm
$f_i-1$ and sum $w_i-1$, with product $-1$
with each earlier tail. Sort coordinates
agreeing on the preceding tails and require
equal parity on all rows of even length.
The numbers of arrays after one, two and
three eights are $3,4,6$. The counts after
the fourth row follow.
\[
\begin{array}{c|rrrrrrrr}
 h&9&16&25&32&36&49&64&81\\\hline
 \#&6&0&27&0&15&36&0&33\\
 \min\sum |x_i|&21/2&-&28/3&-&9&28/3&-&46/5
\end{array}
\]
Here $x$ annihilates the four tails and
$|x_i|\ge1$. For the last row use the vertex
calculation of Section~\ref{sec:quarticprime}.
The tails have rank four by $s>0$, and a
minimum in any feasible orthant occurs at a
vertex with three prescribed signs. Solve
for the other four coordinates and test the
absolute value bounds.

Consequently $W\le7/81+10^{-30}$, improved to
$4/63+10^{-30}$ at nine. Indeed for $W>.06$
use the proof of Lemma~\ref{lem:q3gap} with
$B=10^{-8}\sqrt D$, threshold $100\sqrt B$
and gap $.1\sqrt D$. Divide the signed
dimensions by the least nonunit dimension
$d$. To obtain a vector annihilating the tails
exactly, correct their common product $-1/d$
using any invertible four-column minor.
The entries of its inverse have absolute value
below $10^4$ by cofactors. Rescale by
$(1-4\cdot10^4/d)^{-1}$ to restore the absolute
value bounds. Now use Cauchy--Schwarz on the
seven coordinates.

Only conductor sixteen remains. At $36,49,81$
use \eqref{eq:q3b} with $(l,m)=(3,1)$ and
$R\ge s+(Q-1/4)/2$ from
Lemma~\ref{lem:qe3zero}. Use $R=s$ at $49$.
The resulting lower bounds for $W$ are
$.0876,.0899,.0984$ respectively, all too large.

\paragraph{At twenty-five and nine.}
We refine the joint estimate by the local
eigenvalues computed in Section~\ref{sec:quarticfour}.
For $25$ use $(3,1)$ and $R=s$. The quadratic
and two faithful terms have bounds
$2/\sqrt8,\sqrt{10}/4,\sqrt{10}/4$.
At five, all three rotations use the same
local factor. By \eqref{eq:q4local} multiply
these bounds by $13/15$ when $n=1$ in the
notation there, since the three local
expectations are at most $4/5$. When $n=6$,
multiply the first by $1/3$. This gives
\[
  4W\ge4s+Q-\max\left\{
    \frac{13}{15}\left(\frac2{\sqrt8}+\frac{\sqrt{10}}2\right),
    \frac2{3\sqrt8}+\frac{\sqrt{10}}2\right\}-10^{-7}>.56 .
\]

For nine take $(6,5/2)$ and choose $k=\pm3$
so that $R_k\ge s+1/9$ by \eqref{eq:qstar9}.
The same one-norm argument gives
$W_k\le4/63+10^{-30}$ since the dimension gap
holds with the same thresholds for $U_k$.
At the local Weyl eigenvalues $1,-1/3$ at
three the multiplier for $U_k$ is one by
Lemma~\ref{lem:thirdparts}. The respective
costs before division by the square root of
the conductor are $5,3$ at the quadratic
mode and $\sqrt{37},\sqrt5$ at a faithful mode.
Indeed the phases at three are $-1,\pm\mathrm i$.
At eigenvalue zero the cost is at most two.
In both cases the affine function joining
the first two costs majorizes this last cost
as well. Take expectations, using Cauchy--Schwarz
on the local projections between conjugate
Fourier lines. The local Weyl expectations are
zero and at most $2/3$, respectively, by
Lemma~\ref{lem:qones3}. Thus
\[
   4W_k\ge 7s+5Q/2+1/9
     -\frac7{2\sqrt8}-\frac{3\sqrt{37}+\sqrt5}{8}
     -10^{-7}>.257 .
\]
This exceeds $16/63+10^{-20}$, completing the
proof of Theorem~\ref{thm:quarticthreeeight}.
\hfill$\square$%

\section{Four eights}
\label{sec:quarticequal}

\begin{theorem}\label{thm:quarticequal}
In the simple commutative spherical case of quartic
degree and even norm, some supplementary character
takes nonrational values.
\end{theorem}

Suppose otherwise. By
Theorem~\ref{thm:quarticthreeeight} all four
lengths are eight. We first use the completed
based order to exclude ramification at two.
In the unramified case the same order controls
the parity of three Fourier coefficients of
the second indicator.

\subsection{The blocks and the dimension gap}

Write $P$ for the sum of the dimension labels,
$E_i$ for the four supplementary labels, $E$
for their sum, and $\chi_i$ for their characters.
Use $s,Q,R,W$ of Section~\ref{sec:quarticthird}.
We have $s=R=1/2$ by isolation at three. The
evaluations $w_i=\chi_i(\nu_2)$ are zero or two by
\eqref{eq:q3rat}.

In a residue block $B$ at two let $P_B,E_B$ be
the corresponding partial sums, with $r_B,t_B$
terms respectively. Both counts are positive,
by Lemma~\ref{lem:pureprime} and nonintegrality
of every nonempty subsum of the four eighths.
By \eqref{eq:quarticrepeat},
\[
     8\langle E_B,SE_j\rangle=8[j\in B]-r_B .
\]
Symmetry for two distinct blocks gives
$r_Bt_C=r_Ct_B$. Thus $r_B=t_B$ for every block.
Moreover $S$ fixes $E_B/t_B-E_C/t_C$, since it
has the required entries on induction and the
norm is exhausted there. Hence $V$ also fixes
this vector. Pairing with the vacuum and using
\eqref{eq:fourhalf} within each block gives equality
of all four $w_i$. The choice zero gives $Q=1$,
excluded by \eqref{eq:q3a}--\eqref{eq:q3b}
on the $209$ profiles with $4W\le16/33+10^{-40}$
as in Section~\ref{sec:quarticrat}. Thus $Q=0$,
and $VE=P$ by equality in the norm bound.

\begin{lemma}\label{lem:qegap}
If there is only one residue block at two then
$W\le1/24+10^{-30}$.
\end{lemma}
\begin{proof}
Let $C$ be the four by eight matrix of the
$\chi_i$. Then $CC^{\mathsf t}=8I$ and the
four rows agree modulo two. We can split the
columns into two orthogonal bases, with the
change of basis given by a Hadamard matrix
divided by two, after normalizing both bases.

Indeed each row consists of signs, or of four
odd entries and one entry of absolute value two,
with zeros elsewhere. In the latter case no two
twos can occur on the same column by the nonzero
dimension entry and column orthogonality. This
gives the two bases directly. In the sign case
there is no other column parallel to the unit
column. Otherwise the half-sum of the rows,
divided again by two, is supported on this pair
with entries of absolute value one, by its squared
norm two. This contradicts orthogonality to
the dimension row. Partition the columns by
the product of their entries. Across the two
parts all dot products have absolute value two.
Within a part distinct lines are orthogonal.
Since the sum of squared dot products with the
unit column is $32$, the two parts have size
four. Applying the same argument to any other
column excludes repeated lines.

For a vector in the kernel of $C$ with first
coordinate zero, put $a\ge b\ge c$ for the
absolute values of the other three coordinates
in the part containing the unit. The other part
has absolute values
\[
             |a\pm b\pm c|/2
\]
with all four choices. If all seven absolute
values are at least one, then either
$a\ge b+c+2$ or $c\ge2$. Thus the squared norm
is $2(a^2+b^2+c^2)\ge24$.
If $W>.04$, use the proof of
Lemma~\ref{lem:q3gap} with $B=10^{-8}\sqrt D$,
threshold $100\sqrt B$ and gap $.1\sqrt D$.
In the dimension vector set the unit entry to
zero and correct the other part by the column
of the change of basis corresponding to the unit.
Thus for $d$ the least nonunit dimension,
$\sqrt D+2\ge\sqrt{24}(d-1)$, proving the claim.
\end{proof}

\subsection{The trace form at two}

Let $\mathcal R$ be the completed order in
$\mathcal O\oplus\Z_2^4$ with $\mathcal O$
the integers of $K\otimes\Q_2$. We claim there
are $Y_i\in\mathcal R$ of the form
\[
             (u_i,2e_i),\qquad u_i\in\mathcal O
\]
for the standard basis $e_i$ on the last four
positions. Work block by block, using the
idempotent in the completed order. Within a block
the rows agree modulo two. Subtract one of the
rows from the others and divide the differences
by two. These differences are independent modulo
two. Indeed a relation on one or two would
make two rows equal modulo four, giving an
integral row of squared norm one perpendicular
to the dimension row. A relation on three
would make $\sum\chi_i/4$ integral, which is
again impossible by its unit entry and squared
norm two. Subtracting the value of the first
row times the block idempotent therefore realizes
arbitrary even entries on the other positions,
by lifting a minor of odd determinant. This
proves the claim.

Put $H(v)=8\Tr_K(pv)$, $p=1/D$. The form
$H(v^2)$ is anisotropic at two by the complement
argument of Section~\ref{sec:quarticrat}, since
the supplementary lines have form
$8\langle1,1,1,1\rangle$. Write $H=2^c F$
with $F$ integral and primitive on $\mathcal O$.
Then $c\ge0$. Otherwise $8\mid F(1)$ since
$H(1)=4$, and $F((1+tv)^2)$ has a dyadic
zero with $4\mid t$ for any $v$ with $F(v)$
odd, by Hensel's lemma.

Take $u=u_i$. Pair $Y_i,Y_i^2$ with the class
of the translated vacuum at $g^{-1}$, making
a change of variable in the trace. We obtain
\begin{equation}\label{eq:qeH}
           H(gu)\equiv-2,\qquad
           H(g(u^2))\equiv4\pmod8
                   \qquad(g\in\Gal(K/\Q)).
\end{equation}
In particular $c=0,1$.

Apply \eqref{eq:q3a} and \eqref{eq:q3b} as above,
now with $Q=0$. Use Lemma~\ref{lem:qegap}
if no quadratic subfield splits at two, since
there is then only one place at two and the
supplementary characters are rational. In the
ramified case the following are the counts in
\rankfile{checks/quarticequal.py}{\nolinkurl{checks/quarticequal.py}}. The second
column counts primitive functionals left per
field before \eqref{eq:qeH}.
\[
\begin{array}{l|r}
 \text{conductors}&\#\\\hline
 (5,8,40),(8,17,136),(8,33,264)&112\\
 (5,12,60),(8,12,24),(12,13,156),(12,17,204)&160\\
 (12,21,28),(12,33,44),(12,57,76)&160\\
 (8,16,16)&32\\
 (5,20,20)&64
\end{array}
\]
Here complete the unit to an integral basis
and take $F(1)=4/2^c$, the other three entries
modulo eight, at least one odd. Discard a form
if some $y$ modulo four has $8\mid F(y^2)$ and
$F(y\mathcal O)=\Z_2$, by the same Hensel
argument with $y$ in place of one. Test
\eqref{eq:qeH} on $u$ modulo eight, checking
the squares already modulo four in $u$.
No form remains.

In the unramified case two cannot be inert by
Theorem~\ref{thm:quarticinert}. The remaining
fields have conductors
\begin{equation}\label{eq:qefields}
 \begin{gathered}
   (5,13,65),\ (5,17,85),\ (5,21,105),\
   (5,33,165),\\
             (13,17,221),\ (17,17,17).
 \end{gathered}
\end{equation}
Only the first passes the one-block bound.
In all six the residue algebra of $\mathcal O$
is $\F_4\times\F_4$. At seventeen use
$2^4\equiv-1\bmod17$.

\subsection{An orthogonal basis in residue}

Put $Z=8p$. Integrality of $H$ and unramifiedness
give $Z\in\mathcal O$, a unit since $D/8$ is
integral. Every $gZ/Z$ reduces to one because
the translated vacuum evaluates to one at each
supplementary character, so $Z\equiv1\bmod2$.
Also $u_i=2y_i$ for $y_i\in\mathcal O$ by the
matching of blocks. Pairing the $Y_i$ with
one another and using \eqref{eq:qeH} gives
\[
       \Tr(y_i y_j)\equiv\delta_{ij}\bmod2,
              \qquad \Tr(Zg y_i)\equiv-1\bmod4 .
\]
Thus the $y_i$ are a basis. It follows that
$Z$ is invariant modulo four, hence scalar
modulo four by unramifiedness. Write
\begin{equation}\label{eq:qeZ}
       Z\equiv r\bmod4,\qquad r=\pm1,\qquad
       \Tr y_i\equiv-r\bmod4 .
\end{equation}
Moreover for $(v,0)\in\mathcal R$ we have
$v\in4\mathcal O$, by pairing with the $Y_i$.
This remains true on extension of scalars
to the splitting valuation ring.

Put $Y=Z\,d(\nu_2)=8y$ with $y$ as in
Section~\ref{sec:quarticpositive}. Then
$Y\equiv2\bmod4$ by applying the last observation
to $\nu_2-2$. In fact $Y$ is scalar modulo eight.
Indeed the difference between the second
indicators with insertions $P_g$ and $P_0$
has coordinates $((gY-Y)/Z,0)$ by translation.
Its pairing with $Y_i$ is even by
\eqref{eq:q5generalized}, since
\[
      \tau((U_g-1)Y_i^2)
            =\tfrac12\Tr((gZ-Z)y_i^2)\in2\Z_2 .
\]
Hence $\Tr((gY-Y)y_i)$ is divisible by eight
for all $i$, giving the assertion.
Write $Y=2a+8v$ with $a\in\Z_2$ odd.
Since $Q=0$ we have $\Tr v=-a$.
In particular at each quadratic mode
\begin{equation}\label{eq:qey}
                  \widehat y_\eta\equiv1\bmod2 .
\end{equation}

\paragraph{The local coefficients.}
Use $S_2,V_2$ as in Lemma~\ref{lem:staticmodes}.
Since $K$ has odd conductor, the dimension labels
are fixed by the dyadic diagonals. Write
\[
      j_g=8(S_2)_{P_g,P_0},\qquad
      k_g=4(V_2)_{P_g,P_0}.
\]
These are rational and integral away from two
as in that lemma. The odd local groups fix
all $E_i$ and $P$ by isolation and the
induction sum. Thus $S_2E_i=SE_i$,
$V_2E_i=VE_i$, $V_2P=E$ and $S_2P=P+E-SE$.
Consequently $\sum j_g=4$, $\sum k_g=0$ and
$\sum k_g^2\le12$.

Choose $l$ equal to one on the dyadic part of
the level and zero on its odd part. The $l$-th
and $2l$-th indicator classes have values
\[
          j_g/(gZ),\quad 2k_g/(gZ)
\]
on the dimension rows and $1,2$ respectively on
the supplementary rows, by the same local
calculation as \eqref{eq:staticjk}. Subtract
the corresponding scalar classes. Thus
$j_g\equiv r\bmod4$ and $k_g$ is odd integral.

In fact the $k_g$ agree modulo four. To see
this, evaluate the indicators on $Y_i$ as
linear forms, using the trace pairing. The
square of the second trace reduces to the
first trace on $Y_i^2$, as in the proof of
Lemma~\ref{lem:staticmodes}. Thus in residue
\[
 \left(\frac{1+\sum_g k_g\,g(y_i)}2\right)^2
       \equiv \frac{1+\sum_g j_g\,g(y_i)^2}2 .
\]
The right side is independent of $i$.
Indeed $\Tr(y_i^2)\equiv1-2e_2(y_i)\bmod4$
with $e_2$ the second elementary symmetric
function. In each copy of $\F_4$ take the
orthonormal basis of the two primitive cube
roots. In these four coordinates an orthonormal
basis consists either entirely of weight-one
vectors or entirely of weight-three vectors.
A mixed orthogonal pair would be complementary,
leaving no odd vector orthogonal to both.
Within either set the vectors are permuted
transitively by automorphisms of the residue
algebra. This gives the same $e_2$ modulo two.

By injectivity of squaring and \eqref{eq:qeZ}
we conclude that $\sum_g ((k_g-1)/2)g(y_i)$
is constant modulo two as $i$ varies. Since
$\Tr y_i$ is odd and the matrix $(g(y_i))$
is invertible in residue, all $(k_g-1)/2$ agree
there. The sum and squared norm now make
the list $k$ a permutation of
$\pm(3,-1,-1,-1)$.

\subsection{The three Fourier modes}

For each nontrivial character $\eta$ put
$a=\widehat p_\eta$, $b=\eta(2)\widehat y_\eta$.
On its unit Fourier vector the expectations
of $S_2,V_2$ are the Fourier coefficients of
$j/8,k/4$, by commutation with the odd diagonals.
The first is integral by the sum of $j$ and the
common residue modulo four. For a faithful cyclic
character use $j_g=j_{g^{-1}}$ by symmetry.
The second is $\pm1$, the exceptional position
of $k$ being fixed by inversion. Thus the three
rows of \eqref{eq:staticmodes} apply with the
present $a,b$. In particular the types $1,0,X$
have respectively
\[
 b=a,\quad |2a+b|,\ |b-a|\le1/\sqrt{d_\eta},
                 \quad a=0 ,
\]
and $|a|,|b|\le1/\sqrt{d_\eta}$ throughout.
If there are two residue blocks then the mode
split at two has type $1$. In fact $S_2$ fixes
the two block sums and the difference of the
supplementary partial sums by the first
paragraph of this section. Hence it fixes
the difference of the dimension partial sums.

The cyclic case is impossible by the argument
of Lemma~\ref{lem:staticcyclic}. In detail, index
by powers of a generator, with subscripts $q,f$
for quadratic and faithful modes. Put $t=p_0+p_2$,
so $\widehat p_q=2t-1/2$ and $t>.128$.
If the faithful mode has type $1$ then
$\eta_f(2)=-1$ gives $y_0-y_2=p_2-p_0$,
so $|\widehat y_q|>.255$. It cannot have
type $X$ by degree. At type $0$ we get
$|\widehat p_f|\le2/(3\sqrt{17})$, giving
$t<.162$. Hence $|\widehat p_q|>.176$ and
the quadratic mode must have type $1$. Now
\[
    \Re(2\widehat p_f-\widehat y_f)
        =4p_0-t-1/4-2y_0<-1/\sqrt{17},
\]
again impossible.

\paragraph{The Pell congruence.}
In a biquadratic field take $J=D/2$, so
$\Tr(1/J)=1$. Use $M,\lambda,A_i$ and the units
of Lemma~\ref{lem:p4units}, denoting the units
here by $v_i=J_0J_i/M$. The norm of $J$ is a
square by the determinant and $v_2(M)=4$.
The identities \eqref{eq:p4R}--\eqref{eq:p4Fourier}
and \eqref{eq:p4integer} follow from the same
trace calculation. In particular
\[
     2\widehat p_i=\frac{\lambda-A_i}{c_i\sqrt{d_i}},
         \quad v_i=A_i+c_i\sqrt{d_i},\qquad
                    A_i^2-d_i c_i^2=1 ,
\]
where $\widehat p_i$ refers to the quadratic
character fixed by the involution $i$.
The units are all greater than one since
$J_i>1$ at the nonprincipal places, $J_0>10^{199}$
and $J_i<2000$ at those other places.

Here are the integrality details in this setting.
The products $v_jv_k=U_i$ are one modulo four on
the dimension factor. Thus the $v_i$ all reduce
to one, so their quadratic traces are even and
$A_i,c_i$ are integers. Since $d_i\equiv1\bmod4$,
the Pell equation gives $A_i$ odd and $4\mid c_i$.
All $A_i$ have the same sign $\epsilon=\pm1$
modulo eight, using the products modulo four.
For distinct $i,j,k$ the trace computation gives
\[
       2A_i\lambda-1=\Tr_K(U_jU_k/J)=2\tau(U_jU_k)-1 .
\]
Thus the denominator $n$ of $\lambda$ divides
all $A_i$. Clearing denominators in
\eqref{eq:p4integer} gives $n^2\mid4$ and so
$n=1$. Write $h_i=v_2(c_i)$. By \eqref{eq:p4prod},
\[
 v_2(A_i-\epsilon)=2h_i-1,\qquad
 v_2(\lambda-\epsilon)=h_1+h_2+h_3-2 .
\]
Consequently \eqref{eq:qey} forces $h_i=2$
at any mode of type $1$.

Use the last test in the proof of
Lemma~\ref{lem:staticfields} on the five
biquadratic triples. Indeed the bounds for
$2a+k\widehat y_i$ for $-2\le k\le2$ integral
are exactly those there, with the same lower
bound $.999$ on the sum of the absolute values,
by inversion at the vacuum. Use the common
sign and $h_i=2$ at type $1$ in the Pell test.
In order of increasing discriminants this leaves
\[
        (5,13,65):\ 010,\ 01X,\qquad
        (5,17,85):\ 001 .
\]
No split mode has type $1$, so there is a
single block. Hence only the first field remains.

Finally apply \eqref{eq:q3b} with $(l,m)=(2,1)$.
At the mode of conductor five the local pair at
two is $(1,1)$ with weight $1/3$ and $(-1/2,1)$
with weight $2/3$ by type $0$. In the numerator
of the joint estimate of Section~\ref{sec:octthird}
the corresponding costs are $4/3$ and $3/2$.
At thirteen use type $1$, of cost two.
At sixty-five the two costs for type $0$ are
$2,1/2$, and type $X$ has cost one. These
bounds on each projection combine by the
triangle inequality. We obtain
\[
  4W\ge\frac32-\frac{13}{9\sqrt5}
          -\frac2{\sqrt{13}}-\frac1{\sqrt{65}}
          -10^{-7}>.175 .
\]
This contradicts Lemma~\ref{lem:qegap} and
proves Theorem~\ref{thm:quarticequal}.
\hfill$\square$

\section{Excluding seven in degree four}
\label{sec:quarticseven}

\begin{theorem}\label{thm:quarticseven}
In the setting of Theorem~\ref{thm:quarticrepeat}
no formal codegree is seven.
\end{theorem}

\begin{proof}
Let $E$ be an orbit with codegree seven, of
size $r$. By Theorem~\ref{thm:quarticprime},
$r>1$. The field discriminant divides $7^r$
by the squared minors of the character rows.
Thus this abelian field has conductor seven,
by $r\le4$ and the structure of the groups of
units modulo powers of seven. In particular
$r=2$ or $3$ and the field is totally ramified.
The projected order is maximal at seven, since
the field discriminant has valuation $r-1$
and a proper index would add at least two.
With weight $1/7$ its dual is the maximal ideal
by the different formula. Hence there is exactly
one partner in the block, a totally ramified
factor, by Proposition~\ref{li:conductor}.

Put $\beta=7S\sum_{i\in E}e_i$ and let $a$ be
its common entry on $E$. As in
Section~\ref{sec:quarticrepeat} this column is
integral, with entry $r$ at each dimension
position. Its sum on the block of $E$ is $7r$
and on each other block zero. By the first
twist moment
\[
              \|\beta_{\rm ind}\|^2\le r(7+6a),
\]
with equality only if the support off induction
has primitive seventh twists.
A supplementary partner would have to leave
at least one further position to cancel the
four dimension entries. Thus $r=2$ and its
entry is $14-2a$, leaving $-8$ at the last
position. But
\[
   16+2a^2+(14-2a)^2+64>14+12a .
\]

The partner is therefore a dimension factor,
of degree $j=1,2$ by tame ramification.
The block sum gives $a=7-j$. Hence
\[
    4r^2+ra^2+\frac{r^2(3-a)^2}{4-r}\le r(7+6a).
\]
Only $r=j=2$ works, with equality. The remaining
two entries are both $-2$. Let $t'$ be the sum
of the two remaining reciprocals. We have
$\langle Sx,\beta\rangle=0$ and
$\langle Sx,T\beta\rangle=4$.
Averaging the primitive twists as in
Section~\ref{sec:quarticrepeat} gives
\[
     24/7=4s+20/7-4t',\qquad s+t'=5/7.
\]
Thus $s=3/7$ and $t'=2/7$.

At a dimension label $P_i$ in the block, compare
the evaluation of a forgotten induction class
$J$ at $P_i$ with its evaluations at both
members of $E$. As in \eqref{eq:quarticpres},
\[
                2D_i/i(f_J)\equiv\beta_J
                     \pmod{\mathfrak p},\qquad
                         \mathfrak p\mid7 .
\]
Taking $J\in E$ gives $v_7(D)=1$. Both remaining
codegrees therefore have valuation one and
their ratio reduces to one. If they form a
genuine quadratic pair of discriminant $d$,
the trace $u$ of their ratio is at least nine
since $u\ge3$ and $u\equiv2\bmod7$. By
\eqref{eq:q3diff} at $(1,0)$,
\[
                  2d(t')^2(u-2)/(u+2)\le1 .
\]
As in Section~\ref{sec:quarticprime}, $d<10$.
The quadratic subfields of $K$ split or ramify
at seven, excluding five. At eight already the
second possible trace $34$ is too large and the
first is six. Thus both codegrees are rational
multiples of seven in $\Z$, hence both seven
by $t'=2/7$. In particular $Q=R=s=3/7$ by
isolation at two and three.

Finally the field of $E$ is $\Q(\sqrt{-7})$.
For its two rows $\chi,\bar\chi$ the integral
difference divided by $\sqrt{-7}$ has squared
norm two. Its two nonzero entries are on dual
objects, and there the real parts of $\chi$
are $\pm1/2$ since a larger absolute value
would cost at least eight in squared norm.
Besides the unit this leaves two real signs.
Taking real parts in the orthogonality with
the dimension row gives
\[
                   1\pm d_X\pm d_Y\pm d_Z=0 .
\]
Here $X$ represents the dual pair. Consequently
\eqref{eq:qrften} applies, giving $4W\le
2/5+4\cdot10^{-40}$. But for the five fields
listed in Section~\ref{sec:quarticprime} with
two totally ramified places of degree two at
seven, the right side of \eqref{eq:q3b} at
$(3,1)$ exceeds, in order,
\[
                .658,\quad .412,\quad 1.046,
                          \quad .941,\quad .838 .
\]
This proves the assertion.
\end{proof}
\section{Long character orbits with rational codegrees}
\label{sec:quarticlong}

\begin{theorem}\label{thm:quarticlong}
In the setting of Theorem~\ref{thm:quarticrepeat},
if all four supplementary formal codegrees are
rational then the supplementary character orbit
sizes are $2,1,1$ or $2,2$.
\end{theorem}

Take a positive conjugate. By
Theorems~\ref{thm:quarticconjugate},
\ref{thm:quarticnofive}, \ref{thm:quarticsix}
and~\ref{thm:quarticseven} all four lengths are
at least eight. The all-rational character case
has been excluded in Theorem~\ref{thm:quarticequal}.

\subsection{Bounds using only the orbit sums}

Index the supplementary orbits by $i$ and write
$f_i,m_i,A_i$ for the common length, orbit size
and sum of the second indicator evaluations.
Then
\begin{equation}\label{eq:qlbound}
\begin{gathered}
 s=1-\sum_i m_i/f_i<.69975,\qquad
 Q=1-\sum_i A_i/f_i,\qquad 2s-1\le Q\le1 ,\\
 4\sum_i\frac{(A_i-2m_i)^2}{m_i f_i^2}
             \le\lambda(3-\lambda),\qquad
                   \lambda=1+Q-2s .
\end{gathered}
\end{equation}
Indeed the proof of the bound on $s$ in
Section~\ref{sec:quarticrat} uses only
$W\le1/7+10^{-40}$, valid by $f_i^4\le N_K(D)$.
Project on the normalized sums in
\eqref{eq:qrweights}. Again $\lambda=0$ requires
all lengths to be powers of two, since the
entries of $Sx$ are still $2/f_i$.

Write $a_0$ for the quadratic discriminant of $K$
in the cyclic case and one otherwise. Let $b_0$
be the absolute discriminant of the product of
the supplementary character fields. By the
determinant argument of Section~\ref{sec:quarticfour},
\begin{equation}\label{eq:qldisc}
       a_0 b_0\prod_i f_i^{m_i}\in\Q_l^{\times 2}
                   \quad(l\text{ odd},\ l\mid\prod_i f_i)
\end{equation}
whenever a length divisible by $l$ has orbit size
prime to $l$. Indeed Lemma~\ref{lem:pureprime}
applies and gives \eqref{eq:qt5n}, hence
$N_K(D)$ is a local square. Without the orbit
condition we still have even valuation in
\eqref{eq:qldisc} at odd primes not dividing $a_0$,
by invariance of the ideal of $D$ and the absence
of total ramification at those primes.

\subsection{The long orbit}

Suppose there is an orbit of size $m=3,4$ and
length $f$, and denote its character field by
$F$. For $m=3$ write $h$ for the other length.
The discriminant of $F$ divides $f^m$ by squared
minors. The mass bound gives $f\le17$ at $m=3$
and $f\le13$ at $m=4$. The possible lengths are
\[
      \begin{array}{c|c}
       m& f\\\hline
       3&9,13,14\\
       4&10,12,13 .
      \end{array}
\]
For the cubic field use the conductor as in
Section~\ref{sec:quarticconjugate}. A quartic
field ramified only at three or only at eleven
is impossible by the order of the cyclotomic
group. At $f=8$ the field would be totally
ramified at two, with discriminant exponent at
least eight by the conductor-discriminant formula
(the three conductors are at least $4,8,8$).
Its trace is divisible by four by the different
formula. Thus the average of the four character
rows is integral with unit entry one and squared
norm two, impossible by orthogonality with the
dimension row.

For $m=3$ the odd square-free part of $fh$
divides $a_0$ by \eqref{eq:qldisc}. At $f=9$
we have $9\mid h$. Otherwise $3\nmid h$ by
parity. The triple must then meet a dimension
label at three since its mass $1/3$ is not
integral. The common scalar residue argument
of \eqref{eq:qt5n} gives $v_3(D)=-v_3(s)=1$,
a contradiction.

\paragraph{The cubic orbit of length nine.}
Here $F$ is the real cubic field of conductor
nine. Let $E$ be the sum of the three labels.
The entries of $3SE$ on induction are integers,
since the trace on $F$ is divisible by three.
They are one at each dimension position, a common
$a$ on the triple, and $5-3a$ at the last label.
Indeed $3SE$ is rational by the trace and the
entries on an orbit are conjugate. Since
$\|3SE\|^2=27$ we have $a\ge1$. In particular
\[
                 \langle E,VE\rangle
                       =\langle E,SE\rangle=a
\]
by odd isolation. Hence for $N=I+V-2S$,
\[
   \langle E,NE\rangle\le2,\qquad
   \langle x,NE\rangle=-2/3 .
\]
Positivity now gives
\begin{equation}\label{eq:qlthird}
                         Q\ge2s-7/9 .
\end{equation}

By \eqref{eq:qldisc} the leading unit of $a_0h$
is a square at three, as $b_0=81$. Moreover
the argument of \eqref{eq:qt5unram} excludes
conductor fifteen. Indeed the rational singleton
gives the common scalar residue as in
\eqref{eq:qt5n}, with $v_3(D)=v_3(h)$ even.
The contribution of the cubic field has trivial
odd Witt class at three. With $z=2\cos(2\pi/9)$
its trace form on $1,z,z^2$ diagonalizes as
$\langle3,6,9/2\rangle$, by $z^3-3z+1=0$.
The denominator nine is a square and the first
two terms give a hyperbolic plane in the residue
field. The rational length $h$ contributes no
odd term. This leaves the same anisotropic
binary class as in \eqref{eq:qt5unram}.

\paragraph{The numerical inequalities.}
Use \eqref{eq:q3rat}, \eqref{eq:qlbound} and
the upper estimates of Section~\ref{sec:quarticrat}
with $4W\le4/7+4\cdot10^{-40}$. Use
\[
 R\ge\max\{5s-2Q-2,\ s+(Q-1)/2\}
\]
and $R=s$ if three divides no length.
For $h\ge100$ it suffices to use the lower bounds
\[
  s_0=1-3/f-1/100,\quad
  Q_0=\max\{2s_0-1,1-A_1/f-.283\},\quad
  R_0=s_0+(Q_0-1)/2 ,
\]
where $A_1$ refers to the triple and we used
$\sqrt{8/h}<.283$. At $f=9$ increase $Q_0$ to
at least $2s_0-7/9$ by \eqref{eq:qlthird},
and omit conductor fifteen. The test gives no solution.
For smaller $h$ include the same two restrictions
and the divisibility and local square tests above.
At $f=h=9$ with three unramified, use also the
bound for $R_k$ in Lemma~\ref{lem:qrfournines}
as in Section~\ref{sec:quarticrat}.
The calculation in
\rankfile{checks/quarticlong.py}{\nolinkurl{checks/quarticlong.py}} leaves
\[
\begin{array}{c|r|r|c|c}
 m& f & h& \text{conductors of }K&\text{orbit sums}\\\hline
 3&9&9&(5,12,60),(8,12,24)&3,1\\
 3&9&18&(8,16,16),(5,20,20)&3,4\\
 3&9&18&(5,20,20)&3,2\\
 4&10& - &(5,15,15),(5,20,20),(8,16,16)&6\\
 4&12& - &(5,15,15)&6
\end{array}
\]

Lemma~\ref{lem:qrfournines} excludes the first row.
The eighteen has no possible dyadic partner,
by the first paragraph of the proof in
Section~\ref{sec:quarticdyadic}. At twelve
the quartic field $F$ must be biquadratic,
since a quartic Dirichlet character supported
at two and three needs a factor sixteen in
its conductor and would give discriminant
exponent at least eleven at two. Thus $b_0$ is
square, contrary to \eqref{eq:qldisc} at three,
where five is a nonsquare.

At ten the square class of $b_0$ is one or five,
since a quartic character supported at two and
five cannot have order four at two by the same
discriminant bound. At five \eqref{eq:qldisc}
therefore excludes $(8,16,16)$ and requires
$b_0$ of square class five in the other cases.
In particular $F$ is cyclic with quadratic
subfield $\Q(\sqrt5)$. By
Theorem~\ref{thm:quarticpositive}, $F\ne K$.
The second evaluation $b$ lies in $F\cap K
=\Q(\sqrt5)$. For any character $\chi$ we have
\[
  \chi(\nu_2)^2\equiv\sum_{X=X^*}\chi(X)^2
       \equiv\sum_X\chi(X)\chi(X^*)=f\pmod2 .
\]
Thus $b$ is divisible by two since two is
unramified in the intersection. The four
evaluations sum to $2\Tr_{\Q(\sqrt5)} b$,
a multiple of four. This contradicts the table
and proves Theorem~\ref{thm:quarticlong}.%

\section{Two quadratic orbits with rational codegrees}
\label{sec:quartictwopairs}

\begin{theorem}\label{thm:quartictwopairs}
Under the hypotheses of Theorem~\ref{thm:quarticlong},
if all four supplementary lengths are rational then
the supplementary character orbits have sizes $2,1,1$.
\end{theorem}

Suppose that the two orbits are pairs with lengths
$f\le g$ and signed discriminants $\delta,\delta'$.
By \eqref{eq:qlbound}, $8\le f\le13$ and $g\le39$.

\subsection{The two average rows}

For the first pair put
\[
     B=(\chi+\chi')/2,\qquad
     J=(\chi-\chi')/\sqrt\delta .
\]
As before, $J$ is integral of squared norm
$2f/|\delta|$, and $|\delta|\le f$. If $\delta<0$,
$J$ is antisymmetric and $f/|\delta|$ is a sum
of at most two integral squares. Indeed the
number of dual pairs of different simples equals
the number of imaginary pairs of characters,
by the trace of the involution. If both pairs
are imaginary the corresponding two vectors on
the two dual pairs are orthogonal. Thus
\[
             \prod_{\text{imaginary pairs}} f_i/|\delta_i|
                         \ \text{is a square}
\]
also when there is only one such pair.

For even $\delta$ the row $B$ is integral.
It has squared norm $f/2$ and unit entry one.
Hence $A_1=2B(\nu_2)\equiv f\bmod4$, by rotation
parity. The two character rows have the same
residue at two. Since $\chi=B+(\sqrt\delta/2)J$,
at a prime $\mathfrak p$ above two we have
\[
 \chi\equiv\chi'\equiv
 \begin{cases}
    B & 8\mid\delta,\\
    B+J & v_2(\delta)=2
 \end{cases}
 \pmod{\mathfrak p}.
\]
Indeed $\delta/4$ is odd in the second case,
so its square root reduces to one.
At $f=8$ we have $\delta=-4,\pm8$ and
$W\le1/10+10^{-40}$ by \eqref{eq:qrften}.

Use \eqref{eq:qldisc} at the odd primes dividing
$fg$, and require the odd square-free part of
$|\delta\delta'|$ to divide $a_0$. Apply
\eqref{eq:q3rat}, \eqref{eq:qlbound} and the
upper estimates of Section~\ref{sec:quarticrat}
with $4W$ bounded by $2/5$ at eight, $4/7$
otherwise, with the usual error allowance.
Use \eqref{eq:q3c} with its last two terms,
$R=s$ for $3\nmid fg$, and
\[
 Q^2+2\sum_i(A_i/f_i)^2\le1,\qquad
 Q^2/s+\sum_i A_i^2/(2f_i)\le8
\]
by projection of $Vx$ and character orthogonality
on $\nu_2$, respectively. Here $i$ runs over
the two pairs. The calculation in
\rankfile{checks/quartictwopairs.py}{\nolinkurl{checks/quartictwopairs.py}} gives
\[
\begin{array}{c|c|c|r}
(f,g)&\text{conductors at unequal lengths}&
  (A_1,A_2)\text{ at unequal lengths}&\#\\\hline
(8,8)&&&144\\
(8,12)&(5,8,40),(8,12,24)&(4,0)&4\\
(8,16)&(5,15,15)&(4,4)&5
\end{array}
\]
The counts include both signed discriminants,
ordered increasingly for equal lengths. Both
are even in every case.

At unequal lengths we claim that
$|\delta|=|\delta'|=8$. For $(8,12)$ the even
discriminants at twelve can only be $8,12$ by
the row restrictions above. The second would
give an odd square-free part divisible by three,
whereas both dimension fields are biquadratic.
Then $-4$ at eight would give the nonsquare
$8/4=2$ in the product on imaginary pairs.

For $(8,16)$ both discriminants belong to
$\{-4,8,-8\}$. Here $K=\Q(\zeta_{15})^+$ and
two is inert, since $2$ has order four modulo
$15$ up to sign. Thus $4\mid v_2(N_K(D))$.
Taking absolute values in the character
determinant gives
\[
 N_K(D) f^2 g^2=|\disc K|\,|\delta\delta'|\,a^2
                    \qquad (a\in\Q^\times).
\]
Indeed expand the character rows in integral
bases of their three fields and use orthogonality.
As $\disc K$ is odd, $v_2(\delta\delta')$ must
be even. This excludes a single $-4$. Two such
discriminants would give $(8/4)(16/4)=8$ in
the product on imaginary pairs, again impossible.

At unequal lengths each pair must meet a
dimension label at two by nonintegrality of
every nonempty subsum of $2/f,2/g$. There is
only one place in $K$ at two. The two residues
are rational and, by the claim, are those of
the averages. Hence the averages agree modulo two. Their
half-difference is
integral of squared norm $(f+g)/8$, excluding
twelve. At sixteen, \eqref{eq:fourhalf} on
the two average rows gives
$4+8\equiv A_1-A_2\bmod8$, again impossible.
Indeed that congruence just uses rotation parity
on the integral half-difference of orthogonal
self-dual rows.

\subsection{The order on each of the two blocks}

Let $f=g=8$. The averages are distinct modulo
two, since otherwise their integral half-sum
would have unit entry one and squared norm two,
giving a nonidentity invertible by Perron
orthogonality. Either both discriminants have
absolute value eight or both are $-4$, by the
product on imaginary pairs. In the latter case
the two $J$ rows agree modulo two, since each
uses both dual pairs with coefficients of
absolute value one. Thus adding the respective
$J$ rows preserves the distinction in residue.
In both cases the pairs belong to different blocks. Both
blocks meet dimension positions by their mass
$1/4$. There is no block of dimension positions
alone, by summing a column of a supplementary
label on such a block as in
\eqref{eq:quarticrepeat}. Indeed the odd local
groups fix this label by isolation. Each block
has two dimension labels, by the symmetry
argument at the beginning of
Section~\ref{sec:quarticequal}. Writing $E_1,E_2$
for the two label sums, both $S$ and $V$ fix
$E_1-E_2$. Thus $A_1=A_2$ by the vacuum entry
of $V$. By the length calculation above the
common value cannot be zero, so it is four.
We have
\[
                      s=R=1/2,\qquad Q=0 .
\]

Suppose both discriminants are $-4$. In the
order completed at two take a class with odd
$J$ value for the
first pair. Multiply by the block idempotent
of that pair. This leaves the first value
unchanged and kills the second, a contradiction.

It follows that $|\delta|=|\delta'|=8$.
There is a quadratic subfield of $K$ split
at two, since the two
distinct rational residues of the averages
require two places. The field list above then
reduces to nine triples. None has complete
splitting at two. In the cyclic case $(17,17,17)$
use $2^4\equiv-1\bmod17$. Thus each block
contains one quadratic dimension factor $L$
and one supplementary factor with integers
$C=\Z_2[\pi]$, $\pi^2=\pm2$.

The projection of the order onto $C$ is
surjective since the row $J$ has squared norm
two and thus a unit entry. Its trace dual for
weight $1/8$ is $\pi^3 C$. Let $A$ be the
projection onto $L$, with dual $A^\sharp$ for
weight $1/D$. By self-duality, as in Proposition~\ref{li:conductor},
\begin{equation}\label{eq:qtpglue}
               A/A^\sharp\simeq C/\pi^3 C
\end{equation}
as rings, and the order on the block is the
fiber product over this quotient.

In fact $A=\mathcal O_L$. Otherwise
$A=\Z_2+2^k\mathcal O_L$ for $k\ge1$, so a lift
$t$ of $\pi$ in \eqref{eq:qtpglue} is divisible
by two in $\mathcal O_L$. Then $t^2\mp2$
belongs to $A^\sharp$ but generates a principal
ideal of index four in $A$, by its norm. This
contradicts the index eight in \eqref{eq:qtpglue}.
Since the residue field is prime, $L$ is ramified,
and its different exponent $b$ satisfies
\[
                      2v_2(D)-b=3 .
\]
As $v_2(D)\ge3$, this forces $b=3$ and $v_2(D)=3$.
Of the nine triples only $(8,17,136)$ has a
conductor divisible by eight. Hence
$K=\Q(\sqrt2,\sqrt{17})$.

\subsection{The mode of conductor eight}

Write $G=\Gal(K/\Q)$, $Z=8/D$ and
\[
             j_g=8(S_2)_{P_g,P_0}\qquad (g\in G).
\]
Here $Z$ is a unit at both places over two.
By Lemma~\ref{lem:localcolumns} the $j_g$
are algebraic integers in $\Q(\sqrt2)$.
Indeed $S_2$ commutes on the dimension square
with the regular action of $G$, since the
diagonals at two act through involutions there.
The local Galois formula therefore translates
$g$ by the dyadic component of the automorphism.
In particular conjugating $\sqrt2$ interchanges
the two entries over each embedding of
$\Q(\sqrt{17})$.

Put $\varpi=\sqrt2$ and work at either place
over two. We claim that
\begin{equation}\label{eq:qtpj}
                  j_g\equiv gZ\equiv Z
                                      \pmod{\varpi^3}
                     \quad(g\in G).
\end{equation}
By \eqref{eq:qtpglue} every class supported
only on the dimension factors has these
coordinates in $\varpi^3\mathcal O_L$. This
also holds after scalar extension to a splitting
valuation ring. Apply this first to the translated
vacuum minus one, since all supplementary
lengths are rational, giving the second congruence.
Next choose $l$ equal to one on the dyadic part of
the level and zero on the odd part. The $l$-th
indicator class has values $j_g/(gZ)$ on the
dimension rows and one on the supplementary
rows. Indeed on induction $ST^lS$ gives $S_2$
up to the odd diagonal at $-1$, which fixes the
labels here. At supplementary labels use also
$S_2E_i=SE_i$ and the same equality on the
individual summands by odd isolation.
Subtract one to obtain the first congruence.

Use $\eta_d$ for the three nontrivial characters
indexed by conductor, and $v_d$ for their unit
Fourier vectors on the dimension positions.
Writing the entries $j_g$ as
$a\pm b\sqrt2,c\pm e\sqrt2$, we have $b\equiv e
\bmod2$ by \eqref{eq:qtpj}. Consequently
\[
  \langle v_8,S_2 v_8\rangle
       =\frac18\sum_g\eta_8(g) j_g
                  \in\frac{\sqrt2}{2}\Z .
\]
By the norm bound $1/\sqrt8$ for this compression
it must be zero.

Put $p_d'=\widehat p_{\eta_d}$ and
$y_d'=\widehat y_{\eta_d}$. We obtain
\[
 \begin{aligned}
  |p_8'|+|y_8'|/3&\le 2/(3\sqrt8),\\
  |p_{136}'|+|y_{136}'|/2&\le1/\sqrt{136},\\
  p_{17}'&=y_{17}',\qquad |p_{17}'|\le1/\sqrt{17}.
 \end{aligned}
\]
For the first line let $h$ be the squared
projection of $v_8$ onto the part factoring
at two through level eight. The dyadic
compressions of $S_2,V_2$ are supported on this
part and its complement respectively, with
norms at most $1/\sqrt8,2/\sqrt8$ by
Lemma~\ref{li:shell}. The compressed product of
the odd Weyl elements has spectrum in $[-1/3,1]$
by \eqref{li:trivial}, since the odd type
is trivial. Subtract $1/3$ from that product
in the expectation defining $p_8'$, using the
zero just proved. Thus $|p_8'|\le2h/(3\sqrt8)$
and $|y_8'|\le2(1-h)/\sqrt8$, as required.
The second line follows directly by the same
separation of supports. For the last line
$S_2$ fixes the two block sums and $E_1-E_2$,
hence also $v_{17}$. Apply Bruhat at the odd
primes and $\eta_{17}(2)=1$.

But $\sum_d y_d'=4y_0-Q$ has absolute value
at most $4\sqrt{8/D}$. Thus
\[
 \frac12\le\sum_d|p_d'|+4/D
     \le \frac{2}{3\sqrt8}+\frac1{\sqrt{136}}
             +\frac{2}{3\sqrt{17}}+10^{-40}<.484 .
\]
This proves Theorem~\ref{thm:quartictwopairs}.%

\section{One quadratic orbit at rational lengths}
\label{sec:quarticonepair}

\begin{theorem}\label{thm:quarticonepair}
In the setting of Theorem~\ref{thm:quarticrepeat},
if all supplementary lengths are rational the
quadratic pair has length eight and discriminant
$\pm8$. The other two lengths and the conductors
of $K$ belong to the following list.
\[
\begin{array}{c|c}
 (8,8),(9,9)&(8,16,16)\\
 (8,16)&(5,8,40),(5,20,20),(8,12,24),(12,21,28)
\end{array}
\]
\end{theorem}

By Theorem~\ref{thm:quartictwopairs} we have
a pair $C,C'$ of common length $f$ and signed
discriminant $\delta$, with two rational rows
$G,H$ of lengths $g\le h$. Write
\[
 E=C+C',\quad w=E+G+H,\quad
 a=\chi_C(\nu_2)+\chi_{C'}(\nu_2),\quad
 b=\chi_G(\nu_2),\quad c=\chi_H(\nu_2).
\]
We use the same letters for labels and coordinate
vectors. Use $B,J$ as in the preceding section.
Thus $|\delta|\mid2f$, $|\delta|\le f$, and
$f/|\delta|$ is square for $\delta<0$.
If $\delta$ is even then $a\equiv f\bmod4$.

\subsection{The arithmetic conditions}

We give details of the short calculation in
\rankfile{checks/quarticonepair.py}{\nolinkurl{checks/quarticonepair.py}}. By
\eqref{eq:qlbound}, $8\le f,g\le39$. Use
\eqref{eq:q3rat}, \eqref{eq:qlbound} and the
upper estimates of Section~\ref{sec:quarticrat}.
We take $4W$ bounded by $4/7$, improved to
$16/33$ for $g=8$ and $2/5$ for $f=8$, with
the same errors. For $g=8$ the argument for
a rational eight in Section~\ref{sec:quarticpoles}
uses just the integral row and its orthogonality
with the dimensions.

Impose \eqref{eq:qldisc} on $|\delta|gh$,
with the factor $a_0$, at all odd primes $l$
dividing $fgh$. For given $f,\delta,g,K$ take
\[
     h=t j^2\operatorname{sf}_{\rm odd}(|\delta|gz),
          \qquad t=1,2,\quad z\mid a_0,\quad z\text{ odd}.
\]
At two apply the discriminant test of
Section~\ref{sec:quarticfour} with
$|\delta|gh\disc K$. If exactly one of $g,h$
has valuation one at two, then
\[
 \delta\equiv1\bmod8,\quad v_2(f)=1
 \qquad\text{or}\qquad
 8\mid\delta,\quad v_2(f)=2.
\]
Indeed the rational character has a single
partner, which cannot be a dimension factor
by the argument in Section~\ref{sec:quarticdyadic}.
It therefore comes from the pair. For split
and ramified quadratic factors respectively
the different formula gives $v_2(f)=1$ and
$2v_2(f)=1+v_2(\delta)$.

At an odd prime $l\mid fgh$ put
$n=\max(v_l(f),v_l(g),v_l(h))$. Require
$n=-v_l(s)$ and use $4C_l\equiv l^n s\bmod l$
as in \eqref{eq:qt5n}. For clarity we describe
the matching test. Extend scalars to an
unramified splitting base. For each exterior
factor of length $r$ of valuation one put the
entry $j l/r$ on a list, with $j$ its ramification
index. Thus a pair gives two entries when
unramified and one entry with $j=2$ otherwise.
At $n=1$ include the $4/e$ dimension entries
$eC_l$, with $e$ the ramification index in $K$.
Match entries in pairs of sum zero modulo $l$,
with no two dimension entries together.
At three do not match a rational character
with a dimension position. When two rational
characters are partners require $g+h\ge2l^2$.

Indeed each exterior factor on this list has
a single partner by the arguments of
Section~\ref{sec:quarticconjugate}. In the
quadratic case $J$ has a unit coefficient since
its squared norm is $2f/|\delta|$ of valuation
at most one. A factor of higher valuation cannot
be a partner by the different formula. At $n=1$
the same argument applies on the dimension side
and Lemma~\ref{lem:pureprime} excludes pure
blocks. Use reciprocal integrality on each
block, Lemma~\ref{lem:q6zero} at three, and
the row difference divided by $l$ for two
rational characters.

\paragraph{A pair of tens.}
At $f=10$ we have $\delta=5$ and $J$ has
squared norm four. It is not even since it cannot
have just one nonzero entry. Thus at two the
projection onto the quadratic field is maximal,
unramified of residue degree two. Its trace dual
is the maximal ideal, so the partner is a discrete
valuation ring with the same residue field by
Proposition~\ref{li:conductor}. This excludes $(5,15,15)$
and $(5,35,35)$, where two is inert since the
quadratic character takes value $-1$ there.
At $(5,20,20)$ the dimension place has ramification
index and different exponent two, so its conductor
would give $2v_2(D)=3$. This is impossible by
the unit calculation at the end of
Section~\ref{sec:quarticconjugate}. Indeed $D$ has
invariant ideal, so up to a rational factor and
units it is a product of powers of $A_5,B_*$
there. Only $B_*$ has negative norm, so the
dyadic prime has even exponent.

Also $4\mid a$ at $f=10$. The two evaluations
are divisible by two in the quadratic field as
at the end of Section~\ref{sec:quarticlong}.
If different, their difference has modulus at
least $2\sqrt5$, impossible by \eqref{eq:q3diff}
at $(0,1)$ since $H_5(0,1)=1/\sqrt5$.
For this use, unequal evaluations require that
the quadratic field be contained in $K$.

\subsection{A gain from a pair of eights}

At $f=8$ we have $\delta=\pm8$. Suppose $a=4$.
Then
\begin{equation}\label{eq:qopgain}
 R\ge s+(Q-1)/2+
 \begin{cases}
    3/10& g=8,\ b=2,\\
    5/24& g=9,\\
    1/6&\text{in general}.
 \end{cases}
\end{equation}
Indeed $VE$ has entry $1/2$ at each dimension
position and its four supplementary entries
sum to zero. Their squared norm is at most one.
Hence $|\langle E,VE\rangle|\le1$, by projecting
$E$ perpendicular to $w$. Since $E$ is fixed
at three, on $E$ the form $L_3$ of
\eqref{eq:qrfpos} has value at most $3/2$ and
its cross term with $w$ is one. Now
$\langle w,L_3w\rangle=4(R-s)+2(1-Q)$.
At $g=8,b=2$ use $E+G$ instead as in
\eqref{eq:qe3price}. At $g=9$ the entry of $VE$ at $G$ is zero
by coprimality and odd isolation. Its entries
on induction are half-integers by second
rotation parity on $B^2=4B$, since the column
is obtained by evaluating $B$ on the inserted
second indicators and dividing by four.
The entries at $C,C'$ agree by conjugacy,
being rational. Calling them $\beta$, we have
$-2\beta$ at $H$ by the sum, so
$6\beta^2\le1$ forces $\beta=0$. Thus the
diagonal of $L_3$ on $E$ is one, giving even
$1/4$ in place of $5/24$.

At $g=8,b=0$ use also
\begin{equation}\label{eq:qopzero}
                   R\ge5s-2Q-2+1/6 .
\end{equation}
Indeed the positive form $U+2V+2I-5S$ has
cross entry two on $w,G$ and diagonal at most
six on $G$, by isolation at three and
$0\preceq I+V-2S\preceq3I$ in compression.
Its value on $w$ is $4(R+2Q+2-5s)$.

For $f=8$, $g=8,9$, the odd square-free part
of $h$ divides $a_0$. In particular $v_3(h)$
is even. Thus if $3\mid gh$, conductor fifteen
is excluded by \eqref{eq:qt5unram}. Here the
pair contributes a unimodular summand at three
since its field is unramified and eight is a
unit. If two has just one place then all even
positions meet it. Indeed a separate block
containing one or two eights together with $h$
would require the odd part of $h$ to be three
modulo four. A separate block of all even
positions is impossible by the block sum of
$SE$ at the dimension positions. Thus we can
use \eqref{eq:fourhalf} between $B$ and each
even rational row, with respective lengths
four and $g$ or $h$ and evaluations $a/2$ and
$b$ or $c$.

\subsection{The length calculation}

\paragraph{Large $h$.}
At $h\ge10^4$ use
\[
 \begin{gathered}
 s_0=1-2/f-1/g-10^{-4},\qquad Q_0=1-a/f-b/g,\\
 Q_-=\max\{2s_0-1,Q_0-.029\},\qquad Q_+=Q_0+.029 .
 \end{gathered}
\]
Apply the upper estimates with $s_0,Q_-$,
requiring $Q_-\le Q_+$ and using
$\max\{5s_0-2Q_+-2,s_0+(Q_--1)/2\}$ for $R$.
Before the arithmetic conditions there are
fourteen choices, as follows. At eight allow
both signs of the discriminant.
\[
\begin{array}{cc|c|c}
 f&g&\text{conductors}&(a,b)\\\hline
 8&8&(5,15,15)&(4,0),(4,2)\\
 8&9&(5,15,15),(5,20,20)&(4,1)\\
 8&10,11&(5,15,15)&(4,0),(4,1)\text{ respectively}\\
 10&8,9&(5,15,15)&(6,0),(4,1)\text{ respectively}
\end{array}
\]
The pair of tens and the eleven are impossible,
the latter by the matching test at eleven. The
single ten must pair with $H$ at two by the
same partner argument as above, giving
$|c-1|=h/10$ by \eqref{eq:q4out}, impossible.
At $g=8$ we need $b=0$ by \eqref{eq:fourhalf}.
At $g=9$ only conductor twenty is possible.
In both cases the lower bound \eqref{eq:qopgain}
with $s_0,Q_-$ now contradicts the upper estimates.

\paragraph{Smaller $h$.}
Apply the arithmetic conditions, deferring the
paragraph on a pair of tens. Use
\eqref{eq:qlbound}, including its equality
condition at $\lambda=0$, and
\[
 Q^2+2a^2/f^2+4b^2/g^2+4c^2/h^2\le1,\qquad
 Q^2/s+a^2/(2f)+b^2/g+c^2/h\le8 .
\]
Take the last two terms of \eqref{eq:q3c}
and $R=s$ when all three lengths are units
at three. If the only lengths divisible by
three consist of one or two nines, they are
rational characters, since no discriminant
works for $f=9$. Exclude conductor fifteen by
\eqref{eq:qt5unram} as above. For a single nine
use also Lemma~\ref{lem:qones3} in
\eqref{eq:q3a} at $(1,0),(0,1)$ and $(l,1)$
with $l=1,2,3,4,5,6,8$. In the unramified case
give a factor $1/2$ to the smallest term,
or to the quadratic one for a cyclic field,
and $5/6$ to the others. In the ramified
biquadratic case halve the term unramified
at three. The
numbers of choices of field, lengths, discriminant
and evaluations at $f=8,10,12,15,16$ are
$8434,1703,16,3,3$, with no others.
At $f=8$ we always have $g=8,9$.
Include now the paragraph on tens and the
refinements for eights. The result is below,
abbreviating $(5,15,15),(8,16,16),(5,20,20)$
by $15,16,20$ and $(5,8,40),(8,12,24),
(5,13,65),(12,21,28)$ by $D_1,D_2,D_3,D_4$.
Write $D_5,D_6,D_7$ for $(5,17,85),(8,17,136),
(12,33,44)$ respectively.
\[
\begin{array}{rc|rr|l|l}
 f&\delta &g&h&\text{fields}&(a,b,c)\\\hline
 8&\pm8&8&8&16&(0,2,2),(4,0,0)\\
  &&8&9&D_1&(4,0,1)\\
  &&8&9&D_5,D_6,D_7&(4,2,1)\\
  &&8&16&D_1,D_2,D_4,15,16,20&(4,0,4)\\
  &&8&16&D_3&(4,2,2)\\
  &&8&20&15&(4,0,2)\\
  &&9&9&16&(4,1,1)\\
  &&9&36&16&(4,1,2)\\\hline
 12&-3,12&9&12&D_1,D_2&(2,1,4),(4,1,2),(6,1,0)\\
  &8&8&20&15&\text{four choices}\\
  &8&10&16&15&\text{four choices}\\
 15&5&8&8&15&(2,0,2),(2,2,0),(2,2,2)\\
 16&-4&8&8&15,16&(4,2,2)\\
  &8&8&8&16&(4,2,2)
\end{array}
\]
At $(12,9,12)$ only $(4,1,2)$ occurs for
$\delta=12$.

\subsection{Removing the longer pairs}

At $f=12,\delta=8$ the projection at two is
maximal since $J$ has squared norm three.
Its trace dual is the maximal ideal by the
different formula. Thus there is a single
totally ramified partner. Two is inert in $K$,
so this requires $g=10$. But the block sum
for $E+G$ as in \eqref{eq:q4out} would give
$a/12+b/10=2/12+1/10$, impossible for
$a=0,4$.

At $f=15$ put $P=\sum_i P_i$, $x=P/2$,
$y=E/\sqrt2$, $z=(x-\sqrt2 y)/\sqrt3$.
The eights are fixed at three, so $P+E$ is
fixed. The four entries of $S_3 E$ on $P$
have a common value $t\in\tfrac13\Z$ by
diagonal symmetry and Lemma~\ref{lem:localcolumns}.
Hence
\[
         \langle z,S_3 z\rangle=1-3t\in[-1/3,1] .
\]
At zero $t$ the local group would fix $E$
by the norm and the induction sum. This would
make $SE$ integral at three, contrary to its
vacuum entry $2/15$. Thus $t=1/3$.

On upper triangular invariants write $c,e$
for the commuting compressed Weyl elements
at three and at all other primes together.
Here $c\in\{1,-1/3,0\}$ and $-1/2\le e\le1$
on the joint spectrum, by \eqref{li:trivial}.
Since $c$ has mean zero on $z$, the mass at
one is at most $1/4$. Thus $\langle z,Sz\rangle$
is at most $(1+1/2)/4=3/8$. But the entries
of $SE$ at the eights vanish by coprimality.
Consequently $\langle y,Sy\rangle=1-4/15$,
$\langle x,Sy\rangle=2\sqrt2/15$, and
\[
             \langle z,Sz\rangle
                 =(s+2-16/15)/3=31/60 ,
\]
a contradiction.

At $f=16$ both eights again meet the unique
place at two by nonintegrality of all partial
masses. Use \eqref{eq:qrften} and
$s=R=5/8,Q=1/4$ to exclude conductor sixteen
as in Section~\ref{sec:quarticrat}.
At fifteen we have $\delta=-4$. The four
supplementary lines in the based Euclidean
space, using $B,J$ and the two rational rows,
have squared norms $8,8,8,8$. Thus the
anisotropy argument at the end of that section
applies without change, since $|\delta|gh$ is
square. This excludes the last sixteen.

\paragraph{Two uses of the trace.}
Take $(f,g,h)=(12,9,12)$ or $(8,9,36)$.
In the former at $\delta=-3$, $J$ is supported
on the one dual pair with entries $\pm2$, so
$B$ is integral also in this case. Thus
$a\equiv f\bmod4$ by parity and only $(4,1,2)$
is possible in both lists.

Write $n=(f,g,h)$, $m=(2,1,1)$ and index
by orbits. Let $M_{ij},N_{ij}$ be $n_i$ times
the means of the entries in rectangle $i,j$
of $S,V$, respectively. These are integers by
symmetry and by evaluating the three integral
rows $B,\chi_G,\chi_H$ on forgotten classes
and second indicators with insertion.
Indeed when taking the mean over $C,C'$ on
the insertion side the two values agree by
diagonal symmetry on orbit sums. Also
$N_{ij}$ is even for even $n_i$ by rotation
parity on the integral row, whose square is
$n_i/m_i$ times itself. On the nine row and
column $N=M$ by isolation.

For $M$ take off-diagonal means of modulus
less than one in $\gcd(n_i,n_j)^{-1}\Z$.
Use the same rule for $N$, with the parity
condition. The strict bound follows from the
nonzero dimension entries of each orbit sum.
For either matrix $L=M,N$, use $u=(1,1,1)$ or
$(2,1,2)$, respectively, and require
\[
 \sum_j m_j L_{ij}=n_i-4u_i,\qquad
 m_i\left(4u_i^2+\sum_j m_j L_{ij}^2\right)
                                             \le n_i^2 .
\]
The first rule gives the diagonal, and the
second follows by projecting the image of the
orbit sum. This gives $58,23$ matrix pairs
respectively.

The two second indicator evaluations on
$C,C'$ agree. For imaginary characters this
follows by duality. Otherwise $J$ has squared
norm two and the signs give $J(\nu_2)$ even.
A nonzero difference would have modulus at
least $2\sqrt\delta$, contrary to
\eqref{eq:q3diff} at $(0,1)$ since $\delta=f$
and $H_\delta(0,1)=2/\sqrt\delta$.
Thus either insertion from this pair gives
the dimension components $D_i/f$ for the
forgotten class and $2D_i/f$ for the second
indicator class. In \eqref{eq:q4gram} take
all pairs of rows of the two matrices except
those both indexed by the first orbit, using
the extra factor $m_k$ on summand $k$. Indeed
the class from a rational label has constant
entries on $C,C'$, so in the other class
only the sum of these entries matters.
In both lists no value of $\Tr_K D$ works.

\subsection{The remaining pair of eights}

We have $f=8$ throughout.
At $D_3$ the average $B$ has evaluation two,
as does each even rational row. Hence by
\eqref{eq:fourhalf} the pair meets neither
of those rows. It must meet a dimension place
at two. Both places are unramified quadratic.
In fact only one of them can meet the pair:
if both did, the rational eight would have to
form a block without dimension positions,
impossible by the reciprocal sums. Thus
\eqref{eq:qtpglue} applies, contrary to
unramifiedness.

\paragraph{The single nine.}
For $(g,h)=(8,9)$ at $D_5,D_6,D_7$, both
$B$ and the rational eight have evaluation two.
As at $D_3$ they meet different dimension
places at two, since the nine is isolated
and there are precisely two quadratic places.
At the first place \eqref{eq:qtpglue} again
gives maximality of the projection, ramification
and $2v_2(D)-b_0=3$ for the different exponent
$b_0$. At the second let $A$ be the projection,
of index $2^k$ in the local integers. Gluing
to the rational eight gives
\[
                  A/A^\sharp\simeq\Z_2/8\Z_2 .
\]
Taking determinants yields
$2v_2(D)-b_0-2k=3$, so $k=0$. But then the
quotient by the cube of the maximal ideal
has additive exponent four.

At $D_1$ we have
$s=37/72,Q=7/18,R\ge3/8$ by \eqref{eq:qopgain}.
The expectation of $S_3$ at conductor forty
vanishes. Otherwise one of the other modes
has zero expectation by Lemma~\ref{lem:qones3},
giving
\[
  \frac{17}{12}=2s+Q\le
       \frac56\left(\frac2{\sqrt5}+\frac2{\sqrt8}
                   +\frac2{\sqrt{40}}\right)
                -\frac2{3\sqrt8}+10^{-7}<1.363 .
\]
At $(3,3/4)$ the numerators on the mode of
conductor forty at local eigenvalues $1,-1/3$
are $4,1/2$ respectively, since the phase at
three is one. At zero the numerator is at most
one. The affine majorant joining the first two
values gives a bound of $11/8$ at mean zero.
The other two numerators are at most $7/4,2$.
Thus
\[
  4W\ge 3s+\tfrac34 Q+R-\frac7{4\sqrt5}
              -\frac2{\sqrt8}-\frac{11}{8\sqrt{40}}
              -10^{-7}>.50 ,
\]
contrary to \eqref{eq:qrften}.

\paragraph{The twenty.}
Here $K$ has conductor fifteen, $g=8,h=20$.
Put $m=v_2(D)$ and $Z=2^m/D$. As in the
paragraph on conductor fifteen in
Section~\ref{sec:quarticthreeeight}, $Z$ is
a rational unit times a square locally at two,
since $v_5(D)=1$ by \eqref{eq:qt5n}.
All even positions meet the dimension place at
two, so the simultaneous units have residue one
and $Z\equiv1\bmod2$. As there, $v_2(\Tr Z)=2$.
Since $s=23/40$ we obtain $m=5$.

Consider $\beta=5S_5 H$, with squared norm $25$.
This is integral by Lemma~\ref{lem:localcolumns}.
On induction its possible nonzero entries are
$k$ at each dimension label and $5-4k$ at $H$.
Indeed $H$ is fixed by all diagonals, the other
supplementary labels are isolated at five and
the induction sum is fixed. If $k=0$ we would
have $S_5 H=H$, impossible by the pole at five.
The norm then forces $k=1$. The column is
supported at twists of five-power order, and
by the first moment its twist-one part is
\[
                 P+H+Z',\qquad \|Z'\|^2\le4,
\]
where $P$ is the sum of the four dimension
labels and $Z'$ is off induction.

The entry of $VE$ at $H$ is an integer.
Indeed $V_{HC}=V_{HC'}$ is a multiple of
$1/4$ by the two lengths, and $20V_{HC}$ is
even by rotation parity on $\chi_H$. This
integer entry must vanish since the four
dimension entries $1/2$ leave one square, and
the supplementary entries sum to zero.
The vector $VE$ is fixed by the local group at
five, so $\langle\beta,VE\rangle=0$. Its
overlap with $\beta$ is entirely at twist one.
Thus $\langle Z',VE\rangle=-2$, exhausting
the remaining norm and giving
\[
                         VE=(P-Z')/2 .
\]
Let $x=S_{HE}$ and $y=S_{HG}$, using subscripts
linearly for sums. For $J=E,G$,
\[
   \langle Z',SJ\rangle=4S_{HJ}-S_{PJ},\qquad
   S_{EJ}=\langle VE,SJ\rangle=S_{PJ}-2S_{HJ}.
\]
Here use local invariance at five and $S^*V=T^2S$.
Hence $S_{EE}=1-2x$ and $S_{EG}=1/2-2y$.
The induction sum now gives $S_{EG}=x$.
Both $20S_{HC}$ and $20S_{HG}$ are even:
evaluate the two forgotten classes at $H$
and compare with $D/8$ in residue at two.
Since the entries themselves are multiples of
$1/4$, we have $x\in\Z$ and $2y\in\Z$,
contrary to $x=1/2-2y$.

\paragraph{The sixteen.}
At $g=8,h=16$ the conductor sixteen case
is excluded by the trace ratios in
Section~\ref{sec:quarticfour}. Indeed they
give $j=0$ in that calculation and $N_K(D)$
square, whereas $|\delta|gh\disc K$ has odd
dyadic valuation. At conductor fifteen the
four supplementary lines given by $B,J$ and
the two rational rows have norms squared
$4,2,8,16$. Their form is equivalent to four
squares, since $\langle2,2\rangle$ is equivalent
to $\langle1,1\rangle$. As $|\delta|gh$ is
square, Lemma~\ref{lem:qrtrace} and anisotropy
apply exactly as at the end of
Section~\ref{sec:quarticrat}.
This proves Theorem~\ref{thm:quarticonepair}.
\hfill$\square$%

\section{The conductor sixteen and the two equal lengths}
\label{sec:quarticpaircyclic}

\begin{theorem}\label{thm:quarticpaircyclic}
The first line in Theorem~\ref{thm:quarticonepair}
is impossible.
\end{theorem}

Use $f=8$, $g=h=8$ or $9$, with the notation
of that theorem. Thus
\[
    (s,Q)=(1/2,1/2)\quad\text{or}\quad(19/36,5/18)
\]
respectively. Let $x=\sqrt{2+\sqrt2}$,
$z=\sqrt{2-\sqrt2}$, and let $\sigma$ send
$x$ to $z$ and $z$ to $-x$. Use the basis
$1,\sqrt2,x,z$ of Section~\ref{sec:quarticfour}.
Locally at two write $v$ for the valuation
with $v(x)=1$, so $v(2)=4$. Since the different
exponent is eleven,
\begin{equation}\label{eq:qpcdiff}
               v(t)=-12\quad\Longrightarrow\quad
                           \Tr t\notin\Z_2 .
\end{equation}
Indeed the trace on $x^{-11}\mathcal O$ is
integral, but on $x^{-12}\mathcal O$ it is not,
and the index is two. Here $\mathcal O$ denotes
the local integers.

\subsection{The square class}

Put $p=1/D$ and $n=-v_2(s)$, equal to one or
two. By discriminant parity $v_2(N_K D)$ is
even in both cases, using
$v_2(\disc K)=11$ and $|\delta|=8$.
The unit calculation at the end of
Section~\ref{sec:quarticfour} therefore gives
\begin{equation}\label{eq:qpcclass}
 p=2^{-m}r x^j u^2,\qquad
    j=0,2,\quad r\in\Z_2^\times,\qquad
 u=A+B\sqrt2+Cx+Lz\in\mathcal O^\times .
\end{equation}
At $j=2$ one may replace $(2-x)^2$ by $x^2$
since their quotient is the square of a local unit.
In particular $A$ is odd.

Let $\mathcal A$ be the projected order on
the dimension field at two and $\mathcal A^\sharp$
its trace dual for weight $p$. As before,
$\mathcal A^\sharp$ consists of the values of
classes supported on this field alone and is
an ideal of $\mathcal A$. Thus
\[
             t=\sigma(p)/p-1\in\mathcal A^\sharp
\]
by the simultaneous units.

Suppose first $j=2$. Then
\[
 \Tr(x^2u^2)/8\equiv1+C+L\bmod2,
 \qquad
 v(t)=4,\qquad
 v(t-2)=
   \begin{cases}6&C+L\text{ even},\\
                 7&C+L\text{ odd}.
   \end{cases}
\]
For the trace use $x^2=2+\sqrt2$. For the other
two assertions use
$\sigma x/x=\sqrt2-1$ and write
$\sigma u/u=1+b$. Then $v(b)\ge3$ with
equality just when $C+L$ is odd, since
$z-x$ and $z+x$ have valuation three. Expand
$(3-2\sqrt2)(1+b)^2$ modulo $x^7$.

In particular $m\ge n+3$, with equality if and
only if $C+L$ is even. For odd $C+L$ we have
in fact $v(t-2)=7$. Indeed $b^2\equiv x^6\equiv
2\sqrt2\bmod x^8$, using $v(b)=3$ and
$x^2=\sqrt2(1+\sqrt2)$. Thus in
\[
        t-2=-2\sqrt2+(3-2\sqrt2)(b^2+2b)
\]
the term in $2b$ has strictly smallest valuation
after combining the other two. If $m\ge7$,
then $C+L$ is odd and
\[
           v\big(p(t-2)^2t^{m-7}\big)
                     =2-4m+14+4(m-7)=-12 .
\]
Yet the trace is integral at two since $t\in
\mathcal A^\sharp$ and even at $m=7$ the
constant term contributes $4s\in\Z_2$.
This contradicts \eqref{eq:qpcdiff}.

Consider first $n=1$, with $m=4,5,6$.
All four supplementary characters now have
length eight and belong to the same dyadic block.
We claim that the projected order on them is
\begin{equation}\label{eq:qpcorder}
 \{(a+b'\sqrt{\delta/4},a+2c,a+2d):
                   a,b',c,d\in\Z_2\}.
\end{equation}
To see surjectivity use the rows $B_0,J,G_0,H_0$
where $B_0$ denotes the average of the conjugate
pair and $G_0,H_0$ the two rational characters.
The three rows $B_0,G_0,H_0$ agree modulo two.
The four signs of $B_0$ occur also in the other
two rows, up to sign changes, and each of those
has a further entry of absolute value two.
These last entries must be on distinct columns
by column orthogonality and nonvanishing of
the dimension row. On the four sign positions
the three rows are orthogonal. No two of
these four columns agree, since three
orthogonal sign rows of length four complete
to a Hadamard matrix. The two positions of
$J$ have identical columns on all three rows,
since $J$ is a difference of two coordinates
by positivity of the dimension row.
They must therefore lie outside the six
positions just described. In particular
$B_0,J,(G_0-B_0)/2,(H_0-B_0)/2$ are independent
modulo two, proving \eqref{eq:qpcorder}.

The trace dual of the supplementary projection
has index $2^{3+3+3-4}=2^5$ in that projection:
each of the three maximal factors contributes
three to the exponent, and the projection
has index four. The quotient on the dimension
side has the same size by the fiber product.
Writing $i=\log_2[\mathcal O:\mathcal A]$ gives
\[
                     5=4m-2-11-2i .
\]
Thus $m=4$ is impossible and $m=5$ gives $i=1$.
In this case there is $a\in\mathcal A$ with
$v(a)=2$. Indeed the projection has index two,
so it contains $2\mathcal O$, and a uniformizer
would generate the whole ring. Thus it is
$\Z_2+x^2\mathcal O$. But $at\in\mathcal A^\sharp$
and $v(pat)=-12$, again impossible.

At $m=6$ we have $i=3$, and $\mathcal A$
contains an element of valuation six. Indeed
one can take a power of any element of valuation
one, two or three. If none exists, then
$\mathcal A\subseteq\Z_2+x^4\mathcal O$ and
equality holds by the index. Multiplication
by $pt$ again gives valuation $-12$.

\subsection{The two nines at the second square class}

Take $n=2$, still with $j=2$. Thus $m=5,6$.
Put
\[
       k=64(S_2)_{P_0,P_0}=a+b\sqrt2+cx+ez .
\]
This is integral by Lemma~\ref{lem:localcolumns}.
The first column on the four dimension positions
is given by its conjugates divided by $64$.
Consequently on the two faithful Fourier lines
the entries of the local compression from one
line to the other are
\[
     (cx+ez\pm i(cz-ex))/32,\qquad
       \text{of modulus }\sqrt{c^2+e^2}/16\le1/4 .
\]
Use the local projection bound at conductor
sixteen and $x^2+z^2=4$.

We claim that $c^2+e^2\le8$. As in \eqref{eq:qtpj}
take an indicator with index one on the dyadic
part and zero on the odd part. Its evaluations
at the pair are one and its dimension is
$k/(64p)$. Subtract one and project away the
nines by the local block idempotents. This gives
$k/(64p)-1\in\mathcal A^\sharp$ after extension
of coefficients. Every element of this ideal
before extension has valuation at least four.
Indeed it cannot be a unit by the common block
with the pair, and at valuation one, two or three
a power has valuation six. Multiplying it by
$pt^{m-5}$ would give valuation $-12$.
Consequently
\[
                 v(k-64p)\ge v(64p)+4=30-4m .
\]

Consider the part in $\Q_2 x+\Q_2 z$, which
has odd valuation when nonzero, so satisfies
the same lower bound on the difference.
For $64p$ this part is
$2^{7-m}r x^2(A+B\sqrt2)(Cx+Lz)$.
At $m=5$ its valuation is at least eleven,
so $v(cx+ez)\ge10$, forcing $c=e=0$ by the
size bound. At $m=6$ its valuation is seven,
since $C+L$ is odd. Thus $v(cx+ez)\ge6$,
giving $2\mid e$ and $4\mid c-e$ by
$z=x(\sqrt2-1)$. The only remaining possibility
above eight squares would be one coefficient
$\pm4$ and the other zero.

In that case the local entry of modulus $1/4$
attains the operator norm bound. Hence the
compressed local image lies on the opposite
Fourier line. The entry for the full $S$ is
a real multiple of that local entry, since the
odd local product has self-adjoint compression
on the trivial upper triangular type.
Applying the same Fourier formula to $p$, its
coefficients of $x,z$ are therefore proportional
to $c,e$. But then the corresponding part of
$64p$, if nonzero, would have valuation one
modulo four instead of seven. This proves
the claim.

As at the end of Section~\ref{sec:quarticfour},
the first column of $9S_3$ on the dimension
positions has the form $(a',b',c',b')$,
all entries one modulo three, of sum seven.
Thus $b'=1$ since $(7-4b')/9\in[-1/3,1]$.
If $(a'-c')/9\le1/3$, \eqref{eq:q4local} gives
\[
       4/3=2s+Q\le(2/3)(1+1/\sqrt2)+10^{-7},
\]
impossible. Otherwise $(a'-c')/9=1$ and
the faithful vectors are fixed by the local
group at three.

Take $k=\pm3$ in Lemma~\ref{lem:thirdparts}
so that $R_k\ge s+2/9$ by \eqref{eq:qstar9},
where $R_k,W_k$ use $U_k$ in place of $U$.
The length-four row averaging the pair gives
$W_k\le1/10+10^{-40}$ as in \eqref{eq:qrften},
since the integer traces are still bounded
above by the dimensions of the rotation spaces.
On a faithful Fourier line of character $\eta$,
the entry of $3S+V+U_k$ to the opposite line is
therefore that of
\[
           (3+\eta(3))M_2 C_*+N_2 C_* ,
\]
where $M_2,N_2$ denote the local compressions
of $S_2,V_2$ and $C_*$ the common compression
at primes at least five. Here $\eta(3)=\pm i$
by Bruhat and $-1/5\le C_*\le1$ by
\eqref{li:trivial}. Replacing $C_*$ in the
first term by $C_*-2I/5$ gives operator norm
at most
\[
        \max\{3\sqrt{10}/20,1/2\}=1/2
\]
by the disjoint local supports at two
(Lemma~\ref{li:shell}).
The subtracted term costs at most
$(2/5)\sqrt{10}\sqrt8/16=\sqrt5/10$
on the specified entry.

At conductor eight the bound of
Lemma~\ref{lem:thirdparts} is still $2/\sqrt8$
since $\eta_8(3)=-1$. Inverting at zero gives
\[
  47/18\le3s+Q+R_k
      \le .4+2/\sqrt8+1+\sqrt5/5+10^{-7}<2.555 .
\]
This completes the exclusion at $j=2$.

\subsection{The faithful modes}

We are left with $j=0$. As $v_2(\Tr u^2)=2$
we have $m=n+2$. Write
\[
     k=16(S_2)_{P_0,P_0}=a+b\sqrt2+cx+ez .
\]
This is integral by Lemma~\ref{lem:localcolumns}
and $m\le4$. Its four conjugates give the
first column on the dimension positions,
scaled by sixteen, since the field is dyadic.
The other columns are translates indexed by
the product in the Galois group. Thus the
absolute values of the local Fourier entries,
from a mode to its inverse, are
\[
       \frac{\sqrt2\,|b|}4,\qquad
       \frac{\sqrt{c^2+e^2}}4
\]
at the quadratic and faithful modes respectively.
By the local compression bounds these are at
most $1/\sqrt8$ and $1/4$.

At $n=1$ all coefficients of $k$ are even
since $m=3$, so all these entries vanish.
At $n=2$ we claim that $c+e$ is even.
As in \eqref{eq:qtpj} take an indicator with
index one on the dyadic part and zero on the
odd part. At $C,C'$ its evaluations are one.
At the dimension character the value is
$k/(16p)$. Indeed the odd diagonal at $-1$
fixes the relevant labels. Subtract one and
project away the nines by the local block
idempotents, since these two rational rows
are isolated at two. Thus
\[
         k/(16p)-1\in\mathcal A^\sharp
\]
after extension of coefficients. Before scalar
extension every element of $\mathcal A^\sharp$
has valuation at least three. It cannot be a
unit by the common block with the pair, and
a class of valuation one or two could be
raised to a power of valuation four, impossible
by \eqref{eq:qpcdiff} since $v(p)=-16$.
Hence $k\equiv16p\bmod x^3$. Since $16p$
is a rational unit times a square and
$z\equiv x\bmod x^2$, this gives $c+e$ even.
The bound $c^2+e^2\le1$ proves the vanishing
at both faithful modes.

For any mode $\eta$ of conductor $d$ with
this vanishing,
\begin{equation}\label{eq:qpcmode}
       |\widehat p_\eta|+|\widehat y_\eta|/3
                                  \le2/(3\sqrt d).
\end{equation}
Use the proof for conductor eight at the end
of Section~\ref{sec:quartictwopairs}, since
every odd type is trivial. On a faithful mode
subtract the same $1/3$ in the matrix entry
between conjugate lines. For squared projections
$h,h'$ of the two unit vectors onto the part
through local level $d$, the two estimates are
$2\sqrt{hh'}/(3\sqrt d)$ for $S$ and
$2\sqrt{(1-h)(1-h')}/\sqrt d$ for $V$. Apply
Cauchy--Schwarz to get \eqref{eq:qpcmode}.

At $n=2$ the remaining quadratic mode satisfies
\eqref{eq:qpcmode} as well. Indeed the two nines
give the local expectation $1/3$ at three as
in Section~\ref{sec:quarticfour}. Explicitly,
$9p\equiv1$ at three by \eqref{eq:qt5n} and
the first column of $9S_3$ on the dimension
positions is $(a',b',c',b')$, with sum seven
and all entries one modulo three. Then
$(7-4b')/9\in[-1/3,1]$ gives $b'=1$.
Thus \eqref{eq:q4local} gives the factor $2/3$
on the bound for $|\widehat p_\eta|+
|\widehat y_\eta|/2$. This proves the claim.

Finally inversion at zero yields
\[
   s+Q/3\le \frac23\left(\frac1{\sqrt8}
                              +\frac24\right)+10^{-40}
               <.570 ,
\]
contradicting both pairs of values of $s,Q$.
This proves Theorem~\ref{thm:quarticpaircyclic}.
\hfill$\square$%

\section{The last rational supplementary codegrees}
\label{sec:quarticrationalend}

\begin{theorem}\label{thm:quarticrationalend}
In the simple commutative spherical case of
quartic degree and even norm, two of the
supplementary formal codegrees are distinct
quadratic conjugates.
\end{theorem}

Take a positive conjugate. Suppose all four
supplementary lengths are rational. By
Theorems~\ref{thm:quarticonepair}
and~\ref{thm:quarticpaircyclic} the labels are
$C,C',G,H$ of lengths $8,8,8,16$ and second
evaluations $2,2,0,4$. For the individual
evaluations on $C,C'$ use the argument after
the matrices in Section~\ref{sec:quarticonepair}.
Write $\chi_C=B+\pi J$, $\pi^2=\delta/4=\pm2$,
and use $G,H$ also for the two rational rows.
All four labels meet the unique dimension place
at two. In particular $B,G,H$ agree modulo two.
By odd isolation
\[
                 s=R=9/16,\qquad Q=1/4.
\]
We give the short finite calculations in
\rankfile{checks/quarticrationalend.py}{\nolinkurl{checks/quarticrationalend.py}}.

\subsection{The cyclic field}

Suppose the conductor is twenty. The unit
calculation at the end of
Section~\ref{sec:quarticconjugate} applies, since
$|\delta|gh$ is square and the norm valuation at
five is odd. Thus $Z=2^{v_2(D)}/D$ is a unit at
two, $v_2(D)$ is integral and
\[
                 N_K Z\equiv5\bmod8,\qquad
                   \Tr Z\not\equiv0\bmod8 .
\]
For the norm use the discriminant of $K$ up
to squares. But the length sixteen gives
$\Tr(\sigma Z/Z)\equiv4\bmod16$ for every
$\sigma$, as in \eqref{eq:qcfsixteen}.
In the power basis of that section take the
four coefficients of $Z$ modulo eight. The
norm and trace conditions leave $1088$ choices.
For none of them do the three traces
\[
              \Tr\left(\sigma Z\prod_{g\ne1}gZ\right)
                       \quad(\sigma\ne1)
\]
all equal four modulo sixteen. This suffices
since the traces of integers are even.

\subsection{A bound on the second indicator away from the vacuum}

It remains to treat the three biquadratic fields.
Let $r=8$ or $6$ be the number of self-duals
according as $\delta=8$ or $-8$. As in
Section~\ref{sec:octenergy} use
\[
     E_*=\sum_{i\ne0}\frac{y_i^2}{p_i}
          =r-2-\left(\sum_X\nu_2(X)d_X/\sqrt D\right)^2 .
\]
Here $i$ indexes the dimension orbit and the
subtraction of two accounts for the four
supplementary evaluations. We claim
\begin{equation}\label{eq:qreenergy}
     .0788<W\le.1+10^{-40},\qquad
              E_*<\min(.228,.04+2W).
\end{equation}
The upper bound on $W$ is \eqref{eq:qrften}
applied to $B$.

For the other bounds put
$z=p\sum_X d_X\Re\nu_3(X)$, so $z_0=W$ and
$\Tr z=R$. At each of the three nontrivial
modes of conductor $d$ write
$(a,b,c)=(\widehat p,\widehat y,\widehat z)$.
By the joint estimate in
Section~\ref{sec:octthird}, the triple
$6\sqrt d\,(a,b,c)$ is in the convex hull of
the following three points and their negatives.
\[
\begin{array}{c|rrr}
 d&\multicolumn{3}{c}{\text{vertices up to sign}}\\\hline
 5 &(6,-6,-6)&(-2,2,-6)&(-3,-6,3)\\
 8 &(6,0,-6)&(-2,0,-6)&(0,12,0)\\
 12,24 &(6,0,0)&(0,12,0)&(0,0,9)\\
 21 &(6,-6,0)&(-3,-6,0)&(0,0,9)\\
 28,40 &(6,0,6)&(-2,0,6)&(0,12,0)
\end{array}
\]
Indeed the maximum of a linear functional on
these six points is $6J_\eta$ there, as follows
by substitution. In particular at $3\mid d$
one uses the improved bound $3/2$ from that
section.

Use the outer polytopes obtained by replacing
$1/\sqrt d$ by
$(1+\lfloor10^9/\sqrt d\rfloor)10^{-9}$.
Impose
\[
     \sum a=-s,\qquad\sum b=-Q,\qquad
          W=(s+\sum c)/4\le.10000001 .
\]
For $i$ fixing the corresponding quadratic
subfield use $p_i=(s+a)/2$, $y_i=(Q+b)/2$.
The errors in these conventions are negligible.
Indeed translate each $a,b$ by $-4p_0/3,-4y_0/3$
respectively, changing each coordinate by less
than $10^{-98}$. The extra radius from rounding
exceeds $10^{-24}$, by squaring and using the
displayed vertices. The error in each $p_i,y_i$
is less than $10^{-97}$.

Take six nonnegative weights per mode of sum
one. At a vertex of this system choose five
basic columns, or six with the bound on $W$
active, and solve the linear equations. The
second column counts distinct images of the
feasible basic solutions in the nine coordinates.
The last three columns give outward bounds
scaled by $10^5$.
\[
\begin{array}{c|r|rrr}
 &\#&\min W&\max E_*&\max(E_*-2W)\\\hline
 (5,8,40)&32&7882&20316&714\\
 (8,12,24)&23&8105&22725&3892\\
 (12,21,28)&52&9023&17712&-1541
\end{array}
\]
All $p_i$ in the calculation exceed $.13$.
As $y^2/p$ is convex for $p>0$, the vertex
bounds suffice, proving \eqref{eq:qreenergy}.

\subsection{The seven coordinates}

By the argument of Lemma~\ref{lem:q3gap} with
$B$ there equal to $10^{-8}\sqrt D$ and threshold
$100\sqrt B$, every nonunit has
\[
             d_X^2/D\ge W-10^{-40}.
\]
All nonzero second signs off the unit are the
same. Otherwise the absolute value of the signed
sum in $E_*$ is at most
$\sqrt{(r-2)(1-.0788)}-\sqrt{.0788}+10^{-30}$
(using $W>.0788$ with the margin just proved),
contrary to \eqref{eq:qreenergy}.

The row $J$ has squared norm two and is a
difference of two coordinates, by positivity.
In the imaginary case these are precisely the
two non-self-duals. Put them first and change
the signs of the self-dual columns off the unit
by their second indicators. On the dual pair
we can change both signs together, interchanging
the names of the conjugate rows if necessary.
We list the tails of $B,G,H$, suppressing
commas and writing $\bar n$ for $-n$.
\[
\begin{array}{r|ccc}
 \delta&B&G&H\\\hline
 8&00\bar10011&00\bar102\bar1\bar1&221\bar20\bar11\\
 8&00\bar10011&001\bar20\bar11&22\bar102\bar1\bar1\\
 8&00\bar10011&001\bar20\bar11&2210\bar21\bar1\\\hline
 -8&\bar1\bar100001&11\bar20001&112\bar2021\\
 -8&00\bar10011&00\bar102\bar1\bar1&22120\bar11\\
 -8&00\bar10011&001\bar20\bar11&221021\bar1\\
 -8&00\bar10011&001\bar20\bar11&22120\bar11
\end{array}
\]
For verification take seven entries of total
squared length $3,7,15$, with first two equal
and sum on the self-dual positions $1,-1,3$,
respectively. Use dot products $-1$ between
tails, equal parities in each column and
lexicographic order on the last five columns.
In the imaginary case take the first entry
of $H$ nonnegative.

Multiply the dimension tail by the same signs,
divide by $\sqrt D$ and project to the common
kernel of the four tails including $J$. Normalize
to length one. This changes the entries by less
than $10^{-90}$ by orthogonality, since the
omitted entry was $1/\sqrt D$ and the Gram
matrix of the four tails is fixed. Negate the
whole vector if needed. Thus the self-dual
positions are positive and every entry has
absolute value at least $u=\sqrt{W-10^{-30}}$.

For the three real lines of the table the
fourth, third and fifth entries respectively
are at least $3u$ by the equations of the
kernel, giving squared norm at least $15u^2$.
In the first imaginary line the last entry
is at least $2u$ by $B$, and the fourth is
at least $3u$ by $H$ and $G$. In the second
imaginary line both the third and the fifth
are at least $2u$. Even $13u^2$ exceeds one.

In the third imaginary line project the vector
$(0,0,1,1,1,1,1)$ and the sixth coordinate
vector to the same kernel. The squared norms
are $35/9,1/2$ and the inner product is $1/3$,
by direct multiplication. Hence the signed
sum in $E_*$ has modulus at most
\[
         2u/3+\sqrt{(11/3)(1-2u^2)}+10^{-80}.
\]
Indeed apply Cauchy--Schwarz perpendicular to
the second projection and use that this expression
decreases for a sixth coordinate at least $u$.
But
\[
     4-\left(2\sqrt w/3+
              \sqrt{(11/3)(1-2w)}\right)^2>.05+2w
                \qquad(.0788\le w\le.101)
\]
by squaring or differentiation. This contradicts
\eqref{eq:qreenergy}. The last line therefore
holds. In particular in the original basis
\begin{equation}\label{eq:qrepar}
                      J\equiv(G-H)/2\pmod2 .
\end{equation}

\subsection{Two matrices of orbit means}

Use the matrices $M,N$ of
Section~\ref{sec:quarticonepair}, with lengths
$n=(8,8,16)$, multiplicities $m=(2,1,1)$ and
second evaluations $(2,0,4)$. Use the row sums,
norm bounds and grids there. For $N$ each
off-diagonal has an endpoint of nonzero
evaluation, so the strict bounds apply.
For all $i,j,k$ use
\[
 M_{ik}\equiv M_{jk}\bmod2,\qquad
 \frac{n_i}{m_i}M_{ik}+\frac{n_j}{m_j}M_{jk}
               \equiv2(N_{ik}-N_{jk})\bmod8 .
\]
As in Section~\ref{sec:quarticfour} this uses
the integral half-differences of $B,G,H$, whose
squares as individual classes are $n_i/m_i$
times themselves. Applying the simultaneous
trace test of Section~\ref{sec:quarticonepair}
leaves eighteen pairs. Requiring both forms
$I+V\pm2S$ nonnegative on the orbit sums leaves
just
\begin{equation}\label{eq:qreMN}
    M=\begin{pmatrix}2&0&0\\0&0&4\\0&8&4\end{pmatrix},
    \qquad
    N=\begin{pmatrix}0&0&0\\0&8&0\\0&0&0\end{pmatrix}.
\end{equation}
In the basis of orbit averages the three
matrices to use are
$\operatorname{diag}(1/m_i),(N_{ij}/n_i)$
and $(M_{ij}/n_i)$, respectively.

The columns $SG,SH$ have twist orders dividing
four. Indeed $VG=G$ by \eqref{eq:qreMN}, so
$T^2SG=SG$. Also $I+V-2S$ has value zero on
the label vector $G+2H$. On its $S$-image
the rational average of $1+\Re T^2-2\Re T$
is strictly positive at every dyadic order
greater than four and nonnegative everywhere
on dyadic twists. All twists here are dyadic
by isolation. This proves the assertion.

\subsection{A difference supported at primitive sixteenth roots}

For this paragraph let $v=(C-C')/\sqrt2$
be a unit label vector. Write
\[
   8S_{CC}=2+a\pi,\qquad 8V_{CC}=b\pi ,
                                      \qquad a,b\in\Z .
\]
The constant terms follow from \eqref{eq:qreMN},
and the entries in the other row are their
conjugates by evaluation. By
Lemma~\ref{li:shell} on $v$, of conductor eight,
\[
               |a|\le1,\qquad |b|\le2 ,
\]
since the diagonal coefficients of $S,V$ on
this line are $a\pi/4,b\pi/4$.

Identify integral rows with classes by their
coefficients in the based ring. Write $F(L)$
and $\nu_2^L$ for the forgotten class and the
second indicator with insertion $L$, respectively.
The two identities
\[
 F(C)-F(G)=(B-H)/2\ \pm aJ/2,\qquad
            \nu_2^C-\nu_2^H=\pm bJ/2
\]
follow by evaluation on all eight characters.
Indeed the differences vanish on the dimension
orbit since the lengths in the first comparison
are equal, and the second evaluations divided
by lengths in the second comparison are equal.
On the supplementary orbit use \eqref{eq:qreMN}
and $\chi_C(J)=2\pi$, with the ordering of the
pair determining the sign. Thus $a,b$ are even
and $a=0$.

In fact $|b|=2$. We have
\[
        \nu_2^G=G,\qquad \nu_2^H=4F(H)-2G-H
\]
by the same evaluations. These classes agree
modulo two. If $b=0$, second rotation parity
on a simple $X$ with $J(X)=1$ would give
\[
  0\equiv\tau(X^2(F(C)-F(G)))
       =\frac{B(X)^2-2J(X)^2-H(X)^2}{2}
                                     \pmod2 .
\]
This is impossible since $B(X),H(X)$ have
the same parity.

Now $|\langle v,Vv\rangle|=1/\sqrt2$. The
odd local groups fix $v$. At two we have
equality in Lemma~\ref{li:shell}, so $v$
is on $E_4-E_3$, in the notation there.
Consequently $Sv$ is supported on primitive
sixteenth roots. Indeed level sixteen gives
$T^{16}Sv=Sv$, and the lower unipotent average
in \eqref{li:levels} gives zero projection
onto $T^8=1$ after applying $S$.

At a label $Y$ in this support we have
$G(FY)=H(FY)=0$ by the two columns above, and
thus $J(FY)$ is even by \eqref{eq:qrepar}.
Since
\[
       (Sv)_Y=\frac{\pi}{4\sqrt2}J(FY),
\]
at most four labels occur. But the mean of
$T^2$ on $Sv$ is purely imaginary of absolute
value $1/\sqrt2$, since $S^2v=-v$. The squares
of primitive sixteenth roots have imaginary
parts $\pm1/\sqrt2$. Thus exactly two distinct
squares occur with equal weights. For each
square the two opposite roots occur equally,
since the first moment is zero by $a=0$ and
$STS=T^{-1}ST^{-1}$. Hence each of four
distinct twists has a single label.

Finally the vacuum entries of $ST^jSv$ vanish
for $j=0,1,2,3$. This follows from duality,
the equal lengths, the equal second evaluations
and odd isolation, respectively. For $j=3$
use the unit Bruhat formula away from three
and the invariance at three of the two labels,
as in Proposition~\ref{li:rotation}. Inverting the four
moments at the four distinct twists gives
$S_{0Y}(Sv)_Y=0$ for each of the four labels,
contrary to positivity. This proves
Theorem~\ref{thm:quarticrationalend}.
\hfill$\square$%

\rankchapter{quartictwenty}{Quartic character orbits and unitary constructions}{%
We compare the local columns for the remaining quartic orbits.
The constructions include a ring of maximum multiplicity $15$
and a Morita dual containing a Fibonacci object.}
\section{Local columns at four and twenty}
\label{sec:quartictwenty}

\begin{theorem}\label{thm:quartictwenty}
Under the hypotheses of Theorem~\ref{thm:quarticrepeat},
if four occurs, the other rational supplementary
codegree cannot be twenty.
\end{theorem}

By Theorem~\ref{thm:quarticconjugate} the four
supplementary labels are $A,H,C_+,C_-$ with
codegrees $4,h,F_+,F_-$ where $F_\pm$ are
distinct quadratic conjugates. Write $P$ for
the sum of the four dimension labels. Use
$S_l,T_l$ for the local Weyl and twist matrices
at a prime $l$. In each column below the
subscript $+$ denotes restriction to twist one,
with zeros elsewhere.

\begin{lemma}\label{lem:qtwocol}
Suppose $v_2(h)=2$. Write the entries of
$\beta=4S_2A=4SA$ on induction as
\[
              (1,1,1,1;\ a,b,r,r).
\]
Then $(a,b,r)\ne(1,1,-1)$.
If $(a,b,r)=(0,0,0)$, the entries of
$\eta=4S_2H$ on induction have the form
\[
             (y,y,y,y;\ 0,d,j,j),
       \qquad (y,d,j)=(1,0,0),(0,2,1),(0,0,2).
\]
In the latter two cases $P+A$ is fixed by
the local group at two.
\end{lemma}
\begin{proof}
Both columns are integral by Lemma~\ref{lem:localcolumns}
and constant on each character orbit by the
diagonal action. They are supported at twists
of two-power order since the two labels are
fixed by the odd upper unipotents. The $A$
entry of $\eta$ is $b$ by symmetry. The
induction sum is fixed and the first twist
moment on these two columns, by the local
modular relation, is
$4\left(\begin{smallmatrix}a&b\\b&d\end{smallmatrix}\right)$.
Taking real parts and using $-1$ as a lower
bound away from twist one gives
\[
  4y+b+d+2j=4,\quad
 \begin{pmatrix}
   4+2a-a^2-b^2-2r^2 & 2b-4y-ab-bd-2rj\\
   2b-4y-ab-bd-2rj & 8+2d-4y^2-b^2-d^2-2j^2
 \end{pmatrix}\succeq0 .
\]
Here we kept just the induction contribution
to the Gram matrix at twist one. We can omit
$d=4$, since $S_2 H=H$ would imply $SH$ integral
at two, contrary to its vacuum entry.
Substitution of $d=4-4y-b-2j$ in the two
diagonals and determinant, with $|y|\le2$
and $|j|\le2$ by the norm, gives the displayed
triples for $(0,0,0)$. For $(1,1,-1)$ it gives
$(0,3,0),(0,1,1)$.

The sum of $\eta$ on the dyadic block of $H$
must be four by Theorem~\ref{li:invariance}.
In the last two triples this requires $A$ in
the same block, since all entries are nonnegative.
But then $\beta\equiv\eta\bmod2$. Indeed the
two rational characters have equal reductions
on all forgotten objects. Apply the inverse of
the odd Weyl product, integral at two by
Theorem~\ref{thm:localintegral}, and use that
$h/4$ is odd. The dimension entries disagree.

In the case $(0,0,0)$ with $y=0$ both $C$'s
belong to the block of $H$ by the same sum.
The congruence excludes $A$ from that block.
The sum of $\beta$ on its own block requires
all four dimension labels. This gives the
asserted fixed vector.
\end{proof}

\begin{lemma}\label{lem:qfivecol}
If $v_5(h)=1$, then
\[
    \beta_+=P+Z,\qquad (5S_5H)_+=P+H-Z,
           \qquad \|Z\|^2=4
\]
for $Z$ off induction. Moreover $T^2\beta=\beta$.
\end{lemma}
\begin{proof}
Write $\gamma=5S_5H$. As above this column is
integral and constant on each character orbit.
It has support at twists of five-power order,
and its entry at $A$ is zero by isolation of
$A$ at five. Write the other entries on
induction as $k$ on each dimension label,
$e$ at $H$ and $j$ at both $C$'s. Then
\[
       4k+e+2j=5,\qquad
       4k^2+e^2+2j^2\le\|\gamma_+\|^2\le5+4e .
\]
For the last inequality average the first
local twist moment over the rational Galois
group. As before $e=5$ is impossible.
Completing squares or substituting for $e$
leaves
\[
        (k,e,j)=(0,3,1),(0,1,2),(1,3,-1),(1,1,0).
\]
At $k=0$ both $C$'s must belong to the block
of $H$ at five by the block sum. Since $v_5(h)=1$,
they account for the unique other local factor
of this block by Proposition~\ref{li:conductor}. This would
leave a pure dimension block, contrary to
Lemma~\ref{lem:pureprime}.

For $\beta$ the argument of
Section~\ref{sec:quarticfour} still gives
\[
   a+b+2r=0,\qquad
   4+a^2+b^2+2r^2\le\|\beta_+\|^2\le8+2a,\qquad
                         0\le a\le2 .
\]
Indeed at $a=-1$ the extra one would have
to be at $H$, and the same pairing with
$SP$ gives $s=3/4-1/h$, impossible.
The two columns overlap only at twist one and
\[
        \langle\gamma,\beta\rangle=5b
\]
since $\beta$ is fixed at five. At $e=3$
there are no further entries of $\gamma$ at
one, giving $5b=4+3b-2r$. Thus $b=4+a$,
impossible. At $e=1$ Cauchy--Schwarz off
induction gives
\[
      16(b-1)^2\le4(4+2a-a^2-b^2-2r^2).
\]
This leaves $(a,b,r)=(0,0,0),(1,1,-1)$.
In the latter case $4\mid h$ since $hS_{HA}$
is integral, and the odd entry $a$ precludes $8\mid h$
by the residue comparison at $A$ in
Section~\ref{sec:quarticfour}. This contradicts
Lemma~\ref{lem:qtwocol}. In the former we have
equality with opposite vectors off induction,
as claimed. Equality in the first moment for
$\beta$ requires twist $-1$ on the rest of
its support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quartictwenty}]
Suppose $h=20$. The label $H$ is fixed at all
primes other than two and five. Thus on the
induction positions
\[
         5SH=S_2(P+H-Z)
             =2S_2P+S_2H-S_2\beta_+ .
\]
Here $S_2$ preserves the local twist spaces at
five. Moreover
\[
           S_2\beta_+=2A+T_2\beta/2
\]
by $\beta_+=(\beta+T_2\beta)/2$ and the local
modular relation. Evaluating at the vacuum now gives
\[
                  (S_2P)_0=(3-y)/8 .
\]
For $y=0$, $S_2P=P+A-\beta/4$ by
Lemma~\ref{lem:qtwocol}, giving $3/4$ instead.
For $y=1$ the Gram bound in the same lemma
is an equality on $A+H$. Thus $S_2(A+H)$
has part $P/2$ at twist one and the rest at
$-1$. Applying $S_2$ to
$P=(1+T_2)S_2(A+H)$ gives
\[
                S_2P=A+H+T_2 S_2(A+H),
\]
whose vacuum entry is $1/2$, again impossible.
\end{proof}
\section{A four and an odd square times four}
\label{sec:quarticsquarefour}

\begin{theorem}\label{thm:quarticsquarefour}
Retain $A,H,C_\pm$ of Section~\ref{sec:quartictwenty}.
Suppose that two has only one place in $K$.
For $h=36$ the second evaluation
$c=\chi_H(\nu_2)$ is at most four, and for
$h=100$ it is at most twenty.
\end{theorem}

\begin{proof}
Write $h=4l^2$, $l=3$ or $5$. All four
dimension positions meet $A$ at two since one
does. Also $C_+,C_-$ have equal reduction if
either meets a rational character: the two
are locally conjugate, and a rational residue
is fixed. Put $w=C_++C_-$. Use the columns
$\beta,\eta$ and entries $a,b,r,y,d,j$ of
Lemma~\ref{lem:qtwocol}.

If $H$ is outside the block of $A$ then it
must meet both $C$'s, since the reciprocal of
$h$ is nonintegral at two. The block sum for
$\beta$ gives $a=0$. Thus $b=r=0$ by the
first moment and $b+2r=0$. We have $y=0$
by the sum of $\eta$ on $P+A$. In this case
$VA=A$. Indeed $V_2=S_2T_2^2S_2$ fixes $P+A$
and $V_2A=VA$ has zero entries at the dimension
positions. Thus its $A$ entry is one.
In particular $V_2P=P$.

If $H$ meets $A$, substitute
$y\equiv1,\ d\equiv b,\ j\equiv r\bmod2$
in the Gram bound of Lemma~\ref{lem:qtwocol}.
With $0\le a\le2$, $a+b+2r=0$, it gives
\[
       r=j=0,\qquad b=-a,\qquad y=1,\quad d=a .
\]
Indeed $4+a^2+b^2+2r^2\le8+2a$ leaves
$r=0,-1$, and one can again use $|y|,|j|\le2$.
There is equality on $A+H$, giving
$V_2(A+H)=A+H$ and
$S_2P=A+H+T_2 S_2(A+H)$ as in the preceding
section. In particular $V_2P=P$ here too,
since $S_2P$ is supported at $1,-1$.
In both cases we have
\begin{equation}\label{eq:qsfP}
         (S_2P)_0=(3-y)/4,\qquad (S_2 w)_0=0 ,
\end{equation}
the second identity following from the fixed
induction sum.

\paragraph{The odd prime.}
Write $\gamma=l^2 S_lH$. This integral column
has entries $k=c/4$ on the dimension labels.
Indeed we can drop $V_2$ in the pairing of
$VH$ with $P$, and use Bruhat at the odd primes
as in Section~\ref{sec:quarticdyadic}. The
label $H$ is isolated away from $2,l$. In
particular $c$ is divisible by four.
Write $e$ for the entry of $\gamma$ at $H$
and $i$ for its entry at either $C$; its $A$
entry is zero. We have
\[
  4k+e+2i=l^2,\qquad
   \|\gamma_+\|^2\le l^3+l(l-1)e
\]
by the first moment. Suppose $k\ge2$ at three
or $k\ge6$ at five. The overlap of $\gamma$
with $\beta$ is $-l^2a$, of which $4k-ae$
is on induction. Thus
\[
 (4k+a(l^2-e))^2
 \le(4+2a-2a^2)\big(l^3+l(l-1)e-4k^2-e^2-2i^2\big).
\]
In particular
$8k^2\le l^3+l^2(l-1)^2/4$, impossible at
five. At three we have $k=2$ and
$(e-3)^2+2i^2\le4$, $e+2i=1$.
Thus $(e,i)=(1,0),(3,-1)$ and $a=0$.

\paragraph{The last two squares.}
The part $Z$ of $\beta_+$ outside induction
has integral squared norm at most four. The
overlap just calculated gives
$8^2\le18\|Z\|^2$, so $\|Z\|^2=4$ and
$\beta_+=P+Z$. Hence
\[
  \gamma_+=2P-2Z+eH+iw+Y,\qquad
           \|Y\|^2\le
              \begin{cases}0&e=1,\\2&e=3.\end{cases}
\]
Here we subtracted the orthogonal projection
on $Z$. As in Section~\ref{sec:quartictwenty},
$S_2\beta_+=2A+T_2\beta/2$. Take the vacuum
entry of $S_2\gamma=9SH$ using
\eqref{eq:qsfP}. This gives
\[
        \frac14=4\frac{3-y}4-1+\frac{ey}4+(S_2Y)_0.
\]
For $y=0$ the required correction has modulus
$7/4$, and for $y=1$ it has modulus one or
$3/2$ respectively. All exceed the bounds
on $\|Y\|$.
\end{proof}

\section{A four and a large quadratic codegree}
\label{sec:quarticlarger}

\begin{theorem}\label{thm:quarticlarger}
In the notation of Section~\ref{sec:quartictwenty},
suppose $F_+>F_-$ and $F_+\ge10^6$. Write $d$
for the discriminant of the field of the pair
and $c=\chi_H(\nu_2)$. The only possibilities are
\[
\begin{array}{c|r|rr}
 \text{conductors of } K & d & h&c\\\hline
 (5,8,40) & 8 & 8 &2\\
 (5,15,15)&5 &9&1
\end{array}
\]
\end{theorem}

One difficulty in this range is that we have no
a priori separation of $F_+$ from $\sqrt D$.
We will use only the first two rotations. In the
last test, projection on a vector obtained from
the four doubles the weight of the dimension
entries in three matrix inequalities.

\subsection{Two variables for a conjugate pair}

Put $w=C_++C_-$ and
\[
 z=\sum_\pm 1/F_\pm,\quad
 b=\sum_\pm z_\pm,\quad z_\pm=\chi_\pm(\nu_2)/F_\pm,
 \qquad s=\tfrac34-1/h-z,\quad Q=1-c/h-b.
\]
Here $b$ denotes an indicator sum and we write
$a=4S_{AA}$ as before. We have
$0<z\le1/2$, $b^2\le8z$ by
Lemma~\ref{lem:quarticpositive} and orthogonality.
For integers $l\ge0,n$ put
\[
  r=l(\tfrac34-1/h)+n(1-c/h),\quad
  H=H_{\eta_d}(l,n),\quad
  B=10^{-7}+\sum_{\eta\ne1,\eta_d}H_\eta(l,n).
\]
Write $M=10^6$. We have
\begin{equation}\label{eq:qlarger}
 |r-L|\le B+\sqrt{H^2-2(L-e)^2},\qquad
 L=lz+nb,\quad |e|\le E=2l/M+2|n|\sqrt{8/M}.
\end{equation}
Indeed use \eqref{eq:q3diff} with
$e=2l/F_++2nz_+$. Hence
\[
               |r|\le B+\sqrt{3/2}\,H+E.
\]
For $(l,n)=(2,1)$ the right side is less than
$2.26$ on all $209$ field profiles. Consequently
$(2+c)/h>.24$ and $h<168$ since $c^2\le8h$.

\paragraph{The coarse list.}
The finite tests in this section are given in
\rankfile{checks/quarticlarger.py}{\nolinkurl{checks/quarticlarger.py}}. Use
$8\le h<168$ omitting twenty and dyadic
valuation one, and take $c$ as in
\eqref{eq:q3rat}. Use the preceding bound on
$|r|$ at $(1,0),(0,1),(j,1)$ for $1\le j\le6$
and $j=8$. For the primitive norm $v$ of the
quadratic pair take squarefree divisors of $d$,
requiring $v$ to be a square modulo each odd
prime of $d$ by the norm equation.
The odd squarefree part of $hdv$ divides the
quadratic conductor in the cyclic case, and
is one otherwise. Indeed the determinant of
the character table requires
\[
                       N_K(D)\,(\disc K)\,h d v
                         \quad\text{square}.
\]
A prime at which the norm has odd valuation
requires total ramification by invariance of
the ideal of $D$. At odd primes this requires
a cyclic field and ramification in the quadratic
subfield. At two require $v_2((\disc K)hdv)$
even whenever a conductor is odd.

We get thirty choices of the field, $d,h,c$.
The table gives $h$ and the range of $c$ in
steps of two.
\[
\begin{array}{c|c|l}
  K&d&(h,c)\\\hline
 (5,8,40)&5&(16,6),(36,12\text{--}16)\\
 (5,8,40)&8&(8,2),(16,6),(32,12\text{--}14),(36,14\text{--}16)\\
 (5,15,15)&5&(9,1),(16,4\text{--}6),(36,8\text{--}16),
                 (64,14\text{--}22),\\
 &&(80,18\text{--}24),(100,24\text{--}28)
\end{array}
\]
In both fields there is only one place at two.
At conductor fifteen the Frobenius at two has
order four. Thus Theorem~\ref{thm:quarticsquarefour}
removes $36$ and $100$.

\subsection{The block of the two rational characters}

Set aside $h=8,9$. The labels $A,H$ have common
reduction at two. Indeed otherwise $P+A$ and
$H+w$ are the two blocks, by the argument of
Theorem~\ref{thm:quarticsquarefour}. The column
$\beta=4SA$ has supplementary entries zero:
the first is zero by the block sum, and the
last three sum to zero with two equal and at
most four squares. If $h$ is a power of two,
the sum of $SH=S_2H$ on the first block would
be $4/h$ instead of zero. For $h=80$ apply
Lemma~\ref{lem:qfivecol}. Just as for twenty,
at the vacuum
\[
        5/h=2(S_2P)_0+(S_2H)_0-(S_2\beta_+)_0
             =2\cdot\tfrac34+0-\tfrac12 ,
\]
since $S_2P=P+A-\beta/4$ and
$(S_2H)_0=(S_2P)_H/4$.

Consequently
\[
 2c\equiv h+4\bmod8,\qquad
 t=1+V_{AA}-2S_{AA}\in\{1,2\},
\]
\[
 Q\ge\max\{1-2s,2s-1+1/t\},\qquad Q^2+4c^2/h^2\le1 .
\]
Use the half-difference of the two rational
characters, the proof of \eqref{eq:q4scalar}
since $8\mid h$, and the column $VP/2$.

\paragraph{The polygon.}
Intersect these last bounds and the box
$0\le z\le1/2$, $-2\le b\le2$ with the following
strips in the $(z,b)$-plane. Use the preceding
$(l,n)$ and add $1\le l\le20$, $n=\pm5$.
Set $u=|r|-B-E$. In \eqref{eq:qlarger}
the number $x=\operatorname{sgn}(r)(L-e)$,
using positive sign at zero, satisfies
$|x|\le H/\sqrt2$. If $u>H/\sqrt2$ use instead
\[
              \frac{u-\sqrt{3H^2-2u^2}}3
               \le x\le
              \frac{u+\sqrt{3H^2-2u^2}}3 .
\]
This follows by squaring $u-x\le\sqrt{H^2-2x^2}$.
A negative radicand excludes the profile.
Enlarge both ends by $E$ for the strip
on $\operatorname{sgn}(r)L$. Use upper
rounding of radicals on the $10^{-8}$ grid
as in Section~\ref{sec:quarticthird}, keeping
$H^2$ exact. No polygon remains at $t=1$.
The pairs $(h,c)$ at $t=2$ are
\[
          (16,6),(64,14),(64,18),(64,22),
                   (80,18),(80,22).
\]

\subsection{Projection on the extra four squares}

Now $a=0$, $VA=A$. We again have
$\beta_+=P+Z$ with $\|Z\|^2=4$ off induction,
since the three supplementary entries after
$a$ have zero sum with two equal. The identities
\[
          S\beta_+=2A+T\beta/2,\qquad V\beta_+=\beta_+
\]
follow as in Section~\ref{sec:quarticfour}.
In particular for either $H$ or $H+w$ the
$S,V$ columns are perpendicular to $P+Z$.
Their scalar products with $P-Z$ are therefore
twice those with $P$.

Use the basis $H,H+w$ with Gram matrix $I$
having rows $(1,1),(1,3)$. Put
$X=hS_{H,C_+}$ and $Y=hV_{H,C_+}$.
The entries at $C_-$ are the same by the
rational character at $H$ and the insertion
formula. Use even $X$ and $Y$ divisible by
four in $[-h,h]$, by evaluation on $F(C_+)$
and second rotation parity on $(\chi_H-\chi_A)/2$
with this insertion. For $(v,t',q)=(1,X,z)$
or $(c,Y,b)$ write
\[
 B(v,t',q)=
 \begin{pmatrix}
 1-(4v+2t')/h & 1-4v/h\\
 1-4v/h &3-4v/h-4q
 \end{pmatrix},
\]
\[
 L(v,t',q)=
 \begin{pmatrix}
 1-(4v+2t')/h&1-4v/h\\
 t'/h&1-2q\\
 v/h&v/h+q
 \end{pmatrix}.
\]
Denote the two $B$'s by $B_S,B_V$ and similarly
for $L$. These are the forms on the two
vectors and the projected columns at $H$,
on the two $C$'s, and on $P-Z$, respectively.
Thus the projected Gram operation is
$G(L)=L^{\mathsf t}\operatorname{diag}(1,2,8)L$.

We require
\[
  I+B_V-2B_S\succeq0,\qquad
  I+B_S-2G(L_S)\succeq0,\qquad
  I-G(L_V)\succeq0 .
\]
On the first diagonal we also require
\[
        2G(L_S)\le I+B_V,\qquad
        G(4L_S-L_V)\le5I+4B_V .
\]
Indeed $H,w,P-Z$ are fixed by the upper
triangular group. On the joint spectrum of
the compressions in \cite[Lemma~3.11]{R7}
the last estimate is $(4x-y)^2\le5+4y$.
Check it at $(1,1),(-1/2,1),(-1/3,-1/3),
(1/6,-1/3),(0,-1)$ and use convexity.
The other inequalities follow in the same
way and by orthogonal projection.

For clarity, all tests on a polygon are linear
cuts. Test the first diagonals, which are
constant. At a zero diagonal impose vanishing
of the off-diagonal and test the last diagonal;
otherwise test the determinant. Each remaining
test has the form $g(z,b)\ge0$ with $g$ a
concave quadratic or affine. Replace $g$ by
its upper tangent at the mean of the current
vertices and clip the polygon there. Repeat
three times for each form in the displayed
order. This leaves no polygons, proving
Theorem~\ref{thm:quarticlarger}.
\hfill$\square$

\section{Bounding the rational companion of a four}
\label{sec:quarticbigpole}

\begin{theorem}\label{thm:quarticbigpole}
In the notation of Theorem~\ref{thm:quarticlarger},
$h<10^4$.
\end{theorem}

Write $F_\pm=m(X\pm Y\sqrt d)/2$ as in
Section~\ref{sec:quarticlowmass}, and put
\[
        T'=mX,\quad U'=mY,\quad N=m^2 v,\quad z=T'/N .
\]
Retain $w=C_++C_-$, $z_\pm,b,c,t$ of the preceding
section.

\begin{lemma}\label{lem:qbppartner}
If a prime $l\mid m$ does not divide $dXY$,
then $l\nmid 2h$ and
\[
                v_l(m)\equiv {\bf1}_{l\mid\disc K}\pmod2 .
\]
\end{lemma}
\begin{proof}
Use the two blocks of
Section~\ref{sec:quarticpairfive}, now with a
general quadratic subfield. The simultaneous
units $U_g$ take distinguishing values on
the two characters, since a $g$ interchanging
the pair has values with difference
$XY\sqrt d/v$, a unit at $l$.
Neither value is one. Each character must
therefore meet a dimension label. Indeed
the two positions are unramified and cannot be
isolated or meet a rational character.

Fix a matching dimension position. The
simultaneous units identify the residues of all
ratios of the four dimension codegrees to the
one at that position. Thus the four positions
come in two pairs, with the same ratios within
each pair and the two distinct lists of values
of the $U_g$ on the two different pairs.
In particular the rational characters cannot
meet any of these positions. This rules out $l=2$.
Indeed the block sum for $4SA$ in
Section~\ref{sec:quarticfour} forces $A$ to meet a
dimension label at two, independently of the lengths
at $C_\pm$. At an odd $l$ the label $A$ is isolated.
Thus $H$ is also isolated, forcing $l\nmid h$.
Both dimension positions in each pair must meet
the corresponding $C$ since a remaining singleton
cannot be isolated. Here and below we work over
an unramified extension splitting the residue
fields, so the two positions of a ramified
quadratic factor stay together.

The weighted trace pairing on either block is
unimodular on the projected order since the
block idempotent is integral and all characters
are real. The two dimension weights have the
same integral valuation by tame inertia, since
the simultaneous units at inertia have residue
one. The discriminant exponent on their factor
is zero or one according as $l$ is unramified
or ramified in $K$: the inertia group fixes the
quadratic subfield. The weight at $C$ has
valuation $-v_l(m)$. Determinant parity gives
the assertion.
\end{proof}

\begin{lemma}\label{lem:qbphalf}
If $t=2$ and $b=1/2$, then $h\mid2m$.
\end{lemma}
\begin{proof}
As in Section~\ref{sec:quarticlarger},
$\beta_+=P+Z$ with $\|Z\|^2=4$ off induction,
and $V\beta_+=\beta_+$. The entries $1/2$
of $Vw$ on the four dimension positions cost
one square. Orthogonality to $\beta_+$ uses
the other square, so $Vw=(P-Z)/2$.
Pairing with $SH$ gives
\[
      2S_{H,C_+}=\langle Vw,SH\rangle=4/h
\]
since $S\beta_+=2A+T\beta/2$ and
$S^*V=T^2 S$. Now $F_\pm S_{H,C_\pm}$ are
algebraic integers and $m$ is the content
of the two conjugates.
\end{proof}

\subsection{The range above ten thousand}

Suppose $h\ge B=10^4$. By Lemma~\ref{lem:q3large}
we have $F_+<2000$. The proof of \eqref{eq:qrften}
applies to the row of length four, since
$h^4\mid N_K(D)$ and the conjugates of $D$
other than $D$ are bounded. Hence $W\le1/10+10^{-40}$,
and the calculation of Section~\ref{sec:quarticfour}
gives $s<.5441$. In particular $z>.2059-1/B$.

Here are details for the calculation in
\rankfile{checks/quarticbigpole.py}{\nolinkurl{checks/quarticbigpole.py}}. Take the
quadratic rays through ratio $2000$, since
$F_->1$. Use
\[
      F_+\le2000,\qquad z\le1/2,\qquad
      2d^2(U')^2\le N^2,\qquad d\mid N .
\]
The third condition is the projection of $S$,
and the fourth follows from the two character
rows by the determinant of their Gram matrix.
More explicitly, write
\[
       J=(\chi_+-\chi_-)/\sqrt d,\qquad
       G=(\chi_++\chi_--eJ)/2,\qquad e=d\bmod2 .
\]
These two rows are integral. Require
\[
 \|J\|^2=T'/d\ge2,\quad
 \langle G,J\rangle=(U'-eT'/d)/2,\quad
 \|G\|^2=(T'-2eU'+eT'/d)/4
\]
all integral. The first bound follows from
orthogonality to the positive dimension row.

\paragraph{Second evaluations.}
Write $\chi_\pm(\nu_2)=(a\pm j\sqrt d)/2$.
At odd $N$ the two values are one when two
splits and $F_\pm/F_\mp$ otherwise by odd
isolation. In general use
\[
 E=\sum_\pm\chi_\pm(\nu_2)^2/F_\pm
     =\frac{T'(a^2+dj^2)-2dU'aj}{4N}\le8 .
\]
This gives $a^2,dj^2\le8T'$ and
$dT'(j-aU'/T')^2\le32N$. The evaluations
on $J,G$ agree with their squared norms
modulo two. Also use
\[
     4b^2+(2-4b)^2/4\le2,\qquad
     2d(z_--z_+)^2\le\gcd(4,d)
\]
by the projections of $V$ on the sum and
the difference.

\paragraph{Interval tests.}
Take
\[
 s_-=3/4-z-1/B,\quad s_+=3/4-z,\qquad
 L_0=s_-^2+1/4+2z^2,\qquad
 |Q-1+b|\le\sqrt{(8-E)/B}.
\]
Use the upper bound on $s$ for the individual
field in Section~\ref{sec:quarticfour}. Restrict
$Q$ to the interval $[Q_-,Q_+]$ by the further
bounds
\[
  \max\{2s_--1/2,\,3L_0-1-s_+,\,1-2s_+\}\le Q\le1,
             \qquad Q_-^2\le(8-E)s_+ .
\]
Here $Q_-$ is positive since the two outer
lower bounds have maximum at least $1/4-2/B$.
Use \eqref{eq:q3a} with \eqref{eq:q3diff}
and \eqref{eq:q3b} at $s_-,Q_-$ with the
coefficient lists of Section~\ref{sec:quarticfour}.
In the latter take the following lower bound
by \eqref{eq:q3c} and \eqref{eq:q4scalar}:
\[
 \max\{5s_--2Q_+-1,\ s_-+(Q_--1)/2,\
      4L_0-s_+-Q_+-1,\ 12L_0-5s_+-3Q_+-3\}.
\]

\paragraph{The twenty-four records.}
There are $36$ pairs of lengths before the
field and indicator calculations. The interval
and Fourier tests leave $24$ choices including
the field and the two evaluations. Fourteen have
$z=1/4$, $b=1/2$, $m\le8$. Then
$1/t\le1+Q-2s\le1/2+\sqrt{8/B}+2/B$,
giving $t=2$. Lemma~\ref{lem:qbphalf}
is impossible. Six have $m=3,6,7$ with the
odd prime in $m$ unramified in $K$ and prime
to $dXY$. Two have $d=5$, $m=10$, $X=3,Y=1$.
All eight are excluded by Lemma~\ref{lem:qbppartner}.

For the last two we have
\[
       (d,v,X,Y,m,a,j)=(5,5,10,4,8,14,6)
\]
and $K$ has conductors $(5,8,40)$ or $(5,15,15)$.
Both characters have rational residue at two:
they must meet a rational character or a
dimension position since $z=1/4$, and all
dimension positions meet $A$ at the unique
place. The two characters are locally conjugate,
so $J$ is even. But the integral row $J/2$
has squared norm four and evaluation three
on $\nu_2$, impossible by parity. This proves
Theorem~\ref{thm:quarticbigpole}.
\hfill$\square$

\section{A quadratic pole at five and a nine at conductor fifteen}
\label{sec:quarticninepole}

We continue with the four supplementary labels
$A,H,C_+,C_-$ of Section~\ref{sec:quartictwenty},
of lengths $4,h,F_+,F_-$, respectively, and
$F_\pm=m(X\pm Y\sqrt d)/2$, $X^2-dY^2=4v$.
Write $\beta=4SA$ and $w=C_++C_-$.

\begin{lemma}\label{lem:qnpfive}
If $d=5$, $v=1$ and $5\nmid h$, then $25\mid m$.
\end{lemma}
\begin{proof}
The discriminant divides $m^2$ by the integral
minor calculation of Section~\ref{sec:quarticbigpole}.
Suppose $v_5(m)=1$. Put
\[
              \gamma=5S_5 w,\qquad
              \delta=\sqrt5 S_5(C_+-C_-).
\]
Both columns are rational integral. Indeed the
two individual columns multiplied by five are
integral by Lemma~\ref{lem:localcolumns}, and
the action on the difference is through the
character of conductor five. Thus each entry
of $5S_5(C_+-C_-)$ is an integral multiple of
$\sqrt5$. On induction $\gamma$ vanishes at
$A,H$ by isolation, with a common entry $k$
on the four dimension labels and a common
entry $e$ on the two other labels. For $\delta$
the four dimension entries have the same
absolute value by the diagonal action. Their
squared sum is at most two by projection to
local twist one, using Lemma~\ref{li:projection}.
Thus all four vanish. Hence $k$ is even by
integrality of $5S_5 C_+$.

The fixed induction sum and first moment give
\[
       2k+e=5,\qquad
       4k^2+2e^2\le\|\gamma_+\|^2\le10+8e .
\]
For the upper bound use $\|\gamma\|^2=50$ and
$\langle\gamma,T_5\gamma\rangle=10e$ with
the rational average $-1/4$ or zero away
from twist one. The support has twists of
five-power order. Thus $0\le k\le2$.
At zero, $S_5w=w$ and $Sw$ is integral at five,
contrary to its vacuum entry $X/m$ since $X$
is a unit there. At two, $e=1$ and all the
squares at twist one have been accounted for:
$\gamma_+=2P+w$.

Write $r$ for either $C$ entry of $\beta$.
The supports of the two columns can meet
only at twist one. Since $\beta$ is fixed
locally at five we obtain
\[
           10r=\langle\beta,\gamma\rangle=8+2r .
\]
But $r=1$ is impossible. Indeed the $A,H$
entries $a,b$ of $\beta$ satisfy
$a\ge0$, $a+b+2r=0$ and
$a^2+b^2+2r^2\le4+2a$ as in
Lemma~\ref{lem:qfivecol}.
\end{proof}

\begin{theorem}\label{thm:quarticninepole}
Suppose $K$ has conductor fifteen and $h=9$.
Then
\[
 \begin{gathered}
    v=1,\qquad v_3(m)\ \text{odd and at least three},
       \qquad 3\mid Y,\qquad 25\mid m,\\
    F_+\ge 10^8 .
 \end{gathered}
\]
\end{theorem}

\subsection{The local form at three}

Here $d=5$. Three is inert in the quadratic
field and has one place in $K$, of residue degree
two and ramification index two. Every dimension
position meets a supplementary label in residue
by Lemma~\ref{lem:pureprime}. In fact $H$ must
meet the dimension positions. Otherwise it
must meet at least one of the two $C$'s and
therefore both by conjugacy. This would leave
a pure block, since the four is isolated.
Consequently $n=v_3(D)$ is integral and $3^n/D$
has a common scalar unit residue at the four
positions, by the simultaneous units and tame
inertia as in \eqref{eq:qt5n}. We have $n\ge2$.

If $v=5$, the two $C$'s cannot join this block.
Indeed their simultaneous units would require
the two primitive factors $(X\pm Y\sqrt5)/2$
to agree in residue, whereas their norm is
nonsquare modulo three. Also $3\nmid m$ in
this case. Otherwise the pair would have to
form a block by itself, forcing $3\mid X$
by its reciprocal sum. The equation
$X^2-5Y^2=20$ excludes this modulo three.

Suppose $n$ even. The odd part of the trace
form at three on the dimension summand is
binary of square determinant, as in the proof
of \eqref{eq:qt5unram}. The two rational lines
give no odd part. The quadratic pair contributes
none if $v_3(m)$ is even. Otherwise $v=1$
by the preceding paragraph, and its contribution
is a hyperbolic plane since the determinant of
the unramified binary trace form is nonsquare
and the primitive factor has norm one.
This violates Lemma~\ref{lem:sixwitt}.
Thus $n\ge3$ is odd. The reciprocal mass of
the block through $H$ now requires both $C$'s,
since $v_3(s)=-n$. This proves $v=1$ and
$3\mid Y$ by the simultaneous units. Thus
$X$ is prime to three and
\[
        n=v_3(m),\qquad s=23/36-X/m .
\]
Lemma~\ref{lem:qnpfive} gives $25\mid m$.

\subsection{The dyadic calculation}

Write $r=v_2(m)$, $m=2^r u$ with $u$ odd,
and $M=v_2(D)$. We first record
\begin{equation}\label{eq:qnpdyad}
             M=2-v_2(s),\qquad
             M\equiv r+(u-1)/2\bmod2 .
\end{equation}
At five both $C$'s must be in the block of
the dimension positions. Indeed $X/m$ has a
pole, the pair is conjugate under inertia and
the dimension field is totally ramified. The
primitive factors agree in residue, so tame
inertia gives integral valuation of $D$ at
five. Hence the conductor-fifteen calculation
in Section~\ref{sec:quarticthreeeight} applies.
At two, which is inert in $K$, the four meets
every dimension position. We have
$Z=2^M/D\equiv1\bmod2$ by the simultaneous
units. Locally $Z$ is a rational unit times
the square of a unit by \cite[Eq.~(10.17)]{R7}.
This gives $v_2(\Tr Z)=2$ as there.

For the parity, the unweighted trace form on
$K$ is $\langle1,5,15,15\rangle$ by the
calculation following \cite[Eq.~(10.17)]{R7}.
Its Hasse symbol at two is $-1$, so the symbol
after scaling by $1/D$ in the trace is
$-(-1)^M$. The supplementary form is equivalent
to $\langle1,1,2m,10m\rangle$, since a totally
positive unit of $\Q(\sqrt5)$ is a square.
Its symbol is $(2m,-5)_2=(-1)^{r+1+(u-1)/2}$.
Both determinants have class five, with
$(5,5)_2=1$. The orthogonal sum is eight
squares, proving \eqref{eq:qnpdyad}.

If $r=1$, we also have
\begin{equation}\label{eq:qnprone}
     \chi_\pm(\nu_2)=1\pm k\sqrt5\,F_\pm/m,
       \qquad k\in3\Z,\quad k\ne0,\quad
               (1+5k^2)X/m\le8 .
\end{equation}
Indeed over a splitting unramified extension
at two each $C$ must have a single partner by
Proposition~\ref{li:conductor}. All dimension positions
already meet the four and the nine is isolated,
so $w$ is a block sum. Thus $S_2w=w$ and the
vacuum entries of $Sw$ and $Vw$ agree by odd
Bruhat, giving $b=z=X/m$. Now
$(\chi_+(\nu_2)-1)m/F_+$ is a trace-zero
quadratic integer. Its coefficient $k$ on
$\sqrt5$ is nonzero by parity since
$\chi_+(\nu_2)^2\equiv F_+\bmod2$. The common
residue with $H$ at three gives $3\mid k$.
The inequality is Parseval on the pair.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticninepole}]
Suppose $F_+<10^8$. Then the proof of
\eqref{eq:qrften} on $A$ gives $W\le1/10+10^{-40}$.
The scalar calculation of Section~\ref{sec:quarticfour}
gives $s<.5441$. Indeed \eqref{eq:q4scalar} uses
only $x,A$ and $t\le2$, so applies also to this
quadratic pair. Thus $.0947<X/m\le1/2$, the
upper bound following from $s\ge1/4$.
Since $F_++F_-=mX$ we have
$X^2\le mX/2<F_+$, hence $X<10^4$.
We also have $675\mid m$, so $X>63$.

The nonidentity totally positive units of
$\Q(\sqrt5)$ have traces given by
$X_{j+1}=3X_j-X_{j-1}$ starting at $2,3$.
Those between $63$ and $10^4$ are
$123,322,843,2207,5778$. Requiring $3\mid Y$
leaves $322,2207$.
An odd $m$ would give
$\chi_\pm(\nu_2)=F_\pm/F_\mp$ by isolation at
two, with energy $(X^2-3)X/m>8$.
Hence $m$ is even. At $X=2207$ also $Y$ is
odd, so Lemma~\ref{lem:qbppartner} at two gives
a contradiction. At $X=322$ we have
$m<322/.0947<3401$, leaving only $1350,2700$.

At $1350$, \eqref{eq:qnprone} would give
$46X/m\le8$, which fails. At $2700$ we have
$s=1403/2700$, hence $M=4$, whereas $r=2$,
$u=675$ require $M$ odd. This proves the theorem.
\end{proof}
\section{An extra central coordinate at conductor forty}
\label{sec:quarticeightpole}

\begin{theorem}\label{thm:quarticeightpole}
Suppose in Section~\ref{sec:quarticlarger} that
$K$ has conductors $(5,8,40)$ and $d=h=8$.
There is no size assumption on the quadratic
pair. Then
\[
  c=2,\qquad t=2,\qquad
  8S_{HC_\pm}\in\{0,2\},\qquad V_{HC_\pm}=0 .
\]
In particular $\nu_2^H=F(A)$, where the
superscript denotes insertion of $H$.
\end{theorem}

We will obtain a single signed coordinate off
induction in the alternative $t=1$. It has a
rational vacuum entry with a denominator controlled
by two different Fourier estimates. A local
calculation at a small odd prime will then give
the contradiction.

\subsection{A first and a second moment at two}

The determinant test of
Section~\ref{sec:quarticlarger} gives $v=1$.
Write
\[
  F_\pm=m(x\pm y\sqrt2),\qquad
  x^2-2y^2=1,\qquad X=2x,\quad Y=y,\quad z=X/m .
\]
In particular $x$ is odd. By the integral row
$J$ of Section~\ref{sec:quarticbigpole} we have
$4\mid m$. The notation for the two columns is
\[
 \beta=4SA,\qquad \eta=8SH,\qquad
 \beta|_{\rm ind}=P+a A+b_0 H+r w,
       \qquad w=C_++C_- .
\]
Both columns are integral and supported at
dyadic twists. The variable $b$ still denotes
the sum of the two second evaluations divided
by the respective lengths.

The argument on the block of the two rational
characters in Section~\ref{sec:quarticlarger}
applies since two has just one place in $K$ and
$h$ is a power of two. Thus all four dimension
positions and both rational characters belong
to one block. Indeed a separate block through
$H$ would have to contain both $C$'s, and
$SH=S_2 H$ could not sum to zero on $P+A$.
Consequently $\eta\equiv\beta\bmod2$ by
evaluation on forgotten objects, $c\equiv2\bmod4$,
and $t\in\{1,2\}$. Equation~\eqref{eq:q3rat}
gives $c=2$.

For an integral rational column $B=NS e$ at
a rational label $e$ supported after transformation
at dyadic twists, put $m_j=\|B|_{T=j}\|^2$
for $j=\pm1$. Averaging the two twist moments
over the Galois group gives
\begin{equation}\label{eq:qepmoment}
 m_1-m_{-1}=N^2 S_{ee},\qquad
 m_1+m_{-1}\le N^2(1+V_{ee})/2 .
\end{equation}
In the second inequality equality requires
twists of order at most four, since the average
of the squared twist is $-1$ only at order four.

We have $a=0$ or $2$ by the block congruence at
$A$. If $a=0$ and $t=1$, then $V_{AA}=0$.
The preceding moments imply $\beta_+=P$ and
all twists on $\beta$ have order at most four.
Projecting with $(1+T+T^2+T^{-1})/4$ gives
\[
        SP=A+(T+T^{-1})\beta/4+VA .
\]
At the vacuum this gives $s=1/2$. Thus $Q\ge1$
by \eqref{eq:q4scalar}, impossible since
$Q^2+4c^2/h^2\le1$.

It follows that $V_{AA}=1$ in either remaining
case. Thus $VA=A$, $T^2\beta=\beta$ and
\begin{equation}\label{eq:qepbeta}
   V\beta_+=\beta_+,\qquad
   S\beta_+=\beta_++2A-2SA .
\end{equation}
At $a=2$ we have $(b_0,r)=(-2,0)$ or $(0,-1)$
by the calculation in Lemma~\ref{lem:qfivecol}.
The former would give $\beta_+=P+2A-2H$,
and pairing with $VH$ would give
$1-2V_{HH}=-2$. In the latter case
\[
             \beta_+=P+2A-w+Z,\qquad \|Z\|^2=2 ,
\]
with $Z$ off induction.

\subsection{The coordinate forced by the two columns}

Continue at $a=2$ and put $i=8S_{H,C_+}$,
$j=8V_{H,C_+}$. These entries are the same at
$C_-$. Then
\[
   8S_{HH}=4-2i,\qquad 8V_{HH}=-2j,\qquad
              i\ \text{odd},\quad j\equiv2\bmod4 .
\]
For the congruence apply second rotation parity to
$(\chi_H-\chi_A)/2$ with insertion $C_+$.
Its square evaluated against $F(C_+)$ by the
unit coefficient gives $2i-1$.
Project $VH$ onto $P,H,w,Z$. Its scalar product
with $Z$ is $j/4-1$ by \eqref{eq:qepbeta}, giving
\[
                \frac14+\frac{3j^2}{32}
                         +\frac{(j/4-1)^2}{2}\le1 .
\]
Thus $j=2$. By \eqref{eq:qepmoment} on $\eta$,
\[
       4+(4-2i)^2+2i^2\le m_1\le 24-8i .
\]
Hence $i=1$, $m_1=16$, $m_{-1}=0$, with the other
twists of order four. We have $S\eta_+=\eta_+$
by writing $\eta_+=(T+T^{-1})\eta/2$ and using
the modular relation.

Write $\eta_+=P+2H+w+Z'$ with $Z'$ off induction.
Then $\|Z'\|^2=6$ and $\langle Z',Z\rangle=-2$
by pairing $\eta$ with $\beta_+$ using
\eqref{eq:qepbeta}. Hence
\[
                   E=(Z'+Z)/2
\]
is integral of norm one, a signed twist-one
coordinate off induction. All diagonals fix it.
Since $\beta_++2A$ and $\eta_+$ are fixed by
$S,T$, taking half their sum and subtracting
the induction sum shows that
\begin{equation}\label{eq:qepinv}
                       E+A-w
\end{equation}
is fixed by the modular group. Reading the vacuum
and either quadratic position gives
\[
                  S_{0E}=z-1/4,\qquad
                  S_{C_\pm,E}=3/8-2z .
\]
Here $\langle C_\pm,SP\rangle=2z$ since the
two values on the dimension orbit occur twice
each.

\subsection{Bounding the denominator}

The form $I-S$ on $A,H,w$ has matrix
\[
 \begin{pmatrix}
 1/2&0&1/2\\
 0&3/4&-1/4\\
 1/2&-1/4&4z-1/4
 \end{pmatrix}.
\]
Nonnegative determinant gives $z\ge5/24$.
Write $\delta=1/F_--1/F_+$ and
$\gamma=z_--z_+$, with $z_\pm$ as in
Section~\ref{sec:quarticlarger}. By the
projection at eight, $0<\delta\le1/4$,
so $z^2\le1/16+4/m^2$. If $z>1/4$ then
$z\ge1/4+1/m$ since $4\mid m$. This is
impossible since $m\ge2X\ge12$. Equality at
$1/4$ would give zero vacuum entry. The reciprocal
of $1/4-z$ is an integer, since its square is
an integral formal codegree of the center.
Denote it by $u$. Also $u(3/8-2z)=2-u/8$ is
integral by the central character. Thus
\[
                u=8k,\quad k\ge3,\qquad
                m=\frac{8kX}{2k-1}.
\]
Hence $2k-1\mid x$. The Pell solutions begin
at $x=3,17$ by the powers of $3+2\sqrt2$, so
$X\ge34$.

At $a=2$ we have $t=1$ and $Q\ge2s$. Thus
$2s+Q\ge4s>3/2$. Apply \eqref{eq:q3a}
with \eqref{eq:q3diff} at $(2,1)$, and use
the quadratic projection at $(2,-1)$. This gives
\[
   \tfrac32<1.210656+
         \sqrt{\tfrac12-2(2\delta+\gamma)^2},\qquad
                  |2\delta-\gamma|\le1/2 .
\]
Indeed the modes other than eight contribute at
most $2/\sqrt5+2/\sqrt{40}$ in the first estimate,
before the error. Adding the two upper bounds
on $2\delta\pm\gamma$ gives
\[
        \delta<.239056,\qquad
        z=\delta/\sqrt{1-4/X^2}<.23948 .
\]
Consequently $u<96$.

The integer $k$ must be odd. At the common dyadic
place the entry $r=-1$ gives $D/F_\pm$ a unit
by reduction on the forgotten quadratic labels.
Thus $M=v_2(D)=v_2(m)=4+v_2(k)$. The unit
$2^M/D$ has residue one at all four positions
by the simultaneous units. Its absolute trace
is divisible by four. Indeed in the unramified
quadratic extension of $\Q_2$ adjoin $\sqrt2$,
write the unit as $b+c\sqrt2$ with integral
coefficients, and use $b\equiv1\bmod2$.
But $s=3/8+1/u$ gives $v_2(2^M s)=1$ at even $k$.

\subsection{The obstruction at an odd prime}

We have $k=3,5,7,9,11$. Write $\rho=k=l^j$
for the odd prime $l$ dividing $k$, and put
$\lambda=\rho S_l E$. This is a rational
integral column by
Lemma~\ref{lem:localcolumns}, using integrality
of $uSE$ at $l$ and the diagonal action on $E$.
Its entries at $A,H$ vanish by isolation.
Write $q$ for the entry at each dimension position.
By the fixed induction sum its entry at either
$C$ is $-2q$, and by \eqref{eq:qepinv} its
entry at $E$ is $\rho-4q$.
Since $\beta$ is fixed at $l$ and overlaps
$\lambda$ only at twist one, we have
$\langle\lambda,Z\rangle=-8q$. The support
of $Z$ does not contain $E$: on each of its
two sign positions $Z'$ is odd, has absolute
value one by its norm and has sign opposite to
$Z$ by the scalar product.

The first moment with rational averaging at $l$
therefore gives
\[
  44q^2+(\rho-4q)^2 \le \|\lambda_+\|^2
       \le \rho^2/l+(1-1/l)\rho(\rho-4q).
\]
Here $44=4+8+32$ from $P,w,Z$, respectively.
Thus $0\le q\le(1+1/l)\rho/15<1$. At zero
$S_l E=E$, impossible because $S_{0E}=-1/u$
has a pole at $l$. This excludes $a=2$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticeightpole}]
We have $a=0$, $t=2$ and $\beta_+=P+Z$
as in Section~\ref{sec:quarticlarger}, now
with $\|Z\|^2=4$. With $i,j$ as above we still
have $8S_{HH}=4-2i$, $8V_{HH}=-2j$, but $i$
is even and $4\mid j$. Thus $j=0$ by the norm
of $VH$, since its dimension entries already
use one quarter of the norm. The $H$ diagonal
of $I+V-2S$ gives $i\ge0$.
By \eqref{eq:qepmoment},
\[
          4+(4-2i)^2+2i^2\le32-8i ,
\]
so $i=0,2$. Finally $VH$ and $SA$ coincide
on induction. The insertion formula and
separation by characters give the assertion.
\end{proof}
\section{The two columns at eight and a local zero at five}
\label{sec:quarticforty}

\begin{theorem}\label{thm:quarticforty}
In the setting of Theorem~\ref{thm:quarticeightpole}
one has
\[
                S_{H,C_\pm}=0,\qquad
                8\mid m,\qquad v_5(m)\ne1 .
\]
There is a sum $B$ of two distinct signed
twist-one coordinates off induction such that
$B+H-w$ is fixed by the modular group and
\[
                 S_{0B}=z-1/8,\qquad V_{0B}=b-1/4.
\]
\end{theorem}

\subsection{Insertion away from twist one}

Keep the notation of Section~\ref{sec:quarticeightpole}.
In particular $\beta_+=P+Z$, $\|Z\|^2=4$.
Let $i=8S_{H,C_\pm}$. The part of $\eta_+$ off
induction has scalar product $-4$ with $Z$
since $\langle \eta,\beta_+\rangle=0$ by
\eqref{eq:qepbeta}. At $i=2$ we would have
\[
      16\le4+2i^2+4\le\|\eta_+\|^2\le16
\]
by \eqref{eq:qepmoment}, since $S_{HH}=V_{HH}=0$.
Consequently
$\eta_+=P+2w-Z$, with another sixteen squares
at $-1$ and the rest at primitive fourth roots.

Write $\eta_-$ for the part at $-1$. Since
$\eta_++\beta_+=2(P+w)$, the fixed induction
sum and \eqref{eq:qepbeta} give
\[
                 S\eta_+=\eta_++2H-2SH .
\]
But $S$ fixes $\eta_+-\eta_-=(T+T^{-1})\eta/2$
by the modular relation, and
$S(\eta_++\eta_-)=4(H+VH)$ by projection with
$(1+T^2)/2$. Comparing gives
\[
                         8VH=T^2\eta .
\]
At a position $L$ of twist $-1$ in the support,
the right hand side is a nonzero integer.
The left hand side is $\chi_H(\nu_2^L)$ by
\cite[Eq.~(2.5)]{R7}. This is purely imaginary,
because the square of the rotation with insertion
$L$ acts by $-1$ and the character is rational.
This contradiction gives $i=0$.

Here $S_{HH}=1/2$, $V_{HH}=0$. The moments
give thirty-two squares at one, none at $-1$,
and the rest at primitive fourth roots. Thus
$S\eta_+=\eta_+$ and $VH=\eta_+/4-H$.
Write $\eta_+=P+4H+Z'$, so $\|Z'\|^2=12$ and
$\langle Z',Z\rangle=-4$. Then $B=(Z'+Z)/2$
is integral by the same congruence as before,
of squared norm two and perpendicular to $Z$.
Taking half the sum of $\eta_+$ and $\beta_++2A$,
then subtracting the induction sum, gives
$B+H-w$. Since this vector is fixed by both
$S$ and $V$, we obtain the two vacuum entries.

At two, the quadratic pair must join the block
of $A,H$ since $X/m$ has a pole and the two
labels are conjugate under inertia. Write
$\chi_\pm=G\pm\sqrt2 J$ with $G,J$ integral
rows. Then $G\equiv\chi_A\bmod2$. Orthogonality
gives $\|G\|^2=mx/2$, whence $8\mid m$ by
integrality of $(G-\chi_A)/2$.

\subsection{Two blocks at five}

Suppose $v_5(m)=1$. We have $5\nmid X$ by
$x^2-2y^2=1$. Extend the local base by the
unramified quadratic field. Each $C$ must have
a single partner in the order of the original
category, by Proposition~\ref{li:conductor}. They cannot
pair together since $X/m$ has a pole. Thus each
pairs with one ramified quadratic dimension factor.
In particular $v_5(D)=1$ by the conductor and
different formula. We have two blocks of size
three on these six positions.

Write $S_5$ for the local Weyl element and $M_5$
for its compression to local upper unipotent
invariants. We claim on the dimension modes
$p_d$ of norm one and conductor $d$ that
\begin{equation}\label{eq:qfymeans}
       \langle p_5,M_5 p_5\rangle=0,\qquad
       \langle p_8,M_5 p_8\rangle=4/5 .
\end{equation}
For clarity, we only need the two block sums to
be fixed at five. There is no assumption that
the two blocks stay separate in the center.

The column $\gamma=5S_5 w$ is rational integral,
with entries $k$ on the dimension positions
and $e=5-2k$ on the quadratic pair, by the
fixed induction sum and isolation of $A,H$.
As in Lemma~\ref{lem:qnpfive}, $k=0,1,2$.
Zero is impossible by the pole and two by
pairing with $\beta$. Thus $k=1$. In
$5S_5 C_+$ the entries on the two dimension
pairs are integers $k_1,k_2$ respectively,
with the pair through $C_+$ first. Indeed
inertia at five fixes $C_+$ and interchanges
the two positions in each pair. The diagonal
action interchanging the blocks gives
$k_1+k_2=1$. By the fixed block sums the two
$C$ entries are $5-2k_1,-2k_2$. The first
twist moment gives
\[
 2(k_1^2+k_2^2)+(5-2k_1)^2+4k_2^2
                     \le5+4(5-2k_1).
\]
Hence $(k_1-1)^2+k_2^2\le1$, giving $(1,0)$.

Thus on the dimension pairs the sum of the
two columns of $5S_5$ through the first pair
has entries four on that pair and zero on
the other. For the difference of these same
columns the entries are integral multiples
of $\sqrt5$ by Lemma~\ref{lem:localcolumns}
and the inertia character. The multiples are
even by comparison with the sum modulo two.
The projection of the difference to local
twist one has squared norm at most ten by
Lemma~\ref{li:projection}, so the entries all vanish
on the dimension positions. Applying this also
to the other pair proves \eqref{eq:qfymeans}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticforty}]
The zero in \eqref{eq:qfymeans} allows the
half range of \eqref{eq:qrfhalf} at the mode
of conductor five. At coefficients $(2,1,0)$
the range before division by $\sqrt5$ is
$[-2,1]$, and at $(3,1,1)$ it is $[-2,4/3]$.

Suppose first $F_+\ge2000$. Use the first
triple in \eqref{eq:q3a}, with \eqref{eq:q3diff}
at the mode of conductor eight. Writing
$2z+b$ as the corresponding difference plus
$4/F_++2z_+$ as in \eqref{eq:qlarger}, we get
\[
 2=2s+Q+2z+b
 \le \frac{3}{2\sqrt5}+\frac{2}{\sqrt{40}}
       +\sqrt{\frac32}\,\frac2{\sqrt8}
       +\frac4{2000}+2\sqrt{\frac8{2000}}+10^{-7}
 <1.982 .
\]
For $F_+<2000$, $m\ge2X$ gives $X^2<2000$.
At $X=34$, $m\ge\sqrt{128}\,Y$ by the
quadratic projection, so $F_+>2000$.
At $X=6$, the scalar bound $s<.5441$ gives
$m<75$, leaving $m=40$. Write
$\chi_\pm(\nu_2)=a\pm j\sqrt2$.
Second rotation parity on $J$ and
$(G-\chi_A)/2$, of squared norms $30,16$,
gives $2\mid j$, $4\mid a$. Thus
$b=(3a-4j)/20$ is a multiple of $1/5$.
Since $Q\ge 2s-1/2$, we have $b\le 3/10$
and hence $Q\ge.55$.

Now $R=s$ by isolation at three. At conductor
eight all three compressions for $S,V,U$ have
the common local factor $M_5$, by Bruhat at
five. Hence the second expectation in
\eqref{eq:qfymeans} gives the multiplier $13/15$
by \eqref{eq:q4local}. Using \eqref{eq:q3b} at
the second triple with the bounds of
Section~\ref{sec:octthird} and the dimension
gap at four, we obtain
\[
 2.45\le3s+Q+R\le
  .4+\frac5{3\sqrt5}+\frac{13}{15}\frac2{\sqrt8}
            +\frac4{\sqrt{40}}+10^{-7}<2.391 .
\]
This finishes the proof.
\end{proof}
\section{Two disjoint projections of a quadratic difference}
\label{sec:quarticdiff}

\begin{theorem}\label{thm:quarticdiff}
Under the assumptions of Theorem~\ref{thm:quarticforty},
$16\mid m$.
\end{theorem}

We retain $x,y,G,J$ from the preceding two sections.
Write $\pi=\sqrt2$, $\mathcal O=\Z_2[(1+\sqrt5)/2]$
and use $\operatorname{tr}$ for the quadratic
trace on $\mathcal O$. Write $d(Y)$ for the
dimension of a virtual class and $\Tr$ for the
quartic trace.

\subsection{Two even coefficients}

The first step applies to all $m$ in the theorem.
We claim that
\begin{equation}\label{eq:qdiffdyad}
  \chi_A(Y)=0\quad\Longrightarrow\quad
  d(Y)=2(u+v\pi),\qquad u,v\in\mathcal O,\quad
                    \operatorname{tr}(u)\in2\Z_2 .
\end{equation}
Indeed the eight character evaluations give
\[
     2F(H)=F(A)+\chi_H,\qquad
     F(A)(Y):=\tau(F(A)Y)=\Tr(d(Y))/4
\]
by Theorems~\ref{thm:quarticeightpole}
and~\ref{thm:quarticforty}. In particular
$F(A)(Y)$ is even when $\chi_A(Y)=0$, by
the common residue of $A,H$. In this case write
$d(Y)=2u+c\pi$ with $u,c\in\mathcal O$, using
the common residue with the dimension character.
Thus $\operatorname{tr}(u)$ is even. Second
rotation parity with insertion $H$ gives
\[
  0\equiv F(A)(Y)\equiv
    \tau(F(H)Y^2)
   =\operatorname{tr}(u^2)+\operatorname{tr}(c^2)/2
                            +\chi_H(Y)^2/2\pmod2 .
\]
The first and last terms on the right are even,
so $4\mid\operatorname{tr}(c^2)$. Reduction
modulo two first gives scalar residue for $c$,
then an odd scalar residue would give trace two
modulo four. This proves \eqref{eq:qdiffdyad}.

\subsection{Nonvanishing on the difference}

Suppose $v_2(m)=3$. Set $D_c=C_+-C_-$.
We prove
\begin{equation}\label{eq:qdiffV}
              \langle D_c,V C_+\rangle\ne0 .
\end{equation}
Since $\|J\|^2=mx/4$ is two modulo four,
choose an integral class $Y$ with $J(Y)$ odd,
subtracting $\chi_A(Y)$ times the unit to make
$\chi_A(Y)=0$. We have $G(Y)$ even. Write
\[
    z_+=\chi_+(\nu_2)/F_+=(a+j\pi)/m .
\]
Both $a,j$ are even, by dividing by the unit
$x+y\pi$ and using $G\equiv\chi_A\bmod2$ and
$J(\nu_2)\equiv\|J\|^2\bmod2$. In particular
$2b=4a/m$ is integral at two.

If \eqref{eq:qdiffV} fails, evaluation on all
characters gives
\[
      \tau(\nu_2^{C_+}Y)
           =\Tr(d(Y)z_+)+(1-2b)G(Y)\equiv0\bmod2 .
\]
Indeed the two entries at the pair are equal,
with sum $1-2b$. For the first term use
\eqref{eq:qdiffdyad} and
$\Tr(u+v\pi),\Tr(\pi(u+v\pi))\in4\Z_2$.

On the other hand write $S_{C_+,C_+}-S_{C_-,C_+}
=\pi l$. Then $ml\in2\Z$, since these two entries
are conjugate and multiplying by $m$ makes them
integral. Their sum is $1-2z$. We obtain
\[
  \tau(F(C_+)Y^2)=
       \Tr(d(Y)^2/F_+)
       +(1-2z)(G(Y)^2+2J(Y)^2)+4lG(Y)J(Y).
\]
The first term is even: in
$(u+v\pi)^2(x-y\pi)$ the constant coefficient
has even quadratic trace. The last term is
even since $4l$ is integral at two. The middle
one is odd since $2z=4x/m$ has valuation $-1$.
This contradicts second rotation parity and proves
\eqref{eq:qdiffV}.

\subsection{A coordinate with zero vacuum entry}

Let $M,N$ be the compressions of $S_2,V_2=S_2T_2^2S_2$
to local upper unipotent invariants at two, and
$E_j$ the projections onto local level dividing
$2^j$. On the diagonal type of conductor eight
of $D_c$, the operators $M,N$ are supported
on $E_3,E_4-E_3$ respectively and have norms
at most $1/\sqrt8,1/\sqrt2$ by
Lemma~\ref{li:shell}.
The diagonal character is quadratic, so the
inverse type is the same. In particular the
local compression for $V_2$ preserves this type:
conjugating the lower unipotent of parameter
$-2$ by a diagonal multiplies the parameter
by a square, and the compressed entries change
by the character on this square.

Both $M D_c$ and $N D_c$ are nonzero. Indeed
the corresponding operators at all odd primes
preserve the local upper unipotent invariants
and their orthogonal complement. Use
$1/F_+\ne1/F_-$ for $S$ and \eqref{eq:qdiffV}
for $V$. We claim that
\[
               \sqrt8\, M D_c,\qquad \sqrt2\, N D_c
\]
are rational integral vectors. For rationality
use the Galois action of
Lemma~\ref{lem:localcolumns}. On $S_2$ it gives
the conductor-eight character on this column.
For $V_2$ it replaces the lower parameter $-2$
by $-2/a$ for a unit $a$ in the Galois action,
so the same character occurs after compression
by the principal-unit calculation in Lemma~\ref{li:shell}.

Away from two both local actions are integral.
At two use the full $S,V$ first. On any label $L$
their entries on $D_c$ are respectively
\[
     \frac{2\pi}{m}\big(xJ(F(L))-yG(F(L))\big),
   \qquad
     \frac{2\pi}{m}\big(xJ(\nu_2^L)-yG(\nu_2^L)\big).
\]
The second parenthesis is divisible by two
in the algebraic integers. Indeed $y$ is even
and
\[
                  J^2=(mx/4)G+(my/2)J
\]
is even. Multiplying the rotation with insertion
$L$ by a square root of the twist gives an
involution, so the same parity argument works
up to this invertible phase.
Multiplication by $\sqrt8,\sqrt2$, respectively,
therefore clears the dyadic denominators. Apply
the inverse odd local factors, integral at two,
and project to obtain the claim.

Consequently both projected vectors have at
least one square. Yet
\[
 8\|M D_c\|^2+2\|N D_c\|^2
          \le\|E_3 D_c\|^2+\|(E_4-E_3)D_c\|^2\le2 .
\]
Thus $\sqrt2 N D_c$ is a single signed coordinate,
lying on $E_4-E_3$. Its image under $S_2$ has
no component at local twist one by the support
of $M$. Applying the other Weyl factors gives
a zero vacuum entry for $S$, impossible. This
proves Theorem~\ref{thm:quarticdiff}.
\hfill$\square$%

\section{The dyadic trace of the dimension at conductor forty}
\label{sec:quarticfortynorm}

\begin{theorem}\label{thm:quarticfortynorm}
In Theorem~\ref{thm:quarticforty} one has
\[
               r=v_2(m)\ge5,\qquad v_2(D)=r+1 .
\]
Moreover $J$ is even and
$F(A)\equiv G\bmod 2^{r-3}$ in the based ring.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm:quarticdiff}, so $r\ge4$.
Set $\alpha=x+y\pi$, where $\pi=\sqrt2$,
and write $m=2^r e$ with $e$ odd. For
$Y=F(C_+)$ the four types of evaluations give
\[
 d(Y)=D/(m\alpha),\qquad
       \chi_A(Y)=\chi_H(Y)=0,\qquad
       G(Y)=\frac{mx}2-2x^2+my l ,
\]
with $\pi l$ the difference of the two $S$
entries as in Section~\ref{sec:quarticdiff}.
Indeed the sum of the entries is $1-2z$ and
the evaluations multiply them by the two
lengths $m(x\pm y\pi)$. In particular
$G(Y)\equiv2\bmod4$ since $ml\in2\Z$ and $y$
is even. By \eqref{eq:qdiffdyad},
\[
                         Z=D/2^{r+1}
\]
is integral at two.

Write $Z=\pi^j(b+c\pi)$ with $b,c\in\mathcal O$,
$b$ a unit and $j\ge0$. We claim
\[
                  b\equiv1,\qquad c\equiv0,1\pmod2 .
\]
Indeed take the automorphism $\sigma$ over
$\Q(\sqrt2)$ generating the unramified part
at two. Applying \eqref{eq:qdiffdyad} to the
simultaneous unit $U_\sigma$ minus the identity
gives $Z/\sigma Z\equiv1\bmod2$. Compare the
two coefficients after cancelling $\pi^j$.
It follows that
\[
 \Tr(Z/\alpha^2)\in4\Z_2,\qquad
          \Tr(Z/\alpha^2)\in8\Z_2\quad(j>0).
\]
In fact $\alpha^{-2}=1+4y^2-2xy\pi$ is
one modulo four. For $j=1,2$ the second
assertion uses even quadratic trace of $c,b$,
respectively, and for $j\ge3$ it is immediate.

Now the integrality of the based squared norm
of $Y$, after multiplication by $m^2$, says
\[
  2^{r+1}\Tr(Z/\alpha^2)
     +2m\big(x(G(Y)^2+2J(Y)^2)-4yG(Y)J(Y)\big)
                                      \in 2^{2r}\Z_2 .
\]
The first term has valuation at least $r+3$.
An odd $J(Y)$ would give the second valuation
$r+2$. With $J(Y)$ even the second valuation
is exactly $r+3$, which is less than $2r$.
Thus $j=0$ and $\Tr Z$ has valuation two.
Since $b^2-2c^2\equiv\pm1\bmod4$, the constant
coefficient of $1/Z$ is congruent to $\pm b$
modulo four. It follows that
\[
                 v_2(s)=v_2(\Tr(1/Z))-r-1=1-r .
\]
At $r=4$ the expression $s=5/8-X/m$ has
valuation at least $-2$, proving the first
assertion.

To see that $J$ is even on the entire order,
take any $L$ with $\chi_A(L)=0$. We have
$G(L)\equiv\chi_H(L)\equiv0\bmod2$.
In $2^{r-2}\tau(L^2)$ the dimension term is
\[
       \tfrac12\Tr\big((u+v\pi)^2/Z\big)
\]
by \eqref{eq:qdiffdyad}. It is even by the
scalar residue of $u$ and of $1/Z$ modulo
$\pi$. The term from $H$ is even, and the
quadratic term reduces to $J(L)^2$ modulo
two. Thus $J(L)$ is even. Subtracting a
multiple of the unit gives the claim.

Finally, on all eight characters we have
\[
      F(C_+)+F(C_-)=2G+4z(F(A)-G).
\]
The coefficient $4z$ has valuation $3-r$,
as required.
\end{proof}

\section{Matching the columns at three and at four}
\label{sec:quarticthreepole}

\begin{theorem}\label{thm:quarticthreepole}
In the notation of Section~\ref{sec:quarticlarger}
suppose
\[
             v_3(m)=1,\qquad 3\nmid h,
                \qquad \min(v_3(z),v_3(b))<0 .
\]
Then $h\mid2m$, $0\le c\le2$ and
\[
       S_{H,C_\pm}=2/h,\qquad V_{H,C_\pm}=2c/h .
\]
In particular neither of the two pairs
\[
      F_\pm=3(5\pm\sqrt5)/2,\qquad
      F_\pm=6(2\pm\sqrt2)
\]
can occur beside four.
\end{theorem}

\begin{proof}
Write $w=C_++C_-$, $\gamma=3S_3 w$,
$\beta=4SA$ and use $(a,b_0,r,r)$ for the
supplementary entries of $\beta$. We have
\[
  \gamma|_{\rm ind}=kP+e w,\qquad 2k+e=3,
                     \qquad \gamma\ \text{integral}.
\]
Indeed $A,H$ are isolated at three. For the
integrality use the invariant diagonal type
and the argument of Lemma~\ref{lem:localcolumns}.
At three start with $3Sw$, using the sum of the
two evaluations of a forgotten object divided
by the respective lengths. This sum is integral
after multiplication by three since $m/F_+$
belongs to the quadratic codifferent, as in
Lemma~\ref{lem:quarticloworder}.

The first twist moment gives
\[
             4k^2+2e^2\le\|\gamma_+\|^2\le6+4e .
\]
Here $\|\gamma\|^2=18$ and the rational average
at nonidentity twists is at least $-1/2$.
Thus $k=0,1$. At zero the local Weyl element
fixes $w$, and so does the entire local group
at three. Both $Sw,Vw$ would then be integral
there, contrary to the hypothesis on the two
vacuum entries. Thus $k=e=1$ and at most
four squares of $\gamma$ at twist one remain.

Write $Z$ for the part of $\beta_+$ off induction.
Since $b_0=-a-2r$, we have
\[
              \|Z\|^2\le4+2a-a^2-b_0^2-2r^2\le4
\]
as in Lemma~\ref{lem:qfivecol}, where $r\le0$.
But $\langle\gamma,\beta\rangle=6r$ since
$\beta$ is fixed at three. The supports meet
only at twist one, and on induction the
contribution is $4+2r$. Therefore
\[
                 4-4r\le 2\|Z\|\le4 .
\]
Equality gives $r=0$, $a=0,1$ and
\[
 \beta_+=P+a(A-H)+Z,\qquad
 \gamma_+=P+w-Z,\qquad \|Z\|^2=4 .
\]
In particular $T^2\beta=\beta$ by equality
in the first moment. Hence $VA=A$,
$V\beta_+=\beta_+$ and
$S\beta_+=2A+T\beta/2$.

Put $q=S_{H,C_\pm}$, the same at both labels.
The column $SH$ has support at twists of order
prime to three. Consequently
\[
       6q=\langle\gamma,SH\rangle
          =\langle\gamma_+,SH\rangle
          =8/h+2q+a/2-a^2/4-aS_{HH}.
\]
For the first equality $S_3$ fixes $H$ and
commutes with $S$. For the last use the
formula for $S\beta_+$ at $H$.
Now $S_{HH}=1-4/h+a/4-2q$ by the induction
sum. At $a=1$ we get $S_{HH}=9/4-16/h$,
so $h\le12$. Also $4\mid h$ since $S_{HA}=-1/4$,
and $8\nmid h$ by the reduction at $A$ in
Section~\ref{sec:quarticfour}. This contradicts
$h\ge8$ and $3\nmid h$.

Thus $a=0$ and $q=2/h$. By integrality of
$F_\pm q$ we get $h\mid 2m$. The same
calculation with $VH$ in place of $SH$
gives $V_{H,C_\pm}=2c/h$. Indeed $VH$ too
is fixed at three, and the $H$ entry of
$V\beta_+$ vanishes. Hence
\[
                  S_{HH}=1-8/h,\qquad
                  V_{HH}=1-8c/h .
\]
Use $I-V$ and $I+V-2S$ on $H$ to finish.

In each of the two examples $3\nmid h$ by
Lemma~\ref{lem:qbppartner} and $z=1/3$.
There is no divisor of $2m$ prime to three
and at least eight.
\end{proof}
\section{Trace restrictions beside a four and an eight}
\label{sec:quartictraceeight}

We continue with the quadratic pair and take
$h=8$. Throughout this section suppose $A,H$
have equal reduction at two and $t=2$ in
\eqref{eq:q4scalar}. Put $T_0=F(A)$ and let
$\mathcal O$ be the ring of integers of $K$
completed at two, allowing a product. We write
$d(L)$ for the dimension of a virtual class
and retain $d$ for the quadratic discriminant.

\begin{lemma}\label{lem:qtebase}
Under these hypotheses
\[
 c=2,\qquad S_{H,C_\pm}=V_{H,C_\pm}=0,\qquad
         2F(H)=T_0+\chi_H,\qquad \nu_2^H=T_0 .
\]
For $\chi_A(L)=0$ we have
\begin{equation}\label{eq:qtetrace}
          \Tr d(L)\in8\Z_2,\qquad
          \Tr d(L)^2\in16\Z_2 .
\end{equation}
Here and below the second trace is the trace
of the square.
\end{lemma}

\begin{proof}
As in Section~\ref{sec:quarticlarger},
$\beta=4SA$ has zero entries on the four
supplementary positions and $VA=A$.
Use the two columns $\beta,8SH$.
The argument for $c=2$ and the concluding
paragraph of Section~\ref{sec:quarticeightpole}
use only the common reduction of $A,H$ and
$t=2$. They give $V_{H,C_\pm}=0$,
$\nu_2^H=T_0$ and $8S_{H,C_\pm}=0,2$.
The second possibility is excluded by the
insertion at twist $-1$ in
Section~\ref{sec:quarticforty}. Thus $S_{HH}=1/2$
and evaluation gives the formula for $2F(H)$.
Now $\tau(T_0 L)=\Tr(d(L))/4$ is even since
$\chi_H(L)$ is even. Rotation parity gives
\[
        0\equiv\tau(T_0 L)\equiv\tau(F(H)L^2)
          =\Tr(d(L)^2)/8+\chi_H(L)^2/2\pmod2 .
\]
This proves both restrictions.
\end{proof}

\begin{theorem}\label{thm:quartictraceeight}
Under the hypotheses of this section, let
$v$ be the primitive norm of the quadratic
pair as in Section~\ref{sec:quarticlowmass}.
\begin{enumerate}
\item In conductor sixteen $v$ is even.
\item For conductors $(8,12,24)$ the integer
$dv$ has odd dyadic valuation. In this field
and in $(8,17,136)$ we have
\begin{equation}\label{eq:qtedim}
             \chi_A(L)=0\quad\Longrightarrow\quad
                              d(L)\in2\mathcal O .
\end{equation}
\item For $(8,12,24)$ with $d=8$ or $24$ and
$v$ odd, put $r=v_2(m)$. Then
\[
    r\ge5,\quad v_2(D)=r+1,\quad
    \chi_\pm(\nu_2)=(a\pm j\sqrt d)/2,\quad
           a\equiv4\bmod8,\quad 4\mid j .
\]
For $(8,17,136)$ with $d=8$, $v=1$ one has
$r\ne3$.
\end{enumerate}
\end{theorem}

\subsection{The two totally ramified fields}

In conductor sixteen use the uniformizer
$x=\sqrt{2+\sqrt2}$ and $v_x(x)=1$.
The automorphism $\sigma$ taking $x$ to
$\sqrt{2-\sqrt2}$ satisfies
$\sigma x/x=\sqrt2-1$. If $v$ is odd then
$v_x(D)$ is odd by determinant parity, since
$v_2(\disc K)=11$, $d=8$ and $h=8$.
Consequently $d(U_\sigma-1)$ has valuation two:
on every integral unit the action of $\sigma$
is trivial modulo $x^3$. But the trace of the
square of any element of valuation two is
eight modulo sixteen. Indeed its square agrees
with $x^4$ modulo $x^5$, and the different
exponent is eleven. This contradicts
\eqref{eq:qtetrace}.

For $(8,12,24)$ write $u=\sqrt2$, $q=\sqrt3$,
$w=(u+uq)/2$ and
\[
                   d(L)=a+bu+cq+ew
\]
in the integral basis of Section~\ref{sec:q24}.
For $\chi_A(L)=0$, $a$ is even, and
\[
             a^2+2b^2+3c^2+2e^2+2be\equiv0\bmod4
\]
by \eqref{eq:qtetrace}. Thus $c$ is even and
$b^2+e^2+be$ even, so $b,e$ are even. This
proves \eqref{eq:qtedim}. The valuation of
$D$ in uniformizer units must be even.
Otherwise $d(U_g-1)$ has valuation one for
some $g$, by the different argument in
Section~\ref{sec:quarticfour}. The local
different exponent is eight. Determinant
parity now gives $v_2(dv)$ odd.

For $(8,17,136)$ we have instead two copies
of the integers of $\Q_2(\sqrt2)$. All four
dimension positions meet $A$ by the block
sum of $\beta$ at two. Write $d(L)=2a+b\sqrt2$
with $a,b\in\Z_2\times\Z_2$. By
\eqref{eq:qtetrace} the sum of the entries of
$a$ is even and the sum of the two squares of
$b$ is divisible by four. This proves
\eqref{eq:qtedim} also in this case.

\subsection{The dyadic levels of the difference}

Take the fields and discriminants of the third
assertion and set
\[
     \pi=\sqrt{d/4},\quad F_\pm=m(x\pm y\pi),
        \qquad \chi_\pm=G\pm\pi J .
\]
Here $\pi^2=2$ or $6$, $x$ is odd and
$x^2-\pi^2 y^2=v$ is odd. In particular
$\|J\|^2=mx/(2\pi^2)$ requires $r\ge2$.
Now $z=2x/(mv)$ has a pole at two, so the
two locally conjugate characters meet the
other six in residue. Indeed the block sum
of $\beta$ puts all four dimension positions
in the block of $A$. Thus $G\equiv\chi_A\bmod2$,
and $\|G\|^2=mx/2$ is divisible by four by
the integral half-difference. This gives $r\ge3$.

For $r=3$ we adapt the argument of Section~\ref{sec:quarticdiff}.
Choose $L$ with $J(L)$ odd and $\chi_A(L)=0$.
Write $d(L)=2u$ by \eqref{eq:qtedim}.
Then
\[
       \Tr u,\quad \Tr(\pi u),\quad \Tr(u^2)
                       \quad\text{belong to }4\Z_2 .
\]
Use \eqref{eq:qtetrace} and the integral bases
above. Both coefficients of $m z_+$ in
$1,\pi$ are even at two, by parity on $G,J$.
If the two entries of $V C_+$ at the pair
were equal, we would again have
$\tau(\nu_2^{C_+} L)$ even. In
$\tau(F(C_+)L^2)$ the dimension term is even:
$\Tr(u^2(x-y\pi))$ is divisible by four.
The mixed term $2\pi^2 lG(L)J(L)$ is even,
where $\pi l$ is the difference of the two
$S$ entries and $ml\in2\Z_2$. The term
$(1-2z)(G(L)^2+\pi^2 J(L)^2)$ is odd.
This proves \eqref{eq:qdiffV}.

For the projection argument use
$\sqrt{8\epsilon},\sqrt{2\epsilon}$ with
$\epsilon=1$ at $d=8$, $\epsilon=-1$ at $d=24$.
Indeed the dyadic diagonal characters have
discriminant $8,-8$ respectively, since
$24=(-8)(-3)$. These factors give rational
entries on the two projected vectors by the
same Galois calculation. In clearing denominators
the common factor on the full columns is
$2\pi/(mv)$, and both
\[
        J^2=\frac{mx}{2\pi^2}G+\frac{my}2 J,
       \qquad G^2=\pi^2 J^2
\]
are even. Thus the argument also applies at odd
$y$. The contradiction from the single signed
coordinate on $E_4-E_3$ excludes $r=3$.

\subsection{The remaining valuation at conductor twenty-four}

Now let the conductors be $(8,12,24)$ and $r\ge4$.
Write $\alpha=x+y\pi$, $m=2^r f$ with $f$ odd and
$Z=D/2^{r+1}$. We have $Z\in\mathcal O$ by
\eqref{eq:qtedim} on $Y=F(C_+)$. Here
\[
       G(Y)=mx/2-2x^2/v+\pi^2 myl/2,\qquad
       J(Y)=my/2-2xy/v+mxl/2 .
\]
In the norm identity
\[
  2^{r+1}\Tr(Z/\alpha^2)+\frac{2m}v
    \big(x(G(Y)^2+\pi^2J(Y)^2)-2\pi^2yG(Y)J(Y)\big)
                                  \in2^{2r}\Z_2
\]
the first term is divisible by $2^{r+3}$
since $\Tr(\mathcal O)=4\Z_2$. Thus $J(Y)$
is even, $ml$ is divisible by four and
$G(Y)\equiv2\bmod4$. As in
Section~\ref{sec:quarticfortynorm} the second
term has valuation $r+3$ and $\Tr Z$ has
valuation two, since $\alpha^2\equiv1\bmod2$.

We check that $Z$ is a unit. The valuation of
$D$ in uniformizer units is even, so write
$Z=u^k W$ with $u=\sqrt2$ as above, $k\ge0$
and $W$ a unit. By \eqref{eq:qtedim} on $U_g-1$,
$gW\equiv W\bmod2$ for every $g$, since
$gu=\pm u$. In the basis $1,u,q,w$ this forces
the coefficient of $w$ even: the automorphism
fixing $u$ and negating $q$ sends $w$ to $u-w$.
Hence $W$ belongs to $\Z_2[u,q]$. For $k\ge1$
the constant coefficient of $u^k W$ would be
even. Thus $k=0$. Also $W^{-1}$ has odd constant
coefficient, since every sign conjugate of $W$
agrees with $W$ modulo two in $\Z_2[u,q]$ and
$W^2\equiv1$ there. We obtain
\[
             v_2(5/8-2x/(mv))=1-r ,
\]
excluding $r=4$.

Finally $J$ is even by the calculation with
$2^{r-2}\tau(L^2)$ in Section~\ref{sec:quarticfortynorm}:
for $d(L)=2u'$ the dimension term is
$\Tr((u')^2/Z)/2$, even. Rotation parity
on $J/2$ and $(G-\chi_A)/2$ gives
$4\mid j$ and $a\equiv4\bmod8$, since
their squared norms are even and odd,
respectively. This proves
Theorem~\ref{thm:quartictraceeight}.
\hfill$\square$%

\section{The pair of discriminant twelve and primitive norm six}
\label{sec:quartictwelvepole}

\begin{theorem}\label{thm:quartictwelvepole}
Keep the hypotheses of Section~\ref{sec:quartictraceeight}.
If $d=12$, $v=6$, then $v_2(m)=2$ and
$F_\pm\ne 4(3\pm\sqrt3)$. Also
$F_\pm=20(9\pm5\sqrt3)$ is impossible for
$(8,12,24)$, and for $(5,12,60)$ with
$\chi_\pm(\nu_2)=18\pm10\sqrt3$.
\end{theorem}

\begin{proof}
Write $F_\pm=m(x\pm y\sqrt3)$ and
$\chi_\pm=G\pm\sqrt3 J$. Here $x$ is a
multiple of three and both $x,y$ are odd
by $x^2-3y^2=6$. In particular $m$ is even
by $\|J\|^2=mx/6$. Since $z=x/(3m)$ has
a pole at two, both characters meet $A$
as in Section~\ref{sec:quartictraceeight}.
Hence $G+J\equiv\chi_A\bmod2$. Its squared
norm is $m(2x/3+y)$, divisible by four by
integrality of the half-difference with $\chi_A$.
At $m=4,x=3$ we have $\|G-J\|^2=4$ and
$(G-J+\chi_A)/2$ is an integral row of
squared norm two with unit coefficient one,
perpendicular to the dimension row. This
would give another simple of dimension one.

As before, on the eight characters
\[
              F(C_+)+F(C_-)=2G+4z(T_0-G).
\]
Now $T_0\equiv\chi_A\bmod2$ by
Lemma~\ref{lem:qtebase}. On the simultaneous
unit $U_g$ with $g$ interchanging the two
lengths, $G$ takes the value
$(x^2+3y^2)/6=x^2/3-1$, even. Thus $T_0-G$
has an odd coefficient and $4z$ is integral
at two. This proves $v_2(m)=2$.

Take $m=20$, $x=9$, $y=5$. At five the two
unramified factors of the pair each require
a single partner by Proposition~\ref{li:conductor},
after extending the unramified base.
They cannot pair together since $z=3/20$
has a pole. Each therefore meets a dimension
factor. If $K$ is unramified, this forces
$v_5(D)=1$ by the single-partner lemma.
All four $D_i/5$ have common nonzero residue,
by the simultaneous units since $5\mid y$.
But the remaining two dimension factors must
pair together, contrary to integrality of
their reciprocal sum. This excludes $(8,12,24)$.

In $(5,12,60)$ we have two ramified quadratic
dimension factors. Apply the calculation
of \eqref{eq:qfymeans}. Indeed we have the same
two blocks of size three, five is inert in
the field of the pair, $A,H$ are isolated at
five, and $\beta$ is zero on the supplementary
positions. Thus $5S_5 w$ has entry one on
each dimension position and the sum of the
two columns of $5S_5$ through a dimension
pair has entries four on it and zero on the
other pair. The inertia difference again has
even multiples of $\sqrt5$ as entries there,
hence zero by its projected norm. This gives
the zero expectation on the mode of conductor
five.

For the two evaluations in the statement
$b=1/5$, $z_+=z_-$ and $2s+Q=3/2$. The
half range of \eqref{eq:qrfhalf} and
\eqref{eq:q3diff} now give
\[
       \tfrac32\le\frac{3}{2\sqrt5}
              +\sqrt{\tfrac13-24/144}
              +\frac2{\sqrt{60}}+10^{-7}<1.338 .
\]
This is impossible.
\end{proof}
\section{The bounded calculation beside four}
\label{sec:quarticfourbound}

\begin{theorem}\label{thm:quarticfourbound}
Suppose four is a codegree in the simple
commutative spherical case of quartic degree
and even norm. Use the notation of
Section~\ref{sec:quarticlarger}. Then
$h\in\{8,9,16,25,32\}$. Apart from
\[
  (5,8,40),\ d=h=8,\ c=2,\qquad
  (5,15,15),\ d=5,\ h=9,\ c=1 ,
\]
we have $4SA|_{\rm ind}=P$, $VA=A$, and
the following table gives all possibilities. We put
$x=hS_{H,C_+}$, $y=hV_{H,C_+}$, and write
$\chi_\pm(\nu_2)=(a\pm j\sqrt d)/2$.
\[
\begin{array}{c|rr|rrrrr|l}
 K&h&c&d&v&X&Y&m&(a,j)\\\hline
(5,8,40)&16&2&5&5&5&1&5&(3,1)\\
&16&2&5&5&10&4&8&(8,4)\\
&16&2&5&5&10&4&9&(18,8)\\
&16&2&5&5&10&4&10&(6,2),(14,6),(22,10)\\
&16&2&8&2&4&1&8&(4,2)\\
&16&2&8&2&4&1&10&(4,1),(8,3)\\
&25&1&5&5&10&4&9&(18,8)\\
&32&6&8&1&6&2&24&(16,6)\\\hline
(5,20,20)&16&2&5&5&10&4&9&(18,8)\\\hline
(8,16,16)&8&2&8&2&4&1&8&(0,0),(4,2)\\
&8&2&8&2&4&1&16&(4,0),(8,2),(12,4),(16,6)\\
&8&2&8&2&4&1&18&(4,1),(8,3),(12,5)\\
&8&2&8&2&20&7&40&(56,20)\\
&8&2&8&2&20&7&50&(76,27)\\
&8&2&8&2&20&7&56&(80,28)\\
&8&2&8&2&20&7&64&(92,32)\\
&16&2&8&1&6&2&32&(36,12)
\end{array}
\]
We have $(x,y)=(0,0)$ except for the
following allowances:
\[
\begin{array}{c|l}
(h,m)&(x,y)\\\hline
(16,8)&(0,0),(4,0),(4,4)\\
(32,24)&(8,0)\\
(16,32)&(0,0),(2,0),(2,4),(4,0),(4,4),(6,0).
\end{array}
\]
\end{theorem}

Here are details of the exact calculation in
\rankfile{checks/quarticfourbound.py}{\nolinkurl{checks/quarticfourbound.py}}.
The output records the integer data of each
line, including both insertion entries. We use
only upper bounds and congruences on the
characters and the modular matrices.

\subsection{The range and the two dyadic blocks}

Theorem~\ref{thm:quarticconjugate} gives
the genuine quadratic pair. We set aside
$(5,8,40)$ with $d=h=8$ and conductor fifteen
with $h=9$. For the first use
Theorem~\ref{thm:quarticeightpole}. For the
second use odd isolation and
Theorem~\ref{thm:quarticninepole}.

For all other cases use $F_+<10^6$, $8\le h<10^4$,
$h\ne20$, $v_2(h)\ne1$ by the previous
sections. Enumerate $F_+$ as in
Section~\ref{sec:quarticbigpole}, replacing
$2000$ by $10^6$. Here $s<.5441$ by the
same argument, so $z>.0809$.
Use $h<2000$ if $mX\ge4000$, determinant parity
as in Section~\ref{sec:quarticlarger},
Lemma~\ref{lem:qbppartner} and
Lemma~\ref{lem:qnpfive}. Enumerate $a,j$ as
in Section~\ref{sec:quarticbigpole} and $c$
by \eqref{eq:q3rat}.

If $d$ is odd and $v_2(m)=1$, require $b=z$.
Indeed the two unramified positions must pair
with each other at two. A dimension partner
would give single partners at all the dimension
factors by the conductor argument of
Section~\ref{sec:quarticdyadic}, whereas $A$
meets the dimension orbit and has length four.
Thus $S_2w=w$ and we may use odd Bruhat as
for \eqref{eq:qnprone}.

If $d\equiv5\bmod8$, $z$ has a dyadic pole
and all four dimension positions meet $A$,
require
\[
                   4d\mid mX,\qquad
                  2j\equiv mX/d\bmod8 .
\]
Indeed the two locally conjugate positions
cannot be a block by themselves.
They therefore have rational residue at two,
so $J$ is even and parity on $J/2$ gives the
two requirements.

This test applies at once for a single dyadic
place. It applies also if $4S_{AA}=0$, since
$d\equiv5\bmod8$ precludes complete splitting.
In particular we can apply it early if for every
remaining $h$ under consideration at least one
of $h,m$ is divisible by eight and the upper
bound on $s$ at $t=1$ in
Section~\ref{sec:quarticfour} fails: then $t>1$
and $4S_{AA}=0$.

For a single place at two require $4\mid c$
if $v_2(h)=2$. Indeed the first part of
Section~\ref{sec:quarticsquarefour} uses only
this valuation and gives $V_2P=P$. Thus
$c/h$ is integral at two: on averaging the four
dimension entries of $VH$ we may drop $V_2$,
and the remaining four entries are equal by
the diagonal action and integral by
Theorem~\ref{thm:localintegral}. For $36,100$
use also Theorem~\ref{thm:quarticsquarefour}.
When $h$ is a power of two in this single-place
case, $A,H$ must meet as in
Section~\ref{sec:quarticlarger}. Indeed a
separate block of $H$ must contain both
quadratic positions, and the block sum with
$P+A$ on $SH$ is impossible.

\subsection{The scalar calculation}

Use
\[
 \begin{gathered}
 s=3/4-1/h-z,\qquad Q=1-c/h-b,\qquad
 L=s^2+1/4+4/h^2+2z^2,\\
 s\ge1/4,\qquad 2L\le1+s,\qquad
 Q^2+4c^2/h^2+2b^2\le1,\qquad
 Q^2/s+c^2/h+E\le8 .
 \end{gathered}
\]
These follow from the first moment, the
projection of $Vx$ with $x=P/2$ and Parseval
on $\nu_2$. Use the lower bounds
$1-2s,3L-1-s,4s-3+2(1-s)^2/(1-L)$ for $Q$
from Section~\ref{sec:quarticfour}. Use
\eqref{eq:q4scalar} at $t=2$,
\eqref{eq:q3a}--\eqref{eq:q3c} with $W\le
1/10+10^{-40}$ and \eqref{eq:q3diff}, with
the lists of coefficients of
Section~\ref{sec:quarticfour}.

For $3\nmid m$ the vector $w=C_++C_-$ is
fixed at three. Indeed $S_3w$ is integral
by the codifferent argument of
Theorem~\ref{thm:quarticthreepole}. Its squared
norm and the sum on induction are two, so
it has two entries one on induction. These
must be on the pair by the diagonal action
and isolation of $A$. Thus if also $3\nmid h$
we have $R=s$. Use
Theorem~\ref{thm:quarticthreepole}
whenever applicable.

The calculation first restricts $Q$ to an
interval, rounding outwards on the grid of
step $10^{-8}$ as for \eqref{eq:q3diff}.
For an upper bound use $R\ge s+(Q-1)/2$
in \eqref{eq:q3b}. The interval must meet
$1-b\pm\sqrt{(8-E)/h}$ by Parseval.
We get $16373$ choices including the two
evaluations on the quadratic pair and $c$.

\subsection{The two matrices}

Use the vectors $A,H,w$ and write
\[
 (u,l,r)=4(S_{AA},S_{AH},S_{A,C_+}),\quad
 (u',l',r')=4(V_{AA},V_{AH},V_{A,C_+}).
\]
Both triples are integral, with the second
even by insertion parity. The entries at $C_-$
are the same. Use the five triples of
Lemma~\ref{lem:qfivecol} for the first and
\[
             u'+l'+2r'=4,\qquad
              (u')^2+(l')^2+2(r')^2\le16
\]
for the second. Apply Lemma~\ref{lem:qtwocol}
if $v_2(h)=2$, and require $u$ even if
$\max(v_2(h),v_2(F_+))>2$ by reduction at $A$.
Use $t=1+(u'-2u)/4>0$ in
\eqref{eq:q4scalar} and
Lemma~\ref{lem:qbphalf} at $t=2$.

The $S$ columns at the three vectors have the
following entries, with one column of the
operator per row of the array and just one
of each set of identical entries shown:
\[
 \begin{array}{c|cccc}
    &P_i&A&H&C_\pm\\\hline
 A&1/4&u/4&l/4&r/4\\
 H&1/h&l/4&1-l/4-(4+2x)/h&x/h\\
 w&z&r/2&2x/h&1-2z-r/4-x/h
 \end{array}
\]
Use the induction sum. For $V$ use $(u',l',r')$ in place of $(u,l,r)$,
replace $x,z$ by $y,b$ and the vacuum numerators
$1,1$ by $0,c$, and use $4c$ on the diagonal at $H$. Require $hl,hl',mr,mr'$ divisible
by four, $x,y$ multiples of $h/\gcd(h,m)$
in $[-h,h]$. Indeed the two lengths have
content $m$. For odd $h$ or odd $mv$ require
equality at each off-diagonal with a
corresponding isolated endpoint, by isolation
at two and odd Bruhat away from two, using
the rational entries.
For even $h$ require $y,hl'/4$ even.

When $A,H$ meet at two impose
\[
 2c\equiv h+4\bmod8,\quad
 hl/4\equiv u,\quad x\equiv r\bmod2 ,
\]
\[
  4u+h^2 l/4\equiv2(u'-hl'/4),\qquad
  4r+hx\equiv2(r'-y)\pmod8 .
\]
Use \eqref{eq:fourhalf} and the same
half-difference with insertions $A,C_+$.
Then $8\mid h$ also requires integral $t$.
Besides the power-of-two case above, impose
this meeting at a single place for even $h$
if $mv$ is odd or $1/h+z$ has a dyadic pole:
a separate block would have to consist of
$H$ and both $C$'s, impossible.
Use it also in $(8,17,136)$ when $h=d=8$,
$z=1/4$ and $u=0$. Here the block sum of
$\beta=4SA$ puts all four dimension positions
in the block of $A$. A separate block of $H$
would have to contain both conjugates, but
$1/8+1/4$ is not integral at two.

Write $I=\operatorname{diag}(1,1,2)$ for the
Gram matrix of $A,H,w$, and $B_S,B_V$ for
the forms given by the arrays on these vectors.
Use the projected Gram matrices $G_S,G_V,G_{4S-V}$
of the images, initially using the four
orthogonal vectors $P,A,H,w$ for projection.
When $u'=4$ we have $VA=A$ and we add the
projection on $Z$, where
\[
  \beta_+=P+uA+lH+rw+Z,\qquad
    \|Z\|^2=4+2u-u^2-l^2-2r^2
\]
by the two moments at $A$.
Indeed $Z$ is fixed by the upper triangular
group, with its scalar products given by
$S\beta_+=2A+T\beta/2$ and $V\beta_+=\beta_+$
as in \eqref{eq:qepbeta}. At norm zero
impose vanishing of these scalar products
with $Z$. We require
\[
 \begin{gathered}
  I+B_V\pm 2B_S\succeq0,\qquad I+B_S-2G_S\succeq0,\\
  I-G_V\succeq0,\qquad 5I+4B_V-G_{4S-V}\succeq0
 \end{gathered}
\]
as in Section~\ref{sec:quarticlarger}.

There is one more test involving only a
single unknown. A row $(p,a_0,b_0,c_0)$ in
either array gives an integral virtual class
by forgetting or by second rotation with
insertion. Its character values are the four
conjugates of $pD$ and
$4a_0,hb_0,F_\pm c_0$. Hence for any two rows
\[
  pp'\Tr D +4a_0a_0'+hb_0b_0'+mXc_0c_0'\in\Z .
\]
Intersect the corresponding arithmetic
progressions for $\Tr D$ starting with
multiples of $\operatorname{lcm}(4,h,m)$ times
a trace divisor. Indeed $D$ is divisible
by each of $4,h,m$. Take the divisor four
for $(8,16,16)$ and $(8,12,24)$ by the
integral bases, two for other fields ramified
at two by wild ramification, and one otherwise.
These conditions leave $181$ possibilities.

\subsection{Eight and nine}

When $h=8$ and the meeting is imposed,
use Lemma~\ref{lem:qtebase} and
Theorems~\ref{thm:quartictraceeight}
and~\ref{thm:quartictwelvepole} at $t=2$.
Also exclude
\[
 (u,l,r,x,u',l',r',y)=(2,0,-1,1,4,0,0,2)
               \qquad\text{at }z=1/4 .
\]
Indeed the two-column argument through
\eqref{eq:qepinv} uses just these entries
and the meeting at two. The signed coordinate
there would have zero vacuum entry. This leaves
$90$ possibilities.

Finally take $h=9$ with $3\nmid m$.
In the ramified cases remaining here $K$ is
biquadratic and the pair has valuation zero
or $1/2$ at three, the latter only if $3\mid d$.
Apply Lemma~\ref{lem:qones3} at $(2,1)$,
halving the term unramified at three in
\eqref{eq:q3a}. This removes all these cases.

Suppose now that three is unramified in $K$.
The other supplementary labels are isolated
at three by their lengths.
On the dimension positions
$9S_3$ acts by a symmetric translation matrix
with four integral entries in the first column,
of sum eight, squares summing to at most eighty,
each $-1$ modulo three. Require the three
nontrivial eigenvalues of this matrix divided
by nine to belong to $[-1/3,1]$.

For an eigenvalue $u_3$ put $g=(1+3u_3)/4$.
The weight of this Fourier vector on the local
fixed space is at most $g$ by the spectrum
$1,-1/3,0$. For the directions $(l,n)$ of the
polygon in Section~\ref{sec:quarticlarger},
replace the corresponding $H=H_\eta(l,n)$ in
\eqref{eq:q3a} by
\[
 \frac{1-g}3H+\sqrt{g(gH^2-2dT_0^2)},\qquad
 T_0=
 \begin{cases}
 (2lY+n(aY-jX))/(2mv)&\eta=\eta_d,\\
 0&\text{otherwise}.
 \end{cases}
\]
This is \eqref{eq:q4local} with the projection
of \eqref{eq:q3diff} taken entirely on the
fixed space, since $C_+-C_-$ is fixed there.
Indeed for weight $g_0$ the image of that part
has squared norm at most $g_0H^2$ and the
projection costs $2dT_0^2$. The resulting
upper bound increases with $g_0$.
This gives the $35$ entries, counting all
choices of $a,j,x,y$, in the theorem.
\hfill$\square$

\section{The nine at conductor fifteen}
\label{sec:quarticfifteen}

\begin{theorem}\label{thm:quarticfifteen}
In the setting of Section~\ref{sec:quartictwenty},
the conductor of $K$ cannot be fifteen if $h=9$.
\end{theorem}

Suppose otherwise. By Theorem~\ref{thm:quarticninepole}
we have $f=F_+\ge10^8$, $v_3(D)\ge3$ and both
quadratic positions meet the nine and the four
dimension positions at three. We use $x=P/2$,
$S,V,U,s,Q,R,W$ of Section~\ref{sec:quarticthird}
and $z,b,z_\pm$ of Section~\ref{sec:quarticlarger}.
In particular
\[
      s=23/36-z,\qquad Q=8/9-b,\qquad
      u=U_{0,C_+},\quad u'=U_{0,C_-}.
\]
We shall keep $u$ in the third indicator. This
allows for the possibility that $f$ is comparable
to $\sqrt D$.

\subsection{The column at nine}

The integral column $9SH$ vanishes at $A$,
is one at the dimension labels and has entries
$e,j,j$ at $H,C_+,C_-$. Here $3\mid e$ by
comparing evaluations of $F(H)$ at $H$ and the
dimension character, since $3\mid D/9$.
The induction sum and first moment give
\[
      e+2j=5,\qquad 4+e^2+2j^2\le27+6e,
\]
as in Section~\ref{sec:quarticsquarefour}.
Thus $e=3$, $j=1$. The $V$ entries at $H$ on
induction agree with those of $S$ by odd Bruhat.

Write $Z=ST^3S$. On the four dimension positions
the entries of $9ZH$ are all $k=\chi_H(\nu_3)$
by the rational character and insertion.
The entry at $A$ is zero by isolation, the entries
at the two quadratic labels agree by conjugation
fixing $\zeta_3$, and we denote them by $j'$.
With $M=9Z_{HH}$ we have
\[
  4k+M+2j'=9,\qquad k,M,j'\in\Z[\zeta_3],
  \qquad k=(3i_0+i\sqrt3\,i_1)/2
\]
with $i_0,i_1$ integers of the same parity, by
Corollary~\ref{li:support} and Proposition~\ref{li:rotation}.
In fact $M\in3\Z[\zeta_3]$. Evaluate the insertion
$\nu_3^H$ at the dimension character and at $H$,
obtaining $Dk/9$ and $M$, respectively.
Compare the two coefficients in the basis $1,\zeta_3$
separately, as $K$ is real. At a common residue of
these characters both coefficients of the former
vanish, so both rational integral coefficients
of the latter are multiples of three.
Also $M\equiv1\bmod 2$ and $\Re M\ge0$,
the latter by $L_3=U-S+(I-V)/2\succeq0$ at $H$.
Thus $M=3i_2+i\sqrt3\,i_3$ with integers
$i_2\ge0$, $3\mid i_3$, and $i_2-i_3$ odd.

By the induction sum and conjugacy the supplementary
entries of $\beta=4SA$ are $(a,0,-a/2,-a/2)$.
They are integers. The first twist moment as
in Section~\ref{sec:quarticfour} bounds the squared
norm of $\beta$ at twist one outside induction
by $4+2a-3a^2/2$, so $a=0,2$.
The column $ZH$ is fixed away from three and
orthogonal to $\beta=4S_2 A$ by $S_{AH}=0$.
Their supports meet only at twist one. Hence
\[
  4|k|^2+|M|^2+2|j'|^2+
      \frac{|4k-aj'|^2}{4+2a-3a^2/2}\le81 .
\]
If $\Re k\ne0$ this leaves, up to conjugation,
\begin{equation}\label{eq:qftcomplex}
         k=(3+i\sqrt3)/2,\qquad
         M=3\quad\text{or}\quad -3i\sqrt3 .
\end{equation}
Indeed substitute $|i_0|,i_2\le3$,
$0\le i_1\le5$, $i_3=0,\pm3$ in the displayed
inequality. The calculation is included in
\rankfile{checks/quarticfifteencomplex.py}{\nolinkurl{checks/quarticfifteencomplex.py}}.

For $\Re k=0$, the form $L_3$ on $x,H$ gives
\[
   \begin{pmatrix}
       R-s+(1-Q)/2 &-1/3\\
       -1/3&\Re M/9
   \end{pmatrix}\succeq0 .
\]
Thus $0<\Re M\le9$. By the induction sum and
$U_{0,A}=1/4$ we obtain, in this case,
\begin{equation}\label{eq:qftnine}
      R+u+u'=3/4,\qquad R\ge s+(Q-1)/2+1/9 .
\end{equation}

\subsection{The quadratic Fourier vector and the difference}

For $\Re k=0$ we prove the three strict bounds
\begin{equation}\label{eq:qftthree}
         W>.145,\qquad 2W+u>.48,\qquad W+u>.19 .
\end{equation}
For either case let $E$ be the unit Fourier vector of conductor
five on the dimension orbit, with positive
vacuum coefficient, and put
$G=(C_--C_+)/\sqrt2$. For the triple
$\mathcal T=(S,V,U)$ write
\[
      v=\langle E,\mathcal T E\rangle,\qquad
      c=\langle G,\mathcal T E\rangle/\sqrt2
              =(z-2/f,b-2z_+,u'-u).
\]
Indeed on induction the entries from a dimension
label are the corresponding conjugates of the
vacuum entries. For $U$ use the insertion formula
with the real parts of third rotations at
twist one, as in Section~\ref{sec:quarticthird}.

Both vectors have twist one and diagonal type
the quadratic character of conductor five.
On this whole type the three compressions are
commuting self-adjoint operators with joint
spectrum in the convex hull of
\begin{equation}\label{eq:qftvertices}
    t=\frac{\pm1}{\sqrt5}
          (aj,-a'j,-aj'),\qquad
    \begin{aligned}
    (a,a')&=(1,1),(-1/2,1),(0,-1),\\
    (j,j')&=(1,1),(-1/3,1),(0,-1/2).
    \end{aligned}
\end{equation}
Indeed use the local factors as in
\eqref{eq:qrfhalf} and Lemmas~\ref{li:projection} and~\ref{li:shell}, \cite[Lemmas~3.11 and~7.5]{R7}.
The factor at five is a common self-adjoint
contraction divided by $\sqrt5$, with multipliers
$-1$ at two and three. The two displayed lists
come from the local factors at two and three.
Zero factors and the remaining common contraction
are covered by the convex hull.

For $\Re k=0$ take $\lambda=0,2,4$, and put
\[
     h_0=\max(1-\lambda/2,0),\qquad
     L=(l,n,1),\qquad B=(-l-h_0,-n-h_0/2,-\lambda/2).
\]
The following weights give
\begin{equation}\label{eq:qftcost}
   L\cdot v+B\cdot c\ge-\xi-\theta .
\end{equation}
\[
\begin{array}{c|rr|rrr|r}
 \lambda & l&n&\xi&\theta&\rho&
   \Delta
   \\ \hline
 0&2&1.9&1.17&.47&1.15&.002\\
 2&1.1&1&.48&.1&.4&.004\\
 4&2.8&2.8&1.69&.26&1.2&.009
\end{array}
\]
The last column gives strict lower bounds for
\[
 \min_t\{L\cdot t+\xi-(B\cdot t-\rho)^2/(8\theta)\}
\]
by substitution in
\eqref{eq:qftvertices}, using $2.23606<\sqrt5<2.23607$.
The same inequalities hold on the convex hull
by concavity. Hence for the compressed triple
\[
 L\cdot v+\xi\ \ge\
          \|(B\cdot\mathcal T-\rho I)E\|^2/(8\theta)
       \ \ge\ (B\cdot c)^2/(4\theta)
\]
by projection on $G$, giving \eqref{eq:qftcost}.

Invert at the vacuum as in \eqref{eq:q3b},
keeping the quadratic term. The two faithful
characters have imaginary phases at two, giving
\[
      4W\ge ls+nQ+R+L\cdot v
       -\frac2{\sqrt{15}}\max\{3/2,\sqrt{l^2+n^2}\}
       -10^{-7}.
\]
Add $\lambda u$ using \eqref{eq:qftnine}.
For the resulting coefficient $1-\lambda/2$
of $R$ use $R\ge25/36-z-b/2$ or $R\le1$
according to sign. Thus by \eqref{eq:qftcost}
\begin{align*}
   4W+\lambda u
     &\ge 23l/36+8n/9+3\lambda/8
             +1-\lambda/2-11h_0/36-\xi-\theta\\
     &\quad-\frac2{\sqrt{15}}\max\{3/2,\sqrt{l^2+n^2}\}
          -10^{-7}-2|B_1|/10^8-2|B_2|\sqrt{8/10^8}.
\end{align*}
Here $B_1,B_2$ are the first two entries of $B$
and $|z_+|\le\sqrt{8/f}$ by Parseval.
The three right sides exceed $.582,.981,.767$,
respectively, proving \eqref{eq:qftthree}.

\subsection{The complex alternatives at the nine}

Assume now \eqref{eq:qftcomplex}. We first show
\begin{equation}\label{eq:qftsep}
                        2s-Q>5/18 .
\end{equation}
Write $v,c$ for the vectors in the preceding
subsection. Take $t=.523$, $L=(2/3,t+1/6,0)$,
$B=(-1,-t,0)$ in \eqref{eq:qftcost}.
The same proof with $\rho=.366$, $\theta=.092$
uses
\[
   \xi=\max_{v'\text{ in }\eqref{eq:qftvertices}}
        \{(B\cdot v'-\rho)^2/(8\theta)-L\cdot v'\}.
\]
By inversion on $S,V$ the two faithful contributions
cost at most $2\sqrt{4/9+(t+1/6)^2}/\sqrt{15}$.
Thus if $2s-Q\le5/18$ then
\[
 \frac{23}{36}+\frac{8t}{9}
 \le \frac5{108}+\xi+\theta+
       \frac{2\sqrt{4/9+(t+1/6)^2}}{\sqrt{15}}
       +10^{-7}+2\cdot10^{-8}+.000566t ,
\]
which fails by more than $.0009$. Here
$|2z_+|\le2\sqrt{8/f}<.000566$.
This proves \eqref{eq:qftsep}.

In the following paragraph work on the full
upper triangular invariant space, with
$S,V,U$ denoting the compressions there.
The column at $A$ gives $a=0$ and $VA=A$.
Indeed $V_{AA}\in\{-1,0,1\}$ by the induction
sum, the two equal half-integral $V$ entries to
the quadratic labels, $V_{AH}=0$ and $V_{0A}=0$.
The value $-1$ contradicts the induction sum
by contraction. With $N=I+V-2S\succeq0$ we have
$\langle x,NA\rangle=-1$ and
$\langle x,Nx\rangle<13/18$ by \eqref{eq:qftsep}.
Consequently $1+V_{AA}-a/2>18/13$, as claimed.

At the nine take the four local summands at
three in \eqref{li:trivial}, with joint values
\[
    (S,V,U)=(1,1,1),\ (-1/3,-1/3,1),\
                                      (0,0,-1/2),\ (0,0,0).
\]
These are the local values on $H$ since it is
fixed away from three. Put $J=\sqrt3(Z-Z^*)/(2i)$,
also compressed. On the span generated by $H$
the operator $J$ is supported on the third summand,
of level nine, and has norm at most $3/2$. This
follows by the lower unipotent averages of
Lemma~\ref{li:shell}. On frequencies of exact order
nine the sine has modulus $\sqrt3/2$, and the
average is zero on every other frequency.
Write $a_0,b_0,c_0,d_0$ for the four squared
projection norms of $H$. Then
\[
 a_0-b_0/3=1/3,\qquad a_0+b_0-c_0/2=\Re M/9 .
\]
If $M=3$ we have $c_0=8b_0/3$,
$b_0\le1/6$ and $\langle H,JH\rangle=0$.
The three vectors
\[
          N^{1/2}A,\quad (I-U)H,\quad JH
\]
are orthogonal. Indeed the first is fixed
locally at three by isolation. For the other two their pairing is
$3\langle H,JH\rangle/2=0$.
Their squared norms are $2$, $9c_0/4+d_0\le1$
and at most $9c_0/4\le1$. Pairing $N^{1/2}x$
against them gives $-1,-1/3,1/3$ respectively
by \eqref{eq:qftcomplex}, since $N$ acts as
one on the last two local summands.
Thus $1+Q-2s\ge1/2+2/9=13/18$,
contrary to \eqref{eq:qftsep}.

We are left with $M=-3i\sqrt3$. Then the local
weights of $H$ are $(1/3,0,2/3,0)$. Its two
components pair with $x$ by $2/9,-2/9$.
At $A$ use the dyadic list of \eqref{li:trivial}.
Since $S_{AA}=0,V_{AA}=1$, the weights on
$(1,1,1),(-1/2,1,-1/2)$ are $1/3,2/3$,
and their pairings with $x$ are $1/3,-1/3$.
These four vectors are mutually orthogonal,
since the two locally fixed components have
inner product $\langle A,H\rangle=0$.
Projecting $x$ onto them uses squared lengths
$4/27,2/27,1/3,1/6$, respectively. The residual
has squared length $5/18$, giving
\begin{equation}\label{eq:qftresidual}
 (s,Q,R)\in(43/108,35/54,13/36)+\tfrac5{18}\mathcal P,
\end{equation}
where $\mathcal P$ is the convex hull of the five
vertices of \cite[Lemma~3.11]{R7}.

\paragraph{Four contributions to the second indicator norm.}
Let $B=(s,Q,R)$ and retain $v,c$ as above.
For a faithful character $\eta$ with $\eta(2)=i$
write $F=(X,Y,Z_0,U_0,V_0)$ for twice the real
parts of the three Fourier coefficients at
$\eta$, followed by twice the imaginary parts
of the first two, choosing the convention in
which the phase for $V$ is $i$.
For coefficients $x_1,x_2,x_3,x_4,x_5$ use
\begin{equation}\label{eq:qftfaithful}
 \left|\sum x_iF_i\right|\le
 \frac{\max\big\{3|x_3|,\,
   2\sqrt{(a x_1+d x_5)^2+(a x_4-d x_2)^2}\big\}}{\sqrt{15}},
\end{equation}
taking the maximum also over $(a,d)=(1,1),(-1/2,1),(0,-1)$.
Indeed use the two dyadic entries on each local
summand and the common complex coefficient,
with multiplier $i$ on the second entry.
The third operator uses the orthogonal ternary
support and has the bound of
Section~\ref{sec:octthird}.

Vacuum inversion gives $4W=R+v_3+Z_0$ and
$2u=7/12-R-c_3$ by the induction sum.
Up to errors at most $10^{-40}$ in each of
the first two entries,
\begin{equation}\label{eq:qftaffine}
 (s+v_1+X,Q+v_2+Y,s+c_1,Q+c_2)
   =(0,0,23/36-2/f,8/9-2z_+).
\end{equation}
Write $P_i',T_i'$ for the four pairs
\[
 \begin{gathered}
 \tfrac14(s+v_1-X,Q+v_2-Y),\qquad
 \tfrac14(s-v_1\pm U_0,Q-v_2\pm V_0),\\
 \tfrac12(23/36-s+c_1,8/9-Q+c_2).
 \end{gathered}
\]
Use the minus sign before the plus sign.
By inversion these are the reciprocal
codegrees and second evaluations divided by
the codegrees on the three nonprincipal
dimension rows and $C_-$.
Put $\mathcal E =1/9+\sum_i (T_i')^2/P_i'$.

Here are \rankfile{checks/quarticfifteencomplex.py}{rational certificates} for
\begin{equation}\label{eq:qftcomplexbounds}
  W>.123,\qquad 2W+u>.41,\qquad W+u>.21,\qquad
                   1.70<\mathcal E<2.70 .
\end{equation}
Take
\[
 \begin{aligned}
 t&=(1,3,.75,2),\qquad l=(.8,2.7,.45,.9),\qquad
       h=(1.15,5.1,.85,3),\\
 T_-&=1/9+\sum_i(2t_iT'_i-t_i^2P'_i),\\
 T_+&=1/9+\sum_i((l_i+h_i)T'_i-l_ih_iP'_i).
 \end{aligned}
\]
Check the thirteen linear forms
\[
  4W,\quad 4W+2u,\quad4W+4u,\quad T_-,\quad -T_+,\quad
         (T_i'-l_iP_i')_i,\quad (h_iP_i'-T_i')_i .
\]
Subtract a linear combination of the four left
sides in \eqref{eq:qftaffine}, using the first
four entries of the corresponding row in
\rankfile{checks/quarticfifteencomplex.py\#L112}{\nolinkurl{WEIGHTS}} in
\rankfile{checks/quarticfifteencomplex.py}{\nolinkurl{checks/quarticfifteencomplex.py}},
in ten-thousandths. Restore their right sides
with the indicated errors, using $2/f\le2\cdot10^{-8}$
and $|2z_+|<.000566$.
For the remaining terms in $B$ and $F$ use
\eqref{eq:qftresidual} and \eqref{eq:qftfaithful}.
For the coefficients $L,B'$ on $v,c$ use
\eqref{eq:qftcost} with the last two weights
$\rho,\theta$ in ten-thousandths and
$\xi=\max_{v'}\{(B'\cdot v'-\rho)^2/(8\theta)-L\cdot v'\}$
on \eqref{eq:qftvertices}.
These give strict lower bounds
$.494,.830,.870,1.77,-2.55$ and $.01$ on
each of the last eight. In particular
$l_i<T_i'/P_i'<h_i$, so $T_-\le \mathcal E\le T_+$,
proving \eqref{eq:qftcomplexbounds}.

\subsection{The sizes of the simples}

We give the size argument for both columns at once.
The common bounds are $W>.123$, $W+u>.19$
and $2W+u>.408$.
As before $F_+F_-=m^2$. The six lengths outside $D,f$
are below $4000$. Indeed $Q\ge2s-1/2$ by
\eqref{eq:q4scalar}, or directly by $I+V-2S$ on $x,A$.
Hence
\[
    37/18-4z\le2s+Q\le2/\sqrt3+2/\sqrt5+10^{-7}
\]
by \eqref{eq:q3a}, giving $z>.0015$ and $F_-<700$.
For the other dimension lengths use Lemma~\ref{lem:quarticpositive}.
Consequently
\[
         10^{-6}\sqrt D < f\le f F_-\le\sqrt{N_K(D)}
                          <7100\sqrt D .
\]
If the first inequality failed, the three signs in
the tail of $\chi_A$ would give $W\le1/10+10^{-40}$
by the proof of \eqref{eq:qrften}, contrary to $W>.123$. The upper bounds are those
of Section~\ref{sec:quarticthird}.

For a simple $X$ put
\[
     d_X=\FPdim(X),\quad c_X=\chi_+(X),\qquad
     t_X=d_X/\sqrt D,\quad q_X=c_X/\sqrt f .
\]
All simples are self-dual. By character inversion and
$\Re\nu_3(X)\le N_{XX}^X$ we have
\begin{align}
     |N_{XX}^Y-t_X^2d_Y-q_X^2c_Y|&<64,
                      \label{eq:qftproduct}\\
     (W-t_X^2)d_X+(u-q_X^2)c_X&<128 .
                      \label{eq:qftindicator}
\end{align}
Indeed in the first sum the six remaining character
values at $Y$ have modulus less than $64$ and the
weights sum to at most one. For the indicator use
Cauchy--Schwarz on the other six entries of the
vacuum column of $U$. The sum of the corresponding
squared character values at $X$ is less than $4000$
by column orthogonality.

Call $X$ small if $t_X<.34$, large otherwise.
Since $|c_X|\le\sqrt f$, \eqref{eq:qftindicator} and
$D>10^{200}$ give
\[
 \begin{array}{ll}
       d_X<300\sqrt f,\quad t_X^2<10^{-90}
                                      & (X\text{ small}),\\
       t_X^2>W-10^{-40}               & (X\text{ large}).
 \end{array}
\]
There is a large simple by the sum of the squares.
If all seven nonunits were large, the three signs
in the tail of $\chi_A$ would force one dimension
to be at least twice the smallest nonunit dimension
minus one, contrary to $10(W-10^{-40})>1.2$.

Take a small $X$ of largest dimension. Then
$d_X^2\ge.34\sqrt D$, since otherwise the small
simples would form a proper nontrivial fusion
subcategory. Equation
\eqref{eq:qftindicator} gives $|c_X|>.06d_X$,
so $q_X^2>10^{-7}$. Thus $c_Y>-10^{16}$ for
every $Y$ by \eqref{eq:qftproduct}, since
$t_X^2d_Y\le300^2 f/\sqrt D<6.4\cdot10^8$.
Orthogonality $\sum_Y t_Y c_Y=0$ gives
$|c_Y|<3\cdot10^{17}$ on every large position.

For small $Y$ with $c_Y\le0$, \eqref{eq:qftindicator}
gives $d_Y<10^{18}$. For $c_Y>0$ use $c_Y\le d_Y$.
If $q_Y^2\le.18$, the left side of
\eqref{eq:qftindicator} exceeds
$d_Y(\min(W,W+u-.18)-10^{-90})>.009d_Y$.
Hence any $d_Y\ge10^{18}$ exceeds $10^{46}$, since
$\sqrt{.18 f}>10^{46}$. The simples of dimension
below $10^{18}$ are closed under products and consist
only of the unit by simplicity. Thus for small nonunits
\begin{equation}\label{eq:qftsmall}
             q_Y>.42,\qquad q_Y^2>W+u-10^{-40}.
\end{equation}
For the last inequality divide \eqref{eq:qftindicator}
by $c_Y>\sqrt{.18 f}$ and use $d_Y/c_Y\ge1$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticfifteen}]
The three tail positions of $\chi_A$ cannot contain a
single large position by orthogonality to the dimension
row. A single small position is likewise impossible by
orthogonality to $\chi_+$. If all three are small,
one of their $q_Y$ is at least $.84-1/\sqrt f$ by the
same relation. Its square together with two terms
exceeding $.42^2$ already exceeds one.

All three are therefore large. Let $k$ be the number
of large simples. One of their $t_Y$'s is at least
twice the least of them minus $1/\sqrt D$, so
\[
      3\le k\le5,\qquad W<1/(k+3)+10^{-38}.
\]
At $W>.145$ we have $k=3$. If also $2W+u>.48$
then all four small nonunits have $q_Y^2>.31$,
which is impossible.

It remains to consider \eqref{eq:qftcomplex} with the bounds
$1.70<\mathcal E<2.70$ above. The large and
small nonunit sets have sizes $k$ and $7-k$.
Their $t_Y$ and $q_Y$ entries respectively exceed
$a=.35$ and $b=(43+2k)/100$, the latter by
\eqref{eq:qftsmall} and $2W+u>.408$.
Each list has sum of squares between $1-10^{-50}$
and one, by the bounds on the omitted entries.
Writing $\epsilon_Y=\nu_2(Y)=\pm1$, Parseval gives
\[
 8-\mathcal E =
   \left(\sum_{Y\ {\rm large}}\epsilon_Y t_Y\right)^2+
   \left(\sum_{Y\ {\rm small},\ Y\ne\one}
                    \epsilon_Y q_Y\right)^2+e,
                  \qquad |e|<10^{-26}.
\]
Indeed $\mathcal E$ accounts for the six other
character rows. The omitted sums are bounded by
$8\cdot10^{-45}$ and $8\cdot 3\cdot10^{17}/\sqrt f$.

For $m$ positive entries of minimum at least $c$ in
such a list, a sum with uniform signs has modulus at least
\[
 L(m,c)=(m-1)c+\sqrt{1-10^{-50}-(m-1)c^2}.
\]
Concentrating the excess squared mass on one entry
minimizes the sum by concavity. With both signs the
modulus is at most $B(m,c)=\sqrt{(m-1)(1-c^2)}-c$
by taking one term of sign opposed to the sum
and using Cauchy--Schwarz on the others. For $k=3,4,5$ direct
substitution gives
\[
 \begin{aligned}
 L(k,a)^2+L(7-k,b)^2 &>6.33,\\
 \max\{B(k,a)^2+7-k,\ k+B(7-k,b)^2\}&<5.11 .
 \end{aligned}
\]
Thus $\mathcal E<1.68$ or $\mathcal E>2.88$.
Both alternatives are impossible.
\end{proof}
\section{A parity calculation at conductor forty}
\label{sec:qfortyfive}

\begin{theorem}\label{thm:qfortyfive}
In Theorem~\ref{thm:quarticfortynorm}, suppose $r=5$.
Write $\pi l,\pi t$ for the differences of the two entries
at $C_+,C_-$ in the $C_+$ columns of $S,V$ respectively.
Then $ml/4$ is odd and $mt/8$ is even. If in addition
$J(\nu_2)\equiv4\bmod8$, then $G-J\equiv\chi_H\bmod4$.
In particular $m=32$ is impossible.
\end{theorem}

\begin{proof}
Use the notation of Section~\ref{sec:quarticfortynorm}.
Put $\phi=(1+\sqrt5)/2$, $Z=D/64$,
$\mu=\Tr(Z)/4$, $P_0=\Tr(1/Z)/4=10-x/e$.
In $Z=B+C\pi$ we have $B\in1+2\mathcal O$
and in fact $C\in2\mathcal O$. To see the latter,
the simultaneous units show that the ideal of $D$
is invariant. Away from two the only ramified prime
is five, of ramification index two, and
$\xi=(5+\sqrt5)/2$ has valuation $1/2$ there.
Thus $Z$ is a rational integer times $1$ or $\xi$
times a totally positive unit. Every such unit is
a square, since $\phi+\sqrt2$ is a unit with one
negative conjugate and its conjugates give all
signatures. This proves the claim by squaring.

Since $\mu$ is odd by Section~\ref{sec:quarticfortynorm},
write $B=B_0+4B_1\phi$ with $B_0,B_1\in\Z_2$.
The coefficient of $1$ over $\mathcal O$ in $1/Z$ agrees with
$1/B$ modulo eight. Thus
\[
     P_0\equiv B_0^{-1}-2B_1 B_0^{-2}
       \equiv\mu^{-1}\pmod4,\qquad
                 x\mu/e\equiv1\pmod4.
\]
Here $10-x/e\equiv x/e\bmod4$.

Write $Y=F(C_+)$ and, using $h$ locally for a numerator, put $z_+=(h+n\pi)/m$.
We have $G(\nu_2)\equiv2\bmod4$ by second
rotation parity on $(G-\chi_A)/2$, and
$4\mid J(\nu_2)$ by the same argument on $J/2$.
Consequently $h\equiv2\bmod4$, $4\mid n$.
Writing $Y'=\nu_2^{C_+}$ we have
\[
 J(Y)=my/2-2xy+mx l/2,\qquad
 J(Y')=my/2-2hy+mx t/2 .
\]
The former is even. The latter is divisible by four
by insertion parity on $J/2$, whose square
$(mx/16)G+(my/8)J$ is even. Thus
$\ell=ml/4,\ \theta=mt/8$ are integers.

For any class $L$ with $\chi_A(L)=0$, write
\[
 d(L)=2(u+v\pi),\qquad
 u=a+b_1\sqrt5,\quad v=c_1+d_1\phi,\quad
 G(L)=2k,\quad J(L)=2j,\quad \chi_H(L)=2q .
\]
The coefficients belong to $\Z_2$ by
\eqref{eq:qdiffdyad}, and $\rho=(a-k)/2$ is integral
by Theorem~\ref{thm:quarticfortynorm}.
Evaluation of $Y$ and $Y'$ gives
\begin{align*}
 \tau(YL)&=2k+\frac{x\rho-(y/2)\operatorname{tr} v+\ell j}{2e},\\
 \tau(Y'L)&=2k+\frac{(h/2)\rho+(n/4)\operatorname{tr} v+\theta j}{e},\\
 \tau(YL^2)&\equiv
 \frac{x}{2e}\big(a^2+5b_1^2+\operatorname{tr}(v^2)-k^2-2j^2\big)
                                                    \pmod {2\Z_2}.
\end{align*}
In the last line the omitted cross terms are
$-(y/e)\operatorname{tr}(uv)$ and $2\ell kj/e$,
both even. Integrality gives $b_1\equiv d_1\bmod2$.
Using $a^2\equiv k^2\bmod4$ and
$\operatorname{tr}(v^2)=2c_1^2+2c_1d_1+3d_1^2$,
the first line and second rotation parity give
\[
 \rho+(y/2)d_1+\ell j\equiv0,\qquad
 \rho+(n/4)d_1+\theta j\equiv c_1(1+d_1)+j\pmod2 .
\]

Take $L=Y$, so $u+v\pi=Z/(e\alpha)$.
Here $v$ is even, $a=(x\mu-y\operatorname{tr} C)/e
\equiv1\bmod4$, and $k=mx/4-x^2+my l/2\equiv-1\bmod4$.
Thus $\rho$ is odd. The displayed congruences imply
that $\ell,j$ are odd and $\theta$ is even.

For general $L$ we now have
$c_1(1+d_1)\equiv(y/2+n/4)d_1\bmod2$, with
$y/2+n/4\equiv J(\nu_2)/4\bmod2$. If the latter
is odd then $d_1,c_1,b_1$ are all even. Thus
$d(L)=2k+4W$ where the constant coefficient of
$W$ belongs to $\Z_2[\sqrt5]$. In particular
$\Tr(W/Z),\Tr(W^2/Z)$ are divisible by four.
The integrality of the squared norm now gives
\[
 0\equiv \tau(L^2)\equiv
   \frac{P_0 k^2}{4}
   +\frac{x(k^2+2j^2)-4ykj}{4e}+\frac{q^2}{2}
   \equiv\frac{k+j+q}{2}\pmod{\Z_2}.
\]
Subtracting a multiple of the unit extends
$G-J\equiv\chi_H\bmod4$ to all classes.

Finally let $m=32$. The projection at eight gives
$2\sqrt2 y/m\le1/4$, hence $(x,y)=(3,2)$.
On $D_c=C_+-C_-$ compress $S,V$ to twist one as
in Section~\ref{sec:quarticdiff}. The disjoint
local supports there give
\[
  \|4\pi[S]D_c\|^2+\|2\pi[V]D_c\|^2\le8 .
\]
The four dimension positions and the pair already
give $4+2\ell^2+4(n/4)^2+2\theta^2$, so $n=0$.
For $U=P-Z_1-2B'-2w$, with $Z_1,B'$ denoting
$Z,B$ of Section~\ref{sec:quarticforty},
$U+6w$ is fixed: it is twice the induction sum
minus $\beta_++2A$ and twice $B'+H-w$.
Consequently
\[
   -1\le\langle U,VU\rangle/24=1-6b\le1 .
\]
Thus $0\le b=h/16\le1/3$, forcing $h=2$.
Now $G(\nu_2)=6$, $J(\nu_2)=4$. The integral
row $(G-J-\chi_H)/4$ has squared norm
$\big(m(3x-4y)/4+8\big)/16=1$ and second
indicator zero. This is impossible since all
simples are self-dual.
\end{proof}

\begin{corollary}\label{cor:qfortythree}
The first Pell solution $x=3$ is impossible in
Theorem~\ref{thm:quarticfortynorm}.
\end{corollary}
\begin{proof}
Here $F_+/F_-<34$, so $F_+<34\cdot10^8$ by
Theorem~\ref{thm:quarticthird}. Thus the proof of
\eqref{eq:qrften} gives $W\le1/10+10^{-40}$.
Use \eqref{eq:q3b} at $(3,1)$:
\[
      3s+Q+R\le .4+2/\sqrt5+2/\sqrt8+4/\sqrt{40}
                          +10^{-7}<2.635 .
\]
By \eqref{eq:q4scalar} the left hand side is at
least $7s-5/4$. Since $s=5/8-6/m$ we get $m<96$.
The only remaining multiple of $32$ is $64$ by
Theorem~\ref{thm:qfortyfive}. At $64$ we have
$R=s$ by isolation at three, giving instead the
lower bound $6s-1/2=43/16$.
\end{proof}
\section{The two remaining scales at conductor forty}
\label{sec:quarticfortybound}

\begin{theorem}\label{thm:quarticfortybound}
The case of Theorem~\ref{thm:quarticeightpole}
does not occur. In particular, beside a four
and a quadratic pair of distinct lengths, one
has $F_+<10^6$.
\end{theorem}

Suppose the conductors are $(5,8,40)$ and
$d=h=8$. Continue to write $F_\pm=m(x\pm y\sqrt2)$.
By Corollary~\ref{cor:qfortythree}, $x\ge17$,
$y\ge12$. Write $f=F_+$ and
$\delta=1/F_--1/f=2\sqrt2 y/m$. Projection
at eight gives $\delta\le1/4$, hence
$m\ge8\sqrt2 y$ and $f>4000$.

\subsection{The two local levels at eight}

As in Section~\ref{sec:quarticfifteen}, put
$u=U_{0,C_+}$, $u'=U_{0,C_-}$.
We have
\begin{equation}\label{eq:qfbmass}
   s=5/8-z,\qquad Q=3/4-b,\qquad
   R+u+u'=5/8,\qquad 5/8-z-b/2\le R\le5/8 .
\end{equation}
Indeed $A,H$ are isolated at three, so the
entries of $U$ at these two labels agree with
those of $S$ on induction. Use
Theorems~\ref{thm:quarticeightpole}
and~\ref{thm:quarticforty}. On $P/2,H$
the form $U-S+(I-V)/2$ has cross entry
$-1/4$ and second diagonal $1/2$, giving
$R\ge s+(Q-1)/2+1/8$. Also
$\langle w,Uw\rangle=2-4(u+u')\le2$
for $w=C_++C_-$, giving the upper bound.

Let $v_d$ be the three expectations of $S,V,U$
on the unit Fourier vector of conductor $d$
on the dimension orbit, with positive vacuum
coefficient. The joint spectrum on the twist-one
type at five is bounded by \eqref{eq:qftvertices}.
On the types of conductors eight and forty
the respective bounds are the convex hulls of
\begin{align}
  &\frac{\pm1}{\sqrt8}
      \big\{(1,0,-1),(-1/3,0,-1),(0,2,0)\big\},
                           \label{eq:qfbvert}\\
  &\frac{\pm1}{\sqrt{40}}
      \big\{(1,0,1),(-1/3,0,1),(0,2,0)\big\}.\nonumber
\end{align}
In fact at two the compressions of $S_2$ and
$V_2$ have disjoint supports and norms bounded
by $1/\sqrt8,1/\sqrt2$ as in
Section~\ref{sec:quarticdiff}. Both are
self-adjoint. For $V_2$ negating the lower
parameter multiplies the compression by the
value at $-1$ of the even local character,
as in Lemma~\ref{li:shell}. For $U$ use the
$S_2$ support by Bruhat and the pairs of
eigenvalues at three in \eqref{eq:qftvertices}.
The phase at three is $-1$ at conductor eight
and $1$ at forty. At forty there is the extra
factor at five of norm at most $1/\sqrt5$.
These commuting factors give the stated bounds.

For $v=v_8$, retain $c,L,B,h_0$ of
Section~\ref{sec:quarticfifteen}, now taking
the difference against the vector at eight.
In particular $c=(\delta,b-2z_+,u'-u)$.
The following weights again give \eqref{eq:qftcost}.
Put
\[
  M_5(l,n)=\max_{a,a',j,j'}|a(lj-j')-na'j|,
\]
using the lists of \eqref{eq:qftvertices}, and put
\[
  C(l,n)=5l/8+3n/4+5/8-\xi-\theta
           -M_5(l,n)/\sqrt5-(l+1)/\sqrt{40}-10^{-7}.
\]
\[
\begin{array}{c|rr|rrr|rr}
 \lambda & l&n&\xi&\theta&\rho&M_5(l,n)& C(l,n)>\\ \hline
 0&2.383&.830&.644&.337&.551&1.5215&.5405\\
 4/3&2.778&.928&.682&.198&.575&1.817&.7673\\
 4&3.86&1.33&1.02&.21&.58&2.76&.8022
\end{array}
\]
Indeed $L\cdot t+\xi-(B\cdot t-\rho)^2/(8\theta)$
at the six points of \eqref{eq:qfbvert}
exceeds $.00068,.00053,.0022$ respectively,
by substitution with $2.828427<\sqrt8<2.828428$.
At forty the numerator of the bound is $l+1$
since $2n\le l+1$. Inverting at the vacuum and
using \eqref{eq:qfbmass} as in the proof of
\eqref{eq:qftthree}, we get
\begin{equation}\label{eq:qbfortybounds}
   4W+\lambda u\ge C(l,n)
                   -2|B_1|/f-2|B_2|\sqrt{8/f}.
\end{equation}

The first line gives $4W>.41$ since $f>4000$.
We also have $F_-<100$ since
\[
   2-4z\le2s+Q\le
      2/\sqrt5+2/\sqrt8+2/\sqrt{40}+10^{-7}
\]
by \eqref{eq:q4scalar} and \eqref{eq:q3a}.
Thus the proof of \eqref{eq:qrften} on
$\chi_A$ requires $f>10^{-6}\sqrt D$.
The three lines now give
\begin{equation}\label{eq:qfbthree}
      W>.135,\qquad 3W+u>.575,\qquad W+u>.20 .
\end{equation}

\subsection{Four large positions}

Keep $d_X,c_X,t_X,q_X$ of
Section~\ref{sec:quarticfifteen}, with
\eqref{eq:qftproduct} and \eqref{eq:qftindicator}.
We still have $f<7100\sqrt D$.
This time call $X$ small if $t_X<.32$.
The same estimates give
\[
   d_X<100\sqrt f,\quad t_X^2<10^{-92}
       \quad(X\ \text{small}),\qquad
   t_X^2>W-10^{-40}\quad(X\ \text{large}).
\]
There is a small nonunit. Otherwise the three
signs of $\chi_A$ would give a dimension at
least twice the least nonunit dimension minus
one, whereas $10(W-10^{-40})>1$.

For the small $X$ of largest dimension we now
have $d_X^2\ge .32\sqrt D$ and
$|c_X|>.067d_X$, still giving
$q_X^2>2\cdot10^{-7}$. Thus the proof of
\eqref{eq:qftsmall} applies unchanged, giving
$|c_Y|<10^{16}$ at the large positions and
\eqref{eq:qftsmall} at every small nonunit.
Indeed $\sqrt{.18f}>10^{46}$ also with the
present lower bound on $f$.

The three signs in the tail of $\chi_A$ must
therefore all be on large positions, as in
Section~\ref{sec:quarticfifteen}.
The row $\chi_H$ agrees with $\chi_A$ modulo
two and has squared length eight, so its tail
has three signs on the same positions and
one further entry $\pm2$. By orthogonality
exactly one of the signs agrees. Thus
$(\chi_A+\chi_H)/2$ has unit entry one
and two signs in its tail, forcing the fourth
position to be large as well. If there are
$k$ large positions, the three-term relation
from $\chi_A$ gives
\[
        1\ge(k+3)(W-10^{-40})-4/\sqrt D .
\]
Consequently $k=4$ and $W\le1/7+10^{-39}$.

\subsection{The ratio of the two scales}

For $d=5,8,40$ put $a_d=(v_d)_1$ and let $p(d)$
be the reciprocal of the dimension codegree
at the nonidentity element of the kernel of
the corresponding character. Then
\[
             p(d)=(s+a_d)/2-1/D .
\]
In the first line of the table
$M_5(l+1.8,n)\le M_5(l,n)+.9$.
Thus we may add $1.8(-a_5-1/(2\sqrt5))$
to the right of \eqref{eq:qbfortybounds} in
that line, by estimating $L\cdot v_5$ with
the increased coefficient before subtracting
$1.8a_5$. The upper bound on $W$ gives
$a_5>-.245$.
Also $a_{40}\ge-1/\sqrt{40}$ and
$a_8^2+2\delta^2\le1/8$ by projection.
Since $z=\delta+2/f$, we have
$s>.375-10^{-90}$ and
$s+a_8\ge5/8-\sqrt{3/16}-2/f$.
It follows that
\[
         p(5)>.064,\qquad p(8)>.095,\qquad
                            p(40)>.108 .
\]
Their product exceeds $.00130$ since their
sum exceeds $.374$. To minimize the product
at fixed sum put the entire excess above
the lower bounds on a single coordinate.

By Theorem~\ref{thm:quarticfortynorm} we have
$16m^4\mid N_K(D)$. Indeed $m^4$ divides this
norm by integrality of $D/f$, and the valuation
of $D$ at two is $1+v_2(m)$.
Consequently
\begin{equation}\label{eq:qfbratio}
   \frac f{\sqrt D}\le\frac{zm^2}{\sqrt D}
      \le\frac{z}{4\sqrt{p(5)p(8)p(40)}}<1.75 .
\end{equation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticfortybound}]
Let $\mathcal M$ consist of the three small
nonunits. By \eqref{eq:qfbthree} we have
$W+u>.575-2W>.289$. Thus
\[
    .289<q_Y^2<.422\quad (Y\in\mathcal M),\qquad
       \sum_{Y\in\mathcal M}q_Y^2>1-10^{-60}
\]
by \eqref{eq:qftsmall}, the norm and the
bound $10^{16}$ on the large positions.
Choose $X\in\mathcal M$ minimizing
$r=d_X/c_X\ge1$. For all $Y\in\mathcal M$
we have $q_Y^2>Wr+u-10^{-40}$ by
\eqref{eq:qftindicator}. Thus
\[
      1/3>W+u+W(r-1)-10^{-40},
                   \qquad r<1.33 .
\]

Since $\chi_A(X)=0$, the product $X^2$
must contain a large simple to cancel the
unit in its evaluation at $A$. Each large
simple has $t_Y>.367$. By \eqref{eq:qftproduct},
\[
 \begin{aligned}
    d_X^2&\ge .367\sqrt D+
        \sum_{Y\in\mathcal M}(q_X^2 c_Y-64)d_Y\\
          &\ge .367\sqrt D+q_X^2rf(1-10^{-60})
                                      -19200\sqrt f .
 \end{aligned}
\]
But $d_X^2=q_X^2r^2f$, so \eqref{eq:qfbratio} gives
\[
        .367\le 1.75\cdot .422\cdot1.33\cdot .33
                                     +10^{-40}<.325 .
\]
This contradiction excludes the case. The
assertion on $F_+$ now follows from
Theorems~\ref{thm:quarticlarger}
and~\ref{thm:quarticfifteen}.
\end{proof}
\section{Realization of the quaternion ring}
\label{sec:quatreplay}

\begin{theorem}\label{thm:quaternionconstruction}
The ring $R_{\rm quat}$ (No.~94) of Theorem~\ref{thm:q24} is the
Grothendieck ring of a unitary fusion category.
In particular the rank-twenty modular data of
Theorem~\ref{thm:qcompletion} are realized, with the connected
\'etale algebra of Theorem~\ref{thm:q20}.
\end{theorem}

We give an \rankfile{checks/a1.cc}{integer certificate} for the existence of a unitary
associator. It consists of rational matrices, the error bounds
below and a convergence argument. We include the latter because
the usual undeformability statement concerns a category already
known to exist. For the cochain complex in Ocneanu rigidity
see \cite[\S7]{ENO}.

\subsection{Correcting a pentagon}

Use finite-dimensional Hilbert spaces graded by the simple labels
of a based fusion ring. The tensor bifunctor is given by Hilbert
multiplicity spaces of dimensions $N_{ij}^k$. Identify tensoring by
the unit with the identity by the canonical identifications. All
families of maps between bracketings are natural. Their norm is
the maximum operator norm on tuples of simples. The same bound
holds on arbitrary objects by orthogonal direct sums, and tensoring
by an identity is contractive. A normalized associator candidate
is the identity when any argument is the unit.

\begin{lemma}\label{lem:smallpentagon}
Suppose $\max d_i\le500$ and put $\epsilon=10^{-4}$.
Let $F^0_{A,B,C}:(AB)C\longrightarrow A(BC)$ be normalized.
Suppose $\|(F^0)^*F^0-I\|\le\epsilon$ and the difference of its
two pentagon paths has norm at most $\epsilon$. For each $i$
choose an isometry $r_i:\one\to i^*i$. For simples $i,j,X$
take orthonormal bases $v:j\to iX$ and $t:i^*\to Xj^*$.
In $\Hom(X,i^*j)$ put
\[
 \begin{aligned}
 W_v^0&=(1_{i^*}\otimes v^*)F^0_{i^*,i,X}(r_i\otimes1_X),\\
 U_t^0&=(t^*\otimes1_j)(F^0_{X,j^*,j})^*(1_X\otimes r_j).
 \end{aligned}
\]
Suppose the Gram matrices of
$\sqrt{d_i d_X/d_j}\,W_v^0$ and
$\sqrt{d_j d_X/d_i}\,U_t^0$ are within $\epsilon$ of the
identity in operator norm. Then there exists a normalized
unitary associator within $0.0015$ of $F^0$, and the resulting
category is rigid.
\end{lemma}

\begin{proof}
All three multiplicity spaces in the Gram test have dimension
$N_{iX}^j$ by the based-ring identities. Taking polar parts
of the two rescaled families, as conjugate-linear maps on the
corresponding spaces, changes each by at most $\epsilon$.
Thus we may pair the bases by choosing $t=t_v$ with equal
polar images. In particular
\begin{equation}\label{eq:cupclose}
      \|d_iW_v^0-d_jU_{t_v}^0\|
                 \le2\epsilon\sqrt{d_i d_j/d_X}.
\end{equation}

\paragraph{The five-input identity.}
Work with a normalized unitary family $F$, writing
$\Delta=\|F-F^0\|$. Let $R_n$ denote the right-associated
product and $\beta_n:R_n\otimes X_{n+1}\to R_{n+1}$ the map
moving the last object inward by successive applications of $F$
starting at the root. For an endomorphism $f$ of $R_n$ put
$D_n f=\sum_{j=0}^{n+1}(-1)^j\partial_j f$.
Here $\partial_0 f=1\otimes f$, and $\partial_{n+1} f$
transports $f\otimes1$ by $\beta_n$. For $1\le j\le n$
combine inputs $j,j+1$ and transport to $R_{n+1}$ by the
one forward associator separating that pair, or the identity
at $j=n$. Transports are by conjugation.

Let $P$ be the long pentagon path times the inverse of the
short one, acting on $R_4$. With $P_j=\partial_j P$ one has
\[
                         P_0P_2P_4=P_5P_3P_1 .
\]
Indeed start with the two paths on $a,b,c,d$ and append
$\beta_4$ to each, obtaining paths $L,S$ with $L=P_5 S$.
Let $M$ take $((((ab)c)d)e)$ through $(((ab)c)(de))$
and $((ab)(c(de)))$ to $R_5$. In $L$ shorten successively
the pentagons on $(b,c,d,e),(a,bc,d,e),(a,b,c,de)$.
This gives $L=P_0P_2P_4 M$. Before the first shortening
interchange the move on $(b,c,d)$ with the outer move on
$(a,((bc)d),e)$, and before the third interchange the move
on $(a,b,c)$ with the one on $(((ab)c),d,e)$.
In $S$ shorten on $(a,b,cd,e)$ and $(ab,c,d,e)$, commuting
the moves on $(c,d,e)$ and $(a,b,((cd)e))$ in between.
This gives $S=P_3P_1 M$. All interchanges use naturality.

Put $\delta=\|P-I\|$ and $b=(P-P^*)/2$.
Unitarity gives $\|b\|\le\delta$ and
$\|P-I-b\|\le\delta^2/2$. Expanding the identity to first
order yields
\[
       \|D_4 b\|\le2(3\delta^2+\delta^3)+3\delta^2
                     \le11\delta^2\qquad(\delta\le1).
\]

\paragraph{An averaging estimate.}
For $Y=R_{n-1}(X_1,\ldots,X_{n-1})$ use
\[
 K_{i,Y}=F_{i^*,i,Y}(r_i\otimes1_Y),\qquad
 H_n f=\sum_i\frac{d_i^2}{D}\,K_{i,Y}^*
     (1_{i^*}\otimes f(i,X_1,\ldots,X_{n-1}))K_{i,Y}.
\]
This contraction preserves adjoints and vanishing on unit
inputs. We claim
\begin{equation}\label{eq:cupaverage}
 \|H_5D_4f+D_3H_4f-f\|
       \le (6\delta+4\Delta+4\epsilon)\|f\|.
\end{equation}
One has $H_5\partial_0 f=f$ and, for $2\le j\le4$,
$H_5\partial_j f=\partial_{j-1}H_4 f$ by naturality.
For $j=5$ write $Y=R_3(X_1,X_2,X_3)$, $Z=X_4$.
In the two compressions the isometries are
\[
 (1_{i^*}\otimes\beta_4^*)K_{i,R_4},\qquad
 F_{i^*,iY,Z}(K_{i,Y}\otimes1_Z)\beta_3^* .
\]
They differ by at most $\delta$ by expanding
$\beta_4=(1_i\otimes\beta_3)F_{i,Y,Z}$ and using
the pentagon on $(i^*,i,Y,Z)$ after the cup.
The resulting error is at most $2\delta\|f\|$.

For $j=1$ in the face notation, write $X=X_1$,
$Y=R_3(X_2,X_3,X_4)$ and now use $j$ for a simple.
The expression $H_5\partial_1 f$ compresses the direct sum
of the operators $1_{i^*}\otimes f(j,X_2,X_3,X_4)$ by
the isometric column
\[
 V_{i,j,v}=\frac{d_i}{\sqrt D}
 (1_{i^*}\otimes(v^*\otimes1_Y))
 (1_{i^*}\otimes F_{i,X,Y}^*)K_{i,XY}.
\]
Replace its entries successively by
\[
 \begin{aligned}
 &\frac{d_i}{\sqrt D} F_{i^*,j,Y}(W_v\otimes1_Y),\\
 &\frac{d_j}{\sqrt D} F_{i^*,j,Y}(U_{t_v}\otimes1_Y),\\
 &V'_{i,j,v}=\frac{d_j}{\sqrt D}(t_v^*\otimes1_{jY})
       F_{X,j^*,jY}^*(1_X\otimes K_{j,Y}),
 \end{aligned}
\]
where dropping the superscript means using $F$. The first
change costs at most $\delta$ in column norm by the
pentagon on $(i^*,i,X,Y)$ and completeness of the $v$'s
at fixed $i$. For the second, pass from $W_v$ to $W_v^0$
and from $U_{t_v}^0$ to $U_{t_v}$ at cost at most $\Delta$
each, using completeness at fixed $i$ and fixed $j$
respectively. Between these steps use \eqref{eq:cupclose}
at cost at most $2\epsilon$, since
$\sum_{i,j}N_{iX}^j d_i d_j=Dd_X$. The last change costs
at most $\delta$ by naturality at $t_v^*$ and the pentagon
on $(X,j^*,j,Y)$, again using completeness at fixed $j$.
The column $V'$ is isometric and its compression is
$1_X\otimes H_4 f$ by the same completeness and naturality.
This bounds the error by $(4\delta+4\Delta+4\epsilon)\|f\|$
and proves \eqref{eq:cupaverage}.

\paragraph{Iteration.}
Set $x=-H_4 b$ and replace $F$ by $F'=e^x F$.
The family $F'$ is normalized and unitary, since $b$ is
skew-adjoint and vanishes on unit inputs. Write
$x_j=\partial_j x$ with the old transports, and let $L,S$
denote the long and short paths on four inputs. Then
\[
 L'=e^{x_0}e^{x_2}e^{x_4}L,\qquad S'=e^{x_3}e^{x_1}S.
\]
Indeed on the short path $F_{ab,c,d}$ is followed by
$F_{a,b,cd}$, which transports $x(ab,c,d)$ to $x_1$.
The last two moves of the long path transport the
first correction by $\beta_3$. Thus
\[
       P'=L'(S')^{-1}=e^{x_0}e^{x_2}e^{x_4}P e^{-x_1}e^{-x_3}.
\]
Since $\|x\|\le\delta$, the error after retaining $P+D_3x$
is at most $e^{5\delta}-1-5\delta+\delta(e^{5\delta}-1)
\le20\delta^2$ for $\delta\le0.01$.
Applying \eqref{eq:cupaverage} to $b$ now gives
\[
 \|F'-F\|\le\delta,\qquad
 \delta'\le38\delta^2+4(\Delta+\epsilon)\delta .
\]
Start at the unitary polar part of $F^0$. Then
$\Delta\le\epsilon$ and $\delta\le7\epsilon$ by telescoping
the two paths, since $\|F^0\|\le1+\epsilon$.
While $\Delta\le0.0015$ we have $\delta'\le\delta/2$.
The geometric sum keeps $\Delta\le0.0015$ and gives a
unitary limit satisfying the pentagon.

With coevaluation $r_{i^*}$ and evaluation $r_i^*$ the
two triangle scalars remain nonzero. Indeed the Gram test
at $j=\one$ gives initial modulus at least
$\sqrt{1-\epsilon}/d_i\ge\sqrt{1-\epsilon}/500>0.0015$ for the corresponding coefficients
of $F^0$ and $(F^0)^*$. At the limit the scalars are equal
by inserting the coevaluation in the middle of $i^*i$
and evaluating both pairs in either order, using coherence.
Rescaling the coevaluation gives both triangles.
\end{proof}

\subsection{The rational matrices}

Number $1,a,b,c,g,ga,gb,gc$ from zero to seven as in
Theorem~\ref{thm:q24}. Thus a label $A$ consists of its
representative $\bar A\in\{0,1,2,3\}$ and a bit $\alpha$
recording the factor $g$. In a fusion triangle let the bit
of the triangle be the sum modulo two of its three label bits.
The multiplicity depends only on this bit and the three
representatives.

For $F^0_{A,B,C}$ with output $Z$, take the left paths
$(P,u,v)$ through $AB\to P$, $PC\to Z$ in lexicographic
order. Here the two multiplicity indices run from zero.
Take the same order for right paths $(Q,w,t)$ through
$BC\to Q$, $AQ\to Z$. We record the coefficients of the
image of each left basis vector as a row in the right basis.
For $\alpha=\beta=\gamma=0$, use the identity if any
input is zero. For the other triples take the file
\rankfile{checks/a1.txt}{\nolinkurl{checks/a1.txt}} in lexicographic order of
$(A,B,C,Z)$ followed by row and column. Each of the
$38\,179$ pairs of integers $(u,v)$ represents
$(u+\mathrm i v)/10^{10}$.

For general inputs keep the four triangle bits and the
multiplicity indices fixed when passing to the representative
triple. This determines the translated output and intermediate
labels. Let $r,j$ be the two left triangle bits in order,
$m,h$ the two right ones, so $h=r\oplus j\oplus m$.
Multiply the representative coefficient by
\begin{equation}\label{eq:quatphase}
 \mathrm i^{\,r\gamma}
 (-1)^{\alpha\beta\gamma+
  (\alpha+\beta+\gamma)(rj+mh)+\alpha(\beta+\gamma)m}.
\end{equation}
This prescription is normalized at the unit.

\begin{proof}[Proof of Theorem~\ref{thm:quaternionconstruction}]
We verify Lemma~\ref{lem:smallpentagon}. All arithmetic
checks are in \rankfile{checks/a1.cc}{\nolinkurl{checks/a1.cc}}, with the runner
\rankfile{checks/a1.py}{\nolinkurl{checks/a1.py}}. The two components of each
entry of the unitarity and pentagon errors are at most
$10^{-7}$ in absolute value. For unitarity the test uses
all $308\,992$ entries. For the pentagon it uses all
$10\,713\,728$ entries on the representative quadruples.

Here is the reduction for the latter check. In the left comb
$(((AB)C)D)$ let the successive triangle bits be $r,s,t$,
and in the right comb $A(B(CD))$ let them be $u,v,q$,
starting at $CD$. In a term on the long path let $m$
be the bit at $BC$. Set
\[
 q=r\oplus s\oplus t\oplus u\oplus v,\qquad
 n=r\oplus s\oplus m,\qquad l=n\oplus t\oplus q.
\]
The product of \eqref{eq:quatphase} on the short path
divided by its product on that long term is
\[
          \mathrm i^{\,ru}(-1)^{rst+uvq-m(nt+lq)} .
\]
This follows by substitution, also checked on the $2^{10}$
choices of the four input bits and $r,s,t,u,v,m$.
The ratio is independent of the input bits. The short
path has fixed bits throughout the sum on its common
multiplicity index. Thus the entire residual for arbitrary
input bits differs from the representative residual by a
fourth root of unity. The largest block sizes are $35$
and $402$, respectively, so both operator norm bounds
follow from $402\sqrt2\,10^{-7}<10^{-4}$.

For the two Gram tests replace $d_i$ temporarily by
$D_i/10^6$, where in order of representatives
\[
              D_i=1000000,\quad11742018,\quad
                        9009968,\quad7595754 .
\]
These have relative error below $10^{-6}$ by the radicals
of Section~\ref{sec:q24}. With these rational weights
both components of each of the $1216$ Gram errors are at
most $10^{-5}$ in absolute value. As each matrix has
size at most three and the change of scale has relative
error below $4\cdot10^{-6}$, the true errors have operator
norm below $10^{-4}$.

For clarity, the \rankfile{checks/a1.cc}{replay} uses signed $128$-bit integers.
The coefficient numerators have components bounded by
$M=10^{10}$. A long-path entry sums at most $8\cdot3^3$
triple products and the short one at most three double
products. After clearing $M^3$ every intermediate component
of the pentagon check is bounded by $900M^3$. In the Gram
tests the bound $10(12\cdot10^6)^2 M^2$ suffices. Both
are below $2^{127}$.
Lemma~\ref{lem:smallpentagon} now supplies the category.
The assertion about its center follows from
Theorems~\ref{thm:q20} and~\ref{thm:qcompletion}.
\end{proof}

\begin{remark}
To find the matrices, first regard the associators
on triples $(c,i,c)$ as a connection between the
left and right multiplication graphs of $c$. Two more families come
from the two multiplicity-one channels $c,gc$ of $c^2$.
One can impose the predicted spectra of the annular action
of $c$ and of the twist while solving for these smaller
matrices. To recover the other left actions, split the
square of the left action of $c$ by propagating the projections
at the unit along the right graph. This works particularly
well here because $c^2$ contains every nonunit once.
The certificate uses only the resulting \rankfile{checks/a1.txt}{rational tables}
and is independent of these search steps.
\end{remark}
\section{The quadratic difference in the bounded list}
\label{sec:quarticlastfour}

\begin{theorem}\label{thm:quarticlastfour}
In the situation of Theorem~\ref{thm:quarticfourbound}
the only remaining possibility is
\[
  K=\Q(\zeta_{16}+\zeta_{16}^{-1}),\qquad
  h=8,\qquad F_\pm=16(2\pm\sqrt2),\qquad
                 \chi_\pm(\nu_2)=6\pm4\sqrt2 .
\]
\end{theorem}

The two families are excluded by
Theorems~\ref{thm:quarticfifteen}
and~\ref{thm:quarticfortybound}. We give an
argument for the seventeen lines that is independent
of the final insertion entries $x,y$. The point is
to use the mixed entries of the first two rotations
to improve the estimate involving the third.

\subsection{An estimate with a square}

Put $G_0=(C_--C_+)/\sqrt2$ and let $E$ be the
unit Fourier vector on the dimension positions for
the quadratic character of conductor $d$, positive
at the vacuum. Then
\[
 \big(\langle G_0,SE\rangle,\langle G_0,VE\rangle\big)
           =\sqrt{2d}\,(p,q),\qquad
  p=\frac Y{mv},\quad q=\frac{aY-jX}{2mv}.
\]
Use the notation of Section~\ref{sec:quarticfifteen}.
In particular, for $d=8$ we have
\begin{equation}\label{eq:qlfdiff}
                      4|2p\pm q|\le 1/\sqrt2
\end{equation}
by the local bound on $2S\pm V$.

For $e=0,1$ put $L_e=(2+e)S+V+eU$.
On the compressed joint spectrum of conductor five
write $(X_0,Y_0,Z_0)$ for the three eigenvalues
multiplied by $\sqrt5$. Then
\[
   (2+e)X_0+Y_0+eZ_0+2
            \ \ge\ \frac43(X_0-Y_0/6+1/3)^2.
\]
Likewise, multiplying now by $\sqrt8$, on
the type of conductor eight
\[
   (2+e)X_0+Y_0+eZ_0+11/5
            \ \ge\ \frac32(X_0+Y_0/4+2/3)^2.
\]
These follow by substitution at the vertices of
\eqref{eq:qftvertices} and \eqref{eq:qfbvert}
respectively, since the left side minus the right
side is concave. The minima at the vertices are
zero and $1/30$, respectively, for either $e$.
Apply the operator inequalities at $E$, projecting
the vector in the square onto $G_0$. In Fourier
inversion the upper bound for $-\langle E,L_e E\rangle$
is thus
\begin{equation}\label{eq:qlfsquare}
 C_d=
 \begin{cases}
  2/\sqrt5-(40\sqrt5/3)(p-q/6)^2& d=5,\\
  11/(5\sqrt8)-24\sqrt8\,(p+q/4)^2& d=8 .
 \end{cases}
\end{equation}

First take all fields except conductor sixteen.
For $(5,8,40)$ at $d=8$, \eqref{eq:qlfdiff} removes
$m=8,24$ and the second choice at $m=10$.
Use $e=0$ at $(5,20,20)$ and $e=1$ otherwise.
The other two Fourier terms have total upper
bound $B$ given by \eqref{eq:q3a}--\eqref{eq:q3b}.
We require
\[
     (2+e)s+Q+e(R-.4)\ \le\ B+C_d+10^{-6},
\]
since $W\le .1+10^{-40}$ by the four and the
bounded lengths. Use $R\ge s+(Q-1)/2$ if
$3\mid m$, and $R=s$
otherwise as in Section~\ref{sec:quarticfourbound}.
Here are a lower bound on the left and an upper
bound on the right, allowing all the listed
indicators. They follow by direct substitution.
\[
\begin{array}{c|rrl|c|rr}
  K & d& h & m & B & \text{left}&\text{right}\\\hline
 (5,8,40)&5&16&5,8,10&2/\sqrt8+4/\sqrt{40}&2.225&2.170\\
          &5&16,25&9&2/\sqrt8+4/\sqrt{40}&1.940&1.914\\
          &8&16&10&2/\sqrt5+4/\sqrt{40}&2.225&2.136\\
 (5,20,20)&5&16&9&4/\sqrt{20}&1.583&1.469
\end{array}
\]
Thus none of these fields is possible.

\subsection{A nearly attained bound at sixteen}

Now $d=8$, $v=2$ except at $h=16$ where $v=1$.
First exclude $m=18$. Here
$F_\pm=18(2\pm\sqrt2)$, and
$\sqrt2 S_2(C_+-C_-)$ is rational integral.
Indeed at two multiply the difference of the
global columns by $\sqrt2$. Its entries are
integral there since, writing $\chi_\pm=G\pm\sqrt2 J$,
the result is $2(2J-G)/m$ evaluated on forgotten
objects. Remove the odd local factors at two.
Away from two use Lemma~\ref{lem:localcolumns},
which also gives rationality by the diagonal
character. The projection to local twist one
is nonzero by the distinct lengths as in
Section~\ref{sec:quarticdiff}. But its squared
norm is at most $2\cdot 2/8=1/2$.

By \eqref{eq:qlfdiff} we may omit $m=40,50$
and $(m,a)=(8,4),(16,16)$.
For every remaining entry except $(m,a)=(16,8),(16,12)$
we have
\[
              2s+Q=3/2,\qquad 4(2p+q)=1/2 .
\]
Consider $L_0=2S+V$ on the two vectors $E,G_0$.
Its compression has the form
\[
           M=\begin{pmatrix}A_0&1/2\\1/2&B_0\end{pmatrix},
              \qquad M^2\preceq I/2 .
\]
On each faithful mode the bound for the entry
to the opposite mode is $2/\sqrt{16}=1/2$.
Inverting at zero gives $A_0\le-1/2+10^{-40}$,
since the error is at most $8/D+4\sqrt{8/D}$.
The first diagonal gives $A_0\ge-1/2$.
The determinant inequality now reads
\[
 (A_0+B_0)^2\le4(1/4-A_0^2)(1/4-B_0^2)\le10^{-40}.
\]
This is impossible. Indeed $B_0$ is the
difference of the two entries at the pair in
$L_0 C_+$. They are conjugate by the diagonal
action and the insertion formula, and are
integral after multiplication by $2m$, since
$F_\pm/m$ have norm one or two.
Thus $2m B_0\in\sqrt2\Z$, so
\[
                |B_0^2-1/4|\ge1/(4m^2)
\]
with $m\le64$.

Finally $m=16$, $h=8$. The pole of $z=1/8$
at two puts both conjugate labels in the
block of $A,H$ and the dimension positions.
Consequently $(G-\chi_A)/2$ is integral
of squared norm $(16+4)/4=5$. Its evaluation
on $\nu_2$ is $a/4$, odd by parity. This
leaves $a=12$ as claimed.
\hfill$\square$

\section{Local Fourier entries at conductor sixteen}
\label{sec:quarticeightsixteen}

\begin{theorem}\label{thm:quarticeightsixteen}
Under the hypotheses of Theorem~\ref{thm:quarticlow}
no formal codegree is four.
\end{theorem}

By Theorem~\ref{thm:quarticlastfour} it remains
to exclude $(8,16,16)$ with $h=8$, $m=16$ and
$(a,j)=(12,4)$.
Put $\pi=\sqrt2$, $X=\sqrt{2+\pi}$, $Z=\sqrt{2-\pi}$,
with $X,Z>0$. In this section $X$ denotes the local
uniformizer. The lengths are $4,8,F_\pm=16(2\pm\pi)$
and $\chi_\pm(\nu_2)=6\pm4\pi$. We have
\[
          s=Q=R=1/2,\qquad W\le1/10+10^{-40}.
\]
Use isolation at three for $R$, and the row of
length four in the proof of \eqref{eq:qrften} for
$W$. We first bound the denominator of the local
Weyl matrix and then keep the phases of its two
faithful Fourier entries in estimation at the vacuum.

\subsection{The denominator at two}

Write $v(X)=1$, $v(2)=4$, $\mathcal O$ for the
local integers, and $\sigma(X)=Z$, $\sigma(Z)=-X$.
This is the automorphism induced by the third
power on sixteenth roots of unity. By
Lemma~\ref{lem:qtebase}, $\chi_A(L)=0$ implies
\[
                              v(d(L))\ge3 .
\]
Indeed in the integral basis $1,\pi,X,Z$ the
constant coordinate is then even. Valuation two
is impossible since the trace of the square would
be eight modulo sixteen by the different exponent
eleven. Valuation one is therefore impossible by
squaring. Apply this to $F(C_+)$, of dimension
$D/F_+$, to obtain $v(D)\ge21$.

The valuation is even by determinant parity, since
the different exponent is eleven and the three
parameters $h,d,v$ of
Theorem~\ref{thm:quarticfourbound} are $8,8,2$.
Use \eqref{eq:qpcclass} with $p=1/D$.
The square class with $j=0$ gives $v(D)=12$
by $\Tr p=1/2$ and $v_2(\Tr u^2)=2$ for every
unit $u$. Thus
\[
             p=2^{-k}r_0 X^2 u^2,\qquad
       r_0\in\Z_2^\times,\quad u\in\mathcal O^\times,
                 \qquad k\ge6 .
\]
In $u=A_0+B_0\pi+C_0X+L_0 Z$ the sum $C_0+L_0$
is odd since $\Tr(X^2u^2)/8\equiv1+C_0+L_0\bmod2$
and $\Tr p=1/2$.

We have $k\le7$. Indeed put $T=U_\sigma-1$,
so $d(T)=\sigma(p)/p-1$. As in
Section~\ref{sec:quarticpaircyclic},
$v(d(T))=4$ and $v(d(T)-2)=7$. If $k\ge8$ take
\[
                        L=(T-2)^2 T^{k-7} .
\]
Its dimension contribution to the unit coefficient
is not integral at two by \eqref{eq:qpcdiff}, since
$v(p\,d(L))=2-4k+14+4(k-7)=-12$.
The two rational characters vanish on $L$.
Moreover $\chi_+(T)=2+2\pi$ by the simultaneous
unit formula. Thus $\chi_+(L)/F_+
=2^{k-8}(1+\pi)^{k-8}/\pi$ has integral quadratic
trace at two. This contradiction proves the bound.

At $k=7$ we improve the first observation to
$v(d(L))\ge4$ for $\chi_A(L)=0$.
At valuation three we would have
$v(p\,d(L)^2)=-20$, so the dimension part of
$\tau(L^2)$ has dyadic valuation $-3$ by
\eqref{eq:qpcdiff}. The contribution from $H$ is
at worst half-integral and that from the pair is
\[
       \frac{2(G^2+2J^2)-4GJ}{16},
         \qquad\chi_\pm(L)=G\pm\pi J .
\]
The reciprocal mass $1/8$ is not integral at two,
so the pair meets the common block of the other six
characters. Hence $G$ is even and cancellation is
impossible.

\subsection{The two local columns}

Write
\[
 K_0=128(S_2)_{00}=a_0+b\pi+cX+eZ,\quad
 K_1=128(V_2)_{00}=a_1+b'\pi+c'X+e'Z ,
                 \qquad V_2=S_2T_2^2S_2 .
\]
Both belong to $\Z[\pi,X,Z]$. For $S_2$ use
Lemma~\ref{lem:localcolumns}. For $V_2$ use
integrality away from two by
Theorem~\ref{thm:localintegral}, and use the
full $V$ column followed by the inverse odd
factors at two. The denominator $D$ suffices
there by insertion, and $v(D)=4k-2\le26$.
The same Galois formula holds on the dimension
positions for $V_2$ as for $S_2$. In fact the
automorphism of parameter $a$ replaces the lower
parameter $-2$ by $-2/a$. Between local upper
unipotent invariants this amounts to multiplying
on the right by the inverse diagonal of parameter
$a$. Indeed take $t=-2$ and choose $u$ with
$a=1+ut$ at two. For the upper and lower
unipotents we have
\[
 U(u)L(t)U(-u/a)=L(t/a)\operatorname{diag}(a,a^{-1})
\]
as in Lemma~\ref{li:projection}.
In particular the two
entries are in the field of the dimension orbit
and the entries on this orbit are their translates
indexed by the product.

Put $d_6=3$, $d_7=4$. As in \eqref{eq:qtpj}
use indicators with index zero on the odd part
of the level and one or two on the dyadic part.
Their dimensions are $K_0/(128p)$ and $K_1/(128p)$.
On the four supplementary labels their evaluations
agree with those of $1,\nu_2$, respectively, by
isolation away from two. Subtract these classes
and use the valuation bound on $\ker\chi_A$,
which also holds after extension of coefficients
since $\chi_A$ is split by the unit. As
$\chi_A(\nu_2)=0$, this gives
\[
          v(K_0-128p),\ v(K_1)\ \ge\ 30-4k+d_k .
\]
The part of $128p$ in $\Q_2 X+\Q_2 Z$ has
valuation $35-4k$ by the above expression for
$u$. Such parts have odd valuation when nonzero,
so cannot cancel a term in $\Q_2(\pi)$.
Using $Z=X(\pi-1)$ and $v(K_0)=30-4k$ gives
\[
 \begin{array}{c|cc|l}
 k & b & b' & (c,e),\ (c',e')\\\hline
 6 &2\bmod4&0\bmod4 &\text{both coordinates divisible by four}\\
 7 &1\bmod2&0\bmod2 &\text{both even and equal modulo four}.
 \end{array}
\]

\subsection{Subtracting local entries}

For a unit Fourier vector and its conjugate,
let $A_d,B_d$ be the entries from the first
to the second for $S_2,V_2$, multiplied by
$\sqrt d,\sqrt d/2$ respectively, at conductor $d$.
For the faithful vector take coefficients $i^j/2$
at the dimension positions indexed by $\sigma^j$.
Thus
\[
 \begin{aligned}
     A_8&=b/8,& B_8&=b'/16,\\
     A_{16}&=\big(cX+eZ+i(cZ-eX)\big)/16,&
     B_{16}&=\big(c'X+e'Z+i(c'Z-e'X)\big)/32 .
 \end{aligned}
\]
In particular
\[
           |A_d|+|B_d|\le1,\qquad
   2|b|+|b'|\le16,\qquad
       2\sqrt{c^2+e^2}+\sqrt{(c')^2+(e')^2}\le16 .
\]
Indeed the two scaled compressions are contractions
on disjoint levels by Lemma~\ref{li:shell}.

For real $l,n,r$ with $r\ge0$ and shifts
$\alpha,\beta\in\mathbb R$, $\gamma,\delta\in\mathbb C$,
take bounds
\[
 \begin{aligned}
  q&\ge\max\{|lu-rv-\alpha|,\,|2nu-\beta|\},\\
  f&\ge\max\{|lu+irv-\gamma|,\,|2nu-\delta|\}
 \end{aligned}
 \quad
 (u,v)\in\{1,-1/5\}
           \cdot\{(1,1),(-1/3,1),(0,-1/2)\}.
\]
For the coefficients below we claim
\begin{equation}\label{eq:qeslocal}
 \frac{l+n}{2}+\frac r{10}
 \le \frac{q-\alpha A_8-\beta B_8}{\sqrt8}
   +\frac{f-\Re(\gamma A_{16}+\delta B_{16})}{2}
   +10^{-7}.
\end{equation}
Indeed invert $lS+nV+rU$ at the vacuum as in
\eqref{eq:q3b}, using $s=Q=R=1/2$ and the bound
on $W$. On odd local factors the upper triangular
type is trivial. The common factor of $S,V$ and
the factor of $U$ have joint eigenvalues in the
convex hull of the displayed pairs by
\eqref{li:trivial}: use the two
compressions at three and the common factor in
$[-1/5,1]$ at the other odd primes. At two,
$U$ uses the compression for $S$ with multiplier
$-1$ at eight and $i$ on the chosen faithful
vector. Indeed by Bruhat it acts on the source
by the diagonal of parameter three, which sends
position $j$ to $j-1$. This also holds for the
negative parameter since the types are even.

Now subtract the shifted local operators, namely
$\alpha S_2+\beta V_2/2$ at eight and
$\gamma S_2+\delta V_2/2$ on the chosen faithful
type. On each odd eigenspace the remaining norm
is bounded by $q/\sqrt8$ and $f/4$, respectively,
by the disjoint dyadic supports. The opposite
faithful entry is the conjugate. Restoring the
subtracted entries proves \eqref{eq:qeslocal}.

The calculation uses the following seven choices.
\[
\begin{array}{rrr|rr|rr|rr}
 l&n&r&\alpha&\beta&\gamma&\delta&q&f^2\\\hline
 6&3&3&-1&2&2+2i&2-i&4&17\\
 3&0&0&1&-2&1-i&-1+2i&2&5\\
 3&0&2&-1&-2&1+i&-2-i&2&5\\
 6&3&0&2&2&2&2&4&16\\
 6&3&4&-2&2&2+2i&2+2i&4&20\\
 6&3&0&2&2&2-4i&1-3i&4&34\\
 15&0&8&-3&-10&5+5i&-8-6i&10&109
\end{array}
\]
Enumerate $b,b',c,e,c',e'$ by the congruences
and the two size inequalities. At $k=6,7$ there
are $2500,33192$ choices respectively. Group the choices by the first row of the table
that contradicts \eqref{eq:qeslocal}. For $k=6,7$
the respective counts are
\[
  (2439,51,4,6,0,0,0),\qquad
  (32484,619,22,57,8,1,1).
\]
For reproducibility,
\rankfile{checks/quarticeightsixteen.py}{\nolinkurl{checks/quarticeightsixteen.py}}
checks the bounds and tests the inequality by
enclosing each radical in an interval of width
at most $2\cdot10^{-7}$ by integer square roots.
Each contradiction has margin above $10^{-5}$
before the error. This proves
Theorem~\ref{thm:quarticeightsixteen}.
\hfill$\square$%

\section{A uniform bound for two quadratic pairs}
\label{sec:quartictwogenuine}

\begin{theorem}\label{thm:quartictwogenuine}
Under the hypotheses of Theorem~\ref{thm:quarticlow},
suppose the four supplementary codegrees consist
of two pairs of distinct quadratic conjugates.
Then all four are less than $2000$.
\end{theorem}

We record the dimension argument in a form that
also works with a relation missing the unit.

\begin{lemma}\label{lem:qgengap}
In the positive realization in
Theorem~\ref{thm:quarticlow}, suppose all
characters are real. Let $f$ be one member
of a quadratic pair of lengths, with character
$\chi$. Put $u=U_{0,\chi}$.
Suppose three signs on distinct nonunit positions,
together with a unit coefficient in $\{0,1,-1\}$,
give a relation on both the dimension row and $\chi$.
If $f$ is the largest supplementary length and
$W>.1+10^{-40}$, then
\[
 f>10^{-6}\sqrt D,\qquad
 \min\{W-.145,\ 2W+u-.48,\ W+u-.19\}\le0 .
\]
\end{lemma}
\begin{proof}
The first assertion follows from the proof of
\eqref{eq:qrften}, since Lemma~\ref{lem:quarticpositive}
bounds the other three dimension lengths.
Suppose all three differences are positive.
We have $f<7100\sqrt D$ and every length except
$D,f$ is less than $10^8$ by
Section~\ref{sec:quarticthird}. Use the proof
of Theorem~\ref{thm:quarticfifteen} with
$\chi$ in place of $\chi_+$. In \eqref{eq:qftproduct}
and \eqref{eq:qftindicator} use $10^4,2\cdot10^4$
in place of $64,128$. The cut $t_X=.34$ still
gives $d_X<300\sqrt f$ on the small positions and
$|c_X|>.06d_X$ on the largest of them. Hence
$q_X^2>10^{-7}$ there and $c_Y>-10^{16}$ everywhere,
since $(6.4\cdot10^8+10^4)10^7<10^{16}$.
As $2\cdot10^4/\sqrt{.18f}<10^{-40}$,
\eqref{eq:qftsmall} follows just as before.
The conclusion there uses only the three
signs and the bound one on the absolute value
of the unit coefficient.
\end{proof}

\subsection{The smaller pair}

Suppose the larger member $f=F_+$ of one pair
is at least $2000$, with labels $B_+,B_-$.
The other pair, with labels $A_+,A_-$, has
lengths $G_+,G_-<2000$ by Lemma~\ref{lem:q3large}.
Thus both character fields are quadratic.
Write
\[
 G_\pm=m(X\pm Y\sqrt d)/2,\quad v=(X^2-dY^2)/4,
 \qquad \chi_{A_\pm}(\nu_2)=(a\pm j\sqrt d)/2 .
\]
Let $x,y$ be the sums of the reciprocals and
the second evaluations divided by the lengths
on the smaller pair. Write $\delta,\gamma$
for the corresponding differences, minus label
first. For the pair $B_\pm$ use $z,b,z_\pm$
of Section~\ref{sec:quarticlarger}, and $e$ for
its quadratic discriminant. Thus
$s=1-x-z$, $Q=1-y-b$.
Use $E$ for the part of the squared norm of
$\nu_2$ on the smaller pair as in
Section~\ref{sec:quarticbigpole}.

For the three nonprincipal dimension modes
put $H_i=H_{\eta_i}(l,n)$, denoting the modes
of the two pairs by $d,e$. Replace $H_d$ by
$\sqrt{H_d^2-2(l\delta+n\gamma)^2}$, excluding
a negative radicand. Then
\begin{equation}\label{eq:qgenstrip}
 |l(1-x)+n(1-y)|
  \le \sum_{i\ne e}H_i+\sqrt{3/2}\,H_e+
       \frac{2l}{2000}+2|n|\sqrt{\frac{8-E}{2000}}+10^{-7}.
\end{equation}
If $d=e$ the replacement precedes multiplication
by $\sqrt{3/2}$. This is \eqref{eq:qlarger}
with the additional difference projection,
using the remaining indicator norm.
At $(2,1)$ the first two terms total less
than $2.26$ even without the replacement.
Hence $2x+y>.60$, so $x>.03$ by $y^2\le8x$.

Here are the ranges in
\rankfile{checks/quartictwogenuine.py}{\nolinkurl{checks/quartictwogenuine.py}}.
Use the quadratic rays through ratio $2000$,
with $G_+\le2000$, $.03\le x\le3/4$, and
the projection and integral row conditions of
Section~\ref{sec:quarticbigpole}. These give
$768$ choices of $(d,v,X,Y,m)$.
Use the second evaluation tests of that section,
$2x+y\ge.60$ and the radicands at
$(2,\pm1),(4,1),(1,1)$. This gives $520$
choices including the two evaluations.
For the other primitive norm take the squarefree
divisors $v'$ of $e$ which are squares modulo
every odd prime of $e$. Use the determinant
test of Section~\ref{sec:quarticlarger}
with $devv'$ replacing $hdv$.
There are $80600$ choices with the field and $e$,
retaining only the existence of a suitable $v'$.
Test \eqref{eq:qgenstrip} at
$(1,0),(0,1),(2,-1)$ and $(l,1)$ for
$1\le l\le6$ or $l=8$.
The fifteen remaining cases all have
\[
 G_\pm=m(5\pm\sqrt5)/2,\qquad
 \begin{array}{c|c|c}
       m &(a,j)&\text{number}\\ \hline
       3 &(3,1)&5\\
       4 &(6,2)&4\\
       6 &(10,2),(12,4)&3+3
 \end{array}
\]
The conductors are $(5,15,15)$, $(5,8,40)$
or, only for $m=3$, $(5,20,20)$.

\subsection{The two integral rows}

Write $\phi=(1+\sqrt5)/2$,
$\chi_{A_+}=G+\phi J$ with $G,J$ integral.
These rows are orthogonal of squared length
$m$ with unit coefficients one and zero.
In the based ring $G^2=mG$, $GJ=mJ$ and
$J^2=m(G+J)$ by evaluation at the eight
characters. Put $A=A_++A_-$, $B'=B_++B_-$.
The entries of $mSA$ are the evaluations of
$G$ on the forgotten classes, since
$G=m\sum_\pm\chi_{A_\pm}/G_\pm$.
On induction write
\[
           mSA=P+kA+iB',\qquad k+i=m-2 .
\]
Here and below such identities on induction
mean restriction to these eight positions.
The analogous column $mVA$ is integral there,
even for even $m$ by second rotation parity
on $G$.

For $m=6$ we have $y=2/3$. The column
$6VA$ has entry four at each dimension
position. The other four induction entries
are two equal pairs of even integers with
sum $-4$. Its squared norm $72$ therefore
gives on the full center
\[
             VA=2P/3-C/3,\qquad C=A\ \text{or}\ B' .
\]
Pair with $SA$ and $SB'$, using $S^*V=T^2 S$.
For $C=A$ this gives $k=1$, $z=i/6=1/2$.
For $C=B'$ it gives $k=0$, $z=(i+3)/18=7/18$.
Both contradict $z\le1/\sqrt{2e}+2/f$ by
the difference projection.

\paragraph{The prime three.}
For $m=3$ we have $SA=S_3A$.
Indeed at five the pair forms one block by
itself, since it is ramified with the valuation
of the different, by Proposition~\ref{li:conductor}.
Use local invariance and isolation at the
remaining primes.
At three extend the unramified base to split the
residue fields. Each $A$ label has a single
partner by Proposition~\ref{li:conductor}.
They cannot partner one another, since the
simultaneous units distinguish them by the
values $\phi^2,\phi^{-2}$.
A partner from $B'$ is unramified in the fields
under consideration, and would require $k+i=3$
by the block sum of $3S_3 A$, impossible.
Hence the partner is a dimension factor of degree
one or two. The same sum gives $k=2$ or $1$
respectively.

Use $u=U_{0,B_+},u'=U_{0,B_-}$ and
$\alpha=\sum_\pm U_{0,A_\pm}$. For $m=3$
both entries in $\alpha$ vanish.
To see this we keep the full third rotation.
The argument only requires the indicated two blocks
and the displayed entries of $SA$. In particular for
$k=1$ the other two labels may also be singletons
if their sum is fixed at three and orthogonal to $SA$.
Put $Z=ST^3S$, $t=Z_{0,A}$ and
$A^0=A/\sqrt2$, $B^0=B'/\sqrt2$.
Then $t$ is unchanged at each dimension
position by insertion and the trace on the pair.
For $\zeta=\zeta_3$, write
$G_+Z_{0,A_+}=a+b\zeta$, with $a,b$ integers
of $\Q(\sqrt5)$. By Corollary~\ref{li:support} and Proposition~\ref{li:rotation}
we have $2a-b\in3\mathcal O_{\Q(\sqrt5)}$.
Indeed the evaluation vanishes modulo the prime
over three and the real quadratic field is
unramified there. Put $\xi=(2a-b)/3$ and
$\lambda=(5+\sqrt5)/2$. Then
\[
    t=\tfrac12\Tr(\xi/\lambda)+
                \tfrac{i\sqrt3}6\Tr(b/\lambda).
\]
Both traces are integers of the same parity,
by the codifferent and $\xi\equiv b\bmod2$.

Write $M=Z_{A^0,A^0}$ and $r=Z_{B^0,A^0}$.
The induction sum and contraction give
\[
 M+r=1-2t,\qquad 2|t|^2+|M|^2+|r|^2\le1.
\]
In particular $2|t|^2+|1-2t|^2/2\le1$,
so the only alternative to zero is
$\Re t=1/2$, $|\Im t|=\sqrt3/6$.
If $k=2$, the positive form $U-S+(I-V)/2$
gives $\Re M\ge1/2$ by odd isolation at two.
Then $\Re r\le-1/2$, contradicting the norm.
If $k=1$, the two blocks already contain all
dimension positions and both $A$ labels.
Thus $B'$ is fixed at three and $r=S_{B^0,A^0}=0$
by the block identity and $i=0$. The norm bound
is now an equality. Hence $ZA^0$ is supported
on the sum of the dimension labels and $A^0$.
This contradicts orthogonality to $ZB^0$, which
has a nonzero dimension-sum coordinate and zero
$A^0$ coordinate.
Therefore $t=0$. The two real entries of $U$
are conjugates of $\xi/(2\lambda)$ of trace
zero. Their difference lies in $\Z/\sqrt5$,
and has modulus at most $1/\sqrt{10}$ by
projection at five. This proves the vanishing.

Apply $U-S+(I-V)/2$ to $P/2,A/\sqrt2$.
For $m=3$ its cross entry is $-1/\sqrt2$
by odd isolation at two and its second
diagonal is at most $3/2-k/2$.
Thus $R\ge s+(Q-1)/2+1/(3-k)$.
At $k=2$ this requires $2z+b\ge1$ since
$R\le1$. But the difference projection at
$(2,1)$ gives $2z+b\le
H_e(2,1)/\sqrt2+4/f+2\sqrt{8/f}<.77$.
Consequently $k=1$ and the conductor is fifteen.

At $m=4$, isolation at three gives $\alpha=x$
and interchanges the two reciprocal entries
in passing from $S$ to $U$ at the vacuum.
For the same positive form the cross entry
is $-\sqrt2/4$ and the second diagonal at
most $3/4$. Indeed on $A/\sqrt2$ the
expectation of $V$ has modulus at most $1/2$
by the norm, using $y=1/2$ and the induction
sum. In summary
\begin{equation}\label{eq:qgenR}
 \begin{gathered}
   R+u+u'=1-\alpha,\qquad R\ge R_0-z-b/2,\\
   R_0=1-x-y/2+g,\quad
   \begin{array}{c|cccc|c}
   m&x&y&\alpha&g&m\sqrt5\,c_A\\ \hline
   3&1/3&1/3&0&1/2&(1,-1,0)\\
   4&1/4&1/2&1/4&1/6&(1,-2,-1)
   \end{array}
 \end{gathered}
\end{equation}
where $c_A$ lists the differences at the
vacuum for $S,V,U$, minus label first.

\subsection{Two differences in the same Fourier space}

Write $v_5$ for the three expectations on
the unit dimension mode of conductor five, and
$c_B=(z-2/f,b-2z_+,u'-u)$.
We give the weights for the estimate in detail.
The projections on the two normalized label
differences are $\sqrt2 c_A,\sqrt2 c_B$ when
$e=5$. The first of these vectors of labels,
$(A_--A_+)/\sqrt2$, has restricted local support.
At five it is an eigenvector of the compressed
$\sqrt5 S_5$ with sign $\epsilon$, exactly as in
\eqref{eq:qpfM} by the block at five.
It is fixed locally away from the prime divisors
of $5m^2$.

Put $h_0=\max(\omega-\lambda/2,0)$,
$L=(l,n,\omega)$, $B=(-l-h_0,-n-h_0/2,-\lambda/2)$,
and let $C=(I,J',K')$ be three further coefficients.
On the list \eqref{eq:qftvertices} mark the
points of either sign with $a=1$ for $m=3$,
and the points of sign $\epsilon$ with $j=1$
for $m=4$. Keep the local indices in this list
even for coincident points. For the weights
below, with $t$ running over that list, one has
\begin{equation}\label{eq:qgencost}
 L\cdot t+\xi\ \ge\
   \frac{(B\cdot t-\rho)^2}{8\theta}
    +{\bf1}_{\rm marked}\frac{(C\cdot t-\sigma)^2}{8\tau}.
\end{equation}
Include also $(0,0)$ in each local list of
pairs. Omit the first fraction when $e\ne5$.
On the full quadratic type use the first
fraction by concavity as before. Use the second
fraction only on the joint subspace with the
indicated fixed local groups and sign at five,
since the normalized $A$ difference lies there.
This subspace reduces the compressed triple,
and the common factors away from $2,3,5$ are
one there. Thus \eqref{eq:qftcost} with both
projections gives
\[
     L\cdot v_5+{\bf1}_{e=5}B\cdot c_B+C\cdot c_A
                      \ge-\xi-\theta-\tau .
\]

In the table $*$ means $e=8,40$, and the
dash allows both signs. The ten weights
following $\lambda$ are multiplied by $1000$.
\[
\setlength{\arraycolsep}{2.8pt}
\begin{array}{ccc|cc|rrrrr|rrrrr}
m&e&\epsilon&\omega&\lambda&l&n&\xi&\theta&\rho&I&J'&K'&\sigma&\tau\\\hline
3&5&-&1&0&1359&652&617&246&351&0&423&29&-59&31\\
3&5&-&1&4&6967&4940&4045&697&1649&0&20000&-6126&351&1380\\
4&*&+1&0&0&1000&500&449&0&0&-2000&2000&0&-447&335\\
4&*&-1&0&0&1000&500&448&0&0&-590&705&0&132&112\\
4&5&+1&0&0&1000&330&475&107&74&-1784&1733&0&-376&294\\
4&5&-1&1&0&1735&573&634&269&415&-1414&1262&0&248&220\\
4&5&-1&1&2&2578&803&783&115&459&-1249&1238&0&275&208\\
4&5&-1&1&4&6262&2163&2332&285&1274&-2945&3423&0&872&547
\end{array}
\]
By substitution with $2.23606<\sqrt5<2.23607$,
the difference in \eqref{eq:qgencost} exceeds
$.00004$ throughout. The arithmetic is also
checked in the \rankfile{checks/quartictwogenuine.py}{file above}.

Let $H$ bound the remaining modes.
At conductor fifteen use
$2\max(3\omega/2,\sqrt{l^2+n^2})/\sqrt{15}$.
For $(5,8,40)$ with $e=5$ use
\[
 H=\frac{\max(|l-\omega|,l/3+\omega,2n)}{\sqrt8}
          +\frac{\max(l+\omega,2n)}{\sqrt{40}}
\]
by \eqref{eq:qfbvert}. In the two starred
lines use $H=\sqrt{3/16}+1/\sqrt{40}$ by
\eqref{eq:qgenstrip}, allowing the larger
contribution the multiplier $\sqrt{3/2}$.
Inverting at the vacuum and using \eqref{eq:qgenR}
gives
\begin{align*}
    4\omega W+\lambda u
      &\ge l(1-x)+n(1-y)+\lambda(1-\alpha)/2
                  +h_0 R_0+\min(\omega-\lambda/2,0)\\
      &\quad-\xi-\theta-\tau-C\cdot c_A-H-10^{-7}
              -2|B_1|/f-2|B_2|\sqrt{(8-E)/f}.
\end{align*}
Here $E=2/3,2$ respectively at $m=3,4$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quartictwogenuine}]
At $f\ge2000$ the right side exceeds $.016$
for $\omega=0$, which excludes those lines.
The two remaining lines with $\lambda=0$
give $4W>.46$. For $m=3$ the row $J$ has
three signs and unit entry zero. For $m=4$
the row $G$ has three signs and unit entry
one. Both rows are perpendicular to the
dimension row and the two characters at
$B_\pm$. By Lemma~\ref{lem:qgengap},
$f>10^{-6}\sqrt D$. Now the first two lines
give $4W>.73$, $4W+4u>1.38$ at $m=3$.
The last three give $4W>.581$, $4W+2u>1$,
$4W+4u>.787$ at $m=4$. Both violate the
same lemma.
\end{proof}
\section{The other quartic character fields}
\label{sec:quarticotherorbit}

\begin{theorem}\label{thm:quarticotherorbit}
In the setting of Theorem~\ref{thm:quarticlow},
the four supplementary characters cannot form a
single orbit.
\end{theorem}

By Theorems~\ref{thm:quarticpositive}
and~\ref{thm:quarticlong} the only remaining
possibility is a quartic field $L\ne K$,
meeting $K$ in the quadratic field $k$ of
one of the lengths. Here $L$ is abelian by cyclotomicity.
Denote the discriminant of $k$ by
$d$. Thus the supplementary lengths are
$G_+,G_+,G_-,G_-$ and the second evaluations
also lie in $k$, as in Lemma~\ref{lem:q3large}.
Use $m,X,Y,v,a,j,x,y,\delta,\gamma,E$ of
Section~\ref{sec:quartictwogenuine} for one
copy of the pair. Put $T'=mX$, $U'=mY$,
$N=m^2v$.

\paragraph{The short list.}
By squared minors $|\disc L|\mid N^2$, hence
$d\mid N$. Use the integral rows $G,J$ of
Section~\ref{sec:quarticbigpole}, replacing each
of the two characters by the sum of the two with
that length. The traces to $k$ are integral,
and both squared lengths are doubled by
orthogonality. They are even by second rotation
parity, since the rows are fixed by duality and
their evaluations at $\nu_2$ are $a-(d\bmod2)j$
and $2j$. Thus
\[
     d\mid T',\qquad
     4\mid T'+(d\bmod2)(T'/d-2U').
\]

As in Section~\ref{sec:quarticlong},
$s=1-2x<.69975$ by Lemma~\ref{lem:q3gap}.
Also $G_+<2000$ by Theorem~\ref{thm:quartictwogenuine}.
Take the quadratic rays through ratio $2000$
with $G_+\le2000$, $.15\le x\le3/8$,
$4d\delta^2\le1$ by \eqref{eq:q3diff}, and
the divisibilities above. Use
\[
 \begin{gathered}
 \chi(\nu_2)^2\equiv G_+\pmod{2\mathcal O_k},
 \quad 2E+Q^2/s\le8,\quad Q=1-2y,\\
 Q^2+4y^2\le1,\quad
 Q\ge\max\{2s-1,1-2s,4s-4+1/s\} .
 \end{gathered}
\]
Here $\chi$ has length $G_+$. The congruence
follows as in Section~\ref{sec:quarticlong}.
Use $a^2,dj^2\le4T'$ by completing squares
in $E$, and the evaluations of
Section~\ref{sec:quarticbigpole} at odd $N$.

In \rankfile{checks/quarticotherorbit.py}{\nolinkurl{checks/quarticotherorbit.py}}
this gives $54$ length choices, then $886$
choices including the two evaluations. Use
\eqref{eq:q3a} with absolute value and the
doubled difference projection \eqref{eq:q3diff}
at the coefficients of \eqref{eq:qgenstrip}.
Use \eqref{eq:q3b} at the coefficients of
Section~\ref{sec:quarticfour} with $4W\le
4/7+10^{-7}$ and \eqref{eq:q3c}, taking
$R=s$ by isolation if $3\nmid N$.
The $31$ choices including the field are
as follows, with $*$ omitting the conductors.
\[
\begin{array}{c|c|c|c|c}
(d,v,X,Y)&m&(a,j)&\text{conductors of }K&\#\\\hline
(5,5,5,1)&3&(3,1)&*&6\\
         &4&(4,0),(6,2)&*&16\\
         &6&(4,0),(6,2)&*&2\\
(8,2,4,1)&8&(8,2)&(8,16,16)&1\\
         &10&(8,2)&*&3\\
(12,6,6,1)&4&(6,1)&(8,12,24)&1\\
(5,1,3,1)&15&(7,3)&(5,8,40),(5,15,15)&2
\end{array}
\]
At $m=6,10$ we have $1+Q-2s=0$.
Thus $Sx_0=S_2x_0$ for $x_0=P/2$ by the
proof of \eqref{eq:qrweights}. Its entries
on the supplementary labels are $x=1/6,1/5$
respectively, impossible by integrality
away from two.

\paragraph{The projection of the unit.}
Write $z_i=\chi(X_i)$ and
\[
          C_{ij}=\Tr_L(z_i\bar z_j/G_+).
\]
This is the orthogonal projection onto the
supplementary rows. In particular $C_{ii}<1$
by positivity of the dimension row. We have
$C_{00}=2x$ and $\sum_j C_{0j}^2=2x$.

Take $d=5$, $m=3,4$. Then $L$ is biquadratic,
since the cyclic case requires $5^3\mid\disc L$.
In $k$ use $\phi=(1+\sqrt5)/2$. For
$z=h+l\phi$ we have
\[
 \Tr_k(mz/G_+)=h,\qquad
 \Tr_k(mz^2/G_+)=h^2+l^2.
\]
At $m=4$, $L$ is ramified over $k$ at two,
since only two and five can ramify.
The relative trace at two is therefore even,
so $2C_{0j}$ is integral. This gives a row
of squared length two with unit entry one
orthogonal to the dimension row, impossible.

At $m=3$ we have $L=\Q(\sqrt5,\sqrt{-3})$
by the discriminant. The integral row $3C_{0j}$
has unit entry two and tail of squared length
two. On a self-dual column $z_j\in k$, so
the entry is even. Hence the tail consists
of equal signs on a dual pair, forcing
dimension one.

\paragraph{The nonreal fields.}
If $L$ is nonreal, there are two dual pairs of
simples since conjugation interchanges two pairs
of character rows. Choose one simple from each
pair and write $w_i=z_i-\bar z_i$ on them.
Take $g\in\Gal(L/\Q)$ interchanging the lengths.
By orthogonality of the differences of conjugate
rows the matrix with rows $(w_1,w_2)$ and
$(gw_1,gw_2)$ has real determinant of square $N$.
Applying $g$ negates the determinant in the
biquadratic case and fixes it in the cyclic case.
Thus $v$ is the squarefree part of $d$ in the
first case and one in the second.

This excludes nonreal $L$ for $d=12$ since $v=6$. The only
real possibility, ramified at most at two and
three, is $K$ itself. For $d=8$, $m=8$, only
two can ramify. The real quartic field is again
$K$ by the conductor description. The nonreal case requires a biquadratic field by $v=2$, leaving
$L=\Q(\zeta_8)$. Here $G_+=8(2+\sqrt2)$.
On a self-dual column $z_j=h+l\sqrt2$ we have
$C_{0j}=(h-l)/2$. The unit entry of $2C_{0j}$
is one and its tail has squared length one.
Any nonzero self-dual entry in the tail would
again force dimension one. But $2E=4$ exhausts
the squared norm of $\nu_2$ since there are
four self-dual simples. Hence $C\nu_2=\nu_2$,
contrary to $(C\nu_2)_0=C_{00}=1/2$.

\paragraph{The last line.}
At $m=15$ only three and five can ramify.
The biquadratic possibility would be
$\Q(\sqrt5,\sqrt{-3})$ and has just been excluded
by $v=1$. Thus $\disc L$ has square class five.
This excludes $K$ of conductors $(5,8,40)$ by the
regular discriminant, since $N_K(D)$ has even
valuation at five. At conductor fifteen the
argument for the starred row of
Section~\ref{sec:quarticpositive} applies also
with these four labels. Indeed the supplementary
square has entries $ij(R')$ for $i,j\in\Gal(L/\Q)$
by symmetry and insertion. Since $15/G_+$ is
an algebraic integer, we still have
$15R'$ integral and $\Tr_L R'=s=3/5$, so the
normalized quadratic diagonal $r$ of $\sqrt5 S$
is an odd integer divided by three. The quadratic
mode uses the two pairs of equal lengths and
$\sqrt5 V$ has the opposite entries along its
supplementary column by odd isolation. Thus,
with the same squared cross entry $4/9$ and $|r|\ge1/3$,
\[
      6/5=s+Q\le10^{-7}+1/\sqrt5+2\sqrt{2/15}.
\]
This contradiction proves the theorem.
\hfill$\square$%

\section{A unitary construction for \texorpdfstring{$\mathcal R_{15}$}{R15}}
\label{sec:r15construction}

\begin{theorem}\label{thm:a2}
The ring $\mathcal R_{15}$ of \eqref{eq:rot15}
(No.~127) is the Grothendieck ring of a
unitary fusion category. In particular the modular category
with the first algebra condition of Theorem~\ref{thm:rot36}
exists.
\end{theorem}

We use the graph suggested by $1+X$. In the order
$1,X,Y,Z,g,gX,gY,gZ$, write $N_i$ for multiplication by
simple $i$, acting on rows from the right. We have
\[
           I+N_1=BB^t,\qquad
\begin{array}{c|rrrrrrrr}
  i&0&1&2&3&4&5&6&7\\\hline
  \operatorname{supp} B_{i\bullet}&0&01&1235&12356&4&45&1567&12567
\end{array}
\]
with entries zero and one. Put $d_i=\FPdim(i)$,
$\delta=\sqrt{1+d_1}=(1+\sqrt2)(1+\sqrt5)/2$.
We use the matrix construction of Section~\ref{sec:b27}.
We first estimate the errors of the intertwiners
splitting multiplication by a single generator.
We then deduce the hypotheses of
Lemma~\ref{lem:smallpentagon} for the whole ring.

\subsection{The matrices and the error bound}

Each sector has sixteen positions $0,\ldots,15$. The first
eight are called even. Write $D=(d,dB/\delta)$ as a row of
weights. Define sixteen matrices $M_s$ of nonnegative integers.
For even $s$ use
\[
 M_s=\operatorname{diag}(N_s,B^{-1}N_sB).
\]
For $0\le r,i,j<8$ take the odd matrices to be off-diagonal
in blocks, with
\[
 M_{8+r}(i,8+j)=M_{i^*}(8+r,8+j),\qquad
 M_{8+r}(8+i,j)=M_j(8+i,8+r).
\]
Put $H=M_8$ and $K_{ij}=M_i(8,j)$. These symmetric matrices
have upper right blocks $(B_{i^*,j})$ and $B$, respectively.
The following identities follow by multiplication, with
$\det B=-1$.
\[
 \begin{gathered}
 M_s(0,t)=[s=t],\qquad M_s K=K M_s,\qquad
 M_s H=\sum_{j:H_{sj}=1}M_j,\\
 M_i M_j=\sum_k N_{ij}^k M_k,\quad
 M_iD^t=d_iD^t,\quad M_{i^*}=M_i^t\qquad(i,j\ \text{even}).
 \end{gathered}
\]
Both graphs have distance at most eight from the root $0$.

Use $R_0=R_1=K$ as matrices of Hilbert spaces, with orthonormal
bases throughout. Write $F_s$ for a matrix from sector zero
to sector $p(s)=[s\ge8]$ with dimensions $M_s$. Use $L_0=F_8$,
and $L_1$ from sector one to zero also of dimensions $H$. Each
has an arrow map $A_P:PK\to KP$ as in Section~\ref{sec:b27}.
For a map $f:P\to Q$ of matrices write
\[
 \partial(f)=\|A_Q(f\otimes1_K)-(1_K\otimes f)A_P\|
\]
using the maximum operator norm at the positions. If the
arrow maps are unitary, this defect is unchanged by adjoint,
and for compositions and tensor products of contractions it
is at most the sum of the defects. For direct sums take the
maximum. We use also
\begin{equation}\label{eq:r15root}
       \|f\|\le\|f|_0\|+8\partial(f),
\end{equation}
where $f|_0$ is the root row. Indeed, at fixed starting
position $u$, the norm of $1_K\otimes f$ on that row is the
maximum over the rows of $f$ at the neighbors of $u$, and the
norm of $f\otimes1_K$ there is bounded by that of row $u$.
Apply unitarity and follow a path from zero.

\begin{lemma}\label{lem:r15certificate}
One can take all the arrow maps unitary, $F_0$ the identity,
and find unitaries
\[
        U_s:\bigoplus_{j:H_{sj}=1} F_j\longrightarrow
                      F_s L_{p(s)}
\]
of defect at most $\gamma=10^{-13}$, for all sixteen $s$.
For even $i$ there are also maps $r_i:F_0\to F_{i^*}F_i$
of defect at most $\gamma$, with root entry one. At $(u,u)$
write their components at intermediate $t$ as matrices
$T_i(u,t)$, with rows indexed by $F_{i^*}(u,t)$ and columns
by $F_i(t,u)$. Then
\begin{equation}\label{eq:r15weights}
 \left\|T_i(u,t)^*T_i(u,t)-\frac{D_t}{d_iD_u} I\right\|
                \le 10^{-5}\frac{D_t}{d_iD_u}.
\end{equation}
\end{lemma}

\begin{proof}
We describe the data, the tests and the passage to the stated
bounds. The files are
\rankfile{checks/a2.txt}{\nolinkurl{checks/a2.txt}},
\rankfile{checks/a2.cc}{\nolinkurl{checks/a2.cc}} and the runner
\rankfile{checks/a2.py}{\nolinkurl{checks/a2.py}}.

\paragraph{Generating the matrices.}
The data specify the two initial arrow maps for $L_p$. For
arrows $(u,k),(t,h)$ of $K$ the corresponding block has
source at $(u,t)$ and target at $(k,h)$. Take the $1008$
nonempty blocks in lexicographic order of $(p,u,h,t,k)$,
dividing the two integer components by $10^{34}$.
Process the products $F_s L_{p(s)}$ in the order
\[
        0,8,1,9,2,3,6,7,10,11,13,14,15,5,12,4 .
\]
For each neighbor $j$ of $s$ in $H$, propagate the corresponding
column block $V$ of $U_s$ from the root row, where it is
one at $j$. Use a breadth-first tree in $K$ with increasing
neighbor order. Denote a block of the product arrow map by
$B_{uk,th}'$, and write $A_{j;uk,th}$ for a block of $A_{F_j}$.
On a tree edge $u\to k$, if $F_j$ is already known use
\[
        V(k,h)=\sum_{t\sim_K h}
                   B_{uk,th}' V(u,t) A_{j;uk,th}^*.
\]
Otherwise orthonormalize columns of the matrices
$B_{uk,th}' V(u,t)$, taking the largest remaining norm first
until there are $M_j(k,h)$ columns. For the new $F_j$ take
$A_{j;uk,th}=V(k,h)^* B_{uk,th}' V(u,t)$ on all arrows.
For the cups propagate the root entry by
\[
       T_i(k,h)=\sum_{t\sim_K h} A_{i^*;uk,th}\,
                 T_i(u,t)\, A_{i;th,uk}^{\mathsf T}.
\]
These operations merely propose matrices. All subsequent tests
are on integer components with denominator $2^{58}$.

\paragraph{Integer tests.}
Write $\lambda=2^{-54}$. For the arrow maps and the $U_s$,
the components of the entries of $A^*A-I$ and $U^*U-I$
are bounded by $\lambda$. The order is at most $58$.
For the intertwining test of the $U_s$ first truncate each
component of a product arrow entry towards zero at denominator
$2^{58}$. This entry is a single product, by
\eqref{eq:b27tensor}. The two components of each entry of
the intertwining error are bounded by $\lambda$ with this
truncation. The full arrow blocks here have size at most $227$.

For the cups, with $T=T_i$, the same bound $\lambda$ holds
componentwise for
\begin{equation}\label{eq:r15pull}
 T(u,t) A_{i;th,uk}^{\mathsf T} - A_{i^*;uk,th}^* T(k,h).
\end{equation}
For the difference in \eqref{eq:r15weights} the component
bound is $2^{-34}$ with the weight ratio replaced by
\[
  2^{-44}\left\lfloor
  2^{44}\frac{10^{11}w_t}{w_iw_u}\right\rfloor ,
\]
where $w_a$ is $10^{11}D_a$ rounded to the nearest integer.
The formula for $D$ gives these eight values, repeated within
each parity block, in order
\[
\begin{array}{rrrr}
100000000000&1425902031354&4223687942714&5179344056703\\
390627960002&5179344056703&3733059982712&2407157951358 .
\end{array}
\]
The ratio lies between $1/2704$ and one whenever the
space is nonzero. The replacement has relative error below
$10^{-9}$. As the Gram order is at most fifteen,
$15\sqrt2\,2^{-34}\cdot2704+10^{-9}<10^{-5}$ gives
\eqref{eq:r15weights}. In particular $\|r_i\|^2\le1+10^{-5}$
by summing the traces at fixed $u$.

The counts for the two unitarity tests, the intertwining test,
the cup Gram test and \eqref{eq:r15pull}, respectively, are
\[
             295340,\quad295000,\quad8701280,\quad
                    10608,\quad285280 .
\]
The \rankfile{checks/a2.cc}{code} uses the lower triangles for Gram matrices. All
component numerators of the proposed entries and the truncated
products are bounded by $2^{59}$. At denominator $2^{116}$
each difference sums at most $58+15$ complex products or
a Gram sum and its target. The weight numerator before
division is below $2^{124}$. These bounds fit signed
$128$-bit arithmetic.

\paragraph{Polar correction.}
Replace each arrow map and each $U_s$ by its unitary polar
part. The changes are bounded by
$\eta=5\cdot10^{-15}$ since $58\sqrt2\,\lambda<\eta$.
In the intertwining test the total error is at most
\[
       227\sqrt2\,(\lambda+2^{-58}(1+\eta))+6\eta
              <\gamma
\]
by telescoping the products. Keep the cups unchanged.
For fixed $u\to k$ the entries of \eqref{eq:r15pull}
form a vector, over all $t\to h$, of length at most
$48\cdot 15^2$. In its Euclidean norm the two changes
cost at most $2\eta\|r_i\|$, since the two terms are
applications of the respective arrow maps or their adjoints
to the cup vectors. After the change, multiply on the left
by the full unitary arrow map of $F_{i^*}$ at fixed $u,h$,
summing on $t$. Its product with the second term has the
single component $T(k,h)$ on the outgoing arrow $u\to k$.
Thus the vector norm bounds the intertwining error at
$(u,k)$. We obtain
$15\sqrt{96}\,\lambda+2\eta\|r_i\|<\gamma$.
\end{proof}

\subsection{From one generator to the associator}

\begin{proof}[Proof of Theorem~\ref{thm:a2}]
For each pair of even labels take the multiplicity spaces
of the ring. We first construct unitaries
\[
    V_{ij}:\bigoplus_k \C^{N_{ij}^k}\otimes F_k
               \longrightarrow F_i F_j
             \qquad\text{with}\qquad
    \partial(V_{ij})\le1056\gamma=:\alpha .
\]
Take the identity for a unit input. In all other cases
choose any unitary identification at the root, possible
by the first rows of $M_i,M_j$ and commutativity.

Indeed, an alternating word in the $L_p$ starting at zero
of length $n$ has a unitary decomposition by the $F_s$,
of defect at most $n\gamma$, by successive $U_s$. Each
even label occurs in such a word of length at most eight,
by $H$. Tensor the two corresponding inclusions to embed
$F_i F_j$ in a word of length at most sixteen. In the
word decomposition, lift the prescribed root map followed
by this embedding. Between sums of the $F_s$ every root
map lifts by using the very same matrices on multiplicities,
with zero defect and unchanged norm. Return to the word
and compose with the adjoint of the embedding. This gives
a contraction of defect at most $32\gamma$, agreeing at
the root with the prescribed unitary. Both Gram errors are
at most $512\gamma$ by \eqref{eq:r15root}. Passing to the
polar part therefore gives the claimed $V_{ij}$, since it
increases the defect by at most twice the change.

Define $F^0$ on each triple by the change of decompositions
at the root, from left to right, using the $V_{ij}$.
This is normalized and unitary. On the whole matrices the
left decomposition differs from the right one composed with
the multiplicity map $F^0$ by at most $32\alpha$. Indeed
their root rows agree, and each decomposition has defect
at most $2\alpha$. On four factors compare each of the
five moves with the corresponding change of decomposition,
tensoring with identities and taking orthogonal sums.
The pentagon error is thus at most $160\alpha$.

It remains to check the two Gram bounds. For an endomorphism
$B$ of a matrix $P$ use
\[
       \tau_P(B)=
       \frac{\sum_{u,h} D_uD_h\Tr B(u,h)}{\sum_u D_u^2},
               \qquad \tau_{F_i}(1)=d_i .
\]
Let $r'_i$ be the actual unit column of $V_{i^*,i}$. At
the root choose its phase to agree with $r_i$. Then
$\|r'_i-r_i\|\le8(\alpha+\gamma)$ by \eqref{eq:r15root}.

Here $X$ ranges over all simples as in Lemma~\ref{lem:smallpentagon}.
For any unit vector $v$ in the multiplicity space of $j$
in $iX$, denote the corresponding isometry into $F_iF_X$
by $V_v$. Form
\[
       P=(1\otimes V_v^*)(r'_i\otimes1):
                F_X\longrightarrow F_{i^*}F_j .
\]
Its root vector, in the $V_{i^*,j}$ coordinates, is
$W_v^0$ of Lemma~\ref{lem:smallpentagon}. Thus
$P^*P$ differs from $\|W_v^0\|^2 I$ by at most
$32\alpha$, by \eqref{eq:r15root}. If $P_0$ uses $r_i$
in place of $r'_i$, then
\[
  \big|\tau_{F_X}(P_0^*P_0)-d_j/d_i\big|
                        \le 10^{-5}d_j/d_i .
\]
To see this, expand the trace at $(u,h)$ and sum first
over the basis of $F_{i^*}(u,t)$. The resulting contraction
against the $u$ diagonal block of $V_vV_v^*$ at $(t,h)$
uses the transpose of $T_i(u,t)^*T_i(u,t)$ tensored with
the identity on $F_X(u,h)$. By \eqref{eq:r15weights} we
may bound this positive trace above and below by replacing
that matrix by $D_t/(d_iD_u)$ times the identity with
factors $1\pm10^{-5}$. The weight $D_uD_h$ becomes
$D_tD_h/d_i$, giving the asserted bound by isometry.

The second Gram test uses an isometry $V_t$ for a unit vector
in the multiplicity space of $i^*$ in $Xj^*$. Take
$(V_t^*\otimes1)(1\otimes r'_j)$ and use the same argument
at the other end. Here one sums over $F_j(a,h)$ at the
right of the cup. The contraction on $F_{j^*}(h,a)$ uses
$T_j(h,a)T_j(h,a)^*$, with the same bound as in
\eqref{eq:r15weights} since the matrices are square. The
weight $D_uD_h$ becomes $D_uD_a/d_j$, giving $d_i/d_j$
with the same relative error.

In either calculation replacing the cup costs at most
$24(\alpha+\gamma)$ in the Gram operator before rescaling.
Divide the trace by $d_X$ and use
$\max D_u<52$. Both rescaled Gram errors are bounded by
\[
     10^{-5}+2704\bigl(32\alpha+24(\alpha+\gamma)\bigr)
                   <10^{-4},
\]
since the estimates hold for every unit vector. This proves
the hypotheses of Lemma~\ref{lem:smallpentagon}. Its conclusion
and Theorem~\ref{thm:rot36} give the assertions.
\end{proof}

\begin{remark}
The starting graph comes from the candidate algebra $1+X$.
The search uses the fourth rotation on the channels of $X^2$,
including the rotation over $g$, and the predicted spectrum
of the annular action of $X$ on the loops of its multiplication
graph. These constraints considerably reduce the search for
the two arrow maps. No existence of an algebra or assumption
on the center is needed for the integer verification.
\end{remark}
\section{Detecting the other ring by convolution}
\label{sec:a3bridge}

The two rings in Theorem~\ref{thm:rot36} have identical
modular data in the centralizer of the semion. The
following criterion uses a single idempotent to
distinguish a Morita dual of $\mathcal R_{15}$.

\begin{lemma}\label{lem:a3bridge}
In a unitary realization $\cC$ of $\mathcal R_{15}$
suppose
\[
              A=\one+Y+Y^*+Z+Z^*
\]
has a connected separable Frobenius algebra structure
with product $m$, unit $\eta$, counit $\varepsilon$
normalized by $\varepsilon\eta=1$, and coproduct $\Delta$.
Put $d_A=\FPdim(A)$ and consider the convolution
on $\operatorname{End}_{\cC}(A)$ given by
\[
            f\star h=m(f\otimes h)\Delta .
\]
If $p\star p=p$, $p\eta=\lambda\eta$ and
$31<d_A\lambda<41$, then the category of
$A$-bimodules has Grothendieck ring $\mathcal R$
of \eqref{eq:frcandidate}.
\end{lemma}

\begin{proof}
Write $\cD={}_A\cC_A$ and $P=A\otimes A$ with the
outer actions. The category of right $A$-modules is
semisimple by separability. It is indecomposable since
$A$ is simple as a right module by connectedness, and
each module is a summand of a free one. The Morita dual
of $\cC$ with respect to this module category
is $\cD$ in the convention of \cite[\S2.5]{ENOW}.

Put $q=\Delta\eta$. The map
\[
 \Phi_f=(m\otimes m)
       (1\otimes ((f\otimes1)q)\otimes1)
\]
is an anti-isomorphism from the convolution algebra to
$\operatorname{End}_{\cD}(P)$. Indeed a bimodule
endomorphism is determined freely by its value on
$\eta\otimes\eta$, and $q$ is a coevaluation for the
pairing $\varepsilon m$ by the Frobenius and counit
identities. In particular the convolution unit
$\eta\varepsilon$ gives the identity of $P$.
For the order of composition, the value of
$\Phi_f\Phi_h$ on $\eta\otimes\eta$ is
\[
 (m\otimes m)(1\otimes f\otimes1\otimes1)
 (1\otimes q\otimes1)(h\otimes1)q
             =((h\star f)\otimes1)q ,
\]
where we used
$(\Delta\otimes1)q=(1\otimes\Delta)q$ and
$\Delta=(1\otimes m)(q\otimes1)$.

Both outside partial traces of $m$ are
$d_A\varepsilon$. In fact each belongs to the
one-dimensional space $\Hom(A,\one)$ and precomposition
with $\eta$ gives the trace of the identity.
Taking the outside traces thus gives
\[
 \tr_{\cC}\Phi_p=d_A^2(\varepsilon p\otimes\varepsilon)q
                          =d_A^2\lambda .
\]
For a bimodule $B$ its dimension in $\cD$ is its
underlying dimension divided by $d_A$. To see this,
take on the simple right modules their positive
dimensions in $\cC$. This common Perron vector for
the left action is unique up to scale by
indecomposability. Right tensoring over $A$ by $B$
preserves the line, acting by $\FPdim_{\cD}(B)$.
Evaluate at the free module $A$ to obtain the formula.
Consequently the image of $\Phi_p$ has dimension
$d_A\lambda$ in $\cD$.

Both global dimension and Frobenius--Perron dimension
are preserved by duality \cite[Theorem~2.15 and
Corollary~8.14]{ENO}, so $\cD$ is pseudo-unitary.
The braided equivalence of the centers
\cite[Theorem~3.1]{ENOW} preserves their positive
spherical structures by uniqueness
\cite[Proposition~8.23]{ENO}.
The last part of the proof of Theorem~\ref{thm:fib36}
applies to the induction of the unit of $\cD$.
Indeed the four vacuum translates occur once
by Galois symmetry and the only other twist-one
positions form two dual pairs. Their multiplicities
are one by the rational independence of $1/(4n)$
and $1/(4n')$. Thus the ring is commutative of
rank eight, and the semion in the center maps to
a nonidentity line. Since $D>9000$,
Lemma~\ref{lem:lineupper} leaves only $\mathcal R_{15}$
and $\mathcal R$. The lemma uses neither the existence of
$\mathcal R$ nor the count of realized rings.

Suppose the ring were $\mathcal R_{15}$. In
\eqref{eq:free3positive} the change of basis from
$1,\phi,y,\phi y$ to $1,d_X,d_Y,d_Z$ has determinant
$-1$. These dimensions are therefore rationally
independent, since $y=\phi^6+3\sqrt2\phi^3$.
But $\FPdim_{\cD}(P)=d_A=1+2d_Y+2d_Z$, so the total
multiplicities in the four pairs under $g$ must be
$1,0,2,2$. Every summand of $P$ then has dimension
at most one or at least $d_Y>42$, contradicting
$31<\FPdim_{\cD}(\operatorname{im}\Phi_p)<41$.
\end{proof}
\section{A Fibonacci object in the Morita dual}
\label{sec:a3construction}

\begin{theorem}\label{thm:a3}
The ring $\mathcal R$ of \eqref{eq:frcandidate}
(No.~131) is the Grothendieck ring of a unitary fusion
category obtained by Morita duality from the realization
of $\mathcal R_{15}$ in Theorem~\ref{thm:a2}.
In particular the rank-thirty-six problem of
Theorem~\ref{thm:fib36} has a solution.
\end{theorem}

We construct an algebra on $A=\one+Y+Y^*+Z+Z^*$.
Its class is $X^2-X$ in $\mathcal R_{15}$. This choice can
be read from the first row of \eqref{eq:a2modules}, by taking
the internal end at the first position. We first record the
small error estimates needed to use the previous construction.

\subsection{Computing a product in the constructed category}

For the intertwining error in the proof of
Theorem~\ref{thm:a2} we use the bound
$\alpha=33\gamma$ in this section. Indeed taking polar parts of two
invertible matrices of least singular value at least $s$
increases their distance by a factor at most $1/s$. For
$X=UH$, $Y=VK$ their polar decompositions, put
$Z=I-U^*V$. Then
\[
       HZ+ZK=U^*(X-Y)-(X-Y)^*V .
\]
Multiply by $e^{-tH}$ on the left and $e^{-tK}$ on the
right and integrate over $0\le t<\infty$ to get the estimate.
Apply it to the two intertwining paths for the contraction
of defect $32\gamma$, using $s=\sqrt{1-512\gamma}$.
Their polar parts are the two paths for the polar unitary.
In particular the initial unitary associator $F^0$ has
pentagon error at most $160\alpha$. In the proof of
Lemma~\ref{lem:smallpentagon} the successive corrections
are bounded by a geometric sum starting at this error, so
the limiting associator differs from $F^0$ by at most
$320\alpha<1.06\cdot10^{-9}$.

Write $S=(0,2,3,6,7)$ for the labels of $A$ and
$E=S\setminus\{0\}$. Use $\eta:\one\to A$ for the unit
inclusion. We suppress the coherent associators for the
limiting category.

\begin{lemma}\label{lem:a3product}
There is a unital map $m:A\otimes A\to A$ with
$\|m\|^2<190$ and $188<\|r\|^2<190$, where
$r=m^*\eta$. The three errors
\[
 \begin{aligned}
 &m(m\otimes1)-m(1\otimes m),\\
 &(m\otimes1)(1\otimes r)-m^*,\qquad
             (1\otimes m)(r\otimes1)-m^*
 \end{aligned}
\]
have norm below $3\cdot10^{-7}$. Write $P_a$ for the projections onto the simple summands
of $A$ and $z_{ab,c}$ for the column of $m^*$ from $c$
into $ab$. For the numbers
$h_a,p_a,v_a$ given below the matrix
\begin{equation}\label{eq:a3matrix}
    H^0_{cb}=\frac{h_c}{h_b}\sum_{a\in S} p_a\|z_{ab,c}\|^2
\end{equation}
differs from $vv^*/\|v\|^2$ by at most $10^{-6}$ in
each real and imaginary component.
\end{lemma}

Here the order is $S$. Take
\[
\begin{aligned}
 h&=(1000000,6498991,7196766,6498991,7196766),\\
 10^8 p&=(18997284,P,Q,\bar P,\bar Q),\\
 (P,Q)&=(1855481-2654021\mathrm i,-1696516-1850833\mathrm i),\\
 v&=(43585874,V,W,\bar V,\bar W)^t,\\
 (V,W)&=(27666662-39573509\mathrm i,-28012348-30560390\mathrm i).
\end{aligned}
\]

\begin{proof}
Use \rankfile{checks/a3.txt}{\nolinkurl{checks/a3.txt}},
\rankfile{checks/a3.cc}{\nolinkurl{checks/a3.cc}} and
\rankfile{checks/a3.py}{\nolinkurl{checks/a3.py}}, together
with the matrix calculation in
\rankfile{checks/a2.cc}{\nolinkurl{checks/a2.cc}}.
We give the details of the calculation, in particular how
to verify the three estimates without writing the large
associator matrices.

\paragraph{Columns.}
Use the conventions of Section~\ref{sec:r15construction},
choosing the root identifications for $V_{ab}$ to be the
ordinary coordinate identifications. The multiplicity space
of $c$ in $ab$ is then $F_b(a,c)$. Set the unit columns
$z_{0a,a}=z_{a0,a}=1$. For $a,b\in E$, $c\in S$
with $N_{ab}^c>0$ the data specify a vector in the
length-four word space from $a$ to $c$ on $H$.
The triples are lexicographic, with the three intermediate positions compared lexicographically
starting at the last one.
Use denominator $2^{50}$ for the $3532$ complex coordinates.
Pull each vector back to $F_b(a,c)$ by the adjoints of the
column blocks of the $U_s$ along the inclusions determined
by $0,8,1,9,b$. The \rankfile{checks/a3.cc}{replay} uses the dyadic proposals for
these inclusions and truncates towards zero at denominator
$2^{50}$ after each step. The resulting vectors themselves
define $z$, so no error estimate for this choice of coordinates
is required. Put $z=0$ on missing channels. The direct tests give
\[
  1\le\|z_{ab,c}\|\le8\quad(N_{ab}^c>0,\ a,b,c\in S),
    \qquad 188<\sum_{a,b\in S}\|z_{ab,c}\|^2<190
                  \quad(c\in S).
\]
They also give the assertion about \eqref{eq:a3matrix},
using rational arithmetic. The sums bound $\|m\|^2$ and
$\|r\|^2$ as required.

\paragraph{Transport.}
Fix $b,c\in E$ and $y\in S$. For $z=z_{bc,y}$ let
$J:F_y\to F_bF_c$ be the corresponding column of $V_{bc}$,
so $\|J\|\le\|z\|$ and $\partial(J)\le\alpha\|z\|$.
Its root row consists of $z$ at $y$. Transport this row
along $0,8,1,9,a$ in $K$, for $a\in E$. In the notation of
\rankfile{checks/a2.cc}{\nolinkurl{checks/a2.cc}}
the formula on $u\to k$ is
\[
       T(k,d)=\sum_{t\sim_K d}
          A_{F_b F_c;uk,td}\,T(u,t)\,A_{y;uk,td}^* .
\]
It starts with $T|_0=J|_0$. Write $T_y(a,d;x)$ for the
part with rows in $F_b(a,x)\otimes F_c(x,d)$, omitting
$b,c$ from the notation. The exact formula, on the true
input $J|_u$ and with unitary arrow maps, gives $J(k,d)$
with error at most $\alpha\|z\|$ by the defect estimate.
It is contractive in the input, since one applies the
adjoint arrow map of $F_y$, the direct sum of the input
maps, and the arrow map of $F_b F_c$, then takes the
component at $k$.

The \rankfile{checks/a3.cc}{replay} uses the dyadic arrows, within $5\cdot10^{-15}$
of their polar parts, and truncates to denominator $2^{50}$
after each of the actions of $F_y,F_c,F_b$ in that order.
Each intermediate matrix has at most $15$ columns and
$18000=16\cdot5\cdot15^2$ rows, since each simple block
has dimension at most fifteen, and at most five arrows
leave a position. Each truncation thus costs less than
$7\cdot10^{-13}$ in norm. At input norm at most nine the
total extra cost on one edge is below $3\cdot10^{-12}$,
by telescoping. This keeps the norm below nine by induction,
and after four edges gives
\[
             \|T(a,d)-J(a,d)\|\le
           \beta\|z\|,\qquad \beta=3\cdot10^{-11},
\]
using $\|z\|\ge1$ unless the entire calculation is zero.

\paragraph{Three tests.}
For $a,b,c\in E$, $d\in S$ and all eight even $x$, compare
\begin{equation}\label{eq:a3test}
 z_{ab,x}\otimes z_{xc,d}
     \qquad\text{and}\qquad
            \sum_{y\in S} T_y(a,d;x) z_{ay,d}.
\end{equation}
Indeed, with the true $J$ in place of $T$, the second
expression is the right-associated column of the iterated
$m^*$ in the left coordinates for $F^0$. This follows
by evaluating the triple decompositions in row zero, since
the first factor $F_a$ takes that row to $a$. For the two
cup tests write $\bar b=b^*$ on labels and compare
\[
\begin{array}{lll}
 z_{x c,a}[s]&\displaystyle\text{with }\sum_j
  \overline{z_{ab,x}[j]}\,T_0(a,a;x)_{(j,s),1}
       & c=\bar b,\quad a,b\in E,\ x\in S,\\[3pt]
 z_{ay,c}[s]&\displaystyle\text{with }z_{ab,0}\,
     \overline{T_y(a,c;0)_{(1,1),s}}
       & a=\bar b,\quad b,c\in E,\ y\in S .
\end{array}
\]
These are exactly the contractions for the two displayed
cup identities of the lemma, with the same replacements.
Missing unit cases are identities by normalization.

The numbers of scalar tests are $134608,716,716$.
Each component of each difference is at most $2^{-36}$.
Signed $128$-bit arithmetic suffices. In the transports,
after each truncation the component numerators are bounded
by $16\cdot 2^{50}$. Each contraction against an arrow
sums at most $5\cdot15$ products with components bounded
by $2^{59}$ in the other factor. The same bound of $75$
terms suffices at denominator $2^{100}$ in the final tests.

The error due to transport in \eqref{eq:a3test} is bounded
in column norm by $\sqrt5\,\beta\|m\|^2$. Indeed apply
Cauchy--Schwarz to the sum over $y$ and then sum the
squares in the other labels, using the bound for
$\sum_{b,c}\|z_{bc,y}\|^2$. In the first cup test the same
estimate follows by contracting with $m$ after transporting
the cup. In the second one the sum of squared errors at
fixed input $c$ is bounded by
\[
        \beta^2\sum_{a,y}|z_{a\bar a,0}|^2
                  \|z_{\bar a c,y}\|^2
             \le\beta^2\cdot190\cdot5\cdot64 .
\]
Changing to the limiting associator costs at most
$190\cdot1.06\cdot10^{-9}$ in each test. Thus all three
operator errors are bounded by
\[
  \sqrt{2\cdot134608}\,2^{-36}+500\beta
             +190\cdot1.06\cdot10^{-9}<3\cdot10^{-7}.
\]
\end{proof}

\subsection{Correcting the multiplication}

\begin{lemma}\label{lem:a3correct}
There is a connected separable Frobenius algebra on $A$
with unit $\eta$, counit $\eta^*$, product $\mu$ and
coproduct $\Delta$ satisfying
\[
          \|\mu-m\|<4\cdot10^{-7},\qquad
          \|\Delta-m^*\|<0.0013 .
\]
\end{lemma}
\begin{proof}
Put $e=r/\|r\|^2$. Then $me=\eta$ by connectedness and
$\|e\|<0.074$. For a unital product $u$ write
\[
        a=u(u\otimes1)-u(1\otimes u),\qquad
        \delta=\|a\|.
\]
For maps $f:A^n\to A$ use the Hochschild formula
\[
 \begin{aligned}
 D_nf={}&u(1\otimes f)
       +\sum_{j=1}^n(-1)^j f(1^{\otimes(j-1)}
               \otimes u\otimes 1^{\otimes(n-j)})
        +(-1)^{n+1}u(f\otimes1),\\
 h_nf={}&u(1\otimes f)(e\otimes1^{\otimes(n-1)}).
 \end{aligned}
\]
We have $D_3a=0$ by expansion. For the averaging error,
\[
 \|D_2 h_3+h_4D_3-I\|\le
 3\delta\|e\|+\|u\|\bigl(\|ue-\eta\|
       +\|(u\otimes1)(1\otimes e)-(1\otimes u)(e\otimes1)\|\bigr).
\]
Indeed the inside terms cancel except for the first
multiplication in $h_4D_3$. In the initial term
$u(1\otimes u)(e\otimes f)$ associate once and replace
$ue$ by $\eta$. In the first multiplication just singled
out, move the input past $e$ using the last difference
in the bound and associate once to cancel the initial term
of $D_2h_3$. The two final terms cost one more associativity
error.

While $\|u-m\|\le4\cdot10^{-7}$ and
$\delta\le3\cdot10^{-7}$, we have $\|u\|<14$,
$\|ue-\eta\|\le 4\cdot10^{-7}\|e\|$ and the other
difference in parentheses is bounded by
\[
             6\cdot10^{-7}/188 + 8\cdot10^{-7}\|e\| .
\]
Thus the averaging error is below $10^{-5}$.
Replace $u$ by $u+h_3a$, a unital product since $a$
vanishes on unit inputs. The change has norm at most
$1.1\delta$. The new associativity error is
$a-D_2h_3a$ up to a quadratic remainder of norm at most
$2(1.1\delta)^2$. Hence the new defect is at most
$\delta/100$. Starting with $m$ the geometric sum keeps
the iterates in the indicated ball and gives an associative
limit $\mu$ with the first bound.

The pairing $b=\eta^*\mu$ is invariant by associativity.
The first cup test shows
\[
       \|(b\otimes1)(1\otimes r)-I\|
          < 14\cdot 4\cdot10^{-7}+3\cdot10^{-7}
          <6\cdot10^{-6}.
\]
Thus $b$ is nondegenerate. Indeed the displayed composition
factors through the dual of $A$, which is isomorphic to
$A$, so both maps are invertible. Applying the inverse
of the composition to the second leg of $r$ gives the
inverse cup $r'$ with $\|r'-r\|<9\cdot10^{-5}$.
By invariance,
\[
       \Delta=(\mu\otimes1)(1\otimes r')
              =(1\otimes\mu)(r'\otimes1)
\]
is the Frobenius coproduct with counit $\eta^*$.
Equivalently the two formulas agree after pairing one
output with $b$, and coassociativity follows by pairing
the outputs and using associativity. By the cup estimate
\[
 \|\Delta-m^*\|\le 14\cdot9\cdot10^{-5}
      +14\cdot 4\cdot10^{-7}+3\cdot10^{-7}<0.0013.
\]
Finally $\mu\Delta$ is a bimodule endomorphism of the
regular module, hence scalar by connectedness. Its unit
entry is within $0.02$ of $\eta^*m m^*\eta>188$.
Rescaling the coproduct gives a bimodule section of $\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:a3}]
Use the convolution of Lemma~\ref{lem:a3bridge} for the
algebra of Lemma~\ref{lem:a3correct}. In the basis $P_a/h_a$
let $H$ be the matrix of left convolution by $\sum_a p_aP_a$.
Replacing $\mu,\Delta$ there by $m,m^*$ gives exactly
\eqref{eq:a3matrix}. The terms with $a=0$ or $b=0$ are
unchanged by the unit and counit identities. On the remaining
terms $h_c/h_b<1.11$ and
$\|\sum_{a\ne0}p_aP_a\|<0.033$. Therefore each entry of
$H-H^0$ has modulus at most
\[
       1.11\cdot0.033\cdot14\,(4\cdot10^{-7}+0.0013).
\]
By Lemma~\ref{lem:a3product} this gives
$\|H-Q\|<0.004$ for the orthogonal projection
$Q=vv^*/\|v\|^2$.

Integrate the resolvent of $H$ around $|z-1|=1/2$,
dividing by $2\pi\mathrm i$. The resulting idempotent
is within $0.008/(1-0.008)<0.009$ of $Q$, by the
resolvent identity and the bound $2$ for the resolvent
of $Q$. It is again a left convolution operator, since
the finite-dimensional unital algebra of such operators
is closed under taking inverses of invertible matrices.
The regular representation is faithful, so we have a
convolution idempotent whose coefficient on the tensor
unit is the first diagonal entry of the operator.
This coefficient is real by the trace formula in
Lemma~\ref{lem:a3bridge}. Since $0.189<Q_{00}<0.191$
and $188<d_A<190$, its product with $d_A$ lies between
$33$ and $38$. Lemma~\ref{lem:a3bridge} therefore identifies
the ring of $A$-bimodules with $\mathcal R$.

We finish by verifying unitarity. The corrected algebra
is haploid since $\one$ occurs once in $A$. Its pairing
$\eta^*\mu$ and cup $\Delta\eta$ satisfy both triangle
identities by the unit, counit and Frobenius identities.
Thus \cite[Definition~2.14 and Theorem~3.2]{CGGH} gives
an algebra isomorphism to a normalized standard Q-system
$Q_A$. It is simple as a bimodule since even a right
module endomorphism of $Q_A$ is determined by its value
on the unit.

The unitary $Q_A$-bimodules form a rigid $C^*$-tensor
category under tensor product over $Q_A$
\cite[\S4.1, pp.~11--12]{NYtube}. This full subcategory
contains all free bimodules $Q_A\otimes V\otimes Q_A$.
By separability every bimodule is a summand of a free one.
The range projection of the corresponding idempotent
belongs to the same finite-dimensional $C^*$-algebra
of bimodule endomorphisms. Splitting this projection gives
a unitary representative of the summand. Transport along
the algebra isomorphism proves the claim.
\end{proof}

\rankchapter{quarticsigned}{Signed quartic orders and the first octic fields}{%
We pass to the signed order in degree four. Alongside the
quartic argument we begin the study of full degree by separating
octic fields according to conductor.}
\section{The signed order in the quartic case}\label{sec:quarticsigned}

Suppose the category is simple of rank eight, with
commutative Grothendieck ring and quartic dimension
field $K$. Suppose it has no positive conjugate.
Transport so as to maximize $E$ and put
\[
     p=1/D,\qquad q=1/E,\qquad s=\Tr_K p,\qquad
     t=\Tr_K q,\qquad \alpha=E/D .
\]
Use additive indices for $G=\operatorname{Gal}(K/\Q)$.
Thus $q_0\le q_i$ and the four values of $\alpha$
are distinct with minimum $\alpha_0<1$ by simplicity
and Propositions~\ref{li:descent} and~\ref{li:fields}. In fact a forgotten
nontrivial translate of the vacuum cannot be
supported over the unit. The two dimension characters
each generate $K$. Call the other signed positions
the signed complement.

\begin{lemma}\label{thm:quarticsignedmatrix}
If the signed order is noncommutative, its complement
is a single matrix block of rational codegree $b\ge8$.
In particular $t=1-2/b\ge3/4$.
\end{lemma}
\begin{proof}
Indeed the dimension rows leave room only for a single
$2$ by $2$ block, whose codegree is fixed by Galois.
The alternating trace $\tau([A,B]C)$ in the signed
order has even entries since the two orders agree
modulo two. As in Section~\ref{sec:nccubic}, its
squared norm over unordered triples is $2b$, and
contraction against the signed dimension row vanishes.
All entries of this row are nonzero, so each edge of
a nonzero triple belongs to a second such triple.
Thus there are at least four triples and $2b\ge16$.
\end{proof}
\section{Two rational codegrees and one quadratic pair}
\label{sec:quarticonegenuine}

\begin{theorem}\label{thm:quarticonegenuine}
Under the hypotheses of Theorem~\ref{thm:quarticlow},
suppose the supplementary lengths are $g,h,F_+,F_-$
with $g\le h$ rational and $F_+>F_-$ quadratic
conjugates. Then
\[
               8\le g<500,\qquad h<10^4 .
\]
If $F_+\ge2000$ then $h\le40$ and the conductors
of $K$ are $(5,8,40),(5,15,15)$ or $(5,20,20)$.
\end{theorem}

Work in a positive conjugate. The lower bound on $g$
follows from the small codegree exclusions, now including
Theorem~\ref{thm:quarticeightsixteen}. Write $G,H,C_+,C_-$
for the labels in order. Put
\[
 \begin{gathered}
 F_\pm=m(X\pm Y\sqrt d)/2,\qquad
 \chi_\pm(\nu_2)=(a\pm j\sqrt d)/2,\qquad
 N=m^2v,\quad v=(X^2-dY^2)/4,\\
 z=X/(mv),\qquad b=(aX-dYj)/(2mv),\qquad
 p=Y/(mv),\quad q=(aY-jX)/(2mv).
 \end{gathered}
\]
Use $E=\sum_\pm\chi_\pm(\nu_2)^2/F_\pm$ as in
Section~\ref{sec:quarticbigpole}.
Take $t,u$ to be the second evaluations of the two
rational characters when $G,H$ are singletons.
Otherwise $g=h$ and we take both $t,u$ equal to
the average of the two evaluations. Write $\delta$
for the signed quadratic discriminant of this
last pair, zero in the singleton case. Put
\[
 \begin{gathered}
 x=1/g+1/h,\qquad y=t/g+u/h,\qquad E_0=t^2/g+u^2/h,\\
 s=1-z-x,\qquad Q=1-b-y,\qquad
 L=s^2+2z^2+4/g^2+4/h^2.
 \end{gathered}
\]
The finite checks in this section are in
\rankfile{checks/quarticonegenuine.py}{\nolinkurl{checks/quarticonegenuine.py}}.

\subsection{The larger quadratic lengths}

Suppose $f=F_+\ge M=2000$. Use
Section~\ref{sec:quarticlarger} with
$r=l(1-x)+n(1-y)$. In \eqref{eq:qlarger} we may use
$8-E_0-2[\delta<0]$ in place of eight in the error.
Indeed a nonreal pair gives two non-self-dual simples.
Thus
\begin{equation}\label{eq:qogstrip}
 |l(1-x)+n(1-y)|\le 10^{-7}+\sum_\eta w_\eta H_\eta(l,n)
       +2l/M+2|n|\sqrt{(8-E_0-2[\delta<0])/M},
\end{equation}
where the weights on the three nontrivial characters
are one except for $\sqrt{3/2}$ at conductor $d$.

At $(4,1)$ and $(2,1)$ the weighted sums on the $209$
profiles are below $3.773$ and $2.251$, respectively.
Hence $4x+y>1.09$ and $2x+y>.60$.
Each term in $4x+y$ is at most $.8$ by
\eqref{eq:q3rat}, including for averages.
For instance check the integers below $160$ and
use $4/h+\sqrt{8/h}<.29$ above, which also gives
$h<160$. Take $t,u$ by \eqref{eq:q3rat} and require
\[
             E_0\le8-2[\delta<0],\qquad
             4(t/g)^2+4(u/h)^2\le1 .
\]
For rational characters, dyadic valuation one on
either length requires it on both, and $y=x$.
Indeed Theorem~\ref{thm:quarticdyadic} makes $G+H$
a block sum fixed by $S_2$, and odd Bruhat gives
the equality on the dimension positions.
Otherwise use the restrictions of
Section~\ref{sec:quarticonepair} on $\delta$ and
$2t$, namely
\[
    |\delta|\mid2g,\quad |\delta|\le g,\qquad
    g/|\delta|\ \text{square if }\delta<0,\qquad
    2t\equiv g\bmod4\ \text{if }2\mid\delta .
\]

Test \eqref{eq:qogstrip} at the pairs of
Section~\ref{sec:quarticlarger} used in the coarse
list. Apply the determinant conditions there with
$ghdv$ in place of $hdv$, replacing $gh$ by
$|\delta|$ when $G,H$ are conjugate. In this
case the product of lengths on these two positions
is a square, and their character field contributes
$|\delta|$ to the absolute discriminant.
In particular we test whether some squarefree
$v\mid d$, a square modulo the odd primes of $d$,
gives the required parity. We count the field
profile, $d,g,h,t,u,\delta$, ordering the evaluations
at equal singleton lengths. This leaves $35$ choices
with $h\le40$.
\[
\begin{array}{c|rrrrr}
 \text{conductors}& (5,8,40)&(5,8,40)&(5,8,40)&(5,15,15)&(5,20,20)\\
 d&5&8&40&5&5\\\hline
 \#&5&10&4&15&1
\end{array}
\]

\subsection{The larger rational lengths}

Now $F_+<2000$. The argument of
Section~\ref{sec:quarticlong} gives $s<.69975$,
since $h^4\mid N_K(D)$. We have $4W\le C+10^{-40}$
with $C=4/7$ by Lemma~\ref{lem:q3gap}, increasing the
error to $10^{-7}$ in the combined tests.
Use the integral rows of
Section~\ref{sec:quarticbigpole}, written here as
$B_0,J_0$ to distinguish them from the labels.
In $J_0$ and $B_0+kJ_0$, $|k|\le8$, use $C=2/5$
for a tail of squared length three by the proof of
\eqref{eq:qrften}, and $C=1/2$ for a tail of
squared length five by Lemma~\ref{lem:q3gap}.
Exclude a tail of length one since a nonunit cannot
have dimension one. For a rational character of
length eight also use $C=16/33$ by
Section~\ref{sec:quarticpoles}.

Test first $g,h\ge500$. Then test $8\le g<500$
and $h\ge10^4$, now with two rational characters.
In both tests $z>.17515$. Enumerate $m,X,Y,v,a,j$
as in Section~\ref{sec:quarticbigpole}, allowing
$z\le3/4$ and taking $F_+\le2000$. After the row
conditions and projections on the quadratic difference
alone at $(2,\pm1),(4,1),(1,1)$ we obtain $453$
choices including $d$.

Here are the interval tests. Omit both rational
positions in the \rankfile{checks/quarticonegenuine.py}{first calculation} and just $H$
in the second. Write $w=2/500,1/10^4$ respectively.
Compute $s_+,Q_0,E_0$ with the omitted terms zero
and put
\[
       s_-=s_+-w,\qquad |Q-Q_0|\le\sqrt{(8-E-E_0)w}.
\]
Use $s\in[s_-,s_+]$ and form $L_-$ using $s_-$
and the same omissions. Require $2L_-\le1+s_+$.
By the second moment, the norm of $V$ and Parseval,
intersect the interval for $Q$ with
\[
\begin{aligned}
 Q&\ge\max\{2s_--1,1-2s_+,3L_--1-s_+,
                    4s_--3+2(1-s_+)^2/(1-L_-)\},\\
 Q^2&\le\min\{(8-E-E_0)s_+,1-2b^2-4(t/g)^2\},
\end{aligned}
\]
omitting the last term $4(t/g)^2$ when appropriate.
Use the endpoints in \eqref{eq:q3a}--\eqref{eq:q3c}
including \eqref{eq:q3diff} with subtraction
$2d(lp+nq)^2$ under the radical. Use the coefficients
of Section~\ref{sec:quarticfour} together with $(2,-1)$
for two rotations, and the preliminary upper bound
on $s$ of Section~\ref{sec:quarticrat}.
The \rankfile{checks/quarticonegenuine.py}{first calculation} is empty. In the second we
obtain $177$ choices including the field and $g,t$.
All have $d=v=5$.
\[
 \begin{array}{c|rrrr}
 (X,Y,m)&(5,1,3)&(5,1,4)&(10,4,7)&(10,4,9)\\\hline
 \# &158&11&6&2
 \end{array}
\]

\paragraph{The local restrictions.}
At any odd prime $l\mid m$ prime to $dXY$ we
still have the parity assertion of
Lemma~\ref{lem:qbppartner}. Indeed the two
quadratic characters have distinct residues of
a simultaneous unit, both different from one.
Each must meet a dimension position and, by
the same ratio argument, the dimension positions
come in two pairs with these residues. The two
rational characters could meet one another, but
neither can join the indicated blocks. The same
determinant calculation on a block of three
positions applies. This removes $45$ choices,
including all those at $m=7,9$.

For $m=4$ we have $y=x$. Here the same
distinction at two holds by the values
$\phi^{\pm2}$, which reduce to the two elements
of order three over $\F_2$. Thus the sum of
the two rational labels is a sum of blocks,
and the argument of the first subsection applies.
Use this equality also at $v_2(g)=1$. Requiring
\[
               |t-1|/g\le\sqrt{8/10^4}+10^{-4}
\]
in these cases removes $64$ more choices.

Finally the estimates at $m=3,4$ in the proof of
\eqref{eq:qgenR} give
\[
    R\ge s+(Q-1)/2+
        \begin{cases}
           1/2&m=3,\\
           1/6&m=4 .
        \end{cases}
\]
For clarity, the column used there is $C_++C_-$.
At $m=3$ every remaining field ramifies at three and
each $C$ meets two dimension positions by the block
argument above. The block sum forces $k=1$ in the
notation of that proof. The third entries at the
vacuum on the two $C$'s vanish by the same
integrality and difference projection. At $m=4$
the column is fixed at three and the estimate uses
only its second evaluation sum divided by the
lengths, $b=1/2$. These proofs require no conjugacy
of $G,H$.

These interval bounds exclude $66$ further choices.
The two remaining cases have
\[
       (5,15,15),\qquad g=9,\quad t=1,\quad
       m=4,\qquad (a,j)=(4,0),(6,2).
\]
They contradict \eqref{eq:qt5unram}. Indeed $v_3(h)$
is even by determinant parity, and the quadratic
pair contributes a unimodular summand at three.
Every dimension factor must meet a rational
character by Lemma~\ref{lem:pureprime}. Hence
\eqref{eq:qt5n} gives the even exponent
$\max(2,v_3(h))$, excluded for the cyclic field
ramified at three. This proves
Theorem~\ref{thm:quarticonegenuine}.
\hfill$\square$%

\section{Excluding two pairs of distinct quadratic lengths}
\label{sec:quarticboth}

\begin{theorem}\label{thm:quarticboth}
In the setting of Theorem~\ref{thm:quarticlow},
at least two of the four supplementary codegrees
are rational.
\end{theorem}

By Theorems~\ref{thm:quartictwogenuine}
and~\ref{thm:quarticotherorbit} it remains to
exclude two quadratic character orbits each with
unequal lengths below $2000$. The two orbits
may have the same lengths. All characters are
real, and all simples are self-dual.

\subsection{The ranges and the two sums}

Use Section~\ref{sec:quartictwogenuine}. Denote
the parameters $(d,v,X,Y,m)$ of the first pair
by $A$, those of the second by
$B=(e,u,X',Y',n)$. Thus
\[
 G_\pm=m(X\pm Y\sqrt d)/2,\qquad
 \chi_{A_\pm}(\nu_2)=(a\pm j\sqrt d)/2 .
\]
Use primes for the other pair. Write $x,y$ for
the two sums on $A$, $z,b$ for those on $B$,
and $\delta_A,\gamma_A,\delta_B,\gamma_B$ for
the differences, minus label first. We order
by decreasing mass $x\ge z$, breaking ties
by decreasing lexicographic order on the
parameters and then on $(a,j)$.

Here are the details of
\rankfile{checks/quarticboth.py}{\nolinkurl{checks/quarticboth.py}}. In
\eqref{eq:q3a} use absolute value and the
difference projections \eqref{eq:q3diff}
at the coefficients
\[
 (1,0),(0,1),\quad (l,1)\ (1\le l\le6\text{ or }l=8),
 \quad (l,-1)\ (1\le l\le4),\quad
 (l,2)\ (l=1,3,5,7).
\]
In \eqref{eq:q3b} use the coefficients of
Section~\ref{sec:quarticfour}, with the same
outward rounding and error allowance.
Use $W\le1/7+10^{-40}$ and the resulting
individual field bounds on $s$ of
Section~\ref{sec:quarticrat}. Thus $s<.69975$
and $x>.15$.

Take the quadratic rays through ratio $2000$
with $G_+\le2000$, $x\le3/4$ and
$2d\delta_A^2\le1$, and similarly for $B$.
Use the integral rows $G,J$ and divisibilities
of Section~\ref{sec:quarticbigpole}.
Require every $G+iJ$, $i\in\Z$, to have
squared length at least three, since its unit
entry is one. There are $90$ choices of $A$
before adjoining the field and $B$.
Use $s\ge1/4$, $2L\le1+s$ with
$L=s^2+2x^2+2z^2$. Apply the determinant test
of Section~\ref{sec:quarticlarger}, with $devu$
in place of $hdv$.

For each prime $q\mid m$, $q\nmid dXY$,
omitting two if ramified in $K$, require
\[
       v_q(m)\equiv{\bf1}_{q\mid\disc K}\pmod2
\]
unless $q\mid n$, $d=e$ and
$X^2u\equiv (X')^2 v\bmod q$. Indeed the
two residues of the ratios $G_\pm/G_\mp$ are
distinct and neither is one. To meet either
label the other pair must have the same
quadratic character by the simultaneous units,
and the two ratios must have the same trace
$X^2/v-2$ modulo $q$. Its lengths must also
be nonunits there. In the absence of such
a partner the proof of Lemma~\ref{lem:qbppartner}
applies, with two dimension positions in
each block. At unramified two the dimension
valuation is already integral. Apply the
same test interchanging the pairs.
The counts for the lengths with the field,
then after the determinant, the partner test
and \eqref{eq:q3a} at $(1,0)$, are
$47487,35593,9104,3022$.

For each pair take the second evaluations of
Section~\ref{sec:quarticbigpole}, checking the
individual radicands at all the listed coefficients.
Use \eqref{eq:quarticQ} and
\[
      Q^2+2y^2+2b^2\le1,\qquad Q^2/s+E+E'\le8 .
\]
If $1+Q-2s=0$, then $x,z$ have power-of-two
denominators by the proof of \eqref{eq:qrweights},
using the pair sums. Apply \eqref{eq:q3b}
with \eqref{eq:q3c} and $R=s$ if $3\nmid mvnu$.
In the gap bound replace seven by eight for a
tail of squared length five in $J$ or $G+iJ$,
$|i|\le25$, on either pair. Replace it by ten
for a tail of squared length three, as in
\eqref{eq:qrften}. Then use \eqref{eq:q3a}
with both differences. The four counts are
$727267,388622,13081,2467$.

Put $A^0=(A_++A_-)/\sqrt2$,
$D_A=(A_--A_+)/\sqrt2$ and similarly for $B$.
Write $r,t$ for the cross entries of $S,V$
on $A^0,B^0$. On $P/2,A^0,B^0$ the first
matrix is
\[
  \begin{pmatrix}
   s&\sqrt2 x&\sqrt2 z\\
   \sqrt2 x&1-2x-r&r\\
   \sqrt2 z&r&1-2z-r
  \end{pmatrix},
\]
by the induction sum, and the second has
$Q,y,b,t$ in place of $s,x,z,r$.
Both $r,t$ are multiples of $1/\gcd(m,n)$.
Indeed $m\sum_\pm\chi_{A_\pm}/G_\pm$ is
integral by the codifferent, since the primitive
factor of norm $v$ divides $\sqrt d$.
Apply this row at a forgotten class and a
second rotation with insertion, and interchange
the pairs. For $d\ne e$ the four individual
cross entries coincide and are rational by
symmetry and insertion, so $r,t$ are multiples
of $2/\gcd(m,n)$ by primitivity. For odd
$\gcd(m,n)$ take $t=r$ by odd isolation on
one sum. Indeed odd $m$ implies $d,v$ odd
by $d\mid m^2v$ and squarefreeness.
Require the last two columns in both matrices
to have norm at most one, and the last two
rows and columns of $I+V-2S$ to give a
positive semidefinite matrix.
This leaves $1558$ choices with $d=e=5$ and
$30$ with at least one discriminant eight.

\subsection{Local invariants and the third rotation}

We use the following notation for the short lists.
\[
\begin{array}{c|rrrrrr}
 &C_m&L_m&T_m&M_m&H_m&N_m\\\hline
 (d,v,X,Y)&(5,5,5,1)&(5,5,10,4)&(5,5,25,11)&
 (5,1,3,1)&(8,2,4,1)&(8,2,20,7)
\end{array}
\]
Write $E_d$ for the unit dimension mode of
conductor $d$ positive at the vacuum, and
$p_d,y_d,w_d$ for the expectations there of
$S,V,U$. Define
\[
  \eta_\pm=U_{0,A_\pm},\quad
  \alpha_A=\eta_++\eta_-,\quad
  \Delta_A=\sqrt d(\eta_--\eta_+).
\]
The three entries from $E_d$ to $D_A$ are
$\sqrt2(\delta_A,\gamma_A,\Delta_A/\sqrt d)$,
as in Section~\ref{sec:quarticfifteen}.
In particular $|\Delta_A|\le1/\sqrt2$ for
$d=5,8$. We have $R=1-\alpha_A-\alpha_B$.
For these two discriminants if $3\nmid m$
then $\alpha_A=x$ and
$\Delta_A=-\sqrt d\,\delta_A$ by odd isolation.
For $d=v=5$ and $3\mid m$, also use the two
combinations $U^\pm=U_{\pm1}$ of Lemma~\ref{lem:thirdparts}
corresponding to $\Re z\pm\Im z/\sqrt3$. Write
$M^\pm,J^\pm$ for $m\alpha_A,m\Delta_A$ computed
with these combinations. Then
\begin{equation}\label{eq:qboththree}
 \begin{gathered}
   M^\pm,J^\pm\in\Z,\qquad M^\pm\equiv J^\pm\bmod2,\\
   m\alpha_A=(M^++M^-)/2\in\tfrac32\Z,\qquad
   m\Delta_A=(J^++J^-)/2\in\tfrac32\Z .
 \end{gathered}
\end{equation}
Indeed take the full third rotation at the vacuum
and write $\omega=\exp(2\pi\mathrm i/3)$.
Its entry at $A_+$ times $m\sqrt5$ is integral
in $\Z[(1+\sqrt5)/2,\omega]$, since the primitive
factor of norm five divides $\sqrt5$. It vanishes
modulo $1-\omega$ by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}
and unramifiedness at three. The conjugate over
$\Q(\omega)$ is the negative of the corresponding
value at $A_-$. Thus its negative trace and its
difference with the conjugate divided by $\sqrt5$
are in $(1-\omega)\Z[\omega]$ and agree modulo
two. Taking the two combinations proves
\eqref{eq:qboththree}.

In this section we use these combinations only at
conductors $(5,8,40)$, writing $R^\pm,W^\pm$ for the
corresponding values. All the rotation costs
in \eqref{eq:q3b} below still hold there by
Lemma~\ref{lem:thirdparts}. In particular
$|J^\pm|\le m/\sqrt2$ by projection at five.
We use \eqref{eq:q3c} and \eqref{eq:qbothR} only
for the original $U$, before choosing a sign.
Isolation gives the same entries for either
combination on a pair prime to three.
The dimension bounds with denominators eight
and ten apply to $W^\pm$ as explained after
Lemma~\ref{lem:q3gap}. Indeed the other
codegrees are below $4000$.

For any pair with $x=1/4,y=1/2$ and $3\nmid m$
we also have
\begin{equation}\label{eq:qbothR}
             R\ge s+(Q-1)/2+1/6
\end{equation}
by the proof of \eqref{eq:qgenR} on $P/2,A^0$.

At two call a pair of discriminant five
distinguished if $m$ is even and $X$ odd.
The simultaneous units separate its two labels,
taking the two nonidentity cube roots at a
shift interchanging the labels. For $X$ even
all its residues of ratios are one, as also
for a pair of discriminant eight.
A distinguished pair must meet the dimension
positions unless the other pair is distinguished.
For if it does not, its labels cannot stand
alone and must meet labels with the same
residues. If both pairs are distinguished
and neither meets the dimension positions,
$P$ is fixed at two by Theorem~\ref{li:invariance}.
Then $y=x,b=z$ by Bruhat. If either meets
a dimension position, the dimension positions
fall into two classes of two according to their
ratios, as in Lemma~\ref{lem:qbppartner}.
In particular, a second pair of trivial ratios
has its sum fixed at two. It must have integral
dyadic mass and $b=z$.

Suppose $A$ is distinguished, the second
discriminant is five, and at least one of
$y=x,b=z$ fails. Write $\sigma=0$ if $B$
is not distinguished. Otherwise write
$\sigma=1$ for matching the two plus labels,
$-1$ for matching a plus with a minus. The
first match holds exactly for
$XY\equiv X'Y'\bmod4$, by reducing
$(X^2-2v+XY\sqrt5)/(2v)$ in the basis
$1,\phi$, since $v=1,5$.
Summing the residue blocks of each ratio
class and subtracting, we find
\[
      \theta\sqrt2 E_5+D_A+\sigma D_B
        \quad\text{fixed at two},\qquad\theta=\pm1 .
\]
Here an odd pair is omitted by isolation.
The compression of $S+V$ kills this vector
by the multiplier $-1$ at five. By
\eqref{eq:qftvertices} its norm on the
quadratic type is at most $3/(2\sqrt5)$.
Projecting $E_5$ perpendicular to the fixed
vector therefore gives
\begin{equation}\label{eq:qbothbeta}
 \sqrt5|p_5+y_5|=|\beta|
 =\sqrt5|\delta_A+\gamma_A+
                \sigma(\delta_B+\gamma_B)|
 \le\begin{cases}1/2&\sigma=0,\\3/4&\text{otherwise}.\end{cases}
\end{equation}
Likewise if only $A$ has nonunit lengths at
three, $d=5$ and $3\nmid XY$, its two
distinguished ratios give a fixed vector
$\theta\sqrt2 E_5+D_A$ at three. Now use
$\sqrt5(S+U)$ of norm at most $4/3$. Thus
\begin{equation}\label{eq:qbothbeta3}
        \sqrt5|p_5+w_5|
           =|\sqrt5\,\delta_A+\Delta_A|\le4/9 .
\end{equation}
These arguments use the local diagonal and
upper triangular compressions in
Lemma~\ref{li:shell}.

\subsection{The discriminant eight}

Whenever a $C_4$ occurs with discriminant
eight on the other pair, impose the dyadic
mass and evaluation conditions just proved.
The $30$ choices reduce to the following
twelve, with conductors $(5,8,40)$ except
for $(8,16,16)$ in the last case.
\[
\begin{array}{c|c|c|c}
 A&(a,j)&B&(a',j')\\\hline
 C_4&(4,0),(6,2)& H_{10}&(4,1)\\
 C_4&(6,2)&N_{50}&(72,25)\\
 H_8&(8,2)&L_8&(8,4),(14,6),(20,8)\\
 H_8&(8,2)&L_9&(18,8)\\
 H_8&(8,2)&C_5,L_{10},H_{10}&
     (3,1)\ ;\ (14,6),(22,10)\ ;\ (4,1)\\
 H_8&(8,2)&H_8&(8,2)
\end{array}
\]
In every case $W\le.1+10^{-40}$ by the
row $G$ at $C_4$ or $G-J$ at $H_8$.
With $H_8,L_8$ both masses are $1/4$.
There is one dimension place at two.
Both pairs must meet it by nonintegrality
of either mass and of their sum, using
local conjugacy. The common residue is
rational from $H_8$. Thus $J_B$ is even
and $G_A\equiv G_B\bmod2$. The integral
rows $J_B/2,(G_A+G_B)/2$ both have
squared length four. The first has odd
second evaluation at $(14,6)$, and the
second has odd evaluation at $(8,4),(20,8)$.

For the rest take $(l,n)=(3,3/4)$ in
\eqref{eq:q3b}, projecting also on each
difference as in \eqref{eq:q3diff}. The
bounds at $5,8,40$ have respective numerators
$7/4,2,4$ by \eqref{eq:qftvertices}
and \eqref{eq:qfbvert}. For each pair at
eight subtract from the square of the
second numerator
\[
              2\{\sqrt8(2\delta+3\gamma/4)\}^2 .
\]
The quantity in braces is $1,4/5,31/25$
at $H_8,H_{10},N_{50}$ respectively.
With two $H_8$ the term at eight thus
vanishes. Since $s=R=1/2,Q=0$ and the
two faithful phases at three are imaginary,
we obtain $4W\ge2-\sqrt{10}/2-10^{-7}$.
With $s=R=11/20,Q=3/10$ we get
\[
   4W\ge 2.425-\frac{7}{4\sqrt5}
           -\frac{\sqrt{4-2(4/5)^2}}{\sqrt8}
           -\frac4{\sqrt{40}}-10^{-7}>.426 .
\]

This leaves $H_8,L_9$. Here $s=19/36$,
$Q=5/18$. We record a test also used below for
$L_9$ beside $C_4$ or $C_5$. For the pair $L_9$
take $m=9$ in \eqref{eq:qboththree}. Then
$9\alpha_{L_9}\le3$. Indeed with $H_8$ or $C_4$
we have $R\ge1/3$ by \eqref{eq:qbothR},
so $9\alpha_{L_9}\le9(3/4-1/3)<9/2$.
With $C_5$ use $s=Q=26/45$, giving
$R\ge11/30$ by \eqref{eq:q3c} and
$9\alpha_{L_9}\le9(4/5-11/30)<9/2$.
Now apply the divisibility by $3/2$
in \eqref{eq:qboththree}.

If either $M^\pm\le2$, use that combination.
With $H_8$ we have $R^\pm\ge3/4-2/9$.
Otherwise both $M^\pm=3$ and both $J^\pm$
are odd with $|J^\pm|\le6$. Their mean is
an integral multiple of $3/2$, hence belongs
to $\{-3,0,3\}$. With the original $U$ this
gives $R=5/12$ and $|\Delta_{L_9}|\le1/3$.
The difference projection at five then subtracts
at least $2(2/3)^2$ from the squared numerator
since $\sqrt5(\delta_B,\gamma_B)=(4/9,-4/9)$.
Thus with $R_*=19/36$ or $5/12$ respectively
and $W_*$ for the chosen combination,
\[
 4W_*\ge3s+3Q/4+R_*
 -\frac{\sqrt{(7/4)^2-{\bf1}_{R_*=5/12}\,8/9}}{\sqrt5}
 -\frac12-\frac4{\sqrt{40}}-10^{-7}>.404 .
\]
This excludes discriminant eight.

\subsection{Two pairs of discriminant five}

\paragraph{Two copies of $C_4$.}
There are $30$ such choices. The ratios distinguish
the two plus labels from the two minus labels
at two. A matching pair of labels from the
two orbits would give $G_A\equiv G_B\bmod2$
by local conjugacy, so $(G_A+G_B)/2$ has
unit entry one and squared length two.
Thus each label meets a different dimension
position. This requires two unramified in $K$
and excludes the cyclic case, where the
Frobenius is of order four. Indeed its square
fixes both labels in either orbit.
In the list this leaves conductors $(5,c,c')$
with $c\ge13,c'\ge65$ and
$y=b=1/2$, $Q=0$.

Write $P_{A_\pm},P_{B_\pm}$ for the dimension
positions matched at two. The four sums of
matched positions are fixed there. Also
$S_2 A^0=S A^0$, since at five the pair
is one block by the conductor, and there
is isolation elsewhere. Pairing with those
sums gives, on induction,
\[
       S_2 A^0=P/(4\sqrt2)+3A^0/4-B^0/4 .
\]
The analogous formula holds for $B^0$.
Thus $A^0-B^0$ is fixed by $S_2$, by its
norm.

At five $\sqrt5[S_5]D_A=\epsilon D_A$,
$\epsilon=\pm1$ by \eqref{eq:qpfM}.
Since $D_A$ is fixed away from two and five,
\[
   \langle E_5,S_2D_A\rangle
      =\epsilon\sqrt5\langle E_5,SD_A\rangle
      =\epsilon\sqrt2/4 .
\]
All other dimension modes have zero entry
by the odd diagonals. Write
$2\theta E_5=P_{A_-}-P_{A_+}+P_{B_-}-P_{B_+}$,
$\theta=\pm1$. Pairing again with the
matched sums, we get
\[
 \langle D_A,S_2D_A\rangle=1-\theta\epsilon/4,
 \qquad \langle D_B,S_2D_A\rangle=-\theta\epsilon/4 .
\]
Thus $\theta\epsilon=1$, and the analogous
identities at $B$ show that $D_A-D_B$ is
fixed by $S_2$. Subtracting the two fixed
differences from combinations of the matched
sums proves that both remaining dimension
modes are fixed at two.

Now $\sqrt5|\gamma_A|=\sqrt5|\gamma_B|=1/2$
exhausts the column bound for $V$ on $E_5$,
so $y_5=0$. Equation~\eqref{eq:qbothbeta}
gives $\sqrt5|p_5|=1/2$. On the two remaining
modes $y_i=\eta_i(2)p_i$ with opposite signs
by Bruhat, where $\eta_i$ denotes the
corresponding character. Since $Q=0$,
vacuum inversion gives $|p_c-p_{c'}|<10^{-7}$.
But inversion for $S$ would then give
\[
      1/2-1/(2\sqrt5)\le 2/\sqrt{65}+10^{-6},
\]
which is false.

\paragraph{Further tests.}
For $A=C_3$ the proof of \eqref{eq:qgenR}
up to the size estimate at $(2,1)$ applies
without a large second pair. In fact a
partner from $B$ is still unramified at three.
Thus $\alpha_A=0$, $k=3-e_3$ where $e_3$ is
the ramification index in $K$, and
$r=(1-k)/3$. For $k=2$ use
$1\ge R\ge3/2-z-b/2$. For $k=1$ both
blocks contain two dimension positions and
one $A$ label. Thus the sum on $B$ is fixed
at three, giving $R=1-z$.
Use these conditions in \eqref{eq:q3b}
with $4W\le.4+10^{-7}$. This leaves
$308$ choices.

Apply \eqref{eq:qbothbeta} where available
and in \eqref{eq:q3a} use for the term at
five the bound
\[
 \frac{|l-n|\sqrt{1-10(\delta_A^2+\delta_B^2)}
                         +|n\beta|}{\sqrt5}.
\]
Use the following two parity tests.
\begin{itemize}
\item At five, if $K$ is cyclic and $v=u$,
the valuation of $D$ at the unique place,
normalized to have value group $\Z$, is odd by
the determinant. A generator of tame
inertia therefore gives a primitive fourth
root on the dimension positions by the
simultaneous units. The supplementary
positions have residues $\pm1$ and cannot
meet them. If $5\nmid m$, the first pair
is one block by itself, by the conductor.
An isolated second pair as a whole requires
$u=5$ and $J_B$ divisible by $h=5^{v_5(n)}$.
Indeed the determinant of the weighted trace
requires index $h$ in the maximal quadratic
order, which gives the order $\Z_5+h\mathcal O$.
Require $\|J_B\|^2/h^2$ integral and at least
two, $\langle G_B,J_B\rangle/h$ and $j'/h$
integral. Interchange the pairs as needed.
\item If two is unramified and $X,X'$ are
odd, then $v_2(mn)$ is even. With just one
even scalar this is the partner test. With
two even scalars, group the blocks having one
of the two nontrivial ratios. There is one
label of each pair and either zero or two
dimension labels. Indeed matching one
dimension determines all four ratios, and
the two classes are conjugate. Determinant
parity gives the assertion.
\end{itemize}
There remain $33$ choices.

If only one pair is distinguished and the
other has even scalar, impose the dyadic
mass and evaluation conditions above.
If both are distinguished and two ramifies
or $K$ is cyclic, the labels with matching
ratios have equal residues. Indeed disjoint
blocks require all four separate dimension
partners, as for two $C_4$. If one scalar
has valuation one, so does the other, by
Proposition~\ref{li:conductor} at the common residue.
Conjugate the second character if $\sigma=-1$,
replacing $G_B,J_B$ by $G_B+J_B,-J_B$.
The rows $(G_A-G_B)/2,(J_A-J_B)/2$ are
integral. Require their squared norms minus
their second evaluations to be even.

Here are all sixteen remaining choices, giving
only the middle conductor. The first conductor
is five and the third is determined by the
second. In this table $C_3,C_5$ have
$(a,j)=(3,1)$, $C_4$ has $(6,2)$, $L_8$
has $(14,6)$, $L_9$ has $(18,8)$ and
$M_{15}$ has $(7,3)$.
\[
\begin{array}{c|c|c|l}
 \text{middle}&A&B&\text{other evaluations}\\\hline
 8,20&C_3&C_3&\\
 12,15&C_3&C_4&\\
 15&C_3&L_8&\\
 15&C_5,M_{15}&M_{15}&\\
 15&L_{10}&C_5&(20,8)\\
 15&L_{10}&M_{15}&(22,10)\\
 8&C_4&C_5,L_9&\\
 8&C_4&L_{10}&(6,2),(14,6)\\
 8&C_4&T_{36}&(14,6),(42,18)\\
 8&L_9&C_5&
\end{array}
\]

\paragraph{The first six lines.}
With two $C_3$, the integral rows $G_A,G_B$
have two signs each in the tail, overlapping
once with opposite signs by orthogonality.
The three dimensions in their union are
consecutive with step one. Each $J$ vanishes
there. Indeed the two orthogonality equations
force its three entries to be equal after
ordering the relations as
$1-d_1+d_2=1-d_2+d_3=0$. Three equal nonzero
signs exhaust the row and contradict positivity.
On the remaining four positions the two rows
$J$ have three signs each, overlapping in two
positions with cancelling products. If the
dimensions at these positions are $a,b$,
the others are $a+b,|a-b|$. Hence with least
nonunit dimension $d_0$ we have $D\ge18d_0^2$.
As in Lemma~\ref{lem:q3gap}, this gives
$W\le1/18+10^{-40}$, using $B=10^{-6}\sqrt D$,
threshold $100\sqrt B$ and gap $.1\sqrt D$
if $W>.05$. But $R=1$, $s=Q=1/3$, and
\eqref{eq:q3b} at $(1.8,.9)$ gives $4W>.239$
for both fields.

With $C_3,C_4$ we have $s=5/12,Q=1/6,R=3/4$.
By \eqref{eq:qbothbeta} and
\eqref{eq:qbothbeta3},
$\sqrt5|p_5+y_5|=1/4$ and
$\sqrt5|p_5+w_5|=1/3$.
Use $(l,n)=(1+n,n)$ in \eqref{eq:q3b}.
Take $n=1$ at middle conductor twelve
and $.43$ at fifteen. Thus
\[
  4W\ge ls+nQ+R-\frac{1/3+n/4}{\sqrt5}
        -H-10^{-7}>.445 ,
\]
where $H=2/\sqrt{12}+2/\sqrt{60}$ or
$3/\sqrt{15}$ respectively. This contradicts
\eqref{eq:qrften} on either pair.

With $C_3,L_8$ the two labels of $L_8$ cannot
have distinct residues at two. Otherwise each
meets two dimension positions by inertness and
isolation of $C_3$, contradicting determinant
parity at valuation three. But then $J_B/2$
has squared length four and second evaluation
three.

At five none of $C_5,L_{10},M_{15}$ can
stand as a separate pair, by the index test
above. For $M_{15}$ the valuation of the
weighted determinant on the maximal order
is odd. For the other two $\|J\|^2=5,20$
is not divisible by $25$. With unequal
primitive norms the two pairs have opposite
inertia ratios, so both would have to meet
the unique dimension residue, impossible.
With equal primitive norms neither meets a
dimension residue and they must meet each
other. Then
\[
    \chi_{A_+}+\chi_{A_-}-\chi_{B_+}-\chi_{B_-}
                       \in 5\Z^8 .
\]
For two $M_{15}$ its squared norm is $90$,
and for $L_{10},C_5$ its second evaluation
is $17$, both impossible.

\paragraph{The last four lines.}
First consider $C_4$ with $C_5$ or $L_{10}$.
Here $s=R=11/20,Q=3/10$.
As for two $C_4$, use $\sqrt5[S_5]D_A
=\epsilon D_A$. The fixed vector at two
is now $\theta\sqrt2 E_5+D_A$. The entries
from $D_A$ to $E_5$ of the local $S_2,V_2$
are respectively
$\epsilon\sqrt2/4,\epsilon\sqrt2/2$ by
the two differences and the multiplier $-1$
at five for $V$. Pairing with the fixed
vector gives expectations
$1-\theta\epsilon/2,1-\theta\epsilon$ on
$D_A$. Contraction gives $\theta\epsilon=1$.

By \eqref{li:trivial} the only way to obtain
$(1/2,0)$ on the dyadic list is half each
at $(1,1),(0,-1)$. Thus the part of $E_5$
off the locally fixed space, equal to
$-\theta/\sqrt2$ times that part of $D_A$,
has squared norm $1/4$ and lies in the
kernel of compressed $S_2$. On it both
$S,U$ vanish after compression. On the
locally fixed part use \eqref{eq:qftvertices}.
This bounds the contribution at five for
$(l,n)=(3,3/4)$ by
$(.75/4+1.75\cdot3/4)/\sqrt5$. Hence
\[
    4W\ge 2.425-1.5/\sqrt5-2/\sqrt8
                         -4/\sqrt{40}-10^{-7}>.414 .
\]

For all remaining cases use $(l,n)=(3,1)$.
Set $a_0=\sqrt5|p_5|$, $a_2=\sqrt5|p_5+y_5|$,
$a_3=\sqrt5|p_5+w_5|$. We have
\[
    4W\ge3s+Q+R-(a_0+a_2+a_3)/\sqrt5
                        -2/\sqrt8-4/\sqrt{40}-10^{-7}.
\]
The bound on $a_0$ is the difference projection
at $(1,0)$. With $C_4,T_{36}$ we have
$s=11/18,Q\ge1/3$. Thus $R\ge4/9$ by
\eqref{eq:qbothR}, giving
$36\alpha_{T_{36}}\le11$. This is a multiple
of $3/2$, so we can choose the combination
with $M^\pm\le10$. If $M^\pm\le9$, then
$R^\pm\ge1/2$, and
$(a_0,a_2,a_3)\le(.830,.75,4/9)$
componentwise for that combination by
\eqref{eq:qbothbeta} and \eqref{eq:qbothbeta3}.
Indeed the proof at three still applies,
since the bound for $\sqrt5(S+U^\pm)$
on the quadratic type is again $4/3$.
If $M^\pm=10$, then $R^\pm=17/36$ and
$J^\pm$ is even. Now
$36a_3=|11+J^\pm|\le16$ is odd, so
$a_3\le15/36$. The two bounds give
$4W^\pm>.406$.

With $L_9$ and either $C_4$ or $C_5$ use
the test above. If $M^\pm\le2$ use that
combination, so $R^\pm\ge3/4-2/9$ or
$4/5-2/9$ respectively and $a_3\le4/9$.
Otherwise both $J^\pm$ are odd and satisfy
$|4+J^\pm|\le4$ by \eqref{eq:qbothbeta3}
for the two combinations. Their mean is
therefore $-3$. Use the original $U$ with
$R=5/12$ or $7/15$ respectively and
$a_3=1/9$.
With $C_4$, $(s,Q)=(19/36,5/18)$ and
$(a_0,a_2)\le(.693,.25)$ give $4W_*>.428$.
With $C_5$, $s=Q=26/45$, $a_0\le.725$.
Both difference vectors are fixed at two.
The locally fixed part of $E_5$ has squared
norm at least $2((4/9)^2+(1/5)^2)$ by
projection of $\sqrt5 S E_5$ on these vectors.
Thus $a_2\le1.5(1-2((4/9)^2+(1/5)^2))<.788$,
giving $4W_*>.673$. This contradicts
Lemma~\ref{lem:q3gap} with denominator eight
using $J$ at $C_5$. In every case with $C_4$
we have contradicted \eqref{eq:qrften}.
This proves Theorem~\ref{thm:quarticboth}.
\hfill$\square$%

\section{A small signed reciprocal in degree four}\label{sec:quarticsignedgrid}
Continue in the setting of Section~\ref{sec:quarticsigned}.
For each complementary signed module take its codegree
$f_i$ and the scalar $\beta_i$ of the forgotten ordinary
Perron label, repeating the pair according to the module
dimension in the unit coefficient. The $\beta_i$ are
totally positive algebraic integers in $K$ by simultaneous
induction.

\begin{theorem}\label{thm:quarticsignedgrid}
The signed order is commutative.
If either the $f_i$ are all rational or the $\beta_i$
are all rational, then
\[
                       1/4\le t<3/4 .
\]
In either case there exists
$j\ne0$ with $q_j<.014t$. At an involution the
character with kernel $\{0,j\}$ then has conductor
less than $72$, and at a generator of a cyclic field
the faithful conductor is less than $144$.
\end{theorem}

\begin{proof}
Under either rationality hypothesis, for $g,h\in G$
the two sums
\[
 \sum_i\frac{g(\beta_i)}{f_i},\qquad
 \sum_i\frac{g(\beta_i)\,(g+h)(\beta_i)}{f_i}
\]
are independent of $g$. This includes a matrix
complement by Lemma~\ref{thm:quarticsignedmatrix}.
Their first value is $1-s$,
by the unit coefficient. Averaging and applying
AM--GM shows $s\le t$, with equality only if
all $\beta_i=1$. By the constant coefficient estimate in
Proposition~\ref{li:constant}, the ordinary contribution
is at least $s^2+(1-s)^2$ by Cauchy--Schwarz.
Hence $1-t\le4s(1-s)$, giving $t\ge1/4$.

Use again the classes $X_g=U_g^{-1}V_g$ of
\cite[Lemma~2.1]{R7}, now with evaluations
$g(\alpha)$ and $g(\beta_i)$. Their unit coefficients
are positive integers. Thus, putting
$n_g=\tau(X_g)-1$ and $L=\sum n_g$, we have
\begin{align}
 n_g&=\sum_i q_i\alpha_{i+g}-s\ge0,\qquad n_0=0,
    & L&=At-4s,\label{eq:qsignedL}\\
 \sum_g\eta(g)n_g&=\overline{\widehat q}\widehat\alpha
    &&(\eta\ne1),\label{eq:qsignedmode}\\
 \sum_i q_i(\alpha_{i+k}\alpha_{i+k+h}-\alpha_i\alpha_{i+h})
     &\in\Z &&(h,k\in G).\label{eq:qsignedprod}
\end{align}
The last relation uses $X_kX_{k+h}-X_0X_h$.
Let $P(T)=T^4-AT^3+BT^2-CT+M$ be the minimal
polynomial of $\alpha$, and $b_*$ its second least root.
The inequalities of Theorem~\ref{li:fourier} give
$|\widehat q|^2\le(f,4)/f$ at conductor $f$.
At an involution $i$ use the quadratic character of
kernel $\{0,i\}$, and at a cyclic generator a faithful
character. Thus $t-2(q_0+q_i)\le m|\widehat q|\le1/\sqrt2$,
with $m=1,\sqrt2$, respectively, since the least even
conductors are eight and sixteen and the odd ones
are at least five and fifteen.

\paragraph{A finite calculation.}
Suppose $q_i\ge.014t$ for all $i\ne0$.
This holds in particular for $t\ge3/4$ by the
pair bound $q_i>(t-.708)/4$.
We obtain
\[
 s>t(.014 A+.708 b_*),\quad
 5\le A\le71,\quad
 M<\frac{1}{27\cdot .014^2(.75-.028)}<262 .
\]
For the first inequality set aside $.014t$ at
each conjugate, retaining the term $(q_0-.014t)\alpha_0$
even if negative. The other three excesses sum to
$t-q_0-.042t$ and multiply values at least $b_*$.
Since $q_0\le t/4$ and $\alpha_0<b_*$, this gives the
strict lower bound. For the norm
use $\alpha_0<1$, $\prod_{i\ne0}p_i<(t/3)^3$,
and the lower bound on each nonprincipal $q_i$
with their sum at least $3t/4$.

The calculation in
\rankfile{checks/quarticsignedgrid.py}{\nolinkurl{checks/quarticsignedgrid.py}}
uses integer arithmetic, enclosing radicals and
their subsequent operations outwards in multiples
of $10^{-22}$. We give the enumeration in detail.

\paragraph{Polynomials.}
By strict AM--GM,
$B<3A^2/8$, $C<A^3/16$ and $M<A^4/256$.
The quotient $\alpha=E/D$ is an algebraic integer
by simultaneous induction and a $d$-number since
both $E,D$ are. Thus $M\mid A^4$, $M\mid B^2$ and
$M^3\mid C^4$. Take a rational root $u$ of the cubic
resolvent
\[
 T^3-BT^2+(AC-4M)T-(A^2-4B)M-C^2,
\]
the least if all three are rational.
It is a sum of two pair products, so $M\mid u^2$
by invariance of the ideal of $\alpha$. Write
\[
 V=A^2-4(B-u),\quad W=u^2-4M,\quad
 H=A^2-2(B+u).
\]
Here $H>0$ is the sum of the squared differences
within the two pairs. The quantities $V,W$ are
the squares of differences of the two pair sums and
products, respectively. Each difference changes sign under
interchange of the pairs, so its square is zero or
nonsquare. They cannot both vanish since the roots are
distinct. Moreover
\[
                VW=(Au-2C)^2 .
\]
Thus one can loop over $2\sqrt M\le u<3A^2/8$,
$0\le V<A^2$, taking only $V$ a square times
the squarefree part of $W$ when $W>0$.
This determines $B$ and gives at most two values
of $C$. The discriminant $R$ of the
remaining quadratic factor must be positive.
When it is square, check at all three pairings that
$V,W$ are not both squares.
Otherwise the field is cyclic and
a nonzero difference generates its quadratic subfield,
as do the other two resolvent roots. Hence
$RV$ must be a square if $V\ne0$, and $RW$ otherwise.
Use Descartes' rule at
$b_*<(500-7A)/354$. There are $345$ choices.
By \eqref{eq:qsignedL},
\[
  (A-4)/4\le L<A,\qquad b_*<(118A-125L)/354 .
\]
Impose this last root bound when stronger. There
are $8517$ choices including $L$.

\paragraph{Fourier coefficients.}
Choose nonnegative integers $n_1,n_2,n_3$ summing
to $L$. For the character of a quadratic subfield
$\Q(\sqrt d)$ with $d$ squarefree use
$|\widehat q|^2\le1/d$ by Theorem~\ref{li:fourier}, since the
conductor is $d$ or $4d$. We specify how
\eqref{eq:qsignedmode} determines the coefficients.

In the biquadratic case order the three pairings
by increasing resolvent root, so the partners of
$0$ have decreasing $\alpha$-value. The three
quadratic coefficients of $\alpha$ are signed
square roots of the corresponding $V$, all nonzero
on the list. The last two signs are negative, and
the product is $A^3-4AB+8C$. Divide $2n_i-L$ by
the corresponding coefficient to get that of $q$.

In the cyclic case fix $\alpha_3>\alpha_1$. Write
$G_2=\alpha_0+\alpha_2-\alpha_1-\alpha_3$ and
$J=\alpha_0\alpha_2-\alpha_1\alpha_3$.
Use $G_2^2=V$, $J^2=W$, $G_2J=Au-2C$,
retaining the choice with $\alpha_0$ least.
The two quadratics give the four conjugates.
The quadratic coefficient of $q$ is $(2n_2-L)/G_2$
if $G_2\ne0$. Otherwise $2n_2=L$, and use
$\widehat q=m/(-2J)$ with $m$ integral, bounded
by the quadratic estimate. Indeed the quadratic
coefficient of $\alpha^2$ is then $-2J$, and
\eqref{eq:qsignedprod} with $h=0$ gives this
integrality. In this case $J<0$ by the choice
of the least root.

For the faithful character taking $1$ to $i$ put
$a=\alpha_2-\alpha_0$, $b=\alpha_3-\alpha_1$,
$j=n_2$ and $k=n_1-n_3$. Then
\[
 \widehat q=\frac{aj-bk+i(bj+ak)}{H},\qquad
 k\ge0,\qquad 4(j^2+k^2)\le H .
\]
Use $H=a^2+b^2$, $q_0\le q_2$ and the faithful
estimate $|\widehat q|\le1/2$.

\paragraph{Inversion.}
We now know $w_i=q_i-t/4$ and have
$t\le T=\min(1,L/(A-4))$. Impose
$w_0\le w_i$, $w_0+T/4>0$, $w_i+.236T\ge0$ for
$i\ne0$. This leaves $166$ choices, reduced to
$14$ by \eqref{eq:qsignedprod}, where $q_i$ may
be replaced by $w_i$. In all $14$ cases $T\le2/3$,
proving $t<3/4$ under either hypothesis.
This excludes the matrix complement by
Lemma~\ref{thm:quarticsignedmatrix}. There are now
four complementary characters.

\paragraph{A joint projection.}
Bisect the interval
$[\max\{1/4,-4w_0,\max_{i\ne0}(-w_i/.236)\},T]$.
On each half enclose each component of $\widehat p$ by its
endpoint values, since $p_i=\alpha_i(t/4+w_i)$. At conductor
$f$ impose by Theorem~\ref{li:fourier}
\[
 f|\widehat q|^2\le(f,4),\qquad f|\widehat p|^2\le(f,2),
 \qquad \sqrt f\,|\widehat q|+f|\widehat p|^2\le2.
\]
Use the quadratic conductors. For a faithful character use
the lower bound $15$ at odd conductor (requiring $d\equiv1\bmod4$)
and $\max(16,4d)$ at even conductor, since the quadratic
conductor divides the faithful one. This leaves
\[
 (A,L)=(12,4),(16,4),(20,4),(28,7),(29,8).
\]

We claim that all $\beta_i$ are rational. In the last
four cases even the lower endpoint gives $(A-6)t>L-1$,
that is $2(t-s)<1/2-t$. If an evaluation were irrational,
the lengths would be rational. A set of $m=2$ or $4$
conjugate evaluations at length $f$ would cost at least
$1/f$ in $t-s$ by strict AM--GM and integral trace.
Rational lengths are at least four by \cite[Lemma~2.7]{R7}
and Theorem~\ref{li:three}, so $1-t\le m(t-s)+(4-m)/4$,
impossible. At $(12,4)$ the field is cyclic with $V=80$ and
$j^2+k^2=H|\widehat q|^2<1$ on the faithful mode.
Thus $q$ has the two values $(t\pm1/\sqrt5)/4$.
Their ratio, larger over smaller, is a totally positive
unit of $\Q(\sqrt5)$ since $E$ is a $d$-number. For $\phi=(1+\sqrt5)/2$ this ratio is
at least $\phi^6$ since $t\le1/2$. It is at most
$(.5-.014)/.014<35<\phi^8$ since $q_0=q_2\ge.014t$.
Hence it equals $\phi^6$, since the least totally positive
unit above one is $\phi^2$ by integral trace. Hence $s=t=1/2$ and $\beta_i=1$.

Now $\tau(X_0(X_0-X_j))=\sum_i(t/4+w_i)\alpha_i
(\alpha_i-\alpha_{i+j})$ is integral for all $j$.
Enumerate its integer values at $j=1$ and solve for $t$
(the slope is $\sum_i(\alpha_i-\alpha_{i+1})^2/8>0$).
The tests at $j=2,3$ leave no choice. This proves the
small reciprocal. Pair inversion gives the conductor bounds
since $t-2(q_0+q_j)>.944t\ge.236$.
\end{proof}
\section{A conductor bound before spherical descent}
\label{sec:quarticsignedfields}
Continue with the two commutative orders of
Section~\ref{sec:quarticsigned}, without any
rationality hypothesis on the signed complement.
Write $a\le b\le c$ for the three nontrivial
conductors and $\Delta=abc$.

\begin{theorem}\label{thm:quarticsignedfields}
We have $b<4096$.
\end{theorem}

\begin{lemma}\label{lem:quarticsignedthree}
Every rational formal codegree in either order
is at least four.
\end{lemma}
\begin{proof}
By \cite[Lemma~2.7]{R7} and Theorem~\ref{li:three}, neither
two nor three can occur in this degree.
\end{proof}

Assume $b\ge4096$. Let $j$ be the involution
in the kernel at $a$ and let $i,k$ be the remaining
nonidentity elements. Put
\[
 P=p_j-p_0,\qquad W=|p_i-p_k|,\qquad Z=|q_i-q_k|,
        \qquad P_a=|\widehat p_a|.
\]
By Theorem~\ref{li:fourier}, averaging the two
nontrivial modes on $j$ gives
\begin{equation}\label{eq:qsignedother}
        2(P^2+W^2)+Z^2\le4/b\le1/1024 .
\end{equation}
Indeed the two pairs of differences occur as
sums and differences in the biquadratic case,
and as the two components of a complex coefficient
in the cyclic case. In particular $P,W<.0221$
and $Z\le.03125$.

Use $N_K(D)\ge5\Delta$ by
\cite[Lemmas~2.5 and 2.9]{R7}. Then
\begin{equation}\label{eq:qsignedpre}
 p_0^3\le4/(sN_K(D)),\qquad
 s\le P_a+2P+4p_0,\qquad
                     t\ge(2s-1)^2 .
\end{equation}
The last estimate is \cite[Lemma~7.1]{R7}.
If $s\ge.36$ then $p_0<.003$, so $s<.557$
in all cases since $P_a\le1/2$.

\begin{lemma}\label{lem:qsignedmass}
For the two commutative orders in this section,
\[
             t\ge (13-\sqrt{105})/32>.086 .
\]
If the signed complementary codegrees have degree
at most two, the additional bound
\eqref{eq:qsigneddeficit} below holds.
\end{lemma}
\begin{proof}
Let $Q$ be the sum, on the signed dimension orbit,
of the second-indicator evaluations divided by their
codegrees. On the complement the analogous sum is
$1-Q$, by the unit coefficient. The corresponding
reciprocal masses are $t$ and $1-t$. Cauchy--Schwarz
on each part and the squared norm of the indicator
class give
\[
      1+\frac{(Q-t)^2}{t(1-t)}
       =\frac{Q^2}{t}+\frac{(1-Q)^2}{1-t}\le8 .
\]
By Proposition~\ref{li:constant}, $Q\ge|1-2t|$. For
$t<1/3$ we therefore have $(1-3t)^2\le7t(1-t)$,
which proves the first assertion.

Suppose now that every signed complementary codegree
has degree at most two.
For each quadratic pair $F,F'$ in the signed
complement put
\[
 u=1/F+1/F',\qquad v=|1/F-1/F'|,\qquad
 B=F/F'+F'/F .
\]
Here $B\ge3$ is integral by the $d$-number property,
and $v^2/u^2=(B-2)/(B+2)\ge1/5$. We have
\begin{equation}\label{eq:qsigneddeficit}
           s-t\le\sum_{\rm pairs}
                  \big(u-\sqrt{u^2-v^2}\big).
\end{equation}
Indeed $1-s=\sum\beta_i/f_i$, with notation as in
Section~\ref{sec:quarticsignedgrid}. Group by orbits
of codegrees, including all repetitions. On each
group the product of the $\beta_i$ is a positive
integer. AM--GM gives the full reciprocal sum on
rational lengths and at least $2/\sqrt{FF'}$ per
quadratic pair.

In addition, a quadratic pair of mass $u$ contributes
$2v^2\ge2u^2/5$ to the projected squared norm at
its conductor. Indeed each transform has modulus $2v$
and the divisor is four in Theorem~\ref{li:fourier}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quarticsignedfields}]
Put $x=q_0+q_j$, $m=\min(q_i,q_k)$,
$Y=|\alpha_i-\alpha_k|$. We use
\begin{equation}\label{eq:qsignedrelative}
 m\ge(t-\sqrt{8/b})/4,\qquad
 x\le 2PY\sqrt a/b .
\end{equation}
The first follows by pair inversion at $i,k$.
For the second, the relative discriminant of
$\alpha$ over the quadratic field at $a$ gives
$\sqrt{bc/a}\le(\alpha_j-\alpha_0)Y$.
Use $0<\alpha_j-\alpha_0\le P/q_j$ and $q_0\le q_j$.

Now $p_i,p_k\le(s+W)/2<.29$, so $Y<.29/m$.
For $t\le.16$ we have $s\ge.3$, $p_0<.0032$
and $P_a>.243$ by \eqref{eq:qsignedpre}, giving
$a\le34$. Here $m>.0077$, so $Y<38$ and $x<.0025$.
For $t>.16$ we have $m>.0289$ and $Y<10.1$.
First use $a\le b$ in \eqref{eq:qsignedrelative}
to get $x<.007$, then $2/\sqrt a\ge t-2x>.146$
to obtain $a<196$ and $x<.0025$ also in this case.

Consequently $m=(t-x-Z)/2>.0206$ and
$\min(\alpha_i,\alpha_k)\le s/(t-x)<7.7$. Thus
$mY\le W+7.7Z$. By \eqref{eq:qsignedother}
and Cauchy--Schwarz,
\[
 PY\le \frac{\sqrt{1/2+7.7^2}}{.0206\cdot1024\cdot2\sqrt2}<.13,
       \qquad x<.000064\sqrt a .
\]
In particular $P_a\ge s-2P-2x>s-.046$.

Write $Q=\Tr_K y$ for the signed second indicator
moment, $y=e(z)/E$, in the notation of
\cite[\S7]{R7}. The pair estimate of
\cite[\S10.3]{R7} gives
\[
 \max\{6s^2-6s+2,1-t\}\le t+Q
      \le |\widehat q_a+\widehat y_a|+4x+2\sqrt{7x}.
\]
Indeed the indicator sum has at most seven nonunit
entries and the unit projection onto the two rows
has norm $\sqrt x$. The error is below $.162$.
At odd $a\ge13$ use $t\le1/\sqrt a+2x<.280$
and $|\widehat q_a+\widehat y_a|\le2/\sqrt a$,
a contradiction.
At five the error is below $.065$ and the modulus is
at most $.895-4.472P_a^2$. At even $a$ the modulus
is at most $.708-2.828P_a^2$. Both estimates follow
from Corollary~\ref{li:dyadic}. Substitution of
$P_a\ge\max(0,s-.046)$ and completion of the
square contradict the first lower bound in both
cases.
\end{proof}
\section{A construction at level forty-two}\label{sec:a4}
\begin{theorem}\label{thm:a4}
The near-group ring $C_7+42$ is the Grothendieck ring of a
unitary fusion category. In particular the rank-$22$ data of
Theorem~\ref{thm:fortytwo} are realized, with the connected
\'etale algebra $\one+y$.
\end{theorem}

The construction uses the multiplicity coordinates of
\cite[\S\S7--8]{IzumiNear}, as at level fourteen. At the
larger level we certify pentagons in these coordinates and
apply Lemma~\ref{lem:smallpentagon}. We describe how the modular data guide the
search for the tensor. The proof verifies the tensor directly.

The six central simples of dimension $d$ in
Theorem~\ref{thm:fortytwo} all forget to $X$. For one of
these lifts $A$, the crossing with $X$ therefore gives a
matrix on $\Hom(X,X^2)$ whose spectrum is accessible from
the proposed modular data. In the notation of
Section~\ref{sec:fortytwo}, take $A=a_0$ and
$\zeta=e^{2\pi i/7}$. The target spectrum is
\[
\begin{array}{c|ccccc}
 \text{eigenvalue}&\zeta^{3h^2}\ (h=1,2,3)&1&-1&i&\pm e^{\pi i/4}\\ \hline
 \text{multiplicity per value}&6&6&2&8&4 .
\end{array}
\]
A symmetry acting on the six reduced multiplicity
coordinates as three quarter turns splits the problem
into two matrices of size $21$. Matching their phases
using the spectrum of the monodromy with $A^*$ gives
a candidate half-braiding. The part of the hexagon
involving a line then gives linear equations for the
tensor. A final minimization of the Gram errors gives
the approximate tensor used below.

\begin{proof}
Write $G=\mathbb Z/7$, $\zeta=e^{2\pi i/7}$,
$a(g)=\zeta^{3g^2}$, $d=21+8\sqrt7$. Use $r=0,\ldots,5$
for the reduced coordinates and put
\[
   \bar r=r+(-1)^r,\qquad
   (c_0,\ldots,c_5)=(c,c,c',c',-i,-i),\qquad
   c=e^{\pi i/6},\quad c'=e^{5\pi i/6}.
\]
The $42$ copies of $X$ in $X^2$ have coordinates
$(g,r)$. The table
\rankfile{checks/a4.txt}{\nolinkurl{checks/a4.txt}} gives
$B_{rstu}(g)$ in lexicographic order on $(g,r,s,t,u)$
with $r+s+t+u$ even. The other values are zero. Divide
the $4536$ pairs of integer numerators by $Q=2^{50}$.
The absolute values of all real and imaginary components
are at most $1/4$.

\paragraph{Matrices.}
Write $M=(F^0)^*$ with rows the left-associated paths and
columns the right-associated paths. Order multiplicities
from the inner vertex outwards. We give all nonzero blocks.
With at most one $X$, the entry is one except on
$(g,X,h)$, where it is $\zeta^{-gh}$. For two $X$'s and
output $h\in G$, it is one except on $(X,g,X)$, where
it is $\zeta^{-gh}$. For two $X$'s and output $X$,
the multiplicity coordinate $r$ is unchanged. The entry
in column $(p,r)$ is
\[
\begin{array}{c|ccc}
 & (g,X,X)&(X,g,X)&(X,X,g)\\ \hline
 \text{row}&(p,r)&(p+g,r)&(p+g,r)\\
 \text{value}&\zeta^{gp}&1&a(p+g)/a(p).
\end{array}
\]
For three $X$'s with output $z\in G$ the entry at row
$(p,r)$ and column $(g,u)$ is
$[r=u]\zeta^{(g+z)p}\overline{a(g)c_r}/\sqrt7$.
With output $X$ the rows are $h\in G$ or $((p,r),(j,s))$
and the columns $l\in G$ or $((g,u),(k,t))$. The four
blocks are
\[
 \begin{pmatrix}
  \zeta^{hl}/d &
    [t=\bar u]\zeta^{(g-h)k}c_u/\sqrt{7d}\\
  [l=-p-j][s=\bar r]a(j)/\sqrt d &
    [k=p+j]\zeta^{gk}a(j)B_{rstu}(g-j)
 \end{pmatrix}.
\]
These matrices are normalized on the tensor unit. Both
rescaled cup tests in Lemma~\ref{lem:smallpentagon} are
exact. In dimension one this follows from the moduli in
the formulas. For the $42$-dimensional tests, after
multiplication by $\sqrt d$ the unit row restricted to
the double multiplicities gives a Fourier matrix on $G$
tensored with a phased permutation. The corresponding
column gives a phased permutation.

\paragraph{Pentagons.}
For inputs $i,j,h,l$, output $z$ and paths
\[
  ij\xrightarrow{I}a,\quad ah\xrightarrow{J}b,\quad
        bl\xrightarrow{K}z,\qquad
  hl\xrightarrow{U}c,\quad jc\xrightarrow{V}e,\quad
        ie\xrightarrow{W}z ,
\]
use the two matrix entries
\[
\begin{aligned}
 S&=\sum_P M^{ahl}_z[(b,J,K),(c,U,P)]
                       M^{ijc}_z[(a,I,P),(e,V,W)],\\
 T&=\sum_{f,P,R,L}
       M^{ijh}_b[(a,I,J),(f,P,R)]
       M^{ifl}_z[(b,R,K),(e,L,W)]
       M^{jhl}_e[(f,P,L),(c,U,V)].
\end{aligned}
\]
The \rankfile{checks/a4.cc}{replay} evaluates these expressions by following the
rows of the matrices from each left path. With four $X$'s
and output $X$, use this procedure when $a$ or $b$ is a
line, and follow columns backwards from each right path
with $c$ or $e$ a line.

For the remaining entries, all nine labels
$i,j,h,l,z,a,b,c,e$ are $X$. Write the six multiplicities
in order as
\[
  (i,A),(j,B'),(k,C),\qquad (u,D),(v,E),(w,F),
\]
now using lower case letters for group coordinates.
Both sides vanish unless $w=i+j+k$. Put $h=u-k$,
$m=v-j-k$. Then $(T-S)/(\zeta^{v(w+h)}a(j))$ is
\begin{align*}
 &\sum_{g,p,r,s} a(g)
    B_{AB'sp}(m-g)B_{sCFr}(g)B_{prED}(h-g)\\
 &\hspace{8mm}+
    [B'=\bar A][C=F][E=\bar D]\frac{c_D}{d\sqrt7}
       -\zeta^{-hm}\sum_p B_{B'CpD}(h)B_{ApFE}(m).
\end{align*}
Indeed in $S$ the group coordinate of $P$ is $j+k$.
In $T$ at $f=X$, the group coordinates of $P,R,L$ are
$v-k-g,i+j,k+g$ respectively. A line $f$ must be
$-i-j$, giving the constant term. Substitution and
$a(x+y)\zeta^{xy}=a(x)a(y)$ give the displayed formula.
This reduces the calculation to $49\cdot6^6=2286144$
scalar tests.

\paragraph{Integer bounds.}
The computation in
\rankfile{checks/a4.py}{\nolinkurl{checks/a4.py}} and
\rankfile{checks/a4.cc}{\nolinkurl{checks/a4.cc}}
uses dyadic arithmetic at denominator $Q$. The \rankfile{checks/a4.py}{runner}
gives the components of $\zeta^j,c_r$ and the four
scalars $1/d,1/\sqrt d,1/\sqrt7,1/\sqrt{7d}$ within
$1/Q$ each by integer square roots and bisection.
For the seventh roots use
$x^3+x^2-2x-1$ for twice the real part. The roots in
$(1,2),(-1,0),(-2,-1)$ correspond respectively to
$j=1,2,3$. Complex multiplication truncates each
component towards zero at denominator $Q$, at cost
at most $2/Q$ in modulus. Additions are exact.

The checks bound each real and imaginary component of
the errors in $M M^*=I$, $T=S$ and the reduced cubic
test by $2^{-34}$. We detail the passage to the exact
complex matrices. All elementary factors have modulus
at most one before approximation. An entry of $M$ uses
at most four factors. Its error is below $16/Q$ by
telescoping, so each product of at most three entries
has error below $60/Q$. A row has at most $301$ entries.
The number of summands for the two ordinary pentagon
paths combined is at most $310$, as checked in the
\rankfile{checks/a4.cc}{replay}. For the reduced cubic expression there are at
most $1519$ terms. The \rankfile{checks/a4.cc}{program} sums first over $r$,
then over $p,s$, then $g$. Distributing the exact sums
through these products gives the same $60/Q$ bound per
term, since one can charge each truncation to every
summand entering that multiplication. The intermediate
sums have modulus at most $2\cdot1519$, so signed
$64$-bit numerators and signed $128$-bit products suffice.

The \rankfile{checks/a4.cc}{replay} checks $3584$ rows for unitarity,
$42410578$ entries along the two pentagon paths
(counting both directions when both end paths have
a line in the four-$X$ test), and the $2286144$
reduced cubic equations. The largest observed
component of an error in the integer arithmetic
is $186/Q$.

The largest matrix size is $1771$ for triples and
$42^3+2\cdot7\cdot42=74676$ for quadruples. Both
operator norm errors are therefore below
\[
     74676\left(\sqrt2\,2^{-34}+1519\cdot60/Q\right)
                    <1.22\cdot10^{-5}<10^{-4}.
\]
Lemma~\ref{lem:smallpentagon} proves the assertion.
\end{proof}
\section{Two rational lengths beside a large quadratic pair}
\label{sec:quarticlargesingle}

\begin{theorem}\label{thm:quarticlargesingle}
In Theorem~\ref{thm:quarticonegenuine},
$F_+<2000$.
\end{theorem}

Keep the notation of that theorem. In particular,
$G,H,C_+,C_-$ are the four supplementary labels.
Write $f=F_+$, $z_+=\chi_+(\nu_2)/f$,
$u_+=U_{0,C_+}$, $x_0=P/2$,
$A=(G+H)/\sqrt2$ and $B=(C_++C_-)/\sqrt2$.
Use $S_2,V_2$ for the dyadic factors of
$S,V$. We first give two lemmas with no size
assumption on $f$.

\subsection{The dyadic columns of two eights}

\begin{lemma}\label{lem:qlsgrid}
Suppose $g=h=8$, $G,H$ have rational characters,
two has one place in $K$, and at least one of
$t,u$ is two and the other zero or two.
Suppose also that $C_+,C_-$ are locally conjugate
at two. Then $G,H$ agree in residue, both meet
the dimension positions and $t=u=2$.
Put $i=4S_{AB}$ and $j_0=2V_{AB}$, using the
notation for matrix entries also on unit vectors.
One has
\[
 \begin{array}{c|c|c}
 j_0&i&\text{further condition}\\\hline
 -1&-1,0,1,2&z=1/4,\quad b=1/2\\
 0&0,1&R\ge s+(Q-1)/2+1/4,\quad R\le3/4\\
 1&1&S_{G,C_\pm}=S_{H,C_\pm}=1/8 .
 \end{array}
\]
In all cases $s+(Q-1)/2+1/6\le R\le5/6$.
\end{lemma}

\begin{proof}
On $G,H$, $S,V$ agree with $S_2,V_2$,
since these labels are fixed away from two by
Corollary~\ref{li:support}.
On the upper triangular invariants the local
compression has eigenvalue pairs
$(1,1),(-1/2,1),(0,-1),(0,0)$ by
\eqref{li:trivial}. In particular
\begin{equation}\label{eq:qlsdy}
 4[S_2]^2\preceq I+[V_2]+2[S_2],
 \qquad [S_2][V_2]=[S_2].
\end{equation}
If $G,H$ are in separate blocks the only
possibility after relabeling is $P+G$ and
$H+C_++C_-$. Indeed neither eight can stand
alone. A rational row meeting any dimension
label meets the whole orbit by transitivity
of the local Galois group, and similarly
for the pair. We use throughout that each
block sum is fixed by the local group by
Theorem~\ref{li:invariance}. Pairing $V_2H$ with the first block
gives $V_{GH}=-u/2$, impossible at $u=2$
by the dimension entries. Thus $u=0,t=2$,
giving $V_{GG}=0$ by the same block.
We also have $S_{GG}=1/2,S_{GH}=-1/2$
and $S_{G,C_\pm}=1/4$ by the two sums.
The first inequality of \eqref{eq:qlsdy}
gives $11/4\le 2$ on $G$, projecting on
induction. Hence the two eights agree in
residue and their second evaluations agree by
\eqref{eq:fourhalf}. If they did not meet
the dimension positions, $P$ would be fixed
at two, since $G,H$ alone have nonintegral
reciprocal sum. Then the entries of $S,V$
on $P,G+H$ would agree by odd Bruhat, giving
$y=x$, a contradiction.

The rows
\[
       B_0=(\chi_G+\chi_H)/2,\qquad
       T_0=(\chi_G-\chi_H)/2
\]
are integral of squared length four. The
column $4S(G+H)$ consists of evaluations
of $B_0$ on forgotten classes. By rotation
parity on $B_0^2=4B_0$ the corresponding
entries of $4V(G+H)$ on induction are even.
The two $C$ entries in each column agree by
rationality on induction and conjugacy.
Thus $i,j_0$ are integers. The columns on $A$
projected on $x_0,A,B$ are
\[
     c=(\sqrt2/4,1/2-i/4,i/4),\qquad
     e=(\sqrt2/2,-j_0/2,j_0/2)
\]
respectively. Put $a=c_2$, $v_0=e_2$.
By \eqref{eq:qlsdy} the following matrix is
positive semidefinite.
\[
 \begin{pmatrix}
 (1+v_0+2a)/4-c\cdot c&a-c\cdot e\\
 a-c\cdot e&1-e\cdot e
 \end{pmatrix}.
\]
Indeed take the two compressed columns after
subtracting their indicated projections and
increase the two diagonal entries using
\eqref{eq:qlsdy} and contractivity.
Checking $|i|\le4$, $|j_0|\le2$ gives just the
first two columns of the table.

For $|j_0|=1$, $VA$ is supported on induction
since $e\cdot e=1$. If $j_0=-1$, pairing $VA$ with
$SB,Vx_0$ gives respectively $z=1/4,b=1/2$.
Use $S^*V=T^2S$ and the induction sum to
obtain the entries $S_{BB}=1-2z-i/4$
and $V_{BB}=1-2b-j_0/2$. If $j_0=1$, pairing
$VA$ with $SG$ gives $S_{G,C_\pm}=1/8$,
and likewise at $H$.

The column on $A$ agrees for $S,U$ in
compression by isolation at three. On $x_0,A$
the positive form $U-S+(I-V)/2$ has cross
entry $-\sqrt2/4$ and second diagonal
$(1-v_0)/2$. Hence
$R\ge s+(Q-1)/2+1/(4(1-v_0))$.
The forms $I+V-S-U,I-V+S-U$ are also
positive by \cite[Lemma~3.11]{R7}. The
second gives $1-Q+s-R\ge1/(2(1-v_0))$
on these vectors. Add $1+Q-s-R\ge0$
for the upper bounds.
\end{proof}

\begin{lemma}\label{lem:qlsfaithful}
In Lemma~\ref{lem:qlsgrid} let $K$ have
conductor fifteen, $d=5$, and put
$M=v_2(D)$, $r=v_2(m)$. Then $M\ge r$,
with equality only at $M=r=3$. In particular
$j_0=1$ requires $M=r=3$.

At $M=r=3$, on either faithful unit dimension
mode let $\alpha,\beta$ be the expectations
of $S_2,V_2$. Then
\[
 \alpha\in\tfrac14\Z,\qquad \beta\in\tfrac12\Z,
 \qquad \alpha\le1/2\quad\text{or}\quad
              (\alpha,\beta)=(3/4,1/2).
\]
Consequently for $l,n\ge0$ the numerator of
each faithful bound in \eqref{eq:q3b} is at
most
\begin{equation}\label{eq:qlsfaithful}
 \max\{(2L_0+L_1)/3,(3L_0+n)/4\},\qquad
 L_0=\max(3/2,\sqrt{l^2+n^2}),\quad
 L_1=\max(3/4,\sqrt{l^2/4+n^2}).
\end{equation}
\end{lemma}

\begin{proof}
We have $M\ge\max(3,r)$ by integrality of
$D/8,D/f$. When $m$ is even, $X$ must be
even. Otherwise the two labels have distinct
nontrivial residues of the simultaneous units
at a shift interchanging them, incompatible
with the dimension residues and the rational
labels. Neither can stand alone. Since $v=1,5$,
the norm equation now gives $v_2(X)=1$,
$4\mid Y$. For $j_0=1$ evaluate $F(C_+)$ at
$G$ and at the dimension character. The
first value is one, so the second, $D/f$,
has valuation zero.

Write $Z=2^M/D$. Since $G$ meets every
dimension position, $Z\equiv1\bmod2$ by
the simultaneous units. The determinant gives
$N_K Z\equiv1,5\bmod8$ for $v=1,5$ respectively.
Thus $\Tr Z\equiv0\bmod4$, by expanding the
norm of $1+2a$ modulo four. For $M=r>3$
this contradicts $s=3/4-X/(mv)$, since then
$v_2(2^M s)=1$.

Suppose $M=r=3$. The pair has mass of dyadic
valuation $-2$, so it too meets the common
residue. All eight characters have values in
the unramified dyadic integers $\mathcal O$ of
$K$, and their lengths $f_i$ satisfy
$8/f_i\equiv1\bmod2$. We claim that on induction
\begin{equation}\label{eq:qlsgrid}
             8S_2\equiv1\bmod2,\qquad
             8V_2\equiv2\bmod4
\end{equation}
entry by entry, with rational entries.

Indeed the columns of $8S$ at these positions
agree modulo two by insertion. For any two
distinct character rows the element
$L=(\chi_i-\chi_k)/2$ is a row over
$\mathcal O$, and
$L^2=(f_i\chi_i+f_k\chi_k)/4$ is even.
For a central insertion $Y$, remove the common
twist factor from the second rotation traces
of \cite[Eq.~(2.5)]{R7},
giving integer coefficients $b_X$ of parity
$[X^2:F(Y)]$, where brackets denote the based
pairing. Then
\[
       \Big(\sum_X L_X b_X\Big)^2
              \equiv [L^2:F(Y)]\equiv0\bmod2 .
\]
Since $\mathcal O$ is unramified this gives
$\chi_i(\nu_2^Y)\equiv\chi_k(\nu_2^Y)\bmod4$.
The same argument on $\chi_i$ gives even
evaluations. Hence the corresponding columns
of $8V$ agree modulo four. Multiplying on
the left by the inverses of the odd local
factors preserves these congruences by
Theorem~\ref{thm:localintegral}.

The two local compressions are rational on
induction. Indeed the local diagonal type at
two is trivial since all eight characters
are unramified there. For $S_2$ use
Lemma~\ref{lem:localcolumns}, and for $V_2$
use \eqref{li:trivial}. Its two projections
are rational averages in the sense that the
averaging subgroups are preserved by the
Galois action of diagonal conjugation.
The compressions are self-adjoint, so the
congruences are common to all entries, with
values determined at $G$ against the vacuum.
This proves \eqref{eq:qlsgrid}.

On the dimension positions the two matrices
are symmetric circulants, since they commute
with the odd diagonals. Denote their first
rows after multiplying by eight by
$(a,b_0,c,b_0)$ and $(a',b'_0,c',b'_0)$.
Thus $8\alpha=a-c$, $8\beta=a'-c'$, giving
the two grids. If $\beta=1$ then
$a'+c'+2b'_0$ is divisible by eight by
\eqref{eq:qlsgrid}. The expectation of $V_2$
on $x_0$ is integral, hence zero by its
nonzero cross entry with $G$. The normalized
induction sum, fixed globally and locally,
accounts for half the weight of $x_0$. The
rest therefore has compressed dyadic eigenvalues
$(0,-1)$. Thus the local and global expectations
of $S$ on $x_0$ are both $1/2$, so $z=1/4$
and $a+c+2b_0=4$. In particular $\alpha\ne3/4$
by parity.

If $\alpha=1$, then $\beta=1$ and both
faithful modes are fixed at two. In particular
$S_2$ fixes the difference of the two opposite
dimension labels $P_0-P_2$. Applying $S$ to
this vector gives an integral column at two,
by the odd local factors. At the vacuum it
gives $Z\equiv\sigma^2 Z\bmod8$ for a
generator $\sigma$. Thus $Z$ reduces from
the unramified quadratic subfield modulo eight,
as is also seen by successive residue digits.
Its norm is a square modulo eight, forcing
$v=1$. But then $5\mid m$ by $d\mid N$
as in Section~\ref{sec:quarticbigpole},
while $m=4X$
and $5\nmid X$. We have excluded $\alpha=1$.
If $\alpha=3/4$ the local inequality
$1+\beta\ge2\alpha$ leaves $\beta=1/2$.

Finally separate the dyadic factors in
Section~\ref{sec:octthird}. At a local pair
$(a_0,b_1)$ the numerator is bounded by
$\max(3|a_0|/2,\sqrt{l^2a_0^2+n^2 b_1^2})$,
since the phase at two is imaginary.
Projecting the two inverse modes on these
joint spaces gives equal squared weights by
complex conjugation. Indeed the local compression
space is stable under conjugation by the same
averaging argument as for \eqref{eq:qlsgrid},
and the two operators there commute with
conjugation. Apply Cauchy--Schwarz on each
joint space to average the numerators with
these weights. For $\alpha\le1/2$ the
fixed weight is at most $2/3$, since the
other first eigenvalues are at least $-1/2$.
For $(3/4,1/2)$ the weights must be $3/4,1/4$
at $(1,1),(0,-1)$. This proves
\eqref{eq:qlsfaithful}.
\end{proof}

\subsection{Separating the two eights}

Suppose $f\ge2000$. We give the ranges of the
finite calculations in
\rankfile{checks/quarticlargesingle.py}{\nolinkurl{checks/quarticlargesingle.py}}.
For the $35$ choices of
Section~\ref{sec:quarticonegenuine}, put
\[
 \mu=2x-y,\qquad
 c=4((t-2)/g)^2+4((u-2)/h)^2,\qquad
 \lambda=1+Q-2s .
\]
The proof of \eqref{eq:qrweights}, now projecting
on $B$ in place of the two individual $C$'s,
gives
\begin{equation}\label{eq:qlslambda}
 \lambda(3-\lambda)\ge c+2(b-2z)^2
                         =c+2(\lambda-\mu)^2.
\end{equation}
For conjugate $G,H$ use their sum as well.
Thus $(3+4\mu)^2\ge12(c+2\mu^2)$.

At $g=h=8$ the only unequal evaluations in
the list are excluded by Lemma~\ref{lem:qlsgrid}.
After this and the discriminant inequality,
there are nine choices with $g=h=8$.
All have $t=u=2$. For the other lengths make
two more exclusions.
\begin{itemize}
\item At $g=h=10$, $\delta=5$.
As in Section~\ref{sec:quarticonepair}, $t=u=3$
is impossible. When $t=u=2$ and $K$ has
conductor fifteen, the same argument with
$J=(\chi_G-\chi_H)/\sqrt5$ gives a single
partner at two of residue degree two.
In detail $J$ has squared length four and is
not even by orthogonality with the dimensions.
Thus the projection on the unramified quadratic
factor is maximal, with trace dual the maximal
ideal. Apply Proposition~\ref{li:conductor}.
The partner must be the factor of $C_\pm$
since two is inert in $K$. Hence $P$ is fixed
at two and again $y=x$ by odd Bruhat, impossible.
\item At $g=h=12$ only rational characters
in the field profile $(5,15,15)$ are left.
Each needs a unique partner at three with
residue degree one by Proposition~\ref{li:conductor}.
Three is inert in $\Q(\sqrt5)$, so the twelves
would have to pair with one another, impossible
by their reciprocal sum.
\end{itemize}

The remaining six choices outside the eights
all have $f<40000$. Indeed use \eqref{eq:qogstrip}
at $(2,1),(3,1),(4,1)$ with $M=40000$ if
$f\ge40000$. We also have $f<10^6$ at $d=40$
or conductor twenty by the same tests, now
with $g=h=8$ and $M=10^6$.

\paragraph{Finite intervals.}
The table gives the six choices and an extra
interval for two eights at conductor fifteen.
Here $k$ denotes the middle of the three
conductors, $M$ an upper bound imposed on
$f$. At $g=h=10$ take $\delta=5$ and elsewhere
$\delta=0$.
\[
\begin{array}{cc|cccc|r|rrr}
 k&d&g&t&h&u&M&\text{lengths}&\text{evaluations}&
                                                \text{left}\\\hline
 8&5&10&2&10&2&40000&30&3790&0\\
 8&8& 8&2& 9&1&40000&24&4902&0\\
 8&8& 8&2&16&4&40000&12&887&0\\
 15&5&8&2& 8&2&2680&7&691&62\\
 15&5&8&2&32&8&40000&52&2985&0\\
 15&5&9&1& 9&1&40000&90&14157&0\\
 15&5&9&1&16&6&40000&33&1247&2
\end{array}
\]
Since all supplementary lengths are now
bounded, $W\le1/7+10^{-40}$ and $s<.69975$
as in Section~\ref{sec:quarticrat}. Take the
quadratic rays through ratio $M$ and require
\[
   2000\le f\le M,\quad z\ge .3-x,\qquad
   2d^2Y^2\le m^2v^2,\qquad s\ge1/4,\quad 2L\le1+s .
\]
Use the divisibility and integral row tests of
Section~\ref{sec:quarticbigpole}, the primitive norms
allowed by the $35$ profiles, and the odd-prime
parity of Lemma~\ref{lem:qbppartner}. The proof
of that parity still applies since $G,H$ have
only unit ratios equal to one, also in the
conjugate case. At $(9,16)$ exclude $m$ even
with $X$ odd. Then the two $C$'s would have
distinct nontrivial ratios in residue at two
and must both meet dimension labels. But the
sixteen must meet a dimension label too and
thus all of them since two is inert. This
gives the lengths column.

For the evaluations column apply the tests on
$a,j,b,q,E$ of Section~\ref{sec:quarticbigpole},
\eqref{eq:qlslambda}, and
\[
 \begin{gathered}
   Q^2\le\min\{s(8-E-E_0),\,1-2b^2-4(t/g)^2-4(u/h)^2\},\\
   Q\ge\max\{|1-2s|,3L-1-s,4s-3+2(1-s)^2/(1-L)\}.
 \end{gathered}
\]
These use Parseval, the column $Vx_0$ and
\eqref{eq:quarticQ}. Finally apply
\eqref{eq:q3a}--\eqref{eq:q3c} with
\eqref{eq:q3diff} as in
Section~\ref{sec:quarticboth}, using the same
coefficients and allowing $2\cdot10^{-7}$ in
the comparison with $4/7$. When $3\nmid gh$
and $y=1/2$ use also $R\ge s+(Q-1)/2+1/6$.
Indeed $A$ is fixed at three, and
$|\langle A,VA\rangle|\le1/2$ by the norm
and the induction sum, as in \eqref{eq:qopgain}.

All $64$ entries left have $(d,v,X,Y,m)=(5,1,18,8,120)$.
At $(9,16)$ they have $(a,j)=(66,30),(102,46)$.
At two the sixteen and both $C$'s belong to
one block. Indeed each of the reciprocal
masses $1/16,3/20$ is nonintegral, the nine
is isolated, and a label at sixteen meeting
one dimension position meets all four.
Since the three lengths are divisible by eight
the half-difference argument of
Lemma~\ref{lem:qlsfaithful} gives
$\chi_\pm(\nu_2)\equiv6\bmod4$.
This requires $4\mid j$, impossible.

At $(8,8)$ the first equality of
\eqref{eq:qnpdyad} holds with the present $s$.
Indeed $Z\equiv1\bmod2$ as in
Lemma~\ref{lem:qlsfaithful}, and $v_5(D)$
is integral. For the latter, the pole in
$X/m$ forces the pair to meet the unique
dimension place at five. The primitive factors
agree in residue, so use the simultaneous units
and tame inertia. Thus $v_2(\Tr Z)=2$ by the
same proof as in Section~\ref{sec:quarticninepole}.
But $s=3/5$ gives $v_2(D)=2$, whereas $D/8$
is integral.

\subsection{The simultaneous spectral estimates}

This leaves $g=h=8$, $t=u=2$, with
\[
 \begin{array}{c|ccccc}
 (k,d)&(8,5)&(8,8)&(8,40)&(15,5)&(20,5)\\\hline
 \#&1&3&3&1&1
 \end{array}
\]
and $\delta=0$ except that $\pm8$ are also
allowed at $d=8,40$. Thus
$B_0=(\chi_G+\chi_H)/2$ is integral.
For rational characters use
Lemma~\ref{lem:qlsgrid}, since two has only
one place in each field and does not split
in any of the three quadratic fields.
Otherwise use the quadratic integers of
discriminant $\pm8$. In both cases $B_0$
has squared length four and unit entry one.
Thus its three signs in the tail give a
relation with the unit on both the dimension
row and $\chi_+$.

By the induction sum and isolation at three,
\[
 s=3/4-z,\qquad Q=1/2-b,\qquad
 R+u_++U_{0,C_-}=3/4,\qquad
 s+(Q-1)/2+g_0\le R\le R_0 ,
\]
where in general $g_0=1/6$ and $R_0=1$.
At $k=15$ we take $(g_0,R_0)=(1/6,5/6)$ if
$M=r$ and $(1/4,3/4)$ if $M>r$, using
$M,r$ as in Lemma~\ref{lem:qlsfaithful}.
Indeed $j_0=-1$ is impossible by
\eqref{eq:q3diff}, since $b=1/2$ would give
\[
 |b-2z_+|\ge1/2-2\sqrt{7/f}>1/\sqrt{10} .
\]
Here $|z_+|\le\sqrt{7/f}$ by $E_0=1$.

Use the joint vertices of \eqref{eq:qftvertices}
and \eqref{eq:qfbvert} at conductor $d$.
For the unit dimension mode of type $d$
with positive vacuum coefficient write $v_d$
for the three expectations, $c$ for the cross
entries against $(C_--C_+)/\sqrt2$, divided by
$\sqrt2$. As in Section~\ref{sec:quarticfifteen},
\[
             c=(z-2/f,b-2z_+,3/4-R-2u_+) .
\]
Put $h_0=\max(1-\lambda/2,0)$,
$L'=(l,n,1)$, $B'=(-l-h_0,-n-h_0/2,-\lambda/2)$.
Here are weights giving
$L'\cdot v_d+B'\cdot c\ge-\xi-\theta$
by \eqref{eq:qftcost}.
\[
\begin{array}{ccc|rr|rrr}
 k&d&\lambda&l&n&\xi&\theta&\rho\\\hline
 8& 5&0&3&.65&.855&.39&.82\\
 8& 5&2&3&.75&.799&.16&.64\\
 8& 5&4&3.306&1.153&1.059&.223&.588\\
 8& 8&0&2.5&.85&.666&.37&.64\\
 8& 8&2&3&1&.722&.145&.58\\
 8& 8&4&4&1.36&1.077&.2&.55\\
 8&40&0&3&.75&.645&.13&.52\\
20& 5&0&5.5&1.125&1.637&.55&1.54\\
15& 5&0&2.864&.466&.8166&.313&.604\\
15& 5&2&2.864&.767&.7757&.155&.62\\
15& 5&4&3.8&.98&1.0825&.25&.66
\end{array}
\]
Indeed $L'\cdot t+\xi-(B'\cdot t-\rho)^2/(8\theta)>0$
on every indicated vertex $t$. To check this,
replace $1/\sqrt d$ successively by its upper
bound and the reciprocal of the upper bound for
$\sqrt d$, rounding square roots up at scale
$10^8$. Use concavity between these endpoints.

Let $H$ be the total cost of the two other
nontrivial modes. For $k=8$ sum the maxima
of $|L'\cdot t|$ at their respective vertices.
For $k=20$ take $2\max(\sqrt{l^2+1},2n)/\sqrt{20}$
since the phase at three is imaginary.
For $k=15$ take $2L_0/\sqrt{15}$ with $L_0$
as in Lemma~\ref{lem:qlsfaithful}, replacing
$L_0$ by \eqref{eq:qlsfaithful} if $M=r$.

Invert at the vacuum as in \eqref{eq:q3b},
keeping the term $L'\cdot v_d$. On adding
$\lambda u_+$ the lower and upper bounds on
$R$ give
\begin{align*}
 4W+\lambda u_+
  &\ge 3l/4+n/2+3\lambda/8+h_0(1/2+g_0)
               +\min(1-\lambda/2,0)R_0\\
  &\qquad -H-\xi-\theta-10^{-7}
          -2|B'_1|/f-2|B'_2|\sqrt{7/f}.
\end{align*}
Substitute $f\ge2000$, using $f>2680$ at
$k=15$. The lines at $\lambda=0$ give $4W>.401$.
Hence $f>10^{-6}\sqrt D>10^{94}$ by the proof
of \eqref{eq:qrften} with the row $B_0$. This
excludes $d=40$ and $k=20$ by the previous
upper bound $10^6$.

Now substitute $f\ge10^{94}$. Except at $k=15$
with $M>r$ the three lines for each case give
\[
        4W>.65,\qquad 4W+2u_+>1.04,\qquad
                            4W+4u_+>.777 .
\]
This contradicts Lemma~\ref{lem:qgengap}.
The proof there still applies if $\delta=-8$.
Indeed only the two rows of lengths $D,f$
need be real. Bound the others in modulus,
using $\Re\nu_3(X)\le N_{XX}^{X^*}$ in
\eqref{eq:qftindicator} and the equality of
the entries at $X,X^*$ on the two real rows.

At $k=15$ with $M>r$ we obtain
$4W>.502$, $4W+2u_+>.819$, $4W+4u_+>.728$.
Thus
\begin{equation}\label{eq:qlsfinal}
    W>.1255,\qquad 2W+u_+>.4095,\qquad W+u_+>.182 .
\end{equation}
We exploit here the second short row $T_0$
of Lemma~\ref{lem:qlsgrid}.

\subsection{Relative norm and dimension ratio}

We claim
\begin{equation}\label{eq:qlsratio}
                          f<1.58\sqrt D .
\end{equation}
Write $p_i$ for the reciprocals of the
dimension lengths in cyclic order, $p_0=1/D$.
The quadratic and faithful projections give
\[
 (2(p_0+p_2)-s)^2+2(z-2/f)^2\le1/5,\qquad
 (p_0-p_2)^2+(p_1-p_3)^2\le1/15 .
\]
The first with $s=3/4-z$ gives
$z\le1/\sqrt{10}+2/f$ and
$2(p_0+p_2)\ge3/4-\sqrt{.3}-2/f$ by
Cauchy--Schwarz. Thus $p_2>.101$, and
\[
 4p_1p_3\ge (s-2p_0)^2/2-1/15>.0272 .
\]

Put $T=D/f$ and $\mathcal N=N_K(T)$.
This is a positive integer divisible by
$2^{4(M-r)}$. If $\mathcal N>16$ then
$\mathcal N\ge80$, since three has even
residue degree. In this case
\[
 \frac f{\sqrt D}
     =\frac{1/F_-}{\sqrt{\mathcal N p_1 p_2 p_3}}<1.36 .
\]
If $\mathcal N=16$, the determinant forces
$v=1$, since $5\cdot|\disc K|=75^2$ and
$N_K(D)=16m^4 v^2$.
Then $M=r+1$, $r\ge2$ and $T/2$ is a
totally positive unit congruent to one
modulo two by Lemma~\ref{lem:qlsfaithful}.
Here we use $Z\equiv1\bmod2$ and
$(X+Y\sqrt5)/2\equiv1\bmod2$.
Thus for $\phi=(1+\sqrt5)/2$,
\[
     \gamma=N_{K/\Q(\sqrt5)}T=4\phi^{2a},\qquad 3\mid a ,
\]
by reduction modulo two. If $a<0$, the
conjugate $\gamma'\ge4\phi^6$ gives
$p_1p_3=(1/F_-)^2/\gamma'<.0015$, impossible.
Hence $\gamma\ge4$ and
$f/\sqrt D=1/\sqrt{p_2\gamma}<1.58$.
This proves \eqref{eq:qlsratio}.

\subsection{Two short rows and the products at the smaller scale}

Use $d_X,c_X,t_X,q_X$ of
Section~\ref{sec:quarticfifteen}. All simples
are now self-dual. By the proof of
Lemma~\ref{lem:qgengap},
\begin{align}
 |N_{XY}^Z-t_Xt_Yd_Z-q_Xq_Yc_Z|&<10^4 ,
                                           \label{eq:qlsproduct}\\
 (W-t_X^2)d_X+(u_+-q_X^2)c_X&<2\cdot10^4 .
                                           \label{eq:qlsindicator}
\end{align}
For mixed products in \eqref{eq:qlsproduct}
use Cauchy--Schwarz on the two normalized
columns as usual.

Call $X$ small if $t_X<.30$, large otherwise.
By \eqref{eq:qlsfinal}--\eqref{eq:qlsindicator}
\[
 \begin{array}{ll}
    d_X<100\sqrt f,\quad t_X^2<10^{-92}&(X\ \text{small}),\\
    t_X^2>W-10^{-40}&(X\ \text{large}).
 \end{array}
\]
There must be large simples by $\sum t_X^2=1$.
There must also be a small nonunit, since
otherwise the three signs of $B_0$ give
$1\ge10(W-10^{-40})-4/\sqrt D$.

For a largest small $X$, simplicity requires
$d_X^2\ge.30\sqrt D$. Thus $|c_X|>.06d_X$
by \eqref{eq:qlsindicator}, giving
$q_X^2>.00068$ by \eqref{eq:qlsratio}.
In \eqref{eq:qlsproduct} for $X^2$ we have
$t_X^2d_Z<1.58\cdot10^4$, so positivity gives
$c_Z>-5\cdot10^7$ for all $Z$. Orthogonality
to the dimension row now gives
$|c_Z|<2\cdot10^9$ for large $Z$.

For small $Y$ with $c_Y\le0$,
\eqref{eq:qlsindicator} gives $d_Y<10^{10}$.
If $c_Y>0$ and $q_Y^2\le.17$, the left hand
side is at least $.01d_Y$ by $c_Y\le d_Y$
and \eqref{eq:qlsfinal}. Thus every dimension
at least $10^{10}$ exceeds $10^{46}$, and
simplicity gives as in \eqref{eq:qftsmall},
on every small nonunit,
\begin{equation}\label{eq:qlsq}
     q_Y>.41,\qquad
     q_Y^2\ge W r_Y+u_+-10^{-40}>.18 ,
       \qquad 1\le r_Y=d_Y/c_Y<8 .
\end{equation}
Indeed divide \eqref{eq:qlsindicator} by
$c_Y>\sqrt{.17f}$ and first use $q_Y^2\le1$
to bound $r_Y$.

The tail of $B_0$ cannot have a single large
position by the dimension relation, or a
single small one by the relation on $\chi_+$.
If all three are small, one of their $q_Y$
is at least $2\sqrt{.18}-1/\sqrt f$,
contradicting $\sum q_Y^2=1$.
Hence all three are large. Write $k'$ for
the number of large positions. One of the
three $t_Y$ is at least
$2\sqrt{W-10^{-40}}-1/\sqrt D$. Thus
\begin{equation}\label{eq:qlsk}
       3\le k'\le4,\qquad
       W\le1/(k'+3)+10^{-39}
\end{equation}
by summing the squares over the large positions.

Let $\mathcal M$ be the small nonunits and put
\[
     r_*=\sum_{Z\in\mathcal M}q_Z^2 r_Z\ge1-10^{-55},
\]
using the bound on $|c_Z|$ at large positions.
If $X,Y\in\mathcal M$ and $XY$ has a large
constituent, then
\begin{equation}\label{eq:qlsxy}
 \sqrt{W-10^{-40}}\le
        (f/\sqrt D)q_Xq_Y(r_Xr_Y-r_*)+10^{-38}.
\end{equation}
Indeed in the dimension of $XY$ count a large
constituent and all $Z\in\mathcal M$ with
multiplicities at least $q_Xq_Yc_Z-10^4$
by \eqref{eq:qlsproduct}. The error after
division by $\sqrt D$ is at most
$10^7\sqrt f/\sqrt D$.

The row $T_0$ has unit entry zero and four
signs, since a single entry $\pm2$ is
impossible. By orthogonality it meets the
tail of $B_0$ in zero or two places.
For $X,Y\in\mathcal M$ we have
$B_0(XY)=T_0(X)T_0(Y)$, viewing the rows
as linear functionals. Thus $XY$ has a large
constituent if $X=Y$ with $T_0(X)=0$, or
if $X\ne Y$ with both entries nonzero.
Indeed otherwise $B_0(XY)$ would equal the
unit multiplicity.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticlargesingle}]
If $k'=3$ there are four small nonunits
and $T_0$ meets two or four of them. Pair
its nonzero positions there in distinct
pairs, using the other positions with
themselves. We may therefore choose a pair
as in \eqref{eq:qlsxy} with mean of its two
$r$'s at most their average over $\mathcal M$.
By \eqref{eq:qlsfinal}, \eqref{eq:qlsq} and
\eqref{eq:qlsk},
\[
    \sum_{Y\in\mathcal M}r_Y
               \le8-.638/W+10^{-37}<4.173 .
\]
Thus $r_X r_Y<1.09$, making the right hand
side of \eqref{eq:qlsxy} less than $.143$
by \eqref{eq:qlsratio}, impossible.

If $k'=4$ then $T_0$ meets the tail of $B_0$.
Otherwise among its four signs exactly one
would be large, impossible by the dimension
relation. Hence it meets two large positions
and two small ones $X_1,X_2$. Orthogonality
with $\chi_+$ forces opposite signs on these
last two and $|q_1-q_2|<10^{-35}$, using
subscripts for the three small nonunits
$X_0,X_1,X_2$.

Use $X_0^2$ or $X_1 X_2$ in \eqref{eq:qlsxy},
choosing the pair $X,Y$ with smaller mean
$r=\min(r_0,(r_1+r_2)/2)$. Put
\[
    e=1/3-\min\{q_0^2,(q_1^2+q_2^2)/2\}\ge0,
             \qquad a=1-(.4095-1/3)/W .
\]
Then
\[
  r_*\ge r-10^{-31},\qquad q_Xq_Y\le1/3+2e,\qquad
            r\le1+a-e/W+10^{-38} .
\]
For the first use the near equality of $q_1,q_2$
and the bound on $r_i$. The last follows by
\eqref{eq:qlsq} for the pair with smaller
mean square of $q$. Thus
\begin{align*}
 q_Xq_Y(r_Xr_Y-r_*)
     &\le (1/3+2e)(1+a)(a-e/W)+10^{-25}\\
     &\le a(1+a)/3+10^{-25},
\end{align*}
since $2a\le1/(3W)$. For $W\ge.134$ take
$a<.467$ by \eqref{eq:qlsk}, and otherwise
$a<.433$. The right side of \eqref{eq:qlsxy}
is then below $.361$ or $.327$ respectively,
by \eqref{eq:qlsratio}. Both contradict
the left side. This proves the theorem.
\end{proof}
\section{Small quadratic pairs at the two eights}
\label{sec:quarticdyadpair}

Use the notation of Section~\ref{sec:quarticonegenuine}.
We first exclude two short lists by local arithmetic.

\begin{lemma}\label{lem:qsdyad}
Suppose $g=h=8$. Neither of the following can occur.
\[
\begin{array}{c|c|c}
\text{conductors of }K& F_\pm&\delta\\\hline
(5,15,15)&3(5\pm\sqrt5)/2&0\\
(8,12,24)&8(2\pm\sqrt2)&\pm8
\end{array}
\]
\end{lemma}
\begin{proof}
In the first line $v_5(N_K D)$ is odd by
discriminant parity, since $dv=25$.
Total positivity forces $v_3(D)$ to be half an
odd integer by the unit calculation at the end of
Section~\ref{sec:quarticconjugate}. But the two
residues of the ratio of the quadratic lengths at
three are distinct and neither is one.
As in Lemma~\ref{lem:qbppartner} each must meet
a dimension position, and the simultaneous units
at inertia then have residue one. Tame inertia
gives integral valuation at three, a contradiction.

In the second line $N_K D$ is twice a square,
since $|\disc K|$ and $d|\delta|$ are squares
and $v=2$. Taking the relative norm to
$\Q(\sqrt3)$ and clearing denominators gives
$a^2-3b^2=2c^2$ with coprime integers.
Reduction modulo three forces $3\mid a,c$ and
then $3\mid b$.
\end{proof}

\begin{lemma}\label{lem:qsinglefive}
In Theorem~\ref{thm:quarticonegenuine},
suppose the conductors are $(5,8,40)$,
$g=h=8$, $t=u=2$ and
$F_\pm=5(5\pm\sqrt5)/2$. This case
is impossible.
\end{lemma}

\begin{proof}
Use $w=C_++C_-$, $D_c=(C_--C_+)/\sqrt2$
and write $\chi_+=B+\phi J$ with integral
rows $B,J$ and $\phi=(1+\sqrt5)/2$.
Since each $C$ is fixed away from five,
$SC_\pm=S_5C_\pm$, with zero entries at $G,H$.
The two columns
\[
          5Sw,\qquad 5\sqrt5 S(C_--C_+)
\]
are integral and agree modulo two. Indeed
their entries are evaluations of $B,B-2J$
on forgotten objects. On the two $C$'s the
columns have entries $3,3$ and $-k,k$
respectively, by the induction sum and
conjugacy. Thus $k$ is odd, and $|k|<5$
by projection at conductor five. In fact
$\langle D_c,S D_c\rangle=k/(5\sqrt5)$
and the projection on the dimension mode
of conductor five is nonzero.

At five all $C$ and dimension positions
agree in residue. Indeed the two $C$'s
agree by inertia, their mass $1/5$ forces
them to meet a dimension position, and five
has just one place in $K$. Thus on $F(C_+)$
the dimension value $D/F_+$ agrees with
\[
 \chi_+(F(C_+))=F_+ S_{C_+,C_+}
     =(5+\sqrt5)(3+k/\sqrt5)/4\equiv k/4
\]
in residue, giving $v_5(D)=3/2$.

On the four dimension labels the matrix
of $S_5$ commutes with the diagonal
permutations, since they have exponent two.
The constant eigenvalue is $4/5$ by the
induction sum. Let $M$ be the eigenvalue
at conductor eight. It is rational by
Lemma~\ref{lem:localcolumns} since this
mode is trivial at five. Thus $5M$ is
integral by the same lemma and $v_5(D)=3/2$.
But $(4/5+M)/2$ is integral at two,
being a sum of two entries in the vacuum
row. Hence $5M$ is even and $M\le4/5$.
The cost at eight therefore takes the
multiplier $13/15$ by \eqref{eq:q4local},
since all three rotations have the same
local factor there at five.

Now $s=R=11/20$ and $Q=3/10$ by isolation
at two and three on the quadratic pair.
The three differences of their vacuum
entries, minus label first, are
$(1,-1,-1)/(5\sqrt5)$. Use \eqref{eq:q3b}
at $(3,3/4)$ with the difference projection
at five, as in Section~\ref{sec:quarticboth}.
The three numerators before refinements
are $7/4,2,4$ by \eqref{eq:qftvertices}
and \eqref{eq:qfbvert}. Thus
\[
 4W\ge 2.425-\frac{\sqrt{(7/4)^2-2(1/4)^2}}{\sqrt5}
       -\frac{13}{15}\frac2{\sqrt8}
       -\frac4{\sqrt{40}}-10^{-7}>.413 .
\]
This contradicts \eqref{eq:qrften} on the
integral half-sum of the eights. For rational
characters use Lemma~\ref{lem:qlsgrid},
and for a conjugate pair use $\delta=\pm8$.
\end{proof}

\subsection{The joint order at conductor sixteen}

\begin{theorem}\label{thm:quarticdyadpair}
The conductors $(8,16,16)$ are impossible with
$g=h=8$, $\delta=\pm8$ and
$F_\pm=8(2\pm\sqrt2)$.
\end{theorem}

Put $\pi=\sqrt{\delta/4}$ and $\omega=\sqrt2$.
Write the two pairs of character rows as
$A\pm\pi L$ and $B\pm\omega J$. The four rows
$A,L,B-J,J$ are integral and mutually orthogonal,
of squared lengths $4,2,4,4$. Their entries at
the unit are $1,0,1,0$. At two the dimension
positions agree in residue, as do the two
positions in each supplementary pair. Their
three masses are $1/2,1/4,1/4$. Thus all belong
to one block, since the reciprocal sum of a
block is integral. In particular $A\equiv B\bmod2$.

The projected order $\cB$ at the supplementary
positions is precisely
\begin{equation}\label{eq:qsdb}
  \{(a+b\pi,c+e\omega):a,b,c,e\in\Z_2,\quad
                              a\equiv c\bmod2\}.
\end{equation}
Indeed, set $V=(A-B)/2$. The squared norm of $V$
is three and its pairings with $A,L,J$ are $2,0,-2$.
Thus pairing with $V$ detects its coefficient in any
relation modulo two. Among the other three rows only
$A$ is odd at the unit. Finally $L,J$ have respective
weights two and four modulo two. A single entry of
absolute value two in $J$ would contradict orthogonality
to the positive dimension row. Hence $A,L,J,V$ are
independent modulo two. Their joint map is onto
$\Z_2^4$, proving \eqref{eq:qsdb}.

Let $\cA$ be the projected order at the dimension
positions and use a superscript $\sharp$ for
the duals under the trace weighted by reciprocal
lengths. Duality on the character values may be
inserted or omitted since it preserves each order.
The two quotients $\cA/\cA^\sharp$ and
$\cB/\cB^\sharp$ are isomorphic as rings by the
fiber product of Section~\ref{sec:quartictwopairs}.
In the coordinates of \eqref{eq:qsdb} direct
pairing with $1,(\pi,0),(0,\omega),(0,2)$ gives
\[
 \cB^\sharp:\quad 2\mid b,e,\quad4\mid c,\quad
                         a\equiv e\bmod4 .
\]
In particular the quotient has order $32$ and the
class $\gamma$ of $(0,\omega)$ satisfies
\begin{equation}\label{eq:qsdproduct}
                    \gamma^2+2\gamma-2=0 ,
\end{equation}
since $(-2,2\omega)\in\cB^\sharp$.

Lift $(0,\omega)$ to an element $X$ of the based
ring over $\Z_2$, and denote its dimension value by
$x$. In $K_2=\Q_2(t)$ with $t=\sqrt{2+\omega}$,
normalize $v(t)=1$. The polynomial $t^4-4t^2+2$
is Eisenstein, so $v(2)=4$. Every nonzero
$y\in\cA^\sharp$ satisfies
\[
     2^{v(y)}=[\cA:y\cA]\ge[\cA:\cA^\sharp]=32
\]
by the determinant of multiplication and the ideal
property. Thus $v(x^2+2x-2)\ge5$ by
\eqref{eq:qsdproduct}. The minimum among
$2v(x),4+v(x),4$ must occur twice, forcing $v(x)=2$.
Write $x=a+b\omega+t(c+e\omega)$ in the integral
basis, with coefficients in $\Z_2$. The valuations
of the basis elements are $0,2,1,3$ modulo four,
so $a$ is even and $b$ is odd. Consequently
\[
      \Tr_{K_2/\Q_2}(x/F_+)=(a-b)/2
                      \in\tfrac12+\Z_2 .
\]

Let $M$ be the forgetful image of $C_+$. Since
$\chi_i(M)=f_i S_{i,C_+}$, the unit coefficient
of $XM$ is
\[
       \Tr_{K_2/\Q_2}(x/F_+)+
       \underbrace{\omega(S_{C_+,C_+}-S_{C_-,C_+})}_{q} .
\]
Here the dimension value of $M$ is $D/F_+$ and
the $G,H$ values of $X$ vanish. The second summand
is the quadratic trace of $\omega S_{C_+,C_+}$ by
Galois symmetry. It is rational with denominator
a power of two, since $F_+S_{C_+,C_+}$ is integral
and $F_+F_-=128$. The unit coefficient belongs
to $\Z_2$, whence $2q$ is an odd integer.

Take $D_c=(C_+-C_-)/\sqrt2$ and let $E$ be the
unit Fourier vector of conductor eight on the
dimension orbit, positive at the vacuum. By symmetry
and conjugacy $S_{C_-,C_-}=S_{C_+,C_+}$. Hence
\[
  \sqrt8\langle D_c,SD_c\rangle=2q,\qquad
  \sqrt8\langle E,SD_c\rangle=-1/\sqrt2 .
\]
For the second equality the vacuum entry of $SD_c$
is $(1/F_+-1/F_-)/\sqrt2=-1/8$, and the four
entries on the dimension orbit follow the signs
of $E$. Both vectors belong to the same upper
triangular type of conductor eight. The compression
of $\sqrt8 S$ to their span is a contraction by
Lemma~\ref{li:projection}. This gives $(2q)^2+1/2\le1$,
contradicting oddness and proving
Theorem~\ref{thm:quarticdyadpair}.
\hfill$\square$%

\section{The local columns of the dyadic square root}
\label{sec:octcyclic}

We retain the setting of
Theorem~\ref{thm:octthird}. The order $A$ of
simple dimensions lies in $K$. Put
$A_2=A\otimes\Z_2$, and write $A_i$ for
the eight induction labels in Galois order.
We first give a test applicable to any of
the fields containing $\sqrt2$.

\begin{lemma}\label{lem:octdyadicroot}
Suppose $\sqrt2\in A_2$. On the unit
Fourier vector $E$ of conductor eight,
the local expectations of $S_2,V_2$ are
both zero. In particular
\[
          |\widehat p+\widehat y/2|
                        \le\frac2{3\sqrt8}
\]
at this mode.
\end{lemma}

\begin{proof}
In the dyadic completion take the class $X$
of dimension $\sqrt2$, so $X^2=2\one$.
Put
\[
        w=\sum_i i(\sqrt2)e_{A_i}=4E
\]
with positive vacuum coefficient. The column
$Sw$ is integral at two by induction. The
column $Vw$ is even there by second rotation
parity. Indeed for any central insertion $Y$,
remove the common twist factor from the
second rotation, giving an integral functional
on the basis whose value at $X$ modulo two
is the based pairing of $F(Y)$ with $X^2$.
Here one may extend from integral classes to
$A_2$ by continuity. Thus $S_2w,V_2w$ are
integral and even respectively at two, by
the integrality of the odd local inverses
(Theorem~\ref{thm:localintegral}).

On induction both local columns are rational.
For $S_2$ this follows from
Lemma~\ref{lem:localcolumns}, since $w$ has
diagonal character $\eta$ of conductor eight
and $\sigma_a w=\eta(a)w$. For $V_2$ use
$V_2=D_2(-1)L_2(-2)$ in local group notation.
In upper unipotent compression on this source,
replacing $-2$ by $-2u$ for odd $u$ multiplies
the column by $\eta(u)$, by the factorization
in Lemma~\ref{li:shell}. Galois conjugation of the
operator replaces $-2$ by $-2/a$, again
cancelling the effect on $w$. This also shows
that the compressed column has the same
diagonal type, using $u=a^{-2}$ for diagonal
conjugation. Thus on induction the entries
of each column have a common modulus.

Both columns are integral away from two by
the local unipotents of
Theorem~\ref{thm:localintegral}. The squared
norms in compression are at most $16/8$ and
$64/8$ respectively by Lemma~\ref{li:shell}
at the dyadic factor. Thus eight equal moduli
of integers in the first column, or of even
integers in the second, force zero on induction.

On this type the compression of $S+V/2$
is the product of the commuting dyadic
compression of $S_2+V_2/2$, of norm at most
$1/\sqrt8$, and the common odd factor by
Bruhat. The latter has spectrum in
$[-1/3,1]$ by \eqref{li:trivial}.
We may subtract $1/3$ from this last
factor in the expectation on $E$, proving
the bound.
\end{proof}

\begin{theorem}\label{thm:octcyclic}
The cyclic octic field of conductor $32$
does not occur at even norm.
\end{theorem}

\begin{proof}
Put $x=2\cos(\pi/16)$ and
$\sigma x=x^3-3x$ for a generator $\sigma$.
The unique dyadic place has uniformizer $x$.
Write $v(x)=1$, so $v(2)=8$. We have
$r=v(D)$ odd since $\disc K=2^{31}$.
The ideal of $D$ is invariant and only two
ramifies. Thus
\[
                D=h(2-x)^r\epsilon^2
\]
for an odd integer $h$ and a unit $\epsilon$.
Indeed $2-x$ is totally positive of norm
two, and the conjugates of $1+x$ give all
signatures. To see the last assertion use
$N_K(1+x)=-1$, by the polynomial
\[
             x^8-8x^6+20x^4-16x^2+2=0 .
\]
The sign vector modulo two has odd weight,
so is a unit in $\F_2[C_8]$.

The simultaneous unit $U_\sigma=D/\sigma D$
is $w^2$, with $w=(1+x)^{-r}\epsilon/\sigma\epsilon$
since $(2-\sigma x)/(2-x)=(1+x)^2$.
Then $v(w-1)=1$ as $\sigma$ acts trivially
modulo $x^3$. Write $\mathcal O=\Z_2[x]$
and $\mathcal O_4=\Z_2[x^2]$ for the two
local integer rings. In $w=w_0+xw_1$ both
$w_i$ are units of $\mathcal O_4$. Hence
\[
     u=U_\sigma-1=t+2xz,\qquad
     t,z\in\mathcal O_4,\qquad v(t)=2,\quad v(z)=0 .
\]
We show that $A_2$ contains $x^{10}\mathcal O$.
It contains $u$ and $\sigma u$, since the
simultaneous units are closed under translation
up to quotients. In $\sigma u-u$ the part
in $\mathcal O_4$ has valuation six, as
$\sigma(x^2)-x^2=x^2(x^2-2)(x^2-4)$.
The part in $x\mathcal O_4$ has valuation
eleven, from $2(\sigma x-x)z$, since
$v(\sigma z-z)\ge6$. Subtract successively
zero or one copy of $u^3,u^4,u^5$ to remove
the coefficients in the first part at
valuations six, eight and ten. This leaves
the term at eleven, since the second parts
of those powers have valuation at least
thirteen. Together with $u$ this gives
elements of every valuation at least ten
in $A_2$, proving the inclusion by completeness.

Now $\sqrt2=x^4-4x^2+2$ belongs to $A_2$.
Indeed modulo $x^{10}$ we have
$u^2=t^2$, $u^3=t^3$, so $u^2$ followed by
zero or one copy of each of $u^3,2$ suffices
at valuations four, six and eight.
Apply Lemma~\ref{lem:octdyadicroot} and
invert at zero. The other six modes use
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}. Since
$p_0=1/D$ and $|y_0|\le\sqrt{8/D}$, we obtain
\[
           3/2\le\frac2{3\sqrt8}+\frac2{\sqrt{16}}
                       +\frac4{\sqrt{32}}+10^{-10}<1.45 ,
\]
a contradiction.
\end{proof}
\section{The spherical conclusion in quartic degree}
\label{sec:quarticsmallend}

\begin{theorem}\label{thm:quarticsmallend}
There is no spherical complex fusion category
of rank eight with simple commutative ring,
$[K:\Q]=4$ and $N_K(D)$ even.
\end{theorem}

Suppose there is one. By Theorems~\ref{thm:quarticdouble}
and~\ref{thm:quarticlow} take a positive conjugate
with $D>10^{200}$. By Theorems~\ref{thm:quarticrationalend},
\ref{thm:quarticboth}, \ref{thm:quarticonegenuine}
and~\ref{thm:quarticlargesingle}, we are in
the notation of Section~\ref{sec:quarticonegenuine},
with
\[
       8\le g<500,\qquad g\le h<10^4,\qquad
                     F_-<F_+<2000 .
\]
We give the short lists and all tests for the
finite calculation in \rankfile{checks/quarticsmallend.py}{\nolinkurl{checks/quarticsmallend.py}}.

\subsection{The scalar and local bounds}

Take the quadratic rays, integral rows and
second evaluations of Section~\ref{sec:quarticonegenuine}.
Here $s<.69975$ gives $z>.05025$. Use
$4W\le C+10^{-40}$ with $C=4/7$ and the
improvements there from the integral rows
$J_0,B_0+kJ_0$ for $|k|\le8$. At a rational
eight take the further minimum with $16/33$.
For two eights use $2/5$ when the half-sum
of the two rows is integral, by \eqref{eq:qrften}.
This holds for a conjugate pair by $\delta=\pm8$,
and also for two rational characters whenever
we require their agreement in residue below.
There are $411$ tuples $(d,v,X,Y,m)$ with at least
one choice of $a,j$ before attaching the field.

Take the $209$ profiles and require the
determinant and odd partner conditions of
Section~\ref{sec:quarticonegenuine}, including
the parity of $v_l(m)$ at $l\nmid dXY$ for odd
$l\mid m$. Take $g,h$ in the displayed ranges.
To enumerate $h$ for rational characters use
$h=k b^2$ or $2 k b^2$, with $k$ the odd
squarefree part of $gdv c_0$, where $c_0$ runs
over the odd divisors of the quadratic conductor
in a cyclic field and is one otherwise. For
conjugate characters use $g=h$ and the restrictions
on $\delta$ of that section.

At each odd prime $l\mid gh$ prime to $mv$
apply \eqref{eq:qldisc} and require
\[
               -v_l(s)=\max(v_l(g),v_l(h)).
\]
Indeed the quadratic pair is unimodular there,
and Lemma~\ref{lem:pureprime} and \eqref{eq:qt5n}
apply to the other two positions. At $l=3$
in the field of conductor fifteen exclude two
rational characters with both valuations even,
as in \eqref{eq:qt5unram}.

If $d=5,v=1$, $5\nmid gh$ and $v_5(m)=1$,
then $g,h\mid m$. Indeed the proof of
Lemma~\ref{lem:qnpfive} through $\gamma_+=2P+w$
is unchanged, since both rational lengths are
units at five. In that argument replace $\beta$
by $gSG$. The two entries at $C_\pm$ agree by
the local diagonal at five. Again $10r=8+2r$,
so each entry is one. Thus $F_\pm/g$ are
algebraic integers and $g\mid m$. Likewise for $h$.

For rational characters if either length has
dyadic valuation one, require this for both,
with $y=x$ and agreement of the rows modulo
two by Theorem~\ref{thm:quarticdyadic}.
Require $y=x$ also if $m$ is even and $dXY$
odd. Indeed the two $C$'s have distinct nontrivial
ratios in residue and must meet dimension
positions, as in Section~\ref{sec:quarticboth}.
Thus $G+H$ is a sum of blocks and odd Bruhat
applies. Also require agreement modulo two for
two even rational characters if two has just
one place in $K$ and neither
$z+1/g$ nor $z+1/h$ is integral there.
Otherwise one of the two should form a block
alone or with the quadratic pair. In this case
and whenever we impose agreement use
\[
                       2(t-u)\equiv g+h\bmod8
\]
by \eqref{eq:fourhalf}.

For the lengths count impose $s\ge1/4$,
the bound on $s$ of Section~\ref{sec:quarticrat}
at the chosen $C$ from the quadratic rows alone,
and \eqref{eq:q3a} at $(1,0)$ with the difference
projection. This gives $23871$ choices with the
field and $\delta$.

Take $t,u$ by \eqref{eq:q3rat} and the tests
of Section~\ref{sec:quarticonegenuine}, using
$2t$ for a pair. For a conjugate pair of tens
require $t$ even by Section~\ref{sec:quarticonepair}.
At $t=2$ exclude conductors fifteen and twenty.
Indeed the proof at fifteen in
Section~\ref{sec:quarticlargesingle} applies.
At twenty a dimension partner would require
$2v_2(D)=3$ as in Section~\ref{sec:quarticonepair},
impossible by the unit calculation at the end of
Section~\ref{sec:quarticconjugate}. In fact the
generator of the dyadic prime there has negative
norm, whereas the generator at five and all units
have positive norm. With the other partner $P$
would be fixed at two, again giving $y=x$.

Now use the improved $C$ where available and
the same bound on $s$. With $L,E,E_0$ as in
Section~\ref{sec:quarticonegenuine} use
\[
\begin{gathered}
 2L\le1+s,\quad Q\ge
 \max\{|2s-1|,3L-1-s,4s-3+2(1-s)^2/(1-L)\},\\
 Q^2/s+E+E_0\le8-2[\delta<0],\qquad
 Q^2+2b^2+4(t/g)^2+4(u/h)^2\le1 .
\end{gathered}
\]
Use \eqref{eq:qlslambda}, requiring
$g,h$ and the denominator of $z$ to be powers
of two at equality $\lambda=0$ as in
Section~\ref{sec:quarticboth}. Use \eqref{eq:q3a}
with the difference projection and
\eqref{eq:q3b}--\eqref{eq:q3c} at the coefficients
of Section~\ref{sec:quarticfour}, adding $(2,-1)$
to the two-rotation list. Take $R=s$ if $3\nmid ghmv$.
At $g=h=8$, $t=u=2$ increase the last term
of \eqref{eq:q3c} by $1/6$ as in \eqref{eq:qopgain}.
At $(d,v,X,Y,m)=(5,5,5,1,3)$ increase it by
$1/2$ instead. Indeed the two labels at three
must meet dimension positions by their distinct
nontrivial ratios. Each has just one partner
by Proposition~\ref{li:conductor} so the argument for $k=1$
in \eqref{eq:qgenR} applies. The ramification
index is two by the partner parity and the
quadratic subfield. The result is $636$ choices
including the second evaluations.

\subsection{The third entries and the three matrices}

Put $\eta_\pm=U_{0,C_\pm}$,
$\alpha=\eta_++\eta_-$,
$r=(\eta_--\eta_+)/\sqrt d$.
If $3\nmid mv$ then $(\alpha,r)=(z,\eta_d(3)p)$
by isolation, where $\eta_d$ is the quadratic
character. Otherwise use
\[
 I=2m\alpha,\quad J=2dmr,\quad
 A=(XI-YJ)/2,\qquad B=(YI-XJ/d)/2.
\]
Here $I,J,A,B$ are integers with $A\equiv dB\bmod2$.
Indeed the entries $2\eta_\pm F_\pm$ are evaluations
of the integral class with coefficients $2\Re\nu_3$.
In particular $2\eta_+F_+=(A+B\sqrt d)/2$ is
integral. For $I,J$ use the trace and the difference
times $\sqrt d$ on the codifferent, as in
Section~\ref{sec:quarticboth}. Explicitly,
$F_+/m$ divides $\sqrt d$ in the quadratic order,
so $2m\eta_+$ belongs to its codifferent.
If $3\nmid d$ and $3\mid mv$ then $3\mid m$.
Both the third evaluation and its conjugate under
inversion of the cube roots vanish at every prime
above three by Corollary~\ref{li:support} and Proposition~\ref{li:rotation}. Thus twice
the real part is divisible by three in the unramified
quadratic order. Since $3\nmid v$, all four integers
are multiples of three.
The bounds are
\[
 4\alpha^2+(1-2\alpha)^2\le2,\qquad
   2J^2/(2m)^2\le
       \begin{cases}1&3\nmid d,\\9/4&3\mid d.\end{cases}
\]
Use the induction sum and projection on the
difference as in Section~\ref{sec:octthird}.

For an orbit of size $b_0$ and rational length
$f$, the sum of its third entries at the
vacuum is $b_0/f$ if $3\nmid f$, and otherwise
$k/(2f)$ with $k\in3\Z$. Indeed twice the real
part on the rational row sum is a rational
integer vanishing modulo a prime over three.
Apply the inequality of \eqref{eq:q3rat}
with $k/2,b_0$ in place of $A,r$. The four
supplementary entries sum to $1-R$.

Test \eqref{eq:q3c} and use the difference
projection in \eqref{eq:q3b}. Explicitly, at
$(l,n,k)$ with $k\ge0$, subtract
\[
                    2d(lp+nq+kr)^2
\]
from the square of the cost of the quadratic
mode in the estimate for $ls+nQ+k(R-C)$.
Require a nonnegative remainder and use its
square root instead of the cost. Use the triples
of Section~\ref{sec:quarticfour} scaled to
$k=20$ and
\[
\begin{array}{c|l}
 k&(l,n)\\\hline
 0&(2,\pm1),(1,0),(0,1),(4,1),(3,1),(3,2)\\
 1&(0,0),(1,0),(2,0),(0,1),(1,\pm1),(2,-1),(-1,1),(3,-1)\\
 2&(-3,0).
\end{array}
\]
Allow $10^{-6}$ as error here. This leaves $262$
choices with $5196$ sets of third entries.

Use the supplementary orbit sums as in
Section~\ref{sec:quarticfourbound}. For
each of $S,V,U$ and each such sum take its
column on induction, constant on each orbit.
This constancy follows by Galois action on
the rational row sums with the insertion
formulas, using twice the real third rotation
for integrality. The entries at the four
dimension positions have just been specified.
The column sums equal the orbit sizes.

At two different supplementary orbits use the
following choices for the cross entry, meaning
the common entry on the second orbit in the
column of the first. Order singleton orbits
before pairs. Set $b_1,b_2$ equal to the
corresponding rational lengths, using $m$
for the quadratic pair, and put $c=\gcd(b_1,b_2)$.
\begin{itemize}
\item For $S,V$ take multiples of $1/c$ in
$[-1,1]$, and for $U$ take multiples of
$1/(2c)$ there. Use symmetry with the orbit
sizes and then the column sums for the diagonal
entries. For a singleton against a pair the two
individual entries coincide, so use primitivity
of $F_\pm/m$. For two pairs use both row sums
as in Section~\ref{sec:quarticboth}.
\item Take the same cross entry for $S,V$
when one endpoint has odd lengths. If an orbit
has lengths prime to three its entire column
for $U$ equals that for $S$. Use local isolation
and Bruhat on the sums.
\item For a singleton of even length $f$, its column
for $V$ multiplied by $f$ is even by insertion
parity. For a singleton with $3\mid f$ require
its column for $2U$ multiplied by $f$ to be
divisible by three, as in Section~\ref{sec:quarticfifteen}.
\item For rational $G,H$ required to agree modulo
two, at each insertion write $a_1,a_2$ for the
entries in their columns for $S$ and $c_1,c_2$
for $V$. Then
\[
 ga_1\equiv ha_2\bmod2,\qquad
 g^2a_1+h^2a_2\equiv2(gc_1-hc_2)\bmod8.
\]
Use the two rows and their half-difference as
in Section~\ref{sec:quarticfourbound}.
\end{itemize}
All columns in the test are on orbit sums, with
identity metric $\mathcal I$ diagonal in the
orbit sizes. Denote the matrices of pairings
on the supplementary sums by $B_T$, and the
Gram matrices of their columns projected
on all induction sums by $G_T$. Require
\[
 \mathcal I+B_S\succeq2G_S,\qquad
 G_V,G_U\preceq\mathcal I,\qquad
 G_{4S-V}\preceq5\mathcal I+4B_V .
\]
Use also $\mathcal I+B_V\pm2B_S\succeq0$ and
the six inequalities of \cite[Eq.~(3.8)]{R7}.
As in Section~\ref{sec:quarticfourbound} it
suffices to use principal minors of order at
most three.

Finally each column for $S,V,2U$ represents
an integral class. Denote its entries at the
dimension positions by $a_0$ and its four
supplementary entries by $a_i$, repeating
entries on pairs. For all such columns and any
two of them require simultaneously
\begin{align*}
  a_0a'_0\Tr D+\sum_{i=1}^4 f_i a_i a_i'&\in\Z,\\
  a_0 w+(dY^2/v)a_4&\in\Z,
\end{align*}
where $f_i=g,h,F_+,F_-$, and $w$ is a common
unknown integer. For the second line pair
the class with $U_\sigma-1$ from simultaneous
induction, for $\sigma$ exchanging $F_\pm$.
Thus $w=\Tr_K(D/\sigma D-1)$, and
$F_+/F_-+F_-/F_+-2=dY^2/v$. Intersect
arithmetic progressions as before, starting
with the same trace divisor times
$\operatorname{lcm}(g,h,m)$ for $\Tr D$.

This leaves $78$ choices of field, lengths and
second evaluations. Keep all pairs $(R,r)$ passing
these tests for each choice.

\subsection{Local exclusions}

\paragraph{One or two nines.}
Fifteen choices contain a rational nine.

For $g=8,h=9$ the quadratic pair has
$(d,v,X,Y,m)=(8,2,4,1,8)$ and the conductors are
$(8,16,16)$. The single-pole calculation in
Section~\ref{sec:quarticfourbound} applies.
The first column of $9S_3$ on the dimension positions
has entries $(a,b,c,b)$, all $-1$ modulo three,
of sum eight. Since $(8-4b)/9\in[-1/3,1]$,
$b=2$. Thus at the quadratic mode the local fixed
weight is at most $1/4$. But the normalized projection
of $S$ onto the difference of the quadratic pair
has squared norm $2\cdot8/16^2>1/(4\cdot8)$.
This is the same projection as in that section,
at $(l,n)=(1,0)$.

Suppose $g=h=9$. If $3\mid m$, the two possibilities
for $(d,v,X,Y,m)$ are $(5,5,10,4,9)$ and $(5,1,7,3,45)$.
For the former, the ratios at three on the two quadratic
labels are distinct and different from one. Neither length has integral reciprocal at three,
so each label needs a dimension partner. The ratios
then split the four dimension positions into two pairs
as in Lemma~\ref{lem:qbppartner},
leaving the nines with no dimension partner and
nonintegral reciprocal sum. For the latter the conductors are
$(5,15,15)$. At $(R,r)=(13/30,-1/30),(7/15,-1/15)$
the first weight vector of the last subsection gives
$4W>.617,.580$, respectively, both greater than
$4/7+10^{-40}$.

For $3\nmid m$, if three is unramified in $K$,
choose $\ell=3$ or $-3$ so that $R_\ell\ge1-z$
by \eqref{eq:qstar9}.
Since the quadratic labels are isolated at three,
the difference at the vacuum is unchanged.
Use the projection in \eqref{eq:q3diff} for
$(3,1,1)$ with $U_\ell$, replacing each numerator
$J_\eta$ by $\max\{J_\eta,2\}$.
The table gives strict lower bounds on $1000(4W_\ell)$
with $W_\ell$ the corresponding vacuum entry.
\[
\begin{array}{c|c|c|r}
 (d,X,m)&\text{conductors}&(a,j)&\text{lower}\\\hline
 (5,5,4)&(5,8,40)&(4,0),(6,2)&639,377\\
 (5,5,4)&(5,13,65)&(6,2)&512\\
 (5,10,8)&(5,8,40)&(14,6),(20,8)&763,639\\
 (5,10,10)&(5,8,40)&(20,8),(22,10)&833,886\\
 (8,4,8)&(5,8,40)&(8,2)&584
\end{array}
\]
Six entries already contradict $4W_\ell\le4/7+10^{-40}$.

In the other two cases, and the two where three ramifies
in $K$, take the four orthogonal integral rows
$G,H,B,J$ at $d=5$, and $G,H,B-J,J$ at $d=8$,
using letters also for character rows.
Their squared norms, second evaluations and unit entries
are in order
\[
          (9,1,1),\ (9,1,1),\ (4,2,1),\ (4,2,0).
\]
At $(5,12,60)$ and $(8,12,24)$ the two nines agree
modulo three. Indeed neither can stand alone and the
dimension field has only one place over three.
Use the frame minimization below. The $21$ frames
give minimum $99/8$, reduced to seven frames and
minimum $25/2$ on imposing $G\equiv H\bmod3$.
Thus $4W_\ell\le32/99+10^{-30}$, excluding $377$ and $512$.
For the two ramified cases use the ordinary real $U$
with $R=5/12$ and $r=-1/20,-1/16$, respectively.
The fourth and third weight vectors below give
$4W>.334,.390$, respectively, exceeding $8/25+10^{-30}$.

\paragraph{Two additional traces.}
At $F_\pm=3(5\pm\sqrt5)/2$ with $g=8$ and
$h=32,40$ the conductors are $(5,15,15)$.
The calculation at trace fifteen in
Section~\ref{sec:quartictwogenuine} gives $r=0$.
Indeed at three the two blocks each include two
dimension positions, and $G,H$ are isolated.
The sum of the $C$ labels is fixed away from three,
so its $S$ entries at $G,H$ vanish.
But in both choices the test requires $r=-1/10$.

Now suppose $g=h=8$, $(d,v,X,Y,m)=(5,5,10,4,9)$
and $(a,j,t,u)=(18,8,2,2)$. At the four triples
$(5,8,40),(5,13,65),(5,20,20),(5,35,35)$ we
exclude the possibilities
\[
          (R,r)=(5/12,-2/15),\qquad (7/12,-1/10).
\]
Use $\alpha_\ell,r_\ell$ for the two entries
$\alpha,r$ with $U_\ell$ in place of $U$.
By \eqref{eq:qboththree}, for $\ell=\pm1$ the integers
\[
       i_\ell=9\alpha_\ell,\qquad j_\ell=45r_\ell
\]
have the same parity. Moreover $|j_\ell|\le9/\sqrt2$ by projection
at five. In the first case the $j_\ell$ average
$-6$, so both are $-6$. The $i_\ell$ are even
and average three, hence their minimum is at
most two. In the second case their average is
$3/2$, so their minimum is at most one.
Since $\alpha_{3\ell}=3\alpha_\ell-2\alpha$,
some sign gives $\alpha_{3\ell}\le0$ in either
case. Both eights are isolated at three, giving
$R_{3\ell}\ge3/4$.

Use the final projection estimate below for
$U_{3\ell}$, adjoining the vertices $(0,0,\pm2)$
at five by Lemma~\ref{lem:thirdparts}.
The other two costs at $(3,1,1)$ total at most
$\sqrt2$. Indeed for the four triples respectively
the sums are
\[
 \frac2{\sqrt8}+\frac4{\sqrt{40}},\qquad
 \frac3{\sqrt{13}}+\frac3{\sqrt{65}},\qquad
 2\sqrt{\frac{10}{20}},\qquad 2\sqrt{\frac{13}{35}} .
\]
Take $B'=(1,-1/2,0)$, $\rho=-1/2$, $\theta=3/4$.
This gives $\xi=13/6$, and with $s=19/36$,
$Q=5/18$, $p=-q=4/45$,
\[
     4W_{3\ell}\ge\frac{47}{18}
        -\frac{19}{12\sqrt5}-\sqrt2-10^{-7}
                >.488>\frac{16}{33}+10^{-40}.
\]
This contradicts the bound from a rational eight.
The other value $(5/12,-1/15)$ occurs at the
first three triples and is retained below.

\paragraph{The remaining local tests.}

Three choices have $g=h=11$ with rational
characters. Here $11\nmid mv\disc K$.
As in the matching argument of
Section~\ref{sec:quarticonepair}, after
unramified splitting the four dimension
factors each require a partner at eleven
by \eqref{eq:qt5n} and Proposition~\ref{li:conductor}.
Only two are available.

All others have $g=8,t=2$.
Two choices are at conductor fifteen with
$F_\pm=3(5\pm\sqrt5)/2$, rational characters
and $h=8,72$. The first argument of
Lemma~\ref{lem:qsdyad} applies unchanged for
$72$ since $5\nmid72$ and the ratios at three
are still one on rational characters.
One choice is excluded by Lemma~\ref{lem:qsinglefive}
and four with $\delta=\pm8$ by
Lemma~\ref{lem:qsdyad} and Theorem~\ref{thm:quarticdyadpair}.

Write the two characters of unequal lengths as
$B\pm\sqrt d J/2$ for even $d$, and as
$B+(1\pm\sqrt d)J/2$ for odd $d$. For eight
choices $K$ is cyclic, $g=h=8$, $\delta=0$,
$d=v=5$ and $5\mid m$. As in
Section~\ref{sec:quarticboth}, the determinant
makes the valuation of $D$ at the prime over
five odd in the integral normalization. The
two positions of the quadratic pair must
therefore form a block by themselves since
tame inertia has order four on the dimension
ratios. Put $h_0=5^{v_5(m)}$. Thus $h_0\mid J$.
But in each case $h_0^2\nmid mX/d$ or
$h_0\nmid j$.

Of the choices left, whenever $z$ is nonintegral
at two we have $d=5,8$, two has one place in
$K$, and neither $z+1/g$ nor $z+1/h$ is
integral there. Thus the $C$'s and the eight
at $G$ have the same residue. Indeed the two
$C$'s are locally conjugate, as are $G,H$
in the case of a conjugate pair. Use integrality
of the reciprocal sum of each block. In particular
$G,H$ cannot form a separate block. For then
$1/8+1/h$ would be integral at two, requiring $h=8b$
with $b\equiv7\bmod8$. For a conjugate pair $h=8$.
For rational characters the determinant condition
above gives odd squarefree part $1$ or $5$ for $b$,
since $v\mid d$ and the cyclic case has quadratic
conductor $d$. Both alternatives are impossible.
In the conjugate case $|\delta|=8$ and we replace $\chi_G$
in the following test by the integral average
of $\chi_G,\chi_H$, still of second evaluation
two. Denote the resulting row by $A$ in either
case. Its squared length $f$ is eight for
rational characters, four for a pair.
Thus $B\equiv A\bmod2$, and for $d=5$ the
row $J$ is even. Use parity of the second
evaluation on $J/2$ at five and on $(B+A)/2$
in both cases. Explicitly, writing $e=d\bmod2$,
\[
 \begin{aligned}
        mX/d&\equiv2j\bmod8 &&(d=5),\\
        (mX+e(mX/d-2mY))/4+f
                  &\equiv a-ej+4\bmod8 .
 \end{aligned}
\]
The first test excludes nine choices and the
second another seventeen. Each remaining choice
has only one pair $(R,r)$.

\subsection{Sixteen cases with two eights}

Now $g=h=8$, $\delta=0$, $t=u=2$ throughout.
In the table $k$ denotes the middle conductor.
For $d=5$ the triples $(X,Y,v)$ in order of
increasing $X$ are $(5,1,5),(10,4,5),(18,8,1)$,
and for $d=8$ we have $(6,2,1)$. All columns
in the last two groups give bounds on $1000(4W)$,
in the indicated order of $k$.
\[
\begin{array}{ccr|rr|rr|l|l|l}
 d&X&m&a&j&R&r& k&\text{lower}&\text{upper}\\\hline
5&5&3&3&1&3/4&0&12&312&308\\
5&5&5&3&1&11/20&-1/25&13&497&485\\
5&10&8&8&4&1/2&-1/10&8,20&681,1026&167,167\\
5&10&8&20&8&1/2&-1/10&8,15,20&257,235,295&167,167,167\\
5&10&9&18&8&5/12&-1/15&8,13,20&418,554,427&400,485,400\\
5&10&10&22&10&11/20&-2/25&8,13&572,708&400,485\\
5&10&16&20&8&5/8&-1/20&15&401&400\\
5&18&80&80&36&21/40&-1/10&15&426&400\\
8&6&32&36&12&9/16&-1/16&12,16&475,316&223,223
\end{array}
\]
For the bounds from above allow an additional
$10^{-30}$. We prove both sets of bounds.

\paragraph{Four short rows.}
For $k=13$ use $C=16/33$ and for all other
fields use $C=2/5$ since $\chi_G,\chi_H$
agree modulo two. For the latter, $z+1/8$
is nonintegral and there is one dyadic place.
At $m=3,8,32$ use four integral orthogonal
rows, starting with
\[
                  A=(\chi_G+\chi_H)/2,\qquad
                  T=(\chi_G-\chi_H)/2.
\]
Use the following table for the next two
rows $L_1,L_2$. Each triple in parentheses
gives squared norm, second evaluation and
unit entry. For $A,T$ use $(4,2,1),(4,0,0)$.
\[
\begin{array}{rr|cc|cc|rr}
 m&a&L_1&L_2&&&\#&b_*\\\hline
3&3&B&J&(3,1,1)&(3,1,0)&5&13\\
8&8&B-J/2&J/2&(4,0,1)&(4,2,0)&15&24\\
8&20&B-J/2&J/2&(4,2,1)&(4,4,0)&9&24\\
32&36&B-J&B-2J&(8,6,1)&(16,-6,1)&7&18
\end{array}
\]
All simples are self-dual. Multiply each
nonunit column by its second sign, so the
evaluations become row sums. Enumerate rows
in the indicated order, keeping the seven
tail columns lexicographically sorted. For
$m=8,32$ use $B\equiv A+T\bmod2$.
This gives the counts in the table.

For each array minimize $\sum x_i^2$ in the
common kernel of the four tails with
$|x_i|\ge1$ at all seven positions. The last
column gives the least finite minimum in each
line. Indeed with $V_0$ the array of tails
put $\Pi=I-V_0^t(V_0V_0^t)^{-1}V_0$.
For each subset $I_0$ of one to three positions
with invertible principal submatrix of $\Pi$,
and each vector of signs $e$ there up to
overall sign, test
\[
          x=\Pi_{\cdot,I_0}\Pi_{I_0,I_0}^{-1}e .
\]
At a minimum take a maximal independent subset
of the active coordinate functionals on the
kernel, which has dimension three. The
minimum is the least-norm solution on this
affine space since all other inequalities are
locally strict or fixed.

Consequently $4W\le4/b_*+10^{-35}$. Indeed we
can assume $W>.04$. The argument also applies to
$W_\ell$ for the two nines above. Take $B=10^{-8}\sqrt D$
as an upper bound for the nonprincipal lengths.
As in the paragraph following Lemma~\ref{lem:q3gap},
the error is at most $3\sqrt B$ in both arguments.
The cutoffs $100\sqrt B$ and $.1\sqrt D$ work since
$100(W-.1^2)>3$ and $100^2B<.1\sqrt D$,
with the same inequalities for $W_\ell>.04$.
Thus all nonunits are large and
$d_X^2/D\ge W-10^{-40}$, or the same with $W_\ell$. Project the tail of
the dimension row, with the same signs and
divided by $\sqrt D$, by $\Pi$. The change is
less than $10^{-90}$ in norm, since the four
errors before projection have modulus at most
$1/\sqrt D$ and the inverse Gram entries have
modulus at most ten. The projected norm is
at most one, proving the claim by rescaling.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticsmallend}]
On the quadratic type of conductor $d=5,8$
let $\mathcal T$ be the triple of compressions
of $\sqrt d(S,V,U)$. These commute and their
joint spectrum lies in the convex hull of
the six vertices given up to sign by
\[
\begin{array}{c|ccc}
 d&\multicolumn{3}{c}{6v}\\\hline
5&(6,-6,-6)&(-2,2,-6)&(-3,-6,3)\\
8&(6,0,-6)&(-2,0,-6)&(0,12,0).
\end{array}
\]
Use \eqref{eq:qftvertices}, \eqref{eq:qfbvert}
or Section~\ref{sec:quarticrationalend}.
On the unit dimension mode $E$ with positive
vacuum coefficient write $w$ for the three
expectations. The cross entries against
$(C_--C_+)/\sqrt2$ are $\sqrt2d(p,q,r)$.

Put $L=(l,n,1)$, $B'=(H,J',K')$. For
$\theta>0$ take
\[
 \xi=\max_v\left\{\frac{(B'\cdot v-\rho)^2}{2\theta}
                                      -L\cdot v\right\}.
\]
By convexity the bound holds throughout the
spectrum. Apply it on $E$, keeping the projection
on the difference in the squared norm of
$(B'\cdot\mathcal T-\rho)E$. This gives
\[
 L\cdot w+\xi\ge \frac{d^2(B'\cdot(p,q,r))^2}{\theta}
                       \ge 2d B'\cdot(p,q,r)-\theta .
\]
Thus with $H_0$ the sum of the other two costs
in \eqref{eq:q3b},
\[
   4W\ge ls+nQ+R-H_0+
          \frac{2d B'\cdot(p,q,r)-\xi-\theta}{\sqrt d}
                                                 -10^{-7}.
\]
Take the maximum over the following six choices,
with every entry divided by $1000$.
\[
\begin{array}{rr|rrr|rr}
 l&n&H&J'&K'&\rho&\theta\\\hline
3000&1000&1970&-275&475&-475&840\\
2200&200&2600&600&0&-600&1400\\
1550&750&1300&150&-150&-250&750\\
2340&840&380&-120&-80&-100&120\\
6082&3082&7012&-1146&2719&-1000&2719\\
2349&768&879&246&204&-415&169
\end{array}
\]
Using the outward rounding of
Sections~\ref{sec:octthird} and~\ref{sec:quarticfour}
gives the stated lower bounds. Each exceeds
the corresponding upper bound.
\end{proof}

\section{The dyadic action at odd conductor}
\label{sec:oct85}

Keep the positive octic notation of
Section~\ref{sec:octthird}, and assume for now that
the conductor is odd. Write $A_i$ for the eight
induction positions, $e_i$ for their coordinate
vectors, and $S=S_2 S_*$ for the product of the
dyadic and odd Weyl elements. Normalize valuations
by $v_2(2)=1$ and write $k=v_2(D)\ge 1$. This
integer is the same at every dyadic place.

\begin{lemma}\label{lem:octbinary}
There is a nontrivial subgroup $H\le G$ with
\[
 U_h\equiv1\pmod2\quad(h\in H),\qquad
             \sum_{h\in H} U_h\equiv0\pmod{2^k}
\]
at every dyadic place, where $U_h=p_h/p$. The
compression of $S_2$ to the induction positions is
\[
                 (2^{-k}c_{i-j})_{i,j\in G}.
\]
Here the $c_i$ are integers, zero off $H$, all of the
same parity on $H$, and
\[
 c_i=c_{-i},\qquad \sum c_i=2^k,\qquad
       \sum c_i^2\le 4^k,\qquad
 r_\eta:=2^{-k}\sum_i\eta(i)c_i\in[-1/2,1].
\]
If $r_\eta=1$ for every character trivial on an involution
$h$, then $1+U_h\equiv0\pmod {2^k}$ at every dyadic place.
\end{lemma}

\begin{proof}
In the center, the character at $A_i$ evaluates $Y$ as
$i(d_Y)$, where $d_Y=\FPdim(FY)$. These values belong to
$K$. The dyadic diagonals fix the $e_i$, and the odd
ones act by all translations. Thus the compression
is circulant and its entries are rational by
Lemma~\ref{lem:localcolumns}, with the stated
denominator bound. The local Weyl matrix is symmetric. Use the same upper unipotent with parameter $-1$ on
both sides of the lower one with parameter $1$, in
the dyadic factor. These unipotents are symmetric
since $S^2$ commutes with $T$. The row sum is one
as $I(1)$ is fixed. Unitarity gives the squared bound.
The spectrum assertion follows from the local
compression in \eqref{li:trivial}:
on upper triangular invariants at two the compression
is $1,-1/2,0$ on the group invariants, the remaining
level-two space and its complement.

Take the geometric residue partition of the center
at two and restrict to the $A_i$. It is translation
invariant. Indeed for $g\in G$ the signed Galois
permutation gives
$g(d_Y)=\pm d_{Y'}/U_g$, and $U_g$ is itself a
forgotten dimension and a unit. The blocks are
therefore cosets of some $H$. Evaluating the
$U_j$ at $0$ and $h\in H$ shows that all translates
of $U_h$ have the same reduction. Their product is
one. Thus they reduce to one, as $|G|=8$.
By Corollary~\ref{cor:localgraph} the central block projector
commutes with $S_2$. This gives the support assertion,
and $\sum_{h\in H}e_h$ is fixed by $S_2$ by projecting
$I(1)$. Its $S$-image is its $S_*$-image, integral
at two by Theorem~\ref{thm:localintegral}. Reading
the entries at $A_i$ gives the asserted congruence
for the sum and shows $H\ne0$.
The columns $2^k S e_j$ agree modulo two on each
coset, by their entries $2^kp_j j(d_Y)$. These entries
are unramified at two. Multiply by $S_*^{-1}$,
integral there, to obtain the common parity.
Finally, a unit vector with diagonal coefficient one
for a unitary operator is fixed. Thus in the last
assertion $e_0+e_h$ is fixed by $S_2$ by Fourier
inversion, and the same integral-image argument
applies.
\end{proof}

\begin{lemma}\label{lem:octbinarycap}
In the joint estimate of Section~\ref{sec:octthird}
one can replace $J_\eta(a,b,c)$ by
\[
 \frac{1+2r_\eta}{3}L_\eta(1)+
 \frac{2-2r_\eta}{3}L_\eta(-1/2),
\]
where
\[
 L_\eta(v)=\begin{cases}
   \max_{j=1,-1/3}|j(av+\eta(2)b)+v\eta(3)c| & 3\nmid d_\eta,\\
   \max\{|av+\eta(2)b|,3|vc|/2\} & 3\mid d_\eta .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Use the Fourier source and its conjugate target
on the induction labels as in
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}, \cite[Lemma~7.5]{R7}. At two they are
upper triangular invariants. Their squared masses
on the three spaces in the preceding proof are the
same, say $s,t,1-s-t$. Indeed complex conjugation
preserves the invariant spaces of the principal
congruence subgroups. We have $s-t/2=r_\eta$.
On the first two spaces the local second rotation
compresses to one, and on the last only the second
rotation can contribute. Applying the same bound
at three as in Section~\ref{sec:octthird} gives
\[
 sL_\eta(1)+tL_\eta(-1/2)+(1-s-t)|b|.
\]
Here $L_\eta(v)\ge |vc|$ by averaging the two
values of $j$ to zero in the first case. Since $L_\eta$ is convex
and $L_\eta(0)=|b|$, replacing the remaining mass
by weights $1/3,2/3$ at $1,-1/2$ only increases the
bound.
\end{proof}

\begin{theorem}\label{thm:oct85}
The octic profile of conductor $85$ does not occur
at even norm.
\end{theorem}
\begin{proof}
In the surviving profile $K$ is the compositum
of the cyclic quartic field of conductor seventeen
and $\Q(\sqrt5)$. Write $G=\langle\sigma\rangle\times\langle\tau\rangle$,
of orders four and two, with dual generators $\xi,\chi$
of conductors seventeen and five, respectively.
We have $\xi(2)=\chi(2)=\chi(3)=-1$ and
$\xi(3)=\pm\mathrm i$. In particular the Frobenius at
two is $F=\sigma^2\tau$. Order the nontrivial modes
up to complex conjugation as
\[
        \chi,\quad\xi,\quad\xi\chi,\quad\xi^2,\quad\xi^2\chi .
\]
Set $s_j=(1+2r_j)/3\in[0,1]$ in this order.
For $(a,b,c)=(3,1,1)$ the rows $L(1),L(-1/2)$
of Lemma~\ref{lem:octbinarycap} are
\[
 \begin{pmatrix}
  5/3&\sqrt5&\sqrt{17}&3&3\\
  2&\sqrt{13/2}&1/\sqrt2&2/3&3
 \end{pmatrix}.
\]
By inversion at zero,
\begin{equation}\label{eq:cap85}
 4-10^{-9}\le
 2.915-.149s_1-.152s_2+.742s_3+.566s_4 .
\end{equation}
Indeed take the first row with weights $s_j$ and
the second with weights $1-s_j$, multiply the columns
by $1/\sqrt5,2/\sqrt{17},2/\sqrt{85},1/\sqrt{17},1/\sqrt{85}$
and sum. Add $1/7$ and round each coefficient upwards.
Here we used $8(3p_0+y_0+z_0)\le 1+1/7+10^{-9}$
by $p_0<2^{-1024}$, $|y_0|\le\sqrt{8p_0}$
and $z_0\le 1/7+2^{-450}$. For the last bound use
$z_0<d_X^2/D+56/d_X$ from the proof of
Theorem~\ref{thm:octthird} at a smallest nonunit $X$,
so $.15\sqrt D<d_X\le\sqrt{(D-1)/7}$.

\paragraph{The dyadic block.}
If $F\notin H$, the subgroup in
Lemma~\ref{lem:octbinary} lies in one of
$\langle\sigma\rangle,\langle\sigma\tau\rangle,\langle\tau\rangle$.
By support and symmetry of the row, respectively,
\[
 (s_1,s_2)=(1,s_3),\qquad (s_1,s_2)=(s_4,s_3),\qquad
 (s_1,s_2)=(s_3,1).
\]
In each case the right hand side of \eqref{eq:cap85}
is below $3.93$. Hence $F\in H$. At a fixed dyadic
place every central simple dimension $d_Y$ therefore
reduces into $\F_2$, since $d_Y$ and $F(d_Y)$
have the same reduction. The ideal $(d_Y)$ is invariant
under $G$. Indeed $g(pd_Y)/(pd_Y)=S_{A_g,Y}/S_{0,Y}$
is an algebraic integer of norm one and $g(p)/p$
is a unit as well. Consequently all the conjugates
of $d_Y$ reduce to zero or all to one. This proves
$H=G$.

\paragraph{Totally positive units.}
Take $x=x_0$ with
$x_j=-\sum_{h\in\{\pm1,\pm4\}}\zeta_{17}^{3^jh}$.
These four periods, $0\le j\le3$, are distinct
by the cyclotomic relation. Multiplication gives
\[
 xx_2=-1,\quad x^2=4-2x_1-x_2,\quad xx_1=x_1-x-1 .
\]
Hence the minimal polynomial of $x$ is
$f(X)=X^4-X^3-6X^2+X+1$. The element
\[
 u=1+2x+x(x+1)(1+\sqrt5)/2
\]
has norm $2+6x-x^3=2x_1-1$ to $\Q(x)$, of norm
$16f(1/2)=-1$ to $\Q$. Thus the sign vector of
this unit, viewed as an element of $\F_2[G]$, has
odd weight. Its fourth power is one since $G$ has
exponent four. Therefore the conjugates of $u$ give
a basis of signatures. By the unit theorem the units
modulo squares have order $2^8$, so every totally
positive unit is a square.

\paragraph{The valuation and the final two modes.}
Put $\beta=2^kp$, a unit at every dyadic place.
All $U_g=g(\beta)/\beta$ are totally positive units
congruent to one modulo two. Being squares, they are
one modulo four since two is unramified.
Thus $\beta$ is scalar modulo four. Indeed its
reduction modulo two is one, and the reduction of
$(\beta-1)/2$ is again invariant under $G$.
Write $\beta=a+4w$ with $a$ an odd integer and $w$
integral at two. The ideal of $\beta$ is invariant.
Outside the ramified primes all norm exponents
are multiples of eight, and at $5,17$ they are
multiples of four and two, respectively. Hence
\[
 1\equiv N(\beta)\equiv a^8+4a^7\Tr(w)\pmod{16}.
\]
Thus $\Tr(w)\equiv0\pmod4$ and
$2^k=2^k\Tr(p)=\Tr(\beta)\equiv8\pmod{16}$,
so $k=3$.

By Lemma~\ref{lem:localentry} all $c_i$ are odd,
since $D/8$ and $d_{A_i}=U_i$ are units at two.
If $r_3\le1/2$ or $r_4\le0$, the right hand side
of \eqref{eq:cap85} is below $3.98$. But
$1-r_4=(c_\sigma+c_{\sigma\tau})/2$ is integral,
and
\[
 8r_3=8-2(c_\sigma+c_{\sigma\tau})-2(c_{\sigma^2}+c_\tau)
\]
is divisible by four. Hence $r_3=r_4=1$. These two
modes and their conjugates are precisely the nontrivial
characters trivial on $F$. Lemma~\ref{lem:octbinary}
now gives $1+U_F\equiv0\pmod8$, contradicting
$U_F\equiv1\pmod4$.
\end{proof}
\section{A second conductor bound for trivial signed evaluations}
\label{sec:quarticsignedvariance}
Use the notation of Section~\ref{sec:quarticsignedgrid}.
\begin{proposition}\label{prop:quarticsignedvariance}
If $\beta_1=\cdots=\beta_4=1$, all three conductors
are at most $140$.
\end{proposition}
\begin{proof}
Here $s=t$. Choose $j$ by Theorem~\ref{thm:quarticsignedgrid},
so $q_j<.014t$. If $j$ generates $G$, the faithful
conductor is less than $144$ and the quadratic
conductor divides it. An odd faithful conductor
is below $36$ by $|\widehat q|\le1/\sqrt d$
and $t-2(q_0+q_j)>.236$.
Thus assume $j$ is an involution.

Order the remaining pair so that $y=q_i\le q_k=z$.
Put
\[
 x=q_0+q_j,\quad m=y+z=t-x,\quad Z=z-y,\qquad
 (a,A,B,C)=(\alpha_0,\alpha_j,\alpha_i,\alpha_k).
\]
The classes $X_g$ have all four supplementary
evaluations one. Consequently
\[
 H=x a A +m B C\ge t,\qquad
 n_j=Z(B-C)-(q_j-q_0)(A-a)\in\Z_{\ge0},
\]
since $\tau(X_0 X_j)=1-t+H$ is a positive integer
and $n_j$ is given by \eqref{eq:qsignedL}.
If $n_j=0$, then
\[
 x(a+A)+m(B+C)=2t,\qquad
 (m-x)(a+A-B-C)=n_i+n_k\ge0 .
\]
Since $a$ is strictly least, $0\le a+A-B-C<A-a$.
It follows that
\[
 4(H-t)=\frac{xm}t(a+A-B-C)^2
            -x(A-a)^2-m(B-C)^2<0,
\]
a contradiction.

Thus $Z>0$ and $T=B-C\ge1/Z$. Write
$J=p_0+p_j$. Using $x a A\le2JC$ gives
\[
 mt\le m H\le (t-J-yT)(t+J+zT).
\]
Here $mC=t-J-yT$, $mB=t-J+zT$.
Hence $yzT^2\le tx+tZT$, so
\[
       Z\ge\frac{t-x}{\sqrt{1+4t(1+x)}}.
\]
Each remaining Fourier coefficient of $q$ has
modulus at least $Z-(q_j-q_0)$, also for the
faithful characters. This exceeds
\[
 \frac{.972t}{\sqrt{1+4t(1+.028t)}}-.014t>.168 .
\]
The last expression is increasing for
$1/4\le t\le3/4$.
Use $d|\widehat q|^2\le(d,4)$ for those two
conductors, and Theorem~\ref{thm:quarticsignedgrid}
for the third.
\end{proof}
\section{Small signed pairs at involutions}
\label{sec:quarticsignedtiny}
Let $j$ be an involution. Suppose either that all
$\beta_i=1$, or that $s<t$ and $j$ fixes the signed
complementary codegrees. These alternatives cover
rational signed complementary codegrees, by
Theorem~\ref{thm:quarticsignedgrid}. Write
\[
 (q_0,q_j,q_i,q_k)=(u,v,y,z),\qquad
 (\alpha_0,\alpha_j,\alpha_i,\alpha_k)=(a,A,B,C)
\]
with $y\le z$, choosing $B>C$ in the case of equality.
Put $x=u+v$, $J=p_0+p_j$, $n=n_j$, $Z=z-y$ and
$H=x aA+(t-x)BC$, $h=H-t$.
In both cases $n=\tau(X_j)-1$ is a nonnegative integer
by simultaneous induction, and $n=Z(B-C)-(v-u)(A-a)\ge0$, giving $B>C$.
If $s=t$, $h$ is a nonnegative integer by
Section~\ref{sec:quarticsignedvariance}.
Let $d$ be the conductor at $j$.
\begin{lemma}\label{lem:qsignedtiny}
If $x\le10^{-20}$, then
\[
  .3<t<.57,\qquad d\in\{5,8,12\},\qquad
  s>.24,\quad J>.02,\quad y>.00003.
\]
In the biquadratic case $y>.001$. Also $B<19000$,
$C<1$ and if $s=t$ then $BC\ge1/3$.
\end{lemma}
\begin{proof}
With $Q$ as in Section~\ref{sec:quarticsignedfields},
Proposition~\ref{li:constant} gives
\[
 Q\ge Q_*:=\max(4t+1/t-4,\,6t^2-7t+2,\,|2t-1|).
\]
Indeed at $t\le1/2$ use $s\le t$ in the lower
bound on $L$, and above $1/2$ the last term suffices.
Put $e=10^{-9}$ and $P_d=2J-s$. By the pair estimate
and Corollary~\ref{li:dyadic},
\[
 t,Q\le\sqrt{(d,4)/d}+e,\qquad
 t+Q\le 2/\sqrt d+e .
\]
For $d\ge13$ these contradict $t+Q\ge1-t$,
using $d\ge24$ at even quadratic conductors above twelve.
At five $Q\le.448$, whereas for $t\le .3$
we have $Q\ge.533$. At eight and twelve
$.708>t+Q\ge\max(5t+1/t-4,3t-1)$ gives the stated range.
For $t+Q$ we may sharpen the upper bound to
$.895-4.472P_d^2$ at five, $.708-2.828P_d^2$ otherwise.
Comparing with $3L-1\ge6s^2-6s+2$ gives $s>.24$ and $J>.02$
by completing the square.

At each of the two other conductors $g$ use the character
of conductor $g$, with $P_g$ the modulus of the coefficient
of $p$. The remaining single term at $k$ gives
\[
 t\le\sqrt{(g,4)/g}+2(x+y),\qquad
 t+Q\le 2/\sqrt g+4(x+y)+2\sqrt{7(x+y)}.
\]
In the second bound, for even $g$, subtract
$\sqrt g P_g^2$. Indeed apply the triangle inequality
to the Fourier sum, bounding the error from the
three other terms by projection as for a pair.
In the biquadratic case one $g$ is at least $24$.
Then $y\le.001$ would give $t<.411$ and
$t+Q<.58$, impossible. In the cyclic case $g\ge15$.
If $y\le.00003$, the odd case gives $t<.26$,
and at even $g\ge16$ we have
$1-t\le t+Q<.53-4P_g^2$.
The case $d=5$ is impossible by $t<.448$.
Otherwise $|P_d|<.272$ from $t+Q\ge1/2$.
Now $P_g\ge p_j-p_0\ge(s-.272)/2-2x$, in
contradiction with $6(s-.5)^2+4P_g^2<.03$.
Finally $B<t/y<19000$ and
$(t-x)C=s-J-y(B-C)<t-x$.
If $s=t$ then $B\ge1/(z-y)>1$ and
$t\le H\le2JC+tBC\le3tBC$ by
Section~\ref{sec:quarticsignedvariance}.
\end{proof}
\section{Bounding rational signed lengths at a small pair}
\label{sec:quarticsignedlength}
Use the notation of Lemma~\ref{lem:qsignedtiny}.
Suppose that the signed complementary codegrees are
rational. Thus $s\le t$.
\begin{proposition}\label{prop:qsignedlength}
If $x\le10^{-20}$, the signed complementary codegrees in
increasing order satisfy
\[
       f_1\le9,\quad f_2\le16,\quad f_3<100,
                      \quad f_4<2000.
\]
\end{proposition}
\begin{proof}
Use the signed minus space of \cite[\S2.3]{R7}.
Write $z_0$ for the normalized sum of the four
dimension labels, $V_2=S\Theta^2S$ and
$c_i=\chi_i(z)$ for the complementary evaluations
of the signed second-indicator sum.
The projections of $Sz_0,V_2z_0$ to $z_0$ and the
four complementary labels are
\[
             (t,2/f_i),\qquad (Q,2\bar c_i/f_i),
\]
where $\bar c_i$ denotes the Galois average,
by \cite[Lemma~7.1]{R7}. Also
\[
         Q\ge 2S_0-1,\qquad S_0=t^2+4\sum_i1/f_i^2 .
\]
Indeed $Q$ is the second twist moment on $Sz_0$,
of squared mass $S_0$ on induction.

The first two bounds follow from the reciprocal sum.
If $f_3\ge100$, then
$S_0\ge t^2+2(1-t-.02)^2$. For $d\ge8$ this
gives $t+Q>.708$ over $.3<t<.57$.
At five use $t<.448$ to get $t+Q>.895$,
again impossible by Lemma~\ref{lem:qsignedtiny}.

Suppose $f_4\ge2000$. Then
$|c_4/f_4|\le\sqrt{8/f_4}<.064$.
For each distinct $f$ in the first three positions
let $m$ be its multiplicity and $k$ the sum of its
indicator evaluations. The latter is integral,
with $k\equiv mf\pmod2$. Indeed
$c_i^2\equiv f_i$ modulo two by cancellation on dual
pairs, and the group is Galois stable.
At odd $f$, $k=m$ by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.
Using the normalized sum of these $m$ labels as source
for $V_2$, project onto $z_0$ and the normalized sum
of the four complementary labels. By the induction
row sum one we obtain
\[
              16k^2+(mf-4k)^2\le4mf^2 .
\]

On the diagonal-invariant signed minus induction space let
$M$ be the compression of $I+2S+\Re V_2$, taking the
Hermitian part. We have $0\le M\le4I$ by
\eqref{li:forms} and unitarity.
Thus $\|M z_0\|^2\le4\langle Mz_0,z_0\rangle$, and
projection away from $z_0$ gives
\[
                 \sum_f\frac{(k+2m)^2}{mf^2}\le1.
\]
The sum here is over the distinct lengths among the first
three, using the corresponding $k,m$ for each.

The short check in
\rankfile{checks/quarticsignedlength.py}{\nolinkurl{checks/quarticsignedlength.py}}
uses $t_0=1-\sum_{i=1}^31/f_i$ and $Q_0=1-\sum_f k/f$,
so $t_0-1/2000\le t<t_0$, $|Q-Q_0|<.064$.
Here $f_1\le7$ by the reciprocal sum.
Use the bounds on $Q,t+Q$ of Lemma~\ref{lem:qsignedtiny},
$Q\ge2S_0-1$ and the two displayed tests on the
group sums. No triple remains.
\end{proof}
\section{A Pell factor in a quadratic signed dimension}
\label{sec:quarticsignednine}
Use the notation of Lemma~\ref{lem:qsignedtiny}.
\begin{lemma}\label{lem:qsignednine}
Suppose $x\le10^{-20}$, $q_j=q_0$ and $d=8$.
The values
\[
                 (t,s,H)=(9,7,1)/16
\]
are impossible.
\end{lemma}
\begin{proof}
Put $P=\alpha j(\alpha)$,
$\lambda=(t-x)/x$ and $\nu=\lambda P'/P$,
where a prime denotes conjugation on
$K^{\langle j\rangle}=\Q(\sqrt2)$.
These two ratios are totally positive units by
the $d$-number property of $E$ and $P$. We have
\[
 E=\frac{32}{9}(1+\lambda),\qquad
 P=\frac{1+\lambda}{9(1+\nu)} .
\]
Write $\epsilon=3+2\sqrt2$, the least totally positive
unit greater than one, and
$A_n=(\epsilon^n+\epsilon^{-n})/2\in\Z$.
The unit $\epsilon$ has order four modulo three.
Since $1+\lambda$ is divisible by nine we have
$\lambda=\epsilon^{2m}$ with $m$ positive and odd.
Then $v_2(1+\lambda)=1$ as $A_m$ is odd.
For every odd power of $\epsilon$, adding one gives
valuation $3/2$ by reduction modulo four.
Thus $\nu=\epsilon^{2n}$ also, by integrality of $P$.
Consequently
\[
            P=M\epsilon^{m-n},\qquad
            M=A_m/(9A_n)\in\Z_{>0}.
\]

For odd $n$,
$v_3(A_n)=1+v_3(n)$. Indeed $A_n\equiv\pm3\pmod9$
when $n$ is prime to six by the recurrence with
initial values $1,3$ and coefficient six, and
$A_{3n}=A_n(4A_n^2-3)$.
In particular $m=3r$ and
\[
             T=4A_r^2/3-1\equiv3\pmod8 .
\]
For every prime $\ell\mid T$, $\ell\nmid6 A_r$.
The order of $\epsilon$ at a prime over $\ell$ divides $4m$,
since $\epsilon^{2m}=-1$ there, and does not
divide $4r$ since in that case $\epsilon^{2r}=-1$,
whereas $\ell\nmid A_r$. It is therefore
divisible by $4\cdot3^{v_3(m)}$. If $\ell\mid A_n$
this forces $n$ odd and $3^{v_3(m)}\mid n$,
contrary to $9A_n\mid A_m$ by the valuation just proved.
Hence $v_\ell(M)=v_\ell(T)$.

Choose such a prime $\ell$ with odd valuation, possible
by $T\equiv3\pmod8$. Then $\ell$ ramifies in $K$.
Indeed $N_K(\alpha)=M^2$ and at an unramified
prime the valuation of this norm is divisible by
four since $\alpha$ is a $d$-number.
Thus $\ell$ divides both other conductors, as the
quadratic character of conductor eight is unramified there.
The order divisible by twelve forces $\ell\ge11$.
Among the primes up to $32$ only $11$ is possible.
Indeed this order divides $\ell-1$ if two is a square
modulo $\ell$ and $\ell+1$ otherwise. This excludes
$13$ and $23$.

Finally put $L=(t-x)(B-C)/2$. Since $(t-x)BC\le H$ we have
\[
             (s-J)^2\le L^2+tH,\qquad
             J+L\ge s-\sqrt{tH}=1/4.
\]
In the biquadratic case one remaining coefficient of
$p=1/D$ has modulus at least $J+L-2x$.
Its conductor is at most $32$ by Theorem~\ref{li:fourier}.
This is impossible since no real quadratic conductor
up to $32$ is divisible by eleven.
In the cyclic case the faithful modulus is
$\sqrt{(J-2p_0)^2+L^2}$, giving conductor at most
$64$ although it is divisible by $8\ell$.
\end{proof}
\section{Excluding equality at the small signed pair}
\label{sec:quarticsignedsame}
Use the notation of Lemma~\ref{lem:qsignedtiny}.
\begin{theorem}\label{thm:qsignedsame}
Suppose that the four signed complementary codegrees
are rational and $j$ is an involution. If
$x\le10^{-20}$, then $q_j\ne q_0$.
\end{theorem}
\begin{proof}
Suppose $q_j=q_0$, so $y=z=(t-x)/2$.
Then $F=\alpha+j(\alpha)$ and $P=\alpha j(\alpha)$
lie in the quadratic field of conductor $d$. We have
\[
 2s=x F+(t-x)F',\qquad H=x P+(t-x)P',
\]
using primes for quadratic conjugation.
Since $J>.02$ and $a<C$,
$0<F-F'<A-a$. Consequently
\begin{align*}
 4(H-s^2/t)&=x(t-x)(F-F')^2/t-x(A-a)^2-(t-x)(B-C)^2<0,\\
 H+\sum_i\beta_i j(\beta_i)/f_i&=\tau(X_0 X_j)\in\Z .
\end{align*}
In particular $s<t$, since equality would give all
$\beta_i=1$ and $H\ge t$.

\paragraph{Two unit tests.}
Put $N=\operatorname{lcm}_i f_i$ and $T=Nt$.
Write $\lambda=(t-x)/x$. This is a totally positive
quadratic unit as $E$ is a $d$-number.
The signed class $U_i$ for $i$ outside $\{0,j\}$
has the two dimension values $\lambda,\lambda^{-1}$,
each twice, and supplementary values one. Thus
\[
 T\mid 2(1+\lambda),\qquad
 t(\lambda+\lambda^{-1}-2)\in\Z.
\]
Indeed $E/N$ is integral and the second number is
$\tau((U_i-1)^2)$.
At an odd prime $p\mid\gcd(N,T)$ the dimension
and complementary rows separate modulo $p$ by $U_i$.
Hence $s,Q$ are $p$-integral by applying the dimension
projection before taking the based trace on $X_0,z$.
Also for every prime $p\mid N$, if the $\beta_i$
are integers, at least one of
\[
             \sum_{p\mid\beta_i} 1/f_i,\qquad
             \sum_{p\nmid\beta_i} 1/f_i
\]
is $p$-integral. Indeed $X_0$ separates these two
sets of characters, and its dimension values are
either all units or all nonunits since $\alpha$ is
a $d$-number. Use the reciprocal mass of the resulting
union of residue blocks.

\paragraph{Projections on the constant coefficients.}
Group the signed complementary labels by codegree $f$.
Write $m$ for the multiplicity and $k,b$ respectively
for the sums of $c_i,\beta_i$ in that group.
These are integers with $b\ge m$, $k\equiv mf\pmod2$
and $k=m$ for $f$ odd, as in
Proposition~\ref{prop:qsignedlength}. In particular
\[
 Q=1-\sum_f k/f,\qquad s=1-\sum_f b/f .
\]
Use the normalized sum $z_0$ and the unnormalized
group sums in the signed minus induction space.
Their Gram matrix is $D_0=\operatorname{diag}(1,(m)_f)$.
Write $A_0,V_0$ for the forms of $S,\Re(ST^2S)$
on these vectors, using $T$ here only for the twist.
Their first columns are
\[
 a_*=(t,(2m/f)_f)^t,\qquad v_*=(Q,(2k/f)_f)^t.
\]
Each form sends $(2,1,\ldots,1)^t$ to
$(2,(m)_f)^t$,
by the induction sums. Put
\[
 b_*=(s,(2b/f)_f)^t,\quad e=(1,(m/2)_f)^t,\qquad
 L_*=b_*b_*^t+(e-b_*)(e-b_*)^t.
\]
Here and below $t$ as a superscript denotes transpose.
We have the seven positive semidefinite forms
\begin{equation}\label{eq:qsignedseven}
 \begin{gathered}
 D_0-A_0,\qquad D_0-V_0,\qquad
 D_0+V_0\pm2A_0,\\
 D_0+A_0-2L_*,\qquad D_0+V_0-2L_*,\qquad
 D_0+A_0+V_0-3L_* .
 \end{gathered}
\end{equation}
Use unitarity and Proposition~\ref{li:constant} for the first
four. For the last three use the same sources in the
signed plus space. Their $S$-images on ordinary minus
labels are rational by the group sums and induction
formula. The first and second real twist moments give
$A_0,V_0$ by $STS=T^{-1}ST^{-1}$ and the second
rotation formula. Indeed insertions at translated
labels of twist $-1$ contribute only imaginary terms
after summing characters. The two normalized sums on
the ordinary Perron and complementary induction
labels give $b_*,e-b_*$ by simultaneous induction and
row sums. Apply the lower bounds $-1$ for the
normalized traces of $\theta$, $\theta^2$ and
$\theta+\theta^2$ off these labels, as in
Proposition~\ref{li:constant}. Projection of an individual group
onto the two normalized sums in either sector also gives
\[
 16w^2+(mf-4w)^2\le4mf^2\qquad (w=b,k).
\]

Between groups of lengths $f,g$ the entries of both
$A_0,V_0$ lie in $\gcd(f,g)^{-1}\Z$. For $S$ use
induction and symmetry. For $V_0$ apply
\cite[(2.5)]{R7}, noting that the sum of the characters
at each length is integer-valued. The second rotations
for insertion of a signed induction label have integral
trace and the opposite lifts contribute equally after
multiplication by the signed character. Indeed the
half-braiding with $\varepsilon$ is trivial by
monodromy with $J$, while the pivotal sign changes.
This cancels the extra two in the upstairs codegree.
Insertion of the $J$-translate has trace in $i\Z$.
If one length is odd then the corresponding entries
of $A_0,V_0$ agree. Pair that signed label with its
ordinary partner by Theorem~\ref{li:transfer}.
Their forgotten signed classes agree by
\eqref{li:mass}. Apply
\cite[(3.2)]{R7} at two to this pair, with a signed
target. The ordinary term on the second-rotation side
vanishes, and the group sum on the $S$-side is rational.

\paragraph{The short check.}
The exact calculation
\rankfile{checks/quarticsignedsame.py}{\nolinkurl{checks/quarticsignedsame.py}}
uses Proposition~\ref{prop:qsignedlength} and the
bounds of Lemma~\ref{lem:qsignedtiny}. It tests
$d=5,8,12$ with the bounds on $t,Q,t+Q$ rounded up to
six places. It uses also the discriminant test
of \cite[Lemma~2.3]{R7} and Proposition~\ref{li:conductor}. Outside primes
on repeated lengths the square class of $\prod f_i$
is trivial or that of $d$, the latter only for a cyclic
field. Indeed $N_K(E)$ is a square. For the two
unit tests run powers of the least totally positive
unit above one, of trace $3,6,4$ respectively.
For the first test use the prime powers of
$T/\gcd(T,2)$, returning to $1$ or reaching $-1$.
For the second use those of the denominator of $t$,
returning to trace two. The latter exponents form a
subgroup since the condition modulo $m$ is
$(\lambda-1)^2\in m\mathcal O$, equivalent to
$\lambda\equiv1$ modulo an ideal.
Check compatibility of the exponent progressions.

For $Q,t+Q$ use also Proposition~\ref{li:constant},
keeping the odd lengths in the lower bound for $L$
as they transfer to the ordinary side. The four lengths
cannot all be odd, since then all would transfer by
Theorem~\ref{li:transfer}, giving $s=t$. Use
$Q^2/t+\sum k^2/(mf)\le8$ by the norm of $z$.
The projected Gram matrix of $Sz_0,ST^2Sz_0$ is
bounded above by their Gram matrix with inner product
$t$. For the third and fourth matrices in
\eqref{eq:qsignedseven} use upper bound $4D_0$.
For the last three the upper bounds are $r(D_0-L_*)$
with $r=2,2,3$. These give quick first-column tests
by Cauchy--Schwarz. Explicitly, for such a matrix
with first column $u$, take the inner product of
columns using $D_0^{-1}$ and put $w=b_*-e/2$. Then
\[
 \|u\|^2\le r u_0,\qquad
 (r u_0-\|u\|^2)(1-2\|w\|^2)\ge2(u,w)^2.
\]
Indeed $L_*=ee^t/2+2ww^t$, and
$u u^t\le r u_0(D_0-L_*)$.

Where $b=m$ or $m=1$ at every length, use the resulting
integer evaluations, $0<H<s^2/t$, the residue tests,
and Lemma~\ref{lem:qsignednine}. Finally complete
the matrices in \eqref{eq:qsignedseven}. Take Schur
complements at $z_0$ and combine inequalities with
opposite $A_0$ coefficients to bound $V_0$, then
bound $A_0$ at fixed $V_0$. To enumerate off-diagonal
entries of $R$ between bounds $U\le R\le W$, use
\[
 (2R_{ij}-U_{ij}-W_{ij})^2
       \le(W-U)_{ii}(W-U)_{jj}
\]
by Cauchy--Schwarz, then determine the diagonal by row
sums. There are $577$ length lists with possible conductors,
$1253$ rows after the first-column tests, $239$ after
local and product tests and eleven after completion.

\paragraph{Finishing the rows.}
Here are the lengths and the group sums in increasing
order of distinct length. Only the first line has
$d=5$, all others have $d=8$.
\[
\begin{array}{c|c|c}
 (f_i)&(k)&(b)\\\hline
 (4,6,10,27)&(0,2,2,1)&(1,1,1,2)\\
 (6,6,6,36)&(4,4),(4,6)&(3,3)\\
 (6,6,9,12)&(2,1,4)&(2,1,2),(2,2,1)\\
 (6,10,10,12)&(2,4,2)&(1,3,1)\\
 (8,8,8,16)&(6,2)&(4,1),(4,2)\\
 (8,8,10,10)&(4,4)&(2,3),(2,4),(3,2)
\end{array}
\]
In the first line $(t,s,Q,H)=(241,221,232,181)/540$,
so $J>.17$ by $t+Q<.895-4.472(2J-s)^2$.
But $x aA\le2JC$ gives
$(t-x)H\le s^2-J^2$ as in
Proposition~\ref{prop:quarticsignedvariance}.

On the second and third lines split the sixes by
Galois orbits of the $c_i$. A rational evaluation
is zero or two by the group test on $k$, applied to
all sixes with that evaluation.
An irrational pair has form $a_0\pm\sqrt l$ with
$a_0,l$ integral by parity of its trace.
At the conductor $g$ of this pair the two positions contribute
$2l/9$ to the squared norm on the left of
\eqref{li:signed} with first coefficient zero.
Thus $2gl\le9(g,4)$, forcing $l=2$.
Now $a_0$ is even by the congruence modulo two.
Consequently on each line we may split off one zero,
the remaining sixes having mean two.
On the second line use the off-diagonal bound of
Proposition~\ref{prop:qsignedlength} on all groups.
Indeed the sixes alone give one in the sum of
$(k+2m)^2/(mf^2)$, and the last group contributes
positively.
On the third line use $D_0+V_0-2L_*$ with the split
groups. In the order zero, two, nine-label,
twelve-label, the three columns multiplied by $36$ are
\[
 (17,12,12,8,6)^t,\quad (8,0,24,8,24)^t,\quad
 (14,12,12,8,12)^t\ \text{or}\ (13,12,12,16,6)^t .
\]
In both cases $\|u\|^2>2u_0$ for its first column.

On the last three lines consider first a repeated length with
$b=m+1$. As each $\beta_i$ has degree one or two in
such a group, the evaluations are all one except
for a single two or the pair $(3\pm\sqrt5)/2$.
For a single two the dyadic test fails in each row.
For the pair $j$ exchanges the two, giving product
one, so $H\ge t$ except for $(8,8,8,16)$ with
$b=(4,2)$. There $H\ge t-3/16=3/8>s^2/t$.
Finally for $(8,8,10,10)$ and $b=(2,4)$ the two
ten-evaluations are $(1,3),(2,2)$ or $2\pm\sqrt l$
with $l=2,3$. Since $j$ fixes $\sqrt2$ and exchanges
the signs at $\sqrt3$, these give respectively
$H\ge3/4,19/20,11/20,11/20$, all impossible.
\end{proof}
\section{A small pair with quadratic ratio}
\label{sec:quarticsignedratio}
Retain the hypotheses and notation of Lemma~\ref{lem:qsignedtiny}.
\begin{proposition}\label{prop:qsignedratio}
Suppose $j$ fixes the signed complementary codegrees.
If $x\le10^{-100}$, then $q_j/q_0$ is one or generates $K$.
\end{proposition}
\begin{proof}
Suppose the ratio is quadratic. Since $j$ inverts
it, $K$ is biquadratic.
As $u\le v$ and $y<z$, we have
\[
     (u,v,y,z)=u(1,R,\lambda,R\lambda)
\]
with $R=z/y>1$ and $\lambda=(t-x)/x$.
These are totally positive norm-one units in the
quadratic fields fixed by $i$ and $j$, respectively,
by the $d$-number property. Denote the conductors at
$i,k$ by $b,c$. Put
\[
 V=R+R^{-1}-2,\quad L=tV,\quad S_*=sV,\quad
 P=\alpha j(\alpha),\quad P_*=H/t .
\]
Here $V$ is integral and $V<570$ by
Lemma~\ref{lem:qsignedtiny}. The class
$U_j+U_j^{-1}-2$ vanishes on the complement and
has all four dimension values $V$. Multiply it by
$1,X_0,X_0 X_j$, respectively, and take unit coefficients.
Thus $L,S_*,V H=L P_*$ are integers.

Put $b_*=(a+\lambda B)/(1+\lambda)$ and
$c_*=(A+\lambda C)/(1+\lambda)$.
The equations for $s$ and $s+n$ give
\[
 b_*=\frac{S_*+n(R-1)}L,\quad
 c_*=\frac{S_*+n(R^{-1}-1)}L,\quad
 H_*=b_*c_*=\frac{S_*^2+n(S_*-n)V}{L^2}.
\]
Thus $n<s(R-1)<S_*+1$. Also
\[
 (a-b_*)(A-c_*)=\lambda(P_*-H_*)<0
\]
by expanding both sides, using $x a A+(t-x)BC=H$.
Indeed $A>C$ by the lower bound on $J$.

Since $\alpha$ divides all its conjugates,
$\alpha\mid L(1+\lambda)b_*$. Multiply the last identity
by $L^2$ and reduce modulo $\alpha$ to see that
$\alpha\mid L^2 P_*$. This positive integer is below
$10^8$ by $H_*<571$, $L<325$,
whence $N_K(\alpha)<10^{32}$.
The trace of $R$ is at least three, so $R>2$ and
$B>(v-u)(A-a)/(z-y)>.015$. Hence $BC>10^{-5}$
since $1/570<H\le2JC+tBC$.
Now $aA<10^{37}$ and $BC-P_*=-(aA-P_*)/\lambda$.
The quadratic norm of $L(P-P_*)$ therefore has
absolute value below one. Thus $P=P_*$ is integral
rational. In particular $n>0$ since $H_*>P\ge1$.
Also $H\ge t$, so the last estimate of
Proposition~\ref{prop:quarticsignedvariance} applies
with the same proof, using $s\le t$ when bounding
$mB,mC$ from above. Thus $b,c\le140$.

The unit $G=B/a$ is fixed by $k$ and inverted
by $i,j$. Expanding $H_*$ using $aA=BC=P$ gives
\begin{equation}\label{eq:qsignedtraces}
 G+G^{-1}-2=(H_*/P-1)(\lambda+\lambda^{-1}+2).
\end{equation}
Here is the short finite check in
\rankfile{checks/quarticsignedratio.py}{\nolinkurl{checks/quarticsignedratio.py}}.
Use the biquadratic fields of
Proposition~\ref{prop:quarticsignedvariance},
$d\in\{5,8,12\}$, $1\le V<570$ with
$V(V+4)$ equal to $b$ times a square, and
$.3V<L\le.57V$, $.24V<S_*\le L$.
Use $1\le n\le S_*$ and $1\le P<H_*$ integral.
When $S_*=L$ require $t(P-1)=h$ integral.
Put $\sigma=\sqrt{V/(V+4)}$ and
\[
 T_d=t,\quad T_b=T_c=t\sigma,\quad
 P_b=(2n/V-s)\sigma,\quad P_c=P(s-P_b)/H_*-s,
 \qquad P_d=-s-P_b-P_c .
\]
These are the moduli of the signed reciprocal coefficients
and the signed values of the ordinary reciprocal
coefficients, respectively, up to $10^{-90}$.
Indeed $\sigma=(R-1)/(R+1)$ and
$B=b_*+(b_*-a)/\lambda$, $C=P/B$.
Also $\widehat y_d=-Q$ up to $10^{-48}$ by projection,
where the hat refers to the second-indicator moment.

Apply Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} in the form
\[
 g T_g^2\le(g,4),\quad g P_g^2\le(g,2),\quad
 g(2P_g^2+T_g^2)\le4,\quad
 \sqrt g T_g+g P_g^2\le2\quad(2\mid g)
\]
at $g=b,c,d$, the last test at even conductors only.
Also use the lower bound
\[
 Q_*=\max\left(|2t-1|,6s^2-6s+2-t,
 1-4(1-t)+\frac{(1-t)^2}{s(1-s)}\right)
\]
from Proposition~\ref{li:constant} and require
\[
 d Q_*^2\le(d,4),\qquad
 \sqrt d(Q_*+t)+\epsilon d P_d^2\le2,
 \qquad \epsilon=\begin{cases}2&d=5,\\1&d=8,12.\end{cases}
\]
Allow $10^{-6}$ on the right throughout, rounding
square roots down in multiples of $10^{-14}$.
This covers all errors since $P/H_*<1$ and
the displayed approximations involve only
$g\le140$ and coefficients of modulus at most two.

There are $5554$ rows. For each of $d,c$ the least
trace above two of a totally positive quadratic unit
is found by testing $T^2-4$ for the conductor times
a square. The traces for conductors $5,8,12,24,40$
are $3,6,4,10,38$, respectively. Its powers exhaust
the possibilities, by division by the largest
power below a given unit. Generate their traces modulo
$m$ from $2,T$ by $z_{r+1}=Tz_r-z_{r-1}$ until the
initial pair returns. After clearing denominators,
each row fails \eqref{eq:qsignedtraces} for some
$2\le m\le124$.
\end{proof}
\section{Integral Gram matrices at a signed pair}
\label{sec:quarticsignedgram}
Suppose the signed complementary codegrees $f_i$
are rational and that $j$ is an involution with
$q_j/q_0$ of degree four. Use the notation of
Lemma~\ref{lem:qsignedtiny}. Write $r=u/v$, $R=z/y$ and put
\[
 U=U_j,\qquad X=X_0,\quad W=X_j,\quad V=XU,
       \qquad \gamma=(s+n)/t .
\]
We use the same letters for the dimension evaluations,
so $U=(1/r,r,R,1/R)$ and $X=\alpha$.
In particular $U$ has supplementary values one,
and $jV=W/U$ on the dimension factor.
Let $D_f$ be the least common multiple of the $f_i$.
For every integral class $Y$ on the signed order,
$D_f\Tr_K(qY)$ is integral, by subtraction of the
Galois-stable complementary terms from $D_f\tau(Y)$.
Thus $D_f$ clears $s,t,H$, in particular.

\begin{lemma}\label{lem:qsignedgram}
If $x<10^{-600}$, then either
$r<10^{-60}v$ or
\begin{equation}\label{eq:qsignedexception}
                         V+W=\gamma(1+U)
\end{equation}
on the dimension factor.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:qsignedlength}
$D_f<9\cdot16\cdot100\cdot2000<3\cdot10^7$. We use the looser bound $10^{12}$ throughout.

Put $T=U+U^{-1}-2$, a class vanishing on the complement.
Write $T_0=1/r+r-2$, $T_i=R+1/R-2$,
$L_m=\tau(T^m)=xT_0^m+(t-x)T_i^m$ for $m>0$.
By the degree hypothesis $T_0\ne T_i$,
and both are positive. The integer
\[
 L_1L_3-L_2^2=x(t-x)T_0T_i(T_0-T_i)^2
\]
is at least one, so $r<10^{-100}$ since $T_i<R<19000$.
Put $\lambda=v/r$ and $\theta=r^2/v$. Then
\[
 0<tL_2-L_1^2=x(t-x)(T_0-T_i)^2<2/\theta .
\]
Since $L_1,L_2$ are integral, $\theta<2\cdot10^{12}$.

Use the projected inner product
$(Y,Z)=\Tr_K(q YZ)$ and its squared norm $N(Y)$.
The Gram matrix $G$ of any list of $l$ integral classes
has entries in $D_f^{-1}\Z$, so a positive determinant
exceeds $10^{-12l}$.
For an upper bound, if the list has
length $l$, remove any rows of the weighted evaluation
matrix until fewer than $l$ remain. The least eigenvalue
is at most the sum $E_*$ of squared row norms removed,
so $\det G\le E_*(\Tr G)^{l-1}$.

Here are the bounds needed, by substitution with
$A=\alpha_j<1/v$, $B=\alpha_i<t/y$ and $C<2$.
For $V$ use $y(BR)^2<t^2R^2/y<10^{13}$.
\[
 \begin{aligned}
 N(U)&<2\cdot10^4+\lambda, &
 N(V)&<10^{14}+\lambda+\theta,\\
 N(W)&<10^9+1/\lambda, &
 N(jV)&<10^{17}+r\theta+1/\theta.
 \end{aligned}
\]
Suppose first $\lambda<10^{-70}$.
The three vectors $1,U,V$ are independent, since
the slope of $V$ against $U$ on $0,j$ is less than
$a$, and on $i,k$ greater than $B$.
If also $\theta<10^{-70}$ then removing $0,j$ gives
$E_*<10^{-69}$, $\Tr G<10^{15}$, a contradiction.

Thus $\theta\ge10^{-70}$. Now $1,U,V,jV$ are
independent. Indeed the same slopes give independence
of the two anti-invariant parts. Also $V+jV$ is
nonconstant since $V_j=rA>.019/\lambda$ while
$V_i+V_k<4\cdot10^8$. Removing $0$ gives
\[
 E_*\le u+2\lambda+r\theta<10^{78}\sqrt v,
               \qquad \Tr G<10^{71},
\]
since $r<10^7\sqrt v$ and $\lambda=r/\theta$.
Use Hadamard on the four weighted rows instead of
the trace bound. The rows at $i,k$ each have squared
norm below $10^{18}$. Thus
$\det G<10^{78}\sqrt v\cdot10^{71}\cdot10^{36}$,
again impossible.

It remains to consider $10^{-70}\le\lambda\le10^{60}$.
For $1,U,W,V$ removing $j$ gives
$E_*<10^{141}v$ and $\Tr G<10^{71}$, forcing
exact dependence. On each pair $V+W$ is proportional
to $1+U$, while the intercept minus slope of $W$
against $U$ is respectively
\[
          a-\frac{A-a}{1/r-1},\qquad
          B+\frac{B-C}{R-1}.
\]
These are distinct. Subtracting the slope equation
from the intercept equation on each pair therefore
shows that $V+W$ is globally proportional to $1+U$.
Weighted traces give the stated factor, since
$(1,V)=(1,W)=s+n$ and $(1,U)=t$.
\end{proof}
\section{The exceptional linear relation}
\label{sec:quarticsignedexception}
Keep the hypotheses and notation of
Section~\ref{sec:quarticsignedgram}.
\begin{theorem}\label{thm:qsignedexception}
For $x<10^{-820}$ we have
\[
                        q_0<10^{-60}q_j^2.
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:qsignedgram} we need only exclude
\eqref{eq:qsignedexception}. Work on the dimension
factor. Write $H_0=K^{\langle j\rangle}$ and use
a prime for its nontrivial conjugation.
Put $P=\alpha j(\alpha)$, $g=\Tr_K(qP)$,
$L=L_1$, $\ell=L+4t$. The identity
\eqref{eq:qsignedexception} yields
\[
 \Gamma=\frac{j(\alpha)}{\alpha U},\qquad
 \alpha=\frac{\gamma(1+U^{-1})}{1+\Gamma},\qquad
 Z=U+U^{-1}+2,\qquad
 \Lambda=\frac ZP=\frac{2+\Gamma+\Gamma^{-1}}{\gamma^2}.
\]
Here $\Gamma$ is a unit since $\alpha$ is a $d$-number.
Both $U,\Gamma$ are inverted by $j$. Thus $Z,\Lambda$
are in $H_0$. Here $\Gamma_i=C/(BR)<1$.

Multiplying \eqref{eq:qsignedexception} by $U$
and taking the weighted trace on the dimension factor
gives $\tau((U-1)V)=n+\gamma L$ since $U-1$
vanishes on the complement. Thus $\gamma L$ is integral.
Also $rA=\gamma(1+r)-a$, so $v/r<1$
by $vA<J$ and $\gamma-a>s/t-C\ge(J-xC)/t$.
Consequently $1\le L<11000$, $0\le n<11000$,
$.4<\gamma<20000$, using $R,B<19000$ and
$n<(z-y)B$. Furthermore
\[
 10^{-12}<g<11000,\qquad BC>10^{-14}.
\]
Indeed $D_f g$ is integral and $g\le 2JC+tBC$,
while $B>(v-u)(A-a)/(z-y)>.03$.
Write
\[
 \eta=4/\gamma^2,\quad
 K_1=xZ,\quad W_1=xP,\quad d_1=K_1-\eta W_1,
 \qquad Y=\frac{\Gamma-1}{\Gamma+1}x(U-U^{-1})
\]
in $H_0$. The unprimed values refer to $0,j$,
so $Y'<0$. Directly
\[
 \begin{aligned}
 K_1+K_1'&=\ell, & W_1+W_1'&=g,\qquad
 d_1+d_1'=H=\ell-\eta g,\\
 Y+Y'&=C_*=-L-2n/\gamma, &
 Y^2&=d_1(K_1-4x).
 \end{aligned}
\]
For the trace of $Y$, the contribution of $0,j$ to
$\Tr_K(q\alpha)$ is
$\gamma x(r+\Gamma/r)/(1+\Gamma)$.
Both $d_1,d_1'$ are positive.
Thus $Y^2/d_1+(Y')^2/d_1'=L$, giving
\begin{equation}\label{eq:qsignedvar}
  (H Y-C_*d_1)^2=D_0 d_1 d_1',\qquad
  D_0=HL-C_*^2=4(L(s\gamma-g)-n^2)/\gamma^2\ge0 .
\end{equation}
In particular $g\le s\gamma$.

We will bound the denominators of $K_1,d_1$.
First suppose $\Lambda$ rational. Then $\Gamma$
is quadratic of norm one, so $1+\Gamma$ is a
$d$-number, since the ratio to its other conjugate
is $\Gamma$. The expression for $\alpha$ shows
that $1+U$ is a $d$-number, hence so is $x=q(1+U)$.
As $Z=\Lambda P$, $K_1=xZ$ is also a $d$-number.
Now $K_1\ge v/r>.019/(2\gamma)$ and
$K_1'\ge4(t-x)>1$. Thus the norm-one unit
$\rho=K_1/K_1'$ and its conjugate are at most
$10^{14}$. Use $K_1=\ell\rho/(1+\rho)$
and $d_1=H\rho/(1+\rho)$.

Suppose next $\Lambda$ irrational. Put
\[
 R_*=L+H-2C_*,\quad m=D_0/R_*,\quad
 b=(\ell-m)/g,\quad A_*=b-\eta=(H-m)/g .
\]
Here $H-m=(H-C_*)^2/R_*>0$.
We show that $M=\gamma^2\Lambda$ and its conjugate are
both below $10^{307}$. As $\Lambda'=Z'/P'<2\cdot10^{18}$
by $P'=BC>10^{-14}$, we can assume
$\Lambda>10^{21}>2\ell/g$. Then $\Gamma_0>1$,
using $\Gamma_0=\gamma(1+r)/a-1>.03$.
So $Y>0>Y'$ and $D_0>0$.

First, $P\ge g/t$. Otherwise
$P'-g/t=-(P-g/t)x/(t-x)$ would give a
nonzero quadratic integer of norm less than one
after clearing the denominator of $g/t$, which
is below $10^{12}$ since $D_f t,D_f g$ are integral.
It follows that $x\le t W_1/g$.
Subtract the two sides of \eqref{eq:qsignedvar}
after writing $Y=d_1+(Y-d_1)$ to get
\[
 R_*(m-d_1)
   =2(H-C_*)(Y-d_1)+H(Y-d_1)^2/d_1 .
\]
Both $|Y-d_1|$ and $(Y-d_1)^2/d_1$
are at most $|\eta W_1-4x|\le4t W_1/g$.
In particular $|m-d_1|\le12t W_1/g$.
Moreover $Y>d_1/2$ by $x/K_1\le t/(g\Lambda)$.
Consequently
\[
 Y-d_1\ge-\frac23(4t-\eta g)W_1/g,\qquad
 (\Lambda'-b)W_1'=m-d_1+A_* W_1>0.
\]
For the strict inequality, use the lower bound on
$Y-d_1$ above and
$H-C_*=2L+4t+2n/\gamma-\eta g>
\frac43(4t-\eta g)$.
Also $W_1'=g-K_1/\Lambda>g/2$ and
$|m-K_1|\le16t W_1/g=16t K_1/(g\Lambda)$, so $K_1<2m$.
Since $H-C_*>2L$, $4L<R_*<4(L+1.14)$,
we have $A_*>1/(3g)$. Thus for $z_*=\Lambda-b$,
\[
    0<D=z_*z_*'\le(12t/g+A_*)K_1/W_1'<100 A_*m/g.
\]

Put $S=z_*+z_*'$ and $\delta=z_*-z_*'$.
From $W_1=(\ell-g\Lambda')/\delta$ we get
$d_1=(z_*+A_*)(m-gz_*')/\delta$.
Equation~\eqref{eq:qsignedvar} becomes
\[
 \left(\frac{(H Y-C_*d_1)\delta}{(H-C_*)m}\right)^2
       =(S+a_1)(S-a_2),\qquad
 a_1=A_*+D/A_*,\quad a_2=m/g+gD/m.
\]
The left side is a rational square, say $w^2$,
since the two factors in the numerator both have
trace zero. Both $a_1,a_2$ are positive. Thus
\begin{equation}\label{eq:qsignedfactors}
  (2S+a_1-a_2-2w)(2S+a_1-a_2+2w)=(a_1+a_2)^2 .
\end{equation}

We give the effective bounds. Put
\[
 A_0=\gamma^2 A_*,\quad M_0=\gamma^2 m/g,\qquad
 T_*=\gamma^2 L+(s+2n)\gamma-g,\quad
 J_*=\gamma^2 L+(2s+3n)\gamma-2g .
\]
These last two are $\gamma^2 R_*/4$ and
$\gamma^2(H-C_*)/2$, respectively, so
\[
 A_0=J_*^2/(T_*g),\qquad
 M_0=\gamma^2((s\gamma-g)L-n^2)/(T_*g).
\]
Here $A_0<10^{25}$ and $M_0<s\gamma/g<10^{17}$.
Write $d_0$ for the positive denominator of $\gamma$
and put $D_2=D_f d_0^2$. Since $d_0\le L<11000$
by integrality of $\gamma L$, $D_2T_*,D_2J_*$
are integers below $10^{33}$.
Hence
\[
 B_1=D_2(D_2 T_*)(D_f g)<10^{70}
\]
clears $A_0,M_0$.
Since $M=2+\Gamma+\Gamma^{-1}$ is integral and
$\gamma^2 b=4+A_0$, $B_1\gamma^2 S$
and $B_1^2\gamma^4 D$ are integral. Consequently
\[
 B_2=B_1(B_1 A_0)(B_1 M_0)<10^{252}
\]
clears $\gamma^2 S$, $\gamma^2a_1$, $\gamma^2a_2$
and, by its square, $\gamma^2 w$.
Also $\gamma^2(a_1+a_2)<101\gamma^2 H/g<10^{27}$.
Multiply both factors in \eqref{eq:qsignedfactors}
by $\gamma^2$. Neither vanishes, so each has absolute
value below $B_2\cdot10^{54}$. This gives
the claimed bound on $M$.

Finally put $B_0=D_f(d_0\gamma)^2<10^{29}$.
It clears $\ell,H,C_*,D_0,g/\gamma^2$.
In the irrational case
$B_3=B_0\sqrt d\,(M-M')$ is a nonzero rational
integer of modulus below $10^{337}$, where $d$
is the conductor of $H_0$. It clears $K_1,d_1$ by
\[
 K_1=M(\ell-g M'/\gamma^2)/(M-M'),\qquad
 d_1=(M-4)(\ell-g M'/\gamma^2)/(M-M').
\]
In the rational case use
$B_3=B_0 N_{H_0}(1+\rho)$ with the same bound.
Here clearing means making algebraic integers.
By \eqref{eq:qsignedvar}, $B_0 B_3$ clears
$G_*=H Y-C_* d_1$ since its square after multiplication
is integral. Now
\[
 H^2(K_1-4x)=C_*^2d_1+2C_* G_*+D_0 d_1'.
\]
It follows that $4 B_3(B_0 H)^2$ clears $x$.
This integer has absolute value below $10^{404}$
since $H<12000$, whereas $0<x(t-x)<10^{-820}$,
a contradiction.
\end{proof}
\section{A lower bound at a primitive signed ratio}
\label{sec:quarticsignedpair}
Use the notation of Section~\ref{sec:quarticsignedgram}.
\begin{theorem}\label{thm:qsignedpair}
Suppose the signed complementary codegrees are rational.
For every involution $j$ with $q_j/q_0$ of degree four,
$q_0+q_j\ge10^{-820}$.
\end{theorem}
\begin{proof}
Suppose otherwise. Put $\mu=u/v^2<10^{-60}$ by
Theorem~\ref{thm:qsignedexception},
$P=\alpha j(\alpha)$, $F=\alpha+j(\alpha)$ and
\[
 g=\Tr_K(qP),\quad e=\Tr_K(q W^2),\quad
 k_*=\Tr_K(q X W^2),\qquad \delta=u A+v a-\gamma x .
\]
Here $D_f<10^{12}$ clears $g,e,k_*$, all
below $10^{10}$ by $u A^2<\mu$, $B<19000$, $C<1$
and $v A<t$. Also $B>(v-u)(A-a)/Z>.03$ and
$0<g\le2JC+tBC$ gives $BC>10^{-14}$.
Since $uA<\mu v$ and $\gamma-a>s/t-C>.03$,
we have $\delta<0$.

Thus $1,U,W,V$ are independent by the intercept
calculation of Lemma~\ref{lem:qsignedgram}.
Their weighted squared row norms on $0,j,i,k$
are bounded by $4/\mu$, $5v$, $10^{18}$, $10^{18}$,
respectively. Applying Hadamard to the evaluation
matrix gives
\[
 10^{-48}<\det G\le 20\cdot10^{36}v/\mu,
                       \qquad \mu<10^{86}v .
\]
Split the weighted traces of $W F,W P$ into
the two pairs. Since these pairs contribute $u A+v a$
and its complement to $s+n$ on $W$, we obtain
\[
 e+g-\gamma(2s+n)=(F_0-F_i)\delta,\qquad
 k_*-\gamma g=(P_0-P_i)\delta .
\]
Here $F_0-F_i>.018/v$. Thus
\[
 \rho=\frac{P_0-P_i}{F_0-F_i}\in\Q,\qquad
 \operatorname{den}(\rho)<10^{36},\qquad
 |\rho-a|<10^7 v .
\]
For the positive denominator multiply both equations
by $D_f(D_f t)$, using $\gamma<20000$.
For the error use $P_0-a F_0=-a^2$.

\paragraph{A nonzero intercept.}
We claim that the rational number $P-\rho F$ is nonzero.
Otherwise $\rho=aA/(a+A)<a$.
Set $F_*=e/(s+n-\rho t)$. The denominator in this
expression exceeds $.019$ since $s-tC=J+y(B-C)-x C$.
The first trace equation, or just $W^2=WF-P$, gives
\[
 (s+n-\rho t)(F_*-F_i)
   =(F_0-F_i)\big(u(A-a)+x(a-\rho)\big).
\]
In particular $0<F_*-F_i<10^{90}v$ by the bounds on
$\mu$ and $|a-\rho|$. The rational number $F_*$
has denominator below $10^{53}$, since $D_f$ clears
$s,t,e$. As $P$ is a $d$-number, $F_i/F_0$ is a unit.
Therefore
\[
                        Y=(F_0-F_*)F_i/F_0
\]
is cleared by that same denominator. We have
$|Y-F_*|<10^{91}v$, using $.03<F_i<20000$.
Its quadratic conjugate
$(F_i-F_*)F_0/F_i$ is negative and of absolute value
below $10^{94}$. This gives a nonzero quadratic
integer of norm less than one after clearing $Y-F_*$.

\paragraph{A constant pair product.}
Multiply $P-\rho F$ by the denominator of $\rho$.
The resulting nonzero integer is divisible by $\alpha$
since $\alpha$ divides $j(\alpha)$. Its absolute
value at $i$ is below $10^{41}$.
Consequently $N_K(\alpha)<10^{164}$, and
$a<10^{181}v$ since $A>.019/v$, $BC>10^{-14}$.
The bounds on $\rho$ give $\rho=0$.
Thus $P=aA=BC$ is a positive integer and
$v<a<10^7 v$.

\paragraph{The remaining scales.}
Put $\omega=u/v^4$. If $\omega>10^{90}$ use
$1,W,V$. They are independent since $W,V$ have the
same strict order on $0,j$ and opposite strict orders
on $i,k$. Removing $0,j$ costs less than $10^{-75}$
in squared row norms, by $u A^2<10^{86}v$ and
$u(a/r)^2<10^{14}/\omega$. The Gram trace is below
$10^{15}$, contrary to $\det G>10^{-36}$.
If $\omega<10^{-80}$ use the independent
$1,W,W^2$. Now $u A^4<\omega$ and removing the same
rows costs less than $10^{-78}$. The trace is below
$10^{18}$, again impossible.

Finally assume $10^{-80}\le\omega\le10^{90}$.
Use $1,W,W^2,V$. The Gram trace is below $10^{96}$
and removing $j$ costs less than $10v$,
giving $\det G<10^{-48}$ and forcing exact
dependence. Thus $V=b_0+b_1 W+b_2 W^2$.
The rational coefficients have common denominator
and numerators below $10^{330}$ in absolute value,
by Cramer's rule on the first three vectors
after multiplying each Gram entry by $D_f$.
At $j$ we have $W_j=a\in(v,10^7v)$ and
$V_j=r A<10^{90}v^2$. Clearing denominators
forces first $b_0$ and then $b_1$ to vanish.
This contradicts the opposite strict orders of
$W,V$ on $i,k$.
\end{proof}
\section{Small signed pairs at cyclic generators}
\label{sec:quarticsignedcycle}

In this section $G$ is cyclic of order four,
indexed from zero in cyclic order.
The signed complementary lengths need not be rational.

\begin{theorem}\label{thm:qsignedcycle}
Suppose $\beta_i=1$ on the signed complement.
If the least nonprincipal $q_i$ is attained at
a generator $j$, then
\[
                         q_0+q_j>10^{-20}.
\]
\end{theorem}

\begin{proof}
Take $j=1$. Write
\[
 (q_i)=(u,v,y,z),\qquad (\alpha_i)=(a,A,B,C),\qquad
 (p_i)=(ua,J,w,k),\qquad x=u+v,\quad r=u/v.
\]
Assume $x\le10^{-20}$. We have $s=t$, $1/4\le t<3/4$.
Put $n=\tau(X_1)-1\ge0$, and
$H=\Tr_K(q\alpha\,j(\alpha))$. As $X_0 X_1$ has
complementary values one, $H-t$ is a nonnegative
integer. We first show
\[
                 y>z,\qquad A,B,C>a,\qquad
                         A,C>B,\qquad n\ge1 .
\]
Indeed $a$ is strictly least. The identity
\[
 n=(u-v)(A-a)+(v-y)(B-a)+(y-z)(C-a)
\]
gives $y>z$ since $u\le v\le y,z$. Rewriting it as
\[
 n=(y-z)(C-B)-(v-u)(A-B)-(z-u)(B-a)
\]
or using the preceding display directly gives $C>B$.
For $A>B$ use
\[
 0\le \tau(X_3)-1=(y-v)(A-B)-(z-u)(C-B)-(v-u)(B-a).
\]
Now expand the product about $B$ to obtain
\[
 H=B(2t+n-tB)-(B-a)\big(u(A-B)+z(C-B)\big).
\]
If $n=0$ the right side is strictly less than $t$.
Also $n\le(y-z)t/z$, so
\begin{equation}\label{eq:qcgsep}
               y-z\ge(t-x)/(1+2t),\qquad z<t/3.
\end{equation}

\paragraph{The faithful mode.}
Write $d,b$ for the quadratic and faithful conductors.
Let $Y_i$ be the signed second-indicator moments on
the dimension orbit, $\sum Y_i=Q$. Thus
$Q\ge |1-2t|$ and $|Y_i|\le\sqrt{8q_i}$.
In particular $|Y_0|+|Y_1|< 5\cdot10^{-10}$.
For a faithful character the two differences give
\[
 |\widehat q_b|\ge F-3x,\quad
 F=\sqrt{(t^2+(t-2z)^2)/2},\qquad
 |\widehat Y_b|\ge Q/\sqrt2-10^{-9}.
\]
Subscripts on Fourier coefficients here specify the conductor.
At odd $b\ge15$ the separate bounds
$|\widehat q_b|,|\widehat Y_b|\le1/\sqrt b$
of Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} would give $t>.317$,
hence $F>.262$ by \eqref{eq:qcgsep}, impossible.
At even $b$ we have
\begin{equation}\label{eq:qcgbound}
          \sqrt b(|\widehat q_b|+|\widehat Y_b|)+b O_b\le2
\end{equation}
by Corollary~\ref{li:dyadic}, where $O_b$ is the projected
ordinary squared norm, at least $(w-ua)^2+(J-k)^2$.
Thus $b<40$ since $t+Q\ge1/2$. The cyclic conductor
list of Section~\ref{sec:ncquartic} leaves
$(d,b)=(8,16),(5,20)$.

\paragraph{A first calculation.}
We give the details for \rankfile{checks/quarticsignedcycle.py}{\nolinkurl{checks/quarticsignedcycle.py}}.
For brevity set $e=10^{-7}$ and use the bounds
\begin{align*}
 w^2+(J-k)^2&\le M=(2-\sqrt b(F+|1-2t|/\sqrt2))/b+e,\\
 (t-2w)^2&\le N=\begin{cases}
       (2-\sqrt8(t-2z))/8+e & d=8,\\
       1/5+e & d=5.
                         \end{cases}
\end{align*}
They follow from \eqref{eq:qcgbound} and its quadratic
analogue, using $\widehat q_d=t-2z-2v$,
$\widehat p_d=2w+2ua-t$. At five require also
$(t-2z)^2\le N$. The bounds $M,N$ hold also for
$O_b,O_d$, with the same allowances.
Use
\begin{equation}\label{eq:qcgident}
  t+n=rJ+vB+yk/z+za,\qquad
  H=B(t+n+(1-r)J)-vB^2+a(k-zB+rJ).
\end{equation}
Both are direct expansions. Here $B<t/(t-u)$ since
$A,C>B$, and $k>zB$.

Divide $t,z$ into intervals of length $.001$,
starting at $1/4,0$ respectively. Use \eqref{eq:qcgsep}
and the upper bounds just given, taking
\[
 \max(0,(t-\sqrt N)/2-e)\le w\le\sqrt M,\qquad
 \big|2k-t+w\big|,\ \big|2J-t+w\big|
                       \le\sqrt{M-w^2}+e .
\]
Before division by $z$ require
$z(t+1-J-z-e)\le yk+e$. Every retained interval
then has $z>10^{-5}$. Take
$1\le n\le yk/z+J+z-t+e$ integral.
Use both before and after subdivision of $w$
into intervals of length at most $.001$
\[
 B=w/y,\qquad t\le B(2t+n-tB),\qquad
       z(t+n-J-zB)\le yk+e,\qquad yk\le z(t+n)+e .
\]
All interval endpoints are computed in multiples
of $10^{-12}$ with outward rounding or the explicit
allowances $e$. In particular the errors $3x$ and
$10^{-9}$ in the two faithful moduli are covered
before extracting square roots. For $y$ use
$t-z-10^{-12}\le y\le t-z$.

The $6753$ intervals all have $b=16$, $H=t$
by $B(2t+n)-t<1$, and
\[
 .452\le t\le.506,\quad .064\le w\le.127,\quad
 k\ge.15,\quad J>.05,\quad B<.34 .
\]
The remaining bounds are $n=1$, $.057\le z\le.080$
or $n=2$, $.032\le z\le.050$.
Also
\[
           1-t-\sqrt{N-(t-2w)^2+e}-2\sqrt{M-w^2}>.04.
\]
If an ordinary complementary codegree has degree four,
its four reciprocals sum to $1-t$ and their nonconstant
Fourier coefficients contribute their squared moduli
to $O_d,O_b$. Thus each reciprocal exceeds $.01$ by
inversion.

\paragraph{A quadratic unit and an ordinary norm.}
The class $U_1U_3/U_2$ on the signed order has
dimension values alternating between
$\lambda=vz/(uy)$ and its inverse. This is a
totally positive unit in $\Q(\sqrt2)$. It is at
least $z/y>.06$, so if less than one it equals
$3-2\sqrt2$, by the norm equation.
Multiply by $X_1-1$, which vanishes on the
complement. The unit coefficient is
\[
       n\lambda+(\lambda^{-1}-\lambda)
                      \big(v(B-1)+z(a-1)\big).
\]
For this value of $\lambda$ it is strictly between
$-1$ and zero at $n=1$, and between zero and one
at $n=2$, by the bounds just obtained. Thus $r\le z/y$.

Compare the signed and ordinary squared norms
of the translated vacuum $U_2$, using
\cite[\S2.1]{R7}. The signed norm is at least
$y^2/u$. In the ordinary norm the dimension
contribution is
\[
     w^2/(ua)+k^2/J+(ua)^2/w+J^2/k .
\]
On a complementary orbit of degree at most two
in the codegrees, $U_2$ evaluates to one since
the involution fixes the quadratic field.
At degree four the complementary contribution
is less than $100$, by the bound on the lengths
and the reciprocal sum. This proves
\[
                            a\le B^2+e.
\]

\paragraph{A second calculation.}
Use these two improvements in \eqref{eq:qcgident}.
For clarity, if $r_*,a_*$ are upper bounds for $r,a$
and $J_*$ for $J$, impose
\[
 z(t+n-r_*J_*-za_*-e)\le yk,\qquad
 B(t+n+(1-r_*)J)-e\le t\le B(t+n+J)+a_* k+e .
\]
The right inequality uses $a<B$ to drop $rJ(a-B)$.
Update $k$ from the first equation of
\eqref{eq:qcgident}, then $J$ from $t-w-k-ua$,
and repeat the bound for $H$.
Finally use
\[
  |1-2t|\le Q\le
  \sqrt2\big(1/2-4(w^2+(J-k)^2)-F+e\big)
\]
by \eqref{eq:qcgbound}. This leaves $355$ intervals,
all with $n=2$ and
\begin{align}
  .467\le t\le.495,\quad &.034\le z\le.043,\quad
          .073<w<.086,\quad F>.431,\nonumber\\
            & Q<.066,\quad Q+2t-1<.010 .\label{eq:qcgfinal}
\end{align}

\paragraph{A bound on every signed complementary length.}
On the four complementary labels write
$c_i=1/f_i$, $b_i=\chi_i(\nu_2)/f_i$ for
the reciprocal lengths and signed second-indicator
moments. A bar denotes the Galois average. Put
$V=S\Theta^2 S$ in the sphericalization.
In the signed minus space take $Z_0$ to be
half the sum of the dimension labels. The projections
of $SZ_0,VZ_0$ onto $Z_0$ and the complementary
positions are
\[
         (t,2\bar c_i),\qquad (Q,2\bar b_i)
\]
by \cite[Lemma~7.1]{R7}. In particular
$\sum c_i=1-t$, $\sum b_i=1-Q$. We use
\begin{align}
  2(t^2+4\textstyle\sum\bar c_i^2)&\le 1+Q,
       & Q^2+4\textstyle\sum\bar b_i^2&\le1,\nonumber\\
   \textstyle\sum (2\bar b_i+4\bar c_i-1)^2
                                &\le 4(Q+2t-1). \label{eq:qcgmean}
\end{align}
The first line follows from the second twist moment
on $SZ_0$ and unitarity. For the second use
$0\preceq I+\Re V+2S\preceq4I$ on the compression to
diagonal and twist-square invariants of duality sign
one, as in \eqref{li:forms}. Here $\Re$ denotes
Hermitian part. Subtract a quarter of the full signed
minus induction sum from $Z_0$ before applying the
operator. That sum is fixed by $S,V$. The quadratic
form on the difference is $Q+2t-1$. Project its image
onto the complementary positions, where the averaged
entries are real and unchanged by taking the Hermitian
part, by symmetry.

At a mode of conductor $g=8,16$ write
\[
 \mathcal C_g^\pm=\tfrac14\sum_i
       |\widehat{c_i\pm b_i}_g|^2,
\]
using the Fourier transform on $G$ of each field
element. By Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} with coefficients
$(2,\pm1)$,
\begin{equation}\label{eq:qcgpm}
 \mathcal C_g^\pm\le 4/g-2|\widehat p_g|^2
                        -|\widehat q_g\pm \widehat Y_g|^2 .
\end{equation}
The bounds above give $|\widehat Y_{16}|<.048$,
$|\widehat Y_8|\le\sqrt2|\widehat Y_{16}|+10^{-8}<.068$.
Thus
\[
      \sqrt{\mathcal C_8^+}<.48,\qquad
      \sqrt{\mathcal C_{16}^+}<.31 .
\]
If some length has degree four, then $c_i+b_i$
runs over a full list of four translates with
repetitions allowed. Inversion gives
$4(c_i+b_i)>2-t-Q-.48-2(.31)>.33$.
Since $|b_i|\le\sqrt{8/f_i}$ we have $f_i<2000$.
But with $K$ of conductor sixteen there is no
integral $d$-number of degree four with conjugates
in $(1,2000)$, norm divisible by $\disc(K)$ and
reciprocal trace in $[.505,.533]$. Use
\cite[Lemma~2.5]{R7} and the primitive rays of
Section~\ref{sec:quarticpositive}, taking largest
conjugate at the origin. The norm is below $8\cdot2000^3$
since one length is below eight.

Each rational $f_i$ is at most $100$. Otherwise
$t^2+4(1-t-.01)^2/3>.533$ contradicts
\eqref{eq:qcgmean}. Consider a quadratic pair,
using the mean of the $b_i$ at each length in
case of repetition. Write $U,W$ for the pair
sums of the $c_i,b_i$ respectively. By
\eqref{eq:qcgmean},
\[
       t^2+(1-t)^2+(2U-1+t)^2\le .533,\qquad
                  |W+2U-1|<\sqrt{.02}.
\]
Hence $.16<U<.36$, $W+U>.498$.
The difference of the two values of $c_i+b_i$
is bounded in modulus by $.48/\sqrt2$ from
the quadratic mode. Thus both values exceed $.078$
and both lengths are below $2000$.

\paragraph{The last calculation.}
Group equal rational lengths or equal unordered
quadratic pairs, with $m$ the number of positions
in a group. Write $c,b$ for the group sums
of the reciprocals and indicator moments, and
$P,G'$ for the coefficients of $\sqrt2$ in the
two averages at an individual length. These
coefficients are zero for rational lengths.
The tests are \eqref{eq:qcgfinal} for $t,Q$,
\eqref{eq:qcgmean}, and
\[
 \sum 8m(P+G')^2\le.48^2,\qquad
 \sum 8m(P^2+(G')^2)\le
    \tfrac12-2(t-.172)^2-(t-.086)^2+10^{-7}.
\]
The latter two follow by projecting onto the
normalized difference in each quadratic group in
\eqref{eq:qcgpm} and then averaging the two signs
for the last bound.

For rational $f$ use $b=l/f$ with $|l|\le mf$,
$l\equiv mf\bmod2$, and $l=m$ for odd $f$ as in
Section~\ref{sec:quarticsignedlength}.
For a quadratic pair write $f=A_0+B_0\sqrt2$
for the larger length. The squarefree norm of its
primitive part is one or two by the $d$-number
property, as in Section~\ref{sec:quarticlowmass}.
Generate the primitive part by testing $2j^2+1$ and
$2j^2+2$ for a square with $1\le j\le2000$, then use
integral multiples with $5\le N(f)/A_0\le20$.
Write $X+Y\sqrt2$ for the sum of the $m/2$ indicator
evaluations at $f$. This is an algebraic integer
in the quadratic field by Galois symmetry. Use
\[
       X^2+2Y^2\le 4m A_0,\qquad
       (X+Y\sqrt2)^2\equiv (m/2) f\pmod 2 .
\]
Indeed at each of $f,f'$ the sum of the squares
of the absolute values of the evaluations is at
most eight times the corresponding length by
orthogonality. Cauchy--Schwarz gives
$|X\pm Y\sqrt2|^2\le4m(A_0\pm B_0\sqrt2)$.
Add the bounds and use the same parity
calculation as for rational lengths.
Now $b$ is the quadratic trace of $(X+Y\sqrt2)/f$,
and $G'$ the radical coefficient of
$2(X+Y\sqrt2)/(mf)$. The test uses the separate
bounds on $X,Y$.

There are $609$ length lists after testing $t$
and $t^2+4\sum\bar c_i^2\le.533$.
Use the individual group bounds from
\eqref{eq:qcgmean} and $\mathcal C_8^+$,
then the range of $Q$, including both lower bounds.
This gives seven choices and the joint tests
leave four before the average of the signs.
Each fails that last inequality.
\end{proof}
\section{A trace dual for the difference of two reciprocals}
\label{sec:quartictracedual}

Keep the hypotheses of Section~\ref{sec:quarticsigned}.
We no longer impose rationality on any complementary
codegree.
\begin{theorem}\label{thm:quartictracedual}
Suppose $\beta_i=1$ at each of the four signed
complementary positions. Take $j\ne0$ with $q_j$
least among the three nonprincipal reciprocals.
Then $j$ is an involution and
\[
                  x=q_0+q_j<10^{-20}.
\]
In particular the conductor at $j$ is $5,8$ or $12$.
\end{theorem}

\begin{proof}
We have $s=t$. By Theorem~\ref{thm:quarticsignedgrid}
and Proposition~\ref{prop:quarticsignedvariance},
\[
  1/4\le t<3/4,\quad q_j<.014t,\quad
                     \max d_\eta\le140.
\]
Also $E$ generates $K$. Otherwise some involution
fixes it. We can take this involution for $j$, and
the two remaining reciprocals coincide, contrary
to the positive lower bound for their difference
in Proposition~\ref{prop:quarticsignedvariance}.

\paragraph{Two moderate conjugates.}
At least two nonprincipal reciprocals exceed $10^{-5}$.
Indeed otherwise all but one of the four terms have
total mass $m\le3\cdot10^{-5}$. At every nontrivial
conductor $g$, writing $P_g=|\widehat p_g|$, we get
as in Lemma~\ref{lem:qsignedtiny}
\[
 t\le\sqrt{(g,4)/g}+2m,\qquad
 t+Q\le2/\sqrt g+4m+2\sqrt{7m}
          -{\bf1}_{2\mid g}\sqrt g P_g^2 .
\]
Here $Q$ is the signed second-indicator sum on
the dimension orbit. Take $g$ largest, so $g\ge15$.
An odd $g$ gives $t<.26$, $t+Q<.55$, contrary
to $t+Q\ge1-t$. At $g\ge20$ even we get
$t+Q<1/2$. This leaves the cyclic field of conductor
sixteen. There
\[
        1-t\le t+Q<.53-4P_{16}^2,\qquad
        1/2\le t+Q<.738-\sqrt8 P_8^2 .
\]
Thus $P_8<.291$ and at the involution $l$ we have
$p_l-p_0\ge(t-.291)/2-2q_0>.089$. But
$4P_{16}^2\ge4(p_l-p_0)^2>.03$.

\paragraph{The integral functional.}
Suppose now $x\ge10^{-20}$. Put
\[
 \delta=p-q,\qquad
 \mathcal A=\Z[\,U_g:g\in G\,]\subset K,\qquad
                           U_g=E/g(E).
\]
Thus $\mathcal A$ is the order generated by the
simultaneous units on the signed dimension factor.
It contains the inverses of the generators, by
the unit property, and is stable under $G$ since
$\sigma U_g=U_{\sigma+g}/U_\sigma$.
The class $X_0-1$ vanishes on the signed complement.
For the dimension value $Y$ of any integral class
of the signed order we therefore have
\begin{equation}\label{eq:quartictracedual}
            \Tr_K(\delta Y)\in\Z,\qquad \Tr_K\delta=0 .
\end{equation}
In particular we may take $Y$ in $\Z[\alpha]$.
With $P$ the minimal polynomial of $\alpha$ this
implies $P'(\alpha)\delta\in\Z[\alpha]$.
Indeed the polynomial
\[
     \sum_{\sigma\in G}\sigma(\delta)\,
                       P(T)/(T-\sigma\alpha)
\]
has integral coefficients by the trace conditions.
Evaluation at $\alpha$ proves the assertion.
Thus $E\mid(\alpha-1)P'(\alpha)$.
The three nonprincipal $E_i$ are bounded, in
decreasing order, by $2\cdot10^{20},10^5,10^5$
since $q_j\ge x/2$. The same bounds hold for the
corresponding $\alpha_i$ and $0<\alpha_0<1$.
Bounding the norm by the six squared differences
and the four differences from one gives
\[
        E\le N_K(E)\le(2\cdot10^{20})^7(10^5)^8
                                                  <10^{183}.
\]

For any full lattice $M\subset\mathcal A$,
the pairing $\Tr_K(\delta YZ)$ on $M$ is integral
and nonsingular, with determinant $N_K(\delta)\disc M$.
Now $|\delta_0|<1/E$, while
$\sum_{i\ne0}|\delta_i|<2t<3/2$. Consequently
\begin{equation}\label{eq:quartictracedisc}
                         \disc M>8E .
\end{equation}
This lower bound uses no information on the
index of $\mathcal A$ in the full dimension order.

\paragraph{The possible rays.}
Here and below the calculation is in
\rankfile{checks/quartictracedual.py}{\nolinkurl{checks/quartictracedual.py}}. Use
the conductor list of Section~\ref{sec:ncquartic}
with the bounds above. At an involution the
conductor $d$ satisfies $.236^2 d\le(d,4)$.
For a cyclic generator an odd faithful conductor is
at most $35$ by Proposition~\ref{prop:quarticsignedvariance}.
This gives $54$ fields, including both choices at
$(40,80,80)$.

Write $E=hW$ for $W$ primitive on a totally positive
integral $d$-number ray, using the algorithm of
\cite[\S10.5]{R7} with the four bounds just proved.
Here $h$ is a positive integer and
$t=\Tr_K(1/W)/h$. Put $r_i=q_i/t$.
At a given ray use $1/4\le t\le3/4$, $r_j\le.014$,
and the bounds for $|\widehat q|$ in
Theorem~\ref{li:fourier}. Let $y,z$ be the two remaining
$q_i$, in increasing order, and $Z=z-y$. For
an involution or generator respectively require
\[
 Z\ge\frac{t-x}{\sqrt{1+4t(1+x)}},\qquad
 Z\ge\frac{t-x}{1+2t}.
\]
In the latter case the larger term is at the
involution. These are Proposition~\ref{prop:quarticsignedvariance}
and the first argument of Theorem~\ref{thm:qsignedcycle}
through \eqref{eq:qcgsep}, which uses only the
minimality of $q_j$ among the nonprincipal positions,
not the small upper bound for $x$.
Use $y>10^{-5}$ and at the largest conductor $g$
use the preceding single-term estimate with $m=t-z$.
At the conductor $d$ for $j$ use
\[
 \max(1-t,3t-1)\le t+Q\le
          2c/\sqrt d+4x+2\sqrt{7x},
\]
where $c=1$ at an involution and $c=\sqrt2$
at a generator. This is the same estimate on
the remaining pair, using the two perpendicular
components at a generator.

For precision, enclose the $r_i$ on the $10^{-11}$
grid with error at most three steps, rounding
upper bounds outwards. Indeed for a totally positive
element the absolute values of the three nonconstant
coordinates in the radical basis are bounded by
the constant coordinate, by comparing the trace
of the square with the square of the trace.
For the cyclic radicals, evaluating the inner square
root at $5000$ times the working precision gives
error below two steps on each outer radical.
Compare by exact signs when the choice of $j$
might be ambiguous.
Obtain an interval $l\le h\le H$ from the bounds
on $t$ and use the conjugate bounds already at $l$.

Take for $M$ first the lattice generated by $1$
and all conjugates of the $U_g$, then that generated
by its pair products. For speed one may begin with
the smaller lattice generated by $1$ and four times
each nonconstant rational character-space projection
of the generators. On the faithful plane in the cyclic
case use twice the projection, by subtraction at
the involution. These lattices have full rank in the
calculation. Use \eqref{eq:quartictracedisc} with
$E$ bounded below by $l\Tr_K(W)/4$. Of $2990245$
ray iterations, $198346$ reach the determinant tests
and $1861$ pass them.

\paragraph{The three-dimensional calculation.}
Enumerate the trace-zero part $\Lambda$ of the
trace dual of the last $M$. Let $T$ be the least
positive integer with $TW\Lambda\subset\mathcal O_K$.
Since $hW\delta=\alpha-1$ is integral, it suffices
to use
\[
    \delta\in\Lambda,\qquad bW\delta\in\mathcal O_K
\]
for divisibility-maximal divisors $b$ of $T$
at most $H$. Indeed some such $b$ is divisible by
$\gcd(h,T)$. One may also omit the second condition
when the first lattice alone is small.
The two conditions are computed by row Hermite
form on the linear forms required to have integral
values, using an integral basis for the second.

Use $\Tr_K(\delta^2)<2t^2$, $-1/E<\delta_0<0$.
Take a positive integer $L_0\le l W_0$, approximate
the three radicals multiplied by $128L_0$ by
integers with errors below two as above, and call
the resulting linear form $R$.
Each coordinate of $\delta$ has modulus less than
one by the trace bound. Thus $|R(\delta)|<134$.
With $T_0$ the upper bound $\Tr_K(1/W)/l$ rounded
up to a multiple of $.001$, enumerate the ellipsoid
\[
 \Tr_K(\delta^2)+T_0^2(R(\delta)/128)^2
                                      \le3.1T_0^2 .
\]
After multiplication by $128^2\cdot10^6$ one may
round the right side down to an integer. Indeed
$2+(134/128)^2<3.096$, so the slack for every
required point exceeds $.004\cdot128^2(1000T_0)^2>1$.
Use only integral basis changes followed by completing
squares, and take the sign with $\delta_0<0$.
The calculation uses $31014$ lattices, with $81028$
nonzero points up to sign, counting repetitions.

In addition to $hW\delta\in\mathcal O_K$ require
$h\Tr_K(W\delta^2)\in\Z$ by \eqref{eq:quartictracedual}
with $Y=\alpha-1$. This gives a common multiple
condition on $h$. Keeping only multiples in $[l,H]$
leaves $1247$ choices of the ray and $\delta$,
counting each $\delta$ once per iteration.
Of these $289$ have $\Tr_K(\delta U_g)\ge0$ for
every $g$, as required by \eqref{eq:qsignedL}
at $-g$. With the scale included, $9$ give a totally
positive $\alpha=1+hW\delta$ of degree four with
strict minimum at the chosen embedding.
Require $D=E/\alpha$ integral, strictly largest there,
with norm divisible by $\Delta$ and at least $5\Delta$
by \cite[Lemmas~2.5 and~2.9]{R7}.
The two remaining possibilities have the following
values at the faithful conductor $b$.
\[
\begin{array}{c|cc}
 b & b|\widehat q_b|^2 & b|\widehat p_b|^2\\ \hline
 16&29/8&17/8\\
 20&17/8&5/8
\end{array}
\]
Both contradict $\sqrt b|\widehat q_b|+
b|\widehat p_b|^2\le2$ from Theorem~\ref{li:fourier}.
This proves the strict upper bound on $x$.
Now use Theorem~\ref{thm:qsignedcycle} and
Lemma~\ref{lem:qsignedtiny} to conclude.
\end{proof}
\section{Square classes at conductor 140}
\label{sec:oct140base}

Consider the field with generators of conductors $20,28$,
in this order. Write $G=C_4\times C_2$ and put
\[
 Y=2\cos(\pi/10),\qquad Z=\sqrt7,\qquad
 \sigma=(1,0),\qquad h=(2,1).
\]
Thus $K=\Q(Y,Z)$, $Y^4-5Y^2+5=0$, and $\sigma$
sends $Y$ to $Y^3-3Y$ and fixes $Z$. The inertia
generator $h$ at two negates both $Y,Z$. Use
$A,A_2,p$ as in Section~\ref{sec:octcyclic}.

\begin{proposition}\label{prop:oct140base}
At conductor $140$, $v_2(D)$ is an integer at least six.
Moreover $p$ lies in one of the three classes specified
below up to rational factors, powers of $Y^2$ and
squares of units.
\end{proposition}

\paragraph{Two local conditions at odd primes.}
There is a single prime above each of $2,5,7$, with
ramification index and residue degree $(2,4),(4,2),(2,4)$,
respectively. At two use the unramified cyclic quartic
$F=K^h$ of conductor $35$, in which two is inert by the
quadratic subfield. At five, $Z$ gives the unramified
quadratic extension and $Y$ has Eisenstein polynomial.
At seven, $Y$ generates the unramified quartic by
the same quadratic subfield test. The three primes
are generated by
\[
                   \rho=3-Z,\qquad Y,\qquad Z .
\]
Indeed their norms are $2^4,5^2,7^4$.
Write $k+1=\lceil v_2(D)\rceil$, $\beta=2^{k+1}p$,
and $j=2v_2(\beta)\in\{0,1\}$. By invariance of
the ideal of $p$ we have, up to a positive rational
factor odd at two,
\begin{equation}\label{eq:o140square}
        \beta=\rho^j Y^r Z^s \epsilon,\qquad
       0\le r<4,\quad 0\le s<2,
\end{equation}
where $\epsilon$ is a unit.

At $\ell=5,7$, if the valuation at the prime of $K$
is even, the unit part of $\beta$ must be nonsquare in
the residue field. We give the details. The trace form
$\Tr(pab)$ has an orthonormal basis of simple dimensions.
Over $\Q_\ell$ remove square factors of $p$, obtaining
a unit. Its square class agrees with that of the unit
part in \eqref{eq:o140square}. Indeed $Y^4/5=Y^2-1$
has residue $-1$ at five, $Z^2/7=1$, and the residue
degree $f$ is even. Take the unramified subfield
$L$ and write the local extension as
$L(\varpi)$ with $\varpi^e=\ell\delta$ for a unit
$\delta$ in $L$. For this remove a principal unit
from the $e$th power of a uniformizer divided by
$\ell$, using tameness. By another square adjustment
the weight is a unit $a$ of $L$. Pairing the powers
of $\varpi$ gives $f(e-2)/2$ hyperbolic planes and
\[
             \Tr_{L/\Q_\ell}(ea x^2),\qquad
       \ell\,\Tr_{L/\Q_\ell}(ea\delta y^2).
\]
The determinants of the two unimodular trace forms
agree modulo squares, since the whole determinant is
square. Call their common class $d$. By the Hilbert
symbol formula at odd primes the Hasse invariant is
\[
            \left(\frac{-1}{\ell}\right)^{f(f-1)/2}
                       \left(\frac{d}{\ell}\right).
\]
Indeed only the $f$ lines scaled by $\ell$ contribute,
and the terms against unscaled units cancel in pairs.
The first factor is one in both cases. The determinant
of the unweighted trace on the residue field is
nonsquare, as Frobenius cycles an even number of
embeddings and negates the determinant of the embedding
matrix. Thus $a$ has nonsquare residue by the norm
formula, as claimed.

\paragraph{The finite squareclass list.}
Use seven units $u_i$, given here by twice their
coordinates in $1,Y,Y^2,Y^3$ followed by the products
of this list by $Z$.
\[
\begin{pmatrix}
 -6&0&2&0&0&0&0&0\\
  0&2&0&-1&-1&0&0&0\\
  0&4&0&-1&-1&0&0&0\\
  6&-6&-2&2&0&0&0&0\\
  4&2&-2&0&0&0&0&0\\
  4&3&-2&-1&-2&0&1&0\\
 -6&2&2&-1&-1&0&0&0
\end{pmatrix}
\]
The checks here and below are in
\rankfile{checks/oct140base.py}{\nolinkurl{checks/oct140base.py}}.
Their characteristic polynomials are integral with
unit constant term. Together with $-1$, their images
under quadratic residue tests at split primes over
$19,199$ have binary rank eight. Hence they span
the units modulo squares by the unit theorem.

List the products with binary exponents in the order
\begin{equation}\label{eq:o140list}
                     -1,\rho,Y,Z,u_1,\ldots,u_7 .
\end{equation}
Here the remaining factor $Y^{2b}$ is understood. The
total positivity test gives sixteen products, and
the two local tests leave ten. Number the latter
$0,\ldots,9$ in lexicographic order.

\paragraph{The binary place.}
Write $\mathcal O$ for the integer ring at two and put
$\pi=1+Z$. Then $\mathcal O=\mathcal O_F[Z]$,
$\pi^2\mathcal O=2\mathcal O$. Write $\mathrm i=Z/\alpha$
in the completion, $\alpha^2=-7$, $\alpha\equiv1\bmod4$.
Use the four translates of
\[
                      f=(1-\sqrt5-2YZ)/4
\]
and append their products by $Z$. These give an integral
basis at two. Indeed $f$ has polynomial
$x^4-x^3-9x^2+9x+11$, and the trace matrix of the
four translates in $F$ has first row $(19,-1,-16,-1)$.
The multiplication table is checked directly from
the two defining equations.

On the mode $\chi_5$ of conductor five, the expectation
$r_5$ of $S_2$ is strictly negative. Otherwise
Lemma~\ref{lem:octbinarycap}, whose proof applies
separately on each odd-conductor mode, would give
numerator at most $5/3$ for
$2\widehat p+\widehat y$ there. Inversion would give
\[
       3\le\frac5{3\sqrt5}+\frac2{\sqrt7}
          +\frac2{\sqrt{28}}+\frac4{\sqrt{20}}
          +\frac2{\sqrt{140}}+10^{-10}<2.95.
\]
Thus $A_2$ has residue field $\F_2$. Indeed a larger
field contains $\F_4$, separating the two signs of
$\chi_5$ on geometric blocks. The mode would be fixed
by $S_2$ by Theorem~\ref{li:invariance}.

The compression $C$ of $S_2$ to the eight induction
labels is a symmetric circulant. The odd diagonals
act by translations modulo $h$, and the diagonal at
$-1$ supplies $h$ and commutes with $S_2$. For its
first column we have
\[
  c_{\sigma^i h^b}=\frac{a_i+(-1)^b\mathrm i b_i}{2^{k+1}},
           \qquad a_i,b_i\in\Z,\quad
           a_1=a_3,\quad b_1=b_3 .
\]
This follows from Lemma~\ref{lem:localcolumns}, as
the dyadic character has conductor dividing four.
The parity of $a_i-b_i$ is independent of $i$,
and is even for $j=1$. Indeed the columns
$2^{k+1}S e_{A_g}$ have entries $g(\beta)g(d_B)$
for the forgotten dimensions $d_B$. Modulo $\pi$
the entries agree across columns, since $A_2$
has binary residue and $g(\beta)/\beta\in A_2^\times$.
For $j=1$ the columns even agree modulo two, and
all entries are divisible by $\pi$. Multiply
by $S_*^{-1}$ as in Lemma~\ref{lem:localcolumns}.
Consequently when $j=1$ all eight numerators have
the same parity.

Write $q=2^k$. The row sum of $C$ is one, and the
expectations on the two nonconstant $h$-positive
types are
\[
       r_5=1-4a_1/q,\qquad r_{35}=(a_0-a_2)/q .
\]
By $-1/2\le r_5<0$ this forces $k\ge3$.
We next exclude $k=3,4$. Here $r_5=-1/2$ or $-1/4$.
For $r_5=-1/2$ we must have $r_{35}>1/2$ and
for $r_5=-1/4$ we must have $r_{35}=1$.
Indeed the sum at inversion for
$2\widehat p+\widehat y$ is at most
\[
   \frac{5-2r_5}{3\sqrt5}
  +\frac{2((1+2r_{35})\sqrt5+(2-2r_{35})\sqrt2)}{3\sqrt{35}}
  +\frac2{\sqrt{28}}+\frac4{\sqrt{20}}+\frac2{\sqrt{140}}
\]
by Lemma~\ref{lem:octbinarycap}.
The bounds at $(-1/2,1/2)$ and $(-1/4,7/8)$ are
below $2.9992$ and $2.995$ respectively, and
$r_{35}$ is a multiple of $1/8$.

With $\beta=u+Zv$, $u,v\in\mathcal O_F$, we use
the two implications
\begin{align}
 r_5=-1/2&\ \Longrightarrow\
       \Tr_{F/\Q_2}(\sqrt5\,u)\equiv q/2\bmod q,
                             \label{eq:o140trace}\\
 r_{35}=1&\ \Longrightarrow\ u+\sigma u\equiv0\bmod q.
                             \label{eq:o140fix}
\end{align}
For the first, the Fourier source at five lies on the
level-two summand, where the second rotation $V_2$
is the identity and $S_2$ compresses to $-1/2$.
By odd Bruhat, $\widehat y_5=2\widehat p_5$ since
$\chi_5(2)=-1$. This is a unit at two, as the odd
rotation is integral there, the source with entries
$\chi_5(g)$ agrees modulo two with the all-ones
vector on induction, and the latter vector is fixed
globally. This gives \eqref{eq:o140trace}. For the
second implication, $S_2$ fixes $(1+h)(1+\sigma)e_0$
by its Fourier support. Applying the odd Weyl operator
and taking the vacuum row shows
$(1+h)(1+\sigma)p$ is integral at two.

\paragraph{Residues and pairings.}
For each product \eqref{eq:o140list}, recover $\beta$
modulo $q$ up to an odd scalar. Replace every unit
factor at two by its fifteenth power, leaving $\rho$
unchanged. Multiply by the group generated by
$Y^{30},u_i^{30}$ modulo $q$, normalizing the first
odd coordinate to one. This suffices because
$\beta/\rho^j$ has residue one by
$U_\sigma=\sigma\beta/\beta\in A_2^\times$,
and raising to the fifteenth power is invertible on
principal units. The indicated exponents restore the
square factors, since $Z^2$ is rational and the
seven units with $-1$ have odd index. Test
\[
    \Tr(\beta)\equiv\Tr(\beta U_g U_l)
                    \equiv0\bmod 2q\qquad(g,l\in G),
\]
using $A_2^\vee=pA_2$. The resulting counts are
\[
\begin{array}{c|rrrrrrrrrr}
 q\backslash\text{class}&0&1&2&3&4&5&6&7&8&9\\\hline
 8 &64&64&64&64&64&32&12&12&12&12\\
16 & 0& 0&1024&1024&1024&1024&384&384&384&384
\end{array}
\]
For each remaining residue test
\eqref{eq:o140trace}--\eqref{eq:o140fix}. Use also
the imaginary rows $b$ with the parity already stated
and
\[
       |b_0+b_2|+2|b_1|\le q/2,\qquad |b_0-b_2|\le q/2
\]
by the local bound $1/2$ on the $h$-negative modes.
Put $\gamma=\sum_i(a_i+\mathrm i b_i)\sigma^{-i}f$.
Then $g(\gamma)/\beta\in A_2$ for every $g$. In fact
for $X\in A_2$ write $W(X)=\sum_g g(X)e_{A_g}$.
The column $CW(X)$ is integral at two by induction
and removal of the odd Weyl matrix. Pair its vacuum
entry with $f$ by trace from $F$, and use trace
duality. Translates of $f$ and the row at $h$ give
the other assertions. Hence
\[
     \Tr(\gamma U_g)\equiv
       \Tr(\gamma g(\gamma)/\beta)\equiv0\bmod 2q .
\]
The calculation leaves no choices. All trace tests
use only residues modulo $q$, since absolute traces
are even and both $\beta,\gamma$ are divisible by
$\pi^j$. For $j=1$, to divide by $\beta$ multiply
numerator and denominator by $(1-Z)/2$ first.

\paragraph{One more digit.}
For $k\ge5$, use the residues just found at modulus
sixteen, prior to the rotation tests. Define
\[
        B_{g,l}(\beta)=\frac{g(\beta)l(\beta)}{\beta}
                         -\beta,\qquad
        d_{g,l}=g^{-1}(U_l)+l^{-1}(U_g)-U_gU_l-1 .
\]
If $d_{g,l}$ is even, the trace of $B_{g,l}$ modulo
$64$ is unchanged on replacing $\beta$ by $\beta+16z$.
The linear term is $16\Tr(d_{g,l}z)$ and the higher
terms belong before tracing to $256\pi^{-j}\mathcal O$.
Discard any residue with such an even derivative and
a trace nonzero modulo $64$. Only
$256,256,1024$ residues remain in classes $2,3,4$
respectively. Their representatives up to $Y^{2b}$
and squares of units are
\[
         Yu_5,\qquad Yu_1u_4,\qquad YZ u_2u_3u_4u_5 .
\]
In particular $j=0$. This proves
Proposition~\ref{prop:oct140base}.%

\section{Bounding the valuation at conductor 140}
\label{sec:oct140sign}

\begin{proposition}\label{prop:oct140sign}
Only class $4$ of Section~\ref{sec:oct140base} can
remain, and $v_2(D)\in\{6,7,8\}$.
\end{proposition}

\begin{proof}
Continue with $k\ge5$, $q=2^k$ and
$\beta=u+Zv=2^{k+1}p$, now a unit. For local tests
normalize the first odd coordinate of $\beta$ to
one by a scalar in $\Z_2^\times$. We give the finite
steps of \rankfile{checks/oct140sign.py}{\nolinkurl{checks/oct140sign.py}}.

Write $T(x)=\Tr(x)/2$, so $T$ sums the first four
coordinates. For an involution $\tau$ write
$\beta=b+2^m d$ where $\tau b=-b$, $b$ is a unit,
and $d\in\mathcal O$. Put $R_g=g(b)/b$.
The pairings of the last section use
\[
          T(\beta)\equiv T(\beta U_g U_l)\equiv0\bmod q .
\]
The constant terms $b,bR_gR_l$ have zero trace
by the involution. The derivative of the difference
is $T(dD_{g,l})$ with
\[
          D_{g,l}=g^{-1}(R_l)+l^{-1}(R_g)-R_gR_l-1 .
\]
More precisely the part of $\beta U_g U_l$
beyond constant and linear is
\begin{equation}\label{eq:o140remainder}
  2^{2m}\frac{(g(d)-dR_g)(l(d)-dR_l)}{\beta}.
\end{equation}

\paragraph{Classes 2 and 3.}
Take $\tau=\sigma^2 h$. In each half of four
coordinates take the first two of $\beta$ for $b$.
Append their negatives in the first half, and repeat
them in the second half. For the residues at modulus
sixteen retained in Proposition~\ref{prop:oct140base},
$\beta-b\in8\mathcal O$, and there are sixteen
possibilities for $b\bmod8$ per class.

We claim $\beta-b\in 2^{k-2}\mathcal O$. Otherwise
write the difference as $2^m d$ with $3\le m<k-2$
and $d\notin2\mathcal O$. Modulo eight, we have
$T(d)=T(dD_{g,l})=0$, by \eqref{eq:o140remainder}.
Thus $d$ has the form
\[
                  (0,0,a,-a,\ 0,0,c,e)
\]
with $a,c,e$ modulo eight. Testing these derivatives
at the sixteen residues leaves no primitive solution.

Now write the difference as $2^{k-2}d$. Use the
same form of $d$ and the same tests modulo four,
allowing zero. For $g=\sigma,\sigma^2$ we have
\[
 U_g\equiv R_g+2^{k-2}E_g\bmod q,\qquad
 E_g=(g(d)-dR_g)/b.
\]
In our coordinates
\[
 R_g=(x_0,x_1,x_0,x_1,\ y_0,y_1,-y_0,-y_1)
\]
since $\tau R_g=R_g$. Put $w=(x_0-x_1)/2$. The
residue calculation gives $w$ odd for both $g$,
and $y_0$ odd only for the first of them.

Write $\mathrm i s_{20}$ for the expectation
of $C$ on the pair of conductor twenty. The vacuum
entry of $CW(R_g)$ is the element of $F$ with
coordinates
\[
   \frac{x_0+x_1}2(1,1,1,1)+
       w r_5(1,-1,1,-1)
      -\alpha s_{20}(y_0,y_1,-y_0,-y_1).
\]
The correction $2^{k-2}CW(E_g)$ has denominator
at most four, and $CW(U_g)$ is integral. Taking
the first coordinate for both $g$ gives a system
of odd determinant. Hence
\[
           R=4r_5\in\{-2,-1\},\qquad
           S=4s_{20}\in\{-2,-1,0,1,2\}.
\]
For the correction the real row $(a_i)$ modulo
four has $a_1=q(4-R)/16$, $a_2=-a_0-2a_1$.
For the imaginary row $b_0=b_2$ modulo four
since $b_0-b_2=qS/4$. Enumerate both rows with
the parity of Section~\ref{sec:oct140base}, taking
$k=5$ or $k\ge6$ for $a_1$. For $E_g=(z,t)$ in
two halves, four times the correction has coordinates
\[
               \sum_i (a_i z_{j-i}-b_i t_{j-i})
                   \pmod4
\]
where $\alpha\equiv1\bmod4$.
The first two coordinates already exclude all
choices by integrality of $CW(U_g)$ for these two $g$.

\paragraph{Class 4.}
Take $\tau=h$, $b=Zv$. Here $u$ is divisible by
four, $v\equiv(1,3,1,3)\bmod4$ and there are four
residues of $v$ modulo eight, again by the calculation
at modulus sixteen. Suppose $k\ge8$.
We claim
\[
                     u\equiv0\ \text{or}\ 16\bmod32 .
\]
If $u$ is nonzero modulo $32$, write $u=2^m d$
with $2\le m\le4$ and $d\in\mathcal O_F$ primitive.
In \eqref{eq:o140remainder} replacing $\beta$ by
$b$ gives zero trace by the involution. Thus the
trace under $T$ of the remainder is a multiple of
$2^{3m}$. It follows that
$T(d)=T(dD_{g,l})=0$ modulo sixteen.

Here is the derivative test. Lift the four residues
of $v$ to modulus $32$, retaining first coordinate
one. For each lift the forms $T(dD_{g,l})$ on
$T(d)=0$ have coefficients divisible by eight in the
first three coordinates of $d$, with the fourth
eliminated by the trace. After dividing by eight,
their kernel modulo two consists only of the scalar
residues, and the kernel modulo four has no primitive
element. These assertions use $256$ lifts and just
three variables modulo four.

Thus $d\equiv1\bmod2$. If $m\le3$ the congruences
hold modulo $32$ as well. Indeed $R_g\equiv1\bmod2$
so each numerator factor in \eqref{eq:o140remainder}
is even, and its $T$-value is a multiple of
$2^{3m+2}$ by the same involution. This contradicts
the derivative test modulo $32$, proving the claim.

Finally enumerate $U_h\bmod128$ using the indicated
representative in class $4$ and the group generated
by $h(x)/x$ for $x=Y^{30},u_i^{30}$ as in
Section~\ref{sec:oct140base}. There are $32768$
possibilities. Retain $U_h\equiv-1\bmod32$, and use
\[
           u=Zv\,\frac{(1+U_h)/2}{(1-U_h)/2}.
\]
The right side modulo $64$ needs only $v$ modulo
four. In all sixteen cases with $u\equiv0,16\bmod32$
we get $T(u)\equiv32\bmod64$, contradicting
$T(\beta)\equiv0\bmod q$. This proves the upper bound.
\end{proof}
\section{The real octic field of conductor 48}\label{sec:oct48}

\begin{theorem}\label{thm:oct48}
The field $K=\Q(\zeta_{48})^+$ does not occur in
Theorem~\ref{thm:octthird}.
\end{theorem}

In this field the order at two is bounded even before
using the rotations. We will then use the successive
squares of a rotation up to order sixteen. The last
obstruction comes from the support of an integral
column on the full center.

Write $x=2\cos(\pi/24)$, $r=x-1$. Take $\sigma,\tau$
induced by the powers $37,31$, of orders four and two,
and put $\theta=\sigma^2$, so $\theta x=-x$. List the
positions $\sigma^j\tau^k$ by $2j+k$, starting at zero.
Use $A,A_2$ as in Section~\ref{sec:octcyclic}, and use
$p,y,z,E_*$ as in Sections~\ref{sec:octthird}
and~\ref{sec:octenergy}. The verification is in
\rankfile{checks/oct48.py}{\nolinkurl{checks/oct48.py}},
\rankfile{checks/oct48.cc}{\nolinkurl{checks/oct48.cc}} and
\rankfile{checks/oct48.txt}{\nolinkurl{checks/oct48.txt}}.
The \rankfile{checks/oct48.txt}{last file} consists of rational multipliers.

\subsection{Bounding the order by two moments}

We have
\[
 x^8-8x^6+20x^4-16x^2+1=0,\qquad
 \disc K=2^{24}3^4,\qquad \mathcal O=\Z_2[r].
\]
The dyadic place is totally ramified with uniformizer
$r$ of norm $-2$. Put $h=v_2([\mathcal O:A_2])$ with
$v_2(2)=1$. The norm and conductor formulas give
\[
   v_2(D)=3+h/4,\qquad r^{2h}\mathcal O\subset A_2 .
\]
At three the ramification index is two and the residue
degree four. The ideal of $D$ is invariant under $G$.
Consequently, up to an odd rational factor,
\[
       p=2^{-k}q,\qquad q=r^j e\epsilon^2,\qquad
       j\in\{0,2,4,6\},\quad h=4(k-3)-j/2,
\]
with $\epsilon$ a global unit. For $e$ we may take
$1,e_1,e_2,e_1e_2$, where
\[
 \begin{split}
 e_1&=-4-9x+82x^2+75x^3-52x^4-46x^5+8x^6+7x^7,\\
 e_2&=(3-\sqrt3)(1+\sqrt2/2)=-1+21x^2-13x^4+2x^6 .
 \end{split}
\]
Indeed $e_2$ is totally positive and is $\sqrt3$
times a unit. The seven units in the check, together
with $-1$, have signature rank seven. Their products
include the totally positive unit $e_1$, a nonsquare
since $e_1^{40}=-1$ in the residue field at three, given by $x^4-x^2-1$ modulo three.
This gives both totally positive unit classes by the
unit theorem. The class $e=1$ is excluded by the
Hasse invariant at three. The rational trace form
has diagonal
\[
              8,16,16,16,24,12,12,12
\]
up to squares, giving invariant $-1$. Scaling is
immaterial in dimension eight with square determinant.
But $\Tr(pab)$ has the simple dimensions as an
orthonormal basis.

Here are details of the bound on $k$. Put
$U_g=gq/q\in A_2^\times$. We need
\[
        \Tr(q)\equiv\Tr(qU_gU_l)\equiv0\pmod {2^k}.
\]
Use successively the moduli $2^{3+n}$ for $0\le n\le4$.
Since $\Tr(\mathcal O)=8\Z_2$, the factor $\epsilon^2$
is needed only modulo $2^n$ up to an odd scalar. At
$n=1,2$ square all unit residues modulo two, which
suffices even modulo four. Thereafter multiply by all
$1+2^{n-1}a$ with $a$ ranging over the span of
$r,\ldots,r^7$ modulo two. At $n=4$ every survivor
has some $w=qU_gU_l$ with
\[
        v_2(\Tr(w-q))=7,\qquad
          g^{-1}w+l^{-1}w-w-q\in2\mathcal O .
\]
The first valuation persists under $q\mapsto q(1+16a)$.
The linear change of the trace is
$16\Tr(a(g^{-1}w+l^{-1}w-w-q))$ and the
higher terms are in $16^2\Tr(\mathcal O)$. Hence
$k\le7$ and $16\mathcal O\subset A_2$.

At each possible $k=3+n$ generate the order from the
$U_g$ and $r^{2h}\mathcal O$. The same residues suffice
since $2^n\mathcal O\subset r^{2h}\mathcal O$.
Enlarge by index two up to index $2^h$ in $\mathcal O$,
requiring $\Tr(qA_2)\subset 2^k\Z_2$. These steps
suffice. Indeed if $B$ is a proper intermediate order
below $A_2$, choose $v\in A_2\setminus B$ annihilated
modulo $B$ by the maximal ideal of $B$, using the
socle of $A_2/B$. Subtract the residue of $v$ to
make its valuation positive. Then $v$ preserves the
maximal ideal of $B$ by multiplication. Its powers
eventually belong to $B$. The last power outside $B$
thus gives an enlargement of index two. The check
uses row reduction over $\Z_2$ in the power basis
and gives $533$ orders.

\subsection{Integral columns of the rotations}

Let $P$ project onto $T_2=1$ on the full center. Put
\[
 w(a)=\sum_i i(a)e_{A_i},\quad
 C(a)=P S_2 w(a),\quad B(a)=P V_2 w(a),\quad
 R_m=S_2T_2^m S_2,\quad V_2=R_2 .
\]
For $a\in A_2$, these two columns are integral at two.
We use also the higher columns $P R_m w(a)$ for
$m=4,8,16$. The following form of rotation parity
will apply on all the coordinates of $P$.

Put $C_{0,0}(a)=C(a)$. For $m=2^j$, $1\le j\le4$,
write
\[
        P R_m w(a)=\sum_{0\le l<m/2}\zeta_m^l C_{j,l}(a).
\]
The coefficients are integral at two and lie
in $\Z_2[\zeta_3]$. Write $\iota$ for
conjugation there. Then
\begin{align}
 C_{j,l}(a)\equiv\frac1{2^{j-1}}\bigg(&
       \iota^j C_{0,0}(a^{2^j})\notag\\[-2pt]
  &+\sum_{t=1}^{j-1}2^{t-1}
       (-1)^{\lfloor l/2^{t-1}\rfloor}
       \iota^{j-t} C_{t,l\bmod 2^{t-1}}(a^{2^{j-t}})
                         \bigg)\pmod2 .\label{eq:o48par}
\end{align}
In particular $C_{1,0}=B$ and $B(a)\equiv C(\tau a^2)\bmod2$.

To see this, start with a genuine object. On each
insertion rescale the rotation by a compatible
$m$th root of its twist. The square is rotation on
the tensor square, grouping consecutive factors,
as in \cite[\S2]{NgCong}. Modulo two the coefficient
at $\zeta_m^l$ is the multiplicity at $\zeta_{m/2}^l$
of the square. Invert the traces of the powers of
the square. For the powers of order dividing $2^t$
coming from odd multiples of the basic rotation
on $a^{2^{j-t}}$, summing over the odd multiples
gives the sign and factor $2^{t-1}$ in
\eqref{eq:o48par}. The identity power gives the
dimension of the space. The same formulas hold
for $A_2$ by continuity.

Remove the odd Weyl matrix by $S_*^{-1}$ on the
full columns, integral at two by
Theorem~\ref{thm:localintegral}. Choose the odd part
of each twist root by inversion of $m$ on the odd
level. Bruhat gives
\[
        S_* T_*^m S_* =
        T_*^{-1/m} S_* D_*(m) T_*^{-1/m}.
\]
On $P$ the dyadic twist root is one. The remaining
diagonal $D_*(m)$ acts by $w(a)\mapsto w(\tau^j a)$,
giving the powers of $\iota$ after conjugating the
identity by $\iota^j$. Indeed the dyadic matrices
are fixed by odd Galois action, which acts on $K$
through $\tau$. Before this removal the coefficients
of the rotations are ordinary integers. After removal
they are integral in the odd cyclotomic ring locally
at two. The columns in question belong to
$\Q(\zeta_3,\zeta_m)$ for integral $a\in K$, as is
also seen directly below. The powers of $\zeta_m$
in the display are an integral basis over the
unramified part. This proves the claim on coefficients.

For the direct Galois calculation let $D_2(u)$ be
the diagonal at an odd unit $u$. As in
Lemma~\ref{lem:localcolumns}, dyadic Galois action
takes $S_2$ to $S_2D_2(u)^{-1}$ and $R_m$ to
$R_{m/u}$. If $u\equiv1\bmod m$, then on upper
unipotent invariants
\[
               P R_{m/u} P=P R_m D_2(u)^{-1}P .
\]
This follows from $R_m=D_2(-1)L(-m)$ and the
factorization in Lemma~\ref{li:projection}.
Thus the Galois change cancels that on $w(a)$.
In particular $C(a),B(a)$ for $a\in A_2\cap\Z[x]$
have entries in $\Z[\zeta_3]$, using the local
unipotents for integrality away from two.

\subsection{Five Fourier modes}

For a unit Fourier vector $E_\eta$ on induction
with entries $\eta(i)/\sqrt8$, use representatives
of the nontrivial modes modulo conjugation in
the following order. Let $\xi(\sigma)=\mathrm i$,
$\chi(\tau)=-1$, with the other generator in each
case in the kernel. The subscript of a mode will
denote its conductor.
\[
\begin{array}{c|rrrrr}
   \eta & \chi & \xi^2 & \xi^2\chi &\xi &\xi\chi\\
   d &12&8&24&16&48\\
   d_2=2^e&4&8&8&16&16\\
   f\ \text{(multiplicity)} &1&1&1&2&2
\end{array}
\]
Write $\lambda$ for the diagonal character at two.
Use the local projections $E_j$ of Lemma~\ref{li:shell}
and denote the squared masses of $E_\eta$ on
$E_e,E_{e+1}-E_e$ by $a_\eta,b_\eta$. Put
$s_\eta=a_\eta+b_\eta$. Define
\[
  X_\eta=\sqrt{d_2}\langle E_{\bar\eta}, S_2E_\eta\rangle,\qquad
  Y_\eta=\frac{\sqrt{d_2}}2
                   \langle E_{\bar\eta}, V_2E_\eta\rangle .
\]
Since $e\ge2$, the upper-invariant formulas of
Lemma~\ref{li:shell} give
\begin{equation}\label{eq:o48gram}
       \|P S_2E_\eta\|^2=a_\eta/d_2,\qquad
       \|P V_2E_\eta\|^2=4b_\eta/d_2 .
\end{equation}
Both images have inverse diagonal type, on the two
disjoint levels $E_e$ and $E_{e+1}-E_e$ respectively.
Since the level projections are real, conjugate modes
have equal masses. Hence $|X|\le a,\ |Y|\le b,\ s\le1$
by Cauchy--Schwarz on the respective levels.

Here is the resulting rational test. Put
\[
 Q_\eta(v,w)=\frac f8\sum_{g\in G}\Re\eta(g)\Tr(g(v)w),
 \qquad
 L=\sum_\eta a_\eta Q_\eta/d_2,\quad
 M=\sum_\eta4b_\eta Q_\eta/d_2 .
\]
Apart from the common constant-mode term
$\Tr(v)\Tr(w)/8$, divisible by eight, these are
the Gram forms of $C,B$. Their cross product
consists just of the constant term. Therefore
for basis rows $v,w$ of $A_2$,
\begin{equation}\label{eq:o48lattice}
 L(v,w),\quad \tfrac12 L(v,\tau w^2),\quad
 \tfrac12 M(v,w),\quad
 \tfrac14(M(v,w)+L(v^2,w^2))\ \in\Z_2 .
\end{equation}
Use $B(w)\equiv C(\tau w^2)$, also pairing
the differences with each other. The forms are
rational since the level projections are rational.

\subsection{The vacuum row and its cost}

Put $\omega=\zeta_{16},\ \rho=\zeta_3$. In the
vacuum row on induction write
\[
            8(R_m)_{0,i}=\sum_{l<m/2}\zeta_m^l i(u_l),
             \qquad u_l\in\Q(\omega).
\]
Here $i$ acts by the indicated dyadic power.
Indeed the Galois calculation shows that the row
belongs to $\Q(\omega)^8$ and is equivariant
under the powers fixing $\zeta_m$. The displayed
expansion follows by the decomposition of
$\Q(\omega)\otimes_\Q\Q(\zeta_m)$ over the embeddings
of $\Q(\zeta_m)$. Use one coefficient also for $S_2$.
The coefficient at $\omega^0$ in $u_l$ equals
$\delta_{l0}$, since the sum of the induction labels
is fixed by the modular group. For an input $v$
the coefficient at $\zeta_m^l$ on the vacuum is
\[
             \Tr_{\Q(\omega,\rho)/\Q(\rho)}(v u_l)/8 .
\]
In this formula $r=-1-\omega^5-\rho(\omega^3+\omega^5)$.
The normalized trace is a perfect integral pairing
at two on the power basis of $\omega$. The powers of
$r$ also give a basis there after adjoining $\rho$,
by total ramification. Thus $16u_l$ is integral by
$16\mathcal O\subset A_2$, with no odd denominators
by local integrality.

For $u=\sum_{j=0}^7 t_j\omega^j$ form the five
coordinates
\[
 \begin{split}
   m(u)=2\big(&t_4,\ t_2-t_6,\ t_2+t_6,\\
              &t_1-t_7+\mathrm i(t_3-t_5),\
               t_1+t_7+\mathrm i(t_3+t_5)\big).
 \end{split}
\]
For a tuple $b$ put
\[
        \phi(b)=(\mathrm i b_1,b_2,\mathrm i b_3,
             \omega^{-1} b_4,-\omega^{-1}\overline{b_5}).
\]
Indeed the $\eta$ coordinate of $\phi(m(u))$ is
$\sqrt{d_2}\sum_i\eta(i)i(u)/8$ by substitution.
Consequently $X,Y$ are obtained this way from
the rows of $S_2,V_2/2$. For general $R_m$, the
corresponding normalized vacuum coefficient of
$R_{m/t}$ on $E_\eta$ for odd $t$ is
\begin{equation}\label{eq:o48vac}
          \lambda(t)^{-1}\sum_l
             \zeta_m^{tl}\phi(m(u_l))_\eta .
\end{equation}
The normalization is $\sqrt{8d_2}$ on the vacuum
entry. For $m\mid8$ this is the normalized matrix
coefficient into the inverse type, since diagonal
conjugation uses a square, one modulo $m$.

We now record a refinement of the spectral test in
Section~\ref{sec:octthird}. On each mode split
$X=\sum u_i,\ Y=\sum v_i$ into amplitudes by the
odd local spectra, so that $\sum |u_i|\le a$,
$\sum |v_i|\le b$. To see these bounds, insert
the simultaneous spectral projections for the
odd compressions between the two vectors of
inverse types. These projections commute with
the dyadic action. Cauchy--Schwarz on the two
corresponding level spaces gives the bounds
by \eqref{eq:o48gram}.

For $d=8,16$, $\sqrt d\,(\widehat p,\widehat z)$
is the sum of the $u_i$ times the respective vertices
\[
      e'(j,k\eta(3)),\qquad
      (j,k)=(1,1),(-1/3,1),(0,-1/2),\qquad
      e'=1,-1/5 .
\]
Here $\eta(3)=-1,-\mathrm i$ respectively.
For $\sqrt d\,\widehat y$ use the $v_i$ times
$2e'j$. These are endpoint lists, with convex
combinations allowed, by \eqref{li:trivial}.
For $3\mid d$ the first vertices can be taken as
\[
       (\pm\mathrm i,0),\qquad
       (0,\pm3\mathrm i\lambda(3)/2),
\]
and the second as $\pm2\mathrm i$. Indeed at
three the Weyl compression on the odd quadratic
type is skew Hermitian. The skew part of the two
third rotations uses its complementary levels,
as in Section~\ref{sec:octthird}. This also
explains the simultaneous projections used above.

For $s\ge|X|+|Y|$ the following table gives upper
bounds on $-\sqrt d\,\Re(\widehat p+\widehat y/2)$.
\[
\begin{array}{c|l}
 d & F_d(s,X,Y)\\\hline
 12,24 & s\\
 8 &(2s-X-Y)/3\\
 16 &(2\sqrt{s^2-(|\Im X|+|\Im Y|)^2}-\Re(X+Y))/3\\
 48 &\sqrt{s^2-(|\Re X|+|\Re Y|)^2}.
\end{array}
\]
At $8,16$ subtract $1/3$ from the real first
multipliers of $u_i,v_i$ in this sum. The residual
multipliers have modulus at most $2/3$. Bound the
sum of the absolute real parts of the amplitudes by
the triangle inequality on the pairs of absolute
real and imaginary parts. At $48$ interchange real
and imaginary parts. The same calculation separately
gives the tests
\begin{align}
  1-10^{-9}&\le\sum_d\frac f{\sqrt d}
                      F_d(a_d,X_d,0),\notag\\
  1-10^{-9}&\le\sum_d\frac{2f}{\sqrt d}
                      F_d(b_d,0,Y_d) .\label{eq:o48separate}
\end{align}
Use inversion at zero and the smallness of $p_0,y_0$.
Likewise put
\[
        \delta=\sum_d f F_d(1,X_d,Y_d)/\sqrt d-3/2+10^{-9}.
\]
Then $\delta\ge0$ and at every mode
\begin{equation}\label{eq:o48gap}
  1-s_d\le\min\left(1-|X_d|-|Y_d|,
        \frac{\delta\sqrt d}{f\kappa_d}\right),\qquad
  \kappa_d=\begin{cases}2/3&d=8,16,\\1&\text{otherwise}.\end{cases}
\end{equation}
Indeed $F_d$ increases with slope at least $\kappa_d$.

\subsection{From the fourth rotation to three patterns}

For $R_4$ write $N,M$ for the tuples $m(u_0),m(u_1)$.
With mode subscripts as above one has
\[
 \begin{array}{ll}
        |N_{12}|\le2(1-s_{12}),&
        M_{12}=2(a_{12}-b_{12}),\\
        |N_d|^2+|M_d|^2\le d_2(1-s_d)^2 & (d\ne12).
 \end{array}
\]
At $12$ the $E_2$ and $E_3-E_2$ contributions to
the real part are $-a_{12},b_{12}$ by the average
over odd multiples of four. At the other modes $e>2$, so only $E_{e+2}-E_{e+1}$
contributes by Lemma~\ref{li:shell}. Apply
\eqref{eq:o48vac} with both signs and average
the two squared bounds.

All tuples $m(u_l)$ at $S_2,V_2/2,R_4$ have real and
imaginary coordinates in $\frac1{16}\Z$. Use the
normalized trace pairing on the rows of $A_2$
for integrality and \eqref{eq:o48par}. This is
a triangular congruence calculation on seven
coordinates. Namely, after fixing the constant
term of $u_l$, multiply the seven unknowns by
$16$ and clear denominators. Reduce the trace
rows over $\Z_2$ and solve backwards in the
bounded intervals. For each pair $X,Y$ use
\eqref{eq:o48gap} in the fourth rotation bounds,
with
\[
        4|X_{12}|-2\le M_{12}\le 2-4|Y_{12}|.
\]
It suffices to take the minimum squared moduli
for $N,M$ separately at each mode in the second
line of the bounds. Of the $377868$ pairs counted across all orders,
$113715$ satisfy the fourth rotation test.
They give $27$ patterns of the form
\[
       4(X_8,Y_8,\omega X_{16},\omega Y_{16}),
\]
where the last two coordinates are Gaussian integers.
The check uses upper bounds rounded outwards in
millionths, in particular bracketing the cosine
and sine of $\pi/8$ between consecutive millionths.

We describe the rational certificates on these
patterns. In \eqref{eq:octdual} take the seven
positions in the order above and set $G'=h+t$.
Write $L_\eta,M_\eta$ for the linear
multipliers $a_\eta,b_\eta$ there.
To incorporate the additional constraints take
complex multipliers $\alpha,\beta$ at $8,16$,
real at eight. Add
$\Re(\alpha X+\beta Y)$ inside the parentheses
at these modes, and replace the corresponding
subtracted quantity, including multiplicity, by
$\max(R,T)$ where
\[
 \begin{split}
 R&=\max_{e',j,k}\left|
       \frac{f e'}{\sqrt d}(j L_\eta+k G'\eta(3))-\alpha\right|,\\
 T&=\max_{e',j}\left|
       \frac{2f e'}{\sqrt d}j M_\eta-\beta\right| .
 \end{split}
\]
This substitution follows by applying the vertex lists
to $u_i,v_i$. For the other modes the two costs
are $f\max(|L_\eta|,3|G'|/2)/\sqrt d$ and
$2f|M_\eta|/\sqrt d$. If the two masses are
bounded by $c_d,1-c_d$, respectively, we may
use $c_d R+(1-c_d)T$ on any of the modes.

In the \rankfile{checks/oct48.txt}{data file} each pattern has a tag and
each linear bound uses nine entries, in the order
\[
   x,y,h,\ \alpha_8,\beta_8,\
       \Re\alpha_{16},\Re\beta_{16},
       -\Im\alpha_{16},-\Im\beta_{16}.
\]
For $16$ patterns (tag zero) use zero objective
to get a positive lower bound. For the remaining
$11$ use $t=1$ and zero lists to get a lower
bound $l>.09$ for $z_0-2^{-440}$. The next row
records $l$ and two lists $m_i,M_i$. Two linear
bounds per position give
$m_i p_i\le y_i\le M_i p_i$. A final linear
bound yields
\[
        E_*\le\sum_{i\ne0}
               ((m_i+M_i)y_i-m_iM_i p_i)<2.6 ,
\]
excluding mixed signs by \eqref{eq:octmixed}.
For eight of the patterns (tag one) use the
additional row $t,r_1,\ldots,r_7$ and the last
nine multipliers to give
\[
 E_*+t z_0\ge \sum_{i\ne0}(2r_i y_i-r_i^2p_i)+t z_0
        >\max\{B(l)+tl,1+t/7\}+.001 .
\]
Here $B(l)$ denotes the function in
\eqref{eq:octpure}. Convexity excludes equal signs
as in Section~\ref{sec:octenergy}. All bounds use rational arithmetic
with outward square root bounds.

The three remaining patterns (tag two) have
\begin{equation}\label{eq:o48late}
 (X_8,Y_8)=(-1/2,-1/2),(0,-1),(-1/2,0),
       \qquad \omega X_{16}=(-1-\mathrm i)/2,\quad
                      Y_{16}=0 .
\end{equation}
Tag three denotes the same test with prescribed
mass bounds.

\subsection{The odd coefficients at eight and sixteen}

For the orders in \eqref{eq:o48late},
\eqref{eq:o48lattice} implies
\[
               4a_d,\ 4b_d\in\Z\qquad (d=16,48).
\]
More precisely, the check multiplies the ten-variable
rows by $64$ and reduces their span modulo $2^{15}$.
It contains $2^{14}$ times every coordinate vector
and $256$ times each of the four indicated coordinate
vectors. These inclusions hold over $\Z_2$ by
successive lifting, proving the assertion since the
masses are dyadic by averaging over the local group
on the kernel of reduction modulo two.

Bound $F_{48}(1,X,Y)$ by one in
\eqref{eq:o48gap}. Then $\delta<.065$ for the
first two possibilities and $\delta<.006$ for
the third. It follows that
\[
        (s_{12},s_8,s_{24},s_{16},s_{48})
                 >(.765,.80,.67,.80,.765)
\]
coordinatewise, with all entries $>.968$ in the
third possibility. In particular
$s_{16}=s_{48}=1$. Thus
$a_{16}=3/4$ or $1$ and $a_{48}\in\frac14\Z$.
All fourth and eighth coefficients on these two
modes vanish. For eight use the same support
argument as for four, now at level $e+3$.

For $R_8$ let $A',C'$ denote the tuples at powers
one and three. Write $\delta_d=a_d-b_d$. The
necessary conditions used are
\[
 \begin{split}
 |A'_{12}|+|C'_{12}|&\le2(1-s_{12}),\\
 A'_8-C'_8=4\delta_8,\qquad
       &|A'_8+C'_8|\le4(1-s_8),\\
 A'_{24}+C'_{24}=4\delta_{24},\qquad
       &|A'_{24}-C'_{24}|\le4(1-s_{24}).
 \end{split}
\]
For $d=8,24$, both $A'_d$ and the signed $C'_d$
occurring in the equality belong to
$[4|X_d|-2,2-4|Y_d|]$.
To verify these statements, use \eqref{eq:o48vac}
with $t$ running over the odd residues modulo eight.
For the three real modes only lower frequencies
through level six contribute, by averaging over
$t\equiv1\bmod8$. On $E_3,E_4-E_3$ the lower
unipotent gives $1,-1$, respectively. At level
five it gives $\pm\mathrm i^t$, and at level six
primitive eighth roots to the power $t$. At $12$
the character is $\mathrm i^{t-1}$, so only
the last of these frequencies contributes to
odd indices. At $8,24$ use respectively
\[
         \lambda(t)=\frac{\zeta_8^t-\zeta_8^{3t}}{\sqrt2},
         \qquad
         \lambda(t)=\frac{\zeta_8^t+\zeta_8^{3t}}
                             {\mathrm i\sqrt2}.
\]
The first two levels thus give $2\delta_d$ in
each signed coefficient. The error terms from
level five are opposite, with modulus at most
$2(1-s_d)$, proving also the intervals.

Finally let $J_l$ denote the tuple at an odd index
of $R_{16}$ and put $u=2\delta_{16}$,
$v=2\delta_{48}$. The primitive coordinates are
\[
\begin{array}{c|rrrr}
       l&1&3&5&7\\\hline
 (J_l)_{16}&u&\mathrm i u&-\mathrm i u&-u\\
 (J_l)_{48}&v&\mathrm i v&\mathrm i v&v .
\end{array}
\]
Indeed $R_{16/t}$ on a primitive mode acts by
$\lambda(-1)$ at level four and its negative
at level five in the upper fixed compression.
Consequently its normalized vacuum coefficient
is $4\lambda(-1)\delta_d$. Now invert
\eqref{eq:o48vac}.

On the real modes the coordinate of $J_l$ at
eight vanishes, and those at $12,24$ have
moduli bounded respectively by $10/16,14/16$.
For this calculation observe that the compression
commutes with $D_2(-1),D_2(9)$, by the congruence
of their squares to one modulo sixteen.
This separates the real modes from the others.
Eight can couple only to itself and the constant
vector, which is fixed. The modes $12,24$ may
couple to each other. Conjugation by $D_2(3)$
changes $t$ to $9t$, so the odd coefficients in
\eqref{eq:o48vac} come only from the cross
terms. On $E_4$ the operator is $D_2(-1)$.
The cross term on its complement has modulus
at most $\sqrt{(1-s_{12})(1-s_{24})}$. Multiplying
by $\sqrt{d_2}$ gives the stated bounds.

Use \eqref{eq:o48par} on the odd indices of these
rotations. Only the earlier odd indices, together
with $C,B$, are needed. Set aside the tuples
with $a_{16}=a_{48}=1$ before applying the separate
estimates to the others. For \eqref{eq:o48separate}
take upper bounds for the
first masses in the order of our five modes,
\[
 c=\left(\tfrac12+M_{12}/4,\ \tfrac12+(A'_8-C'_8)/8,\
     \tfrac12+(A'_{24}+C'_{24})/8,\
                 (2+u)/4,(2+v)/4\right),
\]
and $1-c$ for the second. We may omit the loss
from real parts at $48$. The retained tuples split as follows.
\[
 \begin{array}{r|l}
 22058 & a_{16}=a_{48}=1\\
 524 & a_{16}=a_{48}=3/4,\quad
                    \text{the inclusions of \eqref{eq:o48ord} hold}\\
 8 & (X_8,Y_8)=(-1/2,-1/2),\quad c=(1,1/2,5/8,1,0).
 \end{array}
\]
The last line is excluded by the spectral test
with these mass bounds (tag three).

\subsection{A fixed second column}

Suppose first that $a_{16}=a_{48}=1$. The global
second column $y$ is fixed by $\theta$, since the
two primitive components vanish. Put $r'=y/p\in A$.
As $\theta r'=r'/U_\theta$, we have
$n=r'\theta r'\in A\cap K^\theta$. Write
$w_i=p_i+p_{\theta i}$. Then
\[
      n_0=(8-E_*)/p_\theta,\qquad
      n_i=y_i^2/(p_i p_{\theta i})\le E_*/w_i
                         \quad(i\notin\{0,\theta\}).
\]
By inversion and $|\widehat p_d|\le1/\sqrt d$,
\[
       w_0=2p_0-\tfrac12\Re(\widehat p_{16}+\widehat p_{48})
              <.198 .
\]
Each other $w_i$ is $(1+\widehat p_d)/2-w_0$
for one of the three real modes, hence $>.125$.
Since $E_*<2.6$, we get $n_0>27$ and all other
conjugates $<21$. Thus $n$ generates $K^\theta$.
They are all less than $2^{11}$ by
$p_\theta>1/196$, so $\disc\Z[n]<2^{132}$.

But for $j=0,\ldots,3$,
\[
       \Tr_{K^\theta/\Q}(2yn^j)=
                    \Tr_{K/\Q}(p r'n^j)\in\Z .
\]
The trace dual of $\Z[n]$ gives
$|N_{K^\theta/\Q}(y)|\ge 1/(16\disc\Z[n])$,
contradicting $|y_0|<2^{-510}$ and
$|y_i|\le1$.

\subsection{Four coordinates off induction}

It remains to treat $a_{16}=a_{48}=3/4$ with
the inclusions checked in the second line. Write
$t=x+\sigma x+\tau x+\sigma\tau x$. These inclusions
are
\begin{equation}\label{eq:o48ord}
  4g(x),\quad 4\sqrt2,\quad4\sqrt3,\quad8\sqrt6,
       \quad c=4\sqrt6+2t\ \in A_2\qquad(g\in G).
\end{equation}
Put $R=D_2(5)^{-1}$, a signed permutation. Then
$R C(a)=C(\sigma a)$ and $R B(a)=B(\sigma a)$
by inverse diagonal type. Complex conjugation on
these columns replaces $a$ by $\tau a$, by the
Galois calculation above.

Set
\[
        W=B(4x),\qquad U=C(4x),\qquad J=C(8\sqrt6).
\]
The column $W$ has entries in $\Z[\zeta_3]$ and
belongs to $E_5-E_4$ on the primitive types, so
$P S_2 W=0$. The same holds for its conjugate
and their $R$-translates. Also $R^2$ acts as
minus one on $U,W$ and their conjugates.

We first prove the congruences
\begin{equation}\label{eq:o48support}
 W\equiv J\equiv U+\bar U+R(U+\bar U),\qquad
          \Re W+R\Re W\equiv0\pmod2 .
\end{equation}
Indeed $(4x)^2=32+8\sqrt2+8\sqrt6$ and $2c$
gives the second expression for $J$ modulo two.
For the last congruence use $P R_4 w(4x)=0$.
This holds on the full projection $P$, since
the input is on $E_5$ and the factorization of
$U(2)L(-4)$ gives the diagonal at $-7$ acting
by $-1$, with lower parameter unchanged modulo
$32$. Here $U(2)$ denotes the upper unipotent.
As $(4x)^4\in4A_2$, the two coefficients in
\eqref{eq:o48par} at four give
$B(\tau((4x)^2))\equiv0\bmod4$. Also
$B(4\sqrt2)$ is even by second parity. We
conclude that $B(4\sqrt6)$ is even, extending
$B$ linearly. Finally
\[
        c^2=112+8\sqrt2+32(x-\tau x)\in2A_2,
\]
so $B(c)$ is even. Subtract $B(4\sqrt6)$
to obtain \eqref{eq:o48support}.

Since $J$ is purely imaginary in $\Z[\zeta_3]$,
the congruence gives $W=b+\sqrt{-3}\,d$ with
$b,d$ integral real vectors. We have four
mutually orthogonal vectors
\[
                   b,\ Rb,\ d,\ Rd
\]
of squared norm four. Indeed on the primitive
part \eqref{eq:o48gram} for $B$ is $1/16$
times the ordinary trace form. For $x,\tau x$
the trace matrix has diagonal $16$ and off-diagonal
$-8$, and their $\sigma$-translates are orthogonal
to them. This gives the assertion by taking real
and imaginary parts.

The operator $P S_2$ kills all four vectors.
It cannot kill a coordinate vector, since $P$
commutes with $S_*$ and the vacuum entry of
$S=S_*S_2$ is nonzero in every column.
Thus neither $b$ nor $d$ can have just one
entry of modulus two. Each has four entries
$\pm1$. Now the support of $b$ is $R$-invariant
by \eqref{eq:o48support}. That of $d$ is likewise
invariant since $b+d\equiv J$ and $RJ=-J$.
Suppose these supports differ, and
take a coordinate of one support outside the other.
There $J$ is odd. On the four coordinates in that
support the signed permutation $R$ has either two
two-cycles of negative sign product or one four-cycle
of positive sign product, since its square negates
a vector nonzero on all four. The two-cycle case
would force $J$ to vanish there as $R^2J=J$.
In the four-cycle case the $-1$ eigenspace of
$R^2$ there has dimension two. It is spanned by
the supported vector and its $R$-translate. But
$U,\bar U$ and their translates are orthogonal
to this space by the disjoint levels in
\eqref{eq:o48gram}, and belong to the $-1$
eigenspace of $R^2$. They vanish on the four
coordinates, again contradicting
\eqref{eq:o48support}.

Consequently the two supports agree. Our four
orthogonal vectors span the full coordinate
space on that common support, so $P S_2$ kills
each of its coordinate vectors, a contradiction.
This proves Theorem~\ref{thm:oct48}.

\subsection{A consequence for arbitrary octic fields}
\begin{lemma}\label{lem:octrootfour}
Let $d=2m$ be squarefree with $m$ odd. Suppose
$\sqrt d\in K$ belongs to $A_2$ in the full octic
case. For the quadratic character $\eta$ of
$\sqrt d$ we have
\[
          \widehat p_\eta=\widehat y_\eta=
                             \widehat z_\eta=0.
\]
More precisely $S_2$ sends the Fourier vector of
$\eta$ to positions where $T_2$ has order $32$.
\end{lemma}
\begin{proof}
Use $P$ for projection onto $T_2=1$ and set
$R_n=S_2T_2^n S_2$. Write $m^*=(-1)^{(m-1)/2}m$
and let $W$ have entries $\eta(g)\sqrt{d/m^*}$
on induction, zero elsewhere. Thus $W$ is the
induction input of $\sqrt d$ divided by
$\sqrt{m^*}$, which is an unramified unit at
two. The vector $W$ is of diagonal type $\eta$,
whose dyadic part $\lambda$ has conductor eight.

The entries of $P R_4 W$ belong to $\Z[\mathrm i]$.
Indeed the matrices at two are integral away
from two. On upper unipotent invariants, dyadic
Galois conjugation by $a\equiv1\bmod4$ gives
\[
        P R_{4/a} P=P R_4 D_2(a)^{-1}P ,
\]
by the factorization in Lemma~\ref{li:projection}. The factor $\lambda(a)$
thus cancels the Galois effect on $W$, while
odd Galois action fixes $R_4$ and $W$.

For integrality at two, apply the fourth rotation
parity of \eqref{eq:o48par} to $x=\sqrt d$.
Here only the argument for the first two powers
of two is needed. The same odd-factor removal
applies, with the diagonal of two on the odd
level acting on $x$ by a sign. This sign disappears
at four. The square and fourth power are rational
scalars. Thus the two coefficients at $1,\mathrm i$
of $\sqrt{m^*} P R_4 W$ are integral at two and
are congruent modulo two to
\[
                  \frac{d^2+d}{2}I(1),\qquad
                  \frac{d^2-d}{2}I(1)
\]
respectively. Both factors are odd. Since
$\sqrt{m^*}\equiv1\bmod2$ in the unramified
part, both Gaussian coordinates of $P R_4 W$
are odd on each of the eight induction labels.

Their total squared norm is already at least
sixteen, exactly the squared norm of $W$. Hence
$R_4 W$ is supported on induction with entries
$\pm1\pm\mathrm i$. Its diagonal type there
is still $\eta$. Odd diagonals commute, and
conjugation by a dyadic diagonal replaces $4$
by $4/a^2$, giving the same compression since
$\lambda(a^2)=1$. The induction eigenspace is
a line, so $R_4 W=\zeta_8^b W$ with $b$ odd.

As $S_2^2=D_2(-1)$, the column $S_2 W$ has
$T_2^4$-eigenvalue $\lambda(-1)\zeta_8^b$.
This proves the support assertion. Also
$T_2^4R_2 W=-R_2 W$. Indeed factor the product
of upper and lower unipotents with parameters
$4,-2$ respectively. The diagonal is at
$-7\equiv1\bmod8$, and the lower parameter
changes from $-2$ to $2/7$. Their difference
$16/7$ acts on $W$ by minus one, by the
support just proved. Thus $P R_2W=0$. For
$R_{\pm3}$ use the odd-parameter Bruhat
factorization at two and $P S_2 W=0$.
All complementary local matrices commute
with $P$. Taking the vacuum entries of the
three global rotations proves the vanishing.
\end{proof}

\rankchapter{quarticsignednorm}{Bounds on signed lengths and local columns}{%
Bounds for one order in terms of the other restrict the possible
sizes of the moving pairs. The local arguments for degree eight
use the same projections and keep track of individual phases.}
\section{An ordinary length bound from a signed pair}
\label{sec:quarticsignednorm}
Use the notation of Lemma~\ref{lem:qsignedtiny}, with
$r=u/v$ and $R=z/y$.

\begin{lemma}\label{lem:qsignednorm}
If $x\le10^{-20}$ and $\beta_i=1$ throughout the signed
complement, every ordinary complementary codegree of
degree four is less than $1000$. In particular,
\[
                  a\le C^2+10^8(x+\sqrt r).
\]
\end{lemma}
\begin{proof}
Let $w$ be the reciprocal of an ordinary complementary
codegree of degree four, indexed so that $w_0$ is least,
and suppose $w_0\le .001$. Its conjugates exhaust the
ordinary complement and sum to $1-t$. For a nontrivial
character of conductor $g$ put
\[
       O_g=|\widehat p_g|^2+|\widehat w_g|^2 .
\]
The possible repetition of a conductor is at conjugate
characters with the same modulus. As in
Lemma~\ref{lem:qsignedtiny}, with $e=10^{-9}$,
\[
 O_d\le A^2=\frac{2-\sqrt d(t+Q_*-e)}{d\epsilon},
 \qquad \epsilon=2\ \text{at five and }1\ \text{otherwise}.
\]
Take $A$ any upper bound obtained by enlarging this
square root. With $\xi=|\widehat p_d|/A$ (zero if $A=0$),
we get
\[
 p_j-p_0\ge(t-A\xi)/2-2x,\qquad
 w_j-w_0\ge(1-t-A\sqrt{1-\xi^2})/2-.002 .
\]

The proof of Proposition~\ref{prop:quarticsignedvariance}
gives, for $T=B-C$ and $m=t-x$,
\[
 yz T^2\le tx-J^2+(tZ-mJ)T.
\]
Since $J^2>tx$, $T\ge1/Z$, this gives the sharper estimate
\[
 Z\ge\frac{m}{\sqrt{4J^2+1+4t}-2J}.
\]
For each other conductor $g$ let $W$ be a lower bound
on $Z-e$. By Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} require
$gW^2\le(g,4)$ and use $\sqrt{O_g}\le B_g$, where
\[
 B_g^2=\begin{cases}
 (2-\sqrt g W)/g & 4\mid g,\\
 (1-\sqrt g W/2)/g & \text{odd faithful},\\
 1/g & \text{otherwise}.
 \end{cases}
\]
For the odd faithful case the quadratic conductor is
five, so $\eta(2)=\pm i$. The faithful coefficients
of $q$ and of the indicator moment, up to the terms
at $0,j$, lie on the same imaginary axis. Thus
$|\widehat q-\overline{\eta(2)}\widehat y|\ge Z-e$.
Finally, for the other conductors $b,c$, take differences
at $0,j$ to get
\[
 2\sqrt{(p_j-p_0)^2+(w_j-w_0)^2}\le B_b+B_c.
\]
Indeed the two vectors of pair differences arise as
half the sum of the two Fourier vectors.

For detail, the calculation in
\rankfile{checks/quarticsignednorm.py}{\nolinkurl{checks/quarticsignednorm.py}}
uses the biquadratic fields of Proposition~\ref{prop:quarticsignedvariance}.
In cyclic fields use the least faithful conductor in
each case, $15$ or $20$ at five and $16$ at eight.
Divide $[.30,.57]$ into intervals of length $1/2000$
and $[0,1]$ for $\xi$ into intervals of length $1/200$.
Use lower bounds for $Q_*$ term by term, and for
$p_j-p_0$ use also $.02-2x$. Round the square roots
in the indicated direction in multiples of $10^{-9}$,
using multiples of $1/200$ for $\sqrt{1-\xi^2}$.
Take $W$ from the lower bound on $Z$ using $t$ in the
numerator in place of $m$, rounding down to the grid
and subtracting $2e$. Of the $414308$ intervals
reaching the last test none passes.

For the second claim, every ordinary complementary
codegree of degree at most two is below
$\sqrt{N_K(E)}$ since it divides $E$ and each
conjugate exceeds one. Also $p_i> .00003$, $p_j>.019$,
$p_k>.149/(3B)$ and $B<19000$. Compare the signed
and ordinary squared lengths of $U_k$ by
\cite[\S2.1]{R7} to obtain
\[
 \frac{z^2}{u}\le \frac{(zC)^2}{ua}
     +2\cdot10^6+\sqrt{N_K(E)}.
\]
Here the ordinary complementary contribution is bounded
by its largest codegree, since the reciprocals sum
to less than one. Use $z>.149$, $a<1$ and
$u\sqrt{N_K(E)}=\sqrt{r/(yz)}$.
\end{proof}

\begin{lemma}\label{lem:qsignedsevenfields}
In the same setting,
\[
 D>10^{20},\quad D_l<6000\quad(l\ne0),\qquad
 \#\{l\ne0:D_l<60\}\ge2 .
\]
The possible conductors are
\begin{equation}\label{eq:qsignedsevenfields}
\begin{gathered}
 (8,12,24),\quad(5,8,40),\quad(5,12,60),\\
 (8,16,16),\quad(5,15,15),\quad(5,20,20),\quad(5,40,40).
\end{gathered}
\end{equation}
In the third field the distinguished conductor is five.
\end{lemma}

\begin{proof}
We have $p_0<q_0<x$, $p_j>.019$.
Use the same bounds $A,B_b,B_c$ just for the
ordinary dimension orbit. The second calculation in
\rankfile{checks/quarticsignednorm.py}{\nolinkurl{checks/quarticsignednorm.py}} takes
\[
 J\ge\max(.02,(t-A)/2),\qquad 2J\le B_b+B_c+4x .
\]
Again use the lower bound on $Z$ at the lower bound
for $J$. Take all fields of Theorem~\ref{thm:quartictracedual},
retaining $d=5,8,12$. With the same subdivision
of the $t$ interval this leaves the displayed list,
with either eligible conductor in the first two
fields. In every remaining interval
$t-(B_b+B_c)/2-2x>.04$, so
$p_i+p_k>.04$, giving the second small $D_l$.

By Lemma~\ref{lem:qsignedtiny} we have
$p_i=yB>y$ and
$p_k=zC\ge z/(3B)>zy/(3t)>y/6$.
This suffices for $y>.001$, hence in particular
in the biquadratic case. Otherwise in a cyclic field
use $Z>t-.002-x$. If $\min(p_i,p_k)\le1/6000$,
the faithful coefficient satisfies
\[
  |\widehat p_b|^2=(p_j-p_0)^2+(p_i-p_k)^2
                                  \ge(t-.0005)^2/2 .
\]
Indeed the sum of the two absolute differences
is at least $t-2p_0-2/6000$. The last test in the
calculation contradicts this lower bound by using
$W=t-.002-2\cdot10^{-9}$ at the lower endpoint.
\end{proof}
\section{An upper range for the ordinary dimension}
\label{sec:quarticsignedheight}
Keep the setting of Lemma~\ref{lem:qsignedsevenfields}.
The bounds for the three smaller conjugates let us
control a much larger range at the principal place.
Here we use the ordinary induction units and write
$U_g=D/gD$ for their dimension values.

\begin{proposition}\label{prop:qsignedheight}
The range $10^{400}\le D\le10^{11300}$ is impossible.
\end{proposition}

\begin{proof}
First fix a rational prime $p$ and work in an algebraic
closure of $\Q_p$ with valuation $v(p)=1$. Use the four
embeddings of $K$ into this closure, indexed by $G$.
For each $g\ne0$ let $c_g$ be an upper bound for the
following cost. To separate any two positions $i,i+g$
one may choose a unit from among the conjugates of
the $U_l$ such that the difference of its two values
has valuation at most $c_g$. The conjugates are realized
by products and inverses as in
Section~\ref{sec:quartictracedual}. This holds
simultaneously on each orbit of ordinary supplementary
codegrees, by the formula $f/l(f)$.

Suppose $Z$ is an integral class on the ordinary order
and $H$ a positive integer such that
\[
             H\Tr_K(ZY/D)\in\Z
\]
on the dimension factor for every integral class $Y$.
If the value $Z_i$ is nonzero, then
\begin{equation}\label{eq:qheightcost}
               v(D)\le v(H)+v(Z_i)+\sum_{g\ne0}c_g .
\end{equation}
Indeed the trace condition persists over the ring of
valuation integers, with values now in that ring.
For each $g$ subtract from the separating unit its
scalar value at $i+g$. Take for $Y$ the product
of these three differences. Only $i$ contributes,
and all conjugates of $D$ have the same valuation by
the $d$-number property.

If a supplementary codegree $F$ has degree four take
$Z=1$, $H=N_K(F)<10^{12}$ by Lemma~\ref{lem:qsignednorm}.
The trace condition follows by subtracting the other
orbit in the unit coefficient. In the remaining case
take $H=1$ and choose $Z$ vanishing on the supplement.
We specify it separately for the two field types.

\paragraph{Biquadratic fields.}
Write $d_1,d_2,d_3$ for the conductors, indexed by
their fixing involutions, and $\Delta=d_1d_2d_3$.
For $\{g,i,k\}=\{1,2,3\}$ put
\[
                 s_g^2=\frac{D D_g}{D_iD_k},\qquad s_g>0 .
\]
The squares are totally positive quadratic units.
Here the $s_g$ are themselves totally positive units.
Indeed all three squares have the same square class
in their respective quadratic fields in the following
sense. Writing $D D_g$ as a multiple of a primitive
quadratic integer of squarefree norm $m_g$, the
$m_g$ all represent the square class of $N_K(D)$
in $\Q$. This is the quadratic construction of
\cite[\S10.5]{R7}. For discriminants
$5,8,12,24,40,60$ the least totally positive
units above one have traces $3,6,4,10,38,8$.
Thus the possible squarefree norms for odd powers
are respectively $5,2,6,3,10,10$, and for even
powers they are one. Each of the three conductor
triples forces all powers even.

Write $2s_g=a_g+b_g\sqrt{d_g}$. We have $U_g=s_i s_k$.
The difference of $U_i$ and $g(U_i)$ is a unit times
$b_k\sqrt{d_k}$, and similarly with $i,k$ exchanged.
Hence we may take
\[
 G_g=\gcd(b_i,b_k),\qquad
 c_g=v(G_g)+v(d_i d_k)/2 .
\]
This also bounds the valuation of $1-U_g$ at some
position, by comparing $U_g$ with $i(U_g)$ and $k(U_g)$.
Where a vanishing class is needed, choose two different
involutions covering all fixing indices of supplementary
quadratic pairs. For each of the two take a translate
of $1-U_g$ with valuation at most $c_g$ at the chosen
position. Their product gives $Z$.
Thus \eqref{eq:qheightcost}, at all primes, gives
\[
              N_K(D)\le (10^{12}\Delta^2 G_*^2)^4,
                       \qquad G_*=\prod_g G_g .
\]
Here $\sum c_g=v(G_*\Delta)$.

Put $M=6000$ and $P=10^{11300}$. Then
\[
       10^{200}/M\le a_g=s_g+1/s_g\le2\sqrt{MP},
       \qquad \max a_g\le10^{59}G_*^4
\]
by the norm bound and $D\le N_K(D)$. The ratios of
the $s_g$ are the ratios of the three smaller $D_g$.
Since $s_g>1$, the ratios of the $a_g$ are at most
$M$, and the second smallest $a_g$ is at most $60$
times the smallest.
The biquadratic calculation in
\rankfile{checks/quarticsignedheight.py}{\nolinkurl{checks/quarticsignedheight.py}} runs
the three quadratic recurrences in these ranges.
It tests the last upper bound on $\max a_g$ by
taking the three pairwise greatest common divisors
of the $b_g$. No triple passes.

\paragraph{Cyclic fields.}
Write $j=\sigma^2$, $R=U_j$ and use
$1,\sqrt d,Y,Z_0$ for the radical basis of
\cite[\S10.5]{R7}. Thus $Y^2,Z_0^2$ have mean
$r\le40$. Let $e,f$ be the last two coordinates
of $16R$ and put $g=\gcd(e,f)$. We may take
\[
                         c_l=v(rg)\qquad(l\ne0).
\]
Indeed the least valuation among the conjugates
of $R-jR$ is at most this, by taking the traces
against $Y,Z_0$, which give $re/2,rf/2$.
The same bound works at $\sigma,\sigma^{-1}$ by
writing the difference at $j$ as a sum of two
successive differences. Translating puts each
comparison at the chosen positions. When a vanishing
class is needed take a translate of $1-R$, since $j$
fixes every supplementary codegree in that case.
Its valuation can likewise be taken at most $v(rg)$.
Consequently
\[
       N_K(D)\le (10^{12}(rg)^4)^4,\qquad
                        4\Tr_K(R)\le10^{160}g^{16}.
\]
For the last bound use $1\le R\le D$ and
$1/M\le \sigma R\le M$.

Enumerate $R=U^i(\sigma U)^k$ with the certified
relative generator $U$ of \cite[\S10.5]{R7}.
Use $10^{400}/M\le R\le P$ and
$1/M\le\sigma R\le M$. Inverting the two orthogonal
logarithm vectors gives $i\ge0$ and
$\max(i,|k|)\le\log(PM)/\log U$, using
$|\log\sigma U|\le\log U$. Bound $U$ below by
$\lfloor U+1/U\rfloor-1$. To restrict $k$ at fixed
$i$, enclose $8192\log_2 U$ and $8192\log_2\sigma U$
using the absolute sizes of the $8192$nd powers.
For $z\ge1$ use the binary length of
$\lfloor z+1/z\rfloor$ minus one, with error
at most one. Invert first at $z<1$. The calculation
in the \rankfile{checks/quarticsignedheight.py}{same file} uses these bounds on the linear
forms and then tests the last displayed trace
inequality on exact coordinates. Again no choice
passes.
\end{proof}
\section{The ordinary scale at a small signed pair}
\label{sec:quarticsignedrange}

\begin{theorem}\label{thm:qsignedrange}
In the setting of Section~\ref{sec:quarticsigned}, if all four
$\beta_i$ are one, then
\[
               D>10^{11300},\qquad q_0+q_j<10^{-1600}
\]
for a least nonprincipal $q_j$. In particular, if
all four signed complementary codegrees are rational,
then $s<t$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:quartictracedual} and
Proposition~\ref{prop:qsignedheight} it remains
for the dimension bound to exclude
$10^{20}<D<10^{400}$. We detail the calculation in
\rankfile{checks/quarticsignedrange.py}{\nolinkurl{checks/quarticsignedrange.py}}.

\paragraph{Dimension rays.}
Use the seven fields of \eqref{eq:qsignedsevenfields}
in the displayed order. Write $D=hW$ with $W$
primitive on its ray. Use \cite[\S10.5]{R7}
with bounds $10^{400},6000,60,60$.
Determine the initial interval of integer $h$ by
\[
               .3\le\Tr_K(1/W)/h\le.57
\]
and use the conjugate bounds at the lower endpoint,
with strict maximality at the principal embedding.
For the lower cutoff on $D$ use also
$4\Tr_K W>10^{12}$, since
$h^4\le N_K(D)\le D\cdot6000\cdot60^2$.
For each nonconstant mode use the necessary bound
$g|\widehat p_g|^2\le(g,2)$, first at the least
permitted $t$ of $.3$. This leaves $59709$ of
$140914$ ray iterations.

\paragraph{A second quartic orbit.}
Suppose first an ordinary supplementary codegree
$F$ has degree four. Use the same primitive rays
with bound $1000$ everywhere by
Lemma~\ref{lem:qsignednorm}, and take the largest
conjugate. Require
\[
 \Delta\mid N_K(F),\qquad
 .43\le\Tr_K(1/F)\le.7,\qquad
                 g|\widehat{1/F}_g|^2\le(g,2).
\]
These are Theorem~\ref{li:fourier} and Proposition~\ref{li:conductor}. The counts
are $3,2,2,4,6,6,2$.
For $F=lV$ with $V$ primitive set $H=l N_K(V)$
so that $H/F$ is integral. Require
\[
 h=\frac{\Tr_K(1/W)}{1-\Tr_K(1/F)}\in\Z,\qquad
 H\Tr_K(Y/W)\in h\Z\qquad(Y=1,U_iU_k,\ i,k\ne0)
\]
by subtracting the supplementary orbit from the
ordinary unit coefficient. The second test can also
be used before fixing $F$, by comparing the gcd of
the traces multiplied by the largest available $H$
with the lower bound on $h$. Finally require
$g(|\widehat p_g|^2+|\widehat{1/F}_g|^2)\le(g,2)$.
No choice remains.

\paragraph{Shorter orbits.}
In the biquadratic case choose two different
involutions covering the fixing indices of every
supplementary quadratic pair, completing arbitrarily.
Use \eqref{eq:quarticlowzero} in this case,
and \eqref{eq:quarticlowsingle} at the involution
in the cyclic case. They are valid without spherical
descent since they use only the values of the induction
units off the dimension orbit.
Test the scale divisibility \eqref{eq:quarticlowgcd}
as in Section~\ref{sec:quarticlowmass}.
The $215$ ray and index choices give $5707$ possible
scales in their intervals. Require $D>10^{20}$,
even norm divisible by $\Delta$, and the individual
projection bounds at the actual scale. Indeed odd norm
would give a spherical structure by \cite[Theorem~3.2]{R7},
identifying the two orders. As shown at the start of the
proof of Theorem~\ref{thm:quartictracedual}, the codegree
$E$ itself generates $K$ when all four $\beta_i$ equal one.
The spherical dimension character lies outside the Perron orbit
since there is no positive conjugate. Its conjugates would
therefore give a second ordinary orbit with four distinct
codegrees, already excluded.
There remain $1876$ rows.

For each eligible distinguished conductor $d$
return to Lemma~\ref{lem:qsignednorm}, with
$J=(t+\widehat p_d)/2$ and $Q_*$ at the actual $t$.
Require $J>.02$, $|\widehat p_d|\le A$,
$|\widehat p_g|\le B_g$ at the other two conductors.
At five use also $t,Q_*\le1/\sqrt5+10^{-9}$.
As there, use the lower bound on $Z$. Compute
with outward bounds in multiples of $10^{-9}$,
allowing ten steps in the lower estimate for
$Z-10^{-9}$.
Only two rows remain.
\[
\begin{array}{c|c|c|c}
 \text{conductors}&d&t&\text{covering conductors}\\ \hline
 (8,12,24)&8&137483/407680&8,24\\
 (5,8,40)&5&122107/352800&5,40
\end{array}
\]
In both rows there must be a quadratic pair at
each covering conductor. Otherwise another completion
would also have survived. At the first and last
conductors the room for the supplementary part of
$O_g$ is less than $.054$ and $.003$, respectively,
by the same bounds even with $Q_*$ replaced by
$|1-2t|$. A pair of reciprocal sum $u_*$ costs
at least $2u_*^2/5$ at its conductor, as in
Lemma~\ref{lem:qsignedmass}. Thus
\[
             .65<1-t<\sqrt{5\cdot.054/2}
                       +\sqrt{5\cdot.003/2}<.46,
\]
a contradiction.

\paragraph{Returning to the signed pair.}
If $x\ge10^{-1600}$, repeat the trace argument of
Theorem~\ref{thm:quartictracedual} with
$E_j\le2\cdot10^{1600}$. Since $\alpha$ is integral
and all conjugates of $D$ exceed one, it gives
\[
 D\le N_K(D)\le N_K(E)\le
        (2\cdot10^{1600})^7(10^5)^8<10^{11300}.
\]
This proves the bound for $x$.
For rational signed supplementary codegrees,
$s\le t$ with equality only if all $\beta_i=1$.
At equality $j$ is an involution and the bound
just obtained is incompatible with
Theorem~\ref{thm:qsignedsame},
Proposition~\ref{prop:qsignedratio}
and Theorem~\ref{thm:qsignedpair}, according to
the degree of $q_j/q_0$.
\end{proof}
\section{Moving signed codegrees and the Gram determinant}
\label{sec:quarticmovinggram}

Continue to suppose $\beta_i=1$ on the signed
complement. Take $j$ as in Theorem~\ref{thm:qsignedrange}.
We use $D_f$ for any positive integer clearing
$\Tr_K(qY)$ for every integral signed class $Y$,
evaluated on the dimension component.
For example one can take the least common multiple
of the largest rational integer factors of the $f_i$
in the algebraic integers. Indeed for the valuation
at a prime above $l$, normalized to give $l$ value
one, $\sum_i\chi_i(Y)/f_i$ has valuation at least
$-\max_i v_l(f_i)$ by integrality. It is rational,
and each $f_i$ is a $d$-number. Taking integer parts
therefore suffices. Subtract this sum from $\tau(Y)$.

\begin{proposition}\label{prop:qmovinggram}
If $D_f<10^{12}$, then $q_j/q_0$ is quadratic.
\end{proposition}
\begin{proof}
The ratio cannot be one, as this would give $y=z$
contrary to the proof of
Proposition~\ref{prop:quarticsignedvariance}.
If its degree is four, we apply the Gram argument of
Sections~\ref{sec:quarticsignedgram}--\ref{sec:quarticsignedpair}
with projected traces throughout. The estimates below allow for the denominator
of $L$, which need not be one.

\paragraph{The Gram estimate.}
In Lemma~\ref{lem:qsignedgram} now set
$L_m=\Tr_K(qT^m)$. The positive determinants
$L_1L_3-L_2^2$ and $tL_2-L_1^2$ are both greater
than $10^{-24}$. With $x<10^{-1600}$ this gives
$r<10^{-100}$ as before and
$\theta<2\cdot10^{24}$, hence $r<10^{13}\sqrt v$.
In the four-row estimate for $\lambda<10^{-70}$
replace $10^{78}\sqrt v$ by $10^{84}\sqrt v$.
The bound $10^{71}$ for the trace still holds in
this step, and the other two estimates are unchanged.
In particular the Gram determinant lower bound on
$l$ independent columns is still $10^{-12l}$.
This proves the same alternative.

\paragraph{The linear relation.}
In Theorem~\ref{thm:qsignedexception} omit the
integrality assertion for $\gamma L$. The denominator
$d_0$ of $\gamma=(t+n)/t$ is at most $D_f t<10^{12}$.
Use $g\ge t$, $BC\ge1/3$, and
\[
 L\ge(t-x)\frac{(z-y)^2}{yz}
      \ge\frac{t-x}{t(1+x)}>.99
\]
by Proposition~\ref{prop:quarticsignedvariance}.
This suffices for all the strict inequalities
leading to \eqref{eq:qsignedfactors}. In particular
$L^2/(L+1.14)>1/3$ gives $A_*>1/(3g)$.
All trace identities there are on the dimension
component.

For the denominator estimates take
\[
 D_2=D_f d_0^2<10^{36},\quad
 D_2T_*,D_2J_*<10^{50},\quad D_f g<10^{17}.
\]
The latter three numbers are integers. In the
irrational case $B_1<10^{103}$ still clears
$A_0,M_0$ since $D_f L$ is integral. Hence
$B_2<10^{351}$ and $M,M'<10^{410}$
by \eqref{eq:qsignedfactors}.
In both cases take $B_0=D_f^2(d_0\gamma)^2<10^{58}$
to allow for the denominator of $L$ in $D_0$.
Then $|B_3|<10^{470}$, and the nonzero integer
$4B_3(B_0 H)^2$ clearing $x$ has absolute value
below $10^{600}$. This contradicts
$0<x(t-x)<10^{-1600}$.

\paragraph{The last estimates.}
We now have $u/v^2<10^{-60}$. In the proof of
Theorem~\ref{thm:qsignedpair}, $g,e,k_*$ and all
the Gram entries are projected traces, cleared
by $D_f$ as required. The rational intercept
argument and the three ranges for $u/v^4$ therefore
give the same contradiction.
\end{proof}
\section{A joint projection for a moving quadratic pair}
\label{sec:quarticmovingratio}

\begin{theorem}\label{thm:qmovingratio}
Suppose all $\beta_i=1$. If $D_f<10^{12}$ in
Proposition~\ref{prop:qmovinggram}, then there must
be a signed complementary codegree of degree four
greater than $10^5$.
\end{theorem}
\begin{proof}
Assume the contrary. By Proposition~\ref{prop:qmovinggram}
we can use the notation of
Proposition~\ref{prop:qsignedratio}, with $s=t$.
Here $K$ is biquadratic and $d,b,c$ are the
conductors at $j,i,k$, respectively. We have the
first three fields in \eqref{eq:qsignedsevenfields},
with $d=5$ in the third.

\paragraph{Constant pair product.}
We keep $L=tV$ and put $L'=D_f L$, an integer
below $10^{15}$. In the \rankfile{checks/quarticmovingratio.py}{same calculation}
\[
 b_*=1+\frac{n(R-1)}{tV},\qquad
 c_*=1+\frac{n(R^{-1}-1)}{tV},\qquad
 H_*=1+\frac{n(tV-n)}{t^2 V}>P_*=H/t\ge1 .
\]
In particular $0<n<tV$.
Now $L'b_*,L'c_*,L'P_*$ are integral. As before
$\alpha\mid L'(1+\lambda)b_*$ and
$(a-b_*)(A-c_*)=\lambda(P_*-H_*)$ imply
$\alpha\mid (L')^2P_*$. This positive rational
integer is below $10^{33}$ since $H_*\le1+V/4$.
Thus $aA<10^{133}$ by $BC\ge1/3$. Since
$\lambda>10^{1599}$, the norm of $L'(P-P_*)$
has modulus less than one by
$BC-P_*=-(aA-P_*)/\lambda$. Again $P=P_*$
is a positive integer.

Use the projection tests of
Proposition~\ref{prop:qsignedratio}, with
$\sigma=\sqrt{V/(V+4)}$ and
\[
 P_b=(2n/V-t)\sigma,\quad P_c=P(t-P_b)/H_*-t,
 \quad P_d=-t-P_b-P_c .
\]
In fact $\widehat q_b=-t\sigma$ exactly. The trace
condition \eqref{eq:qsignedtraces} still holds.

\paragraph{Two finite lists.}
The calculation is in \rankfile{checks/quarticmovingratio.py}{\nolinkurl{checks/quarticmovingratio.py}}.
For $P>1$ use $t=h/(P-1)$, with $h$ a positive
integer and $P<1+V/4$. Use $.3<t\le.57$,
$1\le V<570$ as before, now dropping the
integrality of $tV$. The projection tests leave
$120$ choices. None passes the residue test of
\eqref{eq:qsignedtraces} with $2\le m\le124$.

Let $P=1$. If the signed complement has a quartic
codegree $F$, take its largest conjugate. Use
the primitive rays of \cite[\S10.5]{R7} with all
four bounds $10^5$, requiring
\[
 \Delta\mid N_K(F),\qquad
 .43\le1-t=\Tr_K(1/F)\le.7,\qquad
 g|\widehat{1/F}_g|^2\le(g,4).
\]
There are $161,68,68$ possibilities, respectively.
In the projection tests on $g=d,b,c$ use also
$T_g^2+|\widehat{1/F}_g|^2$ in place of $T_g^2$
in the bounds with right sides $(g,4)$ and $4$
by Theorem~\ref{li:fourier}. This gives two choices.
Both fail the same residue test.

\paragraph{Quadratic and rational codegrees.}
Suppose first there is no pair at $b$. Then
$(U_j-1)(U_j-U_i)$ vanishes on the signed
complement. On the dimension factor $U_jU_i=U_k$,
so its weighted trace is $tV$, now integral.
Since also $s=H=t$, the finite check of
Proposition~\ref{prop:qsignedratio} applies.

It remains to treat a quadratic pair at $b$.
Denote its reciprocal sum and difference by $w,v_*$
and put $N=2v_*^2$, $z_*=t\sigma$.
Use the two twist-one Fourier sources of the last
part of the proof of \cite[Lemma~7.3]{R7}, for the
character of conductor $b$. As targets use these
two vectors and the normalized difference on the
two signed induction labels of the pair. Twice the
compressed $S$-matrix is, up to row signs and writing
$\mathcal P_b=\widehat p_b$,
\[
     \begin{pmatrix}
       -z_*&\sqrt2\mathcal P_b\\
       \sqrt2\mathcal P_b&0\\
       \sqrt2 v_*&2v_*
     \end{pmatrix}.
\]
Indeed the signed dimension source is the Fourier
sum divided by two. On a complementary label of
codegree $f$ its image has component
$\widehat{1/f}_b/4$ by simultaneous induction.
For the ordinary minus source this component is
$\sqrt2\,\widehat{\beta/f}_b/4$, with $\beta=1$.
The Fourier sum on the two conjugates is
$\pm2v_*$, giving the last row.

Its squared operator norm is at most $4/b$.
Consequently
\begin{align*}
 A&=4/b-z_*^2-N-2\mathcal P_b^2\ge0,\qquad
 B=2/b-\mathcal P_b^2-N\ge0,\\
 AB&\ge(N-z_*\mathcal P_b)^2 .
\end{align*}
The tests still hold upon decreasing $N$, by
subtracting a positive semidefinite matrix from
the Gram matrix. We use
\[
 N\ge 2w^2 V_0/(V_0+4),\qquad
 \begin{array}{c|rrrrrr}
 b&5&8&12&24&40&60\\ \hline
 V_0&1&4&2&8&36&6
 \end{array}
\]
by the least trace of the ratio of the two
codegrees, a totally positive quadratic unit.

The same second moment as in
Proposition~\ref{prop:qsignedlength}, using the
average reciprocal on each orbit, gives
\[
 t^2+2w^2+2(1-t-w)^2\le(1+Q)/2 .
\]
Hence
\[
 2w\ge1-t-\sqrt{(1+Q)/2-t^2-(1-t)^2}.
\]
Use the upper bound
\[
 Q\le \min\big(\sqrt{(d,4)/d},\
             2/\sqrt d-t-\epsilon\sqrt d\,P_d^2\big)
                     +10^{-7}
\]
with $\epsilon=2$ at five and one otherwise, as in
Proposition~\ref{prop:qsignedratio}.
Divide $[.30,.57]$ into intervals of length $.001$.
Enclose the displayed expressions by interval
arithmetic in multiples of $10^{-10}$, allowing
$10^{-7}$ in the projection tests and on each
Gram entry for the errors in the Fourier
coefficients. In particular with $S=10^{10}$ take
the consecutive integers enclosing $S\sigma$ by computing
$\lfloor\sqrt{\lfloor VS^2/(V+4)\rfloor}\rfloor$
and adding one for the upper endpoint.
Use zero as a lower bound for
$|N-z_*\mathcal P_b|$ if the lower bound for
$N-z_*\mathcal P_b$ is negative.
Of the $145$ intervals with their discrete parameters
passing the initial projections, $80$ pass the mass
and diagonal tests. None passes the determinant
test.
\end{proof}
\section{Bounding the irrational signed supplement}
\label{sec:quarticsignedescape}

\begin{theorem}\label{thm:qsignedescape}
Suppose all $\beta_i=1$ and some signed supplementary
codegree is irrational. Every such codegree of degree
four is below $10^5$. There is a positive integer
$D_f<10^{12}$ such that
\[
                 D_f\Tr_K(q\,e(Y))\in\Z
\]
for every integral class $Y$ of the signed order.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm:qsignedrange}, the seven fields
of \eqref{eq:qsignedsevenfields} and the notation of
Lemma~\ref{lem:qsignedtiny}. Thus $x<10^{-1600}$.
For the four signed supplementary characters write
$f_i$ for their codegrees and $c_i$ for their values
on the signed second-indicator sum. By
\cite[Lemmas~2.1 and~7.1]{R7},
\[
  f_i,c_i\in K,\qquad
  \sum_i 1/f_i=1-t,\quad
  \sum_i c_i/f_i=1-Q,\quad \sum_i c_i^2/f_i\le8 .
\]

\paragraph{The Fourier columns.}
At a nonprincipal mode of conductor $g$, denote the
Fourier coefficients of $q,p,e(z)/E$ by $u_g,P_g,v_g$,
where $z$ here denotes the indicator sum.
Put $N_g=\frac14\sum_i|\widehat{1/f_i}|^2$ and
define $N_g(c)$ similarly with $c_i/f_i$.
By Theorem~\ref{li:fourier} we have
\begin{equation}\label{eq:qescapeN}
\begin{split}
 g(|u_g|^2+N_g),\ g(|v_g|^2+N_g(c))&\le(g,4),\\
 g(|P_g|^2+N_g)&\le(g,2),\\
 g\left(|u_g\pm v_g|^2+2|P_g|^2+N_g(1\pm c)\right)&\le4
             \qquad (4\mid g).
\end{split}
\end{equation}
At five use also the last line with right side four
for the plus sign and nine for the minus sign.
For the second line take the ordinary minus Perron
Fourier vector as source. Its $S$-entries on the
signed plus labels are $\widehat{1/f_i}/2$ and
the four translates of $P_g/2$, by simultaneous
induction and $\beta_i=1$. Use the twist-square
projection or half of this mass on twist one.

We give the real bounds used below. Orient a quadratic
mode to have $u_g>0$, applying the same sign to $P_g,v_g$.
Write $w=p_i$, $r=u/v$, as in
Lemma~\ref{lem:qsignednorm}. In a biquadratic field put
the conductors in the order $d,b,c$ of the fixing
involutions $j,i,k$. Up to errors below $10^{-100}$,
\[
\begin{array}{c|ccc}
 &d&b&c\\\hline
 u_g&t&Z&Z\\
 P_g&t-2J&t-2w&t-2J-2w\\
 v_g&Q&\sigma&\sigma
\end{array}
\]
where $\sigma$ is the indicator coefficient at $k$
minus that at $i$. In the cyclic case write $b=c$
for the faithful conductor. The two faithful coefficients
of $q,e(z)/E$ are, up to the same errors, simultaneous
unit multiples of $Z,\sigma$, and
$|P_b|^2=J^2+(2w-t+J)^2$ to this precision.
Indeed the indicator contribution at $0,j$ costs at
most $\sqrt{8x}$ by projection. Apply
Corollary~\ref{li:dyadic}, using $\lambda_5=2$ and
$\lambda_g=1$ at even $g$, to obtain
\[
 \sqrt g (|u_g|+|v_g|)+\lambda_g g|P_g|^2\le2
                      \qquad(4\mid g).
\]
At five use $|u_g+v_g|$ in place of the sum of moduli.
In particular
\[
 \Omega\le Z\pm\sigma\le2Z-\Omega,\qquad
 \Omega=\max_{\substack{g=b,c\\4\mid g}}
              \big(2Z-2/\sqrt g+\sqrt g |P_g|^2\big),
\]
with the same negligible errors whenever an even
conductor occurs in this maximum.

We use also $Z\ge(t-x)/\sqrt{1+4t(1+x)}$ and
\begin{equation}\label{eq:qescapew}
 \frac{(t-x)w}{y}\ge t-J+
       \frac{z(1+(1-r)(J-x))}{Z},\qquad
 w\le t-J-\frac{tz}{(1+r)J+tw/y}.
\end{equation}
Here $y,z$ denote the larger two entries of $q$.
Indeed $Z(B-C)=n+(1-r)(J-xa)$ with $n\ge1$,
and $t\le H\le((1+r)J+tB)C$ by
Proposition~\ref{prop:quarticsignedvariance}.
For $b=40$ in a biquadratic field we may use
$r\le z/(1400y)$. Apply the quadratic unit argument of
Proposition~\ref{prop:qsignedheight} to $E$.
Then $ry/z<1$ is the square of a totally positive
quadratic unit of conductor forty, with least such unit
above one equal to $19+3\sqrt{40}$.

\paragraph{A single supplementary orbit.}
If all four labels are conjugate, the four
pairs $(f_i,c_i)$ are the translates of one pair
of elements of $K$, with repetitions allowed.
Put $L_i=(7/4+c_i)/f_i$. At $g$ even or five, use
$2S+ST^2S$ on the raw signed dimension Fourier
vector plus $3/(4\sqrt2)$ times the ordinary minus
Perron Fourier vector. Project to the raw signed
induction labels. The $ST^2S$ term from the ordinary
source vanishes there by the sign spaces.
As in \eqref{eq:qescapeN}, using
Lemma~\ref{li:shell} and Theorem~\ref{li:fourier} and transitivity gives
\[
     |u_g+v_g+3P_g/4|^2+|\widehat L_i|^2
                \le \frac{41}{8g}.
\]
If $f_i\ge10^5$, then $|4L_i|<.04$, so Fourier
inversion gives
\[
       11/4-7t/4-Q\le .04+\sum_{g}|\widehat L_i| .
\]
Sum over all three modes, using the triangle inequality
for a faithful coefficient. At faithful conductor
fifteen use $1/f_i$ instead. By \eqref{eq:qescapeN},
$Z>.2$ and $t<.448$,
\[
 1\le .00005+\sqrt{2/5}+2\sqrt{1/15-.04}<1 .
\]
Here $\sqrt{2/5}$ bounds the sum of $t$ and the
quadratic coefficient up to the error at $0,j$.
For the other conductors the interval check below
excludes the displayed inequality for $L_i$.

\paragraph{A large quadratic pair.}
Otherwise a character with irrational codegree
has orbit of size two, so its field is the real
quadratic field of its codegree. Write $F,F'$
for the pair of codegrees and $g$ for the
quadratic conductor. Suppose
$F\ge10^7$. In that pair write
\[
 \frac1{F'},\frac1F=W\pm\delta,\qquad
 \frac{c_{F'}}{F'},\frac{c_F}F=C_0\pm\gamma .
\]
Thus $|\delta-W|\le10^{-7}$, $|\gamma-C_0|<.001$.
The pair contributes $8\delta^2$ to $N_g$ and
$8\gamma^2$ to $N_g(c)$.
For the constant mode use the two groups of two
supplementary labels, the pair and its complement.
Project to the normalized dimension sum $z_0$ and
the normalized sum and difference of these two
group sums in the signed minus space. For $S z_0$
and $ST^2S z_0$ the coordinates are
\[
 (t,1-t,4W+t-1),\qquad(Q,1-Q,4C_0+Q-1).
\]
As in Proposition~\ref{prop:qsignedlength}, their
squared lengths are at most $(1+Q)/2$ and one.
Using $0\le I+\Re(ST^2S)\pm2S\le4I$ after compression,
put $H_+=Q+2t-1$, $H_-=1+Q-2t$. We obtain
\begin{align*}
  (4(2W+C_0)-2+H_+)^2&\le2H_+(2-H_+),\\
  (4(2W-C_0)-H_-)^2&\le2H_-(2-H_-).
\end{align*}

We need a joint estimate at $g=5,8$.
Use the raw signed dimension Fourier vector and
the normalized difference of the two pair labels.
On this space let $A,V$ be the forms of $2\Re S$
and $\Re(ST^2S)$. Let $l$ be the column from the
ordinary minus Perron mode by $\sqrt2 S$. We have
\begin{equation}\label{eq:qescapematrix}
    M:=I-\lambda_g g\, ll^t/2
           \ \ge\ \pm \sqrt g(A+V)/2 .
\end{equation}
Indeed apply the projection argument recalled in Corollary~\ref{li:dyadic}
to any real unit combination of the two source vectors,
retaining just the ordinary minus Perron mode.
Both sources have twist one and the same diagonal
character. At even $g$ the dyadic projection $E_{v_2(g)}$
has squared norm $h$ on the combination.
The absolute expectations of $A,V$ multiplied by
$\sqrt g/2$ are at most $h-g|\langle l,\cdot\rangle|^2/2$
and $1-h$, respectively, by the same two-dimensional
contraction. At five pass to the folded signed minus
combination. Its two expectations are again those
of $A,V$. For $V$ the crossed terms at $J$-translates
are imaginary by \cite[(2.5)]{R7}, since all these
characters are real and insertion at twist $-1$
has second rotation trace in $i\Z$. The signed plus
combination has $S$-coordinate $\langle l,\cdot\rangle$
on the ordinary minus mode. Thus the odd estimate
with $\eta(2)=-1$ bounds the absolute expectation of
$\sqrt5(A+V)/2$ by $1-5|\langle l,\cdot\rangle|^2$.

With signs chosen as above, the first column of $A+V$
and the ordinary column are
\[
  a_*=(u_g+v_g,\sqrt8(\delta+\gamma))^t,\qquad
  l=(P_g,\sqrt8\delta)^t .
\]
Reversing the orientation changes the signs of the forms,
the ordinary column and the difference vector. With
$\Sigma=\operatorname{diag}(1,-1)$ this sends $A+V$ to
$-\Sigma(A+V)\Sigma$ and $l$ to $-\Sigma l$, preserving
$a_*^t l$. From \eqref{eq:qescapematrix} we get
\begin{equation}\label{eq:qescapejoint}
 \begin{pmatrix}
 4/g-2\lambda_g P_g^2-\|a_*\|^2 &-\sqrt2\,a_*^t l\\
 -\sqrt2\,a_*^t l&4/(\lambda_g g)-2\|l\|^2
 \end{pmatrix}\ge0 .
\end{equation}
Indeed use the positive block form with $M$ on both
diagonals and $\sqrt g(A+V)/2$ off diagonal. Retain
only the first coordinate in the first block.
Write the other $M$ as the Schur complement of a
unit adjoining column $\sqrt{\lambda_g g/2}\,l$
at the identity. Taking the complement at the identity
gives the displayed test after rescaling.

\paragraph{The remaining two labels.}
Only $(d,b,c,g)=(5,8,40,8),(5,40,8,8),(8,40,5,5)$
need this step in the interval check.
Suppose first the remaining codegrees $h\le k$ are
rational. For a group of $m$ equal lengths $h$,
the sum $a$ of its indicator values satisfies
\[
 a\in\Z,\quad a\equiv mh\pmod2,\quad
 16a^2+(mh-4a)^2\le4mh^2,\quad a^2\le8mh,
\]
and $a=m$ at odd length, exactly as in
Proposition~\ref{prop:qsignedlength}. These tests
use only this group and the induction sums.
By \eqref{eq:qescapeN}, at $g=8,5$ respectively
\[
 W<.177,.142,\qquad W+C_0<.251,.318,\qquad
                    2t+Q<1.342,1.278 .
\]
For the first bound at five use $Z>.2$.
Hence
\[
 \frac1h+\frac1k>.145,\qquad
       \frac{2+c_h}{h}+\frac{2+c_k}{k}>.8 .
\]
Then $4\le h\le13$ by Lemma~\ref{lem:quarticsignedthree}.
For $h<k$ the first summand in the second inequality
is at most $2/3$ by the group test, so $k\le500$
by $|c_k|\le\sqrt{8k}$. If $h<k$, also $hk$ is a square
or $g$ times a rational square. Indeed use
\cite[Lemma~2.3]{R7} on the signed order.
Here the quartic discriminant and $N_K(E)$ are squares
and the square class of $FF'$ is one or that of
$g$ by the quadratic units at five and eight.

If the other pair is irrational of conductor $h$,
write its means $W'=(1-t)/2-W$, $C'_0=(1-Q)/2-C_0$.
Its added contribution to $N_h$ is
$8(W')^2(T-2)/(T+2)$, with $T$ the trace of its
codegree ratio. Thus use factors at least
$1/5,1/2,9/10$ at $h=5,8,40$.
At five the factor is at least $1/2$ unless the
pair is $m(5\pm\sqrt5)/2$. Then $W'=1/(2m)$,
and $C'_0=W'$ for $m$ odd by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.
Use this refinement only for $W'>1/14$.

\paragraph{The interval check.}
The calculation in
\rankfile{checks/quarticsignedescape.py}{\nolinkurl{checks/quarticsignedescape.py}}
uses the ranges of Lemma~\ref{lem:qsignedtiny}
on $t,Q,Z,J$, with $Q\in[0,.448]$ and
$Z\in[.2,.57]$. Impose $Q\ge Q_*$ and the
individual Fourier bounds. Enclose $w$ by
\eqref{eq:qescapew} and the two bounds on $|P_b|,|P_c|$,
reapplying the upper estimate six times.
In the quadratic test use \eqref{eq:qescapeN} to bound
$W,|C_0|,|W\pm C_0|$ and compare all lower and upper
affine bounds on $C_0$ from these and the constant
mode. In bounding $|W-C_0|$ discard $|u_g-v_g|^2$
altogether. At $g=d$ the lower estimate from $t+Q$
applies only to the sum. In the three indicated cases impose also
\eqref{eq:qescapejoint}. For rational remaining
lengths intersect with the two intervals determined
by their sums, and in the other case include $W$
in the subdivision, initially $[0,.18]$.
Bisect a longest side. Bounds are computed outwards
in multiples of $10^{-12}$ with $10^{-8}$ slack
in the Fourier tests. The counts of cells, including
internal nodes, for the single orbit and the quadratic
tests without further labels, with rational remainder
and with quadratic remainder are respectively
$102047,31387,34921,97121$. No cell remains.

\paragraph{One large integer.}
It remains to bound a rational codegree $k$ when the
supplement is a quadratic pair $F,F'$ and integers
$h\le k$. Use the same means, now without the assumption
$F\ge10^7$, taking $F>F'$.
Put $H_0=2t+Q<1.343$. The constant plus estimate,
now separating the integers, gives
\begin{equation}\label{eq:qescapeplus}
  \left(\frac{H_0-1}2\right)^2+
    \left(\frac{2+c_h}h\right)^2+
    \left(\frac{2+c_k}k\right)^2+2(2W+C_0)^2\le1 ,
\end{equation}
using the mean indicator value for equal integers.
Suppose $k\ge500000$. Then $|(2+c_k)/k|<.00401$.
By Cauchy--Schwarz
\[
 ((H_0-1)/2)^2+(3-H_0-.00401)^2/3\le1,
\]
so $H_0>1.281$. Thus $d=5$ and $t>5/12$
since $Q<.4473$. By $t+Q>.833$ we have $J>.148$.
The sharper bound on $Z$ in Lemma~\ref{lem:qsignednorm}
gives $Z>.296$.

Now $W>.1509$ and $\delta\ge W/\sqrt5$.
At five $t^2+8\delta^2>.2$, excluding a pair
at that conductor. Conductor sixty is impossible
by $Z>.296$, and a pair at forty is excluded by
$8\delta^2\ge 8(.9)W^2$. Thus the pair has
conductor eight. We have $|P_{40}|<.057$ by
Corollary~\ref{li:dyadic}, so $|P_8|>.239$ by taking
the pair difference. Then $\delta<.156$ by
\eqref{eq:qescapeN}.

Write $F/F'=(3+2\sqrt2)^l$. At $l=1$,
$F=m(2+\sqrt2)$ and $W=1/m$, hence $m=5,6$.
The range $5/12<t<.448$ gives $m=5,h=6$.
Then $c_h=0,2$ by the group test and $2C_0\in(1/5)\Z$. This is incompatible
with $.414<Q<.448$, since $|c_k/k|<.00401$.
For $l\ge2$, $\delta>.942W$, so $W<.166$ and $h=4$,
$c_h=0$. At $l=2$ we have $F=m(3+2\sqrt2)$,
$W=3/m$, hence $m=19$ and $2C_0\in(2/19)\Z$,
incompatible with $.412<Q<.448$.
At $l\ge3$, $\delta>.989W$, so $1/F<.002$.
But $C_0>.273$ and $\delta+\gamma\le.25$ by
\eqref{eq:qescapeN}, giving
$C_0-\gamma>.17>\sqrt{8/F}$, a contradiction.

\paragraph{The denominator.}
Take $v_p(p)=1$ and set
\[
                  D_f=\prod_p p^{\max_i\lfloor v_p(f_i)\rfloor}.
\]
These valuations are independent of the place by
the $d$-number property. Subtract the supplementary
terms from the signed unit coefficient. The result is
rational, so the indicated integer clears it.
It is bounded by the product over orbits of the
geometric means of their codegrees. For two quadratic
pairs this gives $D_f<10^{11}$ since at least one
codegree is below ten by $1-t>.43$.

For a single quadratic pair and integers $h\le k$
the case $k<100$ follows at once. Otherwise
$2W>.17$, so $F'<12$ and $D_f<11000hk$.
By \eqref{eq:qescapeplus},
\[
 \frac{2+c_h}h+\frac{2+c_k}k\ge
 3-H_0-\sqrt{2-(H_0-1)^2/2}>.263 .
\]
Using $|c_i|\le\sqrt{8f_i}$ gives $h<500$, and
$h<170$ when $k\ge10^4$. With $k<500000$ this
gives $D_f<10^{12}$ as required.
\end{proof}

\begin{corollary}\label{cor:qsignedbeta}
In the setting of Section~\ref{sec:quarticsigned} some signed
complementary evaluation $\beta_i$ differs from one.
In particular if all the signed complementary
codegrees are rational, or if all four $\beta_i$
are rational, then $s<t$.
\end{corollary}
\begin{proof}
If all four evaluations equal one then $s=t$, so
some signed complementary codegree is irrational
by Theorem~\ref{thm:qsignedrange}. Theorems~\ref{thm:qmovingratio}
and~\ref{thm:qsignedescape} now contradict one another.
For the last assertion apply
Theorem~\ref{thm:quarticsignedgrid} and its equality condition.
\end{proof}
\section{The octic field of conductor seventeen}
\label{sec:oct17}

\begin{theorem}\label{thm:oct17}
The field $K=\Q(\zeta_{17})^+$ does not occur in
Theorem~\ref{thm:octthird}.
\end{theorem}

\begin{proof}
Let $\sigma$ be induced by raising $\zeta=\zeta_{17}$
to the third power. Use additive indices for the
powers of $\sigma$, and set $\eta_j(\sigma)=\zeta_8^j$.
Write $r_j=r_{\eta_j}$ and $c_i,k,H$ as in
Lemma~\ref{lem:octbinary}. We have
$\eta_j(2)=\zeta_8^{6j}$.

First $r_2=r_6<1$. Otherwise for $p+y$ the
numerator in Lemma~\ref{lem:octbinarycap} would
be zero at these two modes. At the four odd
indices it is at most $\sqrt2$, and at index
four at most two. Inversion at zero would give
\[
         2\le(4\sqrt2+2)/\sqrt{17}+10^{-10}.
\]
Thus $H$ contains the subgroup generated by
$\sigma^2$. In particular $\sigma^6$, the
Frobenius at two, fixes the reduction of every
forgotten dimension $d_Y$ in the center, since
the corresponding induction labels lie in the
same geometric block.

For each such $Y$ the principal ideal of $d_Y$
is Galois invariant. Indeed for $b_Y=p d_Y$
the ratio $g(b_Y)/b_Y=S_{A_g,Y}/S_{0,Y}$ is
an algebraic integer of norm one, and the
ideal of $p$ is invariant. The reductions of
$d_Y$ at the dyadic places thus either all
vanish or are all one, since they belong to
$\F_2$. Consequently $H=G$. By
Lemma~\ref{lem:localentry} every $c_i$ is odd,
using that the forgotten dimensions $U_i$ at
the induction labels are units.

\paragraph{The valuation.}
Write $f_i=-\sigma^i(\zeta+\zeta^{-1})$ and
$\pi=2+f_0$. The $f_i$ give a normal integral
basis of trace one, with trace matrix
$17I-2J$ where $J$ has all entries one. The
discriminant is $17^7$, and $\pi$ is a totally
positive generator of the prime above seventeen.
All totally positive units are squares. Indeed
$1-f_0$ is a unit of norm $-1$, by writing it as
$\zeta^{-1}(1-\zeta^3)/(1-\zeta)$ and counting
three negative conjugates. Its signs span the regular
binary module under translation, since a polynomial
of odd coefficient sum is a unit modulo
$(t+1)^8$. The assertion follows by the unit theorem.

For $\beta=2^k p$ this gives
\[
             \beta=c\pi^r\epsilon^2
\]
with $c$ a positive rational dyadic unit and
$\epsilon$ a global unit. Indeed the ideal is
invariant and only seventeen ramifies. Here $r$
is odd by the discriminant of the order $A$ of
simple dimensions, since the trace pairing with
weight $p$ is unimodular and $\disc K=17^7$.

The ratio $\sigma^6(\beta)/\beta$ reduces to
one by Lemma~\ref{lem:octbinary}. Thus $\beta$
is one modulo two at both places. All its
Galois ratios are squares of units, so they
are one modulo four. The normal basis shows
that $\beta$ is scalar modulo four. Dividing by
an odd rational scalar we may write
$\beta'=1+4u$, with $u\in\mathcal O=
\mathcal O_K\otimes\Z_2$. Its trace still
has valuation $k$. Its norm is one modulo
sixteen by the displayed expression, so
$\Tr(u)\equiv0\bmod4$. Thus
$\Tr(\beta')\equiv8\bmod16$ and $k=3$.

Put $h=\sigma^4$. We have
\[
               h\beta\not\equiv\beta\pmod8.
\]
In fact $\pi\sigma^2(\pi)\sigma^4(\pi)\sigma^6(\pi)
=13+8(f_0+f_2+f_4+f_6)$ by multiplication.
The relative norm of $\beta'$ to $\Q(\sqrt{17})$
is therefore five modulo eight, since the
quadratic field splits at two and $r$ is odd. If $hu\equiv u\bmod2$,
the same norm would be one modulo eight by
expanding $1+4u$ over the even powers.

\paragraph{The middle layer.}
Let
\[
      L=\{x\bmod2\mathcal O: x\in\mathcal O,\ 
                    2x\in A\otimes\Z_2\}.
\]
This is a four-dimensional binary subspace.
Indeed the ordinary trace dual of the completed
order is $p(A\otimes\Z_2)$, and the ambient
trace lattice $\mathcal O$ is unimodular.
Thus the elementary divisor exponents relative
to $\mathcal O$ pair to three, as
$8p\in\mathcal O^\times$. Exactly four
exponents are at most one.

For such $x$ we have $\Tr(x)\equiv0\bmod4$
from $\Tr(2px)\in\Z_2$ and the scalar residue
of $\beta$ modulo four. Also
\[
                  \sum_i c_i\sigma^i(x)\equiv0\pmod4.
\]
Indeed the induction vector with coefficients
$\sigma^i(2x)$ has integral $S$-image at two.
Apply $S_*^{-1}$ and take the vacuum entry.
It follows that $\sum_i (c_i-1)\sigma^i/2$
annihilates $L$ modulo two. In the normal basis
its kernel dimension equals the multiplicity
of $t+1$ in the corresponding binary polynomial,
truncated at eight. This multiplicity is at
least four, giving
\[
                 c_i\equiv c_{i+4}\pmod4
\]
since $(t+1)^4=t^4+1$ modulo two.

\paragraph{The four expectations.}
The numbers $r_1,r_3$ are
\[
       \frac{c_0-c_4}{8}\ \,\pm\
                \frac{\sqrt2(c_1-c_3)}8.
\]
Their midpoint is a half-integer and both
lie in $[-1/2,1]$, so $c_1=c_3$. Indeed $c_1-c_3=c_1-c_5$
is a multiple of four. A nonzero multiple would
put one of the two numbers outside the stated interval.
Then $r_4=1-c_1$ gives $c_1=1$ by oddness,
and $r_2=(1-c_2)/2<1$ gives $c_2=1$.
The common expectation at the four odd indices
is at most $1/2$. Otherwise it is one, so
$S_2$ fixes $e_0-e_h$ by Fourier inversion and
unitarity. The $S$-image would be integral
at two by applying $S_*$, giving
$p-hp\in\mathcal O$, contrary to the relative
norm calculation.

Finally take $2p+y$. With $r_2=r_4=0$, the
numerators of Lemma~\ref{lem:octbinarycap} are
at most $5/3$ at indices two and six, and one
at index four. At the other four nonzero
indices they are at most $(2\sqrt5+\sqrt2)/3$.
Inversion gives the contradiction
\[
          3\le\frac{8\sqrt5+4\sqrt2+13}{3\sqrt{17}}
                            +10^{-10}<2.96 .
\]
\end{proof}
\section{Residue fields at conductor 60}
\label{sec:oct60base}

Retain $p,y,z,E_*$ from Sections~\ref{sec:octthird}
and~\ref{sec:octenergy}, and $A,A_2$ from
Section~\ref{sec:octcyclic}. We give a local reduction
for the octic field $K=\Q(\zeta_{60})^+$. The checks are in
\rankfile{checks/oct60base.py}{\nolinkurl{checks/oct60base.py}},
\rankfile{checks/oct60base.cc}{\nolinkurl{checks/oct60base.cc}}
and \rankfile{checks/oct60base.txt}{\nolinkurl{checks/oct60base.txt}}.

\begin{proposition}\label{prop:oct60base}
For this field, with $v_2(2)=1$, one must have
\[
          v_2(D)\in\{3,7/2,4,9/2,5,6,7\}.
\]
The local order at two belongs to a list of $1131$ orders.
At least one of the two local orders at two and three
has prime residue field.
\end{proposition}

Write $x=2\cos(\pi/30)$ and use the automorphisms
$\sigma,\tau$ induced by $37,31$ respectively.
The group is $C_4\times C_2$ in these generators.
Put $s=\sqrt3$, $Y=2\cos(\pi/10)$ and
$\phi=(1+\sqrt5)/2$, so
\[
      s=x^5-5x^3+5x,\qquad Y=x^3-3x,\qquad
                         Y^2=2+\phi.
\]
We have
\[
    x^8-7x^6+14x^4-8x^2+1=0,\qquad
    \Delta=2^8 3^4 5^6,\qquad \mathcal O_K=\Z[x].
\]
There is one prime above each of $2,3,5$, with respective
ramification indices $2,2,4$. Indeed $K^\tau$ has
conductor fifteen with two inert, $\Q(Y)$ has three
inert, and $\Q(s)$ has five inert. The corresponding
prime generators are $\pi=1+s,s,Y$, by their norms.

\subsection{The mode of conductor five}
Write $\xi(\sigma)=\mathrm i$ and $\chi(\tau)=-1$,
trivial on the respective other generators. Label the
nonconstant modes up to conjugation as follows, with
$f$ the multiplicity.
\[
\begin{array}{c|ccccc}
 \eta&\chi&\xi&\xi\chi&\xi^2&\xi^2\chi\\
 d&12&15&20&5&60\\
 f&1&2&2&1&1
\end{array}
\]
Here $\xi(2)=-\mathrm i$, $(\xi\chi)(3)=\mathrm i$,
and $\xi^2(2)=\xi^2(3)=-1$.

We claim that the Fourier vector of conductor five
cannot be fixed by both local groups at two and three.
Indeed in that case
\[
      \widehat y_5=\widehat z_5=-\widehat p_5
\]
by the local factorization of the rotations, as in
Proposition~\ref{li:rotation}. Thus in \eqref{eq:octdual}
the cost $J_5(a,b,c)$ can be replaced by $|a-b-c|$.
All other costs are unchanged.

For clarity we specify the rational multipliers in the
\rankfile{checks/oct60base.txt}{data file}. Index the seven positions by
$\sigma^{-j}\tau^k$ in increasing order of $2j+k$.
Each linear test uses a row $x,y,h$ in
\eqref{eq:octdual}. A first test gives $z_0>.1277$.
Take $l=.127$. The next two rows give lower and
upper bounds $m_i,M_i$ on $y_i/p_i$, verified by two
tests per position. For the resulting box make the
following splits, read recursively. A row $i,u$ splits
the $i$th interval at $u$, taking the lower box first.
When a row consists of $0$ alone, use the current
endpoints and the next test to verify
\[
 E_*\le\sum_{i\ne0}\big((m_i+M_i)y_i-m_iM_i p_i\big)<4.25.
\]
The nine boxes thus exclude mixed signs by
\eqref{eq:octmixed}. Finally the row $t,r_1,\ldots,r_7$
and the last test give
\[
   E_*+t z_0\ge\sum_{i\ne0}(2r_i y_i-r_i^2p_i)+t z_0>2.2 .
\]
Here $t=6.6$ and $B(u)+tu<2$ at $u=l,1/7$.
This contradicts \eqref{eq:octpure} and convexity.

If the residue field of $A_\ell$ for $\ell=2$ or $3$
has degree bigger than one, it contains the quadratic
residue field. The geometric blocks on the eight
characters then distinguish the two restrictions to
$\Q(\sqrt5)$, since $\ell$ is inert there. By
Theorem~\ref{li:invariance} their sums are locally
fixed, proving the residue field assertion.

\subsection{Square classes and the first two moments}
Write $\mathcal O=\mathcal O_K\otimes\Z_2$ and put
$h=v_2([\mathcal O:A_2])$. We can write
\[
   p=2^{-n-1}q \quad\text{up to an odd rational factor},
   \qquad q=e Y^{2b}\epsilon^2,\qquad b=0,1,
\]
where $\epsilon$ is a global unit. Here $e$ is a product
with exponents zero or one in the list
\[
    u_1,\ldots,u_7,-1,\pi,s,Y.
\]
Indeed the ideal of $p$ is invariant, and the three
ramified primes have the generators given above.
The seven units in the check, together with $-1$,
have signature rank seven. Their product on the
indices $1,4,5,6,7$ is totally positive and nonsquare
by reduction at $x=9$ modulo $59$. Thus they span
the units modulo squares by the unit theorem.

Encode the list by binary digits starting with the
least significant. Of the sixteen positive products
the Hasse invariant of $\Tr(eab)$ at three and five
leaves the ten codes
\[
       567,590,1201,1224,1414,1535,1670,1791,1969,1992.
\]
Indeed both invariants must be one by the simple
basis, since rational scaling in dimension eight
with square determinant leaves them unchanged.
The check uses diagonalization over $\Q$ and the
odd prime Hilbert symbol. For the last eight codes
the unit part at three is nonsquare in $\F_{81}$.
Use the factor $x^4+x^2-1$ modulo three after removing
the possible factor $s$. This nonsquare property also
holds for the unit part of $p$. For a lift $g$ of
Frobenius the residue of $U_g=gp/p$ is therefore,
up to sign, the square of a nonsquare, of order
divisible by eight. Since $U_g\in A$, this forces
prime residue field at two by the preceding argument.

For the first two codes, residue degree four at two
forces $A_2=\mathcal O$. Indeed $A_2$ would contain
the full unramified integer ring $\mathcal O_F$,
where $F=K^\tau$ locally, by lifting residue elements.
But $U_\sigma$ lies outside $\mathcal O_F+2\mathcal O$.
The check verifies this on $\sigma e/e$, and all
unit squares at two have reduction modulo two in
$\mathcal O_F$. Since $\mathcal O=\mathcal O_F[s]$,
this proves the assertion.

Let $j$ be the exponent of $\pi$ in $e$. The norm
and conductor formulas give
\[
        h=4n-2j,\qquad \pi^{2n-j}\mathcal O\subset A_2.
\]
In residue degree $f=1,2$ the residue of $q/\pi^j$
belongs to $\F_{2^f}$. For $\sigma$ fixes $\pi$
and acts as a generator of the unramified Galois
group. The quotient of the residue by its translate
lies in that subfield and the corresponding power
on $\F_{16}^\times$ is invertible.

We detail the calculation for $f=1,2$, using
successive precisions $2^n$. As $\Tr(\mathcal O)=2\Z_2$
these suffice for the necessary tests
\[
      \Tr(q)\equiv\Tr(qU_gU_l)\equiv0\pmod{2^{n+1}} .
\]
For the local square multipliers up to odd scalar
use $u_i^2$ and $Y^2$. The first seven suffice for
squares of global units, since the units used generate
a subgroup of odd index and the residue-one kernel
modulo a power of two is a two-group. More explicitly,
one of the squared units generates the residue group
of order fifteen. Choose its power to adjust to each
allowed residue. For the remaining image use the
fifteenth powers of all eight multipliers. These
are one modulo two. Normalize the constant coordinate
to one and reduce the next digit on the other seven
coordinates over $\F_2$. Replace each pivot by its
square and clear its bit on the remaining generators
by multiplication. This gives generators of the
next kernel and representatives of each lift.

At $n\ge1$ a lift is impossible if for some
$w=qU_gU_l$ one has
\[
   v_2(\Tr(w-q))=n+1,\qquad
                g^{-1}w+l^{-1}w-w-q\in 2\mathcal O.
\]
Indeed under multiplication of $q$ by $1+2^na$
the linear change of this trace is
$2^n\Tr(a(g^{-1}w+l^{-1}w-w-q))$, and the remaining
terms are divisible by $2^{2n+1}$. No lift beyond
$n=6$ remains.

At each precision generate the order by the $U_g$
and the conductor ideal, including $\phi$ for $f=2$.
Use $\Tr(qA_2)\subset 2^{n+1}\Z_2$. In the latter
case there is no proper enlargement to consider
after the index and residue degree tests. For $f=1$
enlarge by index two as in Section~\ref{sec:oct48},
using the socle and requiring prime residue field.
Here are the counts before the final exclusions.
\[
 \begin{array}{c|rrrrrrrrr}
  h&4&6&8&10&12&14&16&20&24\\
  \#&2&5&50&11&490&10&456&86&28
 \end{array}
\]

\subsection{The first layers}
We exclude $h=0,4,6$. All these orders contain
$\sqrt3,\sqrt5,\sqrt{15}$, by direct check in the
nonmaximal cases. At $h=6$ only the last eight codes occur, so the
mode of conductor five is fixed at three.

Put $P=P_{T_2=1}$, $V_2=S_2T_2^2S_2$ and
$C(a)=PS_2w(a)$, $B(a)=PV_2w(a)$ as in
Section~\ref{sec:oct48}. On $A_2$ these columns
are integral at two and
\[
             B(a)\equiv C(\kappa a^2)\pmod2,
\]
where $\kappa$ is inverse Frobenius on the odd
part and trivial on the dyadic part. This is the
second rotation argument of that section, removing
the odd Weyl factor on the full columns.

Both compressions on induction are symmetric
circulants, since the odd diagonals induce all
translations and the two operators are symmetric.
Their entries are in $\Z[\mathrm i,1/2]$ by the
Galois calculation in Section~\ref{sec:oct48} and
integrality away from two. On the $\tau$-even
and $\tau$-odd parts the entries in the four
coordinates are respectively real and purely
imaginary, by the same Galois calculation.
Write the vacuum value of $B(b+sc)$ for
$b,c\in F$ as
\[
      \sum_{a=0}^3 (u_a\sigma^a b+
                           \mathrm i s v_a\sigma^a c).
\]
Thus $u,v$ are symmetric dyadic rational rows of
squared norms at most one, and $\sum u_a=1$.
On the modes of conductors $12,60$ the eigenvalues
are $\pm\mathrm i$. Indeed apply the congruence
to $s,\sqrt{15}$, whose squares are odd integers.
The two imaginary coefficients are integral at
two, odd and bounded by one. In particular
$\sum v_a=\pm1$.

For $h=0,4$ we have $2\mathcal O\subset A_2$.
Hence $B(d)$ is integral at two for all
$d\in\mathcal O$, by parity on $2d$. This makes
$v$ integral by the unramified trace pairing, or
by testing a power basis with invertible embedding
matrix. Thus $v$ has a single entry $\pm1$.
The full $\tau$-odd space on induction is then
carried isometrically into induction by $V_2$.
By the disjoint levels at conductor four in
Lemma~\ref{li:shell}, $PS_2$ kills this space.
It follows that $p$ is $\tau$-invariant, impossible.

For $h=6$ we have $2\pi\mathcal O\subset A_2$.
The same argument gives integrality of $B(\pi d)$.
Testing $d\in\mathcal O_F$ gives
$u_a+\mathrm i s v_a$ integral at two for every $a$.
As $(1+\sqrt{-3})/2$ generates the unramified
quadratic extension locally, this means
$2u_a,2v_a,u_a-v_a\in\Z$. Also
$v_0+v_2$ is integral by the two eigenvalues above.
Hence $v_0-v_2$ is integral. Modulus one again
gives the excluded isometry on the odd part, so
$v_0=v_2$. The two eigenvalues now force the row
$v$ to have two equal entries $\pm1/2$ on one
opposite pair and two zeros. By the congruence,
norm bound and sum, $u$ has $1/2$ on that pair
and zero elsewhere. Thus $u_0-u_2=0$.

The $V_2$ expectation on the pair over fifteen
is therefore zero. The mass there through level
two is at most $1/2$, since the expectation is
the mass through level two minus that on the
next level, by \eqref{li:trivial}. At five
the $S_2$ expectation belongs to $[-1/2,1]$ and
is integral by $C(\sqrt5)$. It cannot be one by
the common mode argument. Thus it is zero and
$\sqrt5|\widehat p_5|\le2/3$ by the averaging
argument of Lemma~\ref{lem:octbinarycap}.
Also $\widehat z_5=-\widehat p_5$.
At $12,60$ both the first and third columns vanish
on the corresponding modes, since the second
rotation attains modulus one locally at two.

Finally use $p+z/10$ at zero. The bound at fifteen
can be halved by the level mass, as both terms
use the dyadic Weyl operator. Thus inversion gives
\[
 1-1/70-10^{-9}\le
       \frac1{\sqrt{15}}+
       \frac{2\sqrt{1+1/100}}{\sqrt{20}}+
       \frac{3}{5\sqrt5}<.977 .
\]
This contradiction proves Proposition~\ref{prop:oct60base}.%

\section{Rational signed codegrees and the remaining small pairs}
\label{sec:quarticsignedrows}

Assume that all four signed complementary codegrees
are rational. Thus $s<t$ by Corollary~\ref{cor:qsignedbeta}.
For an involution $j$ keep the notation of
Lemma~\ref{lem:qsignedtiny}. Set $N=\operatorname{lcm}_i f_i$
and $T=Nt$.

\begin{proposition}\label{prop:qsignedrows}
Suppose $x\le10^{-20}$. Then $q_j/q_0$ has degree
four, and
\[
  d\in\{5,8\},\quad N\le1470,\quad T\le656,\quad
  J>.076,\qquad Z>.05 .
\]
Some nonidentity element of $G$ fixes all the $\beta_i$.
The possible fields with distinguished involution
belong to a list of $33$ biquadratic and $12$ cyclic
cases.
\end{proposition}

\begin{proof}
Use the signed lengths of
Proposition~\ref{prop:qsignedlength} and the
constant Fourier coefficients of
Section~\ref{sec:quarticsignedsame}.
We no longer use either of the unit tests for the
equality $q_j=q_0$, or the estimate on $H$ there.
In the discriminant test ignore the prime two.
For each odd prime outside the repeated lengths
the valuation of $\prod f_i$ is even, with the
possible exception of five at $d=5$.
Indeed use \cite[Lemma~2.3]{R7} and Proposition~\ref{li:conductor}.
In a biquadratic field the ramification index is at most
two at odd primes, so $N_K(E)$ has even valuation
there. In a cyclic field the index can only be four
at a prime ramifying already in its quadratic subfield.
For $d=12$ the cyclic case does not occur.
The discriminant of $K$ is a square up to $d$
in the cyclic case and a square in the biquadratic case.

When the group sums $b$ at all repeated lengths equal
the multiplicities, all $\beta_i$ are rational integers
by AM--GM. In this case use the following residue test.
For any prime $l\mid N$ at most one residue $c$ modulo
$l$ can give a nonintegral sum at $l$ in
\[
                 \sum_{\beta_i\equiv c\bmod l}1/f_i .
\]
In fact use the tuple of the four $X_g$ modulo the
maximal ideal at a splitting place. On the signed
complement it gives constant tuples with the indicated
residues. The four dimension tuples are translates
of each other, hence meet at most one such constant
tuple. Every other group is a union of geometric
blocks and has integral mass locally.

The calculation in \rankfile{checks/quarticsignedrows.py}{\nolinkurl{checks/quarticsignedrows.py}}
starts with $3045$ length lists, each carrying the
eligible values of $d$. Apply the first-column tests
of Section~\ref{sec:quarticsignedsame}, the residue
test just given and finally the matrix completion
\eqref{eq:qsignedseven}. The counts are $21138,5265,174$.
Here the four lengths cannot all be odd, since they
would all transfer by Theorem~\ref{li:transfer},
giving $s=t$. The last rows have $d,N,T$ as stated.
Each has at most one repeated group with $b$ greater
than its multiplicity, and this multiplicity is at
most three. The only possible irrational $\beta_i$
therefore form a single quadratic pair, proving
the assertion about their stabilizer.

\paragraph{The ratio.}
Theorem~\ref{thm:qsignedsame} excludes $q_j=q_0$.
If the ratio is quadratic, use the first part of
Proposition~\ref{prop:qsignedratio}, through the
integrality of $tV,sV$, which only needs
$x\le10^{-20}$. Run over $1\le V<570$ with those
integral values. The square class of $V(V+4)$ gives
the second quadratic field, determining the third.
At their two conductors $g$ we require
\[
           g\big(t\sqrt{V/(V+4)}-2x\big)^2\le(g,4)
\]
by Theorem~\ref{li:fourier}. No row passes.

The ratio is therefore quartic. With $r=u/v$ and
$R=z/y$, use $T_0=1/r+r-2$, $T_i=R+1/R-2$ and
$L_1,L_2$ as in Lemma~\ref{lem:qsignedgram}.
The estimate
\[
 x(t-x)(T_0-T_i)^2=tL_2-L_1^2\ge1/N
\]
and $R<19000$ give $r<10^{-8}$.
In particular
$Z(B-C)\ge(1-r)(J-x)$, and $yB<s-J$.
Thus
\[
 J\ge\frac{s-\sqrt{(2-\sqrt d(t+Q-10^{-9}))/(\epsilon d)}}2,
 \qquad
 Z\ge\frac{tJ}{2s-J}-10^{-6}
\]
with $\epsilon=2$ at five and one at eight.
For the first estimate use the pair projection in
Lemma~\ref{lem:qsignedtiny}. For the second, use
$2y=t-x-Z$ and $J<s$. The calculation gives the
stated lower bounds even when using the first one
for $J$ in the second estimate.

\paragraph{The conductors.}
Write $b,c$ for the remaining two conductors.
For $g=b,c$ the Fourier modulus of $q$ is at least
$Z-x$. Use the preceding lower estimate for $Z-x$,
still valid with the indicated slack, and call it $W$.
By Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic},
\[
  gW^2\le(g,4),\qquad
  |\widehat p_g|\le B_g=
  \begin{cases}
    1/\sqrt g&g\text{ odd},\\
    \sqrt{(2-\sqrt g W)/g}&g\text{ even}.
  \end{cases}
\]
Require $2J-4x\le B_b+B_c$ by taking the difference
at $0,j$. Hence $\min(b,c)<350$. Use the conductor
list of Section~\ref{sec:ncquartic} with this bound.
All lower and upper estimates are rounded outwards
in multiples of $10^{-10}$, allowing one step in
place of $4x$ or $2x$. This gives the indicated list.
\end{proof}
\section{The unit traces at a small signed pair}
\label{sec:quarticsignedunits}

\begin{theorem}\label{thm:qsignedunits}
If the four signed complementary lengths are
rational, every involution $j$ has
\[
                        q_0+q_j>10^{-20}.
\]
\end{theorem}

\begin{proof}
Suppose $x\le10^{-20}$ as in
Proposition~\ref{prop:qsignedrows}. The calculations
are in \rankfile{checks/quarticsignedunits.py}{\nolinkurl{checks/quarticsignedunits.py}}
and \rankfile{checks/quarticsignedunits.cc}{\nolinkurl{checks/quarticsignedunits.cc}}.

\paragraph{Two bounds for the norm.}
By Theorem~\ref{thm:qsignedpair} we have
$v\ge x/2\ge 10^{-820}/2$. Choose $h\ne0$ fixing
all $\beta_i$. Then $X_0-X_h$ vanishes on the
signed supplement. With $P$ the minimal polynomial
of $\alpha$, the polynomial trace formula of
Section~\ref{sec:quartictracedual} gives
\[
                   E\mid(\alpha-h\alpha)P'(\alpha).
\]
Consequently $\mathcal N=N_K(E)$ satisfies
\[
          \mathcal N\le (2\cdot10^{820})^8 M^8,
       \qquad M=\begin{cases}
             10^3&K\text{ biquadratic},\\
             10^5&K\text{ cyclic}.
                    \end{cases}
\]
Indeed the three differences involving $A$ in the
discriminant are at most $2\cdot10^{820}$, all
other differences at most $M$ by
Lemma~\ref{lem:qsignedtiny}. The first factor on
the right of the divisibility contributes two
differences of each kind.

We also use \eqref{eq:qheightcost} in the signed
order, replacing $D$ by $E$ and taking $Z=1$ and
$H=N$ in that formula. Thus $\mathcal N^{1/4}$ is
bounded by $N$ times the product of the local
separation factors. We finish in each field type
by the same test. Put
\[
 U=U_j,\qquad L=\Tr_K\big(q(U+U^{-1}-2)\big)\in\Z .
\]
Since $T=Nt$, the reduced denominator of $L/t$
must divide $T\le656$.

\paragraph{Biquadratic fields.}
Index the three conductors by their fixing
involutions and use
\[
 R_g^2=\frac{E E_g}{E_l E_k},\qquad
 R_g=\frac{a_g+b_g\sqrt{d_g}}{2\sqrt m},
 \qquad \{g,l,k\}=G\setminus\{0\},
\]
where $E_g=g(E)$. The three primitive quadratic
factors have a common squarefree norm $m$ as in
Proposition~\ref{prop:qsignedheight}. Determine
the possibilities by the least totally positive
quadratic units above one in each field. The norm
is one at even powers, and at odd powers it is
the squarefree part of two plus the least trace.
This gives $m=1$ throughout, with also $m=2$
at $(d,b,c)=(8,28,56)$. Here the order of $b,c$
is immaterial. We have
\[
 R_j=\sqrt{yz/(uv)},\qquad R_i=\sqrt{z/(ry)},
                 \qquad R_k=\sqrt{y/(rz)}
\]
when $y\le z$ as before. All three exceed one
since $r<10^{-8}$ and $z/y<570$. In particular
\[
 10^{17}<a_j<10^{3301},\qquad
 10^{16}\max(a_i,a_k)\le a_j,\qquad
                     1/1200\le a_i/a_k\le1200 .
\]
Indeed $R_j/R_i=y/v$, $R_j/R_k=z/v$ and
$R_j^2=(yz)^2\mathcal N$.

For each $g$ put $G_g=\gcd(b_l,b_k)$ and
$G_*=\prod_g G_g$. As $U_g=R_lR_k$,
the separation estimate of
Proposition~\ref{prop:qsignedheight} again gives
\[
           \mathcal N\le(N\Delta G_*)^4,\qquad
                      a_j\le(2000\Delta G_*)^2 .
\]
At $m=2$ the factor $1/\sqrt m$ in the difference
only decreases its valuation. For the second estimate
use $a_j\le2\sqrt m R_j$, $yz\le t^2/4$.

Here are details for applying the large bound
without a three-dimensional search over the full
range. Generate each list of $a_g,b_g$ by the
quadratic recurrence up to $a_g\le10^{3301}$.
Take the maximum $B_*$ of $\gcd(b_i,b_k)$ over
the pairs with the ratio of $a_i,a_k$ in the
displayed interval. For fixed $d,m$, let $P_*$
be the product of all positive $b_g$ in the lists
at all the other conductors needed for this $d,m$,
using each conductor just once. Then
\[
        G_*\le B_*^2\gcd(b_j,P_*).
\]
Indeed $\gcd(b_j,b_i)\gcd(b_j,b_k)$ divides
$\gcd(b_j,b_i b_k)\gcd(b_i,b_k)$, and the two
conductors are distinct.
One may compute the remainders of $P_*$ on a binary
tree, grouping the $b_j$ in halves, reducing modulo
the product in each half and continuing to singletons.
For $(d,m)=(8,2),(8,1),(5,1)$ the lists at $j$
have lengths $4312,4311,7897$ and the largest
$\gcd(b_j,P_*)$ have binary lengths $113,766,664$.

Use the resulting upper bound on the binary length of
$a_j$ from $a_j\le(2000\Delta B_*^2\gcd(b_j,P_*))^2$.
It is at most $1069$. Within this range take the
triples with $a_j\ge10^{17}$ and the indicated
ratios, rounding the lower endpoint $a_i/1200$
downwards. Of $4980685$ triples only $983$ pass
the inequality with the actual $G_*$.
To compute $L/t$ put $(a,b_0)=(a_j,b_j)$,
$(c_0,h_0)=(a_i,b_i)$ and $(e,f)=(a_k,b_k)$.
Since the four weights are proportional to
$1,R_iR_k,R_jR_k,R_jR_i$, taking the rational
parts of numerator and denominator gives
\[
 \frac Lt=
 \frac{2((c_0^2-2m)(e^2-2m)-4m^2)
 +(c_0+e)((c_0e-4m)a-\sqrt\Delta\, b_0h_0 f)}
 {2m(4m+c_0 e+a(c_0+e))}.
\]
Every denominator after reduction is above $660$.

\paragraph{Cyclic fields.}
Use $R=E/E_j$ and a generator $\sigma$. Then
\[
 10^8<R,\qquad 1/19000\le\sigma R\le19000,\qquad
                10^{40}R<\mathcal N<10^{6603}.
\]
Indeed $R=1/r$, and $\mathcal N=R/(v^2 yz)$.
With $e,f$ the last two coordinates of $16R$,
$g=\gcd(e,f)$ and $r_0$ the mean of the squares of
the two cyclic radicals, the three separation costs
give
\[
                 \mathcal N\le H=(1500(r_0g)^3)^4
\]
as in Proposition~\ref{prop:qsignedheight}.
Enumerate $R$ by the two relative units and the
binary logarithm bounds there, with exponent bound
$\lfloor\log(10^{6610})/\log L_0\rfloor$ for
$L_0=\lfloor U_*+1/U_*\rfloor-1$ and relative
generator $U_*$. For the two logarithms of $R,\sigma R$
use the intervals $[26,\lceil\log_2(10^{6610})\rceil]$
and $[-15,15]$ in base two. Since $R>10^8$ and
$\sigma R,(\sigma R)^{-1}\le19000$, the four conjugates
have sum less than $4R$. Of $362893$ iterations only
$294$ satisfy the necessary conditions
\[
              H\ge10^{48},\qquad
                     4H\ge 10^{40}\Tr_K R .
\]

Finally $\lambda=yz/(uv)$ is a totally positive
unit of norm one in the quadratic field, and
$10^{34}<\lambda<H$. Write
\[
 R+R^{-1}+2=W=(a+b\sqrt d)/8,\qquad
 \lambda=B^2/m,\qquad B=(l+k\sqrt d)/2
\]
with $m$ the squarefree norm of $B$ as before.
Write a prime for conjugation there. Then
\[
 \omega=\frac{t-x}{x}=\sqrt{\lambda W'/W}
        =\frac{B W'}{\sqrt{m WW'}},\qquad
         L/t+4=\frac{W+\omega W'}{1+\omega}.
\]
The square root is rational. Indeed it equals
$BW'/\omega$ in the quadratic field and is fixed by
conjugation since $BB'=m$ and $\omega\omega'=1$.
Use all traces of $\lambda$ between $10^{34}$ and
$H+1$ and the square test on $m(a^2-db^2)$.
After the denominator bound $660$ only one entry
remains, with faithful conductor $95$ and
denominator $553$. It divides none of the eligible
numerators of $t$ in that field.
\end{proof}
\section{The dyadic Weyl entry at conductor 60}
\label{sec:oct60low}

\begin{proposition}\label{prop:oct60low}
For $K=\Q(\zeta_{60})^+$, the only remaining
values of $v_2(D)$ are $4,9/2,5,6$.
\end{proposition}

We continue Section~\ref{sec:oct60base}. We exclude
$h=8,10,24$, using
\rankfile{checks/oct60low.cc}{\nolinkurl{checks/oct60low.cc}},
\rankfile{checks/oct60low.py}{\nolinkurl{checks/oct60low.py}} and
\rankfile{checks/oct60low.txt}{\nolinkurl{checks/oct60low.txt}}.

\subsection{Two local rows}

On the modes of conductors $15,5$ write $r_d,v_d$
for the respective eigenvalues of the induction
compressions of $S_2,V_2$. On the three modes of
conductors $12,20,60$ write $\mathrm i s_d,\mathrm i w_d$.
Use one value for each conjugate pair by symmetry.
All ten parameters are real dyadic rationals.

The vacuum coefficient of $S_2$ is
\[
        \tfrac18(1+2r_{15}+r_5+
                    \mathrm i(s_{12}+2s_{20}+s_{60})).
\]
Its squared modulus has valuation $-2-h/2$ by
Lemma~\ref{lem:localentry}. We also use the integral
column and second parity tests of
Section~\ref{sec:oct60base}. Write $E_0,E_{15},E_5$
temporarily for the three Fourier projections on
$F=K^\tau$. Thus $4E_0,4E_{15},4E_5$ are
\[
       1+\sigma+\sigma^2+\sigma^3,\qquad
       2(1-\sigma^2),\qquad 1-\sigma+\sigma^2-\sigma^3 .
\]
For $a=b+sc$ with $b,c\in F$, the vacuum entry
$C_0(a)$ is
\[
    (E_0+r_{15}E_{15}+r_5E_5)b+
       \mathrm i s(s_{12}E_0+s_{20}E_{15}+s_{60}E_5)c .
\]
The same formula with $v,w$ gives $B_0(a)$.
Here $s=\sqrt3$. The automorphism $\kappa$ on
$K$ is $\sigma\tau$, since $-7$ is one modulo
four and eight modulo fifteen.

For detail on the enumeration, $64\mathcal O\subset A_2$.
Testing these two formulas at $64$ times
\[
          x^2-\sigma^2x^2,\quad \sqrt5,\quad s,\quad
           s(x^2-\sigma^2x^2),\quad s\sqrt5
\]
bounds all denominators by $64$, as these five
inputs before scaling are dyadic units. Take
$1,x^2,x^4,x^6$ as integral basis of $F$ at two.
For $X,Y\in F$ integrality of $X+\mathrm i sY$
means integrality of $X+Y$ and $2Y$. Indeed use
the integral basis $1,(\mathrm i s-1)/2$ over $F$
and both primes at two. Test the two vacuum
formulas on an order basis, multiplying by $12$
to clear the projectors and the denominator in
$c=s(a-b)/3$. Solve the congruences
\[
   12C_0(a)\equiv0\pmod4,\qquad
   12B_0(a)\equiv12C_0(\kappa a^2)\pmod8
\]
by row reduction, with the second right side
carried along. For $C_0$ take $-1/2\le r_d\le1$
and $|s_d|\le1/2$ by local compression.
The counts including the choice of order are
\[
 \begin{array}{c|rrr}
          h&8&10&24\\\hline
   C_0\text{ integral}&298&212&245700\\
   \text{also the vacuum valuation}&130&112&0 .
 \end{array}
\]

For the first two codes of Section~\ref{sec:oct60base},
$r_5=r_{15}=1$ would make $e_0+e_\tau$ fixed by
$S_2$. Its full $S$-image would be integral at two,
so $p+\tau p$ would be integral. But in $q=b+sc$
the coefficient $b$ is a unit. Otherwise
$\sigma q/q$ would belong to $\mathcal O_F+2\mathcal O$,
contrary to the square class test. Thus $p+\tau p$ has
valuation $-n$. For the last eight codes $r_5=1$
is already excluded. When both kinds of codes are
possible we use the weaker conditions of the first.

\subsection{Joint costs}

We give the improved costs in \eqref{eq:octdual}.
For a mode write $a,b,c$ for its arguments and
use the level projections of Lemma~\ref{li:shell},
again denoted by $E_j$. At $15,5$ let $t$ be
the mass through $E_1$ at two, with $r=r_d,v=v_d$.
The masses on the invariants, the rest of $E_1$
and $E_2-E_1$ are
\[
          (2r+t)/3,\qquad 2(t-r)/3,\qquad t-v
\]
by \eqref{li:trivial}.
Thus $-1\le v\le1$ and
$\max(r,-2r,v)\le t\le(1+v)/2$.
Set
\[
 L_{15}(u)=\max\{|ua-\mathrm i b|,3|uc|/2\},\qquad
 L_5(u)=\max_j|j(ua-b)-uc|.
\]
Here $j=1,-1/3$ unless we impose the local
invariance at three in the last eight codes, when
$j=1$ alone suffices. As in
Lemma~\ref{lem:octbinarycap}, a valid cost is
\[
      \tfrac13(2r+t)L_d(1)+\tfrac23(t-r)L_d(-1/2)
                          +(t-v)|b|,\qquad t=(1+v)/2.
\]
Indeed on the third space only the second rotation
can contribute. The cost increases with $t$.

At $12,20,60$ put $A=2|s_d|,\ B=|w_d|$.
These are lower bounds on the masses on $E_2$
and $E_3-E_2$ respectively, by the local
compression estimates of Lemma~\ref{li:shell}.
In particular $A+B\le1$. If all three $B$ equal
one, $p$ would be fixed by $\tau$, as in
Section~\ref{sec:oct60base}. Put
\[
 R_{12}=R_{60}=\max\{|a|,3|c|/2\},\quad
 R_{20}=\max_{j=1,-1/3}|ja+\mathrm i c|,\quad
 T=2|b|.
\]
A valid cost is
\[
                A R_d+B T+(1-A-B)\max(R_d,T).
\]
In fact the first and third columns use only $E_2$,
and the second only $E_3-E_2$. On each space apply
the estimate of Section~\ref{sec:octthird}, multiplying
by the mass since the two conjugate modes have
equal mass. This last equality follows also from
the rationality of the level projectors by Galois
covariance. Both cost formulas therefore apply with
complex $a,b$ as needed in \eqref{eq:octdual}.

After the second parity and mass tests the numbers
of distinct patterns are $33,2$ at $h=8,10$.
A pattern records $r,v,A,B$ and whether we impose
the invariance at three. Test \eqref{eq:octdual}
with only the auxiliary weights $x,y,h'$ nonzero,
chosen from
\[
       (11,2,3),\ (1,1,0),\ (3,0,1),\ (0,1,0),\
                         (5,2,1),\ (3,2,1).
\]
A positive lower bound excludes the pattern.
Only two remain, both at $h=8$, with
$(r_{15},r_5)=(1/2,1)$, both $v=1$, all $A=0$,
and $(B_{12},B_{20},B_{60})$ equal to
$(0,1,0)$ or $(1,0,1)$.

Use the same secants and tangent as in
Section~\ref{sec:oct60base}, without subdivisions.
The \rankfile{checks/oct60low.txt}{data} for each pattern give the lower bound $l$
for $z_0-2^{-450}$ and its test, the interval
endpoints and their fourteen tests, the secant
test, then the tangent and its test. In order,
$l=.1092,.1054$. In each case the secant gives
$E_*<3.2$, whereas mixed signs give $E_*>4$.
The tangent gives $E_*+t z_0>3$, whereas
$B(u)+tu<2.9$ at $l,1/7$ in \eqref{eq:octpure}.
This proves Proposition~\ref{prop:oct60low}.%

\section{Matching the two sets of four signed characters}
\label{sec:quarticsignedmatching}

Keep the notation of Section~\ref{sec:quarticsignedgrid}.
We allow all complementary lengths and evaluations.
Let $C$ denote the discriminant of the minimal polynomial
of $\alpha$, and put
\[
                    H=\frac{N_K(E)}{\prod_i f_i}.
\]
This is a positive integer because each $f_i$ divides
$E$ and all the codegrees are $d$-numbers.

\begin{proposition}\label{prop:qsignedmatching}
We have $H\mid C$. If no pair $(f_i,\beta_i)$ generates
$K$ then $N_K(E)\mid C^2$. In general, if $H>1$,
\[
              N_K(E)\mid C^3(H-1)^4,\qquad N_K(E)<C^7 .
\]
In all three assertions one may replace $C$ by the
following divisor $C_*$. Put $U_l=E/l(E)$ on the
dimension component. At a rational prime $p$ choose
a valuation $v$ with $v(p)=1$ and set
\[
 d_j=\min_{\substack{g\in G\\ W\in\{\alpha\}\cup\{U_l:l\in G\}}}
                  v\big(g(W-jW)\big),\qquad
 L=\sum_{j\ne0}d_j,\qquad v_p(C_*)=4L.
\]
\end{proposition}
\begin{proof}
The definition is independent of the chosen place,
$4L$ is integral, and $4L\le v(C)$ by taking the
differences of the four conjugates of $\alpha$.
Put $e=v(E)$. Use integral signed classes with
dimension evaluations $gW$ in the minimum, taking
$X_g$ and $U_{g+l}/U_g$ respectively. Their evaluations
on a complementary character are obtained by replacing
$\alpha,E$ by $\beta_i,f_i$ by simultaneous induction.

Take their linear combination $Z$ with independent
indeterminates as coefficients. Use the Gauss valuation,
the minimum valuation of the coefficients. Thus the four
dimension values $a_i$ have $v(a_i-a_j)=d_{j-i}$,
and $v(\prod_{j\ne i}(a_i-a_j))=L$.
Write $b_i$ for the supplementary values.
The two moment matrices of orders zero to three are
\[
 A=\sum_i\frac{m(a_i)m(a_i)^t}{E_i},\qquad
 B=\sum_i\frac{m(b_i)m(b_i)^t}{f_i},\qquad
 m(T)=(1,T,T^2,T^3)^t .
\]
Their sum is integral, by taking unit coefficients
of powers of $Z$. By the Vandermonde determinant
$v(\det A)=4L-4e$. Expanding $\det((A+B)-B)$,
each term needs at most one denominator $f_i$ from
each rank-one summand, proving $v(H)\le4L$.

If all the pairs lie in proper subfields, take
at most two distinct involutions so that each pair
is fixed by at least one of them. For each chosen
$j$ take the difference in the definition of $d_j$
attaining the minimum on the principal row. Its
class vanishes on every complementary pair fixed
by $j$. Multiply the differences together and by
$\prod_{i\ne0}(Z-a_i)$. Its integral unit coefficient
comes just from the principal row, giving
$e\le L+\sum_j d_j\le2L$.

Otherwise the complement is a single orbit. Index it
by $G$ so that the $b_i$ are conjugates and write
$f_i=i(F)$, $f=v(F)$. Suppose $e>3L$. By Vandermonde
inversion $v(A^{-1})\ge e-2L$ entrywise. Thus
$A^{-1}B$ reduces to $-I$ and $v(\det B)=v(\det A)$.
Writing $L'=v(\prod_{j\ne i}(b_i-b_j))$, independent
of $i$ by permuting the indeterminates, gives
$f-L'=e-L$, so $L'\le L$.

Each $b_i$ satisfies
\[
                   v\Big(\prod_j(b_i-a_j)\Big)\ge f-L'=e-L
\]
by taking the unit coefficient of the product of the
corresponding linear factors in $Z$ and the three
factors $Z-b_j$ with $j\ne i$. The same inequality
holds on exchanging the two sets. For a closest $a_k$
to $b_i$, all the other differences have valuations
at most $d_{j-k}$, so $v(b_i-a_k)\ge e-2L>L$.
Thus the matching is unique in both directions.
It commutes with translation by permutation of the
indeterminates. Write it as $a_i\leftrightarrow
b_{i+l}$ with $l$ independent of $i$. The differences
within each orbit now have the same valuations,
so $L'=L$ and $f=e$.

Finally take the unit coefficient of
$\prod_{j\ne i}(Z-a_j)$. Replacing each $b_{j+l}$
by $a_j$ in the numerator of its supplementary term
costs an error of valuation at least $-2L$, since
the arguments differ by valuation at least $e-2L$.
The only surviving numerator has valuation $L$.
Hence
\begin{equation}\label{eq:qsignedmatch}
               v(1+E_i/f_{i+l})\ge e-3L \qquad(i\in G).
\end{equation}
Multiplication gives $v(H-1)\ge e-3L$. This last
estimate also holds if $e\le3L$, proving the result.
\end{proof}
\section{Two large signed supplementary lengths}
\label{sec:quarticsignedsecond}

\begin{proposition}\label{prop:qsignedsecond}
Suppose $s\ge t$, $E\ge10^9$ and the four signed
supplementary labels are conjugate. At most one
of their codegrees is at least $10^7$.
\end{proposition}
\begin{proof}
Write $q=1/E$, $r=1/F$ for a supplementary codegree
$F$, and $y,z$ for the corresponding values of the
second-indicator sum divided by $E,F$. These entries
belong to $K$ by \cite[Lemma~7.1]{R7}. Their conjugates
indexed by $G$ give all entries on the two orbits,
with repetitions if needed. We have
\[
 \Tr_K(q+r)=\Tr_K(y+z)=1,\qquad T:=t+Q=\Tr_K(q+y).
\]
Take $F$ largest and suppose $r_0,r_j\le10^{-7}$
for $j\ne0$.

For a nontrivial mode $\eta$ of conductor $g$, put
$P_g=|\widehat p|$, $A_g=|\widehat q+\widehat y|$,
$B_g=|\widehat r+\widehat z|$ with the hats at $\eta$.
Use Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic} in the form
\begin{align*}
 g|\widehat r|^2&\le(g,4),\qquad gP_g^2\le(g,2),\\
 A_g&\le2/\sqrt g-\lambda_g\sqrt g P_g^2,\\
 A_g^2+B_g^2+\mu_g P_g^2&\le h_g^2 .
\end{align*}
Here $\lambda_g=1$ for even $g$, and at odd $g$
use two for $\eta(2)=-1$, zero otherwise.
For $\eta(2)=\pm\mathrm i$ improve $2/\sqrt g$ to
$\sqrt{2/g}$ by the same odd estimate with both
coefficients one. Take $\mu_g=2$ and
\[
     h_g\sqrt g=\begin{cases}
      2 & 4\mid g\ \text{or}\ \eta(2)=-1,\\
      \sqrt5 & \eta(2)=\pm\mathrm i,\\
      3 & \eta(2)=1 .
     \end{cases}
\]
Indeed use $2S+ST^2S$ on the raw signed dimension mode.
At five we may take $\mu_5=4$. Use the signed minus
source of Corollary~\ref{li:dyadic} with $S+ST^2S$.
Its projection on signed minus induction has squared
length $A_5^2+B_5^2$ by \cite[Lemma~7.1]{R7}.
Between the twist-square fixed types the sum vanishes
on the dyadic $+1$ component of Corollary~\ref{li:dyadic}, since
$\eta(2)=-1$. On the rest its norm is at most
$2/\sqrt5$, and the omitted component costs squared
length at least $5P_5^2$.

Put $m=r_0+r_j$. Then $|z_0+z_j|\le\sqrt{8m}$.
Fourier inversion at the two small entries and at
the principal dimension entry gives
\begin{align*}
 1-t&\le k|\widehat r_d|+2m,\qquad
 2-T\le kB_d+.0026,\\
 T&\le\sum_g A_g+.0004,\qquad
        s\le\sum_g P_g+4\cdot10^{-9}.
\end{align*}
For an involution take $k=1$ with $d$ the conductor
fixing $j$. At a generator take $k=\sqrt2$ with $d$
the faithful conductor, using the two perpendicular
components. The errors use $2m+2\sqrt{8m}$ and
$4q_0+4\sqrt{8q_0}$. Both sums count the three
nonprincipal modes.

\paragraph{An involution.}
Write $b\le c$ for the other conductors and
$C_0=2/\sqrt b+2/\sqrt c$. We need
\[
                   1.997\le C_0+\sqrt2\,h_d
\]
by adding the two bounds with $T$.
In a biquadratic field $bc\ge d$, so $d<100$ by
$1.997\le2/\sqrt5+2/d^{1/4}+3\sqrt{2/d}$.
Also $b<31$ since $h_d\le2/\sqrt5$.
Taking positive fundamental discriminants $d,b$
in these ranges and the discriminant $c\ge b$ of
their product field's third quadratic subfield
gives the first six rows of the table below.
For cyclic fields $d\mid b=c<31$ gives the last two
rows. Here use the improved coefficient at odd $b$
with $d\equiv5\bmod8$, since $\eta^2$ is quadratic
of conductor $d$. At fifteen this gives
$2\sqrt{2/15}+2\sqrt{2/5}<1.997$ and at seventeen
$s\le3/\sqrt{17}+4\cdot10^{-9}<t$.

Put $R_0=\sum(\lambda_g\sqrt g)^{-1}$ over the
two remaining modes with $\lambda_g>0$, and
$w_0=\sum1/\sqrt g$ over those with $\lambda_g=0$.
Cauchy--Schwarz gives
\[
 T\le C_0+A_d+.0004-
      \frac{(s-w_0-P_d-4\cdot10^{-9})_+^2}{R_0}.
\]
For any $u\ge1$, put $v=\sqrt{1+u^2}$ and use
\[
 A_d+uB_d\le v\sqrt{h_d^2-\mu_dP_d^2}
                    \le v h_d-v\mu_dP_d^2/(2h_d).
\]
Taking $u=1$, adding and completing the square gives
\[
  1.997\le C_0+\sqrt2h_d-
    \frac{(1-\sqrt{(d,4)/d}-w_0-.00001)_+^2}
          {R_0+\sqrt2h_d/\mu_d}
\]
since $s\ge t$. The upper bounds on the right are
\[
\begin{array}{c|c@{\qquad}c|c}
(d,b,c)& &(d,b,c)&\\\hline
(5,8,40)&1.920&(5,12,60)&1.685\\
(5,13,65)&1.664&(8,5,40)&2.114\\
(17,5,85)&1.417&(40,5,8)&1.465\\
(5,20,20)&1.760&(8,16,16)&1.915
\end{array}
\]
For $(8,5,40)$ take $u=2$, so the left side
before removing $t$ is at least $3-t-.006$ by
$T\le1+t$. Completing the square also in $t$ gives
\[
 2.994\le C_0+\sqrt5h_8+
       (R_0+h_8/\sqrt5)/4+4\cdot10^{-9}<2.967 .
\]

\paragraph{A generator.}
Write $b$ for the quadratic conductor, so $b\mid d$.
Now
\[
  1.997\le2/\sqrt b+\sqrt6\,h_d
\]
by bounding $2A_d+\sqrt2 B_d$.
At even $d$ use $d\ge16$, and $d\ge20$ at $b=5$.
At odd $d$ with $\eta(2)=\pm1$ we have $b\ge17$
since $b\equiv1\bmod8$. Thus $d\ge33$ or $d=b=17$,
where $2^4=-1$ in the residue field gives
$\eta(2)=-1$. Both bounds are impossible.
For $\eta(2)=\pm\mathrm i$, use
$2/\sqrt{13}+\sqrt{30/15}<1.997$ when $b\ge13$.
Thus $b=5$ and $d$ is an odd multiple of five.
This leaves just
$(b,d)=(5,15)$.
Here use also $s\le P_5+2P_{15}+4\cdot10^{-9}$
and $s\ge t\ge1-\sqrt{2/15}-2m$.
Keeping the two square penalties as above gives
\[
 1.997\le 2/\sqrt5+\sqrt6\,h_{15}-
 \frac{(1-\sqrt{2/15}-.00001)^2}
      {1/(2\sqrt5)+4h_{15}/\sqrt6}<1.965 .
\]
\end{proof}
\section{Rational signed codegrees at a cyclic generator}
\label{sec:quarticsignedgenerator}

\begin{theorem}\label{thm:qsignedgenerator}
If the four signed complementary formal codegrees
are rational, every nonprincipal reciprocal $q_i$
satisfies
\[
                       q_0+q_i>10^{-20}.
\]
\end{theorem}
\begin{proof}
Take the least nonprincipal $q_i$.
By Theorem~\ref{thm:qsignedunits} we need only
treat a generator. Use the notation
$(u,v,y,z),(a,A,B,C),(ua,J,w,k)$ of
Theorem~\ref{thm:qsignedcycle}, with $v=q_i$,
and suppose $x=u+v\le10^{-20}$. We have $s<t$.
The same argument with $n=\tau(X_1)-1\ge0$
and $\tau(X_3)\ge1$ gives
\[
 y>z,\qquad A,C>B>a,\qquad n\le(y-z)s/z.
\]
Indeed the complementary contribution to each unit
coefficient is still $1-s$, by rationality of the
lengths. Write $H=\Tr_K(q\alpha\,i(\alpha))$.
Here the possibilities for $H$ depend on the
complementary evaluations, and $n$ may vanish.

\paragraph{The lengths and evaluations.}
Use $Q,Q_*$ as in Lemma~\ref{lem:qsignedtiny}.
At the faithful conductor $b$ the estimates for
$|\widehat q_b|,|\widehat Y_b|$ of
Theorem~\ref{thm:qsignedcycle} give
\[
              t+Q\le2\sqrt{2/b}+10^{-8}.
\]
At odd $b$ each summand is at most
$\sqrt{2/b}+10^{-8}$. Since $t+Q\ge1/2$,
we have $b\le32$. The cyclic list gives
$b=15,17,16,20$ with quadratic conductors
$5,17,8,5$ respectively. At the odd conductors
$t,Q\le.366$ and $t+Q\le.731$.
At the even ones $t+Q<.707107$. Thus
$.3<t<.57$ by $Q\ge Q_*$, and $s>.24$ by
$t+Q\ge6s^2-6s+2$. The proof of
Proposition~\ref{prop:qsignedlength} applies with
the same bounds, using the weaker simultaneous caps
$.448,.895$ for the odd conductors.

Use \rankfile{checks/quarticsignedgenerator.py}{\nolinkurl{checks/quarticsignedgenerator.py}}
with the first columns, residues and matrix tests
of Proposition~\ref{prop:qsignedrows}. In the
discriminant test the only possible exceptional odd
prime is now five at $15,20$ and seventeen at $17$.
Use the respective caps on $t,Q$ and on $t+Q$
\[
 \begin{array}{c|cccc}
 b&15&17&16&20\\\hline
 t,Q&.366&.344&.570&.545\\
 t+Q&.731&.687&.708&.633
 \end{array}
\]
retaining the bound $.707107$ in both even cases.
Group the conductors by parity during the tests,
as only the caps and the discriminant condition
depend on $b$ here. The numbers of length lists,
first columns, residue survivors and completions
are $3689,4563,1819,94$. For three sixes the
sum of indicator evaluations is four and the
remaining evaluation exceeds $-2$. The splitting
argument for the second line of
Section~\ref{sec:quarticsignedsame} applies verbatim,
contradicting the off-diagonal bound.
This leaves twenty rows at sixteen and one at twenty.

Each group of equal length has multiplicity at most
three. Use
\[
             H+\sum_i\beta_i\sigma(\beta_i)/f_i\in\Z
\]
where $\sigma$ is the chosen generator. At group
sum equal to multiplicity use all ones. Otherwise
a triple has sum four in the remaining rows.
It contains a one since at least one entry is
rational and the sum of any conjugate pair is
at least two, with equality only for two ones.
Remove one such entry from any triple and write
$h$ for the sum in a remaining pair.
For the two entries use positive integers, or
conjugates of integral norm $m$ with $h^2-4m$
positive nonsquare. They contribute respectively
the sum of the two squares or $2m$ to the numerator.

\paragraph{The two coordinates.}
Here are the details of the remaining interval test.
Take $e=10^{-7}$, $r=u/v$ and
\[
 F=\sqrt{(t^2+(t-2z)^2)/2},\qquad
 M=(2-\sqrt b(F+Q/\sqrt2))/b+e .
\]
Use \eqref{eq:qcgbound} and the quadratic projection
as before. Thus
\[
 w^2+(J-k)^2\le M,\qquad (s-2w)^2\le D_*=
 \begin{cases}
 (2-\sqrt8(t-2z))/8+e& b=16,\\
 1/5+e& b=20 .
 \end{cases}
\]
Use $0<z<t/2$, $0<w\le\sqrt M$ and
$2w\ge s-\sqrt{D_*}-2e$. Take intervals of
length $.002$ starting at zero in both variables,
intersecting with these bounds. Put $I=\sqrt{M-w^2}$.
We have
\[
 \frac{s-w-I}{2}-e\le J,k\le\frac{s-w+I}{2}+e.
\]
In all the resulting rectangles $z>.1$, $y>.2$,
$J,k>.05$, $B=w/y<1$ and $n\le1$.
Also $y/z<4$ at sixteen and $y/z<2$ at twenty.
Since $\lambda=z/(ry)$ is a totally positive
quadratic unit of norm one, as in
Theorem~\ref{thm:qsignedcycle}, it follows that
$\lambda=1$ or $r<.382z/y$. Indeed the least
totally positive units above one have traces
six and three respectively.

Use $0<a<B$. If
\[
       1-s-\sqrt{D_*-(s-2w)^2+e}-2I>.0001,
\]
use also $a\le B^2+e$.
In fact in that case an ordinary complementary
orbit with codegrees of degree four has every
length below $40000$ by inversion, as in
Theorem~\ref{thm:qsignedcycle}. The comparison of
squared lengths of $U_2$ in the same proof applies
since $ua<w$ and $J,k>.05$.

Use the following identities and strict bound.
\begin{align*}
 s+n&=rJ+vB+yk/z+za,\\
 H&=B(s+n+(1-r)J)-vB^2+a(k-zB+rJ)\\
   &<B(2s+n-tB).
\end{align*}
The difference in the last line is
$(B-a)(u(A-B)+z(C-B))$. For $H$ use its possible
residues above and $0<H<4$. In the case
$\lambda=1$, $n=0$, bound $a$ again by solving the
second identity for it when the denominator is
bounded away from zero. Combine the first identity
with $J+k=s-w-ua$ to get
\[
  2yz(w-za)=(y-z)((y-z)(s-w)+t(k-J))+\delta,\qquad
                  |\delta|<10^{-18}.
\]
Indeed the exact formula replaces $w-za$ by
$w-za+ua-vB$, $s-w$ by $s-w-ua$ and $t$ by $t-x$.
Use $|k-J|\le I$.

The calculation uses multiples of $10^{-12}$,
rounding outwards or allowing $e$ before comparison
for the terms of size $O(x)$ and final roundoff.
There are $34832$ initial rectangles. Retain a
rectangle only if at least one choice passes.
After each test divide both intervals into five
parts, rounding interior division points down
on the grid. The successive counts of retained
rectangles are $16,32,0$.
\end{proof}
\section{Large lengths on each signed supplementary orbit}
\label{sec:quarticsignedequalnorm}

\begin{theorem}\label{thm:qsignedequalnorm}
Suppose $N_K(D)$ is even, $s\ge t$ and $E\ge10^{16}$.
If each signed supplementary codegree has a conjugate
at least $10^{16}$, then these codegrees are the four
distinct conjugates of a single $F$ and $D\nmid F$.
In particular, for $N_K(D)$ even and $s\ge t$,
\[
                H=1\quad\Longrightarrow\quad N_K(E)<10^{64}
\]
with $H$ as in Proposition~\ref{prop:qsignedmatching}.
\end{theorem}
\begin{proof}
Use the second-indicator sum on the signed order.
Write $y$ for its dimension divided by $E$, and
$r_i=1/f_i$, $z_i=c_i/f_i$ on the supplement,
where $c_i$ is the evaluation on that sum. Then
\[
 \sum_i r_i=1-t,\qquad\sum_i z_i=1-Q,\qquad
 Q=\Tr_K y,\qquad
 \sum_i y_i^2/q_i+\sum_i z_i^2/r_i\le8.
\]
All entries belong to $K$ by \cite[Lemma~7.1]{R7}.

\paragraph{Fourier estimates.}
For a nontrivial mode $\eta$ of conductor $g$, let
$u,v,P$ be the coefficients of $q,y,p$ and let
$R,W$ have entries $\widehat r_i/2,\widehat z_i/2$.
Write $J(a,b)=|a|^2+\|b\|^2$.
By Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic},
\begin{align*}
 gJ(u,R),\ gJ(v,W)&\le(g,4),\qquad g|P|^2\le(g,2),\\
 g(J(u,R)+2|P|^2)&\le4 .
\end{align*}
For $g$ even use both signs in
\[
 g(J(u\pm v,R\pm W)+2|P|^2)\le4,\qquad
 \sqrt g(|u|+|v|)+g|P|^2\le2.
\]
For $g$ odd, $gJ(u\pm v,R\pm W)\le4$, improved
to two if $\eta(2)=\pm\mathrm i$. Indeed use
$S\pm ST^2S$ between signed minus twist-square
fixed types as in Proposition~\ref{prop:qsignedsecond}.
In the dyadic decomposition the two eigenvalues
on the kernel-modulo-two invariants combine to
$\pm1\pm\eta(2)$, and off those invariants the
first operator has zero compression.
For $\sigma=-\eta(2)\in\{1,-1\}$ the dyadic
$+1$ part disappears in the corresponding sum.
As at five in that proposition, use
\[
 g\big(J(u+\sigma v,R+\sigma W)+4|P|^2\big)\le4,
 \qquad\sqrt g\,|u+\sigma v|+2g|P|^2\le2 .
\]

\paragraph{Deleting small entries.}
Put $\delta=10^{-16}$. Retain the three nonprincipal
entries of $q,p,y$, thus omitting $q_0,p_0\le\delta$.
Use one of two arrangements on the supplement.
\begin{enumerate}
\item For conjugate labels take $F$ largest.
It has degree four by Proposition~\ref{prop:qsignedsecond}.
Index the supplement by $G$ with $r_0=1/F$,
and omit this position. For the exact mode norms
we may use the scalar coefficients of $r,z$
in place of $R,W$.
\item Otherwise each quadratic codegree belongs
to a pair of labels with conjugate values of $r,z$
in that quadratic field. Indeed a label with that
codegree has even orbit size and the orbit of size
four was treated above. Omit the larger length
in each pair and all rational lengths. There remain
at most two positions. Assign each to its quadratic
mode, completing to two with zeros in arbitrary
quadratic modes, and append a third zero.
In $R,W$ at any mode use only its assigned pairs.
For each such pair the contribution to $\|R\pm W\|^2$
is twice the squared difference of its two values
of $r\pm z$. Thus after deletion use twice the
square of the retained value. Likewise for $R,W$
separately.
\end{enumerate}

Each omitted supplementary reciprocal is at most
$\delta$. Put $h_g=2/\sqrt g$, reduced to
$\sqrt{2/g}$ for $\eta(2)=\pm\mathrm i$.
In either arrangement
\[
                   1.9999\le\sqrt2\sum_g h_g .
\]
Indeed $t+Q$ is bounded by the sum of the moduli
of $u+v$, up to $4(q_0+|y_0|)$.
Similarly $2-t-Q$ is bounded by the sum of the
norms of $R+W$, using Fourier inversion in the
first arrangement. In the second use at most two
differences per mode, with the factor two in the
squared norm. All errors together are below $.0001$
by the indicator bound. Add and use Cauchy--Schwarz.
Since every conductor is at least five, the middle
one is less than $60$.
The conductor list of Section~\ref{sec:ncquartic}
leaves $15$ fields, with largest conductor at most
$145$. At odd faithful conductors the phase is
imaginary if the quadratic conductor is five.
The only other odd faithful case has conductor
seventeen and phase $-1$.

\paragraph{Linear inequalities.}
In the calculation all Fourier coefficients now use
retained entries, with zeros at the deleted positions.
Allow $10^{-5}$ on each right hand side of the
Fourier estimates. In fact the norm of the error
in each column $(u\pm v,R\pm W)$, after multiplication
by $\sqrt g$, is below $10^{-6}$ by
$g\le145$, the indicator bound and the factors just
given. The error on $\sqrt g P$ is below $10^{-13}$.
For the estimates involving absolute values one may
use any signed sum of one real or imaginary component
of each scalar instead, rounding $\sqrt g$ down
to the $10^{-10}$ grid.

Write $s',t',Q'$ for the sums of the three retained
$p,q,y$ entries. Use nonnegative $p,q,r$ with
\begin{align*}
  t'\le s'\le1,\qquad
  |t'+\textstyle\sum r_i-1|&\le10^{-8},\qquad
  |Q'+\textstyle\sum z_i-1|\le10^{-7}.
\end{align*}
Here $t'\le s'$ since $p_0<q_0$.
Allow $10^{-6}$ on the right in
\[
 1\le4s',\quad |2t'-1|\le Q'\le1,\quad
 (2s'-1)^2\le t',\quad 6s'^2-6s'+2\le t'+Q'
\]
by Proposition~\ref{li:constant}, noting
$1-t\le4s(1-s)$ and $t\le s$.
Use also the indicator bound on the retained positions.

Use
the integer checker
\rankfile{checks/quarticsignedequalnorm.py}{\nolinkurl{checks/quarticsignedequalnorm.py}}
and its data
\rankfile{checks/quarticsignedequalnorm.json}{\nolinkurl{checks/quarticsignedequalnorm.json}}.
Replace any square $X^2$ on the left by $2bX-b^2$
and $y_i^2/q_i$ by $2by_i-b^2q_i$, similarly for
$z_i$. Any rational $b$ is allowed. To prove a
strict linear bound, include its negation.
Take a nonnegative integer combination of the
resulting inequalities. We may also take signed
integer multiples of the equalities $p_i=Z_i r_i$
and $p_i=\alpha_i q_i$ below, whenever the indicated
ratios are specified. All parameters $b$ use the
$10^{-10}$ grid, and each ratio is enclosed within
one step of its stated value. Allow one step per
unit of absolute multiplier on such an equality.
In every \rankfile{checks/quarticsignedequalnorm.json}{certificate} the resulting inequality
is false even on the box $[0,1]$ for $q,r,p$
and $[-3,3]$ for $y,z$.
The optional search
\rankfile{checks/quarticsignedequalnorm_find.py}{\nolinkurl{checks/quarticsignedequalnorm_find.py}}
for multipliers uses numerical linear programming.

\paragraph{Separate orbits.}
There are $65$ assignments in the second arrangement,
using unordered pairs of quadratic modes.
All are excluded at once except the field $(5,8,40)$
with modes five and eight. There the same tests give
$q_i>.005$, $p_i<.4$ at all three positions.
Thus all conjugates of $\alpha$ are below $80$.
The $98$ choices of this integral $d$-number with
strict minimum $\alpha_0<1$ all fail the linear
tests with $p_i=\alpha_iq_i$.

\paragraph{One orbit.}
Suppose $Z=F/D$ is integral. This is a totally
positive $d$-number, $p_i=Z_i r_i$, and
$Z_0<Z_i$ for $i\ne0$.
In fact $F/F_i\le D/D_i$ by Proposition~\ref{li:fields}.
At equality the supplementary character of codegree
$F$ attains the Perron bound on the forgotten
translate $U_i$. Its support downstairs contains a
nontrivial simple since $D/D_i>1$ and the forgotten
label contains just one unit and no sign. The
simples attaining the bound in absolute value form
a fusion subcategory. Thus by simplicity this occurs
on all simples. Its signed codegree is therefore $D$ by the
sum of squares. Since the universal grading is trivial,
Proposition~\ref{li:fields} gives a spherical structure,
contrary to Theorem~\ref{thm:quarticdouble}.

The linear tests first discard four fields.
For each other field the \rankfile{checks/quarticsignedequalnorm.py}{checker} gives lower bounds
$L_i$ on $r_i$, upper bounds $U_i$ on $p_i$ and
an upper bound $T_0$ on $t'$, all strict.
Use
\[
  Z_i<U_i/L_i,\qquad
        \sum_{i\ne0} U_i/Z_i>1-T_0-10^{-8}.
\]
After outward rounding there are $1157$ choices of
$Z$. Using $p_i=Z_i r_i$ leaves $59$.
For these the tests give strict lower bounds
$L_i'$ on $q_i$, at least $.005$.
Enumerate $\alpha$ with $\alpha_i<U_i/L_i'$
and strict minimum $\alpha_0<1$. All $286$
combinations fail. The counts by field are
\[
\begin{array}{c|rrr@{\quad}c|rrr}
 &Z& &\alpha& & Z& &\alpha\\\hline
 (8,12,24)&40&1&2 &(8,16,16)&64&5&60\\
 (5,8,40)&429&8&136 &(5,12,60)&14&1&0\\
 (5,20,20)&58&5&10 &(5,15,15)&552&39&78
\end{array}
\]

For all three enumerations, with integral upper bound
$M\le20000$ on all conjugates, each conjugate is at
least $M^{-3}$ by the norm. Multiply by $M^3$ and
translate a largest conjugate to the principal place.
Thus the primitive rays of \cite[\S10.5]{R7} with
four bounds $M^4$ suffice. Take all their translates
with a strict minimum at zero, then positive integral
multiples up to $M$ using the original bounds.
The \rankfile{checks/quarticsignedequalnorm.py}{checker} uses the radical estimates of
Section~\ref{sec:quartictracedual} at precision
$10^{-32}$. Each coefficient in the radical basis
has modulus at most the constant coefficient by
total positivity, so rounding to the nearest
$10^{-10}$ costs less than one step including the
radical error.

Finally $H=1$ makes every $E/f_i$ a unit by
divisibility and the $d$-number property.
If $N_K(E)\ge10^{64}$ then $E$ and the largest
conjugate of every $f_i$ are at least $10^{16}$,
yet $D\mid E\mid f_i$, a contradiction.
\end{proof}
\section{An isolated sign at conductor 60}\label{sec:oct60half}

\begin{proposition}\label{prop:oct60half}
For $K=\Q(\zeta_{60})^+$ one must have
$v_2(D)\in\{4,5,6\}$.
\end{proposition}

We treat $h=14$ in the notation of
Section~\ref{sec:oct60low}. A separation of
two sets of local twists gives a parity condition
on the \emph{fusion} products in the center.
For the calculations see
\rankfile{checks/oct60half.cc}{\nolinkurl{checks/oct60half.cc}},
\rankfile{checks/oct60half.py}{\nolinkurl{checks/oct60half.py}} and
\rankfile{checks/oct60half.txt}{\nolinkurl{checks/oct60half.txt}}.

\subsection{Separating the twists}

In the full degree case let $\eta$ be a nontrivial
real character of $G$. Suppose $S_2$ sends its
Fourier vector to a set of dyadic twist values
avoided by the $S_2$-images of all the other
modes, including the constant mode. Then
\begin{equation}\label{eq:octisolated}
        \Tr(pU_gU_l)\equiv1\pmod2\qquad(g,l\in G).
\end{equation}
Indeed let $W=\sum_g\eta(g)e_g$ on induction.
The same separation holds for $S=S_* S_2$
because $S_*$ commutes with $T_2$. At a label
$Z$ in the support of $SW$ we therefore have
$S_{Z,A_g}=\eta(g)S_{Z,0}$. Verlinde diagonalization
gives $A_g W=\eta(g)W$ in the ring of the center.
But $W\equiv I(1)$ modulo two, so
$I(F A_g)=A_g I(1)\equiv I(1)$. Read the coefficient
of $A_l$ and use the simple basis pairing to get
\eqref{eq:octisolated}.

Here the separating twists will be the primitive
eighth roots. The other modes will have full mass
through $E_2$ at two, and the isolated mode will
have full mass on $E_3-E_2$. This suffices by
\eqref{li:levels}, averaging the lower
unipotents before applying $S_2$. Also the
coefficient $\widehat p_\eta$ must vanish by the
twist of the vacuum.

\subsection{The incompatible moment}

In this layer $j=1,\ n=4$. Put $\theta=\sigma^2$.
The two cases requiring the moment test will be
\[
\begin{array}{c|c|c}
   \text{codes}& d_\eta & c\\\hline
   1414,1535 &12&\sqrt3\\
   1969,1992 &60&\sqrt{15}
\end{array}
\]
where $g(c)=\eta(g)c$. We claim that
$\Tr(qc)=0$ implies
\[
             \Tr(pU_\sigma U_\theta)\equiv0\pmod2.
\]
Use the projective lifts of Section~\ref{sec:oct60base}
for $q/\pi$ through precision sixteen. Its residue
is one. For each code there are $16384$ residues
and $1024$ after imposing
$\Tr(q)\equiv\Tr(qc)\equiv0\bmod32$. All give
\[
        \Tr(qU_\sigma U_\theta-q)\equiv32\pmod{64}.
\]
The last digit is independent of the lift. Indeed
$q\equiv\pi\bmod2\mathcal O$ and $U_g\equiv1$
modulo the maximal ideal, so
$qU_\sigma U_\theta\equiv\pi\bmod2\mathcal O$.
The derivative test of Section~\ref{sec:oct60base}
applies since every translate of $\pi$ equals
$\pi$ modulo two. Scaling by an odd rational
factor is immaterial. This proves the claim
by $\Tr(p)=1$, and excludes the separation
in the indicated two cases.

\subsection{The fourth rotation}

Repeat the enumeration of Section~\ref{sec:oct60low}
for the ten orders at $h=14$. The mode of conductor
five is fixed at three. The two local rows give
$58$ patterns. The weights
\[
              (4,0,1),\quad (9,5,4),\quad(3,1,2)
\]
reduce these to $17$. We refine them using the
fourth rotation, retaining the signs of each
local row before taking absolute values.

Write $N+\mathrm i M$ for the eigenvalue on any
nonconstant mode of the induction compression of
$R_4=S_2T_2^4 S_2$. As before the compression is a
symmetric circulant. Its entries belong to
$\Z[\mathrm i,1/2]$ by the Galois calculation of
Section~\ref{sec:oct48}. Hence $N,M$ are dyadic
rationals. For the vacuum entry of $R_4 w(a)$ write
$J(a)+\mathrm i L(a)$ over the odd cyclotomic
field, as in that section. Use the formula for
$C_0(a)$ of Section~\ref{sec:oct60low}, with the
following substitutions on the constant, even
nonconstant and odd modes respectively,
where parity refers to $\tau$:
\[
\begin{array}{c|ccc}
 &1&r_d&s_d\\\hline
 J&1&N_d&M_d\\
 L&0&M_d&-N_d
\end{array}
\]
Indeed conjugation on the dyadic field negates
both $\mathrm i$ and $s$. The two coefficients
are integral at two on $A_2$, hence the same
denominator bound $64$ applies. For $Q(a)=\kappa a^2$
use the two congruences
\[
  \begin{split}
    2J(a)&\equiv C_0(Q^2(a))+B_0(Q(a))\pmod4,\\
    2L(a)&\equiv C_0(Q^2(a))-B_0(Q(a))\pmod4 .
  \end{split}
\]
This is \eqref{eq:o48par} with inverse Frobenius
$\kappa$ on the odd level. The proof there
applies verbatim, since odd Galois acts trivially
on the dyadic matrices. The check uses row
reduction as for the first two columns.

For the bounds let $u$ be the mass on $E_2$ and
$b'$ that on $E_3-E_2$. Then
\[
    N=\lambda(-1)(u-b'),\qquad |M|\le1-u-b',
\]
where $\lambda(-1)$ is the sign of the mode at
$\tau$. Indeed average the lower unipotents
at $-4a$ over $a\equiv1\bmod4$. This gives
the same expectation as $a=1$ by the unipotent
factorization in Lemma~\ref{li:projection}, since the
diagonal type has conductor dividing four.
The average gives $1,-1$ on the lower characters
of order dividing four and of order eight
respectively, purely imaginary values at sixteen
and zero thereafter. Use also $R_4=D_2(-1)L(-4)$.

At $15,5$ we have $u=2t-v$ in the notation of
Section~\ref{sec:oct60low}. Therefore
\[
 \max(r,-2r,v,(N+v)/2)\le t
           \le T=(1+2v+N-|M|)/4 .
\]
In the cost there take $t=T$. At $12,20,60$ we
instead obtain
\[
       2|s_d|\le u\le U=(1-N-|M|)/2,\qquad
       |w_d|\le b'=u+N\le U+N .
\]
Thus we may use the cost $U R_d+(U+N)T'$ with
$T'=2|b|$ for the second multiplier $b$.

There are $37$ refined patterns, recording the
two $T$, three $U$, two $r$, two $v$ and three
odd-mode $N$ in this order. In $17$ patterns the
separation above applies. The check verifies
$N_{15}=N_5=1$ and $N_d=-1$ on the odd modes
except for the indicated mode of conductor
$12$ or $60$, where $N_d=1$. It checks the code
in each occurrence before combining the patterns.

Of the other $20$ patterns all but six are
excluded by the weights $(2,0,1),(0,1,0)$.
Use the energy check of Section~\ref{sec:oct60low}
for these six. The \rankfile{checks/oct60half.txt}{data file} gives each pattern
multiplied by sixteen, followed by the \rankfile{checks/oct60half.txt}{same
lists} as there. All six have $l\ge .1251$.
The secants give $E_*<3.5$, while mixed
signs give $E_*>4.2$. The lower bound from
the tangent exceeds both endpoint values of
$B(u)+tu$ by more than $.04$. This proves
Proposition~\ref{prop:oct60half}.%

\section{Finite signed dimensions at rational complementary lengths}
\label{sec:quarticsignedfinite}

Continue to suppose that the four signed complementary
codegrees are rational. We work with the two commutative
orders and $E$ largest as in
Section~\ref{sec:quarticsigned}. The field of the signed
dimension character is $K$, even if $E$ itself is
quadratic.

\begin{proposition}\label{prop:qsignedfinite}
We have $E<10^{304}$. For $E$ of degree four there are
at most $768$ fields. The pairs consisting of $E$ and
the multiset of its four supplementary codegrees
belong to lists of lengths $336$ for quartic $E$ and
$314$ for quadratic $E$. In the latter list one records
only the quadratic subfield.
\end{proposition}

\begin{proof}
The finite check below is implemented in
\rankfile{checks/quarticsignedfinite.py}{\nolinkurl{checks/quarticsignedfinite.py}}.

\paragraph{Bounds for the four conjugates.}
By Theorems~\ref{thm:quarticsignedgrid}
and~\ref{thm:qsignedgenerator} and
Corollary~\ref{cor:qsignedbeta} we have
\[
 1/4\le t<3/4,\quad s<t,\quad
            10^{-20}/2<v=\min_{j\ne0}q_j<.014t .
\]
Thus $E$ is irrational. The second largest nonprincipal
reciprocal is greater than $10^{-5}$. Indeed repeat
the first estimate of Theorem~\ref{thm:quartictracedual}
with total mass at most $3\cdot10^{-5}$ away from
the largest reciprocal. This uses $t+Q\ge1/2$ and
leaves only conductor sixteen. In that case
\[
      6(s-.5)^2+4P_{16}^2<.03,\qquad P_8<.291
\]
by $t+Q\ge6s^2-6s+2$, with $P_g=|\widehat p_g|$.
Hence $P_{16}\ge (s-.291)/2-2\cdot10^{-5}$ by the
difference at the involution, impossible by completing
the square. For largest conductor $c\ge24$ the same
argument works with $1/4000$, since it would give
$t<.41$ and $t+Q<.557$. For $c\ge100$ one may use
$1/120$, since three entries at most $1/120$
would give $1/4\le t\le 2/\sqrt c+6/120\le1/4$.
But then $v<.014/4<1/120$, giving strict inequality.

Write $C$ for the polynomial discriminant of $\alpha$.
All differences among its conjugates are less than
$2\cdot10^{20}$ and the three differences away from
a largest conjugate are less than $10^5$, since
$p_i<1$ and $\alpha_0<1$. When each $\beta_i$ lies
in a proper subfield, Proposition~\ref{prop:qsignedmatching}
gives
\[
     N_K(E)\le C^2 < (2\cdot10^{20})^{12}(10^5)^{12}
                         <10^{304} .
\]
Otherwise all $f_i$ are equal to $f=4/(1-t)<16$.
The trace argument in Section~\ref{sec:quartictracedual}
now gives $E\mid fP'(\alpha)$ with $P$ the minimal
polynomial. Indeed $f\Tr_K(Y/E)$ is integral for
every integral signed class $Y$ by subtraction.
This gives the same bound since $N_K(E)\le f^4 C$.

\paragraph{The field when $E$ is quartic.}
Use the pair at the index $j$ giving $v$ and set
$u=q_0$, $x=u+v$. We have $t-2x>.236$.
At an involution use the quadratic mode of
conductor $d$ fixing $j$, so $.236^2d<(d,4)$.
The list of possible $d$ is
\[
             5,8,12,13,17,24,28,40,44,56,60.
\]
At a generator we have $.236^2 b<2(b,4)$ with
$b$ the faithful conductor, in particular $b<144$.

In the involution case write $b\le c$ for the
other two conductors. We show the following bounds.
\[
\begin{array}{c|ccccc}
 d&5&8&12&24,28&\text{other}\\\hline
 b<B_0&880&560&280&180&144
\end{array}
\]
In the proof suppose $b\ge B_0$. Write $y<z$ for
the two other reciprocals and $(a,A,B,C')$ for
the corresponding list of four conjugates of
$\alpha$ in the order $u,v,y,z$. Put
\[
 m=y+z,\quad Z=z-y,\quad Y=B-C',\quad
 P_0=vA-ua,\qquad W=|yB-zC'|.
\]
Thus $ZY\ge(v-u)(A-a)$ by $n_j\ge0$,
so $Y>0$ and $C'<s/m<1.03$.
By \eqref{eq:qsignedother},
\[
  2(P_0^2+W^2)+Z^2\le4/B_0,\qquad
              yY\le W+1.03Z<2.5/\sqrt{B_0}.
\]
The relative discriminant argument of
\eqref{eq:qsignedrelative} gives
\[
 v\le P_0Y\sqrt d/B_0\le\sqrt{3.13d}/(B_0^2 y).
\]
Indeed maximize $P_0(W+1.03Z)$ in the displayed
ellipsoid by Cauchy--Schwarz. The class $U_j+U_j^{-1}-2$
vanishes on the signed complement. Its unit coefficient
is a positive integer, so for $r=u/v$ we have
\[
    1\le x(1/r+r-2)+4Z^2m/(m^2-Z^2).
\]
This can give a better upper bound for $x=(1+r)v$
and for $P_0\le ZY/(1-r)+v$.

For clarity here are all details of the interval
check. Divide $[.25,.75]$ into intervals of length
$.002$. Use $x\le.028t$, $Z\le2/\sqrt{B_0}$,
$y=(t-x-Z)/2$, the upper bound for $v$ just given
and $v<.014t$. Require $t\le\sqrt{(d,4)/d}+2x$.
Use $x\le2v$ after bounding $v$. If
$L=1-4Z^2m/(m^2-Z^2)$ has positive lower bound,
use $r\le x/L$ and update $x,y,P_0$ when this gives
$r<1$. Put $\ell=2\sqrt5$ at five, $\sqrt d$ at
even conductors, and zero otherwise.
Use the pair estimate of
Section~\ref{sec:quarticsignedfields}, since
$|\widehat p_d|\ge s-2P_0-4v$. With $s_*$ any
lower bound for $s$, require
\begin{align*}
 T_*&=2/\sqrt d+4x+2\sqrt{7x}
                 -\ell(s_*-2P_0-4v)_+^2\\
 &\ge t+Q\ge\max(1/2,1-t,3t-1,5t+1/t-4),\\
 6(s-.5)^2&\le T_*-.5,\qquad
      s(1-s)\ge (1-t)^2/(T_*+3-5t).
\end{align*}
The last inequality is \cite[Lemma~7.1]{R7}.
Starting with $s_*=0$, use the last line to update
it eight times, always requiring $s_*\le t$.
Use outward rounding in multiples of $10^{-10}$.
No interval remains.

Take all fields of Section~\ref{sec:ncquartic}
with these bounds, including the two choices at
$(40,80,80)$. In particular the middle conductor
is below $880$. This gives $768$ fields.

\paragraph{Scale divisibilities.}
Write $E=hW$ with $W$ the primitive integral element
on its ray. Set $n=N_K(W)$, $M=\Tr_K(1/W)$,
$N=\operatorname{lcm} f_i$. Thus $t=M/h$.
We have
\begin{equation}\label{eq:qsignedscales}
 N\mid h,\qquad N\mid\Tr_K(U_i)-4,\qquad
 h\mid\Tr_K((U_iU_l-1)/W).
\end{equation}
Here $U_i=E/i(E)$ on the signed dimension factor.
For the first assertion use $f_i\mid E$ and primitivity.
For the second, pair the class $U_i-1$, supported on
that factor alone, with the forgotten induction class
of codegree $f$ and dimension $E/f$. The unit
coefficient is $(\Tr_K(U_i)-4)/f$. Similarly the
last divisibility follows by taking the unit
coefficient of $U_iU_l-1$. One can read these as
integrality statements on quotients. In fact
$\Tr_K(Y/W)$ is integral for integral $Y$, since at
each prime of ramification index $e$ the valuation
of $W$ is at most $(e-1)/e$ by invariance of its
ideal and primitivity. Thus $1/W$ belongs to the
inverse different.

\paragraph{The quartic calculation.}
Enumerate the rays of \cite[\S10.5]{R7} with leading
bound $10^{304}$ and remaining bounds $2\cdot10^{20},L,L$,
where $L=120,4000,10^5$ according as $c\ge100$,
$24\le c<100$ or $c<24$, now using $c$ for the
largest conductor. We give two preliminary reductions
that shorten this enumeration.

At a fixed finite place use \eqref{eq:qheightcost}
with $H=1$ in the signed order. In a biquadratic
field use $R_g,a_g,b_g,m$ as in
Theorem~\ref{thm:qsignedunits}, now with arbitrary
common squarefree norm $m$. Put
$G_g=\gcd(b_i,b_k)$ for the other two indices
and $U=\Delta\prod G_g$, where $\Delta=\disc K$.
At most one $b_i$ vanishes since two zero coefficients
would make an induction unit one on the dimension
factor. As there,
\[
       c_g=v(G_g)+v(d_i d_k)/2
\]
bounds the separation cost and bounds the valuation
of some translate of $1-U_g$. Indeed the denominator
$\sqrt m$ in $R_i-R_i^{-1}$ can only lower its
valuation. All the latter classes vanish on the
supplement. At this place choose the one of least
cost, so $v(E)\le(4/3)\sum_g c_g$. Thus
\[
           R_g^2\le N_K(E)\le U^{16/3}\le U^6 .
\]
Use this last test on the lower endpoints of the
three quadratic ratios. In a cyclic field use the
unit $R=E/j(E)$ for the involution and $r,g$ of
Proposition~\ref{prop:qsignedheight}. Every cost is at
most $v(rg)$, and so is the valuation of a suitable
translate of $1-R$. Thus $\Tr_K R\le4(rg)^{16}$
by $N_K(E)\le(rg)^{16}$.

After these preliminary reductions there are
$1386163$ ray iterations. Use $h\ge4$,
$N_K(E)\le10^{304}\cdot2\cdot10^{20} L^2$
and the three projection bounds
$g|\widehat q_g|^2\le(g,4)$, first at $t=1/4$.
For the $294384$ iterations left use the ratios
$q_i/t$ from the conjugates of the adjugate of $W$,
enclosing them as in Section~\ref{sec:quartictracedual}
within three steps of $10^{-11}$. Check the ordering
at zero, $\min_{i\ne0}q_i/t<.014$, and the lower
bound $4/(3L)$ for the second largest ratio.
In the cyclic case if a generator gives the least
nonprincipal reciprocal, the involution gives
the largest by the proof of
Theorem~\ref{thm:qsignedgenerator}. Use also the
norm bound at $h_0=\max(4,\lceil4M/3\rceil)$.
There are $168318$ iterations left.

For the last condition of \eqref{eq:qsignedscales}
use all six products with $i,l\ne0$. Take the
gcd of their traces after subtraction and division
by $W$. It is nonzero since $U_i$ is nonconstant
and $\Tr_K(qU_i)=t$. Require the gcd to be at
least $h_0$. Check the degree of $W$, maximality
at zero and the three other conjugate bounds at
$h_0$ exactly. There are $2613$ iterations left,
$2583$ after requiring a common divisor of at least
four with the three trace differences in
\eqref{eq:qsignedscales}. Loop over scales dividing
the gcd, in the range for $t$. Require
$\Delta\mid nh^4$ by Proposition~\ref{li:conductor}, the
projection bounds at the actual $t$ and a multiple
of $N$ at least four given by the gcd of $h$ and
the three trace differences. This multiple must also
clear $t$.

\paragraph{Quadratic $E$.}
Here $u=v$, the other two reciprocals are equal,
and the common fixing involution gives conductor
$d$ in the preceding list. Write
\[
    W=(b+l\sqrt d)/2,\quad m=WW',\quad
    \lambda=W/W',\quad X=\lambda+\lambda^{-1},\quad V=X-2 .
\]
Then $M=2b/m$, $m$ is squarefree dividing $d$,
$V=dl^2/m$, $35\le X$, $\lambda<10^{20}$ by
$x/t<.028$ and $x>10^{-20}$. Take the quadratic
rays in this range. Now $N$ divides $\gcd(h,2V)$
and $tV$ is integral by \eqref{eq:qsignedscales}.
Use reduced fractions for $t$ with numerator dividing
$M$ and denominator dividing $2V$. Require
$dVt^2\le(d,4)(V+4)$ by projection.

\paragraph{The four lengths.}
For each scale take the divisors of the indicated
multiple of $N$ that are at least four. Use the
reciprocal sum $1-t$ and exclude four odd lengths
as in Proposition~\ref{prop:qsignedrows}.
Put $k=1$ at an involution and $k=2$ at a generator,
with $d$ the corresponding quadratic or faithful
conductor. Use an upper bound for $x$, taking
$t/X$ if $E$ is quadratic, or choosing the least
nonprincipal ratio on the grid with the errors
just stated. The pair estimate gives
\[
 Q\le\min(2\sqrt{k/d}-t,\sqrt{k(d,4)/d})
                          +4x+2\sqrt{7x}.
\]
Indeed at a generator the two remaining entries
occur on perpendicular axes. Compare with
$Q\ge\max(|1-2t|,4t+1/t-4,2S_0-1)$, using
$S_0=t^2+4\sum 1/f_i^2$. Round the upper bounds for
the square roots up on the same grid.
Finally away from primes of repeated lengths,
$N_K(E)\Delta\prod f_i$ must be a square by
\cite[Lemma~2.3]{R7} and Proposition~\ref{li:conductor}. For quadratic $E$
allow $\Delta$ of square class one or $d$.
The resulting counts prove the proposition.
\[
\begin{array}{c|rrrr}
 [\Q(E):\Q]&\text{scales}&\text{length lists}
                &\text{pair estimate}&\text{discriminant}\\\hline
 4&1234&2043&516&336\\
 2&21587&4084&541&314
\end{array}
\]
\end{proof}
\section{Excluding rational signed complementary lengths}
\label{sec:quarticsignedfinish}

\begin{theorem}\label{thm:qsignedfinish}
Let the Grothendieck ring of a complex fusion category
be simple and commutative of rank eight, with
$[K:\Q]=4$ and $N_K(D)$ even. At least two of the
signed complementary codegrees are irrational.
\end{theorem}

\begin{proof}
There is no spherical realization by
Theorem~\ref{thm:quarticsmallend}. Keep the conventions
of Proposition~\ref{prop:qsignedfinite} and suppose
that all four lengths are rational. The exact check
here is \rankfile{checks/quarticsignedfinish.py}{\nolinkurl{checks/quarticsignedfinish.py}}.

\paragraph{The constant mode.}
In the lists of that proposition, when $f_4>2000$
it is a singleton and $f_3<100$. In these cases
use the first three lengths and the group sums
of the second evaluations as in the proof of
Proposition~\ref{prop:qsignedlength}. Enlarge the
interval for $Q$ from the end of the preceding
section by $\sqrt{8/f_4}$ on each side, to test
$1-\sum_{i\le3}c_i/f_i$. The off-diagonal sum there
and this interval test are incompatible.

Otherwise use the first-column tests and the matrix
completion of Section~\ref{sec:quarticsignedsame}
with $0<s<t$ and the interval for $Q$ just obtained
in Proposition~\ref{prop:qsignedfinite}. Use the
residue test of Proposition~\ref{prop:qsignedrows}
when the group sums of the $\beta_i$ on all repeated
lengths are minimal. The $336,314$ lists are reduced
to $34,28$ lists respectively, with $2191,214$
choices of columns.

\paragraph{The longer quadratic rays.}
If $E$ is quadratic, let $j$ fix it and write
$H=\Tr_K(q\alpha\,j(\alpha))$. We have $H<s^2/t$
as at the beginning of Section~\ref{sec:quarticsignedsame}.
In fact the sum $F$ of the two conjugates of $\alpha$
over the larger conjugate of $E$ is at least the
other sum $F'$, since $(t-2x)(F-F')=n_i+n_k\ge0$.
Also $F-F'<A-a$ since $a$ is strictly least.
This suffices for that argument.

At $X\ge10^5$ in the quadratic calculation only
the following rows remain. The last column records
group sums of the $\beta_i$.
\[
\begin{array}{c|c|c}
 d& (f_i)&(b)\\\hline
 5&(4,8,8,16)&(1,2,3)\\
 8&(6,6,6,36)&(3,3)\\
 8&(8,8,8,16)&(3,3),(4,1),(4,2)\\
 8&(8,8,10,10)&(2,3),(2,4),(3,2)
\end{array}
\]
On the first line $H+17/16$ is integral, impossible.
On the second the indicator sum at the sixes is four,
with the last evaluation different from $-2$.
Use the splitting of the sixes in
Section~\ref{sec:quarticsignedsame}. On the last two
lines use the final paragraph of that proof apart
from $(8,8,8,16)$ with sums $(3,3)$. This gives
$(t,s,H)=(9,7,1)/16$, excluded by
Lemma~\ref{lem:qsignednine}. Its proof still applies
since $x\le t/X<10^{-5}$. Indeed only the last
conductor estimate there uses smallness. For modulus
at least $1/4-2x$ the biquadratic conductor is
less than $33$, and for modulus at least
$(1/4-2x)/\sqrt2$ the cyclic faithful conductor
is less than $65$.

\paragraph{The dimension quotient.}
For each remaining quadratic $E$ run through the
fields containing it, with middle conductor below
$4096$ and $\Delta\mid N_K(E)$. Use
Theorem~\ref{thm:quarticsignedfields}. Together with
the fields of the quartic entries this gives twenty
fields.

Write $E=hW$, $n=N_K(W)$ as before.
In each field take a common integer $R$ strictly
above $N_K(E)/E$ for its entries, using the
constant coefficient of $W$ in the radical basis
as a lower bound for $W$. Then
\[
          R^{-1}<\alpha_i<R\qquad(i\in G).
\]
Indeed $\alpha_0<1$ and $\alpha_i<E_i$ in the
three other positions. The product of these four
upper bounds is less than $R$, while each upper
bound is at least one. Use $N_K(\alpha)\ge1$.
Thus the primitive rays of \cite[\S10.5]{R7} applied
to $R\alpha$ with all bounds $R^2$ suffice. Keep a
strict maximum at the principal place for the
enumeration and translate to a strict minimum below
one. There are $72681$ ray iterations and $44035$
translations after the tests.

For a primitive representative $V$ and a value $s$
from the columns there is just one possible scalar.
Use
\[
 k=\frac{s}{\Tr_K(V/E)}\in\Z_{>0},\qquad
 kV<1,\qquad k^4 N_K(V)\Delta\mid N_K(E)
\]
since $D=E/(kV)$ and $\Delta\mid N_K(D)$.
There are nineteen choices left. Test
\eqref{eq:qsignedL} for integrality at each translate
of $\alpha=kV$, then \eqref{eq:qsignedprod}
at each translated product. The counts are fifteen
and thirteen. At each conductor $g$ use
$P=|\widehat p_g|$, $A=|\widehat q_g|$ and
\[
         gP^2\le(g,2),\qquad g(2P^2+A^2)\le4,\qquad
                     g A^2\le(2-gP^2)^2
\]
by Theorem~\ref{li:fourier}. Only eight choices remain,
all with quadratic $E$.

\paragraph{The two final lists.}
Require $H+\sum\beta_i j(\beta_i)/f_i$ integral.
In the cyclic case, when the lengths are not all
equal, $j$ fixes every $\beta_i$, so require also
$\Tr_K(q\alpha^2)-H$ integral. To compute the possible
residues use the following rule for each group.
For sum equal to multiplicity take all ones.
Otherwise all remaining groups have at most three
members. Use positive integers of the given sum,
allowing also one quadratic pair of sum $a$ with
integral norm $l$ and $a^2-4l$ a positive nonsquare
of a quadratic subfield's square class. Its
contribution before division by the length is
$a^2-2l$ if $j$ fixes the pair pointwise and $2l$
otherwise.

This leaves only $(5,40,40)$ with $h=80$,
$s=13/40$, $H=3/40$ and
\[
            (4,8,8,20)\quad\text{or}\quad(5,8,8,10),
                  \qquad (b)=(1,3,1).
\]
In either case the two singletons contribute $3/10$.
The two evaluations on the eights have sum three.
The conjugates $(3\pm\sqrt5)/2$ would contribute
$7/8$, incompatible with $H$. Thus the evaluations
are $1,2$. But the two residues of all four
evaluations modulo two have reciprocal masses $1/8$
and $17/40$, both nonintegral at two. This contradicts
the residue argument in the proof of
Proposition~\ref{prop:qsignedrows}, which requires only
that the individual $\beta_i$ be rational integers.
This excludes
rationality of all four lengths. An irrational one
has a distinct conjugate, proving the theorem.
\end{proof}
\section{Paired rays of signed codegrees}
\label{sec:quarticsignedjoint}
Suppose the signed supplementary codegrees are the
four distinct conjugates of $F$, with $F$ largest.
Thus the signed order has two projections to $K$.
Keep $H=N_K(E)/N_K(F)$, set $r=1/F$ and write
$\Delta=\disc K$.

\begin{lemma}\label{lem:qsignedjoint}
The integer $H$ is a square. Let $d$ be the
discriminant of any full lattice in the order
generated by the translates of the units $U_i=E/i(E)$.
Then
\[
        H\mid d/\Delta,\qquad
        N_K(E)\mid d^6(H-1)^4.
\]
Write $E=kW$, $F=lV$ with $W,V$ primitive integral
on their rays, $n=N_K(W)$, $m=N_K(V)$.
Then $l\mid k$. On any list of integral signed classes
$Y$ containing one, put
\[
 a_Y=4n\Tr_K(Y_E/W),\quad b_Y=4m\Tr_K(Y_F/V),
 \qquad g=\gcd_Y a_Y,\quad h=\gcd_Y b_Y,
\]
where $Y_E,Y_F$ are the two projections. Then
\[
 H\mid g^4/(256n^3).
\]
With $A_Y=a_Y/g$, $B_Y=b_Y/h$ and subscript $0$
for the unit, put $J=\gcd_Y(B_0A_Y-A_0B_Y)$.
Either $J\ge A_0+B_0$ or $J=0$ and $A_0=B_0=1$.
\end{lemma}
\begin{proof}
Write $I_E,I_F$ for the indices of the two projected
orders in $\mathcal O_K$. The projection kernels are
primitive orthogonal complements in a unimodular lattice
and hence have equal Gram determinants. Indeed each
projection of the lattice to a kernel's rational span
is the dual of that kernel. The determinant in each case
is therefore the index of the sum of the two kernels.
By \cite[Lemma~2.5]{R7},
$H=(I_E/I_F)^2$ and both norms are divisible by $\Delta$.
This gives the first divisibility. For the second use
Proposition~\ref{prop:qsignedmatching} with $C_*$.
In the embedding determinant of our lattice subtract
the first row from the other three. Their valuations
are at least the respective $d_j$, so $C_*\mid d^2$.

Both $n,m$ are fourth-power-free by invariance of
the principal ideals and primitivity. Thus $l\mid k$
since $H=nk^4/(ml^4)$ is integral.
For the trace assertions use
\[
 \tau(Y)= A_Y x+B_Y y,\qquad x=g/(4nk),\quad y=h/(4ml).
\]
The numbers $a_Y,b_Y$ are integral by the adjugate
formula. As $F\Tr_K(Y_F/F)$ is integral by the
$d$-number property, so is $F\Tr_K(Y_E/E)$.
Take a B\'ezout combination and its norm to get
$g^4/(256n^3H)\in\Z$. Finally $A_0x+B_0y=1$,
so both $Jx,Jy$ are integers. If $J=0$ the two
primitive columns coincide and $x+y$ is integral.
This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:qsignedjoint}
Suppose $N_K(D)$ is even, $s\ge t$ and
$E,F\ge10^{16}$. Then $q_j<10^{-16}$ at an
involution $j$. The possibilities for the conductors
of $K$ and the conductor at $j$ are
\[
\begin{array}{c|c}
 (5,8,40)&5,8\\
 (5,12,60),\ (5,13,65),\ (5,15,15),\ (5,20,20)&5.
\end{array}
\]
\end{proposition}

\begin{proof}
Use Theorem~\ref{thm:qsignedequalnorm}, in particular
$D\nmid F$, so $H>1$ and hence $H\ge4$.
The computation is in
\rankfile{checks/quarticsignedjoint.py}{\nolinkurl{checks/quarticsignedjoint.py}}, with
\rankfile{checks/quarticsignedjoint.json}{\nolinkurl{checks/quarticsignedjoint.json}}.
There are $58$ further linear \rankfile{checks/quarticsignedjoint.json}{certificates} as in that
theorem. Write $g_i$ for the listed conductors and
index the nonprincipal positions by their kernels
in the biquadratic fields. In a cyclic field put
the involution first.

\paragraph{Bounds.}
Use the eleven fields of the one-orbit calculation,
including the bounds there for $r_i,p_i$ and $t'$.
In particular $p_i<.4$. We have $t>.08$ from
$Q\ge1-2t$ and $Q^2\le8t$. Thus
$N_K(F)\ge 27F/(1-t)^3>3\cdot10^{17}$ and
$N_K(E)>10^{18}$.

In the first pass suppose $q_i\ge10^{-4}$ at all
nonprincipal positions. The \rankfile{checks/quarticsignedjoint.json}{certificates} give
$27$ additional lower bounds on individual $q_i$
and $q_1+q_2>.002$ in $(5,8,40)$.
In the second pass take $10^{-16}\le q_j\le10^{-4}$.
Exactly the six choices displayed in the statement
need testing by the first $28$ cuts.
At each use five further lower bounds on the
other $q_i$ and the three nonprincipal $r_i$.
Use $t<.45$ at five and $t<.71$ at eight by
$|t-2q_0-2q_j|^2\le(g_j,4)/g_j$.
In either pass $E$ generates $K$, since otherwise
some $q_i=q_0\le10^{-16}$ with equality throughout
only for the impossible rational $E=10^{16}$.

Round upper bounds for the three nonprincipal
$E_i$ up to integers. Write $L,S$ for the two largest,
allowing $S\le1000$ in the first pass at $(5,8,40)$.
All four conjugates of $\alpha$ are below
$\lceil .4L\rceil$ and at least three are below
$\lceil .4S\rceil$, using $\alpha_0<1$.
By Proposition~\ref{prop:qsignedmatching} the norm
of $E$ is bounded by
\[
                T=(\lceil .4L\rceil\lceil .4S\rceil)^{42}.
\]
Enumerate primitive rays as in \cite[\S10.5]{R7}
with bounds $T,L,S,S$. Take the scale interval
$k_0\le k\le k_1$ from the norm upper bound and
$.08<t=\Tr_K(1/W)/k<T_0$, using for $T_0$
the bound for $t'$ increased by $.01$ in the first
pass and the bounds just given in the second.
Test the conjugate upper bounds at $k_0$. At $k_1$
require $\Tr_K E\ge10^{16}$, $N_K(E)\ge10^{18}$,
$g_i|\widehat q_i|^2\le(g_i,4)$ at each nontrivial
mode, and in the second pass $E_j\ge10^4$.

\paragraph{Pairing.}
For $d$ use the lattice of Section~\ref{sec:quartictracedual}
generated by one, four times the nonconstant real
character projections of the $U_i$, and in a cyclic
field twice the faithful projections and their
translates. Full rank is checked.
For the list of classes in Lemma~\ref{lem:qsignedjoint}
take one and the three inverses of the nontrivial $U_i$.
Use
\[
  4\le H\mid G=\gcd(d/\Delta,g^4/(256n^3)),
  \qquad nk^4\le d^6(H-1)^4 .
\]
These improve $k_1$ and give a lower bound for $H$.
Enumerate the $F$ rays as above with norm at most
the largest $nk_1^4/4$ remaining, three conjugate
bounds from $r_i$, mass $1-t$ and norm at least
$10^{17}$. Sort by the integer part of
$m\Tr_K(1/V)^4$ and pair using
\[
 m\Tr_K(1/V)^4=\frac{n\Tr_K(1/W)^4}H
                    \left(\frac{1-t}{t}\right)^4 ,
 \qquad (1-T_0)/T_0<(1-t)/t<12 .
\]

Test $J$ first on the initial list, then add all
products of two distinct nontrivial $U_i$ and
all cubic products of nontrivial $U_i$ with repetition.
For $J>0$ enumerate the positive integral solutions
of $A_0X+B_0Y=J$ by a linear congruence, obtaining
the scales from $x=X/J$, $y=Y/J$.
Alternatively, when shorter or $J=0$, loop over
positive integers $a=k/l$ in range with $na^4\le mG$.
Use $k=\Tr_K(1/W)+a\Tr_K(1/V)$.
Check the scale intervals, $l\mid k$, $H$ a square
divisor of $G$, $nk^4\mid d^6(H-1)^4$ and $\Delta$
dividing both norms. Finally test
\[
           g_i(|\widehat q_i|^2+|\widehat r_i|^2)
                       \le(g_i,4)
\]
and integrality of the listed unit coefficients.
The counts of ray pairs, pairs after the two
$J$ tests, and solutions after scale and norm tests
and after the last tests are
\[
\begin{array}{c|rrrrr}
 1&4884754&580&500&1&0\\
 2&672175&39&37&0&0
\end{array}
\]
as required.
\end{proof}
\section{A local Verlinde coefficient at conductor 60}
\label{sec:oct60polar}

\begin{lithm}[Block multiplication, {\cite[Theorem~3.6]{LI}}]
\label{li:product}
Let $a\in B^0$ in Lemma~\ref{lem:localentry}. In evaluation
coordinates $x_i=(w_{iY}/w_{aY})_{Y\in B}$ form an integral basis
over the splitting valuation ring of the block, with $x_a=1$.
One has
\[
 x_i x_j=\sum_{k\in B} n_{ij}^k x_k,\qquad
 n_{ij}^k=\sum_{Y\in B}
 \frac{w_{iY}w_{jY}\overline{w_{kY}}}{w_{aY}}
 \in\Z_{(p)} .
\]
Here $\Z_{(p)}$ denotes the rationals with denominator prime to $p$.
\end{lithm}

\begin{lemma}\label{lem:localverlinde}
Let $\mathcal B$ be the geometric vacuum block at a
prime $\ell$ for the center of a spherical fusion
category. For $i,j,k\in\mathcal B$ the coefficient
\[
       \sum_{Y\in\mathcal B}
       \frac{(S_\ell)_{Y,i}(S_\ell)_{Y,j}
                   (S_\ell)_{Y,k}}{(S_\ell)_{Y,0}}
\]
is integral at $\ell$.
\end{lemma}
\begin{proof}
Use Theorem~\ref{li:product} with vacuum as the chosen
unit, allowed by Lemma~\ref{lem:localentry}. Its last
numerator factor is conjugated. Since $S_\ell$ is
symmetric and unitary and $S_\ell^2$ a signed permutation
within the block, this amounts to a signed change of $k$.

We record the field of definition of the basis. Put
$b_i=S_*^{-1}e_i$. These columns form an integral basis
over the local integers of the complementary cyclotomic
field, since $S_*$ and its inverse are defined and integral
there. As $Sb_i=S_\ell e_i$, those indexed by $\mathcal B$
span the block ideal in the character convention of
Section~\ref{sec:localintegral}. The element $b_0$ is a
unit there. Its character values $(S_\ell)_{Y,0}/S_{Y,0}$
are units by Lemma~\ref{lem:localentry}, so multiplication
on that ideal has unit determinant. In particular both
$b_0^{-1}$ in the ideal and the products $b_k b_0^{-1}$
are integral and unramified.
\end{proof}

\begin{proposition}\label{prop:oct60polar}
Let $K=\Q(\zeta_{60})^+$ and $\{d,d'\}=\{12,60\}$.
Suppose $S_2$ takes the mode of conductor $d$ to
twists of dyadic order at least eight.
The following combination is impossible.
\[
       r_{15}=1,\qquad r_5=0,\qquad |v_5|=1,
       \qquad |s_{20}|=|s_{d'}|=1/2 .
\]
\end{proposition}

\subsection{The local rows}

Use Section~\ref{sec:oct60base}. Replace $\sigma$
by $\sigma\tau$ if $d=12$, interchanging the
two real odd modes. Write the positions
$g=\sigma^j\tau^h$ in order $2j+h$. The mode
$d'$ now has sign $(-1)^h$. Put
\[
       R_Y(g)=8(S_2)_{Y,A_g},\qquad
       \epsilon=s_{20}/s_{d'} .
\]
We may conjugate the rows so that $s_{d'}=1/2$.
The induction rows are the translates of
\[
     c(g)=1+2\Re(\mathrm i^j)
                     +\mathrm i(-1)^h(1/2+\epsilon\Re(\mathrm i^j)).
\]
They are nonzero everywhere, so the eight induction
labels belong to the geometric vacuum block
$\mathcal B$ at two. The vacuum entry gives
$v_2(D)=4$ by Lemma~\ref{lem:localentry}. In particular
$8\mathcal O\subset A_2$.

For each $Y\in\mathcal B$ the eight entries of $R_Y$
have the same valuation. Indeed the odd diagonals
act by signed permutations and preserve $\mathcal B$,
since they commute with $S_2$ and translate induction.
They take $Y$ to labels whose normalized vacuum entries
$S_{Y,0}$ agree up to signs and Galois conjugacy.
These entries belong to $K$ by the forgetful functor
and $K$ has just one dyadic place. Apply
Lemma~\ref{lem:localentry} to each translate.
Also $R_Y(g)\in\Z[\mathrm i,1/2]$, real on the
$\tau$-even modes and imaginary on the odd modes,
by the Galois argument of Section~\ref{sec:oct60base}.
In particular $\overline{R_Y(g)}=R_Y(\tau g)$.

Here is the distribution of squared norms for
the $S_2$-images of unit modes.
\begin{enumerate}
\item The modes of conductors one and fifteen
are fixed. At five the mass is $1/2$ at each of
$T_2=1,-1$ if $v_5=1$ and $1/2$ at each of
$T_2=\mathrm i,-\mathrm i$ if $v_5=-1$.
Indeed $T_2^2$ acts by $v_5$ on the image and
the expectation of $T_2$ is zero by the Weyl
relation and $r_5=0$.
\item At $d'$ and twenty the mass is $1/4$ on each
of $T_2=1,-1$ and $1/2$ on just one imaginary
phase. Indeed by Lemma~\ref{li:shell} the expectation
of modulus $1/2$ puts the mode on $E_2$ and
exhausts the upper invariant projection on induction.
The expectation of $T_2^2$ on its image is zero
by the disjoint levels in Lemma~\ref{li:shell}, and that of $T_2$ is
$-\mathrm i s$ by the Weyl relation, with $s$
the corresponding signed parameter.
\end{enumerate}

On twists of dyadic order at most four,
off induction, write
\[
    R_Y(g)=k(-1)^j+
        \mathrm i(-1)^h(l+2a\Re(\mathrm i^j)+2b\Im(\mathrm i^j)).
\]
Here $2k,2(l\pm2a),2(l\pm2b)$ are integers.
Indeed $S_2w(A_2)$ is integral at two by removing
the odd factor from $Sw(A_2)$.
Test $8$ times the unramified subring and $8s$
times that subring, now with $s=\sqrt3$.
The embedding matrix of a basis of this subring
is invertible at two.

Call a row mixed if $k\ne0$ and $(l,a,b)\ne(0,0,0)$.
At each twist the sums of $k^2,l^2,a^2+b^2$
are at most four each, by the masses above.
Indeed these sums are eight times the masses on
the three types, using one of the conjugate pair
for the last. Over all mixed rows we have
\[
    \sum k^2\le8,\quad \sum l^2\le4,\quad
    \sum(a^2+b^2)\le4,\quad \sum_{l\ne0}k^2\le4 .
\]
For $v_5=1$ mixing is possible only at $-1$.
For $v_5=-1$ each odd mode can mix on just one
imaginary phase, proving the bounds.

\subsection{The quotient for the involution}

Define
\[
          \Delta_Y=\frac{R_Y(\tau)^2}{R_Y(1)}-R_Y(1),
\]
where $1$ is the identity of $G$. By
Lemma~\ref{lem:localverlinde} and unitarity with
$S_2^2$ a signed permutation,
\[
             \frac18\sum_{Y\in\mathcal B}
                     \Delta_Y (S_2)_{Y,Z}
\]
is integral at two for every $Z\in\mathcal B$.
Off induction only mixed rows can have
$\Delta_Y\ne0$. Take $Z=A_\tau,A_\sigma$ in turn.
For $\epsilon=1,-1$ respectively the contributions
of induction are $(-3/5,0)$ and
$(-803/2405,36/481)$ by substitution of $c$.
Hence, writing $r=l+2a$, $u=l+2b$, the mixed rows
must satisfy
\[
  \sum \frac{k^2 r^2}{k^2+r^2}\in8\Z_2,\qquad
  \sum \frac{k^2 r(r+u)}{k^2+r^2}\in16\Z_2.
\]
Indeed $\Delta_Y=-4\mathrm i k r/(k+\mathrm i r)$
and we take real parts.

For completeness the short check is in
\rankfile{checks/oct60polar.py}{\nolinkurl{checks/oct60polar.py}}.
Up to overall sign take $k>0$. Include all translates
of a row with equal multiplicity, thus rotating
$(a,b)$ by quarter turns and allowing simultaneous
negation of $(l,a,b)$. If the orbit has size $n$
then $n\ge2$, so $k=1/2,1$. List
$l\in\frac14\Z$, $a,b\in\frac18\Z$ of modulus at
most two with $2(l\pm2a),2(l\pm2b)$ integral.
Require the same valuation of $k^2+r^2$ on the
orbit, and bound $nk^2,nl^2,n(a^2+b^2)$ by four.
There are $18$ orbits. The four bounds on mixed
rows allow $2465$ nonempty multisets. The first
congruence leaves $125$ and the second none.

Now use any row $Z$ off induction on twists of
dyadic order at most four with $k=0$. The same
integrality applied to this label gives
\[
          (l+2a)/5\in\Z_2\quad(\epsilon=1),
       \qquad
          (233l-570a)/2405\in\Z_2\quad(\epsilon=-1),
\]
by summing $\Delta_{A_g}R_Z(g)/64$ with the
displayed $c$. In both cases $l+2a$ is integral,
since the coefficients of $l,2a$ are odd dyadic
units and $2l,4a$ are integral. By translation
all four $l\pm2a,l\pm2b$ are integral. Having
the same valuation, they give
$l,2a,2b\in\Z$.

\subsection{The last coefficient}

Apply Lemma~\ref{lem:localverlinde} to indices $2,4,5$
in the ordering above, now using numerical indices.
We must have
\[
             \sum_{Y\in\mathcal B}
             \Re\frac{R_Y(2)R_Y(4)R_Y(5)}{R_Y(0)}
                          \in64\Z_2 .
\]
The induction contribution is $-50/3$ or $2650/481$
according as $\epsilon=1,-1$, both congruent to
$26$ modulo $64$. The mode $d$ contributes $-8$
since it is a pure imaginary sign on its own twists.
The mode of conductor five contributes $-8$ by
the absence of mixed rows.

The remaining rows have $k=0$ and contribute
\[
                    (l-2a)^2(l+2b)/(l+2a).
\]
If $l=0$ or $(a,b)=(0,0)$ this averages to
$l^2$ under translations. For $l\ne0$ and
$(a,b)\ne(0,0)$ the orbit up to sign contains
four rows. The mass bounds force $|l|=1$ and
$a^2+b^2\le1$. Neither $a$ nor $b$ can have
modulus $1/2$, since the entries are nonzero.
Thus up to translation and sign the only
possibility is $(l,a,b)=(1,1,0)$. Its four
summands give $-20/3$ in place of four.
As $\sum l^2=6$ off induction, this orbit can
occur at most once. The full sum is therefore
congruent to $16$ or $16-32/3$ modulo $64$.
This proves Proposition~\ref{prop:oct60polar}.

\subsection{Rotating a local multiplication matrix}

\begin{lithm}[Local induction and conjugation,
{\cite[Theorems~5.1 and 5.2, (5.8) and their proofs]{LI}}]
\label{li:frob}
Let $\cD$ be spherical, $A=K_0(\cD)$ and take the action on
its center, written with hats. Put $h(x)=\widehat S I(x)$ and
$N=\operatorname{ord}\widehat T$. Inflate the local action to
$p^a$ with $a\ge v_p(N)$, taking $p^a=n_p$ for the modular
lift below. For $g\in\mathrm{SL}_2(\Z/p^a)$ set
$j=\min\{v_p(g_{21}),a\}$ and $\mathcal R_g(x)=\widehat\rho_p(g)h(x)$.
For $x\in\mathcal O\otimes A$ the vector is integral. With
$\kappa_0=\mathcal O/\mathfrak p$ the residue field, its reduction
vanishes precisely when $I(\bar x^{p^j})=0$ in
$\kappa_0\otimes K_0(Z(\cD))$. The full lower unipotent of parameter $-m$
takes $h(X)$ to $\widehat S\widehat T^m I(X)$, whose $Y$-entry
is $\nu_m^Y(X)$.

When $\cD$ is modular identify the coordinate $i\boxtimes k^\vee$
in $\cD\boxtimes\cD^{\rm rev}$ with entry $(i,k)$.
Induction becomes $L_X$, $h(X)=H_X$, and the action is conjugation.
In particular the full indicator matrix is $ST^m L_X T^{-m}S^{-1}$.
The local matrices $\mathcal A_g(X)=\rho_p(g)H_X\rho_p(g)^{-1}$
are integral for integral $X$ over $\mathcal O$. Their reductions
vanish precisely when $\bar X^{p^j}=0$. For $q$ a power of $p$
and $m\ge1$, with entrywise powers denoted by $\circ q$,
\[
 \mathcal A_{L(-qm)}(X)^{\circ q}
        \equiv\mathcal A_{L(-m)}(X^q)\pmod{p\mathcal O}.
 \tag{\theliinput a}\label{li:localfr}
\]
Here $L(b)$ is the lower unipotent, whereas $L_X$ means
multiplication by $X$. The congruence uses the ideal generated
by $p$, even over a ramified splitting ring.
\end{lithm}

\begin{lithm}[Dyadic weights,
{\cite[Theorem~5.18, its proof and the following dyadic formula]{LI}}]
\label{li:weighted}
In a modular category let $X$ have integral unramified
coefficients at two. Work over a finite unramified extension
of $\Q_2$ containing the coefficients and the odd-order roots
of unity of the level. Let $\kappa$ be inverse Frobenius there,
extended by fixing roots of unity of $2$-power order. Choose
primitive roots $\zeta_{2^r}$ and $2^r$-th roots of the local
twists compatibly under squaring. For $m$ a power of two
put $R_{m,2}=S_2 T_2^m S_2$ and
\[
 F_m(H)=T_2^{1/m}R_{m,2} H R_{m,2}^{-1}T_2^{-1/m}.
\]
Fix $j\ge1$. For $0\le r\le j$, put
$Z_r=F_{2^r}((\kappa^{j-r} H_X)^{2^{j-r}})$.
Here $F_1(H)=S_2 H S_2^{-1}$ on diagonals. Each $Z_r$ is integral
in the unramified base extended by $\zeta_{2^r}$. For $r>0$
write $Z_r=\sum_{l=0}^{2^{r-1}-1}\zeta_{2^r}^l z_{r,l}$ with
unramified integral coefficients and extend by
$z_{r,l+2^{r-1}}=-z_{r,l}$. Then for every integer $l$,
\[
 Z_0+\sum_{r=1}^j 2^{r-1}z_{r,l}\equiv0\pmod{2^j}.
\]
For roots constant on equal local twists, conjugation of
$F_m(H_X)$ by $S_* D_*(m)$ gives the full indicator matrix
for $X^\vee$ rescaled at $(i,k)$ by $\theta_i^{1/m}/\theta_k^{1/m}$.
Here $X^\vee$ denotes the linear extension of duality,
$D_*(m)$ is the action of $\operatorname{diag}(m,m^{-1})$
on the complementary factor, and roots of the odd parts of
the twists are chosen of odd order.
\end{lithm}

\begin{lemma}\label{lem:localrotation}
In Lemma~\ref{lem:localverlinde}, fix $k\in\mathcal B$ and put
\[
   \beta_Y=\begin{cases}
   (S_\ell)_{Y,k}/(S_\ell)_{Y,0}&Y\in\mathcal B,\\
   0&Y\notin\mathcal B ,
   \end{cases}
   \qquad B=\operatorname{diag}(\beta_Y).
\]
For every positive integer $m$ we have integrality at $\ell$ of
\[
     R_{m,\ell} B R_{m,\ell}^{-1},\qquad
                 R_{m,\ell}=S_\ell T_\ell^m S_\ell .
\]
For $\ell=2$, writing $V_2=R_{2,2}$ and choosing any diagonal
square root of $T_2$, we have
\[
    T_2^{1/2}V_2 B V_2^{-1}T_2^{-1/2}
             \equiv S_2 B^2 S_2^{-1}\pmod2 .
\]
\end{lemma}

\begin{proof}
Take $X=b_k b_0^{-1}$ on the block and zero elsewhere,
as in the proof of Lemma~\ref{lem:localverlinde}.
Then $(SX)_Y/S_{Y,0}=\beta_Y$, so $B=H_X$.
Use Theorem~\ref{li:frob} for the local element
$\mathsf s\mathsf t^m\mathsf s$.
At two apply Theorem~\ref{li:weighted} with $j=1$.
The complementary inverse Frobenius fixes $B$, since
its entries lie in the dyadic field. The two terms are
the displayed left side and $S_2 B^2 S_2^{-1}$, whose
sum vanishes modulo two.
\end{proof}
\begin{lemma}\label{lem:localadjacent}
Work at two in the setting of Lemma~\ref{lem:localrotation}.
Let $X$ be any class of the center with coefficients
integral at two, and let $H$ be the diagonal matrix with
entries $(SX)_Y/S_{Y,0}$. For $m$ a power of two, including
one, put
\[
   F_m(H)=T_2^{1/m}R_{m,2} H R_{m,2}^{-1}T_2^{-1/m}.
\]
Choose the twist roots compatibly under squaring. Then
$F_m(H)$ is integral at two, and
\[
         F_{2m}(H)^{\circ 2}\equiv F_m(H^2)\pmod2 ,
\]
where $\circ 2$ means entrywise squaring. In particular
one may take the local ratios of
Lemma~\ref{lem:localrotation}.
\end{lemma}

\begin{proof}
Write $C=S_2$. Since $R_{m,2}=\rho_2(L(-m))C^2$,
conjugation by $R_{m,2}$ on $H_X$ is the local action
of Theorem~\ref{li:frob} followed by conjugation by
the central signed permutation $C^2$. This gives integrality.
Apply \eqref{li:localfr} with $q=2$,
where the congruence holds modulo $2\mathcal O$.
Entrywise squaring commutes with the signed permutation
modulo two. Squaring the diagonal rescaling at $2m$
gives exactly the rescaling at $m$.
\end{proof}
\begin{lemma}\label{lem:localweighted}
Use $F_m$ and the compatible twist roots of
Lemma~\ref{lem:localadjacent}. Write $H_X$ for the
diagonal matrix of character values of $X$ and let
$\kappa$ act by inverse Frobenius on the odd part
and trivially on dyadic roots of unity. Suppose $X$
has coefficients integral and unramified at two.
Put $H=H_X$ and $F_{0,0}(H)=F_1(H)$. For $j\ge1$
we have a unique expansion
\[
 F_{2^j}(H)=\sum_{l=0}^{2^{j-1}-1}
         \zeta_{2^j}^{\,l}F_{j,l}(H)
\]
with coefficients integral and unramified at two.
With $H_r=(\kappa^{j-r}H)^{2^{j-r}}$ we have
\begin{align}
 2^{j-1}F_{j,l}(H)\equiv F_{0,0}(H_0)
   +\sum_{r=1}^{j-1}2^{r-1}
       (-1)^{\lfloor l/2^{r-1}\rfloor}
       F_{r,l\bmod 2^{r-1}}(H_r)
                           \pmod {2^j}.\label{eq:localweighted}
\end{align}
For a polynomial over $\Z_2$ in the local ratios of
Lemma~\ref{lem:localrotation}, we may omit $\kappa$
and the coefficients of the expansions lie in $\Z_2$.
In particular, for $l=0,1$ we then have
\[
 2 F_{2,l}(H)\equiv F_1(H^4)+(-1)^l F_2(H^2)\pmod4 .
\]
\end{lemma}
\begin{proof}
Apply Theorem~\ref{li:weighted} to the center as a modular category. At level $2^r$
the input is $H_r$ and the operator on it is $F_{2^r}$.
The term of order $2^r$, $r\ge1$, in the Fourier sum is
\[
 2^{r-1}(-1)^{\lfloor l/2^{r-1}\rfloor}
             F_{r,l\bmod 2^{r-1}}(H_r).
\]
Moving the term with $r=j$ to the other side does not
affect its sign modulo $2^j$. This gives
\eqref{eq:localweighted}. The local ratios lift to
unramified integral classes by the proof of
Lemma~\ref{lem:localverlinde}. Their values lie in
the dyadic cyclotomic field. For polynomials over $\Z_2$
the same holds, so $\kappa$ acts trivially and uniqueness
of the expansion puts its coefficients in $\Z_2$.
\end{proof}
\section{Rotation parity and Frobenius--Schur signs}
\label{sec:rotationparity}

We work over $\C$ and use the pivotal structure
of a spherical fusion category throughout.
Write $\nu_X$ for the second Frobenius--Schur indicator
of a self-dual simple $X$. In a spherical fusion category
it is the symmetry of a self-duality $q_X:X\to X^\vee$.

\begin{lemma}\label{lem:rotationparity}
Let $X$ be self-dual simple and let $\mathbf Y$ be
a central object with a self-duality of symmetry
$\epsilon$. For $m>0$ the rotation on
\[
      \Hom(Y,X^{\otimes m}),\qquad Y=F(\mathbf Y),
\]
is self-adjoint for a nondegenerate bilinear form
of symmetry $\epsilon\nu_X^m$. In particular, if
$\mathbf Y$ has scalar twist and $\epsilon\nu_X^m=-1$,
every eigenvalue has even multiplicity.
\end{lemma}

\begin{proof}
Use strict pivotal notation, put $D=X^\vee$ and
$A=D\otimes Y$, and write $c=c_{\mathbf Y,D}$ for
the half-braiding. Write $q_Y$ for the given
self-duality, forgetting the central structure, and
$q_r=q_X^{\otimes r}$, with $q_0=1$.
Use the trace pairing
\[
    B(f,g)=\Tr_Y(q_Y^{-1}g^\vee q_m f).
\]
It is nondegenerate by semisimplicity and the
nonzero dimensions of the simples. Its symmetry
is $\epsilon\nu_X^m$ by duality and sphericity.

Write $L_f=(\mathrm{ev}_X\otimes1)(1_D\otimes f)$,
a map $A\to X^{\otimes(m-1)}$. The rotation
of \cite[\S2]{NgCong} is
\[
     E f=(L_f c\otimes1_X)(1_Y\otimes\mathrm{coev}_D).
\]
Substitution gives
\[
  B(Ef,g)=
   \Tr_A\!\left(Q L_g^\vee q_{m-1} L_f\right),\qquad
           Q=c(q_Y^{-1}\otimes q_X^\vee):A^\vee\longrightarrow A .
\]
Indeed use $g=(1_X\otimes L_g)(\mathrm{coev}_X\otimes1_Y)$
and $\mathrm{ev}_D(1_X\otimes q_X)
=\mathrm{ev}_X(q_X^\vee\otimes1_X)$, then take the
partial trace over $D$ and use cyclicity.
By naturality of the central self-duality and of the
half-braiding,
\[
  Q^\vee=(q_X\otimes(q_Y^{-1})^\vee)c_{\mathbf Y^\vee,X}
            =\epsilon\nu_X Q .
\]
Here $c_{\mathbf Y,D}^\vee=c_{\mathbf Y^\vee,D^\vee}$
by the dual half-braiding identity. Thus $B(Ef,g)$
has the same symmetry as $B(f,g)$, as required.
With scalar twist the rotation is diagonalizable
since its $m$-th power is scalar, and each
eigenspace inherits the nondegenerate form.
\end{proof}

\begin{corollary}\label{cor:rotationparity}
In a modular category, Galois permutation of
a self-dual simple satisfies
\[
          \nu_{gX}=\nu_{g0}\nu_X.
\]
In the center of a spherical fusion category
all the Galois permutations preserve these signs.
\end{corollary}

\begin{proof}
For a self-dual insertion $i$ the generalized
indicator with insertion $i\boxtimes\mathbf1$
and input $X$ is divisible by two in algebraic
integers if $\nu_i\ne\nu_X^m$, by
Lemma~\ref{lem:rotationparity}. More generally
use $i\boxtimes k^\vee$ with $i,k$ self-dual,
of symmetry $\nu_i\nu_k$. These indicators
are the entries of
\[
             S T^m L_X T^{-m} S^{-1}
\]
by the matrix identification of Theorem~\ref{li:frob}.
When $m=1$
the rotation is scalar and this gives the usual
parity for fusion. An odd multiplicity of $i$ in $Xk$
requires $\nu_i=\nu_X\nu_k$. Equivalently, the quotient
of the duality-invariant subring modulo two
by the span of pairs $Z+Z^\vee$ is graded by
the two signs on the remaining, self-dual basis.
Indeed those pairs span an ideal in the invariant
subring.

Choose $m$ odd and prime to the modular level and
write $r=m^{-1}$ there. Set
$H_X=\operatorname{diag}(S_{Z,X}/S_{Z,0})_Z$.
By Bruhat factorization and Verlinde,
\[
 T^r S T^m L_X T^{-m} S^{-1} T^{-r}
       = S D(m) H_X D(m)^{-1} S^{-1},
\]
where $D(m)$ is the signed diagonal-group
permutation up to a scalar. The simple $X$ is
self-dual. By Galois symmetry the entries of
$D(m)H_X D(m)^{-1}$ are, up to one common sign,
$S_{Z,gX}/S_{Z,g0}$ for the corresponding Galois
permutation $g$ (or its inverse, according to
convention). Consequently multiplying the last
display on the left by $L_{g0}$ gives
$\pm L_{gX}$. Its original unit column before
multiplication is duality invariant and integral
in algebraic integers, of degree $\nu_X$ in the
quotient modulo two. Thus $\nu_{gX}=\nu_{g0}\nu_X$.
All Galois permutations occur this way, since one
can always take an odd representative.

In a center the unit occurs once in $F(g0)$
by adjunction. Indeed the multiplicity vector of
$I(\mathbf1)$ is integral and fixed by $S$. Apply the
Galois automorphism to this equality and use the
signed permutation rule on the rows. The entry at
$g0$ is therefore the same as at $0$, namely one.
A self-duality on $F(g0)$ therefore has positive
symmetry. This proves the second assertion.
\end{proof}

\begin{corollary}\label{cor:rotationlocal}
Use the local factors of a center at two. On
duality-invariant columns modulo two, every odd
local operator preserves the grading in the proof
of Corollary~\ref{cor:rotationparity}. For a self-dual
simple $X$ each matrix $F_m(H_X)$ of
Lemma~\ref{lem:localadjacent} with $m$ even has
entries divisible by two between self-dual labels
of opposite signs. This also holds for $H_X$ of
a duality-invariant class with coefficients
integral at two.
\end{corollary}

\begin{proof}
Each odd upper unipotent is diagonal. The lower
unipotent is an integral multiplication matrix at
two by Theorem~\ref{thm:localintegral}, and its unit
column is duality invariant. As it has odd order
it is the square of such a multiplication matrix,
so has degree $+1$ in the graded quotient. These
operators generate the odd local groups.
Choose compatible roots constant on each dyadic twist.
For self-dual $X$, conjugating $F_m(H_X)$ by $S_* D_*(m)$
gives the full rescaled indicator matrix by
Theorem~\ref{li:weighted}, since odd operators commute
with the chosen roots. Its entries have the required
parity by Lemma~\ref{lem:rotationparity} with insertion
$i\boxtimes k^\vee$. Both the matrix and the conjugator
commute with duality, and the conjugator preserves the
grading on the quotient by the first assertion. This
gives the parity for $F_m(H_X)$. Changing roots only
rescales each entry by a unit.

Finally the sum of the two matrices
for $Z,Z^\vee$ has even entries between self-dual
labels since their matrices are conjugate by duality.
\end{proof}

\begin{corollary}\label{cor:rotationforget}
Suppose all simples of a spherical fusion category of
rank at least three are self-dual, and every nonunit
simple has second indicator $-1$. Then for any
self-dual simple $Y$ of the center, in the ordinary
Grothendieck ring we have
\[
             F(Y)\equiv [\mathbf1:F(Y)]\,\mathbf1\pmod2 .
\]
\end{corollary}
\begin{proof}
A symmetric self-duality implies even multiplicity
of each nonunit simple by restriction of the form to its
isotypic summand. This proves the assertion when
$\nu_Y=1$. A nonunit simple $X$ has $X^2\equiv\mathbf1$
modulo two, since the tensor square of its skew
self-duality is symmetric and the unit occurs once.

If $\nu_Y=-1$, the object $X^\vee\otimes F(Y)$ has
a symmetric self-duality. Indeed the map $Q$ in the
proof of Lemma~\ref{lem:rotationparity} uses the
half-braiding of $Y$ and has symmetry $\nu_Y\nu_X=1$.
Hence $XF(Y)$ is scalar modulo two. Multiplication
by $X$ gives $F(Y)\in\F_2 X$ in the reduced ring.
Taking two distinct nonunit simples proves the claim.
\end{proof}
\section{Large complementary lengths when the ordinary mass is smaller}
\label{sec:quarticsignedspread}

\begin{proposition}\label{prop:qsignedspread}
Suppose $s<t$, $E\ge10^{16}$ and each signed supplementary
codegree has a conjugate at least $10^{16}$. Then the
four supplementary codegrees form a single orbit of
degree four. Just one of them is at least $10^5$.
\end{proposition}

\begin{proof}
Use the two arrangements of
Theorem~\ref{thm:qsignedequalnorm}. In the first,
index the four conjugate labels by $G$, allowing
repetitions of the codegrees. In the second,
keep at most one position in each quadratic pair.
The bound on the sum of the three Fourier norms
in the proof of Theorem~\ref{thm:qsignedequalnorm}
restricts both arrangements to the same fifteen fields. The bound does not require
$s\ge t$, nor does the deletion of the principal
position require distinct lengths.

For $s<t$ the linear inequalities take the following
form. First $t\ge1/4$, since $1-t\le4s(1-s)$ and $s<t$.
For the retained entries use
\[
         s-t\le10^{-8},\qquad 1-4t\le10^{-8}.
\]
For $b=i/20$, $1\le i\le19$, add
\[
     s^2-s+2b(1-t)-b^2(Q+3-4t)\le 10^{-4}/400.
\]
Before deletion the right side may be taken to be
zero, by \cite[Lemma~7.1]{R7} and completing the square.
The error after deletion is less than the allowance
since the removed $q_0,p_0$ are at most $10^{-16}$
and $|y_0|\le\sqrt{8q_0}$.

In the first arrangement choose an additional position
$j$ with $r_j\le10^{-5}$, where $r_i$ denotes the
reciprocal on the supplementary orbit. For a cyclic
group use the involution or one of the two generators,
interchanging the latter if necessary.
This gives $40$ tests. In the second arrangement
use the $65$ pairs of modes of
Theorem~\ref{thm:qsignedequalnorm}.

The exact linear certificates are verified by
\rankfile{checks/quarticsignedspread.py}{\nolinkurl{checks/quarticsignedspread.py}}
using \rankfile{checks/quarticsignedspread.json}{\nolinkurl{checks/quarticsignedspread.json}}.
For $84$ of these $105$ choices a single \rankfile{checks/quarticsignedspread.json}{certificate}
suffices. For each other choice there are three
strict lower bounds $L_i$ on $q_i$ and three strict
upper bounds $U_i$ on $p_i$ at $i\ne0$.
The remaining choices of the first kind occur at
\[
 (8,16,16),\ (5,8,40),\ (5,12,60),\ (5,13,65),\
 (5,20,20),\ (5,15,15).
\]
Those of the second kind occur just in the middle
four fields on this list.
Use $\alpha_i<U_i/L_i$, $\alpha_0<1$ and the strict
minimum at zero. The ray calculation of
Theorem~\ref{thm:qsignedequalnorm} leaves $5$ and $49$
choices respectively, allowing for rounding.
For each, impose the three equalities
$p_i=\alpha_iq_i$ as in that calculation.
All fail, using $264$ \rankfile{checks/quarticsignedspread.json}{certificates} in total.
This excludes the second arrangement and any
additional large length in the first.
A repeated codegree in the first arrangement
would repeat the largest one as well.
\end{proof}
\section{Quadratic supplementary lengths and a quartic intrinsic dimension}
\label{sec:quarticsignedmixed}

\begin{theorem}\label{thm:qsignedmixed}
Assume $s<t$ and that $E$ generates $K$.
If every signed complementary formal codegree
has degree at most two, some $j\ne0$ satisfies
\[
                           q_0+q_j<10^{-20}.
\]
\end{theorem}

The essential point in the calculation below is that
one can recover $\alpha$ without first recovering
any of the four $\beta_i$. A product of two differences
of induction units suffices to remove all four
supplementary characters. For the last two possibilities
one needs just the unit coefficients on $X_g$ and $X_0^2$.

\subsection{Bounds for the fields}
Take $j$ with $v=q_j$ least among the three nonprincipal
entries. Assume $q_0+v\ge10^{-20}$. Thus $v\ge10^{-20}/2$.
As in Proposition~\ref{prop:qsignedspread}, $t\ge1/4$.
By the single-entry estimate of
Proposition~\ref{prop:qsignedfinite} the two largest
$q_i$ exceed $1/L$, with $L=130,4000,10^5$ according
as the largest conductor is at least $100$, between
$24$ and $99$, or below $24$. Indeed in the first
range one would otherwise have
$t\le 2/\sqrt{100}+6/130<1/4$. The two other estimates
use just $t+Q\ge\max(1-t,6s^2-6s+2)$ and the
Fourier inequalities.

Thus the polynomial discriminant $C$ of $\alpha$ has
$C^2<10^{304}$ as in Proposition~\ref{prop:qsignedfinite}.
Also $N_K(E)<10^{304}$. In fact
Proposition~\ref{prop:qsignedmatching} applies directly
unless a pair $(f_i,\beta_i)$ generates $K$.
In that case the four labels are conjugate,
with repeated lengths. By
Proposition~\ref{prop:qsignedspread}, either $E<10^{16}$
or all four lengths are below $10^{16}$. In the
first case $N_K(E)<10^{64}$ by maximality. In the second
use $N_K(E)\le C\prod_i f_i$.

\paragraph{Smallest nonprincipal reciprocal below $.014t$.}
Here $t-2(q_0+v)>.944t\ge.236$. At a cyclic generator
the faithful conductor is below $144$, as in
Theorem~\ref{thm:quarticsignedgrid}. At an involution
the conductor $d$ of its quadratic field is again one of
\[
          5,8,12,13,17,24,28,40,44,56,60.
\]
In a cyclic field the involution fixes all four
supplementary lengths, so the proof of the field bound
in Proposition~\ref{prop:qsignedfinite} is unchanged.
In that calculation the initial upper bound $t<.75$
follows from $.944t<\sqrt{(d,4)/d}$.
In a biquadratic field, bound the smaller of the
other conductors by the following strict upper bounds.
\[
\begin{array}{c|rrrr}
 d&5&8&12&\text{other}\\\hline
 B_0&1300&640&320&220
\end{array}
\]
Indeed in the proof there replace $Y$ by $|B-C'|$.
Use $\min(B,C')\le s/m<1.03$, so
$yY\le W+1.03Z$ still holds. Keep the relative
discriminant bound on $v$ but use only $x\le2v$ and
$P_0\le\sqrt{2/B_0}$. The same interval calculation,
omitting the step with $U_j+U_j^{-1}-2$, leaves
no interval. These bounds and the conductor list of
Section~\ref{sec:ncquartic} give $1054$ fields,
including both choices at $(40,80,80)$.

\paragraph{Smallest nonprincipal reciprocal at least $.014t$.}
Use the $345$ polynomials of
Theorem~\ref{thm:quarticsignedgrid}. Up to and including
this list the calculation there uses only $s<t$,
the lower bound on the three nonprincipal $q_i$
and the properties of $\alpha$.
Keep $A,B,C_1,M$ for their successive unsigned
coefficients and $u$ for the rational resolvent root.
In the biquadratic case the three resolvent roots $u$
give the three quadratic fields by the square classes of
$A^2-4(B-u)$, all nonzero on this list.
There are $131$ triples, adding $34$ to the field list.
For these extra fields all three nonprincipal $E_i$
are below $286$.

In the cyclic case use
\[
 V=A^2-4(B-u),\quad W=u^2-4M,\quad
 R=(B-u)^2-4(AC_1-4M-u(B-u)).
\]
The quadratic conductor $d$ is determined by $V$
if nonzero and by $W$ otherwise. For the faithful
conductor $b<4096$ use
\[
 b^2\le dR,\qquad
 db^2\mid R\big(u^2-2u(B-u)+AC_1-4M\big)^2 .
\]
Indeed $\sqrt R$ is the absolute product of the
two differences within pairs. Use the relative
discriminant bound \eqref{eq:qsignedrelative} and
the polynomial discriminant, which is also the
discriminant of the cubic resolvent. These give $335$
choices of polynomial and conductors.

Index cyclically, with $j_*=2$ the involution
and $\alpha_3>\alpha_1$. Set
\[
 a=\alpha_2-\alpha_0,\quad b_*=\alpha_3-\alpha_1,\quad
 x=q_2-q_0,\quad z=q_1-q_3 .
\]
Since $j_*$ fixes all four supplementary lengths,
\[
 n=b_*z-ax\in\Z_{\ge0},\qquad m=az+b_*x\in\Z_{>0}.
\]
Indeed $n=\tau(X_2)-1$ and the second expression
is the difference up to sign of the traces of
$X_1,X_3$. Positivity uses $x>0$ and the first
inequality. Use
\[
 n^2+m^2\le (a^2+b_*^2)(b,4)/b
\]
and solve for $x,z$, taking $x+z<1$.
There are $7262$ choices including the two
orientations of the quadratic coefficient when
nonzero. For every product $Y$ of two translated
$\alpha$'s require
\[
                 x(Y_2-Y_0)+z(Y_1-Y_3)\in\Z .
\]
This follows by subtracting the simultaneous translates
of the product by $j_*$ in the unit coefficient.
There remain $3117$ choices. The faithful projection
$b(\alpha_2 x)^2\le(b,2)$ leaves $413$ since
$p_2-p_0\ge\alpha_2 x$.
Put $q_0=l$, $q_3=l+y$. Using $l,y\ge0$, $y<1/2$
in $t-s>0$ gives
\[
 x(1-\alpha_2)+z(1-\alpha_1)+
                    (2-\alpha_1-\alpha_3)_+/2>0 ,
\]
leaving $218$ choices.

Finally take intervals of length $1/200$ for
$0\le l<1/4$, $0\le y<1/2$.
Use $1/4\le t=4l+2y+x+z<1$,
$q_2,q_3\ge .014t$, $s<t$,
\[
 d(x-2y-z)^2\le(d,4),\qquad
        2\max(p_0+p_2,p_1+p_3)\le t+\sqrt{(d,2)/d}.
\]
Use the outward enclosures of
Section~\ref{sec:quarticsignedgrid} and round outwards
on the $10^{-8}$ grid at this last step, allowing
three steps in the difference $x-2y-z$.
The $132$ choices left are all at
\[
       (d,b)=(5,15),(5,20),(5,40),(8,16),
                        (13,39),(13,52),(17,17).
\]
They add no field. The calculation of this subsection
is in \rankfile{checks/quarticsignedmixedfields.py}{\nolinkurl{checks/quarticsignedmixedfields.py}}.

\subsection{The list of signed dimensions and lengths}
Use \rankfile{checks/quarticsignedmixedlists.py}{\nolinkurl{checks/quarticsignedmixedlists.py}}.
Keep the notation for the primitive dimension ray
$E=hW$, $n=N_K(W)$, $M=\Tr_K(1/W)$ of
Proposition~\ref{prop:qsignedfinite}.
Here $M<h\le4M$. The \rankfile{checks/quarticsignedmixedlists.py}{first calculation} reconstructs
the four lengths from this ray.

\paragraph{Rays and scales.}
Enumerate the rays of \cite[\S10.5]{R7} with bounds
$10^{304},2\cdot10^{20},L,L$ as above, replacing all
three smaller bounds by $286$ on the $34$ extra
fields. In the preliminary cost test of
Proposition~\ref{prop:qsignedfinite} use the same
cyclic test. In a biquadratic field use
$N_K(E)\le U^8$ in place of $U^6$. Indeed the
product of two differences in
Proposition~\ref{prop:qsignedheight} still vanishes
on the signed complement, and its valuation
at the chosen position costs at most $\sum c_g$.
The three separation costs then give
$v(E)\le2\sum c_g$. Each squared ratio is at most
$N_K(E)$, since all conjugates of $E$ exceed one.

Require $g|\widehat q_g|^2\le(g,4)$ at $t=1/4$,
and work with $q_i/t$ as in
Section~\ref{sec:quartictracedual}, including the same
rounding allowance of three steps. Check minimality
at zero, the second largest ratio at least $1/L$,
and the norm and conjugate bounds at $h=M+1$.
Check strict maximality of $W$ by exact signs.
Choose two different indices $i,j$ in the biquadratic
case to cover the fixing indices of the supplementary
quadratic fields. In the cyclic case use the involution
alone. Apply \eqref{eq:quarticlowzero} or
\eqref{eq:quarticlowsingle} respectively to the signed
order and take the scale divisibility
\eqref{eq:quarticlowgcd}. The gcd is nonzero.
In fact the $U_g$ together generate $K$, since if
some $l$ fixed all of them then $E/l(E)$ would be
a rational positive unit, contrary to the degree of $E$.

For the scale interval use the following elementary
estimates. For any nonprincipal index $i$ write
$g$ for its quadratic conductor and $b=1$, or
take the faithful conductor and $b=2$ for a cyclic
generator. Set $x=q_0+q_i$.
Write $Q_b$ for an upper bound on $Q$. Use
\begin{align*}
 t&\le\sqrt{b(g,4)/g}+2x,\\
 Q_b&=\min(1,2\sqrt{b/g}-t+e(x),
                     \sqrt{b(g,4)/g}+e(x)),\\
 e(x)&=4x+2\sqrt{7x}.
\end{align*}
These are the pair estimates of
Proposition~\ref{prop:qsignedfinite}. Also use the
second estimate with $b=1$, $x=t-\max q_i$ at
every mode by the single-entry argument.
In particular require $Q_b$ at least
\[
 Q_*=\max(|1-2t|,1/2-t,4t+1/t-4,6t^2-7t+2).
\]
Start with intervals of length $.01$ for $t$
using the first two bounds and the single-entry
bound on $t+Q$, omitting the term $6t^2-7t+2$
and the upper bound involving $(g,4)$ on $Q$
at this stage. Enclose the intervals outwards
on the $10^{-5}$ grid.
Take all divisors $h$ in range with
$\Delta\mid nh^4$ and check the projection at
the actual $t$. For a single fixing index in a
biquadratic field require both completions of that
index and also the single-index version of the gcd.

The $2032517$ ray iterations give $15964$ rays
passing the scale divisibility bound and $66227$
scales. To shorten the divisor searches the check
first tries twelve recurrent prime divisors,
verifying each by trial division. It uses trial
division also on the remaining factor.

\paragraph{The moment congruences.}
Use the quadratic lengths of
Section~\ref{sec:quarticlowmass}, written as
\[
 F_\pm=m(X\pm Y\sqrt d)/2,\qquad
 v=(X^2-dY^2)/4,\quad u=X/v,\quad V=X^2/v-4 .
\]
Thus $v$ is squarefree dividing $d$, $u$ is integral,
$m\mid h$, and $V$ is the trace of the ratio minus
two. Their contribution to the reciprocal mass
multiplied by $h$ is $a=uh/m$. In this paragraph
$v$ denotes just the quadratic norm.
Put $L_0=h-M$. Use $a\le L_0$, so $V+4\le dL_0^2$.
This bounds the quadratic unit calculation.
An integral length $f$ contributes $h/f$ with
$f\mid h$ and $f\ge4$. By
Theorem~\ref{thm:qsignedfinish} there is at least
one quadratic pair.

Fix an index $i$ and use all pairs interchanged
by $i$. For $l=2,3,4$ put
\[
      C_l=\Tr_K((U_i^l-1)/W).
\]
Then
\[
 \begin{split}
 \sum aV&\equiv-C_2,\qquad
 \sum aV^2\equiv-(C_3-3C_2),\\
 \sum aV^3&\equiv-(C_4-5C_3+9C_2)\pmod h .
 \end{split}
\]
Indeed the weighted pair means of $U_i^l$ start at
$1,1$ and satisfy the recursion with trace $V+2$
and determinant one. Take the unit coefficients of
$U_i^l-1$ and eliminate lower powers of $V$.
Use also
\[
        2d\sum_{d}\frac{a^2V}{V+4}
            \le (d,4)h^2-dh^2|\widehat q_d|^2
\]
by Theorem~\ref{li:fourier}, now grouping pairs
of conductor $d$.

For two pairs with different fixing indices choose
each index in turn to see only the opposite pair.
For a single pair take any interchanging index.
Thus solve the first congruence for $h/m$ and check
the remaining two. Complete the reciprocal sum
to $L_0$ with rational lengths when necessary.
For two pairs of the same conductor use
$a_1+a_2=L_0$. For each pair of ratio traces the
three congruences are then linear in $a_2$.
This yields the following counts, including
a test of $F_\pm\mid E$ in the last column.
\[
\begin{array}{l|rr}
   &\text{congruences and projections}&\text{divisibility}\\\hline
 \text{one pair}&6345&6014\\
 \text{two pairs in one field}&3516&3159\\
 \text{two different fields}&1942&1776
\end{array}
\]

\paragraph{The discriminant.}
For each list check the six unit coefficients
of $U_i U_j$ as in \eqref{eq:quarticlowgcd}
and the second step of Theorem~\ref{thm:quarticlow}.
If all complementary lengths have odd norm in
their own fields, all would transfer, contrary
to $s<t$. These tests leave $10860$ lists.
At the actual $t$ compare $Q_b$ with $Q_*$ and
with $2S_0-1$, using
\[
     S_0=t^2+4\sum_f 1/f^2+2\sum_{\rm pairs}(u/m)^2 .
\]
Here the first sum uses rational lengths with
multiplicity. For each quadratic pair take its mean
on both labels in the proof of
Proposition~\ref{prop:qsignedlength}.
Use outward rounding in multiples of $10^{-11}$.
There remain $8408$ lists.

Use the signed analogue of Lemma~\ref{lem:quarticloworder}
with $N=N_K(E)$ and $P=\prod f_i$.
Its two tests apply to any full sublattice
of the projected order, since its discriminant
is a multiple of the discriminant of that order.
Use the lattice $B$ generated by pairwise products
of $1$ and the translates of the $U_i$.
If the four lengths are distinct, let $A$ be
the product of the discriminants of the quadratic
pairs, one factor per pair. Then
\[
       N A\mid P\disc B,\qquad
       \Delta A\mid NP,\qquad \Delta A NP\ \text{is a square}.
\]
In fact these pairs give precisely the quadratic
character fields on the supplement. For the first
test keep the factor $\disc(A')$ in the proof of
Lemma~\ref{lem:quarticloworder}. Use
Proposition~\ref{li:conductor} for the others.
If two rational lengths coincide, use only the
square test away from their prime divisors, taking
$A$ from the unique quadratic pair as before.
The other character fields can ramify only at
primes dividing that common length. For two copies
of the same quadratic pair omit all three additional
tests. This gives $4945$ lists on $1260$ dimensions
in $72$ fields.

\subsection{Recovering the dimension quotient}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:qsignedmixed}]
For a given $E=hW$ put $R_E=1+\lfloor16nh^3/w_0\rfloor$,
where $w_0/16$ is the constant coordinate of $W$.
As in Section~\ref{sec:quarticsignedfinish},
all conjugates of $\alpha$ are strictly between
$1/R_E$ and $R_E$. Use $R=\max R_E$ on each field
and an upper bound $G$ for the second largest
conjugate of $\alpha$. Start $G$ at $\min(R,L)$
and replace it by $\lceil G/2\rceil$ as long as
this strictly reduces it and at most one nonprincipal
$E_i$ exceeds the new bound on each row.
Thus at least three conjugates of $R\alpha$ are at
most $RG$. Use the primitive rays of
\cite[\S10.5]{R7} with bounds $R^2,RG,RG,RG$.
Take a strict maximum at zero and then translate
to a strict minimum below one. There are $565691$
ray iterations and $204530$ translates after the
first bounds, including the constant coordinate
below $R$.

Write $\alpha=kV$ for such a primitive $V$ and
$Y_i=\Tr_K(i(V)/W)$. These traces are integral
by primitivity as in Section~\ref{sec:quarticsignedfinite}.
Use the constant coordinate below $R_E$,
$\Delta N_K(V)\mid N_K(E)$, and $Y_0<M$.
This leaves $160821$ matches. Require $k\mid h$
by $D=E/(kV)$ integral. For just one fixing index
$i$ and the other two indices $j,l$ require
\[
        k(Y_i-Y_0),\quad k(Y_j-Y_l)\in h\Z,
                    \qquad Y_i\ge Y_0 .
\]
For two different fixing indices $i,j$, with
$l$ the third, require
\[
                     k(Y_0+Y_l-Y_i-Y_j)\in h\Z .
\]
These follow by taking the unit coefficient
on products of $X_g$ with the linear differences
of \eqref{eq:quarticlowsingle} or
\eqref{eq:quarticlowzero}. Equivalently, take the
same combinations of $\tau(X_g)$ directly.
The inequality uses $\tau(X_i)\ge1$.
For each choice of fixing indices compare the
required multiple with the upper bounds on $k$
from $kY_0<M$ and $k^4\Delta N_K(V)\le N_K(E)$.
There remain $8369$ choices.

Use $s=kY_0/h$, $t=M/h$, $(1-2s)^2\le t$.
Check $D$ integral with field norm divisible
by $\Delta$ and at least $5\Delta$, its strict
maximum at zero and $kV<1$.
Use the three simultaneous projection bounds
of Section~\ref{sec:quarticsignedfinish}
on $p,q$. There are $195$ choices.

Let $B_0$ be the additive span of $1$ and all
translates of $\alpha,U_i$ on the signed dimension
component, and $B_{j+1}$ the span of products of
two members of $B_j$. Let $Z$ be either element
supported on this component as in
\eqref{eq:quarticlowsingle} or \eqref{eq:quarticlowzero},
using the actual fixing indices. Thus
\[
               \Tr_K(q Z B_j)\subseteq\Z .
\]
For $j=0,1,2$ this leaves $27,20,20$ choices in turn.
Return to the lists and impose
\[
 Q_b\ge\max\left(|1-2t|,6s^2-6s+2-t,
              1-4(1-t)+\frac{(1-t)^2}{s(1-s)}\right),
                      \qquad N\mid P\disc(B_3).
\]
The remaining two choices both satisfy
$g(2|\widehat p_g|^2+|\widehat q_g|^2+N_g)\le4$
in the notation of \eqref{eq:qescapeN}.
The calculation is in
\rankfile{checks/quarticsignedmixed.py}{\nolinkurl{checks/quarticsignedmixed.py}}.

\paragraph{The last pair.}
Both have $K=\Q(\sqrt2,\sqrt3)$ and, in the
radical basis $1,\sqrt8,\sqrt{12},\sqrt{24}$,
\[
       E=192(336,112,96,64)/16,\qquad
       \alpha=(160,-40,32,-32)/16 .
\]
In particular $s=7/24$, $t=7/16$,
$\Tr_K(q\alpha^2)=71/24$, and at the involution
$l$ fixing $\sqrt{24}$,
$\Tr_K(q\,l(\alpha))-s=1/6$. The quadratic pair
has the form $m(3\pm2\sqrt2)$ and the two rational
lengths are
\[
                      (m;f,g)=(16;6,48),\quad(96;4,4).
\]
At $m=16$, in the difference of unit coefficients
on $X_l$ and $X_0$ the rational positions have
total contribution zero. The quadratic pair
contributes a multiple of $1/16$, incompatible
with $1/6$.

At $m=96$ the two evaluations $\beta$ at length
four have integral sum at least two. Since
$1-s=17/24<3/4$, both are one by AM--GM.
The remaining two positions have
\[
          \frac{\beta_\pm}{96(3\pm2\sqrt2)}
                    =\frac{10\pm a\sqrt2}{96}
\]
for some integer $a$. Indeed they are conjugates
in $\Q(\sqrt2)$, the denominator after removing
the unit is $96$, and their sum is $5/24$.
Consequently
\[
           \tau(X_0^2)=\frac{466+80a+6a^2}{48}.
\]
The numerator cannot be zero modulo sixteen.
This excludes the last possibility.
\end{proof}
\section{A projected Gram argument with moving complementary values}
\label{sec:quarticprojectedgram}

Continue in the setting of Section~\ref{sec:quarticsigned},
allowing arbitrary signed complementary values and
either order of $s,t$. Take an involution $j$ and write
\[
 (q_0,q_j,q_i,q_k)=(u,v,y,z),\qquad
 (\alpha_0,\alpha_j,\alpha_i,\alpha_k)=(a,A,B,C),
 \qquad k=i+j,\quad y\le z.
\]
As before put $U=U_j=q_j/q_0$, $r=u/v$, $R=z/y$,
$x=u+v$. Assume $U$ has degree four. We denote the
quadratic field fixed by $j$ by $K_0$ and its conductor
by $d$, using primes for conjugation there. Let $M$
be a positive integer such that
\begin{equation}\label{eq:qprojectedparameter}
 M\ge\max(10^6,d,1/y,1/(vA)),\qquad
 M[Y]\in\Z,\qquad [Y]=\Tr_K(qY)
\end{equation}
for every dimension projection $Y$ of an integral signed
class. For the denominator see Section~\ref{sec:quarticmovinggram}.
We use $X=\alpha$, $W=jX$, $V=XU$, $P=XW$, $F=X+W$
on that projection.

\begin{theorem}\label{thm:qprojectedgram}
If $v<M^{-1000}$, one of the following holds.
\begin{enumerate}
\item $X=\gamma/U$ with $\gamma$ a positive integer.
\item $U=W/X$ and either $P$ is a positive integer
or $P=\rho F$ with $\rho$ positive rational.
\end{enumerate}
In either case $[W]<s$, so $j$ does not fix all the
complementary codegrees or all the $\beta_i$.
\end{theorem}

We prove the theorem in steps. All products of
translates of $X,U$ and inverses of translates of $U$
can be used in \eqref{eq:qprojectedparameter} by
simultaneous induction. A list of $l$ independent
such projections has Gram determinant for $[Y Z]$
at least $M^{-l}$. We apply Hadamard's bound to the
weighted evaluation rows, or the row removal bound
of Lemma~\ref{lem:qsignedgram}.

\begin{lemma}\label{lem:qprojectedmoment}
Let $T$ be an irrational quadratic integer with $T,T'\ge2$,
and $b,b'$ positive weights in the same quadratic
field. Suppose $b^2/(T+c)$ is a $d$-number for
$c=0$ or $2$. For $h=0,1,2$ let
$L_h=\Tr_{K_0}(b T^h)$ and suppose
$D L_h\in\Z$ for an integer $D>0$.
Then
\[
                    T\le (D^2L_0L_2)^4
                      (D^2L_0(L_2+2cL_1+c^2L_0))^2 .
\]
\end{lemma}
\begin{proof}
Put $Z=D(L_0 T-L_1)$. Then $bZ$ has trace zero,
so $Z^2(T+c)$ is a $d$-number. Here
$N_{K_0}Z=D^2(L_1^2-L_0L_2)<0$.
Every common ideal divisor of $T+c,T'+c$ divides
\[
 N_{K_0}Z-D^2(L_1+cL_0)^2
       =-D^2 L_0(L_2+2cL_1+c^2L_0).
\]
Indeed reduce the left side using the definition
of $Z$. The valuation of $T+c$ is at most the
common valuation plus twice the valuation of
$N_{K_0}Z$, by the $d$-number identity.
Taking norms gives the bound.
\end{proof}

\begin{lemma}\label{lem:qprojectedmu}
For $v<M^{-1000}$ we have $\mu=u/v^2\le M^{30}$.
\end{lemma}
\begin{proof}
Put $T=U+U^{-1}+2$ so that $x^2/T=q\,j(q)$
is a $d$-number. We have $T\le4/r$, $T'\le4M$.
If $\theta=r^2/v\ge M^{-30}$ then
$[T^2]\le32/\theta+16M^2<M^{31}$.
Lemma~\ref{lem:qprojectedmoment} with $b=x,D=M,c=0$
gives $T<M^{203}$. This contradicts
\[
 M^{-2}\le t[T^2]-[T]^2=x(t-x)(T-T')^2 .
\]
Thus $\theta<M^{-30}$. Suppose $\mu>M^{30}$.
For $1,U,V$ the sum of the squared norms of the
weighted rows at $0,j$ is below $M^{-29}$, since
$u/r^2=1/\mu$, $v(rA)^2\le\theta$.
The other two rows have squared norms below $M^5$.
Hence $V=b_0+b_1 U$ by the Gram bound.
But $b_1=(a-r^2 A)/(1-r^2)$ has modulus below
three, while $b_0=r A-rb_1>M^{28}$.
This contradicts $V_i=BR\le M^2$.
\end{proof}

Assume $v<M^{-1000}$ throughout the proof and put
\[
        \sigma=[W],\qquad
        g=[P],\qquad e=[W^2],\qquad k_*=[W P].
\]
We have
\begin{equation}\label{eq:qprojectedbasic}
 M^{-1}\le\sigma<M^2,\quad
 M^{-1}\le g<M^3,\quad
 e,k_*<M^{31},\qquad M^{-3}<B,C<M .
\end{equation}
Indeed $uA^2\le\mu$, $a<\min(1,B,C)$, and
$g=xaA+(t-x)BC\le2a+BC$.
The bound on $B,C$ follows using $B,C<1/y$.
In particular $F-F'>1/(2Mv)$.

\begin{lemma}\label{lem:qprojectedintercept}
Suppose $V+W\ne\gamma(1+U)$ for
$\gamma=\sigma/t$. Then $U=W/X$ and $P$ is a positive
integer or a rational multiple of $F$.
\end{lemma}
\begin{proof}
Put $\delta_0=u A+v a-\gamma x$. If this were
zero, the vanishing of $[W]-\gamma t$ on each
pair would give the excluded relation. As in
Theorem~\ref{thm:qsignedpair},
\[
 (F-F')\delta_0=e+g-\gamma(s+\sigma),\qquad
 (P-P')\delta_0=k_*-\gamma g.
\]
Consequently $\rho=(P-P')/(F-F')$ is rational
of denominator below $M^{35}$ by
\eqref{eq:qprojectedbasic}, after clearing both
right sides by $M(Mt)$. Also
$|\rho-a|<M^4v$ by $P-a F=-a^2$.

If $P-\rho F\ne0$, multiplication by the denominator
of $\rho$ gives a nonzero rational integer divisible
by $X$. Its modulus is below $M^{38}$ by evaluation
at the primed place. Thus $N_K(X)<M^{152}$,
so $a<M^{159}v$ by $A\ge1/(Mv)$ and $BC>M^{-6}$.
This forces $\rho=0$, giving $P=P'$ integral.

\paragraph{Dependent columns.}
On $1,U,V,W$ the involution $Y\mapsto Uj(Y)$
exchanges the first pair and the second pair.
If the four columns are dependent, the excluded
relation on the sums leaves
\[
              V-W=\delta(U-1),\qquad
          \delta=\frac{a-rA}{1-r}<a .
\]
Indeed the factor on the sums would be $\gamma$
by taking brackets. We have
$U=(W-\delta)/(X-\delta)$, so $q/(X-\delta)$
is positive and fixed by $j$. This gives
$s-\sigma=[X-W]>0$ by taking the two pair sums.
Multiplication of the displayed relation by $W$
gives
\[
                   \delta=(g-e)/(s-\sigma).
\]
Thus $\delta$ has denominator at most $M$ and
modulus below $M^{33}$.

Suppose $\delta\ne0$. For constant $P$ we have
$\delta<0$ by the bound for $a$. Every conjugate of
$X-\delta$ exceeds $1/M$, with one exceeding $1/(Mv)$.
But $X-\delta$ divides $P-\delta^2$ after clearing
denominators, since $W-\delta=U(X-\delta)$.
Explicitly, for $h=\operatorname{den}(\delta)$,
$h(X-\delta)$ divides $h^2(P-\delta^2)$.
The norms force $P=\delta^2$, whence
$U=-\delta/X$, a case of the excluded relation.

For $P=\rho F$ we have
\[
             \rho=\frac{aA}{a+A}=\frac{BC}{B+C},
             \qquad 0<a-\rho<Mv .
\]
If $\delta\ne\rho$ then $\rho-\delta>M^{-37}$
by the denominators. Here $h(X-\delta)$ divides
$h^2\delta(2\rho-\delta)$ for the common
denominator $h\le M^{36}$, by subtracting
$P-\rho F$. The integer on the right is nonzero
of modulus below $M^{139}$, impossible by norms.

It remains to exclude $\delta=\rho$. Put
$Z=(X-\rho)/\rho=X/W$, a unit inverted by $j$.
Now $U=Z^{-2}$ and $b=q/Z$ is a $d$-number
fixed by $j$. Set $T=Z+1/Z$, so $x=bT$ and
$T+2=F/\rho=P/\rho^2$ is a $d$-number.
For the three moments of Lemma~\ref{lem:qprojectedmoment}
we have
\[
       2L_0=\sigma/\rho-t,\qquad
         L_1=t,\qquad L_2=(s+\sigma)/\rho-2t .
\]
These positive rationals have common denominator
$D\le M^{37}$, using the positive numerator of
$\rho<1$. Since $1/\rho=1/B+1/C<2M^3$, they
are below $M^6$. The lemma with $c=2$ now gives
$T<M^{520}$, contrary to
$T\ge A/a>1/(Mv)$.
This proves $\delta=0$, and hence $U=W/X$,
in all dependent cases.

\paragraph{Independent columns.}
Suppose now $1,U,V,W$ independent.
The weighted squared row norms at $0,j$ are below
$M^{61}/\mu$ and $M^{62} v$, respectively, since
$u/r^2=1/\mu$, $u A^2\le\mu$, $r A\le\mu$.
The other two are below $M^5$. Thus
\[
                  M^{-4}\le\det\operatorname{Gram}
                      <M^{133}v/\mu,\qquad \mu<M^{137} v .
\]
By \eqref{eq:qprojectedbasic} we can now replace
$M^{31}$ by $M^4$ in the bounds for $e,k_*$.

Suppose first $P=\rho F$ and put
$F_*=e/(\sigma-\rho t)$.
As $B-\rho,C-\rho\ge M^{-6}/(2M)$, the denominator
in this expression is above $M^{-9}$, so $F_*$
has rational denominator below $M^{37}$.
As in Theorem~\ref{thm:qsignedpair},
\[
 (\sigma-\rho t)(F_*-F')=(F-F')
                   (u(A-a)+x(a-\rho)).
\]
Consequently $0<F_*-F'<M^{149}v$.
Since $F'/F$ is a unit,
$Y=(F-F_*)F'/F$ is cleared by the denominator of
$F_*$. Here $|Y-F_*|<M^{150}v$ and
$-M^{153}<Y'<0$. This contradicts the quadratic
norm of $Y-F_*$.

We are left with constant $P$, so
$v<a=P/A\le M^3 v$. Put $\omega=u/v^4$.
For $\omega>M^{30}$ use $1,W,V$, independent
by assumption. Removing the rows $0,j$ now costs
less than $M^{-23}$, by
$u(a/r)^2\le M^6/\omega$ and $u A^2\le\mu$.
The Gram trace is below $M^6$, impossible.
For $\omega<M^{-30}$ use $1,W,W^2$. Now
$u A^4\le\omega$ and the same test applies.
For $M^{-30}\le\omega\le M^{30}$ use
$1,W,W^2,V$. The Gram trace is below $M^{37}$
and the row at $j$ costs less than $2v$.
Thus $V=b_0+b_1W+b_2W^2$ by the Gram bound.
The three coefficients have a common denominator
and numerators below $M^{115}$ by Cramer's rule
after multiplication of the entries by $M$.
At $j$ we have $W_j=a$ and $V_j=rA\le M^{30}v^2$.
Clearing denominators gives first $b_0=0$ and
then $b_1=0$.

Thus $U=b_2W^3/P$, and applying $j$ gives
$b_2^2 P=1$. Write $P=n^2$ with $1\le n\le M$,
so $\lambda=W/n$ satisfies $\lambda^3=U$ and is a
unit inverted by $j$. Put
\[
 T=\lambda+1/\lambda,\qquad
 b=u\lambda+v/\lambda .
\]
Then $b^2/(T+2)=uv$ is a $d$-number and
\[
 L_0=\sigma/n,\qquad
 L_1=t+e/n^2,\qquad
 L_2=t+(2\sigma+s)/n
\]
by expanding $\lambda T^h$. Use
Lemma~\ref{lem:qprojectedmoment} with $c=2$,
$D=Mn^2\le M^3$, $L_h<M^5$. It gives $T<M^{100}$
whereas $T\ge A/n\ge1/(M^2 v)$. This finishes
the independent case.
\end{proof}

\begin{lemma}\label{lem:qprojectedsums}
Suppose $V+W=\gamma(1+U)$, $\gamma=\sigma/t$.
Then $X=\gamma/U$ or $U=W/X$ with
$P=(\gamma/2)F$.
\end{lemma}
\begin{proof}
The rational number $\gamma$ is
$(a+rA)/(1+r)=(BR+C)/(R+1)$, so
$M^{-3}<\gamma<M$.
Since $B,C>a$ we have
$B+C-2a\le(1+R)(\gamma-a)\le2M\mu$.
Thus
\[
 M^{-2}\le e-\gamma^2 t=[(W-\gamma)^2]
       \le \mu+2vM^2+4M^2\mu^2 .
\]
For the lower bound use $M(Mt)$ times the variance.
In particular $\mu>M^{-6}$.

We adapt the calculation of
Theorem~\ref{thm:qsignedexception}, keeping both
possible signs on the second pair. Put
\[
 \Gamma=W/(XU),\quad T=U+U^{-1}+2,\quad
 Z=2+\Gamma+\Gamma^{-1}=\gamma^2 T/P.
\]
Here $\Gamma$ is a unit inverted by $j$ and
$X=\gamma(1+U^{-1})/(1+\Gamma)$.
If $\Gamma=1$ then $U=W/X$ and $P=(\gamma/2)F$.
Otherwise $Z,Z'>4$ and $Z'<M^{10}$
by \eqref{eq:qprojectedbasic}.

Use quadratic elements
\[
 K_1=xT,\quad W_1=xP,\quad
 d_1=K_1-\eta W_1,\quad \eta=4/\gamma^2,\qquad
 Y=x(U-U^{-1})\frac{\Gamma-1}{\Gamma+1}.
\]
As in \eqref{eq:qsignedvar} we have
\begin{align*}
 K_1+K_1'&=\ell=L+4t,\qquad W_1+W_1'=g,
       &d_1+d_1'&=H=\ell-\eta g,\\
 Y+Y'&=C_*=-L-2(\sigma-s)/\gamma,
       &Y^2&=d_1(K_1-4x),\\
 (H Y-C_*d_1)^2&=D_0 d_1 d_1',
       &D_0&=HL-C_*^2\ge0 .
\end{align*}
In particular $L=[T]-4t$. The two $d_1$ values
are positive since $d_1/K_1=1-4/Z$.
We have $M^{-30}\le K_1\le\ell<M^7$, using
$1/\mu\le xT\le 8/\mu$. The same upper bound holds
for $H,L,|C_*|$.
Write $\gamma=h/(Mt)$ with $h=M\sigma$.
Then $B_0=Mh^2\le M^7$ clears $\ell,H,C_*,L,g/\gamma^2$.

If $R_*=L+H-2C_*=0$ then $Y=d_1$ and
$Y'=d_1'$ by summing $(Y-d_1)^2/d_1$.
This gives $P=\gamma^2$ and $Z=T$. Thus
$\Gamma=U$ or $U^{-1}$, the latter forcing $X=W$.
In the former case $X=\gamma/U$ as desired.
We assume $R_*>0$ from now on.

\paragraph{An irrational $Z$.}
We claim $Z\le M^{450}$. Suppose $Z>M^{120}$.
Then $P\ge g/t$. Indeed if $P<g/t$ then
$0<P'-g/t=(g/t-P)x/(t-x)$ contradicts the
quadratic norm of $P-g/t$, cleared by $Mt$.
Thus $x\le M W_1$, and
$W_1=\gamma^2 K_1/Z<M^9/Z$, $W_1'>g/2$.
Also $\Gamma>1$ since
$\Gamma=rA/a\ge\mu/M>M^{-7}$.
Consequently $Y>0$, $d_1>K_1/2$.

Put $m=D_0/R_*$, $A_*=(H-m)/g$,
$b=(\ell-m)/g$. The identity
\[
 R_*(m-d_1)=2(H-C_*)(Y-d_1)+H(Y-d_1)^2/d_1
\]
gives $|m-d_1|<M^{24}W_1$ since
$R_*\ge B_0^{-1}$ and both $|Y-d_1|$ and
$(Y-d_1)^2/d_1$ are at most
$|\eta W_1-4x|<M^8W_1$.
Thus $|m-K_1|<M^{25}W_1$, in particular $m>0$.
Define
\[
     a_0=\gamma^2 A_*,\qquad
     b_0=\gamma^2 b=4+a_0,\qquad c_0=\gamma^2 m/g .
\]
These are nonnegative and below $M^{11}$, since
$H-m=(H-C_*)^2/R_*$. They have a common
denominator
\[
 B_2=B_0^2 R_* (Mg)(Mt)^2 \le M^{29}.
\]
The identity $Z'=\gamma^2(\ell-K_1)/(g-W_1)$
gives $|Z'-b_0|<M^{30}W_1$. Therefore
\[
              D=(Z-b_0)(Z'-b_0),\qquad |D|<M^{40}.
\]
If $a_0=0$ then $C_*=H$ and
$d_1'=H^2(Y-d_1)^2/(D_0 d_1)$.
Here $D_0\ge B_0^{-2}$ and $d_1>M^{-31}$.
Thus $Z'-4=\gamma^2 d_1'/W_1'<M^{100}/Z^2$,
contrary to the norm of $Z-4$.

For $a_0>0$, set $S=Z+Z'-2b_0$ and
\[
              a_1=a_0+D/a_0,\qquad c_1=c_0+D/c_0.
\]
By the factorization \eqref{eq:qsignedfactors}
after multiplying both factors by $\gamma^2$,
\[
   (2S+a_1-c_1-2w)(2S+a_1-c_1+2w)=(a_1+c_1)^2
\]
for some rational $w$. Indeed that calculation
only uses $m(H-C_*)\ne0$ and the displayed quadratic
identities. Here $|a_1|,|c_1|<M^{70}$ and
$B_3=B_2(B_2a_0)(B_2 c_0)<M^{109}$ clears
$S,a_1,c_1$ and hence $w$ by the square identity
$w^2=(S+a_1)(S-c_1)$. If $a_1+c_1\ne0$ each
factor has modulus at most $B_3(a_1+c_1)^2$.
This proves $Z<M^{252}$.

If $a_1+c_1=0$ then $D=-a_0 c_0$.
The number $W_1^2/Z$ is a $d$-number since
$x^2/T=q\,j(q)$ is. But
\[
          W_1=g(b_0+c_0-Z')/(Z-Z'),
\]
and $(Z-Z')^2$ is rational. Hence
$Z(b_0+c_0-Z)^2$ is also a $d$-number.
Write $(z_0,z_1,b_2,c_2,a_2)=
B_2(Z,Z',b_0,c_0,a_0)$.
The equation for $D$ gives, modulo $z_0$,
\[
 b_2 z_1\equiv b_2^2+a_2 c_2,\qquad
 b_2(b_2+c_2-z_1)\equiv4B_2 c_2 .
\]
Since $z_0$ divides $z_1(b_2+c_2-z_1)^2$,
it divides the positive integer
$(b_2^2+a_2 c_2)(4B_2 c_2)^2<M^{224}$.
This gives $Z<M^{448}$ by norms and proves the claim.

\paragraph{Clearing $x$.}
In the irrational case
$B_4=B_0\sqrt d\,|Z-Z'|$ is a positive integer
below $M^{459}$, clearing $K_1,d_1$ by
\[
          K_1=Z(\ell-g Z'/\gamma^2)/(Z-Z'),
          \qquad d_1=(1-4/Z)K_1 .
\]
If $Z$ is rational, $1+\Gamma$ is a $d$-number
by quadratic conjugation. The formula for $X$
shows that $1+U$ is a $d$-number as well.
Hence $x=q(1+U)$ and $T=ZP/\gamma^2$ are
$d$-numbers. Put $\lambda=K_1/K_1'$, a unit
with both conjugates below $M^{38}$, using
$K_1'\ge4(t-x)$. Since
$K_1=\ell\lambda/(1+\lambda)$ and
$d_1=H\lambda/(1+\lambda)$, we may now use
$B_4=B_0 N_{K_0}(1+\lambda)$.

In both cases $B_0B_4$ clears $G_*=HY-C_*d_1$
by its square. As
\[
 H^2(K_1-4x)=C_*^2d_1+2C_*G_*+D_0d_1',
\]
$4 B_4(B_0H)^2<M^{488}$ clears $x$, impossible by
$0<x(t-x)<2 M^{-1000}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qprojectedgram}]
Apply Lemmas~\ref{lem:qprojectedintercept}
and~\ref{lem:qprojectedsums}. For $X=\gamma/U$,
integrality makes $\gamma$ a positive integer,
and $[W]=\gamma t<s=\gamma[U^{-1}]$ by the
strict inequality $[U+U^{-1}-2]>0$.
For $U=W/X$, $q/X$ is fixed by $j$, so
$[X-W]>0$ by the sum of the two weighted squares.
Finally if $j$ fixes all the complementary codegrees
or all the $\beta_i$, we have
$[W]-s=\tau(X_j)-1\ge0$ by simultaneous induction.
\end{proof}

\rankchapter{quarticprojectedtypes}{Moving quartic pairs and transitive actions}{%
We distinguish two moving pairs from a transitive action on the
four supplementary positions. The local calculations also narrow
the list of octic conductors.}
\section{The two field types at a projected pair}
\label{sec:quarticprojectedtypes}
Keep the notation of Section~\ref{sec:quarticprojectedgram}.

\begin{proposition}\label{prop:qprojectedtypes}
Suppose $v<M^{-1000}$ and $U=W/X$.
\begin{enumerate}
\item If $P$ is a positive integer, $K$ is biquadratic.
In this case $q=cX$ with $c\in K_0$ a $d$-number and
\[
 \Tr_{K_0}c=\sigma/(2P),\qquad
 \Tr_{K_0}(c F)=t,\qquad
 \Tr_{K_0}(c F^2)=s+\sigma .
\]
\item If $P=\rho F$ for $\rho\in\Q$, $K$ is cyclic.
In this case, for $Z=1+U$ and $T=U+U^{-1}+2$,
\[
 \rho=\sigma/(2t),\quad
 b=xT=(s+\sigma)/(2\rho),\quad
 E=ZT/b,\quad D=Z^2/(\rho b).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Since $U=W/X$, $c=q/X$ belongs to $K_0$.
The moment identities follow from $s=[X]$,
$\sigma=[W]$ and $q+jq=x=c F$.

\paragraph{A constant pair product.}
Let $P$ be integral and suppose $K$ cyclic.
Set $\xi=t/\Tr_{K_0}c$, $D_1=N_{K_0}(F-\xi)$.
By the moments,
\[
         D_1=\xi^2-(s+\sigma)/\Tr_{K_0} c<0.
\]
Here $P\le M^2$ and $\xi\le M^4$, $|D_1|<M^7$.
Put $h=M\sigma<M^3$. Then $h\xi$ and $h^2 D_1$
are integers.
The quadratic integer
$Y=X\cdot iX+W\cdot kX$ satisfies
\[
 Y-Y'=(X-W)(iX-kX),\qquad
               \Tr_{K_0}(cY)=[iX].
\]
The second identity gives
\[
      h(Y-Y')(F-\xi)=(F-F')(hY-2PM[iX]).
\]
Consequently $F-F'$ divides $h^2D_1(Y-Y')$ in
$\mathcal O_{K_0}$. Since
$(Y-Y')^2=(F^2-4P)((F')^2-4P)$, it follows that
$F-F'$ divides
\[
             (h^2D_1)^2(F^2-4P)^2 .
\]
It also divides $G(F)$ with $G(V)=h^2((V-\xi)^2-D_1)$.
The resultant of $G(V)$ and $V^2-4P$ is a nonzero
integer, as the first has no real root. Its modulus
is below $M^{32}$ by evaluation at $\pm2\sqrt P$.
Hence $F-F'$ divides a nonzero integer of modulus
below $M^{90}$, contrary to $F-F'>1/(2 M v)$.

\paragraph{A proportional pair product.}
Here $\sigma=2\rho t$ and
\[
           T=F/\rho=P/\rho^2,\qquad
           b=x T,\qquad L=b+b'=(s+\sigma)/\rho .
\]
The quadratic integer $T$ is a $d$-number, as are
$x=cF$ and $b$. Write $S=T+T'$.
We have $M^{-1}<b,b'<M^6$ by
$T\ge A/\rho$, $T'\ge4$,
$1/\rho=1/B+1/C<2M^3$.
The unit $\lambda=b/b'$ and its conjugate are
therefore below $M^7$. Thus
$b=L\lambda/(1+\lambda)$ and there exists a positive
integer $H<M^{12}$ clearing $b,t$. For instance
take $H=M\,(M\sigma)N_{K_0}(1+\lambda)$.

Put $\epsilon=1$ in the biquadratic case and $-1$
in the cyclic case. Taking brackets on the translate
$iU$, we have
\[
  2[iU]=t(S-2)-L-
   (U-U^{-1})\,i(U-U^{-1})
           \left(\frac{x}{T}+\epsilon\frac{x'}{T'}\right).
\]
Indeed $q-jq=-x(U-U^{-1})/T$ and $i^2$ acts
as the identity or as $j$. Squaring the last term
and multiplying by $H^2 N_{K_0}T$ shows that $T$
divides
\[
       N_{K_0}(T-4)\,
       H^2\big((tS-L)^2+2(\epsilon-1)N_{K_0}b\big).
\]
As $T$ divides $T'$ and $S$, it divides the integer
$16H^2(b+\epsilon b')^2$. The latter has modulus
below $M^{37}$ while $T>1/(M v)$, so $b+\epsilon b'=0$.
This proves cyclicity and $b=b'$. The final formulas
follow by $x=q(1+U)$ and $X=\rho(1+1/U)$.
\end{proof}

\begin{corollary}\label{cor:qprojectedsmall}
If $s\le t$ and each signed complementary codegree
has degree at most two, then $v\ge M^{-1000}$.
\end{corollary}
\begin{proof}
Suppose otherwise. The first alternative of
Theorem~\ref{thm:qprojectedgram} gives
$s=\gamma[U^{-1}]>t$.
For $U=W/X$ with constant $P$ use $q=cX$
with $c>0$ fixed by $j$ and
\[
           X^2+W^2>\sqrt P(X+W).
\]
Thus $s>\sqrt P\,t\ge t$. In the only other case,
$K$ is cyclic by Proposition~\ref{prop:qprojectedtypes},
so $j$ fixes all the complementary codegrees,
again impossible.
\end{proof}

\section{The octic field of conductor eighty}\label{sec:oct80}

\begin{theorem}\label{thm:oct80}
The field $\Q(\zeta_{16})^+(\sqrt5)$ does not occur
in Theorem~\ref{thm:octthird}.
\end{theorem}

The calculation uses the four successive squares of
a rotation from Section~\ref{sec:oct48}. Here both
characters with dyadic conductor sixteen have an even
restriction to the odd level. This gives an arithmetic
test on their phases. The verification is in
\rankfile{checks/oct80.cc}{\nolinkurl{checks/oct80.cc}}, using C++17 with assertions enabled.

Keep $p,y,z,E_*,A,A_2$ as in
Sections~\ref{sec:octthird}--\ref{sec:octcyclic}. Put
\[
 x=2\cos(\pi/8),\quad s=\sqrt2=x^2-2,\quad
 x'=x^3-3x,\quad \phi=(1+\sqrt5)/2,\quad
 L=\Q(x),\quad K=L(\phi).
\]
Use the integral basis $1,x,s,x'$ followed by its
multiples by $\phi$, by the coprime discriminants.
Take $\sigma x=x'$, $\sigma x'=-x$, $\sigma\phi=\phi$,
and let $\tau$ fix $x$ and interchange $\phi,1-\phi$.
Write $\xi(\sigma)=\mathrm i,\ \chi(\tau)=-1$,
trivial on the other generator. Use representatives
up to complex conjugacy, with multiplicities $f$.
The characters $\lambda$ at two are evaluated at three
in the penultimate row.
\[
\begin{array}{c|rrrrr}
\eta&\chi&\xi^2&\xi^2\chi&\xi&\xi\chi\\
d&5&8&40&16&80\\
d_2&1&8&8&16&16\\
\lambda(3)&1&-1&-1&\mathrm i&\mathrm i\\
f&1&1&1&2&2
\end{array}
\]

\subsection{A bound on the order}

The unit Fourier vector $E_\chi$ on induction cannot be
fixed by $S_2$. Otherwise it is locally invariant and
$\widehat y_5=-\widehat p_5$. Inversion of $2p+y$
at zero, using Section~\ref{sec:octthird}, would give
\[
 3-10^{-9}\le \frac1{\sqrt5}
       +2\left(\frac1{\sqrt8}+\frac1{\sqrt{40}}
                     +\frac2{\sqrt{16}}+\frac2{\sqrt{80}}\right)
          <2.92 .
\]
The unique dyadic place has ramification index four,
residue degree two and uniformizer $x$. If $A_2$ had
residue degree two its geometric blocks would distinguish
the two restrictions to $\Q(\sqrt5)$, and their sums
would be locally fixed by Theorem~\ref{li:invariance}.
Hence $A_2$ has residue field $\F_2$ and all induction
labels lie in the geometric block of the vacuum.

Write $\mathcal O=\mathcal O_K\otimes\Z_2$,
$T=\Tr_{K/\Q}/4$, and choose $q=2^e$ so that
\[
 \beta=4qp,\quad v_x(\beta)=j\in\{0,1,2,3\},\qquad
 h=v_2([\mathcal O:A_2])=4e-3-j>0 .
\]
Indeed the different has exponent eleven, by
$x^4-4x^2+2=0$, and $\disc K=2^{22}5^4$.
The conductor is $x^h\mathcal O$, by the trace
dual $pA_2$ of $A_2$. In particular $q\mathcal O\subset A_2$.
With $\rho=2+x$ and $\delta=\sqrt5\,\phi^3$, we have
\begin{equation}\label{eq:80unit}
 \beta=\rho^j w,\qquad
 w=c\delta^b\epsilon^2,\qquad b\in\{0,1\},
\end{equation}
where $c$ is an odd rational unit at two and $\epsilon$
is a global unit. In fact $(p)$ is Galois invariant and
$\rho,\delta$ generate the radicals at two and five.
They are totally positive. All signatures occur.
Indeed for $u=x-\phi$ the norm to $\Q(\sqrt5)$ is
$\phi^4-4\phi^2+2=-\phi$, so $N_K(u)=-1$.
As in the proof of Theorem~\ref{thm:oct85}, the signs of the
eight translates span the regular binary module,
and the unit theorem shows that these translates
generate a subgroup of odd index. In particular
all totally positive units are squares. If $j$ is even,
then $b=1$. Otherwise the form $(a,z)\mapsto\Tr(paz)$ on $K$
would have the Hasse invariant of the ordinary trace
form at five. Its diagonal up to squares is
$8,16,16,16,40,80,80,80$, giving invariant $-1$.
Rational scaling has no effect in dimension eight with
square determinant. The simple dimensions give an
orthonormal basis, a contradiction.

For $U_g=g\beta/\beta\in A_2^\times$ we need
\[
               T(\beta)\equiv T(\beta U_g U_l)
                                  \equiv0\pmod q .
\]
Reduction of $U_\tau$ shows that the residue of $w$
is one. As $\delta$ also has residue one, the unit
squares in \eqref{eq:80unit} are needed only with
residue one. Use the sixth powers of any seven translates of
$u$. Indeed the product of all eight is $-1$,
and odd powers act bijectively on the residue-one
group modulo every dyadic power. Cubing a unit
removes its residue component of order three.

Take $m=4$ for even $j$ and $m=3$ for odd $j$.
Compute the projective residues of $w$ modulo $2^m$,
normalizing the first coordinate to one. After the
two moment tests at this precision there are
$49152,4096,65536,8192$ residues respectively
for $j=0,1,2,3$. None lifts to $e=6$. To check this
last assertion put $u=\beta U_gU_l$. Under a change
$w\mapsto w(1+2^m a)$ the difference $T(u-\beta)$
changes modulo $2^{2m}$ by
\[
        2^m T\big(a(g^{-1}u+l^{-1}u-u-\beta)\big).
\]
For each residue there is a pair $g,l$ for which the
difference has valuation less than six and strictly
less than the valuations of the displayed linear
changes on the eight basis elements. Thus $e\le5$.

For the order calculation it suffices to start with
the projective residues through precision eight
and use arbitrary lifts thereafter. At each step
group the residues according to the span of
$g(\beta)/\rho^j$ modulo the current power of two
over all $g$. Indeed replacing $\beta$ by a linear
combination of its translates with odd coefficient
sum multiplies it by a unit of $A_2$, as each $U_g$
has residue one. This preserves the necessary order
conditions, including containment of the new ratios.
Such a combination is invertible in $\Z_2[G]$,
since $G$ is a two-group. Equality of the spans
gives combinations of this kind by reduction to the
residue field. Thus even when lifting from a single
representative, the required order will still occur.

At each $j,e$ generate the order from the $U_g$
and $x^h\mathcal O$. Enlarge by index two up to index
$2^h$ in $\mathcal O$, keeping residue field $\F_2$
and $T(\beta A_2 A_2)\subset q\Z_2$. The index-two
steps suffice by the socle argument of
Section~\ref{sec:oct48}. The numbers of distinct
orders, summed over $e$, are $162,63,141,88$.

\subsection{The trace rows and the masses}

Use $P,w(a),C,B,R_n,C_{j,l}$ from
Section~\ref{sec:oct48}, writing the subscript $j$
on $C_{j,l}$ for the rotation exponent independently
of the valuation $j$ above. Thus
$C(a)=PS_2w(a)$, $B(a)=PR_2 w(a)$.
In \eqref{eq:o48par} replace the odd conjugation
by $\tau$, the Frobenius of two on $\Q(\sqrt5)$.
Equivalently, put $Q(a)=\tau(a^2)$ and take
\begin{equation}\label{eq:80par}
  2^{j-1}C_{j,l}(a)\equiv C(Q^j a)+
    \sum_{t=1}^{j-1}2^{t-1}(-1)^{\lfloor l/2^{t-1}\rfloor}
       C_{t,l\bmod 2^{t-1}}(Q^{j-t} a)
                                      \pmod {2^j}.
\end{equation}
Here $C_{1,0}=B$. Use this on $A_2$ at
$1\le j\le4$. Through $j=3$ we can also use every
Galois translate of $A_2$. Odd diagonals commute with
these local matrices. A dyadic diagonal acts through
the inverse type on the compressed columns, by
the upper unipotent factorization of
Lemma~\ref{li:projection}, since its square parameter is one
modulo eight. Thus the same signed permutation takes
all the columns to those on the translated input.

In the vacuum row each coefficient of $C$ or
$P R_n$, $n=2,4,8,16$, on an input $a$ has the form
\[
      f(a)=\frac1q T_L(u_0 a+u_1\tau a),\qquad
      T_L=\Tr_{K/\Q(\sqrt5)}/4,\quad u_0,u_1\in L .
\]
Indeed the row on $a\in K$ is in
$\Q(\sqrt5,\zeta_n)$ by the Galois calculation in
Section~\ref{sec:oct48}, with $n=1$ for $C$. The
basis coefficients over $\Q(\sqrt5)$ commute with
$\tau$. The representation follows by the trace
pairing on $L$, separating the two embeddings of
$\Q(\sqrt5)$. Write
\[
           u_i=h_i+d_i x+c_i s+e_i x'.
\]
The diagonal of $T_L$ on our basis of $L$ is
$1,2,2,2$. The row sum gives $h_0+h_1=q$ at
coefficient zero, and zero at the other coefficients,
since the constant induction vector is fixed.
All four coordinates of each $u_i$ are integral.
For $C$, indeed, the induction entries on the vacuum
row are $\sigma^k u_i/(4q)$ at $\sigma^k\tau^i$.
They are integral away from two by
Theorem~\ref{thm:localintegral}, and
$v_x(u_i)=j$ by Lemma~\ref{lem:localentry}, since the
induction dimensions are units. For the rotations
apply \eqref{eq:80par} on $q\mathcal O$. The
coefficients are even there by induction on $j$,
using $Q^t(q a)=q^{2^t}Q^t(a)$ and $q\ge2$.
Testing $q$ times the basis of $L$ and its multiples
by $\phi$ gives the integrality at two and evenness
of $h_0,h_1$. There are no odd denominators by local
integrality and the same trace pairing.

Encode the row by the seven integers
\[
       k=\big((h_0-h_1)/2,\ c_0+c_1,\ c_0-c_1,\
                      d_0+d_1,\ e_0+e_1,\ d_0-d_1,\ e_0-e_1\big).
\]
Number them from zero and put $\omega=\zeta_{16}$.
The normalized Fourier coefficients are
\[
 \Phi(k)=\frac1q
  \big(2k_0,4k_1,4k_2,
           4\omega(k_3-\mathrm i k_4),
           4\omega(k_5-\mathrm i k_6)\big).
\]
In fact these are $\sqrt{d_2}$ times the corresponding
Fourier sums of the row. Use the sum also with
coefficients $\zeta_n^{tl}$ for $R_n$. For odd $t$
the vacuum coefficient on $E_\eta$ of $R_{n/t}$,
multiplied by $\sqrt{8d_2}$, is
\begin{equation}\label{eq:80vac}
  \lambda(t)^{-1}\sum_l\zeta_n^{tl}\Phi(k_l)_\eta .
\end{equation}
This is the Galois transformation of the row, as in
\eqref{eq:o48vac}.

Write $(r,X)=\Phi(k)$ for $C$ and $(v,2Y)=\Phi(k)$
for $B$. On $\chi$ let $t$ now denote the mass
through level $E_1$ at two. On the other modes use
$a_d,b_d$ for the masses on $E_i,E_{i+1}-E_i$,
where $d_2=2^i$. Put $s_d=a_d+b_d$. By
Lemma~\ref{li:shell} and the calculation
of \eqref{eq:o48gram},
\[
\begin{gathered}
 \max(r,-2r,v)\le t\le(1+v)/2,\qquad
 -1/2\le r<1,\quad -1\le v\le1,\\
 |X_d|\le a_d,\quad |Y_d|\le b_d,\quad s_d\le1 .
\end{gathered}
\]
Use the forms $Q_\eta$ of Section~\ref{sec:oct48},
including the constant mode. The three Gram forms
on the full columns $C,B$ are
\[
\begin{array}{ll}
 C,C & Q_1+(t+r)Q_\chi/2+\sum a_d Q_\eta/d_2,\\
 B,B & Q_1+(2t-v)Q_\chi+\sum 4b_d Q_\eta/d_2,\\
 C,B & Q_1+rQ_\chi .
\end{array}
\]
Indeed on $\chi$ the masses on the trivial summand,
the rest of $E_1$, and $E_2-E_1$ are respectively
$(2r+t)/3,2(t-r)/3,t-v$. On the last four modes the
two images have disjoint levels.

The Gram entries of the vectors
\[
       C(z),\qquad (B(\tau z)-C(z^2))/2
\]
must be integral at two on basis rows of $A_2$,
also pairing with the vectors for all Galois translates
of those rows. Use the three forms above. The nine
masses $t,a_d,b_d$ are dyadic, by averaging over
the kernels of reduction at positive levels.
The check multiplies these Gram conditions by $128$
to give integer rows on the nine masses followed
by $r,v,1$. Adjoin $128\cdot1024$ times the last
three coordinate rows. Where used, the row span
modulo $2^{24}$ contains $128\cdot1024$ times
all coordinate rows. Successive lifting gives the
same inclusion over $\Z_2$, so all nine masses
are multiples of $1/1024$.

\subsection{Four costs and two phase constraints}

We detail the estimates used in enumerating the
rows and masses. Use nonnegative multipliers
$\alpha,\beta',\gamma'$ for $p,y,z$ respectively,
writing them as $A,B,C$ in this paragraph.
Let $F_d$ bound
$-\sqrt d\,\Re(A\widehat p+B\widehat y+C\widehat z)$.
The necessary test by inversion is
\begin{equation}\label{eq:80test}
       A+B+C-C\cdot 8/7\le
                    \sum_d f F_d/\sqrt d+10^{-9}.
\end{equation}
For $d=5$ take
\[
 L(u)=\max_{j=1,-1/3}|j(uA-B)-u C|,\qquad
 F_5=\tfrac13(2r+t)L(1)+\tfrac23(t-r)L(-1/2)+(t-v)B .
\]
This is the mass calculation at the unramified
dyadic character, since $\chi(2)=\chi(3)=-1$.

For the other four conductors take the lists
\[
 \mathcal P_d=\{e'(j A+k\eta(3) C)\},\qquad
 \mathcal T_d=\{2e'j B\},\qquad
 (j,k)=(1,1),(-1/3,1),(0,-1/2),
\]
where $e'=1,-1/5$ at $8,16$ and $e'=\pm1$ at $40,80$.
Here $\eta(3)$ is $-1,1,\mathrm i,-\mathrm i$
in the order $8,40,16,80$.
As in Section~\ref{sec:oct48} decompose $X=\sum u_i$,
$Y=\sum v_i$ by simultaneous odd spectral projections,
with $\sum|u_i|\le a$, $\sum|v_i|\le b$.
The coefficients multiplying these amplitudes
are in the convex hulls of $\mathcal P,\mathcal T$
respectively. At $40,80$ this uses the Weyl compression
at five on the even quadratic type. It is Hermitian
with norm at most $1/\sqrt5$ by Lemma~\ref{li:projection}.
The sign of the odd diagonal at two is absorbed into
the second list.

In particular, for any complex $H,J$ we may take
\[
 F=a\max_{P\in\mathcal P}|P-H|+
       b\max_{U\in\mathcal T}|U-J|-\Re(HX+JY).
\]
For the real lists use the midpoints of the two
ranges. At sixteen use $(0,0)$ and
$(A/3+\mathrm i C,2B/3)$, and at eighty use $(0,0)$.
When $C=0$ the additional bound at sixteen is
\[
 \frac A3\left(2\sqrt{a^2-(\Im X)^2}-\Re X\right)
 +\frac{2B}3\left(2\sqrt{b^2-(\Im Y)^2}-\Re Y\right).
\]
At eighty use $A\sqrt{a^2-(\Im X)^2}+
2B\sqrt{b^2-(\Im Y)^2}$. These follow by bounding
the sum of absolute real parts as in
Section~\ref{sec:oct48}. For $(A,B,C)=(2,1,0)$
one can first combine the two square roots into
the upper bound $\sqrt{1-(|\Im X|+|\Im Y|)^2}$.
When only some masses have been assigned, maximize
the linear bounds over the indicated intervals for
the other masses.

Finally if $|X|=a$ all $u_i$ are nonnegative
multiples of $X$, or all are zero. Use then
$\max_{P\in\mathcal P} -\Re(PX)$ as the first
cost, with the corresponding rule for $|Y|=b$.
There is also an exact arithmetic consequence
on each complex mode,
\begin{equation}\label{eq:80phase}
 \widehat p\in\R X\quad\text{if }|X|=a,\qquad
 \widehat y\in\R Y\quad\text{if }|Y|=b .
\end{equation}
Indeed the odd spectral coefficients on $p,y$ are
real, including the possible sign at five.
At zero mass we simply impose vanishing.

\subsection{The higher coefficients}

The following bounds apply to the rows $\Phi$ in
\eqref{eq:80vac}. Put $u=2t-v$ and $\delta_d=a_d-b_d$.
For $n=4$ write $N,M$ for coefficients zero and one.
Use
\[
 2u-1\le N_5\le u,\qquad |M_5|\le1-u,\qquad
 |N_d|,\ |M_d|\le\sqrt{d_2}(1-s_d)\quad(d\ne5).
\]
At five, $N_5=u$ minus the mass on $E_3-E_2$
by averaging the lower unipotents.
The other modes use only $E_{i+2}-E_{i+1}$ as
in Section~\ref{sec:oct48}, with $d_2=2^i$.
For $n=8$ let $U,V$ denote coefficients one and
three. The necessary bounds are
\[
\begin{aligned}
 |U_5|+|V_5|&\le1-u,\\
 U_d-V_d&=4\delta_d,\qquad
 |U_d-2\delta_d|,\ |V_d+2\delta_d|\le2(1-s_d)
                                               &&(d=8,40),\\
 |U_d|,\ |V_d|&\le4(1-s_d)                       &&(d=16,80).
\end{aligned}
\]
Indeed the odd indices at five come from lower
frequencies of order $64$. Average over units in
one residue class modulo eight and use
$1/t\equiv t\bmod8$ for odd $t$. These two signed
sums have total absolute value at most the mass
on $E_6-E_5$. At eight and forty use the calculation
at eight in Section~\ref{sec:oct48}. Both have
$\lambda(t)=(\zeta_8^t-\zeta_8^{3t})/\sqrt2$.
At sixteen and eighty the compression uses only
$E_7-E_6$ by Lemma~\ref{li:shell} with $j=3<4$.

For the odd indices $l$ at $n=16$ write $J_l$ for
the corresponding row, and $b'=\sqrt{(1-u)(1-s_{40})}$.
We use
\[
 \begin{split}
 (J_l)_8=0,\quad |(J_l)_5|&\le b',\qquad
                          |(J_l)_{40}|\le\sqrt8\,b',\\
 |(J_l)_d-2\omega\,\overline{\lambda(l)}\delta_d|
                   &\le4(1-s_d)\qquad(d=16,80).
 \end{split}
\]
To verify these bounds, multiply \eqref{eq:80vac} by
$\lambda(t)$ and compare $t$ with $9t$. Conjugation
by the dyadic diagonal at three takes $R_{16/t}$
to $R_{16/(9t)}$. In the induction compression
the odd diagonals and the dyadic diagonal at nine
commute with the operator. Thus the two complex
pairs are separate, while the real modes can couple
only in the pairs $\{1,8\},\{5,40\}$. At real modes
the odd coefficients come only from the cross terms.
The constant mode is fixed, and on $E_4$ the operator
is $D_2(-1)$, so the cross term at $5,40$ is bounded
by $b'$ before normalization. At a complex mode,
$\lambda(9)=-1$, so the odd coefficients come from
the matrix element into the same mode. On $E_4$
and $E_5-E_4$ it acts respectively as $1,-1$.
The contribution from the remaining levels is
bounded by $1-s_d$. Fourier inversion gives the
stated center of the disk since
$\sum_{t\bmod16,\ t\ {\rm odd}}\lambda(t)\omega^{-tl}
      =4\omega\,\overline{\lambda(l)}$.

\subsection{The enumeration and the final trace test}

For clarity we give the stages in the check.
Enumerate the vacuum rows through $n=2$ by the
integrality and parity requirements and the bounds
on $r,v,X,Y$. For the congruences clear the
denominator in $q f$, perform row reduction modulo
the indicated powers of two and solve backwards
within the intervals for the seven integers.
Apply the spectral tests, then enumerate the masses
using the Gram congruences, imposing the tests again.
The multipliers in \eqref{eq:80test} are
\[
\begin{array}{rrrr}
(2,1,0)&(3,0,1)&(0,1,0)&(1,0,0)\\
(3,3,1)&(3,1,1)&(3,2,1)&(2,1,1)\\
(6,3,2)&(4,1,1)&(3,1,0)&(1,1,0)\\
(4,3,1)&(5,2,1)&(5,3,1)&(4,2,1).
\end{array}
\]
Next require the existence of the rows at four
and the odd coefficients at eight and sixteen,
with \eqref{eq:80par} and the bounds above.
For disk bounds it is enough here to impose the
coordinate bounds in the seven integers, rounding
outwards. The check uses integer arithmetic.
At scale $2^{20}$ it brackets the cosine and sine
of $\pi/8$ by consecutive integers, using lower
endpoints $968757,401272$ respectively. It allows
three units of error in the scaled real and imaginary
parts of each normalized amplitude. Square roots
and costs are rounded outwards, with one further
unit allowed in the inversion tests.

For the final test put $\gamma=4qy$. Both $\beta$
and $\gamma$ are integral at two. We require
\[
 \begin{split}
 T(\beta)=T(\gamma)&=q,\qquad
                  T(\beta z')\equiv0\pmod q,\\
 T(\gamma z'-\beta(z')^2)&\equiv0\pmod {2q}
 \end{split}
\]
for each basis element $z'$ of the order and its
Galois translates. Indeed the global $S$ and
second rotation matrices on induction have entries
$gl(p)$ and $gl(y)$ at $g,l$ respectively, by the
inverse diagonal types. Use integrality and second
parity with the induction label as insertion.
Also impose the vanishings and \eqref{eq:80phase}.
For instance for the $16$ component of $\beta$ its
Fourier sum is proportional over $\R$ to
\[
 \omega\big(2\beta_1+\beta_5-
                       \mathrm i(2\beta_3+\beta_7)\big)
\]
with basis coordinates numbered from zero.
For $80$ omit the terms $2\beta_1,2\beta_3$.
These tests are linear over $\Z_2$. Use precision
$2^{11}$ and project to $\beta$ modulo $\min(q,8)$,
requiring one of the original projective classes
\eqref{eq:80unit} at that precision with the
moment and derivative tests up through $q$.

Here are the counts across orders and $e$, with
the first column of counts for the pairs of vacuum
rows, the second after the initial spectral tests,
then after assigning masses, requiring the higher
coefficients and imposing the last trace test.
\[
\begin{array}{c|rrrrr}
j&\text{pairs}&\text{spectral}&\text{masses}&
                      \text{higher}&\text{trace}\\ \hline
0&8826404&7811&223095&315&74\\
1&33832&96&2&0&0\\
2&1303488&1394&435862&112&0\\
3&125696&67&68&0&0
\end{array}
\]

\subsection{The terminal rows}

For the $64$ rows at $e=4$ we have
\[
 r\le-1/8,\quad a_8=0,\quad b_{40}\le1/2,\qquad
                        a_{16}=a_{80}=1 .
\]
Thus $\widehat p_8=0$ and $y$ is fixed by
$\theta=\sigma^2$. For all the terminal rows,
$|\widehat p_5|\le(2t+r)/(3\sqrt5)$ by the cost
at five. Here it is less than $.281$.
For the other four modes the bounds on
$|\widehat p|$ are $0,.159,.25,.112$ respectively.
By inversion at zero and a nonidentity position,
\[
 8(p_0+p_i)\ge2-\sum_{\eta\ne1}|1+\eta(i)|\,|\widehat p_\eta|,
 \qquad p_i>.051.
\]
Write $w_i=p_i+p_{\theta i}$. Then
$w_0=2p_0-\Re(\widehat p_{16}+\widehat p_{80})/2<.182$,
and all other $w_i$ exceed $.139$, by inversion
on the three real modes. For these pairs
\[
       \frac{2p_i p_{\theta i}}{w_i}
       \ge .102(1-.051/.139)>.064 .
\]
By Parseval,
$\sum y_i^2\le(1+1/5+4/8+1/40)/8<.216$.
Thus $E_*<.216/.064+10^{-9}<3.376$,
pairing equal $y$ coordinates and using the
smallness of $y_\theta=y_0$.
As in Section~\ref{sec:oct48} the algebraic
integer $n=(y/p)\theta(y/p)$ belongs to
$A\cap K^\theta$. Its value at zero is
$(8-E_*)/p_\theta>25$, and its other conjugates
are at most $E_*/w_i<25$. Hence it generates
$K^\theta$. All its conjugates are below $2^{11}$,
so $\disc\Z[n]<2^{132}$. But
$\Tr_{K^\theta/\Q}(2yn^j)$ is integral for
$0\le j\le3$ by the weighted trace on $A$.
The trace dual gives
$|N_{K^\theta/\Q}(y)|\ge1/(16\disc\Z[n])$,
impossible since $0<|y_0|<2^{-510}$ and
$|y_i|\le1$.

The remaining ten rows have $e=5$, $r=-7/16$,
$a_8=b_8=a_{80}=1/2$, $b_{16}=0$ and
\[
 (b_{40},b_{80})\in\{(0,1/2),(1/2,1/4)\}.
\]
The same costs with $(A,B,C)=(3,0,1)$ and
$H=1+11\mathrm i/20$ at sixteen give
$z_0>.128+2^{-450}$ throughout.
The bounds on $|\widehat p|$ at $5,8,40,16,80$ are
$.233,.177,.159,.25,.056$. Thus $p_i>.080$
for $i\ne0$ by the same inversion. By Parseval
$\sum y_i^2\le(1+.2+.125+.025+.025)/8$, so
$E_*<2.15$, excluding mixed signs by \eqref{eq:octmixed}.
Equal signs give $E_*<1.093$ by \eqref{eq:octpure}.

Write $P_d=\Re\widehat p_d$, $Y_d=\Re\widehat y_d$
and $T=-2P_{16}$. Inverting at zero gives $T>.318$
and $Y_5+Y_8<-.729$, since $Y_{16}=0$ and
$|Y_{40}|+2|Y_{80}|\le2b_{40}/\sqrt{40}+4b_{80}/\sqrt{80}<.270$.
For $u=\chi+\xi^2-2\Re\xi$, which vanishes at zero,
\[
\begin{aligned}
 \sum_i u_i(p_i-y_i)&=P_5+P_8-Y_5-Y_8+T>.318+T,\\
 \sum_i u_i^2p_i&=2-2P_5+4T-8P_{80}+16p_0<2.915+4T .
\end{aligned}
\]
Since $\sum_{i\ne0}(p_i-y_i)^2/p_i=E_*-1-p_0+2y_0$,
Cauchy--Schwarz gives
\[
  (.318+T)^2<(E_*-1+10^{-9})(2.915+4T).
\]
The quotient on dividing the left side by $2.915+4T$
is increasing for $T\ge.318$ and already exceeds $.096$
at $.318$, a contradiction.%

\section{The equality of signed norms}
\label{sec:quarticsignedbalance}

\begin{theorem}\label{thm:qsignedbalance}
In the setting of Section~\ref{sec:quarticsigned} with $N_K(D)$ even,
\[
       N_K(E)=\prod_i f_i\qquad\Longrightarrow\qquad
                            N_K(E)<10^{64}.
\]
In addition, when $s<t$ and both $E$ and a signed
supplementary codegree $F$ of degree four reach $10^{16}$,
the three smaller conjugates of $F$ are below $334$.
\end{theorem}

\begin{proof}
For the norm assertion with $s\ge t$ use
Theorem~\ref{thm:qsignedequalnorm}. Suppose $s<t$.
If the two products are equal, every $E/f_i$ is a
unit by the $d$-number property. Thus if $N_K(E)$
is at least $10^{64}$, each $f_i$ has some conjugate
at least $10^{16}$, and $E$ itself is at least
$10^{16}$. By Proposition~\ref{prop:qsignedspread}
we may work throughout with a single orbit of four
distinct conjugates of $F$, with $F$ largest and
$E,F\ge10^{16}$.

Use the first arrangement of
Proposition~\ref{prop:qsignedspread} with
$r_i=1/i(F)$. We retain the fifteen fields and the
same linear and quadratic tests. We use one further
observation about $\alpha$. At least one nonprincipal
$\alpha_i$ is less than $1+10^{-10}$. Otherwise
\[
     s-t\ge 10^{-10}(t-q_0)-q_0>0,
\]
since $t\ge1/4$ and $q_0\le10^{-16}$.
Consequently the smallest of the three rounded
values in the ray calculation must be less than
$1+2\cdot10^{-10}$.

\paragraph{Bounds on the supplementary orbit.}
At each nonprincipal position $j$ suppose
$r_j\le h_j/10^5$. The thresholds are $h_j=2000$
except as follows, with positions ordered by
conductor as in Proposition~\ref{prop:qsignedjoint}.
\[
 \begin{array}{c|rrr}
 (8,12,24)&600&2000&2000\\
 (8,16,16)&1000&2000&2000\\
 (5,8,40)&300&300&2000\\
 (5,12,60)&2000&1000&2000\\
 (5,20,20)&1000&1000&1000
 \end{array}
\]
As before one generator suffices in a cyclic field.
At each of the $40$ choices either the linear tests
already give a contradiction, or they give lower
bounds on the three nonprincipal $q_i$ and upper
bounds on the three nonprincipal $p_i$.
Using the latter bounds to enumerate $\alpha$
as in Proposition~\ref{prop:qsignedspread} gives
$755$ choices, of which $274$ pass the test on
the smallest rounded value. Each is excluded using
$p_i=\alpha_i q_i$. This proves the asserted
bound on the three lengths, since $10^5/300<334$.

\paragraph{Equal norms.}
Now $Z=F/D$ is integral, with strict minimum at zero
as in Theorem~\ref{thm:qsignedequalnorm}, and
\[
               N_K(Z)=N_K(\alpha),\qquad p_i=Z_i r_i .
\]
Impose all three lower bounds on $r_i$ just proved.
Bound $p_i$ and the retained sum $t'$ from above by
the linear tests, then enumerate $Z$ using these
bounds as in that theorem. There are $207$ possibilities
and $64$ survive the tests with $p_i=Z_i r_i$.
In each case the same method gives $q_i>.01$
at the three nonprincipal positions. Enumerate
$\alpha$ again, imposing also the norm equality,
which determines its scale on a primitive ray.
The $250$ choices all fail the tests with both
sets of equalities.

The calculation in
\rankfile{checks/quarticsignedbalance.py}{\nolinkurl{checks/quarticsignedbalance.py}}
verifies the $1109$ linear certificates in
\rankfile{checks/quarticsignedbalance.json}{\nolinkurl{checks/quarticsignedbalance.json}}.
When recovering the norm of $Z$ it also verifies
that distinct choices have distinct rounded triples.
\end{proof}
\section{The remaining positions at two large signed lengths}
\label{sec:quarticsignedpaired}

\begin{theorem}\label{thm:qsignedpaired}
Suppose that $N_K(D)$ is even, the signed complement
contains a codegree $F$ of degree four and
$E,F\ge10^{16}$. Take $F$ largest in its orbit.
Then $H=N_K(E)/N_K(F)$ is a square at least four.
There is an involution $j$ with $q_j<10^{-16}$
and the possible pairs of conductor triple and
conductor at $j$ are those of
Proposition~\ref{prop:qsignedjoint}.
Both remaining $q_i$ exceed $.005$ and all three
nonprincipal $1/i(F)$ exceed $.005$.
\end{theorem}

\begin{proof}
For $s\ge t$ use Proposition~\ref{prop:qsignedjoint}
and the bounds in its second pass.
For $s<t$ the last calculation of
Theorem~\ref{thm:qsignedbalance} excludes $H=1$
already under the two lower bounds in the statement.
The square assertion follows from
Lemma~\ref{lem:qsignedjoint}.

For $s<t$ apply the pairing calculation to all
fifteen fields with the lower bounds on $r_i=1/i(F)$
from Theorem~\ref{thm:qsignedbalance}. Keep
$p_i<.4$. Increase the upper bound on $t'$ from
that theorem by $.01$ and take the minimum with
$.98$, since the three lower bounds on $r_i$ sum
to at least $.02$.
Again $t>.08$ by $Q\ge 1-2t$ and $Q^2\le8t$.
In the first pass we use $39$ individual lower
bounds on the nonprincipal $q_i$ and
$q_1+q_2>.002$ at $(5,8,40)$.
In particular only the same six choices can have
$q_j\le10^{-4}$. For these, in the second pass,
apply $30$ further bounds on $q_i,r_i$ conditional on
$q_j\le10^{-4}$, including the strict lower bounds
in the statement. Thus the bounds on $t$ at five
and eight and all the scale and divisibility
arguments of Proposition~\ref{prop:qsignedjoint}
apply without change.

The two passes give the following counts, in the
same order as in that proposition.
\[
 \begin{array}{c|rrrrr}
    1&4034730&544&474&4&0\\
    2&716174&39&37&0&0
 \end{array}
\]
The verification is in
\rankfile{checks/quarticsignedpaired.py}{\nolinkurl{checks/quarticsignedpaired.py}} with
the $70$ linear certificates of
\rankfile{checks/quarticsignedpaired.json}{\nolinkurl{checks/quarticsignedpaired.json}}.
\end{proof}
\section{The other inequality between the reciprocal sums}
\label{sec:quarticplus}

\begin{theorem}\label{thm:quarticplus}
Suppose $N_K(D)$ is even, $s\ge t$, $E$ generates
$K$ and every signed complementary codegree has
degree at most two. Then
\[
                     q_0+\min_{j\ne0}q_j<10^{-20}.
\]
\end{theorem}

\begin{proof}
Assume the contrary. By Theorem~\ref{thm:qsignedfinish}
there is a quadratic pair. We adapt the calculation
of Theorem~\ref{thm:qsignedmixed} to $s\ge t$. We have
\[
   t>.085,\qquad s\ge1/4,\qquad
               N_K(D),N_K(E)\ge5\Delta,\qquad\Delta=\disc K .
\]
Indeed $Q^2\le8t$ and $Q\ge1-2t$, while
$(2s-1)^2\le t\le s$. For the norm bounds use
\cite[Lemmas~2.5 and~2.9]{R7}, whose argument by
maximal minors applies also to the signed dimension
character as its entries are nonzero.

\paragraph{The field list.}
Write $d\le b\le c$ for the three conductors, with $j$
the involution fixing the quadratic field of conductor $d$.
This choice of $j$ need not minimize $q_j$. Use
\[
 (q_0,q_j,q_i,q_k)=(u,v,y,z),\quad y\le z,\qquad
 (\alpha_0,\alpha_j,\alpha_i,\alpha_k)=(a,A,B,C').
\]
Set $x=u+v$, $m=y+z$, $Z=z-y$,
$P=p_j-p_0$, $W=|p_i-p_k|$. Put
$P_g=\sqrt{(g,2)/g}$ and $A_g=\sqrt{(g,4)/g}$.
By Theorem~\ref{li:fourier} we may start with
\[
 p_0\le\min\left(u,\sqrt[3]{16/(5\Delta)}\right),\qquad
 u\le\min\left(t/4,\sqrt[3]{4/(5\Delta t)}\right),\qquad
 s\le4p_0+\sum_g P_g.
\]
In particular $d<400$. We have
\begin{align*}
 2(P^2+W^2)+Z^2&\le4/b,\qquad
 (v-u)^2+Z^2\le L^2,\qquad
                        L=2/\sqrt b,\\
 x&\le\min((t+A_d)/2,(t+L)/2,2u+L),\\
 v&\le u+L,\qquad
        y\ge\max((m-L)/2,(t-\sqrt2 L)/4).
\end{align*}
Use the two modes at $b,c$ as in
\eqref{eq:qsignedother}, and $u\le y$.
In the cyclic case we can start with $L=A_b$
and $P,W\le P_b$.

When $Q>t$ we can decrease $L$ to the minimum of
its initial value and
\[
 \frac{t}{Q}\left(L+\sqrt{t R}\right),\qquad
                  R=7-\frac{(Q-t)^2}{t(1-t)} .
\]
In fact write $y_i^*$ for the second-indicator
evaluations on the dimension orbit divided by
their codegrees. The norm bound and Cauchy--Schwarz
on the supplement give
$\sum (y_i^*-Qq_i/t)^2/q_i\le R$.
At each of $b,c$ the Fourier coefficient of this
difference therefore has modulus at most $\sqrt{tR}$,
while that of $y^*$ is bounded by $2/\sqrt b$,
or $A_b$ in the cyclic case.
Take the mean of squares for the two real modes.

Set $\nu=2$ in the cyclic case, one otherwise, and
$w=(t+Q-2\sqrt{\nu/b})_+$. Applying the pair
estimates of Section~\ref{sec:quarticsignedmixed}
to $u+y\le2y$ gives
\[
 y\ge\max\left\{\frac{t-2\sqrt{\nu/b}}4,
                  \frac{(\sqrt{7+4w}-\sqrt7)^2}{32}\right\}.
\]
In the cyclic case replace $2\sqrt{\nu/b}$ in
the first term by $\sqrt{\nu} A_b$.
Use $\min(B,C')\le s/m$ to get
$y|B-C'|\le W+Zs/m$. As in the relative discriminant
bound of Proposition~\ref{prop:qsignedfinite},
\[
  v\le P|B-C'|\sqrt d/b
        \le \frac{\sqrt{d(1+2(s/m)^2)}}{b^2 y}.
\]
Only in the cyclic case use also the two estimates there
\[
 1\le x(1/r+r-2)+4Z^2m/(m^2-Z^2),\qquad
 P\le Z|B-C'|/(1-r)+v,\qquad r=u/v .
\]
Indeed $j$ then fixes all the complementary lengths.

For the pair at $j$ put $\lambda=1$ at even $d$,
two at $d\equiv5\bmod8$ and zero otherwise.
Writing $P^*=|\widehat p_d|$ and
$e(x)=4x+2\sqrt{7x}$, require
\begin{align*}
 s-4p_0-2P&\le P^*\le P_d,\qquad
                    Q\le A_d+e(x),\\
 t+Q&\le 2/\sqrt d+e(x)-\lambda\sqrt d(P^*)^2,\\
 6(s-.5)^2&\le t+Q-.5,\qquad
              s(1-s)\ge(1-t)^2/(3+Q-4t).
\end{align*}
These are the same inequalities as in that proposition,
using Corollary~\ref{li:dyadic} also at the larger odd $d$.
At $\lambda>0$ use the upper bound for $P^*$
to bound $s$ above and $P$ below as well.
In the cyclic case $L$ can then be reduced using
$Z^2\le4/b-2P^2$ in the two estimates involving $r$.

\paragraph{A further test in cyclic fields.}
For each complementary pair write $1/F_\pm=w\mp\delta$,
$V=\Tr(F_+/F_-)-2$ with quadratic trace.
Thus $\delta/w=\sqrt{V/(V+4)}$ and
$V(V+4)/d$ is a square of an integer.
For a lower bound $R_0$ on this ratio use the
first such $V$ between one and $99$, or $100$
if none. Put $a_*=\sqrt{(d,4)/(8d)}$.
We have $\sum\delta^2\le a_*^2$ by projection.

If $s>t$ we may improve the lower bound to $R_1$
on at least one pair, taking $V\ge5,32$ at $d=5,8$
respectively. Otherwise set $R_1=R_0$.
Indeed at the corresponding minimal ratios
the primitive lengths are $(5+\sqrt5)/2,2+\sqrt2$.
For either primitive length $W$, the sum of
$\beta_i/W_i$ on one pair is a positive integer,
even at eight, hence at least the sum of $1/W_i$.
For two identical pairs use the relative trace
of $\beta$ when needed. The sum is at least
$4/\sqrt{N(W)}$ by AM--GM, hence at least two
at five and at least four at eight by the same parity.
This leaves no positive contribution to $s-t$,
even after scaling, and rational lengths also give none.

With one pair put $u_*=(1/4-t/2)_+$.
Then $w\ge u_*$ by Lemma~\ref{lem:quarticsignedthree}.
By \eqref{eq:qsigneddeficit},
\[
 u_*R_1\le a_*,\qquad s-t\le
 2\big(\max(u_*,a_*)-\sqrt{(u_*^2-a_*^2)_+}\big).
\]
With two pairs use Cauchy--Schwarz to require
\[
  1-t\le 2a_*\sqrt{R_0^{-2}+R_1^{-2}},\qquad
  s-t\le2\sqrt2 a_* .
\]

\paragraph{Intervals and counts.}
Use \rankfile{checks/quarticplusfields.py}{\nolinkurl{checks/quarticplusfields.py}}.
First suppose $b\ge1600$. Replace $b,c$ in the bounds
by $1600$, use $2/\sqrt{1600}$ and $\sqrt{2/1600}$
for the two projection bounds at both conductors,
allow $\nu=2$ and omit the improvements specific
to cyclic fields. Take $d=5,8$ and $12\le d<400$.
Divide the range $.085\le t\le1$ at multiples of
$.01$. Use $Q\ge|1-2t|$, $(2s-1)^2\le t$, $s\ge t$
and the inequalities above, updating the bounds
from the relative discriminant onwards ten times.
Round outwards in multiples of $10^{-8}$. No
interval remains. Now use all fields with $b<1600$
from Section~\ref{sec:ncquartic}, dividing the
$t$-intervals at multiples of $.001$ in the cyclic
case. There remain $2189$ fields, including $56$
cyclic fields and both choices at $(40,80,80)$.

\paragraph{Rays and lengths.}
Follow Section~\ref{sec:quarticsignedmixed} with
$L=300,4000,10^5$ at $c\ge100$, $24\le c<100$,
$c<24$ respectively. Indeed three reciprocals
at most $1/300$ in the first range would give
$t\le.22$ and $t+Q<.77$, contradicting $t+Q\ge1-t$.
The second and third ranges use the same estimates as
in Proposition~\ref{prop:qsignedfinite}.
Again $N_K(E)<10^{304}$, using
Theorem~\ref{thm:qsignedequalnorm} when all four
supplementary labels are conjugate.
Use \rankfile{checks/quarticpluslists.py}{\nolinkurl{checks/quarticpluslists.py}}.
In the preliminary mode test take $t=.085$.
For the scale interval use $.08\le t\le1$
with $Q_*=|1-2t|$ throughout.
Keep also lists with all lengths of odd norm.
The successive counts are
\[
\begin{array}{l|rr}
 &\text{congruences and projections}&\text{divisibility}\\\hline
 \text{one pair}&7799&7459\\
 \text{two pairs in one field}&4154&3794\\
 \text{two different fields}&2525&2354
\end{array}
\]
After the unit and scalar tests there are 10795 lists,
and after the discriminant tests 6360 lists on
1763 dimensions in 94 fields.

\paragraph{The last two moments.}
Use \rankfile{checks/quarticplus.py}{\nolinkurl{checks/quarticplus.py}}.
Repeat the recovery of $\alpha=kV$ in
Theorem~\ref{thm:qsignedmixed}, now with
$M\le kY_0<h$, still requiring $Y_i\ge Y_0$
for a single fixing index. The final lower bound on
$Q$ there uses $s$ and remains unchanged.
The $620274$ ray iterations give $314612$ matches
before the congruences. The final joint projection
leaves $83$ lists. Return to the pair
bound on $t+Q$ above at every quadratic mode
with $\widehat q_g<0$, using the actual
$x=(t+\widehat q_g)/2$, $P^*=|\widehat p_g|$
and rounding the radicals outwards on the $10^{-9}$
grid. This leaves 48 lists.

Take one pair of lengths $mW,mW'$,
$W=(X+Y\sqrt g)/2$, $v=N(W)$, $u=X/v$,
repeated $l=1,2$ times. Let $\beta$ denote the sum
of the evaluations at $mW$. This is a quadratic
integer with $N(\beta)\ge l^2$ by AM--GM.
Since $1/W$ belongs to the inverse different, write
\[
 \frac{\beta}{W}=\frac{T+c/\sqrt g}{2},\qquad
 T,c\in\Z,\quad T>0,\qquad c^2<gT^2 .
\]
Require $(XT+Yc)/2$ and $v(gT^2-c^2)/(4g)$ integral
for its trace and norm after multiplication by $W$.
The contribution to $1-s$ is $T/m$.
At each rational length take an integer sum at
least the multiplicity, divided by the length.
This gives 176 possibilities. In $\tau(X_i)$
the contribution of a pair interchanged by $i$ is
\[
             \frac{(vu^2-2)T+uYc}{2m}.
\]
Integrality for all $i$ leaves 21 possibilities.
In all of them $l=1$ and the evaluations on the rational
lengths are one, by equality in AM--GM.
Finally require $\tau(X_0^2)$ integral, using
\[
           \frac{X(gT^2+c^2)+2gYTc}{4gm}
\]
on each pair and $\Tr_K(q\alpha^2)$ on the dimension
orbit. No possibility remains.
\end{proof}
\section{Intrinsic dimension of degree at most two}
\label{sec:quarticlowerdegree}
We now allow either inequality between $s$ and $t$.
Assume $N_K(D)$ even, $E$ of degree at most two,
and all signed supplementary codegrees of degree at
most two. In the quadratic case write
\[
 E=hW,\quad W=(X+Y\sqrt d)/2,\quad
 n=N(W),\quad M=2X/n,\quad \lambda=W/W',\quad
 V=\lambda+1/\lambda-2.
\]
Here $d$ is the conductor of $\Q(E)$, $W$ is primitive,
$Y>0$, $n$ is squarefree dividing $d$, and $t=M/h$.
With $j$ fixing this field, set $x=q_0+q_j=2/E$
and $J=p_0+p_j$. For a supplementary pair use
$mW_f,mW_f'$ at its conductor $g$, with
\[
       v_f=N(W_f),\quad u_f=\Tr(1/W_f),\qquad
                V_f=v_f u_f^2-4.
\]
These norms and traces are quadratic.

\begin{theorem}\label{thm:quarticlowerdegree}
In this setting $E$ is quadratic and $h>10^5$.
Moreover
\[
 d\in\{5,8,12\},\qquad x<2\cdot10^{-9},\qquad
 .275<t<.57,\qquad s>.24,\quad J>.02 .
\]
Any supplementary pair with a member at least $10^5$
has $g\ne d$ and $g\le105$.
\end{theorem}

\begin{proof}
First $t>.085$ by $Q\ge1-2t$ and $Q^2\le8t$.
In the rational case take $W=n=1$, $M=4$, $V=0$,
so $h\le47$. In the quadratic case set
$Z=\sqrt{V/(V+4)}$. Then $x=t(1-Z)/2$ and
$|\widehat q_d|=tZ$. We use
\begin{equation}\label{eq:qrtwopair}
 tZ,\ Q-e(x)\le A_d,\qquad
 t+Q\le T_0-\ell(2J-s)^2,\qquad
                       T_0=2/\sqrt d+e(x)
\end{equation}
as in Section~\ref{sec:quarticplus}, with
$e(x)=4x+2\sqrt{7x}$, $A_d=\sqrt{(d,4)/d}$,
and $\ell=\sqrt d,2\sqrt d,0$ at even $d$,
$d\equiv5\bmod8$ and the other $d$, respectively.
Thus $d<2800$ since $V\ge1$.

\paragraph{The bounded scales.}
Suppose $h\le10^5$. We give the exact calculation in
\rankfile{checks/quarticlowerdegree.py}{\nolinkurl{checks/quarticlowerdegree.py}}.
Round radicals outwards on the $10^{-8}$ grid until
the recovery of $\alpha$. For $d$ in the indicated
range enumerate the primitive rays up to
$V+2\le10^{14}$, since $V+4=n(M/2)^2$ and $M<h$.
Start with $\bar t=\min(1,A_d/Z)$ and use
\eqref{eq:qrtwopair} at $x=\bar t(1-Z)/2$
with $\ell=0$ and $Q\ge|2t-1|$ to bound $t$
from both sides. The possible conductors are
\[
        5,8,12,13,17,21,24,28,29,40,44,56,60,77,140 .
\]
Use all fields with middle conductor below $4096$
by Theorem~\ref{thm:quarticsignedfields}.
Include both choices at $(40,80,80)$.
The two choices at $(65,65,65)$ cannot occur since
$65$ is absent and $65^3$ cannot divide $h^4$
in the rational case. For the interval on $h$ take
the integral parts of both endpoints, imposing
$M<h$, $\Delta\mid n^2 h^4$, $5\Delta\le n^2h^4$,
and $d(tZ)^2\le(d,4)$ in the quadratic case.
Use the actual $t$ for the upper bound $Q_b$ on $Q$
in \eqref{eq:qrtwopair} with $\ell=0$, capped at one,
or take one in the rational case. Require $Q_b\ge|1-2t|$.

\paragraph{Moments by conductor.}
The construction of the supplementary lengths is
particularly short here. For each quadratic conductor
$g$ and every integer $a\ge1$ we have
\begin{equation}\label{eq:qrtwomoments}
 {\bf1}_{g=d}\,tV^a+\sum_{f\text{ at }g}\frac{u_f}m V_f^a
                                                   \in\Z .
\end{equation}
For a biquadratic field use two distinct automorphisms
$i,k$ moving the pair at $g$, and for a cyclic field
use the same generator twice. Take the unit coefficient
of
\[
       (U_i-1)(U_k-1)(U_i+U_i^{-1}-2)^{a-1}.
\]
On the other quadratic fields the product is zero
and at $g$ the two moved ratios are equal.
Use the first three moments for each conductor,
the reciprocal sum, projection, $m\mid h$
and the rational divisors of $h$ as in
Section~\ref{sec:quarticsignedmixed}.
The sums in \eqref{eq:qrtwomoments} count pairs
with multiplicity.

This gives $5059$ lists. Require $v_f\mid n(h/m)^2$
by divisibility of the norms, then $Q_b\ge2S_0-1$
and the discriminant tests of that section involving
$\Delta$ and the supplementary character fields.
The counts are $4627,3215,1675$, the last on $693$
dimensions.

\paragraph{Two more inequalities for quadratic $E$.}
For $\ell>0$ put $L=2x+\sum_{g\ne d}\sqrt{(g,2)/g}$
with both faithful terms in a cyclic field. Since
$2J\le L$, require
\[
  T_0\ge \frac12+\frac{6\ell}{6+\ell}(1/2-L)_+^2,
  \qquad
  \frac{1-\sqrt t}{2}
         \le L+\sqrt{(T_0-\max(1/2,1-t,3t-1))/\ell}.
\]
Use \eqref{eq:qrtwopair}, $t+Q\ge6(s-.5)^2+.5$
and $(1-2s)^2\le t$.

Let $l$ be the number of supplementary pairs
at $d$, $A$ their total reciprocal mass plus $t$,
and $b$ the sum of their smaller reciprocals plus $x$.
Put $B=1-A+2b$. Then
\[
      2\le \sqrt{(4+2l)/d}+2B+\sqrt{7(1-A+4b-B^2)}.
\]
Indeed sum $1/f+c_f/f$ over all eight signed positions,
writing $c_f$ for their second-indicator evaluations.
On the dimension orbit and the indicated pairs take
the differences at $d$, oriented to subtract
the smaller reciprocals. Their sum has modulus
at most $\sqrt{(4+2l)/d}$ by the joint projection
of Theorem~\ref{thm:qsignedequalnorm} and
Cauchy--Schwarz. The remaining weights are two
at the smaller reciprocals, one off the chosen
groups and zero elsewhere. They have mean $B$
and second moment $1-A+4b$ for the reciprocal measure.
Use the variance bound seven for $c_f$.
An upper bound on $b$ up to $A/2$ suffices.

\paragraph{Dimension quotient and supplementary values.}
For the $504$ remaining dimensions in $61$ fields
run the recovery of $\alpha$ as in
Section~\ref{sec:quarticplus}, allowing $0<kY_0<h$
and rounding $Q_b$ up on the $10^{-11}$ grid.
The initial upper bound $L$ there on the second
largest conjugate of $\alpha$ is valid since
$E'\le4/t$ or $E\le47$ in the rational case.
The same projection with the actual $P^*$ still
applies. Out of $271448$ ray iterations we obtain
$306$ lists, then $245$ by this last projection.

Take the possible values of $\beta$ on the pairs,
summing on repeated lengths, as in the last paragraph
of Section~\ref{sec:quarticplus}. There are $6423$
choices and $2063$ after requiring all $\tau(X_i)$
integral. For a pair repeated $l$ times at $g$ let
$a$ denote its total contribution to $1-s$ and
$c$ the integer defined there by $2\beta/W=T+c/\sqrt g$.
By projection of the ordinary minus Perron mode
as in \eqref{eq:qescapeN}, require
\[
 g|\widehat p_g|^2+\sum_{\text{groups at }g}
                    2c^2/(lm^2)\le(g,2).
\]
Here use $\beta_i/f_i$ in place of $1/f_i$
for the ordinary source, taking the mean over repeated
labels. For $l=1$ require also
$(2s-1)^2+2(2a-1+s)^2\le1$ by the constant mode.
There are $1864$ choices left.

Except for repeated quadratic pairs impose integrality
of $\tau(X_0X_i)$ for every $i$. A pair fixed by $i$
contributes as for $\tau(X_0^2)$, a moved pair
contributes $N(\beta)u_f/m$. For a repeated rational
length take the integral sum and positive integral
product of the two evaluations. The quadratic
discriminant is a square or the product of a quadratic
conductor of $K$ and a square. If $i$ moves the
evaluations, use twice the product instead of the sum
of squares. There are $28$ choices on seven lists.

\paragraph{Two repeated pairs.}
Two lists have the same pair of lengths
$16W_*,16W_*'$ twice, with $W_*=3+\sqrt8$,
$s=1/2$, $t=1/4$. The data in the radical bases
of Section~\ref{sec:ncquartic} are
\[
\begin{array}{c|c|c}
 K&E&\alpha\\\hline
 (8,12,24)&16(3+\sqrt{24}/2)&(4,-1,-1,1/2)\\
 (8,16,16)&16&(2,0,-1/2,0)
\end{array}
\]
The cyclic row violates Proposition~\ref{li:fields}.
Indeed $W_*/W_*'>33$ but $D/iD<20$ at both generators,
as follows from $\alpha_i/\alpha_0$.

On the first row the two pairs already saturate the
projection bound at eight. Thus the difference
of the sums of $\beta_i/f_i$ at their two lengths
is zero. To see this, use the raw signed dimension
Fourier vector and the ordinary minus Perron Fourier
vector at eight as sources for $2S$, projecting to
raw signed induction labels. The norm bound
$2/\sqrt8$ of Lemma~\ref{li:projection} applies since
both sources are twist fixed. The first projected
column has squared norm
\[
 4\big(1/(16W_*')-1/(16W_*)\big)^2=1/2
\]
and its dimension entries vanish. It must be
orthogonal to the second projected column, giving
the assertion by simultaneous induction.

The evaluations at $16W_*$ therefore have the form
$W_*(2\pm z)$ where $z$ is integral in $K$,
$z^2\in\Q(\sqrt2)$ and both values of $z^2$ lie in
$[0,4)$. Thus $z^2=0,1,2,3$ or $2\pm\sqrt2$.
The last two have no square root in this biquadratic
field since the roots generate a cyclic quartic field.
As $\Tr_K(q\alpha^2)=5/2$,
\[
       5/2+\Tr\big(W_*(8+2z^2)\big)/16\in\Z
\]
forces $z^2=2$. But the least evaluation is now
$(3-\sqrt8)(2-\sqrt2)<.11<\alpha_0$.
Every $\beta_i$ is at least $\alpha_0$ by Perron
domination applied to the forgotten label, with
dimensions $D\beta_i/f_i$ and $E/f_i$.

\paragraph{The other five lists.}
Each has $E=hW$, $W=(X+Y\sqrt8)/2$ and one
specified pair $mW,mW'$. The entries are
\[
\begin{array}{c|cc|rr|rr|r}
 K&X&Y&h&m&s&t&|\widehat p_8|^2\\\hline
 (5,8,40)&20&7&40&40&3/10&1/2&1/50\\
 (8,12,24)&6&2&96&16&3/8&1/8&1/72
\end{array}
\]
On the first line the two other lengths are
$5,20$, or $8,8$, or a quadratic pair of scale eight
at five or eight. On the second they are $4,4$.

Let $y$ be the dimension second-indicator evaluation
divided by $E$, and $r=1/(mW)$, $z=c_f/(mW)$
on the specified pair. Set
\[
 u=-16Y/(hn),\quad v=\sqrt8\,\widehat y_8,\quad
 R=-8Y/(mn),\quad Z=\sqrt8(z-z'),\quad
 a=r+r',\quad b=z+z'.
\]
The four numbers $hQ,hv,mb,mZ$ are integral.
Indeed for $(i,j)$ either of these two pairs,
$W(i+j/\sqrt8)/2$ is the relative trace of the
indicator evaluation or the evaluation on the pair.
Use the inverse different. Both integers in
$\Z[\sqrt2]$ thus obtained have even constant term,
by squaring modulo two as in
Proposition~\ref{prop:qsignedlength}.

Take the same lower bound on $Q$ as at the end
of Theorem~\ref{thm:qsignedmixed}, $Q\le1$,
$|b|\le1$, $|v|,|Z|\le2$. Use
\begin{align*}
 Q^2+2b^2+2(1-Q-b)^2&\le1,\\
 |u|+|v|+8|\widehat p_8|^2&\le2,\\
 (u\pm v)^2+2(R\pm Z)^2+16|\widehat p_8|^2&\le4,
\end{align*}
from the constant and nonconstant projections.
The norm of the indicator additionally gives
\[
 C(t,u,Q,v)+C(a,R,b,Z)+(1-Q-b)^2/(1-t-a)\le8,
 \quad
 C(t,u,Q,v)=\frac{t(8Q^2+v^2)-2uQv}{8t^2-u^2}.
\]
This is just Cauchy--Schwarz on the two halves of
the dimension orbit and the two other labels.
The second line of the table has no choice.
On the first line only
$(10,-8,4,0),(12,-8,2,0)$ are left.
Then $1-Q-b=13/20$ cannot come from two eights
or from a pair of scale eight. At $5,20$
the indicator evaluation at twenty would be odd
since the one at five is integral, again impossible.
This proves the scale bound.

\paragraph{Above the scale bound.}
Since $V+4=n t^2 h^2/4$, first $x=t/(1+\lambda)<5\cdot10^{-9}$.
Then \eqref{eq:qrtwopair} with $e(x)<.0004$ gives
$d=5,8,12$ by $t+Q\ge1-t$.
At five use $Q\ge1-2t$ and the bound on $Q$;
at eight and twelve use $t+Q\ge\max(1-t,3t-1)$.
This gives $.275<t<.57$, hence $x<2\cdot10^{-9}$
and $e(x)<.00026$. The bounds on $s,J$ follow
as in Lemma~\ref{lem:qsignedtiny} by completing
the square against $t+Q\ge6(s-.5)^2+.5$.

Suppose now a complementary pair at $g$ contains
a length at least $10^5$. Write $a,b$ for the sums
of $1/f,c_f/f$ on the pair, using averages over two
copies when repeated. Put
\[
 H=Q+2t-1,\quad H'=1+Q-2t,\quad
 L=\frac{2-H-\sqrt{2H(2-H)}}2,\quad
 U=\frac{H'+\sqrt{2H'(2-H')}}2 .
\]
By the constant mode calculation of
Section~\ref{sec:quarticsignedescape},
\[
                     L\le2a+b,\qquad 2a-b\le U.
\]
For repeated pairs these follow immediately from
$2a=1-t$, $2b=1-Q$.

At the large codegree the reciprocal is at most
$10^{-5}$ and the indicator divided by the
codegree has modulus at most $\sqrt{8/10^5}$.
Thus the pair difference of the reciprocals differs
from $a$ by at most $.00002$, and the difference
for the sum of the two columns differs from $a+b$
by at most $.018$. By the projections of
Theorem~\ref{thm:qsignedequalnorm},
\[
 a\le .00002+\sqrt{\frac{(g,4)}{2g}},\qquad
 a+b\le .018+\sqrt{2/g}.
\]
The upper bound on $H$ from \eqref{eq:qrtwopair}
and $t<.57$ gives $L>.295$, so $g\le105$.

If $g=d$ improve the two right sides respectively to
\[
 A=.00002+\sqrt{\frac{(d,4)/d-(t-10^{-8})^2}2},
 \qquad
 B=.018+\sqrt{\frac{4/d-(t+Q-.00026)^2}2}.
\]
Indeed retain the dimension component as well.
But $a+b\ge\max(L-A,(3L-U)/4)>B$.
For the last inequality divide both $t,Q$ into
intervals of length $.001$ using
\[
 .275<t<.57,\quad |1-2t|\le Q\le A_d+.00026,
 \quad t\le A_d+10^{-8},\quad t+Q\le2/\sqrt d+.00026.
\]
Use lower endpoints in $A,B$ and upper bounds on
$H,H'$ in $L,U$, rounding the radicals outward
on the $10^{-8}$ grid. This finishes the proof.
\end{proof}
\section{A lower bound for the intrinsic dimension at a quartic length}
\label{sec:quarticsignedbounded}

\begin{theorem}\label{thm:qsignedbounded}
Suppose $N_K(D)$ is even and a signed complementary
codegree has degree four. Then $E>10^{16}$.
The middle conductor is at most $624$.
\end{theorem}

The bound on $E$ applies even when $E$ belongs to
a proper subfield. We first bound the conductors
without using any upper bound on $E$. Take $F$
largest in the complementary orbit. Use
$q=1/E$, $r=1/F$ and the two indicator columns
$y,z$ of Theorem~\ref{thm:qsignedequalnorm}.
Thus $\Tr_K(q+r)=\Tr_K(y+z)=1$. Put
\[
 t=\Tr_K q,\qquad Q=\Tr_K y,\qquad
 T=t+Q\ge\max(1/2,1-t,3t-1).
\]
We use the Fourier estimates of that theorem
before deleting any entries. They are independent
of the comparison between $s$ and $t$.
In addition, for $g\ne0$ we have
\begin{equation}\label{eq:qsignedstrict}
 \frac D{gD}>
 \max_{i\in G}\left\{\frac{iE}{i(gE)},\frac{iF}{i(gF)}\right\}.
\end{equation}
Indeed $U_g$ comes from a forgotten simple containing
the unit and no sign object before descent. It has
Perron dimension $D/gD>1$, so has a nonunit
constituent downstairs. Equality would give a real
signed character attaining the Perron bound in
absolute value on that constituent. The simples
with this property form a fusion subcategory.
By simplicity they are all the simples. Choosing
positive lifts for the character gives a spherical
section as in \cite[proof of Lemma~2.2]{R7}, contrary to
Theorem~\ref{thm:quarticsmallend}.

\subsection{The two least entries}
Write $a\le b\le c$ for the three conductors,
$\Delta=abc$ and
\[
 A_d=\sqrt{(d,4)/d},\qquad B_d=\sqrt{(d,2)/d}.
\]
Choose $j$ fixing the quadratic field at $a$,
and put $k=i+j$ for either remaining index $i$.
At mass $t$ define
\[
 m=\tfrac14\left(t-
 \begin{cases}
 \max(A_b,A_c)&b<c,\\
 \sqrt{2}A_b&b=c
 \end{cases}\right)_+ .
\]
Then $q_i,q_k\ge m$ by the two corresponding pair
bounds and minimality of $q_0$. We have
\begin{equation}\label{eq:qsignedsmallest}
 q_0\le\min\left\{
 \Delta^{-1/4},\ \sqrt[3]{4/(\Delta t)},\
 \frac1{m\sqrt\Delta},\
 \frac{A_b^2+A_c^2}{m}\sqrt{\frac a{bc}}\right\},
\end{equation}
omitting terms with zero denominator.
The first three bounds follow from
$\Delta\mid N_K(E)$, using the largest entry
at least $t/4$ for the second.

For the last bound first suppose $jE\ne E$.
Apply the relative discriminant argument of
\eqref{eq:qsignedrelative} to $U=E/jE$, an
integer with $jU=1/U$. It gives
\[
 \sqrt{bc/a}
 \le |U-1/U|\,|iU-1/iU|
 \le \frac{4|q_j-q_0|\,|q_i-q_k|}{q_0m}
 \le\frac{A_b^2+A_c^2}{q_0m}.
\]
The last estimate takes the two modes at $b,c$
together. If $jE=E$ use $\alpha$ instead. The
product of its two differences is
$|p_j-p_0|\,|p_i-p_k|/(q_0 q_i)$, giving the
same bound. For $r_0$ use \eqref{eq:qsignedsmallest}
with mass $1-t$.

\paragraph{Conductor calculation.}
Start with $b<4096$ by
Theorem~\ref{thm:quarticsignedfields}.
Fourier inversion and the joint projection give
$1\le4(q_0+r_0)+\sqrt2\sum_d A_d$.
Using only $\Delta^{-1/4}$ for each least entry
leaves $1618$ triples. Now use intervals
$[u,u+.01]$ for $t$, starting at $u=.08$ since
$Q\ge1-2t$ and $Q^2\le8t$. Set $w=.99-u$.
Take upper bounds $x,x'$ for $q_0,r_0$ from
\eqref{eq:qsignedsmallest} at $u,w$, taking
$x'=.01/4$ when $w=0$.
Put
\[
 L=\max(1/2,w,3u-1),\quad
 e(x)=8x+4\sqrt{7x},\quad
 s_*=(1-\sqrt{u+.01})/2 .
\]
As in \eqref{eq:qsignedpre}, $s\ge s_*$ and
$p_0\le p_*=\min(x,\sqrt[3]{4/(5\Delta s_*)})$.
By Fourier inversion at zero require
\begin{align*}
 1&\le 4(x+x')+\sqrt2\sum_d A_d,\\
 L&\le e(x)+\sum_d 2/\sqrt d,\qquad
 2\le e(x+x')+\sum_d\sqrt{8/d}.
\end{align*}
Here the nonunit part of the indicator class has
squared norm at most seven. For example
$|y_0+z_0|\le q_0+r_0+\sqrt{7(q_0+r_0)}$.

For a shorthand put $R(V,h)=(V-h_b-h_c)_+$
and $C_d=2/\sqrt d$. Lower bounds for the
moduli at $a$ of $q,r,p$ respectively are
\[
 X=R(u-4x,A),\quad X'=R(w-4x',A),\quad
 P=R(s_*-4p_*,B).
\]
Require $X^2+X'^2\le A_a^2$ and
$a(2P^2+X^2+X'^2)\le4$. At even $a$ use also
\[
 \begin{split}
 4/a-2P^2&\ge R(L-e(x),C)^2+R(w-e(x'),C)^2,\\
 4/a-2P^2&\ge X^2+X'^2+
                 R(w-u-.01-e(x)+4x,A)^2 .
 \end{split}
\]
These follow from the sum of the two columns and
the mean of the two signed squares, respectively,
using $2-T\ge1-t$ and $Q\ge1-2t$.
The calculation leaves $185$ conductor triples,
with $b\le624$, and $186$ fields, counting the two
choices at $(40,80,80)$.

\subsection{The pairing calculation}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:qsignedbounded}]
Suppose $E\le10^{16}$. The verification, including
the preceding field calculation, is in
\rankfile{checks/quarticsignedbounded.py}{\nolinkurl{checks/quarticsignedbounded.py}}.
All roots in inequalities are rounded outwards on
the $10^{-16}$ grid. For reciprocals evaluate the
radicals as in Section~\ref{sec:quartictracedual}
on the finer $10^{-80}$ grid, adding two steps on
the former grid after rounding down. The result is
an upper bound within five steps, since the three
nonconstant coordinates of the adjugate are bounded
by its constant coordinate, as checked.

\paragraph{Dimensions and complementary lengths.}
Write $E=hW$, $F=lV$ as in
Lemma~\ref{lem:qsignedjoint}, with primitive norms
$n,m$, and put
\[
 M=\Tr_K(1/W),\qquad Z=\Tr_K(1/V),\qquad R=h/l.
\]
For a pair of projections of an integral class $Y$
write $M_Y,Z_Y$ for these traces with $Y_E,Y_F$
in the numerators. These are integers by primitivity,
as in Proposition~\ref{prop:qsignedfinite}.
By the unit coefficient
\[
              R\mid M_Y,\qquad
              l=M/R+Z,\qquad
              M_Y/R+Z_Y\equiv0\bmod l.
\]
Use one and the inverses of the three nontrivial
induction units first. Let $g$ be the gcd of
their $M_Y$. Thus $R\mid g$ and $H=nR^4/m$
is a square dividing $ng^4$.

At least two $q_i$ exceed $10^{-5}$ by the
single-entry estimate of
Proposition~\ref{prop:qsignedfinite}. Its proof
uses $T\ge\max(1-t,6s^2-6s+2)$ and the projection
inequalities only. Use the primitive rays of
\cite[\S10.5]{R7} with conjugate bounds
$10^{16},10^{16},10^5,10^5$.
Use $M+1\le h\le25M/2$ and bound the constant
coordinate of $hW$ by $10^{16}$.
Raise the lower end by taking the integer parts
of the three lower bounds on $h$ from the individual
Fourier estimates on $q$. Require maximality at
zero, and at this lower end test the conjugate
bounds and $nh^4\le10^{42}$.

For each field let $N$ be the largest $nh^4$
at the upper ends. For $F$ use the four bounds
$N,\sqrt N,\sqrt[3]N,\sqrt[3]N$,
rounding the roots up to the next integer,
since all four lengths
exceed one and $ml^4\le N$. Require strict
maximality, $l\ge25Z/23$ and the analogous
individual Fourier estimates with integer parts,
always with $ml^4\le N$.

For $E$ of degree four take $d$ as in the pairing
of Proposition~\ref{prop:qsignedjoint}. For each
primitive norm $m$ with $nm$ square and $R\mid g$
apply the square and divisibility tests on $H$
above and, when $d$ is available, impose
\[
              H\mid d/\Delta,\qquad
              nh^4\le d^6(H-1)^4\quad(H>1).
\]
In particular we may bound $h$ before the pairing.
Sort the supplementary rays at $m$ by $Z$ and
use $h=M+RZ$ to restrict the search to a single
interval. The counts are
\[
\begin{array}{l|r}
 \text{primary rays before and after tests}&513003,\ 94906\\
 \text{supplementary rays before and after tests}&2099267,\ 305888\\
 \text{pairs in the scale intervals}&58827021\\
 \text{after the lower bound on $l$ and first congruence}&14975\\
 \text{after all three congruences}&5299
\end{array}
\]
Require $\Delta$ dividing both norms, and divisibility
in the last inequality involving $d$ when used.
Test $g'(|\widehat q_{g'}|^2+|\widehat r_{g'}|^2)
\le(g',4)$ at each conductor $g'$. This leaves $1137$
pairs. Require $E\le10^{16}$ and the unit coefficient
integral on the additional products of two and three
units in Proposition~\ref{prop:qsignedjoint}. There
are $1043$ pairs.

For $T$ use the upper bounds
$2\sqrt{\nu/g'}+4x+2\sqrt{7x}$ of
Section~\ref{sec:quarticsignedmixed} at each pair
of positions $0,i$ of mass $x$, with $\nu=2$ at
a cyclic generator and one otherwise. Also take
the largest conductor with $\nu=1$ and $x$ the
mass away from the largest reciprocal. On the
supplement do the same with $2-T$ and $r$.
Compare to the initial lower bound on $T$ and
$2-T\ge1-t$, and require $nh^4\ge5\Delta$.
There are $848$ pairs.

\paragraph{Dimension quotients.}
Apply the quotient search of
Section~\ref{sec:quarticsignedmixed} with the same
$R_E$. For each nonprincipal $E_i$ bound it above
by the ceiling of the reciprocal of the lower
bound for $q_i$, using also $q_i\ge10^{-16}$.
Use the maximum of the second largest bounds
over the field, capped by the largest $R_E$, for
the second largest conjugate of $\alpha$.
Use the largest of
the three bounds on each row for the constant
coordinate test. Write $\alpha=kA$ on a primitive
ray, $Y_i=\Tr_K(i(A)/W)$. In place of the tests
depending on fixing indices use
\[
        kY_0<h,\quad k\mid h,\qquad
                   R\mid kY_i\quad(i\in G)
\]
by the unit coefficient on $X_i$.
The norm test is $N_K(D)$ even, divisible by
$\Delta$ and at least $5\Delta$.
There are $527540$ ray iterations, $227480$ translates
and $97187$ matches before testing the multiple of
$k$ against its upper bound. This comparison leaves
$16780$ matches and there are $19555$ scales through
the norm and $(2s-1)^2\le t$ tests.

Use the above upper bounds on $T$ also with
\[
 1\ge Q\ge\max\left(6s^2-6s+2-t,\
                 1-4(1-t)+\frac{(1-t)^2}{s(1-s)}\right).
\]
Use the three joint inequalities for $p,q$ of
Theorem~\ref{thm:qsignedfinish}, including
$|\widehat r|^2$ alongside $|\widehat q|^2$ in
the bound with $2|\widehat p|^2$.
Require $\alpha_0<1$ and $D$ integral and strictly
largest at zero. This leaves $68$ choices.
The strict inequalities \eqref{eq:qsignedstrict}
leave four, with $H=1,1,324,10673289$.

\paragraph{Two short obstructions.}
In the notation of Lemma~\ref{lem:qsignedjoint},
$H\Delta\mid I_E^2\Delta\mid\disc(\alpha)$ since
$\alpha$ belongs to the projected order. This
fails for both $H>1$. For the two remaining
pairs, at the involution $j$ of conductor eight,
\[
                   x=q_0+q_j+r_0+r_j<1/250 .
\]
At this mode the absolute value of the coefficient
of $q+r+y+z$ is at most $\sqrt{8/8}=1$ by the
joint estimate on the two sums. Its trivial
coefficient is two. The sum of the two coefficients is
at most $4x+2\sqrt{7x}<1$ by projecting onto the
four indicated entries, a contradiction.
\end{proof}
\section{Two short columns at conductor 60}\label{sec:oct60axis}

\begin{proposition}\label{prop:oct60axis}
In the last eight square classes of Section~\ref{sec:oct60base}
put $\{d,d'\}=\{12,60\}$. Suppose
\[
      r_5=s_{20}=w_{20}=0,\qquad
      v_{15}=1,\qquad |w_d|=1,\qquad |s_{d'}|=1/2.
\]
Write $u$ for the mass on $E_2$ at two for the mode of
conductor twenty. Then none of the following rows can occur.
\[
\begin{array}{c|r|r|r|r}
 &r_{15}&v_5&d&u\\\hline
 1&1&-1&12,60&1\\
 2&1&1&12&1\\
 3&1&1&60&1\\
 4&1&1&60&1/2\\
 5&0&1&60&1
\end{array}
\]
\end{proposition}

Put $t=\sqrt5$, $v=v_5$, $r=r_{15}$. Let $W$ be the sign
vector of conductor five, with entries $\eta_5(g)=\xi^2(g)$
on induction. Write
\[
          S_2 W=J+H
\]
with $J,H$ at $T_2=1,-1$ respectively if $v=1$ and
at $\mathrm i,-\mathrm i$ if $v=-1$. These are the only
phases and both squared norms are four as in
Section~\ref{sec:oct60polar}. We first show that each
column is supported on a single label. The second part
of the proof uses the odd Weyl factors on these short
columns.

\subsection{Two rows of a rotation matrix}

Use the notation $R_Y$, $\mathcal B$, and the choice of
generators and conjugation of Section~\ref{sec:oct60polar}.
For $g=\sigma^j\tau^h$ put $\varepsilon=(-1)^h$,
$e_j=(-1)^j$ and $x_j=\Re(\mathrm i^j)$. The induction
rows are translates of
\[
        c(g)=1+2r x_j+\mathrm i\varepsilon/2 .
\]
Again $v_2(D)=4$ and $\mathcal B$ contains all induction
labels. On phases of order at most four an off-induction
row has the form
\[
   R_Y(g)=u_j+\mathrm i\varepsilon z_j,\qquad
   u_j=k e_j+2a_j,\qquad z_j=l+2b_j,
\]
where $(a_j)=(a,b,-a,-b)$, $(b_j)=(f,g',-f,-g')$,
and $2u_j,2z_j$ are integral. The latter follows by
testing $8\mathcal O$ as before. We need only consider
$Y\in\mathcal B$, so the four numbers $u_j^2+z_j^2$
are nonzero with the same valuation. The mode $d$ is
absent from these rows by $|w_d|=1$. The columns
$J,H$ have entries $k$ on the respective phases.

Write $D'$ for the sign vector with entries
$\varepsilon e_j$, and $I$ for the constant vector
on induction. The induction compression of $8V_2$
has rows translated from
\[
             1+2x_j+v e_j+\mathrm i w\varepsilon e_j,
                   \qquad w=w_d=\pm1.
\]
Let $v_j$ be the sum of the two coordinate vectors at
positions $2j,2j+1$. Then
\[
     V_2v_j=v_j+(v-1)e_j W/4,\qquad V_2D'=\mathrm i w D'.
\]
These are full columns by equality of norms. Apply
Lemma~\ref{lem:localrotation} with label $Y$. The diagonal
$B$ on induction is $R_Y(g)/c(g)$. We can therefore
test integrality of the induction entries of
$v_j^\top V_2 B V_2^{-1}$ using only these eight ratios.

For $r=1$ we have $a=b=0$. No row can mix the
real and imaginary parts. Indeed the two integrality
tests with $\Delta_Y$ in Section~\ref{sec:oct60polar}
have induction contributions $-39/185,13/185$
by substitution. Thus the same two congruences hold
with $(l,f,g')$ replacing $(l,a,b)$ there.
The same mass bounds apply. In particular at either
imaginary phase the contribution at twenty to
$\sum(f^2+(g')^2)$ is $2u\le2$ by $s_{20}=0$,
and at $-1$ it is also $2u$. Hence the same short
check applies.

For a row with $k\ne0$, now purely real, use $v_1$
in the rotation test. At the vacuum we obtain
\[
  \frac{k}{4}\sum_{j=0}^3
      \left(\delta_{j1}-\frac{v-1}4 e_j\right)
      \frac{e_j(1+2x_j+v e_j)(1+2x_j)-w/2}
           {(1+2x_j)^2+1/4}.
\]
This equals $-kw/10$ for $v=1$ and
$k(104-21w)/370$ for $v=-1$. Thus $k$ is even,
which gives the claimed single supports by the norms.

\subsection{The row with vanishing coefficient at fifteen}

Here $v=1$. At each of $T_2=1,-1$ we have,
off induction,
\[
  \sum k^2=4,\qquad \sum(a^2+b^2)=4,\qquad
  \sum(f^2+(g')^2)=2,\qquad
  \sum l^2=0,\ 2\quad\text{respectively}.
\]
Indeed the mode at fifteen has the same masses as
that at five. The odd modes are as above.
Write
\[
  B(g)=X_j+\mathrm i\varepsilon Z_j,\qquad
  X_j=(4u_j+2z_j)/5,\quad Z_j=(4z_j-2u_j)/5 .
\]
The rotation test gives
$\delta_{jq} X_j+w e_j Z_j\varepsilon e_q/4$
at the position $(q,h)$. Thus $X_j\in\Z_2$ and
$Z_j\in4\Z_2$. We get $u_j\in\Z$ and
$2z_j\equiv u_j\bmod2$. All $u_j$ have the same
parity by equality of the valuations of $u_j^2+z_j^2$.
In particular $k=(u_0+u_2)/2$ is integral.
Use also the integral row $(I+D')^\top/2$ in the
same test. The entries are
\[
       \frac{X_q-w e_q Z_q}{2}
        +\frac{\varepsilon e_q}{8}\sum_j (X_j+w e_jZ_j).
\]
Since the sum is $8(l-wk)/5$, we obtain
\[
                     2l\equiv u_q\pmod2.
\]

Count translates up to overall sign as in
Section~\ref{sec:oct60polar}. If $k\ne0$ then
$|k|=2$ gives a single support. Suppose $|k|=1$.
The pair $(a,b)$ must vanish. Otherwise a nonzero
imaginary part would give eight translates, and a
purely real row has all $u_j$ even of the same
valuation, giving even $k$. Thus all $u_j$ are
odd, so $2l$ is odd. This is possible only at $-1$.
The presence of $(f,g')\ne(0,0)$ would again give
eight translates. We are left with four entries
of $H$ having $|k|=1,\ |l|=1/2$.

To exclude this possibility use the first test with
$\Delta_Y$ as above. The induction contribution is
$-1/5$, so off induction
\[
                 \sum_Y\frac{u_0^2 z_0^2}{u_0^2+z_0^2}
                              \in8\Z_2 .
\]
The four entries give $4/5$. Other mixed rows must
have $k=0$ and $(a,b)\ne(0,0)$, at $1$ or $-1$.
They occur at least in fours.
If all $u_j$ are odd, the remaining bound
$\sum l^2\le1$ forces exactly four translates at
$-1$ with $|l|=1/2$. Also $|a|=|b|=1/2$ by the
mass at fifteen. This leaves two units of that mass,
which cannot be filled. Indeed another mixed row
would have all $u_j$ even and cost at least four.
A purely real row requires both $a,b$ nonzero
integers and occurs at least twice.

Hence $a,b$ are integers in every remaining mixed
row and exactly one has modulus one, the other being
zero. Now $l=0$ by its mass, and
$|f|=|g'|=1/2$ by the equal valuations and the bound
at twenty. In fact at $u_j=0$ the corresponding
$2b_j$ must be nonzero and hence odd, which forces
the other one odd as well. Each such orbit gives
$8/5$ in the test. This cannot cancel $4/5$, proving
the single supports in the last case too.

\subsection{The odd factors}

For a label $Y$ put $p_Y=S_{Y,0}>0$. Each of our two
labels has rational central character. Indeed each
local diagonal acts on $J,H$ by the character
$\eta_5$, since it permutes the twists by squares.
Use the Galois formula as in
Lemma~\ref{lem:localcolumns}. In particular $p_Y$
is a rational multiple of $t$. Since $1/p_Y^2$ is
an integral formal codegree and $v_2(p_Y)=-2$
by Lemma~\ref{lem:localentry}, we have
$1/p_Y=4ct$ for some positive odd integer $c$.
We absorb the signs of the columns into such integers
below.

Write $S_*$ for the odd Weyl product and set
\[
        A=(S_*W)_0,\qquad B=\widehat p_5=(SW)_0.
\]
Then $\widehat y_5=-vA$ by odd Bruhat factorization
and $\eta_5(2)=-1$. Also
$S_3W=W$ by the square class calculation, so
$S_3$ fixes $J,H$. Their labels have $p_Y$ integral
at three by removing this factor. In particular none
of the integers $c$ is divisible by three.

Row 1 allows either choice of $d$.
Here are the numerical bounds used in the proof.
We justify them below. In rows 2--5 we have
\[
                     t(A-B)>1/5.
\]
In row 1 we have $B=0$ by the dyadic twists and
$-tA>1/5$. In that row
$S_2J=(W-J+H)/2$ by the Weyl relation. Thus
$(SJ)_0=A/2$, so $-tA$ is the reciprocal of an
odd integer prime to three. It follows that
$A=-1/t$.

In rows 2--5 we have
\[
 S_2 J=(W+J-H)/2,\qquad S_2 H=(W-J+H)/2,
\]
by applying $S_2T_2S_2=T_2^{-1} S_2T_2^{-1}$
to $W$. Consequently
\[
      (S_*J)_0=B,\qquad
      (SJ)_0=(A+B)/2,\qquad (SH)_0=(A-B)/2 .
\]
Again the bound gives $t(A-B)=1$. Write
$t(A+B)=1/c$ with $c$ a signed odd integer prime
to three.

By commutation and the displayed local identities,
\[
       \langle J,S_*J\rangle=4(A+B),\qquad
       \langle H,S_*H\rangle=4(A-B).
\]
For example, project $S_2$ to $T_2=1$ on both sides.
This compression sends $W$ to $J$ and $J$ to
$(W+J)/2$. Use
$\langle W,S_*W\rangle=8A$ and
$\langle W,S_*J\rangle=8B$ by the odd diagonals.
The formula for $H$ follows by subtraction.
Equality in the odd Weyl bound on $H$ gives
\[
              P_5 S_5 H=H/t,
\]
where $P_5$ projects to $T_5=1$. Indeed the
compression has norm at most $1/t$ by
Lemma~\ref{li:projection}, and all other odd factors
fix this label by its codegree $80$, trivial odd
twist and Corollary~\ref{cor:localgraph}. Commuting with
$S_2$ now gives the same identity on $W-J$.

At five the support of $J$ lies in none of the
geometric blocks containing induction labels.
Indeed its character on $A_\sigma$ is $-1$ in
the original generators of Section~\ref{sec:oct60base}.
On induction the values are the conjugates of
$U_\sigma$. Their residues are primitive fourth
roots, since $\sigma$ generates the tame inertia
at five and the valuation of $p$ in uniformizer
units is odd in the last eight codes.
Thus $P_5 S_5$ acts by $1/t$ on $W,J$ separately
by the block projector property.

Use the column $Q=W+2J$, of squared norm $24$.
It is fixed by $S_2$. All odd Weyl compressions
except at three and five have spectrum in
$[-1/7,1]$ on this diagonal type, by
\eqref{li:trivial}. The product has the same
bound by commutation. We conclude
\[
     -1/7\le \frac{t}{24}\langle Q,S_*Q\rangle
         =t(A+2B)=\frac{3/c-1}{2}.
\]
This gives $c=1$. Hence in all five rows
\[
                \widehat p_5=\widehat z_5=0,
                       \qquad \widehat y_5=-1/t ,
\]
using invariance at three.

\subsection{An integral indicator and the energy tests}

Write $E_\pm$ for the contributions to $E_*$
on $\eta_5=\pm1$. In rows 1--3 we use
\[
          z_0>.077,\qquad
              1.34<E_-<4.42,\qquad E_+<.32.
\]
Let $Y$ be the label in $J$ and put $L=tS_5 e_Y$.
This is a rational integral self-dual column of
squared norm five. Indeed rationality follows
from the diagonal type. Away from five use local
integrality. At five use integrality of the central
character and $p_Y=1/(4t)$ to obtain integrality
of $t S e_Y$, then remove the other Weyl factors.
Also $S L=t S_2 e_Y$ by the same singleton
argument at odd primes other than five.
Thus $m=\nu_2^{\mathcal Z}(L)$ is an odd integer
of modulus at most five, by parity of the squared
norm and the ordinary indicator of simples.

For $V=ST^2S$ the vacuum column vanishes on both
supports $J,H$. Indeed $V_2$ fixes $J,H$ when
$v=1$ and interchanges them when $v=-1$, by
the formulas for $S_2$. The odd part of the
rotation contributes the Weyl entry up to sign by
Bruhat, and both $(S_*J)_0,(S_*H)_0$ vanish.
Thus the modular indicator formula of \cite{NS}
by Verlinde gives
\[
       m=\sum_Z (SL)_Z |V_{0,Z}|^2/p_Z
         =\pm\frac t4\sum_g\eta_5(g)y_g^2/p_g
         =\pm\frac t4(8-2E_-).
\]
The bounds give $-4< t(8-2E_-)<12$.
It follows that $t(8-2E_-)=4$, whence
$3.1<E_*<3.43$. This contradicts both
\eqref{eq:octmixed} and \eqref{eq:octpure} at
$l=.077$.

For the numerical bounds we return to the generators
of Section~\ref{sec:oct60base}, with positions
$\sigma^{-j}\tau^h$ in order of $2j+h$.
The checks are in \rankfile{checks/oct60axis.py}{\nolinkurl{checks/oct60axis.py}}
and \rankfile{checks/oct60axis.txt}{\nolinkurl{checks/oct60axis.txt}}.
First, inversion of $p_0+y_0$ gives
\[
   -\widehat p_5-\widehat y_5\ge
      2-\frac{2\sqrt2}{\sqrt{15}}-\frac1{\sqrt{d'}}
        -\frac2{\sqrt d}-\frac{2(2-u)}{\sqrt{20}}-10^{-9}.
\]
This suffices for the claimed bound at five in all
but row 4.

For the remaining bounds use \eqref{eq:octdual}
with the costs of Section~\ref{sec:oct60low}
at $15,d,d'$, using $v_{15}=1$ and the specified
$r$. At twenty take
\[
         u\max_{j=1,-1/3}|ja+\mathrm i c|
                        +2(1-u)|b|.
\]
To prove the preliminary bound for row 4, suppose
$t(A-B)\le1/5$. Add $j(A-B-1/(5t))$ to the
numerator of the lower estimate before bounding
the modes, using $j\ge0$ as a fourth weight.
Thus the cost at five becomes
\[
        \frac{|a-b-c|+|a+2b-c-3j|}{3}+\frac j5 .
\]
For all the final tests the cost at five is just $b$
by the three exact values above.

The \rankfile{checks/oct60axis.txt}{data} give first the preliminary test in row 4
and then the final tests in rows 4 and 5.
For each we give $l$, its weight test, the two
lists of interval endpoints and their fourteen
tests as in Section~\ref{sec:oct60low}, then
the secant test, then the tangent and its test.
In order $l=.121,.110,.106$. The secant bounds
give $E_*<2.3$ while mixed signs give $E_*>4$.
For the pure signs the tangent lower bound exceeds
the endpoint bounds by more than $.1$.
Finally for rows 1--3, taking $d=60,12$ in turn,
we give the test for $z_0$, the intervals and
their tests, the two secants on the negative and
positive positions respectively, then a tangent
on the negative positions and its test. This
proves the required energy bounds and completes
the proof of Proposition~\ref{prop:oct60axis}.%

\section{Multiplicity three at conductor twenty}
\label{sec:oct60three}

\begin{proposition}\label{prop:oct60three}
At $K=\Q(\zeta_{60})^+$ let the masses through $E_2$
at two be one on all modes except the pair of
conductor twenty. On this pair let the masses
on $E_2$ and $E_3-E_2$ both be $1/2$. Suppose
\[
       r_5=s_{20}=w_{20}=0,\qquad
       \{|s_{12}|,|s_{60}|\}=\{0,1/2\}.
\]
The following list gives excluded values of
$(2r_{15},v_{15},v_5)$.
\[
 (0,1,1),\ (1,1,1),\ (2,1,1),\ (1,1,-1),\
                         (2,1,-1),\ (1,0,1).
\]
\end{proposition}

Write $(r,v,f)$ for a triple. We continue with
Section~\ref{sec:oct60axis}, taking the sign of
conductor $d'$ with nonzero expectation to have
entries $\varepsilon=(-1)^h$. Again $v_2(D)=4$ by
the vacuum entry. Put $P=P_{T_2=1}$ and write
$C=S_2$, $V=V_2$ and $Q=S_2T_2^4 S_2$ in this
section.

\subsection{The multiplicity}

For a unit mode $E$ of conductor twenty, consider
\[
                     PCE,\qquad PVE,\qquad QE .
\]
These are three mutually orthogonal vectors of
squared norms $1/8,1/2,1$, all on $T_2=1$ in
$\mathcal B$ and off induction. For the first
norm use the upper invariant projection in
Lemma~\ref{li:projection}. For the others, on the two
level summands $T_2$ acts on the $V$-images by
$-1,1$ respectively and on the $Q$-images by one.
Indeed, moving the upper unipotent at one past
the lower one at $-2$ gives the lower parameter
$2$ and diagonal at $-1$, as in Lemma~\ref{li:projection}.
The change by four gives the signs $1,-1$ on the
two levels. For the lower parameter $-4$ the change
vanishes modulo eight and the diagonal is one
modulo four. The induction projections therefore
vanish by $s_{20}=w_{20}=0$ and
$\langle E,QE\rangle=0$, the latter by the equal masses.
The first two vectors are orthogonal since
\[
  \langle CE,T_2^j VE\rangle=(-1)^j\langle E,CE\rangle=0
\]
by the same factorization with diagonal at $1-2j$.
The other two products reduce to the expectations
of $C,V$ up to sign or conjugation. Finally all
three operators preserve $\mathcal B$, by the
block projector property.

The three vectors transform under the odd diagonals
by the same character as $E$. We bound the multiplicity
of this character on $T_2=1$ in $\mathcal B$ off
induction. Consider an orbit of labels under the
odd diagonals, and the rows of $C$ on the induction
columns there. Let $n$ count distinct translates of
one such row up to sign. Let $n'$ be the count on
translating simultaneously the row and the character
of conductor twenty, up to one overall sign.
The orbit has at least $n$ labels with each translate
represented equally often. If it supports our character
it has at least $n'$ labels, since a common stabilizer
must then give the same sign on both rows. Moreover
its multiplicity is at most one by transitivity.
Thus each set of $n$ translates can be charged $n/n'$
as an upper bound for its share of the multiplicity.

\subsection{The short row check}

For clarity we give the calculation, verified in
\rankfile{checks/oct60three.py}{\nolinkurl{checks/oct60three.py}}.
We use one more consequence of
Lemma~\ref{lem:localrotation}. For its diagonal $B$
at two,
\begin{equation}\label{eq:oct60fourmod}
      Q B Q^{-1}\equiv V B^2 V^{-1}
                      \quad\text{in the residue field}.
\end{equation}
Indeed apply the proof there at exponent four.
After reduction every rescaled fourth root of unity
becomes one, so the trace gives the dimension and
one now uses $\kappa^2$ on coefficients. Removing
$S_*D_*(4)$ as there gives $C B^4 C^{-1}$.
The same reduction at exponent two for $X^2$ in
place of $X$ gives the claim.

Use the scale $16$ on the three matrices.
Their induction rows are translates of
\[
\begin{array}{c|l}
 16C&2+2r x_j+\mathrm i\varepsilon\\
 16V&2(1+2v x_j+f e_j)\\
 16Q&2(1+2x_j+e_j-\varepsilon(1+e_j)).
\end{array}
\]
Here $x_j=\Re(\mathrm i^j)$ and $e_j=(-1)^j$.
For $Y\in\mathcal B$ off induction write the row
of $16C$ as $X_j+\mathrm i\varepsilon Z_j$. Use
integer parameters at scale eight, thus
\[
  4X_j=k e_j+2a_j,\qquad
  4Z_j=l+m e_j+2b_j,\qquad
  (a_j)=(a,b,-a,-b),\quad (b_j)=(c,c',-c,-c').
\]
The $X_j,Z_j$ are integers by testing $8\mathcal O$,
which gives the asserted grid by Fourier inversion.
Require $X_j^2+Z_j^2$ nonzero of constant valuation.
The row contributes
\[
            (a^2+b^2,k^2,l^2,c^2+(c')^2,m^2)/64
\]
to the five sums of squares on a phase in the
order $15,5,d',20,d$, with $d$ the other real odd conductor.
For $T_2=1$ in the first five cases the required
totals are
\[
                    (4+2r-2r^2,2+2f,0,1,2).
\]
These follow from the upper invariant masses minus
the masses on induction, multiplied by eight as in
Section~\ref{sec:oct60polar}. For instance at fifteen
the mass on $E_1$ is one, so the upper invariant
mass is $(1+r/2)/2$.

To test a row, take $B$ from that label $Y$.
Its values on induction are obtained by dividing
our row by the displayed row of $16C$. For any
integral vector $w$ on induction carried into
induction by $V^{-1}$, the row
\[
               w^\top V B V^{-1}
\]
on induction can be computed from the displayed
matrices alone, and similarly for $Q$.
Use $v_j$ from Section~\ref{sec:oct60axis}.
Test integrality for $Q$ on $v_j$ and on the
sums of coordinate vectors at $(0,4),(2,6)$.
For $V$ test on all $v_j$ if $v=1$ and
$v_j+v_{j+2}$ otherwise. All these images are on
induction by the norms of the compressions.
On the latter list test \eqref{eq:oct60fourmod} too.
For an integral Gaussian value the reduction
uses $\mathrm i=1$.

Enumerate rows within the five totals, using all
$n$ translates up to sign with the indicated tests.
In order there are $6,4,4,3,2$ possible orbits.
Summing $n/n'$ over multisets with the required
totals gives respective maxima
\[
                       18/8,\quad18/8,\quad14/8,
                       \quad16/8,\quad12/8 .
\]
This contradicts the required multiplicity three.

\subsection{The last triple}

Here $v=0$ and the vectors $v_j$ are still carried
into induction by $Q$. The images under $V$ are
supported at $T_2=1$. In fact $T_2$ fixes the
$V$-images of all even modes on $E_2$ by the lower
parameter calculation above, now with trivial
diagonal type. For a unit mode $F$ at fifteen,
\[
         VF=2(PCF-F/2).
\]
Indeed $VF$ is off induction, while $PCF$ has
squared norm $1/2$ and inner product $1/2$ with
$VF$, and has projection $F/2$ on induction.
The norm follows from the mass $1/2$ on $E_1$
and expectation $1/2$.

Consequently on a row of $T_2=1$ off induction,
the entries of $16V$ have the form
\[
             a_j+\mathrm i\varepsilon b'_j,\qquad
                (b'_j)=(i',j',-i',-j').
\]
Only the odd mode at twenty can occur here. The
entries are Gaussian integers by $8\mathcal O\subset A_2$
and integrality of $Vw(A_2)$ on this phase, using
the argument for $C$. Also $\sum((i')^2+(j')^2)=64$
by the squared norm $1/2$ above. In computing
$v_j^\top V B V^{-1}$ rows with $a=b=0$
can therefore be discarded, and we may use an
upper bound of $64$ for the remaining sum.

This time take $B$ from an induction label of
index $g$, so its entry at every $Y\in\mathcal B$
is known from the row of $C$ there. Test
\[
    v_j^\top (CB^2 C^{-1}-V B V^{-1})e_k\equiv0\pmod2
\]
by Lemma~\ref{lem:localrotation} for
\[
           (g,j,k)=(2,3,6),\ (3,1,2),\ (1,1,0).
\]
For the first triple also test
\eqref{eq:oct60fourmod} between $v_j^\top,e_k$.
All sums using $C,V$ here are real by translation
by $\tau$, which conjugates the rows. In the last
test $QBQ^{-1}$ uses only induction, and we add
its real and imaginary parts for reduction.
Thus the four tests use integer residues modulo
$512$ with the scale $16$ on both matrix factors.
Ratios for $B$ are taken as Gaussian integers at
two by the equal valuations.

The calculation gives the following totals off
induction and counts.
\[
\begin{array}{c|c|r|r}
 T_2&\text{totals}&\text{row orbits}&
                         \text{residue lists}\\\hline
 1 &(2,4,0,1,2)&12&74\\
 -1&(0,4,2,1,2)&16&11\\
 -\mathrm i&(2,0,4,1,2)&26&7\\
 \mathrm i &(2,0,0,1,2)&8&4
\end{array}
\]
For the imaginary phases use the same distribution
as in Section~\ref{sec:oct60polar}, with mass
$1/4$ on each phase at fifteen from $E_2-E_1$
and $1/8$ at twenty from $E_2$. Higher orders
give no contribution since the real part of the
$C$-row is zero there. The penultimate column counts
the orbits of $C$-rows passing the preceding
integrality and residue tests for $B$ taken from
the row. For the last column sum the four residues
for $B$ taken from induction, over multisets with
the specified totals. At $T_2=1$ include also the
two integers $i',j'$ on the contributing rows,
translating the two matrix rows together.
No choice from the four lists sums to the negative
of the induction contribution. This proves
Proposition~\ref{prop:oct60three}.%

\section{Two large conjugates of the intrinsic dimension}
\label{sec:quarticsignedupper}

\begin{theorem}\label{thm:qsignedupper}
Suppose $N_K(D)$ is even and a signed complementary
codegree has degree four. Then at least two positions
of the orbit of $E$ have values above $10^{16}$.
If the largest complementary codegree $F$ is below
$10^{16}$, then
\[
                q_0+\min_{j\ne0}q_j<10^{-20}.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:qsignedbounded} we already have
$E>10^{16}$. For $F\ge 10^{16}$ apply
Theorem~\ref{thm:qsignedpaired}. In the remaining case
we give a finite bound on $E$ under the contrary
assumption and repeat the pairing in
Section~\ref{sec:quarticsignedbounded} with the two
lists generated in reverse order.

Put $L=2\cdot10^{20}$ and $S=10^5$.
Under the contrary assumption $q_j\ge1/L$ for $j\ne0$,
and two entries exceed $1/S$ as before. Since
$\alpha_0<1$ and $\alpha_i<E_i$ at every position,
three conjugates of $\alpha$ are below $S$ and
all four are below $L$. If $F\le B$ we get
\begin{equation}\label{eq:qsignedupper}
                 N_K(E)\le(LS)^6B^4 .
\end{equation}
Indeed of the six differences in the discriminant
at least three are bounded by $S$. Use
Proposition~\ref{prop:qsignedmatching} to bound $H$.

\paragraph{Supplementary list.}
Here and below we give the details needed to reproduce
\rankfile{checks/quarticsignedupper.py}{\nolinkurl{checks/quarticsignedupper.py}}.
Take $x=10^{-16}$ as an additional upper bound on
$q_0$ in the conductor calculation of
Section~\ref{sec:quarticsignedbounded}.
The two indicator columns give
\[
          2\le e(x+1/F)+\sum_d\sqrt{8/d}.
\]
Starting at $B=10^{16}$ decrease $B$ by bisection
to the first positive integer violating this test,
if any. We use the same outward rounding as before.

Enumerate the rays $V$ with all four bounds $B$.
Require strict maximality at zero, $Z\Tr_K V\le4B$,
and $l_0V\le B$ for the lower bound $l_0$ obtained
from $25Z/23$ and the three individual Fourier
estimates on $r$. When $B<10^{16}$ use a further
test on the scales $l$. Start at $\max(l_0,Z+1)$
and stop at $4B/\Tr_K V$. From the current integer
$l_1$ take the interval ending at
$l_2=l_1+\max(1,\lfloor l_1/12\rfloor)$, truncating
at the end of the range and using singletons for
at most five remaining integers. Stop if $l_1 V>B$.
On this interval set
\[
 t_1=1-Z/l_1,\quad t_2=1-Z/l_2,\quad
 r_*=\min(1,4/(l_1\Tr_K V)),\quad s_*=(1-\sqrt{t_2})/2 .
\]
At each mode of conductor $d$ use
\[
 Y_d=|\widehat{1/V}_d|/l_2,\qquad
 C_d=\sqrt{(A_d^2-Y_d^2)_+}.
\]
Thus $|\widehat q_d|\le C_d$ by the joint projection.
For $a\le b\le c$ the conductors, let
$X=(t_1-4x-C_b-C_c)_+$ and
$P=(s_*-4x-B_b-B_c)_+$. As in the conductor test,
require
\begin{align*}
 t_1&\le4x+\sum C_d,\qquad a(2P^2+X^2+Y_a^2)\le4,\\
 \max(1-t_2,1/2,3t_1-1)&\le e(x)+\sum 2/\sqrt d,\qquad
 2\le e(x+r_*)+\sum\sqrt{8/d}.
\end{align*}
Retain the ray if some interval passes.

\paragraph{Dimension list and pairing.}
Use \eqref{eq:qsignedupper} for the largest conjugate
of $E$, and $L,S,S$ for the others. For $E=hW$ start
with $M<h\le25M/2$ and the norm bound. Raise the
lower end by the individual Fourier bounds and
$h\Tr_K W\ge10^{16}$. Require maximality at zero,
the three nonprincipal bounds at the lower end and
$E\ge10^{16}$ at the upper end.
As before $H$ divides $G=\gcd(d/\Delta,ng^4)$,
using $G=ng^4$ if the degree of $W$ is smaller than
four. Thus
\[
                     h\le Bg,\qquad nh^4\le GB^4 .
\]
The first test uses $l\le B$ since $V\ge1$.
Take an upper bound $T_*$ for $T$ by the pair and
single-entry estimates of
Section~\ref{sec:quarticsignedbounded} at
the lower end of the interval for $h$. These estimates
increase with the masses, so
\[
                \max(1/2,1-M/h,3M/h-1)\le T_* .
\]
If $g>10^8$ include the further products of units
in the gcd and apply the first test again. Pair
the lists as before with these intervals, testing
$F\le B$, $E\ge10^{16}$ and the three nonprincipal
bounds at the resulting scales.

The conductor bound leaves $129$ fields.
There are $278848$ supplementary rays, $60423$
through the lower scale test and $60329$ through
the interval test in $29$ fields. The counts for
the dimension list and the pairing are
\[
\begin{array}{l|r}
\text{initial rays and conjugate bounds}&2685560,\ 1773723\\
\text{through the two bounds using $g,G$}&283836\\
\text{through the bounds for $T$ and the enlarged list}&89297\\
\text{pairs in the scale intervals}&16160628\\
\text{through the first and all three congruences}&1255,\ 465\\
\text{through the norms and Fourier estimates}&106\\
\text{through all unit coefficients and initial moments}&104\\
\text{through the three nonprincipal bounds}&99
\end{array}
\]

For the quotient search use the same radical
approximation on the $10^{-80}$ grid. For a lower
bound on $q_i$ round down on the $10^{-24}$ grid
and subtract four steps, using also $q_i\ge 1/L$
at nonprincipal places. The remaining tests on
$\alpha$ are exactly those of
Section~\ref{sec:quarticsignedbounded}.
On $888145$ ray iterations there are $396836$
translates and $123730$ matches. The multiple test
leaves $3807$ matches, giving $5582$ scales through
the norm and mass tests. None passes the projection
tests.
\end{proof}

\begin{corollary}\label{cor:qsignedupper}
For even $N_K(D)$, with $E$ of degree four, at
least two conjugates of $E$ exceed $10^{16}$.
Unless some signed supplementary codegree reaches
$10^{16}$ and has degree four, these two conjugates
both exceed $10^{20}$.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:qsignedupper},
\ref{thm:qsignedmixed} and~\ref{thm:quarticplus}.
\end{proof}
\section{A second source at a quadratic conductor}
\label{sec:quarticpairsource}

Work with the two commutative orders of
Section~\ref{sec:quarticsigned}. Suppose $F,F'$ are
conjugate supplementary signed codegrees of even
quadratic conductor $g$, each of multiplicity $l$.
Use $\eta$ for the mode of conductor $g$ and put
\[
       a=l/F,\qquad b=\sum_{f_i=F}c_i/F,\qquad
       w=\sum_{f_i=F}\beta_i/F,
\]
where $c_i$ is the evaluation on the second-indicator
sum. Write primes for the sums at $F'$.

\begin{lemma}\label{lem:quarticpairsource}
On the raw twist-one labels take the two orthonormal
vectors
\[
 z_0=\tfrac12\sum_{h\in G}\eta(h)e_{P_h},\qquad
 z_1=\frac1{\sqrt{2l}}\left(\sum_{f_i=F}e_{A_i}-
                              \sum_{f_i=F'}e_{A_i}\right)
\]
in the notation of \cite[\S7]{R7}. Let $A,B$ be the
real parts of the compressions of $2S,V=ST^2S$,
respectively, and let $C$ be the column of the
$\sqrt2 S$-pairings with the normalized ordinary
minus Perron sum of mode $\eta$. Then
\[
 \begin{pmatrix}
   A_{00}& B_{00}& C_0\\ A_{01}& B_{01}& C_1
 \end{pmatrix}
 =
 \begin{pmatrix}
   \widehat q_\eta&\widehat y_\eta&\widehat p_\eta\\
   \sqrt{2/l}(a-a')&\sqrt{2/l}(b-b')&\sqrt{2/l}(w-w')
 \end{pmatrix}.
\]
We have
\[
  2I\pm\sqrt g A\pm\sqrt g B-g CC^t\succeq0
\]
with independent signs. In particular, for either sign,
\begin{equation}\label{eq:quarticpairsource}
 g(A_{01}\pm B_{01})^2\le
    (4-g C_1^2)\left(2-\sqrt g\,|A_{00}\pm B_{00}|\right).
\end{equation}
If $g=8$, the matrix $B$ in the inequalities
may also be replaced by
$B^*_{rs}=\Im\langle Jz_r,Vz_s\rangle$,
where $J$ is the central sign of the sphericalization.
Then $B^*_{00}=B^*_{01}=0$.
\end{lemma}
\begin{proof}
The entries follow by simultaneous induction and
\cite[Lemma~7.1]{R7}. For a real unit vector $v$
put $z=v_0z_0+v_1z_1$. This has twist one and type
$\eta$ by the Galois permutation of the labels.
As in Corollary~\ref{li:dyadic}, let $h$
be the squared norm of its projection on the
dyadic kernel invariants of level $2^{v_2(g)}$.
Exactly the same two estimates give
\[
   \sqrt g\,|v^t A v|+g(v^t C)^2\le 2h,\qquad
   \sqrt g\,|v^t B v|\le 2(1-h).
\]
Indeed for the first one it suffices to keep the
one indicated ordinary minus vector in the projection.
This gives the matrix inequalities. To see
\eqref{eq:quarticpairsource}, write
$R=\pm\sqrt g(A\pm B)$ with $R_{00}\le0$
and $X=\sqrt g C$. In $2I+R-XX^t$ the last
diagonal entry is at most $4-2X_1^2$ by the
opposite sign. Consequently
\[
 (R_{01}-X_0 X_1)^2
  \le (2+R_{00}-X_0^2)(4-2X_1^2).
\]
Apply Cauchy--Schwarz.

For the additional assertion, $J$ commutes with
$V$ and preserves the indicated kernel invariants
as in Theorem~\ref{li:fourier} and Corollary~\ref{li:dyadic}. Thus we may use the
Hermitian imaginary part of $V$ between $Jz$ and
$z$, and both vectors have the same $h$.
At odd primes the two local compressions for
$V,V^{-1}$ coincide by Bruhat and have norm at most
one. At two both vectors are fixed by the even
upper unipotents, with diagonal character $\eta$
of conductor eight. For this type replace the local
$V$ in the compression by
\[
             \mathop{\rm avg}_{u\equiv1\bmod4}
                            \eta(u)L(-2u),
\]
using the lower unipotents of Lemma~\ref{li:projection}.
Indeed in the triangular factorization there
one can use every even upper parameter $b$ with
$1-2b=u^{-1}$. On lower unipotent characters the
average vanishes except at conductor sixteen,
by translation of $u$ by four and eight. Its
nonzero eigenvalues are primitive eighth roots.
Thus its Hermitian imaginary part has norm at most
$1/\sqrt2$ and vanishes on the level-eight
invariants. This proves
$|v^t B^*v|\le(1-h)/\sqrt2$.
The two zeros follow from \cite[Lemma~7.1]{R7}.
\end{proof}

\begin{lemma}\label{lem:quarticpairparity}
Suppose $l=1$, $F=6(2+\sqrt2)$ and $g=8$.
Then $A_{11},B_{11},B^*_{11}$ are respectively
$u,v,w$ times $\sqrt2/6$, where $u,v,w$ are
integers and $v\equiv w\bmod2$.
\end{lemma}
\begin{proof}
Let $\psi$ denote the signed character at $F$,
with induction label $Y$. Its values lie in
$\Z[\sqrt2]$ by the multiplicity one assumption.
Write $a=\psi(\operatorname{For}Y)$ for the
evaluation on the forgotten class. Choose a lift of
each simple $X$ and take the integral signed classes
of the second rotation traces for insertions $Y,JY$,
respectively, dividing the latter traces by
$\mathrm i$. Write $b,c$ for their evaluations at
$\psi$. The three entries in question are the
differences of $a/F,b/F,c/F$ with their quadratic
conjugates, by symmetry and \cite[(2.5)]{R7}.
For the rotation entries the opposite lifts give
equal summands, as in Section~\ref{sec:quarticsignedsame}.

In the signed order let $D=\sum_X\psi(X)X$ on
the chosen basis, so $D^2=F D$ by character
orthogonality. For each $X$ the sum of the two
integer traces modulo two is the sum of the two
multiplicities in $X^2$ upstairs, since after the
indicated division the rotations have eigenvalues
$\pm1$. This is the signed pairing of $X^2$ with
the forgotten $Y$ modulo two. Multiply by
$\psi(X)^2$ and sum, using commutativity to obtain
\[
                   (b+c)^2\equiv F a\equiv0\pmod2 .
\]
Here $\psi$ is real and $Y$ is self-dual.
For $r+s\sqrt2$ the difference of its quotient
by $F$ with the conjugate quotient is
$(2s-r)\sqrt2/6$. The result follows.
\end{proof}
\section{A large quadratic dimension with bounded supplementary pairs}
\label{sec:quarticbounded}
We continue in the setting of
Theorem~\ref{thm:quarticlowerdegree}, with either order
of $s,t$. Write $q_0=q_j=x/2$, $q_i=q_{i+j}=(t-x)/2$
and use primes for quadratic conjugation. Put
\[
 (a,A,B,C)=(\alpha_0,\alpha_j,\alpha_i,\alpha_{i+j}),
 \quad P=\alpha j(\alpha),\quad
 H=xP+(t-x)P',\quad J=p_0+p_j.
\]
In particular $H$ here is the contribution of the dimension
orbit to $\tau(X_0X_j)$.

\begin{theorem}\label{thm:quarticbounded}
If all four signed supplementary lengths are below $10^5$,
then all four are rational.
\end{theorem}

\begin{proof}[First part of the proof]
Suppose at least one pair is quadratic. The calculation starts with lengths and
indicator sums in \rankfile{checks/quarticbounded.py}{\nolinkurl{checks/quarticbounded.py}}.
The products and the projections at the trivial
character are computed in
\rankfile{checks/quarticboundedbeta.py}{\nolinkurl{checks/quarticboundedbeta.py}}.
Run \rankfile{checks/quarticboundedunits.py}{\nolinkurl{checks/quarticboundedunits.py}} to
include both steps before the calculation with units.
All square root bounds in the reduction are rounded
outwards on the $10^{-9}$ grid. Indicator norm costs
may be rounded down on the same grid.

\paragraph{Conductor and scale lists.}
For each pair $F=m W_f>F'=m W_f'$ of conductor $g$ put
\[
 W_f=(X_f+Y_f\sqrt g)/2,\qquad
 a_f=u_f/m,\qquad
 \delta_f=1/F'-1/F=a_f\sqrt{V_f/(V_f+4)} .
\]
Thus $a_f$ is the mass of the pair. Take two rational
positions, if present, as the other pair, using the same
definition of mass. Put $b_f=\sum c_i/f_i$ on each pair,
averaging if repeated. We use
\[
\begin{array}{c|cc|cc}
 d& t_{\min}&t_{\max}&\min a_f&\min(2a_f+b_f)\\\hline
 5&.275&.448&.040&.295\\
 8&.291&.570&.085&.370\\
 12&.421&.527&.150&.630
\end{array}
\]
with the last column needed only for quadratic pairs.
Indeed use \eqref{eq:qrtwopair} with $e(x)<.00026$,
$tZ\ge t-10^{-8}$, and $Q\ge|2t-1|$. Also
\[
  Q\ge2S_0-1\ge (2t-1)^2+2(1-t-2a_f)^2
\]
with $S_0$ as in Section~\ref{sec:quarticsignedmixed}.
At each proposed minimum of $a_f$ the last expression
plus $t$ exceeds $2/\sqrt d+.00026$ throughout the
interval, by completing the square. Use the lower bound
$L$ at the end of Theorem~\ref{thm:quarticlowerdegree}
for the last column with
$Q+2t-1\le2/\sqrt d+.00026+t_{\max}-1$.

We need only $g\le2000$. Indeed $V_f(V_f+4)\ge g$,
so otherwise $\delta_f>.95a_f$, contradicting
$2g\delta_f^2\le(g,4)$ by the Fourier estimates in
Theorem~\ref{thm:qsignedequalnorm}. In fact if both
pairs have the same $g$, putting $v=\min V_f$ gives
\[
 .43<1-t\le\sqrt{(g,4)(v+4)/(gv)}
\]
by Cauchy--Schwarz. Thus $g=5,8,12,24$, using $v\ge5$
at $g\ge40$ and the least positive unit ray below $40$.
For all the pairs use also
\[
 b_f\le \min\left(\sqrt{(g,4)/(2g)},\sqrt{2/g}-\delta_f\right)
                       +\sqrt{16(a_f-\delta_f)} .
\]
Indeed take the two differences for $c_i/f_i$ and
$(1+c_i)/f_i$ and use $2|c_F/F|\le2\sqrt{8/F}$.
These estimates also hold for averages.

Enumerate the primitive rays up to $V_f+2\le10^5+1$,
since $F'>1$, and take the scales in the given
mass and length ranges, with rational lengths
at least four by Lemma~\ref{lem:quarticsignedthree}. Use $t=1-\sum a_f$ and
the actual $S_0$, retaining all the terms of
conductor $g$ in the squared norm for the reciprocal
column, including $(t-10^{-8})^2$ at $d$.
For four distinct lengths use the square test
of Section~\ref{sec:quarticsignedmixed}, i.e.
\[
    e\prod_{\rm pairs\ quadratic}(g v_f)
                 \prod_{\rm rational} f_i\quad\hbox{is a square}.
\]
Here $e=1$ for biquadratic fields and $e=d$ for
cyclic fields, the latter allowed only if $g=d$
throughout and $d\ne12$. With rational lengths
$u_1<u_2$ this specifies the square class of $u_2$.
If two supplementary conductors are different and
both differ from $d$, these are the two other
conductors of a biquadratic field.

\paragraph{Unit moments.}
Write $u=X/n$, so $t=2u/h$, and put
\[
 M=\operatorname{lcm}(m,f_{\rm rat}),\quad T=Mt,\quad
 M_*=\operatorname{lcm}(m v_f/(v_f,n),f_{\rm rat}),\quad
 T_*=M_*t ,
\]
using all supplementary scales and rational lengths.
Here $M\mid M_*\mid h$ by the divisibilities in
Theorem~\ref{thm:quarticlowerdegree}, since $v_f$
is squarefree. Both $T,T_*$ are integers. Put
$\lambda=\varepsilon_d^k$, $k>0$, where
$\varepsilon_d$ is the least totally positive unit
above one, of trace $3,6,4$ for $d=5,8,12$.
For even $k$ we have $n=1$, for odd $k$ we have
$n=5,2,6$ respectively. We use
\[
 L=T_*/(T_*,2)\mid u,\qquad
 1+\lambda=uW,\qquad L^2\mid V+4=nu^2 .
\]
For integral signed classes $Y$ write $D(Y)$ for
the dimension contribution to $\tau(Y)$ and $D_f(Y)$
for the contribution of a supplementary pair. Then
\begin{equation}\label{eq:quarticboundedmom}
 {\bf1}_{g=d}V^rD(Y)+
       \sum_{f\ {\rm at}\ g} V_f^r D_f(Y)\in\Z\qquad(r\ge1).
\end{equation}
Indeed multiply $Y$ by
$(U_i-1)(1-U_l^{-1})(U_i+U_i^{-1}-2)^{r-1}$
with the two moving indices at $g$ as in
\eqref{eq:qrtwomoments}. We take the first two
moments for $1,z,X_0,X_0X_j$ and also the third
for $1$ at $d$. For $g=d$ the first congruence
specifies $V$ modulo the denominator of $D(Y)$
and we combine the congruences.

For the resulting conditions on $\lambda$, take
its powers modulo the required prime powers up to
a full period. Intersect the resulting progressions
for $k$ by the Chinese remainder theorem. As a preliminary
test for odd primes we may compute just the $2$-part
of the order at $p$ from the trace. Raise to the odd
part of $p^2-1$ and square until the trace is two.
The number of squarings is the exponent of two in
the order, since the unipotent part has odd order.
Thus the exponent for $\lambda$ is the one for
$\varepsilon_d$ diminished by $v_2(k)$ with minimum
zero. It must be one at every odd divisor of $L$.

\paragraph{Group sums.}
Group the occurrences of each pair together, likewise
those of each rational length. Let $r$ count the
positions of a group and $a_*,b_*,w_*$ be respectively
its sums of $1/f_i,c_i/f_i,\beta_i/f_i$. On the $l=r/2$
copies of $F$ use
\[
 \frac1{W_f}\sum_{f_i=F}c_i=\tfrac12(B_0+B_1/\sqrt g),
 \qquad
 \frac1{W_f}\sum_{f_i=F}\beta_i=\tfrac12(C_0+C_1/\sqrt g).
\]
The coordinates are integers by the inverse different,
since the sums are quadratic integers and
$v_f\mid g$ is squarefree. Then $b_*=B_0/m$,
$w_*=C_0/m$. Recover the two sums, requiring integrality,
the second totally positive of norm at least $l^2$
by Cauchy--Schwarz, the first with square congruent
to $lF$ modulo two. For odd $m v_f$ take $B_0=l u_f$,
and if also $g=8$ take $B_1=-lgY_f/v_f$.
Indeed $c_i/f_i$ is the inverse Frobenius translate
of $1/f_i$ at two, fixing the dyadic part, by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.
For rational $f$ use the sums in
Section~\ref{sec:quarticsignedsame}. Impose the norm
bound eight on the indicator, averaging on copies
and using $Q^2/t$ on the dimension orbit. Here
\[
       s=1-\sum w_*,\quad Q=1-\sum b_* .
\]
Since $j$ fixes $E$, we require also
\[
 \sum_{g\ne d}\frac{V_fB_0+u_fY_f B_1}{2m}\in\Z,
 \qquad
 \sum_{g\ne d}\frac{V_fC_0+u_fY_f C_1}{2m}\in\Z_{\ge0},
\]
over quadratic groups. These are $\tau((U_j-1)z)$
and $\tau(X_j)-1$.

Use the seven constant forms \eqref{eq:qsignedseven}
with group sizes $r$, and first columns
\[
 (t,(2a_*)),\qquad (Q,(2b_*)),\qquad (s,(2w_*)).
\]
All group sums are Galois invariant, so the same
proof and first-column tests apply, including
$16w_*^2+(r-4w_*)^2\le4r$ and likewise for $b_*$.
In completing the matrices take off-diagonal
denominators dividing the gcd of the two scales
(the length for a rational group). In fact the
target character sum on each length divided by $W_f$
takes values in the inverse different, as above.
This argument works for both the forgotten classes
and the second rotations. Use no extra equalities
at odd scales. For quick preliminary bounds one can
also use, with $H_\pm=Q\pm(2t-1)$,
\begin{align*}
  (4(2a_*+b_*)-r(2-H_+))^2&\le2r(4-r)H_+(2-H_+),\\
  (4(2a_*-b_*)-r H_-)^2&\le2r(4-r)H_-(2-H_-).
\end{align*}
Indeed subtract the mean over the four supplementary
labels in the first column of $D_0+V_0\pm2A_0$ and
use the bounds $0,4D_0$ and Cauchy--Schwarz.

For all nonconstant modes use the Fourier estimates
of Theorem~\ref{thm:qsignedequalnorm} and the ordinary
projection of Theorem~\ref{thm:quarticlowerdegree}.
The group components in the three columns at $g$ are
\[
         \frac{\sqrt{2/l}}{m\sqrt g}
             \big(-lgY_f/v_f,\ B_1,\ C_1\big).
\]
Use the first two in place of the corresponding
components of $R,W$ in those estimates, retaining
also the third in the ordinary projection
$g(|\widehat p_g|^2+\sum 2 C_1^2/(lgm^2))\le(g,2)$.
At $d$ take $\widehat q_d,\widehat y_d$ as
$-t,-Q$ with errors $10^{-8},.00026$ respectively,
using $.00026$ for the combined error as well.
Use Proposition~\ref{li:constant} on $s,t,Q$.

\paragraph{The product on the fixed pair.}
We have
\begin{equation}\label{eq:quarticboundedposition}
 0<H\le\frac{s^2-J^2}{t-x},\qquad
 W_0^2\ge(s-J)^2-Ht,\quad W_0=|p_i-p_{i+j}|.
\end{equation}
Indeed $x aA\le2J\min(B,C)$ and
$(t-x)(B+C)=2(s-J)$. Use $\widehat p_d=2J-s$.
If another supplementary conductor occurs then
$K$ is biquadratic. With upper bounds $v\le w$
on the moduli of the other two coefficients of $p$,
we have
\[
 J\le(v+w)/2+2\cdot10^{-9},\qquad
 W_0\le\min(J+v,w-J+2\cdot10^{-9},(v+w)/2),
\]
since the two moduli are those of
$J-2p_0\pm W_0$, and $2p_0<x$. It suffices to
insert upper or lower bounds for $J$ here and in
\eqref{eq:quarticboundedposition}. For example, a bound
$|\widehat p_d|\le h$ gives the interval
$[(s-h)/2,(s+h)/2]$ for $J$. Round the left endpoint
down and the right endpoint up, since $J$ itself need
not be on the grid.

Determine $H$ modulo one by $\tau(X_0X_j)$.
For a single quadratic pair the supplementary term
multiplied by $m$ is
\[
  \begin{cases}
    \Tr(\beta)C_0-u_f N(\beta)&g=d,\\
    u_f N(\beta)&g\ne d .
  \end{cases}
\]
For a repeated pair at $d$ allow any integer modulo $m$.
For a repeated pair elsewhere take $u_f e$,
$2\le e\le N(\sum_{f_i=F}\beta_i)$, $e$ integral.
Indeed $e=\sum_{f_i=F}\beta_i j(\beta_i)$ is fixed
by $j$ and the stabilizer of $F$. For a repeated
rational length use all positive integral products
of the two evaluations compatible with their sum.
Use twice the product if $j$ exchanges them and
the sum of squares otherwise, testing the quadratic
discriminant as in Theorem~\ref{thm:quarticlowerdegree}.

The counts are as follows. The first column counts
length lists after the preliminary unit tests.
The second counts choices through the indicator tests.
The third includes the $\beta$ sums and $H$, with
the exponent progressions for $k$, before completing
the constant matrices.
\[
\begin{array}{c|rrr}
 d&\text{lengths}&\text{indicators}&\text{products}\\\hline
 5&1725&270&190841\\
 8&7337&139&527\\
 12&163&16&41
\end{array}
\]
\end{proof}
\subsection{The unit exponents}
\label{sec:quarticboundedunits}
\begin{proof}[Continuation of the proof of Theorem~\ref{thm:quarticbounded}]
Write
\[
   \rho=\sqrt{N_K(\alpha)}=\sqrt{N(P)},\quad
   P/P'=\varepsilon_d^{2z},\quad w=2z-k,\quad
   L_v=\varepsilon_d^{v/2}+\varepsilon_d^{-v/2}.
\]
Here $2z$ is integral, since $P$ is a $d$-number.
Putting $r=\varepsilon_d^w$ gives
\begin{equation}\label{eq:quarticboundedunits}
 \rho=\frac Ht\frac{L_k}{L_w},\qquad
 xP=\frac{Hr}{1+r},\qquad
              r<\frac{2J}{s-J+W_0}.
\end{equation}
Indeed $a>xP/(2J)$ and
$a<\min(B,C)=(t-x)P'/(s-J+W_0)$.
At $d=8$ the denominator of $H/t$ is odd.
In fact $v_2(L_v)=1$ for even $v$ and $3/2$
for odd $v$, by expanding powers of $1+\sqrt2$.
Also $v_2(\rho)\ge0$.

Suppose some supplementary conductor differs from $d$.
The preceding lists then give the following
biquadratic fields, writing $d,b,c$ for the conductors.
We include the number of different values of
$R=s^2/(Ht)$ before and after the modular calculation below.
\[
\begin{array}{ccc|rr}
 d&b&c& R&\\\hline
 5&8&40&6557&6\\
 5&12&60&61&0\\
 5&24&120&2&0\\
 8&5&40&70&4\\
 8&12&24&38&4\\
 12&8&24&19&2
\end{array}
\]
The three quadratic products $aA,AB,AC$ have the
same norm $\rho^2$. For each conductor the square
class of this norm is one or that of the first
primitive ray, respectively
\[
\begin{array}{c|rrrrrrr}
        &5&8&12&24&40&60&120\\\hline
        &5&2&6&3&10&10&6 .
\end{array}
\]
Indeed the quotient by the conjugate is a power of
the least totally positive unit above one. Its parity
determines the square class. The three entries are
distinct on every row of fields. Thus $\rho$
is integral, $z$ is integral, and after ordering $B,C$
we have
\[
       aA=\rho\varepsilon_d^z,\quad
       AB=\rho\varepsilon_b^u,\quad
       AC=\rho\varepsilon_c^v,\qquad u,v\in\Z .
\]
The squarefree part of $\rho$ is supported on primes
ramified in $K$, since the ideal of $\alpha$ is
Galois invariant.

\paragraph{An identity of traces.}
Take $Z,L,U,V$ to be the traces of the powers of
$\varepsilon_d,\varepsilon_d,\varepsilon_b,\varepsilon_c$
with exponents $z,l=k-z,u,v$ respectively, and
write $L^-,U^-,V^-$ for the corresponding differences
with the conjugates. We have
\[
  8R(Z+L)=(UV+4)L-U^- V^- L^-+4(U+V).
\]
This follows by squaring $2s=x(a+A)+(t-x)(B+C)$,
using the three products and
$(1+\lambda)(\varepsilon_d^z+\lambda\varepsilon_d^{-z})
=\lambda(Z+L)$.

Reduce this identity after clearing denominators
at successive small odd primes as in
\rankfile{checks/quarticboundedunits.py}{\nolinkurl{checks/quarticboundedunits.py}}.
Generate the full periods of each unit in the basis
$1,\sqrt d$ or its analogues. For the triple product of
differences take $\sqrt{dbc}$ positive integral.
Start with all four exponents $k,l,u,v$ modulo one,
lifting the previous classes to the least common
multiples with the new periods. Retain only classes
satisfying the identity and consistent with a progression
of $k$ for that value of $R$.
Finally complete the constant matrices as above and
use the $k$ progressions of the individual rows.
There are $79,84,5$ rows for $d=5,8,12$ respectively.
Discarding even denominators at eight, the following
necessary conditions suffice. Each modulus in the last
column applies to both indices.
\[
\begin{array}{c|c|l}
 (d,b,c)&H/t& (k,w)\\\hline
 (5,8,40)&1/9,8/9&(18,18)\bmod36\\
           &2/23,16/23&\pm(12,4)\bmod5040,\quad R<7\\
 (8,5,40)&1/5,4/5&k\ \text{odd},\quad w\equiv-k\bmod8\\
           &4/9,5/9,1&k,w\ \text{even}\\
 (8,12,24)&1/3&(2,2)\bmod4\\
           &8/17&(4,0),(4,\pm2)\bmod8\\
 (12,8,24)&1/2&(2,0),(2,2)\bmod4\\
           &2/7&(4,0),(4,\pm2)\bmod8
\end{array}
\]
When $H/t=1$ we have $(s,t,Q)=(3,2,1)/5$.
In all cases $k>10$, since $L_k=\sqrt n\,th/2$
and $h>10^5$.

\paragraph{Conductor five.}
Write $D_j=\varepsilon_5^j+\varepsilon_5^{-j}$ for
$j\ge0$. It is prime to five and $v_2(D_j)$ is one
for $3\mid j$ and zero otherwise, by the recurrence
of trace three. We first note that
\[
     m,n>0,\qquad v_2(m)=v_2(n),\qquad D_n/D_m
               \text{ a rational square}\quad\Longrightarrow\quad n=m .
\]
Otherwise take $j$ to be half the larger power of two
exactly dividing $n+m$ or $n-m$.
Then $j\ge2$ is a power of two and $D_j\equiv-1\bmod8$,
by doubling from $D_2=7$. Modulo $D_j$ we have
$\varepsilon_5^{2j}=-1$, so $D_n\equiv-D_m$.
Also $(D_j,D_m)=1$, since at any odd common prime
the order of $\varepsilon_5$ would have two different
$2$-parts. The Jacobi symbol of $-1$ gives a contradiction.

Put $n=k/2$, $m=|w|/2$ here.
For $H/t=1/9,8/9$, $D_n/D_m$ is a square,
by \eqref{eq:quarticboundedunits}, the ramification
support of $\rho$ and the valuations at two and five.
But $n=m$ would make $\rho=H/t$ nonintegral.

For $H/t=2/23,16/23$ we have $D_m$ odd,
$D_m\mid D_n$, and $D_n/D_m$ of square class $46$.
Here $v_2(m)=v_2(n)=1$ and $3\mid n$, $3\nmid m$.
Modulo $D_m$ both $\varepsilon_5^{2m}$ and
$\varepsilon_5^{2n}$ are $-1$. Thus so is
$\varepsilon_5^{2(m,n)}$ by B\'ezout, since both
reduced indices are odd. Consequently $m\mid n$.
Let $p$ be the largest prime of $N=n/m$ and
$p^a$ its exact power in $N$.

If $p>3$, factor $D_n/D_m$ at $D_{p^a m}$.
For odd $b$ the quotient $D_{bj}/D_j$ is an integer
congruent to $\pm b$ modulo $D_j$ by the trace
polynomial recurrence. The first factor
$D_{p^a m}/D_m$ therefore has no prime divisor below
$p$. Indeed an odd prime divisor other than $p$ cannot
divide $D_m$ by the same recurrence. The order of
$\varepsilon_5$ there divides $4p^a m$ but does
not divide $4m$, so the prime is
$\pm1$ modulo $p$ (and five never divides).
This first factor is odd and coprime to the second,
as their gcd divides $N/p^a$. Also it is prime to $23$,
since the order modulo $23$ is $24$ and $3\nmid p^a m$.
It would be a square, contradicting the Jacobi test.

Thus $N=3^a$. The quotient $D_n/D_{3m}$ is odd
and coprime to $D_{3m}$, since $3\nmid D_{3m}$
by evenness of $m$. As $23\mid D_{3m}$ by the order
just given, this quotient must be a square.
Hence $n=3m$. The indicated congruences force
$w>0$, so $r\ge\varepsilon_5^4>46$. But $R<7$
gives $J<.93s$ by \eqref{eq:quarticboundedposition},
hence $r<27$.

\paragraph{Conductors eight and twelve.}
Write $T_j$ for the rational part of
$\varepsilon_d^j$, where $\varepsilon_d$ is respectively
$3+2\sqrt2$ or $2+\sqrt3$. The squarefree parts of
the $T_j$, $j\ge0$, are all different. Indeed these
are the fundamental positive solutions of the norm-one
Pell equations at radicands $2,3$, and for any
squarefree $b>1$ uniqueness of $T_j=bX^2$ follows
from Bennett--Walsh \cite[Theorem~1.2]{BennettWalsh}.
For $b=1$ use Cohn's theorem
\cite[Theorem~1.1]{BennettWalsh}, since neither
$T_1$ nor $T_2$ is a square.

For $d=8$ and odd $k$ write
$(1+\sqrt2)^j=X_j+Y_j\sqrt2$. Then
$L_k=2\sqrt2\,Y_k$ and similarly for $|w|$.
Thus $Y_k/Y_{|w|}$ has square class one or five.
Both integers are odd and congruent modulo eight
by $w\equiv-k\bmod8$, so the quotient is a square.
If their common squarefree part is $b$, use
$X^2+1=2b^2Y^4$. For $b>1$ there is at most one
positive solution by Chen--Voutier
\cite[Theorem~D]{ChenVoutier}. For $b=1$ the two
solutions correspond to $j=1,7$ by Ljunggren's
theorem, recalled in \cite[\S1]{ChenVoutier}.
Since $k>10$, the case $b=1$ is impossible.
Hence $k=|w|$, contradicting integrality of $\rho$.

In the remaining cases put $m=k/2$, $n=|w|/2$,
so $\rho=(H/t)T_m/T_n$.
For $(8,5,40)$ the $T_j$ are odd and prime to
five by the recurrence, hence $T_m/T_n$ is a square.
This forces $m=n$ and $H/t=1$. Now $J>.202$
by \eqref{eq:qrtwopair}. If $w=-k$ we have $P=1$,
giving $s-J\ge t-x$, impossible. If $w=k$ we have
$r=\lambda$ whereas \eqref{eq:quarticboundedposition}
gives $J<.448$, hence $r<6$.

For $(8,12,24)$ with $H/t=1/3$ both indices are
odd, so $T_m,T_n\equiv3\bmod8$. Again the quotient
is a square as its square class is one or three.
For $(12,8,24)$ with $H/t=1/2$ and both indices odd,
the $T_j$ are prime to three and have valuation
one at two for odd $j$. This gives the same
contradiction in both cases.

Finally, if the indices have different $2$-parts
(including $n=0$), the terms have no common odd prime
by the unit order argument. At $H/t=1/2$ we thus have
$T_n=1$, since $n$ is even. This forces $T_m$ of
square class two, already used at $m=1$.
At $H/t=8/17$ or $2/7$ the index $m$ is even, so
$T_m$ is prime to six, by the recurrence. As
$T_n$ is a power of two by integrality, $T_m$
has square class one or that of the denominator,
already used at indices zero and two respectively.
This excludes every field in the table.
\end{proof}
\subsection{All supplementary pairs fixed by the involution}
\label{sec:quarticboundedsame}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quarticbounded}]
When all supplementary pairs have conductor $d$, the
constant matrices leave $33$ rows at eight, three
at twelve and none at five. Discard even denominators
of $H/t$ at eight as before. Write
\[
   U=2+\sqrt2,\qquad \varepsilon=3+2\sqrt2 .
\]
Each quadratic pair occurs at $mU$ for $d=8$,
or at $m(3+\sqrt3)$ for $d=12$.
The possibilities, omitting the conjugate lengths
and their conjugate evaluations, are as follows.
For the rational positions we give the sum of
the $\beta$'s.
\[
\begin{array}{cc|c|c|c|c}
 d&m&\text{rational}&(s,t,H)&\beta\text{ at the larger length}
       &\sum_{\rm rat}\beta\\\hline
 12&4&-& (2,2,1)/4&1,2+\sqrt3&-\\
 8&7&-& (3,3,1)/7,\ (3,3,2)/7&1,U,\varepsilon&-\\
 8&8&4,8&(3,3,1)/8&U&2\\
 8&8&10,10&(9,11,5)/20&1,\varepsilon&3\\
 8&8&10,10&(9,11,6)/20&U&3\\
 8&8&10,10&(11,11,6)/20&U&2\\
 8&6&8,8&(5,5,1)/12&U,\varepsilon&2
\end{array}
\]
On either of the first two rows take two members
with repetition from the indicated set. To check
the splitting, the sum $S$ of the two evaluations
at the larger length is
$2+j(1+\sqrt3)$, $0\le j\le2$, or
$2+j(1+\sqrt2)$, $0\le j\le4$, respectively.
For $v$ their product use
$0<4v\le S^2$ at both places.
The norm of $S^2-4v$ is a square or $d/4$ times
a square, since its square root belongs to $K$.
Indeed the product of that root with its translate
under $i$ is fixed by $j$ and its square is rational.
Writing $v=u+w\sqrt{d/4}$ gives
$1\le u\le\Tr(S^2)/8$ and $|w|<u$.
The products in order of $j$ are
\[
\begin{array}{c|ccccc}
 12&1&2+\sqrt3&(2+\sqrt3)^2\\
 8&1&U&\varepsilon\text{ or }U^2&U\varepsilon&\varepsilon^2.
\end{array}
\]
This gives the table. The sum three on the two tens
means $(1,2)$ or $(3\pm\sqrt5)/2$. The latter would
give a biquadratic field, and the square test of
Proposition~\ref{li:conductor} fails by the extra discriminant
five. Thus all evaluations are fixed by $j$.

\paragraph{Small congruences.}
Write $\Pi=X_0X_j$, $Z=\Tr(P)$ and $N=N(P)$,
using the quadratic trace and norm. For an index $i$
outside $\{0,j\}$ the unit coefficients of
$\Pi,(U_i-1)\Pi,\Pi^2,\Pi X_i X_{i+j}$ give respectively
\begin{align*}
 &H+\sum\beta_l^2/f_l,\quad
 tZ-2H+\sum\beta_l^2(1/i(f_l)-1/f_l),\\
 &HZ-tN+\sum\beta_l^4/f_l,\quad
 tN+\sum\beta_l^2 i(\beta_l)^2/f_l
                                  \qquad\text{in }\Z .
\end{align*}
The first condition excludes the first and fifth rows.
On the second row the first three give
\[
\begin{array}{c|c|cc}
 (\beta_1,\beta_2)&7H&Z\bmod7&N\bmod7\\\hline
 (1,U)&1&0&0\\
 (1,\varepsilon)&2&4&4\\
 (\varepsilon,\varepsilon)&1&6&1 .
\end{array}
\]
The fourth gives residues $3/7,2/7$ in the first
two cases. In the last case $Q=1/7$ and the indicator
column has zero difference on the repeated pair.
In Lemma~\ref{lem:quarticpairsource} we have
\[
  8(A_{01}+B_{01})^2=8C_1^2=64/49,\qquad
  |A_{00}+B_{00}|\ge4/7-.00026 ,
\]
contrary to \eqref{eq:quarticpairsource}.

On the third and fourth rows the second and third
congruences give $(Z,N)\equiv(6,3)\bmod8$ and
$(10,19)\bmod20$ respectively.
The fourth expression is then $1/2$ and $2/5$
modulo one, respectively.

\paragraph{The last two scales.}
Write $\eta=1+\sqrt2$ and
$\mathcal L(Y)=xY+(t-x)Y'$ in the quadratic field.
Put $F=\alpha+j(\alpha)$. Thus $\mathcal L(F)=2t$
on both remaining rows and
\[
  \tau(X_0^2)=(\mathcal L(F^2)-2H)/2+\sum\beta_l^2/f_l.
\]
Recall that $T/(T,2)$ divides $u=L_k/\sqrt n$,
$T=Mt$. On the sixth row $11\mid u$, forcing even $k$.
Indeed for odd $k$ the coefficient of $\sqrt2$ in
$\eta^k$ would vanish modulo eleven, contrary to
norm $-1$. Thus $F=2+c\sqrt2\,\eta^k$ with $c\in\Z$,
since $(F-2)/\eta^k$ is integral of trace zero.
Now $\tau(X_0^2)=(30+11c^2)/20$, impossible modulo four.

On the last row $5\mid u$, so $k$ is an odd multiple
of three. For even $k$ use $5\nmid T_{k/2}$ in the
notation of the preceding subsection. For odd $k$
use the recurrence for the coefficient of $\sqrt2$
in $\eta^k$ modulo five. Thus $k\ge15$, giving
$x<3\cdot10^{-12}$ and $e(x)<10^{-5}$.
We have $\mathcal L(\eta^k)=0$ and
$\mathcal L(\eta^{2k})=t$, whence
\[
      F=2+c\eta^k,\qquad 5P=1+b\eta^k,\qquad b,c\in\Z.
\]
Indeed division by $\eta^k$ now yields a rational
integer on the kernel of $\mathcal L$.

If $\beta=U$, the congruences give
$Z\equiv6,\ N\equiv1\bmod12$ and
$\tau(X_0^2)=(40+5c^2)/24$, so $4\mid c$.
Write $P=\rho\varepsilon^z$ with $\rho$ integral
prime to six, since the norm is a square.
Here $z$ is odd as $3\mid Z$. The coefficient of
$\sqrt2$ in $P$ is two modulo four.
Since both coefficients in $\eta^k$ are odd,
$b\equiv2$ and $P\equiv3+2\sqrt2\bmod4$.
It follows that
\[
       F^2/4-P\equiv 2+2\sqrt2\bmod4 .
\]
Its norm is twelve modulo sixteen, whereas it
must be a square or twice a square as for
$S^2-4v$ above.

\paragraph{The remaining indicator difference.}
We are left with $\beta=\varepsilon$, $Q=1/6$.
In Lemmas~\ref{lem:quarticpairsource}
and~\ref{lem:quarticpairparity} use
\[
 A_{00}=-5/12+2x,\quad |B_{00}+1/6|<10^{-5},\quad
 A_{01}=-1/3,\quad B_{01}=0,\quad C_1=1/3.
\]
Indeed the indicator difference is zero in the
computed row. Put
\[
  u=\sqrt8 C_0,\qquad
  (A_{11},B_{11},B^*_{11})=(l,m,n)\sqrt2/6 .
\]
The last diagonal gives $|l|+\max(|m|,|n|)\le1$,
and $m\equiv n\bmod2$. The determinant for $A+B$
requires
\[
 (10+6(l+m))\left(2-\sqrt8(7/12-10^{-5})-u^2\right)
                                      \ge8(1+u)^2 .
\]
Hence $l+m=1$ and $-.4393<u<-.22$ by completing
the square. If $l=1$ use $-A+B$ to obtain
\[
 4\left(2+\sqrt8(1/4+10^{-5})-u^2\right)
                                       \ge8(1-u)^2 ,
\]
which fails already at $u=-.22$.
Otherwise $m=1$ and $n=\pm1$. Using $A-n B^*$
gives
\[
 4\left(2-\sqrt8(5/12-10^{-8})-u^2\right)
                                       \ge8(1+u)^2 ,
\]
which fails already at $u=-.4393$. Both differences
are monotone on the respective intervals.
This completes the proof.
\end{proof}
\section{One large quadratic pair}
\label{sec:quarticfar}

\begin{theorem}\label{thm:quarticfar}
Suppose $N_K(D)$ is even, $E$ has degree at most
two, and no signed complementary codegree has degree
four. Exactly one signed complementary codegree
is at least $10^5$. It has degree two, with conductor
$g\le105$ different from the conductor $d$ of $E$.
The field $K$ is biquadratic.
If the other two positions outside this pair form
a quadratic pair, both their lengths are below $300$.
\end{theorem}
\begin{proof}
By Theorems~\ref{thm:qsignedfinish},
\ref{thm:quarticlowerdegree} and~\ref{thm:quarticbounded},
$E$ is quadratic, there is a quadratic pair, and some
signed length is at least $10^5$. Use the notation
and the mass bounds of Section~\ref{sec:quarticbounded}.
The bounds on the masses and on $t$ used there
do not depend on the upper cutoff on the lengths.

\paragraph{Excluding a large rational length.}
Suppose a rational length $N\ge10^5$ occurs. Write
$r$ for the other rational length. Since the two
have combined mass at least $.04$, we have
$4\le r\le25$. In particular $N$ is a singleton.
Put $T=t+Q$, $H_+=Q+2t-1$.
Use the constant projection bound of
Section~\ref{sec:quarticbounded} on this singleton.
Since $|c_N/N|\le\sqrt{8/N}$, we have
\[
       2-H_+-\sqrt{6H_+(2-H_+)}
           \le4(2/N+\sqrt{8/N})<.036 .
\]
This forces $H_+>.275$. For $d=8,12$ we would have
$T<.7074$, so $t>.5676$, whereas
\[
       T\ge t+2t^2+\tfrac83(1-t-10^{-5})^2-1>.7074 .
\]
Here we used $Q\ge2S_0-1$ and Cauchy--Schwarz
on the three remaining positions.

Thus $d=5$, $T<.895$ and $.38<t<.448$.
Write $a,b$ for the sums of $1/f_i,c_i/f_i$ on
the quadratic pair, and $k=c_r$. We have $a>.30$.
The larger length of the pair is below $10^5$.
Otherwise $g\ne5$ and
$a+b\le.018+\sqrt{2/g}\le.518$
by the end of Theorem~\ref{thm:quarticlowerdegree}.
Subtracting $T,a+b,(1+c_N)/N$ from two gives
\[
                     (1+k)/r>.578 .
\]
This fails for $4\le r\le25$, $k\equiv r\bmod2$,
$k=1$ for odd $r$ and $16k^2+(r-4k)^2\le4r^2$.

For completeness the remaining calculation is in
\rankfile{checks/quarticfar.py}{\nolinkurl{checks/quarticfar.py}}. Here $g<100$,
since for $g\ge100$ we have $V_f\ge5$ by
$V_f(V_f+4)\ge g$, giving $2g\delta_f^2>4$.
Use the quadratic pair list of
Section~\ref{sec:quarticbounded} with $d=5$ and
the single pair test at $g\ne5$. Intersect
\[
 t_0-10^{-5}\le t\le t_0,\qquad t_0=1-a-1/r
\]
with the above bounds. For $g=5$ use the lower
endpoint $t_1=t_0-10^{-5}$ in
$(t_1-10^{-8})^2+2\delta_f^2\le1/5$.
This gives $144$ choices. Take $k$ as above and
the pair indicator coordinates $(B_0,B_1)$ of that
section, so $b=B_0/m$. Put $Q_0=1-b-k/r$. Require
\[
 \min(Q_0+.009,.448,.895-t_1)
 \ge\max\big(Q_0-.009,1.275-2t_0,
                    2(t_1^2+2a^2+4/r^2)-1\big).
\]
There are $1713$ choices. Projection of the constant
indicator column and of the first column of
$D_0+2A_0+V_0$, respectively, gives
\[
 (Q_0-.009)_+^2+2b^2+4k^2/r^2\le1,\qquad
 2(2a+b)^2+4(2+k)^2/r^2\le4-.275^2 .
\]
Indeed the first diagonal of the last matrix is
$2+H_+$ and the matrix lies between zero and $4D_0$.
This leaves $508$ choices. The estimates on the two
signed sums and differences at $g$ give
\[
               (gY_f/v_f+|B_1|)^2\le2m^2 .
\]
The two remaining rows are
\[
\begin{array}{c|rrrrrr}
 g&m&V_f&r&k&B_0&B_1\\\hline
 8&20&196&16&6&4&0\\
 8&68&1152&14&6&8&0
\end{array}
\]
and neither has $2m\mid V_fB_0+u_fY_f B_1$,
contrary to $\tau((U_j-1)z)\in\Z$.

\paragraph{Two quadratic pairs.}
We now have a quadratic pair with largest member
at least $10^5$. Thus $g\ne d$ and $g\le105$
by Theorem~\ref{thm:quarticlowerdegree}, giving the
biquadratic assertion. The smaller member is below
$300$ by the mass bound. Suppose the other pair
has largest member at least $300$ and conductor $g'$.
For each pair replace its sum of $(1+c_i)/f_i$ by
the corresponding difference, omitting twice the
contribution of the larger length. The two errors are
bounded by $.018$ and $.334$, respectively, since
$2/300+2\sqrt{8/300}<.334$.
In case of repetition use the average indicator on
the two copies. The same estimate holds by projection.

Using also the dimension column at $d$ costs at most
$.00026$ in replacing $T$ by its signed mode.
Consequently the sum of the resulting three terms
is greater than $1.647$. The projections of
Theorem~\ref{thm:qsignedequalnorm} bound it above by
\[
 \begin{cases}
 2/\sqrt d+2/\sqrt g &g'=g,\\
 \sqrt{6/d}+\sqrt{2/g} &g'=d,\\
 2/\sqrt d+\sqrt{2/g}+\sqrt{2/g'} &g'\notin\{d,g\}.
 \end{cases}
\]
In a common mode combine the terms by Cauchy--Schwarz,
using weight two for each pair in the squared norm.
All three bounds are below $1.62$. In the last case
the three conductors are distinct. If one is five,
one of the other two is divisible by five and hence
at least forty. Otherwise use $8,12,13$ in increasing
order. This proves the theorem.
\end{proof}
\section{The dyadic Gram matrices at conductor 60}
\label{sec:oct60gram}

\begin{proposition}\label{prop:oct60gram}
For $K=\Q(\zeta_{60})^+$ one must have $v_2(D)=5$ or $6$.
\end{proposition}

By Proposition~\ref{prop:oct60half} we need to exclude
$h=12$, when $8\mathcal O\subset A_2$. The check uses
\rankfile{checks/oct60gram.py}{\nolinkurl{checks/oct60gram.py}},
\rankfile{checks/oct60gram.cc}{\nolinkurl{checks/oct60gram.cc}} and
\rankfile{checks/oct60gram.txt}{\nolinkurl{checks/oct60gram.txt}}.
We record the Gram formulas also for the other layers.

\subsection{Projections of three rotations}

Use Sections~\ref{sec:oct60low} and~\ref{sec:oct60half}.
Take a unit Fourier vector $e$ on induction. Let $P_\omega$
project to $T_2=\omega$ and write $P=P_1$. Denote the
masses on $E_2,E_3-E_2,E_4-E_3$ by $u,b,l$, respectively,
and write $\delta$ for the sign at $\tau$. Thus, for the
even and odd modes, respectively,
\[
\begin{array}{c|ccc}
 &u&b&\text{lower bounds}\\\hline
 15,5 &2t-v&u-N&t\ge\max(r,-2r,v)\\
 12,20,60 &u&u+N&u\ge2|s|,\quad b\ge |w|
\end{array}
\]
Here $N+\mathrm i M$ is the expectation of $R_4$.
Also $b\ge0$, $u+b+l\le1$ and $l\ge|M|$.

Write $C=S_2$, $V=V_2$, $B=T_2^{1/2}V$ and take
the square root equal to $1,\mathrm i$ at $1,-1$
respectively. Put
\[
     J=P(R_4+\delta R_{-4})/2,\qquad
     L=P(R_4-\delta R_{-4})/(2\mathrm i)
\]
on this mode. These give the two coefficients over the
odd field in Section~\ref{sec:oct60half}, now on all of
$P$, using dyadic conjugation on the entries and on
the argument $a$ of $w(a)$. For $PCe,PBe,Je,Le$ the
two Gram matrices are
\[
 \begin{pmatrix}
 (t+r)/2&r&r&0\\
 r&u&v&0\\
 r&v&u+b&0\\
 0&0&0&l
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 u/4&0&0&s\\
 0&b&0&-w\\
 0&0&l&0\\
 s&-w&0&u+b
 \end{pmatrix}.
\]
On the other phases we list the squared norms of
$P_\omega Ce,P_\omega Be$ and their inner product.
For $\mathrm i^a$, $a=\pm1$, the last entry vanishes.
\[
\begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{15,5}&\multicolumn{3}{c}{12,20,60}\\
 \omega&C&B&C,B&C&B&C,B\\\hline
 -1&(t-r)/2&b&0&u/4&u&-s\\
 \mathrm i^a&(t-v)/2&(l-aM)/2&0&
              u/4-as/2&(l-aM)/2&0
\end{array}
\]
For $C$ at $\zeta_8^j$, $j$ odd, the norms squared are
$b/4$ and $(b-\chi_4(j)w)/4$, where $\chi_4$ is the
nontrivial character modulo four. At the two phases
$\zeta_{16}^j,\zeta_{16}^{j+4}$ together, $j=1,3$,
they sum to $(l+\chi_4(j)\delta M)/4$.

To verify the tables use the lower unipotents of
Lemma~\ref{li:shell}. Write $\mu(\omega)=\|P_\omega Ce\|^2$.
Then
\[
     \langle e,R_m e\rangle=\delta\sum_\omega\omega^m\mu(\omega).
\]
For $j\ge2$, and also for $j=1$ if $\delta=1$,
the mass at orders dividing $2^j$ is $\|E_j e\|^2$
by \eqref{li:levels}.
The expectation at $m=1$ is that of $C$ by Bruhat.
Averaging odd multiples of $m=1,2,4$ congruent to $m$
modulo $4m$ preserves the expectation, by upper
invariance and the diagonal type of conductor dividing
four. Equivalently use $P R_{m/(1-mx)}P$ with $4\mid mx$.
This gives the stated norms for $C$, since
multiplying exponents by odd squares preserves $\mu$.
For example at order sixteen, the two sums for $j=1,3$
are half the corresponding totals modulo four.

For $V$ move $T_2^j$ past the lower unipotent at $-2$.
Its expectation on $Ve$ is
\[
       \chi(1-2j)\sum_\omega
                    \omega^{4j/(1-2j)}\mu(\omega),
\]
where $\chi$ is the trivial character or $\chi_4$
according to $\delta$. Thus through order four on
$Ve$ only the levels through $E_4$ contribute, by
averaging $j$ modulo four. At an odd $j$ one uses
$j/(1-2j)\equiv-j\bmod4$. Likewise
$\langle Ce,T_2^j Ve\rangle=\chi(1-2j)\langle e,Ce\rangle$.
For $R_{\pm4}$ the upper invariant projection is
$P R_{\pm4}e=R_{\pm4}E_4e$. Indeed the change of the
lower parameter on moving an upper unipotent past
it averages over $16\Z_2$ and the diagonal is one
modulo four. On $E_3$ the two operators agree and on
$E_4-E_3$ they are opposite. The mixed entries now
follow from $C^{-1}R_m=T_2^m C$ and
$V^{-1}R_m=D_2(-1)R_{m-2}$.
Distinct modes are orthogonal throughout, by the odd
diagonals.

\subsection{The integral Gram tests}

The second parity used in Section~\ref{sec:oct60base}
applies on every phase with the factor $T_2^{1/2}$,
since this is precisely the rescaling of the rotation
at two. Put $Q(a)=\kappa a^2$. For an order basis,
take on $P$ the four columns
\[
 C(a),\quad
 \frac{B(a)-C(Q(a))}{2},\quad
 \frac{2J(a)-C(Q^2(a))-B(Q(a))}{4},\quad
 \frac{2L(a)-C(Q^2(a))+B(Q(a))}{4},
\]
where $C(a)=PCw(a)$ and similarly for the other
operators. These are integral at two by the parity
at two and four in Section~\ref{sec:oct60half}.
The same holds for their translates by all the odd
diagonals. Thus all mutual inner products are integral
at two. Use the first two columns also on $-1,\pm\mathrm i$,
and their first squared norm and mixed product on
the primitive eighth roots and the indicated pairs of
sixteenth roots. Indeed the product of the $C$- and
$B$-images vanishes there.

Here are details for reproducing the calculation.
Order the modes by $15,5,12,20,60$, combining conjugate
pairs. Write $\Pi_d$ for the corresponding projection
on $K$, the character average including the conjugate
if different. In each inner product the coefficient
of a Gram entry, on arguments $a,a'$ translated
relatively by $g$, is
\[
                      \Tr((\Pi_d a)\,g(a')) .
\]
Include the constant mode, fixed throughout with
$L=0$. Multiply by $512$, clearing denominators
$8,4,16$ from the projector, the table and the two
column denominators. These are linear congruences.
Use also the vacuum congruences of
Sections~\ref{sec:oct60low} and~\ref{sec:oct60half}.

At $h=4n$ the parameters $r,s,v,w,N,M$ have
denominators dividing $2^n$ by the vacuum tests.
All masses above have denominators dividing $2^{2n+3}$.
Indeed $2^n\mathcal O\subset A_2$, and the embedding
matrix of a basis of $\mathcal O_F$ is invertible
at two. Hence $2^n\sqrt8\,e$ is an integral combination
at two of the columns $w(a)$, using also $s=\sqrt3$
times the unramified basis. Apply the squared norm
tests for $C,J,L$ on $P$. All parameters are dyadic,
since the level projectors are averages of local
unipotents and the above formulas give rational values.

Use scale $8192$ and row reduction modulo $512\cdot8192$,
with columns in the groups
\[
       l,\quad(t,u),\quad N,\quad M,\quad(r,s),\quad(v,w),
                   \quad 1 .
\]
Run backwards from the two local rows of
Section~\ref{sec:oct60low}, imposing the mass bounds
above. Use \eqref{eq:octdual} with the actual $t$ in the
even cost and $u R_d+2b|b_d|$ on the odd modes, where
$b_d$ is the second multiplier. The direct tests take
the weights of Sections~\ref{sec:oct60low}
and~\ref{sec:oct60half}, and
\[
       (1,0,0),\quad(0,1,1),\quad(3,1,1),\quad(16,5,4),
                       \quad(68,58,10).
\]

\subsection{A restriction on the even and odd parts}

At $h=12,16,20$ we have
\[
                     r_{15}=1\ \Longrightarrow\
                              \widehat p_{20}\ne0 .
\]
Indeed, write $q=a+b$ as in Section~\ref{sec:oct60base},
with $a,b$ even and odd at $\tau$. The sum of the four
induction labels at $1,\tau,\sigma,\sigma\tau$ lies in
the constant and conductor-fifteen modes. If $r_{15}=1$,
it is fixed by $S_2$, so its $S$-image is integral at two.
Reading the vacuum entry gives
$a+\sigma a\equiv0\bmod8\mathcal O$.
Vanishing at twenty would give $b=\sigma^2 b$.
These two tests are incompatible even modulo eight.
In the six square classes with $j=0$, adjust the unit
to residue one as in Section~\ref{sec:oct60base}, allowing
the three nonzero residues in the quadratic field for
the first two classes. The two successive lifts to
precision eight give $256$ residues per choice.
None of the $2560$ residues pass both tests.

Thus we may discard $r_{15}=1$ with $u_{20}=0$.
Also apply Propositions~\ref{prop:oct60polar},
\ref{prop:oct60axis} and~\ref{prop:oct60three}.
For sixteen more spectra the \rankfile{checks/oct60gram.txt}{data file} gives, in the
format of Section~\ref{sec:oct60half}, the pattern
on scale sixteen preceded by $1$ or $2$. The latter
imposes invariance at three on the mode of conductor
five. Each pattern has the two energy tests of that
section, with the \rankfile{checks/oct60gram.txt}{same lists} of multipliers. The
secants give $E_*<3$ whereas mixed signs give $E_*>3.9$.
For pure signs the tangent lower bound exceeds the
endpoint bounds by more than $.05$.

\subsection{Four residues on the induction rows}

The remaining induction entries of $16C$ are all
Gaussian integers of odd norm, so all the induction labels
are in $\mathcal B$. For $Y\in\mathcal B$ off induction
write
\[
  16C_{Y,A_g}=X_j+\mathrm i(-1)^h Z_j,\qquad
  4X_j=k(-1)^j+2a_j,\qquad 4Z_j=l'+m(-1)^j+2b_j
\]
at $g=\sigma^j\tau^h$. These are the integral
coordinates of Section~\ref{sec:oct60three},
with $(a_j)=(a,a',-a,-a')$ and similarly for $b_j$.
Enumerate them by requiring the row applied to
$w(A_2)$, after division by sixteen, to be integral
at two. This is the same row reduction as for
the vacuum, with two additional columns obtained by
translating the argument by $\sigma$. Require the
four $X_j^2+Z_j^2$ to be nonzero with the same valuation.

As before use translates up to sign. On each phase
take the required sums of
\[
           (a^2+(a')^2,k^2,(l')^2,b^2+(b')^2,m^2)
\]
to be $512$ times the five masses for $C$ in the
tables, subtracting $512$ times the squared modulus
of the induction expectation on phase one.
Treat the four primitive eighth roots individually
and all higher orders as a single set.

For $R=C,V,R_4$ use the span on induction of modes
having expectation of modulus one for $R$. On its
integral vectors $w$, the row $w^\top R$ is supported
on induction, by symmetry and equality of norms.
For the diagonal $B$ of Lemma~\ref{lem:localrotation},
the induction entries of $w^\top R B R^{-1}$ can thus
be evaluated from these eight entries of $B$ and the
induction compression of $R$. Use the lemma for $V,R_4$
and its parity on the common span for $C,V$. Use
\eqref{eq:oct60fourmod} on the common span for $V,R_4$.
For each span it suffices for our test to use a list
of vectors in $\{0,\pm1\}^8$ independent modulo two
of size equal to its dimension. Take $B$ from every
induction label first, then from each proposed row
including its translates, dividing by the vacuum row
of $C$. This tests rows independently.

Finally impose just four additive residues. Use
Lemma~\ref{lem:localverlinde} at the triples of
induction indices
\[
                  (2,4,7),\qquad(3,3,7),\qquad(5,5,6).
\]
When $|v_{15}|=|v_5|=1$, use also
\[
        w^\top(C B^2 C^{-1}-V B V^{-1})e_4
               \equiv0\pmod2,\qquad
        w=(1,1,1,1,0,0,1,1)^\top ,
\]
taking $B$ from induction label $5$. The $V$-term
uses induction alone by the two moduli. This is the
parity of Lemma~\ref{lem:localrotation}. As in
Section~\ref{sec:oct60three}, use scale $16$ on both
matrix factors and take real parts modulo $512$,
doubling the first three residues. The ratios can be
computed exactly modulo $512$ by cancelling the powers
of two in the norms, using the equal valuations.
On each twist set add the four residues over multisets
of translates meeting the five required sums. Combine
the resulting lists by addition modulo $512$.

The $490$ orders give $22947$ pairs of local rows,
counted with their orders. Row reduction and the
direct tests leave $7473$ tuples with all signs
included. Group the tuples by the first test they
fail. The restriction at fifteen excludes $868$,
the three propositions exclude $1360,168,68$ in
order, the energy bounds exclude $1231$ and the
rotation tests on induction labels exclude $2288$. In each of
the remaining $1490$ cases the four-residue test with
the admissible rows fails to cancel the contribution
of induction. This proves Proposition~\ref{prop:oct60gram}.%

\section{The octic conductors 105 and 165}
\label{sec:oct105165}

\begin{theorem}\label{thm:oct105165}
Neither $\Q(\zeta_{15})^+(\sqrt{21})$ nor
$\Q(\zeta_{15})^+(\sqrt{33})$ occurs in
Theorem~\ref{thm:octthird}.
\end{theorem}

We use the local Weyl operator and the second rotation at two.
The main extra constraint will be on their difference
after removing the odd factors. A mode fixed by the
second rotation gives a whole lattice of integral
columns by multiplication in the center.

Use $p,y,z,E_*$ as in Sections~\ref{sec:octthird}
and~\ref{sec:octenergy}. Write
\[
 x=2\cos(2\pi/15),\quad d=21\text{ or }33,\quad
 Z=(1+\sqrt d)/2,\quad K=\Q(x,Z).
\]
Take $\sigma$ induced by the eighth power on
$\Q(x)$ and fixing $Z$, and $\tau$ fixing $x$ and
interchanging $Z,1-Z$. List $\sigma^a\tau^b$ by
$2a+b$, with additive group indices. Write
$\xi(\sigma)=\mathrm i$, $\chi(\tau)=-1$, both
trivial on the other generator. The mode numbers
$1,\ldots,5$ refer to this table, with multiplicity
$f$ counting conjugates. Entries separated by a
comma use $d=21,33$ in order.
\[
\begin{array}{c|ccccc}
 j&1&2&3&4&5\\
 \eta&\chi&\xi&\xi\chi&\xi^2&\xi^2\chi\\
 d_\eta&21,33&15&35,55&5&105,165\\
 \eta(2)&-1,1&-\mathrm i&\mathrm i,-\mathrm i&-1&1,-1\\
 \eta(3)&-&-&\mathrm i,-\mathrm i&-1&-\\
 f&1&2&2&1&1
\end{array}
\]
The Frobenius $F$ at two has index $7,6$ respectively.
There are two dyadic places of residue degree four.
In $\mathcal O=\mathcal O_K\otimes\Z_2$ use the normal
basis $\phi_i=i(xZ)$ of trace one. Indeed
$x^4-x^3-4x^2+4x+1=0$, and the discriminant
of this basis is $3^4 5^6 d^4$, odd.

\subsection{The dyadic block and the two compressions}

Keep $H$ and $r_\eta$ from Lemma~\ref{lem:octbinary}.
First $r_4<1$. In fact with $a=b=1/2,c=0$ the sum
of the caps of Lemma~\ref{lem:octbinarycap}, divided
by the corresponding square roots, is then less
than $.87$ if $r_4=1$. Here and below one can check
an affine cap at the vertices $-1/2,1$ of the
remaining intervals. This contradicts inversion at
zero. Hence $H$ maps onto $\langle\sigma\rangle$.
If $F\notin H$, then $H$ is generated by $\sigma$
for $d=21$, by $\sigma\tau$ for $d=33$. In the first
case $r_1=1,r_2=r_3,r_4=r_5$, in the second
$r_5=1,r_2=r_3,r_1=r_4$, by the support on $H$.
With $(a,b,c)=(.5,.5,0),(.64,.36,0)$ respectively
the same sum is below $.97$ in both cases.
Thus $F\in H$. As in Section~\ref{sec:oct17}, for
every simple of the center its forgotten dimension
has Galois invariant ideal and reductions fixed by
$F$. These reductions are all zero or all one, so
$H=G$.

Put $q=2^e$ with $e=v_2(D)$. Write $A_2$ for the
order of simple dimensions at two, $\beta=qp$.
We have $\beta\equiv1\bmod2$ since it is a unit
and $g\beta/\beta\equiv1\bmod2$ for all $g$.
The duality $A_2^\vee=pA_2$ gives
\[
   q\mathcal O\subset A_2,\qquad
   [\mathcal O:A_2]=2^{4e}.
\]
Let $C=S_2$ and $V=S_2T_2^2S_2$ on the full center,
and let $c_i/q,b_i/q$ be their vacuum rows on the
induction positions. Write $r_j,v_j$ for the
respective eigenvalues of these compressions.
Both are symmetric circulants. For $V$ use the
commuting odd diagonals, symmetry, and the local
compression on upper triangular invariants in
\eqref{li:trivial}. On the four
successive spaces (invariant, remaining level two,
remaining level four, complement) the compressed pairs
are
\begin{equation}\label{eq:oddpairs}
       (1,1),\quad(-1/2,1),\quad(0,-1),\quad(0,0).
\end{equation}
In particular the entries of the compressed $V$
are rational. Indeed the odd Galois action fixes
the dyadic matrices and the dyadic Galois action
replaces the second rotation by one with parameter
two times an odd unit, with the same compression.
These matrices are integral away from two by
Lemma~\ref{lem:localcolumns}, since the diagonal entries
of $T_2$ are roots of unity.

Put $w(a)=\sum_i i(a)e_{A_i}$ and let $P$ project
onto $T_2=1$. For $a\in A_2$ the columns $Cw(a)$
and $Vw(a)$ are integral at two, and
\begin{equation}\label{eq:oddpar}
              P V w(Fa)\equiv P C w(a^2)\pmod2.
\end{equation}
For the first column remove $S_*$ from induction.
For the second use the square root of the insertion
twist in the generalized second indicator. The
rescaled rotation has signs as eigenvalues. Its
trace agrees modulo two with the multiplicity in
the square. Removing $S_*$ as in
Section~\ref{sec:oct48} gives \eqref{eq:oddpar}
by the odd Bruhat decomposition. The diagonal
$D_*(2)$ acts by $w(a)\mapsto w(Fa)$.
For integrality on the full column one also removes
the dyadic twist root, a diagonal of units commuting
with $S_*$. The formulas extend by continuity.

By Lemma~\ref{lem:localentry} the $c_i$ are odd.
The $b_i$ are even integers. Indeed take $a=q\phi_0$
in \eqref{eq:oddpar}. Its square belongs to $qA_2$,
and the first entry on the left gives the coefficients
$b_i$ in a permuted normal basis. Both rows sum to
$q$ since $I(1)$ is invariant. By the squared bound
on $c$ we have $e\ge2$. Set
\[
 Q=q/4,\qquad X_j=Qr_j,\qquad Y_j=Qv_j .
\]
These are integers by symmetry and common parity
of the row entries. For example the complex modes
use $(c_0-c_4)\pm(c_1-c_5)$ divisible by four
since $c_0+c_4+c_1+c_5=q-2(c_2+c_3)$.
The inverse transform is
\[
 2c_i=Q+\sum_{j=1}^5 f_j X_j\Re\eta_j(i),\qquad
 2b_i=Q+\sum_{j=1}^5 f_j Y_j\Re\eta_j(i).
\]

For each mode use the bounds
\begin{equation}\label{eq:oddcap}
 \begin{split}
 &-1/2\le r\le1,\qquad
       \max(2r,-4r)-1\le v\le1,\\
 &J^\prime_\eta(a,b,c)=
    \frac{1+v+4r}{6}L_\eta(1)
    +\frac{1+v-2r}{3}L_\eta(-1/2)
    +\frac{1-v}{2}|b|.
 \end{split}
\end{equation}
Here $r=r_j,v=v_j$, and $L$ is as in
Lemma~\ref{lem:octbinarycap}, also for complex
$a,b$. Indeed if $t$ is the total squared mass
on the first two spaces of \eqref{eq:oddpairs},
the first three masses are
$(t+2r)/3,2(t-r)/3,t-v$. Their sum is at most one.
Replacing $t$ by $(1+v)/2$ increases each, giving
the cap by the same proof as in that lemma.
Before computing $v$ one can use $v=1$ in the cap
by convexity. We test inversion at zero using
$a=1-b$, $b=0,1/50,\ldots,1$ and
$c=0,1/40,\ldots,1/2$. We require
\[
       \sum_{\eta\ne1} J^\prime_\eta(a,b,c)/\sqrt{d_\eta}
             \ \ge\ 1-c/7-10^{-9}.
\]

\subsection{The weights of the trace form}

The arithmetic is checked in
\rankfile{checks/oct105165.py}{\nolinkurl{checks/oct105165.py}} and
\rankfile{checks/oct105165.cc}{\nolinkurl{checks/oct105165.cc}}. The \rankfile{checks/oct105165.py}{Python
script} uses the standard library and calls a
C++17 compiler with optimization and assertions
enabled.

First enumerate $\beta$ up to odd rational scale.
Its ideal is invariant and the only ramified primes
are $3,5,d/3$ with indices $2,4,2$. The routine
\rankfile{checks/oct105165.py\#L121}{\texttt{coeff}} lists $-1$, three generators of
the respective radical ideals and seven units in
the normal basis. For the generators $u$ at $p$
of index $r$ check integrality and that $u^r/p$
is a unit by characteristic polynomials. For the
units use also $-1$. Number the subset products by
eight bits with $-1$ at the low bit and the seven
units in the order listed. A square must be totally
positive and a square modulo four. For the latter
test it suffices to square the $256$ sums of basis
elements with coefficients zero or one, since
$(a+2b)^2\equiv a^2\pmod4$. The nonempty
subsets passing each test are
\[
\begin{array}{c|c|c}
 d&\text{totally positive}&\text{square modulo four}\\\hline
21&15&14\\
33&15,49,62&14,50,60 .
\end{array}
\]
The columns are disjoint, proving independence.
The unit theorem shows
that these units generate a subgroup of odd index.

Use products of the radical generators with exponents
from zero to one less than the index, and each
signed unit with exponent zero or one. Keep the
totally positive products $u$ for which $\Tr(uab)$
has Hasse invariant $+1$ at each ramified prime.
Indeed $\Tr(pab)$ has the simple dimensions as an
orthonormal basis and the determinant for these
products is a square. Rational scaling preserves
the invariants in dimension eight with square
determinant. Positive definiteness and the
successive diagonal entries are tested by leading
principal minors. This gives $20,48$ products
respectively, with an arbitrary global unit square
still allowed.

Modulo $16,32$, normalize the first normal
coordinate to one. Use the products to power
fifteen and multiply by the group generated by
the thirtieth powers of the seven units. Indeed
the residue groups at two have order fifteen, and
raising to power fifteen is invertible on the
residue-one group modulo any dyadic power. More
explicitly one may first take an odd power of the
actual weight that inverts this operation. It has
the same square class. After taking fifteenth powers
the odd index of the unit subgroup is immaterial.

For a candidate $B$ modulo $q$ require
\begin{equation}\label{eq:oddweight}
  \Tr(B)\equiv\Tr((gB)(hB)/B)\equiv0\pmod q
             \qquad (g,h\in G).
\end{equation}
This holds for $\beta$ by $g\beta/\beta\in A_2$.
Retain representatives of the spans of the translates
modulo $q$. Indeed replacing $\beta$ by
$\alpha\beta$ for $\alpha\in\Z_2[G]$ of odd
augmentation multiplies it by an $A_2$-unit, since
the quotient is integral in $A_2$ and has unit
determinant. Its translates divided by $\beta$ are
also in $A_2$. Conversely the change is invertible
in the group ring, since $G$ is a two-group.
Equality of spans gives such a change modulo $q$,
the augmentation being odd by reduction modulo two.
The error $q\mathcal O$ is contained in $A_2$.
For $e>5$ use all normalized lifts of the previous
representatives and repeat \eqref{eq:oddweight}.
The same argument applies to any lift of the
group-ring change. At $e=8$ neither field has a
candidate, bounding all higher valuations.

For $d=21$ we make one extra observation. At three
there is a unique prime, of ramification index two
and residue degree four. Indeed inertia is generated
by $\sigma^2\tau$ and Frobenius on the quotient
has order four, as is also seen on the unramified
quartic character of conductor $35$.
Among the products surviving \eqref{eq:oddweight}
modulo $16$, including the allowed unit squares,
\[
             (\sigma\beta/\beta)^{20}=-1
                  \quad\text{in the residue field at three}.
\]
For detail, for each generator the ratio reduces
to a sign times a power of the form $a^{3^j-1}$,
using $\sqrt{21}$ as uniformizer. Thus its twentieth
power is a sign, unchanged on multiplying the
generator by a unit square. Compute it from the
trace of this power modulo three divided by eight.
Keep that sign during the enumeration. The odd
powers used above preserve it, and none of the
positive-sign candidates passes modulo $16$.
Hence the reduction of the fusion order contains
at least $\F_9$. Its geometric classes separate
the two restrictions to $\Q(\sqrt5)$, the quadratic
unramified subfield locally. Their class sums are
fixed by the local group at three by
Theorem~\ref{li:invariance}. This fixes the fourth
mode. Thus for $e\ge4$ and $d=21$ we may use only
$j=1$ in the maximum over $j=1,-1/3$ in $L_{\xi^2}$.

\subsection{The orders generated by the first row}

Put $\gamma=\sum c_i\phi_i$. Then $g\gamma/\beta\in A_2$
for every $g$. Indeed the vacuum entry of $Cw(a)$ for
$a\in A_2$ gives $\sum_i c_i i(a)\in q\mathcal O$.
Pairing with $\phi_g$ under the trace and using symmetry
of $c$ gives $\Tr((g\gamma)a)\in q\Z_2$. Apply trace
duality. Since the $c_i$ are odd,
$\gamma\equiv1\bmod2$, so $\gamma/\beta$ is an
$A_2$-unit. Thus \eqref{eq:oddweight} applies also to
$\gamma$. Enumerating the rows with \eqref{eq:oddcap}
leaves none at $e=2,3$ in either field. Henceforth $e\ge4$.

Use the representative $B$ of the weight and put
\[
 R_0=\Z_2[gB/B:g\in G]+q\mathcal O,\qquad
 R=R_0[g\gamma/B:g\in G].
\]
Both are contained in $A_2$ by the group-ring change
above. Moreover $\beta/B$ belongs to $R_0$, by equality
of the translate spans modulo $q$. Its inverse belongs
to $R_0$ as well, by the unit determinant. Thus one
can use any representative of the same translate span
for either $B$ or $\gamma$ when forming these orders.
Require $\Tr(BR)\subset q\Z_2$, which follows from
$B/\beta\in A_2$.

Put $m=(S_*)_{0,0}$, so $(S_*)_{0,i}=i(m)$ on
induction by Lemma~\ref{lem:localcolumns}. In
particular $m\in K$ is integral at two. Use subscripts
for projection in normal coordinates onto a mode,
grouping a character with its conjugate. We have
\[
     \beta_j=q r_j m_j\qquad (r_j=1,-1/2).
\]
Indeed at either endpoint of the first coordinate
in \eqref{eq:oddpairs}, $C$ acts by that scalar on
the mode in compression to dyadic upper triangular
invariants, which the odd factors preserve.
Evaluate against the odd Weyl row. Fourier projection
of all the translates is equivalent to projection of
the normal coordinates. Include the constant mode at
$r=1$. Thus the coordinate dot product of $B$ with
every integral vector on the $r=1$ modes is zero
modulo $q$, and on the $r=-1/2$ modes modulo $q/2$.
Both conditions are preserved by group-ring units and
errors in $q\mathcal O$.

Enumerate $Y_j$ in \eqref{eq:oddcap}, imposing
even $b_i$ and the vacuum entry of \eqref{eq:oddpar}
on a basis of $R$. This is a linear system in five
unknowns, reduced modulo $4q$ after multiplying by
$2q$.

For an integral vector $u$ on induction supported
in Fourier space on $r=1$, both $C$ and $V$ fix
$u$ by \eqref{eq:oddpairs}. For $h\in G$ put
$t_i=c_{i-h}/c_i$, integral at two since the $c_i$ are odd.
By Lemma~\ref{lem:localrotation}, applied to the
induction label $A_h$ on the vacuum block,
\begin{equation}\label{eq:oddlocalpar}
    \sum_i u_i t_i\big(b_{j-i}-t_i c_{j-i}\big)
                            \equiv0\pmod{2q}\qquad(j\in G).
\end{equation}
Indeed the two inverse matrices on the right of
the diagonals fix $u$ and the twist roots on
induction can be taken to be one.

\subsection{An integral lattice for the difference}

Put
\[
       \Delta=q(y-F^{-1}m).
\]
Write $W$ for the sum of the modes with $v_j=1$,
including the trivial mode. Then $\Delta\in\mathcal O$
since $y/p\in A_2$, and its projection on $W$ vanishes.
Indeed $V$ fixes these modes by unitarity. In the full
second rotation the odd Weyl row is shifted by $F^{-1}$
by the odd Bruhat decomposition, since
$D_*(2)e_i=e_{F^{-1}i}$. We claim
\begin{equation}\label{eq:odddelta}
  \Tr(\Delta L)\subset q\Z_2,\qquad
  L=\sum_{g\in G}g\big(R(\mathcal O\cap W)\big).
\end{equation}

Consider the $a\in\mathcal O$ such that $Vw(a)$
is integral at two. They include $A_2$ and
$\mathcal O\cap W$, and are closed under translation
by the odd diagonals. For each such $a$ the trace
$\Tr(ya)$ is integral by applying the odd factors
and reading the vacuum entry.

For an integral linear combination $X$ in the
center, allowing coefficients in the splitting
ring at two, write $D_X$ for the diagonal
of its character values. Then
$V D_X V^{-1}$ is integral. This is Theorem~\ref{li:frob}
for the local group element defining $V$.
Thus the columns above can be multiplied before
rotation by the restriction of $D_X$ to induction.

Such restrictions include $w(g\beta/\beta)$
from $A_g$. They include $w(g\gamma/\beta)$ as
well. In fact
\[
    (g\gamma/\beta)_i=
      \frac{\sum_j (g\phi_j) (S_2)_{j,i}}{S_{0,i}}.
\]
Use the integral central vector
$S_*^{-1}\sum_j(g\phi_j)e_{A_j}$.
The same holds modulo $q\mathcal O$ with $B$
in place of $\beta$, since every $gB/\beta$ is
a linear combination of the translates $h\beta$
divided by $\beta$ modulo $q$, and $(B/\beta)^{-1}$
is an integral polynomial in $B/\beta$ by the
unit determinant. Errors
in $q\mathcal O$ times $\mathcal O$ lie in $A_2$.
Restrictions are closed under products, proving
\eqref{eq:odddelta}.

Compute the full solution lattice of \eqref{eq:odddelta}
in the complementary modes modulo $q$. If this lattice
is contained in $8\mathcal O$, then
\[
 \Tr(\Delta^2/\beta)\equiv \Tr((qy)^2/\beta)
                 =8q\pmod{16q}
\]
by Section~\ref{sec:octenergy}. Since $B/\beta\in R_0$,
for a basis $a_i$ of the solution lattice and a basis
of elements $s$ of $R_0$ at least one of
\[
        \Tr((s/B)a_i^2),\qquad
            2\Tr((s/B)a_i a_j)\quad(i<j)
\]
must be nonzero modulo $16q$. The divisibility
by eight and $q\ge16$ make the test independent of
the lifts from modulus $q$.

\subsection{Verification and the last inequalities}

To saturate a selected Fourier subspace over $\Z_2$,
start with its real and imaginary character rows and
replace one summand of an even subset sum by half
the sum, until independent modulo two. For linear
systems reduce rows modulo a power of two $m$ by
least valuation pivots, making each pivot $p$ a
power of two. Include the extra row $m/p$ times
the pivot row on the remaining columns. Thus back
substitution encounters only solvable scalar
congruences after consistency of the constant column
is checked. For \eqref{eq:odddelta} in the saturated
complementary basis, take the homogeneous generators
obtained by adding $m/p$ at each pivot in turn and
solving backwards.

The table counts weight representatives, pairs
$(B,c)$ after the order and first projection tests,
triples $(B,c,b)$ after \eqref{eq:oddpar} and the
caps, those passing \eqref{eq:oddlocalpar}, those
left by the difference lattice test, and finally
distinct lists $(X,Y)$. We thus have $51$ lists for
$d=21$ and $63$ for $d=33$.
\[
\begin{array}{cc|rrrrrr}
 d&e&B&(B,c)&(B,c,b)&\text{parity}&\Delta&(X,Y)\\\hline
 21&4&48&309&510&377&53&7\\
   &5&64&2416&9616&8936&724&44\\
   &6&144&0&0&0&0&0\\
 33&4&104&116&156&100&3&2\\
   &5&128&1415&2274&1747&28&5\\
   &6&248&2042&9695&8771&149&47\\
   &7&384&11017&98676&81010&532&9
\end{array}
\]

Apply \eqref{eq:octdual} with $h=0$, the cap
\eqref{eq:oddcap}, and the refinement at three for
$d=21$. Take $t=1$ and zero lists. The better of
the two bounds in each row gives $z_0>l+.0001$.
\[
\begin{array}{c|cc|c}
d&(x,y)&(x,y)&l\\\hline
21&(7/4,1/4)&(5/2,1)&.124\\
33&(3/2,3/4)&(31/4,19/4)&.116
\end{array}
\]
For each $i\ne0$ bound $p_i,y_i,-y_i$ below using
$t=0$ and $x,y\in\{0,1/2,1\}$ with $x+y\le1$.
This gives $E_*<3.2$ in all cases, contradicting
mixed signs by \eqref{eq:octmixed}.

For pure signs put $u=z_0-2^{-440}$ as in
\eqref{eq:octpure}. Use the multipliers in
\rankfile{checks/oct105165.py\#L305}{\texttt{planes}}
with $A_i=-r_i^2,B_i=2r_i$, listing positions
by inverse group element. For each spectrum
some row gives a lower bound on $E_*+t z_0$
exceeding both endpoint values of $B(u)+tu$
on $[l,.143]$ by more than $.0004$.
This contradicts convexity and \eqref{eq:octpure}.
All square roots in upper estimates on the caps
are rounded up to multiples of $10^{-10}$ and
the square root in $B$ is rounded down. This
proves Theorem~\ref{thm:oct105165}.%

\section{The ordinary supplement at two large signed lengths}
\label{sec:quarticordinarylarge}

\begin{proposition}\label{prop:quarticordinarylarge}
Under the hypotheses of Theorem~\ref{thm:qsignedpaired}
the conductor triple is $(5,8,40)$, with $j$ in the
kernel at five. The ordinary supplementary codegrees are
one of
\[
       (4,12,12,12),\quad (8,8,8,h)\quad(h=8,16,24).
\]
All sixteen induction labels of the sphericalization
are in the same geometric residue block at two.
\end{proposition}

\begin{proof}
All characters are real since the two signed orbits
are real, so duality fixes the basis. We use
$O_\eta$, denoted $P$ in Theorem~\ref{li:fourier}, in place of
$|P|^2$ throughout the Fourier estimates in
Theorem~\ref{thm:qsignedequalnorm}. The same proofs
apply. In particular the omitted component in the
odd estimate costs at least $gO_\eta$ by
Corollary~\ref{li:dyadic}. For $\eta(2)=\pm\mathrm i$
we also use
\[
       \sqrt g\,|u-\overline{\eta(2)}v|+2gO_\eta\le2
\]
by \eqref{li:oddscalar} with $l=1$, $m=-\overline{\eta(2)}$. The additional ordinary terms in
$O_\eta$ for a quartic orbit are the squared modulus
of its reciprocal coefficient. For a quadratic pair
$G,G'$ of conductor $g$ the term at $g$ is
$2a^2V/(V+4)$, where
\[
      a=1/G+1/G',\qquad V=G/G'+G'/G-2 .
\]
Use the constant coefficient estimates
of Proposition~\ref{li:constant},
\[
  |2t-1|\le Q\le1,\qquad
  2L\le 1+t,\qquad 3L\le 1+t+Q,\qquad
  L+\frac{2(1-t)^2}{3+Q-4t}\le1 .
\]
Here we may take $L=s^2+4\sum a^2/b$ on groups
of $b$ ordinary supplementary positions of total
reciprocal mass $a$, keeping conjugate lengths
together. Rational lengths may be treated separately.

\paragraph{Certificates.}
The $60$ linear certificates in
\rankfile{checks/quarticordinarylarge.json}{\nolinkurl{checks/quarticordinarylarge.json}} are
verified by \rankfile{checks/quarticordinarylarge.py}{\nolinkurl{checks/quarticordinarylarge.py}}.
For clarity we give the rounding conventions.
Use the lower bounds $.005$ of
Theorem~\ref{thm:qsignedpaired}. For
$\delta=10^{-16}$ merge the two small entries
$q_0,q_j\le\delta$ into one remaining position,
adding the corresponding $y$ entries there as well.
Merge $p_0,r_0\le\delta$ into position $j$ in
their respective columns, and likewise $z_0$ on
the second signed orbit. This preserves all totals
and can only decrease the indicator norm
$\sum y_i^2/q_i+\sum z_i^2/r_i\le8$.
The change of each two-orbit Fourier vector,
including the sums and differences, has norm at most
$\sqrt5(2\delta+2\sqrt{8\delta})<1.3\cdot10^{-7}$.
The original norms are at most one. The change of the
ordinary coefficient is at most $2\delta$.
Thus in squared norm estimates divided by $g$
allow $10^{-6}$, rounding upper bounds up at
$10^{-9}$. For the estimates involving absolute
values divided through by $g$, use both signs on
real components, rounding $1/\sqrt g$ down at
$10^{-9}$ and allowing $10^{-5}$.
For the faithful mode the merged $u,v$ are purely
imaginary, so $|u-\overline{\eta(2)}v|^2
=|u|^2+|v|^2$ when $\eta(2)=\pm\mathrm i$.
At fifteen use projections of
$(|u|,|v|)$ on the coordinate axes and the directions
$(3,4)/5,(5,12)/13$ and their transposes.
As before, replace $x^2/w$ by the lower bound
$2cx-c^2w$, here with $10^9 c$ integral.
Each \rankfile{checks/quarticordinarylarge.json}{certificate} adds nonnegative multiples of
these linear cuts and the other linear inequalities.
The sum gives a contradiction even on the box
$[-3,3]$ for indicator entries and $[0,1]$ for
reciprocals and masses.

\paragraph{First bounds.}
The \rankfile{checks/quarticordinarylarge.py}{first tests} leave only the triples, ordered
with the conductor at $j$ first,
\[
               (5,8,40),\quad(8,5,40),\quad(5,20,20)
\]
and give $.2<s<.6$. A supplementary codegree
of degree four forces an orbit with largest length
less than $30$ by the \rankfile{checks/quarticordinarylarge.py}{same tests}. For this small
range use the primitive rays of \cite[\S10.5]{R7}
and scales at most $30$. Require the norm divisible
by $\disc K$ by \cite[Lemma~2.5]{R7}, the stated
bounds on $s$ and $gO_\eta\le(g,2)$ just on the
supplementary terms. There is no solution.

\paragraph{Congruences.}
There is a single dyadic place in each of the three
cases. Both signed norms are divisible by $\disc K$,
so every rational ordinary length $h$ is even by
Theorem~\ref{li:transfer}, and $h\ge4$ by
Lemma~\ref{lem:quarticsignedthree}.
Write $A$ for the induction label at $F$. On a
character $\chi$ of rational length $h$ put
$\gamma=\chi(\operatorname{For}A)$. By symmetry
and Galois action on $S$, and the folded sum over
the signed induction labels,
\[
   \gamma\in K\cap\Q(\chi),\qquad
   \Tr_K\gamma=h-4.
\]
If $5\nmid h$, the field $\Q(\chi)$ is unramified
at five by \cite[Lemma~2.5]{R7}. Then $\gamma$
is at most in $\Q(\sqrt2)$, so $4\mid h$.
This divisibility also holds for a singleton
length, since then its character is rational.

If a power of two occurs, let $Y$ be a corresponding
ordinary induction label. As in Corollary~\ref{li:support},
$S_2 e_Y=S e_Y$. Its entries on all eight dimension
labels are nonzero by \cite[Lemma~2.1]{R7}. Thus all
nine labels have the same geometric residue in the
center by Corollary~\ref{cor:localgraph}. There are equal
numbers of ordinary and signed induction labels
in each such block. Indeed equality of residue
characters downstairs gives equality on all forgotten
classes, and we may add the counts of
Theorem~\ref{li:transfer}. Hence the block contains
a label of length conjugate to $F$. It contains
all four since their center character values belong
to $K$, with only one dyadic place, and the block
contains the entire signed dimension orbit. The
counts now give all sixteen.

Consequently $\gamma$ has the common residue
of the conjugates of $E/F$, in $\mathbb F_2$.
For $5\nmid h$ or a singleton $h$ this is
$h/4-1$ modulo two, so all such lengths agree
modulo eight. In particular $10$ cannot occur
in the presence of a power of two. Indeed its
characters would need a field meeting $K$ in at
least $\Q(\sqrt5)$ by the trace, hence have even
degree. Only degree two is possible, but the
quadratic trace $3$ contradicts the common
residue in $\mathbb F_2$.

\paragraph{Quadratic pairs.}
The least possible $V$ at $5,8,40$ is respectively
$1,4,36$ by the norm-one units in the three fields.
Take the corresponding lower bounds $.2,.5,.9$
on $V/(V+4)$. The \rankfile{checks/quarticordinarylarge.json}{certificates} exclude two pairs,
and one pair with the other two positions grouped,
except at $(5,8,40)$ with a pair at five or eight.
For their two rational lengths first exclude
$(10,10)$ and both at least $12$. By the
congruences the remaining possibilities are
\[
 (4,4),\quad(4,h),\ h\ge12,\qquad
 (8,8),\quad(8,h),\ h\ge16 .
\]
The \rankfile{checks/quarticordinarylarge.json}{certificates} exclude these four ranges for
the next possible $V$ and above, namely $5$ at
five and $32$ at eight. We use $.555,.888$ as
respective lower bounds. At $V=1$ the ratio
$(3+\sqrt5)/2$ is nontrivial modulo two,
impossible since all $U_i$ have residue one by
the common block and the rational lengths.
At $V=4$ the tests exclude the same ranges
except $(4,12)$, using that $16$ cannot accompany
four. Here $G$ is a rational multiple of
$2+\sqrt2$ up to conjugation. All four lengths
are distinct, so \cite[Lemma~2.3]{R7} requires
$4\cdot12\cdot2/8$ to be a square. Indeed
$\disc K$ and $N_K D$ are squares, the latter
since $D$ is a $d$-number and the ramification
indices divide two. This is impossible.

\paragraph{Rational lengths.}
Now $1-s>.4$ forces a four or eight. Two fours
would give $L\ge s^2+1/2+2(1/2-s)^2\ge2/3$,
whereas $t+Q<.895$ by the mode at $j$ using
the two small entries. With a four the others
are at least $12$. The \rankfile{checks/quarticordinarylarge.json}{certificates} exclude
having one at least $20$, so all are $12$.
With an eight the other lengths besides eights
are at least $16$. Hence there are at least three
eights and the last length is below $40$, thus
$8,16,24$ or $32$. The remaining \rankfile{checks/quarticordinarylarge.json}{certificates}
exclude $32$ and restrict the four lists
to $(5,8,40)$ as asserted.
\end{proof}
\section{The short ordinary character rows}
\label{sec:quarticordinaryfields}

\begin{proposition}\label{prop:quarticordinaryfields}
Under the hypotheses of Theorem~\ref{thm:qsignedpaired}
the ordinary supplementary characters have one of
the following lists of fields and lengths.
\[
\begin{array}{c|l}
 (8,8,8,8)&\text{all rational, or two pairs over }\Q(\sqrt2)\\
 (8,8,8,16)&\text{one pair over }\Q(\sqrt2)
                       \text{ and two rational rows.}
\end{array}
\]
All characters of both orders have a common residue
at two. For an ordinary character $\chi$ of
supplementary length $h$ let $Y$ be its induction
label. Then
\[
 \chi(\operatorname{For} A)=h/4-1,\qquad
 \chi(V_0)=1
\]
with $A$ as in Proposition~\ref{prop:quarticordinarylarge}.
Only at $16$ may the second value instead be three.
\end{proposition}
\begin{proof}
Both the discriminant of $K$ and $N_K D$ are squares.
By \cite[Lemmas~2.3 and~2.5]{R7} the product of the
ordinary supplementary lengths times the product
of the corresponding field discriminants, taken once
per orbit, is a square. For eights the character
fields are real abelian and unramified away from
two. Up to degree four the only nontrivial ones are
$\Q(\sqrt2)$ and $\Q(\zeta_{16})^+$, of discriminants
$8$ and $8\cdot16^2$. This gives the lists in the
statement and excludes $(8,8,8,24)$.
For $(4,12,12,12)$ the only possibility besides
the rational four is a rational twelve and a pair
at twelve over $\Q(\sqrt3)$, since a cyclic cubic
has square discriminant.

\paragraph{The residue.}
Take an ordinary supplementary character. Its
residue lies in $\mathbb F_2$. Each of the two
signed orbits therefore contributes either zero
or four lifts of this residue, by uniqueness of the
dyadic place. The same holds for the ordinary
Perron orbit. By the counts and masses of
Theorem~\ref{li:transfer}, unless there is just
one residue, the four ordinary supplementary
characters form a block of mass $1-s$, equal to
$t$ or $1-t$. At five we have
\[
                    t\le 1/\sqrt5+4\cdot10^{-16}
\]
by projection and the two small reciprocals.
Thus only $s=9/16$ and $t=7/16$ need attention.
Here $Q=t$ by Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.

Write $T=t+Q=7/8$, $P_g=|\widehat p_g|$ and
$B_g=|\widehat r_g+\widehat z_g|$. The mode at
five gives $P_5<.067$ and $B_5<.186$, using
$\sqrt5(T-10^{-6})+10P_5^2\le2$ and
$(T-10^{-6})^2+B_5^2\le4/5$. But
$P_{40}\le1/\sqrt{20}$ and $B_{40}\le1/\sqrt{10}$.
Inversion gives
\[
 P_8\ge s-4p_0-P_5-P_{40}>.271,\quad
 B_8\ge 2-T-10^{-6}-B_5-B_{40}>.622
\]
since $r_0\le10^{-16}$ and
$|z_0|\le\sqrt{8r_0}$. This contradicts
$B_8^2+2P_8^2\le1/2$.

\paragraph{The twelves.}
Write their rows as $\chi,a\pm b\sqrt3$ with
$a,b$ integral. At three the rational twelve
must have a partner totally ramified over
$\Q_3$ by Proposition~\ref{li:conductor}. This can
only be the quadratic pair, since three is inert
in $\Q(\sqrt5)$. Thus $c=(\chi-a)/3$ is integral.
Orthogonality gives
\[
   \|a\|^2=6,\qquad \|b\|^2=\|c\|^2=2,\qquad b\perp c.
\]
The common dyadic residue gives $b\equiv c\bmod2$,
so the two vectors have the same two positions
of support. Both are perpendicular to the positive
Perron vector, a contradiction.

\paragraph{The eights.}
At eight write $\gamma=\chi(\operatorname{For}A)
=1+b\sqrt2$ as in the previous proof.
Suppose $b\ne0$. For the character $\eta$ at eight
apply Lemma~\ref{li:projection} to
$\frac12\sum_g\eta(g)e_{A_g}$, where $A_g$ denotes
the induction label of the conjugate supplementary
character at $g(F)$. The twist-one projection after
$S$ has squared norm at most $1/8$. At $\chi$,
its conjugate and the two translates by the central
sign the entries have modulus $|b|\sqrt2/8$.
These exhaust the bound, so the signed dimension
coordinates vanish and $\widehat r_8=0$.
But at five the reciprocal bound gives
\[
       1-2r_j\le\sqrt{2/5}+10^{-12}
\]
by adding the two coefficients with negative
signs and using the two small $q$ entries and
$r_0$. This contradicts
$2(r_j-r_0)=|\widehat r_{40}|\le1/\sqrt{10}$.
At $16$ the value is three by rationality.

Likewise $\chi(V_0)$ at eight is integral rational.
In this case use the ordinary Perron orbit in the
same calculation, taking the normalized sum with
its central-sign translate. Both have twist one.
A nonzero coefficient $b$ of $\sqrt2$ would now
give four entries of modulus $2|b|/8$, already
too large. All these positive integers, including
the value at sixteen if present, have the same
parity by the common residue. Set
$w_\chi=\chi(V_0)/h$ and $w=\sum w_\chi$.
By \cite[Lemma~2.8]{R7},
$w^2+4\sum w_\chi^2\le3w/2$, so $w\le3/4$
and the integers are odd. Substituting a three
at any eight or a five at sixteen, even with
all other entries minimal, violates the inequality.
This proves the assertion.
\end{proof}
\section{The forgotten eights}
\label{sec:quarticordinaryend}

\begin{theorem}\label{thm:quarticordinaryend}
Suppose that $N_K D$ is even and that the signed
supplement has a codegree of degree four, with
largest conjugate $F$. Then
\[
                         \min(E,F)<10^{16}.
\]
\end{theorem}
\begin{proof}
Assume the contrary and use
Proposition~\ref{prop:quarticordinaryfields}.
Identify real characters with their rows in the
simple basis of the ordinary ring $R$. Write $Y_i$ for the induction label
of a supplementary ordinary character $\chi_i$
of length $h_i$, and $L_i$ for its forgotten
ordinary class. Put
\[
       a_i=\chi_i(V_0),\qquad b_{ij}=\chi_i(L_j).
\]
By reciprocity the ordinary Perron value of $L_i$
is $a_i D/h_i$ and its two signed values, on the
representatives at $E,F$, are
\[
                 E/h_i,\qquad (h_i/4-1)F/h_i.
\]
Thus at any two eights the signed classes agree and
the ordinary classes have the same Perron value.
Since lifts have identical reductions in the two
orders modulo two,
\begin{equation}\label{eq:qordinaryeven}
 L_i-L_j\in 2R\cap\ker\FPdim
                            \qquad(h_i=h_j=8).
\end{equation}
Also $b_{ij}/h_i=b_{ji}/h_j$ and
\begin{equation}\label{eq:qordinaryrows}
 \sum_j b_{ij}=h_i-4a_i,\qquad
       2\left(4a_i^2+\sum_j b_{ij}^2\right)
                           \le h_i^2+h_i b_{ii}.
\end{equation}
Indeed let $w_i$ be the ordinary plus vector at
$Y_i$. The induction coordinates of $Sw_i$ contribute
the indicated squares divided by $h_i^2$. For the
first twist moment as in \cite[Lemma~2.8]{R7} use
\[
 \langle Sw_i,TSw_i\rangle
 = (S^*TS)_{ii}=(STS)_{i^*,i}=b_{i^*,i}/h_i
\]
in the plus basis, since $S^*=S^2S$ and the
induction labels have twist one. The real part is
at least twice the squared norm on twist one minus
one. Thus the same bound applies to a nonreal pair
when the induction coordinates are real and
$b_{i^*,i}=b_{ii}$, as in
Sections~\ref{sec:quarticlongtriple}
and~\ref{sec:quarticlongmatch}.

\paragraph{Two quadratic pairs.}
Write the two pairs as $a\pm b\sqrt2,c\pm d\sqrt2$.
Here $a,b,c,d$ are integral rows and $a,c$
have squared length four by orthogonality.
They agree modulo two by the common residue.
Then $(a+c)/2$ has squared length two and unit
entry one. Its orthogonality to the positive
Perron row would give a second invertible.

\paragraph{Four rational eights.}
The four integer rows have common reduction.
We claim that
\begin{equation}\label{eq:qordinaryhalf}
    \sum_i n_i\chi_i\in\Z^8\quad(n_i\in\Q)
       \quad\Longleftrightarrow\quad
     2n_i\in\Z\text{ for all }i,\quad \sum_i n_i\in\Z .
\end{equation}
The last condition is necessary by the unit
entry, and sufficiency is clear. The common
odd support has size four or eight.
In the first case each row has one further
entry $\pm2$. These occur in distinct positions.
Otherwise orthogonality forces opposite signs
there and identical rows on the odd support.
Their difference cannot be perpendicular to the
Perron vector. The four extra entries now give
the claim.

In the second case normalize the columns by signs
so their first entries are one. Orthogonality says
that the last three signs have zero sums, as do
their pairwise products. Thus each triple $(u,v,w)$
occurs $1+l u v w$ times for a common
$l\in\{-1,0,1\}$ by Fourier inversion.
The unit column excludes $l=-1$. For $l=1$ the
sum of the four original rows divided by four
has just two nonzero entries $\pm1$, one at
the unit, again impossible. All triples therefore
occur. Subtraction gives $2n_i\in\Z$ for the last
three rows, hence also the first.

By \eqref{eq:qordinaryhalf} the row lattice has
index eight in its saturation $\ker\FPdim$,
whose Gram determinant is $8^4/8^2=64$.
Applying the same equivalence to $(L_j-L_k)/2$
with coefficients $(b_{ij}-b_{ik})/16$ gives
\[
                      b_{ij}\equiv b_{ik}\pmod8 .
\]
Each row sum is four, so the entries are odd.
By the common residue they reduce to $E/8$,
and the $a_i=1$ reduce to $E/D$. Thus
$v_2(D)=v_2(E)=3$. Now \cite[Lemma~2.5]{R7}
gives odd index for the ordinary projected order
in $\mathcal O_K$, since $v_2(\disc K)=6$.
This is impossible. The residue field of $K$ is
$\mathbb F_4$, whereas all character values
reduce into $\mathbb F_2$.

\paragraph{A sixteen.}
Write the rows as $\chi,\psi_+,\psi_-,\xi$ in
order, with $\psi_\pm=c\pm b\sqrt2$ and $\xi$
the sixteen. Put $a=\xi(V_0)\in\{1,3\}$.
The two integral vectors
\[
              l=(\chi-c)/2,\qquad m=(\xi-c)/2
\]
have zero unit entries and squared lengths
three and five since $\|c\|^2=4$.
Their reductions are independent over $\mathbb F_2$.
Indeed neither vanishes and congruent vectors have
congruent squared lengths modulo four.

By symmetry and Galois action the $\psi$ square
in $(b_{ij})$ has diagonal $V+B\sqrt2$ and
off-diagonal $V-B\sqrt2$, with $V,B\in\Z$.
The difference of the two corresponding forgotten
classes is $B b$ by orthogonality. As $\|b\|^2=2$,
\eqref{eq:qordinaryeven} makes $B$ even.
Apply Lemma~\ref{li:projection} at eight to the normalized
difference of the two raw induction coordinates.
At these two labels and their central-sign translates
the $S$-image has entries of modulus $|B|/8$,
so $B^2/16\le1/8$ and $B=0$.
We may therefore write
\[
 (b_{ij})=\begin{pmatrix}
 C&U&U&X\\
 U&V&V&Y\\
 U&V&V&Y\\
 2X&2Y&2Y&Z
 \end{pmatrix}
\]
with integer entries. Expand the first forgotten
class minus the second in the supplementary rows.
Its unit entry is zero, so the result is
\[
      (C-U)l/4+(X-Y)m/4\in2R.
\]
Independence modulo two gives $8\mid C-U,X-Y$.

For a second comparison put $k=9/a$ and take the
ordinary class $\sum_g U_g-kL_\xi$. Its Perron
value is zero since $s=9/16$. On the four
supplementary rows the sum of the units acts by
four. Consequently its expansion is
\[
   \frac{4-kX}{8}\chi+\frac{4-kY}{4}c+
                           \frac{4-kZ}{16}\xi .
\]
Subtracting its unit entry times $c$ gives the
integral vector
\[
                  (4-kX)l/4+(4-kZ)m/8.
\]
Thus $4\mid X$ since $k$ is odd.
On the last row \eqref{eq:qordinaryrows} gives
\[
              a^2+X^2+2Y^2+(Z-4)^2/4\le36 .
\]
With $X\equiv Y\bmod8$ this forces $X=Y=0$.
Now $C+2U=4$ and $C\equiv U\bmod8$ give
$U\equiv4\bmod8$. But on the first row
\eqref{eq:qordinaryrows} gives
\[
                        (C-2)^2+2U^2\le32 .
\]
This would require $C=2$ and $|U|=4$,
contrary to the row sum.
\end{proof}

\begin{corollary}\label{cor:quarticordinaryend}
Suppose $N_K D$ is even. Each signed supplementary
codegree of degree four is below $10^{16}$.
If $E$ or any signed supplementary codegree has
degree four, then
\[
                    q_0+\min_{j\ne0}q_j<10^{-20}.
\]
In particular, for $E$ of degree four two distinct
conjugates exceed $10^{20}$.
\end{corollary}
\begin{proof}
For a supplementary codegree of degree four use
Theorems~\ref{thm:qsignedbounded},
\ref{thm:quarticordinaryend} and~\ref{thm:qsignedupper}
in this order. For $E$ of degree four with the
other four codegrees of degree at most two use
Theorems~\ref{thm:qsignedmixed} and~\ref{thm:quarticplus}.
\end{proof}
\section{Odd primes on the signed side}
\label{sec:quarticsignedoddprime}

We continue with the two commutative orders of
Section~\ref{sec:quarticsigned}. Here $A^-$ denotes
the signed minus vector at a signed induction label
$A$, and $S_p,T_p$ denote the local Weyl operator
and the local upper unipotent of parameter one.
The following observation permits the use of an odd
prime without the extra factor two in the codegree
of the sphericalization.

\begin{lemma}\label{lem:quarticsignedoddprime}
If the signed codegree at $A$ is a power of an odd
prime $p$, then $SA^-=S_pA^-$. For any residue
block $B$ of the signed order at $p$ we have
\[
           \sum_{Y\in B}\langle Y^-,SA^-\rangle
                         ={\bf1}_{A\in B}.
\]
\end{lemma}
\begin{proof}
Each odd local factor preserves all four sign spaces
of \cite[\S2.3]{R7}. Indeed it is generated by
upper and lower unipotents represented by even powers
of the twist and their $S$-conjugates. Thus $S_2$
preserves the signed minus space, as $S$ does.
The dyadic residue block of $A$ upstairs consists
of $A$ and a single ordinary partner by
Theorem~\ref{li:transfer}. Projecting its sum
to the signed minus space gives $A^-/\sqrt2$.
By Theorem~\ref{li:invariance} this is fixed by
$S_2$. At every other prime different from $p$
the character idempotent is integral locally, so
the block is a singleton and the same projection
applies. This proves the first assertion.
At $p$ the signs separate. Projecting the sum for
$B$ shows that $\sum_{Y\in B}Y^-$ is fixed by
$S_p$. This proves the second assertion.
\end{proof}

\begin{proposition}\label{prop:quarticsignedoddprime}
There is at most one signed supplementary character
of codegree five. For a rational signed character
of codegree $p=5,7$, some completion of $K$ at $p$
is totally ramified over $\Q_p$ and $v_p(E)=1$.
In particular no quadratic subfield can be inert
there.
\end{proposition}
\begin{proof}
Let $w$ be the sum of the $m$ vectors $A^-$
for a Galois-stable set of characters of codegree $p$
and put $b=pSw$. In the folded basis $b$ is integral
by \cite[(2.2)]{R7}, and has entry $m$ at each
signed dimension label. Its induction entries sum
to $mp$. We have
\begin{equation}\label{eq:quarticsignedoddprime}
 \|b_{\rm ind}\|^2\le pm+(p-1)\langle w,b\rangle .
\end{equation}
Indeed $T_p$ is diagonal in this basis since
the two twists on each pair have the same odd part.
The vector $w$ is fixed by $S_p^2$, by the diagonal
action \cite[(2.6)]{R7}. The local identity
$S_p T_p S_p=T_p^{-1}S_p T_p^{-1}$ gives
$\langle b,T_p b\rangle=p\langle w,b\rangle$.
Average over the Galois group, using the lower
bound $-1/(p-1)$ on the mean of a $p$-power root.
This gives \eqref{eq:quarticsignedoddprime},
with equality only if all the support off induction
has primitive $p$-th local twist.

In the equality case take $x$ to be half the sum
of the four signed minus dimension vectors. Then
$Sx$ is rational. We have
$\langle b,Sx\rangle=0$ and
$\langle b,T_pSx\rangle=2m$, using the same identity
since $T_p$ fixes $S_p^{-1}Sx$. Hence
\[
                   \langle b,Sx\rangle_{\rm ind}
                                 =2m(p-1)/p .
\]
For two or more fives we may now use exactly the
squares and block sums in
Section~\ref{sec:quarticrepeat} at five, with $t$
in place of $s$. To spell out the short argument,
\eqref{eq:quarticsignedoddprime} gives
$4m^2\le 5m+4m$, hence $m\le2$. At $m=2$ the
four supplementary entries differ from $(2,2,0,0)$
by two $-1$'s and two zeros. The last two entries
cannot both vanish by the mixed equality, which
would give $t=3/5$. Thus one five has entry two.
If rational it cannot have a partner at five.
The other rational five has distinct reduction
since the entries off the unit are at most two
in modulus. The remaining supplementary entries
are nonpositive, and a dimension partner would
require $2+2j=5$ for an integer $j$ by the lemma
and Proposition~\ref{li:conductor}.
Otherwise the pair has discriminant five by
Proposition~\ref{li:conductor}. Its row difference divided
by $\sqrt5$ has squared norm two. Consequently
its projection is maximal at five and the
dual is the maximal ideal. Now
Proposition~\ref{li:conductor} requires a single partner.
The entries are $(2,2,-1,-1)$, so that partner
would have to be a dimension place of degree
three, again impossible.

For a rational $A$ take $w=A^-$. Its unique local
partner is totally ramified. If this partner accounts
for $j$ supplementary labels, the block sums give
$j=1,2$ and, with $a=\langle w,b\rangle$,
\[
        4+a^2+(p-a)^2/j+16/(3-j)\le p+(p-1)a .
\]
Neither value works by completing squares. Thus
the partner is a dimension place of degree
$j=1,2,4$ and $a=p-j$. The signed class forgotten
from $A$ has dimension value $E/p$, congruent
at this place to $a$. This gives the valuation
assertion because $E$ is a $d$-number.
\end{proof}
\section{The two positions beside a long quadratic pair}
\label{sec:quarticfarpair}

\begin{theorem}\label{thm:quarticfarpair}
In Theorem~\ref{thm:quarticfar} both $d$ and $g$
belong to $\{5,8,12\}$. In particular $K$ has
one of the three conductor triples
\[
                  (5,8,40),\quad(5,12,60),\quad(8,12,24).
\]
\end{theorem}
\begin{proof}
Call $F,F'$ the pair with $F\ge10^5$. Group the
other two positions as in
Section~\ref{sec:quarticbounded}. On the latter
write $a,b$ for the sums of $1/f_i,c_i/f_i$,
and $a_l,b_l$ for the separate sums on groups of
size $r_l$. Put $z=1-a$. The sums on the long
pair are $z-t,1-b-Q$. We have
\begin{equation}\label{eq:quarticfarpair}
       a+b\ge2-\left(2/\sqrt d+.00026\right)
                    -\sqrt{2/g}-.018>.587 .
\end{equation}
Indeed the last paragraph of the proof of
Theorem~\ref{thm:quarticfar} applies to the single
long pair, and $d\ne g$.

For two rational lengths $r\le s_1$ this gives
$s_1<1100$. In case of equality of lengths even
$r\le50$ follows from $a\ge.04$. For distinct
lengths, $(1+c_r)/r\le1/2$. To see this use
$16c_r^2+(r-4c_r)^2\le4r^2$, with the parity
and odd-length tests of
Section~\ref{sec:quarticsignedsame} for $4\le r\le22$,
and $c_r/r\le(1+\sqrt7)/8$ otherwise. Now use
\[
           1/1100+\sqrt{8/1100}<.087
\]
for the second contribution if $s_1\ge1100$.

\paragraph{Intervals.}
Suppose $g\notin\{5,8,12\}$. The details are in
\rankfile{checks/quarticfarpair.py}{\nolinkurl{checks/quarticfarpair.py}}.
Use $g\le105$ and the bounds of
Section~\ref{sec:quarticbounded} on $t$, the two
masses $a,z-t$, and $2a+b$ for a quadratic pair.
Take either rational lengths as above, omitting two
fives by Proposition~\ref{prop:quarticsignedoddprime},
or a quadratic pair with both lengths below $300$.
In the latter case use the pair list of that section
at any of the three conductors at most $2000$,
requiring $m\mid u_f V_f$ if the conductor differs
from $d,g$. In the square test on four distinct
lengths use either $1$ or the norm of the first
nontrivial primitive ray for the norm parameter
of $F$. Indeed these two possibilities correspond
to even and odd powers of the generating totally
positive unit.

Take the group indicators of that section. Start
with
\[
 z-t\le\sqrt{(g,4)/(2g)}+.00002,\qquad
 Q\le\sqrt{(d,4)/d}+.00026,\qquad
 t+Q\le 2/\sqrt d+.00026 .
\]
Write $[l,h]$ for the interval on $t$.
For a second quadratic pair at $e$, with scale $m$,
put $u=eY_f/v_f$ and $v=B_1$. Require
$(u+|v|)^2\le2m^2$.
At $e=g$ subtract $u^2/(gm^2)$ under the first
radical. At $e=d$ subtract $2v^2/(dm^2)$ and
$2(u-v)^2/(dm^2)$ under the second and third
respectively, and bound $t$ by
\[
                  \sqrt{(d,4)/d-2u^2/(dm^2)}+10^{-8}.
\]
These are the Fourier estimates of
Theorem~\ref{thm:qsignedequalnorm}. Use the improved
bound for $t+Q$ also in \eqref{eq:quarticfarpair}.
Radicals are rounded up in units of $10^{-9}$.

Let $C$ be the resulting upper bound for $t+Q$,
so $C+h\ge1$. Use for $Q$ an interval $[L,H]$
formed with both upper bounds, using $C-l$ for
the second one, and the lower bounds
\[
 |2t-1|,\qquad 2\left(t^2+2(z-t)^2+
                       \sum_l 4a_l^2/r_l\right)-1 ,
\]
minimized separately on the interval for $t$.
Finally require
\[
\begin{aligned}
 L^2+\sum_l4b_l^2/r_l+2(1-b-H)_+^2&\le1,\\
 \sum_l4(2a_l+b_l)^2/r_l+2(2(z-h)+1-b-H)_+^2&\le4 .
\end{aligned}
\]
These are the constant projections used in
Section~\ref{sec:quarticfar}. The following table
gives all the remaining cases.
\[
\begin{array}{c|l|c|cc}
 d&g&\text{two lengths}&a&b\\\hline
 5&24 &(5,10)&3/10&3/5\\
 5&24,28,40 &(6,6)&1/3&2/3\\
 8&13,17,21,24 &(6,6)&1/3&2/3\\
 8&13 &6(2\pm\sqrt2)&1/3&2/3
\end{array}
\]

\paragraph{The five.}
The dimension partner of the five has degree two
since $K$ has conductor triple $(5,24,120)$.
Thus the diagonal entry in the integral column of
Proposition~\ref{prop:quarticsignedoddprime} is three.
The other three entries sum to $-2$ and their squares
sum to at most four by \eqref{eq:quarticsignedoddprime}.
The two on $F,F'$ agree by Galois action. The entry
at ten is therefore zero or $-2$. But the class
forgotten from the ten evaluates on the five to
this entry, and on the matching dimension character
to $E_i/10\equiv3/2\equiv-1\bmod5$, impossible.

\paragraph{The remaining rows.}
Use the forms $A_0,V_0$ of
Section~\ref{sec:quarticbounded} on the normalized
dimension sum followed by the two group sums,
putting the long pair last. Thus $D_0$ has diagonal
$(1,2,2)$. Write $X,Y$ for the middle diagonal
entries of $V_0,A_0$, both in $\frac16\Z$ by the
group denominators. The middle row of $V_0$ is
$(4/3,X,-2/3-X)$ by the row sum. Contraction
gives
\[
          16/9+(X^2+(2/3+X)^2)/2\le2,
          \qquad Q^2+8/9+2(1/3-Q)^2\le1 .
\]
In particular $X\le0$, $Q\le1/3$.
Put $H_+=Q+2t-1$. We have $H_+<.278$,
using $t\le.448$ at five and $t+Q<.7074$
at eight. The two signs in
$D_0+V_0\pm2A_0\succeq0$ give
\[
           2Y\le2+X,\qquad H_+(2Y+X)\ge4/9 .
\]
For the second inequality subtract the common
eigendirection $(2,1,1)^t$ in the plus form,
that is, subtract twice the all-ones matrix,
then use the first two rows. If $X\le-1/6$
then $2Y\le5/3$ by integrality and $2Y+X\le3/2$,
a contradiction.

Thus $X=0$ and the first contraction is an equality.
The first and middle rows are orthogonal with
weights $(1,1/2,1/2)$, giving
\[
                  4Q/3-2(1/3-Q)/3=0 .
\]
Hence $Q=1/9$. Now $H_+\ge2/9$ and $2t-1\le Q$
force $t=5/9$, so $d=8$. Write $t=2u/h$ as in
Section~\ref{sec:quarticbounded}. Then $5\mid u$,
ruling out $n=1$ since the traces of powers of
$3+2\sqrt2$ are prime to five by the recurrence.
For $n=2$, \eqref{eq:qrtwomoments} at eight gives
\[
                 (5/9)(2u^2-4)+c\in\Z,\qquad
                 c=0\text{ or }4/3 .
\]
This is impossible modulo three after multiplication
by nine.
\end{proof}

\begin{corollary}\label{cor:quarticfarpair}
Under the same hypotheses the signed supplement
has no codegree five or seven.
\end{corollary}
\begin{proof}
At each of these primes one of the three quadratic
subfields is inert. Use
Proposition~\ref{prop:quarticsignedoddprime} for
a rational character. In the case of a conjugate
pair of a common prime length $p=5,7$, the
discriminant of the character field would be
divisible by $p$ and divide $p^2$, hence have
absolute value $p$. The square test of
Proposition~\ref{li:conductor} excludes seven since
$7\nmid g v_f$ for the long pair and both
$\disc K$ and $N_K(E)$ are squares.
Two fives were already excluded in
Proposition~\ref{prop:quarticsignedoddprime}.
\end{proof}
\section{A dyadic block test for the two shorter lengths}
\label{sec:quarticfarplaces}
We use $A_0,V_0$ for the two forms in
Section~\ref{sec:quarticbounded}, allowing also
finer groupings by Galois orbits.

\begin{lemma}\label{lem:quarticfarplaces}
On the sum of a Galois-stable union of dyadic
blocks of the signed order the columns of $A_0$
and $V_0$ coincide. Furthermore, for a quadratic
orbit of scale $m$ the diagonal entry of each form
on its unnormalized sum is in $(2/m)\Z$.
\end{lemma}
\begin{proof}
Write $w$ for the corresponding sum of signed
minus vectors. By projection as in
Lemma~\ref{lem:quarticsignedoddprime} it is fixed
by $S_2$. The operator $T_2^2$ fixes it as well.
On the odd factors use the Bruhat identity of
Proposition~\ref{li:rotation} at parameter two. The upper
unipotents fix the vectors on both sides of the
pairing, since at odd places both members of each
induction pair have trivial local twist. The product
of the diagonal operators fixes $w$ by Galois
stability. Thus $ST^2S$ and $S$ have the same
pairings against signed minus induction vectors.

For the denominator, insert one of the two labels
and sum on the two targets. For $S$ the result is
a trace divided by $m$, integral after multiplication
by $m$ by the inverse different. For the real part
of $ST^2S$ use the same argument with the integral
second rotation at the inserted label as in
Section~\ref{sec:quarticsignedsame}. The crossed
entries at the sign translates are imaginary.
By symmetry the two insertion sums are conjugate,
and each is rational, so they are equal.
\end{proof}

\begin{theorem}\label{thm:quarticfarplaces}
In Theorem~\ref{thm:quarticfar} the only possible
ordered pairs $(d,g)$ are
\[
                        (5,8),\quad(8,5),\quad(5,12).
\]
\end{theorem}
\begin{proof}
Consider the three remaining cases
$(8,12),(12,5),(12,8)$ of
Theorem~\ref{thm:quarticfarpair}. Repeat its
interval calculation, using
Corollary~\ref{cor:quarticfarpair} and the exclusion
of two sixes with indicator sum four in that proof.
For two quadratic pairs at $g$ use
\eqref{eq:quarticfarpair} with the term $\sqrt{2/g}$
replaced by
\[
              \sqrt{2/g-(u-v)^2/(gm^2)}
\]
in the notation of that calculation, by projection
at the common mode. The output of
\rankfile{checks/quarticfarplaces.py}{\nolinkurl{checks/quarticfarplaces.py}} is as follows.
\[
\begin{array}{c|c|l}
 d&g&\text{two shorter lengths}\\\hline
 8&12&(6,8),\ (6,12),\ (6,18),\ (6,50),\
                                  12(2\pm\sqrt3)\\
 12&5&(6,24),\ (6,30),\ (8,10),\ (10,10)\\
 12&8&(6,12)
\end{array}
\]
In the quadratic case $a=1/3$, $b=2/3$ and the
common scale of these two lengths is twelve.
The preceding lemma puts both middle diagonal
entries in $\frac16\Z$. The argument of
Theorem~\ref{thm:quarticfarpair} applies without
change, with $c=0$ in the last congruence there.

\paragraph{A rational character of dyadic valuation one.}
Each rational length of multiplicity one in the
table has indicator evaluation greater than one. Suppose a rational
character has length of valuation one. Its block
has just one other factor, a totally ramified
completion with maximal projection, by
Proposition~\ref{li:conductor}. For local degree
$e$ and different exponent $\delta$ the partner's
codegree has valuation $(1+\delta)/e$ since the
dual lattice on this factor is the maximal ideal.
Two rational characters cannot pair here.
Indeed their indicator sum weighted by reciprocal
length would exceed their reciprocal mass, contrary
to Theorem~\ref{li:transfer} and Corollary~\ref{li:even}.

At $(12,5)$ both the dimension and the long pair
fields contain the unramified quadratic completion,
so neither can be the partner. At $(8,12),(12,8)$
the dimension field is totally ramified of degree
four with different exponent eight. Indeed all
three quadratic subfields are ramified. But $9/4$
is impossible for $v_2(E)$ since $E$ is quadratic.
The only remaining partner is the long pair.
It cannot serve twice. At $(6,8)$ its primitive
norm is one by the square test, so its valuation
is integral, whereas the required valuation at
conductor twelve is $3/2$.

For $(6,12)$ it follows that the six and the
long pair form a block. Its complement consists
of the dimension labels and the twelve. On the
twelve write $A,V$ for the corresponding diagonal
entries of the two forms. The indicator evaluation
is four, so Lemma~\ref{lem:quarticfarplaces} gives
\[
                A+4/12=V+16/12 .
\]
But $1+V-2A\ge0$ now requires $V\le-1$,
impossible by contraction since the dimension
coordinate of that column is nonzero.

\paragraph{The two tens.}
The sum of the indicator evaluations here is six.
If the rows are rational they must pair together,
again impossible by the mass identity.
If they are conjugate, write their two evaluations
as $3\pm b\sqrt5$, $b\in\Z$. Indeed the character
field has absolute discriminant dividing $100$
and the evaluations lie in $K$. The only possible
nontrivial real intersection is $\Q(\sqrt5)$.
The difference of the evaluations divided by ten
contributes $2b^2/5$ to the squared norm of the
indicator column at five. That norm is at most
$1/5$ by Theorem~\ref{thm:qsignedequalnorm}.
Thus both evaluations are three, contrary to
their squares being congruent to ten modulo two.
\end{proof}
\section{A transitive signed supplement and two small reciprocals}
\label{sec:quartictransitive}

Continue with even $N_K(D)$ and no positive conjugate.
Suppose that the signed supplementary lengths are
the four conjugates of a single $F$ of degree four,
largest at zero. By Theorems~\ref{thm:quarticordinaryend},
\ref{thm:qsignedbounded} and~\ref{thm:qsignedupper},
\[
        F<10^{16},\qquad x=q_0+q_j<10^{-20}
\]
for a least nonprincipal $q_j$. The remaining two
$q$ entries exceed $10^{-5}$ as in
Section~\ref{sec:quarticsignedbounded}.
Keep $r=1/F$, the signed indicator columns $y,z$,
their sums $Q,1-Q$ and $T=t+Q$.
Write $F=lV$ with $V$ primitive, $N_K(V)=m$,
$M=\Tr_K(1/V)$, so $t=1-M/l$.
Let $\beta$ be the value of $X_0$ at $F$.

\begin{proposition}\label{prop:quartictransitive}
We have
\[
  s=t=1/2,\quad Q=0,\qquad
  n:=\Tr_K(q\,j(\alpha))-s\in\tfrac12\Z,\qquad
  H_*:=\Tr_K(q\alpha\,j(\alpha))\in\tfrac12\Z.
\]
The following are the possibilities. We put the
conductor $d$ at $j$ first for an involution, and mark
a cyclic generator by $*$. Write $R_g=|\widehat r_g|^2$,
$Z_g=|\widehat z_g|^2$.
\[
\begin{array}{c|rr|l}
  &m&l&\text{values used}\\ \hline
 (8,5,40)&100&4&R_8=1/8,\ R_{40}=1/40\\
 (8,12,24),\ (12,8,24)&9&8&R_g=1/g\\
 (12,5,60)&900&2&R_{12}=1/12\\
 (8,16,16)&2&16&R_8=1/8,\ R_{16}+Z_{16}=5/32\\
 (8,16,16),\ (8,16,16)^*&8&8&R_{16}=1/16\\
 (5,20,20)^*&125&4&R_{20}=1/20
\end{array}
\]
In the penultimate row $n$ is integral at an
involution, and $H_*$ is integral if $n$ is not.
\end{proposition}

\begin{proof}
A direct Fourier estimate handles $95$ of the $98$ initial
height bounds. The rest of the argument uses $502$ linear \rankfile{checks/quartictransitive.json}{certificates}.
The list, construction and verification of the
inequalities are given in Section~\ref{sec:checks}.

\paragraph{Bounds.}
At $j$ use
\[
 \max(1/2,1-t,3t-1)\le T\le 2\sqrt{\nu/g}+10^{-8},
 \qquad t,Q\le\sqrt{\nu(g,4)/g}+10^{-8}
\]
by the pair estimates in Section~\ref{sec:quarticsignedbounded}.
Here $\nu=1$ and $g=d$ at an involution, and
$\nu=2$ with $g$ the faithful conductor at a generator.
Thus $d=5,8,12$ in the first case, and $g\le32$
in the second. Also $.26<t<.57$, using the individual
bounds at five and at the odd faithful conductors.
For a cyclic field with a generator take the order
$0,j,2j,3j$. Either orientation gives the same tests
below, since simultaneous complex conjugation of
the faithful coefficients of $r,z$ preserves the
moduli of both and of their sums and differences.

There are $98$ choices of field and type of $j$
from the list of Section~\ref{sec:quarticsignedupper}.
We first prove $F<N$, taking $N=10^4$ except at
the following involutions.
\[
\begin{array}{c|l}
 N&\\ \hline
 10^8&(5,8,40),\ (5,12,60),\ (5,13,65),\ (5,15,15)\\
 20000&(8,5,40)\\
 200000&(5,20,20)
\end{array}
\]

\paragraph{Fourier inversion at two positions.}
Put $A=q+y$, $B=r+z$, $v=2(A_0+A_j)$, so
$\sum A_i=T$ and $\sum B_i=2-T$.
The indicator class with its unit removed has squared norm at most seven. Hence the
squared deviations of $y,z$ from $q,r$, weighted by
$1/q_i,1/r_i$ respectively, sum to at most seven.
If $F\ge N$, Cauchy--Schwarz gives
\[
 v\le 4x+2\sqrt{7x},\qquad
 4B_0\le e_N:=8/N+4\sqrt{7/N}.
\]
At an involution, $T=v-\widehat A_\eta$ for the
nontrivial character $\eta$ with $\eta(j)=1$.
At a generator the faithful coefficient
$A_0-A_{2j}+\mathrm i(A_j-A_{3j})$ has real and
imaginary parts summing to $v-T$.

For each nontrivial character $\eta$ of conductor $g$
write $h_\eta=2/\sqrt g$, reduced to $\sqrt{2/g}$
at odd faithful conductors with quadratic conductor five,
where $\eta(2)=\pm\mathrm i$. Put $k_\eta=2$ for even $g$,
$4$ for quadratic $\eta$ with $g\equiv5\bmod8$,
and zero otherwise. By the Fourier estimates of
Theorem~\ref{thm:qsignedequalnorm} before deleting
any positions,
\[
 |\widehat A_\eta|^2+|\widehat B_\eta|^2+
 k_\eta|\widehat p_\eta|^2\le h_\eta^2.
\]
Indeed at $k_\eta=4$ we have $\eta(2)=-1$.
At $k_\eta=0$ use also $|\widehat p_\eta|\le1/\sqrt g$.

Take $a_\eta=18$ on the single mode used for $T$
at an involution, or $9\sqrt2$ on each of the two
faithful modes at a generator, and zero elsewhere.
Since $T\ge1/2+6(s-1/2)^2$ by Proposition~\ref{li:constant},
completing the square
gives $4T+9s\ge181/32$.
Fourier inversion at zero gives
\[
 2-T=4B_0-\sum_{\eta\ne1}\widehat B_\eta,\qquad
 s=4p_0-\sum_{\eta\ne1}\widehat p_\eta.
\]
With the two-position estimate for $T$ this gives
\begin{align*}
 28+181/32&\le14(2-T)+18T+9s\\
 &\le 14e_N+10^{-7}+\sum_{\eta\ne1}
 (14|\widehat B_\eta|+a_\eta|\widehat A_\eta|+9|\widehat p_\eta|)\\
 &\le 14e_N+10^{-7}+\sum_{\eta\ne1} C_\eta,
\end{align*}
where $18v+36p_0<10^{-7}$ since $p_0\le q_0\le x$,
and by Cauchy--Schwarz
\[
 C_\eta=
 \begin{cases}
 h_\eta\sqrt{196+a_\eta^2+81/k_\eta}&k_\eta>0,\\
 h_\eta\sqrt{196+a_\eta^2}+9/\sqrt g&k_\eta=0 .
 \end{cases}
\]
Rounding each radical contribution upwards on the
$10^{-9}$ grid contradicts this inequality in $93$
of the $98$ cases. The largest upper bound among
these $93$ is $33.653777813$ at $(5,12,60)$.

For two further involutions use the same inversion
without the $p$ term. At $(5,15,15)$ take $A,B$,
and at $(5,17,85)$ take $q,r$ alone. At conductor
five bound the sum of the two moduli by $\sqrt2$
times their joint bound. At each remaining mode
we need only the modulus on the second orbit.
The odd-conductor estimates give, respectively,
\[
\begin{aligned}
 2&\le e_N+10^{-7}+\sqrt{8/5}+2\sqrt{2/15}<2,\\
 1&\le 4/N+2x+\sqrt{2/5}+1/\sqrt{17}+1/\sqrt{85}<1.
\end{aligned}
\]

\paragraph{Linear tests.}
For the remaining three height bounds, and for
the finite calculation below, use the linear checks
of Proposition~\ref{prop:quarticordinarylarge},
retaining $r_0,z_0$ and the full indicator bound.
Merge $q_0,q_j$ and their indicator entries into
a third position and $p_0$ into position $j$,
preserving the sums.
The error in a coefficient of $q\pm y$ is at most
$2x+2\sqrt{8x}$, so after division by $g$ use
$10^{-7}$ slack on squared norms and $10^{-6}$
on inequalities involving absolute values.
For complex coefficients we may use just one component
in the latter. At odd faithful conductors with quadratic
conductor five use the two-sign estimates of
Theorem~\ref{thm:qsignedequalnorm}. At $17$ the
quadratic and faithful characters have values $1,-1$
respectively at two.
To test $F\ge N$ impose $r_0\le1/N$ and
$|z_0|\le\sqrt{8/N}$, rounding the latter
bound up on the $10^{-9}$ grid.

\paragraph{Ordinary length tests.}
For the involutions at $(5,8,40),(8,5,40),(5,20,20)$
the height bounds also use the ordinary
supplement. We detail how the proofs of
Sections~\ref{sec:quarticordinarylarge}--\ref{sec:quarticordinaryend}
apply here and again at specified lengths below.
The tests give $.2<s<.6$ and exclude a quartic
ordinary supplementary length as there.
The congruences in Proposition~\ref{prop:quarticordinarylarge}
apply unchanged, since the two signed norms
are divisible by the even field discriminant.
Repeat the tests for pairs and rational lengths,
allowing the single pair at five with two rational
lengths in both orientations of $(5,8,40)$ and
testing the same ranges for those lengths.
The remaining lists are
\[
\begin{array}{c|l}
 (5,8,40)&(4,12,12,12),\ (8,8,8,h),\quad h=8,16,24\\
 (8,5,40)&(8,8,8,8)\\
 (5,20,20)&\text{none}.
\end{array}
\]
At $(5,8,40)$ use Proposition~\ref{prop:quarticordinaryfields}
and Theorem~\ref{thm:quarticordinaryend} as follows.
For the residue argument with $s=9/16$, $t=7/16$
we have $T=7/8$. The bounds $P_8>.271$ and
$B_8>.621$ still follow, since
$4(r_0+|z_0|)<.00114$ at $F\ge10^8$.
They contradict $B_8^2+2P_8^2\le1/2$.
Likewise $R_8=0$ would imply
$2(r_j-r_0)>.36$ by the bound at five, whereas
$|\widehat r_{40}|\le1/\sqrt{10}$.
These were the only uses of the size of $F$.
In the other orientation a split of the two
signed orbits into different dyadic residues
would require $t=1/2$ and $Q=t$, impossible
by the bound on $T$. The argument for four
eights needs no condition on $R_8$. The
discriminant leaves two quadratic pairs or four
rational rows, and on rational rows $\gamma=1$
by the trace. Thus the same exclusions apply.

\paragraph{Rays and indicators.}
Generate primitive rays with all bounds $N$ as
in \cite[\S10.5]{R7}. Require strict maximality
at zero, $lV\le N$, $.26<t<.57$ and
$\disc K\mid ml^4$. At every mode require
$gR_g\le(g,4)$ and at $j$ add $t^2/\nu$ to $R_g$
with the stated slack. Use the linear checks
first on a ray over the entire remaining interval
for $t$, then on individual scales, binding
$r=(1-t)/(MV)$. For the binding of $r$ or
$z$ the coefficients of $1/V$ or $c/V$ are
enclosed to ten steps on the $10^{-20}$ grid,
testing the endpoints by exact field signs.
Here $c$ is the signed indicator evaluation at $F$.

Enumerate $c\in\mathcal O_K$ using
\[
       \Tr_K(c^2/V)\le8l,\qquad c^2\equiv lV\pmod2.
\]
The congruence follows by squaring the sum of
the eight real character entries. In an integral
basis use successive completion of squares in the
positive trace form, reducing the basis by integral
subtractions and permutations. Set $z=c/F$ and
$Q=1-\Tr_K z$. Test the constant bounds
$1\ge Q\ge|2t-1|$, $T\ge1/2$ and
$Q^2/t+\Tr_K(c^2/F)\le8$, the separate tests
on $Z_g$ and $|\widehat r_g\pm\widehat z_g|^2$
and then the linear checks with $z$ specified.
At $j$ the separate tests include the terms
$Q^2/\nu$ and $(t\pm Q)^2/\nu$, respectively.
The counts are
\[
\begin{array}{l|r}
  \text{rays, then through the reciprocal tests}&25026,\ 178\\
  \text{scales through the reciprocal tests}&538\\
  \text{rays after the interval test, scales after individual tests}&37,\ 44\\
  \text{indicator choices before and after linear checks}&75,\ 56\\
  \text{ray and scale choices}&18 .
\end{array}
\]
Repeat the ordinary length tests above on seven
of the last choices. At $(5,8,40)$ the pairs
$(m,l)$ are
\[
 (25,24),\ (25,76),\ (25,80),\ (4,200),\ (4,210),\ (4,220),
\]
all with $t\ne7/16$ and $R_8>0$ by direct check.
At $(8,5,40)$ take $(4,30)$.
Use the specified $t,r$, adding $z$ at $(25,24)$
and if necessary taking $6\le ls\le18$ integral
there. Indeed $T\le3/4$ there, $T\ge1/2+6(s-1/2)^2$,
and $l(1-s)=\Tr_K(\beta/V)$ is integral by primitivity.

\paragraph{Two exceptional values of $t$.}
At $(5,15,15)$ one choice has $m=1$, $l=15$
and $R_{15}=1/15$. By Theorem~\ref{li:transfer}
the ordinary supplementary lengths are the same
four odd lengths. Thus $O_{15}\ge1/15+|\widehat p_{15}|^2$,
contrary to the ordinary projection, since $p$
has degree four.

At $(8,12,24)$ one choice has $m=1$, $l=12$,
$t=Q=1/3$ and $R_{24}=1/6$. Hence both
$\widehat q_{24}$ and $\widehat p_{24}$ vanish.
The integral trace of this field is divisible by
four, as is checked on an integral basis. Thus
$3s,3n,3H_*$ are integers by the unit coefficients
of $X_0,X_j,X_0 X_j$, since $V$ is a unit.
Put $J=p_0+p_j$. We have
\[
 |2J-s|^2\le(2-\sqrt8(T-10^{-8}))/8,\qquad
 (2J-4p_0)^2=|\widehat p_{12}|^2\le1/6.
\]
This forces $s=1/3$ and $J>.1$.
Write $\alpha=(a,A,B,C)$ in the order $0,j,i,k$.
We have $A>10^{18}$, $B,C<10^5$,
$|q_i-q_k|=q_j-q_0$. Hence
\[
  -1/3<n=(q_i-q_k)(C-B)-(q_j-q_0)(A-a)\le0.
\]
But $n=0$ gives $H_*<t$ by the variance
identity in Proposition~\ref{prop:quarticsignedvariance},
since $0<a+A-B-C<A-a$. This is impossible.

\paragraph{The half masses.}
The other nine choices are precisely of the
types displayed in the statement, one type
at $m=2$ occurring twice. Direct substitution
gives $t=1/2$, $Q=0$ and the displayed modes.
Thus $3L\le1+t+Q$ forces $s=1/2$ and mean
reciprocal $1/8$ in each ordinary supplementary orbit.
For the last congruences take $\beta$ modulo
$l\mathcal O_K$ with $\Tr_K(\beta/V)\equiv l/2\bmod l$.
For both generators when applicable, use
\[
       ln\equiv-l/2-\Tr_K(j(\beta)/V),\qquad
       lH_*\equiv-\Tr_K(\beta\,j(\beta)/V)\pmod l .
\]
The congruences follow from the same unit
coefficients, and the traces are integral by
primitivity. Taking each basis coefficient from zero
to $l-1$, with $l\le16$, proves the assertions.
\end{proof}
\section{Half masses on the two signed orbits}
\label{sec:quartictransitivehalf}

\begin{proposition}\label{prop:quartictransitivehalf}
In Proposition~\ref{prop:quartictransitive} the
element $j$ is an involution with $d=8$. Only
$(8,12,24)$ and $(8,16,16)$ remain, with $m=9,8$
respectively. The ordinary supplementary lengths
are all eight, with one possible exception at
$(8,12,24)$, namely
\[
                   8,\ 8,\ 4(3+\sqrt3),\ 4(3-\sqrt3).
\]
\end{proposition}
\begin{proof}
Keep $x=q_0+q_j<10^{-20}$ and use
$\alpha=(a,A,B,C)$ in the same order as
$q=(u,v,y,z)$, now denoting the other two
entries of this last column by $y,z$.
We have $a<1$ strictly least, $B,C<10^5$,
$n\ge0$ and $H_*\ge1/2$, since $n>-1/2$ and $H_*>0$.

\paragraph{Generators.}
Take cyclic order and put
$p=(ua,J,w,k)$, $Z=y-z$. As in
Section~\ref{sec:quarticsignedcycle}, $n\ge0$
gives $y>z$ and $C>B$. For the faithful
conductor $b$, the projection gives
\[
 w^2+(J-k)^2\le
 \frac12\left(\frac4b-R_b-\frac{1/4+Z^2}2\right)+10^{-8}
 =:M_b .
\]
In particular $M_b\le.031251$ and $J>.07$
by $J+k+w=1/2-ua$. Thus $A>B$ and the identity
of that section gives
\[
 H_*= B(1+n-B/2)-(B-a)\big(u(A-B)+z(C-B)\big).
\]
It follows that $n\ge1/2$. Also
$n\le Z/(2z)$, whence $Z\ge(1/2-x)n/(1+n)$.
At $b=20$ this gives $n=1/2$ and $w<.075$,
contradicting $1/2\le H_*<B(1+n)$ with $B=w/y$.
At $16$ and $n=1/2$ we have $w<.157$ and
$B<.472$, again impossible since then $H_*\ge1$.

Thus $b=16$, $n\ge1$ and $.24999<Z<.354$.
Consequently $w<.126$, $J,k<.313$, $B<.337$,
$y<.427$ and $.07299<z<.126$.
The identity
\[
                 1/2+n=uA+vB+yk/z+za
\]
gives $n<2$ since $uA\le J$. The only possibility
is $n=1$, since $H_*\ge1$ if $n=3/2$.
Now $B>1/4$ gives $w>.0937$ and hence
$|J-k|\le\sqrt{M_b-w^2}<.084$. Since
$J+k<.4063$, we have $J,k<.2452$.
Using $uA\le J$ and $y<1/2-z$ in the identity gives
$1.5<.1226/z+z+10^{-15}$. The right side is
decreasing for $0<z<.126$ and is below $1.5$ at
$.087$. Thus $z<.087$, so $Z>.325$ and $w<.07$,
a contradiction.

\paragraph{Involutions.}
Order the last two entries with $y\le z$ and put
\[
 J=p_0+p_j,\qquad Z=z-y,\qquad W=B-C.
\]
Since $|\widehat p_d|=|2J-1/2|$, the table and
the projections give
\[
 \begin{split}
 d=12 &: O_d<10^{-8},\\
 d=8,\quad R_8=1/8 &: O_d<.06250001,\\
 d=8\ \text{in general} &: O_d<.073224
 \end{split}
\]
by $2O_d+(1/2-2x)^2+R_d\le4/d$ and
$dO_d+\sqrt d(1/2-2x)\le2$.
In particular $J>.1146$, so $A>10^{18}$.
If $n=0$ the variance identity gives
$H_*<1/2$ as before. Thus
\[
              ZW=n+(v-u)(A-a)\ge1/2 .
\]
We have $Z,W>0$. Writing $m'=1/2-x$ and using
$xaA\le2JC$ gives
\[
 \frac{m'}2\le m'H_*\le
        (1/2-J-yW)(1/2+J+zW).
\]
Here $m'C=1/2-J-yW$ and $m'B=1/2-J+zW$.

The three bounds in each column of the next
table cannot hold simultaneously.
\[
\begin{array}{c|rrrr}
 J\ge J_0&.124999&.1146&.132&.22\\
 n\ge n_0&1/2&1&1/2&1/2\\
 Z\le Z_0&.2879&.332&.292&.354
\end{array}
\]
Indeed the last display requires
\[
  J_0^2-10^{-8}+(.49999J_0-Z_0/2)W+
              (.49999^2-Z_0^2)W^2/4\le0,
\]
but its left side is positive and increasing
from $W=n_0/Z_0$.

At each other even mode $g$ we have
\[
            2O_g+Z^2+R_g+Z_g\le4/g+10^{-8}
\]
by averaging the two signs and omitting the
squared indicator coefficient on the first orbit.
At $d=12$ this gives $Z<.354$ using $g=24$ or
$60$, contrary to $J>.22$. At $(8,5,40)$
we have $J>.124999$ and $Z^2<.075001$, impossible.
At $(8,16,16)$ with $m=2$ we again have
$J>.124999$, hence $Z>.2879$ and
$2O_{16}+Z^2<.093751$. But
$O_{16}\ge(J-2p_0)^2$, a contradiction.

\paragraph{The ordinary lengths.}
Write $P_g=|\widehat p_g|$. By Parseval
\[
          \sum_g P_g^2=4\sum_i p_i^2-1/4>.08333,
\]
where we sum over the three nontrivial characters,
since $p_0<10^{-20}$. At $(8,16,16)$ with $m=8$
we have $n\ge1$, so $Z>.332$ and
$O_{16}<.03864$. Hence $J<.197$,
$O_8-P_8^2<1/16$ and $\sum_g(O_g-P_g^2)<.068$.

At $(8,12,24)$ we have $J>.124999$, $Z>.2879$
and $O_{24}<.022$. Also $Z<.354$ so $J<.22$,
and $O_8-P_8^2<1/16$.
Use $\sum_g O_g<.250001-Z^2$. For $Z<.292$
we have $J<.132$ and
$\sum_g P_g^2\ge4(J^2+(.5-J)^2/2)-.25-10^{-8}>.09$.
Thus in both ranges of $Z$,
\[
                      \sum_g (O_g-P_g^2)<.082 .
\]

The ordinary supplementary mean is $1/8$ on
every orbit. In a quartic orbit all four reciprocals
exceed $.001$, since otherwise their contribution
to the last sum is at least
$4(.001^2+.499^2/3)-.25>.082$.
Enumerate the quartic orbits below $1000$ as in
Proposition~\ref{prop:quarticordinarylarge}, with
reciprocal sum $1/2$. At $(8,12,24)$ the
supplementary cost at $24$ always exceeds $.022$,
and at $(8,16,16)$ at least one of the costs
at $8,16$ exceeds $.074,.039$ respectively.
This is the last test in
\rankfile{checks/quartictransitive.py}{\nolinkurl{checks/quartictransitive.py}}.

For a quadratic length pair the cost at its
mode is $V'/(8(V'+4))$ in the notation of
Proposition~\ref{prop:quarticordinarylarge},
writing $V'$ for the ratio plus its inverse
minus two. At eight this is at least $1/16$.
At $24$ the least $V'$ is eight, also too large.
At twelve $V'=2$ or $V'\ge12$, by the units of
$\Q(\sqrt3)$. Thus at most one pair occurs, at
twelve with $V'=2$. Its reciprocal sum $1/4$
gives the displayed lengths.
\end{proof}
\section{The last ordinary rows at a transitive signed supplement}
\label{sec:quartictransitiveend}

\begin{theorem}\label{thm:quartictransitiveend}
In the setting of Section~\ref{sec:quarticsigned},
if $N_K(D)$ is even, every signed supplementary
codegree is rational or quadratic.
\end{theorem}
\begin{proof}
Otherwise apply Proposition~\ref{prop:quartictransitivehalf}.
The ordinary eights have real character fields
unramified away from two. As in
Proposition~\ref{prop:quarticordinaryfields} the
only nontrivial choices are $\Q(\sqrt2)$
and $\Q(\zeta_{16})^+$. A single quartic orbit
of eights is impossible. The mean of its rows
is integral since $\Tr(\mathcal O_{\Q(\zeta_{16})^+})
\subset4\Z$, by the power basis in
$\zeta_{16}+\zeta_{16}^{-1}$. It has squared
length two, has unit entry one and is perpendicular
to the positive Perron row, giving a second invertible.

\paragraph{A common residue.}
The two remaining dimension fields are totally
ramified at two, as are the fields of all ordinary
supplementary characters, including $\Q(\sqrt3)$
if present. Thus each of the two signed orbits
has a single residue. They have the same one by
Theorem~\ref{li:transfer} and Corollary~\ref{li:even}, since otherwise
$Q=t$, whereas $Q=0$. The ordinary characters
have this residue too.

Suppose first that $4(3\pm\sqrt3)$ occur.
Their rows are $c\pm d\sqrt3$ with integral
$c,d$. By orthogonality
\[
       \|c\|^2=6,\qquad \|d\|^2=2,\qquad c\cdot d=2 .
\]
Thus $c-d$ has squared length four and unit
entry one. If the two eights are a quadratic pair
$a\pm b\sqrt2$, then $\|a\|^2=4$ and
$a\equiv c-d\bmod2$. The vector $(a+c-d)/2$
would again give a second invertible.

For two rational eights consider the evaluations
of $V_0$ on the four supplementary characters.
Write them as $A,B,X\pm Y\sqrt3$, totally positive
with integral coefficients. The sum of evaluations
divided by corresponding lengths is
\[
              (A+B)/8+(X-Y)/4<1
\]
by the ordinary induction row sum and positivity
on the Perron orbit. Hence $A,B,X-Y$ are odd,
since they have the same parity. Throughout this
proof an odd evaluation of $V_0$ on a rational
row implies
\[
                 v_2(D)=v_2(E)
\]
by reduction against the signed dimension value
$E/D$, normalizing $v_2(2)=1$. Thus $v_2(N_K D)$
is even here by Lemma~\ref{lem:qsignedjoint},
since $N_K F=9\cdot8^4$. But then the discriminant
test of \cite[Lemma~2.3]{R7} fails. The dimension
field has square discriminant and the supplementary
factor $8^2\cdot96/12$ has odd valuation.

\paragraph{Four eights.}
Two quadratic pairs are impossible by the same
mean-row argument as in
Theorem~\ref{thm:quarticordinaryend}.
The evaluations of $V_0$ on these eights are one,
by the projection and ordinary first moment in
Proposition~\ref{prop:quarticordinaryfields}.
This part of that argument uses only the common
residue and the four lengths.
In particular $v_2(D)=v_2(E)$, since there is
a rational row.

If all four are rational, the four-eights
argument in Theorem~\ref{thm:quarticordinaryend}
gives determinant $64$ for $\ker\FPdim$ and
$v_2(D)=3$. Indeed the supplementary signed label
acts by one by its trace, so
\eqref{eq:qordinaryeven} applies without any bound
on $F$. By \cite[Lemma~2.5]{R7} this would require
$v_2(\disc K)\le6$, whereas it is eight or eleven.

With one quadratic pair and two rational rows,
$v_2(N_K D)$ is odd at $(8,12,24)$ by the same
discriminant test, again impossible. We are left
with $(8,16,16)$. Here
\[
              v_2(E)\ge v_2(F)=15/4
\]
since $F$ divides $E$ and $N_K F=8^5$.
Write the rows as $\chi,\xi,a\pm b\sqrt2$
with $\chi,\xi$ rational. The four odd positions
of $a$ are the common odd support of $\chi,\xi$.
Indeed $\|a\|^2=4$ and its unit entry is one.
Each integer eight has one further entry $\pm2$,
in distinct positions as in the proof of
\eqref{eq:qordinaryhalf}.

Write $L$ for the forgotten ordinary class of the
label for $\chi$. Its two signed values are $E/8$
and $F/8$, by rationality and the trace as above.
Its ordinary Perron value is $D/8$. Therefore
\[
               W=\sum_{g\in G} U_g-4L
                       \in 2R\cap\ker\FPdim ,
\]
since the simultaneous signed class vanishes
on both factors. The sum of the units acts by
four on every supplementary row. The two
evaluations of $L$ at $a\pm b\sqrt2$ coincide,
by symmetry on induction labels and rationality
of $\chi$. At the extra position of $\chi$,
orthogonal expansion of $W$ thus gives
$\pm(1-\chi(L))$. But $\chi(L)$ reduces to
$E/8$, hence is even. This contradicts $W\in2R$.
\end{proof}
\section{Two octic fields of conductor 120}
\label{sec:octpair120}

\begin{theorem}\label{thm:octpair120}
Neither $\Q(\zeta_{15})^+(\sqrt2)$ nor
$\Q(\zeta_{15})^+(\sqrt6)$ occurs in
Theorem~\ref{thm:octthird}.
\end{theorem}

The two fields have the same inertia group at
two. We use the first three squares of a rotation,
then a relation between the local spectra of two
different characters at three. For the arithmetic see
\rankfile{checks/octpair120.py}{\nolinkurl{checks/octpair120.py}}. This \rankfile{checks/octpair120.py}{program}
builds \rankfile{checks/octpair120.cc}{\nolinkurl{checks/octpair120.cc}} and reads
the final inequalities from \rankfile{checks/octpair120.txt}{\nolinkurl{checks/octpair120.txt}}.

Keep $p,y,z,E_*,A,A_2$ as in
Section~\ref{sec:oct105165}. Put
\[
 x=2\cos(2\pi/15),\quad F=\Q(x),\quad
 s=\sqrt d,\quad K=F(s),\qquad d=2,6 .
\]
Use $\sigma,\tau,\xi,\chi$ as in
Section~\ref{sec:oct105165}, now with
$\sigma s=s$, $\tau s=-s$. In particular
$\sigma$ acts on $F$ by the eighth power, and
$\sigma^a\tau^b$ has index $2a+b$. The action
$\theta$ of two on the odd level, fixing the
dyadic roots, has index $6,7$ respectively.
The modes up to conjugation are as follows,
with $f$ their multiplicities.
\[
\begin{array}{c|ccccc}
 i&1&2&3&4&5\\
 \eta_i&\chi&\xi&\xi\chi&\xi^2&\xi^2\chi\\
 d_\eta\ (d=2)&8&15&120&5&40\\
 d_\eta\ (d=6)&24&15&40&5&120\\
 f&1&2&2&1&1
\end{array}
\]
Call modes $2,4$ unramified and $1,3,5$ ramified,
referring to the dyadic character $\lambda$.
On the latter it is the quadratic character of
discriminant $8,-8$ respectively. Write
\[
  \varepsilon=1,-1,\quad \omega=1,\mathrm i,\quad
  t=\omega\sqrt2,\quad \alpha=st/2=1,\sqrt{-3}
\]
in the two cases. In particular $t^2=2\varepsilon$.

\subsection{Weights and residue characters}

Put $\phi_i=\sigma^i x$ for $0\le i<4$.
These are an integral basis of $F$ of trace one,
as is seen by changing from powers of $x$.
We have $\sum\phi_i=1$ and
$\sum(-1)^i\phi_i=\sqrt5$.
The dyadic place in $F$ is unramified of degree
four. Use the $\phi_i$ followed by the $s\phi_i$
as basis of $\mathcal O=\mathcal O_K\otimes\Z_2$,
since $s^2-d=0$ is Eisenstein at this place.

Let $r_2,r_4$ denote the expectations of $S_2$
on the two unramified modes. We have $r_4<1$.
Otherwise the fourth mode is fixed by the local
group, and $\widehat y_5=-\widehat p_5$.
Use inversion of $2p+y$ at zero and
Section~\ref{sec:octthird} to get
\[
 3-10^{-9}
  \le \frac1{\sqrt5}+\frac2{\sqrt3}
       +\sum_{i=1,3,5}\frac{2 f_i}{\sqrt{d_{\eta_i}}}
  <2.991.
\]
If the residue field of $A_2$ had degree greater
than one, it would contain $\F_4$. Thus the
geometric classes would distinguish the two
restrictions to $\Q(\sqrt5)$, and by
Theorem~\ref{li:invariance} their sums would give
$r_4=1$. Consequently $A_2$ has scalar residue.
Every forgotten dimension lies in $A_2$ locally,
so all induction labels lie in the geometric
block of the vacuum in the center.

Take $T=\Tr_{K/\Q}/2$ and write
\begin{equation}\label{eq:120weight}
 q=2^e,\qquad \beta=2qp=s^j W,\quad j=0,1,\quad
 W\in\mathcal O^\times,\qquad
 h=v_2([\mathcal O:A_2])=4e-2-2j>0 .
\end{equation}
Indeed the different has exponent three at $s$,
and $v_2(\disc K)=12$. By the duality
$A_2^\vee=pA_2$ the conductor is
$s^{2e-1-j}\mathcal O$, containing $q\mathcal O$.
Since $U_g=g\beta/\beta\in A_2^\times$ we have
$W\equiv1\bmod s$ and
\begin{equation}\label{eq:120mom}
       T(\beta)\equiv T(\beta U_gU_l)\equiv0
                          \pmod q\qquad(g,l\in G).
\end{equation}
These congruences use only $W$ modulo $q/2^j$,
since $T(s\mathcal O)\subset2\Z_2$.

We enumerate weights as in
Section~\ref{sec:oct105165}. The ideal of $\beta$
is invariant. The ramification indices at $2,3,5$
are $2,2,4$. The routine \rankfile{checks/octpair120.py\#L117}{\texttt{coeff}} lists
$-1$, generators of the three radical ideals,
and seven units. Use the characteristic polynomial
tests and number the nonempty products of the
eight signed units as in Section~\ref{sec:oct105165}.
For $d=2$ the totally positive products have indices
$14,241,255$, and those which are squares modulo
four have indices $15,226,237$.
For $d=6$ the two lists are $14$ and $15$.
Thus the signed units generate a subgroup of odd
index. Form the products using exponents
below the respective indices, and exponents zero
or one on each signed unit. Require total positivity
and Hasse invariant $+1$ of the weighted trace
form at three and five, using leading principal
minors as before. This leaves twenty products for
each field, up to a positive rational factor and
a global unit square.

For each product divide out $s^j$. Take fifteenth
powers modulo sixteen and multiply by the group
generated by thirtieth powers of the seven units,
normalizing the first coordinate to one. As in
Section~\ref{sec:oct105165}, this suffices since
the residue field has multiplicative order fifteen,
and taking fifteenth powers is invertible on the
residue-one units modulo sixteen. At each precision
$q/2^j$ through sixteen apply \eqref{eq:120mom}.
Continue beyond sixteen with arbitrary normalized
lifts, testing at each step. Keep representatives
of the spans of the translates of $W$ as before.
Equivalently one makes invertible group-ring
changes on $\beta$, since the signs from $s^j$
can be absorbed into the coefficients. The quotient
of the new weight by the old is an $A_2$-unit,
also allowing the error in the conductor.
At $e=7$ both fields have no candidate for either
$j$, bounding all higher valuations. For $j=1$
and $e\ge4$ we also find $W\equiv1+s\bmod2$.
This is preserved by the changes of representative.

For $d=2$, $j=1$ keep two extra signs whenever
available. Reduce $U_\tau^2,U_{\sigma\tau}^2$ at
three. Record a pair of signs if both are scalar
$1$ or $-1$ at both places with the same respective
values. This can be checked by sixth powers of
the ratios modulo three, since the ramification
index is two. Here the displayed basis of $K$
is integral also at three. Record these signs
for the initial products before dividing by $s$,
and for the squares of the unit generators.
Odd powers preserve the signs. In particular
the passage to fifteenth powers above works
also for the combined data, the normalized
dyadic unit and these signs. Keep all possibilities
on identifying weights by their spans or lifting
them, allowing unrestricted values when no pair
is recorded.

When both signs are recorded, $g\mapsto U_g^2$
in the residue fields is a character by the cocycle
identity. For the three nontrivial cases set a
flag $f'$ as follows.
\[
 \begin{array}{c|ccc}
 f'&1&2&3\\
 (U_\tau^2,U_{\sigma\tau}^2)&(-,-)&(+,-)&(-,+)\\
 \text{character }\psi&\chi&\xi^2&\xi^2\chi
 \end{array}
\]
In fact $\psi$ is constant on the induction
positions in each geometric block of the center
at three. If $i,ih$ lie in one block, then
$i(U_l)=ih(U_l)$ in the residue field for every
$l$, using the central label $A_l$. Thus
$i(U_h)=il(U_h)$ there for every $l$. In
particular $i(U_h)\in\F_3^\times$ by Frobenius,
so $\psi(h)=1$. It follows that the local group
at three fixes the mode of $\psi$, by the class
sums of Theorem~\ref{li:invariance}. Moreover,
the local spectral projections at three have the
same expectations on any two modes differing by
$\psi$. Indeed they are block diagonal by
Corollary~\ref{cor:localgraph}, and the vectors on each
block differ by a constant sign.

\subsection{Vacuum rows and possible orders}

Put $C=S_2$, $R_m=S_2T_2^m S_2$, $V=R_2$ and
use $w(a),P$ of Section~\ref{sec:oct48}.
For $m=2,4,8$ take the coefficients of $P R_m w(a)$
in powers $\zeta_m^l$, $0\le l<m/2$, over the odd
cyclotomic field. Use one coefficient for $PCw(a)$.
We apply \eqref{eq:80par} with
\[
                         Q(a)=\theta^{-1}(a^2).
\]
Indeed removing the odd Weyl matrix leaves the
diagonal acting on inputs by $\theta$ at the
second rotation and its successive powers at the
higher rotations. We use the congruences at all
translates of basis rows of $A_2$. As in
Section~\ref{sec:oct80}, the odd diagonals commute
with the local action and the dyadic diagonal
carries all the compressed columns to those for
the translated input. Here its permutation on
induction is an involution or the identity, and
the square of its parameter is one modulo eight.

Each vacuum row on induction has the form
\begin{equation}\label{eq:120row}
  c_{\sigma^a\tau^b}=\frac{h_a+(-1)^b t l_a}{2q},
       \qquad h_a=h_{-a},\quad l_a=l_{-a}.
\end{equation}
For $R_m$ sum such rows with the factors
$\zeta_m^l$, with separate $h_a,l_a$ for each
coefficient. To see this, the induction matrices
commute with the diagonals in compression by the
same calculation. They are symmetric circulants.
Their entries are dyadic cyclotomic, and under a
dyadic power $u\equiv1\bmod m$ the vacuum row
is translated according to the action on $t$,
by the Galois calculation of
Section~\ref{sec:oct48}. Thus the sum in each
$\tau$-pair and the difference divided by $t$
belong to $\Q(\zeta_m)$. Expanding gives
\eqref{eq:120row} with rational coefficients.
On an input $a+s b$, $a,b\in F$, the corresponding
vacuum coefficient multiplied by $q$ is
\begin{equation}\label{eq:120eval}
           \sum_i h_i\sigma^i a+
                    2\alpha\sum_i l_i\sigma^i b.
\end{equation}

All $h_i,l_i$ are integers. There are no odd
denominators by Theorem~\ref{thm:localintegral}.
For $C$, Lemma~\ref{lem:localentry} gives
$h_i$ odd if $j=0$, and $h_i$ even and $l_i$
odd if $j=1$, since the numerator in
\eqref{eq:120row} has $t$-valuation $j$.
For the remaining rows use \eqref{eq:80par}
on $q\mathcal O$. The coefficients are even
there, inductively using $Q^r(qa)=q^{2^r}Q^r(a)$
as in Section~\ref{sec:oct80}. Test $q\phi_0$
and $qs\phi_0$ in \eqref{eq:120eval}, giving
$h_i$ even and $l_i$ integral. Also $\sum h_i=q$
for coefficient zero, and is zero for all other
coefficients.

Encode each row by
\[
   \Phi=\frac1q\left(
      4\sum l_i,\ h_0-h_2,\ 4(l_0-l_2),\
      h_0-2h_1+h_2,\ 4(l_0-2l_1+l_2)\right).
\]
On the unramified modes take $\Phi(C)=r,\Phi(V)=v$.
On the ramified modes take $\Phi(C)=X,\Phi(V)=2Y$.
Indeed the Fourier sums of the rows are $\Phi$
on unramified modes and $\omega\Phi/\sqrt8$ on
ramified modes. This also gives \eqref{eq:80vac}
for the higher rotations using $\omega\Phi$ at
ramified modes.

For the row of $C$ form
\[
     \gamma_C=\sum_i h_i\phi_i+
             \frac{2s}{d}\alpha\sum_i\varepsilon^i l_i\phi_i .
\]
Here $\alpha$ in the dyadic completion belongs to
the unramified quartic, with
$\sigma\alpha=\varepsilon\alpha$ locally. For
$d=6$ choose a place giving $\alpha=3c\sqrt5$
where $15c^2+1=0$ and $c\equiv1\bmod4$.
We have $g\gamma_C/\beta\in A_2$ for every $g$.
In fact pair \eqref{eq:120eval} with $\phi_k$
under the trace of the unramified quartic.
By symmetry the first term pairs $a$ with
$\sigma^k\sum h_i\phi_i$, and the second pairs
$b$ with $2\alpha\sigma^k\sum\varepsilon^i l_i\phi_i$.
Use also the translates of the input by $\tau$.
This gives $T((g\gamma_C)A_2)\subset q\Z_2$
as required. Since $\gamma_C/s^j$ is a unit by
the parities, \eqref{eq:120mom} applies also to
$\gamma_C$.

Pair the representatives for $\beta$ and $\gamma_C$
and start with the order
\[
    R=\Z_2[g\beta/\beta,g\gamma_C/\beta:g\in G]
                         +s^{2e-1-j}\mathcal O.
\]
Again it suffices to use one representative per
translate span for each numerator divided by $s^j$.
Enlarge by index two until index $2^h$ in
$\mathcal O$, testing scalar residue, ring closure
and $T(\beta R R)\subset q\Z_2$ at each step,
as justified in Section~\ref{sec:oct48}. If
$r_2=1$ we additionally require
\[
           (\beta+\tau\beta)-\sigma^2(\beta+\tau\beta)
                                   \in2q\mathcal O .
\]
Indeed $C$ fixes $e_0+e_\tau-e_{\sigma^2}-e_{\sigma^2\tau}$
on induction. Its $S$-image is integral by application
of $S_*$, giving the test at the vacuum. This
condition is preserved by the group-ring changes
and by the allowed errors in $\beta$.

\subsection{Masses, parity and the last norm test}

For modes $2,4$ let $t_i$ be the squared mass
through $E_1$, and put $u_i=2t_i-v_i$.
For modes $1,3,5$ let $a_i,b_i$ be the masses on
$E_3,E_4-E_3$, and put $s_i=a_i+b_i$.
In the notation of Section~\ref{sec:oct80} use
\[
\begin{gathered}
 \max(r,-2r,v)\le t_i\le(1+v)/2,\qquad
                -1/2\le r\le1,\quad -1\le v\le1,\\
 |X_i|\le a_i,\qquad |Y_i|\le b_i,\qquad s_i\le1.
\end{gathered}
\]
For example in enumerating the $C$ row,
$0\le h_1\le3q/8$ and $|h_0|\le q$ by Fourier
inversion, while $|l_i|\le q/4$ for every $i$.
Use the three Gram forms of that section on the
compressed columns $PCw,PVw$, now summing the
unramified contribution over both modes and using
$d_2=8$ on the remaining ones. Thus for the forms
$Q_\eta$ of Section~\ref{sec:oct48}, the coefficients
at the nonconstant modes in the three forms are
\[
\begin{array}{c|ccc}
        &C,C& V,V & C,V\\\hline
  2,4   &(t_i+r_i)/2&u_i&r_i\\
  1,3,5 &a_i/8&b_i/2&0 .
\end{array}
\]
Require integral pairings at two among
\[
       PCw(a),\qquad (PVw(\theta a)-PCw(a^2))/2
\]
for a basis of $A_2$ and all translates, by
\eqref{eq:80par}. As in Section~\ref{sec:oct80}
the masses are dyadic. Multiply the Gram conditions
by $128$ and use the columns
\[
 t_2,t_4,a_1,b_1,a_3,b_3,a_5,b_5,\quad
                       r_2,r_4,v_2,v_4,1 .
\]
Adjoin $128q$ times each coordinate row of the four
expectations, and $128$ times the constant row.
Whenever used, the span modulo $2^{22}$ contains
$128\cdot256$ times every coordinate row, hence
also over $\Z_2$ by lifting. Thus all eight masses
are multiples of $1/256$.

Use $\Phi$ at indices zero and one of $R_4$,
denoted by $N,M$, and at indices one and three
of $R_8$, denoted by $J,K'$. From the calculations
of Sections~\ref{sec:oct48} and~\ref{sec:oct80}
we have on the unramified modes
\[
     2u_i-1\le N_i\le u_i,\qquad |M_i|\le1-u_i,
                         \qquad |J_i|+|K'_i|\le1-u_i .
\]
On the ramified modes use
\[
 \begin{split}
   |N_i|,|M_i|&\le\sqrt8(1-s_i),\\
   J_i-\varepsilon K'_i&=4(a_i-b_i),\qquad
   |J_i-2(a_i-b_i)|\le2(1-s_i).
 \end{split}
\]
Indeed at $R_8$ use
$\lambda(u)=(\zeta_8^u-\varepsilon\zeta_8^{3u})/
(\omega\sqrt2)$ for odd $u$. The diagonal $D_2(-1)$
acts by $\varepsilon$ and $\omega^2=\varepsilon$,
giving the signs here. Only the two coefficients
of $R_4$ and the two odd ones of $R_8$ are required
in \eqref{eq:80par} through these indices.

Use two tests from the local multiplication
matrices. For an induction label $A_h$ let $H$
be the diagonal of Lemma~\ref{lem:localrotation}.
On induction its entries are $c_{i-h}/c_i$ using
the $C$ row of \eqref{eq:120row}. For every
integral vector $w$ on induction supported in
Fourier space on $r=1$, including the constant
mode, require on induction
\begin{equation}\label{eq:120second}
                       V H w\equiv C H^2 w\pmod2 .
\end{equation}
Indeed $C$ and $V$ fix $w$, as in \eqref{eq:oddlocalpar}.
Use the constant vector and, if $r_2=1$, sums of
two adjacent $\tau$-pairs, whose alternating
component is zero.

For $d=2$ suppose all $u_i,s_i$ are one. Then
the induction compression of $R_4$ is the
projection onto $\tau$-invariants. Indeed on
unramified modes the vector lies in $E_2$, so
is fixed by $R_4$. On ramified modes $N_i=M_i=0$.
For any integral $\tau$-invariant vector $w$ on
induction supported on $v=1$ we require on induction
\begin{equation}\label{eq:120fourth}
                    R_4 H w\equiv V H^2 w\pmod2 .
\end{equation}
To see this, $V,R_4$ fix $w$. Apply the proof
of Lemma~\ref{lem:localrotation} at exponent four.
In the residue field the rescaled trace reduces
to the dimension since every fourth root reduces
to one. Use inverse Frobenius squared on the
coefficients and remove $S_*D_*(4)$ to give
$R_4 H R_4^{-1}\equiv C H^4 C^{-1}$ there.
The same reduction at two for the square of the
local element gives $V H^2 V^{-1}$ on the left.
Both sides on $w$ on induction are rational,
since translation by $\tau$ pairs terms conjugate
over $\Q$ in $\Q(\sqrt2)$. Thus the residue test
is modulo two. Use the constant vector, adjacent
pairs of $\tau$-orbits when $v_2=1$, opposite
pairs when $v_4=1$, and a single orbit when both
hold.

We have one extra test for $d=2$, $j=1$, $e\ge4$
when $v_2=v_4=1$. Write
\[
         \gamma=2qy=g+s k,\qquad W^{-1}=u+s v,
         \qquad u,v\equiv1\bmod2 .
\]
Here $g,k$ are integral at two since $y/p\in A$.
Write $\mathcal O_F$ for the local integers of $F$.
We have
\begin{equation}\label{eq:120norm}
       T(\gamma\,\mathcal O_F[U_\tau,\gamma_C/\beta])
                                       \subset q\Z_2 .
\end{equation}
Indeed $V$ fixes $w(\mathcal O_F)$, and the inputs
with integral $V$-image can be multiplied by
restrictions of integral central elements as in
\eqref{eq:odddelta}. Use $A_\tau$ for the first
ratio and the integral central vector
\[
             S_*^{-1}\sum_{i=0}^3\phi_i e_{A_{\sigma^i}}
\]
for the second. The latter equality of restrictions
follows from \eqref{eq:120row}, since summing with
the $\phi_i$ gives the translates of $\gamma_C/(2q)$
on induction before division by the vacuum column.
The columns can also be translated by $\theta$
using the odd diagonals. Applying the odd factors
of the full second rotation and reading the
vacuum gives \eqref{eq:120norm}.

Set $n=0$ if all $h_i$ of $C$ are multiples of
four, and $n=1$ otherwise. The coefficient of $s$
in $U_\tau=-\tau W/W$ has valuation one. In the
first case that in $\gamma_C/\beta$ is a unit,
since $\gamma_C/s\equiv1\bmod2$ by the odd $l_i$.
Thus \eqref{eq:120norm} gives
\[
        g\in q\mathcal O_F,\qquad
        k\in 2^{e-1-n}\mathcal O_F .
\]
But by Section~\ref{sec:octenergy}
\[
        8q=T(\gamma^2/\beta)
           =\Tr_{F/\Q}\big(v(g^2+2k^2)+2ugk\big).
\]
The right side has valuation at least $2e-1-2n$.
It gains at least one if $b_1=0$ or $b_5=0$.
In fact the corresponding mode of $y$ then
vanishes. This makes the sum or alternating sum
of the normal coordinates of $k$ zero. Hence
$k/2^{e-1-n}$ has even trace, as does its square.
This excludes $n=0$ with $e\ge5$, and also $e=4+2n$
when one of those two masses vanishes.

\subsection{Costs for the three rotations}

Use \eqref{eq:octdual}, writing $A=a_\eta$,
$B=b_\eta$, $C'=h+t$ there, independent of the
letters used for the order and operators.
The following are upper bounds on each mode's
contribution to the subtracted sum, including
multiplicity, or on their sum when opposite
multipliers are used. As usual it suffices to
bound the negative real part.

For modes $2,4$ take
\[
    \frac{t_i+2r_i}{3}L(1)+
    \frac{2(t_i-r_i)}{3}L(-1/2)+
                       (t_i-v_i)\frac{f_i|B|}{\sqrt{d_{\eta_i}}}.
\]
At $2$ take $L(u)=2\max(|uA-\mathrm i B|,
3|u C'|/2)/\sqrt{15}$. At $4$ use
\[
  L(u)=\max_{(j,k)}
       |j(uA-B)-ku C'|/\sqrt5,\qquad
  (j,k)=(1,1),(-1/3,1),(0,-1/2).
\]
Indeed these are the three nonzero mass terms of
\eqref{eq:oddpairs} with $\xi(2)=-\mathrm i$,
$\xi^2(2)=\xi^2(3)=-1$. The three states in
the maximum at $4$ come from the local spectra
at three. The last state may be dropped by
convexity in the unrestricted maximum. When
$f'=2$ use only the first state.

For a ramified mode whose conductor is divisible
by three take
\[
     \frac{f_i}{\sqrt{d_{\eta_i}}}
           \left(a_i\max(|A|,3|C'|/2)+2b_i|B|\right).
\]
For mode $3$ with $d=6$ replace the maximum by
$\max_{(j,k)}|j A-\mathrm i k C'|$ with the
same states, since $\eta_3(3)=-\mathrm i$.
Again the last state may be dropped.

It remains to give the bounds on the two real
ramified modes at $d=2$. At mode $1$, divide the
mass $a_1$ into $(a_1+\delta X_1)/2$, $\delta=\pm1$,
and $b_1$ into $(b_1+\delta Y_1)/2$.
For each sign bound the cost per unit mass on
these two parts by the respective maxima over
$(j,k)$ of
\[
 \max_{e'=1,-1/5}
     \frac{-\delta e'(j A-k C')}{\sqrt8},\qquad
 \max_{e'=1,-1/5}
     \frac{-2\delta e' j B}{\sqrt8}.
\]
At mode $5$ use on $a_5,b_5$ the maxima of
\[
            |j A+k C'|/\sqrt{40},\qquad
            2|j B|/\sqrt{40}.
\]
Use only the first state at mode $1$ if $f'=1$,
at mode $5$ if $f'=3$. The unused masses
$1-s_i$ have zero cost before adding multipliers.

For justification use simultaneous projections
as in Section~\ref{sec:oct48}, refining the masses
by the local spectra at three. The normalized
amplitude in each part is bounded by its mass.
For the real cost at mode $1$ split each mass
between its two signs to realize the real part
of its amplitude. The totals give exactly the
displayed sign masses. At five the unramified
Weyl factor at mode $1$ has spectrum in
$[-1/5,1]$, whereas the quadratic factor at
mode $5$ allows either sign after normalization.
At three the omitted zero state can be represented
by the proportions $1/12,1/4,2/3$ in our list.

For $f'=2$ the three state masses at modes $1,5$
agree, including all dyadic levels. For $f'=3$
the same holds for modes $1,4$. This follows
from the equal local expectations proved above,
using the same proportions for the zero state.
In the latter case use the refinement only when
$t_4=v_4=1$, so all the mass at $4$ uses $L$.
Thus in a simultaneous cost we may add arbitrary
multipliers $(u,v,0)$ per unit mass of the
three states at $1$, and subtract them at the
partner mode, before maximizing. This includes
the unused mass, with the same maximum over
states.

\subsection{Verification}

The preliminary tests use only unrestricted costs,
with $x=1-y$, $40y=0,\ldots,32$, $40h=0,\ldots,16$,
$t=0$ and zero lists in \eqref{eq:octdual}.
The lower bound cannot be positive. In the
integer calculation multiply the costs by
$6\cdot10^{10}$, rounding each elementary
maximum upwards, and allow $64$ extra units
in the scaled numerator for the small vacuum
terms. Before assigning masses maximize the
linear expressions over the intervals above,
using $a_i+b_i\le1$. Before assigning $V$
we may maximize also over $-1\le v_i\le1$
and $|Y_i|\le b_i$. During the calculation
the coefficient of each $t_i$ is nonnegative,
so a failed bound at a given $t_i$ also excludes
all smaller values with the remaining data fixed.

Enumerate $C$ and the orders first, then $V$
by \eqref{eq:80par} at the vacuum. The congruences
at $m=2,4,8$ are linear in the five entries of
$q\Phi$, using $q\Phi/2$ on ramified modes of
$V$. Clear denominators by $8q$ and include
the evenness of the $h_i$ and integrality of
the $l_i$. Use triangular reduction over $\Z_2$
as in Section~\ref{sec:oct105165}. For $d=6$
one can use either lift of $c\equiv1\bmod4$ at
the working precision, since the two differ by
half the modulus and $\alpha$ occurs in
\eqref{eq:120eval} with a factor two. In
$\gamma_C$ the same error after division by
$\beta$ belongs to the conductor. Test
\eqref{eq:120second}, enumerate the masses
by the Gram conditions, then require solutions
at four and eight and apply the preliminary
bounds at the assigned masses.

The table gives the numbers of weight spans,
orders, pairs of rows across orders, assignments
through the higher rotations, those left by
\eqref{eq:120fourth} and the norm test, and
distinct remaining lists of the two rows and
eight masses. Rows with no pairs are omitted.
\[
\begin{array}{ccc|rrrrrr}
 d&j&e&W&A_2&(C,V)&\text{higher}&\text{left}&\text{lists}\\ \hline
 2&0&3&12&15&6&0&0&0\\
  &0&4&48&51&38&8&8&4\\
  &1&4&28&219&292&126&68&13\\
  &1&5&96&449&5215&1503&801&206\\
  &1&6&144&40&20892&19622&10472&9464\\ \hline
 6&0&3&14&17&6&0&0&0\\
  &0&4&64&51&36&12&12&6\\
  &1&4&8&143&292&120&120&32\\
  &1&5&48&229&3938&1162&1162&460\\
  &1&6&72&20&17308&20280&20280&19176
\end{array}
\]

There are $1012$ distinct lists of cost parameters
for $d=2$ and $493$ for $d=6$. With $t=1,h=0$
and zero lists, take $(x,y)=(2,1/2),(3/2,3/4)$
respectively. This gives
$z_0>l+2^{-440}$ with $l=.089,.113$ respectively.
Bound $p_i,y_i,-y_i$ below separately as in
Section~\ref{sec:octenergy}, using $t=0$ and
$2(x,y,h)=(0,0,0),(3,1,0)$, also $(3,2,1),(2,0,0)$
for $d=2$. With $p_i>1/200$ from
Section~\ref{sec:octthird} these give
$E_*<3.273,3.447$ respectively. Both contradict
\eqref{eq:octmixed}.

For equal signs divide $[l,1/7]$ into sixteen
equal intervals for $u=z_0-2^{-440}$. Use
the twenty and nine rows of \rankfile{checks/octpair120.txt}{\nolinkurl{checks/octpair120.txt}}.
The first three columns give $d,f'$ and a switch,
with $f'=0$ denoting an unrestricted bound. Divide
the remaining columns by $10^4$ to get $x,y,t$,
the two multipliers at three and seven numbers
$r_i$ in inverse group order. Use $h=0$,
$A_i=-r_i^2,B_i=2r_i$ in \eqref{eq:octdual}.
At switch zero this bounds $E_*+t z_0$ below,
as in Section~\ref{sec:octenergy}. At switch
one use only $z_0$, with $t=1,r_i=0$.
For each list and each possible sign pair there
is on each interval a bound exceeding both
endpoint values of $B(u)+tu$, or $u$ at switch
one, with margin $10^{-6}$ before the $10^{-9}$
allowance. The square root in $B$ is rounded
down to multiples of $10^{-10}$. By convexity
and \eqref{eq:octpure} this excludes all
intervals, proving Theorem~\ref{thm:octpair120}.%

\rankchapter{quarticlongcuts}{The long pair and the two orders}{%
An exceptionally large signed length forces restrictions on the
other induction columns. We compare the two orders at a
quadratic pair and introduce the units of the field of conductor
$120$.}
\section{Grouping induction columns at a quadratic pair}
\label{sec:quarticlongcuts}
We return to Theorem~\ref{thm:quarticfarplaces}.
We give the tests on a long pair $F,F'$ that we
will use with unbounded lengths. They involve a
fixed number of variables, regardless of the two
unit exponents. In particular we do not have to
list possible character tables at the two long
orbits.

\paragraph{The constant subspace.}
Use the groups of Section~\ref{sec:quarticbounded},
placing $F,F'$ last. Thus on the signed side we
take half the dimension sum and then the sums on
the groups of sizes $r_l$. With the notation there
put
\[
 \begin{aligned}
 D_0&=\operatorname{diag}(1,r_1,\ldots,r_n),&
 e&=(2,1,\ldots,1)^t,\qquad m=D_0e,\\
 A_0e&=V_0e=m,& c&=(s,2w_1,\ldots,2w_n)^t .
 \end{aligned}
\]
Here $w_l$ is the sum of $\beta_i/f_i$ in the
group. In particular $s+\sum w_l=1$ and $c$
comes from the normalized ordinary Perron sum.
As before $A_0,V_0$ have first columns
$(t,(2a_l))^t,(Q,(2b_l))^t$. Use
\[
  D_0-A_0,\quad D_0-V_0,\quad D_0+V_0-2A_0,\quad
             D_0+V_0+2A_0-mm^t/2\succeq0
\]
by \eqref{eq:qsignedseven}, projecting off $e$ in
the last. If the sum with coefficients $w$
in this basis is a union of dyadic blocks
disjoint from the dimension orbit, then
$(A_0-V_0)w=0$ by Lemma~\ref{lem:quarticfarplaces}.

Group also the four ordinary complementary
induction labels into sets of sizes $h_u$, and
write $c_u$ for the corresponding columns on the
signed groups, using sums and the folded $S$.
Thus $\sum c_u=m-2c$. We can always use the
single set of size four. Put
\[
                     L=cc^t+\sum_u c_u c_u^t/h_u .
\]
\begin{lemma}\label{lem:quarticlongcuts}
For Galois-stable signed groups one has
\[
\begin{aligned}
 D_0+A_0,\ D_0+V_0&\succeq 2L,\\
 D_0+A_0+V_0&\succeq3L,\qquad D_0-A_0+V_0\succeq L,\\
 2D_0+3A_0+V_0&\succeq6L,\qquad 2D_0-3A_0+V_0\succeq0,\\
 \begin{pmatrix}
  2D_0&2A_0\\2A_0&D_0+V_0
 \end{pmatrix}
 &\succeq2\begin{pmatrix}L&L\\L&L\end{pmatrix}.
\end{aligned}
\]
\end{lemma}
\begin{proof}
As for \eqref{eq:qsignedseven} use the $S$-images
of the signed plus vectors. The ordinary induction
labels have twist one. Their contribution to the
Gram matrix is at least $L$ by projection.
This step allows arbitrary groups of ordinary
labels, since all of them have twist one.
For the other labels let $a,b$ be the normalized
traces of a root of unity and its square. The
possible $(a,b)$ lie in the convex hull of
\[
 (1,1),\quad(-1,1),\quad(0,-1),\quad
                     (-1/2,-1/2),\quad(1/2,-1/2).
\]
Indeed use $\mu(n)/\varphi(n)$ at order $n$.
For the first three lines apply the resulting
scalar bounds, using rationality of the images.
For the last take twice the Gram matrix on the
images and their products with the real part of
the twist. Its square is half of one plus the
real part of the squared twist.
\end{proof}

\paragraph{The nonconstant subspaces.}
Put $k$ equal to the third conductor beside $d,g$.
At each $l=d,g,k$ form columns $U,Y,P$ starting
with $\widehat q_l,\widehat y_l,\widehat p_l$
respectively, with $y_i=i(e(z)/E)$ as in
\cite[\S7]{R7}. Here $e(z)$ denotes signed
dimension evaluation. For each quadratic pair of
different lengths $f,f'$ at $l$, append the entries
\[
 \sqrt2\big(1/f-1/f',\quad c_f/f-c_{f'}/f',\quad
                    \beta_f/f-\beta_{f'}/f'\big)
\]
to the three columns. No other components are
needed. For an odd $l$ put $\lambda=2$ and use
$\epsilon=1$, and for even $l$ put $\lambda=1$
and take both signs $\epsilon=\pm1$. We only
use the odd case at five. With $X=U+\epsilon Y$
use
\begin{equation}\label{eq:quarticlongcuts}
 \begin{gathered}
 \|U\|^2,\|Y\|^2\le(l,4)/l,\qquad
 \|P\|^2\le(l,2)/l,\\
 \begin{pmatrix}
   4/l-2\lambda P_0^2-\|X\|^2&-X^tP\\
                   -X^tP&2/(\lambda l)-\|P\|^2
 \end{pmatrix}\succeq0,\\
 \lambda O_l+|X_0|/\sqrt l\le2/l,\qquad
 O_l\le(l,2)/l,\qquad
              \|X\|^2+2\lambda O_l\le4/l .
 \end{gathered}
\end{equation}
Here $O_l$ is the ordinary squared projection of
Proposition~\ref{prop:quarticordinarylarge}, for
which one may always use the lower bound $P_0^2$.
The first line follows as in
Section~\ref{sec:quarticbounded}. For the second
line repeat \eqref{eq:qescapematrix} and
\eqref{eq:qescapejoint} on the dimension mode
and the indicated pair differences, dividing
the last coordinate of the latter form by $\sqrt2$.
There is no need to assume $\beta_f=1$, since
we have used the actual ordinary Perron column.
At even $l$ the two absolute expectations used
in that proof allow either sign. The last line
uses the ordinary projection as in
Proposition~\ref{prop:quarticordinarylarge}.

\paragraph{Rational inequalities.}
Use the intervals of Theorem~\ref{thm:quarticfarpair}.
Keep $x=2/E$, $0<p_0<x/2$, $J>.02$, $s>.24$,
the reciprocal $r=1/F\le10^{-5}$ and
$z_F=c_F/F$, $|z_F|<.009$. The two sums on the
long pair are determined by $t,Q$ and the shorter
groups. For the indicator norm take
\[
 \frac{Q^2+\widehat y_g^2}{t}
     +\frac{z_F^2}r+\frac{(b_n-z_F)^2}{a_n-r}
     +\sum_{\rm short} c_i^2/f_i\le8 .
\]
Indeed $\widehat q_g=0$, so the two dimension
terms come from orthogonal projections. Average
on repeated lengths. Also $\widehat q_d=2x-t$,
$\widehat q_g=\widehat q_k=0$ and both
$|\widehat y_d+Q|$ and $|\widehat y_g+\widehat y_k|$
are at most $.00026$ by Cauchy--Schwarz.
Use $w_l\ge r_l/f$ on a rational group and
$w_l\ge2/(m_f\sqrt{v_f})$ on a quadratic pair
of scale $m_f$ and primitive norm $v_f$, by
total positivity and the norm.

The program \rankfile{checks/quarticlongcuts.py}{\nolinkurl{checks/quarticlongcuts.py}}
writes all these constraints as rational affine
forms or symmetric matrices. For a shorter quadratic
pair at $l$ use $\sqrt l$ times the three
differences before multiplying by $\sqrt2$, with
weight $2/l$ in the scalar products. For the long
pair use the differences themselves with weight
two. In lower bounds using $1/\sqrt l$ round
that number down on the $10^{-12}$ grid. Write
quadratic inequalities with positive denominators
as Schur complements. In particular, for
$\sum x_i^2/h_i\le c$ use the matrix with first
diagonal entry $c$, remaining diagonal $h_i$ and
first row $(c,(x_i))$.
The variables are bounded by four in modulus.
For this convention divide the scaled difference
of the two shorter $\beta_i/f_i$ by four as a
variable, since $l\le60$ and $w_l\le1$.
A \rankfile{checks/quarticlongcuts.py}{certificate} adds nonnegative integer multiples
of the affine inequalities and evaluations of
the matrix inequalities on integral vectors.
The resulting affine expression is negative
throughout the box, by adding to its constant
term four times the sum of the absolute values
of its other coefficients.%

\section{The conductor twelve on the long pair}
\label{sec:quarticlong60}

\begin{theorem}\label{thm:quarticlong60}
In Theorem~\ref{thm:quarticfarplaces} the case
$(d,g)=(5,12)$ is impossible. Thus for quadratic
$E$ the only possible quartic field is
$\Q(\sqrt2,\sqrt5)$.
\end{theorem}

\begin{proof}
Assume $(d,g)=(5,12)$. We first find the possible
short signed lengths, then the ordinary lengths.
At the end we compare two expansions of a single
forgotten class modulo two. For the supporting
inequalities of Section~\ref{sec:quarticlongcuts}
see \rankfile{checks/quarticlong60.py}{\nolinkurl{checks/quarticlong60.py}} and
\rankfile{checks/quarticlong60.json}{\nolinkurl{checks/quarticlong60.json}}.

\paragraph{The dyadic residue.}
Start with the short groups and indicators in
Theorem~\ref{thm:quarticfarplaces}, using its
improved bound when both pairs are at $g$.
On a short quadratic pair the conductor divides
the product of its lengths by Proposition~\ref{li:conductor}.
For two distinct rational lengths use the
partner argument at valuation one of
Theorem~\ref{thm:quarticfarplaces}. The dimension
place cannot serve, since it contains the unramified
quadratic. Two such rational characters must pair
together and have the same total mass with and
without the indicators. If only one occurs it must
pair with $F,F'$, requiring primitive norm six
on that pair. Use agreement of the two columns
on this block as in Lemma~\ref{lem:quarticfarplaces}.

There are $38$ cases. The first $31$ \rankfile{checks/quarticlong60.json}{certificates}
leave the following lengths and indicator sums
on the short groups.
\[
\begin{array}{c|c@{\qquad}c|c}
 8,8&4& 8,16&2,6\\
 8,24&2,8& 8,36&2,12\\
 10,10&6& 12,16&4,4\\
 4(3\pm\sqrt3)&2&&
\end{array}
\]
For the last pair the two ratios $c_i/f_i$ agree.
For the two tens the square test requires a
character field of absolute discriminant of
square class three or two, dividing $100$.
Neither exists, since a discriminant of the
latter class would be divisible by eight.
For two eights it requires a quadratic field of
absolute discriminant eight and primitive norm six
on the long pair. In fact the square classes
before including the short character field are
$12$ and $12\cdot6$ respectively, and now the
discriminant divides $64$.

In the six remaining rows each supplementary
group has a unique dyadic residue, in $\F_2$.
If there is more than one signed residue, some
nonempty union of these groups is a union of
blocks disjoint from the dimension labels.
Indeed $K$ has a single dyadic place and the
dimension labels form one orbit under decomposition.
If one of their residues lies in $\F_2$ it is
common to all four. The $34$ \rankfile{checks/quarticlong60.json}{certificates} for
the possible unions exclude them by
Lemma~\ref{lem:quarticfarplaces}. Both orders
therefore have a single common residue by
Theorem~\ref{li:transfer}. For $8,24$ and $12,16$
apply \eqref{eq:fourhalf} in the signed order.
All rows are real here, so the signed indicator
sum pairs modulo two with each integral vector
to give its squared norm. The required congruence
fails in both cases.

\paragraph{The ordinary lengths.}
First we record a consequence of a common dyadic
residue in either order with a quartic dimension
orbit. Every rational supplementary length is
divisible by four. Indeed an odd one would be
isolated and a rational character of valuation
one would allow only one other local factor in
the block by Proposition~\ref{li:conductor}, whereas here
there are at least three. For a character of
field degree $n\ge2$ and rational length $h$
of valuation one, consider the trace pairing
on its projected order $B$. Its determinant
in absolute value is
\[
                 |\disc B|/h^n.
\]
If the character field is ramified at two,
the dyadic different has valuation at least one
with $v_2(2)=1$, by wild ramification in an abelian
extension. Thus the valuation of the determinant
is nonnegative. If unramified, $B$ has index
divisible by $2^{n-1}$ in the maximal order since
the reductions are all equal in $\F_2$, giving
the same conclusion. But the trace dual of the
projection is the intersection with this factor
by self-duality. Thus the determinant must have
negative valuation, since equality of projection
and intersection would split off the factor.

The next bounds on $s$ are strict.
\[
\begin{array}{c|cccc}
 \text{short lengths}&8,8&8,16&8,36&4(3\pm\sqrt3)\\\hline
 s<&4/9&25/48&2/5&2/5
\end{array}
\]
Use $O_l$ in \eqref{eq:quarticlongcuts} with
the contributions of the ordinary supplementary
lengths as in Proposition~\ref{prop:quarticordinarylarge}.
Four further \rankfile{checks/quarticlong60.json}{certificates} give largest length
below $30$ in a quartic orbit. There is no
such orbit by the same primitive ray test,
since $1/5<s<3/5$. For two quadratic pairs use
\[
          V/(V+4)\ge 1/5,\ 1/3,\ 3/5
                  \quad\text{at }5,12,60
\]
respectively. For one pair we may improve the
bound at five to $5/9$, since the first ratio
$(3+\sqrt5)/2$ is nontrivial in residue and the
units have value one on a rational length.

For each ordinary group of size $b$ and mass $a$
use the term $4a^2/b$ beside $s^2$ in the three
constant bounds of Proposition~\ref{prop:quarticordinarylarge}.
In particular two ordinary fours are impossible,
as there $L\ge s^2+1/2+2(1/2-s)^2\ge2/3$ and
$t+Q<.895$. Thus in the one-pair test take
the other two lengths at least eight or one four
and the other at least eight. The $24+24$
\rankfile{checks/quarticlong60.json}{certificates} for two and one pairs exclude both.
For short lengths $8,36$ the same estimates
exclude a four and three lengths at least eight.
Four lengths at least eight would give $s\ge1/2$.

\paragraph{Short lengths eight and sixteen.}
Here too a four is impossible. Indeed for its
ordinary character write $u,v,w,w$ for the
integer evaluations on the classes forgotten
from the four signed supplementary labels.
They satisfy
\[
              u+v+2w=0,\qquad u^2+v^2+2w^2\le12
\]
by the folded row sum and norm, since the four
dimension entries are one. In
Lemma~\ref{lem:quarticlongcuts} take the column
$(2,u,v,2w)^t/4$ separately and group the other
three positions. The $15$ choices all fail.

Thus the four ordinary lengths here must be eight
by $s<25/48$. Their characters are rational.
In fact all simples are self-dual by the signed
characters. As in Proposition~\ref{prop:quarticordinaryfields}
the discriminant condition allows only rational
rows or two pairs over $\Q(\sqrt2)$, since
$\disc K$ and $N_K D$ are squares. For the latter
norm use the ramification indices, all at most
two. Two pairs are impossible by the common
residue and the mean-row argument of
Theorem~\ref{thm:quarticordinaryend}.

Write $u_i,v_i,w_i,w_i$ for the same four evaluations
at each ordinary eight. Then
\[
                         u_i+v_i+2w_i=4.
\]
They reduce to the corresponding signed dimension
values, since both orders have a common reduction.
The primitive norm at $F$ is six by the square
test. Thus $v_2(F)$ is half-integral and strictly
less than $v_2(E)$, and $w_i$ is even.
Consequently $u_i+v_i$ is divisible by four.
But summing on $i$ and using the column sums gives
\[
                \sum_i (u_i+v_i)=16-4\beta_8-2\beta_{16},
\]
where the subscripts denote the short signed
lengths. Both $\beta$'s are odd. Indeed the
replacement values $\chi_i(V_0)$ on the ordinary
eights are positive integers of common parity
with them and the sum of their ratios to eight is at most
$3/4$ by the first moment as in
Proposition~\ref{prop:quarticordinaryfields}.
This contradicts divisibility by four.

\paragraph{A four followed by eights.}
For either of the other two short groups,
the bounds on $s$ and divisibility by four
leave only
\[
              (4,8,8,h),\qquad h=8,12,16,
\]
with $h=8$ required at $4(3\pm\sqrt3)$.
At $12$ the square test fails at three.
For $h=8$ a nonrational orbit at eight is
required at two. A cubic field unramified away
from two is impossible, and the pair required
by the square class has discriminant $8$ or
$-8$. Its two rows are $a\pm b\sqrt{\pm2}$
with $a,b$ integral and $\|a\|^2=4$. The rational
four and $a$ agree modulo two, so their mean
is an integral vector of squared length two and
unit coordinate one, perpendicular to the
Perron row. This would give another invertible.

It remains that the ordinary lengths are
$(4,8,8,16)$, the signed short lengths both
eight. All ordinary rows are real and the four
supplementary rows are rational. Indeed the
only possible nonrational pair by the square
test is over $\Q(\mathrm i)$. Its imaginary
part would be an integral antisymmetric row
of squared length four, supported on a single
dual pair, impossible since four is not twice
a square. Here the signed order allows at most
one dual pair by counting nonreal characters.
Thus the two signed eights are over $\Q(\sqrt2)$.

Write $A,B,C,G$ for the four ordinary supplementary
rows in that order and $h_i$ for their lengths.
Write $L_Y$ for the simultaneous forgotten
classes at an induction label $Y$, using the
character as subscript. On $A$ put
$b_i=A(L_i)$ for $i=A,B,C,G$. As in
\eqref{eq:qordinaryrows},
\[
          2\left(4A(V_0)^2+\sum b_i^2\right)\le16+4b_A .
\]
Thus $A(V_0)=1$ and $\sum b_i=0$.
Since $v_2(E)\ge4$, the first three $b_i$
are even. So is $b_G$, giving $v_2(E)>4$.
The only possibilities are the zero row or
$b_A=2$ and a single $-2$ elsewhere.

\paragraph{Two expansions.}
Let $R,R'$ denote the signed eights. Their
evaluations on $V_0$ are equal positive integers
since $\Q(\sqrt2)\cap K=\Q$, odd since $A(V_0)=1$.
They are one by the projection in
Section~\ref{sec:quarticbounded}. Write
\[
       c_i=i(L_R)=i(L_{R'}),\qquad
       i(L_F)=i(L_{F'})=h_i/2-2-c_i
\]
for the ordinary supplementary rows $i$.
These numbers are even, by reduction at $E/8$
and $E/F$. The folded column and row tests give
\[
        \sum c_i/h_i=1/2,\qquad
              4+2c_i^2+2(h_i/2-2-c_i)^2\le h_i^2 .
\]
Put $R(L_R)=u+v\sqrt2$ with integral $u,v$.
We have $u$ even by the same reduction, and
$R(L_{R'})=u-v\sqrt2$ by Galois action and
symmetry. In particular the middle diagonal
of $A_0$ is $u/2$, so $|u|\le4$.
In Lemma~\ref{lem:quarticlongcuts} take the
four columns separately, with entries
\[
                  (2,2c_i,h_i-4-2c_i)^t/h_i.
\]
Up to exchange of the two ordinary eights
there are seven lists of $c_i$. Five fail
before using $u$. For the other two,
$(0,0,2,4)$ and $(0,2,2,0)$, test the five
possible $u$. The last fourteen \rankfile{checks/quarticlong60.json}{certificates}
leave only
\[
                     (c_i)=(0,2,2,0),\qquad u=2 .
\]

Now take $L_R+L_{R'}-L_A$. On the signed side
its dimension value is zero. Its values at
$F,F'$ vanish too, by the row sums at $R,R'$
and $A$ since $u=2$, $c_A=0$. At both short
labels its value is four. Thus its signed
expansion in the simple basis is the mean of
the two rows $R,R'$, an integral row reducing
to $A$ modulo two. On the ordinary side the
Perron value again vanishes. By symmetry on
induction labels its expansion is
\[
              (B+C)/2-\frac14\sum_i b_i\,i .
\]
Each of $B,C$ has the four signs on the support
of $A$ and a single further entry of modulus two,
by common reduction. Those extra positions are
different. Otherwise orthogonality forces
identical signs and opposite extra entries,
contrary to Perron orthogonality of the difference.
Hence outside the support of $A$ the first term
has two odd coordinates. If the second term is
nonzero it is half the difference of $A$ and
one of $B,C,G$. For $B,C$ it changes only one
of those two parities. For $G$ it changes an odd
number of parities outside the support of $A$.
Indeed the four odd squares on that support sum
to four modulo eight, while $\|G\|^2=16$.
In every case the ordinary expansion fails to
reduce to $A$. This contradicts equality of
the reductions of the two forgotten classes,
and proves the theorem.
\end{proof}
\section{The complementary lengths at a small generator}
\label{sec:quarticgeneratorlarge}

\begin{theorem}\label{thm:quarticgeneratorlarge}
Suppose $N_K(D)$ is even, $E$ generates $K$,
and the signed supplementary codegrees have degree at
most two. If $j$ generates the cyclic Galois group and
$q_0+q_j<10^{-20}$, then the quadratic and faithful
conductors are $(5,20)$ or $(8,16)$.
Every signed supplementary codegree is less than $10^5$.
\end{theorem}

\begin{proof}
Index cyclically with $j=1$. At least one supplementary
pair is quadratic by Theorem~\ref{thm:qsignedgenerator}.
Write $d,B$ for the two conductors, $T=t+Q$,
$H_\pm=Q\pm(2t-1)$. As in that theorem,
\[
 T\le C=\sqrt{8/B}+10^{-8},\qquad
 T\ge\max(1-t,3t-1,6(s-1/2)^2+1/2).
\]
Indeed the faithful coefficients of $q$ and of the
second-indicator column have moduli at least
$t/\sqrt2-10^{-18}$ and $Q/\sqrt2-10^{-9}$.
Thus $B=15,16,17,20$. At odd $B$ both $t,Q$
are below $\sqrt{2/B}+10^{-8}$. At fifteen
the projection with imaginary phase in
Theorem~\ref{thm:qsignedequalnorm} gives
$T\le2/\sqrt{15}+10^{-8}$ by the same estimate
for the sum column. This is less than $1-t$.

At seventeen $d=17$ and $H_+<.029$.
On a quadratic pair take the sums $a,b$ of
$1/f_i,c_i/f_i$ as in Section~\ref{sec:quarticbounded},
averaging on copies. Write $\delta$ for the
positive difference of the two reciprocals.
The constant projection there gives
\[
       2a+b\ge(2-H_+-\sqrt{2H_+(2-H_+)})/2>.8164 .
\]
But $\delta\le1/\sqrt{34}$, $a\le\sqrt{68/64}\,\delta$
by the least unit trace $66$ and
$b\le\sqrt{2/17}-\delta+\sqrt{16(a-\delta)}$
as in that section. These give $2a+b<.816$.

\paragraph{One long pair.}
In both remaining cases $C<.707107$, so
$.292<t<.570$. The two pair masses are at least
$.085$ by the calculation at eight in
Section~\ref{sec:quarticbounded}. Here and below
group two rational positions as a pair for this
bound. A rational length of at least $10^5$ is
impossible by the argument for $T<.7074$ in
Theorem~\ref{thm:quarticfar}. All that is needed
there is the mass bound, the constant projections
and $T<.7074$.

Suppose a quadratic pair contains $F\ge10^5$.
The other pair has both lengths below $300$ if
quadratic. Indeed the argument of
Theorem~\ref{thm:quarticfar} on the common mode
would give $2\le C+2/\sqrt d+.018+.334$.
For a rational pair the larger length is below
$1100$ by the argument of
Theorem~\ref{thm:quarticfarpair}. Indeed the sum $a+b$ on the other pair is at least
$2-C-\sqrt{2/d}-.018>.587$.

Here are the details of the short calculation in
\rankfile{checks/quarticgeneratorlarge.py}{\nolinkurl{checks/quarticgeneratorlarge.py}}.
For the other two positions take the lengths and
group indicators of Section~\ref{sec:quarticbounded}.
Omit two fives by Proposition~\ref{prop:quarticsignedoddprime}.
At distinct rational lengths $r,l$ require $rl$
in square class one or $d$. Indeed $N_K E$ is in
one of these classes by applying the quadratic
primitive ray calculation to $E\,j^2(E)$,
and likewise the pair norm. Use the discriminant
identity of Proposition~\ref{li:conductor}, with
$\disc K=dB^2$.
Write $a,b$ for the two sums on the short positions
as above, $a_L=1-a-t$, $b_L=1-b-Q$ on the long pair.
Let $\delta,\zeta$ be the differences of the
reciprocal and indicator columns on the short pair,
subtracting the values at the larger length,
and put both differences zero at rational lengths.
Require
\[
 (a_L-.00002)^2+\delta^2\le (d,4)/(2d),\qquad
 (a_L+b_L-.018)_+^2+(\delta+\zeta)^2\le 2/d .
\]
For rational positions this just omits their
contribution at $d$. At the preliminary stage
intersect $1-C\le t\le(1+C)/3$ with the pair
mass bounds and the first inequality. Use the
second with $T=C$, and $|\delta|+|\zeta|\le\sqrt{2/d}$.
Use $|2t-1|\le Q\le C-t$, $Q\ge2S_0-1$ and the
two bounds
\[
 Q^2+\sum 4b_*^2/r_*\le1,\qquad
 H_+^2+\sum 4(2a_*+b_*)^2/r_*\le4 ,
\]
first omitting $H_+^2$. The sums run over all
groups, including the long pair, with size $r_*$
and sums $a_*,b_*$. As in Section~\ref{sec:quarticfarpair}
use the resulting endpoints separately.
There are $33,32$ choices at $5,8$ respectively.

Divide the allowed intervals for $t,Q$ into pieces
of length at most $.0005$. Use the same tests, the
two bounds on $4(2a_*\pm b_*)$ of
Section~\ref{sec:quarticbounded} also on the union
of the two short positions, and
\[
        H_-^2+\sum4(2a_*-b_*)^2/r_*\le4H_-
\]
from the first column of the minus form.
For the last test put
\[
  P=\left(\tfrac12-\sqrt{(T-1/2)/6}-
    2\sqrt{(2-\sqrt{B/2}\,T+10^{-7})/B}-10^{-9}\right)_+ .
\]
This bounds $|\widehat p_d|$ from below.
Indeed $p_2-p_0$ is bounded in modulus by the
second radical by Corollary~\ref{li:dyadic}, and
$\widehat p_d=2(p_0+p_2)-s$.
Use the second pair inequality again, adding
$2P^2$ to its left side at five and $P^2$ at eight
by Theorem~\ref{thm:qsignedequalnorm}. Replace $.018$
by $.00002+2\sqrt{(8-K_*)/10^5}$ where $K_*$
is the short groups' indicator cost in
Section~\ref{sec:quarticbounded}.
Round outward on the $10^{-9}$ grid, allowing
fourteen steps in $4(2a_*\pm b_*)$ for the
rounded group sums. The remaining short lengths,
with indicator sums by group, are
\[
\begin{array}{c|c|c}
 d & \text{lengths} & \text{indicator sums}\\\hline
5 &(5,20),\ (6,24),\ (8,10)&(1,8),\ (2,8),\ (2,4)\\
5 &12(3\pm\sqrt5)/2 & B_0=8,\ B_1=0\\
8 &(5,10),\ (5,20),\ (6,6)&(1,4),\ (1,8),\ 4\\
8 &(6,l),\ l=12,24,48,54 &(2,l/3)\\
8 &6(2\pm\sqrt2)& B_0=4,\ B_1=0
\end{array}
\]

\paragraph{The rational rows at five.}
At $d=8$ a single five is impossible by
Proposition~\ref{prop:quarticsignedoddprime}.
At $d=5$ its dimension partner has degree four,
so the diagonal entry of the integral column
there is one. The other three supplementary
entries are $-2c,c,c$ by Galois action and
the column sum. They have squared norm at most
four by \eqref{eq:quarticsignedoddprime}, so $c=0$.
The class forgotten from the twenty thus evaluates
to zero on the five, whereas its value $E_i/20$
on the dimension partner is a unit at five.
At $(6,24),(8,10)$ a rational character of
dyadic valuation one has no partner. The
other rational valuation is larger and
both the dimension and long pair fields contain
the unramified quadratic completion. Use
Proposition~\ref{li:conductor}.

\paragraph{The six beside a different length.}
At $d=8$, consider $(6,l)$ with $l\ne6$.
As in Theorem~\ref{thm:quarticfarplaces} the six
cannot pair at two with the other rational character
by the indicator mass. If its partner is the long
pair, the dimension labels and $l$ form a union
of dyadic blocks. Write $A,V$ for the diagonal
entries at $l$ in the forms $A_0,V_0$ of
Section~\ref{sec:quarticbounded}. By
Lemma~\ref{lem:quarticfarplaces},
\[
               A-V=4/3-4/l\ge1 .
\]
But $1+V-2A\ge0$ would give $V\le-1$,
impossible by contraction.

Thus its partner is the dimension orbit, so
$v_2(E)=3$ by ramification degree four and different
exponent eleven. This excludes $l=48$. For $l=54$ the long pair would have
to be the partner of the fifty-four, requiring
$v_2(F)=2$. But $N_K E$ is a square, since
$v_2(E)=3$ and only two ramifies. As $6\cdot54$
is a square and $\disc K$ has square class two,
the quadratic norm of $F$ has square class two by
Proposition~\ref{li:conductor}. Thus $v_2(F)$ is half-integral,
a contradiction.
Now write $A,V$ for the diagonal entries at the six.
The block identity gives $A-V=2/3$.
The minus form gives $V\le-1/3$. Projecting away
the fixed sum in the plus form gives
\[
                H_+(1/2+V+2A)\ge1/9 .
\]
Since $H_+<.278$ and $6V$ is integral, we have
$V=-1/3$, $A=1/3$. The row of the minus form
at the six vanishes. Write $m/6$ for the
$(6,l)$ entry of $A_0$. The entry of $V_0$
is $m/3$ and the two entries of $A_0$ from
the six to the long pair are each $-m/12$ by
the row sum. Hence $m$ is even by the integral
values on the six. Contraction gives
\[
             4/9+1/9+m^2/6\le1
\]
on the corresponding row of $V_0$. Thus $m=0$.

On the six the forgotten classes from $l$ and
the long pair therefore evaluate to zero.
Comparison with the dimension partner gives
$v_2(l),v_2(F)<3$. This leaves $l=12$.
Now $N_K E$ is a square since $v_2(E)=3$ and
all odd primes are unramified. Thus $N(F)$
in the quadratic field is a square by
Proposition~\ref{li:conductor}, using $6\cdot12$ and
$\disc K$ both in square class two.
Consequently $v_2(F)=2$, since $2v_2(F)\ge3$.
Its local dual in the maximal order is the maximal
ideal, and the projection is maximal since it contains
this ideal and the residue field is $\mathbb F_2$.
By Proposition~\ref{li:conductor} it requires a partner
of valuation one on the only remaining factor,
the twelve. This is impossible.

\paragraph{A short group of size two.}
In all remaining cases $b=2/3$. Let $X,Y$ denote
the diagonal entries on its unnormalized sum in
$V_0,A_0$ respectively. They are multiples of
$1/6$ by Lemma~\ref{lem:quarticfarplaces}
and the group denominators. As in
Theorem~\ref{thm:quarticfarpair}, contraction gives
$-2/3\le X\le0$, $Q\ge1/9$, with $Q=1/9$ at $X=0$.
The first two rows of the plus form after removing
the fixed sum, and of the minus form, give
\[
 H_+(X+2Y)\ge(4a-2/3)^2,\qquad
 H_-(2+X-2Y)\ge(4a-4/3)^2 .
\]

At $d=8$ we have $a=1/3$.
As in Theorem~\ref{thm:quarticfarpair} this gives
$X=0$, $Q=1/9$ and $t=5/9$.
Hence $a_L=1/9$, $b_L=2/9$, and the long scale
is $m_F=9u_F$. At conductor eight $v_2(u_F)=1$
on both primitive norm classes. Indeed the traces
divided by the primitive norm start at $2,6$ or
$2,10$, with recurrence coefficient six.
Thus $v_2(F)\le3/2$. Equality is necessary by
the different, so the maximal order on this
factor equals its dual. The pair forms a union of
dyadic blocks, contradicting $b_L\ne a_L$.

At $d=5$ we have $a=1/4$.
The first pair inequality gives $t>.494$,
so $Q<.139$. The two bounds on the forms yield
$1+X\ge1/(9Q)$, hence $X=0,-1/6$.
At $-1/6$ one has $Q\ge2/15$, giving
$H_+<.133$, $H_-<.151$. The first inequality
requires $Y>1/2$ and the second $Y<2/3$,
impossible. Thus $X=0$, $Q=1/9$,
with equality in both bounds and $H_+=H_-$.
This gives $t=1/2$.

The middle row of $V_0$ now exhausts the norm
at $(4/3,0,-2/3)$ with weights $(1,1/2,1/2)$.
Consequently an integral signed class has evaluations
$2E_i/3$ on the dimension orbit, zero on the short
pair, and $-F_i/3$ on the long pair.
Indeed insert the two short labels in the second
rotation formula of Section~\ref{sec:quarticsignedsame}
and sum. The displayed entries are the full projection
onto the three group sums, so there is no remainder.

Put $\lambda=U_1U_3/U_2$ on the dimension component.
It equals the ratio of the two conjugates of
$E\,j^2(E)$, up to inversion. Since $a_L=1/4$,
$b_L=2/9$, the long scale $m_F=4u_F$ is divisible
by nine, so $3\mid u_F$. Its primitive norm must
be one. At norm five the primitive element has
trace zero modulo three and norm $-1$ there,
so its square is one, impossible at the inert prime.
The short primitive norm is one as well. Thus
$N_K E$ has square class five by
Proposition~\ref{li:conductor}, so $\lambda$ is an odd power
of $(3+\sqrt5)/2$. Its quadratic trace is zero
modulo three. Multiply the integral signed class
just obtained by $U_1U_3/U_2$ and take the unit
coefficient. This gives
\[
       \tfrac23\Tr_K\lambda-
       \tfrac13\Tr_{\Q(\sqrt5)}((F/F')^2)\in\Z .
\]
The last trace is two modulo three since the primitive
element and its conjugate are opposite there.
This contradiction completes the proof.
\end{proof}
\section{Two expansions for a difference of eights}
\label{sec:quarticlong85}

\begin{theorem}\label{thm:quarticlong85}
If $E$ is quadratic, its conductor is five.
The unique signed supplementary codegree at least
$10^5$ has conductor eight.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:quarticlong60} we have to
exclude $(d,g)=(8,5)$. We use
Section~\ref{sec:quarticlongcuts} with
\rankfile{checks/quarticlong85.py}{\nolinkurl{checks/quarticlong85.py}} and
\rankfile{checks/quarticlong85.json}{\nolinkurl{checks/quarticlong85.json}}.
Put $U_m=m(2\pm\sqrt2)$ and $W_m=m(5\pm2\sqrt5)$
for pairs of lengths.

\paragraph{Signed groups.}
Use the short groups and indicators as in
Theorem~\ref{thm:quarticlong60}. Neither $K$
nor $\Q(\sqrt5)$ is totally ramified at two, so
for two different rational lengths a rational row
of valuation one can only pair with the other row.
The $47$ cases give the following table after
$33$ \rankfile{checks/quarticlong85.json}{certificates}. In the second column we give
the indicator sums $c$ on the groups, with
$b=c/m$ at scale $m$.
\[
\begin{array}{c|c@{\qquad}c|c}
4,16&0,6&4,20&0,8\\
6,6&2&8,8&4\\
8,32&2,8&9,16&1,6\\
10,10&6&12,12&6\\
U_{10}&6& U_8&4\\
W_6&4&W_8&4\\
W_{10}&6&&
\end{array}
\]
At $U_{10}$ there are two indicator choices,
with scaled differences zero and eight as in
Section~\ref{sec:quarticlongcuts}. At $W_{10}$
the scaled difference is $-2$. The others on
quadratic pairs are zero.

Two tens are impossible by the last paragraph
of Theorem~\ref{thm:quarticfarplaces}. For two
sixes or two eights the square test forces
primitive norm five on $F$ and rational characters
on the short group. Indeed the character
discriminant must have absolute square class one
or five and divide $36$ or $64$ respectively.
Over $\Q(\mathrm i)$ the imaginary part would
have squared length three or four, impossible
since it is supported on a single dual pair.
At three each rational six must have a partner
as in Proposition~\ref{li:conductor}. Since three is inert
in $\Q(\sqrt5)$ they must pair together, contrary
to local integrality of their mass $1/3$.
At $U_{10}$ the valuation of the length equals
that of the different at two. Hence the quadratic
factor splits off by the conductor formula,
contrary to $a\ne b$ on it.

\paragraph{Residues.}
At two consider residue characters up to the
residue Galois action. This gives unions of
geometric blocks. The dimension field and the
quadratic fields here have a unique dyadic place.
This includes a possible quadratic field at two
twelves, since its discriminant has absolute
square class one or five and divides $144$.

Consider two rational characters of the same
length $h=8$ or $12$. If their residues differ,
each needs a partner by integrality of the block
mass at two. Thus one shares a block with the
dimension orbit alone, the other with $F,F'$.
Let $c$ be the indicator evaluation on the first.
All eight rows are real in this case, so all
simples are self-dual and $c\equiv h\bmod2$.
The individual projection of
Section~\ref{sec:quarticbounded} gives
$16c^2+(h-4c)^2\le4h^2$, hence $c\le2,4$
respectively. By Theorem~\ref{li:transfer} and Corollary~\ref{li:even}
we have $Q+c/h=t+1/h$. But
\[
 1-2/h-t=1/F+1/F'\le1/\sqrt{10}+2/10^5
\]
by the reciprocal difference at five in
\eqref{eq:quarticlongcuts}. Consequently
$t+Q=2t+(1-c)/h>.74$, contrary to
$t+Q\le2/\sqrt8+.00026$.

Each displayed group therefore belongs to one
residue orbit. Test every possible nonempty union of groups
away from the dimension orbit, using
Lemma~\ref{lem:quarticfarplaces}. The $43$
\rankfile{checks/quarticlong85.json}{certificates} leave only the following exceptions.
The nine is isolated and matched by an ordinary
nine, and for short groups $(8,8)$ or $U_8$
the long pair may be separate.

At $W_6,W_{10}$ the projection onto the shorter
quadratic field is unramified with length of
valuation one. If its residue lies in $\F_2$
the index in the maximal order is even.
Thus its trace determinant has nonnegative
valuation, splitting it off as in
Theorem~\ref{thm:quarticlong60}. If its residue
field is $\mathbb F_4$ the projection is maximal,
and Proposition~\ref{li:conductor} allows only one other
factor. But both the dimension field and the
long pair belong to its block.

\paragraph{Ordinary lengths.}
For the other eight rows we have $s<9/16$,
and the largest length in a quartic supplementary
orbit is below $30$, by eight \rankfile{checks/quarticlong85.json}{certificates} each.
There is no such orbit by the same ray test
as in Theorem~\ref{thm:quarticlong60}.
For quadratic pairs take
\[
           V/(V+4)\ge 1/5,\ 1/2,\ 9/10
                           \quad\text{at }5,8,40 .
\]
Indeed the smallest ratio above one at forty is
$19+6\sqrt{10}$. The $48$ tests on two pairs
exclude them.

First leave aside the exception in which $F,F'$
are separate from the dimension orbit.
Every ordinary rational length except the isolated
nine is divisible by four. For a common residue
in $\F_2$ use Theorem~\ref{thm:quarticlong60},
also after removing the nine. In this application
a rational character of valuation one could never
pair just with the dimension field. If there are
two conjugate residues, every ordinary character
field present has residue field containing
$\mathbb F_4$. At valuation one, ramification
again gives nonnegative determinant valuation.
For an unramified character field of degree
four the index is divisible by $2^{4-2}$,
since the residues in all its completions are
determined by one element of $\mathbb F_4$.
For a quadratic field the argument for $W_6$
applies, as there is at least one further
supplementary factor.

With one pair at five and a rational length,
the ratio $(3+\sqrt5)/2$ is impossible by
reduction of the units, except that we can keep
the weaker bound in the test with a nine.
Take $5/9$ in place of $1/5$ accordingly.
By the constant estimate in
Proposition~\ref{prop:quarticordinarylarge} there
are never two fours. With one pair take the
rational lengths to be at least eight, allowing
one four and imposing the nine when present.
The isolated nine is kept separate from the
ordering of the remaining lengths. In particular
an eight may occur beside it. The $48$ tests
exclude a single pair. With
rational lengths alone, the $15$ tests leave
only the signed group $(8,8)$ with all ordinary
lengths at least eight. Here $s<9/16$ gives
four eights or three eights and a twelve.
The latter fails the square test at three.

\paragraph{A separate long pair.}
Suppose now that the long pair is separate.
By Theorem~\ref{li:transfer} the
matching ordinary positions are two supplementary
labels. Their mass is
\[
              a_F=3/4-t=1/2-Q,\qquad .271<a_F<.317
\]
by the bounds on $t+Q$ and $a_F$.
Their column in Lemma~\ref{lem:quarticlongcuts}
is the last column of $A_0$, by the signed class
identity in \eqref{li:mass}. The other
two ordinary positions beside the dimension orbit
have lengths divisible by four if rational,
as they are in its block with residue in $\F_2$.

If the matching lengths are rational they must be even,
since a dyadic unit transfers unchanged.
The smaller must be four. Indeed two lengths
at least eight are too large. With a six,
the only possibilities in the interval are
excluded by local integrality of the mass.
Use the same bounds on the ordinary pairs
and rational lengths as before, retaining $1/5$
at five. For each of the two signed cases
the final ten \rankfile{checks/quarticlong85.json}{certificates} exclude a matching
quadratic pair, a matching four with a quadratic
pair elsewhere, and rational lengths alone.

\paragraph{Four ordinary eights and two signed eights.}
We are left with ordinary lengths all eight,
the short signed lengths both eight, and a
common dyadic residue. Write $\chi_1,\ldots,\chi_4$
for the ordinary supplementary rows and $R,R'$
for the two short signed rows. All are rational.
Indeed the signed rows are real and the earlier
square test and mean-row argument of
Theorem~\ref{thm:quarticordinaryend} apply on
the ordinary side.
Write $L$ for the class forgotten from
the ordinary Perron label. By the proof of
Proposition~\ref{prop:quarticordinaryfields},
\[
               \chi_i(L)=1\quad(1\le i\le4).
\]
It follows that $\beta_R,\beta_{R'}$ are odd.
They must be one since $s=1/2$ and
$\beta_R/8+\beta_{R'}/8<1/2$.
Also $v_2(E)=v_2(D)$ since $E/D$ reduces to one.
This valuation is strictly greater than three by
\eqref{eq:qordinaryhalf} and \cite[Lemma~2.5]{R7}.
Indeed the kernel determinant is $64$,
$v_2(\disc K)=6$ and the projected order has
even index since its residue field is only $\F_2$.

Use $L_i,L_R,L_{R'},L_F,L_{F'}$ for the
corresponding forgotten classes. Set
\[
 b_{ij}=\chi_i(L_j),\quad
 x_i=\chi_i(L_R),\quad y_i=\chi_i(L_{R'}),\quad
 u_i=\chi_i(L_F)=\chi_i(L_{F'}).
\]
These are integers, with $x_i,y_i$ even by
reduction at $E/8$. The six classes
$L_1,\ldots,L_4,L_R,L_{R'}$ all have ordinary
Perron value $D/8$. Thus \eqref{eq:qordinaryhalf}
on their differences gives
\[
                b_{ij}\equiv x_i\equiv y_i\pmod4
                                  \qquad(1\le i,j\le4).
\]
The row and column sums of folded induction give
\[
  x_i+y_i+2u_i=4,\qquad \sum_i x_i=\sum_i y_i=4,
                      \qquad \sum_i b_{ij}=4.
\]
In particular $n_i=(x_i+y_i)/4$ are integers
with sum two.

\paragraph{A second moment.}
Write $a,v$ for the middle diagonal entries
of $A_0,V_0$ in Section~\ref{sec:quarticlongcuts},
using the sum of the two signed eights.
Both are half-integers. Indeed $R+R'$ is even
coefficientwise by common reduction. In either form
its row against a single label at $F$ is in
$\tfrac14\Z$, by insertion and the integral
second rotation as in Section~\ref{sec:quarticsignedsame}.
The two entries at $F,F'$ coincide by symmetry
and conjugacy. The dimension entries on the normalized
sum are $1/2,1$, respectively. The row sum
relations give the assertion.

We have $Q>0$. Indeed the indicator mass at $F,F'$
is $1/2-Q$ and is at most $1/\sqrt{10}+.018$
by the difference estimate at five.
Thus $D_0-V_0\succeq0$ gives
$(1-Q)(2-v)\ge1$ and $v\le1/2$.
Using the four individual ordinary columns in
Lemma~\ref{lem:quarticlongcuts} gives
\[
     2+v\ge2\left(\frac14+\sum_i\frac{n_i^2}4\right).
\]
Thus $\sum n_i^2\le4$. Equality would give
$v=1/2$ and $L_{22}=5/4$, numbering the
dimension sum first. But $D_0+A_0+V_0\succeq3L$
and $D_0+V_0\succeq2A_0$ then give
\[
                  15/4-5/2\le a\le5/4 ,
\]
impossible for a half-integer. Consequently
$\sum n_i^2\le3$. With sum two
the $n_i$ must be $0,0,1,1$ in some order.

\paragraph{The norm difference.}
Choose $n_i-n_j=1$ and write
$X=(x_i-x_j)/4$, $Y=(y_i-y_j)/4$.
Thus $X+Y=1$ and $u_i-u_j=-2$.
Consider $L_i-L_j$. Its ordinary and signed
dimension contributions vanish. In the ordinary
order its squared norm is
\[
    2\sum_k\left((b_{ki}-b_{kj})/4\right)^2
                                      \equiv0\pmod4
\]
since the four integers in parentheses sum to zero.
In the signed order, by reciprocity its evaluations
on the last four rows are
$4X,4Y,-F/4,-F'/4$. Its squared norm is
\[
                    2(X^2+Y^2)+(F+F')/16 .
\]
The two norms agree modulo four. In particular
$v_2(F+F')=5$.

Write $M=v_2(m_F)$ for the valuation of the scale
of $F$. Since $F/F'$ reduces to one, the trace of
the primitive factor has valuation exactly one.
Indeed put $W=F/m_F$. This is a dyadic unit
of residue one and $N(W)=5$. If $W=1+2z$ then
$5=1+2\Tr(z)+4N(z)$, so $\Tr(z)$ is even.
Hence $\Tr(W)\equiv2\bmod4$ and $M=4$.

Finally pair this same signed difference with
$L$, writing $\beta=\beta_F$. We obtain
\[
       \frac12-\frac{\Tr(\beta)}4\in\Z,
             \qquad \Tr(\beta/F)=1-s-2/8=1/4.
\]
The first relation gives $\Tr(\beta)\equiv2\bmod4$.
Since $\beta$ reduces to one by the common
residue and $W'=1+2z'$, we have
\[
        \Tr(\beta W')\equiv\Tr(\beta)+2\Tr(z')
                          \equiv2\pmod4 .
\]
But the second relation gives
$\Tr(\beta W')=5m_F/4$, divisible by four.
This proves the theorem.
\end{proof}
\section{An involution fixing the supplementary lengths}
\label{sec:quarticinvolutionfixed}

\begin{theorem}\label{thm:quarticinvolutionfixed}
Suppose $N_K(D)$ is even, $E$ has degree four, and the
signed complementary codegrees have degree at most two.
If an involution $j$ fixes them all, then
$q_0+q_j>10^{-20}$.
\end{theorem}
\begin{proof}
Suppose $x=q_0+q_j\le10^{-20}$. Use the notation
of Lemma~\ref{lem:qsignedtiny}, including $d$ at $j$,
and put $m_0=t-x$, $r=u/v$, $R=z/y$.
We have $u<v$, $y<z$ by the degree of $E$, and
\[
 n=\tau(X_j)-1=Z(B-C)-(v-u)(A-a)\in\Z_{\ge0}
\]
as the supplementary contribution is unchanged under $j$.
In particular $B>C$. We allow either order of $s,t$.

The estimates \eqref{eq:qrtwopair} with $t-2x$ in place
of $tZ$ there give
\[
 d\in\{5,8,12\},\quad .275<t<.57,\qquad .24<s<.76
\]
as at the end of Theorem~\ref{thm:quarticlowerdegree}.
The same proof with a supplementary pair at $g=d$
excludes a member at least $10^5$.
For a rational length this large the first paragraph
of the proof of Theorem~\ref{thm:quarticfar}
through its two-row table suffices. Every row has
$g\ne d$, and the single pair divisibility at $g\ne d$
used there is irrelevant for testing $g=d$.
There is at least one quadratic pair by
Theorem~\ref{thm:qsignedunits}.

\paragraph{The calculation at the fixed conductor.}
Use the lists of Section~\ref{sec:quarticbounded},
with every $g=d$, and set $M=\operatorname{lcm}(m,f_{\rm rat})$
over the supplementary scales and rational lengths.
Thus $M$ clears $\Tr_K(qY)$ on every integral signed class
$Y$ by the inverse different. The square test for distinct
lengths there still holds, allowing both square classes
$1,d$ when $d=5,8$. Indeed $E j(E)$ has quadratic norm
$N_K(E)$, so its primitive ray allows only these classes,
or $1,6$ at $d=12$. In the latter case $K$ is biquadratic,
so the norm valuation at three is even.
Include also the discriminant of $K$, a square up to $d$
in the cyclic case.

When $j$ fixes all the supplementary lengths we use
the following moments in place of \eqref{eq:quarticboundedmom}.
For $i,k$ the remaining indices,
$U_i U_k/U_j$ has dimension value $\lambda=yz/(uv)$,
a totally positive unit with inverse quadratic conjugate.
Its supplementary values on a quadratic pair are
$(F/F')^{\pm2}$. Thus for $h=1,2$ we have
\[
 (\lambda+\lambda^{-1}-2)^h D(Y)
       +\sum_f\big(V_f(V_f+4)\big)^h D_f(Y)\in\Z,
\]
by adding the inverse and subtracting two before taking
powers. Use the congruences for $Y=1,z_{\rm ind},X_0$,
where $z_{\rm ind}$ is the second-indicator class.
For each take a common residue of the unknown integer
from the first moment and test its square in the second.

The check is in \rankfile{checks/quarticinvolutionfixed.py}{\nolinkurl{checks/quarticinvolutionfixed.py}}.
Use the indicator, group and constant matrix tests of
Section~\ref{sec:quarticbounded}. Omit all additional unit
conditions, the product test and the bounds involving
$q_0=q_j$. Exclude all $\beta_i=1$ by
Corollary~\ref{cor:qsignedbeta}. This is detected by
equality of the group traces with the group sizes,
by AM--GM. At $d$ bound $P_d^2=(2J-s)^2$ from above
using the two signed sums or differences with the
ordinary term as in Theorem~\ref{thm:qsignedequalnorm}
(the sum at five), the ordinary projection including
the $C_1$ components, and
\[
 \sqrt d(t+Q-10^{-9})+\epsilon d P_d^2\le2,\qquad
       \epsilon=2\ \text{at five and }1\ \text{otherwise}.
\]
Use the same roundings as in Section~\ref{sec:quarticbounded},
then round bounds on $J$ outwards on the $10^{-10}$ grid.
Here are the numbers of length lists after the moments
of $1$, choices through the indicator tests, and rows
through the bounds on $J$.
\[
 \begin{array}{c|rrr}
 d&\text{lengths}&\text{indicators}&\text{rows}\\\hline
 5&1273&19&16\\
 8&101805&48&112\\
 12&358&2&3
 \end{array}
\]

\paragraph{Two deletions.}
Four rows at five have $M=3$ and the pair
$3(5\pm\sqrt5)/2$ twice. All four lengths transfer
to the ordinary supplement by Theorem~\ref{li:transfer}.
Thus $O_5\ge4/45$ from their reciprocal differences,
contradicting $\sqrt5(t+Q-10^{-9})+10O_5\le2$
as $t+Q=2/3$.

At twelve we have $s=t=1/2$, $Q=0$ and
$F=4W$ with $W=3+\sqrt3$.
In one row the other lengths are $8,8$ with
$\beta=1$ on both, $\beta_F=W/W'$ and $J>.1775$.
Thus the supplementary contribution to $\tau(X_0X_j)$
is one, giving $H\ge1$. Yet
\[
 H\le2JC+m_0BC\le
       \frac{2J(s-J)}{m_0}+\frac{m_0(s-J)^2}{4yz}<.88 ,
\]
using $Z\le 2/\sqrt{24}+x$ from a conductor at least
$24$ among the remaining two.

In the two other rows the pair is repeated,
$J>.2441$, and the sum of the two evaluations at $F$
is $S=W$ or $2W/W'$. Their product $P_0$ is a
quadratic integer, and the contribution to
$4\tau(X_0X_j)$ of the two pairs is
$\Tr(2P_0/W)$ or $\Tr((S^2-2P_0)/W)$.
Both are even, so $H\ge t$.
If $n=0$, apply the variance identity in
Proposition~\ref{prop:quarticsignedvariance},
using $a+A>B+C$ since $vA> .244$ and $y>.001$
by the biquadratic argument in Lemma~\ref{lem:qsignedtiny}.
This gives $H<t$. Thus $n\ge1$ and as in
Lemma~\ref{lem:qsignednorm},
\[
        Z\ge \frac{m_0}{\sqrt{4J^2+1+4t}-2J}>.38 .
\]
The two other conductors must be even and at most $27$,
hence $8,24$. Their bounds $B_g$ from that lemma
with $W=.38-10^{-9}$ give
$2J-4x\le B_8+B_{24}<.42$, impossible.

\paragraph{Quadratic ratio.}
In every remaining row we have
$M\le190$, $Mt\le98$, $J>.076$.
Suppose first $v/u$ is quadratic.
Use Proposition~\ref{prop:qsignedratio} through the
identity
\[
 (a-b_*)(A-c_*)=\lambda(P_*-H_*)<0 ,
\]
now writing $\lambda=m_0/x$ as there.
In particular $b,c$ are the conductors at $i,k$,
$V=R+1/R-2<570$, $L=tV$, $S_*=sV$, $LP_*$ are
integers and $0\le n<S_*+1$. None of this uses
$s\le t$, only $y>.001$ as above.
Run the quadratic ratio test of
Proposition~\ref{prop:qsignedrows}. With
$\sigma=\sqrt{V/(V+4)}$ we have exactly
$P_b=(2n/V-s)\sigma$ and $P_c=4p_0-2J-P_b$.
Use the same bounds $B_b,B_c$ as there with
$W=t\sigma-10^{-7}$, imposing
\[
 |P_b|\le B_b,\qquad
 -B_c\le2J+P_b\le\min(B_c,s)
\]
up to $10^{-7}$, intersecting with the earlier
interval on $J$. Round $\sigma$ down on the
$10^{-10}$ grid. This leaves only $s=t$,
$d=8$, $\{b,c\}=\{12,24\}$ and
\[
 (L,V)=(1,2),(3,8),(5,12),(36,96),(40,96),(72,192).
\]

A stronger divisibility allows us to use the norm
argument already at the present cutoff. Take
$h=1,3,5,9,10,9$, respectively. Then
$h(R-1)/L$, hence $hb_*,hc_*$, are integral.
On expanding the above identity and substituting
$(1+\lambda)c_*=A+\lambda C$ we obtain
\[
    \lambda P_*=\lambda Cb_*-ac_*+aA,\qquad
                         \alpha\mid hP_* .
\]
Thus $N_K(\alpha)\le(hP_*)^4$ and
$0<P_*<H_*\le1+V/4$. Put $P=\alpha j(\alpha)$.
If $BC<P_*/2$, then $aA>\lambda P_*/2$,
$a>tP_*/8$ by $xA<2$, and $BC>a^2$.
This contradicts the norm bound since
$\lambda>3.7\cdot10^{19}$.
Hence $aA\le2h^4 P_*^3$.
The denominator $e$ of $P_*$ divides $h$ and $Mt$
since $MH$ is integral. In the last case
$M=8$, giving $e\le3$. The absolute quadratic norm
of $e(P-P_*)$ is
\[
       \frac{e^2(aA-P_*)^2}{\lambda}
            \le \frac{4e^2 h^8 (1+V/4)^6}{\lambda}<1 .
\]
Thus $P=P_*$ is a positive integer.
At $t=3/8$ the supplement is $8(2\pm\sqrt2),4,8$,
with evaluations one on the rational lengths.
Thus $P$ is odd by multiplying $\tau(X_0X_j)$ by eight,
since $\Tr(\beta_F^2/(2+\sqrt2))$ is even.

Finally test the positive integers $P<H_*$ with
this parity condition. Use
\[
          P_c=(s-P_b)P/H_*-s
\]
up to $10^{-7}$ in the interval on $J$, since
$B=b_*+(b_*-a)/\lambda$, $C=P/B$.
Each row fails \eqref{eq:qsignedtraces} at a modulus
between two and $124$, as tested in
Proposition~\ref{prop:qsignedratio}.

\paragraph{Quartic ratio.}
We now have $[\,\Q(v/u):\Q\,]=4$.
The argument of Proposition~\ref{prop:qsignedrows}
with $N=M$ gives $r<10^{-8}$ and
\[
 Z-x\ge W=\frac{tJ}{2s-J}-10^{-6}>.04
\]
using the computed lower bound on $J$.
Retain the same conductor tests $gW^2\le(g,4)$,
$|\widehat p_g|\le B_g$ and $2J-4x\le B_b+B_c$,
so $\min(b,c)<350$. For a slight improvement write
$w=p_i-p_k$. Then
\[
  J(m_0^2+Z^2)\le 2Z(m_0w+sZ)+10^{-7}.
\]
Indeed $Z(B-C)\ge(1-r)(J-x)$ and
$2yz(B-C)=m_0 w+Z(s-J)$.
Use $|w|\le\max(B_b,B_c)-J+2x$,
or $|w|^2\le B_b^2-(J-2x)^2$ if $b=c$.
Take $Z$ at its upper bound
$\min(t,\sqrt{(b,4)/b}+x,\sqrt{(c,4)/c}+x)$,
also capped at $(2-b(J-2x)^2)/\sqrt b+x$ for even
$b=c$. This substitution is valid after moving
$JZ^2$ to the right. Replace $m_0$ by $t$ and
allow $10^{-6}$ downwards on $J$ and upwards on $s$
in this test, using the $10^{-10}$ grid.
This gives $17,14$ triples at $d=5,8$ respectively,
all among the $45$ of Proposition~\ref{prop:qsignedrows}.

We detail the applicability of the height and unit
estimates. We have $y>.001$ in biquadratic fields,
and $y>.00006$ in cyclic fields. For the latter
repeat the argument of Lemma~\ref{lem:qsignedtiny}.
Otherwise odd conductor gives $t<.26$, while for
even faithful conductor $g$ we have
$t+Q<2/\sqrt g+.0414-\sqrt g P_g^2$.
This leaves only $g=16$ with $d=8$,
$|P_d|<.271$. But $P_g\ge(s-.271)/2-2x$
contradicts $6(s-.5)^2+4P_g^2<.0414$.
Also $C<(s-J)/m_0<2$ by $|2J-s|<.298$.
Thus $B<12667$, $R<9500$.

The proof of Theorem~\ref{thm:qsignedpair}
applies with $D_f=M$. Indeed $U_j$ is one on the
supplement and $M$ clears every projected trace.
In Lemma~\ref{lem:qsignedgram} use $vA<.76$,
$y(BR)^2<10^{12}$, $BR<2\cdot10^8$ and
$C<2$ in the four squared norms and the row bounds.
In Theorem~\ref{thm:qsignedexception} and the
pair proof, $n<ZB$, $\gamma<(s/t)+B<13000$,
$\gamma-a>(J-xC)/t>.09$ and, when $r<10^{-8}$,
$B>(v-u)(A-a)/Z>.03$. Also
\[
   1/M\le H\le2JC+tBC<11000,\qquad BC>10^{-14}.
\]
For the upper bound use $BC\le(s-J)^2/(4yz)$
and $t/z<2.01$. These bounds preserve all the
numerical estimates there, including the bounds
on $\Tr_K(qW^2),\Tr_K(qXW^2)$ there from $C<2$,
$vA<.76$ and $uA^2<10^{-60}$.
Thus $x\ge10^{-820}$.

For the minimal polynomial $P$ of $\alpha$ we have
$E\mid M P'(\alpha)$ by the polynomial trace formula,
using the projected trace. In particular the upper
bound for $N_K(E)$ in Theorem~\ref{thm:qsignedunits}
still holds, since $A<2\cdot10^{820}$ and $B<760$
in biquadratic fields, $B<12667$ otherwise.
The separation estimate there uses just $M$ in place
of $N$. Finally $L=\tau(U_j+U_j^{-1}-2)$ is integral
and supported in the dimension contribution, so
the denominator of $L/t$ divides $Mt\le98$.
The calculation in that theorem for the same $45$
triples has no denominator this small.
\end{proof}
\section{A large supplementary length beside a quartic dimension}
\label{sec:quarticinvolutionfar}

\begin{theorem}\label{thm:quarticinvolutionfar}
Suppose $N_K(D)$ is even, $E$ has degree four,
the signed supplementary lengths have degree at most
two, and $x=q_0+q_j\le10^{-20}$ for an involution $j$.
If any of these lengths is at least $10^5$ there is
just one, of conductor eight, and the conductor at
$j$ is five.
\end{theorem}

\begin{proof}
Keep the notation of Section~\ref{sec:quarticinvolutionfixed}.
By Theorem~\ref{thm:quarticinvolutionfixed} some pair
is moved, so $K$ is biquadratic.
As there, $d=5,8,12$, $.275<t<.57$ and $s>.24$,
$J>.02$, using only \eqref{eq:qrtwopair} with $t-2x$
in the first bound, as at the end of
Theorem~\ref{thm:quarticlowerdegree}. All mass bounds
in Section~\ref{sec:quarticbounded} still apply.
The norm of $E$ is a square except possibly for
square class two at $d=8$. In that case all three
quadratic fields must admit primitive norm two,
by applying the quadratic ray construction to
$E\,i(E)$ for every involution $i$.

\paragraph{A rational singleton.}
In the proof of Theorem~\ref{thm:quarticfar}
suppose first the large length $N$ is rational.
The arguments through the bound $g<100$ on the
quadratic conductor are unchanged. In the calculation
there drop the condition $m\mid u_f V_f$ and the
final congruence involving $U_j$. This gives
$1085,9265,3095$ choices before the last projection,
then the following four rows, with $B_1=0$ throughout.
The calculation is in \rankfile{checks/quarticinvolutionfar.py}{\nolinkurl{checks/quarticinvolutionfar.py}}.
\[
\begin{array}{c|rrrrr}
 g&m&V_f&r&k&B_0\\\hline
 8&22&196&10&4&4\\
 8&20&196&16&6&4\\
 8&68&1152&14&6&8\\
 12&36&192&6&2&8
\end{array}
\]
In the first row the pair has dyadic valuation $3/2$,
that of the different. Thus it splits off by
Proposition~\ref{li:conductor}, contradicting $a\ne b$
on this pair by Lemma~\ref{lem:quarticfarplaces}.
In the last row the six needs a single totally ramified
partner by the same conductor lemma. The dimension field
contains the unramified quadratic at two. The pair has
valuation two where $3/2$ would be needed.
A block with $N$ is impossible as
$1/6>(1+|c_N|)/N$, by the indicator mass identity.

For the middle rows use $A_0,V_0$ in the order
dimension sum divided by two, $r$, quadratic pair,
$N$. Thus $D_0=\operatorname{diag}(1,1,2,1)$ and put
$m_*=(2,1,2,1)^t$. In each form the middle two
diagonal entries and their mutual entry are in
\[
           \tfrac1r\Z,\qquad \tfrac2m\Z,\qquad
                      \tfrac1{(r,m)}\Z ,
\]
respectively, by Section~\ref{sec:quarticbounded}
and Lemma~\ref{lem:quarticfarplaces}. Take them in
$[-1,1],[-2,2],[-2,2]$ respectively. The middle
rows now follow by the first column and row sums.
Determine the last diagonal by treating the last
entry of the first column as zero, with error on
the diagonal $4/10^5$ for $A_0$ and $.036$ for $V_0$.
Require contraction on these last three rows separately
with weights $D_0^{-1}$, omitting the unknown first
entry of the last row and reducing the modulus of
its diagonal by the error with minimum zero.
The numbers of possibilities for $A_0,V_0$ are
$760,482$ and $1097,272$ respectively.

Take the last three rows and columns of
\[
       D_0+V_0-2A_0,\qquad
       D_0+V_0+2A_0-m_*m_*^t/2 .
\]
Both are positive semidefinite by
Section~\ref{sec:quarticlongcuts}. Increase the last
diagonal for the indicated errors, using only the
$V_0$ error with the plus sign since the omitted
entry of $A_0$ is positive. Also test the first
and last indices in the plus form, bounding its
first diagonal above by
\[
      1-k/r-B_0/m+.009+2(1-1/r-u_f/m)-1
\]
and the modulus of the mutual entry below by
$1-.01804$. Round all allowances up in multiples
of $1/\operatorname{lcm}(2,r,m)$. There is no
surviving combination.

\paragraph{The conductor of the long pair.}
Write $F\ge10^5$ for a quadratic length of conductor $g$.
By the last arguments of Theorems~\ref{thm:quarticlowerdegree}
and~\ref{thm:quarticfar} we have $g\ne d$, $g\le105$,
and any other quadratic pair has both lengths below
$300$. The short rational lengths are below $1100$
by \eqref{eq:quarticfarpair}. Use the interval calculation
of Theorem~\ref{thm:quarticfarpair}, again omitting
$m\mid u_f V_f$ and allowing the norm classes above.
For $g\notin\{5,8,12\}$ we get the same nine choices
and one more at $(5,40)$ with short lengths
$6(2\pm\sqrt2)$ and $B_0=4$. The argument for the
five applies unchanged, and the remaining rows have
$a=1/3$, $b=2/3$ on the short group.

For these rows we use the same argument up to
$t=5/9$ and then the local pairing at three. This includes also a short
pair $12(2\pm\sqrt3)$ with $B_0=8$ if it arises
below, since both diagonals on this pair are multiples
of $1/6$ by Lemma~\ref{lem:quarticfarplaces}.
Thus the long pair has mass $1/9$ and $9\mid F$.
Also $9\mid E$ since $tE$ is integral.

At three all the local factors have ramification
index at most two. On the short group the lengths
have valuation one. A ramified quadratic completion
there has different exponent one, so the dual of
the maximal order is its maximal ideal. The projection
contains this ideal and is maximal by the residue
field. For an unramified quadratic completion
a nonmaximal projection would give determinant
valuation at least zero in the trace pairing,
splitting it off by self-duality. Thus in the
unramified case too we have a maximal projection
with dual the maximal ideal, or the group already
splits off. The maximal projection assertion is
immediate for a rational completion.
In the former situation Proposition~\ref{li:conductor}
requires a single partner with the same dual
condition, hence again valuation one. Neither
long orbit can serve. Thus the short group is a
union of blocks at three, contrary to mass $1/3$.

We now have both conductors in $\{5,8,12\}$, so
$N_K(E)$ is a square. Use the exclusions of
Corollary~\ref{cor:quarticfarpair} and the improved
common-mode bound in Theorem~\ref{thm:quarticfarplaces}.
Comparing the six lists with those for quadratic
$E$ gives exactly two additional rows. At $(8,12)$ the short pair
$6(6\pm\sqrt{24})/2$ has product $108$ indivisible by
its conductor $24$. At $(5,8)$ the short pair
$10(20\pm3\sqrt{40})/2$ has indicator cost eight
and $Q\ge.104$. Thus neither occurs.

At $(8,12),(12,5),(12,8)$ use the argument of
Theorem~\ref{thm:quarticfarplaces}. Its short
quadratic pair is covered above. The dyadic valuation
$9/4$ on the dimension field is still impossible
since $N_K(E)$ is a square. This leaves
$(5,12),(8,5),(5,8)$.

\paragraph{The tests at twelve and five.}
For $(5,12)$ and $(8,5)$ we adapt the arguments of
Theorems~\ref{thm:quarticlong60} and~\ref{thm:quarticlong85}
to quartic $E$.
In Section~\ref{sec:quarticlongcuts} replace the
two zero coefficients by variables $\widehat q_g,
\widehat q_k$. Take
\[
 0\le p_0\le x\le10^{-12},\quad
 -2x\le\widehat q_g+\widehat q_k\le0,\qquad
 |\widehat y_d+Q|,\ |\widehat y_g+\widehat y_k|
                                     \le10^{-8}.
\]
Here the sum of reciprocal coefficients is
$2(q_0-q_j)$, and the indicator bounds use
$x\le10^{-20}$. For the dimension part of the
indicator norm take
\[
 \frac{(Q+\widehat y_g)^2}{2(t+\widehat q_g)}
       +\frac{(Q-\widehat y_g)^2}{2(t-\widehat q_g)}
\]
by Cauchy--Schwarz on the two halves for this mode.
All other constraints in Section~\ref{sec:quarticlongcuts}
apply unchanged.
The verification program
\rankfile{checks/quarticinvolutionfarther.py}{\nolinkurl{checks/quarticinvolutionfarther.py}}
reads the certificates in
\rankfile{checks/quarticinvolutionfarther.json}{\nolinkurl{checks/quarticinvolutionfarther.json}}.
It uses the moving option of
\rankfile{checks/quarticlongcuts.py}{\nolinkurl{checks/quarticlongcuts.py}}.
For the optional search see
\rankfile{checks/quarticinvolutionfarther_find.py}{\nolinkurl{checks/quarticinvolutionfarther_find.py}}.
The \rankfile{checks/quarticinvolutionfarther.py}{inequalities}
admit $151$ \rankfile{checks/quarticinvolutionfarther.json}{certificates}
for $(5,12)$ and $223$ for $(8,5)$.
Thus the bounds and tables in both proofs also
apply to quartic $E$. In particular at $(8,5)$
the argument for two rational characters of equal
length still applies. The extra term $\widehat q_g^2$
on the left of the reciprocal bound in
\eqref{eq:quarticlongcuts} can only strengthen it.

In the case of short lengths eight and sixteen
at $(5,12)$ the valuation of $E$ may now be
half-integral. All four $w_i$ still have the
same parity by the common dyadic residue.
Hence $u_i+v_i=4-2w_i$ has constant residue
modulo four and the sum is divisible by four,
the same contradiction. In the subsequent argument
at $(4,8,8,16)$ the parity of $i(L_F)$ follows
also from $h_i/2-2-c_i$ with $c_i$ even by
reduction at $E/8$. The remaining block, ordinary
length and expansion arguments use the same
character fields and norm square classes. They
therefore exclude both possibilities, as claimed.
\end{proof}
\section{Two units at a cyclic generator}
\label{sec:quarticgeneratorunits}

\begin{theorem}\label{thm:quarticgeneratorunits}
Suppose $N_K(D)$ is even, $E$ generates $K$ and
every signed supplementary length has degree at
most two. If the least nonprincipal reciprocal
$q_j$ occurs at a generator, then $q_0+q_j\ge10^{-20}$.
\end{theorem}

\begin{proof}
Assume otherwise and write $j=\sigma$, $\kappa=\sigma^2$.
Use the cyclic notation
\[
 (q_i)=(u,v,y,z),\quad (p_i)=(ua,J,w,k),\qquad
 (\alpha_i)=(a,A,B,C),\quad r=u/v .
\]
By Theorems~\ref{thm:qsignedgenerator}
and~\ref{thm:quarticgeneratorlarge} we have a
quadratic pair, the four supplementary lengths are
below $10^5$ and the quadratic and faithful conductors
$(d,b)$ are $(5,20)$ or $(8,16)$.
Put
\[
  \Gamma=\Tr_K(q\sigma\alpha),\qquad
  H=\Tr_K(q\alpha\sigma\alpha).
\]
We first obtain a short list for $(t,s,\Gamma,H)$.
We then use $E/\sigma E$ and $D/\sigma D$ in
the four trace identities simultaneously. There
will be no upper bound needed on either dimension.

\paragraph{Lengths and sums.}
Use the group sums, indicator costs, constant and
nonconstant projections of
Sections~\ref{sec:quarticbounded} and~\ref{sec:quarticlongcuts}.
Here $g=d$ on every pair. Take
\[
 \begin{array}{c|cc}
 d&t&\text{upper bound on }t+Q\\\hline
 5&[.367,.545]&\sqrt{8/20}+10^{-8}\\
 8&[.292,.570]&\sqrt{8/16}+10^{-8}
 \end{array}
\]
by Theorem~\ref{thm:quarticgeneratorlarge}, and
use $.085$ for the minimum pair mass throughout.
For $2a_f+b_f$ on a quadratic pair the bounds
$.295,.370$ in Section~\ref{sec:quarticbounded}
still apply, since $Q+2t-1<.278$.
Require $d\mid m^2v_f$ by the different for
$F=mW_f$ and omit two fives by
Proposition~\ref{prop:quarticsignedoddprime}.

Put $M=\operatorname{lcm}(m,f_{\rm rat})$ as in
Section~\ref{sec:quarticbounded}. In particular $M\mid E$.
Write $\Lambda=U_1U_3/U_2$, of dimension value
$\lambda=\varepsilon_d^i=vz/(uy)$, $i\in\Z$.
Here $\varepsilon_d$ is the least totally positive
unit above one in the quadratic field. Multiplying
$1,z_{\rm ind},X_0$ by $(\Lambda+\Lambda^{-1}-2)^h$,
$h=1,2$, use the integral moments
\eqref{eq:quarticboundedmom} with dimension
contributions $t,Q,s$, and with the replacements
\[
        V\mapsto\lambda+1/\lambda-2,\qquad
        V_f\mapsto V_f(V_f+4).
\]
Indeed $z_{\rm ind}$ is the signed indicator sum
and $\Lambda$ evaluates to $(F/F')^2$ at $F$.
Use the congruences on the trace of $\lambda$ and
the period calculation there for $i$.
At four distinct lengths require
\[
         d\prod_f (d v_f)\prod_{\rm rat} f_i
                           \quad\text{in square class }d^i ,
\]
using one factor in the first product per quadratic
pair. This follows from Proposition~\ref{li:conductor}
since $N_K E$ has square class $d^i$, by the
quadratic ray of $E\kappa E$. When two distinct
rational lengths occur, this specifies their product
up to square class one or $d$ even before computing $i$.

We record a local shortcut also useful with other
quadratic conductors. At an odd prime $p$ unramified
in $K$, group the supplementary quadratic pairs by
their conductor $g$ and $V_f\bmod p$, omitting
$V_f\equiv0,-4$. Within each such group
\begin{equation}\label{eq:qgenparity}
                          \sum_f v_p(m_f)\equiv0\pmod 2 .
\end{equation}
In fact, repeated lengths already give even sums,
so take each length in the group of multiplicity
one. Over an unramified splitting extension for $K$
project onto a common reduction of the tuple of
all $U_l$. Such a projection is integral by
\cite[\S2.4]{R7}. The tuple is one on the
stabilizer and $\omega=F/F'$ elsewhere. Its two
orientations remain distinct, since
$\omega+1/\omega=2+V_f$. It picks out exactly
one position from each pair in the group. If a
dimension position matches, the other position
translated by the stabilizing involution also
matches, by $U_{h+l}/U_h=h(U_l)$ on that orbit.
Thus the dimension positions contribute an even
sum of valuations. All selected characters split
over this unramified extension, since the lengths
in the group are distinct. Now use the determinant
of the restricted self-dual pairing as in
Proposition~\ref{li:conductor}.

\paragraph{The constant matrices.}
Use the completion in
\rankfile{checks/quarticgeneratormatrix.py}{\nolinkurl{checks/quarticgeneratormatrix.py}}.
Use $D_0,A_0,V_0,m,e$ as in
Section~\ref{sec:quarticlongcuts}, with $m$ here
the column $D_0 e$. The three positive forms
\[
  4(D_0-V_0),\qquad
  2(D_0+V_0+2A_0)-mm^t,\qquad
  2(D_0+V_0-2A_0)
\]
have known first columns, kill $e$ and sum to
$8D_0-mm^t$. Remove the first coordinate of each
by the Schur complement, requiring a zero column
at a zero pivot. The three residuals have row sums
zero and known sum $L$. For each residual $P$ use
\[
                (2P_{ij}-L_{ij})^2\le L_{ii}L_{jj},
\]
by $-L\preceq 2P-L\preceq L$.
This bounds the entries of $A_0,V_0$ between
groups. Use the denominators of
Section~\ref{sec:quarticbounded}. For an orbit of
two conjugate lengths use also
Lemma~\ref{lem:quarticfarplaces} on its diagonal.
Against a singleton of length $h$ both entries
lie in $(2/h)\Z$, and between two such quadratic
orbits they lie in $2/\gcd(m_1,m_2)$ times $\Z$.
Indeed the sum on the target orbit for one insertion
is rational with denominator dividing the target
scale, and the sum for the conjugate insertion is
its conjugate by symmetry, as in that lemma.

Require equal columns of $A_0,V_0$ for groups
of odd rational length and for quadratic groups
with $2v_2(m_f)+v_2(v_f)=v_2(g)$.
They are unions of dyadic blocks. Indeed the
different gives equality with the maximal-order
dual on the indicated factors, using transitivity
of the different in case of repetition.
Complete by row sums, testing the residuals and
the forms of Lemma~\ref{lem:quarticlongcuts} with
a single ordinary supplementary group. Use exact
positive semidefiniteness on the supplementary
coordinates, with the possible $\beta$ sums of
Section~\ref{sec:quarticbounded}, taking $s>.24$.
Omit all ones by Theorem~\ref{thm:qsignedcycle}.

\paragraph{Product residues.}
Use
\begin{align*}
 \Gamma&=s-\sum_f(V_f C_0+u_fY_f C_1)/(2m_f)+n,
                                      & n&\in\Z_{\ge0},\\
 H&>0, &
 H+\sum_i \beta_i\sigma(\beta_i)/f_i&\in\Z .
\end{align*}
These are the unit coefficients of $X_1$ and
$X_0 X_1$, using $\tau(X_1)\ge1$. The first sum
is over quadratic groups. As in
Section~\ref{sec:quarticbounded} use $u_f N(\beta)$
for the second numerator at a single quadratic
pair, with denominator $m_f$. For repeated rational
lengths take positive integral entries of the
given sum, or integral conjugates in $\Q(\sqrt d)$
with positive norm and that sum.
All $\beta_i$ belong to $K$ by simultaneous induction.

For a repeated pair write the sum at $F$ as
$(h+l\sqrt d)/2$. Take two totally positive
quadratic integers with this sum, allowing rational
integers. Otherwise there is one orbit of four
and $\beta+\kappa\beta=(h+l\sqrt d)/2$.
In the radical coordinates of
\rankfile{checks/quartic_field.py}{\nolinkurl{checks/quartic_field.py}} take
\[
             16\beta=(4h,4l,x_1,x_2),\quad |x_i|\le4h .
\]
Indeed the two moving radicals are orthogonal
in the trace pairing with squared lengths $4a_0$,
$a_0=10,8$ respectively. Their conjugates have
modulus at most $\sqrt{2a_0}$. Use total positivity
and $\Tr_K\beta=h$. Test integrality and all
four signs. The contribution in this case is
$\Tr_K(\beta\sigma(\beta)/F)$, using either generator.

\paragraph{Two real variables.}
Here and below use
\rankfile{checks/quarticgeneratorunits.py}{\nolinkurl{checks/quarticgeneratorunits.py}}.
Write $Z=\widehat q_d=t-2z-2v$,
$Y=\widehat y_d$ for the analogous indicator
coefficient, $P=\widehat p_d=2w+2ua-s$.
To detail the use of \eqref{eq:quarticlongcuts},
put scaled components
\[
 (x_f,y_f,z_f)=
       (C_1,\ell d Y_f/v_f,B_1)/m_f
\]
on each quadratic group of $\ell$ copies of a
pair. Use the scalar product with weights $2/\ell$.
Take $L=2$, $\epsilon=1$ at five, $L=1$ and both
signs $\epsilon$ at eight. Put
\[
 N=(d,2)-\|x_f\|^2,\qquad
 K_\epsilon=4-\|-y_f+\epsilon z_f\|^2,\qquad
 J_\epsilon=\langle -y_f+\epsilon z_f,x_f\rangle .
\]
In addition to the separate bounds on $Z,Y$ use
\begin{align*}
 dP^2 &\le N_*=
 \min\{N,\ (K_\epsilon-J_\epsilon^2/N)/(2L)\},\\
 d(Z+\epsilon Y+P J_\epsilon/N)^2
 &\le (1-dP^2/N)(K_\epsilon-J_\epsilon^2/N-2LdP^2).
\end{align*}
Take the minimum over the permitted signs.
Indeed complete the square in the determinant
inequality there. If $N=0$ take $P=J_\epsilon=0$
and omit all fractions with denominator $N$.
Also
\[
 O_d\le N_c=\min\{(d,2), K_\epsilon/(2L)\}/d,
 \qquad dP^2+\sqrt d\,|Z|\le2\quad(d=8).
\]
For the faithful mode use $e_0=10^{-7}$ and
\[
 \sqrt{b/2}\left(\sqrt{t^2+Z^2}+\sqrt{Q^2+Y^2}\right)
       +b\big(w^2+(J-k)^2\big)\le2+e_0
\]
by \eqref{eq:qcgbound}. Indeed replacing differences
by sums costs at most $2(u+v)$ for the reciprocal
modulus, and less than $10^{-9}$ for the indicator
modulus. The allowance $e_0$ also covers the cost
$2bu$ of using $O_b+2u$ in place of the actual
ordinary contribution $O_b$. Thus the bound holds
as well with $w^2+(J-k)^2$ replaced by $O_b+2u$.

For the interval calculation put
\[
 M(Z)=\big(2+e_0-\sqrt{b/2}(\sqrt{t^2+Z^2}+Q)\big)/b.
\]
Before computing $s$ one can already use
$s\ge1/2-\sqrt{(t+Q-1/2)/6}$, $w\le\sqrt{M(0)}$
and the bound on $P$, omitting the $x_f$.
For each remaining row take
$w\ge(s-\sqrt{N_*/d})/2-10^{-12}$.
This gives an interval for $z$ from $w^2\le M(Z)$
and the separate bound on $Z$.
Subdivide $z$ and then $w$ into intervals of
length at most $.005$, using $w^2\le M(Z)$ again.
Intersect the intervals for $Y$ from the separate,
faithful and completed square bounds. In a rectangle
use the minima of $Z^2,P^2$ on the right sides.
As in Theorem~\ref{thm:qsignedgenerator} put
$I=\sqrt{M(Z)-w^2}$. Then
\[
  (s-w-I-ua)/2\le J,k\le(s-w+I)/2 .
\]
In every retained rectangle $y,z>.0001$, $J,k>.005$,
so $A>B$. Use $0<a<\min(1,B,C)$ and if
$1-s-\sqrt{N_c-P^2}-2I>.001$, also $a\le B^2+e_0$.
Indeed the last condition bounds each ordinary
complementary length of degree four by $4000$ by
inversion. The comparison of squared lengths of
$U_2$ in Theorem~\ref{thm:qsignedcycle} gives
$y^2/u\le w^2/(ua)+5000$ since $w>ua$.

Use $0\le r\le1$ and
\begin{align*}
 \Gamma&=rJ+vB+yk/z+za,\\
 H&=(rJ+k)a+w(J/y+k/z).
\end{align*}
Use the first identity to bound $\Gamma$ and
then to bound $a$ again at each permitted value. Intersect the interval for $H$ with its
residues, bounding $J/y+k/z$ also by $J+k=s-w-ua$
divided by the larger and smaller of $y,z$.
If $\Gamma\ge s$, the argument of
Theorem~\ref{thm:qsignedcycle} with
$n=\Gamma-s$ gives $y>z$, $C>B$, hence
\[
   H<B(s+\Gamma-tB)\le (s+\Gamma)^2/(4t).
\]
Use the upper endpoint for $B$ in the first
bound if it is below the vertex.

As in Section~\ref{sec:quarticbounded} use the
$10^{-9}$ grid for the preliminary cap and
indicator costs. For the rectangles round outwards
on the $10^{-12}$ grid, allowing $e_0$ in the
two trace identities for the omitted term $vB$
and final rounding. The first count below is
after the constant matrices, $\beta$ sums and
three moment tests, before testing the exponent
and the $C_1$ coordinates. The second counts
the resulting choices with the preliminary
bounds for $P$. The last counts distinct tuples
$(Mt,Ms,M\Gamma,MH,M)$.
\[
\begin{array}{c|rrr}
 d&\text{sums}&\text{choices}&\text{tuples}\\\hline
5&64&130&5\\
8&379&777&41
\end{array}
\]

\paragraph{Simultaneous congruences.}
Put $R=E/\sigma E$, $W=D/\sigma D$. For a unit
$L$ of norm one let $L_i$ be the successive
products $1,L,L\sigma L,L\sigma L\kappa L$ and
put $a(L)=\sum_{i=0}^3 L_i$. Thus
$a(R)=tE$, $a(W)=sD$. Directly from the traces,
\begin{equation}\label{eq:qgenunits}
 \Gamma=s\Tr_K\frac{R_3}{a(W)},\qquad
 Ht=s^2\Tr_K\frac{a(R)}{a(W)\sigma^{-1}(a(W))}.
\end{equation}
Write $\rho$ for the generator acting as
\rankfile{checks/quartic_field.py\#L76}{\nolinkurl{rotate}} in the radical basis.
Test both $\sigma=\rho,\rho^{-1}$.
Every totally positive unit is a product of powers
of $c,h,\rho h$, where $h$ is the positive relative
unit generator of \cite[\S10.5]{R7}, checked by
\rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}, and
\[
 16c=(32,0,0,-8)\quad(d=5),\qquad
 16c=(80,24,32,16)\quad(d=8).
\]
Indeed $c\kappa c=\varepsilon_d$ and $c$ is a
totally positive integral unit. Since $R\kappa R=\lambda$,
the exponent of $c$ for $R$ is $i$ above.

For each tuple reduce the six exponents
simultaneously modulo the orders at the primes
\[
\begin{array}{c|l}
 5&41,61,11,181,19\\
 8&17,7,97,193,257,769.
\end{array}
\]
At each step \rankfile{checks/quarticgeneratorunits.cc}{\nolinkurl{checks/quarticgeneratorunits.cc}}
lifts by the least common multiples with the new
orders, retaining compatibility of $i$ with at
least one of the progressions for this tuple.
Apply \eqref{eq:qgenunits} after clearing $M,M^2$.
Since $a(W)$ is a $d$-number and these primes
are unramified, it reduces to zero or is invertible.
Indeed divisibility at one prime over $p$ implies
divisibility at every prime over $p$. If zero, use instead
\[
            M\Gamma a(W)=Ms\sum_i W_i\sigma^i(R_3).
\]
If also $p\nmid M$ and $p\nmid Ms$, require
$a(R)\equiv0$ by $D\mid E$.

Finally if $p\mid M$, or $a(R)\equiv0$ and
$p\nmid Mt$, then $p\mid E$. In this case
$R\equiv\kappa R$. Otherwise the reductions of
the four tuples $\big(g(U_l)\big)_l$ on the
dimension labels are distinct. Indeed coincidence
under any translation forces the cyclic sequence
$g(R)$ of successive ratios to have period two.
Moreover $U_1-U_3/U_2$ vanishes on all supplementary
positions and is a unit at some dimension position
locally. Isolate that position by multiplying by
three differences as in
Proposition~\ref{prop:qsignedmatching}. Its unit
coefficient would have negative valuation.

The final moduli on all six exponents are $180,384$
respectively. Only $d=8$ remains, with
\[
                (4,4,12,4,8),\quad (6,6,6,2,16)
\]
and four residue classes per generator per tuple.
In the second tuple all classes give
$v_2(a(R))=2$, $v_2(a(W))=11/4$. Indeed
$c^{32},h^{16}\equiv1\pmod{32}$ and one can take
the norms of the sums at the indicated representatives,
using total ramification at two. Since $s=t$
this contradicts $D\mid E$.

\paragraph{The first tuple.}
Here $t=s=H=1/2$, $\Gamma=3/2$. The first
calculation of Theorem~\ref{thm:qsignedcycle}
applies with $n=\Gamma-s=1$. All that is needed
beside these values is $A,C>B>a$, $y>z$ as above
and the same projections. If $\lambda\ge1$,
then $r\le z/y$ and the second calculation of
that proof excludes $n=1$.

Otherwise $.057\le z\le.080$ and $B<.34$
by the first calculation. Thus
$\lambda=z/(ry)> .057/.5>(3-2\sqrt2)^2$, giving
$\lambda=3-2\sqrt2$. The dimension
contribution to $\tau(\Lambda X_1)$ is
\[
        \lambda\Gamma+(\lambda^{-1}-\lambda)(vB+za)
                                   \in(.25,.42).
\]
The remaining lengths are $8W,8W'$,
$W=2+\sqrt2$, together with either two eights
or a second copy of the same pair.
In the first case the two rational evaluations
are one and $\beta_F=W/W'$ at $F=8W$. In the
second case the sum there is $2W$. The supplementary
contribution is therefore $1/2$ or $3/2$
respectively, contradicting integrality.
\end{proof}

\begin{corollary}\label{cor:quarticbiquadratic}
In the setting of Section~\ref{sec:quarticsigned}
with $N_K(D)$ even, $K$ is biquadratic.
For quartic $E$, the position of the least
nonprincipal reciprocal is an involution moving
a signed supplementary quadratic pair.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:quartictransitiveend}. For
$E$ of degree below four, Theorems~\ref{thm:quarticlowerdegree}
and~\ref{thm:quarticlong85} give both $\sqrt5$
and $\sqrt2$ in $K$. Otherwise take $j\ne0$
minimizing $q_j$. Then $q_0+q_j<10^{-20}$ by
Corollary~\ref{cor:quarticordinaryend}.
Theorem~\ref{thm:quarticgeneratorunits} makes
$j$ an involution. It moves a supplementary
quadratic pair by Theorem~\ref{thm:quarticinvolutionfixed}.
This excludes a cyclic group since its involution
fixes the unique quadratic subfield.
\end{proof}
\section{An ordinary four and a second rotation}
\label{sec:quarticordinaryfour}
Suppose that a signed supplementary codegree is at
least $10^5$. As in Theorems~\ref{thm:quarticlong85}
and~\ref{thm:quarticinvolutionfar}, the ordered pair
is $(5,8)$ and $K=\Q(\sqrt5,\sqrt2)$. In particular
\begin{equation}\label{eq:qfourh}
                   H=1+2t+Q<2.342 .
\end{equation}
Indeed $t\le1/\sqrt5+4\cdot10^{-9}$ and
$Q\le1/\sqrt5+.00026$ by the mode at five.
Here $H$ denotes just this combination of the two
moments.

\begin{theorem}\label{thm:quarticordinaryfour}
In this setting, suppose that the ordinary
supplement has a four.
Each of its rational lengths prime to three is
less than twenty. If all four lengths are integral
multiples of four, at least one is divisible by three.
\end{theorem}

We will use the second rotation on the ordinary
minus vectors. Write $W$ for the real part of the
form of $ST^2S$ on these vectors. Take $x$ equal
to half the sum of the signed minus dimension
vectors. Let $m$ be the sum of all eight ordinary
minus induction vectors. In particular $Wm=m$,
since $Sm$ is the sum of the signed plus induction
vectors. Define
\[
                 c(Y)=\langle STx,Y\rangle .
\]
On an ordinary minus induction vector of length
$h$ this is $\Tr_K(1/h)/2$, in particular $2/h$
for rational $h$, and $c(m)=2$.

\begin{lemma}\label{lem:quarticordinaryfour}
On the space of real Galois invariant sums of ordinary
minus induction vectors fixed by the local group at
three, we have
\begin{equation}\label{eq:qfourcross}
        c(Y)^2\le\frac H4\,
                   \frac{\|Y\|^2+\langle Y,WY\rangle}2 .
\end{equation}
This includes $m$ and the sum on any rational length
prime to three.
\end{lemma}

\begin{proof}
We give the operator argument, using
Lemma~\ref{li:shell} and Corollary~\ref{li:dyadic}. At odd
places take upper triangular invariants and at two
take invariants of the diagonals and even upper
unipotents. Both endpoints have these invariances.
On joint summands at the odd primes the compressions
of $S$ and $ST^2S$ have the same factor $\lambda$,
a product of numbers $1,0,-1/p$. Thus $\lambda$
lies in $[-1/3,1]$, improved to $[-1/5,1]$ on the
part meeting $Y$.

At two use invariants of the kernel of reduction
modulo two. On the orthogonal complement the
compression of $S_2$ vanishes, including with the
translate $T_2 x$ as source. The form
$I+2\Re S+\Re(ST^2S)$ on $x$ is nonnegative
there by contraction. On the kernel invariants
the dyadic part of $ST^2S$ is the identity.
On the two eigenspaces of $S_2$ the form therefore
has values $1+3\lambda$ and $1-\lambda$.
Only the positive eigenspace contributes to $c$,
since $T_2 S_2 T_2=S_2 T_2 S_2$ on this space
of kernel invariants and $T_2 Y=Y$. On each
contributing summand the cross operator has norm at
most $|\lambda|$. Now
\[
          \lambda^2\le\frac{1+3\lambda}4
                          \frac{1+\lambda}2
                \qquad(-1/5\le\lambda\le1).
\]
Use Cauchy--Schwarz and add the nonnegative
remaining contributions to the two forms. On $x$
the first form gives $H$ by the signed minus
moments in Proposition~\ref{li:constant}. The final assertion
follows from local invariance of the induction sum
and isolation at three, using
Theorem~\ref{li:invariance} and Corollary~\ref{li:support}.
\end{proof}

For ordinary induction labels $i,j$ write
$L_j$ for the forgotten class and $h_i$ for the
length. For a rational character $\chi_i$,
\begin{equation}\label{eq:qfourrotation}
        h_i W_{ij}=\chi_i(v_j),\qquad
        \tau(Xv_j)\equiv\tau(X^2 L_j)\pmod2
\end{equation}
on self-dual integral classes $X$ of the ordinary
order, with $v_j$ integral. Indeed take the difference
of the second rotation vectors for insertions
$j,Jj$, using $J$ here for the central sign.
Both have twist one. Each vector has equal
coefficients on opposite lifts, since $ST^2S$
preserves sectors and the signed characters
separate the signed classes, by \cite[(2.5)]{R7}.
Use one coefficient per pair in the difference.
This cancels the factor two in the upstairs codegree.
Since $F(Jj)=\epsilon F(j)$ for the sign
$\epsilon$ upstairs, modulo two the two traces
add to the dimension of the space downstairs.
This gives the formula on simples
with the duality in the trace pairing, and hence on
self-dual sums by commutativity.

\begin{proof}[Proof of Theorem~\ref{thm:quarticordinaryfour}]
The four is unique by the constant estimate in
Proposition~\ref{prop:quarticordinarylarge}.
Write $A$ for its ordinary minus vector and
$\chi_A$ for its rational character. Since
$\chi_A^2=4\chi_A$ as a row in the ordinary order,
\eqref{eq:qfourrotation} gives $W_{AA}\in\tfrac12\Z$.
Use $Y=m+2A$ in \eqref{eq:qfourcross}. If
$W_{AA}\le1/2$ we get $9\le15H/4$, impossible.
Thus $WA=A$.

In \eqref{eq:qfourcross} we may bound the last
factor by $\|Y\|^2$. If another rational length
$h$ prime to three is at least twenty, project
onto $A$, the group of that length, and the sum
of the remaining positions. This gives
\[
        H/4\ge1/4+(2/h)^2+(3/2-2/h)^2/6
                          \ge1/4+.01+1.96/6,
\]
a contradiction. Indeed taking the group rather
than a single position can only increase this
lower bound, by Cauchy--Schwarz.

If all the lengths are multiples of four prime
to three, the other three are eights or sixteens.
For two such sixteens the same estimate gives
$H/4\ge 1/4+2/64+(5/4)^2/5> .5855$.
Thus the list is $(4,8,8,h)$ with $h=8,16$.
All eight ordinary characters have common reduction
at two. A nonempty block of supplementary characters
alone would have nonintegral dyadic mass. Since the
four is rational and $K$ has just one dyadic place,
its block contains the entire dimension orbit.
The signed characters have the same reduction by
Theorem~\ref{li:transfer}.

The case $h=8$ is impossible and at $h=16$ the rows
are rational, as in the last part of
Theorem~\ref{thm:quarticlong60}. In detail,
$\disc K$ and $N_K D$ are squares, and the signed
characters allow at most one dual pair, since
the dimension orbit and the distinct conjugate
lengths of conductor eight are real. In the case $h=8$ the square
test requires a quadratic pair over
$\Q(\sqrt{\pm2})$, since the character fields at
eight are unramified away from two. Its integral
mean row and $\chi_A$ have squared length four
and equal reduction. Their half-sum gives a second
invertible. At $h=16$ the only possible nonrational
pair is over $\Q(\mathrm i)$, with imaginary part
of squared length four supported on one dual pair,
which is impossible.

Write $B,C,G$ for the two eights and the sixteen,
and $O$ for half the sum of the four ordinary
dimension vectors. Put $b_Y=\chi_A(L_Y)$. This is
one at each ordinary dimension label by positivity
and \eqref{eq:qordinaryrows}. It is even at
$A,B,C$ by comparison with $E/h_Y$, since $16\mid E$.
It is therefore even at $G$ too by the folded
induction sum. Apply \eqref{eq:qfourrotation}
to $(\chi_A-\chi_i)/2$ for $i=B,C,G$. Orthogonality
gives
\[
             h_i W_{iY}\equiv2 b_Y\pmod4
\]
since $WA=A$ and $8\mid h_i$. At the four
ordinary dimension labels the entries in each
of these rows agree, by the insertion formula
with the rational character as insertion and
Galois action on the target.

For $B,C$ this common entry is $1/4$. Indeed it
is $\pm1/4$ by the row norm. With $-1/4$ the last
three entries must sum to two and have squares
summing to at most $3/4$. Let $g$ denote the
common entry for $G$, put $d=W_{BG}+W_{CG}$
and $w=W_{GG}$. We have
\[
  g\in\{\pm1/8,\pm3/8\},\qquad
  d\in\tfrac12\Z,\qquad w=1-4g-d.
\]
We claim $g+d\ge1/8$. For $g<0$ use $w\le1$.
For $g=1/8$ use $w<1$.
For $g=3/8$ the norm gives
$4g^2+d^2/2\le1$, leaving only $d=-1/2$
to exclude. But on $O,B+C,G$ the form $I+W$
would have matrix
\[
              \begin{pmatrix}
               9/8&1&3/4\\
               1&5/2&-1/2\\
               3/4&-1/2&1
              \end{pmatrix}
\]
of determinant $-5/8$.

Finally take $Y=2m+3A+B+C-G$. By the row sums,
\[
      c(Y)=47/8,\qquad \|Y\|^2=60,\qquad
      \langle Y,WY\rangle=57+w-3d\le115/2 .
\]
Equation~\eqref{eq:qfourcross} gives $H\ge47/20$,
contrary to \eqref{eq:qfourh}.
\end{proof}
\section{The prime three beside an ordinary four}
\label{sec:quarticordinarythree}

Keep the setting of Section~\ref{sec:quarticordinaryfour}.
We now assume that the two orders have a common
dyadic residue.

\begin{theorem}\label{thm:quarticordinarythree}
If the four ordinary supplementary lengths are
rational and include a four, their list is
\[
                        (4,8,8,36n^2),\qquad n\in\Z_{>0}.
\]
Their characters are rational.
\end{theorem}

Use $A,m,W,c$ as before. For $x$ the normalized
signed minus dimension sum let $z$ denote the
projection of $STx$ on the ordinary minus
induction space. Thus $\langle z,Y\rangle=c(Y)$
there. Write $L=\|z\|^2$. In particular
\begin{equation}\label{eq:qthreebudget}
  L=s^2+\sum_{i=1}^4 4/h_i^2
     \ \le\ (1+t+Q)/3< .6317 .
\end{equation}
Here the $h_i$ are the four ordinary supplementary
lengths. Use Lemma~\ref{lem:quarticlongcuts} and
the bounds preceding Theorem~\ref{thm:quarticordinaryfour}.

\begin{lemma}\label{lem:qthreebudget}
If $Y$ is an ordinary minus induction vector
of a rational character of two-power length, then
\[
 \big|\langle z,(I-W)Y\rangle\big|^2
       \le\big((1+t+Q)/3-L\big)
                      \big(1-\|WY\|^2\big).
\]
\end{lemma}

\begin{proof}
Let $P$ project to the whole ordinary minus
space fixed by $T$ and the diagonals and put
$Z=PSTx$. We have $\|Z\|^2\le(1+t+Q)/3$ by
the same twist average as in
Lemma~\ref{lem:quarticlongcuts}, keeping all
the twist-one weight. Indeed $STx$ is rational
by the dimension trace.

Write $W'$ for the real part of $PST^2SP$,
taking the self-adjoint part on this space.
It compresses to $W$ on the Galois invariant
induction sums. Here $WY$ is constant on
each orbit, by integrality after scaling by the
length of $Y$ and conjugacy on the other index.
The vector $Y$ is fixed at all
odd primes. On the part fixed at these primes
the projection of $Z$ is fixed by $W'$.
Indeed in $PSTx$ the dyadic compression of $S_2$
kills the part off the kernel invariants modulo
two, as in Lemma~\ref{lem:quarticordinaryfour}.
On the kernel invariants $S_2T_2^2S_2$ acts
as the identity. The projections used here respect
the sign spaces, since the odd local factors
and the dyadic kernel commute with the sign
and its $S$-conjugate.
Thus $\langle Z,Y-W'Y\rangle=0$. Subtract the
induction contributions and use Cauchy--Schwarz
on the two remainders, with $\|W'Y\|\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quarticordinarythree}]
All lengths in the ordinary supplement are
multiples of four as in Theorem~\ref{thm:quarticlong60}.
They are $4,8,16$ or divisible by twelve, by
Theorem~\ref{thm:quarticordinaryfour}.
At least one is divisible by twelve.
We first exclude twelve itself.

\paragraph{A rational row of valuation one at three.}
Such a row must share its block over $\Z_3$ with
just one other factor, a totally ramified field
with maximal projected order, by
Proposition~\ref{li:conductor}. Neither completion
of $K$ at three is totally ramified. For a rational
partner the lengths $h,h'$ both have valuation one.
They cannot both be twelve by local integrality
of the reciprocal mass. Their block sum is fixed
at three, and $2/h+2/h'\le1/4$. On $A$, their sum
and the remaining five positions use
\eqref{eq:qfourcross} with $W\preceq I$. We get
\[
       H/4\ge 1/4+(1/4)^2/2+(5/4)^2/5 >.5855,
\]
a contradiction, since the expression decreases
up to $2/h+2/h'=1/4$.

For a quadratic partner of length $h'$ the
projection of the local block to that field has
dual the maximal ideal. Hence $v_3(h')=1$
by the tame different. If three splits, take
the block containing the rational row and
average its sum over the Galois action. The
argument for a rational partner still applies
if the lengths are not both twelve. Averaging
can only decrease the norm of each test vector,
and the reciprocal mass of two twelves is again
impossible. If three ramifies, both conjugates
belong to the block. Unless all three lengths
are twelve, the three positions contribute at most
$5/12$ to $c$. This gives
\[
        H/4\ge1/4+(5/12)^2/3+(13/12)^2/4 >.5855 .
\]
In these applications the block sums are fixed
by Theorem~\ref{li:invariance}, applied also to
their sign translates. At an odd prime the two
sectors of the induction labels are separated
by the sign character.

\paragraph{A quadratic pair at twelve.}
A cubic orbit of twelves fails the discriminant
test of Proposition~\ref{prop:quarticordinaryfields},
since a cyclic cubic has square discriminant.
For a quadratic orbit write the rows as
$a\pm b\sqrt d$ with squarefree $d$.
The discriminant divides $144$, so
$|d|\in\{1,2,3,6\}$. We have $a,b$ integral.
Indeed for $d=-3$ the common dyadic residue is
in $\mathbb F_2$, excluding odd coefficients of
$(1+\sqrt{-3})/2$. The other possibilities
have the indicated integral basis. We have
\[
                  \|a\|^2=6,\qquad |d|\|b\|^2=6 .
\]
If $2\mid d$ then $a\equiv\chi_A\bmod2$,
contrary to the squared norms modulo four.
For $d=-1$ the imaginary part is supported on
one dual pair at most, so its squared norm
cannot be six.

For $|d|=3$ the projection at three is maximal
since $\|b\|^2=2$. Its dual is the maximal ideal.
The partner must be the last rational row by
the same local argument. Hence we have three
twelves. Write $\chi$ for the rational twelve.
Then $u=(\chi-a)/3$ is integral and
\[
      \|u\|^2=\|b\|^2=2,\qquad u\perp b,\qquad
                       u\equiv b\pmod2 .
\]
The two vectors have the same two positions of
support and both are perpendicular to the
positive Perron row. This is impossible.

\paragraph{Larger multiples of twelve.}
By the valuation-one argument every multiple
of twelve on a rational character is now
divisible by $36$. In particular $24$ must
occur at least twice if present.
By \eqref{eq:qthreebudget} the second smallest
length is eight. Indeed if the other three
lengths are at least sixteen, they are at least
$(16,16,36)$ or $(16,24,24)$ in increasing order.
Both give $L>.64$. Here increasing a length
increases $L$, by differentiation in its reciprocal.
With an eight present the last two lengths
cannot both be at least $24$ unless both equal
$24$, since $(4,8,36,36)$ gives $L>.64$.

Suppose that the last two lengths are $24$.
The discriminant test requires a quadratic pair
over $\Q(\sqrt{\pm2})$. At three this is either
split or unramified quadratic. If the projected
order is not maximal, its index is divisible by
three. Thus the determinant of its weighted trace
form is integral at three, forcing it to split
off by self-duality as in
Theorem~\ref{thm:quarticlong60}. This contradicts
the mass $1/12$. In the split case with maximal
projection each factor needs a totally ramified
partner, which is impossible.

Thus the partner of the unramified quadratic
factor must be one of the two dimension factors,
with maximal projection and $v_3(D)=1$. This
follows from Proposition~\ref{li:conductor}, since the
residue field of the partner is $\mathbb F_9$.
The simultaneous units $U_i$ evaluate to one
on both members at $24$, so all four conjugates
of $D$ have pairwise ratios reducing to one.
The remaining dimension factor would have
reciprocal mass of valuation $-1$, a contradiction.

\paragraph{The sixteen.}
If the third length is sixteen, the last length
$h$ is a multiple of $36$. It is twice a square
by the discriminant test, since all four lengths
are different. Thus $h=72$ by
\eqref{eq:qthreebudget}, which excludes $h\ge100$.

Write $B,C,G$ for the eight, sixteen and $72$.
As in Theorem~\ref{thm:quarticordinaryfour} the
four values $\chi_A(L_Y)$ for $Y=A,B,C,G$ are
even. Indeed $16\mid E$ gives this except at
$C$, then use the sum. Hence
\[
 g=W_{CP_l}\in\{\pm1/8,\pm3/8\},\qquad
 i=W_{CB},\quad j=W_{CG}\ \in\tfrac12\Z,\qquad
 w=W_{CC}=1-4g-i-j ,
\]
where $P_l$ denotes any ordinary dimension position.
If $w\le0$, apply \eqref{eq:qfourcross} on
$A,m-A,C$. Projecting first on $A,m-A$ gives
\[
       H/4\ge \frac47+
         \frac{(1/8-3/14)^2}{1/2-1/7}>.5855 .
\]
Thus $w\ge1/2$. The bound
$4g^2+i^2+j^2+w^2\le1$ leaves $w=1/2$ and
\[
 (8g,2i,2j)=(1,0,0),\ (1,1,-1),\
                         (1,-1,1),\ (-1,1,1).
\]
But $s=79/144$ and $L>.6298$. Substitution gives
\[
 \left(4g(1/8-s/2)+i(1/8-1/4)+j(1/8-1/36)\right)^2
     > .002(1-4g^2-i^2-j^2-w^2)
\]
in all four cases, contradicting
Lemma~\ref{lem:qthreebudget} on $C$.

It remains to consider $(4,8,8,h)$ with
$36\mid h$. The rows at eight are rational by
the mean-row and dual-pair arguments of
Theorem~\ref{thm:quarticordinaryfour}. Thus $h$
is a square, proving the theorem.
\end{proof}

\section{A four and two eights on the ordinary side}
\label{sec:quarticordinaryplus}

\begin{proposition}\label{prop:quarticordinaryplus}
In the setting of Section~\ref{sec:quarticsigned},
suppose that both orders have a common dyadic
residue. The ordinary supplement cannot consist
of four rational characters of lengths $4,8,8,h$.
\end{proposition}

\begin{proof}
Use the ordinary \emph{plus} vectors, writing
$A,B,C,G$ for the four positions in that order.
Put $u=B+C$ and let $P$ be the sum on the four
ordinary dimension positions. Set
\[
                 V=\Re(ST^2S),\qquad
                 s_{ij}=\langle i,Sj\rangle,\quad
                 v_{ij}=\langle i,Vj\rangle .
\]
Here real parts are taken in the folded basis.
Both $S$ and $V$ fix $P+A+u+G$. At a rational
row $i$ of length $h_i$ the scalars $h_i s_{iY}$
and $h_i v_{iY}$ are integers for every ordinary
induction position $Y$, and each is constant
on the dimension orbit. Indeed use \cite[(2.2),
(2.5)]{R7}, inserting at $Y$ for integrality and
at $i$ for conjugacy. Formula~\eqref{eq:qfourrotation}
holds for the plus vectors too, now adding the
two rotations in place of subtracting them.
In particular $h_i v_{iY}$ is even for
$i=A,B,C$ by taking $X=\chi_i$.

\paragraph{The dimension entries.}
Put $a_i=\chi_i(V_0)$ with $V_0$ still the
forgotten Perron class. These are positive integers.
For $A$ the four dimension entries are $a_A/4$,
so $a_A=1$ by the norm and row sum.
For either eight $i$, $a_i$ is odd by common
reduction. To exclude $a_i\ge3$ put $d=8s_{ii}$.
By \eqref{eq:qordinaryrows} and the remaining
three entries in the row,
\[
        4a_i^2+d^2+(8-4a_i-d)^2/3\le32+4d .
\]
At $a_i\ge3$ even $4a_i^2+(d-2)^2\le36$
would require $a_i=3,d=2$, which is impossible
in the displayed inequality. Thus $a_B=a_C=1$.

At each dimension position $Y$ we have $v_{AY}=0$.
Indeed the value is a multiple of $1/2$, and
either nonzero choice exhausts the norm without
giving the row sum. Put $b_Y=4s_{AY}$ at every
ordinary induction position. For $i=B,C$ take
$X=(\chi_A-\chi_i)/2$ in the rotation parity.
Since $X^2=\chi_A+2\chi_i$ in the ordinary order,
\begin{equation}\label{eq:qplusgrid}
             8v_{iY}\equiv4v_{AY}+2b_Y\pmod4 .
\end{equation}
Thus $v_{iY}=1/4$ on the dimension orbit.
Indeed the norm leaves just $\pm1/4$ and with
the negative sign the remaining four entries
would sum to two with squared sum at most $3/4$.

\paragraph{The four positions summed in two ways.}
Since $8\mid E$, $b_A$ is even by reduction of
the forgotten class at $E/4$. Also $b_B,b_C$
have the same parity by comparison at $E/8$.
Hence $b_G$ is even by the sum. In
\eqref{eq:qplusgrid} take $Y=A$ to see that
$v_{AA}$ is integral. Compare the two formulas
at $v_{BC}=v_{CB}$ to see that $v_{Au}$ is
integral. Now $Vu$ already has projection $P/2$
of squared norm one. If $|v_{Au}|\ge1$ the only
possibility would be $Vu=P/2\pm A$, violating
the row sum. It follows that
\[
   v_{Au}=0,\qquad v_{AA}=\alpha\in\{0,1\},
   \qquad v_{uG}=j,\quad v_{uu}=-j,\quad
                         3j^2/2\le1 .
\]
Here use $v_{AG}=1-\alpha$ and project $Vu$
on $P,u,G$.

Write $a=s_{AA}, b=s_{Au}, d=s_{AG}$. These
are half-integers and $a+b+d=0$. Let $R$ project
onto twist one in the ordinary plus space.
Since $A$ is fixed at odd primes, $SA$ is
supported at twists of two-power order. Thus
\begin{equation}\label{eq:qplustrace}
               \|RSA\|^2\le(1+\alpha+2a)/4 .
\end{equation}
Indeed $SA$ is rational and its first two twist
moments have real parts $a,\alpha$. Average
$1+2\Re\theta+\Re\theta^2$ on each dyadic order,
giving four at one and a nonnegative number
elsewhere.

Projecting on $P,A,u,G$ gives
\[
        1/4+a^2+b^2/2+d^2\le(1+\alpha+2a)/4 .
\]
Hence $(a,b,d)$ is $(0,0,0)$,
$(1/2,-1/2,0)$ or $(1/2,0,-1/2)$.
Moreover $\langle RSA,Vu\rangle=b$.
Indeed both sources are fixed at all odd primes.
The vector $RSA$ is diagonal invariant, so
we may use the upper triangular compression
at two. The identity $[S_2][V_2]=[S_2]$ of
\eqref{eq:qlsdy} gives the stated pairing.
On removing the same four
projections from $RSA$ and $Vu$, Cauchy--Schwarz
therefore gives
\[
 \big(b-1/2+bj/2-dj\big)^2
  \le \big((\alpha+2a)/4-a^2-b^2/2-d^2\big)
                                      (1-3j^2/2).
\]
In the second case the first factor on the
right is at most $1/8$ and the absolute value
on the left before squaring exceeds $3/4$.
In the third the right side is zero and $j\ne1$.
Thus $a=b=d=0$, forcing $\alpha=1,j=0$
and equality. In particular
\[
                   VA=A,\qquad Vu=P-2RSA .
\]
Indeed the two remainders are negatively
proportional with norms $1/2,1$, respectively.

Since $T^2 SA=SA$ we have $2RSA=SA+TSA$.
Pairing the last formula for $Vu$ with $SY$
for $Y=u,G$ and using $STS=T^{-1}ST^{-1}$ gives
\[
           s_{uY}=\langle P,SY\rangle-s_{AY}.
\]
At $u$ this says $s_{uu}=1$. The induction sum
now gives $s_{uG}=0$. But at $G$ the same formula
gives $s_{uG}=4a_G/h>0$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:quarticordinaryplus}
When one signed supplementary length is at least
$10^5$ and there is a common dyadic residue, an
ordinary four requires a nonrational ordinary
supplementary length.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{thm:quarticordinarythree}
and Proposition~\ref{prop:quarticordinaryplus}.
\end{proof}

\section{The dyadic residue at five and eight}
\label{sec:quarticlongresidue}
Continue in the setting of Section~\ref{sec:quarticsigned}
with $N_K(D)$ even. All
signed supplementary lengths have degree at most
two by Theorem~\ref{thm:quartictransitiveend}.
For quartic $E$ take the small involution of
Corollary~\ref{cor:quarticbiquadratic}.
Suppose that a signed supplementary length reaches
$10^5$. We use
Theorems~\ref{thm:quarticlong85}
and~\ref{thm:quarticinvolutionfar} together. Thus
$K=\Q(\sqrt5,\sqrt2)$ and the long pair $F,F'$
is at eight. The other two signed lengths will
be called the short lengths.

\begin{theorem}\label{thm:quarticlongresidue}
All ordinary and signed characters have a common
dyadic residue. Consequently every rational
ordinary supplementary length is divisible by
four, and the presence of an ordinary four requires
a pair of distinct quadratic lengths.
\end{theorem}

We specify the projection tests. Use
Section~\ref{sec:quarticlongcuts}, with the two
variable Fourier coefficients as at the end
of Theorem~\ref{thm:quarticinvolutionfar}.
To include quadratic $E$ in the very same tests,
take $0\le p_0\le x\le 2\cdot10^{-9}$ and
$.00026$ in both indicator errors. The new
coefficients are then zero in the quadratic case.
Write $D_0,A_0,V_0,m,c$ as in that section, and
set $H_0=D_0+2A_0+V_0$.

\begin{lemma}\label{lem:quarticlongresidue}
We have
\begin{equation}\label{eq:qresgram}
 \begin{pmatrix}D_0&A_0\\ A_0&D_0\end{pmatrix}
 \succeq
 \binom{A_0}{V_0}D_0^{-1}
               \begin{pmatrix}A_0&V_0\end{pmatrix}.
\end{equation}
On short groups of lengths prime to three,
\[
                H_0/4\succeq cc^t+(m-2c)(m-2c)^t/4 .
\]
If there is an ordinary four $A$ with column $u$
on the signed groups, then on all groups
\begin{equation}\label{eq:qresfour}
         H_0/4\succeq uu^t+(m-u)(m-u)^t/7 .
\end{equation}
One can also add $bb^t/(1-u^tD_0^{-1}u)$ to
the right of \eqref{eq:qresgram} for a positive
denominator, where
\[
          b=\binom{u-A_0D_0^{-1}u}{u-V_0D_0^{-1}u}.
\]
\end{lemma}

\begin{proof}
Take the images of the signed minus sums under
$S$ and $ST^2S$, using real parts of scalar products.
Their mutual pairing is $A_0$ since $T^2$ fixes the
sources. Project onto the same induction groups.
This proves \eqref{eq:qresgram}. In
Lemma~\ref{lem:quarticordinaryfour} replace the
normalized dimension sum by any real combination
$X$ of the groups and take the functional
$\langle STX,Y\rangle$. The bound there holds
whenever \emph{either} endpoint is fixed at three.
Indeed it is only on a summand meeting both that
the bound $-1/5$ is needed. Bound the second
factor by $\|Y\|^2$. For short groups prime to three
take $Y$ on the ordinary dimension sum and its
complement. For general $X$ take it on $A$ and
the remaining seven positions. This gives the
next two assertions.

Finally $WA=A$ gives $T^2 SA=SA$ by unitarity.
Thus $v=TSA=T^{-1}SA$ belongs to the signed minus
space, and $Sv=v$ by the modular relation.
Also $ST^2Sv=v$. Its projection coefficients on
the signed groups are $D_0^{-1}u$. Taking its
orthogonal remainder as a further target in the
first projection proves the last assertion.
If this remainder has norm zero then $b=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quarticlongresidue}]
The finite tests use \rankfile{checks/quarticlongresidue.py}{\nolinkurl{checks/quarticlongresidue.py}}
and \rankfile{checks/quarticlongresidue.json}{\nolinkurl{checks/quarticlongresidue.json}}.
As in Theorem~\ref{thm:quarticlong60}, first impose
conductor divisibility and the dyadic partner test
at valuation one on distinct rational lengths.
Here a partner on $F,F'$ would require valuation
two, hence primitive norm one. The $667$ choices
give $589$ exclusions already with the tests
of Section~\ref{sec:quarticlongcuts}. In the
following tests on the remaining $78$ also use
Lemma~\ref{lem:quarticlongresidue}.

\paragraph{Short quadratic lengths.}
At conductor eight the pairs of scale twice an odd
number all have primitive norm two. They split off
at two by equality with the different. The indicator
mass identity leaves just $6(2\pm\sqrt2)$,
where both masses are $1/3$.

This pair gives a single dyadic block with rational
residue. By Theorem~\ref{li:transfer} and Corollary~\ref{li:even}
the matching ordinary block has two labels,
mass $1/3$ and column equal to the short column
of $A_0$. It misses the ordinary dimension labels,
since it would have to contain all four if it met
one. The two matching lengths are rational or form
a quadratic pair, and likewise for the two other
supplementary lengths. Indeed each length belongs
to $K$ by the dimension of the forgotten class,
and the dyadic decomposition group acts on $K$
as the full Galois group. It preserves the matching
block since the residue is rational.

Use this column in Lemma~\ref{lem:quarticlongcuts}.
One \rankfile{checks/quarticlongresidue.json}{certificate} gives $s<1/2$ and six exclude a
quadratic pair. For the latter use the bounds
$1/5,1/2,9/10$ on $V/(4+V)$ at $5,8,40$ as in
Theorem~\ref{thm:quarticlong85}, taking each of
the two groups in turn and retaining only the
constant cost of twice the squared mass for the
other. All rational ordinary supplementary lengths
are even by dyadic transfer and at least four,
since a two would give a second invertible by
orthogonality to the Perron row. Thus the matching
lengths are $4,12$ or $6,6$.

All signed rows are real, so duality is trivial.
The fields of the matching ordinary characters
are abelian and unramified outside two and three
by the discriminant divisibility of
\cite[Lemma~2.5]{R7}. They have a single dyadic
place, since two generates the units modulo powers
of three. Hence the matching block contains the
full orbits of its characters. At $4,12$ both rows
are rational. Write the signed rows of the short
pair as $a\pm b\sqrt2$, with $a,b$ integral since
the two lengths are distinct. Orthogonality gives
$\|a\|^2=6$. The ordinary row of length four must
agree with $a$ modulo two by the common residue.
This contradicts the squared norms modulo four.

At $6,6$ a nonrational pair would be over
$\Q(\sqrt3)$ by discriminant divisibility.
Its integral $\sqrt3$ coefficient would have squared
norm one and be perpendicular to the Perron row.
Thus both sixes are rational characters. At three
each needs a single totally ramified partner by
Proposition~\ref{li:conductor}. Both completions of $K$
are unramified quadratic, since three is inert
in both $\Q(\sqrt5)$ and $\Q(\sqrt2)$. Neither can
serve, and the sixes cannot pair together by local
integrality of the mass. The two remaining positions
must therefore serve separately. Each length must
be divisible by three and neither can be six by
the same mass test. Thus both are at least twelve,
giving $s\ge1-1/3-2/12=1/2$, a contradiction.

At conductor five with scale
twice an odd number use the unramified argument
of Theorem~\ref{thm:quarticlong85}. More explicitly,
if the residue is rational the index is even and
the projected trace determinant is integral locally,
giving the same contradiction. If the residue
field is $\mathbb F_4$, the long pair is separate,
since its residue is rational. In this case the
projection is maximal on the short pair, so
the dimension completion must be its one partner.
Indeed the dual is the maximal ideal, and the short
pair cannot split off. Testing the long pair alone
as a block gives three exclusions.

\paragraph{Two equal rational lengths.}
Write them as $r,r$. The two characters are rational
or quadratic with field among $\Q(\mathrm i)$ and
$\Q(\sqrt{\pm2})$, by the discriminant test since
$N_K(E)$ is a square and $N(F)$ has square class
one or two. All these fields have a unique dyadic
place. If $r$ has valuation one, the discriminant
eight does not divide $r^2$. Over $\Q(\mathrm i)$
the imaginary part has odd squared norm $r/2$,
impossible by duality. Thus the rows are rational.
They must pair together since there is at most
one other possible partner, the long pair.
Their indicator sum must be two, which leaves
only the two sixes.

For two rational characters of length $6,12$ or
$20$ respectively, use the prime $3,3$ or $5$.
At that prime neither the dimension field nor the
long pair has a totally ramified completion, and
the length has valuation one. Pairing the two
rows together gives nonintegral local mass.
Thus only $8,16$ need consideration for two rational
characters that might have different residues.
In that event one must be in a block with $F,F'$
away from the dimension labels. Indeed neither
rational character can stand alone, and all four
dimension labels are conjugate under decomposition.
At eight this is impossible. The long pair then
has primitive norm two by the square test, and
the determinant valuation on this proposed block
would be odd, being congruent to
$3-v_2(N(F))-v_2(8)$ modulo two.
At sixteen split the indicator sum $8$ as $b,8-b$,
with $b$ even and $b^2+(8-b)^2\le128$.
Each row is real and the indicator parity gives
evenness. Use the two singletons, including the
two costs separately in the indicator norm.
The seven tests with the first in the block of
$F,F'$ exclude this division.

\paragraph{The possible separate blocks.}
It now suffices to test unions of the indicated
groups away from the dimension labels. For a
quadratic orbit or the dimension field there is a
unique dyadic place. If the residue field of
the dimension labels is $\mathbb F_4$, the long
pair gives rational residues outside their orbit.
Otherwise all four dimension labels have the
same residue. Thus if there is more than one
residue, a nonempty union to be tested exists.
By Lemma~\ref{lem:quarticfarplaces} its two columns
must agree. After $352$ exclusions there are
only the following possibilities for such a union.
\[
\begin{array}{c|l}
\text{short lengths}&\text{separate union}\\ \hline
 6,12 & 6,F,F'\\
 9,r\quad(r=8,16,32,36)&9\\
 16(3\pm2\sqrt2)& F,F'
\end{array}
\]
In the last row $F$ has primitive norm one.
Write $F=m_F W$ with $W$ a totally positive unit
of $\Z[\sqrt2]$. By the different,
$v_2(m_F)\ge2$, but $\Tr(W^{-1})$ has valuation
one, contradicting local integrality of the mass.

\paragraph{The six.}
Here the two indicators are both two. The indicator
mass identity on the separate union gives
$t-Q=1/12$, so $H<16/7$ by the bound on $t$.
An ordinary four would require $H\ge16/7$ by
\eqref{eq:qresfour} at the dimension sum.
By Theorem~\ref{li:transfer} the matching
ordinary union has size three and mass
$11/12-t>.469$. The four ordinary dimension labels
are together by decomposition and the two rational
residues. Thus the three positions are supplementary.
All rational ordinary lengths are even by dyadic
transfer and at least six, since length two would
give a second invertible by orthogonality to the
Perron row. If the three lengths are rational
they must therefore all be six, contradicting
local integrality at two.

Consequently one ordinary pair is quadratic,
with mass at least $3/4-t$. Indeed each length
belongs to $K$ by the dimension of the forgotten
class. Use Section~\ref{sec:quarticlongcuts} with
the two rational reciprocals at most $1/6$, and
the three bounds $1/5,1/2,9/10$ on $V/(4+V)$
at $5,8,40$ as in Theorem~\ref{thm:quarticlong85}.
All three cases fail.

\paragraph{The nine.}
By transfer there is an ordinary nine whose column
on the signed groups equals the column of $A_0$
for the signed nine, by the signed class identity
of \eqref{li:mass}. All other characters
have the same dyadic residue. In particular every
other rational ordinary length is divisible by
four as in Theorem~\ref{thm:quarticlong60}.
In the projection tests keep the ordinary nine
separately and sum the other three supplementary
labels. With a quadratic pair, take the remaining
length to be four, eight or at least twelve, and
use the preceding three bounds. With a four
impose also $H\ge16/7$. This gives $36$ exclusions.
With rational lengths and no four take zero to
three eights with the rest at least twelve. This
gives $16$ more exclusions.

We are left with the nine, a four and two multiples
of four. The last two characters are rational.
Indeed if the lengths agree, the square test
requires a quadratic field of absolute discriminant
a square in the nonrational case. This is impossible
since all signed characters are real and hence
duality is trivial. A length of valuation one at
three needs the other as its partner, since neither
the dimension field nor the nine can serve. Two
twelves have nonintegral local mass. Otherwise
their reciprocal sum would be at most $1/8$,
contradicting \eqref{eq:qfourcross} on their sum
as in the proof of Theorem~\ref{thm:quarticordinarythree}.
In particular twelve and $24$ are excluded.
Two eights are impossible by the very argument
of Proposition~\ref{prop:quarticordinaryplus}.
Only the four and both eights need common
reduction there. Evenness at the last position
comes from the sum, and its final entry is
strictly positive independently of reduction.

Thus by Theorem~\ref{thm:quarticordinaryfour}
either both lengths are at least sixteen, or
one is eight and the other is divisible by
$36$. Indeed beside eight the other length must
be twice a square by the discriminant, excluding
sixteen and giving a lower bound of $72$.
There are four exclusions in the first case and
six in the second. For the latter with short
lengths $9,16$, use also the separate four column
\[
                   (2,0,z,-z)^t/4,
                  \qquad z=-2,0,2 .
\]
Indeed $\chi_A(L_9)$ is divisible by four by
symmetry and must vanish by the norm. The two
entries at $F,F'$ agree by conjugacy, so $z$
is even and $4+z^2+z^2/2\le16$.

This excludes all separate unions. The last
assertions now follow from Theorem~\ref{thm:quarticlong60}
and Corollary~\ref{cor:quarticordinaryplus}.
\end{proof}

\begin{corollary}\label{cor:quarticlongresidue}
The short signed data reduce to $40$ possibilities
for the lengths and grouped indicators.
\end{corollary}
\begin{proof}
Of the $78$ choices the valuation and equal-length
tests exclude $16$. The arguments at six and nine
exclude five more. For distinct rational short
lengths $r,s$ the common reduction allows us to
apply \eqref{eq:fourhalf}. Duality is trivial since
all signed characters are real. This excludes a
further $17$ choices, leaving $40$.
The resulting list is given by the predicate
\rankfile{checks/quarticlongresidue.py\#L158}{\nolinkurl{remaining}} on \rankfile{checks/quarticlongresidue.py\#L164}{\nolinkurl{shortlist()}}
in the \rankfile{checks/quarticlongresidue.py}{same program}.
\end{proof}
\section{A moving supplementary pair with bounded lengths}
\label{sec:quarticinvolutionlists}

Keep the hypotheses of Theorem~\ref{thm:quarticinvolutionfar},
but suppose now that every signed supplementary length is
below $10^5$. Write $i,l=i+j$ for the two remaining indices,
and $d,g,k$ for the quadratic conductors fixed by $j,i,l$
respectively. By Theorem~\ref{thm:quarticinvolutionfixed}
some pair is moved by $j$, so $K$ is biquadratic.
Use the notation
\[
 (q_0,q_j,q_i,q_l)=(u,v,y,z),\quad
 (\alpha_0,\alpha_j,\alpha_i,\alpha_l)=(a,A,B,C),
 \quad x=u+v,\; J=p_0+p_j,\; r=u/v .
\]
Here $x\le10^{-20}$, $u<v$, and we allow either
order of $y,z$. As in Theorem~\ref{thm:quarticinvolutionfar},
\[
 d\in\{5,8,12\},\qquad
 .275<t<.57,\qquad .24<s<.76,\qquad J>.02 .
\]
Both $y,z>.001$ by the biquadratic estimate in the
proof of Lemma~\ref{lem:qsignedtiny}. Indeed if one
is at most $.001$ then $t<.411$ and $t+Q<.58$,
whereas $t+Q\ge1-t$. Thus
\[
 vA>.019,\qquad B,C<760,\qquad 1/570<z/y<570 .
\]
Put $[Y]=\Tr_K(qY)$ on the dimension factor of
the signed order, and define
\[
 M=\operatorname{lcm}(m_f,f_{\rm rat}),\qquad
 T=Mt,\quad S=Ms,\quad G=M[j\alpha],\quad
 H=M[\alpha j\alpha] .
\]
All these numbers are integral. Indeed $M[Y]\in\Z$
on every integral class by the supplementary
denominators of Section~\ref{sec:quarticbounded}.
Also $M\mid E$ by simultaneous induction.

\begin{proposition}\label{prop:quarticinvolutionlists}
We have $M\le8712$, $N_K(E)$ is a square, and up to
interchanging $g,k$ we have
\[
 \begin{array}{c|cc}
 d&\multicolumn{2}{c}{(g,k)}\\\hline
 5&(8,40)&(12,60)\\
 8&(5,40)&(12,24)\\
 12&(5,60)&(8,24)
 \end{array}
\]
\end{proposition}
\begin{proof}
We give the calculation in
\rankfile{checks/quarticinvolutionlists.py}{\nolinkurl{checks/quarticinvolutionlists.py}}.
It also supplies the group sums for the next two sections.

\paragraph{Three unit moments.}
Write the positive square roots of the three units as
\[
 R_d=\sqrt{yz/(uv)},\qquad R_g=\sqrt{z/(ry)},\qquad
 R_k=\sqrt{y/(rz)} .
\]
For instance $R_d^2$ is the dimension value of
$U_iU_l/U_j$. Use the primitive norm $n$ common to
the three rays, as in Theorem~\ref{thm:qsignedunits}.
It is the square class of $N_K(E)$, hence one, or
possibly two when $d=8$. In the latter case the least
totally positive units above one at all three conductors
must have traces $c_h$ with $c_h+2$ of square class
two. In fact $R_h^2$ is an even power of the least
unit if $n=1$ and an odd power otherwise.

For $h=d,g,k$ put $Z_h=R_h^2+R_h^{-2}-2$. At each
$h$ use the first two integral moments for
$1,z_{\rm ind},X_0$ in the proof of
Theorem~\ref{thm:quarticinvolutionfixed}, namely
\begin{equation}\label{eq:qinvmoments}
 Z_h^e[Y]+\sum_{f\ {\rm at}\ h}
       \big(V_f(V_f+4)\big)^e D_f(Y)\in\Z,\qquad e=1,2 .
\end{equation}
Here $D_f$ denotes a supplementary contribution.
Indeed the unit at $h$ evaluates to one on
all supplementary positions outside that conductor.
Combine the residues from the first moments and
check the second. Impose also
\[
 Z_h\equiv
 \begin{cases}0&n=1,\\ c_h-2&n=2\end{cases}
                       \pmod{c_h^2-4}
\]
by the quadratic recurrence.

\paragraph{Lists and projections.}
Use the mass and length bounds of
Section~\ref{sec:quarticbounded} as in
Theorem~\ref{thm:quarticinvolutionfar}, taking $g$
to be the largest moved supplementary conductor.
For a pair of conductor $h$ and primitive norm $v_f$
require $h\mid m_f^2 v_f$, using transitivity of
the different for a repeated pair. In the square test
for distinct lengths use $e=n$ in
Section~\ref{sec:quarticbounded}. Keep the indicator
norm and the column estimates there. Omit all tests
using $jE=E$. For the two constant matrices and the
$\beta$ sums use the calculation of
Theorem~\ref{thm:quarticgeneratorunits}, including
the forms of Lemma~\ref{lem:quarticlongcuts}
with all ordinary supplementary labels together.
Here we may keep $\beta_i=1$ and there is no condition
on $G,H$ yet. For speed one can take successive
Schur complements of the fixed part in each test
$M B\succeq c\,w w^t$ with $w$ variable.
Equivalently border $B$ by $w$ with diagonal $M/c$
when $c>0$.

Write $P_h=\widehat p_h$ for the signed Fourier
coefficient of the ordinary reciprocal column at $h$.
Use \eqref{eq:quarticlongcuts} to bound
\[
 \begin{aligned}
 hP_h^2&\le(h,2),\\
 2hP_h^2&\le4-h\|U_\perp\|^2\qquad(2\mid h),\\
 L_d dP_d^2&\le2-\sqrt d(t+Q-10^{-8}),
         \qquad L_5=2,\quad L_h=1\quad(2\mid h).
 \end{aligned}
\]
Here $U_\perp$ consists of the supplementary
components of the reciprocal column at $h$.
Use the two signs at even $h$ and note that
$\widehat y_d=-Q$ to within $2\sqrt{8x}$ by the
indicator norm. Thus we have an upper bound on $s$
by $s+P_d+P_g+P_k=4p_0<4x$.
Round roots outwards in multiples of $10^{-8}$
in this last bound and add $10^{-8}$ for $4p_0$.

\paragraph{Local tests on the units.}
Use \eqref{eq:qgenparity}. Also, for each prime
$p\mid M$, group the supplementary positions by
\[
            (h,V_f\bmod p)
\]
for a pair at $h$, putting all pairs with $V_f\equiv0$
and all rational positions in one group together.
These groups distinguish the tuples of reductions of the
$U_a$ up to translation. Indeed the tuple on a pair
is one on the fixing subgroup and $\omega=F/F'$
elsewhere, with $\omega+\omega^{-1}=2+V_f$.
Translation can replace $\omega$ by $\omega^{-1}$.
Thus the dimension orbit can meet at most one such
group, since its translated tuples are obtained by
shifting indices and dividing by the new first entry.

Take the three contributions of each group to the unit
coefficients of
\[
                 1,\quad z_{\rm ind},\quad (U_a-1)z_{\rm ind}
\]
where $a$ moves all the quadratic pairs, possible as
there are at most two. The last contribution on a
quadratic group is $(V_f B_0+u_fY_f B_1)/(2m_f)$
in the notation of Section~\ref{sec:quarticbounded}.
If any contribution fails to be $p$-integral,
the dimension orbit must meet this group by local
projection as in \cite[\S2.4]{R7}. If $p$ is odd
and $\omega\ne-1$ in residue, then $tE$ reduces at
a matching position to $2(1+\omega)\ne0$, using
$\omega=1$ for the trivial tuple. Thus in this case
\[
                   -v_p(t)\ge\max_i v_p(f_i)
\]
by $f_i\mid E$ and the $d$-number property.

\paragraph{Tests on rational lengths.}
Suppose the remaining two lengths are rational.
For two equal lengths $h$ write $a_0$ for the
squarefree part of $n g v_f$ on the quadratic pair.
By Proposition~\ref{li:conductor} the character field at $h$
is $\Q(\sqrt w)$ with $w=\pm a_0$, allowing
$w=1$ for two rational characters, and its absolute
discriminant $D_0$ divides $h^2$.
For $w<0$, $h/D_0$ is a square. Indeed the row
difference divided by $\sqrt{-D_0}$ is integral
and supported on a single dual pair, since six
characters are real. Its squared norm is $2h/D_0$.

If $h\equiv2\bmod4$ and the indicator sum on
the two rows differs from two, we require $D_0$ odd.
A ramified quadratic factor at two would split off by
the different as in Theorem~\ref{thm:quarticlong60}.
This contradicts the indicator mass identity on the
two positions, by Lemma~\ref{lem:quarticfarplaces}.
For $w=1$ they cannot pair together for the same
reason. If $K$ contains the unramified quadratic
completion, both must therefore have partners on
the supplementary pair by Proposition~\ref{li:conductor},
requiring $g\equiv1\bmod8$.

For distinct rational lengths use the same partner
test on any $h\equiv2\bmod4$ when some conductor
is $5\bmod8$. A rational partner must have valuation
one and the two masses must agree with and without
the indicators. A partner on the pair must be split
with $v_2(m_f)=1$, or ramified with
$2v_2(m_f)+v_2(v_f)=1+v_2(g)$.
At $h=5,7$ exclude inert quadratic subfields
and impose $h(A_0)_{hh}\in\{h-1,h-2\}$ by
Proposition~\ref{prop:quarticsignedoddprime} and
its proof, since the ramification index in $K$
is at most two at odd primes.

Finally suppose that no conductor is $1\bmod8$,
so $K$ and the pair field have one dyadic place
each. At distinct rational lengths test all
nonempty unions of supplementary groups which
could be unions of dyadic blocks. Require dyadic
integrality of the mass and equality with its
indicator-weighted value. If none is possible then
there is a common residue and both rational lengths
are divisible by four by Theorem~\ref{thm:quarticlong60}.
If no such union separates the two rational rows
then their residues agree. Indeed a block over
$\Z_2$ containing one rational position has residue
field $\F_2$, and would contain the whole dimension
orbit or none of it. Thus impose \eqref{eq:fourhalf}
and equal parity of the two $\beta$ values. The
half-difference congruence applies since all eight
characters here are real.

\paragraph{Counts.}
The columns count length choices with $n$ through
the first two moments of $1$, tables through the
indicator moments and local unit tests, tables
admitting sums, and choices of the sums $C_0$
and their rational analogues, including
\eqref{eq:qinvmoments} for $X_0$.
\[
 \begin{array}{c|rrrr}
 d&\text{lengths}&\text{indicators}&\text{tables}&
                     \text{sums}\\\hline
 5&34493&55618&1238&135130\\
 8&19466&2361&320&29374\\
 12&965&46&30&320
 \end{array}
\]
All remaining rows have $n=1$ and give the stated
bound and fields.
\end{proof}
\section{The height bound at a moving involution}
\label{sec:quarticinvolutionheight}
Keep the notation and hypotheses of
Section~\ref{sec:quarticinvolutionlists}.
Use $U=U_j$, with dimension value $v/u$, and write
$X=\alpha$, $W=j\alpha$, $F=X+W$, $P=XW$ on the
dimension factor. We prove that the conclusions
of Theorem~\ref{thm:qprojectedgram} apply already
at the present cutoff.

\begin{proposition}\label{prop:quarticinvolutionheight}
If $U$ has degree four then $0<G<S$ and one of
the following holds.
\begin{enumerate}
\item $X=\gamma/U$ for a positive integer $\gamma$.
\item $U=W/X$ and $P=\rho F$ for a positive rational $\rho$.
\item $U=W/X$ and $P$ is a positive integer.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $Y=U+U^{-1}-2$, $L=[Y]$. Since $Y$ is
irrational quadratic we have
\[
          M^{-2}\le t[Y^2]-L^2=x(t-x)(Y_0-Y_i)^2 .
\]
Hence $r<2\cdot10^{-6}$, using $Y_i<570$ and
$M\le10^4$. In particular each $R_h$ is above one.
By Proposition~\ref{prop:quarticinvolutionlists}
these are totally positive quadratic units. Write
$2R_h=a_h+b_h\sqrt h$.

\paragraph{Upper endpoints.}
Use $N=M\lceil10^6/M\rceil\le1.01\cdot10^6$
as parameter in \eqref{eq:qprojectedparameter}.
If $v<N^{-1000}$ apply
Theorem~\ref{thm:qprojectedgram}. Otherwise
$v>10^{-6005}$. We claim that outside the
three alternatives
\begin{equation}\label{eq:qinvheight}
     \max(a_g,a_k)\le10^{3025},\qquad a_d\le10^{9030}.
\end{equation}
Indeed $R_g/R_k=z/y$ gives
$1/1200<a_g/a_k<1200$. If the first bound fails,
$1/r=R_gR_k$ gives $r<4\cdot10^{-6046}$, so
$\mu=r/v<N^{-6}$. Also, for the minimal polynomial
$P_X$ we have $E\mid M P_X'(X)$ by the polynomial
trace formula. Thus
\[
       1/(rv^2)<N_K(E)\le M^4 v^{-6}760^6
\]
by the six differences of the conjugates of $X$.
It follows that $v<N^{-250}$.

We detail the smaller exponents needed in the
projected Gram argument in this range.
In the notation of Section~\ref{sec:quarticprojectedgram},
the sum relation is excluded by the variance at
the beginning of Lemma~\ref{lem:qprojectedsums},
which gives $\mu>N^{-6}$. In the proof of
Lemma~\ref{lem:qprojectedintercept} we have
\[
 e,k_*<N^4,\qquad \operatorname{den}(\rho)<N^8 ,
\]
since $uA^2\le\mu<1$. We retain
$B,C>N^{-3}$ by \eqref{eq:qprojectedbasic}.
The integer obtained from $P-\rho F$ is now of
modulus below $N^{11}$ by the primed embedding.
If it is nonzero then $a<N^{51}v$, again forcing
$\rho=0$.

For dependent columns the parameter $\delta$ has
denominator at most $N$ and $|\delta|<N^6$.
When $P$ is constant, clearing $\delta$ as there
gives an integer of modulus below $N^{15}$ in
the divisibility by $h(X-\delta)$. When $P=\rho F$
and $\delta\ne\rho$, use $\rho-\delta>N^{-10}$,
$h<N^9$ and $|h^2\delta(2\rho-\delta)|<N^{31}$.
In either case the norm on the left is above
$N^{-32}/v$ for $\delta\ne0$. This suffices for
the two divisibilities. At $\delta=\rho$ the three
moments have common denominator below $N^{10}$
and are below $N^6$. Lemma~\ref{lem:qprojectedmoment}
gives $T<N^{195}$ in its notation, still impossible.

For independent columns the two small-position
row costs are below $3/\mu,3v$ respectively, giving
$\mu<N^{17}v$. In the $P=\rho F$ argument the number
$F_*$ has denominator below $N^{11}$, and the
same identity with $\sigma-\rho t>N^{-9}$ gives
$0<F_*-F'<N^{29}v$. Thus for the element $Y$
used there one has $|Y-F_*|<N^{30}v$ and
$-N^{33}<Y'<0$. The quadratic norm is again
impossible after clearing denominators.
For constant $P$ use the last argument with
$\omega=u/v^4$ unchanged. In particular the
bound $N^{115}$ on the numerators and denominator
of the three coefficients suffices for both
vanishings at $v<N^{-250}$. This proves the first
bound of \eqref{eq:qinvheight}. The second follows
from $a_d/a_g\le R_d/R_g=y/v$.

\paragraph{Separation.}
The three ratios as in Theorem~\ref{thm:qsignedunits}
give
\[
              a_d>10^{17},\qquad
              a_d\ge10^{16}\max(a_g,a_k).
\]
For $\Delta=dgk$ put
\[
 B_*=\gcd(b_g,b_k),\qquad
 G_*=B_*\gcd(b_d,b_g)\gcd(b_d,b_k).
\]
The same separation argument as there gives
\[
     N_K(E)\le(M\Delta G_*)^4,\qquad
                     a_d\le(20000\Delta G_*)^2 .
\]
Indeed $M$ clears every dimension contribution,
and the three units separating the dimension
orbit are the pairwise products of the $R_h$.

For the computation use
\rankfile{checks/quarticinvolutionheight.py}{\nolinkurl{checks/quarticinvolutionheight.py}}.
It runs the integer calculation in
\rankfile{checks/quarticinvolutionheight.cc}{\nolinkurl{checks/quarticinvolutionheight.cc}}
with GMP. Generate $a_d$ through $10^{9030}$ and
the other two traces through $10^{3040}$.
For each $d$ take the product $P_*$ of the positive
$b$ values on all the other conductors in
Proposition~\ref{prop:quarticinvolutionlists} for
that $d$, once per conductor. We can omit the first
half of each list since the radical coefficient
at exponent $m$ divides that at $2m$.
In particular $b_g b_k\mid P_*$ for each pair
and $G_*\le B_*^2\gcd(b_d,P_*)$ as in
Theorem~\ref{thm:qsignedunits}.
Take the maximum of $B_*$ subject to
$1/1200\le a_g/a_k\le1200$ and compute the
other gcd by a remainder tree.

The first column below gives the upper bound on
the binary length of $a_d$ after this test.
The next counts triples through that bound
satisfying the three displayed size comparisons
and the ratio bound. The last counts those
satisfying the inequality with the actual $G_*$.
\[
 \begin{array}{c|rrr}
 (d,g,k)&\text{bits}&\text{triples}&\text{remaining}\\\hline
 (5,8,40)&750&263153&61\\
 (5,12,60)&750&622082&141\\
 (8,5,40)&855&349958&70\\
 (8,12,24)&687&252976&107\\
 (12,5,60)&890&898424&149\\
 (12,8,24)&890&441192&97
 \end{array}
\]
On every remaining triple compute $L/t$ by
the formula in Theorem~\ref{thm:qsignedunits}
with primitive norm one. Its denominator is
always above $10^6$, whereas it divides $T$.
This proves the three alternatives, and $G<S$
follows as at the end of
Theorem~\ref{thm:qprojectedgram}.
\end{proof}
\section{The quotient equations at a moving involution}
\label{sec:quarticinvolutionratios}

\begin{theorem}\label{thm:quarticinvolutionratios}
Suppose that $N_K(D)$ is even, $E$ has degree four
and the signed supplementary codegrees have degree
at most two. If $q_0+q_j\le10^{-20}$ for an
involution $j$ then some signed supplementary
codegree is at least $10^5$.
\end{theorem}

\begin{proof}
Suppose otherwise. Take the sums from
Proposition~\ref{prop:quarticinvolutionlists}
and use the integer tests of
\rankfile{checks/quarticinvolutionratios.py}{\nolinkurl{checks/quarticinvolutionratios.py}},
which includes the list calculation.
Recover $C_1$ as in Section~\ref{sec:quarticbounded}.
Use the residues for
\[
 \begin{aligned}
 G&=S-\sum_f\frac M{2m_f}(V_fC_0+u_fY_f C_1)+M n,
                              && n\in\Z_{\ge0},\\
 H&\equiv-M\sum_i\beta_i j(\beta_i)/f_i\pmod M ,
                              && H>0.
 \end{aligned}
\]
These are the unit coefficients of $X_j$ and
$X_0X_j$, with $n=\tau(X_j)-1$, as in
Theorem~\ref{thm:quarticgeneratorunits}.
The first sum is on the moved groups and for
the second use the supplementary products of
Section~\ref{sec:quarticbounded}. On a repeated
rational length use a pair of positive integers
or real quadratic integers in $K$ with the given
sum and positive integral product, letting $j$
act on the two evaluations.
There are $10764292$ choices through the $C_1$
coordinates.

\paragraph{The quartic alternatives.}
Suppose $U$ is quartic. By
Proposition~\ref{prop:quarticinvolutionheight}
the residue and $0<G<S<M$ determine $G$.
Write $L=[U+U^{-1}-2]$. Apply the first two
alternatives of that proposition in the form
\[
 \begin{array}{c|ccc}
    &G&H&L/t\\\hline
 X=\gamma/U&\gamma T& G^2/T&(S-G)/G\\
 X=\rho(1+1/U)&2\rho T&G(S+G)/(2T)&2(S-G)/G
 \end{array}
\]
using $[U]=t$. Require
\[
             T(L/t)+\sum_f M u_f V_f/m_f\equiv0\pmod M
\]
on the moved pairs, by the unit coefficient of
$U_j+U_j^{-1}-2$.
Use the expression for $L/t$ in
Theorem~\ref{thm:qsignedunits} as an equation
in the three quadratic units $R_d,R_g,R_k$.
After clearing the denominator test the three
exponents simultaneously at
\[
 3,5,31,11,41,7,19,17,13,29,71,151,43,23,241 .
\]
Specifically, generate powers of each least positive
unit above one in the basis of one and that unit
modulo the prime until the identity returns.
Lift each old exponent triple to the least common
multiples of its moduli with the new periods. Keep
only solutions at the prime.

\paragraph{Constant product.}
In the last alternative $H=PT$ with $P\in\Z_{>0}$ and
\[
          G/M=2\sqrt P(\sqrt{uv}+\sqrt{yz}),\qquad
          4M^2 yz P<G^2<T^2P .
\]
Use both lower bounds on $4yz$,
\[
 .004(t-.001-x),\qquad
 t^2-\min_{h=g,k}\frac{(h,4)-h\|U_\perp\|^2}{h}-4x .
\]
Indeed the second follows from
$4yz=(t-x)^2-(z-y)^2$ and $|z-y|\le|\widehat q_h|+x$.
For $4M^2yz$ the check drops $x$, rounds down
the first bound and the subtracted fraction on
the $10^{-12}$ grid after scaling, then subtracts
$10^{-10}$ from each bound.

Write $c=a_g,e=a_k$ and $\Delta=dgk$.
The simultaneous equations are
\[
 \begin{aligned}
   (Gce-4S)(a_d+2)&=G\sqrt\Delta\,b_d b_g b_k,\\
   (G(c+e)+2(S+G))^2&=4P T^2(c+2)(e+2).
 \end{aligned}
\]
Indeed for $Z=U+U^{-1}$ the first follows from
$2S/G=(Z_0+R_d Z_i)/(1+R_d)$.
Also $F=X+W$ satisfies $F^2=P(2+Z)$,
$FF'=P(c+e)$ and $(F+F')^2=P(c+2)(e+2)$,
with the prime denoting quadratic conjugation.
Use $[WF]=2Pt$ and $[WF^2]=2P(s+[W])$
in its quadratic equation. For these two tests
divide $T,S,G$ by $\gcd(M,T,S,G)$ and run over the full
periods at each modulus from two through $100$.

Counting distinct tuples of field orientation, type,
parameter $\gamma,\rho$ or $P$, and $t,s,G/M$
gives $13,13,2478$ in the three alternatives.
The simultaneous exponent calculation is empty
for the first two. In the last each tuple fails
at some modulus at most $59$.

\paragraph{A quadratic quotient.}
The only other possibility is $U$ quadratic.
As in Proposition~\ref{prop:qsignedratio},
interchanging $i,l$ to have $y<z$, put
\[
 (u,v,y,z)=u(1,R,\lambda,R\lambda),\quad
 \lambda=(t-x)/x,\qquad V=R+R^{-1}-2<570 .
\]
Write $b,c$ for the conductors at $i,l$ in this
order. Thus $R,\lambda$ are totally positive
quadratic units of norm one at $b,d$ respectively.
Take $R$ through the bound on $V$. In
\eqref{eq:qinvmoments} the values at $b,c$ must
be $V(V+4),0$ respectively. Use also the first
moment of $U_j+U_j^{-1}-2$ on
$1,z_{\rm ind},X_0$, namely
\[
        V[Y]+\sum_{f\ {\rm moved}} V_fD_f(Y)\in\Z .
\]
Since $T\mid tE=(1+R)(1+\lambda)$, at odd
$p\mid T$ not dividing $V+4$ the least positive
unit above one at $d$ must have even order in
residue. Use the trace test in
Section~\ref{sec:quarticbounded}.

Put $\sigma=\sqrt{V/(V+4)}$. Use the ordinary
bounds $|P_h|\le B_h$ from
Theorem~\ref{thm:quarticgeneratorunits} at each
$h=d,b,c$, specifically
\[
  h B_h^2=\min\{N,\,(K_\epsilon-J_\epsilon^2/N)/(2L_h)\}
\]
with the same conventions at $N=0$ and for the
permitted signs. Replace $d$ there by $h$ and
take the supplementary components at $h$.
Tighten $B_d$ by the estimate for $P_d$ in
Proposition~\ref{prop:quarticinvolutionlists}.
At $h=b,c$ the moduli of the coefficients of $q$
are $t\sigma$ to within $2x$. Use the separate
reciprocal bound of \eqref{eq:quarticlongcuts}
and at even $h$ also
\[
               hP_h^2+\sqrt h(t\sigma-10^{-8})\le2.
\]
Now put $N_0=G-S$. We have exactly
\[
 P_b=(2N_0/V-S)\sigma/M,\qquad
 P_c=4p_0-s-P_b-P_d,\qquad P_d=2J-s .
\]
Take positive $G$ in the previously given progression
with $|P_b|\le B_b$. Intersect the interval for
$P_c$ from $|P_d|\le B_d$, $J>.02$ with
$[-B_c,B_c]$ and $[-s,s]$.

\paragraph{The norm test.}
As in Proposition~\ref{prop:qsignedratio} put
\[
 \begin{aligned}
 b_*&=\frac{a+\lambda B}{1+\lambda}
        =\frac{SV+N_0(R-1)}{TV},\\
 c_*&=\frac{A+\lambda C}{1+\lambda}
        =\frac{SV+N_0(R^{-1}-1)}{TV},\\
 P_*&=H/T,\qquad
 H_*=b_*c_*=\frac{S^2V+N_0(SV-N_0)}{T^2 V}.
 \end{aligned}
\]
Here $N_0$ may have either sign. Since $B>a$,
$A>C$, the identity
\[
           (a-b_*)(A-c_*)=\lambda(P_*-H_*)
\]
gives $0<H<T H_*$. Use also
\[
        H\ge \tfrac12(1+1/R)b_*(S+MP_c-2Mp_0)
\]
from $B>b_*$ and $s+P_c=2(p_0+zC)$.
This bounds the possibilities in the residue test
for $H$.

Take $h$ the least positive integer clearing
$b_*,c_*,P_*$ in the quadratic integers, and $e$
the denominator of $P_*$. Then $\alpha\mid h P_*$
by the identity
$\lambda P_*=\lambda C b_*-ac_*+aA$ of
Theorem~\ref{thm:quarticinvolutionfixed}.
With $\lambda_0=t10^{20}-1$ we check on each tuple
\[
           128h^4 P_*<\lambda_0 t^2,\qquad
           4e^2 h^8 P_*^6<\lambda_0 .
\]
Indeed if $BC<P_*/2$ then $aA>\lambda P_*/2$
and $a>tP_*/8$ by $xA<2$. Thus
$N_K(\alpha)> \lambda t^2 P_*^3/128$, contrary
to $N_K(\alpha)\le(hP_*)^4$. Hence
$aA\le 2h^4 P_*^3$ and the quadratic norm of
$e(P-P_*)$ has modulus below one as in that
theorem. This gives $P=P_*\in\Z_{>0}$.

Require
\[
                   P_c=(s-P_b)P/H_*-s
\]
in the previous interval up to $10^{-8}$.
Indeed $s-P_b=2(v+z)c_*$ and
$1<B/b_*<1+1/\lambda$, $C<760$.
Finally use \eqref{eq:qsignedtraces}, with its
two quadratic units at $c,d$, testing full
periods of the traces after clearing denominators.

For these tests round roots outwards on the
$10^{-12}$ grid, rounding $\sigma$ down and
allowing $10^{-8}$ on the bounds obtained by
substitution of $P_b$ and on the lower bound for
$s+P_c-2p_0$. This covers $4p_0<4x$ and the
roundings since $|2N_0/V-S|\le M/\sigma<3M$.
In the separate reciprocal bound for $h=b,c$ allow
one unit after multiplication by $(V+4)M^2$,
which covers $4h(V+4)M^2 x$.
Of $280$ distinct tuples of the conductors,
$V,T,S,G,H,M$, $57$ fail integrality of $P_*$,
$169$ fail the last interval test and the
remaining $54$ fail the trace equation at
moduli at most $35$.
\end{proof}
\section{The ordinary orbits at five and eight}
\label{sec:quarticlongordinary}

\begin{corollary}\label{cor:quarticlongordinary}
In the setting of Section~\ref{sec:quarticsigned}
with $N_K(D)$ even, one has $K=\Q(\sqrt5,\sqrt2)$.
Exactly one signed supplementary length is at least
$10^5$, and it generates $\Q(\sqrt2)$.
Both orders have common reduction at two.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:quartictransitiveend}.
For $E$ of lower degree use
Theorems~\ref{thm:quarticlowerdegree},
\ref{thm:quarticbounded} and~\ref{thm:quarticlong85}.
For quartic $E$ take the involution of
Corollary~\ref{cor:quarticbiquadratic} and use
Theorems~\ref{thm:quarticinvolutionratios}
and~\ref{thm:quarticinvolutionfar}.
Now use Theorem~\ref{thm:quarticlongresidue}.
\end{proof}

For a pair of short signed lengths the middle
column below gives the indicator data as in
Section~\ref{sec:quarticlong85}. Use $U_m=m(2\pm\sqrt2)$,
$W_m=m(5\pm2\sqrt5)$ and $Z_m=m(3\pm2\sqrt2)$.
On the quadratic pairs listed here the two
ratios of indicator to length are equal.
We give the positions in the $78$ choices
of Section~\ref{sec:quarticlongresidue}, starting
at zero, for ease of reference.

\begin{theorem}\label{thm:quarticlongordinary}
The short data are in the following table.
The ordinary supplementary lengths are either
all rational without a four, or consist of two
rational lengths and two distinct quadratic
conjugates. The last two columns give, respectively,
the possible conductors of this latter pair in
the absence and in the presence of a four.
A dash excludes that possibility.
\[
\begin{array}{r|c|c|c|c}
 &\text{short lengths}&\text{indicators}&
        \text{without four}&\text{with four}\\ \hline
 1&4,16&0,6&-&8\\
 7&8,8&4&8&8\\
 10&8,16&2,6&8,40&-\\
 13&8,32&2,10&-&8\\
 17&8,36&2,12&-&8\\
 20&8,64&2,18&-&-\\
 25&8,72&2,22&-&8\\
 36&12,12&6&-&-\\
 37&12,12&8&8&-\\
 40&12,24&4,6&-&8\\
 59&W_8&4&-&-\\
 69&U_{12}&8&-&-\\
 72&U_8&4&-&8\\
 77&Z_{16}&8&-&8
\end{array}
\]
\end{theorem}

\begin{proof}
Take the $40$ choices of Corollary~\ref{cor:quarticlongresidue}.
Use \rankfile{checks/quarticlongordinary.py}{\nolinkurl{checks/quarticlongordinary.py}} and
\rankfile{checks/quarticlongordinary.json}{\nolinkurl{checks/quarticlongordinary.json}}, with
the two lists of projections in
Sections~\ref{sec:quarticlongcuts}
and~\ref{sec:quarticlongresidue}.
The common residue lies in $\mathbb F_2$ by
the long pair. Thus for every length $h$ all
units $h/\sigma h$ reduce to one by
\cite[(2.4)]{R7}.

\paragraph{One quartic orbit.}
Let $o_0$ be the reciprocal of its largest length.
At the three nontrivial modes use
$O_l=P_0^2+(2(o_0+o_i)-\sum o_j)^2$, where
$i\ne0$ fixes the corresponding quadratic field.
The $40$ tests exclude a largest length at least
$80$, except that for short data $10$ we take
$1000$ in place of $80$. Below these bounds
use the quartic rays of
Proposition~\ref{prop:quarticordinarylarge},
requiring also even norm of $h/\sigma h-1$.
Take $.2<s<.76$, using
$s^2+(1-s)^2\le(1+t+Q)/3<.6317$.
Below $80$ there is nothing. Below $1000$ there
is only one primitive ray, with norm $100$.
The scales, $s$ and the three squared nonconstant
coefficients for the orbit are
\[
\begin{array}{c|c|ccc}
 12&2/3&4/45&1/18&2/45\\
 14&5/7&16/245&2/49&8/245\\
 16&3/4&1/20&1/32&1/40
\end{array}
\]
in order $5,8,40$. Inserting these three rows
gives three exclusions.

\paragraph{Two pairs or no four.}
For a quadratic pair use lower bounds
$4/5,1/2,9/10$ on $V/(4+V)$ at $5,8,40$.
At five the ratio is a power of $(3+\sqrt5)/2$,
with exponent divisible by three by reduction.
The $240$ tests on two pairs exclude all of them.
Without a four, take all rational reciprocals
at most $1/8$. The $26$ exclusions when all
lengths are rational leave the displayed rows.
With one pair there are $116$ exclusions, leaving
the four choices in the penultimate column.

\paragraph{A four.}
By Theorem~\ref{thm:quarticlongresidue} exactly
one pair occurs. Denote the fourth length by $h$.
A conductor forty requires $h\ge16$. Indeed if
$n$ is the primitive norm on this pair then
$40nh$ must be a square by the discriminant.
The possibilities for $n$ are one and ten,
since norms two and five in $\Z[\sqrt{10}]$
are impossible modulo five, dividing first by
five in the second case.
By Theorem~\ref{thm:quarticordinaryfour},
$h=8,16$ or $h$ is divisible by twelve.
In the last case it is divisible by $36$ by
the same discriminant test at three, valid
for all three conductors.

With one four and $h\ge8$ or $h\ge16$ as above,
the tests give $108$ exclusions.
For the remaining twelve cases use the four column
\[
                 u=(2,x,y,-x-y)^t/4
\]
on two distinct short rational lengths $r,s'$.
As in Section~\ref{sec:quarticlongresidue},
$x+y$ is even and $2(x^2+y^2)+(x+y)^2\le24$.
Odd $x,y$ require equal dyadic valuations of $r,s'$
by reduction at $E/r,E/s'$. For a single short
group use $z=x+y=0,\pm2$ on that group by
the same norm and the equality at $F,F'$.
Thus $u=(2,z,-z)^t/4$. Of the $76$ tests
with Lemma~\ref{lem:quarticlongresidue}, $65$
exclude the column. All eleven choices left
are at conductor eight.

Finally separate $h=8,16$ and $h\ge36$. For the
two small values use \eqref{eq:qfourcross} on the
four, the $h$ and the sum of the rest, bounding
the second factor by the squared norm. This
gives twelve more exclusions. In addition to the
last column we record the following restrictions.
\[
\begin{array}{c|c|c}
 \text{positions}& (x,y)\ \text{or}\ z & h\\\hline
 1,40&(0,0)&8\\
 25&(0,0),(1,-1)&8\\
 77&2&8\\
 7&0,2&8,16,\ \ge36\\
 13,17&(0,0)&8,16,\ \ge36\\
 72&0,2&8,16
\end{array}
\]
This proves the theorem.
\end{proof}
\section{A dyadic bound for the multiquadratic field of conductor 120}
\label{sec:octmultibase}

\begin{proposition}\label{prop:octmultibase}
If $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ occurs in
Theorem~\ref{thm:octthird}, then $v_2(D)>4$.
\end{proposition}

In this calculation the vacuum row of the local Weyl
matrix itself supplies a generator of the trace dual.
This allows us to enumerate the orders without a
list of global units. The verification is in
\rankfile{checks/octmultibase.cc}{\nolinkurl{checks/octmultibase.cc}},
using C++17 with assertions enabled.

\subsection{The local order and two rows}

Use $A,A_2$ from Section~\ref{sec:octcyclic} and
$p,y,z,E_*$ from Sections~\ref{sec:octthird}
and~\ref{sec:octenergy}.
Label $G$ by three binary digits, with $1,2,4$ changing
the sign of $\sqrt3,\sqrt2,\sqrt5$, respectively.
The character $\eta_m$ paired with $m$ uses the binary
dot product. Use the following order of modes, with
$d_2$ the dyadic part of the conductor $d$.
\[
\begin{array}{c|rrrrrrr}
m&1&5&2&6&3&7&4\\
d&12&60&8&40&24&120&5\\
d_2&4&4&8&8&8&8&1
\end{array}
\]
On the last mode the expectation $r$ of $S_2$ is less
than one. Otherwise this mode is locally fixed and
$\widehat y_5=-\widehat p_5$. Inverting $2p+y$ as in
Section~\ref{sec:octthird} gives
\[
      3-10^{-9}\le1/\sqrt5+\sum_{2\mid d}2/\sqrt d<2.90 .
\]

Put $x=(\sqrt2+\sqrt6)/2$, $\phi=(1+\sqrt5)/2$,
$\pi=x-1$, $\mathcal O=\mathcal O_K\otimes\Z_2$.
There is one place above two, with completion $K_2$. Indeed $\phi$ gives
the unramified quadratic extension $F$ of $\Q_2$
and $x^4-4x^2+1=0$ is Eisenstein after shifting by one.
Use $1,x,x^2,x^3$ followed by their products by $\phi$
as an integral basis. The residue of $A_2$ is $\F_2$,
since otherwise the geometric blocks would distinguish
the two restrictions to $\Q(\sqrt5)$ and their sums
would give $r=1$ by Theorem~\ref{li:invariance}.
Thus all induction labels are in the geometric block
of the vacuum, by reduction of the forgotten dimensions.

The different is $4\mathcal O$ by the derivative.
Let $T=\Tr_{K/\Q}/4$ and choose $q=2^e$ by
\[
 \beta=4qp,\quad v_\pi(\beta)=j\in\{0,1,2,3\},
 \qquad h=v_2([\mathcal O:A_2])=4e-j>0.
\]
Indeed $T$ gives a unimodular pairing on $\mathcal O$,
and $A_2^\vee=pA_2$ for the ordinary trace. This also
gives conductor $\pi^h\mathcal O$, containing
$q\mathcal O$. As $v_2(D)=2+e-j/4$, it suffices to
exclude $e=1,2$.

Use the columns $C(a)=PS_2w(a)$ and $B(a)=PR_2w(a)$
of Section~\ref{sec:oct48}. Write $\theta=5$ in the
binary indexing for the Frobenius at two on the odd
part of the conductor, fixing the dyadic roots of unity.
We have
\begin{equation}\label{eq:mbpar}
  C(a),\qquad \big(B(a)-C(\theta(a^2))\big)/2
                   \quad\text{integral at two}\qquad (a\in A_2).
\end{equation}
These tests hold also on all translates of $A_2$.
Indeed, the diagonals act by unsigned translations
on induction. The odd diagonals commute with both
local operators. Dyadic diagonals act by the inverse
type on the compressed columns, by the unipotent
factorization of Section~\ref{sec:oct48} for $R_2$.
All these types are quadratic.

For either column let $f(a)$ be its vacuum entry.
Use $\zeta=\zeta_8$, $\mathrm i=\zeta^2$, and embed
at two with $\zeta-\zeta^3=\sqrt2$. Explicitly take
$c\in\Z_2$ with $15c^2=-1$, $c\equiv1\bmod4$.
Then the embedding can be chosen so that
\[
    \mathrm i=-c\sqrt5\sqrt3,\qquad
    \zeta=(\sqrt2-c\sqrt5\sqrt6)/2 .
\]
Write $\tau=4$ in $G$, and $T_F=\Tr_{K_2/F}/4$.
We obtain
\begin{equation}\label{eq:mbvac}
  q f(a)=T_F(u_0a+u_1\tau(a)),\qquad
  u_l=a_l+c_l\zeta+b_l\mathrm i+d_l\zeta^3\in\Z[\zeta].
\end{equation}
In fact the entries on the four induction positions
$g\tau^l$ with $g$ in inertia are $g(u_l)/(4q)$.
This follows from dyadic Galois covariance as in
Section~\ref{sec:oct48}. For $B$ use
$PR_{2/t}P=PR_2D_2(t)^{-1}P$ for odd $t$. Thus
the entries are fixed at $t\equiv1\bmod8$ and integral
away from two by Theorem~\ref{thm:localintegral}.
For $C$, $v_\pi(u_l)=j$ by Lemma~\ref{lem:localentry},
since induction dimensions are units. For $B$ the
$u_l$ are even. Indeed on $a\in q\mathcal O$ we have
$B(a)\equiv0\bmod2$ by \eqref{eq:mbpar} and the
integrality just proved for the $C$ numerators.
Use first the basis of $\Z_2[\zeta]$, then its multiples
by $\phi$, to separate $u_0,u_1$ since $\phi-\tau(\phi)$
is a unit and the normalized trace pairing for
$\Z_2[\zeta]$ is unimodular.

Both rows have $a_0+a_1=q$ by invariance of the
constant induction vector. Encode a row by
\[
 \big(2(b_0\pm b_1),\
       2((c_0-d_0)\pm(c_1-d_1)),\
       2((c_0+d_0)\pm(c_1+d_1)),\ a_0-a_1\big),
\]
with the plus signs first. These are the Fourier
coefficients multiplied by $q\sqrt{d_2}$ and divided
by $\mathrm i$ when $3\mid d$, by direct evaluation.
Write the resulting vectors as $(qX_d,qr)$ for $C$
and $(2qY_d,qv)$ for $B$, using $2\mid d$ for the
first six coordinates in each. Thus $qX_d,qY_d,qr,qv$
are all even integers.

\subsection{A trace generator from the Weyl row}

In the completion $\tau$ acts on $\zeta$ by
inversion. For either row set
\[
  \gamma=\phi u_0+\tau(\phi)\tau(u_1),\qquad
  \gamma'=u_0+\tau(u_1).
\]
Then $T(\gamma a)$ and $T(\gamma'a)$ are the
traces from $F$ of $\phi q f(a)$ and $q f(a)$.
Use both to test \eqref{eq:mbpar} in the vacuum row.

For $C$ we have $v_\pi(\gamma)=j$. Indeed
$\tau(u_1)/u_0$ is a unit of the totally ramified
field $\Q_2(\zeta)$, with residue one.
The integrality of $C$ on $A_2$ gives
$T(\gamma A_2 A_2)\subset q\Z_2$. Comparison of
indices, or the unit ratio $\gamma/\beta$ in
$\mathcal O$, now shows
\[
             A_2^\vee=\frac{\gamma}{4q} A_2.
\]
Using integrality on translates gives in particular
\begin{equation}\label{eq:mbratio}
               g(\gamma)/\gamma\in A_2^\times\qquad(g\in G).
\end{equation}
Here each quotient belongs to $A_2$ by the duality,
and has nonzero residue.

\subsection{Masses and Gram forms}

On a mode of even conductor use the masses $a_d,b_d$
on $E_i,E_{i+1}-E_i$ of Section~\ref{sec:oct48},
where $d_2=2^i$. At five use the mass $t$ on $E_1$.
Thus, as in the mass calculation of
Lemma~\ref{li:shell} and \eqref{eq:o48gram},
\[
\begin{gathered}
 -1/2\le r<1,\quad -1\le v\le1,\quad
       \max(r,-2r,v)\le t\le(1+v)/2,\\
 |X_d|\le a_d,\qquad |Y_d|\le b_d,\qquad a_d+b_d\le1 .
\end{gathered}
\]
The Gram forms on the full columns are
\[
\begin{array}{ll}
 C,C & Q_{\eta_0}+(t+r)Q_{\eta_4}/2+\sum a_d Q_{\eta_m}/d_2,\\
 B,B & Q_{\eta_0}+(2t-v)Q_{\eta_4}+\sum 4b_d Q_{\eta_m}/d_2,\\
 C,B & Q_{\eta_0}+rQ_{\eta_4},
\end{array}
\]
where $Q_{\eta_0}$ denotes the constant mode, the sums are over
the six even conductors, and $Q_\eta$ is as in
Section~\ref{sec:oct48}. Indeed the two images on
these six modes have disjoint levels. At five the
masses on the trivial summand, the rest of $E_1$,
and $E_2-E_1$ are $(t+2r)/3,2(t-r)/3,t-v$.
The masses are rational with denominators powers of
two, by Galois invariance of the projections and
integrality away from two of the local averages.

Take the columns in \eqref{eq:mbpar} for a basis
of the order and pair them with all their translates
on the input. The Gram entries must be integral at
two, since both columns are integral also on the
translated orders. Multiply by $64$ and collect the
coefficient rows in the variables
\[
             (t,a_{12},b_{12},\ldots,a_{120},b_{120},r,v,1).
\]
To describe the scaling, expand the inputs in
$1,\sqrt5,\sqrt3,\sqrt{15},\sqrt2,\sqrt{10},
\sqrt6,\sqrt{30}$, multiplying the coefficients
by four. Then $Q_\eta/4$ on two inputs is the
product of the respective scaled coordinates times
the radicand divided by eight. Thus these rows are
integral. Add $1024$ times each of the last three
coordinate rows, which also gives a multiple of $64$
on evaluation. In all instances used, the row span
modulo $2^{20}$ contains $1024$ times every coordinate
row, as checked by triangular reduction. Iterating
the inclusion gives the same containment over $\Z_2$.
It follows that the masses are multiples of $1/16$.

\subsection{Joint spectral tests}

We give the lists for the lower bound
\eqref{eq:octdual}. For each mode take a weighted
sum of minima of a linear form on finite lists of
triples. These bound from below the corresponding
linear combination of
$\sqrt d\,(\widehat p,\widehat y,\widehat z)$.
As in Section~\ref{sec:octthird} all three
coefficients here are real.

For $3\mid d$ use the list
\[
  (\pm1,0,0),\quad(0,0,\pm3/2)
\]
with mass $a_d$, and $(0,\pm2,0)$ with mass $b_d$.
Indeed at three the two local contributions to $p,z$
use disjoint levels and the normalized norm bound
for $z$ is $3/2$. At two the $p,z$ terms use the first
mass and the $y$ term the second, as in
\eqref{eq:o48gram}. Unused mass gives zero.

For $3\nmid d$ put
\[
       (j',k')=(1,1),\ (-1/3,1),\ (0,-1/2).
\]
Use the triples
\begin{equation}\label{eq:mbrays}
       u(j' X,j' Y,\eta_m(3)k' X),
\end{equation}
where $\eta_m(3)$ denotes the Dirichlet value.
It is $-1,1,-1$ for $d=8,40,5$, respectively.
For $d=8,40$ use
\[
\begin{array}{c|c}
 (X,Y)&\text{mass}\\ \hline
 (\pm1,0)&(a_d\pm X_d)/2\\
 (0,\pm2\varepsilon_m)&(b_d\pm Y_d)/2
\end{array}
\]
where the value at two on the odd part is
$\varepsilon_m=1,-1$ at $8,40$, respectively.
Take $u=1,-1/5$ at eight and $u=\pm1$ at forty.
To see this, resolve the odd operators into joint
spectral projections. At three the Weyl operator
and the real third rotation have joint spectrum
in the convex hull of the three pairs above,
by the unramified calculation of
Lemma~\ref{li:shell}, \cite[Lemma~7.5]{R7}. At the other odd primes
the Weyl factors have product in $[-1/5,1]$ at eight,
and in $[-1,1]$ after normalization at forty.
The dyadic amplitudes are real on these two modes.
Their sums are $X_d,Y_d$ and their sums of absolute
values are at most $a_d,b_d$. Splitting by sign
and padding equally with opposite signs gives
the listed masses.

At five take $u=\pm1$ and use
\[
\begin{array}{c|ccc}
 (X,Y)&(1,-1)&(-1/2,-1)&(0,\pm1)\\ \hline
 \text{mass}&(t+2r)/3&2(t-r)/3&1-t .
\end{array}
\]
The last entry is one list containing both signs.
This allows the whole complement of $E_1$ to
contribute to $y$, an upper estimate of its mass
$t-v$. The pair $(0,-1/2)$ at three is redundant
here since both signs of $u$ occur and $j'=0,k'=1$
is already in the convex hull.

For an initial test without assigned masses, minimize
separately over the interval for $t$ and the triangles
for $a_d,b_d$. Since every list has nonpositive
minimum, the edge $a_d+b_d=1$ suffices. We now apply
\eqref{eq:octdual} with these lists. The following
weights are used by the checker.
\begin{enumerate}
\item Test $2p_0+y_0$ and bound $z_0$ below with
      multipliers $x,y$ for $p_0,y_0$ such that
\[
 (4x,4y)=(36,11),(12,0),(6,39),(6,3),
                     (24,12),(39,0),(6,4).
\]
      Discard a contradiction to the vacuum bounds.
      The remaining cases have $z_0>.11+2^{-440}$.
\item Before assigning masses, bound $p_i,y_i,-y_i$
      below for each $i\ne0$ by \eqref{eq:octdual}
      with zero multiplier on the left for $z_0$ and
\[
   (2x,2y,2h)=(4,1,1),(6,1,1),(5,3,2),(2,0,0).
\]
      These bounds give $E_*<4$, excluding mixed signs
      by \eqref{eq:octmixed} with $l=.11$.
\item Bound $E_*+t' z_0$ below using
      $A_i=-r_i^2$, $B_i=2r_i$ and $h=0$ in
      \eqref{eq:octdual}. The array \rankfile{checks/octmultibase.cc\#L369}{\texttt{planes}}
      gives the eighteen rows $x,y,t',r_1,\ldots,r_7$
      multiplied by $10^4$, in increasing binary index
      order. Write $l$ for the lower bound on $z_0$
      rounded down to a multiple of $10^{-4}$ and
      decreased by $10^{-4}$. Compare to
      $B(u)+t'u$ at $u=l,1/7$ using \eqref{eq:octpure}
      and convexity.
\end{enumerate}
The calculations use scale $10^8$ with outward
rounding. In the nonpositive minima round $\sqrt d$
down at scale $10^6$. Decrease the resulting scaled
lower bound by one unit for the small vacuum errors.
In the final comparison allow two further units.

\subsection{Enumeration}

First enumerate both rows by their even coordinates
and the mass bounds. Test \eqref{eq:mbvac} and
\eqref{eq:mbpar} on the order
$\Z_2+\pi^h\mathcal O$ and apply the initial spectral
tests. Generate the order by adjoining
\eqref{eq:mbratio}. Search its overorders by successive
extensions of index two as in Section~\ref{sec:oct48},
keeping scalar residue and
$T(\gamma A_2 A_2)\subset q\Z_2$, up to index $2^h$
in $\mathcal O$. For the quotients one can multiply
both terms by $\pi^{4-j}/2$ and invert the resulting
unit denominator modulo $q$. Retest \eqref{eq:mbpar}
on the basis and all translates. Finally enumerate
the masses by the triangular Gram congruences and
repeat the spectral tests with those masses.
Counts in the last three columns include the choices
of order.
\[
\begin{array}{cc|rrrrr}
 e&j&\text{pairs}&\text{initial}&\text{orders}&
                 \text{masses}&\text{final}\\ \hline
 1&0&122&0&0&0&0\\
 1&1,2,3&0&0&0&0&0\\
 2&0&20415&71&72&185884&0\\
 2&1&2976&8&0&0&0\\
 2&2&704&4&0&0&0\\
 2&3&64&0&0&0&0
\end{array}
\]
This proves Proposition~\ref{prop:octmultibase}.%

\section{Global classes in the multiquadratic case}
\label{sec:octmultiunits}

\begin{proposition}\label{prop:octmultiunits}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ in
Theorem~\ref{thm:octthird}, the parameters of
Section~\ref{sec:octmultibase} satisfy
\[
                  j\in\{0,2\},\qquad 3\le e\le7 .
\]
\end{proposition}

\begin{proof}
The verification is in
\rankfile{checks/octmultiunits.cc}{\nolinkurl{checks/octmultiunits.cc}},
which uses the arithmetic of
\rankfile{checks/octmultibase.cc}{\nolinkurl{checks/octmultibase.cc}}.
Put $x'=x^3-4x$ and $\rho=1+x'$. The radicals at
two, three and five have generators
$\rho,\sqrt3,-\sqrt5$, respectively. Indeed their
norms are $4,81,625$, there is a unique place at
two and the odd ramification indices are two.
For the global units modulo squares take $-1$ and
\[
  1-\phi,\quad x',\quad 1-\sqrt2,\quad
  1+(1-\phi)x',\quad -1+\phi x,\quad
  -1-\sqrt2+\phi,\quad \sqrt3-\sqrt2 .
\]
The norms are one. Independence follows from the
quadratic residue characters at the following places,
given as $(p,x,\phi)$ by reduction modulo $p$.
\[
\begin{gathered}
 (71,20,9),(71,20,63),(71,32,9),(71,32,63),\\
 (71,39,9),(71,39,63),(191,13,89),(241,96,52).
\end{gathered}
\]
The check verifies rank eight over $\F_2$,
which suffices by the unit theorem.

Since $(\beta)$ is Galois invariant and $\beta$ is
totally positive, write
\[
       \beta=\rho^j w,\qquad w=c\,u\epsilon^2 ,
\]
where $c$ is a positive rational unit at two,
$\epsilon$ is a global unit, and $u$ is a product
with binary exponents of $\sqrt3,-\sqrt5$ and the
eight units. The signature test on $\rho^j u$ gives
sixteen possibilities for $u$ at each of $j=0,2$,
and none at the other two values. For exact signs
the check uses the radical basis and encloses each
square root between consecutive multiples of $10^{-6}$.
By Proposition~\ref{prop:octmultibase} we have $e\ge3$.

The residue of $w$ is one, since $U_\tau=\tau(w)/w$ has
residue one, where $\tau=4\in G$ denotes the involution
of $\sqrt5$. For clarity, compute projective residues
of $w$ modulo $Q=8,16$, normalizing the first odd
coordinate to one. Start with $u^{33}$, which has
residue one, and multiply by the subgroup generated
by sixth powers of the seven displayed units.
This covers all possibilities. Indeed $u^{32}$ is
a rational unit at two times a square of a global
unit, and the residue-one group modulo $Q$ is a
two-group. The displayed units together with $-1$
generate a subgroup of odd index, and cubing is
invertible on that residue-one group.

Whenever $Q\mid q$ we need
\[
       T(\beta)\equiv T(\beta U_gU_l)\equiv0\pmod Q
                      \qquad(g,l\in G)
\]
by the trace pairing, where
$U_g=g(\rho^j w)/(\rho^j w)$. These tests use
only $w\bmod Q$, since $g(\rho^j)/\rho^j$ is
a local unit. For inversion of a unit modulo $Q=2^a$
one can use the exponent $6Q-1$. Indeed cubing gives
residue one in $\F_4$, and two squarings then give
one modulo $2$ since $v_2(\rho)=1/4$. Each of the
next $a-1$ squarings gains at least one dyadic digit.

Group the surviving residues according
to the span of $g(\beta)/\rho^j$ modulo $Q$. One
representative suffices for further lifting or for
the order calculation, as in Section~\ref{sec:oct80}.
Indeed each can be obtained from another by a
combination of translates with odd coefficient sum,
by reduction to the residue field. If $\beta$ is
replaced by $\sum_g n_g g(\beta)$ with that condition,
then the multiplier $\sum_g n_g U_g$ is a unit of
$A_2$, and all the new ratios belong to $A_2$ as
well. Thus, given an actual solution at higher
precision, the representative lifts while retaining
the same order and all the required moment tests.

The sizes of the projective subgroups of sixth
powers at $8,16$ are $512,32768$. The first two
columns below give the projective counts after the
moment tests, followed by the numbers of spans.
Starting at $16$, lift each representative
arbitrarily to the next precision, retaining the
normalization, and repeat the moment and span steps.
\[
\begin{array}{c|rr|rrrrrr}
 &\multicolumn{2}{c|}{\text{residues}}&
                \multicolumn{6}{c}{\text{spans}}\\
 j&8&16&8&16&32&64&128&256\\ \hline
 0&1664&34816&174&410&1442&1692&8&0\\
 2&2560&65536&198&878&3696&7088&1440&0
\end{array}
\]
In particular $256\nmid q$.
\end{proof}
\section{The ordinary length beside a four at five and eight}
\label{sec:quarticlongfour}

\begin{proposition}\label{prop:quarticlongfour}
In the last column of Theorem~\ref{thm:quarticlongordinary}
one has $h=8$. The remaining positions and entries
of the four column are
\[
 \begin{array}{c|c}
        7,72&z=0,2\\
        13,17,40&(x,y)=(0,0).
 \end{array}
\]
The ordinary quadratic lengths have primitive norm one.
\end{proposition}

\begin{proof}
Denote the ordinary four and the position at $h$
by $A,B$, and use $G,G'$ for the ordinary quadratic
lengths at eight. Write $U$ for the sum of the
corresponding ordinary minus induction vectors and
$o=1/G+1/G'$. The signs of the square root are
immaterial. We have
\[
       G=m(3+2\sqrt2)^k
       \quad\text{or}\quad
       G=m(2+\sqrt2)(3+2\sqrt2)^k .
\]
Here $m$ is a positive integer and $k\ge0$, with
$k>0$ in the first case. By the discriminant test,
$h$ is twice a square in the first case and a
square in the second. This includes the character
field test, since all four lengths are different.
We use \rankfile{checks/quarticlongfour.py}{\nolinkurl{checks/quarticlongfour.py}} and
\rankfile{checks/quarticlongfour.json}{\nolinkurl{checks/quarticlongfour.json}} for the
following supporting inequalities.

\paragraph{The three bounds at eight.}
In the first case take $V/(4+V)\ge8/9$ for this
pair in the previous tests. This removes four
choices with $h=8$. For the four choices of short
data and column allowing $36\mid h$, it excludes
$h\ge72$ on this ray.

In the second case use $h=16$, or $h=36$ and
$h\ge144$ when $36\mid h$. For $k>0$ the ratio of
the two lengths is at least $(3+2\sqrt2)^3$ and
we use $V/(4+V)\ge49/50$. This removes thirteen
of the fourteen cases, leaving position $7$ with
$z=0$ and $h=16$.

For $k=0$ we have $V/(4+V)=1/2$ and $o=2/m$.
All fourteen tests exclude $m\ge16$. Write the
quadratic character as $a+b\sqrt2$ with integral
rows $a,b$. Orthogonality gives $\|a\|^2=m$.
Since $a\equiv\chi_A\bmod2$, we have $4\mid m$
and $m=4$ is impossible by the half-sum argument
of Theorem~\ref{thm:quarticordinaryend}.
Also $m=12$ is impossible by the proof of
Lemma~\ref{lem:qbppartner} at three. Indeed the
unit ratios distinguish the two characters, three
is unramified in $K$, and the valuation of $m$
would have to be even. Thus $m=8$. Substitution
already removes four of the cases with $36\mid h$.

\paragraph{The second rotation at sixteen.}
Use $W$ of Section~\ref{sec:quarticordinaryfour}.
When $h=16$, at each ordinary dimension position
$P_i$ and at either member of $U$ respectively
we have
\[
        W_{BP_i}=g\in(2+4\Z)/16,\qquad
        W_{BG}=W_{BG'}=j\in\tfrac18\Z .
\]
Indeed apply \eqref{eq:qfourrotation} to
$(\chi_A-\chi_B)/2$ and to $\chi_B$, using $WA=A$
and $\chi_A(L_{P_i})=1$. Equality along each
orbit follows as in Theorem~\ref{thm:quarticordinaryfour}.
Thus $W_{BB}=1-4g-2j\le3/4$ by the norm since
$g\ne0$.

For $G=8(2+\sqrt2)$ we have the integral row
\[
       Y=4\left(\frac{\chi_G}G+
                  \frac{\chi_{G'}}{G'}\right)
                =a-b,\qquad Y^2=4Y .
\]
Consequently $4\langle U,WB\rangle=Y(v_B)$
is even by \eqref{eq:qfourrotation}, using the
same integral rotation vector $v_B$ in the
evaluation formula for the two real characters.
Thus $2j$ is a half-integer and $W_{BB}\le1/2$.

For use below, denote the columns of $A,B$ on
the signed groups by $u_A,u_B$. Put $Z=m_*-u_A$
with $m_*$ the column on the full ordinary sum
(the vector $m$ of Section~\ref{sec:quarticlongcuts}).
For an upper bound $r$ on $(1+W_{BB})/2$ we use
\begin{equation}\label{eq:qfourrem}
 H_0/4\succeq u_Au_A^t+ZZ^t/7+
   \frac{(u_B-Z/7)(u_B-Z/7)^t}{r-1/7}.
\end{equation}
Indeed use \eqref{eq:qfourcross} as in
Lemma~\ref{lem:quarticlongresidue} at $A$, the
remaining sum and $B$, removing the first two
coordinates by orthogonal projection. Here all
three vectors are fixed at three.

\paragraph{The columns when $m=8$, $k=0$.}
Let $u_U$ be the column of $U$. The integral
row $Y$ shows that four times each entry on
a short group is an integer. The two individual
entries at $F,F'$ agree by conjugacy. Hence
\[
       u_U=(1/2,(d_i/4)_i,1-\textstyle\sum_i d_i/4)^t,
             \qquad d_i\in\Z,\quad 2\mid\sum_i d_i .
\]
Require $u_U^tD_0^{-1}u_U\le2$, in particular
$|d_i|\le7$. Use Lemma~\ref{lem:quarticlongcuts}
with $A,U$ separate. For $36\mid h$ use also
\[
 H_0/4\succeq u_Au_A^t+u_Uu_U^t/2+
                (Z-u_U)(Z-u_U)^t/5
\]
since $U$ is fixed at three. For $h=16$ all
ordinary induction sums are fixed at three,
including the dimension sum by subtraction.
Use $H_0/4\succeq L$ with all four groups
separate and \eqref{eq:qfourrem} with $r=3/4$.

The $124$ exclusions leave the following four
choices, with a single short group in each.
\[
 \begin{array}{c|rrrr}
 \text{position}&7&72&72&7\\\hline
 z&0&0&2&0\\
 h&16&16&16&36\\
 d_1&4&4&0&4
 \end{array}
\]
Write the short group weight $\sum\beta_i/f_i$
as $b_*/8$. At position $7$ the two evaluations
have even sum, by reduction at two or by the
quadratic trace. At position $72$ the expression
is a trace with denominator eight, by the
primitive factor $2+\sqrt2$. Thus $b_*=2,4$
at $7$ and $1\le b_*\le4$ at $72$, using
$b_*/8<1-s$. Of these twelve choices only
the last column with $b_*=2$ remains.

\paragraph{The two equal short lengths.}
We detail the last test also for the earlier
case with $k>0$, position $7$ and $h=16$.
Again $b_*=2,4$ since $o^2(49/25)\le1/4$
and $s=11/16-o$. Here put
\[
            u_B=(2,y,12-y)^t/16.
\]
The common reduction of $\chi_A,\chi_B$ at $L_F$
and $z=0$ give $4\mid y$. The norm gives
$y^2+(12-y)^2\le504$.
Use Lemma~\ref{lem:quarticlongcuts} with $A,B$
separate and \eqref{eq:qfourrem} with $r=7/8$.
Fifteen exclusions leave only $b_*=4$, $y=-4$.

In both cases at position $7$, the short diagonal
entries of $A_0,V_0$ are half-integers. Indeed
the sum of the two characters is even, for rational
characters by reduction, and for a quadratic pair
by the trace as in Theorem~\ref{thm:quarticlongresidue}.
The same insertion and row sum argument as at the
end of Theorem~\ref{thm:quarticlong85} applies.
Use $a_*/2,v_*/2$ for these entries with
$|a_*|,|v_*|\le4$ and $4+v_*\ge2a_*$
by $D_0+V_0\succeq2A_0$. The $61$ tests in
each case give the last exclusions.
\end{proof}
\section{Four eights at a long signed pair}
\label{sec:quarticlongeights}

\begin{proposition}\label{prop:quarticlongeights}
In Theorem~\ref{thm:quarticlongordinary} the four
ordinary supplementary lengths cannot all be eight.
\end{proposition}

\begin{proof}
Use the four ordinary supplementary characters
$\chi_i$ with induction labels forgotten to $L_i$,
and put $b_{ij}=\chi_i(L_j)$.
The $\chi_i$ are rational. Indeed at most one dual
pair occurs by the signed lengths. For an imaginary
pair over $\Q(\mathrm i)$ the imaginary part would
have squared norm four supported on one dual pair,
which is impossible. In a nonreal quartic orbit
there would be two dual pairs. Thus the discriminant
test of Proposition~\ref{prop:quarticordinaryfields}
leaves only the alternative of two quadratic pairs
over $\Q(\sqrt{\pm2})$, excluded by the argument
with the two mean rows in Theorem~\ref{thm:quarticordinaryend}.

As there, $\chi_i(V_0)=1$, and
\eqref{eq:qordinaryhalf} applies.
Hence $\alpha=E/D$ and all $\beta$ reduce to one,
and $v_2(E)=v_2(D)>3$ by the determinant argument
in Section~\ref{sec:quarticlong85}. Thus $b_{ij}$
are even by comparison with $E/8$. Each difference
$L_i-L_j$ has ordinary Perron value zero.
By \eqref{eq:qordinaryhalf} its four evaluations
are divisible by four. Since $b$ is symmetric, all
its entries agree modulo four. Write $b_*$ for this
common value.

\paragraph{Differences.}
For any $T=\sum_i d_iL_i$ with integral $d_i$ and
$\sum d_i=0$, the ordinary expansion of $T$ is
$\frac12\sum_k n_k\chi_k$ with $n_k\in\Z$ and
$\sum n_k=0$. Thus $\tau(TU_\sigma)=0$ in the ordinary
order, since $\chi_k(U_\sigma)=1$ on rational lengths.
The corresponding pairing in the signed order satisfies
\begin{equation}\label{eq:longeightdiff}
      \tau(TU_\sigma)\equiv0\pmod2
\end{equation}
by reduction of the lifts. Also
\begin{equation}\label{eq:longeightomega}
    \Omega_j=\sum_i(L_i-L_j)
       \equiv\frac12\sum_i\chi_i\not\equiv0\pmod2 .
\end{equation}
Indeed $\sum_i b_{ij}=4$ and the rows agree modulo
two. Use \eqref{eq:qordinaryhalf} for nonvanishing.

Call the short signed characters $R,S$ with lengths
$r,r'$, using $F,F'$ also to name the two long
characters. Write
\[
  x_i=\chi_i(L_R),\qquad y_i=\chi_i(L_S),\qquad
  z_i=\chi_i(L_F)=\chi_i(L_{F'}).
\]
The last equality follows by reciprocity and
conjugacy, since these are rational integers.
Similarly $x_i=y_i$ on a conjugate pair. We have
$x_i+y_i+2z_i=4$ and each sequence has constant
parity. In the signed expansion of $L_i-L_j$ the
dimension part is zero. The coefficients on
$R,S,F,F'$ are the differences of $x,y,z,z$
divided by eight, by reciprocity. Here we identify
a character with its row, taking the complex
conjugate when needed.

Put $C=(F+F')/2$ as a row, and write the long
length as $F=m_F W$ with primitive norm $N(W)$
one or two. For $N(W)=2$ and $\sigma$ moving $\sqrt2$,
\begin{equation}\label{eq:longeightratio}
          C(U_\sigma)=\tfrac12\Tr(F/F')\equiv3\pmod4.
\end{equation}
Indeed $W=2a+b\sqrt2$ with $a,b$ odd and the
mean is $2a^2+b^2$.

\paragraph{A second moment.}
We record a calculation for the short lengths
$(8,8),(8,72),W_8$ when the short weight
$w=\beta_R/r+\beta_S/r'$ equals $1/4$ and
$n_i=(x_i+y_i)/4$ are integers. In these cases
$\sum n_i=2$ by the row sums. Use the sum of
the two short positions as a group, with diagonal
entries $a,v$ of $A_0,V_0$. Its indicator mass
$b$ is $1/2,5/9,1/2$ respectively. Then
\[
       (2-v)(1-Q)\ge4b^2,\qquad
       2+v\ge 2\left(\frac14+\frac14\sum_i n_i^2\right)
\]
by $D_0-V_0\succeq0$ and Lemma~\ref{lem:quarticlongcuts}.
At $(8,72)$ one has $Q>.3$ since $a_F+b_F<.519$
by the sum estimate at eight in
\eqref{eq:quarticlongcuts}, $t<.448$ and
$a_F+b_F=2-1/8-1/72-5/9-t-Q$. Hence $v<1/2$.

At $(8,8)$ and $W_8$ both $a,v$ are half-integers.
For two eights use the even row sum $R+S$ as in
Section~\ref{sec:quarticlong85}. At $W_8$ the
entry against any one long label is a weighted
trace
\[
       \Tr\frac{u+v'\sqrt5}{8(5+2\sqrt5)}
                   =\frac{u-2v'}4
\]
with integral $u,v'$ since the residue is in
$\mathbb F_2$. Use the integral insertion for
both forms, conjugacy on the two long labels and
the row sums. Thus $v\le1/2$ since $Q>0$.
In all three cases $\sum n_i^2\le4$.
Equality would require $v=1/2$ and then
$D_0+A_0+V_0\succeq3L$ and $D_0+V_0\succeq2A_0$
would give $a=5/4$, impossible. Consequently
the $n_i$ are $0,0,1,1$.

\paragraph{Two short rational characters.}
Here $\beta_R,\beta_S$ are odd integers. Write
$k=8\beta_R/r$ and $l=8\beta_S/r'$. Then
\[
      \sum_i x_i=8-4k,\qquad \sum_i y_i=8-4l,
                              \qquad k+l<4.
\]
Thus $r\mid16\beta_R$ by parity.
Since the first length is $4,8$ or $12$, $k$
is integral. The ordinary Perron value of
$L_R-kL_j$ is zero, so $x_i\equiv k b_*\bmod4$
by \eqref{eq:qordinaryhalf}. Hence also all
$y_i$ agree modulo four by the $z_i$ parity,
and $l$ is integral. Two twelves have already
been excluded for rational characters in
Section~\ref{sec:quarticlongresidue}. This leaves
\[
\begin{array}{c|c}
 (r,r')&(k,l)\\\hline
 (8,8),(8,72)&(1,1)\\
 (8,36)&(1,2)\\
 (12,24)&(2,1)
\end{array}
\]
by Theorem~\ref{thm:quarticlongordinary}.

For the last two lines take the short sum $G$.
Write $a_0=(A_0)_{0G}$ and $b_0=(V_0)_{0G}$,
with zero denoting the normalized dimension sum.
In $L$ of Lemma~\ref{lem:quarticlongcuts}, with
four single ordinary columns, we have
\[
        L_{00}=L_{0G}=1/2,\qquad L_{GG}\ge13/16 .
\]
Indeed $2w=3/4$ and the $x_i+y_i$ agree modulo
four, are even and sum to four, so their squares
sum to at least sixteen. Use the positive forms
\begin{equation}\label{eq:longeightforms}
 D_0+2A_0+V_0-4L,\qquad D_0-2A_0+V_0,
                                      \qquad 2(D_0-V_0).
\end{equation}
The first is positive semidefinite by
Lemma~\ref{lem:quarticlongresidue}, projecting on
each of the ordinary eights and the sum of the other
four positions. Cauchy--Schwarz on the three
off-diagonals gives
\[
  \big(|2a_0+b_0-2|+|b_0-2a_0|+2b_0\big)^2
                  \le 2(8-4L_{GG})\le19/2.
\]
But $b_0=7/6$ and $a_0=11/36$ or $1/4$, so
the left side is at least $(28/9)^2>19/2$.

In the first line $N(W)=2$ by the square test.
Also $x_i\equiv y_i\equiv b_*\bmod4$ by comparing
both forgotten classes with $L_j$. The second
moment calculation gives two indices with
$n_i-n_j=1$. Thus $z_i-z_j=-2$.
Choose $\sigma$ moving $\sqrt2$. Pairing the signed
difference with $U_\sigma$ gives
$(1-C(U_\sigma))/2$, odd by
\eqref{eq:longeightratio}. This contradicts
\eqref{eq:longeightdiff}.

\paragraph{A short quadratic orbit.}
Two twelves would have character field
$\Q(\mathrm i)$ or $\Q(\sqrt{\pm2})$ by the
square test. In the first case an imaginary
part on one dual pair cannot have squared norm six.
In the second the integral mean row reduces
to the same vector as $\chi_i$ and has squared
norm six, impossible modulo four. Thus we have
two eights or one of $W_8,U_{12},U_8,Z_{16}$.
Write $A=(R+S)/2$. Since $x_i=y_i$,
\[
     x_i+z_i=2,\quad \sum_i x_i=8-16w,\qquad
        \Omega_j=(2-4w-x_j)(A-C)
                                    \quad\text{in the signed order}.
\]
For two eights one has $w=1/4$ by integrality,
total positivity and $0<w<1/2$. More explicitly
the trace of $\beta_R$ is even over
$\Q(\sqrt{\pm2})$. For distinct lengths write
$r=mW_0$. The integer $mw=\Tr(\beta_R/W_0)$
is even by the displayed primitive factors of
Section~\ref{sec:quarticlongordinary}. At five
the coefficients on $1,\sqrt5$ are integral
by reduction into $\mathbb F_2$.
Since $16w$ is integral this excludes $U_{12}$.
At scale eight we get $w=1/4$.
For two eights or $U_8$, $A,C$ are integral rows
with the same reduction, contrary to
\eqref{eq:longeightomega}.

At $W_8$ the $x_i$ are even by comparison with
$E/r$. Use the second moment calculation with
$n_i=x_i/2$. As $N(W)=2$ by the square test,
take $\sigma$ moving $\sqrt2$ and fixing $\sqrt5$.
Then $A(U_\sigma)=1$ and two indices with
$n_i-n_j=1$ give the same odd pairing as before.

\paragraph{The pair $Z_{16}$.}
Since $\beta_R$ has odd constant coefficient
over $\Z[\sqrt2]$, $16w\equiv2\bmod4$, so
$w=1/8$ or $3/8$. Again
$L_{00}=L_{0G}=1/2$, $L_{GG}\ge13/16$ for
the short sum $G$. Indeed the $x_i$ have constant
parity and sum six or two, so their squared sum
is at least twelve or four respectively.

Write $a=(A_0)_{GG}$ and $v=(V_0)_{GG}$.
Both belong to $\tfrac14\Z$ by the same trace
argument as at $W_8$, now with denominator eight
against a single long label. We have $a_0=3/4$
and $b_0=1$. Thus \eqref{eq:longeightforms} gives
\[
  (2t+Q-1)(2a+v-5/4)\ge1/4,\qquad
  (1+Q-2t)(2+v-2a)\ge1/4,\qquad
  (1-Q)(2-v)\ge1.
\]
Here $2t+Q<1.342$, $t<.448$ and $1+Q-2t<1$
since $t\ge.275$ and $Q<.448$. Hence
$2a+v\ge2$, $2+v-2a>1/4$ and $v<1$.
These leave $v=1/2,3/4$. At $3/4$ we have
$Q\le1/5$, so the first inequality forces
$2a+v>3.8$, contradicting the second.
At $1/2$ we have $Q\le1/3$. The first forces
$a\ge1$ and the second then gives $t\le5/12$.
Now the first forces $a\ge5/4$, again impossible
in the second.
\end{proof}
\section{Parity on both lifts}
\label{sec:quarticlonglift}

We remain in the setting of
Corollary~\ref{cor:quarticlongordinary}.
The ordinary and signed orders have the same
reduction modulo two in the simple basis. Denote
their common residue row by $\rho\in\mathbb F_2^8$.
Let $V^+$ and $W$ be the real parts of $ST^2S$
on ordinary plus and ordinary minus induction
vectors, respectively. Use $V^-$ for the real
part on signed minus induction vectors.

\begin{lemma}\label{lem:quarticlonglift}
Suppose there is a rational character of length
divisible by four in each order. At any such
signed character $R$ of length $r$, and any
such ordinary character $i$ of length $h$,
\[
        rV^-_{RY}\in2\Z,\qquad
             hV^+_{iZ}\equiv hW_{iZ}\pmod4
\]
for every signed induction label $Y$ and every
ordinary induction label $Z$.
In the hypothesis one may replace either character
by an integral row reducing to $\rho$ whose square
in the corresponding order is divisible by four.
\end{lemma}

\begin{proof}
Choose one lift of each simple $X$ to the
sphericalization. If $b=(b_X)$ is an integral row
reducing to $\rho$, put $B=\sum_X b_X\widetilde X$
with these lifts. Then $B^2$ projects to a multiple
of four in both orders. Indeed a rational character
row squares to its length times itself, and in
either order congruent elements modulo two have
congruent squares modulo four by commutativity.
On each pair of opposite lifts both the sum and
the difference of the two coefficients of $B^2$
are therefore divisible by four. Hence $B^2$ is
even upstairs.

For any induction label $P$ of twist one we obtain
\[
       e_b(P):=\sum_X b_X\nu_2^P(\widetilde X)\in2\Z .
\]
Indeed each trace agrees modulo two with the
dimension of the rotation space
$\operatorname{Hom}(\operatorname{For}P,\widetilde X^2)$.
Thus the sum reduces to the multiplicity pairing
with $B^2$. The mixed terms in the square are
even and $b_X^2\equiv b_X\bmod2$.

By \cite[(2.5)]{R7}, on the signed minus space
$rV^-_{RY}=e_R(Y)$. Here opposite lifts contribute
equally after weighting by $R$, and insertion of
the translate $JY$ contributes only imaginary
terms, as in Section~\ref{sec:quarticsignedsame}.
On the ordinary side $hV^+_{iZ}$ and $hW_{iZ}$
are $e_i(Z)\pm e_i(JZ)$, respectively, as in
\eqref{eq:qfourrotation}. Both insertions have
twist one. This proves the congruences.
\end{proof}

The more general hypothesis applies, for example,
to the integral mean of two length-eight characters
over $\Q(\sqrt{\pm2})$. Its square is four times
itself. It also applies to the mean $a$ of the
rows $a\pm b\sqrt2$ at the lengths $U_8$.
Indeed $a^2=8(a+b)$ by orthogonality and
$a$ reduces to $\rho$.%

\section{Two rational lengths without a four}
\label{sec:quarticlongtwo}

\begin{proposition}\label{prop:quarticlongtwo}
In the penultimate column of
Theorem~\ref{thm:quarticlongordinary}, the two
rational lengths must both equal eight and
the quadratic pair has conductor eight. At
position $7$ the pair is $U_8$ and the short
weight is $1/4$. The only other possible position
is $10$, with
\[
                (\beta_R,\beta_S)=(1,1),(1,3),(2,2)
\]
at the signed lengths $8,16$, respectively.
\end{proposition}

\begin{proof}
Write $h\le l$ for the rational lengths and
$G,G'$ for the quadratic pair, with reciprocal
sum $o$. Write $\delta=V/(4+V)$ for this pair.
We use the tests in
\rankfile{checks/quarticlongtwo.py}{\nolinkurl{checks/quarticlongtwo.py}} with the
certificates in \rankfile{checks/quarticlongtwo.json}{\nolinkurl{checks/quarticlongtwo.json}}.

\paragraph{Lengths.}
There are four starting cases. For the pair at
eight use $\delta\ge1/2$, and at forty use
$\delta\ge9/10$. Except at position $10$ with
the pair at eight, exclude $h=8,\ l\ge12$ and
$h\ge12$. In that exception exclude
\[
            h=8,\ l\ge36;\qquad
            h=12,\ l\ge16;\qquad h\ge16.
\]
This accounts for nine exclusions. With $h=8$
and $l>8$ both characters are rational, so the
square test requires $8hlN(G)$ to be a square.
Thus $l=16$ with primitive norm one or $l=32$
with primitive norm two.

As in Proposition~\ref{prop:quarticlongfour},
at conductor eight the pairs other than $U_m$
have $\delta\ge8/9$. This excludes $(8,16)$,
$(8,32)$ and $(12,12)$ on these other rays.
For $U_m$ at $(12,12)$ the two characters are
rational. Indeed all signed characters here are real,
and no real quadratic discriminant has square
class one. As in Section~\ref{sec:quarticordinarythree}
each twelve needs a totally ramified partner at
three. Neither $K$ nor $\Q(\sqrt2)$ supplies one,
and the two twelves cannot pair together.

\paragraph{Scales and short weights.}
For two ordinary eights the tests give the following
three restrictions at conductor eight.
At position $7$ the pair must be $U_m$. At $10$
we have $s>1/2$ if $\delta\ge8/9$, and at $37$
we have $s>1/2$ in all cases.

At positions $7,10$ with $U_m$, both rational
lengths have rational characters. For two eights
use the square test. A pair over $\Q(\mathrm i)$
would require an imaginary part of squared norm
four on a single dual pair. As before write the
character of length $G=m(2+\sqrt2)$ as $a+b\sqrt2$.
Here $\|a\|^2=m$ is divisible by four by comparison
with the ordinary eight, and $o=2/m$.
The integral row $a-b$ has squared norm $m/2$,
unit entry one and is perpendicular to the Perron
row. For $m=4$ this gives another invertible.
The value $12$ is impossible by the same
argument at three as in
Proposition~\ref{prop:quarticlongfour}.
At $7$ with two eights and at $10$ with
$(8,32)$ two \rankfile{checks/quarticlongtwo.json}{certificates} exclude $m\ge16$.
In these cases $m=8$.

For the two eights at position $7$ the sum
$\beta_R+\beta_S$ is even as in
Proposition~\ref{prop:quarticlongfour}. It lies
strictly between zero and $8(1-s)=4$, so it is
two. At position $37$ the two twelves have
rational characters or a pair over
$\Q(\mathrm i)$ or $\Q(\sqrt{\pm2})$ by the
signed square test. Again the sum of the two
evaluations is even. It is strictly between zero
and six, and inserting two and four excludes
both values.

At position $10$ we have the positive integers
$\beta_R,\beta_S$ of equal parity and
\[
                 2\beta_R+\beta_S<16(1-s).
\]
At conductor forty, $2\delta o^2\le1/20$
gives $s\ge7/12$ for two eights. This leaves
the three pairs of the statement and all are
excluded. At conductor eight we have $s\ge1/2$.
The additional choices $(1,5),(3,1)$ for two
eights are both excluded. For $(8,32)$ we have
$s=19/32$ and exclude $(2,2)$.

\paragraph{An eight and a thirty-two.}
Call these positions $B,C$ and write their
columns on the signed groups as
\[
        u_B=(2,x,y,4-x-y)^t/8,\qquad
        u_C=(2,p,q,28-p-q)^t/32 .
\]
The entries on $F,F'$ agree by conjugacy.
Thus $x+y$ is even. As $x$ reduces to $E/8$
and $16\mid E$, both $x,y$ are even. Also
$p+q\equiv x+y\bmod4$ by comparing the two
characters at $L_F$. By reciprocity at $L_C$,
$p/4$ and $q/2$ are integers of equal parity.

For the sum of the two positions at $U_8$ use
the column
\[
              u=(1/2,a_1/2,a_2/4,
                         1-a_1/2-a_2/4)^t.
\]
Indeed $R(L_G)=R(L_{G'})$ and likewise for $S$.
Both values are even by comparison at $E/G$,
since $32\mid E$. This gives integral $a_1,a_2$.
The integral row $4(\chi_G/G+\chi_{G'}/G')$
as in Proposition~\ref{prop:quarticlongfour}
gives $2\mid a_2$ by the last component.
By the column sums
\[
       p=32-16\beta_R-4x-16a_1,\qquad
       q=32-8\beta_S-4y-8a_2 .
\]
Bound the three squared norms for the metric
$D_0^{-1}$ by $1,1,2$ respectively. In particular
$|x|,|y|\le6$, $|a_1|\le3$, $|a_2|\le4$.
Use Lemma~\ref{lem:quarticlongcuts} on the
four separate groups. They are fixed at three,
including the dimension sum by subtraction, so
we also have $H_0/4\succeq L$ by the proof of
Lemma~\ref{lem:quarticlongresidue}. The $183$
tests exclude the last two choices at $(8,32)$.
\end{proof}
\section{The signed eight and sixteen}
\label{sec:quarticlonggrid}

\begin{proposition}\label{prop:quarticlonggrid}
In Proposition~\ref{prop:quarticlongtwo}
only position $7$ can occur. In particular
the ordinary supplementary lengths, if there
is a quadratic pair but no four, must be
\[
             8,\quad 8,\quad 8(2+\sqrt2),
                               \quad 8(2-\sqrt2).
\]
\end{proposition}

\begin{proof}
Consider position $10$. Both signed short
characters $R,S$ are rational, and duality is
trivial. Let $B,C$ denote the ordinary positions
at eight. Their characters are rational or
form a pair over $\Q(\sqrt2)$, since the field
is unramified away from two. Thus we have
Lemma~\ref{lem:quarticlonglift}, using the integral
mean in the second case.

For either character $\chi$ at eight the values
$x=\chi(L_R), y=\chi(L_S)$ are rational integers
by reciprocity. We have $x+y$ even. Indeed the
four signed dimension labels contribute four
to the sum of eight, and the values on the two
long labels are equal or are quadratic conjugates
over $\Q(\sqrt2)$. By common reduction, $x$
reduces to $E/8$, which is zero modulo the
dyadic prime since $16\mid E$. Thus $E/16$
also reduces to zero, by $y$.

Write the two short squares of $A_0,V_0$ as
\[
            \frac18\begin{pmatrix}a&x_0\\x_0&c/2\end{pmatrix},
       \qquad
            \frac18\begin{pmatrix}b&y_0\\y_0&d/2\end{pmatrix}.
\]
All six numerators are even integers. For the
first square compare at $E/8,E/16$ and for the
second use Lemma~\ref{lem:quarticlonglift}.
The entries against the two long labels agree
by conjugacy. The row sums thus give
\[
        4-x_0-a\equiv12-2x_0-c\pmod4,\qquad
        y_0+b\equiv2y_0+d\equiv0\pmod4 .
\]
For the first congruence compare $R(L_F)$
with $S(L_F)$ modulo two. For the other two
use the even insertion values at $F$.
For each row of length $r$, if its dimension
entry at a single label and its two short entries
are $e/r,u/r,v/r$, use
\[
           2(4e^2+u^2+v^2)+(r-4e-u-v)^2\le2r^2
\]
by contraction, with $e=1$ for the first square
and $e=2,6$ respectively for the second.

The resulting tests are in
\rankfile{checks/quarticlonggrid.py}{\nolinkurl{checks/quarticlonggrid.py}} with
\rankfile{checks/quarticlonggrid.json}{\nolinkurl{checks/quarticlonggrid.json}}.
Use $\delta\ge1/2$ and insert the two
off-diagonal entries, the two entries on the
first diagonal and finally the two on the second.
At the three steps $73,92,470$ exclusions leave
$19$ complete choices. On each use the three
weight pairs of Proposition~\ref{prop:quarticlongtwo}
and distinguish $\delta\ge8/9$ from $U_m$
with $m=8$ or $m\ge16$. In this last case
$s\ge5/8$ rules out $(2,2)$ by strict positivity
of the last weight. The $152$ \rankfile{checks/quarticlonggrid.json}{certificates}
exclude all remaining choices.
\end{proof}
\section{The two small ordinary columns}
\label{sec:quarticlongcross}
Retain the ordinary four $A$, eight $B$ and pair
$G,G'$ of Proposition~\ref{prop:quarticlongfour}.
Use $P$ for the sum of the four ordinary dimension
labels and $U$ for the sum at $G,G'$. We use the
same letters for plus and minus vectors, indicating
the sector in each calculation.

\begin{proposition}\label{prop:quarticlongcross}
The only possible positions of
Proposition~\ref{prop:quarticlongfour} are
$7,13,72$. On the short signed groups the columns
of $A,B$ are respectively zero and $(1/2)$,
or zero and $(1/2,0)$ at position $13$.
In the ordinary order
\[
                         2L_B-L_A=\chi_B .
\]
On the ordinary minus vectors, the second
rotation $W$ has $WA=A$ and the induction
projection of $WB$ is $P/4$.
\end{proposition}

\begin{proof}
The finite tests are in
\rankfile{checks/quarticlongcross.py}{\nolinkurl{checks/quarticlongcross.py}}.

\paragraph{Plus vectors.}
Use the forms $S,V^+$ as in
Proposition~\ref{prop:quarticordinaryplus}.
The two small characters are rational. On
each dimension position their scaled $S$ entries
are one, by the same norm argument and common
reduction. The scaled second rotation entries
are zero and two, respectively, as there.
In particular $8\mid E$. Write the induction
projections in the form
\[
 \begin{array}{ll}
 4SA=P+aA+bB+dU, & 8SB=P+2bA+xB+zU,\\
 4V^+ A=a'A+b'B+d'U, &8V^+ B=2P+2b'A+x'B+z'U .
 \end{array}
\]
Here $a$ is even by comparison at $E/4$, hence
so is $b$ by the row sum. In particular $E/8$
has positive valuation. By common reduction
$x\equiv b,\ z\equiv d\bmod2$. The three
primed entries of the first column are even by
\eqref{eq:qfourrotation}. Use \eqref{eq:qplusgrid}
for the second. In each column the sum determines
one entry. Use $a=0,2$, $b=0,\pm2$ and
$a^2+b^2+2d^2\le4+2a$ by \eqref{eq:qordinaryrows}.
Bound the other entries by the norm.

Let $C,D$ be the resulting two-column matrices
for $S,V^+$ without the factors four and eight,
in orthonormal coordinates $P/2,A,B,U/\sqrt2$.
Let $C_0,D_0'$ be the two-by-two parts on $A,B$.
Use
\[
 \begin{gathered}
    I+C_0\succeq 2C^tC,\qquad I+D_0'\succeq2C_0,\\
    \begin{pmatrix}
      (I+D_0'+2C_0)/4&C_0\\ C_0&I
    \end{pmatrix}
       \succeq\binom{C^t}{D^t}\begin{pmatrix}C&D\end{pmatrix}.
 \end{gathered}
\]
Indeed both sources are fixed at odd primes.
For the second line take the twist-one projections
of $S$ and the upper triangular compressions of the
second rotation. Their mutual pairings give $C_0$
by \eqref{eq:qlsdy}, and the first diagonal bound
is \eqref{eq:qplustrace} on their span. The first
line follows by averaging the first two moments
on dyadic orders.

There are just two possibilities, both with
$V^+ A=A$:
\[
\begin{array}{c|ccc}
  &4SA&8SB&8V^+ B\\\hline
 1&P&P+4B&2P\\
 2&P+2A-U&P+2B+U&2P-4B+2U .
\end{array}
\]
Here and below such tables give the induction
projections.

\paragraph{Minus vectors.}
By Theorem~\ref{thm:quarticordinaryfour}, $WA=A$.
By \eqref{eq:qfourrotation} with
$(\chi_A-\chi_B)/2$ the entries of $WB$ at
dimension positions are $1/4$, as on the plus
side. Thus the induction projection is
\[
                P/4+wB+jU,\qquad w=-2j.
\]
Here $j=0,\pm1/4$ by the even numerator at
eight and contraction. By
Lemma~\ref{lem:quarticlonglift} case 1 requires
$j=0$ and case 2 requires $j=\pm1/4$. The
hypothesis on the signed side holds also at
$7,72$ by the two mean rows in that lemma.

Let $u_A,u_B,u_U$ be the columns of $A,B,U$
on the signed groups. As before
$u_U=m-2c-u_A-u_B$ in the notation of
Section~\ref{sec:quarticlongcuts}. Put
\[
 r=(1-w)u_B-c/2-ju_U,\qquad N=3/4-w^2-2j^2>0 .
\]
With $L$ for the four separate groups, use
\[
            (D_0+A_0+V_0)/3\succeq L+rr^t/N
\]
and on the short groups of length prime to three
also $H_0/4\succeq L+rr^t/N$.
Indeed apply Lemma~\ref{lem:qthreebudget} with
$Y=B$ and with any rational linear combination of
the signed groups in place of the source. Its
$ST$ image is rational by conjugacy, so the same
proof applies. The inequality extends to all real
coefficients by continuity. For a source fixed at three the
bound by $H_0/4$ holds on the whole twist-one
diagonal invariant projection by
Lemma~\ref{lem:quarticlongresidue}. Use also
\eqref{eq:qfourrem} with $(1+w)/2$ for its
scalar parameter.

Write $x,y$ for the respective short entries of
$4u_A,8u_B$. Thus $x$ is given in
Proposition~\ref{prop:quarticlongfour}.
The entries of $y$ are even by common reduction
on the distinct lengths and by the sum on a
single group. Require $\sum y\equiv\sum x\bmod4$
by comparison at $F$. On two distinct rational
short lengths $r_i$ require $8\mid r_i y_i$
by reciprocity. Use
$4+\sum y_i^2/r_i^*+(4-\sum y_i)^2/2\le64$
with $r_i^*$ the group sizes. The $170$
certificates in \rankfile{checks/quarticlongcross.json}{\nolinkurl{checks/quarticlongcross.json}}
leave
\[
 \begin{array}{c|c|c|c}
  & x&y&4j\\\hline
 7,72&0&4&0,\pm1\\
 7,72&2&-2,2&-1\\
 13&(0,0)&(4,0)&0\\
 13&(0,0)&(2,2),(4,0),(6,-2)&-1\\
 17&(0,0)&(4,0),(6,-2)&-1 .
 \end{array}
\]

\paragraph{Excluding case 2.}
We have $\chi_A(L_G)=-1$, so $v_2(E)=v_2(G)$
is integral, since $G$ has primitive norm one.
For $x=2$ we would also have $\chi_A(L_F)=-1$,
giving $v_2(F)=v_2(E)$. At $72$ the signed
square test requires primitive norm two at $F$.
At $7$ two rational eights would give the same
requirement, whereas on two conjugate eights
the entries would each be one, impossible by
reduction at $E/8$. This excludes $x=2$.

In the ordinary order $X=L_A-2L_B$ has expansion
$(\chi_A-\chi_B-\chi_G-\chi_{G'})/2$ by the
second line of the plus table. Its squared norm
$3+(G+G')/4$ is odd. Indeed $G/8=\chi_G(L_B)$
is integral. In the signed order only the two
short rows occur, since the dimension entries
cancel and $\sum y=4$. On distinct rational
lengths the coefficients are $-y_i/4$.
For $8,32$ the squared norm is therefore even.
For $8,36$ the entry $-2$ at $36$ is impossible
since $36(-2)/8$ is odd, contrary to reduction at
$E/8$. For two rational eights the individual
coefficients belong to $\frac12\Z$, again
giving even squared norm. For a conjugate pair
at $7,72$ both coefficients are $-1/2$ and
the squared norm is four or eight respectively.
All cases contradict the common reduction of
the two expansions of $X$.

Thus case 1 holds, giving the stated positions
and columns. Subtracting the first two entries
in its line of the plus table gives the
assertion on forgotten classes.
\end{proof}
\section{The trace form at the two ordinary eights}
\label{sec:quarticlongtrace}

We give a local obstruction to the last ordinary
list in Proposition~\ref{prop:quarticlonggrid}.
Only the ordinary order and the common residue
will be needed.

\begin{lemma}\label{lem:quarticlongtrace}
Let $K=\Q(\sqrt5,\sqrt2)$, $p\in K^\times$,
and suppose $x\mapsto\Tr_K(px^2)$ is anisotropic
over $\Q_2$. Set $a=\lfloor-v_2(p)\rfloor$.
Then
\[
             a+v_2(\Tr_K p)\le
       \begin{cases}
          3 & v_2(p)\in\Z,\\
          2 & v_2(p)\notin\Z .
       \end{cases}
\]
\end{lemma}
\begin{proof}
Write $\pi=\sqrt2$, let $\mathcal O_5$ be the
integers of the unramified quadratic completion,
and put $\mathcal O=\mathcal O_5[\pi]$.
Take $q=2^a p$, of valuation zero or $-1/2$.
In the first case write $q=u+\pi v$ with
$u\in\mathcal O_5^\times$, $v\in\mathcal O_5$.
Choose $z\in\mathcal O_5$ with
$\Tr_{\mathcal O_5/\Z_2}(uz)$ odd. Thus
$\Tr_K(qz)$ has valuation one and
$\Tr_K(qz^2)$ is even. If $16\mid\Tr_K q$,
then
\[
        \Tr_K\big(q(1+4zX)^2\big)/16
\]
is integral with linear reduction of degree one.
A root lifts by Hensel's lemma, contradicting
anisotropy.

In the second case apply the same choice to
$\pi q$, replacing $z$ by $\pi z$ afterwards.
Now $\Tr_K(qz)$ again has valuation one but
$\Tr_K(qz^2)$ is divisible by four. Indeed before
the replacement the coefficient of $\pi$ in
$\pi q$ is integral. If $8\mid\Tr_K q$, use
$\Tr_K(q(1+2zX)^2)/8$ in the same way.
\end{proof}

\begin{theorem}\label{thm:quarticlongtrace}
In Theorem~\ref{thm:quarticlongordinary}, if
there is no ordinary four, the four ordinary
supplementary lengths are rational.
\end{theorem}
\begin{proof}
Suppose otherwise. By
Proposition~\ref{prop:quarticlonggrid}, write
$B,C$ for the two ordinary rational characters
of length eight and $a\pm b\sqrt2$ for the
characters of lengths $8(2\pm\sqrt2)$.
Use integral rows $a,b$ with $\sqrt2$ positive
at the first length. All simples are self-dual.
Orthogonality gives
\[
          \|a\|^2=8,\qquad \|b\|^2=4,\qquad
                         \langle a,b\rangle=4 .
\]
Hence the four rows
\[
                      B,\quad C,\quad a,\quad a-2b
\]
are orthogonal of squared norm eight. All have
unit entry one, agree modulo two and are
perpendicular to the Perron vector. These are
exactly the hypotheses on the four rows used
to prove \eqref{eq:qordinaryhalf}, independently
of their multiplication. In particular their
saturated span has determinant $8^4/8^2=64$.

\paragraph{Anisotropy and the index.}
The span over $\Q_2$ is anisotropic. A sum of
four squares with at least one odd coordinate
cannot vanish modulo eight. Its orthogonal
complement is also anisotropic since the full
form on eight coordinates is split. Explicitly,
the quaternion of coordinates
$(1,1,2,\sqrt{-7})$ has norm $-1$ over $\Q_2$.
The graph of multiplication by it is a totally
isotropic four-space. Projection of this graph
onto the complement is an isomorphism by
anisotropy of the first span, proving the claim.

The complement has form $\Tr_K(x^2/D)$ in
ordinary Perron coordinates. We have
$\Tr_K(1/D)=1/2$ by the four lengths.
Lemma~\ref{lem:quarticlongtrace} yields
$v_2(D)\le4$. Let $\mathcal A$ be the projected
ordinary order in $\mathcal O$ and
$2^e=[\mathcal O:\mathcal A]$. The determinant
of the projected lattice is $1/64$, since the
full simple lattice is unimodular. Thus
\[
                  -6=6+2e-4v_2(D).
\]
Here $v_2(\disc K)=6$. The common residue gives
$e\ge1$ and hence $e=1,2$.

In both cases $2\mathcal O\subset\mathcal A$.
Indeed otherwise $\mathcal O/\mathcal A$ is
cyclic of order four. Modulo $2\mathcal O$ the
image is then all of
$\mathbb F_2+\pi\mathbb F_4$. Lift $\pi u$ for
$u\in\mathcal O_5$ and square to obtain
$2u^2\bmod4\mathcal O$. Since $4\mathcal O$
already lies in $\mathcal A$, bijectivity of
squaring on $\mathbb F_4$ gives
$2\mathcal O_5\subset\mathcal A$. Doubling the
same lifts gives $2\pi\mathcal O_5$ as well,
a contradiction.

\paragraph{The second projected order.}
Write $\mathcal B$ for the projection on $B,C$
and $a+b\pi$. Then
\[
 \mathcal B=\{(x,y,z+\pi w): x,y,z,w\in\Z_2,\ 
                                  x\equiv y\equiv z\bmod2\}.
\]
Indeed the possible scalar products on the four
orthogonal rows are precisely the four-tuples
of equal parity, by dualizing
\eqref{eq:qordinaryhalf} in the unimodular
simple lattice. The last two products are
$z,z-2w$.

The projections induce a ring isomorphism
\[
                   \mathcal A/2\mathcal A
                        \longrightarrow\mathcal B/2\mathcal B .
\]
To see this, any class with zero Perron
projection has coefficients in $\frac12\Z_2$
on the four rows. Thus $x,y,z$ are multiples
of four and $w$ is even, giving an element of
$2\mathcal B$. This defines a surjection after
reduction, and both spaces have dimension four.

Take $\sigma$ changing the sign of $\pi$ and
fixing $\sqrt5$. By \cite[(2.4)]{R7} the unit
$U_\sigma$ has projections
\[
                 D/\sigma D,\qquad (1,1,3+2\pi).
\]
In $\mathcal B/2\mathcal B$ its difference
from one is the nonzero square of $(0,0,\pi)$,
since $(0,0,1)\notin\mathcal B$.
On the other hand, writing $D=\pi^t v$ with
$v\in\mathcal O^\times$, we have
\[
           (D/\sigma D-1)/2\bmod\pi\in\mathbb F_2
\]
since $v-\sigma v\in2\pi\mathcal O$.
If the same nonzero square occurred in
$\mathcal A/2\mathcal A$, a lift $X\in\mathcal A$
of its square root would reduce to zero modulo
$\pi$. Write $X=\pi h$. Then
\[
            h^2\equiv(D/\sigma D-1)/2\pmod{\mathcal A}
\]
as an additive congruence. Hence $h^2$ has
residue in $\mathbb F_2$, so $h$ does too.
But $h^2\in\Z_2+2\mathcal O\subset\mathcal A$,
by writing $h$ as zero or one plus a multiple
of $\pi$. Thus $X^2\in2\mathcal A$, the desired
contradiction.
\end{proof}
\section{Two unit moments at five and eight}
\label{sec:quarticlongunits}

In the situation of Corollary~\ref{cor:quarticlongordinary}
write $\sigma$ for the involution changing only
$\pi=\sqrt2$ and $\lambda$ for the one changing
only $\sqrt5$. We use the two integral units
$U_\sigma,U_\lambda$ of \cite[(2.4)]{R7}.
The following calculation works on either side.
On the ordinary side take $H=D$ and on the
signed side take $H=E$. In both cases the four
dimension positions give the trace from $K$.

\begin{lemma}\label{lem:quarticlongunits}
Suppose that $\lambda$ fixes the four supplementary
lengths on the side in question. Write
$v_2(H)=a+j/2$ with $a$ integral,
$j\in\{0,1\}$, and set
\[
 r_H=H/\sigma H,\quad V_H=r_H+r_H^{-1}-2,\quad
 t_H=\Tr_K(1/H),\quad q=2^a/H .
\]
Then
\begin{align}
 V_H&\equiv4j\pmod{32\mathcal O_5},&
 \Tr_K r_H&\equiv4+8j\pmod{32},\label{eq:longunita}\\
 a+v_2(t_H)&\ge2,&
 a+v_2(t_H)&=2\quad\text{if }j=1 .\label{eq:longunitb}
\end{align}
For $j=0$ one has
\begin{equation}\label{eq:longunitc}
  v_2(\Tr_K(q V_H))\ge6.
\end{equation}
If $j=0$ and $a+v_2(t_H)>2$, equality holds
in \eqref{eq:longunitc} and $a\le5$.
\end{lemma}

\begin{proof}
Put $\phi=(1+\sqrt5)/2$ and
$\gamma=\sqrt5\,\phi^3=5+2\sqrt5$.
The unit
\[
                (3+\sqrt2+\sqrt5+\sqrt{10})/2
\]
has norm $-1$ and just one negative conjugate.
Its conjugates therefore span the signature group.
By the unit theorem all totally positive units
are squares. The invariant principal ideal of
$1/H$, up to rational factors, is a product of
the radicals of two and five with binary
exponents. Indeed these are the only ramified
primes and both indices are two. The two radicals
have totally positive generators $2+\pi,\gamma$
respectively, by their norms. We may therefore
write locally
\[
      q=c(1+\pi/2)^j\gamma^k(u+\pi v)^2,\qquad
      k\in\{0,1\},\quad c\in\Z_2^\times,\quad
       u\in\mathcal O_5^\times,\quad v\in\mathcal O_5 .
\]
Here $1+\pi/2$ differs from $2+\pi$ by a
rational factor. In fact $u\equiv1\bmod2$.
The unit $U_\lambda$ has value one on a
supplementary character, so $H/\lambda H$
reduces to one. Reduction of the expression
for $q$ after cancelling the factor fixed by
$\lambda$ gives the assertion by Frobenius on
$\mathbb F_4$.

Take $r_0=(3-2\pi)^j$. The ratio $r_H/r_0$
is $(u-\pi v)^2/(u+\pi v)^2$, congruent to
one modulo $4\pi$. Since $r_0^2\equiv1\bmod4\pi$,
\[
   (r_H+r_H^{-1})-(r_0+r_0^{-1})
               =(r_H-r_0)(1-1/(r_Hr_0))
                    \in32\mathcal O_5 .
\]
This gives \eqref{eq:longunita}. The constant
coefficient of $q$ over $\mathcal O_5$ in the
basis $1,\pi$ is
\[
           C=c\gamma^k(u^2+2v^2+2juv)
                      \equiv1\pmod2 .
\]
Thus $\Tr_K q=2\Tr_5 C$ is divisible by four,
where $\Tr_5$ is the trace of the unramified
quadratic completion.

For $j=1$ the form $\Tr_K(qX^2)$ is anisotropic.
After removing the square and the rational
factor, the relative trace on $x+\pi y$ gives
$2\gamma^k((x+y)^2+y^2)$. Over $\Q_2$ this
leaves two copies of the form
$\Tr_5(\gamma^k x^2)$. For $k=0$ this is
$\langle2,10\rangle$, and for $k=1$ it
diagonalizes to $\langle10,10\rangle$ in view
of the trace $10$ and determinant $100$ in the
basis $1,\sqrt5$. As $5=1^2+2^2$, in either
case we have a scalar multiple of a sum of
four squares. Lemma~\ref{lem:quarticlongtrace}
proves \eqref{eq:longunitb}.

For $j=0$ one has
\[
        V_H=32\,\frac{u^2v^2}{(u^2-2v^2)^2}.
\]
This proves \eqref{eq:longunitc}, with equality
if $v$ has residue outside $\mathbb F_2$.
This last condition is equivalent to
$8\mid\Tr_K q$. Indeed $u^2\equiv1\bmod4$,
$\gamma\equiv3\bmod4$ and
$\Tr_5(1+2v^2)\equiv0\bmod4$ exactly in that
case.

Finally assume $8\mid\Tr_K q$ and $j=0$.
Take the unit coefficient of
$(U_\sigma-1)(U_\lambda-1)$. All supplementary
entries vanish, whence
\[
          \Tr_K((r_H-1)(\lambda q-q))\in2^a\Z_2 .
\]
This trace has valuation exactly five. Indeed write
$\lambda q-q=A+\pi B$. Both $A,B$ are two
modulo four by the two different residues of
$v,\lambda v$. Write
$r_H-1=-4\pi(X+\pi Y)$, where
$X+\pi Y=uv/(u+\pi v)^2$. Thus $X\equiv v$
and $Y\equiv0\bmod2$ in $\mathcal O_5$.
The trace is $-16\Tr_5(BX+AY)$, as claimed.
\end{proof}

\begin{remark}\label{rem:quarticlongsquare}
For $U_\sigma-1$ the squared norm on the four
dimension positions is $\Tr_K(V_H/H)$.
Indeed $(r_H-1)^2/H=V_H/\sigma H$, and $V_H$
is fixed by $\sigma$. On a supplementary pair
$J,J'$ interchanged by $\sigma$ the contribution is
\[
             V_J o_J,\qquad
 V_J=J/J'+J'/J-2,\qquad o_J=1/J+1/J' .
\]
Fixed labels contribute zero. When both orders
are real the two full squared norms agree modulo
four since the two rows of coefficients reduce
to one another modulo two.
\end{remark}
\section{Excluding the last ordinary four}
\label{sec:quarticlongend}

\begin{theorem}\label{thm:quarticlongend}
In the setting of Corollary~\ref{cor:quarticlongordinary}
all four ordinary supplementary lengths are rational,
and none is four.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:quarticlongtrace} it remains
to exclude a four. Use Proposition~\ref{prop:quarticlongcross}
and retain its letters $A,B,G,G'$ for the four
ordinary positions, writing $R,S,F,F'$ on the
signed side, with $F,F'$ the long pair.
All characters are real by the ordinary lengths.
Both sides satisfy the hypothesis on $\lambda$
of Lemma~\ref{lem:quarticlongunits}.
Since $\chi_A(V_0)=1$, the quotient $E/D$
reduces to one. Write
\[
              v_2(D)=v_2(E)=a+j/2 .
\]
Use $G=m(3+2\pi)^k$, $k>0$ after a choice of
conjugate, and put $b=v_2(m)$. Then
\begin{equation}\label{eq:longendb}
         3\le b<a+j/2,\qquad
         s=5/8-o_G,\qquad v_2(o_G)=1-b .
\end{equation}
Indeed after dividing $\chi_G$ by $(1+\pi)^k$,
its integral mean has squared norm $m/2$
and reduces to $\chi_A$ modulo two. This gives
$8\mid m$. Also $\chi_A(L_G)=0$, proving
the strict inequality by comparison at $E/G$.
The trace of $(3+2\pi)^k$ is twice an odd integer.
Finally $V_G$ is divisible by $32$ since
$G/G'$ is a power of $(3+2\pi)^2$.

\paragraph{Two short orbits.}
At position $72$ each short entry of $\chi_B$
is two. Use the unit coefficient of $L_B U_\sigma$.
In the ordinary and signed orders it is respectively
\[
     \frac{\Tr_K r_D}{8}+\frac12,\qquad
     \frac{\Tr_K r_E}{8}+\frac14\Tr_{\Q(\pi)}(R/S).
\]
Here $R,S$ in the quotient denote their lengths,
so the last trace is six. The dimension terms
are congruent modulo two by \eqref{eq:longunita},
whereas the two integers must agree modulo
two. This excludes $72$.

At position $7$ two conjugate short characters
would be over $\Q(\pi)$. They would have
$R(L_A)=0$ and $R(L_B)=2$ by reciprocity.
In the row sum of eight for $R$, the four
ordinary dimension positions contribute
$2\Tr_{\Q(\pi)}\beta_R$, divisible by four.
The two positions $G,G'$ also contribute a
multiple of four. Indeed their values are
conjugate and reduce to zero by comparison
with $E/G$ and $E/G'$. The row sum would
therefore be two modulo four.

\paragraph{The signed primitive norm.}
We are left at $7,13$ with rational signed
short characters, of lengths $8,8$ or $8,32$.
Thus $F$ has primitive norm two by the signed
square test. Write
\[
 F=m_F(2+\pi)(3+2\pi)^l,\quad c=v_2(m_F),
 \quad v_2(o_F)=1-c,\quad v_2(V_F)=2 .
\]
For the last assertion $F/F'$ is an odd power
of $3+2\pi$. As in \eqref{eq:longendb}, on
dividing the character of length $F$ by
$(1+\pi)^l$ its integral mean has squared
norm $m_F$ and the same reduction as $\chi_A$.
In particular $c\ge2$. The signed mass is
\[
          t=\begin{cases}
                  3/4-o_F&\text{at }7,\\
                 13/16-o_F&\text{at }13.
               \end{cases}
\]

\paragraph{Integral valuation.}
Suppose $j=0$. We have $a\ge5$.
Indeed for $a=4$ one needs $b=3$ and hence
$v_2(s)=-3$, contrary to \eqref{eq:longunitb}.
The signed squared norm in
Remark~\ref{rem:quarticlongsquare} is integral,
so \eqref{eq:longunitc} gives
\begin{equation}\label{eq:longendmass}
          v_2(o_F)\ge\min(-2,4-a).
\end{equation}
If $a\ge6$, the last assertion of
Lemma~\ref{lem:quarticlongunits} requires
$v_2(t)=2-a$. By \eqref{eq:longendmass} this
leaves only $a=6$ at position $13$. In this case
$c\le3$ and $v_2(s)\ge-4$. Both $\beta_R,\beta_S$
are odd by comparison at $E/D$. Thus the weight
\[
        w_F=1-s-\beta_R/8-\beta_S/32
                   =\Tr_{\Q(\pi)}(\beta_F/F)
\]
has valuation $-5$, impossible since $m_F w_F$
is integral. Indeed the inverse of the primitive
factor of $F$ is in $(1/\pi)\Z[\pi]$.

For $a=5$ only position $7$ is possible, since
at $13$ the vanishing of $\chi_A(L_S)$ requires
$v_2(E)>5$. Now $c=2,3$ by \eqref{eq:longendmass}.
Both dimension contributions to the squared norms
are even by \eqref{eq:longunitc}. Also
$v_2(V_G o_G)\ge6-b\ge2$. Hence $c=3$ is
impossible by parity, since $v_2(V_F o_F)=3-c$.
For $c=2$ one has $v_2(t)=-2$ and $v_2(s)\ge-2$,
the latter by $s=1-(\beta_R+\beta_S)/8-w_F$
with $m_F w_F$ integral. Thus both dimension
terms have valuation exactly one by equality
in \eqref{eq:longunitc}. Now $V_F o_F$ has
valuation one too. The two squared norms would
differ modulo four.

\paragraph{Half-integral valuation.}
Suppose $j=1$. We have $v_2(s)=v_2(t)=2-a$.
The dimension term of the ordinary squared norm
has valuation exactly $4-a$. Indeed it is
$4s$ up to an error of valuation at least $6-a$
by \eqref{eq:longunita} and the trace of
$\pi^{-1}\mathcal O$.
But $v_2(V_G o_G)\ge6-b\ge6-a$.
Thus $a\le4$. As before $b=3$ would force
$v_2(s)=-3$, so $a=b=4$ and we are at $7$.
Now $v_2(t)=-2$ gives $c=2$.

Write $x_R=\chi_A(L_R)$ and $y_R=\chi_B(L_R)$,
and similarly for $S$. The first number is even
by comparison at $E/8$. The short row sum gives
\[
                4\beta_R+2x_R+y_R+2R(L_G)=8 .
\]
Since $R(L_G)$ reduces to zero, $4\mid y_R$.
Likewise $4\mid y_S$. The sum is four and
$4+y_R^2+y_S^2\le64$. Interchange $R,S$ to
obtain $y_R=4,y_S=0$.

In the signed order take the integral class
\[
                          Z=1+U_\sigma-L_B .
\]
Its two short evaluations are $-2,2$. For any
integral class $X$ the contribution at the long
pair to $\tau(ZX)$ is
$o_F\Tr_{\Q(\pi)} F(X)$, writing $F(X)$ for
the value of the long character. This is integral
at two since $v_2(o_F)=-1$.

The dimension contribution is also integral at
two. Indeed write $16/E=C+\pi C'$ as in
Lemma~\ref{lem:quarticlongunits}, with
$C\equiv1\bmod2$ in $\mathcal O_5$. Then
$v_2(\Tr_5 C)=1$ by $v_2(t)=-2$, so
$(C-1)/2$ has residue in $\mathbb F_2$.
Writing the signed dimension of $X$ as
$u+\pi v$, we also have $u\bmod2\in\mathbb F_2$.
The contribution is
\[
 \Tr_K\left(\left(\frac1E+\frac1{\sigma E}-\frac18\right)
                         (u+\pi v)\right)
        =\frac12\Tr_5\left(\frac{C-1}2\,u\right)
                              \in\Z_2 .
\]
Consequently $(S(X)-R(X))/4$ is integral for
every basis element. But the row $(S-R)/4$
has squared length one and is perpendicular
to the signed dimension row, whose entries
are all nonzero. This final contradiction
proves the theorem.
\end{proof}

\rankchapter{quarticlongrational}{Completion of the quartic case}{%
Comparing the coefficient of the unit in a cube in the two
orders completes the quartic argument in
Theorem~\ref{thm:quarticlongcube}. In degree eight we study a
fourth rotation at conductor sixty and bound the dyadic valuation
in the multiquadratic field of conductor one hundred twenty.}
\section{Rational ordinary lengths beside the long pair}
\label{sec:quarticlongrational}

\begin{proposition}\label{prop:quarticlongrational}
In the setting of Corollary~\ref{cor:quarticlongordinary},
the ordinary supplementary lengths are among
\[
\begin{array}{c|c}
  \text{lengths}&\text{positions of Theorem~\ref{thm:quarticlongordinary}}\\\hline
  8,8,8,h\quad(h\ge16)&7,10,13,17,40,69,72\\
  8,8,16,16&7,10 .
\end{array}
\]
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:quarticlongend} the four
lengths are rational and none is four.
They are multiples of four by common reduction,
so all four are at least eight.
Use Proposition~\ref{prop:quarticlongeights}
and exclude $8,8,8,12$ by the square test at three.
Use the intervals
\[
           8,\qquad12,\qquad16,\qquad *=[20,\infty)
\]
and combine the possibilities for a fourth length after
three eights. The sum of the four reciprocals is
$1-s>.24$.
In \rankfile{checks/quarticlongrational.py}{\nolinkurl{checks/quarticlongrational.py}}
with \rankfile{checks/quarticlongrational.json}{\nolinkurl{checks/quarticlongrational.json}}
apply the tests of Section~\ref{sec:quarticlongordinary}
with \eqref{eq:qfourcross} on the explicit eights
and sixteens and the sum of the remaining positions,
using $W\preceq I$. As usual, projection on the sum at
a repeated length gives the sum of the individual
squared contributions. The $339$ \rankfile{checks/quarticlongrational.json}{certificates} leave
the following alternatives.
\[
\begin{array}{c|l}
 8,8,8,h&7,10,13,17,37,40,69,72\\
 8,8,12,12&7,10,13,17,37,69,72\\
 8,8,12,16\text{ or }8,8,12,*&7,10,17,37,69\\
 8,8,16,16\text{ or }8,8,16,*&7,10\\
 8,12,12,12&7,10,37\\
 8,8,*,*\text{ or }8,12,12,h\ (h\ge16)&10\\
 8,12,16,h\ (h\ge16)\text{ or }12,12,12,h\ (h=12,16)&10
\end{array}
\]

\paragraph{Twelves.}
With at least one ordinary eight, there is an integral
ordinary row of squared norm eight or four reducing to
the common residue. Indeed the only possible quadratic
pair at eight has field $\Q(\sqrt{\pm2})$, by the
imaginary-part argument of
Theorem~\ref{thm:quarticordinaryfour}. Take its
mean if necessary. Without an eight, position $10$
gives such a signed row.

This already excludes position $37$. On the signed
side two rational twelves are impossible at three,
since neither $K$ nor $\Q(\sqrt2)$ has a totally
ramified completion there. In a quadratic orbit
the square test leaves $\Q(\mathrm i)$ or
$\Q(\sqrt{\pm2})$, as in
Proposition~\ref{prop:quarticlongeights}. In the
first case an imaginary part on a single dual pair
cannot have squared norm six. In the second case
the mean row has squared norm six, impossible modulo
four.

For ordinary twelves apply the same local argument as
in Theorem~\ref{thm:quarticordinarythree}, using the
row of squared norm divisible by four in the comparison
modulo four. A rational twelve needs one totally ramified
partner at three. Two rational twelves cannot pair.
A quadratic orbit at twelve has rows $a\pm b\sqrt d$
with $|d|=3$, and is maximal at three. It too needs
exactly one totally ramified partner by
Proposition~\ref{li:conductor}. This cannot be a rational
twelve by the argument with $(\chi-a)/3$ and $b$
in Theorem~\ref{thm:quarticordinarythree}. It cannot be a second such orbit
since $4/12$ is not integral at three.
In $8,12,12,h$ with $h>12$ the square test for
this orbit gives $h=24n^2$, so that even
$2/12+1/h$ is not integral at three.

There is no cyclic cubic orbit of twelves, since it
would have conductor nine and discriminant $81$.
A quartic orbit could occur only at position $10$,
where all characters are real. A cyclic quartic
unramified outside two and three has conductor
divisible by sixteen and discriminant divisible
by $2^{11}$, impossible. The only real biquadratic
choice has conductors $8,12,24$, hence discriminant
of valuation eight at two. Thus its projected trace
determinant has nonnegative valuation, forcing the
factor to split off as in
Theorem~\ref{thm:quarticlong60}, contrary to common
reduction.

This leaves a single twelve and a rational partner
$h\ge20$. In $8,8,12,h$ or $8,12,16,h$ the square
test gives $h=12n^2$ or $24n^2$. In the first case
$1/12+1/h$ is not integral at three. In the second
$n=1$ is impossible. Indeed the two rows at twelve
and $24$ agree modulo two and modulo three, so their
difference divided by six is an integral vector of
squared norm one perpendicular to the Perron row.
Thus $h\ge96$.

\paragraph{The last length.}
For the five remaining choices with a twelve use
the extra projection on the sum at $12,h$ in
\eqref{eq:qfourcross}. This sum is fixed at three
by the local pairing. For $8,8,16,h$ with $h>16$
the square test gives $h=4n^2$ or $8n^2$, hence
$h\ge32$. At position $10$, here and for $8,8,*,*$,
use $(\beta_8,\beta_{16})=(1,1)$ or $(1,3)$.
Indeed the two positive integers have the same parity
and contribute less than $3/8$ in total to $1-s$.
The ten final \rankfile{checks/quarticlongrational.json}{certificates} give the assertion.
\end{proof}
\section{Two ordinary sixteens}
\label{sec:quarticlongsixteen}

\begin{proposition}\label{prop:quarticlongsixteen}
On the second line of
Proposition~\ref{prop:quarticlongrational} one
has position $7$, with conjugate signed eights
over $\Q(\sqrt{\pm2})$. The long signed pair has
primitive norm one. Moreover
\[
                 v_2(D)=v_2(E)=5,\qquad v_2(F)=4 .
\]
\end{proposition}
\begin{proof}
We have $s=5/8$. Lemma~\ref{lem:quarticlongunits}
gives $a=5$ on the ordinary side, since
$a-3\ge2$ and strict inequality would require
$a\le5$. In the half-integral case the unit
coefficient of $(U_\sigma-1)^2$ would have
valuation $-1$ by \eqref{eq:longunita} and
Remark~\ref{rem:quarticlongsquare}, since
$\sigma$ fixes all four ordinary lengths.
This calculation needs no assumption on duality,
as all evaluations of the unit are real.

At position $7$ the short weight is $1/4$.
Indeed the two positive evaluations have even
integral sum less than three. This uses the trace
in the conjugate case, where the field can only
be $\Q(\sqrt{\pm2})$ as in
Proposition~\ref{prop:quarticlongeights}.
Both evaluations are one by total positivity.
At position $10$ the weight pairs are $(1,1)$
and $(1,3)$ as in
Section~\ref{sec:quarticlongrational}. Hence
$\alpha=E/D$ reduces to one in either case.

\paragraph{Position $10$.}
The long primitive norm is one by the signed
square test. For $F=m_FW$ the weight at the
long pair is
\[
   w_F=3/8-\beta_R/8-\beta_S/16
                         =\Tr_{\Q(\sqrt2)}(\beta_F/W)/m_F .
\]
Its valuation is $-4$, and the numerator on
the right has valuation one, since $W$ is a
unit and $\beta_F$ reduces to one. Thus
$v_2(F)=5$ and $R(L_F)$ is odd.

Apply the grid of Proposition~\ref{prop:quarticlonggrid}.
The signed characters are real, and the two
ordinary eights again give the row needed in
Lemma~\ref{lem:quarticlonglift}. Both $E/8$
and $E/16$ reduce to zero. Use the same
congruences with the additional restriction
$4-x_0-a\equiv2\bmod4$ on the first diagonal,
where $a$ is its numerator.
The program \rankfile{checks/quarticlongsixteen.py}{\nolinkurl{checks/quarticlongsixteen.py}}
checks \rankfile{checks/quarticlongsixteen.json}{\nolinkurl{checks/quarticlongsixteen.json}}.
Use the tests on $8,8,16,16$ as in
Proposition~\ref{prop:quarticlongrational}.
The three tests exclude $73,44,249$ possibilities,
respectively. Both weight pairs fail at each of the
nine remaining squares, giving eighteen exclusions.

\paragraph{Position $7$.}
Now $w_F=1/8$. For rational signed eights
the long primitive norm is two. Thus $m_F w_F$
is even, by taking the trace after division
by the primitive factor. Hence $v_2(m_F)\ge4$.
But $v_2(V_F o_F)=3-v_2(m_F)<0$, while
\eqref{eq:longunitc} gives an integral dimension
contribution to the signed squared norm in
Remark~\ref{rem:quarticlongsquare}. This is
impossible. For conjugate eights the long
primitive norm is one and the same trace
calculation as at position $10$ gives $v_2(F)=4$.
\end{proof}
\section{Three ordinary eights}
\label{sec:quarticlongtriple}

Use the first line of
Proposition~\ref{prop:quarticlongrational}.
Denote the short signed characters by $R,S$ with
lengths $r,r'$ and the long ones by $F,F'$, using
the same letters for their lengths. Write
$F=m_F W$, $N(W)=1$ or $2$. Write $L_i$ for
the forgotten induction classes and use
$\chi_i$ for the ordinary characters, with
$\xi$ the last of length $h$.

\begin{proposition}\label{prop:quarticlongtriple}
Only position $7$ is possible. The entries
\[
 x_i=\chi_i(L_R),\qquad y_i=\chi_i(L_S),\qquad
 z_i=\chi_i(L_F)=\chi_i(L_{F'})
\]
are rational integers.
\end{proposition}
\begin{proof}
The ordinary square test gives either
three rational eights and $h=8n^2$, or
$\chi,\psi_\pm=a\pm b\sqrt{\pm2}$ and $h=4n^2$.
The $\psi$ pair has $\|a\|^2=4$, $\|b\|^2=2$.
Use the argument for $\chi(V_0)$ at the end of
Proposition~\ref{prop:quarticordinaryfields}.
The values at eight are rational integers, also
for a nonreal pair by reality of the ordinary
Perron values. If these integers are even, the
eights alone contribute at least $3/4$ to the
sum bounded there by $3/4$. A three is again
impossible by that same inequality. Thus
\[
        \chi_i(V_0)=1\quad(h_i=8),
         \qquad v_2(E)=v_2(D).
\]
All $\beta$ reduce to one.

\paragraph{Short weights.}
Use \rankfile{checks/quarticlongtriple.py}{\nolinkurl{checks/quarticlongtriple.py}}
with \rankfile{checks/quarticlongtriple.json}{\nolinkurl{checks/quarticlongtriple.json}},
starting with the tests for the lengths in
Section~\ref{sec:quarticlongrational}.
At position $13$ they give $h<64$ and at
$40,72$ they give $h=16$, by excluding $h\ge32$.
Put $w=\beta_R/r+\beta_S/r'$, so that
$0<w<3/8+1/h\le7/16$. At $7,72$ this gives
$w=1/4$. Indeed at a repeated eight the sum of
the two $\beta$ is even, by the common residue
on rational rows or by the trace. At $U_m$,
$mw$ is even by the formula for $U_m$.

At $40$ the entries against the ordinary
supplement are dyadic rationals, by Galois
action at the two short rational characters.
Thus both odd $\beta_R,\beta_S$ are multiples
of three, since $1-4\beta_R/r$ and
$1-4\beta_S/r'$ are dyadic. Both must be three.
Test these weights, and $12w=2,4$ at $69$.
At $10,13,17$ test the positive odd integers
$\beta_R,\beta_S$ with $w<7/16$.
The eight \rankfile{checks/quarticlongtriple.json}{certificates} leave, apart from $7,72$,
\[
  \begin{array}{c|c|c}
   \text{position}&\beta_R&\beta_S\\\hline
        10&1&1,3\\
        13,17&1&1,3,5,7 .
  \end{array}
\]

\paragraph{A column on the ordinary pair.}
To prove integrality we need only consider
$\psi_\pm$ against a conjugate signed pair.
The entries are algebraic integers and, by
Galois action, lie in the intersection of the two
character fields. In particular at $F$ the only
possibility to exclude is
$\psi_\pm(L_F)=z\pm c\sqrt2$, $c\ne0$.

Use the mode at eight in
Section~\ref{sec:quarticlongcuts}. Include in
the source all signed pairs with character field
$\Q(\sqrt2)$, also at a repeated short length,
and retain as a second ordinary column $l'$ the
normalized difference at $\psi_\pm$.
For the analogue of \eqref{eq:qescapematrix} use
\[
  I-4(ll^t+l'l'^t)
      \ \succeq\ \pm\sqrt{8}(A\pm V)/2 .
\]
This is the same projection with a second
orthogonal ordinary minus vector of the same mode.
The dimension coordinate of $l'$ vanishes since
the two ordinary lengths coincide. Its coordinate
at $F,F'$ is $c\sqrt2/4$, by taking both normalized
differences in the folded matrix. The only other
possible coordinate at a short pair has the same
form. Hence $|c|=1$ by $\|l'\|^2\le1/4$.

If both coordinates are nonzero, the left side
kills $l'$ and therefore $A l'=0$. This is impossible
in its first coordinate. Indeed in the notation of
\eqref{eq:quarticlongcuts}, the long coordinate
of $U$ has modulus
$\sqrt2(3/4-t-2/F)>.42$, whereas the short one
is zero or of modulus $1/4$.
Otherwise $4l'l'^t$ is just $1/2$ on the long
coordinate. In taking the Schur complement as
in \eqref{eq:qescapejoint}, use $I-4l'l'^t$ in
place of the identity. This doubles the long
term in each scalar product of $U\pm Y,P$
in the second line of \eqref{eq:quarticlongcuts}.
We may omit the short term on a repeated length
by positivity. Five \rankfile{checks/quarticlongtriple.json}{certificates} exclude these
possibilities.

At a short pair write $R,S=A'\pm b'\sqrt{\pm2}$
as rows, and $C=(F+F')/2$ as a row.
Suppose $\psi_\pm(L_R)=x\pm c\sqrt{\pm2}$.
The normalized difference of the two raw
induction labels at $R,S$ has after $S$-transformation
four coordinates of modulus $|c|/8$ at
$\psi_\pm$ and their sign translates. Thus
$|c|\le1$ by Lemma~\ref{li:projection}.
At the rational eight $\chi$, put
$x_\chi=\chi(L_R)=\chi(L_S)$.
By the row sums $x+z_\psi=x_\chi+z_\chi=2$.
Use reciprocity in the signed order for the
difference $L_\chi-L_{\psi_+}$. Its signed
dimension part vanishes and the expansion is
\[
             (x_\chi-x)(A'-C)/4\ \pm\ c b'/2 .
\]
Here $A'$ and $C$ agree modulo two, as do
$x_\chi$ and $x$ by common reduction.
Since $b'$ is primitive, $c$ is even, so zero.
Indeed the squared norm of $b'$ is two at
a repeated eight, and four at $U_8$. In the latter
case a nonprimitive $b'$ could only be supported
on one position, impossible by orthogonality to
the nonvanishing signed dimensions.
This proves the stated integrality.

\paragraph{The ordinary pair.}
Suppose the $\psi$ pair occurs. Put
$\ell=(\chi-a)/2$, $m=(\xi-a)/2$. These integral
vectors are independent modulo two by their
squared norms $3,1+n^2$ modulo four. By the
integrality just proved, the two forgotten classes
at $\psi_\pm$ coincide in the signed order.
In the ordinary order their difference is therefore
even. As in Theorem~\ref{thm:quarticordinaryend}
the ordinary square at this pair is constant,
since its nonconstant integer coefficient must
be even and of modulus at most one. Thus the
first three rows of $\chi_i(L_j)$ are
\[
       (C_0,U,U,X),\quad(U,V,V,Y),\quad(U,V,V,Y).
\]
Use the expansion
\[
 T=L_\chi-L_{\psi_+}=(C_0-U)\ell/4+(X-Y)m/4
\]
in the ordinary order. Thus $4\mid C_0-U,X-Y$.
Also $4\mid X$. Indeed take $c=1$ for even $n$
and $c=2$ for odd $n$, so $k=c(5h-8)/8$ is odd.
The ordinary class
$c\,\xi(V_0)\sum_g U_g-kL_\xi$ has Perron value
zero. After subtraction of its unit entry times
$a$, its expansion in $\ell,m$ has coefficient
$(4c\,\xi(V_0)-kX)/4$ at $\ell$.

Now $C_0+2U+X=4$ gives $4\mid U$. By
\eqref{eq:qordinaryrows},
$(C_0-2)^2+2U^2+X^2\le32$, giving $U=0$
and $X=0,4$. Similarly $2V+Y=4$ and
$(V-2)^2+V^2+Y^2\le32$ give $Y=0,4$.
For $Y=4$ the last diagonal entry divided by $h$
is $1-4\xi(V_0)/h-(X+2Y)/8<0$, impossible in
\eqref{eq:qordinaryrows} as $2Y^2/64=1/2$.
Consequently
\begin{equation}\label{eq:quarticlongtriple}
       T=\ell\quad(X=0),\qquad T=m\quad(X=4).
\end{equation}

At $72$ this gives odd squared norm since $h=16$.
But in the signed expansion above $\|A'\|^2=8$
and $8\mid\|C\|^2$. Indeed $N(W)=2$ by the
square test and $\Tr(\beta_F/F)=3/16$ implies
$32\mid m_F$ since $\Tr(\beta_F/W)$ is even.
This gives even squared norm, a contradiction.

\paragraph{Three different short lists.}
We exclude $10,13,17$. The first three ordinary
labels and the signed label $R$ give forgotten
classes with the same ordinary Perron value $D/8$
and the same signed dimension $E/8$. Extend our
notation by $x_R=R(L_R)$, $y_R=R(L_S)$,
$z_R=R(L_F)=R(L_{F'})$. At all four labels
we have
\[
    x_i+y_i+2z_i=4,\qquad
                 4+x_i^2+y_i^2+2z_i^2\le64
\]
by the folded row sum and norm. Each of the three
entries has constant parity, by common reduction
on $L_R,L_S,L_F$. Thus $x_i,y_i$ are even,
since they reduce to $E/8,E/r'$ with
$v_2(r')\ne3$. Also $16\mid r'y_i$ by
reciprocity and reduction on $L_i$ at $E/8$.

We have $16\mid\Tr F$. To see this, write
\[
   w_F=\Tr(\beta_F/F)=1/4+1/h-\beta_S/r',
                  \qquad M=v_2(m_F).
\]
Then $M\ge1-v_2(w_F)$ by the primitive factors,
with equality at $N(W)=1$ since $\beta_F$
reduces to one. The norm $N(W)$ is two at $13$
and one at $10,17$ by the signed square test.
At $17$ we have $v_2(w_F)=-v_2(h)\le-2$.
At $10$ the same upper bound follows at once
except possibly if $16\Vert h$. In this case
$h/16$ is an odd square and $\beta_S=1,3$, giving
$v_2(w_F)=-2,-3$ respectively.
At $13$ we have $8\mid h$ since
\[
          y_\xi/h=1-4\beta_S/r'-\sum_{i=1}^3 y_i/8
\]
has denominator eight. Thus $h=16,32$, giving
$v_2(w_F)\le-2$ here too.

For differences between the four labels the squared
norm in the signed order is
\[
            \frac{8(\Delta x)^2+r'(\Delta y)^2+
                            \Tr(F)(\Delta z)^2}{64}.
\]
The last two terms are integral, using $4\mid y_i$
when $r'=36$. Thus $x_i$ and also $y_i$ agree
modulo four. At $13$ the $z_i$ agree modulo four
as well. Indeed for $\sigma$ moving $\sqrt2$,
the pairing of the difference with $U_\sigma$
is zero in the ordinary order since all lengths
are rational on the supplement and the difference
has unit entry zero. In the signed order it is
$\Delta z(C(U_\sigma)-1)/4$, so use
\eqref{eq:longeightratio} and common reduction.

\paragraph{The finite test.}
Order the first three triples $(x_i,y_i,z_i)$
lexicographically, allowing repetitions. Take in
Lemma~\ref{lem:quarticlongcuts} the three columns
\[
                     u_i=(2,x_i,y_i,2z_i)^t/8
\]
and the remaining column $m_0-2c-\sum_i u_i$,
where $m_0=D_0 e$ in the notation there.
On the three eights and the sum of the remaining
five positions use also
\[
    D_0+2A_0+V_0\succeq
       4\left(\sum_i u_iu_i^t+
       (m_0-\sum_i u_i)(m_0-\sum_i u_i)^t/5\right)
\]
by Lemma~\ref{lem:quarticlongresidue}.
As preliminary tests require $r'y_\xi/h$
and $8x_\xi/h$ to be even, since the two
short entries of $L_\xi$ reduce to $E/h$,
which has positive valuation by the row sum
against the four ordinary supplementary labels.
Indeed on an ordinary eight the first three entries
$\chi_i(L_j)$ are even by reduction at $E/8$,
and their sum with $\chi_i(L_\xi)$ is four.
Also require
$L_{SS}\le1-2b_S^2/(1-Q)$, using the lower bound
for $Q$, and likewise for $R$. These follow from
$D_0+V_0\succeq2L$, $D_0-V_0\succeq0$.

When needed take the fourth triple at $R$ and fix
$(A_0)_{RR},(A_0)_{RS}$ to $x_R/8,y_R/8$.
Finally use $(A_0)_{SS}=d/r'$ with $d$ even,
$|d|\le r'$ and
\[
           r'-4-r'y_R/8-d\equiv 2z_R\pmod4 ,
\]
by the row sum and reduction on $L_F$.
The $375+29+27$ \rankfile{checks/quarticlongtriple.json}{certificates} give $z_i=1$
on the three ordinary eights, with all three triples
identical at $10$.

\paragraph{The last column.}
By the row sums at the long pair,
\[
            z_\xi=h(1/8+2\beta_S/r')-2
\]
is odd by common reduction. At $10$ this requires
$h=4n^2$ with $n$ odd. Then $T$ of
\eqref{eq:quarticlongtriple} has squared norm
three or $1+n^2$, not divisible by four, whereas
its signed expansion vanishes. At $13$ we get
$h=16$, so the same $T$ has odd squared norm.
Its signed norm is even by $4\mid\Delta x,\Delta y$
and $\Delta z=0$, again impossible.
At $17$ the displayed equation requires
$v_2(h)=3$ and $3\mid h$, hence $h\ge72$.
Use this bound in the same test on the first
three triples with $z_i=1$ and, if necessary,
on the two entries at $R$. The $9+7$
\rankfile{checks/quarticlongtriple.json}{certificates} exclude these cases.
\end{proof}
\section{Two signed eights beside three ordinary eights}
\label{sec:quarticlongshort}

Use the notation of Proposition~\ref{prop:quarticlongtriple},
with $r=r'=8$. Put $\pi=\sqrt2$.
In either order a nonreal pair has field
$\Q(\sqrt{-2})$ by the argument at the beginning of
Proposition~\ref{prop:quarticlongeights}. Thus
if there is a nonreal pair, both orders have one.
At the signed eights $\beta_R=\beta_S=1$ by
total positivity, since their sum is two.

\begin{proposition}\label{prop:quarticlongshort}
Both the ordinary and signed eights contain a
quadratic pair. Write the ordinary characters
$\chi,\psi_\pm=a\pm b\sqrt{\pm2},\xi$ as in
Section~\ref{sec:quarticlongtriple}, and write
$A'=(R+S)/2$, $C=(F+F')/2$ as rows. Then
\[
 (x_i)=(y_i)=(0,2,2,0),\qquad
 (z_i)=(2,0,0,h/2-2)
\]
in this order. The two expansions of
$T=L_\chi-L_{\psi_+}$ are
\[
 \begin{array}{c|cc}
    &\text{ordinary}&\text{signed}\\\hline
  n\text{ odd}&(\chi-a)/2&(C-A')/2\\
  n\text{ even}&(\xi-a)/2&(C-A')/2 .
 \end{array}
\]
\end{proposition}
\begin{proof}
Use the short signed sum $G$ and put
\[
      N_i=2(x_i+y_i)/h_i,\qquad \sum_i N_i=2 .
\]
In particular $N_i=(x_i+y_i)/4$ at eight.
As in the second moment calculation of
Section~\ref{sec:quarticlongeights},
\begin{equation}\label{eq:longshortenergy}
     \sum_i N_i^2<4 .
\end{equation}
Indeed the contribution $L_{GG}$ is
$1/4+\sum N_i^2/4$. The two half-integral
diagonal entries $a_0,v_0$ there satisfy
$2+v_0\ge2L_{GG}$ and $v_0\le1/2$ since
$(1-Q)(2-v_0)\ge1$, $Q>0$. If $L_{GG}\ge5/4$
then $v_0=1/2$ and
$2+a_0+v_0\ge3L_{GG}$, $2+v_0\ge2a_0$ give
$a_0=5/4$, impossible. In particular the $N_i$
cannot all be integers of the same parity.

\paragraph{Signed rational characters.}
Suppose that $R,S$ are rational. Here $N(W)=2$
by the square test. Include again $R,S$ with the
three ordinary eights as in the preceding section,
so that $x_i+y_i+2z_i=4$. All five $z_i$
agree modulo four. Indeed the signed expansion
of any difference of the five forgotten classes
is
\[
         (\Delta x\,R+\Delta y\,S+2\Delta z\, C)/8 .
\]
As in the argument at position $13$, pair with
$U_\sigma$ for $\sigma$ changing $\pi$ and use
\eqref{eq:longeightratio}.

Compare $L_R$ with $L_S$. The two $C$ coefficients
agree modulo an integer, so
$(x_R-y_R)(R-S)/8$ is integral by symmetry.
The integral row $(R-S)/2$ has squared norm four
and is primitive, since a single nonzero coordinate
would contradict orthogonality to the signed
dimension row. Thus $4\mid x_R-y_R$.
If $v_2(E)>3$, then $x_R,y_R$ are even, hence
so is $z_R$. At $v_2(E)=3$ the same follows from
the half-integral valuation of $F$, by reduction
at $E/F$. Thus on the three ordinary eights the
$N_i=1-z_i/2$ are integers of the same parity.
Their sum with the fourth is two, a contradiction
to \eqref{eq:longshortenergy}.

\paragraph{The long row.}
The two signed eights now form a pair
$R,S=A'\pm b'\sqrt{\pm2}$.
Here $N(W)=1$ by the square test. Put
$W=u+v\pi$, with $u$ odd and $v$ even.
For $\beta_F=c+d\pi$ we have $c$ odd and
\begin{equation}\label{eq:longshortweight}
  \frac{2(cu-2dv)}{m_F}=\frac18+\frac1h,\qquad
 M:=v_2(m_F)=1-v_2(1/8+1/h).
\end{equation}
Thus $\|C\|^2=m_Fu/2$, $\|A'\|^2=4$.
On the eights $N_i=x_i/2$, $x_i=y_i$ and $z_i=2-x_i$.
The $x_i$ have constant parity. If they are even,
they cannot all agree modulo four by
\eqref{eq:longshortenergy}.

\paragraph{Three rational ordinary rows.}
Suppose the three ordinary rows of length eight are
rational. Then $h=8n^2$. Over $\Z_2$ the saturation
of their span consists of half-integral combinations
with integral coefficient sum, by the same argument
as \eqref{eq:qordinaryhalf}. In detail, if the odd
support has size four, use the three distinct extra
entries, and if its size is eight, all four relative
sign pairs occur twice by orthogonality.

For the saturation of all four rows, write the first
three coefficients as $d_i/8$. The $d_i$ are integral
of equal parity by pairing with half-differences, and
the unit entry gives the fourth coefficient
$d_4/8$ with that same parity. If all are odd the
squared norm is not integral since $3+n^2$ cannot
vanish modulo eight. Hence the coefficients are
$m_i/4$. If $m_4$ is even, subtract
$m_4(\xi-\chi_1)/4$ and use the three-row result
to see that all $m_i$ are even. For even $n$,
$m_4$ must be even since otherwise
$\sum_{i=1}^3 m_i^2+n^2m_4^2$ is odd by the unit
entry, giving nonintegral squared norm.

We also have $v_2(D)>3$. Only odd $n$ needs to
be considered since $h\mid E$ and the valuations
of $E,D$ agree. At $v_2(D)=3$ the kernel determinant
has valuation at least four. Indeed the first
three rows give index four and adjoining $\xi$
increases the index by a factor at most four.
By \cite[Lemma~2.5]{R7}, since $v_2(\disc K)=6$,
the dyadic projected order has index at most two.
Thus it is all of
$\{u+\pi v:u,v\in\mathcal O_5,\ u\bmod2\in\mathbb F_2\}$
by common reduction. Pick $X$ with projection
$\pi\phi$, where $\phi=(1+\sqrt5)/2$.
All supplementary evaluations of $X$ are even.
They contribute integrally to $\tau(X^2-2X)$
since $8\mid z(z-2)$ for even $z$.
But
\[
      \Tr_K((2\phi^2-2\pi\phi)/D)
\]
has valuation $-1$, since $8/D$ has residue one
by Lemma~\ref{lem:quarticlongunits}, and
$\Tr_5(\phi^2)$ is odd. This is impossible.

Choose two ordinary eights with $x_i-x_j=2k$
for $k$ odd. The difference of their forgotten
classes has expansions
\begin{equation}\label{eq:longshorttwo}
      T_0=\sum_{i=1}^4 m_i\chi_i/4,\quad\sum m_i=0,
                  \qquad T_0=k(A'-C)/2 ,
\end{equation}
respectively, writing $\chi_4=\xi$.
If $n$ is even, the ordinary squared norm is even
while the signed one is odd by
\eqref{eq:longshortweight}. Now assume $n$ odd,
so $M=3$. The signed squared norm is even.
If precisely two of the $m_i$ are odd, the ordinary
squared norm is odd, which is impossible.

If all four are odd, use the form
$\tau(T_0XY)$ modulo two on the kernel of the
common residue $\rho$. Put
$u_i=(\chi_i-\chi_1)/2$ on this kernel.
Since $\sum m_i=0$, \eqref{eq:longshorttwo}
gives $\sum u_i=0$ modulo two.
Thus the ordinary form is
\[
          \sum_i u_i\otimes u_i
                  =u_2\otimes u_3+u_3\otimes u_2 .
\]
It is alternating and nonzero by the three-row
saturation, since $u_2,u_3$ vanish on the unit
and hence independence persists on the kernel.
In the signed order, writing $F,F'=C\pm B\pi$
as rows, the same form is
$b'\otimes b'+B\otimes B$. If alternating,
it vanishes, a contradiction.

Suppose then that all four $m_i$ are even.
We first check that $\xi(V_0)\equiv1\bmod4$.
For any vector $\sum_i n_i\chi_i/4$ in the
saturation with $n_4$ odd, this follows by
comparing its pairings with the unit and with
$V_0$. Such a vector exists. Otherwise every
$L_R-L_j$ at the three eights, having zero
ordinary Perron value, has half-integral
coefficients, so
$\chi_i(L_j)\equiv x_i\bmod4$ for $i,j\le3$.
By symmetry this would make all $x_i$ agree
modulo four.

The ordinary squared norm in \eqref{eq:longshorttwo}
is now divisible by four since $\sum m_i/2=0$
and $n$ is odd. The pairing $\tau(T_0V_0)$
is even as well. But in the signed order
\[
    \|T_0\|^2=k^2(1+m_Fu/8),\qquad
                       2\tau(T_0V_0)=k(1-c).
\]
By \eqref{eq:longshortweight},
$cu\equiv m_F/8\bmod4$ since $1+1/n^2$
is two modulo eight. Thus these two displayed
quantities add to two modulo four. This contradicts
the common reduction of the expansions.

\paragraph{The two quadratic pairs.}
There is thus an ordinary pair $\psi_\pm$. Recall
the entries of the first three ordinary rows from
the proof of \eqref{eq:quarticlongtriple}. We have
$\chi(L_{\psi_+})=0$, so comparison at $E/8$
gives even $x_i$. Moreover $4\mid x_\chi$.
Indeed $L_R-L_{\psi_+}$ has ordinary Perron
value zero, and after removal of its unit entry
times $a$ its expansion in $\ell,m$ has
coefficient $x_\chi/4$ on $\ell$.
Thus $N_\chi$ is even. The equal $N_{\psi_\pm}$
are odd by \eqref{eq:longshortenergy}. The sum
two and the same bound on the squares give
$N_\chi=N_\xi=0$, $N_{\psi_\pm}=1$.
The row sums now give the displayed $z_i$.
The signed expansion of $T$ follows by reciprocity.
Its squared norm is $1+m_Fu/8$. Here $M=4$
for odd $n$, and $M=3+2v_2(n)$ for even $n$,
by \eqref{eq:longshortweight}. Comparison of
the squared norms modulo four in
\eqref{eq:quarticlongtriple} gives exactly the
two lines of the statement.
\end{proof}
\section{Precision eight in the multiquadratic case}
\label{sec:octmultinext}

\begin{proposition}\label{prop:octmultinext}
In Proposition~\ref{prop:octmultiunits}, $e\ge4$.
In particular $v_2(D)>5$.
\end{proposition}

Take $e=3$ and $q=8$, with $j=0$ or $2$. Keep the
notation of Section~\ref{sec:octmultibase}. The
verification is in
\rankfile{checks/octmultinext.cc}{\nolinkurl{checks/octmultinext.cc}}
with
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}.
Compile with C++17 and assertions enabled, running
in the directory of the \rankfile{checks/octmultinext.txt}{data file}. The tests below reduce the problem to
four cases, each of which leads to a contradiction.

\subsection{Two rows and the masses}

Use the spans at eight in Section~\ref{sec:octmultiunits}.
Generate the order from $\pi^h\mathcal O$ and $U_g$
and enlarge by index two as in
Section~\ref{sec:octmultibase}, keeping scalar residue
and $T(\beta A_2 A_2)\subset q\Z_2$.
For an intermediate basis $a_i$, the possible
extensions by $\sum_i z_i a_i/2$ with binary $z_i$
first require the vanishing modulo two of
\[
       \sum_i z_i a_i,\qquad
       \sum_i z_i T(\beta a_i a_l)/q\quad\text{for each }l.
\]
The check updates these quantities in Gray code order.
Enumerate $C,B$ as before, matching the two
traces for $B(a)$ with those for $C(Qa)$ modulo two
on the basis and its translates, where
$Q(a)=\theta(a^2)$ and $\theta=5$ in $G$.

For the spectral tests of Section~\ref{sec:octmultibase}
use at five the mass $t-v$ on the list with
$(X,Y)=(0,\pm1)$, giving the rest of $1-t$ zero
contribution. Indeed only $E_2-E_1$ contributes there.
For the first test take lower bounds on
$x p_0+y y_0+t'z_0$ with the triples $(4x,4y,4t')$
of the array \rankfile{checks/octmultinext.cc\#L147}{\texttt{grid}}. Discard contradictions
to the vacuum bounds. In every remaining case
$z_0>.095+2^{-440}$. The mixed test uses
$(2x,2y,2h)$ in the array \rankfile{checks/octmultinext.cc\#L151}{\texttt{support}} for
each of $p_i,\pm y_i$, using also $p_i\ge1/196$
for $i\ne0$. This gives $E_*<3.9$, whereas
\eqref{eq:octmixed} at $.095$ gives $E_*>3.91$.
The pure test takes the rows in the \rankfile{checks/octmultinext.txt}{data file} as
$x,y,t',r_1,\ldots,r_7$ at scale $10^4$ and uses
the same endpoint and rounding rules as in
Section~\ref{sec:octmultibase}.

For the Gram test use $4096$ in place of $1024$
throughout the row span calculation. The containment
check then gives masses in $\frac1{64}\Z$.
Before assigning masses group by order and by the
absolute values of the two rows of parameters,
retaining the signs of $X_8,Y_8,r,v$. All the costs
are unchanged within a group, since the signs on
the other even modes can be absorbed into the
odd factors. Enumerate the masses by the triangular
Gram equations and repeat the spectral tests with
the masses fixed. During enumeration one can discard
a branch if a first-test lower bound exceeds $t'/7$
by more than $3\cdot10^{-8}$ even after minimizing
over the separate intervals for unassigned masses.
Restore the signs in each group before the higher
rotation tests. The counts are
\[
\begin{array}{c|rrrrrr}
 j&\text{orders}&\text{pairs}&\text{preliminary}&
 \text{groups}&\text{spectral}&\text{signed}\\ \hline
 0&1630&7306722&47374&4990&96978&401080\\
 2&696&427496&3136&454&730&3162
\end{array}
\]
Here the spectral column counts the surviving choices
of masses with their groups.

\subsection{Coefficients of the higher rotations}

Use \eqref{eq:80par} with $Q$ as above and the
vacuum row. To specify its encoding let $m=2^r$,
$r=1,\ldots,4$, temporarily using $r$ for the
rotation exponent. For each power $\zeta_m^l$
in the basis over the odd field, $0\le l<m/2$,
we have the same formula \eqref{eq:mbvac} for
the coefficient functional $f_l$.

Here is a justification in this field. Put $L=\Q(\zeta_8)$.
For each of the two cosets $h=0,4$ define on $L$
\[
   v\longmapsto
       \sum_{g=0}^3 (R_m)_{0,A_{g+h}}\,g(v),
\]
using inertia to act on $L$. This lands in
$\Q(\zeta_m)$ by the Galois calculation preceding
\eqref{eq:o48vac}. The coefficient functionals are
therefore rational trace functionals on $L$.
Extend them linearly in the odd radicals
$\sqrt{-3},\sqrt5$. Evaluating on $a,\tau(a)$,
respectively, and adding gives the row on $a$
since $\sqrt3=-\mathrm i\sqrt{-3}$ and $\tau=4$ in
$G$. This gives \eqref{eq:mbvac} locally at two.
The numerators $u_0,u_1$ have no odd denominators
by the trace pairing on $L$ and local integrality
away from two. They are even at two by
\eqref{eq:80par} on $q\mathcal O$, exactly as in
Section~\ref{sec:oct80}. For $m\le8$ also use
all translates of $A_2$. Indeed odd squares are
one modulo $m$, so diagonal covariance takes the
compressed rotations to the same operators with
translated input.

Encode the pair $u_0,u_1$ by the seven coordinates
of Section~\ref{sec:octmultibase}, appending
$a_0+a_1=q$ at $l=0$ and zero otherwise.
Thus the matrix \rankfile{checks/octmultinext.cc\#L346}{\texttt{D0}} applied to this tuple gives
the two numerators in the power basis multiplied by
eight. Denote the seven coordinates divided by $q$
by $K_l$. On an even mode write $\lambda$ for its
dyadic character and take $\omega=\mathrm i$ if
$3\mid d$ and $\omega=1$ otherwise.
At five use $\lambda=\omega=1$.
For $m\le8$ the compression is diagonal on the modes.
With $W_d$ the sign vector on induction of squared
norm eight, the formula corresponding to
\eqref{eq:80vac} is
\[
 \sum_l\zeta_m^{b l}(K_l)_d
   =\lambda(b)\frac{\sqrt{d_2}}{\omega}
      \frac{\langle W_d,R_{m/b} W_d\rangle}{8}
       \qquad (b\ \text{odd}).
\]
It follows by applying dyadic Galois covariance to
the row. Here and below $R$ in local formulas uses
only the dyadic matrices. Equivalently the right side
is a twist average on $S_2W_d$, with twist raised
to $m/b$ and multiplier
$\sqrt{d_2}\lambda(-1)\lambda(b)/\omega$.

Put $s_d=a_d+b_d$, $\delta_d=a_d-b_d$, and
$u=2t-v$ at five. For $m=4$ write $N,M$ for
$K_0,K_1$. The bounds are
\[
\begin{array}{c|l}
 d & \text{conditions}\\ \hline
 5 &2u-1\le N\le u,\quad |M|\le1-u\\
 12,60 & |N|\le2(1-s_d),\quad M=2\delta_d\\
 8,40,24,120 & N^2+M^2\le8(1-s_d)^2 .
\end{array}
\]
For $m=8$ take $U,V$ at indices $1,3$. Use
\[
\begin{array}{c|l}
 d & \text{conditions}\\ \hline
 5 & |U|+|V|\le1-u\\
 12,60 & |U|+|V|\le2(1-s_d)\\
 8,40 & U=2\delta_d+c,\quad V=-2\delta_d+c\\
 24,120 & U=2\delta_d+c,\quad V=2\delta_d-c
\end{array}
 \qquad |c|\le2(1-s_d)
\]
with separate $c$ in the last four modes.

Indeed the twist multipliers just obtained are $1$
at five, $2\mathrm i^b$ at $12,60$, and
$2(\zeta_8^b\mp\zeta_8^{3b})$ on the last two
pairs, with minus at $8,40$. At four the calculation
is that of Sections~\ref{sec:oct48} and
\ref{sec:oct80}. In particular in the last four modes
averaging over $b\equiv1\bmod4$ leaves only
$E_5-E_4$, giving the squared bound. At eight
average over $b$ modulo eight. Frequencies above
level six disappear, and on the others one can
use $1/b\equiv b\bmod8$. For the multipliers
$1,2\mathrm i^b$ only $E_6-E_5$ gives odd indices.
For the last two pairs, $E_3$ and $E_4-E_3$ give
the terms in $\delta_d$, and the remaining odd
indices come from $E_5-E_4$, with the two shifts
by $2$ or $-2$ giving the indicated signs of $c$.
Here the level through $E_j$ on upper invariants
is the mass at dyadic twists of order dividing
$2^j$ after applying $S_2$, as in \eqref{li:levels} when
$j\ge1$ and $2^j\ge d_2$. Indeed each element of the principal
congruence subgroup at level $2^j$ factors as
$L(z)D(b)U(v)$ with $z,v$ divisible by $2^j$
and $b\equiv1\bmod 2^j$. On the vector in
question the last two factors act trivially,
and the average over the subgroup is just the
average of the lower unipotents.

For the calculation clear \eqref{eq:80par} with
denominator $8qm$ in the coefficient system,
reduce the rows modulo $8qm$ and solve backwards
on the seven new coordinates in their intervals.
At four we allow independent minimum squares
of $N$ in the last four modes. After eight
all remaining cases have $s_d=1$ and $t=v=1$.
Thus $R_{16}=D_2(-1)$ on induction, and all
odd indices at sixteen have zero tuples. Use
\eqref{eq:80par} for these indices on the order
basis itself. The successive counts are
\[
 \begin{array}{c|rrr}
 j&4&8&16\\ \hline
 0&5873&3280&3254\\
 2&1024&922&914
 \end{array}
\]

\subsection{A linear test from the odd Weyl operator}

Let $O=S_*$ be the product of the odd Weyl operators,
and write $H_d=(O W_d)_0$. In the remaining cases
\[
 H_1=1,\qquad H_5=-\widehat y_5,\qquad
   2\widehat p_5=\widehat y_5\quad\text{if }r=-1/2 ,
\]
returning to the original notation for $r$.
Indeed $R_2 W_5=W_5$, the odd Frobenius has sign
$-1$, and at $r=-1/2$ the $S_2$ compression on the
occupied level acts by $-1/2$. At an even mode
set $\varepsilon=\eta_m(\theta)$ with $m$ the
binary label in Section~\ref{sec:octmultibase}.
If $|X_d|=a_d$ and $|Y_d|=b_d$, then
\begin{equation}\label{eq:mnodd}
 H_d=\frac{\sqrt{d_2}}{\omega}
       \left(\operatorname{sgn}(X_d)\widehat p_d+
          \tfrac12\varepsilon\operatorname{sgn}(Y_d)\widehat y_d\right).
\end{equation}
In fact split $W_d$ into its two levels.
By equality in the compressed norm bounds of
Lemma~\ref{li:shell}, the first component is taken
by the compression of $S_2$ to itself times
$\omega\operatorname{sgn}(X_d)/\sqrt{d_2}$,
and the second by that of $R_2$ to itself times
$2\omega\operatorname{sgn}(Y_d)/\sqrt{d_2}$.
The other component in each case contributes zero.
The operator $O$ preserves the levels and commutes
with these compressions. For the second rotation
use also the odd Bruhat formula, which supplies
$\varepsilon$. This proves \eqref{eq:mnodd},
with zero terms for absent components.
Even without equality impose $\widehat p_d=0$
when $a_d=0$ and $\widehat y_d=0$ when $b_d=0$.

The odd Weyl row on induction is determined by two
entries $o_0,o_1$, those at binary positions $0,2$.
The other entries are their translates by the odd
Galois group, since the induction permutations
have positive signs. Thus $o_i\in\Q(\sqrt{-3},\sqrt5)$
and they are integral at two. Write them on the
basis $1,\alpha,\phi,\alpha\phi$, where
$\alpha=(1+\sqrt{-3})/2$. Then $H_d$, divided
by the odd radical $1,\sqrt{-3},\sqrt5$ or
$\sqrt{-15}$ according to the two odd bits,
is the corresponding coordinate of
\[
 \begin{pmatrix}
 4&2&2&1\\0&2&0&1\\0&0&2&1\\0&0&0&1
 \end{pmatrix}(o_0+\eta_m(2)o_1)
\]
in column notation. In this formula $2$ in
$\eta_m(2)$ denotes the binary group element.

Put $Y=32y$ and let $J_d(z)$ denote four times
the coefficient of the radical of conductor $d$
in $z$. Thus $\widehat y_d=\sqrt{d_{\rm sf}} J_d(Y)/16$
where $d_{\rm sf}$ is the squarefree radicand,
and similarly for $\beta=32p$. The above tests
are linear in $o_0,o_1,Y,\beta$. Include
\[
 \begin{split}
 T(Y)=T(\beta)=8,\qquad &T(\beta z)\equiv0\pmod8,\\
 &T(Yz-\beta z^2)\equiv0\pmod{16}
 \end{split}
\]
on all the translated basis vectors as in
Section~\ref{sec:oct80}. Work modulo $4096$,
clearing the equations for $H_d$ by multiplying
by sixteen after division by the odd radical.
Project to $\beta$ modulo eight and require a
projective residue from Section~\ref{sec:octmultiunits},
using the full lists before grouping by spans.
The remaining cases are given below, with the six
masses in order $12,60,8,40,24,120$.
\[
\begin{array}{c|cc|rrrrrr|r}
 & j&r&\multicolumn{6}{c|}{2a_d}&\text{count}\\ \hline
 A&0&-1/2&1&2&2&2&1&1&12\\
 B&0&-1/4&2&0&1&2&2&1&32\\
 C&0&0&2&1&0&2&2&2&284\\
 D&2&0&2&2&0&2&2&2&52
\end{array}
\]

\subsection{Two direct exclusions}

In case $D$, the only possible nonconstant modes
of $y$ are $5,8$. Thus $h=1$ in the binary labeling
fixes $y$. The element $a=y/p$ is in $A$, and
$h(a)=a/U_h\in A$ as well. Put $n=a h(a)$.
This lies in $A\cap K^h$ and
\[
 n_i=\frac{y_i^2}{p_i p_{i+h}}
     =\frac{y_i^2/p_i+y_{i+h}^2/p_{i+h}}{p_i+p_{i+h}} .
\]
By Fourier inversion and $\widehat p_8=0$,
\[
 p_h\le p_0+\tfrac14
   \sum_{d=12,60,24,120}1/\sqrt d<.18,\qquad
 p_i+p_{i+h}\ge(1-1/\sqrt5-1/\sqrt{40})/4>.09.
\]
We have $E_*<1.8$ by \eqref{eq:octpure}.
Hence $n_0=(8-E_*)/p_h>34$, and the other
three conjugates in $K^h$ are at most $20$.
All are at most $90$. Thus $n$ generates $K^h$
and $\Delta=\disc\Z[n]\le90^{12}$. For $0\le l<4$,
\[
       \Tr_{K^h/\Q}(2yn^l)=\Tr_{K/\Q}(p a n^l)\in\Z.
\]
It follows that $2\Delta y$ is integral. Its norm
is nonzero since $\Tr_{K/\Q}y=1$, yet has absolute
value less than one by $|y_0|<2^{-510}$ and
$|y_i|\le\sqrt8$. This is impossible.

In case $B$, the absolute values of the six
$2X_d$ and $2Y_d$ are respectively
\[
      (1,0,1,0,0,1),\qquad (0,2,1,0,0,1).
\]
Let $c_g=(S_2)_{0,A_g}$ and $b_g=(R_2)_{0,A_g}$.
On positions $g=0,1,2,3$, these are the four
inertia conjugates of $u/32,v/32$, where the
row encoding gives, with $\zeta=\zeta_8$,
\[
        u=3\pm\mathrm i+\epsilon\zeta^k,\qquad
        v=8\pm4\mathrm i\pm2\zeta^l,\qquad
        k,l\in\{1,3\},\quad\epsilon=\pm1 .
\]
The vector $w$ supported with ones on these four
positions is fixed by $R_2$, since it is half
the sum of the constant and five modes.
Apply Lemma~\ref{lem:localrotation} at two with
the local ratio of $A_2$, where the subscript now
denotes the binary label $2$. On induction its
values are $c_{g+2}/c_g$, with addition in $G$.
The vacuum entry on $w$ must be integral at two.
But this entry is
\[
 \sum_{g=0}^3 b_g\,\frac{c_{g+2}}{c_g}
  =1-\tfrac12\frac{\Tr_{L/\Q}}4
        \left(\frac{(v/2)\epsilon\zeta^k}{u}\right).
\]
The normalized trace on the right is odd. In fact
$u^2\equiv\zeta^2\bmod2$, so the argument reduces
to $\zeta^{l+k-2}(1+\zeta^2+\zeta^k)$ modulo two.
The constant coefficient is one in the power
basis. This gives the contradiction.

\subsection{Primitive sixteenth roots}

In cases $A,C$ use the projections $P_k$ onto
dyadic twist $\zeta_{16}^k$ for odd $k$. Write
$c_Z=(S_2)_{Z,0}$ and $p_Z=S_{Z,0}>0$ on center
labels. Only the modes $24,120$ in case $A$ and
$8$ in case $C$ can meet these projections after
applying $S_2$. The same holds for $S$, since $O$
commutes with the projections.

For case $A$ put
\[
       v_k=\mathrm i\sqrt2\,P_k S_2 W_{24},\qquad
       w_k=\mathrm i\sqrt2\,P_k S_2 W_{120}.
\]
Both have squared norm one and are orthogonal.
For case $C$ put $v_k=\sqrt2\,P_k S_2 W_8$.
It has squared norm four when $k\equiv3,5\bmod8$
and vanishes otherwise. Here are details of
these assertions. The primitive mass is $b_d$,
and opposite positions $k,k+8$ have the same
mass by the diagonal at three. In case $A$ the
check gives $Y_{24}=Y_{120}=0$. On $E_4-E_3$
the second twist moment is therefore zero and
the fourth moment is zero by the vanishing of
the fourth compression on that level. Thus
the mass $1/2$ splits equally between all eight
positions. The two vectors have distinct odd
diagonal characters. In case $C$ the check gives
$Y_8=-1$, so the second twist moment is
$-1/\sqrt2$ on the unit vector. Its real part
forces just the indicated positions and its
imaginary part fixes their equal masses.

All the displayed vectors have rational entries
with denominators powers of two. Indeed the
dyadic Galois character of each $S_2 W_d$ is
$\lambda$, and the factors in the definitions
cancel it. They are integral away from two by
Theorem~\ref{thm:localintegral}. We claim that
$v_k\pm w_k$ are integral in case $A$, and
$v_k$ is integral in case $C$. Apply integrality
of $S_2 w(a)$ for all translated basis vectors
$a$ of $A_2$ and restrict to $P_k$. In case $A$
after removing the unit $\sqrt3/\mathrm i$
this gives entrywise
\[
       J_{24}(a)v_k+\sqrt5 J_{120}(a)w_k
                      \in 4\Z_2[\phi].
\] In particular the
two rows
$(J_{24}(a),-J_{120}(a))$, $(0,2J_{120}(a))$
give multiples of four. The check verifies that
their span contains $(4,\pm4)$. In case $C$ the
single row $J_8(a)$ gives a multiple of four
on $v_k$ and the span contains $4$.
For these containment tests it suffices to
work modulo $4096$, since the target rows
themselves span a lattice containing $8$ times
each coordinate row.

In case $A$ the integral vectors $v_k\pm w_k$
are orthogonal of squared norm two. Their
supports must be equal or disjoint. Disjoint
supports would give a label $Z$ with $v_k=-w_k$
nonzero there, and hence $c_Z=0$. This is impossible:
the supports lie in the geometric block of the
vacuum since all induction labels do, and
Lemma~\ref{lem:localentry} gives $c_Z\ne0$ there.
Thus $v_k,w_k$ are signed coordinate vectors on
different labels.

We need the global entries only on the support
of $v_k$. Since $S_{Z,A_g}=g(p_Z)$, their possible
radicals are determined by the modes meeting
$P_k S$. In case $A$ the odd diagonals preserve
the single label of $v_k$ up to the sign of its
character, which distinguishes $24$ from $120$.
Thus $p_Z$ there is rational times $\sqrt6$.
In case $C$ it is rational times $\sqrt2$.
In either case $1/p_Z^2$ is an algebraic integer,
being a formal codegree of the center. Consequently
$p_Z=\sqrt{d_{\rm sf}}/n_Z$ for a positive integer
$n_Z$ divisible by $d_{\rm sf}$, with $d=24,8$
respectively. Compare the dyadic valuation with
$c_Z$ by Lemma~\ref{lem:localentry}. This gives
\[
 \begin{array}{c|cc}
     &c_Z&p_Z\\ \hline
 A& (v_k)_Z/(8\mathrm i\sqrt2)
            &(v_k)_Z r_Z/(8\sqrt6)\\
 C& (v_k)_Z/(8\sqrt2)&(v_k)_Z r_Z/(8\sqrt2)
 \end{array}
\]
where $r_Z$ is the reciprocal of a signed odd
integer. Here $|(v_k)_Z|$ is $1$ in case $A$
and $1$ or $2$ in case $C$.

The odd Bruhat formula now yields, on these modes,
\begin{equation}\label{eq:mnprimitive}
  \widehat y_d=\varepsilon
     \sum_{k\ \mathrm{odd}\bmod16}\zeta_8^k
         \sum_{Z\in P_k} (S_2 W_d)_Z\,p_Z .
\end{equation}
Indeed on the induction positions remove the odd
twists, leaving $O D_*(2)$ on the odd factors.
Use $R_2=S_2 T_2^2 S_2$ on the dyadic factor.
Only the primitive positions are needed since
the lower levels through $E_3$ have zero second
compression on these modes. The inner sums at
$k,k+8$ are equal. Under the dyadic diagonal
at three the two factors transform by the same
signed permutation and character, using the
single radical of $p_Z$ on the support in question.
This calculation uses no assertion about the
support of $p_Z$ outside the geometric block.

In case $A$ write $r_k$ for $r_Z$ on the single
label. By \eqref{eq:mnprimitive} and reality,
\[
 \sqrt{24}\,\widehat y_{24}
   =\frac{\mathrm i\sqrt2}{4}
       \sum_{k=1,3,5,7}\zeta_8^k r_k
   =-\frac{r_1-r_5}{2}.
\]
This number is $-1$ or at least $-2/3$.
The latter would give
\[
 8y_0\ge1-1/\sqrt5-1/\sqrt{12}
               -2/(3\sqrt{24})-1/\sqrt{120}>.03.
\]
Thus $3 J_{24}(Y)=-4$. With this equation
every case fails the linear test above.

In case $C$ put
$t_k=\sum_Z(v_k)_Z^2 r_Z/4$ at the four nonzero
positions, summing over the support. Reality in
\eqref{eq:mnprimitive} gives $t_3=t_5=t'$ and
$\widehat y_8=-t'/\sqrt2$. We have $t'=1$ or
$t'\le5/6$ since the weights are multiples of
$1/4$. In the latter case the lists for $p_0+y_0$
give
\[
  8(p_0+y_0)\ge 2-\frac1{\sqrt{12}}
    -\frac{3}{2\sqrt{60}}-\frac5{6\sqrt2}
    -\frac1{\sqrt{40}}-\frac1{\sqrt{24}}
    -\frac1{\sqrt{120}}-\frac1{\sqrt5}>.02 .
\]
At $t'=1$, use the dual bounds
\eqref{eq:octdual} with the eight mode fixed at
$(\widehat p_8,\widehat y_8,\widehat z_8)
=(0,-1/\sqrt2,0)$. For the lower bound on $z_0$
take $(x,y)=(3,0)$. For $E_*+13.29z_0$ take
\[
  (x,y)=(37.43,2.4),\qquad
  (r_i)=(.15,1.55,1.6,.6,.2,2.15,1.55)
\]
with $A_i=-r_i^2,\ B_i=2r_i$ and $h=0$.
For clarity the two lower bounds, before division
by eight and the small vacuum error, are the
constant plus the indicated terms divided by
$\sqrt d$:
\[
\begin{array}{c|rrrrrrr}
 &12&60&8&40&24&120&5\\ \hline
 4&-3&-1.5&0&-4&-3&-3&-4/3\\
 56.31&-35.07&-20.075&18.8&-49.035&-39.195&-35.395&-17.72
\end{array}
\]
Hence $z_0>.103+2^{-440}$ and
$E_*+13.29 z_0>2.916$. But $B(u)+13.29u<2.899$
at $.103$ and $1/7$, contradicting
\eqref{eq:octpure} by convexity. This completes
the proof of Proposition~\ref{prop:octmultinext}.%

\subsection{The adjoint of the rotation test}

\begin{liprop}[Local matrix entries, {\cite[Proposition~5.5]{LI}}]
\label{li:entry}
For the local action of $g\in\mathrm{SL}_2(\Z/\ell^a)$ at
$\ell^a=n_\ell$, let $M=\rho_\ell(g)$. If $i,j$ belong to one block,
\[
 v_\ell(M_{ij})\ge-\min(\delta_i,\delta_j).
\]
On a block of positive defect, $v_\ell(M_{ij})=-\delta_i$
exactly when $g_{21}$ is a unit and $j$ has height zero.
If $\ell\mid g_{21}$ the lower bound on such a block increases
by $1/(2\ell)$.
\end{liprop}

\begin{lemma}\label{lem:localadjoint}
Use Lemma~\ref{lem:localrotation} at $\ell$, and restrict to
$\mathcal B$. Write $C=S_\ell$, $c_Y=C_{Y,0}$,
$R=R_{m,\ell}$ and $\beta_k(Y)=C_{Y,k}/c_Y$.
Let $\mathcal A$ be the lattice of character values on
$\mathcal B$ of central classes over the splitting valuation
ring. For all $i,j$ in the block the function
\[
   \Gamma_{ij}(Y)=\frac{R_{i,Y}\overline{R_{j,Y}}}{|c_Y|^2}
\]
belongs to $\mathcal A$. In particular
\[
   v_\ell(R_{i,Y})\ge\max\{v_\ell(c_i),v_\ell(c_Y)\}.
\]
If $v_\ell(R_{0,0})>v_\ell(c_0)$, this inequality is strict
throughout the block, with a gain of at least $1/(2\ell)$.
When $|\mathcal B|>1$ we have
$v_\ell(c_Y)<0$ for every $Y\in\mathcal B$.
\end{lemma}

\begin{proof}
The functions $\beta_k$ belong to $\mathcal A$ by
Lemma~\ref{lem:localrotation}. In fact each conjugate
$\overline{\beta_k}$ is a $\Z_{(\ell)}$-linear combination
of the ratios. Their $\Z_{(\ell)}$-span is an algebra by
Theorem~\ref{li:product}. Since $\overline C=C C^2$, conjugating
a ratio replaces its numerator and denominator by signed
columns. After division by $c_Y$ the new denominator is
$\overline{c_Y}/c_Y$, a unit at every $Y$, since the
$\ell$-primary cyclotomic field has just one place above
$\ell$. Multiplication by this signed ratio in the indicated
algebra therefore has unit determinant, proving the claim.

By row orthogonality,
\[
    \Gamma_{ij}(Y)=\sum_{k\in\mathcal B}
       (R\operatorname{diag}(\beta_k)R^{-1})_{ij}
                                   \,\overline{\beta_k(Y)} .
\]
The coefficients are integral at $\ell$ by the rotation
lemma. The entry bound follows directly from
Proposition~\ref{li:entry}, since $v_\ell(c_Y)=-\delta_Y$
by Lemma~\ref{lem:localentry}. On a nonsingleton block
every $\delta_Y$ is positive. The lower left entry of
the group element for $R$ is $m$ up to sign. If it is a
unit the bound is attained at the vacuum. Otherwise it
improves everywhere by at least $1/(2\ell)$.
On a singleton the action is trivial.

\end{proof}
\section{A half-integral fourth rotation at conductor 60}
\label{sec:oct60saturated}

Use the notation of Section~\ref{sec:oct60gram}, with
$K=\Q(\zeta_{60})^+$, $v_2(D)=5$, $\theta=\sigma^2$.
Index the induction labels by $g=\sigma^j\tau^h$.

\begin{proposition}\label{prop:oct60saturated}
Suppose the induction columns lie on $E_3$, that
$u_{15}=u_5=1$, and that either
\[
     v_{15}=v_5=1,\qquad\text{or}\qquad
     r_{15}=1,\ v_5=-1 .
\]
The following parameters are impossible, also after
interchanging $12,60$:
\[
 u_{12}\in\{0,1\},\qquad u_{20}=u_{60}=1/2,\qquad
            2|s_d|=u_d\quad(d=12,20,60).
\]
\end{proposition}

\begin{proof}
For the interchange replace $\sigma$ by $\sigma\tau$.
Put
\[
       Q=C T_2^4 C^{-1}=D_2(-1)R_4 .
\]
On induction columns $Q=Q^{-1}$, with image supported
on $P$. It acts by $+1$ on the part through $E_2$ and
by $-1$ on $E_3-E_2$, by the fourth powers of the twists
on applying $C$. Thus it fixes the even modes. Its
induction entries satisfy
\[
  8Q_{g,0}=4\delta_{j,0}+(2u_{12}-1)(-1)^h,
       \qquad 8Q_{g,\theta}=4\delta_{j,2}+(2u_{12}-1)(-1)^h .
\]

Write the rows on induction for $Y\in\mathcal B$ as
\[
     32C_{Y,g}=x_j+\mathrm i(-1)^h y_j.
\]
These are Gaussian integers by Lemmas~\ref{lem:localentry}
and~\ref{lem:localadjoint} and the Galois calculation in
Section~\ref{sec:oct60base}. For the vacuum row write
$X_j,Y_j$ for $x_j,y_j$, and put
\[
   (Y_0,Y_1,Y_2,Y_3)=(a,b,c,b),\qquad
   a,c=4(s_{12}+s_{60}\pm 2s_{20}),\quad b=4(s_{12}-s_{60}).
\]
These four integers are odd. All induction labels thus
belong to $\mathcal B$. The vacuum denominator has
valuation exactly $-5$ by Lemma~\ref{lem:localentry}.

For $v_{15}=v_5=1$ we first show that
\begin{equation}\label{eq:oct60proportion}
                  x_j\equiv e y_j\pmod8
                  \quad\text{for all }Y,j,
              \qquad e\in\{0,4\}\ \text{independent of }Y,j .
\end{equation}
Use
$\beta(Z)=C_{Z,Y}/C_{Z,0}$ on $\mathcal B$,
and put $w=e_0+e_\tau$. Both $V,R_4$ fix $w$.
By Lemma~\ref{lem:localrotation},
$(\beta(0)-\beta(\tau))Ve_0$ is integral at two.
Thus $V\operatorname{diag}(\beta^2)V^{-1}w$ vanishes
off $w$ in the residue field, since $\beta(0)+\beta(\tau)$
reduces to zero. By \eqref{eq:oct60fourmod} the same
holds for $R_4\operatorname{diag}(\beta)R_4^{-1}w$.
The displayed entries of $Q$ give
$v_2(\beta(0)-\beta(\tau))>3$. These values are conjugate
Gaussian rationals with unit denominator. Hence
$Y_0 x_0\equiv X_0 y_0\bmod8$.
Translating the row by the odd diagonals gives this
congruence at every $j$, and also with $-y_j$ in place
of $y_j$. Taking the vacuum row yields $4\mid X_0$.
This proves \eqref{eq:oct60proportion}.
In the second case we need only the rows on $P$.
Their real parts off induction vanish since the modes
of conductors one and fifteen are fixed by $C$ and
$T_2^2=-1$ on the $C$-image at five. On induction
$X_j=4(1+2\Re(\mathrm i^j))$.

For a unit odd mode $f$ of conductor $d$, the
$P$-projection of $Cf$ is supported on $E_2$ by the
table of Section~\ref{sec:oct60gram} applied on each
level. Its squared norm is $u_d/4$. Equality in
$2|s_d|\le u_d$ therefore gives
\[
       PCf=\frac{\mathrm i}{2}\operatorname{sgn}(s_d) E_2 f.
\]
At twelve this column has no entry off induction.
On the other odd modes $Qf=2E_2 f-f$. Consequently
for $Y$ on $P$ off induction,
\begin{equation}\label{eq:oct60offprod}
              64Q_{Y,0}Q_{Y,\theta}=y_0 y_2 .
\end{equation}
Indeed on each of these two mode spaces the entries of
$Q$ there are $-4\mathrm i\operatorname{sgn}(s_d)$ times
those of $C$. Changing the relative sign simply exchanges
the two positions $0,\theta$, up to overall sign.

Take $\beta_\sigma(Y)=C_{Y,\sigma}/C_{Y,0}$ and form
\[
          L=64\Re\big(
                Q\operatorname{diag}(\beta_\sigma)Q^{-1}
                                                        \big)_{0,\theta}.
\]
By Lemma~\ref{lem:localrotation} and the signed
permutation $D_2(-1)$, $64\mid L$ at two. Indeed
the entry is Gaussian rational before taking the real part,
by the induction and off-induction formulas for $Q$.
Over induction the sum of the two products
$64 Q_{g,0}Q_{g,\theta}$ for a fixed $j$ is two.
Also
\[
   \Re\beta_\sigma(g)
       =\frac{X_j X_{j-1}+Y_j Y_{j-1}}{X_j^2+Y_j^2}
                \equiv Y_{j-1}/Y_j\pmod{32},
\]
since the $X_j$ are all zero or all four modulo eight.
The contribution is thus
\[
              2(b/a+a/b+b/c+c/b)\equiv40\pmod{64}.
\]
Up to negation and exchanging $a,c$, the triples are
$(3,-1,-1),(5,1,1),(3,3,-1)$.

By \eqref{eq:oct60offprod} the other terms are
\[
      y_0 y_2\Re\beta_\sigma(Y)
       =y_1 y_2+
          \frac{x_0y_2(x_1y_0-x_0y_1)}{x_0^2+y_0^2}.
\]
The fractions sum to zero modulo $64$.
This is immediate if the real part vanishes.
Otherwise use \eqref{eq:oct60proportion} and recall
that all four row entries have the same valuation.
If $y_0$ is odd the fraction is divisible by $32$.
Such terms pair equally under the odd diagonal at $-1$,
which sends $y$ to $-y$ up to the common row sign.
When both parts are nonzero it cannot fix the label.
If $y_0$ is twice an odd integer then $8\mid x_j$ and
$2\mid y_j$ throughout, giving divisibility by $64$.
If $4\mid y_0$ all entries are divisible by four and
all $x_j$ by eight. For $y_0$ exactly divisible by four
the displayed fraction is again divisible by $64$.
If $8\mid y_0$ all entries are divisible by eight,
so both $y_0 y_2\Re\beta_\sigma(Y)$ and $y_1 y_2$
are divisible by $64$.

It remains to sum $y_1 y_2$ off induction.
By Fourier inversion of the Gram matrix of the odd
part of $PC$, subtracting induction, this is
\[
   \frac{32^2}{8}
       \left(\frac{u_{12}}4-s_{12}^2
                     -\frac{u_{60}}4+s_{60}^2\right)=-8 .
\]
The two modes at twenty cancel at this difference.
Thus $L\equiv40-8=32\bmod64$, a contradiction.
\end{proof}
\section{The two products modulo two}
\label{sec:quarticlongproducts}

Continue with the supplementary lengths $8,8,16,16$
and the signed data of Proposition~\ref{prop:quarticlongsixteen}.
Identify the two reductions modulo two in the simple
basis, with common residue $\rho$ and unit coefficient
$\tau$. We use $\pi=\sqrt2$ and denote the rows
on the signed side by
\[
 R,S=A\pm b'\sqrt{\delta},\qquad
               F,F'=C\pm B\pi,\qquad \delta=\pm2 .
\]
Recall that $A,C$ agree modulo two and reduce to
$\rho$. We have
\[
   \|A\|^2=4,\qquad \|b'\|^2=2,\qquad
        \|C\|^2=m_F u/2,\qquad \|B\|^2=m_F u/4 ,
\]
where $F=m_F(u+v\pi)$ as a length, $u$ odd and
$16\Vert m_F$. In particular $b'\not\equiv B\bmod2$.

\begin{proposition}\label{prop:quarticlongproducts}
The two ordinary pairs have rows
\[
       a\pm b\sqrt\delta,\qquad g\pm d\pi
\]
in order of increasing length. One has
$b\equiv b'$ and $d\equiv B$ modulo two.
\end{proposition}

\begin{proof}
Write $G,H$ for the ordinary positions at sixteen,
and $L_i$ for the forgotten induction classes.
Since there is at most one dual pair, the square
test and the argument at the beginning of
Proposition~\ref{prop:quarticlongeights} leave
the following possibilities:
\begin{itemize}
\item two rational eights and two rational sixteens,
or a pair at sixteen over $\Q(\mathrm i)$,
\item the two pairs in the statement.
\end{itemize}
Indeed a quadratic orbit at sixteen over
$\Q(\sqrt{-2})$ would have an integral imaginary
row after removal of $\sqrt{-2}$ of squared norm
four on a single dual pair, impossible. Over
$\Q(\mathrm i)$ the imaginary row has squared
norm eight, hence is even. All mean rows therefore
reduce to $\rho$.

\paragraph{The short diagonal.}
For an ordinary supplementary character $\chi_i$ of
length $h_i$ set
\[
 x_i=(\chi_i(L_R)+\chi_i(L_S))/2,\quad
       N_i=4x_i/h_i .
\]
The two entries being averaged are equal rational
integers or conjugates over $\Q(\sqrt\delta)$,
by the action on the two indices. By reciprocity
$8x_i/h_i$ is the mean of $R(L_i),S(L_i)$.
It is even, by comparison with $E/h_i$.
Thus $N_i$ is integral and $\sum N_i=2$ by the
row sums and $\beta_R=\beta_S=1$.
Let $a_0,v_0$ be the entries of the two forms
$A_0,V_0$ at the sum of the signed eights.
Use the calculation in \eqref{eq:longshortenergy},
which uses just this signed group and its ordinary
columns. Thus $v_0\le1/2$, $\sum N_i^2<4$, and
the $N_i$ are $0,0,1,1$.
The short group is fixed at three. The bound
of Lemma~\ref{lem:quarticlongresidue}, projecting
on each ordinary orbit sum and the dimension sum,
gives
\[
        2+2a_0+v_0\ge4(1/4+\textstyle\sum N_i^2/4)=3 .
\]
Also $2a_0\le2+v_0$. Now $2a_0$ is the mean of
$R(L_R),S(L_R)$, even by comparison with $E/8$.
Hence $a_0=1$.

\paragraph{A difference involving sixteen.}
For a conjugate pair $G,H$ let
$h=(\chi_G(V_0)+\chi_H(V_0))/2$, using $V_0$
here for the forgotten Perron class. If both
characters are rational, use $G$ twice in place
of $G,H$, so $h=\chi_G(V_0)$ and $H=G$ also in $T$ below. In every case $h$
is an odd integer by reduction at $E/D$.
Consider
\[
                       T=L_G+L_H-hL_R .
\]
Its ordinary Perron value is zero by reciprocity
and $\beta_R=1$. Modulo two we can use
$L_G+L_H-L_R$ on the signed side. Its dimension
part vanishes. In the signed order it is
\begin{equation}\label{eq:longproductsign}
        C+\frac{x_G-2}{4}(A-C)+\frac{j b'+k B}{2},
                        \qquad j,k\in\Z .
\end{equation}
Indeed the two sixteen columns have mean
$x_G/16$ at $R,S$ and $(6-x_G)/16$ at $F,F'$
in the folded matrix. The eight column has means
$2/8,0$ there. In expanding $L_R$, the remaining
terms come from the coefficients of $\sqrt\delta$
in $R(L_R)$ and of $\pi$ in $R(L_F)$, with the
latter coefficient zero for disjoint fields.
This gives \eqref{eq:longproductsign} by the same
row expansion as in Section~\ref{sec:quarticlongtriple}.

For an integral row $Z$ use the symmetric form
\[
         (X,Y)\longmapsto\tau(ZXY)\bmod2
                     \quad\text{on }\ker\rho .
\]
The reductions of the two orders have identical
multiplication. In particular the form of $T$
can be computed in either order.
Since $4\mid x_G$ and $A-C$ is even, $jb'+kB$
is even. Hence $j$ is even, and either $k$ or $B$
is even, by the squared norms modulo four. The
last term of \eqref{eq:longproductsign} contributes
zero. For example
$B(XY)=B(X)C(Y)+C(X)B(Y)$, with $C(X),C(Y)$
even. The row $C$ also contributes zero. We obtain
\begin{equation}\label{eq:longproductform}
                    b'\otimes b'+B\otimes B .
\end{equation}
Indeed $A(XY)=A(X)A(Y)+\delta b'(X)b'(Y)$,
and similarly for $C$. The form is not alternating,
since $b'+B$ is nonzero modulo two and vanishes
on the unit.

\paragraph{Rational eights.}
In this case the ordinary expansion of $T$ has
coefficients in $\frac14\Z$ on the four rows,
using the mean row at a Gaussian pair. In fact
the evaluations on the eights are even. At
sixteen $\chi_i(L_R)=x_i$ is divisible by four,
and the sum of the two sixteen insertions is
also divisible by four, by evenness in the
rational case and by taking the trace in the
Gaussian case. An integral combination of
quarters of these rows gives an alternating
form on $\ker\rho$ in the rational case.
More explicitly, for $T=\sum m_i\chi_i/4$
and $X\in\ker\rho$ one has
\[
     \tau(TX^2)=\sum_i m_i(\chi_i(X)/2)^2
           \equiv\sum_i m_i\chi_i(X)/2=2\tau(TX)
                                      \equiv0\pmod2 .
\]
At a Gaussian pair the two equal coefficients
on conjugate characters give zero together on
both sides, since the imaginary row is even.
This contradiction excludes rational eights.

\paragraph{Two pairs.}
The four orthogonal integral rows $a,b,g,d$
have squared norms $4,2,8,4$. The saturation
of their span has basis
\[
                       a,\quad b,\quad d,\quad
                       \ell=(a-g)/2 .
\]
Indeed the determinant is a power of two. In a
dependence modulo two the unit entry excludes
$a$, then the odd squared norm three excludes
$\ell$ by orthogonality. The squared norms
distinguish $b,d$ modulo four, and $d$ cannot
be even since that would put it on just one
position perpendicular to the Perron row.
On $\ker\rho$ only $\ell$ has nonzero form and
it gives $b\otimes b+d\otimes d$. It follows that
$T$ has odd coefficient on $\ell$ and
\[
                 b\otimes b+d\otimes d
                         = b'\otimes b'+B\otimes B .
\]
These rows vanish on the unit, so the equality
extends to the whole space. The left side has
rank two. An orthogonal matrix for the identity
form in two variables over $\mathbb F_2$ is a
permutation matrix. The squared norms modulo
four now give the assertion.
\end{proof}
\section{Trace congruences on the two pairs}
\label{sec:quarticlongboth}

Use Proposition~\ref{prop:quarticlongshort} and put
\[
 R,S=A'\pm b'\sqrt{\pm2},\qquad F,F'=C\pm B\pi
\]
for the rows. Write $D_X,E_X$ for the ordinary and
signed dimension values of an integral class $X$,
using the appropriate order in each assertion.
We use $\Tr_5$ for the local trace from $\Q_2(\sqrt5)$.

\begin{lemma}\label{lem:quarticlongboth}
We have $b'\equiv b$, $B\equiv0$ modulo two,
and
\[
 \Tr_K D_X\equiv
 \begin{cases}4\chi(X)&n\text{ odd},\\4\xi(X)&n\text{ even},\end{cases}
 \qquad
 \Tr_K E_X\equiv4C(X)\pmod{16}.
\]
Both projections are in
$\Z_2+4\mathcal O_5+2\pi\mathcal O_5$.
Moreover
\[
             v_2(D)=v_2(E)=M+1,\qquad 5\nmid n m_F,
\]
and both $D,E$ have half-integral valuation at five.
\end{lemma}

\begin{proof}
Use again the form $\tau(TXY)$ modulo two on
the kernel of the common residue. The two
expansions of $T$ give
\[
               b\otimes b=b'\otimes b'+B\otimes B .
\]
The forms $b,b'$ are nonzero on this kernel
since they vanish on the unit and have squared
norm two. Rank one forces $B=0$ and $b=b'$
on the kernel and therefore on all classes modulo
two. In particular $d$ is even in
\eqref{eq:longshortweight}.

\paragraph{The two traces.}
Let $\eta=\chi$ for odd $n$, $\eta=\xi$ for even $n$.
In the ordinary order the expansion of $L_\chi$
gives
\[
                   \tau(L_\chi X)=\Tr_K D_X/8+\eta(X)/2 .
\]
In particular $\Tr_K D_X\equiv4\eta(X)\bmod8$.
Write $D_X=u_X+\pi v_X$ over $\mathcal O_5$.
Since $\Tr_K D_X=2\Tr_5 u_X$ and $u_X$
has scalar residue, $u_X\in\Z_2+4\mathcal O_5$.
Applying this to $X^2$ gives $v_X\bmod2\in\F_2$.

Use also $\tau(L_F X)$. Write
$\beta_F/F=(n^2+2)/(16n^2)+\pi z$.
Since $d,v$ are even, $v_2(z)\ge1-M$.
Thus
\[
   (n^2+2)\Tr_K D_X\equiv
         -4n^2\chi(X)-8(n^2-1)\xi(X)
           \pmod{16(n^2,2)} .
\]
Indeed multiply the unit coefficient by $16n^2$
and use $8\mid\Tr_K(\pi D_X)$.
For odd $n$ this gives $\Tr_K D_X\equiv4\chi(X)$
modulo sixteen. For even $n$, divide by two and
use $\chi\equiv\xi\bmod2$ to obtain the asserted
congruence.

Consequently $L_\chi$ reduces to the common
residue row. In the signed order its pairing
becomes
\[
                  \tau(L_\chi X)=\Tr_K E_X/8+C(X)/2 .
\]
This proves the signed congruence as well.
On either side writing the projected value as
$u_X+\pi v_X$ as before, we have
$u_X\in\Z_2+4\mathcal O_5$ and $v_X\bmod2\in\F_2$.
When $X$ has residue zero, applying the new
congruence to $X^2$ gives
$2\Tr_5(u_X^2+2v_X^2)\equiv0\bmod16$.
Here on the signed side use $2\mid B(X)$.
It follows that $v_X$ is even. Subtract the
unit if necessary to get the same conclusion
for every $X$.

\paragraph{The dyadic valuation.}
We have $s=5/8-1/h$, $v_2(s)=1-M$ by
\eqref{eq:longshortweight}. Since $M\ge4$,
Lemma~\ref{lem:quarticlongunits} gives
$\lfloor v_2(D)\rfloor=M+1$.
If the valuation were half-integral, the
unit description in that lemma would give
\[
             D/2^{M+1}=(2-\pi)(u_0+\pi v_0),
                \qquad u_0\equiv1,\quad v_0\equiv0\bmod2
\]
over $\mathcal O_5$. The second factor has
this form since it is the product of a rational
unit, a power of $\gamma$ and a square with
residue one. Also $2^M\beta_F/F$ has this
form with rational dyadic coefficients.
The trace of their product times $2(2-\pi)$
is divisible by sixteen. This contradicts the
congruence on $D_{L_F}=D\beta_F/F$ since
$\chi(L_F)=2$ and for even $n$ also
$\xi(L_F)=h/2-2\equiv2\bmod4$.

\paragraph{The valuation at five.}
For $H=D,E$ write $q_H=2^{M+1}/H$ as in
Lemma~\ref{lem:quarticlongunits}, with binary
exponent $k_H$ on $\gamma=5+2\sqrt5$.
The other binary exponent is zero.
Since $4,2,8,4n^2$ are the squared lengths
of the four orthogonal rows $a,b,\chi,\xi$,
the ordinary kernel form over $\Q_2$ is
anisotropic. Indeed $\langle1,1,2,2\rangle$
is a sum of four squares. Thus $\Tr_K(X^2/D)$
is anisotropic by the argument in
Theorem~\ref{thm:quarticlongtrace}.
This requires $k_D=1$. Otherwise, after
removing a scalar and a square, the form is
$\langle1,5,2,10\rangle$, with isotropic vector
$(\sqrt{-7},1,1,0)$.

We check that $k_D=k_E$. Write
\[
   q_H=r_H+2\pi s_H,\qquad
    r_H\in\Z_2+4\mathcal O_5,\quad s_H\bmod2\in\F_2 .
\]
Indeed $v_2(s)=v_2(t)=1-M$, using
$t=3/4-2u/m_F$. Thus $v_2(\Tr_K q_H)=2$
and the element $v$ in the expression
$c_0\gamma^{k_H}(u+\pi v)^2$ of
Lemma~\ref{lem:quarticlongunits} has scalar
residue. Also the coefficient of
$\phi=(1+\sqrt5)/2$ in $r_H$ is
$4k_H\bmod8$. To see this, $u=1+2z$ gives
$u^2=1+4(z+z^2)$ with $z+z^2$ scalar modulo
two. The square of $v$ is scalar modulo four,
and $\gamma=3+4\phi$.

Take $Y=V_0-1$ on the signed side. Write
\[
       E_Y=\alpha-1=q_D/q_E-1=2(x+2y\phi+\pi z),
           \quad x,y\in\Z_2,\quad z\bmod2\in\F_2 .
\]
The preceding coefficient rule gives
$y\equiv k_D-k_E\bmod2$, since the terms
from two $\pi$ coefficients are divisible by eight.
Put $j=C(Y)/2$ and $l=B(Y)/2$, both integers.
By the trace congruence $x+y\equiv j\bmod2$.
On the other hand $R(Y)=S(Y)=0$, so for
$m'=m_F/2^M$ we have
\[
 2^{M-3}\tau(Y^2)
   =\frac{\Tr_K(q_E(x+2y\phi+\pi z)^2)}4+
     \frac{\Tr_{\Q(\pi)}((j+l\pi)^2/W)}{2m'} .
\]
The first term reduces to $x$ modulo two,
since $\Tr_5(r_E)\equiv2\bmod4$ and
$\Tr_5(r_E z^2)$ is even. The second reduces
to $j$ by the primitive factor $W$.
Thus $x\equiv j$ and $y$ is even, as required.

At five the involution $\lambda$ is inertia.
Thus $U_\lambda$ has residue $-1$ on both
dimension orbits and value one on the
supplements. The two supplementary masses
therefore are integral at five. On the ordinary
side this gives $5\nmid n$. On the signed side
use $u^2-2v^2=1$, which excludes $5\mid u$,
to get $5\nmid m_F$.
\end{proof}
\section{Coincidence of four inductions}
\label{sec:quarticlongmatch}

Keep the notation $a,b,g,d,A,b',C,B,G,H,R,S,F,F'$
of Proposition~\ref{prop:quarticlongproducts}.
Let $I,J_0$ denote the two ordinary eights.
For an integral row $X$ write $r_D(X)=\Tr_K D_X/4$
and $r_E(X)=\Tr_K E_X/4$, with dimension values as in
Lemma~\ref{lem:quarticlongboth}. We identify $r_D,r_E$
with rows. They are integral since the projections
have scalar residue.

\begin{proposition}\label{prop:quarticlongmatch}
One has $v_0=0$, $2t+Q\ge5/4$ in the notation
of Section~\ref{sec:quarticlongproducts}. The
forgotten classes have the following expansions
in the two orders for some $h=1,3$:
\[
\begin{array}{c|cc}
 &\text{ordinary}&\text{signed}\\\hline
 L_I=L_{J_0}=L_R=L_S&(r_D+a)/2&(r_E+A)/2\\[2pt]
 L_G=L_H&(h r_D+(4-h)g)/4&(r_E+3C)/4
\end{array}
\]
In particular $r_D\equiv g$, $r_E\equiv C$ modulo
four. Also
$\chi_G(V_0)=\chi_H(V_0)=h$ and the signed long
values of $V_0$ have even coefficient of $\pi$.
\end{proposition}
\begin{proof}
By the lift argument of Lemma~\ref{lem:quarticlonglift},
$e_A(R)$ and $e_A(S)$ are even. They are equal by
conjugacy and integrality, applying the insertion
formula on the other index. Thus $v_0$ is integral
since it is $2(e_A(R)+e_A(S))/8$. As
$2+v_0\ge2a_0=2$ and $v_0\le1/2$, we have $v_0=0$.

\paragraph{The ordinary eight columns.}
Put $\ell=(a-g)/2$ and use the ordinary expansion
of $T=L_G+L_H-hL_R$ in
Section~\ref{sec:quarticlongproducts}. Recall
that $h$ is the mean at sixteen. The coefficient of $\ell$ in the integral
basis is twice the coefficient of $a$ in the
orthogonal basis $a,b,g,d$, minus twice the
unit entry $2-h$. Thus
\[
       \frac{a(L_G)+a(L_H)-h x_I}{2}
                                      \quad\text{is odd}.
\]
The first two evaluations are equal and even.
Consequently $N_I=N_{J_0}=1$, $N_G=N_H=0$.
In particular $x_I=2$ and $x_G=0$.

For the short group and half the signed dimension
sum, project the bound of
Lemma~\ref{lem:quarticlongresidue} on the three
ordinary orbit sums. The columns on these two
sources, using a single representative in each
orbit, are
\[
  (5/16,1/4)^t,\qquad(1/4,1/2)^t,\qquad(1/8,0)^t
\]
with multiplicities $4,2,2$. The three ordinary targets are fixed
at three. Indeed the ordinary dimension sum is
the difference of the full sum and the two
supplementary orbit sums. The entry between the
two sources in $H_0$ is $2(1/2)+1=2$, since the short
weight and indicator mass are $1/4,1/2$. We obtain
\[
       \begin{pmatrix}
         1+2t+Q-35/16&-1/4\\-1/4&1
       \end{pmatrix}\succeq0,
\]
which gives the bound in the statement.

\paragraph{Coefficients on the differences.}
Use first the ordinary order. The class
\[
                 5L_i-\sum_{\sigma}U_\sigma
                      \qquad(i=I,R)
\]
has zero Perron value since $s=5/8$,
$\chi_I(V_0)=1$ and $\beta_R=1$.
Here $\chi_I(V_0)=1$ follows as in
Proposition~\ref{prop:quarticordinaryfields}.
To see this, the nonconstant coefficient at eight
is excluded by the same projection. For a nonreal
pair use reality of the positive values. The integer
is odd by reduction at $E/D$. The two sixteen
values have positive integral mean. Thus a three
at eight already contradicts the bound $3/4$
on the sum of the positive entries in that proof.
The action of $U_\sigma$ is one at each
supplementary position. Therefore, if the
coefficients on $\sqrt{\delta},\pi$ in
$\chi_I(L_i),\chi_G(L_i)$ are $c_i,d_i$,
respectively, the coefficients of $b,d$ in
the last displayed class are, up to signs,
$5c_i/2,5d_i/4$. In particular
$2\mid c_i$, $4\mid d_i$ by the saturation basis.

Apply Lemma~\ref{li:projection} to the normalized
difference of the raw labels of the orbit of $i$.
Its image under $S$ has squared projection at most
$1/8$ on twist one. The four entries at the ordinary
eights and their translates have modulus $|c_i|/8$,
and the four at sixteen have modulus $|d_i|/16$.
Thus $|c_i|\le1$, $|d_i|\le2$, so both vanish.

In the ordinary order $L_I=L_{J_0}$ and $L_R=L_S$.
The signed differences are therefore even.
At $I,J_0$ the only remaining nonconstant
coefficient can occur at $F,F'$, say
$\chi_I(L_F)=l\pi$. It would give $lB$ in the
difference, so $l$ is even. Applying the same
projection at $F,F'$ to the ordinary minus
difference of $I,J_0$ gives $2l^2/32\le1/8$,
since the two entries have modulus $|l|\sqrt2/8$
in the raw basis. Thus $l=0$.

The signed difference $L_R-L_S$ has the form
$jb'+kB$ as in \eqref{eq:longproductsign}, up
to signs. Both $j,k$ are even since $b',B$ are
independent modulo two. The projection from the
raw difference at $R,S$, keeping two twist-one
entries on either signed pair, gives $|j|,|k|\le2$.
Now $L_R-L_I$ in the signed order is
$(jb'+kB)/2$ with the appropriate signs. In the
ordinary order it has zero Perron value and zero
unit entry, hence is an integral multiple of
$\ell$ by the vanishing on $b,d$ above. Since
$\ell,b',B$ are independent modulo two, $j=k=0$
and the multiple is even.

Put $k_0=\chi_I(L_I)$. By the row sum the row
on the four ordinary supplementary positions is
$(k_0,k_0,2-k_0,2-k_0)$. The ordinary difference
$L_I-L_R$ is $(k_0-2)\ell/2$, so $k_0\equiv2\bmod4$.
The row bound \eqref{eq:qordinaryrows} gives
$k_0=2$. This proves the first line of the table.

\paragraph{The column at sixteen.}
The remaining possible coupling with the long
pair is $\chi_G(L_F)=6+n\pi$.
In the signed order $L_G-L_H=nB/2$, so $n$
is even. Use again the difference column at
eight as in Section~\ref{sec:quarticlongtriple},
now taking the normalized ordinary minus difference
at $G,H$. Its only coordinate on the indicated
signed modes is $n\sqrt2/8$ at the long pair.
If nonzero, the bound on its squared norm by $1/4$
gives $|n|=2$, again doubling the long term of
the first diagonal bound in \eqref{eq:quarticlongcuts}.

Here this is excluded directly. We have
$t<.4473,\ Q<.4475$ by the estimates at five,
hence $t+Q>.8027$ by $2t+Q\ge5/4$.
By the last line of \eqref{eq:quarticlongcuts}
at five,
\[
           10\widehat p_5^2
             \le2-\sqrt5(t+Q-.00027),
                  \qquad |\widehat p_5|<.144.
\]
Also $|\widehat p_{40}|\le1/\sqrt{20}$, whence
$|\widehat p_8|>.257$ by Fourier inversion since
$p_0\le10^{-9}$.
The long coordinate in $U+Y$ has modulus
at least
\[
     \sqrt2(5/4-t-Q-2/F-2|z_F|)>.337\sqrt2
\]
by $|z_F|<.009$ and $F\ge10^5$.
But $4(.337)^2+2(.257)^2>1/2$. This excludes
$n\ne0$ and proves the signed entry in the
second line.

\paragraph{The dimension value at sixteen.}
Write $E_X=u_X+\pi v_X$ over $\mathcal O_5$.
The signed entry just proved gives
$r_E\equiv C\bmod4$. Since $u_X\bmod2$
is scalar, $u_X\in\Z_2+4\mathcal O_5$.
Apply this to $X^2$ to see that $v_X\bmod2$
is scalar. Using the trace congruence on the
square of a class of residue zero then gives
\[
          \Tr_5(v_X^2)\equiv2B(X)^2\bmod4,
                     \qquad v_X\equiv B(X)\bmod2.
\]
The last conclusion extends to every $X$ by
subtraction of the unit. At $V_0$ the signed
dimension value is $E/D$ and its $\pi$
coefficient is even by the square expression in
Lemma~\ref{lem:quarticlongunits} at valuation five.
Hence $d(V_0)$ is even as well.

Write $\chi_G(V_0)=h+e\pi$. The positivity
bound in Proposition~\ref{prop:quarticordinaryfields}
applied to the whole supplementary sum gives
\[
 (1/4+h/8)^2+1/8+(h^2+2e^2)/32
                           \le3(1/4+h/8)/2 .
\]
Thus $h=1,3$. By evenness and total positivity
the only remaining nonzero possibility is $e=\pm2$
at $h=3$. This violates the same inequality,
$3h^2-8h+4e^2\le12$. Hence $e=0$.
Finally $L_G-L_H$ is even in the
ordinary order since its signed value is zero.
A coefficient $l'$ of $\pi$ in $\chi_G(L_G)$
would give $l'd/2$ in this difference. Hence
$4\mid l'$, whereas $|l'|\le2$ by the raw
difference projection at sixteen. This proves
the remaining entry and $r_D\equiv g\bmod4$.
\end{proof}
\section{A projection of norm one at eight}
\label{sec:quarticlongone}

Use Proposition~\ref{prop:quarticlongmatch}.
In either ordinary folded sector let $P,U,Z$
be the sums on the dimension orbit, the eights
and the sixteens respectively. Let $X$ be the sum
of the signed minus eights, $x$ half the sum of
the signed minus dimension positions. Denote by
$M$ the projection on the invariants of the dyadic
kernel modulo two. Write $\mathcal V=ST^2S$,
using $T$ for the twist.

\begin{proposition}\label{prop:quarticlongone}
On the three ordinary sums the induction projection
of $\Re\mathcal V$ in either sector is
\[
        P\mapsto P/2+U,\quad U\mapsto P/2,\quad Z\mapsto Z.
\]
In fact $\mathcal V Z=Z$. Each of the three vectors
$X,U^+,U^-$ has projection by $M$ of squared norm one,
with $\mathcal V$ equal to $-1$ on its remaining
part. Moreover
\[
            SMX=MX,\qquad SMU^+=MU^+,\qquad STMX=MU^- .
\]
\end{proposition}
\begin{proof}
On $P/2,U/\sqrt2,Z/\sqrt2$ write $W$ for the
matrix of the ordinary second rotation, in either
sector. Let $i,j$ denote $8,16$ times the respective
mean entries from eight and sixteen to any one
dimension position. Let $k=4W_{23}$. The group
averages are rational by insertion and Galois
action and constant against each orbit.
The row sums give
\[
    W=\begin{pmatrix}
      1-i/4-j/8&i\sqrt2/4&j\sqrt2/8\\
      i\sqrt2/4&1-i/2-k/4&k/4\\
      j\sqrt2/8&k/4&1-j/4-k/4
    \end{pmatrix}.
\]
Indeed in \eqref{eq:qfourrotation} the two
scaled means at any ordinary induction label $Y$
are $a(v_Y),g(v_Y)$. The formula applies by
linearity to the integral means in either sector.
Both entries are even since $a^2=4a$, $g^2=8g$
in the ordinary ring. In particular $i,j,k$ are
even integers. The row $\ell=(a-g)/2$ has
$\ell^2=a+2g$, so
\[
            a(v_Y)-g(v_Y)\equiv 2a(L_Y)\pmod4 .
\]
At a dimension label this gives $i-j\equiv2\bmod4$.
At sixteen it gives $k-8W_{33}\equiv0\bmod4$,
whence $4\mid k$. By contraction $k=0$, since an
entry of modulus one would force $i=j=0$.
Now $i=0,2$, $j=0,2,4$ by the two column norms.
The possibilities are
\[
                          (0,2),\quad(2,0),\quad(2,4).
\]

\paragraph{The minus sector.}
Use \eqref{eq:qfourcross}, where
$c(P)=5/4$, $c(U)=1/2$, $c(Z)=1/4$.
In the last case $P-U-Z$ has eigenvalue $-1$
for the compression but $c(P-U-Z)\ne0$.
In the first case take $2x+X$ in place of $x$.
Exactly the same proof gives
\[
  |\langle ST(2x+X),Y\rangle|^2
     \le(1+2t+Q+3)\,(\|Y\|^2+\langle Y,WY\rangle)/2 .
\]
In fact the source is diagonal invariant and fixed
by $T^2$, and the first form divided by four
uses $H_0(x,X)=2$ and $H_0(X,X)=4$ from
Proposition~\ref{prop:quarticlongmatch}.
At $Y=P+U$ the left side is $(11/2)^2$ while
the last factor on the right is $11/2$,
contradicting $1+2t+Q<2.342$. Thus $i=2,j=0$.

\paragraph{The plus sector.}
The two values of $i$ in the two sectors are
congruent modulo four by the proof of
Lemma~\ref{lem:quarticlonglift} applied to the
mean $a$ and its signed counterpart $A$.
Hence $i=2$. If $j=4$, the image under $S$
of $P-U-Z$ is supported at twists with square
$-1$, by the equality case of contraction.
Its scalar product with $Z$ is $h-2$ by
Proposition~\ref{prop:quarticlongmatch}, impossible.
This proves the two matrix assertions.

\paragraph{The projection.}
All three sources $X,U^+,U^-$ are fixed at odd
places by their lengths. They are diagonal
invariant and fixed by $T^2$. For any one of them,
say $v$, the $S$-pairings with vectors of these
invariances use only $Mv$, by
\eqref{li:levels} as in
Lemma~\ref{lem:quarticordinaryfour}. On $Mv$,
$\mathcal V$ is the identity. Hence
\[
          2\|Mv\|^2\le\|v\|^2+\Re\langle v,\mathcal Vv\rangle=2 .
\]
At $X,U^+$ we have $\langle v,Sv\rangle=1$,
giving equality and $SMv=Mv$. At $U^-$ use
$\langle STX,U^-\rangle=1$. The same compression
applies since $TX$ is diagonal invariant and
fixed by $T^2$. Thus equality holds again, with
$STMX=MU^-$. In each case equality in the
display gives the asserted action on the remainder.
\end{proof}
\section{Excluding the two sixteens by one insertion}
\label{sec:quarticlonginsert}

\begin{theorem}\label{thm:quarticlonginsert}
The supplementary lengths $8,8,16,16$ of
Proposition~\ref{prop:quarticlongrational} do not occur.
\end{theorem}
\begin{proof}
We use only the ordinary side after
Proposition~\ref{prop:quarticlongone}. Keep
the rows $a,b,g,d$ in that order, with characters
$a\pm b\sqrt\delta$ and $g\pm d\pi$ at the two
pairs. Let the first characters be indexed by
$I,G$ respectively. We first compute the parity
of the second rotation with insertion at $G$.

\paragraph{The ordinary projection.}
Write $r(z)=\Tr_K(z)/4$ and
\[
      D_X=u_X+\pi v_X,\qquad
          u_X,v_X\in\mathcal O_5,\qquad r_D(X)=r(D_X) .
\]
Here $D_X$ is the ordinary dimension value.
By $r_D\equiv g\bmod4$ and the scalar residue,
as in Proposition~\ref{prop:quarticlongmatch},
\[
     u_X=r_D(X)+2w_X\sqrt5,\qquad w_X\in\Z_2,
             \qquad v_X\equiv d(X)\bmod2\mathcal O_5 .
\]
In detail, the coefficient of $\phi$ in $u_X$
is divisible by four. Applying this to $X^2$
gives scalar residue of $v_X$ modulo two.
The congruence at $XY$ gives
\begin{equation}\label{eq:longinsertbil}
              \Tr_5(v_X v_Y)\equiv 2d(X)d(Y)\pmod4,
\end{equation}
since $r(u_Xu_Y)=r_D(X)r_D(Y)+20w_Xw_Y$.
Taking $Y=X$ gives the assertion on $v_X$.
As $d$ is primitive, we may also choose $Y$
with $d(Y)=1$. For even $d(X)$ we get
\begin{equation}\label{eq:longinsertpi}
     \Tr_K(\pi D_X)/8=\Tr_5(v_X)/2\equiv0\pmod2 .
\end{equation}

\paragraph{Comparing two traces.}
Set $q=32/D=A_1+2\pi A_2$. By
Lemma~\ref{lem:quarticlongunits},
$A_1,A_2\in\mathcal O_5$ and $A_1\equiv1\bmod2$.
Also $r(q)=5$ since $s=5/8$.
For $X\in\ker\rho$ we claim that
\[
                r(qD_X^2)\equiv r(D_X^2)\pmod8 .
\]
Indeed $u_X/2,v_X$ have scalar residues modulo two,
so their squares are scalar modulo four. Thus
$u_X^2+2v_X^2$ is scalar modulo eight.
Pairing it with $A_1-5$ gives a multiple of
eight under $r$, since $A_1-5$ is even with
zero trace. The remaining cross term
$r(8A_2u_Xv_X)$ is divisible by eight as well.
Finally $r(D_X^2)$ is even, so the factor five
can be omitted.

The unit coefficient of $X^2$ now gives
\[
  0\equiv 8\tau(X^2)
   \equiv r(D_X^2)+2(a(X)^2+\delta b(X)^2)
                     +g(X)^2+2d(X)^2 \pmod8 .
\]
Since $a(X),g(X)$ are even, subtraction of
$g(X^2)=g(X)^2+2d(X)^2$ from $r(D_X^2)$ gives
\[
        r(D_X^2)-g(X^2)\equiv4\big(b(X)+d(X)\big)\pmod8 .
\]
Hence the second line of
Proposition~\ref{prop:quarticlongmatch}, with
$h$ odd, gives the required parity:
\begin{equation}\label{eq:longinsertpar}
          \tau(X^2 L_G)\equiv b(X)+d(X)\pmod2
                                    \qquad(X\in\ker\rho).
\end{equation}

\paragraph{The insertion.}
Use $\mathcal V=ST^2S$ on ordinary plus vectors.
Let $z$ be the integral vector of second rotation
traces at $G$ plus those at its sign translate,
taking one coefficient per pair of lifts. Thus
\[
      \mathcal V_{iG}=\chi_i(z)/h_i,\qquad
      \langle X,z\rangle\equiv
                           \langle X^2,L_G\rangle\pmod2 .
\]
We use the coefficient pairing, so the parity
holds also on non-self-dual simples. Indeed the
two trace parities on a chosen lift add to the
multiplicity pairing downstairs, as in
\eqref{eq:qfourrotation}. This extends to integral
$X$ by commutativity. Since $G$ is self-dual the
class $L_G$ is self-dual. The vector $z$ is also
self-dual: the column is invariant by duality,
which commutes with $\mathcal V$. Its induction
entries are real, by symmetry and the real
character at $G$. In particular \eqref{eq:longinsertpar}
applies to $\langle X,z\rangle$.

Let $z_P$ be the analogous insertion at the
ordinary Perron label. By
Proposition~\ref{prop:quarticlongone} and symmetry
we have
\[
       a(z)=0,\qquad g(z)=8,\qquad g(z_P)=0.
\]
Write $k=d(z_P)$. This is even by the same
rotation parity applied to $d$, since $d^2=4g$
in the ordinary ring. Thus on the four dimension
positions the column has the conjugates of
$k\pi/16$, by symmetry at the Perron position
and the insertion formula on the other index.
Expansion on the character rows gives
\begin{equation}\label{eq:longinsertcol}
 \langle X,z\rangle
   =\frac{k}{16}\Tr_K(\pi D_X)
       +\frac{b(z)}2 b(X)+g(X)+\frac{d(z)}4 d(X).
\end{equation}

Choose $X$ of residue zero with $b(X)$ odd and
$d(X)=0$. This is possible by independence
modulo two and primitivity of $d$, first solving
modulo two and then correcting by an even vector.
By \eqref{eq:longinsertpi} the trace term is even.
Hence $b(z)\equiv2\bmod4$. In particular
$\delta=2$, since otherwise $b(z)=0$ by reality.

Take the normalized differences of ordinary plus
labels at the two pairs. Both are twist-one
vectors of the quadratic diagonal character
of conductor eight. The matrix entry of
$\mathcal V$ from the difference at sixteen to
the one at eight is
\[
                         b(z)\sqrt2/4
\]
by the insertion formula and
$\mathcal V(G+H)=G+H$ in this sector. By
Lemma~\ref{li:shell} the entire compression
between these diagonal types has norm at most
$2/\sqrt8$. The displayed entry already attains
this bound. Thus the column has zero component
on the difference at sixteen and on the dimension
mode at eight, giving $d(z)=k=0$. Now
\eqref{eq:longinsertcol} contradicts
\eqref{eq:longinsertpar} on any $X$ of residue zero
with $d(X)$ odd. This proves the theorem.
\end{proof}
\section{An odd-prime restriction at dyadic valuation nine}
\label{sec:octmultianti}

\begin{lemma}\label{lem:octmultianti}
In the situation of Theorem~\ref{thm:octthird},
for each odd prime $\ell$ dividing the norm of $D$,
there is an $h\in G$ with
\[
              U_h=h(p)/p\equiv-1
                  \quad\text{at every place above }\ell
\]
in the residue fields.
\end{lemma}
\begin{proof}
Fix one place above $\ell$ and write a bar for reduction.
The invariant ideal of $D$ gives $\overline D=0$.
For $a\in A$,
\[
   \sum_{g\in G}\overline{U_g}\,\overline{g(a)}
                  =\overline{D\Tr(pa)}=0 .
\]
Since all $U_g$ belong to $A$, one can take for
$\overline{g(a)}$ any polynomial in the entries of
$(\overline{g(U_k)})_{k\in G}$, extending by linearity
to coefficients in the residue field. By interpolation
the sum of $\overline{U_h}$ is therefore zero on
\[
  H=\{h:\overline{h(U_k)}=\overline{U_k}
                                       \text{ for every }k\}.
\]
The cocycle identity $U_hh(U_k)=U_kk(U_h)$ shows
that $h\in H$ exactly when all the $\overline{k(U_h)}$
equal $\overline{U_h}$. It follows that $H$ is a subgroup
and $h\mapsto\overline{U_h}$ a character on it.
The sum just obtained forces the character to be
nontrivial since $|H|$ is a power of two. Hence its
image contains $-1$. The second description of $H$
gives the assertion at all places.
\end{proof}

\begin{proposition}\label{prop:octmultianti}
In Proposition~\ref{prop:octmultiunits}, if $e=7$ then
$j=0$, $v_2(D)=9$, and
\[
   p=c_0\delta^2\xi^4,\qquad
   \delta=(1-\sqrt2)(\sqrt3-\sqrt2)
\]
with $c_0$ positive rational and $\xi$ a global unit.
All $U_g$ are fourth powers in the unit group, and
\[
  v_3(\widehat p_8)=v_3(p),\qquad
  v_5(\widehat p_{24})=v_5(p)
\]
at every indicated place.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultianti.cc}{\nolinkurl{checks/octmultianti.cc}}
with \rankfile{checks/octmultiunits.cc}{\nolinkurl{checks/octmultiunits.cc}}.
Retain the notation of Section~\ref{sec:octmultiunits},
writing $u_i$, $1\le i\le7$, for the seven displayed
units in order. Let $W$ consist of the projective residues
on the initial list at $16$ whose spans are
reductions modulo $16$ of the surviving spans at
$q=128$. The lifting argument there forces
membership in this set. In fact
replacing a generator by a combination of translates
with odd coefficient sum preserves the whole span,
since such a combination acts invertibly on the
group module modulo a power of two.

Write $w=c\,u\epsilon^2$ as before. In simultaneous
two-primary images of the global unit group one may
write $\epsilon$ up to sign as $\prod u_i^{n_i}$,
by the odd index. Take $a_i\in\{0,1,2,3\}$ with
$a_i\equiv3n_i\bmod4$. Modulo $16$, $w^{33}=w$
since $w$ has residue one. Indeed squaring twice
takes a principal unit into $1+2\mathcal O$, and
three more squarings suffice. Each $u_i^3$ similarly
has order dividing $32$ modulo $16$. Thus, projectively,
\[
   u^{33}\prod_i u_i^{6a_i}\in W\cdot
                           \langle u_i^{24}:1\le i\le7\rangle ,
\]
using $66n_i\equiv6a_i\bmod24$. The subgroup on
the right has order $16$.

Next take $\ell=3,5$. Both primes divide the norm
of $D$ since it is the discriminant of $A$.
Put $\gamma_3=\sqrt3$, $\gamma_5=-\sqrt5$ and let
$b_\ell$ be the corresponding binary exponent in $u$.
Calculate
\[
      Z_\ell=\rho^j(u/\gamma_\ell^{b_\ell})
                      \prod_i u_i^{6a_i},\qquad
                 m_3=3,\quad m_5=15 .
\]
At each prime there is ramification index two and
residue degree two, directly from the three radicals.
The basis in Section~\ref{sec:octmultibase} is integral
and maximal here as well, since two is invertible
and the ramified radical gives an Eisenstein polynomial
over the unramified part. Raising to $m_\ell$ kills
the nilpotent correction to a unit modulo $\ell$,
as well as the odd part of its residue. The
two-primary residue exponent is eight, and
$6a_i\equiv2n_i\bmod8$. Hence Lemma~\ref{lem:octmultianti}
requires a nonempty set of $h$ satisfying
\[
   \left(\frac{h(\gamma_\ell)}{\gamma_\ell}\right)^{b_\ell}
            h(Z_\ell^{m_\ell})\equiv-Z_\ell^{m_\ell}
                                   \pmod{\ell\mathcal O_K}.
\]
Indeed after removing the radical and the rational
factor we compare units. A congruence in all the
residue fields lifts after the displayed powers
because the radical modulo $\ell$ has square zero.

The first two columns give the counts defining $W$.
The last three count $(u,(a_i))$ after the successive
tests.
\[
\begin{array}{c|rr|rrr}
j&\text{spans at }16&|W|&\text{dyadic}&
                         \text{also at }3&\text{also at }5\\\hline
0&4&64&32&32&32\\
2&24&768&384&128&0
\end{array}
\]
Every remaining tuple has $u=1$, and exactly
$a_3,a_7$ are odd. Here the simultaneous
two-primary images include the global square
classes. This proves the expression for $p$.
Since $g(\delta)/\delta$ is a square up to sign
by direct conjugation, the assertion about $U_g$
follows.

In the surviving cases the displayed sets of $h$
are exactly $\eta_2(h)=-1$ at three and
$\eta_3(h)=-1$ at five. Products of two elements
with the negative sign give the positive sign
by the cocycle identity. Thus in the residue fields
\[
     U_g\equiv\eta_2(g)\quad(\ell=3),\qquad
     U_g^3\equiv\eta_3(g)\quad(\ell=5)
\]
by injectivity of Frobenius. The first gives
$\widehat p_8/p\equiv8$ at three. At five the eight
terms $\eta_3(g)U_g$ in $\widehat p_{24}/p$
are cube roots of unity, equal in pairs under
inertia since $u=1$, $j=0$ and inertia fixes
$\sqrt6$. A sum of four such roots in $\F_{25}$
cannot vanish. The three multiplicities would
be equal modulo five, hence equal as integers.
This gives the last assertion.
\end{proof}
\section{The second rotation at three ordinary eights}
\label{sec:quarticlongmode}

Return to Lemma~\ref{lem:quarticlongboth}.
Put $\delta=\pm2$ and keep the four ordinary
characters
\[
             \chi,\quad \psi_\pm=a\pm b\sqrt{\delta},
                           \quad \xi
\]
at $8,8,8,h$, respectively. In either ordinary
folded sector write $P$ for the sum on the dimension
orbit, $U$ for the sum at $\psi_\pm$, and
$C_0,Z$ for the positions at $\chi,\xi$.
Let $W$ be the form of the second rotation
$\mathcal V=ST^2S$ on Galois invariant induction
sums, identifying the form with its compression
operator.

\begin{proposition}\label{prop:quarticlongmode}
In both sectors the same line of the following
table holds:
\[
\begin{array}{c|cc}
        &WU&WC_0\\\hline
       1&P/2&C_0\\
       2&U&P/4
\end{array}
\]
For some even integer $j$ in each sector one has
\[
       WZ=jP/h+(1-4j/h)Z,\qquad
       j\equiv i-2(1+n^2)\pmod4 ,
\]
where $i=2,0$ in lines $1,2$ respectively.
In each sector the normalized difference $v$
at $\psi_\pm$ satisfies
\[
             \langle v,\mathcal Vv\rangle
                                  =\pm\sqrt\delta/2 .
\]
\end{proposition}
\begin{proof}
Use the insertion vector $z_L$ for an ordinary label
$L$, as in Theorem~\ref{thm:quarticlonginsert},
subtracting the translate instead of adding it
in the minus sector. In particular
\[
           f_i\mathcal V_{iL}=\chi_i(z_L),\qquad
   \langle Y,z_L\rangle\equiv\langle Y^2,L_L\rangle\pmod2 ,
\]
where $L_L$ denotes the forgotten insertion.
For $L$ at $\chi,\psi_+$ the forgotten classes are
$(r_D+\eta)/2,(r_D+a)/2$ respectively, where
$\eta=\chi$ for odd $n$ and $\xi$ for even $n$,
by Section~\ref{sec:quarticlongtriple}. The
congruence $r_D\equiv\eta\bmod4$ of
Lemma~\ref{lem:quarticlongboth} gives
\begin{equation}\label{eq:longmodepar}
           z_\chi\equiv\rho,\qquad
                  z_{\psi_+}\equiv\rho+b\pmod2 .
\end{equation}
Indeed $a(Y^2)=a(Y)^2+\delta b(Y)^2$ and
$\eta(Y),a(Y)$ have the same parity.

\paragraph{The rational column.}
Set $c=\chi(z_{P_0})$, $i=a(z_{P_0})$ at the
ordinary Perron label $P_0$. Both are even
by the squares of the two rows. Also
\[
                       i-c\equiv2\pmod4
\]
by $\ell^2=a+2\chi$ for $\ell=(\chi-a)/2$.
For $L=\chi$ put $c_J=8\mathcal V_{\chi,J}$,
integral with a common value $c_\psi$ on the
two conjugates. By symmetry $c_J=c$ on the
dimension orbit. The expansion is
\[
         z_\chi=\frac c2 r_D+\frac{c_\chi}8\chi
                      +\frac{c_\psi}4a+\frac{c_\xi}8\xi .
\]
Its unit entry is one by the row sum. Subtract
$a$ and $(c/2)(r_D-a)$. By \eqref{eq:longmodepar}
this leaves an even row, namely
$(c_\chi\ell+c_\xi m)/4$ with $m=(\xi-a)/2$.
Since $\ell,m$ are independent modulo two
both $c_\chi,c_\xi$ are divisible by eight.

\paragraph{The quadratic column.}
For $L=\psi_+$ use the integers
\[
 i_J=a(z_J),\quad i_{\psi_+}=i_{\psi_-}=i_\psi,
                      \qquad l=b(z_{\psi_+}).
\]
All are even since the squares of $a,b$ are
even. By symmetry $i_J=i$ on dimension positions
and $i_\chi=c_\psi$. In fact $b(z_{P_0})=0$.
Otherwise the normalized difference at the
$\psi$ pair would give four entries of modulus
$|b(z_{P_0})|/4$ on the dimension orbit. As
$b(z_{P_0})$ is even, their squared sum would
be at least one. But this column on the orbit
has the same quadratic diagonal character of
conductor eight by conjugacy, so the squared
sum is at most $1/2$ by Lemma~\ref{li:shell}.
There is no such term on $C_0,Z$ by rationality.
The two nonconstant entries
of the column on the pair have opposite coefficients
on $\sqrt\delta$ by conjugacy and symmetry.
Thus
\[
 z_{\psi_+}=\frac i2 r_D+\frac{i_\chi}8\chi
       +\frac{i_\psi}4a+\frac{i_\xi}8\xi+\frac l2 b .
\]
The same subtraction as before gives
$4\mid i_\chi,i_\xi$, and
\[
           (i_\chi/4)\ell+(i_\xi/4)m
                         \equiv(1-l/2)b\pmod2 .
\]
Neither $\ell$ nor $m$ reduces to $b$.
For $\ell$ or for even $n$ this follows by the
odd squared norm. For odd $n$, $m$ pairs to one
with $\ell$ whereas $b$ is perpendicular to it.
Hence if either left coefficient is odd then
both are. The contributions at $C_0,Z$ would
already exhaust the norm of $U$, forcing $i=0$.
Also $c_\psi=i_\chi\ne0$, so $c_\chi=c_\xi=0$
by the norm of $C_0$. The row sums then give
$i_\chi=i_\xi=4$ and $c=0$, a contradiction.
Both coefficients are therefore even, $i_\chi=i_\xi=0$
by the norm, and $l\equiv2\bmod4$.

The normalized difference has diagonal character
of conductor eight. Its second rotation entry is
$l\sqrt{\delta}/4$, so Lemma~\ref{li:shell} gives
$|l|=2$ as claimed.

\paragraph{The remaining entries.}
Since $c_\psi=0$, either $c=2$ or $c=0$ with
$WC_0=C_0$ or $Z$. In the latter alternative
unitarity interchanges $C_0,Z$ by $\mathcal V$.
Then $S(C_0-Z)$ is supported on twists with
square $-1$. In the plus sector its entry at
$C_0$ is $\pm1/2$ by \eqref{eq:quarticlongtriple}.
In the minus sector the entries at the signed
dimension orbit in folded coordinates are
$1/8-1/h$. Either contradicts the support.
Here the interchange follows also on applying
$\mathcal V$ a second time since both vectors
are self-dual and the matrix is symmetric.

On $U$ we have $WU=iP/4+(1-i/2)U$.
The norm forces $i=0,2$ and $i-c\equiv2\bmod4$
gives the stated lines. The two sectors agree by
Lemma~\ref{lem:quarticlonglift} on the rational
row $\chi$, using the signed mean at eight.
The expression on $Z$ now follows by the row
sum with $j=\xi(z_{P_0})$, and the last
congruence follows from $m^2=a+n^2\xi$.
\end{proof}
\section{The last length is sixteen or sixty-four}
\label{sec:quarticlonglast}

Use Proposition~\ref{prop:quarticlongmode}, with
$W$ now denoting the minus sector. As before $X$
is the signed minus sum at the eights, $x$ half the
signed minus dimension sum and $H=1+2t+Q$.

\begin{theorem}\label{thm:quarticlonglast}
In the setting of Section~\ref{sec:quarticsigned}
with $N_K(D)$ even, the ordinary supplementary
lengths and the two second rotation parameters are
among
\[
 \begin{array}{c|cc|c}
     h&i&j&H\text{ at least}\\\hline
     16&2&0&67/32\\
     64&2&0&1171/512
 \end{array}
\]
where the first three supplementary lengths are eight.
On the signed group $X$ the entries of $A_0,V_0$
are $1,0$. The projection $M$ of
Section~\ref{sec:quarticlongone} satisfies
\[
       \|MX\|^2=1,\quad SMX=MX,\quad
                      \mathcal V(X-MX)=-(X-MX).
\]
For $i=2$ one also has $STMX=MU^-$.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm:quarticlonginsert} and
Lemma~\ref{lem:quarticlongboth}. In particular
$h=4n^2$ with $n\ge2$ and $5\nmid n$.

\paragraph{Three cannot divide $n$.}
Suppose otherwise. The rational character $\xi$
cannot form a block by itself at three, since
$1/h$ is not integral there. Each eight is
isolated, so $\xi$ must have the same residue as
a dimension character. At the corresponding
place all the units $U_\sigma$ have the same value
modulo the maximal ideal as on $\xi$, namely one.
Thus the conjugates of $D$, divided by the same
power of three to make them units, all reduce to
the same element. In particular that element is
fixed by Frobenius and lies in $\F_3^\times$.

The residue field of $K$ at three is $\F_9$.
By Lemmas~\ref{lem:quarticlongunits}
and~\ref{lem:quarticlongboth}, $D$ is a rational
number times $\gamma=5+2\sqrt5$ times the square
of a global unit. Indeed the only ramified primes
are two and five, with integral valuation of $D$
at two and half-integral valuation at five, and
all totally positive units are squares.
The normalized rational factor is a square in
$\F_9^\times$, but the norm of $\gamma$ to
$\F_3$ is $5\bmod3$, a nonsquare. This is a
contradiction.

\paragraph{The signed sum.}
Let $a_0,v_0$ be the two entries at $X$.
As in Section~\ref{sec:quarticlongproducts},
$a_0$ is integral by comparison at $E/8$, and
$v_0$ is integral by the lift computation in
Section~\ref{sec:quarticlongmatch}.
By \eqref{eq:longshortenergy} and its proof
$v_0\le1/2$. The columns on $X$ at the
individual positions in $P,U,C_0,Z$ are
$1/4,1/2,0,0$ by
Proposition~\ref{prop:quarticlongshort}.
Consequently
\[
       2+2a_0+v_0\ge3,\qquad 2+v_0\ge2a_0
\]
as before, so $a_0=1,v_0=0$.
The projection argument at the end of
Proposition~\ref{prop:quarticlongone} gives all
the assertions on $MX$. For the last one use
$i=2$, so the second rotation on $U^-$ has
zero diagonal and the pairing with $STX$ is one.

\paragraph{The joint bound.}
All four ordinary sums are fixed at three,
since $3\nmid n$. Use \eqref{eq:qfourcross}
with any combination of $x,X$ as source as in
Section~\ref{sec:quarticlongone}. In the basis
$P,U,C_0,Z$ put
\[
 \begin{split}
       y&=4j/h,\quad l=i,\quad k=1-i/2,\\
       N&=\frac12
       \begin{pmatrix}
         8-l-k-y&l&k&y\\
         l&4-l&0&0\\
         k&0&2-k&0\\
         y&0&0&2-y
       \end{pmatrix},\\
       L&=\begin{pmatrix}
            2s&1/2&1/4&2/h\\1&1&0&0
          \end{pmatrix}.
 \end{split}
\]
Here $N$ is half the sum of the ordinary Gram
and second rotation forms. The two rows of $L$
are the pairings after $ST$. Thus
\[
              \begin{pmatrix}
                    H/4&1/2\\1/2&1
               \end{pmatrix}\succeq LN^{-1}L^t .
\]
The norm at $Z$ gives $y\ge0$. For possible
singular $N$ first replace $y$ by a slightly
smaller number, which increases the form.
Completing squares, with $\Delta=s-1/2=1/8-1/h$,
gives
\[
 H\ge
 \begin{cases}
      2+96\Delta^2/(4-3y)&i=2,\\
      2+32\Delta^2/(1-y)&i=0 .
 \end{cases}
\]
In detail, for $i=2$ the second row of $LN^{-1}L^t$
is $(1/2,1)$. For $i=0$ its last diagonal entry is
$(3y-5)/(4y-6)$, and we take the scalar complement
at that position. Thus $y<4/3$ and $y<1$
respectively, since $N$ is positive semidefinite
and the bounds diverge at the indicated endpoints.

Even at $y=0$ either bound exceeds $2.342$ for
$n\ge7$. This leaves just $n=2,4$.
Taking $j\ge0$ in the prescribed residue class
of Proposition~\ref{prop:quarticlongmode}, both
inequalities are increasing with $j$. Substitution
with $H<2.342$ gives the table and one more
possibility $(h,i,j)=(16,0,2)$.

In this last case use the ordinary plus sector.
By Proposition~\ref{prop:quarticlongmode} the
second rotation has zero diagonal at $C_0$.
The $S$ diagonal there is also zero, since
$L_\chi=(r_D+\xi)/2$. As in \eqref{eq:qplustrace},
the squared mass of $SC_0$ on twist one is at most
$1/4$. But the four dimension positions and $Z$
already contribute $4/8^2+1/2^2=5/16$.
\end{proof}
\section{The center dimension sum at precision 128}
\label{sec:octmultiseven}

\begin{proposition}\label{prop:octmultiseven}
In Proposition~\ref{prop:octmultiunits} we have $e\le6$.
\end{proposition}

\begin{proof}
Suppose $e=7$. By Proposition~\ref{prop:octmultianti},
$j=0$. Put $q=128$ and $\beta=512p$.
For a simple label $Y$ of the center write
\[
     d_Y=\dim(Y)\in A,\qquad p_Y=p d_Y,\qquad
     x_Y=512p_Y=\beta d_Y .
\]
Each $p_Y$ has invariant fractional ideal.
Indeed $g(p_Y)/p_Y=S_{Y,A_g}/S_{Y,0}$ is an
algebraic integer of norm one in absolute value.
Here $A_g$ is the induction label at $g$.
The same holds for the ideal of $d_Y$ by division.
Off induction we have $\Tr(p_Y)=0$ since this
trace is the unit coefficient of the forgotten class.
Moreover the multiset of the $p_Y$ off induction
is stable under taking absolute values of Galois
conjugates, by the signed Galois permutations of
the center.

Use \rankfile{checks/octmultiseven.cc}{\nolinkurl{checks/octmultiseven.cc}}
with the arithmetic of
\rankfile{checks/octmultiunits.cc}{\nolinkurl{checks/octmultiunits.cc}}.
There are eight surviving spans modulo $128$ at $j=0$.
Each representative is one modulo $2\mathcal O$.
Hence the actual $\beta$ is also one modulo
$2\mathcal O$, since it belongs to such a span
and is a unit. For each representative $b$ generate
the ring from $g(b)/b$ and $128\mathcal O$.
It lies in the corresponding $A_2$ by the span
argument of Section~\ref{sec:octmultiunits}.
In every case the index in $\mathcal O$ is already
$2^{28}$, so this gives $A_2$. The eight orders
all satisfy
\[
                       A_2\subset\Z_2+4\mathcal O .
\]

\paragraph{Units off induction.}
Suppose $d_Y$ is a unit at two.
Its projective residue in $A_2$ modulo $16$
has first coordinate one after normalization.
There are sixteen such residues in each order.
By invariance of the ideal,
\[
 d_Y=c\,u\epsilon^2
\]
for some rational $c$ odd at two, some global
unit $\epsilon$ and a product $u$ with binary
exponents of $\sqrt3,-\sqrt5$ and the seven
displayed units of Section~\ref{sec:octmultiunits}.
Allow either sign in $c$. Test each of these $512$
choices against the sixteen residues, using
$u^{33}$ times the projective subgroup generated
by the sixth powers of the seven units, as in
that section. The check gives only $u=1$ in all
eight orders. Thus $p_Y$ has conjugates of
constant sign and $Y$ belongs to induction.

\paragraph{Small orbits.}
Off induction suppose $p_Y$ has at most two
different absolute values among its conjugates.
The subgroup taking it to itself up to sign has
index at most two. All characters in its Fourier
support restrict to the same sign on the subgroup.
The support thus has size at most two. The trivial
character is absent by trace zero, so we can write
\[
    4x_Y=s\sqrt m+t\sqrt n,\qquad s,t\in\Z_2
\]
for distinct $m,n$ in $\{2,3,5,6,10,15,30\}$,
allowing a zero coefficient. The integrality
follows from the basis of $\mathcal O$. For each
$a$ in an order basis and $g\in G$,
\[
     s\,T(\sqrt m\,g(a))+t\,T(\sqrt n\,g(a))
                              \equiv0\bmod512 .
\]
Indeed the left side is $512\Tr(p_Y g(a))$,
which has the required divisibility since every
conjugate of $p_Y$ lies in $pA$ up to sign.
For every order and all $21$ pairs the two-column
rows of this test span $(32,0)$ and $(0,32)$
modulo $512$. Thus $16\mid s,t$ and
$x_Y\in4\mathcal O$.

\paragraph{The sum.}
By unitarity
\[
               512^2=\sum_Y x_Y^2 .
\]
The induction part is $\Tr(\beta^2)\equiv8\bmod16$,
since $\beta\in1+2\mathcal O$ and
$\Tr(\mathcal O)=4\Z_2$. Off induction $d_Y$
is even in $\mathcal O$ and is scalar modulo four.
Thus $x_Y$ is zero or two modulo $4\mathcal O$.
In the latter case its square is four modulo
$16\mathcal O$. Such labels occur with total
multiplicity divisible by four. Indeed each orbit
of absolute values has size four or eight by
the preceding paragraph, the multiplicities are
constant along it, and the dyadic valuation is
unchanged. This gives zero modulo sixteen from
the whole complement, a contradiction.
\end{proof}
\section{Parity at the long position}
\label{sec:quarticlongfourth}

\begin{proposition}\label{prop:quarticlongfourth}
In Theorem~\ref{thm:quarticlonglast} one has $h=16$.
\end{proposition}
\begin{proof}
Write $N=n^2=h/4$, $q=4h/D$ and $r(x)=\Tr_K(x)/4$.
Put
\[
 J_D=(r_D-\xi)/N,\qquad Z_0=(\chi-\xi)/2,\qquad
 R_0(X)=\Tr_K(\pi D_X)/(2N).
\]
Here $r_D(X)=r(D_X)$ as before. The ordinary
expansion
\[
 L_\xi=\xi(V_0)J_D+(\chi+\xi)/2
\]
shows that $J_D$ is integral, since $\xi(V_0)$
is odd and $N$ is a power of two.
Write $\beta_F/F=1/16+1/(2h)+\pi\lambda/(4N)$,
where $\lambda\in\Z_2$ since both $d,v$ are even
and $2^M=8N$ in \eqref{eq:longshortweight}.
Using $\chi(L_F)=2$, $a(L_F)=b(L_F)=0$ and
$\xi(L_F)=h/2-2$ from
Proposition~\ref{prop:quarticlongshort} gives
\[
  2(L_F-\xi)=(N/2+1)J_D+Z_0+\lambda R_0 .
\]
Thus $\lambda R_0$ is integral at two and
$J_D+Z_0\equiv\lambda R_0\bmod2$.
The three squared norms are
\[
  \|J_D\|^2=4(1+r(q^{-1}))/N,\qquad
  \|Z_0\|^2=2+N,\qquad
  \|R_0\|^2=32r(q^{-1})/N
\]
by orthogonality.

We have $r(q)=hs=5N/2-1$ and
\[
                r(q^{-1})\equiv r(q)^{-1}+4\bmod8.
\]
Indeed by the coefficient rule in the proof of
Lemma~\ref{lem:quarticlongboth} write
$q=r(q)+2w\sqrt5+2\pi z$ with $w$ odd
and $z\in\mathcal O_5$ of scalar residue.
After taking the normalized trace the second
degree term in the geometric expansion of the
inverse contributes
$(20w^2+8r(z^2))/r(q)^3$, with $r(z^2)$
integral. The cubic term contributes zero modulo
eight, since $r((2w\sqrt5)^3)=0$ and the other
term surviving the trace over $\Q_2(\sqrt5)$
is divisible by sixteen. Higher terms vanish
as well since $2r$ is integral on the local
integers.

For $N=16$ we therefore have $r(q^{-1})\equiv3\bmod8$.
Thus $J_D$ has odd squared norm while $Z_0$ and
$\lambda R_0$ have even squared norms, a
contradiction.
\end{proof}

\begin{corollary}\label{cor:quarticlongsixteen}
We have $\xi(V_0)=1$. At $Z$ the parameter $j$
of Proposition~\ref{prop:quarticlongmode} is zero
in the minus sector and belongs to $\{0,4\}$
in the plus sector.
\end{corollary}
\begin{proof}
The minus assertion is in
Theorem~\ref{thm:quarticlonglast}. In the plus sector
write $k=\xi(V_0)$, a positive odd integer by
$D_{L_\xi}=kD/16$ and common reduction. The entries of
$SZ$ on the four dimension positions, $C_0,Z$ are
$k/16,1/2,1/2-k/4$, respectively, by the expansion
of $L_\xi$. The second rotation has diagonal $1-j/4$
at $Z$, so $j\ge0$. Since $Z$ is fixed at the odd
places, the twist-one bound \eqref{eq:qplustrace} gives
\[
 4(k/16)^2+1/4+(1/2-k/4)^2
 \ \le\ (3-j/4-k/2)/4 .
\]
Thus $5k^2-8k-16+4j\le0$, giving $k=1$ and
$j=0,4$ since $4\mid j$.
\end{proof}
\section{A cube in the two orders}
\label{sec:quarticlongcube}

\begin{theorem}\label{thm:quarticlongcube}
There is no complex fusion category of rank eight
with simple commutative Grothendieck ring,
$[K:\Q]=4$ and $N_K(D)$ even.
\end{theorem}
\begin{proof}
The spherical case is Theorem~\ref{thm:quarticsmallend}.
Thus there is no positive conjugate and
Corollary~\ref{cor:quarticlongordinary} applies.
By Proposition~\ref{prop:quarticlongrational},
Theorem~\ref{thm:quarticlonginsert},
Theorem~\ref{thm:quarticlonglast} and
Proposition~\ref{prop:quarticlongfourth} the
ordinary supplementary lengths are $8,8,8,16$.
We use the rows of Proposition~\ref{prop:quarticlongshort}
and Lemma~\ref{lem:quarticlongboth}. We shall compare
the unit coefficients of a cube modulo two. In each
order its dimension contribution will be even.

\paragraph{Choice of lifts.}
The ordinary and signed pairs at eight have rows
$a\pm b\sqrt\delta$ and $A'\pm b'\sqrt\delta$,
respectively, with $\delta=2$ or $-2$. The signs of
$\delta$ agree by the common duality permutation.
Choose lifts so that $A'=a$ and $b'=b$.
Indeed $a,A'$ have squared norm four and unit
entry one. Thus each has support of size four,
and the supports agree by common reduction.
Likewise $b,b'$ have squared norm two and agree
modulo two. If the two supports meet, orthogonality
forces both positions of $b$ to belong to the
support of $a$ and determines the relative signs
up to exchanging the conjugates.
In this choice of lifts, comparison of the
ordinary and signed expansions of $L_\chi-L_{\psi_+}$
gives
\[
       (\xi-a)/2\equiv(C-a)/2\bmod2,\qquad
                           C\equiv\xi\bmod4 .
\]
Here $C\pm B\pi$ are the last two signed rows,
$\pi=\sqrt2$ and $2\mid B$.

\paragraph{The two unit coefficients.}
Take any integral vector $X$ with $\xi(X)=0$.
Then $\chi(X),a(X)$ are even and $4\mid C(X)$.
Write $\tau_o,\tau_s$ for the unit coefficients
in the ordinary and signed orders. Use
$r=\Tr_K/4$ and put
\[
 q_H=64/H\quad(H=D,E),\qquad
 P_d=2\big((a(X)+b(X)\sqrt\delta)^d+
           (a(X)-b(X)\sqrt\delta)^d\big).
\]
In particular $8\mid P_2$ and $16\mid P_3$.
The two lengths at the long pair are
$32mW,32m/W$, where $m$ is odd,
$W=u+v\pi$ and $u^2-2v^2=1$.
For $d=2,3$ the trace expansions are
\begin{align*}
 16\tau_o(X^d)&=r(q_D D_X^d)+P_d+2\chi(X)^d,\\
 16\tau_s(X^d)&=r(q_E E_X^d)+P_d+G_d/m ,
\end{align*}
where $G_d$ is the constant coefficient in
$(C(X)+B(X)\pi)^d(u-v\pi)$ in the basis $1,\pi$.
We have $8\mid G_2$ and $32\mid G_3$. Indeed, putting
$c=C(X)$ and $b_0=B(X)$,
\[
 G_3=u(c^3+6cb_0^2)-2v(3c^2b_0+2b_0^3).
\]

\paragraph{The dimension contributions.}
In either order write
\[
 q_H=Q+2k\sqrt5+2\pi l,\qquad
 H_X=A+2\pi z,\qquad A=4j+2w\sqrt5 .
\]
Here $Q$ is odd, $j,k,w\in\Z_2$ and
$l,z\in\mathcal O_5$. This follows from
Lemma~\ref{lem:quarticlongboth} and the
coefficient rule in its proof, since $r(H_X)$
is divisible by four. For the next calculation
$r$ on $\mathcal O_5$ is $\Tr_5/2$.
The parts free of $\pi$ in $q_H H_X^2$ and
$q_H H_X^3$ are respectively
\begin{align*}
 &(Q+2k\sqrt5)(A^2+8z^2)+16lAz,\\
 &(Q+2k\sqrt5)(A^3+24Az^2)+24l A^2z+64l z^3 .
\end{align*}
Hence
\[
 \begin{split}
  0&\equiv r(q_H H_X^2)\equiv
                  4(w+\Tr_5 z)\pmod8,\\
  0&\equiv r(q_H H_X^3)\equiv
                  8w\Tr_5 z\pmod{16}.
 \end{split}
\]
For the first congruences use the unit coefficients
above. For the last one the only term to keep is
$48Qw\,r(\sqrt5 z^2)$, since
$\Tr_5(\sqrt5 z^2)\equiv\Tr_5 z\bmod2$.
It follows that $w$ and $\Tr_5 z$ are even.
Thus $4\mid A$ and $z$ has scalar residue. In the
second expansion even $24(Q+2k\sqrt5)Az^2$
has normalized trace divisible by $32$, since
$A/4$ also has scalar residue. The other terms
give the same divisibility. We have proved
\[
                    r(q_H H_X^3)\equiv0\pmod{32}.
\]

The two products agree modulo two in the chosen
basis. Subtracting the unit coefficients of the
cubes therefore gives $2\chi(X)^3\equiv0\bmod32$.
Thus $4\mid\chi(X)$ whenever $\xi(X)=0$.
Subtracting $\xi(X)$ times the unit for arbitrary
$X$ gives $4\mid\chi-\xi$. This is impossible
since $\|(\chi-\xi)/2\|^2=(8+16)/4=6$.
\end{proof}

\rankgroup{The remaining fields of degree eight}
\rankchapter{oct140real}{Local restrictions in degree eight}{%
In degree eight the dimension character and its conjugates fill
the character table. Local restrictions on their induction
columns separate the fields by conductor and bound the highest
dyadic levels.}
\section{Real elements in the order at conductor 140}
\label{sec:oct140real}

Continue with Proposition~\ref{prop:oct140sign}.
Write $\lambda=q/16$, $q=2^k$ and $\beta=u+Zv$.
The coordinates below are in the normal basis
$f,\sigma f,\sigma^2 f,\sigma^3 f$ of $\mathcal O_F$
from Section~\ref{sec:oct140base}. We normalize
the first coordinate of $v$ to one. In this section
$\operatorname{tr}$ denotes trace from $F$ locally at two.
Let $r_5,r_{35}$ be the expectations of $C$ on the
nonconstant $h$-invariant modes as before.

\begin{proposition}\label{prop:oct140real}
At conductor $140$ the possibilities are
\[
\begin{array}{c|ccc}
 &r_5&r_{35}&v_2(D)\\\hline
 0&-1/2&3/4&6,7\\
 1&-1/2&1&6\\
 2&-1/4&1&7
\end{array}
\]
In all three cases $16\mathcal O_F\subset A_2$.
Writing $u=\lambda d$, we have $d\in\mathcal O_F$
even in the first two rows and $d\equiv1\bmod2$
in the third.
\end{proposition}

\begin{proof}
We know $4\mid u$,
$v\equiv(1,3,1,3)\bmod4$ and
$\operatorname{tr}v\equiv4\bmod8$ by the residue
check in Proposition~\ref{prop:oct140sign}.
Also $d=u/\lambda$ is integral of scalar residue.
Indeed for $u=2^m d'$ primitive after division and
$m\le k-4$ the derivative test there gives
$d'\equiv1\bmod2$, since $k-m,2m\ge4$.
For $m<k-4$ the same test modulo $32$ is impossible,
since $k-m,2m+2\ge5$ after using this scalar residue.
Write $d=s+2b$ with $s=0,1$. Then
$\operatorname{tr}d\equiv0\bmod16$, so
$\operatorname{tr}b$ is even.

\paragraph{The real subfield.}
We prove
\begin{equation}\label{eq:o140real}
         \{8y:y\in\mathcal O_F,\ \operatorname{tr}y
                           \equiv0\bmod2\}\subset A_2 .
\end{equation}
All calculations can be made modulo $q\mathcal O$,
contained in $A_2$ by trace duality since
$\beta$ is a unit and the local different is $(2)$.
Set
\[
 R_j=\sigma^j v/v,\quad x_j=(R_j-(-1)^j)/4,\quad
 W_j=U_{\sigma^j}-(-1)^j,\quad U_g=g(\beta)/\beta.
\]
The $x_j$ are integral. Use a bar for reduction
in the residue field of $F$. The reduction of
$\sigma$ acts by squaring, as is also seen from
$f^2\equiv\sigma f\bmod2$. We have
\[
    \bar x_1=x,\quad \bar x_2=x+x^2,\quad
    \bar x_3=x+x^2+x^4,\qquad x+x^4=1 .
\]
Indeed $v=2+\sqrt5+4z$ with $\operatorname{tr}z$
odd, so $x=1+\bar z+\bar z^2$.
In particular these three residues span the kernel
of trace in $\F_{16}$ over $\F_2$.

We have $U_{\sigma^j}-R_j=\lambda(\sigma^j d-dR_j)/\beta
\in2\lambda\mathcal O$ and $1+U_h=2u/\beta$.
Thus
\[
 2R_j\equiv U_{\sigma^j}-U_{h\sigma^j}
                +(1+U_h)U_{\sigma^j}\pmod{q\mathcal O}
\]
since $4\mid u$. This gives $8x_j\in A_2$.
It remains to obtain $16\mathcal O_F$. Write
\[
 W_j=4L_j+2\lambda Z M_j,\qquad
 \bar L_j=\bar x_j,\qquad
 \bar M_j=\sigma^j\bar b+\bar b+js
\]
over $\mathcal O_F$. These formulas follow by
multiplying the difference $U_{\sigma^j}-R_j$
above by $(u-Zv)/(u-Zv)$. Put $m_j=\bar M_j$.
Then $m_2\in\F_2$ and $m_1\in\F_4$ since
$\operatorname{tr}b$ is even.

The part in $Z\mathcal O_F$ of $W_1 W_2$, modulo
$q\mathcal O$, is $8\lambda Z$ times a lift of
\[
                   x m_2+(x+x^2)m_1 ,
\]
which has trace zero. This part itself belongs
to $A_2$. For $s=1$, use $(1+U_h)W_j$,
congruent to $8\lambda Z x_j$ modulo $q\mathcal O$
since then $\lambda\ge4$. For $s=0$ use
$2(U_{\sigma^j}+U_{h\sigma^j})$, congruent to
$8\lambda Z\sigma^j b$. Indeed if
$\bar b\notin\F_4$ its translates span the trace
kernel. If $\bar b\in\F_4\setminus\F_2$ they span
$\F_4$ and $m_2=0$. For $\bar b\in\F_2$ both
$m_j$ vanish.

The real part of the product is $16$ times an
element whose residue has trace one. The term
from $M_1 M_2$ after division has residue in
$\F_4$, while $x(x+x^2)$ has trace one by
$x+x^4=1$. Translating gives $16\mathcal O_F$,
since elements of odd trace generate a normal basis
in this unramified extension of degree four.
Here one can translate all the expressions since
$g(U_l)=U_{gl}/U_g$ and the $U_g$ are units of
$A_2$. This proves \eqref{eq:o140real}.

\paragraph{The two expectations.}
Use the integrality of $CW(a)$ for $a\in A_2$
as in Section~\ref{sec:oct140base}.
We may take $4\sqrt5$ by \eqref{eq:o140real},
so $4r_5$ is integral. Likewise use $8(f+\sigma f)$,
with no component at five. The real action sends
it to
\[
              8r_{35}(f+\sigma f)+4(1-r_{35}),
\]
so $4r_{35}$ is integral.
The bounds of Section~\ref{sec:oct140base}
now give exactly the three pairs in the table as
an upper list. The row $(a_i)$ of that section
is $\lambda$ times
\[
                 (8,6,-4,6),\quad(10,6,-6,6),
                         \quad(11,5,-5,5)
\]
respectively. All $b_i$ are odd since $a_i$ are
even and the numerators at the vacuum are units
by Lemma~\ref{lem:localentry}.

\paragraph{The finite test.}
Use \rankfile{checks/oct140real.py}{\nolinkurl{checks/oct140real.py}}. From the
$32768$ values of $U_h$ modulo $128$ in
Proposition~\ref{prop:oct140sign}, keep $1+U_h$
divisible by eight. For all $4096$ remaining values
\[
        L(u/v)\equiv32\bmod64,\qquad
 L(t)=t_0-7t_1+t_2-7t_3 ,
\]
by computing $u/v=Z(1+U_h)/(1-U_h)$.
For each $k=5,6,7$ enumerate $d,v$ modulo $16$
with the congruences already stated, including
$L(\lambda d/v)\equiv32\bmod\min(q,64)$.
For $r_5=-1/2$ require
$\sum(-1)^i d_i\equiv8\bmod16$, and for
$r_{35}=1$ require $d+\sigma d\equiv0\bmod16$,
by \eqref{eq:o140trace} and \eqref{eq:o140fix}.

Finally put $U_g=z+\lambda Z w$. For the indicated
real row $a/\lambda$ test all odd triples
$(B_0,B_1,B_2)$ modulo sixteen, with $B_3=B_1$.
Require for every $g$ that
\[
      \sum_{i=0}^3 \big((a_i/\lambda)\sigma^i z-
                          B_i\sigma^i w\big)
                                 \equiv0\bmod16.
\]
Indeed this is integrality of the vacuum entry of
$CW(U_g)$ with $B_i=\alpha b_i$ in the notation
of Section~\ref{sec:oct140base}. The quotient
$(g\beta)/\beta$ in $\mathcal O_F+\lambda Z\mathcal O_F$
modulo sixteen uses only $d,v$ modulo sixteen, since
the denominator after rationalization is an odd unit.
The counts of pairs before and after this test,
in the order of the three rows, are
\[
\begin{array}{c|rrr|rrr}
 k&0&1&2&0&1&2\\\hline
 5&2048&128&256&1024&128&0\\
 6&2048&0&128&1024&0&128\\
 7&4096&0&0&0&0&0
\end{array}
\]
The parity of $d$ in the surviving pairs is as stated.
\end{proof}
\section{An unramified prime on a full orbit}
\label{sec:octunram}

We record a support restriction independent of the field list.
Write $A_g$ for the induction positions, indexed by $G$,
and put $p_Y=S_{Y,0}>0$ for a simple of the center. Then
$S_{Y,A_g}=g(p_Y)$ and $p_Y\in K$ by the induction formula.

\begin{lemma}\label{lem:octunram}
In the situation of Theorem~\ref{thm:octthird}, let
$\ell\ge5$ be unramified in $K$ and $e=v_\ell(D)>0$.
The induction positions in the geometric block of the
vacuum at $\ell$ form a subgroup $H\le G$. There is a
nontrivial sign $\chi$ on $H$ such that
\[
      U_h\equiv\chi(h)\pmod{\ell\mathcal O_K}
               \qquad (h\in H).
\]
The local level divides $\ell^{2e}$. On every phase of
$T_\ell$ of order at least $\ell^{2e-1}$ one has
\[
                    h(p_Y)=\chi(h)p_Y\qquad(h\in H).
\]
Order $\ell^{2e}$ requires $|H|=2$.

In particular, if $e=1$, all modes $\eta$ with
$\eta|_H\ne\chi$ are fixed by $S_\ell$. On the
positions indexed by $H$, the compression of $S_\ell$
is
\[
                 I-\frac a\ell\chi\chi^{\mathsf t},
          \qquad a\in\Z,\quad 1\le a\le(\ell+1)/|H|,
\]
where we view $\chi$ as a column.
\end{lemma}

\begin{proof}
Write $C=S_\ell$ and let $\mathcal B$ be the block.
The complementary diagonals induce all translations
on induction, since $K$ is unramified at $\ell$.
They commute with $C$. By Lemma~\ref{lem:localentry},
membership of $A_g$ in $\mathcal B$ is equivalent to
$C_{A_g,0}\ne0$. Translation gives the subgroup assertion,
as well as the other cosets on induction.

All entries of $\ell^e C$ on the induction columns
are integers. Indeed the local diagonals fix these
positions, so this follows from Lemma~\ref{lem:localcolumns}.
For $Y\in\mathcal B$ put $x_h(Y)=\ell^e C_{Y,A_h}$
for $h\in H$. The vacuum value $x_1(0)$ is a unit
at $\ell$ and
\[
  U_h\equiv\frac{x_h(0)}{x_1(0)},\qquad
  x_h(Y)\equiv\frac{x_h(0)}{x_1(0)}x_1(Y)\pmod\ell.
\]
The first congruence follows at every place from
Lemma~\ref{lem:localentry} and symmetry. For the second,
compare the residue columns at $A_h,A_1$ in that lemma.
Both $\ell^e S_{0,A_h}$ and $\ell^e S_{0,A_1}$ are units.
Eliminating them using the vacuum coordinate gives
$x_h(Y)x_1(0)\equiv x_h(0)x_1(Y)$ in the residue field,
hence modulo $\ell$ in $\Z$.
Thus the first quotient gives a character of $H$
modulo $\ell$ by the cocycle identity. Symmetry and
translation give equal values at $h,h^{-1}$, so it is
a sign. Since $C$ fixes the sum of induction positions,
$\sum_{h\in H}x_h(0)=\ell^e$. As $|H|$ is a power
of two, the sign is nontrivial.

Fix a phase of order $\ell^k$, $k\ge1$. The local
diagonals carry it to $\varphi(\ell^k)/2$ distinct
phases by squaring. They preserve the Gram matrix of
the rows of $C$ on induction on these phases, since
they are signed permutations and fix the induction
columns. Consequently at every $Y\in\mathcal B$
on the phase,
\[
      \sum_{h\in H}x_h(Y)^2\le
                       \frac{2\ell^{2e}}{\varphi(\ell^k)}.
\]
Indeed each phase Gram matrix on the columns is
positive semidefinite and their sum is bounded by
the identity. It dominates the outer product of the
individual row on that phase.

For $k\ge2e-1$ the right hand side is at most
$2\ell^2/(\ell-1)$. Thus
$|x_h(Y)-\chi(h)x_1(Y)|<\ell$ for $h\ne1$, by
Cauchy--Schwarz. At $\ell=5$ equality would require
an integer of modulus $5/2$. The congruence gives
equality of the two entries up to the stated sign.
The same equality holds outside $\mathcal B$ since
both entries vanish. Applying the complementary Weyl
matrix, which preserves the phase, gives the assertion
on $p_Y$. Every occurring phase meets $\mathcal B$
since the global vacuum column is positive. At $k=2e$
the bound is $2\ell/(\ell-1)<3$, so $|H|=2$ since
$x_1(Y)\ne0$ there. Higher orders are impossible.

Finally let $e=1$. Each induction vector orthogonal
to $\chi$ on $H$ and supported there has $C$-image
on $T_\ell=1$. It is thus fixed by both upper and
lower unipotents and hence by $C$. Translate to all
cosets to obtain the mode assertion. The stated
matrix follows by symmetry and integrality of
$\ell C$ on induction. Here $a>0$ by the nonzero
off-diagonal entries and unitarity, and the upper
bound follows from the compression eigenvalue bound
$-1/\ell$ in \eqref{li:trivial}.
\end{proof}
\section{An adjacent pair at conductor 140}
\label{sec:oct140pair}

\begin{proposition}\label{prop:oct140pair}
Row $2$ of Proposition~\ref{prop:oct140real} is
impossible. The second rotation $V=S_2T_2^2S_2$
fixes all $h$-invariant induction vectors.
\end{proposition}
\begin{proof}
We write $C=S_2$, keeping the notation of
Section~\ref{sec:oct140real} for its compression.
For $V$ use the second rotation argument of
Section~\ref{sec:oct60base}, with $h$ in place
of the involution there. Thus the induction
compression is a symmetric circulant, real
on the $h$-invariant part and purely imaginary
on the other part. Write $v_5,v_{35}$ for its
two nonconstant real expectations.

\paragraph{The fixed subspace.}
We have $v_5,v_{35}\in\frac12\Z$. In fact both
$4\sqrt5$ and $8(f+\sigma f)$ of the preceding
section have squares in $2A_2$. Thus $VW(a)$
has even entries on induction for both inputs
by the second rotation parity. The same two
tests that gave $4r_5,4r_{35}\in\Z$ prove the
assertion. At $r_5=-1/2$ and at $r_{35}=1$
the respective modes are fixed by $V$ from the
local compression formulas of \eqref{li:trivial}.

If $r_5=-1/4$ and $v_5\le1/2$, the mass through
level two is at most $3/4$, as $v_5$ is this
mass minus that at the next level. In the proof
of Lemma~\ref{lem:octbinarycap} this gives
$s+t\le3/4$ and $s-t/2=-1/4$, whence $t\le2/3$.
The numerator for $2\widehat p_5+\widehat y_5$
is at most $1+t\le5/3$, already excluded in
Section~\ref{sec:oct140base}.
If $r_{35}=3/4$ and $v_{35}\le1/2$, then
$s+t\le3/4$ and $s-t/2=3/4$, so $s=3/4$, $t=0$.
Inverting the same combination gives
\[
 3\le\frac2{\sqrt5}+\frac{3\sqrt5+1}{2\sqrt{35}}
       +\frac2{\sqrt{28}}+\frac4{\sqrt{20}}
       +\frac2{\sqrt{140}}+10^{-10}<2.99 .
\]
This proves the fixed subspace assertion by unitarity.

\paragraph{A multiplication operator.}
Suppose row $2$ occurs. Now $q=64$ and
\[
       a_j=4a'_j,\qquad (a'_j)=(11,5,-5,5),
                \qquad b_0-b_2\equiv4\bmod8 .
\]
The last congruence is checked in
\rankfile{checks/oct140real.py}{\nolinkurl{checks/oct140real.py}} for every surviving
odd triple in row $2$, since $\alpha$ is odd.
Use the operator $B$ of Lemma~\ref{lem:localrotation}
at the induction label $A_h$.
On the positions $\sigma^j,\sigma^j h$ it has
diagonal entries $u_j\pm\mathrm i z_j$ with
\[
 u_j=\frac{a_j^2-b_j^2}{a_j^2+b_j^2},\qquad
 z_j=\frac{-2a_j b_j}{a_j^2+b_j^2}.
\]
Indeed all induction positions belong to the block
by Lemma~\ref{lem:localentry} and the odd $b_j$.

Write $w_j=e_{\sigma^j}+e_{\sigma^j h}$ on induction.
Since $V$ fixes $w_j$, its entries on row $\sigma^i$
at the two positions of $w_j$ are
\[
             \frac12\delta_{ij}\pm\mathrm i D_{j-i}/q .
\]
The $D_l$ are dyadic rationals with $D_1=D_3$.
The integral column $VBV^{-1}w_j$ has entry
$\delta_{ij}u_j-2D_{j-i}z_j/q$ at $\sigma^i$.
As $v_2(z_j)=3$, this gives $4\mid D_l$ for every $l$.

\paragraph{The adjacent pair.}
Each $w_j+w_{j+1}$ is fixed by both $V$ and $C$
since it has no component of conductor five.
Apply the parity of Lemma~\ref{lem:localrotation}
on this vector and read row $\sigma^i$, of twist
one. After multiplication by $q$ this gives
\[
 \sum_{t=j,j+1}\big(
 a_{t-i}(u_t^2-z_t^2)-2b_{t-i}u_t z_t
       +2D_{t-i}z_t-q\delta_{it}u_t\big)
                             \equiv0\bmod128 .
\]
Here $u_t\equiv-1\bmod32$,
$z_t\equiv-8a'_t/b_t\bmod64$ and
$u_t^2-z_t^2=1-2z_t^2\equiv1\bmod128$.
For the pairs and rows $(j,i)=(0,0),(1,0),(1,1)$
the sum of the first and last terms is zero modulo
$128$. Dividing the remaining congruence by $16$
we obtain
\[
     \sum_{t=j,j+1} a'_t(b_{t-i}+D_{t-i})/b_t
                                \equiv0\bmod8 .
\]
The first two pairs give $D_0/b_0\equiv D_1/b_1
\equiv D_2/b_2\bmod8$. Hence the last pair gives
$b_0/b_1\equiv b_1/b_2\bmod8$ after cancellation
of an odd factor. As odd squares are one modulo
eight this contradicts $b_0-b_2\equiv4\bmod8$.
\end{proof}
\section{Center moments in the multiquadratic field}
\label{sec:octmultisix}

\begin{proposition}\label{prop:octmultisix}
In Proposition~\ref{prop:octmultiunits}, $e=6$ implies $j=2$.
\end{proposition}

We give the argument for $q=2^6$, with the final test at $j=0$.
Use \rankfile{checks/octmultisix.cc}{\nolinkurl{checks/octmultisix.cc}}
with C++17 and assertions enabled. The preceding notation
$T=\Tr/4$, $\rho=1+x^3-4x$, $G=\F_2^3$ and
$\beta=4qp$ will be used throughout. Valuations in powers
of a uniformizer are denoted by $v_\pi$, so
$v_\pi(\rho)=1$ and $v_\pi(2)=4$.

\subsection{The lattice for the center dimensions}

Put
\[
 W=\sum_{g\in G}g(A_2),\qquad A'=\bigcap_{g\in G}g(A_2),
 \qquad L=\{b\in K_2:T(bW)\subset q\Z_2\}=\beta A'.
\]
For the equality, the condition for $A_2$ alone gives
$\beta A_2$ by trace duality. For $g(A_2)$ it gives
$g(\beta)g(A_2)=\beta g(A_2)$, since
$g(\beta)/\beta$ is a unit of $g(A_2)$ by the cocycle
identity. For each simple label $Y$ of the center, set
\[
  \alpha_Y=4q p_Y=\beta d_Y,\qquad
  U_g(b)=g(b)/b,\qquad U_g=U_g(\beta).
\]
As in Section~\ref{sec:octmultiseven}, the ideal of
$\alpha_Y$ is invariant under $G$, and every conjugate
of $\alpha_Y$ belongs to $\beta A_2$. Thus $\alpha_Y\in L$.
On induction the values are $g(\beta)$. Off induction
they have trace zero.

\paragraph{Projective tests.}
For $b=\beta$ or $\alpha_Y$ write $b=\rho^n z$
with $z$ a unit at two. When $n=j$, $z$ has residue
one, since $\beta/\rho^j$ has residue one and $A_2$ has
scalar residue. We will need projective classes of $z$
only for residue one. By Section~\ref{sec:octmultiunits}
we have $z=c u\epsilon^2$ for a rational $c$ odd at two
of either sign, a global unit $\epsilon$, and one of the
$512$ binary products $u$ of $\gamma_3=\sqrt3$,
$\gamma_5=-\sqrt5$ and the seven units $u_i$ there.
For $b=\beta$ the signature of $\rho^n u$ is constant,
and off induction it is nonconstant.

Write $b_\ell$ for the exponent of $\gamma_\ell$ in $u$.
Use the following three entries, each up to rational unit
scaling at its own prime:
\[
 \left(
 u^{33}\bmod16,\quad
 (u/\gamma_3^{b_3})^3\bmod3,\quad
 (u/\gamma_5^{b_5})^{15}\bmod5
 \right).
\]
Multiply by the subgroup generated in these same coordinates
by $(u_i^6,u_i^{18},u_i^{90})$. The resulting entries
cover $z\bmod16$ and, at $\ell=3,5$, the powers $3,15$
respectively of $(u/\gamma_\ell^{b_\ell})\epsilon^2$
modulo $\ell$. Indeed $z^{33}=z\bmod16$ for residue one.
The unit groups modulo $3,5$ have exponents dividing
$24,120$, respectively, by the ramification and residue
degrees in Section~\ref{sec:octmultianti}. Thus the
eleventh power of $(\epsilon^6,\epsilon^{18},\epsilon^{90})$
has the required exponents $66,6,30$. This triple
belongs to the indicated subgroup since its image is
two-primary and the $u_i$ together with $-1$ generate
a subgroup of odd index.

For $\beta$ multiply the odd entries by $\rho^{3j}$
and $\rho^{15j}$ and apply the negative-sign tests of
Section~\ref{sec:octmultianti} at both primes. This uses
Lemma~\ref{lem:octmultianti} and restores the sign for
$\gamma_\ell^{b_\ell}$ under each automorphism.
For $b$ off induction with $b_3=0$, multiply the
entry at three by $\rho^{3n}$ and require trace zero
modulo three. Indeed one can remove $c$ before using
the trace equation, and cubing preserves that equation
in characteristic three.

\paragraph{Orders.}
At $j=0$, the moment tests modulo sixteen of
Section~\ref{sec:octmultiunits} and the two negative-sign
tests leave $17280$ projective residues. The numbers of spans
at $16,32,64$ are $184,556,268$, by the same lifting
procedure. Generate and enlarge the orders as in
Section~\ref{sec:octmultinext}. Here are details of a
shortcut in this step. In powers of $\pi=x-1$, order the
binary places of $\mathcal O/\pi^h\mathcal O$ by valuation,
using $1,\phi$ in that order at each valuation. Use ordinary
leading-bit elimination with carries. For a true overorder
choose a new element with largest possible leading position
after reduction by the current order. We may take the
element in the maximal ideal, by scalar residue. Its double,
square and products with elements of the current order
of positive valuation lie in the current order, because they
have higher valuation. This gives an index-two extension
which is a ring. Its new leading position is occupied, and
the subsequent positions can be taken strictly decreasing.
The search tests these extensions by the binary equations of
Section~\ref{sec:octmultinext} and closure under multiplication.

At the end the dimensions of layers $i,h-1-i$ add
to two. Indeed multiplication followed by $T(\beta\,\cdot)$
gives a perfect pairing of the two full layers with values
in $(q/2)\Z_2/q\Z_2$ by the different, and the two
order layers are orthogonal. Equality then follows by
the index $2^h$. This permits pruning as soon as a pair
cannot reach the required dimensions. There are $1320$
orders, giving $472$ lattices $W$.

\paragraph{A parity test.}
Call a label odd if $d_Y$ is a unit at two.
Test for possible odd labels off induction by taking
$b\in L$ of trace zero and valuation $j$ and imposing
the projective tests above. If there is none, every
integer polynomial $f$ in the $U_g$ satisfies
\begin{equation}\label{eq:octsixpar}
       \Tr(p f(U))\equiv f(1,\ldots,1)\pmod2 .
\end{equation}
In fact the left side counts the induction summands,
with coefficients, in $f(A_g)$ in the center, by applying
the forgetful functor and taking the unit coefficient.
On reduction of its dimension, precisely those summands
give residue one.

Test \eqref{eq:octsixpar} on the representatives
$b$ of $L/2L$ with $v_\pi(b)=j$ and $T(b)\equiv q\bmod 2q$.
One such representative lies in $\beta(1+2A')$, so the ratios
and the multiplier in the trace may be replaced by $U_g(b)$
and $b/(4q)$ for that representative. Indeed $U_g\in A'$
by the cocycle identity, and all resulting differences
before taking $T/q$ lie in $2L$.
Modulo $2q$ form the additive span generated by $b$ under
multiplication by the $U_g(b)$. At every $a$ of a basis
of this span test $T(a)/q$ modulo two against the residue
of $a/\rho^j$. This tests all the monomials by linearity.
The absence of odd labels with failure of the parity test
excludes $211$ of the $472$ lattices.

\subsection{Orbit contributions to Verlinde sums}

For an integer polynomial $f$ the vacuum coefficient
in $f(A_g)$ gives
\[
       \sum_Y\alpha_Y^2 f(U(\alpha_Y))
                        \equiv0\pmod{2^M},\qquad
                      2^M=(4q)^2=2^{16}.
\]
Here $S_{Y,A_g}/S_{Y,0}=U_g(\alpha_Y)$, and the
vacuum is taken in the center. The same congruence holds
on retaining just the labels with $z$ of residue one.
Indeed the automorphism $4$ fixes $\rho$ and induces
squaring on the residue field. Hence $U_4(b)$ has residue
$\overline z$. Multiply $f$ by a sufficiently large
two-power of $1+U_4+U_4^2$, which is one modulo $2^M$
on the retained residue and zero on the others.

Group the values off induction into orbits up to sign,
with constant multiplicity as in Section~\ref{sec:octmultiseven}.
For a representative $b$ put $H=\{g:g(b)=\pm b\}$ and
$|H|=2^a$. Its contribution for one copy of the orbit is
\begin{equation}\label{eq:octsixmom}
    F_{a,f}(b)=2^{-a}\Tr\big(b^2 f(U(b))\big).
\end{equation}
The eight induction labels together give $F_{0,f}(\beta)$.
Use simultaneously the constant monomial and the words
in \rankfile{checks/octmultisix.cc\#L448}{\texttt{words}} in the \rankfile{checks/octmultisix.cc}{verifier}. A digit $g$ denotes
the factor $U_g-1$. Write $F_a$ for the resulting vector.
The span modulo $2^M$ of possible off-induction vectors
must contain $F_0(\beta)$. To allow for the unknown
$\beta$, pick one possible vector $v$ on induction and
adjoin the differences from $v$ of all possible induction
vectors. It is necessary that this enlarged span contain $v$.

\paragraph{Subspaces and lattices.}
The characters occurring in $b$ restrict to the same sign
on $H$. Take the whole set of characters with that restriction
and remove the trivial character. The subgroup on which the
resulting set agrees is still $H$, since the set contains
the actual support. This gives $43$ nonempty choices of set.
Intersect $L$ with each corresponding subspace. For
clarity, write $4b=\sum_i r_i\sqrt{d_i}$ in radicals
$d_i=1,5,3,15,2,10,6,30$ and likewise $4w=\sum_i s_i\sqrt{d_i}$
for $w$ in a basis of $W$. Use the equations
\[
                 \sum_i r_i s_i d_i\equiv0\bmod 8q .
\]
The $r_i$ are integral at two by the integral basis,
and the equations already force $b\in\mathcal O$ since
$q\mathcal O\subset W$. The check uses a triangular basis
for the rows $(s_i d_i)$ on the chosen coordinates, including
$8q$ times the coordinate rows, and applies the inverse to
$8q$ times the coordinate columns. For induction use all
eight coordinates. In a one-character subspace off induction,
\eqref{eq:octsixmom} on a lattice generator suffices by
homogeneity.

\paragraph{Finite evaluation.}
In every other subspace run through valuations $n\ge j$.
Intersect with $\rho^n\mathcal O$ and divide by $\rho^n$,
successively imposing the two residue bits. Only
\[
                       m=4(M-2+a)-2n>0
\]
need be used since $T$ takes $\mathcal O$ to $\Z_2$.
For induction take just $n=j$, $a=0$, and impose
$T(\rho^j z)\equiv q\bmod2q$. In either case take
residue one. Normalize one basis coefficient of $z$ to
one by odd scaling, which multiplies the moment vector by
an odd square. Explicitly, choose a basis with distinct
leading positions modulo eight by clearing each repeated
position with a two-power multiple of an earlier row.
The scalar leading row of valuation zero must have odd
coefficient. After normalizing this coefficient, the
other residue bit fixes the parity of the second row
of valuation zero if present. The trace condition on
induction is one more linear bit. This gives affine lattices
\[
                       z=z_0+\sum_i x_i v_i,\qquad
           x_i\in\Z_2,\qquad t_i=v_\pi(v_i)>0 .
\]

At $n=j$ split these into cosets constant modulo sixteen
and use the projective tests. For $n>j$ keep only the
necessary condition modulo eight from the $512$ products
and the group of sixth powers, ignoring signs. To implement
this efficiently, split by $z\bmod\rho^6$. There are $512$
occurring residues. In each, the allowed residues modulo eight
form one affine sublattice, checked by adjoining all differences
from one element and comparing cardinalities. The check imposes
that condition by binary elimination.

On each resulting affine lattice evaluate only the points
with nonnegative integer $x_i$ and
\[
                \sum_i\big(t_i x_i+4v_2(x_i!)\big)<m .
\]
Indeed in the convergent expansion of $z^2 f(U(\rho^n z))$
the coefficient of a monomial with exponents $k_i$ has
valuation at least $\sum_i t_i k_i$. This follows by
geometric expansion of the unit denominator, since the
automorphisms preserve valuation. A forward difference
of orders $x_i$ kills a monomial unless $k_i\ge x_i$ for
all $i$, and contributes a multiple of $\prod_i x_i!$.
After including $\rho^{2n}$, applying $T$ and multiplying
by $2^{2-a}$, all differences at the omitted indices
therefore vanish modulo $2^M$. The retained indices are
downward closed, so finite difference inversion and
continuity suffice. The same reasoning applies to the
differences from $v$ on induction.

The \rankfile{checks/octmultisix.cc}{verifier} uses coordinate precision $2^{20}$ for
lattice calculations. The successive divisions by $\rho$
leave at least $80-n$ uniformizer digits, more than the
required $m$ and the residue tests. In the moment evaluation
it removes $2^{\lfloor n/2\rfloor}$ from $\rho^{2n}$ first
and uses unsigned arithmetic modulo powers of two.
Finally the first $192$ monomials, counting the constant,
exclude $259$ lattices. All $377$ together exclude the
remaining two. This proves Proposition~\ref{prop:octmultisix}.%

\section{Signed orbits at three in conductor 60}\label{sec:oct60gain}

In the notation of Section~\ref{sec:oct60base} write
$\theta=\sigma^2$, $\rho=\theta\tau$ and
$H=\{1,\theta,\tau,\rho\}$. Thus $\rho$ generates
inertia at three, with fixed field $\Q(Y)$.
Use $d=2^{1+h/4}$ and $q=dp$.

\begin{proposition}\label{prop:oct60gain}
Among the orders admitting square class $1791$ the signed orbit test below
excludes $304$ of the $379$ choices at $h=16$ and
$66$ of the $78$ at $h=20$.
\end{proposition}

The test uses
\rankfile{checks/oct60gain.py}{\nolinkurl{checks/oct60gain.py}}
and \rankfile{checks/oct60gain.cc}{\nolinkurl{checks/oct60gain.cc}}
with the order calculation of Section~\ref{sec:oct60base}.
We give the argument and the complete tests.

\subsection{A factor of two}

Let $\mathcal B$ be the geometric block of the vacuum
in the center at three. Put
\[
    \alpha_Z=d S_{Z,0},\qquad w_Z=(1+\theta)\alpha_Z .
\]
All $\alpha_Z$ belong to $K$ since $\alpha_Z/q$
is the dimension of the forgotten object.
We have $S_{Z,A_g}=g(\alpha_Z)/d$, by
Galois symmetry on the positive induction orbit.
In particular the ratios $g(\alpha_Z)/\alpha_Z$
are algebraic integers by Verlinde and units by norm.

The induction sum $I_H=\sum_{g\in H}e_{A_g}$
is fixed by the local group at three. Indeed the
mode of conductor five and the constant mode are
fixed there by Section~\ref{sec:oct60base} for this
square class. Hence for $T_3(Z)\ne1$,
\[
     \Tr_{K/\Q(\sqrt5)}(\alpha_Z)=0,\qquad
     \theta w_Z=w_Z,\qquad \rho w_Z=\tau w_Z=-w_Z.
\]
For $Z\in\mathcal B$ the residue of the unit part
of $\alpha_Z$ at three is nonsquare in $\F_{81}$,
and its valuation in powers of $s$ is odd.
To see this, put $b=\alpha_Z/q$.
Character congruence on the $A_g$ gives
$g(b)/b\equiv1$ in the residue field for every $g$.
Taking $g=\rho$ first gives even valuation for $b$
in powers of $s$. On removing a rational power of
three the remaining unit has residue in $\F_3$.
Now apply the square class calculation to $q$.
In particular
\begin{equation}\label{eq:oct60gain-tau}
            \tau\alpha_Z\ne-\alpha_Z\qquad(Z\in\mathcal B).
\end{equation}
Otherwise the unit part after division by a power
of $s$ would be fixed by $\tau$, which acts by the
ninth power on $\F_{81}$. Every nonzero element
of $\F_9$ is square in $\F_{81}$.

\begin{lemma}\label{lem:oct60gain}
Suppose $w_Z\in4\mathcal O$ for all $Z\in\mathcal B$
with $T_3(Z)\ne1$. If
\[
                   (1+\theta)(q-\rho q)\notin8\mathcal O,
\]
then at least one such label has
$\rho\alpha_Z=-\alpha_Z$ and $w_Z\notin8\mathcal O$.
\end{lemma}
\begin{proof}
Take the subgroup of diagonal matrices generated by
the local diagonals at $-1$ at three and at five,
inducing $\rho$ and $\theta$ on $K$. These commute
with the local group at three, act on induction
through $H$ and are signed permutations on all
labels. If a diagonal over $g$
takes $e_Z$ to $\epsilon e_{Z'}$, then
$\alpha_{Z'}=\epsilon g(\alpha_Z)$ by Galois
symmetry. The restrictions here are involutions,
so taking the inverse gives the same field action.

The column $w=dS(e_0+e_{A_\theta})$ is fixed by
the local lower unipotents. Expressing the diagonal
$D_3(-1)$ as a word in upper and lower unipotents
and telescoping, we obtain
\[
       (D_3(-1)-1)w=\sum M(T_3^b-1)w
\]
with $M$ local group elements. Their entries are
integral at two by Theorem~\ref{thm:localintegral}.
In the vacuum row only $Z\in\mathcal B$ with
$T_3(Z)\ne1$ contribute, by the block projector
property. The left entry is $(1+\theta)(\rho q-q)$.

Group each sum on the right by diagonal orbits.
For an orbit meeting $\mathcal B$ take a representative
$Z$ in that block. The whole orbit has the same
$T_3$-phase. If $w_Z\in8\mathcal O$ its contribution
vanishes modulo eight. Otherwise, suppose first
that the stabilizer acts with positive sign.
Choose signs $\epsilon_{Z'}$ on the orbit so that
the diagonals permute the signed coordinate vectors.
Then
\[
           \sum_{Z'}\epsilon_{Z'} M_{0,Z'}=0 .
\]
Indeed applying $M$ to the sum of the signed vectors
gives an invariant column with equal entries on
the four induction coordinates in $H$. Their sum
is zero since $M$ fixes $I_H$ and the orbit is off
induction. As $w_{Z'}=\pm\epsilon_{Z'}w_Z$,
all the signed values agree modulo eight, giving
zero contribution again.

There must therefore be a stabilizer element with
negative sign, over some $g$ with
$g(\alpha_Z)=-\alpha_Z$ and $g(w_Z)=-w_Z$.
Only $\tau,\rho$ can occur and
\eqref{eq:oct60gain-tau} excludes $\tau$.
\end{proof}

\subsection{The norm test}

For an order $A_2$ form the lattice
\[
 L=\{a\in\mathcal O:\Tr_{K/\Q(\sqrt5)}a=0,\quad
          \Tr(a\textstyle\sum_g gA_2)\subset d\Z_2\}.
\]
Here $\mathcal O$ is the maximal order at two.
The lattice $L$ contains $\alpha_Z$ for $T_3(Z)\ne1$, since
$g(\alpha_Z)/q$ is a signed forgotten dimension
and $\Tr(p A_2)\subset\Z_2$.
For clarity, a basis before the absolute trace
congruences is
\[
 x,x^3,x^5,x^7,\quad
 7-10x^2+2x^4,\quad22-23x^2+x^6 .
\]
These six elements have relative trace zero and
are independent modulo two.

\begin{proof}[Proof of Proposition~\ref{prop:oct60gain}]
Use the following checks.
\begin{enumerate}
\item Generate $q$ up to an odd scalar modulo eight
in class $1791$ with residue one. Here the residue
field of $A_2$ is prime by Section~\ref{sec:oct60base}.
Keep $\Tr(q),\Tr(qU_gU_l)\equiv0\pmod {16}$.
The $64$ remaining representatives all satisfy
$(1+\theta)(q-\rho q)\notin8\mathcal O$.

\item Test that all $\alpha_Z$ in the lemma belong
to $2\mathcal O$. First require the image of $L$
modulo two to be zero or generated over $\F_2$
by one element of residue one in $\F_{16}$.
For the latter case generate the possible unit
classes modulo eight, up to odd scalar, as in
Section~\ref{sec:oct60base}. Use products
$sY^b\prod u_i^{e_i}$ with binary exponents and
the same square multipliers as there. Require the
unit part at three to be nonsquare.
Omit products with constant sign on the embeddings
or sign given up to a constant by the mode of
conductor five, since the relative trace is zero.
Adjust to residue one and generate the lifts to
eight. Require that none belong to $L+8\mathcal O$.

\item Check $(1+\theta)(L\cap2\mathcal O)
\subset4\mathcal O$. Now the lemma supplies
$\alpha_Z=2s z$ with $z\in\Q(Y)$ integral at two
and $(1+\theta)\alpha_Z\notin8\mathcal O$.
In particular $z\notin2\mathcal O$ since
$\theta$ acts as $\tau$ on $\Q(Y)$, trivially
modulo two. Put $j=2v_2(z)\in\{0,1\}$.
The norm $N=N_{\Q(Y)/\Q}(z)$ satisfies
\[
             N/4^j\equiv5\text{ or }7\pmod8 .
\]
Indeed the ideal of $z$ is Galois invariant,
and only two and five ramify. Hence
$N=4^j\delta5^k c^4$ for $\delta=\pm1$ and
$c\in\Q$ odd at two. Since three is inert,
the unit part of $N$ is $-1$ modulo three,
by the nonsquare unit part of $z$. Thus
$\delta(-1)^k=-1$, proving the congruence.

\item Require that no such $z$ pass the norm test.
Use the basis $1,Y,Y^2,Y^3$ at two of the quartic
field and impose $2s z\in L$. Indeed $Y$ generates
the maximal real cyclotomic order of conductor
twenty. Take coefficients $0,\ldots,7$ on the
resulting lattice basis. This suffices, since
changing $z$ by $8z'$ with $z'$ integral at two
changes the norm by a factor congruent to one
modulo eight. Each conjugate of $8z'/z$ has
valuation at least $5/2$ and the norm ratio is rational.
\end{enumerate}
For the orders admitting class $1791$ at $h=16,20$,
the second test holds in $355,78$ cases, respectively.
All of these pass the third test and $304,66$ pass
the fourth, giving the exclusions.
\end{proof}
\section{Exclusion of the field of conductor 140}
\label{sec:oct140seven}

\begin{theorem}\label{thm:oct140seven}
The field $\Q(2\cos(\pi/10),\sqrt7)$ is impossible
in the even norm case of Theorem~\ref{thm:octthird}.
\end{theorem}

We apply the signed orbit argument of
Section~\ref{sec:oct60gain} at seven. This time
the prime which supplies the orbit is inert in the
quartic field of conductor twenty. The resulting
quartic norm condition forces a real element into
the order at two, contradicting the second rotation.

Use $Y,Z,\sigma,h,F$ of Section~\ref{sec:oct140base}
and put
\[
   \theta=\sigma^2,\qquad \tau=\theta h,\qquad
   H=\{1,\theta,\tau,h\}.
\]
Thus $\tau$ generates inertia at seven and fixes $Y$.
Write $\mathcal O=\mathcal O_F[Z]$ at two. By
Propositions~\ref{prop:oct140sign}, \ref{prop:oct140real}
and~\ref{prop:oct140pair} we have class $4$, with
\[
 \begin{array}{c|c|cc}
 \text{row}& k&r_5&r_{35}\\\hline
 0&5,6&-1/2&3/4\\
 1&5&-1/2&1
 \end{array}
 \qquad
 \beta=2q p=u+Zv,\qquad q=2^k,\quad \lambda=q/16 .
\]
In dyadic calculations alone we may multiply $\beta$
by an odd scalar to put $v_0=1$, using the normal
basis of Section~\ref{sec:oct140real}. Then
$v\equiv(1,3,1,3)\bmod4$ and $u=\lambda d$ with
$d$ even. We write $\operatorname{tr}$ for the trace
on $F$ and $\Tr$ for absolute trace on $K$.

\subsection{The block at seven}

The valuation of $\beta$ in powers of $Z$ is odd
and its unit part has nonsquare residue in $\F_{7^4}$.
Indeed use the representative $YZ u_2u_3u_4u_5$.
The corresponding sum of the five residue bits
after removing $Z$ is three in
\rankfile{checks/oct140base.py}{\nolinkurl{checks/oct140base.py}}.
The rational and square factors preserve the assertion.

Since $\sigma$ fixes $Z$ and acts by Frobenius or
inverse Frobenius on the residue field, the order of
the residue of $U_\sigma=\sigma\beta/\beta$ has
two-part $16$. Here $v_2(7^4-1)=5$ and
$v_2(7^i-1)=1$ for $i=1,3$.
Thus the residue field of $A_7$ contains $\F_{49}$.
It separates the two cosets of $H$ on induction.
Hence the sum $I_H$ of the four coordinate vectors
on $H$ is fixed by the local group at seven, as in
Section~\ref{sec:oct60base}.

For a center label $B$ put
\[
              x=x_B=2q S_{B,0},\qquad
              w_B=(1+\theta)x_B .
\]
The ideal of $x$ is invariant since $g(x)/x$ is a
character value at $A_g$ as in
Section~\ref{sec:oct60gain}. Also $g(x)/\beta\in A_2$
for every $g$, since the Galois action gives signed
forgotten dimensions. Denote by $\mathcal B$ the
vacuum block at seven and consider
\begin{equation}\label{eq:o140sevenB}
            B\in\mathcal B,\qquad T_7(B)\ne1 .
\end{equation}
Then $T_2(B)=1$. Moreover $x$ has odd valuation
in powers of $Z$ and nonsquare unit part at seven.
Indeed $b=x/\beta$ satisfies $g(b)/b\equiv1$ in
the residue field for every $g$, by congruence on
the $A_g$. Use $\tau$ to see that the valuation
of $b$ is even. After removal of a rational power
of seven its residue belongs to $\F_7^\times$.

Write $x=U+ZV$ with $U,V\in F$, integral at two.
The $B$-entry of $S I_H$ is zero, since the
complementary Weyl operator preserves the $T_7$-phase.
In particular
\begin{equation}\label{eq:o140sevenTr}
   \Tr_{K/\Q(\sqrt5)}x=0,\qquad
   \theta U=-U,\qquad w_B=Z(V+\theta V).
\end{equation}
We also have
\begin{equation}\label{eq:o140sevenH}
                             h x\ne-x .
\end{equation}
Otherwise the unit part obtained on dividing $x$
by the odd power of $Z$ would be fixed by $h$,
whose residue action is the $49$-th power.
This would give a square.

\subsection{The trace calculation at two}

\begin{lemma}\label{lem:oct140sevenL}
For every $B$ in \eqref{eq:o140sevenB} one has
\[
             2\lambda\mid U,\qquad
             \theta V\equiv V\bmod4 .
\]
In row $1$ one has $q\mid U$.
In row $0$, if $\theta V=V$, then
$U_0\equiv U_1\bmod 4\lambda$.
\end{lemma}
\begin{proof}
In both rows the residue of $V$ is scalar modulo two.
In fact $\beta$ has residue one and $A_2$ has prime
residue field, while $U$ is divisible by $\lambda$
by trace duality against $16\mathcal O_F\subset A_2$.
Here we use $\Tr(x A_2)\subset 2q\Z_2$.

\paragraph{Row $0$.}
Write $U=\lambda(a,b,-a,-b)$,
$V=(c,d',e,f')$. Test the trace against
$U_g=r+\lambda Zs$, $g\in G$, giving
\[
        \operatorname{tr}\big((U/\lambda)r+7Vs\big)
                              \equiv0\bmod16 .
\]
Include the three congruences that the four
coordinates of $V$ agree modulo two.
For each $k$ and each of the $1024$ residue pairs
of row $0$ in Proposition~\ref{prop:oct140real}
the row lattice of these forms on $(a,b,c,d',e,f')$,
including $16\Z^6$, has the same triangular basis
\[
 \begin{pmatrix}
 4&4&2&2&6&6\\
 0&8&0&0&0&0\\
 0&0&4&0&4&8\\
 0&0&0&4&0&12\\
 0&0&0&0&8&8\\
 0&0&0&0&0&16
 \end{pmatrix}.
\]
This check and the two finite checks below use
\rankfile{checks/oct140seven.py}{\nolinkurl{checks/oct140seven.py}}. To obtain the
row for $U_g$ use the trace matrix with first row
$(19,-1,-16,-1)$ on each half and take the differences
of the opposite coefficients in the first half.
As in Proposition~\ref{prop:oct140real}, $r,s$
modulo sixteen need only the normalized pair modulo
sixteen.
Rows three and four give $c\equiv e$, $d'\equiv f'$
modulo four since the four entries have common parity.
The first two rows give $a,b$ even. If $c=e$ and
$d'=f'$, then $a+b\equiv0\bmod4$ as well, as required.

\paragraph{Row $1$.}
Write $W$ for the induction vector of the mode of
conductor five, with entries $(-1)^i$ at
$\sigma^i,\sigma^i h$. The projection of $S_2 W$
to $T_2=1$ is $-W/2$ since the compression $-1/2$
is extremal, as in Section~\ref{sec:oct140base}.
Since $(SW)_B=0$ by \eqref{eq:o140sevenTr}, we have
$(S_*W)_B=0$ for the odd Weyl operator $S_*$.
Now $e_0+e_{A_h}-W/4$ is fixed by $S_2$, since
$r_{35}=1$. Applying $S$ and taking the same
entry shows that $U/q$ is integral at two.

In the normalization above, $u\equiv4l\sqrt5\bmod32$
for $l$ odd, by \eqref{eq:o140fix} and
\eqref{eq:o140trace}. Also $v^2\equiv5\bmod8$.
Since $\sigma(x)/\beta\in A_2$,
\[
        \tfrac12\Tr(x\sigma(x)/\beta)\equiv0\bmod32 .
\]
Substitute $x\equiv ZV\bmod32$ and rationalize
the denominator with respect to $h$. After dividing
by four and removing an odd scalar this gives
$\operatorname{tr}(\sqrt5 V\sigma V)\equiv0\bmod8$.
Write $V=s+2t$ with $s=0,1$. The constant and
linear terms have zero trace because $\sigma\sqrt5=-\sqrt5$.
Thus $\operatorname{Tr}_{\F_{16}/\F_2}(\bar t^3)=0$.
This trace is $(\bar t+\bar t^4)^3$, whence
$\bar t\in\F_4$, proving the congruence on $V$.
\end{proof}

\subsection{A forced stabilizer}

\begin{lemma}\label{lem:oct140sevenS}
All $x_B$ in \eqref{eq:o140sevenB} belong to
$2\mathcal O$. There is at least one such $B$ with
\[
                 \tau x_B=-x_B,\qquad
                 w_B\notin8\mathcal O .
\]
\end{lemma}
\begin{proof}
If $V$ has odd scalar residue, $x$ is a unit at two.
Compute the simultaneous images of the nine
generators $Y,Z,u_1,\ldots,u_7$ in the following
four groups.
\begin{enumerate}
\item units modulo four at two, up to odd scalar,
after raising to the fifteenth power,
\item signatures, up to simultaneous reversal,
\item valuation at seven in powers of $Z$, modulo two,
\item quadratic character of the unit part at seven.
\end{enumerate}
These images generate a group containing the data
for $x$. Use \eqref{eq:o140square} for the
invariant ideal with $j=0$, allowing either sign
for the rational scalar. All groups used after
taking the indicated power have two-power order,
so the odd index for the units suffices.
The fifteenth power kills the residue group
at two and is invertible on the product of the
residue-one group and the other three groups.
For each generator it suffices to use exponents
zero through three, since a residue-one element
squares to one modulo two.

There are $4096$ simultaneous images. Require
odd valuation and nonsquare unit part at seven.
By Lemma~\ref{lem:oct140sevenL}, modulo four at two
require a representative
\[
                  Z(1,j,1,j),\qquad j\in\{1,3\},
\]
in the normal basis. Only two images remain.
Their signatures are the constant and the
conductor-five sign, up to reversal. Both are
constant on each coset of $H$, impossible by
\eqref{eq:o140sevenTr}. Thus $V$ is even.
By the same lemma all the $w_B$ belong to
$4\mathcal O$.

Now
\[
   (1+\theta)(\beta-\tau\beta)
                   =2Z(v+\theta v)\notin8\mathcal O
\]
by $v\equiv(1,3,1,3)\bmod4$ up to odd scalar.
Apply the argument of Lemma~\ref{lem:oct60gain}
to $w=2q S(e_0+e_{A_\theta})$. We give the details
of the transfer. At seven the column is fixed by
the lower unipotents, so
\[
       (D_7(-1)-1)w=\sum M(T_7^b-1)w
\]
by telescoping a word in upper and lower unipotents.
Each $M$ is integral at two by
Theorem~\ref{thm:localintegral}. In the vacuum
row only \eqref{eq:o140sevenB} contributes, and
the left side is nonzero modulo eight.

The local diagonals at $-1$ at five and seven
induce $\theta$ and $\tau$. They commute with $M$
and $T_7$ and act by signed permutations. On an
orbit meeting \eqref{eq:o140sevenB} we can start
at such a label. If its stabilizer acts with positive
sign, choose signs $\epsilon_{B'}$ making the sum
of the signed coordinate vectors invariant. The
image of this sum under $M$ has identical entries
on $H$, which sum to zero since $M$ fixes $I_H$
and the orbit is disjoint from induction. Hence
$\sum_{B'}\epsilon_{B'} M_{0,B'}=0$.
As $w_{B'}=\pm\epsilon_{B'}w_B$ and $4\mid w_B$,
the contribution is zero modulo eight. There must
therefore be an orbit with $w_B\notin8\mathcal O$
and a negative stabilizer acting through $g\in H$.
It has $g x_B=-x_B$ and $g w_B=-w_B$.
Since $\theta w_B=w_B$ and \eqref{eq:o140sevenH}
excludes $h$, we obtain $g=\tau$.
\end{proof}

\subsection{The quartic norm and a real element}

\begin{proof}[Proof of Theorem~\ref{thm:oct140seven}]
Take the label supplied by Lemma~\ref{lem:oct140sevenS}.
Now $\theta V=V$, $w_B=2ZV$, and
\[
          z=\frac{x}{2Z}=\frac V2+\frac{U}{2Z}
                                  \in\Q(Y).
\]
Put $b=V/2\in\Q(\sqrt5)$. This is a dyadic unit,
since $V\notin4\mathcal O$ and two is inert in
$\Q(\sqrt5)$. Hence $z$ is a dyadic unit as well.

The rational norm $N=N_{\Q(Y)/\Q}(z)$ is of the
form $\epsilon 5^j c^4$, $\epsilon=\pm1$,
with $c\in\Q$ odd at two. In fact the ideal of $z$
is invariant, and only two and five ramify in the
quartic field. At the inert prime seven the unit
part of $z$ has nonsquare residue, since that of
$x$ does and the scalar $2$ has square residue.
Thus the unit part of $N$ is nonsquare modulo
seven. Both $-1$ and $5$ are nonsquares there, so
$\epsilon(-1)^j=-1$ and
\begin{equation}\label{eq:o140sevenN}
                           N\equiv5,7\bmod8 .
\end{equation}
But
\[
        N=N_{\Q(\sqrt5)/\Q}\left(b^2-\frac{U^2}{28}\right).
\]
If $8\mid U$ this is an odd square modulo eight.
Lemma~\ref{lem:oct140sevenL} therefore leaves only
row $0$, $k=5$. Write
\[
      U=4(a_0,a_1,-a_0,-a_1),\qquad
      V=2(b_0,b_1,b_0,b_1).
\]
By the last assertion of that lemma $a_0,a_1$
have common parity, necessarily odd.
Also $b_0,b_1$ have opposite parity.
Indeed if $\bar b=1$, then
$(U/4)^2/(7b^2)$ has residue one in $\F_4$,
of trace zero over $\F_2$. Taking the norm
of $1-4(U/4)^2/(7b^2)$ would give one modulo eight.

We finish by showing that $A_2$ contains a real
element $2l$ with $\bar l\in\F_4\setminus\F_2$.
For the same $1024$ pairs of row $0$ at $k=5$
write $U_g=r_g+2Z s_g$ as before. The $r_g$
are scalar modulo four, and the $s_g$ generate
modulo sixteen the rows of
\[
        \begin{pmatrix}
          2&2&6&6\\
          0&4&0&12\\
          0&0&8&8\\
          0&0&0&16
        \end{pmatrix}.
\]
Writing $x/\beta=r+2Zs$, the vector $s$ belongs
to this same lattice. To check the last inclusion
it suffices by linearity to take
\[
 (a_0,a_1,b_0,b_1)=(1,1,0,1),(2,0,0,0),(0,2,0,0),
                      (0,0,1,1),(0,0,0,2)
\]
since $a_0,a_1,b_0+b_1$ are odd.
Thus from $x/\beta\in A_2$ we can subtract
a combination of the $U_g$, then an element
of $32Z\mathcal O_F\subset A_2$, to leave a
real element congruent to $r$ up to a scalar
modulo four. As $r\equiv2b/v\bmod4$ and
$v\equiv1\bmod2$, subtraction of an integer
gives the asserted $2l$.

By Proposition~\ref{prop:oct140pair} the second
rotation fixes every $h$-invariant induction vector.
Applying its parity as in Section~\ref{sec:oct60base}
to $2l$ (with the Frobenius translate on the
second rotation side), we find that
$S_2 W(4l^2)$ has even entries on induction.
But $l$ agrees modulo two with a conjugate of
$\phi=(1+\sqrt5)/2$, so $4l^2$ agrees modulo
sixteen with the corresponding conjugate of
$6+2\sqrt5$. On real inputs from $16\mathcal O_F$
the induction entries are even by the row
$(8,6,-4,6)/16$ of Section~\ref{sec:oct140real}.
Since $r_5=-1/2$, the vacuum entry must therefore
agree with $6\pm\sqrt5$ modulo two, a contradiction.
\end{proof}
\section{A second sign vector in a proper subfield}\label{sec:octsignpair}

We record a consequence of integrality when some
modes of the second rotation vanish. Use the
hypotheses and notation of Theorem~\ref{thm:octthird},
writing $G$ multiplicatively.
Put
\[
    v=\sum_X \nu_2(X)d_X=y/p\in A,\quad
    E_i=y_i^2/p_i,\quad \tau(x)=\Tr(px).
\]
Thus $v\ne0$, $\tau(v)=1$, $\tau(v^2)=8$ and
$E_*=8-E_0$.

\begin{proposition}\label{prop:octsignpair}
The degree of $y$ is four or eight. In degree four,
write $L=\Q(y)=K^\theta$. Then
\[
  a=v\theta(v)\in A\cap L,\quad [\Q(a):\Q]\le2,\quad
  \tau(a)=8,\qquad E_i=a_i p_{i\theta}.
\]
All $a_i$ are positive and the ideal of $a$ in
$\mathcal O_K$ is a square. If $\Tr A\subset2\Z$
then $a\in2A$.
\end{proposition}
\begin{proof}
For $g\ne1$ fixing $y$ we have $g(v)=v/U_g\in A$.
Put $a(g)=v g(v)$. Then
\[
 a(g)_i=\frac{E_i}{p_{ig}}=\frac{E_{ig}}{p_i}<1568
\]
since one of these denominators is greater than
$1/196$. All values are positive, hence also greater
than $1568^{-7}$ by the norm. Two distinct such
elements $g,h$ are impossible. Indeed $a(g)/a(h)=
h(p)/g(p)$ has a conjugate greater than
$2^{1024}/196$.

For $g=\theta$ the displayed identities give
$\tau(a)=8$ by summation, and $a=v^2/U_\theta$.
If $a$ generates $L$, put $Q(t)=N_{L/\Q}(t-a)$.
The polynomial
\[
         \Tr_{L/\Q}\left(2y\frac{Q(t)}{t-a}\right)
\]
has integral coefficients since
$\Tr_{L/\Q}(2ya^m)=\tau(va^m)\in\Z$.
Evaluating at $a$ gives the nonzero algebraic
integer $2yQ'(a)$. Its conjugates have absolute
value at most $6\cdot1568^3$, and at the identity
at most $2^{-512}$ times this bound, since
$|y_i|\le\sqrt{8p_i}$. Its norm would be less than
one. This proves the degree assertion.

Finally $v^2\equiv\sum_X d_X^2=D\bmod 2A$.
When $\Tr A$ is even, $D\in2A$ by
$\tau(Dx)=\Tr x$ and the self-duality of $A$.
\end{proof}

\begin{corollary}\label{cor:octsignpair}
Assume $[L:\Q]=4$ and $\Tr A\subset2\Z$.
Either $a=8$ or, for a quadratic conductor $d$
in $L$, write
\[
       u=a/2=(m+n\sqrt d)/2,\qquad
             m,n\in\Z,\ n\ne0 .
\]
Then
\[
 0<u_i\le\frac{8}{1-1/\sqrt d},\qquad
 n\sqrt d\,\widehat p_d=8-m,\qquad
 n\sqrt d\,\widehat y_d=2l-m,\qquad
                    l=\tau(vu)\in\Z.
\]
Moreover $l\equiv\tau(u^2)\bmod2$.
\end{corollary}
\begin{proof}
Use $\tau(u)=4$ and the mode bound
$|\widehat p_d|\le1/\sqrt d$.
The formula at $y$ follows by taking the trace
of $yu$. In the simple basis the scalar product
with $v$ agrees modulo two with the squared norm.
\end{proof}
\section{Center moments at conductor forty}\label{sec:octforty}

\begin{proposition}\label{prop:octforty}
For $K=\Q(\zeta_{40})^+$ in Theorem~\ref{thm:octthird},
\[
                  v_2(D)\in\{5/2,3,7/2,4,9/2,5,11/2\}.
\]
\end{proposition}

We give the finite verification in
\rankfile{checks/octforty.cc}{\nolinkurl{checks/octforty.cc}} with arithmetic in
\rankfile{checks/octforty.hpp}{\nolinkurl{checks/octforty.hpp}}, using C++17 with
assertions enabled. We first obtain a bound from the
ordinary order, then use moment congruences from the
center to remove the largest remaining valuation.

\subsection{The order and the unit classes}

Put $T_i=\zeta_{40}^i+\zeta_{40}^{-i}$ and $\phi=T_4$.
Use the integral basis
\[
             1,\phi,T_1,T_3,T_5,T_7,T_2,T_6,
                  \qquad T_5=\sqrt2.
\]
Indeed this is a rearrangement of the triangular
power basis through $T_7$. Write $G=C_4\times C_2$,
indexing $i+4l$ by the exponent $17^i21^l$ on
$\zeta_{40}$. The conductors of the nontrivial
modes are $5,8,20,20,40,40,40$.
There is one place above two and one above five,
each of ramification index four and residue degree
two. Put $\mathcal O=\mathcal O_K\otimes\Z_2$,
$T=\Tr/4$. The different at two is $4\mathcal O$
by the conductor-discriminant formula.

The expectation of $S_2$ at five is less than one.
Otherwise $\widehat y_5=-\widehat p_5$ and inversion
of $2p+y$ as in Section~\ref{sec:octthird} gives
\[
 3-10^{-9}
 \le 1/\sqrt5+2(1/\sqrt8+2/\sqrt{20}+3/\sqrt{40})
 <2.998 .
\]
As in Section~\ref{sec:octmultibase}, the ordinary
order $A_2$ thus has scalar residue. Set
\[
 q=2^e,\qquad \beta=4qp,\qquad
 j=v_\pi(\beta)\in\{0,1,2,3\},\qquad
 h=v_2([\mathcal O:A_2])=4e-j>0 ,
\]
where $\pi=\phi+T_1+T_7+T_2$ has norm $-4$.
The formula for $h$ and the conductor $\pi^h\mathcal O$
follow from $A_2^\vee=pA_2$ for the ordinary trace.
We have $v_2(D)=2+e-j/4$.

Let $r=-T_6$ of norm $25$. The eight units
\[
 -1,\ -\phi,\ -T_1,\ -T_3,\ \phi+T_1+T_7,\ -1-T_5,\
 -1+\phi-T_1+T_3+T_5-T_7,\ -\phi-T_5
\]
are a basis modulo squares. Indeed $r$ and the
last seven units have independent square classes in
$(\mathcal O/4\mathcal O)^\times$. The squares of
the $256$ sums of basis elements with coefficients
zero or one exhaust the squares modulo four.
Comparing them with the $255$ nonempty subset
products gives no match. Also $-1$ is a square
modulo four since $T_1^{12}\equiv-1\bmod4$,
and is a nonsquare in the real field. Apply the
unit theorem.
The real signs in the calculation can be obtained by
isolating the roots of $T_8-T_4+1=0$ in the variable
$T_1$, or by the usual half-angle formulas.
Since $\beta$ is a $d$-number, up to a positive
rational scalar it is a product of
\[
 \pi^{j\bmod2}(\sqrt2)^{\lfloor j/2\rfloor},\qquad
        r^a\ (0\le a<4),\qquad\text{a unit}.
\]
Every unit has norm one, since this holds for the
displayed basis modulo squares. As $N_K(\pi)=-4$,
total positivity excludes odd $j$.

Write $\beta=bw$ with $b=1,\sqrt2$ for $j=0,2$
respectively. The unit $w$ at two has residue one,
since $g\beta/\beta=U_g\in A_2^\times$.
For $m=16$ dividing $q$ take $w$ modulo $m$ up to
odd scalar. For each admissible square class take the
$33$rd power of the chosen representative and multiply
by the subgroup generated by sixth powers of the
listed units. This covers the residues since the
exponent of the principal units modulo $16$ divides
$32$, and $33$ removes the residue component of order
three. Retain
\begin{equation}\label{eq:octfortytwo}
 T(\beta)\equiv T\big((g\beta)(l\beta)/\beta\big)
                 \equiv0\pmod m\qquad(g,l\in G).
\end{equation}
These are the trace tests on $1$ and $U_g U_l$.

At $j=0$ all survivors have even $a$ and square
unit. This is impossible since the rational trace
form $\Tr(p X^2)$ would have Hasse invariant $-1$
at five. Indeed $K=\Q(r)(\sqrt2)$ and this form
would be isometric to $B\perp2B$ for a scalar multiple
$B$ of the quartic trace form. Its determinant in
dimension four has odd valuation at five, by tame
total ramification. As $-1$ is a square at five,
the Hasse invariant of the sum is
$(2,\det B)_5=-1$. The simple basis gives invariant
one.

For $j=2$ keep one representative per span of the
$\pm gw$ modulo $m$. This is sufficient even when
lifting. If the actual unit gives the same span,
take the corresponding combination of its translates
to give the selected representative modulo $m$.
Its ratio to the original unit lies in $A_2$ by the
$U_g$ and is a unit there. Thus after this replacement
the trace dual and all the required inclusions are
preserved. At the next modulus try all lifts up to
odd scalar, imposing just \eqref{eq:octfortytwo}
and again retaining one per span. The numbers at
$16,32,64$ are $232,480,0$.

It remains to remove $q=32$, $j=2$. For each of
the $480$ representatives generate the order by
the conductor and the $U_g$, then take successive
extensions of index two up to index $2^h$ in
$\mathcal O$. Keep scalar residue, closure under
products and $T(\beta A_2 A_2)\subset q\Z_2$.
These steps suffice as in Section~\ref{sec:oct48}.
Explicitly each proper suborder of the sought order,
containing the conductor, can be enlarged inside
that order by a single index-two step. Take the
last power of its ambient maximal ideal not contained
in the suborder, and adjoin one element of that power
outside it. Its double, square and products with
the maximal ideal are already in the suborder.
We get $208$ orders.

\subsection{A moment test on the whole center}

Write $A_g$ for the induction label corresponding to
$g$, with $A_0=1$. For a simple label $Z$ of the
positive center put
\[
              x_Z=4q S_{0,Z}=\beta d_{FZ}.
\]
All these entries are in $K$. The Galois permutations
take them to one another up to sign, and
\[
         \chi_Z(A_g)=\frac{S_{A_g,Z}}{S_{0,Z}}
                        =\frac{g x_Z}{x_Z}.
\]
Indeed the Galois sign at the vacuum is positive
by total positivity of $p$. The ratios are algebraic
integers and hence units, by their norms. In particular
$x_Z$ is a $d$-number. On induction we get the eight
translates of $\beta$. Elsewhere $T(x_Z)=0$, since
the multiplicity of the unit in $FZ$ is zero.
For every label, writing $x=x_Z$,
\begin{equation}\label{eq:octfortyspan}
       T(xL)\subset q\Z_2,\qquad
       L=\sum_{g\in G}g A_2,\qquad
       v_\pi(x)\ge j.
\end{equation}
This follows by applying the trace-dual condition
to every conjugate. Among the $208$ orders there
are $112$ minimal spans $L$ under inclusion, and
it suffices to use these in \eqref{eq:octfortyspan}.

For a multiset $I$ of one to four nonidentity elements
of $G$ let
\[
           f_I(x)=x^2\prod_{g\in I}(g x/x-1).
\]
Then
\begin{equation}\label{eq:octfortymoment}
 \sum_Z f_I(x_Z)\equiv0\pmod{(4q)^2}
\end{equation}
by the coefficient of the unit in
$\prod_{g\in I}(A_g-1)$. We may restrict this sum to
labels with $g x/x\equiv1\bmod\pi$ for all $g$.
Indeed multiply the product by
$\prod_{g\in G}(1-(A_g-1)^{3\cdot 2^a})$
and let $a$ tend to infinity in the dyadic topology.
This restriction retains induction.

The induction contribution is $\Tr f_I(\beta)$.
Elsewhere group the entries up to sign in $G$-orbits,
with constant multiplicity by the signed permutations.
For one such entry let $H=\{g:gx=\pm x\}$ and
$n=8/|H|$. Its orbit contributes, per copy,
\begin{equation}\label{eq:octfortycharge}
                         \frac n8\Tr f_I(x).
\end{equation}
Here $G$ is abelian, and changing the sign of $x$
does not affect the function.

We give details on the finite verification that
\eqref{eq:octfortymoment} fails. Work modulo
$2^{14}=(4q)^2$ on the charges
\eqref{eq:octfortycharge}, using $n=8$ on induction.
For each $L$ the \rankfile{checks/octforty.cc}{program} finds a linear combination
of the $329$ charges which is zero off induction
and a fixed nonzero residue on induction. Triangular
reduction supplies a trial combination, which is
then tested on all the nodes described below. If
necessary, a failed test is used as an additional row
in the reduction. Only the last exhaustive test is
needed to verify the contradiction.

Use \eqref{eq:octfortyspan} and $T(x)=0$ off induction,
adding $gx=\epsilon(g)x$ for each possible subgroup
$H$ and sign character $\epsilon$ on it. On induction
use $T(x)=q$ and $k=v_\pi(x)=j$.
At $k=j$ we also test real signs. In fact the class
of $(x/\pi^j)^{33}$ modulo four up to odd scalar
determines all real signs up to simultaneous reversal.
Indeed odd rational scalars are squares modulo four
and the exponent $33$ preserves square classes.
The independence above therefore recovers the
parities of the exponents of $r$ and the seven
units other than $-1$. For the sign table enumerate the $33$rd powers of products
of $r^a$, $a=0,1,2,3$, and the unit representatives,
times the subgroup of sixth powers. The $8192$
resulting classes each give just one sign pattern
up to reversal. Keep constant sign on induction.
Off induction exclude constant sign by trace zero
and check compatibility with $\epsilon$.

Solve the linear congruences on $x$ modulo $2^{16}$
by elementary operations. Split each resulting coset
by successive binary digits of the coefficients of
its generators, always choosing a generator of least
valuation. We may stop when the coset has the form
\[
 x=x_*+\sum_i z_i a_i,\qquad k=v_\pi(x_*),\qquad
       d_i=v_\pi(a_i)-k>0 ,
\]
going on to $d_i\ge8$ at $k=j$ for the sign test.
Now the valuation, signs when used, and the restriction
after \eqref{eq:octfortymoment} are constant.
At $k\ge28$ omit the orbit since each summand is
already divisible by $2^{14}$. Arithmetic modulo
$2^{16}$ suffices throughout. In the ratios divide
both arguments by $\pi^k$ before inversion.
A perturbation by $2^{16}\mathcal O$ changes $f_I$
by an element of $\pi^{64+k}\mathcal O$, more than
sufficient even after taking the charge.

On each remaining coset it suffices to test the nodes
$z_i\in\Z_{\ge0}$ with
\[
      \sum_i \big(d_i z_i+4v_2(z_i!)\big)
                       <4(15-v_2(n))-2k.
\]
Indeed expand the denominator in the convergent
geometric series at $x_*$. The coefficient of
$z^u$ in $f_I$ has valuation at least $2k+\sum d_i u_i$
at $\pi$. In the binomial basis the coefficient
at index $z$ uses only $u_i\ge z_i$, with the
additional factors $z_i!$. Since $T$ is integral,
all omitted coefficients in the charge are zero
modulo $2^{14}$. The indicated nodes form a lower
set, so the remaining binomial coefficients are
determined by the values there by finite differences.
The exhaustive passes use $1\,789\,816$ nodes in
all and leave no span. This proves Proposition~\ref{prop:octforty}.%

\subsection{All eight conjugates of the second rotation}

\begin{proposition}\label{prop:octfortyfield}
For each of
\[
       K=\Q(\zeta_{40})^+,\quad \Q(\zeta_{60})^+,\quad
                     \Q(\sqrt2,\sqrt3,\sqrt5),
\]
the second rotation $y$ generates $K$.
\end{proposition}
\begin{proof}
Suppose otherwise. Use Proposition~\ref{prop:octsignpair}
and Corollary~\ref{cor:octsignpair}, with
$\theta$ the involution fixing $y$.
Indeed the traces in each ring of integers are even,
as seen for instance from the integral bases in the
corresponding field calculations.
Write $a=m+n\sqrt d$, $P=\widehat p_d$.
In the rational case use $m=8$, $n=P=0$ with
the radical term zero. In either case
$m+n\sqrt d\,P=8$.

Let $p^\pm=(p\pm\theta p)/2$. Set
$R=\sum_{\eta(\theta)=-1}|\widehat p_\eta|^2$.
Since $y^2=a((p^+)^2-(p^-)^2)$, Parseval gives
\[
 \sum_{\eta(\theta)=1}|\widehat y_\eta|^2
 \ \ge\ 16-m(1-P^2)-(m+|n|\sqrt d)R.
\]
Indeed on the two fibers of the quadratic character
the sums of $p^+$ are $(1\pm P)/2$. Cauchy--Schwarz
gives
$8\sum_i a_i(p_i^+)^2\ge
\tfrac12\sum_\pm(m\pm n\sqrt d)(1\pm P)^2$,
also valid with the rational convention.

Use $|\widehat y_\eta|\le\sqrt{(4,d_\eta)/d_\eta}$
and $|\widehat p_\eta|\le1/\sqrt{d_\eta}$.
If $\widehat y_5=0$, use instead
$|\widehat p_5|\le3/(4\sqrt5)$ by $H(1,1/4)$ in
Section~\ref{sec:octthird}. In all cases the bound
on $|\widehat p_5|$ by $1/\sqrt5$ is strict.
Indeed equality gives
$\widehat y_5=-\widehat p_5$ by $H(10,1)$.
At forty and one hundred twenty this contradicts
inversion of $2p+y$ at zero since
$1/\sqrt5+\sum_{2\mid d_\eta}2/\sqrt{d_\eta}<2.998$.
At sixty a positive $\widehat p_5$ is impossible by
inversion of $p$, since
$\sum_{d_\eta\ne1,5}1/\sqrt{d_\eta}<1.39$.
A positive $\widehat y_5$ is impossible by inversion
of $y$, since the other two nontrivial modes fixed
by $\theta$ give at most $2/\sqrt{12}+2/\sqrt{15}<1.10$.

Thus $|8-m|\le |n|$, strictly at five.
With $m>|n|\sqrt d$ and $m^2\equiv d n^2\bmod4$,
the nonrational possibilities $(m,|n|)$ are
\[
\begin{array}{c|l}
5 &(8,2),(7,3),(9,3),(10,4)\\
8 &(8,1),(6,2),(8,2),(10,2),(10,3),(12,4)\\
12&(8,1),(8,2),(10,2)\\
24&(8,1),(10,2)\\
40,60&(8,1).
\end{array}
\]
For even $d$, if $|8-m|=|n|$, then
$\widehat y_d=0$ by $H(1,\pm1/2)$. Discard such a
pair whenever the two other nontrivial modes fixed
by $\theta$ have bounds for $|\widehat y|$ summing
to less than $.99$, again by inversion of $y$.

The table gives the contradiction, specifying $\theta$
by the three nontrivial conductors of $K^\theta$
and taking $d$ among the quadratic conductors there.
For each row bound $R$ by the sum of $1/d_\eta$
over the four omitted modes, replacing $1/5$ by
$9/80$ when five is omitted. In the lower bound
substitute $P^2=(8-m)^2/(d n^2)$ for each
remaining nonrational pair and include the
rational alternative $8-8R$.
The first column gives the conductor of $K$.
\[
\begin{array}{r|r|c|c|c}
 &K^\theta&R\text{ at most}&
 \text{left at most}&\text{right greater than}\\\hline
 40&5,8,40&.15&1.8&3.65\\
   &5,20,20&.20&1.6&2.71\\
   &5,40,40&.25&1.4&1.76\\\hline
 60&5,12,60&7/30&1.6&2.07\\
   &5,15,15&.20&4/3&2.71\\
   &5,20,20&7/30&1.6&2.07\\\hline
 120&5,8,40&.15&1.8&3.65\\
    &5,12,60&.20&1.6&2.71\\
    &5,24,120&.25&1.4&1.76\\
    &8,12,24&13/80&2&3.19\\
    &8,60,120&21/80&1.6&1.70\\
    &12,40,120&71/240&22/15&3.58\\
    &24,40,60&79/240&4/3&2.81
\end{array}
\]
\end{proof}
\section{Two orders and the mode of conductor five}
\label{sec:oct60pack}

Continue Section~\ref{sec:oct60gain}. For $a,b\in\{0,1\}$
let $H(a,b)$ have the following basis in $\mathcal O$ at two.
\[
\begin{gathered}
 1,\quad4x+12x^3+4x^5+8x^7,\quad2x^2+8a x^5+6x^6,\quad
 16x^3+8x^5,\\
 4x^4+8b x^5+4x^6,\quad16x^5,\quad8x^6,\quad16x^7.
\end{gathered}
\]
\begin{proposition}\label{prop:oct60pack}
At $h=20$ neither $H(0,0)$ nor $H(1,1)$ is possible.
\end{proposition}

We give the tests in
\rankfile{checks/oct60pack.py}{\nolinkurl{checks/oct60pack.py}}
and \rankfile{checks/oct60pack.cc}{\nolinkurl{checks/oct60pack.cc}}.
Put $C=S_2$, $V=V_2$, $q=64p$, $\theta=\sigma^2$ and
$\rho=\tau\theta$. Use the induction labels $g=\sigma^j\tau^h$
in order $2j+h$ and write $I,W$ for their constant and
sign columns, the latter with entries $\eta_g=(-1)^j$.
Put
\[
 E=e_0+e_\tau,\qquad U=E-e_\theta-e_\rho,\qquad
 \delta=(1+\tau)(1-\theta)q.
\]

\subsection{The induction entries}

Both orders have prime residue field. Lift $q$ of residue
one modulo $32$ up to odd scalar as in
Section~\ref{sec:oct60base}, requiring
$\Tr(qA_2)\subset64\Z_2$. Only class $1791$ occurs.
For $H(0,0)$ we find
\[
            \delta\equiv16\pmod{32},\qquad
                      q[0]\equiv4\pmod8,
\]
where $[0]$ takes the constant coordinate in the power basis.
In particular $2(SU)_0$ is not integral at two.

Use the two local rows of Section~\ref{sec:oct60low},
with the same bounds, vacuum valuation and $r_5\ne1$.
For $H(0,0)$ omit $r_{15}=-1/2,1$ and $v_{15}=-1$.
In each of these cases $P C U=r_{15}U$ for $P=P_1$
by Section~\ref{sec:oct60gram}, since
$(t_{15}+r_{15})/2=r_{15}^2$.
The odd Weyl factors commute with $P$ and are integral
at two, contradicting the preceding nonintegrality.

The remaining row pairs satisfy
\[
  r_5=0,\quad v=v_5=\pm1,\quad
      |s_{20}|\in\{1/8,3/8\}.
\]
Write $c_g=64 C_{g,0}=X_j+\mathrm i(-1)^h Y_j$.
All $X_j$ are multiples of four and all $Y_j$ odd.
Thus every induction label lies in the geometric
vacuum block $\mathcal B$ at two. The counts, including
all signs, and the remaining restrictions used are
\[
\begin{array}{c|r|c|c}
 A_2&\#&r_{15}&v_{15}\\\hline
 H(0,0)&67840&0,1/2&0,1\\
 H(1,1)&74240&-1/4,1/4,3/4&\ge-1/2 .
\end{array}
\]

\subsection{Two short supports}

Write $CW=J+H$ on the phases $1,-1$ if $v=1$, and
$\mathrm i,-\mathrm i$ if $v=-1$. By
Section~\ref{sec:oct60axis} these columns are supported
off induction, each of squared norm four.
They have integral entries since $\sqrt5\in A_2$,
$Cw(\sqrt5)=\sqrt5 CW$ is integral at two, and the
entries of $CW$ are real dyadic rationals.
All three columns are fixed by $C^2$.
We also use $J,H$ for their supports.

For $Z\in\mathcal B$ put $A_Z(g)=64 C_{Z,g}$ and
$\lambda_i(Z)=C_{Z,i}/C_{Z,0}$.
Use the same off-induction rows and translates up to
sign as in Section~\ref{sec:oct60gram}, now with
scale $64$ in place of $16$. Indeed $32\mathcal O\subset A_2$
so these entries are Gaussian integers, also by
Lemma~\ref{lem:localadjoint}. On each support list
multisets of orbits with $k_Z=A_Z W/64\ne0$ and
$\sum k_Z^2=4$. Thus the cost at five is $4096$,
using $8192$ times the squared norms in the Gram
table. For clarity the cost bounds at the other modes
are given here, equally for the two phases.
\[
 \begin{array}{c|cc|ccc}
   &\multicolumn{2}{c|}{15}&12&20&60\\
   v&H(0,0)&H(1,1)&&&\\\hline
   1&4096&5120&2048&2048&2048\\
  -1&2048&3072&4096&3584&4096
 \end{array}
\]
These follow directly from the table, subtracting the
induction contribution on phase one and using
$t_{15}\le(1+v_{15})/2$. In the search an orbit of
size one has only the mode at five, and one of size
two has no mode at fifteen or twenty. Indeed the sign
on the stabilizer is $\eta$, so an occurring character
divided by $\eta$ factors through the quotient.

\subsection{Parity at the vacuum}

Use the integral column $w=(I+W)/2$. We have
\[
       2C^{-1}w=I+J+H,\qquad 2V^{-1}w=I+vW
\]
since $C$ fixes $I$ and $V$ acts on $W$ by $v$,
by equality of norms in the compression.
Apply Lemma~\ref{lem:localrotation} at $w$ and
take the vacuum entry. The input and output have
dyadic phase one, so take the square root to be one
on induction. For $j=\tau,\sigma,\sigma\tau$ this gives
\[
 \sum_{Z\in J\cup H} k_Z A_Z(0)\lambda_j(Z)^2
 \equiv\sum_g\left((1+v\eta_g)64 V_{0,g}\lambda_j(g)
                    -c_g\lambda_j(g)^2\right)\pmod{256}.
\]
Indeed multiplying the parity by $128$ gives the displayed
modulus. Both sides are Gaussian rationals, so we
test real and imaginary parts separately. Compute each ratio
by cancelling the power of two in the Gaussian norm of
its denominator. Reversing the sign of a row changes the
signs of $k_Z$ and $A_Z(0)$ together.

For $H(0,0)$ exclude a pair also if there is
$h\in\{\theta,\rho\}$ with $\lambda_h=1$ throughout
both supports. Indeed, on the block take the diagonal
$f(Z)=S_{Z,0}/C_{Z,0}$, zero elsewhere. It is the
character of the inverse of $b_0$ in the ideal of
Lemma~\ref{lem:localverlinde}. Thus
$C\operatorname{diag}(f)C^{-1}$ is integral at two
by Verlinde and removal of the odd factors.
Subtracting rows $0,h$ on the input $w$ requires
\[
       \sum_g(1-\lambda_h(g))\,gq\equiv0\pmod{128}.
\]
The left side is always $64$ modulo $128$. Here are
details of this small check. A basis $b_0',\ldots,b_7'$
of $64 H(0,0)^\vee$ for the trace pairing is
\[
 \begin{gathered}
 4+8x^4+8x^6,\quad x+3x^3+x^5,\quad 8x^2+8x^6,\quad
 8x^3,\\16x^4+16x^6,\quad 2x^5,\quad32x^6,\quad4x^7 .
 \end{gathered}
\]
Check the pairings and the index $2^{20}$.
The first two coefficients of $q$ are odd by $q[0]$
and its unit residue. Test $b_0'+b_1'$ and the
directions $2b_0',2b_1',b_2',\ldots,b_7'$.
For $r+\mathrm i u$ test $r+s u,2u$, since
$\mathrm i-s$ is divisible by two.

For $A_2=H(a,a)$ we give the size of either list of
supports, the number of distinct triples of right sides,
and the number of ordered pairs of supports before and
after parity, omitting common periods as above.
\[
 \begin{array}{c|r|r|r|r}
   (a,v)&\#J&\text{triples}&\text{before}&\text{after}\\\hline
   (0,1)&50&1&960&1\\
   (0,-1)&88&1&2275&0\\
   (1,1)&51&2&2601&0\\
   (1,-1)&90&2&8100&0
 \end{array}
\]
For the unique pair the rows on $J$ are, up to sign,
the four translates of
\[
                   (24,24,-8,-8,-8,-8,-8,-8).
\]
Thus $CU$ on $J$ has two real entries of modulus one
and no other nonzero entry. As $J$ is on phase one,
this exhausts
\[
       \|P C U-r_{15}U\|^2
            =4\left((t_{15}+r_{15})/2-r_{15}^2\right)\le2
\]
by $r_{15}=0,1/2$ and $t_{15}\le1$. Thus $2P C U$
is integral. Applying the odd Weyl factors again
contradicts the nonintegrality of $2(SU)_0$ at two.
This proves Proposition~\ref{prop:oct60pack}.%

\section{Multiplication at the highest dyadic level}
\label{sec:octlastdiag}

A sparse set of modes at the highest level gives
congruences on the dimensions of \emph{all} simple
objects of the center. We use the full modular
matrix in this argument.

\begin{lemma}\label{lem:octlastdiag}
In the situation of Theorem~\ref{thm:octthird},
let the dyadic twist have order $2^a>1$ and let $P$ be
the orthogonal projection
\[
        P=S\operatorname{diag}
        (\mathbf1_{\operatorname{ord}(T_2)=2^a})S^{-1}.
\]
Write $r(g)=P_{0,A_g}$. For a character $\eta$ of $G$
let $m_\eta$ be the squared norm of the projection
of the unit induction vector of type $\eta$ by $P$.
Put $E=\{\eta:m_\eta>0\}$. Then
\[
                r(g)=\frac18\sum_{\eta\in E}m_\eta\eta(g).
\]
For every simple of the center of dimension $d$,
there is a symmetric matrix $M$ on $G$ over $K$ with
rows supported in Fourier modes $E$, satisfying
\begin{align*}
     M_{g,h}&=g(M_{1,g^{-1}h}),\\
     M_{1,h}&\equiv2r(h)(d+h(d))\pmod{\mathcal O_K\otimes\Z_2}.
\end{align*}
Here $1$ denotes the group identity.
Write $H$ for the subgroup on which all the
characters in $E$ have the same value, necessarily
a sign by complex conjugation, and $m=\sum m_\eta$.
Then
\[
 (1-m/2)d\ \in\
 (K^H\otimes\Q_2)+(\mathcal O_K\otimes\Z_2).
\]
If $E$ consists of a single character of mass $m$, then
\[
             (1-m/2)d\ \in\ \Q_2+\mathcal O_K\otimes\Z_2 .
\]
In particular mass $1/2$ requires
$d\in\Z_2+4(\mathcal O_K\otimes\Z_2)$.
\end{lemma}

\begin{proof}
Galois conjugation of $S$ acts by signed permutations
of the columns, preserving the order of the dyadic
twist. Hence $P$ is rational. It is real symmetric,
and applying Galois symmetry instead on the rows
shows that it commutes with the signed permutations.
On induction these act by translations without signs,
so the compression is a symmetric convolution,
giving the formula for $r$. The columns of induction
types outside $E$ are killed even before compression.
Equivalently one can calculate the masses by projecting
$S_2$ applied to the induction vectors onto the primitive
phases. Indeed the odd factors commute with this
phase projection and taking the inverse Weyl matrix
only introduces duality.

Write $B=\operatorname{diag}(S_{Z,X}/S_{Z,0})_Z$
for the chosen simple $X$. Put $V=1-2P$.
Choose a positive integer $b$ congruent to $2^{a-1}$
modulo $2^a$ and zero at all odd factors of the level.
Then $V=ST^bS^{-1}$, so $VBV^{-1}$ is integral
by Theorem~\ref{li:frob}, applied to the local
lower unipotent and the diagonal of character values. Thus
\[
                4PBP\equiv2(PB+BP)\pmod{\text{integral entries}} .
\]
Restrict the left side to induction to obtain $M$.
Since $B_{A_g,A_g}=g(d)$, this proves the congruence.
The support follows from the outer projections.
Conjugating the character values in $B$ permutes them
according to the same Galois permutations as above,
with signs cancelling. This gives the first equality
and proves that the entries lie in $K$.

For $g\in H$ and $\eta\in E$ we have
$P e_{A_g}=\eta(g)P e_0$. Consequently
$g(M_{1,1})=M_{g,g}=M_{1,1}$, so $M_{1,1}\in K^H$.
The vacuum entry of $VBV^{-1}$ is
$(1-4r(1))d+M_{1,1}$. This proves the last claims
since $4r(1)=m/2$ and $H=G$ for a single character.
\end{proof}

\begin{corollary}\label{cor:octlastdiag}
At conductor forty and $v_2(D)=e+3/2$ with $e\ge2$,
let $\tau$ have exponent $21$. The primitive
dyadic phases cannot be supported on modes
taking a common sign at $\tau$ with total
mass $1/2$ or $3/2$.
\end{corollary}
\begin{proof}
Use $j=2$ and $\beta=\sqrt2\,w$ of
Section~\ref{sec:octforty}. Reduce the unit calculation
there to modulus four, retaining
\eqref{eq:octfortytwo} at four. The $32$ projective
residues of $w$ give just
\[
                 \sqrt2+1,\qquad \sqrt2+T_2+T_6
                          \pmod{2\mathcal O}.
\]
This small reduction is included in
\rankfile{checks/octforty.cc}{\nolinkurl{checks/octforty.cc}}.
The automorphism $\tau$ negates the
four odd-indexed $T_i$ and fixes the remaining basis
vectors. Hence $v_2(w-\tau w)=3/2$. But
the simple induction object $A_\tau$ has dimension
$U_\tau=-\tau(w)/w$, so $v_2(1+U_\tau)=3/2$.
In particular $v_2(1-U_\tau)=1$ and
\[
      v_2(U_\tau-\tau U_\tau)
       =v_2(U_\tau-U_\tau^{-1})=5/2 .
\]
In either case in the statement,
Lemma~\ref{lem:octlastdiag} requires
$U_\tau\in(K^\tau\otimes\Q_2)+4\mathcal O$.
Since $(1-\tau)\mathcal O\subset 2\mathcal O$
this gives a contradiction.
\end{proof}
\section{Dyadic valuation fifteen halves at conductor 120}
\label{sec:octmultisecond}

\begin{proposition}\label{prop:octmultisecond}
In Proposition~\ref{prop:octmultisix}, suppose $e=6$,
so that $j=2$. Put $\delta=8-2\sqrt3+2\sqrt2-3\sqrt6$.
Then $p=c\delta'\epsilon^2$ for a positive rational $c$,
a global unit $\epsilon$ and one of the following $\delta'$.
The second column bounds the number of dyadic orders.
In the third column we count orders in this upper list for
which the signed stabilizer below is necessary.
\[
\begin{array}{c|rr}
 \delta'&\text{orders}&\text{signed stabilizer required}\\\hline
 \delta&18&15\\
 \delta(5-\sqrt5)/2&22&18
\end{array}
\]
In particular every $U_g$ is a square in the unit group.
\end{proposition}

We use the binary group and notation of
Section~\ref{sec:octmultisix}. In particular $1\in G$ flips
$\sqrt3$ and the identity of $G$ is $0$. The verifier is
\rankfile{checks/octmultisecond.cc}{\nolinkurl{checks/octmultisecond.cc}}.

\paragraph{The moment test.}
Run the tests of Section~\ref{sec:octmultisix} with $j=2$.
In the parity test divide by $\rho^2$ to read residues and
form the ratios using $g(\rho^2)/\rho^2$.
The numbers of projective residues at sixteen, spans at
$16,32,64$, orders and lattices $W$ are
\[
              35840,\quad 462,1872,2840,\quad 1781,1433 .
\]
The parity test excludes $601$ lattices. The first $192$
moments exclude another $721$, and the full test excludes
$67$ more. Each of the $44$ remaining lattices comes from
only one order.

Take again all induction choices for $z=\beta/\rho^2$
modulo sixteen from the affine lattices in the moment
test. Number the binary products $u$ of
Section~\ref{sec:octmultisix} by the sum of the selected
powers of two, starting at $2^0$ for $\gamma_3$ and ending
at $2^8$ for $u_7$. For each of the $44$ lattices the
number is fixed, either $280$ or $286$. Multiplying these
products by $\rho^2$ gives the two displayed values of
$\delta'$, respectively. Square roots for the ratios
$g(\delta')/\delta'$ at $g=1,2,4$ are
\[
 2x+5x^2+2x^3,\qquad -3-5x+4x^2+3x^3,\qquad
 1\ \text{or}\ \phi ,
\]
where the last choice follows the order of the table.
This proves the square assertion by the cocycle identity.

\subsection{A signed transfer at three}

The projection to three in the projective tests supplies
extra information. For a number $b$ with invariant ideal
and integral valuation at three, write $r_3(b)$ for its
cube modulo three after removal of the valuation by a
rational power of three. Take the class up to a common
scalar in $\F_3^\times$. Here cubing kills the nilpotents
and acts bijectively on each residue field. Put
\[
 H=\{g:g(r)=\pm r\},\qquad r=r_3(\beta),
\]
where the sign is required to be common at both primes.
In case $280$ one obtains $H=\{0,1,4,5\}$ and the
negative sign occurs at $4,5$. In case $286$ one has $H=G$.

Let $\mathcal B$ be the geometric block of the vacuum
at three. The vector $I_H=\sum_{g\in H}e_{A_g}$ is fixed by
the local group. In fact induction labels in a common
block agree modulo the maximal ideal on all $A_l$, so the
values of $g(U_l)$ agree there. As in
Lemma~\ref{lem:octmultianti}, the difference of their
indices belongs to $H$. Thus $I_H$ is obtained by projecting
the fixed induction sum onto a union of blocks. The same
applies to every translate of $I_H$.

For $Y\in\mathcal B$ with $T_3(Y)\ne1$, set
$\alpha=\alpha_Y=4q p_Y$. Then
\[
   \alpha\in L,\qquad \sum_{g\in H}g(\alpha)=0,\qquad
                    r_3(\alpha)=r .
\]
Indeed the local group fixes $I_H$ and the complementary
Weyl matrix preserves $T_3$-phases, giving the sum.
Furthermore $g(\alpha/\beta)/(\alpha/\beta)$ has
residue one for every $g$, by the character congruence in
$\mathcal B$ on the induction classes. Inertia $1$ gives
even valuation in powers of $\sqrt3$ for $\alpha/\beta$.
After removing a rational power of three the unit residues
are the same scalar in $\F_3^\times$, by applying all
the automorphisms at a single place. This proves the
last assertion since $\beta$ has integral valuation at three.

Use a group of diagonal matrices inducing $H$ on $K$,
with component at three either $1$ or $-1$. Such lifts
exist by the conductors, and they commute with the local
group at three. A signed stabilizer means that for at least
one of these $Y$ an element of this group takes
$e_Y$ to $-e_Y$. Its image $h$ then satisfies
$h(\alpha_Y)=-\alpha_Y$, so $h(r)=-r$.

Write $\iota=1\in G$. We claim
\begin{equation}\label{eq:octmultisecondtransfer}
 \iota(\beta)-\beta\in
    \sum_{Y,\,g\in H}\Z_2\,(g(\alpha_Y)-\alpha_Y)
           +\sum_{Y\ \text{with signed stabilizer}}\Z_2\,\alpha_Y .
\end{equation}
Here $Y$ ranges over the labels just specified.
As in Section~\ref{sec:oct60gain}, $4q S e_0$ is fixed by
the local lower unipotents. Expressing $D_3(-1)$ as a word
in upper and lower unipotents and telescoping gives the
left side in the vacuum row as a sum of
$M_{0,Y}(T_3(Y)^a-1)\alpha_Y$ with $M$ local group elements.
The coefficients are integral at two. Group the terms by
diagonal orbits. A signed orbit with positive stabilizer
admits a signed permutation basis on its support for which
the action is unsigned. The sum of the vacuum-row
coefficients with those signs is zero, since the sum of
the signed vectors is invariant, $M$ commutes with the
diagonals and fixes $I_H$, and the phase is constant.
The signed values on this orbit are translates of the
representative $\alpha_Y$. Orbits can be taken whole since
$M_{0,Y}=0$ outside $\mathcal B$. This gives the first sum.
With negative stabilizer one can also use the representative
itself. Finally the coefficient extension is unnecessary.
For any rational $2$-adic linear form on $K_2$ integral on
the generators on the right, apply the corresponding
linear combination of all embeddings to the word identity.
Indeed the translated identities use the same coefficients,
by starting at $4q S e_{A_g}$. This proves the desired
lattice inclusion by duality.

\paragraph{Checking the inclusion.}
Use the subspace $S$ of modes nontrivial on $H$ and put
$L_S=L\cap S$ as in Section~\ref{sec:octmultisix}.
When testing modulo $2^b$, we may use the following
upper list for the allowed $\alpha$ in a given subspace.
Through a chosen cutoff $l$, intersect $L_S$ with
$\rho^n\mathcal O$, divide by $\rho^n$, and for $2\le n<l$
list the units $z$ of this lattice modulo sixteen.
On a basis of valuations $t_i$, coefficients modulo
$2^{\max(0,\lceil(16-t_i)/4\rceil)}$ suffice.
Use the projective tests of Section~\ref{sec:octmultisix},
requiring nonconstant signature, $b_3=0$ and
$r_3(\rho^n z)=r$. To allow arbitrary unit residues,
multiply $z$ by $(1-\phi)^{2k}$, $0\le k<3$, for
residue one. Undo the same factor in the cube at three.
Take one lift per successful residue, and include the
whole tail $L_S\cap\rho^l\mathcal O$. Here $l\le8$,
so the differences between lifts are in the tail.
The same calculation applies to smaller subspaces.

First, for number $280$ work modulo four. Use all
differences from $L_S$ in the first sum of
\eqref{eq:octmultisecondtransfer}. For the second sum
use the upper list with $l=8$ separately on the negative
eigenspaces of $4$ and $5$. Four orders fail the
inclusion, leaving the counts in the proposition.

Finally omit the second sum and work modulo $64$,
using the upper list in the first sum with $l=0$ for
number $280$ and $l=4$ for number $286$. On induction
allow all choices as before, adding the differences in
$\iota(\beta)-\beta$ arising from the homogeneous part of
each affine lattice at fixed $z\bmod16$.
Failure for every induction choice gives the counts
in the third column. This proves
Proposition~\ref{prop:octmultisecond}.%

\section{A trace equation in seven quadratic units}
\label{sec:octmultiunittrace}

\begin{proposition}\label{prop:octmultiunittrace}
At $v_2(D)=15/2$ in Proposition~\ref{prop:octmultisecond}
there are at most nine orders left. Number the $1433$ lattices $W$ from one,
in lexicographic order of the triangular bases in
\rankfile{checks/octmultisecond.cc}{\nolinkurl{checks/octmultisecond.cc}}. Their possible indices are
\[
  225,241,1120,1145,1147,1149,1151,1195,1197.
\]
In each case at least one odd label off induction is necessary.
For all such labels the projective residues
$\alpha_Y/\rho^2\bmod64$ are in a single orbit of size eight,
where translation by $g$ acts by
$z\mapsto(g(\rho)/\rho)^2g(z)$.
\end{proposition}

\begin{proof}
At each of the forty indices of
Proposition~\ref{prop:octmultisecond}, failure of
\eqref{eq:octsixpar} for every induction choice proves
the assertion about existence. Thus we must have
\[
    \alpha=\rho^2 z\in L,\qquad
    z=c u\epsilon^2,\qquad \Tr\alpha=0 ,
\]
with $u$ a binary product as in Section~\ref{sec:octmultisix}.
We test the last equality at several primes simultaneously.
Here and below the verifier is
\rankfile{checks/octmultiunittrace.cc}{\nolinkurl{checks/octmultiunittrace.cc}}.

Use the seven quadratic units
\[
 (E_i)_{1\le i\le7}=
 (2+\sqrt3,1+\sqrt2,5+2\sqrt6,\phi,4+\sqrt{15},
     3+\sqrt{10},11+2\sqrt{30})
\]
in the same order as the binary modes. They are fundamental
in their quadratic subfields. Indeed for $d$ in this list
a smaller unit $1<v<E_i$ written $v=(a+b\sqrt d)/2$
would satisfy $a^2-db^2=\pm4$ and
$0<b<(E_i+1)/\sqrt d$, which gives none.
With the units $u_i$ of Section~\ref{sec:octmultiunits}
we have, up to signs,
\[
\begin{gathered}
 u_1=E_4^{-1},\quad u_2^2=E_1^{-1},\quad
 u_3=E_2^{-1},\quad u_4^4=E_5E_7/(E_4^2 E_1 E_2^2),\\
 u_4^2u_5^2=E_5,\qquad u_6^2=E_2E_4/E_6,\qquad
 u_7^2=E_3^{-1}.
\end{gathered}
\]
Hence $-1,u_1,\ldots,u_7$ generate the full unit group.
Indeed they contain the $E_i$, and the product of the
seven relative norms of any unit down to the quadratic
subfields is its fourth power up to sign, by counting
automorphisms. Now use the odd index already proved.
Consequently, absorbing a sign in $c$, take
\[
   \epsilon^2=\pm u_4^{2b}\prod_{i=1}^7 E_i^{a_i},\qquad
    b\in\{0,1\},\qquad a_2\equiv a_4\equiv a_6\pmod2 .
\]

Use the residue-one affine lattices for the odd
off-induction test of Section~\ref{sec:octmultisix}.
The projective tests at sixteen leave $1664$ residues
for $z$, giving $256$ up to translation. For each, the
binary product $u$ is determined by the calculation.
Start the exponents modulo
$(8,16,8,12,4,16,8)$, respectively. These are projective
periods at sixteen, and for each residue there are
$32$ possibilities for $(b,(a_i))$.

Use successively the primes
\[
\begin{gathered}
7,3,11,241,31,5,29,41,13,71,3361,19,2521,17,1009,\\
20161,2689,13441,26881,127,769,23041,7681,15361.
\end{gathered}
\]
At a prime $l$ replace each current exponent modulus
by its least common multiple with a projective period
of the corresponding $E_i$ at $l$. The check verifies
the periods by powering. Test every lift. Remove $c$
before reduction. Then the coefficient of $1$ in the
radical expansion of $\rho^2 u\epsilon^2$ must vanish
modulo $l$. At $3$ or $5$ if $u$ contains the corresponding
radical, remove that radical too and require its coefficient
in the remaining product to vanish modulo $l$. This is valid
since before reduction the original constant coefficient
is $\pm l$ times that coefficient. Multiplication can
be done directly in the radical basis. In particular
the product of two basis vectors is the vector indexed
by the binary sum times the greatest common divisor of
the two radicands.

There are $31890$ lifts left after $1009$, then $13$
after $20161$. The final periods also give projective
periods at $64$. Testing $T(\rho^2z)\equiv0\bmod64$
and restoring translates gives $32$ projective residues.
Testing $T(\rho^2 z W)\subset64\Z_2$ on these leaves
twelve indices with eight residues each, one orbit.
Finally repeat the $377$ moments. At $n=2$ off induction
in dimensions at least two, split modulo $64$ and
keep only the indicated projective residues. In the finite difference calculation this means
increasing the basis valuations to at least $24$ before
taking the differences. In dimensions two through four
off induction also use the projective tests at sixteen
for $2<n\le6$. This removes $1103,1146,1148$ and proves
the proposition.
\end{proof}
\section{The lower valuations at conductor forty}\label{sec:oct40lower}

\begin{proposition}\label{prop:oct40lower}
In Proposition~\ref{prop:octforty} we must have
$v_2(D)=11/2$. The primitive dyadic twists have
order sixteen. There are at most forty-eight possibilities
for the dyadic order, the induction compressions of
$S_2,V_2$, and the masses through level sixteen.
\end{proposition}

We give details of the calculation. The replay
\rankfile{checks/oct40lower.py}{\nolinkurl{checks/oct40lower.py}} runs
\rankfile{checks/oct40lower.cc}{\nolinkurl{checks/oct40lower.cc}} with
\rankfile{checks/oct40lower.hpp}{\nolinkurl{checks/oct40lower.hpp}},
\rankfile{checks/oct40odd.hpp}{\nolinkurl{checks/oct40odd.hpp}} and
\rankfile{checks/octforty.hpp}{\nolinkurl{checks/octforty.hpp}}, then checks the
rational multipliers in
\rankfile{checks/oct40lower.txt}{\nolinkurl{checks/oct40lower.txt}}.

\subsection{Two rows and their Gram forms}

Retain $K,\mathcal O,T,G,A_2,q,\beta,j$ of
Section~\ref{sec:octforty}. Write $\sigma,\tau$ for
the generators of exponents $17,21$ and
$\theta=\sigma^2$. List the nontrivial modes modulo
conjugation as follows, using $\mathrm i^2=-1$.
Distinguish the real and nonreal characters at forty
by $40r,40c$ respectively.
\[
\begin{array}{c|rrrrr}
 d&5&8&40r&20&40c\\ \hline
 \eta(\sigma)&-1&1&-1&\mathrm i&\mathrm i\\
 \eta(\tau)&1&-1&-1&1&-1\\
 \eta(3)&-1&-1&1&\mathrm i&-\mathrm i\\
 d_2&1&8&8&4&8\\
 \eta_2&1&\chi_+&\chi_+&\chi_{-4}&\chi_-\\
 \omega&1&1&1&\mathrm i&\mathrm i
\end{array}
\]
The third line is the Dirichlet value. To read off
the component $\eta_2$ at two, restrict to exponents
$1,11,21,31$, which fix the fifth roots. Here
$\chi_{-4}=(-4/\cdot)$ and $\chi_\pm=(\pm8/\cdot)$
as in \eqref{eq:dyadgauss}. Write
$W_\eta=\sum_g\eta(g)e_{A_g}$ and $\widehat a_\eta=
\sum_g\eta(g)g(a)$. Use $P,w(a),C(a),B(a),R_m,C_{s,l}(a)$
as in Section~\ref{sec:oct48}. Formula~\eqref{eq:o48par}
holds with $\iota$ acting by inverse Frobenius on
$\zeta_5$. Equivalently act on each input by the
corresponding power of $\kappa=\sigma^{-1}$.
This follows from the same proof since the odd part
of the diagonal at two acts by $\sigma$ on the
argument of $w$. For $m=2^s\le8$ use all translates
of $A_2$ on input, as in
Section~\ref{sec:octmultinext}. In fact every odd
square is one modulo $m$.

For each of these operators the induction compression
is a symmetric convolution. Indeed the odd translations
commute with the dyadic operators, and conjugating
$R_m$ by a dyadic diagonal changes the parameter by a
square of a unit. Use the factorization of
Section~\ref{sec:oct48} on $P$, and that dyadic
squares act trivially on induction. For $S_2$ alone
use inversion of the diagonal.
Write the vacuum entry of a coefficient on $w(a)$
as
\[
                 \frac1{4q}\sum_g u(g)\,g(a).
\]
Then $u(g)\in\Q(\zeta_8)$, with dyadic Galois action
by translation of $g$. Indeed the coefficient belongs
to $\Q(\zeta_5)$ on $K$, and the expansion in
embeddings is unique. More explicitly for $R_m$,
apply dyadic conjugation by each odd $b\bmod m$
to the row on $w(a)$, and extract the coefficient
of $\zeta_m^l$ by Fourier inversion. The conjugated
operator is $R_{m/b}$ and the input is translated
by $b$ on its dyadic part. The result is dyadic
and fixed by the kernel on $\zeta_8$.

Put $\zeta=\zeta_8$. The values at $g=\sigma^h$,
$h=0,1$, have the form
\begin{equation}\label{eq:o40digits}
 \frac{q'+(-1)^h k_5}2+
 \frac{\sqrt2}8(k_8+(-1)^h k_{40r})
 +\mathbf1_{h=0}\left(
         \frac{\mathrm i}2 k_{20}+
         \frac{\mathrm i\sqrt2}4 k_{40c}\right)
\end{equation}
with rational $k_d$. Here $q'=q$ at $l=0$
and zero otherwise, since the whole induction vector
is fixed. This is Fourier inversion, pairing inverse
characters by symmetry. In particular the expectation
on $W_\eta/\sqrt8$ of the corresponding row is
$\omega k_d/(q\sqrt{d_2})$.

The $u(g)$ are integral. Away from two use local
integrality as in Section~\ref{sec:oct48}. At two
take the inputs $q\mathcal O\subset A_2$ and use
the perfect pairing for $T$, after adjoining
$\zeta_5$ on the unramified part. Explicitly the
embeddings split into the two classes modulo
$\langle\theta,\tau\rangle$, and on each factor
we have the trace pairing divided by four.
For $s>0$ the $u(g)$ are even, by
\eqref{eq:o48par} on $q\mathcal O$, inductively.
Indeed the input in the term with index $t>0$
contains $q^{2^{s-t}}$ and
$q^{2^{s-t}-1}/2^{s-t}$ is integral. At $t=0$
we gain a further factor of two.
Consequently the $k_d$ are integers, divisible
by four for $s>0$ at all even modes, by reading
\eqref{eq:o40digits} on $1,\zeta,\zeta^2,\zeta^3$.

Use tuples $c,b$ for $C,B$. For $c$ impose
$v_\pi(u(g))=j$ by Lemma~\ref{lem:localentry} since
all induction labels belong to the vacuum block by
scalar residue and have unit dimensions.
Equivalently for the two representatives the order
of vanishing modulo two in $\zeta-1$ is $j$.
Write
\[
 r=c_5/q,\quad v=b_5/q,\qquad
 X_d=c_d/q,\quad Y_d=b_d/(2q)\quad(2\mid d).
\]
At five let $t$ be the squared mass on $E_1$
as in Section~\ref{sec:octmultibase}. For even $d$
let $a_d,b'_d$ be the masses on $E_i,E_{i+1}-E_i$,
where $d_2=2^i$. Then
\[
 \max(r,-2r,v)\le t\le (1+v)/2,\quad r<1,\qquad
 a_d\ge|X_d|,\quad b'_d\ge|Y_d|,\quad
                s_d=a_d+b'_d\le1 .
\]
At five put $s_5=2t-v$.
We solve for $c,b$ by the integrality of
$C(a),B(a)$ at the vacuum and
$B(a)\equiv C(\kappa a^2)\bmod2$, using the basis
of the order and all its translates. Evaluation on
the basis of Section~\ref{sec:octforty} uses
$\zeta_{40}=\zeta^{-3}\zeta_5^2$.

Next use on the whole of $P$ the columns
$2C(a)$ and $B(a)-C(\kappa a^2)$, whose pairings
belong to $4\Z_2$. In the notation $Q_\eta$ of
Section~\ref{sec:oct48} the coefficients of
$Q_\eta$ for the three pairings $CC,BB,CB$ are
\[
 \begin{array}{c|ccc}
       1&1&1&1\\
       5&(t+r)/2&2t-v&r\\
 2\mid d&a_d/d_2&4b'_d/d_2&0 .
 \end{array}
\]
Use \eqref{eq:o48gram} and the unramified calculation
of Section~\ref{sec:octmultibase}. These masses are
dyadic rationals by the same argument.
Multiply the coefficient rows by $32$ in the variables
\[
             (t,a_8,b'_8,\ldots,a_{40c},b'_{40c},r,v,1).
\]
The rows are integral and evaluate in $128\Z_2$.
Add $128\cdot1024$ times each of the last three
coordinate rows. For each order with at least one
pair $c,b$, triangular reduction verifies that the
span modulo $2^{24}$ contains $128\cdot1024$ times
every coordinate row. Iteration gives the inclusion
over $\Z_2$, so $1024$ clears all mass denominators.
Solve the congruences on this grid. At every even
mode require $q(a_d-b'_d)$ integral, even at $20$,
as follows from the next calculation. By
Proposition~\ref{prop:octfortyfield} the modes with
$b'_d>0$ must generate the dual group together with
the character at five. Here we can discard the latter
character in this test, since the square of either
quartic character gives it.

\subsection{The fourth and eighth rotations}

Write $N,M$ for the two tuples at four and
$H,U,J,V$ for those at eight, all in increasing
order of $l$. As in Section~\ref{sec:octmultinext},
for $\lambda$ the dyadic part of $\eta$ and $b$
odd we have
\[
 \sum_l\zeta_m^{bl} k_{d,l}=
 q\frac{\sqrt{d_2}\lambda(-1)\lambda(b)}{\omega}
                   \sum_z z^{m/b}\mu_d(z).
\]
Here $\mu_d$ is the distribution of dyadic twists
on $S_2 W_\eta/\sqrt8$, invariant under odd
squares. In particular mass at orders above $8m$
does not contribute. Write $u_j$ for the mass at
order $2^j$, separately for each mode. Beyond the
levels counted in $s_d$, the $u_j$ are nonnegative
with sum at most $1-s_d$.

At five the multiplier apart from $q$ is one, giving
\[
 \begin{gathered}
 N/q=s_5-u_3,\qquad |M|/q\le u_4,\qquad
 H/q=s_5+u_3-u_4,\\
 |J|/q\le u_5,\qquad (|U|+|V|)/q\le u_6 .
 \end{gathered}
\]
At twenty it is $2\mathrm i^b$, giving
\[
 \begin{gathered}
 M/(2q)=a_d-b'_d,\qquad |N|/(2q)\le u_4,\qquad
 J/(2q)=s_d-u_4,\\
 |H|/(2q)\le u_5,\qquad (|U|+|V|)/(2q)\le u_6 .
 \end{gathered}
\]

For $d_2=8$ the multiplier is
$2(\zeta^b-\omega^2\zeta^{3b})$. Put
$D'=2q(a_d-b'_d)$ and $w=U-D'$. Then
\begin{equation}\label{eq:o40tetra}
 \begin{gathered}
 V=\omega^2(U-2D'),\qquad
 -2q u_5+|M+w|\le N\le 2q u_5-|M-w|,\\
              \max(|H|,|J|)\le 2q u_6 .
 \end{gathered}
\end{equation}
Indeed orders through sixteen give zero at four
and supply the terms in $D'$ at eight.
At order thirty-two take the four masses for the
odd residues modulo eight of the exponent. At four
multiply the above multiplier by $\zeta^{hb}$, and
at eight by $\zeta^{2hb}$, for $h=1,3,5,7$.
This uses $1/b\equiv b\bmod8$.
The contributions to $(N,M,w)$ per unit of mass
are $2q$ times the four sign triples of product one.
This proves both inequalities on $N$ by inversion.
At order sixty-four the contribution at four vanishes,
and that at eight has both coefficients bounded by
$2q$ in modulus. These formulas give the stated
integrality tests on $q(a_d-b'_d)$.

For the finite test, eliminate the $u_j$ using the
displayed bounds. Solve \eqref{eq:o48par} on
$N,M,U,V$ together, then on $H,J$, clearing by
$32q$ and working modulo $64q$. Use the same
input basis and translates as for $c,b$.
The triangular reductions in
\rankfile{checks/oct40lower.hpp\#L319}{\texttt{Parity}} and \rankfile{checks/oct40lower.hpp\#L446}{\texttt{Even}} include evenness
of the digits in \eqref{eq:o40digits}. When all
$s_d=1$, $R_{16}=D_2(-1)$ on induction, so also
use the odd indices at sixteen, which have zero
tuples, now on the order basis itself.

There is one more local test at this step.
Use the diagonal $B_k$ in Lemma~\ref{lem:localrotation}
for each induction label $k$. On induction have
\[
 R_m^* B_k R_m\equiv
 R_{m/2}^* B_k^2 R_{m/2}
                           \pmod{\mathfrak m}
            \qquad(m=4,8)
\]
where $\mathfrak m$ denotes the maximal ideal at two.
Indeed repeat the proof of the lemma with $m=2^s$
and $\kappa^s$ in place of $\kappa$. Each rescaled
rotation trace agrees with the dimension modulo
$\mathfrak m$ since all eigenvalues have two-power
order. On the input coefficients the $m$-th power
cancels $\kappa^s$ in the residue field. Removing
the odd Weyl and diagonal factors as there gives
$S_2 B_k^m S_2^{-1}$ on the right for
$R_m B_k R_m^{-1}$, since the remaining twist
factors are one on induction. Apply this also at
$m/2$ with $B_k^2$, which is likewise a character
diagonal of a class in the localized ideal. Then
transpose. At $m=2$ use the lemma itself modulo
two with $S_2$ in place of $R_{m/2}$.

Apply the integrality and congruences only on
integral combinations of modes on which the
needed operators are supported in induction.
These are obtained by the modulus-one test on
the compression eigenvalues. It suffices that
the mean square over Galois conjugates be one,
since the conjugates also use unitary operators.
Then the full action on these vectors is known,
and so are the induction entries of the resulting
columns, using $B_k$ from the ratios of the
$C$ entries. The check uses vectors with entries
$0,\pm1$ on the permitted span, retaining
successive independent reductions modulo two.
The arithmetic in \rankfile{checks/oct40lower.hpp\#L666}{\texttt{Local}} uses
$\Z[\zeta]$ modulo $2^{16}$ after normalizing
the $C$ numerators by $(\sqrt2)^{j/2}$ for the
ratios. The two operator denominators contribute
at most $(4q)^2$.

\subsection{The odd Weyl operator and the prime three}

For the cases left, $j=2$ and $e\in\{3,4\}$.
Put $Y=4qy$, $O=S_*$ and $H_\eta=(OW_\eta)_0$.
As in Section~\ref{sec:octmultinext} use
\[
\begin{gathered}
 T(Y)=T(\beta)=q,\quad T(\beta z)\equiv0\pmod q,\quad
 T(Yz-\beta z^2)\equiv0\pmod{2q},\\
 H_1=1,\qquad H_5=-\widehat y_5\quad(t=1),
 \qquad \widehat p_5=r H_5\quad(t=1,\ r=-1/2).
\end{gathered}
\]
Here $z$ ranges over the translated basis vectors.
For $2\mid d$ require $\widehat p_d=0$ if $a_d=0$
and $\widehat y_d=0$ if $b'_d=0$.
If $a_d=|X_d|,\ b'_d=|Y_d|,\ s_d=1$, use
\[
  2 H_\eta=\frac{\sqrt{d_2}}\omega
  \left(2\operatorname{sgn}(X_d)\widehat p_d+
     \eta(\sigma)^{-1}\operatorname{sgn}(Y_d)\widehat y_d\right).
\]
This follows from equality on the occupied levels
as in \eqref{eq:mnodd}, now with odd diagonal
eigenvalue $\eta(\sigma)$.

For clarity write $\xi=\zeta_5$ and
$\Phi_m=\sum_{s=1}^4 \mathrm i^{m\log_2 s}\xi^s$,
with discrete logarithms modulo five. The two odd
row entries at $1,\tau$ determine the rest by Galois
translation. They are in $\Q(\xi)$ and integral
at two. If their coefficients on $\xi^s$ are $a_{ls}$,
$l=0,1$, and $\eta(\sigma)=\mathrm i^m$, then
\[
   \frac{H_\eta}{\Phi_m}=
      \sum_{l,s}\eta(\tau)^l \mathrm i^{-m\log_2 s} a_{ls}.
\]
Likewise $F_\eta(z)=\widehat z_\eta/
(\omega\sqrt{d_2}\Phi_m)$ is a Gaussian integral
linear form on the integral basis. This is obtained
by substituting $\zeta_{40}=\zeta^{-3}\xi^2$.
For instance the preceding even-mode relation becomes
\[
   8q H_\eta/\Phi_m=d_2\left(
         2\operatorname{sgn}(X_d) F_\eta(\beta)
       +\mathrm i^{-m}\operatorname{sgn}(Y_d) F_\eta(Y)\right).
\]
Solve the linear system modulo $8192$, retaining
for $\beta$ modulo eight only the possibilities
from Section~\ref{sec:octforty}, including odd scalar
multiples and using the full set before grouping
by spans.

There is also a useful test at three. Take a fixed
place over three. If two induction characters agree
in the residue field, their ratio in $G$ fixes
all $U_k=k(p)/p$ modulo a place above three,
obtained from the chosen place by translation. In
fact the values on induction objects are the
translates of the $U_k$. As in the proof of
Lemma~\ref{lem:octmultianti}, for any such ratio
$h$ the residues of $g(U_h)$ are constant over
$g\in G$. They are therefore $1$ or $-1$, by
Frobenius. Thus if $Z$ is the fifth power of
$\beta$ normalized by removing its rational
three-part, then
\[
                          hZ=\pm Z\pmod3
\]
in the full ring at the unramified prime three.

Mark an order at $q=16$ if every such possible
$h$ belongs to $\ker\chi_8=\langle\sigma\rangle$,
where $\chi_8=(8/\cdot)$ is even.
For this test write $\beta=\sqrt2\,w$. For each
totally positive class $\sqrt2\,a$ in the unit
calculation take the pair
\[
          (a^{33}\bmod16,\ (\sqrt2\,a)^5\bmod3)
\]
times the group generated by $(u^6,u^{30})$ for
the listed units $u$, projectively at both primes.
This covers $(w,Z)$ up to scalars. Indeed the residue
degree at three is four, so fifth powers of units
modulo three have order dividing sixteen. The
simultaneous group on the two sides is two-primary
after taking the $33$rd and fifth powers respectively.
The listed global units generate up to an odd index,
and taking cubes does not change the subgroup.
On the first coordinate keep the moment tests modulo
sixteen and require $U_g\in A_2$ for all $g$.

On a marked order $W_{\chi_8}$ is fixed at three.
Indeed $\chi_8$ is constant on each residue block
meeting induction, so $W_{\chi_8}$ is obtained
from the fixed induction sum by multiplying on
each block by a sign. The block projectors commute
with the local action. For the same reason $W_\eta$
and $W_{\eta\chi_8}$ have equal squared masses on
each local spectral projection at three.

\subsection{The three rotations and the remaining rows}

Here are the precise rules for the spectral test.
Use \eqref{eq:octdual} with the weighted minima of
Section~\ref{sec:octmultibase}. At three use
\[
       (j',k')=(1,1),\quad(-1/3,1),\quad(0,-1/2)
\]
as in \eqref{eq:mbrays}. At five and eight use
the triples $u(j'X,j'Y,\eta(3)k'X)$ with the
masses for $(X,Y)$ indicated below.
\[
\begin{array}{c|c|c|c}
 d&u&(X,Y)&\text{mass}\\\hline
 5&\pm1&(1,-1)&(t+2r)/3\\
  &\pm1&(-1/2,-1)&2(t-r)/3\\
  &\pm1&(0,-1)&t-v\\
 8&1,-1/5&(\pm1,0)&(a_8\pm X_8)/2\\
  &1,-1/5&(0,\pm2)&(b'_8\pm Y_8)/2 .
\end{array}
\]
In the last two lines take the signs separately.
On the conductor-five mode at two only the mass
$t-v$ on $E_2-E_1$ can
contribute off $E_1$, by \eqref{li:trivial},
and the sign of the contribution is immaterial.
At $40r,20,40c$ the two costs to subtract for
the multipliers $a,b,c$ of \eqref{eq:octdual}
are
\[
          f|j'a+\eta(3)k'c|,\qquad 2f|j'b|
\]
with weights $a_d,b'_d$, respectively. Here $f=1$
at $40r$ and $2$ at the nonreal modes. Divide by
$\sqrt d$ throughout. These costs follow by
Cauchy--Schwarz on each joint level between the
conjugate types, of equal masses since the spectral
projections are real. The phase from the odd
diagonal at two does not affect the second modulus.

On a marked order with all $s_d=1$ we may use only
the first pair at three for the mode of conductor
eight. Also for either of the first two pairs at
three add an arbitrary constant to the lower
bounds per unit of mass at five and its negative
at $40r$. Do the same independently at $20,40c$.
These changes precede minimization over the pairs
at three. They cancel on summation by the equality
of masses just proved. The part off $E_1$ at three
allows zero as well as $-1/2$ for $k'$ when $j'=0$,
which cannot decrease our minima.

The initial sieve in \rankfile{checks/oct40lower.hpp\#L245}{\texttt{Masses}} does not
use the marking. It applies the inversion bound
at the vacuum for the nonnegative triples of
multipliers in \rankfile{checks/oct40lower.hpp\#L237}{\texttt{scan}}, rounding the costs
upwards in units of $10^{-5}$. The resulting
lower bound on $8(xp_0+yy_0+h(z_0-1/7))$ must
be at most $2^{-440}$ for these multipliers.
The check allows one unit after scaling by
$42\cdot1024\cdot10^5$. For partial assignments
minimize each linear bound on the remaining
interval and triangles.

The following counts give the order lists, pairs
$c,b$, and triples of order, pair and mass array.
The pair column includes the second parity test.
The mass column includes the initial sieve and
the conditions on $c,b$ obtained by eliminating
the new variables from fourth and odd-index eighth
parity. The next columns impose generation by $y$,
the bounds and parities at four and odd indices
at eight, the remaining higher parities, the
local test, and the odd Weyl test. A row counts
only once if it admits several extensions.
\[
\begin{array}{rr|r|r|rrrrrr}
 j&e&\#&\text{pairs}&\text{mass}&y&4,8&8,16&
           \text{local}&\text{odd}\\\hline
 0&1&4&0&0&0&0&0&0&0\\
 0&2&44&462&18&10&0&0&0&0\\
 0&3&128&12180&3584&1936&0&0&0&0\\
 2&1&1&0&0&0&0&0&0&0\\
 2&2&35&24&4&0&0&0&0&0\\
 2&3&280&11760&2428&1522&49&40&40&10\\
 2&4&502&354900&902097&809345&10423&10228&2776&734
\end{array}
\]

The $744$ rows give $38$ different sets of weights
in the spectral test. The rational multipliers are
organized by these sets, using the inverse positions
in increasing index order for \eqref{eq:octdual}.
First bound $z_0$ below by $l$ with the margin in
Section~\ref{sec:octenergy}. Unless this already
contradicts the upper bound, obtain intervals
$[a_i,b_i]$ for $y_i/p_i$ by bounding
$u p_i\pm y_i$ below. A correction $\delta\ge0$
on $u$ uses $p_i>1/196$. Then
\[
             E_*\le\sum_{i\ne0}
                ((a_i+b_i)y_i-a_i b_i p_i).
\]
An upper bound on this expression excludes mixed
signs by \eqref{eq:octmixed}. For equal signs use
the lower bounds with $A_i=-r_i^2,\ B_i=2r_i$,
comparing with \eqref{eq:octpure} at the two
endpoints as in Section~\ref{sec:octenergy}.
All square roots are enclosed in intervals of
length $10^{-20}$ by integer square roots.

There remain $124$ rows, all at $q=16$.
In $57$ of them the only mode reaching order
sixteen has conductor eight and mass $1/2$ there.
In another twelve the modes at sixteen are
$8,40c,\overline{40c}$ with mass $1/2$ each.
These are impossible by
Corollary~\ref{cor:octlastdiag}. In another seven
rows $s_{40r}=3/4$ and all the other $s_d=1$.
Only $40r$ reaches beyond order sixteen. The
maximal order thus has positive dyadic mass
$m\le1/4$ on a single mode, so $v_2(1-m/2)\le-3$.
Lemma~\ref{lem:octlastdiag} gives the same
contradiction on $A_\tau$ as in that corollary.
In these arguments the levels seen from induction
suffice since $S e_0$ has full support and the
odd Weyl operator commutes with the dyadic twist.

For the remaining rows $s_d=1$ throughout.
Here are the data in eighths, using the indices
of the check. The final column counts choices of
the order and of both full rows.
In each of the $48$ choices we have
$Y_{40r}=Y_{20}=Y_{40c}=X_{40c}=0$.
Also $X_{40r}=0$ except possibly on line $12$.
The function \rankfile{checks/oct40lower.py\#L116}{\texttt{replay}} in
\rankfile{checks/oct40lower.py}{\nolinkurl{checks/oct40lower.py}}
checks these equalities on the full rows.
\begin{equation}\label{eq:o40rows}
\begin{array}{c|rrr|rrrr|rr|r}
 &t&r&v&a_8&a_{40r}&a_{20}&a_{40c}&X_8&Y_8&\#\\\hline
 2&6&2&4&4&4&8&4&-4&-4&3\\
 8&8&-2&8&4&4&8&4&-4&0&15\\
10&8&-2&8&4&4&8&4&4&0&15\\
12&8&-2&8&8&8&4&4&-4&0&15
\end{array}
\end{equation}
This proves Proposition~\ref{prop:oct40lower}.%

\subsection{The sign of a central dimension at two}

\begin{proposition}\label{prop:oct40local}
At most $22$ of the $48$ choices in \eqref{eq:o40rows}
can occur. They lie over two Galois-stable orders.
\end{proposition}

\begin{proof}
Number the $502$ orders at $q=16$ from zero
in the lexicographic order of their triangular
bases, as in \rankfile{checks/oct40lower.cc}{\nolinkurl{checks/oct40lower.cc}}.
The columns below separate the choices in
the last table by order.
\[
\begin{array}{c|rrrrrrr}
  &60&105&144&228&229&243&255\\\hline
 2&0&0&0&0&3&0&0\\
 8&2&2&2&2&3&2&2\\
10&2&2&2&2&3&2&2\\
12&0&6&0&6&3&0&0
\end{array}
\]
For the five orders other than $105,229$ the
tuple $c$ of Section~\ref{sec:oct40lower} is
\[
     (-4,\pm8,0,\pm8,0)\quad\text{or}\quad
     (-4,-8,\pm16,\pm8,0).
\]
The calculation below uses only these two lines
and the orders. See \rankfile{checks/oct40local.cc}{\nolinkurl{checks/oct40local.cc}}.

Every simple central dimension $d_Z$ belongs to
$\bigcap_g g A_2$, since $g(d_Z)$ is a signed
central dimension divided by $U_g$. All seven
orders are contained in $\Z_2+2\mathcal O$.
Test the units of this intersection modulo four
using the sign calculation of
Section~\ref{sec:octforty}. Indeed $d_Z$ is a
$d$-number by that section. It suffices to
enumerate $A_2$ modulo sixteen with first coordinate
one, since we work up to odd scalar, and test its
translates for membership. On the five orders all
such units give constant sign. Thus off induction
$d_Z\in2\mathcal O$, since $\Tr(p d_Z)=0$.

Let $\mathcal B$ be the geometric vacuum block at
two. For $Z\in\mathcal B$ write
\[
            u_Z(g)=64(S_2)_{Z,A_g}.
\]
These entries are in $\Z[\zeta]$ by the dyadic
Galois rule as in \eqref{eq:o40digits}. Their
valuation at $1-\zeta$ for a given $Z$ is constant,
and is at least six off induction. This follows
from Lemma~\ref{lem:localentry} on translates of
$Z$, since $v_2(D)=11/2$. For all $z$ in $A_2$
or any of its translates, $\sum_g u_Z(g) g(z)/64$ is
integral at two. Indeed the full column $S w(z)$
on $A_2$ is integral by character inversion.
Remove the odd operator and use the diagonal
translations. Also $\sum_g u_Z(g)=0$ off induction.

Suppress $Z$ and consider an off-induction row.
The values at $1,\sigma$ have the form
\[
 \frac{(-1)^h z_0}2+\frac{\sqrt2}8(z_1+(-1)^h z_2)
       +\frac{\mathrm i}2 z_{3+h}
       +\frac{\mathrm i\sqrt2}4 z_{5+h},\qquad h=0,1,
\]
with integral coordinates $z_0,\ldots,z_6$.
Indeed in the basis $1,\zeta,\zeta^2,\zeta^3$
only the constant coefficients at the two
representatives are related, being opposites.
The others are given by dyadic translation. Put
\[
             b=(z_0^2,z_1^2,z_2^2,z_3^2+z_4^2,
                                           z_5^2+z_6^2).
\]
These are the squared moduli at $Z$ of $S_2W_\eta$,
multiplied by $q^2d_2$. Let $n$ be the number of
distinct translates of $u$ up to sign. Equivalently
divide eight by the number of group elements where
the modes of nonzero weight have a common value
$1$ or a common value $-1$.
Within a diagonal orbit all these translates occur
equally often up to sign, by covariance. They have dyadic phases
among a pair of opposite phases, since odd squares
are one modulo eight.

Consequently
\[
                 n b\le (2048,4096,4096,4096,2048)
\]
componentwise. Indeed in the notation $\mu_d$ of
Section~\ref{sec:oct40lower}, summing an opposite
pair of phase masses uses only the eight even
moments, by Fourier inversion on order sixteen.
At $d_2=4$ the moments of orders $2,6,10,14$
vanish since $Y_{20}=0$, so this sum is at most
$1/2$. At $d_2=8$ the fourth and twelfth moments
also vanish, so the sum is at most $1/4$.
For $40c$ the eighth moment vanishes as well,
giving $1/8$. Here one uses the twist formula
for $R_m$ above, with all its odd translates.
At five the full norm bound suffices.

Finally, for each multiset $I$ of one to three
nonidentity group elements put
\[
 L_I(u,n)=\frac n8\sum_{g\in G} u(g)^2
       \prod_{h\in I}\left(\frac{u(gh)}{u(g)}-1\right).
\]
The vector $L(u_0,8)$ on induction must belong
modulo $4096$ to the span of all the vectors
$L(u,n)$ off induction. Indeed, sum the expression
\[
 u_Z(1)^2\prod_{h\in I}
       \left(\frac{u_Z(h)}{u_Z(1)}-1\right)
\]
over the block. Each term after expansion sums
to $64^2$ times an integral local Verlinde
coefficient by Lemma~\ref{lem:localverlinde},
inserting copies of the unit if necessary.
Grouping by orbits gives the desired congruence.

To check the span, enumerate the nonempty supports
of $b$. Solve the linear congruences on $z_i$
from the integral row and the translated basis
evaluations by triangular reduction modulo $128$,
using the bounds on $n b$ and testing the two
valuations. This gives $2206$ rows on each order
except $228$, where there are $4598$. In each
charge divide all $u(g)$ by their common power
of $1-\zeta$ before inverting for the ratios.
The sum on $G$ is four times the sum of the
constant coefficients at the two representatives,
so precision $2^{16}$ suffices. On none of the
five orders does any of the eight induction
tuples pass triangular reduction of the $119$
charges. The two other orders are Galois-stable
by the basis test above.
\end{proof}

\subsection{The primitive phases at forty}

Here is a phase version of the simultaneous estimate.
Write $R=40r$, $J=40c$ for the two modes at forty.
For $\eta$ of dyadic conductor eight put
$\lambda=\chi_8$ at $8,R$ and $\lambda=\chi_{-8}$
at $J$. Write $v=S_2W_\eta$, $w=SW_\eta=Ov$ and
\[
         f(t)=\frac18\sum_{Z:\,T_2(Z)=t} v_Z w_Z .
\]
This is a bilinear product. In view of the support of
$v$, one can restrict to the geometric vacuum block
$\mathcal B$ at two.

\begin{lemma}\label{lem:oct40phase}
For all four lines of \eqref{eq:o40rows}, with $d_*=d/8$,
\begin{align*}
 \sqrt d\,\widehat p_\eta&=2\omega\sqrt{d_*}
       \sum_{h\ \mathrm{odd}\bmod 8}\lambda(h)f(\zeta_8^h),\\
 \sqrt d\,\widehat y_\eta&=2\omega\sqrt{d_*}\eta(\sigma)
       \sum_{h\ \mathrm{odd}\bmod 16}\lambda(h)f(\zeta_{16}^h).
\end{align*}
At either level on each phase,
\begin{equation}\label{eq:oct40norm}
 d_*\sum_{Z\in\mathcal B:\,T_2(Z)=t}|w_Z|^2
       \le \sum_{Z:\,T_2(Z)=t}|v_Z|^2 .
\end{equation}
\end{lemma}
\begin{proof}
The $m$th moment of $f$ is $W_\eta^t R_m O W_\eta/8$.
For odd $m$ this is $\lambda(m)\widehat p_\eta$
by Bruhat, the outer twists acting trivially on
induction and on its image under $O$. At $2m$ it is
$\lambda(m)\eta(\sigma)^{-1}\widehat y_\eta$, since
$P R_{2m}P=P R_2 D_2(m)P$ on upper invariants
and the global second rotation supplies the odd
diagonal $D_*(2)$, acting by $\eta(\sigma)$ on
$W_\eta$. Apply inversion at order sixteen, using
$\sum_h\lambda(h)\zeta_8^h=\omega\sqrt8$.
Finally $O$ preserves each phase. The input and the
retained output are supported on $T_*=1$, since
$\mathcal B$ has odd twist one by the block property.
At five the input for $R,J$ is of nontrivial type
of conductor five. Thus the compressed odd Weyl
operator has norm at most $1/\sqrt5$ there by the
local estimate of Lemma~\ref{li:projection}. This proves
\eqref{eq:oct40norm}.
\end{proof}

\begin{proposition}\label{prop:oct40angles}
Line $10$ of \eqref{eq:o40rows} is impossible.
\end{proposition}
\begin{proof}
Write $P_d=\sqrt d\,\Re\widehat p_\eta$.
The estimates of Section~\ref{sec:oct40lower} give
$P_5\ge-7/12$, $P_8\ge-1/6$, $P_{20}\ge-1$.
Consequently inversion at zero gives
\begin{equation}\label{eq:oct40target}
 P_R+2P_J\le\sqrt{40}\left(8p_0-1+
          \frac7{12\sqrt5}+\frac1{6\sqrt8}+\frac2{\sqrt{20}}\right)
                             <-1.473 .
\end{equation}

On the four phases $t=\zeta_8^h$ with $h$ odd, use the
coordinates of Proposition~\ref{prop:oct40local}, writing
\[
 r=z_2/8,\quad c=(z_5+\mathrm i z_6)/8,\qquad
 (v_R,v_J)=\frac{\sqrt2}{8}(r,\mathrm i c),\qquad
 (w_R,w_J)=\frac{\sqrt2}{8}(B,L).
\]
By inversion of the moments in Section~\ref{sec:oct40lower}
we have $\sum r^2=\sum |c|^2=16$ on each phase.
In fact the phase mass of $S_2W_\eta/\sqrt8$ here
is $(a_d+\omega^2\lambda(h)X_d)/8$ for $d_2=8$.
Write $\epsilon=\chi_8(h)$ and $l=\chi_{-8}(h)$.
By Lemma~\ref{lem:oct40phase},
\begin{align*}
128(P_R+2P_J+3/2)
 &=\sum_{h,Z}\big(r^2+2|c|^2+\sqrt5(\epsilon r B-2l\Re(cL))\big)\\
 &\ge\frac12\sum_{h,Z}\big((\sqrt5 B+\epsilon r)^2+
                             2|\sqrt5 L-l\overline c|^2\big),
\end{align*}
where $Z$ ranges in $\mathcal B$ on the given phase.
We show that the last sum before the factor $1/2$
is at least four on each of $h=3,5$.

Fix one of these two phases. Only $R,J,\overline J$
are present on $S_2W$ and therefore also on $SW$.
Indeed $a_8=X_8=1/2$ and the other conductors have
no mass here. Thus $x_Z=\sqrt2 a$ with $a$ in
$F=\Q(\zeta_{20})^+$ and $\Tr_F a=0$. The four
conjugates of $a$ in cyclic order are
\[
 B+2\Re L,\quad -B+2\Im L,\quad B-2\Re L,\quad -B-2\Im L.
\]
Here we used $S_{Z,A_g}=g(x_Z)/64$.

For both orders $105,229$ the row integrality test in
Proposition~\ref{prop:oct40local} gives
$r\in2\Z$, $c\in\Z[\mathrm i]$ with parts of equal parity.
For instance in the triangular system modulo $128$ the
last two rows are $8(z_5-z_6),16z_6$ and the row starting
at $z_2$ is $8z_2+bz_5-8z_6$ with $b=-8,56$
respectively. The valuation of
$\sqrt2(r+2\mathrm i\Re c)$ at $1-\zeta_8$
must equal that of $\sqrt2(-r+2\mathrm i\Im c)$.
The translates under $\sigma$ occur in this same phase
and give at least two positions for $c\ne0$, at least
four if also $r\ne0$. By the two budgets of sixteen
we obtain, up to signs and Gaussian units,
\[
 (|r|,c)=(0,1+\mathrm i),\ (0,2+2\mathrm i),\quad
 (2,1+\mathrm i),\ (2,2)\qquad(c\ne0).
\]
Indeed the axial possibility for $r=0$ fails the
valuation comparison. If $(2,2)$ occurs it consumes
both budgets in four positions. Otherwise at least
eight units of $|c|^2$ occur with $r=0$.

We claim that the squared distance
\[
         (\sqrt5 B+\epsilon r)^2+2|\sqrt5 L-l\overline c|^2
\]
is at least one for $(2,2)$ and at least $|c|^2/2$
for $r=0$, $c\ne0$. In either case the common valuation
above is six or ten. This is also $v_\pi(x_Z)$ by
Lemma~\ref{lem:localentry}. Divide both target and
variables by two in the doubled diagonal case.
The target in the four conjugate coordinates then
has absolute values $(2,2,2,2)$ or $(6,2,2,2)$
up to permutation. Squared distance in those coordinates
is four times the displayed distance by Parseval.
If the claim fails, each coordinate error is less than
$\sqrt3$, since their sum is zero. Hence the absolute
conjugates of $a$ have ratio of largest to smallest
less than $(6+\sqrt3)/(2-\sqrt3)<30$.

The ratios of $a$ to its conjugates are units
since this holds for $x_Z$ and $\sqrt2$.
As $a$ has integral valuation at two,
rescale by a rational factor so that $a$ is integral
of absolute norm $1,5,25$ or $125$ in $F$. Here five
is totally ramified. The residue of the normalized
$a$ at two is one, since $\sigma x_Z/x_Z\equiv1$
on $\mathcal B$ and $\sigma$ acts by Frobenius.
The ratio bound gives $|g(a)|<(5\cdot30)^{3/4}<43$.
In the integral basis $1,\phi,T_6,\phi T_6$ write
\[
   a=b\sqrt5+T_6(u+v\phi),\qquad
   |b|\le19,\quad |u|,|v|\le43,
   \quad b+v\equiv1,\quad u+v\equiv0\pmod2 .
\]
Indeed $T_6^2=3-\phi$ and $T_6\equiv\phi$ in the
residue field. We have $|b|\sqrt5<43$, and $|u+v\phi|$ and
its conjugate modulus are less than $43$, since
they are half-differences divided by conjugates
of $T_6$ of modulus greater than one.
In this box, subject to the ratio and norm conditions,
$b=0$ or $u=v=0$.
For the short integer check see
\rankfile{checks/oct40angles.py}{\nolinkurl{checks/oct40angles.py}}. For $b>0$ and
$(u,v)\ne(0,0)$ put $N=5b^2-(3-\phi)(u+v\phi)^2$.
Besides the absolute norm test on $N$, require
$(901N)^2-60^2(10b^2-N)^2$ totally positive by the
ratio bound on each pair over $\Q(\sqrt5)$.
No triple passes.

A pure $B$ or pure $L$ direction misses at least one
unit in the claimed distance for the axial target.
For the diagonal target only a pure $L$ direction
needs checking. Then $\sigma a/a$ is a unit of
$\Q(\sqrt5)$ of norm $-1$ with residue one at two.
Its trace is divisible by four, by writing the unit
as $m+2n\phi$ and reducing its norm modulo four.
Thus $|\Im L/\Re L|$ or its inverse exceeds four.
The squared distance to the diagonal target is then
at least $4-2(1+8/17)>1$. This proves the claim.
Consequently $P_R+2P_J\ge-3/2+4/128$,
contradicting \eqref{eq:oct40target}.
\end{proof}
\subsection{Two active levels with equal signs}

\begin{proposition}\label{prop:oct40two}
Line $2$ of \eqref{eq:o40rows} is impossible.
\end{proposition}
\begin{proof}
Use the notation of Proposition~\ref{prop:oct40angles}
at both levels in Lemma~\ref{lem:oct40phase}. Besides
$r,c,B,L$, write $s=z_1/8$ and $w_8=\sqrt2 A/8$,
so that $v_8=\sqrt2 s/8$. Again $x_Z=\sqrt2 a$
with $a\in F$, now with mean $A$. Its four conjugates
are as before with $A$ added. The budgets on each
phase are
\[
       \sum r^2=\sum |c|^2=16,\qquad
       \sum s^2=16(1-\epsilon).
\]
Indeed at order sixteen the corresponding phase mass
for $d_2=8$ is $(b'_d+\omega^2\lambda(h)Y_d)/8$.
The two targets for $B,L$, after scaling by $\sqrt5$,
are
\[
        (r',c')=(-\epsilon r,l\bar c)\quad\text{at eight},
        \qquad (r',c')=(\epsilon r,-\mathrm i l\bar c)
                               \quad\text{at sixteen}.
\]
On each phase form the loss
\begin{align*}
 D_h={}&\sqrt5\sum s(s-A)+\sum r'(r'-\sqrt5 B)\\
       &\hspace{25mm}+2\sum\Re\big(\overline{c'}(c'-\sqrt5 L)\big).
\end{align*}
All sums are on $\mathcal B$. Each term after summation
is nonnegative. In fact, with
\[
  \Delta=\tfrac23\big(\sqrt5 A-\sqrt5 s\big)^2+
     (\sqrt5 B-r')^2+2|\sqrt5 L-c'|^2,
                  \qquad D_h\ge\tfrac12\sum\Delta,
\]
the last two coordinates use \eqref{eq:oct40norm}.
For the first coordinate, the odd Weyl compression on
the trivial odd type has spectrum in $[-1/3,1]$ by
\eqref{li:trivial}. Hence
$\sum(s-A)^2\le(4/3)\sum s(s-A)$, since restriction
of the output to $\mathcal B$ only decreases the
squared distance from the input. Here we used
$20/9<\sqrt5$.

By Lemma~\ref{lem:oct40phase} and inversion for $p+y$,
\[
 \frac1{128}\sum_h D_h\le
 \frac32(3+\sqrt5)+\sqrt{40}\left(8(p_0+y_0)-2+
                     \frac{3}{4\sqrt5}+\frac2{\sqrt{20}}\right)
                     <\frac{20}{128} .
\]
Here the sum includes both levels. We used the lower
bound $-3/4$ for $\sqrt5(\widehat p_5+\widehat y_5)$
from the three masses $5/12,1/3,1/4$ in
Section~\ref{sec:oct40lower}. On the six phases with
$\epsilon=1$, $s=A=0$. Since rotation by $\mathrm i$ preserves the sets of
diagonal and axial targets, the distance argument
of Proposition~\ref{prop:oct40angles} gives $D_h\ge2$. Thus the
remaining six phases have total loss strictly less
than eight.

We prove $D_h\ge4/3$ on each of the six other phases,
which will finish the argument. Suppose $D_h<4/3$
and fix such a phase. The order is $229$. As before
$r,s$ are even integers and $c$ has integral parts
of equal parity. For $s$ use also the row
$-8z_1-8z_2+16z_5$ modulo $128$ in the triangular
system. Both the column of $v$ and that of $w$
transform under the signed permutation for $\sigma$,
by opposite diagonal types. In particular $\Delta$
is constant on each orbit. A position involving $c$
and at least one of $s,r$ takes at least four places,
a pure $c$ at least two, and a mixed $s,r$ at least
two. This follows by comparing the values of the
three modes at $\sigma$.

We record the small direction calculation used below.
Suppose the ratio of the largest to smallest absolute
conjugate of $a$ is below $30$, and $v_\pi(x_Z)=6,10$
for $e=0$, or $8$ for $e=1$. Take target
$(\sqrt5 s,r',c')=(i\sqrt5,j,m+\mathrm i n)$,
up to independent signs and exchange of the two parts
of the last coordinate. The indicated lower bounds
hold for $\Delta$.
\[
\begin{array}{c|rrrr|c|l}
 e&i&j&m&n&\Delta\ge&\text{exception}\\ \hline
 0&2&0&0&0&4/3&B=L=0\\
 0&0&2&0&0&2/3&A=L=0\\
 0&0&0&1&1&2/3&\\
 0&0&2&2&0&2/3&\\
 0&2&0&2&0&2/3&\\
 0&2&2&2&0&2/3&\\
 1&2&0&1&1&2/3&
\end{array}
\]
For verification see \rankfile{checks/oct40two.py}{\nolinkurl{checks/oct40two.py}}.
Rescale $a$ by a rational to absolute norm
$4^e5^j$, $0\le j<4$, as in the preceding proof.
All conjugates have absolute value below $64$ by the
ratio bound. In $a=b+d\phi+T_6(u+v\phi)$ the four
coefficients are therefore bounded by $64$. The
residue condition is $b+v\equiv1-e$, $d+u+v\equiv0$
modulo two. To enumerate, the relative norm
$x+y\phi$ has $|y|\le4096$ and
$(2x+y)^2=5y^2\pm4^{e+1}5^j$. Match it to the
difference of $(b+d\phi)^2$ and
$(3-\phi)(u+v\phi)^2$. In the metric of $\Delta$
subtract the squared scalar product with each
direction divided by its squared length from the
squared length of the target. Take absolute values
on all coordinates and match the larger parts of
$L,c'$ for an upper bound on the scalar product.
The two squared parts of $2L$ are the conjugates
of $(3-\phi)(u+v\phi)^2$. The calculation uses
integer square roots with outward rounding.

We apply this table. The following observations
provide the needed height bounds. An error in each
conjugate is bounded by $\sqrt{9\Delta/2}$ by
Cauchy--Schwarz. Thus $\Delta<2/3$ implies the
ratio bound whenever the target absolute conjugates
lie between two and six, or between $2\sqrt5-2$ and
$2\sqrt5+2$. The former uses
$(6+\sqrt3)/(2-\sqrt3)<30$. Also $\Delta<4/3$
suffices for the constant target $2\sqrt5$.
For the valuation always use the two entries
\[
 \sqrt2(s+r+2\mathrm i\Re c),\qquad
 \sqrt2(s-r+2\mathrm i\Im c)
\]
as in Proposition~\ref{prop:oct40angles}.

A pure $c$ is diagonal of parts of absolute value
one or two. Indeed the budgets and the equal valuation
give the same list as before. It satisfies
$\Delta\ge |c|^2/3$ by the third line of the table,
rescaling as necessary. Thus it cannot account for
eight units of the $|c|^2$ budget. A mixed $c$
has parts of absolute value one or is axial of
length two. Each nonzero $s,r$ there has absolute
value two. As its orbit takes at least four places,
$\Delta<2/3$. A mixed diagonal with $s\ne0,r=0$
has valuation eight and is impossible by the last
line. All other mixed diagonals have $r\ne0$ and
can use at most eight units of $|c|^2$, by the
$r^2$ budget. This leaves a mixed axial orbit,
using all sixteen units. If $s=0$ it has valuation
six and is impossible by the fourth line. We are
left with $|s|=2$ and $|r|=0$ or $2$. Its valuation
is six or ten by comparison of the two entries.

The remaining $s^2$ budget is sixteen. Every other
row is pure $s$ or pure $r$. Indeed a mixed row
with $c=0$ would have $|r|=2$ and $|s|=2$, giving
unequal valuations. We claim these pure rows attain
their target exactly. For pure $s$ a singleton forces
$a$ rational by the $\sigma$ action. Otherwise we
have $|s|=2$ and $\Delta<4/3$, so the first line
of the table gives the same conclusion. Similarly,
for a pure $r$ a singleton forces $A=L=0$, as does
an orbit of at least four places by the second line
and $\Delta<2/3$. For an orbit of size two we have
$|r|=2$ and $L=0$ by $\sigma^2$, so $a\in\Q(\sqrt5)$.
If $B\ne0$ but $A\ne0$ then $|A/B|\ge2/\sqrt5$.
Indeed $\sigma a/a$ is a norm-one unit of residue one
at two, hence $\pm\phi^{6k}$, and the cases $k=0$
are the two pure directions. This gives
$\Delta\ge 32/23>4/3$ by minimizing in $B$, impossible.
The case $B=0$ costs at least four.

Now $64/x_Z$ is an algebraic integer by the formal
codegree in the center. Thus $A/s$ for pure $s$ or
$\sqrt5 B/r'$ for pure $r$ is the reciprocal of a
signed odd integer, by the valuation and, for pure
$r$, divisibility at five. A value other than one
costs more than $4/3$ in $D_h$ for pure $s$ by the
squared distance bound. The same holds for pure $r$
by the same bound multiplied by the orbit size if
this is at least two. For a singleton pure $r$ with
$|r|=2$, the cost is at least $8/3$ in the second
sum of $D_h$ since all the other pure $r$ contributions
are nonnegative and the mixed orbit then has $r=0$.
For $|r|=4$ the squared distance alone suffices.

On the mixed axial orbit the three sums of $D_h$
now give, after aligning signs and axes,
\begin{gather*}
 2\sqrt5-1/6<\sqrt5 A\le2\sqrt5,
 \qquad \sqrt5 B=0\ \text{or}\ 2-1/6<\sqrt5 B\le2,\\
 2-1/12<\sqrt5\Re L\le2,\qquad \sqrt5|L|\le2 .
\end{gather*}
Indeed the upper bounds follow from the norm inequalities
after removing all pure rows, and $r=0$ forces $B=0$
by the same inequalities. If $r=0$ the absolute
conjugates have ratio at most
$(2\sqrt5-1/6+4)/(2\sqrt5-1/6-4)<30$.
If $|r|=2$ they all have absolute values between one
and eleven in the displayed scaling, using
$\sqrt5|\Im L|<.58$. Thus the fifth and sixth lines
apply, contradicting $\Delta<2/3$. This proves the
required bound and finishes the proof.
\end{proof}
\subsection{A ratio of two real modes}

\begin{lemma}\label{lem:oct40ratio}
For line $8$ of \eqref{eq:o40rows} we have
\[
 \widehat p_8<-.089,\qquad
 -\frac1{2\sqrt{40}}\le\widehat p_R<-.02,\qquad
     0<\frac{\widehat p_R}{\widehat p_8}<\frac2{\sqrt5}.
\]
\end{lemma}
\begin{proof}
For the lower bound at $R$ use $a_R=1/2$.
For the remaining bounds apply \eqref{eq:octdual}
as in Section~\ref{sec:oct40lower}, without the
marking at three. In particular, the lower bound on
$z_0$ from $(x,y,h,t)=(2.5,.25,0,1)$ with zero lists
exceeds $.1122$. Since the mixed signs were excluded
in obtaining \eqref{eq:o40rows}, convexity in
\eqref{eq:octpure} at $.112$ and $1/7$ gives
\[
         E_*+11.02 z_0<2.5743 .
\]
For a real character $\chi$ use
$A_i=-u_i^2-a\chi(i)$ and $B_i=2u_i$. Then
$E_*+11.02 z_0-a\widehat p_\chi$ is bounded below
by the corresponding linear form at $t=11.02$
up to $a p_0$. Indeed
$y_i^2/p_i\ge 2u_i y_i-u_i^2p_i$.
Take $h=0$ and use the inverse positions in increasing
index order as before. Here are two sets of multipliers
and strict lower bounds including the vacuum error.
\[
\begin{array}{c|rrr|c|c}
\chi &x&y&a&u&\text{bound}\\\hline
8&34&4.9&3.2&(1.10,.54,.90,2.17,1.22,.63,.98)&2.863\\
R&30&4.5&5&(1.2,.5,1,2,1.1,.6,.9)&2.712
\end{array}
\]
For instance, all three bounds can be checked in
\rankfile{checks/oct40lower.py\#L31}{\texttt{bound}} of \rankfile{checks/oct40lower.py}{\nolinkurl{checks/oct40lower.py}}.
They imply the two upper bounds in the statement.
The ratio bound follows since
$1/(2\sqrt{40})<.089\cdot2/\sqrt5$.
\end{proof}
\subsection{Two columns on the twist-one positions}

Put $C=S_2$ and $V=ST_2^8S^{-1}$ in the notation of
Lemma~\ref{lem:octlastdiag}. We use their columns on induction and retain the
coordinates of twist one.
For $Z$ off induction set
\[
     s_Z=(VW_8)_Z,\qquad u_Z'=(VW_R)_Z,\qquad
     e_Z=(VW_J)_Z,\qquad k_Z=v_\pi(x_Z).
\]
Write $z_Z$ for the seven coordinates of the $C$-row
in Proposition~\ref{prop:oct40local}. Use signed
translations, acting on all columns at once.

\begin{lemma}\label{lem:oct40frames}
On line $8$ of \eqref{eq:o40rows} the supports of
$s,u'$ coincide. Either they have eight positions
of $k=2$ with $|s|=|u'|=1$, or they have two
positions of $k=6$ with $|s|=|u'|=2$, forming one
orbit.

On line $12$ only $e$ is present off induction.
The following are the possibilities for its support.
\begin{enumerate}
\item One orbit of size eight with $k=2$, $|e|=1$.
\item One orbit of size four with $k=6$, $|e|=\sqrt2$,
with only mode $8$ in the $C$-row. The signed
stabilizer includes $\tau$ with negative sign.
\item Two orbits of size four with $k=6$, $|e|=1$.
Up to sign and translation, the $C$-rows have coordinates
\[
 z_A=(-8,0,0,0,0,-8,-8),\qquad
 z_B=(0,0,0,-8,-8,-8,8).
\]
The signed stabilizers include $\theta\tau$ with positive
sign and $\theta$ with negative sign, respectively.
\end{enumerate}
In the last case one may instead choose signed translates
with $e_A=1$, $e_B=\mathrm i$.
\end{lemma}
\begin{proof}
For the active modes $8,R,J,\bar J$ on line $8$,
or $J,\bar J$ on line $12$, the projection of
$VW_\eta$ on induction is zero, by the mass $1/2$
at the top level. On the other modes $V$ fixes
$W_\eta$. All the images lie on $T_2=1$ and in
$\mathcal B$. Indeed $V=S_2T_2^8 S_2^{-1}$ and the
lower unipotent of parameter $-8$ preserves the
upper invariance here. In the unipotent factorization
its diagonal is one modulo eight, acting trivially on
induction. The two rows are translated together by the
signed permutations. For $C$ this uses that the inverses
of dyadic diagonals act like the diagonals on induction.
For $V$ use the invariance of the top level.

On line $8$, $X_8=-a_8=-1/2$ gives
\[
        P C W_8=-\frac{W_8+VW_8}{2\sqrt8},\qquad
                      s_Z=-z_{Z,1}/8
\]
with $P$ the projection onto $T_2=1$ and the second
equality on $P$ off induction. Indeed $(1+V)/2$ takes
the component of level at most eight by the lower
unipotents, and the compressed Weyl bound is attained
there, as in \eqref{eq:mnodd}. Thus $s_Z$ is integral
by the same triangular reduction as for
Proposition~\ref{prop:oct40two}. At order $105$ the row
starting at $z_1$ is $8(z_1-z_3+z_4-z_5+z_6)$, with
$z_3,z_4,z_5,z_6$ divisible by eight.

Write $F_Z(g)=8 V_{Z,A_g}$. These rational numbers
are even integers. Indeed the matrix $V B V$ for the
global character diagonal of $A_\tau$ is integral
by Lemma~\ref{lem:octlastdiag} and its proof.
Apply it to $e_{A_g}+e_{A_{g\tau}}$, fixed by $V$.
At $Z$ off induction the result is
$V_{Z,A_g}g(U_\tau-\tau U_\tau)$. The second factor
has valuation $5/2$ by Corollary~\ref{cor:octlastdiag}.
Thus $4V_{Z,A_g}$ is integral at two. Away from two
use the prime-to-two congruence action of the dyadic
factor, integral there by Theorem~\ref{thm:localintegral}.
The induction entries follow immediately from the
compression. For $g=\sigma^h$ we have off induction
\[
 F_Z(g)=s_Z+(-1)^h u_Z'+2\Re(\mathrm i^{-h}e_Z),
                      \qquad F_Z(g\tau)=-F_Z(g).
\]
Consequently $u_Z'$ and both parts of $2e_Z$ are
integers. In particular $|u'_Z|\le2$ by the
norm of $VW_R$, and the two parts of $2e_Z$ each
have modulus at most four, since every nonzero
entry occurs on at least two positions up to
multiplication by a Gaussian unit.

Here are the remaining details of the finite verification
in \rankfile{checks/oct40frames.cc}{\nolinkurl{checks/oct40frames.cc}}, which uses
\rankfile{checks/oct40local.cc}{\nolinkurl{checks/oct40local.cc}}. Keep only positions
with $F_Z\ne0$. On $P$ off induction the totals of the
five squared $C$ coordinates, in the normalization of
Proposition~\ref{prop:oct40local}, are
\[
 640,\quad 2048a_8-512,\quad 2048a_R-8c_R^2,\quad
 2048a_{20}-8c_{20}^2,\quad 1024 .
\]
These follow from the $CC$ Gram form in
Section~\ref{sec:oct40lower} after removing induction.
Use them as upper bounds on the retained rows. The
squared norms of $s,u',2e$ are $8,8,32$ on line $8$
and $0,0,32$ on line $12$. Impose also
\[
     \sum_Z z_{Z,2}u'_Z=0,\qquad
     \sum_Z (z_{Z,5}+\mathrm i z_{Z,6})\overline e_Z=0 .
\]
In fact in these pairings with $C$ only the lower level
contributes, where $V$ acts as the identity, and the
vacuum coefficients of the active modes in question
are zero.

Enumerate the $C$-rows under these bounds with the
same linear congruences as in
Proposition~\ref{prop:oct40local}. Allow common
valuation $k=2$ or $k\ge6$, since $d_Z\in\Z_2+2\mathcal O$.
Use the least $C$-row up to translation and sign, and
all integral choices of $s,u',2e$ allowed above, with
even $F_Z$. Take the minimum orbit size $n$ from the
joint mode support of both rows, by the common sign
rule there. Use the resulting parts of size $n$ with
arbitrary repetitions, subtracting the squared norms
and pairings and checking Cauchy--Schwarz on the
remainder. Indeed a larger orbit repeats the minimum
list of paired rows up to sign.

For each $k\in G$ apply integrality of $V B V$ again,
now to the local diagonal of Lemma~\ref{lem:localrotation}
for $A_k$. Here $V=R_{8,2} D_2(-1)$ and the diagonal
factor commutes with $R_{8,2}$. With
$u_Z(g)=64 C_{Z,A_g}$ we get
\[
 \sum_Z F_Z(i)F_Z(j)\big(u_Z(k)/u_Z(1)-1\big)\equiv0
                        \pmod{64}\qquad(i,j\in G),
\]
including induction and using $1$ for the group identity.
Use $i,j\in\{1,\sigma,\theta,\sigma^3\}$. As before,
compute on a part of size $n$ by summing over all
eight translates and multiplying by $n/8$.
The counts per choice of signs are as follows. The last
column gives the numbers after the congruences in the
order of the alternatives in the statement.
\[
\begin{array}{cc|rr|rr|l}
 \text{line}&\text{order}&|c_R|&|c_{20}|&
          \text{parts}&\text{lists}&\text{remaining}\\ \hline
 8&105&0&8&125&4535&16,8\\
 8&229&0&0&193&8618&44,8\\
 8&229&0&16&77&1514&8,0\\
 12&105&0&8&84&289&12,4,4\\
 12&105&16&8&52&145&4,4,4\\
 12&229&0&0&112&375&20,4,4\\
 12&229&16&0&68&195&8,4,4
\end{array}
\]
Here $c_R,c_{20}$ take either sign, with
$(c_5,c_8,c_J)=(-4,-8,0)$ throughout, as checked
in \rankfile{checks/oct40lower.py}{\nolinkurl{checks/oct40lower.py}}.
The orbit assertions follow since a single part cannot
split, and the two parts in the last alternative have
different $C$-supports. On each of them the four
Gaussian units occur up to sign by $\sigma$ translation.
\end{proof}

\begin{proposition}\label{prop:oct40eight}
Line $8$ of \eqref{eq:o40rows} is impossible.
\end{proposition}
\begin{proof}
Write $m_Z=x_Z/64$ and denote the $8,R$ support in
Lemma~\ref{lem:oct40frames} by $I$. From
$VS=ST_2^8$, pairing with the two real modes gives
\[
 8\widehat p_8=\sum_{Z\in I}s_Z\widehat m_{Z,8},
 \qquad 8\widehat p_R=\sum_{Z\in I}u'_Z\widehat m_{Z,R}.
\]
If $|I|=2$, the common signed stabilizer requires
$\theta m_Z=m_Z$ and $\tau m_Z=-m_Z$. Thus
$m_Z=\sqrt2(a+b\sqrt5)$, $a,b\in\Q$. Translation
shows that $|\widehat p_R/\widehat p_8|=|b\sqrt5/a|$.
This is zero or at least $2/\sqrt5$ by the norm-one
unit argument in Proposition~\ref{prop:oct40two}.
Both possibilities contradict Lemma~\ref{lem:oct40ratio}.

Suppose $|I|=8$. Each $d_Z$ here is a dyadic unit
and a $d$-number. The only nonconstant sign pattern
on the two orders is the character of conductor five,
up to overall sign. This follows by the same test as
Proposition~\ref{prop:oct40local}, here just taking
the seven nonconstant basis coefficients modulo two
in the unit normalized at its constant coordinate.
See \rankfile{checks/oct40frames.cc\#L156}{\texttt{signs5}} in the check. Since $p$ is totally
positive and $\Tr m_Z=0$, $m_Z$ has this sign pattern.
Its sums over the two fibers of the character of
conductor five are opposite. Consequently
\[
     |\widehat m_{Z,8}\pm\widehat m_{Z,R}|
                                \le |\widehat m_{Z,5}| .
\]
The same odd Weyl estimate as in \eqref{eq:oct40norm}
now applies to mode five on $T_2=1$. Its input has
squared norm $8(t+r)/2=3$ there. Keeping induction
and $I$ on the output, we obtain
\[
 8\widehat p_5^2+8(\widehat p_8+\widehat p_R)^2
 \le 8\widehat p_5^2+\sum_{Z\in I}|\widehat m_{Z,5}|^2
 \le 3/5 .
\]
But inversion at zero gives
\[
 \sqrt{3/20}\ge |\widehat p_5+\widehat p_8+\widehat p_R|
 \ge 1-8p_0-2/\sqrt{20}-1/\sqrt{40}>.394,
\]
which is impossible.
\end{proof}
\subsection{Signs of the dimensions on the short orbits}

\begin{proposition}\label{prop:oct40joint}
In line $12$ of \eqref{eq:o40rows}, alternative one of
Lemma~\ref{lem:oct40frames} is impossible.
In alternative two the order is $105$ and the real
signs of $x_Z$ on the orbit, up to common sign, are
the character of conductor $8$ or $R$.
In alternative three the real signs of $x_A$ are
the character of conductor five. The signs of
$x_B$ are invariant under $\tau$.
\end{proposition}

\begin{proof}
We now apply both the linear equation $VS e_0=S e_0$
and integrality of $V H V$ for two global character
diagonals $H$. The latter uses the entries of
the positive center, as in
Lemma~\ref{lem:octlastdiag}. We give the small
calculation in \rankfile{checks/oct40joint.cc}{\nolinkurl{checks/oct40joint.cc}}.
It uses \rankfile{checks/octforty.cc}{\nolinkurl{checks/octforty.cc}} for the
arithmetic of Section~\ref{sec:octforty}.

Choose a signed representative of each orbit on the
support, including the vacuum on induction. Write
$x=x_Z$ with the chosen sign and
$f(i)=4V_{Z,A_i}$ with the same sign.
Index by $0,\ldots,7$ as in Section~\ref{sec:octforty}
and put
\[
 P=(1,0,-1,0,-1,0,1,0),\qquad
 Q=(0,-1,0,1,0,1,0,-1).
\]
In the following list $s$ denotes a generator of
the stabilizer with the sign of its action on
the representative. Put $s=0$ for a trivial stabilizer.
The vacuum data are $(k,s,f)=(2,0,4e_0-P)$.
The three alternatives give the following additional
triples, choosing $e_Z$ up to multiplication by a
Gaussian unit as in Lemma~\ref{lem:oct40frames}:
\[
\begin{array}{c|ll}
 1&(2,0,P)\\
 2&(6,-4,P+Q)\\
 3&(6,6,P)&(6,-2,Q).
\end{array}
\]
Indeed $P,Q$ correspond to $e_Z=1,-\mathrm i$.
The stabilizer is that on the positions, so in
particular $|s|(x)=\operatorname{sgn}(s)x$ when
$s\ne0$, using $|s|$ as an index.

For each triple sum over representatives $g$ for
$G$ modulo its stabilizer, taking the smaller index
in each pair. A signed translate has dimension
numerator $g(x)$ and row $f(g^{-1}i)$, with signs
cancelling in the following products. We need
\begin{align}
 \sum_{Z,g} f(g^{-1})\,g(x)&=4\beta ,
                         \label{eq:o40linear}\\
 \sum_{Z,g} f(g^{-1}) f(g^{-1}i)\,g\left(\frac{h(x)}x\right)
   &\equiv0\pmod{16},\qquad
       i=1,\sigma,\quad h=\sigma,\tau .\label{eq:o40global}
\end{align}
Here the outer sum is over the chosen representatives
$Z$, and $1$ in the list of $i$ denotes the group
identity. Indeed these are the vacuum entry in the
linear equation and the $(0,A_i)$ entries of the
two conjugated character diagonals, by the character
formula for $A_h$.

For each representative impose
\[
 T(x g A_2)\subset16\Z_2\quad(g\in G),
 \qquad v_\pi(x)=k,\qquad
                v_\pi(g(x)-x)>k\quad(g\in G).
\]
The first condition is \eqref{eq:octfortyspan},
and the last follows by congruence on the geometric block,
since all $U_g$ have residue one.
Take $T(x)=16$ at the vacuum and zero elsewhere,
and impose the stabilizer equations.
Use linear reduction and valuation splitting
modulo $2^{16}$ as in Section~\ref{sec:octforty}.
For the vacuum one may take a generator of the
homogeneous lattice before imposing the trace,
with $T(x)/16$ odd, and rescale it to a particular
solution. Split into cosets $x_*+L$ on which
$x_*$ has the prescribed valuation and
$v_\pi(L)\ge k+8$. On such a coset the real signs
up to reversal are determined by $x_*/\pi^k$
modulo four, where $\pi$ generates the prime above
two as in Section~\ref{sec:octforty}. Here $k$ is
even. Take constant signs on induction and nonconstant
signs off induction, compatible with the stabilizer.

Test \eqref{eq:o40linear} modulo $1024$ and
\eqref{eq:o40global} modulo $16$. On each coset
these are affine linear. Indeed for $w\in L$ we
have $w/x_*\in4\mathcal O$, so
\[
   \frac{h(x_*+w)}{x_*+w}\equiv
   \frac{h(x_*)}{x_*}\left(1+
       \frac{h(w)}{h(x_*)}-\frac{w}{x_*}\right)
                                  \pmod {16}.
\]
Evaluate at the base point and after adding
each generator of $L$, using the common power
$\pi^k$ to cancel before unit inversion.
Scale the four congruences by $64$ to use
the same modulus $1024$ on all forty coordinates.
Test membership of the sum of the constant parts
in the span of the differences.

Here are the counts for the three alternatives,
with the sign masks of the representatives off
induction on the remaining cosets. A mask records
the negative signs as set bits in the indexing above,
normalizing the first sign to be positive.
\[
\begin{array}{cc|rr|l}
\text{order}&\text{case}&\text{tuples}&
                 \text{remaining}&\text{masks}\\\hline
105&1&256&0&\\
   &2&1024&64&90,\ 240\\
   &3&8192&256&(170,102),\ (170,204)\\
229&1&64&0&\\
   &2&256&0&\\
   &3&4096&256&(170,102),\ (170,204)
\end{array}
\]
This proves the assertions.
\end{proof}

\subsection{A difference of two local characters}

\begin{theorem}\label{thm:oct40end}
The field $\Q(\zeta_{40})^+$ does not occur in
Theorem~\ref{thm:octthird}.
\end{theorem}
\begin{proof}
By Propositions~\ref{prop:oct40lower}, \ref{prop:oct40local},
\ref{prop:oct40angles}, \ref{prop:oct40two},
\ref{prop:oct40eight} and~\ref{prop:oct40joint}
we are on line $12$ of \eqref{eq:o40rows}, in one
of the last two cases of Lemma~\ref{lem:oct40frames}.
Write $C=S_2$ and $N=4V$. The matrix $N$ is
symmetric and rational. Indeed it is Hermitian, and
Galois conjugation of $S$ on the right by signed
permutations preserves the primitive dyadic phases
as a set. Take the diagonal $H$ on the geometric
vacuum block at two, extended by zero, with
\[
          H_Y=\frac{C_{Y,A_\tau}-C_{Y,A_\theta}}{C_{Y,0}}.
\]
Both induction positions belong to this block since
their entries in the vacuum row of $C$ are nonzero.
Then
\begin{equation}\label{eq:o40final}
                         NHN\equiv0\pmod{16}
\end{equation}
by Lemma~\ref{lem:localrotation} with $m=8$.
Indeed $V=C^{-2}R_{8,2}$ and $C^2$ is a signed
permutation.

Put $F=\Q(\zeta_8)$, $L=\{1,\theta,\tau,\theta\tau\}$
and $P(g)=\Re\eta_J(g)$.
On induction $N_{0,A_g}=4\mathbf1_{g=1}-P(g)$
and $P$ is supported on $L$, where it has values
$1,-1,-1,1$. For any off-induction position $Y$,
\[
               N_{A_g,Y}=P(g)N_{0,Y}\qquad(g\in L)
\]
since only $J,\bar J$ occur there.
Choose an off-induction position $Z$ with $N_{0,Z}=\pm1$,
on the orbit of $A$ in the two-orbit case.
This is possible by the lemma and translation by $\sigma$.
In the $(0,Z)$ entry of \eqref{eq:o40final} the
contribution of induction is
\[
            N_{0,Z}\big(4H_0-\Tr_{F/\Q}(H_0)\big).
\]
Indeed $H_{A_g}$ for $g\in L$ are the four conjugates
by dyadic translation.

The rest of the entry is rational. For a single orbit
the $C$-row has only mode eight, so $H_Y=-2$ on that
orbit. For two orbits $H_Y=0$ on the orbit of $A$
since $\theta\tau$ fixes each position there with
positive sign. On the orbit of $B$ the entries in the
$C$-row are purely imaginary by the displayed
coordinates in Lemma~\ref{lem:oct40frames}. Thus
$H_Y\in\Q(\sqrt2)$. The signed translation by
$\theta\tau$ pairs positions on this orbit with
conjugate values of $H_Y$, since on $F$ it negates
$\sqrt2$. The weights $N_{0,Y}N_{Y,Z}$ agree on
each pair. Indeed $N$ commutes with this signed
permutation, which fixes $Z$ positively and takes
$0$ to $A_{\theta\tau}$, and
$N_{A_{\theta\tau},Y}=N_{0,Y}$.

Finally \eqref{eq:o40digits} and the table in
Lemma~\ref{lem:oct40frames} give
\[
  64C_{0,0}=6+a\sqrt2+\mathrm i b,\qquad
  a=-1+c_R/8\ \text{odd},\qquad b=c_{20}/2\in\{0,\pm4\}.
\]
Consequently
\[
 4H_0+8=\frac{16(3+\mathrm i b)}{6+a\sqrt2+\mathrm i b}
        \equiv8\sqrt2\pmod{16}.
\]
For the congruence divide the denominator by $\sqrt2$.
The resulting unit and $3+\mathrm i b$ are both
one modulo $\sqrt2$. As $\sqrt2=\zeta_8-\zeta_8^3$,
the coefficient of $\zeta_8$ in the integral power
basis is eight modulo sixteen. No rational summand
can change this coefficient. This contradicts
\eqref{eq:o40final}.
\end{proof}
\section{Three moments on a dyadic block at conductor 60}
\label{sec:oct60cross}

\begin{proposition}\label{prop:oct60cross}
In the notation of Section~\ref{sec:oct60pack}, the
orders $H(0,1)$ and $H(1,0)$ are also impossible.
\end{proposition}

\subsection{Orbit sums and interpolation}

We give the moment argument for use here and in
Section~\ref{sec:oct60moments}. Throughout take $h=20$,
$d=64$, $q=dp$, $\alpha_Z=d S_{Z,0}$, and put
\[
     g_{2j+b}=\sigma^j\tau^b,\qquad U_i(a)=g_i(a)/a
                  \quad(0\le j<4,\ 0\le b<2).
\]
Recall that $U_i(\alpha_Z)$ is the eigenvalue of $A_{g_i}$
at $Z$. Hence for any integer polynomial $f$,
\[
       \sum_Z\alpha_Z^2 f(U(\alpha_Z))\in d^2\Z
\]
by taking the unit coefficient in the center.
We use two restrictions of this sum modulo $4096$.
First, we may sum over just the labels
with every $U_i(\alpha_Z)$ of residue one at two.
Indeed multiply $f$ by
$\big(\prod_{i=1}^7(1+U_i+\cdots+U_i^{14})\big)^{2^N}$
for large $N$.
In $\F_{16}^\times$ each geometric sum is
one at $1$ and zero elsewhere, so powering lifts this
indicator modulo $4096$. The $\alpha_Z$ are integral
at two. Write
\[
     k=2v_2(\alpha_Z),\qquad
     \alpha_Z=2^{\lfloor k/2\rfloor}\pi^{k\bmod2} y .
\]
The restriction is equivalent to $y$ having residue one,
since $\sigma$ fixes $\pi$ and induces a generator on
the residue field, and $\tau\pi/\pi=s-2$.

Alternatively we may sum over the geometric vacuum
block $\mathcal B$ at two. Indeed multiply by its
idempotent, integral over the completed splitting
valuation ring by idempotent lifting. The resulting
sum is zero modulo $4096$. When all the ratios have
residue one at the vacuum, character congruence gives
the same condition on the whole block.

Set $F_f(a)=\Tr(a^2f(U(a)))$. When induction is included,
its contribution is $F_f(q)$. For either restriction, group
the other labels by conjugacy of $\alpha_Z$ up to sign. The multiset of these sign classes
is invariant under $G$ by the signed permutations whenever
the selected labels are stable under diagonal lifts of $G$.
This holds for the first restriction since residue one is
preserved by conjugacy. We check it below for $\mathcal B$.
Thus each group contributes an integer multiple of $F_f(\alpha_Z)/m$,
where
\[
       L=\{g:g\alpha_Z=\pm\alpha_Z\},\qquad m=|L|.
\]
We have $\Tr(\alpha_Z)=0$ off induction by orthogonality
to $I(1)$. All labels satisfy
\[
  \alpha_Z\in\Lambda=
  \{a\in\mathcal O:\Tr(a\textstyle\sum_g gA_2)\subset64\Z_2\},
\]
as in Section~\ref{sec:oct60gain}. Labels with $k\ge12$
contribute zero modulo $4096$ term by term.

For units of residue one let $\mathcal P$ be the
class of the product of code $1791$ modulo $32$,
allowing odd rational scaling and the square multipliers
of Section~\ref{sec:oct60base}. In class $1791$
the residue field of $A_2$ is prime by that section, so
$q$ has residue one and lies in $\mathcal P$.
No $\alpha_Z$ off induction belongs to $\mathcal P$.
Indeed its invariant ideal gives, up to rational factors
and those multipliers, a product with binary exponents
on $u_1,\ldots,u_7,s,Y$. Of the $512$ products only
the product of all nine factors gives $\mathcal P$,
as checked by the four successive digits of that section
after adjustment to residue one. This product has
constant sign at all embeddings, contrary to trace zero.

We encode the polynomials by coefficient and digit
word pairs. A single digit $i$ denotes $U_i$, in
particular $U_0=1$. A longer word denotes the product
of $U_i-1$ over its digits.

\paragraph{The interpolation grid.}
To test a congruence on the entries off induction,
consider the $19$ pairs of a subgroup
$L\le G$ and a sign character $\chi$ of $L$.
For $w=\pi^{k\bmod2}y$ impose
$\Tr(w)\equiv0$ and $gw\equiv\chi(g)w$ for $g\in L$
modulo $2^{15}$, and require
$2^{\lfloor k/2\rfloor}w\in\Lambda$. When testing
all units of residue one in $\Lambda$, keep only
the lattice condition and put $k=0$, $m=1$.
Intersect these linear congruences on $y$ by a pivot
of least valuation at each step, and row reduce
the residues over $\F_2$ using $y^2\bmod2$.
Where residue one occurs, normalize the coefficient
on a pivot of residue one to one by odd scaling.
Double the other independent residue directions.
This leaves
\[
            y=b_0+\sum_{i=1}^7 z_i b_i,\qquad
            b_i\in\pi\mathcal O\quad(i>0).
\]
Odd scaling multiplies the moment by an odd square,
so preserves the targets $0$ and the half-modulus.
For a zero target modulo $mM$, or a half-modulus target
with $k=0,m=1$, use the nonnegative integer grid
\[
       \sum_{i=1}^7\big(z_i v_2(b_i)+v_2(z_i!)\big)
                       <v_2(mM)-k-1.
\]
Indeed before the trace the power series in the $z_i$
for the moment converges on $\Z_2^7$, with coefficients
of index $\ell$ of valuation at least
$k+\sum_i\ell_i v_2(b_i)$. The trace rounds this
bound down and adds one. Forward differences of
multi-order $z$ kill all terms with some $\ell_i<z_i$
and gain at least $\sum_i v_2(z_i!)$ on the others.
Thus the differences outside the grid vanish modulo
$mM$. The grid is closed downwards, so Newton
interpolation and continuity give the desired
congruences. This also works for an affine target if all
first differences are covered, and for a moment multiplied
by an integral polynomial in the conjugates of $y$.

\begin{proof}[Proof of Proposition~\ref{prop:oct60cross}]
Keep $C,V,I,W,\eta,q,\theta,\rho,\delta$ of
Section~\ref{sec:oct60pack}. Write $g=g_{2j+b}=\sigma^j\tau^b$
for both a group element and its induction label.
The calculations are in
\rankfile{checks/oct60cross.py}{\nolinkurl{checks/oct60cross.py}} and
\rankfile{checks/oct60cross.cc}{\nolinkurl{checks/oct60cross.cc}}.

\paragraph{A unit chart.}
For $a=0,1$ put $H=H(a,1-a)$ and write
$h_0=1,h_1,\ldots,h_7$ for its displayed basis in
Section~\ref{sec:oct60pack}. At $h=20$ both orders
contain $2\sqrt5$ and $32\mathcal O$, have prime
residue field and are stable under $G$, as checked
on their bases. Put
\[
     \Lambda=64H^\vee
        =\{b\in\mathcal O:\Tr(bH)\subset64\Z_2\}.
\]
Here $\vee$ denotes trace duality. Take $q_*$ with
the following coordinates on $1,x,\ldots,x^7$,
in order of $a$:
\[
 (0,-3,-4,-1,-8,1,4,-4),\qquad (0,-1,-8,-3,-8,-1,0,0).
\]
Both have residue one and $\Tr(q_*H)\subset64\Z_2$.
Thus $q_*H\subseteq\Lambda$, since $H$ is an order.
The index of $64H^\vee$ in $\mathcal O$ is $2^{48-8-20}$
by the discriminant, equal to the index of $q_*H$.
Hence $\Lambda=q_*H$.
Its elements of valuation zero up to odd scalar have the form
\[
                 b(z)=q_*(1+\textstyle\sum_{j=1}^7 z_jh_j),
                   \qquad z_j\in\Z_2 .
\]

Test the six initial classes without $\pi$ modulo
$32$ as in Section~\ref{sec:oct60base}. Membership
in each depends only on $z$ modulo two. Indeed
$1+2^d h_j$ for $1\le d\le4$, $0\le j\le7$ belong to
the multiplier group, including odd scalars,
by the same digit test. These generate $1+2H$
modulo $1+32H$ by successive quotients. Two chart
values congruent in their parameters modulo two
differ by such a multiplier, since $1+\sum z_j h_j$
is a unit in $H$. Of the
$128$ parity choices only the following $32$ yield
any of the six classes, always $1791$:
\[
          z_2\equiv z_1+(1-a)z_4\equiv0\pmod2 .
\]
Thus a unit $b(z)$ belongs to $\mathcal P$ precisely under
these two parity conditions. Direct substitution gives
\[
  (1+\tau)(1-\theta)b(z)
       \equiv16(1+z_1+(1-a)(x^2+x^6))\pmod{32}.
\]
Since $q\in\Lambda$ is a unit of one of the six
classes, it belongs to $\mathcal P$ and
$\delta\notin32\mathcal O$.
In particular $r_{15}\ne1$. Otherwise $CU=U$ by
unitarity, making $SU$ integral at two, whereas
$(SU)_0=\delta/64$.

\paragraph{Two local rows.}
Take the two local rows of Section~\ref{sec:oct60low},
with its bounds and vacuum valuation. Before excluding
$r_{15}=1$ this gives $58240,96320$ pairs respectively.
Throughout,
\[
    (r_5,v_5)\in\{(-1/2,1),(1/2,1),(1/2,0)\},\qquad
    r_{15}\le3/4\ \text{or}\ r_{15}=1.
\]
The case $v_5=0$ occurs $16000,22400$
times respectively. Write $c_g=64 C_{0,g}$,
$b_g=64 V_{0,g}$. Every $c_g$ has real part divisible
by four and odd imaginary part, so all induction labels
lie in $\mathcal B$. At $v_5=1$ the same row test gives
\begin{equation}\label{eq:oct60cross-rotation}
   2\Re\sum_g(1+\eta_g)b_g\,\overline{c_g}/c_g
                                      \equiv0\pmod{512}.
\end{equation}
This uses only $g=1,\tau,\theta,\rho$ and division
by odd Gaussian norms.

\paragraph{The case $v_5=0$.}
Write $N_d+\mathrm i M_d$ for the fourth rotation
entries of Section~\ref{sec:oct60half}.
The vacuum congruences there give
\[
     N_5+v_5+4M_{20}\in2\Z_2,\qquad
           M_{12}+M_{20}+M_{60}\in\tfrac12\Z_2.
\]
For the short check, use the row reduction of
Section~\ref{sec:oct60gram} on the vacuum rows alone,
including the denominator bound $32$ from
$32\mathcal O\subset A_2$. These are the pivot
rows for $N_5,M_{12}$.
Here $t_5=1/2$ by the bounds on $t_5$,
so $u_5=2t_5-v_5=1$ and $N_5=1$. Thus
\[
              |M_{20}|\ge1/4,\qquad
                       |M_{12}|+|M_{60}|\ge1/4 .
\]
Use the direct test of Section~\ref{sec:oct60gram}
at $(2,1,0)$. At fifteen the cost before the factor
$2/\sqrt{15}$ is at most
\[
    \tfrac13(2r+t)\sqrt5+\tfrac23(t-r)\sqrt2+1-t
            \le\tfrac56\sqrt5+\tfrac16\sqrt2,
\]
since $t-v\le1-t$, $t\le1$ and $r\le3/4$.
At five the cost is $1/2+1/2=1$, and on each odd mode
it is at most $2(u_d+b_d')\le2(1-|M_d|)$, with
$b_d'$ the mass on $E_3-E_2$. This gives
\[
 3-10^{-8}\le
 \frac{5\sqrt5+\sqrt2}{3\sqrt{15}}+\frac1{\sqrt5}
       +\frac2{\sqrt{12}}+\frac3{\sqrt{20}}
       +\frac{3}{2\sqrt{60}}<2.98,
\]
a contradiction.

\paragraph{The unit entries.}
Put $K'=2CW$ and $\alpha_Z=64 S_{Z,0}$.
For $Z\in\mathcal B$ write
\[
       64 C_{Z,g}=x_j+\mathrm i(-1)^b y_j,\qquad a_Z=64C_{Z,0}.
\]
These are Gaussian integers as in
Section~\ref{sec:oct60pack}. By Lemma~\ref{lem:localentry},
$a_Z$ is a dyadic unit precisely when $\alpha_Z$ is.
For $Z$ off induction write $\ell=K'_Z$. We have
\begin{align*}
  &\sum_j x_j=0,\quad x_j\in4\Z,\qquad \ell=(x_0+x_2)/8\in\Z,
                 \qquad y_j\equiv\ell\pmod2,\\
  & y_0-y_2\equiv y_1-y_3\equiv0\pmod4,\qquad
       y_0-y_2+y_1-y_3\equiv4\ell\pmod8.
\end{align*}
Indeed the sum follows from $CI=I$.
For the remaining congruences take the eight
unknowns $x_j,y_j$ modulo $64$ with this sum zero.
For every order basis element $v$, write
$\sum_g64 C_{Z,g}\,g(v)=R+\mathrm i T$.
Integrality requires $R+sT,2T\in64\mathcal O$,
using both signs of $\mathrm i$ over $K$ and
$\mathrm i-s\in2\mathcal O_{K(\mathrm i)}$.
Intersect these linear congruences by a pivot
of least valuation and check the displayed
conditions on the resulting generators.

In particular a unit entry off induction has $y_0$ odd
and hence $\ell$ odd.

The odd diagonal group induces all of $G$ on induction.
Indeed $37,-31$ are one modulo four and induce $\sigma,\tau$.
Lift these residues with trivial dyadic component.
The odd diagonal group commutes with $C$ and moves
the vacuum only within induction. Thus it preserves $\mathcal B$ by
Corollary~\ref{cor:localgraph}. Its action on $K'$ has
character $\eta$. On any orbit of unit entries off
induction the stabilizer has trivial image in $G$.
Otherwise the image contains $\tau,\theta$ or $\rho$,
acting with positive sign since $\eta$ is one on
these involutions and $\ell$ is nonzero.
The row is then invariant by this translation.
For $\tau$ this forces the $y_j$ to vanish.
For $\theta$ it gives $y_0=y_2,y_1=y_3$, and for
$\rho$ it gives $y_0=-y_2$, all impossible.

\paragraph{Counting the unit entries.}
We claim that there must be at least $24$ unit
entries off induction in $\mathcal B$.
Use the sum over $\mathcal B$ above. The ratios at
the vacuum have residue one since $q$ does, and
the diagonal action gives stability under lifts of $G$.
Each orbit of unit entries off induction therefore
contributes $F_f(a)$ times its size divided by eight,
where $a=\alpha_Z$ for an orbit representative $Z$.
The orbit size is a multiple of eight by the stabilizer
calculation. For nonunits
the contribution is an integer multiple of $F_f(a)/m$.

Recall that a unit off induction cannot be in
$\mathcal P$ because it has trace zero. Take the three
polynomials in
\rankfile{checks/oct60cross.txt}{\nolinkurl{checks/oct60cross.txt}}.
Their moduli $M$
are $128,256,4096$ in order. The first polynomial is
$(U_2^2-1)(U_4-1)$. They have the following properties.
\begin{enumerate}
\item On the units of residue one in $\Lambda$,
each $F_f$ is zero or $M/2$ modulo $M$.
The first always gives $M/2$. The other two give
$M/2$ simultaneously precisely on $\mathcal P$.
\item On the nonunits occurring here, each $F_f$
vanishes modulo $mM$.
\end{enumerate}
Since $q\in\mathcal P$, induction contributes $M/2$
in all three tests. The first congruence modulo $128$
therefore forces the number of unit entries off
induction divided by eight to be odd.
If this quotient were one, the unique orbit would have to
give the half-modulus for both other polynomials,
contradicting exclusion from $\mathcal P$.
This proves the claim.

Here is the verification of the two properties.
Use the preceding charts and interpolation grid,
implemented in
\rankfile{checks/oct60moments.cc}{\nolinkurl{checks/oct60moments.cc}}.
On $b(z)$ the three targets modulo the respective $M$
are $M/2$ times
\[
            1,\qquad 1+z_2,\qquad
              1+z_1+(1-a)(z_2+z_4).
\]
All first differences are covered by the grid
since the directions $q_*h_j$ have valuations
$2,1,3,2,4,3,4$. The checks use $26,41,197$ nodes.
Odd scaling preserves each congruence.
On nonunits with $k\ge12$ the trace has $m$ identical
copies of each projective summand, itself zero modulo $M$.
For $1\le k<12$ use all $19$ subgroup and sign choices. For $M=4096$, $m=1$ and
$k=2v_2(\alpha_Z)\in\{4,5\}$, write
$\alpha_Z=4\pi^{k-4}y$.
Then $N_K(y)\equiv1\bmod8$. Indeed $y$ is a unit at
two with invariant ideal. Up to odd rational scaling
it is a global unit times powers of $s,Y$, whose
norms are $81,25$. Every global unit has norm one
since $\Q(\sqrt3)$ has no unit of norm $-1$.
In these two tests check instead
\[
                   (5-N_K(y))F_f(\alpha_Z)\equiv0\pmod{4M}.
\]
This suffices since $v_2(5-N_K(y))=2$.
Use the grid with modulus $4M$, as the multiplier
is an integral polynomial in the conjugates of $y$.
This gives $5208$ grid points
per order over the three polynomials.

\paragraph{Second parity.}
Since $\|K'\|^2=32$ and its induction entries are
$2r_5\eta_g=\pm\eta_g$, the $24$ required unit entries
exhaust the remaining mass. Thus $K'$ vanishes off
the unit entries in $\mathcal B$. We have $v_5=1$,
so $Vw=w$ for $w=(I+W)/2$. Also $C^{-1}w=Cw$ since
$C^2$ fixes both modes. Apply Lemma~\ref{lem:localrotation}
at $w$ in row zero, using square root one on induction, with
$\lambda(Z)=C_{Z,\tau}/C_{Z,0}=\overline{a_Z}/a_Z$.
Writing $k'=4Cw=2I+K'$ and multiplying by $256$ gives
\[
 \Re\sum_{Z\in\mathcal B} k'_Z a_Z\lambda(Z)^2
     \equiv2\Re\sum_g(1+\eta_g)b_g\overline{c_g}/c_g
                                                \pmod{512}.
\]
The entries lie in $\Q(\mathrm i)$, so taking real
parts preserves divisibility at two. For every
contributing $a_Z=x+\mathrm i y$, $4\mid x$ and
$y$ is odd. Hence
\[
       \Re(a_Z\lambda(Z)^2)=-3x+\frac{4x^3}{x^2+y^2}
                       \equiv-3x+256(x/4)\pmod{512}.
\]
But $\sum_Z k'_Z a_Z=256$ by $C^2w=w$. In particular
$\sum_Z k'_Z\Re(a_Z)/4=64$ is even. Thus the
left side is $256$ modulo $512$, contrary
to \eqref{eq:oct60cross-rotation}.
\end{proof}

\subsection{Four primes and a separation at five}

We record two properties for later use in
class $1791$, independently of the order at two.
Write $U_h=h(q)/q$, where $q$ is any rational multiple
of $p$ in this class. First, $W$
is locally fixed at $7,11,13,17$.
At such a prime $\ell$, the local Weyl compression
on induction is a symmetric circulant, by translation
through the other diagonals. Suppose $A_h$ is in the
geometric vacuum block there. By character congruence
on all $A_g$ we have $h U_g\equiv U_g$ in the residue
field, or equivalently $g U_h\equiv U_h$.
Moreover by Lemma~\ref{lem:localentry} the local
entry at $(A_h,0)$ divided by that at $(0,0)$
reduces to $U_h$. The same entry occurs for $h^{-1}$
by symmetry, and is nonzero, so $A_{h^{-1}}$ lies
in the block too. Thus $U_h\equiv U_{h^{-1}}\equiv
1/U_h$ by the character congruence.

If $\eta_h=-1$ then $h^2=\theta$, whence
$\theta(q)/q=U_h\,h(U_h)\equiv1$. Normalize $q$
by a rational power of $\ell$ to be a unit there,
using invariance of its ideal and absence of
ramification. For the representative $e$ of class
$1791$, reduction in the power basis gives
\[
 \begin{aligned}
 \theta(x)&=2x^7-13x^5+22x^3-7x,\\
 e&=3x^7-20x^5+2x^4+34x^3-4x^2-13x+4,\\
 e\,\theta(e)&=15+6\sqrt5.
 \end{aligned}
\]
Since $q$ is a rational multiple of $e$ times a
square, $q\,\theta(q)$ is $15+6\sqrt5$ times a
square in $K^\theta$. At $7,13,17$ the square
of Frobenius is $\theta$, and at $11$ Frobenius
itself is $\theta$, by reduction modulo $60$.
Thus $\theta(q)\equiv q$ would make $q\,\theta(q)$
a square in the residue field of $K^\theta$.
At the first three primes this field is quadratic
and the norm $45$ of $15+6\sqrt5$ is a nonsquare.
At $11$ its possible values are $2,6$, both
nonsquares. By translation the blocks therefore
separate the two signs and the claim follows
by Theorem~\ref{li:invariance}.

At five compare class $1791$ with the products with
codes $262,263$ in the nine digits $u_1,\ldots,u_7,s,Y$.
For class $1791$ these digits give $511$ up to sign.
The valuations in powers of $Y$ are odd. After division
of the representatives by $Y$, the twelfth powers modulo
$Y$ are $-1$ for $511$ and $1$ for $262,263$, using
$x^2=3$ in $\F_{25}$. This is unchanged by unit squares
or rational unit factors. Since $\tau$ acts by the fifth
power on residues and negates $Y$, the cube of the
character value on $A_\tau$ reduces to $1$ in the
first case and $-1$ in the other two. On $A_\theta$
the character value reduces to $-1$ by tame inertia.%

\section{Separating a positive orbit at conductor 60}
\label{sec:oct60moments}

\begin{proposition}\label{prop:oct60moments}
At $h=20$ square class $1791$ is impossible.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:oct60gain}, \ref{prop:oct60pack}
and~\ref{prop:oct60cross}, eight orders remain.
Use the orbit sums in Section~\ref{sec:oct60cross},
with $F=F_f$ and the restriction to labels at which
the $U_i$ have residue one. This includes induction,
since $q\in\mathcal P$.

On the restricted set of labels the certificate supplies $f$ and
$M\mid4096$, with
\[
 \begin{array}{ll}
 F(a)\equiv(M/2)\mathbf1_{\mathcal P}(a)\pmod M
       & (a\in\Lambda,\ a\text{ of residue one}),\\
 F(\alpha_Z)\equiv0\pmod {mM}
       & (Z\text{ off induction},
                   \ (k,m)\ne(0,1),\ k<12).
 \end{array}
\]
Thus only induction contributes, giving $M/2$ modulo
$M$, a contradiction.

The replay \rankfile{checks/oct60moments.py}{\nolinkurl{checks/oct60moments.py}} runs the
grid test in \rankfile{checks/oct60moments.cc}{\nolinkurl{checks/oct60moments.cc}}, with
the witnesses in \rankfile{checks/oct60moments.txt}{\nolinkurl{checks/oct60moments.txt}}.
Index the $78$ orders admitting this code at $h=20$ from
zero in lexicographic order of their row Hermite forms.
The four orders $H(a,b)$ have indices $28+4a+b$.
Each line gives the index, $M$, the number of terms,
then coefficient and digit word pairs as in
Section~\ref{sec:oct60cross}. For instance at index $48$,
with $\delta_i=U_i-1$, use
\[
       M=512,\qquad f=504+8U_4+
              \delta_1\delta_2^2\delta_4+\delta_1\delta_2\delta_4^2.
\]
Such polynomials can be found by linear congruences on
the moments of degree at most four.

Use the interpolation grid in Section~\ref{sec:oct60cross}
for both tests. In the first test subdivide once more by the parity
of each $z_i$. On each resulting chart check constancy
of $\mathbf1_{\mathcal P}$ by generating the residues
modulo $32$.

The grid sizes for the eight orders are as follows.
\[
\begin{array}{c|rrrrrrrr}
\text{index}&12&16&21&27&38&48&60&61\\\hline
\text{points}&6876&9473&7057&6984&4463&4478&4132&11200
\end{array}
\]
\end{proof}
\section{A fixed Fourier pair at conductor 60}
\label{sec:oct60fixed}

\begin{proposition}\label{prop:oct60fixed}
At $h=16$ in class $1791$ we have $r_{15}\ne1$.
In addition, eight of the $75$ orders left by
Proposition~\ref{prop:oct60gain} are impossible without
any assumption on $r_{15}$.
\end{proposition}

\begin{proof}
Use the notation and block $\mathcal B$ at three of
Section~\ref{sec:oct60gain}, with $d=32$.
For $Z\in\mathcal B$ with $T_3(Z)\ne1$ write
$\alpha=\alpha_Z$ and $w=(1+\theta)\alpha$.
If $r_{15}=1$ the sum of the induction vectors at
$1,\tau,\sigma,\sigma\tau$ is fixed by $S_2$.
Its full $S$-image is then integral at two. Thus
\begin{equation}\label{eq:oct60fixed}
        (1+\sigma)(1+\tau)\alpha\in32\mathcal O .
\end{equation}
We first show that $w\in4\mathcal O$ in this case.

\subsection*{The small valuations}

The checks are in
\rankfile{checks/oct60fixed.py}{\nolinkurl{checks/oct60fixed.py}}
and \rankfile{checks/oct60fixed.cc}{\nolinkurl{checks/oct60fixed.cc}}.
Write $\alpha=2^{\lfloor k/2\rfloor}\pi^e y$,
$k=2v_2(\alpha)$ and $e=k\bmod2$.
To test $w\notin4\mathcal O$ we need only $0\le k<4$.
For each $k$ impose on $y$ the linear conditions
\[
  \Tr_{K/\Q(\sqrt5)}\alpha\equiv0\pmod{1024},\qquad
  \Tr(\alpha\textstyle\sum_g gA_2)\subset32\Z_2,
  \qquad \eqref{eq:oct60fixed}.
\]
Take the unit residues of this lattice modulo eight.
For comparison use the $512$ products on
$u_1,\ldots,u_7,s,Y$ of Section~\ref{sec:oct60cross}.
Keep only those with a factor $s$, unit part nonsquare
at three, and, after multiplication by $\pi^e$,
both real signs above each embedding of $\Q(\sqrt5)$.
The last condition follows from the relative trace zero.
There are $200$ choices including $e$. Allow all residues
of the square multipliers and odd scaling as in
Section~\ref{sec:oct60base}, giving $384000$ residues
up to odd scaling for each $e$.

For $69$ orders there is no match with $w\notin4\mathcal O$.
For the other six, every match has $k=2$ and code
$504$ or $505$. Thus
\[
       y=\alpha/2,\qquad (1+\theta)y\notin2\mathcal O .
\]
In particular $\rho\alpha\ne-\alpha$, as this equality
would imply $\theta\alpha=-\tau\alpha$ and
$\tau$ acts trivially modulo $2\mathcal O$.

\subsection*{Four small primes}

In this situation $A_\theta$ belongs to $\mathcal B$.
Indeed, the induction labels in this block form a subgroup,
by translation, containing inertia $\rho$. If it does not
contain $\theta$, it is exactly $\{1,\rho\}$.
Its sum would be fixed at three by the block decomposition
of $I(\mathbf1)$, giving $\rho\alpha=-\alpha$.
Now $U_\theta=\theta q/q$ reduces to a sign at three,
since membership of $A_\theta$ in the block gives
$\theta U_\theta\equiv U_\theta$ in the residue field.
Hence $\theta\alpha/\alpha$ reduces to the same sign.
On the residue field $\theta$ acts by the ninth power.
Thus the unit part of $y$ at three, using $s$ as
uniformizer, has sixteenth power one in $\F_{81}$.

The two codes differ by $\phi=u_1$. Since $Y^2\in\Q(\sqrt5)$,
write, up to scaling in $\Q(\sqrt5)^\times$,
\[
             y=z\epsilon^2,\qquad
                z=sY u_4u_5u_6u_7,
\]
with $\epsilon$ a global unit. The discarded scalar
is a unit at two and its unit part at three is in $\F_9$.
It therefore affects none of our three tests, namely
relative trace zero, the sixteenth power condition,
and $(1+\theta)y\notin2\mathcal O$.

Use $\epsilon=\prod_{i=2}^7 u_i^{n_i}$ in these tests.
Indeed the subgroup from Section~\ref{sec:oct60base}
also has index prime to three and five. For each of
these two primes $p$ the seven columns of power
residues $u_i^{(\ell-1)/p}$ at the roots of the
polynomial of $x$ modulo $\ell=61,181$ have rank
seven, taking logarithms in the order-$p$ group.
This proves the assertion by the unit theorem.
The orders of the unit groups in our reductions
have prime factors only $2,3,5$. Here $61$ splits,
$11$ has residue degree two, and we also use
$2,3,5$. The factor $u_1$ can again be discarded.

Put $L(a)=\Tr_{K/\Q(\sqrt5)}(za)$.
Use $L/3$ modulo three and $L/\sqrt5$ modulo five,
both integral by checking the eight basis monomials.
Use $L$ itself modulo $61$ and $11$.
The periods for $n_i$ in these four vanishing tests
are respectively $15,15,30,60$. The check verifies
that multiplication by each $u_i$ to twice the
indicated power preserves the kernel, by taking
the two coordinates in $\Z[\phi]$ modulo the prime.
For the tests on the unit part at three and the
residue at two the period $15$ suffices directly.

Of the $15^6$ choices, the conditions at three and
five leave $10125$, and the condition at two leaves
$6480$. Lifting to period $30$ and testing at $61$
leaves $64$, and lifting to $60$ and testing at $11$
leaves none. This proves $w\in4\mathcal O$.

\subsection*{The norm}

By Lemma~\ref{lem:oct60gain} and the test on $q$
there, some such $Z$ has $\rho\alpha=-\alpha$
and $w\notin8\mathcal O$. Put $b=\alpha/s\in\Q(Y)$.
As in Section~\ref{sec:oct60gain}, the odd unit
part of $N_{\Q(Y)/\Q}b$ is $5$ or $7$ modulo eight.
But \eqref{eq:oct60fixed}, multiplied by $1-\sigma$,
gives $(1-\theta)b\in16\mathcal O$.
Write $b=b_++b_-$ under $\theta$, so $b_-\in8\mathcal O$
and $2s b_+=w$. Thus $v_2(b_+)<2$ and
$1-(b_-/b_+)^2$ is a square in the dyadic completion
of $\Q(\sqrt5)$ by Hensel's lemma. Taking norms of
$b\theta b$ gives a square in $\Q_2$, a contradiction.

Finally omit \eqref{eq:oct60fixed} in the lattice test.
When the same two codes at $k=2$ are the only possible
exceptions, or there is no exception, use the preceding
four primes as needed. Test the norm for
$\rho\alpha=-\alpha$ directly by intersecting
$s\Z_2[Y]$ with the absolute trace congruences,
taking the four coefficients on the resulting lattice
modulo sixteen and requiring $w\notin8\mathcal O$.
This precision suffices since $v_2(\alpha)<2$ here,
as $\tau\alpha=-\theta\alpha$ and
$(1-\tau)\mathcal O\subset2\mathcal O$.
Thus the norm is determined up to a relative
error of valuation greater than two.
Number the $75$ orders from zero in lexicographic
order of their Hermite forms. The indices
$39,43,47,57,63,65,73,74$ fail this test.
\end{proof}
\section{Two square classes and the last order at valuation six}
\label{sec:oct60pairs}

\begin{proposition}\label{prop:oct60pairs}
In classes $1201$ and $1224$ of Section~\ref{sec:oct60base},
$h=16$ is impossible. At $h=20$ the only remaining
order is the span over $\Z_2$ of
\begin{align*}
 &1,\quad x+3x^3+11x^5+2x^7,\quad
 x^2+2x^3+10x^4+5x^5+25x^6+30x^7,\\
 &4x^3+10x^5+28x^7,\quad 16x^4+16x^6+16x^7,\quad
                         16x^5,\quad32x^6,\quad32x^7.
\end{align*}
This also leaves at most one order at $v_2(D)=6$
across all classes.
\end{proposition}

We give the proof, using the computation in
\rankfile{checks/oct60pairs.py}{\nolinkurl{checks/oct60pairs.py}} and
\rankfile{checks/oct60pairs.cc}{\nolinkurl{checks/oct60pairs.cc}}. Write $d=2^{1+h/4}$.
Use the notation of Sections~\ref{sec:oct60gram}
and~\ref{sec:oct60gain}.

\subsection{The induction test}

For each index $h=16,20$ the two classes have
the same list of eight orders. These come directly
from Section~\ref{sec:oct60base}, numbered from zero
in lexicographic order of their row Hermite forms.
At $h=20$ the only other class is $1791$, already
excluded by Proposition~\ref{prop:oct60moments}.
The order displayed above has number four for $h=20$.
In both classes
\[
                     U_\sigma\equiv s\pmod{2\mathcal O}.
\]
Indeed $q=dp$ has residue one, and after the correction
to residue one in Section~\ref{sec:oct60base} all further
square multipliers are one modulo two. Directly compute
$\sigma(q)/q$ at this first digit. Recall
$s=x^5-5x^3+5x$, which is not scalar modulo two.

Use the two rows of Section~\ref{sec:oct60low}
and the Gram test of Section~\ref{sec:oct60gram}
on the fifteen orders to be excluded. The mode at five
is fixed at three. We stop the triangular reduction
before solving for the five masses $l$. Use the direct
inequalities of Section~\ref{sec:oct60gram}, maximizing
first before $N,M$ are known. At an even mode take
$t=(1+v)/2$. At an odd mode maximize the cost
on $u+b=1$, $2|s_d|\le u\le1-|w_d|$.
After $N,M$ are chosen, use the upper endpoints of
$t,u$ before testing the actual values.
Use the induction tests of that section with
the ratios from induction labels, and discard
$r_{15}=1$ with $u_{20}=0$.

For each order the first count gives the number of
row pairs passing the first direct test and the
corresponding triangular congruences. The next column
counts tuples through $t,u$ passing all direct tests.
The last two columns count tuples passing the rotation
tests on induction and those also avoiding the indicated
incompatibility, respectively. The first count is zero
for every omitted order.
\[
\begin{array}{cc|rrrr}
 h&\text{number}&(C,V)&\text{tuples}&\text{induction}
                                       &\text{remaining}\\\hline
 16&0&128&136&72&0\\
 &2&80&148&16&16\\
 &3&1164&136&72&0\\
 &4&980&0&0&0\\
 &5&748&0&0&0\\ \hline
 20&2&2272&28072&688&688\\
 &3&40860&371680&0&0\\
 &6&5216&35736&9592&144\\
 &7&1792&7968&256&256
\end{array}
\]

At $h=20$ on $48$ of the tuples at number two and
all $144$ at number six, there is a positive mass
above $E_3$. It is less than one and occurs on only
one mode of conductor twelve or sixty. Hence the
highest level also has a single mode of mass
$0<m<1$. By Lemma~\ref{lem:octlastdiag},
$(1-m/2)U_\sigma$ is integral up to a scalar at two.
But $m$ is dyadic, so this would make $U_\sigma$
scalar modulo two.

\subsection{Two phases and three residues}

On all remaining tuples,
\[
     t_5=v_5=1,\qquad r_5=0,\qquad
     u_{20}=0,\qquad |w_{20}|=1 .
\]
Put $W=\sum_g\eta(g)e_{A_g}$ with $\eta(\sigma)=-1$,
$\eta(\tau)=1$, and $I=\sum_g e_{A_g}$. The column
$CW$ is off induction, integral and supported on
$T_2=1,-1$, of squared norm four on each phase.
Indeed $\sqrt5\in A_2$ for these orders, so the
real dyadic entries are integral at two by applying
$C$ to $w(\sqrt5)$. The supports and norms follow
from the Gram table. At both phases the $C$-rows
vanish on the modes at twenty.

For an off-induction label $Z$ on either phase
in the geometric vacuum block put
$A_Z(i)=d C_{Z,A_i}$. In the indexing
$i=2j+b$ for $\sigma^j\tau^b$ write
\[
   A_Z(i)=\frac{(-1)^j k+2a_j}4+
       \frac{\mathrm i(-1)^b}4\big(l'+(-1)^j m'\big),
      \qquad (a_j)=(a,b',-a,-b').
\]
Use the integral coordinates and row test of
Section~\ref{sec:oct60gram}, now with scale $d$.
In particular the entries are Gaussian integers of
equal valuation and their pairing with the order
basis is zero modulo $d$. Also
$K_Z=(CW)_Z=2k/d$ is an integer.
For the $n$ distinct translates up to sign, record
the four costs
\[
         n\big(a^2+(b')^2,\ k^2,\ (l')^2,\ (m')^2\big).
\]
Their sums are bounded respectively by
$2d^2,d^2,d^2/2,d^2/2$, by the full norm at fifteen,
the given mass at five, and the bound $1/4$ on
each phase at twelve and sixty. These bounds
and the row tests give $701$ orbits of rows at
$h=16$ number two, and $11339,10205$ at $h=20$
numbers two and seven. If a label orbit has
repeated rows, count the corresponding part
with repetition. The contributions below are summed over
these translates, with the signs cancelling.

First consider $v_{15}=7/8$. This occurs on $256$
tuples at each of the latter two orders.
Use just phase one. For the last two costs the
required totals off induction are
\[
       2d^2(u_j/4-s_j^2),\qquad j=12,60.
\]
Both are $32$ modulo $64$. Yet on every possible
orbit both costs are divisible by $64$. To check
this, retain the orbits with costs bounded by
the actual four totals, using
$2d^2((t_{15}+r_{15})/2-r_{15}^2)$ at fifteen.
On those violating divisibility take all their
translates as inputs to the local character test
of Section~\ref{sec:oct60gram}, dividing the row
by the corresponding entries of the vacuum row.
The $206848,5216$ tests of orbits respectively
all fail.

For the last $16$ and $384$ tuples, respectively,
take the three local characters
$\lambda_j(Z)=A_Z(j)/A_Z(0)$, $j=1,2,3$,
including the same formula on induction.
By Lemma~\ref{lem:localrotation} at the input
$(I+W)/2$ and output $0$ we have
\begin{align*}
 \sum_{Z\text{ off induction}} K_Z A_Z(0)\lambda_j(Z)^2
 &\equiv\sum_g d V_{0,A_g}(1+\eta(g))\lambda_j(A_g)\\
 &\hspace{12mm}-\sum_g A_{A_g}(0)\lambda_j(A_g)^2
                                                      \pmod{4d}.
\end{align*}
Indeed $V$ fixes the input, and $C^{-1}$ takes it
to $(I+CW)/2$. The right sides give $d(-1,1,1)$
on all these tuples. For the left sides take a
multiset of orbits with $K_Z\ne0$ and total
$\sum_Z K_Z^2=4$ on a single phase. Add the
three residues along with the squared norm, starting
at zero and allowing repetition. At each order
there are fifteen residue triples at norm four.
No sum of two of them gives the required triple.
This proves Proposition~\ref{prop:oct60pairs}.%

\section{The last order at valuation six in conductor 60}
\label{sec:oct60sixend}

\begin{theorem}\label{thm:oct60sixend}
In conductor $60$, $v_2(D)=5$ and the only remaining
square classes are $1670$ and $1791$.
\end{theorem}

\begin{proof}
By Propositions~\ref{prop:oct60gram},
\ref{prop:oct60moments}, \ref{prop:oct60pairs}
and the list of Section~\ref{sec:oct60base}
it remains to exclude the displayed order $A_2$ of
Proposition~\ref{prop:oct60pairs} in classes $1201$
and $1224$. Use the notation of
Section~\ref{sec:oct60gain}, with $d=64$.
The mode of conductor five is fixed at three for
both classes, so that $I_H$ is fixed there.
For a label $Z\in\mathcal B$ with $T_3(Z)\ne1$,
put $\alpha=\alpha_Z$ and $w=(1+\theta)\alpha$.
As in that section,
\[
    \Tr_{K/\Q(\sqrt5)}\alpha=0,\qquad
    \Tr(\alpha A_2)\subset 64\Z_2 .
\]
Here the valuation of $\alpha$ in powers of $s$
is \emph{even}. Indeed $q$ has even valuation and
$g(\alpha/q)/(\alpha/q)$ has residue one at three
for every $g$. Taking $g=\rho$ gives the parity and
then the unit part of $\alpha/q$ has residue in
$\F_3$. Thus the unit part of $\alpha$ is nonsquare
in $\F_{81}$ as for $q$.
In particular $\rho\alpha=-\alpha$ is impossible,
since $\rho$ acts by $-1$ on $s$ and trivially
on the residue field.

We check below that
\[
  (1+\theta)(q-\rho q)\notin8\mathcal O,\qquad
  w\in4\mathcal O,\qquad
  \tau\alpha=-\alpha\ \Longrightarrow\ w\in8\mathcal O.
\]
These three assertions give a contradiction by
the orbit argument in the proof of
Lemma~\ref{lem:oct60gain}. Indeed, up to the last
line of that proof, there must be a label as above
with $w\notin8\mathcal O$ and a negatively signed
stabilizer over $\rho$ or $\tau$. Here parity at
three excludes $\rho$ and the third assertion
excludes $\tau$.

The checks are in \rankfile{checks/oct60sixend.py}{\nolinkurl{checks/oct60sixend.py}}
and \rankfile{checks/oct60sixend.cc}{\nolinkurl{checks/oct60sixend.cc}}. Generate $q$
up to odd scaling modulo eight, with residue one,
by Section~\ref{sec:oct60base}. In each class
$\Tr(q A_2)\subset16\Z_2$ leaves $32$ choices,
all giving the first assertion.

For the other two assertions let $L$ be the lattice in
$\mathcal O$ defined by the two trace conditions above.
For the third assertion start with the span of
$x,x^3,x^5,x^7$ in place of the relative trace kernel,
since $\tau x=-x$. Impose the absolute trace
congruences by elimination as in
Section~\ref{sec:oct60gain}.
Write $\alpha=2^v\pi^e y$ with $k=2v_2(\alpha)=2v+e$,
$0\le e\le1$ and $y$ a unit at two.
It suffices to test $k<4$ for the second assertion,
and $k<6$ even for the third. Indeed in the latter
case $\alpha/s\in K^\tau$, unramified at two.

The ideal of $\alpha$ is invariant, by the unit
ratios in Section~\ref{sec:oct60gain}. Thus, up to
odd rational scaling and the square multipliers
of Section~\ref{sec:oct60base}, $y$ is one of the
binary products on $u_1,\ldots,u_7,Y$. There is no
factor $s$ by parity. Require a nonsquare residue
at three using the fortieth power, as $\pi$ has
residue one there. Also require both signs for
$\pi^e y$ above each embedding of $\Q(\sqrt5)$,
by relative trace zero. This leaves $100$ products
for each $e$.

Use all fifteen initial residues for the multipliers
and the successive digits of Section~\ref{sec:oct60base}.
At precision $2^i$ on $y$, require
$2^v\pi^e y\in L+2^{i+v}\mathcal O$.
As soon as $2^{i+v}\ge r$, discard
$w\in r\mathcal O$, with $r=4,8$ respectively.
The nonempty rows, with counts through the first
empty step and repetitions allowed, are
\[
\begin{array}{cc|rrrrr}
 r&k&i=1&2&3&4&5\\ \hline
 4&0&20&16&32&256&0\\
 4&1&300&96&0\\
 8&0&8&2&0\\
 8&2&24&6&0
\end{array}
\]
This proves the assertions.
\end{proof}
\section{Seven orders in square class 1670}
\label{sec:oct60seven}

\begin{proposition}\label{prop:oct60seven}
In class $1670$, $r_{15}\ne1$ and
\[
                    \widehat p_{5}\widehat p_{15}
                                      \widehat p_{60}\ne0.
\]
There are at most seven choices for $A_2$.
\end{proposition}

\begin{proof}
Here $h=16$ by Theorem~\ref{thm:oct60sixend}.
Use $q=32p$ and write
\[
    b=(1+\tau)q,\quad c=(1-\tau)q,\quad
    B=(1+\theta)b,\quad C'=(1+\theta)c .
\]
For each of the $73$ orders admitting this class in
Section~\ref{sec:oct60base}, take all projective lifts
of $q$ to precision sixteen, with residue one. Impose
$\Tr(q A_2)\subset32\Z_2$ and $U_g\in A_2$ for every
$g\in G$. The tests use only these residues by the
trace ideal at two and $16\mathcal O\subset A_2$.
Every remaining lift has
\[
\begin{gathered}
 (1+\sigma)b,\ (1-\sigma)B,\ (1-\sigma)C'
                     \notin32\mathcal O,\qquad
 (1-\theta)b\notin16\mathcal O .
\end{gathered}
\]
These tests too are independent of the lift since
$\tau$ acts trivially modulo two. The first assertion
on $b$ excludes $r_{15}=1$ by the fixed vector in
Section~\ref{sec:oct60gram}. The last three give
the nonvanishing in the statement by the corresponding
character projections. At order number six below we
have in addition
\[
   (1+\sigma)C'\notin32\mathcal O,\qquad
   (1-\theta)c\notin16\mathcal O ,
\]
so that the coefficients at twelve and twenty are also
nonzero.

Repeat the calculation on induction in
Section~\ref{sec:oct60pairs}. For a nonzero coefficient
of $p$ the phase-one mass in Section~\ref{sec:oct60gram}
must be positive, since the odd Weyl factors commute
with $T_2$ and the vacuum lies at phase one.
Use this and $r_{15}\ne1$ as the last test.
Number the $73$ orders from zero in lexicographic
order of their row Hermite forms. The columns after
the order number count pairs of local rows, pairs
passing the preliminary bounds and congruences,
tuples through the masses $t,u$ after the direct tests,
tuples passing the induction test, and tuples passing
the last test. The final column counts those among
the latter with $u_{15}<1$ or $u_5<1$. Orders omitted have
no pairs in the first column.
\[
\begin{array}{r|rrrrrr}
 &\text{pairs}&\text{filtered}&\text{tuples}
                &\text{induction}&\text{last}&\text{partial}\\\hline
 4 &4090&920&2454&822&512&20\\
 5 &2985&1215&1116&542&354&18\\
 6 &2128&744&966&448&216&18\\
 7 &2002&782&0&0&0&0\\
 9 &2002&772&0&0&0&0\\
 11&2128&658&1216&452&292&16\\
 45&1896&670&878&792&628&0\\
 59&4797&1613&5028&2728&1707&54\\
 65&2040&658&520&424&284&0
\end{array}
\]
The calculation is in \rankfile{checks/oct60seven.py}{\nolinkurl{checks/oct60seven.py}},
\rankfile{checks/oct60seven.cc}{\nolinkurl{checks/oct60seven.cc}} and the common
enumeration \rankfile{checks/oct60scan.hpp}{\nolinkurl{checks/oct60scan.hpp}}.
\end{proof}
\section{A quadratic element at conductor 60}
\label{sec:oct60root}

\begin{proposition}\label{prop:oct60root}
At $h=16$ in class $1791$ we have $\sqrt5\notin A$.
More precisely, if $\sqrt5\in A_2$ and $\widehat p_5=0$,
then $z_0>.093$ and $\widehat p_{60}\ne0$.
\end{proposition}

\begin{proof}
The checks are in
\rankfile{checks/oct60root.py}{\nolinkurl{checks/oct60root.py}} and
\rankfile{checks/oct60root.cc}{\nolinkurl{checks/oct60root.cc}}.
We first assume $\sqrt5\in A_2$ and $\widehat p_5=0$.
Thus $r_5=0$ by the vacuum test for $\sqrt5$ and
the exclusion of $r_5=1$ in Section~\ref{sec:oct60base}.
Also $\widehat z_5=-\widehat p_5=0$ by local invariance
at three.

Put $q=32p$. Take the residues modulo sixteen of $q$
of residue one, up to odd scaling as in
Section~\ref{sec:oct60base}. Impose
\[
    \Tr(q)\equiv\Tr(q U_g U_j)\equiv
              \Tr(q\sqrt5)\equiv0\pmod {32}.
\]
Each of the $1024$ representatives gives
$(1+\theta)(1-\sigma)q\notin16\mathcal O$.
This difference only involves the modes of conductors
five and sixty. Thus $\widehat p_{60}\ne0$, and
$u_{60}>0$ in the notation of Section~\ref{sec:oct60gram}.

For $t=t_{15},r=r_{15},v=v_{15}$ and $b_d=u_d+N_d$
on the three odd modes put
\begin{align*}
 F={}&\frac{2}{3\sqrt{15}}
   \big((t+2r)\sqrt{10}+(t-r)\sqrt{13}+3(t-v)\big)
   +\frac1{\sqrt5}\\
 &+\frac{3u_{12}+2b_{12}}{\sqrt{12}}
   +\frac{2\sqrt{13}\,u_{20}+4b_{20}}{\sqrt{20}}
   +\frac{3u_{60}+2b_{60}}{\sqrt{60}} .
\end{align*}
Inversion at the vacuum with multipliers $(3,1,2)$
as in Section~\ref{sec:oct60gram} gives
$16z_0\ge6-F-10^{-9}$.
Round up each coefficient of
$t+2r,t-r,t-v,1,u_{12},b_{12},u_{20},b_{20},u_{60},b_{60}$
to a multiple of $10^{-6}$. All ten quantities are nonnegative.

Use all the orders of Section~\ref{sec:oct60base} at
this index and class containing $\sqrt5$.
Take the two local rows of Section~\ref{sec:oct60low},
with $r_5=0$ and $r_{15}\ne1$ by
Proposition~\ref{prop:oct60fixed}. Run the integral
Gram tests of Section~\ref{sec:oct60gram} through
the $(t,u)$ group of columns, omitting the final
$l$ group. Require $u_{60}>0$. Whenever the rounded
upper bound is less than $4.511$, we get $z_0>.093$.
For the rest apply just the rotation tests of that
section on the induction labels, using the ratios
from induction. The counts are
\[
\begin{array}{c|r|r|r|r|r}
\text{orders}&\text{row pairs}&\text{Gram}&u_{60}>0&
        \text{bound}\ge4.511&\text{after rotations}\\\hline
  35 &72816&16649216&14707656&5464&408
\end{array}
\]
Every tuple in the last column has
$b_{12}=b_{20}=b_{60}=0$. This would give
$1-8|y_0|\le 2/\sqrt{15}+1/\sqrt5$, impossible.
This proves the more precise statement.

Now suppose $\sqrt5\in A$ globally.
The integer $\Tr(p\sqrt5)=\sqrt5\,\widehat p_5$
has absolute value less than one. Indeed
the invariant mass on this mode in the dyadic
calculation is $t_5/3$ as $r_5=0$, so
$\sqrt5|\widehat p_5|\le 2t_5/3$ by
Section~\ref{sec:oct60low}.
Thus $\widehat p_5=0$ and $z_0>.093$.
The normalized dimension vector $a$ of
Section~\ref{sec:octenergy} has $a_0<2^{-512}$ and
$a_i^2>.093-2^{-440}$ for $i\ne0$.

Multiplication by $\sqrt5$ in the simple basis gives
a symmetric integer matrix
\[
      M=\begin{pmatrix}0&c^\top\\ c&B\end{pmatrix},
           \qquad M^2=5I,\qquad Ma=\sqrt5\,a .
\]
We allow signed permutations on the last seven coordinates.
If $c=(2,1,0,\ldots,0)$, the relation $Bc=0$ makes
the second column of $B$ minus twice its first.
The first has squared norm one, and its first two
entries vanish by symmetry. Up to signed permutation
it is the third coordinate vector. Hence
$a_2=-2a_1+\sqrt5\,a_0$ and
$a_3=\sqrt5\,a_1-2a_0$.
The sum of squares of $a_1,a_2,a_3$ is at least
$10a_1^2-10^{-10}$, incompatible with the other
four nonunit coordinates.

It remains to consider $c=(1,1,1,1,1,0,0)$.
Put $\phi=(1+\sqrt5)/2$ and
$v=\sqrt{11}\big((a_i)_{i=1}^7-a_0 c/\sqrt5\big)$.
Then $v\perp c$, $Bv=\sqrt5\,v$, $\|v\|^2\le11$ and
$|v_i|\ge1$ for all $i$. Of the first five entries
at least three have the same sign. Since their total
sum over all five is zero, their squared norm is at
least $3+9/2$ by Cauchy's inequality. The last two
entries $T,U$ therefore satisfy $T^2+U^2\le7/2$.

Each of the first five rows of $B$ has four entries
$\pm1$ and all others zero. Indeed $B^2=5I-cc^\top$,
so a lone $\pm2$ is excluded by the inner products $-1$.
By $Bc=0$ each of these rows meets both last columns
or neither. The number $k$ meeting both is even by
the zero sum in the sixth row, and $5-k$ is a sum
of two squares. Hence $k=0,4$. For $k=0$ the last
block is $\left(\begin{smallmatrix}a&b\\ b&-a\end{smallmatrix}\right)$
with $a^2+b^2=5$. The ratio of the larger to the smaller
of $|T|,|U|$ is $(\sqrt5+|a|)/|b|\ge\phi$.
This gives $T^2+U^2\ge1+\phi^2>7/2$.

Let $k=4$. In the first five columns the four rows
meeting both last columns have two-element supports
intersecting pairwise in one position, by their odd
inner products. They have a common position, since
three pairs forming a triangle admit no fourth.
By symmetry this is the index of the remaining row.
After permutation the first row is therefore
$(0,1,1,-1,-1,0,0)$. The next two rows each have
a single $-1$ in columns two and three, by symmetry
and the zero sums. In the last two columns they are
opposite by their inner product, say $(1,1)$ and
$(-1,-1)$ after sign changes.

Write $v=(t,a,b,d,e,T,U)$ with $t>0$. The first row
and $v\perp c$ give $a+b=t/\phi$ and $d+e=-\phi t$.
Every entry has modulus at most $\sqrt5$, so $a,b$
have opposite signs and $d,e$ have the same sign.
In particular $t\ge2/\phi$. Subtracting rows two and
three of the eigenvector equation gives
$|T+U|=\phi^{\pm1}|a-b|$. The larger factor is
impossible since $|a-b|>2$ and $|T+U|\le\sqrt7$.
Thus $|T+U|>2/\phi=\sqrt5-1$, forcing $T,U$ to have
the same sign and $|a-b|\ge2\phi$. Consequently
\[
 11\ge\|v\|^2\ge\tfrac52t^2+\tfrac12(a-b)^2+2
 \ge 10/\phi^2+2\phi^2+2=20-4\sqrt5>11 .
\]
\end{proof}
\section{Phase-one masses in class 1670}
\label{sec:oct60nonzero}

\begin{proposition}\label{prop:oct60nonzero}
In class $1670$ all five nonconstant types have positive
phase-one mass. This leaves at most $2164$ tuples in the
six orders numbered $5,6,11,45,59,65$ in
Section~\ref{sec:oct60seven}.
\end{proposition}

\subsection{Two additive tests}

The following tests work for all seven orders of
Proposition~\ref{prop:oct60seven}. They allow zero
phase-one masses at twelve and twenty. Take the off-induction
rows of Section~\ref{sec:oct60gram} at scale $d=32$,
with the rotation tests there. Thus on the geometric
vacuum block the entries
\[
 c_j(Y)=d C_{Y,A_j},\qquad
 \lambda_j(Y)=c_j(Y)/c_0(Y),\qquad C=S_2,
\]
are known for a proposed row, with $0\le j<8$.
They are Gaussian integers and Gaussian rationals
integral at two, respectively. Here $j$ indexes the
group in the order $2l+k$ for $\sigma^l\tau^k$.
Extend the ratios by zero off the block.

We give the full list of additive congruences used.
First, with $\mathcal M$ any monomial of degree three
or four in $\lambda_1,\ldots,\lambda_7$, use
\[
                 \Re\sum_Y c_0(Y)^2\mathcal M(Y)
                                      \equiv0\pmod{1024}.
\]
Indeed $C\operatorname{diag}(\mathcal M)C^{-1}$
is integral at two by the character algebra of
Lemma~\ref{lem:localrotation}, and the columns of
$C$ at $0,\tau$ are complex conjugates since
$C^2=D_2(-1)$. The degree three test includes
the local Verlinde sums.

For the other tests fix $f=\lambda_j$, $j\ne0$,
write $F_m(f)$ as in Lemma~\ref{lem:localadjacent},
and restrict input and output to induction.
Let $\mathcal W_m$ be the span of modes with expectation
of modulus one for $R_{m,2}$, $m=2,4$.
Choose the twist roots to be one on induction.
For $w\in \mathcal W_m$, $R_{m,2}^{-1}w$ is supported on induction
by unitarity and equality in the compression bound.
Thus we can compute the induction entries of $F_m(f^k)w$
using induction alone. For $m=1$ we have
$T_2 R_{1,2}=C T_2^{-1}$, so
\[
  d^2(F_1(f^k)w)_i=
     \sum_Y c_i(Y) f(Y)^k
                   \sum_l\overline{c_l(Y)}w_l .
\]
Use real parts, output indices $i=0,2,4,6$ and
the vectors $w$ of Section~\ref{sec:oct60gram}.
By Lemma~\ref{lem:localweighted} we have
\begin{align*}
 F_1(f^{2k})w &\equiv F_2(f^k)w\pmod2
            && (w\in \mathcal W_2,\ k=1,2),\\
 (F_1(f^4)+F_2(f^2))w &\equiv
                   2\Re F_4(f)w\pmod4
            && (w\in \mathcal W_2\cap \mathcal W_4),\\
 F_1(f^4)w &\equiv(\Re F_4(f)+\Im F_4(f))w\pmod2
            && (w\in \mathcal W_4).
\end{align*}
The last line follows by adding the two coefficient
congruences at four and dividing by two. In particular
it does not require $R_{2,2}^{-1}w$ to stay on induction.

For the computation multiply the
rotation tests by $d^2$ and put all residues on common
modulus $4096$, doubling the rows of modulus $2048$
and quadrupling those of modulus $1024$.
All contributions are invariant under change of row
sign. Sum them on each orbit up to sign. Indeed the
odd diagonals with residues $37,-31$ modulo $60$ and
trivial dyadic component induce $\sigma,\tau$.
They commute with $C$ and $T_2$ and translate the
induction labels. Thus the distinct translates of
an off-induction row up to sign occur equally often
on its phase.

Each of the five costs of an orbit is divisible by eight.
Indeed use the coordinates of Section~\ref{sec:oct60gram}
at scale $32$. The common valuation of the four norms
fixes the parity of $X_j+Z_j$. Summing over $j$ gives
$l'$ even, since $\sum_jX_j=0$ and $\sum_jZ_j=l'$.
The coordinate equations then give $k,m$ even,
$a\equiv a'$ and $b\equiv b'$ modulo two.
This suffices for orbits of size at least four.
For size two, if a character of order four occurs, the
stabilizer up to sign is the preimage of $\{\pm1\}$
under that character. Thus $\sigma^2$ acts by $-1$,
so $k=l'=m=0$ and $a,a',b,b'$ are even. If only real
characters occur, their parameters are already even.
For size one there is just one real character and its
parameter is a multiple of four.

First take the span of the resulting vectors, appending
the five costs divided by eight in separate positions
for each twist set. Use phases
$1,-1,\mathrm i,-\mathrm i$, two classes of primitive
eighth roots according to the fourth-order character,
and one set for higher phases. At the two eighth-root
classes add the two identical budgets for this span
test. Require membership of the negative induction
residues with the prescribed positive budgets.
Use triangular reduction modulo $4096$, including the
annihilator multiples at nonunit pivots.

The second test takes the costs exactly.
Project the residue vectors onto at most $72$ pivot
positions of their span, taken in order of insertion.
For each twist set enumerate multisets of orbits
meeting all five costs, filling one coordinate at a
time and collecting the distinct sums of residues.
Take two independent copies of each eighth-root list,
as the two phases have equal budgets. Allowing independent
choices can only enlarge the set of possible sums.
One can test the largest list against the affine
spans of all the others first. Then split the lists
into two groups and test whether their sums can add
to the negative induction residues.

\begin{proof}[Proof of Proposition~\ref{prop:oct60nonzero}]
Use the $3993$ tuples in the column labelled \emph{last}
of Section~\ref{sec:oct60seven}. The phase-one masses on
the first two types are $(t+r)/2$ with $t\ge\max(r,-2r)$,
so they are positive exactly when $t>0$. On the last three
types the masses are $u/4$. By Proposition~\ref{prop:oct60seven}
only $u_{12}$ and $u_{20}$ can vanish, and neither vanishes
at order six.

For the tuples with $u_{12}u_{20}=0$ apply the two
preceding tests.
The span test alone suffices except at order four, where
we also impose the exact costs. The counts are
\[
\begin{array}{r|rrr|r}
 \text{index}&u_{12}u_{20}=0&\text{span}&\text{exact costs}
                        &u_{12}u_{20}>0\\\hline
  4&512&56&0&0\\
  5&69&0&-&285\\
  6&0&-&-&216\\
 11&126&0&-&166\\
 45&228&0&-&400\\
 59&738&0&-&969\\
 65&156&0&-&128
\end{array}
\]
The last column gives the complementary tuples before
these tests. The calculation uses
\rankfile{checks/oct60nonzero.py}{\nolinkurl{checks/oct60nonzero.py}}
and \rankfile{checks/oct60nonzero.cc}{\nolinkurl{checks/oct60nonzero.cc}}
with the common computation in
\rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}}.
\end{proof}
\section{A bound on the dyadic twist at precision 64}
\label{sec:octmultitop}

\begin{proposition}\label{prop:octmultitop}
In Proposition~\ref{prop:octmultiunittrace} the order of $T_2$
divides sixteen.
\end{proposition}

Suppose it is $2^a$ with $a\ge5$. We use
\rankfile{checks/octmultitop.cc}{\nolinkurl{checks/octmultitop.cc}} for the lattice calculations
and \rankfile{checks/octmultitop.py}{\nolinkurl{checks/octmultitop.py}} with
\rankfile{checks/octmultitop.txt}{\nolinkurl{checks/octmultitop.txt}} for the real bounds. Use
C++17 and Python~3, leaving the assertions enabled.
At each of the nine indices there is a unique order, and
$A_2=W$ is stable under $G$, as checked on the bases.
We retain $q=64$ and the binary indexing. The conductors
in the order of modes $1,\ldots,7$ are
\[
                  12,8,24,5,60,40,120.
\]
For $b\in A_2$ put $F_i(b)=\sum_g\eta_i(g)g(b)$.

\subsection{The last rotation}

Use $P$ of Lemma~\ref{lem:octlastdiag}, and write
\[
 V=1-2P=S_2 T_2^{2^{a-1}} S_2^{-1}.
\]
Its compression to induction is diagonal in the sign
basis. Write $m_i$ for the masses of $P$. Then $m_0=0$,
since the constant induction vector is fixed, and some
$m_i$ is positive by the nonvanishing of the full vacuum
row of $S$ on the highest phases. The $m_i$ are rational
with dyadic denominators by Lemma~\ref{lem:octlastdiag}
and local integrality away from two.

For $b\in A_2$ the vacuum entry of $Vw(b)$ is
\[
          D(b)=\frac18\sum_i (1-2m_i) F_i(b)
               =b-\frac14\sum_i m_i F_i(b).
\]
We claim that
\begin{equation}\label{eq:octmultitopdiv}
     D(b)\in\mathcal O,\qquad
     b^2\in4A_2\ \Longrightarrow\ D(b)\in2\mathcal O.
\end{equation}
Indeed use \eqref{eq:80par} as in
Section~\ref{sec:octmultinext}, with $j=a-1$ and
$Q(x)=\theta(x^2)$, $\theta=5$ in binary indexing.
The proof by grouping powers in Section~\ref{sec:oct48}
applies for arbitrary $j$: the Fourier inversion there
uses all odd powers at each level through $2^j$.
The coefficient columns are integral by the same argument,
using the integral odd Weyl matrix and its inverse.
The right $S_2$ of the local rotation can be changed to
$S_2^{-1}$ by translating the input by the diagonal at
$-1$. All the translations here preserve $A_2$.

If $b^2\in4A_2$, then $Q^s b\in2^{2^s} A_2$ for $s\ge1$.
Thus the constant term on the right of \eqref{eq:80par}
is divisible by $2^j$. The term with index $t$ is
divisible by $2^{t-1+2^{j-t}}$, also a multiple of $2^j$.
Every coefficient at level $j$ is even. This proves
\eqref{eq:octmultitopdiv}.

Put $v_i=64m_i$. The resulting coefficient rows
\[
       (2F_i(b))_{i\ne0}\quad (b\in A_2),\qquad
       (F_i(b))_{i\ne0}\quad (b^2\in4A_2,\ b\in A_2)
\]
pair with $v$ into $512\mathcal O$. For the second set
use $b\in2\mathcal O$, which follows from $b^2\in4A_2$.
Take a basis of the order for the first set and the
$256$ representatives modulo $2A_2$ for testing the
second condition. It depends only on the residue since
$(b+2x)^2-b^2\in4A_2$. Read all coordinates in the
integral basis. Their span modulo $512$ contains $128$
times every coordinate row. The same containment over
$\Z_2$ follows by iteration. Consequently
\[
                 n_i=16m_i\in\Z.
\]
Use these rows modulo $128$ on $n$. The mass $m_i$
is unavailable to the three rotations of
Section~\ref{sec:octmultibase}, since they use at most
the level-sixteen space at two. At five use only $t-v$
on $(0,\pm1)$ as in Section~\ref{sec:octmultinext}.
Inverting $2p+y$ at zero gives
\[
  3-10^{-9}\le\sum_{i=1}^7\frac{2(1-m_i)}{\sqrt{d_i}},
   \qquad
  \sum_{i=1}^7 n_i\left\lfloor\frac{1000}{\sqrt{d_i}}\right\rfloor
                          \le16\cdot173 .
\]

\paragraph{The diagonal test.}
The existence of an odd label off induction makes a
difference here. Apply the projective tests at sixteen
of Section~\ref{sec:octmultisix} on the two slices of
valuation two for $\beta$ and an odd off-induction
$\alpha$. For each pair use the subring modulo sixteen
generated by
\[
                 \frac{g(\beta)}{\beta},\qquad
                 \frac{g(\alpha)}{\beta}\quad(g\in G).
\]
It is in the reduction of the image of the center under
dimension over $\Z_2$, since the second list gives
dimensions up to sign and unit scaling. The unknown
odd scalar between the two projective representatives
does not change the subring.

For a witness pair test Lemma~\ref{lem:octlastdiag} on
a basis of this subring. Explicitly, put
$u_g=\sum_i n_i\eta_i(g)$ and $E=\{i:n_i>0\}$.
The target for a dimension $b$ is
$u_g(b+g(b))/64$ modulo $\mathcal O$. Multiply all
targets by the least power of two making the coefficients
of $b+g(b)$ have denominator at most sixteen.
They must be in the rational span, modulo $\mathcal O$,
of the rows
\[
          \big((\eta_i(g)+\eta_j(g))e_{i+j}\big)_g,
                       \qquad i,j\in E,
\]
where $e_k$ is the radical of mode $k$ with $e_0=1$.
This follows by expanding the symmetric matrix of the
lemma on its two indices and using covariance on its
coefficients. The \rankfile{checks/octmultitop.cc}{verifier} clears $2^{19}$ and takes a
triangular span modulo $2^{19}$. This suffices because
the entries have denominator at most sixteen, taking
a Fourier coefficient in the $g$ index costs a factor
eight, extracting radical coefficients costs at most
four, and equal indices cost at most another factor two.

The counts after the mass and diagonal tests, per index, are
\[
\begin{array}{c|rr}
 \text{index}&\text{mass}&\text{diagonal}\\\hline
225,241&346&31\\
1120,1195,1197&251&12\\
1145,1147&147&13\\
1149,1151&272&17
\end{array}
\]
The union consists of $51$ distinct lists.
Each dominates componentwise one of the following sixteen
rows, or the separate last row:
\[
\begin{array}{rrrrrrr@{\qquad}rrrrrrr}
0&0&0&0&0&0&16&0&0&0&0&0&8&8\\
0&0&0&0&0&16&0&0&0&0&0&8&0&8\\
0&0&0&0&8&8&0&0&0&0&0&16&0&0\\
0&0&2&0&4&8&4&0&0&8&0&0&0&8\\
0&0&8&0&2&0&4&0&0&8&0&8&0&0\\
0&2&2&2&2&0&0&0&4&2&0&4&0&0\\
2&0&2&0&2&0&4&2&0&4&0&0&0&8\\
4&0&0&0&0&0&4&4&0&2&0&8&0&0\\
\hline
0&0&4&0&4&0&0
\end{array}
\]
Only $1145,1147,1149,1151$ need the separate row,
for four lists each.

\subsection{Real bounds and a last local ratio}

Use the lists of Section~\ref{sec:octmultibase}, with
the refinement at five already indicated. At each mode
take the minimum on its entire list with available mass
$1-n_i/16$, using a lower row for $n$. Each minimum is
nonpositive. We describe the weights in the \rankfile{checks/octmultitop.txt}{data file}
so that no optimization is needed to verify the bounds.

On all seventeen rows the linear test gives $z_0>.113+10^{-8}$.
Here a line \rankfile{checks/octmultitop.txt\#L1}{\texttt{L}} gives the coefficients $x,y,t'$
of $p_0,y_0,z_0$, at scale $10^6$. For each row use
a lower bound greater than $.113t'+10^{-8}$ with $t'>0$.
If the same test
already gives a bound above $t'/7+10^{-8}$, there is
nothing left to check for mixed signs. Otherwise take in turn $p_i$ and $\pm y_i$
for $i\ne0$, adding the same three terms with weights
on lines \rankfile{checks/octmultitop.txt\#L9}{\texttt{M}}, also at scale $10^6$. Take the
best lower bound, subtracting $t'/7+10^{-8}$ for
$t'\ge0$. The resulting positive lower bounds on $p_i$
and upper bounds on $|y_i|$ give $E_*<7/2$, contrary
to \eqref{eq:octmixed} at $.113$.

In the pure case use the seven additional weights $r_i$
of each line \rankfile{checks/octmultitop.txt\#L24}{\texttt{P}} and bound below
\[
 xp_0+yy_0+t'z_0+
                 \sum_{i\ne0}(2r_i y_i-r_i^2 p_i).
\]
The sum is at most $E_*$. Divide the range of $z_0$
at
\[
            .113,\ .118,\ .123,\ .128,\ .133,\ .138,\ 1/7 .
\]
On each interval take either a line \rankfile{checks/octmultitop.txt\#L1}{\texttt{L}} with
lower bound above $t'z$ or a line \rankfile{checks/octmultitop.txt\#L24}{\texttt{P}} with lower
bound above $B(z)+t'z$ at both endpoints $z$, with
margin $10^{-7}$. Convexity and \eqref{eq:octpure}
give the exclusion. All weights are at scale $10^6$
and have absolute values at most $100$ after rescaling,
so the margins absorb the vacuum terms, the shift in
\eqref{eq:octpure}, and the possible excess of $z_0$
over $1/7$ by less than $2^{-440}$. The checker rounds
radicals outwards at scale $10^{12}$ and rounds mode
minima down. This removes the first sixteen rows.

For the separate row use also the two local columns
$C,B$ of Section~\ref{sec:octmultibase}. Test the
integrality of the numerators in \eqref{eq:mbvac},
evenness for $B$, valuation two in uniformizer units
for $C$, and both traces for \eqref{eq:mbpar}. These
are linear congruences in $qY_d,qv,qX_d,qr$ on the
basis, again with $q=64$. For example, after writing
eight times the numerators in the power basis of $\zeta$,
test the three coefficients of orders zero, one and two
in $\zeta-1$ for $C$ modulo sixteen, requiring $0,0,8$,
respectively. Put
\[
                (Y,u,X,r')=64(Y_8,v,X_8,r).
\]
Projecting the congruences to these four variables gives
\[
     Y+u\equiv0\pmod{16},\quad u\equiv0\pmod8,\quad
     X\equiv8\pmod{16},\quad r'\equiv4\pmod8.
\]
With $-32\le r'<64$, $\max(2r',-4r')-64\le u\le64$
and $|X|+|Y|\le64$ this gives $3872$ tuples at each
order. Repeat the pure test using the stated weights
of the lists at eight and five. At eight enlarge the
masses to $a_8+b_8=1$, and minimize at the endpoints
of $|X_8|\le a_8\le1-|Y_8|$. Enlarging is permitted
since each signed list contains zero in its convex hull.
At five minimize over the endpoints
$\max(r,-2r,v)\le t\le(1+v)/2$. The only tuple left is
\[
                         (-32,64,8,-28).
\]

Finally restore both rows of numerators, requiring
$|X_d|+|Y_d|\le1-n_i/16$ at each even conductor
$d=d_i$. There are respectively
$12250,9000,10120,11000$ pairs at the four orders,
in increasing order of their indices. Write $c_h,b_h$ for the vacuum entries on $A_h$
of $S_2,R_{2,2}$, respectively. Since $v=1$, the
constant and five modes are fixed by $R_{2,2}$. Apply
Lemma~\ref{lem:localrotation} to the two half-sums of
these modes, taking the local ratio of $A_g$. As in
Section~\ref{sec:octmultinext} we need
\[
         \sum_{h\in U}b_h\,\frac{c_{h+g}}{c_h}
                    \quad\text{integral at two}
       \qquad(g\in G),
\]
where $U=\{0,1,2,3\}$ or its other coset. Cancel
$\rho^2$ from both numerators in each ratio and test
modulo $4q$ after clearing this denominator in the sum.
No pair passes. This proves
Proposition~\ref{prop:octmultitop}.%

\section{The remaining spectra at precision 64}
\label{sec:octmultispectral}

\begin{proposition}\label{prop:octmultispectral}
Under the hypotheses of Proposition~\ref{prop:octmultiunittrace}, the seven
signs of \eqref{eq:octpure} are all positive. The order
of $T_2$ is sixteen and the index in the list of
Section~\ref{sec:octmultiunittrace} belongs to
\[
                    1120,1145,1147,1149,1151 .
\]
The masses $m_i$ of the primitive sixteenth roots satisfy
$m_1=m_4=0$, $m_2+m_3>0$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultispectral.cc}{\nolinkurl{checks/octmultispectral.cc}} and
\rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}}, with C++17 and
assertions enabled. The following tests determine
the lists used below.

By Proposition~\ref{prop:octmultitop} we can take
$V=S_2T_2^8 S_2^{-1}$ and $P=(1-V)/2$.
Write $m_i$ for the mass of $P$ at binary mode $i$.
If the order is smaller than sixteen all masses vanish.
Otherwise the argument through \eqref{eq:octmultitopdiv}
and the row span calculation apply unchanged, giving
$n_i=16m_i\in\Z$. Use the diagonal test of
Section~\ref{sec:octmultitop}. If $n_i=16$, the $i$-th
Fourier coefficient of $p$ vanishes, since $S W_i$
is supported on primitive phases. Test the vanishing
of the corresponding radical coefficient on the
valuation-two slice for $\beta$, retaining a projective
witness at sixteen. On each coset test that four times
this coefficient is divisible by the gcd of $256$ and
its values on the homogeneous steps. It suffices to
do this separately for each $i$.

Use $q=64$ and $C,B,X_d,Y_d,r,v,t,a_d,b_d$ as in
Section~\ref{sec:octmultibase}. For $d=d_i$ set
$u=2t-v$ at five. The level calculation of
Section~\ref{sec:octmultinext} gives
\[
\begin{array}{c|l}
d&\text{masses}\\\hline
5&u\le1-m_4\\
12,60&a_d+b_d=1-m_i\\
8,40,24,120&a_d=1-m_i,\quad b_d=m_i .
\end{array}
\]
In particular the loss estimate from $2p_0+y_0$
still gives
\[
                    288n_1+447n_4+129n_5\le16\cdot173 .
\]
Here we omit the modes of dyadic conductor eight
from the loss since their primitive mass can
contribute to $y$.

At rotation four write $N_d,M_d$ for $qK_0,qK_1$
in the notation of Section~\ref{sec:octmultinext}.
We have
\[
\begin{array}{c|ll}
 d &N_d&M_d\\\hline
5&q(2u-1+m_4)&|M_5|\le q m_4\\
12,60&|N_d|\le 2q m_i&2q(a_d-b_d)\\
8,40,24,120&0&0.
\end{array}
\]
Indeed at five the fourth power is one through level
four, minus one on primitive eighth roots, and imaginary
on the top level. At rotation eight the twist average is
$1-2m_i$. Thus the nonconstant tuples $qK_l$ are obtained
by reading the power basis coefficients of
\[
        q(1-2m_i)
      \begin{cases}
        1&d=5,\\
        2\mathrm i&d=12,60,\\
        2(\zeta_8-\zeta_8^3)&d=8,40,\\
        2(\zeta_8+\zeta_8^3)&d=24,120 .
      \end{cases}
\]
At sixteen use the same expressions with $m_i=0$ and
double the coefficient indices. For the constant mode take
$q$ at index zero only, at every rotation.

Use the two vacuum rows of Section~\ref{sec:octmultitop}.
For the three higher rotations test evenness of the
numerators in \eqref{eq:mbvac} for each coefficient
and apply \eqref{eq:80par} at every index on the
order basis. Use $Q(x)=\theta(x^2)$ as in
Section~\ref{sec:octmultinext}. Clear $8q\cdot2^j$
at exponent $j$ and use common modulus $8192$.
Project the linear congruences onto
\[
    qY_8,qX_8,qr,qv,N_5,M_{60},M_{12},n_1,\ldots,n_7
\]
and solve backwards in these variables. All mass
bounds used here are the displayed ones and those
of Section~\ref{sec:octmultibase}.

Use the three spectral tests of
Section~\ref{sec:octmultinext}, with the lists
at five refined there. They only require the projected
coordinates. In the \rankfile{checks/octmultispectral.txt}{data file} each weight is at scale
$10^4$. The lines \rankfile{checks/octmultispectral.txt\#L1}{\texttt{L}} give $x,y,t'$ for
$xp_0+yy_0+t'z_0$, with $t'=0,1$. They suffice for
$z_0>.095+2^{-440}$ in all remaining cases.
The lines \rankfile{checks/octmultispectral.txt\#L308}{\texttt{M}} give $x,y,h$ for the bounds
on $p_i,\pm y_i$ as in that section. Again we obtain
$E_*<3.9$ and exclude mixed signs.
The lines \rankfile{checks/octmultispectral.txt\#L24}{\texttt{P}} give $x,y,t',r_1,\ldots,r_7$
for the pure test. Use the lower endpoint $l$
as in Section~\ref{sec:octmultibase}, subdividing
$[l,1/7]$ at all interior multiples of $.005$.
It suffices to give a contradiction at both endpoints
of each subinterval using a common line on that
subinterval. The calculation uses the same outward
rounding with three units of margin at scale $10^8$.
During enumeration the linear test may also be applied
to an incomplete tuple by minimizing over the remaining
intervals, including the two endpoints in succession
for $r,v,N_5$.

Finally restore all the omitted variables by the
original triangular congruences. The counts are
\[
\begin{array}{c|rr|rr}
 \text{index}&\text{linear}&\text{pure}&
 \text{with lifts}&\text{lifts}\\\hline
225&0&0&0&0\\
241&128&3&0&0\\
1120&8586&713&593&1734300\\
1145&3541&349&293&528816\\
1147&3541&349&292&487976\\
1149&3712&496&284&345328\\
1151&3712&496&284&347436\\
1195,1197&17548&1256&0&0
\end{array}
\]
The last line is per index. There are $1746$ projected tuples
with lifts. In every projected
tuple with lifts, $n_1=n_4=0$, $n_2+n_3>0$ and
$N_5=48$ or $64$.

Finally, if the seven equal signs were negative, then
$F(A_g)\equiv\mathbf1$ modulo two for each induction
label by Corollary~\ref{cor:rotationforget}. Each $A_g$
is self-dual, since it is a Galois translate of the unit,
and its forgetful image contains the unit once. Taking
the unit coefficient in any integer polynomial in
the $F(A_g)$ would give \eqref{eq:octsixpar}. This
contradicts the failure of that test for every induction
choice in Proposition~\ref{prop:octmultiunittrace}.
\end{proof}
\section{Two equal primitive masses at conductor 120}
\label{sec:octmultiadj}

\begin{corollary}\label{cor:octmultiadj}
In Proposition~\ref{prop:octmultispectral} the primitive masses
are $1/2$ at each member of one of the pairs
$(2,3),(2,6),(2,7),(3,7)$ in binary notation and zero elsewhere.
\end{corollary}
\begin{proof}
The same calculation in
\rankfile{checks/octmultispectral.cc}{\nolinkurl{checks/octmultispectral.cc}} gives precisely these
possibilities if $n_5=0$. If $n_5>0$, it gives
\[
 N_5=64,\qquad 2\mid n_2+n_6,\qquad
 n_5=4\quad\text{or}\quad
 (n_5=8,\quad64\nmid M_{12}+M_{60}).
\]
Here $n_5$ uses the binary subscript and $N_5$ the conductor.

Write $\sigma=1$, $\tau=2$ in the binary group, and
$F=\Q_2(\sqrt5)$. The same check on the projective
residues of $\beta/\rho^2$ modulo sixteen gives
\[
 d=\sigma(\beta)/\beta=1+4u,\qquad
 u\in\mathcal O,\qquad [x^2]u\equiv1\pmod{2\mathcal O_F}
\]
in the basis $1,x,x^2,x^3$ over $\mathcal O_F$.
For $0\le i\le3$ put $L_i(a)=\sum_{g=0}^3\eta_i(g)g(a)$.
Then $L_0(\mathcal O)\subset4\mathcal O_F$ and
$L_1(a)=4\sqrt3[x^2]a$. In particular
$L_1(d)/16$ is a unit. Also
\[
 L_2(d)\in32\sqrt2\,\mathcal O_F .
\]
Indeed $(1+\sigma)(d-1)=-(d-1)\sigma(d-1)$
lies in $16\mathcal O^{\sigma}$, and $1-\tau$ takes
$\mathcal O^{\sigma}=\mathcal O_F[\sqrt2]$ into
$2\sqrt2\,\mathcal O_F$.

Use the character values of $A_\sigma$ in
Lemma~\ref{lem:localadjacent}. They equal $g(d)$ on $A_g$.
On induction entries we may use $C T_2^m C^{-1}$
with $C=S_2$ in place of $R_m$ for $m=4,8$, since
this conjugates both resulting matrices by the same
signed permutation $C^2$. Put $W_i=(\eta_i(g))_{g\in G}$ on induction.
These two rotations fix
$w=(W_0+W_4)/2$ by the mass and $N_5$ conditions.
Apply the integral matrices and their adjacent square
congruence to this integral vector and read the vacuum entry.
Writing $B_m(a)$ for the output from the restriction
$g(a)$, the compression formulas give
\[
\begin{aligned}
 B_4(a)&=\frac{L_0(a)}4+
   \frac{M_{12}+M_{60}-\mathrm i N_{60}}{1024}L_1(a),\\
 B_8(a)&=a-\frac{n_5L_1(a)+(n_2+n_6)L_2(a)
                          +(n_3+n_7)L_3(a)}{64}.
\end{aligned}
\]
In fact $w$ is the indicator of $0\le g<4$, and
$N_{12}=0$ since $n_1=0$.

Integrality of $B_4(d)$ requires both
$M_{12}+M_{60}$ and $N_{60}$ divisible by $64$,
since the quotient
$(M_{12}+M_{60}-\mathrm i N_{60})/64$
then lies in $\Z_2[\mathrm i]$.
Now $d^2\in1+8\mathcal O$, so $B_4(d^2)\equiv1\bmod2$.
In $B_8(d)$ all terms except possibly the one in $L_3$
are integral. Thus this last term is integral too.
It belongs to $\sqrt6 F$, so is divisible by $\sqrt2$.
As $\sqrt3\equiv1\bmod\sqrt2$ we obtain
\[
 1\equiv B_4(d^2)\equiv B_8(d)^2
                    \equiv(1-n_5/4)^2\pmod2.
\]
This excludes $n_5=4$ and the divisibility by $64$
already excluded the other possibility.
\end{proof}

\rankchapter{oct60angle}{Spectra and phases at conductors 60 and 120}{%
We use signed orbits of the induction columns at conductors $60$
and $120$. The primitive sixteenth roots of unity tie the local
rows to the real estimates for the dimension column.}
\section{Paired induction vectors at conductor 60}
\label{sec:oct60angle}

Work at $h=16$ in class $1791$ with $C=S_2$, $V=R_{2,2}$,
$O=S_*$ and $d=32$. We give a test which uses only two of
the three rotations in the archimedean estimate.
Write $I=I(\mathbf1)$, $W_g=\eta(g)=(-1)^j$ on induction,
$g=\sigma^j\tau^k$ with index $2j+k$, and $W=0$ elsewhere.
Let $P$ project to $T_2=1$.

\begin{lemma}\label{lem:oct60angle}
Suppose $r_5=0$, $v_5=1$. Put $J=PCW$.
If $\theta p_Y=p_Y$ on the support of $J$, with
$\theta=\sigma^2$ and $p_Y=S_{Y,0}$, then
\[
    \sqrt5\,|\widehat p_5|\le20/57,\qquad
    \sqrt5\,|\widehat p_5+\widehat y_5|\le1 .
\]
\end{lemma}
\begin{proof}
The second assertion is the joint cost of
Section~\ref{sec:oct60low} at $(1,1,0)$, since $t_5=1$.
For the first, set $e=W/\sqrt8$, $Z=PCP$,
$M=\sqrt5 P_5 S_5 P_5$, with $P_5$ the projector to $T_5=1$.
On the odd diagonal type in question $M$ is a contraction.
The character on $A_\theta$ is one on the support of $J$
and reduces to $-1$ at five on induction by the odd valuation
in powers of $x^3-3x$ of class $1791$.
Thus $\langle e,MZe\rangle=0$ by the block projector property.

By the argument of Section~\ref{sec:oct60cross} at
$7,11,13,17$, using only class $1791$, the local groups
there fix $W$. It is fixed also at three.
The remaining odd Weyl compressions apart from $M$
have product $R$ with spectrum in $[-1/19,1]$.
All these compressions commute. Since $Z$ has masses
$1/3,2/3$ at $1,-1/2$ on $e$, we obtain
\[
 \sqrt5\,|\widehat p_5|
  =|\langle e,M(R-9/19)Ze\rangle|
  \le\tfrac{10}{19}\langle e,|Z|e\rangle=\tfrac{20}{57}.
 \qedhere
\]
\end{proof}

Here are the details of the filter in
\rankfile{checks/oct60angle.cc}{\nolinkurl{checks/oct60angle.cc}} and
\rankfile{checks/oct60angle.py}{\nolinkurl{checks/oct60angle.py}}.
It uses the lemma for $v_{15}\in\{0,1\}$.
With $b_j=u_j+N_j$ for $j=12,20,60$, use
$a\ge b\ge0$ and put $t=t_{15}$, $r=r_{15}$, $v=v_{15}$.
Then
\begin{align*}
 a+b\le{}&
 \frac2{3\sqrt{15}}
 \left((t+2r)\sqrt{a^2+b^2}+(t-r)\sqrt{a^2+4b^2}
                        +3(t-v)b\right)
       +\frac{b+(a-b)20/57}{\sqrt5}\\
 &+\sum_{j=12,20,60}\frac{f_j}{\sqrt j}
                   (a u_j+2b b_j)+10^{-8},
       \qquad (f_{12},f_{20},f_{60})=(1,2,1).
\end{align*}
Indeed use the vacuum inversion of Section~\ref{sec:octenergy}
with third multiplier zero. For the mode of conductor five
write $a\widehat p_5+b\widehat y_5=(a-b)\widehat p_5+
b(\widehat p_5+\widehat y_5)$ and apply the lemma.
Take $(a,b)=(1,0),(40,1),(7,4),(5,4),(37,8)$.
Round each radical factor up to a multiple of $10^{-5}$,
using the factors as grouped in the check, and allow
$10^{-4}$ for the final error.

\subsection{Detecting the separation}

We explain how to certify the hypothesis of the lemma
or to exclude the data directly. Use the two phases
$1,-1$ of Section~\ref{sec:oct60gram}. For $v=1$
take $w=e_k+e_{k+1}$, $k=0,2$. For $v=0$ take
$w=(I+W)/2$. Each $w$ is fixed by $V,R_{4,2}$ and
$C^2$. In fact the participating modes are all on $E_1$,
since their $v_j$ are one. Thus $Cw$ is supported
on the two phases.

Write $L=R_{4,2}$ and $f(Y)=C_{Y,h}/C_{Y,0}$
in the principal block. As in Section~\ref{sec:oct60gram},
all induction labels are in this block. In the following
sums use the entries in row $i$ of the indicated matrices.
For $i=0,2,4,6$, set
\[
   U_n=\Re\sum_Y C_{i,Y} f(Y)^n(Cw)_Y,
   \quad B_n=\Re\sum_g V_{i,g}f(g)^n w_g,
   \quad D_n=\Re\sum_g L_{i,g}f(g)^n w_g .
\]
The latter two sums use induction alone. Require
\[
 U_1\equiv0\pmod1,\qquad U_2-B_1\equiv0\pmod2,\qquad
                 U_4+B_2-2D_1\equiv0\pmod4
\]
over $\Z_2$. These are integrality and
Lemma~\ref{lem:localweighted} on the given input
and output. All entries being summed are Gaussian
rationals, and the twists on induction are one.
For $v=1$ use $h=2+(i/2\bmod2)$ for both $k$.
For $v=0$ use both $h=2,3$.

Off induction take orbits of rows $d C_{Y,g}$ up to sign,
as in Section~\ref{sec:oct60gram}, imposing the rotation
tests there. For $v=1$ list rows with nonzero even part.
For $v=0$ only the rows with $C W$ nonzero are needed.
On each phase take multisets of orbits, requiring the exact
costs of the listed even modes and using the other costs
as upper bounds. Indeed the omitted rows contribute zero
to every $U_n$. In the notation of the Gram test, one can
enumerate separately for each nonempty mode support,
dividing the cost bounds by the orbit size. The stabilizer
up to sign consists of the elements on which all occurring
characters have the same value in $\{1,-1\}$.
For the two phases together, match the three residues,
including the terms on induction. The common denominator
used is $d^2$ in the paired test and $2d^2$ in the
half-sum test.

For each contributing row on $J$ let $K$ be its
stabilizer up to sign. The sign is necessarily
$\eta|_K$. If its row orbit occurs $n$ times in
the multiset, every label above it has stabilizer
projecting into $K$ with index at most $n$ in $K$.
Indeed the odd diagonals act transitively on the
translated rows up to sign, and an orbit of labels
has at most $n$ times as many elements as that of rows.
Whenever $\theta\in K$ and
\[
        n<\begin{cases}4&K\text{ contains an element of order four},\\
                        2&\text{otherwise},\end{cases}
\]
this projected stabilizer contains $\theta$. Its sign is
positive there, so $\theta p_Y=p_Y$ by Galois symmetry.
Thus exclude if there is no matching pair of multisets,
or if every matching pair gives the separation in this
way and one of the five inequalities fails. In the half-sum
test one may omit the calculation when none fails.%

\section{The odd inverse and four pure rows at conductor 60}
\label{sec:oct60regular}

Continue Section~\ref{sec:oct60angle}. We give two
strengthenings of its separation test. Write
$\rho=\theta\tau$ and $q=32p$.

First, it suffices for the stabilizer of an individual
label in $J$ to project onto a subgroup containing
$\theta$ \emph{or} $\rho$. In the second case we have
$\rho p_Y=p_Y$, since the sign is positive. Hence the
characters at $A_\theta,A_\tau$ agree on $Y$.
On induction at five the first has residue $-1$ while
the cube of the second has residue one, as in
Section~\ref{sec:oct60cross}. In both cases $Y$ misses
the geometric blocks of induction at five, which is
all that was used in Lemma~\ref{lem:oct60angle}.
Consequently use the improved sufficient test
\[
        n< |K|/|K\cap\langle\tau\rangle|.
\]
Indeed any subgroup avoiding both $\theta,\rho$
is contained in $\langle\tau\rangle$.

Now consider the case of four rows on the support of
$J$ of the form
\[
             C_{Y,g}=k_Y\eta(g)/8,\qquad k_Y=\pm1 .
\]
These exhaust $J$ since $J_Y=k_Y$ and $\|J\|^2=4$.
In addition to $r_5=0$, $v_5=1$ suppose either
$v_{15}=1$ or $(v_{15},t_{15},r_{15})=(0,1/2,1/2)$.

\subsection{The norm of the signed vacuum entry}

Suppose that one of the four labels meets the
geometric blocks of induction at five. Its stabilizer
under the odd diagonals therefore has image contained
in $\langle\tau\rangle$. Since the orbit has size at
most four and the diagonals induce all eight translations,
the size is four and the image is exactly
$\langle\tau\rangle$. In particular the stabilizer acts
with positive sign. Choose signed coordinate vectors
on this orbit by translating one of them, so that
$k_j=(-1)^j$ at the translate by $\sigma^j$.
The signed entries $8p_{Y_j}$ are the conjugates
$\sigma^j a$ of an element $a$ in
$F=K^\tau=\Q(\zeta_{15})^+$, by Galois symmetry.
Here $\Tr_{F/\Q}a=0$ by orthogonality to induction.

We have $B=\widehat p_5=(OJ)_0\in2\mathcal O$.
Indeed $OI=I$ and hence the sum of $O_{Y_0,g}$
on induction is zero. Sum instead over all odd
diagonals on the vacuum and move each diagonal across
$O$ as its inverse. Up to common multiplicity this gives
$\sum_j O_{Y_j,0}=0$ in the chosen signed coordinates.
Thus the alternating sum is divisible by two, as $O$
is integral there. In particular
\begin{equation}\label{eq:oct60regulartrace}
                    \Tr(\phi q)\equiv16\pmod{32},
\end{equation}
since $\Tr q=32$ and $\Tr(\sqrt5 q)=32\sqrt5 B$.

Consider on the principal dyadic block the character values
\[
                      \beta_Y=p_Y/C_{Y,0}
\]
and take them zero elsewhere. These are given by the
inverse of $b_0$ on the block ideal in the proof of
Lemma~\ref{lem:localverlinde}. Its coefficients are
integral and unramified at two, by the same basis and
unit determinant argument as in Lemma~\ref{lem:localrotation}.
The values on the block are congruent modulo the maximal
ideal. At the vacuum the residue is one by class $1791$
and the odd norm of $32C_{00}$. Therefore $a\equiv1\pmod2$
as two is unramified in $F$.

The ideal of $a$ is Galois invariant since the ratios
$g p_Y/p_Y$ are algebraic integers of norm one. Its
valuation at five in uniformizer units is odd by
the character at $A_\theta$ in the geometric block.
Consequently $N_{F/\Q}a$ is $\pm5$ times a rational
square. Indeed three has residue degree two there,
and the valuations at all unramified primes give fourth
powers. Write $a=1+2z$, so $\Tr_{F/\Q}z=-2$.
The norm is $1$ modulo four and thus $5$ modulo eight.
In the norm expansion this says the second elementary
symmetric function of the conjugates of $z$ is even.
We obtain
\begin{equation}\label{eq:oct60regularnorm}
              \Tr_{F/\Q}(a^2)\equiv-4\pmod{16}.
\end{equation}

\subsection{A parity on an invariant vector}

Write $CW=J+H_-$ on $T_2=1,-1$.
The local group on $W$ factors through
$\mathrm{SL}_2(\F_2)$, so $V$ fixes $W,J,H_-$ and
$CJ=(W+J-H_-)/2$ by Bruhat. Thus $C,V$ both fix
\[
                         L=(I+W)/2+J .
\]
Moreover $V_{i,Y}=0$ between induction and the four labels.
For the $\tau$-odd modes this follows from the odd
diagonal fixing $Y$ and inducing $\tau$ on induction.
The constant and conductor-five modes are fixed by $V$.
For a unit mode $e$ at fifteen the same holds if
$v_{15}=1$. Otherwise the Gram matrix in
Section~\ref{sec:oct60gram} gives $PCe=(e+Ve)/2$
and $Ve=PVe$. The rows are pure, proving the vanishing.

Set $c_{ig}=32C_{i,g}$, $v_{ig}=32V_{i,g}$,
$c_g=c_{0g}$, and $E=\{1,\tau,\theta,\rho\}$.
Apply Lemma~\ref{lem:localweighted} with $j=1$ to the
odd inverse, more precisely with character values
$\kappa^{-1}\beta$ where $\kappa=\sigma\tau$ on $K$
and fixes dyadic roots of unity. Such an input is obtained by
multiplying the inverse by the central label
$A_{\sigma^3\tau}$: its character is
$\kappa^{-1}p_Y/p_Y$ and $C$ is dyadic.
On the input $L$ and an induction output $i$ this gives
\begin{equation}\label{eq:oct60regular}
 \sum_{g\in E}\left(
       c_{ig}\frac{(gq)^2}{c_g^2}
        -v_{ig}\frac{g\kappa^{-1}q}{c_g}\right)
                  \equiv16\eta(i)\pmod{64}.
\end{equation}
Indeed the $V$ sum has no term from $J$, whereas the
$C$ sum there is $4\eta(i)\Tr_{F/\Q}(a^2)$ on scale
$32$, giving the right hand side by
\eqref{eq:oct60regularnorm}.

\subsection{Implementation}

Use \rankfile{checks/oct60regular.cc}{\nolinkurl{checks/oct60regular.cc}}
with the paired test. The individual examples in
\rankfile{checks/oct60regular.py}{\nolinkurl{checks/oct60regular.py}}
exercise the \rankfile{checks/oct60regular.cc}{same implementation}.
Generate the residues of $q$ modulo sixteen in class
$1791$ as in Section~\ref{sec:oct60base}, normalizing by
the first odd coordinate. Apply $\Tr q\equiv0\bmod32$,
the first two moment tests there and
\eqref{eq:oct60regulartrace}. This gives $512$ residues.

In \eqref{eq:oct60regular} one may scale $q$ by an odd
rational unit, since the two original rotation values
are integral and scale by its square and by itself.
Use the test only for $v_{ig}$ divisible by two in
$\Z[\mathrm i]$. Lifting $q$ by $16b$ does not affect
it. Indeed the changes after division by $32$ cancel
modulo two on pairing $g,g\tau$: the automorphism $\tau$
acts trivially modulo two, and the Gaussian coefficients
$c_{ig},c_g,v_{ig}/2$ at the paired indices are conjugate.
As in Section~\ref{sec:oct60low}, for an expression
$A+\mathrm i B'$ test divisibility of $A+sB'$ and $2B'$.
If none of the residues pass, the four pure rows also
give separation. Use this in the last multiset test
of Section~\ref{sec:oct60angle}.%

\section{A joint vacuum row and a transfer between phases at conductor 60}
\label{sec:oct60wide}

We continue with $h=16$, class $1791$ and $d=32$.
We retain the notation of Sections~\ref{sec:oct60gram}
and~\ref{sec:oct60gain}. The five modes are now ordered
as $15,5,12,20,60$, combining conjugate pairs.
A tuple consists of the order $A_2$ and the five entries
of each of
\[
      (t,u),\quad N,\quad M,\quad(r,s),\quad(v,w).
\]
Here a pair indicates which parameter to use on the even
and odd modes. In particular we do not count choices of
the last level masses $l$.

\begin{proposition}\label{prop:oct60wide}
At most $14106$ tuples in $48$ orders remain in this case.
\end{proposition}

\subsection{The vacuum row}

For this test add the unused mass above level sixteen
to the diagonal entry involving $l$ in each Gram matrix
of Section~\ref{sec:oct60gram}. In other words, use
$1-u-b$ for $l$. This adds a positive semidefinite
matrix. Any vector in the kernel after this change
is still in the kernel of the actual Gram matrix.

On induction consider the five maps to the phase
$T_2=1$ given by
\[
                 PC,\quad PV,\quad J,\quad L,\quad I'.
\]
Here $J,L$ are the two maps of Section~\ref{sec:oct60gram},
and $I'$ is the inclusion on the even modes and
$-\mathrm i$ times the inclusion on the odd modes.
For a unit Fourier vector the Gram matrix there extends
to these five maps by adjoining the last column
\[
    (r,v,N,M,1)^\top\quad\text{or}\quad
    (-s,-w,-M,N,1)^\top ,
\]
respectively. This follows by taking the inner product
with $I'e$, conjugating the first argument.

Apply $dO$, $O=S_*$, to the five maps and read the vacuum
row. At $A_g$ the resulting entries have the form
\[
          gq,\quad g\beta,\quad gj,\quad gk,\quad go
                \qquad(q,\beta,j,k,o\in K).
\]
Indeed the odd Galois change acts by translating the
induction columns, as for $S$. By the calculation in
Section~\ref{sec:oct48}, dyadic Galois action is trivial
for units one modulo four. The unit $-1$ takes the
columns to their translates by $\tau$. For $J,L$ use
$R_{4,2}\mapsto R_{-4,2}$ and $\mathrm i\mapsto-\mathrm i$,
and for $I'$ the last change alone.

All five entries belong to $\mathcal O$.
For the first four, the trace against $A_2$ belongs to
$d\Z_2$ by the integral columns of Section~\ref{sec:oct60gram}
and integrality of $O$ at two. Use
$16\mathcal O\subset A_2$ and the trace dual
$\frac12\mathcal O$. For $o=o^++o^-$ with signs at $\tau$,
\[
     o^++\mathrm i o^-=dO_{00},\qquad
     o\in16\mathcal O,\qquad o^++\sqrt3\,o^-\in32\mathcal O .
\]
Indeed conjugate the first equality and use
$\mathrm i-\sqrt3\in2\Z[\zeta_{12}]$.

For each translate $a$ of an order basis element use
the four trace conditions above. With $Q(a)=\kappa a^2$
impose also
\begin{align*}
 \Tr(qQ(a)-\beta a)&\equiv0\pmod{64},\\
 \Tr(qQ^2(a)+\beta Q(a)-2ja)&\equiv0\pmod{128},\\
 \Tr(qQ^2(a)-\beta Q(a)-2ka)&\equiv0\pmod{128}.
\end{align*}
These are exactly the integral columns after applying
$O$. The traces of the five entries are $d,d,d,0,d$
by the constant vector. If $dV_{00}$ has even Gaussian
norm require $\pi\beta\in2\mathcal O$. If
$d(R_{4,2})_{00}$ has even norm require
$\pi(j+\sqrt3\,k)\in2\mathcal O$. In fact
Lemma~\ref{lem:localadjoint} gives positive valuation
throughout the corresponding scaled column, also after
applying $O$, and $j+\mathrm i k=d(OR_{4,2})_{00}$.

Finally every vector in the kernel of the five by five
Gram matrix gives the same linear relation on the five
entries after projection onto that mode. Indeed the map
given by this combination vanishes on the mode.
Use integer kernel vectors, multiplying the projector
by eight on real characters and four on conjugate pairs.
Solve the resulting homogeneous system modulo $2^{16}$
with the indicated lower precisions for the congruences,
equating the four nonzero traces and setting
$\Tr(k)=0$. Keep the image
$(q\bmod16,\Tr(q)\bmod64)$ and require a match with a
permitted residue and trace $32$. Odd scaling does not
affect this membership.

\subsection{A row with negative stabilizer}

Apply the test for $w_Z\in4\mathcal O$ without
\eqref{eq:oct60fixed} in Section~\ref{sec:oct60fixed}.
Whenever this succeeds, by the proof of
Lemma~\ref{lem:oct60gain} there is a label $Z$ with
\[
 D_3(-1)e_Z=-e_Z,\qquad \rho\alpha_Z=-\alpha_Z,\qquad
 (1+\theta)\alpha_Z\notin8\mathcal O .
\]
Indeed the two diagonal involutions in that proof map
isomorphically to $\langle\theta,\rho\rangle$.
Generate the possible $\alpha_Z$ modulo sixteen by
the last norm test of Section~\ref{sec:oct60fixed}.

This row must arise on a single dyadic phase. More
precisely, with $c_g(U)=d C_{U,A_g}$ we have
\[
                  g\alpha_Z=\sum_U O_{Z,U}c_g(U)
\]
where the sum uses only $T_2(U)=T_2(Z)$.
The coefficients of $O$ are integral at two in the
odd cyclotomic field. Pair the terms under $D_3(-1)$.
Since it commutes with $O$ and $C$, rows satisfying
$c_{g\rho}=-c_g$ can be used as they stand, and the
other rows enter only by the differences $c_g-c_{g\rho}$.

Here are explicit coordinates for this test.
Use $g=\sigma^j$, $0\le j<4$, writing
$c_g=X_j+\mathrm i Z_j$. At $g\tau$ change the sign
of the imaginary part. Write $\zeta=\zeta_{15}$ and use
the integral basis $\zeta^{\pm 7^j}$ of $\Z[\zeta]$,
whose determinant in the power basis is a unit.
For $a\in K$ use the four coefficients at $\zeta^{7^j}$
of each of $a^+$ and $a^-/\mathrm i$. They are obtained
by substituting $x=\mathrm i(\zeta^{11}-\zeta^4)$.
Thus extracting the coefficient at $\zeta$ in the two
systems for $\sigma^{-j}\alpha_Z$ gives the row
$(X_{-j},Z_{-j})_{j=0}^3$ on the right.
This extraction extends integrally over the odd cyclotomic
ring locally at two, since the inclusion of integer rings
is saturated over $\Z_2$. For each phase take the span
modulo sixteen of the resulting rows, with the pairing
rule above, including induction on phase one. Require
one of these spans to contain one of the permitted
vectors for $\alpha_Z$. We may omit a phase with
no contribution at fifteen, since $\rho\alpha_Z=-\alpha_Z$
would then give $\tau\alpha_Z=-\alpha_Z$, contrary to
\eqref{eq:oct60gain-tau}.

\begin{proof}[Proof of Proposition~\ref{prop:oct60wide}]
The checks are in
\rankfile{checks/oct60wide.py}{\nolinkurl{checks/oct60wide.py}},
\rankfile{checks/oct60wide.cc}{\nolinkurl{checks/oct60wide.cc}}
and \rankfile{checks/oct60scan.hpp}{\nolinkurl{checks/oct60scan.hpp}}.
Start with the $67$ orders of Proposition~\ref{prop:oct60fixed}.
Generate $q$ through precision sixteen as in
Section~\ref{sec:oct60base}, requiring
$gq/q\in A_2$ and $\Tr(q A_2)\subset32\Z_2$.
For each mode test whether its projection on $q$ can
vanish, by the integral character sum used above modulo
$32$. This is well defined since $1\pm\tau$ take
$\mathcal O$ into $2\mathcal O$.
If vanishing is impossible, require positive mass
for $PC$ there, since $O$ preserves $P$.

Use the backwards enumeration and direct weights of
Section~\ref{sec:oct60gram} through the $(t,u)$ group,
with the induction row tests there and $r_{15}\ne1$.
Require the vacuum row just described. Enumerate rows
off induction as in that section with $32$ in place of
$16$ and the five costs scaled by $2048$ instead of $512$.
Use the same rotation tests on all translates. These tests
are linear in the four real and four imaginary coordinates
of the row and of its entrywise square, so their equations
can be reduced once before testing rows.

On each phase use orbits fitting its five costs.
Require the cost vector in their span modulo $2^{14}$.
For the aggregate of all orders at least sixteen use
half the costs, requiring them even. Indeed the signed
permutation $D_2(3)$ takes twists to the ninth power
or its inverse, with cycles of even length, and permutes
the rows by translation up to sign. Then use the negative
stabilizer test above, allowing all the rows in each
retained orbit. Finish with the paired tests of
Sections~\ref{sec:oct60angle} and~\ref{sec:oct60regular}.
The successive counts are
\[
 \begin{array}{l|rr}
      &\text{tuples}&\text{orders}\\\hline
    \text{initial enumeration}&85697&49\\
    \text{vacuum row}&65575&49\\
    \text{phase costs}&37129&49\\
    \text{negative stabilizer}&25238&49\\
    \text{paired residues}&23444&49\\
    \text{angular test}&14106&48
 \end{array}
\]
as asserted. In the paired residue line we omit the
half-sum test when the angular bound cannot exclude.
\end{proof}
\section{A single local order in class 1670}
\label{sec:oct60res}

\begin{proposition}\label{prop:oct60res}
In class $1670$ the order $A_2$ is number $59$ of
Section~\ref{sec:oct60seven}. In the power basis of $x$
it has basis
\[
\begin{gathered}
   1,\quad 2x+6x^3+2x^5,\quad4x^2+4x^6,\quad8x^3,\\
   4x^4+12x^6,\quad4x^5,\quad16x^6,\quad4x^7 .
\end{gathered}
\]
There are at most $181$ tuples in the sense of
Section~\ref{sec:oct60wide}.
\end{proposition}

\begin{proof}
Use the six orders and $2164$ tuples of
Proposition~\ref{prop:oct60nonzero}.
Apply the two tests of Section~\ref{sec:oct60nonzero}
with the exact costs omitted at index $59$.
The calculation in
\rankfile{checks/oct60res.py}{\nolinkurl{checks/oct60res.py}} and
\rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}} gives
\[
\begin{array}{r|rrr}
  \text{index}&\text{tuples}&\text{span}&\text{exact costs}\\\hline
   5&285&56&0\\
   6&216&46&0\\
  11&166&46&0\\
  45&400&264&0\\
  59&969&181&\text{omitted}\\
  65&128&48&0
\end{array}
\]
This leaves only the stated order.
\end{proof}
\section{Precision sixteen in the multiquadratic field}
\label{sec:octmultifour}

\begin{proposition}\label{prop:octmultifour}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ one has $v_2(D)\ge6$.
\end{proposition}

By Proposition~\ref{prop:octmultinext} we need only
exclude $v_2(D)=11/2$.
We use $q=16$, $e=4$ and $j=2$ in the notation of
Section~\ref{sec:octmultibase}. The verification uses
\rankfile{checks/octmultifour.cc}{\nolinkurl{checks/octmultifour.cc}}
with C++17 and assertions enabled, reading
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}} and
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}}
in the same directory. We describe first the Gram matrices,
which apply also at $j=0$.

\subsection{Three rotations and twelve sets of phases}

Use $C=S_2$, $R_m=CT_2^m C$, $B=T_2^{1/2}R_2$,
and the projections $P_\omega$, $P=P_1$ of
Section~\ref{sec:oct60gram}. Write $W_d$ for the induction
vector of signs, $e_d=W_d/\sqrt8$ and $\lambda$ for its
dyadic type. Put $\delta=\lambda(-1)$, with $\omega_d=\mathrm i$
at $3\mid d$ and $\omega_d=1$ otherwise. At the fourth
rotation write $N,M$ for the two coordinates $K_0,K_1$ of
Section~\ref{sec:octmultinext}, so that the expectation is
$\omega_d(N+\mathrm i M)/\sqrt{d_2}$. Use
\[
 J=P(R_4+\delta R_{-4})/2,\qquad
 L=P(R_4-\delta R_{-4})/(2\mathrm i)
\]
on this mode.

Take the Gram matrix for $PC,PB,J,L$ on $e_d$ and
those of the first two columns on the phases $-1,\mathrm i^k$
for $k=\pm1$. Also use the squared norm of $C$ and
its pairing with $B$ at each $\zeta_8^k$ and on the
pair $\zeta_{16}^k,\zeta_{16}^{k+8}$, $k=1,3,5,7$.
On the constant mode only $P$ occurs, with $C,B,J$
fixing the vector and $L$ zero.

At $d=5,12,60$ use Section~\ref{sec:oct60gram} with
$c$ for its last mass $l$. At five use $u=2t-v$,
$b=u-N$. At $12,60$ take $u=a$, $s=X/2$, $w=Y$
and replace the fourth expectation in that section by
$-M/2+\mathrm i N/2$. In its sixteenth-root calculation
one may equally use the pair $k,k+8$. Indeed the four
masses at a fixed odd class modulo four are equal.
The diagonal at three gives equality at opposite
positions. Equality on shifting $k$ by four follows
from the second moments. On twists of order sixteen
the moments at $2h$ vanish for odd $h$, by the
upper average for the type of conductor dividing four.
More explicitly the moments at $2h$ are unchanged on
adding $8$ to the exponent. Fourier inversion on the
odd $h$, or first averaging over shifts by $16$, gives
the assertion.

For $d=8,40,24,120$ use masses $a,b,c$ on
$E_3,E_4-E_3,E_5-E_4$ respectively. Put
\[
 \mu(\omega)=\|P_\omega C e_d\|^2,\qquad
 D_d'=\delta\sum_{k\ {\rm odd}\bmod32}
                    \chi_4(k)\mu(\zeta_{32}^k).
\]
Here $\chi_4$ is the nontrivial character modulo four.
The Gram matrix at one is
\[
 \begin{pmatrix}
  a/8&0&0&0\\
  0&b/2&0&0\\
  0&0&c/2&D_d'/2\\
  0&0&D_d'/2&c/2
 \end{pmatrix}.
\]
On the other phases the entries are
\[
\begin{array}{c|ccc}
 &\|C\|^2&\|B\|^2&\langle C,B\rangle\\ \hline
 -1&a/8&b/2&0\\
 \mathrm i^k&a/8&a/2&
            X/4\ (\delta=1),\quad -k X/4\ (\delta=-1)\\
 \zeta_8^k&(a+\delta\lambda(k)X)/8&*&0\\
 \zeta_{16}^k,\zeta_{16}^{k+8}&
             (b+\delta\lambda(k)Y)/4&*&0
\end{array}
\]
where $*$ indicates an unused entry. At $\mathrm i^k$
take the square root $\zeta_8^k$.

Here are details of the calculation. The first and
second moments of $\mu$, multiplied by $\delta$, are
$\omega_d X/\sqrt8$ and $2\omega_d Y/\sqrt8$.
For odd $h$ the moments at $h,2h$ acquire the
factor $\lambda(h)$, by the upper unipotent formula.
To isolate the terms through order eight and sixteen,
respectively, average over $h$ in each odd class modulo
eight. On $E_3$ the second and fourth moments are zero,
by the same formula on this level. Fourier inversion gives
the entries for $C$. For $R_2$ use, as in
Section~\ref{sec:oct60gram},
\[
 \langle R_2e_d,T_2^h R_2e_d\rangle
   =\lambda(1-2h)\sum_\omega\omega^{4h/(1-2h)}\mu(\omega),
 \quad
 \langle Ce_d,T_2^h R_2e_d\rangle
   =\lambda(1-2h)\langle e_d,Ce_d\rangle .
\]
In the first formula averaging in a class modulo four
retains just $E_4$. The four resulting values for
$h=0,1,2,3$ are $a+b,0,b-a,0$, using the norms
just computed. The second formula gives the mixed
entries after rescaling by the twist root.

On these types $P R_{\pm4}e_d=R_{\pm4}(E_5-E_4)e_d$.
Indeed the upper average at four now has sign
$\lambda(1-4h)=(-1)^h$ and changes the exponent
by $16h/(1-4h)$. Thus it selects $\omega^{16}=-1$.
On such a position $\omega^4=\zeta_8^k$, giving the
last two rows of the Gram matrix at one.
All distinct modes are orthogonal for the stated tests.
The odd diagonals distinguish the two odd bits, and
the dyadic diagonal at five distinguishes the remaining
bit. Its square action preserves each set of phases used.
On the compressed rotations this diagonal acts by the
same signs as on the input, by upper invariance.
For the uncompressed second rotation, conjugation changes
the lower parameter by a multiple of $16$, which is
irrelevant on the contributing $E_4$ through order four.
Above order four the mixed entry with $C$ vanishes by
the two-vector version of the second displayed formula,
since distinct modes have zero $C$ pairing on induction.

Use the four integral columns of
Section~\ref{sec:oct60gram} with $Q(x)=\theta(x^2)$,
$\theta=5$ in the binary group. Take the same integral
Gram products on the indicated phases. In particular
the four columns at one are
\[
 C(x),\quad (B(x)-C(Qx))/2,\quad
 (2J(x)-C(Q^2x)-B(Qx))/4,\quad
 (2L(x)-C(Q^2x)+B(Qx))/4.
\]
They may be tested on translates of the order basis.
For a dyadic diagonal of parameter $h$, on $P$ this
uses $h^2=1\bmod8$ and the coefficient calculation of
Section~\ref{sec:octmultinext}. For $B$ outside $P$
we give the justification below.

Indeed $C$ intertwines a diagonal with its inverse,
and both act alike on induction. On phases through
order four, $R_2$ uses only $E_4$ for all types in
these tests, and $2(h^2-1)$ is divisible by $16$.
Thus the translated second congruence follows by the
signed permutation, which preserves these phases.
At the higher phases translate only the first argument
of the mixed product. This suffices since the Gram
entries depend only on the relative translation.

\subsection{Vacuum coefficients and the search}

Use the formulas for $K_l$ in
Section~\ref{sec:octmultinext}. At $d=5$ take masses
$u,b,c$ as above, with $|M|\le c$. At $d=12,60$
we have
\[
       M=2(a-b),\qquad |N|\le2c .
\]
At the four remaining even conductors we have
\[
              |N\pm M|\le2(c\pm D_d').
\]
For the last inequality, the terms at order $32$
have $N+\mathrm iM$ multiplier
$\sqrt8\,\delta\zeta_8^k/\omega_d$.
Each contributes to just one of the two signs.

At eight the tuple $(K_0,K_1,K_2,K_3)$ is as follows.
\[
\begin{array}{c|l}
5&(u+b-c,\,U,\,V,\,W),\quad |U|+|V|+|W|\le1-u-b-c\\
12,60&(U,\,V,\,2(a+b-c),\,W),\quad
                      |U|+|V|+|W|\le2(1-a-b-c)\\
8,40,24,120&(U,\,2(a-b+D_d'),\,V,\,-2\delta(a-b-D_d')),
      \quad |U|,|V|\le2(1-a-b-c).
\end{array}
\]
All variables are separate in the different modes.
The formulas follow by the twist average there.
The orders through sixteen give the terms in $u,a,b,c$
in the first two rows, and those in $a,b$ in the last.
The next two orders shift the multipliers by the
frequencies $2k$ and $k$ modulo eight respectively.
For the last row, multiplying
$2(\zeta_8^h-\delta\zeta_8^{3h})$ by
$\zeta_8^{2kh}$ gives the terms in $D_d'$.
In every row the terms at higher orders disappear on
averaging in a class modulo eight.

Here are further details of the finite checks.
Use the $4276$ orders arising by enlargement from
the spans at sixteen, as in Sections~\ref{sec:octmultinext}
and~\ref{sec:octmultisix}, before the odd-prime tests.
As in Section~\ref{sec:octmultibase}, write the two
rows of parameters as $X,r$ and $Y,v$. Use the vacuum
conditions there and \eqref{eq:80par} through eight.
Every tuple $qK_l$ is integral and its two power-basis
numerators are even. For a Gram product at relative
translation $g$, the coefficient on arguments $x,x'$
before the weights of the two columns is
\[
           \tfrac12 d_{\rm sf}\,\eta_m(g)J_d(x)J_d(x')
\]
on the mode with binary label $m$, since $J_d$ is four
times the corresponding radical coefficient. Thus
multiplying by $256$ clears the Gram denominators
$2,8,16$. Keep all congruences with target $256\Z_2$,
using the basis and its powers as above. The 68 entries
of the unknown vector, with the last one fixed at one,
are grouped as follows.
\[
\begin{array}{c|l}
17&\text{free coordinates at eight}\\
8& N,M\text{ at the four conductors of dyadic part eight}\\
7& c\text{ at all nonconstant modes}\\
4& D_d'\\
4& N,M\text{ at five and }N\text{ at twelve and sixty}\\
13& t,\ (a,b)\text{ on the six even conductors}\\
15& Y,v,X,r,1
\end{array}
\]
All are dyadic rationals by the local character
calculation and the twist formulas. Indeed the column
$C e_d$ has Galois character $\lambda$ up to the
normalization of the input, so its squared entries
in absolute value are rational, integral away from two.
Working modulo $2^{24}$ the check verifies that the
row span contains $2^{16}$ times every coordinate row.
The same containment holds over $\Z_2$ by Nakayama's
lemma. Thus denominators divide $256$. We can use
scale $2^{16}$, reading off one congruence at a time
by backward substitution modulo $2^{24}$.

Apply the tests of Section~\ref{sec:octmultinext}
on $(p,y,z)$, with the same bounds and rounding.
There are $13737$ groups of the initial parameters,
grouping by absolute values except at $X_8,Y_8,r,v$.
For the 24 groups where the first tests do not
establish the mixed bound $E_*<3.9$, the check gives
$z_0>.125+2^{-440}$. Repeat the mixed
test with $2x,2y,2h$ independently in
$\{0,\ldots,9\}$. This gives a contradiction or
$E_*<4.01$, still impossible by \eqref{eq:octmixed}.
For the remaining tests the signs are pure.
By Proposition~\ref{prop:octfortyfield},
the modes with $b>0$ at even conductors, together
with five when $u>0$, must span the character group
since these are the only possible nonconstant
modes of $y$.

\subsection{Stable subspaces and local ratios}

We detail the additional arithmetic tests. Use the
projective check at sixteen in
Section~\ref{sec:octmultisix} for $\beta=\rho^j z'$,
distinguishing $z'$ from the third rotation $z$.
Compute the possible residues of $z'$ by $T(\beta W)
\subset q\Z_2$ and the sign and odd-prime conditions
there, with all odd scalar multiples. Here
$W=\sum_g g(A_2)$. Next use the linear test of
Section~\ref{sec:octmultinext}, now with
$\beta=4qp$, $\mathcal Y=4qy$ and
\[
 T(\beta)=T(\mathcal Y)=q,\qquad
 T(\mathcal Y x-\beta x^2)\equiv0\pmod{2q}.
\]
Use the last congruence on each translated basis vector,
by the second indicator congruence with the appropriate
induction insertion.
For $v=1$ use $H_5=-\widehat y_5$, adding
$2\widehat p_5=\widehat y_5$ when $r=-1/2$.
Use \eqref{eq:mnodd} in the equality cases there,
and the vanishing tests when a mass is zero.
The check uses modulus $2^{16}$ after multiplying
the equations for $H_d$ by $2q$ following division
by the odd radical. The unknowns are the eight
coordinates for the odd Weyl entries $o_0,o_1$ there,
eight each for $\mathcal Y,z'$ and eight further
coordinates agreeing with $z'$ modulo sixteen, for
projection.

Write $I$ for the induction positions. Use the compressions
to $I$ of $C,R_2,R_4,R_8$. For each take the span of
the modes on which its eigenvalue is one of
$\pm1,\pm\mathrm i,\zeta_8^k$ for odd $k$. On these
modes the full unitary operator has that same action,
by equality of norms. For a span or intersection use a
maximal list of vectors in $\{0,\pm1\}^8$ independent
modulo two from among those lying in it. It suffices
to test the listed vectors. For $f$ in the local
character algebra of Lemma~\ref{lem:localadjoint}
put
\[
   F_m(f)=T_2^{1/m}R_m\operatorname{diag}(f)
                               R_m^{-1}T_2^{-1/m}.
\]
On $I$ the conjugation at one uses $C$ by Bruhat.
For $m=2,4,8$ use integrality of $F_m(f)$ and
\[
           F_m(f)^{\circ 2}\equiv F_{m/2}(f^2)\pmod2
\]
by Lemma~\ref{lem:localadjacent}. Apply the integrality
to the span for $m$, the congruence to the common span,
and read only the eight induction entries on the output.
Since the adjoint on the input stays in the span,
these tests use only $f|_I$ and the compressions.
Entrywise squaring commutes modulo two with applying
a vector of integers. Include all translates of the
tests, using simultaneous translation invariance on
induction.

We use also the highest nontrivial level when the
following data determine it sufficiently. If the
masses through $E_4$ are complete at $5,12,60$ and
those through $E_5$ are complete elsewhere, include
$m=16$ in these tests. Indeed $R_{16}$ has compression
$D_2(-1)$ times
\[
            1-\tfrac14\sum_{8\mid d} c_d W_dW_d^\top .
\]
In the other cases suppose only one mode $d$ has
any mass above $E_4$, of total amount $0<s<1$.
For $2^\ell$ the highest order met after applying
$C$ to induction, take $m=2^{\ell-1}$. The same
formula then holds with one mass $w$ in place of
$c_d$, where $0<w\le s$. On the orthogonal complement
of $W_d$ the action is $D_2(-1)$. Use integrality
alone on that complement, replacing $w$ by the
largest power of two at most $s$. Indeed the
constant term of the test is integral, the
rest is linear in $w$, and the replacement divided
by $w$ is integral at two since $w$ is dyadic.

Use first the eight ratios
\[
             \lambda_k(Z)=C_{Z,A_k}/c_Z,\qquad c_Z=C_{Z,0}
\]
of Lemma~\ref{lem:localrotation}. For the integrality
tests form the module of linear functionals on $f|_I$
and close it under coordinatewise multiplication by
these eight ratios. More explicitly use scale $32q$
for the functionals, with coefficients on the basis
of $\Z_2[\zeta_8]$. Indeed on $I$ the compression
entries have denominator dividing $4q$ for the known
levels through eight. The adjoint on the test vector
has denominator dividing eight by expansion in modes.
The additional highest-level test uses the same
scale in the calculation, with divisibility checked
when forming the rows. Include all four coefficient
coordinates in the reduction and require integrality
on the constant function. Extend the rows by single
coordinatewise products with each $\Gamma$ of
Lemma~\ref{lem:localadjoint} for $m=2,4,8$ and
indices in $I$, again closing under the ratios.
Test the constant function again. Finally require
integrality on
\[
                    f(Z)=p_Z/c_Z .
\]
Indeed the reciprocal is the character of the inverse
complementary Weyl image of the vacuum, and its
entries on the block are units by
Lemma~\ref{lem:localentry}. Thus the inverse character
is integral there by the determinant of multiplication.
On $I$ this adds linear tests on $z'$ since
$f(A_g)=g(\rho^j z')/(4q c_{A_g})$.

The counts after the Gram, vacuum and first spectral
tests, nonempty projective list, linear equations,
stable tests on the eight ratios, closure, and the
last linear tests are respectively
\[
 319999,\quad291701,\quad68432,\quad9170,\quad9170,\quad6244 .
\]

\subsection{Additional energy bounds}

Use the same dual costs with the assigned masses.
The \rankfile{checks/octmultifour.txt}{data file} gives the tag $0,5$ or $24$, then
\[
        (t,(a_d,b_d)_{2\mid d},Y_8,v,X_8,r)
\]
on scale $256$ in the order of
Section~\ref{sec:octmultibase}. A row with tag zero
applies unconditionally. A row tagged five is for
$W_5$ fixed by the local group at three. In that
case use only the factor one at three, so the
three minima for five in the test of
$x p_0+y y_0+t'z_0$ are
\[
 -|x-y-t'|,\qquad -|-x-2y+t'|/2,\qquad -|y|
\]
before division by $\sqrt5$, with $x,y$ including
the Fourier terms of the test. Tag $24$ assumes
$\sqrt{24}\,\widehat y_{24}\ge-.927$ and
$b_{24}=1/2$, replacing the contribution of this
second mass by $\min(y,-.927y)$ before division
by $\sqrt{24}$.

After the parameters the \rankfile{checks/octmultifour.txt}{file} gives $x,y$ on scale
$10^5$ for a lower bound on $z_0$, followed by zero
if this already exceeds $1/7$, or one followed by
the upper endpoint $14286$ on scale $10^5$ and the
coefficients $x,y,t',r_i$ for the pure test on
the same scale. Use the lower bound rounded down
and decreased by one unit of this scale. The
verification uses \eqref{eq:octpure} at that endpoint
and $1/7$, rounding $-r_i^2$ down on scale $10^8$.
The rows tagged zero leave $3144$ assignments.

\subsection{Rows at dyadic twist one}

For all these assignments we have $t=v=1$,
$a_d+b_d=1$ at the even conductors. In particular
the dyadic level is at most sixteen. Indeed $C$
on induction meets no higher phases, and neither
does $S$, since $O=S_*$ commutes with these
projections. The global vacuum column has no zeros.

For an even conductor $d$ let
\[
      V_d=C T_2^{d_2} C^{-1},\qquad U_d=V_d W_d .
\]
Here $V_d^2 W_d=W_d$, since $C^{-1}W_d$ is supported
on twists of dyadic order dividing $2d_2$. Thus $V_d$
is an involution on the span of $W_d,U_d$.
The image of $W_d$ lies on
$P$, by moving an upper unipotent past the lower
one. The diagonal type is unchanged and the change
of parameter is divisible by $d_2^2$, which acts
trivially on this mode. On the two levels
$V_d$ on $W_d$ gives signs $+1,-1$. At $Z$ off
induction on $P$ record the row coordinates
\[
 x_d=q\frac{\sqrt{d_2}}{\omega_d}(C W_d)_Z,\qquad
 z_d=q\frac{\sqrt{d_2}}{\omega_d}(R_2 W_d)_Z,\qquad
 u_d=2q(U_d)_Z.
\]
Use also $x_5,z_5$ with $d_2=\omega_5=1$,
and $u_5=0$. These are integers. For $C,R_2$
use the argument of \eqref{eq:mbvac} with this
output position instead of the vacuum. The same
coefficient argument applies on $P$ at four and
eight. At four only $12,60$ have off-induction
terms, at index one with coordinates $u_d$.
At eight only $8,40,24,120$ do, at indices one
and three with coordinates $u_d,-\delta u_d$.
Here coefficients have been multiplied by $q$.
Indeed the diagonal at an odd $h$ gives the same
sign action on these columns by the upper
unipotent argument, and the odd powers of the
twist of order dividing $2d_2$ agree after raising
to $d_2$. The multiplier for the first two modes
is $2\mathrm i^h$ and for the last four it is
$2(\zeta_8^h-\delta\zeta_8^{3h})$ as in
Section~\ref{sec:octmultinext}.

For the orbit enumeration let $s$ be the number of
different translates of this complete row up to
sign. The translations multiply coordinates by
their character signs. These translates all occur
up to sign, and their multiplicities are equal,
since the diagonals act by signed permutations.
Enumerate once per orbit and simultaneous sign.
Use the vacuum encoding matrix \rankfile{checks/octmultinext.cc\#L346}{\texttt{D0}} on
each coefficient tuple with zero constant mode,
requiring integral numerators. Impose
\eqref{eq:80par} through sixteen on the translated
basis vectors, using zero coefficients at sixteen
off induction. At sixteen the translated test follows
as well, since $R_{16}=D_2(-1)$.
Apply two further tests.
\begin{itemize}
\item The $C$ entries at all induction columns are
nonzero with the same negative valuation and
$v_\pi(4q C_{Z,A_g})\ge j$. This follows from
Lemma~\ref{lem:localentry}, the units
$g(p_Z)/p_Z$ and Lemma~\ref{lem:localadjoint}.
Use that lemma's lower bounds and strict versions
also at $R_2,R_4,R_8$.
\item Apply the preceding stable tests and the
linear functionals after closure to the additional
ratio $C_{Z,A_g}/c_{A_g}$ on $I$.
\end{itemize}

For each even $d$ the sums over $P$ off induction
of the six products are
\[
\begin{array}{c|rrrrrr}
   &x^2&z^2&u^2&xz&xu&zu\\ \hline
   q^{-2}\text{ sum}&
    8(a-X^2)&32(b-Y^2)&128ab&-16XY&32bX&-64aY .
\end{array}
\]
Indeed at $P$ the $C$ column is on the first
level, the $R_2$ column on the second and their
inner product zero. Apply the Gram formulas,
subtracting the induction entries. For $U_d$
use the two signs of $V_d$ just described.
At five use $4(1+r)-8r^2$ for the normalized
sum of $x_5^2$ and $z_5=0$. For each orbit
bound its own sums by the totals. In particular
use the orthogonal coordinates to obtain
\[
 s\left\{
 \frac{u^2}{128ab}+
 \frac{(4ac-Xu)^2}{128a(a^2-X^2)}+
 \frac{(2bz+Yu)^2}{128b(b^2-Y^2)}
 \right\}\le q^2,\qquad c=x_d
\]
where here $z=z_d$, $u=u_d$. This is the
diagonal bound on the orthogonal projector onto
the span of the three columns, using all $s$
proportional rows. A zero denominator requires
the corresponding numerator to vanish and the
term is then omitted.

\subsection{Using the odd Weyl matrix on these rows}

We refine the odd linear test without enumerating
the complementary Weyl matrix $O$. Group the rows
by their tuples above, up to simultaneous sign and
translation. In each orbit let $m_h$ be the sum of
$O_{0,Z}$ over occurrences of the tuple translated
by $h$, inserting their signs. The entries are
integral at two. The stabilizer up to sign, denoted
by $H$, carries the sign $\epsilon$ of the tuple.
Thus $m_{h+k}=\epsilon(k)m_h$ for $k\in H$.
The odd Galois group acts on the $m_h$ by translation,
by diagonal covariance, so the entries belong to
$\Q(\sqrt{-3},\sqrt5)$. The constant Fourier
coefficient vanishes. Indeed the sum over all
translations is obtained using the sum of the
induction rows of $O$, which vanishes off induction.
For this calculation the odd diagonals pass through
$O$ inverted and the dyadic ones commute with it.
On the tuples inversion has the same action.

For a binary label $l$ put
\[
    \xi_l=(\sqrt{-3})^{l_1}(\sqrt5)^{l_4},\qquad
    Z_l=\xi_l^{-1}\sum_{h\bmod H} \eta_l(h)m_h
\]
when $\eta_l|_H=\epsilon$, and $Z_l=0$ otherwise.
Here $l_i$ is the bit of weight $i$. Then $Z_l\in\Z_2$
and $Z_0=0$. Use all such tuples subject to
\[
        \sum_l\eta_l(h)\xi_l Z_l\ \in\
            s\Z_2[(1+\sqrt{-3})/2,\phi]\qquad(h\in G).
\]
These conditions follow by inversion on $G/H$.
For the induction orbit use the coordinates of
$o_0,o_1$ of Section~\ref{sec:octmultinext},
thus $Z_l=H_d/\xi_l$ at $l$ corresponding to $d$.

In the order $12,60,8,40,24,120,5$ put
$A_d=(-2,-2,1,1,-1,-1,4)_d$.
Require the linear equations
\[
  2\big(J_d(\beta),\eta_l(\theta)J_d(\mathcal Y)\big)
       = A_d\sum_{\rm orbits} Z_l(x_d,z_d)
\]
including induction with $(x_d,z_d)=q(X_d,2Y_d)$
and $q(r,v)$ at five. In fact $S=OC$ and
the second rotation on these columns is obtained
by $OR_2$ with the odd Frobenius sign. Use
$\widehat p_d=\sqrt{d_{\rm sf}}J_d(\beta)/(2q)$
and likewise for $y$. These also give the factors
$A_d$ directly. Orbits with repeated tuples are
accounted for by the signed sums above.
The check forms the lattice of possible right-hand
contributions off induction. It uses the inverse
conditions modulo $256$ for generators, including
the diagonal multiples of $256$, and takes the
annihilator modulo $16384$ on all fourteen entries.
Imposing the resulting equations in the linear test
leaves $2620$ assignments.

Calculate also the subgroup at three in the proof
of Lemma~\ref{lem:octmultianti}, that is, the $h$
for which $h(\beta)/\beta$ is a common sign in all
residue fields at three. Use the simultaneous
projective residues of Section~\ref{sec:octmultisix}.
Remove the ramified radical and cube before testing
both signs modulo three, as in
Section~\ref{sec:octmultianti}. This subgroup contains
all induction positions in the geometric block of
the vacuum by testing on $A_k$, $k\in G$. The same
test gives containment in the corresponding coset for
every block on induction. If the subgroup is in
$\ker\eta_4$, then $W_5$ is fixed at three. Indeed
it is a sum of signed restrictions of the constant
induction column to these blocks. Discarding cases
where the energy test tagged five applies throughout
leaves $2220$ assignments.

\subsection{One or two modes at order sixteen}

Use the notation of Section~\ref{sec:octmultinext}
for primitive sixteenth roots. There are $408$
assignments with just one mode present, all with
the parameters of case $C$ there. That argument
excludes them whenever the vectors
$v_k=\sqrt2 P_k C W_8$ are integral. If some entry
is nonintegral, scale its additional ratio on $I$
by an element of $\Z_2$ so that this entry becomes
$1/2$. Thus the stable tests must allow the
eight entries
\[
              \frac{2\sqrt2\,\eta_2(g)}{4q c_{A_g}} .
\]
Also $J_8(x^{2^a})$ must be divisible by $8\cdot2^a$
for each order basis vector $x$ and $0\le a\le5$.
In fact every even lower rotation commutes with
$T_2^8$ at level sixteen, so its columns from
induction vanish on these phases. Fourier inversion
of the rotation as in \eqref{eq:80par} gives
divisibility of $Cw(x^{2^a})$ there by $2^a$,
up to the odd Frobenius permutation and twist
roots, which are units. Equivalently one can apply
the full rotation congruences before removing the
odd Weyl matrix, since the complementary matrices
and their inverses preserve the phases and are
integral at two. These conditions leave $48$
assignments. Every remaining projective choice
outside the test tagged five has binary product
$373$, counting bits from $\sqrt3,-\sqrt5$ and
then the seven units. We finish them below by
a trace equation.

In every other assignment the two modes at order
sixteen, say $i,j$ now indexed by their conductors,
have $a=b=1/2$ each. Write $V=C T_2^8 C^{-1}$
and $\eta_i,\eta_j$ for their sign characters,
using the conductor as subscript in the rest of
this calculation. Thus $VW_i=U_i$, $VW_j=U_j$
are supported on $P$ off induction and $V$ fixes
all other induction modes. Its compression to $I$ is
\[
             1-(W_iW_i^\top+W_jW_j^\top)/8 .
\]
Take multisets of the above orbits with
$(u_i,u_j)\ne(0,0)$. Require the three totals
$u^2,xu,zu$ at both modes. Use also the upper
bounds at each mode on sums of squares of
$x,z,2x+z,2x-z$. Finally require integrality at
two on $I\times I$ of
\[
             V\operatorname{diag}(\lambda_k)V
                   \qquad(k\in G).
\]
This follows from Lemma~\ref{lem:localrotation}
by removing $D_2(-1)$. All contributions are
known. The row of $V$ on $I$ at $Z$ off induction
is $(u_iW_i+u_jW_j)^\top/(16q)$.
The check uses both indices in $I$ and the
eight ratios, clearing by $(4q)^2$.

Call an orbit exceptional if it has size two
and $|u_i|=|u_j|=4q$. It then uses both
totals of $u^2$. We first discuss these orbits.
For a label $Z$ there,
\[
       V e_Z=(\pm W_i\pm W_j)/4,\qquad
       p_Z=(\pm\widehat p_i\pm\widehat p_j)/4 .
\]
The first follows by symmetry and equality of norms,
the second by $SV=T_2^8 S$ and the vacuum row.
There is an embedding changing just one of the two
signs. Consequently
\[
         \frac{\widehat p_i+\widehat p_j}
              {\widehat p_i-\widehat p_j}
\]
is a unit of norm one in the real quadratic field
of their product character. Indeed the numerator
and denominator agree up to signs with four times
conjugates of $p_Z$, and the normalized center characters on
induction are units. This quotient has residue one
at two by the block condition.

If the pair is $(24,120)$ or $(8,40)$, the unit
is $\pm\phi^{6n}$ by the norm and residue conditions.
Either one coefficient is zero or the larger absolute
value is at most $\sqrt5/2$ times the smaller.
In the first case of conductors the row has
$(2a_d)=(1,2,2,2,1,1)$, $X_8=0$, $r=-1/2$.
In the second it has $(2a_d)=(2,1,1,1,2,2)$,
$X_8=1/2$, $r=-1/2$.
By \eqref{eq:mbrays}, upper bounds on $1-8p_0$
in the two cases are respectively
\[
\begin{split}
 &\frac1{2\sqrt{12}}+\frac1{\sqrt{60}}+
 \frac2{3\sqrt8}+\frac1{\sqrt{40}}+\frac1{2\sqrt5}
 +\max\left(\frac1{2\sqrt{24}},
                 \frac{1+\sqrt5/2}{2\sqrt{120}}\right)<.994,\\
 &\frac1{\sqrt{12}}+\frac1{2\sqrt{60}}+
 \frac1{\sqrt{24}}+\frac1{\sqrt{120}}+\frac1{2\sqrt5}
 +\max\left(\frac1{2\sqrt{40}},
                 \frac{1+\sqrt5/2}{6\sqrt8}\right)<.998.
\end{split}
\]
For example in the second line the negative contribution
at eight is at most $1/(6\sqrt8)$. Both are impossible.

The other exceptional pairs are $(8,24)$ and $(8,120)$.
Write $d$ for the second conductor and $F=3,15$
respectively. For each admissible exceptional orbit
here the $x$ row has just one nonzero coordinate,
of absolute value $q$ at a conductor divisible by eight.
Thus $v_2(c_Z)=-9/2$ and
\[
           v_2\big(J_8(\beta)\pm\sqrt F J_d(\beta)\big)=2
\]
by Lemma~\ref{lem:localentry}. After division by
four these are conjugate units of $\Z_2[\sqrt F]$,
the full local ring of integers. Their quotient
is one modulo two. By Section~\ref{sec:octmultiunittrace}
it is therefore $\pm E_f^{2n}$, where $f=1,5$
respectively. Indeed $E_f$ itself is $\sqrt F$
modulo two. Multiplying $\beta$ by $E_f^{-n}$
now kills one of the two radical coefficients,
since the two-dimensional span over $\Q$ of their
radicals is stable under the multiplication. This
shift preserves total positivity and the binary
square class, since $E_1=x^2$ and
$E_5=((\sqrt{10}+\sqrt6)/2)^2$. We impose the
resulting equations below.

\subsection{The other orbit multisets}

Apart from the pair $(24,120)$, the nonexceptional
possibilities consist only of separated supports.
In these the two $U$ columns are supported separately,
each on two labels with entries $\pm2$. Every
corresponding $x$ row has a single nonzero
coordinate, so each $\lambda_k$ is constant on
each of the two supports. In fact the multisets
use two size-two orbits, one for each support.
Write $f_g=\lambda_k(A_g)$. Taking the entry
$(Z,A_g)$ in the preceding integrality test
for $Z$ on the first support gives
\[
           4 f_g-\sum_{\eta_i(h)=\eta_j(h)} f_{g+h}
                                           \in16\mathcal O_2.
\]
Here $\mathcal O_2$ denotes the splitting valuation
ring. The off-induction part of the product is zero,
since $V U_i=W_i$ and $V U_j=W_j$. On induction the
row of $V$ at $Z$ is $\pm W_i^\top/4$, giving the
displayed denominator. For every such multiset the
check finds a violation.

For the pair $(24,120)$ there are $80$ assignments
admitting a nonexceptional multiset. Here
$Y_{24}=Y_{120}=0$. Each primitive sixteenth-root
position has vectors
\[
      v_k=\mathrm i\sqrt2 P_k C W_{24},\qquad
      v'_k=\mathrm i\sqrt2 P_k C W_{120}
\]
of squared norm one as in case $A$ of
Section~\ref{sec:octmultinext}. We record why
twice both vectors are integral with disjoint
supports. First $qv_k,qv'_k$ are integral, by
the local column bound applied to $v_k\pm v'_k$
using both choices of the induction column.
As above for eight, take the translated second
power congruences up through $2^5$ on the
primitive phases. For $b=x^{2^a}$, $x$ an order
basis vector, $0\le a\le5$, these give
\[
    J_{24}(b)v_k\pm\sqrt5 J_{120}(b)v'_k
                                  \in 4\cdot2^a\Z_2[\phi].
\]
Use both signs by the odd diagonal of the
$\sqrt5$ involution. At any label where both entries
are nonzero the signed orbit under this diagonal has
at least two members. Enumerating the absolute entries
in multiples of $1/q$ up to one, or $1/\sqrt2$ on
a mixed orbit, gives multiples of $1/2$, and equal
absolute values whenever both are present. The
latter is impossible since on one translate the sum
vanishes, contrary to $c_Z\ne0$.

Write $P_*$ for the projection to odd twist one and set
\[
    w_k=\sqrt6 P_*P_k S W_{24},\qquad
    w'_k=\sqrt{30}P_*P_k S W_{120}.
\]
These are rational vectors by Galois covariance and
have norms at most one by the odd compression bounds
of Lemma~\ref{li:projection} applied to $v_k,v'_k$. On the
support of $v_k$ we have
\[
       c_Z=\frac{(v_k)_Z}{8\mathrm i\sqrt2},\qquad
       p_Z=\frac{(w_k+w'_k/\sqrt5)_Z}{8\sqrt6}.
\]
Put $q_k=\langle v_k,w_k\rangle$ for $k=1,3,5,7$,
$s_1=s_3=1$, $s_5=s_7=-1$ and $\Delta_k=1-s_k q_k$.
Then each $\Delta_k$ is zero or at least
\[
             \min\left(\tfrac16,\tfrac12-\tfrac1{2\sqrt2}\right).
\]
Indeed the defect is the sum of the entrywise
differences $v^2-s_k v w$, using $v,w,w'$ for
the entries of the three columns. If $w'=0$,
the ratio $w/v$ is the reciprocal of a signed
odd integer, by the formal codegree and valuation
argument of Section~\ref{sec:octmultinext}.
This gives a zero defect or at least $1/6$ at
that label. If $w=0$ the defect is at least $1/4$.
Otherwise with both present, the quotient
$(\sqrt5 w+w')/(\sqrt5 w-w')$ is again
$\pm\phi^{6n}$ by the unit and residue argument.
Thus $|w'|\ge2|w|$. There is a distinct signed
translate under the odd diagonal at five,
so $|w|\le1/(2\sqrt2)$ and $|v|=1/2$. The
two labels contribute at least the second
bound together.

The mixed inner product of $v_k,w'_k$ vanishes
by their distinct odd types. Also the inner
products at $k,k+8$ agree by the dyadic diagonal
at three. Formula \eqref{eq:mnprimitive} and
reality therefore give
\[
  1+\sqrt{24}\,\widehat y_{24}
        =(\Delta_1+\Delta_5)/2=(\Delta_3+\Delta_7)/2 .
\]
A nonzero value gives
$\sqrt{24}\,\widehat y_{24}\ge-.927$, excluded by
the data with tag $24$. At zero add the equation
$6J_{24}(\mathcal Y)=-q$ to the linear tests.
Eight assignments remain.

For these put
\[
    X=(W_{24}-U_{24})/2,\qquad
    R=\sqrt8\,P R_2 W_{24}/(2\mathrm i).
\]
Both have squared norm four. The vector $X$ is
the projection of $W_{24}$ to $E_4-E_3$, and
$R$ is off induction since $Y_{24}=0$.
By the second rotation and the odd Bruhat formula,
\[
       |\widehat y_{24}|=\frac{|\langle X,O R\rangle|}
                                        {8\sqrt2}
                         =\frac{|(OR)_0|}{\sqrt2}.
\]
For the first equality, project to $P$ on the output
of $R_2$. On this mode the result is entirely on
$E_4-E_3$, as seen in the Gram calculation.
Thus the equality $|\widehat y_{24}|=1/\sqrt{24}$
attains the odd compression bound. It follows that
$P_*O X$ is a scalar multiple of $R$, and every
odd local group other than that at three fixes
$X$. Indeed the local compressions commute, the
bound at three is $1/\sqrt3$, and equality at a
trivial type forces the vector into the local fixed
space by the lower and upper unipotents. To use the
adjoint in the first assertion, note that the
square of $O$ acts by the odd sign on these vectors.
In particular $(S_3 X)_0=0$.

On the other hand $|(OR)_0|^2=1/12$, so $R$
cannot be integral at two. Its off-induction entries
are $z_{24}/(2q)$. The check verifies that any row
with such a nonintegral entry has $|u_{24}|=2q$.
Require a row of this kind in the multiset. The only
remaining multisets have two size-four orbits,
each with $|u_{24}|=|u_{120}|=2q$, $|z_{24}|=q$,
all coordinates at conductors prime to three zero.
The signs of $z_{24}/u_{24}$ are opposite between
the two orbits. Consequently on this support
the diagonal at $-1$ in the factor at three fixes each
label with negative sign. Indeed it negates its
tuple, and there is only one occurrence up to sign.
Thus $h(p_Z)=-p_Z$ there for $h=1$ in the binary
labeling. All remaining binary products for $\beta$
have even valuation in the ramified radical at three.
Hence $U_h$ has residue one at three, whereas
$\psi_Z(A_h)=-1$. None of these labels belongs to
the geometric block of the vacuum at three.
This gives
\[
       0=2(S_3X)_0=(S_3 W_{24})_0\equiv1\pmod2,
\]
using $W_{24}$ congruent to the constant induction
column and integrality of $S_3$ at two.

\subsection{The radical coefficient equations}

It remains to check the one-mode case and the
exceptional pairs $(8,24),(8,120)$. Write $f=0$
in the one-mode case and $f=1,5$ respectively for
the pairs. Use Section~\ref{sec:octmultiunittrace}
to write
\[
 B'=\rho^2 u\,u_4^{2b}\prod_{l=1}^7 E_l^{a_l},
 \qquad B=B'E_f^n,\qquad p=B/\Tr B
\]
with $E_0=1$. Here $B,B'$ denote algebraic numbers,
$u$ is a binary product, $b=0,1$, and the exponents
of $E_2,E_4,E_6$ have the same parity.
In the single case $\widehat p_8=0$ so $J_8(B')=0$.
In the paired cases the shift gives $J_8(B')=0$
or $J_d(B')=0$ as shown above.

In the paired cases keep the indicated valuation
test on the two $J$ coordinates modulo sixteen and
then allow the shifts by every power of $E_f$
projectively modulo sixteen. Keep the projective
residues of $B'/\rho^2$ for the chosen vanishing
coefficient. As in Section~\ref{sec:octmultiunittrace}
classify at sixteen, take representatives under
translation, and lift the seven exponents using
the same primes and periods. On a coefficient of
binary label $k$, if a ramified radical is removed
then test the coefficient at the binary sum of
$k$ and the radical label. This follows by
multiplication in the radical basis before reducing.
After the primes repeat the coefficient test modulo
$64$. The counts are
\[
\begin{array}{cc|rrr}
 f& k&\text{residues}&\text{up to translation}&
                       \text{exponent lists}\\ \hline
 0&2&256&32&80648\\
 1&2&0&0&0\\
 1&3&1536&216&0\\
 5&2&768&96&120968\\
 5&7&768&96&0
\end{array}
\]

The final periods suffice projectively at $64$
and $49$, verified by powering. Require
$T(B)\equiv16\bmod32$ by the prescribed valuation
of $\beta=16B/T(B)$. At seven use the implication
\[
  49\mid T(B)\quad\Longrightarrow\quad
             T\big(g(B)^2/B\big)\equiv0\pmod{49}\qquad(g\in G).
\]
Indeed $B$ is a unit at seven, and
$\Tr(pU_g^2)$ is an integer.

First take $f=5$, $k=2$. In this case
\[
      p_Z=\frac{\pm\sqrt{30}\,J_{120}(B')E_5^{\pm n}}
                                   {8T(B)}.
\]
As $1/p_Z^2$ is integral, both three and five divide
$T(B)$. At either of these primes $l$, if the
corresponding radical occurs in $u$ and
$l\mid J_{120}(B')$, require $l^2\mid T(B)$.
The same exponent periods suffice here. The full product is then
divisible by $\sqrt l$,
so a change by $l\sqrt l$ times a local integer
does not affect the trace modulo $l^2$. For the
shift exponent take all classes modulo $16,3,5$
in the tests at $2,3,5$, respectively. The successive
counts are $80644,80642,2$. In the last two lists
$49\mid J_{120}(B')$. This forces $49\mid T(B)$,
but no shift modulo $21$ passes the test at seven.

Finally at $f=0$ there are $40328$ lists after
the trace test at two. All have $7\mid T(B)$ and
the only $g$ with $g(B)=-B\bmod7$ is the binary
element $5$. Of \rankfile{checks/octmultifour.cc}{these lists} $5760$ have $49\mid T(B)$
and all fail the test at seven. Thus $v_7(D)=1$.
By Lemma~\ref{lem:octunram} the subgroup on
induction there has order two, generated by $5$,
as the nontrivial sign on this subgroup has just one negative value.
On the modes $12,24,40$ the normalized expectation
of $S_7$ is at most $5/7$. Its upper invariant
compression has spectrum in $[-1/7,1]$ by
\eqref{li:trivial}. On this interval
$|x|\le1/4+3x/4$, so the absolute compression
has expectation at most $11/14$ on these modes.
The other local compressions commute with it,
and have the bounds already used. Fourier inversion
therefore gives
\[
  1-8p_0\le \frac{11}{14}
       \left(\frac1{\sqrt{12}}+\frac1{\sqrt{24}}
                               +\frac1{\sqrt{40}}\right)
       +\frac1{2\sqrt{60}}+\frac1{\sqrt{120}}
       +\frac2{3\sqrt5}<.97 .
\]
This proves Proposition~\ref{prop:octmultifour}.%

\section{Radical coefficients at dyadic valuation six}
\label{sec:octmultifivecase}

\begin{proposition}\label{prop:octmultifivecase}
Let $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=6$.
Then the mass $a_8$ is positive. Every assignment belongs
to a set of $48358$ candidates on $345$ orders. Of these,
$40014$ have
\[
            b_8=b_{24}=1/2,\qquad b_{40}=b_{120}=0 .
\]
\end{proposition}

Use $q=16$, $j=0$ and the notation of
Section~\ref{sec:octmultifour}. The verifier
\rankfile{checks/octmultifivecase.cc}{\nolinkurl{checks/octmultifivecase.cc}} uses C++17
with assertions and the data in
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}},
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}} and
\rankfile{checks/octmultifivecase.txt}{\nolinkurl{checks/octmultifivecase.txt}}.

\begin{proof}
Start with the $5037$ orders at this precision.
Repeat the Gram matrices, vacuum tests, energy bounds and
stable tests through the calculation with $p_Z/c_Z$ in
Section~\ref{sec:octmultifour}. There are $121589$
groups of initial parameters. The denser mixed test
is used $120$ times. The counts in the same six
stages are
\[
              3267841,\ 2897936,\ 1217779,\ 508017,\ 507925,\ 335409 .
\]
Apply the additional energy bounds there, first
with tag zero. For each projective choice of
$\beta$ calculate the subgroup at three there.
Apply tag five when this subgroup is in $\ker\eta_4$.
Also, when it is in $\ker\eta_2$, the same argument
fixes $W_8$ at three. Then take only $(j',k')=(1,1)$
for this mode in \eqref{eq:mbrays}. This is tag eight
in the \rankfile{checks/octmultifivecase.txt}{data file}, which uses the same format and rounding.
These three steps leave
\[
                206245,\qquad154969,\qquad 76858
\]
assignments, keeping an assignment if some projective
choice remains.

Suppose $a_8=0$. Then $\widehat p_8=0$ by the dyadic
support of this mode. We use the binary product index
of Section~\ref{sec:octmultifour}. If the index is zero,
the third-power entry at three in
Section~\ref{sec:octmultisix} has nonzero $J_8$
modulo three in every case. This is impossible.
Indeed write $\beta=c\epsilon^2$ as there. Cubing is
additive modulo three and sends every radical to a
rational multiple of itself. In particular $J_8=0$
is preserved modulo three on passing from $\epsilon^2$
to its cube.

The two other indices are $6$ and $109$. Use the
radical coefficient test at binary label two in
Section~\ref{sec:octmultifour}, now with
\[
       B=u\,u_4^{2b}\prod_{l=1}^7 E_l^{a_l},\qquad
       \beta=16B/T(B),\qquad J_8(B)=0 .
\]
Thus there is no shift or power of $\rho$. Use
the same periods and prime list. After the primes
test $J_8(B)=0\bmod64$ and $T(B)=16\bmod32$.
The last column below counts those remaining with
$9\mid T(B)$ at index $6$, or $49\mid T(B)$ at
index $109$.
\[
\begin{array}{c|rrrrrr}
 &\text{residues}&\text{orbits}&\text{after primes}
 &\bmod64&\bmod32&\text{last}\\ \hline
 6&512&64&8&8&6&2\\
 109&512&64&80642&80642&80642&0
\end{array}
\]

At index $109$ all remaining lists have $7\mid T(B)$
and none has $49\mid T(B)$. The only binary element
sending $B$ to $-B$ modulo seven is $5$.
Thus $v_7(D)=1$. The parameters have
\[
 (a_{12},a_{60},a_8,a_{40},a_{24},a_{120})
       =(1,1/2,0,1,1,1),\quad t=v=1,\quad r=1/8 .
\]
The same estimate from Lemma~\ref{lem:octunram} gives
\[
  1-8p_0\le \frac{11}{14}
       \left(\frac1{\sqrt{12}}+\frac1{\sqrt{24}}
                               +\frac1{\sqrt{40}}\right)
       +\frac1{2\sqrt{60}}+\frac1{\sqrt{120}}
       +\frac{17}{24\sqrt5}<.985,
\]
a contradiction.

At index $6$, $B$ is a unit at three.
The final exponent periods suffice projectively modulo
nine by powering. Every remaining list has $3\mid T(B)$.
When $9\mid T(B)$ impose
\[
          T(g(B)h(B)/B)=0\bmod9\qquad(g,h\in G),
\]
by integrality of $\Tr(p U_gU_h)$. All lists in the last
column fail this test, so $v_3(D)=1$.

Here the subgroup calculated at three is
$\{0,1,4,5\}$ and $a_{40}=1$. We claim that
\[
                 |\sqrt{40}\,\widehat p_{40}|\le2/3 .
\]
Put $s_g=(S_3)_{A_g,0}$. In the induction compression
of $S_3$ the entry at $g,h$ is $s_{g+h}$. Indeed the
complementary diagonals induce every translation,
since $K$ is contained in the compositum of the
prime-to-three cyclotomic field and $\Q(\sqrt{-3})$,
and $\sqrt3$ changes sign on changing $\mathrm i$
alone among $\mathrm i,\sqrt2,\sqrt5,\sqrt{-3}$.
Only the four listed indices can have $s_g\ne0$ by
the subgroup test. By Lemma~\ref{lem:localcolumns},
$3s_g$ is an algebraic integer in $\Q(\sqrt{-3})$ and
$s_{g+1}=\overline{s_g}$. In fact the local diagonals
at three with argument one modulo three act trivially
on induction and the other class translates by $1$.
Write
\[
        u=3(s_0+s_1),\qquad u'=3(s_4+s_5).
\]
These are integers with $u+u'=3$ by invariance of the
induction sum. Also $3\nmid u$ since $3s_0$ is a unit
at three by Lemma~\ref{lem:localentry} and conjugation
preserves the residue there. Hence the expectation of
$S_3$ on $e_{40}$ is $(2u-3)/3=\pm1/3$, using the
norm bound one.

The upper invariant compression on this local type has
spectrum in $[-1/3,1]$ by \eqref{li:trivial}.
As $|x|\le(1+x)/2$ there, the absolute compression
has expectation at most $2/3$. The other local
compressions commute with it and have product of norms
at most $1/\sqrt{40}$ on the indicated types. This
proves the claim.

Consequently the pair of normalized coordinates for
$p,z$ on this mode lies in the convex hull of
\[
        \pm(-1/3,1),\qquad \pm(2/3,1),\qquad \pm(2/3,0).
\]
Indeed intersect the polygon from \eqref{eq:mbrays}
with the bound just proved. The $y$ coordinate is zero.
Tag $340$ in the \rankfile{checks/octmultifivecase.txt}{data file} applies this polygon,
excluding every remaining assignment at index $6$
with $a_8=0$. The survivors with $a_8>0$ have the
counts stated, with $59$ distinct tuples of the
seventeen parameters used in the additional energy
bounds.
\end{proof}
\section{Two equal masses and the seven quadratic units}
\label{sec:octmultislope}

We keep the binary subscripts of
Section~\ref{sec:octmultibase}. For a binary mode $i$
write $W_i$ for its sign vector on induction,
$J_i(b)$ for four times the corresponding radical
coefficient, and $\eta_i$ for its character. Put
$V=S T_2^8 S^{-1}$ and $N=4V$. Suppose the only
nonzero primitive masses are $m_i=m_j=1/2$ for
\[
            (i,j)=(2,3),(2,6),(2,7),(3,7).
\]
Write $H=\ker\eta_{i+j}$, with addition in the binary
group, and $U_i=VW_i$, $U_j=VW_j$. These last
two vectors are supported off induction by the compression
formula. Put $a=(U_i+U_j)/2$.

\begin{lemma}\label{lem:octmultislope}
Under Proposition~\ref{prop:octmultispectral}, the two
vectors $U_i,U_j$ cannot have the same support consisting
of one regular signed orbit. More precisely, we cannot
have eight distinct off-induction positions $Y_g$ with
signs $s_g$, indexed by $G$, and $\alpha\in K$ such that
\[
 \alpha_{Y_g}=s_g g(\alpha),\qquad
 (U_k)_{Y_g}=s_g\eta_k(g)\quad(k=i,j).
\]
\end{lemma}

\begin{proof}
We give the checks in \rankfile{checks/octmultislope.cc}{\nolinkurl{checks/octmultislope.cc}}.
Here $\alpha_Y=256p_Y$ and $\beta=256p$.
The two columns already have their full squared norm
eight on these positions. The vacuum entry in
$SVW_k=T_2^8SW_k$ gives
\begin{equation}\label{eq:octmultislope}
          J_k(\alpha)=J_k(\beta)\qquad(k=i,j).
\end{equation}
Also $\alpha\in L$ and $\Tr\alpha=0$.
For $b$ nonzero put $R_g(b)=g(b)/b$.
The vacuum column of $N$ is
\[
  4e_0-\sum_{h\in H}\eta_i(h)e_{A_h}+a .
\]
Taking the vacuum diagonal entry in the integrality
test of Lemma~\ref{lem:octlastdiag} for $A_g$ gives
\[
 \sum_{h\in H} h(R_g(\alpha))
       \equiv 8R_g(\beta)-\sum_{h\in H}h(R_g(\beta))
                  \pmod{16\mathcal O}.
\]

Use the projective residues of $\beta/\rho^2$ at
sixteen as in Section~\ref{sec:octmultisecond}.
The check gives
\begin{align*}
 R_g(\beta)&\equiv\eta_2(g)
   \big(1+(1-\eta_6(g))\sqrt2\big)\pmod{4\mathcal O},\\
 \sum_{h\in H}h(R_g(\beta))&\equiv4\eta_2(g)
                                   \pmod{16\mathcal O},\\
 \big(v_2(J_k(\beta))\big)_{k=2,3,6,7}&=(2,3,4,4).
\end{align*}
For the last test, after fixing an odd scalar,
verify divisibility of all four coordinates by $32$
on the homogeneous steps of the affine lattice with
the residue fixed. In particular the test on
$\alpha$ requires
\begin{equation}\label{eq:octmultislopeavg}
       \sum_{h\in H}h(R_g(\alpha))
                      \equiv4\eta_2(g)\pmod{16\mathcal O}.
\end{equation}

Write $n=v_\pi(\alpha)$. In $L\cap\ker\Tr$ the
only valuation below six is two. At valuation at
least six the second mode has $8\mid J_2$, and at
valuation at least ten we have $16\mid J_3$.
These are basis tests using successive intersections
with $\rho^n\mathcal O$ in
Section~\ref{sec:octmultisix}. Thus $n\ne2$
requires $(i,j)=(3,7)$ and $6\le n<10$.
Enumerate the unit parts in each such intersection
modulo sixteen up to odd scalar. Require
$J_3(\alpha)\equiv8$ and $J_7(\alpha)\equiv0$
modulo sixteen. None passes
\eqref{eq:octmultislopeavg}. In this enumeration
use the adapted basis after division by $\rho^n$.
Normalize the first odd coefficient among the
basis vectors of valuation zero and require earlier
coefficients to be even. Use both possible leading
positions when both occur.

It remains to treat $n=2$. For this we keep the
exponents from Section~\ref{sec:octmultiunittrace}.
After the last prime and the test at $64$ there are ten
tuples, covered by the five rows \rankfile{checks/octmultiunittrace.cc\#L175}{\texttt{odd\_witnesses}}
in that \rankfile{checks/octmultiunittrace.cc}{verifier} upon reducing exponents modulo $40320$.
This modulus gives projective periods at $64$ and
at all the primes of the list through $2521$.
We may apply the same translation to both sides of
\eqref{eq:octmultislope}, so only the representative
tuples are needed. Keep those in the lattice for the
given index and with the two required coordinate
valuations.

Now lift the exponents for $\beta$, whose binary
product has number $286$ at all five indices. Begin
with the same periods at sixteen as in
Section~\ref{sec:octmultiunittrace}, and take the same
successive primes through $2521$. At each prime $l$
remove the rational factors $c_\alpha,c_\beta$
and the ramified radicals, if present. Write $A,B$
for the two remaining products. Let $a,b$ be zero
if no radical was removed from the respective product,
and otherwise the binary index of $\sqrt l$.
Use the negative sign of $-\sqrt5$ in the rational
factor. For $t=a,b$ put $e_t(k)=1$ if $t\ne0$
and its bit is absent in $k$, and zero otherwise.
Write $A_k,B_k$ for the radical coefficients.
Then, for $k=i,j$,
\[
   l^{e_b(k)}B_{k+b}
       =\frac{c_\alpha}{c_\beta} l^{e_a(k)} A_{k+a}.
\]
The omitted scalar quotient has nonnegative valuation,
at least one if $a=0,\ b\ne0$, since $\alpha/\beta$
is integral. Hence $B_{k+b}$ must vanish modulo $l$
if $A_{k+a}$ vanishes, or if
$e_a(k)+\mathbf1_{a=0,\ b\ne0}>e_b(k)$.
Here $e_a(k)+\mathbf1_{a=0,\ b\ne0}\ge e_b(k)$
in all cases. If neither vanishing test applies,
eliminate the scalar by cross multiplication, divide
out the smaller of the two explicit powers of $l$,
and test modulo $l$. Each step uses just projective
coefficients at $l$. No lift remains after $2521$.
\end{proof}
\section{The exceptional orbit at precision 64}
\label{sec:octmultishift}

\begin{lemma}\label{lem:octmultishift}
For each of the four pairs in Section~\ref{sec:octmultislope},
under Proposition~\ref{prop:octmultispectral}, no entry of
$a=(U_i+U_j)/2$ is $2$ or $-2$.
\end{lemma}

\begin{proof}
Suppose $a_Z=\pm2$. This uses the full norm
$\|a\|^2=4$, so by $V^2=1$,
\[
       V e_Z=\pm(W_i+W_j)/4 .
\]
Take the vacuum row in $SV=T_2^8 S$, giving
\[
 \alpha_Z=\pm\tfrac12\big(J_i(\beta)\sqrt{s_i}
                            +J_j(\beta)\sqrt{s_j}\big),
\]
where $s_k$ denotes the squarefree radicand.
Here $s_j=s_i F$ with $F=s_{i+j}$.
By the valuations in the proof of
Lemma~\ref{lem:octmultislope}, the element
$L=J_i(\beta)+\sqrt F J_j(\beta)$ has
$v_2(J_j(\beta)/J_i(\beta))\ge1$.
Consequently
\[
 R_g(\alpha_Z)\equiv\eta_i(g)\pmod{4\mathcal O}.
\]
But the vacuum congruence in the same proof now reads
\[
   4R_g(\alpha_Z)\equiv8R_g(\beta)-
    \sum_{h\in H}h(R_g(\beta))\equiv4\eta_2(g)
    \pmod{16\mathcal O}.
\]
Thus $i=2$.

For $F=3,5,15$, respectively, put
$Q=A+\sqrt F$, with $A=2,2,4$,
so $Q=E_1,E_4^3,E_5$, respectively.
The quotient $L/\bar L$ is a norm-one unit.
Indeed up to sign it is $R_g(\alpha_Z)$ for
$g\notin H$, a unit by the center character
property and $g^2=1$. It is one modulo two.
Thus $L/\bar L=\pm Q^{2n}$. For $3,15$ this follows
from the fundamental units of
Section~\ref{sec:octmultiunittrace}, since
$Q\equiv\sqrt F\ne1$ modulo two in these cases.
For $F=5$, $E_4$ has norm $-1$ and residue of
order three.

It follows that $LQ^{-n}$ is rational or a rational
multiple of $\sqrt F$. For $Q^n=A_n+B_n\sqrt F$,
an odd $n$ gives $B_n$ odd and $v_2(A_n)=v_2(A)$.
A nonzero even $n$ gives $A_n$ odd and
$v_2(B_n)=v_2(A)+v_2(n)$. Indeed reduction modulo
two gives the parities. The formulas follow by
induction using $B_{2m}=2A_mB_m$ and
$A_{2m+1}=AA_{2m}+FB_{2m}$, with inversion for
negative powers. Put $\beta'=Q^{-n}\beta$.
Its two radical coefficients in question are obtained
by this multiplication on $L$ alone. The valuations
from Lemma~\ref{lem:octmultislope} now give
\[
\begin{array}{c|c|c|c}
  j& v_2(J_j(\beta)/J_2(\beta)) & n & k\text{ with }J_k(\beta')=0\\ \hline
 3 & 1 & \text{odd} & 2\\
 6 & 2 & 2\bmod4 & 6\\
 7 & 2 & \text{odd} & 2
\end{array}
\]
In particular $Q^n$ is a square in $K$ in all cases,
using $E_1=x^2$ and $E_5=((\sqrt{10}+\sqrt6)/2)^2$.

Test these three vanishing coefficients as in
Section~\ref{sec:octmultiunittrace}, by
\rankfile{checks/octmultishift.cc}{\nolinkurl{checks/octmultishift.cc}}. Start from
the same projective residues at sixteen for
$\beta/\rho^2$ as in Lemma~\ref{lem:octmultislope}.
Multiply by $Q^{-n}$ using the allowed congruence
classes and the projective periods at sixteen.
Discard nonzero $J_k(\beta')$ modulo sixteen.
The binary product still has number $286$ and
the tests commute with translation, which may
negate the shift exponent. Thus write
\[
 \beta'=c B',\qquad
 B'=\rho^2 u\,u_4^{2b}\prod_{l=1}^7 E_l^{a_l}
\]
as in Section~\ref{sec:octmultiunittrace}. Lift
the exponents by the same primes and periods.
Test the coefficient at $k$ after removing $c$.
At five remove also the factor $-\sqrt5$ and
test the coefficient at the binary sum $k+4$
instead, by multiplication in the radical basis.
The counts are
\[
\begin{array}{c|rrr}
 j&\text{residues}&\text{up to translation}&
                    \text{lifts after the primes}\\ \hline
 3&192&28&2\\
 6&192&24&0\\
 7&192&40&0
\end{array}
\]
The final periods suffice projectively modulo
$128$, checked by powering. The scalar $c$ is a unit
at two, and $T(\beta)=64$. Therefore
$T(Q^n B')\equiv64\bmod128$. Neither lift admits
such an odd $n$ modulo $128$, again a projective
period. This proves the lemma.
\end{proof}
\section{Exclusion of square class 1670}
\label{sec:oct60quint}

\begin{theorem}\label{thm:oct60quint}
At conductor $60$ only square class $1791$ is possible.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:oct60sixend} we need only
exclude class $1670$. We keep the order in
Proposition~\ref{prop:oct60res} and the notation of
Section~\ref{sec:oct60nonzero}. The checks for this class are in
\rankfile{checks/oct60quint.cc}{\nolinkurl{checks/oct60quint.cc}} and
\rankfile{checks/oct60quint.py}{\nolinkurl{checks/oct60quint.py}}. Each row counts the tuples
satisfying the tests up to that row.
\[
\begin{array}{lr}
 \text{Test}&\text{Tuples left}\\ \hline
 \text{Positive masses on the five types}&969\\
 \text{Span with the costs}&181\\
 \text{Exact costs and projected residues}&35\\
 \text{Second and third indicators}&13\\
 \text{Sums including the fifth-degree test}&0
\end{array}
\]

\subsection*{Compatibility of the phases}

For each of the nine lists of
Section~\ref{sec:oct60nonzero}, take the exact costs
and keep the distinct sums of projected residues.
Write $L_j$ for these finite sets in
$(\Z/4096\Z)^{72}$ and $y$ for the negative
induction contribution. A necessary condition is
\begin{equation}\label{eq:oct60quint}
                       y\in\sum_j L_j .
\end{equation}
Reject empty lists and subtract the singletons from
$y$. If the remaining lists can be split into two
groups with at most $300000$ choices each, form the
sums for one group and test the complementary sums
for the other. To test two lists $L_i,L_j$ against
the rest choose any $a_k\in L_k$ and put
\[
 H_{ij}=\sum_{k\ne i,j}\langle L_k-a_k\rangle .
\]
In the quotient by $H_{ij}$ there must be a common
element of $L_i$ and
$y-\sum_{k\ne i,j}a_k-L_j$. Test this for every
pair by triangular reduction. This gives the $35$
tuples in the table.

\subsection*{The signs}

Use the bounds of Section~\ref{sec:octenergy} with
the costs of Section~\ref{sec:oct60gram}. At five
we have local invariance at three, as explained in
Section~\ref{sec:oct60base}. The file
\rankfile{checks/oct60quint.txt}{\nolinkurl{checks/oct60quint.txt}} identifies the
$35$ tuples by their distinct rows
\[
 64(t_{15},t_5,u_{12},u_{20},u_{60},
          r_{15},r_5,v_{15},v_5,N_{12},N_{20},N_{60}).
\]
After each row use the lower bound $l$ for
$z_0-2^{-440}$, its test, the two rows of endpoints
for $y_i/p_i$, the fourteen endpoint tests and the
secant test, as in Section~\ref{sec:oct60half}.
In every case $E_*<2$, while mixed signs would
give $E_*>7/2$ by \eqref{eq:octmixed}.

The next line gives the number of intervals for
testing equal signs. Zero means to retain the tuple.
For one interval take $[l,1/7]$. For two intervals
the next number on that line gives the subdivision
point. On each interval the \rankfile{checks/oct60quint.txt}{data} give $t,r_1,\ldots,r_7$
and a lower bound test for
\[
          \sum_{i\ne0}(2r_i y_i-r_i^2 p_i)+t z_0 .
\]
The bound exceeds $B(u)+tu$ by more than $10^{-5}$
at both endpoints. This contradicts \eqref{eq:octpure}
by convexity for $u=z_0-2^{-440}$ in the interval.
The $13$ remaining tuples all have equal signs.

\subsection*{Fifth-degree products}

For these tuples form the lists in \eqref{eq:oct60quint}
with the further condition
\[
     \Re\sum_Y c_0(Y)^2\prod_{a=1}^5\lambda_{h_a}(Y)
                                     \equiv0\pmod{1024}
       \qquad(1\le h_1\le\cdots\le h_5\le7).
\]
This is the same character algebra argument as for
degrees three and four. Use the same projection rule,
taking the pivots anew.

Apply the list tests. Each individual value must also
pass the quotient test with a single list kept exact.
Apply the two-group test with at most $1150000$ choices
on either side. Only four-list problems require a
further test.
For any splitting into pairs $ij,kl$, retain precisely
those pairs meeting the complementary affine span,
using $H_{ij}$ or $H_{kl}$ respectively. For a
solution these necessary conditions hold on both sides.
Compare the sums on one side to $y$ minus the sums
on the other, using the splitting minimizing the
total number of retained pairs plus the smaller of
the two counts. The \rankfile{checks/oct60quint.cc}{implementation} compares
$64$-bit hash values and keeps any match, so a
collision cannot lead to an exclusion. There is
no match. This proves the theorem.
\end{proof}
\section{The weighted congruences in class 1791}
\label{sec:oct60span}

\begin{proposition}\label{prop:oct60span}
At $h=16$ in class $1791$, at most $10754$ tuples of
Section~\ref{sec:oct60wide} can occur, on $47$ orders.
\end{proposition}
\begin{proof}
Use the span test of Section~\ref{sec:oct60nonzero}, including
monomials of degrees three and four and all its rotation
congruences. Start with the $14106$ tuples of
Section~\ref{sec:oct60wide}, retaining the admissible orbits of
rows there. On the aggregate of phases of order at least
sixteen, double each orbit together with its costs. Indeed
$D_2(3)$ pairs equal orbits up to sign and translation, as in
that section. Thus each pair contributes twice both the
residue vector and the costs. Keep the full cost target on
this aggregate. For each of the two types at order eight,
keep the sum of the targets at the two individual phases.
Membership modulo $4096$ now gives the stated counts by
\rankfile{checks/oct60span.cc}{\nolinkurl{checks/oct60span.cc}} and
\rankfile{checks/oct60span.py}{\nolinkurl{checks/oct60span.py}}.
\end{proof}
\section{Two supports at precision 64}
\label{sec:octmultipair}

Keep the binary labeling and the hypotheses of
Section~\ref{sec:octmultislope}. Put $C=S_2$ and
$b=(U_i-U_j)/2$. The $X$ coordinates of
Section~\ref{sec:octmultibase} are indexed here by
binary mode. For $Y$ off induction, put
\[
    x_k(Y)=q\sqrt{d_2}(C W_k)_Y/\omega_d,
    \qquad \omega_d=\begin{cases}\mathrm i&3\mid d,\\1&3\nmid d,\end{cases}
\]
where $d$ is the conductor of $k$.

\begin{lemma}\label{lem:octmultipair}
One has $i=2$ and $j=3$ or $7$. The supports of
$U_i,U_j$ coincide and consist of two signed orbits
of size four, with entries $\pm1$. Their respective
values of $v_\pi(\alpha_Y)$ are $6,10$. We have
$x_j(Y)=0$ throughout these orbits and $X_j=0$.
Moreover $h(\alpha_Y)=-\alpha_Y$ on both orbits,
where $h=6$ for $j=3$ and $h=7$ for $j=7$.
\end{lemma}

\begin{proof}
First $a,b$ are integral. Indeed $e_0+e_{A_2}$ is
fixed by $V$ since both characters are negative at
the group element $2$. Take $g$ with $\eta_6(g)=-1$
and $d=R_g(\beta)$. By the congruence in the proof
of Lemma~\ref{lem:octmultislope},
$v_2(d-\tau(d))=5/2$ for $\tau=2\in G$, since
$\tau$ changes the sign of $x$ and fixes $\phi$.
Apply the integral conjugate in
Lemma~\ref{lem:octlastdiag} for $A_g$ to the fixed
vector. Off induction it gives $a(d-\tau(d))/4$.
As $V$ is rational and integral away from two, this
proves integrality of $a$, and $b$ is obtained by
signed translation. Now $N=4V$ is integral on the
whole space, being a multiplication matrix by its
vacuum column by Verlinde.

By Lemma~\ref{lem:octmultishift} the supports of
$a,b$ have size four with entries $\pm1$. Write
$A$ for the first support and orient its positions
so that $a_Y=1$ there. The two vectors are orthogonal.
The numbers of positions on $A$ with $b_Y=1,-1$
are therefore equal, say $k=0,1,2$ each. The
remaining $4-2k$ positions are shared between
$U_i$ and $U_j$, with values $(1,1)$. The first
two kinds have values $(2,0)$ and $(0,2)$.
For $N$ the off-induction square block kills $a,b$
since $VU_l=W_l$ for $l=i,j$. At positions of $A$ its rows have
squared norm at most $12$, or $8$ if $k=2$, by the
known entries on induction.

We describe the checks in
\rankfile{checks/octmultipair.cc}{\nolinkurl{checks/octmultipair.cc}}. First put
\[
 f_g(Y)=\eta_2(g)\frac{C_{Y,A_g}}{C_{Y,0}}-1
\]
in the vacuum block at two. The positions of $A$
belong to this block by the column of $V$. Restore
the two vacuum rows as in
Section~\ref{sec:octmultispectral}, using only the
four pairs under consideration. On induction each
$f_g$ equals $(1-\eta_6(g))\sqrt2$ modulo four and
its sum on either coset of $H$ is zero modulo sixteen.
By Lemma~\ref{lem:localrotation}, removing $D_2(-1)$,
we have $N\operatorname{diag}(f_g)N=0$ modulo
sixteen, extending by zero off the block. The entries
on induction and between induction and $A$ give
\begin{align*}
 \sum_{Y\in A}f_g(Y)&\equiv
 \sum_{Y\in A}b_Y f_g(Y)\equiv0,\\
 \sum_{Y\in A}N_{Z,Y}f_g(Y)&\equiv r_g
     \quad(Z\in A),\qquad r_g=4(1-\eta_6(g))\sqrt2 .
\end{align*}
Indeed for $h\in H$ the off-induction part of
$Ne_{A_h}$ is $\eta_i(h)a$, and on the other coset
it is $\eta_i(h)b$. At $k=2$ require the last
equation also with $N_{Z,Y}$ replaced by
$b_Y N_{Z,Y}$, since $b_Z r_g\equiv r_g$.

Here is the orbit enumeration. Take the group of
diagonals acting on the labels by signed permutations
and let $J\subset G$ be the image of the stabilizer
of a position up to sign. At any nonzero coordinate
$(U_l)_Y$, $l=i,j$, the sign of that stabilizer
equals $\eta_l$. Keep the set
\[
               M=\{m\ne0:\eta_m|_J=\eta_l|_J\}.
\]
The coordinates $x_m$, the analogous coordinates
$z_m$ for $R_2$, and the higher rotation rows on
dyadic twist one all transform by their indicated
sign characters. This follows by diagonal covariance
and the upper unipotent factorization of
Section~\ref{sec:oct48}. The positions in our two
supports have twist one at two, by the same
factorization at eight since $T_2^{16}=1$.
The radical coordinates of $\alpha_Y$ transform
in the same way. Hence all these rows vanish
outside $M$. There are $s=8/|J|$ translates
up to the indicated signs, each with the same
multiplicity. Count groups of $s$ positions separately.
For singleton $M$ it suffices to count one position
at a time. For all larger $M$, $J$ is recovered as
the group on which all characters in $M$ agree.
This gives precisely the masks of
Section~\ref{sec:octmultisix}.

A shared group has $s/2$ positions on $A$, since
translation outside $H$ exchanges the two supports.
The other kinds have all $s$ positions there.
Thus $s\le4$ for a shared group by
Lemma~\ref{lem:octmultislope}, and $s\le2$ otherwise.
In particular $v_\pi(\alpha_Y)\ge6$ by the valuation
gap and Proposition~\ref{prop:octmultiunittrace},
since the odd orbit there has eight distinct
projective translates. By Lemma~\ref{lem:localentry}
this valuation is also that of $4q C_{Y,A_g}$.

For each mask produce the possible $x$ rows as
follows. Encode the columns as in
Section~\ref{sec:octmultispectral}, with constant
coordinate zero and $x_m,z_m$ on the first two
rows. At four allow independent coordinates at
index one for modes $1,5$ and index zero for mode
$4$. At eight use only modes $l=i,j$ with
$2q(U_l)_Y$ at index one and its negative at index
three for $l=2,6$, its positive for $l=3,7$.
At sixteen use zero. These expressions follow
from the same twist multipliers as on induction.
In particular at four the modes of conductor
divisible by eight have no term on twist one,
by the diagonal sign at $5$ in the dyadic factor.
The mode of conductor five at four has only index
zero since its twists have order at most eight.
Use also $z_m=0$ for modes of conductor divisible
by eight outside the pair, by the two levels in
\eqref{eq:o48gram}.

Require integral numerators for $C$ and even
numerators for each higher rotation, by
Lemma~\ref{lem:localadjoint} and the valuation bound
above. Use \eqref{eq:80par} through sixteen on the
order basis as before. This is a linear system with
modulus $8192$. Project onto $x$, then enumerate
the seven coordinates with the bound
\[
          s x_m^2\le 8q^2 t_m,\qquad
 t_m=1/2\ \text{on the pair},\qquad
 t_m=1\ \text{otherwise}.
\]
This is the upper invariant Gram bound. Check the
common valuation at least six of the eight numerators
and form the ratios $f_g$ modulo sixteen. The code
uses the power basis at $\zeta_8$ modulo $2^{32}$.
Each division by $1-\zeta_8$ loses at most one
binary digit and there are at most $26$ divisions.
The second position on $A$ in a group with two
is obtained by translating the row by an element
changing the relative signs in $M$ while preserving
them on the nonzero $U$ coordinates.

Group the lists by the ratio data. Match them
using the two sums, then require a symmetric
$4\times4$ matrix of integers with the row bounds
above, killing the constant vector and at $k=2$
also the restriction of $b$, and satisfying the
remaining congruences. There is no match at $k=1$.
Restore the rows. Require for $l=i,j$
\[
         \sum s x_l(Y)(U_l)_Y=8q X_l ,
\]
summing over the groups. This follows from
$CV=T_2^8 C$ on the vacuum row and symmetry.
Bound the total of $s x_m^2$ by $8q^2 t_m$,
including the contribution $8(qX_m)^2$ of
induction at $m=i,j$. The resulting masks, with
digits denoting their elements, are as follows.
There are none at $(3,7)$.
\[
\begin{array}{c|c|c|l}
(i,j)&k&M_1&\text{remaining masks}\\\hline
(2,j)&2&24&2j\\
(2,3)&0&2345&2345,\quad123,\quad2367,\quad(23,23)\\
(2,7)&0&1247&1247,\quad257,\quad2367,\quad(27,27)
\end{array}
\]
When both masks coincide the check gives valuations
$6,10$ and $x_j(Y)=0$ on both groups.

Finally suppose the masks differ. Choose $h=2$
for the first line, for the remaining mask $2367$,
or for the last alternative with two groups.
Use $h=4$ for $123$ and $h=5$ for $257$.
In every instance $h\in H$, $\eta_6(h)=-1$,
and $h$ is in the stabilizer image of each remaining
group but not that of the first. Take a lift fixing
a position $Z$ in a remaining group up to sign.
It interchanges the first two positions on $A$,
with the same sign as at $Z$ by our orientation.
Thus the two entries of $N$ in row $Z$ there agree.
But $f_h$ vanishes on the remaining groups, and
its sum is zero modulo sixteen. This gives
$r_h\equiv0$, a contradiction. For two equal masks the two different valuations
distinguish the two orbits, since the valuation is
constant under signed translation. The masks give
the stated negative signs directly.
\end{proof}
\section{The block at three for the two orbits at precision 64}
\label{sec:octmulticross}

Keep the notation of Lemma~\ref{lem:octmultipair}. Denote
the common support by $\mathcal U$, and the vacuum
block at three by $\mathcal B_3$.

\begin{lemma}\label{lem:octmulticross}
If $\mathcal U\cap\mathcal B_3$ is empty, then $j=7$.
In this case
\[
 (qY_8,qv,qX_8,qr,M_{12},M_{60},N_5)
   =(-32,48,-24,r',0,m',64)
\]
with $(r',m')=(-12,128),(-4,128),(4,64)$.
\end{lemma}
\begin{proof}
Use \rankfile{checks/octmulticross.cc}{\nolinkurl{checks/octmulticross.cc}}, with
\rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}} in the working directory.
Start from the projected tuples with lifts in
Proposition~\ref{prop:octmultispectral}, requiring $X_j=0$
in binary notation. The proof of Corollary~\ref{cor:octmultiadj}
gives $64\mid M_{12}+M_{60}$ whenever $N_5=64$,
independently of the top masses.

There is also a short test if $v=1$. The second rotation
and its adjoint fix $w=(W_0+W_4)/2$. Use the character
$C_{Z,A_3}/C_{Z,0}$ of Lemma~\ref{lem:localrotation}.
Applying the integral conjugate at two to $w$ gives
\[
         \sum_{g=0}^3 (R_2)_{0,A_g}
                   C_{0,A_{g+3}}/C_{0,A_g}
                 \quad\text{integral at two},
\]
with binary addition. This uses diagonal covariance and
the involutions on the type space. For every lift
with $v=1$ and $Y_8\ne0$ the test fails. These checks
leave $35,36$ distinct projected tuples for $j=3,7$
respectively.

Put $e=W_2/\sqrt8$, $e_\pm=(1\pm V)e/2$.
The hypothesis implies
$\langle e,S_3 V e\rangle=0$.
Indeed the support is invariant under the diagonal
permutations. To pass from the vacuum row of $S_3$
to any induction row one may use a diagonal lift
with three-component $1$ or $-1$, as in
Section~\ref{sec:octmultisecond}. Since $V$ is a
self-adjoint involution commuting with $S_3$, this gives
\[
     \langle e_+,S_3 e_+\rangle=
     \langle e_-,S_3 e_-\rangle.
\]
The two vectors are exactly the two dyadic levels used
for conductor eight in \eqref{eq:mbrays}. Thus in
evaluating the minimum on that list we can add
$h j'$ on the first level and $-h j'$ on the second,
for any real $h$, outside the factor $1/\sqrt8$.
Here $j'$ is the first coordinate of the pair at
three in \eqref{eq:mbrays}. Indeed its average on each
level is the indicated local matrix element, using
the masses in the full vector. Passing to convex
combinations and splitting the dyadic amplitudes by
sign preserve those averages.

Repeat the linear and pure bounds of
Section~\ref{sec:octmultispectral} with this one addition
and the fourteen rows in the \rankfile{checks/octmulticross.cc}{verifier}, on scale $10^4$.
Each row gives $x,y,t',h$, followed for the pure
bounds by $r_1,\ldots,r_7$. Round the term in $h$
down separately at scale $10^8$. For the remaining
term at eight round the square root up for positive
numerators and down for negative ones. Take the lower
endpoint for the pure test to be at least $.095$,
using also the new linear bounds on $z_0$ decreased
by $3\cdot10^{-8}$ and rounded down at scale $10^4$.
Testing there and at $1/7$ with the same pure row
leaves exactly the displayed list.
\end{proof}
\subsection{Real signs on the two orbits}
\label{sec:octmultisignpair}

Use the notation of Lemma~\ref{lem:octmultipair}.
In a signed orbit orient the representative $Y$ by
$(U_2)_Y=(U_j)_Y=1$. Thus we allow a sign on its
basis vector and on $\alpha_Y$. Say that the orbit
has sign character $m$ when the real signs of $g(\alpha_Y)$
are $\eta_m(g)$ up to one common sign.

\begin{lemma}\label{lem:octmultisignpair}
For $j=3$ only index $1120$ is possible, with both
sign characters $3$. For $j=7$ either both sign characters
belong to $\{1,4\}$ or both belong to $\{2,7\}$.
Only a sign character $4$ can meet $\mathcal B_3$
when $j=7$. The two orbits never meet the vacuum block
at five.
\end{lemma}

\begin{proof}
Write $\alpha_1,\alpha_2$ for the oriented representatives
in order of increasing valuation. The two entries of $A$
from each orbit in Lemma~\ref{lem:octmultipair} use
the representative and the translate by $\tau=2$
with a change of sign. The stabilizer image is
generated by $h=6$ or $7$, respectively.
The vacuum entry of $SVW_l=T_2^8 S W_l$ gives
\[
      J_l(\alpha_1)+J_l(\alpha_2)=2J_l(\beta)
                      \qquad(l=2,j).
\]
At each of the five indices the binary product of
Section~\ref{sec:octmultisecond} for $\beta$ has
number $286$. Its signs in the residue fields on
$R_g(\beta)$ are $\eta_4(g)$ at three and
$\eta_6(g)$ at five. These are the simultaneous
projections of Sections~\ref{sec:octmultianti}
and~\ref{sec:octmultisecond}.
As $R_h(\alpha_s)=-1$ whereas $\eta_6(h)=1$,
the character congruence on $A_h$ excludes the
vacuum block at five.

Here are the tests in
\rankfile{checks/octmultisignpair.cc}{\nolinkurl{checks/octmultisignpair.cc}}.
At $n=6,10$ intersect $L$ with the negative
eigenspace of $h$ and with $\rho^n\mathcal O$,
then divide by $\rho^n$. Keep the units $z$ with
residue one, up to odd scalar, modulo sixteen as in
Section~\ref{sec:octmultisix}. To see the residue,
put $c_Z=C_{Z,0}$. On the block at two the unit
$p_Z/c_Z$ is constant in the residue field, by the
character property used in
Section~\ref{sec:octmultifour}. Its value is one on
induction. Indeed $\beta/\rho^2$ has residue one,
and $256 c_Z/\rho^n$ has residue one when its
valuation is zero. For the latter assertion use
$256c_Z\in\Z[\zeta_8]$ and the fact that the
ratio of $1-\zeta_8$ to $\rho$ has residue one.
The involution $4$ sends $\zeta_8$ to its inverse
in the local embedding, fixes $\rho$, and induces
the nontrivial residue automorphism.

Apply the signature and projective tests of
Section~\ref{sec:octmultisix}. Require opposite real
signs at $g,g+h$. Mark a residue as allowing
$\mathcal B_3$ only if the valuation at three is
integral and the cube after removing that valuation
agrees projectively with the one on induction.
This is necessary by the argument in
Section~\ref{sec:octmultisecond} using the values
on the induction classes, including for twist one.
For the two projection equations use their sum
after multiplication by the respective radicals.
Equivalently apply $\sum_{g\in H}\eta_2(g)g$
to $\alpha_1+\alpha_2-2\beta$. Divide by $\rho^6$
and require zero modulo sixteen, allowing all odd
scalars on the two representatives relative to
the representative of $\beta$.

Finally use the equations for $f_g$ on $A$ in
Lemma~\ref{lem:octmultipair} at $g=1,2,3$, now
with the global function
$\eta_2(g)R_g(\alpha_Z)-1$ in place of the local
one. They apply by Lemma~\ref{lem:octlastdiag} and
the congruences in Lemma~\ref{lem:octmultislope}.
The symmetric submatrix of $N$ commutes with
the simultaneous interchange within both pairs,
since the diagonal for $\tau$ acts by this
permutation with a common negative sign. Retain
integer matrices killing the constant vector with
row squared norms at most twelve and operator norm
at most four. In checking the norm, the first and
third rows are $(a,b,c,d)$ and $(c,d,e,f)$.
Use $|a+b|\le2$ and nonnegative determinants of
$4I\pm\left(\begin{smallmatrix}
a-b&c-d\\ c-d&e-f
\end{smallmatrix}\right)$ on the two differences.

For $j=3$ the resulting pairs with at least one
mark are empty except for $(3,3)$ at $1120$.
Lemma~\ref{lem:octmulticross} requires such a mark.
For $j=7$ the resulting pairs are precisely the
two stated squares of two-element sets, and only
the positions with character $4$ are marked.
\end{proof}
\subsection{Signs of the eight support labels}
\label{sec:octmultiparity}

\begin{lemma}\label{lem:octmultiparity}
In Lemma~\ref{lem:octmultipair} every position in
$\mathcal U$ is self-dual of positive second indicator.
Moreover the entries of each $U_l$, $l=2,j$, sum to zero.
In particular, if both sign characters lie in
$\{2,j\}$, they coincide and the two oriented
representatives have opposite real signs.
\end{lemma}

\begin{proof}
The enumeration in Lemma~\ref{lem:octmultipair}
counts the translates of each mask with their
common multiplicity. Here each mask has four
translates and occurs with multiplicity one at
its valuation, as the two valuations are different.
The kernel of the action on $K$ therefore fixes
each of these labels. In particular this holds
for duality, so they are self-dual.

Put $\tau=2\in G$. The vector $w=e_0+e_{A_\tau}$
is fixed by $V$, and $V_{Y,A_\tau}=-V_{Y,0}$
has absolute value $1/4$ on the first support $A$.
Use $X=A_g$ with $\eta_6(g)=-1$, of dimension
$d=R_g(\beta)$. By Lemma~\ref{lem:octmultislope}
\[
           v_2(d-\tau(d))=5/2 ,
\]
since $\tau$ fixes $\phi$, negates $x$, and
$(1-\tau)\mathcal O\subset2\mathcal O$.
By Corollary~\ref{cor:rotationlocal} the entry
\[
        (V H_X V w)_Y=V_{Y,0}(d-\tau(d))
\]
would be divisible by two for a negative indicator
at $Y$. This is impossible. The root factors
on these rows are one and the extra $D_2(-1)$
in $R_8$ can be removed by Corollary~\ref{cor:rotationparity}.
Translations give the same positive sign on the other
support.

Let $\boldsymbol\nu$ be the column of second indicators
of the center and $J=ST^2S$. The modular indicator
formula of \cite{NS} by Verlinde gives
$\boldsymbol\nu=S(|J_{0,Z}|^2/p_Z)_Z$.
Now $J$ commutes with $T_2^8$ by multiplication
modulo sixteen. Its vacuum column therefore vanishes
on the primitive phases. It follows that
$V\boldsymbol\nu=\boldsymbol\nu$.
The induction positions all have positive indicator.
Hence $\langle\boldsymbol\nu,U_l\rangle=
\langle\boldsymbol\nu,W_l\rangle=0$.
An orbit with sign character $m$ contributes
$\pm4$ to the sum of $U_m$ if $m=2,j$, and zero
to the other sum. This proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:octmultiparity}
In Lemma~\ref{lem:octmultipair} one has $j=7$.
\end{proposition}
\begin{proof}
Suppose $j=3$. Write $a_l^s=(S W_l)_{Y_s}$
on the two oriented representatives. Then
\[
          (a_l^1+a_l^2)/2=\widehat p_l\qquad(l=2,3)
\]
by $SV=T_2^8 S$ at the vacuum. By
Lemmas~\ref{lem:octmultisignpair} and~\ref{lem:octmultiparity},
$a_3^1,a_3^2$ have opposite signs and
$|a_2^s|\le |a_3^s|$. Thus
$|\widehat p_2|\le|a_3^1-a_3^2|/2$.
Restrict $S W_3/\sqrt8$ to full twist one. Its
squared norm is at most $1/48$ by the dyadic
mass $a_{24}=1/2$ and the odd compression at three,
as in Section~\ref{sec:octmultibase}. This restriction
contains induction and $\mathcal U$ since $V$ commutes
with the odd twists and the latter support has
dyadic twist one. Hence
\[
       2\widehat p_3^2+\widehat p_2^2
       \le\widehat p_3^2+\tfrac12
              \big((a_3^1)^2+(a_3^2)^2\big)\le1/48.
\]

The check in \rankfile{checks/octmultiparity.cc}{\nolinkurl{checks/octmultiparity.cc}}
uses \rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}} in
the working directory. On the $35$ projected tuples
of Lemma~\ref{lem:octmulticross} use the linear
and pure tests of Section~\ref{sec:octmultispectral},
now with the extra term
\[
   \left(-u\widehat p_2-v'\widehat p_3
       -\sqrt{(2u^2+(v')^2)/96}\right)/8\le0
\]
in the lower bound. The eight rows give
$x,y,t',u,v'$, followed in the last row by
the seven parameters $r_i$, all at scale $10^4$.
The square root is rounded upwards at scale $10^8$.
The last row uses the two endpoints of the pure test.
Every one of the nine remaining tuples satisfies
one of
\[
    (qv,qr,N_5)=(48,-28,64),\qquad
    (M_{12},M_{60},N_5)=(128,64,64).
\]

In the first case $t=7/8$. In the row matching
of Lemma~\ref{lem:octmultipair} the two equal masks
have $\sum_{Y\in\mathcal U}x_4(Y)^2\ge1024$,
checked in the same loop of
\rankfile{checks/octmultipair.cc}{\nolinkurl{checks/octmultipair.cc}}. Thus the
dyadic upper compression of $C W_4/\sqrt8$ gives
\[
      1/32\le (t+r)/2-r^2=7/256 ,
\]
a contradiction.

For the other case use $w=(W_0+W_4)/2$ fixed by
$R_4$ and the character $f(Z)=p_Z/c_Z$ in the
local block at two as in Section~\ref{sec:octmultifour}.
Indeed the reciprocal is a character there and a
unit on the whole block, hence has an integral inverse
by the determinant of multiplication. On the first
four positions the row of $R_4$ is
$(4-3\eta_1(g))/16$. By
Lemma~\ref{lem:localrotation} the vacuum entry of
$F_4(f)w$ gives
\[
    \sum_{g=0}^3 (4-3\eta_1(g))\,g\!\left(
                   \frac{\beta}{256c_0}\right)
                              \equiv0\pmod{16\mathcal O}.
\]
Here $g=0,1,2,3$ has a lift supported at two, so
$c_{A_g}=g(c_0)$ by the local Galois formula.
At index $1120$ the projective test for
$\beta/\rho^2$ modulo sixteen gives $128$ choices.
Restore $C$ as in Lemma~\ref{lem:octmultipair},
with the second displayed tuple and $X_3=0$.
None of the $756$ vacuum rows satisfies the congruence
for any of these choices. To evaluate the quotient
divide both numerator and denominator by $1+\mathrm i$
before reducing. The inverse of a unit modulo sixteen
is its $95$th power since the residue field has four
elements, the ramification index is four, and the
$32$nd power of a principal unit is one modulo sixteen.
This finishes the proof.
\end{proof}
\subsection{The adjoint at the two support valuations}
\label{sec:octmultigamma}

Keep $j=7$ and index $x_l,z_l$ and $W_l$ by the binary
modes of Section~\ref{sec:octmultipair}, with
$z_l$ using $B=R_2$ in place of $C$. Write $Y_s$,
$s=1,2$, for the two representatives in
Section~\ref{sec:octmultisignpair}.

\begin{lemma}\label{lem:octmultigamma}
Among the $36$ projected tuples for $j=7$ of
Lemma~\ref{lem:octmulticross}, at most nine remain,
on at most four orders. Index $1120$ is excluded.
We have $N_5=64$, $M_{12}=0$, $M_{60}=64$ or $128$.
If $qY_8=-32$ then
\[
        z_2(Y_s)=64,\qquad |z_1(Y_s)|=|z_7(Y_s)|=64,
        \qquad x_1(Y_s)=0\qquad (s=1,2).
\]
\end{lemma}
\begin{proof}
The check is in \rankfile{checks/octmultigamma.cc}{\nolinkurl{checks/octmultigamma.cc}}
with \rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}} in
the working directory. Use
$1/32\le(t+r)/2-r^2$ as in the proof of
Proposition~\ref{prop:octmultiparity}.
Restore the lifts as in Lemma~\ref{lem:octmulticross}.
These tests leave no lift at index $1120$ and
$29$ projected tuples in all, of which
$20$ have $M_{12}=128$. The remaining nine \rankfile{checks/octmultigamma.py\#L27-L36}{projected tuples} are listed in the \rankfile{checks/octmultigamma.py}{driver}.
On every lift the numerators $256 B_{0,A_g}$
are divisible by four. We have either $M_{12}=128$
and $qY_8=-32$, or $N_5=64$, $M_{12}=0$,
$M_{60}\in\{64,128\}$ and
$32\mid qY_{120}$.

At a representative $Y_s$, the only possible modes
are $1,2,4,7$, and $x_7=0$. The linear congruences
through sixteen of Lemma~\ref{lem:octmultipair} give
\[
   16\mid z_4,\qquad 32\mid z_2,\qquad
   64\mid z_7,\qquad z_1\equiv z_7\pmod {128},
   \qquad 64\mid x_1 .
\]
Each divisibility is checked by membership in the
row span of the congruences modulo $8192$.

Suppose $qY_8=-32$. The Gram formulas in
Section~\ref{sec:octmultifour} give
$z_2(Y_1)+z_2(Y_2)=128$ and
$z_2(Y_1)^2+z_2(Y_2)^2\le8192$, hence both are $64$.
On the vacuum block at two take
$f(Y)=|B_{Y,0}/c_Y|^2$ with $c_Y=C_{Y,0}$,
and extend by zero. By Lemmas~\ref{lem:localadjoint}
and~\ref{lem:localrotation}, the vacuum entry of
$N\operatorname{diag}(f)N$ gives
\[
     \sum_{Y\in A}f(Y)\equiv
              8f(0)-\sum_{g\in H}f(A_g)\equiv0
                        \pmod {16\mathcal O}.
\]
Indeed $v_2(f(A_g))\ge3$, and translation by $2$
pairs these terms by conjugation in $\Q(\sqrt2)$.

At $Y_s$ write $v=z_4/16$, $u=z_1/64$, $w=z_7/64$.
Then
\[
    256 B_{Y_s,0}=8\big(v+\sqrt2+
                     \mathrm i(2u+\sqrt2 w)\big).
\]
The two terms on $A$ at each valuation again give a
quadratic trace. At $s=1$ their sum is divisible by
sixteen, since $|256c_{Y_1}|^2$ is eight times a
unit. At $s=2$ write
$32/|256c_{Y_2}|^2=a+b\sqrt2$ with
$a,b\in\Z_2$, $a$ odd. The sum modulo sixteen is
$4a(v^2+2+2w^2)$. Thus $w$ and $u$ are odd.
In particular $z_1\ne0$, impossible for $M_{12}=128$
by the Gram bound at twelve.

Now $32\mid qY_{120}$, and
$z_7(Y_1)+z_7(Y_2)=-4qY_{120}$. Hence also $u,w$
for $s=1$ are odd. Since the corresponding bounds
on $|z_1|,|z_7|$ are $128$, both absolute values are $64$
at both positions. Finally an $|x_1|\ge64$ on one
orbit would exhaust the total budget $4\cdot64^2$
at twelve, forcing $X_{12}=0$ and leaving a nonzero
mixed product $\sum x_1z_1$, which is impossible.
\end{proof}
\subsection{Two auxiliary columns at conductor twelve}
\label{sec:octmultirows}

Keep $j=7$. Use binary indices on the columns, and
conductors on $X_d,Y_d$. Write
\[
        V'=C T_2^4 C^{-1},\qquad
        U_1=V' W_1,\qquad
        t_1=2P R_2 W_1/\mathrm i ,
\]
where $P$ projects onto $T_2=1$.

\begin{lemma}\label{lem:octmultirows}
The columns $U_1,t_1$ are integral of squared norms
$8,16$ respectively. Both are orthogonal to the indicator
column $\boldsymbol\nu$ of Lemma~\ref{lem:octmultiparity}.
The first has even entries at labels of negative indicator.

Suppose the two orbits of Lemma~\ref{lem:octmultipair}
have sign characters $1,4$, one each. If $qY_8=-32$
then $Y_{12}=0$ and $U_1$ vanishes on the orbit
of sign character $1$. Without the restriction on $Y_8$,
a nonzero entry of $U_1$ there implies
\[
                   3\widehat p_1^2\le 1/24 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:octmultigamma} the two masses
at twelve are $1/2,1/2$. Thus $U_1$ vanishes on
induction, and $t_1$ there is $2Y_{12} W_1$,
with $2Y_{12}=0,1$ or $-1$ by the lift check.
The column $U_1$ lies on $P$ and $t_1$ is
in the negative eigenspace of $V'$ by the
level computation in Section~\ref{sec:octmultifour}
and \eqref{eq:o48gram}. These give the stated norms and
\[
              \langle U_1,t_1\rangle=-16Y_{12}.
\]
As before $J=ST^2S$. Modulo sixteen the upper
unipotent of parameter four times the lower one of
parameter $-2$ equals their reversed product times
the scalar matrix $9I$. The diagonal $D_2(9)$ fixes
the vacuum. Thus $J e_0$ is supported on $T_2^4=1$.
The modular indicator formula as in
Lemma~\ref{lem:octmultiparity} gives
$V'\boldsymbol\nu=\boldsymbol\nu$, proving
the two orthogonalities.

For the integrality apply the congruences of
Lemma~\ref{lem:octmultipair} at each position off
induction on $P$. At the eight positions of
$\mathcal U$ use the row check in
\rankfile{checks/octmultigamma.cc}{\nolinkurl{checks/octmultigamma.cc}}, which also gives
$128\mid 2q(U_1)_Z$. Everywhere else set the two
coordinates at eight to zero. At four the term for
mode $4$ vanishes by $N_5=q$ and at two the modes
$3,6$ vanish. The span check in
\rankfile{checks/octmultirows.cc}{\nolinkurl{checks/octmultirows.cc}} gives
$128\mid 2q(U_1)_Z$ and $64\mid z_1(Z)$.
Here $t_1(Z)=z_1(Z)/64$.

In the latter check for a negative indicator
one may first divide the entire row by two.
Indeed the ordinary signs are positive by
Proposition~\ref{prop:octmultispectral}.
For every ordinary object choose a symmetric
self-duality. The proof of Lemma~\ref{lem:rotationparity}
applies unchanged, so all rotation multiplicities
are even on the negative labels. The multiplicity
columns are invariant under duality, by the indicator
matrices on the induction vectors and Fourier inversion
with the same roots on dual pairs. Removing the odd
operators preserves this evenness by
Corollary~\ref{cor:rotationlocal}. Thus the argument
of \eqref{eq:80par}, including inversion before
reduction, applies to half the columns.
The divided $C$ numerators are integral, since
$F(Z)$ has even multiplicities and
$v_\pi(4q c_Z)\ge6$ by
Lemma~\ref{lem:localentry} whenever the row is nonzero.
The higher divided numerators are even by applying
the divided congruences on $q\mathcal O$ as in
\eqref{eq:mbvac}. This proves the assertion on $U_1$.

Now suppose both sign characters $1,4$ occur and
$U_1$ does not vanish on the first of these orbits.
In the ordinary basis its four entries there are
the same sign $s$, by the norm and sign character.
Since $\langle\boldsymbol\nu,U_1\rangle=0$,
the remaining squared norm four must be attained
on four more entries, all of sign $-s$ and
indicator $+1$. Indeed a nonzero contribution per
unit of squared norm is at most one, with equality
requiring an entry $\pm1$ at a self-dual label.
There are no entries on the orbit of sign character
$4$, where they would be balanced.

Each of the two four-element sets of constant sign
is stable under the unsigned permutations. The sum
of the entries of $S W_1$ on each set is positive.
In fact signed translation gives at each label $Z$
of such a set
\[
      (S W_1)_Z=\sum_g \eta_1(g)g(p_Z)
                     =\sum_g p_{gZ}>0.
\]
Since $S V'=T_2^4 S$, its average against
$U_1$ on the whole support is
$\langle S W_1,U_1\rangle/8=\widehat p_1$.
Hence one set has sum at least $8|\widehat p_1|$.
The support has full twist one, since the odd twists
commute with $V'$. Counting induction and this set
in the norm of $S W_1/\sqrt8$ on twist one gives
the inequality by the first level of mass $1/2$
and the odd compression at three.

Finally let $qY_8=-32$. By
Lemma~\ref{lem:octmultigamma}, $t_1$ has entries
of absolute value one on both orbits. Their sum
on the orbit of sign character $1$ is $4d'$, $d'=\pm1$,
and on the other it is zero. If $|2Y_{12}|=1$
all its squared norm is used on induction and the
two orbits, contradicting $\langle\boldsymbol\nu,t_1\rangle=0$.
So $Y_{12}=0$. If $U_1$ is as above, then
$\langle U_1,t_1\rangle=0$ gives sum $4d'$
also on the other four entries of $U_1$.
There are at most four units of squared norm left
for the integral column $t_1$, insufficient to
cancel $8d'$ against $\boldsymbol\nu$.
\end{proof}
\section{Angular estimates on the two signed orbits}
\label{sec:octmultiangles}

Use binary subscripts on modes and conductors on the
parameters of Section~\ref{sec:octmultibase}. Retain
the orientation of Section~\ref{sec:octmultisignpair}.
Write
\[
 e_b=W_b/\sqrt8,\qquad
 e_b^s=\tfrac12\sum_{g=0}^3\eta_b(g)D_g Y_s,\qquad
 \Delta_b=(e_b^1-e_b^2)/\sqrt2 .
\]
Here $D_g$ is a signed diagonal permutation lifting
$g$, and the last two vectors are used for
$b=1,2,4,7$. The $e_b^s$ form an orthonormal basis
on $\mathcal U$. Indeed these are the four characters
negative at $7$, and the orbits have signed stabilizer
as in Lemma~\ref{lem:octmultipair}. For $b=2,7$,
\[
          V e_b=(e_b^1+e_b^2)/\sqrt2,\qquad
          n_b=2\langle \Delta_b,V\Delta_b\rangle
                    \in\{-2,-1,0,1,2\}.
\]
For integrality compress $N=4V$ to the two $e_b^s$.
Its entries are integers by signed translation, since
$V$ commutes with the diagonals, and it kills the sum.
Its top left entry is therefore $n_b$.

\begin{proposition}\label{prop:octmultiangles}
In Lemma~\ref{lem:octmultipair} the only possible tuple
$(qY_8,qv,qX_8,qr,M_{12},M_{60},N_5)$ is
\[
                       (-32,48,-8,-4,0,128,64).
\]
Both real sign characters have binary index $4$.
Choose representatives with positive real sign by
the substitution $Y_s\mapsto-D_2Y_s$ if necessary.
In order of increasing valuation,
\[
\begin{gathered}
 (x_2(Y_s))_s=(16,-32),\qquad
 (z_1(Y_s))_s=\pm(64,-64),\qquad
 U_1|_{\mathcal U}=0,\quad Y_{12}=0,\\
 n_2=0,\qquad
             \operatorname{supp}(V\Delta_2)\cap\mathcal B_3
                      \ne\varnothing .
\end{gathered}
\]
\end{proposition}

\subsection{The compressed operators}
\label{sec:octmultianglesgram}

We describe the test of
\rankfile{checks/octmultiangles.py}{\nolinkurl{checks/octmultiangles.py}} and its rational
witnesses in \rankfile{checks/octmultiangles.txt}{\nolinkurl{checks/octmultiangles.txt}}.
On full twist one at the diagonal type of $e_b$
take the compressed local operators used in
\eqref{eq:mbrays}. Here are their coordinates, with
the letter $d$ denoting the conductor of $b$.
\begin{itemize}
\item At two use the pair $(x,y')$ from the compressions
of $\sqrt{d_2}C/\omega_d,\sqrt{d_2}R_2/(2\omega_d)$
for even $d$. They have separate levels and values
$(\pm1,0),(0,\pm1)$ on the two occupied levels,
of masses $a_d,b_d$. Write $h=1,-1$ on these levels
respectively. For $b=2,7$ this is $V$ and for $b=1$
it is $V'$ on $e_b$. At $d=8$ impose averages
$X_8,Y_8$ on the pair. At $d=40$ only the three
global moments will be used, so one may balance
the two signs by simultaneously negating $a$
at five. At $d=5$ use $C,R_2$,
with values $(1,1),(-1/2,1),(0,-1)$ and masses
$(t+2r)/3,2(t-r)/3,1-t$. Indeed $N_5=64$ gives
$2t-v=1$.
\item At three use the first two coordinates $j',k'$
of the local calculation in Section~\ref{sec:octmultibase}
when $3\nmid d$. For $3\mid d$ take the normalized Weyl
and third-rotation coordinates
$(\pm1,0),(0,\pm3/2)$, absorbing the factors of
$\mathrm i$ and signs so the product formulas below
hold. At five take the normalized Weyl coordinate $a$
with endpoints $\pm1$ if $5\mid d$, and $1,-1/5$
otherwise. The remaining product $w$ has endpoints
$1,-1/7$.
\end{itemize}
The resulting three global coordinates are
\[
 P'=xj'aw,\quad
 Q'=\begin{cases}2\eta_b(5)y'j'aw&2\mid d,\\
                  -y'j'aw&d=5,\end{cases}
 \qquad Z'=\epsilon x k'aw,
\]
with $\epsilon=-1$ for $d=5,8$ and $1$ otherwise.
In $\eta_b(5)$ the argument $5$ is the binary
element giving the odd Frobenius at two.
Their means on $e_b$ are
$\sqrt d(\widehat p_b,\widehat y_b,\widehat z_b)$.
In particular $P'$ describes the image of $e_b$
by the compression of $\sqrt d S$.

We use these coordinates also for Gram bounds.
The local compressions at distinct primes commute.
On the quadratic types the normalized Weyl
compressions are self-adjoint by local inversion.
The same holds for the normalized second operator
at two by the character average of the lower
unipotents in \eqref{eq:o48gram}, replacing the
averaging variable by its negative. The disjoint
levels and \eqref{eq:o48gram} give the stated
values there. At three the third operator is taken
in the real or imaginary part as in
Section~\ref{sec:octthird}, on the separate level
in the ramified case. Thus we can use the joint
spectral measure on $e_b$. Replacing local values
by convex combinations of the listed endpoints,
independently at each prime given a joint spectral
value, preserves the means of products with at
most one entry per prime. It only increases the
Gram matrix of any list of these images in the
positive semidefinite ordering, by the variance
of every linear combination. This applies also
on each of the two dyadic levels for $b=2,7$.

Use variables
\[
        A_b^s=\sqrt d(S W_b)_{Y_s}
                  \qquad (b=1,2,4,7).
\]
The projection of $P'e_b$ on $e_b^s$ is $A_b^s/\sqrt2$.
In particular $A_b^1+A_b^2=2\sqrt d\,\widehat p_b$
for $b=2,7$. We impose the signs of $g(p_{Y_s})$
by Fourier inversion on the four $A_b^s/\sqrt d$,
for $g=0,1,2,3$. As in Lemma~\ref{lem:octmulticross},
the $j',k'$ images have zero projection on an orbit
avoiding $\mathcal B_3$, and the $a$ image on
both orbits since they avoid $\mathcal B_5$.
For the latter, moving any diagonal past the local
Weyl operator gives its inverse on the other side,
so vanishing on the entire orbit suffices.

Here are the positive semidefinite tests.
\begin{enumerate}
\item At $b=1,4$ adjoin $e_b^1,e_b^2$ to the images
of $e_b$ under $1,P',a$, allowing also $j'$.
At $b=1$ we can include $x,y',h$, for which the
projections on $e_1^s$ are
\[
         \frac1{\sqrt2}\left(
            \frac{x_1(Y_s)}q,\frac{z_1(Y_s)}{2q},
                         (U_1)_{Y_s}\right).
\]
\item At $b=2,7$ form separate Gram matrices on
$h=1,-1$. Adjoin the corresponding projection of
$\Delta_b$, of squared norm $(2\pm n_b)/4$, to the
images of $1,a$ and optionally $j'$. At $h=1$
include $P'$ and optionally $x$, at $h=-1$
optionally $y'$. Their pairings with $\Delta_b$
are the differences of the two entries of
$A_b^s,x_b(Y_s)/q,z_b(Y_s)/(2q)$ respectively,
each divided by two. The two pairings with
$a$ sum to zero, as does the moment of $ha$.
For $j'$ their sum equals the moment of $hj'$
if only the first orbit may meet $\mathcal B_3$,
and its negative if only the second may. If both
avoid this block require zero sum and zero moments
of $hj',hk'$.
\end{enumerate}
All these Gram tests retain only selected columns,
and pairings left undetermined are real variables.
Taking real parts suffices throughout.

\subsection{A primitive phase estimate}
\label{sec:octmultianglesprim}

Suppose $qY_8=-32$ and $|qX_8|=8$.
We claim
\begin{equation}\label{eq:octmultianglesprim}
 -\sqrt8\,\widehat y_2>.83
    \ \Longrightarrow\
       n_2=0,\qquad x_2(Y_2)=32\operatorname{sgn}(X_8).
\end{equation}
Write $P_k$ for the phase $\zeta_{16}^k$ of $T_2$,
$k$ odd, and on these phases put
\[
 v=\sqrt2 C W_2,\quad w=\mathrm i\sqrt2 C W_7,\qquad
 s=\sqrt2 S W_2,\quad t'=\sqrt{30}\, S W_7 .
\]
These four columns are rational there by the dyadic
and global Galois characters, as in
Section~\ref{sec:octmultinext}. The first two are
integral away from two and have odd twist one.
Only the two modes can contribute, so
\[
       c_Z=\frac{v_Z-\mathrm i w_Z}{8\sqrt2},\qquad
       p_Z=\frac{s_Z+t'_Z/\sqrt{15}}{8\sqrt2}.
\]
On the primitive phases $v,w$ each have squared norm
eight. The real parts of the second twist moments are
$8\sqrt2 Y_8,0$ respectively,
by the compression of $R_2$ on these modes.
Thus $v$ is supported at $k=3,5\bmod8$ and $w$
has squared norm four there.

Let $\mathcal T$ be the support of $v$.
By \eqref{eq:mnprimitive}, taking real parts,
\[
             -\sqrt8\,\widehat y_2
                  =\frac18\sum_{\mathcal T}v_Z s_Z,
       \qquad \sum_{\mathcal T}(t'_Z)^2\le4.
\]
In the first formula the cross term with $t'$
vanishes by the distinct odd diagonal types.
For the second apply the odd compression bound
$1/\sqrt{15}$ to $C W_7$ on the indicated phases.

Where $s_Z,t'_Z$ are both nonzero, the unit
quotient of $p_Z$ with a conjugate gives
\[
       \frac{s_Z+t'_Z/\sqrt{15}}{s_Z-t'_Z/\sqrt{15}}
                       \in\pm(4+\sqrt{15})^\Z .
\]
The quotient has absolute value at least $4+\sqrt{15}$
or at most its reciprocal. Thus $|t'_Z|\ge3|s_Z|$,
also true for $s_Z=0$.
Where $t'_Z=0$ on $\mathcal T$ compare the dyadic
valuations of $p_Z,c_Z$ by Lemma~\ref{lem:localentry}.
The valuations of $v_Z,w_Z$ cannot be equal as
$v_Z-\mathrm i w_Z$ would have half-integral valuation.
Thus $v_2(s_Z)\le v_2(v_Z)$. Since $p_Z^{-2}$ is
integral, $s_Z$ is a power of two divided by an
odd integer. In particular $|s_Z|\le|v_Z|/3$
unless $s_Z$ is a power of two.

Let $\mathcal T_0$ consist of these latter exceptions,
with $t'_Z=0$. Cauchy's inequality gives
\[
         \sum_{\mathcal T_0}s_Z^2>
                      8(.83)^2-4/9-8/9>4 .
\]
At $Z\in\mathcal T_0$ the geometric block
of $Z$ at every odd prime is a singleton by integrality of the primitive
idempotent there, since $p_Z$ is an odd local unit
at every odd prime. Each odd local group therefore
fixes $Z$ positively by the twist-one condition.
It follows that
\[
                   L_s=S_{Z,Y_s}/p_Z\in2\Z .
\]
Indeed the quotient is fixed by odd Galois lifts.
It is also fixed by a lift of the binary element $7$, which changes
sign on both numerator and denominator, and by the
kernel on $K$. These generate the whole action.
Thus it is a rational algebraic integer. Its reduction
at two equals that of $\alpha_{Y_s}/\beta$ since
$c_Z\ne0$ places $Z$ in the vacuum block. This
reduction is zero.

By $S U_2=T_2^8 S W_2$ we have $L_1+L_2=-2$,
using the four translates of each representative.
Hence $|L_1-L_2|\ge2$. On the same positions the
absolute value of $S\Delta_2$ is at least $\sqrt8 p_Z$.
It follows that
\[
    (2-n_2)/4\ \ge\ \sum_{\mathcal T_0}8p_Z^2>1/4.
\]
Thus $n_2\le0$.

Finally $256c_{Y_s}$ equals
$\tfrac12(x_4+x_2/\sqrt8+\mathrm i x_1/2)$.
Since $64\mid x_1$, the respective valuations
$3/2,5/2$ give $v_2(x_2)=4,5$.
The Gram bound in Lemma~\ref{lem:octmultipair}
gives $x_2(Y_2)=\pm32$, and the sum of the two
entries is $2qX_8$. On the first level $h=1$
project the $x$ image away from $e_2+Ve_2$.
Cauchy's inequality gives
\[
     (X_8-x_2(Y_2)/q)^2
             \le (1/2-2X_8^2)(2+n_2)/4 .
\]
This requires $n_2\ge0$ and excludes the opposite
sign, proving \eqref{eq:octmultianglesprim}.

\subsection{The dual inequalities}
\label{sec:octmultianglesdual}

\begin{proof}[Proof of Proposition~\ref{prop:octmultiangles}]
Use the nine rows from Lemma~\ref{lem:octmultigamma}
in lexicographic order, indexed from zero.
Adjoin the positive semidefinite matrix
\[
 \begin{pmatrix}
   \operatorname{diag}(p_i)_{i\ne0}& (y_i)_{i\ne0}\\
   (y_i)_{i\ne0}^{\mathsf T}&B_{[l,h]}(u)+10^{-9}
 \end{pmatrix}
\]
on each subinterval $[l,h]$ of $[.095,1/7]$ in the
witnesses. Here $u=z_0-2^{-440}$ and $B_{[l,h]}$
is the chord of the convex function in
\eqref{eq:octpure}. This is valid by
Proposition~\ref{prop:octmultispectral}. Recover
$p,y,z$ by Fourier inversion, imposing the vacuum
bounds as zero up to the tolerance below.

Use Lemmas~\ref{lem:octmultisignpair}
and~\ref{lem:octmultiparity}. For signs in $\{2,7\}$
it suffices to take opposite orientations with the
first positive, since these tests do not use the
valuations to distinguish the orbits. For signs in
$\{1,4\}$ choose positive signs as in the statement.
For two orbits avoiding $\mathcal B_3$ only rows
$0,1,2$ are needed by Lemma~\ref{lem:octmulticross}.

Here are the tests by their last index in the \rankfile{checks/octmultiangles.py}{verifier}.
\begin{enumerate}
\item With signs $1,4$ in either order, in rows
$6,7,8$ first rule out
$\sqrt{12}\widehat p_1\ge-1/\sqrt6$ (test $4$).
Thus on the orbit with sign character $1$ we can
impose $U_1=0$ in all rows by Lemma~\ref{lem:octmultirows}.
\item Test $0$ excludes all sign assignments except
$(4,4)$ on rows $4,5$ and mixed signs on row $4$,
where the mixed cases are checked directly instead
by tests $1,2$. These use the two possible signs
of $x_2(Y_2)$ and $x_7=0$.
\item For $(4,4)$ on rows $4,5$, test $3$ gives
$-\sqrt8\,\widehat y_2>.83$. Apply
\eqref{eq:octmultianglesprim}. Tests $5$ through
$8$ exclude a nonzero entry of $U_1$ on either
orbit. Indeed it would be $\pm1$ by integrality
and the norm. By Lemma~\ref{lem:octmultigamma}
the entries of $t_1$ have absolute value one
on both orbits. If $|2Y_{12}|=1$ the rest of
$t_1$ would be on induction, contrary to
$\langle U_1,t_1\rangle=-16 Y_{12}$. Thus
$Y_{12}=0$.
\item Test $9$ excludes equal signs on $z_1$ in
both rows and test $10$ excludes opposite signs
in row $5$. We use $z_1(Y_1)=64$ without loss
in this test and the next. Indeed simultaneous
reversal amounts to reversing $y',j',k'$ on the
second level for binary mode $1$, preserving
all required moments since $Y_{12}=0$.
In row $4$, test $11$ uses in addition the two
$j'$ pairings at $b=2$ with equal values. They
would be equal if $V\Delta_2$ avoided $\mathcal B_3$,
by the same diagonal argument as for the orbits.
This finishes the reductions.
\end{enumerate}

We give the numerical conventions for exact replay.
Use \rankfile{checks/octmultiangles.txt}{\nolinkurl{checks/octmultiangles.txt}} next to
the \rankfile{checks/octmultiangles.py}{Python verifier}, with assertions enabled.
There are $56$ tests and $111$ certificates.
Numerical optimization is used only to find the
witnesses. Each certificate takes a nonnegative
linear combination of the inequalities, a linear
combination of the equations, and sums of quadratic
forms in the indicated Gram matrices evaluated on
the supplied integer vectors. The scalar
multipliers are on scale $10^{13}$, as are the
vectors before squaring. The coefficient arrays
are rounded toward zero at scale $10^{16}$,
with square roots first rounded down at that scale.
An error allowance of $10^{-10}$ per constraint or
matrix entry suffices. Indeed the roots in Fourier
inversion and the Gram entries have factors of
absolute value at most four per coefficient, the energy chord interpolates
the two rounded endpoints with weights in $[0,1]$,
and we have at most $640$ variables of absolute value
at most two. The omitted vacuum terms and the shift
of $z_0$ are smaller than $10^{-100}$. The \rankfile{checks/octmultiangles.py}{verifier}
bounds the resulting linear form above on the box
of these variables, using $[0,1]$ for the spectral
weights. It obtains a strictly negative value even
after all the error allowances.
\end{proof}
\subsection{The diagonal entry at the second valuation}
\label{sec:octmulticlose}

\begin{proposition}\label{prop:octmulticlose}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ one has $v_2(D)\le7$.
\end{proposition}
\begin{proof}
By Propositions~\ref{prop:octmultiunits},
\ref{prop:octmultianti}, \ref{prop:octmultiseven}
and~\ref{prop:octmultisix} it suffices to exclude $v_2(D)=15/2$.
Assume this value. Use Proposition~\ref{prop:octmultiangles}
and the orientation there. Write $c_Z=C_{Z,0}$ and $\zeta=\zeta_8$. All entries
$C_{Y_s,Y_t}$ belong to $\Q(\zeta)$. Indeed the local
Galois formula of Lemma~\ref{lem:localcolumns} acts
on the second position by a signed diagonal. Its
action on each of these orbits factors through $G$
since each orbit has size four and the stabilizer
image has order two, with sign prescribed by $\eta_2$.
The dyadic lifts act through the elements
$0,1,2,3$ there.

Write $X_b^{st}=\sqrt{d_2}\langle e_b^s,C e_b^t\rangle/
\omega_d$, where $d$ is the conductor of $b$ and the
factor at $b=4$ is one. These numbers are rational
by the same formula. In fact the four translates give
\begin{equation}\label{eq:octmulticlose}
  256 C_{Y_s,Y_t}=64 X_4^{st}+32\mathrm i X_1^{st}
               +16\sqrt2(X_2^{st}+\mathrm i X_7^{st}).
\end{equation}
In particular
\[
 X_2^{22}=\Tr_{\Q(\zeta)/\Q}(\sqrt8 C_{Y_2,Y_2})
                      \in\tfrac14\Z .
\]
Here $v_2(C_{Y_2,Y_2})\ge v_2(c_{Y_2})=-11/2$
by Lemma~\ref{lem:localadjoint}, so $16\sqrt8 C_{Y_2,Y_2}$
is integral at two and its trace is divisible by four.
Integrality away from two follows from
Theorem~\ref{thm:localintegral}.

The compression of $\sqrt8 C$ on this diagonal type
and dyadic twist one is a self-adjoint contraction
on the $+1$ eigenspace of $V$ and vanishes on the
$-1$ eigenspace, as in Section~\ref{sec:octmultianglesgram}.
The projections of $e_2,\Delta_2$ onto the
first space are orthogonal
of squared norm $1/2$ by $n_2=0$. The matrix of the form
on these two vectors is
\[
              \begin{pmatrix}-1/8&3/8\\3/8&t\end{pmatrix},
\]
using $X_8$ and $(x_2(Y_1)-x_2(Y_2))/(2q)$.
Here the off-diagonal entry follows from
$\langle e_2^s,\sqrt8 C e_2\rangle=x_2(Y_s)/(q\sqrt2)$.
Its norm is at most $1/2$, giving $-1/8\le t\le11/40$.
Since $e_2^2=(Ve_2-\Delta_2)/\sqrt2$,
\[
                 -1/2\le X_2^{22}=(-7/8+t)/2\le-3/10.
\]
Consequently $X_2^{22}=-1/2$, $t=-1/8$ and
$X_2^{12}=0$. At binary index seven we also have
$X_7^{12}+X_7^{22}=0$, by $x_7(Y_2)=0$ and the
same positive projection.

Consider the function $f(Z)=C_{Z,Y_2}/c_Z$ on the
vacuum block at two, extended by zero. Both $f$ and
$|f|^2$ belong to the local character order by
Lemmas~\ref{lem:localrotation} and~\ref{lem:localadjoint}.
Hence for either $F=f,|f|^2$ we have
\[
       8F(0)+\sum_{g\in H} F(A_g)
                      +\sum_{s=1}^2(1+\tau)F(Y_s)
                          \equiv0\pmod {16}
\]
by the vacuum entry of $N\operatorname{diag}(F)N$.
Indeed $N=4V$ has vacuum column $4e_0$ minus
$\sum_{g\in H}\eta_2(g)e_{A_g}$ on induction,
with $H=\ker\eta_5$. The off-induction part is
$a$ of Section~\ref{sec:octmultipair}.
Here $\tau=2$ acts on $\zeta$ by negation and the
two entries of each orbit on $A$ give a conjugate
pair, with signs cancelling in the quotient.
The induction values of $f$ have valuation two,
since the numerator and denominator there have
valuations $-11/2,-15/2$ by signed translation. Thus their squares of absolute
values vanish modulo sixteen. The induction terms
for $f$ vanish modulo eight in sum by pairing $g,g+2$
in $H$.

Put $R=\Z_2[\zeta]$ and $f_s=f(Y_s)$. We have
$f_1\in2(1-\zeta)R$. Indeed $C_{Y_2,Y_1}/c_{Y_2}$
reduces to zero in the residue field, since its
vacuum value $c_{Y_1}/c_0$ has positive valuation.
Now use symmetry and $v_2(c_{Y_2}/c_{Y_1})=1$.
For $z=a+b\zeta+c\mathrm i+d\zeta^3\in R$,
\[
        (1+\tau)|z|^2=2(a^2+b^2+c^2+d^2)
                   \equiv0\pmod{16}
         \quad\Longleftrightarrow\quad z\in2(1-\zeta)R .
\]
Indeed the sum of squares being zero modulo eight
forces all four coefficients to be even, by considering
the number of odd squares. After division by four the
condition is that $(a+b+c+d)/2$ be even, precisely the
vanishing of $z/2$ in the residue field. The congruence for $|f|^2$
therefore gives $f_2\in2(1-\zeta)R$ as well.
On this lattice record the pair $(a,c)$ modulo four.
Multiplication by $1+x\sqrt2$ for $x\in\Z_2$ preserves
the pair up to interchange, since it adds
$x(b-d,b+d)$ and $b\pm d\equiv a+c\bmod4$.
The congruence for $f$ says that the two recorded
pairs sum to zero.

Finally
\[
 256 c_{Y_1}=2\sqrt2(1+x\sqrt2),\qquad
 256 c_{Y_2}=-4\sqrt2(1+y\sqrt2)
                        \quad(x,y\in\Z_2)
\]
by $x_1=x_7=0$, the values of $x_2$, and the two
valuations. With $r=X_7^{22}$, formula
\eqref{eq:octmulticlose} gives the pairs of
$(1+x\sqrt2)f_1,(1+y\sqrt2)f_2$ as
\[
                          (0,-8r),\qquad(2,-4r).
\]
The second pair is even, so the first is zero modulo
four. The second is nonzero modulo four and no
interchanges can make their sum zero.
\end{proof}
\section{A sign test at precision thirty-two}
\label{sec:octmultigrid}

\begin{lemma}\label{lem:octmultigrid}
At $e=5$ in Proposition~\ref{prop:octmultiunits},
the seven second indicators have the same sign and
$z_0>.0944+2^{-440}$.
\end{lemma}

\begin{proof}
Retain $X,Y,r,v$ of Section~\ref{sec:octmultibase}.
Only four coordinates are needed. Write
$(x,y,r',v')=16(X_8,Y_8,r,v)$.
Since $q=2^5$, the evenness proved there makes
all four coordinates integral. They satisfy
\[
 -8\le r'<16,\qquad \max(2r',-4r')-16\le v'\le16,
 \qquad |x|+|y|\le16 .
\]
The C++17 verifier \rankfile{checks/octmultigrid.cc}{\nolinkurl{checks/octmultigrid.cc}}
reads \rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}.
Compile with assertions enabled.
Take the nineteen linear tests of Section~\ref{sec:octmultinext},
using the same lists and rounding.
At all even conductors other than eight the two signed
minima for each mass coincide. Thus the other $X,Y$
can be set to zero when minimizing. Use the endpoints for
$a_8$ in $[|X_8|,1-|Y_8|]$ with $b_8=1-a_8$, and for
$t$ in $[\max(r,-2r,v),(1+v)/2]$.
Of $222360$ tuples, $26641$ pass.
For each, round the best lower bound for $z_0$ down to
a multiple of $10^{-4}$ and subtract $10^{-4}$.
The least resulting value of $l$ is $.0944$.

With the same minimization, bound $p_i,\pm y_i$ below
for $i\ne0$ as in Section~\ref{sec:octmultinext}.
The induced upper bound for $E_*$ contradicts
\eqref{eq:octmixed} except on $56$ tuples. On these take
$2x',2y',2h$ independently in $\{0,\ldots,9\}$ for the
weights of $p_0,y_0,z_0$. The resulting intervals are inconsistent or give
an upper bound less than
$2+5l+\sqrt{24l(1-l)}-10^{-8}$.
\end{proof}
\subsection{A factor of two in the center moments}
\label{sec:octmultipositive}

\begin{proposition}\label{prop:octmultipositive}
In the multiquadratic field all seven nonunit simples
have second indicator $+1$.
\end{proposition}

\begin{proof}
At $v_2(D)=6$ the mixed signs were excluded in the
first estimates of Section~\ref{sec:octmultifivecase}.
At $13/2,7$ use Lemma~\ref{lem:octmultigrid}.
Suppose then that the seven signs are negative.
Write $\beta=4qp=\rho^j z'$ and $T=\Tr/4$.
For an induction label $A_g$, Corollary~\ref{cor:rotationforget}
gives $g(\beta)/\beta\in1+2A_2$. Hence
\begin{equation}\label{eq:octmultipositive}
      T\big(\beta(g(a)-a)\big)\equiv0\pmod{2q}
                \qquad(a\in A_2,\ g\in G).
\end{equation}
Indeed move $g$ across the trace and use
$T(\beta A_2)\subset q\Z_2$.

Generate the orders as in Section~\ref{sec:octmultisix},
using the spans at $q=16,32$. Test the linear system
\eqref{eq:octmultipositive} together with $T(\beta)\equiv q$
modulo $2q$, $T(\beta A_2)\subset q\Z_2$ and residue
one for $z'$. Next require a nonempty projective list
for $z'$ at sixteen, with all odd scalar multiples,
as in Section~\ref{sec:octmultifour}. Finally impose
\eqref{eq:octmultipositive} on its linear system
for $\mathcal Y,z'$ including the trace and second
indicator conditions, requiring the projection to belong
to this list. No conditions depending on the masses
are needed. The successive upper bounds are
\[
\begin{array}{c|r|r|r|r}
 (q,j)&\text{orders}&\text{linear}&\text{nonempty list}
                                &\text{simultaneous}\\\hline
 (16,0)&5037&603&485&53\\
 (32,0)&6484&428&218&1\\
 (32,2)&7418&773&566&0 .
\end{array}
\]

\smallskip
\noindent\emph{The vacuum entries at $q=16$.}
For $a\in A_2$, the column $Sw(a)$ is integral at two,
with entry $\Tr(p_Y a)$ at $Y$. On self-dual labels
it is congruent modulo two to $\Tr(pa)I$, where $I$
is the induction sum. Indeed the entry is the based
pairing with $F(Y)$, so this follows from
Corollary~\ref{cor:rotationforget}. The same holds
on every translated order by the signed permutation
on the rows, since signs disappear modulo two and
$\Tr(p g(a))\equiv\Tr(pa)$ by \eqref{eq:octmultipositive}.

Removing the odd Weyl matrix preserves this congruence.
Its inverse is integral at two, fixes $I$ and commutes
with duality. Thus a pair of distinct dual labels with
equal coefficients makes an even contribution in each
self-dual row. In particular the vacuum entry of $Cw(a)$
is $\Tr(pa)$ modulo two. Taking the two traces of
Section~\ref{sec:octmultibase}, and using
$\Tr_{F/\Q_2}(\phi)=1$, gives
\[
      T((\gamma-\beta)a)\equiv T(\gamma'a)
                 \equiv0\pmod{2q}
          \qquad(a\in g(A_2),\ g\in G).
\]

On these $53$ orders repeat the calculation of
Proposition~\ref{prop:octmultifivecase}. There are
$135$ assignments. Including \eqref{eq:octmultipositive}
in the linear test with the masses assigned removes ten,
and the condition on $\gamma'$ removes another ten.
Including the condition on $\gamma-\beta$ in the same
system removes $91$ more. Each of the remaining $24$
has just one active mode among $8,40,24,120$, contradicting
Lemma~\ref{lem:octmultifiveplusone}.

\smallskip
\noindent\emph{The center moments at $q=32$.}
On the single remaining order take the moments
$F_{a,f}$ of \eqref{eq:octsixmom} modulo $(4q)^2=2^{14}$.
We claim that the induction vector $F_0(\beta)$ must
belong to \emph{twice} the span of the allowed off-induction
vectors in Section~\ref{sec:octmultisix}.
Indeed Galois permutation commutes with duality.
For labels not fixed by duality, each absolute dimension
occurs with even multiplicity, since the two members of
a dual pair give the same entry $\alpha_Y$. Thus every
orbit of entries up to sign contributes with even multiplicity.
For a self-dual label off induction,
Corollary~\ref{cor:rotationforget} gives
$F(Y)\in2A$ under the dimension identification. This
also holds for every Galois translate. Consequently
$\alpha_Y/2\in L$ in the notation of
Section~\ref{sec:octmultisix}. This halved entry still
has trace zero and invariant ideal. It passes the same
projective tests with its own valuation, and the same
residue selection applies because its ratios of conjugates
are unchanged. Its contribution before halving is four
times that after halving, proving the claim.

Use the constant and the first $108$ nonconstant words
of Section~\ref{sec:octmultisix}. In the order calculation
of $L$ use $2W$ with modulus $64$, equivalently $W$ with
modulus $32$. On induction it suffices to require residue
one and the projective tests on this lattice. This gives
$64$ projective choices modulo sixteen. Form the two
spans separately at precision $2^{16}$ by the same finite
differences as there. To the differences on induction
adjoin twice each row of a basis of the off-induction
span and $2^{14}$ times the coordinate rows. The chosen
induction vector is outside this enlarged span, a contradiction.
The calculation is in \rankfile{checks/octmultipositive.cc}{\nolinkurl{checks/octmultipositive.cc}}.
\end{proof}
\section{A uniform bound at dyadic valuation thirteen halves}
\label{sec:octmultihigh}

\begin{proposition}\label{prop:octmultihigh}
If $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=13/2$,
the order of $T_2$ divides sixteen.
\end{proposition}

We use $q=32$, $j=2$. Write $2^a$ for the order of $T_2$
and suppose $a\ge5$. Our argument uses only two cases,
$a=5$ and $a\ge6$. The distinction is that at $a=5$
we know the two rotations following the eighth, whereas
at $a\ge6$ we use the last nontrivial rotation without
having to determine the intervening ones.

\subsection{The order and the last rotation}

Use the enumeration by enlargement of
Section~\ref{sec:octmultifour}, lifting the projective
classes once from sixteen to thirty-two. Start with the
resulting $7418$ orders. On the sum $W$ of the translates
of each order use the projective list for
$\beta=\rho^2 z'$ at sixteen in Section~\ref{sec:octmultisix}.
Retain all odd scalar multiples of the permitted residues.
Use the simultaneous linear equations for $\mathcal Y,z'$
and the two odd Weyl entries of
Section~\ref{sec:octmultifour}, initially without any
equations depending on the masses. This leaves $5404$ orders.

Let $m_i$ be the masses at the highest level, in binary
order as in Section~\ref{sec:octmultitop}. Again $m_0=0$
and the masses do not all vanish. We first justify
\eqref{eq:octmultitopdiv} here, since we have made no
assumption of Galois stability on $A_2$. The two
translations used in that proof are the Frobenius
$\theta$ of binary index five in $Q(x)=\theta(x^2)$ and
the translation of index one for the diagonal at $-1$.
Both act on induction by odd diagonals, using the factors
at three and five for the former and at three for the
latter. Such diagonals commute with the local operators
at two. Their signed permutations preserve the integral
columns and their divisibility. In particular, for
$b^2\in4A_2$ the inclusion needed in that proof is
\[
               Q^s b\in 2^{2^s}\theta^s(A_2),\qquad s\ge1,
\]
and suffices by the same argument. This proves the
claimed divisibility on the original order.

Test the two families of rows there on a basis and the
$256$ residues modulo $2A_2$. At each order the span
modulo $512$ contains $128$ times the seven coordinate
rows. Thus $n_i=16m_i$ are integers, with the same
congruences modulo $128$. Apply the diagonal test of
Section~\ref{sec:octmultitop} to the subring modulo
sixteen generated just by the $g(\beta)/\beta$.
Indeed every generator is a dimension of an induction
label and these dimensions generate a subring of the
image of the center. It suffices that one permitted
projective choice passes.

\subsection{Accounting for unavailable mass}

At even conductors write $L_d=1-a_d-b_d$. Put $u=2t-v$,
$b_5=u-N_5$, $L_5=1-u$ and $H_5=L_5-b_5$, using the
fourth rotation notation of Section~\ref{sec:octmultifour}.
Define the remaining masses
\[
 h_d=
 \begin{cases}
 L_d-c_d&2\mid d,\\
 H_5-c_5&d=5 .
 \end{cases}
\]
Here $c_d$ is the mass in the next band, as in that
section. In particular the $h_d$ measure the mass above
order sixteen at $5,12,60$ and above order thirty-two
at $8,40,24,120$. For this paragraph let $m(d)$ denote
the highest mass with conductor $d$. The constraints are
\[
\begin{array}{c|cc}
 &d=5,12,60&8\mid d\\ \hline
 a=5&h_d=m(d)&L_d=c_d=m(d),\quad h_d=0\\
 a\ge6&h_d\ge m(d)&h_d\ge m(d).
\end{array}
\]
In particular $L_d\ge m(d)$ in all cases.
All $L_d$ are unavailable to the three initial
rotations in the real bounds. Thus the argument with
$2p+y$ at zero gives
\[
        \sum_d L_d\left\lfloor1000/\sqrt d\right\rfloor
              \le173.
\]
Use this also on the lower bounds $m(d)$.

Use the $68$ coordinates, Gram products and vacuum
equations through the eighth rotation of
Section~\ref{sec:octmultifour}. In the additional case
$a=5$, the three free coordinates at eight for
$d=12,60$ are zero except possibly at index zero,
and at five except possibly at index two. Indeed the
remaining phases of order thirty-two multiply the
coefficients by $\mathrm i^k$ for odd $k$, shifting the
frequency by two modulo four, with a sign on crossing
four. For $8\mid d$ the two free coordinates vanish
since $h_d=0$.

Still at $a=5$, impose the vacuum equations
\eqref{eq:80par} also at sixteen and thirty-two. The
compressions to induction are diagonal in the character
basis. At sixteen the eigenvalues are
$\delta(1-2m(d))$ and at thirty-two they are $\delta$,
where $\delta=\lambda(-1)$ on the mode in question.
This follows from the definition of the last projection
and $C^2=D_2(-1)$. Odd powers of the twist give the same
answer at either level, so the coefficient calculation
of Section~\ref{sec:octmultinext} applies. Explicitly,
at sixteen put $w_d=1-2m(d)$. The nonzero positions
allowed for the coefficient tuple are
\[
\begin{array}{c|l}
 d&\text{positions and values}\\ \hline
 5& K_0=w_5\\
 12,60& K_4=2w_d\\
 8\mid d& K_2=2w_d,\quad K_6=-2\delta w_d .
\end{array}
\]
At thirty-two double the indices and use $w_d=1$.
The constant mode stays at index zero with value one.
At both levels impose the equations on all translates
of the order basis. In fact conjugation by the dyadic
diagonal changes the lower parameter by a multiple
of thirty-two. The previous levels use the translation
argument of Section~\ref{sec:octmultinext}.

\subsection{Real bounds and the finite calculation}

Use the positive signs of Proposition~\ref{prop:octmultipositive}
and $z_0>.0944$ from Lemma~\ref{lem:octmultigrid}.
Apply the linear and pure bounds of
Section~\ref{sec:octmultitop} on the intervals with endpoints
\[
 .0944,\ .10,\ .105,\ .11,\ .115,\ .12,\ .125,\
                   .13,\ .135,\ .14,\ 1/7.
\]
Use the nineteen initial linear forms from
\rankfile{checks/octmultinext.cc}{\nolinkurl{checks/octmultinext.cc}} and its pure tests.
Add the pure tests from \rankfile{checks/octmultitop.txt}{\nolinkurl{checks/octmultitop.txt}},
rounding the last seven parameters to scale $10^4$
by adding $50$ to their integer numerators and dividing
by $100$ towards zero. The further rows in
\rankfile{checks/octmultihigh.txt}{\nolinkurl{checks/octmultihigh.txt}} give $x,y,t'$ on
scale $10^6$ and the seven parameters on scale $10^4$.
These are individual rational tangents. For each test use
the mode minima of Section~\ref{sec:octmultibase} rounded
down at scale $10^8$, with $t-v$ on the last list at
five as in Section~\ref{sec:octmultinext}. Round the
endpoint bounds up, allowing three further units at this
scale. This absorbs the vacuum terms and the endpoint
shifts of Section~\ref{sec:octmultitop}, since the
rescaled parameters are bounded by $150$.

We give the projection steps to reproduce the calculation.
First use the available masses $1-m(d)$ freely on the
separate lists. Enumerate $(r,v,X_8,Y_8)$ on scale
sixteen as in Lemma~\ref{lem:octmultigrid}, subject
to the projected congruences. Write $M_d=1-m(d)$.
At eight take the better endpoint for a lower bound on
each form in
\[
       |X_8|\le a_8\le M_8-|Y_8|,\qquad b_8=M_8-a_8 .
\]
At five use $t=(M_5+v)/2$, requiring
$\max(r,-2r,v)\le t$. Enlarging to these masses
can only decrease the lower bound. At eight we can
pad either pair with opposite signs, and at five
the three nonnegative weights
$(t+2r)/3,2(t-r)/3,t-v$ all increase with $t$ and
each list has nonpositive minimum. Repeat with $L_d$
in place of $m(d)$ once known. At the other even modes
minimize over the two masses until $b_d$ is fixed.
At each step discard a choice if every interval is
excluded by a bound at both endpoints.

All congruences in the $68$ variables have the same
target $256\Z_2$ as in Section~\ref{sec:octmultifour}.
At each order their span modulo $2^{24}$ already
contains $2^{23}$ times every coordinate before using
the extra equations at sixteen and thirty-two. By the
same lifting argument, denominators divide $2^{15}$.
Use scale $2^{16}$ and triangular elimination modulo
$2^{24}$. In the vacuum equations one can evaluate
the trace coefficients modulo $2048$ through eight,
and modulo $8192$ for the last two levels. Indeed
$32K_l$ is integral, and the multiplier in the
cleared equations at $2^s$ includes $32/2^s$.
Use $L_d$ in place of $a_d$ and $L_5$ in place
of $t$, with $2t=1-L_5+v$. For division by two
the \rankfile{checks/octmultihigh.cc}{verifier} checks evenness of the coefficient.
Use also $H_5$ and the seven $h_d$ in place of
$N_5$ and the seven $c_d$.

After fixing the $L_d$ and the six $b_d$ at the even
conductors, test that the possible modes of $y$ span
the character group. Apply the vanishing and linear
tests of Section~\ref{sec:octmultifour} that depend
only on the masses and $r,v$. Restore $H_5,h_d$,
the higher coefficients and the remaining signed
coordinates with the bounds of that section.
The two columns count successive choices, including
the underlying order, with the final line counting
orders admitting a complete lift.
\[
\begin{array}{l|rr}
 &a=5&a\ge6\\ \hline
 n\text{ after the congruences and weight bound}&946366&946366\\
 \text{first real bounds}&126246&126246\\
 \text{diagonal test}&10625&10625\\
 (r,v,X_8,Y_8)&2647129&2662473\\
 \text{real bounds with these coordinates}&7200&7214\\
 L_d&997&31016\\
 b_d\text{ at even conductors}&2875&383443\\
 H_5,\ h_d&207&204515\\
 \text{complete lifts}&2016&2976\\
 \text{orders}&2&20
\end{array}
\]

Finally apply the stable tests of Section~\ref{sec:octmultifour}.
Besides $C,R_2,R_4,R_8$ include $R_{2^{a-1}}$,
whose compression is
\[
 D_2(-1)\left(1-\frac14\sum_d m(d) W_d W_d^\top\right).
\]
This is known for either column by
Lemma~\ref{lem:octlastdiag}. Test the adjacent congruence
with $R_8$ only when $a=5$. In that case the last
rotation excludes $864$ lifts by integrality and $1152$
by the adjacent congruence. For $a\ge6$ the last
rotation excludes $1896$ lifts and $R_8$ excludes
another $1040$, both by integrality. For the remaining
forty, close the functionals under the eight ratios,
extend by the products with the adjoint entries and
close again as in Section~\ref{sec:octmultifour}.
The test on $p_Z/c_Z$ is incompatible with the linear
equations for every one of the forty lifts.

The verification uses \rankfile{checks/octmultihigh.cc}{\nolinkurl{checks/octmultihigh.cc}}
in C++17 with assertions enabled. The driver
\rankfile{checks/octmultihigh.py}{\nolinkurl{checks/octmultihigh.py}} checks both counts
from the initial enumeration. This proves
Proposition~\ref{prop:octmultihigh}.%

\section{The seven second indicators at conductor 60}
\label{sec:oct60energy}

\begin{proposition}\label{prop:oct60energy}
At conductor $60$ the seven nonunit second indicators
are equal, and $z_0>.092$. The possible tuples lie
among $6536$ candidates on $46$ orders. The mass through $E_2$ is one
on both even modes.
\end{proposition}

\begin{proof}
Group the tuples of Proposition~\ref{prop:oct60span}
by the twelve parameters of
Section~\ref{sec:oct60quint}, taking scale $32$.
We use the estimates of that section, with the mode
of conductor five fixed at three as in
Section~\ref{sec:oct60gain}. The counts are
\[
\begin{array}{l|rr}
 & \text{groups} & \text{tuples}\\ \hline
 \text{initial}&475&10754\\
 \text{excluded directly}&40&682\\
 \text{excluded using the signs}&189&3536\\
 \text{remaining}&246&6536
\end{array}
\]
The files are \rankfile{checks/oct60energy.cc}{\nolinkurl{checks/oct60energy.cc}},
\rankfile{checks/oct60energy.py}{\nolinkurl{checks/oct60energy.py}} and
\rankfile{checks/oct60energy.txt}{\nolinkurl{checks/oct60energy.txt}}.

The last number of each parameter line selects one
of two tests. At zero the next line gives multipliers
$x,y,h$ yielding a strictly positive lower bound for
zero in \eqref{eq:octdual}.
At one use $l$ and the three multipliers giving
$z_0>l+2^{-440}$, then the two lists of endpoints,
the fourteen tests and the secant test as before.
Here $l>.092$ and the upper bound for $E_*$ is
less than $5/2$ in every case. Mixed signs require
$E_*>37/10$ by \eqref{eq:octmixed}. Use the same
interval test for equal signs as in
Section~\ref{sec:oct60quint}, writing the tangent
parameters and the three multipliers on one line.
Of the $189$ exclusions, three use two intervals
and all the others use one.

The final pairs $(t,v)$ at fifteen and five are
among $(1,1),(1/2,0),(0,-1)$. Therefore $2t-v=1$,
which proves the last assertion.
\end{proof}
\subsection{The sign of the seven indicators}
\label{sec:oct60positive}

\begin{proposition}\label{prop:oct60positive}
At conductor $60$ all seven nonunit simples have
second indicator $+1$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:oct60energy} it suffices
to exclude seven negative signs. Suppose they occur.
By Corollary~\ref{cor:rotationforget}, $F(A_g)$ is the
unit modulo two. In the notation of Section~\ref{sec:oct60wide},
taking dimensions gives
\[
                 g(q)/q-1\in2A_2\qquad(g\in G).
\]
Take the $75$ orders numbered in
Section~\ref{sec:oct60fixed}. On the projective list
of $q$ modulo sixteen from Section~\ref{sec:oct60wide}
require this membership modulo $16\mathcal O$ for
all $g$. The following table groups the orders
admitting at least one residue. It gives the list
sizes before and after the test, per order.
\[
\begin{array}{l|rr}
  \text{order indices}&\text{before}&\text{after}\\\hline
  39,45,47,51,53,63,70,74&256&64\\
  50,59&512&256
\end{array}
\]
In each of these ten orders the test of
Section~\ref{sec:oct60fixed} without
\eqref{eq:oct60fixed} gives
\[
              (1+\theta)\alpha_Z\in4\mathcal O
   \quad (Z\in\mathcal B,\ T_3(Z)\ne1),
\]
where $\mathcal B$ is the geometric vacuum block at
three, as in Lemma~\ref{lem:oct60gain}. Indeed at
indices $39,51,53$ there are no exceptional codes, and
at all the others the only possible exceptions have
$k=2$ and code $504$ or $505$, already excluded by
the four primes there. The computation is in
\rankfile{checks/oct60positive.cc}{\nolinkurl{checks/oct60positive.cc}}.

For self-dual $Z$ the same argument applies to
$\alpha_Z/2$. In fact $Z$ is off induction and
$F(Z)$ is even by Corollary~\ref{cor:rotationforget}.
The Galois translates of $Z$ are again self-dual and off
induction, so $g(\alpha_Z)/(2q)\in A_2$ for every $g$.
This gives the absolute trace conditions for the
halved entry. Its relative trace is still zero, its
ideal is Galois invariant, and division by two
preserves the signature, the valuation at three and
the nonsquare condition there. The same division
does not change any ratio of conjugates in the
four-prime argument. Thus $(1+\theta)\alpha_Z$
is divisible by eight for self-dual $Z$.

Now use the telescoping identity of
Lemma~\ref{lem:oct60gain} at the vacuum. Each
$M(T_3^b-1)$ commutes with duality, and
$\alpha_Z=\alpha_{Z^\vee}$. The terms for a
pair of distinct duals therefore add to a multiple of
eight as well. This contradicts
$(1+\theta)(\rho q-q)\notin8\mathcal O$ from that lemma
and the first test in the proof of
Proposition~\ref{prop:oct60gain}.
\end{proof}
\section{The exact dyadic level at conductor 60}
\label{sec:oct60top}

\begin{theorem}\label{thm:oct60top}
At conductor $60$ the order of $T_2$ is eight.
At most $2880$ tuples of Section~\ref{sec:oct60wide} can occur.
\end{theorem}

\begin{proof}
Write $P$ for the projection of Lemma~\ref{lem:octlastdiag}.
We first note a consequence of the \emph{off-diagonal}
entries in that lemma. Let $m$ be the sum of the
masses on the highest level, counting both members
of a conjugate pair. If $h$ has the same sign $e$
on all contributing characters, then for every
dimension $d$ of a simple of the center,
\begin{equation}\label{eq:oct60top}
                      m(d-h(d))\in4\mathcal O .
\end{equation}
Indeed $P e_{A_h}=eP e_0$. Thus $M_{1,h}=eM_{1,1}$
in the proof of the lemma. Comparing the two
congruences and using $r(h)=em/8$ gives
\eqref{eq:oct60top}.

In class $1791$ put $q=32p$, $\theta=\sigma^2$ and
$d=\sigma(q)/q$, the dimension of $A_\sigma$.
For every order in Proposition~\ref{prop:oct60energy}
the projective residues of $q$ used in
Section~\ref{sec:oct60wide} satisfy
\[
              \sigma(q)\theta(q)-q\sigma^3(q)
                               \equiv4\pmod{8\mathcal O}.
\]
An odd change of scale does not affect this identity.
Since $q$ is a unit at two, $v_2(d-\theta(d))=2$.
Consequently, if the highest modes have a common
sign at $\theta$, their total mass must be integral.

Suppose now that $T_2$ has order $2^a$ with $a\ge4$.
On the three odd types $12,20,60$ write $m_i$ for
the highest mass, using the same value on each of
the two characters of type twenty. The highest
mass on the even types is zero by
Proposition~\ref{prop:oct60energy}.
For $b\in K$ put
\[
 (F_{12},F_{20},F_{60})(b)=
 (1+\sigma+\sigma^2+\sigma^3,\,
      2(1-\sigma^2),\,1-\sigma+\sigma^2-\sigma^3)(1-\tau)b .
\]
The vacuum entry of $(1-2P)w(b)$ is
\[
             b-\tfrac14\sum_{i=12,20,60}m_iF_i(b).
\]
As in \eqref{eq:octmultitopdiv}, this entry is
integral for $b\in A_2$, and even if also $b^2\in4A_2$.
Both tests hold on every translate of the input.
Indeed odd diagonals induce all the translations on
$K$, since $K=\Q(\zeta_{60})^+$ and representatives
may be chosen one modulo four. They commute with
the local rotations. In \eqref{eq:80par} take
$Q(b)=\kappa(b^2)$ as in Section~\ref{sec:oct60gram}.
When $b^2\in4A_2$, $Q^s b$ belongs to
$2^{2^s}\kappa^s A_2$ for $s\ge1$. Thus at $j=a-1$
each term on the right is divisible by $2^j$.
The translation by $\tau$ changing the right Weyl
factor to its inverse is allowed as well.

Here is the small lattice calculation, included in
\rankfile{checks/oct60top.cc}{\nolinkurl{checks/oct60top.cc}} and
\rankfile{checks/oct60top.py}{\nolinkurl{checks/oct60top.py}}. Take the coordinate
rows in the integral power basis of the triples
\[
      (2F_i(b))_i\quad(b\in A_2),\qquad
      (F_i(b))_i\quad(b\in A_2,\ b^2\in4A_2),
\]
including translates. For the first take an order
basis. For the second use the $256$ representatives
modulo $2A_2$, since the condition depends only on the
residue. Each row pairs with $(m_i)_i$ into $8\Z_2$.
Here we used $b\in2\mathcal O$ in the second test.
Their span modulo $128$ contains $64$ times each
coordinate row. This implies the same inclusion over
$\Z_2$ by lifting, so $n_i=8m_i$ is integral.

Of the $6536$ tuples, $3656$ have some mass above
order eight. For these use the rows modulo $64$ on
the nonzero triples $n$, with
$0\le n_i\le8(1-u_i-b_i)$ by Section~\ref{sec:oct60gram}.
Exactly $1970$ tuples allow at least one triple.
The counts including the choice of triple are
\[
\begin{array}{c|rrrrrr}
(n_{12},n_{20},n_{60})&(0,0,2)&(0,0,4)&(0,0,6)&
                             (0,2,0)&(2,0,0)&(2,0,2)\\\hline
\text{count}&1480&402&10&48&440&60
\end{array}
\]
In each column the active characters agree at
$\theta$ and $(n_{12}+2n_{20}+n_{60})/8$ is
nonintegral. This contradicts \eqref{eq:oct60top}.

The remaining $2880$ tuples have positive mass at
order eight. There can be no higher phases invisible
on induction, since the full vacuum column has
no zeros and the odd Weyl factors preserve every
dyadic phase.
\end{proof}
\section{A tangent after separation at five}
\label{sec:oct60separate}

\begin{proposition}\label{prop:oct60separate}
Two of the profiles in Theorem~\ref{thm:oct60top}
account for $1096$ tuples. At most $302$ of these
can occur. Thus there are at most $2086$ possible
tuples in $43$ orders.
\end{proposition}

\begin{proof}
Take the twelve parameters of Section~\ref{sec:oct60energy}
at scale $16$. Apply the paired test of
Sections~\ref{sec:oct60angle} and~\ref{sec:oct60regular}
even when its direct inequalities hold. In the last
column count a tuple if the test fails or forces
$\sqrt5\,|\widehat p_5|\le20/57$.
\[
\begin{array}{c|c|r|r}
 &\text{profile}&\text{total}&\text{separated or excluded}\\\hline
 1&(16,16,8,8,8,8,0,16,16,0,0,0)&760&618\\
 2&(8,16,16,8,16,8,0,0,16,-16,0,-16)&336&176
\end{array}
\]

To exclude this last column use \eqref{eq:octdual}
as in Proposition~\ref{prop:oct60energy}. For
$\eta_i=(-1)^{\lfloor i/2\rfloor}$ replace the
coefficients $A_i$ by $A_i+c\eta_i$ and subtract
$20|c|/(57\sqrt5)$ from the bound. This uses
$\sum_{i\ne0}\eta_i p_i=\widehat p_5-p_0$, with
the term at zero absorbed by the error.
Set $h=0$ throughout. First bound $z_0$ below by
$l+2^{-440}$ with $(l,x,y,c)$ given respectively by
\[
          (.130,2.24,0,-.18),\qquad (.125,1.44,0,-.06).
\]
Now use $A_i=-a_i^2$, $B_i=2a_i$ with the data
\[
\begin{array}{c|c|r|r|r|r}
     &10(a_1,\ldots,a_7)&10t&10x&10y&10c\\\hline
  1&(15,9,9,7,7,13,13)&43&126&29&-14\\
  2&(8,11,8,15,4,14,12)&70&124&56&-8
\end{array}
\]
The resulting lower bound for $E_*+t z_0$ exceeds
$B(u)+tu$ by more than $1/200$ at both $u=l,1/7$.
Convexity contradicts \eqref{eq:octpure}.
The two calculations are reproduced by
\rankfile{checks/oct60separate.cc}{\nolinkurl{checks/oct60separate.cc}} and
\rankfile{checks/oct60separate.py}{\nolinkurl{checks/oct60separate.py}}.
\end{proof}
\section{Restrictions at order sixteen for dyadic valuation six}
\label{sec:octmultifiveplus}

For the assignments of Proposition~\ref{prop:octmultifivecase}
we use
\rankfile{checks/octmultifiveplus.cc}{\nolinkurl{checks/octmultifiveplus.cc}} in C++17 with assertions
and the files \rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}},
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}} and
\rankfile{checks/octmultifivecase.txt}{\nolinkurl{checks/octmultifivecase.txt}}. It repeats that calculation and tests
the remaining assignments as follows. Subscripts on $W$ and
$J$ denote conductors, and we keep $\eta_m$ indexed by binary
labels. Use the rows $(x_d,z_d,u_d)$ from
Section~\ref{sec:octmultifour}, with $V=C T_2^8 C^{-1}$
and $U_d=VW_d$ at a conductor divisible by eight. On the other
even modes $U_d=C T_2^4C^{-1}W_d$ as there.

\subsection{A single active mode}

\begin{lemma}\label{lem:octmultifiveplusone}
The $628$ assignments having just one nonzero mass among
$b_8,b_{40},b_{24},b_{120}$ are impossible.
\end{lemma}
\begin{proof}
The parameters on scale eight are
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|r|r|rrrrrr|rrrr}
d&\text{count}&t& (a,b)_{12}&(a,b)_{60}&(a,b)_8&(a,b)_{40}
 &(a,b)_{24}&(a,b)_{120}&Y_8&v&X_8&r\\\hline
8&288&7&4,4&8,0&4,4&8,0&8,0&8,0&-4&6&0&-3\\
24&340&8&4,4&4,4&8,0&8,0&4,4&8,0&0&8&0&-3
\end{array}
\]}
Here $d$ is the active conductor and $Y_{24}=0$
in the second row. In particular all even modes have
$a+b=1$ and $2t-v=1$, so the dyadic level is sixteen.

For odd $k$ write $P_k$ for the projection to dyadic
twist $\zeta_{16}^k$, and put
\[
                   v_k=\omega_d\sqrt2\,P_k C W_d.
\]
The check proves integrality of these rational vectors
as in Section~\ref{sec:octmultifour}. Indeed, if one
entry is nonintegral, scale it to $1/2$ over $\Z_2$.
The stable tests and the closed linear functionals on
induction must then allow the extra ratio
\[
     \frac{2\sqrt2\,\omega_d\,\eta_m(g)}{4q c_{A_g}},
             \qquad m=2\text{ or }3
\]
up to sign. Also $8\cdot2^l\mid J_d(a^{2^l})$
for every order basis element $a$ and $0\le l\le5$
by the primitive-phase test there. No assignment
permits both conditions.

For $d=24$ each vector has squared norm one.
For $d=8$ the vectors have squared norm two when
$k=3,5\bmod8$ and vanish otherwise. By the valuation
and formal codegree comparison preceding
\eqref{eq:mnprimitive}, on their support
\[
                 p_Z=(v_k)_Z r_Z/(8\sqrt{d_{\rm sf}})
\]
for reciprocals $r_Z$ of signed odd integers, with
$d_{\rm sf}=6,2$ respectively.
Consequently
\[
     \sqrt d\,\widehat y_d=-1
         \qquad\text{or}\qquad
     \sqrt d\,\widehat y_d\ge-2/3 .
\]
At $24$ this is the calculation with $r_1,r_5$ in
Section~\ref{sec:octmultinext}. At eight the same
formula \eqref{eq:mnprimitive} and reality give
$\sqrt8\,\widehat y_8=-\sum_{Z\in P_3}(v_3)_Z^2r_Z/2$
with the sum taken on the support. Each nonzero
weight is $1/2$.

The second alternative is impossible. At eight the
bounds give
\[
  8y_0\ge1-\frac1{\sqrt{12}}-\frac2{3\sqrt8}
                        -\frac1{\sqrt5}>.028 .
\]
At $24$ use the lists for $p_0+y_0$ to get
\[
 8(p_0+y_0)\ge
  2-\frac3{2\sqrt{12}}-\frac3{2\sqrt{60}}-\frac2{3\sqrt8}
   -\frac1{\sqrt{40}}-\frac7{6\sqrt{24}}
   -\frac1{\sqrt{120}}-\frac{11}{8\sqrt5}>.035 .
\]
Adding $d_{\rm sf}J_d(\mathcal Y)=-16$ to the
linear tests excludes the second row of the table.
For the first row all $288$ assignments still have
projective candidates. Every such candidate for
$\beta$ has binary product index zero, with
\[
        J_8(\beta)\equiv0\bmod8,\qquad
        U_2(\beta)\equiv-1
                 \quad\text{at every residue field above three}.
\]
Here $U_2(\beta)=g(\beta)/\beta$ for the binary
index $g=2$. To check the latter
statement use the third-power entry at three in
Section~\ref{sec:octmultisix}. Its only nonzero
radical coordinate is that at eight.

We next show that $W_8$ is not fixed at three.
Use tag eight of Section~\ref{sec:octmultifivecase}
with $(x,y)=(3,0)$ for the lower bound on $z_0$,
giving endpoint $.12985$ after rounding. For the
pure test use
\[
\begin{gathered}
 (x,y,t')=(11.04789,5.49206,5.54638),\\
 (r_i)=(.50762,.60737,1.16896,.68094,.98021,
                                      1.17330,1.96529).
\end{gathered}
\]
The lower bound exceeds the upper bounds at both
endpoints.

On the other hand $X=(W_8-U_8)/2$ is fixed at
every odd prime. In fact $P R_2 W_8=-2X/\sqrt8$
by the Gram formulas and $Y_8=-1/2$. Thus for the
odd Weyl product $O$ the second rotation gives
\[
    -1=\sqrt8\,\widehat y_8
       =-\tfrac14\langle X,OX\rangle .
\]
Here $O$ commutes with $V$, so the projection onto
the negative eigenspace can also be taken on the
first argument. Since $\|X\|^2=4$ this gives $OX=X$.
The odd upper unipotents fix $X$, hence so do the
lower ones.

We describe the possible support of $U_8$.
On induction the compression of $V$ is
$I-W_8W_8^\top/8$, so $U_8$ is supported off
induction on $P$. At each such label $Z$ the row
of $V$ on induction is $(U_8)_Z W_8^\top/8$.
For $\lambda_k(Y)=C_{Y,A_k}/c_Y$, apply integrality
of $V\operatorname{diag}(\lambda_k)V$ at two to
$e_0-\eta_2(h)e_{A_h}$, fixed by $V$. It gives
\[
  (U_8)_Z(\lambda_k(A_0)-\lambda_k(A_h))/8
          \quad\text{integral at two}.
\]
In every assignment some difference has $v_\pi\le12$.
Thus $U_8$ has integer entries since they are rational
and integral away from two.

Use the orbit calculation of
Section~\ref{sec:octmultifour}, requiring $32\mid u_8$
and keeping the rows with $u_8\ne0$. For clarity,
the same tests apply when $t<1$ and $2t-v=1$.
At five $R_4 W_5=R_8W_5=W_5$ since the dyadic
support is through order four. Use the off-induction
totals $4(t+r)-8r^2$ and $8(1-v^2)$ for $x_5^2,z_5^2$
after division by $q^2$, by the Gram formulas. There
are $2880$ rows up to sign and translation, summed over
the assignments. Every row has $|u_8|=64$ and orbit
size two, so uses the entire squared norm of $U_8$.
Every $x$ row has just one nonzero mode, at
$12,60$ or $5$.

Write $Z,Z'$ for these two positions. In the
vacuum diagonal of $V\operatorname{diag}(f)V$ we
must have, by Lemma~\ref{lem:localrotation},
\[
 \sum_g f(A_g)+4(f(Z)+f(Z'))\equiv16 f(A_0)\pmod{64}
\]
for any integral local character on the block.
Applying this to $\lambda_k$ removes $576$ rows and
leaves only the mode five for $x$. Apply it also to
\[
 f(Y)= B_{Y,A_k}\overline{B_{Y,A_l}}/|c_Y|^2,
\]
which is allowed by Lemma~\ref{lem:localadjoint}.
The twist factors cancel, and the necessary entries
are given by the $z$ row. This removes another
$1728$ rows. The $576$ remaining have
$|x_5|=4$, hence $v_2(64c_Z)=1$.

Let $\alpha=64p_Z$, with $Z$ chosen in the orbit
and the overall sign chosen so $U_8$ has coordinate
$2$ there in this orientation. The signed action
fixes each label up to sign on
$\ker(\eta_2\eta_4)$, with sign $\eta_2$. Indeed
the two $u,x$ characters distinguish the two rows
up to sign and both occurrences are unique.
Consequently $\alpha$ belongs to the rational span
of $\sqrt2,\sqrt5$. By Lemma~\ref{lem:localentry}
it has $v_2(\alpha)=1$. Moreover,
\[
                     J_8(\alpha)=2J_8(\beta)
\]
by taking the vacuum entry in $S U_8=T_2^8 S W_8$
and summing the two signed conjugates.

The quotient of $\alpha$ by its conjugate changing
the sign of $\sqrt2$ is a unit of norm one in
$\Q(\sqrt{10})$, by the invariant ideal property.
It is thus $\pm E_6^{2n}$ with $E_6=3+\sqrt{10}$
by Section~\ref{sec:octmultiunittrace}.
Multiplying by $E_6^{-n}$ leaves only one of the
two radicals. The valuation at two forces this to
be $\sqrt5$. Thus
\[
                    \alpha=b\sqrt5\,E_6^n,\quad
                    b\in\Q,\quad v_2(b)=1.
\]
An odd $n$ would give $v_2(J_8(\alpha))=3$,
since the $\sqrt{10}$ coefficient in $E_6^n$
is then odd. But $16\mid J_8(\alpha)$. Hence
$n$ is even and the normalized character of $A_2$
at $Z$ is one in the residue field at three,
as $E_6$ reduces to $\sqrt{10}$. The same holds
at $Z'$. On the induction labels it is $-1$ by
the earlier projective calculation.

Therefore the two supports of $W_8$ and $U_8$
are in disjoint geometric blocks at three.
The equality $S_3 X=X$ then gives $S_3 W_8=W_8$,
contrary to the energy bound above.
\end{proof}

Thus at most $47730$ assignments can occur at valuation six.%

\section{Two active modes at dyadic valuation six}
\label{sec:octmultifivepair}

\begin{proposition}\label{prop:octmultifivepair}
Of the assignments of Proposition~\ref{prop:octmultifivecase},
at most $14092$ can occur, on $194$ orders.
\end{proposition}

Take $q=16$, $j=0$. Among the $47730$ assignments
allowed by Lemma~\ref{lem:octmultifiveplusone},
consider the $46858$ with $2t-v=1$, $a_d+b_d=1$ at every even conductor,
and exactly two nonzero masses $b_d$ at conductors
divisible by eight, both $1/2$. We denote these two
modes by $i,j$ in the order of
Section~\ref{sec:octmultibase}. In this section write
$\eta_i,\eta_j$ for the corresponding characters and
use $k$ for an arbitrary mode. Write $m_k$ for its
binary label. As in Section~\ref{sec:octmultifour},
$V=C T_2^8 C^{-1}$ is an involution, $C=S_2$, and
$U_i=VW_i$, $U_j=VW_j$ are supported at dyadic twist one
off induction. They also have odd twist one since $V$
commutes with the odd group.

The verifiers are
\rankfile{checks/octmultifivepairbound.py}{\nolinkurl{checks/octmultifivepairbound.py}} using Python
with the standard library, and
\rankfile{checks/octmultifivepair.cc}{\nolinkurl{checks/octmultifivepair.cc}} using C++17,
with assertions enabled. The first verifies the inequalities
in \rankfile{checks/octmultifivepair.txt}{\nolinkurl{checks/octmultifivepair.txt}}, and the second
reads their \rankfile{checks/octmultifivepair.txt}{headers} and uses the preceding verifications.

\subsection{An order containing the central dimensions}

Keep $W,A',\beta$ of Section~\ref{sec:octmultisix}.
The lattice $L$ there is $\beta A'$, and is computed
using $T(bW)\subset16\Z_2$ with $T=\Tr/4$.
To recover $A'$ divide $L$ by any of its members of
residue one. Indeed the quotient of that member by
$\beta$ is a unit of the order $A'$. All dimensions
$d_Z$ of simple labels of the center are in $A'$.

Use the stable tests of Section~\ref{sec:octmultifour}
on the eight entries
\[
                         f(A_g)=g(d).
\]
These tests must hold for each $d=d_Z$, since then $f$
is the central character column of $Z$ on induction.
For powers $m=1,2,4,8,16$ let $\ell_m(d)$ denote any of
the output entries on the stable test vectors, using also
the common vectors for $m$ and $2m$ and all translates.
Here $m=1$ uses $C$. Intersect $A'$ with all conditions
$\ell_m(d)\in\mathcal O$. This gives an order $G_0$,
as checked by multiplication. By
Lemma~\ref{lem:localadjacent} impose also, for the
common vectors,
\[
               \ell_{2m}(d)^2-\ell_m(d^2)\in2\mathcal O .
\]
These conditions are linear modulo two on $G_0$,
since $\ell_m$ is integral on all products there.
Add $16\mathcal O$ to the resulting lattice and call it
$R$. The check verifies again that it is an order.
Thus $d_Z\in R$ for every $Z$. In the calculation use
the functionals multiplied by $32q=512$ as before,
with the embedding into $\mathcal O$ of
\eqref{eq:mbvac}. Their values on the integral basis
are divisible by $32$, as checked, so the first
intersection uses only modulus $16$. Use modulus $1024$
for the scaled test of the difference of the two entries.

Set $\Lambda=\beta R$. We give a direct way of computing
it. Put $c_g=C_{0,A_g}$ and define $a,b$ by
\[
        a+\phi b=64c_0,\qquad
        a+\tau(\phi)b=\tau(64c_4),\qquad \tau=4\in G.
\]
Then $a,b\in\Lambda$. In fact, by
Lemma~\ref{lem:localcolumns} the odd Weyl product $O$
and its inverse are defined over a field unramified
at two and are integral there. Since $C=O^{-1}S$,
\[
        64c_g=\sum_Z (O^{-1})_{0,Z}\,g(\alpha_Z),
   \qquad \alpha_Z=64p_Z=\beta d_Z\in\Lambda .
\]
In the unramified coefficient ring take a linear
retraction over $\Z_2[\phi]$ onto $\Z_2[\phi]$,
extending it linearly over $\mathcal O$. This is possible
since $K_2$ is totally ramified over $\Q_2(\phi)$.
The left hand entries for $g=0,4$ are unchanged. Writing
the new coefficients on $1,\phi$ over $\Z_2$ now proves
the assertion. At least one of $a,b$ is a unit, since
$64c_0$ is a unit. Dividing it by $\beta$ gives a unit
of $R$, so it can replace $\beta$ in computing $\Lambda$.
Check that the other element and all conjugates of
the chosen unit belong to $\Lambda$. Indeed the
retraction expresses $a,b$ as $\Z_2$-linear combinations
of the $\alpha_Z$, which Galois permutes up to sign.
Keep only projective choices for $\beta$ belonging to
$\Lambda$, using the lists after the tests of
Section~\ref{sec:octmultifivecase}.

There is a further Gram test. Define
\[
             E=\{x\in\mathcal O:T(x\Lambda)\subset16\Z_2\}.
\]
Then $Cw(x)$ is integral at two for $x\in E$. Indeed
$Sw(x)$ has entries $\Tr(p_Zx)$, and $O^{-1}$ preserves
integrality. Repeat the Gram tests of
Section~\ref{sec:octmultifour}, taking one argument
$Cw(x)$ from $E$ and pairing it with $Cw(E)$ and the
columns from the order basis of $A_2$. Use the first
two integral columns on the nonidentity phases and all
four at twist one.

Finally compute a list of possible signatures for
$\alpha_Z$ off induction when $v_\pi(\alpha_Z)=0$.
Use the trace-zero part of $\Lambda$, residue one,
and the projective tests for nonconstant signature in
Section~\ref{sec:octmultisix}. To use the same kernel
calculation, take $4E$ with target $64$ for the
$T$-pairing, restricting to the seven nonconstant
radicals. We need only the signature up to overall sign.
If any signature on this list is not of the form
$\pm\eta_k$, omit the following angular test.

\subsection{A bound for a signed support}

Use the weighted lists of triples $(P',Y',Z')$ in
Section~\ref{sec:octmultibase}. We will use the fact
that the convex decompositions representing
$\sqrt{d_k}(\widehat p_k,\widehat y_k,\widehat z_k)$
can be taken so that, writing $w$ for the weights,
\begin{equation}\label{eq:mfpsquare}
       \|P_*P S e_k\|^2\le B_k,
       \qquad B_k=\frac1{d_k}\sum w(P')^2,
       \qquad e_k=W_k/\sqrt8 .
\end{equation}
Here $P_*P$ projects to labels of twist one.
For $3\mid d_k$, separate the first dyadic mass by
level at three. On the first level there the normalized
Weyl compression has norm at most one and the real
third contribution vanishes. Use the two endpoints
$(\pm1,0,0)$ for this whole part. On the complement
use $(0,0,\pm3/2)$, since the Weyl term vanishes
there. The second dyadic mass has zero Weyl term as
well. This proves \eqref{eq:mfpsquare} in this case.
For $3\nmid d_k$ the Weyl compressions are self-adjoint
on the upper invariant types in use. Resolve the odd
operators into simultaneous spectral projections as in
\eqref{eq:mbrays}. At $8,40$ resolve the normalized
first dyadic Weyl contraction on each such space into
its real eigenvalues. Replacing an eigenvalue in
$[-1,1]$ by a mixture of the endpoints preserves the
first moment and increases the second moment weakly.
The same assertion applies to the odd factors and the
pair at three, by convexity in each factor separately.
The dyadic second mass has zero Weyl term. At five the
dyadic Weyl eigenvalues are already $1,-1/2,0$, and
the complement of $E_1$ has mass $1-t=t-v$. This gives
the claim in all cases, using the local compressions of
Lemma~\ref{li:shell}, \cite[Lemma~7.5]{R7}. At forty the signed
expectations are immaterial since $u=\pm1$ is allowed.

We test either one mode $i$ or $j$, or both together.
Write $D'$ for the selected set. In the two-mode test
require $|(U_i)_Z|=|(U_j)_Z|$ at every label. Require
also that the selected support consists of units
$\alpha_Z$ at two. Partition that support into actual
signed diagonal orbits. For an orbit $t'$ of size $s$
let $v$ denote the common absolute entry of the
selected columns. Choose a representative with the
selected entries equal after translation, which is
possible as the two characters are distinct. Orient
the representative by an overall sign so that the
entries are positive, and use the same sign for $p_Z$.
Put
\[
           a_{t'k}=\sum_g\eta_k(g)g(p_Z),
            \qquad r_{t'}=s/8 .
\]
The trivial coefficient is zero off induction. The
signed diagonal action transforms $a_{t'k}$ with the
sign of the label and the factor $\eta_k$. Thus
\[
 \sum_{t'}r_{t'}v^2=1,\qquad
 \widehat p_i=\sum_{t'}r_{t'}v a_{t'i}\quad(i\in D'),
 \qquad \sum_{t'}r_{t'}a_{t'k}^2\le B_k-\widehat p_k^2.
\]
Indeed use the norm of $U_i$, the vacuum entry of
$S U_i=T_2^8 S W_i$, and the contributions of induction
and the selected support in \eqref{eq:mfpsquare}.

If the signature on the representative is
$\pm\eta_l$, put $L'=\{l\}$ in the single-mode test.
For both modes put $L'=\{l,l'\}$, omitting the trivial
mode, where $\eta_{l'}=\eta_l\eta_i\eta_j$.
Then
\[
     \left|\sum_{k\in D'} a_{t'k}\right|
                     \le \sum_{k\in L'} |a_{t'k}| .
\]
In the two-mode test this follows by summing only on
$\eta_i\eta_j=1$, since the sum of the two characters
vanishes on the other half. For positive $\lambda_k$
and $u\ge0$ it follows by completing squares that
\begin{equation}\label{eq:mfpsigned}
  -u\sum_{k\in D'}\widehat p_k\le
  \sum_k\lambda_k(B_k-\widehat p_k^2)
               +\max_{L'}\sum_{k\in L'}\frac{u^2}{4\lambda_k} .
\end{equation}
Here the sum on the right runs over the union of
permitted sets $L'$. Indeed for each orbit bound
$uv|a_{t'k}|$ by $\lambda_k a_{t'k}^2+u^2v^2/(4\lambda_k)$
and then use the three preceding identities. For $u=0$
one can use zero weights and omit the maximum.

\subsection{The angular certificates}

The first entry of a data row is $256b+M$. Use
$b=0,1,2$ for both modes, the first alone or the second
alone respectively. The bits of $M$ are indexed by the
binary labels and give the union of the sets $L'$.
Use the test only when every possible signature is
covered. For two modes the \rankfile{checks/octmultifivepairbound.py}{verifier} checks closure
under multiplication by $\eta_i\eta_j$, omitting the
trivial character. The next seventeen entries are the
profile on scale $256$ as in
Section~\ref{sec:octmultifour}.

The rest of the data have scale $10^7$ except the
number of intervals. First come $x',y',l$, verifying
$z_0>l+2^{-440}$ by the lists for $x'p_0+y'y_0+z_0$. There follow the number of intervals
and for each interval its upper endpoint, then
$x,y,t',u,r_1,\ldots,r_7$ and pairs $\lambda_k,q_k$
in the usual order of modes restricted to the mask.
The initial endpoint is $l$, the final one exactly $1/7$.

Use \eqref{eq:octpure} with argument $z_0-2^{-440}$.
To bound $8(E_*+x p_0+y y_0+t'z_0)$ below, use
$-r_g^2 p_g+2r_g y_g$ for each summand of $E_*$.
Add the nonpositive expression obtained by subtracting
the right side of \eqref{eq:mfpsigned} from its left,
replacing $\widehat p_k^2$ by the lower bound
$2q_k\widehat p_k-q_k^2$ in the resulting positive
term. After Fourier inversion and substitution from
\eqref{eq:mfpsquare}, take weighted minima on each
list as before. After division by eight the resulting
lower bound exceeds $B(z)+t'z$ at both endpoints $z$
of the interval. The \rankfile{checks/octmultifivepairbound.py}{verifier} uses exact fractions and
encloses roots by multiples of $10^{-18}$ using integer
square roots. It requires a margin of $10^{-8}$ in both
lower-bound tests, sufficient for \eqref{eq:octpure},
the shift in its argument and the vacuum terms, since
all scaled parameters have absolute value at most $10^6$
after division by their scale.

\subsection{Coupling the active columns}

Take the row orbits $(x,z,u)$ of
Section~\ref{sec:octmultifour}, now keeping only rows
with $u_i$ or $u_j$ nonzero. Use the changes of the
Gram totals at five in Section~\ref{sec:octmultifiveplus}.
We describe one additional divisibility test used
before enumeration. Put $H=\ker(\eta_i\eta_j)$,
$f_k(A_g)=\lambda_k(A_g)$ with $\lambda_k$ as in
Section~\ref{sec:octmultifour}, and
\[
  w=\min_{h\in H,\,k\in G}v_\pi(f_k(A_0)-f_k(A_h)).
\]
For $h\in H$ the vector $e_{A_0}-\eta_i(h)e_{A_h}$
is fixed by $V$, so applying
$V\operatorname{diag}(f_k)V$ gives integrality at two
of
\[
    \frac{u_i+u_j}{16q}\big(f_k(A_0)-f_k(A_h)\big)
\]
at the row in question. The difference $u_i-u_j$
occurs on a translate. Thus require both sum and
difference divisible by $2^{\max(0,8-\lfloor w/4\rfloor)}$.
Enumerate by backward substitution as before, placing
the two active $u$ coordinates first in the search.

Apply the multiset procedure of
Section~\ref{sec:octmultifour}, requiring the totals
of $u^2,xu,zu$ for both active modes, and bounding the
sums of squares of $x,z,2x+z,2x-z$ for every mode.
For the last two bounds at five use
$\sum x_5z_5=8q^2r(1-v)$ off induction by the Gram
formula. Apply the angular tests when eligible, using
$v_\pi(64c_Z)=v_\pi(\alpha_Z)$ from
Lemma~\ref{lem:localentry}, with $c_Z=C_{Z,0}$.
The equal-entry condition is checked separately on
every row, so repeated row orbits require no assumption
about the sizes of the actual diagonal orbits.

Also test integrality of $V\operatorname{diag}(f)V$
on two induction indices $0,h_1$ with $h_1$ the least
index outside $H$, using the eight $\lambda_k$ and
all $\Gamma_{kl}$ from Lemma~\ref{lem:localadjoint}
with induction indices and rotation parameters $2,4,8$.
Indeed these belong to the local character algebra,
and we may remove $D_2(-1)$ in the rotation test by
its signed permutation action. The matrix $64V$ has
entries on induction
\[
 64\delta_{g,h}-8\big(\eta_i(g+h)+\eta_j(g+h)\big)
\]
and at an off-induction row against $A_g$ the entry
is $(u_i\eta_i(g)+u_j\eta_j(g))/4$. Use the lower
triangle and clear by $4096$. The three rotations
on these rows are known from $z,u$. At four, the
nonzero off-induction contribution comes only from
the two modes of conductor $12,60$ and a common
phase in the row cancels in $\Gamma_{kl}$. At eight
use the sign of $D_2(-1)$ on each of $i,j$.
For separated supports of two labels each with a
single nonzero $x$ coordinate per row, also apply the
$16\mathcal O_2$ condition of
Section~\ref{sec:octmultifour}.

The calculation has the following counts. In the
row search retain the entire assignment if it reaches
$500000$ calls or $50000$ rows, or if $w>11$ and
at least $2000$ rows occur. In the multiset search
also retain the assignment on reaching $1500000$
calls or finding a surviving multiset.
\[
\begin{array}{lr}
\text{outside the present tests}&872\\
\text{excluded by the order and additional Gram tests}&36\\
\text{excluded by the projective list for }\beta&5712\\
\text{retained at the row limit}&308\\
\text{retained at the multiset limit}&324\\
\text{retained with a surviving multiset}&12588\\
\text{excluded by the multiset search}&27890
\end{array}
\]
In that last line the successive counts of discarded
multisets, by the angular tests, the eight ratios,
the adjoints, and the separated condition, are
\[
        98837342,\qquad31396652,\qquad28912,\qquad8440 .
\]
This proves Proposition~\ref{prop:octmultifivepair}.%

\section{Contact at three and primitive sixteenth roots}
\label{sec:octmultifivecontact}

\begin{proposition}\label{prop:octmultifivecontact}
Of the assignments of Proposition~\ref{prop:octmultifivepair},
at most $5030$ can occur, on $69$ orders.
\end{proposition}

We keep the dyadic parameters $(q,j)=(16,0)$ and use
the same two-mode tests as in that proposition. In this
section $i,j$ denote the two active conductors, in increasing
order. Write $\chi_d$ for the character $\eta_m$ of the
mode of conductor $d$. Use
\rankfile{checks/octmultifivecontactbound.py}{\nolinkurl{checks/octmultifivecontactbound.py}} with the
standard library to verify the inequalities of
\rankfile{checks/octmultifivecontact.txt}{\nolinkurl{checks/octmultifivecontact.txt}}. The C++17
verifier \rankfile{checks/octmultifivecontact.cc}{\nolinkurl{checks/octmultifivecontact.cc}}
with assertions enabled reads their \rankfile{checks/octmultifivecontact.txt}{headers} and continues
the preceding calculation.

\subsection{A restriction at three}

Say that a label meets induction at three if it lies
in a geometric block at three containing an induction label.
Suppose $i=8$ and no member of the support of $U_8$ meets
induction at three. Then
\[
              0=\langle W_8,S_3 U_8\rangle/8
                 =\sum_{\rm first} w j'-\sum_{\rm second} w j' .
\]
In fact $S_3$ preserves the blocks and commutes with $V$.
The two sums are for the masses $a_8,b_8$ in
\eqref{eq:mbrays}, on which $V$ acts by $1,-1$
respectively. In forming the convex lists there one
can retain this expectation of $S_3$. Resolve the odd
factors first and on each piece split the dyadic
amplitude by sign, padding with opposite signs on the
same piece to make up its entire weight. The convex
decomposition at three retains the first coordinate $j'$.

Put $\ell_d=-\sqrt d\,\widehat y_d$.
Each data row starts with $d,n$ and the seventeen
profile coordinates on scale $256$ as before. The tag
$d=0$ excludes the preceding equality, and hence requires
some contact with induction at three on the support of
$U_8$. A positive $d$ proves $\ell_d>n/10^6$.
Here are the details of the check. Use the endpoint
method of Section~\ref{sec:octmultifivepair}, with
the same scale $10^7$ and margins. Instead of the
angular test, add to the expression before division
by eight a multiplier $c$ times the right side of
the preceding equality for tag zero. For positive
$d$ use $c(\ell_d-n/10^6)$ with $c\ge0$, nonpositive
under the assumption being excluded. Use the same
addition also in bounding $z_0$ from below. After
the profile come $x',y',c,l$ and the number of
intervals. The lower bound on $z_0$ alone suffices
if $l>1/7$. Otherwise for each interval read its upper
endpoint, then $x,y,t',c,r_1,\ldots,r_7$ as in that
section, using the new value of $c$.

We give the arithmetic test for contact. For any
$b=64p_Z$ take the parity of its valuation in powers
of $\sqrt3$. Divide by the corresponding power of
$\sqrt3$ to obtain a unit at three. Record its cube
modulo three up to scalar units and the action of $G$.
This is the third-power test of
Section~\ref{sec:octmultisix} with these two identifications.
Here we use only $v_2(b)\in\{0,1,2\}$, so the power
of two can be absorbed into the scalar.

If $Z$ meets induction at three, these data must agree
with those for $\beta$. Indeed the values of the global
central characters on $A_h$ are $h(b)/b$, so for some
$g\in G$ we have
\[
         h(b)/b\equiv h(g\beta)/(g\beta)
\]
in the residue field for all $h$. Taking the inertia
involution at three shows that the parities agree.
After removing the powers of $\sqrt3$ the resulting
units have quotient with the same residue on all
conjugates, necessarily in $\mathbb F_3$ by Frobenius.
Thus the units are proportional modulo the radical
of $3\mathcal O_K$, and cubing gives proportionality
modulo three since the ramification index is two.

\subsection{Signed orbits in the two columns}

Use the lattice $\Lambda$ of Section~\ref{sec:octmultifivepair}.
At an off-induction position $Z$ with $64c_Z$ of
valuation $n$ at two, $n=0,1,2$, write
\[
                     \alpha_Z=64p_Z=2^n z .
\]
The unit $z$ has residue one by Lemma~\ref{lem:localentry},
since $64c_Z/2^n$ belongs to the dyadic cyclotomic
field and $\beta$ has residue one.
Enumerate $z$ projectively modulo sixteen with
$2^nz\in\Lambda$ and trace zero. Use the kernel
calculation of Section~\ref{sec:octmultisix}, with
$4\cdot2^n E$ in place of $4E$ in the preceding section.
Apply the signature and trace tests off induction
of Section~\ref{sec:octmultisix}, keeping also the
data at three above. For $\beta$ use the projective
list of Section~\ref{sec:octmultifivepair}. Allow all
odd scalar multiples when testing radical coordinates.

The following types of multiset will be tested. In the
first two types $U_i,U_j$ have the same support with all
absolute entries one.
\begin{enumerate}
\item A single orbit of eight.
\item Two orbits of four.
\item Separated supports, one orbit of two for each
column with absolute entries two.
\end{enumerate}
Here the sizes are initially those of the signed rows
up to overall sign, as in the enumeration. For the
second type, if both row orbits agree we allow also
a single actual orbit of eight. These possibilities
suffice. The actual diagonal orbit projects onto the
signed row orbit with equal multiplicities, and a
signed row is nonzero. With multiplicity one, a diagonal
whose Galois action fixes the row up to common sign
must fix the label up to this same sign. Thus use
for $z$ only the radicals with these signs on the
stabilizer. The permitted signs are determined by
the nonzero modes in the rows $x,z,u$ of
Section~\ref{sec:octmultifour}. If the signature
of the unit up to sign is a character, it too
must occur among those radicals.

Orient the representatives as in
Section~\ref{sec:octmultifivepair}, making both
selected entries positive in the common-support
case. Let $\alpha_s$ denote the corresponding
$64p_Z$ with this orientation on orbit $s$.
From $S U_d=T_2^8 S W_d$ on the vacuum row we obtain
\[
\begin{array}{c|l}
 \text{orbit sizes}&\text{condition for }d=i,j\\ \hline
 8&J_d(\alpha_1)=J_d(\beta)\\
 4,4&J_d(\alpha_1)+J_d(\alpha_2)=2J_d(\beta)\\
 2,2&J_d(\alpha_s)=2J_d(\beta)
                     \text{ on the orbit of }U_d .
\end{array}
\]
Indeed sum the conjugates with character $\chi_d$,
using orbit size divided by eight and the selected
entry. Test these identities modulo sixteen after
dividing by two if both sides have this common
factor from $2^n$ and the displayed coefficients.
Apply the contact requirement at three when present
and the angular tests of Section~\ref{sec:octmultifivepair}
with the signature lists now restricted to these orbits.
The angular proof uses only the signs and the common
absolute entries on each orbit, so it applies at all
three valuations.

There is one further simultaneous test on common
supports. Put $H=\ker(\chi_i\chi_j)$, $N=4V$ and
$L_+=\{Z:(U_i)_Z=(U_j)_Z\ne0\}$.
For the central label $A_h$ put
$f(Z)=h(p_Z)/p_Z$. Integrality of
$V\operatorname{diag}(f)V$ at two follows from
Lemma~\ref{lem:localadjacent} as for the local ratios.
The vacuum entry gives
\begin{equation}\label{eq:mfcontact}
     \sum_{Z\in L_+} f(Z)
     \equiv 8f(A_0)-\sum_{g\in H} f(A_g) \pmod{16}.
\end{equation}
In fact the squares of the entries of the first row
of $N$ are $9$ at the vacuum, $1$ elsewhere in $H$
and on $L_+$, and zero otherwise. For each $h\ne0$
the right side is obtained from the unit $h(\beta)/\beta$.
On an orbit of eight the contribution on the left
is the sum over $H$ of the conjugates of $h(z)/z$.
On an orbit of four take this ratio and one conjugate
by a member of $H$ taking the row outside its pair of signs.
Use all seven congruences for the same choices
of units. No scalar ambiguity affects these ratios.

\subsection{A local product on primitive phases}

We give a separate test when $Y_i=Y_j=0$ and
$i,j\in\{8,24,120\}$. At a primitive sixteenth
root of index $k$ write
\[
\begin{aligned}
 v_k&=\omega_i\sqrt2 P_k C W_i,&
 w_k&=\omega_j\sqrt2 P_k C W_j,\\
 s_k&=\sqrt{i_{\rm sf}}P_*P_k S W_i,&
 t_k&=\sqrt{j_{\rm sf}}P_*P_k S W_j .
\end{aligned}
\]
All are rational, $v_k,w_k$ have norm one and
$s_k,t_k$ have norm at most one, as in
Section~\ref{sec:octmultifour}. The two odd types
are distinct. The local columns are supported on
odd twist one. In entries, omitting $k$, we have
\[
     64c_Z=4\sqrt2(v/\omega_i+w/\omega_j),\qquad
     p_Z=\frac18\left(s/\sqrt{i_{\rm sf}}+
                                  t/\sqrt{j_{\rm sf}}\right)
\]
on the union of their supports.

Enumerate absolute entries $v,w$ in multiples
of $1/8$. Indeed $64c_Z$ and the same expression
with the relative sign reversed are integral at two
by the local column bound. On separating the terms,
$8\sqrt2 v$ and $8\sqrt2 w$ are integral at two, so
$8v,8w$ are integers by rationality and integrality
away from two. The two integers have equal parity
by the original expression for $64c_Z$. When both
entries are present there are at least two positions
by the odd diagonal separating the types, giving
the upper bound $1/\sqrt2$ on both absolute values.
Use the stable and closed linear tests of
Section~\ref{sec:octmultifour} on the additional
ratio with induction entries
\[
 \frac{4\sqrt2}{64c_{A_g}}
   \left(\frac{v\chi_i(g)}{\omega_i}
                 +\frac{w\chi_j(g)}{\omega_j}\right).
\]
It suffices to test the choice of nonnegative entries
by the two signs and the overall orientation. For
$b=x^{2^l}$, $x$ a basis member of the order,
$0\le l\le5$, use also the primitive phase condition
there with both signs,
\[
   v J_i(b)\frac{\sqrt{i_{\rm sf}/2}}{\omega_i}
      \ \pm\ w J_j(b)\frac{\sqrt{j_{\rm sf}/2}}{\omega_j}
                \in 4\cdot2^l\Z_2[\phi].
\]
At $24,120$ the last radical factors including the
division by $\omega$ become $3c\sqrt5,15c$ respectively,
with $15c^2=-1$ and $c=1\bmod4$ at our embedding.
For the pair $24,120$ equal nonzero absolute entries
are impossible, since on a translate $c_Z$ would vanish.

Put $q_k=\langle v_k,s_k\rangle$ and
$r_k=\langle w_k,t_k\rangle$. Opposite indices
$k,k+8$ give the same inner products by the dyadic
diagonal at three. Cross terms between the distinct
odd types vanish. For conductor $d$ use $b_k=q_k$
or $r_k$ as appropriate. Formula~\eqref{eq:mnprimitive}
and reality give
\[
\begin{array}{c|cc}
 d&\multicolumn{2}{c}{\ell_d}\\ \hline
 8 &(b_5-b_1)/2 &(b_3-b_7)/2\\
 24&(b_1-b_5)/2 &(b_3-b_7)/2\\
 120&(b_5-b_1)/2 &(b_7-b_3)/2
\end{array}
\]
For example, before taking the real part the
expression for $\widehat y_d$ is
$\sum_{k=1,3,5,7}\zeta_8^k b_k$ multiplied by
$1/8,\mathrm i/(8\sqrt3),-\mathrm i/(8\sqrt{15})$
respectively.

If a local vector has a single entry of absolute
value one, the other odd type is absent there
also in the global columns, by the signed odd
diagonal. By the formal codegree and valuation
argument of Section~\ref{sec:octmultinext}, its
inner product $b_k$ is then the reciprocal of
a signed odd integer. More generally, on a pure
local entry of absolute value $1$ or $1/2$ with
the other global type absent, the corresponding
global entry divided by that local entry is
such a reciprocal.

Suppose first that the local supports are disjoint
according to the enumeration, and one conductor
is $24$. If its local entries are integral and
$\ell_{24}>2/3$, we obtain $\ell_{24}=1$ by the
table. We also obtain this conclusion at the pair
$24,120$ if both vectors are half-integral and
$\ell_{24},\ell_{120}>.98$. Indeed at $k=1,5$
we have
\[
            \|s_k-\epsilon v_k\|^2+
            \|t_k+\epsilon w_k\|^2<.16,\qquad
                 \epsilon=1,-1\ \text{respectively}.
\]
At a position with $v\ne0$, this excludes $s=0$.
If $st\ne0$, the invariant ideal property makes
\[
            \frac{\sqrt5 s+t}{\sqrt5 s-t}
\]
a nontrivial unit of norm one in $\Q(\sqrt5)$.
Writing it as $a+b\sqrt5$ gives $|a|\ge3/2$, so
$t^2/s^2=5(a-1)/(a+1)\ge1$. There are at least
two such positions by the odd diagonal, each
contributing at least $v^2/2\ge1/8$, a contradiction.
Thus only the indicated reciprocals occur on the
support of $v_k$. The defect $1-\epsilon q_k$ is zero
or at least $1/6$ from the weights $v^2$, proving
the claim. Whenever $\ell_{24}=1$ has been proved,
append $6J_{24}(\mathcal Y)=-16$ to the linear
tests through the use of $p_Z/c_Z$.

Now suppose the pair is $8,120$, with
$\ell_8>.6$ and $\ell_{120}>.75$. Use the following
test when the enumeration allows only
\[
               (|v|,|w|)=(1,0),(0,1),(1/2,1/2)
\]
on the union of supports. Thus at each $k$ there
are either two separate singletons or four positions
of the last kind. In the latter case $st\ne0$ at
each such position. Indeed $v_2(c_Z)=-4$ while
a single nonzero radical in $p_Z$ would give a
half-integral noninteger valuation. This time
the unit is $(\sqrt{15}s+t)/(\sqrt{15}s-t)$, with
rational part of absolute value at least four by
the norm equation in $\Q(\sqrt{15})$. Hence
$|t|\ge3|s|$ and $|q_k|\le1/3$ by Cauchy--Schwarz.

Every $q_k$ is at least $-1/3$ by the odd
compression on the trivial odd type of $v_k$.
In fact $s_k=P_* O v_k$, and the product of the
odd Weyl factors has compressed spectrum in
$[-1/3,1]$ as in \eqref{eq:mbrays}. Thus the
table forces singletons with $q_3=q_5=1$ and
$r_3=-1$, $r_5=1$. If there are singletons also
at $1$ or $7$, the corresponding $q_k$ must be
less than $-1/5$, hence $-1/3$. The corresponding
$r_k$ has absolute value greater than $1/2$.
This gives
\[
             \ell_8=2/3,\qquad \ell_{120}=1 .
\]
Test this possibility by appending
$6J_8(\mathcal Y)=-32$ and
$30J_{120}(\mathcal Y)=-16$ to the same linear tests.

Finally suppose instead that the four mixed
positions occur at both $1$ and $7$. We show
that $U_8,U_{120}$ cannot both be integral.
Write $D_d=W_d-U_d$. On the geometric block at two
the matrix
\[
             L=C\operatorname{diag}(p_Z/c_Z)C^\dagger
\]
is integral at two by the local character argument
of Section~\ref{sec:octmultifour}. Since
$C^\dagger D_d$ is twice the primitive part of
$C^\dagger W_d$, we have, with $1$ a binary
group index,
\[
   (L D_8)_{A_0}+(L D_{120})_{A_1}
           =\frac18\sum_{k\ {\rm odd}\bmod16}\;
              \sum_{Z\in P_k}(v^2-w^2)\frac{p_Z}{c_Z}.
\]
The sum is over the local supports. Indeed the
two products before addition have factors
$(v-\mathrm iw)v$ and $(v+\mathrm iw)\mathrm iw$.
The mixed positions drop out. On the remaining
positions each $k$ gives $q_k-\mathrm i r_k/\sqrt{15}$,
so the right side is $1/2$. If the two $U$ columns
are integral this contradicts the integrality on
the left. Thus after a failure of the preceding
linear test the \rankfile{checks/octmultifivecontact.cc}{verifier} discards each multiset
with integral $U_8,U_{120}$.

\subsection{Counts}

The \rankfile{checks/octmultifivecontact.cc}{verifier} reads $25$ rows of inequalities. It repeats
the search of Section~\ref{sec:octmultifivepair} for
the $13220$ eligible assignments, with the same work
limits, and gives the following counts.
\[
\begin{array}{lr}
 \text{outside the two-mode test}&872\\
 \text{excluded by the new linear tests before row search}&424\\
 \text{retained at the row limit}&308\\
 \text{retained at the multiset limit}&404\\
 \text{retained with a surviving multiset}&3446\\
 \text{excluded by the multiset search}&8638
\end{array}
\]
In $1104$ assignments the test at $8,120$ requires
a nonintegral entry in at least one of $U_8,U_{120}$.
In the $8638$ exclusions, after the preceding multiset
tests, this condition removes $18224$ multisets. The
orbit tests above then remove $7768$, $76582$, $218404$
respectively for the three listed types. Other types
or valuations pass the orbit tests without restriction.
The remaining $5030$ assignments occupy $69$ orders
and $23$ profiles. This proves
Proposition~\ref{prop:octmultifivecontact}.%

\section{Saturation at conductors eight and twenty-four}
\label{sec:octmultifiveodd}

\begin{proposition}\label{prop:octmultifiveodd}
At most $2858$ assignments of
Proposition~\ref{prop:octmultifivecontact} can occur.
\end{proposition}

We continue with $q=16$, $j=0$. Use
\rankfile{checks/octmultifiveoddbound.py}{\nolinkurl{checks/octmultifiveoddbound.py}} with the standard
library to verify the four inequalities in
\rankfile{checks/octmultifiveodd.txt}{\nolinkurl{checks/octmultifiveodd.txt}}, and
\rankfile{checks/octmultifiveodd.cc}{\nolinkurl{checks/octmultifiveodd.cc}} with C++17 and assertions
enabled for the finite tests. Throughout this section the
two active modes are $8,24$, with binary labels $2,3$.
The two profiles used here have
\[
      Y_8=-1/2,\qquad Y_{24}\in\{0,1/2,-1/2\},\qquad
      X_8=0,\qquad t=7/8,\qquad v=3/4.
\]
The \rankfile{checks/octmultifiveodd.txt}{data rows} specify all seventeen profile coordinates
and use the positive tags of
Section~\ref{sec:octmultifivecontact}. The bounds are
\[
       \ell_8>.96453,\qquad \ell_{24}>.93879 .
\]
For both profiles the contact test there also requires
some position of $U_8$ to meet induction at three.

\subsection{The primitive entries}

Use $v_k,w_k,s_k,t_k$ and $q_k,r_k$ as in
Section~\ref{sec:octmultifivecontact}, with the conductors
$8,24$ in this order. The table relating the two $\ell_d$
to the four inner products for each mode still holds.
Indeed its proof uses orthogonality of the odd types,
the dyadic diagonal interchanging $k,k+8$, and
\eqref{eq:mnprimitive}. The only change needed here is
in the norms. For $k=1,3,5,7$ the squared norms of $v_k$
are $0,2,2,0$. Those of $w_k$ are all one when $Y_{24}=0$,
and otherwise are $2,2,0,0$ or $0,0,2,2$.
This follows from the second and fourth moments on the
primitive part as in Section~\ref{sec:octmultinext}.
In detail, the fourth moment is zero and the second is
$-1/(2\sqrt2)$ at eight and $\pm\mathrm i/(2\sqrt2)$
or zero at twenty-four, on the unit vector with
primitive mass $1/2$. The upper bounds on the norms
of $s_k,t_k$ are the norms of $v_k,w_k$ respectively.

Repeat the primitive entry test of
Section~\ref{sec:octmultifivecontact}, using squared norm
bounds $2,1+2|Y_{24}|$ before imposing the doubling
for a mixed entry. The only absolute entries allowed
by the test are $0,1/2,1$. Indeed $8|v|,8|w|$ are
integers between zero and eleven, and the check excludes
all pairs where one is not divisible by four.
Suppressing the subscript $k$, on the union of local
supports we have
\begin{equation}\label{eq:mfoentry}
         c_Z=\frac{v-\mathrm i w}{8\sqrt2},\qquad
         p_Z=\frac{s+t/\sqrt3}{8\sqrt2}.
\end{equation}
Here $v,w,s,t$ denote entries, and in particular the
letter $t$ in this calculation is unrelated to the
profile coordinate. The signs in the first expression
come from $\omega_8=1$, $\omega_{24}=\mathrm i$.

We claim that $s_k=v_k$ and $t_k=\pm w_k$, with the sign
chosen separately at each $k$. When $|Y_{24}|=1/2$ there
is a position $k$ with just the first mode present, and one
with just the second. For each mode its $\ell_d$ is then
a signed inner product at such a position divided by two,
by the table. The corresponding global-to-local ratios
are reciprocals of signed odd integers by the formal
codegree argument there. The weights are at least $1/8$,
so each $\ell_d$ is one or at most $11/12$. Both must be
one, and the other equality in each row of the table
then also attains the norm bound. This proves the claim
in this case.

Suppose $Y_{24}=0$. At $1,7$ just the second mode is
present. The table gives
\[
   r_1,-r_7,r_3,-r_5>.87758,\qquad
   q_3=q_5=2\ell_8>1.92906.
\]
Weights of at least $1/4$ in the reciprocal test give
$r_1=-r_7=1$. Work now at $k=3,5$, writing $\epsilon=1,-1$
respectively. We have
\[
        \|s_k-v_k\|^2<.14188,\qquad
        \|t_k-\epsilon w_k\|^2<.24484 .
\]
If $st\ne0$ at an entry, the invariant ideal property of
$p_Z$ gives the norm-one unit
\[
   \frac{\sqrt3s+t}{\sqrt3s-t}=a+b\sqrt3,
   \qquad a^2-3b^2=1,\quad a,b\in\Z,
   \qquad \frac{t}{s}=\frac{3b}{a+1}.
\]
For $a$ even, $b$ is odd, and $v_2(s+t/\sqrt3)$
is a half-integer outside $\Z$ since $v_2(1+\sqrt3)=1/2$.
In this case $|t/s|=1$ or $|t/s|\ge5/3$ by
$t^2/s^2=3(a-1)/(a+1)$, since the next positive even
solution after $a=2$ has $a\ge26$.
For $a$ odd this valuation is integral and $|t/s|\ge3/2$.
Indeed $a\ne\pm1$, positive $a$ is at least seven, and
$1+t/(s\sqrt3)=1+b\sqrt3/(a+1)$ has integral valuation.
For the last assertion, $v_2(b/(a+1))$ is nonzero by
$(a-1)(a+1)=3b^2$ and the unequal valuations of the
two factors.

At $v\ne0,w=0$ we have $s\ne0$ by the error bound.
If $st\ne0$, comparison with $v_2(c_Z)$ in
\eqref{eq:mfoentry} gives $|t|\ge3|s|/2$. The odd
diagonal at three gives two distinct entries with these
same absolute values. On that pair the triangle inequality
would give
\[
      \sqrt{1/2}\le\sqrt{.14188}+\tfrac23\sqrt{.24484},
\]
which is false. Thus $s/v$ is a signed odd reciprocal
on every such position. A mixed local pair with
$|v|=1, |w|=1/2$ is impossible as well. With $st\ne0$
the same comparison and triangle inequality would give
$\sqrt2(1-1/3)\le\sqrt{.14188}+\tfrac23\sqrt{.24484}$.
If $s=0$ the first bound already fails. If $t=0$ the
formal codegree and dyadic valuation give $|s|\le1/2$,
again impossible.

The only remaining mixed entries have $|v|=|w|=1/2$.
Here $v_2(v-\mathrm i w)=-1/2$, forcing both global
entries nonzero and $a$ even. Group these positions into
pairs with the same ratios $\xi=s/v$, $\tau=t/w$ under
the odd diagonal at three. This is possible even on a
longer orbit since the relative sign alternates. If
there are $m$ pairs then $m\le2$ by the norm of $w_k$,
and
\[
       \sum \xi>m-.14188,\qquad \sum\tau^2\le2 .
\]
The first inequality follows from the bound on $q_k$ and
the signed reciprocals on the pure positions. If one
$|\tau/\xi|\ge5/3$, Cauchy--Schwarz gives
$\sum\xi\le\sqrt{2(m-1+9/25)}$, too small for either
$m=1$ or $2$. Thus $|t|=|s|$ at all these positions.
Here $s/v$ is also the reciprocal of a signed odd integer.
Indeed $1/p_Z=4\sqrt2(3\pm\sqrt3)/s$ is integral,
$v_2(s)=-1$ and $v_3(3\pm\sqrt3)=1/2$.
Each nonzero defect in $2-q_k$ would therefore be at
least $1/6$, a contradiction. This gives $s_k=v_k$
by equality of norms, leaving only signed odd reciprocals
for $t/w$ where $w\ne0$. The same $1/6$ bound proves
$t_k=\epsilon w_k$. The claim follows for all positions.

\subsection{A restriction at five}

All primitive sixteenth-root labels of the geometric
vacuum block at two occur in the union in
\eqref{eq:mfoentry}, since $c_Z\ne0$ there. They have
$p_Z$ a unit at five, since $\sqrt3$ is not in $\F_5$ and
the two rational summands have coefficients of absolute
value $0,1/2$ or $1$, not both zero. By
Lemma~\ref{lem:localinertia} each of their residue blocks
at five is a singleton. Their odd twists are one since
the local columns at two commute with those twists.
Thus each local group at five acts trivially on these
coordinates. Conjugating the primitive projection by
$C$ shows that $V-I$ has image fixed at five on the
block at two.

For a projective unit of Section~\ref{sec:octmultisix}
record the condition that the exponent of $\gamma_5$
is zero and the fifteenth-power residue at five is
supported just on $\sqrt6$, of binary label three. The
\rankfile{checks/octmultifiveodd.cc}{verifier} checks this for every remaining choice for
$\beta$ in $\Lambda$. Write $H$ for the set of $g$
such that $A_g$ lies in the geometric vacuum block at
five. This is a subgroup. Indeed $h\in H$ means
$h(d_X)\equiv d_X$ at the chosen residue field for all
central labels $X$. It then also fixes the residues of
the $g(d_X)$ since each is a signed quotient of a central
dimension by $U_g(\beta)$, a unit. For $h\in H$ the
cocycle identity gives
$g(U_h(\beta))\equiv U_h(\beta)$ for every $g$, so this
residue is $\pm1$ by involutivity. Taking the fifteenth
power therefore shows that it is $\chi_{24}(h)$.

Put $s_g=(S_5)_{A_g,0}$. By the block property and
Lemma~\ref{lem:localentry}, $s_g=0$ off $H$ and
$s_g/s_0\equiv U_g(\beta)$ in the residue field on $H$.
Hence $\sum_g\chi_{24}(g)s_g$ has the valuation of
$s_0$, which is negative since five divides the
norm of $D$ and $|H|$ is a power of two. Since
$W_{24}-U_{24}$ is fixed at five, the support of $U_{24}$
must meet the vacuum block at five. Otherwise the same
sum would be one. For any such meeting the recorded
condition at five holds also for the corresponding
$\alpha_Z$. In fact the inertia involution gives equality
of valuation parities, and the ratios $g(\alpha_Z)/\alpha_Z$
agree with those of $\beta$ at the residue field.
After rational normalization to units this gives
proportionality in all residue fields, as at three in
Section~\ref{sec:octmultifivecontact}. The fifteenth power
lifts the comparison modulo five and the support condition
is preserved under translation.

\subsection{Testing just the first column}

Use the row search of Section~\ref{sec:octmultifivepair}
with $2500000$ calls and $50000$ rows as work limits.
In the multiset recursion first choose just those signed
row orbits with $u_8\ne0$. In particular the entries
of $U_8,U_{24}$ on a chosen row are $u_8/32,u_{24}/32$.
Use the same bounds and totals, requiring the two
mixed totals of a column as soon as its squared norm
is exhausted. The recursion limit is $18000000$ calls.
As before any assignment reaching a limit is retained.

Put $e_g=e_{A_g}$, and let $1$ in the subscripts denote
the binary group index. We have
\begin{align*}
 V e_0 &=e_0-(W_8+W_{24})/8+(U_8+U_{24})/8,\\
 V(e_0+e_1)&=e_0+e_1-W_8/4+U_8/4 .
\end{align*}
Consequently for $M=V\operatorname{diag}(f)V$ the entries
$M_{00}+M_{01}$ and $M_{00}-M_{11}$ can be tested on the
chosen orbits and induction alone. In fact on an unchosen
position the two columns of $V$ sum to zero, and their
entries there are real. Use the local ratios and rotation
products of Section~\ref{sec:octmultifivepair} for these
two tests of integrality at two.

There is a related test with the global central label
$A_h$, giving $f(Z)=h(p_Z)/p_Z$ as in
\eqref{eq:mfcontact}. Evaluating $M$ on $e_0+e_1$ in
both arguments yields
\begin{equation}\label{eq:mfoproj}
    \sum_{Z\notin I}(U_8)_Z^2 f(Z)
     \equiv 8(f(A_0)+f(A_1))-\sum_{g\in G}f(A_g)
                       \pmod{16},
\end{equation}
where $I$ here denotes the set of induction labels.

Use this test when the chosen rows give one orbit of
size two or eight, or two orbits of size four, at
valuations $n=v_2(64c_Z)$ in $\{0,1,2\}$. For the last
type allow a single actual orbit of eight as well if the
signed rows agree up to translation. Use the signed
stabilizer restriction of
Section~\ref{sec:octmultifivecontact}, thus in the
size-eight alternative allowing all nonconstant radicals.
Orient each representative so that its entry $u$ of
$U_8$ is positive. This $u$ is two on the orbit of size
two, and one otherwise. For $\alpha=2^nz$ the contribution
of an orbit of size $s$ to \eqref{eq:mfoproj} is
\[
            \frac{su^2}{2} T(h(z)/z),\qquad T=\Tr/4.
\]
This uses the sum over $G$, since the signs on a
stabilizer cancel in the ratios. On the right of
\eqref{eq:mfoproj} use $h(\beta)/\beta$ and its
conjugates. Thus the test for the seven nonidentity
$h$ uses just the projective residues modulo sixteen.

At the same time use the angular test on the first
column, the necessary contact at three, and
\[
                8J_8(\beta)=\sum su2^n J_8(z).
\]
The last identity is the vacuum entry of
$S U_8=T_2^8 S W_8$. Test it modulo sixteen times the
smallest displayed multiplier among $8$ and the $su2^n$.
All these multipliers are powers of two. Allowing odd
unit scaling separately in each term, it suffices to
require that the smallest valuation below this precision
occurs an even number of times.

If the chosen orbits also exhaust $U_{24}$, perform
the previous full local and angular tests. On common
supports of size eight, or four and four, perform the
simultaneous tests of Section~\ref{sec:octmultifivecontact},
now also requiring the recorded condition at five on
at least one orbit. Again test the single actual orbit
of eight if the signed rows of two size-four orbits
agree up to translation.

\subsection{The ratio on two separated supports}

For the remaining partial multisets only the following
case needs a further test. There are two signed rows of
size four with $n=1$, $|(U_8)_Z|=1$ and $(U_{24})_Z=0$.
The permitted radicals are exactly those of binary
labels $2,3,4,5$, so the signed stabilizer is generated
by $6$ with negative sign. In the $x$ row only the
entries at $5,60$ can be nonzero. In particular
$C_{Z,A_4}=-c_Z$.

Let $D'$ be the signed diagonal permutation at five
whose action on $K$ has binary index $4$. For any
local ratio $f$ in the character algebra at two,
\[
          (V-I)\operatorname{diag}(f)(D'-I)
\]
is integral at two on the geometric vacuum block there.
Indeed $V(D'-I)=D'-I$ there by the fixed-space result
at five, so we may use integrality of
$V\operatorname{diag}(f)V$. Apply this with $f(Z)=p_Z/c_Z$
as in Section~\ref{sec:octmultifour}. In the row of the
vacuum and column of $Z$ the factor $(V-I)_{0Z}$ has
absolute value $1/8$. The ratio on the translate is
$\sigma_4(p_Z)/C_{Z,A_4}$, with $\sigma_4$ the
automorphism of binary index four. In fact the signed
permutation commutes with $C$, and the signs cancel.
Since $p_Z/c_Z$ is a unit, we conclude that
\begin{equation}\label{eq:mfofour}
                     \sigma_4 z+z\equiv0\pmod8,
                \qquad \alpha_Z=2z.
\end{equation}

Finally use $f(Z)=h(p_Z)/c_Z$ with $h=0,1,2,3$.
These ratios belong to the same algebra by multiplication
by the central character column of $A_h$, or directly by
the local character argument with the induction column
$A_h$. On the first support the two displayed columns
of $V$ have off-induction entries $(U_8)_Z/8,(U_8)_Z/4$.
Multiplying $M_{00}+M_{01}$ by $32$ and reducing modulo
sixteen therefore gives
\begin{equation}\label{eq:mfolift}
     \sum_{Z\in\operatorname{supp}U_8}\frac{h(p_Z)}{c_Z}
        \equiv-2\sum_{g\in\{0,2,4,6\}}
                     \frac{gh(\beta)}{64c_{A_g}}
                                 \pmod{16} .
\end{equation}
The vacuum term with coefficient sixteen has dropped out.
For an oriented representative $Z$ use on the left
\[
       \sum_{g=0}^{s-1} \frac{gh(z)}{64 C_{Z,A_g}/2},
\]
with the same orientation on $C$ as on $z$. The four
indices $0,1,2,3$ are representatives modulo the stabilizer
of order two. In the alternative of one orbit of eight
use all eight indices and the full set of nonconstant
radicals. All denominators here are units at two.

Use the projective lists modulo sixteen for these
congruences, retaining \eqref{eq:mfofour} and allowing
all odd scalar multiples in \eqref{eq:mfolift}.
Simultaneously impose the $J_8$ identity with the same
multipliers, contact at three and the angular test on
the first column. As elsewhere in these tests, the odd
scalar on $\beta$ can be set to one by homogeneity.

\subsection{Counts}

Of the $5030$ assignments, $2172$ belong to the two
profiles with the stated bounds. None of them reach
either work limit. The following numbers count
multisets rejected by the three tests after choosing
the rows meeting the first support.
\[
\begin{array}{lr}
\text{first-column projection with signatures}&236988482\\
\text{simultaneous test on common supports}&136758\\
\text{ratio on separated supports}&18752
\end{array}
\]
These numbers omit rejections by the local integral
and earlier angular tests. The last line is used in
$96$ assignments. No multiset remains in the two
profiles. The other $2858$ assignments occupy $21$
profiles and $68$ orders, proving
Proposition~\ref{prop:octmultifiveodd}.%

\section{Parity on the two active supports}
\label{sec:octmultifivephase}

\begin{proposition}\label{prop:octmultifivephase}
At most $1564$ assignments of
Proposition~\ref{prop:octmultifiveodd} can occur.
\end{proposition}

Use \rankfile{checks/octmultifivephase.cc}{\nolinkurl{checks/octmultifivephase.cc}} with C++17
and assertions enabled. We continue with the notation
of Section~\ref{sec:octmultifivepair}, writing $\chi_d$
for the character with conductor $d$. We use the following
six profiles. Each has $a_d+b_d=1$ at the even conductors,
$v=2t-1$, and $Y_8=-1/2$. We give the remaining
coordinates multiplied by sixteen.
\[
\begin{array}{c|r|rrrrrr|rr}
 &t&a_{12}&a_{60}&a_8&a_{40}&a_{24}&a_{120}&X_8&r\\ \hline
 1&16&16&0 &8&16&16&8 &4&-4\\
 2&16&16&8 &8&8 &16&16&8&-8\\
 3&12&16&12&8&16&8 &16&0&-6\\
 4&14&8 &16&8&16&16&8 &0&-2\\
 5&14&16&8 &8&16&16&8 &0&-6\\
 6&14&16&12&8&16&8 &16&0&-6
\end{array}
\]
All six require contact at three on the support of
$U_8$ by Section~\ref{sec:octmultifivecontact}.

\subsection{The second indicator column}

Write $\boldsymbol\nu$ for the second indicator column of
the center. In these profiles we have
\[
                     V\boldsymbol\nu=\boldsymbol\nu .
\]
Indeed $T_2^{16}=1$ by the upper bounds on all the levels
met from induction, as in Section~\ref{sec:octmultifour}.
By the modular indicator formula of \cite{NS} and Verlinde,
with $J=ST^2S$,
\[
             \boldsymbol\nu=S(|J_{0,Z}|^2/p_Z)_Z.
\]
The matrix $J$ commutes with $T_2^8$ by multiplication
modulo sixteen. Its vacuum column therefore vanishes
at primitive sixteenth roots, giving the assertion since
$V=S T_2^8 S^{-1}$. The induction labels all have
indicator $+1$ by Corollary~\ref{cor:rotationparity}.
In particular
\begin{equation}\label{eq:mfpindicator}
        \langle U_d,\boldsymbol\nu\rangle=0
                       \qquad(d\text{ active}).
\end{equation}

\subsection{The first profile}

Write $W_0$ for the constant induction vector and put
$w=(W_0-W_5)/2$. Both $R_2$ and $R_4$ fix this vector,
since $v=t=1$ at five. The rows off induction on dyadic
twist one have zero $R_4$ entries against induction.
In fact the only possible off-induction contributions
are from $12,60$, and in this profile each has a
single occupied level. The corresponding $U_d$ are
therefore supported on induction.

Apply Lemma~\ref{lem:localadjacent} at four with
$f=\lambda_1$, using the binary group index $1$.
Apply the entrywise congruence to $w$. Since the entries
of $w$ are integral, this takes the entrywise square
on the left after applying the matrix. The left side
is zero off induction at dyadic twist one. Hence on
every such row $Z$ we require
\[
        \sum_{g=4}^7 (R_2)_{Z,A_g}\lambda_1(A_g)^2
                                         \equiv0\pmod2 .
\]
Here the four positions are precisely the support of $w$.
The \rankfile{checks/octmultifivephase.cc}{verifier} uses the $z$ coordinates of the row and
checks divisibility by $128$ after multiplication by $64$.

Among the surviving rows meeting both active columns
the only possible entries have absolute value two
in each column. Such a row is impossible. Indeed
translation gives both relative signs, and the two
positions exhaust the norm of each column. Each is
self-dual since duality fixes both columns and the
two positions have different relative signs. The two
columns are orthogonal and would force both indicators
to vanish by \eqref{eq:mfpindicator}.

\subsection{The second profile}

Here the active columns have conductors $8,40$ and
$H=\ker(\chi_8\chi_{40})$. After the preceding sections'
multiset tests the following are the only possibilities.
The columns have common support with absolute entries
one. It consists of two orbits of four each with
$64c_Z$ a unit, and with the possible radical
coordinates of $\alpha_Z=64p_Z$ restricted to binary
labels $1,2,5,6$. Indeed this is the set found from
the signed stabilizer of each row. When the two
signed rows agree up to translation, the \rankfile{checks/octmultifivephase.cc}{verifier}
also checks the single actual orbit of eight with
the tests of Section~\ref{sec:octmultifivecontact}.
This alternative always fails.

Each actual orbit maps bijectively to the four signed
rows of its type, up to sign. Thus the Galois kernel
on $K$ fixes each of its labels, in particular under
duality. Moreover, every one of these self-dual labels
has positive indicator. To see this, the minimum $w$
of Section~\ref{sec:octmultifivepair} equals ten, so
some $h\in H$ and $k\in G$ have
\[
       v_2(\lambda_k(A_0)-\lambda_k(A_h))=5/2 .
\]
The class giving $\lambda_k$ in Lemma~\ref{lem:localrotation}
is duality invariant. Indeed it is $b_{A_k}/b_0$
on the block, and the complementary Weyl operator
commutes with duality. By
Corollary~\ref{cor:rotationlocal} the entries of
$V\operatorname{diag}(\lambda_k)V$ between self-dual
labels of opposite indicators are divisible by two.
Here the twist factors are units, and $D_2(-1)$
can be removed by conjugation, using
Corollary~\ref{cor:rotationparity}. Applying this matrix
to the fixed vector $e_{A_0}-\chi_8(h)e_{A_h}$ gives
at any position $Z$ of equal active entries
\[
            V_{Z,0}(\lambda_k(A_0)-\lambda_k(A_h)).
\]
Its valuation is $1/2$ since $|V_{Z,0}|=1/4$.
Thus the indicator is positive, and it remains
positive on the translates by the same corollary.

The unit signature test in
Section~\ref{sec:octmultifivepair} gives only
binary labels $2,5,7$. Intersecting with the permitted
radicals leaves $2,5$, corresponding to $8,60$.
Orient the two representatives with both active
entries positive, and put $a_{s,d}=\sum_g\chi_d(g)g(p_Z)$
on representative $s$, using the same orientation for
$p_Z$. For convenience recall
\[
       \widehat p_d=(a_{1,d}+a_{2,d})/2
                              \qquad(d=8,40),\qquad
       \widehat p_d^2+(a_{1,d}^2+a_{2,d}^2)/2\le B_d
                              \qquad(d\ne1)
\]
from \eqref{eq:mfpsquare}, now indexing by conductor.
On an orbit of signature $\pm\chi_8$ the sum of $U_8$
equals four times the sign of $a_{s,8}$, since physical
dimensions are positive. On an orbit of signature
$\pm\chi_{60}$ the sum is zero. Consequently by
\eqref{eq:mfpindicator} the two orbits have the same
signature up to sign. In the first case $a_{1,8}$
and $a_{2,8}$ have opposite signs.

We give the numerical bounds needed to exclude both
cases. By \eqref{eq:mbrays}, put $x=-\sqrt8\,\widehat p_8$
and $y=-\sqrt{40}\,\widehat p_{40}$. We have
$x\le1/6$, $y\le1/2$. The first inequality uses
$X_8=1/2$ so the first mass uses only the positive
dyadic endpoint and the compressed odd factor is
at least $-1/3$. In particular
\[
       B_8\le \frac18\left(\frac16-\frac{2x}3\right),
       \qquad B_{60}\le\frac1{120}.
\]
Indeed $z^2\le 1/3+2z/3$ on $[-1/3,1]$, and the
first mass is $1/2$ at both conductors.
The negative contributions at $12,60,24,120,5$
are bounded in absolute value by
\[
       1/\sqrt{12},\quad1/(2\sqrt{60}),\quad1/\sqrt{24},
       \quad1/\sqrt{120},\quad1/(2\sqrt5),
\]
respectively. At five use $r=-1/2$, $t=1$.
Since $1+\sum_{d\ne1}\widehat p_d=8p_0<2^{-1021}$,
these bounds give
\[
         x>.1374,\qquad y>.435,
         \qquad -\widehat p_{40}-\widehat p_{60}>.133.
\]
For example each displayed bound follows by rounding
each reciprocal radical upwards to the next multiple
of $10^{-6}$ when bounding the other contributions.

For signature $\pm\chi_{60}$ we have
$|a_{s,40}|\le |a_{s,60}|$. Hence
$\widehat p_{40}^2+\widehat p_{60}^2\le1/120$,
contradicting $.133^2/2>1/120$.
For signature $\pm\chi_8$ we have
$|a_{s,40}|\le |a_{s,8}|$ and the opposite signs give
$|\widehat p_{40}|\le |a_{1,8}-a_{2,8}|/2$.
It follows that
\[
     2\widehat p_8^2+\widehat p_{40}^2\le B_8,
     \qquad 2x^2+y^2/5\le 1/6-2x/3.
\]
The last inequality fails already at $x=.1374$, $y=.435$.
This excludes the second profile.

\subsection{The calculation}

Use the same row tests as in
Section~\ref{sec:octmultifivepair}, with $2500000$
calls and $50000$ rows as work limits, and $4000000$
calls in the multiset search. None is reached.
In the first two profiles run the full multiset search
and use the tests of Section~\ref{sec:octmultifivecontact}
on completed multisets, including the test for contact
at three. Use also the two arguments above.
In profiles three through six first choose just the
rows meeting $U_8$. Apply the two local integrality
tests and the projection \eqref{eq:mfoproj}, with the
signature, radical and contact conditions of
Section~\ref{sec:octmultifiveodd}. These apply without
the saturation argument there, since for both possible
partners the binary element $1$ separates the modes.
No condition at five is imposed. If the second support
is not yet exhausted after these tests, retain the
assignment. Otherwise use the same completed multiset
tests as in the first two profiles.

The counts are
\[
\begin{array}{r|r|r|r}
 \text{profile}&\text{assignments}&\text{rows}&
                                      \text{assignments excluded}\\ \hline
 1&336&23664&336\\
 2&300&38700&300\\
 3&208&236524&208\\
 4&166&30180&118\\
 5&24&1104&0\\
 6&660&516694&332
\end{array}
\]
Rows are counted up to simultaneous sign and translation,
summed over assignments. In the first profile $16160$
rows fail the congruence and another $336$ fail by
the overlap of the columns. In the second profile
the sign argument excludes $139440$ completed multisets.
In the assignments excluded from the last four profiles,
$3673746$ partial or completed multisets fail the
first-column projection test. The remaining $1564$
assignments lie on $38$ orders and $18$ profiles,
proving Proposition~\ref{prop:octmultifivephase}.%

\section{Two exceptional profiles at order sixteen}
\label{sec:octmultifiveblocks}

\begin{proposition}\label{prop:octmultifiveblocks}
At most $728$ assignments of
Proposition~\ref{prop:octmultifivephase} can occur.
\end{proposition}

The calculation uses C++17 with assertions enabled for
\rankfile{checks/octmultifiveblocks.cc}{\nolinkurl{checks/octmultifiveblocks.cc}}. The separate check
in \rankfile{checks/octmultifiveblocksbound.py}{\nolinkurl{checks/octmultifiveblocksbound.py}} requires
only the Python standard library. On the whole list apply
the order and additional Gram tests defining $R,\Lambda$
in Section~\ref{sec:octmultifivepair}, including the
projective test for $\beta$. Their proofs use the general
Gram matrices and stable modes and apply without the
two-mode hypothesis. They exclude $371$ assignments by
the additional Gram tests and five by the projective test.

We use the following profiles among the rest. Write $C=S_2$,
$R_m=CT_2^m C$, $Q=CT_2^4 C^{-1}$, $V=Q^2$. Use conductors
in the subscripts of $W,\chi$ and binary indices for $g\in G$.
Here are the parameters multiplied by sixteen, with
$X_8=0$ and $Y_8=-1/2$ in both profiles.
\[
\begin{array}{c|rrr|rrrrrr}
 &t&v&r&(a,b)_{12}&(a,b)_{60}&(a,b)_8&(a,b)_{40}&
                  (a,b)_{24}&(a,b)_{120}\\ \hline
 1&16&16&-8&(12,4)&(12,0)&(8,8)&(12,4)&(16,0)&(16,0)\\
 2&13&12&-6&(16,0)&(12,4)&(8,8)&(16,0)&(8,8)&(16,0)
\end{array}
\]
In the first profile $c_{60}=1/4$ and $N_{60}=\epsilon/2$
for $\epsilon=\pm1$. In the second $N_5=3/4$.
All other masses $c_d$ vanish. Thus the level at two is
sixteen as in Section~\ref{sec:octmultifour}. Write $P$
for the projection to dyadic twist one.

\subsection{The row coordinates}

Use the coordinates $x_d,z_d,u_d$ off induction on $P$
of Section~\ref{sec:octmultifour}, with the following
changes. Recall $q=16$.

In the first profile put $u_{60}=q(VW_{60})_Z$. On this
mode $Q$ acts by $1$ on the first level and by
$-\mathrm i\epsilon$ on the primitive sixteenth roots
after conjugating to the twist basis. Indeed the latter
part has mass $1/4$, and the expectation of $R_4$ is
$-3/4+\mathrm i\epsilon/4$. This attains the bound on
the imaginary part. Hence, off induction,
\[
          R_4 W_{60}=-(1+\mathrm i\epsilon)VW_{60}/2 .
\]
In the coefficient tuples of Section~\ref{sec:octmultinext},
on scale $q$, use $(-\epsilon u_{60},u_{60})$ at four
and $(0,0,2u_{60},0)$ at eight. Indeed on an odd power
$b$ the first tuple gives
$(-\epsilon+\mathrm i^b)u_{60}$, using the multiplier
$2\mathrm i^b$ on the twist average. At eight the twist
power acts by the two signs of $V$. In particular
$u_{60}$ is integral. Use $z_{60}=0$, since $b_{60}=0$.
The Gram matrix at this mode is the table of
Section~\ref{sec:octmultifour} for $x,z,2u$ with
$b=c_{60}$ in the entries $u^2,xu$ only. This follows
by the same two-sign calculation, since $PCW_{60}$
is on the first level.

In the second profile put $u_5=q(QW_5)_Z$. Here the
masses through levels one, two and three are
$t,2t-v,1$ respectively, and $QW_5$ is supported on
$P$ by Section~\ref{sec:oct60gram}. The tuple at four
is $(u_5,0)$ and at eight all entries vanish. Use the
following sums over $P$ off induction, from the first
Gram matrix at twist one in that section, subtracting
induction. Write $N=N_5$.
\[
\begin{array}{c|ccc}
   q^{-2}\text{ sum}&x_5&z_5&u_5\\ \hline
   x_5&4(t+r)-8r^2 &8r(1-v)&8r(1-N)\\
   z_5&&8(2t-v-v^2)&8v(1-N)\\
   u_5&&&8(1-N^2)
\end{array}
\]

In both cases use the row tests of
Section~\ref{sec:octmultifour}, including
\eqref{eq:80par} through sixteen, the rotation valuation
bounds and the extra local ratio on induction. For each
mode store the full symmetric Gram matrix on $x,z,u$,
subtracting the contributions of the chosen row orbits,
and require the remainder to be positive semidefinite
by the principal minors. Indeed a signed row orbit of
size $s$ contributes $s$ times the outer product of the
three coordinates of a representative, as translation
gives the same signs on these three coordinates.

\subsection{The active columns}

The active modes for $V$ are $8,40,60$ in the first
profile and $8,24$ in the second. Write $m_d$ for
the primitive mass at each, and $u'_d=u_d$ except
for $u'_{60}=2u_{60}$ in the first profile. Then
$L=64V$ has entries
\[
   L_{A_g,A_h}=64\delta_{g,h}-16\sum_d m_d\chi_d(g+h),
   \qquad
   L_{Z,A_g}=\tfrac14\sum_d u'_d\chi_d(g)
\]
off induction in the latter formula. All sums here are
over active modes.

Extend the divisibility test of
Section~\ref{sec:octmultifivepair} to the subgroup $H$
on which all active characters agree. Namely define $w$
as there using this $H$ and the eight local ratios
$\lambda_k(Y)=C_{Y,A_k}/c_Y$. Require
$2^{\max(0,8-\lfloor w/4\rfloor)}$ to divide the
sum in the second formula for each $g$. The proof
is unchanged, since a difference of two induction
vectors with the corresponding common sign is fixed
by $V$.

Use the row enumeration with the active $u_d$ first,
including also $u_5$ after these in profile two. Keep
rows meeting any one of these columns. In the multiset
recursion complete the columns in the indicated order,
choosing rows with nonzero coordinate until its squared
norm is exhausted. All tests use a whole signed row
orbit, counted up to translation and sign, with
repetitions allowed.

For each active mode choose the least binary $h>0$
such that $\chi_d(h)$ differs from all other active
signs there. Put $e_g=e_{A_g}$ and $w_d=e_0+\chi_d(h)e_h$.
Then $Vw_d$ vanishes off induction except on the support
of $u_d$. As soon as this column is complete require
\[
              e_0^tL\operatorname{diag}(f)Lw_d
                              \equiv0\pmod{4096}
\]
for all eight local ratios and
$f(Y)=|(R_m)_{Y,0}/c_Y|^2$, $m=2,4$, by
Lemmas~\ref{lem:localadjoint} and~\ref{lem:localadjacent}.
Indeed $D_2(-1)$ commutes with the local group, so we can
pass from $R_m$ to $CT_2^m C^{-1}$ by conjugating
the whole test by this signed permutation.

In profile two also require contact at three on the
support of $U_8$. The bound is verified by the tag-zero
method of Section~\ref{sec:octmultifivecontact}, with
the mass on the last list at five taken to be
$t-v=1/16$ as allowed in Section~\ref{sec:octmultibase}.
The \rankfile{checks/octmultifiveblocksbound.py}{verifier} uses a single interval from $.1350105$
to $1/7$ and the stated margins. Apply
\eqref{eq:mfoproj}, with the radical, valuation and
contact tests of Section~\ref{sec:octmultifiveodd}
on the first column. There is no angular test in
this profile.

\subsection{The last column of the second profile}

It remains to choose the rows with $u_5\ne0$ that
were not already used. Put $M=256Q$ and
\[
             w'=(W_0+W_5)/2=\sum_{g=0}^3 e_g.
\]
Then $Vw'=w'$, so $Q^{-1}w'=Qw'$.
Off induction $Mw'$ is supported on the rows
with $u_5\ne0$. On $P$ we have
\begin{align*}
 M_{A_g,0}&=32+32\chi_{12}(g)+16\chi_{60}(g)+24\chi_5(g),\\
 M_{Z,A_g}&=u_{12}\chi_{12}(g)+u_{60}\chi_{60}(g)+2u_5\chi_5(g)
                         \qquad(Z\text{ off induction}).
\end{align*}
These follow from the fourth rotation coefficients.
The other four modes give no entries on $P$, by
Section~\ref{sec:octmultifour}. As with $L$, one
can use these entries also with the indices interchanged.
Indeed $R_4$ is symmetric and commutes with the symmetric
involution $D_2(-1)$.

For $f=\lambda_1,\lambda_2,\lambda_4$ impose
\begin{align*}
   e_0^tM\operatorname{diag}(f)Mw'&\equiv0\pmod{2^{16}},\\
   e_0^tM\operatorname{diag}(f^2)Mw'
        &\equiv16\big(e_0^t L\operatorname{diag}(f)w'\big)^2
                                                   \pmod{2^{17}} .
\end{align*}
These are integrality and the adjacent congruence of
Lemma~\ref{lem:localadjacent}. In the congruence use
$Vw'=w'$ and sum over the four induction columns of
$w'$. Entrywise squaring reduces to ordinary squaring
of the sum modulo two. The possible signed conjugation
above also respects the congruence modulo two. The
right side needs only induction entries of $L$.

In the four assignments with
$X_{60}=X_{40}=X_{24}=X_{120}=Y_{60}=0$ and
$Y_{24}\ne0$ the \rankfile{checks/octmultifiveblocks.cc}{verifier} imposes the first congruence
also for $f=\Gamma_{00},\Gamma_{10}$ at parameter two.
Both indices refer to induction labels in binary order.

For efficiency at this final step we only subtract
the Gram contributions at five. Group candidate orbits
by these six entries and by their contributions
on the left sides of the two tests modulo $2^{17}$,
using one representative per group. This suffices
because both tests are additive in the row orbits and
the other Gram bounds are omitted at this step.
For the same reason this final search need only be run
once for each remaining Gram matrix at five and tuple of
residues of the contributions already chosen.
After scaling the induction entries by $64$, the arithmetic
in the rotation ratios uses at least twenty bits of
precision over the power basis of $\zeta_8$. Indeed these
entries use a right shift of twelve bits from precision
thirty-two. For off-induction entries obtained directly
from the integer tuples, removal of the common valuation
less than six costs at most eight bits. These precisions
suffice for the largest modulus $2^{17}$.

The two profiles account for $256,204$ assignments respectively,
with $150368,439396$ candidate row orbits summed over these
assignments. The counts on completing each column are
\[
\begin{array}{c|r|rr}
  \text{profile}& d&\text{tested}&\text{retained}\\ \hline
  1&8&4570016&384\\
   &40&4096&0\\ \hline
  2&8&16870852&19952\\
   &24&4485488&12720\\
   &5&34856248&0
\end{array}
\]
In profile two the test on the first column includes
$2244$ rejections by the projection with contact, and
the last count uses the grouping just described.
The largest recursion counts in a single assignment
are $749049$ for rows and $10165897$ for multisets.
Neither profile survives. The $728$ assignments left
lie on seven profiles and $33$ orders, proving
Proposition~\ref{prop:octmultifiveblocks}.%

\section{Angular cost at conductors twelve and eight}
\label{sec:octmultifiveangular}

\begin{proposition}\label{prop:octmultifiveangular}
At most $632$ assignments of
Proposition~\ref{prop:octmultifiveblocks} can occur.
\end{proposition}

Use the standard library with
\rankfile{checks/octmultifiveangularbound.py}{\nolinkurl{checks/octmultifiveangularbound.py}} and
C++17 with assertions enabled for
\rankfile{checks/octmultifiveangular.cc}{\nolinkurl{checks/octmultifiveangular.cc}}.
Consider the profile
\[
 t=v=1,\qquad r=-3/8,\qquad
 a_d+b_d=1,\qquad
 b_{12}=b_8=b_{120}=1/2,
\]
with the other $b_d$ zero. We use the assignments with
$Y_{12}X_{24}X_{40}\ne0$. The check gives
\[
 |Y_{12}|=|X_{60}|=1/2,\qquad |X_{24}|=|X_{40}|=1,
\]
with the other $X_d,Y_d$ at even conductors zero.
The dyadic level is sixteen. Keep the parameters indexed
by conductor, but use binary indices everywhere else,
in particular on $W_i$ and $J_i$. The order of indices
corresponding to $12,60,8,40,24,120,5$ is
$1,5,2,6,3,7,4$.

Write $P$ for dyadic twist one, $P_*$ for odd twist
one, $C=S_2$, $R=CT_2^2 C^{-1}$, $Q=R^2$, $V=Q^2$.
Use the unnormalized columns
\[
              U_1=QW_1,\qquad U_2=VW_2,\qquad U_7=VW_7 .
\]
They have distinct signed diagonal types $\eta_i$,
are supported on $P_*P$ off induction and have squared
norm eight, by Section~\ref{sec:octmultifour}.
Put $p_i'=\widehat p_i$ in binary notation. Then
\[
                p_i'=\sum_Z (U_i)_Z p_Z
                        \qquad(i=1,2,7)
\]
by moving the lower unipotent across $S$.

\subsection{The required cost}

Put $e_i=W_i/\sqrt8$ and take the projected vectors
$P_*P S e_i$ at the seven nonconstant modes.
At mode two subtract $PC e_2/3$ from this vector.
The squared norms are bounded in the indicated order by
\[
      (B_i)_i=(1/24,1/60,1/36,1/40,1/24,1/240,1/16).
\]
Indeed use \eqref{eq:mfpsquare}. At five the dyadic
squared projection is $(t+r)/2$. At eight the odd
Weyl product compressed to odd twist one on the trivial
odd type has spectrum in $[-1/3,1]$ by \eqref{eq:mbrays}.
Thus the shifted operator has norm at most $2/3$, giving
$(2/3)^2 a_8/8=1/36$. This subtraction does not change
the entries on induction, since $X_8=0$.

Let $\mathcal U$ be the union of the supports of $U_1,U_2$.
We check below that $CW_2$ is zero on $\mathcal U$.
Set
\[
     a_i(Z)=(S W_i)_Z=\sum_g\eta_i(g)g(p_Z),\qquad
     \lambda_4=10/9,\qquad \lambda_i=1\quad(i\ne4).
\]
The trivial coefficient vanishes off induction. By the
norm bounds and Parseval,
\begin{align}
  \sum_i\lambda_i(p_i')^2+
       \frac18\sum_{Z\in\mathcal U}\sum_i\lambda_i a_i(Z)^2
       &\le\sum_i\lambda_i B_i=163/720,\label{eq:mfangular}\\
        \frac18\sum_i a_i(Z)^2&=\sum_g g(p_Z)^2
                 \qquad (Z\in\mathcal U).\nonumber
\end{align}
The indices $i$ in these sums are nonconstant.

The three inequalities checked by the \rankfile{checks/octmultifiveangularbound.py}{Python verifier} are
\begin{gather}
      -p_1'>.119,\qquad -p_2'>.092,\nonumber\\
      \sum_i\lambda_i(p_i')^2+2(p_1')^2+2(p_2')^2>163/720 .
      \label{eq:mfangularcost}
\end{gather}
For the third, let $w_i=\lambda_i+2[ i\in\{1,2\}]$ and
replace the squares by $-2q_i p_i'-q_i^2$ using the positive
entries of \rankfile{checks/octmultifiveangularbound.py\#L9}{\texttt{TANGENT}}. This gives in all three cases
a linear inequality $\sum_i d_i p_i'>b$. Under its negation
add $c(\sum_i d_i p_i'-b)$ with $c\ge0$ in the lower-bound
tests of Section~\ref{sec:octmultifivepair} before division
by eight. The constants for each test in order are
$x',y',c',l,x,y,t',c,r_1,\ldots,r_7$ on scale $10^7$.
Here $c'$ is the multiplier in the preliminary test
for $z_0>l+2^{-440}$, and $c$ is for the single interval
$[l,1/7]$. Use the same endpoint comparisons, root
enclosures and margin $10^{-8}$ as there.
We will contradict \eqref{eq:mfangularcost} by proving
\begin{equation}\label{eq:mfangularaim}
        \frac18\sum_{Z\in\mathcal U}\sum_i\lambda_i a_i(Z)^2
                          \ge 2(p_1')^2+2(p_2')^2 .
\end{equation}

\subsection{Enumeration of the three columns}

Use the row coordinates and tests of
Section~\ref{sec:octmultifour}, including the complete
three by three Gram matrices and divisibility by the
common sign test of Section~\ref{sec:octmultifiveblocks}.
In that test $w=12$ for the active modes $2,7$ of $V$.
Keep the rows with at least one of $u_2,u_7,u_1$
nonzero, enumerating these three coordinates first,
in the order given. These are the entries of
$32 U_2,32 U_7,32 U_1$.

In the multiset recursion, complete each of these
columns before moving to the next, as in
Section~\ref{sec:octmultifiveblocks}. Once column $i$
is complete take
\[
 (L_2,L_7,L_1)=(V,V,Q),\qquad
 (w_2,w_7,w_1)=(e_{A_0}+e_{A_1},e_{A_0}-e_{A_1},
                                      e_{A_0}+e_{A_2}),
\]
where $e_{A_g}$ is a coordinate vector.
Use the following conditions with $D_f=\operatorname{diag}(f)$,
by Lemmas~\ref{lem:localadjoint} and~\ref{lem:localadjacent}.
Use all eight ratios $C_{Z,A_g}/c_Z$ with $c_Z=C_{Z,0}$
and all adjoints $\Gamma_{gh}$ on induction indices
for the rotations of parameters $2,4,8$.
\begin{align*}
     e_{A_0}^tL_i D_f L_i^{-1}w_i&\text{ is integral at two},\\
     e_{A_0}^tL_i D_{f^2} L_i^{-1}w_i
           &\equiv (e_{A_0}^tL_i^2 D_f L_i^{-2}w_i)^2\pmod2 .
\end{align*}
The common signed conjugation by $D_2(-1)$ is harmless
as in Section~\ref{sec:octmultifiveblocks}.
Here $L_i^{-1}w_i=L_iw_i$ and $L_i^2 w_i=w_i$.
In the case $i=1$ we have
$Qw_1=w_1+(U_1-W_1)/4$.
The only needed entries of $Q$ are on $P$, where
\[
 Q_{0,A_g}=(1+\eta_4(g)+\eta_5(g))/8,\qquad
 Q_{0,Z}=(U_1)_Z/8\quad(Z\text{ off induction}).
\]
These follow from the fourth rotation coefficients as in
Section~\ref{sec:octmultifiveblocks}. The \rankfile{checks/octmultifiveangular.cc}{verifier} uses
$256L_i$, thus moduli $2^{16},2^{17}$ with the same
precision as there. At completion of $U_7$ repeat the
two-column multiset tests of
Sections~\ref{sec:octmultifivepair} and~\ref{sec:octmultifivecontact},
using the parameters of this profile. No contact
hypothesis is imposed.

If a self-dual position has negative indicator, impose
\eqref{eq:80par} through eight after dividing the row
by two. Indeed the ordinary signs are positive by
Proposition~\ref{prop:octmultipositive}. Pick symmetric
self-dualities on all ordinary objects. The proof of
Lemma~\ref{lem:rotationparity} gives even multiplicity for
each individual rotation eigenvalue on a negative label.
These multiplicity columns are duality invariant by
Fourier inversion on the indicator columns, choosing
the same roots on each dual pair. Removing odd factors
preserves evenness on negative labels by
Corollary~\ref{cor:rotationlocal}. Thus inversion in
\eqref{eq:80par} applies also to half these columns.
Only a failure of this extra test is used.

Here are conventions on the signs of an orbit.
Signed diagonal permutations take a column position
$Z$ to $\pm Z'$ with $g(p_Z)=\pm p_{Z'}$ for the induced
$g\in G$. Thus the ordinary signs of an entry of type
$\eta_i$, up to one common sign, are the products of
$\eta_i(g)$ with the signs of $g(p_Z)$.
Use $n=v_2(64p_Z)=v_2(64c_Z)$ by
Lemma~\ref{lem:localentry}. For $n=0$ the only possible
signature, up to overall sign, is $\eta_5$ by the
test of Section~\ref{sec:octmultifivepair}.
Use a mask $m=\sum 2^k$ recording the nonconstant
types $k$ allowed by the signed stabilizer of a row.
These are the $\eta_k$ having the prescribed sign
on every translation preserving the row up to sign.
For a row orbit of multiplicity one this also
restricts $p_Z$, since all the signed stabilizer
elements then fix the label with the indicated sign.
Discard a multiset if such a row has $n=0$ and
its mask omits type five.

For integer $n=1$ use the projected lists of
Section~\ref{sec:octmultifiveodd} for $z=64p_Z/2$,
with the specified mask on the radical components
of $z$. The same statement applies in signed
coordinates, allowing the overall sign. The check
gives the following facts for masks $18,20,60,84,150$.
All signatures are characters up to sign. At mask $18$
and signature $\eta_1$, $16\mid J_1(z)$ and
$J_4(z)\equiv4\bmod8$. For signature $\eta_2$,
\[
       J_4(1/z)\equiv4\bmod8,\qquad
       J_2(1/z)\equiv4\bmod8\quad\text{unless }m=60 .
\]
At $m=84$ in this last signature we also have
$16\mid J_0(1/z)$, where $J_0$ is four times the
rational coefficient. On the lists for $\beta=64p$
we have $8\mid J_2(1/\beta),J_7(1/\beta)$.
These tests are unaffected by odd scalar multiples.

The check tests $96$ assignments, with $26112$ candidate
row orbits in total. Of the completed multisets, $62064$
are discarded by the multiplicity-one signature test.
The rest give the following counts. Call a column marked
if it has a row with $n>0$, orbit size $s$ up to sign
and multiplicity $l>1$ with $sl=8$.
\[
\begin{array}{lr}
 \text{neither marked, disjoint supports}&18288\\
 \text{neither marked, identical supports}&480\\
 \text{only }U_1\text{ marked}&1088\\
 \text{only }U_2\text{ marked}&4048\\
 \text{both marked}&256
\end{array}
\]
The maximum numbers of calls in the row and multiset
searches are $40000$ and $777563$. The check gives the
following information on every multiset counted here.
\begin{enumerate}
\item $CW_2$ vanishes on $\mathcal U$. The supports
of $U_1,U_2$ are disjoint or identical, and each
column has constant absolute value on its support.
This is either two on two labels in a row orbit of
multiplicity one, or one on eight labels. Identical
supports have size eight.
\item On either column of absolute value one, every
self-dual label has positive indicator by the extra
test. For $l>1$ and $n>0$ we have $n=1$ and either
$s=4$, $m=150$ or $s=2$ with $m=18$ at $U_1$
and $m=20$ at $U_2$. On a common support $s\ge4$.
\item On a marked column, $U_7$ is zero or has
absolute value one throughout. At $s=2$ it is zero,
and the support is disjoint from the other column.
For marked $U_1$ all the $x$ coordinates vanish
except $|x_4|=4$, and all the $z$ coordinates except
possibly $z_1$ vanish. For marked $U_2$ with $U_7$
absent we have $|x_4|=4$.
\end{enumerate}
Here and below $s,l$ refer to the recorded complete
row, not to a partial projection of it.

\subsection{A transitive support at conductor twelve}

Suppose $U_1$ is marked and its support $E$ is
transitive under the actual signed diagonal
permutations. We show this is impossible.
Set $A=U_1$ and let $B$ be the vector on $E$
of entries $32c_Y$, thus of absolute value one
and signed type $\eta_4$. Put $W=W_4$ and
$\gamma_g=64c_{A_g}$. For any $T$ in the vacuum
block take $f(Y)=C_{T,Y}/c_Y$ there. Apply
integrality at two of $Q D_f Q^{-1}$ to $w_1$,
reading the vacuum coordinate. It gives
$C(B+d)$ integral at two, with $d$ on induction,
\[
                 d_g=(2+16[ g\in\{0,2\}])/\gamma_g .
\]
Indeed the term of $Y\in E$ in the sum uses
$(U_1)_Y^2/32$. Both columns are supported in the
vacuum block.

For the $32$ relevant assignments the check gives
$d+2W$ in the $\mathcal O$-span modulo $64$ of
the columns $w(hx)$ for $x$ in the order and $h\in G$.
Here $w(b)$ has entries $g(b)$ on induction. This is
a span test on $64$ coordinates modulo $64$, expanding
each of the eight entries in the integral basis.
Thus $CD$ is integral at two for $D=B-2W$.
Indeed $Cw(x)$ is integral by odd Weyl removal,
and translating the input preserves this property
by signed permutation. The column bound on induction
allows the modulus $64$. Moreover $CD$ is rational by
its trivial dyadic type, and integral away from two.

We claim $RB=B$. On upper fixed vectors of trivial
dyadic type put $K=PCP$ and let $J$ project to the
first level, that is, the part on which $C$ gives
only twists of order dividing two. Then
\[
                  2K^2=K+J,\qquad KJ=K .
\]
In fact $C$ is self-adjoint on this type and
$K^2$ measures the projection of the image by $C$
to twist one. The odd twist moments all equal the
expectation of $C$ by Bruhat. Averaging them gives
the difference of masses at $1,-1$, proving the
identity by polarization. The projection $J$ is
the average of the even lower unipotents and preserves
the given subspace, since upper translations preserve
the even parameters under the change of variable
$m\mapsto m/(1-mx)$. The second identity follows
also from the first and $0\le K^2\le J$.

Now $JW=W$, $\langle W,KW\rangle=-3$ and
$\langle B,KW\rangle=2$.
By transitivity $KD$ on $E$ is an integer times $B$.
Hence $\langle B,KB\rangle/8\equiv1/2\bmod1$.
The eigenvalues of $K$ are in $\{1,-1/2,0\}$, and
the lower endpoint is impossible by the nonzero cross
term. Thus the value is $1/2$.
The integral vector $F=KD-W$ is disjoint from induction
and $E$. For $s'=\|F\|^2$ the identities give
\[
 s'=\|JB\|^2/2\le4,\qquad
 \langle F,KW\rangle=-1,\qquad
 \langle F,KF\rangle=1+s'/2.
\]
Consequently $s'>2$, as equality at two would give
$KF=F$.

If $s'=3$, the squared norm of $CD$ outside the two
phases $\pm1$ is $8-2s'=2$. There are exactly two
nonzero entries there since $CD$ is integral. Any
occupied primitive sixteenth phase requires at least
two entries, since $CD$ has odd type $\eta_4$ and
only types $2,7$ contribute to the vacuum column
there, with different odd restrictions. The diagonal
at three moves such a phase to its negative. At
orders four and eight all diagonal permutations
preserve each phase, so a singleton would force the
signed type $\eta_4$ on that label. This is impossible
since $CW$ vanishes there. In both arguments we use
$c_Y\ne0$ in the block. Thus the two entries would
be on one common nonreal phase, contradicting reality
of the first twist moment. We have proved $s'=4$,
hence $JB=B$ and $RB=B$.

Put $y=Y_{12}$. We have
\[
             R(W_1-A)=-2\mathrm i y(W_1-A).
\]
Indeed this is the second dyadic level of that mode,
where the two possible eigenvalues are $\pm\mathrm i$.
The expectation $-\mathrm i y$ on the whole normalized
mode attains the bound on the imaginary part.
Now apply integrality of $R D_f R^{-1}$ to the
integral vector $(W_1-A+W_0+B)/2$ at the vacuum.
On induction and on $E$ respectively the zeroth row of
$R$ is
\[
       (1+\eta_4-\mathrm i y\eta_1)/8,
              \qquad \mathrm i y A/8 .
\]
The latter uses the vanishing $z$ coordinates above.
This gives $C(B+2\mathrm i y A+d')$ integral at two,
where
\[
           d'_g=(6+4\eta_4(g)+4\mathrm i y\eta_1(g)
                        +8\mathrm i y\eta_5(g))/\gamma_g .
\]
The same span check gives $d'+2W$ as before. Subtracting
$CD$ proves integrality of $CA=T_2^4 CW_1$ at two.
The entries of $CW_1$ are therefore in $\mathrm i\Z$
by diagonal type and integrality away from two.
Its squared norm on $P$ is one, so there is a singleton
$T$ there. Its signed type must be $\eta_1$, giving
$c_T=(CW_1)_T/8$. On $E$ the row of $C$ at $T$ is
a multiple of $A$ by transitivity. Since $(CA)_T=(CW_1)_T$,
this gives $C_{T,Y}/c_T=\pm1$ for $Y\in E$.
This contradicts geometric congruence with
$c_Y/c_0$, which has valuation one.

\subsection{A transitive non-self-dual support at conductor eight}

Suppose $U_2$ is marked and its support $E$ is
transitive and consists of non-self-dual labels.
We show that the ordinary entries of $U_2$ are balanced
on this orbit.

First take a primitive sixteenth phase $k=3,5$ and
the vectors $v_k,w_k,s_k,t_k$ for $8,120$ in
Section~\ref{sec:octmultifivecontact}. The check
there on primitive entries gives half-integrality
of $v_k,w_k$. We claim that at every position $T$
with $v\ne0$, omitting the subscript $k$ and using
the letters for entries, we have
\[
                   s=v,\qquad w=t=0 .
\]
Indeed the positive tags give $\ell_8>.60179$ and
$\ell_{120}>.76241$. The table of inner products
and the lower bound $-1/3$ on the other inner products
at eight give $\langle v_k,s_k\rangle>.87$.
The nonzero $v$ have absolute value one or $1/2$.
If $st\ne0$, the unit calculation in that section
gives $|t|\ge3|s|$ and at least two positions by
the distinct odd types. Thus $|s|\le1/(3\sqrt2)$.
If $s\ne0$ and $t=0$, then $w=0$ by comparison of
the valuations of $c_T,p_T$ in the case of two
half entries, and $s/v$ is a reciprocal of a signed
odd integer. Thus every contribution is at most $v^2$,
a mixed pair loses at least $1/2-1/(3\sqrt2)$, and
any other failure of the claim loses at least $1/6$.
This proves the claim.

In particular $p_T=v/(8\sqrt2)$ is a unit at every
odd prime. Each odd local group fixes $T$ positively,
since its block is a singleton by integrality of the
primitive idempotent and it has odd twist one.
For $Y\in E$ let
\[
                L(Y)=S_{T,Y}/p_T .
\]
These are algebraic integers with zero residue at
two. Indeed $T$ is in the vacuum block at two and
$n=1$ on $E$.

Choose signed translates $D_gY$ of a representative
in $E$ oriented to have $U_2(Y)=1$. Here we allow
all lifts of $g$ in the diagonal group. The kernel
on $G$ permutes labels without signs by positivity
of $p_Z$, and contains duality. Thus the number of
its orbits in $E$ divides four, and it is a multiple
of $s$. The possible types on the kernel invariants
form a coset of the characters of the resulting
quotient of $G$, containing the types observed in the
row. This follows by restricting to the subgroup
preserving the kernel orbit of $Y$, with the sign by
which it acts. At $s=4$ the mask is $150$. At $s=2$
the row has the two types $2,4$. The resulting
four-element cosets containing them have masks
$60,84,150$ after omission of the trivial coefficient.
If only two types occur, we may enlarge to mask $60$.

By the signature test, imbalance requires the
signature $\pm\eta_2$. Average $L(D_gY)$ over the
lifts of $g$ and write the result as $L_g$.
By the odd stabilizer of $T$ only types zero and
two occur. Also $S U_2=T_2^8 S W_2$ gives the
coefficient at type two exactly $-1$. By Galois
symmetry
\[
                  L_g=-\eta_2(g)+a\sqrt2 .
\]
Indeed $p_T$ transforms with type two, so the
constant term of the averaged numerator is rational.
The constant term here vanishes except possibly at
mask $84$. In that case the kernel orbits have
size two, so $2a\in\Z$ by the ring of integers of
$\Q(\sqrt2)$. If $|v|=1$, the average is unnecessary.
In fact each kernel diagonal preserves the phase,
and the singleton in the support of $v_k$ is fixed
positively. Then $a\in\Z$ and the formula contradicts
zero residue. We may assume $|v|=1/2$.

Use $f(Z)=S_{T,Z}/p_Z$.
The vacuum entry of $V D_f V w_2$ is integral at two,
so multiplying by $32$ gives
\[
 16 f(0)+\sum_g(1+\eta_5(g)) f(A_g)
       +\sum_{Z\in E}(1+(U_2)_Z(U_7)_Z) f(Z)
                                            \equiv0\pmod{32}.
\]
Here and below the $0$ argument denotes $A_0$.
The first two terms vanish modulo $32$, since
$f(A_g)=8v\eta_2(g)/(\sqrt2 g(\beta))$
and $8\mid J_2(1/\beta),J_7(1/\beta)$.
On the signed translates $U_7$ is $\delta\eta_7$
for $\delta=0,\pm1$, with $\delta=0$ at $s=2$.
Use $z=32 p_Y$ in the chosen orientation.
The last sum is
\[
        8v\big(-J_2(1/z)-\delta\sqrt{15}J_7(1/z)
                                     +a J_0(1/z)\big).
\]
Indeed the kernel average is sufficient since $p_Y$
and the two columns transform through $G$.
There is no term with $a\delta$.
At masks $84,150$ this contradicts the stated
residues. Even when the first two terms in parentheses
both have valuation two, their sum has valuation
$5/2$, since $1\pm\sqrt{15}$ has valuation $1/2$.

At mask $60$ we instead use $s=2$ and $c_Z=\pm1/32$
on $E$, given by the single coordinate $x_4$.
Write $B$ for $32c_Z$ on $E$, zero elsewhere.
We claim $VB=B$. As for the fourth rotation, using
the local ratio $C_{T',Z}/c_Z$ for arbitrary $T'$
in the vacuum block in the last integrality test
gives $C(B+d)$ integral at two, now with
\[
             d_g=(32[g=0]+2+2\eta_5(g))/\gamma_g.
\]
On primitive sixteenth phases $Cd$ is integral at
two. In fact
\[
 \gamma_g=8-3\eta_4(g)+4\mathrm i X_{60}\eta_5(g)
             +2\sqrt2(X_{40}\eta_6(g)+\mathrm i X_{24}\eta_3(g)).
\]
In the character expansion of $1/\gamma_g$ all
coefficients are integral at two, by the geometric
series about $-3\eta_4$. Those with the second binary
bit set are divisible by $2\sqrt2$. Hence the
coefficients of $d$ at $2,7$ are divisible by four.
Only $CW_2,CW_7$ contribute there and their entries
have valuation at least $-3/2$.

Thus $CB$ is integral on the primitive phases,
by rationality and integrality away from two.
Each occupied phase requires at least two nonzero
entries by the odd types as before. The squared
norms agree at the four primitive phases in each
class modulo four. Indeed by upper invariance and
trivial dyadic type the twist moments are unchanged
on replacing the parameter $m$ by $m/(1-mx)$ for
odd denominator. For $m$ odd or twice odd this
gives all parameters on the same layer. In Fourier
inversion at a primitive index both sums vanish,
leaving only multiples of four. Thus any occupied phase
would consume the full squared norm eight, impossible
since $|\langle B,C W_4\rangle|=2$ and $W_4$ has
no primitive component. This proves the claim.

Finally apply $V D_f V$ at the vacuum to the integral
vector $(B+U_2)/2$, using again $f(Z)=S_{T,Z}/p_Z$.
Here $V(B+U_2)=B+W_2$. Up to a sign on the second term
the result is
\[
       \frac{v}{2\sqrt2}\sum_g
              \frac{8[g=0]-\eta_2(g)-\eta_7(g)}{g(\beta)}
                   \quad\pm\quad
       \frac{v\sqrt5}{2\sqrt2} J_4(1/z).
\]
The first term is integral at two and the second
has valuation $-1/2$. This proves balance.

\subsection{Balance and the cost inequality}

Let $\boldsymbol\nu$ be the second-indicator vector of
the center. Then $Q\boldsymbol\nu=\boldsymbol\nu$
as in Lemma~\ref{lem:octmultiparity}. Indeed modulo
sixteen the upper unipotent of parameter four and
the lower one of parameter $-2$ commute up to $9I$,
whose diagonal fixes the vacuum. Thus $ST^2S e_{A_0}$
is supported on $T_2^4=1$, which suffices by the
indicator formula. Consequently
$\boldsymbol\nu\cdot U_i=0$ for $i=1,2$, since
the induction signs are positive. The self-dual
part of each column is therefore balanced, meaning
that the positive and negative squared norms agree.
For absolute value one this uses the extra row test,
and for absolute value two the two positions are
self-dual with the same indicator by
Corollary~\ref{cor:rotationparity}.

Partition each remaining support into actual orbits.
For $n=0$ the signature $\pm\eta_5$ gives balance.
For $n>0$ the orbit size is a multiple of $2s$
by duality, so the only possibilities are four
and eight by the row check. Size eight was treated
in the two preceding subsections. Size four requires
$s=2$, with mask $18$ or $20$. In particular these
orbits occur only with disjoint supports. The two
pairs are dual pairs and the signed stabilizer of
each pair is the one read from the row. Thus only
the two indicated types occur on $p_Z$.

In this last case, if the signs fail to balance,
the signature must be $\pm\eta_i$ on the orbit
in $U_i$. Write the signed $z$ as $x\sqrt d+y\sqrt5$,
where $d=3,2$ according as $i=1,2$. We have
$|x|\sqrt d>|y|\sqrt5$. Both coefficients are nonzero.
For $d=3$ this also follows from $J_4(z)\equiv4\bmod8$,
and for $d=2$ the lone radical would have nonintegral
valuation. The invariant ideal of $z$ gives a
positive norm-one unit
\[
     \frac{x\sqrt d+y\sqrt5}{x\sqrt d-y\sqrt5}
           =a+b\sqrt{5d},\qquad a>1,\qquad a,b\in\Z .
\]
For $d=2$ the first possible $a$ is $19$.
For $d=3$, $x$ is divisible by four and $y$ is
odd at two by the residue test. Then
$b=2xy/(3x^2-5y^2)$ is divisible by eight,
so $a\ge31$. These small bounds follow at once
from $a^2-5db^2=1$. Thus at every such position
\[
       \frac{a_4(Z)^2}{a_i(Z)^2}
                   =\frac{5y^2}{d x^2}
                   =\frac{a-1}{a+1}\ge9/10.
\]

We finish by proving \eqref{eq:mfangularaim}.
On a union $H$ of actual orbits the unweighted
cost on the left is $8\sum_{Z\in H}p_Z^2$, by
Parseval and the signed permutation action.
Suppose first the supports are disjoint. For each
$i=1,2$ use the balanced part as one set $H$ and
the remaining four-position orbits as separate sets.
For $r_H=\|U_i|_H\|^2/8$ and
$b_H=\sum_{Z\in H}(U_i)_Z p_Z$, the weighted cost on
$H$ is at least $2b_H^2/r_H$. On the balanced part
this follows by Cauchy--Schwarz on the larger of the
two contributions of opposite signs, since $p_Z>0$.
On a remaining orbit use
$\lambda_4 a_4^2\ge a_i^2$ and
$8b_H=\sum_{Z\in H}(U_i)_Z a_i(Z)$, the latter by
signed translation. Summing gives the desired
inequality since $\sum_H r_H=1$ for each $i$.

On identical supports both columns are balanced
and orthogonal, with entries of absolute value one.
Each of the four sign pairs therefore occurs twice.
The positive and negative parts of
$p_1'U_1+p_2'U_2$ each have squared norm
$4((p_1')^2+(p_2')^2)$. Its pairing with the vector
of $p_Z$ is $(p_1')^2+(p_2')^2$, so Cauchy--Schwarz
on the positive part again gives \eqref{eq:mfangularaim}.
This contradicts \eqref{eq:mfangularcost} by
\eqref{eq:mfangular}, proving
Proposition~\ref{prop:octmultifiveangular}.%

\section{The ratio of the two vacuum columns}
\label{sec:octmultifivenorm}

\begin{proposition}\label{prop:octmultifivenorm}
At most $232$ assignments of
Proposition~\ref{prop:octmultifiveangular} can occur.
\end{proposition}

Use \rankfile{checks/octmultifivenorm.cc}{\nolinkurl{checks/octmultifivenorm.cc}} with C++17 and
assertions enabled. We take three profiles with
\[
 t=7/8,\qquad v=3/4,\qquad X_8=0,\qquad Y_8=-1/2,
 \qquad a_d+b_d=1
\]
at all six even conductors. Their parameters are
\[
\begin{array}{c|rrrrrr|r}
 & b_{12}& b_{60}& b_8 & b_{40}&b_{24}&b_{120}&r\\\hline
 1&0&1/4&1/2&0&1/2&0&-3/8\\
 2&1/2&0&1/2&0&0&1/2&-1/8\\
 3&0&1/2&1/2&0&0&1/2&-3/8
\end{array}
\]
With $C=S_2$ and $V=CT_2^8 C^{-1}$, take
$U_i=VW_i$, $U_j=VW_j$ in binary notation, where
$i=2$ and $j=3,7,7$ respectively. Use $\eta_l$
for the binary character and $H=\ker(\eta_i\eta_j)$.
Write $e_g$ for the vector at $A_g$, $I$ for the
induction labels, $c_Z=C_{Z,0}$ and
\[
            f_Z=p_Z/c_Z
\]
on the geometric vacuum block at two. We extend by zero
off this block. By Section~\ref{sec:octmultifour} this
function belongs to the local character algebra.
For $D_f=\operatorname{diag}(f_Z)$, we have at two
\begin{equation}\label{eq:mfnmom}
         V D_f V\text{ integral},\qquad
         V D_f^2 V\equiv D_f^2\pmod2 .
\end{equation}
Indeed apply Lemma~\ref{lem:localadjacent} at eight.
Here $T_2^{16}=1$, and the common conjugation by the
signed permutation $D_2(-1)$ can be removed, since
$V$ commutes with this permutation. It suffices to use
entries between labels of dyadic twist one.

\subsection{Two kinds of support}

Repeat the enumeration of Section~\ref{sec:octmultifiveangular}.
Choose first the two active columns at eight, in order
$i,j$, followed in the row search by any active columns
at four in the order $12,60$. Use the same Gram and
common-sign conditions. If the test in
Section~\ref{sec:octmultifivepair} gives no signature at
$n=v_2(64p_Z)=0$ off induction, remove such rows.
The multiset search completes just the first two columns.
Use their integral and adjacent tests as there, with
$e_0+e_1$ and $e_0-e_1$ respectively. In all three
profiles the test of tag zero in
Section~\ref{sec:octmultifivecontact} requires the
support of $U_i$ to meet induction at three.
Use the first-column projection test
\eqref{eq:mfoproj} and the accompanying angular,
contact and radical tests from
Section~\ref{sec:octmultifiveodd}. After completing both
columns include the coupled tests of
Sections~\ref{sec:octmultifivepair} and~\ref{sec:octmultifivecontact}.
For the first-column projection use all allowed projective
classes of $\beta$ in $\Lambda$ as in
Section~\ref{sec:octmultifivepair}, without imposing
a condition at five.

The following shapes suffice. The \rankfile{checks/octmultifivenorm.cc}{verifier} retains any
other shape. In each, $U_i$ has eight entries of absolute
value one, all at $n=1$.
\begin{enumerate}
\item The two columns have the same support with absolute
entries one. The signed rows give one orbit of size eight
or two of size four. In the latter case the masks are
$60$ for $j=3$ and $150$ for $j=7$. Their binary labels
are $2,3,4,5$ and $1,2,4,7$, respectively. On these
size-four rows the only possibly nonzero $x$ coordinates are at binary indices
$1,4$, with $x_4\equiv4\pmod8$. As always, if the
two signed rows agree up to translation and sign,
allow also a single actual orbit of eight.
\item The supports are disjoint, in profile one. The
first consists of two distinct signed row orbits of
size four and mask $60$. The only nonzero $x$ coordinate
on each is $x_4=\pm4$. The second support consists either
of two entries of absolute value two at $n=1$, forming
a signed orbit with mask $24$ (indices $3,4$), or of
eight entries of absolute value one at $n=0$. In the
latter case the signature list at zero gives just
$\eta_5$ up to sign.
\end{enumerate}
We continue with $p'_l=\widehat p_l$ and $a_l(Z)$ as in
Section~\ref{sec:octmultifiveangular}. For every actual
orbit of size $s$ on the first support choose a representative
with signed orientation $(U_i)_Z=1$, also $(U_j)_Z=1$
on common supports. Thus a label and its corresponding
columns can be multiplied by $-1$ in these computations.
Write $64p_Z=2z$ with this orientation.
Use the projective lists modulo sixteen of
Section~\ref{sec:octmultifiveodd}, with the same third-power
code and signatures. In particular some $z$ must match
the code of $\beta$ at three. Use the indicated mask for
each actual orbit of four and all nonconstant types for
an orbit of eight. As in that section, $SU_i=T_2^8 S W_i$
gives
\begin{equation}\label{eq:mfnrad}
       J_i(\beta)=\sum (s/4)J_i(z),
\end{equation}
and on common supports the same identity at $j$.
Use these identities modulo sixteen. The odd scalar on
$\beta$ can be normalized to one since the identities
and the moment conditions below are homogeneous, each
in its own degree.

\subsection{The common support}

Let $A$ be the support of $(U_i+U_j)/2$ and orient
its four labels so the entries there are one.
The matrix $N=4V$ is integral. Indeed its vacuum column
is integral and $V=S T_2^8 S^{-1}$ is multiplication
by its vacuum column by Verlinde. On induction
\[
       N_{A_g,0}=4[g=0]-[g\in H]\eta_i(g)
\]
and off induction the column is the oriented indicator
of $A$. For $Y\in A$, $N_{Y,A_g}=[g\in H]\eta_i(g)$.
Take $r_Z=N_{Y,Z}$ on $A$. Then
\[
             \sum_A r_Z=0,\qquad \sum_A r_Z^2\le12
\]
by $N^2=16I$ and symmetry. In the next display
$\sum_H$ denotes the sum on $A_g$, $g\in H$.
Using \eqref{eq:mfnmom} at $(0,0)$ and $(0,Y)$ gives
\begin{align}
 \sum_A f_Z &\equiv -8 f_0-\sum_H f_Z\pmod {16},&
 \sum_A f_Z^2&\equiv 8 f_0^2-\sum_H f_Z^2\pmod {32},
 \label{eq:mfnsums}\\
 \sum_A r_Z f_Z &\equiv -4f_0+\sum_H f_Z\pmod {16},&
 \sum_A r_Z f_Z^2&\equiv -4 f_0^2+\sum_H f_Z^2\pmod {32}.
 \label{eq:mfnweighted}
\end{align}

Use on induction $f_{A_g}=g(\beta)/(64c_{A_g})$.
On the orbit of $Z$ the entry at the translate by $g$ is
\begin{equation}\label{eq:mfnentry}
                  g(z)/(32 C_{Z,A_g}) .
\end{equation}
This follows by the signed diagonal action, the signs
cancelling in the ratio. Indeed a diagonal acts on $C$
by moving across it as the inverse diagonal, and the
action on the induction indices has exponent two.
The denominators are units at two. Use the embedding
of Section~\ref{sec:octmultifour} to evaluate the ratios.
Only their values modulo sixteen are needed, since
squaring gives values modulo thirty-two.

On a transitive orbit of eight take just \eqref{eq:mfnsums},
using all four $g\in H$ in \eqref{eq:mfnentry}. This
counts correctly even if the signed diagonal action on
the labels does not factor through $G$. Indeed all
lifts with a given image in $G$ give the same two
entries in the ratio up to simultaneous sign, and
averaging over the preimage of $H$ counts all four
positions equally. Use the same odd scaling on $z$
in the moments and \eqref{eq:mfnrad}.

For two orbits of four the representatives on each half
use $g=0,2$ since the signed stabilizer has image generated
by $6$ or $7$, respectively. The denominator in
\eqref{eq:mfnentry} is the same at both positions by
the $x$ coordinates. If $x_1=0$ it is an odd scalar
which we absorb into the free odd scaling of $z$.
Use both \eqref{eq:mfnsums} and \eqref{eq:mfnweighted}
with one choice of $Y$. It suffices to enumerate
$(a,b,c,d)=(r_Z)_{Z\in A}$ with
\[
          a\le b,\qquad c\le d,\qquad a\le c,
          \qquad a+b+c+d=0,\qquad
          a^2+b^2+c^2+d^2\le12 .
\]
There are eighteen such choices. One may exchange
the orbits, with their denominators, or change the
representative on a given half. In \eqref{eq:mfnrad}
we allow fresh, independent odd scalars on the two
$z$'s, using the same scalar at $i,j$ within each.
The computation matches the four sums by subtraction
of the contributions of one orbit from the targets.

\subsection{The separated supports}

For the second shape apply \eqref{eq:mfnmom} between
$e_0$ and $e_0+e_1$. The first column of $V$ has
off-induction part $(U_i+U_j)/8$ and
\[
          V(e_0+e_1)=e_0+e_1-W_i/4+U_i/4 .
\]
It follows that on $B=\operatorname{supp} U_i$
\begin{align}
  \sum_B f_Z &\equiv -16 f_0-2\sum_H f_Z\pmod {32},&
  \sum_B f_Z^2 &\equiv 16 f_0^2-2\sum_H f_Z^2\pmod {64}.
  \label{eq:mfnsep}
\end{align}
Choose each representative of $B$ so that $32c_Z=1$.
Indeed translating by $2$ and restoring the orientation
of $U_i$ reverses the sign of $c_Z$. The ratios
\eqref{eq:mfnentry} are then just $g(z)$ for
$g=0,1,2,3$. Use all odd scalars modulo sixteen on
each $z$, keeping the same choices in
\eqref{eq:mfnrad}. This precision suffices because
$\sum_{g=0}^3g$ takes the local integers into
$4\mathcal O$ as is seen on the integral basis of
Section~\ref{sec:octmultibase}. Thus a change by sixteen
in $z$ has no effect on either sum in \eqref{eq:mfnsep}.

A signed orbit of size four occurring once here consists
of self-dual labels. Its four distinguishable rows
account for all positions, so complex conjugation,
which is trivial on $K$, fixes each one. The same is
true of the size-two orbit on the second support when
present. By Corollary~\ref{cor:rotationparity}, the
indicators are constant on each such orbit. Their
column pairs to zero with $U_i,U_j$, by the argument
of Lemma~\ref{lem:octmultiparity}. If both signatures
on $B$ are characters and just one of them is $\eta_2$ up
to sign, that orbit alone gives a nonzero contribution
to the pairing with $U_i$. Discard this case.

Suppose the second support has size two. Its two
allowed radicals imply a signature of $\eta_3$ or
$\eta_4$ up to sign, by dominance of one of the two
terms. The same pairing argument at $j=3$ leaves
only $\eta_4$. Therefore $64p_Z=2z$ on this orbit
with $u=z/\sqrt5$ totally positive up to sign and
belonging to $\Q(\sqrt{30})$. Its ideal is Galois
invariant, so its positive rational norm is
$3^a5^b$ times a rational square for $a,b\in\{0,1\}$,
using $v_2(u)=0$. In fact the valuations are equal
at conjugate primes, giving even norm valuation
away from the ramified primes. Locally at two,
$u=x+y\sqrt{30}$ with $x,y\in\Z_2$, $x$ odd, so
$x^2-30y^2$ is $1$ or $3$ modulo eight. This forces
$b=0$. Hence $v_5(z)$ is a nonintegral half-integer.

In this case discard a choice of $\beta$ passing the
test at five of Section~\ref{sec:octmultifiveodd}.
Indeed this test implies that $v_5(\beta)$ is integral
and $v_5(J_3(\beta))=v_5(\beta)$. To see the equality,
scale $\beta$ rationally to a unit and consider its
residues in the two copies of $\F_{25}$, indexed by
$\sqrt6=1,-1$. Their fifteenth powers are a common
nonzero scalar times $1,-1$, respectively. Thus the
residues themselves are $c\omega_+,-c\omega_-$ for
$c\in\F_5^\times$ and cube roots of unity $\omega_\pm$.
The traces of the latter are $2$ or $-1$, so their
sum does not vanish modulo five. This gives a nonzero
$\sqrt6$ coefficient in the scaled element.
Now $v_5(z)\ge v_5(\beta)$ by integrality of the
central dimension, hence $v_5(z)>v_5(\beta)$.
But $J_3(\beta)=J_3(z)$ by the second-column version
of \eqref{eq:mfnrad} with two positions of magnitude
two, a contradiction.

\subsection{Two angular exclusions}

In profile one the bounds of \eqref{eq:mfpsquare} on
the squared norms at binary indices $1,4,5,6,7$ are
respectively
\[
            1/12,\quad 1/20,\quad 1/80,\quad
            1/40,\quad 1/120 .
\]
Indeed at index four use $(t+r)/10$ as in
Section~\ref{sec:octmultifiveangular}. At the other
indices $a_d/d$ suffices.

First suppose the common support is transitive and
its signature is $\eta_1$ up to sign. For a position
$Z$ there, Fourier inversion of $g(p_Z)$ gives
\[
           |a_1(Z)|\ge |a_2(Z)|+|a_3(Z)|.
\]
In fact multiply by $\eta_1$ and choose the overall sign
for positivity. Averaging on the cosets of
$\ker\eta_2\cap\ker\eta_3$ leaves the constant
$a_1$, the two independent characters with coefficients
$a_2,a_3$, and no other term since $a_0=0$.
On this orbit $|a_l(Z)|=|p'_l|$ for $l=2,3$, by
$S U_l=T_2^8 S W_l$ and signed transitivity.
Thus the projection bound at index one gives
\[
                (p'_1)^2+(|p'_2|+|p'_3|)^2\le1/12 .
\]
This is impossible, since
\[
   1-8p_0\le\sum_l |p'_l|
     \le \sqrt{2/12}+\sqrt{1/20}+\sqrt{1/80}
                     +\sqrt{1/40}+\sqrt{1/120}<.995 ,
\]
where $l$ ranges over the seven nonconstant types.

Next suppose the separated supports both have signature
$\eta_5$ up to sign on all their orbits. At every
position in their union $|a_5(Z)|\ge |a_l(Z)|$
for all $l$, by the triangle inequality. With
$B_l=\operatorname{supp}U_l$,
\[
   \sum_{Z\in B_l}|a_5(Z)|^2\ge8(p'_l)^2\quad(l=2,3).
\]
Indeed $\sum_Z(U_l)_Z a_l(Z)=8p'_l$ by signed translation,
and $\|U_l\|^2=8$. The projection bound at five
in binary notation therefore gives
$(p'_5)^2+(p'_2)^2+(p'_3)^2\le1/80$. Now
\[
     1-8p_0\le\sum_l |p'_l|\le
     \sqrt{3/80}+\sqrt{1/12}+\sqrt{1/20}
           +\sqrt{1/40}+\sqrt{1/120}<.96 ,
\]
again impossible.

\subsection{Counts}

The three profiles account for $400$ of the $632$
assignments. The initial enumeration gives $445888$
signed row orbits before the optional deletion at
valuation zero, summed over these assignments. The
largest row and multiset searches have respectively
$192587$ and $215917$ recursive calls. The counts of
orbit tests are
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{common}}&
             \multicolumn{2}{c}{\text{separated}}\\
 &4+4&8& |\operatorname{supp}U_j|=2&
            |\operatorname{supp}U_j|=8\\\hline
 1&19068&3520&640&10496\\
 2&1632&408&0&0\\
 3&152&80&0&0
\end{array}
\]
These count tests, since two equal signed row orbits
of four also require the transitive test.
No tested assignment survives. The remaining $232$
assignments lie on four profiles and $22$ orders.%

\section{Three columns at the eighth rotation}
\label{sec:octmultifivetriple}

\begin{proposition}\label{prop:octmultifivetriple}
At most $208$ assignments of
Proposition~\ref{prop:octmultifivenorm} can occur.
\end{proposition}

\begin{proof}
The profile considered here has
\[
       (t,v,r)=(7/8,3/4,-1/8),\qquad X_8=0,\quad Y_8=-1/2.
\]
At the even conductors $12,60,8,40,24,120$, respectively,
$a_d+b_d=1$ and
\[
       (b_d)=(0,1/4,1/2,0,1/2,1/2).
\]
Set $U_l=V W_l$ for the three active binary indices
$l=2,3,7$. Each column has squared norm eight and is
supported off induction at twist one. The tag-zero
calculation of Section~\ref{sec:octmultifivecontact}
applies to $U_2$. Its proof uses the two equal masses
at conductor eight and commutation of $V$ with $S_3$,
independently of the other active modes. Use the
single data row in \rankfile{checks/octmultifivetriple.py}{\nolinkurl{checks/octmultifivetriple.py}}
with the standard library. It follows that some position
on the support of $U_2$ meets induction at three.

Use \rankfile{checks/octmultifivetriple.cc}{\nolinkurl{checks/octmultifivetriple.cc}} with C++17 and
assertions enabled. Repeat the initial row and Gram
tests of Section~\ref{sec:octmultifiveangular}. In the
row search put the three active eighth-rotation
coordinates first in the indicated order, followed by
the fourth-rotation coordinate at conductor sixty.
Here $w=14$ in the common sign test of
Section~\ref{sec:octmultifiveblocks}. Complete the three
eighth-rotation columns in order, using the integral
and adjacent tests of Section~\ref{sec:octmultifiveangular}
with the respective vectors
\[
                 e_0+e_1,\qquad e_0-e_5,\qquad e_0-e_4 .
\]
Indeed the off-induction parts of their $V$-images are
$U_2/4,U_3/4,U_7/4$, respectively. The $2904$ row
orbits summed over the $24$ assignments give the following
counts of partial multisets just before and after these
tests.
\[
\begin{array}{c|rr}
 l&\text{before}&\text{after}\\\hline
 2&1864&768\\
 3&10808&6944\\
 7&34296&22432
\end{array}
\]

Every position $Z$ on the first support has
$n=v_2(64p_Z)=1$. The following are the signed row orbits
on this support.
\begin{enumerate}
\item In $19432$ multisets there is one of size two
and mask $20$, with entries of magnitude two.
\item In $240$ there is one of size eight with entries
of magnitude one, the same support for all three columns.
\item In $2760$ there are two of size four, of mask $150$,
with entries of magnitude one. Here $U_2,U_7$ have the
same support and $U_3$ is disjoint.
\end{enumerate}

For the projective lists of
Section~\ref{sec:octmultifiveodd}, every allowed choice of
$\beta$ in $\Lambda$ has third-power code $162$.
For $n=1$ neither mask $20$ nor $150$ permits this code.
With all nonconstant types allowed, the only signatures
at this code up to sign are $\eta_3,\eta_7$.
Take a position meeting induction at three. Its
signed orbit must have eight positions, with the
permutation of the positions factoring through $G$.
In fact a row of size two occurs just once, so there
the mask restriction is automatic. For a row of size
four the image in $G$ of the stabilizer up to sign
is contained in the order-two stabilizer of the
signed row. A nontrivial image would force precisely
its mask restriction, excluding the code.
Thus in all remaining cases the stabilizer image is
trivial. There are at least eight positions, giving
equality and the asserted factorization. In particular
all eight are self-dual, since complex conjugation
is trivial on $K$.

Their indicators are constant by
Corollary~\ref{cor:rotationparity}, and the indicator
column pairs to zero with each $U_l$ by the proof of
Lemma~\ref{lem:octmultiparity}. The signature $\eta_7$
would give constant sign in $U_7$ throughout its support.
Likewise $\eta_3$ is impossible if all three columns
have the same support.

It remains to exclude the signature $\eta_3$ when
$U_3$ is disjoint from $U_2$. Use $a_l(Z),p'_l$
as in Section~\ref{sec:octmultifiveangular}.
On the first support $|a_3(Z)|\ge |a_2(Z)|$ by
the signature. As in Section~\ref{sec:octmultifivenorm},
the sums of the squares of $a_3$ on these two disjoint
supports are therefore at least $8(p'_2)^2$ and
$8(p'_3)^2$, respectively. Including induction,
\eqref{eq:mfpsquare} at conductor twenty-four gives
\[
         (p'_2)^2+2(p'_3)^2\le 1/48,\qquad
         |p'_2|+|p'_3|\le 1/\sqrt{32}.
\]
Take the bounds on $-\widehat y_d$ at $8,24$ and on
$-\widehat p_d-\widehat y_d$ at $12,60,40,120,5$,
in that order, from the lists of \eqref{eq:mbrays}.
Fourier inversion gives
\[
  2-8(p_0+y_0)
    \le \frac1{\sqrt{32}}+\frac1{\sqrt8}+\frac1{\sqrt{24}}
         +\frac1{\sqrt{12}}+\frac5{4\sqrt{60}}
         +\frac1{\sqrt{40}}+\frac3{2\sqrt{120}}
         +\frac9{8\sqrt5}<1.983 .
\]
This is impossible by the bounds at the vacuum.
The remaining $208$ assignments lie on three profiles
and $21$ orders.
\end{proof}
\section{Four equal masses at level sixteen}
\label{sec:octmultifiveseven}

\begin{proposition}\label{prop:octmultifiveseven}
At most $196$ assignments of
Proposition~\ref{prop:octmultifivetriple} can occur.
\end{proposition}

Use \rankfile{checks/octmultifiveseven.cc}{\nolinkurl{checks/octmultifiveseven.cc}} with C++17 and
assertions enabled. In this section
\[
       (t,v,r)=(1,1,-3/8),\qquad X_8=Y_8=0,
       \qquad a_d+b_d=1
\]
at the even conductors. In the order $12,60,8,40,24,120$ take
\[
                 (b_d)=(1/2,0,1/4,1/4,1/4,1/4).
\]
Use binary indices and let
\[
    L=\{2,6,3,7\},\qquad V=CT_2^8 C^{-1},\qquad
    U_i=V W_i-W_i/2\quad(i\in L),\qquad C=S_2.
\]
Each $U_i$ is supported off induction at twist one, with
squared norm six. In particular $32U_i$ there gives the
same row coordinate as in Section~\ref{sec:octmultifour}.

\subsection{The orbits}

Repeat the row and Gram tests of
Section~\ref{sec:octmultifiveangular}, with the four
active columns at eight in the order $2,6,3,7$, then the
one at four. Complete only the first four columns. Use
that section's integral and adjacent tests on completing
each $i\in L$, with the induction vector
\[
                 w_i=\sum_{h=0,1,4,5}\eta_i(h)e_h .
\]
Indeed its $V$-image off induction is $U_i/2$, since
these four translations distinguish the four active
characters. The $4566$ row orbits summed over the $12$
assignments give the following counts of partial
multisets before and after these tests.
\[
\begin{array}{c|rr}
 i&\text{before}&\text{after}\\\hline
 2&290404&103280\\
 6&133312&114752\\
 3&115760&114752\\
 7&114752&114752
\end{array}
\]

Each completed multiset consists of three signed row
orbits. On one of size $s$ and mask $m$, a mode in
$L$ occurs exactly when in the mask, with entry $4/s$
on the selected representative. The signs of the other
entries follow by translation. Write $n=v_2(64p_Z)$,
which has values $0,1,2$ here. The following cases occur.
\begin{enumerate}
\item In $14816$ multisets the sizes are $4,8,4$.
The middle orbit has mask $254$ and $n=0$.
The first and third masks are respectively
$(60,240),(84,152)$ or $(150,90)$, with two of the
active modes in the first mask and the other two
in the third.
\item In $99592$ multisets all three sizes are eight,
with mask $254$ and $n=0$ throughout.
\item In $344$ multisets all three sizes are eight,
with mask $254$ and valuations $0,1,1$.
\end{enumerate}
In case one the three row orbits come from three actual
orbits. In the other cases an actual orbit covering a
repeated row orbit can be treated as several copies of
size eight for all the sums below. Indeed all lifts with
the same image in $G$ have the same signed data and the
same ratios, as in Section~\ref{sec:octmultifivenorm}.

\subsection{Leading coefficients and moments}

Write $\alpha=64p_Z=2^nz$ at an oriented representative,
and $\beta=64p$. Use the projective unit lists modulo
sixteen of Section~\ref{sec:octmultifiveodd} with the
indicated masks. The base list uses $\beta\in\Lambda$
as there. On moving $V$ across $S$ and evaluating at
the vacuum we obtain
\begin{equation}\label{eq:mfssevenrad}
          J_i(\beta)=\sum_{\text{orbits using }i}J_i(\alpha)
                            \qquad(i\in L).
\end{equation}
Indeed the selected coefficient times the orbit size is
four, and the off-induction contribution on the left of
$S V W_i=T_2^8 S W_i$ equals half the vacuum entry of
$S W_i$. Test these identities modulo sixteen, using all
odd scalings of each $z$ and fixing the scaling on
$\beta$ by homogeneity.

For $i=2,3$ we have, respectively at $\ell=3,5$,
\[
              v_\ell(J_i(\beta))=v_\ell(\beta)\in\Z .
\]
Indeed at three the code of Section~\ref{sec:octmultifivecontact}
is $162$ throughout. This gives the residue of $x^3$
up to signs and conjugation after scaling the cube,
where $x=(\sqrt6+\sqrt2)/2$ and $x^3\equiv\sqrt2\pmod3$.
At five the leading-coefficient test of
Section~\ref{sec:octmultifivenorm} applies throughout.
By central integrality $v_\ell(\alpha)\ge v_\ell(\beta)$.
Consequently for each of these two $i$ at least one
summand in \eqref{eq:mfssevenrad} has integral
$v_\ell(\alpha)$ and a nonzero $i$ coefficient modulo
the radical of $\ell$ after rational scaling to a unit.

Use the two odd-prime tests in the same unit projection.
At three require even code and a nonzero $\sqrt2$
coefficient modulo three in the coded cube. Indeed
cubing on the residue rings acts by Frobenius, preserving
this nonvanishing. At five require integral valuation
and compare the projective fifteenth power modulo the
radical with the fifteenth powers of
\[
          u\sqrt3+v\sqrt2+w\sqrt6,\qquad
          u,v,w\in\mathbb F_5,\qquad w\ne0.
\]
Omit terms not in the mask. The constant term is zero
before taking powers by trace zero. The comparison can
use equality by allowing all the scalings in this list.
No position at $n=0$ passes either test. This removes
case two.

For $h=0,1,2,4$ put $f_Z=h(p_Z)/c_Z$, where
$c_Z=C_{Z,0}$ on the geometric vacuum block at two.
This is the product of the function used in
\eqref{eq:mfnmom} and the global character of $A_h$,
so both congruence tests there apply. The value at
$A_g$ is $(g+h)(\beta)/(64c_{A_g})$ and on the
translate by $g$ of our representative use
\[
                  (g+h)(z)/(2^{6-n}C_{Z,A_g}) .
\]
This uses the same signed action as \eqref{eq:mfnentry}.

On induction $4Ve_0$ has entries three at $0$ and one
at $2$, and vanishes elsewhere. On each orbit it has
absolute entries one at the translates by $0,2$ and is
zero elsewhere, by the given masks. Denote by $F_s(f)$
the sum over these two positions on orbit $s$.
Using \eqref{eq:mfnmom} at the vacuum gives
\begin{align*}
       \sum_s F_s(f)&\equiv-9f_{A_0}-f_{A_2}\pmod{16},\\
       \sum_s F_s(f^2)&\equiv7f_{A_0}^2-f_{A_2}^2\pmod{32}.
\end{align*}
In case one the sums for the first and third orbits
must agree with each other at the respective precisions.
Indeed choose $g$ at which the first pair of active
characters agree and the other pair take the opposite
value. Then $4Ve_g$ and $4Ve_0$ overlap just on the
four selected positions of the two size-four orbits,
with opposite relative signs. Apply the same tests
between $0,g$. The stated precisions only require $z$
modulo sixteen, including in the squares. Keep the odd
scalings used in \eqref{eq:mfssevenrad}.

The computation matches the two size-four sums and
subtracts them from the target in case one. No matches
remain after the radical and odd-prime conditions. In
case three subtract the contributions of the first two
orbits and look up the third. The matches passing the
same conditions have the following properties.
\begin{itemize}
\item The signature on the orbit at $n=0$ is $\pm\eta_5$.
\item Both other signatures are characters up to sign,
and no $\eta_i$, $i\in L$, occurs twice up to sign.
\end{itemize}

\subsection{The cost of the three signatures}

An active signature occurring once is impossible.
Indeed its actual orbit has size eight and its members
are self-dual since the kernel on $K$ fixes them.
The second indicators are constant there by
Corollary~\ref{cor:rotationparity}. The contribution
to the pairing of their column with $U_i$ is $\pm4$
for signature $\pm\eta_i$, with zero contribution from
the other signatures. But the full pairing vanishes,
by $V\boldsymbol\nu=\boldsymbol\nu$ as in
Lemma~\ref{lem:octmultiparity} and the positive
indicators on induction. Thus all signatures are even
under the translation $2$.

Put $H=\{1,5,4\}$ and write
\[
       a_i=-\widehat p_i,\qquad
       x_i^s=-(S W_i)_{Z_s}
\]
for the three oriented representatives, with $s=0$
at valuation zero and $s=1,2$ at valuation one.
Equation~\eqref{eq:mfssevenrad} gives
$\sum_s x_i^s=a_i$ for $i\in L$.
On each orbit
\[
                \sum_{i\ne0}\eta_i(g)x_i^s=-8g(p_{Z_s})
\]
by trace zero. For $s=1,2$ the signs at $g=0,2$ agree,
so $\sum_{i\in L}x_i^s\le\left|\sum_{i\in H}x_i^s\right|$.
For $s=0$ the signs at $g=2,5,7$ agree by the signature
$\pm\eta_5$. Take their sum with multiplicities $3,1,1$,
also doing so after translating all three by $2$.
The two sums have the same sign, giving
\[
         3\sum_{i\in L}x_i^0\le |x_1^0+5x_5^0+x_4^0|.
\]
By \eqref{eq:mfpsquare}, for $i=1,5,4$ respectively,
\[
          a_i^2+\sum_s (x_i^s)^2\le 1/24,\ 1/60,\ 1/16
\]
with the last bound using $(t+r)/10$.
Add $4a_1+9a_5+9a_4$ to the resulting bound for
$3\sum_{i\in L}a_i$ and apply Cauchy's inequality.
Since $\sum_{i\ne0}a_i=1-8p_0$, this gives
\[
 9(1-8p_0)-5a_1-6\sum_{i\in L}a_i
    \le \sqrt{35/24}+\sqrt{124/60}+5/2 <5.146.
\]
But $a_1,a_2,a_6,a_3,a_7$ are bounded above by
$.145,.177,.119,.154,.069$ respectively by the mass
lists of Section~\ref{sec:octmultibase}. At eight
in \eqref{eq:mbrays} the first mass $3/4$ is split
equally between the two signs and $u j'\ge-1/3$,
giving the upper bound $1/(2\sqrt8)$. The left side
is therefore greater than $5.160$, a contradiction.
This proves Proposition~\ref{prop:octmultifiveseven}.%

\section{Equal primitive masses at conductors twenty-four and one hundred twenty}
\label{sec:octmultifiveequal}

\begin{proposition}\label{prop:octmultifiveequal}
At most $180$ assignments of
Proposition~\ref{prop:octmultifiveseven} can occur, all
with the same mass profile.
\end{proposition}

The checks are in \rankfile{checks/octmultifiveequal.cc}{\nolinkurl{checks/octmultifiveequal.cc}}
with C++17 and assertions enabled, and
\rankfile{checks/octmultifiveequal.py}{\nolinkurl{checks/octmultifiveequal.py}} with the standard library.
We treat the $16$ assignments with
\[
 t=v=1,\quad r=-3/8,\quad X_8=0,\quad a_d+b_d=1,\quad
 (b_d)=(1/4,3/4,0,0,1/2,1/2)
\]
in the order $12,60,8,40,24,120$ of even conductors.
We have $|X_{12}|=|Y_{60}|=1/2$, with the remaining
$X_d,Y_d$ at even conductors zero except possibly
$X_{40}$. Write $i=1,5,2,6,3,7$ for the respective
binary indices and $i=4$ at conductor five.
Throughout the proof use binary indices for sign vectors
and their translates. We put
\[
 C=S_2,\qquad P=P_1,\qquad
 Q=C T_2^4 C^{-1},\quad V=C T_2^8 C^{-1},
 \qquad U_i=V W_i\quad(i=3,7),
\]
where $P$ selects dyadic twist one. Thus $V$ is a real
symmetric involution. Both $U_i$ are supported off induction
at twist one, each of squared norm eight. Write $e_g$ for
the induction coordinate vector at $A_g$. Then
\begin{equation}\label{eq:mfeeight}
     8V e_0=8e_0-W_3-W_7+U_3+U_7,
 \qquad 4V(e_0+e_4)=4(e_0+e_4)-W_3+U_3.
\end{equation}
As in \eqref{eq:mfnmom}, $V\operatorname{diag}(f)V$ is
integral at two for all local ratios
$f(Z)=C_{T,Z}/c_Z$, $c_Z=C_{Z,0}$, on the geometric
vacuum block. Use zero off that block. All the supports
we use lie in the block, by the local column bound and
block preservation.

\subsection{First reductions}

Put $a_i'=-\widehat p_i$, again in binary notation,
$b=a_5'$, $c=a_3'$. We use
\begin{equation}\label{eq:mfeangle}
                       b+c>.124 .
\end{equation}
The \rankfile{checks/octmultifiveequal.py}{Python check} uses the same bound as in
Section~\ref{sec:octmultifiveangular}, adding the multiplier
on $b+c-.124$ before division by eight and using the one
interval from $.12525$ to $1/7$. As there the certificate
lists $x',y',c',l,x,y,t',c''$ and the seven $r_j$ on
scale $10^7$.

Use the projected $S W_i$ at twist one. The bounds on
their squared norms divided by eight, for $i=5,3$, are
$1/240,1/48$ by \eqref{eq:mfpsquare}. On induction their
entries are $-a_i'\eta_i$. Let $D=QW_5+W_5/2$, supported
off induction at twist one with $\|D\|^2=6$.
By moving $Q$ across $S$,
$\langle D,S W_5\rangle/8=-3b/2$. Thus
\[
              4b^2\le1/240,\qquad c>.091 .
\]
Similarly $\langle U_3,S W_3\rangle/8=-c$.

Use the row and Gram checks of
Section~\ref{sec:octmultifiveangular}, including the
common sign test with $w=12$. The active coordinates are
$3,7$ at eight followed by $1,5$ at four. Complete $U_3$
first, using the integral and adjacent tests there with
$e_0+e_4$. We will use the completion of $U_7$, with
$e_0-e_4$, only in one case. Write $E=\operatorname{supp}U_3$
and $n=v_2(64p_Z)$ on a row at $Z$. As before this equals
$v_2(64c_Z)$.

The unit test at five in Section~\ref{sec:octmultifiveseven}
gives the following facts. All allowed $\beta=64p$ have
integral valuation at five and the same valuation on the
$\sqrt6$ coefficient. Hence on at least one orbit in $E$
we require integral valuation at five for $64p_Z$, with
nonzero $\sqrt6$ coefficient modulo the radical after
rational scaling to a unit. Indeed $S U_3$ and $S W_3$
agree on the vacuum, and the entries of $U_3$ in all the
multisets below are integers. Central integrality gives
$v_5(p_Z)\ge v_5(p)$ and the sum of the conjugates with
signs uses only the $\sqrt6$ coefficient, with denominators
at most powers of two.
At $n=0$ the test using all nonconstant radicals gives no
such orbit, and only signature $\pm\eta_5$. At $n=1,2$
with mask $24$ or $152$ only signatures $\pm\eta_3$ and
$\pm\eta_4$ occur, and only the former can supply this
coefficient. Use the same projective lists, including all
odd scalings implicitly, as in that section.

There are $2720$ multisets on which $n=0$ throughout.
These are now excluded. In $1792$ more, $U_3$ has eight
entries of absolute value one with $n=0$ on four of them,
and $D$ vanishes on these four. On this set of four put
$x=-\sum_Z (U_3)_Z (S W_3)_Z/4$. The signature bound
$|(S W_5)_Z|\ge |(S W_3)_Z|$ and Cauchy's inequality on
each half give
\[
    4b^2+x^2/2\le 1/240,\qquad 2c^2+(x-c)^2\le1/48.
\]
Applying Cauchy's inequality to $b+x/5$ and
$4c/5-(x-c)/5$ gives
$b+c\le\sqrt{.33/240}+\sqrt{.36/48}<.124$, impossible.

In $48$ multisets $E$ consists of two positions with
absolute entries two, one orbit of mask $24$ and
$n=1$ or $2$. Also, in $24$ multisets the two supports
coincide with absolute entries one, and there are two
signed row orbits of size four and mask $152$, with
$n=1,1$ or $1,2$. Suppose these are two separate actual
orbits. As in the two-position case all positions are
self-dual by the signed row stabilizers. By the preceding
arithmetic test at least one orbit has signature
$\pm\eta_3$. Pairing $U_3$ with the vector of second
indicators as in Lemma~\ref{lem:octmultiparity} rules
out just one such orbit, hence rules out the two-position
case. In the four-position case each self-dual label here
has positive indicator by the extra row test of
Section~\ref{sec:octmultifiveangular}. If both orbits have
signature $\pm\eta_3$, the entries of $U_3$ are therefore
constant on each orbit, with opposite signs on the two
orbits.
But $(S W_3)_Z>0$ on both orbits, since the actual
label has $p_Z>0$ and $g(p_Z)$ has sign $\eta_3(g)$.
Thus just four positions must account for a negative
contribution of absolute value at least $8c$ to the pairing
with $U_3$. This would give $3c^2\le1/48$. If the two
row orbits instead belong to a single diagonal orbit,
then $n=1$ on both, and we treat it below.

\subsection{A test at a primitive phase}

For $k$ odd modulo sixteen use $P_k$ for the projection
to $T_2=\zeta_{16}^k$ in this subsection, with $P$ still
selecting twist one. Write $\Pi=\sum_{k\text{ odd}}P_k$.
For $i=3,7$ the vectors $\mathrm i\sqrt2 P_k C W_i$
are rational of norm one. Repeat the primitive row test
of Section~\ref{sec:octmultifivecontact} for the pair
$24,120$. It gives disjoint supports and every nonzero
entry has absolute value one or $1/2$. Thus the support
of each vector consists of a singleton or four positions.
For a position $T$ in such a support one has
\[
             C_{T,A_g}=c_T\eta_i(g),\qquad
             c_T=(C W_i)_T/8,\qquad v_2(c_T)\ge-9/2.
\]
Indeed only these two modes contribute at primitive
phases. All columns used below are in the geometric
vacuum block at two, so any occupied primitive position
is in these supports since $c_T\ne0$ there.

Let $D_i$ be the restriction of $U_i$ to a union of
signed orbits of total size $s$, with entries of absolute
value one, and suppose that
\begin{equation}\label{eq:mfez}
    \langle D_i,C T_2^2 C^{-1}W_i\rangle=0.
\end{equation}
This is checked by summing the row products $u_i z_i$
with multiplicities. Then at every primitive phase,
\begin{equation}\label{eq:mfefourier}
     \langle P_k C D_i,P_k C W_i\rangle=-s/16.
\end{equation}
To prove this, all the phase inner products are rational.
Indeed the vectors have the same quadratic dyadic type
$\chi_{-8}$, so their $C$ images have entries in
$\mathrm i\sqrt2\Q$ by Galois covariance. Replacing $C$
by $C^{-1}$ gives the same pairings. The products at
$k,k+8$ agree by the dyadic diagonal at three. Their
sum over the eight odd $k$ is $-s/2$, since
$C U_i=T_2^8 C W_i$, $\langle D_i,U_i\rangle=s$
and $D_i$ is off induction. For the equality on the
$C$ images here one can commute the central sign
$C^2$ past the twists.

The moment at four vanishes. Indeed shifting by an upper
unipotent of parameter one changes the lower parameter four
by a multiple of sixteen and introduces diagonal factor
$\chi_{-8}(5)=-1$ on these upper fixed vectors. Thus the
sum over odd $k$ with weights $\mathrm i^k$ vanishes,
since the other weights are real. At two the moment
vanishes by \eqref{eq:mfez}. Its odd part belongs to
$\sqrt2\Q(\mathrm i)$ and its even part to $\Q(\mathrm i)$,
so each vanishes. Fourier inversion on the four odd
classes modulo eight now gives \eqref{eq:mfefourier}.

A singleton at $i=3$ is impossible if there is an orbit
in $E$ with $z_3=0$ and $n>0$ and absolute entries one.
Take that orbit in \eqref{eq:mfefourier} and orient its
representative $Y$ with $(U_3)_Y=1$. At a singleton $T$
the equation says
\[
   \frac{1}{s}\sum_{Z\text{ on the orbit}} (U_3)_Z
                    \frac{C_{T,Z}}{c_T}=-1.
\]
For the signed translates of $Y$, the ratio has the form
\[
                  \eta_3(g)\big(b_0+a_0\sqrt2\,\eta_2(g)\big)
                       \quad (g\in G),\qquad a_0,b_0\in\Q.
\]
In fact all diagonals with $\eta_2(g)=1$ preserve the
phase and act at $T$ by $\eta_3(g)$, since the local
vector is a singleton. The ratio at $Y$ therefore lies
in $\Q(\sqrt2)$ by the dyadic Galois action on $C$.
For the remaining coset use a dyadic diagonal flipping
$\sqrt2$, with the sign of the denominator given by
$\eta_3$. This proves the formula also for lifts of $g$
in the full diagonal group. Averaging over these lifts
counts the positions equally, so $b_0=-1$. But the ratio
is integral at two and has zero residue, by the local
character property in the block and $n>0$ at $Y$.
This contradicts the integral basis $1,\sqrt2$ at two.

\subsection{The column on the first support}

We now use the shapes from the \rankfile{checks/octmultifiveequal.cc}{verifier}. Apart from the
first reductions, $n>0$ throughout $E$ and $U_3$ has
eight entries of absolute value one. Wherever the two
supports meet, $U_7$ also has absolute value one.
At least one actual orbit in $E$ has $z_3=0$.
By the singleton argument the first primitive vector must
have four half entries at every phase. For a set $B$ use
$u|_B$ for the restriction of a vector extended by zero.
We put
\[
                L=32c_Z\big|_E,
\]
meaning the column with the indicated entry on $E$.
The following condition suffices for a contradiction when
$E$ meets $\operatorname{supp}U_7$ in zero, four or eight
positions.
\begin{equation}\label{eq:mfew}
        w=(aU_3+V L)/2\quad\text{is integral at two}
             \quad\text{for some scalar }a\text{ integral at two}.
\end{equation}

Indeed $Vw=(aW_3+L)/2$. Use $V\operatorname{diag}(f)Vw$
at the vacuum for the ratio of a primitive $T$. The
induction contribution is integral. To see this, write
\[
  \gamma_g=64c_{A_g}
    =8-3\eta_4(g)+4\mathrm i X_{12}\eta_1(g)
                           +2\sqrt2 X_{40}\eta_6(g).
\]
By Lemma~\ref{lem:localentry} and $v_2(D)=6$ each
$\gamma_g$ is integral at two. Since $|X_{12}|=1/2$,
so is $2\sqrt2 X_{40}$. Its valuation is positive
as $X_{40}$ is rational. Thus every $\gamma_g$ is
a unit and the geometric series about $-3\eta_4$
gives integral character coefficients at two for
$1/\gamma$. On induction
$f(A_g)=64c_T\eta_i(g)/\gamma_g$ with $v_2(64c_T)\ge3/2$.
The $V$ images of all induction sign vectors have integral
vacuum entries. These facts suffice even after division by
two. By \eqref{eq:mfeeight} the off-induction contribution
is
\begin{equation}\label{eq:mfeprimitive}
                    2\big(C(U_3+U_7|_E)\big)_T .
\end{equation}
It must be integral. This is impossible for disjoint or
identical supports, since on the first primitive support,
$C U_3=-C W_3$, with entry of absolute value $1/(2\sqrt2)$,
and $C U_7$ is zero. If four positions are shared,
$C(U_7|_E)$ must have absolute value at least $1/(2\sqrt2)$
on every position in the first primitive support. In fact
both entries are $\mathrm i\sqrt2$ times rationals integral
away from two, and \eqref{eq:mfeprimitive} forces the
second rational to be an odd multiple of $1/4$ there.
These $32$ positions exhaust the squared norm four of
$U_7|_E$, contradicting its pairing four with $U_7$.

In describing $L$ below, products and reciprocals of
vectors on $E$ are taken entrywise on that set and
extended by zero. A sign vector on $E$ has absolute entries
one there. All types are for signed diagonal permutations.
For $j=2,6$ put
\[
                 B_j=\sqrt8 P C W_j .
\]
Whenever a $B_j$ occurs in the following row descriptions,
$X_{d(j)}=0$ at the corresponding conductor and $B_j$
is a sign vector on $E$ of type $\eta_j$. To see this,
its entry there is the recorded coordinate $x_j/16$, using
the binary index for the row. These entries exhaust the
squared norm eight. Also
\begin{equation}\label{eq:mfeb}
               P C B_j=W_j/\sqrt8,\qquad V B_j=B_j.
\end{equation}
Indeed on this dyadic type $\sqrt8 P C P$ is self-adjoint
with norm at most one by the local compression bound. Its
square is the identity on both vectors by norm equality.
Both have all their mass at the first allowed level, so
neither $C$ image has a primitive component. Equivalently
this last conclusion follows from equality in the
first-level norm bound for the compression.

\subsection{The half-integral valuation}

On $188$ multisets $n=3/2$ throughout. The row check gives
\[
                   L=2A+\sqrt2 B_j \qquad(j=2\text{ or }6),
\]
with one $j$ throughout $E$. Here $A$ is of type $\eta_4$
and has absolute entries one on a set $X\subset E$ of
size four, zero elsewhere. In detail $x_4=\pm8$ on $X$,
zero elsewhere on $E$, and $x_j=\pm16$ on $E$, all other
$x$ coordinates zero. Indeed the formula for the vacuum
entry on such real rows is
\[
       32c_Z= x_4/4+\sqrt2(x_2+x_6)/16,
\]
from the normalization of Section~\ref{sec:octmultifour}.

Take the local ratio $f(Z)=C_{Z,A_2}/c_Z$, with $2$ the
binary translation, which reverses $B_j$ and preserves $A$.
On $X$ it is
\[
       \frac{2A-\sqrt2 B_j}{2A+\sqrt2 B_j}
                          =3-2\sqrt2 A B_j,
\]
and on $E\setminus X$ it is $-1$. Apply
$V\operatorname{diag}(f)V$ to the integral vector
$(U_3+B_j)/2$. Its $V$ image is $(W_3+B_j)/2$ by
\eqref{eq:mfeb}. On induction
\[
       \frac{f(A_g)-1}{2}
        =\frac{\gamma_{g+2}-\gamma_g}{2\gamma_g}
        =\frac{-2\sqrt2 X_{40}\eta_6(g)}{\gamma_g},
\]
so this quotient has integral character coefficients at two.

To see that its product with $W_3$ has integral $V$ image,
use the common sign test of Section~\ref{sec:octmultifivepair}.
Both $\eta_3$ and $\eta_7$ take the value $-1$ at the
binary translation $1$, so $V$ fixes $e_0+e_1$. Take
$\lambda_1(A_g)=\gamma_{g+1}/\gamma_g$. We have
\[
 v_2\big(\lambda_1(A_0)-\lambda_1(A_1)\big)
   =v_2(\gamma_0-\gamma_1)+v_2(\gamma_0+\gamma_1)=2+1=3 .
\]
Indeed $\gamma_0-\gamma_1=8\mathrm i X_{12}$ and
$\gamma_0+\gamma_1=10+4\sqrt2 X_{40}$.
By \eqref{eq:mfeeight} the off-induction part of
$V\operatorname{diag}(\lambda_1)V(e_0+e_1)$ is
$(\lambda_1(A_0)-\lambda_1(A_1))(U_3+U_7)/8$.
Thus $U_3+U_7$ is integral at two. Since $U_3$ is integral
and $V$ fixes every other $W_i$ apart from $W_3,W_7$,
this proves the assertion.

It follows that
\[
           (U_3-B_j)/2+2 V(B_j|_X)-\sqrt2 V A
                          \quad\text{is integral at two}.
\]
The first term is integral. Both $V(B_j|_X)$ and $V A$
are rational, so the integral basis of $\Q_2(\sqrt2)$
gives $V A$ integral. Now \eqref{eq:mfew} holds with
$a=\sqrt2$, since $V L=2V A+\sqrt2 B_j$.

\subsection{Reciprocals on an eight-position support}

In $344$ multisets the two supports are disjoint and
$n=1$ throughout $E$. In $288$ more they coincide on
one signed row orbit of size eight at $n=1$. Include also
the transitive case of the two four-position rows above.
Here
\[
              L=A+\sqrt2 B,\qquad B=\sum_{j\in J_0} B_j,
                       \qquad J_0\subset\{2,6\},
\]
where $A$ is a sign vector of type $\eta_4$ on $E$.
Indeed $|x_4|=4$, and for $j\in J_0$ one has $|x_j|=16$
throughout, with all other $x$ entries zero. We prove
$VA=A$, giving \eqref{eq:mfew} with
$a=1+\sqrt2\,|J_0|$.

Apply $V\operatorname{diag}(f)V$ at the vacuum to
$e_0+e_4$ with the ratio of an arbitrary $T$ in the
block. By \eqref{eq:mfeeight} this gives $C(F+d)$ integral
at two, where
\[
 F=\frac{1+U_3 U_7}{L}\quad\text{on }E,\qquad
 d_g=\frac{32[g=0]+2+2\eta_4(g)}{\gamma_g}
                               \quad\text{on induction}.
\]
Indeed the induction products before multiplying by $f$
are $(16[g=0]+1+\eta_4(g))/32$, and those off induction
are $(1+U_3 U_7)/32$ on $E$. The span test of
Section~\ref{sec:octmultifiveangular}, on the $64$
coordinates modulo $64$, gives $d+2W_4$ in the integral
span of the translated order columns at this precision.
Thus
\begin{equation}\label{eq:mfef}
                     C(F-2W_4)\text{ is integral at two}.
\end{equation}
In particular $\Pi C F$ is integral at two.

On a vector of trivial dyadic type fixed by upper
translations the squared norms of the $C$ image agree at
the four primitive phases in each class modulo four, by
the twist moment argument of
Section~\ref{sec:octmultifiveangular}. Also $C A$ is
rational and integral away from two. At any occupied
primitive phase there must be at least two entries, since
the odd diagonal at three acts positively on $C A$ and
negatively on both primitive columns of types $3,7$.
Finally $\langle A,C W_4\rangle=2$, since $P C W_4$
restricts on $E$ to $A/4$. As $C W_4$ has no primitive
component, $\|\Pi C A\|^2<8$. Consequently integrality
of $\Pi C A$ at two suffices for $VA=A$.

In the disjoint case $F=1/L$. For $|J_0|=0,1$ this is
$A$ or $-A+\sqrt2 B$ respectively, giving the desired
integrality by \eqref{eq:mfeb}. If $|J_0|=2$, put
$G=A B_2 B_6$, of trivial type. Directly
\[
   7 F=3A-4G+\sqrt2 B,\qquad
        A+G\equiv B_2+B_6\pmod4.
\]
For the congruence expand $A(1-A B_2)(1-A B_6)$ on $E$.
Since $v_2(c_T)\ge-9/2$ on the primitive positions and
$C_{T,Y}/c_T$ is integral at two, the rational entries of
$\Pi C(A+G)$ have valuation at least $-5/2$, hence at
least $-2$. Now $7\Pi C A=7\Pi C F+4\Pi C(A+G)$ is
integral at two, as needed.

\subsection{The transitive common support}

Here write $G=A U_3 U_7$, a signed vector of trivial
type on $E$. The two subsets where $U_3U_7=1,-1$ have
size four each. We claim that $VA=A$ or
$\|\Pi C A\|^2\ge4$.

First let $|J_0|=1$ and write $B=B_j$ for its single term.
As in the half-integral case apply
$V\operatorname{diag}(f)V$ to $(U_3+B)/2$, for
$f(Z)=C_{Z,A_2}/c_Z$. On $E$ we have
\[
       f=\frac{A-\sqrt2 B}{A+\sqrt2 B}=-3+2\sqrt2 AB.
\]
On induction $(f-1)/2$ again has integral character
coefficients at two. Here both $U_3$ and $U_7$ are
integral, so all the $VW_i$ are integral. We obtain
\[
             (U_3-3B)/2+\sqrt2 VA
                          \quad\text{integral at two}.
\]
The first term is integral and $VA$ is rational, so
$VA$ is integral at two and also away from two.
Its restriction to $E$ is an integer times $A$ by
transitivity and type. The integer is $1,0$ or $-1$
by the norm bound. Since
$\langle A,VA\rangle=8-2\|\Pi CA\|^2$, this proves
the claim in this case.

For $|J_0|=0,2$ we have
\[
          F=u(A+G)+\sqrt2\,(v_2' B_2+v_6' B_6)
\]
with $u$ an odd dyadic unit in $\Q$ and the last two
coefficients integral at two, using only the present
$B_j$. Indeed $U_3U_7$ has ordinary permutation type
$\eta_4$. When both $B_j$ are present $B_2B_6$ is equal
to it up to sign by transitivity. Multiply the preceding
formulas for $1/L$ by $1+U_3U_7$. The coefficient $u$
is $1$ or $(3\pm4)/7$. In particular
$\Pi C(A+G)$ is integral at two. Translating at five
gives the same conclusion for $\Pi C(A-G)$.

Suppose $\Pi C A\ne0$ in this latter case. Its entries are half-integral.
At a nonintegral entry both $C A$ and $C G$ are nonzero.
The odd diagonals at three and five must give at least
four positions in that phase, since the three types of
$A,G$ and the occupied primitive column have distinct
odd restrictions. More explicitly, a stabilizing element
must give equal signs at all three types, forcing both
its odd bits to vanish. Thus an occupied phase costs at
least one in squared norm, whether or not it contains
such an entry. This proves the claim.

Assume $VA\ne A$, so that $\|\Pi C A\|^2\ge4$.
On upper fixed vectors of trivial dyadic type put
$K=P C P$ and let $J$ be the projection to the first
level. We have $2K^2=K+J$ and $KJ=K$ as in
Section~\ref{sec:octmultifiveangular}, so the eigenvalues
are $1,-1/2$ on $J$ and zero elsewhere. Write
$H_+$ for the projection to the eigenspace at one.
For $W=W_4$,
\[
 JW=W,\qquad \langle W,KW\rangle=-3,\qquad
 \|H_+W\|^2=2/3,\qquad \langle A,H_+W\rangle=4/3.
\]
The last equality uses $\langle A,KW\rangle=2$. Hence
$\|H_+A\|^2\ge8/3$, while $\|JA\|^2\le4$ by the
primitive cost. We obtain
\[
     1/4\le a=\langle A,KA\rangle/8
             =(3\|H_+A\|^2-\|JA\|^2)/16<1/2 .
\]
Equality at the upper end would force $KA=JA$ and hence
$\langle A,KW\rangle=0$. By transitivity $KA,KG$
restrict on $E$ to $aA,b'G$ for rational $a,b'$.
For $|J_0|=0,2$, using \eqref{eq:mfeb} in \eqref{eq:mfef}
and evaluating at both relative signs shows that
$u(a\pm b')-1/2$ is integral at two.

For $|J_0|=1$ put $B'=B_j U_3 U_7$. Now
\[
      F=-A-G+\sqrt2(B_j+B').
\]
On $E$, $PC B_j$ is zero and $PC B'$ is a scalar
multiple of $B'$ by transitivity and its quadratic
type. Divide \eqref{eq:mfef} on $E$ by $A$ and add
the entries at two positions reversing both $G/A$
and $B'/A$. Such positions exist since these ratios
transform by the independent ordinary characters
$\eta_4$ and $\eta_j$. Thus $-2a-1$ is integral at two.

In either case $2a$ is integral at two, and
also away from two by the entries of $C A$. This
contradicts the interval above. Therefore $VA=A$ in
this case also.

\subsection{The remaining partial overlaps}

The remaining $120$ multisets have four positions shared
and $L$ of absolute value one on the exclusive half $Y$
of $E$. There $L$ is a sign vector $A_Y$ of type $\eta_4$.
Now complete the second support and call its exclusive
half $Z$. The resulting $1932$ multisets have absolute
entries one on $Z$ and both restrictions $U_3|_Y$ and
$U_7|_Z$ satisfy \eqref{eq:mfez}.

In $1680$ of these multisets the four values of
$64c_T$ on $Z$ are, up to individual signs,
\[
               A_0+2\mathrm i u+C_0\sqrt2 v,
              \qquad u,v=\pm1,
              \quad A_0=1,3,\quad C_0=0,2 .
\]
Indeed in the row coordinates the imaginary term is
from $x_1$ or $x_5$ of absolute value eight, with
possible real term from $x_2$ or $x_6$ respectively of
absolute value sixteen. Translation by binary $1$ reverses
only the imaginary term. The entry at $(0,4)$ of
$V\operatorname{diag}(f)V$ for the ratio of $A_1$
requires $\sum_Y f-\sum_Z f$ divisible by $64$, since
$8V e_0$ and $8V e_4$ have disjoint support on induction
and their products vanish on the shared half. But the
difference is
\[
      16\sum_{v=\pm1}\frac1{(A_0+C_0\sqrt2 v)^2+4}
\]
of valuation five. Here $\sum_Y f=4$ by the pure
$\eta_4$ row.

In the remaining $252$ multisets, $32c_T$ on $Z$ is
also a sign vector $A_Z$ of type $\eta_4$.
The same entry for every local ratio now gives
$C(A_Y-A_Z)/2$ integral at two. Its squared norm is
two, too small for a primitive component by the
four-phase bound above. Hence $V(A_Y-A_Z)=A_Y-A_Z$.
Apply $V\operatorname{diag}(f)V$ at the vacuum to
\[
                (U_3+U_7+A_Y-A_Z)/2,
\]
an integral vector. With $T$ primitive the argument of
\eqref{eq:mfeprimitive} gives
\[
                2(C D)_T\text{ integral at two},
       \qquad D=U_3|_Y-U_7|_Z .
\]
By \eqref{eq:mfefourier} the pairing of $C D$ with
each primitive column $C W_3,C W_7$ in every phase
has absolute value $1/4$, by orthogonality of the
odd types. The entries of $C D$ are in
$(\mathrm i/\sqrt2)\Z$ by integrality and their dyadic
type. A singleton is therefore impossible. Each set of
four half entries needs a nonzero entry of $C D$, costing
at least $1/2$ in squared norm. The sixteen disjoint sets
exhaust $\|D\|^2=8$, so $V D=-D$. This contradicts
$\langle D,V W_3\rangle=4$ and $\langle D,W_3\rangle=0$.

The check uses $12992$ signed rows in total. It tests
$1597920$ completions at the first column, keeping $5524$,
and $48196$ at the second, keeping $1932$. The largest row
and multiset searches use $255550$ and $278840$ calls,
respectively. The remaining assignments use $17$ orders.%

\section{The final profile at dyadic valuation six}
\label{sec:octmultifiveend}

\begin{proposition}\label{prop:octmultifiveend}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ the value $v_2(D)=6$
is impossible.
\end{proposition}

Use \rankfile{checks/octmultifiveend.cc}{\nolinkurl{checks/octmultifiveend.cc}} with C++17 and
assertions enabled, and \rankfile{checks/octmultifiveend.py}{\nolinkurl{checks/octmultifiveend.py}}
with the standard library. The $180$ assignments of
Proposition~\ref{prop:octmultifiveequal} have the profile of
Section~\ref{sec:octmultifiveangular}, now with
$Y_{12}X_{24}X_{40}=0$. They satisfy
\[
   |X_{60}|=1/2,\qquad |Y_{12}|\in\{0,1/2\},\qquad
   |X_{24}|,|X_{40}|\in\{0,1\},
\]
the other $X_d,Y_d$ at even conductors being zero.
Thus $b_{12}=b_8=b_{120}=1/2$ and all other $b_d$ vanish,
with $a_d+b_d=1$. We use that section's notation and binary
indices $1,5,2,6,3,7,4$ in the order
$12,60,8,40,24,120,5$. In particular
\[
 C=S_2,\ R=CT_2^2C^{-1},\ Q=R^2,\ V=Q^2,
 \quad A=U_1=QW_1,\ U_2=VW_2,\ U_7=VW_7 .
\]
Here $P$ and $P_*$ select dyadic and odd twist one. Each
$U_i$ lies on $P P_*$ off induction and has squared norm
eight. Write $e_g$ for the coordinate at $A_g$ and put
\[
       m_i=-\widehat p_i,\qquad
       a_i(Z)=(S W_i)_Z,\qquad
       a_i^*(Z)=a_i(Z)-[i=2](C W_2)_Z/3 .
\]
The function $a_i(Z)$ is distinct from the mass $a_d$.

\subsection{Bounds and odd-prime contact}

With $\lambda_4=10/9$, $\lambda_6=6/5$, and
$\lambda_i=1$ otherwise, the bounds in
Section~\ref{sec:octmultifiveangular} give, for
$\mathcal U=\operatorname{supp} A\cup\operatorname{supp} U_2$,
\begin{equation}\label{eq:mfendcost}
 \sum_i\lambda_i\left(m_i^2+
    \frac18\sum_{Z\in\mathcal U}a_i^*(Z)^2\right)
  \le \sum_i\lambda_i B_i=\frac{163}{720}+\frac1{200}.
\end{equation}
Here the sums are over nonconstant modes and
$(B_i)=(1/24,1/60,1/36,1/40,1/24,1/240,1/16)$.
Besides $m_1>.119$ and $m_2>.092$ from that section, we use
\begin{gather}
 m_3>.174,\qquad m_6>.12,\qquad m_3+m_6>.33,\qquad
 m_1+m_2+m_3>.435,\label{eq:mfendsums}\\
 \sum_i\lambda_i m_i^2+2m_1^2+2m_2^2>
               \frac{163}{720}+\frac1{200}.\label{eq:mfendstrict}
\end{gather}
The first four tests use just the preliminary bound of
that section. Under the negated inequality the computed
lower bound exceeds $1/7$. For the last test use its same
tangents and multipliers with the new weights and budget.
Thus we will obtain a contradiction if the off-induction
cost in \eqref{eq:mfendcost} is at least $2m_1^2+2m_2^2$.

At $\ell=3,5$ say a label has contact if it belongs to
one of the geometric $\ell$-blocks meeting induction.
This property is invariant under the signed diagonals.
Put $\alpha_Z=64p_Z$, $\beta=64p$. The projective lists
of Section~\ref{sec:octmultifiveodd} give code $162$ at
three for every $\beta$ and the condition at five there.
By the same contact argument as in
Sections~\ref{sec:octmultifivecontact} and
\ref{sec:octmultifiveodd}, contact requires the corresponding
condition on $\alpha_Z$, allowing signs and translations.
In particular, at three $\alpha_Z$ must have a nonzero
$\sqrt2$ coefficient and at five a nonzero $\sqrt6$
coefficient. Indeed code $162$ gives the $\sqrt2$ line
after cubing the normalized unit and reducing modulo the
radical at three. The condition at five gives the
$\sqrt6$ line after taking the fifteenth power. Here cubing at three
is Frobenius. At five use the two residue fields and
the nonvanishing sum of the traces of the cube roots
of unity as in Section~\ref{sec:octmultifivenorm}.

We record a contact bound at $i=3,6$. Set $\ell=3,5$
respectively, and $G_i=PCW_i/\omega_i$, with
$\omega_3=\mathrm i$, $\omega_6=1$. These vectors have
norm one by the first dyadic masses, and have odd twist
one. Write $M$ for the odd local Weyl compression at
$\ell$ multiplied by $\sqrt\ell$, divided also by
$\mathrm i$ at three. Let $N$ be the product of the
other odd compressions. On the type in question $M$
has norm at most one and $N$ has spectrum in $[-r,1]$
with $r=1/5,1/3$, respectively, by \eqref{eq:mbrays}.
The normalized eigenvalue here and below is taken on
odd twist one. If the squared mass of $G_i$ on the
contact blocks at $\ell$ is at most $h$, then
\begin{equation}\label{eq:mfendcontact}
 \sqrt{8\ell}\, m_i=
       |\langle W_i/\sqrt8,MN G_i\rangle|
    \le (1+r)/2+(1-r)\sqrt h/2.
\end{equation}
Indeed subtract $(1-r)/2$ from $N$. For the constant
term use block preservation by $M$. In particular
$h=0$ is impossible in either case.

\subsection{The row tests}

Repeat the row generation in
Section~\ref{sec:octmultifiveangular} with the three active
columns in the same order. Include one more use of
Lemma~\ref{lem:localadjacent}. Write $c_Z=C_{Z,0}$,
$f(Z)=C_{Z,A_1}/c_Z$ on the vacuum block at two, zero off
it, and $D_f=\operatorname{diag}(f)$. Use
$w=(W_0-W_4)/2=\sum_{g=4}^7 e_g$, fixed by $Q$ and $R$.
Require both entries below integral at two, with
\[
     (Q D_f w)_Y^2\equiv(R D_{f^2}w)_Y\pmod2
\]
for the chosen row at $Y$. The square on the left is
the square of a single entry. The test follows by applying
the adjacent congruence to this integral zero-one column,
since both the input and output positions have dyadic twist
one. Equivalently use $CT_2^m C$ for the two rotations in
the conjugations, as in Section~\ref{sec:octmultifiveangular}.
The common extra signed permutation can be removed from
both outputs. The check uses the row entries on scale
$64$, dividing the two sums by $64$ before the congruence.
It leaves $81668$ of the $93980$ row orbits across the $180$
assignments on $17$ orders.

Complete $A$ and $U_2$ separately with the Gram and
integral and adjacent tests of
Section~\ref{sec:octmultifiveangular}. If on $U_2$ a
row orbit with $n=v_2(64p_Y)>0$ occurs more than once
and has mask outside $20,150$, require some completion
of $U_7$ as well, with the same tests, including the
coupled two-column tests there. For this auxiliary search
stop at the first successful completion.
\[
\begin{array}{c|rr}
 &\text{before the column tests}&\text{after the column tests}\\ \hline
 A&15946664&83232\\
 U_2&19743120&37264\\
 U_7&2800336&8458
\end{array}
\]
In the last row the second count precedes the coupled
tests. Match the first two lists by requiring equality
of the multisets of rows common to both columns. This
gives $3074448$ pairs. On their union, retaining any
common row only with its original multiplicity, require
the Gram bounds again. Discard the $342632$ multisets
that then fail the multiplicity-one signature test at
$n=0$ of that section. The largest numbers of calls for
row generation and the multiset searches per assignment
are $227577$ and $2034554$ respectively.

As before write $s,l$ for signed row orbit size and
multiplicity and $m$ for the mask. For the row coordinates
$x_i$ we now use binary subscripts, so their order is
$1,5,2,6,3,7,4$. We have in particular
\[
  x_1=32(CW_1)_Y/\mathrm i,\quad x_4=16(CW_4)_Y,
  \qquad
  x_i=16\sqrt8 (CW_i)_Y/\omega_i\quad(i=2,6,3,7)
\]
with $\omega_2=1$, $\omega_7=\mathrm i$. There are three
initial cases, taken in order.
\begin{enumerate}
\item In $10128$ multisets $x_2$ is nonzero somewhere on
$\mathcal U$. The support of $A$ consists of two row orbits
$E,E'$ of size four with $n=1$ and masks $150,90$.
Both are disjoint from $U_2$. On $E$ we have
$|x_2|=|x_7|=16$ and on $E'$ we have $|x_6|=|x_3|=16$.
The entries of $A$ have absolute value one.
\item On $8236$ multisets $G_3$ is supported on the eight
positions of $A$, since $|x_3|=16$ there. All the masks on
that support omit type two.
\item On $498$ multisets $G_6$ is supported on the eight
positions of $U_2$, with $|x_6|=16$ there. All the masks on
that support omit type three.
\end{enumerate}
In the last two cases we explain below how the mask
restriction applies also to actual orbits.

In the remaining multisets $x_2$ vanishes throughout
$\mathcal U$. Call a column marked if it contains a row
orbit with $n>0$, $l>1$, $sl=8$.
\[
\begin{array}{c|rrrr}
 |\operatorname{supp} A\cap\operatorname{supp}U_2|
       &\text{neither}& A\text{ only}&U_2\text{ only}&\text{both}\\ \hline
 0&605346&22758&25270&566\\
 4&74156&0&0&0\\
 8&5148&0&0&372
\end{array}
\]
The check gives the following properties.
\begin{enumerate}
\item On each column all absolute entries on its support
are one, or both are two on a single orbit of size two
with multiplicity one. Any overlap uses absolute entries
one. A four-position overlap is one row orbit with
$n=1$, $m=150$ and multiplicity one.
\item For $n>0$, $l>1$ and $sl<8$ we have $s=l=2$.
The possibilities are $n=1$, mask $18$ on $A$ or $20$
on $U_2$, and $n=3/2$, mask $66$ on $A$.
\item On a marked column $n=1$, and $s=2$ or $4$.
For $U_2$ the masks are $20$ at size two and $150$
at size four, with $U_7$ absent at size two and
zero or of absolute value one throughout at size four.
At size two $|x_4|=4$ and all other $x$ coordinates vanish.
For $A$ the masks are $18$ at size two and $90,150$
at size four. On masks $18,90$ of a marked $A$
we have $|x_4|=4$, $x_6=0$ or $\pm16$, with all other
$x$ coordinates zero. A nonzero $x_6$ here requires
mask $90$ and $X_{40}=0$.
\end{enumerate}
In the first initial case the same individual checks
apply to $U_2$. In the second and third, on the indicated
column there is at most one repeated row orbit, always
with multiplicity two. If a repetition occurs, the
supports are disjoint, the indicated column has
absolute entries one, and the same individual checks
apply to the other column unless it too satisfies the
other contact case.

\subsection{Signed orbits}

We use the signed stabilizer conventions of
Section~\ref{sec:octmultifiveangular}. By an actual
orbit we mean an orbit of labels under all diagonal
permutations, retaining their signs when acting on
entries. The kernel of the restriction of the diagonal
group to $G$ acts without signs by positivity of
$p_Z$, and contains duality. Thus the number $t$ of
kernel orbits within one actual orbit is a multiple
of $s$. It divides the size of the orbit. On a non-self-dual
orbit the quotient is even, since duality acts freely
on each kernel orbit. If $t=s$ the
mask of the row restricts the nonconstant types in
$p_Z$. If $t>s$ we use the actual stabilizer on kernel
orbits, giving a larger coset of characters containing
the types in the row.

At $n=0$ the signature is $\pm\eta_5$. At $n=1$
use $z=\alpha_Z/2$ and the projective lists of
Section~\ref{sec:octmultifiveodd}, with $J_i$ four
times the corresponding radical coefficient.
The check gives all the signature and residue
conditions of Section~\ref{sec:octmultifiveangular}
on masks $18,20,60,84,150$ and the reciprocal tests
there on $\beta$. At masks $50,90$ also all signatures
are characters up to overall sign. We have
\[
 J_1(\beta)\equiv16\pmod{32},\qquad
 16\mid J_1(z)\quad\text{at masks }18,50,150
         \text{ with signature }\pm\eta_1.
\]
Here precision sixteen suffices since $J_1$ of the
ring of integers is even. At mask $90$, with contact
at five, only $\pm\eta_1,\pm\eta_3$ are possible.
A signature $\pm\eta_i$ implies $|a_i(Z)|\ge|a_j(Z)|$
for every $j$, by the triangle inequality.

Write $\boldsymbol\nu$ for the second-indicator vector
of the center. As in Section~\ref{sec:octmultifiveangular}
we have
\[
  Q\boldsymbol\nu=V\boldsymbol\nu=\boldsymbol\nu,\qquad
  \boldsymbol\nu\cdot A=\boldsymbol\nu\cdot U_2=0.
\]
Call a set balanced in a column when its positive and
negative squared norms agree. On the multisets requiring
the individual checks above, the self-dual part of
each column is balanced. For absolute value two use
Corollary~\ref{cor:rotationparity} as before. For
absolute value one repeat the extra test for negative
indicators in that section. A negative self-dual label
is excluded except possibly on $A$ at $s=4$, $m=50$,
$n=1$, outside $U_2$. On any such negative orbit
$F(Z)$ is even. Indeed all ordinary indicators are
positive by Proposition~\ref{prop:octmultipositive},
so the alternating form restricts to an alternating
form on each multiplicity space. The same holds for
all translates by Corollary~\ref{cor:rotationparity}.
Hence $\alpha_Z/2$ belongs to the lattice $L$ of
Section~\ref{sec:octmultifivepair}, given by
$T((\alpha_Z/2)W)\subset16\Z_2$ with $T=\Tr/4$ and
$W$ the span of the translated order. This follows
also by taking pairings with the ordinary order.
On these exceptional assignments the valuation-zero
signature test of that section with $L$ itself gives
only character signatures distinct from $\pm\eta_1$.
Thus the negative part is separately balanced, proving
the assertion. In particular the same argument applies
to the two orbits of $A$ in the first initial case,
where all eight positions have positive indicator.

In the second and third initial cases the indicated
column needs contact at three or five respectively,
by \eqref{eq:mfendcontact}. All its row masks forbid
this. Thus some actual orbit there has $t>s$, using
up the unique repetition. It follows that its size
is $2s=t$ and that every label of this column is
self-dual. We can therefore use balance on it, and
the corresponding argument on the other column if
both contact tests apply.

\subsection{A shifted coordinate on the support of \texorpdfstring{$A$}{A}}

Consider the first initial case. The orbit $E'$ has
no contact at three, since mask $90$ omits type two.
It carries half the mass of $G_3$ and half that of
$G_6$. Thus by \eqref{eq:mfendcontact}
\[
         m_3\le(.6+.4/\sqrt2)/\sqrt{24}<.1803.
\]
If $E'$ has no contact at five, the corresponding
bound gives $m_6<.143$, contradicting
\eqref{eq:mfendsums}.

On each orbit the ordinary signs of $A$ are uniform
or balanced, by the signature test. If uniform on
one, they are uniform with opposite sign on the other
by balance. This is impossible. Indeed
$D=A|_{E'}-A|_E$ would have uniform sign and
$\|D\|^2=8$. It is orthogonal to $W_1,A$, and
\[
      |\langle D,S W_1\rangle|
         =8\left|\sum_Z D_Z p_Z\right|\ge 8m_1 .
\]
Here we used signed translation, and
$\sum_Z A_Zp_Z=-m_1$ as in
Section~\ref{sec:octmultifiveangular}. This lower bound
holds also for the two pairings with $W_1,A$.
Projection onto the three orthogonal lines gives
$3m_1^2\le B_1$, contrary to $m_1>.119$.

Consequently $E'$ has signature $\pm\eta_3$, so
$|a_3|\ge|a_1|$ there. If $E$ has signature
$\pm\eta_4$ or $\pm\eta_7$, then $|a_4|$ or $|a_7|$
is at least $|a_1|$ on $E$. Thus the off-induction
cost on these two orbits is at least
\[
       \frac{2}{8}\sum_{Z\in E\cup E'}a_1(Z)^2
             \ge 2m_1^2 .
\]
Indeed only type two was shifted, and the second
inequality follows by pairing with $A$.

There remains signature $\pm\eta_2$ on $E$. Put
\[
        X=(W_2+U_2)/4,\qquad G'=\sqrt2\,PCW_2.
\]
They are orthonormal, as $G'$ is supported on $E$
with absolute entries $1/2$. On this type
$K'=\sqrt8\,PCP$ is a self-adjoint contraction.
We have $K'X=G'$ since $CU_2=T_2^8 CW_2$, and hence
$K'G'=X$. The odd Weyl product compressed to odd
twist one is a self-adjoint contraction $O$ commuting
with $K'$. Thus its compression to these two vectors
has equal diagonal entries $b$ and off-diagonal $c$.
Using $P P_* S W_2=OG'/\sqrt2$ gives
\[
        |b|=2\sqrt2\,|a_2(E)|,\qquad
        |c|=4\sqrt2\,m_2,\qquad |b|+|c|\le1 .
\]
The notation for an orbit uses any representative
inside absolute values. Also
$|a_3(E')|^2\le2(1/24-m_3^2)$ by the norm bound.
Since $2m_1\le |a_1(E)|+|a_1(E')|$, we obtain
\[
    2(m_1+m_2)\le 1/\sqrt8+\sqrt{2(1/24-.174^2)}
             <.505 ,
\]
contrary to $m_1+m_2>.435-.1803$.

\subsection{A non-self-dual orbit of size eight at twelve}

Suppose the whole support $E$ of a marked $A$ is
one non-self-dual orbit. Its kernel quotient has
size at most four. If the row has size four the
mask is $90$ or $150$. If it has size two the mask
is $18$ or extends to one of $50,90,150$, the larger
cosets containing the two observed types $1,4$,
with the constant coefficient omitted. An imbalance
requires signature $\pm\eta_1$. Orient a representative
so $A_Y=1$, changing the sign of $\alpha_Y$ if
needed. Then $J_1(\beta)=J_1(\alpha_Y)$ by
$\sum_Z A_Zp_Z=-m_1$ and averaging over all translates.
The residue test rules this out except at mask $90$.

In that mask $E$ has no contact at three. We have
$|x_4|=4$ and all coordinates other than $x_4,x_6$
vanish. Put $B=x_4/4$ and $B'=x_6/16$ on $E$,
extended by zero, and put $W=W_4$. Thus
\[
    32 c|_E=B+\sqrt2 B',\qquad
    F=(32c|_E)^{-1}=
       \begin{cases}
         B & B'=0,\\
         -B+\sqrt2 B'& B'\ne0 .
       \end{cases}
\]
The inverse is entrywise on $E$, with zero extension.
Here $B$ has signed type $\eta_4$. In the nonzero
case $B'=\sqrt8 PCW_6$ and $PCB'=W_6/\sqrt8$ by
\eqref{eq:mfeb}. Also $PQB'=0$. Indeed $B'$ is fixed
by the upper unipotents, with dyadic character
$\chi_8$. Moving the upper translation by one past
the lower translation of parameter $-4$ changes
the latter parameter by a multiple of sixteen and
introduces the diagonal at $1-4\equiv5\bmod8$.
Consequently $T_2 QB'=-QB'$.

Use $w=e_0+e_2$ and $\gamma_g=64 c_{A_g}$. We have
\[
 Q^{-1}w=w+(A-W_1)/4,\qquad
 Q_{Y,A_g}=A_Y\eta_1(g)/8\quad(Y\in E).
\]
For every label $T$ in the vacuum block at two use
$f(Z)=C_{T,Z}/c_Z$ there. Applying integrality at two
of $Q D_f Q^{-1}w$ at the vacuum as in
Section~\ref{sec:octmultifiveangular} gives $C(F+d)$
integral at two, where $d$ is the induction column
\[
       d_g=(2+16[g\in\{0,2\}])/\gamma_g .
\]
The span check of that section gives $d+2W$ in the
integral span modulo $64$ of the translated order
columns. We obtain $C(F-2W)$ integral at two.

On the trivial dyadic type use $K=PCP$ and the
first-level projection $J$ of that section. Recall
$2K^2=K+J$, $KJ=K$, $JW=W$. On $E$ we have
$KW=B/4$ and $KB=kB$ by transitivity, with
$k=\langle B,KB\rangle/8$ rational and integral
away from two. Thus $k\equiv1/2\bmod1$ since
$PCB'$ vanishes on $E$. The eigenvalues of $K$
are $1,-1/2,0$, and the lower endpoint is excluded
by $\langle B,KW\rangle=2$ and $B\perp W$.
It follows that $k=1/2$ and $\|JB\|^2>4$.
In fact equality in the weak inequality would give
$KB=JB$ and hence $\langle B,KW\rangle=0$.
Since $Q$ is the identity on this first level,
\[
      q'=\langle B,QB\rangle/8,\qquad
              \Re q'>0,\qquad |q'|\le 1.
\]
Moreover $QB|_E=q'B$ by transitivity since the signed
diagonals commute with $Q$ at level sixteen.
We have $q'\in\Z[1/2,\mathrm i]$ by the expression
$Q=CT_2^4 C^{-1}$ and the rational dyadic entries of
$C^{-1} B$.

We next obtain a self-dual contact label. Write
$G'=-\mathrm i PCW_1$ and $X=(W_1+A)/4$, both of
norm one. We have $QG'=G'$. In fact $C^{-1}PC W_1$
is the average of the lower unipotents on $W_1$.
It is fixed by $T_2^4$, since moving this upper
translation past a lower one of parameter $m$
permutes the parameters by $m\mapsto m/(1+4m)$
and the diagonal at $1+4m$ has $\chi_4$-value one. With $M,N$ as in \eqref{eq:mfendcontact}
at three, now on type one,
\[
                |\langle X,MN G'\rangle|=4\sqrt3\,m_1>.824 .
\]
Since $\|N-2/5\|\le3/5$, we have
$\langle X,M G'\rangle\ne0$. Commutation with $Q$
gives
$\langle W_1,M G'\rangle=\langle A,M G'\rangle\ne0$.
Thus $G'$ has entries both on contact blocks at three
and off them.

For this argument the \rankfile{checks/octmultifiveend.cc}{verifier} uses the $124$
assignments admitting the indicated row shapes on
a marked $A$. Enumerate the possible $x$ coordinates
alone with $x_1>0$, by the last seven rows of the
triangular congruence system in the order
$(u,z,x)$, using the same orbit sizes, individual Gram
bounds and tests of $C$ entries as before. The last
seven rows involve $x$ alone. The enumeration gives
$3164$ rows with at most $279$ recursive calls per
assignment. All have $x_1=16$ or $32$.

Take a contact label $T$ in the support of $G'$.
The signed kernel quotient allows both types one
and two, by $G'_T\ne0$ and contact. The orbit thus
has size at least two. Since $|G'_T|=|x_1|/32$
and some mass is off contact, necessarily $|x_1|=16$
and the orbit has size two. It is self-dual with
the two signed types just given. Choose its orientation
so $(CW_1)_T=\mathrm i/2$. For $Y\in E$ we have
\[
                  C_{T,Y}=\mathrm i A_Y/16 .
\]
Indeed only type one is common, since $E$ omits type
two. The Weyl operator preserves these quadratic types
and $(CA)_T=(CW_1)_T$. This determines the scalar by
summing against $A$.

Read $Q D_f Q^{-1} w$ at $Y\in E$ with this $T$. It gives
\[
  A_Y(Cd')_T+\frac{\mathrm i}{2}(Q F)_Y
       \quad\text{integral at two},\qquad
   d'_g=(8[g\in\{0,2\}]-2)/\gamma_g .
\]
Indeed on $E$ the entries of $f$ are $2\mathrm i A_Y F_Y$.
The first term is integral at two by the same
$x$-row enumeration. For $x_1=16$ use all translates
with projected row size one, or size two allowing
type two, and test the indicated linear sum with
$64 C_{T,A_g}$ before division by $64$.
Since $PQB'=0$, the second term forces $q'/2$
integral at two, impossible for this nonzero Gaussian
dyadic number of absolute value at most $1/2$.
This proves balance of the orbit.

\subsection{The other non-self-dual orbits}

For a marked $U_2$ consisting of one non-self-dual
orbit the proof of balance at conductor eight in
Section~\ref{sec:octmultifiveangular} applies unchanged.
To specify the inputs, the angular tags give
$\ell_8>.60179$, $\ell_{120}>.76241$ and the primitive
test gives denominators dividing two for $v_k,w_k$.
The row and unit tests above give the same mask,
$U_7$, and residue restrictions. The proof for mask
$60$ allows $X_{24}$ or $X_{40}$ to vanish, since
their terms in $\gamma_g$ are still divisible by
$2\sqrt2$. In particular we retain the following
conclusion of that proof independently of the orbit.
For $k=3,5,11,13$ the support of $v_k$ has
\begin{equation}\label{eq:mfendpure}
          p_T=(v_k)_T/(8\sqrt2),\qquad
              (SW_2)_T=(v_k)_T/\sqrt2,\qquad
                      \|v_k\|=1 .
\end{equation}
Here $k+8$ follows from $k$ by a dyadic diagonal.
Each such $T$ is fixed positively by every odd
local group.

For $n=0$ all actual orbits are balanced by the
signature. For $n>0$ each non-self-dual orbit uses
at least two copies of a row orbit. The only remaining
possibilities are size four with $s=2$, including
the possibility of two such orbits on a marked
column. They have the observed mask since the two
kernel orbits are dual pairs. If such an orbit in
$U_i$ fails to balance, then at masks $18,20$ we
have $\lambda_4 a_4^2\ge a_i^2$ by the Pell estimate
of Section~\ref{sec:octmultifiveangular}. At mask
$66$ we have $i=1$ and
\[
                \alpha_Z=x\sqrt3+y\sqrt{10}.
\]
Imbalance requires signature $\pm\eta_1$, so
$|x|\sqrt3>|y|\sqrt{10}$, and $y$ is nonzero
since $n=3/2$. The quotient by the conjugate obtained
by negating $\sqrt{10}$ is a positive norm-one unit
$a+b\sqrt{30}$ with $a>1$ integral. Thus $a\ge11$ and
\[
        \frac{a_6(Z)^2}{a_1(Z)^2}
          =\frac{10y^2}{3x^2}=\frac{a-1}{a+1}\ge5/6.
\]
Here $\lambda_6 a_6^2\ge a_1^2$.

\subsection{An overlap on four labels}

Let $H$ be a common support of size four inside the
two columns. It is one orbit with mask $150$, $n=1$,
and all four labels are self-dual with positive indicator.
In each column separately the signs on $H$ are
balanced or uniform by the signature. Uniformity in
either column would force four opposite signs on the
complement in that column, by balance on the self-dual
part. In particular for $A$ this is impossible by the
three-line argument with $D=2A|_H-A$ above.

Suppose this happens for $U_2$ and take $D=2U_2|_H-U_2$,
orthogonal to $W_2,U_2$ and of squared norm eight.
For $T$ in \eqref{eq:mfendpure} we have on $H$
\[
                       S_{T,Y}/p_T=b(U_2)_Y
                  \qquad\text{with } b\in2\Z .
\]
Indeed the odd stabilizer of $T$ permits only types
zero and two, and the constant type is absent since
the signed coset has mask $150$. No kernel averaging
is needed on $H$. The numerator on this orbit transforms
by type two, as does $p_T$, so $b$ is a rational algebraic
integer. Its residue at two is zero by the common
geometric block and $n=1$ on $H$.

By $SU_2=T_2^8 SW_2$ we get
$(SD)_T=(1+b)(v_k)_T/\sqrt2$ on these positions.
Consequently the squared norm on primitive phases is
at least two, and $D_+=(D+VD)/2$ has squared norm at
most six. It is still orthogonal to $W_2,U_2$.
The shifted column
\[
             (P P_* S W_2-PCW_2/3)/\sqrt8
\]
is fixed by $V$. Indeed $V$ fixes both unprojected
images, and commutes with the projections on this
type, since the lower parameter $-8$ commutes with
upper translations up to the diagonal at nine.
The absolute values of the pairings with $W_2,U_2$
are $\sqrt8\, m_2$ and with $D_+$ at least $\sqrt8\,m_2$,
using $x_2=0$ on $\mathcal U$ and the uniform sign
of $D$. Thus
\[
            (2+8/6)m_2^2\le B_2=1/36,
\]
contrary to $m_2>.092$.

\subsection{Summing the estimates}

Outside the first initial case $x_2=0$ throughout
$\mathcal U$. In that first case the cost on $A$
is already at least $2m_1^2$, the supports are
disjoint, and $x_2$ vanishes on the support of $U_2$.
Indeed its squared norm is exhausted on $E$.
For the rest, on any union $H$ of actual orbits
use the unshifted formula
\[
       \frac18\sum_{Z\in H}\sum_i a_i(Z)^2
                                  =8\sum_{Z\in H} p_Z^2 .
\]
This is Parseval and signed translation. For each
column $U_i$ present on $H$ put
\[
    r_{i,H}=\|U_i|_H\|^2/8,\qquad
    b_{i,H}=\sum_{Z\in H}(U_i)_Zp_Z
             =\frac18\sum_{Z\in H}(U_i)_Z a_i(Z).
\]
On each separate support use the balanced part as
one set and each remaining size-four orbit as its
own set. The weighted cost on each is at least
$2b_{i,H}^2/r_{i,H}$ by Cauchy--Schwarz. On the
balanced part use the larger of the two contributions
of opposite signs and positivity of $p_Z$. On a
remaining orbit use the additional coefficient of
weighted square at least $a_i(Z)^2$ just proved.

Use any common support as one set $H$. Both columns
are balanced there, including in the size-eight case
since no size-four non-self-dual orbit can occur
there with $s\ge4$. They are orthogonal and each
pair of signs occurs equally often. Write
$r=r_{1,H}=r_{2,H}$. The positive part of
$b_{1,H}A|_H+b_{2,H}U_2|_H$ has squared norm
$4r(b_{1,H}^2+b_{2,H}^2)$, and the full vector
pairs with $(p_Z)$ to give $b_{1,H}^2+b_{2,H}^2$.
Thus the same lower bounds on the two costs hold
additively. Removing this balanced part leaves the
previous balance conclusions on the separate
supports.

Finally sum by Cauchy--Schwarz using
$\sum_H r_{i,H}=1$ and $\sum_H b_{i,H}=-m_i$.
The total off-induction cost is at least
$2m_1^2+2m_2^2$. This contradicts \eqref{eq:mfendstrict}
by \eqref{eq:mfendcost}, proving
Proposition~\ref{prop:octmultifiveend}.%

\rankchapter{oct60eighth}{Odd blocks and the geometry of two supports}{%
The blocks at three and five constrain which induction labels
can meet a given support. We combine these restrictions with the
moments of the rotations at two.}
\section{A single conductor on the primitive eighth roots}
\label{sec:oct60eighth}

\begin{proposition}\label{prop:oct60eighth}
The second profile in Proposition~\ref{prop:oct60separate}
is impossible. Thus at most $1926$ tuples in $42$ orders
can occur.
\end{proposition}

\begin{proof}
At every primitive eighth root only the two modes of
conductor twenty can occur in the $C$-image of induction,
by Section~\ref{sec:oct60gram}. The same holds for the
$S$-image, since $S=OC$ with $O=S_*$ preserving the phase.
We prove
\begin{equation}\label{eq:oct60eighth}
                  \sqrt{20}\,|\Re\widehat y_{20}|<.92 .
\end{equation}

Let $e$ be the unit induction vector for $\xi\chi$.
Write $\Omega$ for the set of labels $Z$ in the
geometric vacuum block at two with $T_2(Z)$ primitive
of order eight. Set $v=Ce$, $w=Se$.
As in Lemma~\ref{lem:oct40phase},
\[
 \widehat y_{20}=\epsilon\sum_{Z\in\Omega}
                   T_2(Z)^2 v_Z w_Z,\qquad
 5\sum_{Z\in\Omega}|w_Z|^2\le
                \sum_{Z\in\Omega}|v_Z|^2=\tfrac12 ,
\]
up to conjugating the Fourier convention, with
$\epsilon$ a fourth root of unity. Indeed take the
second and sixth moments on all phases. They are
opposite by the local character at two, and half
their difference keeps exactly the primitive eighth
roots. Odd Bruhat identifies the second moment with
$\widehat y_{20}$ up to the odd diagonal at two.
The norm inequality uses that the input and the
retained output have $T_*=1$, and the odd type has
conductor five.

Write $A=32S_{Z,0}$, $B=\sigma A$, so the entries
$32S_{Z,A_g}$ are
$(-1)^k(A,B,-A,-B)_j$ for $g=\sigma^j\tau^k$.
Similarly write $32C_{Z,A_g}=\mathrm i(-1)^k(a,b,-a,-b)_j$.
Thus, possibly replacing $\mathrm i$ inside both
parentheses by $-\mathrm i$,
\[
    v_Z=\mathrm i\sqrt2\,(a+\mathrm i b)/32,\qquad
    w_Z=\sqrt2\,(A+\mathrm i B)/32 .
\]
In each of the $160$ remaining tuples the row lists
of Section~\ref{sec:oct60span} give, up to order,
\[
             (|a|,|b|)=(2,2),(4,4),(2,6).
\]
The cost at twenty of an orbit of two rows is
$8(a^2+b^2)$. The nonzero phase budgets are $256$
or $512$. Hence the fraction of the squared norm of
$v$ on the last type is at most $320/512=5/8$,
since there can be at most one such orbit per phase.

We determine the possible directions of $(A,B)$.
Use $Y=2\cos(\pi/10)$ as in Section~\ref{sec:oct60base}.
The element $A/Y$ belongs to $\Q(\sqrt5)$ since
$\tau$ and $\sigma^2$ negate both numerator and
denominator. Its ideal is invariant under conjugation,
as both factors generate Galois invariant ideals.
Consequently, with $r=v_2(a)$,
\[
           A=\pm\frac{2^rY(\sqrt5)^j\phi^k}{5n},
           \qquad j=0,1,\quad k\in\Z,\quad n>0\ \text{odd}.
\]
Indeed in the quadratic field an invariant fractional
ideal is rational up to the ideal of $\sqrt5$, and
the units are generated by $-1,\phi$. The valuation
at two follows from Lemma~\ref{lem:localentry}.
Also $32/A$ is integral since its square is the
formal codegree, which forces the indicated rational
denominator. If $j=1$ then $5\mid n$, since otherwise
the formal codegree has valuation $1/2$ at five,
contrary to Lemma~\ref{lem:localinertia}.
The residue of $A/(\mathrm i a)$ is one by
Section~\ref{sec:oct60regular}. Since $Y^2=2+\phi$,
this gives $k\equiv1\bmod3$. In particular
\[
                     |A/B|=\phi^{2k+1}.
\]

Put $q_Z=\sqrt5\,|w_Z|/|v_Z|$ and let $d_Z$ be
the larger of the absolute real and imaginary parts
of $v_Zw_Z$, divided by $|v_Zw_Z|$. If $|a|=|b|$
then $d_Z\le\sqrt{(5+\sqrt5)/10}<.851$,
using $|2k+1|\ge3$. Otherwise $d_Z\le
(3+\phi^{-9})/\sqrt{10}<.954$ when $|2k+1|\ge9$.
In the two exceptional directions $k=1,-2$ with
$(|a|,|b|)=(2,6)$ up to order, we have
\[
               q_Z^2=\frac{5^j}{5n^2}\le\frac15 .
\]
Thus in every case, for $g=.92$ and
$c_Z=.851$ or $.954$ according as $|a|=|b|$ or not,
\[
                   2g q_Z d_Z\le g^2 q_Z^2+c_Z^2 .
\]
The exceptional case uses $2g/\sqrt5<.954^2$.
Taking averages with weights $2|v_Z|^2$, the mean
of $q_Z^2$ is at most one and that of $c_Z^2$ is
at most $(3\cdot.851^2+5\cdot.954^2)/8<g^2$.
This proves \eqref{eq:oct60eighth}.

Finally, in the tangent calculation of
Section~\ref{sec:oct60separate} add
$c\Re(\xi\chi)_i$ to $B_i$ in place of the
adjustment to $A_i$, and subtract $.92|c|/\sqrt{20}$
from the bound. Use $l=1/8$ with
$(x,y,h,c)=(3/2,3/8,0,-1/8)$ for $z_0$.
For the tangent take
\[
 \begin{split}
 100(t,x,y,h,c)&=(706,1317,827,0,-152),\\
 100(a_1,\ldots,a_7)&=(73,92,77,168,56,136,122).
 \end{split}
\]
The margin at both endpoints again exceeds $1/200$.
The checks are in \rankfile{checks/oct60eighth.cc}{\nolinkurl{checks/oct60eighth.cc}}
and \rankfile{checks/oct60eighth.py}{\nolinkurl{checks/oct60eighth.py}}.
\end{proof}
\subsection{A second direction at twenty}
\label{sec:oct60direction}

\begin{proposition}\label{prop:oct60direction}
At conductor $60$, at most $1820$ tuples in $42$ orders can occur.
\end{proposition}
\begin{proof}
For $106$ tuples the profile at scale $16$ is
\[
            (16,16,16,8,16,0,0,16,16,-16,0,-16)
\]
and the same row test as in Proposition~\ref{prop:oct60eighth}
gives $|a|=|b|$ throughout. Use the Fourier convention
$\eta=\xi\chi$, $R=\sum_g\eta(g)y_g$.
We claim
\[
        \sqrt{20}\,|\Re R|<.851,\qquad
        \sqrt{20}\,|\Re R-.11\Im R|<.794 .
\]
The first follows from the same weighted average with
only the equal absolute values.

For the second, take $e_g=\eta(g)/\sqrt8$.
The compression of $ST^2S$ to induction has entries
$y_{gh}$ at $g,h$ by the second indicator formula
and the inverse pairing in Section~\ref{sec:octthird}.
Thus $R=e^t ST^2S e$. The odd diagonal at two
has eigenvalue $\pm\mathrm i$ since $\eta(\sigma\tau)
=-\mathrm i$. Thus its factor times the square of
a primitive eighth root is a real sign. The direction
to estimate on each label is consequently the indicated
one on
\[
                     \mathrm i(a+\mathrm i b)(A+\mathrm i B).
\]
We may suppose $a=b$. Indeed when $a=-b$, replace
$(a,b)$ by $(-b,a)$ and $(A,B)$ by $(B,-A)$, preserving
the product and replacing $A$ by its $\sigma$-conjugate.
With the notation of Proposition~\ref{prop:oct60eighth},
\[
      A/B=(-1)^{j+k}\phi^{2k+1},
\]
since $\sigma Y=Y/\phi$. The new value of $d_Z$ is
\[
         \frac{|1.11A+.89B|}{\sqrt{2(A^2+B^2)}}.
\]
If $|2k+1|\ge9$, it is at most
$(1.11+.89\phi^{-9})/\sqrt2<.794$. For $k=1,-2$
and $j=0$ its two values are $v+.11u,u-.11v$,
where $u,v$ are the positive square roots of
$(5+\sqrt5)/10,(5-\sqrt5)/10$, respectively.
Both are less than $.794$. For $k=1,-2$ and $j=1$
we have $q_Z^2=5/n^2\le1/5$.
Since $d_Z\le\sqrt{1+.11^2}$ in this last case,
\[
               2 q_Z d_Z < .794(1+q_Z^2)
\]
in every case. Averaging proves the claim.

First take $l=.1217$ using the same multipliers as
in Proposition~\ref{prop:oct60eighth} with $.851$
in place of $.92$. Then use the second direction
in place of the real part, so the coefficient added
to $B_i$ is $c(\Re\eta(g_i)-.11\Im\eta(g_i))$ for
$g_i=\sigma^{-j}\tau^k$, $i=2j+k$.
Subtract $.794|c|/\sqrt{20}$. Split the interval
$[l,1/7]$ at $.127,.1324$, and take these rows in order,
again with $h=0$.
\[
 \begin{array}{c|c|r|r|r}
 100t&100(a_1,\ldots,a_7)&100x&100y&100c\\\hline
 1332&(62,164,98,151,53,98,105)&2316&1323&-334\\
 1029&(62,156,99,155,55,99,102)&1857&1152&-276\\
 463&(62,144,101,157,59,101,98)&977&859&-180
 \end{array}
\]
All endpoint margins exceed $1/500$. The count
and inequalities are checked in
\rankfile{checks/oct60direction.cc}{\nolinkurl{checks/oct60direction.cc}} and
\rankfile{checks/oct60direction.py}{\nolinkurl{checks/oct60direction.py}}.
\end{proof}
\section{The fourth rotation and the block at three in conductor 60}
\label{sec:oct60contact}

Let $C=S_2$, $W=CT_2^4 C^{-1}=ST_2^4 S^{-1}$ and
$q=32p$ as before. The following argument uses the
short column of $4W$ to compare two different primes.

\begin{lemma}\label{lem:oct60contact}
In Proposition~\ref{prop:oct60direction}, $786$ tuples have
\[
                  b_{12}=b_{60}=1/2,\qquad b_{20}=0,
\]
where $b_d$ is the mass at order eight.
For $746$ of these, the images by $W$ of the
induction modes at twelve and sixty are supported
outside all geometric blocks of induction at three.
The other $40$ have order index $14,18$ or $19$ in
Section~\ref{sec:oct60fixed}.
\end{lemma}

\begin{proof}
Put $H=\{1,\tau,\theta,\rho\}$, where
$\theta=\sigma^2$ and $\rho=\theta\tau$, and
$\epsilon=\chi|_H$. Write $E$ for the orthogonal
projector on the two indicated induction modes.
The induction compression of $W$ is $1-E$ by
Lemma~\ref{lem:octlastdiag}, and $W$ fixes their
orthogonal complement in induction. Thus
\[
   4We_0=4e_0-\sum_{h\in H}\epsilon(h)e_{A_h}+a,\qquad
   \|a\|^2=4 ,
\]
where $a$ is off induction. The two images in the
statement are supported on the union of the supports
of $a$ and its translate by $\sigma$.

In fact $a$ is integral. Take the diagonal of character
values of $A_\sigma$ as in Lemma~\ref{lem:octlastdiag}.
Apply its integral conjugate by $W$ to
$e_0-e_{A_\theta}$, a fixed vector. Off induction
the result is $a(d-\theta d)/4$, where
$d=\sigma(q)/q$. By Theorem~\ref{thm:oct60top}
the difference has valuation two. The entries of
$W$ are rational and integral away from two. This
proves the assertion. In particular $4W$ is integral
on the entire space, since it is a multiplication
matrix by Verlinde.

Take the odd diagonal involutions at three and five
over $\rho,\theta$, respectively. They commute with
$C,W$, act on induction by the translations in $H$,
and act on $a$ by $\epsilon$. Its support is in the
vacuum block at two and on $T_2=1$, by the upper
unipotent calculation of Section~\ref{sec:oct60gram}.
If $a$ has a single entry of modulus two, its label
satisfies $\tau\alpha=-\alpha$ for $\alpha=32 S_{Z,0}$.
This precludes the vacuum block at three by
\eqref{eq:oct60gain-tau}, and likewise any induction
block there by translation.

\smallskip
\noindent\emph{Four positions.}
Orient the other possibility by taking $a_Z=1$ on
its four positions, denoted by $A$, with signed basis
vectors. We claim that each $c_0(Z)=32 C_{Z,0}$ has
odd Gaussian norm. Write $c_j(Z)=32 C_{Z,A_j}$ and
$f(Z)=c_j(Z)/c_0(Z)$, where the column subscript
denotes a group element. For each $j$ we have
\begin{align*}
 8 f(0)+\sum_{h\in H}f(A_h)+\sum_{Z\in A}f(Z)&\equiv0\pmod {16},\\
 -8 f(0)^2+\sum_{h\in H}f(A_h)^2+\sum_{Z\in A}f(Z)^2
                                            &\equiv0\pmod {32}.
\end{align*}
Indeed the first uses integrality of
$W\operatorname{diag}(f)W$. For the second use
Lemma~\ref{lem:localadjacent} at $m=4$ on induction.
Here $R_{4,2}=D_2(-1) W$ and $R_{8,2}=D_2(-1)$,
so removing the common signed permutation gives
$W\operatorname{diag}(f^2)W\equiv\operatorname{diag}(f^2)$
modulo two on those positions.

Take the phase-one row lists used in
Section~\ref{sec:oct60span}. For each signed row
take its orbit under
$c_j\mapsto\epsilon(h)c_{h^{-1}j}$, $h\in H$.
Use multisets of these orbits with four rows in
total, bounded by the five phase costs. This allows
coincidences, since each row in a given orbit has
the same multiplicity. Require
\[
       \sum_{Z\in A}c_j(Z)=
            \sum_{h\in H}\epsilon(h)c_j(A_h)
\]
by $CW=T_2^4 C$ at the induction entries. Summed
over the $786$ tuples this leaves $45774$ multisets
having at least one even norm. None satisfies both
congruences for all $j$.

\smallskip
\noindent\emph{The projection at two.}
Suppose a position of $A$ meets a block of induction
at three. Put $\alpha=32 S_{Z,0}$ there, with its
orientation. This is a unit at two by
Lemma~\ref{lem:localentry}, with residue one since
the ratios $g\alpha/\alpha$ agree in the residue
field with $gq/q$. Its ideal is Galois invariant,
its trace is zero and
\[
             \Tr\big(\alpha\textstyle\sum_g g A_2\big)
                                      \subset32\Z_2 .
\]
Indeed use the signed forgotten dimensions and
orthogonality to the induction sum. The exponent
at $s=\sqrt3$ is odd and the unit part at three
is nonsquare, as in Section~\ref{sec:oct60gain}.
These properties hold for every translate of the
vacuum block.

If the position has nontrivial stabilizer in $H$,
the corresponding $h$ satisfies
$h\alpha=\epsilon(h)\alpha$. The cases $\tau,\theta$
are impossible since the unit part at three would
be fixed by the ninth power and hence square.
It remains to test $\rho\alpha=-\alpha$.
For trivial stabilizer the four positions form one
orbit. Reading $SW=T_2^4 S$ at the vacuum gives
\[
           L(\alpha)=L(q),\qquad L=(1-\tau)(1+\theta).
\]
We describe the small residue tests for these two
alternatives in \rankfile{checks/oct60contact.cc}{\nolinkurl{checks/oct60contact.cc}}.

First use the mixed signatures other than the two
signatures of the mode at five. These are the
$31744$ projective residues at eight in
Section~\ref{sec:oct60gain}. Intersect with the trace
lattice above reduced modulo eight. At each of the
$33$ orders none satisfies $\rho\alpha=-\alpha$
modulo eight or $L(\alpha)=L(q)$ modulo sixteen.
Here $(1-\tau)\mathcal O\subset2\mathcal O$,
and we allow all odd scalings relative to the
projective possibilities for $q$.

For the two remaining signatures, $\rho\alpha=-\alpha$
is impossible already by signs. The products in
the nine-factor list of Section~\ref{sec:oct60fixed}
with these signatures and the required behavior at
three have codes $391,510$. Up to sign use the
representatives of classes $1670,1791$ multiplied
by $\phi,\phi^{-1}$, respectively. Lift these
projectively to sixteen with residue one at two as
in Section~\ref{sec:oct60base}. Require the trace
congruences modulo $32$ and the equality of the two
$L$-values modulo $32$, again up to odd scaling.
Only the three specified indices admit this.
Finally translations preserve the union of the
geometric blocks in question, giving the lemma.
\end{proof}
\subsection{The cost of the separation at three}
\label{sec:oct60miss}

\begin{proposition}\label{prop:oct60miss}
At most $1524$ tuples in $39$ orders can occur.
\end{proposition}

\begin{proof}
Use the preceding separation at three for the unit
induction vector $e$ of conductor twelve. Thus
$W e$ has no support in the geometric blocks at three
of the induction labels, where $W=C T_2^4 C^{-1}$.
Here $u_{12}=b_{12}=1/2$.
On the local upper triangular types of this character
write brackets for compression and put
\[
 X=-2\mathrm i[C],\qquad Y=-\mathrm i[V],\qquad
 M=\mathrm i\sqrt3[S_3],\qquad
 H=\prod_{\ell\ge5}[S_\ell].
\]
These are commuting self-adjoint contractions.
In detail, $X,Y$ have disjoint supports on $E_2$
and $1-E_2$ at two by Lemma~\ref{li:shell}.
These spaces are respectively $W=1,-1$ by
\eqref{li:levels} and Theorem~\ref{thm:oct60top}.
The local characters at two and three are odd
quadratic, giving skew adjoints for the corresponding
Weyl operators. On $1-E_2$ the operators $T_2^2$
and $T_2^{-2}$ are opposite on the Weyl image,
which gives self-adjointness also for $Y$.
The spectrum of $H$ is in $[-1/5,1]$ by
\eqref{li:trivial}.

Taking expectations on $e$ we have
\[
 \sqrt{12}\,\widehat p_{12}=\langle X M H\rangle,\qquad
 \sqrt{12}\,\widehat y_{12}=-2\langle Y M H\rangle,\qquad
                          \langle W M\rangle=0 .
\]
Indeed the odd diagonal at two acts by $\chi(17)=-1$
by Bruhat, and the last equality follows by block
preservation at three. In the notation of
\eqref{eq:octdual}, with $s=s_{12}$, $w=w_{12}$,
use any real $\lambda$ and take
\begin{align*}
 J_{12}(a,b,c)
 &=\sum_{\delta=\pm1}
 \tfrac{1/2+2\delta s}{2}\,
 \max\{|\delta a+\lambda|,|-\delta a/5+\lambda|,3|c|/2\}\\
 &\quad+\sum_{\delta=\pm1}
 \tfrac{1/2+\delta w}{2}\,
 \max\{|2\delta b+\lambda|,|2\delta b/5-\lambda|\}.
\end{align*}
For this bound add $\lambda WM$ to $aXMH-2bYMH$.
On $E_1$ at three use the two endpoints for $H$.
On the complement $M$ vanishes and the third column
has cost at most $3|c|/2$, only on $W=1$, by
Section~\ref{sec:octthird}. For $X$ on $W=1$ and $Y$
on $W=-1$ use convexity between $-1,1$ with the
indicated weights, since their expectations on $e$
are $2s,w$. This proves the formula.

Apply this cost to three profiles of
Section~\ref{sec:oct60quint} at scale $16$.
\[
\begin{array}{c|r|r}
 &\text{profile}&\text{excluded}\\ \hline
1&(8,16,8,16,8,8,0,0,16,0,-16,0)&256\\
2&(16,0,8,16,8,8,0,16,-16,0,-16,0)&16\\
3&(16,16,8,16,8,0,0,16,16,0,-16,0)&24
\end{array}
\]
Take $(4s,2w)=(1,1)$ throughout and also $(1,0),(0,1)$
in the first profile, allowing simultaneous negation
by changing the sign of $\lambda$.
Keep all other costs and set $h=0$ in \eqref{eq:octdual}.
For the second profile $(x,y,\lambda)=(5,2,-2)$ gives
a positive lower bound for zero. For the first and third
take $t=1$ and $(x,y,\lambda)=(2.5,1.5,-1),(3,2,-1.5)$
respectively, with $A=B=0$. This gives $z_0>l+2^{-440}$
for $l=.122,.13$. Now use the tangent test of
Section~\ref{sec:oct60quint} on $[l,1/7]$ with the rows
\[
\begin{array}{r|r|r|r|r}
 t & 100(r_1,\ldots,r_7)& x&y&\lambda\\\hline
 8&(60,94,79,57,173,118,165)&17.8&15.1&-8.75\\
 3&(70,110,120,50,210,80,120)&20&19&-10
\end{array}
\]
respectively. Each endpoint margin exceeds $1/100$,
contradicting \eqref{eq:octpure} by
Proposition~\ref{prop:oct60energy}.
See \rankfile{checks/oct60miss.cc}{\nolinkurl{checks/oct60miss.cc}} and
\rankfile{checks/oct60miss.py}{\nolinkurl{checks/oct60miss.py}}.
\end{proof}
\section{The conjugate pair at conductor twenty}
\label{sec:oct60twosupport}

Retain $C,W,q,H,\theta,\rho$ from Section~\ref{sec:oct60contact}.
Of the tuples of Proposition~\ref{prop:oct60miss}, $500$ in
$19$ orders have
\[
                  b_{20}=1/2,\qquad b_{12}=b_{60}=0.
\]
We use both columns of the last dyadic involution on this pair.
Write $\eta=\xi\chi$, $\epsilon=\eta|_H$ and $N'=4W$.
Off induction set
\[
              a_Z=N'_{Z,0},\qquad b_Z=N'_{Z,A_\sigma}.
\]

\begin{lemma}\label{lem:oct60twosupport}
The supports of $a,b$ are disjoint, each consisting of
four entries of modulus one. Put $\Omega$ equal to their union.
If the order index is different from $18$ or $t_5=0$, the
following assertions hold.
\begin{enumerate}
\item The signs of the conjugates of $S_{Z,0}$ for
$Z\in\Omega$ are, up to overall sign, the character at
twelve or sixty.
\item The set $\Omega$ misses all geometric blocks of
induction at three and at five.
\end{enumerate}
This applies to $470$ of the $500$ tuples. In $148$
of them only the sign at sixty is needed.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:oct60contact}, the two columns are
integral and orthogonal, of squared norm four off induction.
Here use $e_0+e_{A_\theta}$ in the integrality argument,
since $\epsilon(\theta)=-1$. On induction $N'$ is four
times the complement of the projection to the conjugate
pair. Its column at $0$ is
$4e_0-\sum_{h\in H}\epsilon(h)e_{A_h}$.
Take the diagonal lifts at five of order four and at three
of order two. Their group acts on induction by translation,
and the lifts inducing $\sigma,\tau$ send the row
$(c_j,a,b)$ at a label to
\[
           (c_{\sigma^{-1}j},-b,a),\qquad
           (c_{\tau j},-a,-b),
\]
respectively, up to simultaneous negation. Here
$c_j=32C_{Z,A_j}$ as before. In particular the two supports
are translates and lie in the geometric vacuum block at two,
on $T_2=1$.

\smallskip
\noindent\emph{The local columns.}
Take the phase-one lists of Section~\ref{sec:oct60span}.
Adjoin $a,b\in\{0,\pm1,\pm2\}$, not both zero.
By Lemma~\ref{lem:localadjoint} require
\[
           v_2(c_0)<3+v_2(a),\qquad v_2(c_0)<3+v_2(b),
\]
using $v_2(0)=+\infty$. Indeed $R_{4,2}=D_2(-1)W$ and $D_2(-1)$
translates induction by $\tau$. Thus the vacuum
entry of $R_{4,2}$ has valuation $-2>-5$. Use the
strict inequality with row indices $A_\tau,A_{\tau\sigma}$.
Take multisets of the orbits of these rows up to sign,
using the two norms, orthogonality and the five cost bounds.
Also require
\[
 \sum_Z c_0(Z)a_Z=\sum_{h\in H}\epsilon(h)c_0(A_h),
 \qquad
 \sum_Z c_0(Z)b_Z=\sum_{h\in H}\epsilon(h)c_0(A_{\sigma h}),
\]
from $CW=T_2^4 C$. The sums on the left are off induction.

On the two indices $0,A_\sigma$ use the congruences
\begin{align}
 N'\operatorname{diag}(f)N'&\equiv0\pmod {16},\notag\\
 N'\operatorname{diag}(f^2)N'&\equiv
               16\operatorname{diag}(f^2)\pmod {32}.
                                  \label{eq:oct60tworot}
\end{align}
These follow as in Lemma~\ref{lem:oct60contact} for
$f=c_j/c_0$. Use also the first on products of two
such functions, by multiplication in the character algebra.
Only the following multisets remain. Write $A$ for the
support of $a$. In all cases $|A|=4$, $|a_Z|=1$ there,
and similarly for $b$. The stabilizers refer to the rows
up to sign under $H$.
\[
\begin{array}{c|c|c|r}
 \text{stabilizer on }A&\text{supports}&
 \text{distinct rows on }A&\text{multisets}\\ \hline
 1&\text{disjoint}&4&3432\\
 \langle\tau\rangle&\text{disjoint}&4&1856\\
 \langle\tau\rangle&\text{disjoint}&2&732\\
 \langle\tau\rangle&\text{equal}& &632
\end{array}
\]
The valuations $v_2(c_0)$ are zero or one, and zero
throughout in the first and third lines.

The actual labels on $A$ therefore form either one
regular $H$-orbit or two orbits with $\tau$ acting by
the negative sign. This includes the possibility of
coincident rows in a regular orbit. In that case the
valuation is still zero. In the last line $b/a$ is
constant on each orbit, with both signs occurring by
orthogonality. Hence this line has two orbits exchanged
by $\sigma$, which negates $b/a$.

\smallskip
\noindent\emph{The global columns.}
For $Z\in A$ write $\alpha=32S_{Z,0}$, $v=v_2(c_0)$
and $z=2^{-v}\alpha$. By Lemma~\ref{lem:localentry},
$z$ is a unit at two. As in Section~\ref{sec:oct60contact}
it has residue one, mixed signs, invariant ideal and
\[
                 \Tr(z\textstyle\sum_g g A_2)
                          \subset 2^{5-v}\Z_2 .
\]
Write $u_g(z)=g(z)/z$. Apply \eqref{eq:oct60tworot}
to the ordinary character value of $A_g$ in the center.
For $j=1,2$ at the vacuum this reads
\[
 \sum_{Z\in A}u_g(z_Z)^j\equiv
       -\sum_{h\in H} h(u_g(q)^j)+(-1)^j8u_g(q)^j
                             \pmod {2^{3+j}} .
\]
Use the $H$-sum on one representative for a regular
orbit, or $1+\theta$ on each of two representatives
satisfying $\tau z=-z$. In the case of equal supports
the two latter contributions must be congruent to one
another, from the off-diagonal entries in
\eqref{eq:oct60tworot}. The two representatives must
also agree projectively after applying $\sigma$ or
$\sigma^3$ to the first.

Here are details of the short residue check. Reduce the
trace lattice modulo sixteen, retaining projective
representatives with first odd coordinate one. For the
negative sign at $\tau$ one can simply use the four
odd powers of $x$ and test both valuations. Precision
sixteen suffices since squaring gains one digit.
Use the possible $q$ of Section~\ref{sec:oct60wide},
which give a common right hand side in each order.
For the signs compare the projective reductions at
eight with the $504$ mixed products on
$u_1,\ldots,u_7,s,Y$ in that order, multiplied by the
square factors of Section~\ref{sec:oct60base}, including
$Y^2$. The codes below are binary, $u_1$ of weight one.
\[
\begin{array}{c|c|c}
 &\text{index }18&\text{other indices}\\ \hline
 \text{regular}&262,263,510&263\\
 \text{two orbits}&(128,128),(263,263)&(128,128),(263,263)
\end{array}
\]
For equal supports the two additional conditions are
incompatible. The counts and residue tests are in
\rankfile{checks/oct60twosupport.cc}{\nolinkurl{checks/oct60twosupport.cc}}, with the signs
in \rankfile{checks/oct60twosupport.py}{\nolinkurl{checks/oct60twosupport.py}}.

Codes $128,262$ have the sign at twelve, $263$ at sixty
and $510$ at five. If $t_5=0$ the last is impossible.
Indeed $PCe_5=0$ by Section~\ref{sec:oct60gram}, and $P$
commutes with the odd group, so $PSe_5=0$. A sign at
five gives a nonzero entry by summing terms of one sign.

At three, codes $262,263$ have even exponent at $s$,
while $128$ has square unit part. Both alternatives
exclude the induction blocks by Section~\ref{sec:oct60gain}.
At five, code $128$ has even exponent at $Y$, so the
residue on $A_\theta$ is $1$ instead of $-1$. For
$262,263$ the exponent is odd, and the unit part has
twelfth power $1$ modulo $Y$, compared with $-1$
for $q$ (code $511$). Use $x^2=3$ in $\F_{25}$.
As in Section~\ref{sec:oct60cross} the cubes on
$A_\tau$ therefore differ. This proves the two
separations, also on the translates.
\end{proof}
\subsection{Two real modes bounding a complex coefficient}
\label{sec:oct60twobound}

\begin{proposition}\label{prop:oct60twobound}
The profile
\[
         (16,0,16,8,16,8,0,16,-16,-16,0,-16)
\]
at scale $16$ is impossible. Thus at most $1362$ tuples
in $39$ orders can occur.
\end{proposition}

\begin{proof}
For a mode of conductor $d$ write $e_d$ for the unit
Fourier vector and $B_d=\sqrt8 S e_d$. Take
$\eta=\xi\chi$ at $d=20$. Put
\[
 a_Z=4W_{Z,0},\qquad b_Z=4W_{Z,A_\sigma}
\]
off induction and let $\Omega$ be the union of their
supports. As above $W e_{20}$ is supported on $\Omega$,
where its entries are $(a_Z+\mathrm i b_Z)/\sqrt8$.
Indeed the columns over $H$ transform with the sign of
$\eta|_H$. These are twist-one positions, by
Section~\ref{sec:oct60gram} and commutation with the
odd factors. Since $WS e_{A_g}=S e_{A_g}$ and $W$
is a real orthogonal involution,
\[
   \widehat p_{20}=e_{20}^{\,t}S e_{20}
       =\tfrac18\sum_{Z\in\Omega}(a_Z+\mathrm i b_Z)B_{20}(Z).
\]
For $d=12,60$ put $r_d'=(1/d-\widehat p_d^2)^{1/2}$.
The full twist-one bound of Lemma~\ref{li:projection},
subtracting the induction coordinates, gives
\[
              \sum_{Z\in\Omega}|B_d(Z)|^2\le8(r_d')^2 .
\]

By the preceding support test the signs on each
orbit are those of the mode at twelve or sixty,
up to overall sign. At a fixed $Z$ the
entries with these signs are $S_{Z,A_g}=g(S_{Z,0})$.
Taking $g=\sigma^j\tau^k$ we get
\[
   2|\Re B_{20}(Z)|\le |B_{12}(Z)+B_{60}(Z)|,\qquad
   2|\Im B_{20}(Z)|\le |B_{12}(Z)-B_{60}(Z)|.
\]
Indeed each real or imaginary part uses one parity
of $j$ with alternating signs, and on this parity
the sum with the factor $(-1)^k$ has no cancellation.

Since the supports of $a,b$ are disjoint, this gives
\[
             2|\Re\widehat p_{20}|\le r_{12}'+r_{60}'
\]
by Cauchy--Schwarz since
$\sum_Z(|a_Z|+|b_Z|)^2=8$. Apply the vacuum
inversion at $p+b y$ with $b=1/5$. At twenty
use the last bound with weight $c=5/8$, and
$2|\widehat p_{20}|\le1/\sqrt{20}$ on the
remaining part. Combine the terms at twelve
and sixty by Cauchy--Schwarz. With the costs
of Section~\ref{sec:oct60gram} this gives
\begin{align*}
 1+b &\le
  \sqrt{1+c^2}\left(\tfrac1{\sqrt{12}}+\tfrac1{\sqrt{60}}\right)
   +\tfrac{1-c}{\sqrt{20}}+\tfrac{2b}{\sqrt5}\\
 &\qquad+\tfrac2{3\sqrt{15}}\left(2\sqrt{1+b^2}
                  +\sqrt{1/4+b^2}\right)+10^{-8}
 <1+b .
\end{align*}

The strict bound and the removal of $162$ tuples
are checked in \rankfile{checks/oct60twobound.cc}{\nolinkurl{checks/oct60twobound.cc}}
and \rankfile{checks/oct60twobound.py}{\nolinkurl{checks/oct60twobound.py}}.
\end{proof}
\subsection{A vanishing coefficient at five}
\label{sec:oct60twofive}

\begin{proposition}\label{prop:oct60twofive}
At most $1162$ tuples in $31$ orders can occur.
\end{proposition}

\begin{proof}
In the preceding notation take the profile at scale $16$
\[
          (16,16,16,8,16,r,0,16,16,-16,0,-16),
                       \qquad r\in\{0,8\},
\]
when $\Omega$ misses the geometric blocks of induction
at five. Put $e=e_{20}$ and use brackets for the
compressions between inverse upper triangular types.
Let $X,Y$ at two be as in Section~\ref{sec:oct60miss}
and put
\[
 M=\mathrm i\sqrt5[S_5],\quad H=\prod_{\ell\ge7}[S_\ell],
 \quad L=[S_3],\quad
 Q=[R_{3,3}+R_{-3,3}]/2 .
\]
The operator $M$ is a contraction, and
\[
                      \langle\bar e,W M e\rangle=0
\]
by the block condition. The other local types are real.
The spectrum of $H$ is in $[-1/7,1]$, and $(L,Q)$ have
joint spectrum in
\[
       \mathcal J=\{(1,1),(-1/3,1),(0,-1/2),(0,0)\}
\]
by \eqref{li:trivial}.
For an operator $D$ write $[D]_e=\langle\bar e,D e\rangle$.
By Bruhat,
\[
 \sqrt{20}\,(\widehat p_{20},\widehat y_{20},\widehat z_{20})
      =([XMLH]_e,\,2\mathrm i[YMLH]_e,\,\mathrm i[XMQH]_e).
\]
Indeed the odd diagonal at two and the diagonal away
from three at three have values $\eta(17)=\mathrm i$
and $\eta(3)=\mathrm i$, respectively.

Write $s=s_{20}, w=w_{20}$. In \eqref{eq:octdual} we can
thus take, for any complex $\lambda$,
\begin{align*}
 J_{20}(a,b,c)
  &=\sum_{\delta=\pm1}\tfrac{1/2+2\delta s}{2}
       \max_{\substack{(j,k)\in\mathcal J\\g=1,-1/7}}
       |\delta g(ja+\mathrm i k c)+\lambda|\\
  &\quad+\sum_{\delta=\pm1}\tfrac{1/2+\delta w}{2}
       \max_{j=1,-1/3}|2\mathrm i\delta j b-\lambda|.
\end{align*}
Indeed add $\lambda WM$ as in Section~\ref{sec:oct60miss}.
Split into joint spectral subspaces of the commuting
self-adjoint factors other than $M$. On each use
the contraction bound of $M$, taking the arithmetic
mean of the two squared norms of the projections of
$e,\bar e$. The marginal means of $X,Y$ are $2s,w$
on both vectors by symmetry. Convexity allows the
endpoints used in the formula, since on $W=-1$
the products $gj$ belong to $[-1/3,1]$.

By changing the sign of $\lambda$ we may treat $w=1/2$
and simultaneous negation. Use $h=0$ throughout.
The following rows give $z_0>l+2^{-440}$, taking $t=1$,
$A=B=0$. In order the counts include both signs.
\[
\begin{array}{c|r|r|r|r|r|r}
 r&4s&l&x&y&\lambda&\text{excluded}\\ \hline
 0&0&.127&2&1&1/10+2\mathrm i/3&116\\
 0&1&.130&3&2&-1+4\mathrm i/3&32\\
 0,8&-1&.134&3&2&1+4\mathrm i/3&32+20
\end{array}
\]
Apply the tangent test of Section~\ref{sec:oct60quint} on
$[l,1/7]$ as in Proposition~\ref{prop:oct60miss}.
The corresponding rows are
\[
\begin{array}{r|r|r|r|r}
 t&100(r_1,\ldots,r_7)&x&y&\lambda\\ \hline
 6.5&(57,146,108,154,57,113,94)&12.5&12.5&.5+6.25\mathrm i\\
 5.5&(70,146,92,196,55,98,92)&26.3&23.1&-9.4+12.1\mathrm i\\
 3.5&(68,94,81,159,49,177,122)&9&12.5&3.6+5.6\mathrm i
\end{array}
\]
The endpoint margins exceed $1/50$ in all cases.
See \rankfile{checks/oct60twofive.cc}{\nolinkurl{checks/oct60twofive.cc}} and
\rankfile{checks/oct60twofive.py}{\nolinkurl{checks/oct60twofive.py}}.
\end{proof}
\section{A common signature for the two real modes}
\label{sec:oct60realpair}

\begin{proposition}\label{prop:oct60realpair}
Of the tuples of Proposition~\ref{prop:oct60twofive}
at conductor $60$, at most $1106$ can occur, on $29$ orders.
\end{proposition}

\begin{proof}
Return to the notation of Lemma~\ref{lem:oct60contact}.
Here $b_{12}=b_{60}=1/2$, $b_{20}=0$. Write $A$ for
the support of $a$, and $\Omega$ for its union with
the translate by $\sigma$. We give the four profiles
of Section~\ref{sec:oct60quint} on scale $16$.
Only the entries $t_{15},t_5,r_{15},v_{15},v_5$ vary,
as $r_5=0$ and the odd types have $(u_{12},u_{20},u_{60})
=(1/2,1,1/2)$. The last column gives the numbers excluded.
\[
 \begin{array}{c|rrrrr|l|r}
 &t_{15}&t_5&r_{15}&v_{15}&v_5&\text{order indices}
                            &\text{excluded}\\ \hline
 1&8&8&8&0&0&17,30&12\\
 2&8&16&8&0&16&12,26,27&28\\
 3&16&0&8&16&-16&20&8\\
 4&16&16&0&16&16&20&8
 \end{array}
\]
In rows 2 and 4 use only tuples giving the separation
or direct exclusion of Section~\ref{sec:oct60separate}.
In row 4 take $s_{12}=0$, $|w_{12}|=1/2$.

\smallskip
\noindent\emph{Signatures.}
We claim that on $\Omega$ all the signatures are
the character at sixty, up to sign. We include details
of the residue calculation in
\rankfile{checks/oct60realpair.cc}{\nolinkurl{checks/oct60realpair.cc}}.

First $A$ cannot be a singleton. Indeed its label
would have $\alpha=32S_{Z,0}$ in $s\Q(\sqrt5)$ since
$\tau\alpha=-\alpha$ and $\theta\alpha=\alpha$.
Then $\sigma\alpha/\alpha$ is a norm-one unit of
$\Q(\sqrt5)$ of residue one at two, so it is a signed
power of $\phi^6$. Its square is one modulo eight.
But the vacuum congruence \eqref{eq:oct60tworot} for
$f$ the central character value of $A_\sigma$ gives
\[
  \sum_{Z\in A}a_Z^2 f(Z)^2
      \equiv 8d^2-\sum_{h\in H}h(d^2)
      \equiv20\pmod{32},\qquad d=\sigma(q)/q.
\]
The last congruence holds on the projective list of
$q$ for each indicated order. A singleton gives four
modulo $32$.

Thus $A$ has size four and $v_2(\alpha)=0$ throughout by
Lemma~\ref{lem:oct60contact}. For indices $26,27,30$ use
the local rows of Section~\ref{sec:oct60twosupport},
this time with $\epsilon(\theta)=1$. In particular the
action of $\sigma$ now interchanges $a,b$ without a
sign. In these three indices the multiset test gives
$144$ possibilities in total. The stabilizer in $H$
of a row on $A$ up to sign is trivial at $26,27$,
and contained in $\langle\tau\rangle$ at $30$.

For a regular $H$-orbit apply the same two vacuum tests
as in Section~\ref{sec:oct60twosupport}. Here compare
with products modulo sixteen, taking also the last
lift from eight to sixteen. Only code $263$ occurs
at all six indices. For smaller orbits test the possible
involutions fixing a label. They act on $\alpha$ by
$\epsilon$, and $\Tr\alpha=0$. Bases at two for the
resulting spaces of integral elements are
\[
\begin{array}{c|l}
   \tau &x,x^3,x^5,x^7\\
   \theta&\sqrt5,s,s\phi\\
   \rho&s,sY,sY^2,sY^3 .
\end{array}
\]
Indeed the fixed field of $\theta$ has integral basis
$1,\phi,s,s\phi$, and that of $\rho$ is $\Q(Y)$.
Since $Y^2=2+\phi$ and $\phi^4-(2+\phi)=2\phi$, the
polynomial of $Y-\phi^2$ over $\Z_2[\phi]$ is
Eisenstein. Thus $1,Y,Y^2,Y^3$ is an integral basis
at two. For the last row divide by the unit $s$.

Take linear combinations modulo sixteen up to odd
scaling, requiring residue one, the trace congruences
of Section~\ref{sec:oct60twosupport} and the mixed
product list there at sixteen. Require opposite
signs under $\tau$ when using its row. In the cases
with a nontrivial stabilizer allowed this gives
\[
\begin{array}{c|ccc}
   &\tau &\theta &\rho\\ \hline
 12&262,263&-&-\\
 17&263&-&129\\
 20&129,263&129&129\\
 30&263&\text{excluded locally}&\text{excluded locally}
\end{array}
\]
At index $12$ the only nonregular possibility is two
orbits with stabilizer $\langle\tau\rangle$. Sum the
two $1+\theta$ contributions as in the previous test,
retaining both powers of the character values for all
eight labels on induction. Only $(263,263)$ remains.
Codes $129,263$ both have the claimed signature. This
also proves the claim on the translate.

\smallskip
\noindent\emph{The joint bound.}
Use the unit vectors $e_{12},e_{60}$ as before.
On $\Omega$ the triangle inequality gives
$|(Se_{12})_Z|\le |(Se_{60})_Z|$ by the common
signature. Since $W e_{12}$ has norm one and is
supported on $\Omega$,
\begin{equation}\label{eq:oct60realpair}
 \widehat p_{12}^{\,2}+\widehat p_{60}^{\,2}
 \le \sum_{Z\in\Omega}|(S e_{60})_Z|^2+\widehat p_{60}^{\,2}
 \le \frac1{120}.
\end{equation}
Indeed $\widehat p_{12}=\langle W e_{12},S e_{12}\rangle$.
For the last inequality, the indicated coordinates
and induction are disjoint and all have twist one.
By Section~\ref{sec:oct60gram} the dyadic projection
$PCe_{60}$ has squared norm $1/8$. The odd Weyl
compression on this type has squared norm at most
$1/15$ by Lemma~\ref{li:projection}.

For rows 1--3 take $b=1/10,1/8,1/5$, respectively.
Inversion at $p_0+b y_0$ gives
\[
  1+b\le \frac{J_5}{\sqrt5}+\frac{2J_{15}}{\sqrt{15}}
       +\frac2{\sqrt{20}}+\frac{1+b}{\sqrt{60}}
       +\frac b{\sqrt{12}}+10^{-8}.
\]
Here use \eqref{eq:oct60realpair} on the sum of the
two real coefficients. The three costs $J_5$ are
$(1+2b)/3$, $b+(1-b)20/57$, $b$, respectively.
For the first two rows $J_{15}=(\sqrt{1+b^2}+b)/2$
and in the third it is
$(2\sqrt{1+b^2}+\sqrt{1/4+b^2})/3$.
The right side is less than $1+b$ in each case.

For row 4 use the replacement at twelve of
Proposition~\ref{prop:oct60miss}, which applies at
index $20$. One may take $w_{12}=1/2$ by changing the
sign of $\lambda$. In \eqref{eq:octdual} set $h=0$
and add $c\eta_5(g)+l\eta_{12}(g)+r\eta_{60}(g)$
to $8A_g$ at the seven nonidentity indices, with
$\eta_d$ denoting the indicated character. Add
$(c+l+r)/8$ to $x$. Subtract from the resulting
lower bound
\[
        \frac18\left(\frac{20|c|}{57\sqrt5}
                     +\sqrt{\frac{l^2+r^2}{120}}\right).
\]
This follows from separation at five and
\eqref{eq:oct60realpair}. The two rows below specify
the multipliers, with the common scale at the left.
\[
\begin{array}{r|rrrrrrr}
  &x&y&c&l&r&\lambda&t\\\hline
 8&31&15&-8&-31&-19&-12&8\\
 100&3069&1913&-863&-3469&-2184&-1153&769
\end{array}
\]
First take $A=B=0$ before the adjustment, giving
$z_0>.124+2^{-440}$. For the second row use the
tangent of Section~\ref{sec:oct60quint} with parameters
$(72,127,123,43,174,82,120)/100$. At both $.124$ and
$1/7$ the margin exceeds $1/100$. This gives the
contradiction. All four comparisons are verified by
\rankfile{checks/oct60realpair.py}{\nolinkurl{checks/oct60realpair.py}}.
\end{proof}
\section{The square of the odd inverse at the fourth rotation}
\label{sec:oct60squaremix}

\begin{proposition}\label{prop:oct60squaremix}
Among the remaining tuples with $b_{20}=1/2$ and
$b_{12}=b_{60}=0$, the conclusions of
Lemma~\ref{lem:oct60twosupport} hold also at order
index $18$. At most $126$ such tuples in ten orders can
occur, all with $r_{15}=1/2$. The total bound at conductor
sixty is $1094$ tuples in $29$ orders.
\end{proposition}
\begin{proof}
In Section~\ref{sec:oct60twosupport} the only exceptions
could come from a regular $H$-orbit $A$ with code $262$
or $510$. Put
\[
              D=(1-\theta)(1-\tau),\qquad
              T=(1+\theta)(1+\tau).
\]
Take $Z\in A$ and put $z=a_Z\alpha_Z$. Since
$WS e_0=S e_0$, the row at $0$ gives
\[
                         Dz=Dq.
\]
Indeed $a_{hZ}\alpha_{hZ}=\epsilon(h)h(z)$ on this
orbit, as the two signs from the lift cancel.

Use also \eqref{eq:oct60tworot} at the vacuum for the
square of $\beta_Y=S_{Y,0}/C_{Y,0}$ on the principal
dyadic block. This is allowed by the inverse argument
of Section~\ref{sec:oct60regular}. We obtain
\begin{equation}\label{eq:oct60squaremix}
                          T(z^2)\equiv 8q^2-T(q^2)\pmod{32}.
\end{equation}
Here are the details of the simplification. For each
of $A$ and the induction copy of $H$, choose the signed
coordinates by translating one representative by $H$. Write
$c_h=32C_{hZ,0}$ in those coordinates, and use the
same notation for the induction orbit. On both orbits
the row lists give
\[
 \Re c_h\equiv0\pmod4,\qquad b_h=\Im c_h\text{ odd},
 \qquad b_1\equiv b_\theta\pmod8.
\]
Also $c_{\tau h}=\overline{c_h}$. Thus the real part
of $c_h^{-2}$ is $-b_1^{-2}$ modulo sixteen and the
imaginary part is zero modulo eight. For $v=z,q$ we
have $\tau v\equiv v\bmod2$ and $v^2\equiv1\bmod2$.
The latter uses residue one and ramification index two.
Pairing $h,\tau h$ now gives
\[
            \sum_{h\in H}h(v^2)c_h^{-2}
                    \equiv-b_1^{-2}T(v^2)\equiv-T(v^2)
                         \pmod{32}.
\]
In fact the paired sums of conjugate squares are even,
their differences divisible by four, and $T(v^2)$
divisible by four since $T(\mathcal O)\subset2\mathcal O$.
The extra term at $0$ uses $8c_1^{-2}\equiv-8\bmod32$.
This proves \eqref{eq:oct60squaremix}.

For clarity the two columns below give just the constant
coefficient modulo $32$ in the power basis of $x$, using
the projective representatives modulo $16$ of
Section~\ref{sec:oct60twosupport}. The residue $Dv$
modulo $16$ and the displayed constants are unchanged
by odd scalar multiplication.
\[
\begin{array}{c|cc}
 & Dv=8x^5 & Dv=8(x+x^3)\\ \hline
 v=q,\quad 8q^2-T(q^2)&12&28\\
 v=z,\quad T(z^2),\quad 263&12&28\\
 v=z,\quad T(z^2),\quad 262,510&28&12
\end{array}
\]
These are the only two possibilities for $Dv$.
The residue loop gives $1024$ choices for each indicated
code. It follows that only $263$ is possible on a
regular orbit. Thus the separation at five holds in all
$30$ remaining tuples at index $18$. The first row of
the two tables in Section~\ref{sec:oct60twofive}
excludes the twelve with $r_{15}=0$. The replay is in
\rankfile{checks/oct60squaremix.cc}{\nolinkurl{checks/oct60squaremix.cc}} and
\rankfile{checks/oct60squaremix.py}{\nolinkurl{checks/oct60squaremix.py}}.
\end{proof}
\section{Four entries at dyadic twist minus one}
\label{sec:oct60fiveorbit}

\begin{proposition}\label{prop:oct60fiveorbit}
Of the $126$ tuples in ten orders in
Proposition~\ref{prop:oct60squaremix}, at most $30$ can
occur, in eight orders. The total at conductor $60$ is
therefore at most $998$ tuples in $29$ orders.
\end{proposition}

\begin{proof}
Write $\chi_d$ for the real character of conductor $d$,
$W_d=\sqrt8 e_d$ for its sign vector on induction, and put
\[
               H_-=P_{-1} C W_5 .
\]
The profile of Section~\ref{sec:oct60twofive} has $r=8$
throughout. In particular $\|H_-\|^2=4$.
We use the following condition on its support.
There are four entries of modulus one. At each such $Y$
the row $c_g=32C_{Y,A_g}$ has
\[
     \Re c_g=4(H_-)_Y\chi_5(g),\qquad
     \Im c\in\langle\chi_{12},\chi_{60}\rangle,\qquad
                      4\nmid\Im c_0 .
\]
Either these rows up to sign form a single orbit of size
four, or their imaginary parts are all multiples of the
same character in the indicated pair.

\smallskip
\noindent\emph{The four global entries.}
Under this condition we claim
\begin{equation}\label{eq:oct60fiveorbit}
               \sqrt5\,|\widehat p_5+\widehat y_5|\le .914 .
\end{equation}
Write $O=S_*$ and take the diagonal lifts at three and five of
Lemma~\ref{lem:oct60twosupport}. On the four labels the
action is either transitive or has two orbits of size two.
Indeed $\rho$ and $\tau$ both negate the nonzero
imaginary part and preserve the nonzero real part, so
neither fixes a label. Every nontrivial stabilizer
therefore contains $\theta$, since every element of order
four squares to $\theta$. It acts with positive sign
by the real part.
Put $s=\sqrt3$, $t=\sqrt5$. With coordinates oriented by
$H_-$ we have
\[
 \alpha_Y=32(H_-)_Y S_{Y,0}=A_Yt+B_Ys+C_Yst,\qquad
        \alpha_{gY}=\chi_5(g)g\alpha_Y .
\]
Here the coefficients are rational, by the fixed field
of $\theta$ and trace zero off induction.
The ideal of $\alpha=\alpha_Y$ is invariant, $32/\alpha$
is integral by the formal codegree, and $k=v_2(\alpha)$
is zero or one, with $\alpha/2^k$ of residue one by
Section~\ref{sec:oct60regular}, applied to $c_0$.
Also $v_3(\alpha)<0$. Indeed the diagonal at $-1$
at three moves the label, so the local group is
nontrivial there. Apply Lemma~\ref{lem:localinertia}.

Put $Z=PCP$ on the conductor-five type. We have
$Z^2e_5=(1+Z)e_5/2$, and
$\langle e_5,O e_5\rangle=-\widehat y_5$ since $V e_5=e_5$.
Taking the scalar product of $P_{-1}C e_5$ with $S e_5$
gives
\[
 \frac{t}{32}\sum_Y A_Y
    =\langle e_5,O(1-Z^2)e_5\rangle
    =-(\widehat y_5+\widehat p_5)/2 .
\]
For $d=12,60$ the squared norm of $S e_d$ on
$T_2=-1,\ T_*=1$ is at most $1/d$. Indeed the odd Weyl contraction
has squared norm at most $4/d$ and the dyadic mass
is $1/4$ by Section~\ref{sec:oct60gram}.
Here $T_*$ is the odd part and all four labels have
$T_*=1$. Thus, putting
\[
       a_Y=5A_Y/4,\qquad b_Y=3B_Y/(2\sqrt2),\qquad
                        c'_Y=15C_Y/(2\sqrt2),
\]
the left side of \eqref{eq:oct60fiveorbit} is the
absolute mean of the $a_Y$, while the means of $b_Y^2$
and $(c'_Y)^2$ are at most one. Indeed the squares
of the entries of $S e_{12}$ and $S e_{60}$ at $Y$ are
$24 B_Y^2/32^2$ and $120 C_Y^2/32^2$, respectively.

Suppose first that there is a single orbit.
Then $v_3(\alpha)$ is half-integral and not integral.
Indeed $S_3$ fixes $H_-$ since it fixes $W_5$
by Section~\ref{sec:oct60base}, so that
$(S H_-)_0=\sum_Y\alpha_Y/32$ is integral at three.
If the common valuation were integral, scaling to
units by a power of three would leave just
the $t$ term modulo the maximal ideal, since the
$s,st$ terms have half-integral valuation when nonzero
and $t$ generates the residue field. All four scaled
entries then have the same nonzero residue.

For clarity the invariant ideal now gives, up to
rational scale,
\[
 \alpha=s t^\ell\phi^{3i}\mu^j\nu^n\delta^d,\qquad
 \mu=2+s,\quad \nu=4+st,\quad
 \delta=(1+s)(s+t)/2,\qquad \ell,d\in\{0,1\}.
\]
Indeed after removing the ramified ideals one needs
only the units of $\Q(s,t)$. The product of the three
relative norms of a unit is its square, since its
absolute norm is positive by the norm to $\Q(s)$.
The three quadratic unit generators are
$\phi,\mu,\nu$ by the elementary Pell equations.
All conjugates of the norm to $\Q(t)$ have the same sign.
The exponents of $\mu,\nu$ have the same parity
since their positive square roots are
$(1+s)/\sqrt2,(s+t)/\sqrt2$, and $\sqrt2\notin\Q(s,t)$.
Finally $\delta=1+(1+s)\phi$ reduces to one at two, as
do $\mu,\nu$, giving the exponent of $\phi$.

The case $d=1$ contradicts trace zero. Write
$\delta=(1+s)(5+st)/(2t)$. The two coefficients
of $s\mu^j(1+s)$ and those of $\nu^n(5+st)$ are odd
in their respective quadratic bases. Those of
$t^{\ell-1}\phi^{3i}$ have opposite parity, allowing
odd denominators, since $\phi^3=2+t$. Their product
has odd constant coefficient. Thus $d=0$ and the
signs of the conjugates are up to overall sign
$\chi_{12}$ or $\chi_{60}$. In the first case
$t|A_Y|\le s|B_Y|$, in the second
$t|A_Y|\le st|C_Y|$, by projecting the four conjugates.
This bounds the absolute mean by $\sqrt{5/6}$ or
$1/\sqrt6$, respectively.

In the case of two orbits, if the imaginary parts
have type twelve, the stabilizer contains $\sigma\tau$
acting with negative sign, so $C_Y=0$. If the type is
sixty use $\sigma$ instead, giving $B_Y=0$.
In either case the previous comparison applies whenever
the $t$ term does not dominate. In the opposite case
$\alpha/t$ is totally positive up to sign in $\Q(st)$
or $\Q(s)$, respectively. Its ratio to its conjugate
is a unit and must be an even power of $\nu$ or $\mu$.
Indeed an odd power would give, up to a rational
factor and a unit, $5+st$ or $3+s$, both of valuation
$1/2$ at two. Hence
\[
     |\alpha|=2^k t\,\epsilon^r/(5m),\qquad
         \epsilon=\nu\text{ or }\mu,\qquad 3\mid m,
\]
with $m$ a positive odd integer, using $32/\alpha$
integral and $v_3(\alpha)<0$.

For $r=0$ this gives $|a_Y|\le1/6$. In type sixty
and $r\ne0$ we have
$|a_Y|\le 2|c'_Y|/\sqrt{18}$ from $\mu=2+s$.
In type twelve with $|r|\ge2$ we have
\[
 |a_Y|\le \sqrt{5/6}\,(31/\sqrt{960})|b_Y|
               <.914 |b_Y|
\]
from $\nu^2=31+8st$. For $|r|=1$ in that type,
$|a_Y|\le 2/3$ and $a_Y^2=(8/9)b_Y^2$.
The absolute values are constant on each pair.
When one pair has $r=0$ the bound for the mean is
at most $(1/6+.914\sqrt2)/2$. When one has
$|r|=1$ in type twelve, with $u=|a_Y|$ on that pair,
and the other satisfies the $.914$ comparison, use
\[
        (u+.914\sqrt{2-9u^2/8})/2<.91
                         \quad(0\le u\le2/3).
\]
The other cases follow directly by the mean square
bounds. This proves \eqref{eq:oct60fiveorbit}.

\smallskip
\noindent\emph{The angular estimates.}
We record two consequences of the separation of
Section~\ref{sec:oct60twosupport}, including the extension
of Proposition~\ref{prop:oct60squaremix}.
First,
\begin{equation}\label{eq:oct60fivesigns}
 |\Re\widehat p_{20}|+|\Im\widehat p_{20}|
 \le\sum_{d=12,60}\sqrt{1/d-\widehat p_d^2}.
\end{equation}
In fact $WS e_0=S e_0$ and the two columns of $4W$
bound the left side by $\sum_{Y\in\Omega}|S_{Y,0}|$.
On the subset of sign type $d$ we have
$|(S W_d)_Y|=\sum_g|gS_{Y,0}|$. This subset is
stable under the lifts, so summation gives eight
times its contribution. Apply Cauchy--Schwarz using
$|\Omega|=8$ and the squared norm bound $1/d$ for
$S e_d$ on $T_2=T_*=1$, removing the induction contribution.
This proves \eqref{eq:oct60fivesigns}.

Second, let $P_{jk}$ be the joint spectral projections
at three for $\mathcal J$ of Section~\ref{sec:oct60twofive}.
Since $W e,W\bar e$ are supported on $\Omega$ and the
local algebra preserves the blocks,
\[
      \langle e,W P_{jk}e\rangle=
      \langle\bar e,W P_{jk}\bar e\rangle=0 .
\]
Consequently for arbitrary real numbers $h_{jk}$ add
$h_{jk}$ inside the first maximum of $J_{20}$ after
taking the absolute value, and subtract it in the second,
using there the full maximum
\[
       \max_{(j,k)\in\mathcal J,\ g=1,-1/7}
       \bigl(|2\mathrm i\delta gj b-\lambda|-h_{jk}\bigr).
\]
Indeed the added contributions cancel before taking
maxima by the two zero expectations. Use $h_{00}=0$.

\smallskip
\noindent\emph{The finite tests.}
For each of the $126$ tuples list the multisets of
orbits of Section~\ref{sec:oct60span} having positive
cost at five. These occur only at $1,-1$. Fill this cost
exactly at each phase without exceeding the others.
Require the residual vector of moments and costs to
belong to the span of orbits of zero cost at five
as in that section. In $108$ tuples all possibilities
satisfy the four-entry condition above.
For the other $18$ repeat the test filling both the
five and fifteen costs exactly and allowing only
orbits of zero cost at both in the span. Again only
the phases $1,-1$ enter the lists. This proves the
condition in $12$ more tuples. Match the two phase
lists modulo the span by reducing at each pivot to
the least nonnegative residue.
The table separates the two tests and includes
simultaneous negatives.
\[
\begin{array}{c|r|c}
 (4s_{20},2w_{20})&\text{tuples}& l\\ \hline
 (0,1)&52+0&.120\\
 (1,1)&12+8&.125\\
 (1,0)&20+4&.121\\
 (0,0)&24+0&\\
\end{array}
\]
For each of the first three lines use the tangent
test on $[l,1/7]$ of Section~\ref{sec:oct60twofive}
with the modified maxima above. In both lines with
$w_{20}=0$ the primitive eighth root rows have equal
absolute values as in Section~\ref{sec:oct60direction}.
For reproducibility, the multiplier lines in
\rankfile{checks/oct60fiveorbit.py}{\nolinkurl{checks/oct60fiveorbit.py}} give $t$, the seven
tangent parameters, $x,y$, three coefficients $c,d,f$,
the real and imaginary parts of $\lambda$, and the
first three $h_{jk}$ in the displayed order of
$\mathcal J$. For $i=1,\ldots,7$ set
$u_i=(-1)^{\lfloor i/2\rfloor},v_i=(-1)^i$ and
$z_i=\mathrm i^{\lfloor i/2\rfloor}v_i$. Add to
$A_i,B_i$, respectively,
\[
 c u_i+d\{24v_i(1+u_i)+7(\Re z_i+\Im z_i)\}/25,
 \qquad c u_i+f(\Re z_i+.11\Im z_i).
\]
Subtract
\[
  .914|c|/\sqrt5+|d|(1/\sqrt{12}+1/\sqrt{60})
                   +.794|f|/\sqrt{20}.
\]
Use \eqref{eq:oct60fiveorbit}, \eqref{eq:oct60fivesigns}
with the unit vector $(24,7)/25$, and the second
direction of Section~\ref{sec:oct60direction} when $f\ne0$. The first multiplier line
in each test gives $z_0>l+2^{-440}$, and both endpoint
margins in the second exceed $1/200$. Thus these
$96$ tuples are excluded. The orbit test is in
\rankfile{checks/oct60fiveorbit.cc}{\nolinkurl{checks/oct60fiveorbit.cc}}.
\end{proof}
\section{Both signs of the dyadic twist at conductor five}
\label{sec:oct60pairedcost}

In this section the even modes have
\[
      t_{15}=t_5=v_{15}=v_5=1,\qquad r_{15}=r_5=0.
\]
Put $(u,v,w)=(u_{12},u_{20},u_{60})$ for the masses
through level four. We consider the five triples in
the table below. Write
\[
        J=P_1 C W_5,\qquad H_-=P_{-1} C W_5 ,
\]
where $W_5$ is the sign vector of Section~\ref{sec:oct60fiveorbit}.
In particular $\|J\|^2=\|H_-\|^2=4$. Write
\[
        j=\sqrt5(\widehat p_5-\widehat y_5),\qquad
        h=-\sqrt5(\widehat p_5+\widehat y_5).
\]

\begin{proposition}\label{prop:oct60pairedcost}
At conductor sixty at most $740$ tuples in $29$ orders can occur.
\end{proposition}

\subsection{A numerical threshold}

Let $\gamma=\sqrt3$. For each of the three odd
modes the mass at level eight is the complement
of the mass through level four. For $0\le b\le1$ put
\begin{align*}
 L(b)&=\frac{2}{3\sqrt{15}}\left(
       \sqrt{1+b^2}+2\sqrt{1/4+b^2}\right)\\
 &\quad+\frac{u+2b(1-u)}{\sqrt{12}}
 +\frac{2(v+2b(1-v))}{\sqrt{20}}
 +\frac{w+2b(1-w)}{\sqrt{60}} .
\end{align*}
Apply the vacuum inversion at $p+b y$ as in
Section~\ref{sec:oct60angle}. At $b=1$ it gives
\[
              2\le L(1)+|h|/\sqrt5+10^{-8}.
\]
The table gives strict lower bounds for $|h|$.
The last four columns give the outcomes of the orbit test at the
end of the proof.
\[
 \begin{array}{c|r|r|r|r|r}
 4(u,v,w)& |h|>&\text{empty}&\text{singletons}&
       \text{four entries}&\text{other}\\\hline
 (4,2,2)&.488&48&60&8&0\\
 (2,4,2)&.665&20&4&120&2\\
 (2,4,4)&.810&0&0&2&0\\
 (3,4,3)&.899&0&0&2&0\\
 (1,4,3)&.576&0&0&2&0
 \end{array}
\]

\subsection{Two singletons}

If each support is a singleton, write $J=\pm2e_Y$,
$H_-=\pm2e_Z$. Each of the two labels is fixed up
to the sign $\chi_5$ by all the odd diagonals,
since these commute with $C$ and the phase projections.
Thus $32S_{Y,0}$ and $32S_{Z,0}$ are rational multiples
of $\sqrt5$. They have valuation three at two, since
the rows $32C$ on induction are $\pm8 W_5$ there.
Here and below we use Lemma~\ref{lem:localentry}.
Both entries $S_{Y,0},S_{Z,0}$ are integral at three,
since $S_3$ fixes $W_5$, hence fixes both coordinate
vectors, and the other Weyl factors are integral there.
The reciprocal of each entry is an algebraic integer
by the formal codegree. Consequently
\[
          |32S_{Y,0}|=\frac{8}{m\sqrt5},\qquad
          |32S_{Z,0}|=\frac{8}{n\sqrt5},
              \qquad (mn,6)=1 ,
\]
for positive integers $m,n$.
As in Section~\ref{sec:oct60fiveorbit}, using
$Z_5=P_1 C P_1$ and $Z_5^2 e_5=(1+Z_5)e_5/2$ gives
\[
 \frac{\langle J,S e_5\rangle}{\sqrt8}
       =(\widehat p_5-\widehat y_5)/2,\qquad
 \frac{\langle H_-,S e_5\rangle}{\sqrt8}
       =-(\widehat p_5+\widehat y_5)/2 .
\]
Thus $|j|=1/m$ and $|h|=1/n$. In particular $n=1$
by the table. Since $\theta$ fixes $S_{Y,0}$,
Lemma~\ref{lem:oct60angle} gives $|j-h|\le40/57$.
This forces $m=1$ and $j=h$, hence $\widehat p_5=0$.
But in the first two rows of the table, taking $b=1/20$
now gives
\[
       1+b\le L(b)+b/\sqrt5+10^{-8}<1+b .
\]

\subsection{The four entries and equality at twelve}

Assume the four-entry condition of
Section~\ref{sec:oct60fiveorbit} on $H_-$.
We use that proof with the actual masses.
For the normalized coordinates $a_Y,b_Y,c'_Y$,
writing $\mathbb E$ for the arithmetic mean over
the four positions, this gives
\[
    |h|=|\mathbb E a_Y|,\qquad
    \mathbb E b_Y^2\le u,\qquad
    \mathbb E (c'_Y)^2\le w .
\]
Indeed the two squared norm bounds become $u/12,w/60$.
In a single orbit the comparison by signatures gives
$h^2\le\max(5u/6,w/6)$. For two orbits the types are
the same. In type twelve the comparison is
$a_Y^2\le8b_Y^2/9$, apart from the case $r=0$
with $|a_Y|\le1/6$. In type sixty use
$a_Y^2\le2(c'_Y)^2/9$ with the same exception.
These comparisons follow from the quadratic units
in Section~\ref{sec:oct60fiveorbit}. In particular
\[
           h^2\le \max(8u/9,2w/9)+1/36 .
\]
This excludes the last three rows.

For the second row only two orbits of type twelve
need consideration. If either pair has $r=0$, the
mean of the absolute values is at most
$(1/6+\sqrt{8/9})/2$. Apart from the dominant
case $|r|=1$ one may now use $|a_Y|\le.914|b_Y|$
as before. If only one pair has $|r|=1$ in that
case, let $x$ be its absolute $a_Y$-value. Then
\[
 |h|\le\big(x+.914\sqrt{1-9x^2/8}\big)/2<.657
                          \quad (0\le x\le2/3),
\]
by evaluation at the upper endpoint, where the
increasing function attains its maximum. Thus
both pairs must have the exceptional exponent.
Here $|a_Y|=2^k/m$ with $k=0,1$ and $3\mid m$.
Unless it equals $2/3$ it is at most $1/3$.
The threshold therefore forces $|a_Y|=2/3$
on all four positions, whence $|B_Y|=2/3$ and
$\mathbb E b_Y^2=1/2$.

Put $e=e_{12}$ and $V=C T_2^2 C$, and use the
involution $W=C T_2^4 C^{-1}$. We claim
\[
                 \langle P_{-1}V e,S e\rangle
                            =-\widehat p_{12}.
\]
Indeed $T_2 V e=-W V e$. This follows by moving
the upper unipotent past the lower one at $-2$,
using the sign at $-1$ and the level eight.
Explicitly $U(1)L(-2)=L(2)D(-1)U(-1)$ for the
upper and lower unipotents $U,L$.
Thus $P_{-1}V e=(1+W)V e/2$ by the Gram table.
Now $W S e=S e$ and $V^{-1} S e=C^{-1} S_* e=-S e$,
as claimed.

By equality in the squared norm bound for conductor
twelve, $S e$ on $T_2=-1,T_*=1$ vanishes off the
four positions. On these positions the entries are
$\pm\sqrt8\,\gamma/48$. As $P_{-1}V e$ is supported
on the same phase and has $T_*=1$, it follows that
$\gamma\widehat p_{12}$ is integral away from two.
Indeed the factors $\sqrt8$ cancel and $\gamma^2=3$,
and $V$ is integral away from two. This number is rational,
equal to $\Tr(q\gamma)/32$. On the projective list
of $q$ for the orders used here the trace is divisible
by sixteen. It follows that
$\gamma\widehat p_{12}\in\frac12\Z$.
Its absolute value is at most $1/4$ by the cost at
twelve, so $\widehat p_{12}=0$. In the vacuum estimate
at $b=1$ we can therefore subtract $u/\sqrt{12}$
from $L(1)$, a contradiction even with $|h|=2/3$.

\subsection{The orbit test}

\begin{proof}[Proof of Proposition~\ref{prop:oct60pairedcost}]
Use the joint listing of Section~\ref{sec:oct60fiveorbit},
filling the two costs at five and fifteen exactly.
Record for each compatible pair of lists the shapes
of $J,H_-$. The first column of counts means that
there is no pair. In the next column every pair gives
a singleton on each phase. In the third every pair
gives the four-entry condition on $H_-$. The checks
are in \rankfile{checks/oct60pairedcost.cc}{\nolinkurl{checks/oct60pairedcost.cc}} and
\rankfile{checks/oct60pairedcost.py}{\nolinkurl{checks/oct60pairedcost.py}}.
This removes $108$ tuples from the first row,
$144$ from the second and all six from the last three.
\end{proof}
\subsection{The angle on the four positions}
\label{sec:oct60tilt}

\begin{proposition}\label{prop:oct60tilt}
Among the $30$ tuples of Proposition~\ref{prop:oct60fiveorbit}
with $b_{20}=1/2$, at most six in two orders can occur.
The total at conductor sixty is therefore at most $716$
tuples in $29$ orders.
\end{proposition}

\begin{proof}
Consider the last line of the table in
Section~\ref{sec:oct60fiveorbit}, so that $s_{20}=w_{20}=0$.
Keep the notation $J,H_-,j,h$ of
Section~\ref{sec:oct60pairedcost}. The parameters here are
\[
 r_{15}=1/2,\quad r_5=0,\quad t_{15}=t_5=v_{15}=v_5=1,
 \qquad (u_{12},u_{20},u_{60})=(1,1/2,1).
\]
In all $24$ tuples the orbit test filling the cost at five alone
gives the four-entry condition on \emph{both} $J$ and $H_-$.
Also $4s_{12},4s_{60}$ are integral with odd sum.
On the support of $J$ the proof for $H_-$ in
Section~\ref{sec:oct60fiveorbit} applies unchanged,
with $|j|$ in place of $|h|$ by the scalar product
in Section~\ref{sec:oct60pairedcost}.

\smallskip
\noindent\emph{The two norm bounds.}
For $d=12,60$ write
\[
 M_d=1+\gamma_d\widehat z_d,\qquad
                (\gamma_{12},\gamma_{60})=(2.309,5.163).
\]
On each of $T_2=\pm1,\ T_*=1$ the squared norm of
$S e_d$ is at most $M_d/d$. In fact let $E$ project
to level three at the prime three. The local Weyl
compression vanishes on the complement, and the
Gram calculation for $P_{\pm1} C$ on $E e_d$ gives
$\|E e_d\|^2/4$, since $E$ commutes with the dyadic
group. The odd Weyl contractions give the bound
$\|E e_d\|^2/d$. By Section~\ref{sec:octthird},
\[
   \sqrt d\,|\widehat z_d|\le
                 \tfrac32(1-\|E e_d\|^2).
\]
This proves the claim since $\gamma_d<2\sqrt d/3$.

The eight positions $\Omega$ of
Section~\ref{sec:oct60twosupport} have a common
sign type $D=12$ or $60$. Indeed in the case of two
orbits their codes agree. They are disjoint from
the support of $J$, since $\theta$ fixes each of the
latter positions with positive sign and changes
the signs of the two columns defining $\Omega$ off
induction. By the proof of \eqref{eq:oct60fivesigns}
they contribute at least
$(|\Re\widehat p_{20}|+|\Im\widehat p_{20}|)^2$
to the squared norm for $D$ at phase one.

Put $C_{12}=8/9$, $C_{60}=2/9$. For some
$d'=12$ or $60$ the four positions of $J$ satisfy
\[
 j^2\le C_{d'}d'\sum_{Y\in\operatorname{supp}J}
                    |(S e_{d'})_Y|^2+1/36 .
\]
Indeed the sign comparisons there give
$a_Y^2\le C_{12}b_Y^2$ or $a_Y^2\le C_{60}(c'_Y)^2$
with the same choice throughout, apart from entries
of absolute $a_Y$-value at most $1/6$. The means
of the squares on the right before multiplication by
$C_{d'}$ are exactly the indicated sums times $d'$.
Together with the induction contribution this gives,
for $d=12,60$,
\begin{equation}\label{eq:oct60tiltplus}
 d\widehat p_d^2+
 [d=D]d(|\Re\widehat p_{20}|+|\Im\widehat p_{20}|)^2
 +[d=d']j^2/C_d
 \le M_d+[d=d']/(36 C_d).
\end{equation}

\smallskip
\noindent\emph{At negative twist.}
Suppose $|h|>3/4$. Then $|a_Y|\le\sqrt{8/9}|b_Y|$
throughout the support $B$ of $H_-$. Indeed the
comparison at sixty gives at most $\sqrt{2/9+1/36}$.
In type twelve, if a pair is exceptional with $r=0$,
then $|h|\le(1/6+\sqrt{16/9})/2=3/4$ by the
mean square bound.

Let $e=e_{12}$ and $v=V e$. This is a unit vector
supported on $T_2=-1,T_*=1$ by the Gram table.
As in Section~\ref{sec:oct60pairedcost},
$\langle v,S e\rangle=-\widehat p_{12}$.
We claim
\[
                       \sum_{Y\in B}|v_Y|\le\sqrt2.
\]
For such a $Y$, the $V$-row on induction is odd at
$\tau$, since $V$ fixes the even modes. It is even at
$\theta$ since $\theta$ fixes $Y$ with positive sign.
Hence only the types at twelve and sixty contribute.
The entries are rational and integral away from two.
Indeed dyadic Galois action sends $V$ to
$C T_2^{2u}C$ with $u$ odd, agreeing on those two
types by the level four, and odd Galois fixes the
dyadic matrices.

In fact $8V_{Y,0}$ is integral. Apply the second
rotation of Lemma~\ref{lem:localrotation} for the
local ratio of $A_\sigma$ to $e_0+e_{A_\tau}$.
The difference of the two ratio values on these
positions is the difference between
\[
  \frac{4+\mathrm i n}{8+\mathrm i m}
 \quad\text{and its conjugate},\qquad
     n=4(s_{12}-s_{60}),\qquad m=4(s_{12}+s_{60}).
\]
It has valuation three, and the resulting entry at $Y$
is this difference times $V_{Y,0}$ up to a phase.
By translation the same integrality holds on every
induction column. Thus
\[
            \sqrt8 v_Y=4(V_{Y,0}+V_{Y,A_\sigma})
                             \in\tfrac12\Z .
\]
On a single orbit the four absolute values on the
left are equal and at most $\sqrt2$, hence at most one.
On an orbit of size two the two summands on the right
agree up to sign since $\sigma$ or $\sigma\tau$ fixes
the position up to sign. The absolute values are now
integers $m_1,m_2$, constant on the respective pairs.
Since $m_1^2+m_2^2\le4$ we have $m_1+m_2\le2$.
This proves the claim in both cases.

Take a real unit vector $f$ supported on $B$ with
entries of absolute value $1/2$, choosing their signs so
that $\sqrt{12}\langle f,S e\rangle$ equals the mean of
$|b_Y|$. We have $|\langle f,v\rangle|\le1/\sqrt2$.
Applying Cauchy--Schwarz to the corresponding linear
combination of $f,v$ and the restricted $S e$ now gives
for $a,b\ge0$
\begin{equation}\label{eq:oct60tiltminus}
   -a(\widehat p_5+\widehat y_5)-b\widehat p_{12}
   \le\sqrt{M_{12}\big(8a^2/45+b^2/12+.1722ab\big)} .
\end{equation}
Here $4/(3\sqrt{60})<.1722$.

\smallskip
\noindent\emph{The tangent test.}
The data in \rankfile{checks/oct60tilt.txt}{\nolinkurl{checks/oct60tilt.txt}} use the two
possibilities for $D$, splitting at $|h|=3/4$.
The \rankfile{checks/oct60tilt.txt}{header} gives $D$, the indicator of the larger range,
$d'$ (zero if dropping the two terms involving it)
and $l$. The two multiplier rows give
\[
 t,\quad (r_i)_{i=1}^7,\quad x,y,\quad (h_{jk})_{1}^3,
 \quad f,g,o,\quad a,b,k,
 \quad (u_d,v_d,w_d,c_d,K_d)_{d=12,60}.
\]
Use the modified cost at twenty of
Section~\ref{sec:oct60fiveorbit}, taking $\lambda=0$.
Start with $A_i=-r_i^2,B_i=2r_i$ and the vacuum
multipliers $x,y$. Before taking costs add to the
Fourier expression for eight times the lower bound
the following nonpositive differences, left minus
right. Use the two directional bounds of
Section~\ref{sec:oct60direction} for
$-\Re\widehat y_{20}$ and
$-\Re\widehat y_{20}+.11\Im\widehat y_{20}$ with
multipliers $f,g$. Use
$-(\widehat p_5+\widehat y_5)\le .914/\sqrt5$
with multiplier $o$, replacing $.914$ by $.75$
in the smaller range. In the larger range use twice
the left side of \eqref{eq:oct60tiltminus} against
$k M_{12}+(8a^2/45+b^2/12+.1722ab)/k$.
Finally use \eqref{eq:oct60tiltplus} in the form
\begin{align*}
 2(-u_d\widehat p_d-v_d\Re\widehat p_{20}
      +w_d\Im\overline{\widehat p_{20}}+
                         c_d(\widehat p_5-\widehat y_5))
 &\le K_d(M_d+[d=d']/(36 C_d))\\
 &\quad+\frac{u_d^2+\max(v_d^2,w_d^2)}{d K_d}
        +\frac{C_d c_d^2}{5K_d}.
\end{align*}
Use the convention $\eta=\xi\chi$ of
Section~\ref{sec:oct60twofive}. Here $v_d=w_d=0$
for $d\ne D$, and $c_d=0$ for $d\ne d'$.
A zero denominator
omits the corresponding inequality.

The first rows give $z_0>l+2^{-440}$. The second
give endpoint margins greater than $1/250$ as in
Section~\ref{sec:oct60fiveorbit}. The checks are in
\rankfile{checks/oct60tilt.py}{\nolinkurl{checks/oct60tilt.py}} and
\rankfile{checks/oct60tilt.cc}{\nolinkurl{checks/oct60tilt.cc}}.
\end{proof}
\subsection{Removing the induction component at three}
\label{sec:oct60absorb}

\begin{proposition}\label{prop:oct60absorb}
Of the six tuples in Proposition~\ref{prop:oct60tilt}
only two, in the same order, can occur. In both,
$w_{20}=0$ and the common sign type on $\Omega$ is
twelve. The total at conductor sixty is thus at most
$712$ tuples in $29$ orders.
\end{proposition}

\begin{proof}
Here $s_{20}=0$, $w=2|w_{20}|\in\{0,1\}$ and
the profile is that of Section~\ref{sec:oct60tilt}.
For $d=12,60$ retain $E$ from that section.
Write $P_0$ for projection to the full twist one and set
\[
 e=e_d,\qquad m=\|Ee\|^2,\qquad U=P_0 S e,\qquad
                          r_d=\|U|_\Omega\|.
\]
The proof of the norm bound there gives
$EU=U$, $d\|U\|^2\le m$, and
$m\le1-\gamma_d|\widehat z_d|$. Indeed the local
Weyl compression at three is supported on $E$.
By separation at three, $Ee$ vanishes on $\Omega$,
since the projector is an average in the local group.
But $\langle Ee,U\rangle=\widehat p_d$. Thus
\[
           d\widehat p_d^2/m + d r_d^2\le m ,
\]
with the first term zero for $m=0$.

Write $D=12$ or $60$ for the common sign on $\Omega$.
We have
\[
 |\Re\widehat p_{20}|+|\Im\widehat p_{20}|\le r_D,
 \qquad 2|\Re\widehat p_{20}|\le r_{12}+r_{60}.
\]
For the first inequality use
Section~\ref{sec:oct60fiveorbit}. For the second, use
just the four positions $A$ of the column at $0$.
The equation $WS e_0=S e_0$ gives
$|\Re\widehat p_{20}|\le\sum_{Z\in A}|S_{Z,0}|$.
Both sign types restrict to the same character on
$H=\langle\theta,\tau\rangle$. Therefore on $A$,
\[
 \sum_{g\in H}|S_{Z,A_g}|
   =\tfrac{\sqrt8}{2}|(S e_{12})_Z+(S e_{60})_Z|.
\]
The left side sums to four times the preceding sum,
by the lifts of $H$. The squared norm on $A$ for
each type is $r_d^2/2$, since $\sigma$ exchanges
the two disjoint supports. Cauchy--Schwarz proves
the assertion.

In particular take $v,a\ge0$, real $u_d,h_d$, and
$k_d>0$. Write $b_d=a/2+[d=D]v$ and
$L_d=\max\{|h_d|,k_d+u_d^2/(dk_d)\}$.
Then
\begin{align*}
 2\bigl(-(v+a)\Re\widehat p_{20}+v\Im\widehat p_{20}
             -\sum_{d=12,60}u_d\widehat p_d\bigr)
 &\le 2\sum_{d=12,60}(b_d r_d-u_d\widehat p_d)\\
 &\le\sum_{d=12,60}\left(
       L_d+h_d\gamma_d\widehat z_d+\frac{b_d^2}{d k_d}\right).
\end{align*}
Indeed completing squares gives
$(k_d+u_d^2/(dk_d))m+b_d^2/(dk_d)$ in each summand.

Use this last inequality in the tangent test of
Section~\ref{sec:oct60tilt}, adding left minus right
before taking costs. In \rankfile{checks/oct60absorb.txt}{\nolinkurl{checks/oct60absorb.txt}}
the \rankfile{checks/oct60absorb.txt}{header} gives $D,w,l$. Each multiplier row gives
\[
 t,\quad (r_i)_{i=1}^7,\quad x,y,\quad
 \Re\lambda,\Im\lambda,\quad (h_{jk})_1^3,\quad
 g,\quad (u_d,k_d,h_d)_{d=12,60},\quad v,a .
\]
Here $r_i$ are the tangent parameters.
Use the cost at twenty of Section~\ref{sec:oct60fiveorbit}
with $w_{20}=w/2$, changing the sign of $\lambda$
if $w_{20}<0$. The only other adjustment is the
second direction at twenty with multiplier $g$, used
only at $w=0$. There the primitive rows have the equal
absolute values of Section~\ref{sec:oct60direction}.
For $(D,w)=(12,1),(60,1),(60,0)$ the first rows give
$z_0>l+2^{-440}$ and the two endpoint margins in the
second exceed $1/50$. This excludes all four tuples
with $w=1$ and proves the sign assertion in the other
two. See \rankfile{checks/oct60absorb.py}{\nolinkurl{checks/oct60absorb.py}} and
\rankfile{checks/oct60absorb.cc}{\nolinkurl{checks/oct60absorb.cc}}.
\end{proof}
\section{The imaginary phases at conductor five}
\label{sec:oct60quarter}

\begin{proposition}\label{prop:oct60quarter}
At conductor sixty the two tests below exclude $118$
tuples. Thus at most $594$ in $28$ orders can occur.
\end{proposition}

\begin{proof}
Use $t_{15}=v_{15}=1$, $r_5=0$. Continue to write
$(u,v,w)=(u_{12},u_{20},u_{60})$. There are two tests,
according to the level at five in the dyadic calculation.

\smallskip
\noindent\emph{Imaginary phases.}
Suppose $t_5=0,v_5=-1$. Then $C W_5$ is supported
at $T_2=\mathrm i,-\mathrm i$, with squared norm four
on each phase. Write $H_\omega=P_\omega C W_5$ there.
With $e=e_5$ we have
\[
      \widehat p_5=0,\qquad
      \frac{\langle H_\omega,S e\rangle}{\sqrt8}
                       =\frac12\widehat y_5 .
\]
Indeed $P_1 C e=0$, and the two scalar products are
equal by the Gram formula of Section~\ref{sec:oct60gram}
polarized on the $V=-1$ part of this type. One may
also use that their difference is proportional to
$\langle T_2 C e,S e\rangle=0$, by Bruhat and
$P_1 C e=0$. Their sum after normalization is
$\langle e,S_*e\rangle=\widehat y_5$, since $V e=-e$.

Use the orbit test of Section~\ref{sec:oct60fiveorbit}
filling the five cost alone, now on the two imaginary
phases. For all tuples in the table below the
four-entry condition holds on both. Its proof uses
the odd diagonal actions which preserve both phases.
In particular $S_3$ still fixes $H_\omega$.
For $\omega=\mathrm i^\delta$, $\delta=\pm1$,
the bounds on the squared norms of $S e_d$ at
$T_2=\omega,T_*=1$ for $d=12,60$ become
$(u_d-2\delta s_d)/d$ by the Gram table.
Consequently the mean square argument of
Section~\ref{sec:oct60pairedcost} gives
\[
     5|\widehat y_5|^2\le
       \max\{8(u-2\delta s_{12})/9,\,
                  2(w-2\delta s_{60})/9\}+1/36.
\]
For the lower bound use vacuum inversion at $p+y$,
as in the same section, replacing the first summand
of $L(1)$ by
\[
   \frac{2}{3\sqrt{15}}\big((1+2r_{15})\sqrt2
                    +(1-r_{15})\sqrt5\big).
\]
\[
\begin{array}{c|r|r|r|r}
 4(u,v,w)&2r_{15}&\sqrt5|\widehat y_5|>&
 \text{tuples}&\text{excluded}\\\hline
 (2,4,2)&1&.551&96&30\\
 (3,3,3)&1&.535&42&20\\
 (2,4,4)&0&.810&2&2\\
 (3,4,3)&0&.899&2&2
\end{array}
\]
In the first two rows we exclude the cases
$|s_{12}|=1/4$, which have $s_{60}=0$, by choosing
$\delta$ to decrease the first term of the maximum.
In the last two rows $s_{12}=0$, so choose $\delta$
to decrease the second term.

\smallskip
\noindent\emph{Real phases.}
Now take $t_5=v_5=1$ and $r_{15}=1/2$.
Use the joint listing at fifteen and five for
$4(u,v,w)=(2,4,2),(0,4,4)$. Among $96,44$ tuples,
respectively, there is no match for $20,32$ of them.
For the other twelve in the second profile we have
the four-entry condition on $H_-$ and hence
$|h|\le1/2$, since $u=0$ and $w=1$.

Apply the tangent test of Section~\ref{sec:oct60separate},
now adding $c\chi_5(g_i)$ to both $A_i,B_i$,
using $x+c,y+c$ at the vacuum and subtracting
$|c|/(2\sqrt5)$ from the resulting lower bound.
For $z_0$ take $x=2.366,y=1.366,c=-.171$.
This gives $z_0>l+2^{-440}$ at $l=.114$. For the
tangent take
\[
 \begin{gathered}
  (t,x,y,c)=(10.48,19.14,16.06,-1.61),\\
  (a_1,\ldots,a_7)=(1.05,.30,1.32,.34,1.78,.63,2.51).
 \end{gathered}
\]
The margin at both endpoints exceeds $1/10$.
This excludes the twelve. The calculations are in
\rankfile{checks/oct60quarter.cc}{\nolinkurl{checks/oct60quarter.cc}} and
\rankfile{checks/oct60quarter.py}{\nolinkurl{checks/oct60quarter.py}}.
\end{proof}
\section{Separating the two off-induction supports}
\label{sec:oct60shared}

\begin{proposition}\label{prop:oct60shared}
The last two tuples of Proposition~\ref{prop:oct60absorb}
with $b_{20}=1/2$ and $b_{12}=b_{60}=0$ are impossible.
Thus at most $592$ tuples in $28$ orders can occur.
\end{proposition}

\begin{proof}
Continue with $C,V,W$ as in Section~\ref{sec:oct60tilt}.
Use $X,Y$ for the two operators at two from
Section~\ref{sec:oct60miss}, on the types of conductors
twelve and twenty as appropriate. In particular
$X=-2\mathrm i[ C]$ and $Y=-\mathrm i[V]$.
We say that a position meets induction at a prime if
it lies in the same geometric block as some induction label
at that prime. For both tuples $|s_{12}|=1/4$ and
$s_{60}=0$, as checked in
\rankfile{checks/oct60absorb.cc}{\nolinkurl{checks/oct60absorb.cc}}.

\smallskip
\noindent\emph{The support test.}
We claim that at least one of the following holds.
\begin{enumerate}
\item The support of $Y e_{20}$ does not meet induction at five.
\item The off-induction support of $X e_{12}$ does not meet
      induction at three.
\end{enumerate}
Here $e_{20}$ denotes the unit mode for $\xi\chi$.
First, a position off induction in the phase-one list with
$c_0=32C_{Z,0}$ of odd Gaussian norm meets induction
at neither prime. Indeed repeat the projective calculation
of Section~\ref{sec:oct60twosupport} on its global entry
$\alpha=32S_{Z,0}$, with the trace conditions and residue
one, omitting all moment tests. At order index $38$,
comparison with the mixed products modulo sixteen gives
exactly the possible codes $120,128,263$ in this test.
For $128,263$ use the two separations there.
Code $120$ has even valuation in powers of $s$ and of $Y$
(here $s,Y$ are the indicated ramified generators), excluding
both primes as well.

Take $D=4(1-W)e_0$ and its translate $D'$ by $\sigma$.
Write $V D=\mathrm i u$, $V D'=\mathrm i v$.
These columns are orthogonal, of squared norm eight,
and supported off induction at $T_2=1$. In fact
$D,D'$ are the primitive eighth parts of the two columns,
multiplied by eight. On those parts $V$ has image at
$T_2=1$ by Section~\ref{sec:oct60gram}, and its
induction compression is zero since $w_{20}=0$.
On the remaining parts the $T_2=1$ projection of $V$
is just the even projection on induction. In particular
$u,v$ together support $Y e_{20}$.
They are rational. Indeed $V^2=W$ and $V$ is symmetric,
so the two images are purely imaginary, and dyadic
Galois at $a$ replaces $V$ by $C T_2^{2a} C$, changing
both images by $\chi_4(a)$. The vectors $D,D'$ are rational
and integral by Section~\ref{sec:oct60twosupport}.
For integrality of $u,v$ apply the argument with
$e_0+e_{A_\tau}$ of Section~\ref{sec:oct60tilt}.
The difference of the two local ratios again has valuation
three and $8V_{Z,0}=\mathrm i u_Z$ on the off-induction
part of this phase. Also Lemma~\ref{lem:localadjoint} gives
\[
        v_2(c_0)<2+v_2(u_Z),\qquad
        v_2(c_0)<2+v_2(v_Z)
\]
on the union of the supports.

On this union use the rows $(c_j,u_Z,v_Z)$, with the same
signed action as for $(c_j,a_Z,b_Z)$ in
Section~\ref{sec:oct60twosupport}. In particular
$\sigma$ acts on the last two entries by
$(u,v)\mapsto(-v,u)$. Use $\sum c_0 u=\sum c_0 v=0$
since $C^{-1}V D$ and $C^{-1}V D'$ have primitive eighth
support. With $f=c_j/c_0$ we have
\[
          \sum u^2 f\equiv8,\qquad
          \sum u v f\equiv0\pmod{16}.
\]
Indeed $F_2(f)D\equiv F_1(f^2)D=D$ modulo two by
Lemma~\ref{lem:localweighted}. On the support of
$C^{-1}D$, $f^2=1$ by the equal absolute values
in Section~\ref{sec:oct60absorb}. At $0,A_\sigma$
the left side before reduction gives the two sums
divided by eight, since $V^{-1}D=-\mathrm i u$.

Here are the multiset details, for either tuple.
\begin{enumerate}
\item Use the phase-one choices in the orbit test
of Section~\ref{sec:oct60fiveorbit} filling both
the fifteen and five costs. This gives $627$ choices.
\item Add the rows of $\Omega$ from
Section~\ref{sec:oct60twosupport}, using the two-orbit
case since the sign is twelve. There are nine distinct
multisets of $C$-rows. These have no cost at fifteen or
five, since $\tau$ acts by the negative sign.
\item Enumerate the signed orbits for $u,v$ with the
two norms, orthogonality, the preceding conditions and
the five phase costs. Each column has entries of
modulus at most two. Require some row with even norm
of $c_0$ which, if occurring only once, is fixed
up to sign by neither $\tau$ nor $\rho$. Indeed if
the first assertion of the support test fails,
one position meets induction at five. At such a
position the stabilizer cannot contain $\tau$ acting
negatively or $\rho$ acting positively by the residue
tests of Section~\ref{sec:oct60regular}. These would
be the signs forced by $u,v$.
Forgetting the two new entries gives $38$ distinct
multisets of $C$-rows.
\item Take the maximum of the multiplicities in this
last multiset and in the sum of the first two. Only
$28$ combinations fit in the five costs. For each
$C$-orbit with positive cost at twelve and with even
norm of $c_0$, add as many further copies of it as fit.
Even then there are fewer than four positions of
that orbit. Thus the stabilizer of each such label
contains $\theta$, acting positively by the nonzero
projection at twelve. But $\theta\alpha/\alpha=1$
precludes meeting induction at three. Indeed there
the unit part in powers of $s$ is nonsquare
in $\F_{81}$ by Section~\ref{sec:oct60gain}, and
$\theta$ fixes $s$ and acts by ninth powers on residues.
\end{enumerate}
This proves the claimed alternative. The verification
is in \rankfile{checks/oct60shared.cc}{\nolinkurl{checks/oct60shared.cc}}.

\smallskip
\noindent\emph{The two costs.}
In the first case use $M,L,H$ of
Section~\ref{sec:oct60twofive}. We have $[YM]_e=0$
by the support condition. In $[YMLH]_e$ replace $LH$
by $LH-1/3$, of norm at most $2/3$. Since $Y$ is
supported on $W=-1$, of mass $1/2$ for both $e,\bar e$,
we obtain $\sqrt{20}|\widehat y_{20}|\le 2/3$.

In the second case put $e=e_{12}$ and take $M,H$
of Section~\ref{sec:oct60miss}, so $H$ has spectrum
in $[-1/5,1]$. Write $E,m,U$ as in
Section~\ref{sec:oct60absorb} for this mode.
Now $M=EM$ and
\[
        |\langle XM\rangle|
          =|2s_{12}\langle M\rangle|\le m/2
\]
by the second support condition. Thus
\[
 \sqrt{12}|\widehat p_{12}|
 \le m/2+\langle E(1-H)\rangle,\qquad
 12\|U\|^2\le \langle E H^2\rangle
 \le m-\tfrac45\langle E(1-H)\rangle.
\]
Indeed $\sqrt{12}U=XMH e$, the operators commute,
and $H^2\le(1+4H)/5$. Consequently in the norm
inequality of Section~\ref{sec:oct60absorb} at twelve
one can replace the right side $m$ by
$7m/5+2.771\widehat p_{12}$.

Use the tangent test there with $D=12$, $w=0$,
$\lambda=0$. In \rankfile{checks/oct60shared.txt}{\nolinkurl{checks/oct60shared.txt}}
the \rankfile{checks/oct60shared.txt}{header} gives the indicator of the second case and
$l$. In the multiplier rows omit $\lambda$ and insert
$f$ just before $g$, for the additional bound
on $-\Re\widehat y_{20}$, using $2/(3\sqrt{20})$ in
the first case and $.851/\sqrt{20}$ in the second.
In the second case the only other changes are to add
$-2.771 k_{12}\widehat p_{12}$ on the left of the
completed-square inequality and to use
$\max\{|h_{12}|,7k_{12}/5+u_{12}^2/(12k_{12})\}$
for $L_{12}$. The first rows give $z_0>l+2^{-440}$
and the endpoint margins exceed $1/100$, checked in
\rankfile{checks/oct60shared.py}{\nolinkurl{checks/oct60shared.py}}. This excludes both
tuples.
\end{proof}
\section{A second separation at five}
\label{sec:oct60fifthcontact}

\begin{proposition}\label{prop:oct60fifthcontact}
Of the $142$ remaining tuples in the first line of
Section~\ref{sec:oct60separate}, at most eight can occur.
The total at conductor sixty is therefore at most $458$
tuples in $26$ orders.
\end{proposition}
\begin{proof}
We use $J=P C W_5$ as in Section~\ref{sec:oct60pairedcost}.
By the first tangent of Section~\ref{sec:oct60separate}
and the proof of Lemma~\ref{lem:oct60angle}, its support
must meet induction at five.

Use the joint list of Section~\ref{sec:oct60fiveorbit}
filling both the five and fifteen costs. In each list
consider the rows on $J$. Write $c_g=32 C_{Z,A_g}$
and $g=\sigma^j\tau^k$. The rows with $c_0$ of even Gaussian norm,
and the orbits of size two at order index $33$, have the form
\[
      c_g=4a(-1)^j+\mathrm i b(-1)^{k+lj},
        \qquad a\in\{1,-1\},\quad b\in\Z\setminus\{0\},
         \quad l\in\{0,1\}.
\]
Such a row has orbit size two up to sign and multiplicity
at most two. The stabilizer up to sign is cyclic of order
four, generated by $\sigma\tau^{1-l}$. Hence the stabilizer
of each label contains $\theta$ by Section~\ref{sec:oct60angle}.
Its sign at $\theta$ is positive, giving separation.

For odd Gaussian norm use the trace and projective test
of Section~\ref{sec:oct60shared}, without the moment
conditions. Its results are
\[
\begin{array}{c|r|l}
 \text{index}&\text{tuples}&\text{codes modulo sixteen}\\\hline
 17&16&129,263\\
 20&24&129,263\\
 30&32&120,128,263\\
 31&4&120,128,263\\
 33&12&120,128,129,262,263,510\\
 38&54&120,128,263
\end{array}
\]
The codes $120,128,129$ have even valuation in powers of
$Y$ at five. The codes $262,263$ are separated there
by Lemma~\ref{lem:oct60twosupport}. This leaves only
the order allowing code $510$.

At index $33$ each phase-one list in which the support
of $J$ contains an orbit of size other than two uses
only size-eight orbits on that support.
For the four tuples with $w_{12}w_{60}<0$, apply
the exact multiset test of Section~\ref{sec:oct60nonzero},
using degree four, deleting at phase one all rows of
positive five cost with orbit size other than eight.
No match occurs.
The calculation is reproduced by
\rankfile{checks/oct60fifthcontact.cc}{\nolinkurl{checks/oct60fifthcontact.cc}} and
\rankfile{checks/oct60fifthcontact.py}{\nolinkurl{checks/oct60fifthcontact.py}}.
\end{proof}
\section{A regular orbit for the fourth rotation}
\label{sec:oct60fourth}

\begin{proposition}\label{prop:oct60fourth}
The first profile of Proposition~\ref{prop:oct60separate}
is impossible. Thus at most $450$ tuples in $26$ orders can
occur at conductor sixty.
\end{proposition}
\begin{proof}
Keep the notation $C,W,q$ of Section~\ref{sec:oct60contact},
and let $P$ project to $T_2=1$. In the eight tuples of
Proposition~\ref{prop:oct60fifthcontact},
\[
 t_{15}=t_5=v_{15}=v_5=1,\quad r_{15}=1/2,\quad r_5=0,\quad
 u_d=b_d=1/2\quad(d=12,20,60).
\]
Also $s_{12}=\epsilon/4$, $\epsilon=\pm1$, and
$s_{20}=s_{60}=0$. Write $g=\sigma^j\tau^k$ and
\[
 c_g(Z)=32C_{Z,A_g}=a_j(Z)+\mathrm i\epsilon(-1)^k B_j(Z).
\]
At the vacuum $a=(8,4,0,4)$ and $B=(1,1,1,1)$.
We use the odd diagonal lifts as in
Lemma~\ref{lem:oct60twosupport}, taking rows up to sign.
For the global entries put $\alpha_Z=32 S_{Z,0}$,
$u(z)=\sigma(z)/z$.

\smallskip
\noindent\emph{One exceptional row.}
Continue the joint lists at $1,-1$ of
Section~\ref{sec:oct60fifthcontact}. At $1$ keep only
lists with all orbits on $J$ of size eight. At $-1$
the four-entry condition of Section~\ref{sec:oct60fiveorbit}
is then impossible, since the two phases agree on whether
this condition holds. On every remaining off-induction
row at $-1$ we have $a_0a_2=0$.

At $1$ discard the lists containing the orbit of
\[
                 (a,B)=(4,-4,-4,4\,;\,-1,-1,-1,-1).
\]
Indeed whenever present it occurs once and every other
off-induction row there has $a_0a_2=0$. This orbit has
size four with $\rho$ acting by the negative sign, so
$\rho\alpha=-\alpha$ on its representative.
The integral matrix
$C\operatorname{diag}(u(\alpha_Z))C^\dagger$ evaluated
between $e_0+e_{A_\tau}$ and $e_{A_\theta}+e_{A_\rho}$
gives
\[
          \sum_Z (a_0 a_2/16)(Z)u(\alpha_Z)\equiv0\pmod{16}.
\]
Only the phases $1,-1$ contribute, since the inputs have
even types. The induction contribution is
$\sigma(1+\theta)(1+\tau)u(q)$, and the exceptional
orbit contributes $-(1+\sigma)(1+\tau)u(\alpha)$.
These are $12,-4$ modulo sixteen, respectively.

For these two residues use the $1024$ choices of $q$ in
Section~\ref{sec:oct60wide} and write $\alpha$ in
$s\Z_2[Y]$, $Y=x^3-3x$, since $\rho\alpha=-\alpha$.
Here $s=\sqrt3$ is a dyadic unit and $Y$ generates
the integer ring of the fixed field at two. Use the
four coefficients modulo sixteen, retaining the $64$
projective choices allowed by the trace and mixed
signature tests of Section~\ref{sec:oct60twosupport}.
Indeed $c_0$ has odd norm so $\alpha$ is a unit
with residue one.

\smallskip
\noindent\emph{The four columns.}
The induction compression of $W$ averages the
$\tau$-pairs by Lemma~\ref{lem:octlastdiag}, and $W$
fixes the pair sums. For $\lambda_g=c_g/c_0$ on
the vacuum block, apply the integral conjugate
$W\operatorname{diag}(\lambda_\sigma)W$ to
$e_0+e_{A_\tau}$ as in Lemma~\ref{lem:oct60contact}.
Since
\[
     \lambda_\sigma(0)-\lambda_\sigma(A_\tau)
                     =8\mathrm i\epsilon/65,
\]
$8W$ has integral entries on induction columns.
Off induction write $D_j(Z)=8W_{Z,A_{\sigma^j}}$.
These integers are supported in the vacuum block at
two on $T_2=1$. The column for $A_{\sigma^j\tau}$ gives
$-D_j$ there.

First, $\sum_j D_j=\sum_j B_j$ on each such row.
In fact for $e=e_{12}$ the vector $PCe$ has squared
norm $1/8$ by Section~\ref{sec:oct60gram}, and
$(1+W)e$ has squared norm two. Their inner product
has modulus $1/2$ by $CW=T_2^4 C$ and the value of
$s_{12}$. Thus $PCe=(\mathrm i\epsilon/4)(1+W)e$.
Also, summing off induction,
\[
 \sum_Z D_0D_j=32\delta_{0j},\qquad
 \sum_Z D_0 B_j=8,\qquad
 \sum_Z D_0 D_j\lambda_g\equiv-32\delta_{0j}\pmod{64}.
\]
The first two follow from orthogonality and $CW=T_2^4 C$.
The third uses $W\operatorname{diag}(\lambda_g)W$
on the two induction indices. The omitted induction
contribution for $j=0$ is $16$ times a conjugate
pair sum with odd real part in each term.

Complete the phase-one lists by the five exact costs,
allowing all missing purely imaginary rows. There are
eight complete multisets, common to all eight tuples.
Adjoin $D_j$ from $-5$ to $5$ using the row sum.
Take orbits up to simultaneous sign, with $\sigma$
acting by cyclic shift and $\tau$ negating $B,D$.
An augmented orbit consumes its size divided by the
unaugmented orbit size in copies of that orbit.
The numbers of multisets after imposing successively
$\sum_Z D_0^2=32$, the other two kinds of scalar
products, and the congruences for all $g$, are
\[
                   6119594,\qquad11635,\qquad24.
\]
Each has just one orbit with nonzero $D$, of size
eight with $c_0$ of odd norm. On a suitable representative
we have
\[
      B=(1,1,1,1),\qquad
      D=(4,0,0,0)\quad\text{or}\quad(-2,2,2,2).
\]

\smallskip
\noindent\emph{The sign of the global entry.}
Put $Q=(1-\tau)/2$. Reading $WS e_0=S e_0$ at the
vacuum and summing this regular orbit gives
\[
 Q(q)=\tfrac18\sum_{j=0}^3 D_{-j}\sigma^j(1-\tau)\alpha
               =R Q(\alpha),\qquad
 R=1\quad\text{or}\quad
 R=\tfrac12(1+\sigma+\theta+\sigma^3)-1,
\]
respectively. The signs of the lifts cancel as in
Section~\ref{sec:oct60squaremix}.
Use the same projective test modulo sixteen for $\alpha$
as in Section~\ref{sec:oct60fifthcontact}. The projection
$Q$ keeps just the odd powers of $x$, so compare the
two sides projectively modulo eight. The left side has
four possibilities. Each $R$ gives $1024$ admissible
residues with code, all of code $263$.

Thus the conjugates of $\alpha$ have the sign at
sixty up to overall sign. Since $R$ acts by signs on
the three odd types, the triangle inequality gives
$|\widehat p_{12}|,|\widehat p_{20}|\le|\widehat p_{60}|$.
By vacuum inversion and the costs of
Section~\ref{sec:oct60low} at $(1,0,0)$ this gives
\[
  1-10^{-8}\le 2|\widehat p_{15}|+|\widehat p_5|
                         +4|\widehat p_{60}|
        \le\frac5{3\sqrt{15}}+\frac2{3\sqrt5}
                              +\frac2{\sqrt{60}}<.987.
\]
This contradiction finishes the proof. The tests are in
\rankfile{checks/oct60fourth.cc}{\nolinkurl{checks/oct60fourth.cc}} and
\rankfile{checks/oct60fourth.py}{\nolinkurl{checks/oct60fourth.py}}.
\end{proof}
\section{Joint congruences on four phases at conductor sixty}
\label{sec:oct60fourphase}

\begin{proposition}\label{prop:oct60fourphase}
At most $260$ tuples of Proposition~\ref{prop:oct60fourth},
in $22$ orders, can occur.
\end{proposition}
\begin{proof}
We use the five costs of Section~\ref{sec:oct60gram}
separately at each of $1,-1,\mathrm i,-\mathrm i$.
We describe how to impose the congruences of
Section~\ref{sec:oct60nonzero} simultaneously on the four
multisets of orbits, without listing all their combinations.
The following table specifies where we use this test.
The last two columns count successive exclusions.
\[
\begin{array}{c|l|r|rr}
 4(u_{12},u_{20},u_{60})&\text{additional conditions}
                     &\text{tested}&\text{spans}&\text{pairs}\\\hline
 (0,4,4)& &4&0&4\\
 (2,4,2)&s_{20}\ne0\text{ or }w_{12}=w_{60}=0&168&98&52\\
 (3,3,3)&t_{15}=t_5=1,\ r_{15}=0,\ s_{20}\ne0&60&0&32\\
 (3,4,3)& &4&0&4
\end{array}
\]

Start with the orbit lists of Section~\ref{sec:oct60span}.
In the second line impose the local conditions of
Section~\ref{sec:oct60twosupport} on both columns of
$4W$, with $\epsilon(\theta)=1$ as in
Section~\ref{sec:oct60realpair}. In particular the lift
of $\sigma$ interchanges $a,b$ without a sign.
Use the two norms, orthogonality, the cost bounds,
the strict valuation test, the equations from $CW=T_2^4C$
and \eqref{eq:oct60tworot} with the indicated products.
Forget $a,b$ in each resulting multiset, keeping all
multiplicities of the $C$-rows up to sign. This gives
a required submultiset at phase one, since the union
of the two supports is stable under the odd diagonals.
We allow every completion of any of these submultisets.

For each orbit take the vector of congruences modulo
$4096$ in Section~\ref{sec:oct60nonzero}, including its three
rotation tests and extending the monomials to degrees
three through five. The same proof applies in degree
five by closure under multiplication. Take the first
$72$ pivot positions, or all if fewer, inserting the
induction vector first and then the orbit vectors.
It suffices for exclusion to disprove the projected
congruences. Our target is the negative of the
induction vector.

\smallskip
\noindent\emph{The attainable sums.}
For a single phase form a finite directed graph as follows.
At a vertex recording the remaining five costs choose
a positive coordinate with fewest orbits contributing
to it. Draw an edge for each such orbit fitting the
budget, subtracting its costs and labelling the edge
by its residue vector. The terminal vertex has all
costs zero. When a required submultiset is used, begin
with one edge for each option, paying for all its
orbits together. Discard vertices with no path to the
terminal vertex. The sums on paths from the initial
vertex are exactly the attainable sums. Indeed in
every completion some orbit pays towards the chosen
coordinate and can be taken first.

At each vertex $v$ choose one path sum $r_v$ from there
to the terminal vertex. Replace each label $x$ on
$v\to w$ by $x+r_w-r_v$, subtracting the initial
representative from the target. The new path sums
include zero. Their span equals the span of the edge
labels. To see the reverse inclusion, precede the
edge by a fixed path to $v$ and compare the chosen
continuations at $v$ and $w$.

There are two phase classes at order eight, each
with two identical budgets, and no higher phases.
For each class subtract twice the initial representative
and allow the whole span of differences for the
remaining contribution. To remove these two spans
take a component of least valuation among the nonzero
generators, at position $j$, say $2^a$ times a unit.
Divide its vector by $2^a$ and scale by an odd unit
to obtain $u$ with $u_j=1$. On generators, target and
remaining contributions apply
\[
           v\longmapsto v-v_j u+2^{12-a}v_j e_j .
\]
This annihilates the chosen generator. Repeat until
all generators vanish.

\smallskip
\noindent\emph{The four remaining phases.}
Center the four graphs as above. For each in turn
require its path sum to agree with the target modulo
the span of the other three graphs. Compute residues
by triangular reduction with the annihilator multiples
as in Section~\ref{sec:oct60nonzero}. First collect attainable
residues at each vertex starting from the terminal
vertex. Then start with the required residue at the
initial vertex and keep states consisting of a vertex
and a required residue. An edge to a child is possible
precisely when subtracting its label leaves an
attainable residue there. Center this new graph and
adjust the target before continuing. Make four passes
in the displayed phase order. Empty lists give the
first exclusion column.

Finally collect the distinct path sums in each graph,
again starting from the terminal vertex. Pair $1,-1$
against $\mathrm i,-\mathrm i$. In either pair retain
only sums agreeing with the target modulo the span
of the opposite pair. Require a sum in the first list
to equal the target minus a sum in the second list,
now in all retained coordinates modulo $4096$.
This gives the last column and the assertion by
\rankfile{checks/oct60fourphase.cc}{\nolinkurl{checks/oct60fourphase.cc}} and
\rankfile{checks/oct60fourphase.py}{\nolinkurl{checks/oct60fourphase.py}}.
\end{proof}
\section{Four columns of squared norm six}
\label{sec:oct60sixnorm}

\begin{proposition}\label{prop:oct60sixnorm}
Of the tuples of Proposition~\ref{prop:oct60fourphase}
at conductor sixty, at most $220$ can occur, in $21$ orders.
\end{proposition}
\begin{proof}
First, $V=R_{2,2}$ on induction has image supported on
$T_2^2=1$, by Theorem~\ref{thm:oct60top} and the Gram
matrices of Section~\ref{sec:oct60gram}. Thus the second
parity of that section gives, on every other phase,
\[
                          Cw(a^2)\equiv0\pmod2
                          \qquad(a\in A_2).
\]
Here $C=S_2$ and the odd Frobenius can be removed by
an odd diagonal, which preserves the phase.
For each basis element $a$ test this on the row
$c_g=32C_{Z,A_g}$ representing the orbit. Writing
$\sum_g c_g g(a^2)=x+\mathrm i y$ with $x,y\in\mathcal O$,
use $y\in32\mathcal O$ and $x+s y\in64\mathcal O$.
Indeed the odd diagonal lifting $\tau$ translates the row
to $c_{\tau g}=\overline{c_g}$ up to a common sign and
preserves the phase. Thus $x+\mathrm i y$ and
$x-\mathrm i y$ are both divisible by $64$. Subtract
and use $\mathrm i-s=\mathrm i(1+\mathrm i s)\in2\mathcal O$.
This shortens the lists in $70$ tuples. Repeating
Section~\ref{sec:oct60fourphase} on them excludes twelve.

\smallskip
\noindent\emph{The denominator of the last involution.}
At order indices $54,60,62$ take the remaining tuples
with
\[
 u_{12}=u_{20}=u_{60}=3/4,\qquad
 t_{15}=v_{15}=1,\qquad r_{15}=1/2 .
\]
There are $6,14,8$ respectively. In these tuples $v_5=\pm1$.
Use $W=CT_2^4C^{-1}$ and the pair sums
$K_j=e_{A_{\sigma^j}}+e_{A_{\sigma^j\tau}}$,
$0\le j<4$. The even modes have no mass at order
eight, so $W$ fixes the pair sums. Also $V$ preserves
their span, acting by the symmetric involution
\[
              B=I\quad\text{or}\quad I-tt^\top/2,
                      \qquad t_j=(-1)^j ,
\]
according as $v_5=1$ or $-1$.

Take $f=\lambda_\sigma=c_\sigma/c_0$ on the vacuum
block as in Section~\ref{sec:oct60nonzero}. Write
$f(A_{\sigma^j})=a_j+\mathrm i b_j$. The value on the
other label of the pair is its conjugate. The four
$a_j$ are odd and equal modulo four, and $v_2(b_j)=2$
for all $j$, directly on the induction rows.
At any off-induction position $Z$ of phase one put
\[
               x_j=2\mathrm i b_j V_{Z,A_{\sigma^j}} .
\]
Then $((F_2(f)K_j)_Z)_j=Bx$ is integral at two,
since $V$ preserves the span of the pairs.
In particular $2x$ is integral. Applying the same
formula to $f^2$ gives
\[
       ((F_2(f^2)K_j)_Z)_j
         =2B\operatorname{diag}(a_j)x\equiv0\pmod2 .
\]
Indeed we may replace all $a_j$ by $a_0$ in this
congruence, since $2B$ and $2x$ are integral.
By Lemma~\ref{lem:localadjacent} the square of
$(F_4(f)K_j)_Z$ now vanishes modulo two. As
$R_{4,2}=W D_2(-1)$, this entry is
$-2\mathrm i b_j W_{Z,A_{\sigma^j}}$. Rationality
of $W$ therefore gives
\[
                         4 W_{Z,A_{\sigma^j}}\in\Z .
\]
Here $W$ is integral away from two, and its columns
on induction are supported on phase one as in
Lemma~\ref{lem:oct60contact}.

\smallskip
\noindent\emph{The four columns.}
On the odd modes the compression of $W$ is $1/2$.
Thus the column of $4W$ at $A_{\sigma^j}$ has induction
entries $3,1$ on its pair and zero elsewhere. Denote its
off-induction part by $D_j$, so that the other column
of the pair has off-induction part $-D_j$. We have
\[
      \sum_Z D_0D_j=6\delta_{0j},\qquad
      \sum_Z D_0\Im c_{\sigma^j}(Z)=2\Im c_{\sigma^j}(0)
      \qquad(0\le j<4),
\]
where the sums are off induction. These follow by
orthogonality and $CW=T_2^4 C$.

On each phase-one row adjoin the four entries of $D$
in $[-2,2]$, not all zero. Take orbits up to simultaneous
negation. The generator $\sigma$ shifts the four entries
cyclically just as it shifts the four $c_{\sigma^j}$.
The generator $\tau$ negates them and conjugates
$c_{\sigma^j}$. For the resulting orbits use their five
cost bounds and the positive integral weight
$\sum_Z D_0^2$ on each orbit. The total weight is six.
In addition to the displayed equations apply
\eqref{eq:oct60tworot} in the entries $(0,A_{\sigma^j})$
for each $f=\lambda_g$, and its first line also to
products of two such ratios.

For the calculation first take the scalar products
with $j=1,2$, the four imaginary part sums, and the
real parts of both congruences at $j=0,1,2$ with
$g=\sigma,\theta,\sigma^3$. The first six coordinates
can be taken modulo $256$. Form the lists up to
weight three and match complementary residues,
discarding sums exceeding any cost bound. Every
partition of six either contains a part at least four,
splits into two threes, or is $2+2+2$. This gives
$32$ multisets in total. None satisfies all the
remaining congruences. The calculation is in
\rankfile{checks/oct60sixnorm.cc}{\nolinkurl{checks/oct60sixnorm.cc}} and
\rankfile{checks/oct60sixnorm.py}{\nolinkurl{checks/oct60sixnorm.py}}.
\end{proof}
\section{A common support for two primitive modes}
\label{sec:octmulticommon}

Use $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=13/2$.
Keep the notation of Section~\ref{sec:octmultihigh}.
In particular $T_2^{16}=1$.

\begin{proposition}\label{prop:octmulticommon}
Suppose the only nonzero masses at order sixteen
are $1/2$ on each of two modes of conductors divisible
by eight. Write $i,j$ for their binary indices and put
\[
 C=S_2,\qquad V=CT_2^8 C^{-1},\qquad U_l=V W_l
                        \quad(l=i,j).
\]
Then $U_i,U_j$ have the same support of size eight,
disjoint from induction. All nonzero entries are $\pm1$.
The relative signs agree on four labels and disagree on
four. Every self-dual label in this support has
second indicator $+1$.
\end{proposition}

Write $\chi_k$ for the character of binary index $k$
and $W_k$ for its column on induction, extended by zero.
Put $H=\ker(\chi_i\chi_j)$, $c_g=C_{0,A_g}$.
Use the local ratios $\lambda_h$ of
Section~\ref{sec:octmultifour}, so that
\[
 f_g(h)=\lambda_h(A_g)=c_{g+h}/c_g,\qquad
 d(h)=f_0(h)-\frac14\sum_{g\in H}f_g(h).
\]
We first establish two valuations, then give the
support argument, which uses only these valuations
and $v_2(128c_0)=1/2$ from the calculation at this order.

\subsection{The two valuation tests}

\begin{lemma}\label{lem:octmulticommonval}
Under the hypotheses of Proposition~\ref{prop:octmulticommon},
\[
 \min_{h\in G,\,g\in H}v_2\big(f_0(h)-f_g(h)\big)=5/2,
 \qquad \min_{h\in G}v_2(d(h))=3/2 .
\]
\end{lemma}

\begin{proof}
Use the $7418$ orders of
Section~\ref{sec:octmultihigh}, the $5404$ that pass
its initial odd projections, and the same $68$ variables
at scale $2^{16}$. Write $L=L_5$. In the coordinates
of that section, only the following $22$ positions
can be nonzero:
\[
  1,\quad b_8,b_{40},b_{24},b_{120},\quad L,r,v,X_8,Y_8,
    \quad b_{12},b_{60},\quad
    (X_d)_{d\in J},\quad (Y_d)_{d\in J},
\]
where $J=(12,24,40,60,120)$.
Indeed $a_d+b_d=1$ at each even conductor, all $c_d=0$,
$H_5=0$, and $t=(1-L+v)/2$, $N_5=1-2L$.
The remaining coefficients vanish by the bounds on
the fourth and eighth rotations in
Section~\ref{sec:octmultifour}. Use the same vacuum
equations as in Section~\ref{sec:octmultihigh} through
thirty-two, with the correction at sixteen zero since
there is no mass of order thirty-two. All the translated
tests apply since $T_2^{16}=1$.

Project the resulting triangular system onto the
displayed positions, setting the others to zero.
For the first four masses take two entries $1/2$
and two zeros. Use the diagonal test of
Section~\ref{sec:octmultihigh} with these masses.
Take $0\le L\le1/2$ with $447 L\le173$.
Use the bounds on $r,v$ and on the signed coordinates
from that section. At $(L,r,v,X_8,Y_8)$ use the first
$27$ linear or pure forms in the order of the \rankfile{checks/octmultihigh.cc}{verifier}
of Section~\ref{sec:octmultihigh}. For this preliminary
bound minimize each form over $0\le b_d\le1$ at all
six even conductors, allowing the four masses already
chosen to vary as well. At eight impose also
$|Y_8|\le b_8\le1-|X_8|$. Once $b_{12},b_{60}$ are
chosen, use the actual six masses for all the forms,
the spanning condition on $y$ and
the odd equations depending only on the masses and
$r,v$. At the last $X_d$ compute the two minima.
In uniformizer units we test $10$ for the first and
$14$ for the minimum on $4d(h)$. Evaluate the ratios
by cancelling $1+\mathrm i$ from the entries $128c_g$
and inverting the resulting units.

Only when one of the tests fails, restore the remaining
$Y_d$. Use the full odd equations, the stable tests
with adjacent congruences and the closed functionals of
Section~\ref{sec:octmultifour}. For the last step we
give a short additional test at four and eight.

Put $\tau=4$ in $G$ and
\[
               \gamma=128\big(\phi c_0+\tau(\phi)\tau(c_4)\big).
\]
Let $R$ be the $\Z_2$-algebra generated by the central
dimensions. Then $\gamma/\beta$ belongs to $R$.
Indeed apply the retraction of
Section~\ref{sec:octmultifivepair} at scale $128$:
\[
        128c_0=a+\phi b,\qquad 128\tau(c_4)=a+\tau(\phi)b,
                  \qquad a,b\in\beta R .
\]
Thus $\gamma=a+3b$. Both summands $128c_0$ and
$128\tau(c_4)$ in these equations have valuation
$1/2$ with the same leading residue. This also holds
for $\gamma$, since $\phi+\tau(\phi)=1$. The ratio
$\gamma/\beta$ is a unit of $R$, by its characteristic
polynomial. In particular $u=\beta/\gamma$ belongs to $R$.

The $1742$ cases reaching the last test have $L=0$,
$b_8=b_{120}=1/2$, and exactly one of $b_{12},b_{60}$
equal to $1/2$. All other even modes have $b_d=0$.
Put $x=(\sqrt2+\sqrt6)/2$ and
$E=\{\pm\sqrt2,\pm\sqrt{30}\}$. In every case the calculation gives
\[
          \gamma\in E+4\mathcal O,\qquad
          \beta\in(1+2x)E+4\mathcal O .
\]
For $\gamma$ take $128c_0,128c_4$ from \eqref{eq:mbvac}.
For $\beta$ multiply each permitted residue of
$\beta/\rho^2$ by $\rho^2$. The second inclusion holds
even before imposing the affine conditions on this list
for the underlying order.

A single vector now excludes both mass patterns.
Write $\sigma_1,\sigma_2,\tau$ for $1,2,4$ in $G$,
changing the signs of $\sqrt3,\sqrt2,\sqrt5$ respectively.
Set $P_k=W_kW_k^\top/8$ on induction and let $j'=5$
if $b_{12}=1/2$, $j'=1$ otherwise. Substituting the masses
in Section~\ref{sec:octmultifour} gives the compressions
of $R_8$ and $R_4$, respectively,
\[
       P_0+P_4-P_1-P_5+P_6-P_3,\qquad P_0+P_4-P_{j'} .
\]
By equality of norms both rotations fix $(W_4-W_0)/2$,
which is $-1$ at $4,5,6,7$ and zero elsewhere.
Every member of $R$ is a $\Z_2$-linear combination of
central dimensions, by multiplication of classes.
Thus the diagonal in Lemma~\ref{lem:localadjacent}
can be taken to have entries $g(u)$ on induction.
Apply the congruence at $m=4$ to this integral vector,
taking twist roots one on induction, and read the vacuum entry.
Entrywise squaring commutes with this operation modulo two.
We obtain
\[
    \left(\frac{\tau(1-\sigma_2)u}{4}\right)^2
     \equiv \pm\frac{\tau(1-\sigma_1)(1+\sigma_2)u^2}{8}
                       \pmod{2\mathcal O},
\]
with the minus sign at $j'=5$.

Since $(x^2-1)^2=2x^2$ and $v_2(\gamma)=1/2$,
$(4/\gamma)\mathcal O=2(x^2-1)\mathcal O$.
The two inclusions give $u=w+2v$ with
$w\in E/E$ and $v\equiv xw\bmod (x^2-1)\mathcal O$.
Here $\sigma_2$ fixes $w$ and $w^2$ is an odd rational unit.
In the basis $1,x,x^2,x^3$ over $\Z_2[\phi]$,
$(1\pm\sigma_2)/2$ project onto the even and odd powers
and preserve $(x^2-1)\mathcal O$. The odd part of $v$
therefore has square $x^2$ modulo two. This gives $x^2$
on the left. On the right write $u^2=w^2+4(wv+v^2)$.
The rational term drops out and $1-\sigma_1$ takes the
even powers into $2\mathcal O$ since $\sigma_1(x^2)=4-x^2$.
The right side is zero, a contradiction since $x$ is a unit.

Here are the counts, always including the underlying
order. The first two lines count choices of the
two primitive modes. The last two lines partition the $1742$
cases by the mass at conductor twelve or sixty.
\[
\begin{array}{lr}
 \text{primitive modes}&11020\\
 \text{after the diagonal test}&10964\\
 b_{12},b_{60}\text{ before the full real bounds}&1708100\\
 \text{after the real, spanning and initial odd tests}&66770\\
 \text{remaining }X_d&6180657\\
 \text{exceptional projections}&1137975\\
 \text{lifts to all }Y_d&1427948\\
 \text{full odd equations}&683236\\
 \text{stable tests with the local ratios}&484488\\
 \text{closed functionals and the linear test on }\beta&1742\\
 \quad\text{with } b_{12}=1/2&1466\\
 \quad\text{with } b_{60}=1/2&276
\end{array}
\]
Use \rankfile{checks/octmulticommon.cc}{\nolinkurl{checks/octmulticommon.cc}} with C++17
and assertions enabled. The driver
\rankfile{checks/octmulticommon.py}{\nolinkurl{checks/octmulticommon.py}} compares the counts.
\end{proof}

\subsection{Possible sizes of the support}

\begin{proof}[Proof of Proposition~\ref{prop:octmulticommon}]
The involution $V=ST_2^8 S^{-1}$ is rational.
Indeed the Galois action on $S$ on the right is by
signed permutations, conjugating $T_2$ by odd square
powers, and $T_2^8$ has order two. Thus $V$ is
orthogonal and symmetric. It commutes with the signed
diagonals and with duality. As in
Section~\ref{sec:octmultifivepair}, $U_i,U_j$ are
supported off induction at twist one and $V$ fixes all
the other $W_k$. In particular
\[
 \begin{split}
 V_{A_g,A_a}&=\delta_{g,a}
    -\tfrac14\chi_i(g+a)\mathbf1_{g+a\in H},\\
 V_{Z,A_g}&=\tfrac18\big(\chi_i(g)U_i(Z)+\chi_j(g)U_j(Z)\big)
                         \qquad (Z\text{ off induction}).
 \end{split}
\]
Use the integral matrix at two
$M_h=V\operatorname{diag}(\lambda_h)V$
of Lemma~\ref{lem:localrotation}, removing $C^2$
by the diagonal action. For $g\in H$ the vector
$e_{A_0}-\chi_i(g)e_{A_g}$ is fixed by $V$.
At $Z$ the result of applying $M_h$ to it is
\begin{equation}\label{eq:octmulticommonentry}
        V_{Z,0}\big(f_0(h)-f_g(h)\big).
\end{equation}
The first minimum in Lemma~\ref{lem:octmulticommonval}
and translation give $v_2(U_i(Z)\pm U_j(Z))\ge1$,
using rationality. In particular both columns are
integral at two, with matching parity. They are integral
away from two by Theorem~\ref{thm:localintegral}.

Each column has squared norm eight. A common position
of absolute value two gives another with opposite
relative sign by translation. These two exhaust both
columns and are self-dual since duality fixes the
columns. This is impossible. Indeed the second
indicator column is fixed by $V$ and perpendicular
to both columns, by the argument of
\eqref{eq:mfpindicator}. Both indicators would be zero.

The number of common odd positions is now zero,
four or eight. If four, there is also a single position
of absolute value two on each column separately.
Each of these two positions is fixed up to sign by
the diagonals with character $\chi_l$, $l=i,j$
respectively. The $C$ row there on induction has only
that character, since $CW_k$ transforms by $\chi_k$.
Thus $\lambda_h=\chi_l(h)$ there, by
Lemma~\ref{lem:localentry}. For $g\notin H$ the entry
$(0,A_g)$ of $M_h$ has no induction contribution and
no contribution from the four common positions.
The two other positions give
\[
       \frac{\chi_i(g)}{16}\big(\chi_i(h)-\chi_j(h)\big),
\]
contradicting integrality when $h\notin H$.

\smallskip
\noindent\emph{Excluding disjoint supports.}

Suppose each column is supported on a separate pair.
For each $l=i,j$ orient the two coordinate vectors
so that the entries of $U_l$ become $(2,2)$.
Let $s_l,t_l$ be the sum and difference of these
oriented vectors, respectively, divided by $\sqrt2$.
The diagonal action on $s_l$ is by $\chi_l$ and that
on $t_l$ by some sign character. Also $V s_l=W_l/\sqrt8$.

Let $P_l(h),Q_l(h)$ be the half-sum and half-difference
of the values of $\lambda_h$ on the pair. In the
oriented $C$ rows the two entries against $A_h$ have form
\[
                  a\chi_l(h)\ \pm\ b\chi_k(h).
\]
Here $b=0$ unless the character on $t_l$ comes from
some $\chi_k$, since $CW_m$ transforms by $\chi_m$.
The constant mode has no off-induction entries.
By \eqref{eq:mbvac} applied at these rows, the
coefficient of a character of conductor $d$ belongs to
$(\omega_d/\sqrt{d_2})\Q$, as in
Section~\ref{sec:octmultifour}. The denominators
$a\pm b$ are nonzero by Lemma~\ref{lem:localentry}.
Consequently
\[
 P_l(h)=\frac{a^2\chi_l(h)-b^2\chi_k(h)}{a^2-b^2},
 \qquad
 Q_l(h)=\frac{ab(\chi_k(h)-\chi_l(h))}{a^2-b^2}.
\]
If $b=0$ use $P_l=\chi_l$, $Q_l=0$.
In particular $P_l(h)$ is rational.

Use the $(0,A_g)$ entry for $g\notin H$ and then
the $(0,0)$ entry of $M_h$. After multiplication by
sixteen we have
\[
 2(P_i-P_j)\equiv0,\qquad
 2(P_i+P_j)\equiv8f_0-\sum_{g\in H} f_g\pmod {16},
\]
as functions of $h$. Thus
\begin{equation}\label{eq:octmulticommonavg}
             P_i\equiv P_j\equiv f_0+d\pmod4 .
\end{equation}
Both are odd units at two since $v_2(d(h))\ge3/2$.
For the binary index $h=1$ the action on $\zeta_8$
is complex conjugation. Hence $f_0(1)=\bar c_0/c_0$
differs from one of $1,-1$ by an element of valuation
at least $3/2$. Write
$128c_0=R+\mathrm i S'$ with $R,S'\in\Q(\sqrt2)$.
Since $v_2(128c_0)=1/2$, one of $R,S'$ has valuation
at least one and the other has valuation $1/2$.
Their rational parts in the basis $1,\sqrt2$ both
belong to $2\Z_2$, since the valuations of the two
parts of such an expansion are distinct when finite.
The binary index $2$ negates $\sqrt2$ and fixes
$\mathrm i$. This gives $v_2(f_0(2)+1)\ge3/2$,
and rationality in \eqref{eq:octmulticommonavg} gives
\[
                         P_i(2)\equiv P_j(2)\equiv-1\pmod4 .
\]

At least one $P_l$ differs from $\chi_l$ modulo four,
since $\chi_i,\chi_j$ are distinct. Fix this $l$.
We must have $b\ne0$, $k\ne l$ and $\chi_k(2)=-1$.
Indeed, if $\chi_k(2)=1$, the valuations of $a,b$
when nonzero differ by at least $1/2$, since the
dyadic conductor for $l$ is eight and that for $k$
is one or four. The formula for $P_l$ gives modulo
four the character of the coefficient of smaller
valuation, also when just one is nonzero. Its value
at $2$ would force this character to be $\chi_l$.

Finally take the entry of $M_h$ between the first
oriented position of this pair and the vacuum.
Multiplying by four gives
\[
 d(h)+\sum_{p=i,j}\langle t_l,Vt_p\rangle Q_p(h)
                                    \equiv0\pmod4 .
\]
Indeed the induction contribution gives $d(h)$ and
$V s_p$ has no off-induction component. The inner
products are rational and vanish unless $t_p$
transforms by the same $\chi_k$ as $t_l$.
Thus every nonzero summand has integer valuation,
since both $p$ and $k$ then have dyadic conductor
eight and $Q_p$ is rational or $\mathrm i$ times
a rational. It has constant valuation where nonzero,
namely on $\chi_k\chi_p=-1$. If both summands occur
these two nontrivial characters are distinct, so each
summand occurs alone for some $h$. It follows from
$v_2(d(h))\ge3/2$ that each summand has valuation
at least two throughout. This contradicts the second
minimum in Lemma~\ref{lem:octmulticommonval}.

There remain eight common positions, with the relative
signs balanced by orthogonality. At a self-dual position
of equal signs, \eqref{eq:octmulticommonentry} has
valuation $1/2$ for some $g,h$. As in
Section~\ref{sec:octmultifivephase}, the class giving
$\lambda_h$ is invariant under duality, so
Corollary~\ref{cor:rotationlocal} rules out a negative
indicator. Translation and Corollary~\ref{cor:rotationparity}
give the same conclusion for opposite signs.
\end{proof}
\section{The four rows at the remaining half mass}
\label{sec:oct60secondpair}

\begin{proposition}\label{prop:oct60secondpair}
Consider the eighteen remaining tuples with
\[
 t_{15}=1/2,\quad r_{15}=v_{15}=0,\qquad
 t_5=v_5=1,\quad r_5=0,\qquad
 u_{12}=u_{20}=u_{60}=3/4 .
\]
At most two can occur, both of order index $38$, with
$|s_{12}|=1/4$ and $s_{20}=s_{60}=0$.
The total is therefore at most $204$ tuples in $21$ orders.
\end{proposition}

\begin{proof}
Let $J=P C W_5$ as in Section~\ref{sec:oct60pairedcost}.
It must meet induction at five. Otherwise the bound of
Section~\ref{sec:oct60angle} with $(a,b)=(1,0)$ gives
\[
 1\le\frac{2}{3\sqrt{15}}+\frac{20}{57\sqrt5}
       +\frac34\left(\frac1{\sqrt{12}}+
                  \frac2{\sqrt{20}}+\frac1{\sqrt{60}}\right)
       +10^{-8}<.978.
\]
All the tuples have $b_{12}=b_{20}=b_{60}=1/4$
and $w_{12}=w_{20}=w_{60}=0$.

\smallskip
\noindent\emph{Four pure rows.}
Suppose first that a meeting label has $|J_Y|=1$.
It belongs to an orbit of size at least four, by
Section~\ref{sec:oct60regular}. Thus there are exactly
four labels in the support, since $\|J\|^2=4$. A lift
of $\tau$ fixes each with positive sign. The row
$c_g(Y)=32C_{Y,A_g}$ is therefore real, as $\tau$
induces complex conjugation on this row. In the lists
below, $|J_Y|=1$ gives real part
$4J_Y\eta(g)$. We have precisely the pure rows of
Section~\ref{sec:oct60regular}.

Use the signed coordinates, $a\in F$ and $Y_j$
of that section. Its trace and norm arguments apply
unchanged, as does the invariance of
$L=(I+W_5)/2+J$ under $C,V$. We also need the
entries of $V$ from the four labels to induction.
Only the modes at fifteen can contribute, by the
positive stabilizer and the fixed vectors $I,W_5$.
Thus
\[
   (V_{0,Y_j})_{0\le j<4}=(u,v,-u,-v).
\]
All the other induction rows follow by translation.
These coefficients are rational. Indeed dyadic
Galois at an odd $d$ replaces $V$ by $CT_2^{2d}C$,
unchanged on the modes at fifteen since their
$C$-images have phases of order dividing four.
By Lemma~\ref{lem:localadjoint} the entries have
valuation strictly above $-3$, since $C_{Y_j,0}$
has valuation $-3$ and $V_{00}=1/4$. They are integral
away from two. Applying the unitary $V$ to a unit
Fourier vector at fifteen, its squared norm on the
four positions is $8(u^2+v^2)$. Hence $4u,4v\in
\{0,\pm1\}$.

At $i=0$ the left side of \eqref{eq:oct60regular}
minus $16$ is always $32$ modulo $64$. For this check
use the same $512$ residues as in that section.
The left side is simply
\[
        \sum_{g\in E}\frac{(gq)^2-8g\kappa^{-1}q}{c_g}
\]
since $32V_{0,g}=8$ for $g\in E$.
The additional term on the right side of
\eqref{eq:oct60regular} is
$32\sum_j V_{0,Y_j}\sigma^{j-1}a$,
since $(\kappa^{-1}\beta)_{Y_j} J_{Y_j}=\sigma^{j-1}a$.
One can normalize $q$ by an odd rational unit as before,
scaling $a$ with it. Applying $\sigma$ and dividing by
eight gives
\[
       4u(a-\theta a)+4v\sigma(a-\theta a)
                    \equiv4\pmod8 .
\]
Both coefficients are nonzero. Indeed otherwise
$a-\theta a\equiv4\bmod8$. For $z=(a-1)/2$ this gives
$z-\theta z\equiv2\bmod4$. Thus $\bar z\in\F_4$ and
$(z+\theta z)/2$ reduces to $\bar z-1$.
Taking the trace from $F^\theta$ gives
\[
  1\equiv\tfrac12\Tr_{F/\Q} z
   \equiv\Tr_{\F_4/\F_2}(\bar z-1)
   =\Tr_{\F_4/\F_2}(\bar z)\pmod2 .
\]
Hence the residue has trace one. Its two conjugates each occur twice
in the reduction of the four conjugates. Their second
elementary symmetric function is thus odd, contrary
to the norm argument of Section~\ref{sec:oct60regular}.

Consequently $8(u^2+v^2)=1$ and $V$ sends the entire
pair at fifteen onto the four positions. Apply
Lemma~\ref{lem:localadjacent} with $m=2$ and
$\beta$ of Section~\ref{sec:oct60regular} to
$x=e_0+e_{A_\tau}$ at output $A_\sigma$.
The entry of $F_4(\beta)x$ there is zero. Indeed
$R_{4,2}$ fixes $x$, and on induction its compression
is the identity on the even modes and $-1/2$ on
the odd modes. On the other hand $V^{-1}x=Vx$
is supported on $E$ and on the four positions,
with entries $2V_{0,Y_j}$ on the latter.
The $A_\sigma$ row of $V$ vanishes on $E$, and
the products $2V_{A_\sigma,Y_j}V_{0,Y_j}$ alternate
between $1/8$ and $-1/8$. The parity therefore gives
\[
        0\equiv\frac18\sum_{j=0}^3(-1)^j\sigma^j(a^2)
                                                      \pmod2.
\]
This is impossible. In fact $z+\theta z$ reduces
to $\F_2$ since its absolute trace from $\F_4$
is zero. Expanding $a^2$ gives
$a^2+\theta(a^2)\equiv2\bmod8$,
whereas $\Tr_{F/\Q}(a^2)\equiv-4\bmod16$
by \eqref{eq:oct60regularnorm}.

\smallskip
\noindent\emph{The lists.}
Apply the test of Section~\ref{sec:oct60fiveorbit}
filling the five cost at $1,-1$, using the row lists
after Section~\ref{sec:oct60sixnorm}. There are twelve
tuples at index $32$ and six at index $38$.
The absolute entries on the support of $J$ are $2,1$
and, only at index $38$, $1/2$. The first gives
a singleton, and the second has the real part used
above. Every row with a half entry has orbit size eight.
For $1/2$ and odd Gaussian norm of $c_0(Y)$
use the separation at index $38$ of
Section~\ref{sec:oct60fifthcontact}. Thus a half entry
of even Gaussian norm is necessary. It remains in
the lists only for the stated two tuples.
The checks are in \rankfile{checks/oct60secondpair.cc}{\nolinkurl{checks/oct60secondpair.cc}}
and \rankfile{checks/oct60secondpair.py}{\nolinkurl{checks/oct60secondpair.py}}.
\end{proof}
\section{The third indicator at half defect}
\label{sec:octmultithree}

\begin{licor}[Indicators at half defect, {\cite[Corollary~6.9]{LI}}]
\label{li:halfrot}
In Theorem~\ref{li:half} let $q=p^j$, $j\ge1$, and let $\sigma$
fix the $p$-power roots in $\Q(\zeta_N)$ and act by $q^{-1}$
on the prime-to-$p$ part. Then
\[
 2\nu_q^A=(1+\overline G)[F(\sigma A)]
              +(1-\overline G)[F(\sigma A')].
\]
Here $\sigma$ acts by the Galois permutation of induction labels.
For $A=\one$ the left side is twice the ordinary indicator class.
\end{licor}

\begin{proposition}\label{prop:octmultithree}
In the multiquadratic field of conductor $120$ one has
$v_3(D)\ge1$.
\end{proposition}

\begin{proof}
The norm formula of Section~\ref{sec:oct} and invariance
of the ideal $(D)$ give $v_3(D)\ge1/2$, with values in
$\tfrac12\Z$ since the ramification index is two.
Suppose $v_3(D)=1/2$. In the binary notation of
Section~\ref{sec:octmultibase} inertia at three acts by
$\tau=1$. The automorphism $\sigma$ of
Corollary~\ref{li:halfrot} for the third indicator fixes
the roots of $3$-power order and acts by the inverse
of three on the complementary roots. On $K$ this is $7$.
Indeed it negates $\sqrt2$ and $\sqrt5$ by the quadratic
characters modulo eight and five. It also negates $\sqrt3$
since its exponent is $1$ modulo three and $3$ modulo four.

Take the real part of the indicator formula and apply
the dimension character. The Gauss sum at three is purely
imaginary and $[F A_g]$ has dimension $g(p)/p$. Thus
\[
             z=\tfrac12\big(\sigma(p)+\sigma\tau(p)\big).
\]
Put $(P_d,Y_d,Z_d)=\sqrt d\,
(\widehat p_d,\widehat y_d,\widehat z_d)$ and
$J=\{12,60,24,120\}$. The average kills the modes in
$J$, so $Z_d=0$ there. On the other modes it gives
\[
         Z_5=-P_5,\qquad Z_8=-P_8,\qquad Z_{40}=P_{40}.
\]

For every $d\ne5$ under consideration,
$|P_d|+|Y_d|/2\le1$ by the joint lists of
Section~\ref{sec:octmultibase}. Inverting $p+z$ gives
\[
  8(p_0+z_0)\ge2-\sum_{d\in J}\frac1{\sqrt d}
                             -\frac2{\sqrt{40}} .
\]
In particular $u=z_0-2^{-440}>.121$.
By Proposition~\ref{prop:octmultipositive} and
\eqref{eq:octpure}, convexity of $B(u)+10u$ on
$[.121,1/7]$ now gives $E_*+10z_0<2.43$.

For the opposite inequality use, in binary order,
\[
    (r_1,\ldots,r_7)=
       (2/3,5/6,5/6,5/6,5/6,3/2,3/2).
\]
Replace $y_g^2/p_g$ by its lower bound $2r_g y_g-r_g^2 p_g$
and add $(107/18)p_0+(14/3)y_0$, of absolute value
less than $10^{-10}$. Inverting as in
\eqref{eq:octdual}, the constant after multiplying
by eight is $242/9$. After substituting for $Z_d$,
the coefficients of $(P_d,Y_d)/\sqrt d$ are
\[
  \begin{array}{c|cc}
  d& P_d& Y_d\\\hline
  5,8&0&0\\
  d\in J&115/18&10/3\\
  40&124/9&16/3
  \end{array}
\]
by the binary sign sums. Consequently
\[
 E_*+10z_0\ge
 \frac18\left(\frac{242}9-\frac{20}3
         \sum_{d\in J}\frac1{\sqrt d}
         -\frac{124}{9\sqrt{40}}\right)-10^{-9}
 >2.49 ,
\]
a contradiction.
\end{proof}
\section{A period-two row and the projection at three}
\label{sec:oct60period}

\begin{proposition}\label{prop:oct60period}
Neither of the two tuples of Proposition~\ref{prop:oct60secondpair}
can occur. The total at conductor sixty is thus at most
$202$ tuples in $21$ orders.
\end{proposition}
\begin{proof}
Use the operators $X,Y,M,H$ of Section~\ref{sec:oct60miss}
on the type of conductor twelve. Put $e=e_{12}$,
$d=2s_{12}=\pm1/2$, $f=Xe-de$. We claim that the support
of $f$ misses induction at three.

\smallskip
\noindent\emph{The rows.}
Write $c_g=32C_{Z,A_g}$ at a label of this support.
By Section~\ref{sec:oct60shared} the claim holds for
$c_0$ of odd Gaussian norm. For even Gaussian norm,
we find that necessarily
\[
                  c_g=\mathrm i k\chi_{12}(g)
                  \qquad(k\in 2\Z).
\]
To check this use Section~\ref{sec:oct60fourphase} with
two requirements at phase one. First require an orbit
of size eight with positive cost at five and even Gaussian
norm, by Proposition~\ref{prop:oct60secondpair}. Next
require an orbit of even Gaussian norm with positive cost
at twelve violating the displayed formula. Include the
possibility of the same orbit serving twice, paying for it
just once. With the row lists after
Section~\ref{sec:oct60sixnorm}, the pair test fails for
both tuples.

Suppose such a pure row meets induction at three.
Its stabilizer under the odd diagonals has image
contained in $\langle\rho\rangle$. Indeed $\tau$
would act by a negative sign, impossible by
\eqref{eq:oct60gain-tau}. Likewise $\theta$ would act
positively. On dividing the global entry by its power
of $s=\sqrt3$, the residue would then be fixed by
the ninth power, hence square in $\F_{81}$, again
impossible by Section~\ref{sec:oct60gain}. These tests
apply equally to translates of the vacuum block.
Any remaining nonidentity element except $\rho$
squares to $\theta$.
Thus the orbit has size at least four. But
\[
         |f_Z|=|k|/(2\sqrt8),\qquad
         \|f\|^2=u_{12}-d^2=1/2
\]
by Section~\ref{sec:oct60gram}. Hence $|k|=2$,
the orbit has size four and exhausts the support,
and a lift of $\rho$ fixes $Z$ with negative sign.

\smallskip
\noindent\emph{The last involution.}
Set $W=C T_2^4 C^{-1}$ as in Section~\ref{sec:oct60top}.
On the space fixed by $D_2(5)$ the operator $W$
commutes with $P$. Indeed modulo eight the lower
and upper unipotents satisfy
\[
 L(4)U(j)=U(5j)D(1+4j)L(4)
\]
and multiplication by five permutes the terms of
the upper average. At conductor twelve we are in
this space. Thus $WXe=Xe$ by $WC=CT_2^4$.
Also $\langle e,We\rangle=1/2$.
Consequently
\[
                    \langle f,We\rangle=d/2 .
\]
Write $8W_{Z,A_{\sigma^j}}=a_j$. These entries are
rational, as the phases on $C^{-1}e_0$ have order
dividing eight. By Lemma~\ref{lem:localadjoint} they
are integral, using $R_{4,2}=W D_2(-1)$, its vacuum
entry $1/4$, and $v_2(C_{Z,0})=-4$.
Since $W$ fixes all $\tau$-even induction vectors, the
other four entries are $-a_j$. The negative sign at
$\rho$ therefore gives
\[
                   (a_0,a_1,a_2,a_3)=(u,v,u,v).
\]
Now $(We)_Z=(u+v)/(2\sqrt8)$. Both $f$ and $We$
transform on this orbit by $\chi_{12}$, so the scalar
product above gives $|u+v|=1$.

On the other hand take $b=x^5+x^7$, where
$x=2\cos(\pi/30)$. At index $38$ we have $4b\in A_2$.
Adding the two fourth congruences of
Section~\ref{sec:oct60gram} gives
$J(4b)+L(4b)\equiv C(Q^2(4b))\equiv0\bmod2$,
using the notation for the fourth rotation there.
Indeed $Q^2(4b)$ is divisible by $256$.
The input is $\tau$-odd and at the given position
$J(4b)=0$, $L(4b)=\mathrm i(Ww(4b))_Z$.
Thus
\[
          0\equiv u(b+\theta b)+v\sigma(b+\theta b)
                   \equiv (u+v)s\pmod2,
\]
where $b+\theta b\equiv s\bmod2$ follows by reduction
in the basis of Section~\ref{sec:oct60base}.
This contradiction proves the claim.

\smallskip
\noindent\emph{The tangent.}
We now have $\langle (X-d)M\rangle=0$.
Section~\ref{sec:oct60miss} gives
\[
               \sqrt{12}\,|\widehat p_{12}
                           +\widehat y_{12}/2|\le4/5 .
\]
In fact take $d=1/2$, changing simultaneously the
signs of $X,Y$ if needed. The four endpoint weights
for $(X,Y)=(1,0),(-1,0),(0,1),(0,-1)$ are respectively
$5/8,1/8,1/8,1/8$ by $u_{12}=3/4$ and $w_{12}=0$.
The cost of $(X-Y)MH-\tfrac45(X-d)M$ at these endpoints
is at most $3/5,7/5,3/5,7/5$, respectively, using
$-1/5\le H\le1$.

In \eqref{eq:octdual} subtract $c\chi_{12}$ from $A$
and $c\chi_{12}/2$ from $B$, subtracting
$4c/(5\sqrt{12})$ from the resulting lower bound.
Set $h=0$. With $A=B=0$ initially and
$(t,x,y,c)=(1,2.3,1.15,.11)$ this gives
$z_0>l+2^{-440}$ for $l=.134$.
Next take $A_i=-r_i^2$, $B_i=2r_i$ initially, with
\[
        100r=(74,102,95,127,146,82,95),\qquad
              (t,x,y,c)=(3.6,12.5,9,1.2).
\]
The lower bound for $E_*+t z_0$ exceeds $B(z)+tz$
by more than $1/50$ at both $z=l,1/7$.
Convexity gives the contradiction to \eqref{eq:octpure}.
The checks are in \rankfile{checks/oct60period.cc}{\nolinkurl{checks/oct60period.cc}}
and \rankfile{checks/oct60period.py}{\nolinkurl{checks/oct60period.py}}.
\end{proof}
\section{Four nonzero coefficients at thirteen halves}
\label{sec:octmultinonzero}

\begin{proposition}\label{prop:octmultinonzero}
In the multiquadratic field of conductor $120$, if
$v_2(D)=13/2$, then
\[
      \widehat p_8\widehat p_{12}\widehat p_{40}
                    \widehat p_{120}\ne0 .
\]
In particular all four corresponding masses $a_d$ are
positive. None of these modes alone can carry mass one
at order sixteen.
\end{proposition}

\begin{proof}
We apply the unit calculation of
Section~\ref{sec:octmultiunittrace} to the vacuum itself.
Use $q=32$, $j=2$, $\beta=128p$ and $T=\Tr/4$.
Write
\[
  B=\rho^2 u\,u_4^{2b}\prod_{i=1}^7 E_i^{a'_i},
       \qquad \beta=\frac{32B}{T(B)},
       \qquad U_g=\frac{g(B)}{B}.
\]
Here $u$ is a binary product, $b=0,1$, and
$a'_2,a'_4,a'_6$ have the same parity. In particular
$T(B)\equiv32\bmod64$ since $\beta/B$ is a unit at two.

\smallskip
\noindent\emph{An odd trace condition.}
For $\ell=3,5$, let $m_\ell$ be the bit of the radical
at $\ell$ in $u$. Then $v_\ell(B)=m_\ell/2$ and
\[
             v_\ell(T(B))=v_\ell(D)+m_\ell/2 .
\]
By Proposition~\ref{prop:octmultithree} and the norm
formula at five, both primes divide $T(B)$, and
$9\mid T(B)$ if $m_3=1$. At either prime use also
\begin{equation}\label{eq:octmultinonzero}
 \ell^a\mid T(B)\quad\Longrightarrow\quad
          \ell^a\mid T(B U_g U_h)\qquad(g,h\in G).
\end{equation}
Indeed $U_g,U_h$ are dimensions of induction labels,
so $\Tr(p U_g U_h)$ is an integer. Writing
$B=(\sqrt\ell)^{m_\ell}w$, compute $B U_g U_h$
up to sign as $g(B)h(w)/w$, which requires only
inversion of a unit.

Suppose the coefficient at $d$ vanishes. In the $5404$
orders after the initial tests of
Section~\ref{sec:octmultihigh}, add $J_d(\beta)=0$
to the same linear system modulo $2^{16}$.
Keep the projective residues of $\beta/\rho^2$ at
sixteen that occur. In each case the binary product
is determined. Use translation representatives as
in Section~\ref{sec:octmultiunittrace}. The vanishing
of a coefficient is preserved by translation, as
are all the subsequent trace and residue conditions.
Lift the exponents at the same primes and with the
same periods as in that section, testing the radical
coefficient of $B$ as in Section~\ref{sec:octmultifour}.
At $64$ test both the coefficient and $T(B)$.

Next apply \eqref{eq:octmultinonzero} and the
divisibilities just proved, first modulo $27$, then
modulo $25$, using all powers of the prime up to the
indicated modulus. We justify using the same exponent
representatives. For $M=27,25$, respectively, raising
each $E_i$ to its final period gives, by direct powering,
\[
     c+\frac M\ell\sqrt\ell\,z \pmod M
           \qquad (c\in\Z_\ell^\times,\quad
                 z\in\mathcal O_K\otimes\Z_\ell).
\]
These units are closed under multiplication, inversion
and conjugation. Multiplying any integral element by
such a unit scales its trace by $c$ modulo $M$, since
$\Tr(\sqrt\ell\,\mathcal O_K)\subset\ell\Z$.
Thus the trace tests are independent of the lifts.
Finally at $\ell=13,19$ use Lemma~\ref{lem:octmultianti}
if $\ell\mid T(B)$, requiring some $g(B)+B\equiv0$
modulo $\ell$. Here $B$ is a unit at $\ell$ and the
periods are already projective periods at these primes.

The last three columns give the numbers of exponent
lists after the tests at $64$, at $27$ and at all
the remaining primes, respectively.
\[
\begin{array}{c|r|r|r|r|r|r}
 d&\text{residues}&\text{orbits}&\text{lifts}&64&27&\text{end}\\\hline
 12 &3072&400&26900&13458&4&0\\
 8 &3840&496&201794&20168&0&0\\
 40 &2304&308&6&0&0&0\\
 120 &2816&360&80832&6&6&0
\end{array}
\]
The verifier is \rankfile{checks/octmultinonzero.cc}{\nolinkurl{checks/octmultinonzero.cc}}
with \rankfile{checks/octmultinonzero.py}{\nolinkurl{checks/octmultinonzero.py}}.
The assertions on the masses follow from the joint
lists of Section~\ref{sec:octmultibase} and the level
description of Section~\ref{sec:octmultihigh}.
\end{proof}
\section{Four induction labels in a block at three}
\label{sec:octmultithreeone}

\begin{proposition}\label{prop:octmultithreeone}
If $K=\Q(\sqrt2,\sqrt3,\sqrt5)$, then $v_3(D)\ge3/2$.
\end{proposition}

By Proposition~\ref{prop:octmultithree} it remains
to exclude $v_3(D)=1$. In this section assume that
equality. Write $C=S_3$, and let $P$ project onto the
labels of local twist one at three. We use the binary
indices of Section~\ref{sec:octmultibase} for elements
of $G$ and use conductors for the nonconstant
induction vectors $W_d$ of signs.

\subsection{The four entries on induction}

The order $A_3$ has index nine in the maximal order
$\mathcal O$ at three, by $N_K(D)=\Delta h^2$ and
$v_3(\Delta)=4$. Its conductor is $\sqrt3\,\mathcal O$.
Indeed $A_3$ has trace dual $pA_3$, so that
$x\mathcal O\subset A_3$ if and only if
$pxA_3$ lies in the inverse different
$(1/\sqrt3)\mathcal O$.
Thus $A_3/\sqrt3\,\mathcal O$ has dimension two over
$\F_3$ inside $\F_9\times\F_9$. It is either a copy of
$\F_9$ or $\F_3\times\F_3$. In each case the eight
embeddings give two sets of four equal reductions.
The values of the center characters on induction
are conjugates of the forgotten dimensions, so
each set of four belongs to one geometric block.
Each set is a union of inertia pairs.

Put $u=3C e_0$. Its entries are Eisenstein integers
by Lemma~\ref{lem:localcolumns}, with
\[
                 \sum_Y |u_Y|^2=9,\qquad \sum_Y u_Y^2=0 .
\]
The second equality uses $C^2 e_0=e_1$ and symmetry.
On an inertia pair the entries are conjugate. All
induction entries in the vacuum block are nonzero
by Lemma~\ref{lem:localentry}. The induction submatrix
is a convolution matrix since the diagonals act by
translation on induction, with the same translation
for the inverse.

The two sets of four cannot belong to one block.
Otherwise all eight induction entries are units,
with one further unit off induction. This last unit
is real, since the signed permutation $C^2$ sends $u$
to its conjugate and must preserve that position.
A real pair contributes two to the sum of squares,
a nonreal pair contributes $-1$. Thus precisely three
pairs are nonreal. On the four characters odd on
inertia, the eigenvalues of the induction compression
of $C$ are $\mathrm i/\sqrt3$ times the four sign sums
of three numbers $\pm1$, by taking differences on
the pairs. The sum of squares of the sign sums is
twelve by orthogonality. But each has absolute value
at most $\sqrt3$ by unitarity, hence at most one,
a contradiction.

Write $H=\{0,1,h,h+1\}$ for the induction indices
in the vacuum block, where $h=2,4$ or $6$. The four
entries of $u$ there are units, since a pair of norm
at least four is already too costly and an Eisenstein
norm cannot be two. A pair of norm three is also
impossible: the vacuum entry is a unit at three by
Lemma~\ref{lem:localentry}, as is every entry on
induction in the block, since the dimensions of the
induction labels are units. As $C$ fixes the induction
sum, the entries are
\[
       x,\bar x,y,\bar y,\qquad
       \{x,y\}=\{1,-\omega\}
\]
for some primitive cube root $\omega$. Their squares
sum to one.

We have $T_3^3=1$. Otherwise some entry of $u$ has
twist of order at least nine, since the complementary
Weyl factors commute with $T_3$ and $S e_0$ has no
zero entry. The local diagonal at four preserves $u$
as a signed permutation and raises twists to the
sixteenth power. The orbit uses at least three of
the remaining five units of squared norm. It must
have three labels with distinct twists and unit
entries, since the diagonal has order a power of
three. The diagonal at $-1$ preserves each of these
twists, and a second orbit of three labels would give
too large a norm. Thus all three entries are real. Their squares and
the four induction squares now sum to four, which
cannot be cancelled by the remaining squared norm two.

\subsection{Two half weights}

Put $L=PCP$ on the range of $P$. From
$3P=1+T_3+T_3^{-1}$ and the modular relations,
\[
             3L^2=C^2+L+L^* .
\]
On the odd type of $C^2$, $L^*=-L$, and on the even
type $L^*=L$ with eigenvalues $1,-1/3$. The nonreal inertia pair gives compression
of absolute value $1/\sqrt3$ on each odd mode, by
the entries $x,y$. Thus $L$ preserves these four lines.
On the even modes the character trivial on $H$ gives
eigenvalue one, as does the constant mode. On the two
remaining modes the expectation is
\[
             q'=(2\Re x-2\Re y)/3=\pm1/3 .
\]
For $q'=-1/3$ only the eigenvalue $-1/3$ occurs there.
For $q'=1/3$ the weights at $1,-1/3$ are $1/2,1/2$.

Use $(P_d,Y_d,Z_d)$ of Section~\ref{sec:octmultithree}.
For $3\mid d$ we again have $Z_d=0$ and
$|P_d|+|Y_d|/2\le1$. For $3\nmid d$ resolve first by
the eigenvalues $j'=1,-1/3$ of $L$, which commute
with all complementary local operators. In
\eqref{eq:mbrays} one now has $k'=1$ since $T_3^3=1$.
The bound on $|P_d+Y_d/2|$ is therefore the average
of $|j'|$. This uses also the list at five, where
$|X+Y/2|\le1$ at every endpoint.
Writing $b_d$ temporarily for these three bounds, we need
\[
 \frac32-10^{-9}<
 \sum_{3\mid d}\frac1{\sqrt d}+
 \frac{b_8}{\sqrt8}+\frac{b_{40}}{\sqrt{40}}+
 \frac{b_5}{\sqrt5}
\]
by inversion of $p+y/2$ at zero. The sum on the
right is less than $1.49$ for
\[
 (b_8,b_{40},b_5)=(1,2/3,2/3),\ (2/3,1,2/3),\
                                      (1/3,1/3,1).
\]
This excludes $h=4,6$, and then $q'=-1/3$.
Thus $h=2$, $q'=1/3$, and the two half weights
apply at eight and forty.

\subsection{The two additional labels}

At each of these last two modes the squared norm
of $L$ on the unit vector is $5/9$, with $1/9$
on induction. Thus $L e_0$ has squared norm $1/9$
off induction, by translation and summing over the
eight columns. There is just one such label $Z$,
with entry $\epsilon/3$ for $\epsilon=\pm1$.
The entry is real since the odd modes stay on
induction. The other block gives a label $Z'$ and
sign $\epsilon'$ at index four. Translation and
the vanishing sum on each block off induction give
\[
 LW_d=(W_d+4B_d)/3,\quad
  B_8=\epsilon e_Z+\epsilon'e_{Z'},\qquad
  B_{40}=\epsilon e_Z-\epsilon'e_{Z'} .
\]
Here and below this formula for $L W_d$ is for
$d=8,40$. The two spectral projections of $W_d$
are $W_d/2+B_d$ and $W_d/2-B_d$.
In particular $s=\epsilon p_Z$ belongs to
$\sqrt2\,\Q(\sqrt5)$ and $\tau(s)=\epsilon'p_{Z'}$
for $\tau=4$. Indeed the signed diagonal at binary
index one fixes $B_8,B_{40}$, that at two negates
them, and that at four fixes the first and negates
the second. Use Galois covariance on the vacuum column.

The two labels must lie in the vacuum block at two.
Otherwise both lie outside it by translation.
Every local operator at two then has zero matrix
element from $W_8$ to $B_8$. Thus in the two equal
parts of $W_8$ above the conditional means of the
dyadic amplitude $X+Y/2$ in \eqref{eq:mbrays} agree.
Indeed the dyadic operators giving $X,Y$ commute
with the projections, and the difference of the
two expectations is given by the cross terms
between $W_8$ and $B_8$. Write $\sigma=X+Y/2$.
Before the odd factors $|\sigma|\le1$. The remaining
odd multiplier at eight lies in $[-1/5,1]$, so the
absolute value of the resulting average with the
factor $j'$ is at most
\[
      \frac35\frac{1+1/3}2+
      \frac25\frac{1-1/3}2=\frac8{15}.
\]
Here we used the center $2/5$ and radius $3/5$ of
the interval and the equality of means for its
center. But $(8/15,2/3,1)$ also gives less than
$1.49$ in the preceding bound.

By the same two spectral projections,
\begin{equation}\label{eq:octmultithreeone}
 A=s+\tau(s)=\frac{\widehat p_8-\widehat z_8}4,\qquad
 B=s-\tau(s)=\frac{\widehat p_{40}+\widehat z_{40}}4 .
\end{equation}
Indeed the vacuum entry of $S$ on the first projection
is $\widehat p_d/2+(S B_d)_0$, and on the second it is
$\widehat p_d/2-(S B_d)_0$. Passing to the real third
rotation multiplies these by $\eta_d(3)$ and
$-3\eta_d(3)$ respectively, where $\eta_d$ denotes
the character of conductor $d$.

The bounds verified below are
\begin{equation}\label{eq:octmultithreeangle}
          -.04<B<-.0303,\qquad |A|<-2B/\sqrt5 .
\end{equation}
The ratio $\tau(s)/s$ is a unit of norm one in
$\Q(\sqrt5)$, and has residue one at two by the
block just proved, since it is the character value
on $A_4$. Thus it is $\pm\phi^{6n}$. If $A\ne0$,
this gives
\[
     |A/B|\ge(\phi^6-1)/(\phi^6+1)=2/\sqrt5 ,
\]
a contradiction. Hence $s$ is a rational multiple of
$\sqrt{10}$. Write $p_Z=\sqrt{10}/m$ with $m>0$.
The formal codegree $m^2/10$ is an algebraic integer,
so $m$ is an integer divisible by ten. By
Lemma~\ref{lem:localentry}, $v_3(p_Z)=-1$ since
$C_{Z,0}=\epsilon/3$. Hence $3\parallel m$.
But $|B|=2\sqrt{10}/m$ gives $150<m<210$.
The only multiple of thirty in this interval is
divisible by nine.

\subsection{Verification of the bounds}

Here are details for \eqref{eq:octmultithreeangle}.
Use the diamond with vertices $(\pm1,0,0),(0,\pm2,0)$
at $3\mid d$. At five use
$(X,Y,-X)$ and their negatives with
$(X,Y)=(1,-1),(-1/2,-1),(0,1)$.
At $8,40$ take half weight each on the two lists
\[
 (j' X,j'Y,\eta_d(3)X),\qquad
 (X,Y)=(\pm1,0),(0,\pm2),\qquad j'=1,-1/3 .
\]
These lists follow from \eqref{eq:mbrays} by allowing
both signs of the other odd multiplier and taking
convex hulls.

For each row put a lower bound on
\[
 F+8x p_0+8y y_0+8t z_0+
              8w\sum_{g\ne0}(2r_g y_g-r_g^2p_g)
\]
by Fourier inversion and taking minima on the lists.
The first row with $F=0$ yields $u=z_0-2^{-440}>.12068$.
For all other rows subtract the larger endpoint
value of $8(tu+wB(u))$ using \eqref{eq:octpure},
where $B(u)$ denotes the energy bound there.
Use $F_\pm=\pm A-2B/\sqrt5$.
Put $a=.12068$, $b=.1224$, $c=.128$, $d=.13$, $e=1/7$.
Divide all parameters in a row by $N$.
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|c|r|rrrr|l}
 F &[u]&N&x&y&t&w&(r_1,\ldots,r_7)\\\hline
 0&-&4&6&3&4&0&0\\
 B&[a,e]&8&2&1&0&0&0\\
 F_-&[a,b]&100&48&24&45&0&0\\
 F_-&[b,c]&500&254&127&165&13&94,567,526,513,449,691,726\\
 F_-&[c,e]&100&100&53&23&6&31,105,100,104,99,132,137\\
 F_+&[a,e]&200&78&55&77&9&150,143,143,252,252,218,218\\
 -B&[a,d]&250&82&43&89&7&62,271,253,269,250,325,341\\
 -B&[d,e]&100&70&40&28&5&45,90,90,116,116,120,120
\end{array}
\]
In order, the lower bounds exceed $.12068$ after
division by eight in the first row, then $-.04$,
zero for the next four and $.0303$ for the last
two. The margin in each case exceeds $10^{-6}$,
sufficient for the vacuum terms and the error in
\eqref{eq:octpure}. The eight checks with square
roots enclosed to $10^{-18}$ are in
\rankfile{checks/octmultithreeone.py}{\nolinkurl{checks/octmultithreeone.py}}. This proves
Proposition~\ref{prop:octmultithreeone}.%

\section{Two further profiles with four entries on each support}
\label{sec:oct60twoangles}

\begin{proposition}\label{prop:oct60twoangles}
At conductor sixty at most $190$ tuples in $19$ orders can occur.
\end{proposition}
\begin{proof}
Keep the even data and notation of
Section~\ref{sec:oct60pairedcost}, and take
$4(u,v,w)=(3,2,3)$ or $(4,2,2)$.
There are four and eight remaining tuples respectively.
For both profiles the joint list at five and fifteen
of that section gives the four-entry condition of
Section~\ref{sec:oct60fiveorbit} on each of $J,H_-$.
Moreover $c_0$ has odd Gaussian norm on $H_-$.
These checks use \rankfile{checks/oct60twoangles.cc}{\nolinkurl{checks/oct60twoangles.cc}}.

Thus $\theta$ fixes the global entries on $J$ as in
Section~\ref{sec:oct60fiveorbit}, so
$\sqrt5\,|\widehat p_5|\le 20/57$ by
Lemma~\ref{lem:oct60angle}. We also have
\[
   |h|=\sqrt5\,|\widehat p_5+\widehat y_5|
       \le .914\sqrt u .
\]
Indeed, for a single orbit on $H_-$ use
$h^2\le\max(5u/6,w/6)$ as before. For two orbits
of type twelve use $|a_Y|\le .914|b_Y|$
except when $|a_Y|\le1/3$. This includes the
exceptional unit exponent of absolute value one
since $k=0$ by the odd Gaussian norm.
For two orbits of type sixty the corresponding
bound is $|a_Y|\le\sqrt{2/9}\,|c'_Y|$
with the same exception. The absolute values are
constant on each pair. Without an exception use
Cauchy--Schwarz and $w\le u$. With one exception
the bound is at most
$(1/3+.914\sqrt{2u})/2<.914\sqrt u$,
and with two it is at most $1/3$.

Use $H=.792,.914$ respectively as upper bounds for
$|h|$. In \eqref{eq:octdual} take the third multiplier
zero. Start with $A_i=-r_i^2,B_i=2r_i$. Subtract
$(d+e)\chi_5$ from the first list including $x$ at
zero and $e\chi_5$ from the second including $y$ at
zero. Here $d,e\ge0$. Subtract
$(20d/57+eH)/\sqrt5$ from the resulting lower bound.
This is valid by the two estimates just obtained and
the allowance for the vacuum terms in \eqref{eq:octdual}.

The following rows give $10^4(x,y,d,e,t)$ before
subtraction and $10^4r$. First use $r=0$ for
$z_0>l+2^{-440}$ with $l=.1316,.1248$ respectively.
The remaining rows give the tangent tests for
\eqref{eq:octpure} on $[l,1/7]$, splitting the second
interval at $.129$. Both endpoint margins exceed
$10^{-4}$. The arithmetic is checked by
\rankfile{checks/oct60twoangles.py}{\nolinkurl{checks/oct60twoangles.py}}.
\begingroup\scriptsize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c|rrrrr|rrrrrrr}
4u&x&y&d&e&t&\multicolumn{7}{c}{r}\\\hline
3&20278&3442&855&430&10000&\multicolumn{7}{c}{0}\\
 &94667&33209&6450&1032&49046&11710&12437&11444&11210&6316&9412&8419\\\hline
4&15000&3104&237&388&10000&\multicolumn{7}{c}{0}\\
 &208570&58460&12050&2760&119620&10930&17010&9590&11760&4830&12130&6970\\
 &114750&38520&10240&340&58490&10790&16140&9870&11650&4970&12560&6730
\end{array}
\]
\endgroup
\end{proof}
\section{A block at five and a norm modulo seven}
\label{sec:octmultiallcoeff}

\begin{proposition}\label{prop:octmultiallcoeff}
If $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=13/2$,
then every Fourier coefficient of $p$ is nonzero.
Equivalently the eight conjugates of $p$ form a
normal basis of $K$. In particular $a_d>0$ at
every even conductor in the list.
\end{proposition}

The last unit calculation leads to a small element of
$\Q(\sqrt2,\sqrt3)$ with nonsquare norm modulo seven.
We explain first why a square is required.

\begin{lemma}\label{lem:octmultifivecolumn}
In the multiquadratic field, if $v_5(D)=1/2$ then
two distinct central simples $Y$ satisfy
\[
        [FY]=[FA_4]-[\one],\qquad p_Y=\tau(p)-p,\quad \tau=4.
\]
\end{lemma}
\begin{proof}
The nontrivial element of inertia at five on $K$ changes
the sign of $\sqrt5$. Thus the two induction labels of
Theorem~\ref{li:half} in the vacuum block are the
unit and $A_4$. Apply the restriction formula there and
divide dimensions by $D$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:octmultiallcoeff}]
Continue the proof of Proposition~\ref{prop:octmultinonzero}
at $d=5,60,24$. We now have $9\mid T(B)$ in every
case by Proposition~\ref{prop:octmultithreeone}.
With this additional condition, repeating the same
steps through $25$ gives
\[
\begin{array}{r|r|r|r|r|r|r}
 d&\text{residues}&\text{orbits}&\text{lifts}&64&27&25\\\hline
 5  &1920&304&120972&60488&0&0\\
 60 &2560&328&67218&33608&0&0\\
 24 &5376&680&242078&60492&2&2
\end{array}
\]
Use the same verifier \rankfile{checks/octmultinonzero.cc}{\nolinkurl{checks/octmultinonzero.cc}}.
For the two remaining exponent lists, up to translation,
$b=0$, the binary mask for $u$ is $31$, with the
radicals at three and five first. The lists are
\[
\begin{gathered}
 (0,3,0,80635,0,1,80639),\\
 (40320,3,0,80635,0,40321,40319).
\end{gathered}
\]
For the comparison below shorten both to
$(0,3,0,-5,0,1,-1)$. The resulting element is
\[
\begin{split}
 B_0={}&720-390\sqrt3+30\sqrt2-6\sqrt5\\
       &\hspace{12mm}-8\sqrt{15}+210\sqrt{10}-129\sqrt{30}.
\end{split}
\]
The omitted powers are scalar units modulo $64$ and
modulo seven, and scalar units plus multiples of
$5\sqrt5$ at five. This follows by powering as for
the final periods in Section~\ref{sec:octmultinonzero}.
Hence $v_5(T(B))=1$ since $T(B_0)=1440$.
The radical at five in $u$ gives $v_5(D)=1/2$.

Put $F=\Q(\sqrt2,\sqrt3)$ and
\[
       z=\frac{B-\tau B}{2\sqrt{30}}\in F,\qquad
       z_0'=\frac{B_0-\tau B_0}{2\sqrt{30}}
                =-129+70\sqrt3-4\sqrt2-\sqrt6 .
\]
By Lemma~\ref{lem:octmultifivecolumn} the fractional
ideal of $z$ is Galois invariant. Indeed $B$ is a
rational multiple of $p$ and the ideal of every
$p_Y$ is invariant by Section~\ref{sec:octmultiseven}.
This assertion also holds after translating $B$.
The norm of $z_0'$ in $F$ is $-347519$, so $z_0'$
is a unit at two. The congruence modulo $64$ gives
the same for $z$.

Only two and three ramify in $F$. Hence $z$ is a
rational multiple of a unit times either $1$ or
$\sqrt3$, by comparing ideals prime by prime.
Every unit of $F$ has norm $+1$, since its norm to
$\Q(\sqrt3)$ is a unit and the negative norm equation
there is impossible modulo three. Thus $N_F(z)$ is a
rational square. But modulo seven it agrees up to a
fourth power of a unit with $-347519\equiv3$, a
nonsquare. This proves nonvanishing. The short product
and norm are checked in \rankfile{checks/octmultiallcoeff.py}{\nolinkurl{checks/octmultiallcoeff.py}}.

Finally, character inversion diagonalizes the matrix
$(g h(p))_{g,h\in G}$ with these Fourier coefficients
as eigenvalues. This proves the normal basis assertion.
\end{proof}
\section{A support dichotomy at three}
\label{sec:oct60dichotomy}

\begin{proposition}\label{prop:oct60dichotomy}
At conductor sixty at most $188$ tuples in $19$ orders can occur.
\end{proposition}
\begin{proof}
Continue with the same even parameters as in
Section~\ref{sec:oct60twoangles}. Take $(u,v,w)=(1/2,1,1/2)$.
The remaining two tuples have order index $38$ and $w_{12}=0$.
Use the notation $e=e_{12}$, $X,Y,M,H,W$ of
Section~\ref{sec:oct60miss}, so that
$Y=-\mathrm i[V]$, $M=\mathrm i\sqrt3[S_3]$
and $WY=-Y$. We prove
\begin{equation}\label{eq:oct60dichotomy}
                 \langle YM\rangle=0 .
\end{equation}

\smallskip
\noindent\emph{The support.}
The vector $W e$ misses induction at three by
Lemma~\ref{lem:oct60contact}, and also at five. Indeed in
the four-position case use the odd norm of $c_0$ there
and the separation at order index $38$ in
Section~\ref{sec:oct60shared}. For a singleton $\theta$
fixes the global entry and the separation at five
is as in Lemma~\ref{lem:oct60angle}.

Suppose $Y e$ and $M e$ have a common position $Z$.
This is off induction since $w_{12}=0$. It meets induction
at three, so $c_0=32C_{Z,0}$ has even Gaussian norm
by Section~\ref{sec:oct60shared}. Indeed this is a
phase-one position in the principal block at two.
Moreover all $c_g=32C_{Z,A_g}$ have even real part by
the row lists. Hence $v_2(c_0)\ge1$.

The row of $V$ on induction here involves only the two
real $\tau$-odd modes. The even modes are fixed by
$V$, and on the mode of conductor twenty the
phase-one mass for $V$ vanishes. Thus
\[
 16V_{Z,A_{\sigma^j\tau^k}}
       =\mathrm i(-1)^k a_{j\bmod2},\qquad a_0,a_1\in2\Z .
\]
Indeed on the two real modes the phase-one part comes
from $W=-1$ by Section~\ref{sec:oct60gram}. The entries
are purely imaginary by $V^2=W$ and symmetry, and dyadic
Galois action at $b$ changes them by $\chi_4(b)$, as
in Section~\ref{sec:oct60shared}. They are integral away
from two. Apply the strict bound of
Lemma~\ref{lem:localadjoint} since $v_2(V_{00})> -5$.

Use $4b\in A_2$ with $b=x^5+x^7$ as in
Section~\ref{sec:oct60period}. The second parity gives
\[
             (Vw(4b))_Z\equiv (Cw(Q(4b)))_Z\equiv0\pmod2.
\]
Indeed $Q(4b)$ is $\tau$-even and divisible by sixteen,
so pairing conjugate entries gives the last congruence
by the even real parts. The left entry is
\[
        \frac{\mathrm i}2
        \big(a_0(b+\theta b)+a_1\sigma(b+\theta b)\big).
\]
As $b+\theta b\equiv s=\sqrt3$ modulo two, we obtain
$4\mid a_0+a_1$. Consequently
\[
           |(Y e)_Z|=\frac{|a_0+a_1|}{4\sqrt8}\ge 1/\sqrt8 .
\]
As in Section~\ref{sec:oct60period}, on the support of
this character a position meeting induction at three has
orbit size at least four under the odd diagonals.
Both $Y e$ and $M e$ transform by the same character.
Since $\|Ye\|^2=1/2$, that orbit exhausts the support of
$Y e$, so its whole support meets induction at three.
Now $MW e$ has no entries there, giving
$\langle YM\rangle=-\langle Ye,MW e\rangle=0$.
If there is no common position the assertion is immediate.

\smallskip
\noindent\emph{The cost.}
Factor $H=Z_5 H'$ with $Z_5=[S_5]$ on this type,
so $Z_5$ and $H'$ have spectra in $[-1/5,1]$
and $[-1/7,1]$ respectively.
Write $P_\pm=(1\pm W)/2$. The separation at five gives
\[
 r=\langle P_+(1-Z_5)\rangle=\langle P_-(1-Z_5)\rangle ,
\]
since $\langle W\rangle=\langle W Z_5\rangle=0$.
For $z\in[-1/5,1]$ and $t\in[-1/7,1]$ we have
\[
 |zt|\le1-\tfrac23(1-z),\qquad
 |zt-3/7|\le4/7+(1-z)/21 .
\]
Use these on $P_+,P_-$ respectively, both of mass $1/2$.
By \eqref{eq:oct60dichotomy} we may subtract $3/7$ from
$H$ in $\langle YMH\rangle$. Thus
\[
 \sqrt{12}\,|\widehat p_{12}|\le1/2-2r/3,\qquad
 \sqrt{12}\,|\widehat y_{12}|\le4/7+2r/21.
\]
In particular
$\sqrt{12}(|\widehat p_{12}|+7|\widehat y_{12}|)\le9/2$.

For \eqref{eq:octdual} use the tangent convention of
Section~\ref{sec:oct60twoangles}. Now subtract $d\chi_{12}$
and $7d\chi_{12}$ from the two lists including $x,y$,
and $9d/(2\sqrt{12})$ from the lower bound. For
$z_0>l+2^{-440}$ take $l=.1244$,
$(x,y,d)=(3.7321,2.7321,.0488)$, $t=1$ and zero tangent.
Next take
\[
 (x,y,d,t)=(19.165,18.896,.297,7.401),\qquad
 1000r_i=(463,1519,1070,596,1548,1001,1163)_i .
\]
The margin at each endpoint $l,1/7$ exceeds $1/200$.
The checks use \rankfile{checks/oct60dichotomy.cc}{\nolinkurl{checks/oct60dichotomy.cc}}
and \rankfile{checks/oct60dichotomy.py}{\nolinkurl{checks/oct60dichotomy.py}}.
\end{proof}
\section{A vector of squared norm eight at conductor twelve}
\label{sec:oct60ynorm}

\begin{proposition}\label{prop:oct60ynorm}
At conductor sixty at most $172$ tuples in $11$ orders can occur.
\end{proposition}
\begin{proof}
Retain the even data of Section~\ref{sec:oct60pairedcost}.
Take $u=v=w=3/4$ there, and restrict the order index to
\[
                   34,37,40,41,44,46,58,64.
\]
This gives sixteen tuples, all with
$w_{12}=w_{20}=w_{60}=0$. We show that the support of
$Y e_{12}$ misses induction at three, using the notation
of Section~\ref{sec:oct60dichotomy}.

\smallskip
\noindent\emph{Integral coordinates.}
At a position $Z$ of this support write
\[
 c_j=32 C_{Z,A_{\sigma^j}}=x_j+\mathrm i y_j,\qquad
 16 V_{Z,A_{\sigma^j\tau^k}}
                  =\mathrm i(-1)^k r_j .
\]
The position is off induction, in the principal block
at two, and on $T_2=1$. As in
Section~\ref{sec:oct60dichotomy}, the second rotation
here involves only the odd modes, so $r_j\in\Z$ and
$v_2(r_j)>v_2(c_0)-1$. The other four $C$-entries,
scaled by $32$, are $\overline c_j$.

We check that $n_Z=\sum_j r_j/4$ is integral. For
each translate $a$ of an order basis element take
$b=\sigma\tau(a^2)$ and put
\[
 R=2\sum_j r_j\sigma^j(a-\tau a),\quad
 L=\sum_j x_j\sigma^j(b+\tau b),\quad
 N=\sum_j y_j\sigma^j(b-\tau b).
\]
Then $L\equiv0\bmod32$ and $R\equiv N+sL\bmod64$.
Indeed the second parity gives
$\mathrm i R\equiv L+\mathrm i N\bmod64$,
and the translate by $\tau$ changes the signs of
$R,N$ while leaving $L$ unchanged. Addition gives
$2L\equiv0\bmod64$. Use
$-\mathrm i\equiv s=\sqrt3\bmod2$ for the second assertion.
The translations are allowed since the odd diagonals
permute the positions with signs and commute with
$C,V$. For each representative in the phase-one lists,
test $0\le r_j<8$ in these congruences, which suffice
since $2(a-\tau a)$ is divisible by eight. Every
solution has $\sum_jr_j$ divisible by four.

\smallskip
\noindent\emph{Testing the orbit.}
For any four-tuple $r$ write
\[
 p(r)=(r_0+r_1+r_2+r_3,\ r_0-r_1+r_2-r_3,\
                   r_0-r_2,\ r_1-r_3).
\]
The vectors $2\sqrt8\,Y e_d$ for $d=12,60,20$
have squared norm eight by Section~\ref{sec:oct60gram},
and absolute entries here
\[
          |n_Z|,\quad |p_1(r)|/4,\quad
                        |p_2(r)+\mathrm i p_3(r)|/4 .
\]
Suppose that $Z$ meets induction at three. Its orbit
under the odd diagonals of Section~\ref{sec:oct60twosupport}
has length $m=4$ or $8$ by Section~\ref{sec:oct60period}.
Thus $|n_Z|=1$ and
\[
             m p_1(r)^2,\quad m(p_2(r)^2+p_3(r)^2)
                                   \ \le 128 .
\]
In particular $\sum r_j^2\le32$. For $m=4$ the negative
action of $\rho$ gives
$c_{j+2}=-\overline c_j$ and $r_{j+2}=r_j$.
When any norm is exhausted on the orbit, the corresponding
$C e_d$ and $S e_d$ vanish there. Indeed $W$ fixes
both and negates $Y e_d$. On a transitive orbit the
vectors of a given character for a signed permutation
action are proportional. For the conjugate pair at
twenty compare $Se_{20}$ with $Y\overline e_{20}$,
since $S$ inverts the odd diagonals. The latter vector
has the same norm on the orbit as $Ye_{20}$ by the
real entries of $Y$ there. Thus the corresponding part
of $p(y)$ vanishes, and for $m=8$ also
$\Tr(s\alpha_Z)=0$ with $\alpha_Z=32S_{Z,0}$.

For each phase-one row use $|r_j|\le5$, the valuation,
parity and norm tests just given, and the vanishing
parts of $p(y)$. For a row orbit of length $a$ require
that $m/a$ copies fit in the five costs. Only $c_0$ of
odd Gaussian norm survive. Repeat the unit calculation
of Section~\ref{sec:oct60shared}. In each of the eight
orders the codes are
\[
                     120,128,129,262,263,510 .
\]
All except $510$ are excluded at three as in
Section~\ref{sec:oct60twosupport}. In particular $129$
has square unit part since $u_1\in\Q(\sqrt5)$
reduces into $\F_9$. Code $510$ has sign $\chi_5$,
excluding $m=4$ by the sign at $\rho$.
Its projective entries $\alpha_Z$ modulo sixteen all
have $\Tr(s\alpha_Z)\not\equiv0\bmod32$.
This excludes $m=8$ and proves the assertion.

\smallskip
\noindent\emph{The two estimates.}
As $\langle YM\rangle=0$ at twelve, replace $H$ by
$H-2/5$ in $\langle YMH\rangle$. Its new norm is
at most $3/5$. The mass at $W=-1$ is $1/4$, giving
$\sqrt{12}\,|\widehat y_{12}|\le3/10$.
The joint list at fifteen and five gives the four-entry
condition on both supports. We have
$\sqrt5\,|\widehat p_5+\widehat y_5|\le .792$ as in
Section~\ref{sec:oct60twoangles}. Here we allow even
Gaussian norm on $H_-$. In the two-orbit case of
type twelve an exceptional pair with $|a_Y|=2/3$
has $b_Y^2=1/2$ by Section~\ref{sec:oct60pairedcost}.
The other pair then has $b_Y^2\le1$ and $|a_Y|\le .914$,
so the mean is still less than $.792$.

In the tangent test of Section~\ref{sec:oct60twoangles}
subtract $d\chi_5$ from the first list and
$d\chi_5+c\chi_{12}$ from the second, including the
entries at zero. Subtract $.792d/\sqrt5+.3c/\sqrt{12}$
from the resulting lower bound. First use
$(x,y,d,c,t)=(7.464,6.464,.808,.808,1)$ with zero
tangent for $z_0>l+2^{-440}$, $l=.134$. Then use
\[
  100(x,y,d,c,t)=(2262,2385,259,296,398),\qquad
  100r=(58,133,101,115,105,105,96).
\]
Both endpoint margins at $l,1/7$ exceed $1/100$.
The checks use \rankfile{checks/oct60ynorm.cc}{\nolinkurl{checks/oct60ynorm.cc}}
and \rankfile{checks/oct60ynorm.py}{\nolinkurl{checks/oct60ynorm.py}}.
\end{proof}
\section{The loss on the three unramified modes at five}
\label{sec:octmultifiveone}

\begin{proposition}\label{prop:octmultifiveone}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ one has
\[
                v_5(D)=1/2\qquad\text{or}\qquad v_5(D)\ge3/2 .
\]
\end{proposition}

\begin{proof}
Suppose $v_5(D)=1$. Let $C=S_5$ and $A_4$ be the
induction label at the involution changing $\sqrt5$.
By Lemmas~\ref{lem:localcolumns} and~\ref{lem:localentry},
$5C_{00}$ is an integer of $\Q(\sqrt5)$ and a unit at five.
Its conjugate is $5C_{0,A_4}$, so
\[
                  n=5(C_{00}+C_{0,A_4})\in\Z,\qquad 5\nmid n .
\]
Indeed their residues are equal since five ramifies.

For $d=8,12,24$ put $e_d=W_d/\sqrt8$ and
$\lambda_d=\langle e_d,C e_d\rangle$, indexing by
conductor. On the corresponding spaces of upper
unipotent and diagonal invariants at five the Weyl
compression is self-adjoint with spectrum in
$[-1/5,1]$, as in Section~\ref{sec:octmultibase}.
The compression to induction commutes with translations.
This follows for the complementary diagonals by commutation,
and for the diagonal in the factor at five since it and
its inverse agree on induction. The constant mode has
eigenvalue one. The four modes trivial on inertia are
the characters of the quotient by $\{0,4\}$, so
\[
          1+\lambda_8+\lambda_{12}+\lambda_{24}=4n/5 .
\]
The left side is at most four, hence $n\le4$.

At each of these three modes resolve the compression at
five spectrally. For an eigenvalue $s$ the triples of
Section~\ref{sec:octmultibase} are multiplied by $s$
after omitting the factor at five. Indeed the factor
commutes with the other local operators and occurs
unchanged in all three rotations, since the character
is unramified at five. At eight allow both signs for
the remaining odd multiplier. We drop the prescribed
dyadic masses, so all the lists used here are symmetric.
As
\[
 |s|\le (1+2s)/3\quad(-1/5\le s\le1),
\]
we may multiply each of the three lists by
$1-\delta_d$ with $\delta_d=2(1-\lambda_d)/3$.
In particular
\[
         \delta_d\ge0,\qquad
         \delta_8+\delta_{12}+\delta_{24}\ge8/15 .
\]
For any lower bound obtained by taking minima of a
linear form, charge this whole loss to the least costly
of the three modes. Equivalently test all three choices
of a single list scaled by $7/15$.

Here are the two tests in the notation of
Section~\ref{sec:octmultithreeone}. Use all three
coordinates of the lists in Section~\ref{sec:octmultibase}.
For $3\mid d$ use the first and second lists together.
At $8,40$ allow $(X,Y)=(\pm1,0),(0,\pm2)$ and $u=\pm1$.
At five allow all three lists with $u=\pm1$.
With $(x,y,t,w)=(15/7,6/7,1,0)$ the lower bound on
$z_0$ exceeds $.1203+2^{-440}$. Next take
\[
 (x,y,t,w)=(23,12.7,8.7,1),\qquad
 100r=(55,78,78,94,94,143,143).
\]
In each case the lower bound after division by eight
exceeds the upper bound of \eqref{eq:octpure} plus $t u$
at both endpoints $u=.1203,1/7$ by more than $.02$.
The six evaluations are in
\rankfile{checks/octmultifiveone.py}{\nolinkurl{checks/octmultifiveone.py}}. This contradiction
proves the proposition by the norm formula and ramification
index two.
\end{proof}

\rankchapter{octmultiupper}{Conductor 60 and the highest dyadic levels}{%
We bound the dyadic level at conductor $120$ and finish the
exclusion at conductor $60$. The normal basis condition at
valuation seven is used in the next chapter.}
\section{The highest dyadic levels at valuation seven}
\label{sec:octmultiupper}

\begin{proposition}\label{prop:octmultiupper}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=7$,
the order of $T_2$ divides sixteen.
\end{proposition}

We use $q=32$, $j=0$ and retain $T=\Tr/4$, $\beta=128p$,
$\alpha_Y=128p_Y$ of Section~\ref{sec:octmultisix}.
The two checks are \rankfile{checks/octmultiupper.cc}{\nolinkurl{checks/octmultiupper.cc}}
in C++17 with assertions enabled, and
\rankfile{checks/octmultiupperbound.py}{\nolinkurl{checks/octmultiupperbound.py}} with the standard library.
The first uses the earlier data of Section~\ref{sec:octmultihigh}
and \rankfile{checks/octmultiupper.txt}{\nolinkurl{checks/octmultiupper.txt}}.
The two checks use the same support lists in
\rankfile{checks/octmultiupperangle.txt}{\nolinkurl{checks/octmultiupperangle.txt}}.

\subsection{The projection and the central order}

Suppose $T_2$ has order $2^a$ with $a\ge5$.
Apply the calculation of Section~\ref{sec:octmultihigh},
separating $a=5$ from $a\ge6$ and taking $\beta$ without
a factor $\rho^2$. The signs and lower bound on $z_0$
are the same by Proposition~\ref{prop:octmultipositive}
and Lemma~\ref{lem:octmultigrid}.
The divisibilities and checks of precision there hold unchanged.
Use the $129$ additional pure bounds in
\rankfile{checks/octmultiupper.txt}{\nolinkurl{checks/octmultiupper.txt}} with the scales of
\rankfile{checks/octmultihigh.txt}{\nolinkurl{checks/octmultihigh.txt}}.

During restoration we use an order containing the central
dimensions, as in Section~\ref{sec:octmultifivepair}.
Recover $A'$ by dividing the lattice $\beta A'$ by a member
of residue one. Include in the intersection the last
diagonal condition of Section~\ref{sec:octmultitop},
now on a variable $d\in A'$, in addition to the stable
tests there on the induction entries $g(d)$.
Specifically, take the inverse image of the linear test
on the eight sums $d+g(d)$.
For the projection to the last eight coordinates append
an identity block to the eight rows obtained on the integral
basis and use triangular elimination after the rows of the
allowable span. Reduce this test modulo $32$.

Apply the integrality tests for the functionals $\ell_m$
of Section~\ref{sec:octmultifivepair} using $32q=1024$
as multiplier. For $\ell_{2m}(d)^2-\ell_m(d^2)$ use
precision $2048$ after clearing by the same multiplier.
Use the latter test only if the first intersection is closed
under multiplication, so that the test is linear modulo two
in that lattice. Take all translates. First use just
$m=4,8,2^{a-1}$ with adjacent tests only for consecutive
powers of two in this list. These compressions are known
before restoring the remaining $X_d,Y_d$. Enlarge the
lattice by $16\mathcal O$. Denote the result by $R_0$.
For each permitted unit residue $z$ of $\beta$ modulo sixteen
require all $g(z)/z$ in $R_0$. Apply the simultaneous
equations of Section~\ref{sec:octmultifour} with
$\beta\in zR_0$, retaining every possible lattice.

Once the $X_d$ are known use $c_g=C_{0,A_g}$ and $\tau=4$
in binary notation. Both
\[
        \gamma=128\big(\phi c_0+(1-\phi)\tau(c_4)\big),
        \qquad \gamma'=128\big(c_0+\tau(c_4)\big)
\]
belong to $\beta R_0$. Indeed these are integral combinations
of the two unramified coefficients of
Section~\ref{sec:octmultifivepair} with $128$ in place of $64$.
Test membership in $zR_0$. After restoring $Y_d$ apply
the stable and linear closure tests of
Section~\ref{sec:octmultihigh}. The counts are
\[
\begin{array}{l|rr}
 &a=5&a\ge6\\ \hline
 \text{initial orders}&6484&6484\\
 \text{after the odd equations}&2985&2985\\
 \text{through }H_5, h_d&104005&668001\\
 \text{before testing }R_0&22029&17714\\
 \text{before testing }\gamma,\gamma'&776101&183629\\
 \text{before the final linear tests}&208272&9216\\
 \text{complete lifts}&20960&624\\
 \text{orders with a lift}&68&18
\end{array}
\]
In all these lifts the only highest mass is $1/2$ at
conductor $120$. No mass at the other conductors lies
above order sixteen. For the rest of the proof we index
the $W_i$ by binary indices. In particular $W_7$ belongs
to conductor $120$. Write $Q_m=CT_2^mC^{-1}$,
$V=Q_{2^{a-1}}$ and $U_7=VW_7$.
This last column is off induction and
\[
 V e_{A_g}=e_{A_g}+\eta_7(g)(U_7-W_7)/8 .
\]

\subsection{The penultimate rotation}

Suppose $a\ge6$ and put $Q=Q_{2^{a-2}}$.
Both $Q$ and $V$ fix the orthogonal complement
of $W_7$ within induction.
On $W_7$ the compression of $Q$ is $1/2+\mathrm i\theta$
for some rational $\theta$. Indeed the remaining lower
mass at $120$ is supported through order sixteen, and
$\theta$ is the difference of the two highest masses
over the two fourth roots. It is rational by diagonal
covariance and Galois action on the compressed entry.

Use the ratios $f(Z)=C_{Z,A_k}/C_{Z,0}$ of
Lemma~\ref{lem:localrotation} and put $f_g=f(A_g)$.
Apply Lemma~\ref{lem:localadjacent} to
$e_{A_g}-\eta_7(g+h)e_{A_h}$ and take the entry at $A_g$,
for $g\ne h$. The two factors $D_2(-1)$ in conjugation
by $R_m$ may be removed by simultaneous translation.
With $\Delta=(f_h-f_g)/8$, this gives
\[
       \Delta\text{ integral at two},\qquad
       \Delta^2\equiv(1-2\mathrm i\theta)f_g\Delta\pmod2 .
\]
Indeed at the last level the entry is $f_g+\Delta$,
and at the penultimate level on $f^2$ it is
$f_g^2+(1/2-\mathrm i\theta)(f_h^2-f_g^2)/8$.
Among the differences the \rankfile{checks/octmultiupper.cc}{verifier} finds a unit $\Delta$.
As $f_g$ is a unit, $1-2\mathrm i\theta$ is then an
integral unit. Since $2\theta$ is rational it must be even,
and the congruence requires $\Delta^2\equiv f_g\Delta$ for
every difference. This fails on each lift. Hence $a=5$.

Here $U_7$ is integral. In fact the same test with $V$
on the fixed vector above gives integrality off induction
of $\Delta U_7$ at two. A unit difference after division
by eight is again found on all lifts retained after the
moment calculation, which does not use this integrality.
Also $V$ is rational with only
dyadic denominators by Lemma~\ref{lem:octlastdiag}.

\subsection{The moment calculation}

Return to the construction of $R_0$ now including
$m=1,2$ and enlarging by $32\mathcal O$ instead.
The resulting lattice $R$ is checked to be an order.
The element $\gamma$ has residue one, so
$\Lambda=\beta R=\gamma R$. Use
\[
          E=\{x\in\mathcal O:T(x\Lambda)\subset32\Z_2\}.
\]
Equivalently add to $W$ of Section~\ref{sec:octmultisix}
the lattice of $x$ with $T(x\gamma R)\subset32\Z_2$.
We have $Cw(x)$ integral at two for all $x\in E$.

There are eighteen values of $E$. For each use the kernel
calculation of Section~\ref{sec:octmultisix} with $2E$
at target $64$ to obtain the radical sections of $\Lambda$.
If some lift on this lattice has $X_8\ne0$, test all
off-induction projective classes with $v_\pi(\alpha_Y)=0$
by the unit test of Section~\ref{sec:octmultiunittrace}.
Omit the factor $\rho^2$ throughout. There are $64$
projective targets modulo sixteen. Use all targets and
the same primes in order. At prime $19$ there are
$256$ surviving exponent choices, and at $2521$ none.
On these lattices and those with no such classes initially,
use the $377$ words of Section~\ref{sec:octmultisix}
at modulus $16q^2=2^{14}$. Use $T(\beta)\equiv32\pmod{64}$
at induction. The same evaluation modulo $2^{16}$ can
be used by adding $2^{14}$ times all coordinate vectors
to the span. At positive valuations use the difference
bounds of that section with $14$ in place of $16$.
The test rejects seven lattices and leaves $7968$ lifts.

The remaining profiles are the following, with the
original conductor subscripts in the table.
We give the indices used in the \rankfile{checks/octmultiupperangle.txt}{data file}.
\[
\begin{array}{c|rrrrrr|rrr}
 &a_{12}&a_{60}&a_8&a_{40}&a_{24}&a_{120}&r&v&t\\ \hline
 9 &1&3/4&1/2&1&1/2&1/2&-5/16&7/8&15/16\\
 11&1&1&1/2&1&1/2&1/4&-7/16&1&1
\end{array}
\]
Here $a_d+b_d=1$ except $a_{120}+b_{120}=1/2$.
We have $X_8=0$, $Y_8=-1/2$, $Y_{24}\in\{0,\pm1/2\}$
and $Y_{120}=0$. For all remaining projective choices
of $\beta$ in $\Lambda$ the binary product is trivial.
The cube at three and fifteenth power at five after
rational scaling to units have binary characters
$2,3$ respectively. One also has
\begin{equation}\label{eq:oupperratio}
      \Tr\big(g(\beta)/\beta\big)\equiv8\pmod {16}
                     \qquad (g=1\text{ in binary notation}).
\end{equation}

\subsection{Two columns and their rows}

Put $U_i=Q_8 W_i$ for $i=2,3$. Both are supported at
twist one off induction. On $W_i$ this rotation gives
signs $+1,-1$ on the first two levels and is an
involution on the span of $W_i,U_i$.
On the other hand $Q_8$ itself need not be an involution.
The indicator vector $\boldsymbol\nu$ of
Section~\ref{sec:octmultifivephase} still satisfies
$Q_8\boldsymbol\nu=\boldsymbol\nu$.
Indeed, modulo thirty-two the upper unipotent of
parameter eight and the lower one of parameter $-2$
commute up to $17I$, whose diagonal fixes the vacuum.
Thus $ST^2S e_0$ lies on $T_2^8=1$, giving
\begin{equation}\label{eq:oupperindicator}
   \langle\boldsymbol\nu,U_i\rangle=0\qquad (i=2,3).
\end{equation}

Use the coordinates $x_d,z_d,u_d$ on rows $Y$ of dyadic
twist one off induction from Section~\ref{sec:octmultifour},
with the following changes. Continue to use, for $d\ne120$,
the same coefficients at four and eight, as $2t-v=1$.
At $120$ take two free integer coefficients at four and
four at eight, on scale $q$. The coefficients at positions
zero and two at eight vanish. Indeed, in the calculation
of Section~\ref{sec:octmultihigh} the frequency shift at
the highest level is by two modulo four. If $b_{120}=0$
the sum of the two remaining coefficients is $64(U_7)_Y$.
Indeed when the coefficients at one and three are added,
the order-thirty-two contribution has opposite signs,
and on the remaining part the operator is the projection
$(1+V)/2$. At sixteen take coefficients
$64(U_7)_Y$ at two and six and zero elsewhere.
These are the same frequency calculations as on induction,
using $W_i(Y)=0$.

On each row impose integral numerators via
\rankfile{checks/octmultinext.cc\#L346}{\texttt{D0}} and the congruences of \eqref{eq:80par}
on all translates of the order basis through sixteen.
Impose also the $Cw(E)$ congruences and
$0\le n=v_\pi(128c_Y)<28$ from
Lemmas~\ref{lem:localentry} and~\ref{lem:localadjoint},
where $c_Y=C_{Y,0}$.
For the latter test compare the equal valuations on
the two cosets represented by $0,4$.
The $x_d,z_d,u_d$ at $d\ne5,120$ obey the Gram
bounds of Section~\ref{sec:octmultifour}, including
the equalities for zero denominators.
At five the bound for the sum of $x_5^2$ is
$q^2(4(t+r)-8r^2)$ by the Gram formula, and $z_5=0$
if $v=1$. At $120$ use $8q^2(a_{120}-X_{120}^2)$
for the sum of $x_{120}^2$. If $2|X_{120}|=1$,
then $x_{120}=qX_{120}(U_7)_Y$ by equality on
the first level. Use $z_{120}=0$ if $b_{120}=0$.

Here and below take signed orbits of the full diagonal
action. For a label $Y$ take the image $H$ in $G$ of
its stabilizer as a position, with its sign character
on $H$. This character is well defined since $p_Y\ne0$
belongs to $K$. Put $s=8/|H|$ and
\[
          M=\sum_{i=1}^7 2^i
              [\eta_i|_H\text{ equals that character}] .
\]
The entries of $\alpha_Y$ in the radical basis vanish
off this mask, as do all row coordinates on the
corresponding modes. Indeed the diagonal covariance
on $P$ used in Sections~\ref{sec:octmultinext}
and~\ref{sec:octmultifour} holds through eight, since
odd squares are one modulo eight. The last operator $V$
commutes with the diagonals as well.
The different translates occur with their sign rules
in groups of $s$, with repetitions allowed.
Thus for rows on the support of either column one can run
over all $43$ possibilities of Section~\ref{sec:octmultisix},
setting the coordinates outside the mask to zero.
In particular the size $s$ used in the search need not be
the size of the orbit of the displayed entries alone.

Here are details of the row enumeration. Use modulus
$4096$ for the cleared row equations. Record the $26$
positions
\[
 \big(qK^{120}_{4,\bullet},qK^{120}_{8,\bullet},
      (U_7)_Y,(u_d)_{d\ne5,120},(z_d)_d,(x_d)_d\big)
\]
in the conductor order of Section~\ref{sec:octmultibase}.
These are integer positions by the row calculation there
and the integrality of $U_7$ above. Eliminate before
enumeration, keeping the seven $x_d$ and the coordinates
$u_8,(U_7)_Y,u_{24}$ in this order.
For each of $8,24$ require that subtracting $s$ times
the outer square of the row from its Gram matrix leaves
a positive semidefinite matrix. If $Y_{24}=0$, just
omit the $z_{24}$ coordinate. Use the bounds for sums
of squares above with the same factor $s$.
The search verifies that both $u_8,u_{24}$ are multiples
of $64$. Write $u=u_8/64$, $v'=u_{24}/64$.
Choose representatives up to diagonal translation and
overall sign, with the first nonzero of $u,v'$ positive.

We also test whether the row can have negative indicator.
Use the same linear equations on a divided row as in
Lemma~\ref{lem:octmultirows}. Here use the original order
basis alone, without translates or $Cw(E)$, and take
$32(U_7)_Y$ in place of $64(U_7)_Y$.
In fact all ordinary signs are positive, and the
rotation argument there is valid through sixteen.
For rows that survive the joint congruence and
signature tests below, test the projection on the
same ten coordinates for all translates. Among
these rows with $u\ne0$ the only possible negative indicators occur
in profile $9$ with $s=u=2$ and
\[
                   (n,M)=(8,20),(12,20),(12,36).
\]

\subsection{A joint congruence}

Write $e_g=e_{A_g}$ locally, $h_2=1,h_3=5$ and
$w_i=e_0+\epsilon_i e_{h_i}$ with
$\epsilon_2=1,\epsilon_3=-1$. Then
\[
     Vw_i=w_i,\qquad Q_8^{\pm1} w_i=w_i+(U_i-W_i)/4 .
\]
For $i,j\in\{2,3\}$ use the congruence
\begin{align}\label{eq:oupperjoint}
 \sum_{Y\notin I} (U_i)_Y (U_j)_Y f(Y)
 &\equiv 8 f_0+4\epsilon_i\epsilon_j(f_{h_i}+f_{h_j})
       -\sum_{g\in G}\eta_{i+j}(g) f_g\pmod {16},
\end{align}
where $I$ denotes induction and $f_g=f(A_g)$.
Here $f$ is any local character function integral at two
in the sense of Lemma~\ref{lem:localadjacent}.
For a square of such a function use modulus $32$.
Indeed expand the pairing of $Q_8\operatorname{diag}(f)Q_8^{-1}$
on $w_i,w_j$. For the second assertion use adjacent
parity on these same integral vectors with $V$ at sixteen.
The diagonal at $-1$ amounts to simultaneous permutation
and the twist factors on induction are one.

Apply this to all products of two local ratios $\lambda_k$,
including the identity. On each orbit the ratios are
obtained by translation from the eight $C$ entries at
induction. In particular if $X_g=C_{Y,A_g}$ use
$X_{g+k}/X_g$ at translate $g$.
Sum over $G$ with multiplier $s/8$.
In the check the sums before division by eight are
kept modulo $128$, or $256$ for squares. The $X_g$
are computed after multiplying by $128$ and removing
their common valuation $n$ in $\Z_2[\zeta_8]$. The
$32$ binary places available on integral coefficients
suffice since $n<28$ and only eight places are needed
after this division.

Form multisets separately on both supports,
with sums of $su^2$ and $s(v')^2$ equal to eight and
sums of $s x_8 u$ and $s x_{24}v'$ equal to
$8qX_8,8qX_{24}$ respectively by the Gram formula.
Impose the diagonal congruences above and pair the
multisets by their common rows, imposing the cross
congruence and the bounds for sums of squares of the
$x_d$ and $(U_7)_Y$. Only the first support is needed
after a successful match.

\subsection{Bounds at the odd factors}

Retain the masses and convex lists of
Sections~\ref{sec:octmultifivepair} and~\ref{sec:octmultifivecontact}.
The highest mass at $120$ has no contribution to the
three rotations in these lists. Write $b_i'=\widehat p_i$
using binary indices, and keep the conductor subscript
in $\ell_d=-\sqrt d\,\widehat y_d$.
Let $J$ be the weighted sum of $1-j'$ at conductor eight,
with $j'$ the first odd coordinate at three as in
Section~\ref{sec:octmultifivecontact}. Let $J'$ use the
opposite sign on the second dyadic mass in this sum.
The rational bounds verified below give
\[
\begin{array}{c|l}
 9 & J>.30,\quad \ell_8>.973,\quad \ell_{24}>.957,
                        \quad -.119<b'_2<-.109\\
 11& J'>0,\quad \ell_8>.955,\quad
     \ell_8+\ell_{24}+\ell_{120}/2>2.1939,\\
   & -.119<b'_2<-.108,\qquad b'_3<-.089 .
\end{array}
\]
As before, contact with induction at three is necessary on
the support of $U_2$. Indeed no contact gives $J'=0$,
and in profile $9$ we have the following stronger bound.

For this bound use the primitive phases of order sixteen.
We first verify the local entries needed for both profiles.
Write at a phase $\zeta_{16}^k$ with $k$ odd
\[
\begin{aligned}
     v&=\sqrt2 C W_2,& w&=\mathrm i\sqrt2 C W_3,
             & z&=\mathrm i\sqrt2 C W_7,\\
     s&=\sqrt2 P_* S W_2,& t'&=\sqrt6 P_* S W_3,
             & u'&=\sqrt{30}P_* S W_7 ,
\end{aligned}
\]
restricting these columns to that phase. In this paragraph
$s$ is a column, unrelated to orbit size.
Write the same letters for their entries. On the union
of local supports,
\[
      c_Y=\frac{v-\mathrm i w-\mathrm i z}{8\sqrt2},
      \qquad
      p_Y=\frac{s+t'/\sqrt3+u'/\sqrt{15}}{8\sqrt2}.
\]
All six columns are rational. At $k=1,3,5,7$ the squared
norms of $v$ are $0,2,2,0$, and for $w$ they are all one
or are $2,2,0,0$ or $0,0,2,2$, as in
Section~\ref{sec:octmultifiveodd}. For $z$ the squared
norms are zero in profile $9$ and all $1/2$ in profile $11$
since $b_{120}=1/4$ and $Y_{120}=0$ there. The global
columns have at most the corresponding norms.
The inner product table in
Section~\ref{sec:octmultifivecontact} applies without
change. In particular the order-thirty-two terms in the
second moment vanish since translation of an odd index
by multiplication by nine reverses their sign.

The local entries are half-integers. Here are details
of the check. We have $64v,64w,64z$ integral by taking
signed sums of the $128 C_{Y,A_g}$, or by separating
the signs as in Section~\ref{sec:octmultifivecontact}.
Use their absolute values as the three $x$ coordinates
at $8,24,120$, with the other coordinates zero.
Indeed all relative signs occur by the odd diagonals
at three and five. With $l$ nonzero local entries there
are at least $2^{l-1}$ positions with these absolute values.
Apply the squared norm bounds $2,2,1/2$ with this factor,
using zero for the last bound in profile $9$.
Exclude $v=0$, $|w|=|z|$, since some $c_Y$ would vanish.
The integral numerator and $Cw(E)$ tests on the seven
coordinates then force all three integers divisible by $32$.

In profile $9$ the argument of
Section~\ref{sec:octmultifiveodd} now gives $s=v$ and
$t'=\pm w$ with the appropriate sign at each phase.
Consequently $W_2-U_2$ is fixed by the odd Weyl factors.
In fact under $C$ this vector gives twice the primitive
part of $C W_2$, where the odd transform agrees after
projection, and equality of norms removes the projection.
As the odd twists fix this vector, each odd group fixes
it. Put $e=W_2/\sqrt8$ and let $u_0$ be the projection
of $U_2/\sqrt8$ on the union of the blocks at three
containing induction labels. Write $c=\|u_0\|^2$.
The vector $e-u_0$ is fixed by $S_3$.
The square of the distance of $e$ from this line is
$c/(1+c)$, and the compression of $S_3$ on the trivial
diagonal type at twist one has lower bound $-1/3$.
Thus
\begin{equation}\label{eq:ouppercontact}
         .30<J=1-\Re\langle e,S_3 e\rangle
                   \le\frac{4c}{3(1+c)},\qquad c>1/4 .
\end{equation}
Also the support of $U_3$ meets induction at five.
Indeed all primitive labels under consideration are
units at five in the sense $v_5(p_Y)=0$.
The argument at five in Section~\ref{sec:octmultifiveodd}
applies to $W_3-U_3$, since the projective datum of
$\beta$ at five is again the character of binary index three.

\subsection{A primitive label fixed at odd primes}

Both profiles have a label on these phases with
\begin{equation}\label{eq:oupperpure}
                s=v\ne0,\qquad w=z=t'=u'=0 .
\end{equation}
We give the details for profile $11$. At either $k=3,5$,
with the signs $\epsilon,\epsilon'$ from the inner
product table, we have
\begin{align*}
   \|s-v\|^2&<.18,\\
   \|s-v\|^2+\|t'-\epsilon w\|^2+
         \tfrac12\|u'-\epsilon' z\|^2&<.225 .
\end{align*}
Indeed the three unweighted errors are bounded by four
times $1-\ell_8,1-\ell_{24},1/2-\ell_{120}$ respectively.
For the second and third use also the bound by the local
squared norm on the inner product at the paired phase
in the table.

If both $v$ and $z$ are nonzero at a label, then $|z|=1/2$
and there are exactly two positions with these absolute
values. Thus $w=0$, and both $s,u'$ are nonzero by the
error bounds on the pair. It follows that $t'=0$,
since three global types together would give four positions
by the odd diagonals. The quotient
$(\sqrt{15}s+u')/(\sqrt{15}s-u')$ is a norm-one unit
by the invariant ideal of $p_Y$. Thus $|u'/s|\ge3$
by the least positive unit $4+\sqrt{15}$ greater than
one of norm one. But $|u'|\le1/2$, and
$2(1/2-1/6)^2>.18$.

If $|v|>|w|>0$, then $|v|=1$ and $|w|=1/2$.
Again $s,t'$ are nonzero, $u'=0$, and
$|t'/s|\ge3/2$ by the integral valuation of
$s+t'/\sqrt3$ and the norm-one computation of
Section~\ref{sec:octmultifiveodd}. The pair would
cost at least $2(3/2-1/2)^2/(1+9/4)>.225$.
Thus over the two phases the squared norm of $v$ on
pure local positions is at least $4-2=2$.

At each such pure position $s\ne0$. If exactly one
other global entry is nonzero, the same ratios give
a minimum cost at least
\[
     2(1/2)^2\min\{9/13,9/11\}>.225 .
\]
If both are nonzero, four positions are required,
so $|v|=1/2$ and
\[
        (|s|-1/2)^2+(t')^2+(u')^2/2<.05625 .
\]
Hence $|s\pm t'/\sqrt3|>.226>|u'|/\sqrt3$.
For the unit
\[
         R=\frac{s+t'/\sqrt3+u'/\sqrt{15}}
                 {s+t'/\sqrt3-u'/\sqrt{15}}
\]
every conjugate of $R+R^{-1}-2$ would have absolute
value less than one. This contradicts its nonzero
integral norm. We are left with $s/v$ the reciprocal of a
signed odd integer by integrality of $1/p_Y$ and the
dyadic valuation. On a phase with pure local mass at least
one some reciprocal equals one by $\|s-v\|^2<.18$.
This proves \eqref{eq:oupperpure}. In profile $9$ the same
pure mass bound follows from the description in
Section~\ref{sec:octmultifiveodd}, with $s=v$ already.
Such a label belongs to a singleton block at every odd
prime and is fixed by the odd local groups.

\subsection{Signs and repetitions}

Keep each row of the first support list as
$(s,u,n,M,|v'|,x_8,G')$. The last entry is the mask of
possible signatures of $\alpha_Y$ up to sign. Use bit $i$
for $\eta_i$ and bit zero for a noncharacter. Use
Section~\ref{sec:octmultisix} on the radical section
of $\Lambda$ with mask $M$. Divide out $\rho^n$ and
take all units in the resulting lattice modulo sixteen.
If the count before checking the residue exceeds $2^{19}$,
one can use only modulus eight and the signature test.
In detail, for adapted valuations $v_i$ use exponent
$\sum_i\max(0,\lceil(16-v_i)/4\rceil)$ for this count.
Normalize the residue to one by a power of $u_1^2$
of Section~\ref{sec:octmultiunits}, undoing the factor
at three as in Section~\ref{sec:octmultisecond}.
For a single radical use its sign directly.
The only noncharacters needed have $s=4$, $M=84$.
The seven coordinates of a mask use the binary indices
of the corresponding radicals throughout.

For an oriented representative use the notation
\[
      A_i=\sum_{g\in G}\eta_i(g)g(p_Y),\qquad A=A_2,
      \qquad r_Y=s/8 .
\]
The orientation with $u>0$ is used also for $p_Y$.
Then $b'_2=\sum r_YuA$ by Section~\ref{sec:octmultifivepair}.
If the signature is $\pm\eta_i$, then $|A|\le|A_i|$.
When $i=2$, write $b=\operatorname{sgn}(A)$, so the
sum of actual $U_2$ entries in this group of $s$ is $s u b$.
For any other character this sum is zero. For a
noncharacter it is $\pm su/2$, since a balanced sign
on four positions is a character up to sign.
Also $|A|\le|A_4|+|A_6|$ in this case, for otherwise
the term in $A$ would determine the signature.

At the rows with no negative indicator, the sum of these
contributions must be zero by \eqref{eq:oupperindicator},
allowing the omission of identical pairs of contributions
on identical data. Indeed complex conjugation is trivial
on $K$ and belongs to the kernel of the full diagonal
action on the binary indices. A nonreal label therefore
occurs in a pair, with the same signed data on the two
copies. When $s=8$ and $n>0$ there is an immediate
contradiction. There are exactly eight positions in a
single orbit. Take $T'$ as in \eqref{eq:oupperpure}.
The integral character value
\[
                       \lambda=S_{T',Y}/p_{T'}
\]
belongs to $\Z[\sqrt2]$. Indeed the diagonal kernel fixes
$Y$, while the odd groups fix $T'$. Using
$(S U_2)_{T'}=-(S W_2)_{T'}$ gives constant coefficient
$\pm1$ in $\lambda$ by summing on the orbit. This is a
unit at two, impossible since $T'$ is in the geometric
vacuum block at two and $d_Y$ is a nonunit. At $s=8,n=0$
the only signature left is $\pm\eta_5$.

We treat next a repeated orbit with $s=4$ and the same
signed character $\pm\eta_2$ on both copies. In the
twenty support records allowing this repetition in
\rankfile{checks/octmultiupperangle.txt}{\nolinkurl{checks/octmultiupperangle.txt}} one has
$n\in\{8,10,12\}$, so $d_Y$ is again a nonunit at two.
All its labels must be nonreal, and it is a single physical
orbit by complex conjugation. Since $b'_2<0$, all the
entries of $U_2$ are $-1$. In profile $9$ we claim
that $M=14$. In fact the modular indicator formula gives
\[
  \langle\boldsymbol\nu,S(W_2-U_2)\rangle
             \ge\sum_g\eta_2(g)y_g^2/p_g
             \ge8-2E_*>0 .
\]
Here the off-induction terms are nonnegative and the
last bound follows from \eqref{eq:octpure}.
In fact $E_*<2$ by Lemma~\ref{lem:octmultigrid} and
convexity in \eqref{eq:octpure}, so this pairing exceeds four.
On its support at $k=3,5,11,13$ the entries of
$S(W_2-U_2)$ equal $\sqrt2 v$ in the primitive notation.
We have $s=v$ and $|t'|=|w|$ there. The possibility
$|v|=1$, $|w|=1/2$ is excluded by the norm-one unit
calculation in Section~\ref{sec:octmultifiveodd},
which rules out $|t'/s|=1/2$. The opposite possibility
$|v|=1/2$, $|w|=1$ uses at most four positions since
$\sum_{k=3,5,11,13}\|w_k\|^2=4$. Its contribution to
the pairing is at most $4/\sqrt2$. We can therefore choose
a self-dual primitive label $T'$ with $s=v\ne0$ and
$p_{T'}=v(1+\epsilon/\sqrt3)/(8\sqrt2)$ for
$\epsilon=0,\pm1$.

Again $S_{T',Y}$ is in $K$: the diagonal kernel takes
$Y$ to itself or its dual and $T'$ is self-dual.
The diagonal at five fixes $T'$, so only the indices
$0,1,2,3$ can occur. The nonconstant ones belong to
$M$ and the constant one is allowed only if the stabilizer
sign is trivial. By the same sum on the orbit as above,
\[
    \lambda=\frac{S_{T',Y}}{p_{T'}}
       =\pm\frac{1+B\sqrt3+C'\sqrt6+F\sqrt2}
                   {1+\epsilon/\sqrt3},
       \qquad B,C',F\in\Q .
\]
The pure case $\epsilon=0$ is impossible by the same
unit argument. If $B=0$, the constant coefficient in
$\lambda$ is $\pm3/2$, impossible in
$\Z[\sqrt2,\sqrt3,(\sqrt2+\sqrt6)/2]$, the integer ring.
Thus $2,3$ occur in the mask. If the stabilizer sign is
trivial the mask must then be $14$. Otherwise $F=0$
and index one is absent. Thus $C'=0$ and
$\lambda=a+b\sqrt3$ has $a+\epsilon b=\pm1$, again
a unit at two. This proves the claim.

In profile $11$ the two orbits have $|v'|=1$ everywhere
and the possible $(M,n)$ for this repetition are
\[
             (14,8),(14,12),(60,8),(204,10).
\]
For $M=14$ in profile $9$ also $n=8,12$.
In every case there is contact at three, so that
$\alpha_Y$ has integral valuation there and after rational
scaling has the same leading character $\eta_2$ as $\beta$,
by Section~\ref{sec:octmultifivecontact}.
In profile $11$ the radical coefficients of binary indices
$2,3$ in $\alpha_Y$ equal those in $\beta$ up to signs,
by applying $S U_i=T_2^8 S W_i$ on the vacuum row.
For the consequences at five take a rational multiple of
$\beta$ which is a unit there and divide by $\sqrt2$.
In the two residue fields of $\Q(\sqrt2,\sqrt3)$ above five,
both identified with $\F_5(\sqrt3)$ keeping $\sqrt3$ fixed,
its residues have the form
\[
                 c\sqrt3\,\varepsilon^k,\quad
                 c\sqrt3\,\varepsilon^l,\qquad
      c\in\F_5^\times,\qquad \varepsilon=2+\sqrt3 .
\]
Indeed before dividing by $\sqrt2$ the fifteenth powers
are a common scalar times $\sqrt6$. Here $(\sqrt6)^{15}=
\sqrt6$ in each residue field, cubing is bijective on
$\F_5$ and $\varepsilon$ has order three.
Averaging over the two signs of $\sqrt2$ therefore gives
another nonzero scalar multiple of $\sqrt3\,\varepsilon^m$
since $1+\varepsilon+\varepsilon^2=0$. Its $\sqrt3$
coefficient is nonzero for each $m$. Thus the binary
index three coefficient of $\beta$ has the valuation
of $\beta$. It follows that $v_5(\alpha_Y)=v_5(\beta)$
from the coefficient equality and integrality of $d_Y$.
For $M=14$ the field of $\alpha_Y$ is unramified at five
in any event.

Scale $\alpha_Y/\sqrt2$ by a rational number to obtain
a totally positive $\gamma_0$ which is a unit at all
odd primes and has valuation $1/2$ at two, or zero
in the case $M=204$. This is possible by invariance of
the ideal and the listed values of $n$. At three it
is scalar modulo the radical.
\begin{itemize}
\item For $M=60$ we have
$\gamma_0\in\Q(\sqrt3,\sqrt{10})$. Its norm to
$\Q(\sqrt{10})$ divided by two is a totally positive
unit, hence a power of $19+6\sqrt{10}$, congruent
to one modulo three. The scalar residue gives $-1$.
\item For $M=204$ we have
$\gamma_0=a+b\sqrt3+\sqrt5(c+d\sqrt3)$.
By the two coefficient equalities and the average above,
$a+b\sqrt3$ reduces modulo five to $c'\sqrt3\,\varepsilon^m$
for some $c'\in\F_5^\times$ and some $m$, allowing also
conjugation and either overall sign. The norm to
$\Q(\sqrt3)$ is a power of $2+\sqrt3$, of order dividing
three modulo five. Yet it reduces to
$3(c')^2\varepsilon^{2m}$, impossible since $3(c')^2$
is a nonsquare of $\F_5$.
\item For $M=14$ write $\gamma_0=a+b\sqrt3+c\sqrt6$.
The coefficients are integers by the above integral basis.
Its norms to $\Q(\sqrt2)$ and $\Q(\sqrt3)$ are
\begin{align*}
   a^2-3b^2-6c^2-6bc\sqrt2&=2(3+2\sqrt2)^k,\\
   a^2+3b^2-6c^2+2ab\sqrt3&=2(2+\sqrt3)^l.
\end{align*}
Reduction at three gives $k$ even and $l$ odd.
Thus $a,b$ are odd by the second radical coefficient.
Then $c$ is even by the valuation $1/2$ of $\gamma_0$,
since $(a+b\sqrt3)/\sqrt2$ has residue one.
The scalar coefficients in the first identity now give
$6\equiv2\pmod8$, a contradiction.
\end{itemize}

\subsection{Short orbits}

Use the following additional restrictions in the list.
\begin{enumerate}
\item If $s=2$ and $u=2$ there are no other positions
in the first support. For signature $\pm\eta_2$ outside
the possible negative indicators, both positions must
be nonreal by \eqref{eq:oupperindicator}. Being dual,
they have equal $p_Y$, and the two entries of $U_2$ have
the same sign. Thus $p_Y$ is purely of type $2$.
This requires a strict half-integer valuation at two.
The only possibilities on the list are $n=10$, or
$n=14,M=68$. In the first case
\[
     p_Y=\sqrt2/(32m),\qquad |b'_2|=1/(4\sqrt2 m)
\]
for a positive odd integer $m$ by integrality of $1/p_Y$.
This contradicts the interval for $b'_2$. In the second
case both values double and the only possible $m$ is
three. But this makes the block at five a singleton,
whereas the diagonal at five must move the label by
$M=68$.
\item In profile $9$ omit $s=2,M=12,|v'|=2$.
This is the whole second support.
The signature $\pm\eta_3$ is impossible by the indicator
argument just given on that support, since the two
$U_2$ entries with $u>0$ would have opposite signs
on dual labels. Otherwise $p_Y$ has signature
$\pm\eta_2$ and is of the form
$\sqrt2(x+y\sqrt3)$.
The ratio for the involution of $\sqrt3$ is a positive
norm-one unit of $\Q(\sqrt3)$. Since $n=10$,
we may scale $x+y\sqrt3$ to a dyadic unit by a rational.
The ratio reduces to one modulo two and is therefore
an even power of $2+\sqrt3$. At five the fifteenth power
of the ratio would have to reduce to $-1$, by contact of the
second support and the character $\eta_3$ there.
This contradicts $(2+\sqrt3)^6\equiv1\pmod5$.
\item In profile $11$ when both groups have size four
and $|v'|=1$, the signature $\pm\eta_3$ cannot occur
in just one group, by \eqref{eq:oupperindicator}
on the second support. The two groups would then be
self-dual and only one would contribute.
\end{enumerate}

For the remaining rows of signature $\pm\eta_2$ use
the following bounds. A size-two group with mask
$M=4+2^k$ has $k=3,4,5$. If $p_Y$ is not purely of
type $2$, use
\begin{equation}\label{eq:oupperunits}
   |A_k|\ge c_k |A|,\qquad
    (c_3,c_4,c_5)=(.86602,.94868,.91287).
\end{equation}
Indeed write $p_Y$ up to orientation as
$\sqrt2(x+y\sqrt F)$ with $F=3,10,30$ respectively.
The ratio of the larger to the smaller absolute
conjugate is a positive norm-one unit greater than one
in $\Q(\sqrt F)$. Use the least possibilities
$7+4\sqrt3$, $19+6\sqrt{10}$ and $11+2\sqrt{30}$,
where in the first case $n=10$ again requires an even
power. If the ratio is $R$ then
$|A_k/A|=(R-1)/(R+1)$.

In the pure case $n=10$ and $|A|=1/(2\sqrt2 m)$ for
a positive odd integer $m$. For $k=3$ the diagonal
at three moves the label, so $3\mid m$ and $|A|<.118$.
For $k=4,5$ the analogous requirement at five gives
$|A|<.071$. If $s=1$ the same pure formula applies
and we use $|A|<.35356$.

For a single position together with two groups of
size two, reduce the single-position bound to $.118$
if either size-two group has signature $\pm\eta_k$,
$k=4,5$, in the preceding notation. Indeed $m=1$
would exclude the single position from contact at
three. By \eqref{eq:ouppercontact} both remaining
groups must then meet induction there. On the displayed
list the size-two groups in this case have integral
valuation at two. On the group of signature $\pm\eta_k$
write $p_Y$ up to rational scaling as
$\sqrt2 x+\sqrt F y$, $F=5,15$ respectively, with
$x,y$ coprime integers. Put $N=Fy^2-2x^2>0$.
Here $y$ is odd by the dyadic valuation.
No prime outside $2,3,5$ divides $N$, since equality
of the valuations of both conjugates would force
divisibility of both $x,y$. Contact at three gives
$x$ a unit and $\sqrt F y$ zero in the residue fields,
by the character of $\beta$ there. In fact the valuation
is integral and divisibility by three is impossible by
coprimality. Thus $N\equiv1\pmod3$. At five, either
$N$ is a nonsquare unit modulo five or has valuation one.
Consequently $N$ would have to be five, a contradiction.

Finally omit four groups of size two with $n=10$,
two with mask $12$ and pure type $2$, one with mask $20$
and sign character $4$, and one with mask $36$ and sign
character $5$. Use \eqref{eq:oupperjoint} with $i=j=2$
and $f(Y)=g(p_Y)/p_Y$ for the binary index $g=1$.
This is a global central character, so the same
integrality test applies. The first three groups have
$f=1$. On the last one the two values are a negative
unit $R$ of norm one in $\Q(\sqrt{30})$ and its inverse.
Writing $p_Y$ up to rational scaling as
$\sqrt2(x+y\sqrt{30})$, take $x,y$ integral at two
with $x$ odd by the valuation. Thus
\[
        R+R^{-1}=2\frac{x^2+30y^2}{x^2-30y^2}
                                       \equiv2\pmod8 .
\]
For $R=-(11+2\sqrt{30})^k$ this forces $k$ odd and
$R+R^{-1}\equiv10\pmod{16}$. The sum over the eight
labels therefore vanishes modulo sixteen. By
\eqref{eq:oupperratio} the right side is
$8(f_0+f_1-1)$ modulo sixteen, impossible since
$f_0,f_1$ both have residue one.

\subsection{The angular calculation}

We specify the exact last inequalities. Use $B_i$ of
\eqref{eq:mfpsquare}. For $i\ne2$ we have
\[
          (b'_i)^2+\sum r_Y A_i^2\le B_i .
\]
At two put $F_Y=x_8/(96\sqrt8)$.
We use the stronger centered bound
\begin{equation}\label{eq:ouppercenter}
          (b'_2)^2+\sum r_Y(A-F_Y)^2\le1/36 .
\end{equation}
Indeed $P C W_2/\sqrt8$ has squared norm $a_8/8=1/16$.
On this type the odd Weyl compression to odd twist one
has spectrum in $[-1/3,1]$ by the odd lists.
Subtracting $1/3$ before applying the compression bound
gives squared norm at most $(2/3)^2/16$.
The induction part contributes $(b'_2)^2$ since $X_8=0$,
and the selected positions give precisely the displayed
sum. In particular $|A|\le1$ by this estimate and
$|x_8|\le64$.

For clarity, index the support groups carrying signature
$\pm\eta_3$ by $\mathcal D$, and on these set $C_Y=|A_3|$.
We can use the second support as well. Put
\[
    R=1-\sum_{\mathcal D}r_Y(v')^2 .
\]
Then
\[
   -b'_3\le \sum_{\mathcal D}r_Y |v'| C_Y
                    +\sqrt{R R_3},
\]
where $R_3$ bounds the remaining available squared norm
in the third mode. This follows by Cauchy--Schwarz
applied to the identity for $b'_3$ on the second support.
In $R_3$ subtract from $B_3-(b'_3)^2$ both
$\sum_{\mathcal D}r_YC_Y^2$ and
$\sum r_Y c_3^2 A^2$ on the groups using
\eqref{eq:oupperunits} with $k=3$. These last groups
have $v'=0$, as checked.

Use parameters $x,y,t'',h,e,\mu,\nu$, followed by
seven $r_g$, seven $\lambda_i$ and seven $q_i$,
all on scale $10^8$, in binary order.
Take $0\le h\le1$, $e,\nu,\lambda_i\ge0$.
Each row has a \rankfile{checks/octmultiupperangle.txt}{header} with the profile index,
interval number starting at zero, and tag.
The endpoints of the intervals are
\[
        .0944,\quad .11,\quad .12,\quad .13,\quad
              .136,\quad .14,\quad 1/7.
\]
Proceed as in Section~\ref{sec:octmultifivepair},
bounding
\[
       8(h E_*+x p_0+y y_0+t''z_0)
\]
below, using $-r_g^2 p_g+2r_g y_g$ in $E_*$.
Add $e$ times the following expressions for positive
tags in order, omitting the last tag for profile $9$.
\[
\begin{array}{c|lll}
     &1&2&3\\ \hline
   9 &J-.30&\ell_8-.973&\ell_{24}-.957\\
   11&J'&\ell_8-.955&\ell_8+\ell_{24}+\ell_{120}/2-2.1939
\end{array}
\]
and $-b'_2-.109$ or $-b'_2-.108$ respectively for tag
four, $b'_2+.119$ for five, $-b'_3-.089$ for six.
For positive tags use $\mu=\nu=\lambda_i=0$.
The contradiction when a tagged expression is
nonpositive proves the respective strict bound above.
On intervals other than one and two an unconditional
bound already suffices.

At tag zero use $e=0$. Add the nonpositive quantity
obtained as follows. Set $B_2=1/36$ and start with
\[
 \mu b'_2-\nu b'_3+\sum_i\lambda_i\big((b'_i)^2-B_i\big)
                              -\frac{\nu^2}{4\lambda_3} .
\]
For each group add $r_Y$ times the minimum in $|A|\le1$
of
\[
           \lambda_2(A-F_Y)^2-\mu u A+d_Y' A^2.
\]
Here $d_Y'=\lambda_i$ on sign character $i\ne2,3$.
For a noncharacter use
$\lambda_4\lambda_6/(\lambda_4+\lambda_6)$.
For sign character $2$ impose the chosen sign of $A$
and the bounds on its absolute value above, using
$d_Y'=\lambda_k c_k^2$ in \eqref{eq:oupperunits}
and zero otherwise. For character $3$ replace $d_Y'A^2$
by
\[
          \min_{C_Y\ge |A|}
            \left(\lambda_3 C_Y^2-\nu |v'|C_Y+
                           \frac{\nu^2(v')^2}{4\lambda_3}\right).
\]
Use zero for a quotient $0/0$, and $\lambda_3>0$ if
$\nu>0$. Nonpositivity follows by the preceding norm
bounds with $\nu\sqrt{RR_3}\le\lambda_3R_3+
\nu^2R/(4\lambda_3)$ and the identity for $b'_2$.
For the minima one needs only endpoints, zero,
the break points at $|A|=\nu|v'|/(2\lambda_3)$ when
applicable, and stationary points of the quadratic pieces.

Replace the remaining $(b'_i)^2$ by $2q_i b'_i-q_i^2$
and take the usual weighted minima on the convex lists.
The \rankfile{checks/octmultiupperbound.py}{verifier} checks that the result exceeds
$8(hB(z)+t'' z)$ at both endpoints $z$ of the interval,
with a margin greater than $10^{-8}$. It uses rational
arithmetic with square roots enclosed by consecutive
multiples of $10^{-20}$. In $F_Y$ one can simply round
$\sqrt2$ down in $F_Y=x_8\sqrt2/384$, since the error
in the whole sum is less than $10^{-14}$ using
$|x_8|\le64$, $|A|\le1$, $\lambda_2\le10^5$
and $\sum r_Y\le1$. The other parameters are also
bounded by $10^5$, so the margin absorbs the error of
\eqref{eq:octpure}, the shift by $2^{-440}$ and the
vacuum terms.

The \rankfile{checks/octmultiupperangle.txt}{data file} gives first the count and the $136$ rational
certificates, then the count and the $565$ support lists. Each support list starts with its profile
and number of rows, followed by the seven entries
specified above for each row. The \rankfile{checks/octmultiupper.cc}{C++ check} verifies
\rankfile{checks/octmultiupperangle.txt}{these lists} by equality. The \rankfile{checks/octmultiupperbound.py}{Python check} takes all
permitted signatures, both orientations when needed
and all alternatives in the short-orbit calculation.
It checks the positive tags and rules out the resulting
$1309$ angular tests on profile $9$ and $19$ on profile
$11$, each on both remaining intervals. This proves
Proposition~\ref{prop:octmultiupper}.%

\section{A normal basis at valuation seven}
\label{sec:octmultinormal}

\begin{proposition}\label{prop:octmultinormal}
If $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=7$,
then the conjugates of $p=1/D$ form a normal basis.
In particular $a_d>0$ at every even conductor.
\end{proposition}

\begin{proof}
Use the method of Sections~\ref{sec:octmultinonzero}
and~\ref{sec:octmultiallcoeff} with $j=0$.
Thus $q=32$ again, $\beta=128p$ and
\[
 B=u\,u_4^{2b}\prod_{i=1}^7 E_i^{a'_i},\qquad
 T(B)\equiv32\pmod{64}.
\]
Of the $6484$ orders, $2985$ pass the initial
odd projections. For each of the seven possible
vanishings take projective residues of $\beta$ modulo
sixteen using the vanishing as an additional linear
equation as before. On each residue the binary product
is determined. Take translation representatives and
lift the exponents using the same list of primes.

We can impose some trace conditions early. After the
prime eleven, the third in the list, require $9\mid T(B)$
by Proposition~\ref{prop:octmultithreeone}. For this
test the periods
\[
                 (3,12,3,12,3,6,3)
\]
suffice. They divide the exponent moduli at this prime and
the corresponding powers are scalar units modulo
$3\sqrt3$, by direct powering. Similarly after the
sixth prime, five, require $5\mid T(B)$, automatic
if $m_5=1$. The powers for the exponent moduli
at this prime are scalar units modulo $\sqrt5$.

The first two counts below are at sixteen and up to
translation. The third counts lifts after the primes
and these two early tests. Next test the coefficient
and trace at $64$, then \eqref{eq:octmultinonzero}
at $27$ and $25$ in turn. At $25$ also require
$25\mid T(B)$ whenever $m_5=0$, by
Proposition~\ref{prop:octmultifiveone}. Finally test
Lemma~\ref{lem:octmultianti} at eleven, thirteen and
nineteen. The periods are checked as in
Section~\ref{sec:octmultinonzero}.
\[
\begin{array}{c|r|r|r|r|r|r|r}
d&\text{residues}&\text{orbits}&\text{lifts}&64&27&25&\text{end}\\\hline
 12 &2432&304&4&2&0&0&0\\
 8  &2176&272&8&4&4&2&2\\
 40 &2560&320&0&0&0&0&0\\
120 &2816&352&8&4&4&2&0\\
 5  & 992&124&0&0&0&0&0\\
 60 & 576&72&0&0&0&0&0\\
 24 & 896&112&0&0&0&0&0
\end{array}
\]
The verification is in \rankfile{checks/octmultinormal.cc}{\nolinkurl{checks/octmultinormal.cc}}
with \rankfile{checks/octmultinormal.py}{\nolinkurl{checks/octmultinormal.py}}.

In the two remaining cases $u=-\sqrt5(1-\phi)$, $b=0$.
The exponents are
\[
\begin{gathered}
 (0,1,80638,7,40317,80637,0),\\
 (40320,1,80638,7,40317,40317,40320).
\end{gathered}
\]
Both give $5\parallel T(B)$, hence $v_5(D)=1/2$.
Shorten the two lists to $(0,1,-2,7,-3,-3,0)$
at $64$ and at seventeen. The removed powers are
scalar units at both moduli, as are the final periods.
The representative becomes
\[
\begin{split}
 B_0={}&5040-2745\sqrt3-45\sqrt6+2212\sqrt5\\
       &\quad-1250\sqrt{15}-28\sqrt{10}-35\sqrt{30}.
\end{split}
\]
As in Section~\ref{sec:octmultiallcoeff}, put
$F=\Q(\sqrt2,\sqrt3)$, $\tau=4$ in binary notation,
and use Lemma~\ref{lem:octmultifivecolumn}. The element
\[
 z=(B-\tau B)/(2\sqrt5)\in F
\]
has invariant fractional ideal, including after translating
$B$. The corresponding element for $B_0$ has norm
$-258701730524$. This norm is $4$ modulo eight, so
the same holds for $N_F(z)$, since $z$ is determined
up to an odd scalar modulo $32$. There is just one place
of $F$ over two and it is totally ramified. Hence
$z/\sqrt2$ is a unit there. Its norm is a rational square
by the unit and ideal argument in
Section~\ref{sec:octmultiallcoeff}. Thus $N_F(z)$ is a
square as well. But modulo seventeen it is $11$ times
a fourth power of a unit, a nonsquare. This finishes
the proof.
\end{proof}

\begin{corollary}\label{cor:octmultisixteen}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and
$v_2(D)\in\{13/2,7\}$ the order of $T_2$ is exactly
sixteen. At least one of $b_8,b_{24},b_{40},b_{120}$
is strictly between zero and one.
\end{corollary}
\begin{proof}
The upper bounds are Propositions~\ref{prop:octmultihigh}
and~\ref{prop:octmultiupper}. The second rotation generates
$K$ by Proposition~\ref{prop:octfortyfield}. In particular
some coefficient on a mode involving $\sqrt2$ is nonzero,
so the second mass there is positive. This is a mass at
order sixteen. The first mass there is also positive by
Propositions~\ref{prop:octmultiallcoeff} and~\ref{prop:octmultinormal}.
\end{proof}
\section{Three pairs on the last column}
\label{sec:oct60contactpair}

\begin{proposition}\label{prop:oct60contactpair}
At conductor sixty at most $166$ tuples in ten orders can occur.
\end{proposition}
\begin{proof}
Take order index $56$ in the profile of
Section~\ref{sec:oct60ynorm}. This gives six tuples, again
with $w_{12}=w_{20}=w_{60}=0$ and the four-entry condition
on both supports at five. We prove $\langle YM\rangle=0$
at twelve, so both estimates and the tangent test of that
section apply unchanged.

\smallskip
\noindent\emph{The regular orbit.}
Suppose that $Y e_{12}$ has a position meeting induction
at three. Repeat the integral-coordinate and orbit tests
of Section~\ref{sec:oct60ynorm}. The same six unit codes
occur with the same exclusion using $\Tr(s\alpha_Z)$ for
code $510$. For each tuple the nonunit possibilities consist
of eight rows with the second rotation adjoined, using one
representative for each $C$-orbit. All have $m=8$ and
\[
         c=(a,b,-a,-b),\qquad |a|=|b|=4,\quad a,b\in\Z.
\]
Thus the support of $Y e_{12}$ is one regular orbit $K'$
of the odd diagonals, entirely in the blocks of induction
at three. It consumes the whole phase-one cost at fifteen,
using four copies of a single two-row orbit.
For each odd character the second rotation attains its
full phase-one norm on $K'$. Indeed $4\mid r_j$ by
the strict valuation bound, and the norm bounds with
$\sum r_j=\pm4$ then give precisely one entry $\pm4$
and three zeroes.

\smallskip
\noindent\emph{The last column.}
Use Section~\ref{sec:oct60sixnorm}, this time with
$f(Z)=C_{Z,L}/C_{Z,0}$ on the dyadic vacuum block for
$L\in K'$. On induction $f$ takes conjugate values
$a_j\pm\mathrm i b_j$ on each pair, with $v_2(b_j)=2$
and $4\mid a_j$, since $32C_{0,A_g}$ has real part four
and odd imaginary part. With $V$ fixing each pair sum,
the same second and fourth congruences give integrality
of the four off-induction columns $D_j$ of $4W$.
These vanish on $K'$. Indeed $W e_d$ is orthogonal to
$Y e_d$ by $WY=-Y$ and $w_d=0$. For $d=12,20,60$
use proportionality on $K'$ and for the even types
use that $W$ fixes them.

Consequently run the four-column test of
Section~\ref{sec:oct60sixnorm} with phase-one cost zero
at fifteen. This leaves $74$ multisets in each of four
tuples and $232$ in each of two. In the latter all rows
have odd Gaussian norm at $c_0$. In the former the multisets
containing a row of even norm give just three multisets
of $C$-rows on forgetting the columns. Add the four
copies for $K'$ and prescribe these rows in phase one
of the test of Section~\ref{sec:oct60fourphase}, subtracting
their costs and moments first. All three choices fail.
We therefore have odd Gaussian norm throughout the support
of $D_0$.

\smallskip
\noindent\emph{The pairs.}
Suppose some label on this last support meets induction at
three. It must have code $510$. Use the odd diagonal
involution inducing $\tau$. It negates $D_0$ since $W$
fixes the pair sums. A fixed label consequently has
$\tau\alpha_Z=-\alpha_Z$, so cannot meet induction at
three. A moving label occurs together with its mate
at the same absolute coefficient.

Use the two congruences \eqref{eq:oct60tworot} at the
vacuum for the global character value of $A_\sigma$.
This is allowed by Lemma~\ref{lem:localadjacent} just
as in Lemma~\ref{lem:oct60contact}. For a unit $a$ set
\[
    P(a)=(d,d^2),\qquad d=\sigma(a)/a,
\]
reducing the first component modulo sixteen and the second
modulo $32$. Write $P(q)=(u,v)$. Since the two induction
entries of the column are $3,1$, we require
\[
        \sum_Z D_0(Z)^2 P(\alpha_Z)
                      =(-9u-\tau u,7v-\tau v).
\]
The norm budget on the left is six. Repeat each label
according to its integral weight $D_0(Z)^2$. One pair has
the form $(1+\tau)P(a)$ with code $510$. The other four
terms group into two pairs, each a sum of two fixed terms
or of the form $(1+\tau)P(a)$.

Use the same projective list modulo sixteen as above,
which suffices since squaring gains one digit. For a
fixed label use only odd powers of $x$ and require
opposite signs under $\tau$. This gives $64$ individual
fixed terms. The combined list of pair values has size
$72$. The pair of code $510$ has four possible values.
Subtracting these from the right hand sides for the
allowed $q$ of Section~\ref{sec:oct60wide} gives just
four targets. None is a sum of two values from the
list of $72$. This computation and the row tests are
in \rankfile{checks/oct60contactpair.cc}{\nolinkurl{checks/oct60contactpair.cc}}.

Thus the off-induction support of $W e_{12}$ misses
induction at three, by translation. The induction
projection is $e_{12}/2$. As $M$ preserves the blocks
at three, it follows that
\[
       -\langle YM\rangle
       =\langle Y e_{12},M W e_{12}\rangle
       =\tfrac12\langle YM\rangle .
\]
This proves the asserted vanishing, also immediate
when $Y e_{12}$ itself misses induction at three.
\end{proof}
\section{A full orbit at conductor fifteen}
\label{sec:oct60fullorbit}

\begin{proposition}\label{prop:oct60fullorbit}
At conductor sixty at most $160$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
Apply the proof of Section~\ref{sec:oct60contactpair}
to the six tuples of the same profile at order index $61$.
The four-entry condition on both supports holds again.
All checks in this proof use
\rankfile{checks/oct60fullorbit.cc}{\nolinkurl{checks/oct60fullorbit.cc}}.

\smallskip
\noindent\emph{The possible orbit.}
Suppose a position of $Y e_{12}$ meets induction at
three. At a dyadic unit $\alpha$ the list of
Section~\ref{sec:oct60ynorm} gives the codes
\[
 120,126,127,128,129,134,135,256,257,262,263,504,505,510 .
\]
By the conditions at three only $504,505,510$ are possible.
Indeed $u_2u_3$ reduces to $1-x^2\in\F_9$ modulo $s$
using $x^4+x^2-1$, and $u_1$ also reduces into $\F_9$.
On the projective list modulo sixteen for these three codes
we find
\[
  (1+\rho)\alpha\notin8\mathcal O.
\]
This excludes length four in the unit case.

Repeat the row test of Section~\ref{sec:oct60ynorm}.
We can omit all rows of positive cost at five. Indeed
the four-entry condition would require a real part
$\pm4\chi_5$ on the whole orbit. This is incompatible
with the negative sign at $\rho$ in length four, and
with the available cost in length eight. Combining with
the unit test above leaves only regular orbits $K'$.
Write $x_j=\Re c_j$ and $y_j=\Im c_j$ as before.
For each of the remaining rows with the second rotation
adjoined we have one of
\begin{enumerate}
 \item $x_{j+2}=-x_j$ and $|x_j|=4$ for every $j$,
 consuming the entire cost at fifteen,
 \item $x_j=0$ with $y_j,r_j$ both odd for some $j$.
\end{enumerate}

\smallskip
\noindent\emph{A sign vector.}
In the former case put
\[
     A=e_0+e_{A_\tau}-e_{A_\theta}-e_{A_\rho},
                   \qquad J'=2PC A.
\]
This is a sign vector $J'$ on $K'$ and vanishes elsewhere.
Indeed the entries there are $(x_0-x_2)/8$ and
$\|J'\|^2=8$ by Section~\ref{sec:oct60gram}.
With $O=S_*$ the entry $(OJ')_0$ is divisible by two
as in Section~\ref{sec:oct60regular}. More explicitly
orient the orbit by the odd diagonal translates of
one position $Z$. The sum of these signed coordinate
vectors, after applying $O$, has vacuum entry
$\sum_g O_{A_g,Z}=0$ since $OI=I$. Changing individual
signs preserves divisibility by two.
But $OJ'=2PS A$ and on every allowed residue of $q$
at this index
\[
               (1+\tau)(1-\theta)q\notin32\mathcal O.
\]
This excludes the former case.

\smallskip
\noindent\emph{The local ratio.}
In the latter case choose a position $L$ of $K'$ giving
the indicated row and put $g=\sigma^j$.
Take $f(Z)=C_{Z,L}/C_{Z,0}$ on the principal block at two.
On the induction pair $A_g,A_{g\tau}$ it has conjugate
values $a\pm\mathrm i b$ where $v_2(b)=2$.
Indeed the first value is $\mathrm i y_j/(4+\mathrm i u)$
with $u$ odd. Apply the integral second rotation of
Section~\ref{sec:oct60sixnorm} to the pair sum, fixed by $V$.
At $L$ the entry is
\[
   2\mathrm i b V_{L,A_g}
                  =2\mathrm i b\,\frac{\mathrm i r_j}{16},
\]
of valuation $-1$. This contradiction excludes the latter case.
Thus $Y e_{12}$ misses induction at three, and the two
estimates of Section~\ref{sec:oct60ynorm} finish the proof.
\end{proof}
\section{The common projection at order sixteen}
\label{sec:octmultilow}

Keep $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and take $q=32$.
Thus $v_2(D)=7-j/4$, where $j=0$ or $2$.
By Corollary~\ref{cor:octmultisixteen}, $T_2$ has order
sixteen. We give a common calculation for the two valuations.
It also provides the signed lifts used below. The indexing
by conductor and by binary character is that of
Section~\ref{sec:octmultihigh}.

\begin{proposition}\label{prop:octmultilow}
The numbers of signed lifts in the projection below, counting
also the order and the lattice $E$ there, are
$6175556$ at $j=2$ and $66135848$ at $j=0$.
\end{proposition}

\begin{proof}
Use the orders, Gram equations, vacuum equations and scales
of Sections~\ref{sec:octmultihigh} and~\ref{sec:octmultiupper}.
The fixed masses at the highest level are now
\[
     m(5)=H_5=c_5,\qquad
     m(d)=L_d=c_d\quad(d=12,60),\qquad
     m(d)=b_d\quad(8\mid d).
\]
In the last four modes $L_d=c_d=0$.
At five use $N_5=1-2L_5+H_5$. The only variables
among the $68$ coordinates which need to be retained
after substituting these equalities are the constant,
the following seventeen, and ten further signed variables:
\[
\begin{gathered}
 L_{12},H_5,L_{60},b_8,b_{24},b_{40},b_{120},\quad
 L_5,r,v,X_8,Y_8,\\
 b_{12},b_{60},N_{12},N_{60},M_5 .
\end{gathered}
\]
Indeed the remaining higher coordinates vanish by
the bounds on the rotation coefficients in
Section~\ref{sec:octmultifour}. At sixteen and thirty-two
there is no correction to the diagonal at $-1$.

Take the first seven entries in $\frac1{16}\Z$, using
the two families of rows on the highest masses and the
last diagonal test as in Section~\ref{sec:octmultihigh}.
All six $a_d$ are strictly positive by
Propositions~\ref{prop:octmultiallcoeff}
and~\ref{prop:octmultinormal}. At least one of the four
$b_d$ with $8\mid d$ is positive.
Use the loss bound
\[
  \sum_{d=5,12,60} L_d\lfloor1000/\sqrt d\rfloor\le173,
  \qquad H_5\le L_5 .
\]
Use the Gram system in triangular form in the displayed
order. The intervals are given by nonnegativity of the
masses,
\[
\begin{gathered}
 \max(r,-2r,v)\le t=(1-L_5+v)/2,\qquad
 |X_d|\le a_d,\quad |Y_d|\le b_d \quad(2\mid d),\\
 |N_d|\le2L_d\quad(d=12,60),\qquad |M_5|\le H_5.
\end{gathered}
\]
After fixing $Y_8$ apply the first $27$ linear or pure
bounds as in Section~\ref{sec:octmulticommon}.
At $b_{60}$ use the full list with the $129$ additional
pure bounds of Section~\ref{sec:octmultiupper}.
Require the possible modes of $y$ to span the character
group. Include the odd equations of
Section~\ref{sec:octmultifour} depending on the masses
and $r,v$.

\smallskip
\noindent\emph{A projection before the remaining signs.}

Write $T=\Tr/4$, $W=\sum_g gA_2$, $A'=\bigcap_g gA_2$,
$\beta=128p$. Use the lattice
\[
             \beta A'=\{z\in\mathcal O:T(zW)\subset32\Z_2\}.
\]
Divide it by $\rho^j$ and then by a member of residue one
to recover $A'$. Intersect $A'$ with the last diagonal
condition on a central dimension, as in
Section~\ref{sec:octmultiupper}. Apply the stable
integrality and adjacent tests there, including all
translates, at $4,8,16$. These use only the coefficients
already fixed. As there, use the adjacent congruences on
a lattice only if the linear conditions have given an order.
Enlarge by $32\mathcal O$ and take the generated
$\Z_2$-algebra $R_0$. It contains all the central
dimensions.

For each permitted unit residue $z$ of $\beta/\rho^j$
modulo sixteen passing the initial odd equations, up to
odd scalar, take
\[
     u=\rho^j z(1+y),\qquad
     y\in 16\mathcal O/(16\mathcal O\cap R_0),
     \qquad \Lambda=uR_0 .
\]
This includes every possibility for $\beta R_0$
modulo $32$. Indeed the lifts of a unit differ by factors
$1+16a$, and $1+y$ and $1+y'$ differ by a unit
factor of $R_0$ if $y-y'\in R_0$ and both are in
$16\mathcal O$.
Require $g(u)\in\Lambda$ for every $g$ and put
\[
             E=\{x\in\mathcal O:T(x\Lambda)\subset32\Z_2\}.
\]
Require $W\subset E$, and impose $T(\beta E)\subset32\Z_2$
in the linear system. The first conditions hold since
$g(\beta)/\beta$ is a central dimension, $R_0$ is
stable under $G$, and $R_0\subset A'$. We count distinct
lattices only. The pairing $T(xy)$ is perfect on
$\mathcal O$ at two by the different, so $E$ determines
$\Lambda$ modulo $32$.

With $C=S_2$ use $Cw(E)$ in the additional Gram tests
of Section~\ref{sec:octmultifivepair}. Pair this column
with itself and with the integral columns from $A_2$,
using four of the latter at twist one and two on the
other phases. In addition, impose
$T(\gamma E),T(\gamma' E)\subset32\Z_2$ for the two
coefficients of Section~\ref{sec:octmultiupper}.
These conditions also hold with the factor $\rho^2$
in $\beta$, by the same unramified retraction.
They are linear conditions in the $X_d$. To implement
them with the power basis numerators of
Section~\ref{sec:octmultinext}, use the two combinations
$\phi a+(1-\phi)\tau b$ and $a+\tau b$ of the two
numerators, with $\tau=4$ in $G$. Before dividing by
eight work modulo $256$.

Triangular elimination with these extra equations gives
the projected data in the next table. For the lifts take
in turn the $X_d$ and then the $Y_d$ at
$d=12,24,40,60,120$ in each case.
The counts, prior to imposing any further equations on
these restored entries, are
\[
\begin{array}{l|rr}
 &j=2&j=0\\ \hline
 \text{orders}&7418&6484\\
 \text{after the initial odd test}&5404&2985\\
 \text{seven highest masses}&905728&1542560\\
 \text{after the last diagonal test}&303925&812182\\
 \text{through }b_{60}\text{ before the full real tests}&3365530&31221897\\
 \text{after these tests}&105514&529525\\
 \text{through }M_5&60811&342500\\
 \text{with a possible lattice}&57068&264137\\
 \text{projections including }E&43354&234219\\
 \text{through the }X_d&2922448&25679040\\
 \text{through the }Y_d&6175556&66135848\\
 \text{projections having a signed lift}&19722&114176
\end{array}
\]
The verifier is \rankfile{checks/octmultilow.cc}{\nolinkurl{checks/octmultilow.cc}},
with the same compilation as for the projection of
Section~\ref{sec:octmultiupper} and the data files
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}, \rankfile{checks/octmultitop.txt}{\nolinkurl{checks/octmultitop.txt}},
\rankfile{checks/octmultihigh.txt}{\nolinkurl{checks/octmultihigh.txt}} and \rankfile{checks/octmultiupper.txt}{\nolinkurl{checks/octmultiupper.txt}}.
\end{proof}

\subsection{Tests on a signed lift}

For use below we specify the additional operations in
the \rankfile{checks/octmultilow.cc}{verifier} on an individual lift.
Apply the remaining odd linear equations and the stable
tests with the local ratios and their adjacent congruences,
as in Section~\ref{sec:octmultifour}. Repeat the calculation
of $R_0$ with all powers $1,2,4,8,16$ now available,
including the adjacent tests, and intersect the resulting
order with $R_0$. Write $R$ for this intersection.
Here the test at one uses $C$ on the stable span by
the same upper triangular conjugation as in
Section~\ref{sec:octmultifour}.

Now $\gamma R=\beta R$. In fact $\gamma/\beta\in R$
by the retraction and is a unit by its leading residue,
as in Section~\ref{sec:octmulticommon} when $j=2$
and Section~\ref{sec:octmultiupper} when $j=0$.
For $\Lambda$ take $\gamma R$ and for $E$ its trace
dual at $32$. Check $\gamma',g(\gamma)\in\Lambda$
and verify that the trace dual contains the initial $E$.
Check the linear condition on $\beta$ and the additional
Gram tests. Finally use the closed linear functionals and
the resulting equations on $\beta$ as in
Section~\ref{sec:octmultifour}.%

\section{Separating the common support from induction at three}
\label{sec:octmultiwave}

Assume that $K=\Q(\sqrt2,\sqrt3,\sqrt5)$, $v_2(D)=13/2$
and the only nonzero masses at sixteen are
$b_{24}=b_{120}=1/2$. Put $C=S_2$, let $P$ project to
dyadic twist one and use binary indices $i$ on the
signed induction vectors $W_i$.
By Proposition~\ref{prop:octmulticommon},
$U_i=CT_2^8 C^{-1}W_i$, $i=3,7$, have a common
support $\mathcal U$ of size eight.
We say that a label meets induction at three if it belongs
to a geometric block there containing an induction label.

\begin{proposition}\label{prop:octmultiwave}
Every $Z\in\mathcal U$ with dimension a unit at two
misses induction at three. Only the following profiles
remain. In the first five columns the scale is sixteen.
\[
\begin{array}{rrr|rr|r}
 b_{12}&b_{60}&X_8&r&v&1000c\\\hline
 4& 8&0&-8&16&430\\
 6& 6&0&-8&16&560\\
 8& 0&0&-8&16&530\\
 2&14&4&-8&16&580\\
 4& 8&4&-8&16&390\\
 8& 0&4&-8&16&475\\
 4&12&0&-6&16&610\\
 8& 0&0&-6&16&600\\
 4&12&4&-6&16&560
\end{array}
\]
In particular, on the subset $\mathcal U'$ of the stated
unit dimensions, the row coordinates of
Section~\ref{sec:octmultifour} satisfy
\[
       \sum_{Z\in\mathcal U'} x_8(Z)^2
               <8192\big(1-X_8^2-9c^2/4\big).
\]
\end{proposition}

\begin{proof}
The calculation uses \rankfile{checks/octmultiwave.cc}{\nolinkurl{checks/octmultiwave.cc}}
and \rankfile{checks/octmultiwavebound.py}{\nolinkurl{checks/octmultiwavebound.py}}. In
Section~\ref{sec:octmultilow} take the projections with
a signed lift and the indicated masses at sixteen.
There are $954$ projections with $623$ lattices $E$ and
$1054194$ signed lifts. In the notation of that section
$L_5=N_{12}=N_{60}=M_5=0$, so $2t=1+v$.
Besides the nine displayed rows, there are six profiles
\[
\begin{gathered}
 (4,8,0,-6,12),\quad(8,0,0,-6,12),\quad(4,8,0,-6,16),\\
 (8,4,0,-6,16),\quad(8,4,-4,-4,16),\quad(6,10,0,-4,16).
\end{gathered}
\]
We exclude these six below. The nine rows have $804$
projections and $1022750$ lifts, before the additional
tests on individual lifts.

\smallskip
\noindent\emph{Two real inequalities.}
Write $p_i'=\widehat p_i$ in binary notation and
$B_i$ for the upper bound of \eqref{eq:mfpsquare}.
Put $e=W_2/\sqrt8$, $b=PCW_2$, $X=X_8$.
Here $a_8=1$ so $\|b\|=1$ and the induction projection
of $b$ is $Xe$. For the nine rows we have
\begin{equation}\label{eq:octmultiwave}
 (p_4')^2+(p_3'+p_7')^2>B_4,\qquad
            -\langle b-Xe,S_3 e\rangle>c .
\end{equation}
For the second inequality use the joint resolution
of Section~\ref{sec:octmultibase} at eight.
On the first dyadic mass let $s=\pm1$ be the endpoint
of the normalized Weyl contraction. The masses of
these two endpoints are $(1\pm X)/2$.
For $j'$ the Weyl coordinate at three, the inner
product is the average of $(s-X)j'$. This identity
uses just the first moment of the dyadic contraction
on each odd spectral subspace, and is therefore
preserved by splitting between the two endpoints.

Here are the details of the rational bounds. Use the
lists and endpoint comparisons of Section~\ref{sec:octmultifivepair}.
The first test has weights $x_0,y_0,1$ on $p_0,y_0,z_0$
and gives $z_0>l+2^{-440}$. In the second use
$x,y,h,w$ on $p_0,y_0,z_0,E_*$, with $w\ge0$ and the
seven tangencies to the energy as there. For the
six excluded profiles use this expression alone. For
the nine other profiles add, before division by eight,
one of
\[
\begin{split}
 &-2u p'_4-2v'(p'_3+p'_7)-u^2-(v')^2-B_4,\\
 &-\langle b-Xe,S_3e\rangle-c .
\end{split}
\]
Each is nonpositive under failure of the corresponding
inequality, by completing squares for the first.
Here $B_4$ uses the squared first endpoint coordinate
divided by five on each piece. The resulting minimum
exceeds
\[
          8\big(w(7-30z-12\sqrt{z(1-6z)})+hz\big)
\]
at both endpoints $l,1/7$, by more than $10^{-6}$
before division by eight. The rows in the \rankfile{checks/octmultiwavebound.py}{verifier}
give the profile, $4x_0,4y_0,10^4l$, the test number
$-1,4,0$ for no addition, the first or the second
addition, and $x,y,h,w$, the seven tangencies and
$u,v'$ on scale $10^5$.

\smallskip
\noindent\emph{The signature at a contact.}
Suppose $Z\in\mathcal U'$ meets induction at three.
Write $\alpha=128p_Z$ and $\beta=128p$.
Both have valuation $1/2$ at two. They satisfy
\[
           T(\alpha E),\ T(\beta E)\subset32\Z_2
\]
by the inclusion of all central dimensions in $R_0$.
Divide each by $\rho^2$ and take the residue-one
lists modulo sixteen obtained from the trace lattices
as in Section~\ref{sec:octmultisix}. Use $2E$ in the
kernel calculation there. For $\beta$ allow all eight
binary modes, for $\alpha$ just the seven nonconstant
ones by trace zero. Apply the respective projective
unit and odd tests there. At three require agreement
of the two codes from Section~\ref{sec:octmultifivecontact},
using $\rho^6$ for the cube of the restored factor.
Across the $623$ lattices, $175$ allow a match.
The only possible signature of $\alpha$, up to overall
sign, is $\eta_4$.

Put $a_i=\sum_g\eta_i(g)g(p_Z)$. Suppose the
diagonal orbit of $Z$ has size eight. It then exhausts
$\mathcal U$. The two identities from the vacuum row
of $SU_i=T_2^8SW_i$ give $|a_i|=|p'_i|$ for $i=3,7$.
Indeed the signed translations multiply the entries
of $U_i$ by $\eta_i$ and the common absolute entries
are one. Now
\[
           |a_3|+|a_7|\le |a_4|.
\]
In fact $|a_4|$ is the sum of all absolute values
of the conjugates of $p_Z$. They have equal total
absolute value on $\eta_4=1,-1$ by trace zero,
and each of $a_3\pm a_7$ uses only one of the two halves.
But $(p'_4)^2+a_4^2\le B_4$ by \eqref{eq:mfpsquare}.
This contradicts \eqref{eq:octmultiwave}.

For an orbit shorter than eight the only possible modes
of $\alpha$ are $3,4,7$. Indeed for each nonzero $a_i$,
its values on the orbit, up to a common factor, transform
as $\eta_{i+4}$ on the underlying labels, with addition
in the binary group. This uses the signature just found.
The two columns $U_3,U_7$ transform as $\eta_7,\eta_3$
there. Any further independent character gives eight
distinct positions. Thus use just the three modes in
the same kernel calculation for $\alpha$. Among the
nine profiles this leaves only three projections, at
order indices $6599,6778,7016$ in the eighth row.
Take the individual lifts of these projections as in
Section~\ref{sec:octmultilow}. There are $204$ choices
through the $X_d$, then $612$ through the $Y_d$.
The remaining odd equations leave $276$ and the stable
tests leave $92$. After the new lattice tests $56$
remain, also passing the closed functionals. Repeat the
three-mode calculation with this new $E$. There are no
matches, proving the first assertion.

Finally the compression of $S_3$ to the upper and
diagonal invariants at three has spectrum in $[-1/3,1]$.
Subtracting $1/3$ gives norm at most $2/3$.
The vector $e$ is in this invariant space. So is
$b-Xe$, since the dyadic operators commute with the
factor at three. The projection of $(S_3-1/3)e$ to
this space is supported on the blocks meeting induction.
Indeed the upper projection is diagonal and the
diagonals permute these blocks. Thus by
\eqref{eq:octmultiwave} the squared norm of $b-Xe$
on the blocks meeting induction exceeds $9c^2/4$.
Its full squared norm is $1-X^2$ and its entries
on $\mathcal U'$ are $x_8(Z)/(32\sqrt8)$. This proves
the last bound.
\end{proof}
\section{Further real bounds at dyadic order sixteen}
\label{sec:octmultilight}

For the two valuations of Section~\ref{sec:octmultilow},
we collect some further applications of the same energy bound.
Keep the projections having at least one signed lift.
For this calculation two projections use the same data
if they agree on
\[
      (a_d,b_d)_{2\mid d},\qquad X_8,Y_8,r,v,t .
\]
In particular $H_5,N_{12},N_{60},M_5$ are immaterial here.

\begin{lemma}\label{lem:octmultilight}
The following counts result from the further real tests.
The last column counts all signed lifts before the
additional tests on individual lifts.
\[
\begin{array}{c|rr|rrr}
  &\multicolumn{2}{c|}{\text{distinct data}}
   &\multicolumn{3}{c}{\text{remaining}}\\
 j&\text{before}&\text{after}&\text{orders}&
              \text{projections}&\text{lifts}\\ \hline
 2&549&400&1728&14670&4754081\\
 0&2903&2064&1340&81166&47980930
\end{array}
\]
\end{lemma}

\begin{proof}
Use the ten intervals of Section~\ref{sec:octmultihigh}
and the bounds through Section~\ref{sec:octmultilow}.
For each of the $323$ further rows in
\rankfile{checks/octmultilight.txt}{\nolinkurl{checks/octmultilight.txt}}, use the same
pure bound. In detail, read the first three entries
on scale $10^6$ as $x,y,t'$ and the seven remaining
entries in binary order on scale $10^4$ as $r_i$.
Insert $A_i=-r_i^2$, $B_i=2r_i$, $h=0$, $t=t'$
in~\eqref{eq:octdual}, using the lists of
Section~\ref{sec:octmultibase} as before. This bounds
$E_*+t'z_0$ from below since
$2r_i y_i-r_i^2p_i\le y_i^2/p_i$.
Compare with~\eqref{eq:octpure} at both endpoints
of each interval. Keep a projection if at least one
interval remains after all rows. This calculation uses
\rankfile{checks/octmultilight.cc}{\nolinkurl{checks/octmultilight.cc}} with the integer
rounding of Section~\ref{sec:octmultihigh}. It can
also take the two projection lists directly from
\rankfile{checks/octmultilow.cc}{\nolinkurl{checks/octmultilow.cc}}.
\end{proof}
\section{Two orthogonal columns on a transitive orbit}
\label{sec:oct60transitive}

\begin{proposition}\label{prop:oct60transitive}
At conductor sixty at most $152$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
In Section~\ref{sec:oct60ynorm} take order index $32$
and $|s_{20}|=1/4$. There are eight tuples, again with
$w_{12}=w_{20}=w_{60}=0$ and the four-entry condition on
both supports at five. We show that $Y e_{12}$ misses
induction at three.

\smallskip
\noindent\emph{Restriction to an orbit.}
Suppose there is contact on an orbit $K'$ of length $m$.
Use the notation and row list of Section~\ref{sec:oct60ynorm}.
For each of the odd types $d$ let $f_d$ be the off-induction
part of $PCe_d$. We have
\[
 \frac{\|f_d|_{K'}\|^2}{\|f_d\|^2}
       +\frac{\|(Y e_d)|_{K'}\|^2}{\|Y e_d\|^2}\le1 .
\]
Indeed $PCe_d$ and $Y e_d$ are orthogonal by $W$,
and $Y e_d$ has no induction part. The restrictions
transform by the same character on a transitive signed
orbit, so the inequality is Bessel's. The first fraction
is just the fraction of the phase-one off-induction cost
used at $d$. The second fractions, in order $12,20,60$,
are $m/128$ times $p_0(r)^2,p_2(r)^2+p_3(r)^2,p_1(r)^2$.

Omit the rows of positive cost at five as in
Section~\ref{sec:oct60fullorbit}. The six unit codes and
their exclusion are as in Section~\ref{sec:oct60ynorm}.
For the remaining rows the inequality gives $m=8$, with
the following two possibilities.
\begin{enumerate}
\item All $c_j$ are real of modulus four. Exactly one
$r_j$ has modulus four and the others vanish.
\item $v_2(c_0)=1$, the orbit uses the entire phase-one
off-induction cost at twenty and $|p_1(r)|=4$.
\end{enumerate}
These checks are in \rankfile{checks/oct60transitive.cc}{\nolinkurl{checks/oct60transitive.cc}}.

\smallskip
\noindent\emph{The real row.}
Put $P_-=(1-W)/2$. The vector $-8\mathrm i V P_-e_0$
has squared norm eight and on $K'$ has entries $r_0/2$
by Section~\ref{sec:oct60gram}. Thus it equals
$2(e_Z-e_{Z'})$ on choosing the signs of these two
coordinates to give $32 C_{Z,0}=32 C_{Z',0}=4$
and ordering them suitably. Indeed the diagonal $D_2(-1)$
fixes the real entries of the vacuum column of $C$
and negates this vector, since $P_-$ kills the
$\tau$-even induction modes. More generally $D_2(b)$
for $b\equiv1\bmod4$ fixes both labels with positive signs.
It fixes the two indicated columns, since it fixes the vacuum
and $b^2\equiv1\bmod8$ on the twists occurring in $Ce_0$.
Consequently $C_{X,Z}\in\Q(\mathrm i)$ by dyadic Galois
action and $C_{X,Z'}=\overline{C_{X,Z}}$.

For $T_2(X)$ primitive of order eight write
$32 C_{X,0}=\mathrm i y$. The rows give $y\in\Z$ and
$|y|\le3$. Applying $C$ to the above identity and using
$CV=T_2^2 C^{-1}$ gives
\[
               \Im(8 C_{X,Z})=\pm y/2 .
\]
For $y\ne0$, $8 C_{X,Z}$ is the local ratio at $Z$
for the column $X$, up to sign. Thus it is integral at
two by Lemma~\ref{lem:localrotation} and lies in $\Z[\mathrm i]$
by integrality away from two. This gives $|y|=2$.
The same ratio at the vacuum vanishes in the residue field,
so it does also at $Z$. Hence $\Re(8 C_{X,Z})$ is odd.
The total primitive mass in $Ce_0$ is $1/8$, so there are
$32$ such positions. They already contribute at least
$32\cdot2/64=1$ to the squared norm of $Ce_Z$, impossible
since its vacuum entry is nonzero.

\smallskip
\noindent\emph{The remaining row.}
Both $Y e_{12}$ and $Y e_{60}$ are supported on $K'$.
Thus $W e_{12}$ and $W e_{60}$ vanish there, by
orthogonality and proportionality as above.
For $e=e_{20}$ we have $\langle e,We\rangle=1/2$.
As $WPCe=PCe$, we obtain
\[
 |\langle f_{20},We\rangle|=|s_{20}|/2=1/8,\qquad
 \|f_{20}\|^2=3/16-1/16=1/8 .
\]
Here $f_{20}$ is supported on $K'$, so proportionality
gives $\|(We)|_{K'}\|^2=1/8$.

At a position of $K'$ the four entries of $8W$ on the
powers of $\sigma$ are rational integers. Indeed use
Lemma~\ref{lem:localadjoint} as in
Section~\ref{sec:oct60period}, since $v_2(C_{Z,0})=-4$.
The other four are their negatives. The two vanishings
just proved force the first four to be $(a,b,-a,-b)$.
Thus the squared norm just computed is $(a^2+b^2)/4$,
a contradiction. This proves the separation, and the
two estimates of Section~\ref{sec:oct60ynorm} apply.
\end{proof}
\section{A first moment test at dyadic order sixteen}
\label{sec:octmultisparse}

Continue with both valuations and the lists of
Lemma~\ref{lem:octmultilight}. In particular the lattice
$E$ here is the one obtained before restoring the last
ten signs.

\begin{lemma}\label{lem:octmultisparse}
The following counts remain after the moment test below.
\[
\begin{array}{c|rrrr}
 j&\text{lattices }E&\text{orders}&\text{projections}&
                       \text{signed lifts}\\ \hline
 2&1736&1679&14151&4692725\\
 0&1095&1105&58045&32116374
\end{array}
\]
\end{lemma}

\begin{proof}
Use $\Lambda=\beta R_0$ and the perfect pairing of
Section~\ref{sec:octmultilow}. All the
$\alpha_Y=128p_Y$ belong to $\Lambda$ since
$\alpha_Y/\beta$ is a central dimension.
Compute the radical sections of $\Lambda$ by the
kernel calculation of Section~\ref{sec:octmultisix}
with $2E$ and target $64$.
Off induction use the trace-zero section. The first
possible valuation $v_\pi(\alpha_Y)$ is $j$. Here
$\alpha_Y/\rho^j$ has residue one since the order
has residue field $\F_2$ and $\beta/\rho^j$ has
residue one. Apply the projective tests at sixteen
of Section~\ref{sec:octmultisix} with nonconstant
signature.

If there is a possible class at this first valuation,
retain the lattice. Otherwise apply the moment test
\eqref{eq:octsixmom} at modulus $2^{14}$ as in
Section~\ref{sec:octmultiupper}. On induction take
$T(\beta)\equiv32\pmod{64}$ and the projective
tests at sixteen on $\beta/\rho^j$. On the
higher-dimensional radical sections off induction
start at $n=j+1$, using the same finite difference
calculation with $14$ in place of $16$. Use the
single-radical generator as before. Count the constant
as the first word. The counts of lattices are
\[
\begin{array}{c|r|r|rr|r}
& &\text{possible} &\multicolumn{2}{c|}{\text{excluded at}}&
 \text{other}\\
 j&\text{initial}& n=j&109&377&\text{survivors}\\ \hline
 2&1807&1680&59&12&56\\
 0&1372&1047&240&37&48
\end{array}
\]
Here the exclusions in the column headed $377$ are
additional to those at $109$. The verifier is
\rankfile{checks/octmultisparse.cc}{\nolinkurl{checks/octmultisparse.cc}}. It can run
directly on the records of
\rankfile{checks/octmultilight.cc}{\nolinkurl{checks/octmultilight.cc}}.
\end{proof}
\section{The last involution at two scales}
\label{sec:oct60doublebudget}

\begin{proposition}\label{prop:oct60doublebudget}
At conductor sixty at most $148$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
Take the other four tuples of order index $32$ in the
profile of Section~\ref{sec:oct60ynorm}. Now $s_{20}=0$.
The four-entry condition at five holds on both supports.
Suppose $\langle YM\rangle\ne0$ at twelve. Then both
$Y e_{12}$ and the off-induction part of $W e_{12}$
must meet induction at three, by the last argument of
Section~\ref{sec:oct60contactpair}.

\smallskip
\noindent\emph{The two supports.}
Repeat Section~\ref{sec:oct60transitive} for a position
of $Y e_{12}$ meeting induction at three. The unit and
real cases are unchanged, and the remaining rows again
have $m=8$, $v_2(c_0)=1$, $|p_1(r)|=4$.
The orbit $K'$ uses $256$ of the cost $384$ at twenty.
As before $W e_{12}$ and $W e_{60}$ vanish on $K'$.
Now $f_{20}$ is orthogonal to $W e_{20}-e_{20}/2$ since
$s_{20}=0$. Thus by the same Bessel inequality
\[
                 \|(W e_{20})|_{K'}\|^2
                           \le (1-256/384)(1-1/4)=1/4 .
\]
Consequently on a row of $K'$ the four entries
$8W_{Z,A_{\sigma^j}}$ are $(a,b,-a,-b)$ with
$a^2+b^2\le1$. In particular if $4W$ has integral
columns on induction, they vanish on $K'$.

For the other support use the size test of
Section~\ref{sec:oct60period}. A position of
$W e_{12}$ off induction meeting induction at three
requires an orbit of at least eight positions, or
four with $\rho$ acting negatively. In the latter
case $c_0$ has even Gaussian norm since code $510$
is the only possibility for a unit, and has sign
$\chi_5$.

\smallskip
\noindent\emph{Scale four.}
Assume first the stated integrality of $4W$.
Run the test of Section~\ref{sec:oct60sixnorm}
after subtracting $256$ from the cost at twenty.
For the size test use the multiplicity of each signed
row orbit of $(c,D)$ times its length, requiring
$\sum_j D_j\ne0$ on the chosen orbit. For size four
require also $c_{j+2}=-\overline c_j$ and
$D_{j+2}=D_j$. This leaves $65$ of $128$ multisets
per tuple. All have the full cost at five still
available. The four entries there need at least
$64$ in the sum of costs at twelve and sixty,
leaving five multisets per tuple.

All rows have odd Gaussian norm at $c_0$.
Subtract the two tests of Section~\ref{sec:oct60contactpair}
at $(0,A_\theta)$ from those at $(0,0)$, so that we need
\[
    \sum_Z D_0(Z)(D_0(Z)-D_2(Z))P(\alpha_Z)
                       =(-9u-\tau u,7v-\tau v)
\]
in that notation. Each multiset has exactly two terms
of weight one, interchanged by $\tau$ on the required
size-eight orbit, and two of weight two, interchanged
by $\theta$ on a size-four orbit. Indeed the former
orbit is the only candidate for the size test and
the latter has four distinct rows with $\theta$
moving the two indicated rows. All other weights vanish.
Thus the first pair gives $(1+\tau)P(a)$ with code
$510$, and the second $2(1+\theta)P(b)$. On the same
projective lists modulo sixteen the four targets after
subtracting the first pair are disjoint from the four
possible second pairs.

\smallskip
\noindent\emph{Scale eight.}
Otherwise let $L$ be any label in the principal dyadic
block and put $f(Z)=C_{Z,L}/C_{Z,0}$ there. The values
on the induction pairs are $a_j\pm\mathrm i b_j$, with
\[
      b_j=\frac{4 y_j-u_j x_j}{16+u_j^2},\qquad
      32 C_{L,A_{\sigma^j}}=x_j+\mathrm i y_j,\quad
      32 C_{0,A_{\sigma^j}}=4+\mathrm i u_j,\quad u_j\text{ odd}.
\]
Here $V$ fixes each pair sum. Thus as in
Section~\ref{sec:oct60sixnorm}, $b_jW_{Z,A_{\sigma^j}}$
is integral at two for every off-induction $Z$.
One $v_2(b_j)\le2$ suffices for scale four by translation.
We therefore require $x_j\equiv4y_j\bmod8$ at every
phase. On $K'$ this leaves just the signed translates
of $c=2\mathrm i(1,1,-1,-1)$, giving $v_2(b_j)=3$.
So $\gamma_j=8W_{Z,A_{\sigma^j}}$ is integral.

We have $\gamma_j\equiv\gamma_{j+2}\bmod2$.
For a translate $a$ of an order basis element, put
$h=\theta(a^4)$. Directly on this order,
$a-\tau a\in8\mathcal O$, $h-\tau h\in64\mathcal O$
and $h+\tau h$ is fixed modulo sixteen by $\sigma$.
Thus $C(h)$ is even off induction on phase one since
$4\mid x_j$ and $\sum x_j=0$. Add the two fourth
congruences of Section~\ref{sec:oct60gram} as in
Section~\ref{sec:oct60period}. The even part gives zero
off induction since $W$ fixes it, so we obtain
\[
                  \sum_j\gamma_j\sigma^j(a-\tau a)
                              \equiv0\bmod16\mathcal O .
\]
Testing the sixteen parity vectors gives the assertion.

On the shortened lists apply the joint test at five and
fifteen of Section~\ref{sec:oct60fiveorbit}. For each
tuple there are $42$ phase-one choices there. Completing
the other costs exactly and requiring four copies of the
two-row orbit for $K'$ gives $58$ multisets. On each
adjoin the $\gamma_j\in[-4,4]$ up to signed translation
as at scale four. Use the parity just obtained, the bound
on $K'$ and $v_2(\gamma_j)>v_2(c_0)-2$ by
Lemma~\ref{lem:localadjoint}. For repeated rows allow
grouping to eight positions for $K'$ and to four or
eight for the size test. On a group of size $m$ the
four quantities
\[
  \sum_j\gamma_j^2,\quad p_0(\gamma)^2,\quad
  p_1(\gamma)^2,\quad p_2(\gamma)^2+p_3(\gamma)^2
\]
are at most $96/m$ by the column norms and the norms
on the three odd types. Match the congruences used
in the first step of Section~\ref{sec:oct60sixnorm},
now with weight $24$, mixed sums $4\Im c_j(0)$ and
moduli $64,128$ for the two rotations. More precisely
group the choices by their underlying $C$-orbit, split
these groups into two lists and match complementary
sums modulo $256$ after scaling the rotation residues.
No match satisfies the size test. The checks are in
\rankfile{checks/oct60doublebudget.cc}{\nolinkurl{checks/oct60doublebudget.cc}}. This gives
$\langle YM\rangle=0$, as needed for the two estimates
of Section~\ref{sec:oct60ynorm}.
\end{proof}
\section{An orbit test at dyadic valuation seven}
\label{sec:octmultiedge}

Take $j=0$ in Section~\ref{sec:octmultisparse}.
We use binary subscripts on the signs $\chi_k$ and their
induction columns $W_k$. Use conductors on the masses
and on $X_d,Y_d$.
Assume in this section that $a_d+b_d=1$ at each even
conductor and $2t-v=1$. Among $8,24,40,120$ take just
two positive $b_d$, each $1/2$, of binary indices
$2,l$ with $l=3,6$ or $7$.
Write
\[
 H=\ker(\chi_2\chi_l),\qquad
 C=S_2,\quad V=CT_2^8C^{-1},\quad U_i=VW_i
                                      \quad(i=2,l).
\]
Keep the formula for $V$ on induction in
Section~\ref{sec:octmulticommon}. In particular the
$U_i$ are supported off induction at twist one.

\subsection{A primitive entry on the mode of conductor eight}

\begin{lemma}\label{lem:octmultiedgepure}
Suppose $Y_8=-1/2$ and
\[
        -\widehat y_8>
        \begin{cases} .1474&l=7,\\ 1/4&l=3,6 .\end{cases}
\]
There is a label $T'$ in the geometric vacuum block at two,
of primitive dyadic twist, fixed by all the odd local
groups, with $(S W_2)_{T'}=8p_{T'}\ne0$.
\end{lemma}
\begin{proof}
Use just the phases of indices $3,5$ at order sixteen
and odd twist one. As in Section~\ref{sec:octmultifivecontact},
put
\[
 v=\sqrt2 C W_2,\quad w=\omega\sqrt2 C W_l,\qquad
 s=\sqrt2 S W_2,\quad t'=\sqrt{2F} S W_l
\]
on these positions, with $F=3,5,15$ respectively and
$\omega=1$ at $F=5$, $\omega=\mathrm i$ otherwise.
Write $t'$ as $u$ in this proof. All four columns
are rational and $v,w$ are dyadic.
The phase norms and the formula for the second moment give
\[
 \|v\|^2=4,\quad \|u\|^2\le\|w\|^2\le4,
 \qquad -\sqrt8\widehat y_8=\langle v,s\rangle/4.
\]
For $F=3,15$ we have $\|w\|^2=2$ as the two
phases have opposite signs for the dyadic type of $W_l$.
Indeed the squared norms of $v$ at phases $1,7$ vanish
by $Y_8=-1/2$. The bound for $u$ uses the norm
of the odd Weyl compression on this type.

At an entry with $v\ne0$ write
\[
         8\sqrt2 c_Z=v+w/\omega,\qquad
         8\sqrt2 p_Z=s+u/\sqrt F .
\]
The local entry is nonzero, since on induction all
nonzero local columns have this same block and
$C_{Z,A_g}/c_Z$ is a unit for every $g$.
The two expressions have the same dyadic valuation
by Lemma~\ref{lem:localentry}. Also $v+w/\omega$
and $v-w/\omega$ have the same valuation by translating
the induction column.

Assume there is no $T'$ as in the assertion.
If $u=0$, the valuation of $s$ is at most that of $v$.
Indeed for $\omega=1$ equality of the valuations of
the two sign choices rules out $v_2(v)=v_2(w)$,
and for $\omega=\mathrm i$ that equality would give
a nonintegral valuation for $s$.
Integrality of $1/p_Z$ gives $|s|=2^{v_2(s)}/m$
with $m$ a positive odd integer. If $m=1$, every
odd block of $Z$ is a singleton as $p_Z$ is a unit
at each odd prime. The odd twists are one, so the
odd groups fix $Z$, giving $Z=T'$. Thus
$|s|\le |v|/3$ on these entries.

If $su\ne0$, the quotient
$(\sqrt F s+u)/(\sqrt F s-u)$ is a norm-one unit
in $\Q(\sqrt F)$ by the invariant ideal property.
Writing $a$ for its rational part gives
$u^2/s^2=F(a-1)/(a+1)$. At $F=3,15$ we have
$|a|\ge2,4$ respectively by the norm equation, whence
$|u|\ge |s|,3|s|$ respectively.
At $F=5$, either $|u|\ge5|s|/3$ or $a=3/2$
and $|u|=|s|$, again by the norm equation.
In the latter case $v_2(s)+1=v_2(v+w)\le v_2(v)$.
Since $1/p_Z=2\sqrt2(5\mp\sqrt5)/s$ is integral,
the numerator of $s$ has no odd prime divisor.
Thus $|s|\le |v|/2$ in this case.

Let $A$ be the fraction of $\|v\|^2$ at $u=0$,
including also the last exceptional case at $F=5$.
Cauchy--Schwarz gives
\[
 -\sqrt8\widehat y_8\le
 \begin{cases}
 A/3+\sqrt{(1-A)/2}\le 1/\sqrt2 & F=3,\\
 A/2+(3/5)\sqrt{1-A}\le 17/25 & F=5,\\
 (A+\sqrt{1-A})/3\le 5/12& F=15 .
 \end{cases}
\]
Each contradicts the hypothesis.
\end{proof}

\subsection{An evenness criterion}

For an off-induction row $Z$ in the support of $U_2$
use $x_d,z_d,u_d$ of Section~\ref{sec:octmultifour}
at $q=32$. Thus $u_8=64 U_2(Z)$.
The signed row orbit counts the translates of this
tuple up to simultaneous sign. Call $Z$ odd if
$\alpha_Z=128p_Z$ is a unit at two. Set $\beta=128p$
and $J_2(b)=4[\sqrt2]b$ in the radical basis.

\begin{lemma}\label{lem:octmultiedge}
The following conditions together are impossible.
\begin{enumerate}
\item $v_3(J_2(\beta))=v_3(\beta)\in\Z$.
Every odd off-induction label has signature
$\pm\chi_k$ for $k=1,4$ or $5$ and has
$v_3(J_2(\alpha_Z))>v_3(\beta)$.
\item For $f_g=g(h(\beta)/\beta)$, at every $h\in G$,
\[
              2f_0-\tfrac14\sum_{g\in H} f_g
                                  \equiv\chi_4(h)\pmod4 .
\]
\item The column $U_2$ is integral. It is even on
every row which is not odd and has signed row orbit
of size at most four.
\item Either this evenness holds for all rows which
are not odd, or Lemma~\ref{lem:octmultiedgepure}
provides $T'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The vacuum row of $S U_2=T_2^8 S W_2$ gives
\[
            \sum_Z U_2(Z)J_2(\alpha_Z)=8J_2(\beta).
\]
In particular some $Z$ in the support is not odd.
If there is such a position with $U_2(Z)$ odd,
the signed row orbit has size eight. It then
exhausts the squared norm eight of $U_2$, with all
entries of absolute value one. Use $T'$ as in the
fourth condition. As in Section~\ref{sec:octmultiupper},
$S_{T',Z}/p_{T'}$ belongs to $\Z[\sqrt2]$.
Indeed the diagonal kernel on the binary group fixes
each position of this orbit, with sign positive on
each of these nonzero rows. Also the odd groups fix
$T'$. Summing the eight translates in
$(S U_2)_{T'}=-8p_{T'}$ now gives constant coefficient
$\pm1$ in this integer. This contradicts reduction at
two on the vacuum block since $d_Z$ is a nonunit.

There must therefore be one or two positions with
absolute entry two. A single one is self-dual since
duality fixes $U_2$, and has indicator $\pm1$.
The rest of the support then consists of odd labels.
Each of their actual diagonal orbits contributes zero
to $\langle U_2,\boldsymbol\nu\rangle$, where
$\boldsymbol\nu$ is the second indicator column.
In fact the indicator is constant on each orbit by
Corollary~\ref{cor:rotationparity}, and the signs of
$U_2$ there transform by $\chi_2\chi_k$ by the
signature condition and positivity of the actual
$p_Z$. Thus a single position of absolute entry two
contradicts \eqref{eq:mfpindicator}.

Suppose then that $U_2$ has just two entries, orienting
their coordinates so that both are $2$. Their sum
transforms by $\chi_2$ and their difference by a sign
character. If the oriented entries of $\alpha$ are
different, the second character is a $\chi_k$ since
the entries lie in $K$. Write $f(Z)=h(\alpha_Z)/\alpha_Z$
for the character of the induction label $A_h$.
For $a\notin H$ apply $V\operatorname{diag}(f)V$
to $e_0+\chi_2(a)e_{A_a}$ and take the vacuum entry.
The inner $V$ adds $(U_2-W_2)/4$ to that input.
Integrality at two by Lemma~\ref{lem:localadjacent} gives
\begin{equation}\label{eq:octmultiedge}
 \frac18\sum_Z U_2(Z)\big(U_2(Z)+U_l(Z)\big) f(Z)
          \equiv 2 f_0-\tfrac14\sum_{g\in H} f_g\pmod4 .
\end{equation}
In particular a constant value of $f$ on the pair
is congruent to $\chi_4(h)$ by orthogonality.

If the oriented entries of $\alpha$ were equal,
the value would always be $\chi_2(h)$, impossible.
Otherwise the equality holds on $\ker(\chi_2\chi_k)$,
forcing $k=4$. Thus the oriented entries are
$A\sqrt2\pm B\sqrt5$ with rational $A,B$,
and $A\ne0$ by the vacuum equation.
These labels are self-dual, since their absolute
dimensions differ. If $|A\sqrt2|>|B\sqrt5|$,
the actual entries of $U_2$ have the same sign.
The equal nonzero indicators again contradict
\eqref{eq:mfpindicator}. Hence
\[
       (A\sqrt2+B\sqrt5)/(A\sqrt2-B\sqrt5)
                     =-(19+6\sqrt{10})^a,\qquad a\in\Z .
\]
Indeed this is a negative norm-one unit, and
$3+\sqrt{10}$ is a fundamental unit of norm minus one.
The quotient is $-1$ modulo three. On the other hand
$4A=2J_2(\beta)$ and both oriented entries have
valuation at least $v_3(\beta)$ by integrality of the
central dimensions. Their sum has exactly this
valuation, contradicting that congruence.
\end{proof}

\subsection{Checking the criterion}

\begin{proposition}\label{prop:octmultiedge}
At $j=0$ every possibility lies among $38829$ projections
on $1058$ orders, with $998$ lattices $E$ and $17254003$
signed lifts as counted in Section~\ref{sec:octmultisparse}.
\end{proposition}
\begin{proof}
Each row counts the signed lifts satisfying the indicated
hypotheses of Lemma~\ref{lem:octmultiedge}. Only the last
row gives exclusions.
\[
\begin{array}{l|rrr}
             &l=3&l=6&l=7\\\hline
 \text{specified masses}&10910256&1680670&15016692\\
 \text{first two conditions}&9340320&1026978&14700668\\
 \text{also the third}&5932676&487717&8445362\\
 \text{all four}&5929292&487717&8445362
\end{array}
\]

For the first two conditions use the projective lists at
sixteen of Section~\ref{sec:octmultisparse},
with $T(\beta)\equiv32\bmod64$. For $b=\beta$ or
$\alpha_Z$ require the following test to pass
or fail, respectively. The exponent of $\sqrt3$ in
the binary product is zero and the coefficient of
$\sqrt2$ in the code at three is nonzero modulo three.
Indeed the exponent gives the parity of $2v_3(b)$.
If this is even, remove a rational power of three
to make $b$ a unit and use Frobenius. In the radical
basis cubing preserves the nonvanishing of the coefficient
of $\sqrt2$ modulo three. This verifies the assertion
for $\beta$. For $\alpha_Z$ use also
$v_3(\alpha_Z)\ge v_3(\beta)$, and that the
$\sqrt2$ coefficient is rational. Test signatures
up to sign. For the second condition use the residues
of $\beta$ modulo sixteen after multiplying by four.

For the third condition use the linear equations
on one row in Section~\ref{sec:octmultifour}.
More explicitly take the $21$ entries $x_d,z_d,u_d$
including $u_5=0$. Set $z_d=u_d=0$ when $b_d=0$
at any even conductor. At five set $z_5=0$ if $v=1$
and $x_5=0$ if $t+r=2r^2$. At eight impose
$u_8=4\operatorname{sgn}(X_8)x_8$ if $|X_8|=1/2$
and $u_8=-2\operatorname{sgn}(Y_8)z_8$ if
$|Y_8|=1/2$. These are the Gram equalities there.
Require integral power basis numerators on each
coefficient tuple, integrality of $Cw(E)$, and
\eqref{eq:80par} through thirty-two for each translated
basis vector of $A_2$. The coefficients at sixteen
and thirty-two vanish on these rows as $T_2^{16}=1$.
All translates can be used through thirty-two, as in
Section~\ref{sec:octmultilow}. Take modulus $8192$
for these equations.

Require that this system imply $64\mid u_8$.
The eighth rotation is integral away from two by
Theorem~\ref{thm:localintegral}. Next add that in
each of the two numerators for $C$ the four power
basis coefficients sum to an even integer. This
is necessary at a row which is not odd, by
Lemma~\ref{lem:localentry} and reduction of $\zeta_8$
to one. For each nonidentity $g\in G$ separately,
set all three entries of each mode $k$ to zero when
$\chi_k(g)\ne\chi_2(g)$. Require that each of these
systems imply $128\mid u_8$. This covers all signed
row orbits of size at most four since $u_8\ne0$.
All implication tests use reduction of a linear form
by triangular elimination.

If the last divisibility already follows without
any sign restriction, the fourth condition holds.
Otherwise require $Y_8=-1/2$ and use the additional
$29$ forms of \rankfile{checks/octmultiedge.txt}{\nolinkurl{checks/octmultiedge.txt}}
to prove the strict inequality in
Lemma~\ref{lem:octmultiedgepure}. They use the scales
and interval calculation of Section~\ref{sec:octmultilight}
with an extra nonnegative fourth entry $h$ at scale
$10^6$. Under failure of the desired inequality with
right side $c$, add $h(-\widehat y_8-c)$ to the
expression bounded below. This simply subtracts
$h\chi_2(g)$ from the coefficient of each $y_g$
and $hc$ from the result. Require that no interval
survive all these and the previous forms.
This proves the counts using
\rankfile{checks/octmultiedge.cc}{\nolinkurl{checks/octmultiedge.cc}}, which can take the
records of \rankfile{checks/octmultisparse.cc}{\nolinkurl{checks/octmultisparse.cc}} at $j=0$.
\end{proof}
\section{Two sharp coefficients at primitive sixteenth roots}
\label{sec:octmultiwavepeak}

Use the field and masses of
Proposition~\ref{prop:octmultiwave}. Number its nine profiles
in the order displayed there. Write
$\ell_d=-\sqrt d\,\widehat y_d$.

\begin{proposition}\label{prop:octmultiwavepeak}
Profiles four and five are impossible. In profile eight
one has $\ell_{24}=\ell_{120}=1$. Across the seven remaining profiles, at most $581258$
signed assignments in $380$ orders can occur.
\end{proposition}

\begin{proof}
Take the $801$ projections of
Lemma~\ref{lem:octmultisparse} with the indicated two masses.
They have $1021166$ signed lifts. Perform the additional
tests of Section~\ref{sec:octmultilow} on the individual
lifts. In what follows, $E$ is the final trace lattice
of that calculation.

\smallskip
\noindent\emph{The two columns.}
Use the notation $v,w,s,t$ of the primitive entry calculation
of Section~\ref{sec:octmultifivecontact}, with conductors
$24,120$ in that order. We allow arbitrary $Y_{24},Y_{120}$.
For each primitive phase indexed by $k=1,3,5,7$ the local
squared norms of $v,w$ are $1\pm2Y_{24},1\pm2Y_{120}$,
respectively, with the same sign in the two expressions.
The sign is reversed on replacing $k$ by $k+4$ modulo eight.
These assertions follow from the phase Gram formulas of
Section~\ref{sec:octmultifour}, since the two dyadic
characters agree and the diagonal interchanges $k$ and $k+8$.
The global columns $s,t$ have norms at most those of $v,w$,
respectively. Indeed on the two odd characters the
compressed odd Weyl product has norm at most $1/\sqrt3$,
$1/\sqrt{15}$ respectively, cancelling the extra factors
in the definitions.

Pair the phases $1,5$ or $3,7$. In each pair multiply
$s,t$ by the signs in the two rows of the inner product table
of Section~\ref{sec:octmultifivecontact}, absorbing these
signs into our notation. Thus for the two phases together
\[
 \begin{aligned}
   \|v\|^2=\|w\|^2=2,\qquad
   \langle v,s\rangle=2\ell_{24},\quad
   \langle w,t\rangle=2\ell_{120},\\
   \|v-s\|^2\le4(1-\ell_{24}),\qquad
   \|w-t\|^2\le4(1-\ell_{120}).
 \end{aligned}
\]
The inner product table uses the two moments at primitive
phases and still applies with these norms. The real bounds
needed here are
\[
\begin{array}{c|cc}
  \text{profile}&\ell_{24}>&\ell_{120}>\\\hline
  \text{all nine}&2/3&2/5\\
  8&.9938&.987\\
  9&.95&.89
\end{array}
\]
Use the lower endpoints of Section~\ref{sec:octmultiwave}.
In \rankfile{checks/octmultiwavepeakbound.py}{\nolinkurl{checks/octmultiwavepeakbound.py}} each row
gives the first four profile entries, $d$, the lower endpoint
and the claimed bound $b$ on scale $10^4$, then $x,y,h,w$
and the seven tangencies on scale $10^6$. Add
$\ell_d-b$ before division by eight in the second test
of that section, in place of the addition made there.
At each endpoint the excess after division by eight
is greater than $10^{-7}$.

\smallskip
\noindent\emph{Divisibility on the two columns.}
For the entrywise arguments below, restrict attention
to the union of the supports of $v$ and $w$.
Up to the signs just used
on $s,t$,
\[
       128c_Z=-8\mathrm i\sqrt2(v+w),\qquad
       p_Z=(s\pm t/\sqrt5)/(8\sqrt6)
\]
where the second formula allows an overall sign.
For $v$ or $w$ nonzero the entry $c_Z$ is nonzero
by Lemma~\ref{lem:localentry}, since the induction
labels all lie in the vacuum block at two. Changing
the relative sign by the odd diagonal at five preserves
the valuation of $c_Z$, by the same lemma and the
invariant ideal of $p_Z$. Hence nonzero $v,w$ at the
same position have distinct valuations. Indeed if
both had the same valuation, one of $v+w,v-w$ would
have strictly larger valuation than the other.

Write $T=\Tr/4$ as before, and let $a,b$ be the
least positive powers of two, including one, such that
\[
 T(a\sqrt6 E),\ T(b\sqrt{30} E)\subset32\Z_2,
\]
respectively. We have
\begin{equation}\label{eq:wavepeakdiv}
                  8v\in a\Z,\qquad 8w\in b\Z .
\end{equation}
In fact apply the unramified retraction of
Section~\ref{sec:octmultifivepair} on row $Z$
at scale $128$, to the columns $0,4$.
The two entries before applying the automorphism $4$
to the second are $-8\mathrm i\sqrt2(v\pm w)$.
At our embedding $\mathrm i=c\sqrt{15}$ for a dyadic
unit $c\in\Z_2$, up to sign. Thus the two combinations
of Section~\ref{sec:octmultilow} show that
\[
     5(8v)\sqrt6+(8w)\sqrt{30},\qquad
                 2(8w)\sqrt{30}
\]
pair into $32\Z_2$ with $E$. It follows first that
$16v/a,16w/b$ are integral at two and have the same parity.
If both are odd, $a=b$ was just ruled out.
For $a\ne b$ the \rankfile{checks/octmultiwavepeak.cc}{verifier} checks that
$T((a\sqrt6+b\sqrt{30})E)$ is not contained in $64\Z_2$,
also ruling this out. Now use integrality away from two
of the local entries to obtain \eqref{eq:wavepeakdiv}.

If $st\ne0$, the norm-one unit of
Section~\ref{sec:octmultifivecontact} is
\[
  u=\frac{\sqrt5s+t}{\sqrt5s-t}=A+B\sqrt5 .
\]
Its residue at two is one. Indeed it is up to sign a
quotient of the two translated $p_Z$ and the corresponding
local quotient has residue one, by the distinct valuations
or the presence of just one term. Use Lemma~\ref{lem:localentry}
at both positions. It follows that $A,B\in\Z$ by the
integral basis $1,\phi$. From $A^2-5B^2=1$ and
$t^2/s^2=5(A-1)/(A+1)$ we have
\begin{equation}\label{eq:wavepeakratio}
   |t/s|=2\qquad\text{or}\qquad 20/9\le |t/s|\le5/2.
\end{equation}
Indeed the only solution with $1<|A|<161$ has
$|A|=9$, as is seen by taking $1\le|B|\le71$.

Write $m=\min(v_2(v),v_2(w))$ when at least one
local entry is nonzero. By Lemma~\ref{lem:localentry}
$v_2(s\pm t/\sqrt5)=m$. If only one of $s,t$ is
nonzero then it is $2^m$ divided by a signed odd integer.
The same holds for $s$ if $|t/s|=2$. This uses integrality
of $1/p_Z$ by the formal codegree, since in these three
cases the possible numerators after extracting the indicated
rational factor in $1/p_Z$ are
$8\sqrt6,8\sqrt{30},8\sqrt6(5\pm2\sqrt5)$. None is divisible
by an odd rational prime in the ring of integers.
Finally, where $vw\ne0$ or $st\ne0$, the diagonal at five
gives two distinct positions on the same phase with the
same absolute entries.

\smallskip
\noindent\emph{Equality in the norm bound.}
We apply the preceding facts in three cases.
First suppose $a=b=8$. In the calculation we always
have $Y_{24}=Y_{120}=0$ in this case. On each phase
$v,w$ are integral unit vectors, with disjoint supports.
At the single position of $v$, the odd diagonal at five
fixes the label. It follows that $t=0$ there by the
two distinct types, and $s/v$ is the reciprocal of
a signed odd integer. Thus $\ell_{24}$ is one or at
most $2/3$, proving equality to one.

In profile nine take $a=b=4$ and either $Y_{24}=Y_{120}=0$
or $Y_{24}=-Y_{120}=\pm1/2$. In the former case
$\|v\|^2=\|w\|^2=1$ on each phase. The two supports are
disjoint, since a mixed entry would have
$|v|=|w|=1/2$ by doubling. Where $v\ne0$ and $st\ne0$
one has $|v|=1/2$ and $|s|\le1/(2\sqrt2)$ by
\eqref{eq:wavepeakratio} and doubling. In the latter
case only one of $v,w$ occurs on each phase and $t=0$
on the phases of $v$. Thus in both cases each entry
of $v$ contributes nonnegatively to
$\|v\|^2-\langle v,s\rangle$. A mixed global pair as
above contributes at least $1/2-1/(2\sqrt2)>.1$.
At a nonzero entry of $v$ with just one global mode the
contribution is zero or at least $1/6$, by the odd
reciprocal calculation. This proves $\ell_{24}=1$
since the total loss is less than $.1$.

Finally consider profile eight. For a pair of phases
we have
\begin{equation}\label{eq:wavepeakloss}
 \begin{aligned}
  \sum(v^2-vs)&<.0124,& \sum(w^2-wt)&<.026,\\
  \|v-s\|^2&<.0248,&\|w-t\|^2&<.052 .
 \end{aligned}
\end{equation}
The only pairs $(a,b)$ occurring are $(4,4),(4,2),(2,4)$.
In the latter two cases $Y_{24}=Y_{120}=0$.

For $a=4$ every nonzero $|v|$ is $1/2$ or one.
At such an entry, if $st=0$ then $|s|\le|v|$
by the reciprocal test. Unless $s=v$ this gives
a loss of at least $1/8$: indeed for $|v|=1/2$ the
only possible smaller dyadic numerator is $1/4$.
If $st\ne0$, then $|t|\le1$ by doubling, so $|s|\le1/2$.
For $|t/s|\ge20/9$ this improves to $|s|\le9/20$.
The loss on the pair is at least $1/20$. For
$|t/s|=2$ use the same reciprocal test as before.
Consequently $s=v$ throughout, including the complement
of the support by the norm bound. Now at $w\ne0$,
if $v\ne0$ then $|t|$ is zero or one by
\eqref{eq:wavepeakratio}. In the latter case $|v|=1/2$,
$b=4$ since $\|t\|^2\ge2$ on this phase, and $|w|=1$
by the distinct valuations. If $v=0$ then $t$ alone
occurs. Here $|w|$ can be $1/4,1/2,3/4,1$:
for $b=2$ the phase norm is one. In each case the
loss $w^2-wt$ is zero or at least $1/24$, by the
odd reciprocal calculation. This proves $t=w$.

For $(a,b)=(2,4)$ both local norms on each phase
are one. On a position with $st\ne0$ we have
$|v-s|<.112$ and $|w-t|<.162$ by doubling.
If $w=0$ this forces $|s|<.081$, impossible at
$|v|\ge1/4$. If $v=0$ it forces $|t|<.28$, impossible
at $|w|\ge1/2$. Conversely, if $vw\ne0$, then
$|v|=1/4$ and $|w|=1/2$ by the norms and
the distinct valuations, and $s,t$ are both nonzero
by \eqref{eq:wavepeakloss}. At a position with only
one local term we therefore have the matching global
term alone, equal to the local term: the nearest
different signed reciprocal for $|v|=1/4$ has
distance $1/6>\sqrt{.0248}$, for $|w|=1/2$ the
distance is $1/3>\sqrt{.052}$, and $|v|=3/4$ would
give $|s|\le1/4$. On mixed positions with $|t/s|=2$
the same argument gives $s=v$, then $t=w$.
On any remaining mixed positions $L$ of one phase,
$\sum_L t^2\le |L|/4$ by subtracting the already
matched entries. Hence
\[
        \sum_L vs\le\tfrac14\,\tfrac9{20}\sum_L |t|
             \le \tfrac9{160}|L| .
\]
The loss is at least $|L|/160$, exceeding $.0124$
if $L$ is nonempty by doubling. This proves both
equalities also in the last case.

\smallskip
\noindent\emph{Return to the odd equations.}
Each equality $\ell_d=1$ adds the linear equation
$d_{\rm sf}J_d(\mathcal Y)=-32$ at scale
$\mathcal Y=128y$. Indeed $J_d$ is four times
the radical coefficient. Repeat the final linear
test with these additions. The checks in
\rankfile{checks/octmultiwavepeak.cc}{\nolinkurl{checks/octmultiwavepeak.cc}} give
\[
\begin{array}{r|rrr}
 &\text{signed lifts}&\text{after individual tests}&
                            \text{after equalities}\\ \hline
 1&595576&321864&321864\\
 2&66816&51696&51696\\
 3&265932&194028&194028\\
 4&180&180&0\\
 5&4794&3510&0\\
 6&5768&2724&1140\\
 7&1848&1416&1416\\
 8&78696&23808&10128\\
 9&1556&1556&986\\ \hline
 &1021166&600782&581258
\end{array}
\]
This proves the proposition.
\end{proof}
\section{Two sets of moments on a proper support}
\label{sec:octmultisection}

Keep the notation and masses of Section~\ref{sec:octmultiedge}.
Again $\Lambda=\beta R_0$ is computed as the trace
dual of $E$ at $32$. Write $c_Y=C_{Y,0}$.

\begin{lemma}\label{lem:octmultisection}
Suppose that for all $z\in\Lambda$ and $h\in G$ the element
$t_h=(h-\chi_4(h))z$ satisfies
\[
      t_h\in4\mathcal O,\qquad
      \sum_{g\in H}\chi_4(g)g(t_h)\in16\mathcal O .
\]
On the vacuum block at two take either family
\[
      f_h(Y)=h(p_Y)/p_Y-\chi_4(h),\qquad
      f_h(Y)=C_{Y,A_h}/c_Y-\chi_4(h).
\]
Put $m_Y=U_2(Y)(U_2(Y)+U_l(Y))$. Then
\begin{align*}
      \sum_Y m_Y f_h(Y)&\equiv0\pmod{32},&
      \sum_Y m_Y f_h(Y)^2&\equiv0\pmod{64},\\
      \sum_Y m_Y f_h(Y)f_k(Y)&\equiv0\pmod{32}.
\end{align*}
\end{lemma}
\begin{proof}
Write $f_g$ for a value on $A_g$.
In each family we have $f_g\in4\mathcal O$ and
$\sum_{g\in H}f_g\in16\mathcal O$.
Indeed take the denominators $g(\beta)$ or $128c_{A_g}$.
By the unramified retraction of
Section~\ref{sec:octmultifivepair} these have the form
$g(a)+\phi g(b)$ for $a,b\in\Lambda$.
They are units. Their inverses agree modulo four with
$\chi_4(g)$ times the inverse at the identity, proving both
assertions by the hypotheses on the numerators.
Apply \eqref{eq:octmultiedge}, multiplied by eight, also
to products, using Lemma~\ref{lem:localadjacent}.
For a square we may use modulus $64$ instead of $32$.
Indeed the adjacent operation at sixteen is the identity
on the diagonal functions, after removing the common
permutation by $C^2$, and the twists on induction are one.
Thus at the vacuum entry on the indicated input the
operation at eight on the square agrees modulo two with
the square of the vacuum value. Finally
$\sum_{g\in H}f_g^2$ is a multiple of $32$ by expanding
the square of the sum.
\end{proof}

\begin{proposition}\label{prop:octmultisection}
Every possibility in Proposition~\ref{prop:octmultiedge}
lies among $34735$ projections on $1054$ orders, with
$977$ lattices $E$ and $14439613$ signed lifts.
\end{proposition}
\begin{proof}
Use the first two conditions of Lemma~\ref{lem:octmultiedge},
integrality of $U_2$, and the real test there providing $T'$.
Check also the hypotheses of Lemma~\ref{lem:octmultisection}
on generators of $\Lambda$.
For each allowed projective $\beta$ modulo sixteen
we check that
\[
   g\big(h(\beta)/\beta\big)-h(\beta)/\beta
        \notin16\mathcal O
          \qquad\text{for some }h\in G,\ g\in H .
\]
This makes $U_l$ integral. Indeed apply
\eqref{eq:octmulticommonentry} with the global character of
$A_h$ and use rationality of $V$, then integrality away
from two as before.

Use the stabilizer images of Section~\ref{sec:octmultiupper}
on the support of $U_2$. For an image $J$ put $s=8/|J|$,
and choose a translate and orientation with
$a=U_2(Y)>0$, $b=U_l(Y)\ge0$.
The sign on $J$ is $\chi_2$, also $\chi_l$ if $b>0$.
Use rows in groups of $s$ with repetitions allowed.
If $J=\ker\chi_2$, the only possible modes are the
constant mode and mode two. The former is absent, so
$b=0$ and the two positions may be treated as two
copies of the one-position case, also for the global
ratios below.
We have $\sum s a^2=8$, $\sum s b^2\le8$.
A group with $s a^2=8$ is impossible by the proof of
Lemma~\ref{lem:octmultiedge}. Indeed at $s=2$
we are in the two-position case. At $s=8$
there is a single orbit, all entries are nonunits by
the equation at three, and the diagonal kernel fixes
each position, as required in the argument with $T'$.

Here are the details of the calculation with
\rankfile{checks/octmultisection.cc}{\nolinkurl{checks/octmultisection.cc}}.
For each group take the row equations of
Section~\ref{sec:octmultiedge} before imposing the
nonunit condition. Set all three coordinates to zero on
each mode whose restriction to $J$ differs from $\chi_2$.
Fix $u_8=64a$ and the other active eighth-rotation
coordinate at $64b$. By triangular elimination retain
the seven $x_d$. Use
\[
 s x_d^2\le8192,\qquad s x_d^2\le4096
       \ \text{on the two active modes},\qquad
 s x_5^2\le4608
\]
from the Gram bounds, using $4(t+r)-8r^2\le9/2$.
With $X=32X_8$ we further require
\[
 \sum s a x_8=8X,\qquad
 \sum s x_8^2\le4096-8X^2 .
\]
One may start by imposing
$s(x_8-aX)^2\le(8-sa^2)(512-2X^2)$ on each group,
by Cauchy--Schwarz on the remainder.

Obtain the entries $128C_{Y,A_g}$ in the power basis
as in Section~\ref{sec:octmultiupper}. Require equal
uniformizer valuations $n$ on both cosets represented
by $0,4$. At each nonzero $a\pm b$ impose
$n<4(4+v_2(a\pm b))$ by
Lemma~\ref{lem:localadjoint} applied to $V$.
Indeed $V_{0,0}=3/4$ and the two entries up to sign
are $(a\pm b)/8$. Thus $n<20$.
For the local family of Lemma~\ref{lem:octmultisection}
use the ratios $C_{Y,A_{g+h}}/C_{Y,A_g}$ on translates
indexed by $g\bmod J$, with weights
$a(a+b\chi_2(g)\chi_l(g))$.
Retain just the coefficients of $1,\mathrm i$ in the
power basis of $\zeta_8$ in the sums of the lemma.
The \rankfile{checks/octmultisection.cc}{verifier} stores unsigned coefficients modulo $2^{32}$
before division by the common uniformizer power.
Removing the rational factor first, then at most three
further uniformizers, leaves more than six binary places.

For each multiset passing these tests retain only
$(s,a,b,J,n)$ on each group. Use the global family
on these same groups. For $s=1$ allow a rational
multiple of $\sqrt2$, requiring $n\equiv2\bmod4$.
Otherwise take the section of $\Lambda$ on the nonconstant
radicals with sign $\chi_2$ on $J$. Remove $\rho^n$
and take units of residue one as in
Section~\ref{sec:octmultifivecontact}.
Use precision sixteen for the projective tests, taking
all lifts in the section to precision thirty-two at $s=2$.
As in Section~\ref{sec:octmultiedge}, at least one group
must pass the test for the coefficient at three.
For $r=n\bmod4$ the arithmetic may equivalently be
done on $\alpha_Y/2^{\lfloor n/4\rfloor}$ using $\rho^r$.

If $F$ is a value of a shifted global ratio, a square
or a product at the representative, its contribution is
\[
   \frac{s a}{4}\big(aJ_0(F)+bJ_{2\oplus l}(F)
                       \sqrt{d_{2\oplus l}}\big),
\]
where $J_k$ extracts four times the radical coefficient,
$d_k$ is its squarefree radicand, and $\oplus$ denotes
binary addition. This is the weighted sum over translates,
since $F$ is fixed by $J$. Both coefficient functions
here are even on $\mathcal O$, so the stated precisions
suffice. For squares use the extra bit after squaring.
Use $1,\phi$ as basis when the radicand is five.

In both families one can join two partial multisets of
weight $\sum sa^2=4$, matching opposite residues.
Such a partition exists since the weights are $1,2,4$.
The first row counts the signed lifts tested. The next
two rows count those passing the local tests and those
passing both the local and global tests, respectively.
\[
\begin{array}{l|rrr}
    &l=3&l=6&l=7\\\hline
    \text{tested}&3133354&539261&5646676\\
    \text{local ratios}&2865882&506453&5270280\\
    \text{also global ratios}&2496646&298393&3709862
\end{array}
\]
\end{proof}
\section{Two compressed columns at three}
\label{sec:oct60contactcost}

\begin{proposition}\label{prop:oct60contactcost}
At conductor sixty at most $138$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
Take order index $59$ in the profile of
Section~\ref{sec:oct60ynorm}, with $s_{12}=0$ or
$s_{20}\ne0$. There are ten tuples. In each,
$w_{12}=w_{20}=w_{60}=0$, and exactly one of
$s_{12},s_{60}$ is nonzero, of modulus $1/4$.
Both supports at five satisfy the four-entry condition.
Keep $e=e_{12}$ and the operators $X,Y,M,H,W$ of
Section~\ref{sec:oct60miss}. Write $Q$ for projection
onto the union of the geometric blocks of induction at three.
It commutes with $M$ by block preservation and invariance
under the diagonals. Assume $\langle YM\rangle\ne0$,
as otherwise Section~\ref{sec:oct60ynorm} applies.

\smallskip
\noindent\emph{The second rotation and the two scales.}
Both $Ye$ and the off-induction support of $We$ must
meet induction at three by Section~\ref{sec:oct60contactpair}.
Use the size test of Section~\ref{sec:oct60period}
at types twelve and sixty. At either type an orbit
meeting induction at three with nonzero entry needs
at least eight positions, or four with negative action of
$\rho$. In the latter case $c_0$ has even Gaussian norm.
Indeed the fourteen unit codes of Section~\ref{sec:oct60fullorbit}
occur, with the same three possibilities at three and
the same exclusion of $(1+\rho)\alpha_Z=0$.

For the orbit on $Ye$ use Section~\ref{sec:oct60ynorm}
and Bessel's inequality of Section~\ref{sec:oct60transitive}.
Omit rows of positive cost at five as in
Section~\ref{sec:oct60fullorbit}. The real case is
excluded as in Section~\ref{sec:oct60transitive}.
All remaining orbits have length eight. At a unit we
can also exclude saturation at twenty. Indeed saturation
there and at twelve gives
\[
     (1-\theta)(1-\tau)\alpha_Z=0,\qquad
                          \Tr(s\alpha_Z)=0
\]
by vanishing of the two $S$-projections.
On the projective unit lists of the three codes above
the first expression is nonzero modulo eight whenever
the second vanishes modulo $32$.
Write $K'$ for the resulting eight positions.
Thus $QYe=Ye$ and $We$ vanishes on $K'$.

Use the scales of Section~\ref{sec:oct60doublebudget}.
If $x_j\equiv4y_j\bmod8$ on every row, the primitive
eighth roots have $x_j=0$ and $|y_j|=2$, since
$0<|y_j|\le3$. Thus $8W$ has integral columns on
induction. The same fourth parity on the translated
order basis now gives $\sum_j\gamma_j$ even.
Group the choices as there, requiring only
$\sum_j\gamma_j=0$ on $K'$ in addition to this parity,
the norms and valuations. One may subdivide repeated
rows into groups of eight and a remainder, taking
$K'$ first. Indeed the signed row orbit lengths divide
eight and one may place the four or eight rows witnessing
the size test together first. Complete the phase-one costs
with $K'$ marked and match the two lists for each
possible group witnessing that test. No match occurs.

\smallskip
\noindent\emph{Scale four.}
Otherwise the argument with $b_j$ in
Section~\ref{sec:oct60doublebudget} gives integrality
of both $4W$ and $8V$ on induction, the latter on
phase one. Put
\[
     D'_j=4(1-W)e_{A_{\sigma^j}},\qquad U_j=-\mathrm i VD'_j.
\]
The $U_j$ have Gram matrix $8I$ and are orthogonal
to the $C$-columns on induction since $WU_j=-U_j$.
They are supported on phase one off induction with
integral entries $u_j=r_j/2$, by the Gram table and
$P V e_d=(1-W)V e_d/2$ for the odd modes, as in
Section~\ref{sec:oct60pairedcost}.

For $f=\lambda_g$ of Section~\ref{sec:oct60sixnorm},
$g=1,\sigma,\theta,\sigma^3$, use
\[
 16\sum_{T_2=1} u_i u_j\Re f\equiv
    \sum_{\operatorname{ord}(T_2)=8} y_i y_j f^2
                                  \pmod {256}.
\]
Indeed apply Lemma~\ref{lem:localadjacent} to $D'_i$
and read induction entry $j$. We have
$V^{-1}D'_i=-\mathrm i U_i$ and
$C^{-1}D'_i=8 C^{-1}e_{A_{\sigma^i}}$ on the primitive
positions, zero elsewhere. This gives the two sides
divided by $128$. Both entries are rational and integral
at two, by the real ratios on the primitive positions
and pairing by $\tau$ on phase one. Thus the square in
the lemma can be dropped modulo two.

List the sums on the right by filling the costs of
each primitive phase. Adjoin $u_j\in[-2,2]$ to the
phase-one rows up to signed translation, using the
second parity and valuation at $r_j=2u_j$.
Mark $K'$ as above, with $|\sum u_j|=2$ there and
zero elsewhere. It uses at least four of
$\sum_Z u_0^2=8$. Match the remaining orbits by
the Gram matrix, orthogonality and displayed congruences.

Independently list the off-induction rows $D_j$ of $4W$
by Section~\ref{sec:oct60sixnorm}. Require the size
test at twelve as in Section~\ref{sec:oct60doublebudget},
and reserve the same cost of at least $64$ at twelve and
sixty if no cost at five has yet been used.
Every possible witnessing orbit $A'$ then has at
least eight positions, all units with
$\sum D_j^2=1$ at each.

Here are details of the multiplicities. When all $D$-rows
have odd Gaussian norm, repeat the pair test of
Section~\ref{sec:oct60contactpair} using the two ratios
for $\sigma,\theta$ together in $P(a)$. This gives
$256$ possible fixed terms and $32$ moving pair sums.
The moving pair on $A'$ has twelve possible sums.
After its subtraction there are twelve targets, none
equal to a moving pair sum plus another such sum or
two fixed terms. Thus $A'$ has exactly eight positions
and $\tau$ fixes all remaining $D$-positions, which
therefore miss induction at three and have $x_j=0$.
Also none of the targets is $2(1+\theta)P(b)$ for
a listed unit. As in Section~\ref{sec:oct60doublebudget}
discard the case where the remaining nonzero weights
$D_0(D_0-D_2)$ are two twos interchanged by $\theta$.
If a nonunit occurs, $A'$ again has exactly eight
positions. Directly in the lists each remaining
distinct signed $(c,D)$-orbit with repetitions has
size below eight and fails the size-four test whenever
it has an entry at twelve or sixty, by the sign
and unit restrictions above. In particular $K'$ is
disjoint from the $D$-support in both cases.

\smallskip
\noindent\emph{Additional positions.}
On the range of $Q$, assign the sign $\chi_5(g)$ to the
block of $A_g$. This is well defined. Indeed if $A_g$
lies in the vacuum block at three, $g(q)/q$ reduces
into $\F_3$ by Section~\ref{sec:oct60gain}. When
$\chi_5(g)=-1$, the residue of the unit part of $q$
is nonsquare in $\F_{81}$ and $g$ acts on it by the
third or twenty-seventh power, excluding this.
The sign operator commutes with the compressed Weyl
at three and carries $e_{12}$ to $e_{60}$. When
$|p_1(r)|=4$ on $K'$, it also carries $Y e_{12}$ to
$\pm Y e_{60}$ by saturation and proportionality
there. Thus $\langle YM\rangle\ne0$ at sixty too
in this case.

At either type with this nonvanishing write $e_d$ for
its vector. If $QXe_d$ is supported on induction and
$A'$ then, with some dyadic $t$,
\[
 QXe_d=2s_d e_d+t(QWe_d-e_d/2).
\]
Indeed on $A'$ the ratio is $p_j(y)/(4p_j(D))$ with
$j=0,1$ respectively and $|p_j(D)|=1$.
Pair with $MYe_d$, which is in $Q$ and negated by
$W$. This gives $2s_d=3t/2$, hence $s_d=t=0$.
At twelve even this is impossible. It would give
$\langle XM\rangle=0$, hence $P_0\le .45$ on replacing
$H$ by $H-2/5$, where
\[
  P_0=\sqrt{12}|\widehat p_{12}|,\qquad
  R_0=\sqrt{12}|\widehat y_{12}|.
\]
But $R_0\le .5$, $|h|\le .792$ by
Section~\ref{sec:oct60ynorm}, and the inversion of
Section~\ref{sec:oct60pairedcost} at $b=1$ requires
\begin{equation}\label{eq:oct60contactcost}
             P_0+R_0+\sqrt{12/5}\,|h|>2.256 .
\end{equation}

Complete the phase-one costs using the joint lists at
fifteen and five. Take the maximum of the multiplicities
required by $D$ and by $U$ outside $K'$, then add the
eight positions of $K'$. Require an additional orbit
at twelve as just proved, using the size test outside
the $D$-support and $K'$. For sixty do the same when
$|p_1(r)|=4$ on $K'$ and either $s_{60}$ or $p_1(y)$
on $A'$ is nonzero. The table gives the number of
scale-eight tests before matching, then at scale four
the numbers of $U$ and $D$ choices and surviving
phase-one multisets per tuple. For $U$ retain only
its $C$-multiplicities, the marked orbit and whether
sixty saturates. For $D$ retain the $C$-multiplicities
and $|p_0(y)|,|p_1(y)|$ on $A'$.
\[
 \begin{array}{cc|r|rrr}
 4|s_{12}|&4|s_{20}|&8W&U&D&\text{remaining}\\\hline
 0&0&324&581&18&0\\
 0&1&18&138&8&0\\
 1&1&16&140&8&16
 \end{array}
\]
In the last row $|p_0(y)|=4$ on $A'$ and the
additional orbit at twelve has $m p_0(y)^2\ge128$
for size $m$. This uses at least $1/4$ of $\|Xe\|^2$.
Induction and $A'$ use $1/4$ each. Hence $QXe=Xe$,
whereas $\|(1-Q)We\|^2=1/2$.

\smallskip
\noindent\emph{The residual norm.}
Set $L=\langle X^2H^2\rangle$. We have
\[
                     |h|\le .418+L/2.
\]
Indeed in Section~\ref{sec:oct60pairedcost} the mean
of $b_Y^2$ is at most $L$, since the squared norm of
$\sqrt{12}\,S e$ on $T_2=-1,T_*=1$ is
$\langle X^2 M^2 H^2\rangle$ by the Gram table
applied after the commuting odd compressions.
Here $X^2,Y^2$ are the projections to $W=1,-1$ on
the joint spectral support of $e$, by contraction
and equality of the norms with these masses.
For a single orbit use $\sqrt{5L/6}$ or $1/\sqrt8$.
For two pairs of type twelve we have
$|a_Y|\le .418+b_Y^2/2$ from the $.914$ comparison
or the exceptions $|a_Y|\le1/6$ and
$a_Y^2=8b_Y^2/9$, $|a_Y|\le2/3$.
For two pairs of type sixty the mean is at most
$\sqrt{1/6}$, or $(1/6+\sqrt{1/3})/2$ with an
exception.

Change signs of $X,Y,M$ as needed for
$\langle X\rangle=1/2$ and $P_0+R_0=\langle(X-2Y)MH\rangle$.
Take $T_+=(19+65X+29Y)/100$, $T_-=(7-46X-60Y)/100$.
Since $T_\pm e$ and $e$ lie in $Q$, which commutes with $M$,
\[
       \sum_{\epsilon=\pm1}
       \left\langle \tfrac{1+\epsilon M}2
                         (W-T_\epsilon)^2\right\rangle\ge1/2 .
\]
Indeed the part outside $Q$ already contributes $1/2$.
Thus for an upper bound on $P_0+R_0+1.55|h|$ take
$1.55\cdot .418-.405$ plus the mean of
\[
  (X-2Y)MH+.775X^2H^2+
      .81\sum_{\epsilon=\pm1}\tfrac{1+\epsilon M}2
                         (W-T_\epsilon)^2 .
\]
At $(X,Y)=(1,0),(-1,0),(0,1),(0,-1)$ the weights
are $5/8,1/8,1/8,1/8$. Maximizing over $M=\pm1$,
$H=-1/5,1$ suffices by separate convexity. The bound
is below $2.23$, contradicting \eqref{eq:oct60contactcost}.
The checks are in \rankfile{checks/oct60contactcost.cc}{\nolinkurl{checks/oct60contactcost.cc}}
and \rankfile{checks/oct60contactcost.py}{\nolinkurl{checks/oct60contactcost.py}}.
\end{proof}
\section{The step size of two contact norms}
\label{sec:oct60quantum}

\begin{proposition}\label{prop:oct60quantum}
At conductor sixty at most $132$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
Use order index $38$ in the profile of
Section~\ref{sec:oct60ynorm}. There are six tuples.
Here $w_{12}=w_{20}=w_{60}=0$ and exactly one of
$s_{12},s_{20}$ is nonzero, of modulus $1/4$.
For $d=12,20$ respectively take $X,Y,M$ of
Sections~\ref{sec:oct60miss}, \ref{sec:oct60twofive},
and let $Q_d$ project to the union of the geometric
blocks of induction at three, five respectively.

\smallskip
\noindent\emph{Two simultaneous vanishings.}
We claim
\[
                       Q_d Y e_d=0\qquad(d=12,20).
\]
For a position in one of the indicated blocks with
nonzero entry use the phase-one rows $(c_j,r_j)$ of
Section~\ref{sec:oct60ynorm}. We may assume $c_0$ has
even Gaussian norm, since the unit codes $120,128,263$
are excluded at both primes by Section~\ref{sec:oct60shared}.
Use the odd diagonals as in Section~\ref{sec:oct60twosupport}.
The orbit has length $m=8$ or $4$.
At twelve this follows from Section~\ref{sec:oct60period}.
At twenty the character is nonreal on every element
of order four. The negative sign at $\tau$ and the
positive sign at $\rho$ are impossible at five, by the
two residues in Section~\ref{sec:oct60regular}. Thus in
length four the stabilizer is generated by $\theta$,
acting negatively. We have, for length four,
\[
  \begin{array}{c|cc}
   d&c_{j+2}&r_{j+2}\\\hline
   12&-\overline c_j&r_j\\
   20&-c_j&-r_j
  \end{array}
\]
The same size and sign tests apply to $X e_d$ off induction.

Repeat the orbit test with the second parity and Bessel
inequality of Sections~\ref{sec:oct60ynorm}
and~\ref{sec:oct60transitive}. Require $p_0(r)\ne0$ at
twelve, $(p_2(r),p_3(r))\ne(0,0)$ at twenty. In both cases
$\sum r_j^2\le32$ by the three norms. The rows have
$v_2(c_0)\ge1$, so $r_j$ is even and $|r_j|\le4$.
Only the real row of Section~\ref{sec:oct60transitive}
remains, with $m=8$ and exactly one entry of $r$ of
modulus four. The same proof excludes it, since on
the primitive eighth roots $c_j$ is purely imaginary
with $|c_j|\le3$ again. This proves the claim. In
particular, subtracting $2/5$ from $H$ at twelve and
$1/3$ from $LH$ at twenty as in the separation estimates,
we obtain
\[
   \sqrt{12}\,|\widehat y_{12}|\le3/10,
   \qquad \sqrt{20}\,|\widehat y_{20}|\le1/3.
\]

\smallskip
\noindent\emph{The first column.}
If $4W$ is not integral on induction, impose
$x_j\equiv4y_j\bmod8$ on the two phases $1,-1$
as in Section~\ref{sec:oct60doublebudget}. Here
$x_j+\mathrm i y_j=c_j$. The joint list at fifteen
and five then gives the four-entry condition on both
supports, and Section~\ref{sec:oct60ynorm} applies.

Otherwise let $d$ be the index with $s_d\ne0$.
In the four-column test of Section~\ref{sec:oct60sixnorm}
there are $6566$ multisets per tuple for $d=12$ and
$1642$ for $d=20$. On these supports every row
of positive cost at $d$ has odd Gaussian norm at $c_0$.
Some such row must occur, since
\[
 \langle X e_d-2s_d e_d,W e_d\rangle=s_d
\]
by $WX e_d=X e_d$ and the compression $1/2$ of $W$.
Thus the contact cost off induction is strictly less
than the total off-induction cost $256$ at $d$.
For each possible orbit in these blocks with nonzero
entry of $X e_d$, the size and sign tests above give
a cost divisible by $128$. This last check simply takes
the cost of the listed row orbit times $m$ divided
by its length. It follows that
\[
             \|Q_d X e_d\|^2\le (2s_d)^2+128/512=1/2 .
\]
The same holds on the conjugate mode. Hence
$|\langle\bar e_d,X M e_d\rangle|\le1/\sqrt2$
by block preservation. The row calculations are in
\rankfile{checks/oct60quantum.cc}{\nolinkurl{checks/oct60quantum.cc}}.

\smallskip
\noindent\emph{The tangents.}
Use the test of Section~\ref{sec:oct60twoangles} with
third multiplier zero and no subtraction at five.
In the costs at twelve and twenty replace $2b_d$,
the coefficient of the absolute second multiplier,
by $3/10$ and $1/3$ respectively. Write $a$ for
the first Fourier multiplier, real or complex.
Subtract $LXM$ at twelve and $(M'+\mathrm i N)XM$
at twenty in these costs. The respective first and
third parts together are then bounded by
\begin{align*}
 &\tfrac34\max\{|a-L|,|-a/5-L|,3t/2\}+L/\sqrt2,\\
 &\tfrac34\max_{(j,k)\in\mathcal J,\,g=1,-1/7}
     |g(ja+\mathrm i kt)-M'-\mathrm i N|
                       +|M'+\mathrm i N|/\sqrt2.
\end{align*}
Indeed the nonzero subtraction is only at the index
just bounded. Use the endpoints of
Sections~\ref{sec:oct60miss}, \ref{sec:oct60twofive},
with $\mathcal J$ as there.

The rows give $10^5(x,y,t,L,M',N)$ and $10^5r$.
The first rows give $z_0>l+2^{-440}$ with
$l=.12997,.13060$ respectively. Both endpoint
margins on $[l,1/7]$ exceed $10^{-4}$, as checked
in \rankfile{checks/oct60quantum.py}{\nolinkurl{checks/oct60quantum.py}}.
\begingroup\footnotesize
\[
\begin{array}{c|rrrrrr}
d & x & y & t & L & M' & N \\\hline
12 &329650&229650&100000&131860&0&0\\
 &1410341&1559766&550172&508778&0&0\\
20 &329650&229650&100000&0&109885&34777\\
 &1412635&1612706&527440&0&456036&146367
\end{array}
\]
\[
\begin{array}{c|rrrrrrr}
d&\multicolumn{7}{c}{r\text{ in the second row}}\\\hline
12 &47940&145015&102265&100953&103702&103251&103637\\
20 &45556&143236&104744&100823&101284&106525&102599
\end{array}
\]
\endgroup
\end{proof}
\section{A four-position contact at half the mass}
\label{sec:oct60halfstep}

\begin{proposition}\label{prop:oct60halfstep}
At conductor sixty at most $118$ tuples in nine orders can occur.
\end{proposition}
\begin{proof}
Keep $u_{12}=u_{20}=u_{60}=3/4$ and
$w_{12}=w_{20}=w_{60}=0$ as in
Section~\ref{sec:oct60quantum}, now with
\[
 t_{15}=r_{15}=1/2,\qquad v_{15}=r_5=0,\qquad t_5=v_5=1.
\]
There are eighteen tuples, six at order index $38$ and
twelve at index $32$. We exclude the first six and the
eight at index $32$ with $s_{20}\ne0$.

\smallskip
\noindent\emph{The real component.}
Repeat the contact tests of Section~\ref{sec:oct60quantum}.
On either mode $e$ of conductor fifteen we have
$Ve=PVe$ and $PCe=(e+Ve)/2$ by
Section~\ref{sec:oct60gram}. Since $V$ fixes the
constant and conductor-five modes, off induction at
$T_2=1$ the rows of Section~\ref{sec:oct60ynorm} now read
\[
       16V_{Z,A_{\sigma^j\tau^k}}
          =(x_j-x_{j+2})/2+\mathrm i(-1)^k r_j .
\]
Indeed the real component comes from applying $2PC$
to the projection of the input to conductor fifteen.
The row lists give $v=v_2(c_0)$ integral and
$2^{v+1}\mid x_j-x_{j+2}$. The imaginary component is
rational after division by $\mathrm i$ as before.
Thus $r_j\in2^v\Z$ by the strict inequality of
Lemma~\ref{lem:localadjoint}. In the parity test
replace $L$ of Section~\ref{sec:oct60ynorm} by
\[
             L-\sum_j(x_j-x_{j+2})\sigma^j(a+\tau a).
\]
Use the same norm and stabilizer tests, with $|r_j|\le5$.

At $38$ use the codes in
Section~\ref{sec:oct60quantum}. At $32$ the unit codes are
$120,128,129,262,263,510$. Only $510$ can meet either
set of induction blocks, by
Sections~\ref{sec:oct60twosupport}, \ref{sec:oct60shared}
and~\ref{sec:oct60ynorm}. Its sign $\chi_5$ is positive
at both $\rho$ and $\theta$, excluding length four.
At length eight the test gives
$|p_0(r)|=4$ for contact at twelve and
$p_2(r)^2+p_3(r)^2=16$ for contact at twenty.
Thus $Y e_d$ exhausts its norm on the orbit and
$S e_d$ vanishes there by orthogonality and
proportionality. This gives respectively
\[
 \Tr(s\alpha_Z)=0,\qquad (1-\theta)(1-\tau)\alpha_Z=0 .
\]
The projective test at sixteen for code $510$ excludes
these equalities modulo $32,16$ respectively.

For nonunits the only rows left are at index $32$,
with $v=1$ and no cost at twelve or sixty. Write
$m$ for the orbit length and $B$ for its cost at twenty.
The list in \rankfile{checks/oct60halfstep.cc}{\nolinkurl{checks/oct60halfstep.cc}} gives
\[
\begin{array}{c|rr|rrr}
 d&m&B&|p_0(r)|&|p_1(r)|&p_2(r)^2+p_3(r)^2\\\hline
 12&8&256&4&4&0\\
 20&4&128&0&0&16
\end{array}
\]

\smallskip
\noindent\emph{Equality in the projection bound.}
Assume $s_{20}\ne0$ and put $e=e_{20}$,
$D=2s_{20}=\pm1/2$. The first row is excluded by
the last argument of Section~\ref{sec:oct60transitive},
since it exhausts the off-induction cost at twenty.
For the second row put
\[
        x=Xe-De,\qquad y=Ye,\qquad w=We-e/2
\]
and denote restriction to the four positions, extended
by zero, by a subscript $K'$. The orthogonal vectors
$x,y$ have squared norms $1/2,1/4$. Their restrictions
are proportional, with squared norms $1/4,1/8$.
Thus the Bessel inequality of
Section~\ref{sec:oct60transitive} is an equality.
In particular $x_{K'}=x/2+\lambda y$ for some scalar
$\lambda$. As $WXe=Xe$ and $Wy=-y$, we obtain
\[
  \langle x_{K'},w\rangle=D/4,\qquad
  \|w_{K'}\|^2=1/16,
\]
the second equality again by proportionality.
But the four entries of $8W$ at each such position on
the powers of $\sigma$ are $(a,b,-a,-b)$ by the
negative action at $\theta$, with $a,b$ integral as
in Section~\ref{sec:oct60period}. The other four are
their negatives. Hence the squared norm is
$(a^2+b^2)/8$, a contradiction.

\smallskip
\noindent\emph{The estimates.}
The two vanishings of Section~\ref{sec:oct60quantum}
now hold for all fourteen tuples under consideration.
Use its tangent test with $L=M'=N=0$ and change only
the cost at fifteen to
\[
           (\max\{|a-\mathrm i b|,3t/2\}+|b|)/2
\]
by Section~\ref{sec:oct60low}, with $a,b$ the first
two Fourier multipliers. For $z_0>l+2^{-440}$,
$l=.1322$, use zero tangent and
$10^5(x,y,t)=(329706,229706,100000)$. Next take
\begin{align*}
  10^5(x,y,t)&=(1278984,1534943,467858),\\
  10^5 r&=(47024,100684,75034,106784,107947,144290,143743).
\end{align*}
The endpoint margins at $l,1/7$ exceed $1/100$, as
checked in \rankfile{checks/oct60halfstep.py}{\nolinkurl{checks/oct60halfstep.py}}.
\end{proof}
\section{The two imaginary phases and a proportionality at twenty}
\label{sec:oct60imaginary}

\begin{proposition}\label{prop:oct60imaginary}
All $30$ remaining tuples with $t_5=0$ are impossible.
At most $88$ tuples in nine orders can occur at conductor sixty.
\end{proposition}
\begin{proof}
They have $v_5=-1$, $t_{15}=v_{15}=1$, $r_{15}=1/2$,
$s_{12}=0$ and $|s_{60}|=1/4$. Use the operators of
Sections~\ref{sec:oct60miss}, \ref{sec:oct60twofive}
at twelve and twenty respectively. Let $Q_d$ be the
block projection of Section~\ref{sec:oct60quantum} for
$d=12,20$. Recall that $Q_d$ commutes with the corresponding
$M$ and fixes $e_d$. Set
\[
       h=\sqrt5\,|\widehat y_5|,\qquad
       J_d=\sqrt d\,|\widehat p_d+\widehat y_d/2|.
\]
Here $\widehat p_5=0$. The four-entry condition on both
imaginary phases in Section~\ref{sec:oct60quarter} gives
$h^2\le8u_{12}/9+1/36$. We will prove
\[
\begin{array}{c|r|ccc}
 4(u_{12},u_{20},u_{60})&\text{tuples}
 & h\le & J_{12}\le & J_{20}\le \\ \hline
 (2,4,2)&20&\sqrt{17}/6&4/5&1\\
 (3,3,3)&10&5/6&9/10&2/3+\sqrt{5/72}
\end{array}
\]
The verification uses \rankfile{checks/oct60imaginary.cc}{\nolinkurl{checks/oct60imaginary.cc}}
and \rankfile{checks/oct60imaginary.py}{\nolinkurl{checks/oct60imaginary.py}}.

At order indices $18,32$ the projective test for an
off-induction entry at phase one with $c_0$ of odd
Gaussian norm, as in Section~\ref{sec:oct60shared},
gives the codes $120,128,129,262,263,510$.
Code $510$ is impossible since its sign is $\chi_5$
and $PSe_5=0$. The other codes miss induction at both
three and five as in Section~\ref{sec:oct60halfstep}.
The same holds at index $38$ by Section~\ref{sec:oct60shared}.

\smallskip
\noindent\emph{The first line.}
The bound at twenty follows from $u_{20}=1$.
In sixteen tuples $|w_{12}|=1/2$ and the separation at
three of Lemma~\ref{lem:oct60contact} holds.
Use the cost of Section~\ref{sec:oct60miss} with
$(a,b,c)=(1,1/2,0)$ and $\lambda=\tfrac25\operatorname{sgn}(w_{12})$.
This gives $1/2+3/10=4/5$ at twelve.

The other four have order index $18$ or $32$.
Again $Q_{12}We_{12}=Q_{12}We_{60}=0$.
Indeed a singleton in Lemma~\ref{lem:oct60contact}
misses induction at three, and otherwise all positions
have odd Gaussian norm, as just treated.
Also $Xe_{60}=\pm(e_{60}+We_{60})/2$ by equality in the
first moment bound at sixty, since $X$ is supported on
$W=1$. Thus every off-induction position meeting induction
at three has zero cost at sixty.

On $Xe_{12}$, such an orbit has length $m=8$ or $4$
with $\rho$ acting negatively in the latter case.
In the phase-one list take only even Gaussian norms and
zero cost at sixty. Require $m$ positions as in
Section~\ref{sec:oct60quantum}. Every positive cost at
twelve on such an orbit is $256$, exhausting the column.
Hence $Q_{12}Xe_{12}$ is zero or $Xe_{12}$.
In either case $\langle XM\rangle=0$, using in the latter
case $WXe_{12}=Xe_{12}$ and $Q_{12}We_{12}=0$.
Subtracting $2/5$ from $H$ in $\langle XMH\rangle$
bounds $\sqrt{12}|\widehat p_{12}|$ by $3/10$.
The second rotation contributes at most $1/2$.

\smallskip
\noindent\emph{The second line.}
These are order indices $32,38$, with
$w_{12}=w_{20}=w_{60}=0$. For $Ye_{12},Ye_{20}$
repeat the contact tests of Section~\ref{sec:oct60quantum}
on the phase-one rows. Only nonunits need consideration.
Apart from the real case already excluded in
Section~\ref{sec:oct60transitive}, they give exactly the
two possibilities of Section~\ref{sec:oct60halfstep},
both at index $32$. Thus the eight tuples with $s_{20}\ne0$
have both vanishings there, giving $J_{12}\le3/4+3/20$
and $J_{20}\le3/4+1/6$.

For the last two, $s_{20}=0$ at index $32$.
Use Section~\ref{sec:oct60sixnorm}. Here the induction
entries of $32C$ on the powers of $\sigma$ are
$(8,4,0,4)+\mathrm i(1,-1,1,-1)$ up to conjugation.
Thus the same ratio $\lambda_\sigma$ has the real parts
equal modulo four and imaginary parts of valuation two.
The four-column test for $4W$ gives $2293$ multisets
per tuple. Throughout their supports $c_0$ has odd
Gaussian norm. Hence
\[
                Q_d We_d=e_d/2\qquad(d=12,20).
\]
At twelve the possible eight-position contact of $Ye_{12}$
would exhaust its norm. In either case $\langle YM\rangle=0$,
as in Section~\ref{sec:oct60contactpair}. This gives the
same bound at twelve by subtracting $2/5$ in the second
term.

\smallskip
\noindent\emph{Proportionality.}
At twenty put $e=e_{20}$, $x=X\bar e$, $y=Y\bar e$,
$Q=Q_{20}$ and
\[
              r=\langle x,Me\rangle,\qquad
              v=\langle y,Me\rangle .
\]
If $v=0$ we have the bound $11/12$ as above. Otherwise
$Qy$ is neither zero nor the whole of $y$, since
$\langle y,MWe\rangle=-v$. Each possible contact on
$y$ has four positions and uses squared norm $1/8$.
Thus there is exactly one such orbit $K'$.
On it $\|x_{K'}\|^2=1/4$ and
\[
             y_{K'}=\lambda x_{K'},\qquad
             \lambda=(\pm1\pm\mathrm i)/2 .
\]
Indeed in the second row of the table of
Section~\ref{sec:oct60halfstep} we have
$|\Im c_0|=|\Im c_1|=2$ and $c_{j+2}=-c_j$.
The two real differences for the second rotation have
squared sum sixteen, so one vanishes and the other has
modulus four. Taking the ratio gives the formula.

In the phase-one list every contact on $x$ uses a
multiple of $128$ in the cost at twenty, as in
Section~\ref{sec:oct60quantum}. Since $x$ is orthogonal
to $y$ but the restrictions to $Q$ are not, we have
$\|Qx\|^2=1/4$ or $1/2$. For $1/4$ we have
$v=\bar\lambda r$, $|v|\le1/4$ by the mass of $W=-1$,
so $|r+\mathrm i v|\le\sqrt{5/16}$.
For $1/2$ the two restrictions to $1-Q$ have squared
norms $1/4,1/8$ and inner product $-\lambda/4$.
Thus $(1-Q)y=-\lambda(1-Q)x$. Pair with $MWe$ and use
$Q MWe=Me/2$, obtaining
\[
           -3v/2=-\bar\lambda r/2,\qquad
           \langle x_{K'},Me\rangle=r/3.
\]
Now $Qx-x_{K'}$ and $x_{K'}$ are orthogonal with
squared norms $1/4$ each. Thus $20|r|^2/9\le1$
by Bessel's inequality and
$|r+\mathrm i v|\le(3/\sqrt{20})\sqrt{25/18}$.
Subtract $1/3$ from $LH$ in
Section~\ref{sec:oct60twofive}, using the bound $2/3$
on the remainder and the two disjoint masses of total one.
This gives
\[
             J_{20}\le2/3+|r+\mathrm i v|/3
                    \le 2/3+\sqrt{5/72}.
\]

Finally inversion at $p+y/2$ gives
\[
 \frac32\le
  \frac{2\sqrt5+\sqrt2}{3\sqrt{15}}+
  \frac h{2\sqrt5}+\frac{J_{12}}{\sqrt{12}}
  +\frac{2J_{20}}{\sqrt{20}}+\frac1{\sqrt{60}}
  +10^{-8}<1.499 ,
\]
using the first two costs of Section~\ref{sec:oct60quarter}
and $J_{60}\le1$. This proves the proposition.
\end{proof}
\section{A dyadic character followed by the odd Weyl}
\label{sec:oct60twopure}

\begin{proposition}\label{prop:oct60twopure}
At conductor sixty at most $50$ tuples in five orders can occur.
\end{proposition}
\begin{proof}
Take the tuples of Section~\ref{sec:oct60imaginary} with
$t_{15}=1/2$, except those at order index $18$ with
$w_{60}=0$. Thus
\[
  r_{15}=1/2,\quad r_5=v_{15}=0,\quad t_5=v_5=1,\quad
  s_{20}=0,\quad |s_{12}|+|s_{60}|=1/4.
\]
Exactly one of $s_{12},s_{60}$ is nonzero.
The triples $4(u_{12},u_{20},u_{60})$ are $(2,4,2)$
in $34$ cases and $(3,3,3)$ in four.

\smallskip
\noindent\emph{The two supports.}
Use $J,H_-$ of Section~\ref{sec:oct60pairedcost}.
We have $VH_-=H_-$ and
\[
       C^{-1}H_-=CH_-=(W_5-J+H_-)/2
\]
as in Section~\ref{sec:oct60regular}.
Write $c_g(Z)=32 C_{Z,A_g}$. Call a support pure if on it
$c_g(Z)=c_0(Z)\chi_5(g)$ with $c_0(Z)=\pm4$ or $\pm8$.
In the joint list of Section~\ref{sec:oct60fiveorbit},
filling the costs at five on the two phases, each support
is either pure or satisfies the four-entry condition there.
The list uses the row restriction of
Section~\ref{sec:oct60contactcost}. Both vectors are integral.

Suppose $H_-$ is pure. Put $f=\lambda_\tau$, the local
character ratio $c_\tau/c_0$ on the principal block.
It equals one on this support. Thus $F_2(f)H_-=H_-$,
taking the same square root at twist $-1$.
Lemma~\ref{lem:localadjacent} gives
$C\operatorname{diag}(f^2)C^{-1}H_-\equiv H_-\bmod2$.
At the vacuum, writing $c_g=c_g(0)$, we obtain
\[
 \sum_g\chi_5(g)c_g\big(f(A_g)^2-1\big)
    \equiv\sum_{Z\in\operatorname{supp}J}
         J_Z c_0(Z)\big(f(Z)^2-1\big)\pmod{128}.
\]
For $g=\sigma^j$ we have $c_g=x_j+\mathrm i y_j$,
$(x_j)=(8,4,0,4)$, $y_j=\pm1$.
Pair with $g\tau$, so the two values of $c$ are
conjugate and $f(A_g)=\overline c_g/c_g$.
The pair contributes $-8\chi_5(g)x_j/(x_j^2+1)$.
The sum $-64/65+64/17$ is zero modulo $128$.
If $J$ satisfies the four-entry condition, orient by $J$.
There are two conjugate pairs, by the action at $\tau$.
For each pair with entries $4\pm\mathrm i y$ the contribution is
$-32y^2/(16+y^2)\equiv-32\bmod128$ since $4\nmid y$.
This is impossible, so $J$ is pure as well.

Take instead $f=\lambda_\sigma$, equal to $-1$ on
both supports. The column
$C\operatorname{diag}(1+f)C^{-1}H_-$ is integral at two
by Lemma~\ref{lem:localrotation}. It remains integral
after application of $O=S_*$. Reading the vacuum gives
\[
    \sum_g g(q)\chi_5(g)
              \left(1+\frac{c_{g\sigma^{-1}}}{c_g}\right)
                          \equiv0\pmod{64}.
\]
None of the projective residues of $q$ modulo sixteen
from Section~\ref{sec:oct60wide} pass. The check in
\rankfile{checks/oct60twopure.cc}{\nolinkurl{checks/oct60twopure.cc}} also verifies the precision,
testing the congruence at sixteen times each basis vector.
As in Section~\ref{sec:oct60low} use both dyadic primes.
Thus $H_-$ satisfies the four-entry condition.

\smallskip
\noindent\emph{The angular bounds.}
Put $h=\sqrt5\,|\widehat p_5+\widehat y_5|$.
For $(2,4,2)$ the comparisons of
Section~\ref{sec:oct60pairedcost} give $h\le2/3$.
Indeed a single orbit gives $h^2\le5/12$, and in type
twelve with two orbits only two exceptional pairs can
exceed $.657$, each giving at most $2/3$.
Vacuum inversion at $p+y$ gives
\[
  2\le\frac{\sqrt2+1}{\sqrt{15}}+\frac{2}{3\sqrt5}
       +\frac{3}{2\sqrt{12}}+\frac{2}{\sqrt{20}}
       +\frac{3}{2\sqrt{60}}+10^{-8}<1.996 .
\]

For $(3,3,3)$ use $h\le .792$ as in
Section~\ref{sec:oct60ynorm}.
All four tuples are at index $32$, with
$w_{12}=w_{20}=w_{60}=0$. Repeat the contact table of
Section~\ref{sec:oct60halfstep}. Its two rows cannot both
occur. Indeed, on the first orbit $Y e_{20}$ vanishes
and the cost for $X e_{20}$ is $256$. The second orbit
uses the remaining $128$, since $s_{20}=0$.
On this orbit the two vectors are nonzero and proportional,
contrary to orthogonality. Thus at least one vanishing of
Section~\ref{sec:oct60quantum} holds. At twenty it gives
\[
  2\le\frac{\sqrt2+1}{\sqrt{15}}+\frac{.792}{\sqrt5}
       +\frac{5}{4\sqrt{12}}+\frac{13}{6\sqrt{20}}
       +\frac{5}{4\sqrt{60}}+10^{-8}<1.985 .
\]
For the vanishing at twelve repeat the tangent test of
Section~\ref{sec:oct60halfstep} with the coefficient of
$|b|$ restored to $1/2$ at twenty. At five use
\[
       \big(|a-t-b|+2\cdot.792\,|(a-t)/2+b|\big)/3 .
\]
Indeed on the two parts of masses $1/3,2/3$ of
Section~\ref{sec:oct60low} the factors for $\widehat p_5$
are $1,-1/2$, and for $\widehat y_5$ both are $-1$.
Hence $h$ is exactly the absolute normalized expectation
of the scaled odd Weyl on the second part.
Use $(x,y,t)=(14,13,1)$ with zero tangent, giving
$z_0>l+2^{-440}$ for $l=.142$. Then take
\[
   (x,y,t)=(12,17,1/5),\qquad 4r=(2,4,3,5,5,6,5).
\]
Both endpoint margins on $[l,1/7]$ exceed $.08$,
as checked in \rankfile{checks/oct60twopure.py}{\nolinkurl{checks/oct60twopure.py}}.
\end{proof}
\section{A common character on the two four-entry supports}
\label{sec:oct60twotype}

\begin{proposition}\label{prop:oct60twotype}
At conductor sixty at most $20$ tuples in four orders can occur.
\end{proposition}
\begin{proof}
Take the tuples of Section~\ref{sec:oct60twopure} with
$t_{15}=1$, $s_{20}=0$ in the orders of indices $18,20,32$.
There are $2,4,24$ respectively. They have
$r_{15}=1/2$, $r_5=0$, $v_{15}=v_5=t_5=1$.

Use the same joint list on $J,H_-$ as there.
Both supports satisfy the four-entry condition of
Section~\ref{sec:oct60fiveorbit}. Orient each row $c_g$
by the sign of the corresponding entry of $J$ or $H_-$.
Thus
\[
      c=4\chi_5+\mathrm i(a\chi_{12}+b\chi_{60}).
\]
For each compatible pair of lists one line of the
following table covers all eight positions.
\[
 \begin{array}{c|c|c}
        k&\text{a single imaginary mode}&
               \text{both modes }(|a|,|b|)\\\hline
   \sigma\tau&b=0&(1,2)\\
   \sigma&a=0&(2,1)
 \end{array}
\]
To check the table, first verify the statement on each
support separately. Then repeat the joint test twice,
retaining only the first line on one support and the second
on the other. Both lists of pairs are empty.

Take $f=\lambda_k$ from the applicable line.
We claim that on each support $L=J,H_-$,
\[
      \sum_{Z\in\operatorname{supp}L}
         \alpha_Z(1+f(Z))\equiv0\pmod{64},
      \qquad \alpha_Z=32L_Z S_{Z,0}.
\]
Where only one mode occurs in the imaginary part,
$f=-1$. Otherwise the four rows are distinct and
transitive under the odd diagonals. On the first line
write $(a,b)=(\epsilon,2\delta)$, on the second
$(a,b)=(2\delta,\epsilon)$, with $\epsilon,\delta=\pm1$.
Then $1+f=4\mathrm i\delta/(4+\mathrm i(\epsilon+2\delta))$.
Put $s=\sqrt3$, $t=\sqrt5$. By
Section~\ref{sec:oct60fiveorbit} the oriented entries have
the form
\[
           \alpha_Z=A t+\epsilon B u+\delta D v,
\]
where $(u,v)=(s,st)$ or $(st,s)$ respectively.
Here $A,B,D$ are rational and integral at two.
Indeed $\alpha_Z$ is a dyadic unit of residue one,
and one may first use the integral basis
$1,\phi,s,s\phi$ at two with $\phi=(1+t)/2$.
The reduction of $\phi$ generates $\F_4$,
forcing the coefficient of $s\phi$ even.
Also $2t\in A_2$ in each of the three orders,
so $80 A=\Tr(2t\alpha_Z)$ is divisible by $32$.
Summing over the two signs gives
\[
      (608 A t-256\mathrm i B u+1344\mathrm i D v)/425
                    \equiv 0\pmod{64},
\]
since $A$ is even.

Apply $O C\operatorname{diag}(1+f)C^{-1}$ to $H_-$
as in Section~\ref{sec:oct60twopure}. By the claim
only induction contributes to the vacuum congruence,
so with $c_g(0)=32C_{0,A_g}$ we have
\[
        \sum_g g(q)\chi_5(g)
              \left(1+\frac{c_{gk^{-1}}(0)}{c_g(0)}\right)
                          \equiv0\pmod{64}.
\]
The same projective test excludes both choices of $k$
on all thirty tuples. The checks are in
\rankfile{checks/oct60twotype.cc}{\nolinkurl{checks/oct60twotype.cc}}.
\end{proof}
\section{The two second-rotation contacts at order index thirty-two}
\label{sec:oct60jointsecond}

\begin{proposition}\label{prop:oct60jointsecond}
At conductor sixty at most $12$ tuples in three orders can occur.
\end{proposition}
\begin{proof}
The eight remaining tuples at order index $32$ have
\[
 t_{15}=t_5=v_{15}=v_5=1,\qquad r_{15}=1/2,\quad r_5=0,
\]
\[
   u_{12}=u_{20}=u_{60}=3/4,\qquad
   w_{12}=w_{20}=w_{60}=0,\qquad |s_{20}|=1/4 .
\]
The joint list filling the costs at five and fifteen
gives the four-entry condition on both supports.
Thus Section~\ref{sec:oct60ynorm} gives
$\sqrt5\,|\widehat p_5+\widehat y_5|\le .792$.

We have both vanishings of Section~\ref{sec:oct60quantum}.
Indeed repeat the orbit test at twelve and twenty from
Section~\ref{sec:oct60halfstep}. Since $v_{15}=1$ the
off-induction entries of $V$ at twist one again have
zero real part, so use $L$ without the modification
there. The unit cases are excluded exactly as in that section.
For the other cases the table there gains just the
real row of Section~\ref{sec:oct60transitive}, possible
at either conductor, with $m=8$ and one nonzero entry
of $r$, of modulus four. The same exclusion applies
because the primitive eighth root rows are purely imaginary
with entries of modulus at most three on scale $32$.
The two original rows are excluded as in
Section~\ref{sec:oct60halfstep}, since $|s_{20}|=1/4$.
The row checks are in \rankfile{checks/oct60jointsecond.cc}{\nolinkurl{checks/oct60jointsecond.cc}}.

Using the resulting bounds $3/10,1/3$ for the normalized
second entries at twelve and twenty, vacuum inversion
at $p+y$ gives
\[
  2\le \frac{4\sqrt2+\sqrt5}{3\sqrt{15}}+
     \frac{.792}{\sqrt5}+\frac{21}{20\sqrt{12}}+
     \frac{13}{6\sqrt{20}}+\frac{5}{4\sqrt{60}}+10^{-8}
       <1.983 .
\]
\end{proof}
\section{The two odd local projections and the last involution}
\label{sec:oct60project}

\begin{proposition}\label{prop:oct60project}
At conductor sixty at most six tuples in three orders can occur.
\end{proposition}
\begin{proof}
Take order index $38$ with
\[
  t_{15}=t_5=v_{15}=v_5=1,\qquad r_{15}=1/2,\quad r_5=0,
  \qquad u_d=3/4,\quad w_d=0\quad(d=12,20,60).
\]
There are four tuples with $s_{12}=0$, $|s_{20}|=1/4$
and two with $|s_{12}|=1/4$, $s_{20}=0$.
Use $X,Y,M$ as in Sections~\ref{sec:oct60miss}
and~\ref{sec:oct60twofive}, and $Q_3,Q_5$ for the projections
onto the geometric blocks of induction at the respective primes.

\smallskip
\noindent\emph{Supports.}
First $Q_3Ye_{12}=Q_5Ye_{20}=0$ by exactly the row
test of Section~\ref{sec:oct60quantum}. Also the four
imaginary parts $b_j$ in Section~\ref{sec:oct60sixnorm}
again have valuation two. Thus $4W$ has integral columns
on induction. We claim that, up to discarding impossible cases,
\begin{equation}\label{eq:oct60project}
        Q_3 W e_d=Q_5 W e_d=e_d/2 \qquad (d=12,20),
\end{equation}
also on the conjugate mode.

Here are the finite details, in \rankfile{checks/oct60project.cc}{\nolinkurl{checks/oct60project.cc}}.
Use the joint list filling the costs at fifteen and five.
Retain its phase-one component, then independently the
phase-one rows of the four columns of squared norm six,
forgetting their $W$ entries. As in
Section~\ref{sec:oct60contactcost}, take the greater
multiplicity for each signed row orbit and fill the
remaining costs. These three lists respectively have
sizes $245,167,406$ per tuple in the first group,
$235,290,733$ in the second.

In a completion bound the off-induction costs $a,b$
at twelve on $Q_3$ and at twenty on $Q_5$.
Omit the rows with $c_0$ of odd Gaussian norm,
by Section~\ref{sec:oct60shared}. For each other row
orbit take all its positions rounded down to a multiple
of eight, or of four when the respective sign condition of
Section~\ref{sec:oct60quantum} holds. The actual costs
are multiples of $128$, by that same orbit test.
In the first group, when the bound on $a$ exceeds $128$,
there are eight possible sets of row orbits of positive
cost at fifteen or five. Restrict to each such set for
these costs on phase one and repeat the joint test.
The four-entry condition always holds on $H_-$,
giving the contradiction of Section~\ref{sec:oct60jointsecond}
by its estimate at $p+y$. The other completions group by
the two bounds as follows.
\[
 \begin{array}{c|rrrrr}
   &(0,0)&(0,128)&(0,256)&(0,384)&(128,128)\\\hline
 s_{12}=0&299&80&0&0&9\\
 s_{20}=0&467&173&74&9&10
 \end{array}
\]
In all these completions every off-induction row of the
four columns has $c_0$ of odd Gaussian norm,
proving \eqref{eq:oct60project} by the same separation.

\smallskip
\noindent\emph{Consequences.}
For the phase-one expectation write brackets as in
the two sections defining $M$, so at twenty the pairing
is with the conjugate mode. Equation~\eqref{eq:oct60project}
gives $\langle WM\rangle=\langle M\rangle/2$.
Moreover for any spectral projection of the compressed
local operators at three or at five the expectation
with $W$ is half its expectation, now pairing with
the original mode. Indeed these projections preserve
the geometric blocks, and we use the equation on
each of $e,\bar e$ individually. Thus their distributions
on $W=1,-1$ are in proportion $3:1$.

At twelve if the cost bound is $128$ use
$|\langle XM\rangle|\le\sqrt{4s_{12}^2+1/4}$ as in
Section~\ref{sec:oct60quantum}. At twenty with $s_{20}=0$
we have $|\langle XM\rangle|\le1/\sqrt2$, improved to
$1/2$ when the cost bound is $128$. Indeed let $b'\le b$ be the actual
cost. Then $\|Q_5Xe_{20}\|^2=b'/512$, proving the
bounds for $b'\le256$. The only larger possibility
is $b'=384$, using the entire squared norm $3/4$.
In that case $MX e_{20}$ is in $Q_5$ and fixed by
$W$, giving
$\langle XM\rangle=0$ by \eqref{eq:oct60project}.

\smallskip
\noindent\emph{The first group.}
Use inversion at $p+y$. At twelve the normalized cost is
at most $.95$, since subtracting $2XM/5$ leaves first
cost at most $.75\cdot .6$ and we add $.4\cdot .5$
and second cost $.3$.
At twenty take $2s_{20}=1/2$, using simultaneous
negation of $X,Y,M$ if necessary. Subtract
$(W-1/2)M/2$ and $6\mathrm i YM/7$ from the expression
there. For $(j,k)\in\mathcal J$ of Section~\ref{sec:oct60twofive}
put $r_j=1/8$ if $j=-1/3$, zero otherwise.
Add $r_j$ to the cost on $W=1$ and subtract $3r_j$
on $W=-1$, using the distribution just proved.
For $g=1,-1/7$, the costs at the two endpoints of $X$
are bounded by
\[
     |g j-1/4|+r_j\le3/4,\qquad
     |-g j-1/4|+r_j\le5/4 .
\]
On $W=-1$ use
$|3/4+\mathrm i(2g j-6/7)|-3r_j\le11/8$.
Their weights are $5/8,1/8,1/4$, giving $31/32$.
Thus
\[
  2\le \frac{.95}{\sqrt{12}}+
  \frac{4\sqrt2+\sqrt5}{3\sqrt{15}}+
  \frac{31}{16\sqrt{20}}+\frac1{\sqrt5}+
  \frac5{4\sqrt{60}}+10^{-8}<1.996 .
\]

\smallskip
\noindent\emph{The second group.}
Call the column $(128,128)$ case B and the other
columns case C. Use the tangent test with $t>0$ and
no third multiplier. At fifteen and five take the
costs of Section~\ref{sec:oct60low}, at sixty
$\tfrac34\max(|a|,3t/2)+|b|/2$, where $a,b$
now denote the first two Fourier multipliers.
At twenty take complex $\lambda,\mu$, and use
\[
  J_{20}=D|\lambda|+
       \max_{(j,k)\in\mathcal J}
       \left\{\tfrac34\max_g|g(ja+\mathrm i kt)-\lambda|
                 +\tfrac14\max_g|2\mathrm i gj b-\mu|\right\}
\]
with $g=1,-1/7$ and $D=1/2,1/\sqrt2$ in B,C respectively.
Indeed subtract $\lambda XM+\mu YM$ and use the common
distribution on the two parts.

At twelve arrange $2s_{12}=1/2$ as before.
For $L>0$ in B subtract $LXM$, paying $K=L/\sqrt2$
and putting $e=0$. In C subtract $L(X-(1+W)/3)M$,
paying $K=0$ and putting $e=2L/3$. This is valid since
$Q_3Xe_{12}=e_{12}/2$ in C. Put $S=4|b|/105$.
Take
\[
 J_{12}=K+\frac{5F(1)+F(-1)}8+\frac{11|b|}{35},
\]
\[
 F(\delta)=\max\left\{
   3t/2-10S,\
   \max_{g=1,-1/7}|\delta(ga-L)+e|-S,\
   \max_{g=-1/5,1/35}|\delta(ga-L)+e|\right\}.
\]
Indeed partition first by the level-one projection
at three, on whose complement $M=0$, then by the fixed
projection at five. On $W=1$ subtract $10S$ from the
cost on the complement at three, and $S$ on the fixed
part at five. Add three times each adjustment on $W=-1$.
The spectrum of the product away from two and three
lies in $[-1/7,1]$ on the fixed part at five, and in
$[-1/5,1/35]$ otherwise. This gives $F$.
On $W=-1$ replace this product by its difference from
$3/7$ since $\langle YM\rangle=0$. The adjusted cost is
at most $44|b|/35$ there, including $33S$ on the
complement at three.

The rational multipliers are in
\rankfile{checks/oct60project.py}{\nolinkurl{checks/oct60project.py}}. They first give
$z_0>l+2^{-440}$ with $l=.1258,.12369$ in B,C.
Both endpoint margins on $[l,1/7]$ exceed $10^{-4}$.
\end{proof}
\section{A four-dimensional space orthogonal to the indicators}
\label{sec:oct60indicator}

\begin{proposition}\label{prop:oct60indicator}
At conductor sixty at most four tuples in two orders can occur.
\end{proposition}
\begin{proof}
Take the last two tuples at order index $18$. They have
\[
 t_{15}=r_{15}=1/2,\quad t_5=v_5=1,\quad v_{15}=r_5=0,
 \qquad (u_{12},u_{20},u_{60})=(1/2,1,1/2),
\]
with $|s_{60}|=1/4$ and all other $s_d,w_d$ zero.
We show that $Ye_{12}$ misses induction at three,
using the notation of Section~\ref{sec:oct60miss}.

\smallskip
\noindent\emph{Contact.}
Use the rows of Section~\ref{sec:oct60halfstep} on
$T_2=1$ off induction. Thus $c_j=x_j+\mathrm i y_j$ and
\[
   16V_{Z,A_{\sigma^j\tau^k}}
    =(x_j-x_{j+2})/2+\mathrm i(-1)^k r_j.
\]
Here $r=(a,b,a,b)$ since $Ye_{20}=0$. At $Z$ in the support
of $Ye_{12}$ meeting induction at three, the orbit has
length $m=4,8$, with $c_{j+2}=-\overline c_j$ if $m=4$.
For $v_2(c_0)=0$ take $m=8$ as in that section.
Indeed the unit test gives the same codes
$120,128,129,262,263,510$, with only $510$ possible
at three, of sign $\chi_5$ up to overall sign.

Set $f=2^{\lfloor v_2(c_0)\rfloor}$. If $f>4$, all eight
Gaussian entries are nonzero multiples of eight by
equality of valuations. Four such rows would use at
least $4\cdot8\cdot8^2/32^2=2$ of squared norm.
But the total off induction at phase one is only
$1/2+1/2+1/8+1/2+1/16=27/16$ by the Gram table
of Section~\ref{sec:oct60gram}. In the remaining
rows $2f\mid x_j-x_{j+2}$, so $f\mid a,b$ by
Lemma~\ref{lem:localadjoint} as before, also at
fractional valuations.
In the Bessel test of
Section~\ref{sec:oct60transitive}, the fractions of
the squared norms of $Ye_{12}$ and $Ye_{60}$ used on this
orbit are $m(a+b)^2/64$ and $m(a-b)^2/64$ respectively.
Thus $|a|,|b|\le4$. Test each row with the second parity
of Section~\ref{sec:oct60halfstep}, the two Bessel
inequalities, the phase costs and $a+b\ne0$.
The only possibility has
\[
      m=4,\quad |a+b|=|a-b|=4,\qquad
                   c_j\in\{4,-4\}\quad(0\le j<4).
\]
It fills the off-induction phase-one cost at fifteen.

\smallskip
\noindent\emph{The four columns.}
Both $Ye_{12},Ye_{60}$ are now supported on the four labels
of the orbit. The same holds for $Ve_{15},V\bar e_{15}$,
since at fifteen the entire image by $V$ is on this phase
off induction and $PCe=(e+Ve)/2$.
Each column is nonzero. They are mutually orthogonal
by their distinct characters under the odd diagonals.
Thus they span the four coordinate lines together.
Duality fixes all four columns, since it fixes induction
pointwise and commutes with the local operators.
In particular the four labels are self-dual.

Write $\boldsymbol\nu$ for the second indicator column
of the center. By the modular indicator formula of
\cite{NS} and Verlinde, with $J=ST^2S$, we have
\[
          \boldsymbol\nu=S(|J_{0,Z}|^2/p_Z)_Z.
\]
Here $J e_0$ is supported on $T_2^2=1$ by the phase
norms for $V$ of Section~\ref{sec:oct60gram}, since
the odd factors preserve these phases.
Consequently $C T_2^2 C^{-1}$ and its square $W$ fix
$\boldsymbol\nu$. The former agrees with $V$ on
the two modes at fifteen, and the induction indicators
are all one by Corollary~\ref{cor:rotationparity}.
Thus both $V$-images are orthogonal to
$\boldsymbol\nu$. So are both $Y$-images, on which
$W$ acts negatively. This would force all four
indicators to vanish, impossible for self-dual labels.

\smallskip
\noindent\emph{Conclusion.}
We have $\langle YM\rangle=0$ at twelve, hence
$\sqrt{12}|\widehat y_{12}|\le3/5$
on subtracting $2/5$ from $H$ in Section~\ref{sec:oct60miss},
since the mass on $W=-1$ is $1/2$.
In the tangent test with $h=0$ use the costs of
Section~\ref{sec:oct60low} with the actual masses
of Section~\ref{sec:oct60gram}, replacing $|b|$ at twelve
by $3|b|/5$. For $z_0>l+2^{-440}$, $l=.126$, take zero
tangent and $(x,y,t)=(3.06,2.06,1)$. Then take
\[
  100(x,y,t)=(2112,2082,688),\qquad
  100r=(47,99,77,62,165,136,159).
\]
Both endpoint margins at $l,1/7$ exceed $1/20$.
The checks are in \rankfile{checks/oct60indicator.cc}{\nolinkurl{checks/oct60indicator.cc}}
and \rankfile{checks/oct60indicator.py}{\nolinkurl{checks/oct60indicator.py}}.
\end{proof}
\section{Two four-element orbits and the cost at fifteen}
\label{sec:oct60split}

\begin{proposition}\label{prop:oct60split}
At conductor sixty at most two tuples can occur, both at order index $59$.
\end{proposition}
\begin{proof}
We exclude both tuples at index $38$. Their data are
\[
  t_{15}=t_5=v_{15}=v_5=1,\quad r_{15}=1/2,\quad r_5=0,
  \qquad (u_{12},u_{20},u_{60})=(1/2,1,1/2).
\]
Here $|s_{12}|=1/4$, with all other $s_d,w_d$ zero.
Use $C,V,W,O$ as in Sections~\ref{sec:oct60angle}
and~\ref{sec:oct60contact}, setting $P=P_1$ at two,
and use $e=e_{12}$. As in Section~\ref{sec:oct60project}
write $Q_\ell$ for the projection onto the geometric
blocks of induction at $\ell$.

\smallskip
\noindent\emph{The two real modes.}
Use $a,b$ for the two off-induction columns of $4W$ at
$0,A_\sigma$. As in Section~\ref{sec:oct60realpair},
the two powers of the character of $A_\sigma$ give residues
$12,20$ at this index as well. In particular the singleton
is impossible, and $a,b$ have four entries of modulus one
each. All their positions have $c_0$ of odd Gaussian norm by
Lemma~\ref{lem:oct60contact}, where $c_g=32C_{Z,A_g}$.
Consequently
\[
  W e=(a+b)/\sqrt8,\qquad Q_3 W e=Q_5 W e=0
\]
by the separation of Section~\ref{sec:oct60shared}.
Take $X,Y,M,H$ at twelve as in Section~\ref{sec:oct60miss}.
The equality $|2s_{12}|=1/2$ gives
$Xe=\pm(e+We)/2$, by the squared norm $1/2$
and the support on $W=1$. In particular, every
off-induction phase-one position of positive cost
at twelve has odd Gaussian norm.

We also have $\langle YM\rangle=0$. Repeat the contact
test at three in Section~\ref{sec:oct60indicator},
using $16V_{Z,A_{\sigma^j\tau^k}}=\mathrm i(-1)^k r_j$
off induction at phase one and hence the parity test
of Section~\ref{sec:oct60ynorm}. Write $r=(u,v,u,v)$
since $Ye_{20}=0$ at twenty. We need only even
Gaussian norms. On a possible orbit of length $m=4,8$
take $m(u\pm v)^2\le64$ from the two norms.
Whenever $u+v\ne0$, this gives $m=4,\ |u+v|=4$
after the parity test. Thus a contact on $Ye$ would
fill its norm. Then $MYe$ is supported on $Q_3$ and
negated by $W$, proving the vanishing in this case too.

\smallskip
\noindent\emph{Two matrix elements.}
For $h=\sigma,\tau$ put $f(Z)=c_h/c_0$ on the principal block at two,
zero elsewhere. By Lemma~\ref{lem:localverlinde},
$OC\operatorname{diag}(f)C^{-1}$ is integral at two.
Evaluate its vacuum row on $e_{A_g}+e_{A_{\tau g}}$,
$g=1,\sigma$. Writing $\alpha_Z=32S_{Z,0}$ gives
\begin{equation}\label{eq:oct60split}
       \sum_Z \alpha_Z f(Z)\,\Re c_g(Z)/4\equiv0\pmod{128}.
\end{equation}
Only induction and the two lists at $1,-1$ of positive
cost at five or fifteen are involved, by $t_d=v_d=1$ there.

Here are details of the linear test on the joint lists.
For each orbit of rows up to sign choose $c$ and let $z$
be the sum of the corresponding $\alpha_Z$ oriented
by $c$. The sums for the translated rows
$(c_{h^{-1}g})_g$ are $h z$, by the signed action.
Thus a stabilizer up to sign acts on $z$ by that sign.
For multiplicity $n$ put $z=2^k(n+\pi x)$ with
$k=v_2(c_0)=0,1$, $\pi=1+\sqrt3$, $x\in\mathcal O$
at two. Indeed $\alpha_Z/c_0$ has residue one by
Section~\ref{sec:oct60regular}, as does $c_0/2^k$
on these rows. Require also
\[
          \Tr z=0,\qquad
          \Tr\big(z\textstyle\sum_g g A_2\big)
                                     \subset32\Z_2.
\]
On induction take $q$ in the affine span of the projective
list modulo sixteen in Section~\ref{sec:oct60wide}.
Common odd scaling preserves all tests. Use modulus
$4096$ for the stabilizers and the trace-zero equation.
In \eqref{eq:oct60split} take both $u+\sqrt3 v,2v$
for a sum $u+\mathrm i v$, as in Section~\ref{sec:oct60low}.

Filling the two costs at five and fifteen gives $219$
matches per tuple. The linear test leaves $82$. Complete
at phase one using all five costs, giving $156$ choices,
reduced to $138$ by the odd norm requirement at twelve.
Bound the cost at twenty meeting $Q_5$ as in
Section~\ref{sec:oct60project}. If the bound is $b_{20}$, put $D=\sqrt{b_{20}/512}$. Then
$\sqrt{20}|\widehat p_{20}|\le(2+D)/3$
by subtracting one third from the product away from two
and five. Indeed, in the notation at twenty of
Section~\ref{sec:oct60twofive}, we have $s_{20}=0$,
$\|Q_5Xe_{20}\|\le D$ and $M^*\bar e_{20}$ lies in the
range of $Q_5$. Thus $|[XM]_{e_{20}}|\le D$, while
$\|LH-1/3\|\le2/3$.

In $87$ cases $D=0$. On all others the eight off-induction
positions of positive cost at twelve form the disjoint union
$\Omega$ of the supports of $a,b$, by the formula for $Xe$.
The possibilities for the real rows on powers of $\sigma$,
up to sign and translation, are as follows.
\[
\begin{array}{cclc}
 &\text{count}&\text{real rows with multiplicities}&\text{bound on }D\\\hline
 B&18&4\times(4,-4,4,-4),\quad4\times(0,0,0,0)&1/\sqrt2\\
 C&33&8\times(4,0,-4,0)&1
\end{array}
\]
The corresponding imaginary rows are $(1,1,1,1)$ except that the zero
real row also allows $(3,3,-1,-1)$. The checks are in
\rankfile{checks/oct60split.cc}{\nolinkurl{checks/oct60split.cc}}.

\smallskip
\noindent\emph{A product modulo sixteen.}
We show in B and C that the global signs on $\Omega$
are $\chi_{12}$, and that the signs in $We$ are constant
and opposite on two groups of four. Use
$H_0=\{1,\tau,\theta,\rho\}$ on the support of $a$.
Its translate by $\sigma$ is the support of $b$.
At each position the central indicator is $+1$ if
self-dual, since a skew form would give only even
multiplicities on forgetting by Proposition~\ref{prop:oct60positive},
whereas $\alpha_Z/q$ is a unit at two. Also
$\langle a,\boldsymbol\nu\rangle=0$ by
Section~\ref{sec:oct60indicator}.

Set $T=\prod_{a_Z\ne0}\alpha_Z$. Then $T\in\Q(\sqrt5)$,
since $H_0$ acts on $a$ by a sign and permutes its
four entries up to the same coordinate signs as on $\alpha$.
Put $f_Z=\sigma\alpha_Z/\alpha_Z$, $s=\sqrt3$ and $\lambda=2\cos(\pi/10)$. All $f_Z$ are
congruent to the same $\epsilon=\pm1$ modulo four,
since $\sigma q/q,\alpha_Z/q$ belong to
$A_2\subset\Z_2+4\mathcal O$ and are units.
Writing $f_Z=\epsilon(1+4x_Z)$, we have
$\sum f_Z^2\equiv20\bmod32$ as above. Thus
$\sum x_Z$ is even, so $\sum x_Z^2$ is even and
$\sum x_Z\equiv2\bmod4$. In particular
\[
 \sigma T/T\equiv9\pmod{16},\qquad
 T=c(\sqrt5)^i\phi^j,\quad c\in\Q,\quad i=0,1
\]
by the invariant ideal of $T$. Thus $(-1)^{i+j}\phi^{-2j}\equiv9$
modulo sixteen. Reducing first modulo two gives $3\mid j$.
Since $\phi^{-6}=13-8\phi$ and $\phi^{-12}\equiv9$
modulo sixteen, $j/3$ must be even, $i=0$ and
$j\equiv6\bmod12$.

The three possible codes are $120,128,263$ as in
Section~\ref{sec:oct60shared}, with respective signs
$\chi_5,\chi_{12},\chi_{60}$. In C a regular $H_0$ orbit would
give $T=\pm N_{K/\Q(\sqrt5)}\alpha$ on a representative.
For the first two codes $\alpha\,\theta(\alpha)$ is then
a rational multiple of a totally positive unit of
$\Q(s,\sqrt5)$. Indeed $\theta$ preserves the signs, the
valuation in powers of $\lambda$ is even and at three
the exponent at $s$ doubles. By the unit calculation of
Section~\ref{sec:oct60fiveorbit}, the norm of such a
unit to $\Q(\sqrt5)$ is a fourth power of $\phi$.
Indeed the signatures of $\delta,\phi$ are
$\chi_{60},\chi_5$, so the exponent of $\delta$ is
zero and that of $\phi$ is even. The other generators
$\mu,\nu$ have relative norm one. This contradicts the
value of $j$.
Code $263$ makes $a$ constant in sign since $\chi_{60}$
agrees with $\chi_{12}$ on $H_0$. All four positions
would then be non-self-dual.

But in C any non-self-dual pair would give a second by
translation by $\tau$, which changes the row even up to sign.
Indeed duality preserves both $a$ and the row.
Then $\prod f_Z=(f\tau f)^2\equiv1\bmod16$ using either value
$f$, since $\tau(x)=-x$ on the generator of
Section~\ref{sec:oct60base}, so $\tau$ is trivial modulo
two. This contradicts $\sigma T/T\equiv9$.
Thus all labels are self-dual. After excluding the regular
orbit there are two pairs. Their rows are fixed up to
sign only by $\rho$ among the three involutions of $H_0$,
and it acts negatively. Hence $\alpha/s\in K^\rho$.
Here $\rho$ has exponent $19$ and generates inertia at
three, so $K^\rho$ is unramified there. The valuation
in powers of $s$ is odd, leaving only code $128$. The two pairs have opposite signs in
$a$ by the indicators.

In B the four positions of nonzero real row form a single
orbit with stabilizer $\langle\theta\rangle$. They exhaust
$J=PCW_5$. The four-entry argument of
Section~\ref{sec:oct60fiveorbit} using $S_3J=J$ gives
odd valuation in powers of $s$, hence code $128$.
Of these the two on the support of $a$ have distinct
rows up to sign, so they are self-dual. They have the same sign in $a$ since their signature
restricts to $\chi_{12}$ on $H_0$. The indicator sum
then forces both remaining positions to be self-dual
with the opposite sign in $a$.
Their signature agrees with $\chi_{12}$ on $H_0$,
excluding $120$. Code $263$ would require $\theta$ to move
the label by the odd valuation at five. But then the sum of
the four valuations in powers of $\lambda$ is two modulo four,
since each pair has constant valuation, contrary to $i=0$.
Translation by $\sigma$ preserves the signs in $We$ since
$\chi_{12}(\sigma)=1$. This proves the assertion.

\smallskip
\noindent\emph{The common bound.}
For B and C let $u$ be the smaller norm of the two
restrictions of $Se$ to the groups of four of opposite
sign in $We$. In B use the norm of the projection
onto the constants on each group. Indeed in C both groups
are single orbits and the entries are constant on each.
They are positive by the signature, so the other norm
is $u+\sqrt2|\widehat p_{12}|$ by $WSe=Se$.

Arrange the signs of $X,M,Y$ so $Xe=(e+We)/2$ and
the expectations of $XMH,2YMH$ are $L=\sqrt{12}|\widehat p_{12}|$
and $\sqrt{12}|\widehat y_{12}|$, respectively. Put
$U=\sqrt{12}\,u$. Since $Me$ vanishes on $\Omega$ by
separation at three and $XMH e$ there is $\pm\sqrt{12}\,Se$
by Section~\ref{sec:oct60shared} (all these positions
have $T_2=T_*=1$), we obtain
\[
      2(L^2+\sqrt2LU+U^2)\le\|(XH-1/3)Me\|^2.
\]
Write $R$ for projection onto the invariants at five.
Since $Re$ is supported in $Q_5$ we have $\langle WR\rangle=0$.
Subtract $4WR/35$ and $6YM/7$, both of expectation zero, from
\[
       \tfrac57(XH-1/3)^2M^2+2YMH .
\]
The bounds on $W=1,-1$ are $64/315,421/315$ respectively,
each with mass $1/2$ on $e$. Indeed
on the space generated by $e$ the first part has
$(X,Y)=(1,0)$, the second $X=0$.
Use $-1/7\le H\le1$ on $R$, $-1/5\le H\le1/35$
on its complement as in Section~\ref{sec:oct60project}.
Thus, completing the square with $r=.85$ gives
\[
 \sqrt{12}\big(|\widehat p_{12}|+|\widehat y_{12}|+ru\big)
 \le \tfrac{97}{126}+\tfrac7{20}(1+r^2-\sqrt2r)
 <.2749\sqrt{12}.
\]

\smallskip
\noindent\emph{The smaller group in C.}
For $j=15,60$ let $V_j,Z_j$ denote the norms of $Se_j$
on the smaller group and on the remaining off-induction
positions with $T_2=T_*=1$, respectively. By the signature
$V_j\le u$. By the Gram bounds,
\[
  |\widehat p_j|^2+V_j^2+Z_j^2\le
         \begin{cases}(3/4)/15&j=15,\\(1/2)/60&j=60.\end{cases}
\]
Since $We_{60}=(a-b)/\sqrt8$ and $WSe_{60}=Se_{60}$,
$\sqrt2|\widehat p_{60}|\le V_{60}+Z_{60}$.
Replace three fifths of $|\widehat p_{60}|$ by the
corresponding upper bound. After subtracting $.25u$
the coefficients on $|\widehat p_{60}|,V_{60},Z_{60}$
are bounded by $.4,.6/\sqrt2-.25,.6/\sqrt2$ respectively.
Cauchy--Schwarz gives
\[
 |\widehat p_{60}|+|\widehat y_{60}|-.25u
 \le\sqrt{(.5825-.15\sqrt2)/120}+1/\sqrt{60}<.1847.
\]

Use the character $\xi(2)=-\mathrm i$ at fifteen and
put $d=(PCP-1/2)\bar e_{15}$. Since $(PCP)^2=(1+PCP)/2$
on the even level-one space and $Ve_{15}=e_{15}$,
\[
  2\langle d,S e_{15}\rangle
    =\langle\bar e_{15},O e_{15}\rangle
    =\pm\mathrm i\,\widehat y_{15}.
\]
The squared norm of $d$ is $1/2$, disjoint from induction.
On the smaller group the real rows give entries
$1/\sqrt{32}$ times fourth roots of unity.

Use $A=.25+.4\mathrm i,\ B=-\mathrm i A$ at fifteen in
Section~\ref{sec:oct60low}. The first endpoint
$A-\mathrm i B$ vanishes. The second endpoint has
modulus $3|A|/2$ and weight $1/3$.
For the remainder put $a'=1-A,\ b'=1-B=.6+.25\mathrm i$.
On the smaller group, if $w$ is an entry of $Se_{15}$,
then $|\Re w|+|\Im w|$ is at most the corresponding
entry of $Se$ by the signature, since the character takes
fourth roots of unity. For any fourth root $\zeta$,
\[
 |\Re(\zeta b'w)|\le
   \tfrac{.6}{\sqrt2}(|\Re w|+|\Im w|)
                      +(.6-.6/\sqrt2)|w| .
\]
The smaller group therefore contributes at most
$.6u+(.6\sqrt2-.6)V_{15}$ to $2|\Re(b'\widehat y_{15})|$.
The remainder contributes at most $\sqrt6|b'|Z_{15}$,
since the remaining squared norm of $d$ is $3/8$. Hence
\[
 2|\Re(\widehat p_{15}+\widehat y_{15})|-.6u
 \le\frac{|A|}{\sqrt{15}}+
 \sqrt{\frac{4|a'|^2+6|b'|^2+(.6\sqrt2-.6)^2}{20}}
 <.6456.
\]

Finally apply inversion at $p+y$, with
$J=(4\sqrt2+\sqrt5)/(3\sqrt{15})$.
For $D=0$ use $\sqrt{12}|\widehat y_{12}|\le.6$
by subtracting $2/5$ from $H$ using $\langle YM\rangle=0$.
Including an error below $10^{-8}$, the upper bounds for two are
\[
\begin{array}{cl}
 D=0&1.1/\sqrt{12}+J+4/(3\sqrt{20})+1/\sqrt5+1.5/\sqrt{60}<1.94,\\
 B&.2749+J+(4+\sqrt2)/(3\sqrt{20})+1/\sqrt5+1.5/\sqrt{60}<1.999,\\
 C&.2749+.6456+2/\sqrt{20}+1/\sqrt5+.1847<1.9997.
\end{array}
\]
All three are contradictions. The rational checks are in
\rankfile{checks/oct60split.py}{\nolinkurl{checks/oct60split.py}}.
\end{proof}
\section{The last estimate at conductor sixty}
\label{sec:oct60unitary}

\begin{proposition}\label{prop:oct60unitary}
The two tuples of Proposition~\ref{prop:oct60split} are impossible.
\end{proposition}
\begin{proof}
In both tuples $t_{15}=t_5=v_{15}=v_5=1$, $r_{15}=r_5=0$
and $u_{12}=u_{20}=u_{60}=3/4$.
We have $|s_{12}|=1/4$, with the other $s_d,w_d$ zero.
We retain the notation of Section~\ref{sec:oct60contactcost}.
In particular $e=e_{12}$, and $Q$ projects onto the union
of the geometric blocks meeting induction at three.

\smallskip
\noindent\emph{The rows.}
Both supports at five satisfy the four-entry condition.
Assume $\langle YM\rangle\ne0$ at twelve, as otherwise
the estimates of Section~\ref{sec:oct60ynorm} apply.
Use the test of Section~\ref{sec:oct60contactcost} in the
same order, including its size and multiplicity tests.
Use the same list of units as there. The test at scale eight has
$312$ choices before matching and no match. At scale four
each tuple has $583$ choices of $U$, $18$ choices of
$D$, and $38$ phase-one multisets.

In all phase-one completions $K'$ exhausts both second
columns at twelve and sixty. On $A'$ we have $p_1(y)=0$
and $|p_0(y)|=4$ or $0$. Outside $A'$, the other
$D$-positions and $K'$, the part of $Xe$ meeting $Q$ has
squared norm $1/4$. Indeed the additional orbit required
at twelve has cost at least $128$, and the upper bound for
all such orbits together is $128$. For a row orbit with
$r$ available positions and size threshold $k=4$ or $8$
use $k\lfloor r/k\rfloor p_0(y)^2$ in this upper bound.
The case $|p_0(y)|=4$ occurs on $17$ triples of choices
of $U,D$ and the phase-one multiset. The residual
norm argument of Section~\ref{sec:oct60contactcost}
excludes it since then $QXe=Xe$.

Thus $p_0(y)=0$ on $A'$. Restore the signed $(c,D)$
rows for each remaining $D$-multiset by the same test
of Section~\ref{sec:oct60sixnorm}, marking the orbit of
eight rows for $A'$. There are $24$ choices. All rows
have odd Gaussian norm at $c_0$ and exactly one nonzero
$D_j$, of modulus one. Outside $A'$ there are four
orbits of four distinct rows apiece, without repetitions
up to sign. Each has $x_j=0$ for all $j$ and
$p_1(y)\ne0$, so none of these signed rows belongs to
$A'$. Their total cost at twenty is
\[
       \sum_Z\bigl(p_2(y_Z)^2+p_3(y_Z)^2\bigr)=192 ,
\]
where $y_Z$ denotes the four imaginary parts in row $Z$.

\smallskip
\noindent\emph{The projection at five.}
By Section~\ref{sec:oct60sixnorm}, $\tau$ takes
$(c,D)$ to $(\bar c,-D)$. On the sixteen labels this
is $(-c,-D)$, so $\tau$ fixes each position with negative
sign by uniqueness up to sign.
Thus $\tau\alpha_Z=-\alpha_Z$, excluding contact at
three by Section~\ref{sec:oct60gain} and at five by
Section~\ref{sec:oct60regular}. Indeed the cube of
the character value on $A_\tau$ is $-1$, whereas on
induction it reduces to one at five.

Use the notation of Section~\ref{sec:oct60twofive}
temporarily at twenty. The projection $Q_5$ of
Section~\ref{sec:oct60project} therefore satisfies
\[
       \|Q_5 X e_{20}\|^2\le(384-192)/512=3/8.
\]
By preservation of the blocks at five, $M^*\bar e_{20}$
lies in the range of $Q_5$ and has norm at most one.
Consequently
\[
 |[XM]_{e_{20}}|
    =|\langle M^*\bar e_{20},Q_5 X e_{20}\rangle|
    \le\sqrt{3/8}.
\] The spectrum of
$LH$ lies in $[-1/3,1]$. Subtract $XM/3$ and use
the mass $3/4$ on $W=1$ for both conjugate modes to get
\[
       \sqrt{20}\,|\widehat p_{20}|
       =|[XMLH]_{e_{20}}|\le
       \tfrac23\cdot\tfrac34+\tfrac13\sqrt{3/8}
       =\tfrac12+\sqrt{1/24}.
\]

\smallskip
\noindent\emph{The last estimate.}
Return to twelve. Replace $X,Y,M$ by
$\varepsilon X,\varepsilon Y,-\varepsilon M$ respectively,
where $\varepsilon=4s_{12}$. Thus $\langle X\rangle=1/2$ and
\[
    -\sqrt{12}\,(\widehat p_{12}+\widehat y_{12})
       =\langle(X-2Y)MH\rangle .
\]
We have $QYe=Ye$ and
\[
       QWe=e/2+u,\qquad QXe=e/2+v,\qquad
       \|u\|^2=\|v\|^2=1/4,
\]
with $e,u,v$ pairwise orthogonal, by the cost of the
additional orbit and the eight rows on $A'$. Here $Xe$
vanishes on $K'$ since $Ye$ is supported there, and
the restrictions are proportional and orthogonal.
As $WXe=Xe$, the Gram matrix of $We,Xe$ outside $Q$ is
$\left(\begin{smallmatrix}1/2&1/4\\1/4&1/4\end{smallmatrix}\right)$.
For real constants $p',q',u_\pm,v_\pm$ put
\[
     R=\sum_{\delta=\pm1}\frac{1+\delta M}{2}
                  (p'W+q'X-u_\delta-v_\delta Y)^2.
\]
Then $\langle R\rangle\ge D=(p')^2/2+p'q'/2+(q')^2/4$.
Indeed project each vector
$(p'W+q'X-u_\delta-v_\delta Y)e$ onto the complement
of $Q$. Both projections equal $(1-Q)(p'W+q'X)e$.
Since $Q$ commutes with $M$ and $1\pm M$ are positive
semidefinite, these parts alone contribute $D$.

Take
\[
    1000(p',q',u_+,v_+,u_-,v_-)=(221,778,717,327,-275,54).
\]
With $h$ as in Section~\ref{sec:oct60pairedcost},
use the residual norm estimate in
Section~\ref{sec:oct60contactcost},
$|h|\le .418+\langle X^2H^2\rangle/2$. Thus
\begin{align*}
   &\langle(X-2Y)MH\rangle+\sqrt{12/5}\,|h|\\
   &\qquad\le .648-D+\langle(X-2Y)MH+.775 X^2H^2+R\rangle\\
   &\qquad\le 2.32387575<2.324.
\end{align*}
Indeed at $(X,Y)=(1,0),(-1,0),(0,1),(0,-1)$
use $W=X^2-Y^2$ with weights $(5,1,1,1)/8$ as in
Section~\ref{sec:oct60contactcost}. Maximizing separately
in $M=\pm1$, $H=-1/5,1$ by convexity gives respectively
$1.854524,1.854524,2.000225,2.373321$ inside the brackets.

Finally apply vacuum inversion at $p+y$ with the cost
at fifteen of Section~\ref{sec:oct60pairedcost} and
$\sqrt d\,|\widehat y_d|\le1/2$ at twenty and sixty.
This gives
\[
 2\le\frac{2(\sqrt2+\sqrt5)}{3\sqrt{15}}
       +\frac{2.324}{\sqrt{12}}
       +\frac{2(1+\sqrt{1/24})}{\sqrt{20}}
       +\frac{5}{4\sqrt{60}}+10^{-8}<1.9991 ,
\]
a contradiction. The finite tests and arithmetic are in
\rankfile{checks/oct60unitary.cc}{\nolinkurl{checks/oct60unitary.cc}} and
\rankfile{checks/oct60unitary.py}{\nolinkurl{checks/oct60unitary.py}}.
\end{proof}

\rankchapter{octmultilift}{Signed lifts at valuation seven}{%
For $v_2(D)=7$ we restore signs to the projected data. The
denominator in the vacuum column and the intersections of the
supports separate the remaining possibilities.}
\section{Signed lifts at dyadic valuation seven}
\label{sec:octmultilift}

We use the difference of two weighted congruences.
In this calculation $w$ is an integral induction vector
in the common stable span of $R_2,R_4,R_8$ as in
Section~\ref{sec:octmultifour}. The function $f$
is a polynomial over $\Z_2$ in the local ratios
$\lambda_k$. Write
\[
 (x,y,z)=
 \big(F_2(f^4)w,F_4(f^2)w,F_8(f)w\big)
\]
at a position of dyadic twist one. Use the basis
$1,\zeta_8,\mathrm i,\zeta_8^3$, with coordinates
indexed from zero. Then
\begin{equation}\label{eq:octmultilift}
          2(z_0-z_1)\equiv x_0+y_0-y_2\pmod4 .
\end{equation}
Indeed subtract the congruence for $l=1$ from that
for $l=0$ at $j=3$ in Lemma~\ref{lem:localweighted}.
The term at one cancels and division by two gives
\eqref{eq:octmultilift}. In particular we can apply
this even when the stable span at one does not contain
the input.

\begin{proposition}\label{prop:octmultilift}
Of the $14439613$ signed lifts of
Proposition~\ref{prop:octmultisection}, $5374583$
pass the tests below. They lie on $906$ orders with
$896$ lattices $E$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultilift.cc}{\nolinkurl{checks/octmultilift.cc}}.
Restore the ten remaining signed coefficients
of each projection by the same triangular system and
intervals as in Section~\ref{sec:octmultilow}.
This gives $3935332$ choices through the $X_d$
and recovers the stated count through the $Y_d$.
Use the full odd equations of Section~\ref{sec:octmultifour}
including the signed coefficients and retaining the
condition on $E$ from the projection. This leaves $8347649$.

Apply the stable tests at the vacuum output, taking
$f=\lambda_k$ for each nonconstant index, with
integrality at $2,4,8,16$ and the adjacent congruence
at these same four powers. Use $R_{16}=D_2(-1)$,
since the dyadic level divides sixteen. Use the inputs
of Section~\ref{sec:octmultifour} in each relevant
span or intersection. This leaves $5530171$.
Finally apply \eqref{eq:octmultilift} on the triple
intersection at the vacuum output to each of the same
seven ratios. These tests need only the induction
compressions since each adjoint takes the input back
into induction and the twist factors are trivial there.
The output covers $22750$ projections. For reuse,
each record stores the projection number, starting
at one, on two bytes in increasing order of significance.
It then stores $32X_d$, followed by $32Y_d$, in order
$12,60,8,40,24,120$ in each list, adding $32$ to
each of these twelve bytes.
\end{proof}
\section{A single primitive mode of conductor eight}
\label{sec:octmultialone}

\begin{proposition}\label{prop:octmultialone}
In Proposition~\ref{prop:octmultilift} one cannot have
$b_8>0$ and $b_{24}=b_{40}=b_{120}=0$.
\end{proposition}
\begin{proof}
Here and below we use the binary index $2$ for the
mode of conductor eight. In particular $W_2$ is its
induction column. Use $C=S_2$, $V=CT_2^8C^{-1}$,
$U=VW_2$, $\beta=128p$ and $\alpha_Y=128p_Y$.
The verification is in
\rankfile{checks/octmultialone.cc}{\nolinkurl{checks/octmultialone.cc}}. There are $504120$
signed lifts to consider, from $3219$ projections and
$24$ lattices $E$. The four primitive masses are part
of the projection. Thus the complementary set consists of
$5374583-504120=4870463$ lifts of
$22750-3219=19531$ projections. The lifts under
consideration all satisfy
\[
 b_8=1/2,\qquad a_d+b_d=1\quad(2\mid d),\qquad
 H_5=0,\qquad b_{60}+|X_{60}|>0 .
\]
Here $L_5=1-2t+v$ can be $0$, $1/16$ or $1/8$.
The mass at order sixteen on the mode of conductor
five is $H_5$, so $VW_4=W_4$ in all three cases.
As in Section~\ref{sec:octmulticommon}, $V$ is rational,
$U$ lies off induction at twist one, and
\[
             8Ve_{A_g}=8e_{A_g}+\chi_2(g)(U-W_2).
\]

\smallskip
\noindent\emph{A primitive position.}
We have $-\widehat y_8>.1179$. For this use the
last bound of Section~\ref{sec:octmultiedge} with
$c=.1179$ and the single extra row
\[
 (38571813,46965791,25036740,5000000,\,
       4806,7001,12588,9511,6588,16021,14998).
\]
Here $h=5$, so subtract $hc=.5895$, or $58950000$
on scale $10^8$. This row alone gives an excess
greater than $.0099$ at every endpoint of
Section~\ref{sec:octmultihigh} for each of the $146$
distinct sets of data in the sense of
Section~\ref{sec:octmultilight}.
On the four phases $k=1,3,5,7$ at sixteen with odd
twist one, put $v'=\sqrt2 C W_2$ and $s=\sqrt2 S W_2$.
By the primitive norms and second moment of
Section~\ref{sec:octmultifivecontact},
\[
 \|v'\|^2=4,\qquad
 \sqrt8\,|\widehat y_8|\le\tfrac14\sum_Z|v'_Z s_Z|.
\]
Indeed opposite phases have the same squared norms and
inner products, and the four inner products have weights
$1,-1,-1,1$ up to a common sign in the real part.
There is no other primitive mode. Hence on these phases
$v'_Z=8\sqrt2 c_Z$, $s_Z=8\sqrt2 p_Z$,
where $c_Z=C_{Z,0}$. As in
Lemma~\ref{lem:octmultiedgepure}, if $v'_Z\ne0$,
then $s_Z$ has the same dyadic valuation, $v'_Z$ is
dyadic and $|s_Z|=2^{v_2(s_Z)}/m$ for an odd positive
integer $m$. Unless some $m=1$, the bound on the
right is at most $1/3$, a contradiction.
The corresponding $T'$ thus meets the vacuum block at two
and is fixed by all the odd local groups.

\smallskip
\noindent\emph{The two shifted families.}
Use the families $f_h$ of Lemma~\ref{lem:octmultisection}.
Write $f_{h,g}=f_h(A_g)$. On induction both satisfy
\begin{equation}\label{eq:octmultialoneres}
 f_{h,g}\in4\mathcal O,\qquad
 \sum_g f_{h,g}\equiv\sum_g f_{h,g} f_{k,g}
          \equiv0\pmod{64},\qquad
 \sum_g f_{h,g}^2\equiv0\pmod{128}.
\end{equation}
For the global ratios use all the projective residues of
$\beta$ at sixteen in Section~\ref{sec:octmultisection}.
This suffices since the trace of $16\mathcal O$ is
divisible by $64$, and changing a multiple of four by
a multiple of sixteen preserves its square modulo $128$.
Use also the checks of that section on the coefficient at
three and on the variation of the global ratios modulo
sixteen. These apply for every $E$ here. In particular $U$
is integral. Indeed apply \eqref{eq:octmulticommonentry}
with the global ratios, now with $H=G$. For the local
ratios use the $2718$ distinct choices of $(X_d,r)$.
For the latter family at $h=1$ one checks also that
\begin{equation}\label{eq:octmultialonediff}
          8 f_{1,0}-\sum_g f_{1,g}\not\equiv0\pmod{64}.
\end{equation}

In both families we obtain
\[
 \sum_Y U(Y)^2 f_h(Y)\equiv
 \sum_Y U(Y)^2 f_h(Y) f_k(Y)\equiv0\pmod{64},
 \quad
 \sum_Y U(Y)^2 f_h(Y)^2\equiv0\pmod{128}.
\]
Indeed take the vacuum entry of
$(8V)\operatorname{diag}(f)(8V)$ for the indicated
functions. This is a multiple of $64$, and of $128$
for a square by adjacent parity at sixteen, since the
vacuum value of $f_h$ is even. The induction part is
$48f(A_0)+\sum_g f(A_g)$, so
\eqref{eq:octmultialoneres} gives the claims.

\smallskip
\noindent\emph{The support.}
A group of size $s$ and absolute entry $a$ cannot have
$sa^2=8$. For $s=8$ use the argument with $T'$ of
Lemma~\ref{lem:octmultiedge}. The coefficient at three
forces some entry to be a nonunit, hence all eight are.
For $s=2$ the two-position argument there applies
unchanged. Indeed if $f_h$ in the global family
is constant on the pair, then the congruence with
weights $U(Y)^2$ gives $f_h\equiv0\pmod8$ there.

Perform the two moment tests of
Section~\ref{sec:octmultisection}, using these doubled
moduli. In the row equations of
Section~\ref{sec:octmultiedge} use $t=(1-L_5+v)/2$
and retain the fourth rotation at five. More precisely,
put $Q=CT_2^4C^{-1}$, $u_5=32(QW_4)_Y$. Its tuple at
four is $(u_5,0)$ by Section~\ref{sec:octmultifiveblocks},
since the successive masses at five are $t,1-L_5,1$.
Write $N_5=1-2L_5$. The same Gram calculation, off
induction and after division by $32^2$, gives
\[
 \sum z_5^2/32^2=8(1-L_5-v^2),\qquad
 \sum z_5u_5/32^2=8v(1-N_5),\qquad
 \sum u_5^2/32^2=8(1-N_5^2).
\]
Thus $u_5=0$ when $L_5=0$, and $u_5=2z_5$ when
$v=1-L_5$. In general keep $u_5$ in the system until
linear elimination. These equations are implemented in
\rankfile{checks/octmultilossrow.cc}{\nolinkurl{checks/octmultilossrow.cc}}.

For the row enumeration use the zero auxiliary
coordinate $u_{24}$ and the full bound $s x_{24}^2\le8192$.
The weight is $a^2$ on all translates. If the two
possible modes for a group of size two are the constant
mode and that of conductor eight, count two singleton
rows. The constant coordinate is zero both in the rows
and in $\alpha_Y$ by its trace. Use the bound
$n<4(4+v_2(a))$ for $n=v_\pi(128c_Y)$ by
Lemma~\ref{lem:localadjoint}, since $V_{0,0}=7/8$.
For the global ratios double the precision of the
lifts in the section, to $32$ at $s=4$ and $64$ at
$s=2$, keeping the same projective tests at $16$.
The counts of signed lifts are
\[
\begin{array}{c|rrr}
 L_5&\text{initial}&\text{local moments}&\text{both tests}\\\hline
 0&494936&76936&69792\\
 1/16&1728&864&816\\
 1/8&7456&4544&4544\\\hline
 \text{total}&504120&82344&75152
\end{array}
\]
On the last list necessarily $X_8=0$.
The only possibility is two groups with
$(s,a)=(4,1)$, stabilizer generated by the binary
element $6$ and $n\in\{8,12\}$ on each.

Retain the seven local coordinates $x_d$ during the
matching of each such pair. The calculation gives
either $|x_{60}|=32$ in both groups or $x_{60}=x_{24}=0$
in both. The first would require
\[
     8\cdot32^2\le8\cdot32^2(a_{60}-X_{60}^2),
\]
contradicting $b_{60}+|X_{60}|>0$. In the second
case the stabilizer condition leaves only the two
modes of conductors five and eight in the $C$ row.
Thus local $f_1$ vanishes on the support of $U$.
At any $Y$ there,
\[
 \big((8V)\operatorname{diag}(f_1)(8V)\big)_{Y,0}
             =U(Y)\left(8 f_{1,0}-\sum_g f_{1,g}\right).
\]
This contradicts \eqref{eq:octmultialonediff} since
$U(Y)=\pm1$. This finishes the proof.
\end{proof}
\section{One column among two or three primitive modes}
\label{sec:octmultifork}

Continue at $v_2(D)=7$ after
Proposition~\ref{prop:octmultialone}. In this section
we test $b_8=1/2$, with one or two further nonzero
masses among $b_{24},b_{40},b_{120}$. Require that all
these masses belong to $\frac14\Z$, that $H_5=0$
and that $a_d+b_d=1$ for all even conductors.
Thus the mode at five is fixed by $V$ even when
$L_5>0$.
Index the active modes by $i\in\{2,3,6,7\}$, corresponding
respectively to $8,24,40,120$. For these write
$B_i=4b_d$ and use the columns
\[
 U_i=V W_i-(1-B_i/2)W_i,\qquad V=CT_2^8 C^{-1}.
\]
They are orthogonal, supported off induction at twist
one by the same argument as in
Section~\ref{sec:octmultifour}. Write $U=U_2$.
In particular $\|U\|^2=8$.
Choose $a\in\{1,4,5\}$ with $\chi_i(a)=-1$ on all
active modes other than $2$ and set $w=e_0+e_{A_a}$.
We have
\begin{align*}
 8V e_0&=8e_0+\sum_i(U_i-B_iW_i/2),&
 4Vw&=4w+U-W_2 .
\end{align*}

Assume the first and third conditions of
Lemma~\ref{lem:octmultiedge}. Thus $U$ is integral and
is even on every nonunit row of signed orbit size at most four.
For $h\in G$ put $f=f_h$ with
\[
 f_h(Z)=h(p_Z)/p_Z-\chi_4(h),\qquad f_g^I=f(A_g).
\]
Assume also $f_g^I\in4\mathcal O$ for all $g,h$.

\subsection{Two positions}

By the proof of Lemma~\ref{lem:octmultiedge}, using
the coefficient at three and then
\eqref{eq:mfpindicator}, we have either a regular orbit
of eight nonunits with entries $\pm1$ or just two
entries of absolute value two. In the latter case
orient the entries to be positive. The two corresponding
values of $\alpha$ are either equal or the sum and
difference of two radical terms, of types $2,k$.
Include the equal case by taking $k=2$.
For any $h$ with $\chi_2(h)=\chi_k(h)$ the function
$f$ on the pair equals $\chi_2(h)-\chi_4(h)$.
The vacuum entry of
$V\operatorname{diag}(f)Vw$ is integral at two.
Using orthogonality on the off-induction part gives
\begin{equation}\label{eq:octmultifork}
\begin{split}
 16(\chi_2(h)-\chi_4(h))\equiv{}&
       16 f_0^I+\sum_i B_i\left(
       4(f_0^I+\chi_i(a)f_a^I)
       -\sum_g\chi_{i\oplus2}(g)f_g^I\right)
                                           \pmod{64}.
\end{split}
\end{equation}
If only $k=4$ can pass, or no $k$ passes, this
excludes the pair. Indeed for $k=4$ the last
argument of Lemma~\ref{lem:octmultiedge} applies,
using the same coefficient at three.

\subsection{A regular orbit}

Orient one entry to be $1$, and write $\alpha$ for
its oriented $128p_Z$. We then have
\[
 J_2(\alpha)=J_2(\beta),\qquad
 v_3(J_2(\alpha))=v_3(\alpha)=v_3(\beta)\in\Z
\]
by the vacuum equation in Lemma~\ref{lem:octmultiedge}
and integrality of the central dimension.
Write $d_h=h(\alpha)/\alpha-\chi_4(h)$. Then
\[
 \Tr d_h\equiv\Tr(d_h d_k)\equiv0\pmod{16},\qquad
 \Tr(d_h^2)\equiv0\pmod{32}.
\]
Indeed apply $V\operatorname{diag}(f)V$ between
two copies of $w$, multiplying by $16$. The induction
contribution is $\sum_g f_g^I+8(f_0^I+f_a^I)$.
The first sum is a multiple of sixteen by
$\Tr(\mathcal O)\subset4\Z_2$. The same proof works
for products. For squares use the extra factor of two
from Lemma~\ref{lem:localadjacent} at sixteen and eight
as in Lemma~\ref{lem:octmultisection}.

Write $n=v_\pi(\alpha)=4l+r$, $0\le r<4$.
The following small test is independent of the order:
\begin{equation}\label{eq:octmultiforkdiv}
                 r\in\{0,2\},\qquad 2^{l+2}\mid J_2(\alpha).
\end{equation}
Indeed $z=\alpha/(2^l\rho^r)$ has residue one by
Lemma~\ref{lem:localentry}, as in
Section~\ref{sec:octmultifivecontact}. Here $\rho$
and $1-\zeta_8$ have the same leading residue, since
$\rho=1+(\sqrt2-\sqrt6)/2$ and $\sqrt3/\mathrm i$
differs from $1$ by a multiple of two in the
unramified field.
Use the projective classes of
Section~\ref{sec:octmultisix} at eight.
In the binary product the exponent of $\sqrt3$ is
zero. Retain nonconstant signature for $\rho^r z$ and
run over the $512$ residues of unit squares there, counting
each binary product separately. Test
$T(\rho^r z)\equiv0\bmod 8$ and the three trace
congruences just obtained. The latter use only
$d_h\bmod4$, since $T=\Tr/4$ and a square then has
precision eight. The respective counts for
$r=0,1,2,3$ are $2944,0,3584,0$. In each surviving
case $J_2(\rho^r z)$ is divisible by four.

Thus if $v_2(J_2(\beta))=3$, the only valuations
to check are $n=2,4,6$. At each use the trace-zero
section of $\Lambda$ at this valuation, with the
projective tests at sixteen on $\alpha/\rho^n$.
Require $J_2(\alpha)\equiv8\bmod16$ and the
coefficient test at three of
Section~\ref{sec:octmultiedge}.

\begin{proposition}\label{prop:octmultifork}
Every possible signed lift belongs to a set of
$4283938$ lifts on $16194$ projections, $851$ orders
and $864$ lattices $E$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultifork.cc}{\nolinkurl{checks/octmultifork.cc}} on the records of
Sections~\ref{sec:octmultisection} and~\ref{sec:octmultilift}.
The output uses the format and projection numbers
of the latter section.
Use the tests of Section~\ref{sec:octmultisection}
on $E$ for all three choices of companion, including
those not present, and require the third condition of
Lemma~\ref{lem:octmultiedge} by the row calculation there,
with $t=(1-L_5+v)/2$ and the fourth coefficient
$u_5$ as in Section~\ref{sec:octmultialone}.
Use \rankfile{checks/octmultilossrow.cc}{\nolinkurl{checks/octmultilossrow.cc}}
for this calculation on each projection.
In the pair test take the last permitted $a$ in
increasing order and use all projective choices for
$\beta$ modulo sixteen. This precision suffices in
\eqref{eq:octmultifork} since the signed sums there
map $\mathcal O$ into $4\mathcal O$. Indeed they
are traces or signed traces of types $1,4,5$ and the
corresponding radical coefficients in $\mathcal O$
are half-integral.

Count an exclusion in the first column when the pair
test succeeds and $U$ is even on all nonunit rows.
Use the second column when instead the regular orbit
is excluded by the valuation test for all induction
choices. We display only sets with a nonzero count.
\[
\begin{array}{c|rr}
 \text{active conductors at sixteen}
             &\text{evenness}&\text{valuation}\\\hline
 8,24        & 9744&0\\
 8,24,40     &1050&0\\
 8,120       &29008&0\\
 8,24,120    &431424&33424\\
 8,40,120    &71456&9843
\end{array}
\]
The entries count excluded signed lifts.
The complementary set has $4284514$ lifts.

\smallskip
\noindent\emph{Two half masses with a loss at five.}
Take
\[
 b_8=b_{24}=1/2,\quad b_{40}=b_{120}=0,\quad
 b_{12}=b_{60}=1/4,\quad L_5=1/8,\quad t=v=7/8
\]
under the hypotheses at the start of the section.
Restrict to $E$ with third diagonal entry two in the
stored basis. There are $576$ lifts on $24$ projections
with two lattices $E$. Here $Y_8=-1/2$ and
$X_8=-1/2$ or $0$.

Apply the two moment tests of Section~\ref{sec:octmultisection}
with $l=3$. The conditions on $E$ hold for all three
companions. The energy test of Section~\ref{sec:octmultiedge}
gives $T'$ and the row equations with $u_5=2z_5$ imply
$64\mid u_8$. These arguments still apply since $V$ fixes
$W_4$ and $4(t+r)-8r^2\le9/2$.
In the notation $(s,a,b,h,n)$ of
Section~\ref{sec:octmultisection}, the $16$ projections
with $X_8=-1/2$ allow no multiset. On the other eight
projections, the six possibilities are the pairs of groups
\[
             (4,1,1,6,n),\qquad n\in\{8,12,16\},
\]
with repetitions allowed. In these $384$ lifts
$X_8=X_{24}=0$, $r=-3/16$ and $128c_0\equiv1\bmod2$.
Also $\beta\equiv1\bmod2$ on the induction lists.

Choose a representative $Y$ of either group with
$U_2(Y)=U_3(Y)$, and set $\alpha=128p_Y$, $c_Y=C_{Y,0}$.
Only modes $2,3,4,5$ have the required sign on the
stabilizer generator $6$. Setting the other modes to
zero, the row
equations give, in conductor subscripts,
\[
          x_8\equiv x_{24}\equiv 8x_5\pmod{32}.
\]
Indeed reduce the corresponding linear forms multiplied
by $8192/32$ in the triangular system. Since
$n=v_\pi(128c_Y)\ge8$, all power basis coefficients of
$128c_Y$ at $\zeta_8$ are divisible by four. The constant
coefficient is $x_5/2$, so both $x_8$ and $x_{24}$ are
multiples of $32$.
Each of these two coordinates has sum zero on the two
representatives oriented by $U_2=U_3=1$, by the $xu$
identities and $X_8=X_{24}=0$. Their square bounds give
$8x_d^2\le4096$ for $d=8,24$, forcing both to vanish.

Consequently $128c_Y=x_5/2+\mathrm i x_{60}/4$, so
$128c_Y/2^{n/4}$ is a unit in $\Z_2[\mathrm i]$.
Apply Lemma~\ref{lem:octmulticoordinate} to $p_Z/c_Z$ as
in Section~\ref{sec:octmultifivenorm}. Its proof uses only
the rational involution and integrality there. The vacuum
column of $V$ meets both $Y$ and the vacuum. Thus
$p_Y/c_Y\equiv p/c_0\equiv1\bmod2$ and
\[
       \alpha/2^{n/4}\equiv 1\ \text{or}\ \mathrm i
          \pmod2,\qquad \mathrm i\equiv\sqrt3\pmod2 .
\]
The last congruence follows from the integrality of
$(1+\mathrm i\sqrt3)/2$.

Write $x=(\sqrt2+\sqrt6)/2$ and $\phi=(1+\sqrt5)/2$.
Since $6$ negates $x$ and sends $\phi$ to $1-\phi$,
its negative eigenspace in the integral basis gives
\[
       \alpha/2^{n/4}=a(1-2\phi)+b x+c(1-2\phi)x^2+d x^3,
                         \qquad a,b,c,d\in\Z_2 .
\]
As $x^2=2+\sqrt3$, the congruence makes $b,d$ even and
exactly one of $a,c$ odd. Normalize the odd coefficient
to one modulo sixteen, giving $2\cdot8^3=1024$ classes.
Apply the projective test of Section~\ref{sec:octmultisix}
after removing the rational factor $2^{n/4}$.
The binary products numbered $2,3,104,105$ occur
$256$ times each, with signature indices $4,5,5,4$
respectively. Only $104$ passes the leading coefficient
test at three. By the vacuum equation for $U_2$ at
least one group must pass it.

Use \eqref{eq:mfpsigned} for mode $2$ alone.
Its proof needs only the signatures once the two
groups are given. At least half the positions have
signature index $5$. Completing squares separately
on the groups permits us to replace the last term there by
$u^2(1/\lambda_4+1/\lambda_5)/8$ for
$0<\lambda_4\le\lambda_5$.
At five take the first two masses $(t+2r)/3$ and
$2(t-r)/3$ as usual and put the mass $L_5$ at zero
in all three moments, since $t=v$.
Use the interval test of Section~\ref{sec:octmultifivepair}
with $(x',y',l)=(3,0,.1285)$ and one interval ending at $1/7$.
The following numbers have scale $1000$.
\[
\begin{aligned}
 (x,y,t',u)&=(15439,5419,6021,6315),\\
 (r_1,\ldots,r_7)&=(767,1188,913,529,874,1602,1175),\\
 (\lambda_4,q_4,\lambda_5,q_5)&=(20194,-217,39940,-97).
\end{aligned}
\]
The margin exceeds $10^{-5}$ in the preliminary bound and
$10^{-4}$ at both endpoints, as verified in
\rankfile{checks/octmultifork.py}{\nolinkurl{checks/octmultifork.py}}
using \rankfile{checks/octmultifivepairbound.py}{\nolinkurl{checks/octmultifivepairbound.py}}.
This excludes all $576$ lifts and proves the proposition.
\end{proof}
\section{Three half masses}
\label{sec:octmultitriple}

At valuation seven in Section~\ref{sec:octmultifork}
suppose there are three active modes, each with
$b_d=1/2$. Besides $8$ they are $8F,8G$, with $F<G$
in $\{3,5,15\}$. Keep $U=VW_2$.

\subsection{The primitive label}

\begin{lemma}\label{lem:octmultitriple}
Suppose $Y_8=-1/2$.
For $F=3$ suppose the entries of $\sqrt2 CW_2$ on
primitive dyadic twists are half-integral, and
$Y_{24}\in\{0,\pm1/2\}$. For $(F,G)=(3,5)$ require
also $Y_{40}=0$. Then the conclusion of
Lemma~\ref{lem:octmultiedgepure} holds if
$-\widehat y_8$ strictly exceeds the following bound:
\[
\begin{array}{c|cc}
 (F,G)&\text{condition}&\text{bound}\\\hline
 (3,15)&\text{all}&.2405\\
 (5,15)&|Y_{120}|=1/2&.2405\\
       &\text{otherwise}&.29\\
 (3,5)&|Y_{24}|=1/2&.2405\\
      &\text{otherwise}&.30
\end{array}
\]
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:octmultiedgepure}
use odd twist one and now a single phase $k=3$ or $5$
at order sixteen. Keep $v,s$, writing $w_F,w_G$ and
$u_F,u_G$ for the two versions of $w,u$. Thus
\[
 8\sqrt2 c_Z=v+w_F/\omega_F+w_G/\omega_G,\qquad
 P=8\sqrt2 p_Z=s+u_F/\sqrt F+u_G/\sqrt G
\]
at each position with $v\ne0$, where $\omega_5=1$
and $\omega_3=\omega_{15}=\mathrm i$.
As in Sections~\ref{sec:octmultifour}
and~\ref{sec:octmultifivecontact},
\[
 \|v\|^2=2,\qquad
 \langle v,s\rangle=-2\sqrt8\widehat y_8,\qquad
 \|u_F\|^2\le\|w_F\|^2=1\pm2Y_{8F}
\]
and similarly for $G$. For $3,15$ the signs on
the two phases are opposite. In particular the
identity for $\langle v,s\rangle$ holds on each
phase since $v$ vanishes at indices $1,7$.
The odd diagonals give both relative signs
independently, so when $s$ and any $u$ are nonzero
the absolute entries occur at least twice.

Suppose the required label does not exist.
We have $v_2(P)<1+v_2(v)$.
In fact reverse the two relative signs in the local
entry by replacing the vacuum column by $A_a$ as
in Section~\ref{sec:octmultifork}. The quotient
is a unit of residue one in the dyadic cyclotomic field.
Use Lemma~\ref{lem:localentry} and add the two entries.
When both $u$ vanish we get $|s|\le |v|/3$
by the same argument as in
Lemma~\ref{lem:octmultiedgepure}.

For exactly one nonzero $u=u_e$, $e=3,5,15$,
and $s\ne0$, the norm-one unit calculation there
gives the alternatives
\[
\begin{array}{c|cc}
e&|u|/|s|&\text{or at least}\\\hline
3&1&3/2\\
5&1&5/3\\
15&3&15/4
\end{array}
\]
Indeed the first two rational parts greater than
one of positive norm-one units are $2,7$ at three,
$3/2,7/2$ at five and $4,31$ at fifteen.
At five the first alternative gives $|s|\le|v|/2$
since $v_2(P)=1+v_2(s)$.
In the other two first alternatives we have
$v_2(P)=v_2(s)+1/2$. Moreover $1/p_Z$ equals
$4\sqrt2(3\mp\sqrt3)/s$ or
$4\sqrt2(5\mp\sqrt{15})/s$, respectively.
Thus $|s|=2^{v_2(s)}/m$ for a positive odd integer
$m$. When $F=3$ and $m=1$ we have $v_2(s)=v_2(v)$.
Indeed the real part of $8\sqrt2 c_Z$ is $v$:
in the case with companion five, $p_Z$ is then
a unit at five, so the local group at five fixes
$Z$ and $w_5=0$. A half-integral valuation of a
Gaussian rational with real part $v$ is $v_2(v)+1/2$.
Consequently when $F=3$, so $|v|=1/2$ or $1$,
the two first alternatives at three and fifteen
give $|s|\le|v|/3$ or $|s|=|v|$.

It remains to bound $s$ when $s u_F u_G\ne0$.
Let $N$ be the norm of $P$ from $\Q(\sqrt3,\sqrt5)$.
Its absolute value is a rational square $n^2$,
$n>0$, since the ideal is invariant and all
ramification indices divide two. The product of $P$
and the conjugate reversing $u_G$ alone, divided by
$n$, is a unit in $\Q(\sqrt F)$, and likewise with
$F,G$ exchanged. Thus $N=n^2$ since three or fifteen
is present and neither allows norm minus one.
For the rational parts $A,B$ of the two units we get
\[
 A+B=2s^2/n,\qquad
 \frac{u_F^2}{s^2}=\frac{F(A^2-1)}{(A+B)^2},\qquad
 \frac{u_G^2}{s^2}=\frac{G(B^2-1)}{(A+B)^2}.
\]
The third unit, using both reversals, has rational
part $(AB+1)/(A+B)$. All three are nonrational.
In the three cases this gives
\[
 s^2\le
 \begin{cases}
  (3/5)u_3^2+u_{15}^2/6 &(3,15),\\
  (4/9)u_5^2+u_{15}^2/6 &(5,15),\\
  (11/20)(u_3^2+u_5^2)&(3,5).
 \end{cases}
\]
Indeed in the first two cases the differences
after multiplying by $(A+B)^2/s^2$ are
\[
 \tfrac45(A-5B/4)^2+B^2/4-43/10,\qquad
 \tfrac{11}9(A-9B/11)^2+15B^2/22-85/18.
\]
Use $|B|\ge4$ and $|A|\ne5$ in the first.
In the last case opposite signs suffice directly.
For like signs the third rational part is at least
four, forcing $A\ge7$ and $B\ge9$. Apply
$(A+B)^2\le(8/15)(3A^2+5B^2)$.

Here is the accounting. Let $x$ be the sum of $v^2$
on positions with only $u_3$ nonzero among the
companions and $|u_3|=|s|=|v|$.
Thus $x$ is a multiple of $1/2$.
Separate further positions on which $|s|\le c|v|$,
with sum of $v^2$ equal to $b$. Given an upper
bound $R$ for the sum of $s^2$ on the remainder,
we have
\[
 \langle v,s\rangle
 \le x+cb+\sqrt{(2-x-b)R}
 \le x+c(2-x)+R/(4c).
\]

For $(3,15)$ take $c=1/3$. If $|Y_{24}|=1/2$
take the phase with $u_3=0$, giving $R=2/9$.
Otherwise take the phase with $\|u_{15}\|^2\le1$.
Then $\|u_3\|^2\le1$ and the case $|u_{15}|=3|s|$
with $|s|=|v|$ is impossible.
For $x\le1/2$ take $R=(3/5)(1-x)+1/6$,
giving at most $1.35$. At $x=1$ only $u_{15}$
is available on the remainder. If nonempty it
uses $d\ge1/2$ of the squared norm of $v$, by
the paired signs. This gives at most
$1+(1-d)/3+(4/15)\sqrt d<1.36$, and the empty
case gives at most $4/3$.

For $(5,15)$ use $c=1/2$ and the phase with
$\|u_{15}\|^2\le1$. If $|Y_{120}|=1/2$ then
$u_{15}=0$, giving $R=18/25$, hence at most
$1.36$. Otherwise take $R=8/9+1/6$, giving less
than $1.53$.
For $(3,5)$ take $c=1/2$. If $|Y_{24}|=1/2$
again use the phase with $u_3=0$.
Otherwise both squared norms are at most one.
For $x\le1/2$ take $R=(11/20)(2-x)$, and for
$x=1$ take $R=9/25$. These give at most $1.68$.
Every bound contradicts the hypothesis.
\end{proof}

\subsection{Applying the test}

\begin{proposition}\label{prop:octmultitriple}
Among the three half masses, including eight, $U$
is integral. In the groups of size $s$ of
Section~\ref{sec:octmultisection}, with
$a'=|U(Y)|$, every group has $s(a')^2\le4$.
Across all cases, at most $4257086$ signed lifts
can occur, on $15557$ projections, $851$ orders and
$864$ lattices $E$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultitriple.cc}{\nolinkurl{checks/octmultitriple.cc}} on the
records of Sections~\ref{sec:octmultisection}
and~\ref{sec:octmultifork}. In all three cases
the first condition of Lemma~\ref{lem:octmultiedge}
and integrality of $U$ hold, by the same tests.
The induction and pair tests of
Section~\ref{sec:octmultifork} also hold, excluding
two entries of absolute value two. This part uses
no evenness on smaller orbits. The only other
group exhausting the norm is a regular orbit of
eight, necessarily of nonunits by the coefficient
at three. Thus it suffices to obtain $T'$ as in
Lemma~\ref{lem:octmultiedgepure} or exclude the
regular orbit by local ratios.

For $F=3$ check half-integrality in
Lemma~\ref{lem:octmultitriple} as follows.
Index the three conductors $8e$ by $e=1,F,G$
and their binary indices by $i(e)$.
Write $m_e=v,w_F,w_G$ respectively and
$d_e=\sqrt e/\omega_e$, taking $\omega_1=1$.
For $b=x^{2^l}$, $x$ an order basis member,
$0\le l\le5$, and also for $b$ a basis member of
$E$ at $l=0$, use
\[
 r_e=J_{i(e)}(b)/2^{l+3},\qquad
 2\sum_e\pm m_e d_e r_e\in\mathcal O.
\]
This is the primitive test of
Section~\ref{sec:octmultifivecontact} and integrality
of $Cw(E)$ from Section~\ref{sec:octmultilow}.
Use both odd diagonals to choose the relative signs.
We check that all $r_e$ are integral, each coordinate
can be odd and the residues span $(1,0,0)$ modulo two.
Subtracting two sign choices gives $4m_e$ integral
since the $d_e$ are units. Now use $(1,0,0)$ to
conclude that $2v$ is integral.

Test the remaining hypotheses of
Lemma~\ref{lem:octmultitriple} using the four forms
of \rankfile{checks/octmultitriple.txt}{\nolinkurl{checks/octmultitriple.txt}} with the
interval data of Section~\ref{sec:octmultilight}
as in Section~\ref{sec:octmultiedge}. The counts
are as follows. The first two columns partition the
signed lifts and exclude a regular orbit.
In the last column count the lifts also satisfying
the evenness for nonunits in groups of size at most
four in Lemma~\ref{lem:octmultiedge}. These lifts
are excluded by the dichotomy in
Section~\ref{sec:octmultifork}.
\[
\begin{array}{c|rr|r}
 (F,G)&\text{primitive test}&\text{local ratios}
        &\text{excluded}\\\hline
 (3,5)&7092&0&0\\
 (3,15)&190684&1080&24092\\
 (5,15)&63883&0&2760
\end{array}
\]

It remains to explain the local ratios in the
middle row. Here $a=1$ and the indices are $2,3,7$.
For $f$ take a shifted local ratio
$C_{Y,A_h}/c_Y-\chi_4(h)$ or a product of two such
ratios. Set $M=32$, or $64$ for a square.
On induction we check the ratios after shifting
are multiples of four and $\sum_g f(A_g)$ is zero
modulo $M$. There are $180$ induction tuples.

Orient the regular orbit by $U(Y)=1$ at one
representative and denote its translates by $Y_g$.
We claim
\[
                  \sum_g f(Y_g)\equiv0\pmod M.
\]
Indeed apply $V\operatorname{diag}(f)V$ between
the vacuum and $w$ of Section~\ref{sec:octmultifork},
clearing by $32$. For squares use the adjacent
test as in Lemma~\ref{lem:octmultisection}.
On induction the resulting expression is
\[
 12 f(A_0)+4 f(A_1)
   +\sum_g(1+\chi_1(g)+\chi_5(g)) f(A_g).
\]
On the orbit it is
\[
  \sum_g(1+U_3(Y)\chi_1(g)+U_7(Y)\chi_5(g)) f(Y_g).
\]
Take the rational coefficient in the power basis
of $\Q(\zeta_8)$, integral at two on integers.
Translation by $1$ acts on the ratios by complex
conjugation, killing the two weighted sums in each
expression. The first two terms contribute a
multiple of $M$. The unweighted orbit sum is
rational by the dyadic diagonals, proving the claim.

Use the row equations of Section~\ref{sec:octmultiedge}
at $u_8=64$ and project to the seven $x_d$ as in
Section~\ref{sec:octmultisection}. Use the bounds
$32,32,32,32,22,22,24$ in conductor order
$12,60,8,40,24,120,5$ by the Gram inequalities
there. Require common uniformizer valuation $n$ on
the two cosets. It is positive and even by
\eqref{eq:octmultiforkdiv}, and less than $20$
by Lemma~\ref{lem:localadjoint}. Indeed $V_{00}=5/8$
and $8V_{Y,0}+8V_{Y,A_1}=2$.
This gives $36416$ tuples over the $16$ projections.
Using the claim with
$C_{Y,A_{g+h}}/C_{Y,A_g}$ on translates leaves
$19200$, all with $n=4$. For each of the four
lattices $E$ here take the same section at four
as in Section~\ref{sec:octmultifork}, matching
$\gcd(J_2(\alpha),16)$ to a possible
$\gcd(J_2(\beta),16)$ and imposing the leading
coefficient at three. None passes.
\end{proof}
\section{A stable vector of support four}
\label{sec:octmultisplit}

The construction of $E$ in Section~\ref{sec:octmultilow}
does not use all the $Y_d$. For some of the lifts in
Proposition~\ref{prop:octmultitriple}, a single additional
stable vector gives a larger lattice.

\begin{proposition}\label{prop:octmultisplit}
At valuation seven the possible signed lifts lie among
$3565603$ candidates on $15159$ projections for $800$
orders and $1047$ resulting lattices $E$.
\end{proposition}

\begin{proof}
Use the following calculation only at $v=1$ with
$L_5=L_{12}=L_{60}=H_5=0$.
Then $w=(W_0+W_4)/2$ is fixed by $R_2$ and $R_4$
in the notation of Section~\ref{sec:octmultifour},
by their compressions on the two modes.
Put $F=\Q_2(\sqrt5)$, $T_F=\Tr_{K_2/F}/4$,
$A=128(R_2)_{0,0}$ and $M=1-b_{12}-b_{60}$.
For a central dimension
$z=z_0+\sqrt2 z_2+\sqrt3 z_3+\sqrt6 z_6$
with coefficients in $F$, put
\[
   B(z)=T_F(Az)/32,\qquad Q(z)=z_0-M\sqrt3 z_3 .
\]
On the input $w$ these are the vacuum entries of
$F_2,F_4$ for the function taking the values $g(z)$
on induction. Indeed $w$ consists of the four indices
$g=0,1,2,3$. There the vacuum rows of $R_2,R_4$ are
$g(A)/128$ and $(1-M\chi_1(g))/4$, respectively,
by the same compression formulas.

Let $R$ be the $\Z_2$-algebra generated by the central
dimensions. It is stable under $G$, since
$g(\beta)/\beta$ is a central dimension and
$g(\alpha_Y)=\pm\alpha_{Y'}$. By
Lemma~\ref{lem:localadjacent}, for all $z\in R$,
\[
       B(z),Q(z)\in\mathcal O,\qquad
       B(z^2)\equiv Q(z)^2\pmod2 .
\]
Indeed sums of central dimensions suffice, and the
cross terms at two are twice integral values on products.

Recover $\Lambda$ from $E$ by the perfect pairing,
then recover $R_0$ by dividing $\Lambda$ by any
member of residue one. This works since units of
the maximal order lying in $R_0$ have inverses there.
In $R_0$ impose integrality of $B(gz)$ for every $g$.
The resulting lattice is checked to be an order,
and $Q(gz)$ is integral throughout. Impose the displayed
congruence for all $gz$ by linear algebra modulo two,
again using closure under products. Call the result
$R'$ after adjoining $32\mathcal O$. It is checked to
be an order. For this calculation use $A$ modulo $64$
by the power basis formula for the second rotation.
The relative trace $T_F$ is integral on $\mathcal O$,
and $z_3$ is integral there as well, as is seen on
$1,x,x^2,x^3$ with $x=(\sqrt2+\sqrt6)/2$.
The \rankfile{checks/octmultisplit.cc}{verifier} checks $16M\in\Z$.

For $\Lambda$ take $\gamma R'$ and for $E$ its trace
dual at $32$, as at the end of
Section~\ref{sec:octmultilow}. Indeed
$\gamma/\beta$ is a unit of $R$ by the unramified
retraction, so $\gamma R'=\beta R'$.
Check $\gamma',g(\gamma)\in\gamma R'$ and verify that
the resulting lattice contains the initial lattice $E$.
Among $1963805$ signed lifts tested, $1378265$
change lattice. Apply first the projective test for
$\beta$ at sixteen, with $T(\beta)\equiv32\pmod{64}$,
then repeat Lemma~\ref{lem:octmultisparse}.
The counts on these $1605$ lattices are
\[
\begin{array}{l|rr}
  &\text{lattices}&\text{signed lifts}\\ \hline
  \text{no projective class for }\beta&987&564739\\
  \text{possible off induction at valuation zero}&531&1152114\\
  \text{excluded at }109&19&23448\\
  \text{excluded at }377&25&103296\\
  \text{other survivors}&43&120208
\end{array}
\]
The verifier \rankfile{checks/octmultisplit.cc}{\nolinkurl{checks/octmultisplit.cc}} retains
the second and last rows and all lifts outside this test.
Its projection records store the input index and the number
of retained lifts in the two count positions, splitting
a projection when the resulting $E$ varies.
\end{proof}
\section{The two half masses at valuation seven}
\label{sec:octmultimirror}

Continue Proposition~\ref{prop:octmultisplit}.
We use binary indices on the modes, including on $X,x$
in this section. Take $L_5=L_{12}=L_{60}=H_5=0$.
Among the four primitive masses suppose exactly two are
nonzero, each $1/2$, at indices
\[
              (i,j)=(2,3),(2,6),(2,7),(3,7).
\]
Use $V,U_l,H,\lambda_h,f_g(h),d(h)$ as in
Section~\ref{sec:octmulticommon}. Require
\[
 \min_{g\in H,h\in G}v_2(f_0(h)-f_g(h))=5/2,
 \qquad\min_{h\in G}v_2(d(h))=3/2 .
\]
These minima specify which lifts are tested.
We use \rankfile{checks/octmultimirror.cc}{\nolinkurl{checks/octmultimirror.cc}} with the
records from Section~\ref{sec:octmultisplit}.

\begin{lemma}\label{lem:octmultimirror}
Under these conditions $U_i,U_j$ have the same support of
eight positions, each nonzero entry being $\pm1$.
\end{lemma}

\begin{proof}
The argument of Proposition~\ref{prop:octmulticommon}
through \eqref{eq:octmulticommonavg} uses only these minima
and the two masses. Thus it suffices to exclude two
disjoint pairs. In that case use the same oriented
coordinates and write the two $C$ rows of each pair as
\[
       a_l\chi_l\pm b_l\chi_{k_l},\qquad l=i,j .
\]
We first give the two finite checks on the data that we
need. In every case
\[
       f_0+d\equiv\chi_k\pmod4
                \quad\text{for some } k\in\{1,4,5\}.
\]
Use the power basis numerators $128c_g$ at induction.
They are units, and one can compute the two minima and
this congruence at scale four modulo sixteen.
For this $k$ the section of $\Lambda$ restricted to
radicals of types $l,k$ contains no unit, for both
$l=i,j$. Check this on generators of the kernel with
$2E$ as in Section~\ref{sec:octmultisparse}.

For $h=2$, \eqref{eq:octmulticommonavg} gives
$P_l(2)\equiv1\bmod4$. Since $\chi_l(2)=-1$, necessarily
$b_l\ne0$ and $\chi_{k_l}(2)=1$. The formula for the $C$ row gives $v_2(b_l)\in\Z$
and $v_2(a_l)\in\tfrac12+\Z$ when $a_l\ne0$.
Hence $P_l$ is congruent modulo four to the character of
the coefficient of smaller valuation, also when $a_l=0$.
It follows that $k_l=k$ and $v_2(b_l)<v_2(a_l)$.
The oriented difference of the two positions therefore
transforms by $\chi_k$ and the sum by $\chi_l$. Consequently
their $\alpha_Y$ have radical types confined to $l,k$.
They are nonunits by the preceding check. By
Lemma~\ref{lem:localentry},
\[
             v_2(128b_l)=v_2(\alpha_Y)\ge1 ,
\]
using integrality of the valuation on the left.

Put $M_{lp}=\langle t_l,Vt_p\rangle$ on the normalized
oriented differences. The matrix $4V$ is integral by
Verlinde since its vacuum column is integral. Its entries
between the two pairs, or within one pair, are
$\pm2M_{lp}$ since $V s_p$ lies on induction.
The vacuum-to-pair congruences of
Section~\ref{sec:octmulticommon} give
\[
         d(h)+\sum_{p=i,j} M_{lp} Q_p(h)\equiv0\pmod4 .
\]
Each $Q_p$ is constant up to sign on $\chi_{p\oplus k}=-1$ and
vanishes elsewhere. Since the two characters are
independent, either term can be isolated. For at least
one $p$ the isolated $d(h)$ has valuation $3/2$, by
the second minimum. Thus both entries of this column
of $M$ are nonzero. They have absolute value $1/2$
since their squares sum to at most one and $2M$ is integral.
By symmetry the off-diagonal entries have absolute value
$1/2$. Isolating each term on the other row gives
$v_2(Q_p(h))\ge5/2$ throughout.

Now if $a_p\ne0$, the nonzero value of $Q_p$ has valuation
$1+v_2(a_p/b_p)$. Also the two oriented $x_p$ entries
equal $64X_p$ by the $xu$ sum of
Section~\ref{sec:octmultifour}. Hence
\[
       5/2\le v_2(128a_p)=v_2(64X_p)-5/2\le5/2 .
\]
Thus at each $p$ either $X_p=0$, or $|X_p|=1/2$
and $v_2(Q_p)=5/2$ on its support.
In the latter case the isolated term has valuation
$3/2$ in both rows by the congruences.
It follows that $d(h)\not\equiv0\bmod4$ precisely when
\[
          \prod_{p\in\{i,j\},\,X_p\ne0}
                       \chi_{p\oplus k}(h)=-1 .
\]
Indeed each contribution of valuation $3/2$ lies
in $2\sqrt2\Z_2$ or $2\mathrm i\sqrt2\Z_2$ by the
formula for $Q_p$, so two such contributions cancel
modulo four since $v_2(1-\mathrm i)=1/2$.
The \rankfile{checks/octmultimirror.cc}{verifier} finds no lift satisfying both this sign
condition and the alternatives for the $X_p$.
\end{proof}

\subsection{Rows on the common support}

Put $A=\operatorname{supp}(U_i+U_j)$ and orient its four
positions to have both entries one. Use groups of
$s=2,4,8$ positions as in Section~\ref{sec:octmultisection}.
The image $J$ of the stabilizer lies in $H$, with sign
$\chi_i$ on $J$, and $s=8/|J|$. Thus $J$ is $H$,
a subgroup of order two in $H$, or trivial.
As before, repeated groups are allowed since an actual
orbit can have several positions over each coset.
On $A$ the representatives use $g\in H/J$.

Use the same row equations and elimination to $x$ as in
Section~\ref{sec:octmultisection}, taking $u_i=u_j=64$
and requiring all modes to agree with $\chi_i$ on $J$
when present. Keep $n=v_\pi(128c_Y)<20$, the same on
both cosets of inertia. Use the bounds there for the
seven individual squares, with both active modes.
For the whole support require
\[
 \sum s x_l=8\cdot32 X_l\quad(l=i,j),\qquad
 \sum s x_l^2\le
 \begin{cases}
   8192(a_l-X_l^2)& l\ne4,\\
   1024(4(t+r)-8r^2)& l=4 ,
 \end{cases}
\]
by the Gram formulas, including
Section~\ref{sec:octmultifiveplus} at conductor five.

Use \eqref{eq:mfnsums} and \eqref{eq:mfnweighted}
for each $f=\lambda_h$, including their squares,
and the first congruence in each for every product
$\lambda_h\lambda_{h'}$. The same proof applies by
Lemma~\ref{lem:localadjacent}. Use all ordered integer
quadruples of sum zero and sum of squares at most twelve
for the common weights. Retain all four coefficients in
the power basis of $\zeta_8$.
For groups of size less than eight, join groups to
total size four and match by the two signed sums of $x$
and the unweighted congruences before imposing the
remaining bounds and weighted congruences.

For $s=8$ the entire support is one group and $n=0$
in every case passing these tests. For its representative
$Y$ we have
\[
       J_i(\alpha_Y)=J_i(\beta),\qquad
       J_j(\alpha_Y)=J_j(\beta)
\]
by the two vacuum equations as in
Section~\ref{sec:octmultifork}. Use these equalities
modulo sixteen on the projective lists for $\beta$
and for $\alpha_Y$ off induction at valuation zero,
as in Lemma~\ref{lem:octmultisparse}. Allow a relative
odd scalar. Every surviving signature for $\alpha_Y$
is $\pm\chi_l$ for $l=1,4,5$.

\begin{proposition}\label{prop:octmultimirror}
At most $3256231$ signed lifts can occur, on $14591$
projections, $787$ orders and $1028$ lattices $E$.
\end{proposition}
\begin{proof}
The counts in the specified part of the list are
\[
\begin{array}{c|rr|rrr}
 (i,j)&\text{tested}&\text{after rows}
 &\text{only smaller groups}&\text{only eight}&\text{both}\\ \hline
 (2,3)&490656&417312&20952&225456&157032\\
 (2,6)&262372&256012&45648&16856&0\\
 (2,7)&118784&114096&0&114096&0\\
 (3,7)&77048&59448&51840&7608&0
\end{array}
\]
The last three columns are disjoint counts after the
projective test. There are $363$ distinct sections
in Lemma~\ref{lem:octmultimirror}, indexed by $E,l,k$,
and $187$ projective lists for groups of eight,
indexed by $E,i,j$. The signature up to sign, when
available for eight, is unique on each list.
The \rankfile{checks/octmultimirror.cc}{verifier} retains the other lifts without change.
It records one byte per retained lift, zero outside
the test. Bit zero allows smaller groups and bit $l$
allows a group of eight of signature $\pm\chi_l$.
\end{proof}
\section{Signs on a group of eight at valuation seven}
\label{sec:octmultimirrorbound}

\begin{proposition}\label{prop:octmultimirrorbound}
In Proposition~\ref{prop:octmultimirror}, at most $29364$
of the tested lifts allow a group of eight.
Counting all alternatives gives at most $2920823$ signed
lifts on $13459$ projections, $758$ orders and $997$
lattices $E$.
\end{proposition}

\begin{proof}
On a group of eight choose the representative $Y$ with
the orientation of Section~\ref{sec:octmultimirror}. Put
\[
   a_m=\sum_g\chi_m(g)g(p_Y).
\]
We have $a_0=0$, $a_i=\widehat p_i$ and
$a_j=\widehat p_j$. The group contributes $a_m^2$ to
the squared norm in \eqref{eq:mfpsquare}. Thus
$a_m^2\le B_m-\widehat p_m^2$ for each nontrivial mode.
If the signature is $\pm\chi_l$, then
\[
      |a_i|, |a_j|\le |a_l|,
      \qquad
      |a_i+a_j|\le |a_l|+|a_{l\oplus i\oplus j}|
\]
by summing over the full group and the kernel of
$\chi_{i\oplus j}$ respectively. These are precisely
the hypotheses of the angular test \eqref{eq:mfpsigned}
with one orbit and common absolute entry one. The
dyadic masses satisfy the same conditions as in
Section~\ref{sec:octmultifivepair}.

Use the $173$ rows of \rankfile{checks/octmultimirrorbound.txt}{\nolinkurl{checks/octmultimirrorbound.txt}},
with the format and verification of that section.
For a matching profile, if the indicated mask contains
$l$, remove the group of eight from the alternatives.
The counts checked by \rankfile{checks/octmultimirrorbound.py}{\nolinkurl{checks/octmultimirrorbound.py}}
are
\[
\begin{array}{c|rrr}
  (i,j)&\text{allow eight initially}&\text{discarded}
                            &\text{reduced to smaller groups}\\\hline
 (2,3)&382488&220704&156276\\
 (2,6)&16856&16856&0\\
 (2,7)&114096&90240&0\\
 (3,7)&7608&7608&0
\end{array}
\]
For a lift in the last column only the indicated
signature is excluded. The verifier clears that bit
and preserves all other flags.
\end{proof}
\section{The smaller groups at valuation seven}
\label{sec:octmultidual}

Among the lifts of Proposition~\ref{prop:octmultimirrorbound},
take those still permitting smaller groups in
Section~\ref{sec:octmultimirror}. We record possible
signatures up to overall sign by their binary indices.

\begin{proposition}\label{prop:octmultidual}
For $(i,j)=(2,6)$ all the smaller groups have index
$6$. There are two groups of size two and one of size four.
For $(2,3)$ and $(3,7)$ there are two groups of four,
with indices in $\{4,5\}$ and $\{1,5\}$ respectively.
\end{proposition}

\begin{proof}
Run \rankfile{checks/octmultidual.cc}{\nolinkurl{checks/octmultidual.cc}} on the $382$
relevant projections. Repeat the row test of
Section~\ref{sec:octmultimirror} retaining all the
possible multisets of stabilizers and valuations.
Write a group as $(h,n)$, where $h$ generates the
image of the stabilizer for a group of size four and
$h=0$ denotes size two. When two groups of two are
joined, their two active entries separately have known
sum and sum of squares. Use both assignments at each
coordinate in recovering the valuations. With multiplicities
counted by the pair and $E$, the lists are
\[
\begin{array}{c|l|l}
 (i,j)&\text{groups}&\text{counts}\\\hline
 (2,3)&(6,0),(6,n),\quad n=0,4,8&28,7,6\\
      &(6,4),(6,n),\quad n=4,8,12&10,10,10\\
 (2,6)&(0,6),(0,6),(3,6)&4\\
 (3,7)&(1,4),(1,n),\quad n=4,8,12&1,1,1
\end{array}
\]

For each of the $43$ combinations of pair and $E$
use the projective tests of
Section~\ref{sec:octmultishortgroups} with $\beta$
at valuation zero. For a group, use the section of
$\Lambda$ on the permitted modes, cutting and
dividing by $\rho$ successively $n$ times.
Use the classes modulo sixteen and their signatures
as in Section~\ref{sec:octmultisecond}. Impose
\eqref{eq:octregularJ} multiplied by four, modulo
thirty-two if some group has $n=0$, otherwise
modulo sixty-four. This is valid since on $\rho^n\mathcal O$
the two $J$-coordinates are even for $n\ge4$,
and multiples of four for $n=6$, as checked on a basis.
Allow an independent odd scalar for each group relative
to induction. Use both powers in \eqref{eq:octregularR}
and the first power also for every product $R_gR_{g'}$.
These are characters of products of the same induction
classes, so the identical calculation applies.
Compare sums from the groups with the induction target
using all eight integral coordinates.

All signatures in a match are characters up to sign.
For two groups of four the indices $i,j$ cannot occur
together. Indeed the signatures are then distinct, so
the groups are two actual orbits with singleton fibers
and all positions are self-dual. Each has indicator
$+1$ by the last paragraph of the proof of
Proposition~\ref{prop:octmulticommon}. That argument
uses just the first minimum and the common entries
of absolute value one. Thus the column $U_i$ is
constant up to a common sign on the first group and
balanced on the second, contrary to \eqref{eq:mfpindicator}.

The remaining signature possibilities give the claim.
For reuse, write $k=4,1$ in the $(2,3),(3,7)$ cases
respectively. Give the alternatives $(k,k),(5,5)$
and a mixed pair the values $1,2,4$, adding the
values of the distinct permitted alternatives. Use
$1$ for the single possibility at $(2,6)$. The
counts by these sums are
\[
\begin{array}{c|rrrr}
 (i,j)\backslash\text{sum}&1&2&6&7\\ \hline
 (2,3)&4692&83244&0&90048\\
 (2,6)&45648&0&0&0\\
 (3,7)&0&0&51840&0
\end{array}
\]
They count signed lifts allowing smaller groups,
whether or not eight is also possible.
\end{proof}
\section{The common support at three for valuation seven}
\label{sec:octmulticode}

\begin{proposition}\label{prop:octmulticode}
The tests below restrict the list in
Proposition~\ref{prop:octmultimirrorbound} to a set of
$2628871$ signed lifts on $13012$ projections, $741$
orders and $974$ lattices $E$. Its intersection with
the lifts tested in Section~\ref{sec:octmultimirror}
is as follows.
\[
\begin{array}{c|r|l|l}
 (i,j)&\text{lifts}&\text{group sizes}&\text{signature indices}\\ \hline
 (2,3)&11568&4,4&(4,4)\ \text{or}\ (4,5)\\
 (2,7)&560&8&1
\end{array}
\]
The group of eight misses induction at three.
\end{proposition}

\begin{proof}
Use the two conditions at three of
Section~\ref{sec:octmultiregular}. We give the tests
for applying them at the present valuation.
As there, remove the valuation of $\beta$ by a power
of $\sqrt3$ and let $u$ represent the projective cube
of the remaining unit modulo three. Use the lists at
sixteen as in Section~\ref{sec:octmultidual}.

At $(2,6),(3,7)$ we find that each $g$ with
$g(u)=\pm u$ satisfies $\chi_s(g)=1$ for $s=4,2$
respectively. Thus we have the separating sign
of Section~\ref{sec:octmultiwaveblock}. For a group
of eight still permitted, take the projective lists
in Section~\ref{sec:octmultimirror} with agreement
of the two $J$-coordinates modulo sixteen up to a
common odd scalar. In each match the codes at three
differ. Here we compare the parity of the removed
exponent and the projective cubes up to translation.
This excludes contact with induction as in
Section~\ref{sec:octmultiwave}.

For the smaller groups at $(2,3)$ we check whether
$\sigma_6(u)=u$ for every induction choice, where $\sigma_6$ has binary index six. If so the quotient
$\sigma_6(\beta)/\beta$ has residue one over three, since
$\sigma_6$ fixes $\sqrt3$ and cubing is injective on the
residue fields. But $\sigma_6$ takes the signed value at
each of the two groups to its negative by the
stabilizers in Section~\ref{sec:octmultidual}.
The quotient character therefore separates the
whole support from induction at three.

The verifier \rankfile{checks/octmulticode.cc}{\nolinkurl{checks/octmulticode.cc}}
uses $67$ combinations of pair and $E$.
The two separators occur on $4,1$ combinations
respectively. Among the others the last two
test conclusions of no contact hold respectively
on $27$ for size eight and $24$ for smaller groups,
including three combinations where both apply.

Use the angular tests with these conclusions and the
signature lists of Proposition~\ref{prop:octmultidual}.
The file \rankfile{checks/octmulticode.txt}{\nolinkurl{checks/octmulticode.txt}} has $64$
rows marked zero, in the format of
Section~\ref{sec:octmultiregular} after the mark.
The \rankfile{checks/octmulticode.txt}{headers} specify any separator or vanishing
signed difference used at three. A nonzero signature tag
is used only on a common signature.
The other seven rows are marked one and use the format
of Section~\ref{sec:octmultifivepair}, also using the
rows of Section~\ref{sec:octmultimirrorbound}.
In the mixed case require one mask to contain both
signature indices. The inequality \eqref{eq:mfpsigned}
applies to nonunits as well, since the proof uses only
the signatures, the norm and the vacuum equation
\eqref{eq:octregularJ} on the groups.

For the four pairs in the order of
Section~\ref{sec:octmultimirror}, the exact checks of
\rankfile{checks/octmulticode.py}{\nolinkurl{checks/octmulticode.py}} discard
$171168,45648,23296,51840$ lifts respectively.
The retained support byte is $5$ in the first line
of the table, $8$ in the second, and zero outside
the test.
\end{proof}
\section{Symmetric weights and one more column at valuation seven}
\label{sec:octmultisymmetric}

\begin{proposition}\label{prop:octmultisymmetric}
Neither line of Proposition~\ref{prop:octmulticode} occurs.
Thus at most $2616743$ signed lifts can occur, on
$12993$ projections, $737$ orders and $969$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultisymmetric.cc}{\nolinkurl{checks/octmultisymmetric.cc}} for the two
finite tests.

\smallskip
\noindent\emph{The two groups of four.}
Continue the row calculation of
Section~\ref{sec:octmultimirror} on the two groups
of Proposition~\ref{prop:octmultidual}, with stabilizer
image generated by $6$.
There are $16$ projections with $1728$ distinct $X$-lifts
when counted separately on each projection.
They give $198$ different tests after grouping by
the two sums, the moment targets and the square bounds.

Orient the four positions on $A$ by $U_i$ as before.
All four rows of the compression of $4V$ to $A$
are possible weight vectors in \eqref{eq:mfnweighted},
with the same right hand side.
Indeed the oriented entries against induction are
$\chi_i(g)$ on $H$ and zero otherwise for every
one of the four rows. Retain all weight vectors passing
the same simultaneous tests as in
Section~\ref{sec:octmultimirror}. In every case the list
admits no symmetric matrix with its four rows in the
list. This is a contradiction since changing the signs
of both rows and columns preserves symmetry.

\smallskip
\noindent\emph{The group of eight.}
The three projections here have
\[
       b_{12}=b_8=b_{120}=1/2,\qquad
       b_{60}=b_{24}=b_{40}=0,\qquad
       t=7/8,\quad v=3/4,\quad r=-1/16 .
\]
As in Section~\ref{sec:octmultifiveangular}, put
$Q=CT_2^4C^{-1}$ and $U_1=QW_1$, using binary
indices on the columns. This real column is supported
on twist one off induction, with squared norm eight.
Here $U_1$ is integral. Indeed the linear system
on a row in Section~\ref{sec:octmultiedge} implies
$64\mid u_{12}=64(U_1)_Z$ on each projection.
To check this reduce the corresponding coordinate
form times $8192/64$ by the same triangular basis
modulo $8192$.

The signature on the orbit is $\pm\chi_1$, so
the entries of $U_1$ there are constant in the
original basis. The orbit is regular and consists
of self-dual labels of positive indicator by the
first minimum, as in Section~\ref{sec:octmultidual}.
If the constant were nonzero, the orbit would exhaust
the norm of $U_1$, contrary to
$\langle U_1,\boldsymbol\nu\rangle=0$ from
Section~\ref{sec:octmultifiveangular}.

Write $p'_l=\widehat p_l$ with binary indices.
In \eqref{eq:mfpsquare} at $l=1$ the induction
labels and $U_1/\sqrt8$ each cost $(p'_1)^2$, using
$S U_1=T_2^4 S W_1$. The group of eight separately
costs at least $(p'_2)^2$ by its signature, as in
Section~\ref{sec:octmultimirrorbound}. Thus
\[
      2(p'_1)^2+(p'_2)^2\le B_1\le 1/24,\qquad
      |p'_1+p'_2|\le1/4 .
\]
But the lists in \eqref{eq:mbrays} and those at the
conductors divisible by three give
\begin{align*}
 8(p_0+y_0)-p'_1-p'_2
 &\ge 2-\frac1{\sqrt{12}}-\frac1{\sqrt8}
        -\frac1{\sqrt{24}}-\frac{17}{16\sqrt5}\\
 &\hspace{16mm}
        -\frac1{\sqrt{60}}-\frac1{\sqrt{40}}
        -\frac3{2\sqrt{120}}>.254 .
\end{align*}
Indeed at five the three levels contribute at worst
$0,-(t-r),-(1-t)$ before division by $\sqrt5$.
This contradicts the vacuum bounds.
\end{proof}
\section{The denominator in the vacuum column at valuation seven}
\label{sec:octmulticlip}

\begin{proposition}\label{prop:octmulticlip}
At valuation seven every possibility in
Proposition~\ref{prop:octmultisymmetric} lies among
$2050407$ signed lifts on $11208$ projections, with
$731$ orders and $855$ lattices $E$.
\end{proposition}

\begin{proof}
Use the two half masses and notation of
Section~\ref{sec:octmultiedge}, with $l=3,6,7$
and $L_5=L_{12}=L_{60}=H_5=0$.
Require the tests on $E$ of
Section~\ref{sec:octmultisection} for all three
companions, as in Section~\ref{sec:octmultifork}.
Require also that the case of a single group of eight
positions with entries of absolute value one on $U_2$
be excluded by one of the following arguments.
\begin{itemize}
\item $T'$ exists by Lemma~\ref{lem:octmultiedgepure},
using the same energy test as there. Some position
is a nonunit by the coefficient at three, hence
all are. The contradiction with the primitive ratio
in Lemma~\ref{lem:octmultiedge} applies.
\item The test following \eqref{eq:octmultiforkdiv}
excludes a regular orbit, including the condition
$v_2(J_2(\beta))=3$ on all induction choices.
\end{itemize}
Both these arguments use only the asserted orbit,
without any evenness test on smaller orbits.

Split according as $4V e_0$ is integral or not.
In the first case, translation gives
$U_2\pm U_l\in2\Z$ at each position, using the formula
for $V$ in Section~\ref{sec:octmulticommon}.
The argument there on the possible sizes of the support
now gives either two disjoint pairs or a common support
of eight with absolute entries one. Two positions on
$U_2$ are excluded by the last part of the proof of
Lemma~\ref{lem:octmultiedge}, by the same conditions
on $E$. On the common support use the smaller groups
of Section~\ref{sec:octmultimirror} and require the
symmetric matrix of Section~\ref{sec:octmultisymmetric}.
All these row tests apply unchanged. The two minima
of Section~\ref{sec:octmultimirror} served only to obtain
the common support before those tests.

In the second case some off-induction entry
$V_{Z,0}$ has valuation at most $-3$, by rationality
and integrality away from two. Thus for the algebra
$R$ of central dimensions we have
\[
                 h(d)-d\in8\mathcal O
                    \qquad (d\in R,\ h\in H).
\]
Indeed use \eqref{eq:octmulticommonentry} for a global
character with values $g(d)$ on induction. These
characters include those of all central simples and the
condition passes to products and sums.

Recover $R_0$ from $E$ as in
Section~\ref{sec:octmultisplit}. Intersect it with the
displayed conditions modulo eight, forming $R'$.
Use $\Lambda'=\gamma R'$ with the unramified retraction
of that section, and its trace dual $E'$ at $32$.
Check $\gamma',g(\gamma)\in\Lambda'$ and apply the same
projective and moment tests to $E'$.
Reapply the proper support test of
Section~\ref{sec:octmultisection} with $E'$ whenever its
lattice hypotheses and integrality of $U_2$ are verified.
Here the chosen exclusion of the regular orbit remains
valid, and if $\sum s b^2=8$ require at least one group
with $a+b$ odd, since otherwise $4V e_0$ is integral.

Use \rankfile{checks/octmulticlip.cc}{\nolinkurl{checks/octmulticlip.cc}}. The first case
has $7405$ tested projections and $5332$ passing
at some lift. In the second there are $526$ lattices
$E'$. The projective test excludes $490655$ lifts
and the moment test excludes a further $355472$.
On $792$ lifts passing these tests the second case is
retained without the proper support test.
The remaining counts in the two cases among
the specified lifts are
\[
\begin{array}{r|r|rrr}
 l&\text{tested}&\text{first only}&\text{second only}&\text{both}\\ \hline
 3&488128&104532&39168&218954\\
 6&61955&10773&9616&7448\\
 7&1263868&527968&71144&258012
\end{array}
\]
The \rankfile{checks/octmulticlip.cc}{verifier} retains the original projection numbers and
records a separate byte per lift, adding one for the
first case and two for the second, with zero outside
the test.
\end{proof}
\section{Possible groups on the common support at valuation seven}
\label{sec:octmultitag}

\begin{proposition}\label{prop:octmultitag}
In the first case of Section~\ref{sec:octmulticlip},
the companion of binary index $6$ is impossible.
Every group has $n=v_\pi(128p_Y)\in\{4,6,8,12\}$.
Across all alternatives at most $1736225$ signed lifts
can occur, on $10000$ projections with $728$ orders
and $738$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultitag.cc}{\nolinkurl{checks/octmultitag.cc}} on those lifts
where the first case is still allowed. Use $l=3,6,7$
as in Section~\ref{sec:octmultiedge}.
Record a group by $32h+n$, where $h$ generates
the stabilizer image for a group of four, or $h=0$
for a group of two.

Repeat the smaller group calculation of
Section~\ref{sec:octmultimirror} with the single weight
vector test there. Obtain the multisets as in
Section~\ref{sec:octmultidual}. In particular the check on
recovering both assignments of a pair of shorter groups
again gives $n=6$ on each. Apply the global tests of
that section using the $659$ combinations of $E$ and $l$.
Use modulus $32$ on the two radical sums when some
$n=0$ and $64$ otherwise, verifying the required
precision on a basis. Require at least one group to
have the coefficient at three of
Section~\ref{sec:octmultiedge}, since the vacuum equation
holds and every summand is integral relative to $\beta$
at three. This condition precedes any restriction by
signature. For a pair of groups of two and a group of
four, all at $n=6$, keep the order of the first two
choices arbitrary.

For $l=6$ there is no match. Put $m=192,224$ for $l=3,7$ respectively, and write
$c_a=m+a$. The possible multisets and the counts
allowing each, with overlaps, are
\[
\begin{array}{c|rr}
 &3&7\\ \hline
 (6,6,c_6)&45316&105768\\
 (70,c_6)&45316&105768\\
 (134,c_6)\ \text{at }3,       (166,c_6)\ \text{at }7&45316&117918\\
 (c_4,c_4)&226080&313041\\
 (c_4,c_8)&7020&0\\
 (c_4,c_{12})&5760&0\\
 (c_6,c_6)&59040&164136\\
 (c_8,c_8)&76832&44028\\
 (c_8,c_{12})&75234&60602\\
 (c_{12},c_{12})&29741&0
\end{array}
\]
Each lift retains the flags from
Section~\ref{sec:octmulticlip} with the first case removed
if necessary. The \rankfile{checks/octmultitag.cc}{verifier} records the rows of the table
as bits in the displayed order starting from the low bit.
For $l=3,6,7$ the numbers allowing the first case
drop from $323486,18221,785980$ respectively to
$278750,0,359067$. A lift survives whenever the second
case was also allowed, and those outside the test are
retained.
\end{proof}
\section{Indicators on the common support at valuation seven}
\label{sec:octmultiweights}

\begin{proposition}\label{prop:octmultiweights}
In the first case of Section~\ref{sec:octmulticlip},
each self-dual label on the common support has indicator
one. The union over all alternatives has at most
$1708901$ signed lifts on $9850$ projections, with
$728$ orders and $734$ lattices $E$.
\end{proposition}

\begin{proof}
On a self-dual position of negative indicator divide
the row by two before applying \eqref{eq:80par}
through thirty-two, on the translated bases of $A_2$.
Indeed Proposition~\ref{prop:octmultipositive}
gives positive ordinary signs. Thus the argument of
Section~\ref{sec:octmultifiveangular} gives even
eigenvalue multiplicities, preserved on removing
odd factors. The proof there works for each rotation
in this range. Translation is as in
Section~\ref{sec:octmultiedge}, using also constancy
of the indicator along the orbit.

By Proposition~\ref{prop:octmultitag}, $n\ge4$.
Hence $64$ times each of the local entries against
induction is integral at two, for $C$ and all the
rotations, by Lemmas~\ref{lem:localentry}
and~\ref{lem:localadjoint}. Consequently the half
row has integral power basis numerators, by
\eqref{eq:mbvac} and its extension at four and
eight in Section~\ref{sec:octmultifour}.
Take a position in the orbit with $U_2=U_l$
there. Use the linear equations of
Section~\ref{sec:octmultiedge} on this half row,
including the Gram equalities and setting
$u_8=u_{d_l}$, omitting the tests on $Cw(E)$ and
the extra evenness tests. On all $3243$ relevant
projections the equations imply $64\mid u_8$,
contrary to the absolute value $32$.

Use the same global matches as in
Section~\ref{sec:octmultitag}. For each group, record
its signature up to sign $\chi_k$, adding $8$
to $k$ if the coefficient test at three holds and
$16$ if the binary product uses $\sqrt5$.
All signatures are of the stated form, $1\le k\le7$.
For each $i=2,l$, a group contributes zero to
\eqref{eq:mfpindicator} unless $k=i$, by
the sign action in Section~\ref{sec:octmultifiveangular}.
A group with $k=i$ and singleton fibers contributes
its size up to sign if its positions are self-dual.
A dual pair can lie in two groups only if they
have the same size and signature. In fact duality
acts trivially on the binary quotient, so within
an actual orbit it preserves each coset.

For two groups of four, require that either both
or neither have $k=i$. For two groups of two and
one of four, require the same alternative on the
first two, and if the group of four has $k=i$
then both groups of two must have $k=i$.
Indeed an unpaired group of size two with $k=i$
would contribute $\pm2$ with no possible cancellation.
The same argument applies to a lone group of four.

Apply \eqref{eq:mfpsigned} on each remaining choice
of signatures. Its proof uses the dyadic unit
condition only to identify the signatures, so applies
here with absolute entry one on all groups. Use
the $214$ rows of \rankfile{checks/octmultiweights.txt}{\nolinkurl{checks/octmultiweights.txt}}
as in Section~\ref{sec:octmultimirrorbound}, requiring
one row to cover the whole choice.
The first case gives the following counts of lifts.
\[
\begin{array}{c|rrr|r}
l&\text{initial}&\text{after indicators}
     &\text{after angles}&\text{also allowing the second case}\\\hline
3&278750&269320&140263&91951\\
7&359067&330375&330051&76596
\end{array}
\]
The \rankfile{checks/octmultiweights.cc}{verifier} encodes the admissible alternatives
by the flags and groups of Section~\ref{sec:octmultitag}.
For two groups of four it also marks whether the match
allows repetition. This requires identical group types and
signature codes, and a single record of the radical
sums and moments of Section~\ref{sec:octmultidual}
which doubles to the target. Indeed one actual orbit
with two positions over each coset permits the same
representative data on both fibers.
\end{proof}
\section{The coefficient at five and weighted angular tests}
\label{sec:octmultiscale}

\begin{proposition}\label{prop:octmultiscale}
On the common support in
Proposition~\ref{prop:octmultiweights}, $v_5(\beta)$ is
integral and equals $v_5(J_3(\beta))$ in binary notation.
Counting all alternatives gives at most $1661190$ signed
lifts on $9497$ projections, with $726$ orders and $721$
lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiscale.cc}{\nolinkurl{checks/octmultiscale.cc}} on the $294$
lattices $E$ still allowing this case. All the induction
classes modulo sixteen, as in
Section~\ref{sec:octmultitag}, have trivial binary product
in Section~\ref{sec:octmultisix}. Thus $\beta=c\epsilon^2$
with $c$ rational and $\epsilon$ a global unit.
The trace of $\epsilon^2$ vanishes modulo five since
$v_5(\beta)<0$ by Section~\ref{sec:octmultianti}.
In each residue field $\F_{25}$, the residues of
$\sqrt2,\sqrt3$ belong to the trace-zero line over
$\F_5$. Its nonzero elements are nonsquares, since
a nonzero $a$ on that line has $a^4=-1$. Removing
the constant coefficient by the trace, we see that
the $\sqrt6$ coefficient cannot vanish modulo five.
This proves the first assertion.

When $l=3$ require one of the groups to have integral
valuation at five, thus a code less than $16$ in
Section~\ref{sec:octmultiweights}. Indeed the vacuum
equation for $U_l$ at this index is a sum with
denominators powers of two, and
$v_5(\alpha_Y)\ge v_5(\beta)$ by central integrality.

For the angular test retain the sizes of the groups
in \eqref{eq:mfpsigned}. In its notation let $c_k$
be the fraction of the eight positions whose set
$L'$ contains $k$. Then the last term in that bound
can be replaced by
\[
                           \sum_k\frac{c_ku^2}{4\lambda_k}.
\]
Indeed each absolute entry $v$ is one, so the separate
completions of squares give this sum. Here the argument
works with the groups counted with multiplicity.

Suppose every signature is $\pm\chi_2$, index $2$
belongs to $D'$, and the two groups of four with
possible repetition are excluded. Then all positions
are self-dual. For two groups of four this follows
from the repetition test. With two groups of two and
one of four, the last consists of self-dual labels and
contributes $\pm4$ to \eqref{eq:mfpindicator}.
All four other positions must therefore be self-dual.
By Proposition~\ref{prop:octmultiweights} the actual
entries of $U_2$ are positive at exactly four positions.
On each group where they are positive the oriented
sum of the selected Fourier coefficients of $p_Y$
is positive. Indeed the terms are all positive for
index $2$, and selecting both indices doubles half
of these terms and cancels the rest. Thus one can omit
those groups on the left in the upper bound for
$-u\sum_{k\in D'}\widehat p_k$. This halves the
$c_k$ in the last term, since $L'$ is constant here.

Use the $229$ rows of \rankfile{checks/octmultiscale.txt}{\nolinkurl{checks/octmultiscale.txt}}.
Each begins with the choice $0,1,2$ of
Section~\ref{sec:octmultifivepair}, then the signature
indices, sorting the first two and using $-1$ for a
missing third. Use the halving rule whenever applicable
by the signatures and the choice, in which case the
row requires that repetition be excluded. The rest of
the row has the format and verification of that section
with one interval to $1/7$, omitting its count and
right endpoint. The weight pairs are in increasing order
of the binary indices with $c_k>0$.
The numbers permitting the common support are
\[
\begin{array}{c|rrr}
 l&\text{initial}&\text{after five}&\text{after angles}\\\hline
 3&140263&89330&89330\\
 7&330051&330051&299670
\end{array}
\]
These tests impose no restriction on the other alternatives.
\end{proof}
\section{Proper supports at saturation of the first coefficient at eight}
\label{sec:octmultiproper}

\begin{proposition}\label{prop:octmultiproper}
In the second case of Section~\ref{sec:octmulticlip}, if
$l=3$ and $|X_8|=1/2$, there are two groups of four
on the support of $U_2$. Each has $n=4$ and stabilizer
image generated by $6$. Their signature indices up to
order are $(4,5)$ or $(5,5)$.

Across all alternatives of Proposition~\ref{prop:octmultiscale},
at most $1596662$ signed lifts can occur, on $9208$ projections
with $726$ orders and $721$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiproper.cc}{\nolinkurl{checks/octmultiproper.cc}}. The stated
conditions on $l,X_8$ select $73456$ lifts with
$X_8=-1/2$ and $15378$ with $X_8=1/2$ permitting
the second case. Recover $E'$ as in
Section~\ref{sec:octmulticlip}. There are $22$ such
lattices and $178$ choices of the input to the proper
support test, retaining the order, $E'$ and the linear
conditions on a row. The preliminary hypotheses there
hold on each. Keep all the lists passing the two sets
of moments, as in Section~\ref{sec:octmultisection}.
They give the stated sizes, valuations and stabilizers.
In the notation $(s,a,b,h,n)$, both $a$ are one and the
$b$ are either both zero or zero and one.

Use the projective classes modulo sixteen from the
section of the new lattice on the modes having sign
$-1$ at $6$, removing four uniformizers as in
Section~\ref{sec:octmultidual}. Each signature has
index $4$ or $5$. Only index $5$ can supply the coefficient
at three in Section~\ref{sec:octmultiedge}. The vacuum
equation there requires at least one such group.

Apply the weighted bound of Section~\ref{sec:octmultiscale}
on the support of $U_2$ alone. Indeed in this use of
\eqref{eq:mfpsigned} one selects just index $2$, and
the entries of this column have absolute value one on
both groups. The weight at $k$ is half the number of
groups with signature index $k$. Use the $68$ rows of
\rankfile{checks/octmultiproper.txt}{\nolinkurl{checks/octmultiproper.txt}} in the same format,
covering both choices of signatures for each of $34$
profiles with $X_8=-1/2$. This removes the second
case on $69088$ lifts, of which $4560$ also allow the
first case. The other flags and lists are unchanged.
\end{proof}
\section{A single primitive mode of conductor twenty-four}
\label{sec:octmultisolitary}

\begin{proposition}\label{prop:octmultisolitary}
In Proposition~\ref{prop:octmultiproper} one cannot have
$b_{24}>0$ and $b_8=b_{40}=b_{120}=0$.
\end{proposition}

The test in \rankfile{checks/octmultisolitary.cc}{\nolinkurl{checks/octmultisolitary.cc}} takes
the projections of Section~\ref{sec:octmultisplit}
and the signed lifts and flags of
Section~\ref{sec:octmultiproper}. The hypothesis selects
$42864$ lifts of $228$ projections, all with
\[
 b_{12}=b_{60}=b_{24}=1/2,\qquad
 a_d+b_d=1\quad(2\mid d),\qquad X_8=Y_8=0,
\]
\[
 2t-v=1,\qquad
 32(r,v)\in\{(-14,32),(-10,32),(-10,28)\}.
\]
The \rankfile{checks/octmultisolitary.cc}{verifier} records separately the admissible
lifts outside the cases flagged in
Section~\ref{sec:octmulticlip} and outside the half pairs
of Section~\ref{sec:octmultimirror}. This gives $385066$
lifts on $3366$ projections, with $373$ orders and $251$
original lattices $E$.
We use the notation of Section~\ref{sec:octmultialone},
changing the active binary index from $2$ to $3$.
Thus $U=VW_3$ is supported off induction at twist one,
$\|U\|^2=8$ and
\[
 N=8V,\qquad N e_{A_g}=8e_{A_g}+\chi_3(g)(U-W_3).
\]

\subsection{Induction and the stabilizers}

Every central dimension $d$ satisfies $g(d)-d\in8\mathcal O$
for every $g$. Indeed apply $V\operatorname{diag}(f)V$
to the $V$-fixed column $e_0-\chi_3(g)e_{A_g}$, with
$f(A_a)=a(d)$ as in Section~\ref{sec:octmultifivepair}.
Thus apply Section~\ref{sec:octmulticlip} with $H=G$,
obtaining $17$ lattices $E'$. Use the corresponding
$\Lambda'$ in place of $\Lambda$ throughout.

On checking the projective residues of $\beta$ at
sixteen all binary products are trivial. Hence
$v_5(J_3(\beta))=v_5(\beta)\in\Z$ by the proof of
Proposition~\ref{prop:octmultiscale}. Use both shifted
families $f_h$ of Lemma~\ref{lem:octmultisection}, writing
$F_h=f_h(A_0)$ for the global family. For every induction
choice the global family satisfies
\eqref{eq:octmultialoneres}, and some $g(F_h)-F_h$
is nonzero modulo sixteen. This gives integrality of
$U$ as in Section~\ref{sec:octmultialone}. Then $N$
is integral by Verlinde as in
Section~\ref{sec:octmultifivenorm}. Put
\[
 B_h=8F_h-\Tr F_h .
\]
In the basis of Section~\ref{sec:octmultibase} we find
\begin{equation}\label{eq:octsolitary}
     [x^2] B_h\equiv32(h\bmod 2),\qquad
     [\phi x^2] B_h\equiv0\pmod{64}.
\end{equation}
The precision suffices since $\Tr(16\mathcal O)\subset64\Z_2$.

For $f=f_h,f_h f_k$ in either family use the vacuum
entry of $N\operatorname{diag}(f)N$, giving
\begin{equation}\label{eq:octsolitaryvac}
   48f(A_0)+\sum_g f(A_g)+\sum_Z U(Z)^2f(Z)
                                                 \equiv0\pmod{64}.
\end{equation}
Use modulus $128$ for $f=f_h^2$ by adjacent parity as
in Section~\ref{sec:octmultialone}. For the local family
check $f_h(A_g)\in4\mathcal O$ directly. At $Y$ with
$U(Y)=1$, orienting signs as needed, the entry $(Y,0)$
similarly gives
\begin{equation}\label{eq:octsolitaryrow}
      8f(A_0)-\sum_g f(A_g)+
         \sum_Z r_Z f(Z)\equiv0\pmod{64},\qquad
                 r_Z=N_{Y,Z}U(Z),
\end{equation}
again with doubled modulus for a square. Also
$\sum r_Z=0$.

Use groups of $s=8/|J|$ translates with repetitions
as in Section~\ref{sec:octmultisection}, where $J$
is the image of a stabilizer in $G$. The last sum in
\eqref{eq:octsolitaryrow} for global $f_h$ is fixed
by $J$. Indeed each lift stabilizing $Y$ acts there
by its $\chi_3$ sign, commutes with $N$ and acts on
$U$ by the same sign. Thus it preserves the weights
on translating the indices. It follows from
\eqref{eq:octsolitary} that neither $1$ nor $3$ can
belong to $J$ since both negate $\sqrt3$ and
$\sqrt{15}$. Also exclude $2$ from $J$ if for every
induction choice some $B_h$ has nonzero coefficient
of $x$ or $x^3$ modulo $64$.

The case of two positions of absolute value two
is impossible. Indeed the vacuum equation gives
\[
             \sum_Z U(Z)J_3(\alpha_Z)=8J_3(\beta).
\]
As in Lemma~\ref{lem:octmultiedge}, whenever global $f_h$
is constant on the pair it vanishes modulo eight by
\eqref{eq:octsolitaryvac}. Hence the two oriented
entries are $A\sqrt6\pm B\sqrt5$ with $A B\ne0$.
The indicators force opposite actual signs of $U$ there,
as in that lemma. Thus the quotient is a negative
norm-one unit of $\Q(\sqrt{30})$, hence of the form
$-(11+2\sqrt{30})^m$ since $11+2\sqrt{30}$ is the
least norm-one unit greater than one by the norm equation.
This is $-1$ in the residue field at five. But the two
entries have valuation at least $v_5(\beta)$ and their
sum has exactly that valuation, a contradiction.

\subsection{The two moment tests}

Use the row enumeration of Section~\ref{sec:octmultialone}.
Write $u=|U(Y)|$, $n=v_\pi(128c_Y)<4(4+v_2(u))$.
For $s=2$ a possible extra constant mode contributes
zero, and the group can then be counted as two singleton
rows. Use $u_{24}=64u$ and the bounds
$s x_d^2\le4096$ at $12,60,24$, $4608$ at five,
$8192$ otherwise. At twenty-four impose the same
Gram equalities for $|X_{24}|$ or $|Y_{24}|$ equal to
$1/2$ as at eight in Section~\ref{sec:octmultiedge}.
With $X=32X_{24}$ impose
\[
    s(x_{24}-uX)^2\le(8-su^2)(512-2X^2),\qquad
    \sum s u x_{24}=8X .
\]
Use only the constant coordinate in the local test
\eqref{eq:octsolitaryvac}. The $519$ inputs given by
a projection, $E'$, $X_{24},Y_{24}$ leave $31344$
lifts. All $u=1$, all $n\in\{0,4,8,12\}$, and either
there is a regular orbit or there are two groups of four,
each with $J$ generated by $5$ or $6$.

If one group has generator $5$, take $Y$ there and
global $f_5$ in \eqref{eq:octsolitaryrow}.
It vanishes on any group with that generator.
The remaining terms in the last sum are fixed by $6$.
The sum is also fixed by $5$, hence belongs to
$\Q(\sqrt{30})$, contrary to \eqref{eq:octsolitary}.

On two groups with generator $6$ use the global test
\eqref{eq:octsolitaryvac}. Require at least one
integral valuation at five by the vacuum equation for
$J_3$. As in Section~\ref{sec:octmultialone} use
projective precision $32$ in the section of $\Lambda'$
on the permitted nonconstant radicals, after removing
$2^{n/4}$. Each contribution is half the trace.
The test excludes $n\le4$ on either group.
Now retain the $x_d$ in the local matching and require
$\sum s x_{60}^2\le4096$. Use all four power-basis
coordinates in the local test \eqref{eq:octsolitaryrow},
with integral unknowns $r_Z$. The two resulting systems
are both inconsistent.

\subsection{A weighted congruence on a regular orbit}

On a regular orbit $n=0$ is impossible since the
projective tests off induction in $\Lambda'$ give only
nonintegral valuation at five for that case. Orient
all positions to have $U=1$, indexing by $g\in G$
from $Y$. Put $r_g=N_{Y,Z_g}$ and
$R_i=\sum_g r_g\chi_i(g)$. Use the same local
test \eqref{eq:octsolitaryrow}, now also with every
translate of $r$ in place of $r$. Indeed $N$ commutes
with the signed translations, whose signs on this
orbit depend only on the translating element.
For both sizes of orbit the local systems use the
ratios modulo $64$, sufficient for a square modulo
$128$, and the induction term at the indicated
precision. Among $2322$ regular systems, retaining $n$,
each consistent one has
\[
                         n=4,\qquad R_1\equiv8\pmod{16}.
\]
This last condition is checked by adjoining separately
each other even residue. All these linear tests use
triangular elimination modulo $128$.

Put $z=\alpha_Y/2$ at the oriented representative.
Use the projective residues of $z$ at sixteen from
$\Lambda'$, with integral valuation at five and
\eqref{eq:octsolitaryvac} for the global ratios.
Write $a_h,b_h$ for the coefficients of $\sqrt3$ and
$\sqrt{15}$ in $h(z)/z$ in the radical basis.
For $h=1,4,5$ these are multiples of four at two,
as checked on the list. The ratio
agrees with $\chi_4(h)$ modulo four, and $a_h,b_h$
are determined modulo sixteen. Indeed changing $z$
by a factor $1+16w$ changes the ratio modulo $64$
by $16\chi_4(h)(h-1)w$. The two coefficients of
$w$ are half-integral and the difference doubles
or kills them.
Taking the $x^2,\phi x^2$ components in
\eqref{eq:octsolitaryrow} for the global ratios gives
\[
        8a_h-R_5 b_h+32(h\bmod2)\equiv
           2R_5 b_h\equiv0\pmod{64}.
\]
Allow all even $R_5$ modulo sixteen, reducing the
first congruence to modulus $32$ when $R_5$ is twice
an odd integer because $b_h$ is known modulo sixteen.
The remaining signatures are $\pm\chi_6$.

Finally use \eqref{eq:mfpsigned} with the single
selected mode $3$ and $L'=\{6\}$ in binary notation.
The three forms in \rankfile{checks/octmultisolitary.py}{\nolinkurl{checks/octmultisolitary.py}}
use the scale $10^7$ and the format starting at
$x',y',l$ in Section~\ref{sec:octmultifivepair},
with a single interval to $1/7$. They give the strict
contradiction to \eqref{eq:octpure} in all three profiles.
This proves Proposition~\ref{prop:octmultisolitary}.%

\section{Three further pairs at valuation seven}
\label{sec:octmultipairsieve}

Use Proposition~\ref{prop:octmultiproper} and take the
lifts outside the test of Section~\ref{sec:octmulticlip}
(flag zero) with $L_5=H_5=L_{12}=L_{60}=0$ and the two
half masses of Section~\ref{sec:octmultimirror}.
Use binary notation $i,j$ for the corresponding modes and put
$H=\ker(\chi_i\chi_j)$. We keep $V,U_i,U_j$ as in that section.

\begin{proposition}\label{prop:octmultipairsieve}
The three pairs in this part of the list are
$(2,3),(2,7),(3,7)$. The least positive integer $b$
such that $bV$ is integral belongs to $\{4,8\}$.
If $b=4$ the two supports coincide and have size eight,
with all absolute entries one.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipairsieve.cc}{\nolinkurl{checks/octmultipairsieve.cc}}.
Recall that $V$ is rational and integral away from two.
The induction compression forces $4\mid b$ and
the vacuum column suffices to determine $b$ since
$V=ST_2^8S^{-1}$ is multiplication by this column.
Thus for every global central dimension $d$,
\eqref{eq:octmulticommonentry} gives
\[
             g(d)-d\in b\mathcal O\qquad(g\in H).
\]
Indeed the same identity holds on the global character
with values $g(d)$ on induction, and an entry of the
vacuum column has valuation $-v_2(b)$.
At a position on induction one adds to
\eqref{eq:octmulticommonentry} the corresponding entry
of $g(d)(e_0-\chi_i(g)e_{A_g})$, which is integral
since $g(d)$ is an algebraic integer.

Take $\beta=128p$ and the induction choices modulo
sixteen in Section~\ref{sec:octmultisparse}. With
$f_g(h)=g(h(\beta)/\beta)$, one finds throughout
\begin{equation}\label{eq:octmultipairsieve}
        2 f_0(h)-\tfrac14\sum_{g\in H}f_g(h)
                             \equiv\chi_4(h)\pmod4 .
\end{equation}
A denominator divisible by sixteen requires
$f_0(h)\equiv f_g(h)\pmod{16}$ for every $g\in H$ and
$h\in G$. This fails on each induction choice, for all $527$
combinations of pair and $E$.

\smallskip
\noindent\emph{Two disjoint pairs.}
For $b=4$ the support argument in
Section~\ref{sec:octmulticommon} through the first
exclusion of four common odd entries applies. As in
Section~\ref{sec:octmulticlip} this uses integrality of
$4Ve_0$ in place of the valuation minimum. Assume the
remaining alternative of two disjoint pairs. Orient each
pair so that both entries of $U_l$ are two, for $l=i,j$.
Use $P_l(h)$ for the half-sum on this pair of the global
character $h(p_Z)/p_Z$. The same two entries of
$V\operatorname{diag}(f)V$ as in
\eqref{eq:octmulticommonavg}, now for this global character,
give
\[
       P_i(h)\equiv P_j(h)\pmod8,
       \qquad P_l(h)\equiv\chi_4(h)\pmod4
\]
by \eqref{eq:octmultipairsieve}.

Let $d_l$ be the squarefree radicand for $\chi_l$.
The oriented entries of $128p_Z$ on the pair now have form
\[
         A\sqrt{d_l}\pm B\sqrt5,\qquad
         A=J_l(\beta)/2,\quad B\ne0 .
\]
Indeed their sum transforms by $\chi_l$, and the formula
for $A$ follows from the vacuum row of $S U_l=T_2^8 S W_l$
with $J_l$ extracting four times the radical coefficient.
The difference cannot vanish since the constant ratio
$\chi_l(h)$ would contradict the congruence on $P_l$.
It transforms by some $\chi_k$ since the entries lie in
$K$. On $\ker(\chi_l\chi_k)$ the ratio is $\chi_l(h)$,
forcing $k=4$ as in Lemma~\ref{lem:octmultiedge}.

The binary product of Section~\ref{sec:octmultisix} on
the induction choices has number $0$ or $107$.
For number $0$ and $i=2$ the coefficient at three in
Lemma~\ref{lem:octmultiedge} is leading, as checked by
the projective cube. For $i=3$ use the leading coefficient
at five in Proposition~\ref{prop:octmultiscale}, whose
proof requires only number $0$. Thus
\[
        v_q(J_i(\beta))=v_q(\beta)\in\Z,
               \qquad q=3,5\quad (i=2,3\text{ respectively}).
\]
In particular $A\ne0$ at $i$. The two absolute
dimensions there differ, so the positions are self-dual.
They are in one diagonal orbit since the two characters
differ. Their equal nonzero indicators and
\eqref{eq:mfpindicator} force opposite signs on the
oriented dimensions. Their quotient is a negative
unit of norm one in $\Q(\sqrt{5d_i})$, by the
invariant ideal property. It is thus minus a power of
$19+6\sqrt{10}$ or $11+2\sqrt{30}$ respectively.
These are the least norm-one units greater than one,
by checking the smaller positive radical coefficients
in the Pell equation. In particular the quotient is $-1$
modulo the maximal ideal at $q$. But the two entries
have valuation at least $v_q(\beta)$ by central
integrality, and their sum has exactly this valuation,
a contradiction.

Number $107$ occurs only for $(2,3)$, with
$v_2(J_2(\beta))=2$. Use $h=3$ in the congruence
modulo eight. Since $P_3(3)=1$, on the pair for $i=2$
we have
\[
              P_2(3)-1=\frac{-4A^2}{2A^2-5B^2}\equiv0\pmod8 .
\]
Here $v_2(A)=1$ and $B$ is integral at two. Thus $B$
is odd. In the lattice $\Lambda$ dual to $E$ at $32$
there is no $A\sqrt2+B\sqrt5$ with $A\equiv2\pmod4$
and $B$ odd. This is checked on the two coefficients
modulo $32$. This proves the proposition.
\end{proof}

\paragraph{The two possible denominators.}
For $b=4$ impose the local rows of
Section~\ref{sec:octmultimirror}, requiring the symmetric
weights of Section~\ref{sec:octmultisymmetric}. Use both
the smaller groups and one group of eight, keeping all
possibilities. In the latter case the common valuation
$n=v_\pi(128c_Y)$ belongs to $\{0,4,8,12\}$.
For $b=8$ use the restriction to $R'$ modulo eight and
the projective and moment tests on $E'$ as in
Section~\ref{sec:octmulticlip}, without further support
conditions. The rows of the table give the input,
the part of number $107$, and the lifts allowing each
denominator and their union.
\[
\begin{array}{c|rr|rr|r}
 (i,j)&\text{input}&107&4&8&\text{union}\\\hline
 (2,3)&64554&26142&64554&30396&64554\\
 (2,7)&181300&0&180292&73712&181156\\
 (3,7)&129008&0&126680&43188&126680
\end{array}
\]
Summing the union column gives $372390$ lifts on
$1992$ projections, with $548$ orders. The \rankfile{checks/octmultipairsieve.cc}{verifier} retains the original projection indices.
Its byte of alternatives uses bit zero for smaller groups,
bit $1+n/4$ for a single group of eight, and bit five
for $b=8$.%

\section{Primitive characters and interval bounds on the common support}
\label{sec:octmultimatchangle}

Take only the first case in Section~\ref{sec:octmulticlip},
at valuation seven. Write \(j=3,7\) for the companion of
binary index \(2\), \(e_l=W_l/\sqrt8\), \(P_l=\widehat p_l\)
with binary subscripts, and \(\mathcal U\) for the common
support of \(U_2,U_j\). Use the group and signature lists
of Proposition~\ref{prop:octmultiproper}.

\begin{proposition}\label{prop:octmultimatchangle}
There is a primitive label \(T'\) as in
Lemma~\ref{lem:octmultiedgepure}. On a single orbit
consisting of a repeated group of four, the eight labels
and every such \(T'\) are non-self-dual.
The first case allows at most \(329567\) signed lifts
on \(1449\) projections and \(181\) orders.
\end{proposition}

\subsection{The estimates}

Use the endpoint variables \(P',Q',Z'\) in
Section~\ref{sec:octmultianglesgram}, with \(s\) the
normalized Weyl coordinate at five, \(H=1,-1\) on
the two dyadic levels of the even conductors.
Write \(\mathbb E_l\) for averaging at index \(l\).
All profiles have \(Y_8=-1/2\). The first five
inequalities described below give
\[
       -\mathbb E_2 Q' >
           \begin{cases}.708& j=3,\\ .417& j=7.\end{cases}
\]
Indeed for each profile one inequality suffices.
Since this left side is \(-\sqrt8\,\widehat y_8\)
in conductor notation, Lemma~\ref{lem:octmultiedgepure}
applies.

Here is a condition ensuring that \(\mathcal U\)
avoids every geometric block at five containing
induction labels. It suffices that all signature
codes are at least \(16\), by the valuation parity
and the inertia test of Section~\ref{sec:octmultieightunit}.
For \(j=7\) it also suffices that the shape is not
\((70,230)\) in Section~\ref{sec:octmultitag}.
In fact at any meeting, the ratios \(g(\alpha_Y)/\alpha_Y\)
must agree in the residue field with the corresponding
ratios on induction, by evaluating on the \(A_g\).
After rational normalization to units at five,
the two elements are proportional modulo the radical
at five by a scalar in \(\F_5^\times\). To see this,
the quotient has the same residue under every embedding,
so also under residue Frobenius. Thus the coefficient
of \(\sqrt6\) must be nonzero in the reduction, by
Proposition~\ref{prop:octmultiscale}. For \(j=7\)
this mode is absent in a group of two and in every
group of four with stabilizer generator \(5\) or \(7\),
since \(\eta_3\) differs from \(\eta_2\) there.

Use \(D'\) and \(c_l\) of Section~\ref{sec:octmultiscale},
including its halving rule when indicated.
If avoidance at five is used, then
\(\mathbb E_2(Hs)=\mathbb E_j(Hs)=0\), by the argument
of Section~\ref{sec:octmultieightangle}. For \(u\ge0\),
\(\lambda_l>0\), and real \(a_l,b_l\), take
\[
 -u\sum_{l\in D'}P_l\le
 \sum_{c_l>0}\left(
   \lambda_l\,\mathbb E_l
    \left[\left(P'/\sqrt{d_l}-a_l-b_ls\right)^2\right]
        +\frac{c_lu^2}{4\lambda_l}\right),
\]
setting \(b_l=0\) without avoidance.
Indeed the columns \(e_l\) vanish on \(\mathcal U\).
Under avoidance this holds also for the normalized
compressed Weyl images at five. Thus one may subtract
these columns with coefficients \(a_l,b_l\) before
bounding the squared norm on \(\mathcal U\) by the
endpoint Gram calculation. The rest is the same
completion of squares as in \eqref{eq:mfpsigned}.
When \(u=0\) we can omit a term with \(\lambda_l=0\).

\subsection{Exact checks}

Use \rankfile{checks/octmultimatchangle.py}{\nolinkurl{checks/octmultimatchangle.py}} with the
data \rankfile{checks/octmultimatchangle.txt}{\nolinkurl{checks/octmultimatchangle.txt}}. Use
the energy interval starting at \(z_*\) and ending
at \(1/7\), with the convention, square root bounds
and margins of Section~\ref{sec:octmultifivepair}.
In particular use \(x_0,y_0\) for the preliminary
bound \(z_0>z_*+2^{-440}\).
For each interval calculate a lower bound on
\(8(xp_0+yy_0+h z_0+E_*)\) by the seven tangencies
and weighted endpoint minima there, including the
additional terms below. Compare to \(8(hz+B(z))\)
at both ends, with the same strict margin after
division by eight. The real parameters all have
scale \(10^7\).

The first five rows give \(x_0,y_0,z_*,x,y,h,u\)
and the seven tangencies on the entire interval.
Add \(u(-\mathbb E_2 Q'-c)\) where \(c=.708,.417\)
respectively, assuming failure of the desired bound.
The remaining \(56\) rows start with the profile at
scale \(256\), three signature indices as in
Section~\ref{sec:octmultiscale} and a flag requiring
avoidance at five. Then come \(x_0,y_0,z_*\) and the
number of subintervals. For each subinterval give
the right endpoint, taking the last exactly \(1/7\),
the choice \(0,1,2\) of \(D'\), the halving flag and
the length of the following list. This list starts
with \(x,y,h,u\) and the seven tangencies. With avoidance
include two multipliers of \(\mathbb E_2(Hs),\mathbb E_j(Hs)\).
Finally give \(\lambda_l,a_l\) and, with avoidance, \(b_l\)
by increasing \(l\) with \(c_l>0\).
Add the left side minus the right side of the displayed
angular inequality. Any halving flag requires repetition
to be excluded.

The counts in the first case are
\[
\begin{array}{c|r|r|r}
 j&\text{initial}&\text{remaining}&
     \text{of these also allowing the second case}\\\hline
 3&89330&72200&43976\\
 7&299670&257367&69948
\end{array}
\]
There are \(152\) initial angular profiles and
\(218\) remaining lattices \(E\).
For subsequent checks use just these first-case
records, retaining the projection indices of
Section~\ref{sec:octmultisplit}, two-byte shape masks
and the remaining signature data per projection
and shape. A separate selector records one byte per
input lift, one for retention in this case and zero
otherwise. The second case is unaffected.

\subsection{A repeated group}

All possible repetitions of a group of four have
stabilizer image generated by \(h=6,7\) for \(j=3,7\),
respectively, as also checked in the signature list.
Orient \(Y\) by \(U_2(Y)=U_j(Y)=1\) and put
\(\lambda=S_{T',Y}/p_{T'}\) with the same sign.
This is an algebraic integer and a nonunit at two,
since \(T'\) lies in the vacuum block there and
\(n=v_\pi(\alpha_Y)>0\). We have \(p_{T'}\in\Q\sqrt2\)
by the pure entry in Lemma~\ref{lem:octmultiedgepure}.
The odd local groups fix \(T'\), hence
\(\lambda\in\Q(\zeta_{16})\).
A lift of \(h\) stabilizing the label has sign
\(\eta_2(h)=-1\). It fixes the ratio and its dyadic
component is \(3\) or \(5\) modulo eight. It therefore
generates a subgroup of order four on this field,
fixing either \(\Q(\sqrt{-2})\) or \(\Q(\mathrm i)\).

On each translate the ratio multiplied by the
corresponding entry of \(U_2\) is the Galois translate
of \(\lambda\), since \(p_{T'}\) transforms by \(\eta_2\).
Their sum is \(-8\) by
\(S U_2=T_2^8 S W_2\), and averaging over the
transitive action gives \(\Re\lambda=-1\).
In the first quadratic field this contradicts
the nonunit condition. In the second it requires
an odd imaginary coefficient. Thus the entry of
\(S\) is nonreal, impossible for a self-dual label
on either side. This proves the proposition.%

\section{Completing the second column at valuation seven}
\label{sec:octmultipartial}

Use the second case of Section~\ref{sec:octmulticlip},
so $4Ve_0$ is not integral. Retain the binary indices
$2,l$ on the two active modes and use conductor subscripts
$d$ on the row coordinates. Write $d_l=24,40,120$ for
$l=3,6,7$, respectively.

\begin{lemma}\label{lem:octmultipartial}
Where the proper support test applies, take the local
functions $f_h$ of Lemma~\ref{lem:octmultisection}.
With $N=U_2+U_l$ one has, off induction,
\[
   \sum_Y N(Y)^2
        \big(2f_i(Y),f_i(Y)^2,2f_i(Y)f_j(Y)\big)
         \equiv 0\pmod {128}.
\]
\end{lemma}
\begin{proof}
Use the vacuum entry of \eqref{eq:mfnmom}, also for
products, by Lemma~\ref{lem:localadjacent}. This applies
to all the indicated functions in the local character algebra.
On multiplying the vacuum column of $V$ by eight one
gets $N$ off induction. On induction its square entry
by entry is $32\delta_0+4\mathbf 1_H$, by
Section~\ref{sec:octmulticommon}. For a single function
the sum over $H$ is divisible by sixteen, and for its square
by thirty-two, as proved in Lemma~\ref{lem:octmultisection}.
For the mixed product use divisibility of each factor
by four on induction. These divisibilities remove the
induction terms, as well as $64f_i(A_0)^2$ in the
square congruence.
\end{proof}

\begin{proposition}\label{prop:octmultipartial}
Of the $535254$ signed lifts in
Proposition~\ref{prop:octmultiproper} allowing the
second case of Section~\ref{sec:octmulticlip},
at most $320850$ can occur in this case.
\end{proposition}
\begin{proof}
Use the restricted lattice $E'$ of that section.
As before retain $792$ lifts without applying the proper
support test. For the others recover the lists of groups
$(s,a,b,J,n)$ passing both tests of
Section~\ref{sec:octmultisection}, including the parity
requirement of Section~\ref{sec:octmulticlip}.
In every such list $s=2,4$ and $a=1$ throughout.

Repeat the local row calculation, keeping the seven
coordinates $x_d$ together. At $12,60,d_l$ include in
the linear system the equations
\begin{align*}
 u_d&=4\operatorname{sgn}(X_d)x_d
                 &&(0< a_d=|X_d|),\\
 u_d&=-2\operatorname{sgn}(Y_d)z_d
                 &&(0< b_d=|Y_d|).
\end{align*}
These are the Gram equalities of
Section~\ref{sec:octmultifour}, already used at eight.
Retain one tuple up to signed translation preserving the
orientation. Require all four power basis coefficients
in the local moments of Lemma~\ref{lem:octmultisection}.
The following bounds and mixed sums apply on the full
support, by the same Gram formulas at $q=32$:
\begin{align*}
 \sum_Y x_d(Y)^2&\le B_d, &
 B_d&=
 \begin{cases}
 8192(a_d-X_d^2)&(d\ne5),\\
 1024(4(t+r)-8r^2)&(d=5),
 \end{cases}\\
 \sum_Y U_i(Y)x_{d_i}(Y)&=256X_{d_i}
                   &&(i=2,l,\quad d_2=8).
\end{align*}
Here $t=(1+v)/2$ since $L_5=0$ in
Section~\ref{sec:octmulticlip}. On a group oriented as above the
contribution to a mixed sum is just $s$ times the
product at the representative.

First take the groups meeting $U_2$. This accounts for
all of the first mixed sum. Check the bounds and use
Cauchy--Schwarz on the remainder of the second mixed sum.
There remains weight $w=8-\sum s b^2$ on $U_l$. For
this weight take further groups with $a=0$, $b>0$,
$s b^2\le8$. Use the same triangular elimination,
now with $u_8=0$, $u_{d_l}=64b$, the sign $\chi_l$ on
$J$ and $n<4(4+v_2(b))$. The last condition follows
again by Lemma~\ref{lem:localadjoint}. After projection
to $x$ we may use the smaller signed orbit of $(x,b)$
and allow repetitions. Indeed each such translate occurs
equally often in the group.

Require the second mixed sum, the bounds, and the following
part of Lemma~\ref{lem:octmultipartial}. On each group
calculate the local shifted ratios on translates as in
Section~\ref{sec:octmultisection}, now with weights
$(a+b\chi_2(g)\chi_l(g))^2$. Take eight fixed linear
combinations of the $140$ scalar congruences in the power
basis, specified in \rankfile{checks/octmultipartial.cc}{\nolinkurl{checks/octmultipartial.cc}}.
Only necessity is used. For the additional groups tabulate
these residues and the mixed sum at weights $0,2,4$ and
for single groups of weight eight. At equal keys discard
any vector of square sums bounded below coordinate by
coordinate by a smaller one. The weight $w$ is even,
and all individual weights are powers of two. Thus six
splits as two plus four, and eight as four plus four
unless it is a single weight. Match the remaining mixed
sum and opposite residues, testing the total square sums.

The \rankfile{checks/octmultipartial.cc}{verifier} uses $121$ lattices $E'$ and $868$ initial
systems, of which six are set aside as above. The Gram
equalities give $10047$ systems for the row calculation.
The counts of lifts tested are as follows. The first
column of exclusions includes the Cauchy--Schwarz test.
\[
\begin{array}{r|rrr}
 l&\text{excluded before completion}&\text{excluded at completion}
          &\text{retained}\\ \hline
 3&75768&3404&109862\\
 6&480&0&16584\\
 7&123380&11372&193612
\end{array}
\]
The bound includes the $792$ untested lifts in addition
to the last column. The test concerns only the second
case, even when the same lift allows the first.
\end{proof}
\section{Combining the alternatives at valuation seven}
\label{sec:octmultibranches}

\begin{corollary}\label{cor:octmultibranches}
At valuation seven at most $1313989$ signed lifts can
occur, on $8040$ projections, $715$ orders and $690$
lattices $E$.
\end{corollary}
\begin{proof}
Partition the lifts of Proposition~\ref{prop:octmultiproper}
outside the denominator split of Section~\ref{sec:octmulticlip}
into two disjoint sets. Of the $374862$ lifts in the
further pairs of Proposition~\ref{prop:octmultipairsieve},
$372390$ pass its tests. Of the complementary $427930$
lifts, $385066$ pass the test of
Proposition~\ref{prop:octmultisolitary}.

On the split itself use
Propositions~\ref{prop:octmultimatchangle}
and~\ref{prop:octmultipartial}.
The rows below give the alternatives allowed before these
two tests and the columns those allowed afterwards.
\[
\begin{array}{l|rrrr}
      &\text{neither}&\text{first only}&\text{second only}&\text{both}\\\hline
 \text{first only} &42973&215643&0&0\\
 \text{second only}&185176&0&219694&0\\
 \text{both}       &9188&20040&7272&93884
\end{array}
\]
By inclusion--exclusion the union on this part has
$329567+320850-93884=556533$ lifts. Adding the sizes
of the two disjoint sets outside the split gives the bound.
For the sums below we order the lists as follows.
The complementary set comes first, the further pairs
second, and the two denominator cases third and fourth.
For the latter two we subtract the size of their intersection.
For the projection counts \rankfile{checks/octmultibranches.py}{\nolinkurl{checks/octmultibranches.py}}
uses the original indices from Section~\ref{sec:octmultisplit}
throughout, counting each index just once.
\end{proof}

\rankchapter{octmultipairorbit}{Common supports and three half masses}{%
We use the same groups of labels for the local moments,
character ratios and real estimates. This excludes the common
support in the first denominator case and the triples of
half masses at conductors divisible by eight.}
\section{A primitive twist and the regular groups in the three further pairs}
\label{sec:octmultipairorbit}

Keep Section~\ref{sec:octmultipairsieve}. A regular group
here is a single group of eight for $b=4$, with trivial
image of the signed stabilizer in $G$. Thus the eight
positions are self-dual and in one orbit, as in
Section~\ref{sec:octmultimirror}.

\begin{lemma}\label{lem:octmultipairorbit}
For $(i,j)=(2,7)$ the primitive label $T'$ of
Lemma~\ref{lem:octmultiedgepure} exists as soon as
$|\widehat y_8|>.1474$, without any condition on $Y_8$.
\end{lemma}
\begin{proof}
Use all primitive sixteenth phases with odd twist one
in the notation of that lemma. Then
\[
 \|v\|^2=8,\qquad \|u\|^2\le\|w\|^2\le8,
 \qquad \sqrt8|\widehat y_8|\le\tfrac18\sum_Z |v_Zs_Z| .
\]
The first two statements follow from the masses $1/2$
at both modes and the odd Weyl norm as there. For the
last one, multiply by the quadratic character of
conductor eight on the phase indices. The signed sum
is $8\sqrt8\widehat y_8$ up to sign.
Indeed the second moment at two on the mode of conductor
eight is obtained with the multipliers $\zeta_8^k$
on the sixteenth phases. The lower levels give zero,
and averaging in each pair of opposite indices gives
$\chi_8(k)/\sqrt2$. This calculation of
Section~\ref{sec:octmultifour} also holds with the odd
Weyl product in the pairing since it commutes with
the dyadic action. Equivalently resolve the odd factors
first in \eqref{eq:mbrays}. The normalization in the
display uses $v=\sqrt2 C W_2$, $s=\sqrt2 S W_2$.

If no $T'$ exists, the estimates of
Lemma~\ref{lem:octmultiedgepure} at $F=15$ give
$|s_Z|\le |v_Z|/3$ when $u_Z=0$ and $|s_Z|\le|u_Z|/3$
otherwise, on the support of $v$. Writing $A$ for the
fraction of the squared norm in the first part gives
the bound $(A+\sqrt{1-A})/3\le5/12$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:octmultipairorbit}
No regular group occurs for $(2,7)$. For $(2,3)$
the only remaining regular type $(n,k)$ is $(0,5)$.
For $(3,7)$ the possibilities are $(0,1),(4,1),(4,2)$.
Here $n=v_\pi(128p_Z)$ and $k$ is the signature index
up to overall sign. The three pairs together account
for at most $263142$ signed lifts.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipairorbit.cc}{\nolinkurl{checks/octmultipairorbit.cc}}.
Orient the representative by $U_i(Z)=U_j(Z)=1$ and
write $\alpha$ for the oriented $128p_Z$.
As in Section~\ref{sec:octmultidual} require
$J_i(\alpha)=J_i(\beta)$, $J_j(\alpha)=J_j(\beta)$
modulo sixteen. Use the two global moments
\eqref{eq:mfnsums} with $R_a=a(\alpha)/\alpha$ at
the representative and with the products $R_aR_c$
for the first moment. On the induction choices the
targets are checked to equal those at $\sqrt5$,
using modulus sixteen and twice this for squares.
Consequently with $d_a=R_a-\chi_4(a)$ the tests are
\[
 \sum_{g\in H} g(d_a)\equiv
 \sum_{g\in H} g(d_a d_c)\equiv0\pmod{16},\qquad
 \sum_{g\in H}g(d_a^2)\equiv0\pmod{32}.
\]
The tests at $\alpha$ need only $z=\alpha/2^{n/4}$
modulo eight. Indeed the relative trace over $H$ is
divisible by two on $\mathcal O$. In radical notation
it has coefficients $J_0,J_{i\oplus j}$ at $1$ and
the corresponding radical, with $i\oplus j=1,5,4$
respectively for $(2,3),(2,7),(3,7)$. Both coefficients
are even on the integral basis.

The residue of $z$ is one by Lemma~\ref{lem:localentry},
since the local Weyl entry belongs to the dyadic
cyclotomic field and has the same leading residue after
division. In the basis of Section~\ref{sec:octmultibase}
normalize $z_0+z_1+z_2+z_3=1$ by an odd scalar.
Impose $T(z)=2z_0+4z_2+z_4+2z_6=0$.
Modulo eight this gives $131072$ choices. Of these
$2048$ pass all three pairs of trace tests, $1024$
pass just $(3,7)$ and none pass in any other way.
Lift the successful classes to sixteen and apply
the projective tests for a nonconstant signature,
leaving $43008$ choices in all. For the valuation
$n$ test membership modulo sixteen in
\[
           2^{-n/4}(\Lambda\cap\ker T\cap\rho^n\mathcal O).
\]
As in Section~\ref{sec:octmultidual} take the
trace-zero section, cut and divide by $\rho$ a total of
$n$ times, then multiply by $(\rho^4/2)^{n/4}$.
Allow all relative odd scalars in the two $J$ equalities.

At number zero of Section~\ref{sec:octmultipairsieve},
if $2$ is active, require the coefficient at three
to be leading also for $\alpha$, by $J_2(\alpha)=J_2(\beta)$
and central integrality. Similarly if $3$ is active require
the valuation at five of $\alpha$ to be integral, using
$J_3$ as in Section~\ref{sec:octmultiscale}.
All matched signatures are characters up to sign.
Omit $k=i,j$ since in each case one column is
constant in actual signs, contrary to \eqref{eq:mfpindicator}
and constancy of the nonzero indicator on this orbit.

For $i=2$ take $a=0,1$ in
$8(ap_0+y_0)-\widehat y_8$. Evaluate the lower bound
by the usual minima of the lists in \eqref{eq:mbrays},
omitting the second coordinate at conductor eight.
For $(2,7)$ the larger bound is always above $.177$.
For $(2,3)$ use just the lifts with $Y_8=-1/2$ and
the larger bound above $.2501$. In these uses $T'$
exists by the preceding lemma or
Lemma~\ref{lem:octmultiedgepure}. Hence $n=0$ by the
argument with the primitive ratio in
Lemma~\ref{lem:octmultiedge}.

Finally use the angular test of
Section~\ref{sec:octmultimirrorbound} on each signature,
as justified there by the two vacuum equations and
\eqref{eq:mfpsquare}. The $72$ rows in
\rankfile{checks/octmultipairorbit.txt}{\nolinkurl{checks/octmultipairorbit.txt}} use that format.
Here are the numbers allowing a regular group initially,
before and after the last angular test, and the total
retained including other alternatives.
\[
\begin{array}{c|rrr|r}
 (i,j)&\text{initial}&\text{before}&\text{after}&\text{total}\\\hline
 (2,3)&64554&29912&1624&61746\\
 (2,7)&180292&0&0&117072\\
 (3,7)&126680&54209&35627&84324
\end{array}
\]
In the alternative byte keep bits zero and five unchanged.
Use bit one for $n=0$ and bits two and three for
$(n,k)=(4,1),(4,2)$ respectively.
\end{proof}

\begin{corollary}\label{cor:octmultipairorbit}
There are at most $1204741$ signed lifts on $7729$
projections, with $700$ orders and $667$ lattices $E$.
\end{corollary}
\begin{proof}
Of the $372390$ lifts for the three pairs in
Corollary~\ref{cor:octmultibranches}, $263142$ pass the
preceding tests. This list is disjoint from the other
three, so its exclusions count once in the union.
The projection index and the twelve signed entries
together distinguish the original lifts. For the
projection count take the union of the four sets of indices.
\end{proof}
\section{Three short orbit tests at valuation seven}
\label{sec:octmultithreehalf}

\begin{proposition}\label{prop:octmultithreehalf}
In the three half masses of Proposition~\ref{prop:octmultitriple}
one has $X_8=0$, $Y_8=-1/2$. Of the signed lifts of
Section~\ref{sec:octmultisolitary}, at most $297914$ can
occur, on $2714$ projections, $371$ orders and $251$
lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultithreehalf.cc}{\nolinkurl{checks/octmultithreehalf.cc}} on that list.
Write $2,B,C'$ for the active binary indices, with $B<C'$.
For each active $i$ let $h_i$ be positive on $\chi_i$
and negative on the other two characters. Such an
element exists by independence. Set
\[
 w_i=e_0+e_{A_{h_i}},\qquad
 4V w_i=4w_i-W_i+U_i,\qquad
 8V e_0=8e_0+\sum_i(U_i-W_i).
\]
Here $U_i=VW_i$ and $U=U_2$. By the row equations
of Section~\ref{sec:octmultiedge} on the three modes,
$2U_B$ and $2U_{C'}$ are integral. We also have
$U_B+U_{C'}$ integral. When the same equations do
not already give this, take the shifted local ratios
$f_h$ of Lemma~\ref{lem:octmultisection}. For some
$h$ we check that $f_h(A_0)-f_h(A_2)$ has valuation
less than four. Apply $V\operatorname{diag}(f_h)V$
to the fixed vector $e_0+e_{A_2}$ and use integrality
at two off induction. By the displayed formula this
gives the assertion since the sum is rational and
dyadic, and $U$ is integral.

Use the groups of Section~\ref{sec:octmultisection} on
the support of $U$. Choose an orientation and translate
with entries $a,b/2,c/2$ of the three columns satisfying
$a>0$, $b,c\ge0$. Thus
\[
 sa^2\le4,\quad b\equiv c\bmod2,\quad
 \sum sa^2=8,\quad \sum sb^2,\sum sc^2\le32.
\]
At $s=2$ with only the constant extra mode split the
group into two singleton rows. Require $a=1$ and $n>0$
on at least one group, where $n=v_\pi(128c_Y)$ at a
representative. Indeed otherwise the coefficient at
three, the indicator argument and the two-position
test of Sections~\ref{sec:octmultifork}
and~\ref{sec:octmultitriple} give a contradiction.

Apply the same row enumeration as in
Section~\ref{sec:octmultisection}, using the three
prescribed entries and the equalities on each active
mode when $|X_d|$ or $|Y_d|$ is $1/2$. Use
$s x_d^2\le8192(1-b_d)$ on even conductors and
$s x_5^2\le4608$. At each active conductor take $u$
equal to the corresponding entry from $a,b/2,c/2$,
put $X=32X_d$ and require
\[
     s(x_d-uX)^2\le(8-su^2)(512-2X^2).
\]
At eight require also $\sum sa x_8=8X$ and
$\sum s x_8^2\le4096-8X^2$.
For each nonzero $m=a\pm b/2\pm c/2$ use
$n<4(4+v_2(m))$ by Lemma~\ref{lem:localadjoint},
since $V_{00}=5/8$. Thus $n<20$, using both
relative signs if $a=1$ and the singleton mask if
$a=2$.

For every $f=f_h,f_hf_k$ require
\[
     32\langle Vw_2,\operatorname{diag}(f)Vw\rangle
       \equiv0\pmod{32},\qquad w=e_0,w_B,w_{C'} .
\]
Use modulus $64$ on squares by
Lemma~\ref{lem:localadjacent}, checking directly
that the shifted ratios on induction belong to
$2\mathcal O$. All three off-induction sums use only
the chosen support. Join two partial multisets of
weight $\sum sa^2=4$, matching the four power-basis
coordinates in each equation and the linear
constraint on $x_8$. The \rankfile{checks/octmultithreehalf.cc}{verifier} counts inputs
grouped by projection and $X_d,Y_d$ on the three
active modes, then signed lifts before and after
the test. Each surviving input has the two stated
values at eight.
\[
\begin{array}{c|r|rr}
 (B,C')&\text{inputs}&\text{before}&\text{after}\\\hline
 (3,6)&332&7092&5340\\
 (3,7)&5850&130928&58544\\
 (6,7)&1157&39352&26336
\end{array}
\]
\end{proof}
\section{The adjoint at the second rotation}
\label{sec:octmultiadjoint}

Continue with the second case of Section~\ref{sec:octmulticlip}.
We can test all the row coordinates on the support
of $U_2$ without determining the remaining support
of $U_l$. We use $C=S_2$, $R=CT_2^2C$, and $c_Y=C_{Y,0}$.

\begin{lemma}\label{lem:octmultiadjoint}
For $0\le i<8$ put
\[
  F_i(Y)=R_{Y,A_i}\overline{R_{Y,0}}/|c_Y|^2,
  \qquad \lambda_j(Y)=C_{Y,A_j}/c_Y.
\]
With $m_Y=U_2(Y)(U_2(Y)+U_l(Y))$, write
\[
 \mathcal L(f)=\sum_{Y\ \mathrm{off\ induction}}m_Y f(Y)
               +16 f(A_0)+2\sum_{g\in H} f(A_g).
\]
Then
\[
    \mathcal L(2F_i)\equiv\mathcal L(F_i^2)
             \equiv\mathcal L(2F_i\lambda_j)\equiv0\pmod{64}
\]
provided $F_i(A_0)^2\in2\mathcal O$.
\end{lemma}
\begin{proof}
The three functions before the factors of two belong
to the local character algebra by
Lemmas~\ref{lem:localrotation} and~\ref{lem:localadjoint}.
Choose $e\notin H$, and put $w=e_0+\chi_2(e)e_{A_e}$.
Then $\mathcal L(f)$ is $32$ times the vacuum entry of
$V\operatorname{diag}(f)Vw$ by the calculation of
\eqref{eq:octmultiedge}. Indeed the weights on induction
are $18$ at zero, $2$ at the other three elements of
$H$ and zero elsewhere. Now use \eqref{eq:mfnmom}
and Lemma~\ref{lem:localadjacent}. The square gives
$32F_i(A_0)^2$ modulo $64$, as required.
\end{proof}

\begin{proposition}\label{prop:octmultiadjoint}
Of the $320850$ lifts in
Proposition~\ref{prop:octmultipartial}, at most
$115700$ can occur in the second case.
\end{proposition}
\begin{proof}
Set aside the same $792$ lifts. On the others use the
lists of groups on $U_2$ and their seven $x$ coordinates
as in Section~\ref{sec:octmultipartial}, through the
Cauchy--Schwarz test. We may start without the extra
Gram equalities there. Check on induction that $128R_{0,A_g}$
is even for every $g$, and that $128(R_{4,2})_{0,0}$
is a nonunit at two. Here $128c_0$ is a unit.
This gives the hypotheses of Lemma~\ref{lem:octmultiadjoint}
and the strict inequalities of Lemma~\ref{lem:localadjoint}
at both rotations.

On a group restore the seven coordinates
\[
  u_{60},u_{12},z_{d_l},z_8,z_{60},z_{12},z_5
\]
in this order, by triangular elimination in the same
system modulo $8192$. All the other coordinates are
fixed. The squared bounds on each entry, multiplied
by $s$, are respectively $32768$ on the two $u$,
$16384$ on the first two $z$, $24576$ on the next two
and $8192$ at five. Indeed $b_{12},b_{60}\le3/4$ here.
Impose the two strict inequalities at all induction
columns using $n=v_\pi(128c_Y)$.

For each of $12,60,8,d_l$ start with the Gram matrix
of $x,z,u$ in Section~\ref{sec:octmultifour} at $q=32$.
For $x_5,z_5$ use the upper left block in
Section~\ref{sec:octmultifiveblocks} with $2t-v=1$.
Subtract $s$ times the outer product of the corresponding
coordinates at the representative. As in that section
test all principal minors for nonnegativity, first
on each individual group and then cumulatively
as the groups are joined.

In the latter test impose also eight fixed linear
combinations of the congruences of
Lemma~\ref{lem:octmultiadjoint} for $0\le i<8$ and
$j=1,2,4$, using all four power basis coefficients.
On the translate $g$ of a group use
\[
 \begin{split}
 B_h&=128R_{Y,A_h},\qquad C_h=128C_{Y,A_h},\\
 F_i&=B_{g+i}\overline{B_g}/|C_g|^2,\qquad
 \lambda_j=C_{g+j}/C_g,\qquad
 m_Y=1+b\chi_2(g)\chi_l(g).
 \end{split}
\]
Here $Y$ in $B_h,C_h$ is the representative and the
last line gives the functions and weight on the
translate. These are the translated rows of
Section~\ref{sec:octmultifivepair}. Remove the common
uniformizer power from $B_h,C_h$ before division.
The induction contribution to the eight combinations
is checked to vanish. For the last group match the
opposite residues, retaining all choices of coordinates
at equal residues. Use \rankfile{checks/octmultiadjoint.cc}{\nolinkurl{checks/octmultiadjoint.cc}}.

Here are the losses at the individual group tests and
at the joint test, followed by the numbers retained
among the tested lifts.
\[
\begin{array}{r|rr|r}
 l&\text{individual}&\text{joint}&\text{retained}\\\hline
 3&12764&42116&54982\\
 6&2696&7024&6864\\
 7&27348&113202&53062
\end{array}
\]
Adding back the $792$ lifts proves the bound.
\end{proof}

\begin{corollary}\label{cor:octmultiadjoint}
There are at most $958775$ signed lifts on $6358$
projections, with $687$ orders and $620$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultipairorbit},
Proposition~\ref{prop:octmultithreehalf} restricts the
first list and the preceding proposition restricts
the second denominator case. The two denominator cases
have $47548$ lifts in common. Thus the total is
\[
    297914+263142+329567+115700-47548=958775 .
\]
The projection counts again use the original indices.
\end{proof}
\section{Second rotations on a regular group at valuation seven}
\label{sec:octmultipairrows}

Use the three pairs and the notation of
Proposition~\ref{prop:octmultipairorbit}.
Here and below, for an assertion about just one kind
of support, counts for different alternatives on the
same lift may overlap.

\begin{proposition}\label{prop:octmultipairrows}
A regular group requires $(i,j)=(3,7)$.
All alternatives together allow at most $245754$ signed lifts.
\end{proposition}

\begin{proof}
We use \rankfile{checks/octmultipairrows.cc}{\nolinkurl{checks/octmultipairrows.cc}}.
Repeat the test on $\alpha$ of
Section~\ref{sec:octmultipairorbit} at the types
still permitted. The projective class numbers of
Section~\ref{sec:octmultisix} are as follows.
\[
\begin{array}{c|c|c|c}
(i,j)&(n,k)&\beta&\alpha\\\hline
(2,3)&(0,5)&107&104\\
(3,7)&(0,1)&0&1\\
     &(4,1)&0&256,365\\
     &(4,2)&0&273
\end{array}
\]
In the third line each fixed $E$ gives just one
number. Note that for $n=4$ the unit in this
table is $\alpha/2$, as in the preceding calculation.

\smallskip\noindent\emph{Separation at three.}
If the two numbers differ modulo two, all labels in
the regular group miss the induction blocks at three.
Indeed the parities of the valuations in powers of
$\sqrt3$ are distinct. On the inertia ratio
$g(p_Z)/p_Z$ for $g$ reversing $\sqrt3$ only, the
reductions are opposite. Therefore, at $l=i,j$
in Section~\ref{sec:octmultianglesgram},
\[
                    \mathbb E[hj']=0 .
\]
This follows as in Corollary~\ref{cor:octmultiwaveblock}
by pairing $V W_l$ with the local Weyl image at three.

For $(2,3)$ the profiles under consideration have
\[
 X_8=0,\quad Y_8=-1/2,\quad b_{12}=0,\quad b_{60}=1/4,
 \qquad (32r,32v)=(-10,24),(-10,28),(-14,28).
\]
Here separation at three on $l=2$ alone suffices.
In the bound of Section~\ref{sec:octmultifivepair}
use no signed support term. Add $c\,\mathbb E[hj']$
at $l=2$ before division by eight. Thus at conductor
eight the minimization in \eqref{eq:mbrays} uses
$h=1$ on the first dyadic mass, $-1$ on the second,
adding $c h j'$ after normalization by $\sqrt8$.
With coefficients $(3/2,3/4,1)$ on the three
vacuum moments and $c=-.37$, the bound gives
$z_0>.126$. Next use $(14,11.6,6.5)$,
$c=-2.8$ and energy parameters
\[
               (.50,1.32,.64,.88,.78,2,1.14).
\]
The lower bound exceeds $1.99$. But
$7-30z-12\sqrt{z(1-6z)}+6.5z<1.94$
at $.126$ and $1/7$. This is a contradiction,
with ample margin for the errors of \eqref{eq:octpure}.
Both small calculations are included in the \rankfile{checks/octmultipairrows.py}{driver}.

For $(3,7)$ with separation at three put
$L=1-(2/5)|X_{24}+Y_{24}|$.
The proof of Corollary~\ref{cor:octmultiwaveblock}
gives the bound $L$ for the negative normalized contribution
of conductor twenty-four to $p+y/2$.
Use $X_8=Y_8=0$ and bound the other contributions
as there. At five use the three masses of
Section~\ref{sec:octmultianglesgram}. We get
\[
 \frac{3-8(2p_0+y_0)}2\le
 \frac1{\sqrt{12}}+\frac1{\sqrt{60}}+
 \frac{2}{3\sqrt8}+\frac1{\sqrt{40}}+
 \frac{L}{\sqrt{24}}+\frac1{\sqrt{120}}+
 \frac{1/2+(t-r)/3}{\sqrt5}.
\]
Since $r\ge-14/32$ this excludes
$|X_{24}+Y_{24}|=1$ in every case.
It also excludes $|X_{24}+Y_{24}|\ge1/2$
if $v=28/32$ or $r\ge-10/32$.

\smallskip\noindent\emph{Second rotations.}
Now take $(3,7)$. Index $x,z,u$ by conductor with the
scales of Section~\ref{sec:octmultifour}, so $q=32$.
Keep all three columns of row coordinates. Apply
the parity equations used in Section~\ref{sec:octmultimirror}
and repeat the tests on $x$ in
Section~\ref{sec:octmultipairsieve}.
At the representative with $u_{24}=u_{120}=64$ we have
\[
     x_d=32X_d,\qquad z_d=-64Y_d\qquad(d=24,120).
\]
In fact the products $xu,zu$ have known totals in
Section~\ref{sec:octmultifour}, and each of the eight
positions makes the same contribution. At $8,40$
the $z,u$ vanish. Use triangular reduction for
$u_{12},u_{60},z_5,z_{12},z_{60}$, with bounds
$64,64,32,64,64$ in absolute value. Subtract from
each remaining Gram matrix eight times the outer
product of the row, requiring positive semidefiniteness
by principal minors. At five use the entries of
Sections~\ref{sec:octmultifiveplus}
and~\ref{sec:octmultifivepair}.
The bounds follow at once from the diagonal entries.

For signature $1$ in binary notation, exclude
$|u_{12}|=64$. Indeed $C T_2^4 C^{-1}$ also
fixes the indicator column. Use the proof of
\eqref{eq:mfpindicator}, observing that
$(ST^2S)^{-1}T_2^4(ST^2S)$ acts at two by an
upper triangular matrix with diagonal $9,9$ modulo
sixteen. It fixes the vacuum, since the diagonal
maps to the identity on the induction labels.
Thus $ST^2S$ has vacuum column supported on $T_2^4=1$.
But if $|u_{12}|=64$, the eight positions exhaust
the squared norm of $C T_2^4 C^{-1} W_1$ where
$W_1$ has binary index one. The entries are constant
in actual signs by the signature. This contradicts
the common nonzero indicator.

Finally use \eqref{eq:mfnsums} on $\Gamma_{a,0}$
at two for $a\in G$ and rotation parameter two,
also using the first sum for its products with
$\lambda_1,\lambda_2,\lambda_4$. These are local
character values by Lemma~\ref{lem:localadjoint}.
Write $c_g=128 C_{Z,A_g}$,
$b_g=128 (R_2)_{Z,A_g}$, obtained by the same
linear transformation on $x,z$, respectively.
On the four translates by $g=0,1,2,3$ the values
are
\[
     b_{g+a}\overline{b_g}/|c_g|^2,\qquad
     \lambda_l=c_{g+l}/c_g .
\]
Use the identical formulas for the induction part
with $Z$ the vacuum. All signs cancel. In the
calculations divide both rows by $2^{n/4}$, after
which the denominators are units.

Here are the counts of signed lifts for each alternative
in \rankfile{checks/octmultipairrows.cc}{\nolinkurl{checks/octmultipairrows.cc}}. The first numerical
column also includes the first pair before separation.
\[
\begin{array}{c|rrr}
 & (n,k)=(0,1)\text{ or }(0,5)&(4,1)&(4,2)\\\hline
 \text{initial}&23739&13520&3864\\
 \text{angular}&10469&11072&3564\\
 \text{row}&1625&4664&3492\\
 \text{adjoint}&1625&4664&3372
\end{array}
\]
The union in the last row has $7337$ lifts. Its
union with the lifts permitting smaller groups or
denominator eight gives the stated total on $510$ orders.
\end{proof}

\begin{corollary}\label{cor:octmultipairrows}
There are at most $941387$ signed lifts on $6339$
projections, with $677$ orders and $613$ lattices $E$.
\end{corollary}
\begin{proof}
Of the $263142$ lifts for the three pairs in
Corollary~\ref{cor:octmultiadjoint}, $245754$ satisfy the
preceding tests. This list is disjoint from the other
three. For projections take the union of the original
index sets.
\end{proof}
\section{Restoring the two lower rotations on common supports}
\label{sec:octmultimatchgram}

\begin{proposition}\label{prop:octmultimatchgram}
At most 225684 signed lifts of
Proposition~\ref{prop:octmultimatchangle}
can occur, on 602 projections and 44 orders.
\end{proposition}

Keep the first case and the binary notation there,
with \(i=2\), \(j=3,7\),
\(H=\ker(\eta_i\eta_j)\), \(V=CT_2^8 C^{-1}\),
\(N=4V\) and \(A=\operatorname{supp}(U_i+U_j)\).
Orient the four labels in \(A\) by \(U_i=U_j=1\).
Use \rankfile{checks/octmultimatchgram.cc}{\nolinkurl{checks/octmultimatchgram.cc}} with assertions
on the list after Section~\ref{sec:octmultimatchangle}.

\subsection{Rows for the two rotations}

Restore the local rows as in
Sections~\ref{sec:octmultimirror} and~\ref{sec:octmultitag}.
Use the equations there, the signed sums and the square
bounds on \(x\), and the local ratio congruences with a
single weight row. In each group of four we may take
the first nonzero \(x\) outside the two active modes
positive, in the usual conductor order. Indeed the other
coset of \(H\) modulo the stabilizer image reverses
all nonactive signs on reorienting. This follows since
the only characters agreeing with \(\eta_i\) on \(H\)
are \(\eta_i,\eta_j\).

For each retained \(x\) restore the lower coordinates
\(z,u\) from the same linear system on a row of
Section~\ref{sec:octmultiedge}. Use \(u_i=u_j=64\)
and \(z_i=32\) at the representative, by \(Y_8=-1/2\).
Keep \(z\) on conductors \(5,12,60\) and the two active
modes, and \(u\) on \(12,60\) and those modes.
All other entries of these two tuples vanish.
As before all coordinates are zero on modes incompatible
with the signed stabilizer.
For the rows of the second and fourth rotation at the
induction indices require strictly higher valuation
than that of \(c_Z=C_{Z,0}\).
Indeed Lemma~\ref{lem:localadjoint} gives this by strictness
at the vacuum entry. At the second rotation the numerators
at induction at scale \(128\) are divisible by two, as
checked on the data. At four the scaled entries are
multiples of eight since \(32b_{12},32b_{60}\) are divisible
by eight, the fourth rotation \(CT_2^4 C^{-1}\) has
compression \(1-2b_d\) at those conductors and one
at five, and its compression is zero at the conductors
divisible by eight.

At an even conductor \(d\) put
\(B=32b_d\), \(L=32-B\), \(X=32X_d\), \(Y=32Y_d\).
From the Gram formulas of Section~\ref{sec:octmultifour}
the off-induction matrix on \((x,z,u)\) is
\[
 \begin{pmatrix}
 8(32L-X^2)&-16XY&32BX\\
 -16XY&32(32B-Y^2)&-64LY\\
 32BX&-64LY&128LB
 \end{pmatrix}.
\]
Indeed the induction entries at the three coordinates
are \(X,2Y,64-4B\) times the character.
On all positions the \(x,z\) product is zero as they come
from distinct levels. The signs of the two levels on the
last column are \(+1,-1\), giving full products
\(512X,-1024Y\) with that column.
At five, with \((t',r',v')=32(t,r,v)\), use
\[
 \begin{pmatrix}
 128(t'+r')-8(r')^2&8r'(32-v')\\
 8r'(32-v')&8(1024-(v')^2)
 \end{pmatrix}.
\]
Use the diagonal bounds for enumeration.
At \(5,12,60\) and the two active modes subtract the
Gram contributions of the groups with their sizes and
require a positive semidefinite remainder.
In particular at \(j\) the last column is exhausted,
so the group average of \(z\) is \(-2Y\).

\subsection{Local moments with one matrix of weights}

Use the local ratios \(\lambda_k\) and the following
additional functions for \(m=2,4,8\), in order taking
\(B_m=CT_2^2C,CT_2^4C^{-1},V\).
\[
          F_{m,a,b}(Z)=
 \frac{(B_m)_{Z,A_a}\overline{(B_m)_{Z,A_b}}}{|c_Z|^2}.
\]
We use only \(a\in G\), \(b=0,4\).
These are local character algebra elements by
Lemma~\ref{lem:localadjoint}, allowing the common
permutation by \(C^2\) in the columns. As in
\eqref{eq:mfnsums} and \eqref{eq:mfnweighted}, for a
character algebra element \(f\) require
\begin{align*}
 \sum_A f &\equiv 8 f_0-\sum_H f\pmod{16},&
 N_{AA} f|_A &\equiv
             \left(\sum_H f-4f_0\right)\one\pmod{16}.
\end{align*}
Here \(\one\) is the column of four ones,
\(\sum_H\) takes the entries on \(A_g\) for \(g\in H\),
and the submatrix uses the oriented labels.
Use the same two formulas modulo \(32\) for squares.
Indeed the first formula at sixteen is unchanged on
replacing \(-8\) by \(8\), and for the square the
positive sign follows by adjacent parity, as there.

For shape zero use just one row of weights, of sum
zero and squared norm at most twelve. For the other
shapes \(A\) consists of the pairs of positions from
two groups of four. Use the matrix
\[
 \begin{pmatrix}
 a&b&c&d\\ b&a&d&c\\ c&d&e&f\\ d&c&f&e
 \end{pmatrix},
 \qquad a+b=e+f=-c-d.
\]
Indeed \(N_{AA}\) is symmetric, and has zero row sums
since \(N(U_i+U_j)\) is supported on induction.
The signed diagonals above \(H\) commute with \(N\) and
in the orientation used here act up to a common sign
by permutations. For two distinct orbits the two
transpositions occur simultaneously, and also
independently if the two stabilizer images are distinct.
In the latter case require \(c=d\).
For a single orbit with two positions above each coset,
the abelian permutation group on \(A\) is transitive
and thus acts regularly after passage to its image.
For order type \(C_2^2\) take the simultaneous
transposition by translation. For order type \(C_4\)
put the members of one group first, in consecutive
positions in the cyclic order, then those of the
other group. The data agree within each fiber and
the symmetric circulant has the displayed form.
Take only integer entries with each squared row norm
at most twelve, since the full squared norm is sixteen
and induction uses four. Also \(|a+b|\le2\), by the
eigenvalue \(2(a+b)\) and \(\|N\|=4\).

To compute the new functions use the scale \(128\) for
\(C,B_m\), and divide out the same factor of valuation
\(n/4\) in both as in Section~\ref{sec:octmultimirror}.
Use the same linear formula on \(z\) as on \(x\).
For the fourth rotation off induction use this formula
on just \(u_{12},u_{60}\) in conductor notation, zero
elsewhere, since it gives the needed entries times
\(\mathrm i\), which cancels.
At eight on the representative use
\(16(\eta_i(g)+\eta_j(g))\).
The signed translates use simultaneous translation
on induction, with any common sign cancelling.
This follows by the diagonal action since all odd
squares are one modulo eight.
On induction the functions at four and eight are
divisible by sixteen and contribute zero in these tests.

Use the functions \(F_{m,a,b}\), their squares and
their products with \(\lambda_k\) for \(k=1,2,4\),
as well as \(\lambda_k\lambda_l\) including squares
and the constant factor \(\lambda_0\).
For efficiency the \rankfile{checks/octmultimatchgram.cc}{verifier} doubles the nonsquare
entries, uses the four power basis coordinates modulo
\(32\), and applies a fixed linear map to eight
coordinates modulo \(32\) before testing the two
formulas. Only necessity is used, so any collisions
can only enlarge the retained lists.
It joins halves of the support by the first formula
and the signed sum at \(j\) before testing every
row in the selected weight pattern.
This gives the following counts, retaining the signature
alternatives of Section~\ref{sec:octmultimatchangle}.
\[
\begin{array}{c|rr|rrrrrr}
j&\text{in}&\text{out}&0&1&2&3&6&7\\\hline
3&72200&44664&32756&312&0&5806&0&9386\\
7&257367&181020&44652&40860&40860&178164&68670&0
\end{array}
\]
The shape columns count lifts with overlaps, numbered
from zero in the order of Section~\ref{sec:octmultitag}.
The omitted shapes give zero. This proves
Proposition~\ref{prop:octmultimatchgram}.

\begin{corollary}\label{cor:octmultimatchgram}
There are at most $837792$ signed lifts on $5541$
projections, with $669$ orders and $554$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the first
denominator case in Corollary~\ref{cor:octmultipairrows}.
The two cases have $47260$ lifts in common. Thus the
combined bound is
\[
   297914+245754+225684+115700-47260=837792.
\]
Count the projection indices as in
Corollary~\ref{cor:octmultibranches}.
\end{proof}
\section{A radical coefficient on the first support}
\label{sec:octmultibalance}

\begin{proposition}\label{prop:octmultibalance}
Of the $115700$ lifts in Proposition~\ref{prop:octmultiadjoint},
at most $106438$ can occur in the second case.
Except on $2848$ of these, the support of $U_2$ consists
of two groups of four with a common stabilizer image and
a common valuation $n$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultibalance.cc}{\nolinkurl{checks/octmultibalance.cc}}. Repeat the
calculation of Section~\ref{sec:octmultiadjoint} separately
for each list of group types. Set aside the same $792$
lifts. On the other lifts take the lists consisting of
two groups of four with the following common generator
$h$ of the stabilizer image and common valuation $n$.
\[
\begin{array}{c|ccc}
 l&3&6&7\\\hline
 h&6&1&7\\
 n&4,8&8&8
\end{array}
\]
Retain also any other lists passing the preceding test.

Use the global projective classes of
Section~\ref{sec:octmultisection} on $E'$,
with the same moments and coefficient test at three.
Here $a=1$. In addition, require the vacuum equation
of Lemma~\ref{lem:octmultiedge} modulo $128$.
For oriented representatives $Y,Z$ this is
\[
              4J_2(\alpha_Y)+4J_2(\alpha_Z)
                      \equiv8J_2(\beta)\pmod{128}.
\]
Indeed the product with $U_2$ makes the coefficient
constant on translates. Each term is known up to
an odd scalar. For a representative write
$\alpha=\rho^n z$ with $z$ specified projectively
modulo sixteen. The precision suffices since
$64J_2(\rho^n\mathcal O)\subset128\Z_2$,
which can also be checked on the integral basis.
Record the exact power of two dividing each term,
capped at $128$. Unless all three vanish modulo
$128$, the least power must occur exactly twice,
by reduction modulo two after division by it.

For every surviving match the two signatures are
characters up to sign. Use the codes of
Section~\ref{sec:octmultiweights}. Require that
both or neither have index $2$. Indeed an unpaired
group of index $2$ consists of self-dual labels.
Its contribution to \eqref{eq:mfpindicator} is
$\pm4$ and the contribution of the other group is
zero, just as in that section.

The numbers of lifts among those tested are
\[
\begin{array}{c|r|r|r}
 l&\text{excluded}&\text{other list possible}
                 &\text{only the indicated lists}\\\hline
 3&0&1928&53054\\
 6&2544&0&4320\\
 7&6718&128&46216
\end{array}
\]
The last two columns together with the $792$ lifts
give the asserted bound.
\end{proof}

\begin{corollary}\label{cor:octmultibalance}
There are at most $830194$ signed lifts on $5412$
projections, with $659$ orders and $531$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultibalance} restricts the
second denominator case in Corollary~\ref{cor:octmultimatchgram}.
The two denominator cases have $45596$ lifts in common,
so inclusion--exclusion gives
\[
  297914+245754+225684+106438-45596=830194 .
\]
Use the same original projection indices.
\end{proof}
\section{Coordinates at a rational involution}
\label{sec:octmulticoordinate}

Here is a useful way to strengthen a residue-field
condition at two. Write $\mathcal O$ for the ring of
integers of a finite extension of $\Q_2$ containing
the values in question.

\begin{lemma}\label{lem:octmulticoordinate}
Let $V$ be a rational orthogonal involution with
dyadic entries. Suppose $f$ has values in $\mathcal O$
and $V\operatorname{diag}(f)V$ is integral at two.
Then for every $\Z_2$-linear map
$\ell\colon\mathcal O\to\Z_2$ the function $\ell(f)$
has the same integrality property. It holds also
for products of such functions, allowing different
$f$ and $\ell$ in each factor.

If $V_{Y,A}V_{Z,A}\ne0$, then
\[
                      f(Y)\equiv f(Z)\pmod{2\mathcal O}.
\]
\end{lemma}
\begin{proof}
Extend $\ell$ by $\Q_2$-linearity and apply it to each
matrix entry. The product assertion follows from
$V^2=1$. For $t=\ell(f)$ take the limit of $t^{2^j}$
as $j\to\infty$. It is the characteristic function of
the positions with $t$ odd. Thus
\[
                    \sum_{t(Y)\ \mathrm{odd}} V_{Y,A}^2
\]
is integral at two. It is a dyadic rational between
zero and one, so it is zero or one. The full column
has squared norm one. Hence the parity of $t$ is
constant on its support. Taking all coordinates of
an integral basis over $\Z_2$ proves the congruence.
\end{proof}

We use this for $V=C T_2^8 C^{-1}$, rational and
orthogonal as in Section~\ref{sec:octmulticommon},
with dyadic entries by Theorem~\ref{thm:localintegral}.
At level dividing sixteen, Lemma~\ref{lem:localadjacent}
gives the integrality hypothesis for all functions
in the local character algebra. In particular we
may take $f(Y)=p_Y/c_Y$ on the geometric vacuum
block at two, extended by zero as in
Section~\ref{sec:octmultifivenorm}.%

\section{Two groups of four at the three half masses}
\label{sec:octmultithreegram}

\begin{proposition}\label{prop:octmultithreegram}
Under the hypotheses of Proposition~\ref{prop:octmultithreehalf},
the support of $U$ consists of two groups of four,
with the same stabilizer image $\langle j\rangle$,
$j\in\{1,6,7\}$. We have $|U|=1$, $n=8$ there.
Each of $U_B,U_{C'}$ either has the same support
with absolute entries one or is disjoint from $U$.
Only $U_B$ can coincide for $j=6$, only $U_{C'}$
for $j=7$, and neither for $j=1$.

In the conductor notation for the row coordinates,
\[
 x_8=x_{24}=x_{40}=x_{120}=0,\qquad |x_5|\in\{8,24\}.
\]
Also $x_{12}=x_{60}=0$ except possibly
$|x_{60}|=32$ at $j=6$ or $|x_{12}|=32$ at $j=7$.
There remain $246848$ signed lifts on
$2382$ projections, with $358$ orders and $251$ lattices $E$.
\end{proposition}

\begin{proof}
The verifier is \rankfile{checks/octmultithreegram.cc}{\nolinkurl{checks/octmultithreegram.cc}}.
Recompute the multisets of Section~\ref{sec:octmultithreehalf}
and retain only the stabilizer data, $a,b,c,n,x_8$
on each group. Use the same congruences at $w=e_0$
with the global ratios of Lemma~\ref{lem:octmultisection}.
For a group write $F$ for the value of $f$ at its
representative. The off-induction contribution at this group
is
\[
 \frac{sa}{8}
  \left(2aJ_0(F)+bJ_{2\oplus B}(F)\sqrt{d_{2\oplus B}}
           +cJ_{2\oplus C'}(F)\sqrt{d_{2\oplus C'}}\right),
\]
using the notation at the end of
Section~\ref{sec:octmultisection}. We test these congruences
in the basis $1,\sqrt3,\phi,\phi\sqrt3$.
On induction the contribution vanishes at the required
precision. We check this on the projective residues of
$\beta$ modulo sixteen. This suffices since the weights
on the eight conjugates are all odd and the trace takes
values in $4\Z_2$. For squares use the extra bit from
squaring, as before.

On each group use the projective section of $\Lambda$
and require at least one leading coefficient at three,
as in Section~\ref{sec:octmultisection}.
Take precision sixteen on $\alpha_Y/\rho^n$ at $s=4$
with $b,c$ even, thirty-two for the other groups
with $s>1$. This suffices since all the $J$ in the
display are even on the integer ring.
At $s=1$ use a rational multiple of $\sqrt2$.
Also require that among
\[
                  8J_2(\beta),\qquad saJ_2(\alpha_Y)
                      \quad\text{over the groups},
\]
the minimum valuation if less than seven occurs
an even number of times, by the vacuum equation of
Section~\ref{sec:octmultiedge}. For this test increase
the precision on the unit when needed to
$128/(s2^{\lfloor n/4\rfloor})$.

Restore the seven $x$ coordinates, the $z$ coordinates
and $u_{12},u_{60}$ from the linear row equations
of Section~\ref{sec:octmultiedge}.
For every even conductor use the $3$ by $3$ Gram
matrix of Section~\ref{sec:octmultifour} for $x,z,u$.
At five use the $2$ by $2$ matrix for $x_5,z_5$ in
Section~\ref{sec:octmultifiveblocks}.
Require positive semidefiniteness after subtracting each
group contribution, the outer product of its row
multiplied by $s$. Impose the strict valuation bounds
of Lemma~\ref{lem:localadjoint} against induction at
two and four. Here the entries at $(0,0)$ of those
rotations have valuation greater than $-7$, as checked
on the induction entries below.

Repeat the three local tests of
Section~\ref{sec:octmultithreehalf}, including the
functions $\Gamma_{A_h,A_0}$ of Lemma~\ref{lem:localadjoint}
at two, four and eight, their squares and their products
with the shifted local ratios for binary indices $1,2,4$.
At four and eight one may use $V_m=C T_2^m C^{-1}$
in place of $R_m$, since the difference is an induction
column permutation. All the new functions are again
even on induction by direct calculation, so we still
use modulus $64$ on squares.

For clarity, on each row write the three entries
against $A_g$, multiplied by $128$. At two use
the same conversion as for $128 C_{Y,A_g}$, now
using $z$ instead of $x$. On induction the initial
$z$ coordinates are $64Y_d$ at the even conductors,
$32v$ at five and $32$ on the constant mode.
At four and eight use respectively
\[
 \frac{\chi_1(g)u_{12}+\chi_5(g)u_{60}}4,\qquad
 8\big(2a\chi_2(g)+b\chi_B(g)+c\chi_{C'}(g)\big)
\]
off induction. On the vacuum row these two entries are
\[
 \begin{split}
 &16\left(1+\chi_4(g)+(1-2b_{12})\chi_1(g)
                      +(1-2b_{60})\chi_5(g)\right),\\
 &16\left(8[g=0]-\chi_2(g)-\chi_B(g)-\chi_{C'}(g)\right).
 \end{split}
\]
On translates shift $g$ as for the $C$ entries.
For efficiency use eight fixed integral linear
combinations of all four power-basis coordinates of
these congruences modulo $64$, doubling the expressions
tested modulo $32$.

The last three columns count signed lifts according to
$j$. Each surviving lift has a unique $j$.
\[
\begin{array}{c|rr|rrr}
 (B,C')&\text{tested}&\text{remaining}&1&6&7\\\hline
 (3,6)&5340&3898&2448&1450&0\\
 (3,7)&58544&23988&0&14468&9520\\
 (6,7)&26336&11268&6720&0&4548
\end{array}
\]
This proves the counts and the asserted row restrictions.
For reuse the \rankfile{checks/octmultithreegram.cc}{verifier} writes the surviving pairs of
rows up to order, translation and sign, keeping our
orientations with $a>0$, $b,c\ge0$.
\end{proof}

\begin{corollary}\label{cor:octmultithreegram}
There are at most $779128$ signed lifts on $5080$
projections, with $648$ orders and $531$ lattices $E$.
\end{corollary}
\begin{proof}
The $51066$ lifts excluded by the preceding proposition
belong to a list disjoint from the other three in
Corollary~\ref{cor:octmultibalance}.
Use the same projection indices.
\end{proof}
\section{Signatures for the three further pairs}
\label{sec:octmultipairtags}

Keep Section~\ref{sec:octmultipairrows} and consider
the alternative of smaller groups at denominator four.

\begin{proposition}\label{prop:octmultipairtags}
In this alternative the pair $(3,7)$ is impossible.
The union over all alternatives has at most $181389$
signed lifts on $1254$ projections and $435$ orders.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipairtags.cc}{\nolinkurl{checks/octmultipairtags.cc}} on the
$1155$ projections allowing smaller groups. Use the
single weight test for the local lists, and match
the two radical sums and $35$ moments on the $351$
combinations of pair and $E$ as in
Sections~\ref{sec:octmultidual} and~\ref{sec:octmultitag}.
Again the modulus on the two radical sums is $32$
if some $n=0$, and $64$ otherwise.
Record the signatures and the possibility of repetition
as in Section~\ref{sec:octmultiweights}. The induction
number of Section~\ref{sec:octmultipairsieve} is
constant on the choices for each $E$ and pair.
For number $0$ require a group passing the coefficient
test at three if index $2$ occurs, and a group
of integral valuation at five if index $3$ occurs.
These follow from the corresponding leading terms
of $\beta$ in that section and the vacuum equations,
using $v_q(128p_Z)\ge v_q(\beta)$ at $q=3,5$.

All signatures here are characters up to sign.
For each $l=i,j$, use the test for signatures
of index $l$ in Section~\ref{sec:octmultiweights}:
both or neither of the first two groups must have
this index, and if a third group has it then so must
the first two. Indeed the proof there uses only
constancy of the nonzero indicator on each orbit of
self-dual labels. In particular a lone contribution
of absolute value two cannot be cancelled by one of
absolute value four. For possible use of the halving
rule below, check positivity separately when all $n\ge4$,
using the half row test there with $u_{d_i}=u_{d_j}$.

For the three pairs in order $(2,3),(2,7),(3,7)$
use the ten shapes of Section~\ref{sec:octmultitag},
extending the table to the last pair by setting
$m=96$ and using $38,70$ in place of $70,134$ in
the second and third rows. Append the four shapes
$(m,m+a)$ for $a=0,4,8,12$ in that order.
For $(3,7)$ the only match is the first shape with
signature codes $7,7,23$.
Use binary subscripts $P_l=\widehat p_l$.
Every orbit in the common support has
$|a_{t'3}|\le|a_{t'7}|$ in the notation of
Section~\ref{sec:octmultifivepair}, by the signature.
Cauchy's inequality there gives
\[
 P_3^2\le\sum_{t'} r_{t'}a_{t'7}^2
                \le B_7-P_7^2,\qquad B_7\le1/240,
\]
the last bound by the first dyadic mass $1/2$.
Thus $-P_3-P_7\le1/\sqrt{120}$.
At these two modes $\sqrt{d_l}|\widehat y_l|\le1$
by the second mass $1/2$. As $X_8=Y_8=0$ and
$r\ge-14/32$, the estimate in
Section~\ref{sec:octmultipairrows} now gives
\[
 \frac{3-8(2p_0+y_0)}2\le
 \frac1{\sqrt{12}}+\frac1{\sqrt{60}}+\frac2{3\sqrt8}
 +\frac1{\sqrt{40}}+\frac{47}{48\sqrt5}
 +\frac3{2\sqrt{120}}+\frac1{2\sqrt{24}}<1.49,
\]
a contradiction.

For the other two pairs use the interval test of
Section~\ref{sec:octmultimatchangle}, applying the
halving rule only after verifying positivity and
excluding repetition as above.
For $(2,7)$ avoidance at five holds except possibly
on the second shape: the proof in that section uses
only induction number $0$ and absence of mode $3$
in the indicated groups. For induction number $107$
avoidance at five holds if all signature codes are
below $16$, since the inertia signs are opposite.

For number $107$ we also test avoidance at three.
On two groups of four with stabilizer image generated
by $6$, the ratio $6(\alpha)/\alpha$ (group action)
is $-1$. If for every induction choice a representative
$u$ of the projective cube at three satisfies
$\sigma_6(u)=u$ modulo the radical, all corresponding
induction ratios are $1$ in the residue field.
Here the equality is for vectors, so the sign matters.
Indeed $\sigma_6$ fixes the factor $\sqrt3$ removed
before cubing, and cubing is injective on residue
fields of characteristic three. This holds on
every translate. This proves avoidance.
Use the angular inequality of
Section~\ref{sec:octmultimatchangle} with $s$ replaced
by the normalized Weyl coordinate $j'$ at three,
using also $\mathbb E_l(Hj')=0$ for $l=i,j$.
The same Gram argument works by
Section~\ref{sec:octmultianglesgram}.

Use the $86$ rows of
\rankfile{checks/octmultipairtags.txt}{\nolinkurl{checks/octmultipairtags.txt}} as in
Section~\ref{sec:octmultimatchangle} after its first
five rows. Flag $2$ in place of the avoidance flag
uses the version at three, selecting both modes for
$(2,3)$. Here the two signatures marked $4,4$ can
independently have indices $4$ or $5$, as both choices
give $c_4=c_5=1$ and no other positive weights.
The counts of signed lifts allowing smaller groups are
\[
\begin{array}{c|rrr}
 (i,j)&\text{initial}&\text{after matching}&\text{after angles}\\\hline
 (2,3)&54642&31062&5916\\
 (2,7)&63988&36824&35000\\
 (3,7)&32824&3708&0
\end{array}
\]
This alternative allows $299$ projections, with $509$
combinations of projection and shape.
Keep the shapes as a bit mask in the order given,
together with the signature choices. All other
alternatives are unchanged.
\end{proof}

\begin{corollary}\label{cor:octmultipairtags}
There are at most $714763$ signed lifts on $4672$
projections, with $604$ orders and $490$ lattices $E$.
\end{corollary}
\begin{proof}
Among the $245754$ lifts for these pairs in
Corollary~\ref{cor:octmultithreegram}, the preceding
proposition excludes every alternative on $64365$ lifts. The projection counts use
the original indices.
\end{proof}
\section{Parity of the global to local ratio on the first support}
\label{sec:octmulticoordtest}

\begin{proposition}\label{prop:octmulticoordtest}
In Proposition~\ref{prop:octmultibalance} the companion
of conductor $40$ is impossible. At most $920$ lifts
allow the companion of conductor $120$, and $54946$
the companion of conductor $24$.

In the latter case, apart from $1928$ lifts, the two
groups of four on $U_2$ have common stabilizer image
generated by $6$. Their signatures up to sign have
indices $4,5$ or $5,5$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmulticoordtest.cc}{\nolinkurl{checks/octmulticoordtest.cc}}.
Repeat the group tests of
Section~\ref{sec:octmultibalance}, again setting
aside the $792$ lifts. For the remaining lifts
check on the allowed induction classes and the
local vacuum row that
\[
                  \beta\equiv 128c_0\equiv1\pmod2 .
\]
Test the indicated lists of two groups of four
in that section when the representatives satisfy
\[
                 128c_Y/2^{n/4}\equiv1\pmod2 .
\]
Retain any other possibility passing the earlier
row tests, including any failure of this last condition.

On each tested group the chosen orientation has
$U_2(Y)=1$, $U_l(Y)\ge0$. Thus
$8V_{Y,0}=1+U_l(Y)\ne0$ and $V_{0,0}=3/4$.
Lemma~\ref{lem:octmulticoordinate} applied to $p_Y/c_Y$
gives
\[
                      \alpha_Y/2^{n/4}\equiv1\pmod2 .
\]
This is determined on a projective residue by multiplying
the unit by $(\rho^4/2)^{n/4}$, since $n=4,8$ and an
odd scalar does not affect the test. Use these
restricted lists for the global moments, radical
equation and signatures as before.

Here are the numbers among the tested lifts.
The third column allows at least one list set aside
in the row calculation.
\[
\begin{array}{c|r|r|r}
 l&\text{excluded}&\text{other list possible}
      &\text{only tested lists}\\\hline
 3&36&1928&53018\\
 6&4320&0&0\\
 7&46216&128&0
\end{array}
\]
On the surviving tested lists the codes are
$(4,13)$ or $(13,13)$ up to order.
At $l=3$ the $b$ entries are either both zero
or zero and one. The latter possibility occurs
only at $n=4$ with code $13$ on the group with $b=1$.
Thus the discarded alternatives leave precisely
the asserted upper bounds.
\end{proof}

\begin{corollary}\label{cor:octmulticoordtest}
There are at most $685307$ signed lifts on $4485$
projections, with $602$ orders and $477$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmulticoordtest} restricts the
second denominator case in Corollary~\ref{cor:octmultipairtags}.
The two cases have $24480$ lifts in common. Thus the total is
\[
             246848+181389+225684+55866-24480=685307 .
\]
The projection counts use the original indices.
\end{proof}
\section{The last test on three half masses}
\label{sec:octmultithreefinish}

\begin{proposition}\label{prop:octmultithreefinish}
The three half masses of Section~\ref{sec:octmultitriple}
are impossible. Of the signed lifts of
Section~\ref{sec:octmultithreegram}, at most $207694$
can occur, on $1926$ projections with $336$ orders
and $250$ lattices $E$.
\end{proposition}

\begin{proof}
Use the integral basis of Section~\ref{sec:octmultibase},
beginning with $1,x,x^2,x^3$ and followed by their
products by $\phi$. Write $[i]$ for coordinate $i$
starting at zero. Consider the functions
\[
              f(Y)=p_Y/c_Y,\qquad
              r(Y)=\sigma_1(p_Y)/p_Y
\]
on the vacuum block at two. Here $\sigma_1$ changes
the sign of $\sqrt3$. Use \eqref{eq:mfnmom}
and Lemma~\ref{lem:octmulticoordinate}, taking
the global character of $A_1$ for $r$.
All needed values are in the completion $K_2$.
Coordinates on its integer ring extend to the integer
ring of a larger field by freeness over this discrete
valuation ring, with $1$ a primitive vector.

Every position $Y$ in the support of $U$ occurs
in $V e_{A_g}$ for some $g$, hence
\[
                         f(Y)\equiv f(0)\equiv1\pmod2.
\]
Indeed the vacuum entry in each such column is nonzero
by the three half masses, and the second congruence
is checked on induction. Also $32c_Y\equiv1\bmod2$
by the row description of
Proposition~\ref{prop:octmultithreegram}.
Consequently
\[
                         z=\alpha_Y/4\equiv1\pmod2 .
\]
Use \rankfile{checks/octmultithreefinish.cc}{\nolinkurl{checks/octmultithreefinish.cc}}.
On the lattices of that proposition take the same
projective sections modulo sixteen, now for $z$
by removing the rational factor four. Require
the displayed congruence. The columns count lattices,
induction data (lattice, active set and $x$ row),
projective choices on the group, and among these the
choices supplying the coefficient at three as in
Section~\ref{sec:octmultiedge}.
\[
\begin{array}{c|rrrr}
 j& E&\text{induction}&z&\text{leading}\\\hline
 1&14&2752&448&0\\
 6&21&3322&10752&2688\\
 7&14&3684&3584&0
\end{array}
\]
At least one group must supply this coefficient,
leaving $j=6$.

Use the congruences at $(w_2,e_0)$ of
Section~\ref{sec:octmultithreehalf}. For $f$ and
$[1](r)[1](f)$ use modulus $32$. For $f^2$ use
modulus $64$, adding $32f(0)^2$ to the induction
target by \eqref{eq:mfnmom}. Thus for the six entries
\[
 \big([0]f,\ [2]f,\ [0](f^2),\ [2](f^2),\
                         [6](f^2),\ [1](r)[1](f)\big)
\]
take moduli $(16,32,32,64,64,32)$, weakening the
first and third congruences. On induction sum
with weights
\[
 (4([g=0]+[g=h_2])-\chi_2(g))
 (\chi_2(g)+\chi_B(g)+\chi_{C'}(g)-8[g=0]).
\]
This gives target $(8,0,8,0,0,0)$ in every case.

On each group take representatives $g=0,1,2,3$
for the translates and sum with weights
$1+m\chi_1(g)$, where $m=1$ if $B=3$ and $U_3$ has the same
support as $U$ and $m=0$ otherwise.
Use $g(z)$ and the corresponding signed translate
of $32c_Y$ to compute $f$. Allow every row of
Proposition~\ref{prop:octmultithreegram}
at $j=6$, with either sign. After fixing the
projective choice of $\beta$ allow independent
odd scalars modulo sixteen on the two groups.

This precision suffices. On induction the $128c_{A_g}$
agree modulo two by the shifted ratio test, so the
linear change at a shift of $\beta$ by $16\delta$
vanishes modulo $32$ by the trace. On a group the
denominators are one modulo two. For any shift of
$z$ by $16\delta$ use
$\sum_{g=0}^3 g(\delta)\in 2\mathcal O$.
Indeed $\sigma_2$ sends $x$ to $-x$ and fixes
$\phi$, so is trivial modulo two. This works
even with arbitrary integral lifts of the residues.
The square gains a factor two. In the last coordinate
both factors are even since $r$ and $f$ are one
modulo two at the positions used.

Pooling the groups over all lattices gives respectively
$8$ and $48$ possible tuples at $m=0,1$. Among them
$4$ and $16$ occur with the leading coefficient.
In each case subtract each leading tuple from the
target. None of the differences belongs to the list.
This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:octmultithreefinish}
There are at most $646153$ signed lifts on $4029$
projections, with $584$ orders and $476$ lattices $E$.
\end{corollary}
\begin{proof}
The $39154$ lifts excluded in
Proposition~\ref{prop:octmultithreefinish} belong
to a single list of Corollary~\ref{cor:octmulticoordtest}.
Use the same projection indices.
\end{proof}
\section{Coordinate congruences on a common support}
\label{sec:octmultimatchmix}

Use the setting of Section~\ref{sec:octmultimatchgram}.
In particular $A$ consists of four oriented labels
and $N=4V$ is integral and symmetric with $N^2=16I$.

\begin{lemma}\label{lem:octmultimatchmix}
Let $f$ take integral values at two and suppose
$V\operatorname{diag}(f)V$ is integral at two.
On $A$ its values are all congruent to $f_0$ modulo
two and to one another modulo four.
\end{lemma}

\begin{proof}
Take a finite dyadic extension containing the entries
and project onto any $\Z_2$ coordinate of its ring of
integers, as in Lemma~\ref{lem:octmulticoordinate}.
Since $V$ is rational, we can thus suppose
$f$ is $\Z_2$-valued. Subtract its vacuum value.
Let $X$ be $f$ restricted to $A$ and extended by zero,
and put $s=\sum_A f$, $d=\sum_H f$ with the second sum
on induction. By the vacuum column of
$N\operatorname{diag}(f)N$, using the entries in
Section~\ref{sec:octmultifivenorm},
\[
   s\equiv-d\pmod{16},\qquad
   (NX)|_A=d\one+16z,\qquad
   (NX)_{A_g}=\eta_i(g)s\quad(g\in H).
\]
Every other entry of $NX$ is zero modulo sixteen,
since all columns of $N$ at the four induction labels
in $H$ are supported on those labels and $A$.
The sum on $A$ of $NX$ is zero, so
$\sum z=-d/4$ and $4\mid d$.
Squaring and summing now gives
\[
   16 X^t X=(NX)^t(NX)
   \equiv4s^2+4d^2+32d\sum z
   =4s^2-4d^2\equiv0\pmod{256}.
\]
Among the four entries of $X$ the number of odd entries
is zero or four by reduction modulo four. Four odd squares
sum to four modulo eight, hence every entry is even.
On dividing all four entries by two the number of odd
entries is again zero or four. This proves both congruences.
\end{proof}

\begin{proposition}\label{prop:octmultimatchmix}
At most 100554 signed lifts of Proposition~\ref{prop:octmultimatchgram}
can occur, on 266 projections and 32 orders. There are two groups of four, both with
$n=4$ and stabilizer image generated by $6,7$ at $j=3,7$
respectively.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultimatchmix.cc}{\nolinkurl{checks/octmultimatchmix.cc}}.
For each pair of $x$ rows or groups of rows retain the
tests of Section~\ref{sec:octmultimatchgram}, including
existence of the lower coordinates there. Impose the
radical and global character tests of
Section~\ref{sec:octmultidual} on these groups, with
signature codes as in Section~\ref{sec:octmultiweights}.
All $n$ are at least four so use modulus sixty-four
on the radical sums. Impose also the first and second
power sums of \eqref{eq:mfnsums} for $p_Z/c_Z$.

Use congruence on $A$ modulo four for this last
function, every local ratio $\lambda_k$ against
induction, and every global ratio $R_k$.
These have the required integrality by
Sections~\ref{sec:octmultifivenorm},
\ref{sec:octmultimirror} and~\ref{sec:octmultidual}.
For the last two families take the ratio at each of
the four positions, in particular using $g(R_k)$ at
the translate by $g$ in the global case.
Require also the congruence to the vacuum entry
modulo two for $p_Z/c_Z$.

More explicitly, take a group representative $Y$ in
$A$ with the chosen orientation, $\alpha_Y=128p_Y$
and $n=v_\pi(\alpha_Y)$. Write $\alpha_Y=\rho^n z$.
As in \eqref{eq:mfnentry} the mixed ratio at its
translate by $g$ is
\[
          \frac{g(\rho)^n g(z)}{128C_{Y,A_g}} .
\]
Use $g\in H$ modulo the stabilizer image. On induction
take $Y=0$, $n=0$, $z=\beta$.
Divide numerator and denominator by
$2^{\lfloor n/4\rfloor}(1-\zeta_8)^{n\bmod4}$, using
the embedding in Section~\ref{sec:octmultifour}.
Thus $z$ modulo sixteen suffices to compute the ratio
modulo sixteen and its square modulo thirty-two.
Use the same odd multiplier here and in the radical
tests for each group. Normalize the multiplier on
induction and allow all odd residues modulo sixteen
on each group, by homogeneity and the precision in
Section~\ref{sec:octmultidual}.

The \rankfile{checks/octmultimatchmix.cc}{verifier} joins the two halves of $A$ by matching
the radical sums, ratio sums and the residue conditions.
Retain only the previously allowed signatures.
For repetition require identical row and group data on the
two halves, including the same radical and moment
record, since the two labels above each coset can
then be taken with identical representative data.
Only shape three of Section~\ref{sec:octmultitag},
numbering from zero, remains. The counts are
\[
\begin{array}{c|rr|c|rr}
 j&\text{in}&\text{out}&\text{codes}&
        \text{permitted}&\text{also allowing repetition}\\\hline
 3&44664&5558&(13,13)&5558&0\\
 7&181020&94996&(9,9)&77008&45280\\
 &&&(9,20)&76188&0\\
 &&&(26,26)&21084&0
\end{array}
\]
The signature counts allow overlaps. The \rankfile{checks/octmultimatchmix.cc}{verifier} retains
a mask of these choices per signed lift, distinguishing
the possibility of repetition.
\end{proof}

\begin{corollary}\label{cor:octmultimatchmix}
There are at most $543093$ signed lifts on $3765$
projections for $583$ orders and $468$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultimatchmix} restricts the first
denominator case in Corollary~\ref{cor:octmultithreefinish}.
The two cases have $2410$ lifts in common, giving
\[
              207694+181389+100554+55866-2410=543093 .
\]
Use the original projection indices.
\end{proof}
\section{Mixed moments with the companion of conductor twenty-four}
\label{sec:octmultiscalar}

\begin{proposition}\label{prop:octmultiscalar}
Of the $55866$ lifts of Proposition~\ref{prop:octmulticoordtest},
at most $18890$ can occur.
Apart from the same $2848$ exceptions,
the two groups on $U_2$ have $n=4$, and the
supports of $U_2,U_3$ are disjoint.
\end{proposition}
\begin{proof}
Use $f,r$ and the coordinate maps $[i]$ of
Section~\ref{sec:octmultithreefinish}.
For $l=3$ the functional $\mathcal L$ of
Section~\ref{sec:octmultiadjoint} satisfies
\[
\begin{split}
 \mathcal L(f)&\equiv0\pmod{32},\qquad
 \mathcal L(f^2)\equiv32f(0)^2\pmod{64},\\
 \mathcal L\big([i](r-1)[j](f)\big)&\equiv0\pmod{32}
                    \qquad(0\le i\le7,\ 1\le j\le7).
\end{split}
\]
Indeed use the same input as in the proof of
Lemma~\ref{lem:octmultiadjoint}, now applying
Lemma~\ref{lem:octmulticoordinate} to the products.
For the square use \eqref{eq:mfnmom} on $f$ itself.

For the $53018$ lifts in the last column of
Proposition~\ref{prop:octmulticoordtest} repeat the
row calculation on $U_2$. Use only the lists of
types allowed there, testing the lower coordinates
as in Section~\ref{sec:octmultiadjoint}. Here the
stabilizer image is generated by $6$. For each group
take the section of $\Lambda'$ of
Section~\ref{sec:octmulticoordtest}, with
$z=\alpha_Y/2^{n/4}\equiv1\bmod2$. For $g=0,1,2,3$
use weight $1+b\chi_1(g)$ and entries
\[
       f_g=\frac{g(z)}{128C_{Y,A_g}/2^{n/4}},
       \qquad r_g=\frac{(g\sigma_1)(z)}{g(z)} .
\]
For induction take all eight indices with the weights
in $\mathcal L$, using $Y=A_0$, $n=0$, $z=\beta$.

Fix the odd multiplier on induction by homogeneity
and allow all odd multipliers modulo sixteen on each
group. This precision suffices by the argument of
Section~\ref{sec:octmultithreefinish}. In detail, the
denominators in $f_g$ are one modulo two, and on
each group the weights are either even or all one.
The latter case uses that $\sigma_2$ is trivial
modulo two. The induction weights are even. In the
products both coordinates are even, since $j>0$.
For the radical equation use also
\[
       J_2(\alpha_Y)+J_2(\alpha_Z)
                      \equiv2J_2(\beta)\pmod{32}
\]
for the two groups, with the same multipliers.
Its precision was checked in
Section~\ref{sec:octmultibalance}.

On $20$ lattices $E'$ and $125$ initial systems,
\rankfile{checks/octmultiscalar.cc}{\nolinkurl{checks/octmultiscalar.cc}} joins the two
lists by matching the eight coordinates of the
first moment, eight of the square and $56$ products,
using also the radical equation and the coefficient
test at three. There remain $16042$ lifts and
only the list with $n=4$ and $b=0$ on both groups.
Both pairs of signature indices in
Proposition~\ref{prop:octmulticoordtest} remain
possible in this test. Add back $1928$ lifts with
$l=3$ and $920$ with $l=7$.
\end{proof}

\begin{corollary}\label{cor:octmultiscalar}
There are at most $507763$ signed lifts on $3635$
projections, with $583$ orders and $459$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultimatchmix} use
Proposition~\ref{prop:octmultiscalar} in the second
case. Its overlap with the first is $764$, giving
\[
                  207694+181389+100554+18890-764=507763 .
\]
Count projections by the original indices.
\end{proof}
\section{Excluding the common support at valuation seven}
\label{sec:octmultimatchend}

\begin{proposition}\label{prop:octmultimatchend}
The first case of Section~\ref{sec:octmulticlip} is
impossible at $v_2(D)=7$.
\end{proposition}

Use Proposition~\ref{prop:octmultimatchmix}, with
binary indices on the characters and on $x_l$,
and with $U_l=VW_l$ for
$l=2,j$. In particular $\mathcal U$ is their common
support, the union of two groups of four, each
with $n=4$. Thus $v_2(c_Y)=-6$ on $\mathcal U$.
Retain the orientation by $U_2=U_j=1$ on $A$.
The two companions use different arguments.

\subsection{A difference of conjugates for the companion seven}

Take $j=7$. Choose representatives $Y_1,Y_2$ in $A$,
one for each group. In case of repetition choose
the two labels over the same coset. Put $D=\rho(D_2(5))^{-1}$
for the signed diagonal with parameter five at two
and one at every odd prime. Its image in the binary
group is $2$, in $H$ but outside the stabilizer image
generated by $7$. On both $U_l$ it has eigenvalue
$-1$ since it commutes with $V$ and has this eigenvalue
on $W_l$. Consequently the other two oriented vectors
in $A$ are $-D Y_1,-D Y_2$. The sum $Y_1+Y_2$ is
fixed by $D^2$, even in case of repetition.

Suppose
\begin{equation}\label{eq:octmultimatchend}
             64c_{Y_1}\equiv64c_{Y_2}\pmod2 .
\end{equation}
For $Y\in A$ apply Lemma~\ref{lem:octmultimatchmix}
to the local character $f(Z)=C_{Z,Y}/c_Z$ on the
vacuum block, extended by zero. Its vacuum value
has valuation one. Hence $f(Y_t)/2$ for $t=1,2$
are integral and congruent modulo two. By symmetry,
\[
       R=32(C_{Y,Y_1}+C_{Y,Y_2})
        =\sum_{t=1}^2 (64 c_{Y_t}) f(Y_t)/2
                      \equiv0\pmod2 .
\]
Use the local Galois formula of
Lemma~\ref{lem:localcolumns}, writing $\sigma$ for
the corresponding automorphism at two. Thus
$\sigma(C)=C D$ with the stated choice of $D$.
The entries are in a dyadic cyclotomic
field and $\sigma^2 R=R$, whence
$R\in\Q(\zeta_8)$ since $25$ generates the units
congruent to one modulo eight at every higher level.
As $\sigma(\zeta_8)=-\zeta_8$, we obtain
\[
 4\mid (1-\sigma)R
    =32\big(C(U_2+U_7)/2\big)_Y
    =\frac{x_2(Y)+\mathrm i x_7(Y)}{2\sqrt8}.
\]
For the last equality use $CV=T_2^8C$, twist one at
$Y$ and the Fourier normalization of
Section~\ref{sec:octmultibase} with $q=32$.
Thus $x_2(Y)\pm x_7(Y)$ are both divisible by $32$,
by the power basis at $\zeta_8$.

Use \rankfile{checks/octmultimatchend.cc}{\nolinkurl{checks/octmultimatchend.cc}} on the
$94996$ signed lifts at this companion.
Repeat the enumeration of pairs of $x$ rows in
Section~\ref{sec:octmultimatchgram} for shape three.
Here one may omit the lower rotations, keeping just
the earlier bounds and local tests on the $x$ rows.
Retain pairs failing \eqref{eq:octmultimatchend}
or satisfying the two required divisibilities on
both representatives. Then impose the mixed and
global tests of Section~\ref{sec:octmultimatchmix}
using any of the three allowed pairs of codes.
There are $18042$ choices of projection and induction $x$
column on $232$ projections and $34$ lattices $E$.
Of $1504550$ pairs before the divisibility test,
$766764$ remain and none passes the mixed and global tests.

\subsection{The constant column for the companion three}

At $j=3$ both signature indices are five.
Write $e_l=W_l/\sqrt8$ and $P_l=\widehat p_l$,
with binary indices. Set
\[
           F=\frac{1}{\sqrt8}\sum_{Y\in\mathcal U}\operatorname{sgn}(p_Y)e_Y .
\]
This unit vector has diagonal type five. Indeed a
signed diagonal at $g$ sends $e_Y$ to $\epsilon e_{Y'}$
with $p_{Y'}=\epsilon g(p_Y)$. The signature condition
therefore gives $\operatorname{sgn}(p_{Y'})
=\epsilon\eta_5(g)\operatorname{sgn}(p_Y)$.
Hence $\langle F,S e_5\rangle=\sum_{Y\in\mathcal U}|p_Y|$
by the Galois action on the induction columns.
On the other hand $P_l=\sum_{Y\in\mathcal U}U_l(Y)p_Y$
for $l=2,3$ by $S V=T_2^8 S$. In particular
\[
              -\frac{P_2+P_3}{2}\le\langle F,S e_5\rangle .
\]
Subtract a multiple of $e_5$ before estimating this
inner product, since $F$ is orthogonal to $e_5$.
For $u\ge0$, $v'>0$ and real $a$, the Gram estimate
of Section~\ref{sec:octmultianglesgram} and completion
of the square yield
\[
 -u\frac{P_2+P_3}{2}
   \le v'\mathbb E_5[(P'/\sqrt{60}-a)^2]+\frac{u^2}{4v'} .
\]

Use \rankfile{checks/octmultimatchend.py}{\nolinkurl{checks/octmultimatchend.py}}.
The $5558$ lifts have $Y_8=-1/2$, $X_8=0$,
$b_8=b_{24}=1/2$ and $b_{12}=b_{40}=b_{120}=0$.
Their triples $(32b_{60},32r,32v)$ are
\[
          (0,-14,28),\quad(0,-14,32),\quad
          (8,-10,28),\quad(16,-10,32).
\]
For each use the energy estimate of
Section~\ref{sec:octmultimatchangle} on the full interval,
adding the left side minus the right side of the
preceding inequality. The four exact witnesses in
the \rankfile{checks/octmultimatchend.py}{verifier} give $x_0,y_0,z_*,x,y,h,u$, the seven
tangencies and $v',a$ on scale $10^7$ as before.
They give strict contradiction on all four profiles,
proving Proposition~\ref{prop:octmultimatchend}.

\begin{corollary}\label{cor:octmultimatchend}
There are at most $407973$ signed lifts on $3378$
projections for $583$ orders and $445$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition excludes the first denominator
case of Corollary~\ref{cor:octmultiscalar}. The other three
lists are disjoint, so their union has size
\[
                         207694+181389+18890=407973 .
\]
Use the same projection indices.
\end{proof}
\section{The smaller groups in the further pairs}
\label{sec:octmultipairsmall}

\begin{proposition}\label{prop:octmultipairsmall}
In Proposition~\ref{prop:octmultipairtags} no smaller
group is possible. Thus denominator four requires
a regular group with $(i,j)=(3,7)$.
\end{proposition}

\begin{proof}
We use \rankfile{checks/octmultipairsmall.cc}{\nolinkurl{checks/octmultipairsmall.cc}}.
Apply the mixed test of Section~\ref{sec:octmultimatchmix}
to the pairs of $x$ rows in
Section~\ref{sec:octmultipairtags}, with the same
signature codes. In this first test omit the lower
coordinates $z,u$, keeping the weight test on the two
halves as in Section~\ref{sec:octmultimatchgram}.
This applies to all the shapes, including $n=0$:
in this case omit the division in the mixed ratio
and use modulus $32$ on the two radical sums, allowing
both lifts to $64$ independently. No repetition
condition is needed for this calculation.

At $(2,7)$ the only resulting shape is two groups
of four, both with stabilizer image generated by $7$
and $n=4$. Thus the difference of conjugates from
Section~\ref{sec:octmultimatchend} applies without
any restriction on $Y_8$. When \eqref{eq:octmultimatchend}
holds require $x_2(Y)\pm x_7(Y)$ divisible by $32$
in binary notation at both representatives.
No pair passes.

At $(2,3)$ we have $Y_8=-1/2$ throughout the remaining
list, with shapes $(196,200)$ or $(196,204)$.
Restore $z,u$ for these shapes as in
Section~\ref{sec:octmultimatchgram}, including the
Gram tests, rotation products and simultaneous
weights. Here one can repeat the search with just
the shape prescribed, omitting the mixed and global
tests in this last step.

The counts of signed lifts in the alternative of
smaller groups are
\[
\begin{array}{c|rrr}
(i,j)&\text{initial}&\text{after the mixed test}&
 \text{remaining}\\\hline
(2,3)&5916&2664&0\\
(2,7)&35000&19418&0
\end{array}
\]
Clearing bit zero and retaining the nonempty
alternatives gives $152679$ signed lifts. Of these
$7337$ admit a regular group and $147296$ admit
denominator eight, counted with overlaps.
\end{proof}

\begin{corollary}\label{cor:octmultipairsmall}
There are at most $379263$ signed lifts on $3205$
projections for $528$ orders and $391$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultipairsmall} restricts the
second list of Corollary~\ref{cor:octmultimatchend}.
The three disjoint lists have total size
$207694+152679+18890=379263$.
Count the distinct projection indices and their images.
\end{proof}
\section{A second difference of conjugates for the regular groups}
\label{sec:octmultipairregular}

\begin{proposition}\label{prop:octmultipairregular}
In Section~\ref{sec:octmultipairsieve} the denominator
is eight. This condition admits $147296$ signed lifts.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:octmultipairsmall}
and~\ref{prop:octmultipairrows} we need only exclude
the regular groups with active indices $3,7$ in
binary notation. Thus $H=\{0,1,2,3\}$ is the dyadic
inertia group. Orient the four labels of $A$ by
$U_3=U_7=1$ as in Section~\ref{sec:octmultifivenorm}.
Use \rankfile{checks/octmultipairregular.cc}{\nolinkurl{checks/octmultipairregular.cc}} on the
$7337$ lifts under consideration, with types
$(n,k)=(0,1),(4,1),(4,2)$ as before.

\smallskip\noindent\emph{Valuation four.}
Here $64c_Z$ is a unit at two on $A$.
Use the search for the $x$ row of a representative
$Z\in A$ from Section~\ref{sec:octmultipairrows}
through the symmetric weight test. The check gives
\[
       64 C_{Z,A_h}\equiv64 C_{Z,0}\pmod2
                                  \qquad (h\in H).
\]
Thus all $64c_{Z'}$ on $A$ agree modulo two by the
signed diagonal action. For any $Y\in A$, apply
Lemma~\ref{lem:octmultimatchmix} to $C_{Z',Y}/c_{Z'}$
on the vacuum block. As in Section~\ref{sec:octmultimatchend},
the four numbers $32 C_{Y,Z'}$ are integral at two
and agree modulo two.

Take the local automorphisms $\sigma_{-1},\sigma_5$ at
two. Their images in $G$ are $1,2$ respectively, so
the corresponding signed diagonals act by $-1$ on
both $U_3,U_7$. They give all four positions from
one, with every element acting trivially on the binary
group fixing the label with positive sign by regularity.
Put $R=32 C_{Y,Z}$. Then $R\in\Q(\zeta_8)$, and
\[
 (1-\sigma_5)(1-\sigma_{-1})R
    =32\big(C(U_3+U_7)/2\big)_Y
    =\frac{\mathrm i(x_3(Y)+x_7(Y))}{2\sqrt8}
\]
with binary subscripts on $x$, by \eqref{eq:mbvac}.
But $R\equiv\sigma_{-1}R\pmod2$. Thus in
$R=a+b\zeta_8+c\mathrm i+d\zeta_8^3$ we have $b+d$
even at two. The left side is
$2\mathrm i\sqrt2(b+d)$, giving $32\mid x_3(Y)+x_7(Y)$.

The $4664,3372$ lifts for $k=1,2$ reduce to
$1480,1320$ respectively. For the remaining cases take
the projective choices of $\alpha$ in
Section~\ref{sec:octmultipairorbit} with the prescribed
valuation and signature. With $z=\alpha/2$, the four
values
\[
                    \frac{h(z)}{64C_{Z,A_h}},\qquad h\in H
\]
must be congruent modulo four by the same lemma applied
to $p/c$. Use the embedding of Section~\ref{sec:octmultibase}.
The test is homogeneous under the free odd scaling.
It gives no match.

\smallskip\noindent\emph{Valuation zero.}
The $1625$ lifts have $k=1$ and
\[
     b_{12}=1/2,\quad b_{60}=0,\quad
     X_8=Y_8=0,\quad r=-7/16,\quad v=7/8 .
\]
In the row system of Section~\ref{sec:octmultiedge},
with conductor subscripts, impose
$u_{24}=u_{120}$ and $64\mid u_{24}$.
The equations imply $64\mid u_{12}$ by triangular
reduction. Therefore $u_{12}=0$ on the regular group,
since absolute value $64$ was excluded for this
signature in Section~\ref{sec:octmultipairrows}.

Write $P_l=\widehat p_l$ with binary indices and take
$U_1=C T_2^4 C^{-1} W_1$. The induction labels and
$U_1/\sqrt8$ each cost $P_1^2$ in \eqref{eq:mfpsquare},
as in Section~\ref{sec:octmultisymmetric}.
The regular group costs at least $P_3^2$ separately,
since $|a_{t'3}|\le |a_{t'1}|$ by its signature.
Thus
\[
      2P_1^2+P_3^2\le B_1\le1/24,\qquad
                  -P_1-P_3/2\le1/\sqrt{32}.
\]

In the energy bound of Section~\ref{sec:octmultifivepair}
the preliminary coefficients $(1.5,.75,1)$ give
$z_0>.1235$. Next take $(20.26,4.60,7.85)$ and tangencies
\[
            (1.44,.55,.44,.95,1.54,.93,1.30).
\]
Add $12.77(-P_1-P_3/2-1/\sqrt{32})$ before division
by eight. The lower bound exceeds $2.134$, whereas
$B(z)+7.85z<2.122$ at $.123$ and $1/7$, a contradiction.
Both bounds are checked in the \rankfile{checks/octmultipairregular.py}{driver}.
This excludes denominator four, so we retain exactly
the input records permitting denominator eight.
\end{proof}

\begin{corollary}\label{cor:octmultipairregular}
There are at most $373880$ signed lifts on $3175$
projections for $518$ orders and $377$ lattices $E$.
\end{corollary}
\begin{proof}
In the second list of Corollary~\ref{cor:octmultipairsmall},
only the $147296$ lifts admitting denominator eight can
occur. The three lists are disjoint. Count each
original projection index once in their union.
\end{proof}

\rankchapter{octmultiexception}{Disjoint supports and the remaining alternatives}{%
We separate the two supports at binary indices $2,3$, treat a
loss at conductor five and compare the remaining pairs by
congruences modulo four. These restrictions separate
the lists treated in the next chapters.}
\section{Two groups of two on the first support}
\label{sec:octmultiexception}

\begin{proposition}\label{prop:octmultiexception}
Of the $2848$ exceptional lifts in
Proposition~\ref{prop:octmultiscalar}, at most $1816$
can occur, including $896$ with $l=3$. For $l=3$ the
support of $U_2$ is disjoint from that of $U_3$,
and each of its entries has absolute value one and
valuation parameter $n=4$. There are two possible
lists of groups.
\begin{enumerate}
\item Two groups of four, with the types and codes
of the ordinary list in Proposition~\ref{prop:octmultiscalar}.
\item Two groups of two, each with modes $2,5$ and
code $21$, and one group of four with stabilizer
image generated by $6$ and code $13$. In particular
the signature index is $5$ on all eight positions.
\end{enumerate}
\end{proposition}
\begin{proof}
In \rankfile{checks/octmultiexception.cc}{\nolinkurl{checks/octmultiexception.cc}} set aside
the $920$ lifts at $l=7$. Recompute the proper support
test on the $1928$ others as in
Sections~\ref{sec:octmulticlip} and~\ref{sec:octmultiadjoint}.
These are on order $5094$ with a single lattice $E'$.
Select two families of lists, using representatives
oriented by $U_2(Y)=1$, $U_3(Y)\ge0$.
\begin{itemize}
\item Take the normalized pairs of four of
Section~\ref{sec:octmulticoordtest}, with stabilizer
image generated by $6$ and common $n=4$ or $8$.
\item Take the three groups of the second case of
the proposition, before specifying codes. Require
$n=4$, $U_3(Y)=0$, and
\[
                   64 C_{Y,A_g}\equiv\sqrt3\bmod2
                   \qquad (g\in G)
\]
in all three groups.
\end{itemize}
All other lists fail the row tests through
Section~\ref{sec:octmultiadjoint}. This includes any
failure of the normalization in a pair or of the
displayed congruences in a triple. For the pairs use
exactly the mixed moments and test at three of
Section~\ref{sec:octmultiscalar}. They again force
$n=4$, disjoint supports and codes $(4,13)$ or
$(13,13)$ up to order.

For the triples check $\beta\equiv128c_0\equiv1\bmod2$
on the allowed induction data. By
Lemma~\ref{lem:octmulticoordinate} on $p_Y/c_Y$ the
residue of $z=\alpha_Y/2$ modulo two must be $\sqrt3$.
In the integral basis this is the residue of $x^2$.
On a group of size $s$ use the section with the indicated
modes as in Section~\ref{sec:octmultisection}. The two
small groups allow only code $21$. Thus the large group
must supply the coefficient at three and this leaves
only code $13$.

Keep the global moments of Section~\ref{sec:octmultisection}
on these same choices. For the mixed moments of
Section~\ref{sec:octmultiscalar} use
\[
    f_g=\frac{g(z)}{64 C_{Y,A_g}},\qquad
    r_g=\frac{(g\sigma_1)(z)}{g(z)} .
\]
Take unit weights at $g=0,1$ for a small group and
$g=0,1,2,3$ for the large group, representing the
cosets of the respective stabilizer images. Retain
the radical equation
\[
           \sum_{\text{groups}} 2s J_2(z)
                       \equiv 8J_2(\beta)\pmod{128}.
\]
For the global and mixed moments together use the
projective sections at precision $32$ on each small
group and $16$ on the large one. These are the
precisions for the global moments already justified
in Section~\ref{sec:octmultisection}. For the mixed
moments a change by $16\delta$ in $z$ on the large
group has zero total linear effect modulo $32$, since
the denominators agree modulo two and $\sigma_2$ is
trivial there. The same holds for squares modulo $64$
since $f_g\equiv1\bmod2$. Both coordinates in the
products are even, using $r_g\equiv1\bmod2$. It suffices
to vary the odd multiplier on each group modulo sixteen,
also on the small groups since the sum of the $f_g$
in each is even. As in Section~\ref{sec:octmultiscalar},
fix the multiplier on induction by homogeneity.

In the radical equation the factors $2s=4,8$ absorb
the respective errors $32,16$ in the projective
representatives, and the factor eight absorbs an
error of sixteen on induction. When $s=2$, a change
of sixteen in an odd multiplier contributes $64J_2(z)$.
Here $z\equiv\sqrt3\bmod2$ gives $J_2(z)\equiv0\bmod2$,
since $J_2$ is integral on $\mathcal O$ and
$J_2(\sqrt3)=0$. Thus the contribution is zero
modulo $128$.

Match the sum on the two small groups to the required
difference from the large group, retaining the row
test with the same $x_d$. Both families leave the same
$896$ lifts on seven projections and two original
lattices $E$. The other $1032$ lifts with $l=3$ fail.
The output uses bits of values $1,2$ for the two
ordinary code pairs, $16$ for a triple and $4$ for
the untouched lifts with $l=7$.
\end{proof}

\begin{corollary}\label{cor:octmultiexception}
There are at most $372848$ signed lifts on $3175$
projections for $518$ orders and $377$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the last list of
Corollary~\ref{cor:octmultipairregular} to two disjoint
parts, with $16042+896=16938$ lifts for $l=3$ and
$920$ for $l=7$. Each of the $896$
lifts counts once, although it allows both support types.
The first two lists have sizes $207694$ and $147296$.
\end{proof}
\section{Rationality on the disjoint support}
\label{sec:octmultirational}

\begin{lemma}\label{lem:octmultirational}
Take the second case of Section~\ref{sec:octmulticlip}
with $l=3$ or $7$. Suppose the supports of $U_2,U_l$
are disjoint. For every $Y$ in the geometric vacuum
block at two put $f(Z)=C_{Y,Z}/c_Z$ on that block,
extended by zero. Then
\[
             16 f(A_0)+2\sum_{g\in H} f(A_g)
                                     \in \Q+32\mathcal O .
\]
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:octmultiadjoint} the displayed
expression plus $\sum_Z U_2(Z)^2 f(Z)$ is divisible
by $32$, by the integrality of $V\operatorname{diag}(f)V$.
The sum is rational. Indeed, in
Lemma~\ref{lem:localcolumns} each Galois automorphism
permutes the values of $f$ by the underlying permutation
of the local diagonal. The column $U_2$ is an eigenvector
of that signed diagonal with eigenvalue $\pm1$,
since the diagonal commutes with $V$ and acts
by a sign on $W_2$. Thus the squared weights are
preserved and the sum is Galois fixed.
\end{proof}

\begin{proposition}\label{prop:octmultirational}
Only the first list of Proposition~\ref{prop:octmultiexception}
is possible for $l=3$.
\end{proposition}
\begin{proof}
Suppose the second list occurs and take $Y$ in a
group of two. Set
\[
       D_g=128c_{A_g},\qquad Q_g=64 C_{Y,A_g}.
\]
Then $D_0\equiv1\bmod2$ and
$D_g\equiv\chi_4(g) D_0\bmod4$ by the tests on
$E'$ and the proof of Lemma~\ref{lem:octmultisection}.
All $Q_g$ are congruent to $\sqrt3$, hence to
$\mathrm i$, modulo two. Indeed $\sqrt{-3}$ is one
modulo two. The small group has only modes $2,5$,
so
\[
       Q_g=a\sqrt2\,\chi_2(g)+\mathrm i b\,\chi_5(g)
                   \qquad (a,b\in\Q).
\]
Integrality gives $a,b\in\Z_2$ since the two valuations
have different fractional parts. Thus $b$ is odd.

Here $H=\ker\chi_1$. The Fourier coordinates give
\[
 \frac14\sum_{g\in H}\chi_4(g) D_g
           =16r+\frac{\mathrm i}{4}\,(32X_{60})
           \equiv1\bmod2 .
\]
Indeed \rankfile{checks/octmultirational.py}{\nolinkurl{checks/octmultirational.py}} checks
that $16r$ is odd and $32X_{60}\in8\Z$ on all $896$
lifts. Consequently writing
$\chi_4(g) D_g=D_0+4t_g$ gives
$\sum_{g\in H}t_g\equiv0\bmod2$. We obtain
\[
 \sum_{g\in H}\frac{Q_g}{D_g}
 \equiv \frac{4\mathrm i b}{D_0}
       -\frac4{D_0^2}\sum_{g\in H} t_g\chi_4(g) Q_g
 \equiv 4\mathrm i\pmod8 .
\]
In the preceding lemma $f(A_g)=2Q_g/D_g$, so
$16 f(A_0)$ is divisible by $32$ and
$2\sum_{g\in H}f(A_g)\equiv16\mathrm i\bmod32$.
This is impossible since $\mathrm i$ is not congruent
modulo two to any rational number.
\end{proof}
\section{Two half masses with a loss at five}
\label{sec:octmultilosspair}

Among the signed lifts of
Proposition~\ref{prop:octmultithreefinish}, consider
$L_5>0$, $H_5=L_{12}=L_{60}=0$, with precisely two half
masses among $b_8,b_{24},b_{40},b_{120}$ and the other
two zero. We take the pair $2,l$ in binary notation,
$l=3,7$. Retain $H=\ker(\chi_2\chi_l)$ and
$V,U_2,U_l,b$ as in Section~\ref{sec:octmultipairsieve}.

\begin{proposition}\label{prop:octmultilosspair}
The denominator $b$ is four or eight.
At four the two supports coincide with absolute
entries one on eight positions. If this is a single
group of eight then the binary product for $\beta$
has number $107$ and $128p_Y$ is a unit at two on
that group. At eight both columns are integral and
the groups on the support of $U_2$ have size at most four.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultilosspair.cc}{\nolinkurl{checks/octmultilosspair.cc}}. The denominator
test in Section~\ref{sec:octmultipairsieve} again excludes
$16\mid b$ for all projective choices of $\beta$.
The binary product has number $0$ or $107$, constant for
fixed $E$. Moreover $Y_8=-1/2$ and the same real test as
in Section~\ref{sec:octmultiedge} gives the label $T'$
of Lemma~\ref{lem:octmultiedgepure}. Its proof uses only
the two active modes on primitive phases, unchanged since
$H_5=0$.

First take $b=4$. For the alternative of two disjoint pairs
use the proof of Proposition~\ref{prop:octmultipairsieve},
with the following change. Write $P(h)$ for the left side
of \eqref{eq:octmultipairsieve}. The two half-sums $P_j(h)$
satisfy
\[
 P_2(h)\equiv P_l(h)\pmod8,\qquad
 P_j(h)\equiv P(h)\pmod4\quad(j=2,l).
\]
For each $j$ test all $k$ such that
$P(h)\equiv\chi_j(h)\bmod4$ on $\ker(\chi_j\chi_k)$.
The only possibility is the same $k$ for both $j$, either
$4$ or $5$, and always $4$ for number $0$.
Thus the oriented entries on the first pair have the form
$A\sqrt2\pm B\sqrt{d_k}$, with
$A=J_2(\beta)/2$, $d_4=5,d_5=15$.
Number $0$ is excluded as in that proposition by the
leading coefficient at three. For number $107$ we again
have $v_2(A)=1$. Take $h=3$ if $k=4$, $h=1$ if $k=5$.
Then $\chi_l(h)=\chi_k(h)=-\chi_2(h)$, so
\[
 0\equiv P_2(h)-P_l(h)
     =\frac{-4\chi_k(h)A^2}{2A^2-d_k B^2}\pmod8 .
\]
Thus $B$ is odd. Neither choice of $d_k$ works in the
lattice dual to $E$ at $32$, checking $A,B$ modulo $32$.

On the common support a single group of eight consists of
units at two, since otherwise the primitive ratio argument
of Lemma~\ref{lem:octmultiedge} at $T'$ applies.
Use the two equations on $J_2,J_l$ of
Section~\ref{sec:octmultimirror} on the projective lists
modulo sixteen. For number $0$, $J_2(\beta)$ is leading
at three. Requiring the same of $J_2(128p_Y)$ as in
Section~\ref{sec:octmultiedge} leaves no choice.

For $b=8$ use the restriction to $R'$ of
Section~\ref{sec:octmulticlip}. Before this step impose
\eqref{eq:octmulticommonentry} for each local ratio
$\lambda_h$ and for $\Gamma_{A_h,A_0}$ at two,
requiring agreement on $H$ modulo eight. These
matrices are integral by Lemma~\ref{lem:localadjoint}.
Apply the same projective and moment tests at $E'$
as in that section.

For either denominator use the row equations of
Section~\ref{sec:octmultiedge}, with
$t=(1-L_5+v)/2$ and the modification of
Section~\ref{sec:octmultifiveblocks} at five.
Thus $u_5=32(QW_4)_Y$ in binary notation for $W$,
with coefficient tuple $(u_5,0)$ at four. If
$v=1-L_5$ impose $u_5=2z_5$ by the Gram matrix there.
At $b=8$ also use the same saturation equations as at
eight on the other active mode, whenever its $X$ or
$Y$ has absolute value $1/2$.
Discard this denominator if the equations force
$U_2+U_l\equiv0\bmod2$, by the vacuum column.
On the remaining lifts they force $64\mid u_8$,
giving integrality of $U_2$ and then of $U_l$.
The lattice and projective hypotheses of
Section~\ref{sec:octmultisection} hold at $E'$.
In particular a single group of eight is impossible by
the coefficient at three and $T'$, and two positions
of absolute value two on $U_2$ are impossible.

For the counts, at $b=4$ use the common support tests
of Sections~\ref{sec:octmultimirror}
and~\ref{sec:octmultisymmetric}, allowing all stabilizers,
with the row changes and the value of $t$ specified
above for the sum of squares at five. At $b=8$ use the proper
support tests in Section~\ref{sec:octmulticlip} with
the same row changes. Here we can omit the extra
saturation equations after proving integrality.
The bits $0,1,2$ of the mask allow respectively
one group of eight at $b=4$, smaller groups at $b=4$,
and $b=8$. Zero denotes exclusion within this test.
For bit $0$ set, also mark bit $2+k$ to record the
single possible signature $\pm\chi_k$ on that group,
$k=1,4,5$, and disregard these high bits in the table.
\[
\begin{array}{c|rrrrrrrr}
 l\backslash\text{mask}&0&1&2&3&4&5&6&7\\\hline
 3&12192&10368&10142&2196&1152&0&3904&0\\
 7&10836&5200&17052&0&2760&0&7432&0
\end{array}
\]
With the other lifts unchanged, this leaves $184666$
signed lifts on $1829$ projections with $309$ orders
and $221$ lattices $E$.
\end{proof}
\section{The group of eight with a loss at five}
\label{sec:octmultilossangle}

\begin{proposition}\label{prop:octmultilossangle}
The single group of eight in
Proposition~\ref{prop:octmultilosspair} is impossible.
Including the lifts outside this test gives at most
$169098$ signed lifts on $1767$ projections with $286$
orders and $197$ lattices $E$.
\end{proposition}

\begin{proof}
The signatures of that proposition have indices $1,4,5$
on $10772,2368,4624$ signed lifts respectively.
Use \eqref{eq:mfpsigned}. When the index is
$k=2\oplus l$ take the sum of the two active modes,
so the second index $k\oplus2\oplus l$ is zero and
can be omitted by the zero trace off induction.
Otherwise use the single mode of conductor eight.
Thus one weight at $k$ suffices in either case.

Verify the $17$ profiles in
\rankfile{checks/octmultilossangle.txt}{\nolinkurl{checks/octmultilossangle.txt}} by
\rankfile{checks/octmultilossangle.py}{\nolinkurl{checks/octmultilossangle.py}} with the convention
and exact interval test of Section~\ref{sec:octmultifivepair}.
As in Section~\ref{sec:octmultifiveblocks}, replace the
third mass at five by $t-v$. The missing mass $L_5$
has zero coordinates in these three moments.
One interval suffices except on a single profile with
$k=4$, where we subdivide at $1/8$.
Of the signed lifts above, $2196$ still allow smaller
groups. Retain masks $2,4,6$ with multiplicities
$29390,3912,11336$, respectively, and the other
$124460$ lifts unchanged.
\end{proof}
\section{Equality in the Gram bounds for the three further pairs}
\label{sec:octmultipairsaturate}

\begin{proposition}\label{prop:octmultipairsaturate}
In the three further pairs of Proposition~\ref{prop:octmultipairregular},
at most $90876$ signed lifts can occur, on $537$ projections
with $172$ orders and $135$ original lattices. Except
possibly on $3150$ of them, $U_i$ and $U_j$ are integral.
\end{proposition}

\begin{proof}
Use the lattice $E'$ of Section~\ref{sec:octmulticlip} at
denominator eight, with $H=\ker(\chi_i\chi_j)$.
Take the system for an off-induction row at twist one in
Section~\ref{sec:octmultiedge}, using $E'$ in place of $E$.
For each mode take the Gram matrix of its three columns
$x,z,u$ from Section~\ref{sec:octmultifour} at $q=32$.
At five take $u=0$ and use the first two columns of
Section~\ref{sec:octmultifiveblocks}, with $2t-v=1$.

Set each column of zero norm to zero. If two columns $L,M$
have Gram matrix
$\left(\begin{smallmatrix}a&c\\c&b\end{smallmatrix}\right)$
with $ab=c^2>0$, impose
\[
                 (cL-aM)/\gcd(a,c)=0 .
\]
These relations are exact by Cauchy--Schwarz. Append
them modulo $8192$ before the triangular reductions.

On the active binary indices $i,j$ the coordinates
are $u_l=64U_l$. If both $u_i+u_j$ and $u_i-u_j$
are forced to be divisible by $128$, then $4Ve_0$
is integral, contrary to the preceding proposition.
Moreover $U_i\pm U_j$ are integers by $8V$ on induction.
Thus it suffices to force divisibility by $64$ on
one $u_l$ for the assertion about integrality.
Here are the counts in \rankfile{checks/octmultipairsaturate.cc}{\nolinkurl{checks/octmultipairsaturate.cc}}.
\[
\begin{array}{c|rrr}
(i,j)&\text{excluded}&\text{integral}&\text{other}\\\hline
(2,3)&11468&18484&444\\
(2,7)&17056&53950&2706\\
(3,7)&27896&15292&0
\end{array}
\]
The last two columns have flags one and two respectively.
In the following tests the integral cases are those
marked by flag one, where integrality has been forced.
The other $3150$ lifts may still be integral.
\end{proof}

\begin{corollary}\label{cor:octmultipairsaturate}
There are at most $277832$ signed lifts on $2502$
projections for $385$ orders and $309$ lattices $E$.
\end{corollary}
\begin{proof}
Propositions~\ref{prop:octmultilossangle}
and~\ref{prop:octmultipairsaturate} restrict the first
and second lists of Corollary~\ref{cor:octmultiexception},
respectively. The four disjoint lists therefore have
total size
\[
           169098+90876+16938+920=277832.
\]
In the third list Proposition~\ref{prop:octmultirational}
excludes one support type, but every lift allows the other.
Count the images as before.
\end{proof}
\section{Smaller groups with a loss at five}
\label{sec:octmultilosstags}

\begin{proposition}\label{prop:octmultilosstags}
At denominator four in
Proposition~\ref{prop:octmultilosspair}, at most $9678$
signed lifts can occur, on $29$ projections.
The total over all alternatives is at most $143086$ signed
lifts on $1649$ projections with $261$ orders and $148$
lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultilosstags.cc}{\nolinkurl{checks/octmultilosstags.cc}} on the
$186$ projections allowing the first alternative of
Section~\ref{sec:octmultilossangle}. Use the local lists
of Section~\ref{sec:octmultilosspair}, keeping the
conditions of Section~\ref{sec:octmultisymmetric}.
For each partition into groups retain the shape
of Section~\ref{sec:octmultipairtags}, that is, the sizes,
stabilizer images and $n$ on the groups. Use numbers
$0$ through $13$ for the shapes in the order there.

On the $99$ combinations of pair and $E$, use exactly
the global matches, indicator conditions and signature
codes of Section~\ref{sec:octmultipairtags}.
These use the two vacuum equations, global characters
and binary products already available here.
Check the half row test of
Section~\ref{sec:octmultiweights} again where positivity
is needed, using the row modifications at five of
Section~\ref{sec:octmultilosspair}. Keep $235$
combinations of projection and shape after matching.

Apply the angular test of Section~\ref{sec:octmultimatchangle}
to the signature lists, allowing the halving rule only
with verified positivity, $n\ge4$ on every group
and repetition excluded. Avoidance at five is used only
for $l=7$, induction number $0$, with shape number
different from $1$. The proof in that section uses the
leading coefficient at five and the stabilizer images
and applies unchanged. For the endpoint calculation use
mass $t-v$ on the third list at five. Put the remaining
mass $L_5$ at zero in the three moments, keeping both
signs for the normalized Weyl coordinate at five.

Verify the $48$ rows of
\rankfile{checks/octmultilosstags.txt}{\nolinkurl{checks/octmultilosstags.txt}} with
\rankfile{checks/octmultilosstags.py}{\nolinkurl{checks/octmultilosstags.py}}, in the format
of the angular rows in Section~\ref{sec:octmultimatchangle}.
Here are the counts for denominator four. The final
column counts those among the preceding column also
allowing denominator eight.
\[
\begin{array}{c|rrrr}
 l&\text{input}&\text{matched}&\text{after angles}&
                       \text{both}\\\hline
 3&16242&12076&1812&1584\\
 7&24484&11520&7866&4716
\end{array}
\]
Keep $58$ combinations of projection and shape, the
matching signature and repetition data, and a
two-byte shape mask on each lift. All other alternatives
are unchanged.
\end{proof}

\begin{corollary}\label{cor:octmultilosstags}
There are at most $251820$ signed lifts on $2384$
projections for $362$ orders and $263$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition bounds the first list of
Corollary~\ref{cor:octmultipairsaturate} by $143086$.
Count distinct projection indices and their images
in the union of the four lists.
\end{proof}
\section{Matching the two integral supports at denominator eight}
\label{sec:octmultipairwhole}

Take the integral columns of
Proposition~\ref{prop:octmultipairsaturate}. Use both
orders $(i,j)$ of the two active binary indices.
For a function $f$ write
\[
       L_i(f)=\sum_{Y\ \mathrm{off\ induction}}
                        U_i(Y)(U_i(Y)+U_j(Y)) f(Y).
\]
We record details of this test since the two supports may
intersect without coinciding.

\begin{lemma}\label{lem:octmultipairwhole}
For each of the two shifted families of
Lemma~\ref{lem:octmultisection} one has
\[
       L_i(f)\equiv L_i(fg)\equiv0\pmod{32},\qquad
       L_i(f^2)\equiv0\pmod{64}.
\]
Here $f,g$ may also be any of the functions
$V_{Y,A_h}V_{Y,A_k}/|c_Y|^2$ on the vacuum block at two,
extended by zero. The first two congruences still hold
with the two functions replaced by integral coordinates
over $\Z_2$.
\end{lemma}
\begin{proof}
The lattice hypotheses of Lemma~\ref{lem:octmultisection}
hold on $E'$ for the indicated $H$, as verified below.
The proof there applies to either
order by taking $e_0+\chi_i(e)e_{A_e}$ with $e\notin H$
as input. Indeed $32$ times the vacuum entry on this input
of $V\operatorname{diag}(f)V$ is
$L_i(f)+16f(A_0)+2\sum_{g\in H}f(A_g)$.
The additional functions belong to the local character
algebra by Lemma~\ref{lem:localadjoint}, using the
permutation at $-1$ as in Section~\ref{sec:octmultifivepair}.
On induction they are multiples of $32^2$, since
$128c_{A_g}$ is a unit and $4V$ is integral on induction.
The assertion for coordinates now follows by
Lemma~\ref{lem:octmulticoordinate}, extending them as
in Section~\ref{sec:octmultithreefinish}.
\end{proof}

\begin{proposition}\label{prop:octmultipairwhole}
Of the lifts of Proposition~\ref{prop:octmultipairsaturate},
at most $72352$ can occur, on $391$ projections.
For the integral cases at $(2,7)$ the supports of
$U_2,U_7$ are disjoint. The support of $U_2$ consists
of two groups of four, each with $n=8$ and stabilizer
image generated by $1$ or $6$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairwhole.cc}{\nolinkurl{checks/octmultipairwhole.cc}}.
Check the conditions of Section~\ref{sec:octmultisection}
at $E'$, with $H=\ker(\chi_i\chi_j)$. The induction
number is zero. In particular the coefficient of type
two at three is leading, and by
Proposition~\ref{prop:octmultiscale} so is that of type
three at five. Also $\beta\equiv128c_{A_g}\equiv1\bmod2$
for the integral cases considered at this step.

\smallskip\noindent\emph{Groups.}
Use the signed stabilizer images of
Section~\ref{sec:octmultiupper}. A group of $s$ labels has
a mask of the nonconstant modes with the given restriction
to that image. For the support of $U_i$ choose a
representative with $a=U_i(Y)>0$, $b=U_j(Y)\ge0$.
Thus $s=1,2,4,8$ and $a,b$ are integers.
If the mask is a singleton one can use single positions.
As usual all positions of each actual orbit are included,
in groups with repetitions.

Require $\sum sa^2=8$, $\sum sb^2\le8$.
If one group exhausts $U_i$ and consists of two
positions, exclude it for $i=2,3$ by the two-position
argument of Section~\ref{sec:octmultipairsieve}.
Indeed the shifted global ratio for any $h$ constant on
that pair must be zero modulo four by
Lemma~\ref{lem:octmultipairwhole} and orthogonality of
$U_i,U_j$. The unit argument there uses just this
congruence and the corresponding leading coefficient.
For $(i,j)=(2,7)$ also exclude a single group of eight
by the primitive label of Section~\ref{sec:octmultipairorbit}
and the proof of Lemma~\ref{lem:octmultiedge}. Here
$\sum_Z U_2(Z)J_2(\alpha_Z)=8J_2(\beta)$ still requires
a nonunit on that group by the conditions at $E'$.

\smallskip\noindent\emph{Local rows.}
Use the linear system of
Section~\ref{sec:octmultipairsaturate} on a representative.
Set the coordinates to zero outside the mask and
fix the active $u$ coordinates at $64a,64b$.
Eliminate all but the seven $x$ coordinates by triangular
reduction. Use the squared bounds from the Gram matrices,
including the two by two bounds on $x,u$ at each
active mode after subtracting $s$ copies of the row.
Take the least $x$ in lexicographic order among
the translates preserving the orientation.

Write $C_g=128C_{Y,A_g}$,
$n=v_\pi(C_0)=v_\pi(\alpha_Y)$.
Require equal valuations on the two cosets represented
by $0,4$, and $C_g/C_0\equiv1\bmod2$ for every $g$.
Indeed $V_{Y,0}=(a+b)/8\ne0$, so apply
Lemma~\ref{lem:octmulticoordinate} to the local ratios.
With each nonzero $d=a\pm b$ require
$n\le14+4v_2(d)$, by the same lemma on the additional
functions in Lemma~\ref{lem:octmultipairwhole} with
equal indices. On the translate by $g$ the two scaled
entries of $V$ up to signs are $16(a\pm b\chi_{i\oplus j}(g))$.

Use the congruences of Lemma~\ref{lem:octmultipairwhole}
for the local family, with weights
$a(a+b\chi_{i\oplus j}(g))$ on these translates.
Take the seven shifted ratios $C_{g+h}/C_g-\chi_4(h)$,
their squares, all products of two coordinates of the
shifted ratios, and the additional functions formed
from the two displayed entries with denominator $|C_g|^2$.
For these last functions take also the squares and
products with the shifted ratios at $h=1,2,4$.
Remove the same uniformizer power before divisions
as in Section~\ref{sec:octmultisection}.
Use eight fixed linear combinations of the congruences
in the power basis. Join two partial lists of cost
$\sum sa^2=4$ each, or use a group of cost eight directly.
Check $\sum sa x_i=8(32X_i)$ with $X_i$ the first
coordinate on the active mode, and the cumulative
squared bounds on all seven coordinates.

For either order of the active modes retain the list
of group sizes, masks, valuations, $a,b$ and, when
$4\mid n$, the residues of $C_0/2^{n/4}$ modulo two.
Match the lists at their common groups, interchanging
$a,b$. Require $a+b$ odd on some group of the union,
since the denominator is eight.

\smallskip\noindent\emph{Global rows.}
Use the following extra tests on a list when
$s\ge2$ and $4\mid n$ throughout.
Put $z=\alpha_Y/2^{n/4}$. By
Lemma~\ref{lem:octmulticoordinate} on $p_Y/c_Y$ and
the global ratios, $z$ has the recorded residue modulo
two in the embedding of Section~\ref{sec:octmultibase}
and this residue is fixed by $G$.
Use the sections of $\Lambda'$ and the projective
tests as in Section~\ref{sec:octmultisection}.

At $s=8$ the other entry $b$ is zero by the denominator
test. Use the enumeration at eight and sixteen of
Section~\ref{sec:octmultipairorbit}, requiring
\[
 \Tr f,\ \Tr(fg)\equiv0\pmod{32},\qquad
 \Tr(f^2)\equiv0\pmod{64}
\]
for the shifted global ratios. Precision eight
suffices since $\Tr(\mathcal O)\subset4\Z_2$.
Test $J_i(\alpha_Y)=J_i(\beta)$ modulo sixteen up to
the odd multiplier and membership in the divided
section. Require the appropriate leading condition
for $i=2,3$ as above, and omit signature $\pm\chi_i$
on this single orbit of self-dual labels by
\eqref{eq:mfpindicator}.

At $s=2,4$ use the shifted global moments of
Lemma~\ref{lem:octmultipairwhole}, with the precision
and relative trace calculation of
Section~\ref{sec:octmultisection}. Use the two coordinates
at the trivial type and at $i\oplus j$, taking
$1,\phi$ in place of $1,\sqrt5$ when $i\oplus j=4$.
Test also
\[
             \sum sa J_i(\alpha_Y)=8 J_i(\beta)
\]
modulo $64$ by requiring that the minimum
valuation among all terms, if less than six, occur an
even number of times. The precision on $z$ is
$32$ at size two and $16$ at size four.
If $i=2$ require a group passing the leading
coefficient test at three. If $i=3$ require a group
with integral valuation at five. Both follow from
this same equation and integrality of the central
dimensions. When all signatures are characters up
to sign, exactly one group of signature $\pm\chi_i$
is impossible. Indeed this group would be a single
orbit with no repetition, consisting of self-dual
labels, so it contributes a nonzero sum in
\eqref{eq:mfpindicator}. The other orbits contribute
zero as in Section~\ref{sec:octmultibalance}.
One may retain a list if the product of its group
counts of distinct global moments exceeds $10^5$.

The first three columns count integral lifts, initially
and after each matching test. The last column is carried
unchanged from the preceding proposition.
\[
\begin{array}{c|rrr|r}
(i,j)&\text{initial}&\text{local}&\text{global}&\text{other}\\\hline
(2,3)&18484&18484&8092&444\\
(2,7)&53950&53950&47834&2706\\
(3,7)&15292&13468&13276&0
\end{array}
\]
On the $47834$ integral lifts at $(2,7)$ the group
masks on $U_2$ are $60,84$, writing
$\sum_k 2^k$ over the allowed binary modes.
Both have $s=4$, $n=8$ and $b=0$, giving the stated
support information.
For integral lifts the \rankfile{checks/octmultipairwhole.cc}{verifier} keeps three bits per
ordered support, indicating a group of eight, two
groups of four, or another list. For the remaining
lifts it retains the single flag $64$.
\end{proof}

\begin{corollary}\label{cor:octmultipairwhole}
There are at most $233296$ signed lifts on $2238$
projections for $314$ orders and $236$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultipairwhole} restricts the second
list of Corollary~\ref{cor:octmultilosstags}. Count distinct
indices and their images in the union.
\end{proof}
\section{Closing the common support with a loss at five}
\label{sec:octmultilossclose}

\begin{proposition}\label{prop:octmultilossclose}
The denominator-four alternative of
Proposition~\ref{prop:octmultilosspair} is impossible.
There are at most $139708$ signed lifts on $1645$
projections with $259$ orders and $146$ lattices $E$.
Of these, $15248$ admit denominator eight under the
hypotheses of that proposition.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultilossclose.cc}{\nolinkurl{checks/octmultilossclose.cc}} on the $29$
projections of Proposition~\ref{prop:octmultilosstags}.
Take the $2038$ combinations of projection and induction
$x$ column. Use the same local lists as in
Section~\ref{sec:octmultilosstags}, through the matching
of half supports by the two $x$ sums and the unweighted
congruences. We may omit the separate symmetry test.
Require agreement modulo four on $A$ for every local
ratio $\lambda_h$, by Lemma~\ref{lem:octmultimatchmix}.
Only $l=7$ and shapes $3,8$ remain. Both have two
groups of four with stabilizer image generated by $7$.

On shape $3$ use the divisibility test for the companion
seven in Section~\ref{sec:octmultimatchend}. Its proof
uses the valuation $n=4$ on both groups and the action
on $U_2,U_7$, unchanged by $L_5$. Indeed $V$ still fixes
$W_4$ as $H_5=0$.
On both shapes impose the global and mixed ratio
conditions of Section~\ref{sec:octmultimatchmix}, using
$n=8,12$ on shape $8$. In particular impose agreement
modulo four of all the global ratios and of $p_Z/c_Z$
on $A$, and the latter's agreement with the vacuum
value modulo two. Allow codes $(9,9),(9,20),(20,9)$
and $(26,26)$ on both shapes, covering the retained
signature data. The counts of pairs of local half
supports are
\[
\begin{array}{c|c|r|r|r|r}
 l&\text{shape}&\text{initial}&\lambda_h&
       \text{after divisibility}&\text{after matching}\\\hline
 3&0&6560&0&0&0\\
 7&0&11520&0&0&0\\
 7&1&32832&0&0&0\\
 7&2&11520&0&0&0\\
 7&3&594336&594336&324928&0\\
 7&6&31680&0&0&0\\
 7&8&1680&1680&1680&0
\end{array}
\]
This proves the assertion. Retain mask four for the
denominator-eight alternative.
\end{proof}
\section{A difference of eighth rotation coefficients}
\label{sec:octmultihalfsigns}

Continue with the $920$ lifts with $l=7$ in
Proposition~\ref{prop:octmultiexception}. They have
$b_{12}=b_8=b_{120}=1/2$ and all other $b_d=0$.
Use binary indices on $W_k,U_k$. Set
\[
        V=CT_2^8 C^{-1},\quad Q=CT_2^4 C^{-1},
        \qquad U_2=VW_2,\quad U_7=VW_7,\quad U_1=QW_1.
\]
We allow a priori that $U_2,U_7$ are not integral.

\begin{lemma}\label{lem:octmultihalfsigns}
Suppose $v=1$, with the tests of
Section~\ref{sec:octmultisection} on $\Lambda'$
and the induction classes as in
Section~\ref{sec:octmulticlip}.
Suppose also that, on the positions of dyadic twist
one off induction, $U_1$ is integral and
$z_{12},z_8,z_{120}$ are multiples of $32$.
If $U_2$ is not integral, then for every central
dimension $d$,
\[
                  d-\sigma_2(d)\in16\mathcal O ,
\]
where $\sigma_2$ changes the sign of $\sqrt2$ alone.
\end{lemma}
\begin{proof}
We have $U_2\pm U_7$ integral. Indeed use the
character of an induction label with values $f_g$
on induction, and $h\in H=\ker\chi_5$ for which
$v_2(f_0-f_h)<4$, supplied by the test of
Section~\ref{sec:octmultisection}. The input
$e_0-\chi_2(h)e_{A_h}$ is fixed by $V$.
Thus off induction $(f_0-f_h)(U_2+U_7)/8$ is integral
at two. Use rationality and integrality away from two
and translate to get the other sign. At a position $Y$
where $U_2$ is not integral, exactly one of the two
sums is odd.

Use a genuine central object $X$, with dimension $d$
and diagonal character matrix $B$ taking the values
$g(d)$ on induction. The hypothesis on $\Lambda'$,
applied to $\beta$ and $\beta d$, gives
$d-g(d)\in4\mathcal O$ for all $g$. On the completion
$K_2$ the residue field is generated by the residue
of $\phi=(1+\sqrt5)/2$. After adding the unit object
if necessary we may take $d$ of zero residue. Write
\[
        d=d_0+\mathrm i d_1+\sqrt2 d_2
                         +\mathrm i\sqrt2 d_3,
        \qquad d_k\in\Q_2(\sqrt5).
\]
Here $\mathrm i=\sqrt3/\sqrt{-3}$ with the denominator
in the unramified field. Since $2\in H$ in binary
notation, Section~\ref{sec:octmulticlip} gives
$2\sqrt2(d_2+\mathrm i d_3)\in8\mathcal O$. Hence
$d_2,d_3$ are even in the unramified ring. Indeed
the valuation of the sum is at most the lesser
valuation plus $1/2$, using $v_2(1+\mathrm i)=1/2$.
The difference at $\sigma_1$ then gives $d_1$ even,
and the residue gives $d_0$ even. In particular in
the same expansion all nonconstant coefficients
of $d^4$ are multiples of $64$, by the multinomial
formula. The coefficient of $\mathrm i$ in $d^2$
is a multiple of eight.

We use Lemma~\ref{lem:localweighted} at $j=3$ on
$w=(W_0+W_4)/2$ and $w'=(W_0-W_4)/2$. Choose the
compatible roots constant on each dyadic twist, with
root one at one. For $m=2^r$ with $r=1,2,3$, put $D=D_*(8/m)$ and
write $M_{m,k}$ for the coefficient of $\zeta_m^k$ in
\[
 M_m=F_m\big((\kappa^{3-r} B)^{8/m}\big)
     =D^{-1} F_m(B^{8/m})D ,
 \qquad 0\le k<m/2 .
\]
Indeed $X$ is an actual object, so inverse Frobenius
acts on its diagonal of character values by conjugation
by $D^{-1}$, by the Galois formula for $S$.
The signed permutation $D$ commutes with the local
operators and the chosen roots.
Subtract the congruence at $u$ from that at zero in
\eqref{eq:localweighted} and divide by two. For $u=1,3$
we get
\[
 2(M_{8,0}-M_{8,u})\equiv
 M_{2,0}+M_{4,0}-(-1)^{(u-1)/2}M_{4,1}\pmod4 .
\]
The term at one has cancelled. Apply this to $w$.
The inputs to the three $F_m$ are $w$ at eight
and two and $w'$ at four, since $D_*(2)$ interchanges
the two vectors and $D_*(4)$ fixes them. The output
permutations preserve induction and the dyadic twist.

On these inputs the rightmost local rotations
act trivially, as in Section~\ref{sec:octmultisplit}.
On the positions of dyadic twist one off induction,
$F_2(B^4)w$ is divisible by four. To see this,
expand $B^4w$ in the $W_k$. Each coefficient at
$k=1,2,3$ is half the corresponding nonconstant
term in the expansion of $d^4$, and the same
coefficients occur at $k+4$. Only $k=1,2,7$
contribute off induction, and the corresponding
second rotation columns have entries
$\omega_d z_d/(32\sqrt{d_2})$ by
Section~\ref{sec:octmultifour}. The indicated
divisibilities suffice. Likewise $F_4(B^2)w'$ is
divisible by four there. Only $k=1$ contributes,
by the fourth rotation Gram matrix at twist one,
and its column is $\pm U_1$. Its coefficient is
half the conjugate under $\sigma_4$ of the
$\mathrm i$ term of $d^2$, up to sign.

At eight, $R_{8,2}=VC^2$ with $C^2=D_2(-1)$ of binary
image $1$. Thus $R_{8,2}W_2=U_2$ and $R_{8,2}W_7=-U_7$.
Expanding $Bw$ on the four indices $0,1,2,3$ gives
\[
  (F_8(B)w)_Y=
  (U_2-U_7)(Y)\frac{d-\sigma_2(d)}8+
  (U_2+U_7)(Y)\frac{\sigma_1(d-\sigma_2(d))}8 .
\]
Only odd powers of $\zeta_8$ occur. Thus both
coefficients are even by the congruences just
proved. Since precisely one multiplier $U_2\pm U_7$
is odd and the two quotients have equal valuation,
both quotients are even. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:octmultihalfsigns}
Among the $920$ lifts with $l=7$, at most $72$
permit nonintegral $U_2$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultihalfsigns.cc}{\nolinkurl{checks/octmultihalfsigns.cc}}.
On the $128$ lifts to which the earlier proper
support test was applied, integrality already holds.
On the other $792$ check $v=1$ and the lattice and
induction conditions of the lemma. Check the three
divisibilities of $z$ and $64\mid u_{12}$ on the
linear system of Section~\ref{sec:octmultiedge}
with $E'$.

For the nonintegral case recover the order from
$E'$ as in Section~\ref{sec:octmultisplit} and
intersect it with the congruence of the lemma.
This gives an order containing the central dimensions.
Multiply by $\gamma$ as before, and require the
inclusions of $\gamma'$ and all $g(\gamma)$.
They fail on $720$ lifts. The other $72$ are on
eight projections and four original orders.
The output retains all $920$ lifts in the integral
case and adds a bit of value two for the $72$.
\end{proof}
\section{The two groups on the conductor-eight column}
\label{sec:octmultipairnine}

\begin{proposition}\label{prop:octmultipairnine}
In Proposition~\ref{prop:octmultipairwhole} all $47834$
integral lifts with active indices $(2,7)$ are impossible.
The complementary set has $24518$ lifts.
\end{proposition}

\begin{proof}
Use the functions
\[
            f(Y)=p_Y/c_Y,\qquad
            r(Y)=\sigma_1(p_Y)/p_Y
\]
and the coordinates $[i]$ of
Section~\ref{sec:octmultithreefinish}.
Write $H=\ker\chi_5$ with binary index $5$, and put
\[
    \mathcal L(u)=
       \sum_{Y\in\operatorname{supp}U_2}u(Y)
       +16u(A_0)+2\sum_{g\in H}u(A_g).
\]
Indeed $U_2$ has absolute entries one on two groups
of four disjoint from $U_7$. As in
Section~\ref{sec:octmultiscalar}, we have
\[
\begin{split}
  \mathcal L(f)&\equiv0\pmod{32},\qquad
  \mathcal L(f^2)\equiv32 f(A_0)^2\pmod{64},\\
  \mathcal L\big([i](v-1)[j](f-1)\big)&\equiv0\pmod{32}
          \qquad(v=f,r,\quad 0\le i,j\le7).
\end{split}
\]
Use the same vacuum entry as in
Lemma~\ref{lem:octmultipairwhole}, now keeping
the induction terms.

Use \rankfile{checks/octmultipairnine.cc}{\nolinkurl{checks/octmultipairnine.cc}}.
Repeat the local row calculation on $U_2$ in that lemma's
section, with the two groups of valuation eight.
Here $X_8=Y_8=0$. This uses $209$ combinations of
projection and $E'$, with $35$ choices of $E'$.
Only six representative $x$ rows occur in the local
pairs after the moment and norm tests.

For a representative set $z=\alpha_Y/4$, $D_g=32C_{Y,A_g}$.
Use the projective lists for $z$ modulo sixteen as in
Section~\ref{sec:octmultipairwhole} with the same congruence
$z\equiv D_0\bmod2$. The translates contribute
\[
               f_g=g(z)/D_g,\qquad
               r_g=g\big(\sigma_1(z)/z\big).
\]
Use $g=0,1,2,3$ for stabilizer generator $6$ and
$g=0,2,4,6$ for generator $1$. On induction take
$z=\beta$, $D_g=128c_{A_g}$ and all eight indices.

Fix the odd scaling on induction, allowing all odd
multipliers modulo sixteen on the two groups.
Indeed rescaling $f$ by a common odd unit preserves
the tests, using the first moments of the ratios and
$\mathcal L(1)=32$. For the precision observe
that $r,f\equiv1\bmod2$ on all positions in these sums,
by Lemma~\ref{lem:octmulticoordinate}.
Thus the products have sufficient precision.
For the first moment the uncertainty in each entry is
a multiple of sixteen. On each group the changes divided
by sixteen agree modulo two at $g,g+2$: the automorphism
$2$ acts trivially modulo two and
$D_{g+2}\equiv D_g\bmod2$. The induction weights are
even, so the precision suffices. The same argument
applies to squares with twice the precision.
Match the two groups to the induction target,
requiring one group to pass the leading coefficient
test at three. No match occurs.
\end{proof}

\begin{corollary}\label{cor:octmultipairnine}
There are at most $182084$ signed lifts on $2065$
projections for $295$ orders and $213$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultipairwhole} use
Propositions~\ref{prop:octmultilossclose}
and~\ref{prop:octmultipairnine} for the first two lists.
Proposition~\ref{prop:octmultihalfsigns} restricts the
alternatives in the fourth list without excluding any lift.
The four sizes give
\[
                     139708+24518+16938+920=182084 .
\]
Count the images as before.
\end{proof}
\section{The second of two disjoint supports}
\label{sec:octmultidisjoint}

\begin{proposition}\label{prop:octmultidisjoint}
Of the $16938$ lifts with $l=3$ in
Corollary~\ref{cor:octmultiexception}, at most $15802$ can occur.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:octmultirational} and write
$A,B$ for the disjoint supports of $U_2,U_3$.
We treat just the $1944$ lifts with $(32r,32v)=(-14,24)$.
The total bound on $\sum x_5^2$ off induction is
\[
         4\cdot32(28-14)-8\cdot14^2=224.
\]
On $A$ we have $64c_Y\equiv1\bmod2$ and only the
modes $2,3,4,5$ occur. In the power basis of $\zeta_8$
the constant coefficient of $64c_Y$ is $x_5/4$.
Thus $x_5\equiv4\bmod8$ there. The eight positions use
at least $128$, leaving
\[
                         \sum_B x_5^2\le96 .
\]

Use \rankfile{checks/octmultidisjoint.cc}{\nolinkurl{checks/octmultidisjoint.cc}}. On $B$ use
the groups of Section~\ref{sec:octmultisection}, now
oriented by $b=U_3(Y)>0$. The sign on the stabilizer
image is $\chi_3$. Take $s=1,2,4,8$ with $\sum sb^2=8$.
If only mode $3$ is allowed, take copies of a singleton.
In fact all entries, up to sign, then agree on the group.
Use the functional
\[
 \mathcal L_3(f)=16f(A_0)+2\sum_{g\in H}f(A_g)
                          +\sum_{Y\in B}U_3(Y)^2f(Y).
\]
The proof of Lemma~\ref{lem:octmultiadjoint} applies
with $2,3$ interchanged as binary subscripts, choosing
the other sign in the input. In particular the two
families of Lemma~\ref{lem:octmultisection} now give
the same congruences on $B$ with weights $b^2$.

Use the tightened lattice $E'$ as in
Section~\ref{sec:octmultiscalar}. Enumerate the seven
$x$ coordinates by the row equations modulo $8192$,
with $u_8=0$ and $u_{24}=64b$. Require the two valuations
$n$ to agree, $n<4(4+v_2(b))$ and the local ratios
$\lambda_h$ to be one modulo two, by
Lemma~\ref{lem:octmulticoordinate} on the vacuum column.
Here $X_{24}=0$, so use
\[
       s x_{24}^2\le(8-sb^2)512,\qquad \sum sbx_{24}=0
\]
as in Section~\ref{sec:octmultisection}. Join two
halves of weight four, allowing also a single group
of weight eight, and test the local moments as in
Section~\ref{sec:octmultipartial}, reducing the eight
combinations modulo $64$.

Restore the seven lower coordinates and subtract the
five Gram contributions as in Section~\ref{sec:octmultiadjoint}.
Here $Y_8=-1/2$ gives $z_8=0$ on $B$. When $sb^2=8$,
$z_{24}=-64bY_{24}$ by the Gram equality, and
$32Y_{24}$ is $0$ or $\pm16$. Use the three rotations
of Section~\ref{sec:octmultithreegram} with the weights
of $\mathcal L_3$. At eight the entries multiplied by
$128$ are now $16b\chi_3(g)$ on a representative
against $A_g$ and
$16(8[g=0]-\chi_2(g)-\chi_3(g))$ on the vacuum row.
The adjoint functions are even on induction, hence on
$B$ by Lemma~\ref{lem:octmulticoordinate}. Test their
first moments, squares and products with the shifted
local ratios for $h=1,2,4$ by eight integral linear
combinations as in that section.

For a single group of size eight with $n\ge8$ we
may stop here. Otherwise, for lists reaching the
following test, all groups have $s\ge2$. Use the
projective sections on $\alpha_Y=\rho^n z$ and on
$\beta$ as in Section~\ref{sec:octmultisection}.
On the induction classes check the trivial binary
product of Section~\ref{sec:octmultiscale}. By its
proof at least one group on $B$ has integral valuation
at five. Require also
\[
                \sum sb J_3(\alpha_Y)
                         \equiv8J_3(\beta)\pmod{64}
\]
by the vacuum equation for $U_3$, where
$J_3=4[\sqrt6]$. On each group use eight combinations
of the global moments of Section~\ref{sec:octmultisection},
the contribution of an entry $F$ being $sb^2J_0(F)/4$.
On the same choices impose the mixed moments of
Section~\ref{sec:octmultiscalar} with $\mathcal L_3$
in place of $\mathcal L$. At translate $g$ use
\[
          f_g=\frac{g(\rho^nz)}{128 C_{Y,A_g}},
          \qquad r_g=\frac{(g\sigma_1)(\rho^nz)}{g(\rho^nz)} .
\]
Use the common division of Section~\ref{sec:octmultimatchmix}.
Require $f_g\equiv1\bmod2$ by the vacuum column test.

Use precision $32$ on $z$ at $s=2$ and when $s=4$
with stabilizer image generated by $2$. Otherwise
take precision $16$, also on induction. At precision
$16$ take the group representatives in pairs $g,g+2$.
For $s=4$ use $\{0,2,4,6\}$ for stabilizer generator
$1$ or $3$ and $\{0,1,2,3\}$ for generators $4,5,6,7$.
Normalize the odd multiplier on induction and vary the others at
the indicated precisions. These suffice for the
radical sum by the factors $s$ and for the global
moments since $J_0$ is even on the integer ring.
For the mixed moments both $f_g,r_g$ are one modulo
two. A change by $16\delta$ in $z$ on a group at
precision sixteen therefore changes $f_g$ by
$16g(\delta/z)$ modulo $32$. These changes cancel
in pairs at $g,g+2$ since $\sigma_2$ is trivial
modulo two and these cosets are distinct. For the
square use the extra bit from squaring. The two
factors in each coordinate product are even, and the
induction weights are even.

On eight lattices $E'$ and $22$ initial systems the
last joint test excludes $1136$ lifts, leaving $808$
of those tested. This proves the proposition.
\end{proof}

\begin{corollary}\label{cor:octmultidisjoint}
There are at most $180948$ signed lifts on $2063$
projections for $295$ orders and $213$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultidisjoint} restricts the third
list of Corollary~\ref{cor:octmultipairnine}. Count the
images on the union of the four lists.
\end{proof}
\section{The integral first column with companion seven}
\label{sec:octmultiintegralpair}

\begin{proposition}\label{prop:octmultiintegralpair}
Among the $920$ lifts at $l=7$ of
Proposition~\ref{prop:octmultihalfsigns} none permits
integral $U_2$. Thus only the $72$ lifts specified
there can occur.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultiintegralpair.cc}{\nolinkurl{checks/octmultiintegralpair.cc}}.
Assume $U_2$ is integral throughout. Then so is $U_7$
by the first paragraph of the proof of
Lemma~\ref{lem:octmultihalfsigns}, which uses just the
test on induction. Use the lattices $E'$ of
Section~\ref{sec:octmulticlip} without the additional
congruence in the nonintegral case. That section
already excludes the regular group of eight on
$U_2$ on these lifts, independently of any
evenness test on smaller groups.

Repeat the proper support test there and the row
tests of Section~\ref{sec:octmultiadjoint}. Again
one obtains $s=2,4$ and $a=1$ on all the groups.
Add the following local test. For
\[
        f_h(Z)=C_{Z,A_h}/c_Z-\chi_4(h)
\]
on the vacuum block use the four coordinate maps
in the power basis at $\zeta_8$, extended as in
Section~\ref{sec:octmultithreefinish}. For any two
such maps $u,v$ and indices $h,k$ require
\[
             \sum_{Z\ \mathrm{off\ induction}}
             U_2(Z)(U_2+U_7)(Z)\,u(f_h(Z))\,v(f_k(Z))
                                   \equiv0\bmod32 .
\]
Indeed use $\mathcal L$ of Lemma~\ref{lem:octmultiadjoint}
with Lemma~\ref{lem:octmulticoordinate}. On induction
both factors are divisible by four by
Lemma~\ref{lem:octmultisection}, so the induction
terms vanish.

After the row tests every group has $n=8$ or $12$.
On a representative require
\[
               z=\alpha_Y/2^{n/4}
                    \equiv 128 c_Y/2^{n/4}\pmod2
\]
by the same ratio argument as in
Section~\ref{sec:octmulticoordtest}. Here
$\beta\equiv128c_0\equiv1\bmod2$ is checked as
part of the calculation. Use the global moments
of Section~\ref{sec:octmultisection} and the test
at three on the restricted projective lists.
Also keep the valuation of each summand in
\[
                \sum_{\rm groups}s\,2^{n/4}J_2(z)
                         \equiv8J_2(\beta)\pmod{128},
\]
capped at seven. For a pair of summands of equal
valuation allow any larger valuation for their sum,
and otherwise take the minimum. These tests use
precision $32$ for $s=2$, $16$ for $s=4$, as before.
One may interchange the order of testing a list of
types and its lower rotation rows.

There remain $464$ lifts and only two groups of four,
both with stabilizer image generated by $6$, $b=0$
and $z\equiv1\bmod2$, one with $n=8$ and one with
$n=12$. Use exactly the mixed moments and radical
equation of Section~\ref{sec:octmultiscalar}, taking
$H=\ker\chi_5$ in the induction weights of
$\mathcal L$. The weights on the representatives
$g=0,1,2,3$ are all one, and the same argument applies
to the precision at sixteen. No lift passes.
\end{proof}
\section{The first support with a loss at five}
\label{sec:octmultilossadj}

\begin{proposition}\label{prop:octmultilossadj}
Of the $15248$ lifts at denominator eight in
Section~\ref{sec:octmultilossclose}, at most $912$ can occur,
all with $l=3$ and disjoint supports.
On $U_2$ there are two groups of four with absolute
entries one, stabilizer image generated by $6$, and $n=4$.
Their codes are $(4,13)$ or $(13,13)$ up to order.
In all there are at most $125372$ signed lifts on $1581$
projections, with $251$ orders and $123$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultilossadj.cc}{\nolinkurl{checks/octmultilossadj.cc}}.
Repeat the proper support calculation of
Section~\ref{sec:octmultilosspair} on $E'$.
There are $27$ lattices and $50$ initial row systems.
In particular the hypotheses at the beginning of the proof of
Proposition~\ref{prop:octmultisection} hold here.
On the groups on $U_2$ restore the $x$ coordinates as in
Section~\ref{sec:octmultipartial}. Use the saturation
equations there and the modifications at five of
Section~\ref{sec:octmultilosspair}. Keep the bound by the
available square sum on each mode. Here
\[
        L_5=1/8,\qquad t=(1-L_5+v)/2,\qquad N_5=3/4 .
\]

Apply Lemma~\ref{lem:octmultirational} when the supports
are disjoint, taking $Y$ successively on the first support.
Its proof uses only the two active modes at eight,
unchanged by $L_5$. Test that the three nonconstant
coordinates in the power basis of $\zeta_8$ vanish modulo
$32$ in
\[
 16C_{Y,0}/c_0+2\sum_{g\in H}C_{Y,A_g}/c_{A_g}.
\]
For normalized pairs of four as in
Section~\ref{sec:octmulticoordtest}, use the global
matches and radical test there. For $l=3$ impose
also the mixed moments of Section~\ref{sec:octmultiscalar}
on the same type of pair. Check $128c_0\equiv\beta\equiv1$
modulo two as in those sections. Keep the other lists.

Now use the remaining mixed sum on the companion mode
as in Section~\ref{sec:octmultipartial}, by
Cauchy--Schwarz. Restore the lower coordinates and
apply the tests of Section~\ref{sec:octmultiadjoint}.
The only extra coordinate is $u_5$. Restore it first
with $s u_5^2\le8192$, using the full Gram matrix
of Section~\ref{sec:octmultifiveblocks} at five.
The strict valuation test at four uses the entries
\[
 \frac{\chi_1(g)u_{12}+\chi_5(g)u_{60}+2\chi_4(g)u_5}{4}
                      \quad(g\in G)
\]
on scale $128$, up to relabeling by $g\mapsto g+1$ in
the binary group to interchange $R_4$ and $Q$.
At the vacuum the constant and conductor five now give
$16(1+N_5)=28$ in place of $32$, with the same nonunit
test. The second rotation uses the same coordinates
and eight linear combinations as before.

Here are the counts, with the middle column just before
the last paragraph.
\[
\begin{array}{c|rrr}
 l&\text{input}&\text{upper coordinates}&
                \text{all coordinates}\\\hline
 3&5056&4430&912\\
 7&10192&8160&0
\end{array}
\]
All final lists are normalized pairs of the asserted
types. Keep the other $124460$ lifts unchanged.
\end{proof}
\section{Removing the fourth rotation at five}
\label{sec:octmultilossq}

\begin{proposition}\label{prop:octmultilossq}
The two half masses of Section~\ref{sec:octmultilosspair}
are impossible under its hypotheses.
The complementary set has $124460$ signed lifts on $1571$ projections,
with $251$ orders and $117$ lattices $E$.
\end{proposition}

\begin{proof}
Use the $912$ lifts of Proposition~\ref{prop:octmultilossadj}.
Take $e_i=W_i/\sqrt8$ and $P_i=\widehat p_i$ in binary
notation. Write $B_i=\mathbb E_i((P')^2/d_i)$ for
the endpoint bound on the squared norm of the compression
of $S e_i$ to full twist one, as in
Section~\ref{sec:octmultianglesgram}, with the modification
at five of Section~\ref{sec:octmultilosstags}.
By the signed estimate of Section~\ref{sec:octmultimatchangle}
on $U_2$ alone,
\[
 -P_2\le\sum_i\sqrt{c_i}\sqrt{B_i-P_i^2}.
\]
The weights are $c_5=1$ for signatures $5,5$,
and $c_4=c_5=1/2$ for signatures $4,5$, with
all other weights zero. The proof uses just the two
groups of four on $U_2$. Indeed at each representative
$Y$ we use
$|\sum_g\chi_2(g)g(p_Y)|\le|\sum_g\chi_i(g)g(p_Y)|$
for its signature $i$. This needs no unit hypothesis
at two. Multiply by the group size divided by eight,
sum, and use the vacuum entry of $SU_2=T_2^8 SW_2$.

For signatures $4,5$ and $t=v=7/8$, $r=-7/16$,
we can improve this to
\[
 -P_2-\epsilon P_4/7\le
  \sqrt{5/14}\sqrt{B_4-8P_4^2/7}
       +\sqrt{1/2}\sqrt{B_5-P_5^2}
\]
for some $\epsilon\in\{1,-1\}$.
Indeed take $Q=CT_2^4 C^{-1}$ and
$T=Qe_4-3e_4/4$. This vector lies on full twist
one off induction. It has squared norm $7/16$ and
$\langle T,S e_4\rangle=P_4/4$, since
$SQ=T_2^4 S$. The Gram matrix at five gives
$u_5=-4x_5$ and $\sum x_5^2=224$ over all
off-induction rows at dyadic twist one.
On the group of signature $4$ we have
$64c_Y\equiv1\bmod2$ at the chosen representative,
by the normalization test of
Proposition~\ref{prop:octmultilossadj}.
The constant coefficient of $64c_Y$ in the
power basis of $\zeta_8$ is $x_5/4$.
Since $4x_5^2\le224$, it follows that $|x_5|=4$.

On this group the signing vector $w$ used to
bound the contribution to $-P_2$ has entries
of absolute value $1/\sqrt8$, with the translation
signs of $W_4$. Explicitly the signed $2$-coefficient
on the group is bounded in absolute value by the
absolute $4$-coefficient, since the sign of $p_Y$
on translates is $\chi_4$ up to orientation.
Thus the bound is $|\langle w,S e_4\rangle|$.
We have $|\langle w,T\rangle|=4\cdot16/(8\cdot32)=1/4$.
Removing the $T$ projection from $w$ leaves squared
norm $1/2-1/7=5/14$. Removing it and the $e_4$
projection from the compressed $S e_4$ leaves
squared norm at most $B_4-8P_4^2/7$.
The removed contribution is $\pm P_4/7$.
This proves the improvement by Cauchy--Schwarz.

Use \rankfile{checks/octmultilossq.py}{\nolinkurl{checks/octmultilossq.py}} with the
$13$ rows of \rankfile{checks/octmultilossq.txt}{\nolinkurl{checks/octmultilossq.txt}}.
They cover the six profiles on ten projections, using
both signs of the improvement on the indicated profile.
Each row gives the profile at scale $256$ as in
Section~\ref{sec:octmultilosstags}, the first signature
index, and $\epsilon$ or zero for the first estimate.
Then come $x_0,y_0,z_*$ and the number of intervals.
Give the upper endpoint, $x,y,h,u$, the seven tangencies
and $\lambda_i,a_i$ by increasing index of positive weight.
Use the same scale $10^7$ and energy checks as in that
section. In the improved case take $c_4=5/14$ and
replace $B_4-P_4^2$ by $B_4-8P_4^2/7$. Thus the
right side after multiplication by $u\ge0$ is bounded by
\[
    \sum_{c_i>0}\left(
       \lambda_i\left(B_i+m_i(a_i^2-2a_i P_i)\right)
                +\frac{c_i u^2}{4\lambda_i}\right),
\]
with $m_4=8/7$ in that case and all other factors one.
The checks use strict inequalities on the full energy
interval. Keeping the remaining projections gives
the stated counts.
\end{proof}
\section{One group missing both odd blocks}
\label{sec:octmultidisjointangle}

\begin{proposition}\label{prop:octmultidisjointangle}
At most $12468$ of the $15802$ lifts of
Proposition~\ref{prop:octmultidisjoint} can occur.
On $9240$ of these only the signature indices $4,5$
are possible on the first support.
\end{proposition}
\begin{proof}
By Propositions~\ref{prop:octmultiscalar} and
\ref{prop:octmultirational} the codes on the two groups
of four on $U_2$ are $4,13$ or $13,13$ up to order.
In the former case the first group misses every
geometric block containing an induction label at
three, and likewise at five.

Indeed take the projective classes of $\beta$ and
of $z=\alpha_Y/2$ on that group as in
Section~\ref{sec:octmultiscalar}. Both are one modulo
two. The two odd residues of Section~\ref{sec:octmultisix}
are thus available directly, up to scalar. On the
$13$ lattices $E'$ use
\rankfile{checks/octmultidisjointangle.cc}{\nolinkurl{checks/octmultidisjointangle.cc}}, which
tests $1664$ entries on each side, counting repetitions.
The valuation at three is integral for $\beta$ and
half-integral but not integral for $z$, excluding
contact by inertia. At five both valuations are
integral. After scaling to units the fifteenth powers
modulo five are supported just on $\sqrt6$ for $\beta$
and just on $\sqrt2$ for $z$. These cannot agree up
to translation and scalar. This excludes contact by
the argument of Section~\ref{sec:octmultifiveodd}.

Take the notation of Section~\ref{sec:octmultimatchangle}.
For $4,13$ use the bound
\[
 -uP_2\le\sum_{i=4,5}
 \left(\lambda_i\mathbb E_i\left[
       (P'/\sqrt{d_i}-L_i)^2\right]
             +\frac{u^2}{8\lambda_i}\right),
 \qquad
 L_4=a_4+b_4j'+c_4k'+d'_4s,\qquad L_5=a_5 .
\]
Here $j',k'$ are the two coordinates at three and
$s$ is the normalized Weyl coordinate at five.
Indeed as in Section~\ref{sec:octmultilossq} use
the two signing vectors of squared norm $1/2$.
On the group of signature index four, the images
of $e_4$ by the three odd operators in $L_4$ vanish
by the block property, as in
Section~\ref{sec:octmultianglesgram}. We may therefore
subtract all three images along with $e_4$ before
applying the Gram bound and completing the square.
For $13,13$ use the original estimate with $c_5=1$
and just the constant subtraction.

In \rankfile{checks/octmultidisjointangle.py}{\nolinkurl{checks/octmultidisjointangle.py}} we check
$48$ certificates. They are the rows of
\rankfile{checks/octmultidisjointangle.txt}{\nolinkurl{checks/octmultidisjointangle.txt}}.
Each gives the seventeen parameters at scale $256$,
the first signature index, then $x_0,y_0,z_*$ and the
number of intervals as in Section~\ref{sec:octmultimatchangle}.
At each interval give the upper endpoint, $x,y,h,u$,
the seven tangencies, then for index four when used
give $\lambda_4,a_4,b_4,c_4,d'_4$, and finally
$\lambda_5,a_5$. The scale is $10^7$.
The exact inequalities exclude both alternatives on
$3334$ lifts and just the second on $9240$.
The two bits in the output correspond to the two
alternatives in the order used here.
\end{proof}

\begin{corollary}\label{cor:octmultidisjointangle}
There are at most $161518$ signed lifts on $1938$
projections for $290$ orders and $193$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultidisjoint} use
Propositions~\ref{prop:octmultilossq},
\ref{prop:octmultidisjointangle} and
\ref{prop:octmultiintegralpair} on the first, third
and fourth lists. The disjoint union has size
\[
                     124460+24518+12468+72=161518 .
\]
Count the images on the union.
\end{proof}
\section{Weighted mixed powers on the two remaining pairs}
\label{sec:octmultipairmixed}

\begin{proposition}\label{prop:octmultipairmixed}
At most $15974$ lifts of
Proposition~\ref{prop:octmultipairnine} can occur. The integral cases contribute
$2476$ with active indices $(2,3)$ and
$10348$ with active indices $(3,7)$.
\end{proposition}

\begin{proof}
Take the integral cases in either order $(i,j)$.
With $H=\ker(\chi_i\chi_j)$ write
\[
   \mathcal L_i(u)=L_i(u)+16u(A_0)
                         +2\sum_{g\in H}u(A_g).
\]
Put $f(Y)=p_Y/c_Y$. As in
Section~\ref{sec:octmultipairnine} use
\[
 \mathcal L_i(f)\equiv0\pmod{32},\qquad
 \mathcal L_i(f^2)\equiv32f(A_0)^2\pmod{64}.
\]
Also require $\mathcal L_i(u)\equiv0\pmod{32}$
for integral coordinate forms in $f$ and the functions
\[
 R_h(Y)=h(p_Y)/p_Y-1,\qquad
 D_h(Y)=C_{Y,A_h}/c_Y-1,
\]
and for products of two such forms. This again follows
from the entry calculation in
Lemma~\ref{lem:octmultipairwhole} and
Lemma~\ref{lem:octmulticoordinate}.

Use \rankfile{checks/octmultipairmixed.cc}{\nolinkurl{checks/octmultipairmixed.cc}}.
Repeat Section~\ref{sec:octmultipairwhole} through
the two lists of permitted group types. For each
list restore its local $x$ rows subject to the same
moments and squared bounds. For all groups that
occur, $s=2,4,8$ and $4\mid n$. For $s=2$ one has
$n\ge4$ and the mask consists of $i,4$. For $s=4$
the stabilizer generator differs from $2$.
Thus the chosen translates can be paired as $g,g+2$.

Take $z=\alpha_Y/2^{n/4}$, $d_g=C_g/2^{n/4}$
in the notation of Section~\ref{sec:octmultipairwhole}.
Use the projective sections for $z$ modulo sixteen
as there, with $z\equiv d_0\bmod2$ and $z$ fixed
modulo two by $G$. The three functions on the
translates have values
\[
  g(z)/d_g,\qquad g\big(h(z)/z\big)-1,\qquad
  d_{g+h}/d_g-1.
\]
On induction take $z=\beta$ and $d_g=128c_{A_g}$.
The off-induction weights $a(a+b\chi_{i\oplus j}(g))$
agree modulo two on a pair of translates. Thus the
precision argument of Section~\ref{sec:octmultipairnine}
still applies. In particular changing $z$ by a multiple
of sixteen changes the first two functions modulo
thirty-two by equal amounts on the two translates.
Test sixteen fixed choices of the linear forms and
products for each of the five patterns
\[
       R,\quad D,\quad (R+D)f,\quad ff,\quad R(D+R),
\]
where each letter stands for a coordinate form in
the indicated family. All tests are homogeneous under
a common odd scaling of $z$ and $\beta$. Fix this
scaling on induction and use all odd multipliers
modulo sixteen on each group.

Use $\sum sa J_i(\alpha_Y)=8J_i(\beta)$ modulo
$64$, or modulo $128$ for a group of eight.
Indeed $4\mid sa2^{n/4}$ for each group.
Carry the leading and signature tests of
Section~\ref{sec:octmultipairwhole} with these
moments, again matching the two lists of partial
cost four or testing a single group of cost eight.
Require a solution separately on both ordered
supports, keeping the same flags for the shapes
still permitted. The other $3150$ lifts pass unchanged.
\end{proof}

\begin{corollary}\label{cor:octmultipairmixed}
There are at most $152974$ signed lifts on $1901$
projections for $290$ orders and $192$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the second list of
Corollary~\ref{cor:octmultidisjointangle}. Count the images
on the union of the four lists.
\end{proof}
\section{A mod-four test from three weighted moments}
\label{sec:octmultimodfour}

\begin{lemma}\label{lem:octmultimodfour}
Let $\mathcal O$ be the integer ring of a finite extension
of $\Q_2$. On two disjoint finite sets $S,I$, let
$f$ take values in $\mathcal O$ with
\[
             f\equiv c\pmod2\ \text{on }S,\qquad
             f\equiv c\pmod4\ \text{on }I .
\]
Take integral weights $w_Y$ on $S\cup I$, even on $I$.
For each $\Z_2$-linear coordinate $\ell$ on $\mathcal O$
put $t=\ell(f-c)$. Suppose
\[
           \sum_{Y\in S\cup I}w_Y t(Y)^k\equiv0\pmod{32}
                                      \qquad(k=1,2,3).
\]
Then for each $\ell$ the total weight on $S$ with
$t(Y)\equiv2\bmod4$ is divisible by eight.
In particular if $w_Y>0$ on $S$ and
$\sum_{Y\in S}w_Y\le8$, the values of $f$ on $S$
agree modulo four. For a strict inequality they
all agree with $c$ modulo four.
\end{lemma}
\begin{proof}
Put $m=t/2$. Removing $I$ and dividing by $2^k$ gives
\[
 \sum_S w_Y m(Y)\equiv\sum_S w_Y m(Y)^3\equiv0\pmod4,
 \qquad \sum_S w_Y m(Y)^2\equiv0\pmod8 .
\]
For $x\in\Z_2$ one has
\[
         x^2+2(x-x^3)\equiv\mathbf 1_{x\text{ odd}}\pmod8,
\]
as is seen on the four classes modulo four.
This proves the weight assertion. In the positive
case each coordinate therefore has constant parity
after division by two, giving the result.
\end{proof}

For instance, in Section~\ref{sec:octmultipairmixed} take
$I$ to be induction and suppose the two systems of
off-induction weights
\[
               w_Y^\pm=U_i(Y)(U_i(Y)\pm U_j(Y))
\]
are nonnegative integers. Each has sum eight.
For $f$ as in Lemma~\ref{lem:octmulticoordinate},
assume its induction values agree modulo four.
Then $f$ is constant modulo four on the positive
support of either weight. Indeed put $c=f(A_0)$.
A position of positive weight occurs in $Ve_0$
for the plus sign or $Ve_{A_e}$ for the minus sign,
where $e\notin H$. Each such column also meets
induction, giving the required congruence modulo two.

For the moments apply Lemma~\ref{lem:octmulticoordinate}
to $t^k$. Evaluate $32V\operatorname{diag}(t^k)V$
on $e_0+\chi_i(e)e_{A_e}$, taking the vacuum entry or
$\chi_i(e)$ times the entry at $A_e$ respectively.
As in Lemma~\ref{lem:octmultipairwhole} the weights
are $w^\pm$ off induction and even on induction.
If the two positive supports meet, their union is
the support of $U_i$, so the congruence holds throughout
this support.%

\section{Seven real bounds at valuation seven}
\label{sec:octmultisevenrows}

\begin{proposition}\label{prop:octmultisevenrows}
At most $121024$ signed lifts of Proposition~\ref{prop:octmultilossq}
can occur, on $1514$ projections
with $242$ orders and $117$ lattices $E$.
\end{proposition}

\begin{proof}
Take $L_5=L_{12}=L_{60}=0$ with $a_d+b_d=1$ at each even conductor. We use seven further
instances of the pure bound of
Section~\ref{sec:octmultilight}. The rows of
\rankfile{checks/octmultisevenrows.txt}{\nolinkurl{checks/octmultisevenrows.txt}} give first the
profile on scale $256$ in the order
\[
 t,\quad (a_d,b_d)_{d=12,60,8,40,24,120},
 \quad Y_8,v,X_8,r.
\]
Read the rest on scale $10^7$ as
$x_0,y_0,z_*,x,y,t',r_1,\ldots,r_7$.
Use $x_0,y_0,1$ and zero tangencies to obtain
$z_0>z_*$. Use the last ten entries for the lower
bound on $E_*+t'z_0$, comparing at $z_*$ and $1/7$.
The checks in \rankfile{checks/octmultisevenrows.py}{\nolinkurl{checks/octmultisevenrows.py}}
remove respectively
\[
 1116,\ 648,\ 168,\ 304,\ 100,\ 12,\ 1088
\]
signed lifts, leaving the stated bounds.
\end{proof}

\begin{corollary}\label{cor:octmultisevenrows}
There are at most $149538$ signed lifts on $1844$
projections for $281$ orders and $192$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the first list of
Corollary~\ref{cor:octmultipairmixed}. Count images on the union.
\end{proof}
\section{Local ratios on the second support}
\label{sec:octmultiflat}

\begin{proposition}\label{prop:octmultiflat}
At most $11920$ lifts of
Proposition~\ref{prop:octmultidisjointangle} can occur.
\end{proposition}
\begin{proof}
In the notation of Section~\ref{sec:octmultidisjoint}
the $808$ remaining lifts with $(32r,32v)=(-14,24)$
suffice for the new test. Put $P_g=128c_{A_g}$.
On these lifts $P_0$ is a unit at two and
$P_g\equiv\chi_4(g)P_0\bmod4$ by direct substitution.
In particular $\lambda_h$ is congruent to $\chi_4(h)$
modulo four on induction.

We claim that $\lambda_h$ is constant modulo four on
$B=\operatorname{supp}U_3$. Take
$t=\ell(\lambda_h-\chi_4(h))$ as in
Lemma~\ref{lem:octmultimodfour}. The vacuum column
of $V$ meets every position of $B$ as well as the
vacuum, so $t$ is even on $B$ by
Lemma~\ref{lem:octmulticoordinate}. By the product
assertion there, $\mathcal L_3(t^k)$ is divisible by
$32$ for $k=1,2,3$. Indeed this is $32$ times the
vacuum entry of
$V\operatorname{diag}(t^k)V(e_0-e_{A_1})$.
The weights on induction are even. On $B$ the weights
are $U_3(Y)^2$, positive with sum eight, so
Lemma~\ref{lem:octmultimodfour} gives the claim.

Repeat the test of Section~\ref{sec:octmultidisjoint}
with \rankfile{checks/octmultiflat.cc}{\nolinkurl{checks/octmultiflat.cc}}. On each
proposed list for $B$ take a representative $Y$ of
each group and write $p_g=128C_{Y,A_g}$. For each
$h=1,2,4$ require all $p_{g+h}/p_g$ to agree
modulo four as $g$ and the group vary. These are
the values of $\lambda_h$ on the translates, since
the two signs cancel. Compute each quotient after
dividing numerator and denominator by their common
power of $1-\zeta_8$. The test on the seven lattices
$E'$ and twenty initial systems retains $260$ lifts,
giving $12468-808+260=11920$.
\end{proof}

\begin{corollary}\label{cor:octmultiflat}
There are at most $148990$ signed lifts on $1830$
projections for $281$ orders and $192$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the third list of
Corollary~\ref{cor:octmultisevenrows}. The four disjoint
lists have total size
\[
                121024+15974+11920+72=148990 .
\]
Count images on the union.
\end{proof}
\section{The shape of the nonintegral first column}
\label{sec:octmultihalfrow}

\begin{proposition}\label{prop:octmultihalfrow}
For the $72$ lifts of Proposition~\ref{prop:octmultiintegralpair}
only $18$ can occur. On the support of $U_2$, using
the orientation of Section~\ref{sec:octmultisection}, the
only possible groups are
\[
\begin{array}{c|rrrrrrr}
 &s&2a&2b&h&n&x_{60}&x_5\\\hline
 D&4&2&0&6&8&-32&-8\\
 B,C'&8&1&1&0&8&0&-8 .
\end{array}
\]
Here $B,C'$ denote two groups of eight, possibly two
copies in the same orbit. The remaining five $x$ entries
are zero. The stabilizer image on $D$ is generated by $6$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultihalfrow.cc}{\nolinkurl{checks/octmultihalfrow.cc}}.
We continue with $l=7$, $H=\ker\chi_5$, $V=CT_2^8C^{-1}$.
Set $A=2a$, $B_0=2b$ on each group.
By Section~\ref{sec:octmultihalfsigns} these are integers of
the same parity, and both are odd on at least one group.

Use the tighter order and lattice obtained at the end of
Section~\ref{sec:octmultihalfsigns}. The checks of
Section~\ref{sec:octmultisection} apply to this lattice.
Take either family $f_h$ of Lemma~\ref{lem:octmultisection}.
Use the integral coordinates in the power basis
of $\zeta_8$ for the local ratios and the integral basis
of $K$ for the global ratios, extending to a common
ring of integers as in Section~\ref{sec:octmultithreefinish}.
On induction every coordinate of $f_h$ is divisible by
four, and its sum on $H$ by sixteen.
Every position of $U_2$ shares a nonzero column of $V$
with an induction label, since $U_2=VW_2$ and
$V_{A_g,A_g}=3/4$. Hence all these coordinates on the
support of $U_2$ are even by
Lemma~\ref{lem:octmulticoordinate}.

Write $P,Q$ for any two of the coordinates divided by
two. On translates $g$ of the group representatives put
$w_g=A(A+B_0\chi_5(g))/2$. Then
\[
      \sum w_gP\equiv0\pmod{32},\qquad
      \sum w_gPQ\equiv0\pmod{16},\qquad
      \sum w_gP^3\equiv0\pmod8 ,
\]
summing over all the positions on $U_2$.
Indeed $w_g=2m_Y$ in Lemma~\ref{lem:octmultiadjoint}.
Apply its functional $\mathcal L$ to $2P,4PQ,8P^3$.
The values are divisible by $32$ by
Lemma~\ref{lem:octmulticoordinate} and the induction
terms vanish modulo $32$.

There must be a nonzero $x_d$ on this support with
$\chi_k(5)=1$ for the binary index $k$ of $d$.
To see this, take $F$ the coordinate at $\mathrm i$
of the local $f_5$, and put
\[
  \delta_i=F(A_i)-\tfrac14\sum_{g\in H}F(A_{i+g})
                 \qquad(i=0,1).
\]
Check directly on induction that $\delta_0,\delta_1$
are both four modulo eight. If all the indicated
$x_d$ vanish then $C_{Y,A_5}=-c_Y$ on the support,
so $F$ vanishes there.
Apply $V\operatorname{diag}(F)V$ to $e_0+e_{A_1}$.
As $V(e_0+e_{A_1})=e_0+e_{A_1}+(U_2-W_2)/4$,
the off-induction entries are
\[
      \frac{(U_2+U_7)\delta_0+(U_2-U_7)\delta_1}{8}.
\]
On a nonintegral position just one of $U_2\pm U_7$
is odd, contradicting integrality.

Here are the enumeration details.
Require $\sum sA^2=32$, $\sum sB_0^2\le32$,
omitting a group exhausting either budget with
even $A$. For $s=1$ necessarily $B_0=0$.
Thus $A,B_0\le4$. For $s=2$ with just the single
nonconstant mode $2$ allowed, we may count two
identical groups at $s=1$. Use the row equations of
Section~\ref{sec:octmultisection} with
$u_8=32A$, $u_{120}=32B_0$, allowing also $s=8$
with trivial stabilizer image. The valuation bound
is $n<4(3+v_2(A\pm B_0))$ for each nonzero
combination. The squared budgets on $x_d$ off
induction in order $12,60,8,40,24,120,5$ are bounded
by
\[
                    4096,7680,4096,8192,8192,4096,2016.
\]
Indeed in the Gram matrices of Section~\ref{sec:octmultiadjoint}
we have $v=1$, $32r=-10,-14$, $32|X_{60}|=8,24$
and $X_8=X_{120}=0$. Require $\sum sAx_8=0$, using
also Cauchy--Schwarz on its remainder as there, and
\[
    (\sum sB_0 x_{120})^2
       \le(32-\sum sB_0^2)(4096-\sum s x_{120}^2).
\]
Take only one representative under translation and
reorientation, and test evenness of the local
coordinates. There remain $s>1$ and costs
$sA^2\in\{4,8,16\}$. Thus the list can be partitioned
at cost sixteen. Join two such parts using the
$x_8$ equation and twelve fixed linear combinations of
the local coordinate congruences above, also imposing
the nonvanishing just proved.

At this point every group has $4\mid n$ and
$128c_Y/2^{n/4}\equiv1\bmod2$. The same congruence
holds for $z=\alpha_Y/2^{n/4}$ since
$128c_0\equiv\beta\equiv1\bmod2$, by the calculation
on induction and Lemma~\ref{lem:octmulticoordinate}
on $p_Y/c_Y$.
Use the projective lists for $z$ at sixteen as in
Section~\ref{sec:octmultisection}, imposing the
coefficient test at three on at least one term.
For $h=1,2,4,5$ use eight linear combinations of
the first two coordinate congruences modulo sixteen
with the global ratios. Precision sixteen before
division by two suffices. Indeed the chosen sets of
translates are stable under $g\mapsto g+2$, as checked,
and the two weights in each pair agree.
Compute $h(z)/z-\chi_4(h)$ modulo sixteen and use
the same lift on each translate, acting by $g$ before
taking coordinates. An ambiguity adds eight times a
coordinate of $g(t)$ to $P$ for $t$ integral.
The action of $2$ is trivial modulo two on the
integral basis, and also the two values of $P$ in
each pair agree modulo two since $z\equiv1\bmod2$.
This proves the asserted precision.

Finally impose
\[
           \sum cJ_2(z)\equiv8J_2(\beta)\equiv64
                   \pmod{128},\qquad
           c=(sA/2)2^{n/4}
\]
by the vacuum equation of Lemma~\ref{lem:octmultiedge}
and the induction test. Each $c$ is at least four and
a power of two, and each term is divisible by $32$.
Allow either odd multiplier modulo four and an
additional $16c$ ambiguity for the projective precision.
Match partial sums, retaining their possible residues
and coefficient flags. Only the displayed list of
groups remains. Its costs $4096$ on $x_{60}$ and
$1280$ on $x_5$ force $32|X_{60}|=8$ and $32r=-10$
by the same Gram bounds. This leaves $18$ lifts.
\end{proof}
\section{Joint moments of the two integral supports}
\label{sec:octmultipairjoint}

\begin{proposition}\label{prop:octmultipairjoint}
At most $13494$ lifts of Proposition~\ref{prop:octmultipairmixed}
can occur, on $144$ projections. The integral cases
give $1620$ at $(2,3)$ and $8724$ at $(3,7)$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipairjoint.cc}{\nolinkurl{checks/octmultipairjoint.cc}} and \rankfile{checks/octmultipairjoint.py}{\nolinkurl{checks/octmultipairjoint.py}}.
We give the three additional tests on the integral cases.

\smallskip\noindent\emph{The block at three.}
For $(3,7)$ we have $X_8=Y_8=0$, and
$32(b_{12},b_{60},r,v)$ belongs in order to the list
\[
       (8,16,-14,28),\quad(8,24,-10,32),\quad
       (16,0,-14,32),\quad(16,0,-14,28).
\]
With the coordinates of Section~\ref{sec:octmultianglesgram},
write $\mathbb E_l$ for averaging at binary index $l$.
We claim that
\[
              -\mathbb E_3(P'+Q'/2)>4/5.
\]
Indeed use the endpoint minima of Section~\ref{sec:octmultifivepair},
adding $u(-P'-Q'/2-4/5)$ on type three before
division by eight. Under the opposite inequality
this can only decrease the expression being bounded
below. On the first, second and fourth profiles use
just the linear form
$4.899p_0+4.899y_0$ on the first two and
$4.899p_0+2.4495y_0$ on the fourth.
With $u=1$ the resulting lower bounds exceed $.001$.
For the third profile the preliminary coefficients
$(1.5,.75,1)$ give $z_0>.1224$. Use the energy bound
with coefficients $(33.806,16.648,8.034)$, $u=5.139$
and tangencies
\[
             (1.526,.584,.433,.913,1.541,.951,1.227).
\]
The lower bound exceeds the upper bound at both
$.1224$ and $1/7$ by more than $.001$.

Put $d=y'-x$, so $-P'-Q'/2=dj'aw$.
Since $-1/5\le aw\le1$ and $|dj'|\le1$,
\[
        dj'aw\le 3/5+2dj'/5,\qquad
        \mathbb E_3(dj')>1/2.
\]
Now $X_{24},Y_{24}$ are the means of $x,y'$,
each in $\{0,\pm1/2\}$. If their sum is nonzero,
take its sign $\epsilon$. On one of the two levels
of mass $1/2$ the nonzero coordinate must equal
$\epsilon$, and on the other it either has that value
or is balanced. Hence $\mathbb E_3|d+\epsilon h|\le1/2$.
It follows that $\mathbb E_3(hj')\ne0$.
As $h$ acts by $V$, some label on the support of
$U_3$ must meet an induction block at three.
Its ratio for inertia at three agrees modulo the radical
with the corresponding ratio on induction, so its
valuation at three is integral. As in the argument at
five in Section~\ref{sec:octmultimatchangle}, after rational
normalization the two elements are proportional modulo
the radical by a residue scalar, using all their ratios
on induction. Thus the coefficient of type two is
leading at three on this group as on induction.
Require some group to permit this condition on its
projective list in Section~\ref{sec:octmultipairmixed}.

\smallskip\noindent\emph{Restoring the lower rotations.}
For each ordered support from
Section~\ref{sec:octmultipairmixed} restore the full
$(x,z,u)$ rows as in Section~\ref{sec:octmultimatchgram}.
On a representative of weight $(a,b)$ use
$u_i=64a,u_j=64b$ at the active binary indices.
The only free entries are $u,z$ at conductors $12,60$
and $z$ at five and the two active indices.
Use triangular reduction on the row system with
the mask conditions and the diagonal squared bounds.
Subtract the Gram contributions with multiplicities
$s$ and require positive semidefinite remainders,
first on each group and then on the ordered support.

Take $F_{m,k,l}$ from Section~\ref{sec:octmultimatchgram}
and $\lambda_k(Y)=C_{Y,A_k}/c_Y$ at two.
On induction the numerators of the rotations at
$m=2,4$, at scale $128$, are respectively multiples
of two and eight. This is checked on the second rows,
and follows at four from $4b_{12},4b_{60}$ integral
as there. Hence $F_{m,k,l}$ is zero modulo four on
induction. By Lemma~\ref{lem:octmulticoordinate}
on $F_{m,k,k}$, the corresponding scaled numerators
on each group have valuation at least $n+2$ in the
uniformizer at two. Use the same formulas on $z$ and
on $u_{12},u_{60}$ as in that section.
With $\mathcal L_i$ of Section~\ref{sec:octmultipairmixed}
require
\[
  \mathcal L_i(F)\equiv
  \mathcal L_i(F\lambda_l)\equiv0\pmod{32},\qquad
  \mathcal L_i(F^2)\equiv0\pmod{64},
  \quad F=F_{m,k,0},\quad l=1,2,4.
\]
Indeed these are the same entry and square tests as
there, and $32F(A_0)^2$ vanishes modulo $64$.
Use these tests separately on each ordered support.

\smallskip\noindent\emph{Comparison.}
For $e\notin H$ and any of these local character functions,
\[
   \sum_Y(U_i^2-U_j^2)(Y) f(Y)
      =64\chi_i(e)(V\operatorname{diag}(f)V)_{0,A_e}.
\]
Indeed the induction parts of the two columns have
disjoint supports. The sum is zero modulo $64$,
and modulo $128$ for squares by adjacent parity
at sixteen. Test this on $\lambda_k\lambda_l$
for $0\le l\le k<8$, including squares at $k=l$,
and on $F_{8,k,l}$ for the same indices, their squares
and their products with $\lambda_1,\lambda_2,\lambda_4$.
Here the scaled entries at eight on the representative
are $16(a\chi_i(g)+b\chi_j(g))$ on $A_g$.
A group common to the two supports, when present,
has $s=4$, $a=b=1$ and is unique in \rankfile{checks/octmultipairjoint.cc}{these lists}.
Require identical group data and $x$ row there, since
both orders normalize by the same translates.
Check the squared bounds on $x$ on the union, counting
this group once.

For both moment calculations take eight fixed linear
combinations in the power basis modulo $128$ after
multiplying the congruences by the appropriate power
of two. Match the two partial lists of cost four in
the restoration, or use a single group of cost eight,
and compare the two lists of full cost in the last test.
The $3150$ other lifts are unchanged.
\end{proof}

\begin{corollary}\label{cor:octmultipairjoint}
There are at most $146456$ signed lifts on $1785$
projections for $279$ orders and $185$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultiflat} use
Propositions~\ref{prop:octmultihalfrow} and
\ref{prop:octmultipairjoint} on the fourth and
second lists, respectively. This gives
\[
               121024+13494+11920+18=146456.
\]
Count images on the union.
\end{proof}
\section{Products of coordinates on the three groups}
\label{sec:octmultihalfclose}

\begin{proposition}\label{prop:octmultihalfclose}
None of the $18$ lifts in Proposition~\ref{prop:octmultihalfrow}
is possible.
\end{proposition}
\begin{proof}
Use $f(Y)=p_Y/c_Y$ as in Section~\ref{sec:octmulticoordinate}.
On induction and the three groups of
Proposition~\ref{prop:octmultihalfrow} write $q_i$ for
the eight integral coordinates of $(f-1)/2$ at two.
They are integral by the same congruence used there.
Extend the weights $w_g$ of that section to induction
by using twice the weights in $\mathcal L$.
The four lists of weights are
\[
\begin{array}{c|c|c}
 &g&w_g\\\hline
 \text{induction}&G&32[ g=0 ]+4[ g\in H ]\\
 D&0,1,2,3&2\\
 B,C'&G&[ g\in H ] .
\end{array}
\]
Here $H=\ker\chi_5$. We require
\[
              \sum w_g q_iq_j\equiv0\pmod{16}
                  \qquad(0\le j\le i\le7).
\]
Indeed the two coordinates of $f-1$ have product
$4q_iq_j$. Apply Lemma~\ref{lem:octmulticoordinate}
and the integrality of $\mathcal L$ divided by $32$
to this product.

Use the same projective lists as in
Section~\ref{sec:octmultihalfrow}. At a representative
$Y$ take $z=\alpha_Y/4$, $d_g=128C_{Y,A_g}/4$.
On induction take $Y=A_0$, $z=\beta$,
$d_g=128C_{0,A_g}$. Use the values $f_g=g(z)/d_g$,
allowing independent odd multipliers modulo sixteen
on the four representatives. For this precision use
the lift of $z$ before acting by $g$. A change by
$16t$ affects the coordinates of $(f_g-1)/2$ by
multiples of eight, enough at even weights.
On $B,C'$ we have $d_g=-\chi_4(g)$.
Pair $g$ with $g+2$ in $H$. Their changes agree
modulo sixteen since $\sigma_2$ acts trivially
modulo two. The coordinates themselves agree modulo
two in each pair since $z\equiv1\bmod2$. Thus the
products have the asserted precision there too.

The vacuum equation at the end of
Section~\ref{sec:octmultihalfrow} now reads
\[
        J_2(z_D)+J_2(z_B)+J_2(z_{C'})\equiv4\pmod8.
\]
All three terms are multiples of four on the lists
and are hence independent of the odd multipliers
modulo eight. The verifier
\rankfile{checks/octmultihalfclose.cc}{\nolinkurl{checks/octmultihalfclose.cc}} obtains one
vector of $36$ product residues on induction, $12$
on $D$ and $1044$ on each of $B,C'$. Keep the possible
radical residues for each vector. Match the negative
of each sum of three vectors with a fourth. No match
passes the radical equation.
\end{proof}

\begin{corollary}\label{cor:octmultihalfclose}
The second case of Section~\ref{sec:octmulticlip}
is excluded at $l=7$.
\end{corollary}
\begin{proof}
Combine Propositions~\ref{prop:octmultiexception},
\ref{prop:octmultihalfsigns}, \ref{prop:octmultiintegralpair},
\ref{prop:octmultihalfrow} and \ref{prop:octmultihalfclose}.
\end{proof}
\section{A difference vector on the first support}
\label{sec:octmultidifference}

\begin{proposition}\label{prop:octmultidifference}
In Proposition~\ref{prop:octmultiflat} at most
$11080$ lifts can occur. On $1440$ of them both groups
on $U_2$ must have signature index five.
\end{proposition}
\begin{proof}
Assume the signature indices are four and five.
Write $A_1',A_2'$ for the corresponding groups of four
in $\operatorname{supp}U_2$, in that order. Use
$e_i=W_i/\sqrt8$, $P_i=\langle e_i,S e_i\rangle$,
and the real coordinates of
Section~\ref{sec:octmultianglesgram}. With $u_r$ the
restriction of $V e_2$ to $A_r'$ put
\[
        F_2=u_1-u_2,\qquad D_2=\langle F_2,S e_2\rangle .
\]
For $i=4,5$ take $F_i$ to have entries
$\operatorname{sgn}(p_Y)/\sqrt8$ on the group of
signature index $i$ and zero elsewhere, using the
chosen orientations. These are vectors of type $i$.
Put $D_i=\langle F_i,S e_i\rangle$. As in
Section~\ref{sec:octmultimatchend},
$D_i$ is the sum of $|p_Y|$ on this group.
Since $S V=T_2^8 S$, we have
\[
         |P_2+D_2|\le 2D_4,\qquad
         |P_2-D_2|\le 2D_5 .
\]
In fact the two expressions inside the absolute values
are $2\langle u_r,S e_2\rangle$, with $r=1,2$ respectively.

Take $u,v\ge0$ and put
$(\theta_2,\theta_4,\theta_5)=(u-v,2u,2v)$.
The preceding inequalities give
$-(u+v)P_2\le\sum_i\theta_i D_i$.
On type two use the coordinate $h$ of $V$. Take
\[
 \begin{gathered}
 J_i=c_i j'+d_i' k'+e_i' s\qquad (i=2,4),\\
 L_2=a_2+b_2 h+J_2,\qquad
 L_4=a_4+J_4,\qquad L_5=a_5,
 \end{gathered}
\]
where $s$ denotes the normalized Weyl coordinate at five.
The operators $j',k',s$ have zero entries from induction
to $A_1'$ by Proposition~\ref{prop:octmultidisjointangle}.
Thus $\langle F_4,L_4 e_4\rangle=0$. We also have
$\langle F_5,L_5 e_5\rangle=0$. Now $F_2=2u_1-V e_2$
is orthogonal to both $e_2$ and $Ve_2$. Consequently
\[
                \langle F_2,L_2 e_2\rangle
                            =-\mathbb E_2[h J_2] .
\]
These averages are preserved on passing to the endpoints,
since the products use separate primes.

For $w_i>0$ subtract $L_i e_i$ from the compression of
$\theta_i S e_i$ to full twist one and complete the square
against $F_i$. Using the endpoint Gram bound gives
\[
 -(u+v)P_2+\mathbb E_2[h J_2]\le
 \sum_{i=2,4,5}
 \left(w_i\|F_i\|^2+
 \frac{\mathbb E_i[(\theta_i P'/\sqrt{d_i}-L_i)^2]}{4w_i}\right),
\]
where $d_i=8,5,60$ respectively and the squared norms are
$1,1/2,1/2$.

The seven certificates are the rows of
\rankfile{checks/octmultidifference.txt}{\nolinkurl{checks/octmultidifference.txt}}.
We verify them in \rankfile{checks/octmultidifference.py}{\nolinkurl{checks/octmultidifference.py}}.
After the profile at scale $256$, read at scale $10^8$
the preliminary $x_0,y_0,z_*$, then $x,y,t'$,
seven tangencies, $u,v$, and
\[
 (w_2,a_2,b_2,c_2,d_2',e_2'),\quad
 (w_4,a_4,c_4,d_4',e_4'),\quad (w_5,a_5).
\]
Add the left side minus the right side of the last
inequality to the lower estimate before taking minima
as in Section~\ref{sec:octmultimatchangle}. One interval
from $z_*$ to $1/7$ suffices in each case. The test
excludes $840$ lifts and removes the first signature
choice on a further $1440$.
\end{proof}

\begin{corollary}\label{cor:octmultidifference}
There are at most $145598$ signed lifts on $1766$
projections for $279$ orders and $185$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultipairjoint}, the fourth
list is empty by Proposition~\ref{prop:octmultihalfclose}.
The preceding proposition restricts the third list.
Thus the three disjoint lists account for
\[
                121024+13494+11080=145598
\]
lifts. Count the images on the union.
\end{proof}
\section{Sharp and mixed primitive entries at indices three and seven}
\label{sec:octmultipairpeak}

Take the $8724$ integral cases at $(3,7)$ in
Proposition~\ref{prop:octmultipairjoint}. Keep the notation of
Section~\ref{sec:octmultiwavepeak} for the four columns
$v,w,s,t$, including the choice of signs on $s,t$
in each pair of phases. Write
\[
       \ell_{24}=-\sqrt{24}\,\widehat y_{24},\qquad
       \ell_{120}=-\sqrt{120}\,\widehat y_{120}
\]
with conductor indices, keeping binary indices on $W,U$.

\begin{lemma}\label{lem:octmultipairpeak}
Exactly one of the following holds.
\begin{enumerate}
\item Both $\ell_{24},\ell_{120}$ are one.
\item We have $\ell_{24}=1$ and
$\ell_{120}=1-(1-1/m)/8$ for an odd signed integer
$m\ne1$. The two local supports are disjoint.
\item We have $Y_{24}=0$, $|Y_{120}|=1/2$.
In each pair of phases two positions on one phase
have $|v|=1/2$, $|w|=1$, with $|s|=S_0$, $|t|=T_0$.
Then
\[
       \ell_{24}=3/4+S_0/2,\quad \ell_{120}=T_0,\quad
       20/9\le T_0/S_0\le5/2.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Use the four profiles of Section~\ref{sec:octmultipairjoint}.
The bounds are
\[
       \ell_{24}>.93,\qquad \ell_{120}>.85,\qquad
                   \ell_{24}+\ell_{120}/2>1.426 .
\]
On the fourth profile the first two bounds improve to
$.98,.97$ respectively. To check them use the same
endpoint test with \rankfile{checks/octmultipairpeak.txt}{\nolinkurl{checks/octmultipairpeak.txt}}.
For each profile read its index, then $z_*,x_0,y_0$,
the last three at scale $10^6$. Use the preliminary
bound with coefficients $(x_0,y_0,1)$ for $z_0>z_*$.
For each of the three bounds read its right hand side
at scale $10^4$ and the number of subintervals from $z_*$
to $1/7$. Each row gives the upper endpoint (zero
denotes $1/7$), $x,y,h,k,l$ and seven tangencies,
at scale $10^6$. Add $k\ell_{24}+l\ell_{120}$ minus
the corresponding multiple of the claimed bound
before division by eight, with $l=0,k=0,k=2l$
respectively. Use the energy test at both ends with
margin $10^{-7}$ after division by eight, also using
this margin in the preliminary test.

Apply \eqref{eq:wavepeakdiv} with $E'$ from the present
calculation. The divisibility parameters there are
$(a,b)=(4,4)$ or $(8,4)$, with $Y_{24}=0$ in the latter case.
We have $Y_{24}Y_{120}=0$ with each entry in $\{0,\pm1/2\}$.
In each pair of phases the local squared norms total
two on each column. Thus every nonzero absolute entry
is $1/2$ or one. Use the distinct valuations, doubling,
odd reciprocals and \eqref{eq:wavepeakratio} as in that
section.

We have
\[
             \sum(v^2-vs)<.14,\qquad \sum(w^2-wt)<.30
\]
on each pair of phases. Where $v\ne0$ and $st=0$
the first loss is nonnegative. Unless $s=v$, it
is at least $1/6$ by the reciprocal test, including
the case $|v|=1$, $|w|=1/2$ where $|s|\le1/2$.
Where $v\ne0$ and $st\ne0$ we have $|t|\le1$ by
doubling, hence $|s|\le1/2$ and again a nonnegative
loss. Thus here $|v|=1/2$ and $|s|>.36$, with the
sign of $v$. If $w=0$, the two positions alone use
more than $2(.72)^2$ of the squared norm of $t$.
Yet on the support of $w$ that column uses more than
$2(.85)^2$ by Cauchy's inequality. Hence $|w|=1$,
and these two positions exhaust $w$. In particular
$|Y_{120}|=1/2$, and $T_0=\ell_{120}>.85$.
When $T_0/S_0=2$ the reciprocal condition and
$S_0>.36$ give $S_0=1/2$, $T_0=1$.
Otherwise we obtain the third case.

In the absence of these mixed global entries on the
support of $v$, we have $s=v$ and $t=0$ there by
the norm bound and the preceding estimates.
The two local supports are disjoint, since a mixed
position would use at least $1/2$ of the second
loss with its translate. Thus each nonzero $w$ has
$t/w$ the reciprocal of an odd integer. Each
nonzero loss costs at least $1/6$, so at most one
is possible, necessarily with $|w|=1/2$.
This gives the first two cases. The same alternative
holds in both pairs of phases by the formulas for
$\ell_{24},\ell_{120}$.
\end{proof}

\begin{lemma}\label{lem:octmultipairpeakreg}
In case two a regular group of eight on $U_7$ must
have $n=0$. In case three a regular group of eight
on $U_3$ must have $n=0$.
\end{lemma}
\begin{proof}
Write $i=7,3$ respectively and take a label $Y$
of the regular group, oriented by $U_i(Y)=1$.
Use the translates of $Y$ by signed diagonals.
We assume $n>0$ and obtain a contradiction.

In case two take the unique exceptional position $T$
on a pair of phases. In case three take the two
positions $T,T'$ of that phase where $w\ne0$, oriented
so $(v,w)$ equals $(1/2,1),(1/2,-1)$ respectively.
In both cases the diagonal at $-1$ at two fixes
the label $T$ with negative sign, and the diagonal
at $9$ at two fixes it positively. Indeed they fix
the phase and act by the same respective signs on
both local types, so in case three they preserve the
relative sign. In case two the unique loss is invariant
under these diagonals. Thus
\[
                   C_{Y,T}/c_T=A+B\sqrt2,
                      \qquad A,B\in\Z_2 .
\]
The field assertion follows from dyadic Galois action
on the ratio. Integrality follows from
Lemma~\ref{lem:localentry} and the maximal defect of the vacuum. Also $A$ is even,
since the ratio reduces to $c_Y/c_0=0$ in the residue
field of the vacuum block.

In case three we need $C_{Y,T}=C_{Y,T'}$.
Let $P$ project to twist one at two and $P_k$
to the indicated primitive phase. Then
\[
             P C^{-1}P_k C W_7\ \in\
                          \C(W_7-U_7).
\]
Indeed expand by the sixteen powers of $T_2$.
Write $L(r)$ for a lower unipotent.
In $P L(r)W_7$, odd terms $r,r+8$ agree and
cancel with their phase factors. The terms at $4,12$
vanish and those at $r=2\bmod4$ are proportional to
$P L(2)W_7$. To see these assertions, left multiply
by an upper unipotent of parameter $z$. This changes
$r$ to $r/(1+rz)$ and introduces the character at
$1+rz$. For $r=4,12$ take $z=1$, giving the sign
$-1$ with no change of $r$. The second rotation
projects to the line of $W_7-U_7$ by $|Y_{120}|=1/2$
and \eqref{eq:o48gram}, with the two separate levels.
The terms at $0,8$ give the indicated difference
directly. Since the regular group exhausts $U_3$
and is disjoint from $U_7$ by the denominator test,
the claimed equality follows by taking the entry at $Y$.

Over the diagonal group at two the four translates
in the regular group give a total of $4A$ in
$(C U_i)_T/c_T$. Indeed the Galois signs on $c_T$
are those on $U_i$, and the four elements induce
each action on $\sqrt2$ twice. The other four translates
give the same total. In case two the diagonal at five
separating the two types preserves the exceptional
position with the sign on $U_7$. In case three it
interchanges $T,T'$ in the chosen orientation, so
use $C_{Y,T}=C_{Y,T'}$ and its conjugates.
But $C U_i=T_2^8 C W_i$, so $8A$ must be $-8$
or $-8/3$ respectively. This contradicts the parity.
\end{proof}

\begin{proposition}\label{prop:octmultipairpeak}
At most $10498$ lifts of Proposition~\ref{prop:octmultipairjoint}
can occur, on $83$ projections.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairpeak.cc}{\nolinkurl{checks/octmultipairpeak.cc}}.
Compute the two parameters of \eqref{eq:wavepeakdiv}
on $E'$, including the check at unequal parameters.
In the odd linear test of Section~\ref{sec:octmultifour}
use $q=32$ and the condition $\beta\in\Lambda'$.
Use the three cases of Lemma~\ref{lem:octmultipairpeak}.
In conductor notation put
\[
          D_{24}=6J_{24}(128y),\qquad
          D_{120}=30J_{120}(128y).
\]
Each is $-32$ times the corresponding $\ell$.
In case one require both to be $-32$. In case two
require $D_{24}=-32$ and $8\mid D_{120}$.
In case three require $a=4$ and
\[
      (D_{24}\bmod16,D_{120}\bmod32)
                                  =(0,0)\ \text{or}\ (8,16).
\]
Indeed $v_2(S_0\pm T_0/\sqrt5)=-1$ by
the local entry. The ratio $T_0/S_0$ has nonzero dyadic
valuation by the norm equation of
Section~\ref{sec:octmultiwavepeak}, since $A$ in that
calculation is odd, so $A-1,A+1$ have different valuations.
Thus exactly one of $S_0,T_0$ has valuation $-1$ and the other is integral at two.
In profile four only case one is possible by the
stronger bounds there.

Use the regular-group test of
Section~\ref{sec:octmultipairwhole} at $n=0$ with
all possible residues. It never permits a regular
group on $U_3$ here. Omit the regular shapes when
required by Lemma~\ref{lem:octmultipairpeakreg}.
Recording cases one to three by bits $1,2,4$,
the nonempty lists have counts
\[
\begin{array}{c|rrrr}
      \text{mask}&2&4&6&7\\\hline
      \text{lifts}&1552&3456&624&96 .
\end{array}
\]
The $4770$ other lifts pass unchanged.
\end{proof}

\begin{corollary}\label{cor:octmultipairpeak}
There are at most $142602$ signed lifts on $1705$
projections for $266$ orders and $169$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the second list
of Corollary~\ref{cor:octmultidifference}. The total is
$121024+10498+11080=142602$. Count the images on the union.
\end{proof}
\section{A fourth-power test on the columns at eight}
\label{sec:octmultifourthpower}

Take $T_2^{16}=1$, $C=S_2$, $V=CT_2^8 C^{-1}$.
Assume $V$ rational with dyadic entries, as in
Section~\ref{sec:octmulticoordinate}.
Let $f$ be a character function as in
Lemma~\ref{lem:localadjacent}, over a splitting
valuation ring $\mathcal O$ at two. Normalize $v_2(2)=1$.

\begin{lemma}\label{lem:octmultifourthpower}
Suppose $v_2(f-c)\ge3/2$ on a set $I$ of indices,
with $c\in\mathcal O$. Assume that the columns of
$N=8V$ at $I$ are integral and each meets $I$.
For a $\Z_2$-linear
coordinate $\ell$ on $\mathcal O$ for which
\[
        \ell(x)\equiv\ell'(x^2)\pmod 2
            \qquad(x\in\mathcal O)
\]
with $\ell'$ also $\Z_2$-linear, put
$S=\{Y:\ell(f(Y)-c)\equiv2\pmod4\}$.
Then for $a,b\in I$,
\[
             \sum_{Y\in S}N_{Y,a}N_{Y,b}\equiv0\pmod{16}.
\]
If each such column of $N$ has squared norm less than $16$ off $I$,
then $v_2(f-c)\ge3/2$ throughout the union of the supports of these columns.
\end{lemma}

\begin{proof}
Replace $f$ by $f-c$ and denote a diagonal by $D(f)$.
We have
\[
           V D(f^2)V\equiv D(f^2)\pmod2 .
\]
Indeed use Lemma~\ref{lem:localadjacent} at $m=8$.
The sixteenth rotation is $C^2$ and the eighth
is $VC^2$, with $C^2$ a signed permutation commuting
with $V$. The twist roots cancel on the diagonal and
are units elsewhere.

Put $t=\ell(f)$. Then
$V D(t^2)V\equiv D(t^2)\pmod2$.
To see this, apply $\ell'$ to the preceding congruence.
In integral basis coordinates $x_i$ the polynomial
$\ell(x)^2-\ell'(x^2)$ has all coefficients even,
by evaluation on the basis for the diagonal terms
and by expansion for the cross terms. Thus its
conjugated diagonal is even as well by
Lemma~\ref{lem:octmulticoordinate}.
Squaring the integral matrix
$(V D(t^2)V-D(t^2))/2$ now gives
\[
             (N D(t^4) N)_{a,b}\equiv0\pmod{256}
                      \qquad(a,b\in I),
\]
since $4\mid t$ on $I$ by the hypothesis and the
coordinate condition applied after division by two.

Suppose a column meets $I$. Then $t$ is even on its
support by Lemma~\ref{lem:octmulticoordinate}.
Divide the last congruence by sixteen and use
$m^4\equiv\mathbf1_{m\ \mathrm{odd}}\pmod{16}$
for $m\in\Z_2$. This gives the sum in the assertion
for any two such columns. If $a=b$, a sum strictly
below sixteen must vanish. Varying $\ell'$ detects all
coordinates of $(f/2)^2$ modulo two, proving the
last claim.
\end{proof}

\begin{corollary}\label{cor:octmultifourthpower}
Suppose all hypotheses of Lemma~\ref{lem:octmultifourthpower}
before the norm condition hold. Suppose that these columns of $N$
restricted off $I$ are, up to signs, all four sign
combinations of three mutually orthogonal vectors
$x,y,z$ of squared norms $6,6,8$ respectively.
Then $v_2(f-c)\ge3/2$ on their supports as well.
\end{corollary}
\begin{proof}
For each $S$ in the lemma the squared norm there
is zero or sixteen. If the latter occurs, write
the corresponding column as $x+y+z$, changing signs
if necessary. Its inner product with $-x+y+z$
off $I$ is eight. If this second column also has
squared norm sixteen on $S$, the contribution from
outside $S$ has absolute value at most four, whereas
that on $S$ is divisible by sixteen. Thus the second
column vanishes on $S$, and so does $x-y+z$ by symmetry.
Consequently $z$ vanishes there, impossible since
$\|x+y\|^2=12$. Conclude as in the lemma.
\end{proof}
\section{Four active modes and two short columns}
\label{sec:octmultitwins}

Continue with Proposition~\ref{prop:octmultisevenrows} and take
all four $b_d$ with $8\mid d$ positive. In this section suppose
two are $1/2$. Their binary indices are $2,l$ with $l=3,6,7$.
As before put $C=S_2$, $P=P_1$ for dyadic twist one,
$V=C T_2^8 C^{-1}$ and $e_i=W_i/\sqrt8$.
For $i=2,3,6,7$ write $b(i)$ for the corresponding mass,
$d_i$ for the conductor and
\[
 U_i=V W_i-(1-2b(i))W_i,\qquad t_i=2U_i.
\]
Thus $U_i$ is supported off induction at twist one,
with squared norm $32b(i)(1-b(i))$. The four columns
are orthogonal. With $m_i=4b(i)$ we have
\begin{equation}\label{eq:octtwinsweights}
 16V_{A_g,A_h}=16\delta_{gh}-\sum_i m_i\chi_i(g+h),
 \qquad 16V_{Y,A_g}=\sum_i t_i(Y)\chi_i(g)
 \quad(Y\text{ off induction}).
\end{equation}

\begin{proposition}\label{prop:octmultitwins}
There are $51764$ signed lifts under these hypotheses.
On all of them $t_i$ is integral, and $U_2,U_l$ are
integral. They cannot both have just two nonzero entries.
\end{proposition}

\subsection{The local rows}

Use \rankfile{checks/octmultitwins.cc}{\nolinkurl{checks/octmultitwins.cc}} with the projections
of Section~\ref{sec:octmultisplit} and the records of
Section~\ref{sec:octmultisevenrows}. The counts at $l=3,6,7$
are $14896,216,36652$. Let $2^w$ be the denominator
of $Ve_0'$ where $e_0'$ is the vacuum basis column.
Its lower bound from \eqref{eq:octtwinsweights} is eight.
At a lower bound $2^w$ use the lattice $E'$ as in
Section~\ref{sec:octmulticlip}, with
\[
                 \sigma_2(d)-d\in2^w\mathcal O
\]
on central dimensions, where $\sigma_2(d)$ denotes the action of the
binary element $2$. Indeed $e_{A_g}+e_{A_{g+2}}$ is fixed by
$V$ and each column at $A_g$ attains the same denominator
by translation. The same condition on local character
values at $A_g,A_{g+2}$ gives
\[
       C_{Y,A_g}C_{0,A_{g+2}}-C_{Y,A_{g+2}}C_{0,A_g}
                      \in 2^w C_{0,A_g} C_{0,A_{g+2}}\mathcal O .
\]
Here we used $C_{0,A_g}^{-1}C_{Y,A_g}$ on induction
and \eqref{eq:octmulticommonentry}.

Use the off-induction equations modulo $8192$ of
Section~\ref{sec:octmultiedge}, with $E'$ and the
Gram equalities on each active mode. Thus $u_{d_i}=32t_i$,
and when $|X_d|=1-b_d$ or $|Y_d|=b_d>0$ respectively,
use $u_d=4\operatorname{sgn}(X_d)x_d$ or
$u_d=-2\operatorname{sgn}(Y_d)z_d$.
At five allow $L_5>0$, with $u_5$ at the real coefficient
of the fourth rotation. Use its vanishing if $L_5=0$,
$u_5=2z_5$ if $v+L_5=1$, $z_5=0$ if $v=1$ and
$x_5=0$ if $t+r=2r^2$, by the Gram matrix at five.

Begin with $w=3$. If these equations already imply
$2^{9-w}\mid\sum_{8\mid d}u_d$, the lower bound is exact
by \eqref{eq:octtwinsweights}. Otherwise test also
$w=4$, where the same upper bound test suffices unless
the lattice conditions already fail. For each exact choice
impose also
\[
         2^{9-w}\mid\sum_i \chi_i(g)u_{d_i}
                    \qquad (g\in G)
\]
and the local character condition above.
Triangular reduction gives the asserted integrality.
Of $51764,2304$ tests at $w=3,4$ respectively,
$46808,2304$ imply $U_2\equiv U_l\bmod2$ on every row.

Suppose both columns at half mass have size two. Each has
absolute entries two by its squared norm eight.
They are disjoint by orthogonality and
\eqref{eq:mfpindicator}. Indeed if they coincide,
duality fixes both positions by the two independent
rows, but both indicators would have to vanish.
Orient each pair to make both its entries positive.
Within the pair for $i=2,l$ the sum has type $\chi_i$.
Either all signed data there are pure of that type
or there is one additional type $\chi_k$ on the
difference. In fact a diagonal in the kernel of
restriction to $K$ preserves the row data and $p_Y$
with signs. If it exchanges the positions, the
oriented data agree and the pure alternative applies.
Otherwise the signed action descends to the binary
group. The difference cannot contribute a constant
component since $\Tr(p_Y)=0$ and the constant column
has no off-induction entries.

In the second alternative the two labels are exchanged
up to sign, with singleton fibers, so self-dual.
Their indicators agree by Corollary~\ref{cor:rotationparity}.
Consequently the two entries of $U_i$ in the actual
positive basis have opposite signs. The signature
of $\alpha_Y=128p_Y$ is therefore $\pm\chi_k$.
In the oriented basis write its two values
as $A\sqrt{D_i}\pm B\sqrt{D_k}$ where $D_i,D_k$
are the squarefree radicands. We have
\begin{equation}\label{eq:octtwinsdom}
                 |A|\sqrt{D_i}<|B|\sqrt{D_k}.
\end{equation}
This includes $A=0$.

Enumerate the seven $x$ and four $t_i$ on a representative,
with the three coordinates on every absent mode zero.
Use groups of size $s=2$ in the second alternative,
and two separate rows of size one in the first.
In each group require the squared bounds of the Gram
matrices and Cauchy--Schwarz on the remainder.
More explicitly, for $8\mid d$ the totals off induction
for $x_d^2,t_i^2,x_dt_i$ are
\[
   8192(1-b_d-X_d^2),\qquad
   128 b_d(1-b_d),\qquad 1024 b_d X_d .
\]
Subtract $s$ times the contributions of the representative
and require the resulting matrix positive semidefinite.
At $12,60$ use the corresponding first bound, and at
five use $s x_5^2\le1024(4t+4r-8r^2)$.
On a completed pair impose the full cross total
on its half mode. As in Section~\ref{sec:octmultisection}
write $n=v_\pi(128c_Y)$, $c_Y=C_{Y,0}$.
Require the same valuation at all translates, and
\[
       n<4\left(3+v_2\left(\sum_i t_i(Y)\chi_i(g)\right)\right)
\]
for every nonzero sum, by Lemma~\ref{lem:localadjoint}.
The units after division by the common factor
$2^{\lfloor n/4\rfloor}(1-\zeta_8)^{n\bmod4}$
agree modulo two by Lemma~\ref{lem:octmulticoordinate}
on $C_{Y,A_g}/c_Y$.

\subsection{The congruences on both pairs}

Take $H=\ker\chi_{2+l}$ with binary addition.
For $w'=(W_0+W_{2+l}+W_2+W_l)/4$ we have
\[
          Vw'=\tfrac12\left(\sum_{g\in H}e_{A_g}
                                  +\sum_{Y\text{ in pairs}}e_Y\right)
\]
using the oriented positions. For
$f(Z)=C_{Z,A_h}/c_Z-\chi_4(h)$ and each
$g=0,1,4,5$ use
\[
   \sum_Z 16V_{A_g,Z}f(Z)\equiv0\pmod{32},\qquad
   \sum_Z 16V_{A_g,Z}f(Z)^2\equiv0\pmod{64},
\]
over the eight terms in the parentheses.
Indeed these are the entries on $w'$ as in
Lemma~\ref{lem:octmultisection}. The square at
sixteen is even since $128C_{0,A_h}\equiv1\bmod2$
for all $h$, checked directly.

For $\beta=128p$ use the projective choices at sixteen
in Section~\ref{sec:octmultisparse} with $E'$.
All have $\beta\equiv1\bmod2$ and
$v_3(J_2(\beta))=v_3(\beta)\in\Z$.
On each two-type pair use the corresponding
two-radical section for $\alpha_Y/\rho^n$ and
the same projective tests, requiring its signature
above after restoring $\rho^n$. Require
$\alpha_Y/(128c_Y)\equiv1\bmod2$ by
Lemma~\ref{lem:octmulticoordinate} on $p_Y/c_Y$.
For the pair at $i$ we have
\[
               J_i(\alpha_Y)=2J_i(\beta)
\]
on the oriented representative, from the vacuum
entry of $S U_i=T_2^8 S W_i$.
Use the valuation of this equality capped at four,
or five for $n\ge4$. At $i=2$ also require the same
leading coefficient condition at three as on $\beta$
by Section~\ref{sec:octmultiedge}.

There remain $4512$ lifts, all at $l=3$.
The two pairs can have a common second type $k=1$
on $768$ lifts, or $k=6$ on $3744$.
The only other possibility, on $1152$ lifts counted
with overlap, is a pure first pair and $k=2$
on the second. Here $X_8=0$ and $|x_8|=32$ on
both pairs.

\subsection{Two real obstructions}

Use $p_i'=\widehat p_{d_i}$. In the common second
type case, project $S e_k$ at twist one onto $e_k$
and the two unit pair differences.
By \eqref{eq:octtwinsdom} each difference has
coefficient of magnitude greater than $|p_i'|$
for its own $i$. Indeed the corresponding unit
sum is $U_i/\sqrt8$, with coefficient $p_i'$
in $S e_i$, and the two projections use precisely
the two radical parts of the oriented values.
By \eqref{eq:mfpsquare} we get
\begin{equation}\label{eq:octtwinsreal}
        -p'_2-p'_3\le\sqrt{2(B_k-(p'_k)^2)}.
\end{equation}

In the pure first pair case the angular tests below give
\begin{equation}\label{eq:octtwinspure}
                -p'_2>.06,\qquad -p'_2-p'_3>.18.
\end{equation}
Put $g=P C e_2$. Its entries on the pairs are $x_8/256$,
of magnitude $1/8$ with opposite signs in each pair.
They exhaust the squared norm $1/16$.
On the pure pair $S e_2$ has entries of the form
$\pm1/(8m)$ with $m$ a positive odd integer. Indeed
$p_Y$ is a rational multiple of $\sqrt2$ with
$v_2(p_Y)=v_2(c_Y)=-9/2$ and $1/p_Y$ integral.
Their sum divided by $\sqrt2$ equals $p'_2$,
so the first inequality in \eqref{eq:octtwinspure}
forces one $m=1$.
At such a label all odd groups fix the basis vector,
as in Lemma~\ref{lem:octmultiedgepure}.
The entry of $S e_2$ equals that of $g$, necessarily
$-1/8$ since $p'_2<0$. Write the other entry as $r'/8$,
so $r'=1+8\sqrt2 p'_2$.
On the second pair let $q$ be the coefficient of
$S e_2$ on its unit difference, oriented to have
positive pairing with $g$. Then $|q|>|p'_3|$
by \eqref{eq:octtwinsdom}.

Let $O$ denote the odd Weyl product and put
$a=(e_2+Ve_2)/\sqrt2$. On the orthonormal pair
$a,4g$ its compression is
\[
 \begin{pmatrix}J&4\sqrt2 p'_2\\4\sqrt2 p'_2&J\end{pmatrix},
 \qquad
 J=16\langle g,S e_2\rangle
   =\tfrac12+2\sqrt2 p'_2+2\sqrt2 q .
\]
Indeed $PC$ kills the $V=-1$ part and scales norms
by $1/\sqrt8$ on the $V=1$ part in this upper-fixed
dyadic type, by the Gram formula in
Section~\ref{sec:octmultifour} applied to the two
levels. Polarize also with $Oa$, since the odd
groups commute with these operators. This gives
the equal diagonal entries, while the cross entry
uses $S=OC$ and $S V=T_2^8 S$.
Both vectors have odd twist one and trivial odd
type, so the spectrum is in $[-1/3,1]$ as in
Section~\ref{sec:octmultiupper}.
If $q\ge0$, the upper endpoint gives
$-p'_2-p'_3\le1/(4\sqrt2)$.
If $q<0$, the lower endpoint gives
$-3p'_2-p'_3\le5/(12\sqrt2)$.
Both contradict \eqref{eq:octtwinspure}.

Finally \rankfile{checks/octmultitwins.py}{\nolinkurl{checks/octmultitwins.py}} verifies
the angular tests in \rankfile{checks/octmultitwins.txt}{\nolinkurl{checks/octmultitwins.txt}}.
Read the type followed by the seventeen angular entries
of Section~\ref{sec:octmultisevenrows} on scale $32$.
The last sixteen integers on scale $10^7$ are
$x_0,y_0,z_*,x,y,t',u,r_1,\ldots,r_7,\lambda,Q$.
Use $x_0,y_0,1$ to bound $z_0>z_*$ there.
For type $k=1,6$ use the bound of
Section~\ref{sec:octmultifivepair} with target $2,3$
in binary notation and just one source $k$ counted
twice. Thus the cost is $2u^2/(4\lambda)$ before
division by eight, using \eqref{eq:octtwinsreal}.
For types $2,3$ take the corresponding linear
quantity in \eqref{eq:octtwinspure}, adding $u$
times it before division by eight and subtracting
$u$ times the claimed threshold. As before compare
against the upper bound for $E_*+t'z_0$ at
$z_*$ and $1/7$. The \rankfile{checks/octmultitwins.txt}{certificates} cover all fifteen
required combinations of type and angular entries.
This proves Proposition~\ref{prop:octmultitwins}.%

\rankchapter{octmultifixedphase}{Primitive phases and four lists at valuation seven}{%
A diagonal at five must move labels on two linked phases.
We use this fact on disjoint supports, then separate the cases
according to whether $b_8,b_{24},b_{40},b_{120}$ are all positive.
Together with
the remaining pairs, this gives four disjoint lists. The first
application of the projection test closes one of them.}
\section{A diagonal at five and the two primitive columns}
\label{sec:octmultifixedphase}

Return to the disjoint supports $A,B$ of $U_2,U_3$ in
Proposition~\ref{prop:octmultidifference}. Write $D'$ for
the signed diagonal at five inducing $\sigma_4$ on $K$.
It commutes with the local group at two and preserves the
geometric vacuum block there, since it permutes the
induction positions in that block.

\begin{lemma}\label{lem:octmultifixedphase}
Suppose $D'$ fixes pointwise the primitive dyadic phase
spaces of the geometric vacuum block at two. If $Y\in A$
and $z=\alpha_Y/2$, then
\[
     \sigma_1\sigma_4(z)\,z
             \equiv \sigma_1(z)\sigma_4(z)\pmod8 .
\]
\end{lemma}
\begin{proof}
On the block one has $V(D'-I)=D'-I$, since $V-I$
is $-2$ times the conjugate by $C$ of the primitive
projection. Apply $V\operatorname{diag}(f)V$ to
$(D'-I)e_Y$ with $f(Z)=\sigma_1(p_Z)/p_Z$.
The result is integral at two by Lemma~\ref{lem:localadjacent}.
As $D'U_2=U_2$, the two entries in the vacuum row
of $V$, with the sign of the translate included,
are both $U_2(Y)/8$. The values of $f$ are related by
$\sigma_4$ since the signs cancel in the quotient.
Thus $\sigma_4(f(Y))\equiv f(Y)\bmod8$.
Clear the unit denominators. The argument only needs
$V(D'-I)e_Y=(D'-I)e_Y$ at the chosen position.
\end{proof}

\begin{proposition}\label{prop:octmultifixedphase}
At most $6556$ of the $11080$ lifts of
Proposition~\ref{prop:octmultidifference} can occur.
On at least $5316$ of these $6556$ candidates the
signature indices on $A$ must be $4,5$.
\end{proposition}
\begin{proof}
On the $13$ tightened lattices $E'$ take the sections
of Section~\ref{sec:octmultiscalar} at $n=4$ with codes
$4,13$. The verifier \rankfile{checks/octmultifixedphase.cc}{\nolinkurl{checks/octmultifixedphase.cc}}
checks $1664$ projective entries of each code, counting
repetitions. None satisfies the congruence of the lemma.
It follows that some primitive position in the geometric
vacuum block at two is moved by $D'$.

\smallskip\noindent\emph{A bound on the two losses.}
Use conductor indices for
$\ell_d=-\sqrt d\,\widehat y_d$, and put $\lambda=1/\sqrt3$.
We claim that
\begin{equation}\label{eq:octmultifixedphase}
             1-\ell_8+\lambda(1-\ell_{24})\ge .023 .
\end{equation}
Suppose otherwise. Use the local and global primitive
columns $v,w,s,t$ of Section~\ref{sec:octmultifiveodd},
with the same normalization \eqref{eq:mfoentry}
at $q=32$. On the four phases represented
by $k=1,3,5,7$ the squared norms of $v$ are
$0,2,2,0$. Those of $w$ are all one, or are $2,2,0,0$
or $0,0,2,2$, since $Y_8=-1/2$ and $Y_{24}=0,\pm1/2$.
We have $\|s\|\le\|v\|$, $\|t\|\le\|w\|$ on each phase.
The inner product table of
Section~\ref{sec:octmultifivecontact} gives $\ell_d\le1$.

On the union of the local supports, $4v,4w$ are
integers of the same parity, entry by entry. Indeed
$128c_Z=8\sqrt2(v-\mathrm i w)$, and the column at
$A_4$ gives the same value. Put $\mathrm i=c\sqrt{15}$
with $c\in\Z_2^\times$. As in \eqref{eq:wavepeakdiv},
the unramified retraction on these columns gives
\[
             16\sqrt2\,v,\quad
             8\sqrt2\,v-40c\sqrt6\,w\ \in\ \Lambda'.
\]
For $T=\Tr/4$, the ideals $T(\sqrt2 E')$ and
$T(\sqrt6 E')$ both equal $8\Z_2$ on all $13$ lattices,
as verified in the \rankfile{checks/octmultifixedphase.cc}{same file}. The two containments,
also giving $80c\sqrt6\,w\in\Lambda'$, prove the
assertion using integrality away from two.

When $|Y_{24}|=1/2$, use a phase with only $v$
and another with only $w$. On each such phase the
nonzero absolute local entries are $1/2$ or one,
and the corresponding global to local quotients
are reciprocals of signed odd integers, as in
Section~\ref{sec:octmultifiveodd}. The weight of
each entry in $\ell_d$ is at least $1/8$. Since
both $\ell_d>11/12$, they are one. Equality in
the inner product bounds now gives $s=v$, $t=\pm w$
with the prescribed phase signs on all the phases.

\smallskip\noindent\emph{The balanced case at twenty-four.}
Suppose $Y_{24}=0$. At $k=1,7$ only $w$ occurs and
the signed inner product exceeds $1-.046/\lambda$,
by the same table. It is one by the reciprocal test.
Take $k=3,5$ separately and absorb the phase sign
into $t$ so that $\langle w,t\rangle=2\ell_{24}-1$.
Then
\[
 d=2-\langle v,s\rangle,\quad e=1-\langle w,t\rangle,
 \quad d+\lambda e<.046,\qquad
 \|v-s\|^2+\lambda\|w-t\|^2<.092 .
\]
Use the norm-one unit calculation of
Section~\ref{sec:octmultifiveodd}. Where $st\ne0$
one has $|t|\ge |s|$. If $|v|=|w|\ne0$, the valuation
of $v-\mathrm i w$ is half-integral and nonintegral,
so that $st\ne0$ and either $|t|=|s|$ or
$|t|\ge5|s|/3$. In the equality case $s/v$ is a
signed odd reciprocal. Indeed $v_2(s)=v_2(v)$ and
$4\sqrt2(3\pm\sqrt3)/s$ is integral, also for
$|v|=1/4$.

Where $v\ne0$ and $w=0$, one has $|v|\ge1/2$.
Where both occur, the signed diagonal at three
gives two positions, preserving $v,s$ and negating
$w,t$ up to a common sign. Hence $|w|\le1/\sqrt2$
and $|v|\le1$. The parity just proved gives either
$|v|=|w|$ or $|v|-|w|\ge1/2$.
In the latter case, including $w=0$, a nonzero $t$
would cost at least
\[
          2\frac{\lambda}{1+\lambda}
              (|v|-|w|)^2>.092
\]
in the last squared error, by the same doubling and
$|t|\ge|s|$. With $t=0$ the unequal mixed case is
also impossible. The contribution of $w$ alone
is too large for $|w|=1/2$, and $|w|=1/4$ would
give the rational number $s$ nonintegral valuation.
On the pure $v$ positions the reciprocal test now
gives $s=v$ by the squared error.

Let $H$ consist of the positions with $|v|=|w|\ne0$
and $|t|\ge5|s|/3$. Write $h=\|v|_H\|^2$,
$u=\|t|_H\|$. On the other positions $vs\le v^2$.
Hence
\[
 \begin{split}
 d+\lambda e
 &\ge h+\lambda-(3/5+\lambda)\sqrt h\,u
                   -\lambda\sqrt{1-h}\sqrt{1-u^2}\\
 &\ge h+\lambda-\sqrt{\lambda^2+(9/25+6\lambda/5)h}.
 \end{split}
\]
For $h\ge1/4$ this is increasing and exceeds $.054$
already at $1/4$. Thus $h<1/4$.

\smallskip\noindent\emph{The diagonal.}
On every primitive position in the block at least
one of $v,w$ is nonzero by Lemma~\ref{lem:localentry}.
If $p_Z$ is a unit at five, its residue block there
is a singleton and its twist at five is one. Hence
$D'$ fixes the position with positive sign, as in
Section~\ref{sec:octmultifiveodd}. This applies on
all phases with $s=v$, $t=\pm w$, since the nonzero
absolute entries there are quarters of integers at
most four, and $\sqrt3$ is not in $\F_5$.
It therefore remains to consider $k=3,5$ in the
balanced case.

The diagonal $D'$ preserves all four columns.
On a mixed local position moved by $D'$, the two
translates and their images under the diagonal at
three give at least four distinct positions, since
the relative sign is reversed only at three.
They cannot lie in $H$, since their contribution to
$h$ would be at least $4/16$. In the equal-ratio
case the signed reciprocal must be one, since otherwise
the error on the four positions is at least
$4(1/4)^2(2/3)^2>.092$. Thus $p_Z$ is again a unit
at five.

Finally consider a moved position with $v=0$,
$w\ne0$. If $s\ne0$, the same two diagonals give
at least four positions, using the relative sign of
$s,w$. They exhaust $w$, since $|w|\ge1/2$.
All of $v$ is then pure, so $s=v$ on its support,
exhausting the available norm of $s$. This is impossible.
If $s=0$, then $t/w$ is a signed odd reciprocal.
If it differs from one the two positions already
cost at least $2\lambda(1/2)^2(2/3)^2>.092$.
Otherwise the entry is a unit at five.
This excludes all movement and proves
\eqref{eq:octmultifixedphase}.

\smallskip\noindent\emph{Counting.}
For $u=0,1$ use the vacuum bound $8\sqrt8(up_0+y_0)<10^{-8}$
in the endpoint notation of Section~\ref{sec:octmultibase}.
In each list take the minimum of
$uP'+[d\notin\{8,24\}]Q'$ and weight it by the list
mass times $\sqrt{8/d}$. If the sum is $m_u$,
the left side of \eqref{eq:octmultifixedphase} is
at most
\[
             1+\lambda-(1+u)\sqrt8-m_u+10^{-8} .
\]
Use \rankfile{checks/octmultifixedphase.py}{\nolinkurl{checks/octmultifixedphase.py}} with
square roots rounded outwards at scale $10^{18}$.
The bound is below $.023$ on ten of the thirty
profiles, accounting for $4524$ lifts. Of the $6556$
remaining lifts, $5316$ have only the first signature
choice and $1240$ have both.
\end{proof}

\begin{corollary}\label{cor:octmultifixedphase}
There are at most $138078$ signed lifts on $1661$
projections for $265$ orders and $161$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the third list of
Corollary~\ref{cor:octmultipairpeak}. The disjoint union has
$121024+10498+6556=138078$ lifts. Count their images
as before.
\end{proof}
\section{The shift by four on the primitive phases}
\label{sec:octmultipairedshift}

Use the notation of Section~\ref{sec:octmultifixedphase}.
Take $D_5=\rho(D_2(5))$ in the dyadic factor and
keep $D'$ for the diagonal acting at five. Put
\[
   \delta=1-\ell_8+\lambda(1-\ell_{24}),
   \qquad \lambda=1/\sqrt3 .
\]
The two endpoint bounds of that section give
$\delta<.273$ throughout its remaining list.
In particular $\ell_8>.727$, so
Lemma~\ref{lem:octmultiedgepure} applies.

\begin{lemma}\label{lem:octmultipairedshift}
For every oriented position $Y\in A$ the column
$w_Y=(I-D')e_Y$ satisfies
\[
         D_5w_Y=w_Y,\qquad
         (V-I)w_Y\ne0 .
\]
In the geometric vacuum block at two, $D'$ moves
positions on both phases of at least one of
the pairs $(1,5),(3,7)$ of primitive indices modulo eight.
\end{lemma}
\begin{proof}
The second assertion about $w_Y$ follows from
Lemma~\ref{lem:octmultifixedphase} and the failed
congruence there. For the first we prove
\[
             (D')^2 e_Y=e_Y,\qquad D_5D'e_Y=-e_Y .
\]
The stabilizer image of a position on the binary
group is generated by $6$, with sign $\chi_2$.
If the actual orbit has size four, both identities
follow since the underlying action then factors through
the binary group.

Suppose an orbit has size eight, hence is all of $A$.
Orient the entries by $U_2=1$. Use the label $T'$ of
Lemma~\ref{lem:octmultiedgepure} and put
\[
                 b_Y=S_{T',Y}/p_{T'} .
\]
This is an algebraic integer, a nonunit at two by
reduction on the vacuum block since $v_2(d_Y)=1$.
As the odd groups fix $T'$, its row of $S$ agrees
with that of $C$. In particular $b_Y\in\Q(\zeta_{16})$.
Also $8p_{T'}=(C W_2)_{T'}$, so $p_{T'}$ transforms
by $\chi_2$. Thus the oriented translates of $b_Y$
are its Galois conjugates with equal multiplicities.
Indeed the sign from reorienting a translate cancels
the action on $p_{T'}$. Their average is $-1$ since
$(S U_2)_{T'}=-8p_{T'}$.

An element of the stabilizer above $6$ fixes $b_Y$.
Its dyadic parameter changes the sign of $\sqrt2$,
so is $3$ or $5$ modulo eight. Its fixed field in
$\Q(\zeta_{16})$ is respectively $\Q(\sqrt{-2})$
or $\Q(\mathrm i)$. In the first field an integer
of rational part $-1$ is a unit at two. Hence
$b_Y=-1+m\mathrm i$ with $m$ an odd integer.
The two positions over a given binary coset have
different values. Otherwise the kernel of the action
on the binary indices would fix $b_Y$, putting it
in $\Q(\sqrt2)$ since $K\cap\Q(\zeta_{16})=\Q(\sqrt2)$.
Now $(D')^2$ and $D_5D'$ both preserve the coset and
the oriented value, the latter since five fixes
$\mathrm i$ at two. They fix the position, with
signs given by $\chi_2$, proving the identities.

Write $L(a)$ and $U(a)$ for lower and upper
unipotents with entry $a$. Modulo sixteen one has
\[
           L(10)=U(6)L(2)D_2(5)U(2)
\]
in the dyadic factor. The column $w_Y$ is fixed by
upper unipotents and by $D_5$. Its matrix coefficients
at $L(2),L(10)$ therefore agree. For the projection
$P_k$ to dyadic twist $\zeta_{16}^k$, this gives
\[
      \sum_{k\ {\rm odd}\bmod16}
                   \zeta_8^k\|P_k Cw_Y\|^2=0
\]
by conjugating the upper unipotents, taking complex
conjugates if needed. The two coefficients along
$\zeta_8,\zeta_8^3$ vanish separately over $\R$.
Thus the masses grouped modulo eight agree at $k,k+4$.
Some mass is nonzero since $Vw_Y\ne w_Y$.
As $Cw_Y=(I-D')Ce_Y$ and $D'$ commutes with the
phase projections, both members of some pair have
movement. A negative sign at a fixed position of
this block is impossible since $D'$ preserves the
two local columns, which have no common zero there
on the primitive phases.
\end{proof}

\begin{proposition}\label{prop:octmultipairedshift}
Of the $6556$ lifts of
Proposition~\ref{prop:octmultifixedphase}, at most
$1790$ can occur, on $33$ projections. All have $Y_{24}=0$
and $\delta>.138$.
\end{proposition}
\begin{proof}
At a phase with just one local mode, the other
global column vanishes by the norm bound.
Each nonzero absolute local entry is $1/2$ or one.
The global to local quotient is the reciprocal
of a signed odd integer. On a position moved by $D'$
the denominator is divisible by five. Otherwise
$p_Z$ is a unit at five, which forces a fixed position
as in Section~\ref{sec:octmultifixedphase}.
The same holds at the translate. Thus the loss from
the squared norm in the signed inner product on this
phase is at least
\[
                    2(1/2)^2(1-1/5)=2/5 .
\]
Movement at $k+8$ is equivalent to movement at $k$
by the dyadic diagonal with parameter three.

If $|Y_{24}|=1/2$, the squared norms on indices
$1,3,5,7$ are $(0,2,2,0)$ and either $(2,2,0,0)$
or $(0,0,2,2)$. One of the pairs of the lemma
contains an empty phase. The other consists of
two single-mode phases, one for each mode.
The inner product table of
Section~\ref{sec:octmultifivecontact} gives
$\delta\ge(1+\lambda)/5>.273$, a contradiction.

Suppose $Y_{24}=0$. Write $q_k,r_k$ for the inner
products in that table, and
$\epsilon_1=\epsilon_3=1$, $\epsilon_5=\epsilon_7=-1$.
The lemma gives a moved single-mode phase $j=1$ or $7$
and a moved phase $k=5$ or $3$ respectively. We have
\[
   2\delta=(2-q_k)+\lambda(1-\epsilon_k r_k)
                             +\lambda(1-\epsilon_j r_j).
\]
The last term is at least $2\lambda/5$.
The first two together are at least $.046$.
Indeed the balanced-case argument of
Proposition~\ref{prop:octmultifixedphase}, starting
with $d=2-q_k$, $e=1-\epsilon_k r_k$, proves that
$d+\lambda e<.046$ forces $D'$ to fix this phase.
Only the norms $2,1$ and the entry conditions on
the phase itself are used after imposing this bound.
Hence $\delta\ge.023+\lambda/5>.138$.

Use \rankfile{checks/octmultipairedshift.py}{\nolinkurl{checks/octmultipairedshift.py}} with the same
two minima as in Section~\ref{sec:octmultifixedphase}.
There are $20$ profiles. The first test removes
$3732$ lifts and the second removes a further $1034$.
Of the remaining lifts $1462$ have only the signature
choice $4,5$ and $328$ allow both choices.
\end{proof}

\begin{corollary}\label{cor:octmultipairedshift}
There are at most $133312$ signed lifts on $1630$
projections for $265$ orders and $161$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition concerns only the third list
of Corollary~\ref{cor:octmultifixedphase}. Thus there are
$121024+10498+1790=133312$ lifts. Count the images
on the union.
\end{proof}
\section{Common parity with four primitive modes}
\label{sec:octmultifourmodes}

\begin{proposition}\label{prop:octmultifourmodes}
Of the $121024$ signed lifts of
Proposition~\ref{prop:octmultisevenrows}, $62704$ have
positive primitive masses at all four conductors
$8,24,40,120$. At most $19692$ of these can occur,
on $357$ projections with $132$ orders and $57$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifourmodes.cc}{\nolinkurl{checks/octmultifourmodes.cc}}.
Keep the $10940$ lifts outside
Proposition~\ref{prop:octmultitwins}. In the notation
there, allow $U_2\not\equiv U_l\bmod2$ where the two
columns were not proved to agree modulo two.
In the case of agreement add $128\mid u_8+u_{d_l}$
to the row equations.

Each column has squared norm eight. By
Proposition~\ref{prop:octmultitwins}, common parity
implies that each has at least one entry of absolute
value one.
There are either eight common positions of that
magnitude, or four with one further entry of
absolute value two in each column. The latter
positions are distinct, since the set with both
absolute values two would be invariant, whereas
the product of the entries changes sign under
a diagonal with $\chi_2\chi_l=-1$.

Group the common positions as in
Section~\ref{sec:octmultisection}. Take every stabilizer
image $J\subset H=\ker\chi_{2\oplus l}$, with size of group
$s=8/|J|$, and allow repetitions. Use the mask
\[
        M=\sum_{1\le i<8,\ \chi_i|_J=\chi_2|_J}2^i .
\]
Set the three row coordinates on absent modes zero.
Take $t_2=2$ and $t_l=\pm2$ at the representative.
For the two possible extra positions use singletons,
with just the respective half mode allowed and
corresponding $t_i=4$. Use the same representative
row bounds as in Section~\ref{sec:octmultitwins}.
In forming multisets impose the exact cross totals
and norm totals of the two half columns, with
$\sum s t_i^2\le24$ on each remaining column.
For the local congruences of that section retain
the same input $w'$. In the sum off induction use
the additional weight
\[
       \frac{\chi_2(g)t_2+\chi_l(g)t_l}{4}
\]
on the translate $g\bmod J$, with the orientation
from the translating diagonal. This weight is
$0,1$ or $-1$, being twice the corresponding
entry of $Vw'$ in these coordinates.

For a single group of eight, all candidates have
$n=0,4,8,12$ before the global tests. With
$\epsilon=t_l/2$ at the representative the vacuum
identities give
\[
        J_2(\alpha)=J_2(\beta),\qquad
        \epsilon J_l(\alpha)=J_l(\beta).
\]
Also $v_3(J_2(\alpha))=v_3(\beta)$, so
$v_3(\alpha)=v_3(\beta)\in\Z$ as in
Section~\ref{sec:octmultifork}. Exclude signatures
$\pm\chi_2,\pm\chi_l$, since the single group
has singleton fibers and equal nonzero indicators,
contrary to \eqref{eq:mfpindicator} for that mode.

Use the same projective and leading coefficient
tests as in Section~\ref{sec:octmultitwins} at
$n=0,4$, in the full trace-zero section.
None at $n=0$ has the required leading coefficient.
At $n=8,12$ it suffices to test
$z=\alpha/2^{n/4}$ at precision eight. Use the
$512$ projective unit squares there and each
binary product with no $\sqrt3$ factor, keeping
nonconstant signature. Test
$T(z)\equiv0\bmod8$ and
$T(zE')\subset(32/2^{n/4})\Z_2$ as in
Section~\ref{sec:octmultisparse}.
At all these valuations impose
$\alpha/(128c_Y)\equiv1\bmod2$ and both radical
identities modulo sixteen, allowing an odd scalar.

For multisets of smaller groups, unless there are
extra singleton positions, use the projective
tests at sixteen on each section of mask $M$.
Impose the same ratio condition on the representative
and require the coefficient condition at three
on at least one group. Indeed in the first of
\[
   \sum (s/2) J_2(\alpha)=4J_2(\beta),\qquad
   \sum (s/2)\epsilon J_l(\alpha)=4J_l(\beta)
\]
all summands have valuation at least $v_3(\beta)$.
Test these two identities simultaneously, with
independent odd scalars on the groups.
Use modulus $64$ lowered if necessary to
$8s\cdot 2^{\lfloor n/4\rfloor}$ for any group
so the tests depend only on the available residues.

No common parity case with $w=4$ or with the
two extra positions survives. Each remaining
multiset has just one mask. Write $A$ for a group
of eight, $B$ for two groups of mask $204$,
$C$ for two groups of mask $60$ or $102$, and $D$
for four groups of mask $12$ or $68$. In $B,D$
one has $n=10$ throughout, and in $A,C$ all $n$
are divisible by four. Write $F$ for the possible
failure of common parity. The counts with overlaps
are
\[
\begin{array}{c|rrrrr|r}
 l&A&B&C&D&F&\text{union}\\\hline
 3&3488&2016&772&708&1576&5372\\
 6&0&0&156&156&216&216\\
 7&0&0&0&0&3164&3164
\end{array}
\]
The \rankfile{checks/octmultifourmodes.cc}{verifier} outputs the retained lifts in original
order, marking the five columns by successive bits
starting with the low bit. Bit value $32$ records
the $10940$ lifts set aside at the start.
\end{proof}

\begin{corollary}\label{cor:octmultifourmodes}
There are at most $90300$ signed lifts on $1293$
projections for $218$ orders and $153$ lattices $E$.
\end{corollary}
\begin{proof}
The first list of Corollary~\ref{cor:octmultipairedshift}
splits according to the number of positive masses at
$8,24,40,120$. Exactly $58320$ lifts have fewer than four.
The preceding proposition bounds the part with all four
positive. Thus the four disjoint lists have total size
\[
                    58320+19692+10498+1790=90300 .
\]
Count their images as in Section~\ref{sec:octmultibranches}.
\end{proof}
\section{Two losses at a moved pair of phases}
\label{sec:octmultiphaseangle}

We continue with Proposition~\ref{prop:octmultipairedshift}.
The two local columns have squared norms $2,1$ at
each of $3,5$ and $0,1$ at each of $1,7$.
At $3,5$ call a position mixed if both $v,w$ are
nonzero.

\begin{lemma}\label{lem:octmultiphaseangle}
If the absolute entries agree at every mixed position
of one of $3,5$, then either there are no mixed
positions with equal absolute entries, or every
nonzero entry of $w$ on $3,5$ occurs at a mixed
position with equal absolute entries.
\end{lemma}
\begin{proof}
On the vacuum block at two put $f(T)=C_{T,A_1}/c_T$
and use zero elsewhere. Then
$L=C^\dagger\operatorname{diag}(f) C$ is integral at two
by the local character calculation, using that $C^2$
is a signed permutation. For $n=1,2$ take the vacuum
entry of $(I-L^n)(W_2-U_2)$. It is integral at two
as $U_2$ is integral. Since $C(W_2-U_2)$ is twice
the primitive part of $C W_2$, we need only
$f=(v+\mathrm i w)/(v-\mathrm i w)$ on that part.
The two entries are
\[
   \sum \frac{v^2 w^2}{v^2+w^2},\qquad
   \sum \frac{v^2 w^2(3v^2-w^2)}{(v^2+w^2)^2},
\]
summing over mixed positions on $3,5$ only.
Indeed before combining indices $k,k+8$ the summand
is $v(v+\mathrm i w)(1-f^n)/8$. The relative sign
changes under the diagonal at three, cancelling the
imaginary parts, and opposite phases give equal sums.

On mixed positions the only unequal absolute pairs
are $(3/4,1/4),(1,1/2)$ by the parity and norm
bounds of Section~\ref{sec:octmultifixedphase}.
Each occurs with even multiplicity by the same
diagonal at three. On the other phase at most one
pair of positions can have the first shape, by
the squared norm of $v$. This would contribute
$9/50$ to the difference of the two sums, the other
contributions being integral at two. Thus this shape
is absent. The second shape uses the full squared
norm of $v$ when present and contributes $2/5$ to
the first sum. The equal absolute entries contribute
half their total squared $w$-mass. This last quantity
is dyadic and integral at two, hence zero or one.
In the latter case the full squared norm of $w$
on both phases occurs on the equal pairs.
\end{proof}

\begin{proposition}\label{prop:octmultiphaseangle}
Of the $1790$ lifts of Proposition~\ref{prop:octmultipairedshift},
at most $458$ can occur, on eight projections.
\end{proposition}
\begin{proof}
Take the moved pair $j,k$ there with $k=3$ or $5$.
On $k$ absorb $\epsilon_k$ into $t$ and write
\[
 d=2-\langle v,s\rangle,\qquad e=1-\langle w,t\rangle,
                  \qquad \mu=57/100 .
\]
We claim that $d+\mu e\ge1/10$.
The odd compression sending $v$ to $s$ has spectrum
in $[-1/3,1]$ as in Section~\ref{sec:octmultifivecontact}.
Consequently $\|v-s\|^2\le4d/3$, and $\|w-t\|^2\le2e$
by the norm bound. If the claim fails, then
\[
         (3/2)\|v-s\|^2+\mu\|w-t\|^2<1/5 .
\]
At $v\ne0$ and $|v|\ne|w|$ the difference in
absolute values is at least $1/2$, including $w=0$.
If $t\ne0$, then $|t|\ge|s|$ by the unit calculation
of Section~\ref{sec:octmultifiveodd}. The two positions
given by the diagonal at three would cost at least
\[
                 2\frac{(3/2)\mu}{3/2+\mu}(1/2)^2>1/5 .
\]
If $t=0$, the same error excludes $|w|=1/2$,
and $|w|=1/4$ would require a nonintegral valuation
for the nonzero rational $s$. Thus the only mixed
entries on $k$ have equal absolute values. At
$v\ne0,w=0$ the quotient $s/v$ is a signed odd
reciprocal.

If there is no mixed entry on $k$, then $s=v$
on its support since a nontrivial reciprocal costs
at least $1/6$ in $d$. Equality of norms exhausts
$s$. Movement is therefore possible only on the pure
$w$ positions, giving $e\ge2/5$ as at $j$, impossible.
Otherwise Lemma~\ref{lem:octmultiphaseangle} puts
the entire support of $w$ on mixed positions on $k$.

Use $H$ for the mixed positions with $|t|\ge5|s|/3$
and $h$ for their squared $v$-mass. Off $H$, on
the support of $v$, $s/v$ is a signed odd reciprocal,
and on mixed positions there $|t|=|s|$.
Write $a=\sum_{T\notin H}(v_T^2-v_Ts_T)$.
The same Cauchy--Schwarz estimate as in
Section~\ref{sec:octmultifixedphase} gives
\[
 d+\mu e\ \ge\ a+h+\mu-
            \sqrt{\mu^2+(9/25+6\mu/5)h} .
\]
The expression following $a$ increases from zero
and exceeds $.054$ at $h=1/4$.
On a position moved by $D'$ off $H$ the reciprocal
has denominator divisible by five, by the entry
formula and the unit test at five. Thus $a\ge1/5$
by the four positions in the mixed case and two
in the pure case, impossible. Hence there is
movement in $H$, giving $h\ge1/4$.
If $a>0$, then $a\ge1/12$ by the doubling at three
and the least nonzero mixed weight $1/16$.
This too is impossible. Now $a=0$ gives $|t|=|w|$
on all mixed positions off $H$, so $\|t|_H\|\le\sqrt h$.
Consequently $d\ge2h/5\ge1/10$, proving the claim.

At $j$ the loss is at least $2/5$. The inner product
table thus gives both
\[
       \ell_{24}\le4/5,\qquad
       \ell_8+\mu\ell_{24}\le 703/500.
\]
The six rows of \rankfile{checks/octmultiphaseangle.txt}{\nolinkurl{checks/octmultiphaseangle.txt}}
give the certificates for these tests. We check them in
\rankfile{checks/octmultiphaseangle.py}{\nolinkurl{checks/octmultiphaseangle.py}} using the signed
bounds of
Section~\ref{sec:octmultidisjointangle} with one
interval. After the profile at scale $256$, read $1,2$
for the two signature options. At scale $10^7$ read
$x_0,y_0,z_*$, the same row starting at $x,y,t',u$,
then two nonnegative multipliers $k',m'$.
Add
\[
       k'(\ell_{24}-4/5)
                 +m'(\ell_8+\mu\ell_{24}-703/500)
\]
before division by eight in the lower bound.
This excludes $1332$ lifts. Of those left $198$
allow only the first signature choice and $260$
allow both.
\end{proof}

\begin{corollary}\label{cor:octmultiphaseangle}
There are at most $88968$ signed lifts on $1268$
projections for $217$ orders and $143$ lattices $E$.
\end{corollary}
\begin{proof}
The preceding proposition restricts the fourth list
of Corollary~\ref{cor:octmultifourmodes}.
This gives $58320+19692+10498+458=88968$ lifts.
Count their images on the union.
\end{proof}
\section{Contact in the mode of conductor eight at valuation seven}
\label{sec:octmultisevencontact}

\begin{proposition}\label{prop:octmultisevencontact}
Among the $58320$ signed lifts of
Proposition~\ref{prop:octmultisevenrows} with at most three
positive masses $b_8,b_{24},b_{40},b_{120}$, at most $18750$
can occur, on $292$ projections for $59$ orders and $50$
lattices $E$.
\end{proposition}

We first extend Lemma~\ref{lem:octmultifourthpower}.
Use its notation and keep the hypotheses before the
norm condition, replacing $8V$ by $N=16V$.
Then the congruence there holds modulo $64$.
Indeed $t$ is even on every connected component of
the support graph of $V$ meeting $I$, by
Lemma~\ref{lem:octmulticoordinate}. Restrict to their union.
Thus $V D(t^2/2)V$ is integral by the proof of the lemma.
Put $m=t/2$. Taking powers gives
\[
     N D(m^{2k})N\equiv0\pmod{2^{8-k}}\quad (k=1,2,3).
\]
Now
\[
     -12m^2+3m^4+10m^6\equiv\mathbf1_{m\ \mathrm{odd}}\pmod{64}.
\]
For even $m$ use $m^2\equiv0,4\bmod16$ and for odd
$m$ expand about $m^2=1$ modulo $64$. This proves the
assertion. The norm test and
Corollary~\ref{cor:octmultifourthpower} follow with all
squared norms multiplied by four.

\subsection{An angular condition}

Take $L_{12}=L_{60}=H_5=0$. Use binary indices $i=2,3,6,7$
for $d_i=8,24,40,120$ and put
\[
 B_i=4b_{d_i},\quad J=\{i:B_i>0\},\quad
 \mathcal T_i=2\big(VW_i-(1-B_i/2)W_i\big).
\]
Select the $123$ profiles in
\rankfile{checks/octmultisevencontact.txt}{\nolinkurl{checks/octmultisevencontact.txt}}, all with
$2\in J$. The support of $\mathcal T_2$ must meet induction
at three in the sense of
Section~\ref{sec:octmultifivecontact}. Indeed, without contact
we have on the mode of conductor eight
\[
       0=\langle \mathcal T_2,S_3 W_2\rangle/16
        =\sum w j'(h-1+B_2/2),
\]
using $h=1,-1$ on the first and second masses and $w$
for a weight in \eqref{eq:mbrays}.
This follows by resolving the odd operators first as in
that section.

The \rankfile{checks/octmultisevencontact.txt}{data} start with the seventeen projection coordinates
on scale $32$, followed by the coefficients $x_0,y_0,c_0,z_*$
on scale $10^7$ and the number of intervals.
Use Section~\ref{sec:octmultisevenrows}, adding $c_0$ times
this vanishing sum before dividing by eight, to obtain
$z_0>z_*$. For zero intervals this already contradicts
$z_0\le1/7$. Otherwise read for each interval its upper
endpoint and $x,y,c,t',r_1,\ldots,r_7$ on scale $10^7$,
taking the last endpoint to be $1/7$. Use the same
addition with $c$ instead of $c_0$ in bounding $E_*+t'z_0$.
At five take the last mass $t-v$, as in
Section~\ref{sec:octmultilossangle}. The checks are in
\rankfile{checks/octmultisevencontact.py}{\nolinkurl{checks/octmultisevencontact.py}}.

\subsection{The groups which could supply contact}

Write $I$ for induction and $e_g$ for the vector at $A_g$.
Then
\begin{equation}\label{eq:sevencontactcolumn}
      16Ve_g=16e_g+\sum_{i\in J}\chi_i(g)(\mathcal T_i-B_iW_i).
\end{equation}
The denominator on $I\times I$ is eight in these profiles.
Let $H$ be the subgroup where the active characters agree.
For denominator at least $2^w$ on the induction columns
use the restriction of Section~\ref{sec:octmulticlip}
with modulus $2^w$ on $H$, giving $E'$.
Use the row equations of
Section~\ref{sec:octmultilosspair} on $E'$.
On each even mode impose
$u_d=4\operatorname{sgn}(X_d)x_d$ if $|X_d|=a_d$ and
$u_d=-2\operatorname{sgn}(Y_d)z_d$ if $|Y_d|=b_d>0$,
by the equalities in the Gram bounds of
Section~\ref{sec:octmultifour}.

At $w=3$, if $64\mid\sum_{i\in J}u_{d_i}$
is forced then $8V e_0$ is integral since $u_{d_i}=32\mathcal T_i(Y)$
on an off-induction position of twist one.
Otherwise test also $w=4$. When the lattice restriction
there succeeds, the preceding equations already give
$32\mid\sum_{i\in J}u_{d_i}$. Thus it suffices to take
$8,16$ for the exact denominator $2^w$.
In each case impose integrality of $2^wV e_g$.
Use also at each off-induction position $Y$
\[
   \frac{C_{Y,A_g}}{c_{A_g}}
      \equiv\frac{C_{Y,A_{g+h}}}{c_{A_{g+h}}}
              \pmod{2^w}\qquad(h\in H).
\]
Indeed $V$ fixes $e_g-\chi_2(h)e_{g+h}$, so use
\eqref{eq:octmulticommonentry} on the local character
of $Y$. The equations give $32\mid u_{d_i}$ for
all active indices.

Consider the three families
\[
   \lambda_h(Y)=C_{Y,A_h}/c_Y,\qquad
   R_h(Y)=h(p_Y)/p_Y,\qquad f(Y)=p_Y/c_Y
\]
on the geometric vacuum block at two. Use
\eqref{eq:mfnmom} for each. For $R_h$ use the global
character of $A_h$. On $I$, both $\lambda_h$ and
$R_h$ agree with $\chi_4(h)$ to valuation at least
$3/2$, checking the latter on every projective choice of
$\beta$ as in Section~\ref{sec:octmultisix}. Thus $f$ too
is constant to that precision on $I$. This precision holds
on the entire support of every induction column of $V$.
Indeed in $8V$ the off-induction parts in
\eqref{eq:sevencontactcolumn} have mutually orthogonal
summands of squared norms $2B_i(4-B_i)$. There are
either two summands of norm squared six, or three with
squared norms $6,6,8$. In the latter case their relative
signs vary independently. Apply
Section~\ref{sec:octmultifourthpower} with the extension
above.

Use the stabilizer images and groups on $\mathcal T_2$ as in
Section~\ref{sec:octmultifourmodes}, allowing sizes
$s=1,2,4,8$ and repetitions. Orient with $\mathcal T_2(Y)>0$
and take representatives up to translation. Project
the triangular system onto the $\mathcal T_i$ and seven $x_d$,
setting the modes outside the mask to zero. For
$m=b_{d_i}$ the sums of squares and mixed products on
$\mathcal T_i,x_{d_i}$ are
\[
       128m(1-m),\qquad8192(1-m-X_{d_i}^2),
                     \qquad1024mX_{d_i}.
\]
Subtract the contributions of the chosen groups and
require nonnegative diagonal and determinant. Use the
other square bounds of Section~\ref{sec:octmultilosspair}
as well. Require a common valuation
$n=v_\pi(128c_Y)$ on all translates, and
$n<4(3+v_2(u))$ whenever
$u=\sum_{i\in J}\chi_i(g)\mathcal T_i(Y)\ne0$,
by Lemma~\ref{lem:localadjoint}.

Enumerate $\alpha_Y=128p_Y$ in the trace-zero section of
the lattice attached to $E'$ and its mask, projectively
modulo sixteen after removing $\rho^n$ as in
Section~\ref{sec:octmultisix}. Require residue one
after this removal, by $f(Y)\equiv f(0)\bmod2$ and
the local leading residue. Use the two ratio congruences
for $R_h,f$ just proved, allowing odd scalar factors.
For a possible contact also require the code at three of
Section~\ref{sec:octmultifivecontact} to agree with one
on induction. For $n\equiv2\bmod4$ remove the additional factor
$\sqrt2$ from both entries of $f$ after removing
$2^{\lfloor n/4\rfloor}$. The surviving rows have $4\mid n$.
For size eight and $n>12$ the calculation may first
omit the signature and odd tests, computing only
the congruences to valuation $3/2$.

\subsection{Projected moments}

Choose the first $g$ with $\chi_2(g)=-\chi_i(g)$ for
all other active $i$ and set $a=e_0+\chi_2(g)e_g$.
Thus $8Va=8a+\mathcal T_2-B_2W_2$. Use the four functionals
\[
    \mathcal L_r(d)=\langle8Va,D(d)16Ve_r\rangle,
                         \qquad r=0,1,4,5.
\]
They vanish modulo $128$ on each character function and
on products, with modulus $256$ on a square when the
function is even on induction, by \eqref{eq:mfnmom}.
Apply this to $\lambda_h-\chi_4(h)$ and their products.
Also use products of two integral coordinates of these
differences, including linear combinations of coordinates,
and their cubes, by Lemma~\ref{lem:octmulticoordinate}.
Take four fixed linear combinations modulo $256$,
doubling the conditions modulo $128$.

Choose a group supplying contact, then match the remaining
groups by the norm of $\mathcal T_2$ and these combinations.
Split the ordered remaining multiset at the first group
bringing its cumulative squared norm to at least half.
If contact requires signature $\pm\chi_2$ on the chosen
group, require
\[
 s\mathcal T_2(Y)\le\sum_{Z}s_Z\mathcal T_2(Z),
\]
over other groups allowing this signature or a signature
different from all signed characters. Indeed a repeated
group has a matching copy. Otherwise every position of
the chosen group is self-dual, and its contribution to
\eqref{eq:mfpindicator} with $\mathcal T_2$ in place of $U_8$
is $\pm s\mathcal T_2(Y)$. This uses constancy of the indicator
along the orbit, and duality acting trivially on the
binary quotient, as in Section~\ref{sec:octmultiweights}.
Different character indices give zero.

Finally impose the linear conditions
\[
  \mathcal L_r(d)\equiv0\pmod{128},\qquad
  \mathcal L_r(d^2-1)\equiv0\pmod{256}
         \quad(d=f,R_1,R_2,R_4).
\]
Indeed the functions are one modulo two on induction.
Also, by applying $S$ to $\mathcal T_2$ at the vacuum, use
\[
    \sum_Y s_Y \mathcal T_2(Y) J_2(\alpha_Y)
                \equiv8B_2J_2(\beta)\pmod{128}
\]
over group representatives, with $J_2$ four times the
$\sqrt2$ coefficient. Here $VS e_0=S e_0$.

To detail the last linear check put $z=\alpha_Y/2^{n/4}$
or $z=\beta$. For each possible $f$ modulo valuation
$3/2$ carry the affine span modulo $128$ of
\[
 z,\ z^2,\quad 2(R_h-1),\ R_h^2-1\quad(h=1,2,4),
 \qquad R_h=h(z)/z .
\]
For an odd multiplier add the directions $2z,8z^2$
independently. In the projective sections let the
generators of the tail lattice be $d\in16\mathcal O$.
For size eight with $n>4$ use instead $8\mathcal O$
precision here and omit the global class test in
building the span. In either case the displayed tuple
is affine on these translates modulo $128$.
Indeed terms of degree at least three in the shift
vanish. Quadratic terms vanish in $2(R_h-1)$ and carry
a factor $64$ in $z^2$ and $R_h^2$. In the latter, writing
$x=d/z$ and $y=h(d)/z$, the quadratic part is
$y^2-4R_hxy+3R_h^2x^2$. Mixed products of different
shift parameters thus carry a further factor two, and
each parameter square can be replaced by the parameter
modulo two. Use the difference at each generator $d$
and the direction $2d$ in the first coordinate alone.

Indeed, to represent $k(z+d')$ for an odd multiplier
$k$ and a lattice shift $d'$, first use the scalar
directions at $z$ and the difference for $k^2d'$.
This gives the required square, since
$(k^4-k^2)(d')^2$ vanishes modulo $128$.
It gives all six ratio coordinates as well, since
$8\mid k^2-1$ and their linear terms carry a factor two.
Correct the first coordinate by $(k-k^2)d'$.
When comparing $f$ to valuation $3/2$ one may allow
either sign, since $k\equiv\pm1\pmod4$. This affine check
may ignore the signature and contact requirements from
the earlier enumeration.

On translates use $g(z)$ and the denominators
$128 C_{Y,A_g}/2^{n/4}$ to obtain the two entries for
$f$. Precision $64$ in the denominator is enough after
doubling the first moment and taking the square.
At $w=3$ divide the integer weights of $\mathcal L_r$
by two. At $w=4$ keep the weights, weakening both
congruences by a factor of two. Use $31$ fixed linear
combinations of the resulting coordinates modulo $128$
and the radical condition.

Use \rankfile{checks/octmultisevencontact.cc}{\nolinkurl{checks/octmultisevencontact.cc}}, with
C++17 and assertions. No multiset passes. The numbers
of lifts requiring contact for $B_2=1,2,3$ respectively
are $2304,13152,24114$, proving
Proposition~\ref{prop:octmultisevencontact}.

\begin{corollary}\label{cor:octmultisevencontact}
There are at most $49398$ signed lifts on $740$
projections for $197$ orders and $120$ lattices $E$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:octmultisevencontact} on
the first list of Corollary~\ref{cor:octmultiphaseangle}.
The sum of the four sizes is $18750+19692+10498+458=49398$.
Count their images on the union.
\end{proof}
\section{A leading radical on the remaining half mass at eight}
\label{sec:octmultisevenlead}

\begin{proposition}\label{prop:octmultisevenlead}
Among the $18750$ lifts of
Proposition~\ref{prop:octmultisevencontact}, those with
$L_{12}=L_{60}=H_5=0$ and $b_8=1/2$ are impossible.
The complementary set has $14390$ lifts on $189$ projections,
$48$ orders and $43$ lattices $E$.
\end{proposition}

\begin{proof}
Use the notation and tests of
Section~\ref{sec:octmultisevencontact}, with the following
condition at three in place of contact.
For every induction choice $\beta$,
$J_2(\beta)$ has valuation $v_3(\beta)$,
by the leading test of Section~\ref{sec:octmultiedge}.
This is checked on the projective choices, using the
code at three. Indeed the test uses an even valuation
of the square and a nonzero coefficient of $\sqrt2$
in the residual cube. Both properties are unchanged by
scaling the residue by a unit or taking a conjugate.

As $B_2=2$ we have the exact identity
\[
       \sum_Y s_Y\mathcal T_2(Y)J_2(\alpha_Y)
                              =16J_2(\beta).
\]
By integrality of $\alpha_Y/\beta$, some group has
$v_3(J_2(\alpha_Y))=v_3(\alpha_Y)=v_3(\beta)$.
Here the projection on the $\sqrt2$ component averages
using only denominators prime to three.
Choose such a group and require the leading test
on its code. If the projective section is tested only
to valuation $3/2$ at two, one may leave this test open.

Apply the enumeration to the $4360$ specified lifts.
The active squared norms in $8Ve_0$ are $6,6,8$.
Use \rankfile{checks/octmultisevenlead.cc}{\nolinkurl{checks/octmultisevenlead.cc}} with C++17
and assertions. The tests leave $876$ lifts. In every
remaining multiset there is just one group of size
eight, with $\mathcal T_2(Y)=2$. Thus the group
is regular, exhausting the support of $U_2=VW_2$.

For $864$ lifts we have $(B_2,B_3,B_6,B_7)=(2,1,0,3)$,
$n=4$ and signatures $\pm\chi_2,\pm\chi_6$
on the leading group. The first is excluded by
\eqref{eq:mfpindicator}, as in
Section~\ref{sec:octmultisevencontact}. The second
requires \eqref{eq:mfpsigned} with $D'=\{2\}$
and $L'=\{6\}$, using only the column $U_2$.
The three profiles all fail the angular test there.
In \rankfile{checks/octmultisevenlead.txt}{\nolinkurl{checks/octmultisevenlead.txt}} give
the seventeen projection coordinates on scale $32$,
then $x',y',l,x,y,t',u,r_1,\ldots,r_7,\lambda_6,q_6$
on scale $10^7$, with the single interval $[l,1/7]$.
The exact checks are in
\rankfile{checks/octmultisevenlead.py}{\nolinkurl{checks/octmultisevenlead.py}}.

The last twelve have $n=8$ and profile on scale $32$
\[
     (0,0,0,16,0,8,8,0,-14,32,0,0,8,8,0,0,0).
\]
The lists in \eqref{eq:mbrays} with the second coordinate
at conductor eight omitted give
$8y_0-\widehat y_8>.219$, checked in the \rankfile{checks/octmultisevenlead.py}{same file}.
We claim that the primitive label $T'$ of
Lemma~\ref{lem:octmultiedgepure} exists. Use all
primitive phases of odd twist one as in
Lemma~\ref{lem:octmultipairorbit}, with the notation
of Lemma~\ref{lem:octmultitriple}. Then
\[
 \|v\|^2=8,\quad \|u_5\|^2,\|u_{15}\|^2\le4,\qquad
 8\sqrt8|\widehat y_8|\le\sum_Z |v_Zs_Z|.
\]
In the absence of $T'$ the pointwise estimates in
Lemma~\ref{lem:octmultitriple} apply unchanged.
At $v\ne0$ we have $|s|\le |v|/3$ if both companions
vanish. If only $u_5$ is nonzero and $|u_5|=|s|$
we have $|s|\le |v|/2$. Otherwise
\[
         s^2\le \tfrac49 u_5^2+\tfrac16 u_{15}^2.
\]
In all cases
\[
   |vs|\le \tfrac49 v^2+\tfrac9{16}
               (\tfrac49 u_5^2+\tfrac16 u_{15}^2).
\]
Indeed in the exceptional case use
$x-x^2/4\le7/16$ on $[0,1/2]$, with $x=|s/v|$.
This gives
$\sqrt8|\widehat y_8|\le4/9+11/64<.219\sqrt8$,
a contradiction since $y_0<2^{-440}$.

Finally the group has eight nonunits. Apply the
argument with $T'$ in Lemma~\ref{lem:octmultiedge}
to $S U_2=T_2^8 S W_2$. It uses just this column,
the regular group and the primitive label, and
gives the required contradiction.
\end{proof}

\begin{corollary}\label{cor:octmultisevenlead}
There are at most $45038$ signed lifts on $637$
projections for $194$ orders and $114$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultisevencontact} use
Proposition~\ref{prop:octmultisevenlead} on the first list.
The four lists have a total of $14390+19692+10498+458=45038$
entries. Count their images as before.
\end{proof}
\section{Rational entries on two linked phases}
\label{sec:octmultiphaseorbits}

Keep $j,k,d,e,\mu$ from
Proposition~\ref{prop:octmultiphaseangle}, choosing
the linked phases on which $Cw_Y$ has nonzero mass
in the proof of Lemma~\ref{lem:octmultipairedshift}.
Thus $j=1$ or $7$, and $k=5$ or $3$ respectively.

\begin{lemma}\label{lem:octmultiphaseorbits}
On phase $k$, if every position moved by $D'$ is
mixed, at least eight positions are moved.
\end{lemma}
\begin{proof}
Project $w_Y$ to a simultaneous eigenspace of the two
diagonals with parameter $-1$ at two and at three,
choosing a component $z$ for which $Cz$ is nonzero
on phase $j$. These commuting involutions preserve
the phases and commute with $C$. The projection is
rational. The vector $z$ is still fixed by $D_5$ and
dyadic upper unipotents, and has eigenvalue $-1$
under $D'$.

By Lemma~\ref{lem:localcolumns}, $Cz$ has entries
in $\Q(\mathrm i)$, the fixed field of the parameter five
in $\Q(\zeta_{16})$. By the eigenvalue at $-1$ at two
they are either all rational or all in $\mathrm i\Q$.
The proof of Lemma~\ref{lem:octmultipairedshift} gives
equal squared norms at $j,k$, since each also has the
same norm as its opposite phase. For the latter assertion
the parameter three at two acts by a sign on $z$,
since three is generated by $5,-1$ modulo sixteen.

Orient each position at $j$ by the sign of its entry
of $w$, the local column at conductor twenty-four.
Here $D'$ acts by permutations. Thus $Cz$ is supported
on even cycles, and every moved position has absolute
local entry $1/2$ and costs at least $1/5$ in the loss
at $j$. Four such positions would give
\[
          \delta\ge 1/20+2/(5\sqrt3)>.273
\]
by Proposition~\ref{prop:octmultiphaseangle}.
Hence $Cz$ has just two nonzero positions at $j$,
with equal absolute value $a>0$.

At $k$ the nonzero entries of $Cz$ are on moved
positions. On mixed positions orient by $v$.
Again only even cycles of $D'$ contribute.
The diagonal at three with parameter $-1$ pairs
such cycles since it reverses the relative sign of
$v,w$ while $D'$ preserves it. The absolute entries
of $Cz$ agree on each such pair of cycles. If there
were fewer than eight nonzero entries at $k$, there
would be just four, of a common absolute value $b$.
This gives $2a^2=4b^2$, impossible for nonzero
rational $a,b$.
\end{proof}

\begin{proposition}\label{prop:octmultiphaseorbits}
In Proposition~\ref{prop:octmultiphaseangle} at most
$198$ lifts can occur, on four projections, all with
distinct signature indices on $A$.
\end{proposition}
\begin{proof}
We show that $d+\mu e\ge1/5$. Suppose otherwise and
keep the phase sign absorbed in $t$. Charge to a set
of positions its contribution to
\[
         \tfrac12\big(c\|v-s\|^2+\mu\|w-t\|^2\big),
                            \qquad c=3/2 .
\]
This total is at most $d+\mu e$.
On two positions interchanged by the diagonal at three,
with $|t|\ge r|s|$ and $r|v|\ge |w|$, the charge is at least
\[
          A(r)(r|v|-|w|)^2,\qquad A(r)=\frac{c\mu}{c+\mu r^2},
\]
by minimizing a quadratic. Here and below one can
pair positions of opposite relative sign.

No mixed position has unequal absolute entries.
Indeed at $(|v|,|w|)=(1,1/2)$ the case $t=0$ costs
at least $c/4$ since $|s|\le1/2$. Otherwise
$|t|\ge3|s|/2$ by the integral valuation of $v-\mathrm i w$,
and $A(3/2)>1/5$. At $(3/4,1/4)$ both global entries
are nonzero. If their absolute values agree, then
$|s|\le1/4$ by the signed reciprocal argument at
valuation $-2$. Otherwise use $A(5/3)>1/5$.
Here the restrictions on $s,t$ are those of
Sections~\ref{sec:octmultifiveodd} and~\ref{sec:octmultifixedphase}.

On a pure $v$ position with $t\ne0$, the two positions
cost at least
\[
                      A(3/2)(3/4)^2>.1728 .
\]
If moved by $D'$ there are at least four positions.
A moved pure $v$ position with $t=0$ already costs
at least $c(1/2)^2(4/5)^2=.24$ together with its
translate. Thus every moved position has $w\ne0$.

First suppose there is a moved pure $w$ position.
By Lemma~\ref{lem:octmultiphaseangle} there are no
mixed positions at $k$. If $s\ne0$ at this position,
the diagonals at three and five give at least four
positions, exhausting $w$. On them $|t|\le2|s|$ by
the odd rational part in the norm-one unit calculation.
Thus on the complement of the support of $v$ we
have $\|s\|^2\ge(1-e)^2/4$. On the support of $v$
the squared distance to $s$ is at least $d^2/2$.
Consequently
\[
      d\ge\tfrac34\big(d^2/2+(1-e)^2/4\big),
\]
impossible for $d+\mu e<1/5$. Indeed
$d-3d^2/8$ increases up to $1/5$ and the substitution
$d=1/5-\mu e$ already gives a strict contradiction.

If $s=0$ there, two moved positions have
$|t/w|\le1/5$. Hence $\langle w,t\rangle\le.8$
by Cauchy--Schwarz, using at most $.1$ in the inner
product on the pair and at most
$\sqrt{.5(1-.02)}$ on its complement at this maximum.
Their charge is at least $\mu(1/2)^2(4/5)^2>.091$,
excluding $t\ne0$ at any pure $v$ position.
Then $d<.2-.2\mu<1/6$, so the reciprocal test
gives $s=v$ throughout. All nonzero $w$ entries
now have signed odd reciprocals and $e\ge2/5$,
a contradiction.

It remains that all moved positions are mixed.
By Lemma~\ref{lem:octmultiphaseorbits} their squared
$v$-mass is at least $1/2$. Use $H,h,a$ as in
Proposition~\ref{prop:octmultiphaseangle}.
Each moved position in $H$ costs at least
$A(5/3)(2/3)^2 v^2/2$. Outside $H$ the cost is
at least as large since the reciprocal has
denominator divisible by five. Thus the moved positions
cost at least $A(5/3)/9>.0308$. This excludes $t\ne0$
on any pure $v$ position. We can therefore apply
the same lower bound
\[
          d+\mu e\ge a+h+\mu-
                    \sqrt{\mu^2+(9/25+6\mu/5)h}.
\]
Any movement outside $H$ gives $a\ge1/5$.
Consequently $h\ge1/2$, and the part following $a$
exceeds $.149$. A nonzero $a$ is at least $1/12$,
so $a=0$. Now $d\ge2h/5\ge1/5$ as before. This
proves the bound in all cases.

The loss at $j$ is at least $2/5$ and $\mu<1/\sqrt3$,
so $\delta\ge1/10+1/(5\sqrt3)>.215$. Of the four
profiles only two pass the upper bound of
Section~\ref{sec:octmultifixedphase}, accounting for
$96$ and $102$ lifts respectively. This is checked by
\rankfile{checks/octmultiphaseorbits.py}{\nolinkurl{checks/octmultiphaseorbits.py}}.
\end{proof}

\begin{corollary}\label{cor:octmultiphaseorbits}
There are at most $44778$ signed lifts on $633$
projections for $194$ orders and $112$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultiphaseorbits} restricts the
fourth list of Corollary~\ref{cor:octmultisevenlead}.
This gives $14390+19692+10498+198=44778$ lifts.
Count their images on the union.
\end{proof}
\section{Balanced primitive phases at eight and one hundred twenty}
\label{sec:octmultipairbalanced}

Use binary indices on $W,U$ and the masses of
Proposition~\ref{prop:octmultipairpeak}. We treat the
$2706$ lifts at $(2,7)$, where
$8V$ is integral on induction columns and $U_2\pm U_7$
are integral. Write $D_l=W_l-U_l$, $D^\pm=D_2\pm D_7$.

\begin{proposition}\label{prop:octmultipairbalanced}
None of these lifts permits both $U_2,U_7$ integral.
At most $1542$ lifts can occur at $(2,7)$, giving
at most $9334$ for the three pairs together.
\end{proposition}

The profiles $32(b_{12},b_{60},r,v)$ at $(2,7)$ are
\[
   (8,16,-14,28),\quad (8,24,-10,32),\quad
   (16,0,-14,32),\quad (16,0,-10,32),\quad (16,0,-10,28).
\]
Throughout $X_8=Y_8=0$. For the last two profiles
$X_{120}=Y_{120}=0$ as well. Retain the notation
$\ell_d=-\sqrt d\,\widehat y_d$.
At conductor eight the means of $P',Q'$ of
Section~\ref{sec:octmultianglesgram} are at least
$-1/3,-2/3$ respectively. Indeed on either level
the occupied coordinate is balanced in sign and
the odd product is between $-1/3$ and one.
At five the negative mean of $P'+Q'$ is bounded by
$1-r$, using the three dyadic types.
Consequently with $\gamma=1/\sqrt{15}$ we have
\[
 \frac{2/3-\ell_8+\gamma(1-\ell_{120})}{\sqrt8}
 \le
 \frac{1+b_{12}}{\sqrt{12}}+\frac{1+b_{60}}{\sqrt{60}}
 +\frac1{\sqrt8}+\frac1{\sqrt{40}}+\frac1{\sqrt{24}}
 +\frac{3}{2\sqrt{120}}+\frac{1-r}{\sqrt5}
 -2+10^{-10}
\]
by $p_0+y_0$. This gives $\ell_8>.50$ on all five profiles.
Thus Lemma~\ref{lem:octmultipairorbit} supplies the
primitive label $T'$ throughout.

\smallskip\noindent\emph{Integral supports.}
Use \rankfile{checks/octmultipairbalanced.cc}{\nolinkurl{checks/octmultipairbalanced.cc}} and its \rankfile{checks/octmultipairbalanced.py}{driver}.
Try both supports integral as in
Section~\ref{sec:octmultipairwhole}, checking the same
lattice hypotheses on the tightened lattices $E'$.
The argument excluding a regular orbit on $U_2$ still
applies by the preceding bound. Every surviving pair of
groups on $U_2$ again has sizes four, masks in $\{60,84\}$,
$n=8$ and $U_7$ zero there. Repeat
Section~\ref{sec:octmultipairnine} on these groups.
This gives no match and proves the first assertion.

\subsection{Entry sizes on the last two profiles}
\label{sec:octmultipairbalancedsize}

Hereafter use just the last two profiles, with
\[
          2(2/3-\ell_8)+2\gamma(1-\ell_{120})<.0102 .
\]
Use $v,w,s,t$ and inner products $q_k,r_k$ on
primitive phases as in Section~\ref{sec:octmultifivecontact}.
The letter $v$ from here on denotes the column.
At each phase the local columns are unit vectors
and each global norm is at most one. We have
\[
     8\sqrt2\,c_Z=v-\mathrm i w,\qquad
     8\sqrt2\,p_Z=s+\gamma t.
\]
In this calculation $4v,4w$ are integers of the same
parity. Indeed put $\mathrm i=c\sqrt{15}$ at two,
$c\in\Z_2^\times$. As in \eqref{eq:wavepeakdiv} the
unramified retraction on the columns $0,4$ gives
$8\sqrt2\,v\pm8c\sqrt{30}\,w\in\Lambda'$.
For $T=\Tr/4$, both $T(\sqrt2 E'),T(\sqrt{30}E')$
equal $8\Z_2$, as checked on these lattices.
Adding and subtracting gives the integrality at two,
and the displayed containments give the parity.
Away from two use local column integrality.
Where both local entries occur the diagonal at three
gives two distinct positions, so the absolute values
are at most $1/\sqrt2$. It follows that
$|v|=|w|=1/4$ or $1/2$ there.

We give details of the bounds since the small entries
will be used for a congruence. Call positions with both
local entries mixed. Where $st\ne0$ the norm-one unit
$(\sqrt{15}s+t)/(\sqrt{15}s-t)=a+b\sqrt{15}$ has
$a,b\in\Z$, $|a|\ge4$. Thus
\[
     \rho=|t/s|=\sqrt{15(a-1)/(a+1)},\qquad
     3\le\rho\le5,\quad
     \rho=3\ \text{or}\ \rho\ge15/4 .
\]
For positive $a>4$ this uses $a\ge31$, by trying
$1\le |b|\le7$. On a mixed position $st\ne0$
by the nonintegral valuation of $v-\mathrm i w$ and
Lemma~\ref{lem:localentry}. Where the same single mode
occurs on both sides, the corresponding ratio $s/v$
or $t/w$ is the reciprocal of a signed odd integer, as
in Section~\ref{sec:octmultifivecontact}. At $\rho=3$
on a mixed position the same assertion holds for
$s/v$, by integrality of $4\sqrt2(5\pm\sqrt{15})/s$
and the valuation comparison.

Represent the phases by $1,3,5,7$, with the same
values at $k+8$. Put $\epsilon=-1,-1,1,1$
respectively. Since $q_k\ge-1/3$, the inner product
table gives $q_3,q_5>1-.0102$.
On either of these phases the squared mass $m$ of
$v$ on mixed positions is zero or at least $1/4$
by the norm and the parity. If positive, then
\[
               q_k\le1-m+\sqrt m/3 .
\]
Indeed the mixed terms use $|s|\le |t|/3$, and on
a pure local $v$ position the bound $|s|\le|v|$
follows from the reciprocal rule or $|s|\le1/3$.
This is impossible, so $m=0$. On the support of $v$
the bound $\|s-v\|^2<.0204$ now forces $s=v$
since $|v|\ge1/2$. Then on the support of $w$
we have $t=\epsilon w$ by the reciprocal test and
$\|t-\epsilon w\|^2<.0204/\gamma$.

At $k=1,7$ we consequently have
\[
       q_k+1/3+\gamma(1-\epsilon r_k)<.0102,\qquad
       \tfrac34\|s+v/3\|^2+
              \tfrac\gamma2\|t-\epsilon w\|^2<.0102 .
\]
The second bound uses the compressed odd spectrum
$[-1/3,1]$ on the first column. On a pure local $v$
position one must have $t=0$. Otherwise $s\ne0$ by
the bound, and even minimizing
$3(s+v/3)^2/4+9\gamma s^2/2$ at $|v|\ge1/2$
exceeds $.0102$. On a pure local $w$ position
one must have $s=0$. Otherwise $t\ne0$ and two
positions by the odd diagonal cost at least twice
the minimum of
$3t^2/100+\gamma(t-\epsilon w)^2/2$
at $|w|\ge1/2$, again too much.
Here $t=\epsilon w$ by the reciprocal test.

At a mixed position write $\tau=\epsilon t/w$.
This is positive by the squared bound and doubling.
To the first loss $q_k+1/3+\gamma(1-\epsilon r_k)$ add
\[
          a_*\sum_{\rm mixed}w^2(\tau^2-1)\le0,\qquad
              a_*=(1/3+\gamma)/2 ,
\]
using $\|t\|\le1$ and equality on the pure $w$
part. The pure $v$ contribution is
$v^2(1/3+s/v)$, nonnegative by the reciprocal test
since the squared bound excludes $s/v=-1$.
On the mixed part the contribution is at least
\[
         w^2\big(a_*(1+\tau^2)-(\gamma+1/\rho)\tau\big).
\]
This is $w^2a_*(\tau-1)^2$ for $\rho=3$ and
exceeds $.06w^2$ otherwise by completing the square.
There can thus be at most one pair with $\rho>3$,
and it has $|w|=1/4$.
For $\rho=3$ the reciprocal test gives $\tau=1$
or $\tau\le3/5$, since $\tau=3$ costs too much.
The second alternative costs more than
$.0058$ on its pair and therefore cannot coexist
with $\rho>3$. If there is no $\rho>3$, use
the original loss, to which this alternative contributes
at least $(1/3+\gamma)(1-3/5)/8$. Thus always
$\tau=1$ at $\rho=3$. The squared error now gives
$s/v=-1/3$ there, and on the pure $v$ part the
least positive contribution is at least
$(1/3-1/5)/4$. We obtain $s=-v/3$ throughout
that part.

At the exceptional pair, if present, $\tau\le1$ by
the norm of $t$. Write
\[
           s/v=-1/3+d,\qquad t/w=\epsilon(1+e).
\]
Then $d>0$ by $\rho>3$. Since $q_1=q_7$ and
$r_1=-r_7$, the pair occurs on both phases with
the same $d,e$, or on neither, when we put $d=e=0$.
Thus
\[
           \ell_8=2/3-d/16,\qquad \ell_{120}=1+e/16.
\]
Both $\ell$ values are integral at two. Indeed
repeat the odd linear system in
Section~\ref{sec:octmultipairpeak} with
$\mathcal Y=128y$ and test valuations $0,\ldots,4$ for
$2J_8(\mathcal Y),30J_{120}(\mathcal Y)$.
These are $-32\ell_8,-32\ell_{120}$, respectively.
All tests fail, giving $d,e\in16\Z_2$.

\subsection{Two integral operators}

On the vacuum block at two use
\[
     K=C^{-1}\operatorname{diag}(p_Z/c_Z) C,\qquad
     L=C^{-1}\operatorname{diag}(\lambda_Z) C,\qquad
     \lambda_Z=C_{Z,A_1}/c_Z .
\]
Both are integral at two by the local character
argument of Section~\ref{sec:octmultifour}, since
$C^2$ is a signed permutation. On primitive positions
\[
  \lambda_Z=\frac{v+\mathrm i w}{v-\mathrm i w},\qquad
  p_Z/c_Z=\frac{s+\gamma t}{v-\mathrm i w},\qquad
  C D_2=\sqrt2\,v,\quad C D_7=-\mathrm i\sqrt2\,w .
\]
Both columns vanish elsewhere.
Write $[f]=C^{-1}\operatorname{diag}_{\rm prim}(f) C$,
zero on the other levels before conjugation.
Let $\kappa=\sqrt2\cos(\pi k/4)$, so that
$\epsilon=-\sqrt2\sin(\pi k/4)$.
With $P$ the projection to $T_2=1$, we use
\[
     [\kappa]D_2=2B_2,\qquad
     [\epsilon]D_7=2B_7,\qquad P B_l=B_l .
\]
Here $B_l$ vanishes on induction and has entries
$\pm z_l/64$ for the rows of
Section~\ref{sec:octmultipairsaturate}, using binary
indices. In contrast $[\kappa]D_7,[\epsilon]D_2$
and $[\kappa\epsilon]D_l$ project to zero under $P$.
Indeed in the upper average for
$P C^{-1}T_2^2 C W_l$, the Gauss sum in
\eqref{eq:o48gram} retains exactly the character
$\kappa$ or $\epsilon$ on the primitive level.
Thus the two projections displayed above are
$2\sqrt2 P R_2 W_l/\omega_l$ up to sign, with
norm four by that formula, attaining the entire norm
of the original columns. Their induction coefficients
vanish by $Y_8=Y_{120}=0$.

Let $M_k$ be the squared mass of $v$ on the mixed part
at $k=1,7$. Put $S_0=M_1+M_7$. At the vacuum,
\[
 \begin{split}
 (L^2 D^+)_{A_0}&=2-S_0,\\
 (K D^-)_{A_0}&=1/3+S_0/6+c(M_7-M_1)/2-d/16 .
 \end{split}
\]
Indeed $\lambda^2=-1$ precisely on the mixed part
and $D^-=L D^+$. For the second entry sum
$(v+\mathrm i w)\lambda(s+\gamma t)/4$ on
$k=1,3,5,7$. The real factor multiplying $s$
after cancellation of cross terms is $v$ on pure
positions and $-v$ on mixed positions. The factor
multiplying $t$ is $-cw$ on pure positions and
$cw$ on mixed positions. Thus the $e$ terms cancel.
Integrality implies that $S_0$ is integral and
$S_0+3c(M_7-M_1)\in2\Z_2$. As each $M_k$ is in
$\frac14\Z$, both are integers.

Suppose both are zero. Then
\[
         K D^\pm=D_2/3-4 B_2/3\pm2c B_7 .
\]
These two integral columns imply that $4B_7,8B_2$
are integral, and off induction
\[
                  u_2+4z_2+2z_7=0\bmod64 .
\]
If instead only $M_k=1$, its selector on the primitive
indices is $(1+\kappa)(1+\epsilon_k\epsilon)/4$,
where $\epsilon_k$ is the sign at $k$. Consequently
\[
          P L^2 D^\pm=D^\pm/2-B_2\mp\epsilon_k B_7 .
\]
Subtract to see that $D_7-2\epsilon_k B_7$ is integral.
Thus $u_2+2z_7=0\bmod64$ since $D^\pm$ are integral.
For each of these two additional linear congruences,
the system of Section~\ref{sec:octmultipairsaturate}
now forces $u_2=0\bmod64$, contrary to the first
assertion of the proposition.

\smallskip\noindent\emph{Two full mixed phases.}
Suppose $M_1=M_7=1$. On these phases $L$ sends the
columns $D_2,D_7$ to $-D_7,D_2$ respectively, read
after applying $C$. On the other two it sends them to
$D_2,-D_7$. Thus $P L D^-=-2B_2$ is integral.

Let $I$ select the exceptional positions from the
two phases, including also the indices shifted by eight.
Put $Z_l=[I]D_l$, $Z'_l=[\epsilon I]D_l$. Then
$32Z_2,32Z_7$ are integral and congruent modulo two,
and likewise with primes. To see this, take the
orbits of the positions under the dyadic diagonals.
On either phase there are two positions exchanged
by the diagonal at $-1$ since their relative signs
are opposite. The diagonal at $3$ interchanges $k,k+8$,
and the diagonal at $9$ fixes the positions with positive
sign by the two nonzero columns. Thus use four translates
indexed by odd $a$ modulo eight.
At one representative $T$ we have $32c_T=\zeta_8^j$
for odd $j$, so
\[
    32\overline{C_{Y,T}}=A+B\zeta_8+C'\mathrm i+D\zeta_8^3
\]
has integral coefficients at two by the local ratios
and the diagonal at nine. The translate sum for
$32Z_l(Y)$ is the trace of this number times
$(C D_l)_T$, since the two column signs cancel in
Galois conjugation. The second factor is
$\pm\sqrt2/4$ or $\pm\mathrm i\sqrt2/4$.
The traces are therefore $\pm(B-D)$ and $\pm(B+D)$,
which proves the congruences.

Put $H=d Z_2+c e Z'_7$. Then $2H,2L H$ are integral
and congruent modulo two since $LZ_2=-Z_7$ and
$LZ'_7=Z'_2$. Reading the phase multipliers gives
\[
 \begin{split}
 K D^+&=D_2/3-4B_2/3+2c B_7+H,\\
 P K D^-&=P L K D^+=D_2/2-B_2+D_7/6-c B_7+P L H.
 \end{split}
\]
Doubling the second expression shows $2B_7$ is integral
since $D_2+D_7/3$ is integral. Doubling the first now gives
\[
       2D_2\equiv 2H\equiv 2L H\equiv 2L D_2\pmod2 .
\]
Projecting, $2P L D_2=D_2-D_7-2B_2$.
The diagonal at five fixes $D_2,B_2$ and negates $D_7$,
so subtraction gives $2D_7=0\bmod2$.
Both columns are integral, again impossible.

The \rankfile{checks/octmultipairbalanced.cc}{verifier} uses seven tightened lattices at $(2,7)$,
with $398$ keys for the integral attempt and $2598$
lifts reaching its last test. Removing the two profiles
just excluded leaves $9334$ lifts on $73$ projections,
$40$ orders and $34$ original lattices.
This proves Proposition~\ref{prop:octmultipairbalanced}.

\begin{corollary}\label{cor:octmultipairbalanced}
There are at most $43614$ signed lifts on $623$
projections for $194$ orders and $111$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultipairbalanced} restricts the
third list of Corollary~\ref{cor:octmultiphaseorbits}.
This gives $14390+19692+9334+198=43614$ lifts.
Count their images on the union.
\end{proof}
\section{Unequal parity of the two half columns}
\label{sec:octmultifourparity}

\begin{proposition}\label{prop:octmultifourparity}
In the notation of Proposition~\ref{prop:octmultifourmodes},
at most $1312$ of the $4956$ possibilities $F$ can occur.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifourparity.cc}{\nolinkurl{checks/octmultifourparity.cc}}, starting with
the records of Section~\ref{sec:octmultifourmodes}.
We treat $U_2\not\equiv U_l\bmod2$, so $w=3$ in
Section~\ref{sec:octmultitwins}. The columns at both
half masses are integral and the four $t_i$ are integral.
For $i=2,l$ separately form groups with
$a=U_i(Y)>0$ on an oriented representative, taking
$s$ for their size as in Section~\ref{sec:octmultisection}.
The possibilities are $a=1,2$ and
$s=1,2,4,8$ with $\sum sa^2=8$.
Take every stabilizer image $J$ of size $8/s$.
Its sign is $\chi_i|_J$, so use the mask of nonconstant
characters with this restriction.

Enumerate $x,t$ as in Section~\ref{sec:octmultitwins},
using the exact cross total on $i$, also on the other
half mode if it already uses all its squared norm.
Require the individual squared bounds on all four
$t$ columns and the summed $x$ bound at $i$.
For $l=3$ omit the single pair on $U_2$ with mask $6$,
thus types $1,2$. Indeed, by the argument at
\eqref{eq:octtwinsdom}, its signature has to be
$\pm\chi_1$ and
\[
            -\widehat p_8\le
         \sqrt{B_1-\widehat p_{12}^2},
\]
using $B_1$ in binary notation. This is impossible
on all four profiles. The angular check in
\rankfile{checks/octmultifourparity.py}{\nolinkurl{checks/octmultifourparity.py}} uses
\rankfile{checks/octmultifourparity.txt}{\nolinkurl{checks/octmultifourparity.txt}} in the format of
Section~\ref{sec:octmultitwins} without the type
entry. Use just target $2$ and a single source $1$,
so the cost before division by eight is
$u^2/(4\lambda)$.

\subsection{The global values}

On each half column the vacuum equation is
\[
                \sum sa J_i(\alpha_Y)=8J_i(\beta).
\]
Use the projective tests of Section~\ref{sec:octmultifourmodes},
including $\alpha_Y/(128c_Y)\equiv1\bmod2$.
Require the leading coefficient at three on at least
one group when $i=2$, since $J_2(\beta)$ has valuation
$v_3(\beta)$ and $v_3(J_2(\alpha_Y))\ge v_3(\beta)$.
For a singleton the value is a rational multiple
of $\sqrt{D_i}$, with $n\equiv2\bmod4$, so
$v_2(J_i(\alpha_Y))=2+\lfloor n/4\rfloor$.
Allow the leading coefficient there.

For $s<8$ use the test at sixteen on
$\alpha_Y/\rho^n$ in the indicated mask, except
for the singleton just described. Evaluate the
vacuum equation by valuations, capped at $p$,
the minimum of seven and the values
$4+\lfloor n/4\rfloor+v_2(sa)$ for nonsingletons.
On adding two terms with equal valuation $j<p$
allow every result of valuation at least $j+1$.
For $s=8$ we have $n=0,4,8,12$. Use the test
at sixteen as before at $0,4$, and the test
at eight of Section~\ref{sec:octmultifourmodes}
at $8,12$. Compare valuations in
$J_i(\alpha_Y)=J_i(\beta)$ capped at four.
For $i=2$, $s=8$ impose the leading coefficient
test at three when $n=0,4$. When $n=8,12$ use
only its necessary valuation parity, excluding
the factor $\sqrt3$. For $i\ne2$ allow this factor
at $n=8,12$.

On the same choices require that
\[
        \sum \pm\frac{sa}{8}
            \sum_{g\in G}\chi_i(g)
                \operatorname{sgn}(g(\alpha_Y))=0 .
\]
Indeed the inner sum divided by $8$ is the average
sign of $U_i/a$ over the oriented group after restoring
the positive basis. The indicators on a genuine orbit
of self-dual labels agree by
Corollary~\ref{cor:rotationparity}, so this follows
from \eqref{eq:mfpindicator}. In a non-self-dual orbit
each fiber has even size since duality acts trivially
on $K$. Its copies admit cancelling signs.

\subsection{Local tests}

For $f$ as in Section~\ref{sec:octmultitwins} put
$m_g(Z)=16V_{A_g,Z}$, $I$ the induction set and
$I_H=\{A_g:g\in H\}$ for $H=\ker\chi_{2+l}$.
For $g=0,1,4,5$ require
\[
  2\sum_Z m_g(Z)w(Z) f(Z)\equiv
  \sum_Z m_g(Z)w(Z) f(Z)^2\equiv0\pmod{32d}
\]
with
\[
  (w,d)=(\mathbf1_I+U_i,2),\qquad
  (w,d)=(2\mathbf1_{I_H}+U_2+U_l,4).
\]
Indeed $w/d$ is $V$ applied to $(W_0+W_i)/2$ or
to $w'$ in that section. Use the same integrality and
square congruence. For efficiency take eight fixed
integral linear combinations of these tests. Use
the first congruences to match two parts of weight
four in $\sum sa^2$, allowing a single group of
weight eight. The two parts always exist in the
nonsingle case since all weights are powers of two.
The same combinations with the extra bit of precision
give the second match between the two half columns.
In the sums over $g$-translates use the local ratios
with translated denominator and numerator as in
Section~\ref{sec:octmultifourmodes}.

On each individual row restore $z$ and $u_{12},u_{60}$
from the same linear equations, with
$u_{d_j}=32t_j$ on the four primitive modes.
Use the Gram matrices and subtraction test of
Section~\ref{sec:octmultithreegram} for all six even
conductors, and the $x_5,z_5$ matrix of
Section~\ref{sec:octmultifiveblocks}.
At five we have $u_5=0$ or $L_5=1-v=1/8$
and $u_5=2z_5$ by that matrix.
On the latter rows omit the following test at four.

For the three rotations at two, four, eight
use the entries scaled by $128$ as in
Section~\ref{sec:octmultithreegram}. At eight these
are $8m_g$ and at four the displayed formula there
applies for $u_5=0$ and $L_5=0$.
Require their valuations in uniformizer units
to be at least $n+2$ off induction on the support.
Indeed on induction the rotations scaled by $128$
are even by direct substitution. At four with
$L_5=0$ use the vacuum formula of that section,
and at two this holds also for $L_5=1/8$.
The diagonal adjoint functions
$|R_{A_h,Y}|^2/|c_Y|^2$ of
Lemma~\ref{lem:localadjoint} are therefore even
on induction. By Lemma~\ref{lem:octmulticoordinate}
they are even throughout the support, as every
such row meets an induction column of $V$.

Match the shared groups by $s$, mask, $n$, absolute
$t$ entries and the common residue of the normalized
local row modulo two. Count each shared group only
once for the two remaining squared bounds on $t$.
Require some position of unequal parity.

In the output a triple describes the shape, listing
first the shared groups, then the groups
private to $U_2$ and those private to $U_l$.
Use $0$ for an empty list, $8$ for one group of eight,
$2$ if an entry of magnitude two occurs, and $4$
otherwise. The counts with $U_2,U_l$ of unequal parity
are
\[
\begin{array}{c|rr}
 l&\text{tested}&\text{retained}\\\hline
 3&1576&304\\
 6&216&216\\
 7&3164&792
\end{array}
\]
For each excluded possibility clear bit $16$.
A lift is excluded only if its mask is then zero.
The nonzero masks account for $16048$ lifts on
$296$ projections, $124$ orders and
$52$ lattices $E$.
\end{proof}

\begin{corollary}\label{cor:octmultifourparity}
There are at most $39970$ signed lifts on $562$
projections for $186$ orders and $107$ lattices $E$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:octmultifourparity} on the
second list of Corollary~\ref{cor:octmultipairbalanced}.
This gives $14390+16048+9334+198=39970$ lifts.
Count their images on the union.
\end{proof}
\section{A primitive label with four active modes}
\label{sec:octmultifourpure}

\begin{proposition}\label{prop:octmultifourpure}
For the $5108$ lifts with two half masses in
Proposition~\ref{prop:octmultifourparity}, the label $T'$
of Lemma~\ref{lem:octmultiedgepure} exists.
Hence alternative $A$ of
Proposition~\ref{prop:octmultifourmodes} is impossible.
In the branch of four active modes at most $14640$
lifts can occur, on $280$ projections, $119$ orders and
$48$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifourpure.py}{\nolinkurl{checks/octmultifourpure.py}}.
We have $Y_8=-1/2$. As in
Lemma~\ref{lem:octmultitriple}, work at a single dyadic
phase $k=3$ or $5$ of order sixteen, with odd twist one.
Keep $v=\sqrt2 C W_2$, $s=\sqrt2 S W_2$ on these positions,
now with all three companions. Thus, for $F=3,5,15$ and
$i=3,6,7$ respectively,
\[
      w_F=\omega_{8F}\sqrt2 C W_i,\qquad
      u_F=\sqrt{2F}\,S W_i .
\]
These are rational columns. On each phase we have
\[
 \|v\|^2=2,\qquad \langle v,s\rangle=-2\sqrt8\widehat y_8,
 \qquad \|u_F\|^2\le\|w_F\|^2
       =2(b_{8F}+e_F Y_{8F}).
\]
Here $e_5=-1$, while $e_3=e_{15}$ takes the two values
$\pm1$ on the two phases, by the Gram formulas in
Section~\ref{sec:octmultifour}. As in the cited lemma,
the norm bounds use the compression of the odd Weyl product
at odd twist one. Other modes have no mass at order sixteen.

Assume no $T'$ exists. We prove the pointwise inequalities
\begin{equation}\label{eq:fourpurepoint}
 |vs|\le \gamma v^2+\frac{a_3 u_3^2+a_5 u_5^2+a_{15}u_{15}^2}{4\gamma},
\end{equation}
using both rows
\[
 1000(\gamma,a_3,a_5,a_{15})\in
 \{(404,966,629,203),(450,4000,360,190)\}.
\]

\subsection{Small radical ratios}

On a position $Z$ with $v s\ne0$ put
\[
    P=8\sqrt2 p_Z=s+\sum_F u_F/\sqrt F,\qquad
    8\sqrt2 c_Z=v+w_5-\mathrm i(w_3+w_{15}) .
\]
Since $v\ne0$ the label belongs to the geometric
vacuum block at two. As in Lemma~\ref{lem:octmultiedgepure},
the second expression and its versions with
$w_5,w_{15}$ both negated have valuation $r=v_2(P)$.
If $r$ is integral this gives $v_2(v)\ge r-1$ by
adding the two real parts. If $r$ is half-integral
and nonintegral, both real parts have valuation
$r-1/2$, giving $v_2(v)\ge r-1/2$.

Consider first the following five possibilities:
\[
     P/s=1,\quad 1\pm1/\sqrt3,\quad 1\pm1/\sqrt5 .
\]
In each case $|s|=2^{v_2(s)}/m$ for a positive odd
integer $m$. Indeed $1/p_Z$ is integral and its numerator
over $s$ is respectively $8\sqrt2$, $4\sqrt2(3\mp\sqrt3)$,
$2\sqrt2(5\mp\sqrt5)$, none divisible by an odd
rational prime. Whenever $p_Z$ is a unit at three or
five the corresponding local group fixes $Z$, since
the odd twist is one. Hence the $w_F$ involving that
prime vanish by the action of the local diagonals.

If $P=s$, $m=1$ would give $T'$.
For $m\ge7$ we have $|s|\le2|v|/7$.
For $m=3,5$ at least one of $w_3,w_5$ vanishes
and $w_{15}=0$. This gives $v_2(v)\ge r$:
if $w_5=0$ it follows from the real part,
and otherwise use the two rational numbers $v\pm w_5$
of the same valuation. Thus $|s|\le|v|/3$.
At the two exceptions involving three,
$r=v_2(s)+1/2$, so $|s|\le|v|/m$.
When $m=1$ the group at five fixes $Z$, and
$w_5=0$ forces $v_2(v)=v_2(s)$ by the real part.
Thus $|s|=|v|$ or $|s|\le|v|/3$ since $v$ is dyadic.
At those involving five, $r=v_2(s)+1$, so
$|s|\le |v|/m$. For $m=1$ the group at three fixes
$Z$, again giving $v_2(v)\ge r$ and $|s|\le |v|/2$.
These bounds give \eqref{eq:fourpurepoint}, since
\[
      \gamma\ge1/3,\qquad \gamma+a_3/(4\gamma)\ge1,\qquad
      \gamma+a_5/(16\gamma)\ge1/2
\]
and $x-a_5x^2/(4\gamma)$ is increasing on $[0,1/2]$.

\subsection{Three relative norms}

For every other $P$ we claim $\sum_F a_F u_F^2\ge s^2$,
which suffices by the quadratic inequality.
Indeed if this fails then
\[
          \sum_F \frac{|u_F|}{\sqrt F}
            <|s|\sqrt{\sum_F\frac1{Fa_F}}<.999 |s|.
\]
The conjugates of $P/s$ in $L=\Q(\sqrt3,\sqrt5)$
are all between $.001$ and $2$. Write $N=N_{L/\Q}(P)$.
As in Lemma~\ref{lem:octmultitriple}, $N$ is a positive
rational square and each relative norm of $P$ down to
$\Q(\sqrt F)$, divided by $\sqrt N$, is a unit there.
This follows from the invariant fractional ideal and
the ramification indices at most two.
The units are totally positive, between $1/2000$ and
$2000$, by the bounds on the conjugates.
They are powers of
\[
    2+\sqrt3,\quad (3+\sqrt5)/2,\quad 4+\sqrt{15},
\]
respectively. The fundamental units here were checked
in Section~\ref{sec:octmultiunittrace}. Thus the
absolute exponents are at most $7,9,4$, respectively.
Multiplying the three relative units gives $P^2/\sqrt N$.
As the displayed generators are the squares of
$3+\sqrt3,5+\sqrt5,5+\sqrt{15}$ divided by their
respective norms, $P$ is proportional over $\Q$ to
the product of these last three numbers to those exponents.
Indeed the quotient has rational square and constant sign.

For each exponent triple in these bounds replace
negative powers by positive powers of the conjugates,
up to a rational scalar. For the product
$x_0+\sum_F x_F\sqrt F$ the \rankfile{checks/octmultifourpure.py}{verifier} checks
\[
             x_0^2\le\sum_F a_F F^2 x_F^2
\]
on both rows of \eqref{eq:fourpurepoint}, except for
the five exceptional triples identified above.
This contradicts the strict failure and proves the claim.

\subsection{Using the two phases}

Summing \eqref{eq:fourpurepoint} gives
\[
  -2\sqrt8\widehat y_8
     \le 2\gamma+\sum_F\frac{a_F(b_{8F}+e_F Y_{8F})}{2\gamma}.
\]
Take the minimum over both signs and both parameter rows.
To contradict this, bound $-\widehat y_8$ below as in
Section~\ref{sec:octmultipairorbit}, using
$8(xp_0+y_0)-\widehat y_8$ for $x=0,1$.
If $L_5>0$ use the same lists at five with $v$
replaced by $2t-1$. This allows the extra mass
$L_5$ to use the zero endpoint of the last list
at five. The linear bounds suffice except that we
use an energy bound on the profile
\[
 32(b_{24},b_{40},b_{120},r,v,X_8,b_{12},b_{60})
                 =(16,8,8,-2,28,-16,0,8).
\]
Here $L_5=0$. After division by $10^7$ write the
entries of \rankfile{checks/octmultifourpure.py\#L15}{\texttt{DUAL}} as
\[ x_0,y_0',z_*,x,y,t',u,r_1,\ldots,r_7.\]
First bound $z_0>z_*$ with $x_0,y_0',1$ as in
Section~\ref{sec:octmultisevenrows}. On the same
lists use the seven tangencies and $x,y,t'$ to
bound $8(E_*+xp_0+yy_0+t'z_0)-u\widehat y_8$ below.
This exceeds eight times the upper bound for
$E_*+t'z_0$ at the endpoints $z_*,1/7$, plus $.30u$
with room for the tiny terms. Thus $-\widehat y_8>.30$
there. This proves existence of $T'$ throughout.

In alternative $A$ the single regular group has
$n>0$ by Section~\ref{sec:octmultifourmodes}.
The primitive ratio argument of
Lemma~\ref{lem:octmultiedge} now gives a contradiction.
Clear the low bit (value $1$) on these $3488$ records and discard
those without another possibility. This gives the
stated counts.
\end{proof}

\begin{corollary}\label{cor:octmultifourpure}
There are at most $38562$ signed lifts on $546$
projections for $181$ orders and $103$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultifourpure} to the
second list of Corollary~\ref{cor:octmultifourparity}.
This gives $14390+14640+9334+198=38562$ lifts.
Count their images on the union.
\end{proof}
\section{Separating the primitive columns}
\label{sec:octmultiphasesplit}

We first give a test for two active modes, in binary
notation $2,l$ with $l=3$ or $7$. Let $D_i=(I-V)W_i$,
with $V=CT_2^8 C^{-1}$ as before, and assume the
other induction modes are fixed by $V$. Write $P,Q$
for the projections to $T_2=1$, $T_2^8=1$ respectively.
As in Section~\ref{sec:octmultipairbalanced} use
\[
  \lambda_Z=C_{Z,A_1}/c_Z,\qquad
  L=C^{-1}\operatorname{diag}(\lambda) C
\]
on the geometric vacuum block at two. Assume
$\lambda_Z\in\{1,-1,\mathrm i,-\mathrm i\}$ on its
primitive positions. Write $M=C^{-1}P_m C$ where
$P_m$ selects the primitive positions with
$\lambda_Z^2=-1$. On the negative space of $V$
in this block we have $L^2=I-2M$.

\begin{lemma}\label{lem:octmultiphaseprojection}
Suppose $X=M(D_2+D_l)$ is integral at two.
Then $\|(I-Q)X\|^2$ is a multiple of eight.
If $QX=X$, the same is true of $\|(I-P)X\|^2$.
In particular $\|(I-P)X\|^2<8$ implies $PX=X$.
\end{lemma}
\begin{proof}
The dyadic diagonals preserve the selected positions.
Indeed they act by signs on each $W_i$ and the selection
on primitive positions amounts to both columns being
nonzero, since the corresponding entries of $C W_2,C W_l$
are real and purely imaginary respectively.
Thus $M$ is rational by Lemma~\ref{lem:localcolumns},
using also that the Weyl element inverts diagonals.
It is integral away from two by Theorem~\ref{thm:localintegral}.
Hence $X$ is an integer column, and $VX=-X$.

Take $Z=(I-Q)X$. Then $VZ=-Z$ since $V$ commutes
with $T_2^8$. The projection of $e_0$ to this negative
space is $(D_2+D_l)/16$. As $Q D_i=D_i$, we obtain
\[
    \langle e_0,L^2 Z\rangle
       =\tfrac1{16}\langle D_2+D_l-2X,Z\rangle
       =-\|Z\|^2/8.
\]
The left side is integral at two by the local character
calculation. This proves the first assertion.
If $QX=X$, the identity
$T_2 V T_2^{-1}=D_2(9) V T_2^8$ in the dyadic factor
shows that $VPX=-PX$. Indeed the diagonal with
parameter nine fixes $X$, and the subspace fixed
by it and by $T_2^8$ is stable under $T_2$.
Now use $Z=(I-P)X$ in the same calculation, since
$P D_i=D_i$ by Section~\ref{sec:octmultifour}.
The last assertion follows from $P\le Q$.
\end{proof}

We return to the $198$ lifts of
Proposition~\ref{prop:octmultiphaseorbits}.

\begin{lemma}\label{lem:octmultiphasesplit}
The local columns $v,w$ have disjoint supports on
the primitive phases.
\end{lemma}
\begin{proof}
Keep $j,k,d,e,\mu$ from
Proposition~\ref{prop:octmultiphaseorbits}. We have
\[
       d+\mu e\le 2\delta-2/(5\sqrt3)<.316,
                    \qquad \mu=.57,
\]
since $\delta<.273$. In particular the loss
$2-\langle v,s\rangle=d$ is less than $.316$
on \emph{each} of $3,5$.

First exclude unequal absolute entries on a mixed
position. Recall the entry restrictions of
Section~\ref{sec:octmultifixedphase}. Each such
pair of absolute entries occurs at least twice.
At $(1,1/2)$ these positions exhaust $v$.
Here $|s|\le1/2$ when $t=0$, and otherwise
$|s|\le 2|t|/3\le 2/(3\sqrt2)$, impossible.
At $(3/4,1/4)$ we have $st\ne0$ and either
$|t|=|s|$ with $|s|\le1/4$, or $|t|\ge5|s|/3$.
On a pure $v$ position we have $|s|\le|v|$,
using the reciprocal test or the same bound
$2/(3\sqrt2)$ as above. On equal mixed entries
the same assertion holds unless $|t|\ge5|s|/3$.
If the two $(3/4,1/4)$ entries have $|t|\ge5|s|/3$,
take these and all positions where $|s|>|v|>0$.
Their squared $v$-mass $m$ is at least $9/8$ and
their loss is at least $m-3\sqrt m/5>.316$.
In the other case the pair costs at least $3/4$
and the possible gain elsewhere is at most
$\max_{m\ge0}(3\sqrt m/5-m)=9/100$.
This proves the exclusion.

Suppose some mixed positions remain. By
Lemma~\ref{lem:octmultiphaseangle} they account
for all of $w$ at indices $3,5$ modulo eight.
Since $C D_2=\sqrt2 v$, $C D_3=-\mathrm i\sqrt2 w$
on the primitive part and both vanish elsewhere,
we have
\[
        \lambda=\frac{v+\mathrm i w}{v-\mathrm i w},
         \qquad X=M(D_2+D_3)=(I-L)D_2 .
\]
Thus $X$ is integral at two. Both $M D_i$ have
squared norm eight by the phase norms, and they
are orthogonal, also after applying $P$ or $I-P$,
by their distinct odd types.

Put $\kappa=\sqrt2\cos(\pi k/4)$ on a primitive
index $k$. On the support of $C D_3$ the selector
of the mixed part is $(1-\kappa)/2$. Consequently
\[
                   P M D_3=D_3/2 .
\]
Indeed $P C^{-1}\kappa C D_3=0$ by the upper
average used in Section~\ref{sec:octmultipairbalanced}.
At twenty-four the dyadic character is the same
as at one hundred twenty. Thus
$\|(I-P)M D_3\|^2=4$.

On the first support $A$, the entries of $P M D_2$
are integers, as $P X$ is integral and $D_3$ vanishes
there. Their scalar product with $U_2$ is $-4$, since
$VM D_2=-M D_2$ and
$\langle W_2,M D_2\rangle=\|M D_2\|^2/2=4$.
As $U_2$ has entries $\pm1$ on $A$, these integers
have sum of squares at least four. On induction
the sum of squares is at least two by the same
scalar product with $W_2$. Hence
\[
                 4\le\|(I-P)X\|^2\le6 ,
\]
contrary to Lemma~\ref{lem:octmultiphaseprojection}.
\end{proof}

\begin{proposition}\label{prop:octmultiphasesplit}
At most $102$ lifts of Proposition~\ref{prop:octmultiphaseorbits}
can occur, on two projections.
They require
\[
       \ell_8=1,\qquad \ell_{24}\le3/5,\qquad
       32(b_{12},b_{60},r,v)=(0,16,-10,28).
\]
\end{proposition}
\begin{proof}
Work at the moved phase $k$ of the last proof and
include its phase sign in $t$. We have $d+.57e<.316$.
The entries on the support of $v$ contribute
nonnegative losses to $d$.

Suppose $t$ is nonzero at a position of $v$.
Take the pair given by the diagonal at three and
put $a=|s|$ there. Then $a\le 2/(3\sqrt2)$,
$d\ge1/2-a$ and the pair uses at least $9a^2/2$
of the squared norm of $t$. By disjointness
\[
  d+\mu e\ge1/2-a+\mu(1-\sqrt{1-9a^2/2})
          \ge1/2+\mu-\sqrt{2/9+\mu^2}>.316 .
\]
Hence $t=0$ throughout the support of $v$.

There the ratios $s/v$ are signed odd reciprocals.
Each departure from one costs at least $1/6$ in $d$.
If $d>0$, there is exactly one such position, with
$|v|=1/2$. Its squared error is $4d^2$.
The compression bound $\|v-s\|^2\le4d/3$ gives
\[
          \sum_{w\ne0}s^2\le4d/3-4d^2\le1/9.
\]
The diagonal $D'$ must move a position of $w$ since
movement on $v$ costs at least $2/5$ in $d$.
If $s\ne0$ on a moved position of $w$, the two
diagonals give four such positions, exhausting $w$.
On them $|t|\le2|s|$ by the norm-one unit calculation,
so $1-e\le2/3$.
Otherwise at least two positions with $|w|=1/2$
have $|t/w|\le1/5$. On the remaining two positions,
if $s=0$ throughout, the reciprocal bound gives
$1-e\le.1+.5$. If $s\ne0$ at either, the diagonal
at three gives both and $1-e\le .1+2/(3\sqrt2)$.
In all cases $d+\mu e\ge 1/6+\mu/3>.316$.

Thus $d=0$, or $\ell_8=1$. Now $s=v$ by the norm
bound and all nonzero entries of $w$ have signed
odd reciprocals for $t/w$. Movement therefore
costs at least $2/5$ in $e$, as at phase $j$.
The inner product table gives $\ell_{24}\le3/5$,
whence $\delta\ge2/(5\sqrt3)>.230$.
In \rankfile{checks/octmultiphasesplit.py}{\nolinkurl{checks/octmultiphasesplit.py}} the
two vacuum bounds of Section~\ref{sec:octmultifixedphase}
give $\delta<.228$ on the $96$ lifts of profile
$(8,8,-6,24)$ in the same notation.
This leaves the stated profile and count.
\end{proof}

\begin{corollary}\label{cor:octmultiphasesplit}
There are at most $38466$ signed lifts on $544$
projections for $181$ orders and $103$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultiphasesplit} to the
fourth list of Corollary~\ref{cor:octmultifourpure}.
This gives $14390+14640+9334+102=38466$ lifts.
Count their images on the union.
\end{proof}
\section{An isolated orbit at five}
\label{sec:octmultiphaseclose}

\begin{proposition}\label{prop:octmultiphaseclose}
None of the $102$ lifts of
Proposition~\ref{prop:octmultiphasesplit} is possible.
\end{proposition}
\begin{proof}
We have $\ell_8=1$. Thus $s=v$ at every primitive
phase by equality in the inner product bound.
On the support of $v$ we have $w=0$ and $t=0$
by the proof of Proposition~\ref{prop:octmultiphasesplit},
using $d=0$ on both phases of nonzero norm.
Consequently $p_Z=v_Z/(8\sqrt2)$ is a unit at five
on this support, as $|v_Z|=1/2$ or one.
The twist at five is one there, so the local group
at five fixes each of these labels by
Lemma~\ref{lem:localinertia}. As $C D_2$ is supported
there and $C$ commutes with the group at five, it
fixes $D_2=W_2-U_2$.

The two groups of four on $U_2$ have codes $4,13$
in the notation of Section~\ref{sec:octmultiscalar}.
They are separate orbits since the signature indices
are distinct. For $p_Y$ on induction and on these
two orbits the valuation at five is integral.
After rational rescaling to units, their fifteenth
powers in the residue fields at five are respectively
on the lines
\[
                    \sqrt6,\qquad\sqrt2,\qquad\sqrt6
\]
over $\F_5$, with a common scalar across the two
residue fields for each entry. Here we repeat the
test of Section~\ref{sec:octmultidisjointangle},
including code $13$, on both tightened lattices.
The verifier \rankfile{checks/octmultiphaseclose.cc}{\nolinkurl{checks/octmultiphaseclose.cc}}
checks $256$ projective choices for each of the
three assertions, counting repetitions.

Let $a$ be the restriction of $U_2$ to the orbit
of code four. No geometric block at five meeting
this orbit meets any other position of $D_2$.
Indeed in a common block the global character
values $g(p_Y)/p_Y$ agree on reduction for every
$g\in G$. For the normalized units this makes
their ratio constant on conjugating and reducing
at a fixed place, hence a common nonzero scalar
in $\F_5$ on the two residue fields. The two
displayed lines are distinct. Projecting $D_2$ to
the union of these blocks now gives $-a$, so
$S_5 a=a$. By Theorem~\ref{thm:localintegral},
\[
                 S a=S_* a
                 \quad\text{is integral at five},
\]
where $S_*$ is the product away from five.

Orient a representative $Y$ by $a_Y=1$.
The vacuum entry of $Sa$ is
\[
        \sum_Z a_Z p_Z
        =\tfrac12\sum_{g\in G}\chi_2(g)g(p_Y)
        =4\sqrt2\,[\sqrt2]p_Y .
\]
Here the signed orbit has four positions and the
signs cancel in the products. This entry has the
valuation of $p_Y$ at five. To see this, divide
the normalized unit by $\sqrt2$. Its fifteenth
powers in the two residue fields are then the same
element of $\F_5^\times$. The unit residues after
division are therefore a common scalar times
two cube roots of unity in $\F_{25}$. Their traces,
up to this scalar, are $2$ or $-1$ and have nonzero
sum. Thus the constant coefficient after division
is a unit, as in Section~\ref{sec:octmultifivenorm}.

It follows that $p_Y$ is integral at five, hence
a unit since $1/p_Y$ is integral. The label has
twist one and is fixed by the group at five, again
by Lemma~\ref{lem:localinertia}. This contradicts
Lemma~\ref{lem:octmultipairedshift}, which requires
$(V-I)(I-D')e_Y\ne0$.
\end{proof}

\begin{corollary}\label{cor:octmultiphaseclose}
There are at most $38364$ signed lifts on $542$
projections for $181$ orders and $101$ lattices $E$.
\end{corollary}
\begin{proof}
The fourth list of Corollary~\ref{cor:octmultiphasesplit}
is empty by Proposition~\ref{prop:octmultiphaseclose}.
The three other lists give $14390+14640+9334=38364$
lifts. Count their images on the union.
\end{proof}
\section{A shift on the remaining quarter mass at eight}
\label{sec:octmultisevenshift}

We take $B_2=1$ in the notation of
Section~\ref{sec:octmultisevencontact}, still at
valuation seven with $L_{12}=L_{60}=H_5=0$.

\subsection{A unipotent calculation}

Let $D=D_2(5)$ be the diagonal with parameter five
at two, $D'$ the diagonal at five inducing $\sigma_4$
on $K$ and $P$ the projection to dyadic twist one.
Write $\sigma_g$ for the field action with binary
index $g$.

\begin{lemma}\label{lem:octmultisevenshift}
Suppose $D'$ fixes the primitive phase spaces of indices
$3,5\bmod8$ pointwise in the geometric vacuum block at two.
Then $V$ fixes $(I+D)(I-D')e_Y$ for each label $Y$ of
dyadic twist one in this block.
\end{lemma}
\begin{proof}
With $L,U$ lower and upper unipotents we have
\[
 L(10)=U(6)L(2)D U(2),\qquad L(2)=U(6)L(10)D U(2)
                       \pmod{16}.
\]
Subtract, compress by $P$ and use $V=L(8)$.
This gives $P L(2)(I-V)(I+D)P=0$.
Put $w=(I+D)(I-D')e_Y$. Thus
$\langle w,L(2)(I-V)w\rangle=0$. Conjugate by
$C=S_2$. Only primitive phases contribute, and only
indices $1,7\bmod8$ can occur by the hypothesis since
$D'$ commutes with $C,D$. On both indices the
real part of the multiplier for $L(2)$ is positive.
Hence $(I-V)w=0$.
\end{proof}

For a first application assume
\[
 (B_2,B_3,B_6,B_7)=(1,m,0,0),\qquad
 m=1,3,\qquad r=-5/16,\quad Y_8=Y_{24}=0.
\]
We show the hypothesis of the lemma for the lifts
under consideration.
Use $v,w,s,t$ as in Section~\ref{sec:octmultifixedphase}
on primitive dyadic phases with odd twist one, so
\[
       8\sqrt2 c_Z=v-\mathrm i w,\qquad
       8\sqrt2 p_Z=s+t/\sqrt3.
\]
The entries of $v,w$ are half-integral. Indeed use
the binary span calculation of
Section~\ref{sec:octmultitriple} with $e=1,3$ only
and $E'$ in place of $E$. The two coordinates
$J_2(b)/2^{l+3},J_3(b)/2^{l+3}$ are integral on the
indicated powers and span both coordinates modulo two.
Thus both $2v$ and $2w$ are integral at two.
Use integrality away from two as there.

Put $\ell_d=-\sqrt d\,\widehat y_d$, $\mu=1/\sqrt3$.
The lists of Section~\ref{sec:octmultifixedphase} give
\[
             \delta=\tfrac13-\ell_8+
                  \mu(m/2-\ell_{24})<.037 .
\]
This is the smaller of the two upper bounds there,
with $1+\mu$ replaced by $1/3+\mu m/2$.
Fix a phase of index $3$ or $5$. The local squared norms
are $1/2,m/2$, respectively. Write
$d=1/2-\langle v,s\rangle$, $e=m/2-\epsilon\langle w,t\rangle$,
with $\epsilon=1,-1$ at $3,5$, respectively. Then
\[
   \tfrac34\|v-s\|^2+\tfrac\mu2\|w-\epsilon t\|^2
       \le d+\mu e \le 2\delta<.074 .
\]
Indeed the odd Weyl compression has spectrum in
$[-1/3,1]$ for the first column and norm at most
one for the second. Use the inner product table of
Section~\ref{sec:octmultifivecontact}, with inner product
at least $-1/6$ for $v,s$ on the companion phase
$7$ or $1$. Opposite phases have the same bounds.

Suppose a position of the block is moved by $D'$.
The two local columns have no common zero, and $D'$
preserves all four columns. Thus movement gives at
least two positions, with $p_Z$ a nonunit at five
since otherwise the odd group there fixes the position.
The diagonal at three reverses the relative sign
between the columns of types eight and twenty-four.
Hence if both types occur, locally or globally,
we have at least four positions. This is impossible
when $v\ne0$, since just two entries of absolute
value $1/2$ exhaust its norm.

If just one type occurs, the corresponding global
to local quotient is a signed odd reciprocal, of
absolute value at most $1/5$, by the same valuation
and integrality argument as in
Section~\ref{sec:octmultifixedphase}. Here $|w|$ when
nonzero is $1/2$ or $1$. The two moved entries
already cost at least
$\mu(1/2)^2(4/5)^2>.074$ in the squared errors.

Finally suppose $v=0$ and $s\ne0$ on the moved set.
Then $|t|\le 2|s|$. Indeed if both are nonzero,
the norm-one unit calculation with $\sqrt3$ gives
$t^2/s^2=3(A-1)/(A+1)$ with $A$ the rational part
of the unit. A larger ratio would require $-7<A<-1$,
thus $A=-2$ and $|t|=3|s|$. This gives a nonintegral
valuation of $s+t/\sqrt3$, contrary to that of
$-\mathrm i w$. Consequently on the four positions
the squared errors cost at least
\[
   \sum\left(\tfrac{3}{16}|t|^2+
             \tfrac{\mu}{2}(|w|-|t|)^2\right)
        \ \ge\ \frac{1}{16/3+2/\mu}>.074 .
\]
This proves the hypothesis on the two phases.

Apply Lemma~\ref{lem:octmultisevenshift} at a group
of size eight with $\mathcal T_2(Y)=\mathcal T_3(Y)=1$,
$n=8$ and only $x_5=-8$ nonzero among the seven local
$x$ coordinates, using conductor subscripts here.
Then $128c_Y=\pm4$ and $C_{Y,A_g}=\chi_4(g)c_Y$.
Since $V\operatorname{diag}(p_Z/c_Z)V$ is integral at two,
take its vacuum entry on $(I+D)(I-D')e_Y$. The four
terms after the inner $V$ use the values
$\sigma_g(p_Y)/C_{Y,A_g}$, with the signed coefficients
of $8V$ at $g=0,2,4,6$ equal to $\chi_2(g)$ before
the subtraction. We obtain
\[
              (1-\sigma_2)(1+\sigma_4)(\alpha_Y/4)
                                     \equiv0\pmod8 .
\]
At a group with leading test at three and signature
$\pm\chi_2$ or $\pm\chi_6$ this fails on all the
relevant projective sections. Indeed test the classes
of Section~\ref{sec:octmultisevenlead} at $n=8$,
using $(\rho^4/2)^2$ to restore the unit factor.

\subsection{A coordinate at five}

Now allow all the lifts considered at the start of this
section. On a lift with integral induction columns of
$N=8V$, take $R_4(Z)=\sigma_4(p_Z)/p_Z$.
Let $t$ be the coefficient of $x$ in $R_4(Z)+1$ in the
integral basis of Section~\ref{sec:octmultibase}, with
$x=(\sqrt2+\sqrt6)/2$. If all induction choices
have $4\mid t$ on $I$, put $S=\{Z:t\equiv2\bmod4\}$.
Here $t$ is even on the support of the induction columns
by Lemma~\ref{lem:octmulticoordinate}.
For $a=e_0+\chi_2(g)e_g$ as in
Section~\ref{sec:octmultisevencontact}, use the two columns
$Na,Ne_0$. Against their entrywise product,
the sums of $t,t^2,t^3$ vanish modulo $64$ by that lemma.
Since
\[
            \mathbf1_{m\ \mathrm{odd}}
                        \equiv m^2+2(m-m^3)\pmod8,
\]
taking $m=t/2$ gives
$\sum_{Z\in S}(Na)_Z(Ne_0)_Z\equiv0\bmod8$.
The projective test checks that this bit is constant
on each group in use. Orthogonality of the distinct
characters on each group, counting its stabilizer,
therefore gives
\[
            \sum_{Z\in S}\mathcal T_2(Z)^2
                            \equiv0\pmod{16}.
\]
Indeed $(Na)_Z=\mathcal T_2(Z)$ and $(Ne_0)_Z$ is
half the sum of the active columns off induction.

Use the enumeration of Section~\ref{sec:octmultisevenlead},
now with $B_2=1$. The active squared norms are either
$6,6$ or $6,6,8$ as required. Mark one possible leading
group at a time. In the phase cases above omit as
leading the indicated groups allowing only signatures
of indices two and six. Apply the coordinate test
to the remaining multisets using the projective choices
at precision sixteen, allowing either bit where
necessary. On the marked group use only choices with
the leading test. We may omit this coordinate test at
denominator sixteen or if some $n>12$. Keep the linear
test of Section~\ref{sec:octmultisevencontact}.

\begin{proposition}\label{prop:octmultisevenshift}
Of the $6316$ lifts in this quarter-mass case, at most
$246$ can occur. The counts by tuple $(B_2,B_3,B_6,B_7)$
are
\[
       (1,1,0,2):138,\qquad (1,2,0,1):96,\qquad
       (1,2,0,3):12 .
\]
Together with the other lifts of
Proposition~\ref{prop:octmultisevenlead} this gives
$8320$ on $74$ projections, $38$ orders and $36$
lattices $E$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultisevenshift.cc}{\nolinkurl{checks/octmultisevenshift.cc}} with C++17
and assertions, and \rankfile{checks/octmultisevenshift.py}{\nolinkurl{checks/octmultisevenshift.py}}.
The phase calculation uses four mass profiles and
the shifted congruence uses fifteen lattices.
Of $267147$ matched choices before the coordinate test,
$50244$ reach the linear test. Here the count stops
on the first successful choice and reuses a result
at equal projection, lattice, denominator, induction
$x$ coordinates, Gram equalities and phase test.
\end{proof}

\begin{corollary}\label{cor:octmultisevenshift}
There are at most $32294$ signed lifts on $427$
projections for $175$ orders and $99$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultisevenshift} restricts the
first list of Corollary~\ref{cor:octmultiphaseclose}.
This gives $8320+14640+9334=32294$ lifts.
Count their images on the union.
\end{proof}
\section{Matching four modes by residues and adjoint functions}
\label{sec:octmultifourjoint}

\begin{proposition}\label{prop:octmultifourjoint}
Of the candidates in the list of
Proposition~\ref{prop:octmultifourpure}, $1312$ allow
$U_2\not\equiv U_l\bmod2$. Of these, $312$ pass the tests
below. In all of them the support of $U_2$
is disjoint from those of the three other active columns.
It consists of two groups of four with $n=8$ and
absolute entries one. For $l=3$ their common mask
is $60$ and $32c_Y\equiv1\bmod2$ in the notation
of Section~\ref{sec:octmultitwins}. For $l=6$ their
common mask is $102$. Unequal parity is impossible for $l=7$.
\end{proposition}

\begin{proof}
Continue Section~\ref{sec:octmultifourparity} with
\rankfile{checks/octmultifourjoint.cc}{\nolinkurl{checks/octmultifourjoint.cc}}. Now a
regular group on $U_2$ with $n>0$ is impossible
by the argument with $T'$ in
Lemma~\ref{lem:octmultiedge}.

\subsection{Fourth powers}

Write $I$ for the induction set and $N=8V$.
Put $X=U_2$, $Y=U_l$ and denote the remaining
two columns by $Z,W$ in either order. The columns
of $N$ at $I$, restricted off $I$, are up to overall
sign all four vectors
\[
                 X+aY+bZ+abW\qquad (a,b=\pm1).
\]
Indeed the four indices are a coset of a plane in
the binary group. The summands are orthogonal
and have squared norms $8,8,6,6$, respectively.

On the union of the supports of the columns at $I$
record the simultaneous residues
\[
   R_h(B)=\frac{C_{B,A_h}/c_B-1}{2}
                   \pmod{(1-\zeta_8)^2},\qquad h\ne0 .
\]
These entries are defined by
Lemma~\ref{lem:octmulticoordinate}, and have a
common tuple on $I$ by direct substitution.
For any subset $S$ given by an affine binary
functional of the tuple taking value one, zero on $I$,
the Gram matrix of the columns of $N$ restricted
to $S$ vanishes modulo sixteen.

To see this, subtract the common induction residues.
An arbitrary binary functional of the resulting
tuple is the coefficient of $1-\zeta_8$ in a
linear combination over $\Z_2[\zeta_8]$ modulo
$(1-\zeta_8)^2$. It is detected by a linear coordinate
modulo two of the square of that combination,
since the square modulo two retains exactly
the two binary coefficients, at degrees zero and two
in $1-\zeta_8$. Such a coordinate extends modulo two
to the splitting valuation ring since the inclusion
of integer rings stays injective modulo two.
Thus apply Lemma~\ref{lem:octmultifourthpower} to
the same combination of local ratios minus their
vacuum values, before division by two. On $I$
these values have valuation at least $3/2$ and
each column meets $I$.

Two of the displayed vectors with opposite $a$
are orthogonal even after restriction to $S$.
Indeed their full inner product is zero. Unless
one restriction vanishes, both restricted squared
norms are sixteen out of $28$, so the complementary
inner product has absolute value at most twelve.
Thus the restricted inner product vanishes by
divisibility. By adding and subtracting at the two
values of $b$ this gives
\[
      \sum_S X^2=\sum_S Y^2,\qquad
      \sum_S XZ=\sum_S YW,\qquad
      \sum_S XW=\sum_S YZ .
\]
These identities hold on the full off-induction set
too. Binary Fourier inversion therefore gives them
on each tuple of residues separately. Use one fixed
integer linear combination of all these equalities
after multiplication by four, modulo $2^{64}$.
For the mixed products the columns are matched by
the binary sum of their two mode indices.

\subsection{Restoring the lower rotations}

For each half column separately restore the lower
rotations on its complete support, now imposing
the simultaneous Gram bounds by successively
subtracting all groups from each matrix.
With both choices of $(w,d)$ in
Section~\ref{sec:octmultifourparity}, impose also
the local moment tests there with
$f=\Gamma_{A_h,A_0}$ of Lemma~\ref{lem:localadjoint},
$h\in G$, for the rotations at two, four and eight,
omitting four if $L_5>0$. Use also the first
congruence on products with the shifted local
ratios at binary indices $1,2,4$.
The hypotheses for the square test hold as
these adjoint functions are even on induction.
Use the same entries scaled by $128$ as in
Section~\ref{sec:octmultithreegram}, with $8m_g$
at eight. On translates the numerators and
denominators shift together. The local diagonals
commute with these lower unipotents since odd
squares are one modulo eight and the dyadic
level divides sixteen. At four and eight use the
same column permutation as in that section.

Take eight fixed linear combinations in total,
two for each $g=0,1,4,5$. Test modulo $64$ on
one column. Store all possible residues modulo
$128$ of its off-induction contribution and match
these residues for the two columns using the
other $(w,d)$. The matching conditions on
shared groups from Section~\ref{sec:octmultifourparity}
are unchanged. The counts by $l=3,6,7$ are
$240,72,0$. The \rankfile{checks/octmultifourjoint.cc}{verifier} checks the stated
group descriptions and also the normalized
residue code $4$ at $l=6$ as defined by
\rankfile{checks/octmultitwins.cc\#L400}{\texttt{color}} in Section~\ref{sec:octmultitwins}.
Clear bit $16$ when the unequal-parity alternative fails.
A lift is excluded only if its mask is then zero. The
nonzero masks account for $13724$ lifts on $262$
projections, $112$ orders and $42$ lattices $E$.
\end{proof}

\begin{corollary}\label{cor:octmultifourjoint}
There are at most $31378$ signed lifts on $409$
projections for $168$ orders and $96$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultifourjoint} to the
second list of Corollary~\ref{cor:octmultisevenshift}.
This gives $8320+13724+9334=31378$ lifts.
Count their images on the union.
\end{proof}
\section{Joint coordinates on the last quarter masses at eight}
\label{sec:octmultisevenbits}

\begin{proposition}\label{prop:octmultisevenbits}
No lift of Proposition~\ref{prop:octmultisevenshift}
can have both $B_2=1$ and $L_{12}=L_{60}=H_5=0$.
Thus at most $8074$ signed lifts can occur, on $67$ projections
for $38$ orders and $36$ lattices $E$.
\end{proposition}

\begin{proof}
Apply the enumeration there to these $246$ lifts.
Use \rankfile{checks/octmultisevenbits.cc}{\nolinkurl{checks/octmultisevenbits.cc}} with C++17
and assertions. Of $340984$ choices before the coordinate test,
$35928$ reach the linear test and $6978$ pass it,
counting as there and running through all choices.
Each case reaching this point has $w=3$ and on the selected
groups $4\mid n$, $n\le12$.

Take all the integral coordinates of $R_h$ for $h=1,\ldots,7$
and of $f$ as in Section~\ref{sec:octmultisevencontact},
subtracting their values at the vacuum.
For each such difference $t$ we check $4\mid t$ on
induction. Thus we can apply the coordinate test with
$N=8V$ and $Na,Ne_r$, $r=0,1,4,5$. With
$S_t=\{Z:t(Z)\equiv2\bmod4\}$, we get
\[
       \sum_{Z\in S_t}(Na)_Z(Ne_r)_Z\equiv0\pmod8 .
\]
Use this also on pairwise sums, or equivalently
test the same expression on intersections modulo four.
Only the selected groups are needed, since $Na$ off
induction is $\mathcal T_2$. The weight there is
$\mathcal T_2(Z)\sum_i\chi_i(r)\mathcal T_i(Z)/2$.

To compute the sets jointly, retain the unit residues
modulo four of $\beta$ and $\alpha_Y/2^{n/4}$ in the
projective enumeration, restoring $(\rho^4/2)^{n/4}$
and allowing both odd scalars modulo four. Use the ratio
tests to valuation $3/2$ and the leading requirement at
three on the marked group. On the translate by $g$
evaluate the coordinates using
\[
       R_h=\sigma_g\left(\frac{\sigma_h(\alpha_Y)}{\alpha_Y}\right),
       \qquad
       f=\frac{\sigma_g(\alpha_Y)}{128 C_{Y,A_g}} .
\]
Indeed the two signs on the latter ratio cancel.
In the leading test we may also allow all signatures
at the retained residue.

There are $541056$ choices of residues, of which
$1536$ pass. All have $B_3=2$, with one group of size eight
carrying $\mathcal T_3(Y)=2$, $n=4$ and signature
$\pm\chi_k$ for $k\in\{3,5,6\}$. Thus this group exhausts
$U_3=VW_3$ and $k=3$ fails \eqref{eq:mfpindicator}
as in Section~\ref{sec:octmultisevenlead}.

For $k=5,6$ use conductor subscripts on the Fourier
coefficients, with $d_5=60$, $d_6=40$. By the single-mode
calculation before \eqref{eq:mfpsigned} and
\eqref{eq:mfpsquare},
\[
          \widehat p_{24}^2+\widehat p_{d_k}^2
                          \le a_{d_k}/d_k .
\]
But on each of the three profiles, for at least one
$u\in\{0,1\}$, the lower bound from the rays of
Section~\ref{sec:octmultifivepair} gives
\[
  8(p_0+u y_0)-(\widehat p_{24}+\widehat p_{d_k})
              >\sqrt{2a_{d_k}/d_k}+10^{-8}.
\]
Use \rankfile{checks/octmultisevenbits.py}{\nolinkurl{checks/octmultisevenbits.py}}, minimizing
each linear functional separately on each list.
This contradicts Cauchy--Schwarz since $p_0,y_0<2^{-440}$.
\end{proof}

\begin{corollary}\label{cor:octmultisevenbits}
There are at most $31132$ signed lifts on $402$
projections for $168$ orders and $96$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenbits} to the
first list of Corollary~\ref{cor:octmultifourjoint}.
This gives $8074+13724+9334=31132$ lifts.
Count their images on the union.
\end{proof}
\section{Transport between primitive sixteenth phases}
\label{sec:octmultipairtransport}

\begin{lemma}\label{lem:octmultipairtransport}
In the dyadic representation of level dividing sixteen,
put $U=T_2$ and $Q=C^{-1}U^2 C$. Let $E_k$ be the
projector to eigenvalue $\zeta_8^k$ of $Q$.
Suppose $a$ is fixed by $U,D_2(9)$, negated by
$V=Q^4,D_2(5)$ and of sign $\sigma$ under $D_2(-1)$.
Then
\[
          U E_k a=E_{k'}a,\qquad
          k'=\begin{cases}-k&\sigma=1,\\
                           4-k&\sigma=-1\end{cases}
                           \pmod8.
\]
In particular for odd $k$, $E_k a+E_{k'}a=2P E_k a$
with $P$ the projection to $U=1$.
\end{lemma}
\begin{proof}
With $U$ upper unipotent of parameter one, $Q$ is lower
unipotent of parameter $-2$. Modulo sixteen,
\[
       U^2 Q U^{-2}=Q V D_2(-3)U^{-8},
       \qquad U Q U^{-1}=Q^{-1}D_2(-1)U^{-2}.
\]
The first identity shows that $Q$ preserves the
joint subspace with the indicated signs and $U^2=1$,
since it commutes with all the diagonals.
On this subspace the second identity gives
$U Q U^{-1}=\sigma Q^{-1}$, proving the claim.
\end{proof}

\begin{proposition}\label{prop:octmultipairtransport}
At $(2,7)$ at most $522$ of the $1542$ lifts of
Proposition~\ref{prop:octmultipairbalanced} can occur.
Among them, whenever $Y_{120}=0$, the local columns
$v,w$ are disjoint at $k=3,5$. There $s=v$, and on
the support of $w$ one has
$t=\epsilon w/m$ with $m$ an odd signed integer.
At least two positions in these two phases together
have $m\ne1$, counting one phase of each pair $k,k+8$.
\end{proposition}
\begin{proof}
Use the notations of Section~\ref{sec:octmultipairbalanced}.
Here $X_8=Y_8=X_{120}=0$ and there remain the first
three profiles. For the corresponding lists, in order,
we have
\[
   \ell_8+.2582\ell_{120}>.8499,\qquad
   \ell_{120}>.740,\ .789,\ .850\ \text{respectively}.
\]
Use \rankfile{checks/octmultipairtransport.py}{\nolinkurl{checks/octmultipairtransport.py}} with
\rankfile{checks/octmultipairtransport.txt}{\nolinkurl{checks/octmultipairtransport.txt}}. Repeat
the proof by endpoint inequalities of
Section~\ref{sec:octmultipairpeak} with coefficients
$k,l$ on $\ell_8,\ell_{120}$ and $5000l=1291k$
for the first test, $k=0$ for the second.
On the off-induction row system of
Section~\ref{sec:octmultipairsaturate}, the verifier
\rankfile{checks/octmultipairtransport.cc}{\nolinkurl{checks/octmultipairtransport.cc}} checks
$32\mid z_2,z_7$ in binary notation. Thus
$2B_2,2B_7$ are integral when $Y_{120}=0$.

Assume $Y_{120}=0$ from now on.
Lemma~\ref{lem:octmultipairtransport} applies to
$D_l$ and $P_{\mathcal B}S_* D_l$ with
$\sigma=1,-1$ for $l=2,7$ respectively, where
$\mathcal B$ is the geometric vacuum block at two.
Indeed $S_*$ commutes with the dyadic action, which
preserves this block, and the columns $W_l$ have
the stated diagonal types. Thus one can transport
the local and global columns simultaneously.

\smallskip\noindent\emph{The two phases $3,5$.}
For $k=3,5$ the inner product table in
Section~\ref{sec:octmultifivecontact} gives
$q_k=2\ell_8+q_{k+4}$, with indices read modulo
eight. Using $q_{k+4}\ge-1/3$, we find
\[
       1-q_k+\gamma(1-\epsilon r_k)
       \le2(2/3-\ell_8+\gamma(1-\ell_{120}))<.15,
           \qquad \gamma=1/\sqrt{15}.
\]
We again have $|v|=|w|=1/4$ or $1/2$ at each
mixed position, with mixed squared mass $b$ in
$\tfrac14\Z$. If $b\ge1/2$, then
\[
    q_k+\gamma\epsilon r_k
       \le1-b+\sqrt{\gamma^2+(1/9+2\gamma/3)b}
       <1+\gamma-.15 .
\]
This uses $|s|\le |v|$ on pure $v$ positions and
$|s|\le |t|/3$ on mixed positions, then Cauchy's
inequality on $t$. Suppose $b=1/4$.
On the mixed positions with $|t|=3|s|$ we have
$|t|\le |w|$, since the value $3|w|$ in the
reciprocal test already violates the norm bound
with its translate. Let $h$ be the part of $b$
on those positions. On the rest $|s|\le4|t|/15$.
It follows that
\[
   q_k+\gamma\epsilon r_k
       \le 1-b+(1/3+\gamma)h
          +\sqrt{(1-h)
             \big((1-b)\gamma^2+(b-h)(4/15+\gamma)^2\big)}.
\]
Indeed with $u$ the norm of $t$ on the part of mass
$h$, the last two terms are bounded by maximizing
$(1/3+\gamma)\sqrt h\,u$ plus the remaining
Cauchy bound with factor $\sqrt{1-u^2}$. This is
increasing up to $u=\sqrt h$.
At $h=0,1/8,1/4$ the displayed bound is less than
$1+\gamma-.16$. Hence there are no mixed positions.

On the support of $v$, a nonzero $t$ would give
$|s|\le1/3$ and two positions by the odd diagonal.
They would cost at least $2(1/2)(1/2-1/3)=1/6$
in $1-q_k$. Thus $t=0$ there. A reciprocal
different from one costs at least $1/6$ even at
one position. This proves $s=v$, and the reciprocal
assertion on $w$ follows as $s$ has exhausted its norm.

\smallskip\noindent\emph{Transporting one discrepancy.}
The inner product table gives
\[
           2(1-\ell_{120})
           =\sum_{k=3,5}\sum_Z w_Z^2(1-1/m_Z).
\]
In fact $r_1=r_3$ and $r_5=r_7$ by the lemma,
or directly by simultaneous transport of the two
columns. Consider the column
\[
              J=c^{-1}P_{\mathcal B}S_* (2B_7)-D_7,
                     \qquad c=\mathrm i/\sqrt{15}.
\]
Here $c$ is a unit at two. Recall that
$C(2B_7)=\epsilon C D_7$ on the primitive phases
and the column vanishes elsewhere. The sign
$\epsilon$ is unchanged under $k\mapsto4-k$.
On phases $3,5$ in the block,
\[
       C J=(1/m-1) C D_7
\]
on the support of $w$, with zero elsewhere since
$c_Z\ne0$ on the block and $t$ vanishes on the
support of $v$. Outside the block the column
vanishes as well. The lemma gives
\begin{equation}\label{eq:octmultipairtransport}
             J=2P(E_3+E_5)J .
\end{equation}
If there is no discrepancy then $J=0$, making
$D_7$ integral, a contradiction.

Suppose there is just one discrepancy. It has
$|w|=1/2$ since the cost at an entry of absolute
value one would be at least $2/3$.
Let $T$ be its label, including its corresponding
translate on phase $k+8$ in \eqref{eq:octmultipairtransport}.
Put $\psi_T(Y)=C_{Y,T}/c_T$.
This ratio is integral at two. It belongs to
$\Q(\sqrt2)$ because the diagonals at $-1,9$
preserve the exceptional position up to sign,
by uniqueness. The ratio at the translate is
its conjugate. Thus \eqref{eq:octmultipairtransport}
gives, for $Y$ on $P$,
\[
                J_Y=\frac{1/m-1}{8}
                      [1]\overline{\psi_T(Y)}
\]
where $[1]$ is the rational coefficient in this
quadratic field. Indeed $\overline{c_T}(C D_7)_T=1/32$.
The coefficient is integral at two, and one at
the vacuum. As $J$ has integral vacuum entry,
$J$ is integral at two throughout. Thus $D_7$
is integral again, impossible by
Proposition~\ref{prop:octmultipairbalanced}.

Finally the three profile counts are $108,414,1020$,
with $Y_{120}\ne0$ only on $48$ of the first.
Each discrepancy costs at least $1/6$ in the last
sum, so the third profile is impossible by the
bound $\ell_{120}>.850$.
\end{proof}

\begin{corollary}\label{cor:octmultipairtransport}
There are at most $30112$ signed lifts on $394$
projections for $164$ orders and $94$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairtransport} to the
third list of Corollary~\ref{cor:octmultisevenbits}.
This gives $8074+13724+8314=30112$ lifts.
Count their images on the union.
\end{proof}
\section{Signatures on two disjoint groups at conductor eight}
\label{sec:octmultifouravoid}

\begin{proposition}\label{prop:octmultifouravoid}
The $312$ unequal-parity cases of
Proposition~\ref{prop:octmultifourjoint} are impossible.
Thus at most $13484$ lifts can occur, on $260$ projections,
$112$ orders and $41$ lattices $E$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifouravoid.cc}{\nolinkurl{checks/octmultifouravoid.cc}} and
\rankfile{checks/octmultifouravoid.py}{\nolinkurl{checks/octmultifouravoid.py}}, with the
projection list of Section~\ref{sec:octmultisplit}.
The two profiles at scale $32$ are
\[
\begin{array}{c|rrrr|rr|rr|rr}
 l&b_8&b_{24}&b_{40}&b_{120}&r&v&X_8&Y_8&b_{12}&b_{60}\\\hline
 3&16&16&8&8&-2&28&0&-16&0&8\\
 6&16&8&16&24&-2&32&0&-16&0&0 .
\end{array}
\]
All higher masses vanish, including $L_5$.

\subsection{The two signatures}

The groups of four on $U_2$ use $n=8$, with the
masks and residues of
Proposition~\ref{prop:octmultifourjoint}.
Take the projective classes at sixteen of
Section~\ref{sec:octmultifourparity}, including
the empty mask for induction. This uses two
lattices $E'$ at either $l$, three in the union.
Every allowed group has a signature $\pm\chi_i$.
Apply the leading condition at three on at least
one group, the sign sum of that section, and
\[
       J_2(\alpha_B)+J_2(\alpha_D)\equiv2J_2(\beta)\pmod{32}
\]
on representatives $B,D$ oriented by $U_2=1$.
The congruence follows from the vacuum equation.
The precision suffices since the inputs are known
up to odd factors modulo $64$ at the representatives
and modulo $16$ at induction, and the functional
$J_2$ is integral. Allow arbitrary odd factors.
The sign sum excludes exactly one occurrence
of index two. The remaining unordered pairs are
\[
           l=3:\quad (4,5),(5,5),\qquad
           l=6:\quad (1,6),(5,6).
\]

In the first pair the group of index four avoids
every geometric block meeting induction at either
three or five. Indeed repeat
Section~\ref{sec:octmultidisjointangle}, now with
$z=\alpha_B/4$ on this group. It is one modulo
two, as is $\beta$. At three the code on induction
is $162$ and the group has a different code,
using Section~\ref{sec:octmultifivecontact}.
At five the induction valuation is integral.
On the group either the valuation is nonintegral
or, after scaling to units, the fifteenth powers
modulo five are supported just on $\sqrt2$ as
opposed to $\sqrt6$ on induction.

For $l=3$ repeat the single-row enumeration
of $x,t$ from Section~\ref{sec:octmultifourparity}
at $s=4$ with mask $60$, $n=8$, $32c_Y\equiv1\bmod2$,
$t_2=2$ in binary notation and all other active
$t$ entries zero. On all $720$ rows counted with
repetitions across the $240$ lifts, $x_8=0$ in
conductor notation.

\subsection{Bounds on the signed sums}

Use $P_i=\widehat p_i$ in binary notation and
$e_i=W_i/\sqrt8$. At each occurring signature index
$i$ take the vector $F_i$ equal to
$\operatorname{sgn}(p_Y)/\sqrt8$ on the groups
of that signature and zero elsewhere, in the
chosen orientations. It has type $i$, and
$D_i=\langle F_i,S e_i\rangle$ is the sum of
$|p_Y|$ there. Write $c_i=\|F_i\|^2$, half
the number of such groups. Then $|P_2|\le\sum_i D_i$
by the vacuum equation on $U_2$.
As in Section~\ref{sec:octmultimatchangle}, for
$u\ge0$ and $\lambda_i>0$ take
\[
 -uP_2\le \sum_i\left(\lambda_i\,
 \mathbb E_i[(P'/\sqrt{d_i}-a_i)^2]
                     +\frac{c_i u^2}{4\lambda_i}\right).
\]
Use this for the last three pairs.

For $(4,5)$ use instead the difference bound of
Section~\ref{sec:octmultidifference}, with the extra
term $a'x$ in $L_2$. Here $x$ is the first dyadic
coordinate of Section~\ref{sec:octmultianglesgram}.
Indeed the first group avoids both odd blocks as
required there, and $x_8=0$ on both groups gives
$\langle F_2,x e_2\rangle=0$ for the difference
vector $F_2$. The extra term thus leaves
$\langle F_2,L_2e_2\rangle=-\mathbb E_2[hJ_2]$ unchanged.

In the \rankfile{checks/octmultifouravoid.py}{Python check} the coefficients have scale
$10^8$. Use the whole interval $[z_*,1/7]$ with
the preliminary and final tests of
Section~\ref{sec:octmultidifference}. In
\rankfile{checks/octmultifouravoid.py\#L31}{\texttt{COMMON}} the preliminary triple is followed
by $x,y,t',u$, seven tangencies, then a pair
$\lambda_i,a_i$ for each distinct signature index
in increasing order. In \rankfile{checks/octmultifouravoid.py\#L40}{\texttt{DIFFERENCE}} insert
$a'$ immediately after $e_2$ among the coefficients
of that section. Each lower bound exceeds the upper
bound with the same strict margin. Clear bit $16$
and count each lift with a nonzero mask once.
\end{proof}

\begin{corollary}\label{cor:octmultifouravoid}
There are at most $29872$ signed lifts on $392$
projections for $164$ orders and $94$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultifouravoid} to the
second list of Corollary~\ref{cor:octmultipairtransport}.
This gives $8074+13484+8314=29872$ lifts.
Count their images on the union.
\end{proof}
\section{Four odd quarter masses and the primitive entries}
\label{sec:octmultifourmesh}

Consider the $10940$ lifts with flag $32$ in
Proposition~\ref{prop:octmultifourmodes}. One may also
take these records immediately before the test in
Proposition~\ref{prop:octmultifouravoid}, which preserves this flag. In the order
$8,40,24,120$ the masses on the primitive level are
\[
                  (1,1,1,m)/4,\qquad m=1,3 .
\]
The four $Y_d$ vanish, as do $X_8,L_5$.
Use the four rational columns of
Section~\ref{sec:octmultifourpure} at any primitive
phase $k$, with odd twist one, writing them as
\[
 (v,y,z,t)=(v,w_5,w_3,w_{15}),\qquad
 (s,Y,Z,H)=(s,u_5,u_3,u_{15}).
\]
In this section the letters on the left refer to
these columns or their entries. On their local supports
\[
     8\sqrt2 c_T=v+y-\mathrm i(z+t),\qquad
     8\sqrt2 p_T=s+Y/\sqrt5+Z/\sqrt3+H/\sqrt{15}.
\]
The local squared norms are $(1,1,1,m)/2$ on
each phase, giving upper bounds on the global
squared norms in the same order.

\begin{proposition}\label{prop:octmultifourmesh}
Of the $10940$ lifts, at most $8044$ can occur, on
$85$ projections for $28$ orders and $22$ lattices $E$.
\end{proposition}

\subsection{Two tests on all ten profiles}

Put $\ell_d=-\sqrt d\,\widehat y_d$ and
\[
  \Delta=\tfrac13-\ell_8+
  \frac{1/2-\ell_{40}}{\sqrt5}
  +\frac{1/2-\ell_{24}}{\sqrt3}
  +\frac{m/2-\ell_{120}}{\sqrt{15}} .
\]
Each term is nonnegative by the endpoint lists,
using $X_8=Y_8=0$ at eight.
The bounds are
\[
     \Delta<.039\quad(m=1),\qquad
     \Delta<.069\quad(m=3).
\]
Use \rankfile{checks/octmultifourmesh.py}{\nolinkurl{checks/octmultifourmesh.py}}.
On the profiles with $32r=-14,v_{\rm prof}=1$
and either $b_{60}=0$ or $m=3$, take the row of
\rankfile{checks/octmultifourmesh.py\#L16}{\texttt{ENERGY}} for $m$, on scale $10^7$.
The first three values give $z_0>z_*$ as in
Section~\ref{sec:octmultifourpure}. The next four are
$x,y',t',u$, followed by seven tangencies. Bound
\[
     8(E_*+xp_0+y'y_0+t'z_0)
                -u\sqrt8\sum_{8\mid d}\widehat y_d
\]
below on the same lists, comparing at $z_*,1/7$.
On all other profiles subtract $2/3+1/(2\sqrt3)$
from the smaller of the two bounds for $\delta$
of Section~\ref{sec:octmultifixedphase}.
Here the minima on the second levels at forty and
one hundred twenty already use their extreme negative
values, so these give upper bounds for $\Delta$.

Use the lattice $E'$ from Section~\ref{sec:octmultitwins}
with subgroup generated by $2$ and $w=2,3$ for $m=1,3$
respectively. These lower bounds on the denominator
exponent follow from the induction block in
\eqref{eq:octtwinsweights}.
On every lift, the odd linear test of
Section~\ref{sec:octmultipairpeak} with
$\mathcal Y=128y_{\rm glob}$, $q=32$ and $\beta\in\Lambda'$
excludes each of
\begin{equation}\label{eq:octmultifourmesh}
   10J_{40}(\mathcal Y)=-16,\qquad
   6J_{24}(\mathcal Y)=-16,\qquad
   30J_{120}(\mathcal Y)=-16m .
\end{equation}
Here $y_{\rm glob}$ is the global rotation entry
denoted by $y$ there. Thus none of the last three
inner product bounds can be attained.
This test and the following enumeration use
\rankfile{checks/octmultifourmesh.cc}{\nolinkurl{checks/octmultifourmesh.cc}}.

\subsection{The possible local entries}

We record a tuple up to overall sign and the changes
of sign on pairs of the last three coordinates given
by the odd diagonals. In particular the first three
occupied coordinates can be taken positive.
Write $\mathcal M$ for the four tuples with two
entries $1/2$, one in the first pair of coordinates
and one in the second, the others zero.
Adjoin the four singleton tuples with nonzero
entry $1/2$ and the tuple $(1,1,1,-1)/4$ to
obtain $\mathcal A$. For a set $\mathcal D$ of
pairs of indices let $\mathcal H(\mathcal D)$ consist
of the tuples with two entries $1/4$ in the
given positions and zero elsewhere.
Number the positions from one. The lists obtained are
\[
\begin{array}{c|l|r}
 m&\text{allowed tuples}&\text{lifts}\\\hline
 1&\mathcal M&2896\\
 1&\mathcal A&2220\\
 1&\mathcal A\cup\mathcal H(\{13,24\})&2480\\
 1&\mathcal A\cup\mathcal H(\{14,23\})&3152\\
 3&\mathcal A\cup\{(0,0,0,1)\}&192 .
\end{array}
\]
To verify this, first $32(v,y,z,t)$ is integral.
Indeed $128c_T$ is integral and the odd diagonals
give all four relative sign choices. Adding them
with the appropriate signs gives $32\sqrt2$ times
each entry integral at two. Use rationality and
integrality away from two.

Write $N=32(v,y,z,t)$. Use the primitive test of
Section~\ref{sec:octmultitriple} with all four modes.
For $b$ an order basis member raised to $2^j$,
$0\le j\le5$, and for $b$ a basis member of $E'$
at $j=0$, put $J_d=J_d(b)$. At two take
$\mathrm i=c\sqrt{15}$. We require
\[
  N_1 J_8+\epsilon\sqrt5 N_2 J_{40}
    -3c\eta\sqrt5 N_3 J_{24}
    -15c\epsilon\eta N_4 J_{120}
           \in 2^{7+j}\Z_2[\phi]
                  \qquad(\epsilon,\eta=\pm1).
\]
Take the two coefficients in the basis $1,\phi$.
The sign of $c$ is immaterial. Triangular reduction
modulo $4096$ implies all $N_i$ even.
Enumerate $N/2$ by the norm bounds, with multiplicities
at least $1,2,4$ for one, two, or at least three
occupied coordinates, respectively. Indeed there
are that many distinct patterns of relative signs.
Finally require the two numbers
$(v\pm y)^2+(z\pm t)^2$ with common sign to be
nonzero with the same valuation by the local
induction ratios. This gives the displayed lists.

\subsection{Excluding the first row}

Assume that only $\mathcal M$ is available. At each
of $k=3,5$ the two positions of $v$ form a pair
under the odd diagonals, with companion either
$z$ or $t$. They have the same companion because
the pair exhausts $v$. The global entries there
are confined to the same two columns. Indeed on
these two positions the two nonzero local columns
are independent vectors of distinct odd types,
so the two remaining types vanish.

Write $F=3$ or $15$ according to this companion,
and $u=Z$ or $H$ accordingly. By the inner product
table of Section~\ref{sec:octmultifivecontact} and
the lower bound $-1/6$ on the companion inner
product at $1$ or $7$,
\[
        \langle v,s\rangle\ge2\ell_8-1/6>.422 .
\]
In particular $|s|>.422$ on each of the two positions.
We have $|u|\le1/2$. Since $v-\mathrm i(z+t)$ has
nonintegral valuation there, $su\ne0$.
The quotient
\[
              \frac{\sqrt F s+u}{\sqrt F s-u}
\]
is a norm-one unit as in Section~\ref{sec:octmultitriple}.
For $F=15$ we have $|u|\ge3|s|$, which is impossible.
For $F=3$ the only alternative to $|u|\ge3|s|/2$
is $|u|=|s|$. Thus the two positions exhaust $z$
and $|Z|=|s|$ there. The signed reciprocal argument of
Section~\ref{sec:octmultifixedphase} now gives $s=v$
and $Z=\pm z$ there, since $|s|>.422$.

On each of $3,5$ the inner product $\langle z,Z\rangle$
is therefore $\pm1/2$. By Lemma~\ref{lem:octmultipairtransport}
it agrees with the inner product at $1,7$, respectively.
Indeed apply that lemma to $(I-V)W_3$ and its image
under the odd Weyl product followed by projection to
odd twist one. The latter operator commutes with the
dyadic factor. The two projected inner products
use both indices $k,k+8$, with identical contributions.
Thus $\ell_{24}$ is half the difference of the two
inner products on $3,5$. It is positive by the
bound on $\Delta$, so equals $1/2$.
This contradicts \eqref{eq:octmultifourmesh}.
Removing the first row proves
Proposition~\ref{prop:octmultifourmesh}.

\begin{corollary}\label{cor:octmultifourmesh}
There are at most $26976$ signed lifts on $244$
projections for $92$ orders and $85$ lattices $E$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:octmultifourmesh} on the
second list of Corollary~\ref{cor:octmultifouravoid}.
The lifts in this list with two half masses and those
with four odd quarter masses form disjoint sets of total
size $2544+8044=10588$.
This gives $8074+10588+8314=26976$ lifts.
Count their images on the union.
\end{proof}
\section{Four primitive modes on a common support}
\label{sec:octmultifourgroups}

\begin{proposition}\label{prop:octmultifourgroups}
Of the $13484$ lifts in
Proposition~\ref{prop:octmultifouravoid}, take the $2544$
having two half masses. At most $708$ of these can occur,
on $14$ projections, two orders and four lattices $E$.
All have $l=3$ and two groups of four of mask $60$.
The signature indices are $4,5$ or $5,5$.
The coordinates $x_8,x_{24}$ vanish on both groups.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifourgroups.cc}{\nolinkurl{checks/octmultifourgroups.cc}}, starting
as in Section~\ref{sec:octmultifourmodes} with the
remaining masks, $w=3$ and common parity. The two
columns $U_2,U_l$ have common support of size eight,
with all entries there of absolute value one.
For each mask take the indicated group size $s$,
$t_2=2$, $t_l=\pm2$ at each representative.
Enumerate multisets of $8/s$ groups as in that section,
including the bounds on the two sums of $s x_d^2$
for $d=8,d_l$.

Now impose the same tests as in
Section~\ref{sec:octmultifourjoint}. Use the local
ratios on both columns separately and on their sum,
and then the fourth-power congruence on the common
support. Restore the lower rotations on each row
and then simultaneously on the multiset, imposing
all the Gram and adjoint tests there. For both
columns and their sum use the \emph{same} choice
of all lower entries, since the supports coincide.
In the table the first column of counts denotes
the number of signed lifts admitting this mask
on input. The next four count the lifts after
the local ratios, after individual restoration
(including the fourth powers), after simultaneous
restoration, and after the global test below.
\[
\begin{array}{c|r|rrrr}
 M&\text{input}&\text{ratios}&\text{individual}&
                  \text{simultaneous}&\text{global}\\\hline
 12&708&0&0&0&0\\
 60&772&772&772&772&708\\
 68&156&0&0&0&0\\
 102&156&156&156&156&0\\
 204&2016&2016&400&0&0
\end{array}
\]

For the two surviving masks after the simultaneous
test use the same projective classes as in
Section~\ref{sec:octmultifouravoid}.
Impose the leading condition at three on at least
one group, and, for $i=2,l$, exclude exactly one
occurrence of signature $\pm\chi_i$ by the sign sum
of Section~\ref{sec:octmultifourparity}. Even a
noncharacter signature on the other group could
not cancel a constant sign sum of absolute value four.
The two vacuum tests are
\[
 J_2(\alpha_B)+J_2(\alpha_D)=2J_2(\beta),\qquad
 \epsilon_B J_l(\alpha_B)+\epsilon_D J_l(\alpha_D)
      =2J_l(\beta),
\]
with $\epsilon_B=U_l(B)$ at the representative
where $U_2(B)=1$, and likewise for $D$.
Use both congruences modulo $32$, lowered to
$16$ if either $n=0$, with the same odd scalars
in the two congruences. The precision follows
as in that section since both valuations in
uniformizer units are multiples of four.
The \rankfile{checks/octmultifourgroups.cc}{verifier} checks the asserted signatures and
vanishing $x$ coordinates on every survivor.
Both pairs of signatures remain possible in these
tests on each of the $708$ lifts.
\end{proof}

Counting also the $10940$ lifts outside the
two-half-mass case gives $11648$ on $247$
projections, $100$ orders and $34$ lattices $E$
within the list of
Proposition~\ref{prop:octmultifouravoid}.

\begin{corollary}\label{cor:octmultifourgroups}
There are at most $25140$ signed lifts on $231$
projections for $83$ orders and $81$ lattices $E$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:octmultifourgroups}
on the second list of Corollary~\ref{cor:octmultifourmesh}.
Including the lifts with four odd quarter masses
gives $708+8044=8752$ lifts in that list.
This gives $8074+8752+8314=25140$ lifts.
Count their images on the union.
\end{proof}
\section{Two signed sums on each of the groups of four}
\label{sec:octmultifourfinish}

\begin{proposition}\label{prop:octmultifourfinish}
The $708$ lifts of
Proposition~\ref{prop:octmultifourgroups} are impossible.
Thus the four positive primitive masses cannot include
two half masses with the profiles of
Proposition~\ref{prop:octmultitwins}.
\end{proposition}

\begin{proof}
Use binary indices, $e_i=W_i/\sqrt8$,
$P_i=\widehat p_i$, and the endpoint notation of
Section~\ref{sec:octmultianglesgram}. On the common
support $\mathcal U$ the entries of $U_2,U_3$ are
signs. Put $\delta=U_2U_3$ there, pointwise.
It transforms by $\chi_1$ without any orientation sign.
For $i=2,3$ we have
\[
                 P_i=\sum_{Y\in\mathcal U} U_i(Y)p_Y.
\]
For signature indices $5,5$ take the vector $F_5$ with
entries $\operatorname{sgn}(p_Y)/\sqrt8$ on $\mathcal U$
and zero elsewhere. As in Section~\ref{sec:octmultimatchend},
$-P_2\le\langle F_5,S e_5\rangle$.

For signature indices $4,5$ denote the two groups by
$B_s$, $s=0,1$ respectively, with $k_s=4+s$.
These are separate diagonal orbits by their distinct
signatures. For $i=4,5$ let $F_{i,s}$ be zero off $B_s$
and on it put
\[
  F_{i,s}(Y)=\frac{\operatorname{sgn}(p_Y)}{\sqrt8}
    \begin{cases}1&i=k_s,\\ \delta(Y)&i=9-k_s.\end{cases}
\]
Thus $F_{i,s}$ has type $i$, and for $D_{i,s}=
\langle F_{i,s},S e_i\rangle$ we have
\[
       D_{k_s,s}=\sum_{B_s}|p_Y|,\qquad
       D_{9-k_s,s}=\sum_{B_s}\delta(Y)|p_Y|.
\]
Indeed the Galois action on the induction columns
averages the oriented sum against its matching type.
Take $F_i=F_{i,0}+F_{i,1}$ for $i=4,5$.
Then $|U_2+U_3|=1+\delta$ gives
\[
           -P_2-P_3\le\sum_{i=4,5}\langle F_i,S e_i\rangle .
\]

\subsection{The common estimates}

In either case the vectors $F_i$ used above are unit
vectors orthogonal to $e_i$. Use the common estimate
of Section~\ref{sec:octmultifouravoid}, now with
$c_i=1$ on each right-hand summand and left side
$-uP_2$ or $-u(P_2+P_3)$ respectively.
The eleven rows of
\rankfile{checks/octmultifourfinish.txt}{\nolinkurl{checks/octmultifourfinish.txt}} begin with
the choice $1$ or $0$ respectively, followed by the
profile at scale $256$ and the coefficients in
the format and scale of \rankfile{checks/octmultifouravoid.py\#L31}{\texttt{COMMON}} there.
The check over the full interval eliminates all cases
except the second choice on one of the six profiles.
For that profile the \rankfile{checks/octmultifourfinish.cc}{verifier} checks the following
entries at scale $32$:
\[
 32(b_8,b_{24},b_{40},b_{120},r,v,X_8,Y_8,b_{12},b_{60})
       =(16,16,8,8,-6,32,0,-16,0,0).
\]

\subsection{The remaining difference bound}

There are $52$ such lifts with signature indices
$4,5$ still to exclude. On each, $B_0$ misses all
geometric blocks meeting induction at three or five.
To verify this, use \rankfile{checks/octmultifourfinish.cc}{\nolinkurl{checks/octmultifourfinish.cc}}.
Enumerate single rows of mask $60$ as in
Section~\ref{sec:octmultifourgroups}, retaining
$x_8=x_{24}=0$ and $4\mid n$. Among $2448$ rows on
two lattices $E'$ one has $n\le12$, and the
residue code of the normalized row is $1$ or $4$.
On these sections take the projective test at
sixteen. On the $2432$ classes of signature index
four, and the $128$ induction classes, repeat the
odd-prime test of Section~\ref{sec:octmultifouravoid}.
Here $\alpha_Y/2^{n/4}$ always has residue one
in the residue field at two, so no unramified
correction is needed in the odd powers.
Again induction has code $162$ at three and
integral valuation at five, with fifteenth power
supported on $\sqrt6$ after normalization there.
On $B_0$ the code at three differs and at five either
the valuation is nonintegral or the corresponding
power is supported on $\sqrt2$.

For $i=2,3$ take $F_i'$ equal to $(-1)^sU_i/\sqrt8$
on $B_s$ and zero elsewhere. Put $D_i=\langle F_i',S e_i\rangle$.
For $a,b=\pm1$ use
\begin{equation}\label{eq:fourfinishsign}
 -a(P_2+(-1)^sD_2)-b(P_3+(-1)^sD_3)
          \le 2(D_{k_s,s}+abD_{9-k_s,s}).
\end{equation}
Indeed the two parenthesized sums equal twice the
corresponding sums on $B_s$, and $|aU_2+bU_3|=1+ab\delta$.

Here are the nonnegative expressions used along with
\eqref{eq:fourfinishsign}. For type two put
$J=cj'+d k'+e t_5$, where $t_5$ denotes the
normalized Weyl coordinate at five. Put
$L=a_0+b_0h+J+f x$, with $x$ the first dyadic
coordinate. As in Section~\ref{sec:octmultifouravoid},
$\langle F_2',L e_2\rangle=-\mathbb E_2[hJ]$.
Consequently the endpoint Gram bound on the squared
norm with $v' F_2'$ added gives
\[
  \mathbb E_2[(L+u'P'/\sqrt8)^2-2v'hJ]
                    +2u'v'D_2+(v')^2\ge0 .
\]
For $i=4,5$ use
\[
 \mathbb E_i[(a_0+u'P'/\sqrt{d_i})^2]
  +2u'(v'D_{i,0}+w'D_{i,1})+
                  ((v')^2+(w')^2)/2\ge0
\]
by adding $v' F_{i,0}+w' F_{i,1}$ in the same way.
These probes are orthogonal with squared norm $1/2$ each.

Use \rankfile{checks/octmultifourfinish.py}{\nolinkurl{checks/octmultifourfinish.py}}.
After scaling by $10^8$, \rankfile{checks/octmultifourfinish.py\#L27}{\texttt{BASE}} gives the
preliminary triple, the three multipliers and seven
tangencies as in Section~\ref{sec:octmultidifference}.
To the final lower bound before division by eight,
add the left minus the right side of
\eqref{eq:fourfinishsign} using \rankfile{checks/octmultifourfinish.py\#L29}{\texttt{SIGNS}} rows
$(s,a,b,10^8\lambda)$ with nonnegative multiplier
$\lambda$. Subtract the nonnegative expressions using
\rankfile{checks/octmultifourfinish.py\#L31}{\texttt{GRAM}}, with the type followed at scale $10^8$
by $(a_0,b_0,c,d,e,f,u',v')$ at two or
$(a_0,u',v',w')$ at four and five. Here the types
are binary indices. Bound each residual coefficient
of the six signed sums in absolute value using
$|D_i|,|D_{i,s}|\le1$. Weighted endpoint minima
give a strict contradiction on the full interval.

The output consists of the unchanged $10940$ lifts
outside the two-half-mass test of
Proposition~\ref{prop:octmultifouravoid}. They use
$233$ projections, $100$ orders and $31$ lattices $E$.
\end{proof}

\begin{corollary}\label{cor:octmultifourfinish}
There are at most $24432$ signed lifts on $217$
projections for $83$ orders and $79$ lattices $E$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:octmultifourfinish}
only the four odd quarters remain on the second
list of Corollary~\ref{cor:octmultifourgroups}.
This gives $8074+8044+8314=24432$ lifts.
Count their images on the union.
\end{proof}

\rankchapter{octmultiquarterloss}{Quarter masses and contact at three}{%
Four short columns determine the possible arrangements of the
primitive phases. We bound the loss from each arrangement
and study the two possible denominators of the induction columns.
When at least one of $b_8,b_{24},b_{40},b_{120}$ vanishes,
contact at three restricts the first Weyl column.}
\section{A small loss on three quarter profiles}
\label{sec:octmultiquarterloss}

\begin{proposition}\label{prop:octmultiquarterloss}
In Proposition~\ref{prop:octmultifourmesh} one cannot have
$m=1$, $b_{12}=b_{60}=1/4$ and $32r=-14$.
At most $6796$ lifts can occur, on $71$ projections
for $28$ orders and $22$ lattices $E$.
\end{proposition}

\begin{proof}
Keep the notation of that proposition.
On these three profiles the same calculation gives
$\Delta<.00205$, as checked by
\rankfile{checks/octmultiquarterloss.py}{\nolinkurl{checks/octmultiquarterloss.py}}.
We show that this forces the last equality of
\eqref{eq:octmultifourmesh}.

\subsection{The two phases}

Use $k=3,5$ in turn. Put $\epsilon=1,-1$ respectively.
Write $a=(v,y,z,t)$, $b=(s,Y,Z,H)$, and let
$a'=(v,-y,\epsilon z,-\epsilon t)$ be our target.
Put $d_{i,k}=1/2-\langle a'_i,b_i\rangle$,
numbering the columns from one. We have
\[
 d_{1,k}+d_{2,k}/\sqrt5+
    \sum_{j=3,5}(d_{3,j}/\sqrt3+d_{4,j}/\sqrt{15})
                  \le 2\Delta .
\]
Indeed use Lemma~\ref{lem:octmultipairtransport} as
in Section~\ref{sec:octmultifourmesh}. The inner
products without signs agree on the pairs $(1,7),(3,5)$
for the first two columns, on $(1,3),(5,7)$ for the
last two. In the inner product table of
Section~\ref{sec:octmultifivecontact} use the negative
of the row of eight for forty, since the odd Frobenius
at five contributes a minus sign in \eqref{eq:mnprimitive}.
Use the lower bound $-1/6$ on the first column at
one and the norm bound on the second there.
Thus for each $k$
\begin{equation}\label{eq:quarterloss}
 \sum_i A_i\|b_i-a'_i\|^2<.0041,\qquad
 A=\left(\frac34,\frac1{2\sqrt5},\frac1{2\sqrt3},
                         \frac1{2\sqrt{15}}\right).
\end{equation}
For the first coefficient use
$(1-x)^2\le4(1-x)/3$ on the compression spectrum
$[-1/3,1]$. The others use only $\|b_i\|^2\le1/2$.

\subsection{The number of occupied columns}

Work at a position on the local support. Put
\[
        P=8\sqrt2 p_T=s+Y/\sqrt5+Z/\sqrt3+H/\sqrt{15}.
\]
Recall that $v_2(P)=v_2(v+y-\mathrm i(z+t))$.
The ideal of $P$ is invariant. Its norm in the
biquadratic field is a positive square $n^2$,
and each relative norm over a quadratic subfield
divided by $n$ is a norm-one unit, as in
Section~\ref{sec:octmultitriple}. In fact the
absolute norm is a square by the ramification
indices, and the sign follows using $\Q(\sqrt3)$.

Count the columns occupied locally or globally at
this position. The odd diagonals repeat the cost
in \eqref{eq:quarterloss} at least twice for two
columns and four times for three or four columns.
In the latter case each conjugate of $4P$ differs
from the corresponding target by at most
\[
 \sqrt{4\cdot.0041\,(4/3+2/\sqrt5+2/\sqrt3+2/\sqrt{15})}
       <.254
\]
by Cauchy--Schwarz. Four locally occupied columns
would give the target
$1+1/\sqrt5+1/\sqrt3-1/\sqrt{15}$ up to sign
and conjugacy, by the list in
Section~\ref{sec:octmultifourmesh}. Its norm is
negative and all conjugates exceed $.28$ in
absolute value, which is impossible.

If $v$ is paired locally with $z$ or $t$, put
$F=3$ or $15$ respectively. With at least three
columns in the union the two local entries have
absolute value $1/4$, by their norms. Up to an
overall sign all conjugates of $4P$ are then positive,
with targets $1\pm1/\sqrt F$. For either quadratic
subfield other than $\Q(\sqrt F)$ the normalized
relative norm and its inverse have squares at most
\[
           \frac{1.254^2-1/F}{.746^2-1/F}<5.6 .
\]
Indeed divide the relative norm by its conjugate.
The smallest totally positive unit greater than one
in any of the three fields is at least $(3+\sqrt5)/2$.
Hence these two relative norms equal $n$.
Dividing the two product identities shows that $P$
is fixed by the involution over $\Q(\sqrt F)$.
Thus only the two indicated columns occur.

\subsection{The ratios}

For two nonzero global entries the same unit calculation
as in Section~\ref{sec:octmultitriple} gives
\[
\begin{array}{c|cccccc}
  &|Y/s|&|Z/s|&|H/s|&|Z/Y|&|H/Y|&|H/Z|\\ \hline
 \text{range}&[1,5]&[1,3]&[3,5]&[3/5,1]&[1,3]&[1,5]
\end{array}
\]
when only these two occur. Indeed after extracting
the first radical the expression is proportional to
$1+w/\sqrt F$. For the six ratios in order, $|w|$
is the displayed ratio multiplied by $1,1,1,5,1,1$,
respectively. The quotient by the conjugate has
rational part $c$, so $w^2=F(c-1)/(c+1)$.
Use $|c|\ge2,3/2,4$ for $F=3,5,15$.
For $F=3$, if the dyadic valuation of $1+w/\sqrt3$ is
nonintegral then $|w|=1$ or $|w|\ge5/3$.
Indeed the only smaller alternative besides one
is $3/2$, from $c=7$, of integral valuation.

A locally pure entry has absolute value $1/2$.
The corresponding global entry cannot vanish by
\eqref{eq:quarterloss}, and at most one other
column occurs by the local norm. In the presence
of this other column the absolute ratio of the
main entry to the other is at most five, even at
most one if the other is $H$. Thus the cost at
the two positions is at least
\[
 \frac{2(1/2)^2}{2\sqrt{15}+25\cdot 2\sqrt5}>.0041,
\]
by minimizing the two squares. So the only global
entry is in the same column. Its ratio to the target
is the reciprocal of a signed odd integer, by the
valuation and integrality of $1/p_T$ as in
Section~\ref{sec:octmultifivecontact}. It is one
by \eqref{eq:quarterloss}.

At a local pair involving $v$ the two global entries
are nonzero by the nonintegral valuation. A companion
$t$ would cost at least
\[
       \frac{(1/8)(3-1)^2}{(4/3)3^2+2\sqrt{15}}>.0041
\]
since the pair occurs at least twice, with absolute
entries at least $1/4$. For companion $z$ the
alternative $|Z|\ge5|s|/3$ likewise costs at least
\[
       \frac{(1/8)(5/3-1)^2}{(4/3)(5/3)^2+2\sqrt3}>.0041 .
\]
Thus $|Z|=|s|$. Here $s/v$ is a signed odd reciprocal
by Section~\ref{sec:octmultifixedphase}. The two
global entries equal their targets by the cost bound.

\subsection{Exhausting the last column}

At a pair $y,t$ of halves only these two columns
occur by the norm bound. For a pair $y,t$ of quarters
the row is necessarily the one with
$\mathcal H(\{13,24\})$. Thus $z$ can only be
pure or paired with $v$, since a half pair with
$y$ would exhaust $y$. Both $v,z$ therefore have
their exact targets on their supports, exhausting
the global norms. Again only $Y,H$ are available
on the pair $y,t$.

Both are nonzero by the nonintegral valuation.
If $|H|=|Y|$, then $Y/y$ is a signed odd reciprocal
since $1/p_T=4\sqrt{10}(3\pm\sqrt3)/Y$ is integral
and $v_2(Y)=v_2(y)$. Both entries equal their targets
since $(1/8)(2/3)^2/(2\sqrt{15})>.0041$.
On the remaining pairs $|H|\ge5|Y|/3$.
If present they account for squared mass $h\ge1/8$
in each of $y,t$. Everywhere else on the support
of $t$ its target has been attained. So the norm
of $H$ on these pairs is at most $\sqrt h$, and
that of $Y$ at most $3\sqrt h/5$. The cost is
at least $4h/(25\cdot2\sqrt5)>.0041$, impossible.
Thus $H=-\epsilon t$ on both phases. Transport gives
$\ell_{120}=1/2$, the desired contradiction.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterloss}
There are at most $23184$ signed lifts on $203$
projections for $83$ orders and $79$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultiquarterloss} to the
second list of Corollary~\ref{cor:octmultifourfinish}.
This gives $8074+6796+8314=23184$ lifts.
Count their images on the union.
\end{proof}
\section{Two discrepancies at one hundred twenty}
\label{sec:octmultipairdefects}

Use the $522$ lifts at $(2,7)$ in
Proposition~\ref{prop:octmultipairtransport}, with
$k\in\{1,3,5,7\}$ representing the two indices $k,k+8$.
Write $n_k=\|w_k\|^2$. We have $n_1=n_3$, $n_5=n_7$,
$n_3+n_5=2$. Both values are one when $Y_{120}=0$
and they are $1/2,3/2$ in some order otherwise.
Put $F=P_{\mathcal B} S_*$, where $S_*$ is the odd Weyl
product. The transport lemma applies in both cases.

\begin{proposition}\label{prop:octmultipairdefects}
The primitive local supports in $\mathcal B$ are disjoint.
On the support of $v$ we have $t=0$ and
\[
         s=v\quad(k=3,5),\qquad s=-v/3\quad(k=1,7).
\]
In particular $\ell_8=2/3$. The local groups at all primes
greater than three fix $D_2$ and $2B_2$.
On the support of $w$ we have $s=0$ and $t=\epsilon w/m$
for signed odd integers $m$. At $k=3,5$ together there
are precisely two discrepancies $m\ne1$, both on the
same phase, with $|w|=1/2$. Their denominators satisfy
\begin{equation}\label{eq:octmultipairdefects}
 m_1\equiv m_2\equiv3\pmod4,\qquad
 m_1\equiv m_2\pmod8\quad\Longleftrightarrow\quad Y_{120}\ne0.
\end{equation}
\end{proposition}

\begin{proof}
Recall that $2B_2$ is integral and $2B_7$ is integral
off induction. On induction $2B_7$ is
$(n_5-n_3)W_7/2$ by $[\epsilon]D_7=2B_7$.
For the $48$ lifts with $Y_{120}\ne0$ one further
row test will be used. The reduction of $128c_Y$ modulo
the maximal dyadic ideal vanishes at every off-induction
row of dyadic twist one. In the row system of
Section~\ref{sec:octmultipairsaturate}, the sum of the
four coefficients of $128c_Y$ in the power basis of
$\zeta_8$ is even. This is a linear test since the
coefficients are obtained from $x$ by the first four
forms of the local row, divided by eight. See
\rankfile{checks/octmultipairdefects.cc}{\nolinkurl{checks/octmultipairdefects.cc}}.

\smallskip\noindent\emph{The phases $3,5$.}
The result on these phases is known for $Y_{120}=0$
apart from counting the discrepancies. Suppose now
$Y_{120}\ne0$. Take first $n_k=1/2$ on one of these
phases. With $\gamma=1/\sqrt{15}$ the bound in
Section~\ref{sec:octmultipairtransport} becomes
\[
      1-q_k+\gamma(n_k-\epsilon r_k)<.15 .
\]
On a mixed position the two absolute entries agree,
since both occur twice by the odd diagonal and
$4v,4w$ have equal parity. If the mixed squared
mass $b$ is positive it is at least $1/4$. The same
Cauchy bound now gives
\[
 q_k+\gamma\epsilon r_k\le
   1-b+\sqrt{n_k\big(\gamma^2 n_k+(1/9+2\gamma/3)b\big)}
   <1+\gamma n_k-.15 .
\]
The second inequality follows at $b=1/4$ and the bound
decreases thereafter. Thus $b=0$. The argument with
pure $v$ entries in that section gives $s=v$ and
$t=0$ on their support. In particular $q_k=1$.
Transport gives $q_k=1$ also on the other phase, so
$s=v$ there. Any mixed entries there would have
$st\ne0$ by the valuation test, since $4v,4w$ are odd
or both absolute entries equal $1/2$. Thus $|t|\ge3|v|$
there, requiring $n_k\ge9/4$ by the minimum mixed mass.
The same estimate excludes $t\ne0$ on a pure $v$ entry.
The reciprocal test now applies to $w$ on both phases.

\smallskip\noindent\emph{Separating the other phases.}
Use $L$ of Section~\ref{sec:octmultipairbalanced} and put
\[
         X=(I-L)D_2=(I-L)(2B_2).
\]
The equality follows from disjointness at $3,5$, since
$\kappa=1$ elsewhere on the primitive levels. Thus $X$
is integral at two. Its vacuum entry is
\[
             X_0=\sum_{k=1,7}\sum_{vw\ne0}
                         \frac{v^2w^2}{v^2+w^2} .
\]
Indeed insert $\lambda=(v+\mathrm i w)/(v-\mathrm i w)$
and cancel the imaginary parts on the two positions
related by the odd diagonal. On equal absolute entries
this gives $v^2/2$. The only unequal possibility is
$(|v|,|w|)=(1/4,3/4)$, occurring on two positions at
$n_k=3/2$. These contribute $9/80$. The other mixed
entries give $j/16$ with $0\le j\le7$, since their
squared $w$-mass is at most $2-9/8$. The sum cannot
be integral at two, so all mixed entries are equal
in absolute value.

It follows that $X_0$ is a dyadic rational in $[0,1]$,
thus zero or one. In the latter case both phases $1,7$
are fully mixed on both local supports. Then $X=M D^+$
for the selector of Lemma~\ref{lem:octmultiphaseprojection}.
We have $M D_2=(D_2+2B_2)/2$ on twist one and
$P M D_7=D_7/2$ by the $\kappa$ projection. As
$\|M D_7\|^2=8$ this gives $\|(I-P)X\|^2=4$,
contrary to that lemma. This proves the disjointness.

\smallskip\noindent\emph{Counting the discrepancies.}
Put $e=0$ if $Y_{120}=0$ and $e=1$ otherwise.
On $k=3,5$ every discrepancy has $|w|=1/2$, since
$2(1-\ell_{120})<.52$. Write $\delta=1-1/m$ and sum
over the discrepancies on those two phases. We claim
\begin{equation}\label{eq:octmultipairdefsum}
       \sum\delta=8(1-\ell_{120})<2.08,\qquad
       \sum\delta\equiv\sum\epsilon\delta\equiv4e\pmod8
                       \quad\text{in }\Z_2 .
\end{equation}
The equality is the inner product table and transport,
as in Section~\ref{sec:octmultipairtransport}.
For the congruences, first observe that
$F(2B_7)\equiv eW_0/2$ modulo integral columns,
since $S_*$ fixes the constant induction vector.
Moreover $F D_2-D_2$ is integral. Indeed
$C(D_2-2B_2)$ is supported on the $v$ positions of
$k=3,5$, where $p_Z=v_Z/(8\sqrt2)$ is a unit at
every odd prime. Thus $S_*$ fixes these positions by
Lemma~\ref{lem:localinertia}, so fixes $D_2-2B_2$.
By integrality of $D^+$, $F D_7-D_7$ is integral as well.
At the vacuum we obtain
\[
 (F(2B_7))_0=c\big(1-\sum\delta/8\big),\qquad
 (F D_7)_0=c\big((n_5-n_3)/2-\sum\epsilon\delta/8\big),
       \qquad c=\mathrm i/\sqrt{15}.
\]
These follow by the same simultaneous transport of the
$w,t$ columns. As $c$ is a dyadic unit, this proves the
congruences.

Three discrepancies would all have $m=3$ by the bound
on their sum, contradicting its congruence. More than
three is impossible since each costs at least $2/3$.
Suppose all $\delta$ are divisible by four, including
the empty possibility. Take
$J=c^{-1}F(2B_7)-D_7$ as in
\eqref{eq:octmultipairtransport}. For a discrepancy at
$T$ put $\psi_T(Y)=C_{Y,T}/c_T$ as there. For $Y$ on $P$
we have
\[
          2 J_Y=-\sum_{k,m}\frac{1-1/m}{4}
                 [1]\sum_{T\text{ of type }(k,m)}
                                 \overline{\psi_T(Y)} .
\]
Here $[1]$ again extracts the rational coefficient in
$\Q(\sqrt2)$. The sum at a given type is in that field,
since the diagonals at $-1$ and nine preserve the set
and the two column signs cancel. The sum is integral
at two and its rational coefficient reduces modulo two
to the number of positions times the residue of $c_Y/c_0$,
by the local character argument. If $e=0$, the total
of the scalar weights with multiplicity is even by
\eqref{eq:octmultipairdefsum}. If $e=1$, the residue
vanishes off induction by the row test above.
Consequently $2J$ is even off induction. By the congruence
for $F(2B_7)$, $D_7$ is integral off induction, impossible
by Proposition~\ref{prop:octmultipairbalanced}.

Thus some $\delta$ has valuation one. The congruences force
two of them, on the same phase, giving
\eqref{eq:octmultipairdefects}.

\smallskip\noindent\emph{The other global entries.}
Set $u=q_1+1/3=q_7+1/3$. Since the two discrepancies
cost at least $4/3$ together, the bound on
$\ell_8+.2582\ell_{120}$ gives
\[
      0\le u=2(2/3-\ell_8)<.064.
\]
On the phase without a discrepancy among $3,5$, transport
$t=\epsilon w$ to the corresponding phase $k=1$ or $7$.
Thus on that phase, on the support of $v$, $s/v$ is
the reciprocal of a signed odd integer. The compressed
odd spectrum in $[-1/3,1]$ gives
$3\|s+v/3\|^2/4\le u$. Therefore $s/v=-1$ is impossible.
Each departure from $-1/3$ costs at least $1/30$ in $u$,
so at most one is possible. It would be an entry of
absolute local value $1/2$ with $s/v=-1/m$,
$m\in\{5,7,9,11\}$. Yet $\ell_8$ is integral at two
from $(F(2B_2))_0=-\ell_8$. Thus
$(1/3-1/m)/8$ must be integral at two, leaving $m=11$.

Consider instead the compression using just $S_3$,
with $P_{\mathcal B}S_3$ in place of $F$. On the
$v$ positions of this phase with $m=3$, the local groups
at every odd prime other than three fix the position,
since $p_Z$ is a unit there. Thus its new signed global
entry is again $-v/3$. At the single $m=11$ position
$S_3$ fixes the position, so the entry becomes $v$.
The new inner product is zero on this phase, hence also
on its partner by transport. It is one on $3,5$ as before.
The vacuum entry of $P_{\mathcal B}S_3(2B_2)$ would now
be $-1/2$, a contradiction. Thus $u=0$ and $s=-v/3$
on both phases by the squared bound.

Finally on the remaining phase among $1,7$ the squared
norm of $t$ on the block is at most
$n_k-4/9$ by transport, since at both discrepancies
$|m|\ge3$. On the support of $w$ it is at least
$\max(0,n_k-.52)^2/n_k$ by Cauchy's inequality.
For $n_k=1/2,1,3/2$ their difference is less than $.42$.
A nonzero $t$ on a $v$ entry would have $|t/s|\ge15/4$,
since equality to three would give a half-integral
noninteger valuation for $s+t/\sqrt{15}$, contrary to
Lemma~\ref{lem:localentry}. The two positions related
by the odd diagonal would then cost at least $2(5/8)^2$.
This proves the reciprocal assertion everywhere on $w$.
At every $v$ position $p_Z$ is a unit at each prime
$\ell>3$. Apply Lemma~\ref{lem:localinertia} on the
support of $C D_2$ to conclude.
\end{proof}
\section{A half-integral column for conductors eight and one hundred twenty}
\label{sec:octmultisevenpeak}

We return to the first list of
Corollary~\ref{cor:octmultipairtransport}. Use the notation of
Section~\ref{sec:octmultisevencontact} with
\[
     L_{12}=H_5=L_{60}=0,\qquad
     (B_2,B_3,B_6,B_7)=(3,0,0,m),\quad m=1,3.
\]
In all $1460$ lifts here $L_5=X_8=0$, $Y_8=-1/2$.
For $m=1$ we have $Y_{120}=0,\pm1/4$ and for $m=3$
the values are $0,\pm1/2$.

\begin{proposition}\label{prop:octmultisevenpeak}
The $384$ lifts with $m=1$ and $Y_{120}\ne0$
and $264$ further lifts with $r=-1/16$ are impossible.
Of the $8074$ lifts of Proposition~\ref{prop:octmultisevenbits},
at most $7426$ can occur, on $61$ projections, $37$ orders
and $35$ lattices $E$.
\end{proposition}

The verifier \rankfile{checks/octmultisevenpeak.py}{\nolinkurl{checks/octmultisevenpeak.py}}
uses \rankfile{checks/octmultisevenpeak.cc}{\nolinkurl{checks/octmultisevenpeak.cc}} with
C++17 and assertions enabled.
Repeat Section~\ref{sec:octmultisevencontact} on
$\mathcal T_2$ without requiring contact, so that any group
may be chosen first. The denominator is eight by the same
tests. On every group where $\mathcal T_7$ is odd, try
imposing $n=0$, except that for $m=1$, $Y_{120}\ne0$
leave $n$ unrestricted.
No multiset passes the linear test. There are $1356$
systems with $10200770$ matches before this test,
reusing a result at equal projection, $E'$, induction
$x$ coordinates, Gram equalities and test on $n$.

This proves the first exclusion. For each other lift
under consideration there exists $Y$ in the geometric
vacuum block $\mathcal B$ at two such that
\begin{equation}\label{eq:octmultisevenpeak}
   \mathcal T_7(Y)\ \text{is odd},\qquad v_2(c_Y/c_0)>0 .
\end{equation}
The \rankfile{checks/octmultisevenpeak.cc}{verifier} also checks $32\mid z_2,z_7$ on the row
system, with binary indices. Here and below use $C=S_2$,
$c_Y=C_{Y,A_0}$.

\subsection{A test with two discrepancies}

Put $D_j=(I-V)W_j=(B_jW_j-\mathcal T_j)/2$,
$j=2,7$, and
\[
       K_2=[\kappa]D_2,\qquad K_7=[\epsilon]D_7
\]
as in Section~\ref{sec:octmultipairbalanced}. Thus
$\kappa=\sqrt2\cos(\pi k/4)$ and
$\epsilon=-\sqrt2\sin(\pi k/4)$.
Both $K_j$ are supported on $P$, the dyadic twist-one
part, and are integral. Indeed use
Lemma~\ref{lem:octmultipairtransport} on $D_j$.
The part $(I+V)W_j$ does not contribute to
$P Q W_j$, $Q=C^{-1}T_2^2 C$, since
$T_2^2 Q T_2^{-2}=Q V D_2(-3)T_2^{-8}$ and the
diagonal negates $W_j$. On the other part the lemma
averages the multipliers $\zeta_8^k$ over $k,-k$
or $k,4-k$, giving
\[
      2\sqrt2 P Q W_2=K_2,\qquad
      2\sqrt2 P Q W_7=-\mathrm i K_7.
\]
Thus the off-induction entries are $\pm z_j/32$
and the induction entries are integral when
$2Y_8,2Y_{120}$ are integral, as they now are.

Use the primitive columns $v,w,s,t$, inner products
$q_k,r_k$ and $\ell_d=-\sqrt d\,\widehat y_d$
of Section~\ref{sec:octmultipairbalanced}, with
\[
   8\sqrt2 c_Z=v-\mathrm i w,\qquad
   8\sqrt2 p_Z=s+t/\sqrt{15}.
\]
Both local columns are half-integral by the binary span
calculation of Section~\ref{sec:octmultisevenshift}
on $E'$ and on the first six powers of each basis
element under repeated squaring, starting at exponent
one. Here use the radical coefficients with binary
indices two and seven.
At indices $1,3,5,7$ the squared norms of $v$ are
$1/2,5/2,5/2,1/2$, respectively. On $3,5$ those
of $w$ are $m/2\pm2Y_{120}$ in some order.
We have $\|s\|\le\|v\|$, $\|t\|\le\|w\|$.
By simultaneous transport as in
Proposition~\ref{prop:octmultipairtransport},
\[
   q_1=q_7\ge-1/6,\qquad q_3=q_5,\qquad
   r_1=r_3,\qquad r_5=r_7,\qquad
   2\ell_8=q_3-q_1,\qquad 2\ell_{120}=r_5-r_3 .
\]
The lower bound uses the odd Weyl compression at eight.

\begin{lemma}\label{lem:octmultisevenpeak}
Suppose at $3,5$ that $s=v$ and $v,w$ are disjoint.
Then $t=\epsilon w/m_Z$ on the support of $w$ with $m_Z$
an odd signed integer. At least two positions there
have $m_Z\ne1$, counting a phase and its translate by
eight just once. In particular $\ell_{120}\le m/2-1/6$.
\end{lemma}
\begin{proof}
For the reciprocal assertion use Lemma~\ref{lem:localentry}
and integrality of $1/p_Z$. Thus
$|t|=2^{v_2(w)}/a$ for a positive odd integer $a$.
For $c=\mathrm i/\sqrt{15}$ consider
\[
             J=c^{-1}P_{\mathcal B}S_* K_7-D_7.
\]
As in \eqref{eq:octmultipairtransport} this equals
$2P(E_3+E_5)J$ since the transport preserves $\epsilon$.
On these phases $C J=(1/m_Z-1) C D_7$
on the support of $w$, with zero elsewhere.
The vacuum entry of $J$ belongs to $1/2+\Z_2$ since
$S_*$ is integral at two, so a discrepancy is needed.

For a unique discrepancy $T$ the same translate
calculation as in Proposition~\ref{prop:octmultipairtransport}
gives
\[
         J_Y=J_0[1]\overline{\psi_T(Y)},
           \qquad \psi_T(Y)=C_{Y,T}/c_T,
\]
where $[1]$ takes the rational part in $\Q(\sqrt2)$.
Indeed the two diagonal parameters $-1,9$ preserve
the single discrepancy up to sign, and the ratio
on the translate is its conjugate. The normalization
at the vacuum cancels the common factor regardless
of $|w_T|$. Take $Y$ from \eqref{eq:octmultisevenpeak}.
The ratio is integral at two and reduces to $c_Y/c_0$
in the residue field since $T$ is in the vacuum block.
Thus its rational part is even and $J_Y$ integral,
whereas $D_7(Y)$ is half an odd integer. This is
impossible. Finally
\[
      m-2\ell_{120}
          =\sum_{k=3,5}\sum_Z w_Z^2(1-1/m_Z),
\]
and each discrepancy costs at least $1/6$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:octmultisevenpeak}]
Take $r=-1/16$ among the remaining lifts in this section.
The lists of \eqref{eq:mbrays} for $p_0+y_0$, omitting
the second coordinate at the designated conductor,
give on the two profiles
\[
               \ell_8>1.305,\qquad
               \ell_{120}>m/2-.11 .
\]
Indeed for conductor $d$ this bounds
$\ell_d+8\sqrt d(p_0+y_0)$ from below, with the last
term less than $10^{-8}$.

On either phase $3,5$ we have $5/2-q_k<.057$.
At a position with $v\ne0$ and $st\ne0$ the
norm-one unit calculation in
Section~\ref{sec:octmultipairbalanced} gives
$|t|\ge3|s|$. The odd diagonal gives two positions
of like absolute values, so $|s|\le\sqrt5/6$.
These would already cost at least $1/2-\sqrt5/6$
in $5/2-q_k$. A zero $s$ costs at least $1/4$.
If $t=0$, comparison of valuations gives
$v_2(s)\le v_2(v)$ since equal valuations for $v,w$
would give a nonintegral valuation of $v-\mathrm i w$.
Thus $|s|\le|v|$ by the reciprocal rule, and a
discrepancy costs at least $1/6$.
All costs are nonnegative, so $s=v$ wherever $v\ne0$.
There $|v|$ equals $1/2$ or $1$ by the same rule.
Hence $p_Z$ is a unit at every odd prime and the odd
groups fix the position as in Lemma~\ref{lem:octmultiedgepure}.
In particular $w=0$. The $s$ norm is exhausted.
Lemma~\ref{lem:octmultisevenpeak} contradicts the second bound.
This excludes $192,72$ further lifts at $m=1,3$ respectively.
\end{proof}

\begin{corollary}\label{cor:octmultisevenpeak}
There are at most $22536$ signed lifts on $197$
projections for $83$ orders and $78$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenpeak} to the
first list of Corollary~\ref{cor:octmultiquarterloss}.
This gives $7426+6796+8314=22536$ lifts.
Count their images on the union.
\end{proof}
\section{Balancing the primitive supports}
\label{sec:octmultiquarterframe}

For $m=1$ in Section~\ref{sec:octmultifourmesh}, attach
a number $F$ to each position of the primitive support
according to the nonzero entries of $a=(v,y,z,t)$.
Use $F=1$ for singletons, $5$ for all four entries,
$3$ for pairs $13,24$ and $15$ for pairs $14,23$.
Write $m_{i,F,k}$ for the squared mass of the $i$-th
column on positions of number $F$ at phase $k$.

\begin{lemma}\label{lem:octmultiquarterframe}
On the list of Proposition~\ref{prop:octmultiquarterloss}
with $m=1$, for each $i,F$ we have
\[
 m_{i,F,1}+m_{i,F,7}=m_{i,F,3}+m_{i,F,5}
                               \quad(i=1,2),
 \qquad
 m_{i,F,1}+m_{i,F,3}=m_{i,F,5}+m_{i,F,7}
                               \quad(i=3,4).
\]
For any particular pair, and for the mass with all four
entries, the values agree at $1,5$ and at $3,7$.
For each $i,F$ the sum at $3,5$ is a multiple of $1/2$.
\end{lemma}

\begin{proof}
Use binary indices $l=2,6,3,7$ in the stated column order.
The columns
\[
          2D_l=2(I-V)W_l,\qquad G_l=[\sigma]D_l
\]
are integral, with $\sigma=\sqrt2\cos(\pi k/4)$ for the
first two columns and $\sqrt2\sin(\pi k/4)$ for the others.
Use brackets as in Section~\ref{sec:octmultipairbalanced}.
Indeed the computation in Section~\ref{sec:octmultisevenpeak}
gives off-induction entries $\pm u_l/32,\pm z_l/32$
respectively, with $G_l$ zero on induction and
$2D_l$ integral there. Use
\rankfile{checks/octmultiquarterframe.cc}{\nolinkurl{checks/octmultiquarterframe.cc}} to check
divisibility by $32$ on the row system of
Section~\ref{sec:octmultitwins}, using the initial
lower bound on $w$, the order basis and $E'$ tests
before imposing separate conditions on the
denominator of $Ve_0$.

Let $\chi_F$ be the product of the odd signs at primes
in $F$. At a primitive position of number $F$ the ratio
$\lambda_g=C_{T,A_g}/c_T$ satisfies
$\lambda_g^2=\chi_F(g)$. In fact the real and imaginary
parts for a pair have equal absolute value. For four
entries the local sum is real or purely imaginary,
interchanged precisely by the sign at five.
Use $L_g=C^{-1}\operatorname{diag}(\lambda_g)C$ on
the vacuum block at two, integral at two as in
Section~\ref{sec:octmultiphasesplit}.
For $S=\{F:\chi_F(g)=-1\}$ the vacuum entries of
$(L_g^2-I)2D_l$ and $(L_g^2-I)G_l$ are
\[
       -\sum_{F\in S,k} m_{i,F,k},\qquad
       -\tfrac12\sum_{F\in S,k}\sigma(k)m_{i,F,k},
                    \qquad k=1,3,5,7 .
\]
Indeed $C D_l$ is twice the primitive part of $C W_l$.
Cross terms vanish on each selected set by the
odd diagonals. The contributions at $k,k+8$ agree.

Both entries are dyadic rationals and integral at two.
The second is at most $1/2$ in absolute value, hence zero.
The three possible nonempty sets $S$ are the pairs from
$\{3,5,15\}$. Separating the three equations and using
the total mass gives the first assertion. Each pair has
the same mass on its two columns, one real and one
imaginary, and a fourfold entry has the same mass on
all four. Hence both equations apply, giving the second
assertion. Thus the first vacuum entry gives a
half-integer sum at $3,5$ for every two of $3,5,15$.
For each column at least one of its two possible
pairings uses only halves, by the list in
Section~\ref{sec:octmultifourmesh}. Each such pair
occurs at least twice and already contributes $1/2$.
This proves the last assertion for every $F$.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterframe}
For $m=1$ the tuples in $\mathcal A$ alone cannot
suffice. On the list of Proposition~\ref{prop:octmultiquarterloss}
this excludes $2220$ lifts. The complementary set
has $4576$ lifts on $38$ projections for $12$ orders
and $13$ lattices $E$.
\end{proposition}

\begin{proof}
Write $\gamma=(1,1/\sqrt5,1/\sqrt3,1/\sqrt{15})$.
Use the targets of Section~\ref{sec:octmultiquarterloss}
on $3,5$, and at $1,7$ use
$(-v/3,y,\epsilon z,-\epsilon t)$ with
$\epsilon=1,-1$, respectively.
Write $d_{i,k}$ for the same losses on $3,5$,
and on $1,7$ use
\[
 d_{1,k}=\langle v,s\rangle+1/6,\qquad
 d_{i,k}=1/2-\langle a'_i,b_i\rangle\quad(i>1).
\]
The pairs of losses $(d_1,d_2)$ agree on $3,5$
and on $1,7$, and $(d_3,d_4)$ agree on $1,3$
and on $5,7$ by transport. Consequently
\begin{equation}\label{eq:qframe}
   \sum_{k=3,7}\sum_i\gamma_i d_{i,k}
       =2\Delta<.078 .
\end{equation}
This remains true with $k=5,1$. Each summand bounds
the corresponding squared cost with weights $A$ in
\eqref{eq:quarterloss}. For the target $-v/3$ use
$(x+1/3)^2\le4(x+1/3)/3$ on $[-1/3,1]$.

\subsection{When all four entries occur}

Suppose only $\mathcal A$ is used. Consider a fourfold
position on one of $3,5$. The targets for $4P$
in Section~\ref{sec:octmultiquarterloss} are the conjugates
of $1+\gamma_2+\gamma_3-\gamma_4$ up to overall sign.
Take this sign positive. Three conjugates exceed $1.12$
and the error at each is at most
\[
 \sqrt{4\cdot.078\,(4/3+2\gamma_2+2\gamma_3+2\gamma_4)}
          <1.11 .
\]
The norm sign forces the fourth conjugate positive as well.
Write $x_i=b_i/a'_i$ at such a position. Thus
\[
                x_1>\gamma_2 x_2+\gamma_3 x_3+\gamma_4 x_4.
\]
Such positions account for squared mass $h=1/4$ or $1/2$
in every column. In the former case each remaining
local entry is a singleton of absolute value $1/2$.
It cannot have any other global column present since
a translate would repeat this local entry. The signed
odd reciprocal test then applies. In the first column
the reciprocal is one, since $(3/4)(1/4)(2/3)^2>.078$.
Thus on the fourfold positions $\sum a_1^2 x_1\le h$
by the global norm in either case. Summing the last
inequality with weights $a_1^2$ gives
\[
           \sum_i\gamma_i d_{i,k}>
                 h(\gamma_2+\gamma_3+\gamma_4-1)>.0706.
\]
On the corresponding phase $7$ or $1$ the cost is
therefore less than $.0074$. But it has equal fourfold
mass by Lemma~\ref{lem:octmultiquarterframe}. The targets
there are, up to sign, the conjugates of
$1/3+\gamma_2+\gamma_3-\gamma_4$, of negative norm
and all of absolute value greater than $.46$.
The same error bound with $.0074$ gives less than $.34$,
impossible. This excludes all fourfold positions.

\subsection{The pure and paired halves}

At $3,5$ every local entry now has absolute value
$1/2$ if nonzero. A local pair fills both its columns
and the two global columns there are nonzero by
the nonintegral valuation, with no others present.
We use the following observation for a locally pure
column $i$, meaning that both its entries are singletons.
If a second global column $j$ is present at one of
these positions, the two positions are interchanged
by an odd diagonal. If also $|b_j|\ge|b_i|$ there,
Cauchy--Schwarz gives
\[
  \gamma_i d_{i,k}+\gamma_j d_{j,k}
       \ge \tfrac12(\gamma_i+\gamma_j-
                \sqrt{\gamma_i^2+\gamma_j^2})>.078 .
\]
Indeed if $x$ is the norm of $b_i$ on the two positions,
the norm of $b_j$ on its own local support is at most
$\sqrt{1/2-x^2}$. No third column can be present,
since the odd signs would give four positions.
If no additional column occurs, each ratio to the
target is a signed odd reciprocal, so a positive loss
is at least $1/6$.

The first column therefore attains its target when pure,
by the ratios in Section~\ref{sec:octmultiquarterloss}.
When paired, its inner product exceeds $.422$,
so it can only be paired with $z$, and both columns
attain their targets by the argument at the end of
Section~\ref{sec:octmultifourmesh}. In particular $s$
has exhausted its norm. When $z$ is pure the observation
applies again with either remaining companion, by the
same ratios. Hence $Z$ attains its target in that case
as well.

Since $\ell_{24}\ne1/2$ by \eqref{eq:octmultifourmesh},
on at least one phase $k=3,5$ the column $z$ must be
paired with $y$ and have positive loss. On this pair
$|Z/Y|=1$ or $|Z/Y|\le4/5$, by the norm-one unit
calculation at fifteen for $5Z/Y$. Indeed after four
the next absolute rational part of a nontrivial unit
is at least $31$. For equal magnitudes $Y/y$ is a
signed odd reciprocal, since
$1/p_T=\pm4\sqrt{10}(3\pm\sqrt{15})/Y$ is integral
and $v_2(Y)=-1$. Thus the positive loss $d_{3,k}$
is at least $1/10$ in all cases.

At the other phase of $3,5$ the column $z$ must then
attain its target, since $2\gamma_3/10>.078$.
There $y$ also attains its target. In fact the remaining
budget for its weighted loss is below $.021$. If paired
with $z$ use $|Y|\ge|Z|$. If paired with $t$, use
$|H|=|Y|$ or $|H|\ge5|Y|/3$ and the reciprocal test
in the equality case as in Section~\ref{sec:octmultiquarterloss}.
If pure, use the observation since only $H$ is available.
Thus $d_2=0$ at both $3,5$.

Finally at the phase $7$ or $1$ corresponding to $k$
we have the same pair $y,z$ by
Lemma~\ref{lem:octmultiquarterframe}, with zero loss
on $z$ by transport from the other phase of $3,5$.
Again $|Y|\ge|Z|$ forces equality, with the required
sign by \eqref{eq:qframe}. Thus $d_2=0$ on $1,7$
as well. This gives $\ell_{40}=1/2$, contradicting
\eqref{eq:octmultifourmesh}. Removing the indicated
row of the table gives the stated count.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterframe}
There are at most $20316$ signed lifts on $164$
projections for $67$ orders and $69$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultiquarterframe} to the
second list of Corollary~\ref{cor:octmultisevenpeak}.
This gives $7426+4576+8314=20316$ lifts.
Count their images on the union.
\end{proof}
\section{Quarter entries with a half mass at sixty}
\label{sec:octmultiquarterthird}

\begin{proposition}\label{prop:octmultiquarterthird}
In Proposition~\ref{prop:octmultiquarterframe} the
$120$ lifts with $b_{60}=1/2$ are impossible.
The complementary set has $4456$ lifts on $36$ projections for
$12$ orders and $13$ lattices $E$.
\end{proposition}
\begin{proof}
Here $m=1$. For the one profile in question
\rankfile{checks/octmultiquarterthird.py}{\nolinkurl{checks/octmultiquarterthird.py}} verifies
$2\Delta<.017$ by the calculation of
Section~\ref{sec:octmultifourmesh}.
Use the notation and balance of
Section~\ref{sec:octmultiquarterframe}. No fourfold
position occurs. Otherwise it occurs on both members
of one of the pairs $3,7$ and $5,1$. For each member
at least one conjugate has to change sign relative
to its target there. By the error bound this gives
\[
        2\Delta\ge\frac{.28^2+.46^2}
                  {4(4/3+2\gamma_2+2\gamma_3+2\gamma_4)}
                    >.017 .
\]

\subsection{The first column}

Take $k=3,5$ in turn. On a local pair involving
$v$ there cannot be an additional global column.
To see this, write $g_F=1/\sqrt F$ for $F=3,5,15$
and denote the corresponding global entries by
$u_F=Z,Y,H$ in that order. Suppose some such pair
admits an additional global column. Then at least
four positions have absolute local entries $1/4$.
These account for squared mass at least $1/4$,
possibly leaving other positions in the same column.

First, on the rest of the support of $v$, except
for other pairs admitting an additional global column,
we have $|s|\le |v|$. A remaining singleton occurs
at most once, giving the reciprocal rule.
For pairs with only the two indicated global columns
we have either the same bound by the reciprocal rule
at $|Z|=|s|$, or $|Z|$ or $|H|$ at least $5|s|/3$,
as in Section~\ref{sec:octmultiquarterloss}.
For $H$ use the stronger factor three.
On mass $h\ge1/8$ where $|s|>|v|$, with that ratio
constant in absolute value, the factor three
is impossible by the norm. The factor $5/3$
requires $h=1/8$ by multiplicity and gives
\[
 d_{3,k}\ge 1/2-5/24-
           \sqrt{(1/2-25/72)(3/8)}>.05
\]
by Cauchy--Schwarz on the complement, also impossible.
Here the upper bound for the inner product decreases
as the norm on the selected positions increases past
$\sqrt h$.

Choose a pair with an extra global column maximizing
$x=4|s|$. It has companion indexed by $D=3$ or $15$.
By the preceding bounds, $d_{1,k}\ge(1-x)/4$ if
$x<1$. Hence $x>.932$. Put $u'_F=4|u_F|$. By the
squared loss bound on at least four positions,
\[
   \sum_F g_F(u'_F-\delta_{F,D})^2
       < 8\big(.017-\max(0,1-x)/4\big).
\]
Thus the absolute sum $\sum g_F u'_F$ is less than
\[
  g_D+\sqrt{8\big(.017-\max(0,1-x)/4\big)\sum_F g_F}
                   <x-.004.
\]
For the last inequality the margin is smallest at
$x=1$. By the norm $x\le\sqrt2$, so the conjugates
of $4P$ up to sign lie between $.004$ and $3$.

Use the three relative units of
Section~\ref{sec:octmultifourpure}. They and their
inverses are less than $750$, so the exponent bounds
$7,9,4$ there suffice. For each product
$x_0+\sum x_F\sqrt F$ in that box having a nonzero
coefficient outside $1,\sqrt D$, the \rankfile{checks/octmultiquarterthird.py}{verifier} checks
\[
 \sum_F g_F\big(\max(0,.932 F|x_F|-
          \delta_{F,D}|x_0|)\big)^2\ge.136x_0^2
\]
using $.577,.447,.258$ as lower bounds for the weights.
Since $u'_F=x F|x_F/x_0|$, this contradicts the
squared loss bound. This proves the assertion.

Where $v$ is paired with $t$ one thus has $|H|\ge3|s|$.
Since the squared mass of such pairs is at least $1/8$
when positive, this costs at least
$(1/8)(3-1)^2/(12+2\sqrt{15})>.017$.
Where $v$ is paired with $z$, either
$|Z|\ge5|s|/3$ or both entries attain their targets.
For the latter alternative use the signed odd reciprocal
and the cost on at least two positions.
Any remaining singleton of $v$ or $z$ after such a
pair has no additional global column by multiplicity,
and also attains its target by the reciprocal test.
Thus on the subset of mass $h$ with $|Z|\ge5|s|/3$
the norm of $Z$ is at most $\sqrt h$ and that of $s$
is at most $3\sqrt h/5$. If nonempty this gives
$d_{1,k}\ge2h/5\ge1/20$, impossible. Finally if
$v$ is pure, it attains its target by the pure-column
argument of Section~\ref{sec:octmultiquarterframe}.
Hence $s=v$ on the whole phase.

\subsection{The two lists}

If quarter pairs are allowed only at $13,24$,
the column $z$, when not paired with $v$, is pure
or paired with $y$ in halves. In either case the
same argument as in Section~\ref{sec:octmultiquarterframe}
shows that $d_{3,k}$ is zero or at least $1/10$.
Thus $\ell_{24}=1/2$ is forced, a contradiction.

If quarter pairs are allowed only at $14,23$,
the column $t$ is pure or paired with $y$ in halves.
The latter pair attains both targets by the same
argument there with residual budget $.017$.
Suppose $t$ is pure and an additional global column
occurs on it. Then it occurs on both positions.
Put $b=2|H|$, so $1\ge b>1-2\sqrt{15}\cdot.017>.868$.
As $s$ is exhausted, the additional column is $Y$ or $Z$.

With $Y$ the ratio $|H/Y|$ is at most two. Indeed
the larger possibility three at this quadratic field
gives nonintegral valuation of $P$.
With $Z$ the ratio $|H/Z|$ is at most $5/2$ except
for three and five, by the norm-one units at five
with absolute rational parts $3/2,7/2,9$ and higher.
At three and five respectively the reciprocal $1/p_T$
is, up to sign,
\[
       2\sqrt6(5\pm3\sqrt5)/Z,\qquad
       2\sqrt6(1\pm\sqrt5)/Z .
\]
In both cases $v_2(Z)=-2$ and the numerator has no
odd rational prime divisor. Thus $|Z|=1/(4n)$ for
positive odd $n$. This gives $|H|\le5/12$ since
$|H|\le1/2$, impossible.

Consequently the additional column, of index $i=2,3$
respectively, uses at least $b^2/(2r^2)$ of its
squared norm here with $r=2,5/2$ respectively.
Cauchy--Schwarz on its own support gives
\[
  \gamma_i d_{i,k}\ge\tfrac12\gamma_i
                     (1-\sqrt{1-b^2/r^2})>.017
\]
in either case. This leaves only the signed odd
reciprocals on $t$, so $d_{4,k}=0$. Now
$\ell_{120}=1/2$ is impossible as well.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterthird}
There are at most $20196$ signed lifts on $162$
projections for $67$ orders and $69$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultiquarterthird} to the
second list of Corollary~\ref{cor:octmultiquarterframe}.
This gives $7426+4456+8314=20196$ lifts.
Count their images on the union.
\end{proof}
\section{A fixed vector from the first and fourth columns}
\label{sec:octmultiquarterdiagonal}

Keep $m=1$ and the notation of
Section~\ref{sec:octmultiquarterframe}.
We use conductor order $8,40,24,120$ for $v,y,z,t$,
and binary indices on $D_l,G_l$.

\begin{proposition}\label{prop:octmultiquarterdiagonal}
In the row allowing $\mathcal H(\{14,23\})$ in
Section~\ref{sec:octmultifourmesh}, suppose that no
fourfold position occurs.
Then there is no pair $v,t$ at any phase.
A pair of quarters
$y,z$ must occur. At $3,5$ we have $s=v$.
All odd local groups fix $D_2-G_2$.
\end{proposition}

\begin{proof}
We use the budget $.078$ in \eqref{eq:qframe}.

\subsection{Excluding the pair of first and fourth entries}

Write $a=1/\sqrt5$, $b=1/\sqrt3$, $c=1/\sqrt{15}$.
On any pair $v,t$ we have
\begin{equation}\label{eq:quarterdiagonal}
             s^2\le .48Y^2+1.2Z^2+.225H^2 .
\end{equation}
Indeed if this failed, we would have
\[
      a|Y|+b|Z|+c|H|\le
       |s|\sqrt{a^2/.48+b^2/1.2+c^2/.225}<.996|s|.
\]
Hence the three relative units are bounded as in
Section~\ref{sec:octmultiquarterthird}. In the same
box of exponents the verifier
\rankfile{checks/octmultiquarterthird.py}{\nolinkurl{checks/octmultiquarterthird.py}} checks
\eqref{eq:quarterdiagonal} for
$(s,Y,Z,H)=(x_0,5x_5,3x_3,15x_{15})$
when either of the last two entries is nonzero.
If both vanish then $P\in\Q(\sqrt5)$ has integral
valuation, whereas the pair gives nonintegral valuation.

Fix $k=3,5$, suppressing $k$ on the losses.
Write $h$ for the squared mass of $v$ paired with $t$.
If positive it is $1/4$ or $1/2$, since only a singleton
of $v$ can remain. Indeed another kind of pair would use
halves and exhaust the column. On these pairs,
the squared norms of $Y,Z$ are at most $2d_2,2d_3$
by the norm bounds, since $y,z$ vanish there.

First suppose $h=1/2$. Then
$\langle v,s\rangle=1/2-d_1$.
By Cauchy--Schwarz and \eqref{eq:quarterdiagonal},
\[
  2(1/2-d_1)^2
      \le 2\cdot2.08(.078-d_1)+.225/2
      <1/2-2d_1 ,
\]
a contradiction.

If $h=1/4$ at one of $3,5$ it has this value at
both by Lemma~\ref{lem:octmultiquarterframe}.
Take the one with
\[
         d_1+a d_2+2b d_3+2c d_4<.078 ,
\]
using the average as in \eqref{eq:qframe}.
The remaining positions of $v,t$ are a singleton
each, admitting no further global column by multiplicity.
The first must have $s=v$, since any other signed odd
reciprocal costs at least $(3/4)(1/4)(2/3)^2>.078$.

Let $u$ be the ratio to target on the singleton of $t$.
If $u=1$ the squared norm of $H$ on the paired positions
is at most $1/4$. Otherwise $u\le1/3$, so
\[
    d_4\ge (2-u-\sqrt{2-u^2})/4>.072 ,
\]
by Cauchy--Schwarz. In either case the squared norm
there is at most $1/4+3.5d_4$. Consequently
\[
 \begin{split}
  1/4-2d_1&\le4(1/4-d_1)^2\\
          &\le .96d_2+2.4d_3+.225(1/4+3.5d_4)\\
          &\le2.15(.078-d_1)+.225/4 <1/4-2d_1 .
 \end{split}
\]
This excludes all pairs $v,t$ at $3,5$, hence also
at $1,7$ by the balance lemma.

\subsection{The odd action}

Some quarter pair must occur by
Proposition~\ref{prop:octmultiquarterframe}.
This leaves only $y,z$. On $3,5$ the column $v$
is pure or paired in halves with $z$, so $s=v$
by the proof of that proposition.
Thus the odd Weyl product fixes the local first
column on those phases by equality of norms.
Since $C(D_2-G_2)$ is supported there, including the
translates by eight, the product fixes $D_2-G_2$.
This vector has odd twist one, so it is fixed by all
odd upper unipotents and, by conjugation, by all odd
lower unipotents. This proves the assertion.
\end{proof}
\section{The two pure entries at eight}
\label{sec:octmultiquarterpure}

\begin{proposition}\label{prop:octmultiquarterpure}
Under the hypotheses of
Proposition~\ref{prop:octmultiquarterdiagonal} the
column $v$ is pure at all four phases and
\[
           s=v\quad(3,5),\qquad s=-v/3\quad(1,7),
           \qquad \ell_8=1/3.
\]
All local groups at primes greater than three fix both
$D_2$ and $G_2$. At three the Weyl compression to
twist one acts by $-1/3$ on $D_2+G_2$.
At one or both of $1,7$, on the two positions of $v$
all global companions vanish. If present on the other
phase the only companion is $Z$.
\end{proposition}

\begin{proof}
Continue with the notation of
Section~\ref{sec:octmultiquarterdiagonal}.
Put $a=1/\sqrt5$, $b=1/\sqrt3$, $c=1/\sqrt{15}$.
The only possible companion of $v$ locally is a
half pair with $z$. If present at $3$ or $5$, this
pair is present at $7$ or $1$, respectively.
On that latter phase,
\[
     -.1667<\langle v,s\rangle<-.088,\qquad
                       \epsilon\langle z,Z\rangle>.364.
\]
Thus $|s|\le1/6$, $|Z|>.364$ on the pair.
The unit calculation at three forces $|Z|=3|s|$,
since all other possibilities are at most $2|s|$.
Now $1/p_T=4\sqrt2(-1\pm\sqrt3)/s$
up to sign, and $v_2(s)=-1$. Hence $|s|=1/(2n)$
with $n$ odd and necessarily $n=3$.
Thus $z$ attains its target here and also on the
original phase by Proposition~\ref{prop:octmultiquarterdiagonal}
and the half-pair calculation. Transport gives
$\ell_{24}=1/2$, impossible. This proves purity.

\subsection{A lower bound when the last column misses its target}

For at least one of $3,5$ we have $d_4>0$, by
\eqref{eq:octmultifourmesh}. At that phase,
\begin{equation}\label{eq:qpureneed}
             a d_2+b d_3+c d_4>.024 .
\end{equation}
Indeed $t$ is pure or paired with $y$ in halves.
For a pair with $|H|\ge5|Y|/3$ we have
$d_2\ge1/5$. In the equality alternative $|H|=|Y|$
a discrepancy costs at least $c/3$ by the reciprocal
test. For pure $t$ with no companion globally, the
least cost is $c/6$.

Otherwise write $u=2|H|$ on its two positions,
with the extra column $Y$ or $Z$ since $s=v$.
For the first use $r=2$, for the second $r=5/2$,
as bounds on the ratio of $|H|$ to the companion,
subject to the exceptions in the proof of
Proposition~\ref{prop:octmultiquarterthird}.
Writing $g=a$ or $b$, the cost is at least
\[
       \tfrac12\left(c(1-u)+g(1-\sqrt{1-u^2/r^2})\right)
            \ge \tfrac g2(1-\sqrt{1-1/r^2})>.024 .
\]
Here the function decreases up to one. In the two
exceptions with $g=b$ the same first bound with
$r=3,5$ applies up to $u=1/2,5/6$, respectively,
by the displayed reciprocals there. It is again
greater than $.024$ at those endpoints.

\subsection{The other two phases}

Write $x=-\langle v,s\rangle$ at $1,7$.
By transport and \eqref{eq:qframe},
\[
       0\le 1/6-x<.054,\qquad
            \ell_8=(1/2+x)/2\in\Z_2 .
\]
For integrality use the vacuum entry of $S_* G_2$
as in Section~\ref{sec:octmultipairdefects},
with $S_*$ the odd Weyl product.

Suppose there is an additional global column on
the support of $v$ at one of $1,7$. By the odd
diagonals there is only one and $|s|=x$ on both
positions. We have $v_2(s)=-1$ by the integrality
just proved and $v_2(P)=-1$ by the local valuation.
Consequently the ratio of the absolute additional
entry to $x$ is at least
\[
            2,\quad 12/7,\quad 3
           \qquad\text{for }Y,Z,H,\text{ respectively}.
\]
Indeed the ratio must be even at two. Otherwise
the smaller valuation persists, or at equal valuations
the two leading terms cancel in the residue field.
These bounds follow from the norm-one units in
Section~\ref{sec:octmultiquarterloss}.
At three the absolute rational parts below $97$
are $2,7,26$ for nontrivial units. The smaller ratios
$1,3/2,5/3$ are not even. At five the possibilities
below two are one and $5/3$.

For $H$, Cauchy--Schwarz bounds the cost below by
\[
     1/6-x+c(1/2-\sqrt{1/4-9x^2})
        \ge 1/6+c/2-\tfrac12\sqrt{1/9+c^2}>.078 .
\]
For $Y$ the bound
\[
         1/6-x+a(1/2-\sqrt{1/4-4x^2})>.056
\]
follows at $x=1/6$ by monotonicity.
This is incompatible with \eqref{eq:qpureneed},
since the losses at columns one and two on $1,7$
are counted separately from all terms there.
If $Z$ is present on both phases the two losses
at the third column both count. We get
\[
       1/6-x+2b(1/2-\sqrt{1/4-(12x/7)^2})
       \ge1/6+b-\tfrac12\sqrt{(7/12)^2+4b^2}>.078.
\]

Take a phase with no companion. Each ratio $s/v$
is a signed odd reciprocal. The value $-1$ costs
$1/12$ already by the squared error. Thus each
ratio is at least $-1/3$, and a change from $-1/3$
costs at least $1/30$ in $1/6-x$. There can be only
one such change, necessarily to $-1/n$ for odd
$n\ge5$. By the integrality of $\ell_8$,
$(1/3-1/n)/8$ must be integral at two, so $n\ge11$.
This costs at least $2/33>.054$, impossible.
Hence $x=1/6$, and the compressed squared bound
gives $s=-v/3$ throughout both phases.

Finally the odd Weyl compression on the trivial
odd type attains $-1/3$ on $D_2+G_2$.
In the product of the odd spectra of
\eqref{eq:mbrays} this requires $-1/3$ at three
and one at every greater prime. Thus every such
local group fixes $D_2+G_2$, by the upper and lower
unipotents as before. Use also
Proposition~\ref{prop:octmultiquarterdiagonal}.
\end{proof}
\section{Two low phases and a forced contact at three}
\label{sec:octmultisevenlow}

\begin{proposition}\label{prop:octmultisevenlow}
Of the $7426$ lifts of Proposition~\ref{prop:octmultisevenpeak},
the argument below excludes $480$. The complementary set has
$6946$ lifts on $57$ projections, $37$ orders and $33$
lattices $E$.
\end{proposition}

Use the notation of Section~\ref{sec:octmultisevenpeak}
with $m=1$ and scalar $v=3/4$. The $480$ lifts in question
have profile
\[
           (0,0,0,24,0,0,8,0,-6,24,0,-16,8,0,0,0,0)
\]
on scale $32$, with $Y_{120}=0$. Call $1,7$ the low
phases and $3,5$ the high phases, and write $v$ for
the primitive column from here on.

\begin{lemma}\label{lem:octmultisevenlow}
The columns $v,w$ have disjoint supports. On the support
of $v$ one has $t=0$, with $s=v$ on the high phases
and $s=-v/3$ on the low phases.
\end{lemma}
\begin{proof}
Put $\gamma=1/\sqrt{15}$. By the lists of \eqref{eq:mbrays}
for $p_0+y_0$,
\[
 \frac{\ell_8+\gamma\ell_{120}}{\sqrt8}>
   2-\frac5{4\sqrt{12}}-\frac1{\sqrt{60}}-\frac1{6\sqrt8}
   -\frac1{\sqrt{40}}-\frac1{\sqrt{24}}-\frac3{4\sqrt{120}}
   -\frac{19}{16\sqrt5}-10^{-8}.
\]
Thus $\ell_8+\gamma\ell_{120}>1.384123$. As
$\ell_{120}\le1/2$, we have
$q_3=q_5\ge2\ell_8-1/6>2.3433$.
The high phases have $s=v$ and disjoint local supports
by the last argument of Section~\ref{sec:octmultisevenpeak}.
Indeed a zero $s$ on $v$ costs at least $1/4$ in
$5/2-q_3$, a pure discrepancy at least $1/6$ and
a nonzero $st$ at least $1/3$ on two positions, since
$|t|\le1/2$ and $|s|\le|t|/3$ there.
By Lemma~\ref{lem:octmultisevenpeak},
\[
      .1967<\ell_{120}\le1/3,\qquad
      -1/6\le q_1=q_7<-.0961 .
\]
Here we used $\ell_8\le4/3$.

Separate the low phases by the argument of
Proposition~\ref{prop:octmultipairdefects}. Indeed
$(I-L)D_2=(I-L)K_2$ is integral at two and its
vacuum entry is the sum of $v^2w^2/(v^2+w^2)$ on the
mixed positions. Each low phase has just two entries of
absolute value $1/2$ in either local column. Thus the
sum is a multiple of $1/8$ in $[0,1/2]$ and vanishes.

Count discrepancies on the support of $w$ on the high
phases, putting $\delta=1-1/m_Z$ as in
\eqref{eq:octmultipairdefsum}. Here
\[
    \sum\delta=8(1/2-\ell_{120})<2.427,\qquad
    \sum\delta\equiv\sum\epsilon\delta\equiv4\pmod8
           \quad\text{in }\Z_2 .
\]
Indeed put $F=P_{\mathcal B}S_*$, $c=\mathrm i/\sqrt{15}$.
The odd groups fix $D_2-K_2$ by the high phases,
so $F D_2-D_2$ is integral. Then $F D_7-D_7$ is
integral as $D_2+D_7$ is integral by the denominator
eight. Also $F K_7$ is integral. Their vacuum entries
are given by
\[
      (F D_7)_0=-c\sum\epsilon\delta/8,\qquad
      (F K_7)_0=c(1/2-\sum\delta/8),
\]
by simultaneous transport. If all $\delta$ belong
to $4\Z_2$, use the formula for $2J$ in
Proposition~\ref{prop:octmultipairdefects} with
$J=c^{-1}F K_7-D_7$. At $Y$ from \eqref{eq:octmultisevenpeak}
each rational coefficient of the sum of local ratios there
is even. Thus $2J_Y$ is even, impossible since $2D_7(Y)$
is odd. Hence some $\delta$ has valuation one.
The two congruences force two such discrepancies on one
high phase. None has $m_Z=-1$ since each of the others
costs at least $2/3$.

Transport of the $t$ column as in
Lemma~\ref{lem:octmultipairtransport} therefore gives
$\|t\|^2\le1/18$ on the block on the paired low phase.
Indeed both high $w$ entries have $|m_Z|\ge3$ and
the $t$ column vanishes elsewhere on that phase in the
block. On the paired low phase, if $t$ occurs at a $v$
position then the odd diagonal forces this on both.
There $|s|\le1/18$ by the norm and ratio bounds,
contrary to $q_1<-.0961$.

Thus on this phase $s/v$ gives two signed odd reciprocals.
A reciprocal of absolute value one must be positive,
since $p_Z$ is then a unit at every odd prime. Hence
both are negative, say $-1/a,-1/b$ with $3\le a\le b$.
We have
\[
      1/a+1/b>.3844,\qquad
      \ell_8=5/4+(1/a+1/b)/8\in\Z_2,
\]
the last assertion by $(F K_2)_0=-\ell_8$.
This gives $a=3$ and $b=3,11,19$. For $b=11,19$ use
$S_3$ instead of $S_*$ as in
Proposition~\ref{prop:octmultipairdefects}. The first
entry stays at $-1/3$ and the second becomes one.
The low inner product is now $1/6$ on both phases,
and the high one stays $5/2$. This gives vacuum entry
$-7/6$ on $P_{\mathcal B}S_3 K_2$, impossible.
Therefore $q_1=q_7=-1/6$, so the compressed odd
spectrum gives $s=-v/3$ on both low phases. A nonzero
$t$ there on $v$ would have $|t/s|\ge15/4$ as in
that proposition, costing at least $2(5/8)^2>1/2$.
\end{proof}

\subsection{Compression and contact}

Put $R=P_3 S_3 P_3$ where $P_3$ selects $T_3=1$.
The odd groups away from three fix $D_2,K_2$ by
Lemma~\ref{lem:octmultisevenlow}, using the odd
valuations of $p_Z$ on the support of $v$.
The column $D_2-K_2$ is fixed also at three, while
$R$ acts by $-1/3$ on $D_2+K_2$. Indeed on its
low phases the compressed inner product achieves the
lower endpoint $-1/3$ on the trivial diagonal type.
Consequently
\[
       R D_2=(D_2-2K_2)/3,\qquad R K_2=(K_2-2D_2)/3 .
\]
On every union of geometric blocks at three, $D_2,K_2$
have equal squared norms, by orthogonality of the
two eigenspaces there.

Suppose $\mathcal T_2$ misses all blocks meeting induction.
Project $D_2,K_2$ onto the union of those blocks, obtaining
$3W_2/2,-W_2+Z$ respectively with $Z$ off induction.
Thus $\|Z\|^2=10$ and
\[
     R W_2=(7W_2-4Z)/9,\qquad
     \|R W_2\|^2/8=23/27 .
\]
Write $J_i=\langle W_i,S_3 W_i\rangle/8$ for even
binary indices. We have $J_2=7/9$. The second moment
is $1/3+2J_2/3$, forcing the two endpoints $j'=1,-1/3$
alone on this mode in \eqref{eq:mbrays}.

The slack in the bound for $p_0+y_0$ is at most
$(4/3+\gamma/3-1.384123)/\sqrt8<.01248$.
At conductor forty the loss from the minimum is at
least $(1-J_6)/(2\sqrt{40})$ by the three choices of
$j'$. At five the first mass $1/6$ allows $j'=-1/3$
at no cost. On the rest the cost is at least
$(1-j')/(2\sqrt5)$ per unit mass. Therefore
\[
      J_6>.84,\qquad J_4\ge7/9-2\sqrt5\cdot.01248>2/3 .
\]

The code at three of Section~\ref{sec:octmultisevencontact}
is $162$ for every induction choice on the restricted
lattices, by the check below. Thus the normalized residual
cube is on the $\sqrt2$ line and the square valuation is
even. Indeed $162/2=3^4$ represents the cube of the
basis generator $(\sqrt2+\sqrt6)/2$, reducing to $\sqrt2$.
Hence $g(p)/p$ has residue $\chi_2(g)$ at three.
Let $H$ be the subgroup indexing induction labels in
the vacuum block there. By convolution as in
Section~\ref{sec:octmultithreeone},
\[
       J_i=\sum_{g\in H}\chi_i(g)(S_3)_{0,A_g}
                         \in\Z[1/3]\qquad (i=0,2,4,6),
\]
using also Lemma~\ref{lem:localcolumns}.
Lemma~\ref{lem:localentry} gives $v_3(J_2)=-v_3(D)=-2$
by summing the leading residues. Other $J_i$ agree
with $J_2$ if $\chi_i=\chi_2$ on $H$, and otherwise
have valuation at least $-1$. Thus $J_6=1$ and
$J_4=1$ or $7/9$. But $\sum_{i=0,2,4,6}J_i$ belongs
to $4\Z[1/3]$ by summing on the inertia pair,
excluding $J_4=1$ since $J_0=1$.
So $\chi_4=\chi_2$ on $H$. Multiplication by
$\chi_6$ on the induction labels extends by constant
signs on the geometric blocks, commuting with $S_3,T_3$.
It carries $W_2$ to $W_4$, so on $W_4$ likewise
only $j'=1,-1/3$ occur.

Use \rankfile{checks/octmultisevenlow.py}{\nolinkurl{checks/octmultisevenlow.py}}. In the
two angular bounds of Section~\ref{sec:octmultisevencontact}
retain only these choices of $j'$ at eight and five,
and $j'=1$ at forty. In place of the contact term add
\[
      a(\ell_8-4/3)+b(J_2-7/9)+c(J_4-7/9)
                        +e(\ell_{120}-1/3)
\]
before dividing by eight. This is nonpositive for $e\ge0$.
The coefficient lists give $x,y,a,b,c,e,h$ on scale
$10^7$ and then the seven tangent parameters on that
scale in the second bound. First $z_0>.1191714$,
then the bound on $E_*+h z_0$ contradicts the secant
on $[.1191714,1/7]$.

This proves contact. Finally repeat exactly the contact
test of Section~\ref{sec:octmultisevencontact} on these
$480$ systems for two restricted lattices. No multiset
passes, by \rankfile{checks/octmultisevenlow.cc}{\nolinkurl{checks/octmultisevenlow.cc}} with
C++17 and assertions, proving
Proposition~\ref{prop:octmultisevenlow}.

\begin{corollary}\label{cor:octmultisevenlow}
There are at most $19716$ signed lifts on $158$
projections for $67$ orders and $67$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenlow} to the
first list of Corollary~\ref{cor:octmultiquarterthird}.
This gives $6946+4456+8314=19716$ lifts.
Count their images on the union.
\end{proof}
\section{A high phase compressed at three}
\label{sec:octmultisevenhigh}

\begin{proposition}\label{prop:octmultisevenhigh}
The $140$ remaining lifts with $m=3$ in
Section~\ref{sec:octmultisevenpeak} are impossible.
Of the lifts of Proposition~\ref{prop:octmultisevenlow},
at most $6806$ can occur, on $52$ projections, $35$
orders and $32$ lattices $E$.
\end{proposition}

Use the notation of Section~\ref{sec:octmultisevenlow}.
The two profiles, with $68,72$ lifts, are
\[
    (0,0,0,24,0,0,24,0,-6,28+4e,0,-16,0,8+8e,0,0,0)
\]
on scale $32$, with $e=0,1$ respectively.
If $\mathcal T_2$ misses induction at three,
the angular bounds give
\[
 \begin{array}{c|cc}
        e & \ell_8 & \text{second bound}\\ \hline
        0 & >1.30 & \ell_{120}>1.45\\
        1 & >1.155 & J_2<.66
 \end{array}
\]
See \rankfile{checks/octmultisevenhigh.py}{\nolinkurl{checks/octmultisevenhigh.py}} and
\rankfile{checks/octmultisevenhigh.txt}{\nolinkurl{checks/octmultisevenhigh.txt}}. Repeat the
two angular estimates in Section~\ref{sec:octmultisevencontact}
under the contrary assumption $u\le b$ for each test.
The three initial fields give the number of lifts,
the index of $u$ in $(\ell_8,\ell_{120},-J_2)$ and $b$.
Add $g(u-b)$ before dividing by eight, with $g\ge0$.
Read $x,y,c,g,h$ for each estimate with the same
meaning as there, then the lower endpoint for $z_0$
after the first and the seven tangent parameters
after the second. Starting at $b$ use scale $10^7$.

For $e=0$ the loss $5/2-q_3=5/2-q_5$ is less
than $1/15$, since $q_1\ge-1/6$.
As in Section~\ref{sec:octmultisevenpeak}, $s=v$ and
the local columns are disjoint at both high phases.
Lemma~\ref{lem:octmultisevenpeak} gives
$\ell_{120}\le4/3$, a contradiction.

\begin{lemma}\label{lem:octmultisevenhigh}
Let $e=1$ and $\ell_8>1.155$. For $k=3,5$ let
$q_k^{(3)}$ denote $q_k$ with $S_3$ alone in place
of the odd Weyl product. Then $q_k^{(3)}\ge13/6$.
\end{lemma}

\begin{proof}
Here $|Y_{120}|=1/2$. Choose $k$ so
$\|w\|^2=1/2$ on this phase. The other one gives
the same inner product by transport. Since
\[
        5/2-q_k\le5/2+1/6-2\ell_8<11/30 ,
\]
consider just the positions of $v$ where $s=v$,
$t=0$ fails. All costs $v(v-s)$ are nonnegative
as in Section~\ref{sec:octmultisevenpeak}. An entry
$|v|\ge1$ cannot be exceptional, by the reciprocal
bound for $t=0$ and $|s|\le1/6$ for $t\ne0$.
A zero $s$ would give two positions by the odd
diagonal, costing at least $1/2$. Thus exceptions
have $|v|=1/2$ and $s\ne0$. Every other position
of $v$ is fixed by the odd groups.

If $t$ vanishes at the exceptions, each costs at
least $1/6$ by the reciprocal test. One such position
costs at most $1/3$ for the compression at three,
by the lower spectral endpoint $-1/3$.
If there are two, both have $s=v/3$, since the
next possible cost is $1/5$. All odd groups away
from three then fix these positions, giving the
same total cost $1/3$ for $S_3$.

Otherwise the two positions related by the odd diagonal
cost at least $1/3$ and are the only exceptions.
We have $|t/s|=3$ there, as a ratio at least $15/4$
would give $|s|\le2/15$ and total cost at least
$11/30$. Thus $|w|=1/2$ there, by the nonintegral
valuation of $s+t/\sqrt{15}$. The mixed reciprocal
test of Section~\ref{sec:octmultipairbalanced} now
gives $s=v/3$.

On this pair let $a$ be the expectation of $S_3$ on
the normalized restriction of $v$. The restriction has
trivial odd diagonal type, since the pair is preserved
and $v$ has this type. Its expectation for the full odd
Weyl product is $1/3$, the other $v$ positions being
fixed. The joint spectral bounds at eight in
\eqref{eq:mbrays} give
\[
            1/3\le (7a+3)/10 ,
\]
since $xy\le(7x+3)/10$ for $-1/3\le x\le1$ and
$-1/5\le y\le1$. Thus $a>0$.

In fact $3a$ is integral. At each position $Z$ of the
pair $v_3(p_Z)=-1$, so $3S_3 e_Z$ is integral at three
by the character argument of Lemma~\ref{lem:localcolumns}.
The expectation is rational by the same lemma and the
diagonal type. It is integral away from three, since
a diagonal at five interchanges the two positions up to
sign and commutes with $S_3$. Thus averaging gives
one diagonal entry plus or minus one other entry.
It follows that $a\ge1/3$, giving cost at most $1/3$
again.
\end{proof}

Without contact, $v$ on the two low phases contributes
at least $-1/6$ per phase to the corresponding
inner products at three. Therefore
\[
        3J_2=\langle D_2,S_3 D_2\rangle/8
             =q_3^{(3)}+q_1^{(3)}\ge 2 .
\]
Indeed the first equality uses
$\langle\mathcal T_2,S_3 W_2\rangle=0$ and
$D_2=(I-V)W_2$, and the second uses $C D_2=\sqrt2 v$
and transport. This contradicts the upper bound on $J_2$.
Thus contact is necessary for both profiles.
The check of Section~\ref{sec:octmultisevencontact}
on $72$ systems for three restricted lattices excludes it,
proving Proposition~\ref{prop:octmultisevenhigh}.
Use \rankfile{checks/octmultisevenhigh.cc}{\nolinkurl{checks/octmultisevenhigh.cc}} with C++17
and assertions.

\begin{corollary}\label{cor:octmultisevenhigh}
There are at most $19576$ signed lifts on $153$
projections for $66$ orders and $66$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenhigh} to the
first list of Corollary~\ref{cor:octmultisevenlow}.
This gives $6806+4456+8314=19576$ lifts.
Count their images on the union.
\end{proof}
\section{Propagation of a dyadic congruence}
\label{sec:octmultiquarterpropagate}

Take $C=S_2$ and $V=C T_2^8 C^{-1}$ on the geometric
vacuum block at two, with $T_2^{16}=1$.
As in Section~\ref{sec:octmultifourthpower}, $V$ is a
rational orthogonal involution with dyadic entries.
Write $D=D_2(5)$ for the signed diagonal action and
$N=8V$. In permutations of positions disregard the signs
of $D$. We use $\zeta=\zeta_8$ and $v_2(2)=1$.

\begin{lemma}\label{lem:octmultiquarterpropagate}
Suppose $V_{aa}\ne0$, $N e_a$ is integral and the parities of its entries
are constant on the orbits of $D$. Write $c_Y=C_{Y,0}$,
assume $c_Y\in\Q(\zeta)$ and take
\[
    \lambda(Y)=\frac{\sigma_5(c_Y)}{c_Y},\qquad
                       \sigma_5(\zeta)=\zeta^5 .
\]
Suppose $\lambda$ is a local character function,
$\lambda(DY)=\sigma_5(\lambda(Y))$ and
$v_2(\lambda-1)\ge3/2$ on a set of positions of
squared mass greater than $32$ in $N e_a$.
Then this bound holds on the entire support of $N e_a$.
\end{lemma}

\begin{proof}
Work on the connected component of $a$ for the
nonzero entries of $V$. By Lemma~\ref{lem:octmulticoordinate}
the function $f=(\lambda-1)/2$ is integral there.
The loop at $a$ allows propagation along every walk.

Here are the coordinate tests we need. For
$b=\sum_{j=0}^3 b_j\zeta^j$ put
\[
             L_0(b)=b_0+b_2,\qquad L(b)=L_0(b)+2b_1 .
\]
Both satisfy the coordinate hypothesis in
Lemma~\ref{lem:octmultifourthpower}, since
$b^2\equiv b_0+b_2+(b_1+b_3)\mathrm i\bmod2$.
Coordinates on $\Z_2[\zeta]$ may be extended to the
splitting ring as in Section~\ref{sec:octmultifourjoint}.
Thus, with $u_0=L_0(f)$ and $u=L(f)$, the diagonals
of $2u_0,2u,2u_0^2,2u^2$ become integral on
conjugation by $V$, by the proof of
Lemma~\ref{lem:octmultifourthpower}. Products have the
same property. These integrality assertions need no
division of a character function in its order.
For example, for $t=L(\lambda-1)$ the proof gives
$V\operatorname{diag}(t^2)V\equiv\operatorname{diag}(t^2)\bmod2$.
On the positions in use $t$ is even. Thus we can divide that conjugate by two.

Write $c_Y=A+\zeta B$, with $A,B\in\Q_2(\mathrm i)$.
Their valuations differ, since at equal valuations
the residue field $\F_2$ gives $v_2(A+\zeta B)>v_2(B)$
contrary to integrality of $f$. In particular
$4v_2(c_Y)$ is even. Write $S$ for the positions
where $B$ has smaller valuation. Use $z=A/(\zeta B)$
there and $z=\zeta B/A$ elsewhere. Then
\[
       f=-1+z/(1+z)\quad\text{on }S,\qquad
       f=-z/(1+z)\quad\text{elsewhere}.
\]
We have $z=\zeta(a'+b'\mathrm i)$ with $a',b'\in\Z_2$
of the same parity and $v_2(z)\ge1/2$.
Hence $L(z)=2a'$ and $L(z^2)=(a')^2-(b')^2-2a'b'$
agree modulo four. Also $L(z^3)\equiv0\bmod4$
and $z^4\in4\Z_2[\zeta]$. Consequently
\[
      u\equiv -\mathbf1_S\pmod4.
\]

Use weights $m_Y=N_{Y,a}^2$. The integrality of
the conjugate of $4u^4$ yields
$\sum m_Y u(Y)^4\equiv0\bmod16$.
Thus the total weight of $S$ is a multiple of
sixteen and less than $32$. Suppose it is sixteen.
The conjugate of $2u_0^2$ gives
$\sum m_Y u_0(Y)^2\equiv0\bmod32$.
On $S$ the entries $u_0^2$ are one modulo eight and
constant on each orbit of $D$. On fixed positions
they equal one, since $\sigma_5(\lambda)=\lambda^{-1}$
and $\lambda=-1$ there. Nontrivial orbits have even
total weight by the parity hypothesis, since $D$
has order a power of two. We can include zero-weight
positions throughout each orbit, since the valuation
condition on $f$ is preserved by $D$. Thus $S$
contributes zero modulo sixteen. Outside $S$,
$u_0\equiv -2 f_1\bmod4$, where $f_1$ denotes the
coefficient of $\zeta$ in $f$. It follows that
\[
                 M=\sum_{Y\notin S,\ f_1(Y)\ \mathrm{odd}}m_Y
                   \equiv0\pmod4 .
\]

Finally use the integral conjugate of $2u^2+4u^3$.
Modulo $64$ this polynomial takes value $-2$
at $-1+4k$ and $32k^2$ at $4k$.
Outside $S$ a fixed position has $f=0$, while in
each consecutive pair on a nontrivial orbit the two
values of $k=u/4$ differ by $\pm f_1$.
Pairs with $f_1$ even contribute zero modulo $64$.
For $f_1$ odd, one value of $k$ is odd. The sum
of the selected weights in these pairs is
$M/2\bmod2$, since the two weights in each pair
are squares of the same parity and so agree modulo four.
Hence the contribution from outside $S$ again vanishes.
The total is $-32\bmod64$, a contradiction.
This proves $S$ has weight zero, giving the claim.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterpropagate}
On all $4576$ lifts of Proposition~\ref{prop:octmultiquarterframe}
and every label $Y$ on the support of the columns of $V$
at induction,
\[
      v_2\left(\frac{C_{Y,A_2}}{c_Y}-1\right)\ge3/2,
             \qquad n_Y=4v_2(128c_Y)\in2\Z .
\]
For a group off induction on this support the
stabilizer image cannot contain the binary element $2$.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiquarterpropagate.cc}{\nolinkurl{checks/octmultiquarterpropagate.cc}}.
On the row system of Section~\ref{sec:octmultiquarterframe}
check $64\mid\sum_{8\mid d}u_d$. Since every summand
is a multiple of $32$, the same holds with any signs.
Also on induction check directly that $128c_{A_g}$ is
a unit and $128(c_{A_g}-c_{A_{g+2}})$ has valuation
at least $3/2$. The multiplicities $m=1,3$ account
for $4384,192$ lifts respectively.

Now $N=8V$ has integral induction columns by
\eqref{eq:octtwinsweights}, so is integral everywhere
by Verlinde. The four off-induction columns up to
sign have squared norm $24$ in $N$. In fact they
are the sums of the four orthogonal columns $t_i$,
each of squared norm $24$, with coefficients $\pm1/2$.
Translation by $2$ negates the off-induction part.
In the induction part the entries at $A_g,A_{g+2}$
in each column have the same parity by the same formula,
and all diagonal entries are nonzero.

By local diagonal covariance $D$ translates induction
by $2$, $D^2$ fixes it pointwise, and
$\lambda(Y)=C_{Y,A_2}/c_Y$ is the function of
Lemma~\ref{lem:octmultiquarterpropagate}.
Indeed the Galois automorphism with parameter five
at two acts on the vacuum column by passage to $A_2$.
Its square fixes that column, so its entries are
in $\Q(\zeta)$. Use the lemma at each induction
position, including the even valuation conclusion
in its proof. If a signed diagonal over $2\in G$
stabilizes a position off induction here, its sign
must be negative by the nonzero $t_i$. Transferring
through $C$ then gives $C_{Y,A_2}=-c_Y$, impossible.
\end{proof}

\subsection{A regular group if another coordinate changes}

Let $\mathcal U$ consist of the off-induction labels
in the preceding proposition. Put $H=\{0,1,4,5\}$
and let $e_g'$ denote the basis vector at $A_g$.

\begin{lemma}\label{lem:octmultiquarterregular}
Let $f$ be any character function as in
Lemma~\ref{lem:localadjacent}, with $v_2(f)\ge3/2$
on induction. If this bound fails anywhere on
$\mathcal U$, there is a group of size eight
in $\mathcal U$ with an oriented representative
having
\[
               (t_2,t_6,t_3,t_7)=(1,1,1,2-m)
\]
in binary order. The representative and its translate
by $D$ belong to the same side of the partition used
below.
\end{lemma}

\begin{proof}
Take the union of components of $V$ meeting induction.
Here $f$ is divisible by two by
Lemma~\ref{lem:octmulticoordinate}.
For a coordinate $L$ as in
Lemma~\ref{lem:octmultifourthpower}, consider the binary
function $L(f)/2\bmod2$. If $f/2$ has valuation less
than $1/2$ somewhere on $\mathcal U$, its square is
nonzero modulo two there. Taking a nonzero coordinate
of that square modulo two and lifting the resulting
linear form gives such an $L$ detecting the position.

On $\mathcal U$ take the binary space spanned by all
these functions for all allowed $f,L$. It is stable
under the permutation $D$. Indeed for the dyadic
Galois automorphism $\sigma$ over two corresponding to
$D$ and acting trivially at the odd level,
$\sigma^{-1}(f\circ D)$ is again a character function,
using the inverse action on coefficients.
Here take the inverse parameter if required by the
diagonal convention. The coordinate $L\circ\sigma$
satisfies the same hypothesis as $L$.
Since $D$ has order a power of two, a nonzero space
of this kind has a nonzero fixed vector, by nilpotence
of $D-I$ in characteristic two.

Lift the fixed vector to a sum $u$ of terms $L(f)/2$ on
the union of components. Let $E$ select the positions
where $u$ is odd, zero outside this union.
It vanishes on induction and is invariant under $D$
on $\mathcal U$. Both $2u$ and $2u^2$ have integral
conjugated diagonals, by the same argument as in
Lemma~\ref{lem:octmultiquarterpropagate},
using products for the cross terms. In particular
$4V\operatorname{diag}(u^4)V$ is integral.
Since $u^4$ agrees with the selector modulo sixteen
and $8V$ is integral, the projection $\Pi=VEV$
satisfies $4\Pi$ integral.

For $g\in H$ set $w_g=e_g'-e_{g+2}'$ and
write $r_g$ for the off-induction part of $N e_g'$.
These four $r_g$ are orthogonal of squared norm $24$
and $D r_g=-r_g$. By \eqref{eq:octtwinsweights},
\[
      V w_g=\sum_{h\in H}B_{gh} w_h+r_g/4,
      \qquad
      B_{gh}=\tfrac12\delta_{gh}
                   -\tfrac{m-1}{8}\chi_7(g+h).
\]
Thus $B^2=I/4$ and $V r_g=3w_g-\sum_hB_{gh}r_h$.
The inner products $\langle E r_g,r_h\rangle$
are divisible by sixteen by integrality of $4\Pi$.
Each selected squared norm is zero or sixteen. If
two are sixteen, their inner product for distinct
indices has absolute value at most eight by the
complementary norms, so it vanishes.

Choose $g$ with selected norm squared sixteen.
Then $4\Pi e_g'=V E r_g/2=w_g+d$, with $d$
integral off induction of squared norm two by
idempotence. Also $Dd=-d$. We have
\[
      \langle d,r_h\rangle
          =\tfrac12\langle E r_g,Vr_h\rangle=-8B_{gh}.
\]
Hence at least one of the two positions of $d$
is active. It cannot be fixed by $D$ with negative
sign by Proposition~\ref{prop:octmultiquarterpropagate},
so the two positions are exchanged. They are on
the same side of $E$. Orient both by their signs in
$d$. Their entries on $r_h$ then agree and equal
$-4B_{gh}$. Inverting the four signs in
\eqref{eq:octtwinsweights} and translating by $g$,
with an overall reversal, gives the displayed tuple.
All four types occur, so the stabilizer image is
contained in $\{0,2\}$, and $2$ has been excluded.
\end{proof}
\section{The four columns at denominator four}
\label{sec:octmultiquarterfour}

Continue on the $4576$ lifts of
Proposition~\ref{prop:octmultiquarterframe}.
Write $I$ for induction and $\mathcal U$ for the
off-induction support of the four $t_i$.
Use $\pi=1-\zeta_8$ and $D=D_2(5)$.
We write $a\equiv b\pmod{\pi^6}$ for $v_2(a-b)\ge3/2$.

\begin{lemma}\label{lem:octmultiquarterfour}
On $I\cup\mathcal U$ always $4\mid n_Y$,
where $n_Y=4v_2(128c_Y)$.
Suppose the denominator of the vacuum column of $V$ is four.
Let $f$ be a character function as in
Lemma~\ref{lem:localadjacent}, taking values on
$I\cup\mathcal U$ in an unramified extension of $\Q_2$
with $\zeta_8$ adjoined, and satisfying
$f(DY)=\sigma_5(f(Y))$, with $\sigma_5$ fixing the
unramified coefficients. Then
\[
      f|_I\equiv0\pmod{\pi^6}\quad\Longrightarrow\quad
             f|_{\mathcal U}\equiv0\pmod{\pi^6}.
\]
\end{lemma}

\begin{proof}
Use $c_Y=A+\zeta_8 B$ as in
Lemma~\ref{lem:octmultiquarterpropagate}.
We have $v_2(A)<v_2(B)$.
By the dyadic diagonal of parameter $-1$,
$C_{Y,A_1}/c_Y=\overline{c_Y}/c_Y$, which is
one modulo two on $I$ by the induction calculation below,
and therefore also on $\mathcal U$ by
Lemma~\ref{lem:octmulticoordinate}.
If $v_2(A)=k+1/2$, the two rational coordinates of
$A\in\Q_2(\mathrm i)$ have valuation $k$, so
$v_2(\overline A-A)=k+1$. But $B$ belongs to
$2^{k+1}\Z_2[\mathrm i]$, and
$\overline{\zeta_8 B}-\zeta_8 B$ has valuation at least
$k+3/2$. This gives $v_2(\overline{c_Y}/c_Y-1)=1/2$,
a contradiction.

Put $M=4V$, integral by Verlinde. For a column
$M e_g'$ at induction, the mass off $I$ is six.
By the hypotheses and Lemma~\ref{lem:octmulticoordinate},
$f/2$ is integral throughout the components meeting $I$.
Take as coordinate $L$ the sum of the two even or the
two odd coordinates in the power basis of $\zeta_8$,
followed by any integral basis coordinate on the
unramified ring. These coordinates satisfy the hypothesis
of Lemma~\ref{lem:octmultifourthpower}, since modulo two
the square retains the squares of the two sums, with
invertible Frobenius on the unramified part.
They all give even values on an integral element
precisely when its valuation is at least $1/2$.
Indeed this says that its square is zero modulo two.

Write $u=L(f/2)$. We have $u(DY)=\pm u(Y)$ on the
support under consideration. As in
Lemma~\ref{lem:octmultiquarterpropagate}, conjugating
the diagonals of $2u^2$ and $4u^4$ by $V$ gives
integral matrices. Therefore for weights
$m_Y=M_{Y,A_g}^2$,
\[
          \sum_Y m_Y u(Y)^2\equiv0\pmod8,\qquad
          \sum_Y m_Y u(Y)^4\equiv0\pmod4 .
\]
The mass where $u$ is odd is zero or four by the
second test, since $u$ is even on induction.
Every orbit of $D$ in $I\cup\mathcal U$ has even
size by Proposition~\ref{prop:octmultiquarterpropagate},
and the weights have constant parity there by
\eqref{eq:octtwinsweights}. Thus the even values of
$u$ contribute zero modulo eight in the first test.
The odd values must have zero mass. Taking all
the indicated coordinates gives the result.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterfour}
At denominator four $m=1$. On $I\cup\mathcal U$,
for every $h\in G$ and a single choice of sign,
\[
 \frac{C_{Y,A_h}}{c_Y}\equiv
 \frac{h(p_Y)}{p_Y}\equiv\chi_4(h)\pmod{\pi^6},
 \qquad
                  \frac{p_Y}{c_Y}\equiv\pm\sqrt5\pmod{\pi^6}.
\]
On $\mathcal U$ there are either three groups of eight,
or one group of eight and two groups of four.
Each group of eight has representative with all four
$t_i=1$. Each group of four has two $t_i=2$ and
the other two zero, up to orientation and translation,
with complementary pairs on the two groups.
All four columns $G_i$ vanish on $\mathcal U$.
The possible $n_Y$ on these groups are
$0,4,8$ for size eight and $0,4,8,12$ for size four.
\end{proposition}

\begin{proof}
The induction matrix in \eqref{eq:octtwinsweights}
requires $m=1$. Use
\rankfile{checks/octmultiquarterfour.cc}{\nolinkurl{checks/octmultiquarterfour.cc}}.
On all $4576$ lifts the induction entries $128c_{A_g}$
agree modulo $\pi^6$ with $\delta\chi_4(g)$ for
a common sign $\delta$. On the thirteen lattices $E'$
at the initial denominator test, the projective tests
of Section~\ref{sec:octmultitwins} give $1152$ classes
for $\beta=128p$ at sixteen. In each case
$\beta\equiv\pm\sqrt5\bmod\pi^6$.
Here projective scaling preserves the two choices
up to sign. To check the congruences multiply the
difference by $\rho^2$ and test divisibility by four.

The displayed congruences thus hold on induction.
Use Lemma~\ref{lem:octmultiquarterfour} for each
difference. Indeed the first two functions are the
local and global ratios at $A_h$, and $p_Y/c_Y$
is the function of Section~\ref{sec:octmultifivenorm}.
The dyadic automorphism with parameter five transforms
each by the permutation $D$, since orientation signs
cancel in each ratio. Their values are in the indicated
field since the global entries at induction are in $K$
and the local ones are in $\Q(\zeta_8)$.

On a group of size $s$ let $J$ be its stabilizer image.
We have $2\notin J$ by
Proposition~\ref{prop:octmultiquarterpropagate}, so
$s\ge2$. At most $s/2$ of the four types occur,
since the allowed characters have fixed restriction
to $J$ and the active ones take value $-1$ at $2$.
For the four entries $t_i$ every sum
$\sum_i\chi_i(g)t_i$ is divisible by four.
Thus $\sum_i t_i$ is divisible by four and
the sum over each pair is even, by taking the
difference of two sums. All four entries have the
same parity. In the odd case all four occur,
so $s=8$ and each absolute value is one by
$s t_i^2\le24$. The product is positive by the
sum modulo four, giving the stated orientation.
In the even case $s\le4$ and each nonzero
absolute value is two. There must be an even
number of such entries, forcing $s=4$ and two
active types. Counting $\sum s t_i^2=24$ for each
type now gives exactly the alternatives claimed.

Each $G_i$ has squared norm eight and is integral
by Section~\ref{sec:octmultiquarterframe}.
It is orthogonal to $t_i$ by the zero $Y$ coordinates.
On a group of eight a nonzero value would exhaust
its norm and violate that orthogonality. On groups
of four each type is permitted on only one group,
so the same orthogonality proves vanishing there.

For the last assertion run the local row enumeration
of Section~\ref{sec:octmultitwins} on all $4384$ lifts
with $m=1$, imposing the stated vanishing of the four
second-rotation entries, the denominator four and the
local congruences of this proposition. Take each group
with first active entry positive in the row order
$2,6,3,7$, imposing the same translation convention
as there. Before any simultaneous matching the
counts of rows over these lifts are
\[
\begin{array}{c|rrrr}
 s\backslash n_Y&0&4&8&12\\\hline
 4&277680&357312&39584&14352\\
 8&1225264&503224&4464&0
\end{array}
\]
and there are no other valuations.
\end{proof}
\section{A uniform distribution of primitive ratios}
\label{sec:octmultiquartercoset}

Work at denominator four in
Proposition~\ref{prop:octmultiquarterfour}, so $m=1$.
Use the geometric vacuum block at two, with $C=S_2$,
$c_T=C_{T,0}$, $V=C T_2^8 C^{-1}$, and
$\lambda_g(T)=C_{T,A_g}/c_T$. Take all the positions
$T$ of primitive dyadic twist in this block.
Set $u=\lambda_1$, $v'=\lambda_4$.

\begin{proposition}\label{prop:octmultiquartercoset}
With probabilities $8|c_T|^2$ the pair $(u,v')$
is uniform on a coset of a subgroup of $\mu_4^2$.
The coset has size four or eight.
In the numbering $8,40,24,120$ of the four columns,
write $A$ for singletons, $B$ for pairs $13,24$,
$E$ for pairs $14,23$ and $F$ for fourfold positions.
The only possibilities are as follows.
\begin{enumerate}
\item At size four one can use $B$ alone or $E$ alone.
The other possibility has two singleton columns and
the other two columns paired throughout. Here the pair is
one of the permitted quarter pairs.
\item At size eight there are two of $A,B,E,F$, each
of probability $1/2$. On either part all four possible
values of $(u,v')$ there occur equally often by weight.
\end{enumerate}
At least one permitted quarter pair occurs in all cases.
\end{proposition}

\begin{proof}
For $a=0,1,4,5$ put
\[
        R_a=4(I-V)e_{A_a}.
\]
These integral vectors are mutually orthogonal with
squared norms eight by \eqref{eq:octtwinsweights}.
Their $C$-images are $8c_T\lambda_a(T)$ on the primitive
positions and zero elsewhere. In particular the stated
probabilities sum to one. On these positions the tuple
list in Section~\ref{sec:octmultifourmesh} gives
$\lambda_5=u/v'$ and the following table.
Each displayed pair of free signs varies independently.
\[
\begin{array}{c|c|c|c}
 & \text{columns} &u&v'\\\hline
 A&1,2,3,4\text{ separately}&\pm1&\pm1\\
 B&13&\pm\mathrm i&1\\
  &24&\pm\mathrm i&-1\\
 E&14&\pm\mathrm i&u\\
  &23&\pm\mathrm i&-u\\
 F&1234&\pm1&\pm\mathrm i
\end{array}
\]
For example the normalized four summands in $8\sqrt2 c_T$
are obtained by inverting the four signs on
$(1,u,v',u/v')$. Thus the pair of ratios determines
which columns occur.

For every monomial $P$ in $u,v'$ with nonnegative
exponents the vector
\[
      Z=C^{-1}\operatorname{diag}(P) C R_0
\]
is integral at two by Lemma~\ref{lem:localverlinde},
as in Section~\ref{sec:octmultiquarterframe}.
Only the displayed fourth roots enter the product, so
Theorem~\ref{thm:localintegral} gives integrality away
from two as well. The vector is rational since Galois
acts on the rows of $C$ by signed permutations,
with the signs cancelling in the ratios. It is therefore
integral, with $VZ=-Z$ and squared norm eight. Hence
\[
            \mathbb E P=\tfrac18\langle R_0,Z\rangle=Z_0
                            \in\{0,1,-1\}.
\]
Here the inner product is linear in the second argument.
A character has mean of absolute value one only if
constant on the support. The characters constant on the support
form a subgroup of characters. Fourier inversion now
gives uniformity on a coset of its annihilator.

The four characters $1,u,v',u/v'$ are orthogonal by
the calculation with $R_a$, giving size at least four.
Size sixteen would give probability $1/8$ to each
particular pair of columns. For a pair its contribution
to each of its columns, summed in squared masses over
$k=1,3,5,7$, is four times its probability. Indeed the
contribution to $8|c_T|^2$ is the sum of the two squared
entries divided by sixteen, and the translates by eight
repeat the masses. At least one pair uses only halves,
so when present contributes at least one by the
phase equalities of Lemma~\ref{lem:octmultiquarterframe}.
This excludes size sixteen.

A subgroup of size eight contains the four sign changes,
which also give the unique noncyclic subgroup of size four.
Thus the size-eight assertion follows, and in the noncyclic
case of size four only a full row type $A,B,E,F$ is used.
By Proposition~\ref{prop:octmultiquarterframe} a tuple
outside $\mathcal A$ must occur, so only $B,E$ are possible
in that case.

Finally in a cyclic group of order four with generator
$(\mathrm i^a,\mathrm i^b)$, the four exponents
$0,a,b,a-b$ are distinct modulo four. Hence $a$ is odd
and $b=2$ or $b=-a$ modulo four.
The coset has two points of each of two types. It cannot
include $F$, since all four possible relative signs of
the fourfold tuple occur by the odd diagonals.
Thus the two types are $A$ and one of $B,E$.
The square of the generator relates the two points
within each type. The table gives one pair and the two
complementary singletons, proving the claim.
\end{proof}
\section{A unit on a short column}
\label{sec:octmultiquarterunit}

Continue at denominator four in
Proposition~\ref{prop:octmultiquarterfour}. Write
$D=D_2(5)$, $c_Y=C_{Y,0}$ and $M=4V$.

\begin{lemma}\label{lem:octmultiquarterunit}
For each $g$, the column of $M$ at $A_g$ meets a
position $Y$ off induction with $n_Y=0$.
\end{lemma}

\begin{proof}
Take a primitive position $T$ with the two nonzero
entries of absolute value $1/4$ given by
Proposition~\ref{prop:octmultiquarterframe}.
Thus $v_2(c_T)=-5$ by the formula for $8\sqrt2 c_T$
in Section~\ref{sec:octmultifourmesh}. Consider
the local ratio
\[
                f(Y)=C_{Y,T}/c_Y .
\]
Its valuation on induction is two since
$c_{A_g}$ has valuation $-7$ and
$C_{T,A_g}/c_T$ is a fourth root of unity.
The coefficients are in $\Q(\zeta_{16})$ by
Lemma~\ref{lem:localcolumns}.

Let $P_8$ keep just the even powers of $\zeta_{16}$
in the power basis. We claim that
\[
             v_2(P_8 f(Y))\ge 3/2\qquad(Y\in\mathcal U).
\]
Indeed apply the proof of
Lemma~\ref{lem:octmultiquarterfour}, taking as $L$
the sum of coefficients at powers $j,j+4$ of
$\zeta_{16}$, for $j=0,2$ respectively. These are
detected modulo two by the coefficient of degree
$2j$ in the square. Under $\sigma_5$ their signs
are $+,-$, respectively, since the odd powers
stay odd. Thus the two tests with weights
$M_{Y,A_g}^2$ apply without change, giving
$L(f(Y)/2)$ even on the support. This proves the
claim by the criterion there on $P_8 f(Y)/2$
in $\Z_2[\zeta_8]$.

It suffices to use $g=0$ by translation.
Put $a_Y=M_{Y,A_0}$ off induction.
Evaluating $C M=4T_2^8 C$ at $T,A_0$, and removing
the induction entries $3,1$ at $A_0,A_2$, gives
\[
              \sum_{Y\notin I} a_Y C_{T,Y}=-6c_T,
\]
since $\lambda_2(T)=-1$. Apply $P_8$, which fixes
$c_T$. If every nonzero term had $n_Y\ge4$, then
\[
         v_2(P_8 C_{T,Y})=v_2(c_Y P_8 f(Y))
                            \ge -6+3/2=-9/2 .
\]
Now pair consecutive positions of each $D$ orbit,
which has even size. Their contributions after $P_8$
are $b$ and $-\sigma_5(b)$. Indeed the diagonal
transports $M e_{A_0}$ to $M e_{A_2}$, its negative
off induction, and acts on the rows of $C$ by the
same signed permutation under Galois. The projection
commutes with $\sigma_5$.

For $b\in\Q_2(\zeta_8)$ of valuation at least
$-9/2$, the difference $b-\sigma_5(b)$ has
valuation at least $-7/2$. In fact $2^5b$ has
valuation at least $1/2$, so both its even and
its odd parts have this bound by the square
criterion of Lemma~\ref{lem:octmultiquarterfour}.
The difference doubles the odd part.
This contradicts $v_2(-6c_T)=-4$.
\end{proof}
\section{The three groups and the odd powers of the generator}
\label{sec:octmultiquartermatch}

Work on the $4384$ lifts with $m=1$ in
Proposition~\ref{prop:octmultiquarterframe}, assuming
denominator four. Let $A,B,C'$ denote the three groups
of Proposition~\ref{prop:octmultiquarterfour}.
Write $s$ for a group size, $\alpha=128p_Y$ on the
oriented representative, $n=n_Y$, and $\beta=128p$.
The four active binary indices are $i=2,6,3,7$.

\begin{proposition}\label{prop:octmultiquartermatch}
At denominator four at most $3424$ lifts can occur, on
$16$ projections and eight orders.
Every group with $n=0$ has signature up to sign
$\chi_1$ or $\chi_5$ and is disjoint from all
the induction blocks at three.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiquartermatch.cc}{\nolinkurl{checks/octmultiquartermatch.cc}}.
The group orientations have $s t_i=8$ for each
present column. In a group of four the two other
types are absent also from $\alpha$, by the
restriction to the stabilizer.
Thus the vacuum equations on all four types are
\begin{equation}\label{eq:quartermatchodd}
    P_-(\alpha_A+\alpha_B+\alpha_{C'})=P_-(\beta),
       \qquad P_-=\tfrac12(1-\sigma_2),
\end{equation}
with $\sigma_2$ the binary element $2$ on $K$.
Indeed $S(I-V)W_i$ vanishes at the vacuum, hence
$\sum s t_i J_i(\alpha)=8J_i(\beta)$ as in
Section~\ref{sec:octmultifourparity}.
In the basis of Section~\ref{sec:octmultibase},
$P_-$ keeps precisely the coefficients of the odd
powers of $x$ with or without the factor $\phi$.

\subsection{Matching the local columns}

Use the rows of Section~\ref{sec:octmultiquarterfour}.
Require at least one group with $n=0$ by
Lemma~\ref{lem:octmultiquarterunit}.
Apply the seven squared bounds of
Section~\ref{sec:octmultitwins} to the sum on all
three groups, and use $\sum s t_i x_i=8X_i$ on each
active mode, with $X_i$ scaled by $32$.
For $N=8V$ and $a,b\in\{0,1,4,5\}$ weight each
position $Y$ by $N_{Y,A_a}N_{Y,A_b}$.
Take
\[
        f(Y)=C_{Y,A_h}/c_Y-\chi_4(h),\qquad h\ne0 ,
\]
and let $l_0,l_1$ be the sums of its even and odd
coefficients respectively in the basis of powers
of $\zeta_8$. Test that the weighted sums of
$f,l_0l_1$ vanish modulo $64$, and those of
$f^2,l_0^2,l_1^2$ modulo $128$.
The first two use Lemma~\ref{lem:octmulticoordinate}.
The last three follow by
Lemma~\ref{lem:localadjacent} and the coordinate
argument of Lemma~\ref{lem:octmultifourthpower},
since $f$ is even on induction.
As before, the check uses four fixed linear
combinations of the coordinates modulo $128$, doubling
the terms tested modulo $64$.

\subsection{The global columns}

Use the projective tests at sixteen of
Section~\ref{sec:octmultitwins} for the given
lattice $E'$ and mask, imposing trace zero off induction.
For $z=\alpha/\rho^n$ compute
\[
        q=\sqrt5\,z(\rho^4/2)^{n/4}
              =\sqrt5\,\alpha/2^{n/4}.
\]
Use also the induction list with $\beta$ in place of
$\alpha$ and $n=0$. By
Proposition~\ref{prop:octmultiquarterfour}
each $q$ is invariant modulo $\pi^6$ under the three
generators. With a simultaneous sign change in
\eqref{eq:quartermatchodd} if necessary, require
\[
         q\equiv 128c_Y/2^{n/4}\pmod{\pi^6},
\]
using $5\equiv1\bmod\pi^6$.
This fixes the odd scalar modulo four. Multiply
\eqref{eq:quartermatchodd} by $\sqrt5$ and require it
modulo sixteen, allowing all lifts of each scalar.
Only the odd coefficients of $q$ need this precision.

In the classes before the last two tests, but
with the invariance of $q$ imposed, all signatures
are characters up to sign. Require every active
signature to occur an even number of times among
the three groups. Indeed the signed indicator sums
of Section~\ref{sec:octmultifourparity} apply equally
to these $t_i$, since $VW_i=(W_i+t_i)/2$ and the
indicator sum on $W_i$ is zero. A group with this
signature contributes $\pm s t_i=\pm8$ on the one
type, with cancelling choices on repeated copies
of a non-self-dual orbit.

Use also the projective cubes at three of
Section~\ref{sec:octmultisecond}.
On induction the binary product has code zero,
and the coefficients of the cube at
$\sqrt2,\sqrt{10}$ span the line $(1,0)$ modulo
three. On groups with $n=0$ the codes are $1,3$,
with signatures $\chi_1,\chi_5$ respectively up to
sign. In particular their valuations at three are
nonintegral, whereas that of $\beta$ is integral.
Their ratios $\sigma_1(\alpha)/\alpha$ reduce to $-1$
at three, giving the asserted separation by comparison
with the same central character on induction.

Require the induction line to be in the span
of the three corresponding vectors, using zero
for any group with nonintegral valuation at three.
Indeed divide \eqref{eq:quartermatchodd} by the
power of three in $\beta$, reduce modulo the radical
of the maximal order at three and cube. This is
valid since $\alpha/\beta$ is integral, and the
cube in characteristic three is additive and commutes
with $P_-$. Thus the projective directions suffice.
The \rankfile{checks/octmultiquartermatch.cc}{verifier} allows a zero contribution also at
each integral valuation.

With overlaps the results are as follows. The first
four rows give the sorted valuations on three groups
of eight. In the last three rows the first two values
are the sorted valuations on groups of four and
the last is for the group of eight.
\[
\begin{array}{c|c|r|r}
  \min s &(n_A,n_B,n_{C'})&\text{lifts}&\text{matches}\\\hline
  8 & (0,0,4) & 420 & 3362688\\
  8 & (0,4,4) & 3284 & 7364832\\
  8 & (0,4,8) & 3424 & 1017824\\
  8 & (0,8,8) & 1912 & 46648\\
  4 & (0,0,4) & 420 & 1713600\\
  4 & (0,4,4) & 420 & 148224\\
  4 & (0,8,4) & 180 & 23040
\end{array}
\]
The output mask uses successive bits from the low
bit for the seven rows, in the order of the $4576$
input records, giving zero on the $192$ records
with $m=3$.
\end{proof}
\section{Two equal valuations on three regular orbits}
\label{sec:octmultiquarterequal}

Continue at denominator four in
Proposition~\ref{prop:octmultiquartermatch}.
Write $M=4V$, $D=D_2(5)$ and
$d=e_{A_0}-e_{A_2}$. Set
\[
           r=M e_{A_0}-3e_{A_0}-e_{A_2}.
\]
On each of the three groups the support of $r$
has size two, with coefficients of absolute value one.
Indeed its coefficient on the translate $g$ of a
representative is $\sum_i t_i\chi_i(g)/4$.
This gives the positions indexed by $0,2$ modulo
the stabilizer, with signs $+,-$, both for the
groups of eight and for each complementary group
of four.

\begin{proposition}\label{prop:octmultiquarterequal}
There are three groups of eight. In a suitable order
their valuations $n$ are $(0,4,4)$ or $(0,8,8)$.
Together these occur on at most $3424$ lifts.
\end{proposition}

\begin{proof}
We use an additional parity at the four representatives,
namely $A_0$ and the three off-induction representatives.
Let $f$ be a function with $V\operatorname{diag}(f)V$
integral at two, as in
Lemma~\ref{lem:octmulticoordinate}. Suppose $f$ is even
on $I\cup\mathcal U$ and transforms by the dyadic
automorphism of parameter five under $D$. Use a
$\Z_2$-linear coordinate $l$ which is preserved or
negated by this automorphism on the indicated values.
Then the four values of $l(f/2)$ at the representatives
sum to zero modulo two. Indeed put $u=l(f)/2$.
Conjugating the diagonal of $4u^2$ by $V$ gives
an integral matrix, so at $A_0$ we obtain
\[
             \sum_Y M_{Y,A_0}^2 u(Y)^2\equiv0\pmod4 .
\]
On induction the weights $9,1$ have sum ten, while
the weights in each group have sum two. Within each
pair the values of $u$ agree up to sign, also on
repeated copies since the local and global ratios
used below agree on corresponding positions.
Dividing by two proves the parity.

First use $f=\lambda_h-\chi_4(h)$ for the seven
nonidentity $h$, taking the coefficients of $1,\zeta_8$
in the power basis. Next take the common sign
$\delta$ of Proposition~\ref{prop:octmultiquarterfour}
and use
\[
   f=\delta\sqrt5\, p_Y/c_Y-1,\qquad
   q=\delta\sqrt5\,128 p_Y/2^{n_Y/4},\qquad
   a=128c_Y/2^{n_Y/4}.
\]
Here $f=q/a-1$ and $q-a\equiv0\bmod\pi^6$.
We have $a\equiv1\bmod\pi^2$.
Indeed the even powers of $\zeta_8$ give a
unit in $\Z_2[\mathrm i]$, and the odd part has
valuation at least $1/2$ by
Lemma~\ref{lem:octmultiquarterpropagate}.
Consequently $f\equiv q-a\bmod4$.
In the dyadic basis of Section~\ref{sec:octmultibase},
use the coordinates at odd powers of $x$ with and
without $\phi$, negated by the parameter five.
This gives
\[
        \sum P_- q\equiv \sum P_- a\pmod4 ,
\]
summing at the four representatives and using the
projection in \eqref{eq:quartermatchodd}.

Use \rankfile{checks/octmultiquarterequal.cc}{\nolinkurl{checks/octmultiquarterequal.cc}} on
all the preceding matches. The four odd coefficients
of $2^{n_Y/4}q$ are known modulo sixteen,
so those of $q$ are available modulo four for
$n_Y\le8$. This covers every match in the preceding
table. Retain all possible sums on the left in the
same computation with projective classes. For the
right side the local embedding uses
$\zeta_8=(\sqrt2-c\sqrt{30})/2$ with
$c^2=-1/15$ and $c\equiv1\bmod4$.
This is the choice of the extension of the
embedding from $K$ to $K(\mathrm i)$ with
$\mathrm i\mapsto-c\sqrt{15}$.
Only the stated two shapes remain.
The numbers of lifts and matches, allowing overlap
on the lifts, are
\[
\begin{array}{c|r|r}
 n &\text{lifts}&\text{matches}\\\hline
(0,4,4)&3284&3028704\\
(0,8,8)&1912&46648
\end{array}
\]
The two rows use respectively bits zero and one in
the output mask. For later use the check also verifies
that at the representatives the coefficient of
$\zeta_8$ in $(\lambda_1-1)/2$ is odd precisely at
$n=4$.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterequal}
In the shape $(0,4,4)$ let $a$ denote the restriction
of $r$ to $n=0$. Then $V(d+a)=d+a$.
\end{corollary}

\begin{proof}
Put $X=r-a$ and use $u$ from the proof with
$f=\lambda_1-1$ and the coefficient of $\zeta_8$.
On the support of $M e_{A_0}$, $u^2$ agrees modulo
four with the indicator of the support of $X$.
Thus $V X$ is integral at two, since
$V\operatorname{diag}(u^2) M$ is integral there and
$4V$ is integral. The entries are integers since
$4V$ is integral also away from two.

Now $Vd=(d+r)/2$, $Vr=(3d-r)/2$.
Hence $\|VX\|^2=4$, $\langle d,VX\rangle=2$,
$\langle r,VX\rangle=-2$. Also $D(VX)=-VX$
since $Dr=-r$, the valuation is preserved, and
$D$ commutes with $V$. Integrality now gives
$VX=d-b$ with $b$ the restriction of $r$ to
a pair exchanged by $D$. Indeed the coefficients on
induction already account for squared norm two,
and the other two entries must be signed units at
positions of $r$ with the opposite signs.
There are no fixed positions of $D$ on the support.

If $b=a$ the assertion follows by subtraction.
Otherwise $b$ belongs to the support of $X$.
We have $Va=b+(d-r)/2$, so $Vb=a+(d-r)/2$.
Put $b'=X-b$. Then $V(d+b')=d+b'$.
This remaining pair has $n=4$, and is exchanged by
$D$. At the primitive position $T$ used in
Lemma~\ref{lem:octmultiquarterunit} we must have
$(Cb')_T=-2c_T$. But after applying $P_8$ as
in that proof, the contribution of a pair of
valuation $n=4$ has dyadic valuation at least
$-7/2$, whereas $-2c_T$ has valuation $-4$.
This is impossible.
\end{proof}
\section{Primitive entries exclude valuation eight}
\label{sec:octmultiquartervalue}

Use the notation of Section~\ref{sec:octmultiquarterequal}.
For $D=D_2(5)$ and an oriented representative $Y$ of
a regular group put
\[
            x=\tfrac14(1-D+D^2-D^3)e_Y .
\]
The four translates here are signed. This is the
orthogonal projection onto the $-1$ eigenspace of $D$
on the geometric vacuum block at two, since the level
there divides sixteen. In particular $\|x\|^2\le1/2$
by the absence of fixed positions of $D$ in this support.
For primitive $T$ write
\[
 b_Y(T)=\frac{(C x)_T}{c_T},\qquad
                         \mu(T)=8|c_T|^2 .
\]

\begin{lemma}\label{lem:octmultiquartervalue}
On these positions $b_Y(T)\in\Z[\mathrm i]$ and
\[
        \mathbb E_\mu b_Y=-1,\qquad
                         \mathbb E_\mu|b_Y|^2<4 .
\]
For each active $i$ and each odd $k$ modulo sixteen,
writing $P_k$ for projection to dyadic twist
$\zeta_{16}^k$, we have
\begin{equation}\label{eq:quartervaluephase}
         \langle Cx,P_k C D_i\rangle=-1/16 .
\end{equation}
\end{lemma}

\begin{proof}
At a primitive position $\lambda_2(T)=-1$.
Consequently $b_Y$ is the average of the conjugates
of $C_{T,Y}/c_T$ under the order-four group generated
by the dyadic parameter five.
It lies in $\Q(\mathrm i)$ and is integral at two
by local character integrality, since this average
just keeps the coefficients of $1,\mathrm i$ in
the power basis of $\zeta_{16}$.
It is integral away from two by
Theorem~\ref{thm:localintegral}, since $c_T$ is a
unit away from two by the tuples of
Section~\ref{sec:octmultifourmesh}.

The mean is $\langle d-r,x\rangle=-1$ since
$C(d-r)$ equals $8c$ on the primitive positions and
is zero elsewhere, and $D(d-r)=-(d-r)$.
The second moment is at most $8\|x\|^2\le4$.
Equality would give $Vx=-x$, contrary to
$\langle4(I-V)e_{A_0},x\rangle=-1$ and $x_{A_0}=0$.

For the individual phases put $Q=C^{-1}T_2^4 C$.
Both $D_i$ and $G_i$ are supported at dyadic twist
one by Sections~\ref{sec:octmultisevenpeak}
and~\ref{sec:octmultiquarterframe}.
They are negated by the dyadic diagonals of parameters
$5,13$. Indeed this holds for $W_i$ and the multipliers
defining $D_i,G_i$ are unchanged under multiplying
the phase index by nine. Thus $Q D_i,QG_i$ are
supported at dyadic twist $-1$.
For the last assertion the matrix identity modulo
sixteen is
\[
 \begin{pmatrix}1&1\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-4&1\end{pmatrix}
 =
 \begin{pmatrix}1&0\\-4&1\end{pmatrix}
 \begin{pmatrix}13&0\\0&5\end{pmatrix}
 \begin{pmatrix}1&5\\0&1\end{pmatrix}.
\]

Now $\langle x,D_i\rangle=-1/2$ and
$\langle x,G_i\rangle=0$ by
Proposition~\ref{prop:octmultiquarterfour}.
The two inner products with their $Q$-images vanish
as well, since $x$ is supported at twist one.
Consequently the inner products in
\eqref{eq:quartervaluephase} sum to $-1/2$,
and their weighted sums for the three functions
$\sigma(k),\mathrm i^k,\sigma(k)\mathrm i^k$
vanish, with $\sigma$ as in
Section~\ref{sec:octmultiquarterframe}.
These functions and the constant span the functions
of odd $k$ modulo eight. The contributions at $k,k+8$
are equal since the signed diagonal $D$ interchanges
the two phases and acts by $-1$ on both vectors
before applying $C$. This gives the formula.
\end{proof}

\begin{proposition}\label{prop:octmultiquartervalue}
Only $(0,4,4)$ is possible in
Proposition~\ref{prop:octmultiquarterequal}.
Thus at denominator four there are at most $3284$ lifts.
\end{proposition}

\begin{proof}
Suppose we have $(0,8,8)$. Write $a$ for the restriction
of $r$ to the group of valuation zero and $X=r-a$.
Fix any primitive $T$ and consider
\[
              f(Z)=C_{Z,T}/c_Z .
\]
It has valuation at least two on induction and on
the group of valuation zero. Indeed there $c_Z$ has
valuation $-7$, $v_2(c_T)\ge-5$, and $C_{T,Z}/c_T$
is integral at two. Let $P_8$ be the projection to
even powers of $\zeta_{16}$ as in
Lemma~\ref{lem:octmultiquarterunit}.
We claim that $P_8 f$ belongs to $4\Z_2[\zeta_8]$
on the support of $X$.

For a power-basis coordinate $u$ of $P_8 f/2$
use the parity argument of
Section~\ref{sec:octmultiquarterequal}.
The coordinate is integral on the required positions
by Lemma~\ref{lem:octmulticoordinate} and transforms
by a sign under $D$. In particular its parity is
constant on each exchanged pair, or on a four-cycle
if the two groups are interchanged by $D^2$.
The weighted square sum there forces either none
or all four positions of $X$ to have odd $u$.
In the latter case $VX$ is integral by the argument
in Corollary~\ref{cor:octmultiquarterequal}.
The rest of that argument applies unchanged with
$n=8$ instead of $4$, since the bound on a contribution
from a pair only improves. Thus $V(d+a)=d+a$.

This is impossible. It would give $(C X)_{T'}=-4c_{T'}$
at every primitive $T'$, by $C(d-r)=8c$ there.
Choose $T'$ in a pair of quarter entries by
Proposition~\ref{prop:octmultiquartercoset}, so
$v_2(c_{T'})=-5$. In the proof of
Lemma~\ref{lem:octmultiquarterunit}, the bound
$-7/2$ for the valuation of a pair contribution
after $P_8$ improves to $-5/2$ at $n=8$.
Indeed $v_2(c_Z)=-5$ on this support and
$v_2(P_8(C_{Z,T'}/c_Z))\ge3/2$.
The two pairs therefore cannot give $-4c_{T'}$,
of valuation $-3$. This proves the claim.

For either representative $Y$ of valuation eight,
the claim gives
\[
                 v_2((C x)_T)\ge-3
                      \quad\text{at all primitive }T .
\]
Indeed $P_8 C_{T,Y}=c_Y P_8 f(Y)$, and $(Cx)_T$
just keeps the odd powers of $\zeta_8$ in this
projection. No pair of half entries is possible.
Such a pair occurs with both relative signs at
the same phase, by the odd diagonal at three.
This exhausts the squared mass $1/2$ of each of
its two columns at that phase. For one such column
$i$, the nonzero entries of $C D_i$ there have
valuation $-1/2$, being twice the corresponding
half entry divided by $\sqrt2$, up to a fourth root
of unity. This contradicts
\eqref{eq:quartervaluephase}, whose left side would
have valuation at least $-7/2$.

All remaining primitive entries of $c$ have valuation
at most $-9/2$, by $8\sqrt2 c=v+y-\mathrm i(z+t)$
in Section~\ref{sec:octmultifourmesh}.
Thus $b_Y$ takes values in $2(1+\mathrm i)\Z[\mathrm i]$.
Every such value $b$ satisfies $|b|^2\ge4|\Re b|$.
Indeed for $b=2(u+\mathrm i v)$ the integers $u,v$
have the same parity and $u^2+v^2\ge2|u|$.
The two moments in Lemma~\ref{lem:octmultiquartervalue}
now contradict one another.
\end{proof}
\section{Compressions on the three regular groups}
\label{sec:octmultiquartergram}

Use Proposition~\ref{prop:octmultiquartervalue}.
Call the off-induction groups $A,B,C'$ with
$n_A=0$, $n_B=n_{C'}=4$.
Use $I$ for the induction group and $C$ for the local
Weyl matrix. In each group take the signed basis at
the representative and its translates, as in
Section~\ref{sec:octmultiquarterequal}.
Write $e^J_g$ for these vectors, $g\in G$, and put
\[
     e_i(J)=8^{-1/2}\sum_g\chi_i(g)e^J_g,
                   \qquad i=2,6,3,7 .
\]
Write $x_i(J)$ for the local entries in
Section~\ref{sec:octmultiquartermatch}, with
$x_i(I)=X_i$, in units of $1/32$.
The check below verifies on every input triple that
$x_i(B)\ne x_i(C')$ for at least one of the four $i$.
In particular no orbit is repeated. The diagonal
permutations on these signed bases act by ordinary
translations, since the kernel of the binary action
fixes all positions and signs. Indeed the four columns
$t_i$ distinguish the eight signed translates in each
group and the $x_i$ are equivariant.

\subsection{The compressed involution}

Write $M=4V$ and $H=\{0,1,4,5\}$. In the two signs
of $D=D_2(5)$ use the normalized pair vectors
\[
              (e^J_g\pm e^J_{g+2})/\sqrt2 ,
                         \qquad g\in H.
\]
For $M$ the blocks from $g$ to zero are symmetric integral
matrices $H^\pm_g$, since $M$ commutes with all translations
and each translation is involutive on these orbits.
Their entries agree modulo two by the pair formula.
For the minus sign,
\[
 H^-_g=\begin{pmatrix}
     2a&2a&2a&2a\\
     2a&2a&-2a&-2a\\
     2a&-2a&h_g&-h_g\\
     2a&-2a&-h_g&h_g
 \end{pmatrix},
                \qquad a=\mathbf1_{g=0}.
\]
Indeed use $M e^I_0$ and Corollary~\ref{cor:octmultiquarterequal}.
The sum of the last two columns follows from
$V(r-a')=d-a'$ for the restriction $a'$ of $r$ to
group $A$. Put $l_i=\sum_{g\in H}\chi_i(g) h_g$.
The compression on the four $e_i(J)$ is the same
matrix with $a=1,h_g=l_i$, denoted by $M_i$.
Hence $|l_i|\le2$ by the norm on the difference
of the last two vectors. In particular
$\sum_{g\in H} h_g^2\le4$.

In fact $|h_0|\le1$. If $h_0=-2$ the difference
of the last two pair vectors at zero lies in the
$-1$ eigenspace of $V$. Its $C$-image vanishes
on induction, contrary to the distinction of
the two groups by their active $x_i$.
If $h_0=2$ this difference is fixed.
Writing $b=e^B_0-e^B_2$ we get $V(d+b)=d+b$.
But at a primitive pair of quarters the argument
of Corollary~\ref{cor:octmultiquarterequal} rules
out $b$ in exactly the same way as $b'$ there.

\subsection{Signs of the Weyl form}

Write $A_i$ for the compression to the same four vectors
of $\sqrt8 C/\omega_d$, where $d$ is the conductor of $i$.
As in Section~\ref{sec:octmulticlose} the form on the
full diagonal type at twist one vanishes on the
negative space of $V$ and is a self-adjoint contraction
on the positive space. Hence
\begin{equation}\label{eq:quartergramform}
                4I+M_i\pm8A_i\succeq0 .
\end{equation}
The first row of $A_i$ is $x_i(J)/32$.

For $Y,Z$ in $B,C'$ we have
\[
                   32 C_{Y,Z}\equiv1\pmod{\pi^2}.
\]
In fact put $f(L)=C_{Y,L}/c_L$.
As in Section~\ref{sec:octmultiquarterequal},
$64c_Y,64c_Z,128c_0$ are one modulo $\pi^2$.
Hence $f(A_0)=c_Y/c_0\equiv2\bmod\pi^6$.
On induction $f(L)-f(A_0)$ has valuation
at least $5/2$, by the ratios of
Proposition~\ref{prop:octmultiquarterfour}
and $v_2(c_Y/c_0)=1$.
The entries used here lie in $\Q(\zeta_8)$ by the
local Galois formula, since the dyadic action on
these groups factors through parameters modulo eight.
The same formula gives $f(DL)-2=\sigma_5(f(L)-2)$.
Apply Lemma~\ref{lem:octmultiquarterfour} to $f-2$.
Thus $f(Z)\equiv2\bmod\pi^6$, which gives the claim
after multiplication by $32c_Z$.

Consequently the last two by two blocks of $2A_i$ are
integral and agree modulo two within each pair of
indices $2,6$ and $3,7$.
Indeed write $32 C_{Y,Z}$ on the two cosets of the
dyadic action in the power basis of $\zeta_8$.
On each coset the coefficients $b,d'$ of
$\zeta_8,\zeta_8^3$ have the same parity.
Taking the four signed translates on this coset
contributes $(b-d')/2$ or $\pm(b+d')/2$ to $2A_i$,
with the two signs at five adding or subtracting
the contribution of the second coset.
These coefficients are integral away from two by
Theorem~\ref{thm:localintegral}.

\subsection{Linear tests on a row}

For $k\ne0$ take either the first or the third
power-basis coordinate of
$(\lambda_k-\chi_4(k))/2$ on the four positions
at $g$ to give a vector $u$. Here the first
coordinate is the constant coefficient.
Use either of the two remaining coordinates for $v$.
The entries of $M\operatorname{diag}(\lambda_k-\chi_4(k))M$
are zero modulo sixteen by local rotation integrality.
In particular at rows $A,B,C'$ over zero and column
$e^I_g$ we get
\[
           H^-_g u\equiv0\pmod8,\qquad
       4a v_I+\sum_{Z\ne I} H^+_g(B,Z)v_Z\equiv0\pmod8 .
\]
The first congruence is used on its last three rows,
the second on row $B$ only. Indeed the coefficients
on the pair in $I$ are $3,1$ in $M e^I_g$.
For the other groups they are $1,-1$.
To test the second congruence try all triples of
the prescribed parities of squared norm at most
$28-4a-2h_g^2$. This bound follows by summing the
squares in the corresponding three pairs on
row $e^B_0$ of $M$. The induction pair already
accounts for squared norm two.
The last two entries need never take the value $-5$.
Indeed either occurrence forces $|h_g|=1$ and $a=0$,
with the other entries $0$ and $\pm1$. Simultaneous
negation then preserves the congruence and the bound.

\begin{proposition}\label{prop:octmultiquartergram}
At denominator four at most $1556$ lifts can occur,
on $13$ projections and six orders.
Two indices, one in $\{2,6\}$ and one in $\{3,7\}$,
have $x_i(B)=-x_i(C')=\pm16$ and $X_i=0$.
The other two have $x_i(B)=x_i(C')=0$.
Writing the two indices of the first kind first
and then the two others, in each case taking the
one from $\{2,6\}$ first, the $l_i$ have the
following possibilities. The counts allow overlaps.
\[
\begin{array}{c|c|r}
  \text{bit}&(l_i)&\text{lifts}\\\hline
0&(2,2,-2,-2)&1556\\
1&(2,2,0,0)&1556\\
2&(2,2,-2,2)&1556\\
3&(2,2,2,-2)&1556\\
4&(1,1,1,1)&196
\end{array}
\]
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiquartergram.cc}{\nolinkurl{checks/octmultiquartergram.cc}} on
the $3284$ lifts from
Proposition~\ref{prop:octmultiquartervalue}.
Try the integral tuples $(h_g)$ under the bounds above.
For each type enumerate the last two by two block of
$2A_i$ with entries from $-2$ to $2$ and apply
\eqref{eq:quartergramform} by principal minors on
$I,B,C'$. Keep the parity agreement of the blocks
and the row tests. Of the $3028704$
matches on $(0,4,4)$ we retain $528864$, counting
each just once if it passes with several tuples.
\end{proof}
\section{Saturation for the two opposite entries}
\label{sec:octmultiquarterfull}

Keep the notation of Section~\ref{sec:octmultiquartergram}.
Call the two indices with $x_i(B)=-x_i(C')\ne0$ special.

\begin{lemma}\label{lem:octmultiquarterfull}
The last two by two block of $A_i$ vanishes for every $i$,
and bit four in Proposition~\ref{prop:octmultiquartergram}
is excluded.
\end{lemma}

\begin{proof}
Each of the last two by two blocks of $2A_i$ has entries
in $\{0,1,-1\}$. Indeed, for $P_i=(I+M_i/4)/2$ the
bounds $-P_i\le A_i\le P_i$ give the entry bound
$\sqrt{(P_i)_{JJ}(P_i)_{KK}}\le3/4$ on $A_i$.
For a special index the off-diagonal entry of this
block is zero. This follows from the three by three
minor test in Section~\ref{sec:octmultiquartergram}.
Explicitly, write $b=x_i(B)/16$ and the block of
$2A_i$ as $(k,r;r,m)$. For $b=1$ the possible triples
$(k,r,m)$ are $(1,0,-1)$ at $l_i=1$, and
$\{0,1\}\times\{0\}\times\{0,-1\}$ at $l_i=2$.
These lists follow by substituting the $27$ triples
in \eqref{eq:quartergramform} on $I,B,C'$.
Negate them for $b=-1$. Parity within the pairs
$2,6$ and $3,7$ now gives $r=0$ on every index.

Choose $Y=e^B_0$ or $e^{C'}_0$ and put
$f(Z)=C_{Y,Z}/c_Z$, using signed entries.
For $Z=e_g^J$, write $a_J=n_J/4$ with $a_I=0$ and set
\[
        u_Z=2^{7-a_J}c_Z,\qquad z_Z=2^{6-a_J}C_{Y,Z},
                    \qquad f(Z)/2=z_Z/u_Z.
\]
Both $u_Z,z_Z$ are one modulo $\pi^2$ by the same
ratio argument as for $32C_{Y,Z}$ in
Section~\ref{sec:octmultiquartergram}, now allowing
$Z$ in all four groups. For $g\in H$ the coefficient
of $\zeta_8$ in $z_Z$ is
\[
        b_J(g)=2^{1-a_J}
                \sum_i\epsilon_i\chi_i(g) (A_i)_{Y,J},
           \qquad \epsilon_i\in\{1,-1\}.
\]
Indeed invert the four signs on the part negated by
$D$ and use $\omega_d/(8\sqrt8)=\omega_d\sqrt2/32$.
The corresponding coefficient of $u_Z$ has an extra
factor two and uses the first row in place of $Y$.
It is even in every group since precisely two
indices are special. This holds also for the coefficient
of $\zeta_8^3$, obtained up to sign by translating $g$
by one, corresponding to dyadic complex conjugation.

In group $I$, $b_I(g)$ is even since there are two
special indices. In group $A$ it is even too. Indeed
the relation
\[
              (A_i)_{Y,I}=(A_i)_{Y,A}+
                   (A_i)_{Y,B}+(A_i)_{Y,C'}
\]
follows from vanishing on $D_i$ and the parities
of the last two terms after doubling agree within
each pair of indices. Of the two other groups,
the one not containing $Y$ has $b_J=0$.

Apply the parity of Section~\ref{sec:octmultiquarterequal}
to $f$, now using the column of $M$ at $A_g$ instead
of $A_0$. The two members of each pair give opposite
odd coefficients by the local Galois formula at five.
Modulo two, $z_Z/u_Z\equiv z_Z-(u_Z-1)$.
Thus the remaining $b_J(g)$ is even as well, for
all four $g$. In particular all odd-power coefficients
of $f(Z)/2$ are even.

For $Y=e^B_0$, the numbers $b_B(g)$ are the sign
transform of $\epsilon_i k_i/2$, with $k_i$ the
first diagonal entry of the last block of $2A_i$.
Within each of the two index pairs the $k_i$ vanish
together or both have absolute value one.
A single nonzero pair would make some $b_B(g)$ odd.
For a nonspecial index with $l_i\le0$ we have $k_i=0$,
since otherwise one sign in \eqref{eq:quartergramform}
has nonpositive diagonal at $B$ and nonzero entry
between $I$ and $B$. Such an index exists in each of
the first four rows of the table. Thus all $k_i$ vanish
in these rows, and likewise the second diagonal entries
by taking $Y=e^{C'}_0$.

In the last row, still using $Y=e^B_0$, all four
$k_i$ have absolute value one and $h_0=1$.
Consequently $\sum_{g\in H} b_B(g)^2=4$, so exactly one
$g$ has $b_B(g)=\pm2$. On this translate the coefficient
of $\zeta_8^3$ in $z_Z$ vanishes.

For elements with both odd coefficients even write
$L$ for half the sum of these coefficients. On units
one modulo $\pi^2$ with this property, $L$ is additive
modulo two under multiplication. This follows by writing
each as $a+2\zeta_8 b$ with $a,b\in\Z_2[\mathrm i]$
and $a\equiv1\bmod(1+\mathrm i)$.
Put $v_J=L(f(e_g^J)/2)$. The odd coefficients of
$u_Z$ in groups $B,C'$ are opposite, and those of
$z_Z$ vanish in $C'$. Hence $v_B-v_{C'}$ is odd.

But $M\operatorname{diag}(f)M$ is zero modulo sixteen.
Taking the sum of the odd coefficients at row $e_g^B$
and column $e_g^I$ gives as in
Section~\ref{sec:octmultiquartergram}
\[
       4 v_I +\sum_{J\ne I} H^+_0(B,J)v_J\equiv0\pmod4 .
\]
The entries of $H^+_0$ have the same parities as those
of $H^-_0$. This gives $v_B\equiv v_{C'}\bmod2$,
a contradiction.
\end{proof}

\subsection{Consequences on the odd coordinates}

Let $W_i^J=\sqrt8\,e_i(J)$ and put
\[
       s_i=W_i^I+W_i^A,\qquad q_i=W_i^B-W_i^{C'}.
\]
Write $P$ for projection to dyadic twist one.
On a special index the full operator
$P\sqrt8 C/\omega_d$ exchanges $s_i,q_i$ with
sign $x_i(B)/16$. Indeed Lemma~\ref{lem:octmultiquarterfull}
and the relation from $D_i$ give this on the four by
four compression, and equality of norms gives it
on the full space. On another index we have
$X_i\in\{0,16,-16\}$ by the first diagonal in
\eqref{eq:quartergramform} and the grid of that test.
If $X_i\ne0$, the same argument shows the full operator
takes $s_i$ to $(X_i/16)s_i$.
If $l_i=-2$, then $Vq_i=-q_i$ by equality of norms,
so $PCq_i=0$.

Use $O=S_*$ for the Weyl operator away from two.
It commutes with $P$ and is integral at two.
At the vacuum we have
\[
                 (OW_i^J)_0\equiv\mathbf1_{J=I}\pmod2.
\]
Indeed removing all character signs gives the same
value modulo two. The resulting sum is the sum on
induction evaluated at the representative of $J$,
by symmetry and commuting each diagonal through $O$
to give the inverse signed permutation. This uses the
fact that the signed translates in the four groups
are indexed by binary parameters. The induction sum
is fixed by $O$.

Put $a=2,10,6,30$ according as $i=2,6,3,7$,
and use $J_i$ for four times the coefficient of
$\sqrt a$. Write $\alpha_I=\beta$.
The vacuum entry of $\sqrt8 S W_i^J/\omega_d$ is
\[
                    \frac{\sqrt{a/2}}{\omega_d}
                              \frac{J_i(\alpha_J)}{16}.
\]
The first factor is a dyadic unit. Write
$u_i=J_i(\beta+\alpha_A)$,
$v_i=J_i(\alpha_B-\alpha_{C'})$.
Applying $O$ to the preceding equalities gives
\[
\begin{array}{c|c}
 \text{condition}&\text{restriction modulo }32\\\hline
 \text{special}& u_i=0,\quad v_i=16\\
 X_i\ne0 &u_i=16\\
 l_i=-2&v_i=0
\end{array}
\]
with the last equality also exact.

\begin{proposition}\label{prop:octmultiquarterfull}
Only the special pairs $2,3$ and $6,7$ are possible.
There are at most $704$ denominator-four lifts,
on six projections and three orders.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultiquarterfull.cc}{\nolinkurl{checks/octmultiquarterfull.cc}} to
replay the matches of
Section~\ref{sec:octmultiquartergram}, discarding bit
four. In the matching of projective classes keep the
odd coefficients of $\sqrt5\delta\alpha_J$ modulo
$32$ for $J=B,C'$. These are available because the
normalized classes of
Section~\ref{sec:octmultiquartermatch} use precision
sixteen with $n=4$. The coefficients of
$\sqrt5\delta\beta$ are available modulo sixteen.
Here $\delta$ is the common sign, irrelevant to the
three congruences.
Use \eqref{eq:quartermatchodd} to compute
$u_i=J_i(2\beta-\alpha_B-\alpha_{C'})$, so these
precisions suffice. Convert back by multiplication
by $\sqrt5/5$. The check retains $247296$ of the
$528864$ matches, and verifies the assertion on
special pairs. Each of bits zero through three
retains the same $704$ lifts.
\end{proof}
\section{Doubling the three inactive columns}
\label{sec:octmultiquarterdouble}

\begin{proposition}\label{prop:octmultiquarterdouble}
The denominator four of
Proposition~\ref{prop:octmultiquarterfull} is impossible.
\end{proposition}

\begin{proof}
Keep the groups $I,A,B,C'$ and $H=\{0,1,4,5\}$.
Write $Z_J=e_0^J$ for a signed representative,
$D=D_2(5)$, $M=4V$, $\zeta=\zeta_8$, and
$\varpi=1+\mathrm i$. Put
\[
          u_J=2^{7-a_J}c_{Z_J},
       \qquad a_I=a_A=0,\qquad a_B=a_{C'}=1.
\]
All $u_J$ are one modulo two. Indeed in
$u_J=a+\zeta b$, with $a,b\in\Z_2[\mathrm i]$,
we have $b$ even by the proof of
Lemma~\ref{lem:octmultiquarterfull}.
Moreover $\overline u_J/u_J\equiv1\bmod\pi^6$
by Proposition~\ref{prop:octmultiquarterfour}.
Since $\overline{\zeta b}-\zeta b$ is divisible
by $2\varpi$, the imaginary coefficient of $a$
is even, proving the assertion.
For $J=B,C'$ we have more precisely
$b\in\{2,-2,2\mathrm i,-2\mathrm i\}$,
by the formula there with one special index in each pair.

\subsection{The positive pair entries}

Use the three local character functions specified below.
For each, take $v_J$ to be the odd part of $f(Z_J)/2$,
that is, the sum of the terms at $\zeta,\zeta^3$.
These entries are integral at two.
At $DZ_J$ their negatives occur by the local
Galois formula. All entries used on the support of
$M e_0^I$ lie in $\Q(\zeta)$, since the dyadic
diagonals there act through parameters modulo eight.

Write $a_g=\mathbf1_{g=0}$ here for $g\in H$.
The row $e_g^L$, $L\ne I$, and column $e_0^I$
of $M\operatorname{diag}(f)M$ give
\begin{equation}\label{eq:quarterdouble}
        4a_g v_I+\sum_{J\ne I}H^+_g(L,J)v_J
                              \equiv0\pmod8 .
\end{equation}
Indeed take odd parts in the congruence modulo
sixteen and divide by two, as in
Section~\ref{sec:octmultiquartergram}.

First take $f=\lambda_1-1$. The coefficient of
$\zeta$ in $v_J$ is even on $I,A$ and odd on
$B,C'$ by Section~\ref{sec:octmultiquarterequal}.

Next take $f(Z)=C_{Z,T}/c_Z$ for a primitive
position $T$ with two quarter entries, which exists
by Proposition~\ref{prop:octmultiquartercoset}.
Then $c_T=\xi/32$ for an odd power $\xi$ of
$\zeta$. Write
\[
            C_{Z_J,T}/c_T=b_J+\zeta d_J
                         \qquad (b_J,d_J\in\Z_2[\mathrm i]).
\]
Here $b_J$ is exactly the value in
Lemma~\ref{lem:octmultiquartervalue}, since
$\sigma_5 c_T=-c_T$. We have
\[
      b_I=1,\qquad b_A=-1,\qquad b_B+b_{C'}=-2 .
\]
Indeed the negative pair at $I$ plus that at $A$
is fixed by $V$, and the difference of those two
pairs is carried to the sum of the ones at $B,C'$
by Corollary~\ref{cor:octmultiquarterequal}.
Apply $C$ and evaluate at $T$.
For $B,C'$ we have $b_J,d_J\in\varpi\Z_2[\mathrm i]$.
In fact $f(Z_J)=2\xi(b_J+\zeta d_J)/u_J$ has
valuation at least $3/2$ by the proof of
Lemma~\ref{lem:octmultiquarterunit}. A sum
$b+\zeta d$ of valuation at least $1/2$ has
both coefficients divisible by $\varpi$, as follows
also by squaring modulo two.

Taking odd parts in
$f(Z_J)/2=2^{1-a_J}\xi(b_J+\zeta d_J)/u_J$
therefore gives
\begin{equation}\label{eq:quarterdoublequarter}
 v_I\equiv2\xi,\quad v_A\equiv-2\xi,\quad
 v_B+v_{C'}\equiv-2\xi\pmod{2\varpi},
       \qquad v_B,v_{C'}\in\varpi\Z_2[\zeta].
\end{equation}
In particular $h_0$ cannot be one. Otherwise
$H^+_0(B,A)$ is even and the last two entries
of that row are odd, by the parities of $H^-_0$,
contradicting \eqref{eq:quarterdouble} modulo
$2\varpi$.

Only bit zero of Proposition~\ref{prop:octmultiquartergram}
remains, since $h_0=\sum_i l_i/4$.
The $l_i$ are now all $\pm2$. Thus there is no
contribution outside our four groups to the $M$-images
of their negative pairs. Indeed $M_i^2=16I$
so the compression gives the full norm.
All $H^-_g$ are even by the special pairs in
Proposition~\ref{prop:octmultiquarterfull}, since
$h_g$ is supported on $4$ with value $\pm2$.
Put $K_g=H^+_g/2$, which is integral.

After division of \eqref{eq:quarterdouble} by two,
the first test function gives
$K_g(L,B)\equiv K_g(L,C')\bmod2$.
Using \eqref{eq:quarterdoublequarter} in the same
congruence modulo $2\varpi$ shows that $K_g(L,A)$
also has this parity.

For the last test use
\[
           f(Z)=(C_{Z_B,Z}-C_{e^B_1,Z})/c_Z.
\]
Write $z_J=2^{6-a_J}C_{Z_B,Z_J}$.
Then $f(Z_J)/2=(z_J-\overline z_J)/u_J$ by
dyadic complex conjugation. The odd parts of
$z_B,z_{C'}$ vanish by
Lemma~\ref{lem:octmultiquarterfull}. Those of
$z_I,z_A$ agree with the odd part of $u_B$,
by the relation there from $D_i$.
Thus
\[
       2\mid v_I,\qquad v_A\equiv2\varpi\zeta\pmod4,
                   \qquad v_B,v_{C'}\equiv0\pmod4 .
\]
Indeed division by $u_J$ is immaterial modulo
four on the even numerator, and the odd part
of $z_A$ is $2\zeta$ times a fourth root of unity.
Now \eqref{eq:quarterdouble} divided by two gives
$K_g(L,A)$ even. All three entries are therefore even.

In each such row of $H^+_g$ there can thus be at
most one nonzero entry among these three, necessarily
$\pm4$, by the norm bound. Returning to the first test
in \eqref{eq:quarterdouble}, neither $B$ nor $C'$
can give such an entry. Those columns also vanish in
row $I$ by the induction columns of $M$. By symmetry
the corresponding rows vanish as well.

\subsection{Two external vectors}

For $J=A,B,C'$ let $y_J$ denote the projection
of $MZ_J$ outside the four groups. This is an
integral vector, and is the same for $MDZ_J$
by the full norms on the negative pairs.
In particular
\[
             y_J=2V(Z_J+DZ_J)\qquad(J=B,C')
\]
by the vanishing just proved. Thus $y_B,y_{C'}$
are orthogonal of squared norm eight.
Projecting the same test column outside gives
\[
          y_A v_A+y_B v_B+y_{C'}v_{C'}\equiv0\pmod4
\]
since each pair contributes twice. The last test
shows that $y_A$ is even. Then the first test,
using the coefficient of $\zeta$, gives
$y_B\equiv\pm y_{C'}\bmod4$.
Return to the second test. Modulo $2\varpi$
the term from $A$ vanishes. Either the sum or
the difference of $v_B,v_{C'}$ is $-2\xi$ modulo
$2\varpi$, with both choices giving the same
residue by \eqref{eq:quarterdoublequarter}.
Thus $y_B$ and $y_{C'}$ are even as well.

A sum or difference of the two vectors has all
entries divisible by four and squared norm sixteen,
so it has just one nonzero entry of absolute value
four. Its inner product with each vector has
absolute value eight. Since the vectors are even, each has a
signed two there and a second signed two elsewhere,
and the other sum or difference also has just one
nonzero entry.

Thus there are two labels $Y_\pm$ with
\begin{equation}\label{eq:quarterdoublene}
       V e_{Y_\pm}=\epsilon_\pm(Z_B+DZ_B\pm(Z_{C'}+DZ_{C'}))/2 ,
\end{equation}
where $\epsilon_\pm$ are signs.
Since $VCe_0=Ce_0$, their $c$ entries must be
the corresponding combinations of the $c$ entries,
and both nonzero on the vacuum block.

Furthermore
\begin{equation}\label{eq:quarterdoubleone}
               \lambda_1(Y_+)\equiv\lambda_1(Y_-)
                                        \pmod4 .
\end{equation}
To see this, denote by $a_{J,g}$ the even part of
$\lambda_1$ at $e^J_g$, for $g\in H$.
We have $a_{J,g}\equiv1\bmod4$. In fact the scaled
$c$ there is one modulo two, first at $g=0$ by the
argument above and then by the ratios $\lambda_g$.
Taking the even part of $\overline c/c-1$ therefore
gives divisibility by four. The row equations on
$H^-$ in Section~\ref{sec:octmultiquartergram}
give
\[
      a_{I,0}\equiv a_{A,0},\qquad
      a_{B,4}\equiv a_{C',4}\pmod8
\]
using $h_0=0$, $h_4=\pm2$.
Take the $(Z_B,Z_{C'})$ entry of
$M\operatorname{diag}(\lambda_1)M$ modulo sixteen.
On the four groups the two $M$ columns consist
of negative pairs, the same on $I,A$ at zero and
opposite on $B,C'$ at four, with all coefficients
of absolute value one. The contribution is
$2(a_{I,0}+a_{A,0}-a_{B,4}-a_{C',4})$, zero modulo
sixteen. Outside the four groups the contribution is
$4(\lambda_1(Y_+)-\lambda_1(Y_-))$,
giving \eqref{eq:quarterdoubleone}.

\subsection{The additional norm cost}

Now use the other three nonconstant indices
$i=1,5,4$ with conductors $12,60,5$.
Define $e_i(J)$ as before on our four groups.
The two vectors $V e_i(B),V e_i(C')$ are orthonormal,
supported outside these groups by the positive
pair calculation. They are supported on dyadic
twist one. Indeed the matrix identity modulo
sixteen is $T_2 V=V D_2(9) T_2^9$ there, and
the diagonal of parameter nine fixes our groups.
Moreover $VCe_i(I)=Ce_i(I)$, so these two
vectors give exactly the same contributions as
$e_i(B),e_i(C')$ to the squared norm of
$PCe_i(I)$. By Bessel's inequality this doubles
the last two terms in the corresponding tests of
Section~\ref{sec:octmultitwins}.

In detail, put
\[
    N_i=x_i(I)^2+x_i(A)^2+2x_i(B)^2+2x_i(C')^2
\]
on scale $32$ for the $x_i$.
The bounds are $N_i\le32^2(1-b_d)$ at $d=12,60$
and $N_4\le32^2(t+r)/2$ at five.
Use \rankfile{checks/octmultiquarterdouble.cc}{\nolinkurl{checks/octmultiquarterdouble.cc}}
on the $247296$ matches of
Section~\ref{sec:octmultiquarterfull}.
After doubling, $31104$ pass these bounds. In
\eqref{eq:quarterdoublene}, apart from signs,
$512c_{Y_\pm}$ are
\[
         w_B\pm w_{C'},\qquad
         w_J=2x_4(J)+\mathrm i(x_1(J)+x_5(J)).
\]
This follows by taking the even part of $C_{0,Z_J}$
with the three indicated characters. Only $576$
matches give both numbers nonzero. In every one,
one number is real and the other purely imaginary.
Thus $\lambda_1=\overline c/c$ takes the two
opposite values $1,-1$, contrary to
\eqref{eq:quarterdoubleone}.
\end{proof}
\section{Two pieces of the Weyl column}
\label{sec:octmultisevenpieces}

\begin{proposition}\label{prop:octmultisevenpieces}
The remaining $192$ lifts with $m=1$ of
Section~\ref{sec:octmultisevenpeak} are impossible.
Thus at most $6614$ lifts of
Proposition~\ref{prop:octmultisevenhigh} can occur,
on $51$ projections, $35$ orders and $32$ lattices $E$.
\end{proposition}

Here the profile on scale $32$ is
\[
 (0,0,0,24,0,0,8,0,-6,28,0,-16,8,8,0,0,0).
\]
Repetition of the check in
Section~\ref{sec:octmultisevencontact} on the $192$
systems for one lattice $E'$ shows that $\mathcal T_2$
cannot meet induction at three. There are $96$ matches
at the last linear test, none passing.
Put
\[
  e=W_2/\sqrt8,\quad U=\mathcal T_2/\sqrt8,\quad
  X=\sqrt8\, PC e,\quad \Phi=\sqrt8\,P P_* S e,
\]
where $P,P_*$ select dyadic and odd twist one respectively.
Thus $Ve=(U-e)/2$, $\|U\|^2=3$. We have
$\|X\|^2=1/4$, $V X=X$ and $X$ vanishes on induction.
Use the normalized first-level compression as
in Section~\ref{sec:octmultihalfjoint}. Indeed $V$ fixes $C e$ and commutes with $P$ on this
diagonal type by the upper unipotent identity used below.

\subsection{Four angular inequalities}

Use \eqref{eq:mbrays} at eight. Write $\sigma$ for
the first dyadic coordinate, $1,-1$ on the first mass
and zero on the second. Put $p'$ equal to the first
entry of a ray before dividing by $\sqrt8$. We use
\[
 \Delta=\langle X,S_3 e\rangle=\mathbb E(\sigma j'),\quad
 P_0=\langle e,\Phi\rangle=\mathbb E p',\quad
 C_0=\langle X,\Phi\rangle=\mathbb E(\sigma p'),\quad
 \|\Phi\|^2\le B=\mathbb E(p')^2 .
\]
Indeed the same resolution applies to all these quantities
by Section~\ref{sec:octmultihalfjoint}, with
$\mathbb E(p')^2$ denoting the expectation of the square.
In particular $V\Phi=\Phi$.

The estimates we need are
\begin{equation}\label{eq:octmultisevenpieces}
  \ell_8>1.169,\qquad -.10<\Delta<-.07,\qquad
       -1.2 P_0+1.44 C_0-B>.162 .
\end{equation}
After the first bound we can require mass $H\ge9/16$
at the ray with second dyadic coordinate $-2$, $j'=u=1$.
Indeed on either high phase $5/2-q_k<.329$.
As in Lemma~\ref{lem:octmultisevenhigh}, at most one
position on $v$ can differ from $s=v$, $t=0$, and then
$|v|=1/2$. The position costs $1/6$ or more and
nonzero $t$ would cost at least $1/3$ on two positions.
Thus at least $9/4$ of the squared norm on each high
phase is fixed by all odd groups. The high phases
together give the negative dyadic sign of the
second mass, by $[\kappa]D_2=K_2$ in
Section~\ref{sec:octmultisevenpeak}. The fixed part
has mass at least $4\cdot2\cdot(9/4)/32=9/16$,
using $C D_2=\sqrt2 v$ and $D_2/(2\sqrt8)$ for
the negative $V$ projection of $e$.

The verification of \eqref{eq:octmultisevenpieces} uses
\rankfile{checks/octmultisevenpieces.py}{\nolinkurl{checks/octmultisevenpieces.py}}. The angular
coefficients are in \rankfile{checks/octmultisevenpieces.txt}{\nolinkurl{checks/octmultisevenpieces.txt}}.
Apply Section~\ref{sec:octmultisevenhigh} with
the four targets $\ell_8,-\Delta,\Delta,-1.2P_0+1.44C_0-B$.
After $g$ insert the nonnegative multiplier of
$9/16-H$, zero for the first test. The \rankfile{checks/octmultisevenpieces.txt}{data} begin with
target index and bound. Read the first angular coefficients
and lower endpoint as there. For a zero endpoint
the multiplier of $z_0$ is zero as well, giving a direct
contradiction. Otherwise use the second estimate as there.

\subsection{Partial supports}

Let $A$ be the support of $S_3 e$. It is stable under
the diagonals and is contained in the union of geometric
blocks at three meeting induction. Thus $U$ vanishes on $A$.
Write $X=X_A+X_B$ for the restrictions to $A$ and
its complement. Both are nonzero, since
\[
    \langle X_A,S_3 e\rangle=\Delta,\qquad
    \langle X_B,S_3 U\rangle=3\Delta .
\]
Indeed $S_3 U$ vanishes on $A$, and $V$ commutes
with $S_3$. Also $X_A,X_B$ are orthogonal to $e,U$.

We record the short row test used here, with $x_i$ indexed
in binary. Use \rankfile{checks/octmultisevenpieces.cc}{\nolinkurl{checks/octmultisevenpieces.cc}}
with C++17 and assertions. On the row system of
Section~\ref{sec:octmultisevencontact} impose
$\mathcal T_2(Y)=0$ and project onto $x$.
Use the same signed stabilizer masks allowing $\chi_2$,
with group size $s$ and all disallowed modes zero.
Here a group can be taken from the orbit of the actual
label under the diagonals, as in
Section~\ref{sec:octmultihalfjoint}. In particular the
global column has modes in the mask. Use the individual
square bounds on $x$, and at $128c_Y$ require equal
valuations $n<28$ in powers of the uniformizer on all
translates, by Lemmas~\ref{lem:localadjoint} and
\ref{lem:localentry}. For $0<s x_2^2<2048$ we always
have $s x_2^2=1024$, as follows.
Put $\lambda_h(Y)=C_{Y,A_h}/c_Y$ as before, and write
$\lambda^*$ for the tuple with entries one for $h<4$
and $\mathrm i$ otherwise.
\[
\begin{array}{c|c|c|c|c}
 s & n &\text{mask as a set}&
    \lambda(Y)\equiv\lambda^*\bmod2&
             \text{rows with }x_2>0\\ \hline
 4&0&\{2,3,4,5\}&\text{no}&24192\\
 1&10&\{2\}&\text{no}&192\\
 4&10&\{2,3,6,7\}&\text{yes}&768
\end{array}
\]
In the last line $|x_i|=16$ on all four modes.
The first line cannot meet induction at three. Indeed
on its mask the projective unit section of
Section~\ref{sec:octmultisevencontact}, using only
the global class test, never gives the induction code
$162$ at three. Finally, if two groups from the last line
occur, subtract their combined cost $2048$ on each
of their four modes. No row remains with
$\lambda(Y)\equiv\lambda^*$, $x_2=0$ and
$\mathcal T_2(Y)=\mathcal T_7(Y)=0$ on any mask
allowing $\chi_2$.

The full budget is $2048$ since
$X_Y=x_2(Y)/(32\sqrt8)$. Thus $X_A$ is a single group
of the second or third type, and
$\|X_A\|^2=\|X_B\|^2=1/8$.

\subsection{The two possibilities}

For the second type let $Y$ be this single label.
Its signed orbit gives
\[
    p_Y=\pm1/(16\sqrt2\,m'),\qquad
    \Delta=\pm(S_3)_{Y,0}
\]
for a positive odd integer $m'$. Indeed $p_Y$ has type
$\chi_2$ and valuation $-9/2$ at two, and $1/p_Y$
is integral. The entry formula follows by the same
diagonal type on the row of $S_3$ and $X_A(Y)=\pm1/\sqrt8$.
This entry is rational by Lemma~\ref{lem:localcolumns}.
Its denominator divides the three-part of $m'$, by
the character argument at $Y$ of
Lemma~\ref{lem:octmultisevenhigh}. Hence $27\mid m'$
by \eqref{eq:octmultisevenpieces}. We obtain
\[
 |\langle X_A,\Phi\rangle|=\sqrt8\,|p_Y|\le1/216 .
\]
Since $\langle U,\Phi\rangle=3P_0$, projection onto
$e,U,X_B$ gives
\[
 B\ge4P_0^2+8\langle X_B,\Phi\rangle^2
 \ge -1.2P_0+1.44 C_0-4(.15)^2-8(.09)^2-1.44/216 .
\]
This contradicts the last bound of
\eqref{eq:octmultisevenpieces}.

Suppose then $X_A$ has the third type. If no position
of $X_B$ has $\lambda\equiv\lambda^*$, the supports of
$V X_A,V X_B$ are disjoint by
Lemma~\ref{lem:octmulticoordinate}. Hence $V X_A$
is supported on $X$ by $V X=X$.
If any position there on $X_B$ has
$\lambda\equiv\lambda^*$, its two $\mathcal T$ entries
are zero, since on their supports the ratios are one
modulo two. The row table forces this position to be in
another group of the third type, exhausting $X_B$.
Now every position of $V X_A$ has
$\lambda\equiv\lambda^*$, by
Lemma~\ref{lem:octmulticoordinate}. Indeed for
$V_{Z,Y}\ne0$ with $Y$ on $X_A$, the identity
$X_Y=(VX)_Y$ supplies $Y'$ on $X$ with $V_{Y',Y}\ne0$.
Compare $Z,Y'$ in this column.

The column $V X_A$ is supported on $P$ and has
diagonal type $\chi_2$. Indeed $V$ commutes with
the diagonals, and moving the upper unipotent past
$V$ introduces only the diagonal at nine and an
upper parameter divisible by eight. Thus in the
second alternative the last row test forces $V X_A$
to be supported on $X$ as well. In this alternative
$X_A,X_B$ each have a single orbit. In the first
alternative $V X_A$ is a subvector of $X$, and where
it meets $X_A$ it contains this entire orbit.
Since the norms of the two pieces agree, in either
case $V X_A=X_A$ or $X_B$. Indeed in the single-orbit
case the span of the two pieces is invariant and $V$
fixes their sum. But
\[
    \langle V X_A,S_3 e\rangle
       =\langle X_A,S_3(U-e)/2\rangle=-\Delta/2 ,
\]
whereas the two possibilities give $\Delta$ or zero.
This proves Proposition~\ref{prop:octmultisevenpieces}.

\begin{corollary}\label{cor:octmultisevenpieces}
There are at most $19384$ signed lifts on $152$
projections for $66$ orders and $66$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenpieces} to the
first list of Corollary~\ref{cor:octmultisevenhigh}.
This gives $6614+4456+8314=19384$ lifts.
Count their images on the union.
\end{proof}
\section{A single label in the column at eight}
\label{sec:octmultisevenlastx}

\begin{proposition}\label{prop:octmultisevenlastx}
The $86$ lifts in Proposition~\ref{prop:octmultisevenpieces}
with zero first three losses and
$(B_2,B_3,B_6,B_7)=(3,1,0,2)$ are impossible.
At most $6528$ lifts can occur, on $43$ projections for $31$
orders and $27$ lattices $E$.
\end{proposition}

Keep the notation of Section~\ref{sec:octmultisevenpieces}.
The profiles on scale $32$ are
\[
 (0,0,0,24,8,0,16,0,r',v',0,-16,0,0,0,0,0)
 \quad\text{with}\quad
 (r',v')=(-6,28),(-6,32),(-10,32).
\]
Again $\mathcal T_2$ cannot meet induction at three.
Use Section~\ref{sec:octmultisevencontact} with
\rankfile{checks/octmultisevenlastx.cc}{\nolinkurl{checks/octmultisevenlastx.cc}}.
On $86$ systems for five lattices $E'$ there are $7652$
matches at the last linear test, none passing.

The estimates in these three cases are
\[
 -.10<\Delta<-.04,\qquad
 \begin{cases}
  -1.2P_0+1.44C_0-B>.162&\text{in the first two},\\
  .060<C_0<.115&\text{in the third}.
 \end{cases}
\]
Use \rankfile{checks/octmultisevenlastx.py}{\nolinkurl{checks/octmultisevenlastx.py}} with
\rankfile{checks/octmultisevenlastx.txt}{\nolinkurl{checks/octmultisevenlastx.txt}} as in
Section~\ref{sec:octmultisevenpieces}, prepending the
profile number and appending targets $C_0,-C_0$ as
numbers $5,6$. The multiplier of $9/16-H$ is zero
throughout.

As there, $X_A,X_B$ are both nonzero. The same partial
row test with $\mathcal T_2(Y)=0$ now gives only the
first two lines of the table, with $4480,86$ rows
respectively. The first line again cannot meet induction
at three, by the same unit test. Thus $X_A$ consists of
a single label of the second type and
$\|X_A\|^2=\|X_B\|^2=1/8$. The entry $\pm\Delta$
still requires $27\mid m'$, since $|\Delta|<1/10$.
Consequently $|\langle X_A,\Phi\rangle|\le1/216$.
The projection onto $e,U,X_B$ gives exactly the
contradiction in Section~\ref{sec:octmultisevenpieces}
for the first two profiles.

For the third, the $\mathcal T_2$ row test of
Section~\ref{sec:octmultisevencontact} gives
$s x_2^2\ge1024$ whenever $\mathcal T_2(Y)x_2(Y)\ne0$.
Such a group would exhaust $X_B$, hence give
$\langle U,X_B\rangle\ne0$, since the two vectors on
this orbit have the same diagonal type. This is impossible.
Moreover the first line of the partial row table does
not occur for this profile. Thus $X_B$ too consists of a
single label of the second type. We obtain
\[
    |\langle X_B,\Phi\rangle|=1/(8m'')
\]
for a positive odd integer $m''$. But this value lies
strictly between $1/24$ and $1/8$ by the bounds on $C_0$
and the contribution of $X_A$. This proves
Proposition~\ref{prop:octmultisevenlastx}.

\begin{corollary}\label{cor:octmultisevenlastx}
There are at most $19298$ signed lifts on $144$
projections for $63$ orders and $61$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenlastx} to the
first list of Corollary~\ref{cor:octmultisevenpieces}.
This gives $6528+4456+8314=19298$ lifts.
Count their images on the union.
\end{proof}
\section{The three parts of a short column}
\label{sec:octmultiquarterlink}

Use $I,\mathcal U,\pi,D$ as in
Section~\ref{sec:octmultiquarterfour}. Let $H=\{0,1,4,5\}$,
$N=8V$, and put $\epsilon_i=2-m_i$ for the four active
indices $i=2,6,3,7$ of \eqref{eq:octtwinsweights}.
Write $\lambda_h(Y)=C_{Y,A_h}/c_Y$.

\begin{proposition}\label{prop:octmultiquarterlink}
On all $4456$ lifts of Proposition~\ref{prop:octmultiquarterthird}
and for all $Y\in I\cup\mathcal U$,
\[
              \lambda_h(Y)\equiv\chi_4(h)\pmod{\pi^6}
                             \qquad(h\in G).
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:octmultiquarterfour} it suffices
to treat denominator eight. Denote the two coordinates of
Lemma~\ref{lem:octmultiquarterfour} on $\Z_2[\zeta_8]$ by
$L_0,L_1$, respectively. They sum the coefficients of
the even and the odd powers. Put
\[
    f_h=\lambda_h-\chi_4(h),\qquad
    u_{h,j}=L_j(f_h/2)\qquad(h\in H,\ j=0,1).
\]
Record the six parities at $h=1,4,5$ as a tuple.
The functions $f_h/2$ are integral on the components
meeting $I$ by Lemma~\ref{lem:octmulticoordinate}.
Their residues modulo $\pi^2$ determine and are determined
by these parities. Translation by $2$ acts trivially there.
Also $\lambda_2\equiv1\bmod\pi^6$ on $I\cup\mathcal U$
by Proposition~\ref{prop:octmultiquarterpropagate}.
Consequently zero tuple suffices for the assertion.

The tuples are constant under translation. Indeed parameters
$-1,5$ at two act by Galois automorphisms trivial modulo
$\pi^2$, and translate by $1,2$ respectively. For translation
by $4$ use
\[
 \lambda_h(4Y)=\lambda_{h+4}(Y)/\lambda_4(Y).
\]
Here and below we denote by $gY$ any such translate by $g$.
Modulo $\pi^2$ the residues of $f_h/2$ add under products
of ratios with the corresponding signs. Thus the residue
for $h=5$ is the sum of those for $1,4$, using translation
by $1$. This proves invariance also at $4$. The same
ratio formula deals with the kernel of the binary action.

\subsection{The unselected part}

Suppose a coordinate $u=u_{h,j}$ is odd somewhere.
Write $S$ for its odd set on $\mathcal U$ and
$\Omega=\mathcal U\setminus S$. By the proof of
Lemma~\ref{lem:octmultiquarterregular} the restrictions
to $S$ of the four columns $r_g$ for $g\in H$ have
squared norms sixteen and are mutually orthogonal.
Indeed at least one is nonzero and the diagonals give
the same norm for all four. Inverting the four signs in
\eqref{eq:octtwinsweights} gives
\[
 \langle r_g,t_i\rangle_S=8\chi_i(g),\qquad
 \|t_i|_S\|^2=16,\qquad\|t_i|_\Omega\|^2=8 .
\]
We show that $\Omega$ cannot contain a group of eight
on which all four $t_i$ are nonzero.

Use the integral vector $(W_0+W_i)/2$, whose image
under $4V$ is $L_i'=2W_0+\epsilon_i W_i+t_i$.
For $n_g=Ne'_g$ the integral conjugate of $2u^2$ gives
\begin{equation}\label{eq:octquarterlink}
                  \sum_Y n_g(Y)L_i'(Y)u(Y)^2\equiv0\pmod{16}.
\end{equation}
On $S$ we can replace $u^2$ by one. Indeed its difference
from one is divisible by eight and equal on consecutive
members of each $D$ orbit, since $u(DY)=(-1)^j u(Y)$.
The products $r_gt_i$ agree there and the orbits are even.
This gives eight modulo sixteen.

On $I$ the terms cancel modulo sixteen. In fact pair
$Y=A_a$ with $DY$, $a\in H$. The sum of their $n_g$
entries is divisible by eight, their $L_i'$ entries
are $2\pm\epsilon_i\chi_i(a)$, and $u$ is even.
Their combined contribution is therefore
$8n_g(Y)(u(Y)/2)^2$ modulo sixteen. The parities of
$n_g$ are constant by \eqref{eq:octtwinsweights}.
The sum of the four $u(Y)/2$ over $a\in H$ is even.
Indeed $\lambda_h(hY)=\lambda_h(Y)^{-1}$ and
\[
       f_h(hY)/2\equiv -f_h(Y)/2+
              2\chi_4(h)(f_h(Y)/2)^2\pmod4 .
\]
In each pair under translation by $h$, the sum of
the two $u/2$ modulo two is the coordinate of the square
on the right. This is the same on both pairs since the
tuple is constant.

If $\Omega$ contains the indicated group, this group
equals $\Omega$ by the norm eight on each $t_i$. All
four absolute entries there equal one. Thus $r_g$ has
constant parity there, by \eqref{eq:octtwinsweights}
and the even number of signs changing under each
translation. Pair under $D$ as before. Each pair
contributes $8r_gt_i(u/2)^2$ modulo sixteen. Again
the sum of $u/2$ on the four representatives is even,
by the same inverse calculation since the tuple is
constant on the group. This contradicts
\eqref{eq:octquarterlink}.

\subsection{The distinguished group}

Consequently every group of eight with all four entries
nonzero lies in $S$. Use the proof of
Lemma~\ref{lem:octmultiquarterregular} for this set.
We have signed pairs $d_g$ with
\[
             V(w_g+d_g)=r_g|_S/2,\qquad
             \langle d_g,r_h\rangle=-8B_{gh}.
\]
They are translates of $d_0$ by covariance. The kernel
of the binary action fixes the pair at $0$ and cannot
interchange its members, since composing with $D$ would
then give a stabilizer over $2$. Their union is therefore
one regular group $R$, of size eight. Put $a_i=t_i|_R$.
Summing the displayed equalities with signs $\chi_i(g)$
gives
\begin{equation}\label{eq:octquarterlinkV}
               V(W_i-\epsilon_i a_i)=t_i|_S .
\end{equation}
Indeed $\sum_{g\in H}\chi_i(g)r_g=2t_i$, and $B$
acts by $\epsilon_i/2$ on the corresponding signs.
Thus $\sum_g\chi_i(g)d_g$ has inner product
$-8\epsilon_i$ with $a_i$ and both have squared norm eight.

Two nonempty sets obtained from different coordinates must
coincide. Indeed both distinguished groups are contained
in the intersection by the unselected part argument.
If they are distinct they are disjoint, so the inner product
of the two right sides of \eqref{eq:octquarterlinkV} is at
least sixteen, whereas that of the inputs is eight.
Thus both groups coincide, giving identical sets by
\eqref{eq:octquarterlinkV}. There is therefore one nonzero
tuple throughout $S$, with the zero tuple on $\Omega$.

\subsection{The two mixed products}

Write $b_i'=t_i|_{S\setminus R}$ and $c_i'=t_i|_\Omega$.
Together with $a_i$ these are three disjoint parts of
squared norm eight. Write $x_i$ for the first rotation
column on mode $i$ in the row convention of
Section~\ref{sec:octmultitwins}, with $X_i$ on the
scale of $32$. On induction this column is $X_i W_i$.
It is fixed by $V$ on the subspace in use. Indeed the
identity $CV=T_2^8 C$ gives equality of the first
rotation rows at induction before and after applying $V$
to any argument. Taking the indicated character component
gives the assertion for the inner products.
Consequently, with $q_i=\langle x_i,a_i\rangle$,
\[
     \langle x_i,b_i'\rangle=8X_i-(1+\epsilon_i)q_i,\qquad
     \langle x_i,c_i'\rangle=8(m_i-1)X_i+\epsilon_i q_i .
\]
The first equality follows from \eqref{eq:octquarterlinkV}
and the second from
$VW_i=(\epsilon_i W_i+t_i)/2$.

\subsection{Matching the rows}

Use \rankfile{checks/octmultiquarterlink.cc}{\nolinkurl{checks/octmultiquarterlink.cc}} with the
row system of Section~\ref{sec:octmultitwins}, at $w=3$.
Use the masks and translation convention there, omitting
stabilizers over $2$ and taking the first nonzero entry
positive in the order $2,6,3,7$. Require $4\mid n_Y$ by
Lemma~\ref{lem:octmultiquarterfour} and $s t_i^2\le8$ for
every $i$. Thus a contribution on one column is four or
eight, since $s=2$ permits only one active type, necessarily
even by \eqref{eq:octtwinsweights}.

For a candidate $R$ of Lemma~\ref{lem:octmultiquarterregular}
with nonzero tuple, match two further parts on each column.
For $b_i'$ use the same tuple as $R$, for $c_i'$ the zero
tuple. Each part uses one group of weight eight or two of
weight four, allowing repetitions. Match the mixed products
above and the bound on the sum of $x_i^2$ from
Section~\ref{sec:octmultisevencontact}. In addition, sum over
$I\cup\mathcal U$ with weights $n_gL_i'$ as in
\eqref{eq:octquarterlink}. Use that congruence for the
coordinates of each $f_h$, $h\in G$, and require the sums
on $f_h,f_h^2$ to vanish modulo $32,64$ respectively.
These follow by \eqref{eq:mfnmom} with the same two input
vectors. It suffices to test eight integral linear
combinations modulo $64$ after scaling to a common
modulus. Store only the smallest square cost at equal
mixed product and equal test values.

The $4456$ systems give $8439044$ rows and $148896$
candidates for $R$ counted with their systems. Matching
successively at $2,6,3,7$ gives
\[
               1032,\quad384,\quad144,\quad72.
\]
Finally apply the square bound at conductor twelve.
Count the entire cost $8x_{12}^2$ on $R$.
On each of the two other parts, charge a row
with $r$ nonzero $t_i$ to each of its $r$ columns
at cost $s x_{12}^2/r$. For each column minimize
the combined charge on both parts in a new match
with the same mixed products and congruences.
The computations multiply all charges by twelve.
Summing the minima gives a lower bound even though
the choices for different columns need not agree.
In all $72$ cases the resulting total, including $R$,
exceeds $8(32(32-B_{12})-X_{12}^2)$, with
$B_{12}=32b_{12}$. Hence no coordinate can be odd.
\end{proof}
\section{A half unit at forty}
\label{sec:octmultisevenforty}

\begin{proposition}\label{prop:octmultisevenforty}
None of the $12$ remaining lifts of
Proposition~\ref{prop:octmultisevenlastx} with
$L_{12}=H_5=L_{60}=0$ is possible. The complementary
set has $6516$ lifts on $42$ projections for $30$ orders and $27$
lattices $E$.
\end{proposition}

\begin{proof}
Their profile on scale $32$ is
\[
         (0,0,0,0,16,8,24,0,-10,32,0,0,8,8,0,0,0)
\]
and all $Y_d$ are zero. Use binary indices for $W,D,K$.
For $D_6=(I-V)W_6$, put $K_6=[\kappa]D_6$ as in
Section~\ref{sec:octmultisevenpeak}. Again $K_6$ is
integral. Indeed on the row systems of
Section~\ref{sec:octmultisevencontact} we have denominator
eight and $32\mid z_6$. These are checked by
\rankfile{checks/octmultisevenforty.cc}{\nolinkurl{checks/octmultisevenforty.cc}} with C++17
and assertions. The same test gives the full binary
span in the calculation of Section~\ref{sec:octmultitriple}
for $e=3,5,15$ using $E'$ in place of $E$.

At the primitive phases of odd twist one use the local
and global columns $v_e,u_e$ respectively with
\[
      8\sqrt2\,c_Z=v_5-\mathrm i(v_3+v_{15}),\qquad
      8\sqrt2\,p_Z=u_3/\sqrt3+u_5/\sqrt5+u_{15}/\sqrt{15}
\]
on their local support, as in that section. Thus $v_e$
has half-integral entries by the span test, and on
each phase
\[
   \|u_e\|^2\le\|v_e\|^2=n_e,\qquad
            (n_3,n_5,n_{15})=(1,1/2,3/2).
\]
Put $q_e=\langle v_e,u_e\rangle$ there,
$d_e=n_e-|q_e|$ and $\ell_j=-\sqrt j\,\widehat y_j$.
The inner product table in Section~\ref{sec:octmultifivecontact}
gives $d_e\le2(n_e-\ell_{8e})$.
At forty use the line for eight with reversed signs,
by \eqref{eq:mnprimitive} since two is nonsquare modulo five.
The lists for $p_0+y_0$ give
\[
 \frac1{2\sqrt8}\sum_e\frac{d_e}{\sqrt e}
 \le \frac5{4\sqrt{12}}+\frac5{4\sqrt{60}}
  +\frac2{3\sqrt8}+\frac5{4\sqrt{40}}+
   \frac3{2\sqrt{24}}+\frac7{4\sqrt{120}}
   +\frac{21}{16\sqrt5}-2+10^{-8}.
\]
Indeed the two signs at eight have equal masses, giving
the bound $2/3$, and the term at five uses $1-r$.
Hence on every phase
\begin{equation}\label{eq:octmultisevenforty}
    \sum_e d_e/\sqrt e<.048,\qquad
    |q_3|>.916,\quad |q_5|>.392,\quad |q_{15}|>1.31.
\end{equation}

\smallskip\noindent\emph{The two positions.}
There are exactly two positions on $v_5$, each of
absolute value $1/2$, and $u_5$ is nonzero on both
by the bound on $q_5$. The odd diagonals give all
relative signs between the three types, locally and
globally together. Thus if another type $j$ occurs
on either position, it occurs on both with the same
absolute entries, and the third type is absent.
A nonzero $v_j$ there has absolute value $1/2$
by the norm bound. If $u_j$ vanished, Cauchy's
inequality would give
$|q_j|\le\sqrt{n_j(n_j-1/2)}$, impossible.
When no other type occurs, $u_5/v_5$ on each position
is a signed odd reciprocal by Lemma~\ref{lem:localentry}
and integrality of $1/p_Z$. Both reciprocals have
absolute value one, with equal sign by the bound on $q_5$.

Suppose then $u_j\ne0$. Set $a=2|u_5|=2|q_5|\le1$
and $\rho=|u_j/u_5|$. By the norm-one unit calculation
of Section~\ref{sec:octmultitriple},
\[
     \rho^2=\frac j5\frac{A-1}{A+1}
\]
where $A$ is the rational part of a nonrational
norm-one unit in $\Q(\sqrt{15})$ for $j=3$, in
$\Q(\sqrt3)$ for $j=15$. Thus $\rho\ge3/5,1$,
respectively. If $v_j=0$ on this pair,
\[
   d_j\ge n_j-\sqrt{n_j(n_j-\rho^2a^2/2)}
                  \ge\rho^2a^2/4.
\]
Together with $d_5=(1-a)/2$ this contradicts
\eqref{eq:octmultisevenforty} in both cases,
by using the stated lower bound on $\rho$ and
minimizing at $a=1$. Thus $v_j$ is present and
$8\sqrt2\,p_Z$ has valuation $-1/2$ at two.

\smallskip\noindent\emph{Excluding unequal ratios.}
For $j=15$ we have $\rho=1$ or $\rho\ge5/3$.
Indeed the first absolute rational parts are $2,7,26$,
and $\rho=3/2$ is excluded by the valuation, since
the two terms would have distinct integral valuations.
For $z=\rho a$ the other positions contribute at most
$\sqrt{3/2-z^2/2}$ to $|q_{15}|$. Thus if $\rho\ge5/3$,
\[
 2\sqrt{15}\sum_e d_e/\sqrt e
   \ge\sqrt3+3-(1+3\sqrt3/5)z-\sqrt{6-2z^2}
   \ge\sqrt3+3-\sqrt{6+3(1+3\sqrt3/5)^2}>.43,
\]
impossible.

For $j=3$, the first absolute rational parts $4,31$
give $\rho=1$ or $\rho\le4/5$. The remaining two
positions of $v_3$ also have absolute value $1/2$.
There $v_{15}=0$, since two local entries of types
three and fifteen would have equal absolute values and
cancel on a translate. We claim $|u_3|\le1/2$ there.
This holds by the reciprocal rule if $u_3$ is alone.
With another type both remaining positions are required,
so there is only one other type. With $u_5$ use
$|u_3|\le|u_5|\le1/2$. With $u_{15}$ use
$|u_{15}/u_3|=1$ or $\ge5/3$ by the norm-one units at five.
In the equality case the valuation and integrality of
$1/p_Z$ give $|u_3|\le1/4$, since
$v_2(1\pm1/\sqrt5)=1$.
Otherwise $|u_3|>1/2$ would require $|u_{15}|>5/6$
on both positions, giving
$|q_{15}|\le\sqrt{(3/2)(3/2-2(5/6)^2)}$,
impossible. This proves the claim. Hence $\rho\le4/5$
would give $|q_3|\le.9$, again impossible.

Finally when $\rho=1$, the two terms
$1/\sqrt5\pm1/\sqrt j$ together have valuation $1/2$
at two. Their reciprocal has valuation at most $1/2$
at every odd prime, by rationalizing. Thus $|u_5|$
is $1/2$ divided by a positive odd integer. Since
$|q_5|>.392$ this gives $|q_5|=1/2$ in all cases.
Consequently $\ell_{40}=1/2$ by the inner product
table and the bound on $p_0+y_0$ with
$2(n_e-\ell_{8e})$ in place of $d_e$.
But the vacuum entry of $S_* K_6$ is
$\ell_{40}/\sqrt5$ by \eqref{eq:mnprimitive},
using $C D_6=2C W_6$ on primitive phases and the
real sign $\kappa$. This contradicts integrality at two.
\end{proof}

\begin{corollary}\label{cor:octmultisevenforty}
There are at most $19286$ signed lifts on $143$
projections for $63$ orders and $61$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenforty} to the
first list of Corollary~\ref{cor:octmultisevenlastx}.
This gives $6516+4456+8314=19286$ lifts.
Count their images on the union.
\end{proof}
\section{Two short columns on the discrepant phases}
\label{sec:octmultipairlines}

Use the notation of Proposition~\ref{prop:octmultipairdefects},
and let $e$ be the indicator of $Y_{120}\ne0$.
Choose $k=3$ or $5$ carrying the two discrepancies and put
$k'=4-k\bmod 8$ in $\{1,7\}$. Orient all their positions
to have $w=1/2$, including those at indices shifted by eight.

\begin{lemma}\label{lem:octmultipairlines}
There is an integral column $B$ supported at twist one, of
binary type seven and squared norm $64$, with
\[
 VB=-B,\qquad B|_{\rm ind}=e W_7,\qquad
            B\equiv2U_7\pmod 2\quad\text{off induction}.
\]
When $e=0$, there are two orthogonal integral columns $X_i$
of the same type and support condition, of squared norm $128$
and with $X_i|_{\rm ind}=W_7$, such that
\[
   B=(X_1-X_2)/2,\qquad VX_i=-X_i,\qquad
            \langle U_7,X_i\rangle=-8.
\]
For each $i$, at every position of dyadic twist one,
$X_i(Y)=C_{Y,T_i}/c_{T_i}$ for the corresponding
discrepancy position $T_i$ on phase $k$.
\end{lemma}

\begin{proof}
Let $J=c^{-1}F(2B_7)-D_7$ as in
\eqref{eq:octmultipairtransport}. On the primitive
positions of the block its transform is
$CJ=-\delta CD_7$ with $\delta=1-1/m$ on $w$ and
zero elsewhere. The squared norm and inner product with
$CD_7$ agree on $k,k'$ by transport, also before grouping
opposite phases since the two opposite contributions
are equal. Thus on $k'$ we again have
$\sum4w^2\delta<2.08$. Since each nonzero $\delta$
is at least $2/3$, the discrepancy positions all have
$|w|=1/2$. There must be two. A single position cannot
give the same sum and sum of squares as two positive
entries. Three would all have $m=3$ and sum of squares
$4/3$, whereas two entries of sum two have sum of squares
at least two. Consequently the pairs $m_1,m_2$ are identical
as multisets on $k,k'$.

Denote the two labels by $T_i$ and their translates under
the diagonal of parameter five at two by $T_i^\#$,
using primes on phase $k'$. Put
\[
  a_i=(e_{T_i}+e_{T_i^\#})/\sqrt2,\qquad
  b_i=(e_{T_i}-e_{T_i^\#})/\sqrt2 .
\]
Here $e_Y$ denotes a coordinate vector, with the chosen
orientation. If $m_1=m_2$, use only the sums of the $a_i$
and the sums of the $b_i$, choosing any matching by that
diagonal. Write $u=\zeta_{16}^k$, $u'=\zeta_{16}^{k'}$.
By $CE_k J=\mathrm i\sum_i\delta_i a_i$ and the same
formula on $k'$, transport gives
\[
        C^{-1}\sum_i\delta_i b_i
          =uu'\sum_i\delta_i b'_i,\qquad uu'=\pm\mathrm i .
\]
Indeed $CUC^{-1}=U^{-1}C^{-1}U^{-1}$ with $U=T_2$.

Suppose first $m_1\ne m_2$. Uniqueness at every index
fixes each $T_i$ up to sign under the dyadic diagonals
of parameters $-1,9$. Thus
\[
     C_{Y,T_i}/c_{T_i}=A_i(Y)+\sqrt2\,G_i(Y),
                  \qquad A_i(Y),G_i(Y)\in\Z .
\]
This follows from local character integrality at two,
the value $c_{T_i}=-\mathrm i/(16\sqrt2)$, and
integrality of $C$ away from two. The ratio for $T_i^\#$
is the conjugate. Hence
\[
     C^{-1}a_i=\mathrm i A_i/16,\qquad
     C^{-1}b_i=\mathrm i G_i/(8\sqrt2).
\]
The matrix $R_{ji}=\langle b'_j,C^{-1}b_i\rangle/(uu')$
has entries in $\frac18\Z$. Indeed $G_i$ has opposite
entries at $T'_j,(T'_j)^\#$ as it is fixed by the diagonal
at five, which interchanges these positions with negative
signs.

The real contraction $R$ fixes $(\delta_1,\delta_2)$, hence
so does its transpose. Let $(a,b)$ be proportional to
that vector with coprime positive integral coordinates.
They are both odd by \eqref{eq:octmultipairdefects}.
Since $2/3\le\delta_i\le4/3$, the ratio lies in $[1/2,2]$.
Thus $a^2+b^2>16$ as $a\ne b$. Now
\[
     I-R=\frac{d}{a^2+b^2}
              \begin{pmatrix}b^2&-ab\\-ab&a^2\end{pmatrix},
       \qquad 0\le d\le2 .
\]
It follows that $8d/(a^2+b^2)$ is integral, forcing $d=0$.
Transport therefore gives $C^{-1}b_i=uu'b'_i$ individually,
and the reverse formula follows by symmetry.
Consequently $UC^{-1}a_i=C^{-1}a'_i$ and conversely.
Thus $A_i$ is supported on dyadic twists $\pm1$, with
$A'_i=UA_i$, whereas $G_i$ vanishes there.

Set $X_i=P A_i=(A_i+A'_i)/2$. The two norm formulas and
orthogonality follow by unitarity. The columns have full
twist one since the odd twists commute with $C$.
Their binary type is seven by the signs on $w$, since
the odd diagonals preserve the indices and the values
of $m$ there. As $C X_i$ is supported on the primitive
phases, $V X_i=-X_i$. Since $X_i|_{\rm ind}=W_7$ by
the local ratios, we get $\langle U_7,X_i\rangle=-8$.

By \eqref{eq:octmultipairtransport},
\[
             J=-\tfrac18\sum_i\delta_i X_i .
\]
The column $J+D_7$ is integral at two off induction, by
the induction correction for $F(2B_7)$ in
Section~\ref{sec:octmultipairdefects}.
Each $\delta_i/2$ is odd and their sum is $2e$ modulo
four. Therefore $X_1+(2e-1)X_2$ is even and congruent to
$4D_7$ modulo four off induction. Half of that sum gives $B$.

Finally $m_1=m_2$ implies $e=1$. Use the identical argument
for the summed vectors starting at $a_1+a_2$ and its
primed version, without separating the transport.
The two ratio sums are in $\Z[\sqrt2]$ because the
diagonals of parameters $-1,9$ preserve the pairs up to
the common signs which cancel. Thus $X=X_1+X_2$ in
the summed notation is integral of squared norm $256$,
and $J=-\delta_1 X/8$. Again $B=X/2$ is integral with
the claimed parity.
\end{proof}
\section{The global induction ratios}
\label{sec:octmultiquarterglobal}

Let $p_Y=S_{Y,0}$ and put $R_h(Y)=h(p_Y)/p_Y$ for the
action of the binary element $h$ on $K$. We continue
with the $4456$ lifts of
Proposition~\ref{prop:octmultiquarterthird}.

\begin{proposition}\label{prop:octmultiquarterglobal}
For $Y\in I\cup\mathcal U$ we have
\[
                 R_h(Y)\equiv\chi_4(h)\pmod{\pi^6}
                          \qquad(h\in G).
\]
At denominator eight the four columns $t_i$ are paired
modulo two. The pairs are $(2,3),(6,7)$ on $1940,96$
lifts for $m=1,3$ respectively and $(2,7),(3,6)$ on
$2324,96$ lifts.
\end{proposition}

\begin{proof}
The assertion at denominator four is
Proposition~\ref{prop:octmultiquarterfour}.
At denominator eight the computation uses
\rankfile{checks/octmultiquarterglobal.cc}{\nolinkurl{checks/octmultiquarterglobal.cc}}. The parities follow by adding
$128(u_{d_i}+u_{d_j})=0$ modulo $8192$ to each
reduced row system of Section~\ref{sec:octmultiquarterlink}
and checking that this adds no condition.
Here $u_{d_i}=32t_i$ in the notation of
Section~\ref{sec:octmultitwins}.

Put $q=p_Y/(\delta\sqrt5\,c_Y)$, taking the sign $\delta$
so that $q\equiv1\bmod\pi^6$ on $I$, as in the induction
calculation of Section~\ref{sec:octmultiquarterfour}.
Thus $q\equiv1\bmod2$ on $I\cup\mathcal U$ by
Lemma~\ref{lem:octmulticoordinate}.

\smallskip\noindent\emph{The relative norm at five.}
For any $Y\in I\cup\mathcal U$, set
\[
             u=128c_Y/2^{n_Y/4},\qquad z=128p_Y/2^{n_Y/4}.
\]
These are units at two by Lemma~\ref{lem:octmultiquarterfour}
and $z\equiv u\bmod2$ by the preceding comparison.
Write $u=a+b\zeta_8+c\mathrm i+d\zeta_8^3$ with
$a,b,c,d\in\Z_2$.
By Proposition~\ref{prop:octmultiquarterlink},
$\bar u/u=\lambda_1(Y)\equiv1\bmod\pi^6$.
Consequently
\[
    \mathrm i(\bar u-u)=(b+d)\sqrt2+2c\equiv0\bmod\pi^6.
\]
The two summands have distinct valuations when nonzero,
so $b+d$ and $c$ are even. Since
$\zeta_8-\zeta_8^3=\sqrt2$, we have $u\equiv a+b\sqrt2\bmod2$.
The unit condition makes $a$ odd. Thus
\[
                 z\equiv1\ \text{or}\ 1+\sqrt2\pmod2.
\]
In particular $z=A+2\phi B$ with $A,B\in\Z_2[x]$.
The inertia generators $1,2$ fix $\phi$ and act trivially
modulo $\pi^2$, since $x$ has conjugates $\pm x,\pm x^{-1}$
and $x-x^{-1}=\sqrt2$. They also fix $\sqrt2$ modulo
$\pi^6$. Writing $z$ as $1$ or $1+\sqrt2$ plus twice an
integer at two gives the assertion for both generators.

Let $N$ be the norm to $\Q(\sqrt2,\sqrt3)$ and put
$v=1+\sqrt2$. By invariance of its fractional ideal, $z$
is a product of an odd rational factor, a sign,
the two odd radicals and the seven global units of
Sections~\ref{sec:octmultiunits} and~\ref{sec:octmultiunittrace},
using integral powers. The nine norms, starting with the
radicals $\sqrt3,-\sqrt5$, are
\[
  3,\quad-5,\quad-1,\quad x^{-2},\quad v^{-2},\quad
  (xv)^{-1},\quad -xv,\quad v,\quad 5-2\sqrt6 .
\]
Indeed multiply by the conjugate under $\phi\mapsto1-\phi$,
using $x'=-x^{-1}$. Modulo four these are $x^i v^j$ with
\[
   (i,j)=(4,0),(4,0),(4,0),(6,0),(0,2),
           (7,3),(5,1),(0,1),(4,2),
\]
since $x^4=4x^2-1$, $v^2=2v+1$, $v^4\equiv1\bmod4$
and $5-2\sqrt6+v^2=4(2-x^{-1})$.
The rational factor has norm one modulo four.
Since $N(z)\equiv A^2\equiv1\bmod2$, its total exponents
satisfy $4\mid i$ and $2\mid j$. Indeed modulo two put
$w=x-1$, so $w^4=0$ and $\sqrt2=x^3-3x=w^2+w^3$.
Thus $x$ has order four and $v$ has order two outside
$\langle x\rangle$. This puts $N(z)$ in
$\langle -1,v^2\rangle$ modulo four. The same holds
for $A^2$ since $A\equiv1$ or $v$ modulo two.
Now $N(z)\equiv A^2+2AB\bmod4$ and $v^2=3+2\sqrt2$.
Subtracting $A^2$ and dividing by two puts $AB$ in the
span of $1,\sqrt2$ modulo two. This span is a subring
and contains $A^{-1}$, hence also $B$.
Writing $A_0,B_0$ for their constant coefficients
in the power basis of $x$, we have
\[
         0\equiv T(z)\equiv2(A_0+B_0)\pmod4,
\]
by $T=\Tr_{K/\Q}/4$. Indeed $T(z)=0$ off induction by
orthogonality to the induction sum. On induction $n_Y=0$
and $T(z)=32$ since $\Tr(p)=1$. As $\sqrt2=x^3-3x$
has zero constant coefficient, $A+B\equiv0\bmod\pi^2$.
This gives $z+\tau z=2(A+B)\equiv0\bmod\pi^6$ for $\tau=4$.
The congruences on the three generators give the result
on $G$ by composition.
\end{proof}
\section{Separating the mixed primitive pair at three}
\label{sec:octmultipairisolate}

\begin{proposition}\label{prop:octmultipairisolate}
Among the $8314$ lifts of
Proposition~\ref{prop:octmultipairtransport} one can retain
$4858$ on $52$ projections. At $(3,7)$ there are $2272$,
of which at most $96$ still admit the third case of
Lemma~\ref{lem:octmultipairpeak}.
\end{proposition}

\begin{proof}
Consider this third case on the $4080$ lifts with case mask
$4$ or $6$ in Section~\ref{sec:octmultipairpeak}.
Use binary indices on columns and put
\[
    D=W_3-U_3,\qquad G=W_7-U_7,\qquad c=\mathrm i/\sqrt3.
\]
Write $\mathcal B$ for the vacuum block at two, $P$ for
projection to dyadic twist one, $F=P_{\mathcal B} S_*$,
where $S_*$ is the product of all odd Weyl factors.
Recall $X_{24}=Y_{24}=0$, $|Y_{120}|=1/2$. On primitive
dyadic phases,
\[
   CD=-\mathrm i\sqrt2\,v,\qquad CG=-\mathrm i\sqrt2\,w,
   \qquad 8\sqrt2\,c_Z=-\mathrm i(v+w).
\]
These two columns vanish elsewhere. The primitive
positions of $\mathcal B$ all have odd twist one and
occur on the displayed support by
Lemma~\ref{lem:localentry}. Write $\sigma_k=1$ on
$k=1,3$ and $-1$ on $k=5,7$, taking indices modulo
eight. The support of $w$ occurs on the four phases
with one common sign $\sigma_k=\sigma$. On each of them
there are two mixed positions $T_+,T_-$, oriented to
have $(v,w)=(1/2,\pm1)$. Call the other positions pure.

\smallskip\noindent\emph{Two columns.}
Define $E,M$ by
\[
    CE=\sigma\sigma_k CD,\qquad
    CM=4\mathbf1_{\rm mixed} CD,
\]
taking zero off the primitive phases. They have binary
type three, $V$-sign negative and squared norms $16,64$.
As in the second rotation calculation of
Section~\ref{sec:octmultipairbalanced}, $E$ is supported
on twist one, vanishes on induction and equals $\pm z_3/32$
off induction, with one common sign. By the global
column of Section~\ref{sec:octmultiwavepeak} and the sign
table in Section~\ref{sec:octmultifivecontact},
\begin{equation}\label{eq:octmultipairisolate}
    FD=\sigma c(E+dM),\qquad FE=\sigma c(D+dM),
               \qquad d=(2S_0-1)/4 .
\end{equation}
Indeed multiply by $C$ and use $s=v$ on the pure positions,
$s=2S_0 v$ on the mixed ones, with the phase sign absorbed
as in Section~\ref{sec:octmultipairpeak}. Since
$2S_0<T_0\le1$, $M$ is supported at twist one too.
Its induction part is $W_3$ by
$\langle M,D\rangle=16$ and $VM=-M$, hence
$d\in\Z_2$ from the first formula.

On dyadic twist one let $A_\pm$ be the rational part of
$C_{Y,T_\pm}/c_{T_\pm}$ on one of the active phases.
These ratios lie in $\Z_2[\sqrt2]$ as in
Lemma~\ref{lem:octmultipairpeakreg}. The second one is
integral away from two since $|c_{T_-}|=1/(16\sqrt2)$.
The shifted phases $k+8$ give the conjugates, and
the two pairs of phases interchanged by
Lemma~\ref{lem:octmultipairtransport} give equal
contributions to $P M,P G$. Thus
\[
       M=(3A_+-A_-)/2,\qquad G=(3A_++A_-)/4 .
\]
Indeed $\overline c_{T_\pm}(CM)_{T_\pm}=(1\pm2)/8$
and $(CG)_{T_\pm}=\pm(CM)_{T_\pm}/2$.
Consequently $M=2G-A_-$ is integral and at a position
$Y$ of $\mathcal B$ it is odd precisely when
$n=v_\pi(128p_Y)=0$. This uses the reduction
of the ratio to $c_Y/c_0$ modulo the maximal ideal.
In particular $E$ is integral at two by
\eqref{eq:octmultipairisolate}.

\smallskip\noindent\emph{A diagonal at five.}
Write $D'$ for the signed diagonal at five inducing
$\sigma_4$. It interchanges the two mixed positions, and
fixes every pure position in the block, since there
$|p_Y|=|v|/(8\sqrt6)$ with $|v|=1/2$ or $1$.
Here and below all local groups at primes greater than
three act trivially at a pure position by
Lemma~\ref{lem:localinertia}.

For $Y$ on $U_3$ but off $U_7$ we have
\[
                    V(I-D')e_Y=(I-D')e_Y.
\]
In fact on each primitive phase $C(I-D')e_Y$
is proportional to the part of $CG$ there. Its
coefficient vanishes since $P C^{-1}P_k C G$ belongs
to the line of $G$ by the proof of
Lemma~\ref{lem:octmultipairpeakreg}, with $P_k$ the
phase projector, and $G(Y)=0$.
Thus at such a position with $|U_3(Y)|=1$,
$4\mid n$ and $z=\alpha_Y/2^{n/4}$,
$\alpha_Y=128p_Y$, we have
\begin{equation}\label{eq:octmultipairisolatediag}
          \sigma_4 h(z)\,z\equiv h(z)\,\sigma_4(z)
                              \pmod8 \qquad(h\in\operatorname{Gal}(K/\Q))
\end{equation}
by the proof of Lemma~\ref{lem:octmultifixedphase},
using the global ratio for each field automorphism $h$.

Let $\mathcal A$ be the union of the geometric blocks at
three meeting induction. We use the following finite checks
in \rankfile{checks/octmultipairisolate.cc}{\nolinkurl{checks/octmultipairisolate.cc}}.
\begin{itemize}
\item Repeat the two lists of
Section~\ref{sec:octmultipairwhole}. A regular group
of eight on $U_3$ is already excluded by
Section~\ref{sec:octmultipairpeak}. The remaining lists
on $U_3$ all have $a=1$ on each group and at least one
group disjoint from $U_7$. On a common group the mask
is $152$, missing type two. On each disjoint group
$n=4,8$. Repeat the projective list for $z$ of
Section~\ref{sec:octmultipairmixed}, including the
residue modulo two, and impose
\eqref{eq:octmultipairisolatediag}. Type two is never
leading at three, and $J_3(\alpha_Y)\equiv0\bmod16$.
Here $J_3$ is four times the coefficient of $\sqrt6$.
Thus $U_3$ misses $\mathcal A$ by
Section~\ref{sec:octmultipairjoint}.
\item On each of the five lattices $E'$ take the
off-induction projective section with mask $254$ and
$n=0$. The unit has residue one by Lemma~\ref{lem:localentry},
since $128c_Y$ is then a unit of the dyadic cyclotomic
field and $\beta$ has residue one.
Again type two is never leading at three.
So $M$ is even off induction on $\mathcal A$.
\end{itemize}

\smallskip\noindent\emph{Compression at three.}
Set $Q=P_{\mathcal B}S_3$. On the two columns $D,E$ and
on $M$ this acts inside the space of twist one, because
after applying $C$ only primitive positions of $\mathcal B$
are involved. On pure positions the entries of $CQD$
are those of $CFD$.

No matrix entry of $S_3$ connects a pure position $Y$
to a mixed one. Indeed, by $D'$ the two mixed entries
are equal in the chosen orientation. Each mixed vector
$e_{T_\pm}$ has diagonal type the nontrivial character
modulo three at this prime, since the restrictions of
$CD,CG$ span the pair and the whole diagonal group
at three preserves it. Thus the sum of squared moduli
of the two entries is at most $1/3$, using the upper
invariant Weyl bound of
Section~\ref{sec:octmultianglesgram}. Apply that bound
to the normalized sum of the mixed vectors. The estimate
holds also on Galois conjugates by
Lemma~\ref{lem:localcolumns}.
Yet each nonzero entry has mean squared modulus over the
conjugates at least $1/3$. Indeed its product with
$\sqrt3$ is integral, away from three by locality and at
three by writing $S_3=S S_{\ne3}^{-1}$ and using
$S_{Y,Z}/p_Y$ integral.

It follows that on the mixed pair $Q$ acts in the
$v$ direction by a scalar in the $C$ coordinates, by
$D'$. This scalar is the same on all four active phases.
For opposite phases use the dyadic diagonal, and between
the pairs apply Lemma~\ref{lem:octmultipairtransport} to
$M,QM$. The normalized compression at three is a
self-adjoint contraction. We obtain
\[
 QD=\sigma c(E-tM),\qquad QE=\sigma c(D-tM),\qquad
 QM=\sigma c(1-4t)M,\qquad 0\le t\le1/2.
\]
In fact $t$ is a unit at two, since at the vacuum
$QD$ agrees with $S_3W_3$ by separation of $U_3$.
The latter entry is one modulo two by
$W_3\equiv I(\mathbf1)\bmod2$ and odd local invariance.
Thus $0<t<1/2$.

Restrict to $\mathcal A$, writing a subscript $A$.
This restriction commutes with $Q$, with $D_A=W_3$.
The three columns
\[
          D-E,\qquad D+E-M/2,\qquad M
\]
have distinct eigenvalues $-1,1,1-4t$ for $Q/(\sigma c)$.
Their restrictions are orthogonal, since the compression
is self-adjoint on this diagonal type after restriction
to $\mathcal B$. Hence
\[
 \|E_A\|^2=8,\qquad\|M_A\|^2=32,\qquad
                         \langle E_A,M_A\rangle=8 .
\]

\smallskip\noindent\emph{Two short restrictions.}
Write $M_A=W_3+2v'$, with $v'$ integral off induction
of squared norm six. All its groups have masks containing
types two and three, by the leading coefficient at three
and the diagonal type of $M$. Thus each group has size
$s=2,4$ with absolute entries one. The possible masks
are $12$ at size two and $14,60,204$ at size four.
None can occur on $U_7$. Only $204$ contains type seven,
and its stabilizer generator $2$ is excluded in
Section~\ref{sec:octmultipairmixed}. In the row system
of Section~\ref{sec:octmultipairsaturate} impose the
mask and $u_3=u_7=0$. For $x=x_3$ the \rankfile{checks/octmultipairisolate.cc}{verifier} checks
the linear consequences
\[
              s x\equiv0\pmod{64},\qquad z_3\equiv0\pmod{64}
\]
on all $864$ systems. Thus $E$ is even on this support.
By $\langle E_A,v'\rangle=4$, its norm forces
$E_A=2u$, with $u$ the restriction of $v'$ to a
single group of two.

We have $\|x\|=64$, $Vx=x$ by the first level, so
$x$ is orthogonal to $M,E$. Its pairings with $u,v'$
are multiples of $64$ by the group sums. Also
$|\langle x,v'\rangle|\le64$, since the projection of
$v'$ off $M$ has squared norm $6-12^2/64<4$.
Use now $\mathbb E_3((y'-x)j')>1/2$ from
Section~\ref{sec:octmultipairjoint}, where $x$ inside
the expectation denotes the spectral coordinate. The
three corresponding images on $W_3$ have values
$x/32,\ \pm E/2,\ \pm(E_A-t M_A)$ on the support of
the first two, respectively. This gives
\[
     \frac12< \frac{1-t}{2}
                +\frac{|\langle x,u-tv'\rangle|}{128}.
\]
Thus $\langle x,u\rangle\ne0$. But $\|4u-E\|=4$ and
$\langle x,4u-E\rangle=4\langle x,u\rangle$.
Equality in Cauchy's inequality gives $x=\pm16(4u-E)$.

Finally $F$ is integral at two, so
$F(x/16)\equiv\pm FE\bmod4$. At a position $Y$ on
a disjoint group of $U_3$ the left side is
\[
    -2\mathrm i\sqrt8(S W_3)_Y
                     =-3c J_3(\alpha_Y)/8 .
\]
The right side is a unit by \eqref{eq:octmultipairisolate},
since $|D(Y)|=1$ and $M(Y)$ is even there. This contradicts
the checked divisibility by sixteen. The third case is
therefore impossible on the indicated lifts. Counting
the admissible shapes as in Section~\ref{sec:octmultipairpeak}
gives the stated numbers.
\end{proof}

\begin{corollary}\label{cor:octmultipairisolate}
There are at most $15830$ signed lifts on $130$
projections for $57$ orders and $57$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairisolate} to the
third list of Corollary~\ref{cor:octmultisevenforty}.
This gives $6516+4456+4858=15830$ lifts.
Count their images on the union.
\end{proof}
\section{The block at five on the pair (3,7)}
\label{sec:octmultipairfive}

\begin{proposition}\label{prop:octmultipairfive}
The pair $(3,7)$ in
Proposition~\ref{prop:octmultipairisolate} is impossible.
The other two pairs account for $2064$ lifts at $(2,3)$
and $522$ at $(2,7)$.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairfive.cc}{\nolinkurl{checks/octmultipairfive.cc}}.

\smallskip\noindent\emph{The last mixed possibility.}
Repeat Section~\ref{sec:octmultipairisolate} in its third
case on the $96$ lifts of mask $7$.
The checks on the groups of $U_3$ and at $n=0$ give the
same conclusions, now on one lattice. In the eight
row systems for the short restrictions retain the
divisibilities $64\mid s x$, which still pass.
For evenness of $E$ on the support of $v'$ use the
equation
\[
              (QD)_A=\sigma c(E_A-tM_A).
\]
Off induction its left side is even at two since
$D_A=W_3$ and $S_3 W_3\equiv I(\mathbf1)\bmod2$.
Here $t$ is integral at two and $M_A$ even off induction,
so $E_A$ is even there. The rest of the proof is
unchanged. This excludes the third case.

\smallskip\noindent\emph{Equality at conductor twenty-four.}
In both of the first two cases of
Lemma~\ref{lem:octmultipairpeak} we have $\ell_{24}=1$.
We show that $S_5$ fixes $D=W_3-U_3$, allowing the
two supports to intersect. On each pair of primitive
phases $\|v-s\|^2\le4(1-\ell_{24})=0$ with the signs of
Section~\ref{sec:octmultiwavepeak}. The norm equality
holds also at $k+8$ by the dyadic diagonal at three.
On any of the eight phases put $x=P_k C W_3$. The local and global columns
there have norms $\sqrt2\|x\|$ and
$\sqrt6\|P_*S_*x\|$, respectively, by
Section~\ref{sec:octmultifivecontact}. Here $P_*$ projects
to odd twist one and $S_*$ is the odd Weyl product.

Now $x$ has odd twist one. The compressed odd Weyl
operators commute, and on this type the factor at three
has norm at most $1/\sqrt3$. Writing $P_5$ for projection
to $T_5=1$, we obtain
\[
 \|x\|=\sqrt3\|P_*S_*x\|\le\|P_5 S_5 x\|\le\|x\|.
\]
Thus $x$ and $S_5x$ are both fixed by the upper
unipotents at five. Conjugating by $S_5$ gives invariance
of $x$ under the lower unipotents as well. Together they
generate the local group. Since $C^2$ is central
at two and $U_3=CT_2^8 C^{-1} W_3$,
\[
       CD=(1-T_2^8)CW_3=2\sum_{k\ {\rm odd}}P_k CW_3 .
\]
As $S_5$ commutes with $C$, this proves $S_5D=D$.

The support of $U_3$ must therefore
meet some geometric block containing an induction
label at five. Otherwise projection to the union of those
blocks gives $S_5 W_3=W_3$, so
\[
      (S W_3)_0=(S_{\ne5}W_3)_0
\]
is integral at five. But this is
$\sqrt6 J_3(\beta)/64$, with
$v_5(J_3(\beta))=v_5(\beta)<0$
by Section~\ref{sec:octmultipairwhole} and
Proposition~\ref{prop:octmultiscale}.

Use the mixed powers of Section~\ref{sec:octmultipairmixed}
on the ordered support of $U_3$ at all $2272$ lifts.
In place of the test for one group with integral valuation
at five, require that such a group also match the induction
residue at five. Namely take the projective fifteenth powers
of Section~\ref{sec:octmultisix} on the same projective
lists modulo sixteen. On induction only the coefficient
of $\sqrt6$ is nonzero modulo five. This must hold on a
group meeting an induction block as well by the argument
of Section~\ref{sec:octmultidisjointangle}, since neither
translation nor scalar changes this condition.
Here the factor $2^{n/4}$ on a group is rational.
The check finds no match.
\end{proof}

\begin{corollary}\label{cor:octmultipairfive}
There are at most $13558$ signed lifts on $105$
projections for $42$ orders and $44$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairfive} to the
third list of Corollary~\ref{cor:octmultipairisolate}.
This gives $6516+4456+2586=13558$ lifts.
Count their images on the union.
\end{proof}
\section{The three half masses at valuation seven}
\label{sec:octmultisevenloss}

\begin{proposition}\label{prop:octmultisevenloss}
In Proposition~\ref{prop:octmultisevenforty} at most $3456$
signed lifts can occur, on eight projections for two orders and
two lattices $E$.
\end{proposition}

The profiles on scale $32$ are
\[
\begin{array}{c|rrrrrrrrrrrrrrrrr}
 A&0&0&16&16&0&0&16&0&-14&32&0&-16&8&0&0&0&0\\
 B&0&4&4&16&8&0&0&4&-14&28&4&-16&0&20&0&\pm8&\pm4 .
\end{array}
\]
We exclude $A$ and record two bounds for $B$.
Use binary subscripts on columns and conductors on the
parameters, as in Section~\ref{sec:octmultiquarter}.
Write $m_i$ for the mass at order sixteen,
$U_i=VW_i-(1-2m_i)W_i$, $\mathcal T_i=2U_i$, and
\[
 e=W_2/\sqrt8,\quad U=U_2/\sqrt8,\quad
 X=\sqrt8 PCe,\quad T=P_*P S_3 e .
\]

\subsection{How much can miss induction at three}

Use the joint resolution of Section~\ref{sec:octmultihalfjoint}.
Put
\[
 J=\mathbb E j,\qquad H=\mathbb E(\delta j),\qquad
 D'=\mathbb E(\sigma j),\qquad
 \ell=-\sqrt8\widehat y_8,\quad P'=-\sqrt8\widehat p_8 .
\]
Here $\delta$ is the sign of $V$ and $\sigma$ the first
dyadic coordinate. Thus $J,H,D'$ are respectively the
inner products of $T$ with $e,U,X$. We obtain
\begin{align*}
 A:\qquad&\ell>.85,\quad P'>.295,\quad 2J-4H-4D'>3.68,\\
 B:\qquad&\ell>.98,\quad 6J-6H-12D'>9.42 .
\end{align*}
The verifier \rankfile{checks/octmultisevenloss.py}{\nolinkurl{checks/octmultisevenloss.py}} reads
the coefficients for these bounds from
\rankfile{checks/octmultisevenloss.txt}{\nolinkurl{checks/octmultisevenloss.txt}}.
The first three entries give profile, target and lower
bound, numbering the profiles from one and the targets
$\ell,P',2J-4H-4D',6J-6H-12D'$ likewise.
Use Section~\ref{sec:octmultisevencontact} with the
target minus this bound in place of the vanishing sum.
Subtract $L_{60}$ from the first mass at sixty and take
$t-v$ for the last mass at five. The omitted masses give
zero on the three coordinates. The coefficients on scale
$10^7$ after the bound are $x_0,y_0,c_0,t_0,z_*$
with $t_0$ the multiplier of $z_0$, followed for $t_0=1$
by $x,y,c,t',r_1,\ldots,r_7$ on $[z_*,1/7]$.
For $t_0=0$ the linear test gives a contradiction directly.

We have $\|T\|^2\le(1+2J)/3$, $\|X\|^2=1/2$,
$\langle X,e\rangle=\langle X,U\rangle=X_8$.
In $A$, let $U'$ be obtained by removing from $U$
any groups missing induction at three. If
$\langle X,U'\rangle=0$ then $\|U'\|^2>1/2$.
Otherwise
\[
 0\le \|3T-2(e-U'-X)\|^2\le 11-6J+12H+12D'<0
\]
since $T$ vanishes on those groups. In particular contact
is necessary. In $B$ we have
\begin{equation}\label{eq:sevenlossmiss}
 \|3T-(2e-U-2X)\|^2\le 9.5-6J+6H+12D'<.08 .
\end{equation}

\subsection{A primitive entry with companions at five and sixty}

\begin{lemma}\label{lem:octmultisevenloss}
For both profiles the label $T'$ of
Lemma~\ref{lem:octmultiedgepure} exists.
\end{lemma}

\begin{proof}
Use phases $3,5$ of order sixteen at odd twist one.
Write $v=\sqrt2 C W_2$, $s=\sqrt2 S W_2$ there.
As in the proof of Lemma~\ref{lem:octmultiedgepure} we have
$\|v\|^2=4$, $\langle v,s\rangle=4\ell$.
Write
$8\sqrt2 p_Z=s+\sum r_F$, where
$r_F$ is rational times $\sqrt F$.
For each additional mode $i$ take
$u_i=\sqrt{d_{i,\mathrm{odd}}}\,S W_i$
times $\sqrt2$ if $8\mid d_i$.
These columns are rational by Galois covariance.
The contributions and bounds are
\[
\begin{array}{c|rrrr}
 (\text{profile},i)&F&r_F&\|u_i\|^2\ \text{at most}\\ \hline
 (A,7)&15&u_7/\sqrt{15}&2\\
 (B,3)&3&u_3/\sqrt3&1\\
 (B,4)&10&2u_4/\sqrt{10}&1/4\\
 (A,5),(B,5)&30&2u_5/\sqrt{30}&1,\ 1/4
\end{array}
\]
Indeed use the odd compression as in
Section~\ref{sec:octmultifourpure}. For $i=3,7$ take
opposite signs at the two phases. For $i=4,5$ take one
of four equal masses in each odd class modulo four by
Section~\ref{sec:octmultifour}. Thus
$\sum_F\|r_F\|^2\le7/15$.

Suppose $v_Z\ne0$ and some companion is nonzero there.
We claim $s^2\le4\sum_F r_F^2$ at this entry.
If not, divide by $s$ and write $b_F=r_F/s$, adding
$b_2=0$ in $A$. The three square classes form the three
nontrivial radicals of a biquadratic field.
All conjugates of $1+\sum b_F$ are positive.
For any one radical, writing $b,c,d$ for the three terms
starting with that radical, the two relative norm values
are
\[
              (1\pm b)^2-(c\pm d)^2 .
\]
Each lies between $1/6$ and $9/4$ as
$1-2|b|+3b^2-1/2\ge1/6$.
Their quotient is a positive norm-one unit in the
quadratic field by the invariant fractional ideal of $p_Z$.
For radicals $10,30$ every such unit greater than one
exceeds $27/2$ by the norm equation.
Thus $b=cd$ for these radicals, forcing both coefficients
zero in $B$ and the coefficient at $30$ zero in $A$.
The remaining term, at $3$ or $15$, has
$(1+b)/(1-b)$ a positive norm-one unit, strictly
between $1/3$ and $3$, hence one. This is impossible.

At $v_Z\ne0$ with no nonzero companion, the label lies
in the geometric vacuum block at two as in
Lemma~\ref{lem:octmultiedgepure}. We have
$v_2(s)=v_2(8\sqrt2 c_Z)$. Average the local values
$8\sqrt2\chi_2(g) C_{Z,A_g}$ over four translates
distinguishing the relative characters. This gives $v_Z$.
All four quotients by $8\sqrt2 c_Z$ have residue one,
being units in the dyadic cyclotomic field.
Hence $v_2(s)<2+v_2(v_Z)$. Both valuations are integral.
As in the cited lemma the absence of $T'$ now implies
$|s|\le 2|v_Z|/3$.
Writing $a$ for the fraction of $\|v\|^2$ on these
positions gives
\[
       \ell\le 2a/3+\sqrt{(1-a)7/15}
         \le 2/3+7/40<.85 ,
\]
a contradiction in either profile.
\end{proof}

\subsection{The support at eight in profile A}

Use \rankfile{checks/octmultisevenloss.cc}{\nolinkurl{checks/octmultisevenloss.cc}} with C++17
and assertions. We describe the changes from
Section~\ref{sec:octmultisevencontact}.
The active binary indices are $2,5,7$, all of mass $1/2$.
Use the denominator $2^w=8$, with the extra coefficients
$k,v'$ and Gram equalities at sixty of
Section~\ref{sec:octmultiquarter}. Indeed the denominator
on induction is eight. Whenever the row constraints at
$w=3$ do not already imply integrality of $8Ve_g$,
the lattice test at $w=4$ fails. With integrality
imposed, all three $U_i$ are integral.
Use the same norms and mixed products, taking
$a_{60}=1-b_{60}-L_{60}$ in the $x_{60}$ bound.
A group of size eight with $n>0$ on $U_2$ is impossible
by the argument with $T'$ in Lemma~\ref{lem:octmultiedge}.

In the notation of Section~\ref{sec:octmultisevencontact}
only impose constancy modulo two of $\lambda_h,R_h,f$
on the support of induction columns, by
Lemma~\ref{lem:octmulticoordinate}. On induction itself
the stronger test there on $R_h$ holds and the code
at three is $162$ throughout. The possible $n$ after
the local test are even, at most twenty. Use
\[
 a=e_0+e_1,\qquad
 \mathcal L_r(d)=\langle4Va,D(d)8Ve_r\rangle,
              \qquad r=0,1,2,3 .
\]
Here $4Va=4a+U_2-W_2$. Thus the moduli for the
projected moments are $32,64$, respectively.
Use the same local products, coordinate products and
cubes as there, choosing a group providing contact.
Use the last linear test modulo $64$, doubling
the linear moments and taking $35$ combinations,
with the radical equation
\[
        \sum_Y s_Y U_2(Y)J_2(\alpha_Y)=8J_2(\beta).
\]
At $n\equiv2\bmod4$ normalize by
$\mu=2^{\lfloor n/4\rfloor}\sqrt2$ in place of
$2^{n/4}$ in the tuple of eight entries and in the
denominator of $f$. Thus for $z=\alpha_Y/\mu$
use $\chi_2(g)g(z)$ at translate $g$ in this quotient
and change the sign of $R_2(z)$ to recover
$R_2(\alpha_Y)$. Use the test modulo two on $f$ to
pair the affine spans. Precision $32$ on the unit
denominators suffices after doubling or squaring.

On $3060$ lifts and $25$ lattices $E'$,
the last linear test is reached $111816$ times,
giving $40680$ surviving multisets on $972$ lifts.
Take $U'$ on just the groups capable of contact at
three. The first angular condition on $U'$ leaves
$1692+144$ multisets, each consisting of two groups
of four, with
\[
  U_2=1,\quad x_8=0,\quad n=8,\quad\text{mask }60
\]
at the representatives. Both groups must actually
supply contact, since otherwise we can restrict $U'$
further. The signatures at contact have a common
index $5$ in the first $1692$ cases, $2$ in the other
$144$. For index $5$, by \eqref{eq:mfpsigned} on the
single column and \eqref{eq:mfpsquare},
\[
             (P')^2/8\le a_{60}/60=1/120,
\]
impossible since $P'>.295$.

\subsection{The two groups of signature index two}

In the last $144$ multisets the seven $x_d$ and the other
two active entries at each representative are
\[
       (0,0,0,0,-32,0,-8),\qquad U_5=U_7=0 .
\]
The actual $U_2$ is constant on each group by the
signature. Each constant must be negative. Indeed
the estimate at eight in Lemma~\ref{lem:octmultiideal}
with $X_8=0$ gives
\[
 \left\|P_*P S e-\frac{X-e-U}{3\sqrt8}\right\|^2
 \le \frac16(1/3-P')<1/144 .
\]
This uses the same pointwise difference on the three
parts, now of weights $1/4,1/4,1/2$.
A positive group already costs at least $1/144$ since
$X$ is zero there and $S W_2$ is positive there by
the signature and $p_Z>0$.

Every self-dual label here has indicator one.
Indeed use the half row argument of
Section~\ref{sec:octmultiweights} for a hypothetical
negative indicator. The parity system through
thirty-two on the translated bases of $A_2$, with the
Gram equalities above but without the $E'$ equations
or the denominator restrictions, already forces
$64\mid u_8$ on the half row. This contradicts
$|u_8|=32$. Hence \eqref{eq:mfpindicator} requires
only nonreal labels. Duality acts trivially on the
binary quotient, so we now have two copies with the
same representative data, including $\alpha$.

Just $\mathcal L_0(f),\mathcal L_0(f^2)$ suffice to
exclude repetition. Put $z=\beta$ on induction and
$z=\alpha/4$ at the representative off induction.
For $g\in G$ put $f_g=g(z)/d_g$, using as $d_g$
the corresponding local entries $128C_{Y,A_g}$ divided
by $1,4$, respectively. On induction take $Y=A_0$.
Compute
\[
      \sum_g w_g f_g\pmod{32},\qquad
      \sum_g w_g f_g^2\pmod{64},
\]
using on induction
\[
 w_g=(4\mathbf1_{g\in\{0,1\}}-\chi_2(g))
      (8\mathbf1_{g=0}-\chi_2(g)-\chi_5(g)-\chi_7(g))
        -32\mathbf1_{g=0}
\]
and off induction $w_g=-1$. In the latter sum the
eight translates account for the two copies.
The two pairs of sums must agree by \eqref{eq:mfnmom}.

Use the projective sections modulo sixteen and all
odd multipliers there, retaining signature index two
off induction. These precisions suffice. In each sum
the weights are odd and the denominators $d_g$ are
constant modulo two by the local test. Thus a change
$16y$ contributes zero in the first sum by evenness of
the trace of $y$, and in the second by the trace of $zy$.
For every common $f_0$ modulo two the two pairs already
disagree on the constant coordinates in the integral
basis. This proves Proposition~\ref{prop:octmultisevenloss}.

\begin{corollary}\label{cor:octmultisevenloss}
There are at most $10498$ signed lifts on $71$
projections for $22$ orders and $25$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenloss} to the
first list of Corollary~\ref{cor:octmultipairfive}.
This gives $3456+4456+2586=10498$ lifts.
Count their images on the union.
\end{proof}
\section{The parity of one local ratio}
\label{sec:octmultisevenend}

\begin{proposition}\label{prop:octmultisevenend}
All $3456$ lifts of
Proposition~\ref{prop:octmultisevenloss} are impossible.
\end{proposition}

\begin{proof}
For profile $B$ the six entries $32X_d$ in conductor order
$12,60,8,40,24,120$ take just the $48$ values
\[
 (0,4\epsilon,4,32u,4v,32w),\qquad
 \epsilon=\pm1,\quad v=\pm1,\pm3,\pm5,\quad |u|+|w|=1
\]
with $u,w$ integers, by direct reading in
\rankfile{checks/octmultisevenend.py}{\nolinkurl{checks/octmultisevenend.py}}.
Write $a,b,d$ for $\chi_1(g),\chi_2(g),\chi_4(g)$
and $t=1/\sqrt2$.
By the encoding in Section~\ref{sec:octmultibase},
\begin{align*}
     128 C_{0,A_g}=q_g&=A_g'+\mathrm i B_g',\\
 A_g'&=16-7d+bt(1+8ud),\\
 B_g'&=a\big(\epsilon d+bt(v+8wd)\big).
\end{align*}
Each real part and imaginary part has valuation $-1/2$,
and the sum $q_g$ is a dyadic unit. Consider just
$f=\lambda_1$, so
$f_g=f(A_g)=\overline q_g/q_g$.
For even $g$, both $A_g'-bA_0'$ and $B_g'-bB_0'$
are divisible by two. The numerator of $f_g-f_0$
over $q_g q_0$ is $2\mathrm i(A_g'B_0'-B_g'A_0')$.
It follows that
\[
 v_2(f_g-f_0)\ge3/2\quad(2\mid g),\qquad
 v_2(f_g-f_0)=1\quad(2\nmid g).
\]
Indeed $f_{g+1}=f_g^{-1}$ in binary addition, and
$v_2(4 A_g' B_g')=1$. At $g=6$ the valuation
is exactly four, since
$A_6'+A_0'=32+16ut$, $B_6'+B_0'=16wt$
and just one of $u,w$ is nonzero.

Write $N=16V$. The four active indices $2,3,4,5$
all take sign $-1$ on $6$, so $V$ fixes $e_0+e_6$.
By \eqref{eq:octmulticommonentry} the vacuum column
of $N$ is integral, hence all induction columns are,
by translation. On induction we have
\[
 N_{A_g,A_h}=16\delta_{g,h}-
 \left(2\chi_2+\chi_3+\tfrac12\chi_4+\tfrac12\chi_5\right)(g+h).
\]

Use the extension in Section~\ref{sec:octmultisevencontact}
allowing the parity set to intersect induction.
Explicitly take $r=\ell(f-f_0)$ for an integral linear
coordinate reducing modulo two to a linear form on the
residue field taking $1$ to $1$. This factors modulo
two through squaring as required in
Lemma~\ref{lem:octmultifourthpower}, by inverse Frobenius.
On the components of the support graph of $V$ meeting
induction, $r$ is even by Lemma~\ref{lem:octmulticoordinate}.
By the proof of Lemma~\ref{lem:octmultifourthpower},
$V D(r^2/2)V$ is integral there. Thus for $m=r/2$
the three products $N D(m^{2k})N$, $k=1,2,3$,
are divisible by $2^{8-k}$. Using
\[
    -12m^2+3m^4+10m^6\equiv
                   \mathbf1_{m\ \mathrm{odd}}\pmod{64}
\]
gives the Gram matrix of the induction columns of
$N$ on that parity set divisible by $64$.
On induction the set consists exactly of the odd $g$,
since the ratios there are dyadic cyclotomic.

Take columns $0,2$. Their Gram matrix off induction
and that on odd induction positions are respectively
\[
        \begin{pmatrix}84&-28\\-28&84\end{pmatrix},
    \qquad \begin{pmatrix}4&-4\\-4&4\end{pmatrix}.
\]
Hence off induction on the parity set both squared
norms equal $60$ and the inner product is $4$ modulo
$64$. On the remaining positions off induction both
squared norms equal $24$, with inner product $-32$
modulo $64$, contrary to Cauchy's inequality.
\end{proof}

\begin{corollary}\label{cor:octmultisevenend}
There are at most $7042$ signed lifts on $63$
projections for $20$ orders and $23$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultisevenend} to the
first list of Corollary~\ref{cor:octmultisevenloss}.
This gives $0+4456+2586=7042$ lifts.
Count their images on the union.
\end{proof}

\rankchapter{octmultiquarterexchange}{The two remaining lists at valuation seven}{%
One list has four active columns on the primitive phases.
The other has a pair of half masses. Transport between phases
and the action of the diagonal at five restrict the two lists
in different ways.}
\section{Transport on the positions with four entries}
\label{sec:octmultiquarterexchange}

We use the $4456$ lifts of
Proposition~\ref{prop:octmultiquarterthird} and take $m=1$.
Use column order $8,40,24,120$. Call a position
with four nonzero local entries a fourfold position.
As in Section~\ref{sec:octmultiquarterframe}, the phases
are numbered $1,3,5,7$, with the same contributions
at the translates by eight.

\begin{lemma}\label{lem:octmultiquarterexchange}
If there is a fourfold position, such positions account
for squared mass $1/4$ in each column at each phase.
On every phase split each signed inner product defining
the losses into the contributions on the fourfold positions
and the rest. Under the transports
\[
     3\leftrightarrow5,\quad 1\leftrightarrow7
             \quad\text{in columns one and two},\qquad
     3\leftrightarrow1,\quad 5\leftrightarrow7
             \quad\text{in columns three and four},
\]
either both contributions are preserved in every case
or the two are exchanged in every case.
\end{lemma}

\begin{proof}
Each fourfold position occurs with at least four relative
signs, so at any phase the mass in question is
$0,1/4$ or $1/2$. At either of $3,5$ orient the ratios
$x_i$ of the global entries to the signed local targets
as in Section~\ref{sec:octmultiquarterframe}. The same
norm sign argument there gives
\begin{equation}\label{eq:quarterexchangesign}
                 x_1>a x_2+b x_3+c x_4,
       \qquad (a,b,c)=(1/\sqrt5,1/\sqrt3,1/\sqrt{15}).
\end{equation}
If the mass were $1/2$, summing with the local squared
masses and using $\langle v,s\rangle\le1/2$ would
give weighted loss greater than $(a+b+c-1)/2>.078$.
Lemma~\ref{lem:octmultiquarterframe} now gives mass
$1/4$ on all four phases. In particular there are four
positions on each, forming a single orbit of relative signs.

\subsection{An integral projection}

Put $R_g=8(I-V)e_{A_g}$, $D_l=(I-V)W_l$ with binary
indices $l=2,6,3,7$, so that
$R_g=\sum_l\chi_l(g)D_l$. Write $P$ for projection to
$T_2=1$ and $Q$ for projection to $T_2^8=1$.
Each $D_l$ has squared norm eight and lies in the
image of $P$. Use $h=4$ on the list allowing quarter
pairs $13,24$ and $h=5$ for $14,23$. We have
\[
                     (R_0-R_h)/2\quad\text{integral}.
\]
This is immediate at denominator four. At denominator
eight use $2D_l=W_l-t_l$ and
Proposition~\ref{prop:octmultiquarterglobal}.
For the identification of the pairs, the check
\rankfile{checks/octmultiquarterouter.cc}{\nolinkurl{checks/octmultiquarterouter.cc}} computes
the primitive list of Section~\ref{sec:octmultifourmesh}
at the initial denominator and tests the two indicated
parities at denominator eight on the very same lift.
This gives $1940,2324$ respectively.

Let $M$ be the projector in the $C$ basis selecting
fourfold positions, and $L=L_h$ as in
Section~\ref{sec:octmultiquarterframe}. On primitive
positions there is no half pair, since it would account
for mass $1/2$ by translation. Thus
$L^2=I-2M$ on the negative space of $V$ in the block.
Also $LR_0=R_h$. In particular
\[
                 X=MR_0=(I+L)(R_0-R_h)/2
\]
is integral at two. The selection is stable under the
diagonals, so $X$ is rational and integral away from two
as in Lemma~\ref{lem:octmultiphaseprojection}.
We have $\|R_0\|^2=32$ and
$\|X\|^2=\langle X,R_0\rangle=16$ by the mass just proved.
Hence $\|(I-P)X\|^2\le8$.

Apply the proof of Lemma~\ref{lem:octmultiphaseprojection}
with $R_0$ in place of the sum of the two columns.
In detail, for $Z=(I-Q)X$, and then for $Z=(I-P)X$
if $QX=X$, one has $VZ=-Z$ and
\[
        \langle e_0,L^2 Z\rangle
         =\langle R_0-2X,Z\rangle/16=-\|Z\|^2/8.
\]
The left side is integral at two. This gives either
$PX=X$ or $PX=R_0/2$, the latter by equality in
the projection bound.

The four columns have different odd diagonal types,
and $P,M$ preserve these types. Thus for every $l$
the column $J_l=(I-2M)D_l$ lies in the image of $P$
in the first case and is orthogonal to it in the second.
Take $A$ to be the odd Weyl image of $D_l$ projected
to the geometric vacuum block at two. By
Lemma~\ref{lem:octmultipairtransport}, for each indicated
pair $k,k'$ the sum $E_kA+E_{k'}A$ lies in the image of
$P$ and the difference is orthogonal to it.
Hence $\langle J_l,E_kA\rangle$ is preserved in the
first case and negated in the second. Up to the same
factor on the two phases this is the difference of the
two contributions, whereas the full inner product
is preserved. The target signs agree within each
transported pair. This proves the lemma.
\end{proof}
\section{The shift and two signatures at (2,3)}
\label{sec:octmultipairtwoshift}

Take the $1620$ lifts at $(2,3)$ with the integral
supports tested in Section~\ref{sec:octmultipairjoint}.
Here $Y_8=-1/2$, $X_{24}=0$ and $Y_{24}=0,\pm1/2$.
Write $v,w,s,t$ for the local and global columns
of Section~\ref{sec:octmultifixedphase}, with
$\ell_d=-\sqrt d\,\widehat y_d$.

\begin{lemma}\label{lem:octmultipairtwoshift}
There is a position $T'$ as in Lemma~\ref{lem:octmultiedgepure}.
\end{lemma}
\begin{proof}
On all six tightened lattices $E'$ the two ideals
$T(\sqrt2 E'),T(\sqrt6 E')$ equal $8\Z_2$, with
$T=\Tr/4$. Thus $4v,4w$ are integral with the same
parity by Section~\ref{sec:octmultifixedphase}.
The angular checks below give
\[
     \ell_8>1/3\quad(Y_{24}\ne0),\qquad
     \ell_8>2/3\quad(Y_{24}=0).
\]
Suppose $T'$ does not exist. If $Y_{24}\ne0$,
use the phase with $\|v\|^2=2$, $w=0$.
Here $t=0$ too, and $s/v$ on the support of $v$
is a signed odd reciprocal. An absolute reciprocal
one gives a unit $p_Z$ at every odd prime since
$|v|=1/2,1$. The odd groups then fix $Z$ by
Lemma~\ref{lem:localinertia} and $Z$ supplies $T'$.
Thus $\ell_8=\langle v,s\rangle/2\le1/3$.

If $Y_{24}=0$, use the two phases $3,5$, with
combined squared norms $4,2$ on $v,w$.
We claim pointwise that
\[
                    3|vs|\le v^2+2t^2 .
\]
For $t=0$ we have $|s|\le |v|/3$ on the support
of $v$ by Lemma~\ref{lem:octmultiedgepure}.
When $st\ne0$, either $|t|\ge3|s|/2$, giving
the claim at once, or $|s|=|t|$, by the unit
calculation of Section~\ref{sec:octmultifiveodd}.
In the latter case the valuation of
$s+t/\sqrt3$ is $v_2(s)+1/2$.
Thus $v,w$ have equal valuations and
$v_2(v)=v_2(s)$, by comparison with $v-\mathrm i w$.
The possible absolute values of $v$ are
$1/4,1/2,3/4$, using $|w|\le1/\sqrt2$
by the pairing at three.
The integrality of $4\sqrt2(3\pm\sqrt3)/s$
gives $|s|=1/(4m)$ or $1/(2m)$ according to
the valuation, for an odd positive integer $m$.
Hence $|s|=|v|$ or $|s|\le |v|/3$, as required.
Summing gives $12\ell_8\le4+2\cdot2$,
a contradiction again.
\end{proof}

\begin{proposition}\label{prop:octmultipairtwoshift}
At most $540$ of these $1620$ lifts can occur.
The supports of $U_2,U_3$ are disjoint here.
On $U_2$ there are two groups of four with $n=4$,
stabilizer generated on the binary indices by $6$,
and signature indices $4,5$ in some order.
In all, at most $1506$ lifts of
Proposition~\ref{prop:octmultipairfive} can occur.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairtwoshift.cc}{\nolinkurl{checks/octmultipairtwoshift.cc}}.
The regular test of Section~\ref{sec:octmultipairwhole}
at $n=0$ on $U_2$ fails on all six lattices.
For $n>0$ a regular group is impossible by $T'$
as in Lemma~\ref{lem:octmultiedge}.

For the other shape on $U_2$ repeat
Section~\ref{sec:octmultipairmixed}, keeping the codes
of both groups along with the leading bit in the sum.
All matches have two groups as stated, each with
$U_3$ zero there and $|x_8|=16$.
Up to order the codes are $104,104$ or $104,105$,
with signature indices $5,5$ or $5,4$ respectively.
Code $105$ misses the induction blocks at three
by the valuation parity. It misses them also at five
by the fifteenth-power test of
Section~\ref{sec:octmultipairfive}.
Moreover, neither code permits the congruence of
Lemma~\ref{lem:octmultifixedphase} on any of these
sections. Thus the proof of
Lemma~\ref{lem:octmultipairedshift} applies, using $T'$
also for a single actual orbit of eight.
If $|Y_{24}|=1/2$, movement on the two single-mode
phases gives $\ell_8,\ell_{24}\le4/5$ as there.

Use \rankfile{checks/octmultipairtwoshift.py}{\nolinkurl{checks/octmultipairtwoshift.py}}
with the
\rankfile{checks/octmultipairtwoshift.txt}{twenty-six input rows}. After the profile at scale $256$
come two tags $a,b$. The rest has the format of
Section~\ref{sec:octmultiphaseangle} with
$1,2$ there replaced by $a=4,5$ for the two
signature choices respectively. At $a=0$ omit
both signature terms and take $u=0$.
For $b=0$ use no extra terms. For $b=1$ read
two nonnegative multipliers for
$\ell_8-4/5,\ell_{24}-4/5$, used only at
$|Y_{24}|=1/2$. For $a=0$ read one such multiplier
for $\ell_8-(5-b)/3$, with $b=3$ at $Y_{24}=0$
and $b=4$ otherwise. These ten rows verify the
preliminary bounds independently of the supports.
As in Section~\ref{sec:octmultidisjointangle}
use the two odd primes on the group of signature
index four. The checks exclude $5,5$ throughout.
For $4,5$ they leave
\[
\begin{array}{c|r}
32(b_{12},b_{60},r,v,X_8,|Y_{24}|)&\text{lifts}\\\hline
(0,16,-14,32,0,16)&348\\
(8,8,-10,32,0,16)&96\\
(8,0,-10,24,0,0)&96
\end{array}
\]
Adding the $966$ other lifts gives the statement.
\end{proof}

\begin{corollary}\label{cor:octmultipairtwoshift}
There are at most $5962$ signed lifts on $55$
projections for $19$ orders and $21$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairtwoshift} to the
paired list in Corollary~\ref{cor:octmultisevenend}.
This gives $4456+1506=5962$ lifts.
Count their images on the union.
\end{proof}
\section{The mass three quarters at one hundred twenty}
\label{sec:octmultiquarterlarge}

\begin{proposition}\label{prop:octmultiquarterlarge}
The $192$ lifts with $m=3$ in
Proposition~\ref{prop:octmultiquarterthird} are impossible.
\end{proposition}

\begin{proof}
Keep the notation of Section~\ref{sec:octmultiquarterframe},
in particular the order $8,40,24,120$ with binary indices
$2,6,3,7$ on $W,D,G$. Put
\[
      (\gamma_i)=(1,a,b,c)=(1,1/\sqrt5,1/\sqrt3,1/\sqrt{15}),
      \qquad (B_i)=(2,2,2,6).
\]
Call $3,5$ the high phases and $1,7$ the low phases.
Write $\sigma=1$ on $1,3$ and $-1$ on $5,7$.
For the inner products use the signed local columns
\[
       (v,-y,\sigma z,-\sigma t)\quad\text{at high phases},
       \qquad
       (-v,y,\sigma z,-\sigma t)\quad\text{at low phases}.
\]
Let $d_{i,k}$ be $B_i/4$ minus the inner product of
the signed column with its global partner at $k$, using
$1/6$ instead of $B_1/4$ on the low phases.
These losses are nonnegative. As in \eqref{eq:qframe}
for $L_k=\sum_i\gamma_i d_{i,k}$ we have
\[
                L_3+L_7=L_5+L_1=2\Delta<.138 .
\]
The three profiles have $32r=-10,-14$, with
\begin{equation}\label{eq:quarterlargecost}
  2\Delta<.093\quad(32r=-10),\qquad
  2\Delta-2c(3/2-\ell_{120})<.020\quad(32r=-14).
\end{equation}
Use \rankfile{checks/octmultiquarterlarge.py}{\nolinkurl{checks/octmultiquarterlarge.py}}.
The first bound uses Section~\ref{sec:octmultifourmesh}
directly. For the second use its energy test with
the row \rankfile{checks/octmultiquarterlarge.py\#L16}{\texttt{ENERGY}} there replaced by the one in
this \rankfile{checks/octmultiquarterlarge.py}{verifier}, omitting the summand at one hundred
twenty in the objective and its cap.

\subsection{Balancing the four columns}

Lemma~\ref{lem:octmultiquarterframe} still applies.
Indeed its divisibility check on $2D_l,G_l$ already
includes these lifts. Its proof works unchanged for
the first three columns. In particular the fourfold
mass is balanced for both types of signs by the
first and third columns. For the fourth column,
use $S=\{5,F\}$ for $F=3,15$ in that proof.
The fourfold contribution to the second vacuum
entry vanishes. The other contribution has
absolute value at most $1/2$, since it comes from
a pair with one of the first two columns and thus
uses squared mass at most $1/2$ per phase.
This proves the balance also on the last column.
The assertions about the sums at $3,5$ follow as
before since every pair uses halves.

\subsection{The fourfold positions}

If fourfold positions occur, their squared mass
in each column is $h/4$ with $h=1$ or $2$ on some
high phase and its partner for the sum $2\Delta$.
Use either phase of this pair. The relative signs
give $h$ groups of four, counting repeated patterns
with multiplicity. On each group $j$ write $x_{ij}$
for the ratio of the global entry to the signed local
entry, constant by the odd diagonals.
Some $i_j$ satisfies
\begin{equation}\label{eq:quarterlargesign}
      \gamma_{i_j} x_{i_j j}>\sum_{i\ne i_j}\gamma_i x_{ij}.
\end{equation}
Indeed the product of the four signed local entries is
negative. Thus the product of the four sums with
exactly one minus sign in $(\gamma_i x_{ij})_i$
is the negative of the norm of $32\sqrt2 p_T$ in
the biquadratic field, hence negative by
Section~\ref{sec:octmultiquarterloss}.

Let $J_i$ be the mean of the remaining ratios on the
local support, weighted by local squares, taking zero
if $B_i=h$. Suppress $k$ and put $q_i=B_i-h$.
Then
\[
 \sum_j x_{ij}^2+q_i J_i^2\le B_i,
 \qquad
 4d_i=B_i-\sum_j x_{ij}-q_i J_i,
\]
with $2/3$ in place of $B_1$ in the second expression
on a low phase. There we also have
\begin{equation}\label{eq:quarterlargedisk}
  \sum_j(x_{1j}+1/3)^2+q_1(J_1+1/3)^2\le8/9 .
\end{equation}
In fact the squared error from $-v/3$ is at most
$4d_1/3$ as in Section~\ref{sec:octmultiquarterframe}.
Expand and complete the squares.

For $h=1$, each of the first three remaining entries
is a singleton of absolute value $1/2$. There can be
no additional global column there by multiplicity.
Consequently $J_1,J_2,J_3$ are signed odd reciprocals.
In particular for any of these on a high phase and
for the last two on any phase,
\begin{equation}\label{eq:quarterlargemiss}
     J_i\ne1 \quad\Longrightarrow\quad
      d_i\ge (5-\sqrt{17})/12>.073
\end{equation}
by maximizing $x_{i1}+J_i$ under $J_i\le1/3$.

Here are the individual phase bounds we use.
\[
\begin{array}{c|cc}
 &\text{high}&\text{low}\\\hline
 h=2& L_k>.072&L_k>.074\\
 h=1& L_k>.039&L_k>.065\quad(J_1\le1/3)
\end{array}
\]
For clarity we give the short Cauchy calculation, also
checked by the \rankfile{checks/octmultiquarterlarge.py}{verifier}. Subtract from $4L_k$ the sum
of the differences in \eqref{eq:quarterlargesign}
times $\mu$. Use for $h=2$ on high phases $\mu=1$ if
the two dominant indices agree and $2/5$ otherwise,
and on low phases $\mu=1/2$. For $h=1$ take $\mu=1$,
except on a low phase with $i_1=3$, $J_3\ne1$,
where we take $\mu=1/2$.
For each column put
$u_j=1+\mu$ if $i=i_j$, $1-\mu$ otherwise.
In its contribution divided by $\gamma_i$ we must
bound $\sum_j u_j x_{ij}+q_i J_i$ above.
Use $\sqrt{B_i(\sum u_j^2+q_i)}$ with these refinements.
\begin{itemize}
\item In the first column at a low phase use
$-(\sum u_j+q_1)/3+\sqrt{8(\sum u_j^2+q_1)}/3$
by \eqref{eq:quarterlargedisk}. For $h=1$, $u_1\le1$
use $(1+u_1)/3$ by $x_{11}+J_1\le2/3$ and
$J_1\le1/3$.
\item For $h=1$ in the first three columns outside
that low first column, use $1+u_1$ when $u_1\le1$
or $J_i=1$. In the high first column take $J_1=1$
since \eqref{eq:quarterlargemiss} already suffices
otherwise. In the low third column for $i_1=3$
and $J_3\ne1$ use $(1+u_1\sqrt{17})/3$.
\end{itemize}
Taking the minimum over the ten or four choices of
unordered dominant indices gives the bounds displayed.

This excludes $h=2$. By balance and the half-integral
sum at $3,5$, if any fourfold positions remain,
$h=1$ at all phases. For $32r=-10$ the low $J_1$
cannot be one since it would cost at least $1/12$
by the squared error estimate in addition to the
high cost. The two bounds for $h=1$ therefore exclude
this case by \eqref{eq:quarterlargecost}.

For $32r=-14$, \eqref{eq:quarterlargecost}
and \eqref{eq:quarterlargemiss} give $J_2=J_3=1$
on all four phases. Use the integral $G_3$ in binary
notation and the integral operator $L_4$ on the
dyadic vacuum block from
Section~\ref{sec:octmultiquarterframe}.
At a primitive position
\[
       C G_3=-\mathrm i\sqrt2\,\sigma z,
       \qquad
       \lambda_4=\frac{v-y-\mathrm i(z-t)}
                         {v+y-\mathrm i(z+t)} .
\]
At a fourfold position multiplication by $\lambda_4$
sends $-\mathrm i z$ to $-y$, by the product of the
four signs. It fixes $-\mathrm i z$ at the singleton.
Consequently $\langle S_*e_0,L_4G_3\rangle$, integral
at two since $S_*$ is the odd Weyl product, equals
\[
   -\frac{\mathrm i}{4\sqrt3}
   -\frac1{4\sqrt5}\sum_{k=1,3,5,7}\sigma(k)
                       \langle y,Y\rangle_{\mathrm{fourfold},k}.
\]
Indeed apply $C$ to both arguments, including the
duplicates at $k+8$, and use $Z=\sigma z$ at the
singleton. Cross terms vanish by the odd diagonals.
The sum vanishes by transport of the complete inner
product on $3,5$ and on $1,7$, as the singleton
contribution agrees within each pair.
The first term alone is impossible. This excludes
all fourfold positions.

\subsection{The half pairs}

We now work at $3,5$, with $d_i=d_{i,k}$.
We give the adjustments to the last argument of
Section~\ref{sec:octmultiquarterframe} for the larger
fourth norm. We always have
$d_1+a d_2+b d_3<.093$. If $v$ is paired with $z$
or $t$, we have $|s|>.407$ on that pair. Thus only
$z$ is possible, since $|H|\ge3|s|$ for a pair with
$t$, while $|H|\le\sqrt{3/4}$. On a pair with $z$
both entries attain their targets, by the unit
ratios and the reciprocal calculation as before.

If $v$ is pure, any additional global column
would occur at both its positions. For $H$ use
the same ratio bound as above. For either other
column of weight $g=a,b$ the ratio to $|s|$ is at
least one, so the Cauchy bound of that section costs
at least $(1+g-\sqrt{1+g^2})/2>.093$.
Thus $s=v$ by the signed odd reciprocal rule.

If $z$ is pure, an additional $Y$ is impossible by
the same bound with $b,a$ in place of $1,g$.
With additional $H$ the ratio $|H/Z|$ is one or
at least $5/3$ by Section~\ref{sec:octmultiquarterloss},
since the first two positive rational parts above one
for norm-one units at five are $3/2$ and $7/2$.
In the first case $v_2(Z)=-2$ since
$8\sqrt2 p_T=(1\pm1/\sqrt5)Z/\sqrt3$.
Integrality of $2\sqrt6(5\mp\sqrt5)/Z$ gives
$|Z|\le1/4$, impossible by the loss on $z$.
In the other case, putting $u=|Z|$, we have
\[
 b d_3+c d_4\ge
 b(1/2-u)+c\left(3/2-\sqrt{(3/2)(3/2-2(5u/3)^2)}\right)
 >.18
\]
by Cauchy--Schwarz, impossible. Thus $Z$ attains
its target also when $z$ is pure, as $b/6>.093$.

Since $\ell_{24}\ne1/2$ by \eqref{eq:octmultifourmesh},
at some high phase $z$ must therefore be paired
with $y$ and have positive loss. As in
Section~\ref{sec:octmultiquarterframe}, this gives
$d_3\ge1/10$, excluding $32r=-14$. On the other
high phase $z$ attains its target, with less than
$.036$ left in the budget for $a d_2+c d_4$.
There $y$ also attains its target. Indeed if paired
with $z$ use $|Y|\ge|Z|$. If pure, a companion
$H$ requires $|H|\ge|Y|$, and the preceding Cauchy
bound with $a$ in place of $b$ and ratio one in place
of $5/3$ gives cost greater than $.063$.
If paired with $t$ and $|H|\ge5|Y|/3$, put $u=|H|$.
The remaining local squared mass of $t$ is one, giving
\[
 a d_2+c d_4\ge a(1/2-3u/5)
             +c(3/2-u-\sqrt{3/2-2u^2})>.055 .
\]
In the remaining cases use the signed odd reciprocal
test, as a discrepancy costs at least $a/6$.

Thus $d_2=0$ on both high phases by transport.
The pair $y,z$ with a discrepancy occurs also on
the low partner for the sum $2\Delta$, by balance.
There $z$ attains its target by transport from the
other high phase. Hence $y$ also does by $|Y|\ge|Z|$
and the loss bound. Transport gives $d_2=0$ on both
low phases, contradicting $\ell_{40}\ne1/2$.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterlarge}
There are at most $5770$ signed lifts on $45$
projections for $19$ orders and $19$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultiquarterlarge} to the
quarter list in Corollary~\ref{cor:octmultipairtwoshift}.
This gives $4264+1506=5770$ lifts.
Count their images on the union.
\end{proof}
\section{A sign condition on fourfold positions}
\label{sec:octmultiquarterwalls}

Use $L=\Q(\sqrt3,\sqrt5)$ with $\tau_3,\tau_5$ changing
just the indicated radical.

\begin{lemma}\label{lem:quarterwalls}
Let $u\in L^\times$ generate an invariant fractional ideal.
If $u\equiv1\pmod{4\mathcal O_{L,2}}$ then
$u\,\tau_3\tau_5(u)>0$.
\end{lemma}

\begin{proof}
By the relative unit argument of
Section~\ref{sec:octmultifourpure}, $N(u)=n^2$ with
$n$ a positive rational dyadic unit. The three relative
norms divided by $n$ are norm-one units, scalar modulo
four, and their product is $u^2/n$. Put
\[
            e_3=2+\sqrt3,\qquad e_5=\phi^2,\qquad
            e_{15}=4+\sqrt{15},\qquad \phi=(1+\sqrt5)/2 .
\]
Up to sign these generate the norm-one units. Modulo
four their orders up to scalars are $2,3,2$, by
squaring or cubing. Thus
\[
                u^2/n=(e_3^a\phi^{3b}e_{15}^c)^2
\]
for integers $a,b,c$, since the overall sign is positive.
The quotient of $u$ by the element in parentheses
has rational square, so up to a rational dyadic unit is
$(\sqrt3)^r(\sqrt5)^s$ with $r,s\in\{0,1\}$.
Using $\phi^3\equiv-\sqrt5$ and
$e_{15}\equiv\sqrt{15}$ modulo four,
\[
             (\sqrt3)^{r+c}(\sqrt5)^{s+b+c}(2+\sqrt3)^a
\]
is scalar modulo four. Reduction modulo two gives
$r+c\equiv a\pmod2$. Now $\sqrt3(2+\sqrt3)=3+2\sqrt3$
and $\sqrt5=-1+2\phi$ are independent modulo four up
to scalars, in the integral dyadic basis
$1,\sqrt3,\phi,\phi\sqrt3$. Hence $a$ and $s+b+c$
are even. Thus $r+s+b$ is even, giving the assertion
by the signs.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterwalls}
For $m=1$ in Proposition~\ref{prop:octmultiquarterthird}
there are no fourfold positions.
\end{proposition}

\begin{proof}
Suppose such positions occur. Use
Lemma~\ref{lem:octmultiquarterexchange}, with phases
$3,5$ called high and $1,7$ low. Put
$\gamma=(1,a,b,c)=(1,1/\sqrt5,1/\sqrt3,1/\sqrt{15})$.
Take the ratios of the global entries to the signed
local columns of Section~\ref{sec:octmultiquarterlarge},
hence to $-v$ at eight on the low phases. Let $x_i$ be
the common ratio on the fourfold positions and $j_i$
its average on the rest of the local support weighted by
local squares. Write $r=1/3$ at eight
on the low phases and $r=1$ otherwise. On each phase
we have
\[
      4d_i=2r-x_i-j_i,\qquad x_i^2+j_i^2\le2.
\]
At eight on the low phases we also have
$(x_1+1/3)^2+(j_1+1/3)^2\le8/9$ by
\eqref{eq:quarterlargedisk}. On each phase an index $l$
satisfies
\begin{equation}\label{eq:quarterwalls}
          \gamma_l x_l>\sum_{i\ne l}\gamma_i x_i .
\end{equation}
At high phases take $l=1$ by \eqref{eq:quarterexchangesign}.

\subsection{Two inequalities}

Put
\[
 B(u,w)=2-\sqrt{2(u^2+w^2)},\qquad
 B_*(u,w)=\frac{2+u+w-\sqrt{8(u^2+w^2)}}3 .
\]
These bound $2r-u x_i-w j_i$ from below by
Cauchy--Schwarz, using $B_*$ for $r=1/3$.
On a low phase subtract half the difference in
\eqref{eq:quarterwalls} from $4\sum_i\gamma_i d_i$.
Thus with $u_i=3/2$ at $l$ and $1/2$ elsewhere,
\[
 4\sum_i\gamma_i d_i>
      B_*(u_1,1)+\sum_{i>1}\gamma_i B(u_i,1).
\]
For $l=1,4$ the right side exceeds $.337,.399$
respectively. Both contradict \eqref{eq:qframe}.

Next suppose the two contributions are exchanged
under transport. Add the losses over all phases,
subtracting the full difference in \eqref{eq:quarterwalls}
on each phase after multiplication by four.
On each transported pair $x_i,j_i$ interchange, so the
two coefficients on $x_i,j_i$ after averaging are the
corresponding $u_i$ of the two phases.
With $u,w$ denoting the two low coefficient lists, this
gives
\[
\begin{aligned}
 4(2\Delta)>{}& B(3/2,3/2)+B_*(u_1,w_1)\\
 &+a\big(B(1/2,1/2)+B(u_2,w_2)\big)\\
 &+\sum_{i=3,4}\gamma_i
                 \big(B(1/2,u_i)+B(1/2,w_i)\big).
\end{aligned}
\]
For the three unordered choices of low indices
$22,23,33$ this right side exceeds $1,.63,.47$
respectively. Thus only preservation remains.

\subsection{The two signs}

Use $M,P,h$ from the proof of
Lemma~\ref{lem:octmultiquarterexchange}.
We can assume $MD_l$ lies in the image of $P$
for every binary index $l=2,6,3,7$, as the alternative
gives exchange. We claim $M G_2,M G_6$ are integral
at two. Indeed $G_l=[\kappa]D_l$ for $l=2,6$ with
$\kappa=\sqrt2\cos(\pi k/4)$. In the $C$ basis the
multiplier $\lambda_h$ for $L_h$ acts outside the
fourfold positions on the first two columns by
$1,-1$ respectively. This follows from the pair
list, using $h=4$ for $13,24$ and $5$ for $14,23$.
On the fourfold positions it sends the two real
columns to the two imaginary columns up to signs.
Indeed substitute $(1,1,1,-1)/4$ with the four
relative signs in the formula for $c_T$.
But $P[\kappa]M D_l=0$ for $l=3,7$, since $\kappa$
changes sign in the transported pairs there, by
Lemma~\ref{lem:octmultipairtransport}.
Thus
\[
       P L_h G_2=(I-M)G_2,\qquad P L_h G_6=-(I-M)G_6,
\]
proving the claim by Section~\ref{sec:octmultiquarterframe}.

By preservation, $x_1,x_2$ are constant on the high
phases and on the low phases separately. Denote the
two values with subscripts $H,L$. Taking inner products
of $S_*e_0$ against $M G_2,M G_6$ gives
\[
     -\frac{x_{1,H}+x_{1,L}}8,\qquad
      \frac{x_{2,H}+x_{2,L}}{8\sqrt5},
\]
respectively. Indeed pass to the $C$ basis, where
the first argument becomes the global vacuum column,
and sum the fourfold masses $1/4$ including the
duplicates at $k+8$. The odd Weyl product is integral
at two, so both numerators vanish modulo eight.

Use the phases $3,1$, on which $x_3,x_4$ agree.
At each take the fourfold entry up to sign and conjugacy
so that $32\sqrt2 p_T$ becomes
\[
                   U=x_1+a x_2+b x_3-c x_4 .
\]
These elements of $L$ generate invariant ideals and
have dyadic valuation one by the local valuation of
the fourfold entries. Moreover $U_H$ is totally positive
by the norm sign argument of
Section~\ref{sec:octmultiquarterframe}. We have
$U_L\equiv-\tau_3(U_H)\pmod8$ by the two numerators.
Applying Lemma~\ref{lem:quarterwalls} to
$-U_L/\tau_3(U_H)$ shows that
$U_L$ and $\tau_3\tau_5(U_L)$ have the same sign.
If negative, \eqref{eq:quarterwalls} holds at $l=4$.
If positive, it holds at $l=1$. Both are impossible.
\end{proof}
\section{Two pure columns and their odd inner products}
\label{sec:octmultiquarterouter}

There are now two rows with $m=1$. We use $D_l,G_l$
as in Section~\ref{sec:octmultiquarterframe}, so in particular
the multiplier defining $G_7$ is
$\sigma_k=\sqrt2\sin(\pi k/4)$.

\begin{lemma}\label{lem:octmultiquarterouter}
At either denominator, on the $1940$ lifts allowing the
quarter pairs $13,24$ we have
\[
           G_2\equiv G_3,\qquad G_6\equiv G_7\pmod2.
\]
On the $2324$ lifts allowing the quarter pairs $14,23$
we have
\[
           G_2\equiv G_7,\qquad G_6\equiv G_3\pmod2 .
\]
\end{lemma}

\begin{proof}
Use \rankfile{checks/octmultiquarterouter.cc}{\nolinkurl{checks/octmultiquarterouter.cc}}.
Repeat the row calculation of
Section~\ref{sec:octmultiquarterexchange}, now at
both $w=2,3$. For either indicated pair $l,l'$
add the equation $128(z_l+z_{l'})=0$ modulo $8192$
using binary indices. In every case the equation
is already implied. The second rotation entries
are $\pm32G_l$ on these rows, and both columns
vanish on induction.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterouter}
On the list allowing quarter pairs $14,23$ both $v,t$
are pure on every primitive phase. In particular all
local pairs are $y,z$. Put
\[
       a_3=-2\langle t,H\rangle_3,\qquad
       a_5= 2\langle t,H\rangle_5 .
\]
These are odd at two and satisfy
\begin{equation}\label{eq:quarterouter}
           a_3+a_5\equiv4\pmod8,\qquad
           a_3-a_5\equiv2\pmod4 .
\end{equation}
\end{proposition}

\begin{proof}
There are no fourfold positions by
Proposition~\ref{prop:octmultiquarterwalls}.
Hence $v$ is pure and a quarter pair $y,z$ occurs
by Propositions~\ref{prop:octmultiquarterdiagonal}
and~\ref{prop:octmultiquarterpure}. Only the half pair
$y,t$ could still meet $t$. Write $L_5$ for the
local character operator of the induction label
$A_5$ as in Section~\ref{sec:octmultiquarterframe}.
On primitive positions its multiplier squared is
one except on $y,t$, where it is minus one.
Now $D_2+D_7$ is integral by the pairing of the
$t_l$ at denominator eight and the description at
denominator four. Therefore
\[
              \big((I-L_5^2)(D_2+D_7)\big)_0
                    =\tfrac12\sum_{k=1,3,5,7}
                       \sum_{y t\ne0} t^2
                       \quad\text{belongs to }\Z_2 .
\]
Indeed $CD_7=-\mathrm i\sqrt2\,t$ on the primitive
phases, so the formula follows by pairing with the
vacuum column, cancelling the mixed terms and
including the translates by eight.
A half pair fills its two columns on that phase
and on the phase shifted by four by balance.
There must still be room for $y,z$. Thus if $y,t$
occur, the right hand side is $1/2$, impossible.

Let $S_*$ denote the odd Weyl product and put
$c=\mathrm i/\sqrt{15}$, a unit at two.
The vacuum inner products, conjugate linear
in the first argument, are
\[
\begin{array}{c|rr}
       &\langle S_* e_0,D_l\rangle &\langle S_* e_0,G_l\rangle\\\hline
 l=2 &1/6 &-1/3\\
 l=7 &c(a_3-a_5)/4 & c(a_3+a_5)/4 .
\end{array}
\]
In fact apply $C$ to both arguments. At $l=2$
we obtain one fourth of the sum of
$\langle v,s\rangle_k$, with multiplier
$\sqrt2\cos(\pi k/4)$ in the second column.
Use Proposition~\ref{prop:octmultiquarterpure}.
At $l=7$ use $-c/4$ times the sum of
$\langle t,H\rangle_k$, with multiplier $\sigma_k$
in the second column. The inner products at $1,7$
equal those at $3,5$ respectively by transport.
Since $S_*$ is integral at two, pair its vacuum
column with $D_2+D_7$ and with $(G_2+G_7)/2$,
integral by Lemma~\ref{lem:octmultiquarterouter}
in the latter case. This gives \eqref{eq:quarterouter}.
Adding and subtracting gives the asserted oddness.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterouterpure}
Suppose in addition that on the support of $t$ at
$3,5$ only $H$ occurs globally. On these two phases
there is exactly one position with
$H\ne-\sigma_k t$. At this position
$H=-\sigma_k t/n$ with a signed odd integer
$n\equiv13\bmod16$, different from $-3$.
The contribution of the last column to $2\Delta$
is at least $3/(13\sqrt{15})$.
\end{corollary}
\begin{proof}
At each such position $|t|=1/2$.
The signed odd reciprocal rule gives $H=-\sigma_k t/n$,
and each $n\ne1$ costs at least $1/(6\sqrt{15})$
in $2\Delta<.078$. Thus at most one differs from
one, and some change is necessary by
\eqref{eq:quarterouter}. Hence
$a_3+a_5=1+(1+1/n)/2$, giving the congruence.
The value $-3$ alone costs $1/(3\sqrt{15})>.078$.
Now $1/n\le1/13$, proving the bound.
\end{proof}
\section{Pairing the two middle columns}
\label{sec:octmultiquartermiddle}

\begin{proposition}\label{prop:octmultiquartermiddle}
On the $2324$ lifts of Proposition~\ref{prop:octmultiquarterouter}
the columns $y,z$ have the same support, with equal
absolute entries there. In particular, on the primitive
positions of the geometric vacuum block at two,
\[
       \lambda_1^4=1,\qquad
       \lambda_4=\lambda_1^{-1},\qquad
       \lambda_5=\lambda_1^2 .
\]
\end{proposition}

\begin{proof}
Keep $a=1/\sqrt5$, $b=1/\sqrt3$, $c=1/\sqrt{15}$.
Let $h_k$ be the squared mass on $y,z$ pairs in
either column at phase $k$. By
Proposition~\ref{prop:octmultiquarterouter} all remaining
local entries are singletons of absolute value $1/2$.
Thus $h_k$ is zero, $1/4$ or $1/2$ and
$h_1=h_5$, $h_3=h_7$ by
Lemma~\ref{lem:octmultiquarterframe}.

If $h_k=0$, then $Z=\sigma_k z$ on that phase.
Indeed $s$ vanishes off the support of $v$ by
Proposition~\ref{prop:octmultiquarterpure}.
A companion $Y$ or $H$ at a singleton of $z$ would
have absolute value at least $|Z|$ by the unit ratios
in Section~\ref{sec:octmultiquarterloss}, and occur on
both positions. The pure column estimate of
Section~\ref{sec:octmultiquarterframe} excludes this.
A change of a signed odd reciprocal would cost at
least $b/6>.078$. Thus if one $h_k$ vanishes, $Z$
attains its target there and on the phase shifted by
four. Transport in the third column gives
$\ell_{24}=1/2$, contrary to \eqref{eq:octmultifourmesh}.

\subsection{The singleton contributions}

Suppose some $h_k=1/4$. Since $h_3+h_5$ is a multiple
of $1/2$, we have $h_k=1/4$ on all four phases.
There is a single remaining position in each column
at each phase. No additional global column can occur at
either singleton by multiplicity. Thus the ratios
$j_{i,k}$ to the signed targets there are signed odd
reciprocals, $i=2,3$ in column order.

Write $L=L_1$ for the local character operator of $A_1$.
On the negative space of $V$ in the block,
$(I+L^2)/2$ projects in the $C$ basis to the singletons.
Apply $I+L^2$ to $G_6,G_3$, respectively, and take
inner products with $S_* e_0$. This gives the two
quantities
\[
       \frac{1}{8\sqrt5}\sum_k j_{2,k},\qquad
       \frac{\mathrm i}{8\sqrt3}\sum_k j_{3,k}
\]
up to sign. Indeed apply $C$ to both arguments as in
Section~\ref{sec:octmultiquarterouter}. The local
square at a singleton is $1/4$ and the character
multiplier doubles its contribution. Both quantities
are integral at two. Consequently in \emph{each}
column some $j_{i,k}$ differs from one.

If $j_{i,k}\le1/3$, Cauchy--Schwarz on the remaining
mass $1/4$ gives
\[
              d_{i,k}\ge
       \frac{2-j_{i,k}-\sqrt{2-j_{i,k}^2}}4
                 \ge\frac{5-\sqrt{17}}{12}>.073 .
\]
In the budget $2\Delta$ each of $d_2,d_3,d_4$ is
counted once per transported pair, with its own weight.
The two changes therefore leave less than
$.078-.073(a+b)<.0033$ for the last column.

\subsection{A companion in the last column}

At some $k=3,5$ the last inner product misses its
target by \eqref{eq:quarterouter}. In particular
$u=2\langle-\sigma_k t,H\rangle_k>1-.0066/c>.974$.
A change of a signed odd reciprocal alone costs
$c/6>.0033$. Thus either $Y$ or $Z$ occurs with
$H$ on both positions, where $2|H|=u$. The ratio
of $|H|$ to the companion is at most $5/2$ by the
two bounds in Section~\ref{sec:octmultiquarterthird}.
The two exceptional ratios there require $u\le5/6$.
The companion therefore uses squared norm at least
$u^2/(2(5/2)^2)>.075$ off its own local support.

In this companion column $i$ we obtain
$d_{i,k}\ge(1-\sqrt{1-.15})/2>.039$.
If the change of singleton ratio in column $i$
is on the other transported pair, this extra loss
already exceeds the remaining budget, since its
weight is at least $a$.

It remains that all changes in this column occur
on the pair containing $k$. If there were just one
change, the singleton sum divisible by eight would
give $j\equiv5\bmod8$ for its signed odd reciprocal.
Thus $j\le1/5$, giving loss at least $1/10$,
again too large since $.027a>.0033$.
Both ratios on the pair must therefore change.
On phase $k$ the preceding square root estimate
now improves to
\[
        d_{i,k}\ge
          \frac{2-1/3-\sqrt{2-1/9-4(.075)}}4>.10 ,
\]
using the squared norm spent on the companion.
This is the same contradiction.

We conclude that $h_k=1/2$ everywhere. The stated
ratios follow from the table in
Section~\ref{sec:octmultiquartercoset}, or directly
from the four signed columns since only the two
outer singletons and the middle pair are possible.
\end{proof}
\section{An isolated entry at thirteen}
\label{sec:octmultiquarterthirteen}

We use the list allowing the quarter pairs $14,23$,
with phases $3,5$ called high and $1,7$ low.
As in Section~\ref{sec:octmultiquarterouter} use
$a=1/\sqrt5$, $b=1/\sqrt3$, $c=1/\sqrt{15}$.

\begin{lemma}\label{lem:octmultiquarterthirteen}
Suppose $Z=\sigma_k z$ is not attained on a phase
where $H=-\sigma_k t$ throughout. Then
\[
                   a d_{2,k}+b d_{3,k}\ge b/36 .
\]
\end{lemma}
\begin{proof}
Here $H$ vanishes off the support of $t$, and $s$
vanishes off the support of $v$. By
Proposition~\ref{prop:octmultiquartermiddle}, on the
support of $y,z$ we have only $Y,Z$. Both are nonzero
of the same valuation as $y,z$. Indeed
\[
       v_2(Y/\sqrt5+Z/\sqrt3)=v_2(y-\mathrm i z)
                                  =v_2(y)+1/2.
\]
Different valuations would give an integer on the
left, and at equal valuations we gain exactly $1/2$
since $v_2(1+\sqrt{15})=1/2$.

Consequently either $|Y|=|Z|$ or
\begin{equation}\label{eq:quarterthirteen}
                        |Z|\le7|Y|/9.
\end{equation}
In fact $R=(\sqrt3 Y+\sqrt5 Z)/(\sqrt3 Y-\sqrt5 Z)$
is a norm-one unit in $\Q(\sqrt{15})$, by invariance
of the ideal. With $A$ its rational part we have
\[
           (Z/Y)^2=\frac{3(A-1)}{5(A+1)} .
\]
The possible absolute rational parts start at
$4,31,244$ by taking powers of $4+\sqrt{15}$.
The value $A=-31$ would give $4/5$ in absolute
ratio, impossible at two. This proves the bound.

When the two absolute values agree both signed ratios
to target are signed odd reciprocals, by the same
calculation as in Section~\ref{sec:octmultiquarterframe}.
A group of positions with a given pair of ratios
has squared mass at least $1/8$, by the two relative
signs and the minimum absolute entry $1/4$.
If the common absolute reciprocal is at most $1/3$,
each loss is at least
\[
            1/2-h/3-\sqrt{(1/2)(1/2-h)}
                     \ge 1/2-1/24-\sqrt3/4
\]
where $h\ge1/8$ is its mass. The weighted sum exceeds
$b/36$. An incorrect sign at absolute reciprocal one
costs at least $2h$ in that column, also sufficient.

It remains to take equality with both targets off
the set in \eqref{eq:quarterthirteen}. If that set
has mass $h$, the remaining squared norm available
for $Y$ there is at most $h$. Thus $d_{3,k}\ge 2h/9$.
The set cannot be empty by hypothesis, proving the lemma.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterthirteen}
On at least one high phase the two positions of $t$
carry an additional global column $Y$ or $Z$.
\end{proposition}

\begin{proof}
Suppose otherwise. Use
Corollary~\ref{cor:octmultiquarterouterpure}, with
its single discrepancy on one of the high phases.
On the other high phase the last column attains its
target, hence also on its low partner by transport.
If the third column attains its target on both
of these phases, the second does too. Indeed
$|Z|\le|Y|$ on their common local support, so
the second norm is exhausted, and a change of sign
is too costly. But then transport gives
$\ell_{40}=1/2$, contrary to \eqref{eq:octmultifourmesh}.
Applying Lemma~\ref{lem:octmultiquarterthirteen} on
one of the two phases, we get
\[
        .078>2\Delta\ge c(1-1/n)/4+b/36 .
\]
This is impossible if $1/n\le1/29$. Hence $n=13$.

\subsection{The local Weyl matrix at thirteen}

Write $T$ for the discrepancy position, at high phase
$k$. At that phase each of the two positions on $t$
has $|t|=1/2$. The other position and both at the
other high phase are fixed by $S_{13}$, by
Lemma~\ref{lem:localinertia}, since there
$|p_Y|=1/(16\sqrt{30})$. At $T$ this absolute value
is divided by thirteen.

Every diagonal at thirteen fixes $T$ with sign positive.
Indeed it fixes $W_7$, commutes with $C$ and preserves
the phase. It fixes the other position on this support
by the same inertia argument. Hence
$r=(S_{13})_{T,T}$ is rational by the local Galois
rule. It belongs to $\frac1{13}\Z$. Away from thirteen
use Theorem~\ref{thm:localintegral}, and at thirteen
write $S_{13}=S S_{\ne13}^{-1}$. The row of $S$ at
$T$, divided by $p_T$, consists of global characters,
and $S_{\ne13}^{-1}$ is integral at thirteen.
As $T$ has trivial twist at thirteen and is fixed by
the diagonals there, the unramified compression bound
in \eqref{li:trivial} gives $-1/13\le r\le1$.

We also have
\[
         \langle S_{13}e_0,G_7\rangle
                      =\sigma_k (r-1)/8 .
\]
To check this, apply $C$ to the arguments and take the
odd diagonal type of $W_7$ in the first. On the primitive
phases this gives $S_{13} C D_7/16$, since $e_0=\sum_l W_l/8$.
As $C G_7=\sigma C D_7$, we can compute the difference
from the identity on the two high phases and double
by Lemma~\ref{lem:octmultipairtransport} applied to
$D_7,S_{13}D_7$. On the high phase $k$ the change
in the inner product before the factor $\sigma_k/16$
is $(r-1)/2$, as $|(CD_7)_T|^2=1/2$ and the other
position is fixed. Its translate by eight contributes
the same amount. There is no change at the other high
phase. Including the low partners thus gives
$2\cdot 2\cdot (r-1)/2$ before the factor $\sigma_k/16$.
The identity term is zero.

By Proposition~\ref{prop:octmultiquarterpure},
$S_{13}$ fixes $G_2$. In particular
$\langle S_{13}e_0,G_2\rangle=0$. The pairing in
Lemma~\ref{lem:octmultiquarterouter} and integrality
at two force $r\equiv1\bmod16$. Now
$13r\in[-1,13]\cap\Z$ forces $r=1$.
Thus $S_{13}$ fixes $T$ by unitarity. Its row in $S$
would be integral at thirteen, contrary to
$v_{13}(p_T)=-1$.
\end{proof}
\section{Eight quarter entries on every phase}
\label{sec:octmultiquartereighth}

Continue on the list allowing quarter pairs $14,23$.
At each phase $k$ put
\[
     u_k=2\langle-\sigma_k t,H\rangle_k,\qquad
     L_k=a d_{2,k}+b d_{3,k}+c d_{4,k}.
\]
Thus $u_3,u_5$ are $a_3,a_5$ of
Proposition~\ref{prop:octmultiquarterouter},
$u_1=u_3$, $u_7=u_5$, and
$L_3+L_7=L_5+L_1<.078$.
The sum of the last two terms of $L_k$ on $3,5$
together with just one of their first terms is also
less than $.078$.

\begin{lemma}\label{lem:octmultiquartereighth}
Suppose $B=Y$ or $Z$ occurs on the support of $t$ at
phase $k$. Then $u=u_k$ is positive, and on these
two positions $2|H|=u$. We have
\[
 \frac{|H|}{|B|}\le
  \begin{cases}
       7/4 & (B=Y),\\
       9/4 & (B=Z),
  \end{cases}
\]
with just one exception, $B=Z$, $|H/Z|=5/2$,
where $u=1$ or $u\le1/3$.
In all cases $L_k>.024$.
Unless in the exception with $u=1$, we have
$L_k>.029$. If $u\le3/5$ then $L_k>.062$.
\end{lemma}

\begin{proof}
Positivity follows from $c(1-u)/2<.078$. The odd
diagonals give both relative signs and constant
$H/t$ on the two positions. As $u$ is odd at two and
$P$ has valuation $-1$, the ratio $B/H$ is even at
two. Indeed write
\[
             P=(H\pm\sqrt d\,B)/\sqrt{15},
       \qquad d=3\ (B=Y),\quad d=5\ (B=Z).
\]
A smaller valuation for $B$ would persist, and at equal
valuations the leading terms would cancel.
As in Section~\ref{sec:octmultiquarterloss}, the square
of $H/B$ is $d(A-1)/(A+1)$ for the rational part $A$
of a norm-one unit. For $d=3$ the absolute rational
parts start at $2,7,26,97$, giving upper ratios
$3,2,9/5,7/4$ respectively at negative $A$.
The first three have reciprocals which are not even.
For $d=5$ the list starts at $3/2,7/2,9,47/2,123/2,161$,
giving $5,3,5/2,7/3,25/11,9/4$. This gives the stated
bounds since positive $A$ gives a ratio below $\sqrt d$.

In the exception write $u=5/n$ with $n$ rational.
Then up to signs
\[
                 p_T=\frac{5\pm2\sqrt5}{16n\sqrt{30}} .
\]
The valuation at each odd prime of this expression
with $n=1$ is zero except at three where it is $-1/2$.
As $1/p_T$ is integral, $n$ is an odd positive integer.
It is divisible by five, since otherwise the local
group at five would fix the position by
Lemma~\ref{lem:localinertia}, whereas its diagonal
changes the relative sign. This proves the assertion
about $u$.

For $g=a,b$ respectively and $r$ the upper ratio
just obtained, the two positions use squared norm at
least $u^2/(2r^2)$ in the companion column.
Consequently
\[
             L_k\ge \tfrac12\left(c(1-u)+
                         g(1-\sqrt{1-u^2/r^2})\right).
\]
The right hand side decreases up to one, by
$g/(r\sqrt{r^2-1})\le c$. For $r=7/4,9/4$ its
values at one exceed $.029$, and at $3/5$ exceed
$.062$. For $r=5/2$ use one and $1/3$, giving the
claims.
\end{proof}

\begin{proposition}\label{prop:octmultiquartereighth}
Every phase has eight positions with $|y|=|z|=1/4$.
Moreover $u_k>3/5$ at every phase, and on both
positions of $t$ there
\[
                       H=-\sigma_k u_k t.
\]
If $u_k<1$ a companion occurs on these positions on
both phases of the corresponding transported pair.
\end{proposition}
\begin{proof}
First we have on every phase
\[
                  b/36\le L_k<.078-b/36<.062 .
\]
For the lower bound a companion suffices by the lemma.
Without one, a change of any signed odd reciprocal
costs at least $c/6$. Otherwise $H$ attains its target
on the whole phase, hence also on the transported
partner. If $Z$ attains its target there as well,
it does so on both phases. Then $|Y|\ge |Z|$ on the
common local support by the proof of
Lemma~\ref{lem:octmultiquarterthirteen}, so $Y$ attains
its target on both by the norm bound and the cost of
a change of sign. Transport now gives $\ell_{40}=1/2$,
contrary to \eqref{eq:octmultifourmesh}. Thus that
lemma gives the lower bound. The upper bound follows
from the complementary phase.

If $u_k\le3/5$, the lemma and this upper bound
forbid a companion on either phase of its pair.
Take the high one. By
Proposition~\ref{prop:octmultiquarterthirteen}
the other high phase has a companion. Its cost is
at most $.078-c/5<.027$, since $c(1-u_k)/2$
and all three terms of that cost can be taken
together. Hence this other phase has $u=1$ by
the lemma. On the first phase only one signed odd
reciprocal can differ from one, since $2c/6>.078$.
The congruences of \eqref{eq:quarterouter} give
a cost of at least $3c/13$, as in
Corollary~\ref{cor:octmultiquarterouterpure}. Adding $.024$ already
exceeds $.078$. Thus $u_k>3/5$.

Without a companion, if a reciprocal differs from
one it is the only change and $u_k=(1+1/n)/2$.
The inequality just proved leaves only $n=3$,
contrary to oddness of $u_k$ at two. This proves
the assertions on $H$.

Finally a half entry in $y,z$ gives a pair of positions
exhausting both local columns. There only $Y,Z$ can
occur globally by multiplicity and valuation, so the
ratio test of Lemma~\ref{lem:octmultiquarterthirteen}
applies there. A ratio at most $7/9$ costs
at least $b/9>.062$ on $Z$. At equal magnitudes
the two columns attain their targets by the signed
odd reciprocal test. Thus neither is available as a
companion on $t$, so $H$ too attains its target.
This contradicts the positive lower bound on $L_k$.
All entries in the pair therefore have absolute value
$1/4$, giving eight positions by the norms.
\end{proof}
\section{The only possible companion of the last column}
\label{sec:octmultiquartercompanion}

\begin{proposition}\label{prop:octmultiquartercompanion}
For every possibility in Proposition~\ref{prop:octmultiquartereighth},
the restriction of $Y$ to the geometric vacuum block at
two is supported on the eight positions of $y,z$ at each
primitive phase.
Whenever $u_k<1$, both phases of its transported pair
have $Z$ on both positions of $t$, with
\[
                     2|Z|\ge 4u_k/9>4/15 .
\]
\end{proposition}
\begin{proof}
At $u_k=1$ we claim
\begin{equation}\label{eq:quartercompanionsign}
                         d_{3,k}\ge d_{2,k}.
\end{equation}
Indeed $H$ attains its target, and hence on the eight
middle positions $|Z|\le |Y|$ by
Lemma~\ref{lem:octmultiquarterthirteen}.
All the signs of $Y$ here are correct. For otherwise
put $x_i,z_i$ for the signed ratios of $Y,Z$ to their
targets on these eight positions. On at least two of
them we have $x_i<0$ by the odd diagonals.
Taking averages over the eight positions gives
\[
 \begin{split}
       \mathbb E(a x_i+b z_i)
         &\le\mathbb E\big((b+a\,\operatorname{sgn}x_i)|x_i|\big)\\
         &\le\sqrt{3(a+b)^2/4+(b-a)^2/4},
 \end{split}
\]
since $\mathbb E x_i^2\le1$. Thus $L_k>.067$, contrary
to the upper bound $.062$ of the preceding section.
Now $z_i\le x_i$, proving \eqref{eq:quartercompanionsign}.

Suppose $Y$ occurs on $t$ at phase $k$. Put $u=u_k$.
The loss in that column satisfies
\[
        d_{2,k}\ge \tfrac12(1-\sqrt{1-(4u/7)^2}).
\]
If $u=1$, \eqref{eq:quartercompanionsign} gives
$L_k\ge (a+b)d_{2,k}>.09$, impossible. If the other
transported pair for $t$ has value one, use
\eqref{eq:quartercompanionsign} there at the phase
of the same height as $k$, so the second loss is
$d_{2,k}$ by transport. We obtain
\[
 2\Delta\ge (a+b)d_{2,k}+c(1-u)/2
      \ge\frac{a+b+c-\sqrt{(a+b)^2+(7c/4)^2}}{2}>.081.
\]

Both values are therefore below one. On each phase
a companion is necessary. A companion $Y$ costs more
than $.040$ and a companion $Z$ more than $.030$,
counting just the companion and the last column.
These bounds follow by evaluating the decreasing
functions of Lemma~\ref{lem:octmultiquartereighth}
at one, since its exception is excluded by
$3/5<u_k<1$ on each phase.

Take $k'$ opposite to $k$ in both height and
transported pair, so $L_k+L_{k'}=2\Delta$.
A companion $Y$ at $k'$ is now impossible. For $Z$
there, we have counted the second loss at the height
of $k$ and the third loss on the pair of $k'$, together
with both last losses. On the partner of $k$ for the
last column, neither companion loss has been counted.
This adds more than $.010$ in either case, by the
same square root bounds for the companions alone at
$u=3/5$. Thus $2\Delta>.080$, again impossible.

By Proposition~\ref{prop:octmultiquarterpure} the only
possible companion on the support of $v$ is $Z$.
This proves the support assertion, and the remaining
bound follows from Lemma~\ref{lem:octmultiquartereighth}.
\end{proof}
\section{A signed permutation on the primitive positions}
\label{sec:octmultiquarterpermutation}

Continue on the list allowing quarter pairs $14,23$,
with $U=T_2$, $C=S_2$, $Q=CU^2C^{-1}$ and $V=Q^4$.
Use the geometric vacuum block at two. Within this
block let $\mathcal P$ consist of the positions
where $U^8=-1$. Write $c_T=C_{T,0}$ and
$\lambda(T)=C_{T,A_1}/c_T$. On $\mathcal P$ let
$\mathcal R$ be the positions where $\lambda$ is real.
By Proposition~\ref{prop:octmultiquartermiddle} we have
\[
 \lambda=1\ \text{on }v,\qquad
 \lambda=-1\ \text{on }t,\qquad
 \lambda=\pm\mathrm i\ \text{on the pairs }y,z .
\]
Thus $\mathcal R$ consists of the positions of $v,t$.

\begin{lemma}\label{lem:octmultiquarterpermutation}
The global column $Z$ vanishes on the support of $v$.
\end{lemma}
\begin{proof}
An additional entry there is possible only at a low
phase. As in Section~\ref{sec:octmultiquarterpure}
we would have $2|Z|\ge4/7$ at the two positions.
This costs at least
\[
              \tfrac b2(1-\sqrt{1-16/49})>.051
\]
by the norm spent off the support of $z$.
By \eqref{eq:quarterouter} some transported pair for
$t$ has $u_k<1$. If this is the pair containing the
low phase, count also the squared norm on the two
positions of $t$ by
Proposition~\ref{prop:octmultiquartercompanion}. Then
\[
       b d_{3,k}\ge
            \tfrac b2(1-\sqrt{1-16/49-16/225})>.064,
\]
which contradicts $L_k<.062$.
If it is the other pair, the third and fourth terms
there cost more than $.030$ by
Section~\ref{sec:octmultiquartercompanion}, again
impossible.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterpermutation}
The operator $Q$ preserves $\mathcal R$ as a coordinate
subspace. Let $T$ be a position of $t$ where $Z\ne0$.
Orient both positions of $t$ on its phase with $t=1/2$,
and likewise on the phase shifted by eight. Write
$T^\#$ for the translate of $T$ under the dyadic
diagonal of parameter five, disregarding its sign.
Then
\[
       V e_T=e_{T^\#},\qquad
        C^{-1}(e_T-e_{T^\#})\ \text{is supported on }\mathcal R.
\]
Here $e_T$ denotes the oriented coordinate vector.
\end{proposition}

\begin{proof}
The operator $Q$ preserves $\mathcal P$, since it
commutes with $U^8$ by multiplication modulo sixteen.
On $\mathcal P$ it fixes the four columns
$c\lambda^j$, $0\le j\le3$. Indeed these are
restrictions of columns of $C$ at induction,
with indices $0,1,5,4$ respectively. Write
$M_h$ for the diagonal of $h$. Use
\[
         A=Q M_{\bar\lambda}Q^{-1},\qquad
         B=U^{1/2}A U^{-1/2}
\]
on $\mathcal P$, taking the same square root on each
twist. Thus $B$ is the restriction of $F_2(M_\lambda)$
of Lemma~\ref{lem:localadjacent}, since $C^2$ acts on
the ratios by dyadic complex conjugation.

The unitary matrix $B$ is a signed permutation.
In fact it has entries in $\Z_2$
by Lemmas~\ref{lem:localadjacent} and~\ref{lem:localweighted}.
It is defined over $\Q(\zeta_{32})$, totally ramified
at two, so it is rational. It is integral away from
two by Theorem~\ref{thm:localintegral}, since the
diagonal entries used are fourth roots of unity.

The monomial matrix $A$ preserves each value of
$\lambda$, by
\[
                 A c=\bar\lambda c,\qquad
           A(\bar\lambda c)=\bar\lambda^2 c .
\]
In a row on $\mathcal R$ the entry is therefore
$\pm1$ since the two $c$ entries have ratio $\pm1$.
The corresponding entry of $B$ is also a sign, so
the two twists are equal. At a fixed twist each
real value occurs just twice. Since $A$ has $c$
as eigenvector up to that common sign on the pair,
$A^2$ is the identity on $\mathcal R$.
But $A^2=Q M_{\lambda^2}Q^{-1}$ and the multiplicity
of one is exactly the size of $\mathcal R$.
This proves the first assertion.

\subsection{The two real positions with an additional column}

The restriction of $Z$ to $\mathcal P$ is fixed by
$Q$, since it is proportional to the restriction of
$C S_* W_3$. Its part on $\mathcal R$ is also
fixed. This part is supported on $t$ by
Lemma~\ref{lem:octmultiquarterpermutation}, and is
therefore negated by $A$. On the pair containing
$T$ the entries of $Z$ are opposite and those of
$c$ equal, so $A=B=-I$ on this pair.
The same holds after shifting by eight.

The diagonal of parameter nine fixes $T$ with
positive sign, since it fixes the two columns $t,Z$
and their ratio distinguishes the two positions.
The ratio agrees at $T^\#$, as both columns are
negated by the diagonal of parameter five.
We have $VUV=D_2(9)U^9$ modulo sixteen.
Thus $V e_T$ is supported on the phase shifted by
eight. The operator $V$ fixes the columns $t$ and
$Z|_{\mathcal R}$ and commutes with $U^2$.
Restrict these columns to the two phases with the
same $U^2$ eigenvalue, namely the phases $k,k+8$.
In the chosen orientations the diagonal of parameter
five has sign minus on each of the two translates,
so both column entries agree with their translates.
Their span contains
$e_T+e_{T^\#}$. Hence $V e_T=e_{T^\#}$.

\subsection{Returning to the first rotation}

Put $x=e_T-e_{T^\#}$. Then $Vx=-x$ and $C^{-1}x$
is supported on $\mathcal P$. By the adjacent
congruence at one,
\[
       C M_{\lambda^2} C^{-1} x
                          \equiv B^{\circ 2}x=x\pmod2 .
\]
The left side is a rational integer column. Indeed
the conjugated matrix is rational by the same
unramified argument at one, and integral at two.
Away from two use only the values on $\mathcal P$.
It has squared norm two on this input and belongs
to the negative space of $V$. Therefore the column
is $x$ or $-x$.

To see that the sign is positive, sum $x$ over
the two positions on the phase. Put $k'=4-k\bmod8$
where $k$ is the phase modulo eight. The transport
of $D_7$ in Lemma~\ref{lem:octmultipairtransport}
takes this sum under $C^{-1}$ to a multiple of the
corresponding sum at $k'$, as in
Lemma~\ref{lem:octmultipairlines}. Explicitly, if $a$
denotes the sum using plus in place of minus and $a'$
its counterpart at $k'$, transport gives
$CUC^{-1}a=a'$. Use $CUC^{-1}=U^{-1}C^{-1}U^{-1}$
to obtain the assertion. Hence $C M_{\lambda^2}C^{-1}$
fixes the sum. Its two disjoint summands are therefore
both fixed. This proves the claimed support.
\end{proof}
\section{Individual transport at the two outer positions}
\label{sec:octmultiquartertwo}

Use the notation of
Proposition~\ref{prop:octmultiquarterpermutation}.
We still denote by $k$ an odd phase between one and
seven and write $k'=4-k\bmod8$ in the same range.

\begin{proposition}\label{prop:octmultiquartertwo}
The magnitude of $Z$ on the positions of $t$ at $k$
is the same as on their partners at $k'$.
Suppose it is nonzero. On each phase number the two
positions so that $t=1/2$ in the oriented basis and
the first has $Z>0$. Denote them by $T_1,T_2$ at $k$,
using primes at $k'$. On dyadic twist one, the columns
\[
          X_j(Y)=C_{Y,T_j}/c_{T_j}
                  = C_{Y,T'_j}/c_{T'_j},\qquad j=1,2,
\]
extended by zero elsewhere, are orthogonal integer
columns of squared norm $128$. More precisely,
\[
 \frac{X_1+X_2}2=2(D_7+\sigma_k G_7),\qquad
                    B=\frac{X_1-X_2}2
\]
where $B$ is integral of squared norm $64$,
of binary type three, supported at twist one off
induction. We have $VB=-B$ and $B$ is orthogonal
to $D_3,G_3$.
\end{proposition}

\begin{proof}
For any of the transported columns $a$ of
Lemma~\ref{lem:octmultipairtransport} put
\[
    x_k(a)=(P_k-P_{k+8}) C a
\]
where $P_j$ selects the twist $\zeta_{16}^j$ of $U$.
For the columns of types three and seven we have
\begin{equation}\label{eq:quartertwotransport}
          C^{-1}x_k(a)=\zeta_{16}^{k+k'} x_{k'}(a).
\end{equation}
Indeed apply $CUC^{-1}=U^{-1}C^{-1}U^{-1}$ to the
same column with a plus in place of the minus.
Use first $a$ equal to the projection of $S_*D_3$
to the geometric vacuum block at two. At all
positions under consideration $Ca$ is proportional
to $Z$ by a common nonzero factor. Let $x_k^{\mathcal R}$
be the restriction of $x_k(a)$ to $\mathcal R$.
It has entries only on $t$ by
Lemma~\ref{lem:octmultiquarterpermutation}, and
$C^{-1}x_k^{\mathcal R}$ is supported on $\mathcal R$
by the proposition there. Indeed the entries at
$T,T^\#$ are opposite in the chosen orientation.
Pair \eqref{eq:quartertwotransport} with
$C^{-1}x_k^{\mathcal R}$. We get
\[
             \|x_k^{\mathcal R}\|^2\le
                   \|x_k^{\mathcal R}\|\|x_{k'}^{\mathcal R}\|.
\]
The reverse inequality on the norms follows by
interchanging the phases. Thus the magnitudes agree
and \eqref{eq:quartertwotransport} holds separately
on the restricted columns.

Put
\[
       a_j=(e_{T_j}+e_{T_j^\#})/\sqrt2,\qquad
       b_j=(e_{T_j}-e_{T_j^\#})/\sqrt2
\]
with the same definitions at the primed positions.
The restricted formula gives
\eqref{eq:quartertwotransport} on $b_1-b_2$,
and the original formula at $D_7$ gives it on
$b_1+b_2$. Thus $C^{-1}b_j=\zeta_{16}^{k+k'}b'_j$
individually. Equivalently
$UC^{-1}a_j=C^{-1}a'_j$, also in reverse.

As in Lemma~\ref{lem:octmultipairlines} the dyadic
diagonals of parameters $-1,9$ fix each of these
positions up to sign, by the ratio $Z/t$. Hence
$C_{Y,T_j}/c_{T_j}=A_j(Y)+\sqrt2\,G'_j(Y)$ with
integer columns and $C^{-1}a_j=\mathrm i A_j/16$,
$C^{-1}b_j=\mathrm i G'_j/(8\sqrt2)$.
Here $G'_j$ is supported on primitive twists.
Projection $P$ to dyadic twist one gives
\[
             X_j=P A_j=-8\mathrm i C^{-1}(a_j+a'_j).
\]
This gives the equality between the two phases,
orthogonality and norms. Summing gives the stated
formula since $CD_7=-\mathrm i\sqrt2\, t$. As
$2D_7,G_7$ are integral, $B$ is integral too.

The entries on induction of both columns are $W_7$
by the local ratios. The difference has binary type
three by the relative signs of $Z,t$ and the restricted
transport formula. The columns have odd twist one
since $C$ commutes with the odd twists. Finally
$CB$ has primitive support disjoint from $z$,
which gives $VB=-B$ and the two orthogonalities.
\end{proof}
\section{A congruence between the two difference columns}
\label{sec:octmultiquarterdifference}

Use the list and orientations of
Proposition~\ref{prop:octmultiquartertwo}.
Put $w_k=2|Z|$ at the two positions of $t$ at
phase $k=3,5$ and let $B_k$ be the corresponding
difference column $B$, taken to be zero if $w_k=0$.
Thus $w_k$ is even at two by
Lemma~\ref{lem:octmultiquartereighth} and at least
one of these two numbers is positive.

\begin{proposition}\label{prop:octmultiquarterdifference}
On the geometric vacuum block at two we have
\[
                    w_3 B_3-w_5 B_5\equiv0\pmod8 .
\]
When $w_k>0$, at every position $Y$ of dyadic twist
one in this block, with $n_Y=4v_2(128c_Y)$, we have
\[
             B_k(Y)\equiv {\bf1}_{n_Y=0}+2D_7(Y)
                                                \pmod2 .
\]
\end{proposition}
\begin{proof}
Take $K=C^{-1}\operatorname{diag}(p_T/c_T)C$,
integral at two as in
Section~\ref{sec:octmultipairbalanced}.
Set $q=\mathrm i/\sqrt{15}$ and $r=\mathrm i/\sqrt3$.
The multiplier on the support of $v$ is
$(1-2\kappa)/3$, with $\kappa=\sqrt2\cos(\pi k/4)$.
On the support of $t$ it is
\[
                 -q\sigma_k u_k\ \pm\ r w_k ,
\]
with plus at the first position. These formulas
hold on both members of each transported pair
for the respective column. Direct multiplication gives
\[
\begin{split}
 K G_2&=(G_2-2D_2)/3,\\
 K G_7&=-q\left(\frac{u_3+u_5}{2}D_7+
                \frac{u_3-u_5}{2}G_7\right)
                   +\frac r4(w_3B_3-w_5B_5).
\end{split}
\]
Indeed $CB_k$ is $\pm4CD_7$ at the two positions
on the corresponding phases when $w_k>0$, and zero
elsewhere. Now $G_2\equiv G_7$ modulo two and
$D_2+D_7$ is integral. Since $q\in\Z_2^\times$,
\eqref{eq:quarterouter} shows that the term in
parentheses multiplied by $-q$ is already congruent
to $K G_2$ modulo two. This proves the first assertion.

Divide each row of $C$ first by its entry in
the vacuum column of $S$. By Lemma~\ref{lem:localentry}
the resulting rows have the same residue vector,
nonzero at the vacuum. Thus the rows of $C$ divided
by their own vacuum entries are congruent as well. Hence
$X_j(Y)$ has the residue of $c_Y/c_0$, which is
nonzero exactly at $n_Y=0$. As $X_j(Y)$ is an integer
this specifies its parity. Use
$X_1=2D_7+2\sigma_kG_7+B_k$ to conclude.
\end{proof}
\section{Pairing the first and third columns}
\label{sec:octmultiquarterfirst}

\begin{proposition}\label{prop:octmultiquarterfirst}
On the $1940$ lifts allowing quarter pairs $13,24$,
the columns $v,z$ have the same support and equal
absolute entries there. The only other possible
pair is $y,t$, and at any phase its squared mass
is zero or $1/2$ in each of its two columns.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{sec:octmultiquarterlarge}
with $m=1$ and write $a=1/\sqrt5$, $b=1/\sqrt3$,
$c=1/\sqrt{15}$. By \eqref{eq:qframe} we have
$2\Delta<.078$.

By Proposition~\ref{prop:octmultiquarterwalls}
no fourfold positions occur. A half pair $v,t$
is impossible, since at a high phase it would force
$|s|>.422$ and $|H|\ge3|s|$ as in
Section~\ref{sec:octmultifourmesh}. Use balance at
the other phases. Nor can the half pair $y,z$ occur.
In fact $L_4^2$ is minus one only there on the
primitive positions. Since $D_2+D_3$ is integral by
Sections~\ref{sec:octmultiquarterfour}
and~\ref{sec:octmultiquarterglobal}, we have
\[
       \big((I-L_4^2)(D_2+D_3)\big)_0
           =\tfrac12\sum_{k=1,3,5,7}\sum_{yz\ne0}z^2
                                  \in\Z_2
\]
as in Section~\ref{sec:octmultiquarterouter}.
Such pairs would occupy exactly two phases by
balance and the need for a quarter pair, giving $1/2$.

If $z$ is pure on some phase then $Z=\sigma z$ there.
Indeed with no extra global column this follows from
$b/6>.078$ by the signed odd reciprocal rule.
An extra $Y$ or $H$ forces absolute entry at least
$|Z|$ on the two positions, impossible by the pure
column bound of Section~\ref{sec:octmultiquarterframe}.
With extra $s$, we have $|Z|\le2|s|$ since the
larger ratio three has nonintegral valuation of
$s+Z/\sqrt3$. Hence with $u=|Z|\le1/2$ the
weighted loss is at least
\[
                3u^2/8+b(1/2-u)>.078 ,
\]
using the squared error for $s$. Thus purity would
give the exact target also on the phase shifted by
four, by Lemma~\ref{lem:octmultiquarterframe}.
Transport would give $\ell_{24}=1/2$, impossible by
\eqref{eq:octmultifourmesh}.

\subsection{Separating pairs from singletons}

Take either $v,z$ or $y,t$, with binary indices
$l,l'$ respectively. If the paired squared mass
is $1/4$ at any phase, it is so on all phases by
Lemma~\ref{lem:octmultiquarterframe}. We exclude
this case. Each column then has one remaining
singleton, necessarily with no extra global column
by multiplicity. Let $j_i$ be the signed odd reciprocal
there, relative to the signed column of
Section~\ref{sec:octmultiquarterlarge}. Use $x_i$
for the mean of the corresponding ratios on the pairs
weighted by local squares. As before,
\[
  4d_i=2r-x_i-j_i,\qquad x_i^2+j_i^2\le2,
\]
where $r=1$ except $r=1/3$ in the first column at
low phases.

We claim the two contributions $x_i,j_i$ are
preserved under their transports. In fact put
$A=D_l+D_{l'}$, integral as above. Let $M$ select
all pairs in the $C$ basis. On the negative space
of $V$ in the block, $L_1^2=I-2M$, so
$X=2MA=(I-L_1^2)A$ is integral. Here rationality
and integrality away from two follow as in
Lemma~\ref{lem:octmultiphaseprojection}.
Now $\|X\|^2=32$, $\langle A,X\rangle=16$ and
$\|(I-P)X\|^2\le16$, where $P$ projects to
$T_2=1$. As in Lemma~\ref{lem:octmultiquarterexchange}
take $Z'=(I-Q)X$, then $Z'=(I-P)X$ if $QX=X$,
where $Q$ projects to $T_2^8=1$. Then $VZ'=-Z'$ and
\[
        \langle e_0,L_1^2 Z'\rangle
          =\langle A-X,Z'\rangle/16=-\|Z'\|^2/16.
\]
Indeed the other two columns have different odd
diagonal types preserved by the projectors.
By integrality at two either $PX=X$ or equality
holds in the projection bound and $PX=A$.
Thus the contributions in both columns are preserved
or exchanged, respectively, by the transport argument
of Lemma~\ref{lem:octmultiquarterexchange}.

Under exchange both ratios on either transported
pair are signed odd reciprocals. In each column
other than the first, some loss is positive by
\eqref{eq:octmultifourmesh}, hence at least $1/6$.
This costs at least $b/6$ for the first choice or
$(a+c)/6$ for the second, impossible.

\subsection{The singleton congruences}

We have $PX=X$, so $MD_l,MD_{l'}$ lie in the
image of $P$ by their types. As in the proof of
Proposition~\ref{prop:octmultiquarterwalls},
\[
       P L_1 G_l=(I-M)G_l,\qquad
       P L_1 G_{l'}=-(I-M)G_{l'}.
\]
Indeed on the pair the multiplier sends the two
local columns to one another up to sign. The phase
factor in each $G$ changes sign on the transported
pairs of the other column, so the paired parts
vanish after projection. Taking inner products with
$S_*e_0$ now gives, in each column,
\[
                 j_i+j'_i\equiv0\pmod8
\]
for the values on the two transported pairs.
In fact the inner product is the sum divided by
eight times a dyadic unit, by the local singleton
mass $1/4$ as in Section~\ref{sec:octmultiquarterouter}.

For $i>1$ put
\[
       B(j)=(2-j-\sqrt{2-j^2})/4 .
\]
Then $d_i\ge B(j_i)$. If both singleton ratios
differ from one their two losses sum to at least
$2B(1/3)>.146$. If just one differs, it is $1/n$
with $n\equiv7\bmod8$, so the sum is at least
$B(1/7)>.1125$. This excludes $y,t$ since
$.1125(a+c)>.078$.

For $v,z$, the high singleton of $v$ attains its
target since a change costs at least $1/12$ by
the squared bound. The low one is $1/n$ with
$n\equiv7\bmod8$, excluding $-1$ again by that bound.
By \eqref{eq:quarterlargedisk} its loss satisfies
\[
 d_{1,L}\ge (1-1/n-\sqrt{8/9-(1/n+1/3)^2})/4>.01085 ,
\]
using $1/n\le1/7$. Thus on $z$ only one of the
two singleton ratios can change. It must change to
$1/7$ since $.01085+bB(1/15)>.078$.

\subsection{The high phase at this change}

Take the high phase with $j_3=1/7$. We have
$d_{1,H}<.078-.01085-bB(1/7)<.0022$, so $x_1>.991$.
Also $x_3>2-1/7-4(.078-.01085)/b>1.391$.

If an extra global column occurs on a pair, the
four paired positions are all translates up to
relative signs. The estimate of
Section~\ref{sec:octmultiquarterthird} excluding
extra columns applies. Explicitly, with
$u'_3=4|Z|$, $u'_5=4|Y|$, $u'_{15}=4|H|$, we have
\[
   b(u'_3-1)^2+a(u'_5)^2+c(u'_{15})^2
       \le 8\big(.078-.01085-b(6/7)^2/8-d_{1,H}\big)
       < 8\big(.017-(1-x_1)/4\big).
\]
We removed the squared error on the changed singleton.
Since $4|s|=x_1>.932$ and $x_1\le1$, these are
precisely the sufficient bounds of that section
with $D=3$, a contradiction.

Thus only $s,Z$ occur on these positions. Each ratio
to the signed target occurs at least twice, so its
distance from the mean is at most the standard deviation.
The first ratios are therefore at most
$x_1+\sqrt{1-x_1^2}<1.13$ and positive. The third
are at least $x_3-\sqrt{2-1/49-x_3^2}>1.17$.
Hence $|Z|\ge5|s|/3$ throughout by the unit ratios
of Section~\ref{sec:octmultiquarterloss} and the
nonintegral valuation. This forces $x_3\ge5x_1/3$,
contrary to $x_3\le\sqrt2$. This finishes the proof.
\end{proof}
\section{Eight positions in each first pair}
\label{sec:octmultiquarterorbit}

Continue on the $1940$ lifts of
Proposition~\ref{prop:octmultiquarterfirst}. We use
$b=1/\sqrt3$, the losses of
Section~\ref{sec:octmultiquarterframe} and
\(2\Delta<.078\).

\begin{proposition}\label{prop:octmultiquarterorbit}
On every primitive phase there are eight positions
of $v,z$, all with absolute entries $1/4$.
At some such position at least one of $Y,H$ is nonzero.
In particular there is an orbit of four relative signs
on the support of $v,z$ at some phase.
\end{proposition}

\begin{proof}
Call a phase simple here if neither $Y$ nor $H$ occurs
on the support of $v,z$. We first give bounds on these
phases. Let $x,r$ be the ratios of $s,Z$ respectively
to $v,\sigma_k z$ on a high phase, to $-v,\sigma_k z$
on a low phase. Give each position weight $v^2$ and
write $\sum'$ for weighted sums. Thus
\[
 \sum' 1=1/2,\quad \sum' r^2\le1/2,\quad
 d_{3,k}=1/2-\sum' r,
 \qquad d_{1,k}=u-\sum' x
\]
with $u=1/2,1/6$ respectively. Each pair of positions
related by the odd sign at three has the same ratios
and weight at least $1/8$ in total.

By nonintegral valuation both $x,r$ are nonzero.
The absolute ratio $|r/x|$ is one, three, or between
$5/3$ and $9/5$ inclusive. This follows from
Section~\ref{sec:octmultiquarterloss}, omitting also
$2$ since it gives integral valuation. Indeed the
successive absolute rational parts of the units there
are $2,7,26,97,\ldots$.
At ratio one or three we have $|x|=1/n$ for an odd
positive integer $n$. Indeed the nonconstant factor in
$p_T/x$ is $1\pm1/\sqrt3$ or $1\pm\sqrt3$ respectively,
up to a signed power of $\sqrt2$. The inverse of each
has no rational odd prime divisor. In the latter case
$|r|=3/n\le1$, since $|r|\le2$ rules out $n=1$.

\subsection{Simple phases}

On a high simple phase let $h$ be the mass where
$|r/x|\ne1$ and $j$ that where $|r/x|=1$ but $x\ne1$.
On the remaining mass $x=r=1$, since a change of
sign of $r$ would cost at least $b/4$.
The norm in the third column gives
\[
 d_{1,H}\ge h+2j/3-(3/5)\sqrt{h(h+j)}
           \ge 2h/5+11j/30 .
\]
Thus $j=0$ if $h>0$. If $h=0$ use the first bound
to obtain $j=0$ as well. Hence either both columns
attain their targets or $h=1/8$ and $d_{1,H}\ge1/20$.

On a low simple phase with $d_{1,H}\ge1/20$ the
remaining budget is less than $.028$. There can be
no $x<0$. In fact writing $w=|x|$, the cost of its
pair would be at least
\[
 \tfrac18\left(\tfrac34(w+1/3)^2+
               \tfrac b2\max(0,1-3w)^2\right)>.032
\]
by the squared bounds. Write $h$ for the mass where
$|r/x|\ne3$. We have
\[
 \tfrac16\ge\sum' x\ge
        \tfrac59\sum' r-\tfrac29(1/2-h).
\]
Indeed on the complementary mass use $r\le1$.
Thus $d_{3,k}\ge2h/5$, so $h=0$ since $b/20>.028$.
Now $r=1$ everywhere, as otherwise $r\le3/5$ on
some pair, again costing at least $b/20$.

If all phases were simple, an inexact high phase
would be required by \eqref{eq:octmultifourmesh}
and transport in the third column. But the resulting
bound at the low phases forces equality on both, also
impossible by transport. This proves the assertion
about additional columns.

\subsection{Transporting divisibility}

Use binary indices, $C=S_2$, and the notation
$x_k(D_i)$ of Section~\ref{sec:octmultiquartertwo}.
For $i=2,3$ put $k_i=-k,4-k$ respectively modulo eight,
using representatives between one and seven. Then
\[
        C^{-1}x_k(D_i)=\zeta_{16}^{k+k_i} x_{k_i}(D_i)
\]
by the same transport formula, using the corresponding
sign in Lemma~\ref{lem:octmultipairtransport}.
The local multiplier $M$ of the induction label $A_1$
equals $\mathrm i z/v$ on these pairs. Thus
$M x_k(D_2)=-x_k(D_3)$ since
$C D_2=\sqrt2 v$ and $C D_3=-\mathrm i\sqrt2 z$ there.
For $l=k+4\bmod8$ this gives
\[
          C M C^{-1} x_k(D_2)
                    =-\zeta_{16}^{k-l} x_l(D_3).
\]
The operator on the left is integral at two by local
character integrality. The scalar on the right is
$\pm\mathrm i$. Hence if all nonzero $v$ entries have
absolute value $1/2$ at $k$, the same is true of $z$
at $l$, by multiplying the identity by $\sqrt2$.

A half pair fills the phase by multiplicity, so the
phase is simple and there is a single pair of ratios.
At a high phase they give the exact target by the
bounds above. At a low phase $x>0$ by the same
squared bound with mass $1/2$ in place of $1/8$.
Thus $x\le1/3$ forces $|r/x|=3$ since otherwise
$r\le3/5$, costing at least $b/5$. Similarly $r=1$.
Consequently phases $k,l$ with halves would give equality
in the third column on representatives of both transported
pairs for that column. This contradicts
\eqref{eq:octmultifourmesh} and proves the proposition.
\end{proof}
\section{Odd contacts of the second rotations}
\label{sec:octmultiquartertouch}

\begin{lemma}\label{lem:octmultiquartertouch}
On either list of Lemma~\ref{lem:octmultiquarterouter}
each of the supports of $G_2,G_3$ meets induction
at three. The support of $G_6$ meets induction at five.
\end{lemma}

\begin{proof}
Use binary indices on the vectors. Contact means
membership in a geometric block containing some
induction label, as in Section~\ref{sec:octmultifivecontact}.
Write $S_*$ for the odd Weyl product. Recall
\[
        \|D_i\|^2=\|G_i\|^2=8,\qquad
        2\langle W_i,BG_i\rangle=\langle D_i,BG_i\rangle
\]
for $B$ commuting with $V$, since $VG_i=-G_i$.
The absolute values of $\langle W_i,S_* G_i\rangle/8$
are $\ell_d/\sqrt F$ at $d=8F$ as in
Section~\ref{sec:octmultiquarterouter}.

For $i=3,6$ take $F=3,5$ respectively.
At odd twist one and on this diagonal type,
use the compressions $M$ of $\sqrt F S_F$
and $N$ of the remaining odd product.
The first is a contraction. The second has spectrum
in $[-r,1]$, with $r=1/5,1/3$ respectively,
as in \eqref{eq:mfendcontact}. Without the stated
contact we have $\langle D_i,MG_i\rangle=0$
by block preservation and commutation with $V$.
Subtract $(1-r)/2$ from $N$ to obtain
\[
           2\ell_{8F}
                =|\langle D_i,MN G_i\rangle|/8\le(1+r)/2,
\]
contrary to $2\ell_{8F}>1-.078\sqrt F$.

At $i=2$ use the orthogonal vectors $D_2-G_2,D_2+G_2$
of squared norm sixteen. On them the expectations of
$S_*$ are respectively
\[
            1-2d_{1,H},\qquad -1/3+2d_{1,L}.
\]
Indeed their $C$-images select the high and low phases
of $C D_2$ respectively. Apply the transport equalities
of Section~\ref{sec:octmultiquarterframe}.
If there is no contact at three their expectations
of $S_3$ are the same, say $j$, as
$\langle D_2,S_3G_2\rangle=0$ by the same argument.
Using \eqref{eq:mbrays}, the joint eigenvalues
$J\in[-1/3,1]$ at three and $K\in[-1/5,1]$ on the
remaining factors satisfy
\[
             -.3+.1J\le JK\le .3+.7J .
\]
Apply the upper bound on the high vector and the
lower on the low vector to get
$d_{1,L}\ge1/15-d_{1,H}/7$.
Consequently at either high phase
\[
              \sum_i\gamma_i d_{i,k}
                    <\tfrac76(.078-1/15)<.014 .
\]
This is impossible on the list of
Proposition~\ref{prop:octmultiquarterpure}, where
$d_{1,L}=d_{1,H}=0$. On the list of
Proposition~\ref{prop:octmultiquarterfirst}, use the
high phase estimate of
Section~\ref{sec:octmultiquarterthird} with
the bound $.017$. It gives $s=v$ and $Z=\sigma_k z$
on their common support at both high phases,
since that argument used just the loss bound on
the individual phase and the local tuples.
This would give $\ell_{24}=1/2$, again impossible.
\end{proof}
\section{Separating the outer second rotations from the short columns}
\label{sec:octmultiquarterapart}

Use the $2324$ lifts with pairs $14,23$. On these lifts
the denominator is eight by
Proposition~\ref{prop:octmultiquarterdouble}. As before
let $\mathcal U$ be the union of the supports of the four
columns $t_i$ off induction, in binary notation.

\begin{proposition}\label{prop:octmultiquarterapart}
Both $G_2$ and $G_7$ vanish on $\mathcal U$.
Also $G_2$ cannot be supported on one regular group.
\end{proposition}
\begin{proof}
Use the groups of Section~\ref{sec:octmultitwins}, taking
the image of the actual stabilizer in the binary group.
Thus several groups can correspond to one actual orbit.
Every nonzero coordinate of type $j$ requires the sign
$\chi_j$ on this stabilizer.
A group on $\mathcal U$ cannot have size one, and on
a group of size two only one type among $2,3,6,7$ can
occur. Indeed the annihilator of the difference of any
two such types contains the binary element $2$, excluded
from the stabilizer by
Proposition~\ref{prop:octmultiquarterpropagate}.

Suppose one of the two columns $G_i$, $i=2,7$,
meets $\mathcal U$. An even nonzero entry would be
of absolute value two on a group of size two, exhausting
the norm. The only possible short column there would be
$t_i$, contrary to $\langle G_i,t_i\rangle=0$.
Thus both $G_2,G_7$ have odd entries there by
Lemma~\ref{lem:octmultiquarterouter}.

\subsection{The possible sizes}

A regular group with $G_2$ nonzero exhausts its norm
and must give contact at three by
Lemma~\ref{lem:octmultiquartertouch}. This is impossible
even off $\mathcal U$. Indeed
\[
       \sum_Y G_2(Y)p_Y=0
\]
since $VG_2=-G_2$ and $V S e_0=S e_0$.
On one regular group the sum is, up to a nonzero
factor, the $\sqrt2$ component of $\alpha_Y=128p_Y$
at a representative. Contact forces this component
to be nonzero by the leading coefficient test of
Section~\ref{sec:octmultisevenlead}.

There remains a group of size four. The nonidentity
stabilizer element lies in $\ker\chi_5$ by the two
types $2,7$. Its sign must also be $\chi_4$ by
Proposition~\ref{prop:octmultiquarterlink}, applying
the translate to $c_Y$. Thus the element is $7$
and the mask is $150$, allowing just $1,2,4,7$.
If $t_i$ is nonzero there for $i=2$ or $7$, it has
absolute entry one. Indeed an entry of absolute value
two contributes eight in absolute value to
$\langle G_i,t_i\rangle$, whereas the remaining
squared norms would be four and eight.
By Proposition~\ref{prop:octmultiquarterglobal} both
short entries are therefore odd. Orthogonality requires
another group meeting both supports. By the same
argument it too has size four and mask $150$.
Together they exhaust $G_2$.

\subsection{The valuation on these groups}

Take a nonzero $w_k$ in
Proposition~\ref{prop:octmultiquarterdifference}.
The type three of $B_k$ is absent on both groups.
As $2D_7=-t_7$ off induction, the parity formula there
gives $n_Y=0$ throughout both groups.

Use \rankfile{checks/octmultiquarterapart.cc}{\nolinkurl{checks/octmultiquarterapart.cc}}.
Form the six lattices $E'$ at denominator eight on
this list as in Section~\ref{sec:octmultiquarterouter}.
For each one enumerate the projective representatives
of $\alpha_Y$ modulo sixteen at $n_Y=0$ in the trace-zero
section for mask $150$, as in
Section~\ref{sec:octmultitwins}. Only one lattice
has any representatives, giving $32$. None has the
leading coefficient at three, whereas all induction
choices do. This contradicts the required contact.
\end{proof}

\rankchapter{octmultiquarternear}{Signatures and rotations at valuation seven}{%
We exclude the four quarter masses by determining the
signature of the unique group of eight and matching the
remaining supports against the vacuum equations. A congruence
for squares and a joint angular estimate then exclude the two
pairs of half masses. This finishes valuation seven.}
\section{A bound on the rows at conductor twelve}
\label{sec:octmultiquarternear}

Use either list of Lemma~\ref{lem:octmultiquarterouter}
at $m=1$. We use binary subscripts on $P_i=\widehat p_i$,
$Q_i=\widehat y_i$ and $W_i$, and conductor subscripts
on $X_d,Y_d$. Put
\[
    U_1=CT_2^4 C^{-1}W_1,\qquad F_i=S W_i .
\]
An orientation of a row changes all its coordinates by
the same sign.

\begin{proposition}\label{prop:octmultiquarternear}
The squared mass of $U_1$ on rows where
$|F_1|\le|F_5|$ is less than $3.44$.
These include the rows with signature $\pm\chi_5$.
If $|X_{12}+Y_{12}|\ge1/2$, the support of $U_1$
meets an induction block at three.
\end{proposition}

\begin{proof}
Use the endpoints of Section~\ref{sec:octmultianglesgram}.
The profiles in Section~\ref{sec:octmultifourmesh}
after Sections~\ref{sec:octmultiquarterloss}
and~\ref{sec:octmultiquarterthird} have
$b_{12}=1/2$, $b_{60}=0$, and $32(r,v_{\rm prof})$
equal to $(-14,32),(-10,32)$ or $(-10,28)$.
Write $d_i$ for the conductors. Define
\[
   \mu_1=\mu_2=1/2,\qquad \mu_5=1,\qquad
             \mu_3=\mu_6=\mu_7=3/4,
   \qquad \delta_i=P_i+\mu_i/\sqrt{d_i}\quad(i\ne0,4).
\]
Each $\delta_i$ is nonnegative. For $i=2$ use $X_8=0$
and the range $[-1/3,1]$ of the odd product.
We claim
\begin{equation}\label{eq:quarternear}
                  \sum_{i\ne0,4}\delta_i<.0107 .
\end{equation}

Indeed $\sum_{i\ne0} P_i$ and $\sum_{i\ne0}Q_i$
each differ from $-1$ by less than $10^{-9}$
by inversion. For $32r=-10$ use
\[
 \begin{gathered}
   P_4+Q_4\ge -(1-r)/\sqrt5,\qquad
   Q_1\ge-1/\sqrt{12},\qquad Q_5=0,\\
   Q_2\ge-1/(3\sqrt8),\qquad
   Q_j\ge-1/(2\sqrt{d_j})\quad(j=3,6,7).
 \end{gathered}
\]
For the first bound, the pairs $(1,1)$, $(-1/2,1)$,
$(0,-1)$ at two give respective minima $0,-3/2,-1$
before division by $\sqrt5$. Adding the bounds gives
\eqref{eq:quarternear}.

For $32r=-14$, use $P_4>-.219$ to obtain the same
conclusion. The latter estimate is verified in
\rankfile{checks/octmultiquarternear.py}{\nolinkurl{checks/octmultiquarternear.py}}.
Use $z_0>.1305598$ as in Section~\ref{sec:octmultifourmesh}.
In the notation of the calculation there, use the
eleven entries of the \rankfile{checks/octmultiquarternear.py}{verifier} on scale $10^6$,
with the fourth entry giving a positive $v'$. Bound
\[
         8(E_*+xp_0+yy_0+t z_0)+v'P_4
\]
below using the seven tangencies on the same lists.
This amounts to adding $v'$ to the first multiplier
on mode four. Compare at both endpoints of
$[.1305598,1/7]$ as before.

\subsection{The two estimates}

Let $P$ project to full twist one. For $i=1,5$ put
$B_1=(W_1+U_1)/2$, $B_5=W_5$. Thus $B_i$ is the
part of $W_i$ on the first dyadic level.
The endpoint formula for $P'$ gives
\[
           \|P F_i+B_i/\sqrt{d_i}\|^2
                     \le 16\delta_i/\sqrt{d_i}
\]
by $(1+x)^2\le 2(1+x)$ on $[-1,1]$. Here $U_1$ has
full twist one and vanishes on induction since the
two masses at twelve agree. Thus at any of its positions
where $|F_1|\le|F_5|$ the contribution to
$\delta_1+\delta_5$ from these two bounds is at least
\[
          \frac{|U_1|^2}{48(16/\sqrt{12}+16/\sqrt{60})}.
\]
This gives the claimed mass. Indeed
$3.44/[48(16/\sqrt{12}+16/\sqrt{60})]>.0107$.
For signature $\pm\chi_5$ the absolute values of
the conjugates of $p_Y$ sum to $|F_5(Y)|$ by the
induction formula, so the row satisfies the comparison.

Finally $\sqrt{12}P_1<-.462$ by
\eqref{eq:quarternear}, and $Q_1<-.208$ by the other
second moment bounds above and $Q_4\ge-1/\sqrt5$.
On the two levels at twelve put $h=1,-1$ respectively.
With the local coordinates of
Section~\ref{sec:octmultianglesgram} we have
\[
     1+\mathbb E_1[(x-y')j'aw]
          =1+\sqrt{12}(P_1+Q_1/2)<.18.
\]
Here $x-y'=\pm1$ and $aw\in[-1/5,1]$.
Consequently
\[
  |\mathbb E_1[h j']+X_{12}+Y_{12}|
    \le \mathbb E_1|j'+x-y'|
    \le \tfrac52\big(1+\mathbb E_1[(x-y')j'aw]\big)<.45 .
\]
The first expectation $\mathbb E_1[h j']$ is the
pairing of $U_1$ with the normalized local Weyl
image of $W_1$ at three divided by eight. Without the
stated contact this pairing vanishes, proving the result.
\end{proof}
\section{A common parity from the fourth rotation}
\label{sec:octmultiquartercommon}

The $4264$ lifts with $m=1$ in
Proposition~\ref{prop:octmultiquarterthird} have denominator
eight by Proposition~\ref{prop:octmultiquarterdouble}.
Keep $I,\mathcal U$, binary indices $i=2,6,3,7$,
$V=C T_2^8 C^{-1}$, $C=S_2$ and $c_Y=C_{Y,0}$.
Write $e_g$ for the induction basis vector at $A_g$,
and $r_g$ for the restriction of $8Ve_g$ to $\mathcal U$.
Thus $2VW_i=W_i+t_i$ and
\[
        r_g=\tfrac12\sum_i\chi_i(g)t_i,\qquad
        \|t_i\|^2=24.
\]
Put $Q=C T_2^4 C^{-1}$ and $U_1=QW_1$.

\begin{proposition}\label{prop:octmultiquartercommon}
The columns $t_i$ are all congruent modulo two.
They have $o\le3$ groups of eight with all four
entries of absolute value one. All other groups in
$\mathcal U$ have size two or four, with every
nonzero entry of absolute value two. Each such
group of size two uses just one active type and
each group of size four at most two.
All four columns $G_i$ vanish on $\mathcal U$.
\end{proposition}

\begin{proof}
Here $b_{12}=1/2$, $b_{60}=L_5=0$.
On the dyadic twist-one rows of the block,
$2U_1$ is integral. Indeed the induction entries
are zero and on the other rows the entry of $U_1$
is $u_{12}/64$ in the notation of
Section~\ref{sec:octmultitwins}.
Use \rankfile{checks/octmultiquartercommon.cc}{\nolinkurl{checks/octmultiquartercommon.cc}}
on the row systems of Section~\ref{sec:octmultiquarterlink}.
Adjoining $256u_{12}=0$ modulo $8192$ adds no
condition. On $3928$ lifts the same holds with
$128$ in place of $256$, and on the remaining
$336$ we have $X_{12}=0$.

\subsection{Testing one primitive character}

By Proposition~\ref{prop:octmultiquarterframe} some
primitive position $T$ has two quarter entries.
Here $c_T$ is an odd power of $\zeta_8$ divided by $32$,
by Section~\ref{sec:octmultifourmesh}. Take the local
character function
\[
           f(Y)=C_{Y,T}/c_Y,\qquad f_g=f(A_g).
\]
The ratios $C_{T,A_g}/c_T$ are fourth roots of unity
and are negated on replacing $g$ by $g+2$.
By Propositions~\ref{prop:octmultiquarterpropagate}
and~\ref{prop:octmultiquarterlink} we have
$v_2(c_{A_g})=-7$ and $v_2(c_{A_{g+2}}/c_{A_g}-1)\ge3/2$.
Thus
\[
             v_2(f_g)=2,\qquad
             v_2(\delta_g)=3,\qquad
             \delta_g=f_g-f_{g+2}.
\]

For $g=1,4,5$ put
\[
           w_g=e_g+e_{g+2}-\chi_1(g)(e_0+e_2).
\]
These columns lie in the span of $W_0,W_4,W_5$,
so both $Q$ and $V$ fix them by the vanishing
masses at five and sixty. At $Y\in\mathcal U$,
\[
      Q_{Y,A_h}=\chi_1(h)U_1(Y)/8 .
\]
In fact the three fixed types give zero there,
and the four active types have $Q$-images supported
on dyadic twist $-1$. For the latter assertion use
$T_2 Q= Q D_2(13)T_2^5$ as in
Lemma~\ref{lem:octmultiquartervalue}, with $D_2(13)$
acting by $-1$.

Use Lemma~\ref{lem:localadjacent} at four, taking
the diagonal so that after conjugating by $C^2$
its entries are $f$. This just permutes the local
character used. Take the product with $w_g$ on
the right and evaluate at $Y$. We take twist
roots one at twist one. Since entrywise squaring
commutes with the product by an integer column
modulo two, the result is
\[
  \left(\frac{r_g(Y)\delta_g-\chi_1(g)r_0(Y)\delta_0}{8}\right)^2
  \equiv
   \frac{\chi_1(g)U_1(Y)}8
           (f_g^2+f_{g+2}^2-f_0^2-f_2^2)\pmod2 .
\]
Each pair sum of squares has valuation at least five,
so the right side vanishes. Since $\delta_g/8$ and
$\delta_0/8$ are units, $r_g(Y)$ and $r_0(Y)$
have the same parity. Taking $g=1,4$ gives respectively
$t_3+t_7$ and $t_6+t_7$ even. The integrality of
$r_0$ gives the common parity.

\subsection{The groups and the second rotation}

Use signed groups as in Section~\ref{sec:octmultiquarterlink}.
The stabilizer sign must agree with $\chi_4$
by that section's congruence on $\lambda_h$,
since $1$ and $-1$ differ by less than the required
valuation. Thus the allowed types form a coset
containing $4$, and the active types in it number
at most half the group size. Indeed they all have
second bit one, unlike $4$. In particular an odd
entry forces a group of eight. The squared norms
then give absolute value one, and on the other
groups every nonzero entry must have absolute value two.

The $G_i$ are integral of squared norm eight and
$\langle G_i,t_i\rangle=0$, by
Section~\ref{sec:octmultiquarterframe} and the balance
of the primitive phases. They are paired modulo two
by Lemma~\ref{lem:octmultiquarterouter}.
If $G_i$ occurs on one of the groups of eight just
found, this group exhausts its norm and the inner
product cannot vanish. On a group of two only one
active type is allowed, so any nonzero $G_i$ there
must be even, again exhausting its norm and
contradicting orthogonality.
On a group of four any nonzero entry is odd.
Its partner also occurs, so the two types exhaust
the active types allowed there. For at least one
of them, say $j$, the entry of $t_j$ has absolute
value two. This group contributes $\pm8$ to
$\langle G_j,t_j\rangle$ while the remaining
contribution has absolute value at most $\sqrt{4\cdot8}$.
This completes the proof.
\end{proof}
\section{A signature excluded on eight positions}
\label{sec:octmultiquarterfifth}

Use the notation of Section~\ref{sec:octmultiquarternear}
and continue at $m=1$.

\begin{lemma}\label{lem:octmultiquarterfifth}
A group $A$ of eight positions off induction with
$|t_3|=|t_6|=1$ cannot have signature $\pm\chi_5$.
\end{lemma}

\begin{proof}
The same bounds as for \eqref{eq:quarternear} give
$\sum\delta_i<.010615$. Indeed for $32r=-14$ the
first moments alone, with $P_4>-.219$, give
\[
 \sum_{i\ne0,4}\delta_i
   <-1+10^{-9}+.219+\sum_{i\ne0,4}\mu_i/\sqrt{d_i}
   <.00936 .
\]
For $32r=-10$ the sum is at most
\[
 -2+2\cdot10^{-9}+\frac{21}{16\sqrt5}
 +\frac{3}{2\sqrt{12}}+\frac{5}{6\sqrt8}
 +\frac1{\sqrt{60}}+\frac54
 \left(\frac1{\sqrt{24}}+\frac1{\sqrt{40}}+
                              \frac1{\sqrt{120}}\right).
\]
Fix $Y\in A$. A signature $\pm\chi_5$ would imply
\[
          |F_3(Y)|+|F_6(Y)|\le |F_5(Y)|.
\]
In fact, with weights $|g(p_Y)|$, the two classes
$\chi_5(g)=\pm1$ have the same total since $F_0(Y)=0$.
The two signed sums on the left are, up to signs,
the sum and difference of the $\chi_3$ sums on these
classes, since $3\oplus6=5$.

Write $P$ for full twist one. For $i=3,6$ the
first-level projection of $W_i$ is $(3W_i+t_i)/4$.
Using $(1+x)^2\le2(1+x)$ as before gives
\[
      R_i=P F_i+\frac{3W_i+t_i}{4\sqrt{d_i}},
      \qquad \|R_i\|^2\le16\delta_i/\sqrt{d_i}.
\]
Both $\langle W_i,R_i\rangle$ and $\langle t_i,R_i\rangle$
are $8\delta_i$. For the latter use
$SVW_i=T_2^8SW_i$ at the vacuum and symmetry.
On $A$, $t_i R_i$ is constant by translation,
equal to $e_i=1/(4\sqrt{d_i})+t_i(Y)F_i(Y)$.
The rest of $t_i$ has squared norm sixteen. Applying
Cauchy--Schwarz on the three disjoint parts gives
\[
    \delta_i^2+e_i^2+\tfrac12(\delta_i-e_i)^2
                 \le 2\delta_i/\sqrt{d_i}.
\]
Similarly on induction and $A$ at five in binary notation,
$|F_5(Y)|^2+\delta_5^2\le2\delta_5/\sqrt{60}$.

Put $(a_i,b_i,c_i)=(4/(3\sqrt{d_i}),8/9,1/3)$ for
$i=3,6$, and $(a_5,b_5,c_5)=(2/\sqrt{60},1,0)$.
Completing squares and taking $s=43/10$ gives
\[
\begin{split}
 \frac1{4\sqrt{24}}+\frac1{4\sqrt{40}}
  &\le e_3+e_6+|F_5(Y)|\\
  &\le \sum_{i=3,6,5}
       \big(c_i\delta_i+\sqrt{a_i\delta_i-b_i\delta_i^2}\big)\\
  &\le .010615s+
       \sum_{i=3,6,5}\frac{a_i}{2b_i}
        \left(\sqrt{(s-c_i)^2+b_i}-(s-c_i)\right)
     <.09049 .
\end{split}
\]
The last bound maximizes each summand after subtracting
$s\delta_i$. The left side exceeds $.09055$.
\end{proof}
\section{A coordinate on every active group}
\label{sec:octmultiquarterlocal}

Use Proposition~\ref{prop:octmultiquartercommon}. Let
$T$ be any primitive position with a pair of quarter entries.
Write $P_8$ for the projection keeping even powers in the
power basis of $\zeta_{16}$, and put $\zeta=\zeta_8$.

\begin{lemma}\label{lem:octmultiquarterlocal}
On $\mathcal U$ write
\[
  P_8\big(C_{Y,T}/(2c_Y)\big)
                =a_Y+b_Y\zeta+c'_Y\zeta^2+d_Y\zeta^3 .
\]
All four coefficients belong to $\Z_2$, and $b_Y+d_Y$ is even.
\end{lemma}
\begin{proof}
Use $f(Y)=C_{Y,T}/c_Y$ as in
Section~\ref{sec:octmultiquartercommon}. This has valuation
two on induction. It is even throughout the components
of $V$ meeting induction by Lemma~\ref{lem:octmulticoordinate}.
The entries lie in $\Q(\zeta_{16})$ by
Lemma~\ref{lem:localcolumns}. Write $u$ for the sum of
coefficients at powers two and six of $\zeta_{16}$ in $f/2$.
Thus $u=b_Y+d_Y$ on the displayed rows. This coordinate
is detected modulo two by the coefficient at power four
of the square. By the argument of
Lemma~\ref{lem:octmultiquarterpropagate},
$V\operatorname{diag}(2u^2)V$ is integral at two on the
stated components. Moreover $u^2$ is constant under
dyadic translations. Indeed each of $\sigma_{-1},\sigma_5$
negates this sum of coefficients.

Take $g=0,4$ and any active $i$. Pair the conjugate
above between $e_g$ and $(W_0+W_i)/2$, using
\[
    8Ve_g=6e_g+2e_{g+2}+r_g,
    \qquad 4V(W_0+W_i)/2=2W_0+W_i+t_i .
\]
The induction contribution to the corresponding sum
with weights $u^2$ is $(16+4\chi_i(g))u(A_g)^2$, zero
modulo sixteen. Thus
\[
            \sum_{\mathcal U} r_g t_i u^2\equiv0\pmod{16}.
\]
Translation by the dyadic parameter $-1$ cancels the
terms involving the two active types differing in
the first bit from $i$. Multiplying by $2\chi_i(g)$,
we obtain for both signs
\[
   \sum_{\mathcal U} t_i(t_i\pm t_{i\oplus4})u^2
                                  \equiv0\pmod{32}.
\]
The weights $t_i(t_i\pm t_{i\oplus4})$ are nonnegative,
constant on dyadic orbits and of total mass $24$.
Each orbit has mass divisible by eight. For even
entries the weights are multiples of four and each orbit
has even size. For odd entries the weights are zero
or two and the sizes are multiples of four, since all
four types occur and the dyadic parameters map onto
the binary subgroup generated by $1,2$ with trivial
stabilizer there. As $u^2$ is zero or one modulo four,
the mass where $u$ is odd must be zero. This proves
the lemma.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterlocal}
If $o=3$, at least one of the three groups has $n_Y=0$.
\end{corollary}
\begin{proof}
Suppose instead that all $n_Y\ge4$.
Put $B(Y)=32P_8 C_{Y,T}$. It is the product of
$64c_Y$ with the expression in the lemma.
Here $64c_Y\in\Z_2[\zeta]$ is zero or one modulo
$\pi^2$. Indeed, by
Proposition~\ref{prop:octmultiquarterpropagate}
its odd part has strictly larger valuation than the
even part and the two parts have half-integral valuations.
Thus the sum of the two odd coefficients of $B(Y)$
is even as well, by reduction modulo
$(\zeta-1)^2$.

Orient so that $t_2=1$ at the representatives.
On the translates by the dyadic parameters
$1,-1,5,-5$, take the translated orientations.
They give the four conjugates of $B$ with the signs
of $t_2$ equal to $+,+,-,-$, respectively. If a dyadic
orbit has a kernel above the binary action, take these
four translates at each member of the kernel orbit.
The sum with these signs is $2\sqrt2$ times the
difference of the odd coefficients, in $4\sqrt2\,\Z_2$.
Since $t_6/t_2=\pm1$ is constant on these translates,
\[
      \sum_{\mathcal U}\frac{t_2+t_6}{2} B
                                 \in 4\sqrt2\,\Z_2.
\]
On the other hand $CV=T_2^8 C$ gives
$(C t_i)_T=-3(C W_i)_T$. The pair at $T$ contains
exactly one of $v,y$, of absolute value $1/4$.
The sum is therefore $\pm6\sqrt2$, a contradiction.
\end{proof}
\section{Two valuations forced by a primitive pair}
\label{sec:octmultiquartereven}

Use Proposition~\ref{prop:octmultiquartercommon} and
Lemma~\ref{lem:octmultiquarterlocal}. Fix either of
the pairs of binary indices $(i,j)=(2,6),(3,7)$,
and let $T$ be a primitive position with two quarter
entries. Exactly one of these two indices occurs at $T$.
Write $D=D_2(5)$, $J=D_2(-1)$, acting over $2,1$
respectively in the binary group. In counting pairs of
positions, partition each cycle of $D$ on $\mathcal U$
into consecutive pairs. These cycles are even by
Proposition~\ref{prop:octmultiquarterpropagate}.
Signs of individual positions do not affect the counts.

\begin{lemma}\label{lem:octmultiquartereven}
Suppose every group meeting $t_i$ or $t_j$ has $n_Y>0$.
Among positions where exactly one of $t_i,t_j$ is
nonzero, there is a pair with $n_Y=4$ and a pair
with $n_Y\ge8$. In both cases we can take a group
of size two, or a group of size four where $J$
does not exchange the two pairs.
In particular, if $o=2$, the two remaining groups
on $t_i,t_j$ have size two, one of each valuation
range.
\end{lemma}

\begin{proof}
Write $a,b,c',d$ for the coefficients of
$P_8(C_{Y,T}/(2c_Y))$ as in
Lemma~\ref{lem:octmultiquarterlocal}. Thus $b+d$
is even. Put $E=b\bmod2$. The function $b^2$
is invariant under $D$, and $J$ changes it to
$d^2\equiv b^2\bmod4$ by conjugation. In particular
$E$ is invariant under both permutations.

By Lemma~\ref{lem:octmulticoordinate} the conjugate
by $V$ of the diagonal of $2b$ is integral at two,
since $2b$ is a power-basis coordinate of a local
character. Square the conjugate and pair it between
$e_0$ and $(W_i-W_j)/2$. The images of these two
vectors under $V$ on induction have disjoint support.
Off induction they are $r_0/8$ and
$(t_i-t_j)/4$ respectively. Hence
\[
        \sum_{\mathcal U} r_0(t_i-t_j)b^2
                                           \equiv0\pmod8.
\]
In the expansion of $r_0$ the other two types $t_k,t_l$ contribute
zero to this congruence. Indeed
$(t_k+t_l)(t_i-t_j)/2$ is even by the common parity
and changes sign under $J$, an involution.
Its terms cancel modulo eight since $b^2$ is unchanged
modulo four. The remaining weight
$(t_i^2-t_j^2)/2$ is $\pm2$ exactly where one of
$t_i,t_j$ is nonzero and the other vanishes. It is
zero elsewhere. Consequently the sum of $E$ over
the indicated pairs of positions is even.

Now put
\[
 B(Y)=32P_8 C_{Y,T}
     =64c_Y(a+b\zeta+c'\zeta^2+d\zeta^3),
                 \qquad \zeta=\zeta_8.
\]
Only positions meeting $t_i$ or $t_j$ are used
from now on. By Lemma~\ref{lem:octmultiquarterfour}
we have $4\mid n_Y$, hence $n_Y\ge4$.
The entries $B$ are integral at two, and their two
odd coefficients have equal parity.
Indeed $b+d$ is even and $64c_Y$ is zero or one modulo $\pi^2$,
where $\pi=1-\zeta$, by the comparison of odd and
even parts in Lemma~\ref{lem:octmultiquarterpropagate}.
Write $E'$ for the parity of the coefficient at
$\zeta$ in $B$. This too is invariant under $D,J$.

By $CV=T_2^8 C$ we have $(Ct_h)_T=-3(CW_h)_T$.
Thus, with $q=(t_i+t_j)/2$, the quarter entries give
\[
           \sum_{\mathcal U} qB
          \ \in\ \{6\sqrt2,-6\sqrt2,6\mathrm i\sqrt2,
                                      -6\mathrm i\sqrt2\}.
\]
In a consecutive pair $Y,DY$ the contribution is
$q(Y)(B(Y)-\sigma_5 B(Y))$, since the orientation
signs cancel. Its coefficient at $\zeta$ is twice
$q(Y)$ times the coefficient in $B(Y)$.
As $\sqrt2=\zeta-\zeta^3$, the sum of $qE'$
over the pairs is odd.

Groups of eight contribute zero to this last parity.
There $J$ preserves $q$ up to sign and cannot act
as the identity or as $D$ on a position. Indeed
$t_3/t_2$ is negated by $J$ and preserved by $D$.
More explicitly,
$D^2$ fixes the eight translates when the orbit
has size eight. When there are repeated copies,
a cycle longer than two contains an even number
of pairs with the same $qE'$ modulo two, and $J$
exchanges distinct two-cycles. On the smaller groups,
$q$ is odd precisely on the positions counted in
the first congruence. Any group of four on which
$J$ exchanges the pairs contributes zero to both
parities. This applies in particular to the masks
$60,90,150,240$ in the convention with bit $h$ for
$\chi_h$, since their allowed types contain $4$ and
either $1$ or $5$, whose signs relative to $4$
distinguish $J$ from both the identity and $D$.

It remains to compare the two parities on the
positions counted. Cycles longer than two again
contribute zero. If $n_Y\ge8$, then $B$ is even.
If $n_Y=4$ and $D^2$ fixes the position, it fixes
it with positive sign since some $t_h(Y)\ne0$.
Thus $C_{Y,T}\in\Q(\zeta)$ by the local Galois
formula. The local character $C_{T,Y}/c_T$ has
positive valuation, by geometric congruence with
$c_Y/c_0$ as in Lemma~\ref{lem:localadjoint}.
Since $v_2(c_T)=-5$, it follows that $B=32 C_{Y,T}$
has positive valuation. The second factor in the
display for $B$ therefore has positive valuation.
Together with $b+d$ even this gives $a+c'$ even.
Thus this factor is zero modulo $\pi^2$, and
$64c_Y\equiv1\bmod\pi^2$ shows that $E'=E$.

The parity for $E'$ now forces an odd sum of $E$
at $n_Y=4$, and the parity for $E$ forces an odd
sum at $n_Y\ge8$. This gives the two pairs claimed.
For $o=2$ each of $t_i,t_j$ has squared norm eight
left on the smaller groups, which gives the last
assertion.
\end{proof}
\section{The valuation on a regular group}
\label{sec:octmultiquartereight}

\begin{lemma}\label{lem:octmultiquartereight}
At $m=1$ in Proposition~\ref{prop:octmultiquartercommon},
every group of eight in $\mathcal U$ has $n_Y>0$.
Consequently $o\le2$.
\end{lemma}

\begin{proof}
Use \rankfile{checks/octmultiquartereight.cc}{\nolinkurl{checks/octmultiquartereight.cc}} on the
$4264$ lifts. Suppose a group of eight has $n_Y=0$.
Take the projective classes of $\alpha_Y=128p_Y$ at
sixteen as in Section~\ref{sec:octmultitwins} with $w=3$,
in the trace-zero section with all seven nontrivial
types allowed. By Proposition~\ref{prop:octmultiquarterglobal}
keep only classes for which $\sqrt5\,\alpha_Y$ is fixed
modulo $\pi^6$ by the three generators, testing
the differences times $\rho^2$ modulo four.
Over the eleven lattices $E'$ this leaves $512$ classes
of signature $\pm\chi_1$ and $1536$ of signature
$\pm\chi_5$. The latter are impossible by
Lemma~\ref{lem:octmultiquarterfifth}.

For the $280$ lifts on lattices allowing the former,
use the regular rows of Section~\ref{sec:octmultiquarterlink}
at $w=3$, imposing its conclusion on all translates.
Take $t_2=t_6=t_3=1$, $t_7=\pm1$.
These representatives suffice by translation and
a common change of sign. Impose the vanishing of the
four second rotation entries by
Proposition~\ref{prop:octmultiquartercommon}, $n_Y=0$
and the ratios of Proposition~\ref{prop:octmultiquarterlink}.
On all $391040$ rows we get
\[
                   |X_{12}|=1/2,\qquad |x_1(Y)|=16
\]
with the row entry on scale $32$.

The first normalized Weyl compression at twelve
has squared norm $1/2$ on $W_1/\sqrt8$ and is
supported on the first level of mass $1/2$, as in
Section~\ref{sec:octmultianglesgram}. Its mean
$X_{12}$ therefore forces its image on $W_1$
to equal $\pm(W_1+U_1)/2$.
Hence $|U_1(Y)|=1$. This exhausts the squared norm
eight on these translates. The support is thus one
orbit with singleton fibers, since the four nonzero
$t_i$ already require eight translates. In particular
duality fixes its positions. On this orbit $U_1$
is constant in the positive basis by the signature
$\pm\chi_1$. The indicators agree by
Corollary~\ref{cor:rotationparity}, contradicting
$\langle U_1,\boldsymbol\nu\rangle=0$ as in
Section~\ref{sec:octmultifiveangular}.

This proves the first assertion, and the second follows
by Corollary~\ref{cor:octmultiquarterlocal}.
\end{proof}
\section{A norm obstruction from sixty-four primitive positions}
\label{sec:octmultiquarterbudget}

We continue with the four quarter masses and the notation of
Proposition~\ref{prop:octmultiquartercommon}. We will use the
same position $Y$ against all the primitive positions with
two quarter entries. First we determine a sign and then the
parity of one coefficient at $Y$.

\begin{lemma}\label{lem:octmultiquartercharacters}
For $Y\in\mathcal U$ the signature of $\alpha_Y=128p_Y$
is a character up to sign. A group of size two in
$\mathcal U$ has $n_Y>0$. If a column $t_i$ meets
just one group of size two, the signature there is
$\pm\chi_4$.
\end{lemma}

\begin{proof}
Put $z=\alpha_Y/2^{n_Y/4}$, a unit at two by
Lemma~\ref{lem:octmultiquarterfour} and the comparison of
$p_Y,c_Y$ in Section~\ref{sec:octmultiquarterglobal}.
In the norm calculation of that section, the two
total exponents $i,j$ are even. By the table, this
forces the exponents of
$A=1+(1-\phi)x'$, $B=-1+\phi x$ to have the same parity
and the exponent of $-1-\sqrt2+\phi$ to be even.
All remaining generators have character signatures up
to sign, as does $AB=(\sqrt{10}+\sqrt6)/2$ since
$\sqrt{10}>\sqrt6$.
This proves the first assertion.

For a group of size two carrying $t_i$ the allowed types
are exactly $4,i$ by the stabilizer argument in
Proposition~\ref{prop:octmultiquartercommon}. Its signature
is therefore $\pm\chi_4$ or $\pm\chi_i$.
At $n_Y=0$ the projective calculation in the proof of
Lemma~\ref{lem:octmultiquartereight} permits only
$\pm\chi_1,\pm\chi_5$. It applies here since the trace-zero
section with all seven types allowed contains every smaller
section. Thus $n_Y>0$.

Finally $\langle t_i,\boldsymbol\nu\rangle=0$, since $V$
fixes the second-indicator vector and $2VW_i=W_i+t_i$.
By the character assertion and the signed indicator calculation
of Section~\ref{sec:octmultifourparity}, we can compute the sum by assigning
cancelling signs to the paired copies of a non-self-dual orbit.
Each group then contributes zero unless the signature is $\pm\chi_i$, in which case
it contributes $\pm s|t_i(Y)|$. For size four or eight this is divisible by
eight. A single group of size two with that signature would
contribute $\pm4$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:octmultiquarterbinary}
On a group of size two of signature $\pm\chi_4$
carrying $t_i$ for $i=2$ or $6$, we have
\[
                    128c_Y/2^{n_Y/4}\equiv1\pmod2 .
\]
\end{lemma}
\begin{proof}
Write $z$ as in the preceding proof. Its two possible
types give
\[
          z=\sqrt5\,(a+b\sqrt m),\qquad a,b\in\Q,\qquad
          m=10\ (i=2),\quad m=2\ (i=6).
\]
Thus $v_2(a)=0$, $v_2(b)\ge0$, since the two summands have
different valuations when nonzero. The signature assumption
gives $a^2-mb^2>0$. The ideal of $a+b\sqrt m$ in
$\Q(\sqrt m)$ is invariant under conjugation, by extension
to $K$ and contraction. Its norm has even valuation at every
unramified prime, since the split prime factors occur with
equal exponents and inert prime ideals have norm a square.
As the norm is odd at two, $a^2-mb^2$ is a rational square
or five times one. If $b$ were odd at two this norm would
be $7$ modulo eight, impossible. Consequently
$z\equiv1\bmod2$. The assertion follows from
$p_Y/c_Y\equiv1\bmod2$ on $\mathcal U$ as in
Section~\ref{sec:octmultiquarterglobal}.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterbudget}
There is at most one group of eight in $\mathcal U$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:octmultiquartereight} we need only exclude
$o=2$. Each of the two groups of eight uses eight units
of the squared norm $24$ of each $t_i$. The remaining
eight require a single group of size two for each $i$.
In particular all groups have positive valuation.

Apply Lemma~\ref{lem:octmultiquartereven} to $2,6$.
Of the two small groups on these columns just one has
$n_Y\ge8$. Fix a position $Y$ there and denote its
active index by $i$. Let $D=D_2(5)$ and $J=D_2(-1)$.
The two positions are exchanged by $D$ and $D^2$ fixes
$Y$ with positive sign. Also $J$ fixes it with positive
sign, since both types $4,i$ are trivial on the element
$1$ of the binary group. Indeed the two positions are distinguished from all
others by $|t_i|=2$ and so are preserved as a set by
every signed translation. The sign of a translation fixing
a position must agree with $\chi_4$ and $\chi_i$.

Take any primitive position $T$ with two quarter entries.
There are at least $64$ such positions, eight on each
of the eight primitive phases, by
Propositions~\ref{prop:octmultiquartereighth}
and~\ref{prop:octmultiquarterorbit} on the respective lists.
The local Galois formula now gives
$C_{Y,T},c_Y\in\Q(\sqrt2)$, the fixed field of the parameters
$9,-1$ in $\Q(\zeta_{16})$. Hence we may write
\[
           C_{Y,T}/(2c_Y)=a_T+b_T\sqrt2,\qquad
                                   a_T,b_T\in\Z_2 .
\]
In fact $b_T$ is odd. It is the coefficient at $\zeta_8$
in Lemma~\ref{lem:octmultiquarterlocal}, since
$\sqrt2=\zeta_8-\zeta_8^3$. The proof of
Lemma~\ref{lem:octmultiquartereven} gives odd sum of
these coefficients modulo two over the pairs with
$n_Y\ge8$ meeting just one of $t_2,t_6$. There is
only the pair just fixed. In particular the conclusion
holds at this same $Y$ for every such $T$.

Write $32C_{Y,T}=A_T+B_T\sqrt2$. By the two preceding
lemmas,
\[
   A_T+B_T\sqrt2
       =2^{n_Y/4-1}\frac{128c_Y}{2^{n_Y/4}}
                                (a_T+b_T\sqrt2),\qquad
   v_2(B_T)=n_Y/4-1\ge1 .
\]
Both $A_T,B_T$ are rational integers. Indeed they are
integral at two by the formula, and $C$ is integral
away from two by Theorem~\ref{thm:localintegral}.
Use $\mathcal O_{\Q(\sqrt2)}=\Z[\sqrt2]$.
Thus $|B_T|\ge2$.

Finally set $h=(e_Y-De_Y)/2$, of squared norm $1/2$.
By symmetry of $C$ and the local Galois formula, applying
$C$ to this difference keeps precisely the $\sqrt2$ part
on the indicated positions. Therefore
\[
  \frac12=\|Ch\|^2
       \ \ge\ \sum_{T\ \mathrm{as\ above}}
                    \frac{2B_T^2}{32^2}
       \ \ge\ 64\frac8{32^2}=\frac12 .
\]
Equality forces $Ch$ to be supported on primitive phases,
so $Vh=-h$. But $h$ is orthogonal to $W_i$ whereas
\[
        \langle h,VW_i\rangle
            =\tfrac12\langle h,t_i\rangle
            =\tfrac12 t_i(Y)=\pm1,
\]
since $Dt_i=-t_i$. This is a contradiction.
\end{proof}
\section{A simultaneous cost outside induction}
\label{sec:octmultiquarterangle}

Use Proposition~\ref{prop:octmultiquartercommon} and
the notation of Section~\ref{sec:octmultiquarternear}.
Write $F_i^\circ$ for $F_i$ restricted to full twist
one outside induction.

\begin{lemma}\label{lem:octmultiquarterangle}
We have
\[
 \|F_4^\circ\|^2+\|F_5^\circ\|^2
  +\|F_1^\circ-P_1 U_1\|^2+
   \sum_{i=3,6,7}\|F_i^\circ-P_i t_i/3\|^2<B ,
\]
where $B=.056,.106,.072$ respectively for
$32(r,v_{\rm prof})=(-14,32),(-10,32),(-10,28)$.
\end{lemma}
\begin{proof}
Write $H_i$ for the second moment of $P'/\sqrt{d_i}$
on the endpoint lists of Section~\ref{sec:octmultianglesgram}.
Set $J=(1,5,6,3,7,4)$ and in this order put
\[
 \begin{split}
     \sigma&=(2,1,4/3,4/3,4/3,1),\\
     \theta&=(.144,.129,.119,.153,.068,.210).
 \end{split}
\]
The left side is at most
\[
  8\sum_{i\in J}(H_i-\sigma_i P_i^2)
   \ \le\ 8\sum_{i\in J}
             \big(H_i+2\sigma_i\theta_iP_i+
                                      \sigma_i\theta_i^2\big).
\]
Indeed besides the induction images we have removed
the projections on $U_1$ and on the $t_i$ by
$S U_1=T_2^4 S W_1$ and $S V W_i=T_2^8 S W_i$ at
the vacuum, as in Section~\ref{sec:octmultiquarterfifth}.

The rational comparison in \rankfile{checks/octmultiquarterangle.py}{\nolinkurl{checks/octmultiquarterangle.py}}
uses the lower bound function of
Section~\ref{sec:octmultifivepair}. Use the same
seven tangencies as in Section~\ref{sec:octmultiquarternear},
now with the coefficients of each row of the \rankfile{checks/octmultiquarterangle.py}{verifier}.
Subtract $\lambda$ times the last sum without the factor
eight and add $\lambda B/8$. Equivalently the weight for
each $i\in J$ has multiplier $\lambda$ and center
$-\sigma_i\theta_i$, with the constant correction
$\lambda\sum_i\sigma_i(\sigma_i-1)\theta_i^2$ before
division by eight. The result still exceeds the upper
energy comparison at both ends of each interval,
proving the claim. The interval runs from $.13$ to
$1/7$ for the first and third profiles. For the second
it runs from $.1259$ to $1/7$ with a break at $.1312$.
The initial lower bounds use $3p_0+z_0$.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterangle}
On the union of the supports of $t_2,t_6$ the following
possibilities, up to overall sign, cannot exhaust the signatures:
\[
              \chi_4,\quad \chi_5,\quad
                  \chi_1\ \text{where }U_1=0 .
\]
\end{corollary}
\begin{proof}
Set $R_1=F_1^\circ-P_1U_1$. At each of the stated
positions we have
\[
 |t_2 F_2|+|t_6 F_6|
  \le \sqrt{t_2^2+t_6^2}\,
              \sqrt{(F_4^\circ)^2+(F_5^\circ)^2+R_1^2}.
\]
For $\chi_4$ use $|F_2|+|F_6|\le |F_4|$ as in
Lemma~\ref{lem:octmultiquarterfifth}.
For $\chi_5$ the group has size at most four by that
lemma. It cannot support both types, since the four
indices $2,6,4,5$ have no common nonzero stabilizer
with equal signs. Thus the triangle inequality suffices.
For $\chi_1$ use $|F_i|\le|F_1|$ and
$|F_2|+|F_6|\le |F_1|+|F_5|$.
Indeed on the two classes of $\chi_4$ the signed sums
with coefficients $\chi_2\pm\chi_6$ are bounded by
twice the respective masses for weights $|g(p_Y)|$.
These two inequalities imply $F_2^2+F_6^2\le F_1^2+F_5^2$.

If the list were exhaustive, summing gives
\[
  |P_2|+|P_6|\le\sqrt{48B}/8<.283.
\]
But the estimate $\sum\delta_i<.010615$ of
Lemma~\ref{lem:octmultiquarterfifth} gives
$|P_2|+|P_6|\ge1/(2\sqrt8)+3/(4\sqrt{40})-.010615>.284$.
\end{proof}
\section{No configuration with all four columns even}
\label{sec:octmultiquarterzero}

\begin{proposition}\label{prop:octmultiquarterzero}
In Proposition~\ref{prop:octmultiquartercommon} we have
$o\ge1$.
\end{proposition}

\begin{proof}
Suppose $o=0$. Every group in $\mathcal U$ has size
two or four. On each active column $t_i$ the nonzero
entries therefore occupy three pairs of positions,
each entry having absolute value two.
Use the two lists of Lemma~\ref{lem:octmultiquarterouter}.
In the first list choose $T$ with quarter entries at
indices $2,3$, by Proposition~\ref{prop:octmultiquarterorbit}.
In the second choose $T$ with quarter entries at
indices $6,3$, by Proposition~\ref{prop:octmultiquarterouter}.

\subsection{The two indices at the chosen position}

For either index $i$ at $T$, repeat the proof of
Lemma~\ref{lem:octmultiquartereven} on just this one
column. Suppose it avoids $n_Y=0$. In the notation
of that proof, the sum of $E'$ on its three pairs
is odd since
\[
        \sum_{\mathcal U}(t_i/2) B
               \in\{\pm6\sqrt2,\pm6\mathrm i\sqrt2\}.
\]
Thus there must be a pair with $n_Y=4$, outside
the masks $60,90,150,240$. As there, these masks
give two pairs exchanged by $J$, which cancel.

There must also be a group on this column outside
the same four masks with $n_Y\ge8$ or with two
nonzero active entries. Indeed use the integral
conjugate of $4b^2$ from that proof between $e_0$
and $(W_0+W_i)/2$. On induction $b$ is even
and the weights are even since the first column
of $8V$ has entries $6,2$ there. Thus
\[
                \sum_{\mathcal U} r_0 t_i b^2
                                           \equiv0\pmod8.
\]
Dividing by four on the consecutive pairs, this
requires the sum of $E$ to be even on pairs where
$r_0$ is odd. Here $r_0$ is odd precisely where
there is just one active entry. The four masks
again cancel. This gives the second requirement by
comparison with the odd sum for $E'$.

\subsection{Checking the groups}

Use \rankfile{checks/octmultiquarterzero.cc}{\nolinkurl{checks/octmultiquarterzero.cc}} on the
$4264$ lifts. Determine the two lists by the parity
test on $t_2+t_3$ and $t_2+t_7$ from
Section~\ref{sec:octmultiquarterouter}. Exactly one
test succeeds on each system.
Use the local row enumeration of
Section~\ref{sec:octmultiquarterlink} with $w=3$,
imposing even $t_i$ and zero $G_i$. Keep masks
containing $4$, require $4\mid n_Y$ and impose
the conclusions on $\lambda_h$ of that section.

We need one test at three. Use
$\alpha=128p_Y$ on each group and $\beta=128p$.
As in Section~\ref{sec:octmultiquartermatch}, the
identity $\sum s t_2 J_2(\alpha)=8J_2(\beta)$
requires some group meeting $t_2$ with integral
valuation at three and nonzero $\sqrt2$ coefficient
of the projective cube modulo three. Indeed this
holds on induction, and reduction after dividing
by the power of three in $\beta$, then cubing,
gives the requirement. Check the same projective
lists at sixteen for the lattice and mask, using
the trace-zero condition off induction.
On the group used for this test put
\[
 q=\sqrt5\,\alpha/2^{n_Y/4},\qquad
              a=128c_Y/2^{n_Y/4}.
\]
Require $q\equiv\pm a\pmod{\pi^6}$.
In fact apply Lemma~\ref{lem:octmultiquarterregular}
to $p_Y/(\delta\sqrt5\,c_Y)-1$, using the induction
congruence of Section~\ref{sec:octmultiquarterglobal}.
There is no group of eight, and $5\equiv1\pmod{\pi^6}$.
Together with Proposition~\ref{prop:octmultiquarterglobal}
this gives $g(q)\equiv q\pmod{\pi^6}$, also imposed.
The two signs cover arbitrary odd scalar multiples.

For each type impose its mixed product
$\sum s t_i x_i=8X_i$ on the scale of
Section~\ref{sec:octmultiquartermatch}. On the
combined groups check the seven bounds on
$\sum s x_i^2$. As in Section~\ref{sec:octmultiquarterlink},
write $n_g=8Ve_g$, $L'_i=2W_0+W_i+t_i$ and
$f_h=\lambda_h-\chi_4(h)$. Use the weights
$n_g L'_i$ for $g=0,1,4,5$ and also the weights
$n_0^2$. Test zero weighted sums of
\[
        f_h,\qquad f_h^2/2,\qquad
                       L_0(f_h)^2/2,\qquad L_1(f_h)^2/2
\]
modulo $32$ for the first weights and $64$ for the
last weights. These follow from the same integral
conjugates as in that section. The \rankfile{checks/octmultiquarterzero.cc}{verifier} uses
eight fixed linear combinations per test family.

Finally partition the four indices into singletons
and pairs. A singleton uses three groups of two
or one each of sizes two and four. A pair uses
a shared group of four and one further group of two
per index. This exhausts the possibilities by the
norms. For each singleton or pair first collect
the choices satisfying the tests internal to it,
including the square bounds on this part alone.
Match them by the remaining test with weights
$n_0^2$ and check the combined square bounds.
Here are the counts. The choices column sums over
all singletons and pairs, before the final matching.
\[
\begin{array}{c|r|r|r}
\text{lifts}&\text{local rows}&\text{choices}&
                     \text{combined matches}\\\hline
1940&899772&88104&0\\
2324&1134348&69072&0
\end{array}
\]
\end{proof}
\section{The negative indicators at a quarter mass}
\label{sec:octmultiquarterminus}

Keep the notation of
Propositions~\ref{prop:octmultiquartercommon} and
\ref{prop:octmultiquarternear}, in particular
$U_1=CT_2^4C^{-1}W_1$.
The subscripts on $X_{12},Y_{12}$ are conductors.

\begin{lemma}\label{lem:octmultiquarterminus}
On a position with negative second indicator,
the four $t_i$ are even and $U_1$ is integral.
If $(X_{12},Y_{12})\ne(0,0)$, then $U_1$ is
integral everywhere, takes even values on negative
positions and vanishes on every group of $\mathcal U$ with
signature $\pm\chi_1$.
\end{lemma}

\begin{proof}
Use \rankfile{checks/octmultiquarterminus.cc}{\nolinkurl{checks/octmultiquarterminus.cc}}.
As in Section~\ref{sec:octmultifiveangular},
on a negative position we have \eqref{eq:80par}
through eight for half the row.
In the system of Section~\ref{sec:octmultitwins}
use just these congruences for the order basis and
its translates, and the Gram equalities there.
Thus in the equations modulo $8192$ the factor
$32/2^d$ becomes $16/2^d$ for $0\le d\le3$.
Test divisibility of $u_{12}=64U_1$ by triangular
reduction. For the active columns
$u_{d_i}=32t_i$ impose also the vanishing of the
four second rotation entries on $\mathcal U$
by Proposition~\ref{prop:octmultiquartercommon}.
One obtains $64\mid u_{d_i}$ throughout, and
\[
\begin{array}{c|r|r}
 (X_{12},Y_{12})&\text{lifts}&
     \text{divisor of }u_{12}\text{ on negative positions}\\ \hline
 (0,0)&336&64\\
 \ne(0,0)&3928&128
\end{array}
\]
On the second line the usual rows, without halving,
give $64\mid u_{12}$ everywhere as in
Section~\ref{sec:octmultiquartercommon}.
Here only positions off induction at full
twist one need be considered, since the columns
vanish elsewhere.

Suppose on this second line a group of signature
$\pm\chi_1$ meets $U_1$. It has size at least four
since its allowed types include $1,4$ and an active
type. Since $\|U_1\|^2=8$, its entries on this group
are of absolute value one and therefore have the
same sign in the positive basis by the signature
assumption. A group of size four in $\mathcal U$
has singleton fibers since a nonzero $t_i$ uses
sixteen of its squared norm there. A group of size
eight meeting $U_1$ likewise has singleton fibers.
In particular the positions are self-dual and their
indicators are positive.

Now $\langle U_1,\boldsymbol\nu\rangle=0$
as in Section~\ref{sec:octmultifiveangular}.
Since $|U_1|\le U_1^2$ entrywise, the group must
have size four, with exactly four further entries
of absolute value one. These too have positive
indicators, and are all opposite in sign to the first
four. Thus on the orbit of each of the eight positions
$U_1$ has constant sign in the positive basis.
Indeed the initial group is a whole orbit.
Consequently $g(p_Y)$ has sign $\chi_1(g)$ there
and $F_1(Y)>0$.
On the four positions with $U_1(Y)=1$ the estimate
in Section~\ref{sec:octmultiquarternear} now gives
\[
       \frac{16\delta_1}{\sqrt{12}}
             \ge 4\left(\frac1{2\sqrt{12}}\right)^2,
\]
contrary to $\delta_1<.0107$.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterminus}
Every group of $\mathcal U$ with $n_Y=0$ has size
four and signature $\pm\chi_5$.
\end{corollary}
\begin{proof}
By Lemmas~\ref{lem:octmultiquartereight} and
\ref{lem:octmultiquartercharacters} and the calculation
in the former, we need only exclude a group of size
four with signature $\pm\chi_1$ on the $280$ indicated
lifts. Its mask contains $1,4$ and an active type, so
is $90$ or $150$. The \rankfile{checks/octmultiquarterminus.cc}{verifier} takes both masks,
choosing the first nonzero $t_i$ in the order $2,6,3,7$,
and uses the rows of Lemma~\ref{lem:octmultiquartereight}
at size four, with these masks instead of the full mask.
On the $65520$ rows one has $|X_{12}|=1/2$ and
$|x_1(Y)|=16$ on scale $32$. This gives $|U_1(Y)|=1$
as in that lemma, contradicting
Lemma~\ref{lem:octmultiquarterminus}.
\end{proof}
\section{A weighted bound and the two columns at eight and twenty-four}
\label{sec:octmultiquartercost}

Use the notation of Section~\ref{sec:octmultiquarterangle}.
For full twist one outside induction write
\[
 R_1=F_1^\circ-P_1U_1,\quad R_4=F_4^\circ,\quad
 R_5=F_5^\circ,\quad R_i=F_i^\circ-P_i t_i/3\quad(i=3,6,7),
 \qquad B_i=\|R_i\|^2 .
\]
Put $B'=B_3+B_6+B_7$ and $\Delta=.010615$.
The estimate $\sum\delta_i<\Delta$ is from
Lemma~\ref{lem:octmultiquarterfifth}.

\begin{lemma}\label{lem:octmultiquartercost}
We have
\[
 \tfrac74 B_1+B_4+3B_5+2B'<.127,\qquad
 B_1+2B_5+B'<.05 .
\]
Moreover, in Corollary~\ref{cor:octmultiquarterangle}
one can include the signatures $\pm\chi_i$ for
$i=3,6,7$ wherever $t_i=0$.
\end{lemma}
\begin{proof}
For the first inequality use
\rankfile{checks/octmultiquartercost.py}{\nolinkurl{checks/octmultiquartercost.py}} as in
Lemma~\ref{lem:octmultiquarterangle}, with the same
intervals, $\theta$ and $\sigma$.
Multiply each summand, including its constant correction,
by the indicated weight. For the second inequality,
$B_i\le16\delta_i/\sqrt{d_i}$ for $i=1,5,3,6,7$
by the estimates of Sections~\ref{sec:octmultiquarternear}
and~\ref{sec:octmultiquarterfifth}, since we have used
the orthogonal projection coefficients.
Now $16\Delta/\sqrt{12}<.05$ and
$2/\sqrt{60}<1/\sqrt{12}$.

For the additional signatures, at most one of
$t_2,t_6$ is nonzero. Indeed a group of eight uses
all four types, and on a group of four using both
$2,6$ the only active types are these two.
Use $|F_j|\le |F_i|=|R_i|$ for the type $j$ present.
Thus the pointwise bound of that corollary remains
true with $\sum_{i=3,6,7}R_i^2$ added under the
second square root. Its summed bound is unchanged.
\end{proof}

\subsection{Signs on a single group}

Take the positive basis, so signature $\chi_i$ gives
$F_i(Y)>0$. We use $M_i=|P_i|$ in this section.

\begin{lemma}\label{lem:octmultiquarterorient}
For $i=3,6,7$, on a group of four or eight with
signature $\chi_i$ and $t_i\ne0$, we have $t_i<0$.
A group of four with $t_3\ne0$ cannot have signature
$\chi_5$.
\end{lemma}
\begin{proof}
On a group of four supporting $t_i$ put
$e_i=1/(2\sqrt{d_i})+\operatorname{sgn}(t_i(Y))F_i(Y)$.
This value is independent of the position $Y$ in the
group. As in Lemma~\ref{lem:octmultiquarterfifth},
the projections on induction, this group and the
remainder of $t_i$ give
\[
 \delta_i^2+\tfrac12e_i^2+(\delta_i-e_i)^2
      \le 2\delta_i/\sqrt{d_i}.
\]
In fact the group uses sixteen of the squared norm
of $t_i$, leaving eight. Hence
\[
 e_i\le\tfrac23\delta_i+
           \sqrt{4\delta_i/(3\sqrt{d_i})}
                  < 1/(2\sqrt{d_i})
\]
using $d_i\le120$. This proves the sign for four.
At $i=3$, signature $\chi_5$ would give
\[
 \frac1{2\sqrt{24}}\le e_3+|F_5(Y)|
 \le \tfrac23\Delta+
     \sqrt{\Delta\big(4/(3\sqrt{24})+4/\sqrt{60}\big)}
 <.099,
\]
using $4F_5(Y)^2\le B_5\le16\delta_5/\sqrt{60}$.

On a group of eight instead use
$e_i=1/(4\sqrt{d_i})+t_i(Y)F_i(Y)$.
Under signature $\chi_i$, if $t_i(Y)>0$ take $k=3$
for $i=6,7$ and $k=6$ for $i=3$.
We have $F_i(Y)\ge |F_k(Y)|$. Writing
$z=1/\sqrt{d_i}+1/\sqrt{d_k}>.295$,
Lemma~\ref{lem:octmultiquarterfifth} gives
\[
 z/4\le e_i+e_k
       \le\Delta/3+\sqrt{4\Delta z/3}<z/4 .
\]
\end{proof}

\subsection{One group of eight}

\begin{proposition}\label{prop:octmultiquartercost}
Suppose $o=1$ and denote the group of eight by $A$.
No group of four with $t_2\ne0$ or $t_3\ne0$ has
signature $\chi_5$. If $A$ has signature $\chi_1$,
no group of four of signature $\chi_4$ supports
both $t_2,t_3$.
\end{proposition}
\begin{proof}
For a group $H$ let $f_i(H)=|F_i(Y)|$ and
$r_i(H)=|R_i(Y)|$ at $Y\in H$, independent of the
position by translation. In particular
$|H|r_i(H)^2\le B_i$.
The squared norm eight of $U_1$ gives $|U_1|\le1$
on $A$. Under signature $\chi_1$ we have
$|U_1|\le1/2$ there, since equality at one would
exhaust the norm with a constant sign and contradict
indicator balance as in Lemma~\ref{lem:octmultiquartereight}.
Thus in this signature
$f_1(A)\le 1/(4\sqrt{12})+r_1(A)$.

Take a group $H$ of four with $t_2\ne0$. Since
$\langle t_2,F_2\rangle=8P_2$ and $A,H$ exhaust
$t_2$, we have
\[
            .166<M_2\le f_2(A)+f_2(H).
\]
Suppose $H$ has signature $\chi_5$. Thus
$f_2(H)\le r_5(H)$. By Lemma~\ref{lem:octmultiquarterfifth}
the signature on $A$ is not $\chi_5$. It is not $\chi_2$
either by indicator balance on $t_2$. Indeed $A$ has
singleton fibers and would contribute $\pm8$ while
$H$ contributes zero.

If $A$ has signature $\chi_4$ then
\[
  M_2\le r_4(A)+r_5(H)
     \le \sqrt{.127(1/8+1/12)}<.163.
\]
If it has signature $\chi_k$ for $k=3,6,7$ then
\[
 M_2\le M_k/3+r_k(A)+r_5(H)
       \le 1/(4\sqrt{24})+\sqrt{.05/4}<.163 .
\]
Here and below use Lemma~\ref{lem:octmultiquartercost}.
The remaining signature is $\chi_1$ since $F_0=0$.
It gives $f_2(A)+f_3(A)\le f_1(A)$ as in
Lemma~\ref{lem:octmultiquarterfifth}. Since
$M_3/3\le f_3(A)+r_3(A)$,
\[
  .217<M_2+M_3/3\le
  1/(4\sqrt{12})+r_1(A)+r_3(A)+r_5(H)
       \le1/(4\sqrt{12})+\sqrt{.05\cdot3/8}<.210.
\]
This proves the first assertion using also
Lemma~\ref{lem:octmultiquarterorient}.

Finally suppose $A$ has signature $\chi_1$ and $H$
has signature $\chi_4$ with both entries nonzero.
On $H$, $f_2+f_3\le f_4+f_5$ by splitting the absolute
values of the conjugates of $p_Y$ according to
$\chi_1=\chi_2\chi_3=\chi_4\chi_5$.
Now $A,H$ exhaust both columns, so
\[
\begin{split}
 .319<M_2+M_3
    &\le 1/(4\sqrt{12})+r_1(A)+r_4(H)+r_5(H)\\
    &\le 1/(4\sqrt{12})+
          \sqrt{.127(1/14+1/4+1/12)}<.299 .
\end{split}
\]
\end{proof}

We can also exclude a whole set of signatures at once.

\begin{corollary}\label{cor:octmultiquartercost}
Suppose $o=1$ and its group $A$ of eight has
signature $\chi_1$. Then on the union of the supports
of $t_2,t_3$ outside $A$ at least one of the following
occurs.
\begin{enumerate}
 \item A position of signature $\chi_1$ meets $U_1$.
 \item A position of signature $\chi_2$ occurs.
 \item A position of signature $\chi_3$ meets $t_3$.
\end{enumerate}
\end{corollary}
\begin{proof}
Put $a=19/10$, $b=29/25$. The second comparison in
\rankfile{checks/octmultiquartercost.py}{\nolinkurl{checks/octmultiquartercost.py}} gives
\[
 aB_1+b(B_4+B_5+B')+\frac1{32a}+\frac1{8b}
                  < M_2+M_3-M_1/2 .
\]
To verify it use the same intervals and tangencies as
in Lemma~\ref{lem:octmultiquartercost}. More precisely,
use those weights $a,b$ on the indicated summands
and add $P_2+P_3-P_1/2$ to the left.
For a coefficient $c$ on $P_i$ and weight $w>0$
this replaces the center of the lower bound by
$q=-\sigma_i\theta_i-c/(16w)$ and the constant
correction by $\lambda w(q^2-\sigma_i\theta_i^2)$
before division by eight. At $P_2$ use multiplier
$\lambda/8$ in the linear term.

If all three possibilities were absent, on the stated
positions we would have
\[
 |t_2F_2|+|t_3F_3|
       \le \sqrt{t_2^2+t_3^2}\,
                 \sqrt{R_1^2+R_4^2+R_5^2+\sum_{i=3,6,7}R_i^2}.
\]
For signature $\chi_4$ or $\chi_5$, use
$F_2^2+F_3^2\le F_4^2+F_5^2$ by the argument of
Corollary~\ref{cor:octmultiquarterangle},
now splitting by $\chi_1$. For $\chi_1$ we have
$|F_2|+|F_3|\le|F_1|=|R_1|$.
For signature $\chi_i$, $i=3,6,7$, the two
types $2,3$ do not occur together, since their
joint mask in size four is $60$ and we have
excluded $\chi_3$ meeting $t_3$.
In these cases $t_i=0$. Indeed for $i=6,7$
an occurrence of $t_i$ here would require
a group of size four meeting two types.
It would exhaust $t_i$ together with $A$,
contradicting indicator balance as the group of
four would contribute $\pm8$ and $A$ zero.
Thus use $|F_j|\le |R_i|$ for the type $j$ present.

Outside $A$ the total of $t_2^2+t_3^2$ is $32$.
On $A$ use $f_2(A)+f_3(A)\le M_1/2+r_1(A)$.
Writing $u=8r_1(A)^2$, $w=B_1-u+B_4+B_5+B'$,
we obtain
\[
 M_2+M_3-M_1/2
      \le\sqrt{u/8}+\sqrt{w/2}
      \le au+bw+\frac1{32a}+\frac1{8b}.
\]
This is impossible since $a>b$.
\end{proof}

\section{The partner of a negative sign}
\label{sec:octmultiquarterpartner}

Continue with the four quarter masses and use
Lemma~\ref{lem:octmultiquarterminus}.

\begin{lemma}\label{lem:octmultiquarterpartner}
A position of $\mathcal U$ with negative second indicator
belongs to a group of four using two active columns.
If its signature is $\chi_i$ for one of these active
types $i$, then $n_Y=8,12$ and its mask is $150$
or $240$. These masks carry respectively $2,7$ and
$6,7$.
\end{lemma}
\begin{proof}
Since the $t_i$ are even here, only groups of two
or four need be considered. Put $A_2$ for the
ordinary order and $W=\sum_g g(A_2)$ as in
Section~\ref{sec:octmultisix}. All ordinary signs
are positive by Proposition~\ref{prop:octmultipositive},
so the forgotten class of a negative position belongs
to $2A_2$ by restriction of its skew form.
In particular $n_Y\ge4$.
The same holds on its Galois translates by
Corollary~\ref{cor:rotationparity}. Thus the proof
in Section~\ref{sec:octmultisix} gives
\[
           T\big((\alpha_Y/2)W\big)\subset32\Z_2 .
\]
Also $T(\alpha_Y E')\subset32\Z_2$ for the lattice
of Section~\ref{sec:octmultitwins} with $w=3$.

Use \rankfile{checks/octmultiquarterpartner.cc}{\nolinkurl{checks/octmultiquarterpartner.cc}}.
For each of the $4264$ lifts impose the rows of
Section~\ref{sec:octmultiquarterlink}, the vanishing
of the four second rotation entries, and the half-row
congruences of Section~\ref{sec:octmultiquarterminus}.
Use every mask of size two or four containing type
four and an active type, and the first nonzero
$t_i$ in the order $2,6,3,7$. Keep $4\mid n_Y$,
$n_Y>0$ and require the ratios of
Proposition~\ref{prop:octmultiquarterlink}.
The \rankfile{checks/octmultiquarterpartner.cc}{verifier} finds just the four masks in the
table. All carry two active types and
$128c_Y/2^{n_Y/4}\equiv1\bmod2$.

\[
\begin{array}{c|rrr|r}
\text{mask}&n_Y=4&8&12&\text{active signature possible}\\ \hline
60&1800&3940&1040&0\\
90&0&3620&1232&0\\
150&0&3620&1232&4472\\
240&1800&3940&1040&4980
\end{array}
\]

For the last column take the projective classes of
$\alpha_Y/2$ at sixteen in the given mask, using
$W+2E'$ as the lattice paired at $32$, and
valuation $n_Y-4$. Require
$z=\alpha_Y/2^{n_Y/4}\equiv1\bmod2$, using
$p_Y/c_Y\equiv1\bmod2$.
As in Lemma~\ref{lem:octmultiquartereight} keep only
classes with $\sqrt5 z$ fixed modulo $\pi^6$.
Count a row once if a signature of a type present on
the active columns occurs among these classes.
All rows in this last test have $n_Y\ge8$.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterpartner}
Let $o=1$. If the signature on the group of eight
is $\chi_i$ with $i=3,6,7$, the remaining support
of $t_i$ is a group of four of negative indicators,
with signature $\chi_i$, valuation parameter $8$ or
$12$ and mask $150$ or $240$. In particular the
signature on the group of eight cannot be $\chi_3$.
\end{corollary}
\begin{proof}
Call the group of eight $A$ and use the positive
basis. The group has singleton fibers since it is
the only group using odd entries. It has positive
indicators by Lemma~\ref{lem:octmultiquarterminus}.
On $A$, $t_i=-1$ by Lemma~\ref{lem:octmultiquarterorient}.
It follows from $\langle\boldsymbol\nu,t_i\rangle=0$
that the remaining four positions, each with
$|t_i|=2$, all contribute $+2$.
Thus each remaining group has signature $\chi_i$.
If any indicator is negative, the result follows
from the lemma.

Otherwise $t_i=2$ on the four positions.
The argument of Lemma~\ref{lem:octmultiquarterorient}
for four positions still applies with $e_i$ taken
to be the average over these positions, by
Cauchy--Schwarz. This contradicts $F_i>0$.
\end{proof}

The same conclusion on the remaining support holds
for $i=2$ under the extra conditions that $t_2=-1$
and $x_2=0$ on $A$. Indeed the argument up to the
last paragraph is unchanged. Write $P$ for full twist
one, $L=(3W_2+t_2)/4$ and $X=\sqrt8 P C W_2$.
If $t_2=2$ on the remaining four positions, $X$
has sum zero there by $\langle X,t_2\rangle=0$,
using $X_8=0$.
But on the first level at eight the quantity
$P'+(2-x)/3$ lies in $[0,4/3]$, by
Section~\ref{sec:octmultianglesgram}.
Thus
\[
 \left\|P F_2+\frac{2L-X}{3\sqrt8}\right\|^2
          \le\frac43\sqrt8\,\delta_2<.041 .
\]
The mean on the four positions exceeds $1/(3\sqrt8)$,
giving a lower bound $1/18$ instead.

\section{The first level at eight and a joint bound at forty}
\label{sec:octmultiquarterrealcost}

Write $A$ for the unique group of eight in $\mathcal U$.
Use the positive basis and the notation of
Section~\ref{sec:octmultiquartercost}. Put $M_i=|P_i|$,
$L=(3W_2+t_2)/4$ and $X=\sqrt8 P C W_2$ for $P$ the
projection to full twist one. Thus vanishing of $X$ at a
row is vanishing of the coordinate at conductor eight
on the scale of Section~\ref{sec:octmultitwins}.

\begin{lemma}\label{lem:octmultiquarterrealcost}
Suppose $X$ vanishes on $A$.
If $A$ has signature $\chi_2$, then $t_2=-1$ there.
If $A$ has signature $\chi_4$, no group of four
carrying $t_6$ has signature $\chi_5$.
\end{lemma}

\begin{proof}
Use the first-level estimate just proved and write
\[
    H=P F_2+(2L-X)/(3\sqrt8),\qquad
       \|H\|^2\le \tfrac43\sqrt8\,\delta_2 .
\]
Indeed $X_8=0$ and the two first-level signs $x$ each
have mass $3/8$. The lower endpoints of $P'$ for
$x=1,-1$ are $-1/3,-1$, respectively. The square of
the distance above either endpoint is bounded by
$4/3$ times the distance.
At every position of $A$ the absolute value of $H$
is the same, since all its terms have type two.

First suppose $A$ has signature $\chi_2$ and $t_2=1$
there. Take $Y\in A$. Then $F_2(Y)\ge |F_3(Y)|$.
For $E_3=P F_3+(3W_3+t_3)/(4\sqrt{24})$ we have
$\|E_3\|^2\le16\delta_3/\sqrt{24}$ by the proof of
Lemma~\ref{lem:octmultiquarterfifth}. Consequently
\[
 \frac1{6\sqrt8}+\frac1{4\sqrt{24}}
 \le |H(Y)|+|E_3(Y)|
 \le\sqrt{\Delta\left(\frac{\sqrt8}6+\frac2{\sqrt{24}}\right)}
 <.097 ,
\]
whereas the left side exceeds $.109$.

Now suppose $A$ has signature $\chi_4$, and the remaining
support $B$ of $t_6$ is a group of four of signature
$\chi_5$. We use the errors $R_i$ and the squared norms
$B_i$ of Section~\ref{sec:octmultiquartercost}.
In addition put
\[
      R_2=H-\tfrac43\delta_2 L,\qquad B_2=\|R_2\|^2 .
\]
This removes the projection on $L$. In fact
$\langle W_2,H\rangle=\langle t_2,H\rangle=8\delta_2$
by the mixed products at the vacuum and
$\langle X,t_2\rangle=0$.
Thus $R_2$ vanishes on induction and is orthogonal
to $t_2$. On $A$ we have
$R_2=F_2-P_2t_2/3$.

For $i=2,6$ and $Y\in A$ we have
$12|R_i(Y)|^2\le B_i$. Indeed the contribution to
$\langle R_i,t_i\rangle$ on $A$ has absolute value
$8|R_i(Y)|$, and the remaining squared norm of $t_i$
is sixteen. For $i=6$ the same bound holds on $B$
since its four positions contribute eight times the
common absolute value there.
On $A$ use $|F_2|+|F_6|\le |F_4|$, and on $B$
use $|F_6|\le |F_5|$. Since
$\langle t_6,F_6\rangle=8P_6$, this gives
\[
 \begin{split}
 M_6+M_2/3&\le \sqrt{B_4/8}+\sqrt{B_5/4}+\sqrt{B_2/12},\\
 2M_6/3&\le \sqrt{B_5/4}+\sqrt{B_6/12}.
 \end{split}
\]

For completeness take
$(a,b,c,d,e)=(.74,4.72,3.95,1.90,1.40)$.
Add $e$ times the second inequality to the first,
and use $u\sqrt z\le wz+u^2/(4w)$ with
$w=a,b,c,d$ for $B_4,B_5,B_6,B_2$ respectively.
This would give
\[
  (1+2e/3)M_6+M_2/3\le aB_4+bB_5+cB_6+dB_2+
    \frac1{32a}+\frac{(1+e)^2}{16b}+
                  \frac{e^2}{48c}+\frac1{48d}.
\]
The strict reverse inequality follows by the weighted
comparison of Corollary~\ref{cor:octmultiquartercost},
verified in \rankfile{checks/octmultiquarterrealcost.py}{\nolinkurl{checks/octmultiquarterrealcost.py}}.
Use the three weights $a,b,c$ and the linear coefficient
$1+2e/3$ on $P_6$. At two use
$B_2\le(4\sqrt8/3)\delta_2\le 2/3+3.7712P_2$,
since $P_2<0$. Thus the coefficient on $P_2$ is
$1/3+3.7712d$ and the additional constant is $2d/3$.
The intervals and second-moment tangencies are the
same as before.
\end{proof}
\section{Separating the two residues on the small groups}
\label{sec:octmultiquarterreal}

The same position can be used against sixty-four primitive
positions once we separate two possible residues on the
shorter orbits. This will leave only one signature on
the group of eight.

Use $A$ as in Section~\ref{sec:octmultiquarterrealcost}.
Take either pair $(i,j)=(2,6),(3,7)$. We count consecutive
pairs under $D=D_2(5)$ as in
Lemma~\ref{lem:octmultiquartereven}, and put $J=D_2(-1)$.
Call a position single for $(i,j)$ if exactly one of
$t_i,t_j$ is nonzero there. Write
\[
           y_Y=128c_Y/2^{n_Y/4}.
\]
For the pair $(2,6)$ put $\xi=\sqrt2$, and for $(3,7)$
put $\xi=\mathrm i\sqrt2$.

\begin{lemma}\label{lem:octmultiquarterresidue}
If every group on $t_i,t_j$ has $n_Y>0$, there are
at least three consecutive pairs at single positions
outside the masks $60,90,150,240$ with
$y_Y\equiv1\bmod2$. At least one has $n_Y=4$ and
at least two have $n_Y\ge8$.
In particular none of the four listed masks can
occur on these two columns.
\end{lemma}
\begin{proof}
Fix any primitive $T$ with two quarter entries and use
$b=b_Y$, $d=d_Y$ and $E=b\bmod2$ as in
Lemma~\ref{lem:octmultiquartereven}.
Write $h=h_Y$ for the coefficient of $\zeta=\zeta_8$ in
\[
        (\lambda_2(Y)-1)/2
             =\big(\sigma_5(c_Y)/c_Y-1\big)/2 .
\]
Its two odd coefficients have the same parity by
Proposition~\ref{prop:octmultiquarterlink}, since the
valuation of this quotient is at least $1/2$.

\subsection{A mixed product}

The diagonal of $4bh$ is integral at two after
conjugation by $V$. Indeed $2b,2h$ are integral
coordinates of character functions as in
Lemma~\ref{lem:octmulticoordinate}. The same two
vectors $e_0,(W_i-W_j)/2$ as before therefore give
\[
      \sum_{\mathcal U} r_0(t_i-t_j)bh\equiv0\pmod8.
\]
The product $bh$ is invariant under $D$, and $J$
preserves its parity. For the other two active types
$k,l$, the weight $(t_k+t_l)(t_i-t_j)/2$ is even,
invariant under $D$ and negated under $J$.
Every $D$-cycle on which this weight is nonzero
is therefore exchanged with another by $J$.
The two cycles have the same even length.
Their joint contribution vanishes modulo eight
by evenness of the weight and of the difference of
the two products. The remaining weight
$(t_i^2-t_j^2)/2$ is $\pm2$ at the single positions
and zero elsewhere.

Thus the sum of $Eh$ on the single pairs is even.
The sum of $E$ is even as well, by the proof of
Lemma~\ref{lem:octmultiquartereven}. Consequently
the sum of $E$ is even on the pairs with $h$ even.
As before we can discard the four listed masks since
$J$ exchanges their pairs.

\subsection{The low pairs}

The remaining masks are $20,80,84$ in the real case
and $24,144,152$ in the imaginary case.
On them $c_Y\in\Q(\xi)$. Indeed $c_Y\in\Q(\zeta)$
and the allowed types give respectively
$\overline{c_Y}=c_Y$ or
$\overline{c_Y}=\sigma_5(c_Y)$ by the induction
columns at $1,2$.
Thus $y_Y$ is congruent to $1$ or $1+\xi$ modulo
two. Writing $y_Y=a'+b'\xi$ gives
\[
        (\lambda_2(Y)-1)/2=-b'\xi/y_Y.
\]
Since $\xi^2=\pm2$, the parity of $h$ distinguishes
the two residues, with $h$ even in the first case.

At $n_Y=4$ only the first residue is possible.
Use \rankfile{checks/octmultiquarterreal.cc}{\nolinkurl{checks/octmultiquarterreal.cc}} on the
eleven lattices $E'$ of Section~\ref{sec:octmultiquartereight}.
For each of the six masks take the projective classes
modulo sixteen in the trace-zero section as there.
With $z=\alpha_Y/2$ require $g(z)\equiv\chi_4(g)z$
modulo $\pi^6$ for $g=1,2,4$ and allow signatures
among the types in the mask. This uses
Proposition~\ref{prop:octmultiquarterglobal} and
Lemma~\ref{lem:octmultiquartercharacters}.
The test finds no $z\equiv1+\sqrt2\bmod2$.
Here $z\equiv y_Y\bmod2$, and the two choices of
$\xi$ are equal modulo two.

The sum of $E$ at $n_Y=4$ is odd by the proof of
Lemma~\ref{lem:octmultiquartereven}. Hence there is
at least one such pair, and the sum of $E$ for $h$
even at $n_Y\ge8$ is odd as well.

\subsection{The high pairs}

If there were just one high pair with $h$ even,
it would have $E=1$ for every such $T$.
The conditions defining this pair are independent
of $T$. They are invariant under $D,J$.
On the pair $D$ interchanges the two positions and
$D^2$ fixes them positively. In the real case $J$
fixes them positively, in the imaginary case $JD$
does so. Indeed the stabilizer sign agrees both with
$\chi_4$ and with the type present.
Thus $C_{Y,T}\in\Q(\xi)$ by the local Galois formula.
As in Proposition~\ref{prop:octmultiquarterbudget},
in
\[
  32C_{Y,T}=A_T+B_T\xi
      =2^{n_Y/4-1} y_Y (a_T+b_T\xi)
\]
we have $a_T,b_T\in\Z_2$, $b_T$ odd and
$A_T,B_T\in\Z$, with $v_2(B_T)=n_Y/4-1\ge1$.
For the imaginary case use $\xi=\zeta+\zeta^3$
and $\mathcal O_{\Q(\sqrt{-2})}=\Z[\sqrt{-2}]$.
Again the difference $(e_Y-De_Y)/2$ has squared
norm $1/2$ and its image under $C$ uses at least
$64\cdot 8/32^2=1/2$ on these positions. Equality
is impossible by the same pairing with $VW_i$
or $VW_j$ as in that proposition.

Finally, outside $A$ each column has just four
nonzero entries of absolute value two. A group
of four in any of the discarded masks would use
one entire column there, leaving at most two
consecutive pairs to meet the requirement of three.
\end{proof}

\subsection{The first mixed product}

\begin{lemma}\label{lem:octmultiquarterreal}
If the signature on $A$ is $\chi_2$ or $\chi_4$ then
$X$ vanishes on $A$ in the notation of
Lemma~\ref{lem:octmultiquarterrealcost}.
For signature $\chi_4$ on $A$, the remaining support of
$t_2$ consists either of one group of mask $150$ or of
two groups of size two with $n_Y=8$ and
$y_Y\equiv1+\sqrt2\bmod2$.
\end{lemma}
\begin{proof}
Use the \rankfile{checks/octmultiquarterreal.cc}{same verifier} with the rows on $t_2$ only.
For $A$ take mask $254$ with all four absolute entries
one. For the rest take one group of mask $60,150,84$
or two groups of mask $20$, with nonzero entries of
absolute value two. Use the ratios, squared bounds and
vanishing second rotations as in
Proposition~\ref{prop:octmultiquarterzero}.
All rows here have positive $n_Y$ divisible by four,
by Corollary~\ref{cor:octmultiquarterminus} and
Proposition~\ref{prop:octmultiquartercost}.
Keep the projective tests above, now with
$z=\alpha_Y/2^{n_Y/4}$ and $z\equiv y_Y\bmod2$.
On at least one group require the leading term at three
for the indicated signature as in
Proposition~\ref{prop:octmultiquarterzero}.

Use $\sum s t_2 x_2=0$ for the first rotation coordinate
at eight. For the moment tests of that proposition use
just the weights $n_g L_2'$ for $g=0,1,4,5$, with
the eight linear combinations of
Section~\ref{sec:octmultiquarterlink}. These weights
off induction vanish outside the rows in use.
On each row discard signature $\chi_5$ by
Proposition~\ref{prop:octmultiquartercost}.
If $A$ has signature $\chi_2$, indicator balance forces
this signature on the four other positions, since
$A$ contributes $\pm8$.
For $\chi_4$ on $A$, a remaining group of four cannot
have the signature of any active column which it carries,
since together with $A$ it exhausts that column.
Two remaining groups of size two necessarily have the
same signature. Indeed their choices are $\chi_2,\chi_4$,
and a single occurrence of $\chi_2$ contradicts indicator
balance, with a non-self-dual orbit counted in paired
copies as in Lemma~\ref{lem:octmultiquartercharacters}.

The counts of matches, including the allowed signatures
but counting the existence of the leading term only once,
are as follows.
\[
  \begin{array}{c|rr}
  \text{signature on } A&\text{one group of four}&
                         \text{two groups of two}\\ \hline
  \chi_2&38672&44240\\
  \chi_4&12336&44240
  \end{array}
\]
In every match $x_2(A)=0$. In the second line the masks
and residues are as stated.
\end{proof}

\begin{proposition}\label{prop:octmultiquarterreal}
For either list of Lemma~\ref{lem:octmultiquarterouter}
at $m=1$, the unique group of eight in $\mathcal U$
has signature $\chi_1$ in the positive basis.
\end{proposition}
\begin{proof}
The signature is a nonconstant character by
Lemma~\ref{lem:octmultiquartercharacters} and trace zero.
Lemma~\ref{lem:octmultiquarterfifth} excludes $\chi_5$.

Suppose the signature is $\chi_i$ for $i=2,3,6,7$.
By Corollary~\ref{cor:octmultiquarterpartner} and its
extension to $i=2$, there is a group of mask $150$
or $240$ carrying $t_7$, with $n_Y\ge8$. For $i=2$
we used Lemmas~\ref{lem:octmultiquarterreal}
and~\ref{lem:octmultiquarterrealcost} to get
$X=0$ and $t_2=-1$ on $A$.
This group exhausts $t_7$ outside $A$.
All positions of $t_3$ have positive $n_Y$ by
Corollary~\ref{cor:octmultiquarterminus} and
Proposition~\ref{prop:octmultiquartercost}.
Now Lemma~\ref{lem:octmultiquarterresidue} at $(3,7)$
excludes both masks.

Finally, if $A$ has signature $\chi_4$, we have
$X=0$ on $A$ and
Lemma~\ref{lem:octmultiquarterrealcost} excludes a
group of four with signature $\chi_5$ on $t_6$.
Thus all positions of $t_2,t_6$ have positive $n_Y$.
Neither possibility of Lemma~\ref{lem:octmultiquarterreal}
can supply any of the three required pairs of
Lemma~\ref{lem:octmultiquarterresidue}, while $t_6$
outside $A$ can supply at most two.
\end{proof}
\section{The residual support at conductor forty}
\label{sec:octmultiquartercharge}

Keep the notation of Section~\ref{sec:octmultiquartercost},
in particular $B_i=\|R_i\|^2$ and $M_i=|P_i|$.

\begin{proposition}\label{prop:octmultiquartercharge}
Let $o=1$, with signature $\chi_1$ on the group
$A$ of eight. Write $H_i$ for the support of
$t_i$ outside $A$. Suppose each of $H_2,H_3$
is of one of the following forms.
\begin{enumerate}
 \item A group of four of signature $\chi_1$
       with just one active column present.
 \item Positions of signature $\chi_4$ or
       $\chi_k$ with $k=3,6,7$ and $t_k=0$
       at the position.
\end{enumerate}
Then $H_6$ cannot consist entirely of positions
of signature $\chi_5$.
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:octmultiquartercost} at least
one of $H_2,H_3$ is of the first form.
Let $\mathcal L$ consist of $A$ and the groups of
the first form. These are whole orbits with singleton
fibers, since there is just one group of eight and
each group of four uses sixteen of a squared norm
$24$. Their indicators are positive by
Lemmas~\ref{lem:octmultiquarterminus}
and~\ref{lem:octmultiquarterpartner}.
Use the positive basis and set
\[
       u=-\sum_{G\in\mathcal L} U_1(G),\qquad
       z=\sum_{G\in\mathcal L}1/|G| .
\]
Here $U_1(G)$ is the common entry on $G$ by
the signature hypothesis. Likewise $F_1$ has
a constant positive value $f_1(G)$ on each group.

\subsection{The first column}

We claim $u\le1$. Put $a=-2U_1(A)$, and use $b,c$
for $-2U_1$ on the other groups in $\mathcal L$,
using zero for a missing group. These are integers
with $|a|\le1$ as in Proposition~\ref{prop:octmultiquartercost},
 and $|b|,|c|\le2$ by the norm.
Since $\langle\boldsymbol\nu,U_1\rangle=0$ and
$|U_1|\le2U_1^2$ everywhere, we have
\[
                2a^2+b^2+c^2+|2a+b+c|\le8 .
\]
For $a+b+c\ge3$ the only possibilities up to
interchange of $b,c$ are $(1,1,1)$ and $(0,1,2)$,
both giving equality. Therefore on the remaining
support of $U_1$ the entries have absolute value $1/2$
and the indicators are nonzero, hence positive by
Lemma~\ref{lem:octmultiquarterminus}.
All these entries are then $1/2$. The remaining
support is a union of orbits, so it too has signature
$\chi_1$ and $F_1>0$. Its squared mass is four or three.
The estimate of Section~\ref{sec:octmultiquarternear}
gives $16\delta_1/\sqrt{12}\ge3/48$, impossible.
This proves the claim.

The vector taking value $1/|G|$ on each $G\in\mathcal L$
and zero elsewhere has squared norm $z$ and inner product
$-u$ with $U_1$. By orthogonality of $R_1$ to $U_1$,
\[
 \sum_{G\in\mathcal L} f_1(G)
   \le u M_1+\sqrt{(z-u^2/8)B_1}
   \le M_1+\sqrt{(z-1/8)B_1}.
\]
The second bound follows by concavity and the positive
derivative at $u=1$, since $M_1>.133$, $B_1<.05$
and $z\ge3/8$.

Since $f_2(A)+f_3(A)\le f_1(A)$, if both groups
have the first form we obtain
\[
    .319<M_2+M_3\le\sum_{G\in\mathcal L} f_1(G)
         \le M_1+\sqrt{B_1/2}<.303,
\]
using the vacuum equation as in
Proposition~\ref{prop:octmultiquartercost}.
Thus just one group has the first form, and $z=3/8$.

\subsection{The remaining four positions}

Let $H$ be the set of the second form. If $H$
is on $t_i$, each $|F_i(Y)|$ on $H$ is bounded
by one of $|R_k(Y)|$ for $k=3,4,6,7$.
Put
\[
    L=B_3+B_4+B_7+\|R_6|_H\|^2 .
\]
Since $|H|=4$ and $|t_i|=2$ there,
\[
      M_2+M_3\le M_1+\tfrac12\sqrt{B_1}
                                +\tfrac12\sqrt L .
\]

Suppose $H_6$ has signature $\chi_5$ throughout,
so is disjoint from $H$. Put $v=t_6|_{H_6}/8$
extended by zero. Then $\|v\|^2=1/4$ and
$\langle v,t_6\rangle=2$. Hence
$\|v-t_6/12\|^2=1/12$.
Since $|F_6|\le |F_5|$ on $H_6$, writing
$N=\|R_6|_{A\cup H_6}\|^2$ gives
\[
 \tfrac23 M_6
    \le|\langle v,F_6\rangle|
          +|\langle v-t_6/12,R_6\rangle|
    \le\tfrac12\sqrt{B_5}+\sqrt{N/12}.
\]

Adding the bounds and completing squares gives
\[
\begin{split}
  M_2+M_3+\tfrac23M_6-M_1
  &\le 2B_1+L+3B_5+3N+
            \tfrac1{32}+\tfrac1{16}+\tfrac1{48}+\tfrac1{144}\\
  &\le 2B_1+B_3+B_4+3(B_5+B_6+B_7)+
            \tfrac1{32}+\tfrac1{16}+\tfrac1{48}+\tfrac1{144}.
\end{split}
\]
The strict reverse inequality is certified in
\rankfile{checks/octmultiquartercharge.py}{\nolinkurl{checks/octmultiquartercharge.py}} as in
Corollary~\ref{cor:octmultiquartercost}, using
the same intervals with the displayed weights and
linear terms. At $P_2$ the linear multiplier is again
$\lambda/8$.
\end{proof}

\section{Two negative types at five on the pair (2,3)}
\label{sec:octmultipairtworanks}

We treat the $540$ lifts in the table of
Proposition~\ref{prop:octmultipairtwoshift}.
Write $A,B$ for the two groups on $U_2$. As their
codes differ they are distinct actual orbits of four.
Orient each label so its entry in $U_2$ is one.
Use representatives $g=0,1,2,3$ of the quotient by
$\langle 6\rangle$, writing $Y_g$ for the oriented
translates on either orbit. For $F=A,B$ put
\[
   b_{F,l}=\sum_{g=0}^3\chi_{2\oplus l}(g)e_{Y_g}
               \qquad(l=4,5)
\]
using the labels of $F$. These have binary type $l$,
since the signed action on the oriented basis is by
$\chi_2$ times translation.

\begin{lemma}\label{lem:octmultipairtworanks}
For each $l=4,5$, at least one of $b_{A,l},b_{B,l}$
is not fixed by $V$.
\end{lemma}
\begin{proof}
The matrix $8V$ is integral by Verlinde as in
Section~\ref{sec:octmultimirror}, since its vacuum
column is integral. Let $n$ be the row of $8V$
at $Y_0$ of the first orbit, restricted to the two
orbits. This row has entries $\chi_2(g)$ on induction.
If both vectors are fixed, we have
\[
   \|n\|^2\le56,\qquad
   \sum_Z n_Z=0,\qquad
   n\cdot b_{A,l}=8,\qquad n\cdot b_{B,l}=0,
\]
with the first orbit called $A$. Indeed $V U_2=W_2$.

Take $f(Z)=C_{Z,A_h}/c_Z$ for $h=1,2$ on the
geometric vacuum block at two, extended by zero.
Apply $V\operatorname{diag}(f)V$, integral at two
as in Section~\ref{sec:octmultipairmixed}, to
$e_0+e_{A_1}$. Since $V$ sends this sum to itself
plus $(U_2-W_2)/4$, we obtain
\[
   \sum_{Z\in A\cup B} n_Z f(Z)
       +4f(A_0)+4f(A_1)-\sum_g f(A_g)\equiv0\pmod{32}.
\]
Use \rankfile{checks/octmultipairtworanks.cc}{\nolinkurl{checks/octmultipairtworanks.cc}}.
Repeat the local row search and the mixed powers of
Section~\ref{sec:octmultipairtwoshift} on these lifts, retaining
$4830$ distinct triples of local rows on induction
and the two orbits. On either orbit take
$f(Y_g)=C_{Y_0,A_{g\oplus h}}/C_{Y_0,A_g}$,
cancelling a common factor two from the entries
at scale $128$ before division. For each $l$ there are
$10029$ integer rows $n$ from the first four conditions.
No row passes both congruences on any triple.
\end{proof}

\begin{proposition}\label{prop:octmultipairtworanks}
All $540$ lifts are impossible. The complementary
set in Proposition~\ref{prop:octmultipairtwoshift} has
$444$ lifts at $(2,3)$ and $522$ at $(2,7)$.
\end{proposition}
\begin{proof}
For each $l$ choose $b_l$ from the lemma with $Vb_l\ne b_l$.
Both columns have sign $-1$ under $D'$ at five,
are fixed by the dyadic diagonal with parameter five
and have opposite signs under the dyadic diagonal at $-1$.
As in Lemma~\ref{lem:octmultipairedshift}, $C b_l$ has
nonzero components on both members of at least one
pair $(1,5),(3,7)$ of primitive phase indices modulo eight.
The indices $k,k+8$ have equal masses by the dyadic
diagonal at three. At a given phase the two nonzero
components, when both present, are independent by
their opposite signs. They lie in the negative
eigenspace of $D'$ in the geometric vacuum block at two.
As $D'$ fixes $v,w$, which have no common zero on this
block at a primitive phase, the dimension of that
eigenspace is at most half the number of moved positions.
Indeed each cycle has positive sign product.

On a phase with just one local mode, each moved
position costs at least $1/5$ in the signed inner
product by Section~\ref{sec:octmultipairedshift}.
If $|Y_{24}|=1/2$, only one pair has two nonempty
phases. Both therefore have at least four moved positions.
The phase with only $v$ gives $2\ell_8\le2-4/5$.

If $Y_{24}=0$, there are at least four moved
positions in total at $1,7$. In the inner product
table of Section~\ref{sec:octmultifivecontact}
write $q_k=\langle v,s\rangle$ and absorb the
phase sign $\epsilon_k$ into $t$ so that
$r_k=\epsilon_k\langle w,t_{\rm original}\rangle$.
We have $r_1=r_3$, $r_5=r_7$ by
Lemma~\ref{lem:octmultipairtransport} applied to
$D_3$ and $S_*D_3$ with sign $-1$, transporting
the local and global columns together. Thus
\[
  2\ell_{24}=r_1+r_7=r_3+r_5\le2-4/5,\qquad
       2\ell_8=q_3=q_5 .
\]

Use the
\rankfile{checks/octmultipairtworanks.txt}{four input rows}
in \rankfile{checks/octmultipairtworanks.py}{\nolinkurl{checks/octmultipairtworanks.py}}.
After each profile at scale $256$ read a tag $1,2,3$.
Use the signed bounds of
Section~\ref{sec:octmultipairtwoshift} with
$a=4$, reading at the end nonnegative multipliers
for the following terms before division by eight:
\[
 \begin{array}{c|l}
    1&\ell_8-3/5\\
    2&\ell_8-24/25,\ \ell_{24}-3/5\\
    3&\ell_{24}-11/20 .
 \end{array}
\]
The first two rows exclude $|Y_{24}|=1/2$.
At $Y_{24}=0$ the last two give
$\ell_8>.96$, $\ell_{24}>.55$.

At $k=3,5$ we have $d=2-q_k<.08$.
We may use the proof of Lemma~\ref{lem:octmultiphasesplit}:
the exclusion of unequal absolute entries at mixed
positions uses only $d<.316$ on each phase, the same
parities and the same phase norms. The rest uses
the integrality and disjoint supports of $U_2,U_3$,
with $U_2$ having absolute entries one on its support.
In particular the mixed projection applied to
$D_2+D_3$, if nonzero, would have squared norm
between four and six outside twist one, contradicting
Lemma~\ref{lem:octmultiphaseprojection}.
Thus $v,w$ have disjoint supports.

Choose $k=3$ or $5$ with $r_k>.55$.
As in Proposition~\ref{prop:octmultiphasesplit}, every
loss $v^2-vs$ is nonnegative. If $t$ is nonzero at
a position of $v$, the pair under the diagonal at
three gives, for $a=|s|$,
\[
        .08>d\ge 1/2-a,\qquad
        r_k\le\sqrt{1-9a^2/2}<.55 .
\]
This is impossible. Consequently $s/v$ is a signed
odd reciprocal on the support of $v$. A departure
from one costs at least $1/6$, so $q_k=2$.

It follows that $\ell_8=1$, hence $S_* C D_2=C D_2$
by equality of the inner products at $3,5$ with the
full squared norms there. Thus $S_* D_2=D_2$.
The odd upper unipotents fix $D_2$ as well, and
conjugation gives $S_5 D_2=D_2$.

Project to the union of the geometric blocks at five
meeting the group of code $105$. On the projective
sections of the last $96$ lifts the same \rankfile{checks/octmultipairtworanks.cc}{C++ check}
takes the fifteenth powers at five as in
Section~\ref{sec:octmultipairfive}, on $128$ sections
of each code. Only the coefficient of $\sqrt6$ survives
modulo five on code $104$, as on induction.
Only $\sqrt2$ survives on code $105$.
Thus the projection separates the last group from
both other parts of $D_2$. Its oriented sum is
itself fixed by $S_5$. Applying $S$ therefore gives
a vacuum coefficient integral at five.

In fact this coefficient is, up to sign,
$\sum_{g=0}^3\chi_2(g)g(p_Y)$ for a label $Y$ of this
group. We have $v_5(p_Y)<0$ by Lemma~\ref{lem:localinertia},
since $D'$ moves $Y$. This valuation is integral by
the projective test. After scaling $p_Y$ to a unit
at five and dividing by $\sqrt2$, its fifteenth power
reduces to a nonzero scalar. In the reduced algebra
$\F_{25}\times\F_{25}$, its cube is therefore a
scalar as well. Scaling by a member of $\F_5^\times$
we may take that cube to be one. The sum over $g$
now reduces, up to a nonzero factor, to a sum of
two traces to $\F_5$, each $2$ or $-1$. This never
vanishes. The vacuum coefficient has the same negative
valuation as $p_Y$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:octmultipairtworanks}
There are at most $5230$ signed lifts on $39$
projections for $16$ orders and $15$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairtworanks} to the
paired list in Corollary~\ref{cor:octmultiquarterlarge}.
This gives $4264+966=5230$ lifts.
Count their images on the union.
\end{proof}
\section{A quadratic moment on the primitive positions}
\label{sec:octmultipairtrace}

Let $\mathcal B$ denote the geometric vacuum block at two,
$P_{\mathcal B}$ its coordinate projection and $O=S_*$
the product of the odd Weyl operators. For any column $G$ put
\[
   m(G)=(O^\dagger P_{\mathcal B}O G)_0
      =\sum_{T\in\mathcal B}p_T(SG)_T .
\]
Indeed $C=S_2$ preserves the block, so we may apply $C$
to both entries of the pairing. The first expression
preserves congruences at two by Theorem~\ref{thm:localintegral}.
Every position in the block has odd twist one by
Lemma~\ref{lem:localentry}, since $C$ commutes with the
odd twists.

\begin{proposition}\label{prop:octmultipairtrace}
At $(2,7)$ with $Y_{120}=0$, the integral columns
$G_2=2B_2$, $G_7=2B_7$ are distinct modulo two.
At most $672$ lifts of
Proposition~\ref{prop:octmultipairtworanks} can occur.
\end{proposition}
\begin{proof}
Take the notation of
Proposition~\ref{prop:octmultipairdefects}.
The transforms $C G_l$ are supported on the primitive
sixteenth phases, where they equal $C D_l$ times the
respective signs
\[
  \kappa=(1,-1,-1,1),\qquad
  \epsilon=(-1,-1,1,1)
\]
at indices $1,3,5,7$ modulo eight.
The same holds with $S$ in place of $C$ since $O$
commutes with the dyadic twist. On these phases
$S D_l=2S W_l$. Therefore
\[
  m(G_2)=\sum_T\kappa\frac{s_T^2}8,
     \qquad m(G_7)=\sum_T\epsilon\frac{t_T^2}{120},
\]
summing over all primitive positions in $\mathcal B$.
Here we used $8\sqrt2\,p_T=s_T+t_T/\sqrt{15}$,
$s=\sqrt2 S W_2$, $t=\sqrt{30}S W_7$ and the
disjointness proved there.

On each of the eight primitive phases both local columns have
squared norms one. On their supports in the block
we have $s=v$ or $-v/3$ according as $\kappa=-1$
or $1$. Thus $m(G_2)=-4/9$.
On the second support the squared norms of $t$
coincide at $k$ and $4-k$ modulo eight, by
Lemma~\ref{lem:octmultipairtransport} on
$P_{\mathcal B} O D_7$, using equality also on
opposite phases. On the two phases represented by
$3,5$ there are exactly two discrepancies, at one
index $k$, each of local squared weight $1/4$.
Hence
\[
         m(G_7)=\frac{\epsilon_k}{120}
                     (m_1^{-2}+m_2^{-2}-2) .
\]
The factor four from the corresponding phases cancels
the weight $1/4$. By \eqref{eq:octmultipairdefects}
the two denominators are $3,7$ modulo eight in some
order. Their inverse squares are $9,1$ modulo sixteen.
Thus $m(G_7)$ is odd at two, proving the first claim.

Use \rankfile{checks/octmultipairtrace.cc}{\nolinkurl{checks/octmultipairtrace.cc}} with the row
system of Section~\ref{sec:octmultipairsaturate}.
Both columns vanish on induction. Test if the system
implies $z_2+z_7\equiv0\pmod{64}$, in binary subscripts.
This is the forbidden congruence since the respective
off-induction entries are $z_l/32$ up to sign.
Of the $474$ lifts with $Y_{120}=0$ at this pair,
$294$ are excluded. Retain the remaining $180$,
the $48$ with $Y_{120}\ne0$, and all $444$ at $(2,3)$.
\end{proof}

\begin{corollary}\label{cor:octmultipairtrace}
There are at most $4936$ signed lifts on $36$
projections for $16$ orders and $15$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairtrace} to the
paired list in Corollary~\ref{cor:octmultipairtworanks}.
This gives $4264+672=4936$ lifts.
Count their images on the union.
\end{proof}
\section{Matching the four remaining supports}
\label{sec:octmultiquarterclose}

\begin{proposition}\label{prop:octmultiquarterclose}
At $m=1$ in either list of Lemma~\ref{lem:octmultiquarterouter}
the case $o=1$ is impossible.
\end{proposition}

\begin{proof}
Let $A$ be the group of eight and let $H_i$ be the
support of $t_i$ outside $A$, for $i=2,6,3,7$.
By Proposition~\ref{prop:octmultiquarterreal} the signature
on $A$ is $\chi_1$ in the positive basis.
By Proposition~\ref{prop:octmultiquartercommon} the entries
on $A$ have absolute value one and the remaining squared
norm of each column is sixteen. Thus each $H_i$ consists
of four positions with entries of absolute value two.
It is a group of four or two groups of two.

\subsection{Overlaps and signatures}

By Lemma~\ref{lem:octmultiquartercharacters} we may use
character signatures. A group of four carrying $t_i$
cannot have signature $\chi_i$. Indeed it has singleton
fibres, so it would contribute $\pm8$ to the indicator
balance on $t_i$ while $A$ contributes zero.
For two groups of two on $H_i$ the signatures must
agree. Their only options are $\chi_i,\chi_4$, and a
single group of signature $\chi_i$ would contribute
$\pm4$, counting repeated groups in pairs as in that
lemma. In particular a repeated group is allowed.

By Corollary~\ref{cor:octmultiquarterminus} and
Proposition~\ref{prop:octmultiquartercost}, positions with
$n_Y=0$ in $\mathcal U$ can occur only on $H_6,H_7$,
in groups of four of signature $\chi_5$.
If two of the sets $H_i$ meet, they coincide in a group
of four. The six possible pairs and their masks, from
the signed stabilizer with type $4$, are
\[
\begin{array}{c|rrrrrr}
 (i,j)&(2,3)&(2,6)&(3,7)&(2,7)&(3,6)&(6,7)\\\hline
 \text{mask}&60&84&152&150&90&240.
\end{array}
\]
The first would force signature $\chi_4$ and is excluded
by Proposition~\ref{prop:octmultiquartercost}. The next
two have no type $5$ and leave no single positions on
the corresponding pair, contradicting
Lemma~\ref{lem:octmultiquarterresidue}.
For $(2,7)$ and $(3,6)$ the mask is forbidden by the
same lemma applied respectively to $(3,7)$ and $(2,6)$,
since again neither column in that application has
a position with $n_Y=0$.
Thus the only possible overlap is $H_6=H_7$ of mask
$240$, necessarily with $n_Y=0$ by that lemma.

\subsection{The verification}

Use \rankfile{checks/octmultiquarterclose.cc}{\nolinkurl{checks/octmultiquarterclose.cc}} with the
$4264$ lifts of Section~\ref{sec:octmultiquarterzero}.
As in Section~\ref{sec:octmultiquarterreal}, take the local
rows, rotation vanishings, ratio restrictions and
projective classes at sixteen. Use all four columns.
For $A$ take mask $254$ and $n_Y>0$ by
Lemma~\ref{lem:octmultiquartereight}.
Require the signatures just described. On at least one
group of $A\cup H_2$ require the leading term at three
with the allowed signature, as for the first mixed
product in Section~\ref{sec:octmultiquarterreal}.

Fix a row for $A$. Form the lists for each $H_i$ by
matching
\[
               \sum s t_i x_i=8X_i
\]
on the scale of $32$ and the weighted sums with weights
$n_g L'_i$ from Proposition~\ref{prop:octmultiquarterzero}.
These involve only $A,H_i$ outside induction. Impose the
seven upper bounds on $\sum s x_j^2$ on these groups.
For a shared choice $H_6=H_7$ apply both tests to the
same row.

Sort each list by the following data.
\begin{enumerate}
\item Record whether $n_Y=0$ occurs. Among the consecutive
pairs outside masks $60,90,150,240$ with $y_Y\equiv1\bmod2$
count separately those with $n_Y=4$ and those with
$n_Y\ge8$. Use Lemma~\ref{lem:octmultiquarterresidue} on
$(2,6)$ and $(3,7)$, requiring at least one and at
least two respectively in the absence of $n_Y=0$.
The overlap always supplies $n_Y=0$.
\item On $H_2,H_3$ record two possibilities, keeping
both when available. The first is signature $\chi_1$
with $(X_{12},Y_{12})=(0,0)$. The second is signature
$\chi_2$ on either set or $\chi_3$ on $H_3$.
At least one possibility must occur by
Corollary~\ref{cor:octmultiquartercost} and
Lemma~\ref{lem:octmultiquarterminus}.
If $n_Y=0$ on $H_6$ the second possibility is necessary.
Indeed otherwise each of $H_2,H_3$ is a single group
of four of signature $\chi_1$, or has signature
$\chi_4$ or $\chi_k$ with $k=3,6,7$ and $t_k=0$
there. This contradicts
Proposition~\ref{prop:octmultiquartercharge}.
\end{enumerate}

For every combination of nonempty lists passing these
tests match the remaining sums with weight $n_0^2$
and impose the seven square bounds on the union,
counting the shared group only once. Use the same
linear combinations as in
Proposition~\ref{prop:octmultiquarterzero}.
The table counts rows for $A$, those having individual
matches for both $H_2,H_3$, combinations of lists for
the final test, and matches after that test.
\[
\begin{array}{c|r|r|r|r|r}
 (X_{12},Y_{12})&\text{lifts}&A&\text{both}&
 \text{combinations}&\text{matches}\\\hline
 \ne(0,0)&3928&868016&73872&97152&0\\
 (0,0)&336&90960&5088&14784&0
\end{array}
\]
In fact no matching vacuum sum remains even before the final
square bound on the union. This excludes the last possibility.
\end{proof}

\begin{corollary}\label{cor:octmultiquarterclose}
There are at most $672$ signed lifts on $10$
projections for $5$ orders and $5$ lattices $E$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultipairtrace} the $4264$ lifts
with four quarter masses require exactly one group
of eight by Propositions~\ref{prop:octmultiquarterbudget}
and~\ref{prop:octmultiquarterzero}. This contradicts
Proposition~\ref{prop:octmultiquarterclose}. Thus only the
$444$ lifts with pair $(2,3)$ and the $228$ with pair
$(2,7)$ of Proposition~\ref{prop:octmultipairtrace} can occur.
Counting their images gives the assertion.
\end{proof}
\section{Fourth roots and the fourth dyadic rotation}
\label{sec:octmultipairselect}

The following form of the permutation argument of
Section~\ref{sec:octmultiquarterpermutation} does not
require all four powers of a ratio to occur on induction.
Put $C=S_2$, $U=T_2$, $Q=C^{-1}U^2 C$ and $V=Q^4$ at
dyadic level dividing sixteen. Restrict to the primitive
sixteenth positions in the geometric vacuum block at two,
writing $c_T=C_{T,0}$ there. We assume on this restriction
that, for an induction position $A_h$,
\[
  \lambda_T=C_{T,A_h}/c_T=\bar c_T/c_T\in\{1,-1,\mathrm i,-\mathrm i\},
\]
and that $|c_T|$ determines $\lambda_T^2$. The last condition
holds for $c_T$ proportional by a real constant to $v-\mathrm i w$
with $v,w$ rational. Indeed in the first case the absolute value is a
rational multiple of the common scale and in the second it
is a rational multiple of $\sqrt2$ times this scale.

\begin{lemma}\label{lem:octmultipairselect}
Let $M_\lambda$ denote the diagonal of $\lambda$.
Then $V$ commutes with $M_\lambda$ and $Q^2$ commutes
with $M_{\lambda^2}$ on these primitive positions.
There is a permutation $\pi$ preserving $|c_T|$ with
\[
 U_{\pi T}=U_T\lambda_T\lambda_{\pi T},\qquad
 \lambda_{\pi^2 T}=\lambda_T,\qquad \pi^4=1.
\]
With $r_T=\lambda_{\pi T}/\lambda_T=\pm1$,
both $c$ and $\bar c$ are taken by
$Q M_{\lambda^2}Q^{-1}$ to their entrywise products
with $r\lambda^2$. If $D_2(9)c=c$ then $r=1$
everywhere, and $Q$ commutes with $M_{\lambda^2}$ on the
space fixed by $D_2(9)$.
\end{lemma}
\begin{proof}
For $m=2,4,8$ take
\[
   A_m=Q^{m/2} M_\lambda Q^{-m/2},\qquad
   B_m=U^{1/m}A_m U^{-1/m}.
\]
The restriction is legitimate since $Q$ preserves the
block and commutes with $U^8$. Also $C^2$ commutes with
the upper unipotents, so $Q=C U^2 C^{-1}$. Thus the $B_m$
are restrictions of the local rotations of the conjugate
ratio, using the permutation at $-1$ at two as in
Section~\ref{sec:octmultiquarterpermutation}. By the proof
of Lemma~\ref{lem:localadjoint}, this conjugate ratio
is a $\Z_2$-linear combination of local ratios.
Their entries are algebraic integers, by
Lemmas~\ref{lem:localadjacent} and~\ref{lem:localweighted}
at two and by Theorem~\ref{thm:localintegral} elsewhere,
since only the displayed fourth roots occur. Every conjugate
matrix is unitary. Thus each nonzero entry is a root of
unity by taking its norm, and each row has just one.
Moreover $B_2$ is signed and the entries of $B_4$ are
Gaussian units or zero, since
Lemma~\ref{lem:localweighted} places them respectively in
$\Z_2,\Z_2[\mathrm i]$ and they are dyadic roots of unity.

Let $\pi$ take each row of $A_2$ to its nonzero column.
By the adjacent congruence the permutations at four and
eight are $\pi^2,\pi^4$, comparing $B_{2m}^{\circ2}$
with $B_m^2$ modulo two. Hence $\pi^4=1$ by $A_2^4=I$.
Since $Q$ fixes $c,\lambda c$, we have $A_m c=\bar c$.
In particular $A_8=M_\lambda$, proving the first assertion.
The nonzero entries of $A_2,A_4$ in row $T$ are
$\bar c_T/c_{\pi T}$ and $\bar c_T/c_{\pi^2 T}$.
Thus $\pi$ preserves $|c_T|$ and $\lambda_T^2$, so both
entries are fourth roots of unity. Squaring the first
with its twist factor gives $U_{\pi T}=U_T\lambda_T
\lambda_{\pi T}$. Taking the fourth power with the
twist factor at four gives $U_{\pi^2 T}=U_T$.
Together these imply $\lambda_{\pi^2 T}=\lambda_T$.

Consequently $A_4^2=M_{\lambda^2}$, since it is
diagonal and acts on $c$ by that multiplier. This proves
the second commutation. Finally $A_2^2 c=r\lambda^2 c$
by the row formula, and $A_2^2$ commutes with $M_\lambda$,
giving the same assertion on $\bar c$.

For the last step set $W=M_{\lambda^2} A_2^2$.
This is an involution since $A_2^2$ commutes with
$M_\lambda$. It commutes with $V$, which commutes
with $Q$ and $M_\lambda$. Also $W$ commutes with $U$
since $\pi^2$ preserves the twist. Put
$e_T=c_T/c_{\pi^2 T}=\pm1$. In row $T$ the nonzero
entries of $A_4,A_2^2,W$ are all in column $\pi^2 T$
and equal to
\[
   \lambda_T e_T,\qquad r_T\lambda_T^2 e_T,\qquad r_T e_T ,
\]
respectively. Since $2\Re\lambda_T-r_T\lambda_T^2
\equiv r_T\bmod4$, we have
\[
                    2\Re A_4-A_2^2\equiv W\pmod4 .
\]
Use compatible twist roots constant on each phase and
apply Lemma~\ref{lem:localweighted} to the conjugate ratio
$H$ used in $B_m$. On these positions
$F_4(H)=A_4$ and $F_2(H^2)=A_2^2$, since the twist factors
cancel in column $\pi^2 T$. If $x$ is integral at two on
the primitive restriction and $Vx=-x$, then $C^{-1}x$ is
also supported on this restriction, since $V=C U^8 C^{-1}$.
The Weyl relation gives $F_1(H^4)=C H^4 C^{-1}$, so
$F_1(H^4)x=x$. The coefficient of $1$ in $F_4(H)$
on the restriction is $\Re A_4$. Thus the congruence
at four gives $Wx\equiv x\bmod4$. Consequently $W$
is the identity on this negative space. Otherwise scale
a negative eigenvector of $W$ in it to have integral
coordinates with at least one unit, a contradiction.

The fixed space of $D_2(9)$ is stable under $Q,U$.
On it $VUV=D_2(9)U^9=-U$. Thus $U$ interchanges
the two signs of $V$. Since $W$ commutes with $U$,
it is the identity on this whole fixed space. This gives
$Q M_{\lambda^2}Q^{-1}=M_{\lambda^2}$ on that space.
When $D_2(9)c=c$, use $Wc=rc$ to get $r=1$ everywhere.
\end{proof}

\subsection{Application to two half masses}
\label{sec:octmultipairselecttwo}

Take $l=3$ or $7$ and the notation of
Lemma~\ref{lem:octmultiphaseprojection}, with $U_i=V W_i$
on the two active modes $i=2,l$. Assume that $D^\pm=D_2\pm D_l$
are integral, where $D_i=W_i-U_i$, and that $U_2$ is
nonintegral. Use $v,w$ as there with squared norms one on
each phase. Assume their absolute entries agree wherever
both are nonzero, so the lemma applies with $h=1$.
Write $m_k$ for the mixed squared mass on phase
$\zeta_{16}^k$, unchanged at $k+8$.
Let $L=C^{-1}M_\lambda C$ on the block.

\begin{lemma}\label{lem:octmultipairselectmasses}
Assume $G_2=[\kappa]D_2$ and $G_l=[\epsilon]D_l$ integral
with the signs of Section~\ref{sec:octmultipairtrace}.
Then $m_1=m_5$, $m_3=m_7$, and $s=\sum_{k=1,3,5,7}m_k$
is integral. Each $L^2D_i$ is supported on $U^4=1$,
with squared norm on each twist divisible by eight.

Moreover $\pi$ preserves $\lambda$ and each $L^2D_i$
is supported on the twists $1,-1$.
\end{lemma}
\begin{proof}
Write $Z_i=L^2D_i$. Their transforms are $\lambda^2 C D_i$,
so $U^4 Z_i=Z_i$ by Lemma~\ref{lem:octmultipairselect}.
They still have negative $V$-sign. Since the two modes have
different odd types, they are orthogonal separately on
each twist. On dyadic twists $U^4=1$ the projection
$P_\theta$ to one twist preserves the negative $V$-space
fixed by $D_2(9)$, by $UVU^{-1}=D_2(9) V U^8$.
Thus $Z=P_\theta(Z_2+Z_l)$ is integral at two and
has the negative sign. Apply $L^2$ to $Z$ and take the
entries at $0,A_1$, using the projections $D^\pm/16$
there and self-adjointness of $L^2$ on the negative space.
This gives
\[
   \tfrac1{16}\left(\|P_\theta Z_2\|^2
                      \pm\|P_\theta Z_l\|^2\right)
                    \in\Z_2 .
\]
The norms are dyadic since $Z_i$ uses a rational selector
on the primitive positions, invariant under the dyadic
diagonals as in Lemma~\ref{lem:octmultiphaseprojection}.
This proves the assertion about divisibility.

The vacuum entry of $Z_2+Z_l$ is $2-s$, proving integrality
of $s$. Similarly the vacuum entries of $L^2G_2,L^2G_l$
are respectively $-\sum\kappa_k m_k/2$ and
$-\sum\epsilon_k m_k/2$. Each is an integer of absolute
value at most one. Equality in absolute value means $L^2G_i$
is $\pm D_i$, by the projection of the vacuum to the corresponding
negative mode and the norms. This contradicts nonintegrality
since $L^2G_i$ is integral at two and $D_i$ is dyadic.
Hence both sums vanish, giving the two equalities of masses.

Both $C D_i$ are fixed by $Q$ and by $D_2(9)$, as are
$c,\bar c$ on the primitive positions. Indeed the
$D_i$ lie on twist one and have diagonal characters
trivial at nine, and the columns $c,\bar c$ on these
positions are combinations of $C D_i$. Thus
Lemma~\ref{lem:octmultipairselect} gives $r=1$ and
$Q C Z_i=C Z_i$. This proves the last assertion.
\end{proof}
\begin{corollary}\label{cor:octmultiquarterfixed}
For both lists of Lemma~\ref{lem:octmultiquarterouter},
$Q$ preserves the real positions of
$\lambda=C_{T,A_1}/c_T$ within the primitive restriction.
The permutation of Lemma~\ref{lem:octmultipairselect}
preserves $\lambda$ itself.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:octmultiquarterfirst} on the
first list and Proposition~\ref{prop:octmultiquartermiddle}
on the second. At each phase and for each of the four
columns $v,y,z,t$, either every nonzero entry belongs to
a pair or all are singletons. The ratio $\lambda=\bar c/c$
is imaginary on pairs and real on singletons.
On each list the two columns of the obligatory pair are
never singletons. Thus each real value of $\lambda$ occurs
at most twice on a phase, since the two remaining columns
have opposite signs for $\lambda$, each singleton has
absolute entry $1/2$ and each column has squared mass
$1/2$ there. The hypothesis on $|c_T|$ in
Lemma~\ref{lem:octmultipairselect} holds by the same
rational and $\sqrt2$ alternatives. Also $D_2(9)$ fixes
$c$, a combination of the primitive parts of $C W_l$.
Consequently $\pi$ preserves $\lambda$ and fixes the twist
on real positions. Thus $\pi^2$ is the identity there.
The row formula gives $A_2^2=I$ on their span. Since
$A_2^2=Q M_{\lambda^2}Q^{-1}$, its $+1$ eigenspace has
exactly this dimension, proving the asserted invariance.
\end{proof}
\section{Integral transport on two primitive phases}
\label{sec:octmultipairmove}

\begin{proposition}\label{prop:octmultipairmove}
In Lemma~\ref{lem:octmultipairselectmasses}, suppose
$4v,4w$ are integral of the same parity on the primitive
positions, entry by entry. Take $x_k(a)=(P_k-P_{k+8})Ca$
as in \eqref{eq:quartertwotransport}, where $P_j$ selects
the twist $\zeta_{16}^j$. For odd $k$ let
\[
    x=\sqrt2\big(x_k(D_2)+\mathrm i x_k(D_l)\big),
           \qquad J=C M_{\lambda^2} C^{-1}.
\]
Then $x,Jx$ are integer vectors of equal norm, with
$(Jx)_T\equiv x_{\pi T}\pmod 2$ on the primitive positions.
\end{proposition}

\begin{proof}
The entries of $x$ are $2(v+w)$ on $k$ and $-2(v+w)$
on $k+8$, hence integral. In \eqref{eq:quartertwotransport}
use the partner of Lemma~\ref{lem:octmultipairtransport}
for each mode. This puts $C^{-1}x$ on primitive positions,
so $J$ preserves the norm of $x$. With the conjugate ratio
$H$ of Lemma~\ref{lem:octmultipairselect} we have
$Jx=F_1(H^2)x$, since $\bar\lambda^2=\lambda^2$ on the
positions in use. This is integral at two and rational
by Lemma~\ref{lem:localweighted} and total ramification
of the dyadic cyclotomic field. Integrality away from two
follows by Theorem~\ref{thm:localintegral} since only
$\lambda^2=\pm1$ occurs on the indicated support.
Finally Lemma~\ref{lem:localadjacent} gives
$Jx\equiv B_2^{\circ2}x\bmod2$ with the signed permutation
$B_2$ of Lemma~\ref{lem:octmultipairselect}.
\end{proof}
\section{Three local positions at valuation one half}
\label{sec:octmultithreeblock}

Write $C=S_3$, $U=T_3$, $D=C^2$, and let $P$ retain
the coordinates with $U=1$. We use
$p_Y=S_{Y,0}$. The next result applies in particular
at conductor $120$, since $p_Y$ is the dimension of
the forgotten object divided by the global dimension,
and the ramification index at three is two.

\begin{lemma}\label{lem:octmultithreeblock}
Suppose all $v_3(p_Y)$ are in $\frac12\Z$ at the chosen
place. If $U_T=1$ and $v_3(p_T)=-1/2$, the geometric
block of $T$ at three has exactly three positions,
all with that valuation.
There are two possibilities.
\begin{enumerate}
\item $D e_T=-e_T$. The other two positions have
the same primitive third root as twist at three.
Then $PC e_T=\pm\mathrm i e_T/\sqrt3$.
\item $e'=D e_T$ is a signed basis vector at a
different position. Its twist at three is one and
the third position has primitive third root as twist
at three. In this orientation
\[
 C(e_T+e')=e_T+e',\qquad
 PC(e_T-e')=\pm\mathrm i(e_T-e')/\sqrt3 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:localentry}, the rows
$C_{Y,*}/p_Y$ are integral at three and congruent
within any geometric block. The entries of
$u=Ce_T$ belong to a cyclotomic field of $3$-power
conductor by Lemma~\ref{lem:localcolumns}.
The vector $a=\sqrt{-3}\,u$ thus has algebraic integer
entries. Indeed $C$ is symmetric, integral away from
three, and there is only one place at three in that
field. In every complex embedding the sum of squared
absolute values of the entries of $a$ is three.

For an integer in this cyclotomic field the mean of
the squared absolute values over all embeddings is
integral. To see this, use an integral linear
combination of powers of a primitive root. The mean
of a power is $1,-1/2$ or zero, and the cross terms
come in pairs. Every nonzero entry has mean at least
one, with equality only for roots of unity, by
the norm and Kronecker's theorem.

If $De_T=\pm e_T$ the entries of $a$ are either
all purely imaginary or all real, since $\bar C=CD$.
One entry alone is impossible, for then $u$ has just
one entry of absolute value one, integral at three,
whereas applying the other Weyl factors gives a
column with entry $p_T$. Two entries would require
a root of unity and another of squared absolute value
two, impossible since $\mathrm i,\sqrt2$ are absent.
Three entries must be real signs, giving $D e_T=-e_T$.
If $D$ moves the position then $\sum a_Y^2=0$ by
$C^2=D$, excluding one or two entries since
$\mathrm i$ is absent. Again there are three nonzero
entries, all roots of unity. In this case the support
contains two positions exchanged by $D$, hence of
equal twist, since otherwise $D a=-\bar a$ would
force all three entries to be real signs.

\subsection{Nonvanishing of the diagonal}

Suppose $C_{T,T}=0$. By
$CUC=U^{-1}CU^{-1}$, applied at $D e_T,e_T$,
the three twists on the support of $u$ sum to zero:
on the left one takes the sum of the twists with
weights $|u_Y|^2=1/3$, and the right side is zero.
Thus they are distinct, and $De_T=-e_T$.

The three vectors $u,Uu,U^{-1}u$ give an orthonormal
basis on this support since the three twists are
a common multiple of the cube roots of unity.
Their images under $C$ are respectively
$-e_T,U^{-1}u,-Uu$, by the same group relation
and its version $CU^{-1}C=UC^{-1}U$.
For any of these three positions $Y$, of twist $z$,
this gives
\[
                 C_{Y,Y}=(z^{-2}-z^2)/3.
\]
But $Y$ belongs to the block of $T$ and
$C_{T,Y}/p_T$ is a unit. Hence $v_3(C_{Y,Y})=v_3(p_Y)$.
This excludes $z=1$. For $z$ of order $3^a$ with
$a\ge2$ the displayed valuation is
$-1+1/(2\cdot3^{a-1})$, also impossible.
There cannot be three distinct primitive cube roots.
This proves the nonvanishing.

\subsection{The two actions}

Now $C_{T,T}/p_T$ is a unit, so by congruence the
support of $u$ is the entire block, and all the
valuations are $-1/2$. For $D e_T=-e_T$ we have
$C_{T,T}=\pm\mathrm i/\sqrt3$. The same weighted
twist sum as above gives $1+z+z'=\pm\mathrm i\sqrt3$
for the other two twists. Thus $z=z'$ is a primitive
cube root.

In the moving case the two positions of $e_T,e'$
have twist one. The third is fixed up to sign by $D$,
so its entry in $a$ is a real sign. Thus $D$ negates
that position. The line of $e_T+e'$ is preserved by
$C$ and fixed by $U$, so $C$ fixes it by the group
relation. As $C_{T,T}$ has real part $1/2$ and
absolute value $1/\sqrt3$, the eigenvalue of the
two by two compression on $e_T-e'$ is
$2\mathrm i\Im C_{T,T}=\pm\mathrm i/\sqrt3$.
Finally the weighted twist sum gives
$2+z=3\overline{C_{T,T}}$, so the third twist is
a primitive cube root, as required.
\end{proof}
\section{Nine possibilities at eight and twenty-four}
\label{sec:octmultipairbudget}

Consider the $444$ lifts with binary pair $(2,3)$ of
Proposition~\ref{prop:octmultipairtrace}. The profiles
$32(b_{12},b_{60},r,v)$ are as follows.
\[
\begin{array}{c|r|c}
 &\text{lifts}&\text{upper bound}\\\hline
 (8,0,-14,24)&108&.062\\
 (8,8,-10,32)&108&.104\\
 (8,8,-10,28)&120&.104\\
 (8,8,-14,32)&108&\text{set aside}
\end{array}
\]
All have $X_8=X_{24}=Y_8=Y_{24}=0$.
For these $444$ lifts the \rankfile{checks/octmultipairbudget.cc}{verifier} also checks
$128c_{A_g}\equiv1\pmod2$ for every $g$, as used in
Section~\ref{sec:octmultipairfinaleight}.
On both resulting lattices the test of
Section~\ref{sec:octmultisection} gives the mask
$2^3+2^6+2^7=200$, as required when the integral
support test is repeated in Section~\ref{sec:octmultipairhigh}.
Use the columns $v,w,s,t$ of \eqref{eq:mfoentry}
in the geometric vacuum block $\mathcal B$ at two.
For $k=1,3,5,7$ put
\[
 \kappa_k=1,-1,-1,1,\qquad \epsilon_k=1,1,-1,-1
\]
respectively. Modulo eight, call $3,5$ the high phases
and $1,7$ the low phases.
The local columns have squared norms one at each phase.
Use the following nonnegative losses, with $\mu=.57$:
\[
 d=1-\langle v,s\rangle_{\rm high},\quad
 u=1/3+\langle v,s\rangle_{\rm low},\quad
 e_k=1-\epsilon_k\langle w,t\rangle_k .
\]
By Lemma~\ref{lem:octmultipairtransport} the two values
in each definition of $d,u$ agree, $e_1=e_3$, $e_5=e_7$
and the squared norms of the errors $s-v$ agree on
the high phases. Indeed one can apply the lemma to the
local and projected global columns simultaneously as in
Proposition~\ref{prop:octmultipairtransport}.
The upper bounds in the table are strict bounds for
\begin{equation}\label{eq:octmultipairbudget}
       d+u+\mu(e_3+e_5)
      =2(2/3-\ell_8)+2\mu(1-\ell_{24}),
      \qquad \ell_i=-\sqrt i\,\widehat y_i ,
\end{equation}
by the table in Section~\ref{sec:octmultifivecontact}.
For verification use \rankfile{checks/octmultipairbudget.py}{\nolinkurl{checks/octmultipairbudget.py}}
and \rankfile{checks/octmultipairbudget.txt}{\nolinkurl{checks/octmultipairbudget.txt}}.
Apply the angular calculation
of Section~\ref{sec:octmultipairtransport} with weights $k,l$
on $\ell_8,\ell_{24}$ where $100l=57k$, giving
$\ell_8+\mu\ell_{24}>1.2057$ on the first profile and
$>1.1847$ on the next two.

As in Section~\ref{sec:octmultiquarterframe} we have
\[
 \tfrac34\|s-v\|^2\le d\quad\text{at the high phases},
 \quad
 \tfrac34\|s+v/3\|^2\le u\quad\text{at the low phases},
 \quad
 \tfrac12\|t-\epsilon_k w\|^2\le e_k .
\]
For the first two bounds use the interval $[-1/3,1]$
of the compressed odd product at eight. Also $4v,4w$
are integers of the same parity as in
Section~\ref{sec:octmultifixedphase}, and
$G_2=[\kappa]D_2$, $G_3=[\epsilon]D_3$ are integral
as in Section~\ref{sec:octmultipairtransport}.
Indeed \rankfile{checks/octmultipairbudget.cc}{\nolinkurl{checks/octmultipairbudget.cc}} verifies
the two ideals equal to $8\Z_2$ there on $E'$ and
$32\mid z_2,z_3$ on the off-induction row system of
Section~\ref{sec:octmultipairsaturate}. Both $G_i$
vanish on induction.

\subsection{The possible errors}

A local position is mixed if $v,w$ are both nonzero.
The odd diagonal at three gives pairs there, with
equal ratios
\[
            x=s/v,\qquad y=\epsilon_k t/w .
\]
The pairing means grouping by twos, since the relative
sign alternates on each orbit. In particular
$|v|=|w|=1/4$ or $1/2$ there by the entry sizes and
norms. Elsewhere the nonzero local entry is $1/2$ or one
in absolute value.
On a mixed pair $xy\ne0$ and
\begin{equation}\label{eq:octmultipairbudgetslope}
 |y/x|=1,\quad |y/x|=3,\quad
             \text{or}\quad 5/3\le |y/x|\le9/5 .
\end{equation}
This is the unit calculation of
Section~\ref{sec:octmultiquarterorbit}, with the
same nonintegral valuation of $v-\mathrm i w$.
At ratio one or three $x$ is a signed odd reciprocal.

\begin{proposition}\label{prop:octmultipairbudget}
On the first three profiles, at each high phase
$s=v,t=\epsilon_k w$ except as follows.
A letter in the table specifies counts of three
possible exceptions.
\[
\begin{array}{c|rrrrrrrr}
               &A&B&C&D&E&F&G&H\\\hline
 \text{pure }w  &0&0&0&0&1&1&1&2\\
 |y/x|=3       &0&0&0&1&0&0&0&0\\
 5/3\le |y/x|\le9/5&0&1&2&0&0&1&2&2
\end{array}
\]
Each pure exception has $|w|=1/2$, $s=0$ and
$y\ne1$ a signed odd reciprocal. The other two counts
are numbers of pairs, each of squared weight $1/8$
in each mode. The letters of the two high phases,
up to interchange, belong to
\[
                 AA,\ AE,\ AF,\ AH,\ BB,\ BG,\ CC,\ DD,\ FF .
\]
\end{proposition}

\begin{proof}
On a pure $v$ position we must have $t=0$. Indeed
if $st\ne0$ the integral valuation of $v-\mathrm i w$
gives $|t/s|\ge3/2$ by the unit calculation of
Section~\ref{sec:octmultifiveodd}. The second position
under the odd diagonal gives a cost at least
\[
   \tfrac12\min_r\big(3(1-r)^2/4+9\mu r^2/8\big)>.104 ,
\]
and $s=0$ is already impossible by the squared bound.
Thus $x$ is a signed odd reciprocal. On a pure $w$
position with $s\ne0$ we have similarly $t\ne0$ by
doubling. Here $|t/s|$ is two or in $[3/2,7/4]$,
since after absolute rational part seven the next
odd one in the unit calculation is at least $97$.
At the isolated ratio we have $|y|\le2/3$ in this test. Indeed for
$|t/s|=2$, $|s/w|$ is a reciprocal by the integrality
of $1/p_T$ and the unit $2\pm\sqrt3$, and the bound
$|y|\le\sqrt2$ excludes denominator one.
The denominator is odd by the valuation on this pure
position. When $s=0$ use the usual signed odd reciprocal
for $y$.

Here are details of the short rational inequalities
in the \rankfile{checks/octmultipairbudget.py}{verifier}. Record six numbers $i,j,k,l,h,t'$
counting the following contributions away from equality.
\begin{itemize}
\item Pure $v$ or $w$ alone, of squared weight $1/4$,
with $|x|\le1/3$ or $-1\le y\le1/3$, respectively.
The value $x=-1$ on pure $v$ costs too much.
\item Mixed pairs of squared weight $1/8$ with the three
slopes in \eqref{eq:octmultipairbudgetslope}, in order.
At the first two slopes use $|x|\le1/3$. Indeed at
ratio one either sign error at absolute value one costs
too much, and at ratio three $|y|=3$ exceeds the norm bound.
For the interval of slopes take $|y|\le3$.
\item Pure $w$ with $s\ne0$, of squared weight $1/2$
after doubling, with the bounds on $|t/s|$ above.
\end{itemize}
Split larger weights into these units. Thus
$2\max(i,j+2t')+k+l+h\le8$.
For each phase put $A'=\|s-v\|^2$, $T'=\|t\|^2-1$.
For coefficients $a,b,n$ minimize
\[
                   a d+b A'+\mu e_k+n T'
\]
by summing individual lower bounds. For example, the
mixed contribution is
\[
    \tfrac18\big(a(1-x)+b(1-x)^2+\mu(1-y)+n(y^2-1)\big).
\]
The interval of slopes gives triangles. Check their
edges and any interior minimum. In the last family
use $|y|\le3/2$ and the endpoints for $|t/s|$ in the
interval case, since the only dependence on the ratio
is through $b y^2/|t/s|^2$.
Only nine count vectors survive the single phase tests
with $a=1-m,b=3m/4$ and $m,n\ge0$. For two phases
use coefficients $(a,b,n)$ and $(1-m-a,3m/4-b,n')$
with $m,n,n'\ge0$, testing both orders.
The sum is again a lower bound on
\eqref{eq:octmultipairbudget} since $d,A'$ agree.
The four single and six joint choices in the \rankfile{checks/octmultipairbudget.py}{verifier},
at scale $10^4$, give the indicated list.
\end{proof}
\section{One mixed pair on each high phase}
\label{sec:octmultipairmatched}

Use the first three profiles and the notation of
Proposition~\ref{prop:octmultipairbudget}. Suppose
$U_2$ and hence $U_3$ are nonintegral. We continue to use
$C=S_2$, and write $F=P_{\mathcal B} S_*$ for the odd
Weyl product followed by restriction to the geometric
vacuum block at two. Put $c=\mathrm i/\sqrt3$.

\begin{proposition}\label{prop:octmultipairmatched}
Only $BB$ is possible. The two exceptional pairs have
the same $x$ and their values $y_3,y_5$ satisfy
\[
  x>0,\qquad 0<y_k<1,\qquad
  \frac{19}{11}\le\frac{y_k}{x}<\sqrt3,\qquad
  x\equiv y_k\equiv5\pmod8 .
\]
\end{proposition}

\subsection{Congruences and the primitive error column}

The vacuum entries of $F G_2,F G_3$ and $F(D_2+D_3)$
are, respectively,
\[
 -\ell_8,\qquad c\ell_{24},\qquad
  \tfrac12(1-d-1/3+u+c(e_5-e_3)).
\]
Indeed apply $C$ to both arguments of each pairing and
use \eqref{eq:mfoentry}, as in
Section~\ref{sec:octmultipairbalanced}. All three
entries are integral at two. Since $(1+c)/2$ generates
the unramified quadratic ring at two, we obtain
\begin{equation}\label{eq:pairedhigh}
 d+u,\ e_3+e_5\in2\Z_2,\qquad
       2d,\ 2e_k,\ e_k-d\in\Z_2 .
\end{equation}
For instance, adding the first two entries to the last,
with the first sign chosen suitably, gives
$1-d+c(1-e_3)$.

Use the error column
\[
 J=c^{-1}F G_3-D_3=2P(E_3+E_5)J
\]
as in \eqref{eq:octmultipairtransport}. Here $P$ selects
dyadic twist one and $E_k$ selects indices $k,k+8$
after applying $C$. We have $C J=-\mathrm i\sqrt2
(\epsilon_k t-w)$ on the primitive positions in the
block. In particular $J$ cannot be integral at two
since $D_3$ is not. In the table, a single pure
exception on a phase has
\[
             2P E_k J\in (y-1)\Z_2^{\mathcal B}/8
\]
if there are no other exceptions there. The same
assertion applies to its contribution when it is
distinguished by the ratio $y$ and the pure type.
This is the calculation with the two translates in
Section~\ref{sec:octmultipairtransport}.

Likewise a mixed pair distinguished by its ratios on
its phase contributes
\begin{equation}\label{eq:pairedhighmix}
                   \frac{y-1}{16} R_k
\end{equation}
with $R_k$ integral at two. To see this, take one
position $T$ of the pair oriented with $v=1/4$.
Its orbit under the dyadic diagonals consists up to
sign of the two positions and their translates
shifted by eight, since the diagonal at $-1$
changes the relative sign. The parameter nine fixes
the position with positive sign. Thus for any $Y$
on $P$,
\[
        32C_{Y,T}=a+b\zeta+c'\zeta^2+d'\zeta^3,
                \qquad \zeta=\zeta_8,
                    \qquad a,b,c',d'\in\Z_2 .
\]
Indeed $v_2(c_T)=-5$ and $C_{Y,T}/c_T$ is integral at
two. In $2P E_k J$ take twice the sum over the four
translates, using the Galois rule of
Lemma~\ref{lem:localcolumns}. For $w=1/4$ at $T$,
this gives $R_k(Y)=-(b+d')$ by the trace of
$-\mathrm i\sqrt2\cdot32\overline{C_{Y,T}}$,
and the opposite sign for $w=-1/4$.
In comparison, using $C D_2=\sqrt2 v$ gives the
column with entry $b-d'$ in place of $R_k(Y)$, after
the same normalization. Thus the two columns agree
modulo two.

\subsection{The rational slopes}

In the interval case of \eqref{eq:octmultipairbudgetslope}
write $|y/x|=B/A$ in lowest terms. Then
\begin{equation}\label{eq:pairedpell}
 3A^2-B^2\in\{2,-6\},\qquad |x|=A/m,\quad
                   |y|=B/m
\end{equation}
for an odd positive integer $m$. Indeed the two
coefficients of the norm-one unit in
Section~\ref{sec:octmultifiveodd} are integral,
so $3A^2-B^2$ divides six. The half-integral
noninteger valuation of $v-\mathrm i w$ forces
$A,B$ odd, and reduction modulo eight gives the
two possibilities. The inverse of $p_T$ is integral,
so $m$ is integral at every odd prime: in
$32\sqrt6\,m/(A\sqrt3\pm B)$ the factor of $m$ is a
unit away from two and three and has valuation zero
or $1/2$ at three. At two compare $p_T$ with $c_T$.

For $3A^2-B^2=2$ the list begins with
$(1,1),(3,5),(11,19),(41,71),(153,265)$.
All terms are given by
\[
       A_n\sqrt3+B_n=(1+\sqrt3)(2+\sqrt3)^n,
                     \qquad n\ge0 ,
\]
as follows also by descent. For the other sign take
$(A,B)=(B_n,3A_n)$. Thus $B/A$ is $1,7$ modulo
eight in the first list and $3,5$ in the second.
The first list gives $1$ modulo eight precisely at
even $n$. At $n=4$ the ratio is one modulo sixteen.

\subsection{Eliminating the shorter lists}

The case $AA$ gives $J=0$. In $AE$ the signed reciprocal
$y$ at the pure exception must be $1/3$ since
$\mu(1-y)/4<.104$. This violates
\eqref{eq:pairedhigh}. In $DD$ we have $d\ge1/12$.
Any $y\ne1$ costs at least $\mu(1-3/5)/8$, too much.
This again gives $J=0$.

In $CC$ the mixed exceptions have total mass $1/4$
at each high phase. The norm bound on $t$ and
$|x|\le3|y|/5$ there give $d\ge1/10$.
We record that on any low phase
\begin{equation}\label{eq:pairedsmall}
                  u+\mu e_k<.004
       \quad\Longrightarrow\quad  t=\epsilon_k w.
\end{equation}
Indeed pure positions must have only the corresponding
global type. For an additional entry the squared
cost, using the doubling and $3/2\le |t/s|\le2$
when both occur, is bounded below by the smaller of
\[
 \tfrac12\min_r\big(3(r-1/3)^2/4+9\mu r^2/8\big),
 \qquad
 \tfrac12\min_r\big(3r^2/16+\mu(1-r)^2/2\big),
\]
both greater than $.004$. A missing corresponding
entry also costs too much. Thus pure $w$ attains its
target by the reciprocal test. At ratio three the
same holds by the squared bound since $y\le3/5$
unless $y=1$. Every mixed pair at the remaining
ratios costs at least
\[
 \tfrac18\min_r\big(3\max(0,5r/9-1/3)^2/4
                         +\mu(1-r)^2/2\big)>.002 .
\]
Only one such pair is possible, of mass $1/8$.
Then $y\le1$ by the norm, and we can replace
$(1-r)^2/2$ by $1-r$ for $r\le1$ in this estimate
by the formula for $e_k$. The new bound exceeds
$.004$. This proves \eqref{eq:pairedsmall} and
excludes $CC$ by transport and $J\ne0$.

\subsection{A pure exception with two mixed pairs}

For $AH$ both exceptional $x$ are one by
$d=0$ and the squared bound. Write $y_1,y_2$ for
the corresponding signed ratios and $a_1,a_2$
for the pure ones. Then
\[
   y_1^2+y_2^2+2a_1^2+2a_2^2\le6,\qquad
   y_1+y_2+2a_1+2a_2>6-8(.104)/\mu .
\]
As $y_i\ge5/3$ by the sign and slope bounds, the
second inequality requires $a_1=a_2=1/3$.
Indeed if $a_1\le1/5$, the left side is at most
$2\sqrt3+2(1/5+1/3)$ by the first inequality.
Consequently $y_1=y_2=5/3$, contrary to
\eqref{eq:pairedhigh}.

For $BG$ denote the two mixed pairs at $G$ by subscripts
$1,2$, and use $a$ for the pure ratio. The equality
of $d$ and of $\|s-v\|^2$ on the two phases gives
$(1-x_1)(1-x_2)=0$. Take $x_1=1$ and $x_2=x$,
the value at $B$. Write $y_B$ for the corresponding
value there. Since $|y_B|\le1$, $d\ge1/20$.
We have
\[
 y_1^2+y_2^2+2a^2\le4,\qquad
 y_B+y_1+y_2+2a>5-8(.104-.05)/\mu .
\]
In particular $y_1\ge5/3$. We need $a=1/3$ since
otherwise the left sum is at most
$1+5/3+\sqrt{4-25/9-2/25}+2/5$ by maximizing under
the norm bound. It follows that
$e_G\ge1/12$ and $d<.0565$, so $x>.548$.
If $y_1\ne5/3$ then $y_1\ge19/11$ by
\eqref{eq:pairedpell}. This would require
$x\le(3/5)\sqrt{4-2/9-(19/11)^2}<.548$,
impossible. Thus $y_1=5/3$ and $y_2\le1$.

By \eqref{eq:pairedhigh}, $y_B\equiv x\bmod8$
and $x$ is a unit. Hence $y_B/x\ge19/11$ and
$d\ge1/19$. This gives $u+\mu e_B<.004$.
At the low phase transporting to $B$ we have
$t=\epsilon_k w$ by \eqref{eq:pairedsmall}.
There $s=-v/3$ at all mixed entries as just proved,
and elsewhere by the reciprocal rule, since any
remaining departure costs at least $1/30$ in $u$
and the squared bound excludes $s/v=-1$.
Thus $u=0$, giving $s=-v/3$ at both low phases.

At the other low phase we have by transport
\[
       1/12\le e_G<.091,\qquad
       \|t-\epsilon_k w\|^2
          =1/6+(1-y_2)^2/8<.168.
\]
An additional $t$ entry at pure $v$ would require
$|t/s|\ge12/7$. Indeed the ratio $3/2$ gives the
wrong valuation since $s/v=-1/3$, and the next
positive odd rational part of a norm-one unit is
at least $97$. The two such entries would cost
at least $(4/7)^2/2$ in squared norm, in addition to
$e_G^2$ on the support of $w$, a contradiction.
Now $y\le1$ everywhere on $w$, by the reciprocal
test on pure entries and the ratio bound on mixed
entries. Each contribution has weight at least $1/8$
after pairing. Hence the squared error is at most
$8 e_G^2$, impossible.

\subsection{Separating the odd factor at three}

For $AF,FF$ consider a phase with letter $F$.
Write $x,y$ for its mixed ratios and $a$ for its
pure ratio. The norm and the loss give
\[
              y^2+2a^2\le3,\qquad
                  e_F=(3-y-2a)/8.
\]
In particular $y>0$ and $x=1-8d>0$.
On the odd twist-one space of type three at this phase,
compress the odd Weyl factors separately. Let $R$ be the
compression at three multiplied by
$-\epsilon_k\mathrm i\sqrt3$ and $A'$ the product
of those at
$\ell>3$. These commute and are self-adjoint, with
spectra in $[-1,1]$ and $[-1/5,1]$, respectively,
by the odd bounds used in \eqref{eq:mbrays}.
The signed global column on this phase is the
restriction of $R A'w$ to $\mathcal B$.

Use unit vectors $X,Z$ in the directions of the
mixed pair and the pure exception in $w$,
respectively. Thus the corresponding part of
$\sqrt8\,w$ is $b=X+\sqrt2 Z$. Both vectors have the
required odd type. Indeed the odd diagonals preserve
the absolute entries and ratios, and the exception
types distinguish them. The diagonal at three
of parameter $-1$ exchanges the two mixed positions.
Every remaining position of $w$ has $v_3(p_T)=-1/2$
and $p_T$ a unit at all larger primes.
By Lemmas~\ref{lem:octmultithreeblock}
and~\ref{lem:localinertia}, $A'$ fixes the remaining
part and $R$ preserves its support within odd type
three. It follows that
\begin{equation}\label{eq:pairedcompression}
             \langle X,RA'b\rangle=y,\qquad
             \langle Z,RA'b\rangle=\sqrt2 a .
\end{equation}
Here and below the diagonal at three of parameter four
fixes each exceptional position with positive sign,
by its order and the support sizes. Thus the
$S_3$ columns there are Eisenstein by
Lemma~\ref{lem:localcolumns}, allowing powers of three
in the denominator.

\smallskip\noindent\emph{Case $AF$.}
Here $x=1$, so $y=B_n/A_n$ since $y^2<3$.
Write $M=A_n$. We have $n\ge1$ and
$y+2a\equiv3\bmod16$ by \eqref{eq:pairedhigh}.
Hence $n$ is even. At $n=4$, $y\equiv1\bmod16$,
so $a\equiv1\bmod8$. Both contributions to $J$ are
integral by the formulas above, impossible.

Write $j=v_3(M)$. Then
\[
             z=\langle X,Rb\rangle\in3^{-j}\Z.
\]
Indeed each mixed position $T$ has
$v_3(p_T)=-j-1/2$ by \eqref{eq:pairedpell}.
Its row of $S_3$ has at most that denominator by
the character argument of
Lemma~\ref{lem:octmultithreeblock}. In the pairing
with $X$, the factor $1/2$ for the two positions
cancels since $S_3$ commutes with the signed exchange
and $b$ has negative sign. Thus the result is
rational, integral away from three, and multiplication
by $\sqrt{-3}$ gives the stated denominator.

Now $|z|\le\sqrt3$ and
\[
 |z-y|^2\le\|(I-A')b\|^2
    \le\tfrac32(3-\|A'b\|^2)
    \le\tfrac32(3-y^2)=3/M^2 .
\]
In particular $\sqrt3-z<3/M$ since $M\ge11$.
But $3-z^2\ge3^{-2j}$ gives
$M<6\sqrt3\cdot 3^{2j}$.
For $n=2$ we have $M=11,j=0$, already impossible.
For $n\ge6$, $3^j\le2n+1$.
Indeed
\[
 2^{n+1}\sqrt3 A_n
      =(1+\sqrt3)^{2n+1}-(1-\sqrt3)^{2n+1}.
\]
Taking the first cube increases the valuation of the
difference from $1/2$ to $3/2$, and each subsequent
cube increases it by one by the binomial formula.
Powers prime to three leave it unchanged.
But $A_6=2131>11\cdot13^2$ and
$A_{n+1}>2A_n$, giving the contradiction.

\smallskip\noindent\emph{Case $FF$.}
Both values of $a$ must be $1/3$.
Indeed if either is at most $1/5$, the sum of the
two $y+2a$ is at most
$\sqrt{3-2/25}+2/5+5/3+2/3$ by the norm bound,
too small by \eqref{eq:octmultipairbudget}.
On one of the two phases we have
$y\ge7/3-4(.104)/\mu>1.60$.
At its pure exception $v_3(p_T)=-3/2$, so
\[
          \langle Z,RZ\rangle=j/3,\qquad
          \langle X,RZ\rangle=\sqrt2\,l/3
                \qquad(j,l\in\Z)
\]
by the same character calculation.
Here $A'Z=Z$ by Lemma~\ref{lem:localinertia}.
By \eqref{eq:pairedcompression} we have
$j+l=1$ and $j^2+2l^2\le9$.
If $l\le1$, the first entry in
\eqref{eq:pairedcompression} satisfies
\[
        y\le 2l/3+\sqrt{1-2l^2/9}<1.60 ,
\]
by projecting $RX$ away from $Z$.
Thus $l=2$ and $j=-1$. The norm of $RZ$ is
exhausted on the two vectors and $R^2Z=Z$.
As $A'$ commutes with $R$, it fixes $X$ as well.
We obtain $\langle X,RX\rangle=1/3$ and $y=5/3$.

By \eqref{eq:pairedhigh} on this phase,
$y-x\equiv4/3\bmod8$ and $x$ is a unit.
Thus $y/x\equiv5\bmod8$, requiring the second list
in \eqref{eq:pairedpell}. There $3A^2-B^2=-6$,
whereas $y=5/3$ requires $5\mid B$, impossible
modulo five.

\subsection{The two remaining mixed pairs}

Only $BB$ remains, with common $x=1-8d>0$
and $|y_k|\le1$. By \eqref{eq:pairedhigh},
$x\equiv1\bmod4$ and $y_k\equiv x\bmod8$.
We have $d\ge1/20$ by the slope bound, so $y_k>0$
by \eqref{eq:octmultipairbudget}.
This gives the asserted bounds on $y_k/x$.
Also $y_3+y_5\equiv2\bmod16$.
If one $y_k$ equals one, \eqref{eq:pairedhighmix}
makes $J$ integral, impossible.

Finally $R_3\equiv R_5\bmod2$.
Indeed use the symmetric columns with entries
$b-d'$ from the proof of \eqref{eq:pairedhighmix}.
They agree by applying Lemma~\ref{lem:octmultipairtransport}
to $F D_2-D_2$ with sign $+1$:
the two projections $P E_3,P E_5$ agree there,
and the common scalar $x-1$ is nonzero.
Thus $x\equiv1\bmod8$ would again give integral
$J$ by \eqref{eq:pairedhighmix}. This leaves
$x\equiv5\bmod8$ and proves the proposition.%

\section{A minimum transported between the low phases}
\label{sec:octmultipairminimum}

\begin{proposition}\label{prop:octmultipairminimum}
On all $336$ lifts of the first three profiles in
Section~\ref{sec:octmultipairbudget}, both $U_2$ and
$U_3$ are integral.
\end{proposition}

\begin{proof}
Suppose otherwise. By
Proposition~\ref{prop:octmultipairmatched} the
exceptional positions on the high phases give
$BB$. Put $\delta=\max(1-y_3,1-y_5)$.
Since $x\le(11/19)(1-\delta)$ and $y_k<\sqrt3 x$
on these two pairs,
\[
 u<.104-\frac{1-x}{8}-.57\frac{2-y_3-y_5}{8}
                       <.052-.21\delta .
\]
In the last inequality use $11\sqrt3/19<1.003$.
In particular $\delta<1/4$. On each low phase write
$r=-s/v$ on the support of $v$, and as before write
$y=\epsilon_k t/w$ on that of $w$. Both the inner
product and the squared norm transport in the latter
mode, so on each low phase
\begin{equation}\label{eq:pairedminimum}
 0<e_k\le\delta/8,\qquad
            \|t-\epsilon_k w\|^2=8e_k^2 .
\end{equation}
In particular $|1-y|\le\delta$, by the minimum
squared weight $1/8$ after pairing.

\subsection{Pure and mixed entries on a low phase}

Every pure $w$ position has $s=0$ and $y=1$.
Indeed, if $s\ne0$, then $|s|\ge |t|/2$ and we
would pay at least $(3/8)(3/8)^2>.052$ in $u$
by doubling. Use the signed odd reciprocal test.

Every pure $v$ position has $t=0$. Otherwise there
are at least two such entries with $|r|\le\delta/3$,
by \eqref{eq:pairedminimum} and
$|t/s|\ge3/2$ when $s\ne0$. Their squared $v$-mass
is at least $1/2$. Write $b=(1-\delta)/3$.
We get $u\ge3b^2/8$ by the squared bound, so
$\delta<.08$. Moreover $1/3-r$ has weighted mean
$u$ with weights $v^2$. Thus the squared bound and
Cauchy's inequality on the remaining mass give
\[
     u\ge\tfrac38\big(b^2+(b-2u)^2\big)>.052 ,
\]
using $b>.306$ and $b-2u>1/3-.104+(.42-1/3)\delta>.229$.
This proves the assertion. Hence $r\le1/3$ at pure
positions, as the reciprocal one would already
exceed the squared budget.

On the mixed positions $r\ge1/3$ except possibly
for a pair with $r=-1/3,y=1$. Indeed at the two
isolated ratios in \eqref{eq:octmultipairbudgetslope}
the reciprocal test gives $y=1$, and $r=-1$ is
impossible. At the remaining ratios
$|r|>5/12$, so a negative value costs more than
$(3/32)(5/12+1/3)^2>.052$. There can be at most
one negative pair, necessarily of weight $1/8$.

\subsection{Two integral vacuum entries}

Use the operator
$K=C^{-1}\operatorname{diag}(p_Y/c_Y)C$ on
$\mathcal B$, integral at two as in
Section~\ref{sec:octmultipairbalanced}.
Write $m_k$ for the mixed squared mass of $v$ or
$w$ at phase $k$. By
Lemma~\ref{lem:octmultipairselectmasses},
$m_1=m_5$ and $m_3=m_7$. The vacuum entries
of $4KG_2,4KG_3$ are respectively
\[
 \sum_k\kappa_k\left(
      \sum_{\rm pure}v s+c\sum_{\rm mixed}w t\right),\qquad
 \sum_k\epsilon_k\left(
      \sum_{\rm mixed}v s+c\sum_{\rm pure}w t\right),
\]
where $k=1,3,5,7$ and $c=\mathrm i/\sqrt3$.
Indeed in the first expression the ratio
$(v+\mathrm i w)/(v-\mathrm i w)$ is one at pure
$v$ and $\mathrm i w/v$ on mixed positions. Use
the same ratio in the second expression and cancel
the cross terms by the odd diagonal at three.

The coefficients of $c$ are
$2(m_5-m_3)$ and $4-2(m_3+m_5)$ respectively,
since on pure $w$ we have $t=\epsilon_k w$.
They belong to $2\Z_2$ by the unramified quadratic
basis used in \eqref{eq:pairedhigh}. As $m_3,m_5$
are positive multiples of $1/4$, they are equal,
and their common value $m$ is $1/2$ or one.

Suppose $m=1/2$. Write $R_k=\sum_{\rm pure} v^2 r$
on the low phases. In the second expression above
the high mixed sums cancel. The total low sums
$\sum v s$ agree and hence the difference of the two
mixed sums is $R_1-R_7$. Consequently
\begin{equation}\label{eq:pairedpure}
           R_1+R_7\equiv-1,\qquad
           R_1-R_7\equiv2\pmod4 .
\end{equation}
In particular $2R_k\equiv1\bmod4$ at each low phase.
Thus some pure position there has $r\ne1/3$.

\subsection{Excluding a negative mixed ratio}

If the negative pair occurs at $m=1/2$, the pure
position just found has weight $1/4$ and $r\le1/5$.
Only the other mixed pairs, of total weight $3/8$,
can give $1/3-r<0$. Therefore
\[
 u\ge\tfrac34\left(
   \tfrac1{18}+\tfrac1{225}
       +\frac{(1/12+1/30-u)^2}{3/8}\right)>.052 ,
\]
again by Cauchy's inequality.

If $m=1$ the negative pair is necessary, since otherwise
$r\ge1/3$ with strict inequality somewhere by
\eqref{eq:pairedminimum}. Then $u\ge1/24$ and
$\delta<.05$. There is at least one pair with
$y\ne1$. Every mixed position with $r>1/3$ now has
$r\ge5(.95)/9$, and the sum of $v^2(r-1/3)$ over
these positions is $1/12-u\le1/24$. Thus there is
only one such pair, of weight $1/8$. Its ratio $y$
equals the ratio on the corresponding high pair by
transport. We get $u=(1-r)/8$, so
$r\equiv 2-x\equiv5\bmod8$ by \eqref{eq:pairedhigh}.
By \eqref{eq:pairedpell} and $y\equiv5\bmod8$ we have
$y/r\ge19/11$. This implies $u\ge1/19>.052$.

\subsection{The minimum}

We are left with $m=1/2$ and $r\ge1/3$ on all mixed
positions. On each low phase the mixed entries have
absolute value $1/4$. Indeed a pair of halves would
exhaust the mixed mass and give
$\|t-\epsilon_k w\|^2=2e_k^2$, contrary to
\eqref{eq:pairedminimum}. The pure entries have
absolute value $1/2$ by their total mass.

Use Proposition~\ref{prop:octmultipairmove}.
Set $J'=C M_{\lambda^2} C^{-1}$ and take
\[
       X=\sqrt2\big(x_k(D_2)+\mathrm i x_k(D_3)\big)
\]
at $k=1$ or $7$. Its entries are $2(v+w)$ on $k$
and $-2(v+w)$ on $k+8$, so are $0,\pm1$.
Thus $J'X$ is integral of the same
norm and is congruent modulo two to a permutation of
$X$. Here the permutation preserves $|c_T|$ and
$\lambda_T$ by Lemma~\ref{lem:octmultipairselectmasses}. Hence it preserves
$|X_T|$ since these data determine $|v+w|$ on
the two phases, and it preserves the pair of
phases. Thus $|J'X|=|X|$ entrywise.
It follows that
\[
               X'=\tfrac12(I+J')X
\]
is obtained by retaining some positions of $X$.

Pair $X'$ with $x_k(D_2)$ and $x_k(FD_2)$.
After applying $C^{-1}$ the operator on $X$ selects
precisely the pure positions of the primitive support.
By \eqref{eq:quartertwotransport} with the partners of
Lemma~\ref{lem:octmultipairtransport}, the first mode
goes to $k'=8-k$ and the second to $4-k$ modulo eight.
The latter therefore contributes zero to both pairings.
Comparing before and after this transport gives
\[
  \frac12\sum_{\rm retained}v(v+w)=\frac12,\qquad
  \frac12\sum_{\rm retained}v(v+w)r=R_{k'} .
\]
The sums use both phases $k,k+8$, counting zero for
$v=0$. Indeed $s$ vanishes there. The factor $1/2$
averages the two phases, which have identical sums
on the transported pure positions.

All the weights $v(v+w)/2$ are nonnegative.
The pure $v$ entries alone have total weight $1/2$
and the smallest values of $r$. Hence $R_{k'}\ge R_k$.
Interchange the two low phases to get equality,
contradicting \eqref{eq:pairedpure}.
\end{proof}
\section{The two angular bounds and the local denominator}
\label{sec:octmultipairhigh}

Continue with the pair $(2,3)$ in
Section~\ref{sec:octmultipairbudget}. Use $D'$ for the
signed diagonal at five inducing $\sigma_4$ on $K$,
as in Section~\ref{sec:octmultifixedphase}.

\begin{lemma}\label{lem:octmultipairhigh}
On each of the first three profiles, $D'$ fixes
pointwise either all high or all low primitive positions
of the geometric vacuum block at two.
\end{lemma}
\begin{proof}
The columns $v,w,s,t$ on these positions are fixed by
$D'$, since both modes have positive sign at four.
At every position $v,w$ do not vanish together. Also
\[
              8\sqrt2\,p_T=s+t/\sqrt3 .
\]
In particular the positions with exact high entries
$s=v,t=\epsilon_k w$ are fixed, since $p_T$ is a unit
at five and Lemma~\ref{lem:localinertia} applies.
The same conclusion holds on a low phase with
$s=-v/3,t=\epsilon_k w$. For instance the relevant
norms at mixed positions, after a dyadic factor, are
$1-1/3$ and $1/9-1/3$.

Use Proposition~\ref{prop:octmultipairbudget}. At a high
phase a single pure exception is fixed, and a single
mixed pair with prescribed ratios is fixed pointwise
since the relative signs differ. In $BG$ the mixed
pairs at $G$ have different $x$. Indeed equality of
$d$ and of $\|s-v\|^2$ on the two phases forces
their two $x$ values to be one and the $x$ value
at $B$, the latter at most $3/5$ by the norm of $t$.
Thus only $AH,CC$ need further consideration.

For $AH$, the inequalities in
Section~\ref{sec:octmultipairmatched} require the
pure exceptional ratios $1/3$ and the two mixed
ratios $(1,5/3)$, using only the budget, the norm
and the rational slopes. Again all $p_T$ are units
at five. For $CC$ the same section gives $d\ge1/10$,
so $u+\mu e_k<.004$ on each low phase. By
\eqref{eq:pairedsmall} we have $t=\epsilon_k w$
there. As in the argument for $BG$, this gives
$s=-v/3$ as well. Indeed the proof of
\eqref{eq:pairedsmall} gives this on mixed positions,
and elsewhere any departure from $-1/3$ on a pure
$v$ position costs at least $1/30$ in $u$ by the
reciprocal rule and the squared bound. This proves
the lemma.
\end{proof}

\begin{proposition}\label{prop:octmultipairhigh}
Of the $444$ lifts at $(2,3)$ in
Section~\ref{sec:octmultipairbudget}, at most $144$
can occur, on four projections and two orders.
They comprise the $108$ set aside and $36$ with
$32(b_{12},b_{60},r,v)=(8,8,-10,28)$ or $(8,8,-10,32)$,
with counts $24,12$ respectively.

On these $36$ the support of $U_2$ consists of eight
positions disjoint from $U_3$, with absolute entries
one. It has one group of eight, or two groups of four
with stabilizer image generated by $7$. On orienting
each position $Y$ by $U_2(Y)=1$, there is a choice
of representatives with $n=8$ and
\[
  (x_{12},x_{60},x_8,x_{40},x_{24},x_{120},x_5)
                 =(0,0,0,0,0,-32,-8).
\]
In addition $G_2$ vanishes throughout this support.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipairhigh.cc}{\nolinkurl{checks/octmultipairhigh.cc}} on the
output of Section~\ref{sec:octmultipairtrace},
keeping the pair $(2,3)$. On the first three profiles
the supports are integral by
Proposition~\ref{prop:octmultipairminimum}.
Repeat Sections~\ref{sec:octmultipairwhole}
and~\ref{sec:octmultipairmixed} for the support of
$U_2$, using the two lists of group types as there.
Restore $z,u$ on this support with the Gram and
adjoint tests at two and four in
Section~\ref{sec:octmultipairjoint}.
Counting with the lifts, the two options of the
statement occur $36$ times each. On all these options the same restoration
gives $z_8=0$ in conductor notation at every
representative, giving the assertion about $G_2$.
The remaining
$19404$ options have two groups of four with
$n=4$, stabilizer image generated by $6$,
and $x_8$ equal to $16,-16$ respectively.
Again $U_2$ is one in the chosen orientations
and $U_3$ vanishes here.

These last groups are distinct actual orbits as the
oriented $x_8$ is constant on each orbit.
For a representative $Y$ of the first group take
$D_5$ at dyadic parameter five.
As in Lemma~\ref{lem:octmultipairedshift},
\[
   (D')^2e_Y=e_Y,\qquad D_5D'e_Y=-e_Y .
\]
Thus $(I-D')e_Y$ is fixed by $D_5$ and the upper
unipotents at two. It is fixed by $V$ as well.
Otherwise the shift by four in that lemma would
force primitive movement of $D'$ both at a high
and at a low phase, contrary to
Lemma~\ref{lem:octmultipairhigh}.

Apply the last argument of
Lemma~\ref{lem:octmultifixedphase} to
$f(Z)=C_{Z,A_h}/c_Z$ on the block. With
$C_g=128 C_{Y,A_g}$ this requires
\[
              C_h/C_0\equiv C_{h+4}/C_4\pmod8
                        \qquad(h=1,2,4)
\]
using binary addition. The \rankfile{checks/octmultipairhigh.cc}{verifier} cancels a common
factor two and checks that the congruences fail on
each of the fifteen possible first local rows.
This proves the proposition.
\end{proof}

\begin{corollary}\label{cor:octmultipairhigh}
There are at most $372$ signed lifts on $7$
projections for $5$ orders and $5$ lattices $E$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:octmultipairhigh}
to the first pair of Corollary~\ref{cor:octmultiquarterclose}.
With the two lists at $(2,7)$ this gives $144+180+48=372$.
The counts of the images are taken on this union.
\end{proof}
\section{Eight positions of valuation two}
\label{sec:octmultipairfinaleight}

Use the notation of Proposition~\ref{prop:octmultipairhigh}
on its $36$ exceptional lifts, writing $A$ for the
eight positions on $U_2$ in their chosen orientations.
Thus $v_2(c_Y)=-5$ on $A$. Put $\zeta=\zeta_8$ and use
$P_8$ to retain even powers of $\zeta_{16}$.

\begin{lemma}\label{lem:octmultipairfinaleight}
For any primitive position $T$ of the block put
$f(Y)=C_{Y,T}/c_Y$ there. Then $v_2(P_8 f)\ge3/2$ on
$A$, with equality either everywhere or nowhere on $A$.
\end{lemma}
\begin{proof}
The two local entries at $T$ give
\[
   8\sqrt2\,C_{T,A_g}=\chi_2(g)v_T-\mathrm i\chi_3(g)w_T .
\]
Thus $v_2(f)\ge2$ on induction. In particular $f$ is
even on $A$ by Lemma~\ref{lem:octmulticoordinate}.
As in Section~\ref{sec:octmultiquarterlocal}, use integral
coordinates on the dyadic cyclotomic field.
Write
\[
          P_8(f/2)=a+b\zeta+c\zeta^2+d\zeta^3 .
\]
We claim
\begin{equation}\label{eq:finaleight}
      \sum_{Y\in A}u(Y)^2\equiv0
            \begin{cases}
              \pmod{16},&u=a+c\text{ or }b+d,\\
              \pmod8,&u=a+b .
            \end{cases}
\end{equation}
Indeed $V\operatorname{diag}(4u^2)V$
is integral by the coordinate lemma. For the first
two coordinates this matrix is congruent to
$\operatorname{diag}(4u^2)$ modulo two, by the proof of
Lemma~\ref{lem:octmultifourthpower}. The coordinates
of the square at powers zero and four of $\zeta_{16}$
detect those two linear forms modulo two.
Pair with $e_0,e_0+e_{A_1}$ as in
Lemma~\ref{lem:octmultipairwhole}. After clearing
denominators the contribution on induction is
$16u(A_0)^2+2\sum_{g\in H}u(A_g)^2$ for
$H=\ker\chi_1$. This vanishes modulo sixteen.
Indeed the four $u(A_g)$ are even and agree modulo
four since $128c_{A_g}\equiv1\bmod2$ and the
numerators agree up to sign on $H$.

The dyadic diagonals of parameters $-1,5$ act by
Galois on $f$. On $A$ their orbits have size four
or eight, as the binary subgroup generated by $1,2$
meets the stabilizer image trivially. The values of
$P_8 f$ thus occur in two lists of four conjugates
with multiplicity. For the first two forms the
squares on a list are $(a\pm c)^2$ taken twice each,
or $(b+d)^2$ taken four times, respectively.
They have constant parity. If all eight are odd,
the sum of squares is eight modulo sixteen.
If just one list is odd, the sum is four modulo eight.
Thus $a+c,b+d$ are even everywhere, proving the
valuation bound by squaring modulo two.

Now the squares of $a+b$ on a list sum to
$4a^2+2b^2+2d^2$, which is zero or four modulo
eight according as $a+b$ is even or odd. The two
lists must have the same parity by \eqref{eq:finaleight}.
This distinguishes strict inequality from equality
in the valuation bound, by reduction modulo
$(1-\zeta)^3$.
\end{proof}

\begin{proposition}\label{prop:octmultipairfinaleight}
Only the $108$ lifts of the last profile of
Section~\ref{sec:octmultipairbudget} need be considered
at $(2,3)$.
\end{proposition}
\begin{proof}
Fix a primitive position $T$ of a high phase with $v_T\ne0$.
In the orientations on $A$ put
\[
              X_T(Y)=8\sqrt2\, C_{T,Y}/v_T .
\]
Its average on $A$ is $-1$, since $C U_2=T_2^8 C W_2$.
Under the dyadic diagonals the entries transform by
Galois, as the factor $\sqrt2$ absorbs the orientation
sign $\chi_2$. The average on any dyadic orbit is the
rational coefficient of $P_8 X_T$ in the basis
$1,\zeta,\zeta^2,\zeta^3$. Indeed it is the normalized
trace on the field of sixteenth roots. Since
$c_Y\in\Q(\zeta)$ on $A$, the lemma gives
\[
            v_2(P_8 X_T)\ \ge\ -v_2(v_T)
\]
with equality everywhere or nowhere.
For $|v_T|=1/4$ each orbit average would be divisible by
four at two, impossible since the orbits have size
at least four. This rules out the mixed exceptions of
Proposition~\ref{prop:octmultipairbudget}.
In particular $s_T=v_T$ and $t_T=\epsilon_k w_T$ here,
so $D'$ fixes $T$ as in the proof of
Lemma~\ref{lem:octmultipairhigh}.

Suppose $|v_T|=1/2$. The average on every dyadic orbit
is even. Thus there have to be two such orbits with
different averages. Since $D'$ preserves $X_T$ and
commutes with the dyadic diagonals, it preserves
each orbit. Its action on each is that of the dyadic
parameter $-5$ on the underlying positions. Indeed
the product with a suitable dyadic diagonal fixes
the position, so the sum of their binary images
must be $7$ by Proposition~\ref{prop:octmultipairhigh}.
The required dyadic binary index $3$ determines
the permutation, since the dyadic orbit has size four.

Consequently $X_T(Y)$ is fixed by the Galois action
at $-5$, hence belongs to $\Q(\sqrt{-2})$.
Write $X_T(Y)/2=a'+b'\sqrt{-2}$ with
$a',b'\in\Z_2$. The parity of $a'$ is constant over
both orbits, by the equality assertion of the lemma.
The two orbit averages $2a'$ agree modulo four,
contrary to their mean being $-1$.

Thus on each high phase there is a unique position
$T$ with $v_T\ne0$, where $|v_T|=1$ and $w_T=0$.
Here $p_T=c_T$ is a unit at every odd prime, so the
odd local groups fix $T$ and $X_T(Y)=S_{T,Y}/p_T$.
These character values are nonunits at two, by reduction
on the vacuum block since $d_Y$ is a nonunit.
They are rational. Indeed the diagonal at $-1$ at
two fixes $T$ by uniqueness and the sign of the column.
The dyadic diagonal at nine does likewise. Hence
$X_T(Y)\in\Q(\sqrt2)$. On any actual orbit in $A$
the oriented entries are its Galois conjugates with
equal multiplicities, since the odd groups fix $T$.
Thus even if the field were quadratic the average
on that orbit would be even, by the nonunit property.
A single orbit is therefore impossible. There remain
two actual orbits of size four, and on each an element
fixing a position up to sign above binary $7$ acts
nontrivially on $\sqrt2$. This proves rationality
in the remaining case and hence each value is even.

Finally $D_2-G_2$ has transform supported on the
four positions just found, with entries $2\sqrt2 v_T$.
Thus for any $Y\in A$
\[
       (D_2-G_2)_Y=\tfrac14\sum_T X_T(Y).
\]
The entries on opposite phases agree by Galois at
five in the dyadic factor, since the values are rational.
The two sums grouped modulo eight agree as well,
by the transport of $D_2$ at $3,5$ in
Lemma~\ref{lem:octmultipairtransport}, since $Y$
has dyadic twist one. The mean is therefore even.
But its value is $-1$ by
Proposition~\ref{prop:octmultipairhigh}, a contradiction.
\end{proof}

\begin{corollary}\label{cor:octmultipairfinaleight}
There are at most $336$ signed lifts on $5$
projections for $5$ orders and $5$ lattices $E$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:octmultipairfinaleight},
only the last profile at $(2,3)$ in
Corollary~\ref{cor:octmultipairhigh} is possible for this pair.
Together the three lists have $108+180+48=336$ lifts.
The counts of the images are taken on this union.
\end{proof}
\section{A denominator forced by the angular bound}
\label{sec:octmultipairforced}

Consider the $180$ lifts of
Proposition~\ref{prop:octmultipairtrace} with pair $(2,7)$
and $Y_{120}=0$. They all have
\[
          32(b_{12},b_{60},r,v)=(8,24,-10,32).
\]
Indeed one can read the profile on the projections alone.
In the numbering of \rankfile{checks/octmultisplit.py}{\nolinkurl{checks/octmultisplit.py}},
the projections are $7848$ and $8098$, with $72$ and $108$
lifts, respectively. The profile occupies entries
$13,14,9,10$ of the seventeen projected coordinates on
division by $2048$.

\begin{lemma}\label{lem:octmultipairforced}
After ordering the two discrepancies, we have
\[
     m_1=3,\qquad m_2\equiv7\pmod8,\qquad
                     m_2\ge7\quad\text{or}\quad m_2\le-49 .
\]
In particular the two corresponding positions on the
high phase have different valuations of $p_T$ at some
odd prime.
\end{lemma}

\begin{proof}
Order the denominators by residues $3,7$ modulo eight as
in Proposition~\ref{prop:octmultipairdefects}.
By \eqref{eq:octmultipairdefsum} and the second bound in
Section~\ref{sec:octmultipairtransport},
\[
       1/m_1+1/m_2=8\ell_{120}-6>.312 .
\]
Both denominators have absolute value at least three.
Unless $m_1=3$ the left side is at most $1/11+1/7$.
Now $1/m_2>-.064/3$ gives the stated alternatives.
Finally $|p_T|=1/(16\sqrt{30}\,|m_i|)$ at these positions,
and the two absolute denominators are distinct.
\end{proof}

\subsection{A common estimate for the six nonconstant even conductors}

Use binary subscripts $i=1,5,2,6,3,7$ in order of
conductors $d_i=12,60,8,40,24,120$. Write
\[
  P_i=\widehat p_i,\qquad F_i=S W_i,\qquad
  \delta_i=P_i+\mu_i/\sqrt{d_i},\qquad
  (\mu_i)_i=(3/4,1/4,1/3,1,1,1/2).
\]
Let $P$ be the projection to full twist one.
For $i=1,5$ put $U_i=CT_2^4 C^{-1} W_i$ and for
$i=2,7$ retain $U_i=V W_i$. Set $L_i=(W_i+U_i)/2$
for these four indices and $L_i=W_i$ for $i=3,6$.
Finally let $X=\sqrt8\,P C W_2$.

\begin{lemma}\label{lem:octmultipairforcedangle}
Each $\delta_i$ is nonnegative, and
\[
   \sum_i\delta_i
       <.009070-\frac{1/7-1/m_2}{8\sqrt{120}} .
\]
Moreover
\[
 \left\|P F_2+\frac{2L_2-X}{3\sqrt8}\right\|^2
      \le \tfrac43\sqrt8\,\delta_2,\qquad
 \left\|P F_i+L_i/\sqrt{d_i}\right\|^2
      \le16\delta_i/\sqrt{d_i}\quad(i\ne2).
\]
\end{lemma}

\begin{proof}
For the individual lower bounds use the first levels in
Section~\ref{sec:octmultianglesgram}, noting that $X_8=0$.
At conductor five the sum of the two means is bounded
below by $-21/(16\sqrt5)$, as in
Section~\ref{sec:octmultiquarternear}. At conductors
$12,60,8$ the lower bounds on $\widehat y$ are
$-1/(2\sqrt{12}),-3/(2\sqrt{60}),-2/(3\sqrt8)$,
respectively. At $40,24$ it is zero, while
$\ell_{120}=17/21-(1/7-1/m_2)/8$.
Thus using inversion at the vacuum as in that section gives
\[
 \sum_i\delta_i<
  -2+2\cdot10^{-9}+\frac{21}{16\sqrt5}
  +\frac{5}{4\sqrt{12}}+\frac{7}{4\sqrt{60}}
  +\frac1{\sqrt8}+\frac1{\sqrt{40}}+\frac1{\sqrt{24}}
  +\frac{1/2+\ell_{120}}{\sqrt{120}} .
\]
This gives the claimed estimate.
The $L_i$ are the first-level projections.
For $i\ne2$ apply $(1+x)^2\le2(1+x)$ to the
normalized first-level operator, as in
Section~\ref{sec:octmultiquarternear}. For $i=2$
the two signs have equal weights $1/4$ and the odd
operator has spectrum in $[-1/3,1]$. Subtract the
corresponding lower endpoints $-1/3,-1$ on the two
signs and apply $x^2\le4x/3$ to the differences, as
in Lemma~\ref{lem:octmultiquarterrealcost}.
\end{proof}
\section{Equal squared masses in every block at three}
\label{sec:octmultipaircontact}

Use all $228$ lifts at $(2,7)$ of
Proposition~\ref{prop:octmultipairtrace}. Write
$G=G_2$ and $R$ for $S_3$ compressed to $T_3=1$.

\begin{proposition}\label{prop:octmultipaircontact}
For each geometric block $B$ at three we have
\[
              \sum_{Y\in B}D_2(Y)^2=\sum_{Y\in B}G(Y)^2 .
\]
The support of $G$ meets induction at three.
For the $180$ lifts with $Y_{120}=0$ the support of
$U_2$ also meets induction at three.
\end{proposition}
\begin{proof}
Repeat Section~\ref{sec:octmultisevenlow} using
Proposition~\ref{prop:octmultipairdefects}.
The odd groups fix $D_2-G$ since its dyadic Weyl image
uses the high phases of $v$. All groups at primes
greater than three fix $D_2+G$. On its image we have
$s=-v/3$, so the expectation of $S_3$ is the lower
endpoint $-1/3$ on this diagonal type. Thus
\[
        R(D_2-G)=D_2-G,\qquad R(D_2+G)=-(D_2+G)/3 .
\]
Restriction to a block preserves both equations and
the action of the local diagonal at $-1$. On its
positive space $R$ is self-adjoint. Orthogonality
proves the equality and forces contact for $G$,
since $D_2$ agrees with $W_2$ on induction.

Assume $Y_{120}=0$. The induction test below gives
$g(p_0)/p_0\equiv\chi_2(g)$ at three for all $g$.
If $U_2$ misses induction, project
$R D_2=(D_2-2G)/3$ to the blocks meeting induction.
Since $G$ vanishes on induction we get $(RW_2)_0=1/3$.
In the sum $\sum_g\chi_2(g)(S_3)_{0,A_g}$ the indices
in the vacuum block form a subgroup of the binary group
as in Section~\ref{sec:octmultisevenlow}.
By Lemma~\ref{lem:localentry} the nonzero terms,
multiplied by the global dimension, all have the
same nonzero residue at three. Their number is a power
of two. Thus $v_3(D)=1$, contrary to
Proposition~\ref{prop:octmultithreeone}.
\end{proof}

\subsection{Parity by normalized cubes}

Use the class of a position at three from
Section~\ref{sec:octmultifivecontact}. This records
the parity of $2v_3(p_Y)$ and the cube of the unit
after division by the corresponding power of $\sqrt3$,
reduced modulo three, up to scalar and conjugacy.
It is constant in a geometric block by the proof there.

\begin{lemma}\label{lem:octmultipaircontact}
Suppose $Y_{120}=0$. In every class at three the sum of
$U_2(Y)^2$ is an even integer. Consequently, if the groups
with nonintegral entries have sizes four or eight and all
other groups on $U_2$ have even size, the number of groups
of four with nonintegral entries is even in each class.
\end{lemma}
\begin{proof}
Sum the proposition over all blocks of the given class.
Outside the induction class, that of $\sqrt2$, this gives
$\sum U_2(Y)^2=\sum G(Y)^2$. The right hand side is
even. Indeed $G$ is integral, of binary type two and
its squared entries are constant on signed orbits.
An orbit of odd size would have full stabilizer image
in the binary group. At any of its positions with
$G(Y)\ne0$, the stabilizer signs force
$g(p_Y)=\chi_2(g)p_Y$, so $p_Y$ is a rational multiple
of $\sqrt2$, a contradiction. The full sum of $U_2(Y)^2$
is eight, giving evenness also in the induction class.
For the last assertion use that four equal odd squares
divided by four give an odd integer, and eight give
an even integer.
\end{proof}

Here are the projective tests at three, including a
specialization useful for groups of four. Use
\rankfile{checks/octmultipaircontact.cc}{\nolinkurl{checks/octmultipaircontact.cc}} on the two
tightened lattices of the $180$ lifts, as in
Section~\ref{sec:octmultipairwhole}. In both cases the
$64$ induction choices at sixteen have even square
valuation at three and normalized cube on the $\sqrt2$
line. This implies the ratio assertion used above,
since cubing is injective in the residue fields.

For mask $150$ take $n=n_Y=4,8$ and suppose
$b=128p_Y/2^{n/4}$ satisfies
\[
    b\equiv1\pmod2,\qquad
    v_2(g(b)-b)\ge3/2\quad(g=1,2\text{ in binary notation}).
\]
Use the sections of Section~\ref{sec:octmultisix}
modulo sixteen, multiplying the unit after removal
of $\rho^n$ by $(\rho^4/2)^{n/4}$ to test the conditions
on $b$. For each lattice and each $n$ one obtains
\[
\begin{array}{c|cccc}
 \text{signature up to sign}&\chi_1&\chi_2&\chi_4&\chi_7\\\hline
 \text{class represented by}&\sqrt3&\sqrt3&\sqrt5&\sqrt5\\
 \text{choices}&64&64&64&64
\end{array}
\]
Thus if all the groups of four with nonintegral
entries are of this form, the two pairs of signatures
must each occur an even number of times under the
size assumptions of the lemma.%

\section{The nonzero second coordinate at one hundred twenty}
\label{sec:octmultipairhalf}

\begin{proposition}\label{prop:octmultipairhalf}
The $48$ lifts at $(2,7)$ with $Y_{120}\ne0$ in
Proposition~\ref{prop:octmultipairtrace} are impossible.
\end{proposition}

Here $32(b_{12},b_{60},r,v)=(8,16,-14,28)$,
$X_8=X_{120}=Y_8=0$ and $32|Y_{120}|=8$.
Use the two columns $U_2,U_7$ of
Section~\ref{sec:octmultipairbalanced}. They are supported
off induction at full twist one. Orient a group of size
$s$ with $a=2U_2(Y),\,b=2U_7(Y)$ nonnegative at the
representative. They are integers of the same parity
and some group has both odd by
Proposition~\ref{prop:octmultipairbalanced}.
Write $m$ for the mask as in
Section~\ref{sec:octmultipairwhole} and use $k$ for the
signature index, up to overall sign.

\subsection{The possible groups}

We obtain the following table. Powers indicate repetitions
of groups, which may a priori belong to one actual orbit.
\[
\begin{array}{c|rrrrr}
 &s&m&a&b&k\\\hline
 A&8&254&1&1&7\\
 B_k&4&150&1&1&k\\
 C'&2&20&2&0&4\\
 D'&2&144&0&2&4\\
 E_k&4&150&2&0&k\\
 F'_k&4&150&0&2&k\\
 G'&4&150&2&2&7
\end{array}
\qquad
\begin{array}{c|c}
 \text{list}&k\\ \hline
 C'D'B_k^2 A^2&1,4\\
 C'D'B_k^2 B_7^2 A&1,4\\
 A B_2^2 E_k F'_7&2,7\\
 A B_7^2 E_7 F'_k&2,7\\
 A B_k^2 G'&2,7
\end{array}
\]
On \rankfile{checks/octmultipairhalf.cc}{these lists} $n=4$ throughout, and $x_2(Y)=0$
wherever $U_2(Y)\ne0$, in binary subscripts.
Every self-dual position on the two supports has positive
indicator. Two copies of $A$ are distinct actual orbits.

Here are details of the verification by
\rankfile{checks/octmultipairhalf.cc}{\nolinkurl{checks/octmultipairhalf.cc}}. Use the calculation of
Section~\ref{sec:octmultipairwhole}, replacing its $a,b$ by
$a/2,b/2$. The proof of Lemma~\ref{lem:octmultipairwhole}
still applies, since the input there is integral independently
of the two columns. Check the same hypotheses on $E'$ and
induction. All $48$ lifts have one common projection and
lattice $E'$. Use the squared bound $6144$ on $x_1$
throughout, which only relaxes the bound, and check
that the linear row systems agree.

\smallskip\noindent\emph{Local calculation.}
Keep also $v_2(C_{Y,A_2}/c_Y-1)\ge3/2$ by
Lemma~\ref{lem:octmultiquarterpropagate}. Indeed
$8Ve_0$ has entries of absolute value $6,2,2,2$ on
induction, where the bound is checked. The off-induction
part is $U_2+U_7$, negated by the signed diagonal
over $2$, giving the parity hypothesis.
Take the least $x$ under translates preserving orientation.
For $4\mid n$ require the residue of $128c_Y/2^{n/4}$
modulo two to be invariant as in
Section~\ref{sec:octmultipairwhole}.
This gives $262$ rows, $63$ with $a$ odd.
In each order take the local moments of that section,
using eight fixed linear combinations, clearing the
weights by two. Thus use modulus $128$ for squares
and $64$ otherwise. The positive costs $sa^2$ are
$4,8,16,32$. A cost $32$ precludes an odd entry
and all remaining partitions of $32$ split into two
of $16$. Match the two supports including the common
$x$ rows. Require the cumulative squared bounds on
their union. There are $2603$ multisets with $185$
lists of group data $(s,m,n,a,b)$, using $14$ different
groups. All have $n=4,8$, $s\ge2$ and the residue
just tested is one.

\smallskip\noindent\emph{Projective calculation.}
On $z=\alpha_Y/2^{n/4}$ use precision $32$ at sizes
two and four, $16$ at size eight. Use the sections of
$\Lambda'$ with the recorded residue, the same projective
tests and both sets of global moments as in
Section~\ref{sec:octmultipairwhole}. For a value $f$
the contribution in the first order is
\[
             \frac{s a}{16}
       \big(aJ_0(f)+b J_5(f)\sqrt{15}\big).
\]
Here $J_i$ extracts four times the radical coefficient.
The minimum nonzero factor $sa^2/16$ or $sab/16$
is $1/4$ at the smaller sizes and $1/2$ at eight.
For clarity, changing $z$ by $qzw$, with $q$ the
precision, changes a ratio at $h$ by
$q(hw-w)$ modulo $2q\mathcal O$, since $z\equiv1\bmod2$.
Both $J_0,J_5$ are even on $\mathcal O$ and divisible
by four on $hw-w$. This gives precision $32$ on the
contribution, also for products by even shifted ratios.
For squares use the extra factor two in the first variation.

Counting the right side as one term, require the least
valuation in each of
\[
   \sum saJ_2(\alpha_Y)=16J_2(\beta),\qquad
   \sum sbJ_7(\alpha_Y)=16J_7(\beta)
\]
to occur an even number of times. The right sides both
have valuation seven by the induction test, and the
precision gives the left terms up to odd factors modulo
$256$. Some group must pass the leading coefficient
test for type two at three. Only size eight of
signature index seven permits it.
All signatures are characters up to sign. As in
Section~\ref{sec:octmultiweights}, require that the
$sa$ with $k=2$ and the $sb$ with $k=7$ can separately
sum to zero with signs, by \eqref{eq:mfpindicator}.
Repeated groups from non-self-dual positions can be
assigned opposite signs in pairs. This and the size
and signature requirement for the leading group give
$268$ lists before matching the moments and valuations,
and the ten displayed lists after matching.

On their local rows the \rankfile{checks/octmultipairhalf.cc}{verifier} checks the assertion
on $x_2$, and $8\nmid x_4$. On a negative indicator
position we would have $8\mid x_4$, checked on adding
the half-row congruences through eight as in
Section~\ref{sec:octmultiquarterminus} to the row system
of Section~\ref{sec:octmultipairsaturate}.

\smallskip\noindent\emph{A repeated orbit.}
Suppose two copies of $A$ belong to one orbit.
They have the same least $x$, and both pass the
leading test. On these local lists every row on
the two supports has just $x_4=-4$ nonzero in
the chosen orientation. Take $f=p_Y/c_Y$ on the
vacuum block at two, zero outside. Use its integral
coordinates in the basis of Section~\ref{sec:octmultibase},
numbered from zero, and set
\[
                   d=f_2(f_2+2f_4).
\]
Conjugation of its diagonal by $V$ gives an integral
matrix at two by Lemma~\ref{lem:octmulticoordinate}
and the character property of $f$. Hence with
$H=\ker\chi_5$, as in Lemma~\ref{lem:octmultipairwhole},
\[
              2L_2(d)+32d(A_0)+4\sum_{g\in H}d(A_g)
                              \equiv0\pmod{64}.
\]
Compute $f$ at the translates as
$g(\alpha_Y)/(128C_{Y,A_g})$, using $\beta$ on induction.
Precision sixteen after cancellation suffices since
$f_2,f_4$ are even and the cross term has factor two.
Use all the separate projective choices with the
specified signatures, imposing the leading condition
on $A$. The induction contribution and those of
$C',B_1,B_4$ are zero modulo $64$. The contribution of
each $A$ is $48$. The odd scalars do not change these
values since they enter squared. The result is $32$
modulo $64$, proving the assertion on the orbits.

\subsection{One angular estimate}

Put $q_i=-\widehat p_i$ and $F_i=S W_i$ in binary
indices. Write $\mathcal U$ for the union of the two
supports and $\mathcal U_2$ for the support of $U_2$.
As in Section~\ref{sec:octmultifivepair}, on a group
of signature index $k$ we have $|F_i(Y)|\le |F_k(Y)|$
and $F_k(Y)>0$ in the positive basis. We have
\[
  q_i=-\tfrac18\sum_{\mathcal U}U_i(Y)F_i(Y)
                           \quad(i=2,7).
\]
By the square bounds of that section,
\[
 \frac18\sum_{Y\in\mathcal U}|F_i(Y)|^2\le H_i-q_i^2,
    \qquad H_4=1/20,\quad H_7=1/240 .
\]
For $i=2$ the same holds on $\mathcal U_2$ with
$H_2=1/36$. Indeed subtract $x/3$ from the image
$P'$ of Section~\ref{sec:octmultianglesgram} at eight.
This changes no projection onto induction or
$\mathcal U_2$ by $X_8=0$ and the test on $x_2$.
The remaining squared bound is
$(1/2)(2/3)^2/8$ since the odd product lies in $[-1/3,1]$.

We may discard all lists on which $\mathcal U_2$ has
only signature index seven. They give
$q_2\le\sqrt{H_7}<.065$, whereas
\[
 q_2\ge1-10^{-9}-\frac3{4\sqrt{12}}-\frac1{2\sqrt{60}}
          -\frac1{\sqrt{24}}-\frac1{\sqrt{40}}
          -\frac{23}{48\sqrt5}-\frac1{2\sqrt{120}}>.09
\]
by Fourier inversion at the vacuum and the endpoint bounds.

Use the quantity
\[
 R=q_2+c q_7+\sum_{i=2,4,7}\mu_i(q_i^2-H_i),
 \quad
 (c,\mu_2,\mu_4,\mu_7)=(.77434,2.64311,.68953,8.44047).
\]
The upper bound uses only maxima of two-variable
quadratics. Write $T_k(r,t)$ for the maximum on
$X,Y\ge0$ of
\[
 rX+ctY-\mu_2X^2-\mu_7Y^2
          -[k=4]\mu_4\max(X,Y)^2 ,
\]
requiring $X\ge Y$ for $k=2$ and $Y\ge X$ for $k=7$.
For the contribution of each group to the upper
bound for $R$, use $s\max(a,b)^2T_k(r,t)/32$.
Indeed take $X,Y$ equal to $|F_2|,|F_7|$ divided
by $\max(a,b)/2$, setting $X=0$ when $a=0$.
Take $r,t$ to be the indicators of $a,b$ nonzero,
except that we can use $-1$ for a component for
which the corresponding $U_iF_i$ is positive.

On the first two lines of the table the two $A$,
or $A$ and the two $B_7$, have opposite signs
of $U_7$ by \eqref{eq:mfpindicator}. Indeed $A$ is
self-dual, so the two $B_7$ if present must both
contribute with sign opposite to it. On the other
remaining lines $A$ is opposed to $G'$ or $F'_7$.
When $E_2$ occurs, both $B_2$ have sign of $U_2$
opposite to $E_2$, for the same reason.
Thus with $e,f=\pm1$ and $J=T_2(1,1)+T_7(1,e)$,
the bounds for $4R$ are
\begin{align*}
 &T_4(1,0)+T_4(0,1)+T_1(1,1)+T_7(1,1)+T_7(1,-1),\\
 &J+2T_7(1,-e),\qquad J+2T_7(1,0)+2T_7(0,-e),\\
 &T_2(f,1)+T_7(1,e)+2T_2(-f,0)+2T_7(0,-e).
\end{align*}
Splitting at $X=Y$ and completing squares gives
$R<.068986$ in every case.

For the reverse bound use $\ell_8=2/3$ and
$\ell_{120}\le5/6$ by
Proposition~\ref{prop:octmultipairdefects} and
\eqref{eq:octmultipairdefsum}, since the discrepancies
cost at least $4/3$ together.
Use the endpoint lists of Section~\ref{sec:octmultifivepair}.
First $3p_0+z_0>.124117$ by taking minima.
Replace $q_i^2$ by its tangent at
$(.108137,.209638,.038931)$ in order $2,4,7$.
To the resulting expression add
\[
 8x p_0+8y y_0+u(\ell_8-2/3)+v'(\ell_{120}-5/6)
      +8l\Big(h z_0+\sum_{g\ne0}(2r_g y_g-r_g^2 p_g)\Big),
\]
where, in millionths,
\begin{align*}
 (x,y,u,v',l,h)&=(2750144,734172,91805,38789,137827,7492147),\\
 (r_1,\ldots,r_7)&=(663083,611794,934849,1308161,709478,
                         1336145,1519333).
\end{align*}
After Fourier inversion take weighted minima as before.
Subtract $8l$ times the maximum of $B(z)+hz$ at
$z=.124115,1/7$, using \eqref{eq:octpure} and convexity.
The result exceeds $.06918$ by more than $10^{-6}$,
with the same error allowance $10^{-8}$ as in
Section~\ref{sec:octmultifivepair}.
This lower bound contradicts the upper bound.
Both numerical comparisons use exact rational arithmetic in
\rankfile{checks/octmultipairhalf.py}{\nolinkurl{checks/octmultipairhalf.py}}.
This proves Proposition~\ref{prop:octmultipairhalf}.

\begin{corollary}\label{cor:octmultipairhalf}
There are at most $288$ signed lifts on $4$
projections for $4$ orders and $4$ lattices $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultipairhalf} excludes the
$48$ lifts at $(2,7)$ with $Y_{120}\ne0$ in
Corollary~\ref{cor:octmultipairfinaleight}.
The two remaining lists have $108+180=288$ lifts.
The counts of the images are taken on this union.
\end{proof}
\section{The common lists of groups on the half-integral pair}
\label{sec:octmultipairshapes}

We treat the $180$ lifts at $(2,7)$ with $Y_{120}=0$
in Proposition~\ref{prop:octmultipairtrace}.
Write $t_i=2U_i$ for $i=2,7$, $I$ for the induction
positions and $\mathcal U$ for the union of the supports
of $t_2,t_7$. These are columns off $I$, of squared norm
$32$ each, integral and congruent modulo two by
Proposition~\ref{prop:octmultipairsaturate}.
They are not even by Proposition~\ref{prop:octmultipairbalanced}.
We use $\alpha_Y=128p_Y$, $\beta=128p$, $c_Y=C_{Y,0}$,
and $n=v_\pi(128c_Y)=v_\pi(\alpha_Y)$ with $v_\pi(2)=4$.

\begin{proposition}\label{prop:octmultipairshapes}
For all $180$ lifts the lists of groups on $\mathcal U$
may be restricted to the same $63$ possibilities in
\rankfile{checks/octmultipairshapes.txt}{\nolinkurl{checks/octmultipairshapes.txt}}.
In each group orient a representative to have
$(a,b)=(t_2,t_7)$ nonnegative. The identifiers in the \rankfile{checks/octmultipairshapes.txt}{file}
are given below. The mask is the sum of $2^i$ over the
allowed nonconstant binary types, and the last three
columns give the identifiers at the indicated values of $n$.
\[
\begin{array}{rr|cc|rrr}
 s&\text{mask}&a&b&4&8&12\\ \hline
 2&20 &2&0&1&2&-\\
 2&144&0&2&5&6&-\\
 4&150&0&2&17&21&-\\
 4&150&1&1&18&23&-\\
 4&150&2&0&19&24&-\\
 4&150&2&2&20&26&29\\
 8&254&1&1&39&40&-
\end{array}
\]
On each such group
\[
        \frac{\alpha_Y}{2^{n/4}}\equiv
        \frac{128c_Y}{2^{n/4}}\equiv1\pmod2.
\]
Among the groups meeting $t_2$, at least one meets
induction at three, and each that does is regular.
\end{proposition}

\begin{proof}
The calculation is in \rankfile{checks/octmultipairshapes.cc}{\nolinkurl{checks/octmultipairshapes.cc}}.
We describe the moment tests first. Take $N=8V$ and
$r,s'$ its columns at $0,A_1$ respectively. On $I$ the
matrix is $8\operatorname{Id}-W_2W_2^\top-W_7W_7^\top$.
On $\mathcal U$ the two columns are
\[
           r=(t_2+t_7)/2,\qquad s'=(t_2-t_7)/2.
\]
Indeed $V$ fixes the other six modes. Each column has
squared mass $48$ on $I$ and $16$ on $\mathcal U$.

\smallskip\noindent\emph{Congruences.}
Take the two families of Lemma~\ref{lem:octmultisection},
written here as $\lambda_h-\chi_4(h)$ and $R_h-\chi_4(h)$,
where $\lambda_h(Y)=C_{Y,A_h}/c_Y$ and $R_h(Y)=h(p_Y)/p_Y$.
Include with the local family the three functions
$r^2/(64|c_Y|^2),rs'/(64|c_Y|^2),(s')^2/(64|c_Y|^2)$
of Lemma~\ref{lem:octmultipairwhole}. All values on $I$
are multiples of four. For the global family use the
lattice check at $E'$ in that lemma and its application
in Section~\ref{sec:octmultipairbalanced}. For the local
family we also check this directly.
By Lemma~\ref{lem:octmulticoordinate} the functions are
even on the components of $V$ meeting $I$, since every
induction position has a nonzero diagonal entry.

For any such function $f$ and any of the three weights
$r^2,rs',(s')^2$ use
\begin{equation}\label{eq:pairshapes}
          \sum_Y \mathrm{weight}(Y) F(Y)\equiv0\pmod{64}
\end{equation}
for $F=f,f^2/2$ and their integral basis coordinates.
Also use products of two coordinates of the original
functions. Indeed these are entries of integral conjugates
by $V$, by Lemmas~\ref{lem:octmulticoordinate}
and~\ref{lem:localadjacent} as in
Section~\ref{sec:octmultifourthpower}.
We may restrict to the indicated components throughout.
For an integral linear coordinate $L$ factoring modulo two
through squaring we also use $F=L(f)^2/2$, by the proof
of Lemma~\ref{lem:octmultifourthpower}. In the local tests
include products between any of the coordinates so obtained.
Use the two sums of coefficients on even and odd powers
in the power basis of $\zeta_8$ for $L$ locally. In the
global basis of Section~\ref{sec:octmultibase} use the
same sums on powers of $x$ separately on both $1,\phi$.
This works since $x^4\equiv1$ and Frobenius on $\F_4$
is bijective. The coordinates extend as in
Section~\ref{sec:octmultifourjoint}.

\smallskip\noindent\emph{A common residue.}
For the local ratios with $h=1,2,4$ record the six
parities $L((\lambda_h-\chi_4(h))/2)\bmod2$.
They are constant on each group, also checked on the
translated rows. By Lemma~\ref{lem:octmultifourthpower}
the positions of odd parity for any one coordinate
have squared mass divisible by sixteen for each of
$r,s'$. They are absent on $I$. Each group meets both
columns, by the signs on the two modes. Consequently
each parity is constant throughout $\mathcal U$.
We can require $v_\pi(\lambda_2-1)\ge6$ throughout by
Lemma~\ref{lem:octmultiquarterpropagate}: the diagonal
of parameter five at two negates both modes, so the
parities in a column of $N$ at induction are preserved.
The initial mass on $I$ suffices.

The value $p_Y/c_Y$ is one modulo two on $I$ by
Section~\ref{sec:octmultipairwhole} and the same
induction checks on the present lattices. Thus it is
one modulo two on $\mathcal U$ by
Lemma~\ref{lem:octmulticoordinate}. In particular
$v_\pi(R_2-1)\ge6$. Indeed the dyadic parameter five
fixes $(p_Y/c_Y-1)/2$ modulo $\pi^2$, since it is
trivial on the unramified coefficients and sends
$\zeta_8$ to $-\zeta_8$. Thus $R_2\equiv\lambda_2\bmod\pi^6$.

\smallskip\noindent\emph{Single groups.}
Generate the stabilizer images with repetitions as in
Section~\ref{sec:octmultipairwhole}. The two entries
$a,b$ can be oriented independently when both occur.
Use $sa^2,sb^2\le32$ and $a\equiv b\bmod2$.
A single contribution of $32$ would exhaust one column
with even entries and is discarded.

Use the row system of Section~\ref{sec:octmultipairsaturate}
with $u_2=32a$, $u_7=32b$ in binary subscripts.
Impose divisibility of $z_2,z_7$ by $32$ from
Proposition~\ref{prop:octmultipairtrace}.
Find the $x$ coordinates by triangular elimination,
using the $x$ bounds, the two by two bounds on $x,u$
for the active modes, the least translate, and
the $C$ row tests of Section~\ref{sec:octmultipairwhole}.
Thus for $d=a+b$ or $a-b$ nonzero use
$n\le10+4v_2(d)$, since $N$ has entry of absolute value
$|d|/2$ there. Require also the preceding bound on
$\lambda_2$. The surviving local choices have
$4\mid n$ and $n\le12$.

For $a,b$ odd and $n=12$ we may discard the group.
Use the two columns $X_i$ of
Lemma~\ref{lem:octmultipairlines}. For each discrepancy
position $T_i$ the local function $C_{Y,T_i}/c_Y$
is even on $I$, since $v_2(c_{T_i})=-9/2$ and the
induction ratios at $T_i$ are signs. Thus it is even
on $\mathcal U$ by Lemma~\ref{lem:octmulticoordinate}.
At $n=12$ this implies $4\mid X_i(Y)$ since
$v_2(c_Y)=-4$. This contradicts
$(X_1-X_2)/2\equiv t_7\bmod2$ there.

Put $z=\alpha_Y/2^{n/4}$. Use the divided sections
of $\Lambda'$ and the projective enumeration modulo
sixteen from Section~\ref{sec:octmultipairwhole}.
In particular match $z$ modulo two with
$128c_Y/2^{n/4}$, requiring invariance under the whole
group modulo two and the bound on $R_2$.
By the first part of the proof of
Lemma~\ref{lem:octmultiquartercharacters} the signature
of $z$ is a character up to sign. Indeed only the
invariance at $4$ modulo two is needed there.
Its index lies in the mask by the signed stabilizer.
We record the signature and the class at three from
Section~\ref{sec:octmultipaircontact}.

\smallskip\noindent\emph{Matching.}
Require $\sum sa^2=\sum sb^2=32$ and at least one
odd pair. For each nonzero common parity tuple
match by direct recursion with the local moments
\eqref{eq:pairshapes}, the seven cumulative $x$
bounds and $\sum sa x_2=\sum sb x_7=0$ from the
Gram matrices. Require a group meeting $t_2$ with
leading coefficient of type two at three, by the
argument of Section~\ref{sec:octmultipairwhole}.
There is no match.

For the zero tuple we first combine the global data
on each lattice. Use \eqref{eq:pairshapes} with
the global ratios. Here is the precision check.
An arbitrary lift of the normalized $z$ from modulus
sixteen changes $R_h$ by
\[
             16R_h(h-1)u\pmod{64}
\]
for some integral $u$. At translate $g$ apply $g$
to this expression. On the groups now in use the
representatives can be paired as $g,g+2$, with
unchanged weights. The same holds on induction.
Summing a pair gives zero modulo $64$ for products
of coordinates of two shifted ratios, and likewise
for the squares divided by two, since the shifted
ratios are even and translation by $2$ acts trivially
modulo two. For a single shifted ratio, $1+\sigma_2$
doubles the even powers of $x$ and kills the odd
powers, where $\sigma_2$ denotes that translation
on the field. On the even powers the two dyadic
generators act trivially modulo two. Thus the pair
difference vanishes modulo $64$ except possibly on
the coefficients of $1,x^2$ when $h$ flips $\sqrt5$,
since $\sigma_4(\phi)=1-\phi$. We use modulus $32$
on all four coefficients without $\phi$ in the
latter case.

Require a group on $t_2$ in the induction class
at three, namely code $162$, by
Proposition~\ref{prop:octmultipaircontact}. Require
the parity of Lemma~\ref{lem:octmultipaircontact} on
the groups of four with odd pair. The only classes
for these groups have codes $4375,4428$.
At each $i=2,7$ the groups of signature
$\pm\chi_i$ must permit a signed sum zero of their
contributions $s|t_i|$, by \eqref{eq:mfpindicator}.
Indeed on a self-dual orbit the indicator is constant
by Corollary~\ref{cor:rotationparity}. A non-self-dual
orbit has paired copies, on which we can take opposite
signs. Other signatures cancel on each group.
Finally use the leading power of two in
\[
  \sum sa J_2(\alpha_Y)=16J_2(\beta),\qquad
  \sum sb J_7(\alpha_Y)=16J_7(\beta)
\]
as in Section~\ref{sec:octmultipairwhole}. The minimum
valuation if below seven must occur an even number
of times. Precision sixteen on $z$ suffices since
$s a 2^{n/4}$ and $s b 2^{n/4}$ are divisible by
eight on all the groups at this step.

For clarity, join the groups with $ab=0$ first,
then those with $a=b$. On the latter list the common
cost $\sum sa^2$ is a multiple of eight. The individual
costs are $4,8,16$, so in increasing order the list
can be split with each part of cost at most sixteen.
The calculations use eight fixed linear combinations of
the congruences modulo $64$ for each weight, doubling
any condition at $32$. Equal sums only retain
possibilities. We then match the same lists to the
local data for each lift. For fixed partial moments
and partial sums of $sa x_2,sb x_7$ we need only keep
the componentwise minimal tuples of seven squared costs.

Here are the numbers of lists before the local matching
by $\sum_{a=b}sa^2$. At the last step each of the $180$
rows gives exactly the same lists.
\[
\begin{array}{r|rrrr}
\text{lifts on }E' &8&16&24&32\\\hline
72&90&72&144&65\\
108&90&78&162&77\\\hline
\text{common lists}&0&13&18&32
\end{array}
\]
The identifiers in the proposition give all the groups
in \rankfile{checks/octmultipairshapes.cc}{these lists}. The check on the projective classes at
each of the indicated identifiers with $s<8$ and $a>0$
excludes code $162$. Together with
Proposition~\ref{prop:octmultipaircontact} this proves
the assertion about contact.
\end{proof}
\section{A square of the discrepancy difference}
\label{sec:octmultipairweights}

\begin{proposition}\label{prop:octmultipairweights}
For all $180$ lifts in Proposition~\ref{prop:octmultipairshapes},
every nonintegral entry of $U_2$ or $U_7$ has $n=4$.
Only $14$ of the $63$ lists pass the tests below. In particular at least one
regular group with $n=4$ meets induction at three.
\end{proposition}
\begin{proof}
Retain $r,s'$ from Section~\ref{sec:octmultipairshapes}.
On $\mathcal U$ put
\[
     d=n/4,\qquad y_Y=128c_Y/2^d,\qquad M(Y)=2^{2-d}B(Y),
     \qquad B=(X_1-X_2)/2 .
\]
Thus $y_Y\equiv1\bmod2$, and $M$ is integral.
Indeed $d=3$ only occurs at group $29$ where $t_7$
is even, and $B\equiv t_7\bmod2$.

\smallskip\noindent\emph{A coordinate of a character.}
In the orientations of Lemma~\ref{lem:octmultipairlines}
take the local character function
\[
       f(Y)=(C_{Y,T_1}-C_{Y,T_2})/c_Y .
\]
It vanishes on induction and on $\mathcal U$ has the formula
\[
               f(Y)=-2\mathrm i\sqrt2\,M(Y)/y_Y ,
\]
since $c_{T_i}=-\mathrm i/(16\sqrt2)$.
Write $2u$ for the coefficient of $\zeta=\zeta_8$
in the power basis, retaining even powers of $\zeta_{16}$
on the rest of the block.
By Lemma~\ref{lem:octmulticoordinate} the conjugate by $V$
of the diagonal of $2u$ is integral at two.
Square the conjugate and use the columns at $0,A_1$.
For both weights $w=r^2,rs'$ this gives
\[
             \sum_{\mathcal U} w u^2\equiv0\pmod{16}.
\]

Now $u$ is $M$ times a unit in $\Z_2$ on this support,
since $\mathrm i\sqrt2=\zeta+\zeta^3$.
Thus $u^2\equiv M^2\bmod8$. Both squares and both weights
are unchanged under the dyadic diagonal of parameter five.
Indeed the ratios in $f$ transform by $\zeta\mapsto-\zeta$,
and $t_2,t_7,B$ are all negated by the signed diagonal.
Its cycles here are even. In each of the four masks
$20,144,150,254$ the binary image $2$ does not belong
to the stabilizer, since the allowed characters take
both signs on it. Summing in consecutive pairs now gives
\begin{equation}\label{eq:pairweights}
           \sum_{\mathcal U} w M^2\equiv0\pmod{16}
               \qquad(w=r^2,rs').
\end{equation}

\smallskip\noindent\emph{Counting the weights.}
On groups of two, $B$ vanishes for mask $20$ since it
has type seven. For mask $144$ we have $r^2=-rs'$.
On groups of four with just one of $a,b$ nonzero, $M$
is even and both weights are constant. Thus each such
group contributes zero modulo sixteen. All groups with
$a=b$ have $rs'=0$. The second congruence therefore
removes the contribution of the groups of two to the
first one as well.

For $a=b=1$ the weight $r^2$ equals one on half of
the group and vanishes on the rest. At $n=4$ the square
$M^2$ equals four modulo sixteen. There are an even
number of copies of group $18$ on each list, so the
total for $n=4$ vanishes modulo sixteen. At $n=8$ the
square is one modulo eight, so these groups contribute
in total
\[
              h=2\,\#23+4\,\#40\pmod {16},
\]
where $\#j$ counts copies of group $j$. For $a=b=2$
the weight is four on two positions, giving zero modulo
sixteen except possibly at group $29$, where the
contribution is zero or eight.

For clarity the counts from the lists of
Proposition~\ref{prop:octmultipairshapes} are
\[
\begin{array}{c|rrrr}
 &h=0&h=4&h=8&h=12\\\hline
 29\text{ absent}&13&23&13&12\\
 29\text{ present}&1&1&0&0
\end{array}
\]
Hence \eqref{eq:pairweights} requires $h=0$.
In particular every regular group has identifier $39$.
The contact assertion follows from
Propositions~\ref{prop:octmultipaircontact}
and~\ref{prop:octmultipairshapes}.
\end{proof}
\section{An indicator test from one discrepancy}
\label{sec:octmultipairindicators}

\begin{lemma}\label{lem:octmultipairindicators}
On the $180$ lifts of Proposition~\ref{prop:octmultipairshapes}
every self-dual position in a group with
$(a,b)=(1,1),(2,0)$ or $(0,2)$ has positive second
indicator.
\end{lemma}
\begin{proof}
Take the first discrepancy position $T$ on the high phase
of Lemma~\ref{lem:octmultipairforced}. It is self-dual.
Indeed duality preserves the phase, the vacuum block and
the local and global vacuum entries, since it commutes
with all the local operators and fixes the vacuum.
The discrepancy with $m_1=3$ is unique on this phase.
In the positive basis
\[
             p_T=1/(48\sqrt{30}),\qquad v_2(d_T)=5/2,
             \qquad d_T=p_T/p_0 .
\]
The binary element $h=5$ fixes $p_T$. In contrast
$h(p_0)/p_0\equiv-1\bmod4$ by the induction test of
Section~\ref{sec:octmultipairshapes} on the global ratios.
Consequently
\[
                  v_2(d_T-h(d_T))=7/2 .
\]
Let $H_T$ be the diagonal of character values of $T$.
By Corollary~\ref{cor:rotationlocal} at $m=8$ the
matrix $V H_T V$ has even entries between self-dual
labels of opposite indicators. Indeed the twist factors
are units and conjugation by $C^2$ preserves the signs by
Corollary~\ref{cor:rotationparity}.

The column $e_0-e_{A_h}$ is fixed by $V$, since
$\chi_2(h)=\chi_7(h)=1$. At a position $Y$ under
consideration the entry of $V H_T V(e_0-e_{A_h})$ is
\[
                V_{Y,0}(d_T-h(d_T)).
\]
For a group of the indicated types choose a translate
with $|V_{Y,0}|=1/8$ as in
Section~\ref{sec:octmultipairshapes}. The entry then has
valuation $1/2$. Both induction labels have positive
indicator, so a negative indicator at $Y$ is impossible.
The signs are preserved on all translates.
\end{proof}
\section{Angular costs of the signed groups}
\label{sec:octmultipairsigncost}

Retain the $180$ lifts at $(2,7)$ with $Y_{120}=0$.
Use the notation of Sections~\ref{sec:octmultipairforced}
and~\ref{sec:octmultipairshapes}. For the group with identifier
$j$, write $j{:}k[h]$ when the signature is $\pm\chi_k$
and $h=x_2/16$ at the representative with $a,b\ge0$.
Here $x_2/32=X$ on the support, with $X$ as in
Lemma~\ref{lem:octmultipairforcedangle}. Suppress $[0]$.
Write $L$ for the sum of the two coefficients of $x,x^3$
in the integral basis $x^i\phi^j$ of
Section~\ref{sec:octmultibase}, and put
\[
      u(Y)=L\big((p_Y/c_Y-1)/2\big)
              \qquad (Y\in I\cup\mathcal U).
\]

\begin{proposition}\label{prop:octmultipairsigncost}
With exponents for repetitions, the remaining lists are
\[
\begin{array}{c|l}
 \mathrm A &(18{:}1[-1])^2,(18{:}2)^2,39{:}3,39{:}5[1]\\
 \mathrm B &(18{:}4[-1])^2,(18{:}2)^2,39{:}3,39{:}5[1]\\
 \mathrm C &(18{:}2)^4,(39{:}7)^2 .
\end{array}
\]
In each case $(a,b)=(1,1)$ on every representative,
$|x_7|=|x_2|$ throughout $\mathcal U$, and $u$ is even on
$I$ and odd on $\mathcal U$. On representatives of
$18{:}2$ we have $F_2<0$ and on those of $39{:}7$
we have $F_7<0$. Neither kind contains self-dual positions.
\end{proposition}

\begin{proof}
We use \rankfile{checks/octmultipairsigncost.cc}{\nolinkurl{checks/octmultipairsigncost.cc}}
and \rankfile{checks/octmultipairsigncost.py}{\nolinkurl{checks/octmultipairsigncost.py}},
starting with the fourteen lists in
Proposition~\ref{prop:octmultipairweights}.

\smallskip\noindent\emph{One more parity.}
For $z\equiv1\bmod2$ put
$\theta(z)=L((z-1)/2)\bmod2$. This is additive under
multiplication and unchanged by odd rational unit scaling.
By Proposition~\ref{prop:octmultipairshapes}, on the support
\[
         u(Y)\equiv
         \theta\big(\alpha_Y/2^{n/4}\big)+
         \theta\big(128c_Y/2^{n/4}\big)\pmod2.
\]
For the second term use the local embedding of
$\Z_2[\zeta_8]$ from Section~\ref{sec:octmultifour}.
The check on induction gives $u$ even by the same formula
at $n=0$. Each term is constant on each group, as verified
on all translates.
Indeed for the first term we need only the projective
class modulo four, up to sign.
The function $f=p_Y/c_Y$ of
Section~\ref{sec:octmulticoordinate} is constant
modulo four on $I$ since the local and global ratios
there have the same residues modulo four. Apply
Lemma~\ref{lem:octmultifourthpower} with $c=f(0)$ and
coordinate $L$, which factors modulo two through squaring
as in Section~\ref{sec:octmultipairshapes}.
Thus the odd set of $u$ on $\mathcal U$ contributes
a multiple of sixteen to the squared mass of $r$.
Each group meets $r$ and the total is sixteen, so all of
$\mathcal U$ has a common parity.

\smallskip\noindent\emph{Local and global rows.}
Repeat the matching of global ratios in
Section~\ref{sec:octmultipairshapes} on each of
the fourteen lists, recording both the signature and the
first bit $\theta$ on each group. We may sort the pairs
of data for repeated identifiers. Each of the two lattices
gives the same $67$ lists with this information.
For all lifts check the following local restrictions
from the same single-row enumeration. Put $h_i=x_i/16$
for $i=2,7$. Take $a_i=a,b$ respectively and let $w$
be the second bit $\theta$.
\begin{itemize}
\item If $s=2$ or $n>4$, then $w=0$ and $h_i=0$,
except that $h_i=\pm2$ is allowed when $s=2,n=4,a_i\ne0$.
\item Otherwise $|h_i|=1$ if $w=1$. If $w=0$ we have
$h_i=0$ with $\pm2$ also allowed when $a_i=0$.
\item At $s=8$ one has $U_5=0$. For this check use the
triangular system of Section~\ref{sec:octmultipairsaturate},
placing $64U_5$ immediately before $64U_2,64U_7$ and
the seven $x$ coordinates. The congruence on that row,
with the bound from the squared norm, forces zero.
\end{itemize}
Use both choices of the common parity and impose
$\sum s h_i^2\le16$ and $\sum s a_i h_i=0$ on each
of the two indices by the Gram matrices.
Keeping $h=h_2$ gives $119$ lists with signatures.

For $k=i$ and $a_i\ne0$, choose $e=\operatorname{sgn}F_i$
on the representative. Check the indicator sum of
\eqref{eq:mfpindicator} with these choices.
In a positive basis each self-dual group contributes
$e s a_i$ by Lemma~\ref{lem:octmultipairindicators},
allowing either sign for $(a,b)=(2,2)$. This uses
$\operatorname{sgn} F_i=\operatorname{sgn}p_Y$ at the
oriented representative when $k=i$. All other signatures
cancel by translation. Groups without self-dual labels
occur in pairs with identical data including $h$ and $e$.
Indeed duality is in the kernel of the action on the field,
and the columns here are fixed by duality. Thus among
$n'$ identical groups we can use
$n',n'-2,\ldots$ down to zero or one as multiplier
of $e s a_i$, extending down to $-n'$ for
$(a,b)=(2,2)$. This leaves $528$ signed lists.

\smallskip\noindent\emph{Angular test.}
Put $f=F_2(Y),g=F_7(Y)$ on a representative, and set
\[
          x_*=(h-a)/(6\sqrt8),\qquad
          y_*=-b/(4\sqrt{120}),\qquad
          c=3\sqrt8/32,\quad d=\sqrt{120}/16 .
\]
The two residuals of Lemma~\ref{lem:octmultipairforcedangle}
at this position are $f-x_*,g-y_*$.
For signature $k=3,5,6$ we can include the term
$E_k=\sqrt{d_k}\,F_k(Y)^2/16$ in their cost,
since $L_k$ vanishes there. Indeed the only mask
admitting $k=5$ here has $s=8$, where $U_5=0$.
Use $E_k=0$ otherwise. This gives
\[
       \sum s\big(c(f-x_*)^2+d(g-y_*)^2+E_k\big)
             \le\sum_i\delta_i<.009070 .
\]
Also
\[
 \sum sa(f-x_*)=16\delta_2,\qquad
 \sum sb(g-y_*)=16\delta_7.
\]
In fact $\langle U_i,F_i\rangle=8P_i$ by
$SVW_i=T_2^8SW_i$ and symmetry, and $\sum sa h=0$.
Add $l a(f-x_*)+r' b(g-y_*)$ inside the sum.
The upper bound becomes $.009070(1+16\max(0,l,r'))$.

For each position minimize independently after using
$|F_k|\ge\max(|f|,|g|)$ for the signature index,
which follows by summing the absolute values of the
conjugates of $p_Y$. At $k=5$ use the stronger
$|F_5|\ge|f|+|g|$ as in
Lemma~\ref{lem:octmultiquarterfifth}, since
$2\oplus7=5$ and $F_0(Y)=0$. At $k=2,7$ use
the prescribed sign when available.

For clarity, complete the squares by replacing
$(x_*,y_*)$ by
$(x_*-la/(2c),y_*-r'b/(2d))$, subtracting the
squared cost of this shift. At $k=2,7$ this gives
a weighted projection onto a cone, hence the
point itself if allowed and otherwise the nearest
point on a boundary ray. With no prescribed sign
use the sign of the corresponding shifted coordinate.
At $k=1,4$ impose no further constraint.
At $k=3,6$ minimize on nonnegative magnitudes after
taking absolute values of the shifted coordinates.
The added penalty is proportional to the square of
their maximum at the trial point. Check the stationary
point on each of the two ordering regions, using the
equal-magnitude boundary when neither lies in its region.
At $k=5$ the penalty uses the square of the sum instead,
so check the stationary point in the quadrant and the
coordinate axes.

The successive pairs $10^4(l,r')$ and remaining counts are
\[
 \begin{array}{c|rrrr}
      &(0,0)&(100,0)&(123,-29)&(56,56)\\ \hline
      \text{lists}&20&8&6&4 .
 \end{array}
\]
The calculation rounds each square root down at
$10^{-15}$ before these rational minimizations and
allows $10^{-9}$ in the bound. The weights only decrease.
The centers change by less than $10^{-14}$, which
costs less than the allowance on the actual inputs
since $|f|,|g|\le\sqrt8$, $|h|,a,b\le2$, and there
are at most $64$ positions.

The four lists have odd common parity. They are those
displayed and $(39{:}2)^2,(39{:}7)^2$. In all four,
$e=-1$ whenever it was prescribed. The indicator sum
then forces all groups carrying these signs to consist
of non-self-dual labels. In the last list take $X_1$
of Lemma~\ref{lem:octmultipairlines}.
On $\mathcal U$ it is even since its local character
value is congruent to $c_Y/c_0$ modulo the maximal
ideal by Lemma~\ref{lem:localadjoint}, and $n>0$.
Each group contributes $8\cdot(\pm1/2)X_1(Y)$ to
$\langle U_7,X_1\rangle$ by translation. Such groups
are paired by duality with equal contributions.
The resulting multiple of sixteen cannot be $-8$.
\end{proof}
\section{Dual pairs and a square modulo thirty-two}
\label{sec:octmultipairduals}

\begin{lemma}\label{lem:octmultipairduals}
Case C of Proposition~\ref{prop:octmultipairsigncost}
is impossible.
\end{lemma}
\begin{proof}
Write $f(Y)=p_Y/c_Y$ on the vacuum block and put
$u=(f_1+f_3)/2$, taking the coefficients at $x,x^3$
in the integral basis of Section~\ref{sec:octmultibase}.
Recall that $u$ is even on induction and odd on $\mathcal U$.
With $r=8Ve_0$ we have
\[
                      \sum_Y r(Y)^2 u(Y)^2\equiv0\pmod{32}.
\]
Indeed the linear form given by the sum of the two
coefficients factors through squaring modulo two.
Apply \eqref{eq:pairshapes} to the coordinate square
divided by two for $f-1$, a character function even on
all the components meeting induction.

On induction the only weights are $36$ at the
vacuum and $4$ at the three other indices in
$\ker\chi_5$. The dyadic diagonal of parameter five
permutes these four in pairs. It acts on $f$ by
the automorphism at binary $2$, so preserves $u^2$.
As $u$ is even, induction contributes zero modulo
thirty-two.

In case C every position in $\mathcal U$ is in a
non-self-dual pair. Both $r^2$ and $u^2$ are unchanged
by duality and by the same dyadic diagonal.
On the set of dual pairs the diagonal has even cycles.
An odd power taking a label to itself or its dual
would give binary $2$ in the stabilizer image, which
is impossible for masks $150$ and $254$.
Pair consecutive dual pairs on each cycle.
The $16$ nonzero weights off induction are all one.
Within each set of four positions just formed $u^2$
is constant, and is one modulo eight. Their total
contribution is therefore sixteen modulo thirty-two,
a contradiction.
\end{proof}
\section{The square of one dyadic coordinate}
\label{sec:octmultipairsquare}

\begin{proposition}\label{prop:octmultipairsquare}
Cases $\mathrm A,\mathrm B$ of
Proposition~\ref{prop:octmultipairsigncost} are impossible.
\end{proposition}
\begin{proof}
Use $r=8Ve_0$ as in Section~\ref{sec:octmultipairshapes}.
On the geometric vacuum block at two take the coefficient
$b$ of $\zeta=\zeta_8$ in the local character
$\lambda_1(Y)=C_{Y,A_1}/c_Y$. Use the power basis
$1,\zeta,\mathrm i,\zeta^3$ on $I\cup\mathcal U$,
extending the coordinate integrally on the rest of the block.
By Lemma~\ref{lem:octmulticoordinate} applied also
to the product of two such coordinates,
\[
                  \sum_Y r(Y)^2 b(Y)^2\equiv0\pmod{64}.
\]
On $I$ the column $r$ is even and $\lambda_1\equiv1\bmod4$
by Section~\ref{sec:octmultipairshapes}. Thus we need
only the terms on $\mathcal U$.

At each of these positions write
\[
 y=64c_Y=A+\mathrm i B+\sqrt2(P+\mathrm i Q),\qquad
 P=(x_2+x_6)/16,\qquad Q=(x_3+x_7)/16 .
\]
These formulas follow by inversion of the seven columns
of Section~\ref{sec:octmultifour} at $q=32$, with
binary subscripts. By Proposition~\ref{prop:octmultipairshapes}
we have $y\equiv1\bmod2$. Thus $A$ is odd, $B$ is even
and $P+Q,Q-P$ are even. In particular $P,Q$ are
two-adic integers of the same parity.

The local bit $w=\theta(y)$ of
Section~\ref{sec:octmultipairsigncost} is $Q\bmod2$.
Indeed, write $\mathrm i=c\sqrt{15}$ with $c$ a two-adic
unit. Since
\[
 \sqrt2=x^3-3x,\qquad
 \mathrm i\sqrt2=c(2\phi-1)(5x-x^3),
\]
and $\mathrm i$ uses only even powers of $x$, we obtain
$L((y-1)/2)=-P-2cQ$. The local row test in that section
therefore gives $Q\equiv h\bmod2$, where $h=x_2/16$.

The element $1$ in binary notation acts on the dyadic
entries by complex conjugation. Equivalently, in the
same inversion the imaginary modes change sign. Hence
\[
         \lambda_1-1=\frac{\overline y-y}{y}
                 =\frac{-2\mathrm i(B+\sqrt2 Q)}{y}.
\]
This gives $b\equiv-2Q\bmod4$, and even modulo eight
when $Q$ is even, since the numerator then belongs to
$4\Z_2[\zeta]$.

On a group of size $s$ we have $r^2=1$ at $s/2$
positions and zero elsewhere.
If $h=0$, then $x_7=0$ as well and $Q=x_3/16$.
It vanishes on a group of four by mask $150$.
On a regular group it has constant absolute value.
Thus $b^2\equiv4Q^2\bmod64$ and the contribution is
zero modulo $64$ in both sizes.
If $h\ne0$, then $b^2\equiv4\bmod32$. The diagonal
of parameter five at two preserves $r^2$ and $b^2$,
as it negates both active modes and acts on the
ratio by $\zeta\mapsto-\zeta$. Its cycles are even
by the stabilizer images, as in
Section~\ref{sec:octmultipairweights}. Summing in pairs
therefore gives the contribution $2s\bmod64$ per group,
including repetitions. In either case $\mathrm A$ or
$\mathrm B$ the groups with $h\ne0$ have sizes $4,4,8$.
The resulting sum is $32\bmod64$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:octmultipairsquare}
There are at most $108$ signed lifts on $2$
projections for $2$ orders and $2$ lattices $E$.
All have pair $(2,3)$ and
$32(b_{12},b_{60},r,v)=(8,8,-14,32)$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:octmultipairhalf} the $180$ lifts
at $(2,7)$ would require one of the three cases in
Proposition~\ref{prop:octmultipairsigncost}.
Lemma~\ref{lem:octmultipairduals} and
Proposition~\ref{prop:octmultipairsquare} exclude all three.
The last profile of
Proposition~\ref{prop:octmultipairfinaleight} has $48$
lifts on projection $7638$ and $60$ on projection
$12804$ in the numbering of
\rankfile{checks/octmultisplit.py}{\nolinkurl{checks/octmultisplit.py}}.
Their orders and their lattices are distinct.
\end{proof}

\paragraph{The two sets of lifts.}
Here the last $108$ records admit a short description.
The coordinates of Section~\ref{sec:octmultilow} are
the same on both projections. The nonzero ones are
\[
 b_8=b_{24}=\tfrac12,\qquad r=-\tfrac7{16},\qquad
 v=1,\qquad b_{12}=b_{60}=\tfrac14.
\]
Every $Y_d$ is zero and $X_8=X_{24}=0$. Write
$B=\{-2,2\}$. The other entries range independently
over the following three sets, with the last two
entries taken as a pair.
\[
\begin{array}{r|ccc}
 &4X_{12}&4X_{60}&(4X_{40},4X_{120})\\ \hline
 7638 & B\cup\{0\}&\{-3,-1,1,3\}&B\times B\\
 12804 & B\cup\{0\}&\{-3,-1,1,3\}&(B\times B)\cup\{(0,0)\}.
\end{array}
\]
Thus the counts are $3\cdot4\cdot4$ and $3\cdot4\cdot5$.
For instance the choice $(-2,-3,-2,-2)$ occurs over
both projections. Keeping the projection index matters
even when all the real parameters coincide.
The check in \rankfile{checks/octmultipairfinaleight.py}{\nolinkurl{checks/octmultipairfinaleight.py}}
compares these products with the full records encoded
as in Section~\ref{sec:octmultilift}. The following arguments
bound the possible groups on each projection at once.

\section{Nonintegrality on the last profile of \texorpdfstring{$(2,3)$}{(2,3)}}
\label{sec:octmultipairweak}

\begin{proposition}\label{prop:octmultipairweak}
On the $108$ lifts of Proposition~\ref{prop:octmultipairfinaleight}
both $U_2$ and $U_3$ are nonintegral.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairweak.py}{\nolinkurl{checks/octmultipairweak.py}} with its
\rankfile{checks/octmultipairweak.txt}{four input rows}. The last two rows give
\begin{equation}\label{eq:pairweak}
        \ell_8>7/15,\qquad \ell_8+.57\ell_{24}>1.
\end{equation}
After the initial multipliers and lower bound on $z_0$,
use the angular test of Section~\ref{sec:octmultipairbudget}
with coefficients of $\ell_8,\ell_{24}$ in ratio $1:0$
and $100:57$ respectively. The unused coefficient $u$ is zero.
Thus $d<.4$ and $d+\mu e_k<.474$ on the high phases,
using $\mu=.57$.

Suppose that $U_2$ and hence $U_3$ are integral.
Use \rankfile{checks/octmultipairweak.cc}{\nolinkurl{checks/octmultipairweak.cc}} to repeat
the search of Section~\ref{sec:octmultipairhigh}
for the integral supports, including the restoration of
$z,u$. There are again only the two alternatives
$n=4,8$ described there, with $G_2$ vanishing throughout
$A$ for $n=8$, where $A$ is the support of $U_2$.
There are $4212$ options at $n=4$ and $24$ at $n=8$.

At $n=4$ use the codes in the mixed power test
of Section~\ref{sec:octmultipairtwoshift}.
One finds $104,104$ or $104,105$ in either order,
the latter code missing induction at both three and five.
Use the first two rows in the \rankfile{checks/octmultipairweak.txt}{file} for the corresponding
angular exclusions by the same section, with signature tags
$4,5$ respectively in the \rankfile{checks/octmultipairweak.txt}{file} and no extra terms.
This excludes $n=4$.

For $n=8$, Lemma~\ref{lem:octmultipairfinaleight} applies
without change. Its proof and the first step of the
proposition there exclude $|v_T|=1/4$. We show that $D'$
fixes every position $T$ of each high phase with $v_T\ne0$.

If $|v_T|=1$ this follows by uniqueness. In fact here
$t_T=0$ by the diagonal at three and $s_T=v_T$ since
the signed odd reciprocal is greater than $.6$.
Otherwise all absolute entries on the support of $v$
at that phase are $1/2$. Put $x=s/v$ there. Then
$|x|\le1$ everywhere:
\begin{itemize}
\item At a pure $v$ position this follows by the
reciprocal rule if $t=0$, and if $st\ne0$ by
$|t/s|\ge3/2$, the pair under the diagonal at three
and $\|t\|\le1$.
\item At a mixed position use
\eqref{eq:octmultipairbudgetslope} and the same pairing.
The slope one gives a signed odd reciprocal and
the other slopes give $|x|\le3\sqrt2/5$.
\end{itemize}
If $D'$ moves a mixed position, the pair must be
repeated since $D'$ preserves the relative sign and
both ratios. Thus all four positions have the same
$x$ and $x>.6$ by $d<.4$. Now the signed ratio
$y=\epsilon_k t/w$ has $|y|\le1$, so $x=1$ and
$|y|=1$. This makes $p_T$ a unit at five, impossible.

If $D'$ moves a pure $v$ position with $t\ne0$, the
signs of $t/v$ are paired under the odd diagonal at
three, so again all four positions have the same
$x>.6$. They use at least $9x^2/4>.81$ in squared norm
of $t$, away from the support of $w$.
Thus $x\le2/3$ and $e_k\ge1-\sqrt{.19}$, violating
$d+\mu e_k<.474$. At a moved pure $v$ position
with $t=0$ the odd denominator must be divisible by
five. Two such positions already cost at least $.4$
in $d$, again impossible.

This proves the required fixation. The proof of
Proposition~\ref{prop:octmultipairfinaleight} now
applies from $|v_T|=1/2$ onwards, giving the last
contradiction.
\end{proof}

\section{Signature restrictions at eight and twenty-four}
\label{sec:octmultipairlimits}

We work on the $108$ lifts of
Proposition~\ref{prop:octmultipairweak}. In binary indices
put $F_i=SW_i$, $q_i=-\widehat p_i$. On the union
$\mathcal U$ of the supports of $U_2,U_3$ we use the positive
basis. The signature index $k$ at $Y$ means that the signs
of $g(p_Y)$ are $\eta_k(g)$, so $F_k(Y)>0$.
Write $P$ for projection to full twist one and put
\[
 X=\sqrt8\,P C W_2,\qquad
 L_2=F_2-X/(3\sqrt8),\qquad L_3=F_3 .
\]

\begin{lemma}\label{lem:octmultipairlimits}
Suppose all signatures on $\mathcal U$ are characters.
Each support contains a signature of index $1,2$ or $3$.
Some position of index $2$ or $3$ satisfies
$U_2F_2+U_3F_3<0$ there.

For $i=2,3$ the sum of $U_i^2$ on $U_iL_i\ge0$ within
$\mathcal U$ is less than two. On $|U_2|=|U_3|$ with
$U_2L_2+U_3L_3\ge0$ it is less than one.
In particular on any equal-magnitude group with
$\sum U_2^2\ge1$, signature index $k=2$ or $3$,
and $U_2 X\le0$, we must have $U_k<0$.
\end{lemma}

\begin{proof}
Use $B_k$ from \eqref{eq:mfpsquare}, set $R_k=B_k-q_k^2$
and $R=R_4+R_5+R_6+R_7$. The following estimates are for
$32(b_{12},b_{60},r,v)=(8,8,-14,32)$,
$X_8=X_{24}=Y_8=Y_{24}=0$:
\begin{equation}\label{eq:octmultipairlimits}
\begin{gathered}
 q_2>.1134,\qquad q_3>.0975,\qquad q_2+q_3>.2154,\qquad R<.00856,\\
 q_2^2-R>.0053,\qquad q_3^2-R>.0018,\qquad
 (q_2+q_3)^2/2>R_1+R .
\end{gathered}
\end{equation}
Here are details of the rational verification by
\rankfile{checks/octmultipairlimits.py}{\nolinkurl{checks/octmultipairlimits.py}}. As in
Section~\ref{sec:octmultifivepair}, first
$3p_0+z_0>.1285101$ by weighted minima on the lists.
Use the interval $[.12851,1/7]$ for $z_0$. Two lower
bounds on $1-8z_0$ successively reduce the right endpoint
to $.131$ and $.1297$. For these bounds and the seven
in \eqref{eq:octmultipairlimits} use the following rule.
Take lower tangents for squares at
\[
 (.216506,.117851,.102062,.217355,.096825,.158114,.091287)
\]
in order $1$ through $7$, using the sum of the corresponding
entries for the last square. Add
\[
 8x p_0+8y y_0+8h z_0+8l\sum_{g\ne0}(2r_g y_g-r_g^2p_g)
\]
with $(x,y,h,l,r_1,\ldots,r_7)$ given in units of
$10^{-8}$ in the \rankfile{checks/octmultipairlimits.py}{verifier}. Use Fourier inversion and
weighted minima again, retaining $-(P')^2/d_k$ for
each term $-B_k$. Subtract eight times the maximum of
$h z+lB(z)$ at the endpoints, by \eqref{eq:octpure}
and convexity. All tests give margins exceeding $10^{-7}$,
sufficient with the error allowance $10^{-8}$ of
Section~\ref{sec:octmultifivepair}.

By the same section
\[
 q_i=-\tfrac18\sum_{\mathcal U}U_i F_i\quad(i=2,3),
 \qquad \tfrac18\sum_{\mathcal U} F_k^2\le R_k .
\]
At signature $k$, $|F_i|\le F_k$, and
$|F_2\pm F_3|\le F_k\pm F_{k'}$ for
$\eta_{k'}=\eta_k\eta_1$,
by summing over the two signs of $\eta_1$ separately.
Here $F_0=0$ off induction. Squaring and adding gives
$F_2^2+F_3^2\le F_k^2+F_{k'}^2$.
Thus a support with all $k\ge4$ gives $q_i^2\le R$.
If all contributions to $q_2+q_3$ at $k=2,3$ were
nonpositive, Cauchy--Schwarz on the rest would give
$(q_2+q_3)^2\le2(R_1+R)$. Both possibilities contradict
\eqref{eq:octmultipairlimits}.

Finally $X$ vanishes on induction and is orthogonal to
$U_2$ since $X_8=0$, $PU_2=U_2$ and $VCW_2=CW_2$. As in
Section~\ref{sec:octmultianglesgram}, subtract $x/3$
from $P'$ at eight. On the first dyadic mass $1/2$
the odd factor lies in $[-1/3,1]$, giving the squared
bound $(1/2)(2/3)^2/8=1/36$. At twenty-four use
$B_3\le1/48$. Thus
\[
 q_i=-\tfrac18\sum_{\mathcal U} U_i L_i,\qquad
 \tfrac18\sum_{\mathcal U}L_i^2\le h_i-q_i^2,
 \quad(h_2,h_3)=(1/36,1/48).
\]
If the first sum of squares in the assertion were at least
two, the remaining positions would give
$q_i^2\le\tfrac34(h_i-q_i^2)$, impossible.
Likewise in the second case a sum at least one gives
\[
 (q_2+q_3)^2\le\tfrac74
    \big(h_2+h_3-(q_2+q_3)^2/2\big),
\]
again impossible. The final assertion follows from
$|F_i|\le F_k$, since the sign of $U_k$ is constant
on a group with that signature.
\end{proof}
\section{A correlation with the local column}
\label{sec:octmultipaircorrelation}

Retain the notation of Lemma~\ref{lem:octmultipairlimits}.
Use $\langle f,g\rangle'=\langle f,g\rangle/8$ and
$\|f\|'^2=\langle f,f\rangle'$. Put
\[
 a=1/(3\sqrt8),\quad b=1/(2\sqrt{24}),\qquad
 d_2=a-q_2,\quad d_3=b-q_3 .
\]
Thus $d_i\ge0$ by Cauchy--Schwarz in that lemma,
and $d_2+d_3<.00452$ by \eqref{eq:octmultipairlimits}.

\begin{lemma}\label{lem:octmultipaircorrelation}
On any group of eight positions with
$|U_2|=|U_3|=1/2$, signature index $k=2$ or $3$
and $X/U_2\in\{0,1,-1\}$ constant, we have $U_k<0$
in the positive basis.
\end{lemma}

\begin{proof}
Only $X/U_2=1$ needs attention. Restrict $L_i$ to
full twist one off induction, and put $E_i=L_i+q_iU_i$
there, extending by zero. Then $E_i\perp U_i$ and
\[
 \|E_2\|'^2\le2(a^2-q_2^2)\le4a d_2,\qquad
 \|E_3\|'^2\le2(b^2-q_3^2)\le4b d_3.
\]
Indeed the square bounds in
Lemma~\ref{lem:octmultipairlimits} hold on all these
positions. Also
\[
 \|X\|'^2=1/2,\qquad
             |\langle E_2,X\rangle'|\le d_2 .
\]
To see this, use the first dyadic mass at eight.
In Section~\ref{sec:octmultianglesgram} the signs
$x=1,-1$ have mass $1/4$ each, with vectors $X$
and $P L_2$ represented there by $x$ and $x z$,
where $z$ is the odd factor less $1/3$, divided by $\sqrt8$.
Thus $|z|\le2a$. The two means of $z$ with their
weights have difference $-q_2$ and each lies in
$[-a/2,a/2]$, so their sum lies in $[-d_2,d_2]$.
This proves the last bound since $X$ vanishes on
induction and is orthogonal to $U_2$.

Write $u_i$ for $U_i$ restricted to the eight positions.
Then
\[
 \|u_2-U_2/4-X/2\|'^2=1/16,\qquad
 \|u_3-U_3/4\|'^2=3/16 .
\]
Consequently, with $Q=q_2+q_3$,
\[
 -4\sum_{i=2,3}\langle u_i,F_i\rangle'
 \ge Q-a-2d_2-2\sqrt{a d_2}-2\sqrt{3b d_3}
 \ge Q-a-10(d_2+d_3)-a/8-3b/10>0.
\]
Here the second bound uses the arithmetic and geometric
means with coefficients eight and ten. If $U_k$ were
positive on this group we would have
$U_2F_2+U_3F_3\ge0$ by the signature inequality.
\end{proof}
\section{The common residues at the nonintegral pair}
\label{sec:octmultipairresidue}

Take the $108$ lifts of Proposition~\ref{prop:octmultipairweak}.
Put $H=\ker\chi_1$, $N=8V$, and let $A,B$ be the parts
of $N e_0,N e_{A_1}$ off induction. Thus
\[
       A=U_2+U_3,\qquad B=U_2-U_3,
       \qquad \|A\|^2=\|B\|^2=16.
\]
Both columns are integral, and $A$ has an odd entry by
nonintegrality of $U_2$ and translation by $1$.
As before write $C=S_2$ and $c_Y=C_{Y,0}$.

\begin{lemma}\label{lem:octmultipairresidue}
Take a local character function $f$ as in
Lemma~\ref{lem:localadjacent} with values $a+b\zeta+c\mathrm i+
d\zeta^3$ in $\Z_2[\zeta]$, $\zeta=\zeta_8$, on the
vacuum block at two. Assume $4\mid f$ on induction and that
translation by $D_2(5)$ preserves $a,c$.
On the support of $A$ the three coordinates
$a,c,b+d$ are constant modulo four.
\end{lemma}
\begin{proof}
The weights in the vacuum column of $N$ are $A_Y^2$
off induction and $36,4,4,4$ on the four positions
of $H$. By Lemma~\ref{lem:octmulticoordinate},
$f$ is even on the whole support of this column.
Since the square of $f/2$ modulo two has coefficient
of $\mathrm i$ equal to $(b+d)/2\bmod2$, the assertion
for $b+d$ follows from Lemma~\ref{lem:octmultifourthpower}
and the total weight sixteen off induction.

For the other two coordinates, take $D=D_2(5)$.
It negates $A$ and has no fixed label there.
Indeed the induction values of $128c_{A_g}$ are units
and $C_{A_g,A_2}/c_{A_g}-1$ is divisible by four,
as checked below. Lemma~\ref{lem:octmultiquarterpropagate}
applies to this ratio before subtraction at the vacuum.
The induction weight $48$ suffices, and the parities are
constant on the $D$-orbits. A fixed label would require
negative sign, hence the ratio $-1$ there.
This also proves $4v_2(128c_Y)$ even on the support.
The same applies to the column at $A_1$.

By Lemma~\ref{lem:octmulticoordinate} the first three
weighted moments of either coordinate vanish modulo
$64$. Pair consecutive positions of each $D$-cycle
off induction. They have identical coordinates and
weights, so we can divide by two and keep one copy.
The induction weights remain even, and the other
weights sum to eight. Lemma~\ref{lem:octmultimodfour}
now gives the conclusion.
\end{proof}

\begin{proposition}\label{prop:octmultipairresidue}
On the union of the two supports, let
\[
    f_h(Y)=C_{Y,A_h}/c_Y-\chi_4(h)
           =a+b\zeta+c\mathrm i+d\zeta^3 .
\]
Then $4\mid a,c,b+d$ for every $h\in G$. Moreover
$n=4v_2(128c_Y)$ is a multiple of four.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairresidue.cc}{\nolinkurl{checks/octmultipairresidue.cc}}.
The ratios are local character functions with the
specified action of $D_2(5)$ by Galois covariance.
On induction we check $128c_{A_g}$ a unit, $4\mid f_h$
and $16\mid\sum_{g\in H} f_h(A_g)$.
Consequently
\[
    \sum_Y A_Y^2 f_h(Y)\equiv
    \sum_Y A_Y B_Y f_h(Y)\equiv0\pmod{64}.
\]
Indeed these are the off-induction contributions at
$0,0$ and $0,A_1$ to $N\operatorname{diag}(f_h)N$.

Use the stabilizer groups of Section~\ref{sec:octmultipairwhole}.
Orient a representative by $a'=2U_2(Y)\ge0$, $b'=2U_3(Y)\ge0$
and write $s$ for the group size. These are integers of the
same parity, at least one positive. The sums of
$s(a')^2,s(b')^2$ are each $32$. Neither can be exhausted
by an even entry. Compute the possible $x$ rows by the
projection of Section~\ref{sec:octmultipairwhole}, setting
the two active coordinates $u$ equal to $32a',32b'$.
Include the bound from Lemma~\ref{lem:octmultiquarterpropagate}
at $h=2$, namely $v_2(f_2)\ge3/2$.
All rows have $4\mid n$.
Choose a least $x$ under the translations and signs preserving
the orientation. Keep the common residues in the lemma
for all seven $h$, comparing within a group first.
On $B$ these residues follow by translation by $1$,
which conjugates the local ratios and preserves all
three residues since the coefficients are even.

Of $78030$ rows counted over the lifts, $67980$ have zero
residues. For each nonzero system of residues enumerate
multisets of the retained groups with both sums $32$ and
some odd entry. Use the diagonal squared bounds for $x$, with
$\sum sa'x_2=\sum sb'x_3=0$ in binary indices by the
Gram products. None of the $31376$ lists satisfies both
displayed congruences at $h=1,2,4$.
\end{proof}
\section{The local rows on the two supports}
\label{sec:octmultipairlocalsets}

Keep Section~\ref{sec:octmultipairresidue}. Write $i,j$ for
$2,3$ in either order and use binary subscripts throughout.
All absolute entries of $U_i$ below are taken on the group
in question. The mask is the integer with bits at the
indices allowed by the signed stabilizer. Thus the mask
$60$ allows indices $2,3,4,5$.

\begin{proposition}\label{prop:octmultipairlocalsets}
On the union of the supports every group has a character
signature of index $k\in\{1,\ldots,7\}$. We have
\[
    v_2(x_4)=1+n/4,\qquad \sum s x_4^2\le736 .
\]
On every row off induction at twist one we have
$16\mid x_2,x_3$ and $32\mid u_1,u_5$.
The following list applies.
\begin{enumerate}
\item
If both columns occur, they have the same absolute entry
$1/2$ or $1$, and $|x_2|=|x_3|$ is $0$ or $16$.
At size four the mask is $60$ and $k=4$ or $5$.
Otherwise the size is eight and the entry has absolute
value $1/2$, with $|u_1|,|u_5|\le32$. Here $k=2,3$
requires $n=8$, except that $n=4$ is also possible
on the second projection, numbered $12804$.
An entry of absolute value $1/2$ precludes negative
second indicator.
\item
If only $U_i$ occurs, then $|U_i|=1$.
At size two the allowed indices are $i,4$ and
$n=4,8,12$. We have $x_j=0$, $|x_i|=0,32$,
and $k=i$ requires $n=8$, $|x_i|=32$.
\item
All other groups with $U_i$ alone have size four.
Here $|x_i|=0,16$ and $|x_j|=0,16,32$.
If $x_i\ne0$ then $k\ge4$. If $k=i$ then $n=8$.
If $k=j$ then the mask is $60$, $n=8$, $x_i=0$
and $|x_j|=32$.
\end{enumerate}
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairlocalsets.cc}{\nolinkurl{checks/octmultipairlocalsets.cc}} on the $67980$
rows of the preceding proposition. The squared bound is
the diagonal at five in Section~\ref{sec:octmultipairsaturate}.
Take $z=\alpha_Y/2^{n/4}$, $d_0=128c_Y/2^{n/4}$.
By the projective induction test there and in
Section~\ref{sec:octmultipairwhole}, $\beta$ and the
corresponding local denominators on induction are one
modulo two. We check this directly. Thus $z\equiv d_0\bmod2$
by Lemma~\ref{lem:octmulticoordinate} on $p/c$, and $z$ is
fixed modulo two by $G$ by the same lemma on the global
ratios. Take the sections of $\Lambda'$ for the mask
modulo sixteen after division by $2^{n/4}$, as in
Section~\ref{sec:octmultipairmixed}. Apply the projective
unit test at valuation zero to $z$, including the
trace condition at three. We read the signatures on
each of the two lattices separately.

The four divisibilities follow by triangular reduction of
the full row system of Section~\ref{sec:octmultipairsaturate}.
Restore the seven remaining coordinates in the row system
as in Section~\ref{sec:octmultipairjoint}, now with $32a',32b'$
as in the previous section. On all $108$ lifts the six
$Y$ coordinates vanish and $v=1$. In particular the strict
valuation tests there still follow from the adjacent
character functions at two and four, since $N e_0,N e_{A_1}$
both meet induction. Apply the Gram bounds to each
individual group. For the assertion on indicators,
impose in addition the half-row congruences through eight
from Section~\ref{sec:octmultiquarterminus}. These tests
give the stated restrictions.
\end{proof}
\section{The cost of a signature on eight positions}
\label{sec:octmultipairshared}

\begin{lemma}\label{lem:octmultipairshared}
On a group of eight positions in
Proposition~\ref{prop:octmultipairlocalsets}, a signature
of index two or three requires $n=4$ and the second
projection.
\end{lemma}
\begin{proof}
Write $k=2$ or $3$ for the index and suppose $n=8$.
The group costs $8\cdot64=512$ in the bound $736$
on $\sum s x_4^2$. Hence the actual orbit has just
eight positions. In particular its labels are self-dual.
Their indicators are positive by
Proposition~\ref{prop:octmultipairlocalsets} and
$U_k<0$ in the positive basis by
Lemma~\ref{lem:octmultipaircorrelation}. This gives
a contribution $-4$ to
$\langle U_k,\boldsymbol\nu\rangle=0$ in
\eqref{eq:mfpindicator}. Every other group of eight
contributes at most zero by the same sign result,
including repeated groups, and groups with signature
index different from $k$ cancel by the character sum.
On smaller groups contributing to this equality we
must have $n=8$ or larger and $|U_k|=1$ by
Proposition~\ref{prop:octmultipairlocalsets}.
At least four more positions are needed, costing at least
$256$. This is impossible.
\end{proof}
\section{Two costs with quarter masses at twelve and sixty}
\label{sec:octmultipairquartercost}

Continue with Lemma~\ref{lem:octmultipaircorrelation}
and the notation preceding it. Use a superscript
$\circ$ for restriction to twist one off induction.
Write $U_i=CT_2^4C^{-1}W_i$ for $i=1,5$. In addition
to $E_2,E_3$ in the proof of that lemma, put
\[
 E_i=F_i^\circ+\tfrac23 q_i U_i^\circ\quad(i=1,5),
 \qquad E_i=F_i^\circ\quad(i=4,6,7).
\]

\begin{lemma}\label{lem:octmultipairquartercost}
With $e_i=\|E_i\|'^2$ we have
\[
        \sum_{1\le i\le7,\ i\ne4}e_i<.00209,\qquad
        \sum_{1\le i\le7}e_i<.00585 .
\]
\end{lemma}
\begin{proof}
For $i=1,5$ the component of $U_i$ on induction is
$W_i/2$ since the second mass is $1/4$. Thus
$\|U_i^\circ\|'^2=3/4$ and
$\langle U_i^\circ,F_i^\circ\rangle'=-q_i/2$
from $SU_i=T_2^4 S W_i$ at the vacuum.
Use \eqref{eq:mfpsquare} and the shifted estimate at
eight of Lemma~\ref{lem:octmultipairlimits}. We obtain
\[
 e_i\le B_i-\sigma_i q_i^2,\qquad
       \sigma=(4/3,2,2,1,4/3,1,1)
\]
with $B_2$ replaced by $1/36$.
The rational verification by
\rankfile{checks/octmultipairquartercost.py}{\nolinkurl{checks/octmultipairquartercost.py}} uses
the rule of Section~\ref{sec:octmultipairlimits}
on the negatives of the two sums of these upper bounds,
including its interval and centers for the tangents.
Both comparisons have margins exceeding $10^{-7}$.
\end{proof}

\begin{proposition}\label{prop:octmultipairquartercost}
On the groups of Proposition~\ref{prop:octmultipairlocalsets}
the following restrictions hold.
\begin{enumerate}
\item On a group carrying only $U_2$ of the pair, the
signature index cannot be three.
\item On every group of two carrying $U_2$, the
signature index is four.
\item On a group of four with $|U_2|=1$ we cannot
have $X=-U_2/2$. If a set of shared half groups with
$X=-U_2$ contains eight positions, it consists of one
group of eight, with signature index two.
\end{enumerate}
\end{proposition}

\begin{proof}
The first possibility would require four positions with
$|U_2|=1$, $X=0$. Since $|F_2|\le |F_3|$ there this gives
\[
      q_2/\sqrt2\le\sqrt{e_2}+\sqrt{e_3}<\sqrt{.00418},
\]
contrary to \eqref{eq:octmultipairlimits}.

For a set $J$ of positions let $u_i=U_i|_J$, extended
by zero. Put $\eta=\|u_2\|'^2$, $\tau=\langle u_2,X\rangle'$,
$A=\|F_2|_J\|'$, $B=\|F_3|_J\|'$. We have
\[
 \sqrt\eta\, A\ge
   q_2\eta-a\tau-2|\tau|d_2
         -\sqrt{(\eta-\eta^2-2\tau^2)e_2}.
\]
Indeed test $-F_2$ against $u_2$, using
$u_2-\eta U_2-2\tau X$ for the error and
$|\langle E_2,X\rangle'|\le d_2$ as in
Lemma~\ref{lem:octmultipaircorrelation}.
For the group of four in part (3) we would have
$(\eta,\tau)=(1/2,-1/4)$, giving $A>.095$.
But the signature has index at least four, giving
$A^2\le R<.00856$.

Now suppose $(\eta,\tau)=(1/4,-1/4)$, so
\[
 A\ge (3q_2-a-\sqrt{e_2})/2>.088 .
\]
For eight shared half positions one has
\[
         |B-q_3/2|\le \sqrt{e_3} .
\]
Hence by Lemma~\ref{lem:octmultipairquartercost}
\begin{gather*}
 A-B\ge \tfrac12(3q_2-a-q_3)-\sqrt{1.25\cdot.00209}>0,\\
 A+.35B\ge \tfrac12(3q_2-a+.35q_3)
              -\sqrt{.3725\cdot.00209}>.10 .
\end{gather*}
If all signature indices were at least four,
$A^2+B^2\le R$ by the two signs in the proof of
Lemma~\ref{lem:octmultipairlimits}. This is impossible
since $(1+.35^2)R<.01$. Thus the eight positions are
a single group, as a shared half group of four has
signature index at least four.
The index cannot be three since $A>B$. For index one
we would have $|F_2|+|F_3|\le F_1$ on that group.
The absolute values are constant there and $|U_1|\le1/2$.
As $|q_1|\le3/(4\sqrt{12})$ by the first mass, this gives
\[
 \tfrac12(3q_2-a+q_3)-\frac1{4\sqrt{12}}
 \le \sqrt{e_2}/2+\sqrt{e_3}+\sqrt{e_1}
 < \sqrt{2.25\cdot.00209},
\]
contrary to \eqref{eq:octmultipairlimits}.
This proves part (3).

Finally on a group of two carrying $U_2$ the mask is
$20$, with index two or four. Suppose the index is two,
so $|U_2|=1$, $X=\pm U_2$, $n=8$.
At each such position $Y$,
$8p_Y=F_2(Y)+F_4(Y)$, with the terms in
$\Q\sqrt2$ and $\Q\sqrt5$ respectively. Both are
nonzero since $F_2(Y)>0$ and $v_2(p_Y)$ is integral.
The ratio $(F_2+F_4)/(F_2-F_4)$ is a positive
norm-one unit of $\Q(\sqrt{10})$, by the signed
Galois ratios of $p_Y$. Its rational part is at
least $19$, by $m^2-10l^2=1$ with nonzero integer $l$.
Thus $F_4^2\ge .9 F_2^2$. If $X=-U_2$ then
$(\eta,\tau)=(1/4,-1/4)$ on this pair and
$e_4\ge .9 A^2>.00585$, impossible.

If $X=U_2$ on the pair, there cannot be another such
pair since $\|X\|'^2=1/2$ and $X\perp U_2$.
The pair is therefore a full orbit with singleton
fibers. Its two positions are self-dual and their
indicators agree. This gives a contribution $\pm2$
in \eqref{eq:mfpindicator} for $U_2$.
Every other contribution is divisible by four.
Indeed only index two contributes. Groups of four
at that index have absolute entry one, and groups of
eight have absolute entry $1/2$.
This proves part (2).
\end{proof}
\section{Two equal groups of eight}
\label{sec:octmultipairglobal}

\begin{proposition}\label{prop:octmultipairglobal}
Only the second projection in
Proposition~\ref{prop:octmultipairlocalsets} is possible.
On the union of the supports of $U_2,U_3$ there are
exactly two groups of signature index two or three.
They have the same index and form a single orbit of
sixteen non-self-dual positions. On this orbit
\[
       |U_2|=|U_3|=1/2,\qquad n=4,\qquad x_2=x_3=0.
\]
The two groups can be taken to be copies of one another
under duality. There are at most $48$ lists of group
types as specified below.
\end{proposition}
\begin{proof}
Use \rankfile{checks/octmultipairglobal.cc}{\nolinkurl{checks/octmultipairglobal.cc}} for the finite
test. Write $a=2U_2(Y),d=2U_3(Y)$ at an oriented
representative, both nonnegative. Record
\[
                  (s,m,n,b,a,d,\min(k,4)),
\]
where $s,m$ are size and mask,
$b$ is the residue of $128 c_Y/2^{n/4}$ modulo two in
the integral basis of Section~\ref{sec:octmultibase}, and $k$ is the signature index.
Use the projection to $x$ of
Section~\ref{sec:octmultipairresidue} and take the union
of types over the lifts on each projection. Here
$H=\ker\chi_1$, as in Section~\ref{sec:octmultipairresidue}.
For the signatures use the sections of
Section~\ref{sec:octmultipairlocalsets}, requiring
$z=\alpha_Y/2^{n/4}$ to have residue $b$.
Use Lemma~\ref{lem:octmultipairshared} and the first two
parts of Proposition~\ref{prop:octmultipairquartercost}.

For each list require
\[
       \sum sa^2=\sum sd^2=32,\qquad
       \sum s\cdot2^{2+n/2}\le736,
\]
with some $a$ odd. Use the signature requirements of
Lemma~\ref{lem:octmultipairlimits}. Each support must
have an index in $\{1,2,3\}$, and their union must have
an index in $\{2,3\}$. Require also
\[
          \sum_{k=2}\pm sa=\sum_{k=3}\pm sd=0
\]
for some choice of signs. This follows from
\eqref{eq:mfpindicator} as in
Lemma~\ref{lem:octmultipairshared}. Groups of non-self-dual
positions come in pairs, since duality acts trivially on
the induction labels and belongs to the diagonal kernel.
Assign opposite signs to the two copies in such a pair.
This leaves $192$ lists on the first projection and
$1800$ on the second.

For the global ratios put
$f_h(Y)=h(p_Y)/p_Y-\chi_4(h)$. On induction the projective
sections at sixteen give
\[
     4\mid f_h(A_g),\qquad
     16\mid\sum_{g\in H}f_h(A_g),\qquad
     8\mid J_2(\beta),J_3(\beta),
\]
with $J_i$ four times the corresponding radical
coefficient. Use $A,B$ of
Section~\ref{sec:octmultipairresidue}. For a linear term
$f_h$ or product $f_h f_l$ we have
\[
         \sum_Y A_Y(A_Y\pm B_Y) f(Y)\equiv0\pmod{64},
\]
with modulus $128$ for squares.
Indeed apply the proof of Lemma~\ref{lem:octmultisection}
to the two entries at $(0,0),(0,A_1)$ with $N=8V$.
The induction contributions to the second entry vanish
and those to the first have weights $36,4,4,4$.
The stronger modulus follows by adjacency at sixteen
and $32\mid\sum_{g\in H} f_h(A_g)^2$.

The two contributions of a group are
\[
             \frac{s}{8}\bigl(u^2 J_0(f)+
                      ad\sqrt3\,J_1(f)\bigr),
       \qquad u=a,d,
\]
where $f$ is calculated on $z$. This is the character
sum over translates. Test the coordinates separately,
since $1,\sqrt3$ form an integral basis at two.
The precision on $z$ is $q=16$ at size eight and
$q=32$ otherwise. Indeed replacing $z$ by $z(1+q w)$
changes $f_h$ by $q(h-1)w$ modulo $2q$, since
$f_h$ is even. Both $J_0,J_1$ are even on the integers
and give multiples of four on differences of conjugates.
Thus the changes of the two coordinates before weighting
are multiples of $4q$, and of $8q$ for a square.
At size two the nonzero $u$ is two.

Finally, as in Section~\ref{sec:octmultipairwhole},
\[
        \sum sa J_2(\alpha_Y)=16 J_2(\beta),\qquad
        \sum sd J_3(\alpha_Y)=16 J_3(\beta).
\]
On each left side require that the minimum valuation, if
below seven, occur an even number of times. This uses only
the stated precision up to an odd multiplier. Also require
a group on $U_2$ passing the leading coefficient test at
three there, since $J_2(\beta)$ is leading as checked on
the induction sections.

No list remains on the first projection. Each of the $48$
lists on the second projection has just two groups with
$k=2$ or $3$, of identical type
$(8,254,4,1,1,1,k)$. By Lemma~\ref{lem:octmultipaircorrelation}
their $U_k$ are negative in the positive basis. Negative
indicators are unavailable by
Proposition~\ref{prop:octmultipairlocalsets}. Thus neither
group can have self-dual positions by
\eqref{eq:mfpindicator}. They form one orbit and duality
identifies the two copies, including $\alpha_Y$ and the
local rows on induction. If $x_2$ were nonzero, the sixteen
positions would exhaust the bound $4096$ with $|x_2|=16$
and would give a nonzero sum against $U_2$, since their
products are constant. This contradicts orthogonality.
Now $|x_3|=|x_2|$ by
Proposition~\ref{prop:octmultipairlocalsets}.
\end{proof}

\begin{corollary}\label{cor:octmultipairglobal}
There are at most $60$ signed lifts, all on
projection $12804$, with a single order and a single
lattice $E$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:octmultipairglobal} excludes the
$48$ lifts on projection $7638$ in
Corollary~\ref{cor:octmultipairsquare}.
\end{proof}
\section{Using duality in the moments}
\label{sec:octmultipairdoubleglobal}

\begin{proposition}\label{prop:octmultipairdoubleglobal}
The two supports coincide. Only $13$ of the $48$ lists
of Proposition~\ref{prop:octmultipairglobal} pass the tests below.
Remove the two groups exchanged by duality, of common
signature index $k=2$ or $3$. With one exception the
other groups are of the following types, in the notation
of that proposition.
\[
\begin{array}{c|ccccccl}
 &s&m&n&b&a&d&\text{signature index}\\\hline
 L&4&60&4&1&1&1&4\text{ or }5\\
 M&8&254&4&1&1&1&1\\
 N&8&254&4&1&1&1&4,5,6\text{ or }7
\end{array}
\]
For either $k$ the possible multisets are
\[
          L^4,\quad L^2 M,\quad L^2 N,\quad
                         M^2,\quad MN,\quad N^2.
\]
The exception occurs only at $k=3$. The two groups
exchanged by duality are then accompanied by just one
group of type $(4,60,8,1,2,2,4)$.
\end{proposition}

\begin{proof}
Recall that we used the least valuation of the summands
in each of the two equations for $J_i$ to test the
parity of its multiplicity. The two equal groups can
conceal a failure of this condition at the next valuation.
Combine them before taking the minimum. Thus their
contribution is a single term
\[
                   32J_i(z),\qquad i=2,3,
\]
since $s=8$, $a=d=1$ and $\alpha_Y=2z$.
Test the resulting minimum as before, up to valuation
seven. At the same time take a single choice of the
projective class of $z$ for the two groups, doubling
its moments. These changes are valid since duality
preserves the entries of $U_i$ and $\alpha_Y$, including
their relative signs. They require no higher precision.

The second step of \rankfile{checks/octmultipairglobal.cc}{\nolinkurl{checks/octmultipairglobal.cc}}
makes these two substitutions on each of the $48$ lists.
For $k=2,3$ it leaves six and seven lists respectively,
as displayed. In particular each group now has
$a=d>0$ and the supports coincide.
\end{proof}
\section{Two angular costs on the doubled group}
\label{sec:octmultipairtwocost}

Keep the notation of Section~\ref{sec:octmultipairquartercost}.
Write $A$ for a repeated group of eight, counting both copies,
with $|U_2|=|U_3|=1/2$, $X=0$ and signature index two or three.
We assume the copies are exchanged by duality. In particular
the absolute entries of the columns in use agree on them.

\begin{lemma}\label{lem:octmultipairtwocost}
On $A$ one has $U_1=0$.
\end{lemma}
\begin{proof}
We have $q_1>.20$ since $\sum q_i=1-8p_0$,
$p_0<2^{-1024}$ by Section~\ref{sec:octthird}, and the
upper bounds in order $2,\ldots,7$ from the first masses
and Lemma~\ref{lem:octmultipaircorrelation} are
\[
      a,\ b,\ 25/(48\sqrt5),\ 3/(4\sqrt{60}),\
                   1/\sqrt{40},\ 1/\sqrt{120}.
\]
Let $k=2$ or $3$ be the index and $j$ the other one.
Then $|F_1|+|F_j|\le F_k$ on $A$, by taking the two
signs for the partition by $\eta_k$ and using $F_0=0$.
If $U_1$ is nonzero it has absolute value $1/2$ by
Proposition~\ref{prop:octmultipairlocalsets}. Consequently
\[
 .056<q_1/3-|q_2-q_3|/2
        \le |E_1|+|E_2|+|E_3|
        \le\sqrt{3\cdot .00209/2},
\]
where the first comparison uses \eqref{eq:octmultipairlimits}
and the last uses the sixteen equal absolute entries
and Lemma~\ref{lem:octmultipairquartercost}. This is impossible.
\end{proof}

\begin{proposition}\label{prop:octmultipairtwocost}
In Proposition~\ref{prop:octmultipairdoubleglobal} there
is exactly one group of signature index one. It has size
eight, with $|U_1|=1/2$, $U_1<0$ in the positive basis
and $X=0$.
\end{proposition}
\begin{proof}
On the union $J$ of the other groups, outside $A$, write
$u=|U_2|=|U_3|$ and $u_i=U_i|_J$ extended by zero
for $i=2,3$. Thus $\|u\|'^2=1/2$ and
$\|u_i-U_i/2\|'^2=1/4$. As $X\perp U_2$ and $X|_A=0$,
\[
 .1077<\frac{q_2+q_3}2
 \le \frac18\sum_J u(|F_2|+|F_3|)
                 +\frac{\sqrt{e_2}+\sqrt{e_3}}2 .
 \tag{*}
\]
Indeed $E_i\perp U_i$ for $i=2,3$ and we can subtract
$U_i/2$ when estimating $\langle u_i,E_i\rangle'$.

Set $Z=7.5 e_2+14 e_3$. We use the two bounds
\[
 Z+6.5(e_4+e_6+e_7)+22.5e_5<.0403,\qquad
 Z+10e_1<.0157 .
\]
These follow by the exact comparisons of
Section~\ref{sec:octmultipairquartercost}, with the weights
just displayed and the two witnesses in
\rankfile{checks/octmultipairtwocost.py}{\nolinkurl{checks/octmultipairtwocost.py}}.

Suppose first that all signature indices on $J$ are at
least four. Let $H$ be the part of $J$ of indices four
or five. There $|F_2|+|F_3|\le |F_4|+|F_5|$ by the
partition into the two signs of $\eta_1$.
On $J\setminus H$ use $|F_6|+|F_7|$ instead.
Put
\[
 h=\tfrac18\sum_H u^2,\qquad
          \tau=\tfrac18\left|\sum_H u\,\mathrm{sgn}(F_5)U_5\right| .
\]
Since only groups of eight can occur on $J\setminus H$,
$h=0,1/4$ or $1/2$. The respective upper bounds on $\tau$
are $0,3/8,1/2$. Indeed $\tau^2\le 3h/4$,
and $\tau$ is a multiple of $1/8$ by half-integrality,
as every group has size a multiple of four.
By projection off $U_5^\circ$ the term from $|F_5|$
in the sum in $(*)$ is at most
\[
 \frac{\tau}{2\sqrt{60}}+
                \sqrt{(h-4\tau^2/3)e_5}.
\]
Here we used $|q_5|\le 3/(4\sqrt{60})$ and tested
$E_5$ against $u$ times the sign of $F_5$ on $H$.
The three other terms together are bounded by
$\sqrt{(1-h)(e_4+e_6+e_7)}$.
Using $\sqrt{c e}\le we+c/(4w)$ with the displayed
weights, $(*)$ gives
\[
 .1077<.0403+\frac1{120}+\frac1{224}+
       \frac{\tau}{2\sqrt{60}}+
       \frac{h-4\tau^2/3}{90}+\frac{1-h}{26}.
\]
But the right side increases with $\tau$ and remains
below $.107$ in all three cases.

At index one, $|F_2|+|F_3|\le F_1$.
If there are two such groups then they exhaust $J$.
Test as before against $u$ with
$\tau=|\langle u,U_1^\circ\rangle'|\le1/2$ by
the bound $|U_1|\le1/2$ on the groups.
Using $q_1\le3/(4\sqrt{12})$ in the term from
$U_1^\circ$ gives
\[
 .1077< .0157+\frac1{120}+\frac1{224}+
         \frac{\tau}{2\sqrt{12}}+
             \frac{1/2-4\tau^2/3}{40},
\]
again impossible even at $\tau=1/2$.

There remains a single group $B$ of index one.
If $X$ is nonzero there, then $X=U_2$ there by
Proposition~\ref{prop:octmultipairquartercost}.
Since $\|X\|'^2=1/2$ and $\langle X,U_2\rangle'=0$,
this forces $X=-U_2$ on the other groups of $J$.
These must then be eight half positions, contrary to
part (3) of the same proposition. Thus $X=0$ on $B$.
Finally, if $U_1\ge0$ on $B$, repeat $(*)$ just on $B$,
now subtracting $U_i/4$ in the error estimates.
With $F_1\le E_1$ there, this gives
\[
 .05385<\frac{q_2+q_3}4
 \le\frac{\sqrt{e_1}}2+\frac{\sqrt3}4(\sqrt{e_2}+\sqrt{e_3})
 \le\sqrt{5\cdot.00209/8},
\]
a contradiction. The assertion follows.
\end{proof}
\section{A support missing induction at three and five}
\label{sec:octmultipaircodes}

Use $A,B$ from Section~\ref{sec:octmultipairtwocost}.
Write $\mathcal C$ for the rest of the common support,
outside $A\cup B$. In
Proposition~\ref{prop:octmultipairdoubleglobal} this is
either $L^2$ or $N$, since there is exactly one $M$.
All positions on the common support now have $n=4$.
Write $k$ for the signature index on $A$ and $s$ for
the size of a group on $\mathcal C$.

\begin{proposition}\label{prop:octmultipaircodes}
All eight positions on $\mathcal C$ have signature index
four and none meets induction at three or five.
In fact the entire common support misses induction at
five. Also $|X_{40}|\le1/2$.

More precisely, use the binary product of
Section~\ref{sec:octmultisix}, with bits starting at zero
for $\sqrt3,-\sqrt5$ followed by the seven units in
Section~\ref{sec:octmultiunits}, in order. At integral
valuation at five put
\[
     H(b)=\left[\left(5^{-v_5(b)}b\right)^{15}
                  \bmod\sqrt5\right],
\]
where brackets denote the line over $\mathbb F_5$ in
$\mathcal O_K/(\sqrt5)$. For $b=\beta$ on the vacuum
and $b=\alpha_Y/2$ on the common support we obtain,
at the chosen representatives,
\[
\begin{array}{c|r|c}
 &\text{product}&H(b)\\\hline
 \text{vacuum}&0&[\sqrt6]\\
 A,\ k=2&273&[1\pm2\sqrt6]\\
 A,\ k=3&272&[\sqrt3\pm\sqrt2]\\
 B&106&\text{nonintegral valuation}\\
 \mathcal C,\ s=4&105&[\sqrt2]\\
 \mathcal C,\ s=8&105&[\sqrt2]\text{ or }[\sqrt3]
\end{array}
\]
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultipaircodes.cc}{\nolinkurl{checks/octmultipaircodes.cc}}.
On the $60$ records of Corollary~\ref{cor:octmultipairglobal}
the entry $32X_{40}$ has absolute value at most sixteen.
Use the single tightened lattice from that calculation.

\smallskip\noindent\emph{Two ratios.}
Write $R=8Ve_0$ and for $h=1,4$ put
$f_h(Y)=h(p_Y)/p_Y-\chi_4(h)$.
Take coefficients $[j]$ in the basis of
Section~\ref{sec:octmultibase}, starting at zero.
We use
\begin{equation}\label{eq:octmultipaircodes}
       \sum_{Y\in A\cup B\cup\mathcal C}R(Y)^2 T(Y)
                         \equiv0\pmod{64}
\end{equation}
with $T$ ranging over
\[
    [j] f_h\quad(0\le j<8),\qquad
    \tfrac12\big([i]f_h+[i+2]f_h\big)^2
                           \quad(i=0,1,4,5).
\]
For $h=4$ and $j<4$ use only modulus $32$ on the
linear terms. Indeed each linear term gives an integral
conjugate by $V$, by Lemma~\ref{lem:octmulticoordinate}.
For the squares use the proof of
Lemma~\ref{lem:octmultifourthpower}. Each indicated sum
of two coefficients factors modulo two through squaring,
since $x^4\equiv1\bmod2$ and Frobenius is bijective
on $\mathbb F_4$. The vacuum value of $f_h$ is even, so
the conjugate of the coordinate square has even vacuum entry.
The induction contribution to the linear sums vanishes
by Section~\ref{sec:octmultipairglobal}. For the squares,
all four induction weights are divisible by four and
$f_h$ is a multiple of four. The summands at $g,g+2$
agree modulo $64$, since $\sigma_2$ negates the odd
powers of $x$ and the weights are equal modulo $32$.
Thus their sum vanishes modulo $64$.

\smallskip\noindent\emph{Precision and enumeration.}
For a group of size $t=4,8$ use the projective section
modulo sixteen of Section~\ref{sec:octmultipairlocalsets}
with $z=\alpha_Y/2\equiv1\bmod2$.
An odd scalar has no effect on $f_h$. The weight $R^2$
picks out precisely the translates $0,2$ for $t=4$
and $0,2,4,6$ for $t=8$. Indeed the mask at four is
$60$ and the oriented representative has
$2U_2=2U_3=1$. At a translate by $g$ use
$g(h(z)/z-\chi_4(h))$. Take the same lift of $z$
before translating.

Replacing $z$ by $z(1+16u)$ changes the ratio at the
representative by $16(h(z)/z)(h-1)u$ modulo $64$.
In a linear term, pairing $g,g+2$ kills the odd powers
of $x$ and doubles the even ones. Modulo two,
$h(z)/z=1$. On even powers $\sigma_1$ acts trivially
modulo two. For $\sigma_4$ the difference has zero
$\phi$ part modulo two. This gives the precisions
specified above. For a square divided by two, the two
terms of a pair are identical, and changing an even
coefficient sum by a multiple of sixteen changes its
square by a multiple of $64$.

For each group retain the $24$ entries of
\eqref{eq:octmultipaircodes}, the two least powers of
two in Section~\ref{sec:octmultipairdoubleglobal} capped
at $128$, the leading test at three and the two entries
in the displayed table. Use one record for the two
equal groups on $A$, including the factor two in the
moments and in the two terms tested for divisibility.
For each $k$ this gives three distinct records on $A$,
eight on $B$ and $40,26$ on a group of size four, eight
respectively on $\mathcal C$. Match the sums on $A,B$
against the negatives of those on $\mathcal C$, allowing
unordered pairs with repetition in the first case.
Imposing the same minimum and leading conditions as in
Section~\ref{sec:octmultipairdoubleglobal} gives $12,8$
matches respectively for each $k$. Reading their binary
products and their fifteenth powers gives the table.
The product $105$ has signature $\pm\chi_4$.

\smallskip\noindent\emph{Blocks.}
At either odd prime, labels in a common geometric block
have the same reductions of all the global character
values $h(p_Y)/p_Y$. For the inertia generator this
records the parity of twice the valuation, since
inertia changes the sign of the ramified square root.
The first bit of $105$ is one, whereas that of the
vacuum product is zero. This proves the assertion at three.

At five the second bit gives the corresponding parity.
For two integral valuations first scale by rational
powers of five to units. If the labels belong to the
same block, the ratio of these units and all its conjugates
have the same reduction at the chosen prime. The common
residue belongs to $\mathbb F_5^\times$ by Frobenius and
is the same at all primes above five by conjugation.
The two lines $H$ therefore agree. Every induction
label has line $[\sqrt6]$, which occurs nowhere on the
common support. This proves the assertion at five.
\end{proof}

\section{The final angular inequality}
\label{sec:octmultipairlastangle}

\begin{proposition}\label{prop:octmultipairlastangle}
None of the $108$ lifts of Proposition~\ref{prop:octmultipairweak}
can occur.
\end{proposition}

\begin{proof}
Use Propositions~\ref{prop:octmultipairtwocost}
and~\ref{prop:octmultipaircodes}. Keep the sets $A,B$
of Section~\ref{sec:octmultipairtwocost}, of sizes sixteen
and eight, and write $\mathcal C$ for the remaining eight positions
of $\mathcal U$. On all three sets $|U_2|=|U_3|=1/2$.
The signature indices on $B,\mathcal C$ are one and four respectively.
Work in the positive basis.

\smallskip\noindent\emph{The estimate at five.}
Let $P$ denote projection to full twist one.
Use the compressed operators of
Section~\ref{sec:octmultianglesgram} on binary type four.
Denote by $J$ the Weyl compression at three and $H$
the normalized Weyl compression at five, so their
coordinates are $j'$ and $a$ there.
Both $JW_4$ and $HW_4$ vanish on $\mathcal C$ by
Proposition~\ref{prop:octmultipaircodes}, since the
local Weyl matrices preserve their respective geometric
blocks and $W_4$ is supported on induction. Put
\[
        L=P F_4+\frac{8I+19J-7H}{40\sqrt5}\,W_4,\qquad
                   e_*=\|L\|'^2 .
\]
Then $L|_{\mathcal C}=F_4|_{\mathcal C}$. We will use the joint bound
\begin{equation}\label{eq:octmultipairlastangle}
                27 e_1+17 e_2+42 e_3+14 e_*<.0451,
\end{equation}
with the first three costs of
Section~\ref{sec:octmultipairquartercost}.

Here are the details of the check by
\rankfile{checks/octmultipairlastangle.py}{\nolinkurl{checks/octmultipairlastangle.py}}.
At conductor five keep the Weyl factors separate in
\eqref{eq:mbrays}. Take $x=1,-1/2$ of respective masses
$1/24,23/24$, since $t=1$ and $r=-7/16$.
The triples and the added cost on this mode are
\[
 \begin{gathered}
   (P',Q',Z')=(xj'aw,-j'aw,-xk'aw),\\
      \frac{14}{5}
           \left(P'+\frac{8+19j'-7a}{40}\right)^2,\\
   (j',k')=(1,1),\ (-1/3,1),\ (0,-1/2),\qquad
                 a=\pm1,\qquad w=1,-1/7 .
 \end{gathered}
\]
In fact the coordinate of $P F_4$ is $P'/\sqrt5$,
and the term in parentheses gives the coordinate of
$\sqrt5 L$. Each summand inside the square uses at
most one coordinate per prime. As in
Section~\ref{sec:octmultianglesgram}, independent
endpoint replacements conditional on a joint
spectral value preserve the first moments and
can only increase the mean square. Thus the mean
of the added cost bounds $14 e_*$ from above.
Apply the comparison of
Section~\ref{sec:octmultipairquartercost} with
weights $27,17,42$ on the first three costs
and this additional term. Before taking tangents,
the coefficients on $q_1^2,q_2^2,q_3^2$ in the lower
estimate of the negative of the left side of
\eqref{eq:octmultipairlastangle} are $36,34,84$.
The \rankfile{checks/octmultipairlastangle.py}{verifier} uses the same interval and centers,
and the stated comparison has margin greater than
$10^{-7}$.

\smallskip\noindent\emph{Testing two columns.}
Define the test vectors
\[
      v_2=2U_2|_{B\cup \mathcal C},\qquad v_3=2U_3|_B
\]
by extension by zero. Since $X|_A=0$ and $X\perp U_2$,
we have $v_2\perp X$. We also have
\[
 \langle v_2,U_2\rangle'=1,\quad
 \langle v_3,U_3\rangle'=1/2,\quad
 \|v_2-U_2\|'^2=1,\quad
 \|v_3-U_3/2\|'^2=3/4 .
\]
Consequently the definitions of $E_i$ and $E_i\perp U_i$
give
\[
 q_2+q_3/2
 \le -\langle v_2,F_2\rangle'-\langle v_3,F_3\rangle'
                +\sqrt{e_2}+\sqrt{3e_3/4}.
\]
On $B$, $|F_2|+|F_3|\le F_1$, using $F_0=0$
as in Lemma~\ref{lem:octmultipairlimits}.
On $\mathcal C$, $|F_2|\le F_4$. Thus the two terms involving
$F_i$ on the right have sum at most
\[
            \langle\mathbf1_B,F_1\rangle'
                 +\langle\mathbf1_{\mathcal C},L\rangle'
            \le q_1/3+\sqrt{2e_1/3}+\sqrt{e_*}.
\]
Indeed $\langle\mathbf1_B,U_1^\circ\rangle'=-1/2$
and $\|U_1^\circ\|'^2=3/4$, so projection off
$U_1^\circ$ leaves squared norm $2/3$.

Now \eqref{eq:octmultipairlimits} gives $q_2+q_3/2>.1644$,
while $q_1/3\le1/(4\sqrt{12})$ by the first mass.
Using $\sqrt{ce}\le we+c/(4w)$ with the weights of
\eqref{eq:octmultipairlastangle}, we obtain
\[
 .0922<q_2+q_3/2-q_1/3
   <.0451+\frac1{162}+\frac1{68}+\frac1{224}+\frac1{56}
   <.0884 .
\]
This contradiction proves the proposition.
\end{proof}

\subsection{Exhaustion at valuation seven}\label{sec:reviewseven}

\begin{corollary}\label{cor:octmultiendseven}
In the even-norm case of degree eight with
$K=\Q(\sqrt2,\sqrt3,\sqrt5)$ the valuation $v_2(D)=7$
is impossible.
\end{corollary}
\begin{proof}
By Propositions~\ref{prop:octmultiupper} and~\ref{prop:octmultinormal}
and Corollary~\ref{cor:octmultisixteen}, the order
of $T_2$ is sixteen. Take $j=0$ in
Proposition~\ref{prop:octmultilow}. By
Proposition~\ref{prop:octmultiproper}, every possibility
lies among $1\,596\,662$ signed lifts over $9\,208$ projections.

The first two rows below allow, respectively, the first
and second alternatives of Section~\ref{sec:octmulticlip}.
The next two rows are outside that test. There we
separate the further pairs of Section~\ref{sec:octmultipairsieve}
from their complement. The counts follow by summing
the rows in Corollary~\ref{cor:octmultibranches}.
\[
\begin{array}{l|r|l}
 \text{alternative}&\text{lifts}&\text{last exclusions}\\\hline
 4Ve_0\text{ integral}&389\,000&
     \text{Proposition~\ref{prop:octmultimatchend}}\\
 4Ve_0\text{ nonintegral}&535\,254&
     \text{Propositions~\ref{prop:octmultihalfclose}
      and~\ref{prop:octmultiphaseclose}}\\
 \text{further pairs}&374\,862&
     \text{Propositions~\ref{prop:octmultipairfive},
      \ref{prop:octmultipairsquare} and~\ref{prop:octmultipairlastangle}}\\
 \text{complement}&427\,930&
     \text{Propositions~\ref{prop:octmultifourfinish},
      \ref{prop:octmultisevenend} and~\ref{prop:octmultiquarterclose}}
\end{array}
\]
A lift can allow both of the first two alternatives,
since the projection and the restored coefficients
need not determine the vacuum column of $V$.
Their intersection has $130\,384$ lifts. Hence
\[
 389\,000+535\,254-130\,384+374\,862+427\,930=1\,596\,662 .
\]
Excluding a lift in the intersection requires excluding
both alternatives.

For the last row, Proposition~\ref{prop:octmultisevenrows}
bounds the number of lifts by $121\,024$. By
Proposition~\ref{prop:octmultifourmodes}
and Corollary~\ref{cor:octmultifourmodes},
at least one of $b_8,b_{24},b_{40},b_{120}$ vanishes
on $58\,320$ of these candidates. All four masses
are positive on the other $62\,704$.
Corollary~\ref{cor:octmultisevenend} excludes the former.
Among the latter, Corollary~\ref{cor:octmultifourfinish}
forces four odd quarters. The proof of
Corollary~\ref{cor:octmultiquarterclose} excludes
this case by Proposition~\ref{prop:octmultiquarterclose}.

On the further pairs the $13\,494$ lifts in
Proposition~\ref{prop:octmultipairjoint} involve
$(3,7),(2,7)$ or $(2,3)$ in binary notation.
Proposition~\ref{prop:octmultipairfive} excludes the first pair.
Together, Propositions~\ref{prop:octmultipairtworanks}
and~\ref{prop:octmultipairtrace} bound the other two pairs
by $228$ and $444$ lifts in the order given. The union
of all four rows therefore has at most $672$ possible lifts
(Corollary~\ref{cor:octmultiquarterclose}).

Corollaries~\ref{cor:octmultipairhalf}
and~\ref{cor:octmultipairsquare} exclude the $228$
at $(2,7)$, in two parts of $48$ and $180$.
For the $444$ lifts at $(2,3)$, the successive bounds
are $144$ by Corollary~\ref{cor:octmultipairhigh}
and $108$ by Corollary~\ref{cor:octmultipairfinaleight}. Of these the $48$ above
projection $7638$ fail the global moment test
(Corollary~\ref{cor:octmultipairglobal}).
For the $60$ above projection $12804$ we pass to
lists of groups on the common support. The numbers
$48$ and $13$ in Propositions~\ref{prop:octmultipairglobal}
and~\ref{prop:octmultipairdoubleglobal} count \rankfile{checks/octmultipairglobal.cc}{these lists},
each of which could cover several lifts.
The last eight positions always have the same signature
and miss induction at the same two primes. Thus the
one estimate of Proposition~\ref{prop:octmultipairlastangle}
finishes the proof.
\end{proof}

\subsection{A simultaneous check on the signs}\label{sec:octmultifamilies}

In the output of Proposition~\ref{prop:octmultiproper}
fix a projection, including the order and the lattice
$E$. This already fixes $X_8,Y_8$. Fix also the absolute
values of the other ten entries $X_d,Y_d$ for
$d=12,60,40,24,120$. We call the lifts with these data
a family. Identify the signs on the nonzero entries
among the ten with bits, so the sign of a product is
a linear form over $\F_2$. We use the products
\[
\begin{array}{lll}
 A=X_{60}X_{40}X_{120},& B=X_{60}X_{24},&
 C=X_{40}X_{24}X_{120},\\
 D'=Y_{40}Y_{24}Y_{120},& E'=Y_{60}Y_{24}.
\end{array}
\]
A product is used only when all its factors are nonzero.

\begin{proposition}\label{prop:octmultifamilies}
Every family is an affine subspace of the sign space
of codimension at most two. The following table gives
a defining system by listing the products whose signs
are prescribed within the family.
\[
\begin{array}{c|rrrrrrr}
 \text{prescribed signs}&\text{none}&A&B&C&D'&A,E'&B,E'\\\hline
 \text{families}&52\,275&1\,632&320&66&48&160&16
\end{array}
\]
Of these $54\,517$ families, only $52$ are divided in
any of the $84$ lists specified by the \rankfile{checks/octmultifamilies.py}{verification
program} below. Each division keeps exactly the half
with $X_{24}Y_{24}<0$. Splitting those families in advance
therefore gives $54\,569$ parts for which every list,
and hence every union or difference of lists, consists
of whole parts.
\end{proposition}

\begin{proof}
Use \rankfile{checks/octmultifamilies.py}{\nolinkurl{checks/octmultifamilies.py}}.
Read the records in the format of
Section~\ref{sec:octmultilift}, keeping the indices of
Section~\ref{sec:octmultisplit}. Group by the fixed
data above. Check distinctness of the sign vectors and
constancy of the two support flags and the additional
support data stored with each record. In a family of
$m$ nonzero coordinates, compare the signs of the five
products with their signs on any one member, omitting
zero products. If $c$ signs are constant, the test
gives $c\le2$. These linear forms are independent since
any two of the five are distinct and nonzero on the
ambient sign space whenever defined. The number of
distinct vectors is $2^{m-c}$ in every case. This proves
equality with the affine solution set. The numbers of
lifts at $c=0,1,2$ are respectively
\[
             1\,564\,550,\qquad29\,968,\qquad2\,144 .
\]

For each subsequent list, check that its records are
distinct members of the original set and count its
intersection with every family. The only intermediate
sizes occur in the pair calculations of
Sections~\ref{sec:octmultipairrows},
\ref{sec:octmultipairtags} and~\ref{sec:octmultipairsmall}.
There are two divisions in the first, both repeated
among the same $52$ in each of the other two.
These $52$ families lie over eight projections and
contain $1\,500$ lifts. In each, $|X_{24}|=|Y_{24}|=1/2$.
The two signs of the product occur equally often,
and every retained member of a divided family has
negative product. This proves the assertion.
\end{proof}

For example the two rows of Section~\ref{sec:octmultipairsquare}
give four and eight families. All their free signs occur.
The assertion concerns membership in lists of necessary
data. It does not assert that changing signs preserves
the existence of a category.%

\rankchapter{octmultiwaverows}{The last exclusions at \texorpdfstring{$v_2(D)=13/2$}{dyadic valuation 13/2}}{%
We return to $v_2(D)=13/2$. The projections split into
five cases with a pair of half masses and the case $L_{60}>0$.
We exclude each case and conclude the proof of the classification.}
\section{The rows on the common support at twenty-four and one hundred twenty}
\label{sec:octmultiwaverows}

Assume $v_2(D)=13/2$ and that the only nonzero masses
at sixteen are $b_{24}=b_{120}=1/2$.
Retain the notation $C,V,U_3,U_7,\mathcal U$ of
Section~\ref{sec:octmultiwave}. We number the profiles as in
Section~\ref{sec:octmultiwavepeak}.

\begin{proposition}\label{prop:octmultiwaverows}
Profiles seven, eight and nine are impossible.
At most $85272$ signed assignments on $87$ orders can occur.
In profiles one to three every position of $\mathcal U$
has dimension a unit at two and misses induction at three.
In profile six all eight positions lie in a single
orbit, with $v_2(128p_Z)=3/2$.
\end{proposition}

For the designation of a row in this section we take
just the entries of $U_3,U_7$ and the seven $x$ coordinates
of Section~\ref{sec:octmultifour}. An orbit consists
of the translates of this record up to simultaneous sign.
We distinguish this from the orbit of a simple label of
the center, which can be longer. Each record occurs with
the same multiplicity as its translates.

\subsection{Even multiplicity for the shortest rows}

Let $A$ be the four positions where $U_3$ and $U_7$ agree,
and $H=\ker\eta_4=\{0,1,2,3\}$ in binary notation.
Orient the coordinate vectors on $A$ by the signs of $U_3$.
Write $e_g$ for the induction position at $A_g$,
$N=4V$, $f_g=f(A_g)$, and use $\sum_H f$ for $\sum_{g\in H} f_g$.
We have
\[
             N e_0=4 e_0-\sum_{g\in H}\eta_3(g)e_g
                               +\sum_{Z\in A} e_Z
\]
in these orientations. In particular $N$ is integral by
Verlinde, being multiplication by its vacuum column.
For $Y\in A$ put $r_Z=N_{Y,Z}$ on $A$, in the same
orientations. Then
\[
           \sum_A r_Z=0,\qquad \sum_A r_Z^2\le12 .
\]
Indeed $V$ maps $U_3+U_7$ to $W_3+W_7$, and four of
the sixteen units of squared norm of the row are on
induction.

Take $f=\lambda_h$, $h\in G$, with
$\lambda_h(Z)=C_{Z,A_h}/c_Z$ on the block at two,
where $c_Z=C_{Z,0}$. As in \eqref{eq:mfnsums}
and~\eqref{eq:mfnweighted}, the entries at $(0,0)$
and $(Y,0)$ give
\begin{align}
        8 f_0-\sum_H f-\sum_A f &\equiv 0\pmod{16},\nonumber\\
        4 f_0-\sum_H f+\sum_A r_Z f(Z)&\equiv 0\pmod{16}.
                                      \label{eq:mwroff}
\end{align}
The same congruences hold for $f^2$ modulo thirty-two.
Indeed use Lemma~\ref{lem:localadjacent} on dyadic twist
one, with $T_2^{16}=1$.

We claim that any row orbit of size two has even
multiplicity. Its positions in $A$ all have the same
record after orientation. Write $B$ for this set.
It is preserved by the local diagonals at two, which
act through $H$ on the records. Sum \eqref{eq:mwroff}
over $Y\in B$. The last term
\[
           \sum_{Y\in B,\, Z\in A} N_{Y,Z}\lambda_h(Z)
\]
is rational. In fact the diagonals agree with ordinary
permutations on the oriented $A$, up to the common sign
$\eta_3$, and commute with $N$ since an odd square
fixes the parameter eight modulo sixteen. The Galois
action on $C$ translates $\lambda_h$ by these same
permutations, by Lemma~\ref{lem:localcolumns} and
symmetry. They account for the full Galois group of
the local cyclotomic field. By
Lemma~\ref{lem:octmulticommonval} there is an $h$ with
\[
               v_2(4 f_0-\sum_H f)=7/2 .
\]
For odd $|B|$ a rational number would therefore have
valuation $7/2$, proving the claim.

\subsection{Projecting the row tests}

We describe the calculation in
\rankfile{checks/octmultiwaverows.cc}{\nolinkurl{checks/octmultiwaverows.cc}}. Repeat the row
test at dyadic twist one of Section~\ref{sec:octmultifour}
at $q=32$, with the translated rotation congruences
through thirty-two and zero off-induction coordinates at
sixteen and above. In the order $12,60,8,40,24,120,5$
use $u_{24}=u_{120}=64$ by translation and orientation.
Order the remaining entries as the other five $u$'s,
the seven $z$'s, then the seven $x$'s. Impose the zero
coordinates and the equalities for zero denominators in
the three-column bound there. Apply triangular elimination
modulo $2^{18}$ and use just the restrictions on $x$.
This projects out the twelve entries at the beginning
of the list.

As before, use the local valuation test on $C$ and the
stable tests on the extra ratio with induction values
$C_{Z,A_g}/c_{A_g}$, including the closed linear functionals.
For an orbit size $s$, use the upper bounds on
$s x_d^2$ from the sums of squares. In the descending
choice of $x$ the first nonzero entry increasing the
orbit size may have its sign fixed to be positive.
Indeed there is then a signed translation fixing the
previous entries and reversing this one.

Form the multisets of total size eight. The size-two
orbits may be taken in pairs by the preceding argument.
Thus we can use a single orbit of eight or two groups
of four, including paired copies. Require the upper
bounds on the seven sums of squares of $x$ and
\[
       \sum_{\mathcal U} x_d(Z) (U_l)_Z=8q X_d,
               \qquad (d,l)=(24,3),(120,7),
\]
by the mixed Gram entries. At conductor eight impose
also the strict bound of
Proposition~\ref{prop:octmultiwave} on the part of the
sum over positions with $v_\pi(128c_Z)=2$. Use the two
congruences above
including the squares for all $h$, also after translation
of all positions by $4$, with the same four $r_Z$.
These entries are unchanged under simultaneous translation
and the corresponding orientation. Thus the test has only
three integer unknowns, by the zero sum. Test the linear
system modulo thirty-two and require a solution within
the squared norm bound. For the four entries on $A$, use
the translates by $H$ in a size-eight orbit, two distinct
records from the $H$ translates in each orbit of four,
and the one record twice for a paired copy.

There are now only two possibilities.
Write $n=v_\pi(128c_Z)=v_\pi(128p_Z)$.
In the first, $n=2$ throughout, with one orbit of eight
or two row orbits of four. In the second, $n=6$
throughout, with a single row orbit of eight in profile
six. Thus the latter is an orbit of labels as well.
A row with $n=2$ has dimension a unit at two, so we
can use Proposition~\ref{prop:octmultiwave} on it.

\subsection{The signatures}

For a position of dimension a unit at two, calculate
the signatures of $128p_Z$ as in
Section~\ref{sec:octmultiwave}, without imposing
a condition at three. Use the final $E$. When two
different size-four row orbits occur, all nonzero
binary modes of $p_Z$ are negative on a common
stabilizer element if that element negates its row.
Indeed the two orbits have multiplicity one, so the
diagonal fixes the label with the required sign.
In particular if the $x$ coordinates use only binary
indices $1,5,3,7$, the element $1$ acts by $-1$
and only those four modes need be allowed. Otherwise,
including for two identical row orbits, allow all
nonconstant modes.

In all profiles except the first we have
\begin{equation}\label{eq:mwrfive}
                  (p'_5)^2+(p'_3)^2>B_5
\end{equation}
with binary indices as in \eqref{eq:octmultiwave}.
It is therefore impossible for all the positions to
have signature $\pm\eta_5$. Indeed in that case
$|(S W_5)_Z|\ge |(S W_3)_Z|$ on $\mathcal U$,
and $\sum_Z (U_3)_Z(S W_3)_Z=8p'_3$.
Use Cauchy's inequality, including also induction in
the bound \eqref{eq:mfpsquare} for $W_5$.
The verifier \rankfile{checks/octmultiwaverowsbound.py}{\nolinkurl{checks/octmultiwaverowsbound.py}}
uses the second endpoint test of
Section~\ref{sec:octmultiwave} with the same lower
endpoints and addition
\[
              -2u p'_5-2v p'_3-u^2-v^2-B_5 .
\]
Here the endpoint contribution to $B_5$ is the
square of the first coordinate at conductor sixty,
divided by sixty. The \rankfile{checks/octmultiwaverowsbound.py}{data} after the profile and
the lower endpoint are the thirteen coefficients of
that test on scale $10^6$. Both endpoint margins exceed
$10^{-6}$ before division by eight.

Here are the results. The first three columns after
the profile count signed assignments before the row test,
after the congruences on $A$, and admitting at least
one arrangement with $n=2$ passing the signature test,
respectively. For the last column use \eqref{eq:mwrfive}
as well, and restore the assignments admitting a row orbit
with $n=6$. Some of the latter also occur in the preceding
column.
\[
\begin{array}{r|rrrr}
 &\text{initial}&\text{congruences}&n=2&\text{remaining}\\\hline
 1&321864&57816&57816&57816\\
 2&51696&10800&10800&10800\\
 3&194028&90732&90732&15516\\
 6&1140&1140&960&1140\\
 7&1416&1416&1416&0\\
 8&10128&9360&9360&0\\
 9&986&950&950&0
\end{array}
\]
Every remaining arrangement at $n=2$ uses two row
orbits of four with nonzero modes among $1,5,3,7$ only.
In profile six the $n=2$ arrangements are all excluded
by \eqref{eq:mwrfive}. This proves
Proposition~\ref{prop:octmultiwaverows}.%

\section{The orbit of eight with even dimension}
\label{sec:octmultiwavefull}

\begin{proposition}\label{prop:octmultiwavefull}
In Proposition~\ref{prop:octmultiwaverows} profile six
is impossible. The first three profiles allow at most
$84132$ signed assignments on $63$ orders.
\end{proposition}

\begin{proof}
In profile six orient a representative $Y$ by
$(U_3)_Y=(U_7)_Y=1$ and let $Y_g$ be its translates
by the signed diagonals. The representative can itself
be a negative coordinate vector. Write $p_Y$ and
$c_Y$ with this sign. The eight underlying labels
are distinct. Thus for every $h$ we can apply the
congruences of Section~\ref{sec:octmultiwaverows}
with the entries on $A$ indexed by $g=0,1,2,3$
in that order. Use also their translates by $4$.
For the local ratios at $A_h$ retain the set of
all four-tuples of weights satisfying those tests.

Now keep the same weights and use the single function
$f(Z)=p_Z/c_Z$, and its square, as in
Section~\ref{sec:octmultifour}. In particular, writing
$\alpha=128p_Y$, $\beta=128p$, we use
\[
              f(A_g)=\frac{g(\beta)}{128c_{A_g}},
   \qquad f(Y_g)=\frac{g(\alpha)}{128C_{Y,A_g}} .
\]
Indeed signed diagonal covariance at the global
matrix gives the numerator. At the dyadic matrix
the odd diagonals commute with $C$, while moving
a dyadic diagonal through $C$ inverts it, with the
same action on the induction labels. The signs in the
ratio cancel.

Use $\alpha=2\rho^2 a$, $\beta=\rho^2 b$.
We have $\rho^2=3-\sqrt3+2x'\equiv1+\mathrm i\bmod2$,
by the embedding of Section~\ref{sec:octmultibase}.
Consequently $128c_{A_g}/\rho^2$ and
$128C_{Y,A_g}/(2\rho^2)$ have residue one, since the
dyadic cyclotomic extension has residue field $\F_2$.
The same holds for $b$ by Section~\ref{sec:octmultiunits}
and hence for $a$ by Lemma~\ref{lem:localentry}.
Use all eight modes for $\beta$ and the seven nonconstant
modes for $\alpha$ in the sections of
$\Lambda=\beta R_0$ of Section~\ref{sec:octmultisparse},
with the final $E$.
For $a$ start with the section divided by $\rho^2$,
intersect with $2\mathcal O$ and divide by two.
Take both lists modulo sixteen with the projective
tests of Section~\ref{sec:octmultiwave}. The equations
are homogeneous under a common odd scalar on $a,b$.
Use projective representatives for both lists, then
multiply the induction sums and targets below by each
odd residue $k$ modulo sixteen for $f$ and by $k^2$
modulo thirty-two for $f^2$. This restores every
relative scalar. Drop the signature $\pm\eta_5$ for $a$ by
\eqref{eq:mwrfive}, since the entire support is
a single orbit.

The calculation in \rankfile{checks/octmultiwavefull.cc}{\nolinkurl{checks/octmultiwavefull.cc}}
first matches the two sums at the induction positions,
using $f$ and $f^2$. For each match it compares
the weighted sums with the targets
\[
              \sum_{g\in H} f(A_g)-4f(A_0),
     \qquad \sum_{g\in H} f(A_g)^2-4f(A_0)^2
\]
and also the translates by $4$. The respective
moduli are sixteen and thirty-two. Knowledge of
$f$ modulo sixteen suffices for both. The $1140$
assignments use $14$ lattices $E$, with $380$
choices of $E$ and the induction row of $C$.
Including the row at $Y$ gives $532$ distinct
tests. None admits a match with the required weights.
\end{proof}
\section{The induction block at three for the pair \texorpdfstring{$24,120$}{24,120}}
\label{sec:octmultiwaveblock}

\begin{proposition}\label{prop:octmultiwaveblock}
In the first three profiles of
Proposition~\ref{prop:octmultiwavefull} the eight induction
labels belong to one geometric block at three. There
are at most $32568$ signed assignments on $24$ orders.
\end{proposition}

\begin{proof}
The first assertion needs just one linear combination
of the three vacuum moments. We give the details since
the argument does not depend on the individual signs.

Suppose that induction meets more than one block at three.
The partition is translation invariant by the diagonals,
and inertia at three cannot separate two conjugates.
Thus there is a nonconstant binary character $\eta_t$
constant on each part, with $t=2,4$ or $6$. Multiply
the coordinates of each of these blocks by the
corresponding sign. On the union of the blocks this
operator commutes with $S_3,T_3$ by block preservation.
It carries $W_i$ to $W_{i\oplus t}$, where $\oplus$
is binary addition. Since $W_0$ is fixed, so is $W_t$.

For $i=2,4,6$ take the three endpoints
\[
          (j,k)=(1,1),\quad(-1/3,1),\quad(0,-1/2)
\]
at three in \eqref{eq:mbrays}. At $i=t$ only the
first occurs. On the other two modes we may use
the same marginal distribution of these endpoints.
Indeed the two local spectral measures at three agree
by the sign operator. In the joint resolution with
the other primes, replace each spectral pair by its
barycentric combination in this triangle. Its mean
is unchanged and the marginal weights depend only on
the original measure at three.

Bound $8(4p_0+2y_0+z_0)$ from below. The constant
term is seven and each conductor $d$ divisible by three
contributes at least $-4/\sqrt d$, by the two levels
in Section~\ref{sec:octmultibase}. At $8,5,40$
the lower bounds for fixed $(j,k)$ are respectively
\[
  L_2=\frac{\min\{s(4j-k),-s(4j-k)/5\}}{\sqrt8},
  \qquad
  L_4=-\frac{|4j-k/2|}{\sqrt5},
  \qquad
  L_6=-\frac{|4j+k|}{\sqrt{40}},
\]
where $s=\pm1$ with equal total masses at eight.
Here we used $X_8=0$, $a_8=a_{40}=1$, and the sole
pair $(X,Y)=(-1/2,-1)$ at five in \eqref{eq:mbrays}.

For either sign and any two of these three expressions,
their sum is least at $(1,1)$. Indeed only $L_2$ can
decrease on changing the endpoint. The largest possible
decrease is $(7/3-3/5)/\sqrt8$, less than each of
$(7/2-11/6)/\sqrt5$ and $(5-1/2)/\sqrt{40}$,
lower bounds on the corresponding increases.
Thus the two modes with equal marginal distributions
cost at least their sum at the first endpoint. When
one is $i=2$, couple the two measures by the common
endpoint, keeping the sign there. Averaging the signs
now gives
\[
 8(4p_0+2y_0+z_0)\ge
  7-\sum_{d\in\{12,60,24,120\}}\frac4{\sqrt d}
    -\frac9{5\sqrt8}-\frac7{2\sqrt5}-\frac5{\sqrt{40}}
   >8\cdot .1443 .
\]
This contradicts $p_0<2^{-1024}$,
$|y_0|\le\sqrt{8p_0}$ and $z_0<1/7+2^{-450}$
from Sections~\ref{sec:octthird} and~\ref{sec:octenergy}.

For the count use the third-power code of
Section~\ref{sec:octmultifivecontact} on $\beta=128p$.
The one-block result means that $r_3(\beta)$ of
Section~\ref{sec:octmultisecond} transforms by a
single character. In fact the ratios
$h(\beta)/\beta$ have the same residue on all
translates, by comparing the values of the central
characters on $A_h$. The projective tests in
Section~\ref{sec:octmultiwave} here give even valuation
in powers of $\sqrt3$, so that $r_3$ is defined.
The character cannot be constant. Otherwise, after
removing the valuation, the conjugates all have the
same nonzero residue, contradicting
$\Tr(\beta)=128$ since $v_3(\beta)<0$.
The three lines are therefore those of
$\sqrt2,\sqrt5,\sqrt{10}$. In the \rankfile{checks/octmultiwaveblock.cc}{verifier} these have
codes $162,4428,164$, respectively, obtained by taking
the smallest normalized base-three encoding on the
orbit and doubling for the parity bit.

Use the list of $\beta/\rho^2$ modulo sixteen on
the final $E$ as in Section~\ref{sec:octmultiwavefull}.
Restore all odd multiples modulo sixteen. Test first
that one of the three codes occurs and then
that some such residue satisfies the linear system
for $\beta$ of Section~\ref{sec:octmultilow}. For the
latter use the triangular equations left on the
residue coordinates after elimination. Here are the
counts in \rankfile{checks/octmultiwaveblock.cc}{\nolinkurl{checks/octmultiwaveblock.cc}}.
\[
\begin{array}{c|rrr}
  \text{profile}&\text{initial}&\text{code}&
             \text{also linear equations}\\\hline
  1&57816&25248&22560\\
  2&10800&5280&4320\\
  3&15516&7848&5688\\\hline
   &84132&38376&32568
\end{array}
\]
The last column uses $21$ lattices $E$.
\end{proof}

\begin{corollary}\label{cor:octmultiwaveblock}
In these three profiles $X_{24}Y_{24}\le0$.
There are at most $21864$ signed assignments on
$24$ orders.
\end{corollary}
\begin{proof}
Use the joint spectral resolution of
Section~\ref{sec:octmultianglesgram} on $e=W_3/\sqrt8$.
Here $h$ is the sign of $V$ and $x-y'=(x+y')h$.
The image $Ve=U_3/\sqrt8$ is supported away from the
blocks meeting induction at three, by
Proposition~\ref{prop:octmultiwaverows}. Thus
$\mathbb E[hj']=0$. Since $\eta_3(5)=-1$ and
$-1/5\le aw\le1$, we have
\begin{align*}
 L&=-\sqrt{24}(\widehat p_3+\widehat y_3/2)
       =-\mathbb E[(x+y')h j'aw]\\
  &\le 3/5-(2/5)\mathbb E[(x+y')h j']
    \le 1-(2/5)|X_{24}+Y_{24}|.
\end{align*}
Indeed $|x+y'|=1$, so that in the last expectation
we can subtract the sign of $X_{24}+Y_{24}$ from
$x+y'$ and then use $|hj'|\le1$.

The coefficient lists give $|X_{24}|=1/4$ and
$|Y_{24}|\in\{0,1/2\}$. A positive product would
therefore give $L\le7/10$. At conductor eight
the two signs have equal masses and the two extreme
negative contributions to the mean of $xj'aw$ are
$-1/3,-1$, one for each sign. At five the dyadic pair
$(x,y')=(-1/2,1)$, with $Q'=-y'j'aw$, contributes to
the normalized combination
$P'+Q'/2$ with absolute value at most one, as at all
the remaining conductors. Consequently
\[
 8(2p_0+y_0)\ge 3-2\left(
 \frac1{\sqrt{12}}+\frac1{\sqrt{60}}+
 \frac7{10\sqrt{24}}+\frac1{\sqrt{120}}+
 \frac2{3\sqrt8}+\frac1{\sqrt{40}}+\frac1{\sqrt5}
 \right)>.014 ,
\]
a contradiction. The sign test in
\rankfile{checks/octmultiwaveblock.py}{\nolinkurl{checks/octmultiwaveblock.py}} leaves
$15168,2880,3816$ assignments, respectively, with
$X_8=X_{40}=0$ throughout.
\end{proof}
\section{Two further columns exclude the pair \texorpdfstring{$24,120$}{24,120}}
\label{sec:octmultiwaveend}

\begin{proposition}\label{prop:octmultiwaveend}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=13/2$,
the case $b_{24}=b_{120}=1/2$ is impossible when
$b_8=b_{40}=0$.
\end{proposition}

We use the two modes of conductor divisible by eight
on which the second dyadic mass vanishes.
Each must place more than half its squared norm on
blocks meeting induction at a particular odd prime.
We show that the two requirements force the same labels
to meet induction at both primes, and that their signs
would cost too much in one of the two columns.

\subsection{Three inequalities}

Continue from Corollary~\ref{cor:octmultiwaveblock}.
Use binary indices $i$ on vectors, conductors $d$ on
the parameters of Section~\ref{sec:octmultibase}, and put
\[
 e_i=W_i/\sqrt8,\qquad
 b_i'=PCW_i,\qquad P_i=-\sqrt d\,\widehat p_i
                 \qquad(i=2,6).
\]
The vectors $b_i'$ have norm one, with odd twist one
and no induction component, since $a_8=a_{40}=1$,
$X_8=X_{40}=0$. Here $C=S_2$ and $P$ projects to dyadic
twist one. On these types the compression
$\sqrt8 PCP$ is self-adjoint of norm at most one.
It sends $e_i$ to $b_i'$ and $b_i'$ to $e_i$.
Indeed the first equality preserves norm, so the square
fixes $e_i$. This operator commutes with the odd factors.

We have
\begin{equation}\label{eq:mwendsep}
 -\langle b_2',S_3 e_2\rangle>.48,\qquad
 -\sqrt5\langle b_6',S_5 e_6\rangle>.71,\qquad
                   P_2+P_6>3/2 .
\end{equation}
In particular more than half the squared norm of
$b_2'$ lies on labels meeting induction at three.
Indeed subtract $1/3$ from the compression as in
Section~\ref{sec:octmultiwave}, obtaining a squared
mass greater than $9(.48)^2/4$. For $b_6'$ the analogous
squared mass at five is greater than $(.71)^2>1/2$,
since the normalized compression at five has norm at
most one and preserves the union of the blocks.

We detail the inequalities in
\rankfile{checks/octmultiwaveendbound.py}{\nolinkurl{checks/octmultiwaveendbound.py}}.
Use the lower endpoints of Section~\ref{sec:octmultiwave}
and its second estimate with weights $x,y,t,w$ on
$p_0,y_0,z_0,E_*$, respectively, and the seven
tangencies $r_g$. To eight times this estimate add
\[
       c(L-9/10)+F-F_0,\qquad c\ge0,
\]
where $L$ is as in Corollary~\ref{cor:octmultiwaveblock}
and $F>F_0$ is the inequality being tested. This addition
is nonpositive under the negation of the claim.
Use the triples of Section~\ref{sec:octmultibase}.
At twenty-four $L$ has value $-P'-Q'/2$ in the notation
of Section~\ref{sec:octmultianglesgram}.
The first test uses the coordinate $-x'j'$ at eight
as in Section~\ref{sec:octmultiwave}, with
$x'=\pm1$ the first dyadic sign. In the second test
at forty, write the triples as
\[
                (s j' v,0,s k'v),\qquad
           s=\pm1,\quad -1/7\le v\le1 .
\]
Here $s$ is the dyadic sign times the normalized
Weyl coordinate at five, after splitting the latter
between its two endpoints. The remaining product $v$
is over primes greater than five, so its two endpoints
suffice. The extra coordinate is $-s$.
This splitting preserves its expectation by joint
spectral resolution. For the last test use $-P'$ at
both modes. The \rankfile{checks/octmultiwaveendbound.py}{verifier} lists the profile and test
number starting at zero, then $x,y,t,w,c,r_1,\ldots,r_7$
on scale $10^6$. The minimum exceeds
$8(tz+wB(z))$ at both endpoints by more than $10^{-3}$,
using the radical estimates of
Section~\ref{sec:octmultifivepair}.

\subsection{The common part of the two supports}

Write $x_i(Z)=32\sqrt8\,(b_i')_Z$ for $i=2,6$.
Retain $\mathcal U$ of Proposition~\ref{prop:octmultiwave}.
Both new columns vanish on $\mathcal U$ by
Section~\ref{sec:octmultiwaverows}. Write $\alpha_Z=128p_Z$
and $\beta=128p$. We give the finite tests for the following
facts below, using \rankfile{checks/octmultiwaveend.cc}{\nolinkurl{checks/octmultiwaveend.cc}}.
\begin{enumerate}
\item The coefficient $J_{40}(\beta)$ in the conductor
notation of Section~\ref{sec:octmultifour} is $16$
modulo $32$.
\item After excluding $360$ assignments, at every
position where either column is nonzero the pair
$(|x_2|,|x_6|)$ is one of
\[
                 (32,32),\quad (64,0),\quad (0,64).
\]
Each row of the first kind has four or eight distinct
translates up to simultaneous sign, using all seven
$x$ coordinates of Section~\ref{sec:octmultifour}.
\item On an orbit of the first kind meeting induction
both at three and at five, the signs of the conjugates
of $p_Z$ are $\pm\eta_6$.
\end{enumerate}

Write $O$ for the odd Weyl product. Since
$Ob_6'=P S W_6$, at the vacuum we have
\[
 \sqrt8(Ob_6')_0=\sqrt5 J_{40}(\beta)/16 .
\]
This is a unit at two. As $O$ is integral there, some
$x_6$ is not a multiple of $64$. Thus there is a common
part $B$ consisting of rows of the first kind.
Each column has sum of squares $8192$ in the $x$
coordinates, so $|B|=4$ or $8$. In the former case
each column has one more label, of absolute entry $64$.
Since the blocks meeting induction are preserved as a
set by the diagonals, the contact masses just proved
force every orbit in $B$ to meet induction at both
primes. This also holds if $B$ consists of two orbits
of four with identical row data.

\subsection{The contradiction from the signs}

For $Z\in B$, the signature in the third assertion gives
\[
       |(S W_2)_Z|\le\sum_g |g(p_Z)|=|(S W_6)_Z| .
\]
On the odd invariant type of mode two the compression of
$O$ to odd twist one has spectrum in $[-1/3,1]$.
Consequently
\[
 P_2=-\langle e_2,Ob_2'\rangle
    \le 1/3+\langle b_2',Ob_2'\rangle .
\]
Indeed the diagonal entries of the compression on
$e_2,b_2'$ agree by their interchange under $\sqrt8 PCP$.
Use the lower spectral bound on their sum.

If $|B|=4$, let $Y$ be the extra position of $b_2'$.
It must meet induction at three. Here
$g(p_Y)=\eta_2(g)p_Y$ for all $g$, since the signed
diagonals preserve this position with that sign.
The only nonzero $x$ coordinate has binary index two,
as any further mode would give at least two positions.
Thus $|C_{Y,0}|=1/(8\sqrt2)$, which gives the dyadic
valuation of $p_Y$ by Lemma~\ref{lem:localentry}.
By integrality of $1/p_Y$,
\[
                      p_Y=1/(8\sqrt2 m)
\]
with $m$ positive and odd. We have $3\mid m$, since
otherwise $Y$ has a singleton block at three by
Lemma~\ref{lem:localinertia}.
In fact $m\ne3$. By Proposition~\ref{prop:octmultiwaveblock}
this is the vacuum block at three. If $m=3$, then
$|(S_3)_{Y,0}|\ge1/3$, since this entry has valuation
$-1$ at three by Lemma~\ref{lem:localentry}, and is
rational and integral away from three. Rationality follows
by diagonal covariance, since $Y$ is fixed with positive
sign by the diagonals at three. Also
$(S_3)_{Y,A_g}=\eta_2(g)(S_3)_{Y,0}$ by moving the
diagonals through $S_3$. Hence
$|(S_3 e_2)_Y|\ge\sqrt8/3$. This is impossible by
subtracting $1/3$ from the compression of $S_3$ as above,
since $Y$ and $e_2$ are orthogonal upper and diagonal
invariants. Thus the contribution of $Y$ to
$\langle b_2',Ob_2'\rangle$ is at most $1/18$.

Put $r=|B|/8$. By the sign bound and Cauchy's inequality
the contribution of $B$ is at most
\[
 \sqrt r\,\|(P S W_6)|_B\|
            \le \sqrt{r(1-P_6^2)/5}.
\]
For the last step use the norm bound $1/\sqrt5$ for
$O$ compressed to odd twist one on this type, subtracting
the induction part of squared norm $P_6^2/5$.
We get
\[
 P_2+P_6\le 1/3+1/18+\sqrt{1+1/5}<3/2,
\]
contrary to \eqref{eq:mwendsep}.

\subsection{Verification of the three finite assertions}

For the first assertion return to the projective lists
of Section~\ref{sec:octmultiwaveblock} for the $21$
lattices $E$, retaining the three allowed codes at three.
For each choice $z$ of $\beta/\rho^2$ modulo sixteen
one checks
\[
        J_{40}(\rho^2 z)\equiv16\pmod{32}.
\]
Indeed $J_{40}(\rho^2\mathcal O)\subset2\Z_2$ by the
integral basis, so the precision suffices.
Also at five the exponent of $\gamma_5$ is one
and the fifteenth-power residue with this factor removed
is supported just on $\sqrt2$, after restoring $\rho^{30}$.
Both conclusions are invariant under the odd scalar.

For the second assertion repeat the projection of the
rows in Section~\ref{sec:octmultiwaverows}, this time off
induction and off $\mathcal U$. The last two $u$
coordinates are now zero. After projection put the $x$
coordinates of modes $2,6$ last, so that one can omit
the branch with both zero. Retain the same bounds on
sums of squares and the same tests on the local column.
This gives $822224$ rows summed over the $21864$ signed
assignments. Exactly $360$ assignments admit a row with
just one of $|x_2|,|x_6|$ equal to $32$. All are in the
third profile. For the others the remaining claims on
the sizes and values follow by inspection of the \rankfile{checks/octmultiwaveend.cc}{output}.
The counts of assignments are $15168,2880,3456$.

To exclude the $360$ assignments, reconsider their
common support $\mathcal U$. The section of $\Lambda$
on binary indices $1,5,3,7$ at valuation two in powers
of $\pi$ permits only signature $\pm\eta_5$.
Thus by \eqref{eq:mwrfive} some position needs a
mode outside these four. The two four-position row
orbits of Section~\ref{sec:octmultiwaverows} must then
be identical, and the underlying labels must be a
single orbit of eight. Indeed the extra mode gives
a further independent sign on the underlying labels,
as in Section~\ref{sec:octmultiwave}. Apply exactly the
test of Section~\ref{sec:octmultiwavefull} with
$\alpha=\rho^2 a$ in place of $2\rho^2 a$, taking the
trace-zero section directly and again omitting signature
$\pm\eta_5$. Equivalently, double the local row in the
test for valuation six, leaving the ratios unchanged
and cancelling the division by two in the test of
$p_Z/c_Z$. The $360$ assignments use three lattices,
$96$ combinations of the lattice and first signed
coefficients, and $432$ combinations including the
common row. None passes.

For the third assertion let $n=v_\pi(128c_Z)$ on a row
of the first kind. Use $n=4l+j$, $j=0,2$, as verified
on the rows. By Lemma~\ref{lem:localentry},
$\alpha_Z/(2^l\rho^j)$ has residue one. Indeed
$128c_Z$ has the same valuation as $\alpha_Z$ and
their quotient has the same residue as at the vacuum.
Use $\rho^2\equiv1+\mathrm i\bmod2$ and the residue
field $\F_2$ of the dyadic cyclotomic factor.
If the row occurs on an actual orbit of eight,
allow all seven nonconstant modes and require that
eight copies fit the $x$ bounds. On an orbit of four,
use the affine span of the binary modes of the row,
omitting zero. In fact any mode outside that span
would double the size of the orbit of labels.

Take this section of $\Lambda$ as in
Section~\ref{sec:octmultisparse}. After division by
$\rho^2$ use $n-2$ successive intersections with
$\rho\mathcal O$ and divisions by $\rho$, then multiply
by $(\rho^4/2)^l$. Take all residue-one choices modulo
sixteen with nonconstant signature. Use the projective
tests of Section~\ref{sec:octmultisix}, restoring $\rho^j$
for the odd primes. For contact at three require one
of the same three codes as for $\beta$. For contact at
five require the condition on $\gamma_5$ and the
fifteenth power found above. These are necessary by
the comparison of the ratios of conjugates in
Sections~\ref{sec:octmultifivecontact}
and~\ref{sec:octmultifiveodd}. In the latter comparison
at five the inertia involution first forces equal
parity, so we may divide both elements by $\sqrt5$
before the comparison of units.

The table counts different lattices tested and how
many permit both contacts, with binary mask
$\sum_i2^i$ for the allowed indices.
\[
\begin{array}{rr|rr@{\qquad}rr|rr}
\text{mask}&n&\text{tested}&\text{both}&
\text{mask}&n&\text{tested}&\text{both}\\\hline
102&8 &14&0 &254&2 &12&0\\
102&12&14&0 &254&6 &15&15\\
204&6 &17&17&254&8 &15&0\\
204&10&16&16&254&12&7 &0
\end{array}
\]
Every match has signature $\pm\eta_6$, proving
the last assertion and Proposition~\ref{prop:octmultiwaveend}.%

\section{Orbit tests on four more pairs at order sixteen}
\label{sec:octmultiregular}

Keep $K=\Q(\sqrt2,\sqrt3,\sqrt5)$,
$v_2(D)=13/2$, and take the projections of
Lemma~\ref{lem:octmultisparse}. We consider the hypotheses
of Proposition~\ref{prop:octmulticommon} at the four pairs
\[
       (8,24),\quad (8,40),\quad (8,120),\quad (24,40).
\]
Write $i,j$ for their binary indices, $H=\ker\eta_{i\oplus j}$
and $\mathcal U$ for the common support of $U_i,U_j$.
In particular $V=ST_2^8S^{-1}$, $U_l=VW_l$ for $l=i,j$.
Call a label a unit if its dimension is a unit at two.

\begin{proposition}\label{prop:octmultiregular}
The pair $(24,40)$ is impossible. For the other three
pairs the following are upper bounds on the number of
signed lifts. The column $A$ applies when every label
of $\mathcal U$ is a unit. Its subcolumns $A_8,A_4$
are described below. Column $B$ applies to a single
orbit of labels of nonunit dimension under the
diagonal action.
\[
\begin{array}{c|r|r|rr|r|r}
 (i,j)&\text{projections}&\text{lifts}&A_8&A_4&A&B\\\hline
 (2,3)&6129&1642774&0&173200&173200&111232\\
 (2,6)&1414&723513&2736&12960&15696&17328\\
 (2,7)&4439&1148890&81229&78039&115497&139456\\
 (3,6)&11&1440&0&0&0&0
\end{array}
\]
The counts do not impose the final tests on individual
lifts. The bounds in $A$ and $B$ leave open supports
with more than one orbit and at least one nonunit
at the first three pairs.
\end{proposition}

\subsection{The coordinates on an orbit}

Use $\beta=128p$, $\alpha_Z=128p_Z$, $T=\Tr/4$ and
$J_l$ as in Section~\ref{sec:octmultislope}. Both
$\beta$ and every $\alpha_Z$ are in
\[
     \Lambda=\{z\in\mathcal O:T(zE)\subset32\Z_2\},
\]
where $E$ is the lattice before restoring the ten
signed coordinates. In each orbit on $\mathcal U$
choose a representative $Y$ with $U_i,U_j$ equal there,
and orient the coordinate by a sign so that both
entries are one. Use the same sign on $\alpha_Y$.

Consider the full group of diagonals and its restriction
to $G$ on the field $K$. The kernel acts without signs
on the positions, since $p_Z>0$. Quotient the orbit
by this kernel, writing $t$ for the size of the resulting
transitive $G$-set. Each fiber has the same size. For
$g$ in the stabilizer of the representative fiber the
two signs $\eta_i(g),\eta_j(g)$ agree, and
$g(\alpha_Y)=\eta_i(g)\alpha_Y$. Thus $t=2,4,8$.
Allowed binary modes for $\alpha_Y$ are those with
the same restriction to this stabilizer as $\eta_i$,
omitting the trivial mode by trace zero. We use all
such masks. For $t=2$ just $i,j$ are allowed. For
$t=4$ take each plane of four characters containing
$i,j$, again deleting the trivial mode if present.

When $\mathcal U$ consists of units the test below
rules out $t=2$ at the first three pairs after the
unconditional real exclusions.
There are then just two calculations.
\begin{enumerate}
\item[$A_8$.] There is a single orbit with $t=8$.
\item[$A_4$.] Use two groups of four with $t=4$,
including a repeated group if one orbit has fibers
of size two.
\end{enumerate}
In the second calculation the repeated group describes
the same multiset of signed coordinates and their
translates on both copies.

For a group of size $s$ put $r=s/8$, and write
$\alpha$ for its oriented value at the representative.
Use
\begin{equation}\label{eq:octregularJ}
           J_l(\beta)=\sum r J_l(\alpha)\qquad(l=i,j).
\end{equation}
This follows from the vacuum coordinate of
$SU_l=T_2^8SW_l$ as in Section~\ref{sec:octmultifivepair}.
It holds also for a single orbit of any dimension,
including when its fibers have size greater than one.

For $g\in G$ put $R_g(z)=g(z)/z$.
In both unit calculations use
\begin{equation}\label{eq:octregularR}
 \sum_{Z\in A} R_g(\alpha_Z)^a\equiv
     8R_g(\beta)^a-\sum_{h\in H} h(R_g(\beta)^a)
                            \pmod{16a\mathcal O},
               \qquad a=1,2 ,
\end{equation}
where $A$ denotes the four positions where $U_i=U_j$.
Indeed $R_g(\alpha_Z)$ is the character at $Z$ on
$A_g$. Apply the tests of \eqref{eq:mfnmom} to
this character, taking the vacuum diagonal entry
and multiplying by sixteen. In a group of four
the two summands on $A$ are obtained by taking the
representative and any translate by $H$ outside its
stabilizer. In a group of eight sum over $H$.

\subsection{Projective calculations}

Use the kernel construction of Section~\ref{sec:octmultisix}
with $2E$. For a unit, divide by $\rho^2$, use residue
one, and take the projective list modulo sixteen of
Section~\ref{sec:octmultiwave}, retaining the signature
and the code at three. Use all eight modes for $\beta$.
On its list require that $T(\beta)$ can be $32$ modulo
$64$. On a part with residue fixed modulo sixteen, test
the affine representative and homogeneous steps for
this bit, as in Section~\ref{sec:octmultisix}.
The signatures off induction are of the form
$\pm\eta_k$, $1\le k\le7$, as checked.

Use \eqref{eq:octregularJ} after clearing the factors
$r$, modulo thirty-two. Indeed $J_l(\rho^2\mathcal O)
\subset2\Z_2$ for the four binary indices involving
$\sqrt2$, by the basis test. Allow all relative odd
scalars modulo sixteen on the representatives for
$\alpha,\beta$. The same projective data give
$R_g(\alpha)$ modulo sixteen by restoring the factor
$(g(\rho)/\rho)^2$, hence give the square modulo
thirty-two. These tests leave no unit in the
two-mode mask for $t=2$. Here the latter assertion
requires just the projective list for $\alpha$.

In $A_8$ all labels are self-dual, since duality
belongs to the kernel. Their indicators are positive
by Proposition~\ref{prop:octmulticommon}. Thus the
signature cannot be $\pm\eta_i$ or $\pm\eta_j$.
Otherwise all entries of the corresponding column
would have the same sign on $\mathcal U$, contrary
to its orthogonality to the second indicator column.
In $A_4$ with two actual orbits, all the labels are
again self-dual. If either group has signature
$\pm\eta_i$ the other must too, by the same
orthogonality, and likewise for $j$. This condition
also holds for a repeated group. The computation now
finds that in all surviving pairs of groups the two
signature indices coincide.

For $B$ retain the same lists for $\beta$. In the
trace-zero part of $\Lambda$ intersect with
$\rho^3\mathcal O$ by successive cuts, restoring the
factor $\rho^3$. Require that the image under
$(J_i,J_j)$ contain the pair for $\beta$ modulo
thirty-two, by \eqref{eq:octregularJ}. No signature
off induction is used in $B$.

\subsection{The two conditions at three}

Write $e=W_2/\sqrt8$ and $e_\pm=(I\pm V)e/2$.
For a unit calculation in which all the off-induction
codes differ from the code of $\beta$, the support misses
induction at three by Section~\ref{sec:octmultiwave}.
Use the argument of Lemma~\ref{lem:octmulticross}.
At our three pairs with $i=2$ we have
$\langle e,S_3Ve\rangle=0$, and thus
\[
       \langle e_+,S_3e_+\rangle-
       \langle e_-,S_3e_-\rangle=0 .
\]
At conductor eight the two parts are the levels of
masses $a_8,b_8$. Their signed difference of first
coordinates $j'$ at three has mean zero.

We also use the sign operator of
Section~\ref{sec:octmultiwaveblock}.
Apply this condition to $\beta$ with any of the
following codes, with separator $s$ as indicated.
\[
\begin{array}{c|c|c}
 \text{code}&\text{two binary indices}&s\\\hline
 2,3&2,6&4\\
 4537&0,2&2\\
 4592,4593&4,6&2
\end{array}
\]
Indeed, remove the valuation of $\beta$ at three by
a power of $\sqrt3$ and take its projective cube
modulo three. Its two nonzero components are as shown.
This is immediate from the base-three code in
Section~\ref{sec:octmultiwave}, since
$x^3\equiv\sqrt2\bmod 3$ and $2\phi=1+\sqrt5$.
Translation preserves the component indices.
If $A_h$ lies in the block of the vacuum, for each
$g$ the ratio $R_g(\beta)$ and its translate by $h$
have equal residues. Equivalently $h(\beta)/\beta$
has the same residue on all translates. This remains
true after removing the valuation and cubing, since
the removed factors contribute only signs. The cube
is unramified modulo three and its quotient with
its translate by $h$ must therefore be scalar there.
Thus $h$ acts with the same sign on both components,
or $\eta_s(h)=1$. The induction blocks admit the
sign operator for $\eta_s$. In particular the first
of the three endpoints
\[
       (1,1),\quad (-1/3,1),\quad (0,-1/2)
\]
has full mass at index $s$, and the other two indices
in $\{2,4,6\}$ have identical marginal distributions
on the three endpoints. We use these constraints
also with the preceding signed difference. They use
the same barycentric resolution of the local measure
at three.

\subsection{The real bounds and the count}

Use $p'_l=\widehat p_l$ and $B_l$ from
\eqref{eq:mfpsquare}. If the common signature index
is $k$, then
\[
 (p'_k)^2+\begin{cases}
    (|p'_i|+|p'_j|)^2 & k=i\oplus j,\\
    \max\{(p'_i)^2,(p'_j)^2\}& k\ne i\oplus j
 \end{cases}\ \le B_k .
\]
In fact on each group the absolute Fourier coefficient
at $k$ is the sum of the absolute values on all
conjugates. When $k=i\oplus j$, each sum and difference
of the coefficients at $i,j$ uses only one of the
two halves defined by $\eta_k$. Each half has the
same total absolute value since the trace is zero.
Thus the absolute coefficient at $k$ bounds the
sum of the two absolute coefficients in this case.
Now average with the weights $r$, using
\eqref{eq:octregularJ} and Cauchy's inequality as
in Section~\ref{sec:octmultifivepair}.

Use the lists of Section~\ref{sec:octmultibase} and
the endpoint substitutions for \eqref{eq:mfpsquare}.
At five we allow the whole mass $1-t$ on the last
list, as in that section. This permits $L_5>0$ as
well, since $t-v\le1-t$ and the unused mass has
zero first coordinate. It is enough to record
$2t-1$ in place of $v$ in the \rankfile{checks/octmultifivepairbound.py}{list routine}.
In particular the header of a certificate in
\rankfile{checks/octmultiregular.txt}{\nolinkurl{checks/octmultiregular.txt}} consists of
$k,s$, the flag for the signed difference at three,
then on scale thirty-two
\[
       t,\quad (a_d,b_d)_{d=12,60,8,40,24,120},
                  \quad Y_8,\ 2t-1,\ X_8,\ r .
\]
Here $r$ is the Weyl average at five. A zero in any
of the first three slots omits the corresponding test.

Use the endpoint calculation of
Section~\ref{sec:octmultiwave}. To a first test
$8(x_0p_0+y_0'y_0+z_0)$ add multiples of the
four zero means at three, in order the signed difference,
the mass outside the first endpoint at $s$, and the
differences of masses at the first and second endpoints
on the two other indices, smaller index first.
The row gives $x_0,y_0'$, the four multipliers and
the lower bound $l$ for $z_0-2^{-440}$, on scale $10^7$,
then an unscaled interval count. Zero intervals mean
that $l>1/7$, giving an immediate contradiction.
At $(3,6)$ we use one interval without any condition
on an orbit or any additional test at three.

For each interval with upper endpoint $u$, use
\[
             8(xp_0+y y_0+h z_0+w E_*),
                   \qquad w\ge0 ,
\]
with the seven tangencies of
Section~\ref{sec:octmultifivepair}. Add the multiples
of the same four means. For a nonzero tag $k$ add
\[
      2(a p'_k+b p'_i+c p'_j)-a^2-\Psi(b,c)^2-B_k
\]
where $\Psi=\max(|b|,|c|)$ for $k=i\oplus j$ and
$\Psi=|b|+|c|$ otherwise. This expression is nonpositive
by the preceding bound. At scale $10^7$ the \rankfile{checks/octmultiregular.txt}{data} are
$u,x,y,h,w$, the four multipliers, the seven tangencies
and $a,b,c$. Take the last $u$ exactly $1/7$.
Use the weighted minimum on each list. As in
Section~\ref{sec:octmultifivepair}, compare the resulting
sum with
\[
             8\big(w(7-30z-12\sqrt{z(1-6z)})+hz\big)
\]
at both endpoints of the interval. The strict margins
in both tests exceed $10^{-7}$ before division by eight,
and the coefficients in absolute value are at most
$10^6$ after rescaling.

The verifier \rankfile{checks/octmultiregular.py}{\nolinkurl{checks/octmultiregular.py}}
checks the $440$ certificates by exact rational
arithmetic. Use \rankfile{checks/octmultiregular.cc}{\nolinkurl{checks/octmultiregular.cc}}
with C++17 and assertions enabled on the $14151$
projections. After the unconditional real exclusions
there are $2019$ distinct tests of a pair and a
lattice $E$. Keep a projection in each column of the
table if any allowed pattern survives for that column,
counting all its signed lifts. In particular $A$ is
the union of its two subcolumns, with repetitions
removed. This proves Proposition~\ref{prop:octmultiregular}.%

\section{Short orbits at the pairs involving conductor eight}
\label{sec:octmultishortgroups}

Continue with $v_2(D)=13/2$ and
$(i,j)=(2,3),(2,6),(2,7)$ in
Section~\ref{sec:octmultiregular}. Thus $i,j$ are the
binary indices of the two modes of mass $1/2$ at order
sixteen. Retain $H,\mathcal U,A,\alpha,\beta$ and put $q=32$.

\begin{proposition}\label{prop:octmultishortgroups}
If the action on $\mathcal U$ has no orbit with $t=8$,
all labels of $\mathcal U$ have dimension a unit at two.
There are two groups of four with the same mask,
including the possibility of a repeated group. The only
masks left, numbered by $\sum_{k\in M}2^k$ for the
allowed nontrivial modes $M$, are
\[
\begin{array}{c|ccc}
(i,j)&(2,3)&(2,6)&(2,7)\\\hline
\text{mask}&60&84,102&150,164 .
\end{array}
\]
\end{proposition}

In particular, if any dimension here is a nonunit, all
eight positions belong to one orbit with $t=8$.
We give the calculation proving the proposition.

\subsection{Projective lists for the short groups}

Write $C=S_2$, $c_Z=C_{Z,0}$,
$n=v_\pi(128p_Z)$ and $V=CT_2^8 C^{-1}$.
Every position of $\mathcal U$ is in the vacuum
block at two, since its row of $V$ meets induction.
By Lemmas~\ref{lem:localentry} and~\ref{lem:localadjoint}
we have
\[
            2\le n=v_\pi(128c_Z)<20.
\]
Indeed $R_{8,2}=VC^2$ differs from $V$ by a signed
permutation on the right preserving induction.
Its vacuum entry has valuation strictly larger than that
of $c_0$. The strict inequality in the adjoint lemma thus
applies at an entry of absolute value $1/4$ in the row of
$Z$.

Write $\alpha=\rho^n z$ with $z$ a unit at two.
The residue of $z$ is one. In fact $\rho^2\equiv
1+\mathrm i\bmod2$, so $\rho/(1-\zeta_8)$ has
residue one by squaring. The numerators $128c_Z$
on these rows are in $\Z[\zeta_8]$ by the dyadic
column argument of Section~\ref{sec:octmultifour}.
Thus $128c_Z/\rho^n$ has residue one. The same
conclusion for $\beta/\rho^2$ on induction, and the
congruence of Lemma~\ref{lem:localentry}, give the claim.

For each orbit let $t$ be the size after quotienting by
the kernel of restriction of the diagonals to $G$,
as in Section~\ref{sec:octmultiregular}. Count it as
copies of a group of size $t$, one per member of a fiber.
The groups have sizes two and four under the hypothesis
of the proposition. For each allowed mask take the
corresponding part of $\Lambda$ there and make
$n$ successive intersections with $\rho\mathcal O$,
each followed by division by $\rho$. Take the projective
list for $z$ modulo sixteen with residue one by
Section~\ref{sec:octmultisix}. Use the signature and
cube at three from Section~\ref{sec:octmultisecond},
restoring the factor $\rho^n$. The signature must be
nonconstant by trace zero. When the valuation at three
is integral, the projective cube after removing this
valuation must have trace zero modulo three. Indeed
the trace of a cube agrees with the cube of the trace there.

For $\beta$ use the list of Section~\ref{sec:octmultiregular}.
For the short groups the calculation gives $n\ge6$
except at $n=2$ in groups of size four. Impose
\eqref{eq:octregularR} and
\[
    \sum_{\text{groups}}\frac{t}{2} J_l(\alpha)
                \equiv 4J_l(\beta)\pmod{64}
                    \qquad (l=i,j)
\]
by \eqref{eq:octregularJ}. This precision suffices since
$J_l(\rho^2\mathcal O)\subset2\Z_2$ and
$\rho^6\mathcal O=2\rho^2\mathcal O$.
Allow a common odd scalar on the two $J$-coordinates
of each representative, independently between the groups
and on induction.

To match the data, combine two groups of size two
into a part of size four. Keep the sums of the ratios
and their squares, and the pair of $J$-coordinates
up to common odd scalar. For a sum of two pairs of
coordinates represented by $a,b$, use all
$a+ub$ with $u$ odd modulo $64$, again up to common
odd scalar. For a difference use the same list.
Join two parts of size four against the induction
target. No match has both a unit and a nonunit.
For each match keep just the multiset of masks and
valuations of its original groups.

\subsection{Row and weight tests}

Use the projected row test of
Section~\ref{sec:octmultiwaverows}. We specify the
changes. Use $x,z,u$ in conductor order
$12,60,8,40,24,120,5$, and put the two active entries
of $u$ last, both set to $64$ by orientation.
Use the translated rotation congruences through
thirty-two on a basis of the dyadic order, and
integrality of $Cw(E)$ and its translates as in
Section~\ref{sec:octmultilow}. Keep the restrictions
on $x$ after elimination.

At five keep a variable $u_5=q(R_{4,2}W_4)_Z$,
where the subscript on $W_4$ is binary.
Indeed the mass $H_5$ is zero, so $T_2^8$ fixes
$C^{-1}W_4$. The fourth rotation on this mode gives
only the real coefficient, of index zero, by the
Gram formulas of Section~\ref{sec:oct60gram}.
It is rational by the dyadic column argument, and
$u_5$ is integral by applying the fourth rotation to
$q\sqrt5\in A_2$, using also integrality away from two.
Set $u_5=0$ for $L_5=0$ and $z_5=0$ for $v=1$.
The bound on the sum of $x_5^2$ off induction on
dyadic twist one is $4q^2(t_5+r)-8q^2r^2$, where
$t_5=(1-L_5+v)/2$.

At an even conductor $d$ use
$\sum x_d^2\le8q^2(a_d-X_d^2)$ on these positions.
Initially use only $X_8,Y_8$ among the signed
coordinates at even conductors, replacing $X_d^2$
in the other bounds by zero. Impose the vanishing
and equality conditions of
Section~\ref{sec:octmultifour} whenever determined by
these data. More explicitly, $u_d=0$ for $a_db_d=0$,
$z_d=0$ for $b_d=Y_d^2$, and
\[
 u_d=4\operatorname{sgn}(X_d)x_d\quad
           (0<a_d=|X_d|),\qquad
 u_d=-2\operatorname{sgn}(Y_d)z_d\quad
           (0<b_d=|Y_d|).
\]
All the nonzero modes of the row have to lie in the
mask of the group. This follows by the same signed
action as on $\alpha$ since the diagonals act on
each column by its binary character. The valuation
of the row is the one already recorded. The enumeration
of first signs and the encoding by \rankfile{checks/octmultinext.cc\#L346}{\texttt{D0}} are
as in Section~\ref{sec:octmultiwaverows}.

Restore the five remaining $X_d$ as in
Section~\ref{sec:octmultilow}. With $d_l$ the
conductor of mode $l$, impose
\[
       \sum_{Z\in\mathcal U} x_{d_l}(Z) (U_l)_Z
              =8q X_{d_l}\qquad(l=i,j)
\]
and use the full square bound also at $d_j$.
These tests use the group sizes with multiplicity.

Write $N=4V$ and orient positions on $A$ by $U_i$.
Use \eqref{eq:mwroff} for all the local ratios
$\lambda_h$ and their squares, also translating by
one representative of $G\setminus H$. In particular
for a row $Y\in A$ we must be able to use one
integer tuple $r_Z=N_{Y,Z}$ satisfying
\[
    \sum_{Z\in A}r_Z=0,\qquad
    \sum_{Z\in A}r_Z^2\le12 .
\]
For a common stabilizer element $h\in H$ the values
of $\lambda_h$ on $A$ are all $\eta_i(h)$,
and likewise on its translate. Check these equations
first, before listing individual rows.

There is a useful restriction on the weights.
Suppose a group of four occurs together with a
group of two or with a group of four of different
mask. In the second group choose $Y\in A$.
There is an element of $H$ stabilizing its fiber
and exchanging the two fibers on $A$ from the first
group. Choose a diagonal lifting this element and
fixing the underlying label $Y$, by composing with
an element of the kernel. The first group has
singleton fibers, since the other positions are
in different orbits. On the oriented positions of
$A$ the diagonal acts by an ordinary permutation
times a common sign. It commutes with $N$.
Therefore the two weights on the first group are
equal. Impose this test in both directions for
distinct masks of size-four groups, allowing
separate solutions. For a group of four occurring
twice with the same mask we impose just the
unrestricted weight test.

\subsection{Counts}

Use \rankfile{checks/octmultishortgroups.cc}{\nolinkurl{checks/octmultishortgroups.cc}} with
C++17 and assertions enabled on the $14151$ projections.
There are $2024$ distinct calculations indexed by
the pair and $E$ for the projective part.
For each projection group the $X$-lifts by their
induction targets for the two congruences on
$\lambda_h$ and their squares, retaining the list
of possible $X_{d_j}$ in each group. The first two
columns after the pair count the $X$-lifts and
these groups. The last two count projections with
any surviving short groups, and all their signed
lifts before further tests.
\[
\begin{array}{c|rr|rr}
(i,j)&X&\text{groups}&\text{projections}&\text{signed lifts}\\\hline
(2,3)&545986&6129&1223&498544\\
(2,6)&171045&1708&383&289413\\
(2,7)&400473&4439&336&114748
\end{array}
\]
For the nonunit case the following columns count
projections at each step. Use in order the initial
list, the projective match, common stabilizers, the
existence of rows for both parts of four positions
with their individual square bounds, the joint
Gram tests, the unweighted congruences and finally
the weighted ones.
\[
\begin{array}{c|rrrrrrr}
(2,3)&6129&6093&6093&4628&3580&3365&0\\
(2,6)&1414&1390&1390&1107&793&740&0\\
(2,7)&4439&4439&4064&3039&2577&2068&0
\end{array}
\]
The unit matches surviving the row test all have
two groups of four of the same mask, in the lists
of Proposition~\ref{prop:octmultishortgroups}.
This proves the proposition.%

\section{A regular orbit of nonunits at the pairs involving eight}
\label{sec:octmultieightgroup}

Use the assumptions and notation of
Section~\ref{sec:octmultishortgroups}, in particular
\(i=2\), \(j=3,6,7\) in binary notation.
\begin{proposition}\label{prop:octmultieightgroup}
Every label of \(\mathcal U\) has dimension a unit at two.
\end{proposition}

Suppose otherwise. By Proposition~\ref{prop:octmultishortgroups}
the eight positions form a single orbit with \(t=8\).
Below we treat this orbit by local and global character
congruences. We first describe some tests valid also for
a regular orbit of units.

\subsection{The compression of the last rotation}

Write \(T=T_2\) in this subsection and let \(P\) project to
\(T=1\). Use a signed coordinate vector \(Y\) with
\((U_i)_Y=(U_j)_Y=1\), and write \(Y_g\) for its signed
translates by the diagonals. The kernel of restriction to
\(G\) fixes each position without sign, so these vectors
give a regular basis. All are supported on \(P\).
The involution \(V=CT^8C^{-1}\) commutes with the
diagonals since \(T^{16}=1\) by
Proposition~\ref{prop:octmultihigh}.
Thus the compression of \(N=4V\) has entries
\(N_{Y_g,Y_h}=n_{g+h}\). These are integers by
Section~\ref{sec:octmultiwaverows}. Fix \(s\notin H\) and put
\[
     w_g=\eta_i(g)n_g,\qquad
     y_g=\eta_i(g+s)n_{g+s}\qquad(g\in H).
\]
The two equations \(VU_l=W_l\), \(l=i,j\), and
the four units of squared norm on induction give
\[
      \sum_H w_g=\sum_H y_g=0,\qquad
      \sum_H(w_g^2+y_g^2)\le12.
\]
The compression eigenvalues
\(\lambda_l=\sum_{g\in G}\eta_l(g)n_g\) satisfy
\(|\lambda_l|\le4\). The calculation uses this bound only
for the seven nontrivial characters.

Put \(n=v_\pi(128c_Y)\). For \(n>2\) we also have
\(w_0\ne3\). Indeed \(N_{00}=3\), \(N_{Y,0}=1\).
If \(N_{Y,Y}=3\), the images of \(Y,e_0\) under
\((I-V)/2\) have squared norms \(1/8\) and inner
product \(-1/8\), hence are opposite. On a primitive
phase in the support of \(C^{-1}e_0\) this gives
\(C_{Z,Y}/c_Z=-1\) by symmetry and conjugation.
Such a phase exists by the norm just computed and is
in the vacuum block at two. This contradicts
the block congruence of Lemma~\ref{lem:localadjoint}, since this ratio at the
vacuum is \(c_Y/c_0\), of positive valuation, and
the values on the block have a common residue.

For a function \(f\) to which \eqref{eq:mwroff}
applies, write \(b_g=f(A_g)\), \(a_g=f(Y_g)\), ignoring
the orientation of the individual positions.
Use, for \(t=0,s\), the following congruences modulo
sixteen and their analogues with \(f^2\) modulo thirty-two:
\begin{align}
 \sum_{g\in H}a_{g+t}&\equiv 8b_t-\sum_{g\in H}b_{g+t},\nonumber\\
 \sum_{g\in H}w_g a_{g+t}&\equiv
                 \sum_{g\in H}b_{g+t}-4b_t,\qquad
 \sum_{g\in H}y_g a_{g+t}\equiv0.             \label{eq:octegmom}
\end{align}
The first two come from the entries
\((A_t,A_t),(Y_t,A_t)\). The third uses
\((Y_{s+t},A_t)\), with disjoint induction supports
of the two rows. In the second congruence we may
use any \(t\in G\). We do this for the local ratios
\(f(Z)=C_{Z,A_h}/c_Z\), \(h\in G\).
On \(Y_g\) these have values \(C_{Y,A_{g+h}}/C_{Y,A_g}\)
by diagonal covariance. In this test we may use a common
right side throughout each coset \(t+H\). Indeed, for
\(u\in H\), the notation of Section~\ref{sec:octmulticommon}
gives
\[
 b_{t+u}=\frac{f_u(t+h)}{f_u(t)},\qquad
 b_t=\frac{f_0(t+h)}{f_0(t)} .
\]
The denominators are units. By
Lemma~\ref{lem:octmulticommonval} the difference has
valuation at least \(5/2\), so the difference of the
squares has valuation at least \(7/2\).
After multiplication by four these differences vanish
modulo sixteen and thirty-two, respectively.

\subsection{A bound using the positive eigenspace}

Take a nonzero binary index \(l\) other than \(i,j\).
Use the three columns defining \(x_d,z_d,u_d\)
in Sections~\ref{sec:octmultifour}
and~\ref{sec:octmultishortgroups}, with \(d\) the
conductor at \(l\). Write \(B_d\) for their Gram
matrix on \(P\) off induction, including the factors
of \(q=32\). At even \(d\) use the six products in
Section~\ref{sec:octmultifour}. At five,
\(t_5=(1-L_5+v)/2\), \(a=2t_5-v\), \(b=2a-1\), and
Section~\ref{sec:oct60gram} gives
\[
 \frac{B_5}{8q^2}=
 \begin{pmatrix}
 (t_5+r)/2-r^2&r(1-v)&r(1-b)\\
 r(1-v)&a-v^2&v(1-b)\\
 r(1-b)&v(1-b)&1-b^2
 \end{pmatrix}.
\]
With \(\mathbf c_l=(x_d,z_d,u_d)^{\mathsf T}\) at \(Y\), impose
\begin{equation}\label{eq:octeggram}
           (4+\lambda_l)B_d-64\mathbf c_l\mathbf c_l^{\mathsf T}
                       \succeq0 .
\end{equation}

To see this, take \(F_l=\sum_g\eta_l(g)Y_g/\sqrt8\).
The vector \(VF_l\) is supported on \(P\). Indeed
\(TVT^{-1}=D_2(9)VT^8\) modulo level sixteen,
where \(D_2(9)\) is in the kernel above.
Also \(VF_l\) is orthogonal to induction since \(V\)
fixes the inactive modes and sends the two active ones
to \(U_i,U_j\). The vector \((I+V)F_l/2\) therefore
lies on \(P\) off induction, and has squared norm
\((4+\lambda_l)/8\). The three columns before
restriction are fixed by \(V\). For \(CW_l\) this
uses \(T^8 W_l=W_l\), and the lower unipotents
and \(C^2\) commute with \(V\) which fixes \(W_l\).
Their inner products with the projected vector are
therefore the same as with \(F_l\), namely
\(\sqrt8\, \mathbf c_l\) by the character signs.
Cauchy's inequality gives \eqref{eq:octeggram},
including when the projected vector vanishes.

At \(l=i,j\) instead use
\[
       (x_d,z_d,u_d)=(qX_d,-2qY_d,2q).
\]
This follows by taking the products with \(U_l\)
in the same table of six products, since \(a_d=b_d=1/2\)
and all eight terms on the common support agree.

\subsection{The nonunit calculation}

Use \rankfile{checks/octmultieightgroup.cc}{\nolinkurl{checks/octmultieightgroup.cc}}
with C++17 and assertions enabled. Start with
column \(B\) of Proposition~\ref{prop:octmultiregular}.
Apply the \(x\) projection of
Section~\ref{sec:octmultishortgroups}, now taking
eight copies in all square bounds and requiring
\(2<n<20\). Use the two active \(x\) equalities
and the first two congruences of \eqref{eq:octegmom}
for the local ratios, allowing all \(w\) of sum
zero and squared norm at most twelve.
The table counts projections and all their signed
lifts, before and after this test.
\[
\begin{array}{c|rr|rr}
(i,j)&\text{projections}&\text{lifts}
     &\text{projections}&\text{lifts}\\ \hline
(2,3)&516&111232&198&39952\\
(2,6)&78&17328&21&4248\\
(2,7)&496&139456&113&42096
\end{array}
\]
Restore the full signed assignments as in
Section~\ref{sec:octmultilow}. For each \(x\)
require the stable tests on \(C_{Y,A_g}/c_{A_g}\),
including the closed functionals. Use all the tests on
\(w,y\) above, including the last congruence of
\eqref{eq:octegmom} and the first diagonal inequality
of \eqref{eq:octeggram}. Of the \(18768\) assignments
satisfying the signed tests, \(7136\) meet these
conditions, giving \(14752\) pairs of an assignment
and an \(x\) row.

In the same triangular equations as for \(x\),
now lift to \(z\) and then \(u\). For each possible
spectrum use all principal minors in \eqref{eq:octeggram}
and the two active triples. Check the lower bounds
of Lemma~\ref{lem:localadjoint}, including the strict
case, at \(R_{2,2}\) and \(R_{4,2}\).
For the former use the encoding of \(C\) with \(z\)
in place of \(x\). For the latter the entry on scale
\(128\) at \((Y,A_g)\) is
\[
 \big(2u_5\eta_4(g)-u_{12}\eta_1(g)-u_{60}\eta_5(g)\big)/4.
\]
Here \(C^2\) acts negatively on the last two modes
and the modes at conductors divisible by eight
have zero off-induction entries at this rotation on \(P\).
The \(9072\) pairs satisfying these tests lie on
\(21\) orders, all with \(n=6\).

\subsection{Matching with a global column}

Use \(\alpha=128p_Y=2\rho^2 a\),
\(\beta=128p=\rho^2 b\) as in
Section~\ref{sec:octmultiwavefull}. Take the
projective lists modulo sixteen in the final
\(\Lambda\), using the trace-zero part for \(\alpha\).
For \(a\) the list after division by \(\rho^2\)
is intersected with \(2\mathcal O\) and divided by
two. Equivalently this uses four more cuts by
\(\rho\), then multiplication by \(\rho^4/2\).
The signature and projective code at three are
computed as for \(\rho^2 a\), since the removed
factor two is positive and rational. Use the
projective tests of Section~\ref{sec:octmultiregular},
including \eqref{eq:octregularR}, and require the
two \(J\)-coordinates of \(\alpha,\beta\) to agree
modulo thirty-two by \eqref{eq:octregularJ}.
Keep every relative odd scalar modulo sixteen on \(b\).

The signature of \(\alpha\) cannot be
\(\pm\eta_i,\pm\eta_j\), since the regular orbit
consists of self-dual labels with positive second
indicators. For a signature \(\pm\eta_k\) use
the real bound of Section~\ref{sec:octmultiregular}
at \(k\). This uses only the signature, trace zero
and the vacuum coordinate identities there.
For different codes at three use also the vanishing
signed difference of that section. The signatures
and codes in this test are for \(a\) and \(b\) after
restoring \(\rho^2\). A noncharacter signature,
if present, is allowed without the real test.
The calculation uses the same certificate check,
with \(51\) supplementary rows in
\rankfile{checks/octmultieightgroup.txt}{\nolinkurl{checks/octmultieightgroup.txt}}.
One may discard \(a\) on this test if the signed
difference is needed for the exclusion and no \(b\)
of matching coordinates and ratio sums has the
same code at three.

Finally use \eqref{eq:octegmom} for \(f=p_Z/c_Z\)
and its square as in Section~\ref{sec:octmultiwavefull}.
The two lists of values are
\[
        a_g=\frac{g(\alpha)}{128C_{Y,A_g}},\qquad
        b_g=\frac{g(\beta)}{128c_{A_g}}.
\]
The entries are known modulo sixteen by cancelling
\(2\rho^2\) or \(\rho^2\), respectively, with unit
denominators after cancellation. Thus their squares
are known modulo thirty-two. Match the two unweighted
sums, including both translates, on the same
\(J\)-coordinates and ratio sums. This leaves
\(1448\) pairs of assignment and \(x\) row.
For each match impose the weighted sums using the
same \(w,y\) as for the local ratios. None passes.
This proves Proposition~\ref{prop:octmultieightgroup}.%

\section{The regular orbits of units at the pairs involving eight}
\label{sec:octmultieightunit}

\begin{proposition}\label{prop:octmultieightunit}
Under the hypotheses of
Section~\ref{sec:octmultishortgroups} the case \(t=8\)
is impossible. In particular only the short groups of
Proposition~\ref{prop:octmultishortgroups} can occur.
\end{proposition}

By Proposition~\ref{prop:octmultieightgroup} it suffices
to treat a regular orbit of units.
Keep \(Y_g\) from Section~\ref{sec:octmultieightgroup},
and put
\[
     e_l=W_l/\sqrt8,\qquad
     F_l=\sum_g\eta_l(g)Y_g/\sqrt8,\qquad
     P_l=\widehat p_l,\quad Q_l=\widehat y_l
\]
with binary subscripts.
If \(\alpha=128p_Y\) has signature \(\pm\eta_k\),
all entries of \(F_k\) on the eight underlying labels
have one sign. Therefore
\begin{equation}\label{eq:octeuabs}
         |\langle F_k,S e_k\rangle|
          =\sum_g |p_{Y_g}|
          \ \ge\ |P_2|.
\end{equation}
Indeed \(\langle F_l,S e_l\rangle\) is the
\(l\)-th Fourier sum of the conjugates of \(p_Y\)
by diagonal covariance. At \(l=2\) this is \(P_2\)
since \(F_2=Ve_2\).

\subsection{Two profiles}

Apply \rankfile{checks/octmultieightunit.cc}{\nolinkurl{checks/octmultieightunit.cc}},
with C++17 and assertions enabled, to the same
projections as in Section~\ref{sec:octmultiregular}.
Take column \(A_8\) of that section, giving
\(187\) projections and \(83965\) signed lifts.
Restore the signed assignments by
Section~\ref{sec:octmultilow}. There are \(8831\)
after those tests, with \(46\) combinations of
the final \(E\) and the profile used in the real bounds.

For each combination repeat the \(A_8\) test with
this \(E\), retaining the signature and the parity of
the valuation at five in powers of \(\sqrt5\).
The latter is the bit for \(-\sqrt5\) of the binary
product in Section~\ref{sec:octmultiunits}, determined
uniquely at each projective class used here.
This leaves the following two rows. In each
\((i,j)=(2,7)\), \(L_5=0\). The first six
numerical columns have scale \(32\).
\[
\begin{array}{c|rrrrrr|r|r}
 &b_{12}&b_{60}&X_8&Y_8&r&v&k&\text{assignments}\\\hline
 A&16&0&-8&-8&-4&24&1&2315\\
 B&0&16&8&-16&-12&16&4&972
\end{array}
\]
In \(B\) the parities at five for \(\alpha,\beta\)
are different. Hence no position of \(\mathcal U\)
meets induction at five. Indeed the global central
character on \(A_4\) is the ratio under the inertia
involution at five, whose residue is precisely the
sign of that parity.

In \(A\) use one more arithmetic test. Write
\[
     V'=C T_2^4 C^{-1},\qquad U_1=V'W_1.
\]
The equations of Section~\ref{sec:octmultishortgroups}
give \(64\mid u_{12}\) on \(\mathcal U\).
To check this take the same triangular equations at
the representative \(Y\), with the two active \(u\)'s
last. Exchange \(u_{12}\) with the last \(x\), putting
it immediately before the active pair, and triangularize
again. Substitute \(64,64\) in the last two slots.
The equation at \(u_{12}\) now has all solutions
multiples of \(64\).

\subsection{The indicator in row A}

We claim that \(U_1\) vanishes on \(\mathcal U\).
Otherwise since \(u_{12}=64(U_1)_Y\), translation
and \(\|U_1\|^2=8\) give
\(U_1=\pm\sqrt8 F_1\). This contradicts
orthogonality to the second indicator column
\(\boldsymbol\nu\) of the center. Indeed all eight
labels have positive indicator by
Proposition~\ref{prop:octmulticommon}, since the
kernel of restriction fixes every label in a
regular orbit. The entries of \(F_1\) have a common
sign. On the other hand \(V'\boldsymbol\nu=\boldsymbol\nu\)
as in the proof of Lemma~\ref{lem:octmultirows},
using just \(T_2^{16}=1\). This gives
\(\langle U_1,\boldsymbol\nu\rangle
=\langle W_1,\boldsymbol\nu\rangle=0\).

The three vectors \(e_1,V'e_1,F_1\) are now
orthonormal. Here \(V'e_1\) is on twist one and
orthogonal to \(e_1\) by the two equal masses
at twelve. Also \(V'=S T_2^4 S^{-1}\) fixes \(S e_1\).
Applying \eqref{eq:mfpsquare} to these vectors and
using \eqref{eq:octeuabs} gives
\[
        2 P_1^2+P_2^2\le 1/24,
        \qquad |P_1+P_2|\le1/4.
\]
This is incompatible with the triples of
Section~\ref{sec:octmultibase}. In fact
\(\sum_{l\ne0}(P_l+Q_l)=8(p_0+y_0)-2\), so
\[
  -P_1-P_2\ \ge\ 2-8(p_0+y_0)
   -\frac1{\sqrt{12}}-\frac1{\sqrt{60}}
   -\frac5{6\sqrt8}-\frac1{\sqrt{40}}
   -\frac1{\sqrt{24}}-\frac3{2\sqrt{120}}
   -\frac9{8\sqrt5}>.285 .
\]
The bounds are listed by conductor in the order \(12,60,8,40,24,120,5\).
At eight the negative part of the second coordinate
is bounded on the normalized scale by
\(2(3/8+1/24)\). At five the first list has
\(P+Q=0\) and the other two cost at most
\(3(2/3)/2+1/8\) on that scale.

\subsection{The missing contact in row B}

Let \(P_*P\) project to full twist one and let \(a\)
denote the compressed Weyl coordinate at five
on the type of \(e_4\), normalized as in
Section~\ref{sec:octmultianglesgram}.
Thus \(a\) has endpoints \(\pm1\) and
\(\langle F_4,a e_4\rangle=0\) by the missing contact.

Put \(s=1/(4\sqrt5)\). Resolve the triples on \(e_4\)
as in \eqref{eq:mfpsquare}, retaining also \(a\).
Use \(P',Q'\) for the first two endpoint coordinates
after division by \(\sqrt5\), with expectations \(P_4,Q_4\).
Here \(t_5=3/4,\ r=-3/8,\ 2t_5-v=1\).
By Section~\ref{sec:octmultianglesgram} the dyadic pairs
for \(C,R_2\) are \((-1/2,1),(0,-1)\), with the
second coordinate negated in the global product.
Thus the only lists are
\[
 (P',Q')=
  \begin{cases}
     (-2s a t,-4s a t) & \text{mass }3/4,\\
     (0,4s a t)        & \text{mass }1/4 ,
  \end{cases}
      \qquad -1/3\le t\le1 .
\]
Indeed \(t\) is the product of the coordinate at three
and the Weyl factors at primes above five.
Write \(Z=P'+sa\). Projecting
\(P_*P S e_4+s a e_4\) on \(e_4,F_4\) and applying
\eqref{eq:octeuabs} gives
\[
       (\mathbb E Z)^2+P_2^2\le\mathbb E Z^2.
\]
The endpoint substitution increases the squared norm
bound since both terms use the same coordinate at five,
and the square of their sum is convex separately
in each local variable.

Take \(x=7/50,\ y=3s/2\). Completing squares gives
\[
 L=8(xp_0+yy_0)-xP_2-x^2/4-2s\mathbb E Z-s^2
                          -\mathbb E Z^2
                \le 8(xp_0+yy_0).
\]
In the list at five,
\(xP'+yQ'-2sZ-Z^2\) is bounded below by
\(-5s^2-2sx\) on the first part and by
\(-5s^2\) on the second. These follow by taking
\(a=\pm1\) and \(t=-1/3,1\), by concavity.
Thus expanding \(8p_0,8y_0\) and using the other
six lists gives
\[
\begin{split}
 L\ \ge\ &
 x\left(1-\frac1{\sqrt{12}}-\frac1{2\sqrt{60}}-
        \frac1{\sqrt{40}}-\frac1{\sqrt{24}}-
        \frac1{2\sqrt{120}}-\frac3{8\sqrt5}\right)\\
 &+y\left(1-\frac1{\sqrt{60}}-\frac1{\sqrt8}-
                  \frac1{\sqrt{120}}\right)-\frac3{40}-\frac{x^2}{4}
       >.0015 .
\end{split}
\]
Both decimal comparisons here and in row A follow
by enclosing each reciprocal square root between
consecutive multiples of \(10^{-6}\).
Since \(p_0<2^{-1024}\) and \(|y_0|<2^{-510}\),
this is a contradiction. This proves
Proposition~\ref{prop:octmultieightunit}.%

\section{Nine profiles on two groups of four at conductor eight}
\label{sec:octmultieightshort}

\begin{proposition}\label{prop:octmultieightshort}
Under the hypotheses of
Section~\ref{sec:octmultishortgroups}, the pair
\((i,j)=(2,6)\) is impossible.
At \((2,3)\) at most \(11512\) assignments can occur,
with two distinct orbits of size four.
At \((2,7)\) at most \(2137\) assignments can occur.
Here the support is one orbit of size eight, with
two labels in each fiber, interchanged by duality.
\end{proposition}

Keep \(P_l,Q_l,e_l\) from
Section~\ref{sec:octmultieightunit}. By its proposition
only two groups of four of a common mask remain, with
all dimensions units at two. A repeated group means that
the two groups belong to the same diagonal orbit.

\subsection{Restoring the signed assignments}

Use \rankfile{checks/octmultieightshort.cc}{\nolinkurl{checks/octmultieightshort.cc}}
with C++17 and assertions enabled on the projections
of Section~\ref{sec:octmultiregular}. From column
\(A_4\) there take the \(562\) projections with
\(264199\) lifts and restore their signed assignments as
in Section~\ref{sec:octmultilow}. The \(37736\)
assignments passing those tests give \(84\) combinations
of the final \(E\) and profile. Repeat the \(A_4\) calculation
on these, using just the masks of
Proposition~\ref{prop:octmultishortgroups} with the same
mask on both groups. Retain also the parities at five of
Section~\ref{sec:octmultieightunit}. In a repeated
group the two representatives can be taken to have equal
data, including the pair of \(J\)-coordinates computed
on the same normalized projective residue.

There remain \(35216\) assignments. In the table the
first column is the row number, \(m\) is the mask
and \(k\) the common signature index. The parameters
\(b_{12},b_{60},X_8,Y_8,r,v\) have scale \(32\).
In every row \(L_5=0\), so \(2t_5=1+v\), and
the two active modes give the only nonzero \(b_d\)
at conductors divisible by eight.
\[
\begin{array}{c|r|rr|rrrrrr|r}
 &j&m&k&b_{12}&b_{60}&X_8&Y_8&r&v&\text{count}\\\hline
0&7&150&4&0&16&8&-16&-12&16&2529\\
1&3&60&4&0&0&8&-16&-12&16&10110\\
2&7&150&1&16&0&-8&-8&-4&24&2137\\
3&3&60&4&0&16&-8&-16&-4&24&6096\\
4&3&60&4&0&16&0&-16&-8&24&3720\\
5&3&60&4&0&16&8&-16&-8&24&16\\
6&3&60&4&0&16&0&-8&-8&24&1680\\
7&6&102&2&12&4&-16&-16&0&32&1260\\
8&6&102&2&8&16&-16&-16&0&32&7668
\end{array}
\]
At \(j=3\) a repeated group is excluded by unequal data.
At \(k=4\) both parities at five differ from that of
\(\beta\), so no member of \(\mathcal U\) meets induction
there. At \(k=1,2\) the same absence of contact holds
at three by the third-power codes.

For the following estimates use the positive unit vector
\(F=8^{-1/2}\sum_{Y\in\mathcal U}e_Y\), with the ordinary
coordinate vectors on the underlying labels. It transforms
by \(\eta_k\), since the signs of the conjugates of each
positive \(p_Y\) are \(\eta_k(g)\). Diagonal covariance gives
\begin{equation}\label{eq:octeshort}
       \langle F,S e_k\rangle=\sum_{Y\in\mathcal U}p_Y
             \ \ge\ |P_2| .
\end{equation}
Indeed \(\langle Ve_2,S e_2\rangle=P_2\), and on each
orbit the absolute value of the Fourier sum at \(2\)
is at most that at \(k\). These calculations also apply
to a repeated group, counting all underlying labels.

\subsection{Rows zero through two}

Rows \(0,1\) are excluded by the calculation for row
\(B\) of Section~\ref{sec:octmultieightunit}, using
\(F\) in place of \(F_4\). In row \(1\) the last lower
bound there becomes
\[
\begin{split}
 L\ge{}&
 x\left(1-\frac1{\sqrt{12}}-\frac1{\sqrt{60}}
        -\frac1{\sqrt{40}}-\frac1{2\sqrt{24}}
        -\frac1{\sqrt{120}}-\frac3{8\sqrt5}\right)\\
 &+y\left(1-\frac1{\sqrt8}-\frac1{\sqrt{24}}\right)
                   -\frac3{40}-\frac{x^2}4 > .003 .
\end{split}
\]

In row \(2\) use the same triangular calculation as in
row \(A\) there. It gives \(64\mid u_{12}\) on
\(\mathcal U\), hence \(U_1=V'W_1\) is integral there
for \(V'=CT_2^4 C^{-1}\). Since the absolute values
are constant on each group and \(\|U_1\|^2=8\), they
are zero or one. The signs of nonzero entries are
constant on each orbit by the signature index.
If \(U_1\) does not coincide with \(\pm\sqrt8 F\),
then \(|\langle F,V'e_1\rangle|\le1/2\).
Since \(e_1,V'e_1\) are orthonormal this gives
\[
    \|F-3e_1/4-V'e_1/4\|^2\le15/8 .
\]
These vectors are on full twist one. Pair with \(S e_1\),
using \eqref{eq:octeshort}, \(V'S e_1=S e_1\) and
\eqref{eq:mfpsquare}. This yields
\[
       -P_1-P_2\le\sqrt{(15/8)/24}<.285 ,
\]
contrary to the lower bound in row \(A\).
Thus \(U_1=\pm\sqrt8 F\). Every self-dual label
here has positive second indicator by
Proposition~\ref{prop:octmulticommon}. Orthogonality
of \(U_1\) to the indicator column as in row \(A\)
therefore excludes any self-dual label.
Duality lies in the kernel used to define the fibers,
giving the assertion on the orbit.

\subsection{Rows seven and eight}

First exclude a repeated group. Here \(H=\{0,1,2,3\}\)
and binary \(3\) stabilizes a fiber by mask \(102\).
Write \(R_g(b)=g(b)/b\). For one repeated group
the coordinates and sums required are
\[
  J_l(\alpha)=J_l(\beta)\quad(l=2,6),\qquad
  \sum_{h\in H}h(R_g(\alpha))\equiv
      8 R_g(\beta)-\sum_{h\in H} h(R_g(\beta))\pmod{16},
\]
also using the latter on squares modulo thirty-two.
These are the same requirements as for one regular
orbit in Section~\ref{sec:octmultiregular} since both
fibers in \(A\) have multiplicity two.

Use the weighted \((Y,A_0)\) equation of
\eqref{eq:octegmom} for the global ratio at \(A_g\).
The four oriented weights on \(A\) sum to zero
and have squared norm at most twelve, by
Section~\ref{sec:octmultishortgroups}.
Write \(W,-W\) for their sums on the two fibers.
Then \(W\in\Z,\ |W|\le3\) by Cauchy's inequality.
The values of the ratio on the two fibers are
\(a=R_g(\alpha)\) and \(\sigma(a)\) with
\(\sigma\) of binary index one. Thus, for
\(c=R_g(\beta)\), impose
\[
       W(a-\sigma(a))\equiv\sum_{h\in H}h(c)-4c\pmod{16},
\]
and the analogous condition on the squares of \(a,c\)
modulo thirty-two. This equation uses only the
induction column of \(V\) and the weights of one row,
so it applies unchanged to a repeated group.
Use the same \(W\) throughout. No projective pair
of signature index two passes in these rows.

The two orbits must therefore be distinct. All their
positions are self-dual and have positive second
indicators. On this support the indicator column is
\(\sqrt8 F\). Orthogonality of \(Ve_2\) to that column
makes \(e_2,Ve_2,F\) orthonormal. Pairing with \(S e_2\)
as in \eqref{eq:octeshort} gives
\[
                         3P_2^2\le B_2
\]
where \(B_2\) is the bound in \eqref{eq:mfpsquare}
in binary notation.

For clarity we give the two short numerical checks.
Use the lists of Section~\ref{sec:octmultiregular}
without any additional means at three. The lower bound
on \(8(3p_0/2+3y_0/4+z_0)\) exceeds \(8\cdot .128+.001\).
On the interval from \(.128\) to \(1/7\) use
\[
  8(xp_0+y y_0+h z_0+wE_*)+6tP_2-3t^2-B_2
\]
with the seven tangencies of that section. The added
term is nonpositive. On scale one hundred take
\[
 (x,y,h,w,t)=(88,42,48,8,-14),\qquad
 (r_g)_{g=1}^7=(44,104,158,96,83,103,124).
\]
The lower bound exceeds the energy comparison at
both endpoints by more than \(.006\), in both rows.
The exact arithmetic, including the earlier numerical
bounds, is in \rankfile{checks/octmultieightshort.py}{\nolinkurl{checks/octmultieightshort.py}}.
This proves Proposition~\ref{prop:octmultieightshort}.%

\section{Three equal coordinates at the pair eight and one hundred twenty}
\label{sec:octmultieightthree}

\begin{proposition}\label{prop:octmultieightthree}
The pair \((2,7)\) in
Proposition~\ref{prop:octmultieightshort} is impossible.
The \(11512\) assignments at \((2,3)\)
lie on \(43\) projections of
Lemma~\ref{lem:octmultisparse}.
\end{proposition}

Use the notation of Section~\ref{sec:octmultieightshort}.
Run \rankfile{checks/octmultieightthree.cc}{\nolinkurl{checks/octmultieightthree.cc}} with C++17
and assertions, supplying the \rankfile{checks/octmultisparse.py}{same input} as there and
a second file name for the \rankfile{checks/octmultieightthree.py}{intermediate table}.
Count a projection once if it has at least one assignment
in rows \(3\) through \(6\), and similarly for row \(2\).
These give \(43,10\) projections respectively.

Suppose row \(2\) occurs. As in
Section~\ref{sec:octmultiregular} write
\(\beta=128p\), \(\alpha=128p_Y\) with the orientation
at the representative \(Y\). We have
\[
 J_2(\alpha)=J_2(\beta),\qquad
 J_7(\alpha)=J_7(\beta),\qquad
 J_1(\alpha)=\pm J_1(\beta).
\]
The first two follow from \eqref{eq:octregularJ} with
the two groups repeated. For the last use
\(U_1=\pm\sqrt8 F\) in that row.
Indeed \(S U_1=T_2^4 S W_1\), so comparison
at the vacuum gives equality up to sign of the
Fourier sums for character \(1\), since the signature
of \(\alpha\) is \(\pm\eta_1\).

\subsection{Residues at two}

Repeat the projective test on the final \(E\),
with mask \(150\) on the orbit. Use the same sums on
\(R_g\) and \(R_g^2\) as on a regular orbit, with
the two fibers repeated as in the weighted test of
Section~\ref{sec:octmultieightshort}. The unweighted
sums suffice. Use the real test with signature
index one, including the conditions at three of
Section~\ref{sec:octmultiregular}. On
\(\alpha/\rho^2,\beta/\rho^2\) use the projective
residues modulo sixteen, restoring every relative
odd scalar on the second. Test all three displayed
equalities modulo thirty-two. Indeed
\(J_l(\rho^2\mathcal O)\subset 2\Z_2\)
for \(l=2,7\), and also for \(l=1\) since the
coefficients of \(\sqrt3\) in the integral basis of
Section~\ref{sec:octmultibase} belong to
\(\tfrac12\Z\). There are \(65536\) different
triples consisting of the sign and the two residues.
Their codes at three are \(4375,4428\), respectively,
in the convention of Section~\ref{sec:octmultiwaveblock}.

Apply \rankfile{checks/octmultieightthreeunits.cc}{\nolinkurl{checks/octmultieightthreeunits.cc}}
to this table. If the sign is negative, act on
\(\alpha\) by the automorphism of binary index five,
which negates only the first mode among \(1,2,7\).
Henceforth all three equalities have positive sign.
One may further translate both sides simultaneously.
At a residue \(z\) with \(\rho^2\) removed the action is
\(z\mapsto(g(\rho)/\rho)^2g(z)\).

\subsection{The two products of units}

Keep the quadratic units \(E_i\), the unit \(u_4\)
and the binary products of
Section~\ref{sec:octmultiunittrace}. The binary
products on the two sides have numbers \(287,286\)
respectively. These are checked at the projective
residues, including number \(286\) on all simultaneous
translates of \(\beta\). Thus, writing \(M\) for
the binary product numbered \(286\), we have
\[
  \beta=c_B B,\qquad B=\rho^2 M u_4^{2b}
                \prod_{k=1}^7 E_k^{n_k},\qquad
  b=0,1,\quad n_2\equiv n_4\equiv n_6\pmod2 ,
\]
where \(c_B\in\Q^\times\) is a unit at two.

The orbit gives a shorter product. The automorphism
of binary index seven negates \(\alpha\) by the mask.
The valuations at three and five are both half-integral
with odd numerator by the two radical bits, and
\(v_2(\alpha)=1/2\). At every other prime the
valuation is integral. Since the prime ideals are
Galois invariant as a divisor by the d-number
property, there is a rational \(c_A\) of valuation
zero at two such that
\(\alpha/(c_A\sqrt{30})\) is a unit in
\(L=\Q(\sqrt6,\sqrt{10})\).

The square of a unit in \(L\) is up to sign a product
of \(E_3,E_5,E_6\) to integral powers, by multiplying
its three relative norms to the quadratic subfields.
The sign is positive and the exponent at \(E_6\)
is even by total positivity. The unit \(E_5\) is the
square of \(\delta=(\sqrt{10}+\sqrt6)/2\) in \(L\).
But \(E_3\) has square root \(\sqrt3+\sqrt2\), outside
\(L\), so its exponent is even as well. Both \(\delta\)
and \(E_6\) have signature \(\eta_6\).
Absorbing a sign into \(c_A\) and using the
signature of \(\alpha\) gives
\[
  \alpha=c_A A,\qquad
  A=\sqrt{30}\,\delta^t E_3^a E_5^d E_6^e,
  \qquad t=0,1,\quad e+t\equiv1\pmod2 .
\]
All translations above preserve signatures up to
overall sign.

Remove the independent odd scalars at two.
Choose one pair of projective residues per orbit
of the simultaneous action, using the coordinate
on the second side after also dividing out \(M\).
There are \(2048\) such pairs. Use the initial periods
of Section~\ref{sec:octmultiunittrace} at sixteen
on both sides, taking only periods \(8,4,16\)
for \(a,d,e\), respectively. The starting list has
\(131072\) pairs of exponent tuples including the bits.

\subsection{Simultaneous reduction at odd primes}

Use the first ten primes and projective periods
of Section~\ref{sec:octmultiunittrace}, with an
extra factor of three in the accumulated period of
\(E_6\) on both sides at the step for three. Pass at
each step to the least common multiple with the
new periods, trying every lift. At a prime \(l\)
other than three and five impose proportionality
\[
            (J_i(B))_{i=1,2,7}=u(J_i(A))_{i=1,2,7}
                             \pmod l
\]
for some \(u\in\F_l\). Indeed the ratio \(c_A/c_B\)
is integral there since \(\alpha/\beta\) is integral
and the two products are units. Integrality persists
after independent translations of the original
numerators since the valuations are unchanged.
If \(J_0(B)\) is nonzero modulo \(l\) require
\(u\ne0\). In fact \(\Tr(\beta)=128\) then gives
\(v_l(c_B)=0\), while \(1/p_Y^2\) is an algebraic
integer, giving \(v_l(c_A)\le0\).

At five remove \(\sqrt5\) on both sides, absorbing
the sign of the radical in \(M\) in the rational factor.
Use the indices \(i\oplus4\) on the remaining products.
This cancels the common factor of five in the
coordinates \(i=1,2\). Allow any \(u\in\F_5\).
At three only \(A\) contains the radical, so
\(c_A/c_B\) is still integral by rounding its
valuation up from \(-1/2\). Write \(A'=A/\sqrt3\).
Then replace the triple for \(A\) by
\((J_0(A'),0,J_6(A'))\) modulo three. Here
\(J_0(A')\ne0\) and \(J_6(A')=0\) modulo three,
as is also seen by reducing the factors of \(A'\)
modulo \(\sqrt3\) and using \(e+t\) odd.
Keep one more digit of the middle equation, using
\[
       \frac{J_2(B)}3 J_0(A')
            \equiv J_1(B)J_3(A')\pmod3 .
\]
Also \(9\mid J_0(B)\) by \(\Tr(\beta)=128\)
and Proposition~\ref{prop:octmultithreeone},
since \(v_3(D)\) is an integer here.

For this last calculation it suffices to reduce
\((n_i)\) modulo \((3,4,3,12,3,6,3)\). Indeed
the powers of \(E_i\) at those periods are
scalar units modulo nine up to three times
a combination of \(\sqrt2,\sqrt3,\sqrt{30}\).
This is checked on the seven radicals directly.
As \(B\) is proportional to \(\sqrt5\) modulo
\(\sqrt3\) by code \(4428\), those corrections
do not change the coordinates \(0,2\) modulo
nine, after removing the common scalar.

Here are the successive counts. At \(241\) the
\rankfile{checks/octmultieightthreeunits.cc}{verifier} groups the nonzero triples for \(A\) by
their projective class to find matching lifts.
\[
\begin{array}{c|rrrrr}
l&7&3&11&241&31\\\hline
 &196608&2949120&11354112&595968&10648\\[2pt]
l&5&29&41&13&71\\\hline
 &3856&11040&3128&104&0
\end{array}
\]
This proves Proposition~\ref{prop:octmultieightthree}.%

\section{The two projections at eight and twenty-four}
\label{sec:octmultieightangle}

Consider the pair \((2,3)\) in
Proposition~\ref{prop:octmultieightthree}. Use
\(e_l=W_l/\sqrt8\), \(P_l=\widehat p_l\) with binary
subscripts and write
\[
 V'=CT_2^4 C^{-1},\quad V=(V')^2,\quad N=4V,
 \qquad U_2=VW_2,\quad U_3=VW_3,\quad U_5=V'W_5 .
\]
Here \(W_5\) is the binary mode of conductor sixty.
The two orbits of four in \(\mathcal U\) have
signature index four and avoid induction at five.
In ordinary coordinates on them let
\[
  F_4=\frac1{\sqrt8}\sum_{Y\in\mathcal U}e_Y,
  \qquad F_5=\frac{U_2\circ U_3}{\sqrt8},
  \qquad w=\langle F_5,V'e_5\rangle,
  \qquad m_l=\left\|\frac{I+V}{2}F_l\right\|^2
  \quad(l=4,5)
\]
where \(\circ\) is entrywise multiplication. The column
\(V'e_5\) is real by the coordinates of
Section~\ref{sec:octmultifour} and its support on twist one.

\begin{proposition}\label{prop:octmultieightangle}
Only rows four and five of
Section~\ref{sec:octmultieightshort} can occur,
with \(VF_4=F_4\).
In row four \(V'e_5=-F_5\).
In row five the only possibilities for
\((4w,8m_5)\) are
\[
                (-4,8),\quad(-3,6),\quad(-3,8),\quad(-2,8).
\]
Together these rows give at most $3736$ signed lifts
on $17$ projections.
\end{proposition}

\subsection{Signs and parity}

The vectors \(F_l\) have diagonal type \(l\).
In fact the sign of any diagonal on this support
is \(\eta_4(g)\), by the signatures, and the entrywise
product contributes the ordinary permutation character
\(\eta_2\eta_3\). Put \(A_l=\langle F_l,S e_l\rangle\).
We have
\begin{equation}\label{eq:oeapos}
 A_4+A_5+P_2+P_3
       =\sum_{Y\in\mathcal U}p_Y(1+U_2(Y))(1+U_3(Y))\ge0.
\end{equation}
Indeed the pairing of any unit vector of type \(l\)
with \(S e_l\) equals its pairing with \(\sqrt8 S e_0^{\rm vac}\)
where \(e_0^{\rm vac}\) denotes the vacuum coordinate.
Use this also on \(Ve_2,Ve_3\), since \(V\) fixes
\(S e_l\) for every \(l\).

Let \(\lambda_l=\langle F_l,NF_l\rangle\), so that
\(8m_l=4+\lambda_l\).
As in Section~\ref{sec:octmultiwaverows} the matrix
\(N\) is integral. Its restriction to the two orbits
is invariant under simultaneous ordinary translation
of the labels, since \(N\) commutes with the diagonals
and their signs on this support are common.
Each row has even sum on \(\mathcal U\) by
\(NU_2=4W_2\). Thus the total sum there is a multiple
of eight, and \(\lambda_4\) is an integer.

Write \(A,B\) for the two halves where \(U_2,U_3\)
agree and disagree, respectively.
Each row on \(\mathcal U\) has even sum on \(B\) by
\(N(U_2-U_3)/2=2(W_2-W_3)\).
The entries of \(A\) come in pairs related by binary
translation two, which preserves \(B\). Indeed the
stabilizer in the field group is generated by six,
by the mask \(60\). Hence
\[
   \lambda_4-\lambda_5
      =\tfrac12\sum_{Y\in A,Z\in B}N_{Y,Z}\in2\Z.
\]
In particular \(8m_4,8m_5\) are integers of the same
parity.

For rows four and five use
\rankfile{checks/octmultieightangle.cc}{\nolinkurl{checks/octmultieightangle.cc}} with C++17
and assertions, on the same projections as
Section~\ref{sec:octmultieightshort}.
Repeat the triangular check from row two there,
now putting \(u_{60}\) immediately before the active
pair. Every possible \(u_{60}\) is divisible by \(32\).
This gives sixteen projections in row four and one
in row five, with $3720$ and $16$ signed lifts,
respectively.
Thus \(U_5\) has half-integral entries on
\(\mathcal U\). It has type five since the diagonals
commute with \(V'\) at level sixteen. Its ratio to
\(\sqrt8 F_5\) is constant on each orbit of four.
Consequently \(4w\in\Z\) and \(|w|\le1\).
Also \(m_5\ge w^2\), since \(V'e_5\) is fixed by
\(V\) by \(Ve_5=e_5\). If \(w=-1\) we have
\(V'e_5=-F_5\) and \(m_5=1\).

\subsection{The projection bounds}

Use the compressed operators of
Section~\ref{sec:octmultianglesgram} on the
full twist-one space. Write \(s\) for the normalized
Weyl coordinate at five, and \(H=1,-1\) on the
two dyadic levels of an even conductor.
The means of \(Hs\) on \(e_2,e_3\) vanish, since
\(H e_l=Ve_l\) there and the two orbits avoid
induction at five. At \(l=5\), \(H e_l=V'e_l\).
For \(l=4,5\), put
\[
                F_l^+=(I+V)F_l/2 .
\]
These vectors are on full twist one, as in
Section~\ref{sec:octmultieightgroup}.
Indeed \(D_2(9)\) acts trivially on both types.
Their pairings with \(e_l,s e_l\) vanish, since
these last two vectors are fixed by \(V\) and
supported on the induction blocks at five.
Also \(\langle F_5^+,H e_5\rangle=w\).

Use the endpoint variables \(P',Q',Z'\) of
Section~\ref{sec:octmultianglesgram}.
Write \(D_l\) for the image of \(e_l\) by the
compression of \(\sqrt d S\), where \(d\) is the
conductor. Thus
\(\langle F_l^+,D_l\rangle=\sqrt d A_l\)
and \(P'\) describes \(D_l\) in the Gram bound.
For \(u_l>0\) take the squared norm of
\[
   D_l-a_l e_l-b_l s e_l-c_l H e_l-
                        \frac{F_l^+}{2u_l\sqrt d},
        \qquad c_4=b_5=0,
\]
omitting the term with \(H\) at four.
Bounding its first four terms by the endpoint
Gram matrix gives
\begin{equation}\label{eq:oeagram}
   A_l\ \le\
   u_l\,\mathbb E_l\big[(P'-a_l-b_l s-c_l H)^2\big]
        +\frac{m_l}{4du_l}+\frac{c_l w}{\sqrt d}.
\end{equation}
In particular one can replace the \(m_l\) by
upper bounds, and for \(c_5\le0\) use a lower
bound for \(w\).

\subsection{Eight exclusions}

The following regions are impossible. The last
three columns give the lower bound on \(4w\)
and the upper bounds on \(8m_4,8m_5\).
\[
\begin{array}{c|rrr@{\qquad}c|rrr}
 \text{row}&4w&8m_4&8m_5&\text{row}&4w&8m_4&8m_5\\\hline
 3&-4&8&8& 5&-1&8&8\\
 6&-4&8&8& 5&-4&6&8\\
 4&-3&8&8& 5&-3&7&7\\
 4&-4&7&8& 5&-2&8&6
\end{array}
\]
For the exact checks see
\rankfile{checks/octmultieightangle.py}{\nolinkurl{checks/octmultieightangle.py}}.
Use the lists and conventions of
Section~\ref{sec:octmultianglesgram},
with separate signs of the dyadic operators
at eight in the proportions giving \(X_8,Y_8\).
First bound \(z_0\) below by \(.115\).
For this use \(8(xp_0+y y_0+z_0)\) with
\((x,y)=(3,0)\) in rows four and five and
\((3/2,3/4)\) in the other two rows.
In row six also subtract \(.059\,\mathbb E_2(Hs)\).
The sum of minima exceeds \(8\cdot .115+.001\).

Now take
\[
    8(xp_0+y y_0+h z_0+vE_*)-P_2-P_3
                   +t_2\mathbb E_2(Hs)+t_3\mathbb E_3(Hs)
\]
and subtract both right sides of \eqref{eq:oeagram}.
By \eqref{eq:oeapos} this is at most the first term.
Use the seven tangencies and the endpoint comparison
of Section~\ref{sec:octmultiregular} on
\([.115,1/7]\). The coefficients are listed
on scale one thousand in order
\[
  x,y,h,v,\qquad (r_g)_{g=1}^7,\qquad
    u_4,a_4,b_4,\quad u_5,a_5,c_5,\quad t_2,t_3.
\]
The weighted sum of the minima exceeds the comparison
at both endpoints by more than \(.0005\).
With the parity and integrality above this gives
Proposition~\ref{prop:octmultieightangle}.%

\section{The leading character at five for eight and twenty-four}
\label{sec:octmultieightprime}

Here is a support test at an odd prime. To distinguish
dimensions from the columns \(U_l\), put
\(u_g=g(\beta)/\beta=d_{A_g}\). At a fixed place above
an odd prime \(\ell\) put
\[
 H_\ell=\{h\in G:h(d_X)\equiv d_X\text{ in the residue field
 for every central label }X\}.
\]
Thus \(H_\ell\) indexes the induction labels in the geometric
vacuum block. As in Section~\ref{sec:octmultifiveodd},
it is a subgroup, since the \(g(d_X)\) are signed
quotients of dimensions by the units \(u_g\).
Also \(u_h\equiv\pm1\) there for \(h\in H_\ell\), since
\(h(u_h)=1/u_h\).

\begin{lemma}\label{lem:octmultieightprime}
If \(u_h\equiv\eta_l(h)\) for \(h\in H_\ell\), then for every
integer \(r\) the column \(S T_2^r S^{-1}W_l\) has a
coordinate nonzero modulo the place at some label whose
dimension is a unit there.
\end{lemma}

\begin{proof}
The column is integral at the place by
Theorem~\ref{thm:localintegral} on the complementary
factors. The matrix \(DS\) is integral and its column
at \(Y\) is \(d_Y\) times a column of central character
values. Thus failure of the assertion implies that
\(T_2^r DS W_l\), and hence \(DS W_l\), vanishes in the
residue field. Here \(S^2\) commutes with \(T_2\).
But the column at \(A_g\) evaluates a simple \(X\) as
\(u_g g(d_X)\). Use an element of the center fusion ring
over the residue field with value one at the reduced
vacuum character and zero at every other distinct reduced
induction character. Such an element is obtained by
multiplying linear factors, one for each other character,
using a simple that separates it from the vacuum.
The reduced column \(DS W_l\) evaluated on this element
gives
\[
           \sum_{h\in H_\ell}\eta_l(h)u_h
                \equiv |H_\ell|\ne0 ,
\]
since the order of \(G\) is eight.
\end{proof}

\begin{proposition}\label{prop:octmultieightprime}
Row five of Section~\ref{sec:octmultieightshort}
is impossible.
\end{proposition}
\begin{proof}
For \(b=\beta,\alpha_Y\), \(Y\in\mathcal U\), repeat the
projective unit computation of Section~\ref{sec:octmultisix}
with \(n=2\). Use \rankfile{checks/octmultieightprime.cc}{\nolinkurl{checks/octmultieightprime.cc}}
with C++17 and assertions, the data in
\rankfile{checks/octmultiregular.txt}{\nolinkurl{checks/octmultiregular.txt}} and the
\rankfile{checks/octmultieightprime.py\#L25}{projection file} of
Section~\ref{sec:octmultieightangle}.
In row five use the final lattices \(E\) of the sixteen
assignments on the single projection.
Use the lists of Section~\ref{sec:octmultiregular} with
masks \(255,60\) respectively and signature index four
for the latter. With the binary product indexing of
Section~\ref{sec:octmultisix}, this gives product
\(373\) on \(\beta\) and \(375\) on every \(\alpha_Y\).
The bit for \(\gamma_5=-\sqrt5\) is zero on the first
and one on the second. Thus all dimensions
\(\alpha_Y/\beta\) on \(\mathcal U\) are nonunits at
five, since their valuations are nonnegative and
half-integral with odd numerator.

Multiply the third projective entry by \(\rho^{30}\),
test its character modulo five and restore
the character \(\eta_4\) for a removed radical.
The check gives
\[
     (g(b)/b)^{15}\equiv\eta_k(g)\pmod5,
        \qquad k=3,4\quad\text{respectively}.
\]
The rational factors cancel in these ratios.
For \(h\in H_5\) the residue of \(u_h\) equals its
fifteenth power, hence \(\eta_3(h)\). Apply
Lemma~\ref{lem:octmultieightprime} with \(l=3,r=8\),
contradicting the support of \(U_3\).
\end{proof}
\section{The last energy interval at eight and twenty-four}
\label{sec:octmultieightfinish}

\begin{proposition}\label{prop:octmultieightfinish}
At \(v_2(D)=13/2\) the pair \((8,24)\) of conductors in
Proposition~\ref{prop:octmultiregular} is impossible.
Thus all four pairs in that proposition are excluded.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:octmultieightangle}
and~\ref{prop:octmultieightprime}, only row four is possible.
Apply the estimate of Section~\ref{sec:octmultieightangle}
to this row, splitting the energy interval at \(1/8\). Keep
\(w\ge-1\), \(m_4,m_5\le1\).
The two rows below give the coefficients in that section's
order on scale \(100\). They apply to
\([.115,1/8]\) and \([1/8,1/7]\), respectively.
\[
\begin{array}{r|rrrr|rrrrrrr}
 &x&y&h&v&\multicolumn{7}{c}{r_1,\ldots,r_7}\\\hline
1&258&76&123&8&61&119&77&90&71&216&99\\
2&1346&2000&0&429&71&109&75&91&77&192&95
\end{array}
\]
\[
\begin{array}{r|rrrrrr|rr}
 &u_4&a_4&b_4&u_5&a_5&c_5&t_2&t_3\\\hline
1&72&-38&-7&16&-50&-10&5&0\\
2&0&0&0&0&0&0&0&0
\end{array}
\]
In the second row simply use \(8(xp_0+yy_0+vE_*)\),
without subtracting \(P_2,P_3\) or any squares.
For each row the lower bound exceeds
\(8(hz+v B(z))\) at both endpoints \(z\) by more than
\(.01\), as checked by
\rankfile{checks/octmultieightfinish.py}{\nolinkurl{checks/octmultieightfinish.py}}.
Convexity and \eqref{eq:octpure} give the contradiction
on each interval, including the negligible errors
as before.
\end{proof}
\section{Positive mass at sixty}
\label{sec:octmultiextra}

Keep $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ and $v_2(D)=13/2$.
Suppose that $L_{60}>0$, so the mode of conductor
sixty has positive mass at primitive sixteenth roots.

\begin{proposition}\label{prop:octmultiextra}
There are at most $77544$ signed lifts on $592$ projections
and $155$ orders in this case. The code of $\beta$ at three
belongs to $\{163,165,4428\}$.
\end{proposition}

\begin{proof}
There are $1357$ projections with $L_{60}>0$ in the
first row of Lemma~\ref{lem:octmultisparse}.
The individual tests of Section~\ref{sec:octmultilow}
reduce the $154942$ signed lifts to $103284$, on $873$
projections and $180$ orders. All have $2t-v=1$.

The argument for a separator in
Section~\ref{sec:octmultiregular} uses only induction.
If the code of $\beta=128p$ is $3$, the cube at three
after removing the valuation has components $2,6$.
Thus $s=4$ is a separator. At index $4$ all mass
is at $(1,1)$, and at indices $2,6$ the first two
endpoint weights agree.

Use the $22$ profiles of \rankfile{checks/octmultiextra.txt}{\nolinkurl{checks/octmultiextra.txt}},
with the same header as in that section, retaining only
$s$ among the three flags. For $s=0$ the test is
unconditional. At twelve and sixty take the two lists
with their actual masses $a_d,b_d$ and put the remaining
mass at zero. Use the last three zero means there
with multipliers $d_0,d_1,d_2$, taking the differences
in the order $2$ minus $6$.
The \rankfile{checks/octmultiextra.txt}{data} following the header are
\[
 x_0,y_0',d_0,d_1,d_2,l
\]
on scale $10^7$, then the number of intervals, zero if
$l>1/7$ and one otherwise. In the latter case take
the upper endpoint to be $1/7$. The remaining data
are $x,y,h$, three new multipliers and seven tangencies
on the same scale, with $w=1$ and no extra quadratic
term. Both tests have the same strict margins as there.
The unconditional exclusion removes $648$ lifts.

As in Section~\ref{sec:octmultiwaveblock}, take the
section of $\Lambda$ at valuation two in uniformizer
units, using the final $E$ and all eight modes.
For $\beta/\rho^2$ modulo sixteen, test all odd
multiples of the projective representatives and keep
the residues passing the linear equations.
Record their codes at three before the separator test.
\[
\begin{array}{c|r@{\qquad}c|r}
 \text{codes}&\text{lifts}&\text{codes}&\text{lifts}\\\hline
 3&25092&163,165&15576\\
 3,163,165&13104&165&46600\\
 163&1400&4428&864
\end{array}
\]
Removing code $3$ discards precisely the $25092$ lifts
in the first entry. The final list uses $77$ lattices $E$.
The checks are in \rankfile{checks/octmultiextra.cc}{\nolinkurl{checks/octmultiextra.cc}}
and \rankfile{checks/octmultiextra.py}{\nolinkurl{checks/octmultiextra.py}}.
\end{proof}
\section{Unequal primitive masses at eight and sixty}
\label{sec:octmultiquarter}

Continue with $v_2(D)=13/2$ in $K=\Q(\sqrt2,\sqrt3,\sqrt5)$.
In this section the binary indices of the only two
positive masses at order sixteen are $2,5$, of conductors
$8,60$. Write $m_2=b_8$ and $m_5=L_{60}$ for the masses.

\begin{proposition}\label{prop:octmultiquarter}
At $(m_2,m_5)=(3/4,1/4)$ at most $40$ signed lifts
can occur. All have the same final lattice $E$.
Among the lifts with $L_{60}>0$, at most
$77544-18096+40=59488$ satisfy this restriction,
on $327$ projections and $126$ orders.
\end{proposition}

\subsection{The two columns}

Use $C=S_2$, $V=CT_2^8 C^{-1}$ and
\[
 U_l=VW_l-(1-2m_l)W_l\qquad (l=2,5).
\]
The columns $U_l$ are on twist one off induction by
the same unipotent calculation as in
Section~\ref{sec:octmulticommon}. They have squared norms
$32m_l(1-m_l)$, here both six. Set $H=\ker\eta_7$.
On the $18096$ lifts from Proposition~\ref{prop:octmultiextra}
with these two masses, the first minimum in
Lemma~\ref{lem:octmulticommonval} is now $7/2$,
by direct evaluation in $\Q(\zeta_8)$.
Equation~\eqref{eq:octmulticommonentry} still applies,
since $V$ fixes the indicated difference of induction
vectors. Rationality therefore gives $U_2\pm U_5$ integral
at two, and away from two use Theorem~\ref{thm:localintegral}.
In particular $N=8V$ has integral vacuum column and
is integral by Verlinde. In binary notation,
\begin{align*}
 N_{A_g,A_h}&=8\delta_{g,h}
        -2\sum_{l=2,5}m_l\eta_l(g+h),\\
 N_{Z,A_h}&=\sum_{l=2,5} \eta_l(h)U_l(Z)
                         \qquad (Z\text{ off induction}).
\end{align*}

Take the row orbits up to simultaneous sign of
Section~\ref{sec:octmultiwaverows}, with entries
$u=64U_2$, $v'=64U_5$ and the seven $x_d$.
Translation and sign allow $u,v'\ge0$ at the
representative. For $q=32$ use the same triangular
elimination and stable tests as there. We specify
the tests at this level at sixty.

Let $A,B,L$ be the three components of $W_5$ for the
successive masses $a_{60},b_{60},L_{60}$, that is, the
dyadic spectral projections conjugated by $C$.
Off induction $A+B+L=0$ and $v'=-128L$.
At sixty the coefficients at four, indices zero and one,
are $k$ and $w=64(A-B)$, and at eight there is
the coefficient $v'$ at index two. These assertions
follow by the twist average of
Section~\ref{sec:octmultinext}, with $\omega_{60}=\mathrm i$,
using the output position in place of the vacuum.
All coefficients have the scale of
Section~\ref{sec:octmultifour}. At five there is no
off-induction term at four or eight since $2t-v=1$.

For clarity, put $(a,b,m)=(a_{60},b_{60},m_5)$.
The sums of squares off induction for $w,k,v'$ are
bounded by
\[
   32q^2(a+b-(a-b)^2),\qquad
   8q^2(4m-N_{60}^2),\qquad 128q^2m(1-m).
\]
These follow by removing the induction components
in the Gram formulas of Section~\ref{sec:octmultifour}.
For $0<a=|X_{60}|$, impose
$v'+2w=8\operatorname{sgn}(X_{60})x_{60}$.
For $0<b=|Y_{60}|$, impose
$v'-2w=4\operatorname{sgn}(Y_{60})z_{60}$, and
for $b=0$ take $v'-2w=0$. When $|N_{60}|=2m$
impose $v'+2\operatorname{sgn}(N_{60})k=0$.
Indeed $v'+2w=256A$ and $v'-2w=256B$.
The respective equalities align the normalized
columns with $A,B,L$, by equality in Cauchy's inequality.

Eliminate all coordinates except the seven $x_d$
and $u,v'$, using \eqref{eq:80par} through thirty-two.
On positions where $(u,v')\ne(0,0)$ require
$2\le n=v_\pi(128c_Z)<28$ and the same valuation
at every translate, by Lemmas~\ref{lem:localentry}
and~\ref{lem:localadjoint}, with $c_Z=C_{Z,0}$.
Take multisets of the resulting row orbits.
Use the two norms, the bounds on sums of squares of
the $x_d$, and the mixed sums
\[
       \sum_Z x_d(Z)U_l(Z)=16q m_l X_d
                 \qquad ((d,l)=(8,2),(60,5)).
\]
Indeed $V$ fixes $CW_l$. Use Cauchy's inequality
for the unused part of each mixed sum at intermediate
steps. Impose \eqref{eq:mfnmom} for the local
ratios $\lambda_h$ of Section~\ref{sec:octmultiwaverows}.
Specifically, use $32V$ in place of $V$, giving moduli
$1024,2048$ with the diagonal term scaled by $1024$.
Keep the constant coefficients at $(0,0),(0,A_1)$
and the coefficient of $\zeta_8$ at $(0,0)$ in the
power basis. The rows outside the two supports and
induction make no contribution to these comparisons.

\subsection{The two sizes of entry}

There are $1868$ signed lifts admitting such a multiset.
In every multiset the supports coincide. We find
\[
 \begin{array}{c|cc}
       & |U_2|=|U_5| & n\\ \hline
 \text{first kind}&1/2&2\\
 \text{second kind}&1&6
 \end{array}
\]
with the two multiplicities respectively $(0,6)$,
$(8,4)$ or $(16,2)$. The row orbits of the first kind
all have size divisible by four.

Apply the projective tests of
Section~\ref{sec:octmultishortgroups} with the final
$E$ of Section~\ref{sec:octmultilow}. The proof there
that $\alpha=128p_Z$ has valuation $n$ and that
$\alpha/\rho^n$ has residue one applies unchanged.
Write $A^+$ for the positions with $U_2=U_5\ne0$,
half of each kind by translation by $1$.
By \eqref{eq:mfpindicator},
\[
             \sum_{Z\in A^+}2U_2(Z)\nu_Z=0.
\]
With no first kind this is impossible since $A^+$
then has three positions and is closed under duality.
With sixteen of the first kind the unrestricted
nonconstant mask at $n=2$ gives only signatures
$\pm\eta_2,\pm\eta_5$ in the projective test.
Thus $2U_2$ is constant on the part in $A^+$ of
each orbit of these labels. The contribution of
the eight positions of the first kind in $A^+$
is divisible by four. In fact each orbit contributes
an even number of positions, with constant indicator
by Corollary~\ref{cor:rotationparity}. The nonreal
positions occur in multiples of four in $A^+$, since
a label and its dual have the same row and every
row orbit here has size divisible by four.
This leaves a single self-dual position of the
second kind, contributing $\pm2$, a contradiction.

There remain $13832$ multisets on $1232$ lifts with
multiplicities $(8,4)$, using five lattices $E$.
Use the groups of Section~\ref{sec:octmultiregular},
oriented by the two columns, and write $s$ for their
size. The masks are written as sums of $2^l$ for the
allowed binary indices $l$. At $n=2$ we obtain
$s=4$ with mask $102$ or $s=8$ with mask $254$.
For any one $E$ the signatures here have a common
index $i$, equal to $2$ on $312$ lifts and $5$ on $920$.
At $n=6$ we can have two groups of size two with
mask $36$, or one of size four with mask $102,60$
or $164$. The signature indices at size two are
$2,5$, and at size four can also be $7$ for mask $164$.
A group must be a union of identical row orbits,
and its mask must contain the indices of every
nonzero $x_d$ of the row.

Two groups of size two have the same signature index.
Otherwise they are self-dual and contribute nontrivially
to different columns in \eqref{eq:mfpindicator}, whereas
the first kind can contribute only to the column with
index $i$. Here the contribution of an orbit to a column
vanishes unless its signature agrees with that character
up to sign, by summing over its translates.
Likewise a single group of size four at $n=6$ cannot
have signature index $2$ or $5$ different from $i$.

\subsection{The lifts of signature index two}

Orient the representative of each group as above
and give $\alpha$ the same sign. Put $t'=2|U_2(Z)|$
on that group. With $J_l$ as in
Section~\ref{sec:octmultislope}, impose
\[
       \sum_{\rm groups}\frac{s t'}4 J_l(\alpha)
            \equiv 8m_l J_l(\beta)\pmod{32}\qquad(l=2,5),
               \qquad \beta=128p .
\]
This is the vacuum equation of \eqref{eq:octregularJ},
now using $SU_l=(T_2^8-1+2m_l)SW_l$.
The coefficient $s t'/4$ is integral in all cases here.
Precision modulo sixteen after dividing by $\rho^n$
suffices since $J_l(\rho^2\mathcal O)\subset 2\Z_2$
for $l=2,5$, directly on the integral basis.

In addition, take the functions
\[
             f_h(Z)=h(p_Z)/c_Z,\qquad
             g_h(Z)=h(p_Z)/p_Z,\qquad h\in G .
\]
The second is the global character on $A_h$, and the
first is its product with $p_Z/c_Z$ of
Section~\ref{sec:octmultifour}. On the block at two
both therefore satisfy \eqref{eq:mfnmom}. Use
\[
       \sum_Z N_{Z,A_a}^2 f(Z)^j\equiv0
                      \pmod{16j\mathcal O}
       \quad (a=0,1,\quad j=1,2)
\]
for both functions. Indeed the diagonal term for $j=2$
is a multiple of $64$. The weights on induction are
$36,4,1$ according as the index is $a$, in the rest
of $a+H$, or outside that coset. On a group, use
weight $(t')^2$ on the positions given by $a+H$,
counting one per coset of the stabilizer, and zero
on the others.

For reproducibility use the projective lists as above,
excluding code $3$ for $\beta$ by
Proposition~\ref{prop:octmultiextra}. Restore an
independent odd factor modulo sixteen on each group
and on induction. At the translate by $d$ of the
representative $Y$, evaluate the two ratios as
\[
          \frac{(d+h)(\alpha)}{128 C_{Y,A_d}},
               \qquad \frac{(d+h)(\alpha)}{d(\alpha)} .
\]
The signs cancel by diagonal covariance. Divide out
$\rho^n$ before the unit operations modulo sixteen.
This gives the squares modulo thirty-two.
For speed use six fixed integral linear combinations
of the coefficient congruences modulo thirty-two,
doubling the linear moments first, as in
\rankfile{checks/octmultiquarter.cc}{\nolinkurl{checks/octmultiquarter.cc}}. Add the vectors
of residues separately for the two kinds and induction.
None of the $312$ lifts admits a sum of zero.

\subsection{A bound for signature index five}

Of the $920$ remaining lifts, $880$ have $X_8<0$.
In all of these
\[
 t=v=1,\quad r=0,\quad X_8=-1/4,\quad Y_8=-3/4,
 \qquad 16(b_{12},b_{60})\in\{(4,6),(6,0),(2,8)\}.
\]
Put $P_l=\widehat p_l$, $Q_l=\widehat y_l$,
and use $a_l=\sum_g\eta_l(g)g(p_Z)$ on a group.
For $d'=s/8$ and $u'=t'/2$ we have
\[
  \sum d'(u')^2=3/4,\qquad
  \sum d'u'a_2=3P_2/2,\qquad
  \sum d'a_l^2\le B_l-P_l^2 .
\]
These are the norm, the vacuum equation above, and
\eqref{eq:mfpsquare}. We claim
\begin{equation}\label{eq:octmultiquarterreal}
 3P_2^2\le \tfrac65(B_5-P_5^2)+B_7-P_7^2+1/1600.
\end{equation}
Indeed the left side is at most $\sum d'a_2^2$.
The first kind gives $|a_2|\le |a_5|$ by signature.
A single group of the second kind of size four
gives $|a_2|\le |a_5|$ or $|a_2|\le |a_7|$.
For size two the only components are $a_2,a_5$.
When both occur,
$a_2^2\le 6a_5^2/5$ by the norm-one unit argument
of \eqref{eq:oupperunits}. Explicitly, if $|a_2|>|a_5|$
the larger absolute conjugate divided by the smaller
is a norm-one unit of $\Q(\sqrt{30})$ at least
$11+2\sqrt{30}$, so $|a_5/a_2|\ge\sqrt{5/6}$.

For pure type two, $n=6$ and integrality of $1/p_Z$
give $|p_Z|=\sqrt2/(64m')$ with $m'$ a positive odd integer.
We have $5\mid m'$. Otherwise the geometric block at
five is a singleton by Lemma~\ref{lem:localinertia},
whereas a diagonal at five moves the label since
$\eta_2,\eta_5$ differ there. Thus $|a_2|\le\sqrt2/40$.
The total $d'$ for the second kind is $1/2$, proving
\eqref{eq:octmultiquarterreal}.

Write $a=a_{60}=3/4-b_{60}$,
$u_5=P_5+a/\sqrt{60}$ and $u_7=P_7+1/\sqrt{120}$,
both nonnegative. Expand $8(p_0+y_0)$ in the endpoint
lists of Section~\ref{sec:octmultiextra}. We get
\[
\begin{split}
 -P_2-u_5-u_7
 &\ge 2-8(p_0+y_0)-\frac{1+b_{12}}{\sqrt{12}}
        -\frac{3/4+b_{60}}{\sqrt{60}}\\
 &\hspace{14mm}
        -\frac{3}{2\sqrt8}-\frac1{\sqrt{40}}
        -\frac1{\sqrt{24}}-\frac1{\sqrt{120}}
        -\frac1{\sqrt5}>.062 .
\end{split}
\]
Here the cost at eight is for $Q_2$ alone.
At five the two pairs $(1,-1),(-1/2,-1)$
have masses $1/3,2/3$. Hence the normalized cost
for $P_4+Q_4$ is bounded by $(2/3)(3/2)=1$.
Now $B_5\le a/60$ and $B_7\le 1/120$.
Thus the right side of \eqref{eq:octmultiquarterreal}
is at most
\[
   \frac{6}{5\cdot240}+\frac1{1600}
      +\frac{12u_5}{5\sqrt{60}}+\frac{2u_7}{\sqrt{120}}
       <3(.062+u_5+u_7)^2 ,
\]
a contradiction. The rational comparisons and counts
are verified by \rankfile{checks/octmultiquarter.py}{\nolinkurl{checks/octmultiquarter.py}}.
The remaining $40$ lifts lie on two projections and
one lattice $E$. Including the other masses at sixty
gives the asserted counts, proving
Proposition~\ref{prop:octmultiquarter}.%

\section{Two quarter masses}
\label{sec:octmultiquarters}

Retain the notation of Section~\ref{sec:octmultiquarter}.

\begin{proposition}\label{prop:octmultiquarters}
At $m_2=m_5=1/4$ at most $240$ signed lifts on nine
projections satisfy the conditions below. Together the
cases with $L_{60}>0$ therefore give at most
$59488-22856+240=36872$ signed lifts on $213$
projections and $73$ orders.
\end{proposition}

\subsection{A necessary contact}

The $22856$ lifts with these masses have
\[
 t=v=1,\quad r=-1/2,\quad
 b_{12}=1/2,\quad b_{60}=3/8,\quad
 X_8=1/4,\quad Y_8=-1/4.
\]
We claim that the support of $U_2$ meets induction at
three. Indeed put $e=W_2/\sqrt8$ and resolve the
joint endpoint lists at eight. Write $j$ for the
Weyl coordinate at three and $h$ for the product
of the other odd Weyl coordinates. Then
\[
                  -1/3\le j\le1,\qquad -1/5\le h\le1 .
\]
Let $b$ be the indicator of the second dyadic level in
these lists. Since $V$ gives signs $1,-1$ on the two
levels and the odd factors commute with $V$,
\[
   F=\mathbb E((b-1/4)j)=-\tfrac12
                \langle U_2/\sqrt8,S_3e\rangle .
\]
Here $b$ has mean $1/4$. We show $F>0$.

Use $x=7$, $y=3/2$ and add $8(xp_0+yy_0)$ to $F$.
The costs away from eight follow from the lists of
Section~\ref{sec:octmultiextra}. At eight the three
pairs of first and second coordinates before the
factor $jh/\sqrt8$ are $(1,0),(-1,0),(0,-2)$ with
weights $1/2,1/4,1/4$. Write
\[
       M(c,d)=\min_{j,h} j(ch/\sqrt8+d)
\]
over the four corners of the rectangle above. We have
\[
\begin{split}
 F+8(xp_0+yy_0)\ge{}&
   x+y-(x+2y)\left(\frac1{2\sqrt{12}}
                   +\frac3{8\sqrt{60}}\right)
    -\frac{x/2+y}{\sqrt5}\\
 &-x\left(\frac1{\sqrt{24}}+\frac1{\sqrt{120}}
                    +\frac1{\sqrt{40}}\right)\\
 &+\tfrac12 M(x,-1/4)+\tfrac14 M(-x,-1/4)
                      +\tfrac14 M(-2y,3/4)>.027 .
\end{split}
\]
The vacuum term is smaller than $.001$ in absolute
value. This proves the claim by preservation of the
geometric blocks.

\subsection{Two patterns with no possible contact}

On these lifts the minimum of differences in
Section~\ref{sec:octmultiquarter} is again $7/2$.
Both columns still have squared norm six. Use the
row calculation of that section with the new masses,
including the mixed sums and the local ratios.
There are $18464$ lifts for which every possible multiset
has six positions, with $|U_2|=|U_5|=1$ throughout.
This was excluded by the indicator equation there.

On a further $4152$ lifts the only additional pattern
has eight positions with $n=6$. The absolute entries
in the two columns agree. Two positions have absolute
entry $3/2$, the other six have $1/2$.
The larger entries form a group of size two and both
labels are self-dual, since duality preserves the
relative sign and the two signs occur once each.

On the six lattices $E$ here repeat the projective tests
of the preceding section for $\beta$ and $n=6$.
The code at three for $\beta$ is $163$ or $165$ after
Proposition~\ref{prop:octmultiextra}. Among the masks
$36,60,102,164$ the only one permitting either code
for a group is $164$ with signature index $7$.
Thus contact at three requires a group of four among
the smaller entries, by Section~\ref{sec:octmultifivecontact}.
This group contributes zero to the indicator sums
on both columns. On the positions of agreement,
the large entry contributes $\pm3$ to
$\sum 2U_2(Z)\nu_Z$, and only one other position,
with contribution of absolute value at most one,
is left outside the group of four. This contradicts
\eqref{eq:mfpindicator} and proves
Proposition~\ref{prop:octmultiquarters}.

The enumeration in \rankfile{checks/octmultiquarters.cc}{\nolinkurl{checks/octmultiquarters.cc}}
stops at the first multiset outside the two patterns
for any lift that is retained. The comparison on the
rectangle is checked with rational enclosures in
\rankfile{checks/octmultiquarters.py}{\nolinkurl{checks/octmultiquarters.py}}.%

\section{The half masses at eight and sixty with matching parity}
\label{sec:octmultihalfpair}

We continue at $v_2(D)=13/2$ in the multiquadratic
field. As in Section~\ref{sec:octmultiquarter},
take primitive masses only at eight and sixty,
now $m_2=m_5=1/2$. The argument for two conductors
divisible by eight need not apply here.
Use the following minimum in uniformizer units,
with $H=\ker\eta_7$:
\[
       w=\min_{h\in G,\, g\in H}
         v_\pi\big(\lambda_h(A_0)-\lambda_h(A_g)\big).
\]

\begin{proposition}\label{prop:octmultihalfpair}
For these two half masses we have $w=14$.
At most $16920$ signed lifts can occur in this case,
and at most $19340$ in all with positive mass at sixty.
\end{proposition}

\subsection{A second minimum}

There are $34452$ lifts with these two half masses
in Proposition~\ref{prop:octmultiquarters}. They have
\[
 t=v=1,\quad r=-1/2,\quad X_8=1/4,\quad Y_8=-1/2,
           \qquad 8(b_{12},b_{60})=(2,2)
                       \ \text{or}\ (3,0) .
\]
For $w\ne14$ use the same minimum $w'$ with
$\lambda_h$ replaced by $f_h$ from
Section~\ref{sec:octmultiquarter}. On induction the
ratio is $(g+h)(\beta)/(128c_{A_g})$.
Take an upper bound for $w'$ by maximizing the
minimum, truncated at sixteen, over the projective
list for $\beta$ in that section, using the final
$E$. Both numerator and denominator have valuation
two. Divide by $\rho^2$ and compare the cross
products modulo sixteen. The unknown odd scalar on
$\beta$ does not affect the test. The counts are
\[
\begin{array}{c|rrr}
w&12&16&18\\
\text{upper bound for }w'&8&10&10\\ \hline
\text{lifts}&9072&8136&324 .
\end{array}
\]
Thus \eqref{eq:octmulticommonentry} applied to $f_h$
shows that $U_2\pm U_5$ are even integers, using
rationality as before. The two columns have integral
entries of matching parity.

Take the row test of Section~\ref{sec:octmultiquarter}.
The pattern of just two common positions with entries of
absolute value two is impossible by the indicator argument
of Section~\ref{sec:octmulticommon}. With this pattern
removed, on every row $Y$ used, the analogous minimum
on induction for the ratios
\[
                  C_{Y,A_{g+h}}/c_{A_g}
\]
must be at least eight. Indeed, up to a common sign
these are the ratios of a translated label against the
vacuum. In a nonempty support some entry against induction
has absolute value $1/4$. Apply \eqref{eq:octmulticommonentry}
to this entry, translating if necessary.
Use this additional test. The only remaining patterns are
a common support of eight with entries of absolute value
one, or two disjoint pairs with entries of absolute value
two. They occur on $7524$ and $216$ lifts, respectively,
including $144$ lifts counted twice.

\subsection{The possible signatures}

The support of $U_2$ must meet induction at three.
Indeed in the argument of Section~\ref{sec:octmultiquarters}
take $F=\mathbb E((b-1/2)j)$ and $x=14$, $y=1$.
At eight the three masses are now $3/8,1/8,1/2$.
The corresponding contribution to the lower bound is
\[
  \tfrac38 M(x,-1/2)+\tfrac18 M(-x,-1/2)
                        +\tfrac12 M(-2y,1/2) .
\]
Using the actual masses at twelve and sixty gives
$F+8(xp_0+yy_0)>.034$ in both profiles.

Apply the projective tests of
Section~\ref{sec:octmultiquarter}. All induction codes
at three here are $163$ or $165$.
For disjoint pairs, the pair for $U_2$ cannot be of
pure type two at both positions, since the valuation
at three would be integral. Thus it gives a group
of size two with singleton fibers. Use the masks
consisting of index $2$ and one other nonconstant
index, containing all the indices of nonzero row
entries $x_d$. The two positions must come from the
same row orbit, possibly two copies of one row.
The signature index cannot be $2$ by
\eqref{eq:mfpindicator}, since both positions are
self-dual. Requiring one of the two induction codes
leaves only signature index $7$, with mask $132$.

For a common support, form the possible groups of
sizes two, four and eight, with the masks of
Section~\ref{sec:octmultiquarter}. Use all partitions
of the multiset of rows, requiring each group to be
a union of copies of one row orbit. Use
\eqref{eq:octregularJ} multiplied by four modulo
thirty-two and both powers of \eqref{eq:octregularR}
on all eight integral coordinates. Here the calculation
of \eqref{eq:octregularR} uses only the common support
of absolute value one. Use the common odd scalar
on the two $J$-coordinates of each projective choice,
independently between groups and on induction.
Require at least one group with the induction code.
For every group of size two in the enumeration the code
differs from both induction codes.

Two groups of size four cannot have respective signature
indices $2,5$, by \eqref{eq:mfpindicator}. Likewise
if two groups of size two and a group of size four
occur, the smaller two cannot have respective indices
$2,5$. Indeed they would be self-dual with nonzero
contributions to different columns. The larger group
could contribute to at most one of them, since its
signature is a character up to sign.

The only remaining choices have two groups of size
two with mask $36$, with a single group of size four.
Here are the counts by signed lift. In each of the
two smaller groups the valuation $n$ is at most six.
\[
\begin{array}{c|c|c|c|r}
\text{two indices}&\text{large mask}&
\text{large index}& n\text{ on this group}&\text{lifts}\\\hline
5,5&60&4&6&432\\
2,2&164&7&6&936
\end{array}
\]
The first row occurs only for $b_{12}=1/4$.
With the disjoint pairs there are $1512$ distinct lifts.

\subsection{The three angular comparisons}

Keep the notation $P_l,a_l,B_l$ of
Section~\ref{sec:octmultiquarter}. Write $a=a_{60}$.
We have
\[
 P_2^2\le \lambda(a/60-P_5^2)+M_k-P_k^2+\epsilon ,
 \qquad
 \begin{array}{c|ccc}
 k&\lambda&M_k&\epsilon\\\hline
 4&1&1/20&0\\
 7&6/5&1/120&1/1600
 \end{array}
\]
where $k$ is the index on the larger group, and we take
$k=7$ also for disjoint pairs.
Indeed in the common case $P_2^2\le\sum(s/8)a_2^2$.
Use the signature at $k$ on the large group and the
argument of \eqref{eq:octmultiquarterreal} on the
smaller ones. In the first row $|a_2|\le|a_5|$ directly.
In the second the same pure-type allowance suffices
since $n\le6$. For disjoint pairs use just the
two positions of $U_2$, which give
$P_2^2\le B_7-P_7^2$ by signature and the norm.
At five the single pair $(-1/2,-1)$ gives $B_4\le1/20$.

To verify the contradiction, take the lower bound on
\[
 8(xp_0+yy_0)+2r'P_2-(r')^2+
 \lambda(2s'P_5-(s')^2-a/60)+2t'P_k-(t')^2-M_k-\epsilon .
\]
The terms added to the vacuum expression have nonpositive
sum by the inequality just proved. Here are the multipliers
on scale $10^4$:
\[
\begin{array}{cc|rrrrr}
 b_{12}&k&x&y&r'&s'&t'\\\hline
 1/4&4&1578&1399&-789&-323&-2188\\
 1/4&7&1654&0&-827&-323&-827\\
 3/8&7&1692&0&-846&-645&-846
\end{array}
\]
The minima from the endpoint lists of
Section~\ref{sec:octmultiextra} all exceed $.00025$,
contradicting the vacuum bounds.
The verifier \rankfile{checks/octmultihalfpair.py}{\nolinkurl{checks/octmultihalfpair.py}}
checks these comparisons and the computation of
\rankfile{checks/octmultihalfpair.cc}{\nolinkurl{checks/octmultihalfpair.cc}}. This proves
Proposition~\ref{prop:octmultihalfpair}.%

\section{Half masses at eight and sixty with first minimum fourteen}
\label{sec:octmultihalfentry}

\begin{proposition}\label{prop:octmultihalfentry}
The two half masses of Proposition~\ref{prop:octmultihalfpair}
allow at most $488$ signed lifts on eight projections.
With positive primitive mass at sixty and $v_2(D)=13/2$
there are at most $2908$ lifts on $96$ projections,
$45$ orders and $27$ final lattices $E$.
\end{proposition}

Take the $16920$ lifts at $w=14$ in that proposition.
Now \eqref{eq:octmulticommonentry} gives integral
$U_2\pm U_5$, as in Section~\ref{sec:octmultiquarter}.
Use the row orbits and multiset test of that section
with the two new masses. Again omit the common entry
of absolute value two in both columns, by the indicator
argument of Section~\ref{sec:octmulticommon}.
For a row $Y$ in the union of the supports put
\[
 w_Y=\min_{g\in H,\,h\in G}
 v_\pi\left(\frac{C_{Y,A_h}}{c_0}
                  -\frac{C_{Y,A_{g+h}}}{c_{A_g}}\right).
\]
As in Section~\ref{sec:octmultihalfpair}, require
$w_Y\ge8$. Indeed after the omission, at least one
of the two sums or differences is a nonzero integer
of absolute value less than four. If either is odd,
require $w_Y\ge12$, since the corresponding entry
of $V$ has valuation $-12$.

If both columns have the same eight positions with
absolute value one or are supported on disjoint pairs,
apply the group and signature test of
Section~\ref{sec:octmultihalfpair}. Its hypotheses
on the two profiles and the induction codes hold
unchanged. The test leaves only the same possibilities
for the angular comparisons, again with $b_{12}=1/4$
when the large group has signature index four.
Thus both patterns are excluded.

For every other pattern, use the necessary contact
of the support of $U_2$ with induction at three proved
in Section~\ref{sec:octmultihalfpair}. Here is a test
allowing more possibilities than are needed.
For a row orbit of size $r$ up to sign occurring $k$
times, a group as in Section~\ref{sec:octmultishortgroups}
has size $s$ divisible by $r$ and at most $kr$. Indeed
restriction to the signed row gives a quotient of the
group, and all its positions must be present.
For a possible contact consider each subgroup $S$
of $G$ of index $s$ and the mask
\[
 M=\{l\ne0 : \eta_l|_S=\eta_2|_S\}.
\]
It must contain $2$, also $5$ if $U_5$ is present,
and the indices of the nonzero $x_d$. The singleton
mask $\{2\}$ cannot give contact, since a rational
multiple of $\sqrt2$ has integral valuation at three,
whereas both induction codes $163,165$ have odd parity.

Use the projective test of
Section~\ref{sec:octmultishortgroups} with the final
$E$, restoring $\rho^n$ for $n=v_\pi(128c_Y)$.
At $n=2$ even the full nonconstant mask has neither
induction code. For $n=4,6,8,10$ use the masks just
described and require one of the two codes for a
possible contact. Allow contact without this last
test for $s=8$ and $n\ge8$, and leave all other
valuations unrestricted.

The verifier \rankfile{checks/octmultihalfentry.py}{\nolinkurl{checks/octmultihalfentry.py}}
runs \rankfile{checks/octmultihalfentry.cc}{\nolinkurl{checks/octmultihalfentry.cc}}.
It retains a lift as soon as a possible contact
survives on a pattern outside the two excluded above.
It also retains the lift if the multiset search passes
the limit $120000$ on its work counter.
Of the $16432$ lifts excluded, $7888$ admit at least
one multiset of the two excluded patterns and $5536$
admit at least one other multiset before the contact
test. These counts need not be disjoint.
The test retains $240$ lifts by possible contact
and $248$ by the limit. This proves
Proposition~\ref{prop:octmultihalfentry}.%

\section{The last unequal masses at eight and sixty}
\label{sec:octmultiunequal}

\begin{proposition}\label{prop:octmultiunequal}
The forty signed lifts of Proposition~\ref{prop:octmultiquarter}
with $(m_2,m_5)=(3/4,1/4)$ are impossible.
\end{proposition}

\begin{proof}
We continue to use binary indices. In all forty lifts
\[
 t=v=1,\quad r=-1/2,\quad X_8=1/4,\quad Y_8=-1/2,\qquad
 (a_{12},b_{12},a_{60},b_{60})=(7/8,1/8,1/2,1/4).
\]
We first need contact at three on the support of $U_2$.
Take the joint lists of Section~\ref{sec:octmultiextra},
with $F=\mathbb E((b-3/4)j)$ at eight, as in
Section~\ref{sec:octmultiquarters}. The first two
coordinates before the factor $jh/\sqrt8$ are
$(1,0),(0,2),(0,-2)$ with masses $1/4,1/8,5/8$.
Without contact, $F=0$.

Here and below use $u=z_0-2^{-440}$.
We have $.11<u<1/7$ and \eqref{eq:octpure} applies
by Section~\ref{sec:octmultibase}.
The following two bounds give the required contact.
Take lower bounds on
\[
     8(xp_0+yy_0+t'z_0+w E_*)+cF
\]
using the seven tangencies $r_g$ of Section~\ref{sec:octenergy}
when $w=1$. In the first row take $w=0,t'=1$, in the
second $w=1,t'=0$. The parameters on scale $10^4$ are
\[
\begin{array}{c|rrr|rrrrrrr}
 &x&y&c&\multicolumn{7}{c}{r_g}\\
\hline
 1&24545&2727&5400&&&&&&&\\
 2&23454&74490&4183&2232&9060&11493&9798&6309&18078&15897
\end{array}
\]
The minima divided by eight exceed $.126$ and $1.24$.
Thus $F=0$ would give $u>.126$ and $E_*>1.24$, whereas
the function $B$ in \eqref{eq:octpure} is below $1.13$
throughout this interval.

\smallskip
\noindent\emph{The three groups.}
By Section~\ref{sec:octmultiquarter} there are eight
positions of the first kind and four of the second.
Repeat its row test on these lifts. There are $720$
multisets with these multiplicities. The first kind
always consists of two row orbits of four. Their required
masks (the two column indices and those of the nonzero
$x_d$) are $38,102$, respectively. Thus these are two
distinct groups of four and all their labels are self-dual,
since duality preserves the rows. Their indicators are
positive. Indeed at a position of agreement one has
$|V_{Z,0}|=1/8$, so \eqref{eq:octmulticommonentry} has
valuation $1/2$ for some $g,h$, by the minimum $7/2$.
Apply Corollaries~\ref{cor:rotationlocal}
and~\ref{cor:rotationparity} as at the end of
Section~\ref{sec:octmulticommon}.

For the unique final lattice $E$ repeat the projective
test of Section~\ref{sec:octmultiquarter}. The induction
codes at three are $163,165$. At $n=2$ the full
nonconstant mask gives only signature index five and
neither induction code. At $n=6$ among the four masks
$36,60,102,164$ the only contact is possible at
$164$ with signature index seven. Thus the four
positions of the second kind form a single group
with this signature. It contributes zero to the
indicator sum for $U_5$, so the two first groups
contribute with opposite signs.

As before orient the three representatives with
$U_2,U_5$ positive, changing also the sign of $p_Z$
when needed. Write $A,B,C'$ for these groups, in
either order on the first two. For each representative
write $a_l=\sum_g\eta_l(g)g(p_Z)$, and put
$X=a_2$, $Y=a_5$ on the three groups. By signature,
after ordering the first two suitably,
\[
          Y_A\ge |X_A|,\qquad -Y_B\ge |X_B|,
       \qquad |a_7(C')|\ge |X_{C'}|+|Y_{C'}|.
\]
Indeed the sign of $Y$ gives the sign of the
$U_5$ entries in the original basis for each of
the first groups. For the third use trace zero
and $7=2\oplus5$ as in Section~\ref{sec:octmultiregular}.

\smallskip
\noindent\emph{Using the center of the odd spectral interval.}
Write $P_l=\widehat p_l$ and $v=(1/4,1/4,1/2)$.
The vacuum equations and the squared norm bounds
of Section~\ref{sec:octmultiquarter} now give
\[
 v\cdot X=3P_2/2,\qquad v\cdot Y=P_5/2,
\]
\[
 R_5=P_5^2+\tfrac12\|Y\|^2-1/120\le0,
 \quad R_7=P_7^2+\tfrac12(X_{C'}+Y_{C'})^2-1/120\le0 .
\]
At eight we claim the stronger bound
\[
       R_2=P_2^2+\tfrac12\|X\|^2
                       -\sqrt8 P_2/12-1/96\le0 .
\]
Indeed use the centered estimate \eqref{eq:ouppercenter}
with $a_8=1/4$ and the present induction entry $X_8$.
On the three representatives $x_8/q=U_2/2$,
by $X_8=a_8$ or directly by the row test. The odd
compression has spectrum in $[-1/3,1]$, so subtracting
$1/3$ gives
\[
 \left(P_2-\frac{1}{12\sqrt8}\right)^2
   +\frac12\sum_{A,B,C'}\left(X-\frac{U_2}{6\sqrt8}\right)^2
             \le \frac49\cdot\frac{1}{32}.
\]
Expansion using $v\cdot X$ gives the claim.

Finally use the two intervals $[.11,.12],[.12,1/7]$.
To $8(xp_0+yy_0+t'z_0+E_*)$ add
\[
 d(v\cdot X-3P_2/2)+e(v\cdot Y-P_5/2)+m R_2+n R_5+h R_7
\]
with $m,n,h>0$. Take tangents to $P_2^2,P_5^2,P_7^2$
and use the endpoint minima. We have $P_2<0$, since
$8p_0-P_2>.005$ by the same lists. For the terms in
$X,Y$ minimize each quadratic separately, with the
indicated sign inequalities at $A,B$. It suffices to
use the unconstrained minimum at $C'$. On each interval
the result exceeds $8(B(u)+t'u)$ at both endpoints
by more than $.04$, a contradiction by convexity.

The verifier \rankfile{checks/octmultiunequal.py}{\nolinkurl{checks/octmultiunequal.py}} gives
the two rows on scale $10^4$ in order $x,y,t'$, the
seven $r_g$, $d,e,m,n,h$, and the three tangencies.
The row and projective tests in
\rankfile{checks/octmultiunequal.cc}{\nolinkurl{checks/octmultiunequal.cc}} use the $2908$
records of Proposition~\ref{prop:octmultihalfentry}.
\end{proof}
\section{An integral row test for the two quarter masses}
\label{sec:octmultiquartersigned}

\begin{proposition}\label{prop:octmultiquartersigned}
The $240$ lifts of Proposition~\ref{prop:octmultiquarters}
with $m_2=m_5=1/4$ are impossible.
\end{proposition}

\begin{proof}
Use $H=\ker\eta_7$, $V=CT_2^8 C^{-1}$ and $N=8V$
as in Section~\ref{sec:octmultiquarter}. Here too
$U_2\pm U_5$ are integral. Thus $N$ has integral vacuum
column and is integral by Verlinde. In fact
\[
 N_{A_g,A_h}=8\delta_{g,h}-\eta_2(g+h)1_H(g+h).
\]
Let $\mathcal U$ be the union of the two supports off
induction. Write
\[
         r_Y^a=N_{Y,A_a}=U_2(Y)+(-1)^a U_5(Y)
                  \qquad(Y\in\mathcal U,\ a=0,1).
\]
Take $f=\lambda_1$ of Section~\ref{sec:octmultiwaverows},
so $f(Y)=C_{Y,A_1}/C_{Y,0}$ on the block at two.
Set
\[
        b_a=8 f(A_a)-\sum_{g\in a+H}f(A_g).
\]
For each $Z\in\mathcal U$, the integers $n_Y=N_{Z,Y}$
satisfy the following simultaneous congruences modulo
$64$
\begin{align*}
     \sum_{Y\in\mathcal U} n_Y r_Y^a&\equiv-4r_Z^a,\\
     \sum_{Y\in\mathcal U} n_Y r_Y^a f(Y)&\equiv-b_a r_Z^a
                                          \qquad(a=0,1).
\end{align*}
Indeed take the $(Z,A_a)$ entries of $N^2=64I$ and of
$N\operatorname{diag}(f)N$, using the integrality test
of Lemma~\ref{lem:localrotation} as in
\eqref{eq:octmulticommonentry}. The right sides remove
the contribution from induction. Solvability is unchanged under sign choices on the rows,
upon multiplying $n_Y$ by the product of the two signs
at $Y,Z$.

Repeat the row test of Section~\ref{sec:octmultiquarter}
on these lifts. For each translated row use the value
of $f$ given at the representative by the ratio of its
entries in columns $A_{g+1},A_g$, for translation by
$g$. Work in the four coordinates of $\Z[\zeta_8]$.
Eliminate the $n_Y$ by triangular reduction and test
the resulting conditions on the two right side
coordinates $(r_Z^0,r_Z^1)$ for every row. The surviving
entries $U_l(Y)$ are all $0,\pm1$. This gives the following multiset counts.
\[
\begin{array}{r|rrr}
 \text{before}&\multicolumn{3}{c}{\text{after, by size of intersection}}\\
        &6&2&0\\ \hline
   85800&864&216&1512 .
\end{array}
\]
Size six was excluded by the indicator sum in
Section~\ref{sec:octmultiquarters}.

In size two there are three distinct row orbits of
size two on the support of $U_2$, all with $n=6$.
The pairs of data $(|U_5|,\text{required mask})$ are
$(0,6),(0,36),(1,36)$. Thus each orbit is a group
of two and its mask is the required mask. On the four
final lattices $E$ the projective tests of
Section~\ref{sec:octmultiquarter} give only codes
$163,165$ at three on induction, and neither code on
these masks. This contradicts the necessary contact
of Section~\ref{sec:octmultiquarters}.

Finally suppose the two supports are disjoint. Use the global
central character $R(Y)=g(p_Y)/p_Y$ for the binary
index $g=1$, and put $r=g(p)/p$. Now
$N_{Y,0}^2=1$ throughout $\mathcal U$, so
$\sum_{Y\in\mathcal U} N_{Y,0}^2 R(Y)$ is rational.
Indeed the signed diagonal permutations preserve this
set, taking $p_Y$ to its translates up to sign, and the
signs cancel in $R$. By integrality at the vacuum of
$V\operatorname{diag}(R)V$ it follows that
\[
           48r+\sum_{h\in H}h(r)\in
                       \Q_2+64\mathcal O .
\]
Already modulo sixteen this fails. On all four $E$,
restore the factor $\rho^2$ in the projective induction
list for $128p$ and compute the sum on $H$ in the integral
basis. In every case a nonconstant coefficient is
nonzero modulo sixteen. The calculation is in
\rankfile{checks/octmultiquartersigned.py}{\nolinkurl{checks/octmultiquartersigned.py}} and
\rankfile{checks/octmultiquartersigned.cc}{\nolinkurl{checks/octmultiquartersigned.cc}}, starting
from the same $2908$ records as in
Section~\ref{sec:octmultiunequal}.
\end{proof}
\section{Joint projections for the two half masses at eight and sixty}
\label{sec:octmultihalfjoint}

\begin{proposition}\label{prop:octmultihalfjoint}
The $488$ signed lifts of
Proposition~\ref{prop:octmultihalfentry} with
$m_2=m_5=1/2$ and no other primitive masses are impossible.
Together with Propositions~\ref{prop:octmultiunequal}
and~\ref{prop:octmultiquartersigned}, this gives at most
$2908-40-240-488=2140$ signed lifts on $77$ projections
and $36$ orders for $L_{60}>0$ at $v_2(D)=13/2$.
\end{proposition}

Use $C,V,N,H,U_l$ as in Section~\ref{sec:octmultiquarter}.
The important overlap here is between two different
projections of the mode of conductor eight. We keep
the signs at one of them even when doing a calculation
only on the support of the other.

\subsection{The denominator and the disjoint case}

If $4Ve_0$ is integral, the parity argument of
Section~\ref{sec:octmulticommon} gives two disjoint pairs
or a common support of eight. Indeed the indicator
argument excludes two common positions of absolute
value two. With four common odd positions, the two
remaining singleton rows would contribute
$\eta_2(g)(\eta_2(h)-\eta_5(h))/16$ to the entry
$(0,A_g)$ of $M_h$ for $g,h\notin H$, violating
integrality. For the two possible supports apply
the tests of Section~\ref{sec:octmultihalfentry}.
The \rankfile{checks/octmultihalfjoint.cc}{verifier} repeats those tests separately, including
the lifts retained by the limit on the work counter.

Otherwise some entry $V_{Z,0}$ has valuation $-3$.
For each central dimension $d$ and $g\in H$, apply
\eqref{eq:octmulticommonentry} to the global character
with values $h(d)$ on induction. Thus
$g(d)-d\in8\mathcal O$. Here $\gamma$ has valuation $1/2$,
so we recover a lattice containing the central dimensions
by taking the full inverse image
\[
 R_0=\{x\in\mathcal O:T(\gamma x E)\subset32\Z_2\},
 \qquad T=\Tr/4 .
\]
Indeed $\gamma/\beta$ is a unit in the algebra generated
by these dimensions, by the retraction of
Section~\ref{sec:octmultilow}. Intersect $R_0$ with the
conditions $g(x)-x\in8\mathcal O$ for all $g\in H$ to obtain $R'$.
Use the new lattice $E'$ dual to $\gamma R'$ at $32$,
checking $\gamma'$ and all translates of $\gamma$
in $\gamma R'$. There are four choices for $E'$.
Furthermore $w_Y\ge12$ on the entire union of the
supports. Indeed, use the same difference of induction
vectors with the local character of $Y$ and the
single entry of valuation $-3$.

Suppose now that the supports are disjoint.
Use the global character $R$ of
Section~\ref{sec:octmultiquartersigned} and write $r=R(A_0)$.
The weights $N_{Y,0}^2$ are constant on each orbit
off induction. They give a scalar sum there. On
induction the weights are $36$ at zero and $4$ at the
other three positions of $H$. Hence
\[
                 8r+\sum_{h\in H}h(r)
                           \in\Q_2+16\mathcal O .
\]
The projective induction test modulo sixteen on $E'$
gives $448$ classes in all. None satisfies this condition.

\subsection{Bounds on the part missing induction at three}

Write $e=W_2/\sqrt8$, $U=U_2/\sqrt8$ and
\[
 X=\sqrt8 PCe-\tfrac14 e,\qquad
 T=P_*P S_3e .
\]
Here $P$ and $P_*$ project onto dyadic and odd twist one.
Both $U$ and $X$ vanish on induction, and their Gram
matrix is
\[
       \begin{pmatrix}1&1/4\\1/4&7/16\end{pmatrix}
\]
by Section~\ref{sec:octmultifour}. In the lists at eight
let $\sigma$ be the first dyadic coordinate and
$\delta$ the sign of $V$. Thus $(\sigma,\delta)$ takes
the values $(1,1),(-1,1),(0,-1)$ with masses
$3/8,1/8,1/2$. Write $j$ for the Weyl coordinate at
three and $P'$ for the first coordinate of the product
list before division by $\sqrt8$. Use
\[
 J=\mathbb E j,\quad
 U_0=-\mathbb E(\delta j),\quad
 X_0=\mathbb E((1/4-\sigma)j),\quad
 X'=\mathbb E((\sigma-1/4)P')/\sqrt8 .
\]
The joint resolution gives
\[
 \langle e,T\rangle=J,\quad
 \langle U,T\rangle=-U_0,\quad
 \langle X,T\rangle=-X_0,\qquad
 \|T\|^2\le\mathbb E j^2\le(1+2J)/3 .
\]
It also gives $\langle X,P_*P S e\rangle=X'$.
Indeed on the mode in question the normalized
compression $\sqrt8 PCP$ is self-adjoint. Its square
on the cyclic calculation is the first dyadic level
projection. This follows from the level norm in
Section~\ref{sec:octmultifour}, or by equality in
the contraction bound on that level. The odd factors
commute with the level projections and with this
compression. Thus the same spectral resolution can
be used throughout, including the second moment
bound of \eqref{eq:mfpsquare}. Splitting the odd
eigenvalues into endpoints preserves the indicated
linear terms and can only increase the square bounds.

Let $D'$ be any set of positions known to miss induction
at three. For $M=uU+dX$ we obtain
\[
 32768\|\mathbf1_{D'}M\|^2<c,\qquad
 \begin{array}{c|rrrr}
 (u,d)&(1,0)&(1,1)&(1,2)&(0,1)\\\hline
 c&21248&27456&51712&9344
 \end{array}
\]
Indeed $T$ vanishes there by block preservation. Hence
for any $A,K$,
\[
 2AJ+2K(uU_0+dX_0)\le (1+2J)/3+A^2+
         K^2\big(\|M\|^2-\|\mathbf1_{D'}M\|^2\big)
\]
by the squared distance to $Ae-K\mathbf1_{(D')^c}M$.
The eight rows in the function \rankfile{checks/octmultihalfjoint.py\#L12}{\texttt{bounds}} in
\rankfile{checks/octmultihalfjoint.py}{\nolinkurl{checks/octmultihalfjoint.py}} give the
certificates, four for each profile of
Section~\ref{sec:octmultihalfpair}. For precision,
write $z=z_0-2^{-440}$. Both profiles give $z>.1185$
by minimizing $8(3p_0/2+3y_0/4+z_0)$ on the endpoint
lists. Add
\[
                  8(xp_0+yy_0+h z_0+w E_*)
\]
to the left side of the preceding distance inequality
minus its right side, replacing the squared norm on
$D'$ by $c/32768$. Use the seven tangencies of
Section~\ref{sec:octmultibase} to bound $E_*$ below.
The \rankfile{checks/octmultihalfjoint.py}{data} give $x,y,h,w$, the seven tangencies and $A,K$
on scale $10^4$. The minimum exceeds $8(hz+wB(z))$
by more than $10^{-5}$ at both $.1185$ and $1/7$.
This contradicts \eqref{eq:octpure} and convexity if
the asserted bound on $D'$ fails.

\subsection{The integral and group tests}

Enumerate the row multisets of Section~\ref{sec:octmultiquarter}
on $E'$, with $w_Y\ge12$. Apply the preceding four
bounds, first using the possible contacts of
Section~\ref{sec:octmultihalfentry}. The following
linear test is convenient before assigning all the
groups. Set $r_Y^a=N_{Y,A_a}$ for $a=0,1$.
For each $Z$ on the union of the supports use the
unknowns $n_Y=N_{Z,Y}$ there. Impose
\[
 \sum_Y n_Y r_Y^a\equiv0\pmod{128},\qquad
 \sum_Y n_Y r_Y^a f(Y)^j
 \equiv -\sum_{g\in G}N_{Z,A_g}N_{A_g,A_a}f(A_g)^j
                               \pmod{64j\mathcal O}.
\]
Use simultaneously $j=1,2$ and all $f=\lambda_h$.
The first equality holds even over the integers by
$N^2=64 I$, since the two active modes have zero
compression on induction. The rest follow from
\eqref{eq:mfnmom}. One may allow independent unknowns
on every translate even for a shorter orbit.
For equal pairs of active entries the right sides are
the same, up to overall sign.

Every remaining row has $n=2,6,10$, with at most four
positions of any one row orbit at $n=10$.
Partition the copies of each row orbit into groups
as in Section~\ref{sec:octmultihalfentry}. For a group
of size $s$ take every subgroup of $G$ of index $s$
and use the nonconstant modes restricting like an
active entry on that subgroup. Require all active
entries and all nonzero $x_d$ in this mask.
Use the projective tests of that section and
repeat the bounds for $D'$ using the actual choices
of codes. In applying \eqref{eq:mfpindicator}, only
groups of signature index $l$ contribute to column
$l$. Allow either sign times $s|U_l(Y)|$ for each
such group. This includes a zero contribution from
dual pairs. Indeed one can take as group the orbit of the
record consisting of both entries, all $x_d$ and
$\alpha$, up to a common sign. The action factors
through $G$. Each record occurs with equal multiplicity
in a given physical orbit, and duality preserves the
record. For non-self-dual labels the copies can
therefore be paired, including copies on a second
physical orbit if necessary, with opposite signs.

Use the two functions $f_h,g_h$ at the end of
Section~\ref{sec:octmultiquarter}, with the same odd
scalar convention. Impose
\[
 \sum_Y N_{Y,A_a}N_{Y,A_b}f(Y)^j\equiv0
                   \pmod{16j\mathcal O},
 \qquad 0\le a\le b\le1,\quad j=1,2 ,
\]
now including induction. This follows again from
\eqref{eq:mfnmom}. As there, use six fixed linear
combinations modulo thirty-two. At the same time
impose for $l=2,5$
\[
    \sum_{\text{groups}}s U_l(Y)J_l(\alpha_Y)
                       \equiv8J_l(\beta)\pmod{32},
\]
where the representative is oriented to make the two
entries nonnegative. This is the vacuum identity of
\eqref{eq:octregularJ} with the entries retained.
Here $s U_l(Y)$ is integral, and $J_l(\rho^2\mathcal O)$
is even, so the projective precision suffices.

\subsection{Combining the two projections}

Every surviving choice has $b_{12}=3/8$, $b_{60}=0$.
There are just $36$ different lists of the following
data, including one extra sign test described below.
For a group put
\[
 u=U_2(Y),\quad v=U_5(Y),\quad x'=x_8(Y)/32,\quad
 k=\text{signature index},\quad
 t=\mathbf1_{\text{same code as induction}} .
\]
Keep $(s,2u,32x',2v,k,t)$, adding sizes for equal last
five entries. The indices $k$ are $2,7$. Define
$A',B'$ to be the oriented Fourier sums of $p_Y$ at
$2,5$ as in Section~\ref{sec:octmultifivepair}, and
$T'=\sqrt8\,T_Y$ in the same orientation.
Thus $T'=0$ if $t=0$. Put $P_l=\widehat p_l$ and
use $B_l$ from \eqref{eq:mfpsquare}. With the sums
below weighted by $s/8$, we have
\[
 \sum (uA',x'A',uT',x'T',vB')=
              (P_2,X',-U_0,-X_0,P_5)
\]
and
\begin{align*}
 P_2^2+\sum(A')^2&\le B_2,&
 J^2+\sum(T')^2&\le\mathbb E j^2,\\
 P_5^2+\sum(B')^2&\le B_5,&
 P_7^2+\sum_{k=7}(|A'|+|B'|)^2&\le B_7 .
\end{align*}
In these formulas include one further term of size
$7/2-\sum_{\rm groups}s(x')^2$ with $x'=t=1$,
$u=v=k=0$ if this size is positive. It represents
projection along the remaining part of $X$ outside
the supports. The sum in the size formula is unweighted.
These identities follow from the two vacuum identities,
the three inner products with $X,U$ above, and orthogonal
projection. On the additional term take $B'=0$.
The last inequality uses $\eta_2\eta_5=\eta_7$ and
the zero constant coefficient, as in the proof of
\eqref{eq:mfpsigned}, with either relative sign.
When $k=2$ one has $|A'|\ge|B'|$ by signature.
One can keep separate variables for repeated groups,
even when the data for them were combined.

For the extra test take two groups of four with
$u=v=1/2$, $x'=\pm1/4$ respectively, $n=2$, $k=2$,
each the unique copy of its row orbit of four.
They are self-dual. Their second indicators are $+1$
by the same entry argument as in
Section~\ref{sec:octmultiunequal}. If the sum of $su$
on all groups with $k=2$ is less than eight, then
on at least one of these groups $A'\ge0$.
Indeed two negative groups would contribute $-4$
to \eqref{eq:mfpindicator}, which could not cancel.
Use this test only when each of these two entries of
the list still has size four. This requires testing
both choices for six lists, giving $42$ comparisons.

For clarity we give the format of the rational certificates
in \rankfile{checks/octmultihalfjoint.txt}{\nolinkurl{checks/octmultihalfjoint.txt}}. A row starts
with the sign of the chosen $x'$ in the extra test, or
zero without that test, the number of entries and the
six integers for each, before adding the further term.
Then come the interval count and, per interval, the data
\[
 x,y,h,w,\ (r_g)_{g=1}^7,\ 
 (\lambda_i)_{i=2,3,5,7},\ (q_i)_{i=2,3,5,7},\ a,b,c,d,f
\]
on scale $10^9$. Use $[.1185,1/7]$, splitting at
$.1215,.1245$ for three intervals. To the same vacuum
expression as before add the four square inequalities
in order $2,3,5,7$, left minus right, with the positive
weights $\lambda_i$, and the five identities in their
displayed order with coefficients $a,b,c,d,f$.
Use tangencies $r_g$ for the energy and $q_i$ for
the four squares of $P_2,J,P_5,P_7$ respectively.
The terms in the list variables now separate.
Minimize the quadratic in $T'$ directly. For $A',B'$
use the stationary point if allowed and the boundary
rays in each quadrant, including zero. For the
comparison with an extra sign use $A'\ge|B'|$ on
the specified entry. The endpoint minimum with these
row minima added exceeds $8(hz+wB(z))$ by more than
$10^{-6}$ at each end of the interval. Here $0\le w\le1$
and all the data have absolute value at most forty
after scaling, so the vacuum errors and the error in
\eqref{eq:octpure} are absorbed.

The verifier \rankfile{checks/octmultihalfjoint.py}{\nolinkurl{checks/octmultihalfjoint.py}}
checks these bounds by rational arithmetic and compares
the lists with \rankfile{checks/octmultihalfjoint.cc}{\nolinkurl{checks/octmultihalfjoint.cc}}.
The input consists of the records of
Section~\ref{sec:octmultihalfentry}. The output also
omits the cases excluded by Sections~\ref{sec:octmultiunequal}
and~\ref{sec:octmultiquartersigned}.
This proves Proposition~\ref{prop:octmultihalfjoint}.%

\section{Four positive masses at order sixteen}
\label{sec:octmultifourmasses}

\begin{proposition}\label{prop:octmultifourmasses}
The $432$ lifts of Proposition~\ref{prop:octmultihalfentry}
with $L_{12}>0$ are impossible.
\end{proposition}

\begin{proof}
Use binary indices for characters and conductor subscripts
for $x_d,X_d$. On these lifts the positive masses at order
sixteen are
\[
          (m_1,m_5,m_2,m_6)=(1/8,1/8,1/2,1/4).
\]
Also $t=v=1$, $r=-1/2$, $|X_{120}|=1$,
$a_{24}=a_{120}=1$. There are $144$ lifts with $X_{24}=0$
and $288$ with $|X_{24}|=1$.

Put $V=CT_2^8 C^{-1}$ with $C=S_2$, and $N=16V$.
Write $\mathcal U$ for the union of the off-induction
supports of its induction columns. This set is at twist
one as in Section~\ref{sec:octmulticommon}. Write
\[
 \begin{split}
 R(g)&=-\tfrac12(\eta_1(g)+\eta_5(g))-2\eta_2(g)-\eta_6(g),\\
 n(g)&=16\delta_{0g}+R(g),\qquad
 N_{A_g,A_a}=n(g+a),\qquad r_a(Y)=N_{Y,A_a}\quad(Y\in\mathcal U).
 \end{split}
\]
All four active characters change sign at $3$, so
$r_{a+3}=-r_a$, and $V$ fixes $e_{A_a}+e_{A_{a+3}}$.

Take $\lambda_h(Y)=C_{Y,A_h}/C_{Y,0}$ on the block
at two. The denominators are nonzero by
Lemma~\ref{lem:localentry}. By Lemmas~\ref{lem:localrotation}
and~\ref{lem:localadjacent}, on the twist-one positions,
\begin{equation}\label{eq:fourmassesmom}
 \begin{split}
 N\operatorname{diag}(\lambda_h)N&\equiv0\pmod{256},\\
 N\operatorname{diag}(\lambda_h^2)N&\equiv
                  256\operatorname{diag}(\lambda_h^2)\pmod{512}.
 \end{split}
\end{equation}
Indeed $R_{8,2}=C^2V$, $R_{16,2}=C^2$, with $C^2$ a
signed permutation. As in \eqref{eq:octmulticommonentry},
the first test on the fixed pair shows $r_a(Y)$ is
integral at two, using
\[
    \min_h v_2\big(\lambda_h(A_a)-\lambda_h(A_{a+3})\big)=4
\]
and translation. It is rational since $V$ is rational.

We use $f=1+\lambda_3$, $f_j=f(A_j)$. Off induction on
$\mathcal U$, all $x_5,x_{120}$ vanish by their bounds
in Section~\ref{sec:octmultiquarter}. In the expansion
of $C_{Y,0}$ from the $x_d$ only the four active characters
and possibly the binary index $3$ can therefore occur.
In particular $f(Y)=0$ unless $x_{24}(Y)\ne0$.

\smallskip
\noindent\emph{The zero value of $X_{24}$.}
Here the final lattice $E$ contains $\sqrt6$.
Indeed in its displayed integral basis coordinates
$5E_1-2E_3+E_7=(0,5,0,-1,0,0,0,0)$, indexing the
rows from zero. Thus $Cw(\sqrt6)$ is integral at two
by Section~\ref{sec:octmultilow}. Its entry at $Y$ is
$\mathrm i\sqrt3\,x_{24}(Y)/64$, so $64\mid x_{24}(Y)$.
The squared norm budget for $x_{24}$ is $8192$.
If there is such a nonzero entry on $\mathcal U$,
its row orbit up to sign has size at least two, since
the character at $3$ is positive on this coordinate
and negative on all active ones.
Hence there are exactly two such positions, forming
one row orbit of size two.

At the two positions only one active mode can occur
in the $r_a$. Indeed two distinct active characters
together with the binary index $3$ give four distinct
rows up to sign. Thus $r_4=\pm r_0$ there with one
common choice of sign. But the induction contributions
to the $(0,A_a)$ entry of $N\operatorname{diag}(f)N$ are
\[
       \sum_j n(j)n(j+a)f_j\equiv
            \begin{cases}128&a=0,\\0&a=4\end{cases}
                              \pmod{256}.
\]
This contradicts \eqref{eq:fourmassesmom} whether
or not the two positions are present.

\smallskip
\noindent\emph{The nonzero values of $X_{24}$.}
Now $x_{24}=0$ off induction, so $f$ vanishes on
$\mathcal U$. On induction
\[
       v_2(f_j)=7/2,\qquad f_j f_{j+3}\equiv128\pmod{256}.
\]
For any $Y\in\mathcal U$, the $(Y,A_a)$ entry for $f$
in the first test of \eqref{eq:fourmassesmom} gives
\[
   16r_a(Y)f_a+\sum_{j\in\{0,1,4,5\}}r_j(Y)R(j+a)f_jf_{j+3}
                      \equiv0\pmod{256},
\]
using $f_j+f_{j+3}=f_j f_{j+3}$. The sum is congruent
to a rational integer, whereas the first term would have
valuation $15/2$ for odd $r_a(Y)$. Hence all $r_a(Y)$
are even at two.

For $z\in\Q(\zeta_8)$ write $[k]z$ for the coefficient
of $\zeta_8^k$ in the power basis, and put
\[
             H(z)=[0](z^2)-8[1]z-1.
\]
On $\mathcal U$ we have
$C_{Y,0}=b\sqrt2+\mathrm i a$ with rational $a,b$,
and $C_{Y,A_1}=\overline{C_{Y,0}}$.
Thus $\lambda_1(Y)=A+B\mathrm i\sqrt2$ with
$A^2+2B^2=1$ and $B=-2ab/(a^2+2b^2)\in2\Z_2$
by the distinct valuations in the denominator.
Since $\mathrm i\sqrt2=\zeta_8+\zeta_8^3$,
\[
           H(\lambda_1(Y))=-4B(B+2)\in32\Z_2 .
\]
Consequently $r_0(Y)^2H(\lambda_1(Y))\equiv0\pmod{128}$.
The same sum over all positions vanishes modulo $128$
by the two vacuum entries of \eqref{eq:fourmassesmom}
and $N^2=256I$. On induction, however,
\[
                 \sum_j n(j)^2 H(\lambda_1(A_j))
                           \equiv64\pmod{128},
\]
a contradiction.

All the induction comparisons use just
$\lambda_h(A_j)=c_{j+h}/c_j$, with
\[
     128c_j=16\left(1+\sum_d
           \eta_{l(d)}(j)\frac{\omega_d X_d}{\sqrt{d_2}}\right)
\]
in the notation of Section~\ref{sec:octmultifour}.
The short check \rankfile{checks/octmultifourmasses.py}{\nolinkurl{checks/octmultifourmasses.py}}
divides these entries by $1+\mathrm i$ and inverts the
units in the power basis. It reads the same $2908$
records as Section~\ref{sec:octmultihalfentry}.
\end{proof}
\section{Three further patterns at sixty and one hundred twenty}
\label{sec:octmultimixed}

\begin{proposition}\label{prop:octmultimixed}
Among the lifts of Proposition~\ref{prop:octmultihalfjoint},
with $L_{12}=0$, the following three patterns of primitive
mass are impossible. The subscripts are binary indices.
\[
\begin{array}{r|rrrr|r}
 &4m_2&4m_3&4m_5&4m_7&\text{lifts}\\\hline
 1&1&2&1&2&80\\
 2&2&2&1&2&80\\
 3&3&0&1&2&28
\end{array}
\]
Together with Proposition~\ref{prop:octmultifourmasses}
this gives at most $1520$ signed lifts on $36$ projections
and $14$ orders for $L_{60}>0$ at valuation $13/2$.
\end{proposition}

\subsection{A test on several columns at once}

Use $V=CT_2^8 C^{-1}$ and
$U_l=VW_l-(1-2m_l)W_l$. Write $I$ for induction,
$L$ for the set of active indices and $\mathcal U$ for
the union of the supports of their $U_l$.
As in Section~\ref{sec:octmultiquarter},
\[
 V_{A_g,A_a}=\delta_{g,a}-\tfrac14
            \sum_{l\in L}m_l\eta_l(g+a),\qquad
 V_{Y,A_a}=\tfrac18\sum_{l\in L}\eta_l(a)U_l(Y)
               \quad(Y\in\mathcal U).
\]
The columns $U_l$ are on twist one off induction.

Use the zero, first and second moment equations,
that is $V^2=1$ and \eqref{eq:mfnmom} for
$f=\lambda_h$, $1\le h\le7$.
First take every $w$ on $I$ with entries in
$\{0,1,-1\}$ perpendicular to the active modes,
up to sign. These vectors are fixed by $V$, so at
each $Y\in\mathcal U$ we have
\[
 \sum_{g\in G}\sum_{l\in L}\eta_l(g) U_l(Y)
                         f(A_g)^j w_g\in8j\mathcal O
                      \qquad(j=1,2).
\]
Use these restrictions to enumerate the integer
coordinates $64U_l(Y)$, together with their norm
bounds. Orient all nonzero entries positively,
possible since the differences with index two,
namely $1,7,5$ in the binary group, are independent.
If there are $k$ nonzero entries, this part of the
row has $2^{k-1}$ translates up to sign.

Use the row calculation of Section~\ref{sec:octmultiquarter}
with the additional active entries at the conductors
$24,120$ in their usual coordinates. The active
coordinates can all be put last in the triangular
elimination. Keep also the seven $x_d$ of
Section~\ref{sec:octmultifour}. Write $d_l$ for the
conductor of mode $l$. Apply the same mixed sum
tests for each active column,
\[
 \sum_{Y\in\mathcal U} U_l(Y)^2=32m_l(1-m_l),
 \qquad
 \sum_{Y\in\mathcal U}x_{d_l}(Y)U_l(Y)=16q m_l X_{d_l},
 \qquad q=32 .
\]
As before use the bound on the total of $x_d^2$
and Cauchy's inequality on the remaining coordinates.

Put $N=bV$, where $b=16$ for patterns one and two,
and $b=8$ for pattern three. The enumeration gives
$N_{Y,A_a}$ integral for every retained row, so $N$
is integral by Verlinde. Write $r_a(Y)=N_{Y,A_a}$,
including the known rows of $I$.
Use all eight columns simultaneously. Let $v(Y)$
consist of the following entries, expressed in the
power basis of $\Z[\zeta_8]$ for the last two types:
\[
      r_a(Y),\qquad 2r_a(Y)\lambda_h(Y),\qquad
                   r_a(Y)\lambda_h(Y)^2 .
\]
Use the common modulus $2b^2$. Then
$\sum_{Y\in I\cup\mathcal U}r_0(Y)v(Y)$ has first entries
$b^2\delta_{a,0}$, second entries zero and last entries
$b^2\delta_{a,0}\lambda_h(A_0)^2$ modulo this modulus.
Moreover, for each $Z\in\mathcal U$ one must have
\begin{equation}\label{eq:octmixedcomplete}
        -\sum_{Y\in I}N_{Z,Y}v(Y)
                   \ \in\ \sum_{Y\in\mathcal U}\Z v(Y)
                         \pmod{2b^2}.
\end{equation}
Indeed the coefficients on the right can be taken
to be $N_{Z,Y}$.

\subsection{The search and the character at three}

For pattern two, the required sum for $r_0v$ after
subtracting the induction terms fails even to belong
to the span of all the orbit sums. This uses $47200$
row orbits in total over the $80$ lifts.
For the other two patterns, discard rows failing
\eqref{eq:octmixedcomplete} for some translate, using
on the right all available rows and their translates.
Repeat at most ten times.

For clarity, the remaining multiset calculation in
\rankfile{checks/octmultimixed.cc}{\nolinkurl{checks/octmultimixed.cc}} works as follows.
Group the orbits by their oriented active entries.
Choose counts of positions in each group so as to
give all the prescribed squared norms of the $U_l$.
Each count is a multiple of the least orbit size $s$
in that group, since the sizes are powers of two.
Then select the actual orbits with repetition, imposing
the bounds on the seven sums of squares and the mixed
sum tests. Use also $28$ fixed integral combinations
of the congruences for $r_0v$, together with the
mixed sums in units of two, modulo $2b^2$.
The latter are integral in these units on each orbit.
For a group with $a$ remaining positions and one
least orbit contributing $v_*$ to this combined test,
allow $(a/s)v_*$ plus the span of
$v_i-(s_i/s)v_*$ over all orbits of size $s_i\le a$
with contribution $v_i$. Indeed any selection has
$\sum_i s_i=a$, with multiplicities.
Finally test $32$ fixed integral combinations of
\eqref{eq:octmixedcomplete} on the selected orbits
alone. Projecting in either test can only enlarge
the list. The resulting counts are
\[
\begin{array}{r|rr|rr|r}
 &\multicolumn{2}{c|}{\text{row orbits}}&
 \multicolumn{2}{c|}{\text{multisets}}&\text{lifts}\\
 &\text{initial}&\text{retained}&
 \text{before last test}&\text{after}&\text{left}\\\hline
 1&35704&14448&856&0&0\\
 3&2188&2188&336&336&24
\end{array}
\]

In all $336$ multisets, every row on the support of
$U_7$ has $n=v_\pi(128c_Y)=2$. For pattern three
there are just two lattices $E$. In both, using
the projective test of Section~\ref{sec:octmultishortgroups}
at $n=2$, the full mask for induction gives only
code $165$, and the full nonconstant mask for a
row off induction gives only code $164$.
Thus the latter dimension is a nonunit at three,
since the valuations of the two numerators differ
by a half integer and the dimension is integral.
Moreover, after removal of the valuation at three,
the projective cube for induction has representative
of ternary code $82$, with digits $00010001$.
Its translates act by $\eta_6$ on the line.
Restoring the factor $\sqrt3$ contributes $\eta_1$.
Since cubing is injective on residue fields, this gives
$u_g\equiv\eta_7(g)$ for all $g$ at either place above three.
But $VW_7=U_7$ since $m_7=1/2$.
Lemma~\ref{lem:octmultieightprime} with $r=8$ now
gives a contradiction, proving the proposition.%

\section{Three active modes including twenty-four}
\label{sec:octmultithreecontact}

The remaining cases of Proposition~\ref{prop:octmultimixed}
fall into three patterns. List all the positive masses
at order sixteen by their binary indices, with a zero
for an absent mode.
\[
\begin{array}{c|rrrr|r}
     &4m_2&4m_3&4m_5&4m_7&\text{lifts}\\\hline
 A&2&2&1&0&864\\
 B&1&2&1&0&456\\
 C&2&0&2&2&200
\end{array}
\]

\begin{lemma}\label{lem:octmultithreecontact}
In patterns $A,C$ the support of $U_2$ meets a geometric
block at three containing an induction position.
\end{lemma}

\begin{proof}
Use Section~\ref{sec:octmultiquarters} with
$F=\mathbb E((b-1/2)j)=-\tfrac12
\langle U_2/\sqrt8,S_3 W_2/\sqrt8\rangle$.
Take $y=1$ in $A$, $y=1/4$ in $C$. At eight the two
masses are equal, $Y_8=-1/2$, and $X_8$ is respectively
$0,1/4$. Put $x=(1/2+X_8)/2$.
With
\[
 M(c,t)=\min_{j\in\{-1/3,1\},\ h\in\{-1/5,1\}}
                          j(ch/\sqrt8+t),
\]
the endpoint bounds of Section~\ref{sec:octmultiextra} give
\[
\begin{split}
 8(p_0+yy_0)+yF\ \ge\ & 1+y-\sum_{d\ne8}\frac{r_d}{\sqrt d}\\
 &{}+x M(1,-y/2)+(1/2-x)M(-1,-y/2)+\tfrac12 M(-2y,y/2).
\end{split}
\]
Here the sum uses the six nonconstant modes away from eight.
Their costs and the lower bounds on the result are
\[
 \begin{array}{c|rrrrrr|c}
     &r_{12}&r_{60}&r_{24}&r_{120}&r_{40}&r_5&\text{bound}\\\hline
 A&1&1&3/2&1&1&5/4&.00465\\
 C&7/8&1/2&1&3/4&1&3/4&.006809
 \end{array}
\]
Indeed at a conductor divisible by three use $a_d+2yb_d$,
and at forty use $a_{40}=1$. At five the three pairs of
Section~\ref{sec:octmultiextra} have weights
$(1/8,3/4,1/8)$ and $(0,1,0)$ respectively.
The vacuum term has absolute value below $10^{-6}$.
Thus $F>.0046$ in $A$ and $F>.0272$ in $C$.
The lemma follows by preservation of the geometric blocks.
\end{proof}

\begin{proposition}\label{prop:octmultithreecontact}
Patterns $A,B$ are impossible. Thus there are at most
$200$ lifts on twelve projections and four orders for
$L_{60}>0$ at $v_2(D)=13/2$.
\end{proposition}

\begin{proof}
Repeat the row calculation and multiset test of
Section~\ref{sec:octmultimixed}, with $N=16V$ in $A$ and
$N=8V$ in $B$. Here the active indices are $2,3,5$, so
the two differences from index two are independent.
As there, the integrality of the induction columns of
$N$ is checked on the initial list. Use the simultaneous
row equations \eqref{eq:octmixedcomplete} with the full
list, repeating the deletion at most ten times.
On the retained rows use the same $28$ combinations
and mixed sums in the multiset test.
We stop before the last test on individual multisets.
\[
\begin{array}{c|rr|r}
  &\multicolumn{2}{c|}{\text{row orbits}}&\text{multisets}\\
  &\text{initial}&\text{retained}&\\\hline
 A&260000&194400&14400\\
 B&97504&67728&0
\end{array}
\]

In each multiset in $A$, a single orbit of size two
accounts for $U_2$. Its two positions have $|U_2|=2$
and $n=v_\pi(128c_Y)=6$. Their required binary indices
are $2,3$, using both the active coordinates and the
nonzero $x_d$. Hence the group of either position is
this pair and its mask is $12$. Indeed the two distinct
records up to sign exhaust the support, so the subgroup
on which $\eta_2=\eta_3$ fixes each position.

For the four lattices $E$ in $A$, repeat the projective
test of Section~\ref{sec:octmultiquarter}.
The induction list at $n=2$ gives only code $4428$ at
three. The list at $n=6$ for mask $12$ gives only
$162,163$. Contact is therefore impossible by
Section~\ref{sec:octmultifivecontact}, contrary to
Lemma~\ref{lem:octmultithreecontact}.
The computations are in
\rankfile{checks/octmultithreecontact.py}{\nolinkurl{checks/octmultithreecontact.py}} and
\rankfile{checks/octmultithreecontact.cc}{\nolinkurl{checks/octmultithreecontact.cc}}.
\end{proof}
\section{The first coordinates near their minima}
\label{sec:octmultiideal}

Continue with pattern $C$ of Section~\ref{sec:octmultithreecontact}.
Write $d_l$ for the conductor at binary index $l$ and
$P_l=\widehat p_l$. At a group representative $Y$ put
\[
 a_l=\sum_g\eta_l(g)g(p_Y),\qquad
 (x,u,v,w)=(x_8(Y)/32,U_2(Y),U_5(Y),U_7(Y)).
\]
Use the same orientation for all five quantities
$a_l,x,u,v,w$. Write $\Sigma$ for summation over groups
on the union of the three supports, with weights $s/8$
for a group of size $s$.

\begin{lemma}\label{lem:octmultiideal}
With the entries in the following table, one has
\[
 \frac{\max(0,\Sigma a_1^2-1/64)}{3/(2\sqrt{12})}
       +\sum_{l=2}^7\frac{\Sigma(a_l-b_l)^2}{c_l}<.000933 .
\]
\[
\begin{array}{c|rrrrrr}
 l&2&3&4&5&6&7\\\hline
 b_l&(x-u)/(3\sqrt8)&0&0&-v/(2\sqrt{60})&0&-w/(2\sqrt{120})\\
 c_l&4/(3\sqrt8)&2/\sqrt{24}&1/\sqrt5&
       2/\sqrt{60}&2/\sqrt{40}&2/\sqrt{120}
\end{array}
\]
\end{lemma}

\begin{proof}
In binary order put
\[
  q_l=\frac{h_l}{\sqrt{d_l}},\qquad
  (h_1,\ldots,h_7)=(3/4,1/4,1,1/2,1/2,1,1/2).
\]
The endpoint bounds give
\[
    \Delta_l=P_l+q_l\ge0,\qquad
    \sum_l\Delta_l=\sum_l q_l-1+8p_0<.000933 .
\]
In particular at conductor eight the two first-level
signs have masses $3/8,1/8$ as in
Section~\ref{sec:octmultihalfjoint}, with minima
$-1/3,-1$ for the first coordinate before division
by $\sqrt8$.

For $l\ne2$, use \eqref{eq:mfpsquare} to get
\[
    P_l^2+\Sigma a_l^2\le
      \begin{cases}
       1/16 & l=1,\\
       q_l^2 & l=3,4,6,\\
       2q_l^2 & l=5,7 .
      \end{cases}
\]
For the last two modes use also
$\Sigma U_l^2=1$ and $\Sigma U_l a_l=P_l$
by the vacuum identity of Section~\ref{sec:octmultiquarter}.
Expanding the squares bounds each corresponding summand
of the lemma by $\Delta_l$.

At $l=2$ use the joint resolution of
Section~\ref{sec:octmultihalfjoint}, with
$e=W_2/\sqrt8$, $U=U_2/\sqrt8$ and
$X=\sqrt8 PCe-\tfrac14 e$. The first coordinate before
division by $\sqrt8$ is $\sigma jh$, where
$(\sigma,\delta)=(1,1),(-1,1),(0,-1)$ with
weights $3/8,1/8,1/2$. Here $j,h$ are as in
Section~\ref{sec:octmultiquarters}. On all three parts
\[
       0\le \sigma jh-\tfrac13(\sigma-1-\delta)\le4/3 .
\]
The expectation of the difference is
$\sqrt8\,\Delta_2$. Thus
\[
 \left\|P_*P S e-\frac{X-\tfrac34e-U}{3\sqrt8}\right\|^2
       \le\tfrac18\mathbb E
          \left(\sigma jh-\tfrac13(\sigma-1-\delta)\right)^2
       \le \frac4{3\sqrt8}\Delta_2 .
\]
Indeed the cross terms are given by the same resolution,
and passage to endpoints can only increase the square
bound. The contribution on the groups is exactly
$\Sigma(a_2-b_2)^2$. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:octmultimiss8}
Restrict $\Sigma$ to groups missing all induction blocks at
three and denote the result by $\Sigma'$. Then
\[
                 \Sigma' u^2<.64,\qquad \Sigma' x^2<.181 .
\]
\end{lemma}

\begin{proof}
Keep the notation at eight and take $T=P_*P S_3e$.
As in Section~\ref{sec:octmultihalfjoint} write
\[
   J=\mathbb E j,\qquad U_0=-\mathbb E(\delta j),
        \qquad X_0=\mathbb E((1/4-\sigma)j).
\]
Put
\[
  a=\mathbb E[1_{\sigma=1}(j+1/3)],\quad
  b=\mathbb E[1_{\sigma=-1}(1-j)],\quad
  c=\mathbb E[1_{\sigma=0}(1-j)] .
\]
On the rectangle for $j,h$ we have
$j+1/3\le10(jh+1/3)$ and $7(1-j)\le10(1-jh)$
by the four corners. Hence $a+7b\le10\sqrt8\Delta_2<.027$.
The second coordinate at eight on $\sigma=0$ is $-2jh$.
By the minima of all the second coordinates,
\[
 \frac{7c}{5\sqrt8}\le \widehat y_2+\frac1{\sqrt8}
 \le \frac1{2\sqrt{12}}+\frac1{\sqrt8}+\frac1{\sqrt{120}}
               +\frac1{\sqrt5}-1+8y_0<.0364.
\]
Thus $c<.074$ and
\[
 \begin{split}
 J&=1/2+a-b-c>.42,\\
 U_0&=1/2-a+b-c>.399,\\
 X_0&=3/8-3a/4-5b/4-c/4>.336 .
 \end{split}
\]
Now $\|T-Je\|^2\le (1+2J)/3-J^2<.44$.
Its inner products with $U,X$ are $-U_0,-X_0$.
It vanishes on the indicated groups, so by Cauchy's
inequality
\[
 U_0^2\le .44(1-\Sigma' u^2),\qquad
 X_0^2\le .44(7/16-\Sigma' x^2).
\]
This gives the asserted bounds.
\end{proof}
\section{Exclusion of the three half masses}
\label{sec:octmultithreehalves}

\begin{proposition}\label{prop:octmultithreehalves}
Pattern $C$ of Section~\ref{sec:octmultithreecontact}
is impossible.
\end{proposition}

\begin{proof}
We give the calculation with the row data of
Section~\ref{sec:octmultimixed} and $N=8V$.
Use the $200$ lifts of Proposition~\ref{prop:octmultithreecontact}
and the same tests on the three active entries and the
seven coordinates $x_d$. Their active indices $2,5,7$
again have independent differences with the first one.
In particular we can orient all three nonnegatively.
As before, the induction columns of $N$ are integral,
as verified on the row orbits before taking multisets.

For the six lattices $E$ the projective tests of
Section~\ref{sec:octmultishortgroups} at $n=2$ give
only codes $163,165$ at three on induction and neither
code on the full nonconstant mask. Hence every row
with $n=2$ off induction misses induction at three.
Use the following two necessary bounds from
Lemma~\ref{lem:octmultimiss8} on such rows, and
later on all rows whose codes differ from the chosen
induction code,
\begin{equation}\label{eq:triplemiss}
     \sum (2U_2(Y))^2 <24,\qquad
     \sum x_8(Y)^2 <1536 .
\end{equation}
These sums count individual positions, before division
by eight. Use the $28$ combinations and the mixed
sums of Section~\ref{sec:octmultimixed}, then the
test at $n=2$ and the $32$ combinations of
\eqref{eq:octmixedcomplete} on the multiset.

For the remaining multisets the only valuations $n$
are $2,6,10$, with at most four positions of any
given row orbit at ten.
Partition the copies into groups as in
Section~\ref{sec:octmultihalfjoint}. For a group
of size $s$ use every possible subgroup of index
$s$ in $G$. Take the nonconstant modes restricting
on it like a given nonzero active entry, requiring
the mask to contain every nonzero entry among
the active modes and the seven $x_d$.
Determine all signature indices $k$ and codes
at three by the same projective tests.
Choose one induction code for the lift.
Use \eqref{eq:triplemiss} on all groups with
a different code.

For a group of signature index $k$, up to overall
sign all $\eta_k(g)g(p_Y)$ are positive.
Thus $|a_k|\ge |a_l|$ for every $l$.
If $k\in\{2,5,7\}$ we even have
\[
               |a_k|\ge \sum_{l\in\{2,5,7\}\setminus\{k\}}
                                    |a_l| .
\]
Indeed the other two characters multiply to $\eta_k$.
Sum the nonnegative quantities
$(1\pm\eta_i)(1\pm\eta_j)\eta_k g(p_Y)$ over $G$,
using both independent signs and orienting the last
factor positively. The constant coefficient of $p_Y$
vanishes. This proves the stronger bound.

For $k\ne1$ take a singleton $L\subset\{2,5,7\}\setminus\{k\}$,
or both remaining indices when the stronger bound applies.
Lemma~\ref{lem:octmultiideal} and Cauchy's inequality give
\[
 \frac s8\left(\max\left(0,\sum_{l\in L}|b_l|-|b_k|\right)\right)^2
   < .000933\left(c_k+\sum_{l\in L}c_l\right).
\]
Use the lower and upper multiples of $10^{-6}$ enclosing
each $c_l$ to test this necessary inequality, rounding
outwards. Here $256|b_l|/c_l$ for $l=2,5,7$ is respectively
$|2x_8-64u|,64v,64w$.

For each row orbit order the groups by size, mask, signature
and code ($163$, $165$ or neither), allowing repetitions.
In each of the $1064$ choices exactly one position on the
support of $U_2$ has signature index two. Here a group
of size $s$ counts as $s$ positions.

Duality preserves $p_Y$ and $U_2=VW_2$, since the
diagonal at $-1$ acts trivially on the real field $K$
and acts by duality without signs. Thus it fixes that
position and its indicator is $\pm1$. On every other
Galois orbit in this support the indicator is constant
by Corollary~\ref{cor:rotationparity}, including zero
for a non-self-dual orbit. In the positive basis $U_2$
transforms there by $\eta_2\eta_k$, a nontrivial
character, since the change of orientation contributes
$\eta_k$. Hence the sum over each such orbit vanishes.
The unique contribution left gives
$\langle U_2,\boldsymbol\nu\rangle\ne0$, contrary
to \eqref{eq:mfpindicator}.

Here are the totals over the $200$ lifts.
\[
\begin{array}{l|r}
\text{row orbits}&44012\\
\text{multisets after the vacuum test}&157320\\
\text{after the test on all positions with }n=2&131720\\
\text{after the individual row equations}&66888\\
\text{group choices before the indicator test}&1064\\
\text{after the indicator test}&0
\end{array}
\]
The checks are in \rankfile{checks/octmultithreehalves.cc}{\nolinkurl{checks/octmultithreehalves.cc}}
and \rankfile{checks/octmultithreehalves.py}{\nolinkurl{checks/octmultithreehalves.py}}.
\end{proof}

\begin{corollary}\label{cor:octmultiseven}
For $K=\Q(\sqrt2,\sqrt3,\sqrt5)$ in the remaining
case of degree eight, $v_2(D)=7$.
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:octmultiunits},
\ref{prop:octmultifour}, \ref{prop:octmultifiveend}
and~\ref{prop:octmulticlose}
it remains to exclude $13/2$.
The $14151$ projections at this valuation in
Lemma~\ref{lem:octmultisparse} fall into three disjoint sets.
The $801$ with $b_8=b_{40}=0$ and $b_{24}=b_{120}=1/2$
in Section~\ref{sec:octmultiwavepeak}
are excluded by Proposition~\ref{prop:octmultiwaveend}.
The four pairs of Proposition~\ref{prop:octmultiregular}
account for $6129+1414+4439+11$ projections and are excluded
by Proposition~\ref{prop:octmultieightfinish}.
The third set consists of the $1357$ projections with
$L_{60}>0$ in Section~\ref{sec:octmultiextra}.
By Propositions~\ref{prop:octmultithreecontact}
and~\ref{prop:octmultithreehalves}, these too are impossible.
\end{proof}
\clearpage
\section{Completion of the classification}\label{sec:completion}

\begin{theorem}\label{thm:octfull}
There is exactly one rank-eight Grothendieck ring for
which the global Frobenius--Perron dimension has degree
eight. It is $\mathcal P_{15}$, No.~48 of
Table~\ref{tab:realized}.
\end{theorem}
\begin{proof}
For $\mathcal P_{15}$ the dimension
$D=17/(2-\zeta_{17}-\zeta_{17}^{-1})$ generates
$\Q(\zeta_{17})^+$ and has norm $17^7$, since
$N_{\Q(\zeta_{17})/\Q}(1-\zeta_{17})=17$.
Theorem~\ref{thm:octodd} gives uniqueness for odd
field norm.
Suppose $N_K(D)$ is even. The argument of
Theorem~\ref{thm:octeven} starts with both orders of the
sphericalization and gives a positive conjugate.
With this conjugate, the bounds on the second and third
rotations in Theorems~\ref{thm:octthird}
and~\ref{thm:octenergy} restrict $K$ to the thirteen
fields of Table~\ref{tab:evenoctic}.

At conductors $17,32,40,48,80,85$ and $140$ use,
respectively, Theorems~\ref{thm:oct17}, \ref{thm:octcyclic},
\ref{thm:oct40end}, \ref{thm:oct48}, \ref{thm:oct80},
\ref{thm:oct85} and~\ref{thm:oct140seven}.
Theorem~\ref{thm:oct105165} excludes $105$ and $165$.
At conductor $60$, Proposition~\ref{prop:oct60split}
allows only two tuples. Proposition~\ref{prop:oct60unitary}
excludes both. At conductor $120$
the two fields containing $\Q(\zeta_{15})^+$ are
excluded by Theorem~\ref{thm:octpair120}.

For the last field, $K=\Q(\sqrt2,\sqrt3,\sqrt5)$,
Corollary~\ref{cor:octmultiseven} forces $v_2(D)=7$,
which Corollary~\ref{cor:octmultiendseven} excludes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Each entry of Table~\ref{tab:realized} has a construction
as indicated in its last two columns.
Proposition~\ref{prop:recognition} distinguishes all
$134$ entries by the integer $\kappa$ and counts
the commutative and noncommutative rings.

For exhaustiveness, a ring outside the table would
be simple and commutative by Theorem~\ref{thm:nonsimple}.
Corollary~\ref{cor:outside} reduces its dimension field
to degree eight with even norm. This contradicts
Theorem~\ref{thm:octfull}.

Theorem~\ref{thm:overview} gives the distribution,
since $134-46-29=59$ rings are ungraded with irrational
dimension. Finally, the multiplicity column has maximum
$42$ only at No.~134, realized in Theorem~\ref{thm:a4}.
\end{proof}

\rankgroup{Verification and references}
\rankchapter{checks}{Verification and the Anyon Atlas}{%
We describe the \rankfile{checks/index.md}{exact calculations} used in the proofs and their
\rankfile{README.md}{accompanying files}. A separate \rankfile{checks/compare_anyon.py}{comparison} with the Anyon Atlas
follows the verification guide.}
\section{Guide to the exact calculations}
\label{sec:checks}
The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank8-reproduction.zip}{reproduction archive} contains the programs,
inputs and certificates. The \rankfile{PROOFS.md}{proof index} identifies the arguments for each ring.
The \rankfile{checks/index.md}{calculation index} links each program to its output in the
\rankfile{checks/expected.txt}{transcript}. The source rows of \rankfile{models.tex}{Table~1} and \rankfile{pending.tex}{Table~2} give the models and the exclusions in degree eight. \par\medskip\noindent\textbf{Even parts.} To check the eight identifications of Section~\ref{sec:sfmatch}, use the \rankfile{evenparts/README.md}{comparison guide}. For a separate check of the constructions, the following programs in the \rankfile{checks/index.md}{checks directory} compute with the paths and the algebra objects. \begin{center}\small \begin{tabular}{@{}lll@{}} Nos.\ in Table~1 & Python & PARI/GP\\\hline 102, 123 & \rankfile{checks/silverpair.py}{\nolinkurl{silverpair.py}} & \rankfile{checks/silverpair.gp}{\nolinkurl{silverpair.gp}}\\ 121 & \rankfile{checks/silverthird.py}{\nolinkurl{silverthird.py}} & \rankfile{checks/silverthird.gp}{\nolinkurl{silverthird.gp}}\\ 122 & \rankfile{checks/silverfourth.py}{\nolinkurl{silverfourth.py}} & \rankfile{checks/silverfourth.gp}{\nolinkurl{silverfourth.gp}}\\ 124, 128, 129 & \rankfile{checks/q4.py}{\nolinkurl{q4.py}} & \rankfile{checks/q4.gp}{\nolinkurl{q4.gp}}, \rankfile{checks/q2.gp}{\nolinkurl{q2.gp}}, \rankfile{checks/q17.gp}{\nolinkurl{q17.gp}}, \rankfile{checks/q4tube.gp}{\nolinkurl{q4tube.gp}}\\ 133 & \rankfile{checks/b27.py}{\nolinkurl{b27.py}} & \rankfile{checks/b27.gp}{\nolinkurl{b27.gp}}\\ \end{tabular}\end{center} \par\medskip\noindent\textbf{Selected files.} The following links give direct access to the inputs and programs used throughout the classification.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\rankfile{A23-centralizer.json}{\nolinkurl{A23-centralizer.json}} & \rankfile{checks/octmultifork.cc}{\nolinkurl{checks/octmultifork.cc}}\\
\rankfile{B2-center.json}{\nolinkurl{B2-center.json}} & \rankfile{checks/octmultifork.py}{\nolinkurl{checks/octmultifork.py}}\\
\rankfile{README.md}{\nolinkurl{README.md}} & \rankfile{checks/octmultihalfjoint.cc}{\nolinkurl{checks/octmultihalfjoint.cc}}\\
\rankfile{ade-models.json}{\nolinkurl{ade-models.json}} & \rankfile{checks/octmultilossrow.cc}{\nolinkurl{checks/octmultilossrow.cc}}\\
\rankfile{checks/ade.py}{\nolinkurl{checks/ade.py}} & \rankfile{checks/octmultimixed.cc}{\nolinkurl{checks/octmultimixed.cc}}\\
\rankfile{checks/cubicdouble.py}{\nolinkurl{checks/cubicdouble.py}} & \rankfile{checks/octmultiphasesplit.py}{\nolinkurl{checks/octmultiphasesplit.py}}\\
\rankfile{checks/expected.txt}{\nolinkurl{checks/expected.txt}} & \rankfile{checks/octmultiquarter.cc}{\nolinkurl{checks/octmultiquarter.cc}}\\
\rankfile{checks/freeminus.py}{\nolinkurl{checks/freeminus.py}} & \rankfile{checks/octmultiquarterglobal.cc}{\nolinkurl{checks/octmultiquarterglobal.cc}}\\
\rankfile{checks/freeqa.py}{\nolinkurl{checks/freeqa.py}} & \rankfile{checks/octmultiquarterglobal.py}{\nolinkurl{checks/octmultiquarterglobal.py}}\\
\rankfile{checks/freeqd.py}{\nolinkurl{checks/freeqd.py}} & \rankfile{checks/octmultithreehalves.cc}{\nolinkurl{checks/octmultithreehalves.cc}}\\
\rankfile{checks/goldenproduct.py}{\nolinkurl{checks/goldenproduct.py}} & \rankfile{checks/octmultitriple.cc}{\nolinkurl{checks/octmultitriple.cc}}\\
\rankfile{checks/goldsignfourend.py}{\nolinkurl{checks/goldsignfourend.py}} & \rankfile{checks/octmultiupperbound.py}{\nolinkurl{checks/octmultiupperbound.py}}\\
\rankfile{checks/goldsignlow.py}{\nolinkurl{checks/goldsignlow.py}} & \rankfile{checks/octpair120.py}{\nolinkurl{checks/octpair120.py}}\\
\rankfile{checks/goldsigntiny.py}{\nolinkurl{checks/goldsigntiny.py}} & \rankfile{checks/paulires.py}{\nolinkurl{checks/paulires.py}}\\
\rankfile{checks/he40.cc}{\nolinkurl{checks/he40.cc}} & \rankfile{checks/pell.py}{\nolinkurl{checks/pell.py}}\\
\rankfile{checks/he40.json}{\nolinkurl{checks/he40.json}} & \rankfile{checks/psecond.py}{\nolinkurl{checks/psecond.py}}\\
\rankfile{checks/he40.py}{\nolinkurl{checks/he40.py}} & \rankfile{checks/pudozenstatic.py}{\nolinkurl{checks/pudozenstatic.py}}\\
\rankfile{checks/index.md}{\nolinkurl{checks/index.md}} & \rankfile{checks/pueight.py}{\nolinkurl{checks/pueight.py}}\\
\rankfile{checks/inventory.py}{\nolinkurl{checks/inventory.py}} & \rankfile{checks/pufinite.py}{\nolinkurl{checks/pufinite.py}}\\
\rankfile{checks/model_rules.py}{\nolinkurl{checks/model_rules.py}} & \rankfile{checks/quartic.py}{\nolinkurl{checks/quartic.py}}\\
\rankfile{checks/ncmoving.py}{\nolinkurl{checks/ncmoving.py}} & \rankfile{checks/quarticpositive.py}{\nolinkurl{checks/quarticpositive.py}}\\
\rankfile{checks/ncplanes.py}{\nolinkurl{checks/ncplanes.py}} & \rankfile{checks/quarticsigned.py}{\nolinkurl{checks/quarticsigned.py}}\\
\rankfile{checks/ncstatic.py}{\nolinkurl{checks/ncstatic.py}} & \rankfile{checks/quarticsignedgrid.py}{\nolinkurl{checks/quarticsignedgrid.py}}\\
\rankfile{checks/oct105165.cc}{\nolinkurl{checks/oct105165.cc}} & \rankfile{checks/quarticsix.py}{\nolinkurl{checks/quarticsix.py}}\\
\rankfile{checks/oct105165.py}{\nolinkurl{checks/oct105165.py}} & \rankfile{checks/quarticthird.py}{\nolinkurl{checks/quarticthird.py}}\\
\rankfile{checks/oct60cross.cc}{\nolinkurl{checks/oct60cross.cc}} & \rankfile{checks/replay.py}{\nolinkurl{checks/replay.py}}\\
\rankfile{checks/oct60cross.py}{\nolinkurl{checks/oct60cross.py}} & \rankfile{checks/rotdata.py}{\nolinkurl{checks/rotdata.py}}\\
\rankfile{checks/oct60cross.txt}{\nolinkurl{checks/oct60cross.txt}} & \rankfile{checks/run.py}{\nolinkurl{checks/run.py}}\\
\rankfile{checks/oct60moments.cc}{\nolinkurl{checks/oct60moments.cc}} & \rankfile{checks/signed12end.py}{\nolinkurl{checks/signed12end.py}}\\
\rankfile{checks/oct60nonzero.cc}{\nolinkurl{checks/oct60nonzero.cc}} & \rankfile{checks/signedsmall.py}{\nolinkurl{checks/signedsmall.py}}\\
\rankfile{checks/oct60nonzero.py}{\nolinkurl{checks/oct60nonzero.py}} & \rankfile{checks/silverfourend.py}{\nolinkurl{checks/silverfourend.py}}\\
\rankfile{checks/oct60pack.cc}{\nolinkurl{checks/oct60pack.cc}} & \rankfile{checks/silvergap.py}{\nolinkurl{checks/silvergap.py}}\\
\rankfile{checks/oct60pack.py}{\nolinkurl{checks/oct60pack.py}} & \rankfile{checks/silverone.py}{\nolinkurl{checks/silverone.py}}\\
\rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}} & \rankfile{checks/silveronelong.py}{\nolinkurl{checks/silveronelong.py}}\\
\rankfile{checks/oct60split.cc}{\nolinkurl{checks/oct60split.cc}} & \rankfile{checks/silveronelow.py}{\nolinkurl{checks/silveronelow.py}}\\
\rankfile{checks/oct60split.py}{\nolinkurl{checks/oct60split.py}} & \rankfile{checks/silvertwoend.py}{\nolinkurl{checks/silvertwoend.py}}\\
\rankfile{checks/oct60twosupport.py}{\nolinkurl{checks/oct60twosupport.py}} & \rankfile{checks/silvertwoequal.py}{\nolinkurl{checks/silvertwoequal.py}}\\
\rankfile{checks/oct60unitary.cc}{\nolinkurl{checks/oct60unitary.cc}} & \rankfile{checks/silvertwopos.py}{\nolinkurl{checks/silvertwopos.py}}\\
\rankfile{checks/oct60unitary.py}{\nolinkurl{checks/oct60unitary.py}} & \rankfile{checks/table_dimensions.py}{\nolinkurl{checks/table_dimensions.py}}\\
\rankfile{checks/oct80.cc}{\nolinkurl{checks/oct80.cc}} & \rankfile{checks/threecubic.py}{\nolinkurl{checks/threecubic.py}}\\
\rankfile{checks/octforty.hpp}{\nolinkurl{checks/octforty.hpp}} & \rankfile{checks/tridescent.py}{\nolinkurl{checks/tridescent.py}}\\
\rankfile{checks/octmultialone.cc}{\nolinkurl{checks/octmultialone.cc}} & \rankfile{checks/twoeight.py}{\nolinkurl{checks/twoeight.py}}\\
\rankfile{checks/octmulticommon.cc}{\nolinkurl{checks/octmulticommon.cc}} & \rankfile{checks/twosign.py}{\nolinkurl{checks/twosign.py}}\\
\rankfile{checks/octmulticommon.py}{\nolinkurl{checks/octmulticommon.py}} & \rankfile{models.tex}{\nolinkurl{models.tex}}\\
\rankfile{checks/octmultidisjoint.cc}{\nolinkurl{checks/octmultidisjoint.cc}} & \rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}}\\
\end{tabular}
\end{center}
The programs use the standard
library of Python 3.10 or later and, for
primality tests, the matrix at order seven,
graph constructions and several modular data
calculations,
PARI/GP~\cite{PARI} with \href{https://pari.math.u-bordeaux.fr/}{\texttt{gp}}
on the search path.
For Nos.~94, 127, 131 and~134 one also needs a C++17
compiler with signed $128$-bit integers. For
Nos.~127 and~131 use at least $64$ bits of significand for
\texttt{long double} or a compiler with \texttt{\_\_float128}.
The construction of No.~103 and the calculations at conductors $40$, $48$, $60$, $80$,
$105$, $120$ and $165$ also use C++17, as do the
calculations with units in Theorem~\ref{thm:quarticgeneratorunits},
Theorem~\ref{thm:qsignedunits} and
Proposition~\ref{prop:quarticinvolutionheight}.
The last two use GMP with its C++ interface.
The common header \rankfile{checks/verification.hpp}{\nolinkurl{checks/verification.hpp}}
requires assertions and enables container bounds checks
with libstdc++.

Run \rankfile{checks/run.py}{\texttt{python3 -B checks/run.py}}
from the root of the extracted package. The \rankfile{checks/run.py}{driver} checks
the results and compares the output with the included
\rankfile{checks/expected.txt}{transcript}.
The \rankfile{README.md}{reproduction guide} describes the data formats.

\paragraph{Checking a single calculation.}
The \rankfile{checks/index.md}{\nolinkurl{checks/index.md}} file pairs each of the
$582$ calculations with its lines in the \rankfile{checks/expected.txt}{transcript}.
For example, to check the table and the relative trace
calculation of Theorem~\ref{thm:pueight}, run
\begin{center}
\rankfile{checks/replay.py}{\texttt{python3 -B checks/replay.py inventory pueight}}
\end{center}
The program \rankfile{checks/replay.py}{\nolinkurl{checks/replay.py}} runs the named
calculations in the order of the full proof, including
their shared preliminary computations. It reads the \rankfile{checks/expected.txt}{expected output} only for the comparison at the end.
To release memory between groups of calculations, run
\begin{center}
\rankfile{checks/replay.py}{\texttt{python3 -B checks/replay.py -{}-batch all}}
\end{center}
This checks the entire \rankfile{checks/expected.txt}{transcript} in $26$ groups.
Replacing \rankfile{checks/replay.py\#L70}{\texttt{all}} by a number repeats just that group.

\paragraph{The table of Grothendieck rings.}
The constructors in \rankfile{checks/model_rules.py}{\texttt{model\_rules.py}} take their
inputs from the individual rules and models in the proofs.
For example \rankfile{checks/model_rules.py\#L61}{\texttt{regular}} takes the conjugation and the
square of an odd line, \rankfile{checks/model_rules.py\#L77}{\texttt{outside}} takes the actions on
the exterior and its triple products, and \rankfile{checks/model_rules.py\#L151}{\texttt{frobenius}}
uses the orbits on the characters of the kernel. The program
\rankfile{checks/inventory.py}{\texttt{inventory.py}} checks the basis axioms, duality and
associativity on all triples. For No.~77 it also runs
\rankfile{checks/inventory.gp}{\nolinkurl{checks/inventory.gp}}
on the explicit matrix of Section~\ref{sec:hidual}.
It closes the supports of
$XX^*$ under products to compute $b$, and forms $W_2,W_3,W_4$
by repeated multiplication. This verifies the numerical
columns of Table~\ref{tab:realized}
and compares all rows with the exported tensors in \rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}}. The realized rings with
$\mu=1,2,3$ number $48,29,19$, respectively.

For the order comparison let $M$ denote the matrix of
$\sum_X X$, with the input basis index first, and $C$ that
of $\sum_X XX^*$. With $v=M^{64}\mathbf 1$ the ratios
$(Cv)_i/v_i$ bound $D$ from below and above by their
minimum and maximum. Indeed $M$ is positive, $C$ is
nonnegative, and the positive dimension vector is a
$D$-eigenvector of $C$. The \rankfile{checks/inventory.py}{program} checks the bounds
over $\Q$ and isolates the largest root of the square-free
part of $\det(zI-C)$. Positivity of all nonconstant
Taylor coefficients at the left endpoint certifies
uniqueness to its right. For each displayed expression
\rankfile{checks/table_dimensions.py}{\texttt{table\_dimensions.py}} forms a polynomial having
it as largest root, by taking all radical signs or using
$2-j/L_j=2\cos(2\pi/j)$. The largest roots are identified
by a common polynomial factor changing sign on the
isolating interval. The same procedure detects all
equalities between entries of the dimension column.

To obtain the minimal polynomial, in Nos.~36, 40
and 47 we divide the common factor respectively by
\[
       z-6,\qquad z^2-15z+45,\qquad
              (z-8)(z^2-32z+128).
\]
The result still changes sign in the isolating
interval. In these and all other cases the resulting
monic integer polynomial $F$ of degree $m$ is
checked for irreducibility. The first test seeks
a prime $p\le83$ such that modulo $p$ the gcd
of $F$ with $z^{p^i}-z$ is one for all
$1\le i\le m/2$. The remaining cases have degree
four. Test the divisors of the constant coefficient
for linear factors and for the two constant
coefficients of a factorization into monic quadratics.
They are positive since the Casimir has positive
spectrum. The cubic and quadratic terms now give
the sum and product of the two linear coefficients
and the linear term tests their possible orders.

\paragraph{Polynomial identities.}
For Theorem~\ref{thm:seven}, Proposition~\ref{prop:orbitmodels}
and Theorem~\ref{thm:ngcenter}
the data are the formulas in the text. The files
\rankfile{checks/seven.py}{\texttt{seven.py}}, \rankfile{checks/sixteen.py}{\texttt{sixteen.py}} and \rankfile{checks/five.py}{\texttt{five.py}}
construct the
coefficients anew and evaluate the equations. In
\rankfile{checks/exact.py}{\texttt{exact.py}} a polynomial has an integer numerator
and a common positive denominator. A monomial exceeding
a degree bound is reduced in the last such variable,
using its monic relation. The relations are triangular,
so this terminates. Equality of coefficient vectors
suffices whether or not the quotient is a field.

The separate calculation \rankfile{checks/centers.py}{\texttt{centers.py}} in
Theorem~\ref{thm:ngcenter} uses the pair sums and
symmetries alone. It compares complete assignments
under the permutations preserving the involutions.
The expressions from the two groups of order nine
are used to identify the resulting classes.

\paragraph{Integral orders.}
The three calls of \rankfile{checks/integral.py}{\texttt{integral.py}} take the rows
of the input table of Section~\ref{sec:integralcalc}.
They carry out the divisor and block tests, list
positive vectors by their weighted norm and, in the
two-line applications, complete the integral row sums.
The \rankfile{checks/expected.txt\#L52-L59}{transcript} lists the cases that satisfy these
tests. The final arguments for these cases appear in the text.

\paragraph{Inequalities and lattices.}
In Theorem~\ref{thm:paulifields} the inputs of
\rankfile{checks/pell.py}{\texttt{pell.py}} are the discriminant inequalities,
the three Pell equations and the explicitly stated
height. The proof gives a gap conditional on the
remaining alternative. It does not use the height
as an upper bound on a putative category.
The only input to \rankfile{checks/gram.py}{\texttt{gram.py}} in addition to the two
rows of the Pell calculation is a pair of integral basis
changes. The \rankfile{checks/gram.py}{program} verifies their inverses and uses
rational lower bounds for positive square roots.

\paragraph{Cubic orders.}
In Theorem~\ref{thm:nccubic} the calculation in
\rankfile{checks/cubic.py}{\texttt{cubic.py}} starts with the four minimal
polynomials and the exponent triangles in
Section~\ref{sec:nccubic}. It works in the indicated
integral bases, reduces products by the monic cubic
and uses ordinary trial division after the three
trace divisibilities. The \rankfile{checks/expected.txt\#L26-L37}{transcript} lists all eight
outputs before the final arguments of the theorem.

\paragraph{Quartic orders.}
The program \rankfile{checks/quartic.py}{\texttt{quartic.py}} uses the quartic field
and lattice arithmetic in \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}},
adapted from the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7-reproduction.zip}{verification files} of \cite{R7}.
The program verifies the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py\#L305}{witnesses} for generators
of relative units supplied in~\cite{R7}.
For the field selection, scale tests and rotation
bounds see Section~\ref{sec:ncquartic}. The function \rankfile{checks/quartic.py\#L352}{\texttt{small\_pair}} checks the rational
bounds for the dyadic argument in Lemma~\ref{lem:ncqsmall}.

\paragraph{Quadratic orders.}
In Theorem~\ref{thm:oneorbit} the sole input to
\rankfile{checks/oneorbit.py}{\texttt{oneorbit.py}} is the system of reciprocal,
dimension and character identities in the proof.
The numerator and denominator of the residual mass
are exact integers. The \rankfile{checks/oneorbit.py}{program} constructs all the
profiles and then completes the symmetric triples by
pair products. It compares the resulting tensors before
using any realization theorem.

For Proposition~\ref{prop:manyorbits}, the two moments
in \rankfile{checks/manyorbits.py}{\texttt{manyorbits.py}} are reduced at each step by
the largest remaining mass. The \rankfile{checks/manyorbits.py}{program} also checks
the last short trace argument independently by listing
the pairs $(a_i,b_i)$ with their duality weights.

\paragraph{Odd cubic norm.}
The implementation \rankfile{checks/oddcubic.py}{\texttt{oddcubic.py}} of
Theorem~\ref{thm:oddcubic} works only with integer
polynomials, fractions and the two possible cyclic
orientations. The cube root in the upper bound is
rounded upwards using integer cubes.

\paragraph{Odd sextic norm.}
For Theorem~\ref{thm:oddsextic} the program
\rankfile{checks/oddsextic.py}{\texttt{oddsextic.py}} works with integer weights and
integer squares of absolute values of Fourier coefficients
on six positions. After the norm test, it uses the
cubic arithmetic in \rankfile{checks/cubic.py}{\texttt{cubic.py}}. The \rankfile{checks/expected.txt\#L91-L93}{transcript}
gives one representative for each orbit. The penultimate
two numerical parameters are the cubic direction and $m$.

\paragraph{Odd quartic norm.}
The programs \rankfile{checks/oddquartic.py}{\texttt{oddquartic.py}} and
\rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}} implement
Theorem~\ref{thm:oddquartic}. In the \rankfile{checks/expected.txt\#L94-L99}{transcript} the
coordinates of dimensions have denominator sixteen
in the radical bases of \cite[\S10.5]{R7}. For the
cyclic conductor fifteen the last two generators
are positive square roots of $30\pm6\sqrt5$.

\paragraph{Octic conductors.}
For Proposition~\ref{prop:octfields} the script
\rankfile{checks/octic.py}{\texttt{octic.py}} uses local characters and their
values at two. The \rankfile{checks/expected.txt\#L100-L151}{transcript} gives the exponent of
the character group, the seven conductors and upper
bounds on the signed index $H$, first in general
and then for a positive conjugate. A zero excludes
the case. The entry \rankfile{checks/octic.py\#L291}{\texttt{None}} means the
product gives no finite bound.

\paragraph{Octic ratios.}
For Theorem~\ref{thm:octeven} run
\rankfile{checks/octic_rays.py}{\texttt{octic\_rays.py}}. It calls \rankfile{checks/octic_units.py}{\texttt{octic\_units.py}}
for the generators and \rankfile{checks/octic_match.py}{\texttt{octic\_match.py}} for
the second enumeration. The \rankfile{checks/expected.txt\#L152-L203}{transcript} gives the
exponent, four initial conductors, the counts at
the ellipsoid, logarithmic and coarse Fourier filters,
the number of distinct signed vectors left by the
diagonal moments and the matching ordinary pairs.
The first three counts can include repetitions from
the two ranges. All indices are computed from the
norm.

In the \rankfile{checks/octic_units.py}{unit file} the endpoints are integers divided
by $2^{1536}$. Square roots use integer square root.
For the two cosines one isolates the largest root
of the real cyclotomic polynomial by checking the two
endpoint signs exactly. The first $48$ binary places
of a logarithm use repeated squaring with lower and
upper endpoints, verifying the final interval width.
In the coarse filter express weights relative to the
largest. Use a grid of step $2^{-13}$ in the logarithm
and allow $2^{-12}$ on each weight, which covers the
grid, the two log errors and rounding to $32$ binary
places. The real and imaginary coefficients use twenty
binary places. This filter only tests Parseval and
the individual modes. The moment test returns to the
original unit powers with directed rounding. An interval
can reject integrality only if it contains no integer.

\paragraph{Quintic norms.}
The code in \rankfile{checks/quintic.py}{\texttt{quintic.py}} for
Proposition~\ref{prop:q5zero} enumerates vectors of
sum zero in the indicated balls, taking the least
cyclic shift. A norm modulo twenty-three uses $2$
as a primitive eleventh root. For the surviving
vectors the five conjugates are multiplied modulo
$X^{11}-1$ and the common coefficient in positions
one through ten is subtracted from the constant.
The \rankfile{checks/expected.txt\#L204-L205}{transcript} gives the scale exponent, squared
radius rounded down, counts before and after the
modular test, and exact solutions.

\paragraph{Sextic dimension ratios.}
For Theorem~\ref{thm:sexeven}, \rankfile{checks/sextic.py}{\texttt{sextic.py}}
lists conductor pairs and the bounds on $N(E)$ in
the general and positive cases, with the same
conventions as for octic conductors. The witnesses
in \rankfile{checks/sextic_units.py}{\texttt{sextic\_units.py}} are checked for exactly
the set of fields produced by this step. Its
logarithm calculations use the interval class of
\rankfile{checks/octic_units.py}{\texttt{octic\_units.py}}. This class is also used
for \eqref{eq:sexZ} in \rankfile{checks/sextic_rays.py}{\texttt{sextic\_rays.py}}.
When taking powers, shift both integer endpoints
and keep the corresponding binary exponent separately.
In the ordinary case, dividing the logarithmic
upper bound by $j$ and rounding down loses less than
one unit of size $2^{-48}$. Truncating the matrix
contributes at most $2\cdot5\cdot4096$ such units
per coordinate. Together these errors are below
the tolerance $10^{-6}$.
All trace extractions check that the interval
contains a unique integer. The initial Fourier
filter uses the octic grid. On retesting a ray
the \rankfile{checks/sextic_rays.py}{program} replaces $2^{128} Z_i$ by a lower
integer with error at most two. The squared modulus
of each six-term Fourier sum can thus decrease from
the computed value by at most
$24\cdot 2^{128} C+144$ using the triangle inequality.
The \rankfile{checks/expected.txt\#L311-L314}{transcript} gives the exponent vectors and
$(L,C,n,N(W))$ at the last tests. The counts for
each enumeration are visits to the region, visits
passing the logarithmic bounds, those passing the
initial Fourier bounds and the remaining scales.

\paragraph{Two dual pairs.}
The integral square test of Theorem~\ref{thm:ncqtwo}
in \rankfile{checks/ncimag.py}{\texttt{ncimag.py}} uses the coprime skew coordinates
and the squarefree part of $f/l$. The discriminant
filter allows even nonsquarefree values in the same
residue classes. Only the three tuples in the proof
survive.

\paragraph{One dual pair at four.}
For Theorem~\ref{thm:ncqs4}, \rankfile{checks/ncfour.py}{\texttt{ncfour.py}}
uses two circles in the scalar projection. It prints
the triples remaining after the perpendicular direction
and projection tests in the conjugate case, and the
trace and norm data after the indicator test in the
rational case. In the surviving row it verifies uniqueness
after ordering $U,V$ and the two scalar rows. It then
recovers all $512$ structure constants from
\eqref{eq:q17chars} and the matrix block.

\paragraph{The integrality test for real rows.}
In \rankfile{checks/ncstatic.py}{\texttt{ncstatic.py}} the test of
\eqref{eq:twosquare} is accelerated by grouping the
possible roots by their squares modulo $A$.
The \rankfile{checks/ncstatic.py}{same file} tests the alternating minors and
solves the affine integrality conditions on the
height by the Chinese remainder theorem. Its tests
at a scalar three provide independent checks.
The proof in Section~\ref{sec:threeexact}
does not require them.

\paragraph{The two real scalar rows.}
For Theorem~\ref{thm:ncplanes}, \rankfile{checks/ncplanes.py}{\texttt{ncplanes.py}}
orders the five single positions and takes the dual
pair separately. The moment sums are the ten entries
of the symmetric Gram matrix of the four rows and
the sum of the matrix lengths $T_i$. They are additive
over positions, so on the longer lists the last two
positions are looked up by their eleven sums. The
program uses \rankfile{checks/ncstatic.py}{\texttt{ncstatic.py}} for the congruences.
The reported counts precede identification by row
interchange and conjugation. The last plane at
discriminant seventeen is printed after identification.

\paragraph{Two moving pairs and a matrix summand.}
The signed calculation of \rankfile{checks/ncmoving.py}{\texttt{ncmoving.py}}
computes $T_i$ by $T_{i+1}=T_1T_i-T_{i-1}$.
It checks the scale identities and that $C_{100}$
exceeds the proved bound. The second part uses the
same Gram and congruence procedure as for rational
codegrees. It orders the five self-duals by their
integral data. For the initial test of
\eqref{eq:movpu} the \rankfile{checks/ncmoving.py}{program} squares only a positive
left side after moving all rational terms to it.
Of $262$ choices of $(b,m,k_F)$ the plane test gives
$540$ lists, with $366$ progressions. The divisors
of the smallest cleared resultant give $21$ heights,
eight after the square condition and three after the
last two inequalities. The test for a dimension
$\phi$ uses only the trace and norm.

\paragraph{The second quartic orbit.}
In Proposition~\ref{prop:psecondsmall} the program
\rankfile{checks/psecond.py}{\texttt{psecond.py}} uses \rankfile{checks/pell.py}{\texttt{pell.py}} with
the three modified projection constants. It takes the
maximal-order basis of \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}
and applies the integral pairing conditions one at
a time by Hermite reduction in \rankfile{checks/quartic.py}{\texttt{quartic.py}}.
For the last test use coordinates
$(a+\sum b_f\sqrt f)/16$ for $N_K(H)r$.
Then $R_f=f b_f/(8N_K(H))$ is rational and the test
is $4R_f^2\le 2^{v_2(f)}$. The
\rankfile{checks/expected.txt\#L343-L353}{transcript}
includes the surviving $H$, the three nonunit basis
vectors and the coefficients $b_8,b_{24},b_{12}$.

\paragraph{An involution with four fixed points.}
For Theorem~\ref{thm:twoeight}, \rankfile{checks/twoeight.py}{\texttt{twoeight.py}}
lists fifteen signed records. It tests the unit
coefficient of the forgotten Perron label by positive
integer sums. The six resulting parameter sets
are excluded by Perron domination in the text.
The index and scale bounds precede the calculation
in Section~\ref{sec:twofixed}.

For Theorem~\ref{thm:twozero}, \rankfile{checks/twozero.py}{\texttt{twozero.py}}
forms the triples by reciprocal mass, truncates the
three second-indicator loops by the norm and checks
the compression of $I+V-2S$. In the bounded calculation
it solves $A^2 b\equiv9A\bmod L$ first, then steps
through the corresponding progression testing the
second congruence and the discriminant. All bounds
on $2s+Q$ in this calculation are rational.

In Theorem~\ref{thm:twosign}, \rankfile{checks/twosign.py}{\texttt{twosign.py}}
rounds nonnegative square roots up to the next
multiple of $10^{-6}$ in the interval test. It
uses the common scale $k$ for reciprocal masses
and computes by integer divisibility. It gives
$12079$ dimension systems and $353$ signed
completions before comparison. The $425$ joint
systems before comparing lengths give the $305$
in the text. After the overlap test, the final
trace calculation is in $\Z[\sqrt2]$.

For Theorem~\ref{thm:twoextra}, \rankfile{checks/twoforms.py}{\texttt{twoforms.py}}
uses symmetric elimination without division. At a
zero pivot the entire row must vanish. The only
interval enlargement in the large-$H$ test is
on the first diagonal. In the bounded loop all
upper bounds for square roots are rounded up to
the next multiple of $10^{-6}$. The continuation
\rankfile{checks/twoextra.py}{\texttt{twoextra.py}} takes the resulting records
directly from this calculation. It computes a
trace period by returning to the initial pair
and parity, and uses rational squares in the
tests at individual indices. The two ranges for
the second index in its \rankfile{checks/expected.txt\#L380-L381}{transcript} overlap on
the displayed parameters because the index has
been suppressed.

For Lemma~\ref{lem:twoRrange}, \rankfile{checks/tworanges.py}{\texttt{tworanges.py}}
uses rational endpoints, rounding upper bounds on
square roots up to the next multiple of $10^{-10}$.
It records nonzero indices individually and uses
zero for the necessary large-index tests.
In Proposition~\ref{prop:twostatic},
\rankfile{checks/twostatic.py}{\texttt{twostatic.py}} keeps integral multiples
of the orthogonal vectors in its sphere calculation.
The linear congruences on triples are combined by
the generalized Chinese remainder theorem. Its five
intermediate counts are tables with plane and duality,
tables after congruences, indicator choices with the
extra data, parity choices after the endomorphism test,
and those still passing the index tests. The output
at index two checks the two products used in the
quotient argument.

In Theorem~\ref{thm:twoallfixed}, \rankfile{checks/twomove.py}{\texttt{twomove.py}}
uses the same records and rounding convention.
It tests one moving pair with the two static characters
first and then takes the shorter of two moving indices
until the decreasing upper bound fails. The two quadratic
orbits and a single quartic orbit have separate loops.
For the final dimension test, the squares of trace and
difference coefficients bound every coordinate. The
\rankfile{checks/expected.txt}{\nolinkurl{checks/expected.txt}} transcript separates the
counts before this step. At odd norm the moving test
uses $U=z$, retaining nonzero variance. Both loops
reach the dimension of No.~98.

For Theorem~\ref{thm:trineg},
\rankfile{checks/threecubic.py}{\texttt{threecubic.py}}
checks the discriminant ranges at seven and nine and
the four sign choices in the trace basis at seven.
To obtain $F_0$, divide $1+u^2+u^2\rho(u^2)$ by the
greatest common divisor of its coordinates.
The \rankfile{checks/expected.txt\#L408}{transcript}
gives the three primitive vectors, their norms and
the two traces $ms,m(A-s)$.

For Theorem~\ref{thm:tristatic}, \rankfile{checks/threestatic.py}{\texttt{threestatic.py}}
tests the one bounded polynomial range at conductor $31$
and uses the field arithmetic of \rankfile{checks/cubic.py}{\texttt{cubic.py}}
for the other four conductors. It computes the second
complementary codegree by subtracting the first reciprocal
from $1/2-A/L$.

For Proposition~\ref{prop:trifourfinite},
\rankfile{checks/trifour.py}{\texttt{trifour.py}} uses the field and lattice routines
of \rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}. For the second ray pass the
maximum remaining signed norm is taken separately in each
field. In testing the projection bounds we compare
$\sqrt u+\sqrt v$ with $b\ge0$ by requiring both
$b^2-u-v\ge0$ and $(b^2-u-v)^2\ge4uv$. The count of projected
bases precedes the test of indicator signs. The final
count includes the signs.

For Proposition~\ref{prop:trilocal}, \rankfile{checks/trilocal.py}{\texttt{trilocal.py}}
uses the two images of $\phi$ and both roots of the
quadratic polynomial for each image. In the unramified
quartic field the image of $y$ with residue $y+\phi$
is lifted one binary digit at a time. All multiplication
tables and the orders of the automorphisms are checked
modulo $256$. For a primitive linear form one odd
coefficient suffices to solve for a coordinate before
testing the square. Counts refer to linear forms, so
one orthogonal triple suffices for the table. For the
ramified cases at $c=1$ with dyadic conductor eight,
the \rankfile{checks/trilocal.py}{program} keeps all triples for the additional
residue checks in \eqref{eq:triparities}.

For Theorem~\ref{thm:tridescent}, \rankfile{checks/tridescent.py}{\texttt{tridescent.py}}
uses the unit recurrences of \rankfile{checks/twosign.py}{\texttt{twosign.py}} over the
field and index ranges of that theorem. It records the number
of possibilities before the last projection bound
as well as the count after it. For the column test
the sign of the polynomial of $\beta$ at $\alpha$
is checked in the quadratic field by one squaring
with signs.

For Proposition~\ref{prop:tritails},
\rankfile{checks/tritails.py}{\texttt{tritails.py}} uses the two types of missed
rows separately. In the output the discriminant
represents its entire group. Positive semidefiniteness
is tested on integer matrices by symmetric elimination,
including the zero-pivot condition on the entire row.

For Theorem~\ref{thm:triplane}, \rankfile{checks/tristatic.py}{\texttt{tristatic.py}}
supplies ranges to \rankfile{checks/triplane.py}{\texttt{triplane.py}}. The preliminary
loop tests the short-row conditions and the gcd of
\eqref{eq:trik}. Use $p_0=2/(L_0 A_0)$ as an upper
bound on $1/D$. For $2s+Q_0,4s+Q_0$ take the uniform
upper bounds $.895,1.415$ respectively plus
$2jp_0+2\sqrt{8p_0}$ for $j=2,4$. These follow by
combining the modes with $S$ at the other discriminants.
Bound $b$ as in Lemma~\ref{lem:trib}, $x/l+y/h$
by $\sqrt{8/l}+\sqrt{8/h}$, or $\sqrt{16/h}$
at equality. For distinct $l,h$ the determinant
can be imposed already in generating $h$, using
$c\le 5/s^2$ and $1/c\ge s^2-4/h^2$, evaluated
at the lower endpoint for $h$. Next use the
field, squareclass and remaining size tests of
\eqref{eq:trik}. The moment test uses
\eqref{eq:triQlower} and the upper bounds before
\eqref{eq:triZ}, now at each field and $R$.
For distinct denominators bound $x$ also by
its arithmetic progression and $x^2\le Rl$,
and similarly for $y$ if $f\ge h$ and $4\mid l$.
At equal denominators use $\sqrt{2R/h}$.
The interval estimates round outwards with
denominator $10^8$. The final arithmetic in each
plane is exact, including the test that a usable
coordinate for \eqref{eq:triresultant} exists.
Each line of the output gives $(c,n,k_0)$, the
four pairs of trace and norm, then the three rows
in the order used by the theorem.

For Theorem~\ref{thm:trimove}, \rankfile{checks/trimove.py}{\texttt{trimove.py}}
uses the least $n>i$ of each squareclass $B_n$
in \eqref{eq:trimove}, accounting for $3\mid n$
at five. Take $L=\operatorname{lcm}(4,f,k)$.
In \eqref{eq:trimval} compute $2e$ as
$v_2(T_n+2)-2v_2(s)$, requiring $Ls\mid C_n$ at
two. By the trace recurrence $v_2(T_n+2)$ is
$2+v_2(B_n)$ at five and eight. At twelve it
is one for odd $n$, two or four for even $n$.
Use $1/D\le\min(s/T_n,2/(sL^2))$ and
\eqref{eq:triQlower} with
$L$ there replaced by $s^2+r^2+2/f^2+3/16+z^2$.
For $Q_0=1-b/f-U$ use
$Q_0^2+U^2+3b^2/f^2\le1$ by projection of
$VM/\sqrt2$. The dimension variance is nonnegative
and multiplying it by $c B_n$ must give a square.
There are $205$ records before forming the three
rows and $380$ with the rows and signs. For the
final simultaneous costs, with $\epsilon$ the
projected sign vector, the vacuum term on $jS+V$
is $\rho_n(js+Q_0-2s(v,\epsilon)/m_0)^2$.
The output gives the indices and scales as
$(c,i,k,f,n,k_0)$ followed by dimension traces,
norms and the vectors $p,q,\lambda$ off the lines.

For Theorem~\ref{thm:tritwo}, \rankfile{checks/tritwo.py}{\texttt{tritwo.py}}
uses the vacuum inequalities in \eqref{eq:tritwo}
and before \eqref{eq:triZ} with $1/D\le s/T_n$.
For $c\ne5$, the size test is $k_0 T_n<1600 C_n$
in both norm classes. For $c=5$ take $e=1-v_2(s)$ and
$1/D\le2/(sL^2)$, $L=L_0$ or
$\operatorname{lcm}(f,k)$ for a moving pair.
For a static triple $L\mid T_n-2$ and $Ls\mid C_n$,
so the odd parts of $L,Ls$ are coprime.
The upper estimate using $s/T_n$ can also be taken
at the first allowed index of the indicated parity.
There are $204$ records at five before the more
precise indicator tests.

In these tests use $R=6,8$ according to the
number of self-duals. As in \rankfile{checks/trimove.py}{\texttt{trimove.py}}
use the mean and norm contributions on each
orbit, the norm on $VM/\sqrt2$, the square test
for the variance at dimension and the bounds
on the differences for $jS+V$. For a repeated
rational codegree allow rational characters or
a quadratic orbit of absolute field discriminant
in the squareclass given by the determinant.
Its evaluations are rational even integers unless
its field is $K$, by the inserted rotation in
\cite[Lemma~7.1]{R7}. In that field they have
the form $x\pm y\sqrt5$ with $x\equiv y\bmod2$,
by vanishing in residue. A cubic orbit on three
equal denominators would be cyclic and unramified
at two. Its evaluations are equal
rational integers, and satisfy the same congruence
modulo four as a rational character, by reducing
the length in the unramified order. Thus the
rational test also covers this orbit.
There are $32$ records after the tests, all
static. At $n\le32$ test the actual dimension
evaluation and costs as in \eqref{eq:twoextraW}
and \eqref{eq:twoextraop}. At $n>32$ allow
$10^{-4}$ in the upper estimates on $js+Q_0$,
more than $8/D+2\sqrt{8/D}$ there. The final
small dimension calculation ranges over the
nonnegative entries bounded by the two squared
lengths, using the parities in the proof.

For Theorem~\ref{thm:tristhree}, the program
\rankfile{checks/tristhree.py}{\texttt{tristhree.py}} takes the two parities of
$n$ in the determinant. If $h$ is rational, the
partner field discriminant $\delta$ is divisible
by eight and has squareclass $2cB_n f$. Use
$\delta\le h$, $\delta\mid2h$ from the difference
of the partner rows. Apply the upper and $S$
bounds with the smallest allowed $n$, requiring
$3\mid n$ when $T_1$ is odd by the residue of
the translated vacuum. Use also $1/D\le2/(L^2 s)$
with $L=\operatorname{lcm}(12,f,k)$ or with $h$
in place of $k$. There are $34$ records after
\[
 Q_0^2+2b^2/f^2+U^2\le1,\qquad
 Q_0^2/s+b^2/f+U^2/r\le8 .
\]
Of these, $25$ have $h=12$. At the other rational
$h$ the character field differs from $K$, so
the two evaluations are equal. At a moving pair
use $(x\pm y\sqrt c)/2$ as in \rankfile{checks/trimove.py}{\texttt{trimove.py}}
with $U$ prescribed. No record among the nine
passes the square test on the dimension variance.

\paragraph{The shared twelve.}
For Theorem~\ref{thm:tritwelve} the loop on
moving indices in \rankfile{checks/tritwelve.py}{\texttt{tritwelve.py}} stops
once either monotone bound fails with $a_0=1/3$
and $1-x/l=2/3$, taking the next permitted
index above $i$ on the vacuum side. For each
$k$ require $2\mid k$ and $c\mid k^2B_i,kB_i C_i$
as in Section~\ref{sec:trimove}. Put
\[
 d_i=\sqrt{(T_i-2)B_i/c},\quad
 U=(C_i b_0-c d_i y_0/B_i)/(2k),\qquad
 m_0=c y_0^2/(B_i k^2)
\]
for evaluation $(b_0+y_0\sqrt c)/2$ on the
larger codegree. The trace and norm are even.
Use $U^2+m_0\le r(8-x^2/l)$, the upper bounds,
\eqref{eq:tritwelvelo} with $U^2$ replacing the
two moving terms in the last line, and
\[
         c B_n\big(s(8-x^2/l-(U^2+m_0)/r)-Q_0^2\big)
                         \quad\text{a square}.
\]
Indeed the variance in parentheses is the square
of the difference of the dimension evaluations
divided by $N_K(D)$.

In the large rational range $h\ge30000$ use
$Q_0^2\ge(\max(0,|Q_*|-.018))^2$ also with
$Q_0^2\le s_*(8-b^2/f-x^2/l)$. Use
$s_*\le1/\sqrt c+.001$ and
$j s_*+Q_*\le R_j/\sqrt c+.018$, grouping
discriminants as before with twelve separated
from eight. Below $30000$ we take $h$ directly
up to $200$, then use the determinant squareclass
to generate it when applicable. On this latter
interval one may already test the upper bounds
with $1/h\le1/200$, $|y|/h\le1/5$,
$1/D\le16/200^2$.

Use \eqref{eq:trik} with $L_0\mid T_n-2$,
so no odd prime in $L_0$ divides $B_n$, and
$4\nmid L_0s$ when $8\mid L_0$.
For $s^2\rho_n$ and $1/D$ use the least index
with $T_n\equiv2\bmod12$, the indicated $B_n$
and $3\mid n$ for odd $T_1$. The conditions are
periodic modulo twelve by the recurrence.
There are $11707$ choices of
$(a,c,B_n,f,l,h)$ before testing these indices
and the moments. At $a=2$, $f=h$ use only
the mean of the two evaluations, integral by
their vanishing in dyadic residue, with no
variance square condition unless the fixed
objects are dual. In the latter case the
evaluations are conjugate and real, hence equal.
Elsewhere use the exact variance, as for the
moving case. Apply \eqref{eq:tritwelvelo} and
the three-invariant bound of
Section~\ref{sec:tridescent}. There are $153$
choices left. Use \rankfile{checks/triplane.py}{\texttt{triplane.py}} on the
three rows. For a nonreal pair take negative
discriminant $\delta$ with $|\delta|\sim 2cB_n l$
and $\|q\|^2=2f/|\delta|$ in the notation
of Section~\ref{sec:triplane}. Indeed the two
dual columns add a minus sign to the determinant,
and only they can support $q$, with opposite
entries. The triple formula uses the signed
$\delta$. There are $112$ planes, $40$ after
the triple tests and $14$ records after the
simple norm test, including the two choices of
a conjugate row.

For Proposition~\ref{prop:trizbounds} the test
\rankfile{checks/trizero.py}{\texttt{trizero.py}} uses the same five groups
of discriminants. At large $l$ put $s_*=z$
and $Q_*=1-r$, with allowance $.018$ as
above. At large $h$ use $s_*=s+1/h$ and
$Q_*=Q_0+y/h$ with allowance $.013$ since
$|y|/h\le\sqrt{4/30000}$. In both use
$s_*\le1/\sqrt c+.001$. Use \eqref{eq:triznorm}
in the former calculation. In the latter take
$|r|\ge\max(0,|b|/f-.013)$ in that test
and in \eqref{eq:trizhi}. Apply \eqref{eq:trizlo}
and
\[
          Q_0^2\le s_*(10-E-b^2/f-x^2/l)
\]
with separate endpoints. Here $10-E$ bounds
the squared norm of the positive projection of
$\nu$. The compression reuses the function
\rankfile{checks/tritails.py\#L30}{\texttt{column}} in \rankfile{checks/tritails.py}{\texttt{tritails.py}}.

\paragraph{Static commuting case.}
The inputs to \rankfile{checks/trizstatic.py}{\texttt{trizstatic.py}} have
$f\le h$ and the ranges of
Proposition~\ref{prop:trizbounds}. At $f=h$
allow a pair of discriminant $\delta$ as
in the proof of Theorem~\ref{thm:trizstatic},
with $|\delta|\mid 2f$, $|\delta|\le f$.
At rational characters put $\delta=1$.
Require
\[
              2cB_n f l h\sim|\delta|,
        \qquad L_0=\operatorname{lcm}(4,f,l,h).
\]
For a denominator reaching $200$ generate its
squareclass first using
$c(s_*^2-4/200^2)\le1$, with $s_*$ obtained by
reducing it to $200$.
Use \eqref{eq:trik} and the gcd tests there.
As in Section~\ref{sec:triplane} $c<4096$,
using $5/21$ in \eqref{eq:trizlo}.
Use also Lemma~\ref{lem:triinert} when applicable,
with even fixed entries at a rational twelve
by Lemma~\ref{lem:trizpar}.
For a lower bound on $T_n$ take the first
index with the specified $B_n$, with $3\mid n$
at odd $T_1$, and
$T_n\equiv2\bmod\gcd(24,L_0)$, replacing
$L_0$ by $L_0/2$ for possible moving negative
codegrees. The recurrence runs through a period,
retaining the index modulo six.

These tests give $89891$ records.
For the moments use \eqref{eq:triznorm}--\eqref{eq:trizhi}
and
\[
 Q_0\ge-5/3+4s+\frac{2(2/3-s)^2}{5/6-L}
\]
by the two masses, including $1/144$ extra in
$L$ and $t^2/9$ on the left of \eqref{eq:trizhi}
at \eqref{eq:trisix}. If $L\ge5/6$ the first
moment already fails. The squared norm of the
positive part of $\nu$ is $10-E$ less two for
opposite signs at $Q,gQ$ and two for a dual
pair of fixed points. Apply the dimension variance
test, allowing just a nonnegative remainder at
$\delta=c$ where the mean evaluation need not
give the entire cost of the shared pair.
At $\delta\ne c$ these evaluations in a pair
are equal by \cite[Lemma~7.1]{R7}.
There are $145$ records left.

Use the rational plane procedure with the
parities of Lemmas~\ref{lem:trinewI} and
\ref{lem:trizpar}, ordering the rows with $I$
first. Of $952$ planes, $460$ pass the triple
test and on each of these \eqref{eq:triresultant}
applies. The largest index reached is $168$.
In addition to the integrality, trace and norm
tests use integrality of $d_X/2,d_Y/2$.
Compare the trace on the two differences to
$[UX:X]+[UY:Y]$ modulo two for every nonline
$U$. The \rankfile{checks/trizstatic.py}{code} uses $[U(X^2+Y^2):1]$ for the latter
sum modulo two. For dual fixed points the difference is
\[
 [U(X-Y)^2:1]=-\lambda(U)-\overline{\lambda(U)}\in2\Z .
\]
Indeed only the two conjugate rows distinguish $X,Y$.
On those rows the square of their difference is
$-4b_0^2=-f$ and the entries are Gaussian integers,
as in Section~\ref{sec:trizstatic}.
Repeat the upper and moment tests with the
actual $T_n$. The \rankfile{checks/expected.txt\#L448-L457}{transcript} gives the final
tables by trace and norm and marks $I$ by
its codegree and value at $P$.
The function \rankfile{checks/trizstatic.py\#L205}{\texttt{extras}} takes the three
relative codegrees in the proof, recording
whether two entries of $\beta$ are odd and
whether one of the codegrees is $D$.

\paragraph{Moving shared pair.}
For Section~\ref{sec:trizmove} the script
\rankfile{checks/trizmove.py}{\texttt{trizmove.py}} takes the first possible
$n>i$ in each squareclass, replacing $\rho_n$
by this lower bound. For the largest $j$ in
\eqref{eq:twoextraop} use the smaller of
$3j/8+3/4$ and $7j/16+1-1/\sqrt2$ in
\eqref{eq:trimindex}. Both upper tests decrease
with $i$. There are $19$ triples $(c,i,B_n)$.
For the large-$l$ test and the remaining calculation,
\rankfile{checks/trizmove.py\#L38}{\texttt{rotations}} ranges over the integers
$\Tr b$ and $(b-b')/\sqrt c$, using the norm and
trace conditions preceding \eqref{eq:twoextraop}.
Use $A=b^2/f+y^2/h$ and $A+r^2/z\le4$.

For $l<30000,\ k<100C_i$, put
$L_0=\operatorname{lcm}(4,l,kB_i/\gcd(B_i,B_n))$.
Require $L_0\mid k_0$ by divisibility into $D$,
initially using only $v_2(L_0s)\le1$ and
$2(1-v_2(s))+v_2(B_n)\ge5$ by the negative
codegrees. There are $13984$ mass records.
Apply the moment bounds of the static calculation,
taking $1/D\le\min(s/T_n,2/(sL_0^2B_n))$.
In the second moment one may use $r^2$ for
$2b^2/f^2+2y^2/h^2$. Use
\eqref{eq:twoextraop} on the two moving pairs
together. With $R=8,6$ as in
Section~\ref{sec:triangles} require
\[
       W=s(R-x^2/l-A)-Q_0^2,\qquad cB_n W
                  \text{ a rational square}.
\]
There are $28$ choices before reconstructing rows.

Use \rankfile{checks/trimove.py\#L118}{\texttt{planes}} from \rankfile{checks/trimove.py}{\texttt{trimove.py}},
requiring the two fixed entries even on the
rational row. For the vector $e$ of indicators
(use means on the free pairs), test all three
evaluations, then $WN_0=s(e,v)^2$ in the notation
of Section~\ref{sec:trimove}. This last identity
is Parseval in the direction perpendicular to $H$
in the dimension plane. Of $216$ plane instances,
the tests give $72$ sign choices and $48$ distinct
marked results. On intersecting supports
\rankfile{checks/trizmove.py\#L161}{\texttt{bounded\_plane}} applies the norm resultant,
retains the prescribed $B_n$ and divisibilities,
and tests traces and norms. Its largest index
is $60$. On disjoint supports the \rankfile{checks/trizmove.py}{code} checks the
rows in \eqref{eq:trizsplit} and returns the
sign at $Q$ in the character, the indicator mean
on $Q,gQ$ and the indicator at $Y$.

For Theorem~\ref{thm:freefourplus}, \rankfile{checks/freefour.py}{\texttt{freefour.py}}
first bounds $q_0$ by $(4/\disc K)^{1/3}$ and from each
lower bound $r_j$ in \eqref{eq:free4pair} uses
$q_j\ge\max(r_j/2,r_j-q_0)$. Use the product to improve
the upper bound five times. The inversion bounds on $p$
and $q/2+y$ at zero, using $p_0\le q_0$, leave $34$ biquadratic and $15$ cyclic
fields. As in \rankfile{checks/trifour.py}{\texttt{trifour.py}} enumerate the $d$-number
rays with \eqref{eq:free4height} and the nonleading
bounds in the proof. A ray $W$ has forced scale
$\Tr_K(1/W)$. Require the index square, even norm and
integral squared lengths of the translations $J/\sigma J$
in the form $\Tr_K(xy/J)$ for $J=F,G$. Test the bounds
of \eqref{eq:ncqproj} with $p/2,q/2$ and use
$d|\widehat p|^2\le4$ in the positive case.
For $G$ this leaves $92$ possibilities from $10450$ rays.
Use the largest remaining norm in each field to find the
$45$ possibilities for $F$. Matching requires norm
divisibility, the joint projection inequality and, when
unequal, $G/F$ integral with strict minimum less than
one and each translate pairing integrally with the unit
at $G$. All $24$ matches are equal.

Intersect $\mathcal O_K$ with the conditions of integral
pairing with all translations. List orthogonal unit triples
perpendicular to one, with positive entries greater than one
at the distinguished embedding. Require the ten tensor entries
integral and nonnegative. There are $29$ triples. Try each
$e_i=0,\pm1$ and use Lemma~\ref{li:shell} on $V$ and $2S+V$,
including arbitrary relative phases for even conductor. This
gives the seven rows. As an independent check, the function \rankfile{checks/freefour.py\#L179}{\texttt{signs14}} tests the
last signed tensor by equating the three contractions at
every quadruple.

In Proposition~\ref{prop:freeH}, \rankfile{checks/freeminus.py}{\texttt{freeminus.py}}
uses the same signed list and trace form, now allowing
signed structure constants and requiring the positive
projection bounds on $H$. Every remaining row is tested
against the bound for the other orbit by rational
comparisons, rounding each square root upwards.
For Proposition~\ref{prop:freeN} the same program recovers
the ten entries by expanding the symmetric trilinear
form in $N,W,Z$. Its only nonzero candidates up to
permutation are $w^2,rw,w,w-r$ on $NNN,NWW,NWZ,NZZ$
respectively. Use $r=0,w$ and keep only integral tensors
in the original basis, reversing the sign of $Z$.

For Theorem~\ref{thm:freedescent}, the first part of
\rankfile{checks/freedescent.py}{\texttt{freedescent.py}} uses the bounds
\eqref{eq:freetable} on the remaining terms of
\eqref{eq:freecosts} and \eqref{eq:freeV}. On $569$
rays it finds $42$ possible $H$ and $46$ orthonormal
bases as for Theorem~\ref{thm:freefourplus}. Test
the indicator differences on the three nonunit
positions, using a sign on every odd column of
repeated entries. For each mode test the bounds
on $V$, on $2S+V$, and at even conductor also the
maximum over the phase and the average at opposite
phases, retaining only the terms indicated in the
proof. The last part uses $451044$ signed rays and
then $263961$ ordinary rays. For the latter it is
enough to bound every entry by the largest signed
norm retained in that field. Use the scale, index,
unit pairings and matching of \rankfile{checks/freefour.py}{\texttt{freefour.py}}.
At both steps $N_K(J)$ must be even. Otherwise
the corresponding four dimension idempotents are
integral at two and the common reduction is \'etale,
contrary to Theorem~\ref{thm:freefourodd}.

In \rankfile{checks/freetail.py}{\texttt{freetail.py}} the interval endpoints
are rounded outwards to multiples of $10^{-9}$.
For the adjacent test subdivide $x,s,t$ and for
the involution test $x,s$ in \eqref{eq:freeL}.
All free weights start in $[0,1]$. In the latter
test a rational sum $r+1/r$ ranges from three to
seventeen. Use $x=1/(1+r)+(r-1)q_2$ in that case,
with $r$ in the quadratic field fixed by $3$.
The bounds on $P,Q$ are tested by lower endpoints
for their squares in \eqref{eq:freepr}--\eqref{eq:freecosts}.
In the cyclic case use the contribution in
\eqref{eq:free16} when $b=16$. At a leaf either
a necessary inequality fails throughout the box
or the entire box satisfies the stated conclusions
in \eqref{eq:freenarrow}. In the output $(8,0,16)$
denotes the cyclic field.

\paragraph{The four equal negative codegrees.}
In \rankfile{checks/freestatic.py}{\texttt{freestatic.py}} replace $2/\sqrt d$ by
$(1+\lfloor 2\cdot10^6/\sqrt d\rfloor)/10^6$ throughout.
The conductor bound in Lemma~\ref{lem:staticfields}
then gives $146$ triples. Generate the Pell intervals by
the recurrence in Section~\ref{sec:paulifields}, and
for a common residue and intersecting intervals test
$t>1$ and $tr=L$ with $N=tL+r$ as there. The second
calculation is independent of the interval cutoff.
It tests all assignments of the three types in
\eqref{eq:staticmodes}, using the five linear
combinations from Lemma~\ref{lem:staticfields}
and the residues of the first Pell solutions.

\paragraph{A rational Fibonacci element.}
In \rankfile{checks/freefive.py}{\texttt{freefive.py}} take the signed divisors $a,b$
of Lemma~\ref{lem:free3rot} and write
\[
 U=(1-81b)/20,\quad V=(-68U-11-81a)/36,
          \qquad t=U-4N,\quad v=8N+V.
\]
Both $U,V$ must be integers. Then solve
\[
    16N^2+(12V+16U-1)N+V^2+VU-U^2=0
\]
by integer square roots. The \rankfile{checks/freefive.py}{script} checks the quadratic
forms used for the norms by polarization.

\paragraph{Quadratic descent with a free action.}
In \rankfile{checks/freeqd.py}{\texttt{freeqd.py}} the bound on $T_{n-e}$ gives
$T_1\le500^2+2$ except at $8,12$, where the generators
are already known. Use $c\le2000$ and generate the
least $T_1>2$ by $T_1^2-4=c y^2$. Continue the
recurrence past $10^{102}$, sufficient since
$C_e<4(2L_0)^8$ and $T_{n-e}<(2L_0)^2+2$.
Use both parities of $e$ and take $q$ with
$B_n\mid q B_e$ and $q^2 B_e/B_n<2L_0$.
Test $s<1$, $t>1/L_0$ and
$c q^2(T_n-2)<4(c,2) B_n(L_0 C_e)^2$.
For $j<n$ take $B_j=B_e$ and
$r\mid\gcd(b_*,C_e,q C_n)$. Determine $k$ by
\eqref{eq:freeqdmass}. For each of $F,G,H$ written
$z P_i$ require $\sqrt c\mid z P_i$ by the different
and $c\mid z B_i C_i$ by the squared distance of
the two character rows. The latter equals their
sum of lengths and their differences are multiples
of $\sqrt c$. The counts before these last two tests,
after them and after the determinant are $597,140,1$.

\paragraph{Two rational lengths in the free quotient.}
In \rankfile{checks/freeqa.py}{\texttt{freeqa.py}} use
\eqref{eq:freeqaL}--\eqref{eq:freeqaS} and the
trace determinant with $3\le f\le20$ and $f\le b<400$.
For a pair of rational rows enumerate integral
three-vectors of squared lengths $f-1,b-1$ and
scalar product $-1$. For a conjugate pair use the
off-unit parts of $x,z$ in Section~\ref{sec:freeqa}
with $x\equiv\gamma z\bmod2$. Order the entries of
the first vector. Compute $v$ by a cross product.
There are $279$ length and discriminant choices
and $182$ plane choices counting repetitions.
To recover $d$ use
\[
 \Tr_K(d_i)=2H_i+r v_i/s,\quad
 d_i-d_i'=v_i\sqrt{(T_n+2)/\Delta}/s.
\]
Test integrality of the traces, the coefficients
of $\sqrt c$ in the differences, and the norms.
Require $N(d_i)\mid N(2F)$ and integral trace and
integral coefficient of $\sqrt c$ in the conjugate
difference for $2F/d_i$. Apply
$\sum_\chi\chi(i)\chi(j)\chi(k)/f_\chi$ to recover
the tensor. The fourteen outputs give ten distinct
ordered entries and seven up to permutation.

For the last row at five the script verifies the
dimension, the two choices of the second moment and
the constant and linear terms of the real third moment.
It gives the trace and $\sqrt5$ times the difference
for each, using $D=540+240\sqrt5$.

\paragraph{The two moving pairs at five.}
In \rankfile{checks/freeqm.py}{\texttt{freeqm.py}} take $i\le7$ and
$C_i<l\le16C_i$, with $\sqrt5\mid H$ and
$5\mid\Tr_K H$. Require \eqref{eq:freeqmcost}
at $n=i+2$. There are $223$ choices.
In \eqref{eq:freeqm5rows} put $M=l B_i C_i$
and $5R^2=l^2 B_i(T_i-2)$, taking $R>0$.
Take $z$ sorted and of both signs by orthogonality
to dimension. Of the $1554$ ordered pairs, $562$
have a cross product of one weak sign. Take the
nonnegative primitive direction and require the
multiplier from \eqref{eq:freeqm5v} to be integral.
Require integrality of $p$ and an integer dimension
greater than one where $v$ vanishes. Check the
overlap of the supports before using the bound on
$n$. With $i<n\le100$ take the same parity, require
$a\mid C_n$, and retest \eqref{eq:freeqmcost}.
For each dimension and quotient into $2F$ require
the trace and coefficient of $\sqrt5$ in the
conjugate difference to be integers of the same
parity. Use the same character formula as in the
preceding check.

\paragraph{Four rows over Fibonacci in degree two.}
In \rankfile{checks/fibquad.py}{\texttt{fibquad.py}} use \eqref{eq:fiL} throughout.
For $\min(p_i,p_i')\ge1/B$ both lengths are at
most $B$, so $m_i\le B$ and $|k_i|\le20$ even
for $B=10000$. All comparisons are of rational
numbers or signs of $a+b\sqrt5$. For each pair
of first labels solve
\[
        C_i/m+C_j/l=s,\qquad W_i/m+W_j/l=b
\]
for the other scales. The ratios $W_i/C_i$ strictly
increase with $i$. At distinct indices use the
determinant. At coincident indices test $C_i b=W_i s$
and enumerate $C_i/s<m\le2C_i/s$, taking $l\ge m$.
The same ratio test finds the variable families
at $i=k_0$. Omit the latter from the bounded search
when the two scales are equal and the indices differ
by an even number at least fourteen. For distinct
lengths the determinant test requires an even sum
of indices and the product of scales to be a square
or five times a square. To enumerate a coordinate
$z=r+t\phi$ with $z^2$ bounded at both embeddings
by $h$, use $(2r+t)^2+5t^2\le2\Tr h$, and impose
the two bounds. For \eqref{eq:fibplane} use the
two spheres of squared radii $q^2 c,q^2(c-1)$,
requiring the vectors to be perpendicular. For
the finite part reconstruct repeated rows only
through their symmetric tensors as in
Section~\ref{sec:fibquad}.

\paragraph{Fibonacci in full degree.}
In \rankfile{checks/fiboct.py}{\texttt{fiboct.py}} start with the profiles
of \rankfile{checks/octic.py}{\texttt{octic.py}} and use the same outward
rounding for the first two bounds. For
Lemma~\ref{lem:oct5poly} represent the cyclotomic
integers modulo $1+z+\cdots+z^4$. Use
$i\sqrt n=z-z^{-1}$. Store the Fibonacci matrices
multiplied by ten and check the transitions under
both generators at every group element. In the
group algebra multiply the projector by ten and
the four compressed elements by $1000$, so that
the scalars in the polynomial tests are multiplied
by $100$.

Next round every vertex coordinate of the three
polytopes and the four constants to within $1/L$,
$L=10^7$, using rational square root enclosures.
Allow the two unaveraged sums to have absolute
value at most $5/L$. In the three simplices of
coefficients a vertex of the resulting region
has at most five positive coordinates. Indeed
there are three sum conditions and at most two
additional active constraints. Choose one term
per simplex and up to two more terms. With a
single extra term solve one boundary equality,
with two solve both by the determinant, retaining
nonnegative coefficients. Independent active
conditions suffice even at a degenerate vertex.
There are $712$ retained tests counting choices
of supports and boundaries. Each reconstructed
coordinate has error below $1/L$. After inversion
use $(|y|+1/L)^2/(p-1/L)$ for an upper bound.
This function is convex for $p>1/L$, as the
maximum of two convex quadratic-over-linear
functions. The upper sum is below $.328326$.

\paragraph{A nonreal pair over Fibonacci.}
In \rankfile{checks/fibdual.py}{\texttt{fibdual.py}} use $L=m b_k\phi^k$,
$-1\le k\le15,\ m\le2000$ by $2<L<2000$ and
$2<L'\le\phi^2 L$. For even $L$, $s$ is even and
$u$ is one modulo two, so $4\mid L$. For odd $L$
take $u=L/L'-1$. Use $u^2,s^2<5300$ at both places,
testing the equation by a dictionary of squares.
For each triple use \eqref{eq:fibdualcost} to
bound $|z|$ from above by the first multiple of
$.01$ up to ten failing the test. Indeed after
division by $\sqrt{4+w^2}$ the left side increases.
Multiply by $\sqrt L$ before testing to compare
squares in $F$ when the left side is positive.
Repeat at the conjugate place. The exceptional case
in the text is the only one still needing a test
beyond this range. Five pairs of bounds have
product above one, giving $18$ tests up to sign.
For the exceptional triple use every signed divisor
of the two displayed norm bounds. At trace $t$ and
norm $m$ take both signs of $j$ with $5j^2=t^2-4m$,
requiring $t-j$ even, and use $A=(t-j)/2+j\phi$.

\paragraph{Repeated relative length.}
In \rankfile{checks/fibequal.py}{\texttt{fibequal.py}} use $L=m b_k\phi^k$,
$-1\le k\le8$, by $2<L,L'$ and $L'\le\phi^2 L$,
$L<5000$. In \eqref{eq:fibeqcap} write $g=P+|B|$
and $y$ for the last term. If $g>.517=b$, use
\[
 \sqrt T\le\frac{gy+b\sqrt{y^2+4(g^2-b^2)}}{g^2-b^2}.
\]
Lower bounds on $g$ and upper bounds on $y$ suffice.
For an initial test before taking $S$, use
$B\ge\beta(1-(2+\sqrt{6h})/L)$ and its conjugate
analogue, also $B'\ge B-1/\sqrt5$. For $y$ use
$2.51,.96$, respectively. The square roots are
rounded up to multiples of $10^{-8}$ and $g$ down,
using exact floors in $F$. Compare the product of
the two bounds for $4+T$ with $(hh')^2$. Repeat
with the actual $S$ after looping over $S/2$ in
the two-place box from $S^2\le6h$. Take $u$ by
\eqref{eq:fibeqgram}, with last entry nonzero.

For $u=(g,j,l)$ put $A=j^2+l^2$. To construct
$v v^t$ loop over $d=v_1^2\equiv g^2\bmod4$
between zero and $2L$ at both places. At zero
use the direction $(0,l,-j)$. Otherwise take
\[
        v_1 v_2=\frac{-gjd\pm l\sqrt{d(2LA-2hd)}}A
\]
and recover $v_1v_3$ by orthogonality. Take $V$
by the cross product with $u$ and divide by the
coordinate gcd. The signature used to avoid
repetition sorts the pairs $(u_i,V_i)$ and allows
a common change of sign of $V$.

In the resultant calculation of
Section~\ref{sec:fibequal}, take $X=X_2=A+Bz$.
At $L=3$, $X=3z$ so $9\mid k$. For each signed
norm divisor verify
\[
 X^2\le 2A^2+\frac{B^2\mathcal N(h)^2
             |\mathcal N(\mathcal R_k)|}{2c}<10^{120}
\]
at both places using $4+T'\ge4$.
Take positive representatives $x$ with
$|k|\le x^2<\phi^2|k|$, then $\pm x\phi^j$
with $|j|\le320$ since $\phi^{640}>10^{120}$.
Altogether $622$ parameters are tested, counting
the planes separately. Tensor inversion on the
dimension pair uses the moments of $1,w,w^2,w^3$
with weights $1/N$, namely $a,0,R,Rcz$.
On the residual pair use $u$ and
$v v^t=2L I-Luu^t/h-2LVV^t/R$. At cyclic fields
the joint bound uses the two Euclidean lengths
with conductor at least fifteen. In the biquadratic
case, writing $\delta=c(4+T)$, the square class
of $\Tr\delta+2\sqrt{\mathcal N(\delta)}$ gives
one quadratic subfield other than $F$. Remove
the possible factor five from its squarefree
representative to obtain the smaller conductor
after taking the quadratic discriminant. Test
both linked orientations of the differences.

\paragraph{Two fixed unequal lengths over Fibonacci.}
In \rankfile{checks/fibstatic.py}{\texttt{fibstatic.py}}, intervals have endpoints
in $10^{-9}\Z$. The functions \rankfile{checks/fibstatic.py\#L50}{\texttt{large}} and
\rankfile{checks/fibstatic.py\#L101}{\texttt{possible}} bisect the box in the proof of
Theorem~\ref{thm:fibstatic}. The former counts a
box only after entering it. For the latter, stop
at width $.001$, or $.005$ when both lengths
are given, accepting all unresolved boxes. The
proof needs only exclusions. At fixed lengths the
lower bounds for $u_i,u_j$ use the exact norm
of $J$ in \eqref{eq:fistaticrat}. To bound $h$
use
\[
      h^2=a\left(4\beta^2-\alpha
                       \sum_{I=L,M}y_I^2/x_I\right)-B^2 .
\]
Use the lower endpoint of the squared numerator
and the upper endpoint of the denominator in each
subtraction. The differences in each place in
\eqref{eq:fistaticdiff} have moduli bounded below
by $P_l v$ and $(|B_l|v-h_l\sqrt{1-v^2})_+$
for a lower bound $v$ on $u_l$.
For $L=m b_k\phi^k$ of norm at most $R^2$ use
$\phi^{|k|}<R$ since both places exceed one.
The loop for $S=2(a+b\phi)$ uses the difference
of the intervals for $2a+2b\phi$ and its conjugate
to bound $b$, then intersects them for $a$.
To recover $r$, enumerate $r_1$ with
$r_1^2\le L-1$ at both places and solve for
$r_2,r_3$ by their sum and sum of squares.

Apply $-.184<y_I+y_I'<.684$ to each $I=L,M$
separately. For the two sums together use
$Q^2+2\sum_{I=L,M}(y_I+y_I')^2\le1$.
The second stage gives $3343$ pairs of lengths
counted with the first sum, $23244$ with both
sums, and $1068$ pairs of triples before the
last dyadic tests. For the cube congruence
write $cz\equiv g\bmod R^2$. Require integral $g$,
then $(R^2,J)\mid g$ and $(mR^2,mc)\mid mg$
where $m$ clears the denominators of $c$.
The two-norm calculation reuses the independent
forms routine of \rankfile{checks/fibequal.py}{\texttt{fibequal.py}}.

\paragraph{Two moving pairs over Fibonacci.}
For Theorem~\ref{thm:fibmoving}, \rankfile{checks/fibmoving.py}{\texttt{fibmoving.py}}
enumerates $Y,W$ in the given intervals in the two
embeddings of $\Z[\phi]$. The range for the coefficient
of $\phi$ follows by subtraction. All decisions about
integrality and squares are exact. The only real radicals
requiring estimates in the tests are enclosed by two
consecutive multiples of $10^{-10}$, taking the integer
square root after multiplication of the radicand by
$10^{20}$ and rounding down. The lower end is used
for positive contributions and the upper end for
subtractions.

\paragraph{Opposite places.}
For Proposition~\ref{prop:fibcross},
\rankfile{checks/fibcross.py}{\texttt{fibcross.py}} enumerates the positive
$d$-numbers by the ray routine of
\rankfile{checks/quartic_field.py}{\texttt{quartic\_field.py}}, including all conjugates
and integral multiples of each primitive ray.
For trace at most $M$, all conjugate ratios are
at most $M^4$ by positivity and the integral norm.
The routine uses this bound in all three positions.
All indices $m$ are calculated by the square root
of $N_K(x-\tau x)/(\disc(K)/25)$.

The file \rankfile{checks/fibcross.json}{\texttt{fibcross.json}} supplies linear
combinations found by numerical linear programming.
The \rankfile{checks/fibcross.py}{verifier} reads only integers, recomputes
each inequality, and checks each combination over
the rationals. An inequality is written as a form
bounded above by zero. The tags $0,1,2$ select
basic inequalities and the two directions of an
equality. Tags $3,4$ give supporting planes using
\[
     f^2\ge 2uf-u^2,\qquad
     y^2/x\ge 2uy-u^2x
\]
respectively, with $u$ given in units of $10^{-7}$.
Tag $5$ adjoins the negation of a ratio bound to
prove that bound. The \rankfile{checks/fibcross.py}{verifier} increases each
basic right side or support by $10^{-10}$ when
using $\sqrt5$ rounded down to $15$ decimal places.
This suffices since in \eqref{eq:ficfive}
the supports use $|u|\le10$, the mass differences
are bounded by one and the other irrational right
sides are just the masses and $4\beta_l^2/\alpha_l$.
After multiplying by positive integer weights and
adding, it rounds coefficients down, subtracting
$16$ more from the constant for the eight possibly
negative variables of absolute value at most two.
Finally it eliminates $O$ and, for the last five
comparisons, $H$, using outward intervals of width
$10^{-12}$ for the conjugates. A strictly positive
lower bound on the box $0\le X,H\le1$,
$|Y|,|Z|\le2$ is a contradiction. The ten counts
in the \rankfile{checks/expected.txt\#L532-L533}{transcript} are ordered by $d$, then $i$.

\paragraph{Height over Fibonacci.}
The file \rankfile{checks/fibheight.py}{\texttt{fibheight.py}} reuses the enumeration
of \rankfile{checks/fibmoving.py}{\texttt{fibmoving.py}} with the new limits in
Proposition~\ref{prop:fibheight}. When testing the
last inequality, the residual contribution is the
trace formula of Section~\ref{sec:fibmoving} with
$2\alpha Z$ replaced by $\alpha Z$. Both bounds
involving $\sqrt M$ or $\sqrt{2M}$ are decided by
squaring after checking the sign. The $18$ lengths
give $264$ Gram solutions in this enumeration,
three after the final inequalities, of which two
are related by a permutation.

\paragraph{Quartic units over Fibonacci.}
In \rankfile{checks/fibunits.py}{\texttt{fibunits.py}} the $4632$ and $7591$
values are counted before combining the two
orbits. In forming pairs we use $\min(A_i,B_i)<17$
and
\[
      1/12500 < \sqrt{\mathcal N(X)/\mathcal N(Y)}
                                             < 15\cdot10^9.
\]
The lower bound follows from \eqref{eq:ficindex},
the upper from the last estimate of
Section~\ref{sec:fibheight}. That section also gives
$r<4\cdot10^6$. The square class tests and these
bounds before solving $a+b=1$ leave $49586$ shape pairs.
For the directions, first multiply by a sign and a
power of $\phi$ to enter the positive quadrant, then
by powers of $\phi^2$ to enter the largest allowed
ratio interval of factor $\phi^4$. Successive divisions
by $\phi^2$ give all other directions in range.
The \rankfile{checks/fibunits.py}{program} uses the index test on the coefficients
of $\phi$ before dividing by the determinant.
The $946$ rational and $6077$ irrational choices
are counted before the mass estimates. For
$J_N,J_H,T_N,T_H$ divisible by $\Delta$ the count
after those estimates is $3145$.
In the final ray enumeration take the largest
conjugate first as in \cite[\S10.5]{R7}. For an
element of trace at most $L$, every conjugate
ratio is strictly below $L^4$, so the ray admits
a rational scaling with all values in $(1,L^4)$.
Use all translates and multiples after recovering
the primitive integral ray. For both this and
the calculation of Proposition~\ref{prop:fibcross}
the unit enumeration includes the identity.

\paragraph{The three Pell sequences modulo primes.}
For Theorem~\ref{thm:paulicomplete},
\rankfile{checks/paulires.py}{\texttt{paulires.py}}
takes the generators from
\rankfile{checks/pell.py}{\texttt{pell.py}}.
First require
\[
   .999999+c/\sqrt s+d/\sqrt t\le B(\disc\Q(\sqrt m))
\]
in the notation of \eqref{eq:p4short}.
At scale $10^9$ round the inverse square roots
on the left downwards and allow two units for
rounding since $|c|,|d|\le1$. Round the inverse
square root on the right upwards. At a prime
used in \eqref{eq:presidue} determine $\lambda,M$
by the first two equalities and test the last
one directly. In the
\rankfile{checks/expected.txt\#L539-L547}{transcript}
the counts are before the congruences and
the lists are after all deletions.

\paragraph{Subcategories in the tables.}
For Theorem~\ref{thm:suboverview}, the test
\rankfile{checks/inventory.py\#L277}{\texttt{subcategories}} in \rankfile{checks/inventory.py}{\texttt{inventory.py}}
uses the same positive test vector as the calculation
of $D$. For each simple, the smallest and largest
coordinate ratios after applying its multiplication
matrix bound the dimension. When this interval
contains an integer, the \rankfile{checks/inventory.py}{verifier} shows it is a root
of the square-free characteristic polynomial and that
all derivatives of positive order through its degree
are positive there. Thus it is the Perron root.
The rest of the test uses the products of basis vectors.

\paragraph{Four moving pairs.}
In \rankfile{checks/golden.py}{\texttt{golden.py}} the two entries of a number
mean its coordinates in $1,\phi$. For the ordering
and upper bounds on $1/F$ use the upper endpoint
rounded up at scale $10^{14}$ after rounding
$\sqrt5$ down at this scale in
$1/F=(C_j-kd_F/\sqrt5)/(2k)$.
Take the integer part of the subtracted term
at that scale before the last ceiling. The \rankfile{checks/golden.py}{verifier}
checks the exact ordering in $\Q(\sqrt5)$ and that
the computed endpoints are distinct.
Square roots in upper bounds use the integer square
root at this scale plus one. The loop for the
shorter pairs stops once $C_j$ reaches the cap
on $F$, since $k>C_j$. At that point it also checks $3\phi^j$ above
the cap, excluding all later indices. The trace periods used
in \rankfile{checks/golden.py\#L229}{\texttt{residues}} have step six. The function
\rankfile{checks/golden.py\#L135}{\texttt{grouped}} uses \eqref{eq:golddyad} to solve
for one fiber before checking its integer conditions.
The frame recursion fills one vector at a time,
ordering entries within equal preceding columns and
fixing the first nonzero tail entry in each column
positive. The last three positive dimension tests
have $D<500$, so $1\le b\le22$, $|a|\le46$ suffice
by the two real bounds.

\paragraph{The trace before spherical descent.}
In \rankfile{checks/lowmass.py}{\texttt{lowmass.py}}, \rankfile{checks/lowmass.py\#L77}{\texttt{auxiliary}} chooses
the rational codegrees and their indicator means,
using the static parts of \eqref{eq:lowmass} and
\eqref{eq:lowcost}. For four static rows the sole
supplementary pair has index at least two, so the
total static mass is at least
$1-t_*-\sqrt{9A/5}$. The function \rankfile{checks/lowmass.py\#L110}{\texttt{finite}}
orders the supplementary pairs by mass rounded
down at scale $10^{12}$. It locates the last mass
by binary search, allowing three units in the
scaled sum, then checks the exact positive
remainder and energy. An early energy test uses
the bound $\rho_1$ at the last index.

The two tests with a large member use upper
bounds on square roots from the integer square
root at the same scale plus one. For $I=k_I P_i$
put $h=k_I B_i$, $d=\sqrt c\,\delta_I$.
The function \rankfile{checks/lowmass.py\#L171}{\texttt{dots}} writes
$Q_I=p/h$, $\sqrt c\,\epsilon_I=cq/h$.
Here $p,q$ are integers since $h y_I$ is integral,
with equal parity at five and $p$ even otherwise.
At index one require $5\mid p$ at five and
$4\mid p$ at eight, by taking the trace after
multiplication by $P_1'$. The interval for $q$
uses the identity, with $z=cq/h$,
\[
 R_I=\frac{w_I(cQ_I^2+z^2)-2dQ_Iz}{cw_I^2-d^2}.
\]
In the last test \rankfile{checks/lowmass.py\#L196}{\texttt{narrow}} retains $J$
symbolically. Its mass is $x-t$ and
$|\epsilon_J-b|\le1/90+2\sqrt{R/10^5}$.
In the active difference equation try either
orientation for $J$ by comparing absolute values.
Use a further $10^{-10}$ allowance when dividing
a sum of scaled differences by the upper bound
on $\sqrt5$. Its numerator is less than ten
by the separate projection bounds.

\paragraph{Two four-columns.}
The two lists printed by \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}}
use the order $A,B,P,P'$ followed by the four remaining
positions. In the printout a symmetric two by two matrix
is encoded by its two diagonal entries followed by the
off-diagonal for $M$, and in upper triangular order
for $G$. The last calculation uses squared rational
inequalities throughout. See Section~\ref{sec:fourblocks}
for the bounds and the proof of sufficiency.

\paragraph{Independent checks for a three-column.}
In \rankfile{checks/threecolumn.py}{\nolinkurl{checks/threecolumn.py}} the function
\rankfile{checks/threecolumn.py\#L20}{\texttt{moving}} rounds only the last radical
outward at $10^{-6}$. The fourteen integral pairs
in \rankfile{checks/threecolumn.py\#L38}{\texttt{directions}} have the first two nonunit
positions distinguished by the signs of the
three-row. For the other five, sort by $v_i$ and
then by $a_i$ within ties. The recursion uses
Cauchy--Schwarz on the unassigned part of the dot
product. The last height test takes both signs
of every divisor.

\paragraph{Three fixed positions.}
In \rankfile{checks/threefixed.py}{\nolinkurl{checks/threefixed.py}} all tests in
Section~\ref{sec:threefixed} are rational. In
\rankfile{checks/threefixed.py\#L149}{\texttt{columns}} the value $100$ represents a
valuation strictly higher than those of the three
fixed rows. The function \rankfile{checks/threefixed.py\#L176}{\texttt{refine}} writes
$w=x-s$, $e=Q-d$. Each pair of squares
$z^2+(B-z)^2\le C$ gives
$|z-B/2|\le\sqrt{C/2-B^2/4}$, rounded outward at
$10^{-6}$. This gives affine upper and lower bounds
on $d$ and an interval for $s$. The last two by
two matrix gives a convex quadratic lower bound
on $d$ by the Schur complement. A zero bottom
diagonal requires a zero mixed entry. Intersect
the affine inequalities first, and minimize the
quadratic minus the active affine upper bound on
each of the resulting intervals. Only endpoints
and the stationary point are needed.

\paragraph{Larger discriminants.}
In \rankfile{checks/highpu.py}{\nolinkurl{checks/highpu.py}} the function \rankfile{checks/highpu.py\#L38}{\texttt{coarse}}
uses the orbit means of \rankfile{checks/threefixed.py}{\nolinkurl{checks/threefixed.py}}
with the signs for both odd residue classes at two.
In \rankfile{checks/highpu.py\#L81}{\texttt{reduced}}, find the first positive $y$
for which $cy^2+4$ is square. Its square root
is $T_1$. Use the squarefree part of $T_1+2$ to
test the two squareclasses of the determinant.
In the printout the number after an asterisk
is the codegree of a conjugate pair.

At discriminant twelve, \rankfile{checks/twelvebound.py}{\nolinkurl{checks/twelvebound.py}}
uses the same functions. For three sevens the
cubic option is encoded by the positive discriminant
$49$. The last integer in each record with two
moving pairs is the squareclass representative
$1,6$ for $B_nB_m$.

\paragraph{Signed moving pairs.}
In \rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}} work in the basis
$1,\sqrt r$ and divide all differences by $\sqrt r$.
For $F=x+b\sqrt r$ and indicator $a+d\sqrt r$,
the Parseval cost at $F,F'$ is
\[
    2a^2/x+\frac{2rx}{N(F)}(d-ba/x)^2 .
\]
The loop uses this expression to restrict the range
of $d$ before applying the tests of
Section~\ref{sec:signedfour}.

At discriminant five \rankfile{checks/signedfive.py}{\nolinkurl{checks/signedfive.py}}
uses the two integer coordinates of \eqref{eq:goldgram}
and the norm cost in \rankfile{checks/golden.py}{\nolinkurl{checks/golden.py}}.
For the signed order the difference tests on a single
pair have coefficients $0,1,2$ as in
\eqref{eq:sfiveplus}. The preliminary test
\eqref{eq:sfivecut} rounds the reciprocal and square
roots upward with scale $10^{14}$. The final comparisons
are rational.

For the two static signed rows in
Section~\ref{sec:signedtwelve},
\rankfile{checks/signedtwelve.py}{\nolinkurl{checks/signedtwelve.py}} uses the two
inequalities \eqref{eq:signedtwelvelist}.
At a repeated even codegree it tries either two
even evaluations or a common integral mean.
It prints each pair of codegrees and all remaining
indicator values. The exclusions using the blocks
are given in the text.

The file \rankfile{checks/goldgap.py}{\nolinkurl{checks/goldgap.py}} reuses the
signed evaluations from \rankfile{checks/signedfive.py}{\nolinkurl{checks/signedfive.py}}.
It runs through the six static lists, allowing
every scale in the range of
Section~\ref{sec:goldgap}. The lower bound on the
remaining indicator sum is used only through
its positive part in each squared expression.

At discriminant eight, \rankfile{checks/silvergap.py}{\nolinkurl{checks/silvergap.py}}
uses the same single-pair test as
\rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}}. The first calculation
checks the five bounds at $r=3/20$ in
\eqref{eq:silveraverage} and their coverage of
the static data. The low indices use
both signs separately, with the unbounded masses
summed. For the residual choices one knows $e=j$
and can try every subset of the four entries
giving the masses outside $I$. The test at two
uses the oddness of the reduced denominator.

At a signed four, \rankfile{checks/silverfour.py}{\nolinkurl{checks/silverfour.py}}
evaluates positive definite quadratic polynomials
in two masses at six points to recover their
coefficients. It checks positivity of the two
leading principal minors and uses the unconstrained
minimum in \eqref{eq:silversplit}, both before
and after the dyadic block split.

The file \rankfile{checks/silverblocks.py}{\nolinkurl{checks/silverblocks.py}} checks
Lemma~\ref{lem:silverblocks} in the indicated
rectangle and extends the rectangle for
\eqref{eq:silverhigh}. It applies the inert-prime
partner test only after checking that the two
rows are rational. In the ordinary order it
uses \rankfile{checks/fourblocks.py}{\nolinkurl{checks/fourblocks.py}} up to and
including the kernel test. It requires equal
column entries and a common dyadic block at
the two members of each moving pair. A printed
triple following $G$ gives the two column
entries and the block number.

The calculation in \rankfile{checks/silverstatic.py}{\nolinkurl{checks/silverstatic.py}}
uses \eqref{eq:sfourparity} for the fixed moving
pair. With four static positions it evaluates
the tests of \rankfile{checks/highpu.py}{\nolinkurl{checks/highpu.py}} at discriminant
eight. The entry at six for $(4,6,6,12)$ in
this test is an average. The individual parity
test is made separately in the proof.

For two large pairs, \rankfile{checks/silvermoving.py}{\nolinkurl{checks/silvermoving.py}}
uses the row generation in \rankfile{checks/signedfour.py}{\nolinkurl{checks/signedfour.py}}.
Here $v=\delta_I/\sqrt2$, $e=\epsilon_I/\sqrt2$
with the smaller-member entry taken first. The
test $4(|v|+|e|)^2<1$ used in the row generation
follows already from $4(2|v|+|e|)^2\le1$ and
$v\ne0$. The two additional optional arguments to
\rankfile{checks/highpu.py\#L38}{\texttt{coarse}} restrict the range of the first
and last codegrees.

For the four-column calculation at discriminant
eight, \rankfile{checks/silvercolumns.py}{\nolinkurl{checks/silvercolumns.py}} reuses the
function \rankfile{checks/threefixed.py\#L176}{\texttt{refine}} with the optional last
codegree. It keeps the two moving positions
in a pair together when forming the blocks,
and restores both entries of each pair in the
norms. The routine \rankfile{checks/silvercolumns.py\#L195}{\texttt{retained}} makes the
additional removals following that calculation.

The function \rankfile{checks/silverpower.py\#L130}{\texttt{complete}} of
\rankfile{checks/silverpower.py}{\nolinkurl{checks/silverpower.py}} appends a column
at a time in increasing order of codegree.
Symmetry fixes the entries on earlier sources.
The last free entry is determined by the full
sum, with multiplicity two for $H,H'$. The
congruences \eqref{eq:silvergrams} are imposed
after each column, keeping all possible pairs
of residues. The matrix in \eqref{eq:silverpsd}
is multiplied by four. The tests use integer
Schur complements and an image test for the
final kernel condition.

\paragraph{Two unbounded rational codegrees over $\Q(\sqrt5)$.}
The file \rankfile{checks/goldtails.py}{\nolinkurl{checks/goldtails.py}} applies the
one-pair inequalities to the four fixed positions.
It records the repetitions needed for the field
analysis at two and checks the short lists entering
the arguments at three, seven and five in
Section~\ref{sec:goldtails}. The block and local
Weyl arguments in that section are separate from
the calculation.

The file \rankfile{checks/goldfixed.py}{\nolinkurl{checks/goldfixed.py}} uses the
pair and indicator functions of
\rankfile{checks/golden.py}{\nolinkurl{checks/golden.py}}. Its lower bound
\rankfile{checks/goldfixed.py\#L36}{\texttt{gap}} subtracts an upper rational enclosure
of a square root. In the one-pair loop the upper
bound on $(4+b_f)/f$ is decreasing with $f$,
which allows stopping as soon as twice this
bound falls below \rankfile{checks/goldfixed.py\#L36}{\texttt{gap}}. At $f=g$ the
two static evaluations are tested using their
mean.

\paragraph{One fixed moving pair over $\Q(\sqrt5)$.}
The file \rankfile{checks/goldmoving.py}{\nolinkurl{checks/goldmoving.py}} uses the
same pair choices for
Theorem~\ref{thm:goldmoving}. Its routine
\rankfile{checks/goldmoving.py\#L11}{\texttt{bound}} verifies the two exceptions
to the lower bound $31/20$. The routine
\rankfile{checks/goldmoving.py\#L27}{\texttt{lists}} drops $(1,3)$ with a four
by Theorem~\ref{thm:goldthird} before the
two short block tests of \rankfile{checks/goldmoving.py\#L56}{\texttt{reduced}}.

\paragraph{Four fixed rational codegrees over $\Q(\sqrt5)$.}
The script \rankfile{checks/goldstatic.py}{\nolinkurl{checks/goldstatic.py}} first
tests the cutoff of Lemma~\ref{lem:goldcut}.
The loop for the largest codegree stops when
even the most favorable first three terms,
with the bound $4/l+\sqrt{8/l}$, fail the
last projection at $a=4$. A repeated last
position is treated before that stopping test.
A quartic orbit is recorded with a placeholder
discriminant one, which here always passes the
determinant test since the codegree occurs
four times.

In \rankfile{checks/goldcolumns.py}{\nolinkurl{checks/goldcolumns.py}} the routine
\rankfile{checks/goldcolumns.py\#L16}{\texttt{split}} distinguishes the character
orbits. When the mean on a quadratic pair of
length $f$ must be even, its range runs from
$-2\lfloor\sqrt f\rfloor$ to $2\lfloor\sqrt f\rfloor$
in steps of two. The block test precedes the
valuation test. The four-column uses \rankfile{checks/threefixed.py\#L176}{\texttt{refine}} from
\rankfile{checks/threefixed.py}{\nolinkurl{checks/threefixed.py}}, and the auxiliary
columns use \rankfile{checks/silverpower.py\#L130}{\texttt{complete}} from
\rankfile{checks/silverpower.py}{\nolinkurl{checks/silverpower.py}}, changing the trace
residues to those in Proposition~\ref{prop:goldcolumns}.
The tests of the last table, including the entries
at $H$ of the eight-column and the two numerical
inequalities of Section~\ref{sec:goldend}, are
in \rankfile{checks/goldcolumns.py\#L216}{\texttt{run}} and \rankfile{checks/goldcolumns.py\#L205}{\texttt{projection}}.

\paragraph{The large cubic conductors.}
For Theorem~\ref{thm:cubichigh}, \rankfile{checks/cubichigh.py}{\nolinkurl{checks/cubichigh.py}}
uses \rankfile{checks/cubichigh.py\#L40}{\texttt{first}} to increase the next position
$i$ until putting that value at all remaining positions
violates $c s^2\le4$. In the split calculation,
after the singleton and last congruence of
\eqref{eq:chgb}, test $c s^2\le4$, $c^2\mid N$,
$N\ge6c^2$, $\operatorname{rad}(c)\mid\ell$, the
restrictions on $L/\ell,C$ including $3\mid c$
for $C>1$, the maximum dyadic valuation and
Lemma~\ref{lem:chloc}. At unramified primes of
valuation one only the count and congruence are
used. Keep a single copy of each $(c,L,A,C)$.
The second divisibility involving $B$ gives the
progression in \rankfile{checks/cubichigh.py\#L161}{\texttt{polynomials}}.
The inert case uses \rankfile{checks/cubichigh.py\#L88}{\texttt{packets}} for
\eqref{eq:chpars}--\eqref{eq:chpm}, retaining
$b^2m/f\le8$ separately for each packet. In
\eqref{eq:chmode} round the square roots up
in units of $10^{-10}$.

\paragraph{The four small cubic conductors.}
The file \rankfile{checks/cubicsmall.py}{\nolinkurl{checks/cubicsmall.py}} uses the sector
generator in \rankfile{checks/cubic.py}{\nolinkurl{checks/cubic.py}} and the bounds
of Lemmas~\ref{lem:cstail}--\ref{lem:csheight}.
For the first three positions the routine \rankfile{checks/cubicsmall.py\#L33}{\texttt{tails}}
uses the same upper rounding as for the large conductors.
The function \rankfile{checks/cubicsmall.py\#L51}{\texttt{spectra}} fills the reciprocal
sum in order, requiring that the unused mass be no
larger than the number of slots left times the last
reciprocal. For \eqref{eq:csgram} the routine
\rankfile{checks/cubicsmall.py\#L118}{\texttt{ellipsoid}} completes the square successively
in the first two coordinates, using integer square
roots throughout. Subtract one outer product at a
time, pruning by principal minors, rank, and the
largest diagonal obtainable with the remaining
columns. The last function \rankfile{checks/cubicsmall.py\#L241}{\texttt{candidates}}
uses just the single pair $(Z,L)$ at $56$ for
the separate verification of the two tables.

\paragraph{A signed generator and a second indicator.}
The file \rankfile{checks/cubicsigns.py}{\nolinkurl{checks/cubicsigns.py}} uses the two
tables of Section~\ref{sec:cubicsmall}. For the larger
matrix test remove row and column $1$ from $T$,
calling the result $B$. If $v$ is the deleted
column without its diagonal entry $d$, compute
\[
  (t-d)\det(tI-B)-v^{\mathsf T}\operatorname{adj}(tI-B)v .
\]
The determinant and adjugate coefficients use the
same recursion as for the introductory tables,
multiplying the partial adjugate by $B$ and adding
the next characteristic coefficient on its diagonal.
Thus all choices of $v,d$ use the same seven matrices.
As a separate check of \eqref{eq:cssigns} the program
also enumerates the signs. For the nonconstant modes it
uses \eqref{eq:csdisk} and the joint bound of
\cite[Lemma~7.6]{R7} with direct Frobenius
$\varphi(r)=r^2-2$ applied to $Y$. The two radical
terms are compared by checking signs before squaring.

\paragraph{The rank-forty-two data.}
The file \rankfile{checks/cubiccenter.py}{\nolinkurl{checks/cubiccenter.py}} uses
\rankfile{checks/cubicsmall.py\#L118}{\texttt{ellipsoid}} as above with the trace form on
$1,r,r^2$. For the signs at the chosen embedding
use $-446/1000<r<-445/1000$. The routine
\rankfile{checks/cubiccenter.py\#L89}{\texttt{inverse}} inverts \eqref{eq:ccweights}
in the cubic field by pairing opposite exponents.
The routine \rankfile{checks/cubiccenter.py\#L128}{\texttt{positions}} generates the labels
and \rankfile{checks/cubiccenter.py\#L56}{\texttt{coefficient}} checks \eqref{eq:ccF}.
The file \rankfile{checks/cubicdata.py}{\nolinkurl{checks/cubicdata.py}} sets out the
linear equations on $S$ in \rankfile{checks/cubicdata.py\#L96}{\texttt{equations}}.
It first tests the rank at each of the six
seventh roots other than one modulo $1009$.
After adding the equations on the complement
it solves at all six roots. Invert the Fourier
transform, subtracting the last coefficient
from each of the others to eliminate $\zeta^6$.
The centered residues are a proposed $56S$.
No lifting bound is needed since every vector
equation is then verified in $\Z[\zeta]$.
For the triple sum multiply one of the three
rows of $56S$ entrywise by $56/q_J$, and require
divisibility by $56^3$ in the resulting sum.
The \rankfile{checks/cubicdata.py}{program} compares the resulting data with
\rankfile{B2-center.json}{\nolinkurl{B2-center.json}}.

\paragraph{Two cubic triples.}
In \rankfile{checks/cubictails.py}{\nolinkurl{checks/cubictails.py}} the function \rankfile{checks/cubictails.py\#L21}{\texttt{tail}}
uses integer evaluations at the two rational codegrees.
The function \rankfile{checks/cubictails.py\#L80}{\texttt{largepair}} uses the trace form of
$W$ at the four small companions, with the three
elementary symmetric tests for $100-H_i$. For the
local logarithms, \rankfile{checks/cubictails.py\#L72}{\texttt{companion}} uses the two
bounds in \eqref{eq:ctW}, retaining only the implied
bound on $R_W$ and the trace-product test.
In \rankfile{checks/cubicdouble.py}{\nolinkurl{checks/cubicdouble.py}} the first count for
$Z$ uses $2^{22}g_Z>A_Z$ in the same unit generator
as in \rankfile{checks/cubic.py}{\nolinkurl{checks/cubic.py}}. The next count is after
the scale tests preceding \eqref{eq:cd5}. For each
of rows two and three order the nonunit columns
by decreasing maximum absolute coefficient, preserving
the order of \rankfile{checks/cubicsmall.py\#L118}{\texttt{ellipsoid}} within ties.
The signs and the choice of embedding use
$-4451/10000<r<-4450/10000$. The row of $W$ includes every choice.
In \rankfile{checks/cubicdouble.py\#L138}{\texttt{triples}} dualize
the output index after using the common multiplier $28L$.
The five columns have indices $0,4,5,6,7$.
For spectrum five, \rankfile{checks/cubicdouble.py\#L191}{\texttt{last}}
checks the dyadic match and trace pairing with both
Frobenius generators.

\paragraph{Intrinsic dimension.}
In \rankfile{checks/cubicintrinsic.py}{\nolinkurl{checks/cubicintrinsic.py}} the discriminant
is that of $X^3-uX^2+vX-n$. For rational $E$
use the trace generator of \rankfile{checks/cubic.py}{\nolinkurl{checks/cubic.py}}
with seven bits since $R_W<M\le E\le118$.
The divisor loop uses $M\mid\gcd(E,g_W)$.

\paragraph{Two effective ranges in degree three.}
In \rankfile{checks/cubicdescent.py}{\nolinkurl{checks/cubicdescent.py}}, \rankfile{checks/cubicdescent.py\#L50}{\texttt{small}}
uses the bound on $H$, and \rankfile{checks/cubicdescent.py\#L125}{\texttt{middle}} the
lower bound on $q_m$. The latter sorts the $W$-lists
by trace to apply the inequalities for $xR_W$
before the gcd. Both use \rankfile{checks/cubicdescent.py\#L10}{\texttt{pairs}} to impose
the scale and discriminant conditions. The two
resulting sets are compared exactly, including
the two integer codegrees. In the last test at
$28$, positivity of three real conjugates is tested
by their three elementary symmetric functions.

\paragraph{The scalar indicator list.}
In \rankfile{checks/cubiclarge.py}{\nolinkurl{checks/cubiclarge.py}} the test at
$j=0,\ldots,6$ squares the positive part after
subtracting $1/5000$. The local test uses
$p^{\varphi(c)/3}\not\equiv1\bmod c$ for inertness
at these four conductors. The last printed list
at seven groups the entries by their two integer
codegrees.

\paragraph{The signed columns at seven.}
In \rankfile{checks/cubiccolumns.py}{\nolinkurl{checks/cubiccolumns.py}} the two columns
of each kind are first computed independently.
The common key is the off-diagonal entry after
undoing the scaling, times $\gcd(f,g)$.
For the congruences \eqref{eq:cctrace} write
$X=\Tr E$, $Y=\Tr H$. Select an equation giving
$X\equiv s-wY\bmod m$ with $m$ maximal among
those allowing this expression. In an equation
$aX+bY\equiv c\bmod q$ substitute this value,
reducing the modulus to $\gcd(q,am)$. The resulting
congruences on $Y$ must agree on their common
moduli. For the bounds on $t,Q$ each constraint
$x^2+(k-x)^2/4\le h$ gives
$|5x-k|\le2\sqrt{5h-k^2}$. Round the right side
up in units of $10^{-7}$ with the integer square
root. Compare each lower bound on $Q$ with every
upper bound.

\paragraph{The mixed moments.}
In \rankfile{checks/cubicmixed.py}{\nolinkurl{checks/cubicmixed.py}} the function
\rankfile{checks/cubicmixed.py\#L183}{\texttt{add\_triple}} tests $rI+t'C+kV-w'G_X$
on $P,fA^-,gB^-$, identifying the two sign lists
in the last form. If the lower corner is $M$ and
the cross column is $3v$, the test for invertible
$M$ is
\[
            t't+kQ\ge w'L-r+3v^{\mathsf T}M^{-1}v .
\]
On a segment take the quadratic minimum using
the vertex clamped to the two endpoints. At singular
$M$ use any positive diagonal entry alone, also
rejecting a constant nonzero kernel component.
In \rankfile{checks/cubicordinary.py}{\nolinkurl{checks/cubicordinary.py}} splitting a range
of multipliers in half avoids testing singletons
when the whole interval has already failed.
The final interval down to reciprocal zero is
tested separately whenever necessary.

\paragraph{Two ordinary cubic triples.}
In \rankfile{checks/cubicend.py}{\nolinkurl{checks/cubicend.py}} put the odd position
first, when present. The routine \rankfile{checks/cubicend.py\#L10}{\texttt{projected}}
uses the uniform lower bounds for the sum of
squares and the Fourier mass, including the
exceptional shape at seven. The last calculation
uses \rankfile{checks/cubicmixed.py\#L29}{\texttt{ptest}} of \rankfile{checks/cubicmixed.py}{\nolinkurl{checks/cubicmixed.py}}
with the four pairs weighted by $3,3,1,1$.
It requires no subdivision of the two ordinary
triple masses.

\paragraph{Three rotations in full degree.}
In \rankfile{checks/octthird.py}{\nolinkurl{checks/octthird.py}} use the characters
of \rankfile{checks/octic.py}{\nolinkurl{checks/octic.py}}, with the least primitive
root at odd primes. On the dyadic factor use
$3\equiv-5^3\bmod32$. Test the triples in
\rankfile{checks/octthird.py\#L88}{\texttt{TESTS}} with scale $10^{12}$, rounding
upper bounds for absolute values upwards after
expanding each square in $\Q(\sqrt2)$. The
allowance $10^{-10}$ covers the two vacuum
errors. The last two entries printed give lower
bounds for $10^4z_0$ and $2^{16}\min_{i\ne0}p_i$,
rounded down.

\paragraph{A quadratic pair in the signed sextic problem.}
The loop in \rankfile{checks/sixirr.py}{\nolinkurl{checks/sixirr.py}} checks
\eqref{eq:sixevtest} in rational arithmetic. It
uses the integer part of $10^8\sqrt x$ increased
by one for the two radicals in the bound on $M$.
The other square roots disappear by squaring
nonnegative quantities.

\paragraph{Two integral columns in degree six.}
The loop in \rankfile{checks/sixrat.py}{\nolinkurl{checks/sixrat.py}} prints $d,b$,
the upper bound on $1000(t+Q)$ rounded outwards,
the number of scalar records and the grouped
column counts of Section~\ref{sec:sixrat}.
The keys are $(8,r,l)$ at $d=5,f=8$ and $(f,g)$
elsewhere. The three forms are scaled on both
axes by the respective codegrees and tested by
their principal minors.

\paragraph{The positive calculation in twenty fields.}
For \eqref{eq:sxpuweight} the \rankfile{checks/sixrat.py}{program}
\rankfile{checks/sixpositive.py}{\nolinkurl{checks/sixpositive.py}} rounds each radical
in $L$ up with denominator $10^{10}$ and uses the
exact rational $h^2$. It prints the surviving
$(r,k,a_0,c)$ at irrational codegrees, $(h_0,a_0)$
at equal codegrees before the final local tests,
and $(f,g,u,v,r,l)$ at distinct rational codegrees.
The integer column test is shared with
\rankfile{checks/sixrat.py}{\nolinkurl{checks/sixrat.py}}.

\paragraph{Two further positive sextic fields.}
For the two fields in Section~\ref{sec:sixsmall},
\rankfile{checks/sixsmall.py}{\nolinkurl{checks/sixsmall.py}} reuses the same tests
with the bounds of that section. The reported
tuples use the order of \rankfile{checks/sixpositive.py}{\nolinkurl{checks/sixpositive.py}}.

\paragraph{Five logarithms.}
For Lemma~\ref{lem:sixlogs}, \rankfile{checks/sixlogs.py}{\nolinkurl{checks/sixlogs.py}}
uses the unit coordinates in \rankfile{checks/sextic_units.py}{\nolinkurl{checks/sextic_units.py}}
and the interval logarithm of \rankfile{checks/octic_units.py}{\nolinkurl{checks/octic_units.py}}.
The numerator precision parameter is $800$. Inversion
of the first five rows uses rationals. The lattice
basis routine is shared with \rankfile{checks/quartic_field.py}{\nolinkurl{checks/quartic_field.py}}.
The reported integer is the binary length of
the integer part of the least squared length
after Gram--Schmidt orthogonalization.

\paragraph{Conductors five and nine.}
The rational test \rankfile{checks/six59.py}{\nolinkurl{checks/six59.py}} uses
the same two column routines, with the additional
square exclusion at three. It checks the lower
bounds in Section~\ref{sec:six59} before printing
the counts for distinct integers.
The irrational test \rankfile{checks/sixmode.py}{\nolinkurl{checks/sixmode.py}}
verifies the pointwise quadratic inequality of
Section~\ref{sec:sixmode} and prints the remaining
rows with the last column rounded down. It works
with $\epsilon/\sqrt d,\delta/\sqrt d$ and
uses upper bounds for square roots as in
\rankfile{checks/sixpositive.py}{\nolinkurl{checks/sixpositive.py}}.

\paragraph{Discriminant twenty-one in degree six.}
The same two-column test is used in
\rankfile{checks/six21.py}{\nolinkurl{checks/six21.py}}. The rational arithmetic
includes the vertex test and a lower bound
with \eqref{eq:sx21gain} for each row.

\paragraph{The third rotation at conductor thirteen.}
The calculation in \rankfile{checks/sixthirdfree.py}{\nolinkurl{checks/sixthirdfree.py}}
uses the irrational test of
\rankfile{checks/sixmode.py}{\nolinkurl{checks/sixmode.py}} with the additional
divisibility conditions of
Section~\ref{sec:sixthirdfree}. It verifies
all eight columns of the three displayed rows.

\paragraph{The common sixteen.}
In \rankfile{checks/sixdygrid.py}{\nolinkurl{checks/sixdygrid.py}} the square of
each modulus in Section~\ref{sec:sixdygrid}
uses twice the real parts of the phases at
two and three and of their quotient. These are
integers. The only rounding is the upper
square root from \rankfile{checks/sixpositive.py}{\nolinkurl{checks/sixpositive.py}}
and the final upper rounding to thousandths.

\paragraph{The triples at seven.}
The file \rankfile{checks/sixjoint.py}{\nolinkurl{checks/sixjoint.py}} evaluates
\eqref{eq:sxmovcost}--\eqref{eq:sxjointM}.
Complex entries in the costs are stored in
the basis $1,\sqrt{-3}$, using an upper
or lower bound for $\sqrt5$ in a cross term
according to its sign. All square roots are
enclosed by integer squares on the grid of
step $10^{-10}$. The finite search calls the
same function \rankfile{checks/sixmode.py\#L46}{\texttt{columns}} as
\rankfile{checks/sixmode.py}{\nolinkurl{checks/sixmode.py}}, with the new gap
bound and the restrictions at three and five.

\paragraph{The seven second signs.}
For \eqref{eq:octdual}, the six relevant profiles
have all phases among fourth roots of unity.
In \rankfile{checks/octenergy.py}{\nolinkurl{checks/octenergy.py}} the two multipliers
therefore have rational real and imaginary parts.
We take the maximum of squared costs before the
single upper rounding for each character and
use lower endpoints for square roots subtracted
in the upper bound \eqref{eq:octpure}.

\paragraph{Even parts of the seven subfactors.}
The \rankfile{evenparts/match_subfactors.py}{comparison program}
reads the four character displays in Section~\ref{sec:sfmatch}.
It uses power-basis coordinates for each Galois orbit and
the four matrix entries for the two-dimensional representation.
Inverting the resulting rational matrix on products gives all
$4{,}096$ coefficients. The program \rankfile{evenparts/comparisons.txt}{compares them} with the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/rank8-subfactors/verification/fusion.json}{tables} of \cite[Appendix~A]{SF}
and checks the generating words and determinants.

\paragraph{Fibonacci and semion.}
For No.~103 run
\rankfile{checks/he40.py}{\texttt{python3 -B checks/replay.py he40}}.
The \rankfile{checks/he40.json}{input} consists of the six
exponents for $U$, the $733$ entries of $V$ and three
metric parameters. The \rankfile{checks/he40.py}{driver} forms
the two paths and checks the size bounds of
Theorem~\ref{thm:heforty}. The
\rankfile{checks/he40.cc}{integer matrix calculation} checks
the identities in all $64$ specializations at each prime.

\paragraph{The quaternion ring and Nos.~127 and~131.}
The calculation in \rankfile{checks/qdata.gp}{\nolinkurl{checks/qdata.gp}} verifies
\eqref{eq:q20transport}, $S^2=I$, the modular relation,
the integral Verlinde matrices and the second indicators
over $\Q(\zeta_{96})$. The wrapper
\rankfile{checks/qdata.py}{\nolinkurl{checks/qdata.py}} checks the two minors and
compares the data with \rankfile{A1-centralizer.json}{\nolinkurl{A1-centralizer.json}}.
Theorem~\ref{thm:quaternionconstruction} realizes these data.
The two lists \eqref{eq:a2modules} and \eqref{eq:a3modules}
can be checked separately by \rankfile{checks/qmodules.py}{\nolinkurl{checks/qmodules.py}}.

\paragraph{The common modular matrix in rank thirty-six.}
The entries \rankfile{checks/rotdata.gp\#L11}{\texttt{codes}} in \rankfile{checks/rotdata.gp}{\nolinkurl{checks/rotdata.gp}}
are indices, with signs, into the short table
\rankfile{checks/rotdata.gp\#L12}{\texttt{coeff}}. The latter gives coefficients of
$120P$ in $1,\sqrt2,\sqrt5,\sqrt{10}$. Only
one row per repeated pair need be specified.
The \rankfile{checks/rotdata.gp}{program} verifies the spanning argument
\eqref{eq:rotprolong} before adding the ten
differences, and performs all algebraic operations
in $\Q(\zeta_{120})$. The wrapper
\rankfile{checks/rotdata.py}{\nolinkurl{checks/rotdata.py}} compares the result with
\rankfile{A23-centralizer.json}{\nolinkurl{A23-centralizer.json}} and checks the two
restriction homomorphisms directly in the bases of
\rankfile{rank8-rings.json}{\nolinkurl{rank8-rings.json}}.

\paragraph{Spherical descent in quadratic degree.}
The file \rankfile{checks/sphgold.py}{\nolinkurl{checks/sphgold.py}} uses the same
pair arithmetic as \rankfile{checks/golden.py}{\nolinkurl{checks/golden.py}}.
The test \rankfile{checks/sphgold.py\#L81}{\texttt{large}} bounds the two static
codegrees independently of the two large indices.
In \rankfile{checks/sphgold.py\#L119}{\texttt{small}} the last codegree is obtained
by the reciprocal sum. The separate loop
\rankfile{checks/sphgold.py\#L199}{\texttt{fourth}} omits both static labels, with
$E$ rational. All comparisons with $2000$ can be
made in the integral basis $1,\phi$.

\paragraph{Three pairs at discriminant eight.}
In \rankfile{checks/pueight.py}{\nolinkurl{checks/pueight.py}} the functions
\rankfile{checks/pueight.py\#L162}{\texttt{limit}}, \rankfile{checks/pueight.py\#L545}{\texttt{ginfty}} test the two
unbounded ranges. The function \rankfile{checks/pueight.py\#L281}{\texttt{prog}}
intersects exponent progressions by the Chinese
remainder theorem. Only the height from
Lemma~\ref{lem:puplane} truncates these progressions
in the last range. The function \rankfile{checks/pueight.py\#L414}{\texttt{dims}}
uses the two sums of squares and the remaining inner
product. The function
\rankfile{checks/pueight.py\#L640}{\texttt{local\_end}}
checks the table of $72$ lists and the indicator
restrictions on its last three columns. It also
tests residues on the individual lists and the
orthogonal rows at $k_D=1008$.

As a separate verification, complete the dimension
plane by orthogonal rows. At a quartic field the
initial entry for the rational part of the relative
trace in \rankfile{checks/pueight.py\#L483}{\texttt{lookupfull}}
is two. Of $398$ choices, six have a real quartic
field with $H=I=8(2+\sqrt2)$. The different divides
$H$ by Proposition~\ref{li:conductor}, so the field is
$\Q(\zeta_{16})^+$ by cyclotomicity and cyclicity
of the real Galois group at two-power conductor.
Its integers have relative basis $1,\sqrt{2+\sqrt2}$
over $\Z[\sqrt2]$. Thus the relative trace is even,
which \rankfile{checks/pueight.py\#L622-L626}{fails in all six cases}.
For each of the other $392$ choices
\rankfile{checks/pueight.py\#L523}{\texttt{cube}}
finds a nonintegral unit coefficient in the cube
of the first nonidentity basis element.

\paragraph{Two static codegrees over the golden field.}
The calculation in \rankfile{checks/pularge.py}{\nolinkurl{checks/pularge.py}} uses
\rankfile{checks/pularge.py\#L100}{\texttt{cases}} for one large supplementary pair,
\rankfile{checks/pularge.py\#L113}{\texttt{pairgen}} and \rankfile{checks/pularge.py\#L145}{\texttt{ff4}} for two small pairs.
The two indicator passes use $G=2000,10^6$.
The signed rows in \rankfile{checks/pularge.py\#L50}{\texttt{fl}} are ordered by
their column prefixes. The function \rankfile{checks/pularge.py\#L295}{\texttt{proximity}}
uses rational numbers throughout the separation
test, including the approximation of the positive
unit with its error allowance. The final divisibility
test \rankfile{checks/pularge.py\#L285}{\texttt{tlarge}} uses integer remainders.

\paragraph{A large moving pair.}
The calculation in \rankfile{checks/pumoving.py}{\nolinkurl{checks/pumoving.py}}
uses \rankfile{checks/pumoving.py\#L42}{\texttt{scalar}} for the table in
Section~\ref{sec:pumoving}. Only the indicators
at the smaller moving pair and the static
positions are enumerated. The bounds at the
other two pairs are inequalities in the sum
of their masses. The function \rankfile{checks/pumoving.py\#L80}{\texttt{bound3}}
checks the small Lucas quotients. The function
\rankfile{checks/pumoving.py\#L145}{\texttt{five\_cutoff}}
enumerates the divisors in \eqref{eq:pu5bounds}
for Lemma~\ref{lem:pufive} and tests the $95$
tuples against \eqref{eq:pu5tau}.

\paragraph{Three moving pairs over the golden field.}
In \rankfile{checks/pufinal.py}{\nolinkurl{checks/pufinal.py}} the functions
\rankfile{checks/pufinal.py\#L74}{\texttt{low}} and \rankfile{checks/pufinal.py\#L41}{\texttt{middle}} generate the
two parameter ranges. The index test
\rankfile{checks/pularge.py\#L234}{\texttt{nset}} is shared with \rankfile{checks/pularge.py}{\nolinkurl{checks/pularge.py}}.
The function \rankfile{checks/pufinal.py\#L257}{\texttt{indicators}} solves the
variance equation by rational square roots.
The two frame calculations \rankfile{checks/pufinal.py\#L171}{\texttt{dimlists}}
and \rankfile{checks/pufinal.py\#L346}{\texttt{frames}} use the three Gram sums
and the successive orthogonality equations
respectively. The last test \rankfile{checks/pufinal.py\#L391}{\texttt{cubic}}
computes the unit coefficient by field traces.

\paragraph{Two fours with separated dimension characters.}
In \rankfile{checks/puseparated.py}{\nolinkurl{checks/puseparated.py}} the functions
\rankfile{checks/puseparated.py\#L12}{\texttt{shapes}} and \rankfile{checks/puseparated.py\#L134}{\texttt{placed}} check the dyadic
placements before and after the scalar calculation
of \rankfile{checks/puseparated.py\#L96}{\texttt{spectra}}. The shared subroutines in
\rankfile{checks/puquadratic.py}{\nolinkurl{checks/puquadratic.py}} store an integer
$(a+b\sqrt c)/2$ of a quadratic field by $(a,b)$.
They enumerate dimensions by \eqref{eq:pusepdim}
and solve the two integral orthogonality equations
for small static rows. The function \rankfile{checks/puseparated.py\#L198}{\texttt{move}}
uses direct unit recurrences for the supplementary pair.

\paragraph{Two fours with common dimension residue.}
In \rankfile{checks/pucommon.py}{\nolinkurl{checks/pucommon.py}} the exterior enumeration
\rankfile{checks/pucommon.py\#L54}{\texttt{outside}} uses Gram matrices of order four.
The functions \rankfile{checks/pucommon.py\#L186}{\texttt{static}}, \rankfile{checks/pucommon.py\#L236}{\texttt{large}} and
\rankfile{checks/pucommon.py\#L310}{\texttt{moving}} perform the scale and projection
tests in Section~\ref{sec:pucommon}. The function
\rankfile{checks/pucommon.py\#L392}{\texttt{finish}} uses only two cubic coefficients
before the final vanishing multiplicity test.

\paragraph{Large quadratic discriminants.}
The shared calculations in \rankfile{checks/pustatic.py}{\nolinkurl{checks/pustatic.py}}
solve the orthogonal row problem and match the
valuation-one local factors at odd primes.
The two functions \rankfile{checks/puhigh.py\#L21}{\texttt{moving}}, \rankfile{checks/puhigh.py\#L104}{\texttt{symbolic}}
in \rankfile{checks/puhigh.py}{\nolinkurl{checks/puhigh.py}} give the short lists in
Section~\ref{sec:puhigh}. In
\rankfile{checks/pufinite.py}{\nolinkurl{checks/pufinite.py}} the functions
\rankfile{checks/pufinite.py\#L49}{\texttt{spectra}}, \rankfile{checks/pufinite.py\#L95}{\texttt{progression}} and
\rankfile{checks/pufinite.py\#L107}{\texttt{positions}} reconstruct the field, unit
and possible simple dimensions. Only after these
steps do \rankfile{checks/pufinite.py\#L172}{\texttt{frames}} and \rankfile{checks/pufinite.py\#L184}{\texttt{complete}}
construct the remaining orthogonal rows.

\paragraph{Four static positions.}
The functions \rankfile{checks/pumidmove.py\#L82}{\texttt{large}}, \rankfile{checks/pumidmove.py\#L109}{\texttt{scales}} and
\rankfile{checks/pumidmove.py\#L138}{\texttt{spectra}} in \rankfile{checks/pumidmove.py}{\nolinkurl{checks/pumidmove.py}}
use the two difference estimates at the vacuum
and the first four trace congruences. They
reuse the dimension calculations above.

\paragraph{A symbolic last length.}
In \rankfile{checks/pumidsymbol.py}{\nolinkurl{checks/pumidsymbol.py}} the same
\rankfile{checks/pumidsymbol.py\#L31}{\texttt{coarse}} estimates apply to four and
five fixed rows. The latter tests can be
applied once with the fifth indicator omitted
by Cauchy--Schwarz to shorten the calculation.
The functions \rankfile{checks/pumidproduct.py\#L24}{\texttt{coordinates}} and
\rankfile{checks/pumidproduct.py\#L62}{\texttt{excess}} in \rankfile{checks/pumidproduct.py}{\nolinkurl{checks/pumidproduct.py}}
give the rational slice and the common-divisor
bound. The function \rankfile{checks/pumidproduct.py\#L138}{\texttt{divisors}} stops
trial division at the largest possible divisor
needed in the unit calculation.

\paragraph{Equal-length traces.}
The loop in \rankfile{checks/pumidfinite.py}{\nolinkurl{checks/pumidfinite.py}} uses
\rankfile{checks/pumidfinite.py\#L126}{\texttt{trace\_frames}} before splitting any
orbit. In \rankfile{checks/pumidrows.py}{\nolinkurl{checks/pumidrows.py}} the
indicator is included in the labels for taking
column representatives at the splitting step.
For the cubic orbit at nine, the calculation
in \rankfile{checks/thirteenrows.py}{\nolinkurl{checks/thirteenrows.py}} takes the trace
of $r^3$ as $-3$ and the mixed traces of
$r^2(r^2-2)$ and $r(r^2-2)^2$ as $6,-3$.
The \rankfile{checks/thirteenrows.py}{same program} reconstructs all four products
in \eqref{eq:pumid13} from the character rows.

\paragraph{Rank twenty-six.}
The three choices with marked induction in
Theorem~\ref{thm:thirteendata} are recorded in
\rankfile{Q24-center.json}{\nolinkurl{Q24-center.json}}. The file
\rankfile{checks/thirteendata.gp}{\nolinkurl{checks/thirteendata.gp}} uses a primitive
$156$-th root of unity and stores $468S$ on the
power basis. It checks the modular relations,
second indicators, nonnegative integral Verlinde
coefficients and restriction matrices.
The \rankfile{checks/thirteendata.py}{Python companion}
checks multiplicativity for Q2 and Q4 in each case.
For $L_0$ it also verifies the restriction to
$\mathcal Q_{17,\mathrm N}$ in the common ordering. It also checks
Vafa's relation on every unordered quadruple
including repetitions, with four incoming
labels. In all three cases the maximum
multiplicity is $100$ and the sum of the
structure constants is $441578$. These are
consistency checks only.

\paragraph{The common center.}
The \rankfile{evenparts/run_tube.py}{driver} runs the
\rankfile{evenparts/q4tube.gp}{tube calculation} in the sector-zero bases
of \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/rank8-subfactors/verification/q4.gp}{the connection}.
Replacing $(p,z,\omega)$ by $(1000081,372246,416193)$ and the
auxiliary spectrum by $(287576,334119,603031)$ gives the same
block of $9S$. The \rankfile{evenparts/center_graphs.py}{graph calculation}
uses \eqref{eq:sfres} and \eqref{eq:sfgram} for both free Gram
matrices and both pairs of internal ends. The three restrictions
in \rankfile{rank26.json}{\nolinkurl{rank26.json}} are checked
in a single ordering by
\rankfile{checks/thirteendata.py}{\nolinkurl{checks/thirteendata.py}}.

\paragraph{Discriminant twelve with a supplementary moving pair.}
In \rankfile{checks/pudozen.py}{\nolinkurl{checks/pudozen.py}}, the calculation
\rankfile{checks/pudozen.py\#L31}{\texttt{short\_rows}} uses the orthogonal rows
$b,r-b$ to place the supplementary pair up
to signed permutation. The procedure
\rankfile{checks/pudozen.py\#L132}{\texttt{unit\_test}} makes the cutoff on $H$
effective and uses the unit recurrence from
\rankfile{checks/pumidmove.py}{\nolinkurl{checks/pumidmove.py}}. As a separate check of the cubic congruence,
\rankfile{checks/pudozen.py\#L216}{\texttt{small}} computes unit coefficients
on unordered triples by the inverse character
table. It excludes all $128+128+176$ frames for
the two spectra with twelves.

For six rational codegrees the program
\rankfile{checks/pudozenstatic.py}{\nolinkurl{checks/pudozenstatic.py}} uses the tests of
Sections~\ref{sec:pumidsymbol}--\ref{sec:pumidfinite}.
It verifies the bounds for each of the three
remaining planes and completes the calculation
by testing the idempotent equations on a single
symmetric matrix of fusion coefficients.

\paragraph{Six rational codegrees at discriminant eight.}
The calculation \rankfile{checks/pusilverstatic.py}{\nolinkurl{checks/pusilverstatic.py}}
uses the denominator of the sum of the signed
vacuum entries to reduce the possible prefixes.
It verifies the product bounds and uses the
trace splitting procedure with the resulting
finite ranges.

The calculation \rankfile{checks/pusilverlong.py}{\nolinkurl{checks/pusilverlong.py}}
handles four rational codegrees at discriminant
eight when a five occurs or the last length is
at least $21000$. At a four of evaluation two
the program reports each $(f,m,a)$ once, giving
priority to the exterior test. The additional
possibility at $(4,7,9)$ follows directly from
$k=2/(s_0-1/4)$. The five-row part uses the
same common factors as Section~\ref{sec:pumidproduct}.

The finite version in \rankfile{checks/pusilverbound.py}{\nolinkurl{checks/pusilverbound.py}}
uses the optional finite bounds of
\rankfile{checks/threefixed.py}{\nolinkurl{checks/threefixed.py}}, \rankfile{checks/silvercolumns.py}{\nolinkurl{checks/silvercolumns.py}}
and \rankfile{checks/silverpower.py}{\nolinkurl{checks/silverpower.py}}. It checks equality in
the sum projection separately for all integral
splittings at repeated lengths. The estimates
are rounded outwards in rational arithmetic.

The calculation in \rankfile{checks/pusilverend.py}{\nolinkurl{checks/pusilverend.py}}
combines the plane and static character routines.
The five explicit sets of character rows are
also given in \rankfile{checks/pusilverend.py\#L315}{\texttt{silver\_record}}. The program
compares the complete tensors from those rows
with the distinct ones obtained in the search.
It lists the surviving signs, reporting the first
parity obstruction when one occurs.

\paragraph{The fifth length over the golden field.}
The interval test in \rankfile{checks/goldenprefix.py}{\nolinkurl{checks/goldenprefix.py}}
uses $2\sqrt5$ between $4.472135954$ and $4.472135956$.
The two signs of $1/\sqrt5$ are enclosed to
$10^{-10}$. The total error $10^{-9}$ in the test
of \eqref{eq:goldratios} includes both tails.

\paragraph{The last length over the golden field.}
In \rankfile{checks/goldenlast.py}{\nolinkurl{checks/goldenlast.py}}, \rankfile{checks/goldenlast.py\#L212}{\texttt{collect}}
uses integer scales $\operatorname{lcm}_f(fm_f)$
and its square on each prefix, with $m_f$ the
multiplicity. The function \rankfile{checks/goldenlast.py\#L324}{\texttt{getframes}}
includes the lattice test on the image of the
five rows. For the quadratic field of signed
discriminant $d$ its second basis element $b$
satisfies $b^2=\lfloor d/4\rfloor+(d\bmod4)b$.
The final product bounds and divisibility tests
call \rankfile{checks/pumidproduct.py}{\nolinkurl{checks/pumidproduct.py}}.

\paragraph{The bounded lengths over the golden field.}
The routine \rankfile{checks/goldenfinite.py\#L17}{\texttt{prefixes}} in
\rankfile{checks/goldenfinite.py}{\nolinkurl{checks/goldenfinite.py}} uses $.44722$ and
$4.47214$ as upper bounds for $1/\sqrt5$ and
$2\sqrt5$. The set \rankfile{checks/goldenfinite.py\#L44}{\texttt{allowed}} for $f$
contains the indices for which $f\mid T_n-2$,
up to the common bound in \rankfile{checks/pumidfinite.py\#L35}{\texttt{heights}}.
The intersection is taken before looping over
the possible last lengths. The \rankfile{checks/goldenfinite.py}{program} asserts
the common bound separately on each prefix.

\paragraph{A third and a fourth length.}
For Theorem~\ref{thm:goldenhead} the file
\rankfile{checks/goldenhead.py}{\nolinkurl{checks/goldenhead.py}} uses
\rankfile{checks/golden.py}{\nolinkurl{checks/golden.py}} for moving pairs.
Its upper square roots are within $10^{-14}$.
The test for \eqref{eq:goldenheadsplit} permits
an extra $10^{-12}$ for the factor $1/\sqrt5$.

\paragraph{The last rational length at five.}
For Theorem~\ref{thm:goldenproduct}
\rankfile{checks/goldenframes.py}{\nolinkurl{checks/goldenframes.py}} indexes the possible
supplements by intervals of width $1/100$ in $x$
and $1/40$ in $q$. It retains every intersecting
interval before testing the rational inequalities.
After the dyadic grouping the \rankfile{checks/goldenframes.py}{script} tests common
indicator vectors and the column lattice as for
Theorem~\ref{thm:goldenlast}.
The file \rankfile{checks/goldenproduct.py}{\nolinkurl{checks/goldenproduct.py}} computes
the squares of the product constants exactly.
It gives possible prime divisors of the Fibonacci
and Lucas numbers in the stated range. The check
proves primality with \rankfile{checks/goldenproduct.py\#L79}{\texttt{isprime}} in PARI/GP
and verifies the final cofactor one by division.
It then enumerates the divisors without
factoring the much larger values of $D$.

\paragraph{The first restriction on two large pairs at five.}
The common list in \rankfile{checks/goldenwindow.py}{\nolinkurl{checks/goldenwindow.py}}
uses the fields from \rankfile{checks/goldstatic.py}{\nolinkurl{checks/goldstatic.py}}.
For Theorem~\ref{thm:goldenfivebound} the file
\rankfile{checks/goldenfivebound.py}{\nolinkurl{checks/goldenfivebound.py}} uses the enclosure
for sums of ratios in \rankfile{checks/goldenprefix.py}{\nolinkurl{checks/goldenprefix.py}}.
At $h\le79$ replacing $\sqrt5$ in the center
by its upper rational bound to $10^{-14}$ costs
less than $10^{-10}$, as the relative change in
$\phi^{-h}$ is less than $10^{-12}$.
At $n\le72$ the primes are verified by the
same method as in \rankfile{checks/goldenproduct.py}{\nolinkurl{checks/goldenproduct.py}}.

\paragraph{The complementary lists at five.}
For Theorem~\ref{thm:goldenplain}
\rankfile{checks/goldenplain.py}{\nolinkurl{checks/goldenplain.py}} uses
\rankfile{checks/goldcolumns.py}{\nolinkurl{checks/goldcolumns.py}} in finite mode,
with both positive errors in the projection
and all possible equalities retained. It checks
the entries specified in the proof on the full
set of $79$ records and uses rational upper
bounds on square roots in the final inequality.

\paragraph{The last four lengths at discriminant five.}
The file \rankfile{checks/goldenranges.py}{\nolinkurl{checks/goldenranges.py}} reuses the
prefix estimates with two smaller thresholds.
In \rankfile{checks/goldenspectrum.py}{\nolinkurl{checks/goldenspectrum.py}} the divisors
of $C_n$ are indexed once for all length lists.
Their prime factors are verified by the same
GP primality test as in
\rankfile{checks/goldenproduct.py}{\nolinkurl{checks/goldenproduct.py}}. The file
\rankfile{checks/goldenend.py}{\nolinkurl{checks/goldenend.py}} uses the two planes
to recover the products, identifying repetitions
by permutations within the equal dimensions.

As an independent check, the three short loops of
\rankfile{checks/threeexact.py}{\nolinkurl{checks/threeexact.py}}
use the integral traces, the two coordinates of
$(-2-\sqrt3)^j$, and divisors of $E/3$, respectively.
They recover the single split case, the six
rational signed dimensions before imposing $4\mid L$
and $L\ge16$, and the sole remaining signed spectrum in
Theorem~\ref{thm:threeexact}.

For Theorem~\ref{thm:signedhigh},
\rankfile{checks/signedhigh.py}{\nolinkurl{checks/signedhigh.py}} first applies the two
bounds on total mass, then the determinant test
on the static lengths. The remaining loop at
discriminant $24$ eliminates the scale by the
reciprocal sum before applying the mixed projection.

The lower-bound calculation and the divisor loops
in \rankfile{checks/signedone.py}{\nolinkurl{checks/signedone.py}} implement
Theorem~\ref{thm:signedone}. At a unit trace $T_i$
the multiplier clears the divisibility of
$B_i C_i$ times that multiplier, and of $B_i$
times its square, by $c$. The last square-root
inequalities use outward rounding at $10^{-9}$.

\paragraph{Three supplementary signed pairs at twelve.}
The mass bounds and the two indicator calculations in
Section~\ref{sec:signed12four} are implemented in
\rankfile{checks/signed12four.py}{\nolinkurl{checks/signed12four.py}}. The square roots in
the error terms are rounded up using integer square
roots. The helper \rankfile{checks/signedsmall.py}{\nolinkurl{checks/signedsmall.py}} lists
the two remaining scales and joins the ordinary
and signed codegree lists by the reciprocal sums,
the cost of the vacuum differences and the parity
of the unit coefficients of $W+W^{-1}-2$.

\paragraph{One supplementary signed pair at twelve.}
The effective bound and the two-pair divisibilities of
Section~\ref{sec:signed12one} are in
\rankfile{checks/signed12one.py}{\nolinkurl{checks/signed12one.py}}. The integral
class tests in \rankfile{checks/signed12join.py}{\nolinkurl{checks/signed12join.py}}
give the eight spectra excluded by congruences.
As an independent check,
\rankfile{checks/signed12frame.py}{\nolinkurl{checks/signed12frame.py}}
reconstructs the signed character tables from this list.
For $E=a+b\sqrt3$ take $p+v\sqrt3$ with nonzero
entries dividing $E$, $p_0=1$, $v_0=0$, $p^2=a/2$,
$v^2=a/6$, $p\cdot v=b/2$, up to signs and permutations
off the unit. Complete by orthogonal static rows with
the prescribed fields, lengths and unit entry one.
For the remaining projector $G$, writing $J=r+b_0\sqrt3$,
$\chi_J=P+H\sqrt3$, the sum of the two row projectors
gives
\[
   H_iH_j=\frac{N(J)}{12}
                   (G_{00}G_{ij}-G_{0i}G_{0j}),\qquad
   2r P_i=N(J)G_{0i}+6b_0 H_i .
\]
At codegree $100$ choose $P,H$ first and recover the
last static row from its projector. There are $28$
completions, all at $E=60$. Each has a nonintegral
$\sum_\chi\chi_i\chi_j\chi_l/f_\chi$ for some $i,j,l$.

\paragraph{Two supplementary pairs at twelve.}
The six indicator choices at small $t$ in
Proposition~\ref{prop:12tiny} are obtained in
\rankfile{checks/signed12tiny.py}{\nolinkurl{checks/signed12tiny.py}}, with all square
roots rounded upwards to a multiple of $10^{-9}$
in upper bounds.

The stronger bound of Proposition~\ref{prop:12mid}
is checked by \rankfile{checks/signed12middle.py}{\nolinkurl{checks/signed12middle.py}},
using the same arithmetic and the scale procedure
of \rankfile{checks/signedsmall.py}{\nolinkurl{checks/signedsmall.py}}.

At larger mass, \rankfile{checks/signed12direct.py}{\nolinkurl{checks/signed12direct.py}}
gives the prescribed-scale test. The files
\rankfile{checks/signed12short.py}{\nolinkurl{checks/signed12short.py}} and
\rankfile{checks/signed12long.py}{\nolinkurl{checks/signed12long.py}} exclude
$k>100000$ in Theorem~\ref{thm:12scale}.
Finally \rankfile{checks/signed12end.py}{\nolinkurl{checks/signed12end.py}} compares
the two orders and lists the three conductor profiles
in Theorem~\ref{thm:12end}. In both discriminants the
mass of each dyadic block must have odd denominator.
The checks include the test case of two sixes, of
integral mass $1/3$ at two, while neither singleton
is integral there.

\paragraph{Four pairs at eight.}
In Proposition~\ref{prop:silverfourlow} the files
\rankfile{checks/silverfourlow.py}{\nolinkurl{checks/silverfourlow.py}} and
\rankfile{checks/silverfourmid.py}{\nolinkurl{checks/silverfourmid.py}} implement the
two thresholds, sharing the integral row tests
of \rankfile{checks/silverdata.py}{\nolinkurl{checks/silverdata.py}}.

The files \rankfile{checks/silverfourlarge.py}{\nolinkurl{checks/silverfourlarge.py}}
and \rankfile{checks/silverfourend.py}{\nolinkurl{checks/silverfourend.py}} treat,
respectively, the unbounded range and the finite
comparison of both orders for
Theorem~\ref{thm:silverfourend}. The checks for
the larger mass threshold and the unbounded range
also verify that the last spectra excluded by norm
or conductor have no ordinary completion. For each
indicator inequality the finite comparison first charges the
minimum contributions of the other three pairs.
It indexes the longest list by the scaled unit
coefficient and the Parseval congruence and tests
each completion with the full ordinary energy.

\paragraph{One supplementary pair at eight.}
The static lists, primitive parts and final dyadic
estimates for Proposition~\ref{prop:silveronelow}
are computed by \rankfile{checks/silveronelow.py}{\nolinkurl{checks/silveronelow.py}}.

The exceptional lengths in
Proposition~\ref{prop:silveronelong} are bounded
in \rankfile{checks/silveronelong.py}{\nolinkurl{checks/silveronelong.py}}. For
Theorem~\ref{thm:silverone} the file
\rankfile{checks/silverone.py}{\nolinkurl{checks/silverone.py}} calls
\rankfile{checks/silveronejoin.py}{\nolinkurl{checks/silveronejoin.py}} for the integral
classes. The function \rankfile{checks/silverone.py\#L192}{\texttt{local\_obstructions}}
checks the seventeen spectra before testing any
moving indicator, including the ordinary lists
used in the proof. As a further check the program
also computes the indicators and uses
\rankfile{checks/silveroneframe.py}{\nolinkurl{checks/silveroneframe.py}}
to reconstruct character rows on the resulting
shorter list.

\paragraph{Two supplementary pairs at eight.}
The calculation of \rankfile{checks/silvertwotiny.py}{\nolinkurl{checks/silvertwotiny.py}}
bounds the ordinary energy and the short signed
pair in Proposition~\ref{prop:silvertwotiny}.

For Proposition~\ref{prop:silvertwoend},
\rankfile{checks/silvertwoend.py}{\nolinkurl{checks/silvertwoend.py}} runs the spectral
and character tests of \rankfile{checks/silvertwodirect.py}{\nolinkurl{checks/silvertwodirect.py}},
\rankfile{checks/silvertwojoin.py}{\nolinkurl{checks/silvertwojoin.py}} and
\rankfile{checks/silvertwoxz.py}{\nolinkurl{checks/silvertwoxz.py}}.
The function \rankfile{checks/silvertwoend.py\#L18}{\texttt{local\_obstructions}} verifies the
sixteen signed spectra and their $58$ ordinary completions
before testing the moving indicators. As an additional
check, the program applies both difference projections,
Parseval and the unit coefficients of $X^a(X^\sigma)^b Z^d W^r$
for $0\le a,r\le2$, $0\le b\le1$, $1\le d\le3$.
This leaves ten signed spectra.

The files \rankfile{checks/silvertwolarge.py}{\nolinkurl{checks/silvertwolarge.py}} and
\rankfile{checks/silvertwomid.py}{\nolinkurl{checks/silvertwomid.py}} implement the
short pair bound and the three multiplier intervals
of Theorem~\ref{thm:silvertwomid}.

The ordinary threshold is verified in
\rankfile{checks/silvertwoordinary.py}{\nolinkurl{checks/silvertwoordinary.py}}. For
Theorem~\ref{thm:silvertwoequal} the file
\rankfile{checks/silvertwoequal.py}{\nolinkurl{checks/silvertwoequal.py}} uses the static
lists and the common bound at $r=3/20$ in
\rankfile{checks/silvergap.py}{\nolinkurl{checks/silvergap.py}} with the
finite error bounds.

\paragraph{Two further bounds at discriminant eight.}
\rankfile{checks/silvertwoweight.py}{\nolinkurl{checks/silvertwoweight.py}} tests the repeated
static length and the small supplementary mass
of Section~\ref{sec:silvertwoweight}. In the last
test the program allows $x\le .723+1/5000$.
Of the $19$ outputs, five have $(f,g)=(4,36)$,
already excluded by $x<13/18$. The other $14$
all have a positive four.
\rankfile{checks/silvertwoshort.py}{\nolinkurl{checks/silvertwoshort.py}} enumerates the two
divisor lists of Theorem~\ref{thm:silvertwoshort},
separating the possibility of nonrational eigenvalues
of $X$ at the two static positions. It also checks
the exclusion of the four joint records by moments
and scalar bounds independently of the prime $29$. It uses
\rankfile{checks/silvertwojoin.py}{\nolinkurl{checks/silvertwojoin.py}} also before ordinary
completion, with the lower bound $\delta_D^2$ for
the ordinary sum.

\paragraph{The positive four at finite scale.}
\rankfile{checks/silvertwopos.py}{\nolinkurl{checks/silvertwopos.py}} gives the quadratic
minima for the five choices of $(r,\lambda)$
and both ordinary lists used in
Theorem~\ref{thm:silvertwopos}. The function
\rankfile{checks/silvertwopos.py\#L11}{\texttt{feasible}} uses \rankfile{checks/silverfour.py\#L6}{\texttt{minimum}}
to recover the quadratic from six evaluations.
For the ordinary lists it uses the same
primitive divisibility and prescribed scale
checks as Section~\ref{sec:silvertwoordinary}.

\paragraph{Quadratic orbits and the ordinary energy.}
\rankfile{checks/silvertworepeat.py}{\nolinkurl{checks/silvertworepeat.py}} tests the grouped
pair of Proposition~\ref{prop:silvertworepeat}.
\rankfile{checks/silvertwoprice.py}{\nolinkurl{checks/silvertwoprice.py}} gives the column
table and low energy calculations of
Theorem~\ref{thm:silvertwoprice}.

\paragraph{The static list at eight.}
\rankfile{checks/silvertwostatic.py}{\nolinkurl{checks/silvertwostatic.py}} computes the three
groups of Lemma~\ref{lem:silvertwostatic} and the
table of Theorem~\ref{thm:silvertwoodd}.
\rankfile{checks/silvertwoodd.py}{\nolinkurl{checks/silvertwoodd.py}} checks the odd
four-column possibilities and the four ordinary
lists of its proof.

\rankfile{checks/silvertwomass.py}{\nolinkurl{checks/silvertwomass.py}} checks the three-pair
ordinary lists of Proposition~\ref{prop:silvertwomass}
and the prescribed scales that they permit.

\rankfile{checks/silvertwogcd.py}{\nolinkurl{checks/silvertwogcd.py}} checks
Theorem~\ref{thm:silvertwogcd}. The fixed list of
trial factors speeds up divisor generation. Each
is checked for primality by division and any
residual factor is factored separately.

\rankfile{checks/silvertwoeights.py}{\nolinkurl{checks/silvertwoeights.py}} gives the ordinary
triples at a four and the tests at indices two
through four for Theorem~\ref{thm:silvertwoeights}.

\rankfile{checks/goldsignlow.py}{\nolinkurl{checks/goldsignlow.py}} gives the eight
signed records, the $47$ ordinary masses and the
prime divisors satisfying the order bounds of
Proposition~\ref{prop:goldsignlow}.
\rankfile{checks/goldsignone.py}{\nolinkurl{checks/goldsignone.py}} checks the two
codegree lists and the costs in the norm test
of Theorem~\ref{thm:goldsignone}.

\rankfile{checks/goldsignfour.py}{\nolinkurl{checks/goldsignfour.py}} tests the dyadic
partner of $(1,2)$ and the list for small $t$
in Proposition~\ref{prop:goldsignfour}.
\rankfile{checks/goldsignfourend.py}{\nolinkurl{checks/goldsignfourend.py}} finishes the
two ranges of Theorem~\ref{thm:goldsignfourend}.

\rankfile{checks/goldsigntiny.py}{\nolinkurl{checks/goldsigntiny.py}} checks the static
lengths, the short indicator list and the
last $36$ ordinary masses with an isolated
odd pair in Proposition~\ref{prop:goldsigntiny}.

\rankfile{checks/goldsignequal.py}{\nolinkurl{checks/goldsignequal.py}} gives the four
rows in Proposition~\ref{prop:goldsignequal}.

\rankfile{checks/goldsignsmall.py}{\nolinkurl{checks/goldsignsmall.py}} gives the finite
calculation, including the final norm residues,
in Proposition~\ref{prop:goldsignsmall}.

\rankfile{checks/ade.py}{\nolinkurl{checks/ade.py}} reconstructs the rooted
graphs of Theorem~\ref{thm:ade} from the return
coefficients in the based source. It checks
the dual ring identifications against the four
tensors in the main list using the model formulas.
The classification of the lifts and the
categorical identifications are inputs to this
last comparison.

\rankfile{checks/goldsignmid.py}{\nolinkurl{checks/goldsignmid.py}} checks the four
intervals of signed dimension mass in
Proposition~\ref{prop:goldsignmid}.

\rankfile{checks/goldsignlarge.py}{\nolinkurl{checks/goldsignlarge.py}} implements the
two calculations of Theorem~\ref{thm:goldsignlarge},
including the final signed list above scale $10^5$.

\paragraph{Spherical descent in degree four.}
The file \rankfile{checks/quarticdouble.py}{\nolinkurl{quarticdouble.py}} bounds the
lesser of two maxima by joint projection.
After the field calculation it generates
the spherical rays and matches the Perron
scales by an exact trace lookup. For the
last pair it computes the unit coefficient
of the square of the involution translate.

\paragraph{The positive quartic case.}
The file \rankfile{checks/quarticpositive.py}{\nolinkurl{quarticpositive.py}} treats a second
full orbit over the same field. The two ranges
use the same trace forms. The calculation includes
the second indicator, column lengths, completion
of Gram matrices and inversion.

The tests in \rankfile{checks/quarticbound.py}{\nolinkurl{quarticbound.py}} combine
the relative discriminant with the three pair
bounds. The additional \rankfile{checks/quartic_field.py}{cyclic certificates} are
checked in \rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}.

For the bounded dimension theorem,
\rankfile{checks/quarticlow.py}{\nolinkurl{quarticlow.py}} enumerates the allowed scales
of the quartic rays by integer traces on classes
supported on the dimension orbit. It supplies the
possible supplementary codegrees to
\rankfile{checks/quarticrecover.py}{\nolinkurl{quarticrecover.py}}, which reconstructs the
dimension columns, then the products by matching
their symmetric tensors. No supplementary
character table is required.

\rankfile{checks/quarticthird.py}{\nolinkurl{checks/quarticthird.py}} uses the joint
bounds of Section~\ref{sec:octthird} and tests
the two supplementary positions left in
Theorem~\ref{thm:quarticthird}. It also checks the
three conductor triples and the joint bound for
Theorem~\ref{thm:quarticrepeat}.

\rankfile{checks/quarticprime.py}{\nolinkurl{checks/quarticprime.py}} treats two places
over five and seven in Theorem~\ref{thm:quarticprime}.
The last calculation on the four relations
uses minors of order four.

For Theorem~\ref{thm:quarticfour},
\rankfile{checks/quarticfour.py}{\nolinkurl{checks/quarticfour.py}} bounds the three
lengths, enumerates the two symmetric matrices
and intersects the congruences in \eqref{eq:q4gram}.
Its last two small calculations use the integral
rows at $81$ and the unit residues at conductor
sixteen.

\rankfile{checks/quarticconjugate.py}{\nolinkurl{checks/quarticconjugate.py}} tests
the conjugate characters at rational lengths for
Theorem~\ref{thm:quarticconjugate}.
The computation in the two biquadratic fields uses
the integral bases from \rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}.
In the cyclic fields all calculations are in the
displayed power bases. For the signs isolate the
four real roots in intervals of length $1/100$ and
bisect as needed.

\rankfile{checks/quarticdyadic.py}{\nolinkurl{checks/quarticdyadic.py}} verifies
the two conductor bounds and the short lists of
Theorem~\ref{thm:quarticdyadic}. Once the
larger quadratic codegree is bounded, the
rational partner divides its content.

\rankfile{checks/quarticsix.py}{\nolinkurl{checks/quarticsix.py}} verifies the
bounds on $s$ of Theorem~\ref{thm:quarticsix}
and the two final scalar tests, using only
the last two terms of \eqref{eq:q3c}.

\rankfile{checks/quarticrat.py}{\nolinkurl{checks/quarticrat.py}} checks the
bounds and the two short lists of
Theorem~\ref{thm:quarticrat}. The unbounded
interval uses only three lengths and the
displayed bounds on the last reciprocal and
indicator quotient.

\rankfile{checks/quarticeightnine.py}{\nolinkurl{checks/quarticeightnine.py}} applies
the additional inequality \eqref{eq:qenR} for
Theorem~\ref{thm:quarticeightnine} and tests
the unbounded interval at $256$. It also uses
the local bounds of Lemma~\ref{lem:qones3}
and the integer third traces of
Lemma~\ref{lem:thirdparts}.

\rankfile{checks/quarticthreeeight.py}{\nolinkurl{checks/quarticthreeeight.py}} tests
the lengths and the integral tails in
Theorem~\ref{thm:quarticthreeeight}. It uses
the vertex calculation from
\rankfile{checks/quarticprime.py}{\nolinkurl{quarticprime.py}}.

\rankfile{checks/quarticequal.py}{\nolinkurl{checks/quarticequal.py}} treats
the ramified cases of \eqref{eq:qeH} by
testing functionals and vectors on the
integral bases of \rankfile{checks/quartic_field.py}{\nolinkurl{checks/quartic_field.py}}.
It then uses \rankfile{checks/freestatic.py}{\nolinkurl{checks/freestatic.py}}
for the final mode calculation on the five
biquadratic fields in \eqref{eq:qefields}.

\rankfile{checks/quarticlong.py}{\nolinkurl{checks/quarticlong.py}} verifies the
two ranges for the cubic orbit and the three
possible lengths on the quartic orbit in
Theorem~\ref{thm:quarticlong}, using the same
rational bounds for the Fourier estimates.

\rankfile{checks/quartictwopairs.py}{\nolinkurl{checks/quartictwopairs.py}} checks the
length and field lists for two quadratic orbits
in Theorem~\ref{thm:quartictwopairs}. The matching
of the two projected orders and the final Fourier
estimate are proved directly in the text.

\rankfile{checks/quarticonepair.py}{\nolinkurl{checks/quarticonepair.py}} checks the
prime matching conditions and scalar estimates
for Theorem~\ref{thm:quarticonepair}. The final
congruences use orbit averages only against a
rational label.

\rankfile{checks/quarticrationalend.py}{\nolinkurl{checks/quarticrationalend.py}} checks
the trace residues, the three products of
octahedra, the seven possible arrays of
integral rows and the matrices of orbit means
in Theorem~\ref{thm:quarticrationalend}.
It uses the two matrix routines of
\rankfile{checks/quarticonepair.py}{\nolinkurl{checks/quarticonepair.py}}
with second evaluations $2,0,4$.
For the convex combinations, eliminate one
weight per mode by the sum and use determinants
of size two and three on the remaining basic
columns. All endpoints and objective values
are rational.

\rankfile{checks/quarticlarger.py}{\nolinkurl{checks/quarticlarger.py}} implements
the two-variable bounds of
Theorem~\ref{thm:quarticlarger}. The clipping
uses rational intersections of lines. All
radicals enter before the matrix tests.

\rankfile{checks/quarticbigpole.py}{\nolinkurl{checks/quarticbigpole.py}} gives
the interval calculation for
Theorem~\ref{thm:quarticbigpole}. It takes
the quadratic rays of \rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}
and the bounds of \rankfile{checks/quarticfour.py}{\nolinkurl{quarticfour.py}},
retaining the exact difference term for the pair.

\rankfile{checks/quarticfourbound.py}{\nolinkurl{checks/quarticfourbound.py}} gives the
successive counts in Theorem~\ref{thm:quarticfourbound}.
The tests on the matrices use principal minors
and linear congruences. For the last step the entries
of the local matrix multiplied by nine range from
$-7$ to $8$ in steps of three.

The short optional check in
\rankfile{checks/quarticfifteen.py}{\nolinkurl{checks/quarticfifteen.py}} substitutes
the spectral vertices at conductor fifteen in
the three inequalities of Section~\ref{sec:quarticfifteen},
using rational intervals for the radicals.
For the complex trace in the same section,
\rankfile{checks/quarticfifteencomplex.py}{\nolinkurl{checks/quarticfifteencomplex.py}}
enumerates the columns at nine, checks the separating
inequality and verifies the thirteen linear estimates
leading to \eqref{eq:qftcomplexbounds}. The multipliers
are integers in units of $10^{-4}$ and square roots
are bounded outwards by integer square roots.

\rankfile{checks/quarticfortybound.py}{\nolinkurl{checks/quarticfortybound.py}} verifies the
three simultaneous bounds for the conductor-eight
type of Section~\ref{sec:quarticfortybound} and the
lower estimate on the product of three reciprocals.

\paragraph{The quaternion associator.}
The file \rankfile{checks/a1.txt}{\nolinkurl{checks/a1.txt}} contains the
rational input in the order of Section~\ref{sec:quatreplay}.
The runner \rankfile{checks/a1.py}{\nolinkurl{checks/a1.py}} builds
\rankfile{checks/a1.cc}{\nolinkurl{checks/a1.cc}} and verifies the counts
for the two paths, unitarity and both families of
Gram matrices. The integer checks, followed by
Lemma~\ref{lem:smallpentagon}, give existence.

The calculations of Section~\ref{sec:quartictwogenuine}
are given in \rankfile{checks/quartictwogenuine.py}{\nolinkurl{checks/quartictwogenuine.py}}.
The first part evaluates the strips after the
difference projection, with outward rounding of
radicals. The second uses rational endpoints to
check the two squares on the spectral vertices.

\rankfile{checks/quarticeightsixteen.py}{\nolinkurl{checks/quarticeightsixteen.py}} checks
the local contractions and the two short integer
lists of Theorem~\ref{thm:quarticeightsixteen}.

\rankfile{checks/quarticotherorbit.py}{\nolinkurl{checks/quarticotherorbit.py}} counts the
lengths and indicator values in
Theorem~\ref{thm:quarticotherorbit} and checks
the table after the projection tests.

\rankfile{checks/a2.py}{\nolinkurl{checks/a2.py}} invokes \rankfile{checks/a2.cc}{\nolinkurl{checks/a2.cc}}
on \rankfile{checks/a2.txt}{\nolinkurl{checks/a2.txt}} and verifies the number of
integer tests in Lemma~\ref{lem:r15certificate}.

\rankfile{checks/a3.py}{\nolinkurl{checks/a3.py}} replays the \rankfile{checks/a2.txt}{same inputs},
then uses \rankfile{checks/a3.txt}{\nolinkurl{checks/a3.txt}} and \rankfile{checks/a3.cc}{\nolinkurl{checks/a3.cc}}
for the estimates of Lemma~\ref{lem:a3product}.
It verifies the final five-dimensional matrix estimate
by rational arithmetic.

For the signed matrix subcase with $r=b/2$ even, $r\ge6$
and first elementary symmetric function $A\le26$, the optional test
in
\rankfile{checks/quarticsigned.py}{\nolinkurl{checks/quarticsigned.py}}
checks the quartic resolvent independently.
Theorem~\ref{thm:quarticsignedgrid} includes this case
without the three restrictions.

\rankfile{checks/quarticonegenuine.py}{\nolinkurl{checks/quarticonegenuine.py}} treats
one quadratic pair beside two rational codegrees.
It checks the weighted bounds and the rational
interval exclusions of
Theorem~\ref{thm:quarticonegenuine}.

\rankfile{checks/quarticboth.py}{\nolinkurl{checks/quarticboth.py}} isolates the two short
tables used in Theorem~\ref{thm:quarticboth} and checks
the final inequalities by outward rounding.

\rankfile{checks/quarticsignedgrid.py}{\nolinkurl{checks/quarticsignedgrid.py}} tests quartic
polynomials and products of translated classes
for Theorem~\ref{thm:quarticsignedgrid}, using
integer bounds at the scale $10^{22}$.

\rankfile{checks/a4.py}{\nolinkurl{checks/a4.py}} supplies rigorous dyadic
approximations to the roots of unity and real
normalizations to \rankfile{checks/a4.cc}{\nolinkurl{checks/a4.cc}}.
The latter reads the $4536$ complex coefficients
in \rankfile{checks/a4.txt}{\nolinkurl{checks/a4.txt}}, tests unitarity,
and checks both the direct and the reduced
pentagon entries of Theorem~\ref{thm:a4}.

\rankfile{checks/quarticlargesingle.py}{\nolinkurl{checks/quarticlargesingle.py}} uses
the profiles of Theorem~\ref{thm:quarticonegenuine}
to verify the dyadic table, bounded ranges
and joint estimates for
Theorem~\ref{thm:quarticlargesingle}.

\rankfile{checks/quarticsmallend.py}{\nolinkurl{checks/quarticsmallend.py}} checks the
bounded lengths, their second and third entries and
the matrices of Theorem~\ref{thm:quarticsmallend}.
In particular it enumerates twice the real parts of
the third traces. It checks the projections at the
two nines and on the quadratic pair of trace ninety.
The last tests enumerate four orthogonal rows
and take least norms by exact rational elimination.
The spectral bounds use the coefficients in the
proof, with no optimization in the verification.

As an independent check of Theorem~\ref{thm:oct85},
\rankfile{checks/oct85.py}{\nolinkurl{checks/oct85.py}} uses the seven
generators of the exponent lattice for $D$ from
Section~\ref{sec:octeven}. It checks their unit
ratios modulo four, enumerates $134$ possible
rows with their subgroups and valuations, and
tests $(a,b,c)=(1,1,0),(16,5,4)$. It uses
\rankfile{checks/octic_units.py}{\nolinkurl{octic_units.py}}
and \rankfile{checks/octthird.py}{\nolinkurl{octthird.py}}.
Each square root in the last comparison is
rounded upwards to a multiple of $10^{-9}$.

\rankfile{checks/quarticsignedlength.py}{\nolinkurl{checks/quarticsignedlength.py}} uses only
rational bounds in Proposition~\ref{prop:qsignedlength}.
The \rankfile{checks/quarticsignedlength.py}{script} checks that none of the triples of shorter
lengths and grouped indicator evaluations can have
a fourth length at least $2000$.

\rankfile{checks/quarticsignedratio.py}{\nolinkurl{checks/quarticsignedratio.py}} tests
the ranges of Proposition~\ref{prop:qsignedratio}.
The last calculation uses only pairs of consecutive
traces modulo the indicated integers.

\rankfile{checks/quarticsignedcycle.py}{\nolinkurl{checks/quarticsignedcycle.py}} uses two
successive sets of inequalities from
Theorem~\ref{thm:qsignedcycle}. The primitive rays
at conductor sixteen use
\rankfile{checks/quarticdouble.py}{\nolinkurl{quarticdouble.py}}
and \rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}.
The shorter spectra are computed from the norm
equations, using exact fractions.

\rankfile{checks/quarticsignedsame.py}{\nolinkurl{checks/quarticsignedsame.py}} enumerates
the rational lengths, the first columns and the
completions for Theorem~\ref{thm:qsignedsame}.
It prints the eleven rows used in the last step.

\rankfile{checks/quartictracedual.py}{\nolinkurl{checks/quartictracedual.py}} gives the
trace-dual test of Theorem~\ref{thm:quartictracedual},
using the field enumeration of
\rankfile{checks/quartic.py}{\nolinkurl{quartic.py}}
and \rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}.
The integer divisions for the possible denominators
use \rankfile{checks/quarticfour.py}{\nolinkurl{quarticfour.py}}.
The test prints the two squared Fourier norms at the
faithful conductor before the last inequality.

\rankfile{checks/oct140base.py}{\nolinkurl{checks/oct140base.py}} enumerates the
square classes at conductor $140$ and tests the local
trace forms and residues of
Proposition~\ref{prop:oct140base}. The valuations
and signs of Proposition~\ref{prop:oct140sign} are
checked in \rankfile{checks/oct140sign.py}{\nolinkurl{checks/oct140sign.py}}.

\rankfile{checks/oct48.py}{\nolinkurl{checks/oct48.py}} compiles
\rankfile{checks/oct48.cc}{\nolinkurl{checks/oct48.cc}} with a C++17 compiler
and checks the local order enumeration, rotations
and spectral inequalities for Theorem~\ref{thm:oct48}.
The rational multipliers are in
\rankfile{checks/oct48.txt}{\nolinkurl{checks/oct48.txt}}.

\rankfile{checks/quarticsignednorm.py}{\nolinkurl{checks/quarticsignednorm.py}} uses
intervals to bound a second ordinary orbit of
degree four and gives the list in
Lemma~\ref{lem:qsignedsevenfields}.
\rankfile{checks/quarticsignedheight.py}{\nolinkurl{checks/quarticsignedheight.py}}
runs the quadratic unit recurrences and the
relative unit enumeration of
Proposition~\ref{prop:qsignedheight}.
\rankfile{checks/quarticsignedrange.py}{\nolinkurl{checks/quarticsignedrange.py}}
tests the two possibilities for ordinary complementary
orbits in Theorem~\ref{thm:qsignedrange}. The
\rankfile{checks/quarticsignedheight.py}{height test} and the
\rankfile{checks/quarticsignedrange.py}{range test}
use the radical bases in
\rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}
and the scale and divisor functions in
\rankfile{checks/quarticlow.py}{\nolinkurl{quarticlow.py}}.

\rankfile{checks/quarticmovingratio.py}{\nolinkurl{checks/quarticmovingratio.py}} tests
the two finite lists and the joint projection of
Theorem~\ref{thm:qmovingratio}, using
\rankfile{checks/quarticsignedratio.py}{\nolinkurl{checks/quarticsignedratio.py}} for
the traces modulo $m$ and
\rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}
for the quartic orbits.

\rankfile{checks/quarticsignedescape.py}{\nolinkurl{checks/quarticsignedescape.py}} performs
the subdivisions for Theorem~\ref{thm:qsignedescape}.
In each calculation both sons of a subdivided interval
are retained until the tests are applied, including
their common endpoint.

\rankfile{checks/oct60base.py}{\nolinkurl{checks/oct60base.py}} verifies the nine boxes
specified in \rankfile{checks/oct60base.txt}{\nolinkurl{checks/oct60base.txt}} and
the square classes at conductor $60$. It compiles
\rankfile{checks/oct60base.cc}{\nolinkurl{checks/oct60base.cc}} with a C++17 compiler
for the dyadic orders of Proposition~\ref{prop:oct60base}.
The \rankfile{checks/expected.txt\#L1646}{transcript} counts $1138$ nonmaximal orders. The last
part of the proof rules out the maximal order, the two
orders with $h=4$ and the five with $h=6$. The proposition
therefore counts $1138-2-5=1131$ orders.

\rankfile{checks/quarticsignedrows.py}{\nolinkurl{checks/quarticsignedrows.py}} applies
the constant coefficient tests to the signed lengths
in Proposition~\ref{prop:qsignedrows}. It uses
\rankfile{checks/quarticsignedsame.py}{\nolinkurl{checks/quarticsignedsame.py}} with the
modified list of conductors given in the proof.

\rankfile{checks/quarticsignedunits.py}{\nolinkurl{checks/quarticsignedunits.py}} implements the
two trace tests of Theorem~\ref{thm:qsignedunits}
using the primitive norms in
\rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}.
It compiles \rankfile{checks/quarticsignedunits.cc}{\nolinkurl{checks/quarticsignedunits.cc}}
for the product and remainder trees. All integers
passed between the two programs are in decimal
notation.

\rankfile{checks/oct60low.py}{\nolinkurl{checks/oct60low.py}} continues the calculation
using \rankfile{checks/oct60low.cc}{\nolinkurl{checks/oct60low.cc}} and the common
order enumeration of \rankfile{checks/oct60base.cc}{\nolinkurl{checks/oct60base.cc}}.
For the last two patterns it reads the rational weights
from \rankfile{checks/oct60low.txt}{\nolinkurl{checks/oct60low.txt}} and verifies
the strict estimates of Proposition~\ref{prop:oct60low}.

\rankfile{checks/quarticsignedgenerator.py}{\nolinkurl{checks/quarticsignedgenerator.py}} uses
arithmetic from \rankfile{checks/quarticsignedcycle.py}{\nolinkurl{checks/quarticsignedcycle.py}}
and the projections and residues in
\rankfile{checks/quarticsignedrows.py}{\nolinkurl{checks/quarticsignedrows.py}} for
Theorem~\ref{thm:qsignedgenerator}.

\rankfile{checks/quarticsignedequalnorm.py}{\nolinkurl{checks/quarticsignedequalnorm.py}} verifies
the separating inequalities of Theorem~\ref{thm:qsignedequalnorm}
with integer arithmetic. The multipliers are in
\rankfile{checks/quarticsignedequalnorm.json}{\nolinkurl{checks/quarticsignedequalnorm.json}}.
The optional \rankfile{checks/quarticsignedequalnorm_find.py}{\nolinkurl{checks/quarticsignedequalnorm_find.py}}
uses SciPy and NumPy to search for multipliers.

\rankfile{checks/oct60half.py}{\nolinkurl{checks/oct60half.py}} checks the
fourth rotation using \rankfile{checks/oct60half.cc}{\nolinkurl{checks/oct60half.cc}}.
For the six remaining energy tests in
Proposition~\ref{prop:oct60half} it reads
\rankfile{checks/oct60half.txt}{\nolinkurl{checks/oct60half.txt}}.

\rankfile{checks/quarticsignedfinite.py}{\nolinkurl{checks/quarticsignedfinite.py}} gives the
conductor and scale calculations of
Proposition~\ref{prop:qsignedfinite}. It uses
\rankfile{checks/quartic_field.py}{\nolinkurl{quartic_field.py}}
for the unit proofs and for arithmetic in the radical bases.

\rankfile{checks/quarticsignedfinish.py}{\nolinkurl{checks/quarticsignedfinish.py}} takes the lists
from that calculation and uses the seven projections
of \rankfile{checks/quarticsignedsame.py}{\nolinkurl{checks/quarticsignedsame.py}}
to finish Theorem~\ref{thm:qsignedfinish}.
The list computation is shared in a single run.

The pairing in Proposition~\ref{prop:qsignedjoint}
uses \rankfile{checks/quarticsignedjoint.py}{\nolinkurl{checks/quarticsignedjoint.py}}.
The \rankfile{checks/quarticsignedjoint.py}{program} also verifies the individual bounds in
\rankfile{checks/quarticsignedjoint.json}{\nolinkurl{checks/quarticsignedjoint.json}}.
The optional \rankfile{checks/quarticsignedjoint.py\#L231}{\texttt{--find}} argument constructs
new separating planes with the auxiliary file
\rankfile{checks/quarticsignedequalnorm_find.py}{\nolinkurl{checks/quarticsignedequalnorm_find.py}}.

At conductor $60$ the computation of the two local
Verlinde coefficients in Proposition~\ref{prop:oct60polar}
uses \rankfile{checks/oct60polar.py}{\nolinkurl{checks/oct60polar.py}}.

\rankfile{checks/quarticsignedspread.py}{\nolinkurl{checks/quarticsignedspread.py}}
verifies the bounds in
\rankfile{checks/quarticsignedspread.json}{\nolinkurl{checks/quarticsignedspread.json}}
for Proposition~\ref{prop:qsignedspread}.
Again \rankfile{checks/quarticsignedspread.py\#L99}{\texttt{--find}} is optional.

For Theorem~\ref{thm:qsignedmixed},
\rankfile{checks/quarticsignedmixedfields.py}{\nolinkurl{checks/quarticsignedmixedfields.py}} gives
the two lists of possible fields.
\rankfile{checks/quarticsignedmixedlists.py}{\nolinkurl{checks/quarticsignedmixedlists.py}} constructs
the intrinsic dimensions and solves the four-term
reciprocal equation. Both calculations are included
in \rankfile{checks/quarticsignedmixed.py}{\nolinkurl{checks/quarticsignedmixed.py}}, which
recovers the dimension quotient and checks the
projections and the last congruences.

Theorem~\ref{thm:oct80} uses
\rankfile{checks/oct80.py}{\nolinkurl{checks/oct80.py}} to compile and run
\rankfile{checks/oct80.cc}{\nolinkurl{checks/oct80.cc}}. This computes the orders,
the integral traces through the sixteenth rotation and
the bounds for the $64$ rows at $e=4$ and the $10$
at $e=5$. The last three counters divide these ten by
$a_{16}=3/4$, then $a_{40}=1/2$, then all others.
The same lower bound for $z_0$ works for all ten.

For Theorem~\ref{thm:qsignedbalance} the two rounds of tests
in \rankfile{checks/quarticsignedbalance.py}{\nolinkurl{checks/quarticsignedbalance.py}}
use \rankfile{checks/quarticsignedbalance.json}{\nolinkurl{checks/quarticsignedbalance.json}}.
To search for separating planes one may again use the
optional \rankfile{checks/quarticsignedbalance.py\#L173}{\texttt{--find}} argument.

For Theorem~\ref{thm:qsignedpaired} use the
same pairing routine with the new linear bounds of
\rankfile{checks/quarticsignedpaired.json}{\nolinkurl{checks/quarticsignedpaired.json}}.
The driver is \rankfile{checks/quarticsignedpaired.py}{\nolinkurl{checks/quarticsignedpaired.py}}.

For Theorem~\ref{thm:quarticplus} the corresponding
calculation uses \rankfile{checks/quarticplusfields.py}{\nolinkurl{checks/quarticplusfields.py}},
\rankfile{checks/quarticpluslists.py}{\nolinkurl{checks/quarticpluslists.py}} and
\rankfile{checks/quarticplus.py}{\nolinkurl{checks/quarticplus.py}}. Run the \rankfile{checks/quarticplus.py}{last file} to perform all three steps.

For Theorem~\ref{thm:quarticlowerdegree} use
\rankfile{checks/quarticlowerdegree.py}{\nolinkurl{checks/quarticlowerdegree.py}}. This
includes the indicator tests for both remaining
types and the interval calculation above the
scale bound.

For Theorem~\ref{thm:qsignedbounded} the file
\rankfile{checks/quarticsignedbounded.py}{\nolinkurl{checks/quarticsignedbounded.py}}
generates the conductor and dimension lists before
the simultaneous search on the two orbits. All
four final pairs are tested by exact arithmetic.

For Proposition~\ref{prop:oct60axis}, the rational
weights in \rankfile{checks/oct60axis.txt}{\nolinkurl{checks/oct60axis.txt}} are
checked by \rankfile{checks/oct60axis.py}{\nolinkurl{checks/oct60axis.py}}.
These are tests of the displayed energy bounds.

For Proposition~\ref{prop:oct60three} use
\rankfile{checks/oct60three.py}{\nolinkurl{checks/oct60three.py}} to compute the
multiplicity bounds and the four residue lists.

Theorem~\ref{thm:qsignedupper} uses
\rankfile{checks/quarticsignedupper.py}{\nolinkurl{checks/quarticsignedupper.py}}. The
pairing and quotient tests are shared with
\rankfile{checks/quarticsignedbounded.py}{\nolinkurl{checks/quarticsignedbounded.py}}.
The bounds on the two lists and the precision of
the reciprocal estimates are specified separately.

The verifier for Theorem~\ref{thm:quarticbounded}
is \rankfile{checks/quarticboundedunits.py}{\nolinkurl{checks/quarticboundedunits.py}}.
It specifies the auxiliary primes for the trace
identity and reads the length lists and products
from the two routines in
Section~\ref{sec:quarticbounded}.

For Theorem~\ref{thm:quarticfar} use
\rankfile{checks/quarticfar.py}{\nolinkurl{checks/quarticfar.py}}. The indicator
lists from \rankfile{checks/quarticbounded.py}{\nolinkurl{checks/quarticbounded.py}}
are used with one variable length.

For Proposition~\ref{prop:oct60gram} run
\rankfile{checks/oct60gram.py}{\nolinkurl{checks/oct60gram.py}}. This verifies
the bounds in \rankfile{checks/oct60gram.txt}{\nolinkurl{checks/oct60gram.txt}}
and runs \rankfile{checks/oct60gram.cc}{\nolinkurl{checks/oct60gram.cc}} for
the order and residue calculations.

For Theorem~\ref{thm:oct105165} run
\rankfile{checks/oct105165.py}{\nolinkurl{checks/oct105165.py}}. It checks
the trace forms, calls \rankfile{checks/oct105165.cc}{\nolinkurl{checks/oct105165.cc}}
for the generated orders and the difference lattice, and verifies the
Fourier bounds for the $51$ and $63$ remaining spectra, respectively.

For Proposition~\ref{prop:quarticordinarylarge}
the program \rankfile{checks/quarticordinarylarge.py}{\nolinkurl{checks/quarticordinarylarge.py}}
verifies the sixty linear certificates in
\rankfile{checks/quarticordinarylarge.json}{\nolinkurl{checks/quarticordinarylarge.json}} and
checks the possible ordinary quartic orbits.

For Theorem~\ref{thm:quarticfarpair} run
\rankfile{checks/quarticfarpair.py}{\nolinkurl{checks/quarticfarpair.py}}, which
uses the ray and indicator functions of
\rankfile{checks/quarticbounded.py}{\nolinkurl{checks/quarticbounded.py}}.

Theorem~\ref{thm:quarticfarplaces} uses
\rankfile{checks/quarticfarplaces.py}{\nolinkurl{checks/quarticfarplaces.py}} with the
same interval calculation and the additional
estimate for a common conductor.

For Proposition~\ref{prop:quartictransitive} the
program \rankfile{checks/quartictransitive.py}{\nolinkurl{checks/quartictransitive.py}}
checks $95$ of the $98$ initial height bounds by
direct Fourier estimates. For the other three and
the subsequent calculation it uses
\rankfile{checks/quartictransitivecuts.py}{\nolinkurl{checks/quartictransitivecuts.py}}
to verify the $502$ linear certificates in
\rankfile{checks/quartictransitive.json}{\nolinkurl{checks/quartictransitive.json}} by
integer arithmetic. It also checks the short list
of ordinary quartic lengths used in
Proposition~\ref{prop:quartictransitivehalf}.
The search program
\rankfile{checks/quartictransitive_find.py}{\nolinkurl{checks/quartictransitive_find.py}}
uses numerical linear programming. The verification
is independent of this search.

For Theorem~\ref{thm:octpair120} run
\rankfile{checks/octpair120.py}{\nolinkurl{checks/octpair120.py}}. It checks the
global unit classes, calls \rankfile{checks/octpair120.cc}{\nolinkurl{checks/octpair120.cc}}
for the local calculation and tests the remaining
spectra with the $29$ rows of
\rankfile{checks/octpair120.txt}{\nolinkurl{checks/octpair120.txt}}.

In Theorem~\ref{thm:quarticlong60} the program
\rankfile{checks/quarticlong60.py}{\nolinkurl{checks/quarticlong60.py}} generates the
cases from the interval calculation, and applies
\rankfile{checks/quarticlongcuts.py}{\nolinkurl{checks/quarticlongcuts.py}} to the $151$
certificates in \rankfile{checks/quarticlong60.json}{\nolinkurl{checks/quarticlong60.json}}.
It uses only rational arithmetic and integer square
roots. The search in
\rankfile{checks/quarticlong_find.py}{\nolinkurl{checks/quarticlong_find.py}} is optional.

For Theorem~\ref{thm:quarticgeneratorlarge}
\rankfile{checks/quarticgeneratorlarge.py}{\nolinkurl{checks/quarticgeneratorlarge.py}} tests
the intervals at the two cyclic fields, with
the short pair and rational lengths of
Section~\ref{sec:quarticbounded}.

For Theorem~\ref{thm:quarticlong85} run
\rankfile{checks/quarticlong85.py}{\nolinkurl{checks/quarticlong85.py}}. It verifies
the $223$ certificates in
\rankfile{checks/quarticlong85.json}{\nolinkurl{checks/quarticlong85.json}} by the same
procedure as at twelve. In the tests for $9,16$
the isolated nine imposes no lower bound on the
other ordinary lengths. This also applies to the
moving dimension orbit below. The final comparison
of norms uses only the two signed eights and four
ordinary eights.

For Theorem~\ref{thm:quarticinvolutionfixed}
\rankfile{checks/quarticinvolutionfixed.py}{\nolinkurl{checks/quarticinvolutionfixed.py}}
uses the four supplementary positions, tests
a quadratic ratio and limits the quartic ratio
to conductors already checked.

In Theorem~\ref{thm:quarticinvolutionfar}
\rankfile{checks/quarticinvolutionfar.py}{\nolinkurl{checks/quarticinvolutionfar.py}} tests
the large rational length and compares the interval
lists for a large quadratic length.

For the second part of the proof,
\rankfile{checks/quarticinvolutionfarther.py}{\nolinkurl{checks/quarticinvolutionfarther.py}}
verifies the certificates in
\rankfile{checks/quarticinvolutionfarther.json}{\nolinkurl{checks/quarticinvolutionfarther.json}}.
It uses the modified norm and two variable Fourier
coefficients in \rankfile{checks/quarticlongcuts.py}{\nolinkurl{checks/quarticlongcuts.py}}.
The optional search is in
\rankfile{checks/quarticinvolutionfarther_find.py}{\nolinkurl{checks/quarticinvolutionfarther_find.py}}.

For Theorem~\ref{thm:quarticgeneratorunits} run
\rankfile{checks/quarticgeneratorunits.py}{\nolinkurl{checks/quarticgeneratorunits.py}}.
For the constant matrices it uses
\rankfile{checks/quarticgeneratormatrix.py}{\nolinkurl{checks/quarticgeneratormatrix.py}}.
It compiles
\rankfile{checks/quarticgeneratorunits.cc}{\nolinkurl{checks/quarticgeneratorunits.cc}} in a
temporary directory and checks the congruences
for the two units. This requires a C++17 compiler.

\rankfile{checks/quarticlongresidue.py}{\nolinkurl{checks/quarticlongresidue.py}} verifies
the $1023$ supporting inequalities in
\rankfile{checks/quarticlongresidue.json}{\nolinkurl{checks/quarticlongresidue.json}} for
Theorem~\ref{thm:quarticlongresidue}. The initial
list is generated by \rankfile{checks/quarticlong60.py\#L15}{\nolinkurl{quarticlong60.first}}
using the moving coefficients and the larger errors
of the quadratic case. All further projections and
block tests are applied to that same list.

\rankfile{checks/quarticinvolutionheight.py}{\nolinkurl{checks/quarticinvolutionheight.py}}
runs the product and remainder trees of
\rankfile{checks/quarticinvolutionheight.cc}{\nolinkurl{checks/quarticinvolutionheight.cc}}
and the second denominator test in
Proposition~\ref{prop:quarticinvolutionheight}.
The six triples are exactly those from
Proposition~\ref{prop:quarticinvolutionlists},
up to ordering of the last two conductors.

For Theorem~\ref{thm:quarticinvolutionratios} use
\rankfile{checks/quarticinvolutionratios.py}{\nolinkurl{checks/quarticinvolutionratios.py}}.
This \rankfile{checks/quarticinvolutionratios.py}{program} first regenerates the tables using
\rankfile{checks/quarticinvolutionlists.py}{\nolinkurl{checks/quarticinvolutionlists.py}}.
It prints the tables by field, the largest
common denominator and the final congruence
counts separately for the different cases.

\rankfile{checks/quarticlongordinary.py}{\nolinkurl{checks/quarticlongordinary.py}}
uses \rankfile{checks/quarticlongordinary.json}{\nolinkurl{checks/quarticlongordinary.json}}
for Theorem~\ref{thm:quarticlongordinary}.
An empty certificate leaves its case for subdivision
or for the displayed list. The \rankfile{checks/quarticlongordinary.py}{replay} regenerates
all these positions as well as checking the $610$
nonempty certificates.

For Proposition~\ref{prop:octmultibase} use
\rankfile{checks/octmultibase.py}{\nolinkurl{checks/octmultibase.py}}.
It compiles \rankfile{checks/octmultibase.cc}{\nolinkurl{checks/octmultibase.cc}}
and verifies the counts by valuation of the
generator of the trace dual. The enumeration
starts with the two local rows and constructs
the orders used by the mass tests.

The calculations of
Proposition~\ref{prop:quarticlongfour} are in
\rankfile{checks/quarticlongfour.py}{\nolinkurl{checks/quarticlongfour.py}}.
They check the $311$ certificates in
\rankfile{checks/quarticlongfour.json}{\nolinkurl{checks/quarticlongfour.json}},
using the ordinary columns and the two signed
diagonal entries only where needed.

For Proposition~\ref{prop:quarticlongtwo},
\rankfile{checks/quarticlongtwo.py}{\nolinkurl{checks/quarticlongtwo.py}} uses
the $208$ certificates of
\rankfile{checks/quarticlongtwo.json}{\nolinkurl{checks/quarticlongtwo.json}}.
The last tests use the two individual columns
at eight and thirty-two.

For Proposition~\ref{prop:quarticlonggrid},
\rankfile{checks/quarticlonggrid.py}{\nolinkurl{checks/quarticlonggrid.py}} supplies
the entries on the two short signed positions
in three stages. In
\rankfile{checks/quarticlonggrid.json}{\nolinkurl{checks/quarticlonggrid.json}} a null
entry directs the checker to the next stage or
to the scale and weight tests. Every terminal
entry is checked as a rational certificate.

For Proposition~\ref{prop:quarticlongcross},
\rankfile{checks/quarticlongcross.py}{\nolinkurl{checks/quarticlongcross.py}} checks
the two small columns of the plus table by
rational symmetric elimination. It checks the
minus columns using the $170$ certificates of
\rankfile{checks/quarticlongcross.json}{\nolinkurl{checks/quarticlongcross.json}}.

For Proposition~\ref{prop:octmultiunits} the
additional calculation is in
\rankfile{checks/octmultiunits.cc}{\nolinkurl{checks/octmultiunits.cc}}.
The driver \rankfile{checks/octmultiunits.py}{\nolinkurl{checks/octmultiunits.py}}
uses the same C++17 settings and checks the
counts of residues and spans through modulus $256$.

For Proposition~\ref{prop:quarticlongrational}
the intervals for the four lengths are in
\rankfile{checks/quarticlongrational.py}{\nolinkurl{checks/quarticlongrational.py}}.
The $339+10$ exclusions use
\rankfile{checks/quarticlongrational.json}{\nolinkurl{checks/quarticlongrational.json}}.

For Proposition~\ref{prop:quarticlongsixteen},
\rankfile{checks/quarticlongsixteen.py}{\nolinkurl{checks/quarticlongsixteen.py}} reuses
the signed entry tests at eight and sixteen.
The $384$ certificates are in
\rankfile{checks/quarticlongsixteen.json}{\nolinkurl{checks/quarticlongsixteen.json}}.

For Proposition~\ref{prop:quarticlongtriple}
the bounds, weight and column tests in
\rankfile{checks/quarticlongtriple.py}{\nolinkurl{checks/quarticlongtriple.py}} use
the $463$ certificates in
\rankfile{checks/quarticlongtriple.json}{\nolinkurl{checks/quarticlongtriple.json}}.

To check Proposition~\ref{prop:octmultinext}, run
\rankfile{checks/octmultinext.py}{\nolinkurl{checks/octmultinext.py}}. This compiles the C++17
source \rankfile{checks/octmultinext.cc}{\nolinkurl{checks/octmultinext.cc}} and uses
the list of inequalities in
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}. The two runs
leave $12,32,284,52$ cases in the four shapes
before the final arguments in the text.

For Proposition~\ref{prop:octmultianti} the script
\rankfile{checks/octmultianti.py}{\nolinkurl{checks/octmultianti.py}} runs
\rankfile{checks/octmultianti.cc}{\nolinkurl{checks/octmultianti.cc}}. The two initial
lists have $32,384$ candidates, of which $32,0$
respectively pass both odd-prime tests.

For Proposition~\ref{prop:octmultiseven} the script
\rankfile{checks/octmultiseven.py}{\nolinkurl{checks/octmultiseven.py}} runs
\rankfile{checks/octmultiseven.cc}{\nolinkurl{checks/octmultiseven.cc}}. At each of the
eight spans there are sixteen projective residues
and we test all $21$ pairs of nontrivial characters.

For Proposition~\ref{prop:oct140real} use
\rankfile{checks/oct140real.py}{\nolinkurl{checks/oct140real.py}}. The test of
$CW(U_g)$ intersects the lists of odd triples
allowed by each equation. At $k=7$ it removes
all $4096$ remaining pairs.
For Proposition~\ref{prop:oct140pair} the same test
checks $B_0-B_2\equiv4\bmod8$ on the last row.

For Proposition~\ref{prop:octmultisix} the script
\rankfile{checks/octmultisix.py}{\nolinkurl{checks/octmultisix.py}} runs
\rankfile{checks/octmultisix.cc}{\nolinkurl{checks/octmultisix.cc}}. The computation
first tests $472$ lattices by reduction at two and
then uses the center moments on the $261$ remaining
lattices.

At conductor $60$ \rankfile{checks/oct60gain.py}{\nolinkurl{checks/oct60gain.py}}
prepares the square classes for \rankfile{checks/oct60gain.cc}{\nolinkurl{checks/oct60gain.cc}},
using the order calculation in \rankfile{checks/oct60base.cc}{\nolinkurl{checks/oct60base.cc}}.
The counts in Proposition~\ref{prop:oct60gain} use the original
list of local orders, before the other rotation tests.

For Theorem~\ref{thm:oct140seven}, \rankfile{checks/oct140seven.py}{\nolinkurl{checks/oct140seven.py}}
computes the four simultaneous images in the sign test
and reduces two small matrices modulo sixteen. It uses the
unit and residue data of \rankfile{checks/oct140base.py}{\nolinkurl{checks/oct140base.py}}
and the pairs of \rankfile{checks/oct140real.py}{\nolinkurl{checks/oct140real.py}}.

For Proposition~\ref{prop:octforty} the driver
\rankfile{checks/octforty.py}{\nolinkurl{checks/octforty.py}} uses \rankfile{checks/octforty.cc}{\nolinkurl{checks/octforty.cc}}
and \rankfile{checks/octforty.hpp}{\nolinkurl{checks/octforty.hpp}}. At valuation $13/2$
each of the $112$ minimal spans has a separate obstruction
which is verified on a finite set of interpolation nodes.

\rankfile{checks/oct60pack.py}{\nolinkurl{checks/oct60pack.py}} uses
\rankfile{checks/oct60pack.cc}{\nolinkurl{checks/oct60pack.cc}} to check the signed
supports and parity at the vacuum in
Proposition~\ref{prop:oct60pack}.

\rankfile{checks/octmultisecond.py}{\nolinkurl{checks/octmultisecond.py}} uses
\rankfile{checks/octmultisecond.cc}{\nolinkurl{checks/octmultisecond.cc}} with the
preceding multiquadratic arithmetic to check
Proposition~\ref{prop:octmultisecond}. The last
two output classes distinguish the possible
square classes at dyadic valuation $15/2$.

\rankfile{checks/oct40lower.py}{\nolinkurl{checks/oct40lower.py}} checks
Proposition~\ref{prop:oct40lower} and
Lemma~\ref{lem:oct40ratio} by the local
enumeration in \rankfile{checks/oct40lower.cc}{\nolinkurl{checks/oct40lower.cc}}
and exact rational inequalities using the
multipliers in \rankfile{checks/oct40lower.txt}{\nolinkurl{checks/oct40lower.txt}}.
The headers \rankfile{checks/oct40lower.hpp}{\nolinkurl{checks/oct40lower.hpp}}
and \rankfile{checks/oct40odd.hpp}{\nolinkurl{checks/oct40odd.hpp}} use the
arithmetic of \rankfile{checks/octforty.hpp}{\nolinkurl{checks/octforty.hpp}}.

\rankfile{checks/oct40local.py}{\nolinkurl{checks/oct40local.py}} checks the signs
and the cubic congruences in
Proposition~\ref{prop:oct40local}, using
\rankfile{checks/oct40local.cc}{\nolinkurl{checks/oct40local.cc}} and the same
arithmetic at forty.

\rankfile{checks/oct40angles.py}{\nolinkurl{checks/oct40angles.py}} checks
the directions over the real field of conductor
twenty in Proposition~\ref{prop:oct40angles}
by integer norms and traces.

\rankfile{checks/oct40two.py}{\nolinkurl{checks/oct40two.py}} verifies the seven
bounds on directions in Proposition~\ref{prop:oct40two}
by relative norms and integer square roots.

\rankfile{checks/oct40frames.py}{\nolinkurl{checks/oct40frames.py}} verifies the
support calculation in Lemma~\ref{lem:oct40frames} and
the unit signs in Proposition~\ref{prop:oct40eight}.
It uses \rankfile{checks/oct40frames.cc}{\nolinkurl{checks/oct40frames.cc}} together
with \rankfile{checks/oct40local.cc}{\nolinkurl{checks/oct40local.cc}}.

\rankfile{checks/oct40joint.py}{\nolinkurl{checks/oct40joint.py}} verifies the
linear and character congruences in
Proposition~\ref{prop:oct40joint}. The calculation
in \rankfile{checks/oct40joint.cc}{\nolinkurl{checks/oct40joint.cc}} uses the
arithmetic in \rankfile{checks/octforty.cc}{\nolinkurl{checks/octforty.cc}}.

\rankfile{checks/oct60cross.py}{\nolinkurl{checks/oct60cross.py}} runs
\rankfile{checks/oct60cross.cc}{\nolinkurl{checks/oct60cross.cc}}
for Proposition~\ref{prop:oct60cross}. The local rows use
\rankfile{checks/oct60pack.cc}{\nolinkurl{checks/oct60pack.cc}}.
The three polynomials in
\rankfile{checks/oct60cross.txt}{\nolinkurl{checks/oct60cross.txt}}
are checked by the interpolation routine of
\rankfile{checks/oct60moments.cc}{\nolinkurl{checks/oct60moments.cc}}.
Each line begins with the modulus and the number of
terms, followed by coefficient and word pairs as in
Section~\ref{sec:oct60cross}. The program also checks the four
prime exclusions independently. For $\ell=7,11,13,17$ let
$m$ be the odd part of $\ell^f-1$, with $f=4,2,4,4$
respectively. For $h=\sigma,\sigma\tau$ the coset of
$(h(e)/e)^m$ modulo $\ell$ under the subgroup generated
by $(h(u)/u)^{2m}$ for $u=u_1,\ldots,u_7,Y$ contains
neither scalar sign.

For Proposition~\ref{prop:oct60moments} the program
\rankfile{checks/oct60moments.py}{\nolinkurl{checks/oct60moments.py}} runs
\rankfile{checks/oct60moments.cc}{\nolinkurl{checks/oct60moments.cc}} on the eight
polynomials in \rankfile{checks/oct60moments.txt}{\nolinkurl{checks/oct60moments.txt}}.
The calculation uses the arithmetic in
\rankfile{checks/oct60gain.cc}{\nolinkurl{checks/oct60gain.cc}}.

\rankfile{checks/oct60fixed.py}{\nolinkurl{checks/oct60fixed.py}} tests the index of
the unit subgroup at three and five, the four residue
conditions and the lattice calculation in
\rankfile{checks/oct60fixed.cc}{\nolinkurl{checks/oct60fixed.cc}} for
Proposition~\ref{prop:oct60fixed}.

\rankfile{checks/oct60pairs.py}{\nolinkurl{checks/oct60pairs.py}} uses the direct
bounds of \rankfile{checks/oct60gram.py}{\nolinkurl{checks/oct60gram.py}} and
runs \rankfile{checks/oct60pairs.cc}{\nolinkurl{checks/oct60pairs.cc}} for the rotation
and local character tests of
Proposition~\ref{prop:oct60pairs}.

\rankfile{checks/oct60sixend.py}{\nolinkurl{checks/oct60sixend.py}} uses the unit
products and signs of Section~\ref{sec:oct60base}.
The two lattices and successive digits of
Theorem~\ref{thm:oct60sixend} are tested by
\rankfile{checks/oct60sixend.cc}{\nolinkurl{checks/oct60sixend.cc}}.

For Proposition~\ref{prop:oct60seven},
\rankfile{checks/oct60seven.py}{\nolinkurl{checks/oct60seven.py}} runs the tests on
local orders and projections in
\rankfile{checks/oct60seven.cc}{\nolinkurl{checks/oct60seven.cc}}. The two row tests
and triangular reduction in \rankfile{checks/oct60scan.hpp}{\nolinkurl{checks/oct60scan.hpp}}
are also used in Proposition~\ref{prop:oct60pairs}.

For Proposition~\ref{prop:octmultiunittrace},
\rankfile{checks/octmultiunittrace.py}{\nolinkurl{checks/octmultiunittrace.py}} runs
\rankfile{checks/octmultiunittrace.cc}{\nolinkurl{checks/octmultiunittrace.cc}} with the
field arithmetic and moments of
Section~\ref{sec:octmultisecond}. The \rankfile{checks/octmultiunittrace.py}{replay} checks
the unit identities, the projective periods and the
numbers of lifts at each of the twenty-four primes.

For Proposition~\ref{prop:oct60root} the check
\rankfile{checks/oct60root.py}{\nolinkurl{checks/oct60root.py}} runs
\rankfile{checks/oct60root.cc}{\nolinkurl{checks/oct60root.cc}} on the local rows
and also verifies the final norm obstruction independently.
For the $1536$ possible symmetric blocks $B$ it tests
the $40$ sign choices up to overall sign in which the
first five entries split three against two. With
$P=(I+B/\sqrt5-cc^\top/5)/2$ the orthogonal projector
onto the $\sqrt5$-eigenspace of $B$, it finds in each
case a nonzero integral vector $w$ with the prescribed
signs wherever nonzero, $\sum|w_i|\le5$ and
$w^\top P w<.0926(\sum|w_i|)^2$. This contradicts
$|w^\top v|\le\sqrt{11}\|Pw\|$ for the vector $v$
of the proof, since $v_i^2>11\cdot.0926$.

For Proposition~\ref{prop:oct60nonzero}, the driver
\rankfile{checks/oct60nonzero.py}{\nolinkurl{checks/oct60nonzero.py}} calls
\rankfile{checks/oct60nonzero.cc}{\nolinkurl{checks/oct60nonzero.cc}} with
the input of \rankfile{checks/oct60gram.py}{\nolinkurl{checks/oct60gram.py}}.
It selects the tuples with a zero phase-one mass and applies
the tests of \rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}}.

The check \rankfile{checks/octmultitop.py}{\nolinkurl{checks/octmultitop.py}} for
Proposition~\ref{prop:octmultitop} calls
\rankfile{checks/octmultitop.cc}{\nolinkurl{checks/octmultitop.cc}} for the last
rotation and uses the rational multipliers in
\rankfile{checks/octmultitop.txt}{\nolinkurl{checks/octmultitop.txt}} for the bounds
on the sign sums. The last four indices requiring
the extra test are $1145,1147,1149,1151$.

For Proposition~\ref{prop:octmultispectral},
\rankfile{checks/octmultispectral.py}{\nolinkurl{checks/octmultispectral.py}} runs
\rankfile{checks/octmultispectral.cc}{\nolinkurl{checks/octmultispectral.cc}} with the weights
in \rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}}.
The check projects the congruences from the five rotations
to fourteen variables, tests the signs and counts lifts
by back substitution.

The paired residues after Lemma~\ref{lem:oct60angle} in
\rankfile{checks/oct60angle.cc}{\nolinkurl{checks/oct60angle.cc}} are tested on four
examples by \rankfile{checks/oct60angle.py}{\nolinkurl{checks/oct60angle.py}}.

\rankfile{checks/oct60regular.py}{\nolinkurl{checks/oct60regular.py}} checks the projective
list for \eqref{eq:oct60regular} and examples of the
additional test in \rankfile{checks/oct60regular.cc}{\nolinkurl{checks/oct60regular.cc}}.

The complete enumeration of Proposition~\ref{prop:oct60wide}
uses \rankfile{checks/oct60wide.py}{\nolinkurl{checks/oct60wide.py}},
\rankfile{checks/oct60wide.cc}{\nolinkurl{checks/oct60wide.cc}} and
\rankfile{checks/oct60scan.hpp}{\nolinkurl{checks/oct60scan.hpp}}. It invokes the two
preceding tests on generated tuples.

For Proposition~\ref{prop:oct60res} the program
\rankfile{checks/oct60res.py}{\nolinkurl{checks/oct60res.py}} calls
\rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}}. It takes the row
enumeration from \rankfile{checks/oct60angle.cc}{\nolinkurl{checks/oct60angle.cc}} and
regenerates all six lists of tuples with
\rankfile{checks/oct60scan.hpp}{\nolinkurl{checks/oct60scan.hpp}}.

The check of Proposition~\ref{prop:octmultifour}
uses the program \rankfile{checks/octmultifour.cc}{\nolinkurl{checks/octmultifour.cc}},
called from \rankfile{checks/octmultifour.py}{\nolinkurl{checks/octmultifour.py}}.
The bounds use the weights in
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}
together with the additional weights in
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}}.

For Proposition~\ref{prop:octmultifivecase} at valuation six,
\rankfile{checks/octmultifivecase.py}{\nolinkurl{checks/octmultifivecase.py}} compiles
\rankfile{checks/octmultifivecase.cc}{\nolinkurl{checks/octmultifivecase.cc}}. The three input files are
\rankfile{checks/octmultifivecase.txt}{\nolinkurl{checks/octmultifivecase.txt}},
\rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}} and
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}}.

For Lemma~\ref{lem:octmultislope} see
\rankfile{checks/octmultislope.py}{\nolinkurl{checks/octmultislope.py}} and
\rankfile{checks/octmultislope.cc}{\nolinkurl{checks/octmultislope.cc}}. The ten final exponent
lists are checked against the five representatives in
\rankfile{checks/octmultiunittrace.cc}{\nolinkurl{checks/octmultiunittrace.cc}}.

The unit shifts of Lemma~\ref{lem:octmultishift} are
checked by \rankfile{checks/octmultishift.py}{\nolinkurl{checks/octmultishift.py}} with
\rankfile{checks/octmultishift.cc}{\nolinkurl{checks/octmultishift.cc}}.

For Theorem~\ref{thm:oct60quint} use
\rankfile{checks/oct60quint.py}{\nolinkurl{checks/oct60quint.py}} with
\rankfile{checks/oct60quint.cc}{\nolinkurl{checks/oct60quint.cc}} and
\rankfile{checks/oct60quint.txt}{\nolinkurl{checks/oct60quint.txt}}. The same
\rankfile{checks/oct60res.cc}{\nolinkurl{checks/oct60res.cc}} is used with either
four or five as maximal degree.

Proposition~\ref{prop:oct60span} uses
\rankfile{checks/oct60span.py}{\nolinkurl{checks/oct60span.py}} with
\rankfile{checks/oct60span.cc}{\nolinkurl{checks/oct60span.cc}}, sharing the tests of
Sections~\ref{sec:oct60wide} and~\ref{sec:oct60nonzero}.

For Lemma~\ref{lem:octmultipair} use
\rankfile{checks/octmultipair.py}{\nolinkurl{checks/octmultipair.py}} with
\rankfile{checks/octmultipair.cc}{\nolinkurl{checks/octmultipair.cc}} and the weights of
\rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}}.

For Proposition~\ref{prop:oct60energy} use
\rankfile{checks/oct60energy.py}{\nolinkurl{checks/oct60energy.py}} with
\rankfile{checks/oct60energy.cc}{\nolinkurl{checks/oct60energy.cc}} and
\rankfile{checks/oct60energy.txt}{\nolinkurl{checks/oct60energy.txt}} for the rational
multipliers.

For Theorem~\ref{thm:oct60top},
\rankfile{checks/oct60top.py}{\nolinkurl{checks/oct60top.py}} uses
\rankfile{checks/oct60top.cc}{\nolinkurl{checks/oct60top.cc}} and the \rankfile{checks/oct60energy.py}{data} of
Proposition~\ref{prop:oct60energy}.

For Proposition~\ref{prop:oct60separate},
\rankfile{checks/oct60separate.py}{\nolinkurl{checks/oct60separate.py}} uses
\rankfile{checks/oct60separate.cc}{\nolinkurl{checks/oct60separate.cc}} and the \rankfile{checks/oct60energy.py}{data} of
Proposition~\ref{prop:oct60energy}.

For Proposition~\ref{prop:oct60eighth},
\rankfile{checks/oct60eighth.py}{\nolinkurl{checks/oct60eighth.py}} uses
\rankfile{checks/oct60eighth.cc}{\nolinkurl{checks/oct60eighth.cc}} with the \rankfile{checks/oct60energy.py}{same inputs}.

For Lemma~\ref{lem:octmultifiveplusone} use
\rankfile{checks/octmultifiveplus.py}{\nolinkurl{checks/octmultifiveplus.py}}. Its C++17 program
\rankfile{checks/octmultifiveplus.cc}{\nolinkurl{checks/octmultifiveplus.cc}} includes the \rankfile{checks/octmultifivecase.cc}{code}
for Proposition~\ref{prop:octmultifivecase}. The two
Python modules share this calculation in the \rankfile{checks/run.py}{full replay}.

For Proposition~\ref{prop:oct60direction},
\rankfile{checks/oct60direction.py}{\nolinkurl{checks/oct60direction.py}} checks the second
direction and the three intervals. It calls
\rankfile{checks/oct60direction.cc}{\nolinkurl{checks/oct60direction.cc}} for the counts.

For Lemma~\ref{lem:octmulticross},
\rankfile{checks/octmulticross.py}{\nolinkurl{checks/octmulticross.py}} uses
\rankfile{checks/octmulticross.cc}{\nolinkurl{checks/octmulticross.cc}} with
\rankfile{checks/octmultispectral.txt}{\nolinkurl{checks/octmultispectral.txt}}.

For the signs in Lemma~\ref{lem:octmultisignpair} use
\rankfile{checks/octmultisignpair.py}{\nolinkurl{checks/octmultisignpair.py}}, which runs
\rankfile{checks/octmultisignpair.cc}{\nolinkurl{checks/octmultisignpair.cc}} with assertions enabled.

For Lemma~\ref{lem:oct60contact},
\rankfile{checks/oct60contact.py}{\nolinkurl{checks/oct60contact.py}} verifies the two
signature classes. Its test of the four positions
is in \rankfile{checks/oct60contact.cc}{\nolinkurl{checks/oct60contact.cc}}.

For Proposition~\ref{prop:oct60miss},
\rankfile{checks/oct60miss.py}{\nolinkurl{checks/oct60miss.py}} verifies the bounds.
The program \rankfile{checks/oct60miss.cc}{\nolinkurl{checks/oct60miss.cc}} includes
the preceding calculation, which is shared by these
two modules.

For Lemma~\ref{lem:oct60twosupport},
\rankfile{checks/oct60twosupport.py}{\nolinkurl{checks/oct60twosupport.py}} supplies the
signatures and checks the residues at five. The
multiset and trace calculations are in
\rankfile{checks/oct60twosupport.cc}{\nolinkurl{checks/oct60twosupport.cc}}.

The comparison of the two real modes with the pair
in Proposition~\ref{prop:oct60twobound} uses
\rankfile{checks/oct60twobound.py}{\nolinkurl{checks/oct60twobound.py}} and
\rankfile{checks/oct60twobound.cc}{\nolinkurl{checks/oct60twobound.cc}}.

For Proposition~\ref{prop:oct60twofive},
\rankfile{checks/oct60twofive.py}{\nolinkurl{checks/oct60twofive.py}} verifies the
inequalities and \rankfile{checks/oct60twofive.cc}{\nolinkurl{checks/oct60twofive.cc}}
performs the count. This \rankfile{checks/oct60twofive.cc}{program}
includes the \rankfile{checks/oct60twosupport.cc}{support test}
and the \rankfile{checks/oct60twobound.cc}{comparison of modes}.

For Proposition~\ref{prop:octmultifivepair}, the
angular estimates are checked first. The program
\rankfile{checks/octmultifivepairbound.py}{\nolinkurl{checks/octmultifivepairbound.py}} verifies
all $104$ certificates of
\rankfile{checks/octmultifivepair.txt}{\nolinkurl{checks/octmultifivepair.txt}}. The module
\rankfile{checks/octmultifivepair.py}{\nolinkurl{checks/octmultifivepair.py}} then uses the
same calculation at valuation six as the single-mode
test. The two active columns are treated together
in \rankfile{checks/octmultifivepair.cc}{\nolinkurl{checks/octmultifivepair.cc}}.

For Proposition~\ref{prop:oct60realpair}, the tests
on the two real modes are in
\rankfile{checks/oct60realpair.cc}{\nolinkurl{checks/oct60realpair.cc}} and the numerical
inequalities in \rankfile{checks/oct60realpair.py}{\nolinkurl{checks/oct60realpair.py}}.

For Proposition~\ref{prop:oct60squaremix},
\rankfile{checks/oct60squaremix.py}{\nolinkurl{checks/oct60squaremix.py}} uses
\rankfile{checks/oct60squaremix.cc}{\nolinkurl{checks/oct60squaremix.cc}} to check the
mixed congruence.

The calculation for Proposition~\ref{prop:octmultifivecontact}
starts in \rankfile{checks/octmultifivecontact.py}{\nolinkurl{checks/octmultifivecontact.py}}.
The file \rankfile{checks/octmultifivecontact.txt}{\nolinkurl{checks/octmultifivecontact.txt}}
gives the data for $25$ inequalities. To verify all of
them, run \rankfile{checks/octmultifivecontactbound.py}{\nolinkurl{checks/octmultifivecontactbound.py}}.
The thirteen modules at valuation six ending with
\rankfile{checks/octmultifiveend.py}{\nolinkurl{checks/octmultifiveend.py}} share a single
run of \rankfile{checks/octmultifiveend.cc}{\nolinkurl{checks/octmultifiveend.cc}}, which
includes \rankfile{checks/octmultifivecontact.cc}{\nolinkurl{checks/octmultifivecontact.cc}}.

For Proposition~\ref{prop:octmultiparity},
\rankfile{checks/octmultiparity.py}{\nolinkurl{checks/octmultiparity.py}} runs
\rankfile{checks/octmultiparity.cc}{\nolinkurl{checks/octmultiparity.cc}} with the same
data as \rankfile{checks/octmulticross.cc}{\nolinkurl{checks/octmulticross.cc}}. The
additional inequality on the fourth coordinate is
checked by \rankfile{checks/octmultipair.cc}{\nolinkurl{checks/octmultipair.cc}}.

For Lemma~\ref{lem:octmultigamma},
\rankfile{checks/octmultigamma.py}{\nolinkurl{checks/octmultigamma.py}} runs
\rankfile{checks/octmultigamma.cc}{\nolinkurl{checks/octmultigamma.cc}} with the same
data as \rankfile{checks/octmulticross.cc}{\nolinkurl{checks/octmulticross.cc}}.
The check verifies the congruences on each of
the five orders and lists the surviving projections.

For Proposition~\ref{prop:oct60fiveorbit},
\rankfile{checks/oct60fiveorbit.cc}{\nolinkurl{checks/oct60fiveorbit.cc}} tests the shapes
of the orbits, and \rankfile{checks/oct60fiveorbit.py}{\nolinkurl{checks/oct60fiveorbit.py}}
verifies the inequalities. The thirty-five modules beginning
with \rankfile{checks/oct60twosupport.py}{\nolinkurl{checks/oct60twosupport.py}} at conductor
sixty share the orbit calculation.

For Proposition~\ref{prop:oct60positive},
\rankfile{checks/oct60positive.py}{\nolinkurl{checks/oct60positive.py}} runs
\rankfile{checks/oct60positive.cc}{\nolinkurl{checks/oct60positive.cc}} on the input of
\rankfile{checks/oct60wide.py}{\nolinkurl{checks/oct60wide.py}}. It reports only the
orders for which the induction congruences hold for
at least one projective residue.

For Proposition~\ref{prop:oct60pairedcost},
\rankfile{checks/oct60pairedcost.py}{\nolinkurl{checks/oct60pairedcost.py}} checks the
bounds in the table and the equality case.
\rankfile{checks/oct60pairedcost.cc}{\nolinkurl{checks/oct60pairedcost.cc}} pairs the two lists
and verifies the divisibility of the trace.

For Lemma~\ref{lem:octmultirows},
\rankfile{checks/octmultirows.py}{\nolinkurl{checks/octmultirows.py}} uses the
complementary row congruences in
\rankfile{checks/octmultirows.cc}{\nolinkurl{checks/octmultirows.cc}}.
All five orders are tested, including index $1120$.

For Proposition~\ref{prop:oct60tilt},
\rankfile{checks/oct60tilt.py}{\nolinkurl{checks/oct60tilt.py}} verifies the multipliers of
\rankfile{checks/oct60tilt.txt}{\nolinkurl{checks/oct60tilt.txt}}. The orbit check for
both phases is in \rankfile{checks/oct60tilt.cc}{\nolinkurl{checks/oct60tilt.cc}}.

For Proposition~\ref{prop:octmultiangles},
\rankfile{checks/octmultiangles.py}{\nolinkurl{checks/octmultiangles.py}} reads
\rankfile{checks/octmultiangles.txt}{\nolinkurl{checks/octmultiangles.txt}}. It constructs the
Gram matrices and verifies all $111$ certificates by
integer arithmetic with explicit error bounds.

For Proposition~\ref{prop:oct60absorb},
\rankfile{checks/oct60absorb.py}{\nolinkurl{checks/oct60absorb.py}} verifies the numerical
bounds in \rankfile{checks/oct60absorb.txt}{\nolinkurl{checks/oct60absorb.txt}}.
The remaining sign types are tested in
\rankfile{checks/oct60absorb.cc}{\nolinkurl{checks/oct60absorb.cc}}.

For Proposition~\ref{prop:oct60quarter},
\rankfile{checks/oct60quarter.py}{\nolinkurl{checks/oct60quarter.py}} checks the numerical
bounds and the tangent. The support comparisons
in \rankfile{checks/oct60quarter.cc}{\nolinkurl{checks/oct60quarter.cc}} use
\rankfile{checks/oct60fiveorbit.cc}{\nolinkurl{checks/oct60fiveorbit.cc}}
with the two imaginary phases in place of the real
ones when $t_5=0$.

For Lemma~\ref{lem:octmultigrid},
\rankfile{checks/octmultigrid.py}{\nolinkurl{checks/octmultigrid.py}} runs
\rankfile{checks/octmultigrid.cc}{\nolinkurl{checks/octmultigrid.cc}}, using the same
bounds as \rankfile{checks/octmultinext.cc}{\nolinkurl{checks/octmultinext.cc}}
on a finer grid of four coordinates.

For Proposition~\ref{prop:oct60shared},
\rankfile{checks/oct60shared.cc}{\nolinkurl{checks/oct60shared.cc}} compares the three lists
of orbits, and \rankfile{checks/oct60shared.py}{\nolinkurl{checks/oct60shared.py}}
checks the two bounds in \rankfile{checks/oct60shared.txt}{\nolinkurl{checks/oct60shared.txt}}.

For Proposition~\ref{prop:octmultipositive},
\rankfile{checks/octmultipositive.py}{\nolinkurl{checks/octmultipositive.py}} runs
\rankfile{checks/octmultipositive.cc}{\nolinkurl{checks/octmultipositive.cc}}. For $q=16$ it
reads \rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}},
\rankfile{checks/octmultifour.txt}{\nolinkurl{checks/octmultifour.txt}} and
\rankfile{checks/octmultifivecase.txt}{\nolinkurl{checks/octmultifivecase.txt}} as in
\rankfile{checks/octmultifivecase.cc}{\nolinkurl{checks/octmultifivecase.cc}}. The moment
calculation uses the first $109$ coordinates from
\rankfile{checks/octmultisix.cc}{\nolinkurl{checks/octmultisix.cc}}.

For Proposition~\ref{prop:oct60fifthcontact},
\rankfile{checks/oct60fifthcontact.cc}{\nolinkurl{checks/oct60fifthcontact.cc}} tests
the contact at five and the remaining rows at index $33$.
The module \rankfile{checks/oct60fifthcontact.py}{\nolinkurl{checks/oct60fifthcontact.py}}
also verifies the tangents of Section~\ref{sec:oct60separate}.

For Proposition~\ref{prop:oct60fourth}, use
\rankfile{checks/oct60fourth.py}{\nolinkurl{checks/oct60fourth.py}} and
\rankfile{checks/oct60fourth.cc}{\nolinkurl{checks/oct60fourth.cc}} for the fourth rotation
and the sign of the global entry.

Proposition~\ref{prop:octmultifiveodd} uses the saturation
test in \rankfile{checks/octmultifiveodd.cc}{\nolinkurl{checks/octmultifiveodd.cc}}, invoked by
\rankfile{checks/octmultifiveodd.py}{\nolinkurl{checks/octmultifiveodd.py}}. The four inequalities
are given in \rankfile{checks/octmultifiveodd.txt}{\nolinkurl{checks/octmultifiveodd.txt}} and
checked separately in \rankfile{checks/octmultifiveoddbound.py}{\nolinkurl{checks/octmultifiveoddbound.py}}.

For Proposition~\ref{prop:octmultifivephase},
\rankfile{checks/octmultifivephase.py}{\nolinkurl{checks/octmultifivephase.py}} applies the parity
and projection tests in \rankfile{checks/octmultifivephase.cc}{\nolinkurl{checks/octmultifivephase.cc}}
to the six indicated profiles.

For Proposition~\ref{prop:octmultifiveblocks},
\rankfile{checks/octmultifiveblocks.py}{\nolinkurl{checks/octmultifiveblocks.py}} uses the Gram tests
and the two exceptional profiles in
\rankfile{checks/octmultifiveblocks.cc}{\nolinkurl{checks/octmultifiveblocks.cc}}.
The bound for contact at three is checked separately in
\rankfile{checks/octmultifiveblocksbound.py}{\nolinkurl{checks/octmultifiveblocksbound.py}}.

At valuation $13/2$, \rankfile{checks/octmultihigh.py}{\nolinkurl{checks/octmultihigh.py}}
runs \rankfile{checks/octmultihigh.cc}{\nolinkurl{checks/octmultihigh.cc}} for
Proposition~\ref{prop:octmultihigh}. The calculation
uses the weights of \rankfile{checks/octmultinext.txt}{\nolinkurl{checks/octmultinext.txt}}
and \rankfile{checks/octmultitop.txt}{\nolinkurl{checks/octmultitop.txt}} together with
the additional tangents in \rankfile{checks/octmultihigh.txt}{\nolinkurl{checks/octmultihigh.txt}}.

For Proposition~\ref{prop:oct60fourphase}, use
\rankfile{checks/oct60fourphase.py}{\nolinkurl{checks/oct60fourphase.py}} and
\rankfile{checks/oct60fourphase.cc}{\nolinkurl{checks/oct60fourphase.cc}}. The verifier uses
the orbit lists and simultaneous congruences for
the four phases of order dividing four.

For Proposition~\ref{prop:oct60sixnorm}, use
\rankfile{checks/oct60sixnorm.py}{\nolinkurl{checks/oct60sixnorm.py}} and
\rankfile{checks/oct60sixnorm.cc}{\nolinkurl{checks/oct60sixnorm.cc}}. This calculation
adds the second parity on higher phases and a joint
test on four columns of squared norm six.

For Lemma~\ref{lem:octmulticommonval}, use
\rankfile{checks/octmulticommon.py}{\nolinkurl{checks/octmulticommon.py}} and
\rankfile{checks/octmulticommon.cc}{\nolinkurl{checks/octmulticommon.cc}}. The verifier checks the two
mass patterns and the residues of $\beta,\gamma$ modulo four.
The same vector $(W_4-W_0)/2$ excludes both patterns.

For Proposition~\ref{prop:oct60secondpair}, use
\rankfile{checks/oct60secondpair.py}{\nolinkurl{checks/oct60secondpair.py}} and
\rankfile{checks/oct60secondpair.cc}{\nolinkurl{checks/oct60secondpair.cc}}. The four labels
at conductor five give a second parity test for the
two columns at fifteen.

For Proposition~\ref{prop:oct60period}, use
\rankfile{checks/oct60period.py}{\nolinkurl{checks/oct60period.py}} and
\rankfile{checks/oct60period.cc}{\nolinkurl{checks/oct60period.cc}}. The orbit test and the
two bounds for the type at twelve remove the last two
possibilities in this profile.

For Proposition~\ref{prop:octmultinonzero}, use
\rankfile{checks/octmultinonzero.py}{\nolinkurl{checks/octmultinonzero.py}} and
\rankfile{checks/octmultinonzero.cc}{\nolinkurl{checks/octmultinonzero.cc}}. The trace
tests for the vacuum use the exponent lifts of
Section~\ref{sec:octmultiunittrace}.

The inequalities of Proposition~\ref{prop:octmultithreeone}
are checked by \rankfile{checks/octmultithreeone.py}{\nolinkurl{checks/octmultithreeone.py}}
using fractions and integer square roots.

For Proposition~\ref{prop:oct60twoangles}, use
\rankfile{checks/oct60twoangles.cc}{\nolinkurl{checks/oct60twoangles.cc}} for the orbit test
and \rankfile{checks/oct60twoangles.py}{\nolinkurl{checks/oct60twoangles.py}} for the two
angular bounds and the endpoint arithmetic.

The same calculation in
\rankfile{checks/octmultinonzero.cc}{\nolinkurl{checks/octmultinonzero.cc}} continues with
the other three coefficients for
Proposition~\ref{prop:octmultiallcoeff}.
The short representative and its associated norm
are checked in \rankfile{checks/octmultiallcoeff.py}{\nolinkurl{checks/octmultiallcoeff.py}}.

For Proposition~\ref{prop:oct60dichotomy}, use
\rankfile{checks/oct60dichotomy.cc}{\nolinkurl{checks/oct60dichotomy.cc}} for the rows of
the Weyl matrix and \rankfile{checks/oct60dichotomy.py}{\nolinkurl{checks/oct60dichotomy.py}}
for the bounds.

For Proposition~\ref{prop:octmultifiveangular} run
\rankfile{checks/octmultifiveangular.py}{\nolinkurl{checks/octmultifiveangular.py}}. The calculation
of the supports is in \rankfile{checks/octmultifiveangular.cc}{\nolinkurl{checks/octmultifiveangular.cc}}.
The three inequalities are checked separately in
\rankfile{checks/octmultifiveangularbound.py}{\nolinkurl{checks/octmultifiveangularbound.py}}.

For Proposition~\ref{prop:oct60ynorm}, use
\rankfile{checks/oct60ynorm.cc}{\nolinkurl{checks/oct60ynorm.cc}} for the possible rows
and the unit test, and \rankfile{checks/oct60ynorm.py}{\nolinkurl{checks/oct60ynorm.py}}
for the angular bounds.

For Proposition~\ref{prop:octmultifiveone},
\rankfile{checks/octmultifiveone.py}{\nolinkurl{checks/octmultifiveone.py}} verifies
the two bounds for each of the three choices of a mode.

For Proposition~\ref{prop:octmultiupper},
\rankfile{checks/octmultiupper.py}{\nolinkurl{checks/octmultiupper.py}} runs
\rankfile{checks/octmultiupper.cc}{\nolinkurl{checks/octmultiupper.cc}} and
\rankfile{checks/octmultiupperbound.py}{\nolinkurl{checks/octmultiupperbound.py}}.
The additional data are in
\rankfile{checks/octmultiupper.txt}{\nolinkurl{checks/octmultiupper.txt}} and
\rankfile{checks/octmultiupperangle.txt}{\nolinkurl{checks/octmultiupperangle.txt}}.

For Proposition~\ref{prop:octmultinormal},
\rankfile{checks/octmultinormal.py}{\nolinkurl{checks/octmultinormal.py}} runs
\rankfile{checks/octmultinormal.cc}{\nolinkurl{checks/octmultinormal.cc}} and
verifies the representative and its norm.

For Proposition~\ref{prop:oct60contactpair},
\rankfile{checks/oct60contactpair.py}{\nolinkurl{checks/oct60contactpair.py}} uses
\rankfile{checks/oct60contactpair.cc}{\nolinkurl{checks/oct60contactpair.cc}} to test
the possible pairs of residues.

For Proposition~\ref{prop:oct60fullorbit},
\rankfile{checks/oct60fullorbit.py}{\nolinkurl{checks/oct60fullorbit.py}} uses
\rankfile{checks/oct60fullorbit.cc}{\nolinkurl{checks/oct60fullorbit.cc}} for the orbit
and local ratio tests.

For Proposition~\ref{prop:octmultilow},
\rankfile{checks/octmultilow.py}{\nolinkurl{checks/octmultilow.py}} runs
\rankfile{checks/octmultilow.cc}{\nolinkurl{checks/octmultilow.cc}}. The next two checks
reuse the resulting projections.

For Proposition~\ref{prop:octmultiwave},
\rankfile{checks/octmultiwave.py}{\nolinkurl{checks/octmultiwave.py}} checks the two real
bounds with \rankfile{checks/octmultiwavebound.py}{\nolinkurl{checks/octmultiwavebound.py}}
and the possible signatures and short orbits with
\rankfile{checks/octmultiwave.cc}{\nolinkurl{checks/octmultiwave.cc}}.

For Lemma~\ref{lem:octmultilight},
\rankfile{checks/octmultilight.py}{\nolinkurl{checks/octmultilight.py}} runs
\rankfile{checks/octmultilight.cc}{\nolinkurl{checks/octmultilight.cc}} on the rational
bounds from \rankfile{checks/octmultilight.txt}{\nolinkurl{checks/octmultilight.txt}}.

For Proposition~\ref{prop:oct60transitive},
\rankfile{checks/oct60transitive.py}{\nolinkurl{checks/oct60transitive.py}} uses
\rankfile{checks/oct60transitive.cc}{\nolinkurl{checks/oct60transitive.cc}} to test the
orbits at order index $32$.

For Lemma~\ref{lem:octmultisparse},
\rankfile{checks/octmultisparse.py}{\nolinkurl{checks/octmultisparse.py}} uses
\rankfile{checks/octmultisparse.cc}{\nolinkurl{checks/octmultisparse.cc}} on the lists
from Lemma~\ref{lem:octmultilight}.

For Proposition~\ref{prop:octmultifivenorm},
\rankfile{checks/octmultifivenorm.py}{\nolinkurl{checks/octmultifivenorm.py}} uses
\rankfile{checks/octmultifivenorm.cc}{\nolinkurl{checks/octmultifivenorm.cc}} for the
ratios of the global and local columns.

For Proposition~\ref{prop:octmultifivetriple},
\rankfile{checks/octmultifivetriple.py}{\nolinkurl{checks/octmultifivetriple.py}} checks the
contact inequality, and \rankfile{checks/octmultifivetriple.cc}{\nolinkurl{checks/octmultifivetriple.cc}}
tests the three columns together.

For Proposition~\ref{prop:oct60doublebudget},
\rankfile{checks/oct60doublebudget.py}{\nolinkurl{checks/oct60doublebudget.py}} uses
\rankfile{checks/oct60doublebudget.cc}{\nolinkurl{checks/oct60doublebudget.cc}} to compare
the joint columns at the two scales.

For Proposition~\ref{prop:octmultiedge},
\rankfile{checks/octmultiedge.py}{\nolinkurl{checks/octmultiedge.py}} uses
\rankfile{checks/octmultiedge.cc}{\nolinkurl{checks/octmultiedge.cc}} and
\rankfile{checks/octmultiedge.txt}{\nolinkurl{checks/octmultiedge.txt}} to check the support
criterion on the remaining projections at valuation seven.

The verifier \rankfile{checks/octmultiwavepeak.py}{\nolinkurl{checks/octmultiwavepeak.py}} for
Proposition~\ref{prop:octmultiwavepeak} checks the real bounds with
\rankfile{checks/octmultiwavepeakbound.py}{\nolinkurl{checks/octmultiwavepeakbound.py}}. It then uses
\rankfile{checks/octmultiwavepeak.cc}{\nolinkurl{checks/octmultiwavepeak.cc}} to impose
the equalities at primitive sixteenth roots.

For Proposition~\ref{prop:octmultisection},
\rankfile{checks/octmultisection.py}{\nolinkurl{checks/octmultisection.py}} uses
\rankfile{checks/octmultisection.cc}{\nolinkurl{checks/octmultisection.cc}} to compare the
moments from local and global ratios on the same groups.

For Proposition~\ref{prop:oct60contactcost},
\rankfile{checks/oct60contactcost.py}{\nolinkurl{checks/oct60contactcost.py}} verifies the real
bounds, and \rankfile{checks/oct60contactcost.cc}{\nolinkurl{checks/oct60contactcost.cc}}
tests the required supports for two columns at three.

For Proposition~\ref{prop:octmultifiveseven},
\rankfile{checks/octmultifiveseven.py}{\nolinkurl{checks/octmultifiveseven.py}} uses the orbit
and signature tests of \rankfile{checks/octmultifiveseven.cc}{\nolinkurl{checks/octmultifiveseven.cc}}.

For Proposition~\ref{prop:octmultilift},
\rankfile{checks/octmultilift.py}{\nolinkurl{checks/octmultilift.py}} uses
\rankfile{checks/octmultilift.cc}{\nolinkurl{checks/octmultilift.cc}} to restore the
signed coefficients and compare the three rotations.

For Proposition~\ref{prop:octmultialone},
\rankfile{checks/octmultialone.py}{\nolinkurl{checks/octmultialone.py}} uses
\rankfile{checks/octmultialone.cc}{\nolinkurl{checks/octmultialone.cc}} to compare the two
sets of moments with doubled moduli. The row equations in
\rankfile{checks/octmultilossrow.cc}{\nolinkurl{checks/octmultilossrow.cc}}
allow $L_5>0$ here and in Proposition~\ref{prop:octmultifork}.

For Proposition~\ref{prop:oct60quantum},
\rankfile{checks/oct60quantum.cc}{\nolinkurl{checks/oct60quantum.cc}} checks the two
contact norms. The angular bounds are verified in
\rankfile{checks/oct60quantum.py}{\nolinkurl{checks/oct60quantum.py}}.

For Proposition~\ref{prop:oct60halfstep},
\rankfile{checks/oct60halfstep.cc}{\nolinkurl{checks/oct60halfstep.cc}} checks the
possible contacts. The angular estimates are in
\rankfile{checks/oct60halfstep.py}{\nolinkurl{checks/oct60halfstep.py}}.

For Proposition~\ref{prop:octmultiwaverows},
\rankfile{checks/octmultiwaverows.py}{\nolinkurl{checks/octmultiwaverows.py}} verifies the
congruences using \rankfile{checks/octmultiwaverows.cc}{\nolinkurl{checks/octmultiwaverows.cc}}.
The real bounds are in
\rankfile{checks/octmultiwaverowsbound.py}{\nolinkurl{checks/octmultiwaverowsbound.py}}.

For Proposition~\ref{prop:octmultiwavefull},
\rankfile{checks/octmultiwavefull.py}{\nolinkurl{checks/octmultiwavefull.py}} uses
\rankfile{checks/octmultiwavefull.cc}{\nolinkurl{checks/octmultiwavefull.cc}} to match the global
and local columns. The four checks starting with
\rankfile{checks/octmultiwavepeak.py}{\nolinkurl{checks/octmultiwavepeak.py}} use one
executable compiled from the last source below.

For Proposition~\ref{prop:octmultiwaveblock}
and Corollary~\ref{cor:octmultiwaveblock},
\rankfile{checks/octmultiwaveblock.py}{\nolinkurl{checks/octmultiwaveblock.py}} verifies the
signs and reads the block test from
\rankfile{checks/octmultiwaveblock.cc}{\nolinkurl{checks/octmultiwaveblock.cc}}.

For Proposition~\ref{prop:octmultifork},
\rankfile{checks/octmultifork.py}{\nolinkurl{checks/octmultifork.py}} uses
\rankfile{checks/octmultifork.cc}{\nolinkurl{checks/octmultifork.cc}} to check both
possible sizes of the support at eight. For the two half
masses with $L_5=1/8$ this includes the proper support
test of \rankfile{checks/octmultisection.cc}{\nolinkurl{checks/octmultisection.cc}}
and a single angular bound using
\rankfile{checks/octmultifivepairbound.py}{\nolinkurl{checks/octmultifivepairbound.py}}.

For Proposition~\ref{prop:octmultiregular},
\rankfile{checks/octmultiregular.py}{\nolinkurl{checks/octmultiregular.py}} verifies the
bounds in \rankfile{checks/octmultiregular.txt}{\nolinkurl{checks/octmultiregular.txt}}.
The orbit calculation is in
\rankfile{checks/octmultiregular.cc}{\nolinkurl{checks/octmultiregular.cc}}.

For Proposition~\ref{prop:octmultiwaveend},
\rankfile{checks/octmultiwaveend.py}{\nolinkurl{checks/octmultiwaveend.py}} verifies
the inequalities in \rankfile{checks/octmultiwaveendbound.py}{\nolinkurl{checks/octmultiwaveendbound.py}}
and the rows and signatures using
\rankfile{checks/octmultiwaveend.cc}{\nolinkurl{checks/octmultiwaveend.cc}}.

For Proposition~\ref{prop:oct60imaginary},
\rankfile{checks/oct60imaginary.cc}{\nolinkurl{checks/oct60imaginary.cc}} verifies the
contacts and the multisets. The two real estimates are
in \rankfile{checks/oct60imaginary.py}{\nolinkurl{checks/oct60imaginary.py}}.

For Proposition~\ref{prop:octmultitriple},
\rankfile{checks/octmultitriple.py}{\nolinkurl{checks/octmultitriple.py}} uses
\rankfile{checks/octmultitriple.cc}{\nolinkurl{checks/octmultitriple.cc}} with the four
additional forms of \rankfile{checks/octmultitriple.txt}{\nolinkurl{checks/octmultitriple.txt}}.

For Proposition~\ref{prop:octmultiextra},
\rankfile{checks/octmultiextra.py}{\nolinkurl{checks/octmultiextra.py}} verifies the real inequalities
in \rankfile{checks/octmultiextra.txt}{\nolinkurl{checks/octmultiextra.txt}} and checks the counts
using \rankfile{checks/octmultiextra.cc}{\nolinkurl{checks/octmultiextra.cc}}.

For Proposition~\ref{prop:oct60twopure},
\rankfile{checks/oct60twopure.cc}{\nolinkurl{checks/oct60twopure.cc}} checks the two supports
and the projective residues. The real estimates are
in \rankfile{checks/oct60twopure.py}{\nolinkurl{checks/oct60twopure.py}}.

For Proposition~\ref{prop:octmultishortgroups},
\rankfile{checks/octmultishortgroups.py}{\nolinkurl{checks/octmultishortgroups.py}} checks the
counts of the projective, row and weight tests in
\rankfile{checks/octmultishortgroups.cc}{\nolinkurl{checks/octmultishortgroups.cc}}.

The assertion about the character common to both
supports and the projective exclusions in
Proposition~\ref{prop:oct60twotype} are checked in
\rankfile{checks/oct60twotype.cc}{\nolinkurl{checks/oct60twotype.cc}}.

For Proposition~\ref{prop:oct60jointsecond},
\rankfile{checks/oct60jointsecond.cc}{\nolinkurl{checks/oct60jointsecond.cc}} checks both
contacts and the extra real row.
The drivers \rankfile{checks/oct60twotype.py}{\nolinkurl{checks/oct60twotype.py}}
and \rankfile{checks/oct60jointsecond.py}{\nolinkurl{checks/oct60jointsecond.py}} share the
verification in \rankfile{checks/oct60twosupport.py}{\nolinkurl{checks/oct60twosupport.py}}.

For Proposition~\ref{prop:octmultisplit},
\rankfile{checks/octmultisplit.py}{\nolinkurl{checks/octmultisplit.py}} checks the
lattice and projective counts of
\rankfile{checks/octmultisplit.cc}{\nolinkurl{checks/octmultisplit.cc}}.

For Proposition~\ref{prop:octmultieightgroup},
\rankfile{checks/octmultieightgroup.py}{\nolinkurl{checks/octmultieightgroup.py}} checks the
bounds of \rankfile{checks/octmultieightgroup.txt}{\nolinkurl{checks/octmultieightgroup.txt}}
and the orbit counts in
\rankfile{checks/octmultieightgroup.cc}{\nolinkurl{checks/octmultieightgroup.cc}}.

For Proposition~\ref{prop:oct60project},
\rankfile{checks/oct60project.cc}{\nolinkurl{checks/oct60project.cc}} checks the support
lists, and \rankfile{checks/oct60project.py}{\nolinkurl{checks/oct60project.py}} checks
the bounds on the two intervals.

For Proposition~\ref{prop:octmultifiveequal},
\rankfile{checks/octmultifiveequal.py}{\nolinkurl{checks/octmultifiveequal.py}} verifies the real
inequality, and \rankfile{checks/octmultifiveequal.cc}{\nolinkurl{checks/octmultifiveequal.cc}}
checks the remaining arrangements of the two supports.

For Proposition~\ref{prop:octmultifiveend},
\rankfile{checks/octmultifiveend.py}{\nolinkurl{checks/octmultifiveend.py}} verifies the five
real bounds, and \rankfile{checks/octmultifiveend.cc}{\nolinkurl{checks/octmultifiveend.cc}}
checks the rows, overlaps and budgets for the last profile.

For Proposition~\ref{prop:octmultimirror},
\rankfile{checks/octmultimirror.py}{\nolinkurl{checks/octmultimirror.py}} checks the
support counts of \rankfile{checks/octmultimirror.cc}{\nolinkurl{checks/octmultimirror.cc}}.

For Proposition~\ref{prop:octmultimirrorbound},
\rankfile{checks/octmultimirrorbound.py}{\nolinkurl{checks/octmultimirrorbound.py}} verifies
the angular bounds in
\rankfile{checks/octmultimirrorbound.txt}{\nolinkurl{checks/octmultimirrorbound.txt}}.

For Proposition~\ref{prop:octmultieightunit},
\rankfile{checks/octmultieightunit.py}{\nolinkurl{checks/octmultieightunit.py}} checks the
two real inequalities and the calculation on the
remaining regular orbits in
\rankfile{checks/octmultieightunit.cc}{\nolinkurl{checks/octmultieightunit.cc}}.

For Proposition~\ref{prop:oct60indicator},
\rankfile{checks/oct60indicator.cc}{\nolinkurl{checks/oct60indicator.cc}} checks the rows
on the common support and
\rankfile{checks/oct60indicator.py}{\nolinkurl{checks/oct60indicator.py}} checks the real bounds.

For Proposition~\ref{prop:octmultiquarter},
\rankfile{checks/octmultiquarter.cc}{\nolinkurl{checks/octmultiquarter.cc}} tests row orbits,
projective signatures and the moment congruences.
The final comparison and the counts are checked in
\rankfile{checks/octmultiquarter.py}{\nolinkurl{checks/octmultiquarter.py}}.

For Proposition~\ref{prop:octmultidual},
\rankfile{checks/octmultidual.cc}{\nolinkurl{checks/octmultidual.cc}} tests the smaller
groups and writes the signature possibilities used
by \rankfile{checks/octmultidual.py}{\nolinkurl{checks/octmultidual.py}}.

For Proposition~\ref{prop:octmulticode},
\rankfile{checks/octmulticode.cc}{\nolinkurl{checks/octmulticode.cc}} checks the possible
contacts and separators at three.
The bounds in \rankfile{checks/octmulticode.txt}{\nolinkurl{checks/octmulticode.txt}} and
the counts are checked in \rankfile{checks/octmulticode.py}{\nolinkurl{checks/octmulticode.py}}.

For Proposition~\ref{prop:octmultiquarters},
\rankfile{checks/octmultiquarters.py}{\nolinkurl{checks/octmultiquarters.py}} checks the bound
at three and the counts in
\rankfile{checks/octmultiquarters.cc}{\nolinkurl{checks/octmultiquarters.cc}}.

For Proposition~\ref{prop:octmultieightshort},
\rankfile{checks/octmultieightshort.cc}{\nolinkurl{checks/octmultieightshort.cc}} lists the
nine profiles and \rankfile{checks/octmultieightshort.py}{\nolinkurl{checks/octmultieightshort.py}}
checks the angular bounds.

For Proposition~\ref{prop:octmultisymmetric},
\rankfile{checks/octmultisymmetric.py}{\nolinkurl{checks/octmultisymmetric.py}} checks the
calculation of \rankfile{checks/octmultisymmetric.cc}{\nolinkurl{checks/octmultisymmetric.cc}}
on the two residual pairs.

For Proposition~\ref{prop:octmultihalfpair},
\rankfile{checks/octmultihalfpair.py}{\nolinkurl{checks/octmultihalfpair.py}} checks the
angular comparisons and the tests on the two supports
in \rankfile{checks/octmultihalfpair.cc}{\nolinkurl{checks/octmultihalfpair.cc}}.

For Proposition~\ref{prop:octmultihalfentry},
\rankfile{checks/octmultihalfentry.py}{\nolinkurl{checks/octmultihalfentry.py}} checks the row and
projective tests of \rankfile{checks/octmultihalfentry.cc}{\nolinkurl{checks/octmultihalfentry.cc}}.

For Proposition~\ref{prop:octmultieightthree},
\rankfile{checks/octmultieightthree.py}{\nolinkurl{checks/octmultieightthree.py}} uses two
programs. The first, \rankfile{checks/octmultieightthree.cc}{\nolinkurl{checks/octmultieightthree.cc}},
checks the three coefficient equations at two.
The second, \rankfile{checks/octmultieightthreeunits.cc}{\nolinkurl{checks/octmultieightthreeunits.cc}},
tests the resulting products of units at odd primes.

For Proposition~\ref{prop:octmulticlip},
\rankfile{checks/octmulticlip.py}{\nolinkurl{checks/octmulticlip.py}} checks the
two cases for the denominator and the new lattices
in \rankfile{checks/octmulticlip.cc}{\nolinkurl{checks/octmulticlip.cc}}.

For Proposition~\ref{prop:oct60split},
\rankfile{checks/oct60split.cc}{\nolinkurl{checks/oct60split.cc}} checks the joint
lists of rows. The rational comparisons are in
\rankfile{checks/oct60split.py}{\nolinkurl{checks/oct60split.py}}.

For Proposition~\ref{prop:octmultieightangle},
\rankfile{checks/octmultieightangle.py}{\nolinkurl{checks/octmultieightangle.py}} checks the
eight inequalities and verifies the projection counts
in \rankfile{checks/octmultieightangle.cc}{\nolinkurl{checks/octmultieightangle.cc}}.

For Proposition~\ref{prop:octmultitag},
\rankfile{checks/octmultitag.py}{\nolinkurl{checks/octmultitag.py}} checks the table
of possible groups computed by \rankfile{checks/octmultitag.cc}{\nolinkurl{checks/octmultitag.cc}}.

For Proposition~\ref{prop:octmultiweights},
\rankfile{checks/octmultiweights.py}{\nolinkurl{checks/octmultiweights.py}} checks the
signature lists computed in \rankfile{checks/octmultiweights.cc}{\nolinkurl{checks/octmultiweights.cc}}.
It verifies the inequalities using the coefficients
in \rankfile{checks/octmultiweights.txt}{\nolinkurl{checks/octmultiweights.txt}}.

For Proposition~\ref{prop:oct60unitary},
\rankfile{checks/oct60unitary.cc}{\nolinkurl{checks/oct60unitary.cc}} checks the rows
and the cost at twenty on the last two tuples.
The rational bounds are in \rankfile{checks/oct60unitary.py}{\nolinkurl{checks/oct60unitary.py}}.

For Proposition~\ref{prop:octmultiscale},
\rankfile{checks/octmultiscale.py}{\nolinkurl{checks/octmultiscale.py}} checks the unit classes
using \rankfile{checks/octmultiscale.cc}{\nolinkurl{checks/octmultiscale.cc}} and verifies
the inequalities in \rankfile{checks/octmultiscale.txt}{\nolinkurl{checks/octmultiscale.txt}}.

For Proposition~\ref{prop:octmultiunequal},
\rankfile{checks/octmultiunequal.py}{\nolinkurl{checks/octmultiunequal.py}} verifies the
inequalities and runs the orbit tests in
\rankfile{checks/octmultiunequal.cc}{\nolinkurl{checks/octmultiunequal.cc}}.

For Proposition~\ref{prop:octmultiquartersigned},
\rankfile{checks/octmultiquartersigned.py}{\nolinkurl{checks/octmultiquartersigned.py}} verifies
the congruence and signature tests in
\rankfile{checks/octmultiquartersigned.cc}{\nolinkurl{checks/octmultiquartersigned.cc}}.

For Proposition~\ref{prop:octmultihalfjoint},
\rankfile{checks/octmultihalfjoint.py}{\nolinkurl{checks/octmultihalfjoint.py}} verifies the
lists in \rankfile{checks/octmultihalfjoint.cc}{\nolinkurl{checks/octmultihalfjoint.cc}}
and the rational certificates in
\rankfile{checks/octmultihalfjoint.txt}{\nolinkurl{checks/octmultihalfjoint.txt}}.

For Proposition~\ref{prop:octmultifourmasses},
\rankfile{checks/octmultifourmasses.py}{\nolinkurl{checks/octmultifourmasses.py}} checks the
lattice identity and both congruences on the induction entries.

For Proposition~\ref{prop:octmultieightprime},
\rankfile{checks/octmultieightprime.py}{\nolinkurl{checks/octmultieightprime.py}} checks the
leading characters in \rankfile{checks/octmultieightprime.cc}{\nolinkurl{checks/octmultieightprime.cc}}.

For Proposition~\ref{prop:octmultimixed},
\rankfile{checks/octmultimixed.py}{\nolinkurl{checks/octmultimixed.py}} verifies the
row and multiset tests of \rankfile{checks/octmultimixed.cc}{\nolinkurl{checks/octmultimixed.cc}}.

For Proposition~\ref{prop:octmultiproper},
\rankfile{checks/octmultiproper.py}{\nolinkurl{checks/octmultiproper.py}} verifies the support
lists of \rankfile{checks/octmultiproper.cc}{\nolinkurl{checks/octmultiproper.cc}} and the
bounds in \rankfile{checks/octmultiproper.txt}{\nolinkurl{checks/octmultiproper.txt}}.

For Lemma~\ref{lem:octmultithreecontact} and
Proposition~\ref{prop:octmultithreecontact},
\rankfile{checks/octmultithreecontact.py}{\nolinkurl{checks/octmultithreecontact.py}}
verifies the bounds and the multiset calculation
of \rankfile{checks/octmultithreecontact.cc}{\nolinkurl{checks/octmultithreecontact.cc}}.

For Proposition~\ref{prop:octmultieightfinish},
\rankfile{checks/octmultieightfinish.py}{\nolinkurl{checks/octmultieightfinish.py}} verifies the
two rational bounds.

For Lemmas~\ref{lem:octmultiideal} and~\ref{lem:octmultimiss8}
and Proposition~\ref{prop:octmultithreehalves},
\rankfile{checks/octmultithreehalves.py}{\nolinkurl{checks/octmultithreehalves.py}} checks the numerical
bounds and the projection count. In each group list,
\rankfile{checks/octmultithreehalves.cc}{\nolinkurl{checks/octmultithreehalves.cc}}
counts the positions of signature index two on the support of $U_2$.

For Proposition~\ref{prop:octmultisolitary},
\rankfile{checks/octmultisolitary.py}{\nolinkurl{checks/octmultisolitary.py}} verifies the
angular estimates and the calculations in
\rankfile{checks/octmultisolitary.cc}{\nolinkurl{checks/octmultisolitary.cc}}.

For Proposition~\ref{prop:octmultipairsieve},
\rankfile{checks/octmultipairsieve.py}{\nolinkurl{checks/octmultipairsieve.py}} checks
the two alternatives and their counts using
\rankfile{checks/octmultipairsieve.cc}{\nolinkurl{checks/octmultipairsieve.cc}}.

For Proposition~\ref{prop:octmultimatchangle},
\rankfile{checks/octmultimatchangle.py}{\nolinkurl{checks/octmultimatchangle.py}} checks the
angular inequalities in
\rankfile{checks/octmultimatchangle.txt}{\nolinkurl{checks/octmultimatchangle.txt}}.

For Proposition~\ref{prop:octmultipartial},
\rankfile{checks/octmultipartial.py}{\nolinkurl{checks/octmultipartial.py}} checks the
counts and the two output lengths of
\rankfile{checks/octmultipartial.cc}{\nolinkurl{checks/octmultipartial.cc}}.

For Corollary~\ref{cor:octmultibranches},
\rankfile{checks/octmultibranches.py}{\nolinkurl{checks/octmultibranches.py}} matches the
four lists in the original order and checks
the resulting counts.

For Proposition~\ref{prop:octmultipairorbit},
\rankfile{checks/octmultipairorbit.py}{\nolinkurl{checks/octmultipairorbit.py}} checks the
regular groups with \rankfile{checks/octmultipairorbit.cc}{\nolinkurl{checks/octmultipairorbit.cc}}
and the bounds of \rankfile{checks/octmultipairorbit.txt}{\nolinkurl{checks/octmultipairorbit.txt}}.
It also counts the union of the four lists and its images in
Corollary~\ref{cor:octmultipairorbit}.

For Proposition~\ref{prop:octmultithreehalf},
\rankfile{checks/octmultithreehalf.py}{\nolinkurl{checks/octmultithreehalf.py}} checks the
short orbits and the three pairs of moments with
\rankfile{checks/octmultithreehalf.cc}{\nolinkurl{checks/octmultithreehalf.cc}}.

For Proposition~\ref{prop:octmultiadjoint},
\rankfile{checks/octmultiadjoint.py}{\nolinkurl{checks/octmultiadjoint.py}} uses
\rankfile{checks/octmultiadjoint.cc}{\nolinkurl{checks/octmultiadjoint.cc}} for the Gram
and adjoint tests. It checks the overlap and combined
counts of Corollary~\ref{cor:octmultiadjoint}.

For Proposition~\ref{prop:octmultipairrows},
\rankfile{checks/octmultipairrows.py}{\nolinkurl{checks/octmultipairrows.py}} checks the
angular bounds and the row tests with
\rankfile{checks/octmultipairrows.cc}{\nolinkurl{checks/octmultipairrows.cc}}. It counts
the union of the four lists and its images in
Corollary~\ref{cor:octmultipairrows}.

For Proposition~\ref{prop:octmultimatchgram},
\rankfile{checks/octmultimatchgram.py}{\nolinkurl{checks/octmultimatchgram.py}} checks the
row and weight tests with
\rankfile{checks/octmultimatchgram.cc}{\nolinkurl{checks/octmultimatchgram.cc}}.
It also checks the overlap and the combined counts of
Corollary~\ref{cor:octmultimatchgram}.

For Proposition~\ref{prop:octmultibalance},
\rankfile{checks/octmultibalance.py}{\nolinkurl{checks/octmultibalance.py}} checks the
radical equation and signatures with
\rankfile{checks/octmultibalance.cc}{\nolinkurl{checks/octmultibalance.cc}}. It also checks
the intersection size and counts the union and its images in
Corollary~\ref{cor:octmultibalance}.

For Proposition~\ref{prop:octmultithreegram} and
Corollary~\ref{cor:octmultithreegram},
\rankfile{checks/octmultithreegram.py}{\nolinkurl{checks/octmultithreegram.py}} checks
the two groups at three half masses with
\rankfile{checks/octmultithreegram.cc}{\nolinkurl{checks/octmultithreegram.cc}} and
recomputes the combined counts.

For Proposition~\ref{prop:octmultipairtags} and
Corollary~\ref{cor:octmultipairtags},
\rankfile{checks/octmultipairtags.py}{\nolinkurl{checks/octmultipairtags.py}} checks
the signature and angular tests with
\rankfile{checks/octmultipairtags.cc}{\nolinkurl{checks/octmultipairtags.cc}} and
\rankfile{checks/octmultipairtags.txt}{\nolinkurl{checks/octmultipairtags.txt}} and
recomputes the combined counts.

For Proposition~\ref{prop:octmulticoordtest} and
Corollary~\ref{cor:octmulticoordtest},
\rankfile{checks/octmulticoordtest.py}{\nolinkurl{checks/octmulticoordtest.py}} checks
the parity of the global to local ratio with
\rankfile{checks/octmulticoordtest.cc}{\nolinkurl{checks/octmulticoordtest.cc}}, including
the combined count.

For Proposition~\ref{prop:octmultithreefinish} and
Corollary~\ref{cor:octmultithreefinish},
\rankfile{checks/octmultithreefinish.py}{\nolinkurl{checks/octmultithreefinish.py}} checks
the six coordinates at three half masses with
\rankfile{checks/octmultithreefinish.cc}{\nolinkurl{checks/octmultithreefinish.cc}} and
recomputes the combined counts.

For Proposition~\ref{prop:octmultimatchmix} and
Corollary~\ref{cor:octmultimatchmix},
\rankfile{checks/octmultimatchmix.py}{\nolinkurl{checks/octmultimatchmix.py}} checks
the mixed moments and coordinate congruences with
\rankfile{checks/octmultimatchmix.cc}{\nolinkurl{checks/octmultimatchmix.cc}} and
recomputes the combined counts.

For Proposition~\ref{prop:octmultiscalar} and
Corollary~\ref{cor:octmultiscalar},
\rankfile{checks/octmultiscalar.py}{\nolinkurl{checks/octmultiscalar.py}} checks
the mixed moments with
\rankfile{checks/octmultiscalar.cc}{\nolinkurl{checks/octmultiscalar.cc}} and
recomputes the combined counts.

For Proposition~\ref{prop:octmultimatchend} and
Corollary~\ref{cor:octmultimatchend},
\rankfile{checks/octmultimatchend.py}{\nolinkurl{checks/octmultimatchend.py}} checks
the energy inequalities and the local test with
\rankfile{checks/octmultimatchend.cc}{\nolinkurl{checks/octmultimatchend.cc}}, and counts
the three remaining lists.

For Proposition~\ref{prop:octmultipairsmall} and
Corollary~\ref{cor:octmultipairsmall},
\rankfile{checks/octmultipairsmall.py}{\nolinkurl{checks/octmultipairsmall.py}} verifies the
smaller groups calculation with
\rankfile{checks/octmultipairsmall.cc}{\nolinkurl{checks/octmultipairsmall.cc}} and counts
the union of the remaining lists.

For Proposition~\ref{prop:octmultipairregular} and
Corollary~\ref{cor:octmultipairregular},
\rankfile{checks/octmultipairregular.py}{\nolinkurl{checks/octmultipairregular.py}} verifies the
two energy bounds, uses
\rankfile{checks/octmultipairregular.cc}{\nolinkurl{checks/octmultipairregular.cc}} for the
regular groups and counts the remaining lists.

For Proposition~\ref{prop:octmultiexception} and
Corollary~\ref{cor:octmultiexception},
\rankfile{checks/octmultiexception.py}{\nolinkurl{checks/octmultiexception.py}} checks the
exceptions using \rankfile{checks/octmultiexception.cc}{\nolinkurl{checks/octmultiexception.cc}}
and counts the union.

For Proposition~\ref{prop:octmultirational},
\rankfile{checks/octmultirational.py}{\nolinkurl{checks/octmultirational.py}} checks the two
vacuum coordinates in the disjoint case.

For Proposition~\ref{prop:octmultilosspair},
\rankfile{checks/octmultilosspair.py}{\nolinkurl{checks/octmultilosspair.py}} verifies the two
denominators in \rankfile{checks/octmultilosspair.cc}{\nolinkurl{checks/octmultilosspair.cc}}.

For Proposition~\ref{prop:octmultilossangle},
\rankfile{checks/octmultilossangle.py}{\nolinkurl{checks/octmultilossangle.py}} verifies the
angle bounds in \rankfile{checks/octmultilossangle.txt}{\nolinkurl{checks/octmultilossangle.txt}}.

For Proposition~\ref{prop:octmultipairsaturate} and
Corollary~\ref{cor:octmultipairsaturate},
\rankfile{checks/octmultipairsaturate.py}{\nolinkurl{checks/octmultipairsaturate.py}} checks the
Gram equalities with \rankfile{checks/octmultipairsaturate.cc}{\nolinkurl{checks/octmultipairsaturate.cc}}
and counts the union of the lists.

For Proposition~\ref{prop:octmultilosstags} and
Corollary~\ref{cor:octmultilosstags},
\rankfile{checks/octmultilosstags.py}{\nolinkurl{checks/octmultilosstags.py}} checks the
smaller groups with \rankfile{checks/octmultilosstags.cc}{\nolinkurl{checks/octmultilosstags.cc}},
verifies the inequalities in \rankfile{checks/octmultilosstags.txt}{\nolinkurl{checks/octmultilosstags.txt}}
and counts the union.

For Proposition~\ref{prop:octmultipairwhole} and
Corollary~\ref{cor:octmultipairwhole},
\rankfile{checks/octmultipairwhole.py}{\nolinkurl{checks/octmultipairwhole.py}} checks both
integral supports using \rankfile{checks/octmultipairwhole.cc}{\nolinkurl{checks/octmultipairwhole.cc}}
and counts the union.

For Proposition~\ref{prop:octmultilossclose},
\rankfile{checks/octmultilossclose.py}{\nolinkurl{checks/octmultilossclose.py}} checks the remaining
common supports with \rankfile{checks/octmultilossclose.cc}{\nolinkurl{checks/octmultilossclose.cc}}.

For Proposition~\ref{prop:octmultihalfsigns},
\rankfile{checks/octmultihalfsigns.py}{\nolinkurl{checks/octmultihalfsigns.py}} checks the
nonintegral case with \rankfile{checks/octmultihalfsigns.cc}{\nolinkurl{checks/octmultihalfsigns.cc}}.

For Proposition~\ref{prop:octmultipairnine} and
Corollary~\ref{cor:octmultipairnine},
\rankfile{checks/octmultipairnine.py}{\nolinkurl{checks/octmultipairnine.py}} checks the mixed
moments with \rankfile{checks/octmultipairnine.cc}{\nolinkurl{checks/octmultipairnine.cc}}
and counts the union.

For Proposition~\ref{prop:octmultidisjoint} and
Corollary~\ref{cor:octmultidisjoint},
\rankfile{checks/octmultidisjoint.py}{\nolinkurl{checks/octmultidisjoint.py}} checks the
second support with \rankfile{checks/octmultidisjoint.cc}{\nolinkurl{checks/octmultidisjoint.cc}}
and counts the union.

For Proposition~\ref{prop:octmultiintegralpair},
\rankfile{checks/octmultiintegralpair.py}{\nolinkurl{checks/octmultiintegralpair.py}} checks the integral
alternative with \rankfile{checks/octmultiintegralpair.cc}{\nolinkurl{checks/octmultiintegralpair.cc}}.

For Proposition~\ref{prop:octmultilossadj},
\rankfile{checks/octmultilossadj.py}{\nolinkurl{checks/octmultilossadj.py}} checks the lower rotations
with \rankfile{checks/octmultilossadj.cc}{\nolinkurl{checks/octmultilossadj.cc}}.

For Proposition~\ref{prop:octmultilossq},
\rankfile{checks/octmultilossq.py}{\nolinkurl{checks/octmultilossq.py}} checks the estimates
with \rankfile{checks/octmultilossq.txt}{\nolinkurl{checks/octmultilossq.txt}}.

For Proposition~\ref{prop:octmultidisjointangle}
and Corollary~\ref{cor:octmultidisjointangle},
\rankfile{checks/octmultidisjointangle.py}{\nolinkurl{checks/octmultidisjointangle.py}} checks the residues
with \rankfile{checks/octmultidisjointangle.cc}{\nolinkurl{checks/octmultidisjointangle.cc}} and
the inequalities of \rankfile{checks/octmultidisjointangle.txt}{\nolinkurl{checks/octmultidisjointangle.txt}},
then counts the union.

For Proposition~\ref{prop:octmultipairmixed} and
Corollary~\ref{cor:octmultipairmixed},
\rankfile{checks/octmultipairmixed.py}{\nolinkurl{checks/octmultipairmixed.py}} checks the mixed
powers with \rankfile{checks/octmultipairmixed.cc}{\nolinkurl{checks/octmultipairmixed.cc}}
and counts the union.

For Proposition~\ref{prop:octmultisevenrows} and
Corollary~\ref{cor:octmultisevenrows},
\rankfile{checks/octmultisevenrows.py}{\nolinkurl{checks/octmultisevenrows.py}} checks the bounds
in \rankfile{checks/octmultisevenrows.txt}{\nolinkurl{checks/octmultisevenrows.txt}} and counts
the union.

For Proposition~\ref{prop:octmultiflat} and
Corollary~\ref{cor:octmultiflat},
\rankfile{checks/octmultiflat.py}{\nolinkurl{checks/octmultiflat.py}} checks the
second support with \rankfile{checks/octmultiflat.cc}{\nolinkurl{checks/octmultiflat.cc}}
and counts the union.

For Proposition~\ref{prop:octmultihalfrow},
\rankfile{checks/octmultihalfrow.py}{\nolinkurl{checks/octmultihalfrow.py}} checks the shape
of the support with \rankfile{checks/octmultihalfrow.cc}{\nolinkurl{checks/octmultihalfrow.cc}}.

For Proposition~\ref{prop:octmultipairjoint}
and Corollary~\ref{cor:octmultipairjoint},
\rankfile{checks/octmultipairjoint.py}{\nolinkurl{checks/octmultipairjoint.py}} checks the real
bounds, matches the two supports using
\rankfile{checks/octmultipairjoint.cc}{\nolinkurl{checks/octmultipairjoint.cc}} and counts
the union.

For Proposition~\ref{prop:octmultihalfclose}
and Corollary~\ref{cor:octmultihalfclose},
\rankfile{checks/octmultihalfclose.py}{\nolinkurl{checks/octmultihalfclose.py}} checks the
coordinate products with \rankfile{checks/octmultihalfclose.cc}{\nolinkurl{checks/octmultihalfclose.cc}}.

For Proposition~\ref{prop:octmultidifference}
and Corollary~\ref{cor:octmultidifference},
\rankfile{checks/octmultidifference.py}{\nolinkurl{checks/octmultidifference.py}} verifies the
inequalities in \rankfile{checks/octmultidifference.txt}{\nolinkurl{checks/octmultidifference.txt}}
and counts the union.

For Proposition~\ref{prop:octmultipairpeak}
and Corollary~\ref{cor:octmultipairpeak},
the driver \rankfile{checks/octmultipairpeak.py}{\nolinkurl{checks/octmultipairpeak.py}} checks the
bounds in \rankfile{checks/octmultipairpeak.txt}{\nolinkurl{checks/octmultipairpeak.txt}}. It uses
\rankfile{checks/octmultipairpeak.cc}{\nolinkurl{checks/octmultipairpeak.cc}} for the primitive cases
and then counts the union.

For Proposition~\ref{prop:octmultifixedphase}
and Corollary~\ref{cor:octmultifixedphase},
\rankfile{checks/octmultifixedphase.py}{\nolinkurl{checks/octmultifixedphase.py}} verifies the endpoint
minima, tests the action at five with
\rankfile{checks/octmultifixedphase.cc}{\nolinkurl{checks/octmultifixedphase.cc}} and counts the union.

For Proposition~\ref{prop:octmultitwins},
\rankfile{checks/octmultitwins.py}{\nolinkurl{checks/octmultitwins.py}} verifies the real
bounds in \rankfile{checks/octmultitwins.txt}{\nolinkurl{checks/octmultitwins.txt}} and
checks the two pairs with \rankfile{checks/octmultitwins.cc}{\nolinkurl{checks/octmultitwins.cc}}.

For Proposition~\ref{prop:octmultipairedshift}
and Corollary~\ref{cor:octmultipairedshift},
\rankfile{checks/octmultipairedshift.py}{\nolinkurl{checks/octmultipairedshift.py}} checks the two endpoint
bounds and counts the lifts and their images.

For Proposition~\ref{prop:octmultifourmodes}
and Corollary~\ref{cor:octmultifourmodes},
\rankfile{checks/octmultifourmodes.py}{\nolinkurl{checks/octmultifourmodes.py}} runs
\rankfile{checks/octmultifourmodes.cc}{\nolinkurl{checks/octmultifourmodes.cc}} when the four masses
$b_8,b_{24},b_{40},b_{120}$ are positive and counts the
union of the four disjoint lists and its images.

For Proposition~\ref{prop:octmultiphaseangle}
and Corollary~\ref{cor:octmultiphaseangle},
\rankfile{checks/octmultiphaseangle.py}{\nolinkurl{checks/octmultiphaseangle.py}} uses
\rankfile{checks/octmultiphaseangle.txt}{\nolinkurl{checks/octmultiphaseangle.txt}} to verify
the six inequalities and counts the images.

For Proposition~\ref{prop:octmultisevencontact}
and Corollary~\ref{cor:octmultisevencontact},
\rankfile{checks/octmultisevencontact.py}{\nolinkurl{checks/octmultisevencontact.py}} verifies the
bounds in \rankfile{checks/octmultisevencontact.txt}{\nolinkurl{checks/octmultisevencontact.txt}},
runs \rankfile{checks/octmultisevencontact.cc}{\nolinkurl{checks/octmultisevencontact.cc}}
and counts the four lists.

For Proposition~\ref{prop:octmultisevenlead}
and Corollary~\ref{cor:octmultisevenlead},
\rankfile{checks/octmultisevenlead.py}{\nolinkurl{checks/octmultisevenlead.py}} uses the
inequalities in \rankfile{checks/octmultisevenlead.txt}{\nolinkurl{checks/octmultisevenlead.txt}},
runs \rankfile{checks/octmultisevenlead.cc}{\nolinkurl{checks/octmultisevenlead.cc}}
and counts the four lists.

For Proposition~\ref{prop:octmultiphaseorbits}
and Corollary~\ref{cor:octmultiphaseorbits},
\rankfile{checks/octmultiphaseorbits.py}{\nolinkurl{checks/octmultiphaseorbits.py}} verifies the
two minima on the four profiles and counts the lifts.

For Proposition~\ref{prop:octmultipairbalanced}
and Corollary~\ref{cor:octmultipairbalanced},
\rankfile{checks/octmultipairbalanced.py}{\nolinkurl{checks/octmultipairbalanced.py}} runs the balanced
phase tests of \rankfile{checks/octmultipairbalanced.cc}{\nolinkurl{checks/octmultipairbalanced.cc}}
and counts the four lists.

For Proposition~\ref{prop:octmultifourparity}
and Corollary~\ref{cor:octmultifourparity},
\rankfile{checks/octmultifourparity.py}{\nolinkurl{checks/octmultifourparity.py}} verifies the
bounds in \rankfile{checks/octmultifourparity.txt}{\nolinkurl{checks/octmultifourparity.txt}}, runs
\rankfile{checks/octmultifourparity.cc}{\nolinkurl{checks/octmultifourparity.cc}} and counts the lists.

For Proposition~\ref{prop:octmultifourpure},
\rankfile{checks/octmultifourpure.py}{\nolinkurl{checks/octmultifourpure.py}} verifies the
relative unit bounds and the angular inequalities and counts
the lifts in the second list. For Corollary~\ref{cor:octmultifourpure},
\rankfile{checks/octmultiphasesplit.py}{\nolinkurl{checks/octmultiphasesplit.py}}
combines this list with the other three and counts the distinct
lifts, projection indices, orders and lattices in the union.

For Proposition~\ref{prop:octmultiphasesplit}
and Corollary~\ref{cor:octmultiphasesplit},
\rankfile{checks/octmultiphasesplit.py}{\nolinkurl{checks/octmultiphasesplit.py}} checks the two
vacuum bounds and counts the lifts.

For Proposition~\ref{prop:octmultiphaseclose}
and Corollary~\ref{cor:octmultiphaseclose},
\rankfile{checks/octmultiphaseclose.py}{\nolinkurl{checks/octmultiphaseclose.py}} uses
\rankfile{checks/octmultiphaseclose.cc}{\nolinkurl{checks/octmultiphaseclose.cc}} for the unit
residues at five and counts the union of the three lists
and its images.

For Proposition~\ref{prop:octmultisevenshift}
and Corollary~\ref{cor:octmultisevenshift},
\rankfile{checks/octmultisevenshift.py}{\nolinkurl{checks/octmultisevenshift.py}} verifies the
phase bounds, runs \rankfile{checks/octmultisevenshift.cc}{\nolinkurl{checks/octmultisevenshift.cc}}
and counts the resulting lists.

For Proposition~\ref{prop:octmultifourjoint}
and Corollary~\ref{cor:octmultifourjoint},
\rankfile{checks/octmultifourjoint.py}{\nolinkurl{checks/octmultifourjoint.py}} runs
\rankfile{checks/octmultifourjoint.cc}{\nolinkurl{checks/octmultifourjoint.cc}} to match the
residues and counts the lifts.

For Proposition~\ref{prop:octmultisevenbits}
and Corollary~\ref{cor:octmultisevenbits},
\rankfile{checks/octmultisevenbits.py}{\nolinkurl{checks/octmultisevenbits.py}} verifies the
angular inequalities and uses \rankfile{checks/octmultisevenbits.cc}{\nolinkurl{checks/octmultisevenbits.cc}}
for the joint coordinates.

For Proposition~\ref{prop:octmultipairtransport}
and Corollary~\ref{cor:octmultipairtransport},
\rankfile{checks/octmultipairtransport.py}{\nolinkurl{checks/octmultipairtransport.py}} checks the
bounds in \rankfile{checks/octmultipairtransport.txt}{\nolinkurl{checks/octmultipairtransport.txt}} and
calls \rankfile{checks/octmultipairtransport.cc}{\nolinkurl{checks/octmultipairtransport.cc}} for the
row congruences.

For Proposition~\ref{prop:octmultifouravoid}
and Corollary~\ref{cor:octmultifouravoid},
\rankfile{checks/octmultifouravoid.py}{\nolinkurl{checks/octmultifouravoid.py}} checks the bounds
on the signed sums and uses \rankfile{checks/octmultifouravoid.cc}{\nolinkurl{checks/octmultifouravoid.cc}}
for the signatures and local rows.

For Proposition~\ref{prop:octmultifourmesh}
and Corollary~\ref{cor:octmultifourmesh},
\rankfile{checks/octmultifourmesh.py}{\nolinkurl{checks/octmultifourmesh.py}} verifies the two
bounds on $\Delta$. It uses \rankfile{checks/octmultifourmesh.cc}{\nolinkurl{checks/octmultifourmesh.cc}}
for the tuples and the odd linear test.

For Proposition~\ref{prop:octmultifourgroups}
and Corollary~\ref{cor:octmultifourgroups},
\rankfile{checks/octmultifourgroups.py}{\nolinkurl{checks/octmultifourgroups.py}} runs
\rankfile{checks/octmultifourgroups.cc}{\nolinkurl{checks/octmultifourgroups.cc}} on the
common support and counts the remaining lifts.

For Proposition~\ref{prop:octmultifourfinish}
and Corollary~\ref{cor:octmultifourfinish},
\rankfile{checks/octmultifourfinish.py}{\nolinkurl{checks/octmultifourfinish.py}} checks the
multipliers of \rankfile{checks/octmultifourfinish.txt}{\nolinkurl{checks/octmultifourfinish.txt}}
and uses \rankfile{checks/octmultifourfinish.cc}{\nolinkurl{checks/octmultifourfinish.cc}}
for the odd primes.

For Proposition~\ref{prop:octmultiquarterloss}
and Corollary~\ref{cor:octmultiquarterloss},
\rankfile{checks/octmultiquarterloss.py}{\nolinkurl{checks/octmultiquarterloss.py}} verifies
the bound on $\Delta$ and the count.

For Proposition~\ref{prop:octmultipairdefects},
\rankfile{checks/octmultipairdefects.py}{\nolinkurl{checks/octmultipairdefects.py}} checks
the vacuum row for unequal norms using
\rankfile{checks/octmultipairdefects.cc}{\nolinkurl{checks/octmultipairdefects.cc}}.

For Proposition~\ref{prop:octmultisevenpeak}
and Corollary~\ref{cor:octmultisevenpeak},
\rankfile{checks/octmultisevenpeak.py}{\nolinkurl{checks/octmultisevenpeak.py}} verifies
the angular bounds and runs \rankfile{checks/octmultisevenpeak.cc}{\nolinkurl{checks/octmultisevenpeak.cc}}
on the rows at eight and $120$.

For Lemma~\ref{lem:octmultiquarterframe},
Proposition~\ref{prop:octmultiquarterframe} and
Corollary~\ref{cor:octmultiquarterframe},
\rankfile{checks/octmultiquarterframe.py}{\nolinkurl{checks/octmultiquarterframe.py}} uses
\rankfile{checks/octmultiquarterframe.cc}{\nolinkurl{checks/octmultiquarterframe.cc}} for the
integral columns and the primitive tuples.

For Proposition~\ref{prop:octmultiquarterthird}
and Corollary~\ref{cor:octmultiquarterthird},
\rankfile{checks/octmultiquarterthird.py}{\nolinkurl{checks/octmultiquarterthird.py}}
verifies the loss bound, counts the remaining projections
and checks the relative unit inequalities here and in
Proposition~\ref{prop:octmultiquarterdiagonal}.

For Proposition~\ref{prop:octmultisevenlow}
and Corollary~\ref{cor:octmultisevenlow},
\rankfile{checks/octmultisevenlow.py}{\nolinkurl{checks/octmultisevenlow.py}} proves the
two angular bounds and runs \rankfile{checks/octmultisevenlow.cc}{\nolinkurl{checks/octmultisevenlow.cc}}
on the $480$ lifts with the given profile.

For Proposition~\ref{prop:octmultisevenhigh}
and Corollary~\ref{cor:octmultisevenhigh},
the two profiles are tested in \rankfile{checks/octmultisevenhigh.cc}{\nolinkurl{checks/octmultisevenhigh.cc}}.
The driver \rankfile{checks/octmultisevenhigh.py}{\nolinkurl{checks/octmultisevenhigh.py}} checks the
bounds without contact using the coefficients in
\rankfile{checks/octmultisevenhigh.txt}{\nolinkurl{checks/octmultisevenhigh.txt}}.

For Proposition~\ref{prop:octmultiquarterpropagate},
\rankfile{checks/octmultiquarterpropagate.py}{\nolinkurl{checks/octmultiquarterpropagate.py}} checks
the denominator and induction ratios using
\rankfile{checks/octmultiquarterpropagate.cc}{\nolinkurl{checks/octmultiquarterpropagate.cc}}.

For Proposition~\ref{prop:octmultiquarterfour},
\rankfile{checks/octmultiquarterfour.py}{\nolinkurl{checks/octmultiquarterfour.py}} verifies the induction
congruences and counts the possible rows at denominator four,
using \rankfile{checks/octmultiquarterfour.cc}{\nolinkurl{checks/octmultiquarterfour.cc}}.

For Proposition~\ref{prop:octmultisevenpieces}
and Corollary~\ref{cor:octmultisevenpieces},
\rankfile{checks/octmultisevenpieces.py}{\nolinkurl{checks/octmultisevenpieces.py}} checks the angular
bounds in \rankfile{checks/octmultisevenpieces.txt}{\nolinkurl{checks/octmultisevenpieces.txt}}
and runs \rankfile{checks/octmultisevenpieces.cc}{\nolinkurl{checks/octmultisevenpieces.cc}}
for the restrictions of the Weyl column.

For Proposition~\ref{prop:octmultisevenlastx}
and Corollary~\ref{cor:octmultisevenlastx},
\rankfile{checks/octmultisevenlastx.py}{\nolinkurl{checks/octmultisevenlastx.py}} checks the angular
bounds in \rankfile{checks/octmultisevenlastx.txt}{\nolinkurl{checks/octmultisevenlastx.txt}} and runs
\rankfile{checks/octmultisevenlastx.cc}{\nolinkurl{checks/octmultisevenlastx.cc}} on the three profiles.

For Proposition~\ref{prop:octmultiquarterlink},
\rankfile{checks/octmultiquarterlink.py}{\nolinkurl{checks/octmultiquarterlink.py}} counts the
candidates for the distinguished group and checks the
two other parts on each column by
\rankfile{checks/octmultiquarterlink.cc}{\nolinkurl{checks/octmultiquarterlink.cc}}.

For Proposition~\ref{prop:octmultisevenforty}
and Corollary~\ref{cor:octmultisevenforty},
\rankfile{checks/octmultisevenforty.py}{\nolinkurl{checks/octmultisevenforty.py}} invokes
\rankfile{checks/octmultisevenforty.cc}{\nolinkurl{checks/octmultisevenforty.cc}} for the span
test at the primitive phases.

For Proposition~\ref{prop:octmultiquarterglobal},
\rankfile{checks/octmultiquarterglobal.py}{\nolinkurl{checks/octmultiquarterglobal.py}} checks the pairing
of the four columns using \rankfile{checks/octmultiquarterglobal.cc}{\nolinkurl{checks/octmultiquarterglobal.cc}}.

For Proposition~\ref{prop:octmultipairisolate}
and Corollary~\ref{cor:octmultipairisolate},
\rankfile{checks/octmultipairisolate.py}{\nolinkurl{checks/octmultipairisolate.py}} verifies the
separation of supports and projection conditions at three
by \rankfile{checks/octmultipairisolate.cc}{\nolinkurl{checks/octmultipairisolate.cc}}.

For Proposition~\ref{prop:octmultipairfive}
and Corollary~\ref{cor:octmultipairfive},
\rankfile{checks/octmultipairfive.py}{\nolinkurl{checks/octmultipairfive.py}} tests the support
of the column at index three against the induction blocks
at five using \rankfile{checks/octmultipairfive.cc}{\nolinkurl{checks/octmultipairfive.cc}}.

For Proposition~\ref{prop:octmultisevenloss}
and Corollary~\ref{cor:octmultisevenloss},
\rankfile{checks/octmultisevenloss.py}{\nolinkurl{checks/octmultisevenloss.py}} tests the
angular bounds in \rankfile{checks/octmultisevenloss.txt}{\nolinkurl{checks/octmultisevenloss.txt}}
and checks contact at three and the repeated groups using
\rankfile{checks/octmultisevenloss.cc}{\nolinkurl{checks/octmultisevenloss.cc}}.

For Proposition~\ref{prop:octmultisevenend}
and Corollary~\ref{cor:octmultisevenend},
\rankfile{checks/octmultisevenend.py}{\nolinkurl{checks/octmultisevenend.py}} reads the
first rotation columns for the parity test and counts
the union of the two other lists and its images.

For Proposition~\ref{prop:octmultiquartermatch},
\rankfile{checks/octmultiquartermatch.py}{\nolinkurl{checks/octmultiquartermatch.py}} checks
the three groups, moments and odd powers at denominator
four using \rankfile{checks/octmultiquartermatch.cc}{\nolinkurl{checks/octmultiquartermatch.cc}}.

For Proposition~\ref{prop:octmultipairtwoshift}
and Corollary~\ref{cor:octmultipairtwoshift},
\rankfile{checks/octmultipairtwoshift.py}{\nolinkurl{checks/octmultipairtwoshift.py}} checks the two
signatures by \rankfile{checks/octmultipairtwoshift.cc}{\nolinkurl{checks/octmultipairtwoshift.cc}}
and the bounds in \rankfile{checks/octmultipairtwoshift.txt}{\nolinkurl{checks/octmultipairtwoshift.txt}}.

For Proposition~\ref{prop:octmultiquarterequal},
the check on the three groups at denominator four uses
\rankfile{checks/octmultiquarterequal.py}{\nolinkurl{checks/octmultiquarterequal.py}} with the
parities in \rankfile{checks/octmultiquarterequal.cc}{\nolinkurl{checks/octmultiquarterequal.cc}}.

For Proposition~\ref{prop:octmultiquarterlarge}
and Corollary~\ref{cor:octmultiquarterlarge},
\rankfile{checks/octmultiquarterlarge.py}{\nolinkurl{checks/octmultiquarterlarge.py}}
checks the energy and Cauchy bounds on the three profiles
of mass three quarters and counts the surviving lifts.

For Lemmas~\ref{lem:octmultiquarterexchange}
and~\ref{lem:octmultiquarterouter} the two parity tests use \rankfile{checks/octmultiquarterouter.py}{\nolinkurl{checks/octmultiquarterouter.py}}
with the row calculations in
\rankfile{checks/octmultiquarterouter.cc}{\nolinkurl{checks/octmultiquarterouter.cc}}.

For Proposition~\ref{prop:octmultipairtworanks}
and Corollary~\ref{cor:octmultipairtworanks},
\rankfile{checks/octmultipairtworanks.py}{\nolinkurl{checks/octmultipairtworanks.py}}
checks the bounds in \rankfile{checks/octmultipairtworanks.txt}{\nolinkurl{checks/octmultipairtworanks.txt}}
and runs the row and residue tests in
\rankfile{checks/octmultipairtworanks.cc}{\nolinkurl{checks/octmultipairtworanks.cc}}.

For Proposition~\ref{prop:octmultiquartergram},
\rankfile{checks/octmultiquartergram.py}{\nolinkurl{checks/octmultiquartergram.py}} invokes the verifier in
\rankfile{checks/octmultiquartergram.cc}{\nolinkurl{checks/octmultiquartergram.cc}} for the
integral blocks on the three regular groups and
the two signs of the compressed Weyl form.

For Proposition~\ref{prop:octmultiquarterfull},
\rankfile{checks/octmultiquarterfull.py}{\nolinkurl{checks/octmultiquarterfull.py}} invokes the verifier in
\rankfile{checks/octmultiquarterfull.cc}{\nolinkurl{checks/octmultiquarterfull.cc}} to test the
odd coefficients of the global entries after saturation.

For Proposition~\ref{prop:octmultiquarterdouble},
\rankfile{checks/octmultiquarterdouble.py}{\nolinkurl{checks/octmultiquarterdouble.py}} runs the
doubled norm test in
\rankfile{checks/octmultiquarterdouble.cc}{\nolinkurl{checks/octmultiquarterdouble.cc}}.

In Proposition~\ref{prop:octmultiquarterapart}
the mask and leading test uses \rankfile{checks/octmultiquarterapart.py}{\nolinkurl{checks/octmultiquarterapart.py}}
with \rankfile{checks/octmultiquarterapart.cc}{\nolinkurl{checks/octmultiquarterapart.cc}}.

In Proposition~\ref{prop:octmultipairtrace}
and Corollary~\ref{cor:octmultipairtrace},
\rankfile{checks/octmultipairtrace.py}{\nolinkurl{checks/octmultipairtrace.py}}
runs the parity test of \rankfile{checks/octmultipairtrace.cc}{\nolinkurl{checks/octmultipairtrace.cc}}.

For Proposition~\ref{prop:octmultiquarternear},
\rankfile{checks/octmultiquarternear.py}{\nolinkurl{checks/octmultiquarternear.py}}
checks the lower bound on the first coordinate at five.

For Proposition~\ref{prop:octmultiquartercommon},
\rankfile{checks/octmultiquartercommon.py}{\nolinkurl{checks/octmultiquartercommon.py}}
checks divisibility on the twist-one rows by adjoining one
congruence to the row system.

For Lemma~\ref{lem:octmultiquartereight},
\rankfile{checks/octmultiquartereight.py}{\nolinkurl{checks/octmultiquartereight.py}}
checks the signatures at valuation zero and the entries at twelve
for the two lattices permitting the first signature.

For Lemma~\ref{lem:octmultiquarterangle},
\rankfile{checks/octmultiquarterangle.py}{\nolinkurl{checks/octmultiquarterangle.py}} tests the rational
bounds on the six columns simultaneously.

For Proposition~\ref{prop:octmultiquarterzero},
\rankfile{checks/octmultiquarterzero.py}{\nolinkurl{checks/octmultiquarterzero.py}}
tests all partitions of the four active indices into singletons
and pairs in the case of even columns.

For Lemma~\ref{lem:octmultiquarterminus}
and Corollary~\ref{cor:octmultiquarterminus},
\rankfile{checks/octmultiquarterminus.py}{\nolinkurl{checks/octmultiquarterminus.py}} tests the rows
at negative indicators and the two masks at signature one.

For Lemma~\ref{lem:octmultiquartercost}
and Corollary~\ref{cor:octmultiquartercost},
\rankfile{checks/octmultiquartercost.py}{\nolinkurl{checks/octmultiquartercost.py}} checks the two
weighted comparisons by the same endpoint method.

For Lemma~\ref{lem:octmultiquarterpartner},
\rankfile{checks/octmultiquarterpartner.py}{\nolinkurl{checks/octmultiquarterpartner.py}} tests negative
positions on the short columns, using also the trace condition
on half the forgotten class.

For Lemma~\ref{lem:octmultiquarterrealcost},
\rankfile{checks/octmultiquarterrealcost.py}{\nolinkurl{checks/octmultiquarterrealcost.py}} verifies the
weighted inequality at the first dyadic level of conductor
eight, together with the three remaining error bounds.

For Lemmas~\ref{lem:octmultiquarterresidue}
and~\ref{lem:octmultiquarterreal},
\rankfile{checks/octmultiquarterreal.py}{\nolinkurl{checks/octmultiquarterreal.py}} checks the residues
at $n_Y=4$ in the six small masks and the possible matches
on $t_2$ with the leading coefficient at three.

For Proposition~\ref{prop:octmultiquartercharge},
\rankfile{checks/octmultiquartercharge.py}{\nolinkurl{checks/octmultiquartercharge.py}} verifies the
weighted comparison after using indicator balance at twelve.

For Proposition~\ref{prop:octmultipairbudget},
\rankfile{checks/octmultipairbudget.py}{\nolinkurl{checks/octmultipairbudget.py}} verifies the profiles
with \rankfile{checks/octmultipairbudget.cc}{\nolinkurl{checks/octmultipairbudget.cc}}, the bounds with
\rankfile{checks/octmultipairbudget.txt}{\nolinkurl{checks/octmultipairbudget.txt}} and the nine pairs
of errors.

For Proposition~\ref{prop:octmultiquarterclose}
and Corollary~\ref{cor:octmultiquarterclose},
\rankfile{checks/octmultiquarterclose.py}{\nolinkurl{checks/octmultiquarterclose.py}} verifies the matches
of \rankfile{checks/octmultiquarterclose.cc}{\nolinkurl{checks/octmultiquarterclose.cc}} and counts
the images of the lifts in the two pairs.

For Proposition~\ref{prop:octmultipairhigh} and
Corollary~\ref{cor:octmultipairhigh},
\rankfile{checks/octmultipairhigh.py}{\nolinkurl{checks/octmultipairhigh.py}} uses
\rankfile{checks/octmultipairhigh.cc}{\nolinkurl{checks/octmultipairhigh.cc}} to match
the supports and test the congruence. It counts the
three disjoint lists with \rankfile{checks/octmultipairlists.py}{\nolinkurl{checks/octmultipairlists.py}},
including the profile in Section~\ref{sec:octmultipairforced}.

After Proposition~\ref{prop:octmultipairfinaleight},
\rankfile{checks/octmultipairfinaleight.py}{\nolinkurl{checks/octmultipairfinaleight.py}} extracts the
last profile, counts the union in
Corollary~\ref{cor:octmultipairfinaleight} and verifies
the two sets of lifts in Section~\ref{sec:octmultipairsquare}.

For Proposition~\ref{prop:octmultipaircontact}
and Lemma~\ref{lem:octmultipaircontact},
\rankfile{checks/octmultipaircontact.py}{\nolinkurl{checks/octmultipaircontact.py}} verifies the cubes
on induction and on groups of four with
\rankfile{checks/octmultipaircontact.cc}{\nolinkurl{checks/octmultipaircontact.cc}}.

For Proposition~\ref{prop:octmultipairhalf},
\rankfile{checks/octmultipairhalf.py}{\nolinkurl{checks/octmultipairhalf.py}} checks the angular
inequality and runs \rankfile{checks/octmultipairhalf.cc}{\nolinkurl{checks/octmultipairhalf.cc}}
for the ten lists and the repeated orbit. It counts the
remaining lifts in Corollary~\ref{cor:octmultipairhalf}.
The counts for the surviving profile in
Corollary~\ref{cor:octmultipairsquare} are checked by
\rankfile{checks/octmultipairfinaleight.py}{\nolinkurl{checks/octmultipairfinaleight.py}}.

For Proposition~\ref{prop:octmultipairweak},
\rankfile{checks/octmultipairweak.py}{\nolinkurl{checks/octmultipairweak.py}} checks the four
witnesses in \rankfile{checks/octmultipairweak.txt}{\nolinkurl{checks/octmultipairweak.txt}}
and runs \rankfile{checks/octmultipairweak.cc}{\nolinkurl{checks/octmultipairweak.cc}} on the
integral supports.

For Proposition~\ref{prop:octmultipairshapes},
\rankfile{checks/octmultipairshapes.py}{\nolinkurl{checks/octmultipairshapes.py}} derives the $63$
lists with \rankfile{checks/octmultipairshapes.cc}{\nolinkurl{checks/octmultipairshapes.cc}}
and compares them with
\rankfile{checks/octmultipairshapes.txt}{\nolinkurl{checks/octmultipairshapes.txt}}.

For Lemma~\ref{lem:octmultipairlimits},
\rankfile{checks/octmultipairlimits.py}{\nolinkurl{checks/octmultipairlimits.py}} verifies the
two bounds for the right endpoint and the seven estimates
on the modes.

For Proposition~\ref{prop:octmultipairweights},
\rankfile{checks/octmultipairweights.py}{\nolinkurl{checks/octmultipairweights.py}} counts the two
weights on the lists of
Proposition~\ref{prop:octmultipairshapes}.

For Proposition~\ref{prop:octmultipairresidue},
\rankfile{checks/octmultipairresidue.py}{\nolinkurl{checks/octmultipairresidue.py}} checks the
residues of the local ratios by
\rankfile{checks/octmultipairresidue.cc}{\nolinkurl{checks/octmultipairresidue.cc}}.

The signed groups of Proposition~\ref{prop:octmultipairsigncost}
are computed by \rankfile{checks/octmultipairsigncost.cc}{\nolinkurl{checks/octmultipairsigncost.cc}}.
The indicator and angular bounds are applied in
\rankfile{checks/octmultipairsigncost.py}{\nolinkurl{checks/octmultipairsigncost.py}}.

For the supports and signatures in
Proposition~\ref{prop:octmultipairlocalsets} run
\rankfile{checks/octmultipairlocalsets.py}{\nolinkurl{checks/octmultipairlocalsets.py}}. The calculation
in \rankfile{checks/octmultipairlocalsets.cc}{\nolinkurl{checks/octmultipairlocalsets.cc}} includes
the indicator restriction.

For Lemma~\ref{lem:octmultipairquartercost},
\rankfile{checks/octmultipairquartercost.py}{\nolinkurl{checks/octmultipairquartercost.py}} verifies
both bounds on the squared errors.

Both moment tests use
\rankfile{checks/octmultipairglobal.cc}{\nolinkurl{checks/octmultipairglobal.cc}}
(Propositions~\ref{prop:octmultipairglobal}
and~\ref{prop:octmultipairdoubleglobal}).
For the count in Corollary~\ref{cor:octmultipairglobal}
use \rankfile{checks/octmultipairglobal.py}{\nolinkurl{checks/octmultipairglobal.py}}.

The two weighted bounds of
Proposition~\ref{prop:octmultipairtwocost} are checked in
\rankfile{checks/octmultipairtwocost.py}{\nolinkurl{checks/octmultipairtwocost.py}}.

For Proposition~\ref{prop:octmultipaircodes} use
\rankfile{checks/octmultipaircodes.py}{\nolinkurl{checks/octmultipaircodes.py}}. The enumeration
of the residue classes and their moments is in
\rankfile{checks/octmultipaircodes.cc}{\nolinkurl{checks/octmultipaircodes.cc}}.

The joint estimate and the final strict inequalities of
Proposition~\ref{prop:octmultipairlastangle} are verified by
\rankfile{checks/octmultipairlastangle.py}{\nolinkurl{checks/octmultipairlastangle.py}}.

For Proposition~\ref{prop:octmultifamilies},
\rankfile{checks/octmultifamilies.py}{\nolinkurl{checks/octmultifamilies.py}} checks the affine
sign conditions on the whole list, then the intersections
with
\rankfile{checks/octmultifamilies.py\#L14-L42}{$84$ lists}
from the later calculations. The
\rankfile{checks/octmultifamilies.py\#L138-L140}{intermediate files}
are generated by \rankfile{checks/octmultisplit.py}{\nolinkurl{checks/octmultisplit.py}}
and \rankfile{checks/octmultiproper.py}{\nolinkurl{checks/octmultiproper.py}}.

\subsection{Independent comparison with the Anyon Atlas}
\label{sec:anyoncomparison}

We compare the modular data with the bosonic
catalogue of the \emph{Anyon Atlas}
\cite{AnyonAtlas,LearnAnyon}. The comparison uses
the public \href{https://anyonatlas.org/data-v2-compact/catalog/manifest.json}{manifest}
dated 17 November 2026, with payload
\rankfile{checks/compare_anyon.py\#L19}{\texttt{p-a9cbe6689c07383d}}. It is separate from
all the proofs. In particular, an absence here
has no bearing on categorifiability. See
\cite[\S3]{LearnAnyon} on the coverage of the search.
The optional program \rankfile{checks/compare_anyon.py}{\nolinkurl{checks/compare_anyon.py}}
specifies the edition by hashes and includes the
permutations for both matches.

\paragraph{Rank twenty-six.}
The common center identified in
Theorem~\ref{thm:q4tube} is absent even up to
Galois conjugacy, as is the other datum of
Theorem~\ref{thm:thirteendata}. In the
\href{https://anyonatlas.org/data-v2-compact/p-a9cbe6689c07383d/catalog/bosonic/core/007.json?v=50aa2c6e52b921c12c7f}{rank file},
the orders of $T$ among the $3000$ records of
rank $26$ are
\[
\begin{gathered}
14,\ 15,\ 17,\ 24,\ 30,\ 48,\ 49,\ 52,\ 53,\ 56,\ 60,\ 64,\ 65,\ 80,\\
90,\ 92,\ 108,\ 112,\ 115,\ 135,\ 152,\ 180,\ 240,\ 280,\ 304,\ 320,\ 621,\ 760 .
\end{gathered}
\]
Here the order is $156$. Independently, the
largest fusion coefficient among those records
is $16$, whereas both data here have maximum
$100$. Both tests are invariant under a change
of embedding. Likewise the rank-$36$ records have
maximum at most $88$, below $130$ in
Theorem~\ref{thm:rotdata}. At rank $22$ the recorded
Frobenius--Perron global dimensions are below
$325182$, whereas $(16d)^2>455160$ in
Theorem~\ref{thm:fortytwo}.

\paragraph{Two exact matches.}
We use zero-based indices within the records.
Multiplying each catalogue $S$ by the corresponding
$S_{00}$ of this paper, we obtain equality of the
entire $S,T$ after a common permutation, over
$\Q(\zeta_{96})$ and $\Q(\zeta_7)$ respectively.
\begin{itemize}
\item The rank-$20$ data of
Theorem~\ref{thm:qcompletion} agree with
\href{https://anyonatlas.org/data/B20-02148}{\texttt{B20-02148}}.
The underlying object required in
Theorem~\ref{thm:q20} has support
$\{0,7,11,18\}$. It is the unique candidate listed
in the condensation data of that record.
\item The rank-$42$ center of No.~133 agrees in
modular data with
\href{https://anyonatlas.org/data/B42-27252}{\texttt{B42-27252}},
for which the catalogue gives the realization
$\mathrm{PSU}(7)_7$. Under the indicated permutation
the support of \eqref{eq:cclag} is
$\{0,19,20,21,22,28,29,36\}$. The record lists
$35$ multiplicity-free candidates of length eight.
\end{itemize}
For the first match use Theorems~\ref{thm:q20}
and~\ref{thm:quaternionconstruction}. For the second,
Theorem~\ref{thm:b27} gives the category independently,
since modular data alone do not identify braided categories.%
\section*{Acknowledgments}
We thank Huixuan He for identifying the error in the local
character at two in Proposition~\ref{prop:frforty} and for
communicating the fusion rules \eqref{eq:heforty} and the
two-orbit construction underlying Theorem~\ref{thm:heforty}.
He also communicated the rank and odd twist exponents of
the centralizer in Proposition~\ref{prop:heorient}.
Kai Wang independently developed the trace argument
at conductor sixteen in
Theorem~\ref{thm:quarticdyadpair}, the signed mass bound
in Lemma~\ref{lem:qsignedmass}, the Fourier estimate in
Proposition~\ref{prop:quartictransitive} and the treatment
of the complex trace in Section~\ref{sec:quartictwogenuine}.
S\'ebastien Palcoux was supported by the National Natural Science
Foundation of China (Grant~12471031).

{\raggedright\clearpage
\phantomsection
}
\par\medskip
{\small\noindent\textsc{S\'ebastien Palcoux}\par
\noindent\textsc{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:} \href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par
\medskip
\noindent\textsc{Kai Wang}\par
\noindent\textsc{College of Mathematical Science, Yangzhou University, Yangzhou, China}\par
\noindent\emph{Email address:} \href{mailto:wangkww@163.com}{\nolinkurl{wangkww@163.com}}\par}
\rankendchapters
\end{document}